%% file: main.tex
\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,margin=.75in,headheight=20pt]{geometry}
\usepackage[X2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,french,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{longtable}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume VI (1874): Astronomical Papers, original Latin and German text with English and modern German translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}
\newcommand{\GaussWasy}[1]{{\usefont{U}{wasy}{m}{n}\char#1\relax}}
\input{glyphtounicode}\input{wasy_tounicode}\pdfgentounicode=1
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\input{gauss_werke_06_about}
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\input{gauss_werke_06_original}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\input{gauss_werke_06_english}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\input{gauss_werke_06_german}

\clearpage
\endgroup
\clearpage
\pagenumbering{arabic}
\markboth{}{}
\renewcommand{\EdPrefix}{notes-}
\pdfbookmark[-1]{Part IV. Editorial notes on the sources}{notes-edition}
\hypertarget{part-notes}{}\zlabel{part-notes}
\thispagestyle{empty}\vspace*{3cm}\begin{center}{\LARGE Part IV\par}\medskip{\Large Editorial notes on the sources\par}\end{center}\bigskip
\noindent The English and the modern German edition attach notes to individual pieces: where a piece first appeared, which printing the translation follows, and how unclear readings were settled. They are AI-written, like the translations, and stand here together, first the notes of the English edition, then those of the modern German edition, each in the order of the volume.\par
\clearpage
\begingroup
\input{gauss_werke_06_notes_english}

\clearpage
\endgroup
\begingroup
\input{gauss_werke_06_notes_german}

\clearpage
\endgroup
\end{document}

%% file: wasy_tounicode.tex
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/taurus}{2649}
\pdfglyphtounicode{tfm:wasy5/virgo}{264D}
\pdfglyphtounicode{tfm:wasy5/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/taurus}{2649}
\pdfglyphtounicode{tfm:wasy6/virgo}{264D}
\pdfglyphtounicode{tfm:wasy6/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/taurus}{2649}
\pdfglyphtounicode{tfm:wasy7/virgo}{264D}
\pdfglyphtounicode{tfm:wasy7/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/taurus}{2649}
\pdfglyphtounicode{tfm:wasy8/virgo}{264D}
\pdfglyphtounicode{tfm:wasy8/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/taurus}{2649}
\pdfglyphtounicode{tfm:wasy9/virgo}{264D}
\pdfglyphtounicode{tfm:wasy9/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/taurus}{2649}
\pdfglyphtounicode{tfm:wasy10/virgo}{264D}
\pdfglyphtounicode{tfm:wasy10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasyb10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasyb10/descnode}{260B}
\pdfglyphtounicode{tfm:wasyb10/opposition}{260D}
\pdfglyphtounicode{tfm:wasyb10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasyb10/earth}{2641}
\pdfglyphtounicode{tfm:wasyb10/mercury}{263F}
\pdfglyphtounicode{tfm:wasyb10/taurus}{2649}
\pdfglyphtounicode{tfm:wasyb10/virgo}{264D}
\pdfglyphtounicode{tfm:wasyb10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasyb10/rightmoon}{263D}

%% file: gauss_werke_06_about.tex
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume VI\par}
\vspace{0.6em}
{\large G\"ottingen, 1874\par}
\vspace{2em}
{\large Astronomical papers: the papers, excerpts from letters,\\ observations, tables and reviews, with the editor's remarks\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin and German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par\medskip \hyperlink{part-notes}{Part IV. Editorial notes on the sources}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and editable figures: GPT-6 Astra (6.0), OpenAI Codex, reasoning effort max. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. Second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode. This one-document form: Claude Opus 5.5 (Anthropic), effort max; assembled from the corrected sources by Claude Fable 5.2 (Anthropic), effort max.\par\medskip
Gauss's text and Schering's editorial matter are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{Carl Friedrich Gauss Werke. Band VI}{orig-half-title}
\DepositEntry{0}{Carl Friedrich Gauss Werke. Sechster Band. 1874}{orig-full-title}
\DepositEntry{0}{Disquisitio de elementis ellipticis Palladis. Titulus}{orig-palladis-title}
\DepositEntry{0}{Disquisitio de elementis ellipticis Palladis}{orig-palladis}
\DepositEntry{0}{Observationes Cometae secundi A. MDCCCXIII. Titulus}{orig-cometa1813-title}
\DepositEntry{0}{Observationes Cometae secundi A. MDCCCXIII}{orig-cometae}
\DepositEntry{0}{Methodum peculiarem elevationem poli determinandi. Titulus}{orig-poli1808-title}
\DepositEntry{0}{Methodus peculiaris elpvationem poli determinandi}{orig-poli1808-body}
\DepositEntry{0}{Anzeigen eigner Schriften}{orig-anzeigen-title}
\DepositEntry{0}{Verschiedene Aufsätze über Astronomie}{orig-astronomie-title}
\DepositEntry{0}{Allgemeine Tafeln für Aberration und Nutation}{orig-aberration1808}
\DepositEntry{0}{Beurtheilungen und Anzeigen nicht eigner Schriften}{orig-beurtheilungen}
\DepositEntry{0}{Modern edition notice}{orig-modern-edition-notice}
\DepositEntry{0}{Digitization source notice}{orig-digitization-source-notice}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{Carl Friedrich Gauss, Works. Volume VI}{en-half-title}
\DepositEntry{0}{Carl Friedrich Gauss, Works. Sixth Volume. 1874}{en-full-title}
\DepositEntry{0}{Edition and Sources}{en-translation-sources}
\DepositEntry{0}{Investigation of the Elliptic Elements of Pallas. Title}{en-palladis-title}
\DepositEntry{0}{Investigation of the Elliptic Elements of Pallas}{en-palladis}
\DepositEntry{0}{Observations of the Second Comet of 1813. Title}{en-cometa1813-title}
\DepositEntry{0}{Observations of the Second Comet of 1813}{en-cometae}
\DepositEntry{0}{A Particular Method for Determining the Elevation of the Pole. Title}{en-poli1808-title}
\DepositEntry{0}{A Particular Method for Determining the Elevation of the Pole}{en-poli1808-body}
\DepositEntry{0}{Reviews of His Own Works}{en-anzeigen-title}
\DepositEntry{0}{Miscellaneous Papers on Astronomy}{en-astronomie-title}
\DepositEntry{0}{General Tables for Aberration and Nutation}{en-aberration1808}
\DepositEntry{0}{Observations and Calculations}{en-observations-calculations}
\DepositEntry{0}{Reviews and notices of works by other authors}{en-beurtheilungen}
\DepositEntry{0}{Contents of the 1874 edition}{en-contents1874}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{Carl Friedrich Gauss, Werke. Band VI}{de-half-title}
\DepositEntry{0}{Carl Friedrich Gauss, Werke. Sechster Band. 1874}{de-full-title}
\DepositEntry{0}{Ausgabe und Quellen}{de-translation-sources}
\DepositEntry{0}{Untersuchung über die elliptischen Elemente der Pallas. Titel}{de-palladis-title}
\DepositEntry{0}{Untersuchung über die elliptischen Elemente der Pallas}{de-palladis}
\DepositEntry{0}{Beobachtungen des zweiten Kometen von 1813. Titel}{de-cometa1813-title}
\DepositEntry{0}{Beobachtungen des zweiten Kometen von 1813}{de-cometae}
\DepositEntry{0}{Eine besondere Methode zur Bestimmung der Polhöhe. Titel}{de-poli1808-title}
\DepositEntry{0}{Eine besondere Methode zur Bestimmung der Polhöhe}{de-poli1808-body}
\DepositEntry{0}{Anzeigen eigener Schriften}{de-anzeigen-title}
\DepositEntry{0}{Verschiedene Aufsätze über Astronomie}{de-astronomie-title}
\DepositEntry{0}{Allgemeine Tafeln für Aberration und Nutation}{de-aberration1808}
\DepositEntry{0}{Beobachtungen und Rechnungen}{de-observations-calculations}
\DepositEntry{0}{Rezensionen und Anzeigen fremder Schriften}{de-beurtheilungen}
\DepositEntry{0}{Inhalt der Ausgabe von 1874}{de-contents1874}
\DepositEntry{-1}{Part IV. Editorial notes on the sources}{part-notes}
\DepositEntry{0}{Sources for the 1813 Comet Observations}{nen-cometa1813-sources}
\DepositEntry{0}{Sources for A Particular Method for Determining the Elevation of the Pole}{nen-poli1808-sources}
\DepositEntry{0}{Sources for the 1809 Review of Theoria motus}{nen-anzeige1809-sources}
\DepositEntry{0}{Sources for the 1810 Pallas Review}{nen-anzeige1810-sources}
\DepositEntry{0}{Sources for the 1814 Comet Review}{nen-anzeige1814-sources}
\DepositEntry{0}{Sources for the 1808 Review on Pole Elevation}{nen-anzeige1808-sources}
\DepositEntry{0}{Sources for Calculation of Easter (1800)}{nen-osterfest1800-sources}
\DepositEntry{0}{Sources for Calculation of Passover (1802)}{nen-osterfest1802-sources}
\DepositEntry{0}{Sources for Further Remarks on Easter (1807)}{nen-osterfest1807-sources}
\DepositEntry{0}{Sources for the Heliocentric Rules (1802)}{nen-vorschriften1802-sources}
\DepositEntry{0}{Sources for Geocentric Positions of the Planets (1804)}{nen-bemerkungen1804-sources}
\DepositEntry{0}{Sources for On the Limits of the Geocentric Positions of the Planets (1804)}{nen-grenzen1804-sources}
\DepositEntry{0}{Sources for The Zodiac of Juno (1805)}{nen-zodiacus1805-sources}
\DepositEntry{0}{Sources for General Tables for Aberration and Nutation (1808)}{nen-aberration1808-sources}
\DepositEntry{0}{Sources for On a Problem of Spherical Astronomy (1808)}{nen-sphaerisch1808-sources}
\DepositEntry{0}{Sources for Gauss to von Lindenau, 30 November 1808}{nen-lindenau1808nov-sources}
\DepositEntry{0}{Sources for Gauss to von Lindenau, 30 August 1808}{nen-lindenau1808aug-sources}
\DepositEntry{0}{Sources for the Outline of Orbit Determination (1809)}{nen-summarische1809-sources}
\DepositEntry{0}{Sources for the Table for the Correction to Noon (1811)}{nen-mittags1811-sources}
\DepositEntry{0}{Sources for the Table for the Sun’s Coordinates (1812)}{nen-sonnen1812-sources}
\DepositEntry{0}{Sources for A New Prospect for Extending the Scope of Astronomy (1813)}{nen-aussicht1813-sources}
\DepositEntry{0}{Sources for Refraction Tables (1822)}{nen-refraction1822-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher (1 April 1843)}{nen-schumacher18430401-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher (23 November 1847)}{nen-schumacher18471123-sources}
\DepositEntry{0}{Sources for the December 1801 Ceres Report}{nen-ceres180112-sources}
\DepositEntry{0}{Sources for the February 1802 Ceres Report}{nen-ceres180202-sources}
\DepositEntry{0}{Sources for the March 1802 Ceres Report}{nen-ceres180203-sources}
\DepositEntry{0}{Sources for the April 1802 Ceres Report}{nen-ceres180204-sources}
\DepositEntry{0}{Sources for the May 1802 Ceres Report}{nen-ceres180205-sources}
\DepositEntry{0}{Sources for the June 1802 Pallas Report}{nen-pallas180206-sources}
\DepositEntry{0}{Sources for the July 1802 Pallas Report}{nen-pallas180207-sources}
\DepositEntry{0}{Sources for the August 1802 Pallas Report}{nen-pallas180208-sources}
\DepositEntry{0}{Sources for Gauss’s September 1802 Letter to Bode}{nen-bode18020910-sources}
\DepositEntry{0}{Sources for the June 1802 Ceres Report}{nen-ceres180206-sources}
\DepositEntry{0}{Sources for the October 1802 Ceres Report}{nen-ceres180210-sources}
\DepositEntry{0}{Sources for the October 1802 Pallas Report}{nen-pallas180210-sources}
\DepositEntry{0}{Sources for the November 1802 Ceres Report}{nen-ceres180211-sources}
\DepositEntry{0}{Sources for the November 1802 Pallas Report}{nen-pallas180211-sources}
\DepositEntry{0}{Sources for the 1802 Mercury Transit Report}{nen-mercur18021103-sources}
\DepositEntry{0}{Sources for the December 1802 Pallas Report}{nen-pallas180212-sources}
\DepositEntry{0}{Sources for the 3 March 1803 Letter to Bode}{nen-bode18030303-sources}
\DepositEntry{0}{Sources for the Ceres Perturbation Tables}{nen-ceresstoerungen180303-sources}
\DepositEntry{0}{Sources for the April, May and June 1803 Pallas Reports}{nen-pallas18030406-sources}
\DepositEntry{0}{Sources for the July 1803 Pallas Report}{nen-pallas180307-sources}
\DepositEntry{0}{Sources for the September and October 1803 Ceres Report}{nen-ceres18030910-sources}
\DepositEntry{0}{Sources for the March 1804 Ceres and Pallas Report}{nen-cerespallas180403-sources}
\DepositEntry{0}{Sources for the May 1804 New Comet Report}{nen-comet180405-sources}
\DepositEntry{0}{Sources for Gauss’s 1804 Letters to Bode on Juno}{nen-bodejuno1804-sources}
\DepositEntry{0}{Sources for the October 1804 Report on Harding’s Discovery}{nen-harding1804-sources}
\DepositEntry{0}{Sources for Gauss’s October 1804 Notice on Juno}{nen-nachrichten1804-sources}
\DepositEntry{0}{Sources for the November 1804 Juno Report}{nen-juno180411-sources}
\DepositEntry{0}{Sources for the Occultation Notice}{nen-occultation1804-sources}
\DepositEntry{0}{Sources for the December 1804 Juno Report}{nen-juno180412-sources}
\DepositEntry{0}{Sources for the February 1805 Juno Report}{nen-juno180502-sources}
\DepositEntry{0}{Sources for the March 1805 Ceres Report}{nen-ceres180503-sources}
\DepositEntry{0}{Sources for the April 1805 Pallas Report}{nen-pallas180504-sources}
\DepositEntry{0}{Sources for the May 1805 Juno Report}{nen-juno180505-sources}
\DepositEntry{0}{Sources for the First Comet of 1805}{nen-comet1805-1-sources}
\DepositEntry{0}{Sources for the Second Comet of 1805}{nen-comet1805-2-sources}
\DepositEntry{0}{Sources for Gauss’s Letter to Bode of 14 March 1806}{nen-bode18060314-sources}
\DepositEntry{0}{Sources for the March 1806 Pallas and Juno Report}{nen-pallasjuno180603-sources}
\DepositEntry{0}{Sources for the Letter on the Second Comet of 1805}{nen-cometletter18060520-sources}
\DepositEntry{0}{Sources for the Letter on the Second Comet of 1805}{nen-cometletter18060708-sources}
\DepositEntry{0}{Sources for the Letter on Pallas and Juno}{nen-pallasjuno18060708-sources}
\DepositEntry{0}{Sources for the Letter to Bode}{nen-bode18060730-sources}
\DepositEntry{0}{Sources for the 25 August 1806 Letter}{nen-zach18060825-sources}
\DepositEntry{0}{Sources for the 3 January 1807 Letter}{nen-zach18070103-sources}
\DepositEntry{0}{Sources for the 10 March 1807 Letter}{nen-zach18070310-sources}
\DepositEntry{0}{Sources for the Vesta Notice}{nen-vesta1807-sources}
\DepositEntry{0}{Sources for the Letter of 8 May 1807}{nen-bode18070508-sources}
\DepositEntry{0}{Sources for the Letter of 23 August 1807}{nen-bode18070823-sources}
\DepositEntry{0}{Sources for the June 1807 Report on Vesta}{nen-vesta1807june-sources}
\DepositEntry{0}{Sources for the July 1807 Report on Vesta}{nen-vesta1807july-sources}
\DepositEntry{0}{Sources for the September 1807 Report on Vesta}{nen-vesta1807september-sources}
\DepositEntry{0}{Sources for the December 1807 Comet Report}{nen-comet1807december-sources}
\DepositEntry{0}{Sources for the January 1808 Juno Notice}{nen-juno1808elementsVII-sources}
\DepositEntry{0}{Sources for the Two 1808 Letters to Bode}{nen-bode1808letters-sources}
\DepositEntry{0}{Source for the 25 January 1808 Letter to von Lindenau}{nen-lindenau1808-sources}
\DepositEntry{0}{Source for the Notice on the Comet of 1807}{nen-comet1807-feb1808-sources}
\DepositEntry{0}{Source for Ceres, Elements XII}{nen-ceres1808xii-sources}
\DepositEntry{0}{Source for the 2 April 1808 Notice on the Comet of 1807}{nen-comet1807-apr1808-sources}
\DepositEntry{0}{Source for the 27 June 1808 Letter to von Lindenau}{nen-lindenau1808june-sources}
\DepositEntry{0}{Source for the Report on Vesta, Juno, Pallas and Ceres}{nen-planets1808july-sources}
\DepositEntry{0}{Source for the 6 August 1808 Letter to von Lindenau}{nen-lindenau1808aug06-sources}
\DepositEntry{0}{Source for Juno Elements VIII}{nen-juno1808viii-sources}
\DepositEntry{0}{Source for the 30 August 1808 Letter to von Lindenau}{nen-lindenau1808aug30-sources}
\DepositEntry{0}{Source for Vesta, Ceres, Comet (10 November 1808)}{nen-vestacerescomet1808nov-sources}
\DepositEntry{0}{Source for Vesta (8 April 1809)}{nen-vesta1809apr-sources}
\DepositEntry{0}{Source for the 20 May 1809 Letter to von Lindenau}{nen-lindenau1809may-sources}
\DepositEntry{0}{Sources for Ceres Elements XIII (3 June 1809)}{nen-ceres1809xiii-sources}
\DepositEntry{0}{Source for the 14 August 1809 Letter to von Lindenau}{nen-lindenau1809aug14-sources}
\DepositEntry{0}{Source for Pallas, Ceres, Vesta (26 August 1809)}{nen-planets1809aug-sources}
\DepositEntry{0}{Sources for the letter of 23 February 1810}{nen-lindenau1810feb23-sources}
\DepositEntry{0}{Sources for Pallas (24 February 1810)}{nen-pallas1810feb24-sources}
\DepositEntry{0}{Sources for the letter of 17 August 1810}{nen-gaussexcerpt1810aug-sources}
\DepositEntry{0}{Sources for the letter to Bode}{nen-bode1810sep-sources}
\DepositEntry{0}{Sources for New Elements of Pallas}{nen-pallaselements1810oct-sources}
\DepositEntry{0}{Sources for Pallas (December 1810)}{nen-pallas1810dec-sources}
\DepositEntry{0}{Sources for Pallas (14 January 1811)}{nen-pallas1811jan-sources}
\DepositEntry{0}{Sources for the letter of 14 January 1811}{nen-lindenau1811jan-sources}
\DepositEntry{0}{Sources for Juno (10 June 1811)}{nen-juno1811jun-sources}
\DepositEntry{0}{Sources for the letter of 3 August 1811}{nen-lindenau1811aug-sources}
\DepositEntry{0}{Sources for Pallas. Comet. (17 August 1811)}{nen-pallascomet1811aug-sources}
\DepositEntry{0}{Sources for Juno (August 1811)}{nen-juno1811aug-sources}
\DepositEntry{0}{Sources for Pallas (10 February and 29 August 1811)}{nen-pallas1811letters-sources}
\DepositEntry{0}{Sources for Comet (10 September 1811)}{nen-comet1811sep10-sources}
\DepositEntry{0}{Sources for Comet (letters of 8 and 16 September 1811)}{nen-comet1811septletters-sources}
\DepositEntry{0}{Sources for Comet (21 September 1811)}{nen-comet1811sept21-sources}
\DepositEntry{0}{Sources for Comet (October 1811)}{nen-comet1811oct-sources}
\DepositEntry{0}{Sources for Comet (November 1811)}{nen-comet1811nov-sources}
\DepositEntry{0}{Sources for Comet (19 December 1811)}{nen-comet1811dec19-sources}
\DepositEntry{0}{Sources for Comet (December 1811, Monatliche Correspondenz)}{nen-comet1811decmc-sources}
\DepositEntry{0}{Sources for Comet (January 1812, Monatliche Correspondenz)}{nen-comet1812janmc-sources}
\DepositEntry{0}{Sources for Comet (25 January 1812)}{nen-comet1812jan25-sources}
\DepositEntry{0}{Sources for Comet (letter of 1 March 1812)}{nen-comet1812march1-sources}
\DepositEntry{0}{Sources for Observation (7 March 1812)}{nen-observation1812march7-sources}
\DepositEntry{0}{Sources for Pallas (letter of 15 April 1812)}{nen-pallas1812apr15-sources}
\DepositEntry{0}{Sources for Pallas (25 April 1812)}{nen-pallas1812apr25-sources}
\DepositEntry{0}{Sources for Gauss to Bode (5 May 1812)}{nen-bode1812may5-sources}
\DepositEntry{0}{Sources for Pallas (letter of 4 August 1812)}{nen-pallas1812aug4-sources}
\DepositEntry{0}{Sources for Pallas (report of 8 August 1812)}{nen-pallas1812aug8-sources}
\DepositEntry{0}{Sources for Gauss to Bode (22 August 1812)}{nen-bode1812aug22-sources}
\DepositEntry{0}{Sources for Juno (9 September 1812)}{nen-juno1812sept9-sources}
\DepositEntry{0}{Sources for Vesta (24 December 1812)}{nen-vesta1812dec24-sources}
\DepositEntry{0}{Sources for Comet (April 1813)}{nen-comet1813apr-sources}
\DepositEntry{0}{Sources for Instruments (10 May 1813)}{nen-instruments1813may-sources}
\DepositEntry{0}{Sources for Comet (5 and 12 July 1813)}{nen-comet1813jul-sources}
\DepositEntry{0}{Sources for Pallas (31 August 1813)}{nen-pallas1813aug-sources}
\DepositEntry{0}{Sources for Pallas (4 November 1813)}{nen-pallas1813nov-sources}
\DepositEntry{0}{Sources for Juno (8, 9 and 16 December 1813)}{nen-juno1813dec-sources}
\DepositEntry{0}{Sources for Juno (23 December 1813)}{nen-juno1813dec23-sources}
\DepositEntry{0}{Sources for Comet (31 January 1814)}{nen-comet1814jan-sources}
\DepositEntry{0}{Sources for Juno (31 January 1814)}{nen-juno1814jan-sources}
\DepositEntry{0}{Sources for Pallas (29 May 1814)}{nen-pallas1814may-sources}
\DepositEntry{0}{Sources for Vesta (13 August 1814)}{nen-vesta1814aug-sources}
\DepositEntry{0}{Sources for Pallas (12 December 1814)}{nen-pallas1814dec-sources}
\DepositEntry{0}{Sources for Comet (20 March 1815)}{nen-comet1815mar-sources}
\DepositEntry{0}{Sources for Comet (8 April 1815)}{nen-comet1815apr-sources}
\DepositEntry{0}{Sources for Pallas (letters of 1 February and 24 April 1815)}{nen-pallascorr1815-sources}
\DepositEntry{0}{Sources for Comet (3 July 1815)}{nen-comet1815jul-sources}
\DepositEntry{0}{Sources for Gauss to Bode (9 August 1815)}{nen-bode1815aug-sources}
\DepositEntry{0}{Sources for Comet (18 September 1815)}{nen-comet1815sep-sources}
\DepositEntry{0}{Sources for Gauss to Bode (10 August 1816)}{nen-bode1816aug-sources}
\DepositEntry{0}{Sources for Polaris and the Sun (18 July 1817)}{nen-polaris1817jul-sources}
\DepositEntry{0}{Sources for Gauss to Bode (17 March and 15 August 1817)}{nen-bodemaraug1817-sources}
\DepositEntry{0}{Sources for the stellar occultations (8 March 1818)}{nen-occult1818mar-sources}
\DepositEntry{0}{Sources for the comet report (March and April 1818)}{nen-comet1818zaa-sources}
\DepositEntry{0}{Sources for the comet report (13 April 1818)}{nen-comet1818gga-sources}
\DepositEntry{0}{Sources for Borda’s Circle}{nen-bordacircle1818-sources}
\DepositEntry{0}{Sources for Instruments (8 August 1818)}{nen-instruments1818aug-sources}
\DepositEntry{0}{Sources for Gauss to Bode (7 September 1818)}{nen-bodesep1818-sources}
\DepositEntry{0}{Sources for Comet (18 February 1819)}{nen-cometfeb1819-sources}
\DepositEntry{0}{Sources for Comet (24 May 1819)}{nen-cometmay1819-sources}
\DepositEntry{0}{Sources for Instruments (18 October 1819)}{nen-instrumentsoct1819-sources}
\DepositEntry{0}{Sources for Instruments (Yearbook for 1822)}{nen-instruments1822-sources}
\DepositEntry{0}{Sources for Gauss to Bode (21 March 1820)}{nen-bodemarch1820-sources}
\DepositEntry{0}{Sources for Meridian Circle (5 June 1820)}{nen-meridianjune1820-sources}
\DepositEntry{0}{Sources for Gauss to Bode (3 September 1820)}{nen-bodeseptember1820-sources}
\DepositEntry{0}{Sources for Instruments (20 November 1820)}{nen-instrumentsnov1820-sources}
\DepositEntry{0}{Sources for Comet (10 February 1821)}{nen-cometfeb1821-sources}
\DepositEntry{0}{Sources for Bright Spot on the Moon}{nen-moonmarch1821-sources}
\DepositEntry{0}{Sources for Comet (17 May 1821)}{nen-cometmay1821-sources}
\DepositEntry{0}{Sources for Gauss to Bode (26 December 1821)}{nen-bodedecember1821-sources}
\DepositEntry{0}{Sources for Moon observations (February 1822)}{nen-moonfebruary1822-sources}
\DepositEntry{0}{Sources for Moon observations (April 1822)}{nen-moonapril1822-sources}
\DepositEntry{0}{Sources for Comet (15 February 1823)}{nen-cometfeb1823-sources}
\DepositEntry{0}{Sources for Moon Stars (February 1823)}{nen-nicolai1823-sources}
\DepositEntry{0}{Sources for Wire Spacings (November 1823)}{nen-wire1823-sources}
\DepositEntry{0}{Sources for the Pleiades Occultation (29 August 1820)}{nen-pleiades1824-sources}
\DepositEntry{0}{Sources for Gauss to Bode (21 April 1824)}{nen-bode1824april-sources}
\DepositEntry{0}{Sources for the June 1824 Comet Report}{nen-cometjun1824-sources}
\DepositEntry{0}{Sources for Gauss to Bode (5 August 1825)}{nen-bodeaug1825-sources}
\DepositEntry{0}{Sources for the Comet Report (10 April 1826)}{nen-biela1826-sources}
\DepositEntry{0}{Sources for Hardy’s Pendulum Clock (26 June 1826)}{nen-hardy1826-sources}
\DepositEntry{0}{Sources for Gauss to Bode (10 July 1826)}{nen-bodejul1826-sources}
\DepositEntry{0}{Sources for Determining Longitude by Chronometer}{nen-chronometric1826-sources}
\DepositEntry{0}{Sources for Comet Report (September 1827)}{nen-comet1827-sources}
\DepositEntry{0}{Sources for Observations of Pallas (October 1827)}{nen-pallas1827-sources}
\DepositEntry{0}{Sources for The Sun’s Greatest Altitude (1827)}{nen-sunheight1827-sources}
\DepositEntry{0}{Sources for Observations of Ceres in Göttingen (1829)}{nen-ceres1829-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher (20 July 1830)}{nen-cerespallas1830-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher (12 May 1832)}{nen-mercury1832-sources}
\DepositEntry{0}{Sources for Opposition of Pallas (1834)}{nen-pallas1834-sources}
\DepositEntry{0}{Sources for Stellar Occultation at the Göttingen Observatory (1838)}{nen-occultation1838-sources}
\DepositEntry{0}{Sources for Solar Eclipse Observed at Göttingen (15 March 1838)}{nen-eclipse1838-sources}
\DepositEntry{0}{Sources for Occultation of 42 Omega Prime Geminorum (1841)}{nen-occultation1841-sources}
\DepositEntry{0}{Sources for Notice of Goldschmidt’s Comet Observations}{nen-goldschmidtobs1842-sources}
\DepositEntry{0}{Sources for Notice of Goldschmidt’s Elliptical Elements (1844)}{nen-goldschmidtelements1844-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher (17 January 1844)}{nen-cometletterjan1844-sources}
\DepositEntry{0}{Sources for Schumacher’s Comet Report (17 February 1844)}{nen-cometreportfeb1844-sources}
\DepositEntry{0}{Sources for Observation of the Lunar Eclipse of 31 May 1844 at Göttingen}{nen-lunareclipse1844-sources}
\DepositEntry{0}{Sources for Observations and Elements of the Comet (1 August 1844)}{nen-cometaug1844observations-sources}
\DepositEntry{0}{Sources for Notice of Goldschmidt’s Comet Elements (17 August 1844)}{nen-cometaug1844notice-sources}
\DepositEntry{0}{Sources for Gauss’s Comet Observations of 8 and 10 August 1844}{nen-cometaug1844gauss-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher (18 August 1844)}{nen-cometaug18-sources}
\DepositEntry{0}{Sources for Extracts from Gauss’s September 1844 Comet Letters}{nen-cometsep1844-sources}
\DepositEntry{0}{Sources for Gauss’s Letters on De Vico’s Comet (October and November 1844)}{nen-cometdevico-sources}
\DepositEntry{0}{Sources for Schumacher’s Report on d’Arrest’s Comet (January 1845)}{nen-cometdarrest-sources}
\DepositEntry{0}{Sources for Meridian Observation of Colla’s Comet}{nen-cometcolla-sources}
\DepositEntry{0}{Sources for First Observations of Le Verrier’s Planet}{nen-leverrierfirst-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher on Le Verrier’s Planet (22 October 1846)}{nen-leverrierletter-sources}
\DepositEntry{0}{Sources for Gauss to Schumacher on the Nadir Point (31 October 1846)}{nen-nadir-sources}
\DepositEntry{0}{Sources for Gauss’s Meridian Observations of Neptune (August 1847)}{nen-neptune1847-sources}
\DepositEntry{0}{Sources for Gauss’s Observations of Iris (September 1847)}{nen-iris1847-sources}
\DepositEntry{0}{Sources for Gauss’s Meridian Observations of Iris and Neptune}{nen-irisneptune611-sources}
\DepositEntry{0}{Sources for Gauss’s Meridian Observations of Iris (September 1847)}{nen-iris613-sources}
\DepositEntry{0}{Sources for the Iris observations in October 1847}{nen-irisoctober-sources}
\DepositEntry{0}{Sources for the Flora observations of December 1847}{nen-flora622-sources}
\DepositEntry{0}{Sources for the Flora observation of 3 January 1848}{nen-flora623-sources}
\DepositEntry{0}{Sources for the Flora observation of 5 January 1848}{nen-flora625-sources}
\DepositEntry{0}{Sources for Graham’s planet, 22 May 1848}{nen-graham639-sources}
\DepositEntry{0}{Sources for Graham’s planet, 4 June 1848}{nen-graham641-sources}
\DepositEntry{0}{Sources for Hind’s star, 19 August 1848}{nen-hind650-sources}
\DepositEntry{0}{Sources for Observations of Parthenope}{nen-parthenope719-sources}
\DepositEntry{0}{Sources for Observations of Victoria, 31 October 1850}{nen-victoria740-sources}
\DepositEntry{0}{Sources for the solar eclipse of 28 July 1851}{nen-eclipse771-sources}
\DepositEntry{0}{Sources for the elements of Psyche}{nen-psyche818-sources}
\DepositEntry{0}{Source for Schering’s notice on the later letters}{nen-schering485-sources}
\DepositEntry{0}{Sources for the 1805 review of Rohde}{nen-rohde1805-sources}
\DepositEntry{0}{Sources for the barometric-height excerpt of 1806}{nen-lindenau1806laplace-sources}
\DepositEntry{0}{Source for von Lindenau’s letter of 17 February 1806}{nen-lindenau1806letter-sources}
\DepositEntry{0}{Source for von Zach’s letter of 6 April 1807}{nen-zach1807letter-sources}
\DepositEntry{0}{Sources for the review of von Zach’s tables}{nen-zach1808tables-sources}
\DepositEntry{0}{Sources for the review of the Connoissance des tems}{nen-connoissance1808-sources}
\DepositEntry{0}{Sources for the review of Cagnoli’s star catalogue}{nen-cagnoli1808-sources}
\DepositEntry{0}{Sources for the review of Pasquich’s observatory proposals}{nen-pasquich1808-sources}
\DepositEntry{0}{Sources for the report on Seeberg Observatory}{nen-seeberg1808-sources}
\DepositEntry{0}{Sources for Gauss’s review of Laplace}{nen-laplace1808-sources}
\DepositEntry{0}{Sources for the review of Bode’s yearbook for 1810}{nen-bode1810review-sources}
\DepositEntry{0}{Sources for the notice of Picot and Sigorgne}{nen-picot1808-sources}
\DepositEntry{0}{Sources for the Bouvard review}{nen-bouvard1808-sources}
\DepositEntry{0}{Sources for the Humboldt and Oltmans review}{nen-humboldt1808-sources}
\DepositEntry{0}{Sources for the review of Harding’s star atlas}{nen-harding1809-sources}
\DepositEntry{0}{Sources for the review of Humboldt and Bonpland’s Voyage}{nen-voyage1809-sources}
\DepositEntry{0}{Sources for the review of the Connoissance des tems for 1810}{nen-connoissance1810-sources}
\DepositEntry{0}{Sources for the report on Lindenau’s solar-diameter investigations}{nen-lindenausolar1809-sources}
\DepositEntry{0}{Sources for the review of Rossel’s second volume}{nen-rossel1809-sources}
\DepositEntry{0}{Sources for the review of Regner on solar parallax}{nen-regner1810-sources}
\DepositEntry{0}{Sources for Lindenau’s 1810 solar-diameter report}{nen-lindenausolar1810-sources}
\DepositEntry{0}{Sources for the review of the Connaissance des tems for 1811}{nen-connaissance1811-sources}
\DepositEntry{0}{Sources for the review of Knitlmayer on planetary distances}{nen-knitlmayer1810-sources}
\DepositEntry{0}{Sources for the review of Bessel on the comet of 1807}{nen-bessel1811-sources}
\DepositEntry{0}{Sources for the review of Schulze on the system of the world}{nen-schulze1811-sources}
\DepositEntry{0}{Sources for the review of Seyffer on the longitude of Munich}{nen-seyffer1811-sources}
\DepositEntry{0}{Sources for the review of Nouet on astronomical observations in Egypt}{nen-nouet1811-sources}
\DepositEntry{0}{Sources for the review of Pasquich's Epitome}{nen-pasquich1811-sources}
\DepositEntry{0}{Sources for the review of Klüber on the Mannheim Observatory}{nen-klueber1811-sources}
\DepositEntry{0}{Sources for the review of Connoissance des tems for 1812}{nen-connoissance1812-sources}
\DepositEntry{0}{Sources for the review of d’Aguila}{nen-aguila1812-sources}
\DepositEntry{0}{Sources for the review of Harding's star atlas}{nen-harding1812-sources}
\DepositEntry{0}{Sources for the Gerling review}{nen-gerling1812-sources}
\DepositEntry{0}{Sources for the Carlini review}{nen-carlini1812-sources}
\DepositEntry{0}{Sources for the review of von Zach's tables}{nen-zach1812-sources}
\DepositEntry{0}{Sources for the review of Bode's yearbooks}{nen-bode1813-sources}
\DepositEntry{0}{Sources for the review of Burckhardt's lunar tables}{nen-burckhardt1813-sources}
\DepositEntry{0}{Source and translation}{nen-connaissance1813-sources}
\DepositEntry{0}{Sources for the review of the Milan ephemerides}{nen-effemeridi1813-sources}
\DepositEntry{0}{Sources for the report on Lindenau’s Mercury tables}{nen-lindenaumercury1813-sources}
\DepositEntry{0}{Sources for the report on Bessel’s work on precession}{nen-besselprecession1814-sources}
\DepositEntry{0}{Sources for the review of the Philosophical Transactions}{nen-philosophical1813-sources}
\DepositEntry{0}{Sources for the review of Bode’s 1816 yearbook}{nen-bode1816-sources}
\DepositEntry{0}{Sources for the review of the Milan ephemerides for 1814}{nen-carlini1814-sources}
\DepositEntry{0}{Sources and verse translations for the Mollweide review}{nen-mollweide1814-vi-sources}
\DepositEntry{0}{Sources for the review of Zach on mountain attraction}{nen-zachmontagnes-sources}
\DepositEntry{0}{Sources for the review of the Milan ephemerides for 1815}{nen-carlini1815-sources}
\DepositEntry{0}{Sources for the review of Bode’s Astronomical Yearbook for 1817}{nen-bode1817-sources}
\DepositEntry{0}{Sources for the review of Connaissance des tems for 1816}{nen-connaissance1816-sources}
\DepositEntry{0}{Sources for the review of Soldner and Stefenelli}{nen-soldner1815-sources}
\DepositEntry{0}{Sources for the review of Piazzi’s star catalogue}{nen-piazzi1815-sources}
\DepositEntry{0}{Sources for the review of Müller’s guide to solar eclipses}{nen-mueller1816-sources}
\DepositEntry{0}{Sources for the review of the Milan ephemerides for 1816}{nen-carlini1816-sources}
\DepositEntry{0}{Sources for the review of Harding’s celestial charts}{nen-harding1817-sources}
\DepositEntry{0}{Sources for the review of Connaissance des tems for 1818}{nen-connaissance1818-sources}
\DepositEntry{0}{Sources for the review of Schumacher on the latitude of Mannheim}{nen-schumacher1817-sources}
\DepositEntry{0}{Sources for the review of the Roman parallax tables}{nen-tavole1817-sources}
\DepositEntry{0}{Sources for the review of the 1817 Milan ephemerides}{nen-carlini1817-sources}
\DepositEntry{0}{Sources for the review of Delambre’s tables}{nen-delambre1818-sources}
\DepositEntry{0}{Sources for the review of Nova Acta Upsaliensis}{nen-upsala1818-sources}
\DepositEntry{0}{Sources for the review of Bode’s astronomical yearbook for 1820}{nen-bode1820-sources}
\DepositEntry{0}{Sources for the review of Connaissance des tems for 1820}{nen-connaissance1820-sources}
\DepositEntry{0}{Sources for the review of Bode’s astronomical yearbook for 1821}{nen-bode1821-sources}
\DepositEntry{0}{Sources for the review of Connaissance des tems for 1821}{nen-connaissance1821-sources}
\DepositEntry{0}{Sources for the review of Piazzi’s Lezioni elementari di astronomia}{nen-piazzi1820-sources}
\DepositEntry{0}{Sources for the review of Hallaschka’s Elementa eclipsium}{nen-hallaschka1820-sources}
\DepositEntry{0}{Sources for the review of Bode’s Astronomical Yearbook for 1822}{nen-bode1822-sources}
\DepositEntry{0}{Sources for the notice on Gerling’s eclipse calculations}{nen-gerling1820-sources}
\DepositEntry{0}{Sources for the review of Bode’s Astronomical Yearbook for 1823}{nen-bode1823-sources}
\DepositEntry{0}{Sources for the review of Brambilla’s Milan ephemerides for 1823}{nen-brambilla1823-sources}
\DepositEntry{0}{Sources for the review of Bode’s Astronomical Yearbook for 1826}{nen-bode1826-sources}
\DepositEntry{0}{Sources for Gauss’s vindication of Pasquich}{nen-ehrenrettung-sources}
\DepositEntry{0}{Sources for the review of Connaissance des tems for 1826}{nen-connaissance1826-sources}
\DepositEntry{0}{Sources for the review of Damoiseau’s lunar tables}{nen-damoiseau1824-sources}
\DepositEntry{0}{Sources for the review of the Paris Observatory observations}{nen-parisobservations1825-sources}
\DepositEntry{0}{Sources for the review of Herschel and South on double stars}{nen-herschelsouth1826-sources}
\DepositEntry{0}{Sources for the review of Tobias Mayer’s observations}{nen-mayer1826-sources}
\DepositEntry{0}{Sources for the review of Connaissance des tems for 1829}{nen-connaissance1829-sources}
\DepositEntry{0}{Sources for the review of Gerrit Moll on the transit of Mercury}{nen-moll1833-sources}
\DepositEntry{0}{Sources for the report on Steinheil’s prism photometer}{nen-steinheil1835-sources}
\DepositEntry{0}{Sources for the review of Beer and Mädler}{nen-beermaedler1841-sources}
\DepositEntry{0}{Sources for the review of Beima on Saturn’s ring}{nen-beima1842-sources}
\DepositEntry{0}{Source for Ernst Schering’s remarks}{nen-schering1874-sources}
\DepositEntry{0}{Quellen zu den Kometenbeobachtungen von 1813}{nde-cometa1813-sources}
\DepositEntry{0}{Quellen zur Abhandlung über die Bestimmung der Polhöhe}{nde-poli1808-sources}
\DepositEntry{0}{Quellen zur Anzeige der Theoria motus von 1809}{nde-anzeige1809-sources}
\DepositEntry{0}{Quellen zur Pallas-Anzeige von 1810}{nde-anzeige1810-sources}
\DepositEntry{0}{Quellen zur Kometenanzeige von 1814}{nde-anzeige1814-sources}
\DepositEntry{0}{Quellen zur Anzeige über die Polhöhe von 1808}{nde-anzeige1808-sources}
\DepositEntry{0}{Quellen zur Berechnung des Osterfestes (1800)}{nde-osterfest1800-sources}
\DepositEntry{0}{Quellen zur Berechnung des Pessachfestes (1802)}{nde-osterfest1802-sources}
\DepositEntry{0}{Quellen zur Bestimmung des Osterfestes (1807)}{nde-osterfest1807-sources}
\DepositEntry{0}{Quellen zu den heliozentrischen Vorschriften (1802)}{nde-vorschriften1802-sources}
\DepositEntry{0}{Quellen zu den geozentrischen Positionen der Planeten (1804)}{nde-bemerkungen1804-sources}
\DepositEntry{0}{Quellen zu Über die Grenzen der geozentrischen Positionen der Planeten (1804)}{nde-grenzen1804-sources}
\DepositEntry{0}{Quellen zu Der Zodiakus der Juno (1805)}{nde-zodiacus1805-sources}
\DepositEntry{0}{Quellen zu Allgemeine Tafeln für Aberration und Nutation (1808)}{nde-aberration1808-sources}
\DepositEntry{0}{Quellen zu Über eine Aufgabe der sphärischen Astronomie (1808)}{nde-sphaerisch1808-sources}
\DepositEntry{0}{Quellen zu Gauß an von Lindenau, 30. November 1808}{nde-lindenau1808nov-sources}
\DepositEntry{0}{Quellen zu Gauß an von Lindenau, 30. August 1808}{nde-lindenau1808aug-sources}
\DepositEntry{0}{Quellen zur Übersicht über die Bahnbestimmung (1809)}{nde-summarische1809-sources}
\DepositEntry{0}{Quellen zur Tafel zur Mittagskorrektur (1811)}{nde-mittags1811-sources}
\DepositEntry{0}{Quellen zur Tafel für die Sonnenkoordinaten (1812)}{nde-sonnen1812-sources}
\DepositEntry{0}{Quellen zur Neuen Aussicht auf eine Erweiterung des Gebiets der Astronomie (1813)}{nde-aussicht1813-sources}
\DepositEntry{0}{Quellen zu den Refraktionstafeln (1822)}{nde-refraction1822-sources}
\DepositEntry{0}{Quellen zu Gauß an Schumacher (1. April 1843)}{nde-schumacher18430401-sources}
\DepositEntry{0}{Quellen zu Gauß an Schumacher (23. November 1847)}{nde-schumacher18471123-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom Dezember 1801}{nde-ceres180112-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom Februar 1802}{nde-ceres180202-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom März 1802}{nde-ceres180203-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom April 1802}{nde-ceres180204-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom Mai 1802}{nde-ceres180205-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom Juni 1802}{nde-pallas180206-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom Juli 1802}{nde-pallas180207-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom August 1802}{nde-pallas180208-sources}
\DepositEntry{0}{Quellen zu Gauß’ Brief an Bode vom September 1802}{nde-bode18020910-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom Juni 1802}{nde-ceres180206-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom Oktober 1802}{nde-ceres180210-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom Oktober 1802}{nde-pallas180210-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom November 1802}{nde-ceres180211-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom November 1802}{nde-pallas180211-sources}
\DepositEntry{0}{Quellen zum Bericht über den Merkurdurchgang von 1802}{nde-mercur18021103-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom Dezember 1802}{nde-pallas180212-sources}
\DepositEntry{0}{Quellen zum Brief an Bode vom 3. März 1803}{nde-bode18030303-sources}
\DepositEntry{0}{Quellen zu den Tafeln für die Störungen der Ceres}{nde-ceresstoerungen180303-sources}
\DepositEntry{0}{Quellen zu den Pallas-Berichten vom April, Mai und Juni 1803}{nde-pallas18030406-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom Juli 1803}{nde-pallas180307-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom September und Oktober 1803}{nde-ceres18030910-sources}
\DepositEntry{0}{Quellen zum Ceres- und Pallas-Bericht vom März 1804}{nde-cerespallas180403-sources}
\DepositEntry{0}{Quellen zum Kometenbericht vom Mai 1804}{nde-comet180405-sources}
\DepositEntry{0}{Quellen zu Gauß’ Briefen an Bode über Juno von 1804}{nde-bodejuno1804-sources}
\DepositEntry{0}{Quellen zum Bericht über Hardings Entdeckung vom Oktober 1804}{nde-harding1804-sources}
\DepositEntry{0}{Quellen zu Gauß’ Bericht über den neuen Planeten vom Oktober 1804}{nde-nachrichten1804-sources}
\DepositEntry{0}{Quellen zum Juno-Bericht vom November 1804}{nde-juno180411-sources}
\DepositEntry{0}{Quellen zur Mitteilung über die Sternbedeckung}{nde-occultation1804-sources}
\DepositEntry{0}{Quellen zum Juno-Bericht vom Dezember 1804}{nde-juno180412-sources}
\DepositEntry{0}{Quellen zum Juno-Bericht vom Februar 1805}{nde-juno180502-sources}
\DepositEntry{0}{Quellen zum Ceres-Bericht vom März 1805}{nde-ceres180503-sources}
\DepositEntry{0}{Quellen zum Pallas-Bericht vom April 1805}{nde-pallas180504-sources}
\DepositEntry{0}{Quellen zum Juno-Bericht vom Mai 1805}{nde-juno180505-sources}
\DepositEntry{0}{Quellen zum ersten Kometen von 1805}{nde-comet1805-1-sources}
\DepositEntry{0}{Quellen zum zweiten Kometen von 1805}{nde-comet1805-2-sources}
\DepositEntry{0}{Quellen zum Brief von Gauß an Bode vom 14. März 1806}{nde-bode18060314-sources}
\DepositEntry{0}{Quellen zum Bericht über Pallas und Juno vom März 1806}{nde-pallasjuno180603-sources}
\DepositEntry{0}{Quellen zum Brief über den zweiten Kometen von 1805}{nde-cometletter18060520-sources}
\DepositEntry{0}{Quellen zum Brief über den zweiten Kometen von 1805}{nde-cometletter18060708-sources}
\DepositEntry{0}{Quellen zum Brief über Pallas und Juno}{nde-pallasjuno18060708-sources}
\DepositEntry{0}{Quellen zum Brief an Bode}{nde-bode18060730-sources}
\DepositEntry{0}{Quellen zum Brief vom 25. August 1806}{nde-zach18060825-sources}
\DepositEntry{0}{Quellen zum Brief vom 3. Januar 1807}{nde-zach18070103-sources}
\DepositEntry{0}{Quellen zum Brief vom 10. März 1807}{nde-zach18070310-sources}
\DepositEntry{0}{Quellen zur Vesta-Notiz}{nde-vesta1807-sources}
\DepositEntry{0}{Quellen zum Brief vom 8. Mai 1807}{nde-bode18070508-sources}
\DepositEntry{0}{Quellen zum Brief vom 23. August 1807}{nde-bode18070823-sources}
\DepositEntry{0}{Quellen zum Bericht über Vesta vom Juni 1807}{nde-vesta1807june-sources}
\DepositEntry{0}{Quellen zum Bericht über Vesta vom Juli 1807}{nde-vesta1807july-sources}
\DepositEntry{0}{Quellen zum Bericht über Vesta vom September 1807}{nde-vesta1807september-sources}
\DepositEntry{0}{Quellen zum Kometenbericht vom Dezember 1807}{nde-comet1807december-sources}
\DepositEntry{0}{Quellen zur Juno-Anzeige vom Januar 1808}{nde-juno1808elementsVII-sources}
\DepositEntry{0}{Quellen zu den beiden Briefen an Bode von 1808}{nde-bode1808letters-sources}
\DepositEntry{0}{Quelle zum Brief an von Lindenau vom 25. Januar 1808}{nde-lindenau1808-sources}
\DepositEntry{0}{Quelle zur Anzeige über den Kometen von 1807}{nde-comet1807-feb1808-sources}
\DepositEntry{0}{Quelle zu Ceres, Elemente XII}{nde-ceres1808xii-sources}
\DepositEntry{0}{Quelle zur Anzeige über den Kometen von 1807 vom 2. April 1808}{nde-comet1807-apr1808-sources}
\DepositEntry{0}{Quelle zum Brief an von Lindenau vom 27. Juni 1808}{nde-lindenau1808june-sources}
\DepositEntry{0}{Quelle zum Bericht über Vesta, Juno, Pallas und Ceres}{nde-planets1808july-sources}
\DepositEntry{0}{Quelle zum Brief an von Lindenau vom 6. August 1808}{nde-lindenau1808aug06-sources}
\DepositEntry{0}{Quelle zu Juno Elemente VIII}{nde-juno1808viii-sources}
\DepositEntry{0}{Quelle zum Brief an von Lindenau vom 30. August 1808}{nde-lindenau1808aug30-sources}
\DepositEntry{0}{Quelle zu Vesta, Ceres, Komet (10. November 1808)}{nde-vestacerescomet1808nov-sources}
\DepositEntry{0}{Quelle zu Vesta (8. April 1809)}{nde-vesta1809apr-sources}
\DepositEntry{0}{Quelle zum Brief an von Lindenau vom 20. Mai 1809}{nde-lindenau1809may-sources}
\DepositEntry{0}{Quellen zu den XIII. Elementen der Ceres (3. Juni 1809)}{nde-ceres1809xiii-sources}
\DepositEntry{0}{Quelle zum Brief an von Lindenau vom 14. August 1809}{nde-lindenau1809aug14-sources}
\DepositEntry{0}{Quelle zu Pallas, Ceres, Vesta (26. August 1809)}{nde-planets1809aug-sources}
\DepositEntry{0}{Quellen zum Brief vom 23. Februar 1810}{nde-lindenau1810feb23-sources}
\DepositEntry{0}{Quellen zu Pallas (24. Februar 1810)}{nde-pallas1810feb24-sources}
\DepositEntry{0}{Quellen zum Brief vom 17. August 1810}{nde-gaussexcerpt1810aug-sources}
\DepositEntry{0}{Quellen zum Brief an Bode}{nde-bode1810sep-sources}
\DepositEntry{0}{Quellen zu den Neuen Pallas-Elementen}{nde-pallaselements1810oct-sources}
\DepositEntry{0}{Quellen zu Pallas (Dezember 1810)}{nde-pallas1810dec-sources}
\DepositEntry{0}{Quellen zu Pallas (14. Januar 1811)}{nde-pallas1811jan-sources}
\DepositEntry{0}{Quellen zum Brief vom 14. Januar 1811}{nde-lindenau1811jan-sources}
\DepositEntry{0}{Quellen zu Juno (10. Juni 1811)}{nde-juno1811jun-sources}
\DepositEntry{0}{Quellen zum Brief vom 3. August 1811}{nde-lindenau1811aug-sources}
\DepositEntry{0}{Quellen zu Pallas. Komet. (17. August 1811)}{nde-pallascomet1811aug-sources}
\DepositEntry{0}{Quellen zu Juno (August 1811)}{nde-juno1811aug-sources}
\DepositEntry{0}{Quellen zu Pallas (10. Februar und 29. August 1811)}{nde-pallas1811letters-sources}
\DepositEntry{0}{Quellen zu Komet (10. September 1811)}{nde-comet1811sep10-sources}
\DepositEntry{0}{Quellen zu Komet (Briefe vom 8. und 16. September 1811)}{nde-comet1811septletters-sources}
\DepositEntry{0}{Quellen zu Komet (21. September 1811)}{nde-comet1811sept21-sources}
\DepositEntry{0}{Quellen zu Komet (Oktober 1811)}{nde-comet1811oct-sources}
\DepositEntry{0}{Quellen zu Komet (November 1811)}{nde-comet1811nov-sources}
\DepositEntry{0}{Quellen zu Komet (19. Dezember 1811)}{nde-comet1811dec19-sources}
\DepositEntry{0}{Quellen zu Komet (Dezember 1811, Monatliche Correspondenz)}{nde-comet1811decmc-sources}
\DepositEntry{0}{Quellen zu Komet (Januar 1812, Monatliche Correspondenz)}{nde-comet1812janmc-sources}
\DepositEntry{0}{Quellen zu Komet (25. Januar 1812)}{nde-comet1812jan25-sources}
\DepositEntry{0}{Quellen zu Komet (Brief vom 1. März 1812)}{nde-comet1812march1-sources}
\DepositEntry{0}{Quellen zu Beobachtung (7. März 1812)}{nde-observation1812march7-sources}
\DepositEntry{0}{Quellen zu Pallas (Brief vom 15. April 1812)}{nde-pallas1812apr15-sources}
\DepositEntry{0}{Quellen zu Pallas (25. April 1812)}{nde-pallas1812apr25-sources}
\DepositEntry{0}{Quellen zu Gauss an Bode (5. Mai 1812)}{nde-bode1812may5-sources}
\DepositEntry{0}{Quellen zu Pallas (Brief vom 4. August 1812)}{nde-pallas1812aug4-sources}
\DepositEntry{0}{Quellen zu Pallas (Bericht vom 8. August 1812)}{nde-pallas1812aug8-sources}
\DepositEntry{0}{Quellen zu Gauss an Bode (22. August 1812)}{nde-bode1812aug22-sources}
\DepositEntry{0}{Quellen zu Juno (9. September 1812)}{nde-juno1812sept9-sources}
\DepositEntry{0}{Quellen zu Vesta (24. Dezember 1812)}{nde-vesta1812dec24-sources}
\DepositEntry{0}{Quellen zu Komet (April 1813)}{nde-comet1813apr-sources}
\DepositEntry{0}{Quellen zu Instrumente (10. Mai 1813)}{nde-instruments1813may-sources}
\DepositEntry{0}{Quellen zu Komet (5. und 12. Juli 1813)}{nde-comet1813jul-sources}
\DepositEntry{0}{Quellen zu Pallas (31. August 1813)}{nde-pallas1813aug-sources}
\DepositEntry{0}{Quellen zu Pallas (4. November 1813)}{nde-pallas1813nov-sources}
\DepositEntry{0}{Quellen zu Juno (8., 9. und 16. Dezember 1813)}{nde-juno1813dec-sources}
\DepositEntry{0}{Quellen zu Juno (23. Dezember 1813)}{nde-juno1813dec23-sources}
\DepositEntry{0}{Quellen zu Komet (31. Januar 1814)}{nde-comet1814jan-sources}
\DepositEntry{0}{Quellen zu Juno (31. Januar 1814)}{nde-juno1814jan-sources}
\DepositEntry{0}{Quellen zu Pallas (29. Mai 1814)}{nde-pallas1814may-sources}
\DepositEntry{0}{Quellen zu Vesta (13. August 1814)}{nde-vesta1814aug-sources}
\DepositEntry{0}{Quellen zu Pallas (12. Dezember 1814)}{nde-pallas1814dec-sources}
\DepositEntry{0}{Quellen zu Komet (20. März 1815)}{nde-comet1815mar-sources}
\DepositEntry{0}{Quellen zu Komet (8. April 1815)}{nde-comet1815apr-sources}
\DepositEntry{0}{Quellen zu Pallas (Briefe vom 1. Februar und 24. April 1815)}{nde-pallascorr1815-sources}
\DepositEntry{0}{Quellen zu Komet (3. Juli 1815)}{nde-comet1815jul-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (9. August 1815)}{nde-bode1815aug-sources}
\DepositEntry{0}{Quellen zum Kometen (18. September 1815)}{nde-comet1815sep-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (10. August 1816)}{nde-bode1816aug-sources}
\DepositEntry{0}{Quellen zu Polarstern und Sonne (18. Juli 1817)}{nde-polaris1817jul-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (17. März und 15. August 1817)}{nde-bodemaraug1817-sources}
\DepositEntry{0}{Quellen zu den Sternbedeckungen (8. März 1818)}{nde-occult1818mar-sources}
\DepositEntry{0}{Quellen zum Kometenbericht (März und April 1818)}{nde-comet1818zaa-sources}
\DepositEntry{0}{Quellen zum Kometenbericht (13. April 1818)}{nde-comet1818gga-sources}
\DepositEntry{0}{Quellen zu Borda’s Kreis}{nde-bordacircle1818-sources}
\DepositEntry{0}{Quellen zu Instrumente (8. August 1818)}{nde-instruments1818aug-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (7. September 1818)}{nde-bodesep1818-sources}
\DepositEntry{0}{Quellen zu Komet (18. Februar 1819)}{nde-cometfeb1819-sources}
\DepositEntry{0}{Quellen zu Komet (24. Mai 1819)}{nde-cometmay1819-sources}
\DepositEntry{0}{Quellen zu Instrumente (18. Oktober 1819)}{nde-instrumentsoct1819-sources}
\DepositEntry{0}{Quellen zu Instrumente (Jahrbuch für 1822)}{nde-instruments1822-sources}
\DepositEntry{0}{Quellen zu Gauss an Bode (21. März 1820)}{nde-bodemarch1820-sources}
\DepositEntry{0}{Quellen zu Meridiankreis (5. Juni 1820)}{nde-meridianjune1820-sources}
\DepositEntry{0}{Quellen zu Gauss an Bode (3. September 1820)}{nde-bodeseptember1820-sources}
\DepositEntry{0}{Quellen zu Instrumente (20. November 1820)}{nde-instrumentsnov1820-sources}
\DepositEntry{0}{Quellen zu Komet (10. Februar 1821)}{nde-cometfeb1821-sources}
\DepositEntry{0}{Quellen zu Heller Fleck im Mond}{nde-moonmarch1821-sources}
\DepositEntry{0}{Quellen zu Komet (17. Mai 1821)}{nde-cometmay1821-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (26. Dezember 1821)}{nde-bodedecember1821-sources}
\DepositEntry{0}{Quellen zu Mondbeobachtungen (Februar 1822)}{nde-moonfebruary1822-sources}
\DepositEntry{0}{Quellen zu Mondbeobachtungen (April 1822)}{nde-moonapril1822-sources}
\DepositEntry{0}{Quellen zu Komet (15. Februar 1823)}{nde-cometfeb1823-sources}
\DepositEntry{0}{Quellen zu Mondsterne (Februar 1823)}{nde-nicolai1823-sources}
\DepositEntry{0}{Quellen zu Fadenintervalle (November 1823)}{nde-wire1823-sources}
\DepositEntry{0}{Quellen zur Bedeckung der Plejaden (29. August 1820)}{nde-pleiades1824-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (21. April 1824)}{nde-bode1824april-sources}
\DepositEntry{0}{Quellen zum Kometenbericht vom Juni 1824}{nde-cometjun1824-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (5. August 1825)}{nde-bodeaug1825-sources}
\DepositEntry{0}{Quellen zum Kometenbericht vom 10. April 1826}{nde-biela1826-sources}
\DepositEntry{0}{Quellen zu Hardys Pendeluhr (26. Juni 1826)}{nde-hardy1826-sources}
\DepositEntry{0}{Quellen zu Gauß an Bode (10. Juli 1826)}{nde-bodejul1826-sources}
\DepositEntry{0}{Quellen zum Beitrag „Chronometrische Längenbestimmungen“}{nde-chronometric1826-sources}
\DepositEntry{0}{Quellen zu Kometenbericht (September 1827)}{nde-comet1827-sources}
\DepositEntry{0}{Quellen zu Pallasbeobachtungen (Oktober 1827)}{nde-pallas1827-sources}
\DepositEntry{0}{Quellen zu Größte Sonnenhöhe (1827)}{nde-sunheight1827-sources}
\DepositEntry{0}{Quellen zu Beobachtungen der Ceres in Göttingen (1829)}{nde-ceres1829-sources}
\DepositEntry{0}{Quellen zu Gauss an Schumacher (20. Juli 1830)}{nde-cerespallas1830-sources}
\DepositEntry{0}{Quellen zu Gauss an Schumacher (12. Mai 1832)}{nde-mercury1832-sources}
\DepositEntry{0}{Quellen zu Opposition der Pallas (1834)}{nde-pallas1834-sources}
\DepositEntry{0}{Quellen zu Sternbedeckung an der Göttinger Sternwarte (1838)}{nde-occultation1838-sources}
\DepositEntry{0}{Quellen zu Beobachtung der Sonnenfinsternis in Göttingen (15. März 1838)}{nde-eclipse1838-sources}
\DepositEntry{0}{Quellen zu Bedeckung von 42 Omega Strich Geminorum (1841)}{nde-occultation1841-sources}
\DepositEntry{0}{Quellen zu Mitteilung über Goldschmidts Kometenbeobachtungen}{nde-goldschmidtobs1842-sources}
\DepositEntry{0}{Quellen zu Mitteilung über Goldschmidts elliptische Elemente (1844)}{nde-goldschmidtelements1844-sources}
\DepositEntry{0}{Quellen zu Gauss an Schumacher (17. Januar 1844)}{nde-cometletterjan1844-sources}
\DepositEntry{0}{Quellen zu Schumachers Kometenbericht (17. Februar 1844)}{nde-cometreportfeb1844-sources}
\DepositEntry{0}{Quellen zu Beobachtung der Mondfinsternis vom 31. Mai 1844 in Göttingen}{nde-lunareclipse1844-sources}
\DepositEntry{0}{Quellen zu Beobachtungen und Elemente des Kometen (1. August 1844)}{nde-cometaug1844observations-sources}
\DepositEntry{0}{Quellen zu Mitteilung über Goldschmidts Kometenelemente (17. August 1844)}{nde-cometaug1844notice-sources}
\DepositEntry{0}{Quellen zu Gauß’ Kometenbeobachtungen vom 8. und 10. August 1844}{nde-cometaug1844gauss-sources}
\DepositEntry{0}{Quellen zu Gauß an Schumacher (18. August 1844)}{nde-cometaug18-sources}
\DepositEntry{0}{Quellen zu Auszüge aus Gauß’ Kometenbriefen vom September 1844}{nde-cometsep1844-sources}
\DepositEntry{0}{Quellen für Gauß’ Briefe über De Vicos Kometen (Oktober und November 1844)}{nde-cometdevico-sources}
\DepositEntry{0}{Quellen zu Schumachers Bericht über d’Arrests Kometen (Januar 1845)}{nde-cometdarrest-sources}
\DepositEntry{0}{Quellen für Meridianbeobachtung von Collas Kometen}{nde-cometcolla-sources}
\DepositEntry{0}{Quellen für Erste Beobachtungen von Le Verriers Planeten}{nde-leverrierfirst-sources}
\DepositEntry{0}{Quellen für Gauß an Schumacher über Le Verriers Planeten (22. Oktober 1846)}{nde-leverrierletter-sources}
\DepositEntry{0}{Quellen zu Gauß an Schumacher über den Nadirpunkt (31. Oktober 1846)}{nde-nadir-sources}
\DepositEntry{0}{Quellen zu Gauß’ Meridianbeobachtungen des Neptun (August 1847)}{nde-neptune1847-sources}
\DepositEntry{0}{Quellen zu Gauß’ Beobachtungen der Iris (September 1847)}{nde-iris1847-sources}
\DepositEntry{0}{Quellen zu Gauß’ Meridianbeobachtungen der Iris und des Neptun}{nde-irisneptune611-sources}
\DepositEntry{0}{Quellen zu Gauß’ Meridianbeobachtungen der Iris (September 1847)}{nde-iris613-sources}
\DepositEntry{0}{Quellen zu den Irisbeobachtungen im Oktober 1847}{nde-irisoctober-sources}
\DepositEntry{0}{Quellen zu den Florabeobachtungen im Dezember 1847}{nde-flora622-sources}
\DepositEntry{0}{Quellen zur Florabeobachtung vom 3. Januar 1848}{nde-flora623-sources}
\DepositEntry{0}{Quellen zur Florabeobachtung vom 5. Januar 1848}{nde-flora625-sources}
\DepositEntry{0}{Quellen zum Brief über Grahams Planeten vom 22. Mai 1848}{nde-graham639-sources}
\DepositEntry{0}{Quellen zum Brief über Grahams Planeten vom 4. Juni 1848}{nde-graham641-sources}
\DepositEntry{0}{Quellen zum Brief über Hinds Stern vom 19. August 1848}{nde-hind650-sources}
\DepositEntry{0}{Quellen zu den Beobachtungen der Parthenope}{nde-parthenope719-sources}
\DepositEntry{0}{Quellen zu den Beobachtungen der Victoria vom 31. Oktober 1850}{nde-victoria740-sources}
\DepositEntry{0}{Quellen zur Sonnenfinsternis vom 28. Juli 1851}{nde-eclipse771-sources}
\DepositEntry{0}{Quellen zu den Elementen der Psyche}{nde-psyche818-sources}
\DepositEntry{0}{Quelle zu Scherings Notiz über die späteren Briefe}{nde-schering485-sources}
\DepositEntry{0}{Quellen zur Rohde-Rezension von 1805}{nde-rohde1805-sources}
\DepositEntry{0}{Quellen zum Auszug über die barometrische Höhenmessung von 1806}{nde-lindenau1806laplace-sources}
\DepositEntry{0}{Quelle zu von Lindenaus Brief vom 17. Februar 1806}{nde-lindenau1806letter-sources}
\DepositEntry{0}{Quelle zu von Zachs Brief vom 6. April 1807}{nde-zach1807letter-sources}
\DepositEntry{0}{Quellen zur Besprechung von Zachs Tafeln}{nde-zach1808tables-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connoissance des tems}{nde-connoissance1808-sources}
\DepositEntry{0}{Quellen zur Besprechung von Cagnolis Sternverzeichnis}{nde-cagnoli1808-sources}
\DepositEntry{0}{Quellen zur Besprechung von Pasquichs Sternwartenvorschlägen}{nde-pasquich1808-sources}
\DepositEntry{0}{Quellen zum Bericht über die Sternwarte Seeberg}{nde-seeberg1808-sources}
\DepositEntry{0}{Quellen zu Gauß’ Besprechung von Laplace}{nde-laplace1808-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Jahrbuch für 1810}{nde-bode1810review-sources}
\DepositEntry{0}{Quellen zur Anzeige über Picot und Sigorgne}{nde-picot1808-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bouvard}{nde-bouvard1808-sources}
\DepositEntry{0}{Quellen zur Besprechung von Humboldt und Oltmans}{nde-humboldt1808-sources}
\DepositEntry{0}{Quellen zur Besprechung von Hardings Himmelsatlas}{nde-harding1809-sources}
\DepositEntry{0}{Quellen zur Rezension der Reise von Humboldt und Bonpland}{nde-voyage1809-sources}
\DepositEntry{0}{Quellen zur Rezension der Connoissance des tems für 1810}{nde-connoissance1810-sources}
\DepositEntry{0}{Quellen zum Bericht über Lindenaus Untersuchungen zum Sonnendurchmesser}{nde-lindenausolar1809-sources}
\DepositEntry{0}{Quellen zur Besprechung von Rossels zweitem Band}{nde-rossel1809-sources}
\DepositEntry{0}{Quellen zur Besprechung von Regners Aufsatz zur Sonnenparallaxe}{nde-regner1810-sources}
\DepositEntry{0}{Quellen zu Lindenaus Bericht über den Sonnendurchmesser von 1810}{nde-lindenausolar1810-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connaissance des tems für 1811}{nde-connaissance1811-sources}
\DepositEntry{0}{Quellen zur Besprechung von Knitlmayers Schrift über Planetenabstände}{nde-knitlmayer1810-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bessels Schrift über den Kometen von 1807}{nde-bessel1811-sources}
\DepositEntry{0}{Quellen zur Besprechung von Schulzes Schrift über das Weltsystem}{nde-schulze1811-sources}
\DepositEntry{0}{Quellen zur Besprechung von Seyffers Schrift über die Länge von München}{nde-seyffer1811-sources}
\DepositEntry{0}{Quellen zur Besprechung von Nouets astronomischen Beobachtungen in Ägypten}{nde-nouet1811-sources}
\DepositEntry{0}{Quellen zur Besprechung von Pasquichs Epitome}{nde-pasquich1811-sources}
\DepositEntry{0}{Quellen zur Besprechung von Klübers Mannheimer Sternwarte}{nde-klueber1811-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connoissance des tems für 1812}{nde-connoissance1812-sources}
\DepositEntry{0}{Quellen zur Besprechung von d’Aguila}{nde-aguila1812-sources}
\DepositEntry{0}{Quellen zur Besprechung von Hardings Himmelsatlas}{nde-harding1812-sources}
\DepositEntry{0}{Quellen zur Gerling-Besprechung}{nde-gerling1812-sources}
\DepositEntry{0}{Quellen zur Carlini-Besprechung}{nde-carlini1812-sources}
\DepositEntry{0}{Quellen zur Besprechung von Zachs Tafeln}{nde-zach1812-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Jahrbüchern}{nde-bode1813-sources}
\DepositEntry{0}{Quellen zur Besprechung von Burckhardts Mondtafeln}{nde-burckhardt1813-sources}
\DepositEntry{0}{Quelle und Übertragung}{nde-connaissance1813-sources}
\DepositEntry{0}{Quellen zur Besprechung der Mailänder Ephemeriden}{nde-effemeridi1813-sources}
\DepositEntry{0}{Quellen zum Bericht über Lindenaus Merkurtafeln}{nde-lindenaumercury1813-sources}
\DepositEntry{0}{Quellen zum Bericht über Bessels Arbeit zur Präzession}{nde-besselprecession1814-sources}
\DepositEntry{0}{Quellen zur Besprechung der Philosophical Transactions}{nde-philosophical1813-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Jahrbuch für 1816}{nde-bode1816-sources}
\DepositEntry{0}{Quellen zur Besprechung der Mailänder Ephemeriden für 1814}{nde-carlini1814-sources}
\DepositEntry{0}{Quellen und Versübersetzungen zur Mollweide-Besprechung}{nde-mollweide1814-vi-sources}
\DepositEntry{0}{Quellen zur Besprechung von Zachs Arbeit über die Anziehung der Berge}{nde-zachmontagnes-sources}
\DepositEntry{0}{Quellen zur Besprechung der Mailänder Ephemeriden für 1815}{nde-carlini1815-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes astronomischem Jahrbuch für 1817}{nde-bode1817-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connaissance des tems für 1816}{nde-connaissance1816-sources}
\DepositEntry{0}{Quellen zur Besprechung von Soldner und Stefenelli}{nde-soldner1815-sources}
\DepositEntry{0}{Quellen zur Besprechung von Piazzis Sternverzeichnis}{nde-piazzi1815-sources}
\DepositEntry{0}{Quellen zur Besprechung von Müllers Anleitung zu Sonnenfinsternissen}{nde-mueller1816-sources}
\DepositEntry{0}{Quellen zur Besprechung der Mailänder Ephemeriden für 1816}{nde-carlini1816-sources}
\DepositEntry{0}{Quellen zur Besprechung von Hardings Himmelskarten}{nde-harding1817-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connaissance des tems für 1818}{nde-connaissance1818-sources}
\DepositEntry{0}{Quellen zur Besprechung von Schumachers Bestimmung der Mannheimer Polhöhe}{nde-schumacher1817-sources}
\DepositEntry{0}{Quellen zur Besprechung der römischen Parallaxentafeln}{nde-tavole1817-sources}
\DepositEntry{0}{Quellen zur Besprechung der Mailänder Ephemeriden für 1817}{nde-carlini1817-sources}
\DepositEntry{0}{Quellen zur Besprechung von Delambres Tafeln}{nde-delambre1818-sources}
\DepositEntry{0}{Quellen zur Besprechung der Nova Acta Upsaliensis}{nde-upsala1818-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1820}{nde-bode1820-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connaissance des tems für 1820}{nde-connaissance1820-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1821}{nde-bode1821-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connaissance des tems für 1821}{nde-connaissance1821-sources}
\DepositEntry{0}{Quellen zur Besprechung von Piazzis Lezioni elementari di astronomia}{nde-piazzi1820-sources}
\DepositEntry{0}{Quellen zur Besprechung von Hallaschkas Elementa eclipsium}{nde-hallaschka1820-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1822}{nde-bode1822-sources}
\DepositEntry{0}{Quellen zur Anzeige über Gerlings Finsternisrechnungen}{nde-gerling1820-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1823}{nde-bode1823-sources}
\DepositEntry{0}{Quellen zur Besprechung von Brambillas Mailänder Ephemeriden für 1823}{nde-brambilla1823-sources}
\DepositEntry{0}{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1826}{nde-bode1826-sources}
\DepositEntry{0}{Quellen zu Gauß’ Ehrenrettung Pasquichs}{nde-ehrenrettung-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connaissance des tems für 1826}{nde-connaissance1826-sources}
\DepositEntry{0}{Quellen zur Besprechung von Damoiseaus Mondtafeln}{nde-damoiseau1824-sources}
\DepositEntry{0}{Quellen zur Besprechung der Pariser Sternwartenbeobachtungen}{nde-parisobservations1825-sources}
\DepositEntry{0}{Quellen zur Besprechung von Herschels und Souths Doppelsternbeobachtungen}{nde-herschelsouth1826-sources}
\DepositEntry{0}{Quellen zur Besprechung von Tobias Mayers Beobachtungen}{nde-mayer1826-sources}
\DepositEntry{0}{Quellen zur Besprechung der Connaissance des tems für 1829}{nde-connaissance1829-sources}
\DepositEntry{0}{Quellen zur Besprechung von Gerrit Molls Merkurdurchgang}{nde-moll1833-sources}
\DepositEntry{0}{Quellen zum Bericht über Steinheils Prismenphotometer}{nde-steinheil1835-sources}
\DepositEntry{0}{Quellen zur Besprechung von Beer und Mädler}{nde-beermaedler1841-sources}
\DepositEntry{0}{Quellen zur Besprechung von Beimas Saturnring}{nde-beima1842-sources}
\DepositEntry{0}{Quelle zu Ernst Scherings Bemerkungen}{nde-schering1874-sources}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~VI of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~VI}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1874; edited by Ernst Schering) holds Gauss's astronomical writings: his papers, excerpts from his correspondence, observations, tables and reviews, as the 1874 edition selected them, with the editor's remarks, the contents and the printer's imprint. This deposit gives the volume three times, followed by the editorial notes, in this order:
\begin{itemize}
\item Part I, the original text, Latin and German, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation;
\item Part IV, the editorial notes on the sources that the two translations attach to individual pieces.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1874 volume at the G\"ottinger Digitalisierungszentrum, PPN236007467 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236007467}); a few readings were checked against the University of California Libraries copy digitized by the Internet Archive (\url{https://archive.org/details/werkecarlf06gausrich}).

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription and its editable figures: OpenAI Codex, GPT-6 Astra (6.0) at reasoning effort max (October--November 2026);
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026);
\item the second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode (12--14 December 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 7~December 2026. The three editions were typeset as separate books; here they are set with pdfLaTeX in Latin Modern, on one page size, with the editions' words unchanged. Ten of the thirteen astronomical signs are set in the wasy fonts and the beta of the approximate latitude in the Greek font, as text. The beta symbol of the observed latitude and the signs of Ceres, Pallas and Juno, which no font of Hexagon's TeX has, come from small PDFs that carry each as text (in an extract of the free font STIX Two Text and in DejaVu Sans: GaussLatitude-OFL.txt and DejaVu-LICENSE.txt among the sources) and copy as those characters; the editions on GitHub set them as text. It was assembled from the corrected sources by Claude Fable~5.2 (Anthropic) at effort max, 15~December 2026.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The Codex sessions worked in bounded, non-overlapping assignments. Their returns were spot-checked against the scan, each observed error was recorded, and the working instructions were revised and tested again on fresh pages. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical errata stay separate from the passages they correct.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Terminology and usage follow named human references (listed below). Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals in Part I; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The editions were spot-checked against the scan in November 2026. In December 2026 the 188 places of this volume that the first pass had marked as doubtful were checked against the scans a second time, each change with an independent second reading, and damaged print was settled from a second copy where one exists (GPT-6 Astra (OpenAI), ChatGPT Pro mode, 12--14 December 2026). Not every page was read a second time. Corrections are welcome.

\section*{Human work used}
The translations credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and Schering's editorial matter are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}

%% file: gauss_werke_06_original.tex
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small DE ELEMENTIS ELLIPTICIS PALLADIS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{palladis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\ensuremath{\mathord{\text{\GaussWasy{19}}}}}
\GaussNewcommand{\MeanMotionGlyph}{\mathord{7}}
\providecommand{\LatitudeSymbols}{}
\GaussNewcommand{\ApproxBeta}{\beta}
\GaussNewcommand{\ObservedBeta}{\varbeta}
\GaussNewcommand{\DescendingNode}{\mathord{\text{\GaussWasy{20}}}}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\GaussNewcommand{\Opposition}{\mathord{\text{\GaussWasy{87}}}}
\GaussNewcommand{\MoonLeft}{\mathord{\text{\GaussWasy{37}}}}
\GaussNewcommand{\Mercury}{\mathord{\text{\GaussWasy{39}}}}
\GaussNewcommand{\Earth}{\mathord{\text{\GaussWasy{38}}}}
\GaussNewcommand{\Jupiter}{\mathord{\text{\GaussWasy{88}}}}
\GaussNewcommand{\Taurus}{\mathord{\text{\GaussWasy{93}}}}
\GaussNewcommand{\Virgo}{\mathord{\text{\GaussWasy{96}}}}
\GaussNewcommand{\Aquarius}{\mathord{\text{\GaussWasy{101}}}}
\GaussNewcommand{\Ceres}{\mathord{\text{\GaussGlyph{26B3}{GaussCeres.pdf}}}}
\GaussNewcommand{\Pallas}{\mathord{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}}
\GaussNewcommand{\Juno}{\mathord{\text{\GaussGlyph{26B5}{GaussJuno.pdf}}}}
\GaussNewcommand{\CeresReversed}{\mathord{\text{\reflectbox{\GaussGlyph{26B3}{GaussCeres.pdf}}}}}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\VestaAltarBody}{\hbox{\vrule width0pt height6.2916667bp depth0pt\pdfliteral{q 0 g 0.0000000 4.2916667 m 0.0000000 4.1666667 l 0.1666667 4.1250000 l 0.1666667 3.2500000 l 0.3750000 3.2083333 l 0.3750000 2.9166667 l 0.6666667 2.9166667 l 0.6666667 3.2083333 l 0.8750000 3.2500000 l 0.8750000 3.3750000 l 1.0416667 3.4166667 l 1.0833333 3.6250000 l 1.4166667 3.6250000 l 1.4583333 3.7916667 l 1.7500000 3.7916667 l 1.7916667 3.9583333 l 1.9583333 3.9583333 l 2.0000000 3.7916667 l 2.1250000 3.7916667 l 2.1666667 3.9583333 l 2.2916667 3.9583333 l 2.3333333 3.7916667 l 2.5000000 3.7916667 l 2.5416667 3.9583333 l 2.8333333 3.9583333 l 2.8750000 3.9166667 l 2.8750000 3.6250000 l 3.0416667 3.6250000 l 3.0416667 3.7500000 l 3.2083333 3.7916667 l 3.2500000 3.9583333 l 3.5833333 3.9583333 l 3.6250000 3.7916667 l 3.7500000 3.7916667 l 3.7916667 3.9583333 l 4.1250000 3.9583333 l 4.1666667 3.7916667 l 4.2916667 3.7916667 l 4.3333333 3.9583333 l 4.4583333 3.9583333 l 4.5000000 3.7916667 l 5.0000000 3.7916667 l 5.0000000 3.9166667 l 5.1666667 3.9583333 l 5.2083333 3.7916667 l 5.5416667 3.7916667 l 5.5833333 3.7500000 l 5.5833333 2.0000000 l 5.7500000 1.9583333 l 5.7500000 0.9166667 l 5.7083333 0.8750000 l 4.8750000 0.8750000 l 4.8333333 0.7083333 l 4.3333333 0.7083333 l 4.2916667 0.8750000 l 3.9583333 0.8750000 l 3.9583333 0.7500000 l 3.7916667 0.7083333 l 3.7500000 0.8750000 l 2.5416667 0.8750000 l 2.5000000 1.0416667 l 1.6250000 1.0416667 l 1.5833333 1.2500000 l 1.4583333 1.2500000 l 1.4166667 1.4166667 l 0.7083333 1.4166667 l 0.6666667 1.4583333 l 0.6666667 1.9583333 l 0.3750000 1.9583333 l 0.3750000 1.6250000 l 0.5416667 1.5833333 l 0.5416667 0.9166667 l 0.3750000 0.8750000 l 0.3750000 0.3750000 l 0.5000000 0.3750000 l 0.5416667 0.2083333 l 1.7500000 0.2083333 l 1.7916667 0.0000000 l 1.9583333 0.0000000 l 2.0000000 0.2083333 l 2.8333333 0.2083333 l 2.8750000 0.0000000 l 3.3750000 0.0000000 l 3.4166667 0.2083333 l 4.8333333 0.2083333 l 4.8750000 0.0000000 l 5.1666667 0.0000000 l 5.2083333 0.2083333 l 6.0833333 0.2083333 l 6.0833333 0.3333333 l 6.2500000 0.3750000 l 6.2916667 0.5416667 l 6.4583333 0.5416667 l 6.4583333 0.7083333 l 6.2500000 0.7500000 l 6.2916667 0.9166667 l 6.4583333 0.9166667 l 6.4583333 1.0416667 l 6.2500000 1.0833333 l 6.2500000 1.5833333 l 6.4583333 1.6250000 l 6.4583333 1.9583333 l 6.2500000 2.0000000 l 6.2916667 2.1666667 l 6.4583333 2.1666667 l 6.4583333 2.3333333 l 6.2500000 2.3750000 l 6.2500000 2.6666667 l 6.4583333 2.7083333 l 6.4583333 2.8750000 l 6.2500000 2.9166667 l 6.2500000 3.2083333 l 6.4583333 3.2500000 l 6.4583333 4.1250000 l 6.2916667 4.1250000 l 6.2500000 4.2916667 l 5.0416667 4.2916667 l 5.0000000 4.4583333 l 4.8750000 4.4583333 l 4.8333333 4.2916667 l 4.1666667 4.2916667 l 4.1250000 4.4583333 l 4.2916667 4.5000000 l 4.3333333 4.7083333 l 4.4583333 4.7083333 l 4.4583333 5.3750000 l 4.2916667 5.4166667 l 4.2916667 5.7500000 l 4.1666667 5.7500000 l 4.1250000 5.9166667 l 3.2500000 5.9166667 l 3.2083333 5.9583333 l 3.2083333 6.2916667 l 2.7083333 6.2916667 l 2.7083333 5.9583333 l 2.6666667 5.9166667 l 2.3333333 5.9166667 l 2.2916667 6.0833333 l 1.7916667 6.0833333 l 1.7916667 5.7916667 l 1.9583333 5.7916667 l 2.0000000 5.5833333 l 2.1666667 5.5416667 l 2.1666667 5.0416667 l 2.0000000 5.0000000 l 2.0000000 4.7083333 l 2.1666667 4.6666667 l 2.1666667 4.5000000 l 2.1250000 4.4583333 l 1.6250000 4.4583333 l 1.5833333 4.2916667 l 0.3750000 4.2916667 l 0.3333333 4.1250000 l 0.1666667 4.1250000 l 0.1250000 4.2916667 l h f* Q}\kern6.4583333bp}}
\GaussNewcommand{\VestaAltarRA}{\hbox{\vrule width0pt height6.4166667bp depth0pt\pdfliteral{q 0 g 0.0000000 4.4583333 m 0.0000000 2.8750000 l 0.1666667 2.8333333 l 0.1666667 2.5000000 l 0.0000000 2.4583333 l 0.0000000 1.7916667 l 0.1666667 1.7500000 l 0.1666667 1.4166667 l 0.0000000 1.3750000 l 0.0000000 0.5416667 l 0.1666667 0.5000000 l 0.1666667 0.3333333 l 0.2916667 0.3333333 l 0.3333333 0.1666667 l 3.2083333 0.1666667 l 3.2500000 0.0000000 l 3.5416667 0.0000000 l 3.5833333 0.1666667 l 4.2500000 0.1666667 l 4.2916667 0.3333333 l 4.7916667 0.3333333 l 4.8333333 0.1666667 l 5.5416667 0.1666667 l 5.5833333 0.3333333 l 5.8750000 0.3333333 l 5.8750000 0.5000000 l 6.0833333 0.5416667 l 6.0833333 2.8333333 l 5.8750000 2.8750000 l 5.8750000 3.1666667 l 6.0833333 3.2083333 l 6.0833333 4.0833333 l 5.9166667 4.0833333 l 5.8750000 4.2500000 l 5.7083333 4.2916667 l 5.7083333 4.4583333 l 5.0416667 4.4583333 l 5.0000000 4.6250000 l 4.6666667 4.6250000 l 4.6250000 4.4583333 l 4.2916667 4.4583333 l 4.2500000 4.6250000 l 4.0833333 4.6666667 l 4.0833333 5.7083333 l 3.9583333 5.7083333 l 3.9166667 5.8750000 l 3.7500000 5.8750000 l 3.7083333 6.0833333 l 3.0416667 6.0833333 l 3.0000000 6.2500000 l 2.8333333 6.2916667 l 2.8333333 6.4166667 l 2.5000000 6.4166667 l 2.4583333 6.2500000 l 1.9583333 6.2500000 l 1.9583333 6.1250000 l 1.7916667 6.0833333 l 1.7916667 4.8333333 l 1.6250000 4.7916667 l 1.5833333 4.6250000 l 0.1666667 4.6250000 l 0.1666667 4.5000000 l h 0.5000000 3.7083333 m 0.6666667 3.7500000 l 0.7083333 3.9583333 l 2.1250000 3.9583333 l 2.1666667 4.1250000 l 2.4583333 4.1250000 l 2.5000000 3.9583333 l 5.0000000 3.9583333 l 5.0416667 3.7500000 l 5.2083333 3.7083333 l 5.2083333 2.5000000 l 5.0416667 2.4583333 l 5.0416667 2.1666667 l 5.2083333 2.1250000 l 5.2083333 1.2500000 l 5.0416667 1.2083333 l 5.0000000 1.0416667 l 1.4166667 1.0416667 l 1.3750000 1.2083333 l 0.7083333 1.2083333 l 0.6666667 1.3750000 l 0.5000000 1.4166667 l 0.5000000 2.2916667 l 0.6666667 2.3333333 l 0.6666667 3.3750000 l 0.5000000 3.4166667 l h f* Q}\kern6.0833333bp}}
\GaussNewcommand{\VestaAltarDecl}{\hbox{\vrule width0pt height6.4583333bp depth0pt\pdfliteral{q 0 g 1.9583333 6.2916667 m 1.9583333 6.1250000 l 1.7916667 6.0833333 l 1.7500000 5.9166667 l 1.6250000 5.9166667 l 1.6250000 4.8750000 l 1.5833333 4.8333333 l 0.3333333 4.8333333 l 0.3333333 4.7083333 l 0.1666667 4.6666667 l 0.1666667 4.3333333 l 0.0000000 4.2916667 l 0.0000000 3.7916667 l 0.1666667 3.7500000 l 0.1666667 3.2500000 l 0.0000000 3.2083333 l 0.0000000 0.7500000 l 0.1666667 0.7083333 l 0.1666667 0.5416667 l 0.2916667 0.5416667 l 0.3333333 0.3750000 l 0.8333333 0.3750000 l 0.8750000 0.5416667 l 1.3750000 0.5416667 l 1.4166667 0.5000000 l 1.4166667 0.2083333 l 3.2083333 0.2083333 l 3.2500000 0.0000000 l 3.7500000 0.0000000 l 3.7916667 0.2083333 l 5.5416667 0.2083333 l 5.5416667 0.3333333 l 5.7083333 0.3750000 l 5.7500000 0.5416667 l 5.8750000 0.5416667 l 5.8750000 4.2916667 l 5.7500000 4.2916667 l 5.7083333 4.4583333 l 5.2083333 4.4583333 l 5.1666667 4.6666667 l 4.3333333 4.6666667 l 4.2916667 4.8333333 l 4.1250000 4.8333333 l 4.0833333 4.8750000 l 4.0833333 5.7500000 l 3.9583333 5.7500000 l 3.9166667 5.9166667 l 3.7500000 5.9583333 l 3.7500000 6.0833333 l 3.0416667 6.0833333 l 3.0000000 6.2916667 l 2.8750000 6.2916667 l 2.8333333 6.4583333 l 2.5000000 6.4583333 l 2.4583333 6.2916667 l h 0.5000000 3.7500000 m 0.6666667 3.7916667 l 0.7083333 3.9583333 l 0.8333333 3.9583333 l 0.8750000 4.1666667 l 1.3750000 4.1666667 l 1.4166667 3.9583333 l 2.8333333 3.9583333 l 2.8750000 3.7916667 l 3.2083333 3.7916667 l 3.2500000 3.9583333 l 4.6250000 3.9583333 l 4.6666667 3.7916667 l 4.8750000 3.7500000 l 4.8750000 3.2500000 l 5.0416667 3.2083333 l 5.0416667 2.5416667 l 5.2083333 2.5000000 l 5.2083333 1.4583333 l 5.0416667 1.4166667 l 5.0000000 1.2500000 l 4.8750000 1.2500000 l 4.8333333 1.0416667 l 3.7916667 1.0416667 l 3.7500000 1.2500000 l 1.4166667 1.2500000 l 1.3750000 1.4166667 l 0.7083333 1.4166667 l 0.6666667 1.5833333 l 0.5000000 1.6250000 l h f* Q}\kern5.8750000bp}}
\GaussNewcommand{\VestaBodyTwoNinety}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 2.000000 6.250000 m 2.000000 6.125000 l 1.833333 6.083333 l 1.833333 5.791667 l 2.000000 5.750000 l 2.000000 5.416667 l 1.833333 5.375000 l 1.833333 4.875000 l 1.791667 4.833333 l 1.625000 4.833333 l 1.583333 4.666667 l 0.375000 4.666667 l 0.375000 4.500000 l 0.208333 4.458333 l 0.166667 4.291667 l 0.000000 4.291667 l 0.000000 2.708333 l 0.208333 2.666667 l 0.208333 0.541667 l 0.375000 0.500000 l 0.375000 0.208333 l 0.541667 0.166667 l 0.541667 0.000000 l 1.041667 0.000000 l 1.083333 0.208333 l 4.125000 0.208333 l 4.166667 0.000000 l 4.666667 0.000000 l 4.666667 0.166667 l 4.833333 0.208333 l 4.875000 0.375000 l 5.208333 0.375000 l 5.250000 0.208333 l 5.416667 0.166667 l 5.416667 0.000000 l 5.750000 0.000000 l 5.750000 0.166667 l 5.916667 0.208333 l 5.958333 0.375000 l 6.291667 0.375000 l 6.291667 0.500000 l 6.458333 0.541667 l 6.458333 2.500000 l 6.291667 2.541667 l 6.291667 4.291667 l 6.125000 4.291667 l 6.083333 4.458333 l 5.250000 4.458333 l 5.208333 4.666667 l 4.500000 4.666667 l 4.458333 4.833333 l 4.291667 4.875000 l 4.291667 5.750000 l 4.166667 5.750000 l 4.125000 5.916667 l 3.958333 5.958333 l 3.958333 6.083333 l 3.458333 6.083333 l 3.416667 6.250000 l 3.083333 6.250000 l 3.041667 6.458333 l 2.541667 6.458333 l 2.500000 6.250000 l h 0.708333 3.583333 m 0.875000 3.625000 l 0.875000 3.750000 l 1.041667 3.791667 l 1.083333 3.958333 l 2.666667 3.958333 l 2.708333 4.166667 l 3.041667 4.166667 l 3.083333 3.958333 l 3.416667 3.958333 l 3.458333 4.166667 l 3.750000 4.166667 l 3.791667 3.958333 l 4.833333 3.958333 l 4.875000 3.791667 l 5.041667 3.750000 l 5.041667 3.416667 l 5.208333 3.416667 l 5.250000 3.250000 l 5.416667 3.208333 l 5.416667 2.333333 l 5.583333 2.291667 l 5.583333 1.291667 l 5.416667 1.250000 l 5.375000 1.041667 l 1.625000 1.041667 l 1.583333 1.250000 l 1.083333 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 2.500000 l 0.708333 2.541667 l h f* Q}\kern6.458333bp}}
\GaussNewcommand{\VestaRATwoNinety}{\hbox{\vrule width0pt height6.291667bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 5.958333 l 1.625000 5.916667 l 1.625000 5.583333 l 1.791667 5.541667 l 1.791667 5.250000 l 1.625000 5.208333 l 1.625000 4.708333 l 1.458333 4.666667 l 1.416667 4.458333 l 0.208333 4.458333 l 0.166667 4.291667 l 0.000000 4.291667 l 0.000000 3.791667 l 0.166667 3.791667 l 0.208333 3.625000 l 1.750000 3.625000 l 1.791667 3.791667 l 4.125000 3.791667 l 4.166667 3.958333 l 4.666667 3.958333 l 4.708333 3.791667 l 5.000000 3.791667 l 5.041667 3.625000 l 5.250000 3.583333 l 5.250000 3.250000 l 5.416667 3.208333 l 5.416667 2.916667 l 5.250000 2.875000 l 5.250000 1.083333 l 5.041667 1.041667 l 5.000000 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 0.708333 1.041667 l 0.666667 1.250000 l 0.500000 1.291667 l 0.500000 2.500000 l 0.375000 2.500000 l 0.333333 2.666667 l 0.208333 2.666667 l 0.166667 2.500000 l 0.000000 2.500000 l 0.000000 0.375000 l 0.166667 0.375000 l 0.208333 0.208333 l 0.666667 0.208333 l 0.708333 0.000000 l 5.375000 0.000000 l 5.416667 0.208333 l 5.708333 0.208333 l 5.750000 0.375000 l 5.916667 0.375000 l 5.916667 0.500000 l 6.083333 0.541667 l 6.083333 2.666667 l 6.250000 2.708333 l 6.250000 3.208333 l 6.083333 3.250000 l 6.083333 3.916667 l 5.958333 3.916667 l 5.916667 4.125000 l 5.750000 4.125000 l 5.708333 4.291667 l 4.500000 4.291667 l 4.458333 4.458333 l 4.291667 4.500000 l 4.291667 4.666667 l 4.125000 4.708333 l 4.125000 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.583333 5.791667 l 3.583333 5.916667 l 3.250000 5.916667 l 3.208333 6.083333 l 2.875000 6.083333 l 2.833333 6.291667 l 2.541667 6.291667 l 2.500000 6.083333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinety}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 4.708333 l 1.583333 4.666667 l 1.541667 4.458333 l 1.041667 4.458333 l 1.000000 4.291667 l 0.333333 4.291667 l 0.333333 4.166667 l 0.166667 4.125000 l 0.166667 3.625000 l 0.000000 3.583333 l 0.000000 2.708333 l 0.166667 2.666667 l 0.166667 1.833333 l 0.000000 1.791667 l 0.000000 0.541667 l 0.125000 0.541667 l 0.166667 0.375000 l 0.333333 0.333333 l 0.333333 0.208333 l 1.208333 0.208333 l 1.250000 0.000000 l 1.916667 0.000000 l 1.958333 0.208333 l 2.625000 0.208333 l 2.666667 0.000000 l 3.166667 0.000000 l 3.208333 0.208333 l 3.708333 0.208333 l 3.750000 0.000000 l 4.458333 0.000000 l 4.500000 0.208333 l 5.708333 0.208333 l 5.750000 0.375000 l 6.041667 0.375000 l 6.083333 0.541667 l 6.250000 0.541667 l 6.250000 1.958333 l 6.041667 2.000000 l 6.041667 2.333333 l 6.250000 2.375000 l 6.250000 3.583333 l 6.041667 3.625000 l 6.041667 3.916667 l 6.250000 3.958333 l 6.250000 4.291667 l 6.083333 4.291667 l 6.041667 4.458333 l 5.041667 4.458333 l 5.000000 4.666667 l 4.500000 4.666667 l 4.458333 4.833333 l 4.250000 4.875000 l 4.250000 5.541667 l 4.083333 5.583333 l 4.083333 5.750000 l 3.958333 5.750000 l 3.916667 5.916667 l 3.416667 5.916667 l 3.375000 6.083333 l 3.166667 6.125000 l 3.166667 6.291667 l 2.875000 6.291667 l 2.833333 6.458333 l 2.500000 6.458333 l 2.458333 6.291667 l 2.125000 6.291667 l 2.083333 6.083333 l h 0.666667 3.583333 m 0.833333 3.625000 l 0.875000 3.791667 l 2.083333 3.791667 l 2.125000 3.958333 l 3.541667 3.958333 l 3.583333 3.791667 l 4.250000 3.791667 l 4.291667 3.958333 l 4.625000 3.958333 l 4.666667 3.791667 l 5.166667 3.791667 l 5.208333 3.625000 l 5.375000 3.583333 l 5.375000 1.291667 l 5.208333 1.250000 l 5.166667 1.041667 l 2.125000 1.041667 l 2.083333 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 0.875000 1.041667 l 0.833333 1.250000 l 0.666667 1.291667 l 0.666667 1.583333 l 0.458333 1.625000 l 0.458333 2.666667 l 0.666667 2.708333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaRATwoNinetyOne}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 0.000000 4.250000 m 0.000000 4.125000 l 0.166667 4.083333 l 0.166667 3.791667 l 0.000000 3.750000 l 0.000000 3.041667 l 0.166667 3.000000 l 0.166667 2.875000 l 0.000000 2.833333 l 0.000000 0.166667 l 0.125000 0.166667 l 0.166667 0.000000 l 0.291667 0.000000 l 0.333333 0.166667 l 1.000000 0.166667 l 1.041667 0.333333 l 1.208333 0.333333 l 1.250000 0.166667 l 2.083333 0.166667 l 2.125000 0.000000 l 2.458333 0.000000 l 2.500000 0.166667 l 3.708333 0.166667 l 3.750000 0.000000 l 3.916667 0.000000 l 3.958333 0.166667 l 4.458333 0.166667 l 4.500000 0.333333 l 5.333333 0.333333 l 5.375000 0.166667 l 5.708333 0.166667 l 5.750000 0.333333 l 6.041667 0.333333 l 6.041667 3.000000 l 6.250000 3.041667 l 6.250000 3.375000 l 6.041667 3.416667 l 6.041667 4.250000 l 5.875000 4.291667 l 5.875000 4.458333 l 3.958333 4.458333 l 3.916667 4.625000 l 4.083333 4.666667 l 4.125000 4.833333 l 4.250000 4.833333 l 4.250000 5.541667 l 4.125000 5.541667 l 4.083333 5.708333 l 3.916667 5.750000 l 3.916667 5.875000 l 3.208333 5.875000 l 3.166667 6.083333 l 3.041667 6.083333 l 3.000000 6.250000 l 2.500000 6.250000 l 2.458333 6.083333 l 1.791667 6.083333 l 1.791667 5.916667 l 1.958333 5.875000 l 1.958333 5.208333 l 1.791667 5.166667 l 1.791667 4.833333 l 1.916667 4.833333 l 1.958333 4.666667 l 2.125000 4.625000 l 2.125000 4.500000 l 2.083333 4.458333 l 0.166667 4.458333 l 0.166667 4.291667 l h 0.458333 3.750000 m 0.666667 3.791667 l 0.708333 3.958333 l 2.625000 3.958333 l 2.666667 4.125000 l 2.833333 4.125000 l 2.875000 3.958333 l 3.000000 3.958333 l 3.041667 4.125000 l 3.375000 4.125000 l 3.416667 3.958333 l 3.708333 3.958333 l 3.750000 4.125000 l 3.916667 4.125000 l 3.958333 3.958333 l 4.083333 3.958333 l 4.125000 4.125000 l 4.250000 4.125000 l 4.291667 3.958333 l 4.625000 3.958333 l 4.666667 4.125000 l 5.000000 4.125000 l 5.041667 3.958333 l 5.333333 3.958333 l 5.375000 3.916667 l 5.375000 3.583333 l 5.208333 3.541667 l 5.208333 3.416667 l 5.375000 3.375000 l 5.375000 1.083333 l 5.333333 1.041667 l 4.500000 1.041667 l 4.458333 0.833333 l 2.500000 0.833333 l 2.458333 1.041667 l 2.333333 1.041667 l 2.291667 0.833333 l 1.250000 0.833333 l 1.208333 1.041667 l 0.500000 1.041667 l 0.458333 1.083333 l 0.458333 1.750000 l 0.291667 1.791667 l 0.291667 2.125000 l 0.458333 2.166667 l 0.458333 2.291667 l 0.291667 2.333333 l 0.291667 2.666667 l 0.458333 2.708333 l 0.458333 3.375000 l 0.666667 3.416667 l 0.666667 3.541667 l 0.500000 3.541667 l h 2.833333 5.750000 m 2.875000 5.708333 l 2.875000 5.208333 l 2.666667 5.166667 l 2.666667 4.833333 l 2.500000 4.791667 l 2.458333 4.833333 l 2.458333 5.708333 l 2.500000 5.750000 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinetyOne}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 5.750000 l 1.958333 5.750000 l 2.000000 5.583333 l 2.166667 5.541667 l 2.166667 5.416667 l 2.000000 5.375000 l 2.000000 5.041667 l 1.791667 5.000000 l 1.791667 4.708333 l 2.000000 4.666667 l 2.000000 4.333333 l 1.958333 4.291667 l 0.375000 4.291667 l 0.333333 4.125000 l 0.166667 4.125000 l 0.166667 3.416667 l 0.000000 3.375000 l 0.000000 3.250000 l 0.166667 3.208333 l 0.166667 2.333333 l 0.000000 2.291667 l 0.000000 1.791667 l 0.166667 1.750000 l 0.166667 1.625000 l 0.000000 1.583333 l 0.000000 1.250000 l 0.125000 1.250000 l 0.166667 1.083333 l 0.000000 1.041667 l 0.000000 0.375000 l 0.125000 0.375000 l 0.166667 0.208333 l 0.333333 0.208333 l 0.375000 0.000000 l 0.875000 0.000000 l 0.916667 0.208333 l 1.958333 0.208333 l 2.000000 0.000000 l 2.125000 0.000000 l 2.166667 0.208333 l 2.500000 0.208333 l 2.541667 0.000000 l 2.666667 0.000000 l 2.708333 0.208333 l 3.750000 0.208333 l 3.791667 0.000000 l 4.083333 0.000000 l 4.125000 0.208333 l 4.291667 0.208333 l 4.333333 0.000000 l 4.625000 0.000000 l 4.666667 0.208333 l 6.083333 0.208333 l 6.083333 2.833333 l 6.250000 2.875000 l 6.250000 3.041667 l 6.083333 3.083333 l 6.083333 4.291667 l 5.041667 4.291667 l 5.041667 3.958333 l 5.166667 3.958333 l 5.208333 3.791667 l 5.416667 3.750000 l 5.416667 3.083333 l 5.583333 3.041667 l 5.583333 2.541667 l 5.416667 2.500000 l 5.416667 1.458333 l 5.583333 1.416667 l 5.583333 1.250000 l 5.416667 1.208333 l 5.416667 0.916667 l 5.375000 0.875000 l 4.125000 0.875000 l 4.083333 0.666667 l 3.791667 0.666667 l 3.750000 0.875000 l 3.625000 0.875000 l 3.625000 0.708333 l 3.416667 0.666667 l 3.375000 0.875000 l 0.708333 0.875000 l 0.666667 1.041667 l 0.500000 1.083333 l 0.500000 2.125000 l 0.333333 2.166667 l 0.333333 2.291667 l 0.500000 2.333333 l 0.500000 2.500000 l 0.375000 2.500000 l 0.333333 2.666667 l 0.500000 2.708333 l 0.500000 3.750000 l 0.541667 3.791667 l 0.875000 3.791667 l 0.916667 3.958333 l 2.291667 3.958333 l 2.333333 3.791667 l 2.833333 3.791667 l 2.875000 3.958333 l 4.083333 3.958333 l 4.125000 3.791667 l 4.291667 3.791667 l 4.333333 3.958333 l 4.833333 3.958333 l 4.833333 4.291667 l 4.125000 4.291667 l 4.083333 4.333333 l 4.083333 4.833333 l 4.291667 4.875000 l 4.291667 5.375000 l 4.125000 5.375000 l 4.083333 5.541667 l 3.916667 5.583333 l 3.916667 5.708333 l 3.250000 5.708333 l 3.208333 5.916667 l 3.083333 5.916667 l 3.041667 6.083333 l 2.875000 6.083333 l 2.833333 6.250000 l 2.541667 6.250000 l 2.541667 5.958333 l 2.666667 5.958333 l 2.708333 5.750000 l 2.875000 5.708333 l 2.875000 5.208333 l 2.708333 5.166667 l 2.666667 5.208333 l 2.666667 5.541667 l 2.541667 5.541667 l 2.500000 5.708333 l 2.333333 5.708333 l 2.291667 5.916667 l 2.166667 5.916667 l 2.125000 6.083333 l h 3.750000 5.208333 m 3.791667 5.166667 l 3.791667 4.875000 l 3.625000 4.833333 l 3.583333 4.666667 l 3.416667 4.666667 l 3.375000 4.458333 l 3.083333 4.458333 l 3.041667 4.666667 l 3.208333 4.708333 l 3.208333 5.000000 l 3.250000 5.041667 l 3.583333 5.041667 l 3.583333 5.166667 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaRATwoNinetyTwo}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 1.583333 6.083333 m 1.583333 5.750000 l 1.791667 5.708333 l 1.791667 4.500000 l 1.750000 4.458333 l 0.708333 4.458333 l 0.666667 4.291667 l 0.166667 4.291667 l 0.166667 4.125000 l 0.000000 4.083333 l 0.000000 3.250000 l 0.166667 3.208333 l 0.166667 1.250000 l 0.000000 1.208333 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.333333 0.125000 l 0.333333 0.000000 l 1.041667 0.000000 l 1.083333 0.166667 l 1.541667 0.166667 l 1.583333 0.000000 l 5.875000 0.000000 l 5.875000 0.125000 l 6.041667 0.166667 l 6.083333 0.333333 l 6.250000 0.333333 l 6.250000 1.375000 l 6.041667 1.416667 l 6.041667 1.750000 l 6.250000 1.791667 l 6.250000 2.291667 l 6.041667 2.333333 l 6.041667 3.000000 l 6.250000 3.041667 l 6.250000 4.083333 l 6.083333 4.083333 l 6.041667 4.291667 l 5.916667 4.291667 l 5.875000 4.458333 l 5.375000 4.458333 l 5.333333 4.291667 l 4.500000 4.291667 l 4.458333 4.458333 l 4.250000 4.500000 l 4.250000 5.333333 l 4.083333 5.375000 l 4.083333 5.708333 l 3.958333 5.708333 l 3.916667 5.875000 l 3.208333 5.875000 l 3.166667 6.083333 l 3.041667 6.083333 l 3.000000 6.250000 l 2.666667 6.250000 l 2.625000 6.083333 l h 5.208333 3.541667 m 5.208333 3.250000 l 5.375000 3.208333 l 5.375000 2.333333 l 5.208333 2.291667 l 5.208333 1.791667 l 5.375000 1.750000 l 5.375000 1.083333 l 5.208333 1.041667 l 5.166667 0.833333 l 1.083333 0.833333 l 1.041667 1.041667 l 0.875000 1.041667 l 0.833333 1.208333 l 0.666667 1.250000 l 0.666667 3.541667 l 0.833333 3.583333 l 0.875000 3.791667 l 3.708333 3.791667 l 3.750000 3.958333 l 4.625000 3.958333 l 4.666667 3.791667 l 5.000000 3.791667 l 5.041667 3.583333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinetyTwo}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 2.166667 6.083333 m 2.166667 5.958333 l 2.000000 5.916667 l 2.000000 5.250000 l 1.833333 5.208333 l 1.833333 4.875000 l 2.000000 4.833333 l 2.000000 4.708333 l 1.833333 4.666667 l 1.833333 4.500000 l 1.791667 4.458333 l 0.750000 4.458333 l 0.708333 4.291667 l 0.375000 4.291667 l 0.375000 4.166667 l 0.208333 4.125000 l 0.208333 3.083333 l 0.000000 3.041667 l 0.000000 2.000000 l 0.166667 2.000000 l 0.208333 1.791667 l 0.500000 1.791667 l 0.500000 2.833333 l 0.708333 2.875000 l 0.708333 3.750000 l 0.875000 3.791667 l 0.916667 3.958333 l 1.791667 3.958333 l 1.833333 3.791667 l 2.125000 3.791667 l 2.166667 3.958333 l 4.833333 3.958333 l 4.875000 3.791667 l 5.208333 3.791667 l 5.250000 3.625000 l 5.416667 3.583333 l 5.416667 1.625000 l 5.583333 1.583333 l 5.583333 1.250000 l 5.416667 1.208333 l 5.375000 1.041667 l 4.500000 1.041667 l 4.458333 0.875000 l 1.625000 0.875000 l 1.583333 1.041667 l 0.541667 1.041667 l 0.500000 1.208333 l 0.208333 1.208333 l 0.208333 0.916667 l 0.000000 0.875000 l 0.000000 0.375000 l 0.166667 0.375000 l 0.208333 0.208333 l 0.375000 0.166667 l 0.375000 0.000000 l 0.708333 0.000000 l 0.750000 0.208333 l 1.250000 0.208333 l 1.291667 0.000000 l 1.583333 0.000000 l 1.625000 0.208333 l 2.500000 0.208333 l 2.541667 0.000000 l 3.916667 0.000000 l 3.958333 0.208333 l 4.833333 0.208333 l 4.875000 0.000000 l 5.208333 0.000000 l 5.250000 0.208333 l 5.541667 0.208333 l 5.583333 0.000000 l 5.916667 0.000000 l 5.916667 0.166667 l 6.083333 0.208333 l 6.125000 0.375000 l 6.291667 0.375000 l 6.291667 0.708333 l 6.458333 0.750000 l 6.458333 1.041667 l 6.291667 1.083333 l 6.291667 1.416667 l 6.458333 1.458333 l 6.458333 2.666667 l 6.291667 2.708333 l 6.291667 3.375000 l 6.458333 3.416667 l 6.500000 3.625000 l 6.625000 3.625000 l 6.625000 3.916667 l 6.500000 3.916667 l 6.458333 4.125000 l 6.333333 4.125000 l 6.291667 4.291667 l 6.125000 4.291667 l 6.083333 4.458333 l 4.500000 4.458333 l 4.458333 4.666667 l 4.291667 4.708333 l 4.291667 4.833333 l 4.458333 4.875000 l 4.458333 5.541667 l 4.291667 5.583333 l 4.291667 5.750000 l 4.166667 5.750000 l 4.125000 5.916667 l 3.625000 5.916667 l 3.583333 6.083333 l 3.250000 6.083333 l 3.208333 6.250000 l 2.708333 6.250000 l 2.666667 6.083333 l h f* Q}\kern6.625000bp}}
\GaussNewcommand{\VestaRATwoNinetySix}{\hbox{\vrule width0pt height5.708333bp depth0pt\pdfliteral{q 0 g 0.000000 4.083333 m 0.000000 3.416667 l 0.166667 3.375000 l 0.166667 3.208333 l 0.333333 3.208333 l 0.333333 3.375000 l 0.500000 3.416667 l 0.500000 3.541667 l 0.666667 3.583333 l 0.708333 3.750000 l 1.208333 3.750000 l 1.250000 3.958333 l 5.166667 3.958333 l 5.208333 3.750000 l 5.416667 3.708333 l 5.416667 3.041667 l 5.583333 3.000000 l 5.583333 2.666667 l 5.416667 2.625000 l 5.416667 0.875000 l 5.208333 0.833333 l 5.166667 0.666667 l 1.625000 0.666667 l 1.583333 0.833333 l 0.541667 0.833333 l 0.500000 1.000000 l 0.166667 1.000000 l 0.166667 0.875000 l 0.000000 0.833333 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.333333 0.166667 l 0.375000 0.000000 l 0.875000 0.000000 l 0.916667 0.166667 l 5.916667 0.166667 l 5.916667 0.291667 l 6.083333 0.333333 l 6.083333 1.541667 l 5.916667 1.583333 l 5.916667 2.458333 l 6.083333 2.500000 l 6.083333 2.833333 l 5.916667 2.875000 l 5.916667 4.083333 l 5.750000 4.083333 l 5.708333 4.250000 l 4.333333 4.250000 l 4.291667 4.458333 l 4.083333 4.500000 l 4.083333 5.333333 l 3.958333 5.333333 l 3.916667 5.500000 l 3.750000 5.541667 l 3.750000 5.708333 l 2.708333 5.708333 l 2.666667 5.500000 l 2.000000 5.500000 l 2.000000 5.208333 l 1.791667 5.166667 l 1.791667 4.500000 l 1.625000 4.458333 l 1.583333 4.250000 l 0.166667 4.250000 l 0.166667 4.125000 l h f* Q}\kern6.083333bp}}
\GaussNewcommand{\VestaDecTwoNinetySix}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 5.875000 4.083333 m 5.750000 4.083333 l 5.708333 4.250000 l 5.541667 4.291667 l 5.541667 4.458333 l 5.375000 4.458333 l 5.375000 4.291667 l 5.208333 4.250000 l 5.208333 3.958333 l 5.375000 3.916667 l 5.375000 1.041667 l 5.208333 1.000000 l 5.166667 0.833333 l 3.208333 0.833333 l 3.166667 1.000000 l 3.041667 1.000000 l 3.000000 0.833333 l 0.708333 0.833333 l 0.666667 1.000000 l 0.500000 1.041667 l 0.500000 2.291667 l 0.291667 2.333333 l 0.291667 2.625000 l 0.500000 2.666667 l 0.500000 3.541667 l 0.666667 3.583333 l 0.708333 3.750000 l 1.916667 3.750000 l 1.958333 3.958333 l 2.666667 3.958333 l 2.708333 3.750000 l 3.000000 3.750000 l 3.000000 4.083333 l 3.041667 4.125000 l 3.916667 4.125000 l 3.916667 4.250000 l 4.083333 4.291667 l 4.083333 5.500000 l 3.916667 5.541667 l 3.916667 5.708333 l 3.583333 5.708333 l 3.541667 5.875000 l 3.208333 5.875000 l 3.166667 6.041667 l 3.000000 6.083333 l 3.000000 6.250000 l 2.875000 6.250000 l 2.833333 6.041667 l 2.500000 6.041667 l 2.458333 5.875000 l 1.958333 5.875000 l 1.958333 5.208333 l 1.791667 5.166667 l 1.791667 4.500000 l 1.625000 4.458333 l 1.625000 4.291667 l 1.583333 4.250000 l 0.333333 4.250000 l 0.333333 4.125000 l 0.166667 4.083333 l 0.125000 3.916667 l 0.000000 3.916667 l 0.000000 3.041667 l 0.166667 3.000000 l 0.166667 2.666667 l 0.000000 2.625000 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.666667 0.166667 l 0.708333 0.000000 l 1.041667 0.000000 l 1.083333 0.166667 l 1.375000 0.166667 l 1.416667 0.000000 l 3.000000 0.000000 l 3.041667 0.166667 l 3.708333 0.166667 l 3.750000 0.333333 l 4.625000 0.333333 l 4.666667 0.166667 l 5.333333 0.166667 l 5.375000 0.333333 l 5.708333 0.333333 l 5.708333 0.458333 l 5.875000 0.500000 l h f* Q}\kern5.875000bp}}
\GaussNewcommand{\ObservedTimeStroke}{\hbox{\vrule width0pt height1.208333bp depth0pt\pdfliteral{q 0 g 0.000000 1.041667 m 0.000000 0.708333 l 0.166667 0.708333 l 0.208333 0.541667 l 0.375000 0.500000 l 0.375000 0.333333 l 0.541667 0.291667 l 0.541667 0.166667 l 0.875000 0.166667 l 0.916667 0.000000 l 1.416667 0.000000 l 1.416667 0.125000 l 1.583333 0.166667 l 1.583333 0.500000 l 1.458333 0.500000 l 1.416667 0.666667 l 1.250000 0.666667 l 1.208333 0.833333 l 0.750000 0.833333 l 0.708333 1.041667 l 0.541667 1.041667 l 0.500000 1.208333 l 0.208333 1.208333 l 0.166667 1.041667 l h f* Q}\kern1.583333bp}}
\GaussNewcommand{\VestaAltarThreeOhOne}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 1.791667 6.291667 m 1.791667 6.125000 l 1.625000 6.083333 l 1.625000 5.958333 l 1.750000 5.958333 l 1.791667 5.791667 l 1.958333 5.750000 l 1.958333 4.708333 l 1.916667 4.666667 l 1.416667 4.666667 l 1.375000 4.458333 l 0.166667 4.458333 l 0.166667 4.333333 l 0.000000 4.291667 l 0.000000 3.958333 l 0.166667 3.916667 l 0.166667 3.416667 l 0.000000 3.375000 l 0.000000 2.708333 l 0.166667 2.666667 l 0.166667 2.333333 l 0.333333 2.291667 l 0.333333 1.791667 l 0.166667 1.750000 l 0.166667 0.750000 l 0.333333 0.708333 l 0.333333 0.208333 l 0.500000 0.208333 l 0.541667 0.000000 l 0.666667 0.000000 l 0.666667 0.166667 l 0.833333 0.208333 l 0.875000 0.375000 l 2.125000 0.375000 l 2.166667 0.208333 l 3.750000 0.208333 l 3.791667 0.375000 l 4.458333 0.375000 l 4.500000 0.208333 l 4.791667 0.208333 l 4.833333 0.375000 l 6.250000 0.375000 l 6.250000 0.500000 l 6.416667 0.541667 l 6.416667 1.041667 l 6.250000 1.083333 l 6.250000 1.416667 l 6.416667 1.458333 l 6.416667 1.750000 l 6.250000 1.791667 l 6.250000 3.208333 l 6.083333 3.250000 l 6.083333 3.916667 l 6.250000 3.958333 l 6.250000 4.125000 l 6.083333 4.166667 l 6.083333 4.458333 l 5.583333 4.458333 l 5.541667 4.666667 l 4.833333 4.666667 l 4.791667 4.458333 l 4.291667 4.458333 l 4.250000 4.666667 l 4.083333 4.708333 l 4.083333 4.833333 l 4.250000 4.875000 l 4.250000 5.750000 l 4.125000 5.750000 l 4.083333 5.916667 l 3.916667 5.958333 l 3.916667 6.083333 l 3.250000 6.083333 l 3.208333 6.291667 l 3.041667 6.291667 l 3.000000 6.458333 l 2.708333 6.458333 l 2.666667 6.291667 l h 0.500000 3.750000 m 0.666667 3.791667 l 0.708333 3.958333 l 0.833333 3.958333 l 0.875000 4.166667 l 2.458333 4.166667 l 2.500000 3.958333 l 2.833333 3.958333 l 2.875000 4.166667 l 5.000000 4.166667 l 5.041667 3.958333 l 5.166667 3.958333 l 5.208333 3.791667 l 5.375000 3.750000 l 5.375000 2.541667 l 5.583333 2.500000 l 5.583333 1.083333 l 5.541667 1.041667 l 2.875000 1.041667 l 2.833333 1.250000 l 2.500000 1.250000 l 2.458333 1.416667 l 2.333333 1.416667 l 2.291667 1.250000 l 1.791667 1.250000 l 1.750000 1.041667 l 1.083333 1.041667 l 1.041667 1.250000 l 0.833333 1.291667 l 0.875000 1.458333 l 1.041667 1.458333 l 1.041667 1.750000 l 0.875000 1.750000 l 0.833333 1.958333 l 0.666667 2.000000 l 0.666667 2.500000 l 0.500000 2.541667 l h f* Q}\kern6.416667bp}}
\GaussNewcommand{\VestaAltarThreeOhSeven}{\hbox{\vrule width0pt height6.083333bp depth0pt\pdfliteral{q 0 g 1.625000 5.916667 m 1.625000 5.791667 l 1.791667 5.750000 l 1.791667 4.500000 l 1.916667 4.500000 l 1.958333 4.333333 l 1.916667 4.291667 l 1.416667 4.291667 l 1.375000 4.125000 l 0.000000 4.125000 l 0.000000 3.625000 l 0.125000 3.625000 l 0.166667 3.791667 l 0.500000 3.791667 l 0.541667 3.958333 l 3.000000 3.958333 l 3.041667 3.791667 l 3.208333 3.791667 l 3.250000 3.958333 l 3.375000 3.958333 l 3.416667 3.791667 l 3.541667 3.791667 l 3.583333 3.958333 l 5.000000 3.958333 l 5.041667 3.791667 l 5.208333 3.750000 l 5.208333 2.166667 l 5.375000 2.125000 l 5.375000 2.000000 l 5.208333 1.958333 l 5.208333 1.458333 l 5.375000 1.416667 l 5.375000 0.916667 l 5.333333 0.875000 l 3.041667 0.875000 l 3.000000 0.708333 l 2.875000 0.708333 l 2.833333 0.875000 l 1.958333 0.875000 l 1.958333 0.750000 l 1.791667 0.708333 l 1.750000 0.875000 l 0.375000 0.875000 l 0.333333 0.916667 l 0.333333 1.250000 l 0.166667 1.250000 l 0.166667 1.083333 l 0.000000 1.041667 l 0.000000 0.916667 l 0.166667 0.875000 l 0.166667 0.750000 l 0.000000 0.708333 l 0.000000 0.375000 l 0.125000 0.375000 l 0.166667 0.208333 l 0.333333 0.208333 l 0.375000 0.000000 l 0.500000 0.000000 l 0.541667 0.208333 l 1.750000 0.208333 l 1.791667 0.000000 l 1.916667 0.000000 l 1.958333 0.208333 l 2.125000 0.208333 l 2.166667 0.000000 l 2.458333 0.000000 l 2.500000 0.208333 l 2.833333 0.208333 l 2.875000 0.000000 l 3.000000 0.000000 l 3.041667 0.208333 l 3.750000 0.208333 l 3.791667 0.000000 l 3.916667 0.000000 l 3.958333 0.208333 l 4.125000 0.166667 l 4.125000 0.000000 l 4.291667 0.000000 l 4.333333 0.208333 l 4.625000 0.208333 l 4.666667 0.000000 l 4.833333 0.000000 l 4.875000 0.208333 l 5.333333 0.208333 l 5.375000 0.000000 l 5.541667 0.000000 l 5.583333 0.208333 l 5.875000 0.208333 l 5.875000 0.500000 l 6.083333 0.541667 l 6.083333 0.875000 l 5.875000 0.916667 l 5.875000 1.416667 l 6.083333 1.458333 l 6.083333 1.583333 l 5.875000 1.625000 l 5.875000 1.958333 l 6.083333 2.000000 l 6.083333 2.333333 l 5.875000 2.375000 l 5.916667 2.541667 l 6.083333 2.541667 l 6.083333 3.041667 l 5.875000 3.083333 l 5.916667 3.250000 l 6.083333 3.250000 l 6.083333 3.416667 l 5.875000 3.458333 l 5.875000 3.583333 l 6.083333 3.625000 l 6.083333 3.750000 l 5.875000 3.791667 l 5.875000 4.125000 l 5.750000 4.125000 l 5.708333 4.291667 l 4.125000 4.291667 l 4.083333 4.458333 l 3.916667 4.500000 l 3.916667 4.666667 l 4.083333 4.708333 l 4.083333 5.000000 l 4.291667 5.041667 l 4.291667 5.208333 l 4.125000 5.208333 l 4.083333 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.041667 5.750000 l 3.000000 5.916667 l 2.833333 5.958333 l 2.833333 6.083333 l 2.333333 6.083333 l 2.333333 5.791667 l 2.666667 5.791667 l 2.708333 5.750000 l 2.708333 5.041667 l 2.500000 5.000000 l 2.458333 5.041667 l 2.458333 5.541667 l 2.166667 5.541667 l 2.125000 5.750000 l 1.958333 5.750000 l 1.916667 5.916667 l h 3.916667 4.291667 m 4.083333 4.333333 l 4.125000 4.166667 l 3.958333 4.125000 l h 3.750000 4.458333 m 3.916667 4.500000 l 3.958333 4.333333 l 3.791667 4.291667 l h 2.333333 5.041667 m 2.500000 5.000000 l 2.500000 4.333333 l 2.458333 4.291667 l 2.291667 4.333333 l 2.291667 5.000000 l h 3.541667 5.416667 m 3.583333 5.375000 l 3.583333 4.708333 l 3.541667 4.666667 l 3.250000 4.666667 l 3.250000 4.500000 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.000000 l 3.375000 5.041667 l 3.375000 5.208333 l 3.250000 5.208333 l 3.208333 5.375000 l 3.250000 5.416667 l h f* Q}\kern6.083333bp}}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\clearpage
\thispagestyle{empty}
\SourceLeaf{2}
\pdfbookmark[0]{Carl Friedrich Gauss Werke. Band VI}{orig-half-title}\hypertarget{orig-half-title}{}\zlabel{orig-half-title}
\vspace*{.357\textheight}
{\centering
{\fontsize{16.2}{20}\selectfont\bfseries CARL FRIEDRICH GAUSS WERKE\par}
\vspace{35pt}
{\fontsize{11}{14}\selectfont\bfseries BAND VI.\par}
}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{3}\null\par
\clearpage

\thispagestyle{empty}
\SourceLeaf{4}
\pdfbookmark[0]{Carl Friedrich Gauss Werke. Sechster Band. 1874}{orig-full-title}\hypertarget{orig-full-title}{}\zlabel{orig-full-title}
\vspace*{28pt}
{\centering
{\fontsize{21.2}{25}\selectfont\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{33pt}
{\fontsize{24}{29}\selectfont\bfseries WERKE\par}
\vspace{48pt}
{\fontsize{10}{13}\selectfont\leavevmode
\pdfliteral direct{/Span << /ActualText (SECHSTER BAND.) >> BDC}%
\textls[550]{SECHSTER BAND}.%
\pdfliteral direct{EMC}\par}
\vspace{51pt}
\includegraphics[height=2.05in]{orig_native004_portrait.png}\par
\vfill
{\fontsize{8.4}{11}\selectfont\leavevmode
\pdfliteral direct{/Span << /ActualText (HERAUSGEGEBEN) >> BDC}%
\textls[355]{HERAUSGEGEBEN}%
\pdfliteral direct{EMC}\par}
\vspace{11pt}
{\fontsize{5.8}{8}\selectfont\bfseries VON DER\par}
\vspace{9pt}
{\fontsize{9.35}{12}\selectfont\bfseries KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\vspace{10pt}
{\fontsize{5.8}{8}\selectfont\bfseries ZU\par}
\vspace{9pt}
{\fontsize{10.4}{13}\selectfont\bfseries\textls[120]{GÖTTINGEN}\par}
\vspace{10pt}
{\fontsize{9}{11}\selectfont\bfseries 1874.\par}
}
\vspace*{21pt}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{5}\null\par
\clearpage

\thispagestyle{empty}
\SourceLeaf{6}
\pdfbookmark[0]{Disquisitio de elementis ellipticis Palladis. Titulus}{orig-palladis-title}\hypertarget{orig-palladis-title}{}\zlabel{orig-palladis-title}
\vspace*{.122\textheight}
{\centering
{\fontsize{13.4}{17}\selectfont\bfseries\leavevmode
\pdfliteral direct{/Span << /ActualText (DISQUISITIO) >> BDC}%
\textls[190]{DISQUISITIO}%
\pdfliteral direct{EMC}\par}
\vspace{16pt}
{\fontsize{6.8}{9}\selectfont\bfseries DE\par}
\vspace{8pt}
{\fontsize{14.9}{18}\selectfont\bfseries ELEMENTIS ELLIPTICIS PALLADIS\par}
\vspace{20pt}
{\fontsize{6.8}{9}\selectfont\bfseries EX\par}
\vspace{9pt}
{\fontsize{10.2}{13}\selectfont\bfseries
OPPOSITIONIBUS ANNORUM 1803, 1804, 1805, 1807, 1808, 1809\par}
\vspace{60pt}
{\fontsize{6.7}{9}\selectfont\bfseries\leavevmode
\pdfliteral direct{/Span << /ActualText (AUCTORE) >> BDC}%
\textls[260]{AUCTORE}%
\pdfliteral direct{EMC}\par}
\vspace{40pt}
{\fontsize{9.55}{12}\selectfont\bfseries\textls[70]{CAROLO FRIDERICO GAUSS}\par}
\vspace{45pt}
{\fontsize{6.8}{9}\selectfont\bfseries SOCIETATI REGIAE TRADITA XXV. NOV. MDCCCX.\par}
}
\vfill
{\centering
\rule{.63\linewidth}{.3pt}\par
\vspace{4pt}
{\fontsize{9.1}{12}\selectfont
Commentationes societatis regiae scientiarum Gottingensis recentiores.\enspace Vol.~\textsc{i}.\par
\vspace{5pt}
Gottingae \textsc{mdcccxi}.\par}
\vspace{5pt}
\rule{.63\linewidth}{.3pt}\par
}
\nobreak\vspace{30pt}
\noindent{\footnotesize\bfseries VI.\hfill 1}\hspace*{.183\linewidth}\par
\vspace*{.108\textheight}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{7}\null\par
\clearpage

\begingroup
\pagestyle{empty}
\SourceLeaf{8}
\pdfbookmark[0]{Disquisitio de elementis ellipticis Palladis}{orig-palladis}\hypertarget{orig-palladis}{}\zlabel{orig-palladis}
\vspace*{.132\textheight}
{\centering
{\fontsize{9.6}{12}\selectfont\bfseries\textls[100]{DISQUISITIO}\par}
\vspace{7pt}
{\fontsize{11.65}{14.5}\selectfont\bfseries\textls[135]{DE ELEMENTIS ELLIPTICIS PALLADIS}\par}
\vspace{8pt}
{\fontsize{6.85}{9}\selectfont\bfseries
EX OPPOSITIONIBUS ANNORUM 1803, 1804, 1805, 1807, 1808, 1809.\par}
\vspace{15pt}
\rule{.09\linewidth}{.3pt}\par
}
\nobreak\vspace{18pt}
\fontsize{10.4}{14.5}\selectfont
\setlength{\parindent}{2.55em}
\Article{1}
Planetae primarii Palladis mense Martio anni 1802 detecti septem quidem hactenus fuerunt apparitiones periodicae: attamen quum planeta eo quo primum detectus est die oppositionem cum sole iam transgressus esset, sex tantummodo oppositiones hucusque numerantur; quae ad maximam partem in pluribus speculis astronomicis satis bene observatae sunt, adeoque praecisione sufficiente determinari potuerunt. Unicam oppositionem anni 1808 excipere oportet, quo anno planeta in aphelio orbitae versatus propter luminis debilitatem magnas observantibus difficultates obiecit, et ut verum fateamur, ab astronomis aliquantulum neglectus est. Ascensionum quidem rectarum copiam satis magnam suppeditavit clar. \textsc{de Lindenau}, solita cura ad tubum meridianum praestantissimum speculae Seebergensis circa tempus oppositionis observatarum: sed declinationes paucas tantum longeque minus certas aliunde obtinere potui. Quamobrem haud licuit, hancce oppositionem eadem qua ceteras praecisione stabilire, imprimisque latitudo nimis incerta mansit.
\Article{2}
Quamprimum observationes cuiusvis apparitionis finitae essent, omnes quotannis colligere, diligenter discutere, et cum observationibus annorum antecedentium combinare solitus fui, ut elementorum ellipticorum determinatio tanto ac-\par
\nobreak\smallskip
\noindent\makebox[\linewidth][r]{%
  {\footnotesize\bfseries 1\textsuperscript{*}}\hspace*{.174\linewidth}}\par
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\ifcsname l@latin\endcsname
  \language=\csname l@latin\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{5pt}
\setlength{\belowdisplayshortskip}{5pt}
\setlength{\jot}{2pt}
\thispagestyle{empty}
\noindent\SourceLeaf{9}%
\makebox[12mm][l]{{\large\bfseries 4}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent curatior inde erueretur. E postremo huiuscemodi calculo, sub finem anni 1807 instituto, elementa prodierunt in Vol. XVII 1808 Jan. Commercii literarii astronomici clar. \textsc{de Zach} publici iuris facta, omnesque quatuor oppositiones eousque observatas optime conciliantia. Anno insequente post oppositionem quintam observationum certarum penuria a novis calculis me deterruit, ad quos tunc demum reverti, ubi observationes anno 1809 circa oppositionem sextam factae computum utriusque oppositionis simul suscipere permiserunt, quem in Novis nostris literariis anni 1810 Febr. 24. indicavi.

Ecce iam conspectum omnium sex oppositionum hactenus observatarum:
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r r|r|r|r}
\multicolumn{3}{c|}{\shortstack{Tempus oppositionis ad\\meridianum Gottingensem}}&\shortstack{Dies inde ab\\initio anni 1803}&\shortstack{Longitudo\\heliocentrica}&\shortstack{Latitudo\\geocentrica}\\\hline
1803 Iun.&30.&$0^{\mathrm h}\;27^{\mathrm m}\;32^{\mathrm s}$&181.019120&$277^{0}\;39^{\prime}\;24^{\prime\prime}0$&$+46^{0}\;26^{\prime}\;36^{\prime\prime}0$\\
1804 Aug.&30.&$4\;58\;27$&608.207257&$337\;0\;36.1$&$+15\;1\;49.8$\\
1805 Nov.&29.&$11\;15\;4$&1064.468796&$67\;20\;42.9$&$-54\;30\;54.9$\\
1807 Maj.&4.&$14\;37\;41$&1585.609502&$223\;37\;27.7$&$+42\;11\;25.6$\\
1808 Iul.&26.&$21\;17\;32$&2034.887176&$304\;2\;59.7$&$+37\;43\;53.7$\\
1809 Sept.&22.&$16\;10\;20$&2457.673843&$359\;40\;4.4$&$-7\;22\;10.1$
\end{tabular}\end{center}
\Article{3}
Si Pallas exacte moveretur in ellipsi, atque secundum leges \textsc{Kepleri}, elementa novissima quatuor oppositiones annorum 1803, 1804, 1805, 1807 optime conciliantia levissimis tantum erroribus adhuc affecta esse possent, certoque cum oppositionibus proximis quoque intra minutum primum unum duove consentire deberent. Tantum vero abfuit a consensu tam arcto, ut potius elementa ista discrepantiam ad quatuor minuta prima ascendentem iam in oppositione quinta monstraverint, a sexta vero duodecim minutis primis aberraverint. Scilicet tantas perturbationes patitur planeta noster a reliquis praesertimque a Iove, ut consensus exactus atque stabilis inter phaenomena motumque pure ellipticum obtineri nequeat. Hinc simul patet, elementa alia atque alia proditura esse, prout oppositionibus quaternis aliis aliisve superstruantur, quod confirmatum est per calculum duorum aliorum systematum elementorum, quorum alterum ex oppositio-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{10}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 5}}\par\nobreak\medskip
\noindent nibus annorum 1804, 1805, 1807, 1808, alterum ex oppositionibus annorum 1805, 1807, 1808, 1809 nuper deduxi. Quo melius haec diversa elementorum systemata inter se conferri possint, singula hic profero.

\Needspace{14\baselineskip}
\begin{center}I.\quad\textit{Elementa elliptica Palladis ex oppositionibus annorum}\par
1803, 1804, 1805, 1807.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent
\begin{tabular}{@{}p{.51\linewidth}lr@{}}
Epocha longitudinis mediae pro anno 1803 ad meridianum Gottingensem&. . . . . . . . . . . . . .&$221^{0}\;39^{\prime}\;30^{\prime\prime}4$\\
Motus diurnus medius tropicus&. . . . . . . . . . . .&$770^{\prime\prime}2143$\\
Longitudo perihelii 1803&. . . . . . . . . . . . .&$121^{0}\;3^{\prime}\;11^{\prime\prime}4$\\
Longitudo nodi ascendentis 1803&. . . . . . . . . . .&$172\;28\;56.9$\\
Inclinatio orbitae&. . . . . . . . . . . . . . . .&$34\;37\;41.0$\\
Excentricitas $(=\sin.\,14^{0}\;10^{\prime}\;58^{\prime\prime}81)$&. . . . . . . . . .&$0.2450198$\\
Logarithmus semiaxis maioris&. . . . . . . . . . . . .&$0.4423149$
\end{tabular}\par\endgroup

\Needspace{13\baselineskip}
\begin{center}II.\quad\textit{Elementa elliptica Palladis ex oppositionibus annorum}\par
1804, 1805, 1807, 1808.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent\begin{tabular}{@{}p{.51\linewidth}lr@{}}
Epocha longitudinis mediae 1803&. . . . . . . . . . .&$221^{0}\;34^{\prime}\;56^{\prime\prime}7$\\
Motus medius tropicus diurnus&. . . . . . . . . . . .&$770^{\prime\prime}4467$\\
Longitudo perihelii 1803&. . . . . . . . . . . . .&$121^{0}\;5^{\prime}\;22^{\prime\prime}1$\\
Longitudo nodi ascendentis 1803&. . . . . . . . . . .&$172\;28\;46.8$\\
Inclinatio orbitae&. . . . . . . . . . . . . . . .&$34\;37\;31.5$\\
Excentricitas $(=\sin.\,14^{0}\;10^{\prime}\;4^{\prime\prime}08)$&. . . . . . . . . . .&$0.2447624$\\
Logarithmus semiaxis maioris&. . . . . . . . . . . . .&$0.4422276$
\end{tabular}\par\endgroup

\Needspace{13\baselineskip}
\begin{center}III.\quad\textit{Elementa elliptica Palladis ex oppositionibus annorum}\par
1805, 1807, 1808, 1809.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent\begin{tabular}{@{}p{.51\linewidth}lr@{}}
Epocha longitudinis mediae 1803&. . . . . . . . . . .&$221^{0}\;23^{\prime}\;24^{\prime\prime}6$\\
Motus medius tropicus diurnus&. . . . . . . . . . . .&$770^{\prime\prime}9265$\\
Longitudo perihelii 1803&. . . . . . . . . . . . .&$120^{0}\;58^{\prime}\;4^{\prime\prime}8$\\
Longitudo nodi ascendentis 1803&. . . . . . . . . . .&$172\;27\;52.4$\\
Inclinatio orbitae&. . . . . . . . . . . . . . . .&$34\;36\;49.4$\\
Excentricitas $(=\sin.\,14^{0}\;9^{\prime}\;36^{\prime\prime}63)$&. . . . . . . . . . .&$0.2446335$\\
Logarithmus semiaxis maioris&. . . . . . . . . . . . .&$0.4420473$
\end{tabular}\par\endgroup
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{11}%
\makebox[12mm][l]{{\large\bfseries 6}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Article{4}
Quonam modo orbita elliptica planetae e quatuor observationibus (quarum duae tantum completae sunt) determinari possit, in Sect. II. Libri II. Theoriae motus corporum coelestium monstravi. Solutio illic tradita problema maxima generalitate complectitur: attamen pro casu speciali, ubi quatuor observationes sunt oppositiones, methodum aliam in usum vocare praestat, cuius expositionem astronomis haud ingratam fore spero. Postulat quidem haecce methodus cognitionem approximatam singulorum elementorum, vel saltem horum quatuor, inclinationis orbitae, longitudinis nodi, longitudinis perihelii atque excentricitatis; sed nihil impedit, quominus hanc cognitionem per calculum anteriorem iam adesse supponamus. Rei summa pendet a solutione problematis sequentis:
\begin{quote}\itshape
‘Datis quatuor longitudinibus planetae in orbita, temporibus datis respondentibus, invenire longitudinem perihelii, excentricitatem, motum medium diurnum atque epocham longitudinis mediae’
\end{quote}
quam in art. sequ. tradam.
\Article{5}
Quum longitudo perihelii proxime iam nota esse supponatur, oriantur ex huius subtractione a longitudinibus in orbita anomaliae verae approximatae $v$, $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$, ubi longitudo illa vel tamquam constans spectari potest, vel si ipsius variatio annua nota fuerit, ad singula tempora rite transferenda est. Sit $e=\sin\varphi$ excentricitas approximata, qua adhibita computentur per methodos notas anomaliae mediae $M$, $M^{\prime}$, $M^{\prime\prime}$, $M^{\prime\prime\prime}$ veris $v$, $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$ respondentes. Designando iam tempora per $t$, $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$, horum differentiae $t^{\prime}-t$, $t^{\prime\prime}-t^{\prime}$, $t^{\prime\prime\prime}-t^{\prime\prime}$ differentiis $M^{\prime}-M$, $M^{\prime\prime}-M^{\prime}$, $M^{\prime\prime\prime}-M^{\prime\prime}$ proportionales esse deberent, si a valoribus veris longitudinis perihelii atque anguli $\varphi$ profecti essemus: sin secus evenit, correctiones his quantitatibus applicandae sequenti modo eruentur. Statuendo
\[
\begin{aligned}
m&=-\frac{\cos\varphi^3}{(1+e\cos v)^2},&n&=\frac{m(2+e\cos v)\sin v}{\cos\varphi^{\prime}}\\[6pt]
m^{\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime})^2},&n^{\prime}&=\frac{m^{\prime}(2+e\cos v^{\prime})\sin v^{\prime}}{\cos\varphi}\\[6pt]
m^{\prime\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime\prime})^2},&n^{\prime\prime}&=\frac{m^{\prime\prime}(2+e\cos v^{\prime\prime})\sin v^{\prime\prime}}{\cos\varphi}\\[6pt]
m^{\prime\prime\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime\prime\prime})^2},&n^{\prime\prime\prime}&=\frac{m^{\prime\prime\prime}(2+e\cos v^{\prime\prime\prime})\sin v^{\prime\prime\prime}}{\cos\varphi}
\end{aligned}
\]
\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\setlength{\jot}{2pt}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{12}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 7}}\par\nobreak\medskip
\noindent ex art. 15 Theoriae Motus Corporum Coelestium patet, si perihelium incremento exiguo $\mathrm d\Pi$, atque angulus $\varphi$ incremento $\mathrm d\varphi$ correcti concipiantur, valores correctos anomaliarum mediarum fieri
\[
\begin{gathered}
M+m\mathrm d\Pi+n\mathrm d\varphi\\
M^{\prime}+m^{\prime}\mathrm d\Pi+n^{\prime}\mathrm d\varphi\\
M^{\prime\prime}+m^{\prime\prime}\mathrm d\Pi+n^{\prime\prime}\mathrm d\varphi\\
M^{\prime\prime\prime}+m^{\prime\prime\prime}\mathrm d\Pi+n^{\prime\prime\prime}\mathrm d\varphi
\end{gathered}
\]
siquidem potestates productaque correctionum $\mathrm d\Pi$, $\mathrm d\varphi$ negligere liceat. Habebuntur itaque tres expressiones motus medii diurni respectu perihelii, puta
\[
\begin{gathered}
\frac{M^{\prime}-M}{t^{\prime}-t}+\frac{m^{\prime}-m}{t^{\prime}-t}\mathrm d\Pi+\frac{n^{\prime}-n}{t^{\prime}-t}\mathrm d\varphi\\[5pt]
\frac{M^{\prime\prime}-M^{\prime}}{t^{\prime\prime}-t^{\prime}}+\frac{m^{\prime\prime}-m^{\prime}}{t^{\prime\prime}-t^{\prime}}\mathrm d\Pi+\frac{n^{\prime\prime}-n^{\prime}}{t^{\prime\prime}-t^{\prime}}\mathrm d\varphi\\[5pt]
\frac{M^{\prime\prime\prime}-M^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}+\frac{m^{\prime\prime\prime}-m^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}\mathrm d\Pi+\frac{n^{\prime\prime\prime}-n^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}\mathrm d\varphi
\end{gathered}
\]
e quarum aequalitate incognitae $\mathrm d\Pi$, $\mathrm d\varphi$ eruentur. Quibus in expressione una substitutis, prodibit motus medius correctus, unde per methodum notam etiam semiaxis maior determinabitur. Denique substitutis valoribus correctionum $\mathrm d\Pi$, $\mathrm d\varphi$ in expressione pro aliqua anomalia media, huius valor correctus, atque inde epocha longitudinis mediae at tempus arbitrarium transferenda sponte demanabunt.

Ceterum facile patet, quo pacto etiam perturbationum tum periodicarum tum saecularium, si opus videatur, ratio haberi possit. Scilicet ab illis tantummodo longitudines in orbita datas, antequam in calculum introducantur, purgare, per posteriores autem longitudinem perihelii atque excentricitatem pro epocha arbitraria suppositam ad singula tempora $t$, $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$ transferre oportebit.
\Article{6}
Iam videamus, quomodo haec ad determinationem orbitae e quatuor oppositionibus observatis adhiberi possint. Sit longitudo planetae in ecliptica oppositione prima $\alpha$, latitudo geocentrica $\varbeta$, distantia terrae a Sole $R$, longitudo nodi ascendentis approximata $\AscendingNode$, inclinatio plani orbitae ad eclipticam approximata $i$. Quantitates ad oppositiones reliquas spectantes per characteres similes indice uno, duobus vel tribus distinctos denoto. Ex $\alpha$, $\AscendingNode$, $i$ deducetur per for-
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{13}%
\makebox[12mm][l]{{\large\bfseries 8}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent mulam notam longitudo in orbita, similisque calculus tribus longitudinibus reliquis in ecliptica superstruetur. Ex his quatuor longitudinibus in orbita per praecepta art. praec. derivabuntur elementa elliptica, atque hinc per formulas notas quatuor radii vectores $r$, $r^{\prime}$, $r^{\prime\prime}$, $r^{\prime\prime\prime}$. Statuendo iam
\[
\frac{R\sin\varbeta}{r}=\sin(\varbeta-\gamma),\qquad \frac{R^{\prime}\sin\varbeta^{\prime}}{r^{\prime}}=\sin(\varbeta^{\prime}-\gamma^{\prime})\quad\text{etc.}
\]
erunt manifesto $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ quatuor longitudines heliocentricae, e latitudinibus geocentricis deductae. Derivemus easdem e longitudinibus, ponendo
\[
\operatorname{tang}i\sin(\alpha-\AscendingNode)=\operatorname{tang}\delta,\qquad \operatorname{tang}i\sin(\alpha^{\prime}-\AscendingNode)=\operatorname{tang}\delta^{\prime}\ \text{etc.}
\]
patetque, esse debere $\gamma=\delta$, $\gamma^{\prime}=\delta^{\prime}$, $\gamma^{\prime\prime}=\delta^{\prime\prime}$, $\gamma^{\prime\prime\prime}=\delta^{\prime\prime\prime}$, si pro $\AscendingNode$ atque $i$ valores veri accepti essent, siquidem omnibus quatuor oppositionibus (quae problema plusquam determinatum reddunt) per eandem ellipsin satisfacere possibile fuerit. Quod si secus eveniat, correctiones $\mathrm d\AscendingNode$, $\mathrm di$ quantitatibus $\AscendingNode$, $i$ applicandae sequenti modo elicientur. Quatenus hae correctiones tamquam quantitates exiguae primi ordinis spectantur, quarum potestates productaque negligere licet, manifesto adhibitis valoribus $\AscendingNode+\mathrm d\AscendingNode$, $i+\mathrm di$, loco latitudinum $\gamma$, $\delta$, $\gamma^{\prime}$, $\delta^{\prime}$ etc. prodibunt aliae huius formae
\[
\begin{array}{ll}
\gamma+a\mathrm d\AscendingNode+b\mathrm di,&\delta+c\mathrm d\AscendingNode+f\mathrm di\\
\gamma^{\prime}+a^{\prime}\mathrm d\AscendingNode+b^{\prime}\mathrm di,&\delta^{\prime}+c^{\prime}\mathrm d\AscendingNode+f^{\prime}\mathrm di\quad\text{etc.}
\end{array}
\]
ubi coëfficientes $c$, $f$, $c^{\prime}$, $f^{\prime}$ etc. invenientur per formulas
\[
\begin{array}{ll}
c=-\frac12\sin2\delta\operatorname{cotang}(\alpha-\AscendingNode),&f=\dfrac{\sin2\delta}{\sin2i}\\[5pt]
c^{\prime}=-\frac12\sin2\delta^{\prime}\operatorname{cotang}(\alpha^{\prime}-\AscendingNode),&f^{\prime}=\dfrac{\sin2\delta^{\prime}}{\sin2i}\quad\text{etc.}
\end{array}
\]
Coëfficientes $a$, $b$ etc. quoque per operationes analyticas determinare possemus, sed praefero methodum sequentem. Calculum modo indicatum denuo repeto, adhibendo loco longitudinis nodi $\AscendingNode$ aliam exigua quantitate ad lubitum electa ab illa discrepantem, unde valores numerici coëfficientium $a$, $a^{\prime}$ etc. facile eruentur; nova eiusdem calculi repetitio, accepta inclinatione paullulum mutata simili modo valores coëfficientium $b$, $b^{\prime}$ etc. suppeditabit. Simul hoc modo patebit, quantas correctiones elementa elliptica passura sint, a correctionibus exiguis quantitatum $\AscendingNode$, $i$.

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{14}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 9}}\par\nobreak\medskip
\indent His ita factis, pro determinandis correctionibus $\mathrm d\AscendingNode$, $\mathrm di$ \textit{quatuor} adsunt aequationes
\[
\begin{gathered}
\gamma-\delta+(a-c)\mathrm d\AscendingNode+(b-f)\mathrm di=0\\
\gamma^{\prime}-\delta^{\prime}+(a^{\prime}-c^{\prime})\mathrm d\AscendingNode+(b^{\prime}-f^{\prime})\mathrm di=0\\
\gamma^{\prime\prime}-\delta^{\prime\prime}+(a^{\prime\prime}-c^{\prime\prime})\mathrm d\AscendingNode+(b^{\prime\prime}-f^{\prime\prime})\mathrm di=0\\
\gamma^{\prime\prime\prime}-\delta^{\prime\prime\prime}+(a^{\prime\prime\prime}-c^{\prime\prime\prime})\mathrm d\AscendingNode+(b^{\prime\prime\prime}-f^{\prime\prime\prime})\mathrm di=0
\end{gathered}
\]
quibus exacte satisfieri vix poterit propter observationum errores inevitabiles; quapropter valores incognitarum $\mathrm d\AscendingNode$, $\mathrm di$ maxime idonei per principia in Sect. III. Libri secundi Theoriae Motus Corporum Coelestium explicata determinabuntur. Hinc simul, per ea, quae modo diximus, correctiones reliquorum elementorum facile derivabuntur,
\Article{7}
Liceat hisce praeceptis adhuc quasdam observationes adiicere.

I. Vix opus erit admonitione, formulas nostras ei quoque casui inservire posse, ubi nodi non spectantur tamquam quiescentes. si modo valor longitudinis nodi suppositus ab epocha sua ad quatuor tempora rite reducatur, atque hi quatuor valores diversi pro singulis quatuor locis in formulis istis adhibeantur. Idem valet de inclinatione, siquidem ipsius variatio saecularis innotuerit, ipsiusque rationem habere operae pretium videatur. Si insuper perturbationes latitudinis heliocentricae in calculum introducere placet, hae in aequationibus praecedentibus manifesto vel a $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ subduci, vel ipsis $\delta$, $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ adiici debebunt.

III. Quoties inclinatio orbitae atque excentricitas modicae sunt, coëfficientes $a$, $b$, $a^{\prime}$, $b^{\prime}$ etc. tam parvi evadunt, ut ipsos negligere, adeoque computo secundo atque tertio supra praescripto supersedere liceat. Tunc inventis correctionibus $\mathrm d\AscendingNode$, $\mathrm di$ (nisi forte perparvae evaserint) calculum longitudinum in orbita novum valoribus correctis longitudinis nodi atque inclinationis, puta $\AscendingNode+\mathrm d\AscendingNode$, $i+\mathrm di$, superstruere, atque calculum elementorum ellipticorum ad normam art. 5 repetere oportebit, siquidem longitudines in orbita correctae a prioribus non correctis pluribus minutis secundis diversae prodierint. Ceterum vix umquam opus erit, coëfficientes $m$, $n$, $m^{\prime}$ etc. denuo computare, quippe quorum valores iam per hypothesin primam satis exacti inveniuntur.
\par\GaussVIGathering{VI.}{2}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{15}%
\makebox[12mm][l]{{\large\bfseries 10}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Article{8}
Ad maiorem illustrationem praeceptorum praecedentium, calculum integrum, per quem systema elementorum tertium ex oppositionibus annorum 1805, 1807, 1808, 1809 determinatum est, hic apponam. Supposui longitudinem nodi ascendentis pro initio anni 1803, $172^{0}\,28^{\prime}\,46^{\prime\prime}8=\AscendingNode$, inclinationem orbitae $34^{0}\,37^{\prime}\,31^{\prime\prime}5$; reduxi illam ad tempora singularum oppositionum, addendo praecessionem $2^{\prime}\,26^{\prime\prime}01$, $3^{\prime}\,37^{\prime\prime}50$, $4^{\prime}\,39^{\prime\prime}12$, $5^{\prime}\,37^{\prime\prime}11$. Hinc derivavi ex longitudinibus latitudines heliocentricas
\[
\begin{array}{rrr}
\delta=-33^{0}&40^{\prime}&50^{\prime\prime}63\\
\delta^{\prime}=+28&14&51.24\\
\delta^{\prime\prime}=+27&20&55.86\\
\delta^{\prime\prime\prime}=-4&52&28.44
\end{array}
\]
\[
\begin{array}{ll}
c=+0.1252,&f=-0.9870\\
c^{\prime}=-0.3366.&f^{\prime}=+0.8917\\
c^{\prime\prime}=+0.3609.&f^{\prime\prime}=+0.8727\\
c^{\prime\prime\prime}=+0.6803,&f^{\prime\prime\prime}=-0{,}1811
\end{array}
\]
Porro prodeunt argumenta latitudinis
\[
\begin{array}{rrr}
257^{0}&25^{\prime}&6^{\prime\prime}73\\
56&24&5.96\\
126&2&55.07\\
188&36&2.69
\end{array}
\]
e quibus elementa elliptica elicere oportet. Ad hunc finem statuo angulum $\varphi=14^{0}\,10^{\prime}\,4^{\prime\prime}08$ (uti in systemate elementorum secundo inventus erat), longitudinemque perihelii, pro initio anni 1803, $=121^{0}\,5^{\prime}\,22^{\prime\prime}1$. Perihelium (perinde ut nodus) respectu stellarum fixarum immobile supponitur, adeoque ipsius distantia a nodo ascendente constans $=308^{0}\,36^{\prime}\,35^{\prime\prime}3$. Hinc habemus per formulas notas:
\[
\begin{array}{rrr@{\quad}rrr}
v=308^{0}&48^{\prime}&31^{\prime\prime}43,&M=328^{0}&15^{\prime}&45^{\prime\prime}08\\
v^{\prime}=107&47&30.66,&M^{\prime}=79&46&27.05\\
v^{\prime\prime}=177&26&19.77,&M^{\prime\prime}=175&54&28.87\\
v^{\prime\prime\prime}=239&59&27.39,&M^{\prime\prime\prime}=266&29&57.59
\end{array}
\]
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{16}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 11}}\par\nobreak\medskip
\[
\begin{array}{ll}
m=-0.68517,&n=+1.18569\\
m^{\prime}=-1.06482,&n=-2.01318\\
m^{\prime\prime}=-1.59701,&n=-0.12921\\
m^{\prime\prime\prime}=-1.18352,&n=+1.93947
\end{array}
\]
Denotando igitur correctionem longitudinis perihelii per $\mathrm d\Pi$, atque correctionem anguli $\varphi$ per $\mathrm d\varphi$, erit motus medius sidereus

ab oppositione prima usque ad secundam intra dies $521.140706$
\[
111^{0}\,30^{\prime}\,41^{\prime\prime}97-0.37965\mathrm d\Pi-3.19887\mathrm d\varphi
\]
ab oppositione secunda usque ad tertiam intra dies $449.277674$
\[
96^{0}\,8^{\prime}\,1^{\prime\prime}82-0.53219\mathrm d\Pi+1.88397\mathrm d\varphi
\]
ab oppositione tertia usque ad quartam intra dies $422.786667$
\[
90^{0}\,35^{\prime}\,28^{\prime\prime}72+0.41349\mathrm d\Pi+2.06868\mathrm d\varphi
\]
Hinc eruuntur tres expressiones pro valore medio diurno sidereo
\[
\begin{gathered}
770^{\prime\prime}31398-0.0007285\mathrm d\Pi-0.0061382\mathrm d\varphi\\
770.30718-0.0011845\mathrm d\Pi+0.0041933\mathrm d\varphi\\
771.37892+0.0009780\mathrm d\Pi+0.0048930\mathrm d\varphi
\end{gathered}
\]
e quarum comparatione demanant aequationes:
\[
\begin{gathered}
0=0^{\prime\prime}00680+0.0004560\mathrm d\Pi-0.0103315\mathrm d\varphi\\
0=-1.07174-0.0021625\mathrm d\Pi-0.0006997\mathrm d\varphi
\end{gathered}
\]
atque hinc $\mathrm d\Pi=-488^{\prime\prime}82$, $\mathrm d\varphi=-20^{\prime\prime}92$, ac proin
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}l@{\enspace}r@{}}
longitudo perihelii correcta pro initio anni 1803,&$120^{0}\,57^{\prime}\,13^{\prime\prime}28$,\\
valorque correctus anguli $\ .\ .\ .\ .\ .\ .$&$\varphi=14^{0}\,9^{\prime}\,43^{\prime\prime}16$\\
Porro fit motus medius diurnus sidereus $\ .\ .\ .\ .\ .$&$770^{\prime\prime}7985$\\
anomalia media correcta pro oppositione prima $\ .$&$328^{0}\,20^{\prime}\,55^{\prime\prime}20$\\
longitudo media pro eadem epocha $\ .\ .\ .\ .\ .$&$89^{0}\,20^{\prime}\,34^{\prime\prime}49$
\end{tabular}}\par\nobreak\smallskip
\indent Denique derivatur ex motu medio sidereo logarithmus semiaxis maioris $0.4420439$, adeoque logarithmus semiparametri $0.4152361$. Iam quum habeamus valores correctos anomaliarum verarum
\par\GaussVIGathering{}{2\textsuperscript{*}}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{17}%
\makebox[12mm][l]{{\large\bfseries 12}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\[
\begin{array}{rrr}
v=308^{0}&56^{\prime}&40^{\prime\prime}25\\
v^{\prime}=107&55&39.48\\
v^{\prime\prime}=177&34&28.59\\
v^{\prime\prime\prime}=240&7&36.21
\end{array}
\]
computantur logarithmi radiorum vectorum
\[
\begin{aligned}
\log r&=0.3531088\\
\log r^{\prime}&=0.4492406\\
\log r^{\prime\prime}&=0.5369700\\
\log r^{\prime\prime\prime}&=0.4716739
\end{aligned}
\]
E tabulis Solaribus porro habemus
\[
\begin{aligned}
\log R&=9.9937332\\
\log R^{\prime}&=0.0039862\\
\log R^{\prime\prime}&=0.0065917\\
\log R^{\prime\prime\prime}&=0.0011160
\end{aligned}
\]
unde tandem deducimus
\[
\begin{array}{rrr}
\gamma=-33^{0}&39^{\prime}&48^{\prime\prime}15\\
\gamma^{\prime}=+28&15&0.73\\
\gamma^{\prime\prime}=+27&20&9.07\\
\gamma^{\prime\prime\prime}=-4&52&53.99
\end{array}
\]

Ut eruantur coëfficientes $a$, $b$ etc., formo \textit{hypothesin secundam}, retinendo inclinationem sed augendo longitudinem nodi uno minuto primo, ut sit pro initio anni 1803, $172^{0}\,29^{\prime}\,46^{\prime\prime}8$. Statuendo dein, ut in hypothesi prima, longitudinem perihelii pro eadem epocha $=121^{0}\,5^{\prime}\,22^{\prime\prime}1$, inveniuntur anomaliae verae
\[
\begin{array}{rrr}
v=308^{0}&48^{\prime}&40^{\prime\prime}93\\
v^{\prime}=107&47&34.06\\
v^{\prime\prime}=177&26&22.25\\
v^{\prime\prime\prime}=239&59&15.00
\end{array}
\]
atque hinc (statuendo quoque $\varphi=14^{0}\,10^{\prime}\,4^{\prime\prime}08$) anomaliae mediae
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{18}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 13}}\par\nobreak\medskip
\[
\begin{array}{rrr}
M=328^{0}&15^{\prime}&51^{\prime\prime}59\\
M^{\prime}=79&46&30.67\\
M^{\prime\prime}=175&54&32.83\\
M^{\prime\prime\prime}=266&29&42.93
\end{array}
\]
(Ceterum ad hunc computum non opus est, methodum vulgarem adhibere, sed sufficit, valoribus anomaliarum mediarum in hypothesi prima inventis addere producta e coëfficientibus $m$, $m^{\prime}$, $m^{\prime\prime}$, $m^{\prime\prime\prime}$ positive sumtis in differentias inter valores respectivos anomaliarum verarum in utraque hypothesi, puta
\[
\begin{aligned}
+9^{\prime\prime}50\times0.68517&=+6^{\prime\prime}51\\
+3.40\times1.06482&=+3.62\\
+2.48\times1.59701&=+3.96\\
-12.39\times1.18352&=-14.66)
\end{aligned}
\]
Hinc retinendo valores coëfficientium $m$, $n$ etc. eruitur
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}p{.20\linewidth}@{\enspace}p{.70\linewidth}@{}}
$\mathrm d\Pi=-468^{\prime\prime}21$,&longitudo perihelii initio anni 1803, $120^{0}\,57^{\prime}\,33^{\prime\prime}89$\\
$\mathrm d\varphi=-20^{\prime\prime}62$,&\hspace*{.30\linewidth}$\varphi=14^{0}\,9^{\prime}\,43^{\prime\prime}46$
\end{tabular}}\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}l@{\enspace}l@{}}
motus medius diurnus sidereus&$=770^{\prime\prime}7761$\\
logarithmus semiaxis maioris&$=0.4420523$\\
longitudo media in oppositione prima&$=89^{0}\,20^{\prime}\,47^{\prime\prime}85$
\end{tabular}}\par\nobreak\smallskip
\[
\begin{array}{rrr}
\gamma=-33^{0}&39^{\prime}&51^{\prime\prime}10\\
\gamma^{\prime}=+28&15&1.27\\
\gamma^{\prime\prime}=+27&20&10.97\\
\gamma^{\prime\prime\prime}=-4&52&54.66
\end{array}
\]

Tandem formo \textit{hypothesin tertiam} statuendo $\AscendingNode=172^{0}\,28^{\prime}\,46^{\prime\prime}6$, $i=34^{0}\,38^{\prime}\,31^{\prime\prime}5$, unde perinde ut ante deducitur
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}l@{\enspace}r@{\,}l@{}}
longitudo perihelii pro initio anni 1803,&&$\phantom{=}\,120^{0}\,55^{\prime}\,34^{\prime\prime}46$\\
&$\varphi$&$=14^{0}\,9^{\prime}\,52^{\prime\prime}63$\\
motus medius diurnus sidereus&&$=770^{\prime\prime}8398$\\
logarithmus semiaxis maioris&&$=0.4420283$\\
longitudo media in oppositione prima&&$=89^{0}\,20^{\prime}\,20^{\prime\prime}65$
\end{tabular}}\par
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\ifcsname l@latin\endcsname
  \language=\csname l@latin\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{5pt}
\setlength{\belowdisplayshortskip}{5pt}
\setlength{\jot}{2pt}
\thispagestyle{empty}
\noindent\SourceLeaf{19}%
\makebox[12mm][l]{{\large\bfseries 14}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\[
\begin{array}{rrr}
\gamma=-33^{0}&39^{\prime}&35^{\prime\prime}63\\
\gamma^{\prime}=+28&15&5.20\\
\gamma^{\prime\prime}=+27&20&9.32\\
\gamma^{\prime\prime\prime}=-4&52&52.65
\end{array}
\]

Comparatio valorum latitudinum heliocentricarum $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ in tribus hypothesibus inventarum producit
\[
\begin{array}{ll}
a=-0.0492,&b=+0.2087\\
a^{\prime}=+0.0212,&b^{\prime}=+0.0745\\
a^{\prime\prime}=+0.0317,&b^{\prime\prime}=+0.0042\\
a^{\prime\prime\prime}=-0.0112,&b^{\prime\prime\prime}=+0.0223
\end{array}
\]
Habentur itaque quatuor aequationes
\[
\begin{gathered}
+62^{\prime\prime}48-0.1744\mathrm d\AscendingNode+1.1957\mathrm di=0\\
+9.49+0.3578\mathrm d\AscendingNode-0.8172\mathrm di=0\\
-46.79-0.3292\mathrm d\AscendingNode-0.8685\mathrm di=0\\
-25.55-0.6915\mathrm d\AscendingNode+0.2034\mathrm di=0
\end{gathered}
\]
e quibus per principium quadratorum minimorum deducitur
\[
\begin{aligned}
\mathrm d\AscendingNode&=-54^{\prime\prime}41\\
\mathrm di&=-42.06
\end{aligned}
\]
ita ut habeatur
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}l@{\quad}r@{}}
\makebox[.69\linewidth][l]{longitudo nodi ascendentis pro initio anni 1803,}&$172^{0}\,27^{\prime}\,52^{\prime\prime}39$\\
\makebox[.69\linewidth][l]{inclinatio orbitae\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$34\quad36\quad49.44$
\end{tabular}
\end{center}

Elementa reliqua vel per comparationem eorum, quae in singulis tribus hypothesibus prodierunt, erui, vel quod accuratius est, per calculum novum longitudinum in orbita atque repetitionem operationum in art. 5 explicatarum determinari poterunt. Methodus prima suppeditat
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}l@{\quad}r@{}}
\makebox[.69\linewidth][l]{longitudinem perihelii 1803\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$120^{0}\,58^{\prime}\,3^{\prime\prime}86$\\
\makebox[.69\linewidth][l]{angulum $\varphi$\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$14\quad9\quad36.25$\\
\makebox[.69\linewidth][l]{longitudinem mediam in oppositione prima\hfill .\hspace{.76em}.}&$89\quad20\quad32.08$\\
\makebox[.69\linewidth][l]{motum medium diurnum sidereum\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$770^{\prime\prime}7899$\\
\makebox[.69\linewidth][l]{logarithmum semiaxis maioris.\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em},\hspace{.76em}.\hspace{.76em}.}&$0.4420471$
\end{tabular}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{20}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 15}}\par\nobreak\medskip
\fontsize{10.4}{12.45}\selectfont
Per methodum alteram invenitur
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}l@{\quad}r@{}}
\makebox[.69\linewidth][l]{longitudo perihelii 1803\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$120^{0}\,58^{\prime}\,4^{\prime\prime}81$\\
\makebox[.69\linewidth][l]{angulus $\varphi$\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$14\quad9\quad36.63$\\
\makebox[.69\linewidth][l]{longitudo media in oppositione prima\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$89\quad20\quad31.81$\\
\makebox[.69\linewidth][l]{motus medius diurnus sidereus\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$770^{\prime\prime}7893$\\
\makebox[.69\linewidth][l]{logarithmus semiaxis maioris\hfill .\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$0.4420473$
\end{tabular}
\end{center}
Cum his elementis conveniunt ea, quae supra (art. 3) tradidi.
\Article{9}
Quantumvis magnae sint perturbationes, quas Pallas a reliquis planetis patitur, tamen, experientia teste, elementa elliptica quatuor oppositionibus adaptata planetae motui intra integrum hoc tempus satis bene satisfaciunt: quin adeo etiam a motu antecedente ac consequente, nisi intervallum temporis nimium assumatur, parum differunt, ita ut e. g. elementa secunda in art. 3 tradita, in oppositione anni 1803 tribus, in oppositione anni 1809 quinque minutis primis a longitudine heliocentrica observata discrepaverint. Quae quum ita sint, ad construendam ephemeridem pro motu planetae futuro semper commodissimum mihi videtur elementis pure ellipticis uti, quae e quatuor oppositionibus proxime antecedentibus derivata erant, siquidem multitudo aequationum a perturbationibus oriundarum tanta certo evasura est, ut computus vel unius loci heliocentrici planetae tantum non aeque operosus evadere debeat, ac calculus elementorum ellipticorum per praecepta supra tradita. Ita locum planetae geocentricum salvo errore paucorum minutorum primorum tuto semper praedicere licebit, quae praecisio ad inveniendum planetam sufficit.
\Article{10}
Attamen postulat scientiae dignitas, ut consensui stabiliori prospiciatur, quem antequam perturbationes in calculum introducantur obtineri non posse manifestum est. Praematurus fuisset, meo quidem iudicio, calculus tam prolixus taediique plenus, quamdiu observationum copia tempus nimis exiguum complectebatur, perturbationesque a planetis reliquis oriundae vix se manifestabant. Nunc vero, ubi motus ellipticus non amplius sufficit, ad omnia loca observata inter se concilianda, tempus adesse videtur, ubi de theoria accuratiori cogitari potest. Quo pacto calculum perturbationum, quas Pallas patitur praesertim a Iove,
\par\clearpage
\normalsize
\thispagestyle{empty}
\noindent\SourceLeaf{21}%
\makebox[12mm][l]{{\large\bfseries 16}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent commodissime atque exactissime absolvendum censeam, quum methodis pro aliis planetis adhibitis propter nimiam excentricitatem atque inclinationem vix ac ne vix quidem uti liceat, mox alio loco fusius explicabo: de elementis autem ellipticis, quae maxime idonea videantur, ut calculus perturbationum ipsis superstruatur, in sequentibus adhuc agam. Eruenda scilicet mihi propono elementa elliptica, quae non his vel illis oppositionibus exacte, sed omnibus, quae hactenus observatae sunt, quam proxime satisfaciant. Methodum quidem, per quam tale negotium exsequi liceat, iam in Theoria Motus Corporum Coelestium art. 187 succincte descripsi: sed quum non solum ea, quae illic generaliter tractavi, in casu speciali, ubi loca observata sunt oppositiones, quaedam compendia admittant, sed etiam quaedam artificia practica, per quae applicationem methodi quadratorum minimorum faciliorem reddere iamdudum solitus sum, in opere illo desiderentur, astronomis haud ingratum fore spero, si hosce calculos aliquanto fusius hic tradidero. Quum totum negotium versetur in determinatione \textit{correctionum} elementis approximatis, quae ab omnibus locis observatis haud multum aberrare supponuntur, adiiciendarum, totus labor a duobus momentis pendebit: primo scilicet formari debent aequationes lineares, quas singula loca observata suppeditant, dein ex his aequationibus valores incognitarum maxime idonei sunt eruendi.
\Article{11}
Sit secundum elementa approximata
\begin{description}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[$L$] longitudo media planetae pro epocha arbitraria
\item[$t$] numerus dierum inde ab epocha usque ad momentum observationis elapsorum
\item[$\MeanMotionGlyph$] motus medius diurnus sidereus in minutis secundis
\item[$\Pi$] longitudo perihelii
\item[$e=\sin\varphi$] excentricitas
\item[$a$] semiaxis maior
\item[$r$] radius vector
\item[$v$] anomalia vera
\item[$E$] anomalia excentrica
\item[$\AscendingNode$] longitudo nodi ascendentis
\item[$i$] inclinatio orbitae
\item[$u$] argumentum latitudinis
\item[$\lambda$] longitudo heliocentrica

\end{description}
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{6pt}
\setlength{\belowdisplayshortskip}{6pt}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries #2}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\GaussNewcommand{\GaussVIOpposition}[4]{%
  \par
  {\fontsize{10}{11.8}\selectfont
   \noindent\makebox[#1\linewidth][l]{#2}\enspace\({}=#3\),\par\nobreak
   \noindent\makebox[#1\linewidth][r]{latitudo geocentrica}\enspace\({}=#4\):\par}%
  \nobreak
}
\noindent\SourceLeaf{22}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 17}}\par\nobreak\smallskip
\begin{description}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[$\gamma$] latitudo heliocentrica
\item[$\beta$] latitudo geocentrica
\item[$R$] distantia terrae a Sole.
\end{description}
Ex observatione autem suppono esse
\begin{description}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[$\alpha$] longitudinem heliocentricam
\item[$\varbeta$] latitudinem geocentricam.
\end{description}
Denique per $\mathrm dL$, $\mathrm d\MeanMotionGlyph$, $\mathrm d\Pi$ etc. denoto correctiones quantitatum $L$, $\MeanMotionGlyph$, $\Pi$ etc. Fit itaque $\mathrm dL+t\mathrm d\MeanMotionGlyph$ correctio longitudinis mediae,
$\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi$ correctio anomaliae mediae,
adeoque per art. 15, 16 Theoriae Motus Corp. Coel.
\[
\begin{aligned}
\mathrm dv&=\frac{aa\cos\varphi}{rr}(\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi)+\frac{aa}{rr}(2-e\cos E-ee)\sin E\mathrm d\varphi\\
\mathrm dr&=\frac ra\mathrm da+a\operatorname{tang}\varphi\sin v(\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi)-a\cos\varphi\cos v\mathrm d\varphi
\end{aligned}
\]
Porro fit correctio argumenti latitudinis $\mathrm du=\mathrm dv+\mathrm d\Pi-\mathrm d\AscendingNode$,
atque per art. 52 Theoriae Motus C. C. correctio longitudinis heliocentricae:
\[
\mathrm d\lambda=\mathrm d\AscendingNode-\operatorname{tang}\gamma\cos(\lambda-\AscendingNode)\mathrm di+\frac{\cos i}{\cos\gamma^2}\mathrm du
\]
Hinc colligitur
\[
\begin{aligned}
\mathrm d\lambda={}&\frac{aa\cos\varphi\cos i}{rr\cos\gamma^2}\mathrm dL\\
&+\frac{taa\cos\varphi\cos i}{rr\cos\gamma^2}\mathrm d\MeanMotionGlyph\\
&+\left(\frac{\cos i}{\cos\gamma^2}-\frac{aa\cos\varphi\cos i}{rr\cos\gamma^2}\right)\mathrm d\Pi\\
&+\frac{aa\cos i}{rr\cos\gamma^2}(2-e\cos E-ee)\sin E\mathrm d\varphi\\
&+\left(1-\frac{\cos i}{\cos\gamma^2}\right)\mathrm d\AscendingNode\\
&-\operatorname{tang}\gamma\cos(\lambda-\AscendingNode)\mathrm di
\end{aligned}
\]
Porro quum habeatur
\[
\begin{aligned}
a^{\frac32}\MeanMotionGlyph&=\mathrm{Const.}\\
r\sin(\beta-\gamma)&=R\sin\beta\\
\operatorname{tang}\gamma&=\operatorname{tang}i\sin(\alpha-\AscendingNode)
\end{aligned}
\]
fit per differentiationem
\par\GaussVIGathering{VI.}{3}
\par\clearpage
\noindent\SourceLeaf{23}%
\makebox[12mm][l]{{\large\bfseries 18}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\jot}{1.25pt}
\setlength{\abovedisplayskip}{4.2pt}
\setlength{\belowdisplayskip}{4.2pt}
\setlength{\abovedisplayshortskip}{4.2pt}
\setlength{\belowdisplayshortskip}{4.2pt}
\[
\begin{gathered}
\frac{\mathrm da}{a}=-\frac{2\mathrm d\MeanMotionGlyph}{3\MeanMotionGlyph}\\[1.5pt]
\frac{\mathrm dr}{r}+\operatorname{cotang}(\varbeta-\gamma).(\mathrm d\beta-\mathrm d\gamma)=\operatorname{cotg}\beta\mathrm d\beta,\quad\text{sive}\\[1.5pt]
\mathrm d\beta=\frac{\sin\beta\cos(\beta-\gamma)}{\sin\gamma}\mathrm d\gamma-\frac{\sin\beta\sin(\beta-\gamma)}{r\sin\gamma}\mathrm dr\\[1.5pt]
\mathrm d\gamma=\frac{\sin2\gamma}{\sin2i}\mathrm di-\tfrac12\sin2\gamma\operatorname{cotang}(\alpha-\AscendingNode)\mathrm d\AscendingNode
\end{gathered}
\]
unde adhibito valore ipsius $\mathrm dr$ supra evoluto colligitur
\[
\begin{aligned}
\mathrm d\beta={}&-\frac{a\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\mathrm dL\\
&+\left\{\frac{2\sin\beta\sin(\beta-\gamma)}{3\MeanMotionGlyph\sin\gamma}-\frac{at\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\right\}\mathrm d\MeanMotionGlyph\\
&+\frac{a\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\mathrm d\Pi\\
&+\frac{a\sin\beta\sin(\beta-\gamma)\cos\varphi\cos v}{r\sin\gamma}\mathrm d\varphi\\
&+\frac{2\sin\beta\cos(\beta-\gamma)\cos\gamma}{\sin2i}\mathrm di\\
&-\sin\beta\cos(\beta-\gamma)\cos\gamma\operatorname{cotang}(\alpha-\AscendingNode)\mathrm d\AscendingNode
\end{aligned}
\]
Hinc valores longitudinis heliocentricae atque latitudinis geocentricae fiunt ex valoribus correctis elementorum $\lambda+\mathrm d\lambda$, $\beta+\mathrm d\beta$, adeoque quaevis oppositio suppeditat binas aequationes
\[
\begin{aligned}
\alpha&=\lambda+\mathrm d\lambda\\
\varbeta&=\beta+\mathrm d\beta
\end{aligned}
\]
\Article{12}
Applicando haecce praecepta ad sex oppositiones Palladis in art. 2 traditas,
si calculum secundo elementorum systemati in art. 3 delineato superstruimus, sequentes duodecim aequationes obtinemus:

\GaussVIOpposition{.755}{Ex oppositione \textit{prima}, ubi longitudo computata inventa est}{277^{0}\,36^{\prime}\,20^{\prime\prime}07}{+46^{0}\,26^{\prime}\,29^{\prime\prime}19}
\[
\begin{aligned}
0={}&-183^{\prime\prime}93+0.79363\mathrm dL+143.66\mathrm d\MeanMotionGlyph+0.39493\mathrm d\Pi+0.95920\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.18856\mathrm d\AscendingNode+0.17387\mathrm di\\[1.5pt]
0={}&-6^{\prime\prime}81-0.02658\mathrm dL+46.71\mathrm d\MeanMotionGlyph+0.02658\mathrm d\Pi-0.20858\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.15946\mathrm d\AscendingNode+1.25782\mathrm di
\end{aligned}
\]
\par\endgroup
\par\clearpage
\noindent\SourceLeaf{24}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 19}}\par\nobreak\smallskip
\begingroup
\fontsize{10.1}{11.5}\selectfont
\setlength{\jot}{1.15pt}
\setlength{\abovedisplayskip}{4.1pt}
\setlength{\belowdisplayskip}{4.1pt}
\setlength{\abovedisplayshortskip}{4.1pt}
\setlength{\belowdisplayshortskip}{4.1pt}
\GaussVIOpposition{.65}{Ex oppositione \textit{secunda}, ubi longitudo computata}{337^{0}\,0^{\prime}\,36^{\prime\prime}04}{+15^{0}\,1^{\prime}\,46^{\prime\prime}71}
\[
\begin{aligned}
0={}&-0^{\prime\prime}06+0.58880\mathrm dL+358.12\mathrm d\MeanMotionGlyph+0.26208\mathrm d\Pi-0.85234\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.14912\mathrm d\AscendingNode+0.17775\mathrm di\\[1.4pt]
0={}&-3^{\prime\prime}09+0.01318\mathrm dL+28.39\mathrm d\MeanMotionGlyph-0.01318\mathrm d\Pi-0.07861\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.91704\mathrm d\AscendingNode+0.54365\mathrm di
\end{aligned}
\]
\GaussVIOpposition{.65}{Ex oppositione \textit{tertia}, ubi longitudo computata}{67^{0}\,20^{\prime}\,42^{\prime\prime}88}{-54^{0}\,31^{\prime}\,3^{\prime\prime}88}
\[
\begin{aligned}
0={}&-0^{\prime\prime}02+1.73436\mathrm dL+1846.17\mathrm d\MeanMotionGlyph-0.54603\mathrm d\Pi-2.05662\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.18833\mathrm d\AscendingNode-0.17445\mathrm di\\[1.4pt]
0={}&-8^{\prime\prime}98-0.12606\mathrm dL-227.42\mathrm d\MeanMotionGlyph+0.12606\mathrm d\Pi-0.38939\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.17176\mathrm d\AscendingNode-1.35441\mathrm di
\end{aligned}
\]
\GaussVIOpposition{.65}{Ex oppositione \textit{quarta}, ubi longitudo computata}{223^{0}\,37^{\prime}\,25^{\prime\prime}39}{+42^{0}\,11^{\prime}\,28^{\prime\prime}07}
\[
\begin{aligned}
0={}&-2^{\prime\prime}31+0.99584\mathrm dL+1579.03\mathrm d\MeanMotionGlyph+0.06456\mathrm d\Pi+1.99545\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.06040\mathrm d\AscendingNode-0.33750\mathrm di\\[1.4pt]
0={}&+2^{\prime\prime}47-0.08089\mathrm dL-67.22\mathrm d\MeanMotionGlyph+0.08089\mathrm d\Pi-0.09970\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.46359\mathrm d\AscendingNode+1.22803\mathrm di
\end{aligned}
\]
\GaussVIOpposition{.65}{Ex oppositione \textit{quinta}, ubi longitudo computata}{304^{0}\,2^{\prime}\,59^{\prime\prime}71}{+37^{0}\,44^{\prime}\,31^{\prime\prime}82}
\[
\begin{aligned}
0={}&+0^{\prime\prime}01+0.65311\mathrm dL+1329.09\mathrm d\MeanMotionGlyph+0.38994\mathrm d\Pi-0.08439\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.04305\mathrm d\AscendingNode+0.34268\mathrm di\\[1.4pt]
0={}&+38^{\prime\prime}12-0.00218\mathrm dL+38.47\mathrm d\MeanMotionGlyph+0.00218\mathrm d\Pi-0.18710\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.47301\mathrm d\AscendingNode-1.14371\mathrm di
\end{aligned}
\]
\GaussVIOpposition{.65}{Ex oppositione \textit{sexta}, ubi longitudo computata}{359^{0}\,34^{\prime}\,46^{\prime\prime}67}{-7^{0}\,20^{\prime}\,12^{\prime\prime}13}
\[
\begin{aligned}
0={}&-317^{\prime\prime}73+0.69957\mathrm dL+1719.32\mathrm d\MeanMotionGlyph+0.12913\mathrm d\Pi-1.38787\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.17130\mathrm d\AscendingNode-0.08360\mathrm di\\[1.4pt]
0={}&+117^{\prime\prime}97-0.01315\mathrm dL-43.84\mathrm d\MeanMotionGlyph+0.01315\mathrm d\Pi+0.02929\mathrm d\varphi\\
&\hspace{.11\linewidth}+1.02138\mathrm d\AscendingNode-0.27187\mathrm di
\end{aligned}
\]
Sed ex his duodecim aequationibus decimam omnino reiiciemus, quum latitudo geocentrica observata nimis incerta sit.
\par\endgroup
\par\GaussVIGathering{}{3\textsuperscript{*}}
\par\clearpage
\noindent\SourceLeaf{25}%
\makebox[12mm][l]{{\large\bfseries 20}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\Article{13}
Quum sex incognitas $\mathrm dL$, $\mathrm d\MeanMotionGlyph$ etc. ita determinare non liceat, ut omnibus undecim aequationibus exacte satisfiat, i. e. ut singulae incognitarum functiones quae sunt ad dextram simul fiant $=0$, valores eos eruemus, per quos functionum harum quadrata summam quam minimam efficiant. Facile quidem perspicitur, si generaliter functiones lineares incognitarum $p$, $q$, $r$, $s$ etc. propositae sint hae
\[
\begin{aligned}
n+ap+bq+cr+ds+\text{etc.}&=w\\
n^{\prime}+a^{\prime}p+b^{\prime}q+c^{\prime}r+d^{\prime}s+\text{etc.}&=w^{\prime}\\
n^{\prime\prime}+a^{\prime\prime}p+b^{\prime\prime}q+c^{\prime\prime}r+d^{\prime\prime}s+\text{etc.}&=w^{\prime\prime}\\
n^{\prime\prime\prime}+a^{\prime\prime\prime}p+b^{\prime\prime\prime}q+c^{\prime\prime\prime}r+d^{\prime\prime\prime}s+\text{etc.}&=w^{\prime\prime\prime}
\end{aligned}
\]
etc., aequationes conditionales, ut $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+w^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}=\Omega$ fiat minimum, esse hasce
\[
\begin{aligned}
aw+a^{\prime}w^{\prime}+a^{\prime\prime}w^{\prime\prime}+a^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
bw+b^{\prime}w^{\prime}+b^{\prime\prime}w^{\prime\prime}+b^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
cw+c^{\prime}w^{\prime}+c^{\prime\prime}w^{\prime\prime}+c^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
dw+d^{\prime}w^{\prime}+d^{\prime\prime}w^{\prime\prime}+d^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
\text{etc.\quad sive}&
\end{aligned}
\]
designando brevitatis causa
\[
\begin{array}{ll}
an+a^{\prime}n^{\prime}+a^{\prime\prime}n^{\prime\prime}+a^{\prime\prime\prime}n^{\prime\prime\prime}+\text{etc.}&\text{per }[an]\\
aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+a^{\prime\prime\prime}a^{\prime\prime\prime}+\text{etc.}&\text{per }[aa]\\
ab+a^{\prime}b^{\prime}+a^{\prime\prime}b^{\prime\prime}+a^{\prime\prime\prime}b^{\prime\prime\prime}+\text{etc.}&\text{per }[ab]\\
\text{etc.}&\\
bb+b^{\prime}b^{\prime}+b^{\prime\prime}b^{\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}+\text{etc.}&\text{per }[bb]\\
bc+b^{\prime}c^{\prime}+b^{\prime\prime}c^{\prime\prime}+b^{\prime\prime\prime}c^{\prime\prime\prime}+\text{etc.}&\text{per }[bc]\\
\text{etc. etc.}&
\end{array}
\]
$p$, $q$, $r$, $s$ etc. determinari debere per eliminationem ex aequationibus
\[
\begin{aligned}{}
{[an]}+[aa]p+[ab]q+[ac]r+[ad]s+\text{etc.}&=0\\
{[bn]}+[ab]p+[bb]q+[bc]r+[bd]s+\text{etc.}&=0\\
{[cn]}+[ac]p+[bc]q+[cc]r+[cd]s+\text{etc.}&=0\\
{[dn]}+[ad]p+[bd]q+[cd]r+[dd]s+\text{etc.}&=0\\
\text{etc.}&
\end{aligned}
\]
\par\clearpage
\noindent\SourceLeaf{26}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 21}}\par\nobreak\smallskip
\begingroup
\fontsize{9.65}{11.2}\selectfont
\setlength{\jot}{1.15pt}
\setlength{\abovedisplayskip}{3.8pt}
\setlength{\belowdisplayskip}{3.8pt}
\setlength{\abovedisplayshortskip}{3.8pt}
\setlength{\belowdisplayshortskip}{3.8pt}
\noindent Attamen quoties multitudo incognitarum $p$, $q$, $r$, $s$ etc. paullo maior est, eliminatio laborem velde prolixum atque taediosum requirit, quem sequenti modo notabiliter contrahere licet. Praeter coëfficientes $[an]$, $[aa]$, $[ab]$ etc. (quorum multitudo fit $=\tfrac12(ii+3i)$, si multitudo incognitarum $=i$), etiam hunc computatum suppono $nn+n^{\prime}n^{\prime}+n^{\prime\prime}n^{\prime\prime}+n^{\prime\prime\prime}n^{\prime\prime\prime}+\text{etc.}=[nn]$, perspicieturque facile fieri
\[
\begin{aligned}
\Omega={}&[nn]+2[an]p+2[bn]q+2[cn]r+2[dn]s+\text{etc.}\\
&+[aa]pp+2[ab]pq+2[ac]pr+2[ad]ps+\text{etc.}\\
&\qquad+[bb]qq+2[bc]qr+2[bd]qs+\text{etc.}\\
&\qquad\qquad+[cc]rr+2[cd]rs+\text{etc.}\\
&\qquad\qquad\qquad+[dd]ss+\text{etc.}\\
&\qquad\qquad\qquad\qquad\text{etc.}
\end{aligned}
\]
Designando itaque
\[
{[an]}+[aa]p+[ab]q+[ac]r+[ad]s+\text{etc.}\quad\text{per}\quad A
\]
patet, singulas partes ipsius $\dfrac{A^2}{[aa]}$, quae factorem $p$ involvunt, in $\Omega$ contineri, adeoque $\Omega-\dfrac{A^2}{[aa]}$ esse functionem a $p$ liberam. Quare statuendo
\[
\begin{aligned}{}
{[nn]}-\frac{[an]^2}{[aa]}&=[nn,1]\\
{[bn]}-\frac{[an].[ab]}{[aa]}&=[bn,1]\\
{[cn]}-\frac{[an].[ac]}{[aa]}&=[cn,1]\\
{[dn]}-\frac{[an].[ad]}{[aa]}&=[dn,1]\quad\text{etc.}\\
{[bb]}-\frac{[ab]^2}{[aa]}&=[bb,1]\\
{[bc]}-\frac{[ab].[ac]}{[aa]}&=[bc,1]\\
{[bd]}-\frac{[ab].[ad]}{[aa]}&=[bd,1]\quad\text{etc. etc.: erit}
\end{aligned}
\]
\[
\begin{aligned}
\Omega-\frac{A^2}{[aa]}={}&[nn,1]+2[bn,1]q+2[cn,1]r+2[dn,1]s+\text{etc.}\\
&+[bb,1]qq+2[bc,1]qr+2[bd,1]qs+\text{etc.}\\
&\qquad+[cc,1]rr+2[cd,1]rs+\text{etc.}\\
&\qquad\qquad+[dd,1]ss+\text{etc.}\\
&\qquad\qquad\qquad\text{etc.}
\end{aligned}
\]
quam functionem designabimus per $\Omega^{\prime}$.

\par\endgroup
\par\clearpage
\noindent\SourceLeaf{27}%
\makebox[12mm][l]{{\large\bfseries 22}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DISQUISITIO\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
Similimodo ponendo
\[
{[bn,1]}+[bb,1]q+[bc,1]r+[bd,1]s+\text{etc.}=B
\]
erit $\Omega^{\prime}-\dfrac{B^2}{[bb,1]}$ functio a $q$ libera, quam statuemus $=\Omega^{\prime\prime}$. Eodem modo faciemus
\[
\begin{aligned}{}
{[nn,1]}-\frac{[bn,1]^2}{[bb,1]}&=[nn,2]\\
{[cn,1]}-\frac{[bn,1].[bc,1]}{[bb,1]}&=[cn,2]\\
{[cc,1]}-\frac{[bc,1]^2}{[bb,1]}&=[cc,2]\\
\text{etc. etc.\quad atque}&
\end{aligned}
\]
\[
{[cn,2]}+[cc,2]r+[cd,2]s+\text{etc.}=C
\]
unde $\Omega^{\prime\prime}-\dfrac{C^2}{[cc,2]}$ erit functio ab $r$ quoque libera. Eodem modo progrediemur, usquedum in progressione $\Omega$, $\Omega^{\prime}$, $\Omega^{\prime\prime}$ etc. ad terminum ab omnibus incognitis liberum pervenerimus, qui erit $[nn,\mu]$, si multitudo incognitarum $p$, $q$, $r$, $s$ etc. denotatur per $\mu$. Habemus itaque
\[
\Omega=\frac{A^2}{[aa]}+\frac{B^2}{[bb,1]}+\frac{C^2}{[cc,2]}+\frac{D^2}{[dd,3]}+\text{etc.}+[nn,\mu]
\]
Iam quum $\Omega=ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}\text{ etc.}$ natura sua valorem negativum obtinere non possit, facile demonstratur, divisores $[aa]$, $[bb,1]$, $[cc,2]$, $[dd,3]$ etc. necessario \textit{positivos} evadere debere (brevitatis tamen gratia hanc demonstrationem fusius hic non exsequor). Hinc vero sponte sequitur, valorem minimum ipsius $\Omega$ prodire, si fiat $A=0$, $B=0$, $C=0$, $D=0$ etc. Ex his itaque $(\mu)$ aequationibus incognitae $p$, $q$, $r$, $s$ etc. determinari debebunt, quod ordine inverso facillime effici poterit, quum manifesto ultima aequatio unicam incognitam implicet, penultima duas et sic porro. Simul haec methodus eo nomine se commendat, quod valor minimus aggregati $\Omega$ sponte inde innotescit, quippe qui manifesto est $=[nn,\mu]$.
\Article{14}
Applicemus iam haecce praecepta ad exemplum nostrum, ubi $p$, $q$, $r$, $s$ etc. sunt $\mathrm dL$, $\mathrm d\MeanMotionGlyph$, $\mathrm d\Pi$, $\mathrm d\varphi$, $\mathrm d\AscendingNode$, $\mathrm di$. Calculo accurate absoluto hosce valores numericos inveni:
\par\clearpage
\noindent\SourceLeaf{28}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 23}}\par\nobreak\smallskip
{\fontsize{9}{11}\selectfont
\[

\end{array}
\]
}
Habemus itaque ad determinationem incognitarum sex aequationes sequentes:
\[
\begin{aligned}
0={}&+17^{\prime\prime}11+5.42383\mathrm di\\
0={}&+75^{\prime\prime}23+2.22346\mathrm d\AscendingNode-0.37766\mathrm di\\
0={}&+25^{\prime\prime}66+9.29213\mathrm d\varphi-0.36175\mathrm d\AscendingNode-0.57384\mathrm di\\
0={}&-115^{\prime\prime}81+0.71612\mathrm d\Pi+1.11063\mathrm d\varphi-0.06392\mathrm d\AscendingNode+0.25868\mathrm di\\
0={}&-13854^{\prime\prime}+2458225\mathrm d\MeanMotionGlyph+62.13\mathrm d\Pi-510.58\mathrm d\varphi+213{,}84\mathrm d\AscendingNode\\
&\phantom{-13854^{\prime\prime}+2458225\mathrm d\MeanMotionGlyph+62.13\mathrm d\Pi-510.58\mathrm d\varphi}+73.45\mathrm di\\[4pt]
0={}&-371^{\prime\prime}09+5.91569\mathrm dL+7203.91\mathrm d\MeanMotionGlyph-0.09344\mathrm d\Pi-2.28516\mathrm d\varphi\\
&\phantom{-371^{\prime\prime}09+5.91569\mathrm dL+7203.91\mathrm d\MeanMotionGlyph}-0.34664\mathrm d\AscendingNode-0.18194\mathrm di
\end{aligned}
\]
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{29}%
\makebox[12mm][l]{{\large\bfseries 24}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.05}{10}\selectfont\bfseries DISQUISITIO DE ELEMENTIS ELLIPTICIS PALLADIS ETC.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent unde deducitur
\[
\begin{aligned}
\mathrm di&=-3^{\prime\prime}15\\
\mathrm d\AscendingNode&=-34^{\prime\prime}37\\
\mathrm d\varphi&=-4^{\prime\prime}29\\
\mathrm d\Pi&=+166^{\prime\prime}44\\
\mathrm d\MeanMotionGlyph&=+0^{\prime\prime}054335\\
\mathrm dL&=-3^{\prime\prime}06
\end{aligned}
\]

Elementa itaque elliptica correcta, quae omnibus sex oppositionibus quam proxime satisfaciunt, haec sunt:
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}l@{\hspace{3pt}}r@{}}
\makebox[.79\linewidth][l]{Epocha longitudinis mediae 1803, ad meridianum Gottingensem}&$221^{0}\,34^{\prime}\,53^{\prime\prime}64$\\
\makebox[.79\linewidth][l]{Motus medius tropicus diurnus\hfill .\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.}&$770^{\prime\prime}5010$\\
\makebox[.79\linewidth][l]{Longitudo perihelii 1803\hfill .\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.}&$121^{0}\,8^{\prime}\,8^{\prime\prime}54$\\
\makebox[.79\linewidth][l]{Longitudo nodi ascendentis 1803\hfill .\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.}&$172\quad28\quad12.43$\\
\makebox[.79\linewidth][l]{Inclinatio orbitae\hfill .\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.}&$34\quad37\quad28.35$\\
\makebox[.79\linewidth][l]{Excentricitas $=\sin14^{0}\,9^{\prime}\,59^{\prime\prime}79$\hfill .\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.}&$0.2447424$\\
\makebox[.79\linewidth][l]{Logarithmus semiaxis maioris\hfill .\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.\hspace{.88em}.}&$0.4422071$
\end{tabular}
\end{center}
\Article{15}
Substitutis valoribus correctionum $\mathrm dL$, $\mathrm d\MeanMotionGlyph$ etc., quos modo invenimus, in duodecim aequationibus art. 12, differentias sequentes inter valores longitudinum heliocentricarum atque latitudinum geocentricarum observatos atque computatos obtinemus:
\GaussNewcommand{\GaussVIPalladisDifference}[2]{%
  \makebox[11pt][c]{$#1$}\makebox[39pt][r]{$#2$}%
}
\begin{center}\begin{tabular}{c|c|c}
in oppositione&\multicolumn{2}{c}{differentia}\\
anni&\multicolumn{1}{c|}{longitudinis}&\multicolumn{1}{c}{latitudinis}\\\hline
1803&\GaussVIPalladisDifference{-}{111^{\prime\prime}00}&\GaussVIPalladisDifference{-}{8^{\prime\prime}31}\\
1804&\GaussVIPalladisDifference{+}{59.18}&\GaussVIPalladisDifference{-}{36.67}\\
1805&\GaussVIPalladisDifference{+}{19.92}&\GaussVIPalladisDifference{+}{0.07}\\
1807&\GaussVIPalladisDifference{+}{85.77}&\GaussVIPalladisDifference{+}{25.01}\\
1808&\GaussVIPalladisDifference{+}{135.88}&\GaussVIPalladisDifference{+}{28.72}\\
1809&\GaussVIPalladisDifference{-}{216.54}&\GaussVIPalladisDifference{+}{83.01}
\end{tabular}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\fancypagestyle{gaussVICometTitleGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries 4}\hspace*{.18\textwidth}}}%
}
\SourceLeaf{30}
\pdfbookmark[0]{Observationes Cometae secundi A. MDCCCXIII. Titulus}{orig-cometa1813-title}\hypertarget{orig-cometa1813-title}{}\zlabel{orig-cometa1813-title}
\vspace*{.185\textheight}
{\centering
{\Large OBSERVATIONES\par}
\vspace{9pt}
{\fontsize{16}{19}\selectfont COMETAE SECUNDI A. MDCCCXIII\par}
\vspace{9pt}
{\large IN OBSERVATORIO GOTTINGENSI FACTAE\par}
\vspace{10pt}
{\small ADIECTIS\par}
\vspace{8pt}
{\small NONNULLIS ADNOTATIONIBUS CIRCA CALCULUM ORBITARUM\par
PARABOLICARUM\par}
\vspace{37pt}
{\small\leavevmode
\pdfliteral direct{/Span << /ActualText (AUCTORE) >> BDC}%
\textls[260]{AUCTORE}%
\pdfliteral direct{EMC}\par}
\vspace{29pt}
{\large CAROLO FRIDERICO GAUSS\par}
\vspace{27pt}
{\small SOCIETATI REGIAE SC. EXHIBITAE D. X. SEPT. MDCCCXIII.\par}
}
\vfill
\centerline{\rule{.62\linewidth}{.3pt}}\smallskip
{\centering\fontsize{8.9}{11}\selectfont
Commentationes societatis regiae scientiarum Gottingensis recentiores.\enspace Vol.~\textsc{ii}.\par
Gottingae \textsc{mdcccxiii}.\par}
\smallskip\centerline{\rule{.62\linewidth}{.3pt}}\medskip
\thispagestyle{gaussVICometTitleGathering}
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{31}\null\par
\clearpage

\fancyhead[L]{\small OBSERVATIONES COMETAE SECUNDI A. MDCCCXIII}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-cometae-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{32}%
\pdfbookmark[0]{Observationes Cometae secundi A. MDCCCXIII}{orig-cometae}\hypertarget{orig-cometae}{}\zlabel{orig-cometae}\par
\vspace*{.15\textheight}
\noindent\makebox[\linewidth][c]{%
  \parbox{\linewidth}{\centering\bfseries
    {\fontsize{10}{12}\selectfont\textls[70]{OBSERVATIONES}}\par\smallskip
    {\fontsize{12.5}{15}\selectfont\textls[60]{COMETAE SECUNDI A. MDCCCXIII}}\par\smallskip
    {\fontsize{8.5}{11}\selectfont IN OBSERVATORIO GOTTINGENSI FACTAE}\par\smallskip
    {\fontsize{8}{10}\selectfont ADIECTIS}\par\smallskip
    {\fontsize{7.2}{9}\selectfont NONNULLIS ADNOTATIONIBUS CIRCA CALCULUM ORBITARUM PARABOLICARUM.}\par
    \vspace{.025\linewidth}
    \rule{.09\linewidth}{.3pt}\par
  }%
}\par\nobreak\medskip
\indent Cometam a collega amicissimo cl. \textsc{Harding} d. 3 Aprilis huius anni in constellatione Tauri Poniatovii detectum ipse in specula nostra observare coepi inde a d. 7 Aprilis. Ecce determinationes, quas ope micrometri circularis telescopio decempedali adaptati obtinere licuit:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&T. med. Gott.&Asc. R. app.&\multicolumn{2}{c}{Declin. app.}\\\hline
Apr. 7&$13^{\mathrm h}\;12^{\mathrm m}\;2^{\mathrm s}$&$271^{0}\;7^{\prime}\;19^{\prime\prime}3$&$5^{0}\;34^{\prime}\;36^{\prime\prime}7$&Bor.\\
9&$13\;35\;40$&$270\;10\;33.5$&$4\;11\;3.4$&—\\
11&$13\;17\;43$&$269\;1\;19.9$&$2\;33\;0.7$&—\\
14&$13\;7\;36$&$266\;44\;5.5$&$0\;33\;0.8$&Austr.\\
21&$14\;23\;0$&$256\;39\;19.3$&$12\;57\;56.0$&—
\end{tabular}\end{center}

Postea ad quadrantem muralem a clar. \textsc{Harding} observationes factae sunt hae:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
Apr. 21&$15^{\mathrm h}\;7^{\mathrm m}\;21^{\mathrm s}$&$256^{0}\;34^{\prime}\;19^{\prime\prime}6$&$13^{0}\;2^{\prime}\;26^{\prime\prime}5$&Austr.\\
24&$14\;22\;50$&$248\;23\;21$&$21\;45\;2$&\\
25&$14\;4\;21$&$244\;44\;42$&$25\;10\;42$&
\end{tabular}\end{center}

D. 24 et 25 Aprilis cometa nudis quoque oculis valde conspicuus fuit. Noctibus insequentibus coelum nubibus tectum, moxque rapidus cometae ad austrum descensus finem observationibus imposuit.

\par\GaussVIGathering{}{4\textsuperscript{*}}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{33}%
\makebox[12mm][l]{{\large\bfseries 28}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries OBSERVATIONES\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\indent Superfluum videtur, hocce loco elementa parabolica repetere, quae statim ab initio e tribus primis observationibus ipse deduxeram. Etenim horum accuratius expoliendorum curam demandavi calculatori valde exercitato atque perito, Doctori \textsc{Gerling}, cui sequentia elementa correcta debemus, cunctis observationibus tum nostris tum iis quas transmiserat clar. \textsc{Olbers}, quantum licuit adaptata.
\par\nobreak\medskip
\noindent\begin{minipage}{.975\linewidth}
\small
\GaussNewcommand{\GaussVICometElement}[3]{%
  \noindent\makebox[\linewidth][s]{#1\hfill#2\hfill#3}\par
}
\GaussVICometElement{Logarithmus distantiae in perihelio}
  {.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}{$0.0849212$}
\noindent Tempus transitus per perihelium, ad meridianum Gottingensem\par
\noindent\makebox[\linewidth][r]{1813 Mai. $19.44507$}\par
\GaussVICometElement{Longitudo perihelii}
  {.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}{$197^{0}\;43^{\prime}\;7^{\prime\prime}7$}
\GaussVICometElement{Longitudo nodi ascendentis}
  {.\hfill.\hfill.\hfill.\hfill,\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}{$42\;40\;15.2$}
\GaussVICometElement{Inclinatio orbitae}
  {.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}{$81\;2\;11.8$}
\noindent Motus \textit{retrogradus}.
\end{minipage}\par\medskip

\Needspace{11\baselineskip}
Observationes clar. \textsc{Olbers} fuerunt hae:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&T. med. Brem.&Asc. R. app.&\multicolumn{2}{c}{Declin. app.}\\\hline
Apr. 14&$13^{\mathrm h}\;31^{\mathrm m}\;4^{\mathrm s}$&$266^{0}\;42^{\prime}\;51^{\prime\prime}2$&$0^{0}\;34^{\prime}\;22^{\prime\prime}8$&Austr.\\
15&$12\;14\;29$&$265\;48\;47.9$&$1\;46\;4.5$&\\
19&$11\;38\;0$&$260\;40\;39.1$&$8\;15\;23.7$&\\
21&$12\;0\;35$&$256\;51\;59.3$&$12\;42\;54.3$&\\
24&$11\;58\;38$&$248\;43\;57.7$&$21\;25\;9.8$&\\
25&$11\;41\;30$&$245\;8\;18.0$&$24\;49\;2.4$&\\
&$12\;5\;38$&$245\;4\;3.0$&$24\;54\;16.4$&
\end{tabular}\end{center}

Accessit observatio clar. \textsc{Bouvard} in observatorio imp. Parisino facta:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&T. med. Paris.&Asc. R. app.&\multicolumn{2}{c}{Declin. app.}\\\hline
Apr. 13&$16^{\mathrm h}\;22^{\mathrm m}\;2^{\mathrm s}$&$267^{0}\;27^{\prime}\;18^{\prime\prime}$&$0^{0}\;24^{\prime}\;46^{\prime\prime}$&Bor.
\end{tabular}\end{center}

Consensus elementorum supra traditorum cum singulis hisce observationibus e calculis clar. \textsc{Gerling} ita se habet:
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{34}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMETAE SECUNDI A. MDCCCXIII ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 29}}\par\nobreak\medskip
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r|r|r|l}
&\multicolumn{2}{c|}{Differentia}&\\
&Asc. R.&Declin.&Observator\\\hline
Apr. 7&$+3^{\prime\prime}8$&$+8^{\prime\prime}5$&Gauss\\
9&$+2.0$&$+34.3$&Gauss\\
11&$-5.3$&$-17.7$&Gauss\\
13&$-1.6$&$-0.4$&Bouvard\\
14&$-7.4$&$-28.6$&Gauss\\
&$+2.7$&$-8.4$&Olbers\\
15&$-0.9$&$+28.7$&Olbers\\
19&$-25.1$&$+103.9$&Olbers\\
21&$-56.6$&$-59.2$&Olbers\\
&$-30.1$&$-5.2$&Gauss\\
&$-22.8$&$-24.1$&Harding\\
24&$-45.2$&$-41.4$&Olbers\\
&$+0.4$&$-11.6$&Harding\\
25&$-23.3$&$-67.8$&Olbers\\
&$-9.4$&$-27.4$&Olbers\\
&$+9.7$&$+1.4$&Harding
\end{tabular}\end{center}

In hacce comparatione tum aberrationis. tum parallaxis ratio rite est habita.
\par\nobreak\smallskip
\noindent\makebox[\linewidth][c]{\rule{.225\linewidth}{.3pt}}\par\medskip

Liceat his addere quaedam calculi compendia, quibus saepius in determinatione prima orbitae parabolicae secundum methodum clar. \textsc{Olbers} commode usus sum, et per quae methodus ista iam per se tam expedita adhuc magis contrahi vel ad calculum numericum magis idonea reddi videtur. Referuntur ea ad computum radiorum vectorum, atque imprimis chordae inter locum primum et ultimum. Clar. \textsc{Olbers} ad hunc finem adhibet expressiones huius formae $\BareRoot{(f+g\rho+h\rho\rho)}$, atque coëfficientes $f$, $g$, $h$ per operationes satis quidem simplices determinat, ita tamen comparatas, ut in plerisque casibus praecisio sufficiens obtineri nequeat, nisi tabulis logarithmorum maioribus ad septem vel saltem ad sex figuras decimales constructis perficiantur. Illarum expressionum loco alias substitui, quae tum per se aliquanto magis commodae ad calculum videntur, tum eo quoque nomine se commendant, quod omnibus operationibus quinque decimales adeoque tabulae logarithmorum minores sufficiunt. Rei summa hisce momentis innititur. Sint
\par\clearpage
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\thispagestyle{empty}
\noindent\SourceLeaf{35}%
\makebox[12mm][l]{{\large\bfseries 30}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries OBSERVATIONES\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent\hspace*{.06\linewidth}%
\begin{tabular}[t]{@{}l@{\enspace}l@{}}
  $\odot$, $\odot^{\prime}$, $\odot^{\prime\prime}$ & longitudines Solis in observatione prima, secunda, tertia\\
  $R$, $R^{\prime}$, $R^{\prime\prime}$ & distantiae solis a terra\\
  $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ & longitudines atque\\
  $\varbeta$, $\varbeta^{\prime}$, $\varbeta^{\prime\prime}$ & latitudines geocentricae cometae\\
  $r$, $r^{\prime}$, $r^{\prime\prime}$ & distantiae eiusdem a sole\\
  $\rho$, $\rho^{\prime}$, $\rho^{\prime\prime}$ & eiusdem distantiae curtatae a terra\\
  $t$, $t^{\prime}$, $t^{\prime\prime}$ & tempora observationum\\
  \multicolumn{2}{@{}l@{}}{$k$\quad chorda inter cometae locum primum atque tertium}\\
  \multicolumn{2}{@{}l@{}}{$M=\frac{\rho^{\prime\prime}}{\rho}$}
\end{tabular}\par\medskip

His positis facile perspicitur haberi
\[
\begin{aligned}{}
{[1]}\quad r&=\BareRoot{[(\rho\cos\alpha-R\cos\odot)^2}\\
&\qquad +(\rho\sin\alpha-R\sin\odot)^2+\rho\rho\operatorname{tang}\varbeta^2]\\
{[2]}\quad r^{\prime\prime}&=\BareRoot{[(M\rho\cos\alpha^{\prime\prime}-R^{\prime\prime}\cos\odot^{\prime\prime})^2}\\
&\qquad +(M\rho\sin\alpha^{\prime\prime}-R^{\prime\prime}\sin\odot^{\prime\prime})^2\\
&\qquad +MM\rho\rho\operatorname{tang}{\varbeta^{\prime\prime}}^2]\\
{[3]}\quad k&=\BareRoot{[(M\rho\cos\alpha^{\prime\prime}-\rho\cos\alpha-R^{\prime\prime}\cos\odot^{\prime\prime}+R\cos\odot)^2}\\
&\qquad +(M\rho\sin\alpha^{\prime\prime}-\rho\sin\alpha-R^{\prime\prime}\sin\odot^{\prime\prime}+R\sin\odot)^2\\
&\qquad +(M\rho\operatorname{tang}\varbeta^{\prime\prime}-\rho\operatorname{tang}\varbeta)^2]
\end{aligned}
\]
Aequationes 1, 2 induunt formam hancce
\[
\begin{aligned}
r&=\BareRoot{\left(\frac{\rho\rho}{\cos\varbeta^2}-2\rho R\cos(\alpha-\odot^{\prime\prime})+RR\right)}\\
r^{\prime\prime}&=\BareRoot{\left(\frac{MM\rho\rho}{\cos{\varbeta^{\prime\prime}}^2}-2M\rho R^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})+R^{\prime\prime}R^{\prime\prime}\right)}
\end{aligned}
\]
Statuendo itaque
\[
\begin{aligned}
\cos\varbeta\cos(\alpha-\odot)&=\cos\psi, & R\sin\psi&=B\\
\cos\varbeta^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})&=\cos\psi^{\prime\prime}, & R^{\prime\prime}\sin\psi^{\prime\prime}&=B^{\prime\prime}
\end{aligned}
\]
habebimus
\[
\begin{aligned}
r&=\BareRoot{\left[\left(\frac{\rho}{\cos\varbeta}-R\cos\psi\right)^2+BB\right]}\\
r^{\prime\prime}&=\BareRoot{\left[\left(\frac{M\rho}{\cos\varbeta^{\prime\prime}}-R^{\prime\prime}\cos\psi^{\prime\prime}\right)^2+B^{\prime\prime}B^{\prime\prime}\right]}
\end{aligned}
\]

Determinando porro quinque quantitates auxiliares $g$, $G$, $h$, $H$, $\zeta$, ita ut habeatur
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{36}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMETAE SECUNDI A. MDCCCXIII ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 31}}\par\nobreak\medskip
\[
\begin{aligned}
R^{\prime\prime}\cos\odot^{\prime\prime}-R\cos\odot&=g\cos G\\
R^{\prime\prime}\sin\odot^{\prime\prime}-R\sin\odot&=g\sin G\\
M\cos\alpha^{\prime\prime}-\cos\alpha&=h\cos\zeta\cos H\\
M\sin\alpha^{\prime\prime}-\sin\alpha&=h\cos\zeta\sin H\\
M\operatorname{tang}\varbeta^{\prime\prime}-\operatorname{tang}\varbeta&=h\sin\zeta
\end{aligned}
\]
formula 3 transit in sequentem
\[
\begin{aligned}
k&=\BareRoot{[(\rho h\cos\zeta\cos H-g\cos G)^2}\\
&\qquad +(\rho h\cos\zeta\sin H-g\sin G)^2+\rho\rho hh\sin\zeta^2]\\
&=\BareRoot{(\rho\rho hh-2\rho hg\cos\zeta\cos(G-H)+gg)}
\end{aligned}
\]
Quodsi itaque statuimus
\[
\cos\zeta\cos(G-H)=\cos\varphi,\quad g\sin\varphi=A
\]
erit
\[
k=\BareRoot{[(\rho h-g\cos\varphi)^2+AA]}
\]
aut si insuper statuimus $\rho h-g\cos\varphi=u$,
\[
k=\BareRoot{(uu+AA)}
\]

Gratum fore censemus pluribus lectoribus, si non modo complexum omnium operationum ad has transformationes pertinentium rite ordinatum hic denuo sistamus, sed insuper omnes reliquas operationes simul adiiciamus, ita ut omnia, quae ad calculum primum orbitae parabolicae requiruntur, hic iuncta inveniantur. Simul haec praecepta per numeros a cometa nostro desumtos illustrabimus. Eligimus itaque observationes nostras dierum 7, 14, 21 Aprilis, quarum reductio sequentia \textit{data} administrat:
\[
\begin{array}{rcrrr@{\qquad}rcrrr}
t&=&\multicolumn{3}{l}{7.55002}&&&&&\\
t^{\prime}&=&\multicolumn{3}{l}{14.54694}&&&&&\\
t^{\prime\prime}&=&\multicolumn{3}{l}{21.59931}&&&&&\\
\alpha&=&271^{0}&16^{\prime}&38^{\prime\prime}&\varbeta&=&+29^{0}&2^{\prime}&0^{\prime\prime}\\
\alpha^{\prime}&=&266&27&22&\varbeta^{\prime}&=&+22&52&18\\
\alpha^{\prime\prime}&=&256&48&8&\varbeta^{\prime\prime}&=&+9&53&12\\
\odot&=&17&47&41&\log R&=&\multicolumn{3}{l}{0.00091}\\
\odot^{\prime}&=&24&38&45&\log R^{\prime}&=&\multicolumn{3}{l}{0.00175}\\
\odot^{\prime\prime}&=&31&31&25&\log R^{\prime\prime}&=&\multicolumn{3}{l}{0.00260}
\end{array}
\]

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{37}%
\makebox[12mm][l]{{\large\bfseries 32}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries OBSERVATIONES\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\indent I. Operatio \textit{prima} consistit in determinatione valoris approximati ipsius $M$, quem suppeditat formula
\[
M=\frac{t^{\prime\prime}-t^{\prime}}{t^{\prime}-t}.\frac{\operatorname{tang}\varbeta^{\prime}\sin(\alpha-\odot^{\prime})-\operatorname{tang}\varbeta\sin(\alpha^{\prime}-\odot^{\prime})}{\operatorname{tang}\varbeta^{\prime\prime}\sin(\alpha^{\prime}-\odot^{\prime})-\operatorname{tang}\varbeta^{\prime}\sin(\alpha^{\prime\prime}-\odot^{\prime})}
\]
In exemplo nostro invenitur $\log M=9.75799$.

II. Tunc determinare oportet quantitates $g$, $G$, $h$, $H$, $\zeta$ per formulas sequentes, quas supra traditis aequivalentes sed ad calculum commodiores esse patet.
\[
\begin{aligned}
R^{\prime\prime}\cos(\odot^{\prime\prime}-\odot)-R&=g\cos(G-\odot)\\
R^{\prime\prime}\sin(\odot^{\prime\prime}-\odot)&=g\sin(G-\odot)\\
M-\cos(\alpha^{\prime\prime}-\alpha)&=h\cos\zeta\cos(H-\alpha^{\prime\prime})\\
\sin(\alpha^{\prime\prime}-\alpha)&=h\cos\zeta\sin(H-\alpha^{\prime\prime})\\
M\operatorname{tang}\varbeta^{\prime\prime}-\operatorname{tang}\varbeta&=h\sin\zeta
\end{aligned}
\]

In exemplo nostro provenit
\[
\begin{array}{rcrrr}
G&=&113^{0}&43^{\prime}&57^{\prime\prime}\\
\log g&=&\multicolumn{3}{l}{9.38029}\\
H&=&109^{0}&5^{\prime}&49^{\prime\prime}\\
\zeta&=&44&13&9\\
\log h&=&\multicolumn{3}{l}{9.81477}
\end{array}
\]

III. Postea statuemus
\[
\begin{aligned}
\cos\zeta\cos(G-H)&=\cos\varphi\\
\cos\varbeta\cos(\alpha-\odot)&=\cos\psi\\
\cos\varbeta^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})&=\cos\psi^{\prime\prime}\\[5pt]
g\sin\varphi&=A\\
R\sin\psi&=B\\
R^{\prime\prime}\sin\psi^{\prime\prime}&=B^{\prime\prime}
\end{aligned}
\]
In hoc calculo si forte cosinus angulorum $\varphi$, $\psi$, $\psi^{\prime\prime}$ parum ab unitate diversi evadant, figuras sex vel adeo septem adhibere conveniet. Ceterum angulos $\varphi$, $\psi$, $\psi^{\prime\prime}$ ipsos gradibus minutis et secundis describere non necessarium est, quum sufficiat, statim a logarithmis cosinuum ad logarithmos sinuum transire.

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{38}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMETAE SECUNDI A. MDCCCXIII ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 33}}\par\nobreak\medskip
\indent In exemplo nostro fit
\[
\begin{aligned}
\log A&=9.22527\\
\log B&=9.98706\\
\log B^{\prime\prime}&=9.86038
\end{aligned}
\]

IV. Denique statuatur
\[
\begin{aligned}
h\cos\varbeta&=b\\
\frac{h\cos\varbeta^{\prime\prime}}{M}&=b^{\prime\prime}\\
g\cos\varphi-bR\cos\psi&=c\\
g\cos\varphi-b^{\prime\prime}R^{\prime\prime}\cos\psi^{\prime\prime}&=c^{\prime\prime}
\end{aligned}
\]
In exemplo nostro
\[
\begin{aligned}
\log b&=9.75645\\
\log b^{\prime\prime}&=0.05028\\
c&=+0.31365\\
c^{\prime\prime}&=+0.95443
\end{aligned}
\]

V. His ita praeparatis radii vectores $r$, $r^{\prime\prime}$ atque chorda $k$ pendent ab incognita $u$ sequenti modo
\[
\begin{aligned}
r&=\BareRoot{\left[\left(\frac{u+c}{b}\right)^2+BB\right]}\\
r^{\prime\prime}&=\BareRoot{\left[\left(\frac{u+c^{\prime\prime}}{b^{\prime\prime}}\right)^2+B^{\prime\prime}B^{\prime\prime}\right]}\\
k&=\BareRoot{(uu+AA)}
\end{aligned}
\]
quam incognitam ita per tentamina determinare oportet, ut satisfiat aequationi
\[
(r+r^{\prime\prime}+k)^{\frac32}-(r+r^{\prime\prime}-k)^{\frac32}=\frac{t^{\prime\prime}-t}{m}
\]
ubi notandum, $m$ designare tempus $9.6887401$ dierum atque esse
\[
\log m=0.9862673
\]
Quantitati $(r+r^{\prime\prime}-k)^{\frac32}$ signum $+$ praefigere oporteret, si motus heliocentricus cometae intra tempus $t^{\prime\prime}-t$ angulum $180^{0}$ superaret, sed hic casus in suppositionibus, quibus haecce prima orbitae determinatio innititur, occurrere nequit. Ceterum vix opus erit monere, calculum numericum pro $r$ ita instituendum esse, ut introducatur angulus auxiliaris $\theta$, talis ut sit
\par\GaussVIGathering{VI.}{5}
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\ifcsname l@latin\endcsname
  \language=\csname l@latin\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{5pt}
\setlength{\belowdisplayshortskip}{5pt}
\setlength{\jot}{2pt}
\thispagestyle{empty}
\noindent\SourceLeaf{39}%
\makebox[12mm][l]{{\large\bfseries 34}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries OBSERVATIONES\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\[
\frac{bB}{u+c}=\operatorname{tang}\theta
\]
unde fieri $r=\frac{B}{\sin\theta}$, ac perinde pro $r^{\prime\prime}$ et $k$. Nec non quisque sponte videbit, in omnibus his operationibus percommode adhiberi posse tabulam nostram pro logarithmis summarum atque differentiarum immediate inveniendis.

In exemplo nostro habetur $\log\frac{t^{\prime\prime}-t}{m}=0.16139$, paucisque tentaminibus factis eruitur
\[
u=0.24388
\]

VI. Inventa quantitate $u$, habemus
\[
\rho=\frac{u+g\cos\varphi}{h},\quad\rho^{\prime\prime}=M\rho
\]
\begin{center}(in exemplo nostro $\log\rho=9.80364$, $\log\rho^{\prime\prime}=9.56163$).\end{center}

Operationes reliquae satis quidem sunt notae: sed ut omnia hic adsint, formulas reliquas quoque, quibus uti solemus, apponere visum est. Sint itaque
\begin{description}
\setlength{\itemsep}{1.2pt}
\setlength{\parsep}{0pt}
\item[$\lambda$, $\lambda^{\prime\prime}$] longitudines heliocentricae cometae in observatione prima atque tertia
\item[$\beta$, $\beta^{\prime\prime}$] latitudines heliocentricae
\item[$\upsilon$, $\upsilon^{\prime\prime}$] longitudines in orbita
\item[$\AscendingNode$] longitudo nodi ascendentis
\item[$i$] inclinatio orbitae intra $0$ et $90^{0}$ accipienda, si secundum modum vulgarem motum directum retrogradumque distinguimus
\item[$\Pi$] longitudo perihelii
\item[$T$] tempus transitus per perihelium
\item[$q$] distantia in perihelio.
\end{description}

VII. Positiones heliocentricae invenientur per formulas
\[
\begin{aligned}
\rho\cos(\alpha-\odot)-R&=r\cos\beta\cos(\lambda-\odot)\\
\rho\sin(\alpha-\odot)&=r\cos\beta\sin(\lambda-\odot)\\
\rho\operatorname{tang}\varbeta&=r\sin\beta\\
\rho^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})-R^{\prime\prime}&=r^{\prime\prime}\cos\beta^{\prime\prime}\cos(\lambda^{\prime\prime}-\odot^{\prime\prime})\\
\rho^{\prime\prime}\sin(\alpha^{\prime\prime}-\odot^{\prime\prime})&=r^{\prime\prime}\cos\beta^{\prime\prime}\sin(\lambda^{\prime\prime}-\odot^{\prime\prime})\\
\rho^{\prime\prime}\operatorname{tang}\varbeta^{\prime\prime}&=r^{\prime\prime}\sin\beta^{\prime\prime}
\end{aligned}
\]

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{40}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMETAE SECUNDI A. MDCCCXIII ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 35}}\par\nobreak\medskip
Consensus valorum pro radiis vectoribus $r$, $r^{\prime\prime}$ hinc prodeuntium cum iis, qui antea ex $u$ deducti fuerant, calculo confirmando inserviet. Motus directus erit vel retrogradus, prout $\lambda^{\prime\prime}$ maior evadit quam $\lambda$, vel minor.

In exemplo nostro invenimus
\[
\begin{aligned}
\lambda&=225^{0}\;4^{\prime}\;22^{\prime\prime},&\beta&=+14^{0}\;51^{\prime}\;39^{\prime\prime},&\log r&=0.13896\\
\lambda^{\prime\prime}&=223\;6\;55,&\beta^{\prime\prime}&=+2\;49\;28,&\log r^{\prime\prime}&=0.11068
\end{aligned}
\]

Cometae itaque motus est retrogradus.

VIII. Ad inveniendam longitudinem nodi atque inclinationem, adhibeantur formulae:
\[
\begin{aligned}
\pm\operatorname{tang}\beta&=\operatorname{tang}i.\sin(\lambda-\AscendingNode)\\
\pm\frac{\operatorname{tang}\beta^{\prime\prime}-\operatorname{tang}\beta.\cos(\lambda^{\prime\prime}-\lambda)}{\sin(\lambda^{\prime\prime}-\lambda)}&=\operatorname{tang}i.\cos(\lambda-\AscendingNode)
\end{aligned}
\]
ubi signa superiora referuntur ad motum directum, inferiora ad retrogradum. Dein longitudines in orbita eruuntur per formulas
\[
\begin{aligned}
\frac{\operatorname{tang}(\lambda-\AscendingNode)}{\cos i\cdot}&=\operatorname{tang}(\upsilon-\AscendingNode)\\
\frac{\operatorname{tang}(\lambda^{\prime\prime}-\AscendingNode)}{\cos i}&=\operatorname{tang}(\upsilon^{\prime\prime}-\AscendingNode)
\end{aligned}
\]
ubi $\upsilon-\AscendingNode$, $\upsilon^{\prime\prime}-\AscendingNode$ in iisdem resp. quadrantibus accipere oportet, in quibus sunt $\lambda-\AscendingNode$, $\lambda^{\prime\prime}-\AscendingNode$.

Pro cometa nostro invenimus
\[
\begin{array}{rcrrr}
\AscendingNode&=&42^{0}&40^{\prime}&8^{\prime\prime}\\
i&=&81&1&3\\
\upsilon&=&237&43&7\\
\upsilon^{\prime\prime}&=&225&31&32
\end{array}
\]

IX. Longitudinem perihelii atque distantiam in perihelio dant formulae
\[
\begin{gathered}
\frac{1}{\BareRoot r}=\frac{1}{\BareRoot q}.\cos\tfrac12(\upsilon-\Pi)\\
\frac{\operatorname{cotg}\tfrac12(\upsilon^{\prime\prime}-\upsilon)}{\BareRoot r}-\frac{1}{\sin\tfrac12(\upsilon^{\prime\prime}-\upsilon).\BareRoot{r^{\prime\prime}}}=\frac{1}{\BareRoot q}.\sin\tfrac12(\upsilon-\Pi)
\end{gathered}
\]
Pro cometa nostro $\Pi=197^{0}\;37^{\prime}\;51^{\prime\prime}$, $\log q=0.08469$.

\par
\fancypagestyle{gaussVICometGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][r]{%
    {\normalsize\bfseries 5\textsuperscript{*}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVICometGathering}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{41}%
\makebox[12mm][l]{{\large\bfseries 36}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8}{10}\selectfont\bfseries OBSERVATIONES COMETAE SECUNDI A. MDCCCXIII ETC.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
X. Denique e tabula \textsc{Barkeri} desumantur motus medii anomaliis veris $\upsilon-\Pi$, $\upsilon^{\prime\prime}-\Pi$ vel $\Pi-\upsilon$, $\Pi-\upsilon^{\prime\prime}$ respondentes, qui sint $M$, $M^{\prime\prime}$. Tunc erit
\[
T=t\mp Mnq^{\frac32}=t^{\prime\prime}\mp M^{\prime\prime}nq^{\frac32}
\]
ubi signa superiora valent, si in motu directo $\upsilon>\Pi$, $\upsilon^{\prime\prime}>\Pi$ vel in motu retrogrado $\upsilon<\Pi$, $\upsilon^{\prime\prime}<\Pi$; inferiora in casibus oppositis. Quantitas $n$ est constans, ipsiusque logarithmus $=0.0398723$. Consensus duorum valorum ipsius $T$ secundam calculi confirmationem subministrat.

In exemplo nostro invenimus
\[
\begin{aligned}
T&=49.518\\
T&=49.517
\end{aligned}
\]
ita ut pro tempore transitus per perihelium adoptari possit Maii d. $19.5175$.

Quodsi ex hisce elementis locus geocentricus pro tempore observationis mediae computatur, prodit longitudo $266^{0}\;27^{\prime}\;15^{\prime\prime}$, latitudo $22^{0}\;52^{\prime}\;18^{\prime\prime}$ bor., illa $7^{\prime\prime}$ ab observata discrepans, haec ex asse consentiens.
\par\nobreak\vspace{.092\textheight}\nobreak
\centerline{\rule{.25\linewidth}{.3pt}}
\clearpage
\endgroup

\clearpage
\thispagestyle{empty}
\SourceLeaf{42}
\pdfbookmark[0]{Methodum peculiarem elevationem poli determinandi. Titulus}{orig-poli1808-title}\hypertarget{orig-poli1808-title}{}\zlabel{orig-poli1808-title}
\vspace*{.13\textheight}
{\centering
{\fontsize{13}{16}\selectfont\bfseries METHODUM PECULIAREM\par}
\vspace{16pt}
{\fontsize{15.3}{19}\selectfont\bfseries ELEVATIONEM POLI DETERMINANDI\par}
\vspace{46pt}
{\fontsize{9.2}{11}\selectfont EXPLICAT\par}
\vspace{43pt}
{\fontsize{10.5}{13}\selectfont SIMULQUE PRAELECTIONES SUAS PROXIMO\par
\vspace{7pt}
SEMESTRI HABENDAS\par}
\vspace{53pt}
{\fontsize{8.8}{11}\selectfont\leavevmode
\pdfliteral direct{/Span << /ActualText (INDICAT) >> BDC}%
\textls[220]{INDICAT}%
\pdfliteral direct{EMC}\par}
\vspace{46pt}
{\large D. CAROLUS FRIDERICUS GAUSS.\par}
}
\vfill
\centerline{\rule{.60\linewidth}{.3pt}}
\medskip
{\centering\fontsize{9.5}{12}\selectfont GOTTINGAE, MDCCCVIII.\par}
\vspace*{.105\textheight}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{43}\null\par
\clearpage

\fancyhead[L]{\small METHODUS PECULIARIS ELEVATIONEM POLI DETERMINANDI}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{orig-poli1808-art-#1}\begin{center}\textbf{#1.}\end{center}\nobreak}
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries #2}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\SourceLeaf{44}
\pdfbookmark[0]{Methodus peculiaris elpvationem poli determinandi}{orig-poli1808-body}\hypertarget{orig-poli1808-body}{}\zlabel{orig-poli1808-body}
\vspace*{.24\textheight}
{\centering\large
METHODUS PECULIARIS\par
\medskip
ELPVATIONEM POLI DETERMINANDI.\par
}
\bigskip
\centerline{\rule{.09\linewidth}{.3pt}}
\medskip
\Article{1}
Methodos usitatissimas, quas observatores itinerantes ad determinationes geographicas adhibere solent, observationibus Solaribus inniti constat, altitudinibus correspondentibus determinationi temporis, altitudinibusque meridianis vel circummeridianis determinationi elevationis poli inservientibus. Pluribus utique nominibus hocce observationum genus se commendat, iis praesertim, qui ad altitudines mensurandas sextante Hadleyano utuntur: multo enim facilius est altitudines Solis hocce instrumento accurate observare, quam altitudines stellarum, limbique divisiones nocte minus commode dignoscuntur, quam interdiu; calculus praeterea altitudinum correspondentium et circummeridianarum tam simplex est, ut a quolibet etiam in mathesi parum versato facile addisci possit. --- Quodsi forte propter nubes aliave impedimenta altitudines correspondentes assequi non licuerit, observationes culminationi proximae cum aliis magis inde remotis combinari solent, horologiique a tempore vero deviatio, nec non altitudo poli plerumque per methodos indirectas, e. g. per eam quae a \textsc{Cornelio Douwes} nomen accepit, inde derivari.

Quamquam vero nullum sit dubium, quin observationes Solares nocturnis praeferendae sint, quoties quidem illarum compotem fieri licet: tamen posteriores haud omnino negligi debere censemus. Saepissime coelum, postquam interdiu nubibus tectum fuit, ingruente nocte defaecatur, aut saltem stellas subinde
\par\clearpage
\noindent\SourceLeaf{45}%
\makebox[12mm][l]{{\large\bfseries 40}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries METHODUS PECULIARIS\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent conspicere concedit: saepissime etiam viator, cui interdiu itineri prosequendo intento observationibus vacare non licuerat, per determinationem geographicam loci, in quo pernoctat, bene meritum se praestare posset, si modo in observandis stellis dexteritatem sufficientem sibi comparavisset. Adnumeremus adhuc hisce rationibus incertitudinem observationum Solarium in mensibus hibernis, ubi nostris quidem regionibus Sol parum ultra vapores horizontis exsurgit, porro frequentiores observationum perturbationes a spectatoribus importunis, concussiones horizontis artificialis (praesertim si mercuriali utaris) a curribus praetervectis, a quibus per silentium noctis magis tutus eris, faterique oportebit, observationes stellarum perdignas esse, quae diligentius excolantur, atque in usum vocentur.

Quantam utilitatem hocce observationum genus \textit{in itineribus maritimis} praestare possit, facile patebit, si perpendatur, quanti momenti sit, ut navis locus vel quotidie si fieri possit exploretur, a qua cognitione haud raro hominum salus et vita pendet. Haud equidem diffitendum est, in mari quoque observationes nocturnas difficultatibus peculiaribus premi, quum horizon maris, a quo altitudines capere oportet, nocte minus commode distinguatur: sed constat quoque, huic incommodo remedium afferri posse, si sextans tubo optico aperturae maioris muniatur.
\Article{2}
Quae in art. praec. in laudem observationum stellarum allata sunt, vim adhuc maiorem nanciscuntur, quum hoc modo brevissimo temporis intervallo, puta per observationes intra pauca minuta prima instituendas, non modo altitudo poli, sed insuper tempus mira praecisione determinari possit. Ad hunc finem duas tantummodo altitudines stellarum diversarum quarumcunque (quarum tamen positiones notae supponuntur) observare, horologiique tempora respondentia notare oportet: motus horologii diurnus ea tantummodo praecisione notus esse debet, ut intervallum temporis satis exacte in tempus sidereum converti possit. Certo ni fallimur hoc problema inter utilissima astronomiae nauticae referendum est, adeoque satis est mirandum, quod ab iis qui supra hac re scripserunt penitus neglectum esse videtur. Clar. \textsc{Kraft} in \textit{Actis novis Acad. Petropol.} T. XIII. ex altitudinibus duarum stellarum elevationem poli determinare docuit: sed, quanam ratione inductus nescio, problema generale per conditionem specialem limitavit, supponendo scilicet, ambas observationes eodem temporis momento factas
\par\clearpage
\noindent\SourceLeaf{46}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries ELEVATIONEM POLI DETERMINANDI.\par}%
\makebox[12mm][r]{{\large\bfseries 41}}\par\nobreak\smallskip
\noindent esse. Tunc itaque requiruntur duo observatores, duo instrumenta, exacta observationum congruentia, quam sane haud ita facile assequi licebit. Verum enim vero haecce conditio prorsus inutilis et superflua est. Certo enim navis bene instructa carere nequit horologio, quod intervallum paucorum minutorum exacte dimetiri valeat; neque etiam motus navis intra tantillum tempus sensibilem positionis geographicae mutationem producere poterit; denique calculus problemati solvendo inserviens per conditionem illam nihilo fit simplicior, uti statim monstrabimus.
\Article{3}
Nullo negotio perspicietur, problema in forma ea, in qua a clar. \textsc{Kraft} tractatum est, ita quoque enunciari posse. `Ex data positione duorum punctorum in superficie sphaerica respectu alicuius circuli maximi (qui hic est aequator) invenire positionem puncti tertii, cuius distantiae ab illis punctis sunt datae.' Puncta scilicet priora dabuntur per positiones duarum stellarum observatarum in sphaera coelesti, puta per harum ascensiones rectas et declinationes: punctum tertium autem respondebit ipsi zenith loci observationis, ipsiusque declinatio elevationem poli, ascensio recta punctum culminans aequatoris, adeoque tempus sidereum definiet. Solutio huius problematis statim obvia per tria triangula sphaerica perficitur. In primo, quod formabitur inter duo puncta data atque polum aequatoris, data sunt duo latera cum angulo incluso, unde derivabuntur latus tertium, atque alteruter duorum angulorum reliquorum, e. g. is qui puncto primo adiacet. In triangulo secundo, quod inter duo puncta data punctumque tertium quaesitum formabitur, data iam sunt latera omnia, unde derivabitur unus ex angulis, is scilicet qui itidem puncto primo adiacet, siquidem angulum eidem adiacentem in triangulo primo adoptaveramus. Summa vel differentia horum duorum angulorum constituet angulum notum in triangulo tertio, inter punctum primum, tertium polumque aequatoris formato, in quo insuper duo latera adiacentia cognita sunt: hinc denique angulus ad polum, punctique tertii distantia a polo (quae est complementum elevationis poli) derivabuntur. Haecce methodus iam ab astronomis saeculi XVI in usum vocata est: vid. e. g. \textit{Tychonis Astronomiae instauratae progymnasmata} p. 211 sqq., ubi permultarum stellarum (interque eas etiam novae in Cassiopea) positiones e distantiis a binis stellis positione datis determinantur.

\par\GaussVIGathering{VI.}{6}
\clearpage
\noindent\SourceLeaf{47}%
\makebox[12mm][l]{{\large\bfseries 42}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries METHODUS PECULIARIS\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
Simul hinc manifestum est, stricte loquendo problema duas semper solutiones admittere: si enim in superficie sphaerica e duobus punctis datis tamquam centris descripti supponantur duo circuli radiis, qui resp. distantiis propositis aequales sunt, hi circuli generaliter loquendo duobus punctis se secabunt, punctumque tertium quaesitum in utraque intersectione concipi poterit. Nihilominus in praxi ambiguitas hinc oriri nequit. Scilicet si circulus maximus per punctum primum et secundum ductus concipitur, superficiem sphaericam in duo hemisphaeria dirimens, dubium esse non potest, utrum punctum tertium (ipsum zenith) polusque arcticus in eodem hemisphaerio iacere debeant, an in oppositis: patet enim, casum primum locum habere debere, si excessus ascensionis rectae stellae eius, quae in observatione fuit ad laevam (respectu stellae alterius) supra ascensionem rectam stellae alterius, quae respectu prioris fuit ad dextram (adiectis si opus fuerit $360$ gradibus) fuerit inter $0$ et $180^{0}$; contra, casum posteriorem valere. si excessus iste fuerit inter $180^{0}$ et $360^{0}$.

Ceterum huic ipsi solutionis ambiguitati, problemati a priori inhaerenti, attribui debet calculi prolixitas, qua solutio directa laborat; in sequentibus tamen illam notabiliter contrahere docebimus. Quodsi autem solutionem indirectam adhibere non recusemus, satis expedita adstrui potest, cuius explicationem ad aliam occasionem nobis reservamus.

Hactenus de casu speciali, ubi duae observationes simultaneae sunt, diximus: problema generale ad hunc casum sponte reducitur sequenti modo. Concipiatur pro stella, quae secundo loco observata est, alia fictitia eandem cum illa declinationem habens, sed ascensionem rectam tanto minorem, quanto temporis siderei intervallo observatio secunda primam sequuta est. Manifesto haec stella fictitia tempore observationis primae eandem altitudinem attigisset, quam stella revera observata habuit tempore observationis secundae, unde illa huic substituta iam calculus observationibus simultaneis superstruendus erit.

Haec omnia e considerationibus obviis quidem sed geometricis petita sunt: quamobrem speramus, solutionem directam solis operationibus analyticis innixam pluribus haud ingratam fore. Nova certe hinc prodibit confirmatio, quod vix quidquam e considerationibus geometricis hauriatur, quod non possit aeque concinne per analysin erui, si modo scite tractetur.
\par\clearpage
\noindent\SourceLeaf{48}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries ELEVATIONEM POLI DETERMINANDI.\par}%
\makebox[12mm][r]{{\large\bfseries 43}}\par\nobreak\smallskip
{\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{6pt}
\setlength{\belowdisplayshortskip}{6pt}
\GaussNewcommand{\GaussVIPoliEquationRow}[4]{%
  \makebox[\linewidth][l]{%
    \makebox[0pt][l]{[#1]}%
    \makebox[#2\linewidth][r]{$\displaystyle #3$}\enspace
    $\displaystyle {}=#4$}%
}
\Article{4}
Sit $\varphi$ elevatio poli, $\alpha$ et $\alpha^{\prime}$ ascensiones rectae, $\delta$ et $\delta^{\prime}$ declinationes duarum stellarum, $\gamma$ et $\gamma^{\prime}$ ascensiones rectae punctorum culminantium aequatoris resp. tempore observationis primae et secundae, sive quod idem est tempora ipsa siderea in gradus conversa, denique $h$ altitudo observata stellae primae, $h^{\prime}$ altitudo stellae secundae. Manifesto $\gamma-\alpha$, $\gamma^{\prime}-\alpha^{\prime}$ erunt anguli horarii, duabus observationibus respondentes: statuemus $\gamma-\alpha=\lambda$, $\gamma^{\prime}-\alpha^{\prime}=\lambda-\theta$, unde $\theta=\alpha^{\prime}-\alpha-(\gamma^{\prime}-\gamma)$ erit quantitas cognita, quoniam $\gamma^{\prime}-\gamma$ aequalis est intervallo temporis inter duas observationes in tempus sidereum ac dein in gradus converso. Problematis itaque solutio hisce duabus aequationibus superstruenda erit:
\[
\begin{array}{@{}l@{}}
\GaussVIPoliEquationRow{1}{.30}{\sin h}{\sin\delta\sin\varphi+\cos\delta\cos\varphi\cos\lambda}\\
\GaussVIPoliEquationRow{2}{.30}{\sin h^{\prime}}{\sin\delta^{\prime}\sin\varphi+\cos\delta^{\prime}\cos\varphi\cos(\lambda-\theta)}
\end{array}
\]
Quodsi iam ex his aequationibus vel incognitam $\lambda$ vel incognitam $\varphi$ eliminare susciperemus, ad aequationem nimis complicatam deferremur: priorem quidem viam sequutus est clar. \textsc{Kraft} in diss. supra citata, sed nostro quidem iudicio solutio, quam hoc modo eruit, longior adhuc molestiorque est ea, quae immediate e consideratione trium triangulorum derivatur, etiamsi illa ad solam determinationem ipsius $\varphi$ limitetur, determinatione temporis neglecta. Praestabit itaque, incognitam aliquam novam introducere, eiusque adiumento utramque $\varphi,\lambda$ eliminare. Ad quam apte eligendam sequens observatio viam nobis sternet. Fit
\[
\begin{aligned}
&(\sin\delta\sin\varphi+\cos\delta\cos\varphi\cos\lambda)^2+(\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda)^2\\
&\qquad=\sin\varphi^2+\cos\varphi^2\cos\lambda^2=1-\cos\varphi^2\sin\lambda^2
\end{aligned}
\]
adeoque per aequationem $1$
\[
(\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda)^2+\cos\varphi^2\sin\lambda^2=\cos h^2,
\]
sive
\[
\left(\frac{\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda}{\cos h}\right)^2+\left(\frac{\cos\varphi\sin\lambda}{\cos h}\right)^2=1
\]

Statuere itaque licebit
\[
\begin{array}{@{}l@{}}
\GaussVIPoliEquationRow{3}{.56}{\dfrac{\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda}{\cos h}}{\cos u}\\[4pt]
\GaussVIPoliEquationRow{4}{.56}{\dfrac{\cos\varphi\sin\lambda}{\cos h}}{\sin u}
\end{array}
\]

\par}
\GaussVIGathering{}{6\textsuperscript{*}}
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\ifcsname l@latin\endcsname
  \language=\csname l@latin\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{5pt}
\setlength{\belowdisplayshortskip}{5pt}
\setlength{\jot}{2pt}
\thispagestyle{empty}
\noindent\SourceLeaf{49}%
\makebox[12mm][l]{{\large\bfseries 44}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries METHODUS PECULIARIS\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\GaussNewcommand{\GaussVIPoliLabel}[2]{%
  \makebox[0pt][l]{[#1]}%
  \makebox[.34\linewidth][r]{$\displaystyle #2$}%
}
\GaussNewcommand{\GaussVIPoliAligned}[1]{%
  \[\makebox[\linewidth][l]{$\displaystyle\begin{aligned}#1\end{aligned}$}\]%
}
\GaussNewcommand{\GaussVIPoliSingle}[2]{%
  \[\makebox[\linewidth][l]{%
    \makebox[0pt][l]{[#1]}%
    \makebox[\linewidth][c]{$\displaystyle #2$}}%
  \]%
}
Iam si aequatio $3$ cum $1$ combinatur, eruimus
\GaussVIPoliAligned{
\GaussVIPoliLabel{5}{\sin\varphi}&=\sin\delta\sin h+\cos\delta\cos h\cos u\\
\GaussVIPoliLabel{6}{\cos\varphi\cos\lambda}&=\cos\delta\sin h-\sin\delta\cos h\cos u
}

Tribuamus aequationi $2$ formam hancce
\[
\sin h^{\prime}=\sin\delta^{\prime}\sin\varphi+\cos\theta\cos\delta^{\prime}\cos\varphi\cos\lambda+\sin\theta\cos\delta^{\prime}\cos\varphi\sin\lambda
\]
substituamusque pro $\sin\varphi$, $\cos\varphi\cos\lambda$, $\cos\varphi\sin\lambda$ valores suos ex aequationibus $5,\ 6,\ 4$, unde fiet
\[
\begin{aligned}
&\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime}-\cos u\cos h\cos\delta\sin\delta^{\prime}\\
&\quad+\cos u\cos h\cos\theta\sin\delta\cos\delta^{\prime}-\sin u\cos h\sin\theta\cos\delta^{\prime}=0
\end{aligned}
\]

Haec aequatio, statuendo
\GaussVIPoliSingle{7}{\frac{\cos\delta\sin\delta^{\prime}-\cos\theta\sin\delta\cos\delta^{\prime}}{\sin\theta\cos\delta^{\prime}}=\operatorname{cotang}v}
transit in sequentem
\[
\begin{aligned}
&\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime}\\
&\qquad-\cos h\sin\theta\cos\delta^{\prime}(\cos u\operatorname{cotang}v+\sin u)=0
\end{aligned}
\]

Quodsi itaque statuimus $v-u=w$, habebimus
\GaussVIPoliSingle{8}{\cos w=\frac{\sin v(\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime})}{\cos h\sin\theta\cos\delta^{\prime}}}
unde determinabitur $w$, atque hinc $u=v-w$.

Postquam angulus $u$ inventus est, deducetur $\lambda$ e combinatione aequationum $4$ et $6$, unde oritur
\GaussVIPoliSingle{9}{\operatorname{tang}\lambda=\frac{\cos h\sin u}{\cos\delta\sin h-\sin\delta\cos h\cos u}}

Ex $\lambda$ habebitur $\gamma=\alpha+\lambda$, quo angulo in tempus converso status horologii innotescet. Denique per combinationem aequationum $4$ et $5$ prodit
\GaussVIPoliSingle{10}{\operatorname{tang}\varphi=\frac{\sin\lambda\,(\sin\delta\sin h+\cos\delta\cos h\cos u)}{\cos h\sin u}}
cui formulae, si placet, calculi confirmandi caussa ipsa aequatio $4$ adiungi poterit.
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{50}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ELEVATIONEM POLI DETERMINANDI.\par}%
\makebox[12mm][r]{{\large\bfseries 45}}\par\nobreak\medskip
\Article{5}
Circa solutionem in art. praec. traditam quasdam adhuc observationes adiicimus.

Quum e formula $8$ pro angulo $w$, per cosinum suum determinando, duo valores prodeant, alter positivus, alter negativus, duas inde solutiones diversas emergere patet, ut iam supra monuimus: attamen utra sit vera, facile sequenti modo dignoscitur. Ostendi potest, sinum differentiae inter azimuthum circuli verticalis, in quo stella prima observata est, atque azimuthum circuli verticalis, in quo observata est stella secunda, sive exactius, sinum excessus azimuthi prioris supra posterius a laeva ad dextram mensurati, fieri
\[
=\frac{\sin\theta\cos\delta^{\prime}\sin w}{\cos h^{\prime}\sin v}
\]
Iam quum $\cos\delta^{\prime},\ \cos h^{\prime}$ natura sua sint quantitates positivae, patet, $\sin w$ vel eodem signo affectum esse debere, quod habet $\frac{\sin\theta}{\sin v}$, vel opposito, prout circulus verticalis prior posteriori vel ad dextram fuerit vel ad laevam, de qua re incertitudo adesse nequit, quum observationes in circulis verticalibus vel prope conspirantibus, vel prope oppositis factae, ad praxin omnino non sint idoneae, adeoque sedulo evitari debeant, uti infra fusius exponemus.

Ceterum solutio adhuc aliquantulum contrahi calculoque numerico magis accommodari potest per introductionem duorum angulorum auxiliarium. Determinando scilicet angulum $F$ per aequationem
\GaussVIPoliSingle{11}{\operatorname{tang}F=\frac{\operatorname{tang}\delta^{\prime}}{\cos\theta}}
aequationes $7$ et $8$ transeunt in has:
\GaussVIPoliAligned{
\GaussVIPoliLabel{12}{\operatorname{tang}v}&=\dfrac{\cos F\operatorname{tang}\theta}{\sin(F-\delta)}\\[5pt]
\GaussVIPoliLabel{13}{\cos w}&=\dfrac{\cos v\operatorname{tang}h}{\operatorname{tang}(F-\delta)}\left(\dfrac{\sin h'\sin F}{\sin h\sin\delta'\cos(F-\delta)}-1\right)
}

Perinde introducendo angulum auxiliarem $G$ talem, ut sit
\GaussVIPoliSingle{14}{\operatorname{tang}G=\frac{\operatorname{tang}h}{\cos u}}
aequationes $9$ et $10$ in has transibunt:
\GaussVIPoliAligned{
\GaussVIPoliLabel{15}{\operatorname{tang}\lambda}&=\dfrac{\cos G\operatorname{tang}u}{\sin(G-\delta)}\\[5pt]
\GaussVIPoliLabel{16}{\operatorname{tang}\varphi}&=\cos\lambda\operatorname{cotang}(G-\delta)
}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{51}%
\makebox[12mm][l]{{\large\bfseries 46}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries METHODUS PECULIARIS\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Article{6}
Astronomi practici saepius queruntur, methodos a theoreticis propositas non semper ad usus practicos idoneas esse, vel saltem non praestare, quae inde exspectaverint. Quo melius talem suspicionem a methodo nostra avertamus simulque praeceptorum praecedentium usum illustremus, exemplum aliquod ab observationibus non fictis desumtum fusius exsequi conveniet. Sextante Troughtoniano, cuius radius decem pollicum, observavi in specula nostra Aug. $21$ huius anni altitudinem duplicem non correctam stellae $\alpha$ Aquilae $91^{0}\ 34^{\prime}\ 10^{\prime\prime}$, quum horologium Sheltonianum monstraret $20^{\mathrm h}\ 40^{\mathrm m}\ 8^{\mathrm s}$; altitudinem aequalem assequuta est stella $\alpha$ Andromedae tempore horologii $20^{\mathrm h}\ 46^{\mathrm m}\ 59^{\mathrm s}$; stella prior observata est in circulo verticali versus dextram, posterior versus laevam; motus horologii diurnus cum tempore sidereo vero exacte congruit. Purgato angulo observato ab errore indicis prodit angulus verus $91^{0}\ 31^{\prime}\ 36^{\prime\prime}$, adeoque altitudo apparens $45^{0}\ 45^{\prime}\ 48^{\prime\prime}$, hinc altitudo vera $45^{0}\ 44^{\prime}\ 52^{\prime\prime}6=h=h^{\prime}$. Stellarum positiones, aberratione et nutatione rite applicatis, inventae sunt hae:
\[
\begin{array}{rcl@{\quad}rcl}
\alpha&=&295^{0}\ 22^{\prime}\ 6^{\prime\prime}6&\delta&=&+8^{0}\ 22^{\prime}\ 43^{\prime\prime}1\\
\alpha^{\prime}&=&359\ 38\ 18.5&\delta^{\prime}&=&+28\ 2\ 13.4
\end{array}
\]
Differentia temporum $6^{\prime}\ 51^{\prime\prime}$ in arcum conversa producit $\gamma^{\prime}-\gamma=1^{0}\ 42^{\prime}\ 45^{\prime\prime}$, unde $\theta=62^{0}\ 33^{\prime}\ 26^{\prime\prime}9$. Calculus ipse dein ita se habet (factor $\frac{\sin h^{\prime}}{\sin h}$ in formula $13$ propter altitudinum aequalitatem manifesto hic excidit):
\[
\begin{array}{@{}l@{\quad}r@{\;}l@{}}
\log\operatorname{tang}\delta^{\prime}\quad .\ .\ .\ .&9.7263516&\\
\log\cos\theta\quad .\ .\ .\ .\ .&9.6635677&\\\cline{1-2}
\log\operatorname{tang}F\quad .\ .\ .\ .&0.0627839,&\text{unde }F=49^{0}\ 7^{\prime}\ 37^{\prime\prime}70\\
&&\text{atque }F-\delta=40^{0}\ 44^{\prime}\ 54^{\prime\prime}60\\[8pt]
\log\operatorname{tang}\theta.\quad .\ .\ .\ .&0.2845877&\\
\log\cos F\quad .\ .\ .\ .\ .&9.8158318&\\
\text{Comp. }\log\sin(F-\delta)\quad .&0.1802598&\\\cline{1-2}
\log\operatorname{tang}v\quad .\ .\ .\ .\ .&0.2856793&\text{unde }v=62^{0}\ 36^{\prime}\ 58^{\prime\prime}79\\[8pt]
\log\sin F\quad .\ .\ .\ .\ .&9.8786157&\\
\text{Comp. }\log\sin\delta^{\prime}\quad .\ .\ .&0.3278629&\\
\text{Comp. }\log\cos(F-\delta)\quad .&0.1205703&\\\cline{1-2}
&0.3270489&=\log 2.123483=\log n
\end{array}
\]
\par\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\footnoterule}{\kern-3pt\hrule width .25\linewidth\kern2.6pt}
\noindent\SourceLeaf{52}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries ELEVATIONEM POLI DETERMINANDI.\par}%
\makebox[12mm][r]{{\large\bfseries 47}}\par\nobreak\smallskip
\[
\begin{array}{@{}l@{\quad}r@{}l@{\quad}r@{\;}l@{}}
\log(n-1)\quad .\ .\ .\ .&0.0505666&&&\\
\log\cos v\quad .\ .\ .\ .\ .&9.6627075&&&\\
\log\operatorname{tang}h.\quad .\ .\ .\ .&0.0113399&&&\\
\log\operatorname{cotang}(F-\delta)\quad .\ .&0.0646895&&&\\\cline{1-3}
\log\cos w\quad .\ .\ .\ .\ .&9.7893035&,&\text{unde }w&{}=+52^{0}\ 0^{\prime}\ 14^{\prime\prime}25\\
&&&\text{atque }u&{}=10^{0}\ 36^{\prime}\ 44^{\prime\prime}54\\[8pt]
\log\operatorname{tang}h.\quad .\ .\ .\ .&0.0113399&&&\\
\log\cos u\quad .\ .\ .\ .\ .&9.9925074&&&\\\cline{1-3}
\log\operatorname{tang}G\quad .\ .\ .\ .&0.0188325&,&\text{unde }G&{}=46^{0}\ 14^{\prime}\ 30^{\prime\prime}77\\
&&&\text{atque }G-\delta&{}=37^{0}\ 51^{\prime}\ 47^{\prime\prime}67\\[8pt]
\log\cos G\quad .\ .\ .\ .\ .&9.8398647&&&\\
\log\operatorname{tang}u.\quad .\ .\ .\ .&9.2726964&&&\\
\text{Comp. }\log\sin(G-\delta).&0.2119881&&&\\\cline{1-3}
\log\operatorname{tang}\lambda.\quad .\ .\ .\ .&9.3245492&,&\text{unde }\lambda&{}=11^{0}\ 55^{\prime}\ 18^{\prime\prime}31\\[8pt]
\log\cos\lambda\quad .\ .\ .\ .\ .&9.9905300&&&\\
\log\operatorname{cotang}(G-\delta)\quad .\ .&0.1093281&&&\\\cline{1-3}
\log\operatorname{tang}\varphi\quad .\ .\ .\ .&0.0998581&,&\text{unde }\varphi&{}=51^{0}\ 31^{\prime}\ 47^{\prime\prime}19
\end{array}
\]

\noindent Haecce poli elevatio paucis tantummodo minutis secundis a vera discrepat. Ex $\lambda$ porro invenitur $\gamma=307^{0}\ 17^{\prime}\ 24^{\prime\prime}91$. sive in tempore $20^{\mathrm h}\ 29^{\mathrm m}\ 9^{\mathrm s}66$, unde praecessio horologii prae tempore sidereo vero $=+10^{\mathrm m}\ 58^{\mathrm s}34$, quae cum determinatione eodem die ex aliis observationibus petita intra dimidiam minuti secundi partem congruit.
\Article{7}
Manca certo foret disquisitio nostra, nisi insuper doceamus, quantus error in determinationem quantitatum incognitarum redundare possit ab erroribus levibus inevitabilibus in altitudinibus mensurandis commissis: simul hinc patebit, quales potissimum stellas eligere conveniat, ut determinationes quam exactissimae inde resultent. Ad hunc finem altitudines $h,h^{\prime}$ simulque quantitates $\varphi$ et $\lambda$ tamquam variabiles spectemus, quo pacto e differentiatione aequationis $1$ prodit haecce:
\par\clearpage
\noindent\SourceLeaf{53}%
\makebox[12mm][l]{{\large\bfseries 48}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries METHODUS PECULIARIS\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\expandafter\def\csname HistoricalNoteText1\endcsname{%
  \fontsize{8.2}{10}\selectfont
  Azimutha inde a meridie dextram versus per occidentem, septentrionem etc. a $0$ usque ad $360^{0}$\newline
  numerari semper supponimus.}
\GaussNewcommand{\GaussVIPoliEquation}[3]{%
  \[
  \makebox[\linewidth][l]{%
    \makebox[0pt][l]{[#1]}%
    \makebox[.325\linewidth][r]{$\displaystyle #2$}\enspace
    $\displaystyle {}=#3$}%
  \]%
}
\[
\cos h\,\mathrm dh=(\sin\delta\cos\varphi-\cos\delta\sin\varphi\cos\lambda)\mathrm d\varphi-\cos\delta\cos\varphi\sin\lambda\,\mathrm d\lambda
\]
Iam constat, si azimuthum circuli verticalis, in quo stella prima observata est, statuatur $=A$, haberi\HistoricalNote{1}
\[
\begin{aligned}
\sin\delta\cos\varphi-\cos\delta\sin\varphi\cos\lambda&=-\cos h\cos A\\
\cos\delta\sin\lambda&=\cos h\sin A
\end{aligned}
\]
unde aequatio praecedens transit in hanc
\GaussVIPoliEquation{17}{\mathrm dh}{-\cos A\,\mathrm d\varphi-\cos\varphi\sin A\,\mathrm d\lambda}
Prorsus simili modo, si azimuthum stellae secundae in observatione altera statuitur $=A^{\prime}$, prodit e differentiatione aequationis $2$
\GaussVIPoliEquation{18}{\mathrm dh^{\prime}}{-\cos A^{\prime}\,\mathrm d\varphi-\cos\varphi\sin A^{\prime}\,\mathrm d\lambda}
E combinatione harum aequationum demanant sequentes
\GaussVIPoliEquation{19}{\mathrm d\varphi}{-\frac{\sin A^{\prime}}{\sin(A^{\prime}-A)}\mathrm dh+\frac{\SourceUncertain{\sin A\;{}^{\prime}}{\sin A}}{\sin(A^{\prime}-A)}\mathrm dh^{\prime}}
\GaussVIPoliEquation{20}{\cos\varphi\,\mathrm d\lambda}{\frac{\cos A^{\prime}}{\sin(A^{\prime}-A)}\mathrm dh-\frac{\cos A}{\sin(A^{\prime}-A)}\mathrm dh^{\prime}}

Hinc sponte patet, errores admodum considerabiles in determinatione tum elevationis poli tum temporis produci posse vel a levissimis erroribus altitudinum observatarum, si $\sin(A^{\prime}-A)$ fuerit quantitas perparva, i. e. si circulus verticalis secundus vel ipsi primo, vel ei qui primo oppositus est, valde vicinus fuerit: probe itaque cavendum est, ne stellae duae tali modo dispositae combinentur. Simul vero manifestum est, quoties $\sin(A^{\prime}-A)$ valorem considerabilem positivum seu negativum obtineat, errores observationum certe haud multum auctos in determinatione elevationis poli prodire posse. Idem valet de determinatione temporis, cuius quidem praecisio insuper ab altitudine poli ipsa pendet: hoc vero non methodo sed ipsius rei naturae tribuendum est, quum constet, determinationem temporis minori semper praecisione in latitudinibus maioribus effici, quam in locis aequatori magis vicinis. — Optima quidem semper optio esset, si ad-\par
\clearpage
\noindent\SourceLeaf{54}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries ELEVATIONEM POLI DETERMINANDI.\par}%
\makebox[12mm][r]{{\large\bfseries 49}}\par\nobreak\smallskip
\noindent hibeantur stellae tales, ut $A^{\prime}-A$ vel $A-A^{\prime}$ fiat proxime $=90^{0}$, i. e. si duo circuli verticales proxime sub angulis rectis se intersecent. In hoc casu facile demonstratur, valorem maximum ipsius $\mathrm d\varphi$ fieri $=\BareRoot{(\mathrm dh^2+\mathrm dh^{\prime2})}$, valoremque maximum ipsius $\mathrm d\lambda=\frac{\BareRoot{(\mathrm dh^2+\mathrm dh^{\prime2})}}{\cos\varphi}$. Quodsi itaque de singulis altitudinibus intra $10^{\prime\prime}$ certi esse possemus, error maximus in determinatione latitudinis foret $=14^{\prime\prime}$, maximusque error in determinatione anguli $\lambda$, $\frac{14^{\prime\prime}}{\cos\varphi}$; unde nostris regionibus error maximus in determinatione temporis $=1^{\prime\prime}5$ temporis. Vix opus erit monere, in hac errorum aestimatione ad solum effectum errorum in observationibus commissorum respici, quod utique sufficit, quum ipsae stellarum maiorum positiones nostra aetate tanta praecisione assignari queant, ut errores pro nihilo habere liceat.

\par\nobreak\vspace{.027\textheight}
\centerline{\rule{.22\textwidth}{.3pt}}\medskip
In lectionibus, quas proximo semestri hiberno habiturus sum

\noindent\textit{publice} h. IX theoriam motus cometarum parabolici illustrabo.

\noindent\hangindent=.12\linewidth\hangafter=1\relax\textit{privatim} h. X \textit{Astronomiam} tradam, audientibus simul copiam exercitationum practicarum tum in observationibus tum in calculo astronomico facturus.
\par\nobreak\vspace{.095\textheight}\nobreak
\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup

\thispagestyle{empty}
\noindent\SourceLeaf{55}\null\par
\clearpage
\begingroup
\pagestyle{empty}
\fancypagestyle{gaussVIGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][r]{%
    {\normalsize\bfseries 7\textsuperscript{*}}\hspace*{.18\textwidth}}}%
}
\SourceLeaf{56}
\pdfbookmark[0]{Anzeigen eigner Schriften}{orig-anzeigen-title}\hypertarget{orig-anzeigen-title}{}\zlabel{orig-anzeigen-title}
\vspace*{.19\textheight}
{\centering
{\Large\leavevmode
\pdfliteral direct{/Span << /ActualText (ANZEIGEN) >> BDC}%
\textls[160]{ANZEIGEN}%
\pdfliteral direct{EMC}\par}
\vspace{.72in}
{\large EIGNER\par}
\vspace{.72in}
{\LARGE\leavevmode
\pdfliteral direct{/Span << /ActualText (SCHRIFTEN.) >> BDC}%
\textls[620]{SCHRIFTEN}.%
\pdfliteral direct{EMC}\par}
}
\thispagestyle{gaussVIGathering}
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{57}\null\par
\clearpage

\fancyhead[L]{\small ANZEIGEN EIGNER SCHRIFTEN}
\begingroup
\pagestyle{empty}
\SourceLeaf{58}
\pdfbookmark[1]{Theoria motus corporum coelestium — Anzeige 1809}{orig-anzeige-theoria1809}
\vspace*{.367\textheight}
\noindent\makebox[\linewidth][c]{%
  \parbox{.62\linewidth}{%
    \centering\fontsize{8.9}{11}\selectfont
    \hrule height .3pt\smallskip
    Göttingische gelehrte Anzeigen.\enspace 1809. Junius 17.\par
    \smallskip\hrule height .3pt
  }%
}\par
\bigskip
{\fontsize{10}{12}\selectfont\textit{Theoria motus corporum coelestium in sectionibus conicis Solem ambientium.}}\newline
Auctore \textsc{Carolo Frid. Gauss.} Hamburgi 1809. Sumtibus \textit{Frid. Perthes} et \textit{J. H. Besser.} XII S. Vorrede, 228 S. Text und 20 S. Tabellen, nebst einer Kupfertafel. gr. Quart.

Mit demjenigen Theile der theorischen Astronomie, welcher die parabolische und elliptische Bewegung der Himmelskörper zum Gegenstande hat, haben sich bekanntlich viele Schriftsteller, und unter ihnen sogar Geometer vom ersten Range in eigenen Werken, beschäftigt: nach solchen Vorgängern durfte nur eine grosse Veranlassung eine neue Bearbeitung dieses Feldes motiviren. Dem eigentlichen Astronomen ist diese Veranlassung bekannt genug: nur solchen Freunden der Himmelskunde, die aus derselben kein Hauptgeschäft machen, und vielleicht, in den letzten verhängnissvollen Jahren, über die Angelegenheiten der Erde die Angelegenheiten des Himmels aus dem Gesicht verloren haben möchten, wollen wir mit Wenigem die Umstände in Erinnerung bringen, welche zunächst gegenwärtiges Werk veranlasst haben. Die Aufgabe, aus den nur eine mässig lange Zeit hindurch von der Erde aus beobachteten Bewegungen eines Himmelskörpers, von dem man nichts weiter weiss, als dass er in einem Kegelschnitte nach den \textsc{Kepler}schen Gesetzen sich um die Sonne bewegt, dessen Bahn mit hinreichender Genauigkeit zu bestimmen, war bisher eigentlich noch nie auf eine
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\ifcsname l@german\endcsname
  \language=\csname l@german\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
\thispagestyle{empty}
\noindent\SourceLeaf{59}%
\makebox[12mm][l]{{\large\bfseries 54}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent ernstliche Art bearbeitet. Allerdings sind einige auf dieses Problem Bezug habende Untersuchungen vorhanden: allein ohne den Scharfsinn und die analytische Kunst zu verkennen, wovon einige derselben Spuren zeigen, muss man den vorgeschlagenen Methoden doch alles absprechen. was zur wirklichen Brauchbarkeit erfordert wird, indem sie entweder statt möglich grösster Schärfe nur höchstens eine rohe Annäherung geben, oder statt eines geschmeidigen, für die wirkliche Anwendung geformten, Calculs nur einen verworrenen Haufen von unentwickelten und selbst den unverdrossensten Rechner zurückschreckenden Formeln aufstellen, oder endlich statt auf Beobachtungen, wie sie der heutige Zustand der practischen Astronomie erlaubt, anwendbar zu sein, selbst schon durch weit kleinere Fehler, als diejenigen, welche bei den Beobachtungen unvermeidlich sind, ganz unbrauchbar werden. Der Grund dieser Vernachlässigung eines Problems, welches unstreitig schon an sich von einem hohen Interesse ist, scheint zum Theil in dem Umstande zu liegen, dass diejenigen Geometer, welche sich mit jenem Problem beschäftigten, mit den Kräften und Bedürfnissen der Ausübung nicht vertraut genug waren, hauptsächlich aber wohl darin, dass die Geschichte der Astronomie noch keinen Fall aufgestellt hatte, wo das Bedürfniss einer angemessenen Auflösung der Aufgabe recht dringend, und ihr Nutzen recht fühlbar gewesen wäre. In der That, als \textsc{Kepler} nach Entdeckung seiner Gesetze die Bestimmung der Dimensionen der Bahnen der damals bekannten Planeten unternahm, stand ihm, ausser den schon sehr genau bekannten mittlern Bewegungen, ein Schatz von guten und vieljährigen \textsc{Tycho}nischen Beobachtungen zu Gebote, aus welchen er nur auswählen durfte, was er zur Anwendung seiner zwar schönen, aber doch speciellen, und, verhältnissmässig, kunstlosen Methoden jedesmal nöthig fand. Dieselben Hülfsquellen, oder vielmehr noch grössere, hatten \textsc{Kepler}'s Nachfolger, die bei dem Fortschreiten der Beobachtungskunst die schon ziemlich nahe bekannten Elemente der Planetenbahnen noch genauer zu bestimmen unternahmen.

Anders verhielt es sich bei den Cometen, in deren Bewegung man nach \textsc{Newton}'s Entdeckungen nur einen besondern Fall der allgemeinen \textsc{Kepler}'schen Gesetze erkannte. Diese Weltkörper sind gewöhnlich nur eine kurze Zeit sichtbar: die Erscheinung ihrer Bewegungen hängt von den zufälligen Stellungen ab, welche die Erde während jener Sichtbarkeit eingenommen hatte, und der Geometer, welcher die Bestimmung der Bahnen aus den Erscheinungen unternimmt,
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{60}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries THEORIA MOTUS CORPORUM COELESTIUM ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 55}}\par\nobreak\medskip
\noindent kann dazu unter den Beobachtungen nicht viel aussuchen, er muss sie nehmen, wie er sie vorfindet, wie sie der Zufall gegeben hat, nur höchst selten stehen ihm Beobachtungen zu Gebote, die unter solchen Umständen gemacht sind, wie er sie zur Anwendung von speciellen Methoden verlangen möchte. Das Problem also, aus einigen Beobachtungen eines Cometen dessen parabolische Bahn zu bestimmen, war eben so wichtig, als schwer. \textsc{Newton} selbst erkannte die Schwierigkeiten an, und wusste sie zu besiegen; mit welchem Eifer und mit welchem Erfolge man seit \textsc{Newton} bis zu unsrer Zeit sich mit dieser Aufgabe beschäftigt hat, ist bekannt genug. Allein zwischen dieser Aufgabe und der oben von uns erwähnten findet ein wesentlicher Unterschied Statt: in jener wird die Art des Kegelschnitts \textit{vorgeschrieben}, während sie in diesem aus der unendlichen Mannigfaltigkeit möglicher Kegelschnitte, von denen die Parabel nur Eine Art ist, ohne hypothetische Voraussetzungen, blos mit Hülfe der Beobachtungen selbst, ausgemittelt werden soll. Begreiflich erhält jene Aufgabe durch diese Einschränkung eine grosse Vereinfachung, welche man sich aber bei den meisten Cometen erlauben durfte, und erlauben musste, da der gewöhnlich ziemlich geringe Grad von Genauigkeit in den Beobachtungen und ihre kurze Dauer kaum jemals hinreichen. das Dasein einer Abweichung von der Parabel zu beweisen, und ihre Grösse zu bestimmen. Freilich hat man doch bei einigen Cometen diese Bestimmung wirklich versucht, allein, und dies ist wesentlich, immer erst, nachdem man schon eine parabolische Bahn berechnet hatte, die dann als Annäherung zu der zu bestimmenden Ellipse oder Hyperbel diente. So blieb also auch hier unser allgemeineres Problem gewissermassen entbehrlich.

Auch die Entdeckung eines neuen perennirenden Weltkörpers im Jahre 1781 machte das Bedürfniss einer Auflösung dieses Problems noch nicht fühlbar. Nachdem man die Unzulänglichkeit einer parabolischen Bahn eingesehen hatte, versuchte man einen Kreis, der bei der zufälliger Weise ziemlich kleinen Excentricität der Bahn des Planeten seine Bewegung während einiger Jahre erträglich genau darstellte; bei der so sehr langsamen Bewegung des Planeten, seiner geringen Entfernung von der Ecliptik und seinem noch ziemlich lebhaften Lichte war hier auch weiter kein \textit{periculum in mora}; ohne alle Mühe fand man ihn von einem Jahre zum andern wieder auf, und zur Bestimmung der Abweichung vom Kreise oder der wahren Ellipse durfte man also warten, bis man die Beobachtungen nach seiner Bequemlichkeit aussuchen konnte.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{61}%
\makebox[12mm][l]{{\large\bfseries 56}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Ganz anders aber verhielt es sich mit der im Jahr 1801 entdeckten Ceres. Dieser Weltkörper zeigt sich nur als Sternchen achter Gröse, ist nur mit Mühe und bei genauer Kenntniss seines jedesmaligen Platzes aus dem zahllosen Heere ganz ähnlicher Fixsterne herauszufinden: der Entdecker hatte ihn nur während des kurzen Zeitraums von 41 Tagen beobachtet, und als die Entdeckung in dem übrigen Europa bekannt wurde, war er bereits in den Sonnenstrahlen verloren, um erst nach einem Jahre in einer ganz verschiedenen Himmelsgegend wieder sichtbar zu werden. Jetzt galt es die möglich genaueste Vorhersagung des Orts, wo man ihn wieder zu suchen haben würde, und diese musste bloss auf die wenigen vorhandenen Beobachtungen und strengen Calcul, ohne unsichere Hypothesen, gegründet werden. Mehrere Astronomen versuchten die einfachste Hypothese, eine Kreisbahn, mit der sich die Beobachtungen freilich nur in eine unvollkommene Übereinstimmung bringen liessen, und deren Zulänglichkeit zur Wiederauffindung also wenigstens sehr precär blieb: in der That hat der Erfolg nachher bestätigt, dass diese Kreishypothese schon am Ende des Jahres 1801 um eilf Grade von dem wahren Orte des Planeten abwich, und diejenigen Astronomen, welchen das Glück zu Theil ward, denselben wieder aufzufinden, haben selbst erklärt, dass diese Wiederauffindung nach einer so fehlerhaften Hypothese unmöglich gewesen sein würde.

Dem Verfasser des vorliegenden Werks hatten sich im Sommer 1801 bei Gelegenheit einer ganz andern Beschäftigung einige Ideen dargeboten, die ihm zu einer Auflösung des erwähnten allgemeinen Problems führen zu können schienen. Zu einer andern Zeit würde er vielleicht diese Ideen, welche zunächst nur theoretischen Reiz für ihn hatten, nicht sogleich weiter verfolgt und ausgeführt haben: allein gerade in jenem Zeitpunkte, wo \textsc{Piazzis} Entdeckung die allgemeine Aufmerksamkeit gespannt hatte, und dessen Beobachtungen so eben ins Publicum gekommen waren, konnte er sich nicht enthalten, an diesen die practische Anwendbarkeit jener Ideen zu prüfen. Der Erfolg dieser Arbeit ist bekannt. Die bis dahin nicht geahnte Möglichkeit, aus einer kurzen Reihe von Beobachtungen eines Planeten eine schon sehr genäherte und zu seiner Wiederauffindung nach einem grössern Zeitraume überflüssig genaue Bestimmung seiner Bahn zu machen, war dadurch aufs schönste erwiesen, und die Brauchbarkeit der angewandten Methode bewährt: und wenn über die Allgemeinheit dieser Brauchbarkeit noch Zweifel hätten übrig bleiben können, so sind diese durch eben so
\par\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{62}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries THEORIA MOTUS CORPORUM COELESTIUM ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 57}}\par\nobreak\medskip
\noindent glückliche Erfolge bei drei andern seitdem entdeckten neuen Planeten auf das vollkommenste weggeräumt.

Jene Methoden sind die ersten Grundlagen des Werks, dem diese Anzeige gewidmet ist: allein die fortgesetzte Beschäftigung mit diesem Gegenstande hat dem Verfasser Gelegenheit gegeben, so viele wiederholte Zusätze und Abänderungen und Vervollkommnungen an denselben anzubringen, dass von ihrer ursprünglichen Gestalt fast gar keine Spuren übrig geblieben sind. Der Verfasser hofft daher, dass die Astronomen, welche von Anfang an ihr lebhaftes Interesse an diesen Untersuchungen und den Wunsch nach einer baldigen Bekanntmachung geäussert haben, mit der verspäteten Erscheinung nicht unzufrieden zu sein Ursache haben werden. Indem wir das Urtheil, in wie fern diese Hoffnung gegründet ist, den competenten Lesern des Werks selbst überlassen, begnügen wir uns hier, nur den Plan und Inhalt desselben in gedrängter Kürze darzulegen.

Jenes mehrerwähnte Problem war freilich die Veranlassung und der Hauptzweck des vorliegenden Werks: allein in der Ausführung konnte dasselbe doch nur ein Theil, ja nur der kleinere Theil desselben werden. Man wird leicht vermuthen, dass eine adäquate Auflösung desselben sich nicht geben liess, ohne eine Menge bisher noch unentwickelter Wahrheiten vorauszusetzen, die sich auf die Bewegung der Himmelskörper in Kegelschnitten beziehen. Diese neuen, auch an sich selbst schon sehr interessanten, Relationen waren so zahlreich, und standen unter sich in so inniger Verbindung, dass sie nothwendig im Zusammenhange vorgetragen werden mussten, daher ihnen die ganze erste Abtheilung des Werks gewidmet ist. Der Plan, wonach sie geordnet sind, ist sehr einfach: diese erste Abtheilung zerfällt in vier Abschnitte, wovon der erste und zweite die Relationen enthalten, die sich auf einen einzigen Ort des Himmelskörpers entweder in seiner Bahn, oder im Raume, beziehen; während der dritte und vierte Abschnitt die Relationen zwischen zweien oder mehreren Oertern entwickeln. Dass hier durchgehends neben den neuen Relationen auch die vornehmsten schon bekannten mit aufgeführt werden mussten, liess sich nicht wohl vermeiden: man wird indess letztere meistens in einer dem Verfasser eigenthümlichen Form entwickelt finden. Der beschränkte Raum dieser Blätter erlaubt es nicht, von allen hier abgehandelten Gegenständen auch nur eine Übersicht zu geben; wir schränken uns darauf ein, nur ein paar von denjenigen Untersuchungen zu berühren, die von etwas grösserem Umfange sind. Dahin gehört im ersten Abschnitte eine Digres-
\par\GaussVIGathering{VI.}{8}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{63}%
\makebox[12mm][l]{{\large\bfseries 58}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent sion über den Grad der Genauigkeit, den man im numerischen Calcul bei dem Gebrauche von Tafeln aller Art zu erreichen im Stande ist; ferner in demselben Abschnitte eine neue Methode, die Bewegung in solchen Ellipsen und Hyperbeln, welche sich der Parabel nähern, auf die Bewegung in der letztern zu reduciren; im zweiten Abschnitte ein Verfahren, die geocentrischen Örter der Himmelskörper mit Hülfe dreier Coordinaten zu bestimmen, worüber bekanntlich der Verfasser schon früher eine Abhandlung geliefert hatte, welches aber hier noch eine wesentliche Vervollkommnung erhält; eben daselbst die Bestimmung der Differential-Änderungen des geocentrischen Orts durch die Differential-Änderungen der einzelnen Elemente. Mit vorzüglicher Ausführlichkeit ist im dritten Abschnitte das äusserst wichtige Problem abgehandelt, aus zweien Örtern eines Himmelskörpers in seiner Bahn die Elemente zu bestimmen, wo besonders die zweite Auflösung zur Entwickelung von einer grossen Anzahl neuer Relationen Gelegenheit gegeben hat. Um die practische Brauchbarkeit der vorgetragenen Methoden desto besser ins Licht zu setzen, und das Studium derselben auch den weniger Geübten mehr zu erleichtern, sind die wichtigern Lehren durchgehends mit Beispielen erläutert, die an wirklichen Fällen gewählt sind und grössten Theils wieder unter einander im Zusammenhange stehen. Die Bewegung in der Hyperbel, die doch auch bei Cometen wirklich vorkommen kann, ist schon des analytischen Interesses wegen beinahe mit derselben Ausführlichkeit abgehandelt, wie die Bewegung in der Ellipse und Parabel.

Die in der ersten Abtheilung vorgetragenen Untersuchungen sind nun gleichsam der Stoff, aus welchem in der andern Abtheilung die Auflösung der grossen Aufgabe, aus der Zergliederung der geocentrischen Erscheinungen die Bahn des Himmelskörpers selbst zu bestimmen, zusammengesetzt wird. Eigentlich beruht dieses Geschäft wieder auf mehreren unter sich sehr verschiedenen Forderungen. Eine andere Arbeit ist nöthig, um zum ersten Male die noch ganz unbekannte Bahn eines Himmelskörpers näherungsweise zu bestimmen; eine andere, um die schon näherungsweise bekannten Elemente nach einer längern, vielleicht viele Jahre umfassenden, Reihe von Beobachtungen auszufeilen. Die erstere Aufgabe erfordert grössere Kunst, die andere grössere Arbeit. Zu jener wird man nicht mehr Beobachtungen anwenden, als eben nöthig sind, also, allgemein zu reden, drei, und das Problem, aus dreien vollständigen Beobachtungen die Bahn eines Himmelskörpers zu bestimmen, gewisser Maassen das Wich-
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{64}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries THEORIA MOTUS CORPORUM COELESTIUM ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 59}}\par\nobreak\medskip
\noindent tigste des ganzen Werks, macht den Inhalt des ersten Abschnitts der zweiten
Abtheilung aus. Die Auflösung selbst verträgt hier keinen Auszug; als eine
Probe von der Allgemeinheit ihrer Anwendbarkeit führen wir nur an, dass sie
in den drei erläuternden Beispielen mit gleichem Erfolge auf Beobachtungen,
die 22 Tage, auf solche, die 71 Tage, und auf solche, die 260 Tage von einander
abstehen, angewandt ist. Etwas Eigenthümliches ist es, dass man nach
Gefallen die kleinen Modificationen, welche von der Parallaxe und Aberration
herrühren, \textit{sogleich} ohne bedeutende Erschwerung der Arbeit mit in Betrachtung
ziehen kann, und also ihretwegen nicht nöthig hat, eine doppelte Rechnung zu
führen.

Unter gewissen Umständen, besonders wenn die Ebene der Bahn wenig
gegen die Ecliptik geneigt ist, würde es nicht zweckmässig sein, die Bestimmung
der Elemente auf drei vollständige Beobachtungen zu gründen: man muss
vier Beobachtungen zum Grunde legen, worunter aber nur zwei vollständige zu
sein brauchen. So ergibt sich eine neue Aufgabe, welcher der zweite Abschnitt
gewidmet ist. Ein Beispiel, von der Vesta hergenommen, wo die äussersten Beobachtungen
162 Tage von einander entfernt liegen, erläutert diese Methode.
Auch hier kann man, wenn man will, \textit{sogleich} auf Parallaxe und Aberration
Rücksicht nehmen.

Zu der schärfern Ausfeilung der Elemente eines Himmelskörpers hat man,
gerade umgekehrt, nicht die möglich kleinste Zahl von Beobachtungen, sondern
so viele, als nur zu Gebote stehen, anzuwenden. Wie man sich dabei zu verhalten
habe, lehrt der dritte Abschnitt. Hier war der Ort, die Haupt-Momente
von einer für jede Anwendung der Mathematik auf die Körperwelt höchst wichtigen
Frage zu entwickeln, wie Beobachtungen und Messungen, die bei der Unvollkommenheit
unsrer Sinne und Werkzeuge unvermeidlich immer mit Fehlern,
wenn auch noch so geringen, behaftet sind, am zweckmässigsten zur Festsetzung
von Resultaten zu combiniren sind. Die Grundsätze, welche hier ausgeführt
werden, und welche von dem Verfasser schon seit 14 Jahren angewandt, und von
demselben schon vor geraumer Zeit mehreren seiner astronomischen Freunde mitgetheilt
waren, führen zu derjenigen Methode, welche auch \textsc{Legendre} in seinem
Werke: \textit{Nouvelles méthodes pour la détermination des orbites des comètes}, vor einigen
Jahren unter dem Namen \textit{Méthode des moindres carrés} aufgestellt hat: die
Begründung der Methode, welche von dem Verfasser gegeben wird, ist diesem
\par\GaussVIGathering{}{8\textsuperscript{*}}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{65}%
\makebox[12mm][l]{{\large\bfseries 60}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent ganz eigenthümlich. Eine weitere Ausführung hat man von demselben in der
Folge zu erwarten.

Um eine \textit{bleibende} Übereinstimmung der Elemente mit den Bewegungen eines
Planeten zu erreichen, darf man sich nicht auf eine rein elliptische Bewegung
einschränken: man muss dazu nothwendig die von den andern Planeten
hervorgebrachten Störungen mit in Betrachtung ziehen. Die Berechnung der Störungen
selbst lag natürlich ausser dem Plane eines Werks, welches nur der Bewegung
nach den \textsc{Kepler}schen Gesetzen gewidmet ist: allein von den nöthigen
Operationen, um eine Planetenbahn mit Rücksicht auf die schon berechneten
Störungen zu verbessern, und so gleichsam die lezte Hand an dieselbe zu legen,
sind im vierten und letzten Abschnitte wenigstens die Haupt-Momente angedeutet.

Wir schliessen diese Anzeige mit dem Wunsche, dass dieses Werk, die
Frucht einer siebenjährigen Beschäftigung mit diesen Untersuchungen, dazu beitragen
möge, die Freunde dieses wichtigsten und schönsten Theils der theorischen
Astronomie zu vermehren, und den Astronomen selbst ihre bei dem steten
Wachsthume der Wissenschaft an Umfang zunehmenden Arbeiten zu erleichtern.
\par\nobreak\vspace{.15\linewidth}
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.3pt}}\par
\par\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIAngle}[6]{%
  \makebox[17pt][r]{$#1$}\makebox[4pt][l]{${}#2$}\hspace{2pt}%
  \makebox[12pt][r]{$#3$}\makebox[4pt][l]{${}#4$}\hspace{2pt}%
  \makebox[12pt][r]{$#5$}\makebox[18pt][l]{${}#6$}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{66}%
\pdfbookmark[1]{Disquisitio de elementis ellipticis Palladis — Anzeige 1810}{orig-anzeige-palladis1810}\par
\vspace*{.30\textheight}
\noindent\makebox[\linewidth][c]{%
  \parbox{.60\linewidth}{\centering\fontsize{8.5}{10}\selectfont
    \rule{\linewidth}{.3pt}\par\nobreak\smallskip
    Göttingische gelehrte Anzeigen. 1810. December 13.\par\nobreak\smallskip
    \rule{\linewidth}{.3pt}\par
  }%
}\par\nobreak\medskip
\indent Am 25. November übergab Herr Prof. \textsc{Gauss} der königl. Societät der Wissenschaften
eine Vorlesung:\par\nobreak\smallskip
\noindent\makebox[\linewidth][c]{%
  \parbox{\linewidth}{\centering
    \textit{Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum}\\
    1803, 1804, 1805, 1807, 1808, 1809.\par
  }%
}\par\nobreak\smallskip
\indent Seit drei Jahren hatte der Verfasser keine neue Rechnungen über die Bahn
der Pallas angestellt. Die Beobachtungen vom Jahre 1808 waren bei der grossen
Lichtschwäche des Planeten sehr dürftig und mangelhaft gewesen, und sind zum
Theil erst später bekannt geworden, daher es nicht der Mühe werth schien, schon
damals die Elemente darnach zu verbessern. Erst nachdem Herr Prof. \textsc{Gauss} die
Beobachtungen der Pallas von 1809, welche von \textsc{Bouvard} auf der kaiserl. Sternwarte
in Paris angestellt waren, erhalten hatte, berechnete er nebst der Opposition
von 1809 zugleich die von 1808 (s. diese Gel. Anz. 1810 Febr. 24). Die fernere
Discussion aller bisher beobachteten sechs Oppositionen ergab das Resultat,
dass eine elliptische Bahn nicht mehr zureicht, sie alle genau darzustellen: eine
Folge der grossen Störungen, die dieser Planet von den übrigen, und besonders
von dem Jupiter, erleidet. Herr Prof. \textsc{Gauss} hat dies auf eine doppelte Art gezeigt.
Zuvörderst berechnete er drei Systeme von elliptischen Elementen, jedes
aus vier Oppositionen, nemlich das erste aus denen von 1803, 1804, 1805, 1807;
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{67}%
\makebox[12mm][l]{{\large\bfseries 62}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent das zweite aus denen von 1804, 1805, 1807, 1808; das dritte aus den Oppositionen
von 1805, 1807, 1808, 1809, unter denen sich nur kleine Verschiedenheiten
hätten zeigen müssen, wenn die Bewegung rein elliptisch wäre. Wir stellen
hier diese drei Systeme neben einander:
\par\nobreak\smallskip
\noindent\makebox[\linewidth][c]{%
  \small\setlength{\tabcolsep}{8pt}%
  \begin{tabular}{c|l|l|l}
    & \multicolumn{1}{c|}{I.} & \multicolumn{1}{c|}{II.} & \multicolumn{1}{c}{III.}\\\hline
    $A$ & \GaussVIAngle{221}{^{0}}{39}{^{\prime}}{30}{^{\prime\prime}4} & \GaussVIAngle{221}{^{0}}{34}{^{\prime}}{56}{^{\prime\prime}7} & \GaussVIAngle{221}{^{0}}{23}{^{\prime}}{24}{^{\prime\prime}6}\\
    $B$ & \multicolumn{1}{r|}{$770.2143$} & \multicolumn{1}{r|}{$770.4467$} & \multicolumn{1}{r}{$770.9265$}\\
    $C$ & \GaussVIAngle{121}{}{3}{}{11}{.4} & \GaussVIAngle{121}{}{5}{}{22}{.1} & \GaussVIAngle{120}{}{58}{}{4}{.8}\\
    $D$ & \GaussVIAngle{172}{}{28}{}{56}{.9} & \GaussVIAngle{172}{}{28}{}{46}{.8} & \GaussVIAngle{172}{}{27}{}{52}{.4}\\
    $E$ & \GaussVIAngle{34}{}{37}{}{41}{.0} & \GaussVIAngle{34}{}{37}{}{31}{.5} & \GaussVIAngle{34}{}{36}{}{49}{.4}\\
    $F$ & $0.2450198$ & $0.2447624$ & $0.2446335$\\
    $G$ & $0.4423149$ & $0.4422276$ & $0.4420473$
  \end{tabular}%
}\par\nobreak\smallskip
\indent wo\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
\begin{tabular}{@{}l@{\enspace}l@{}}
  $A$ & Epoche der mittlern Länge 1803 für den Meridian von Göttingen\\
  $B$ & mittlere tägliche tropische Bewegung\\
  $C$ & Länge der Sonnennähe 1803\\
  $D$ & Länge des aufsteigenden Knotens 1803\\
  $E$ & Neigung der Bahn\\
  $F$ & Excentricität\\
  $G$ & Logarithm der halben grossen Axe
\end{tabular}\par\nobreak\smallskip
\noindent bedeutet. So nothwendig es nun sein wird, die Störungen der Pallas durch die
andern Planeten mit in Rechnung zu bringen, wenn man eine bleibende Übereinstimmung
der Erscheinungen mit der Rechnung beabsichtigt, so wird man doch
auch künftig zu manchen Zwecken eine rein-elliptische Bahn vorziehen, wenn
man dadurch den unerträglich weitläuftigen Rechnungen ausweichen kann, die
die grosse Anzahl der Störungsgleichungen sonst nothwendig machen würde. Namentlich
ist es, wenn es bloss die Wiederauffindung des Planeten gilt, gewiss
bequemer, rein-elliptische Elemente auf die zunächst vorhergegangenen vier Oppositionen
zu gründen, und darnach die Ephemeride zu construiren, welche nach
einem Jahre noch nicht sehr viel vom Himmel abweichen kann. Deshalb hat
Herr Prof. \textsc{Gauss} auch die im Octoberheft der Mon. Corresp. abgedruckte Ephemeride
für die Bewegung der Pallas in ihrer nächsten Erscheinung nach dem
obigen III. System von Elementen berechnet.

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{68}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{6.4}{7.6}\selectfont\bfseries DISQUISITIO DE ELEMENTIS ELLIPTICIS PALLADIS EX OPPOSITIONIBUS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 63}}\par\nobreak\medskip
\indent Die zweite Art, wie Herr Prof. \textsc{Gauss} den Einfluss der Störungen nachgewiesen
hat, besteht in der Berechnung von rein-elliptischen Elementen, die sich
an \textit{alle} sechs Oppositionen \textit{möglichst} genau anschliessen, und die dessen ungeachtet
sich von den einzelnen beobachteten Örtern bedeutend entfernen. Wir setzen
auch dieses \textit{vierte} System von Elementen hier her:
\par\nobreak\smallskip
\GaussNewcommand{\GaussVIElementLeaders}{%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.%
}
\noindent\makebox[\linewidth][c]{%
  \small\setlength{\tabcolsep}{5pt}%
  \begin{tabular}{cll}
    $A$ & \GaussVIElementLeaders & \GaussVIAngle{221}{^{0}}{34}{^{\prime}}{53}{^{\prime\prime}64}\\
    $B$ & \GaussVIElementLeaders & \multicolumn{1}{r}{$770.5010$}\\
    $C$ & \GaussVIElementLeaders & \GaussVIAngle{121}{}{8}{}{8}{.54}\\
    $D$ & \GaussVIElementLeaders & \GaussVIAngle{172}{}{28}{}{12}{.43}\\
    $E$ & \GaussVIElementLeaders & \GaussVIAngle{34}{}{37}{}{28}{.35}\\
    $F$ & \GaussVIElementLeaders & $0.2447424$\\
    $G$ & \GaussVIElementLeaders & $0.4422071$
  \end{tabular}%
}\par\nobreak\smallskip
\indent Die Fehler dieser Elemente stellt folgende Übersicht dar:\par\nobreak\smallskip
\GaussNewcommand{\GaussVIError}[2]{\makebox[11pt][c]{$#1$}\makebox[39pt][r]{$#2$}}
\noindent\makebox[\linewidth][c]{%
  \small\setlength{\tabcolsep}{4pt}%
  \begin{tabular}{c|c|c}
    Opposition & \multicolumn{2}{c}{Unterschied}\\
    von & der heliocentr. Länge & der geocentr. Breite\\\hline
    1803 & \GaussVIError{-}{111^{\prime\prime}00} & \GaussVIError{-}{8^{\prime\prime}31}\\
    1804 & \GaussVIError{+}{59.18} & \GaussVIError{-}{36.67}\\
    1805 & \GaussVIError{+}{19.92} & \GaussVIError{+}{0.07}\\
    1807 & \GaussVIError{+}{85.77} & \GaussVIError{+}{25.01}\\
    1808 & \GaussVIError{+}{135.88} & \GaussVIError{+}{28.72}\\
    1809 & \GaussVIError{-}{216.54} & \GaussVIError{+}{83.01}
  \end{tabular}%
}\par\nobreak\smallskip
\indent Den Hauptinhalt der vorliegenden Abhandlung macht die Entwickelung der
Methoden aus, wie diese verschiedenen Systeme von Elementen gefunden sind,
und in dieser Rücksicht kann dieselbe als eine Art von Supplement zu einigen
Abschnitten der \textit{Theoria motus corporum coelestium} betrachtet werden. Die Aufgabe,
aus vier beobachteten Örtern eines Himmelskörpers seine Bahn zu bestimmen,
war in jenem Werke zwar schon umständlich abgehandelt, und zwei Auflösungen
gegeben, eine für den Fall, wo die Bahn noch ganz unbekannt ist, und
eine für den Fall, wo die schon näherungsweise bekannte Bahn verbessert werden
soll. Letztere hätte also auch zur Bestimmung obiger drei Systeme von Elementen
in Anwendung gebracht werden können; allein gerade im vorliegenden
Fall, wo die vier Beobachtungen Oppositionen sind, hat Herr Prof. \textsc{Gauss} es vortheilhafter
gefunden, eine ganz andere Methode zu gebrauchen, welche in der
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\ifcsname l@german\endcsname
  \language=\csname l@german\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
\thispagestyle{empty}
\noindent\SourceLeaf{69}%
\makebox[12mm][l]{{\large\bfseries 64}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Abhandlung ausführlich erklärt, und durch das Beispiel der wirklichen Berechnung
des dritten Systems der Elemente noch mehr erläutert ist. Eine nähere
Beschreibung dieser Methode hier zu geben verstattet der Raum nicht.

Die Berechnung des vierten Systems von Elementen ist nach den Grundsätzen
geführt, die in dem 3. Abschnitt des 2. Buchs der \textit{Theoria motus corporum
coelestium} entwickelt sind, und die vorliegende Abhandlung gibt auch hiezu mehrere
Zusätze, die hoffentlich den Astronomen nicht unwillkommen sein werden.
Zuerst eine bequeme Berechnung der Differential-Änderungen der heliocentrischen
Länge und der geocentrischen Breite aus den Differential-Änderungen der
einzelnen Elemente. Sodann ein eigenes Verfahren, die unbekannten Grössen
dem oben erwähnten Grundsatze gemäss zu bestimmen. Sind nemlich $w,w^{\prime},w^{\prime\prime}$
u. s. w. die vorgegebenen linearen Functionen der unbekannten Grössen $p,q,r$
u. s. w., und soll das Aggregat $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+$ u. s. w. ein Kleinstes werden,
so erhält man leicht so viele lineäre Gleichungen, als unbekannte Grössen
sind, aus denen diese durch Elimination bestimmt werden müssen. Diese Elimination
ist aber, wenn die Anzahl der unbekannten Grössen etwas beträchtlich
ist, eine äusserst beschwerliche Arbeit, und zwar deswegen, weil jede der Gleichungen
alle unbekannten Grössen enthält. Herr Prof. \textsc{Gauss} hat diese Arbeit
sehr bedeutend abgekürzt; denn obgleich er die Auflösung auch auf so viele lineäre
Gleichungen, als unbekannte Grössen sind, zurückführt, so sind diese
Gleichungen so beschaffen, dass nur die erste alle unbekannten Grössen enthält,
aber die zweite von $p$, die dritte von $p$ und $q$; die vierte von $p,q$ und $r$ frei
ist u. s. w., daher die Bestimmung der unbekannten Grössen in der umgekehrten
Ordnung nur noch wenige Mühe macht. Ausserdem hat diese Methode noch den
Vortheil, dass man den kleinsten Werth von $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+$ u. s. w. im voraus
angeben, und so die Vergleichung desselben mit dem nachher berechneten,
wenn in $w,w^{\prime},w^{\prime\prime}$ etc. die für die unbekannten Grössen gefundenen Werthe substituirt
werden, zu einer Controlle der Rechnung benutzt werden kann.
\par\nobreak\vspace{.073\textheight}\nobreak
\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\ifcsname l@german\endcsname
  \language=\csname l@german\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
\fancypagestyle{gaussVICometReviewGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries 9}\hspace*{.18\textwidth}}}%
}
\SourceLeaf{70}
\pdfbookmark[1]{Observationes cometae secundi a. 1813 — Anzeige 1814}{orig-anzeige-cometae1814}
\vspace*{.045\textheight}
\noindent\makebox[\linewidth][c]{%
  \parbox{.60\linewidth}{%
    \centering\fontsize{8.9}{11}\selectfont
    \hrule height .3pt\smallskip
    Göttingische gelehrte Anzeigen.\enspace 1814. Januar 3.\par
    \smallskip\hrule height .3pt
  }%
}\par\bigskip
Wir haben noch die Anzeige einer kleinen vom Prof. \textsc{Gauss} am 10. Sept.
des vorigen Jahrs der königl. Societät überreichten Abhandlung nachzuholen,
überschrieben:
\begin{center}
\fontsize{10}{12}\selectfont
\textit{Observationes cometae secundi a.} 1813 \textit{in observatorio Gottingensi factae, adiectis}\\
\textit{nonnullis adnotationibus circa calculum orbitarum parabolicarum.}
\end{center}
Dieser Comet wurde bekanntlich am 3. April des vorigen Jahrs von unserm
Herrn Prof. \textsc{Harding} im Poniatovskischen Stier entdeckt: die auf der hiesigen
Sternwarte angestellten Beobachtungen desselben gehen vom 9. bis 25. April.
Man findet sie in der Abhandlung \textit{vollständig}: da indessen der grössere Theil derselben
auch schon an einem andern Ort bekannt gemacht ist, so übergehen wir
sie hier mit Stillschweigen, und heben aus der Abhandlung nur die parabolische
Bahn aus, welche Prof. \textsc{Gauss} den Herrn Dr. \textsc{Gerling} in Cassel nach den hiesigen
und einigen Bremer und Pariser Beobachtungen zu berechnen veranlasste:
\begin{center}\small
Durchgangszeit durch die Sonnennähe 1813 Mai 19. $10^{\mathrm h}\;24^{\mathrm m}\;5^{\mathrm s}$\\
M. Z. in Göttingen
\end{center}
\begin{center}\small
\begin{tabular}{@{}l@{\qquad}r@{}}
Länge der Sonnennähe $\quad.\;.\;.\;.$ & $197^{0}\;43^{\prime}\;7^{\prime\prime}7$\\
Länge des aufsteigenden Knoten $\quad,$ & $42\;40\;15.2$\\
Neigung der Bahn $\quad.\;.\;.\;.\;.\;.$ & $81\quad2\;11.8$\\
Logarithm des kleinsten Abstandes & $0.0849212$\\
\multicolumn{2}{l}{Bewegung \textit{rückläufig.}}
\end{tabular}\end{center}

\thispagestyle{gaussVICometReviewGathering}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{71}%
\makebox[12mm][l]{{\large\bfseries 66}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Noch vor wenigen Jahrzehnden war die Anzahl der Personen in ganz Europa,
die eine Cometenbahn zu berechnen im Stande waren, nur klein: gegenwärtig
ist dieses Geschäft durch vervollkommnete Methoden so erleichtert und
vereinfacht, dass ein sonst fähiger Kopf sich ohne Schwierigkeit damit vertraut
machen, und in weniger Stunden, als sonst Tage erforderlich waren, eine Cometenbahn
bestimmen kann. Zur \textit{ersten} Berechnung einer Bahn aus drei Beobachtungen
lässt die bequeme Methode des Herrn Dr. \textsc{Olbers} fast nichts zu wünschen
übrig, wenn man anders Beobachtungen wählen kann, bei welchen die
Richtung der geocentrischen Bewegung nicht zu nahe an die Richtung des grössten
Kreises fällt, welcher durch den mittelsten geocentrischen Ort des Cometen
und den entsprechenden Sonnenort auf der Himmelskugel gezogen wird. Der
zweite Theil der vorliegenden Abhandlung hat zum Zweck, einige Punkte dieser
schönen Methode noch etwas mehr zu vereinfachen, und zur numerischen
Berechnung noch etwas bequemer zu machen. Dieser Versuch betrifft das indirecte
Verfahren, wodurch genäherte Werthe der Abstände des Cometen von der
Sonne und der Chorde zwischen den beiden äussern Örtern bestimmt werden.
Dass diess Verfahren indirect ist, könnte nur ein im astronomischen Calcul Unerfahrner
der Methode zum Vorwurf machen: aber die Einrichtung, welche ihm
\textsc{Olbers} gegeben hat, ist mit der Unbequemlichkeit verbunden, dass in den meisten
Fällen, auch wenn man übrigens, wie billig bei einer ersten Näherung, nicht
die äusserste Schärfe in die Rechnung legen will, doch die kleinern Tafeln mit
fünf Decimalen dabei zu grosse Fehler hervorbringen würden, weil mehrere ihrer
Natur nach sehr kleine Grössen in der Form von Differenzen anderer, welche
beinahe gleich werden, erscheinen. Prof. \textsc{Gauss} suchte dieser Unbequemlichkeit
dadurch zu begegnen, dass er durch Einführung mehrerer Hülfsgrössen,
welche vermittelst der kleinen Tafeln immer hinreichend genau bestimmt werden
können, den Formeln für die Abstände von der Sonne und die Chorde eine andere
Gestalt gab, bei welcher auch die nachmaligen Versuche der indirecten Auflösung
noch etwas an Bequemlichkeit zu gewinnen scheinen. Einen Auszug vertragen
diese Umformungen nicht, wenn wir nicht diesen Theil der Abhandlung
hier ganz abschreiben wollen: wir verweisen also auf den nächstens erscheinenden
zweiten Band der Commentationen der Societät, in welchem die ganze Abhandlung
bereits abgedruckt ist.

Der Verfasser glaubte manchem einen Dienst zu erweisen, wenn er mit den
\par\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\noindent\SourceLeaf{72}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries OBSERVATIONES COMETAE ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 67}}\par\nobreak\smallskip
\noindent ihm hier eigenthümlichen Abänderungen zugleich eine gedrängte Übersicht der
sämmtlichen übrigen Operationen verbinde, die zur ersten Bestimmung einer Cometenbahn
erforderlich sind. Wir bemerken dabei, dass auch einige der andern
Formeln hier in einer von der sonst gewöhnlichen verschiedenen Gestalt erscheinen,
bei welcher man aber nur in der Voraussetzung noch etwas an Kürze
gewinnt, dass man sich dabei der von dem Verfasser vor einem Jahre bekannt
gemachten Tafel zur unmittelbaren Berechnung der Logarithmen von Summen
und Differenzen bedient. Man hat auf diese Weise hier auf zwei oder drei Seiten
alles beisammen, was ausser den Tafeln zu der Berechnung einer Cometenbahn
nöthig ist, und alles ist zugleich durch ein Beispiel an dem letzten Cometen
erläutert, wo der Verfasser aus seinen Beobachtungen vom 7., 14. und
21. April Elemente ableitet, welche von den oben mitgetheilten und auf die gesammten
Beobachtungen gegründeten nur unbedeutend verschieden sind.
\par\nobreak\vspace{.095\textheight}\nobreak
\centerline{\rule{.25\textwidth}{.3pt}}

\clearpage
\SourceLeaf{73}%
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1808. December 5.}{orig-review1808}
\vspace*{.055\textheight}
\noindent\makebox[\linewidth][c]{%
  \parbox{.60\linewidth}{%
    \centering\fontsize{8.9}{11}\selectfont
    \hrule height .3pt\smallskip
    Göttingische gelehrte Anzeigen.\enspace 1808. December 5.\par
    \smallskip\hrule height .3pt
  }%
}\par
\bigskip
\begingroup
\ifcsname l@german\endcsname
  \language=\csname l@german\endcsname\relax
  \lefthyphenmin=2 \righthyphenmin=2
\fi
Das vor kurzem erschienene Programm, worin Hr. Prof. \textsc{Gauss} seine Vorlesungen
für das gegenwärtige Winter-Halbjahr ankündigt, hat vornehmlich zum
Zweck, die Astronomen auf die Vortheile aufmerksam zu machen, welche man
aus den jetzt mit Unrecht zu sehr vernachlässigten \textit{Sternhöhen} für Zeit- und Breitenbestimmungen
ziehen kann. Es ist zwar nicht zu läugnen, dass diese Gattung
von Beobachtungen, besonders mit Reflexions-Instrumenten, schwieriger
ist, und mehr Übung erfordert, als Sonnen-Beobachtungen: indess ist es eben
so gewiss, dass diese Schwierigkeiten nicht unüberwindlich sind, und dass die
darauf gewandte Mühe sich in sehr vielen Fällen vielfach belohnt. Vorzüglich
ist die Anwendung der Sternhöhen reisenden Beobachtern und Seefahrern sehr
zu empfehlen, nicht bloss desswegen, weil sie die oft vereitelten Sonnenhöhen
oftmals ersetzen können, sondern auch, weil jene einen wichtigen Vortheil geben
können, den man entbehren muss, wenn man sich auf letztere einschränkt.
Durch einzelne Sonnenhöhen kann man nur dann die Zeitbestimmung erhalten,
wenn man die Breite schon kennt, und umgekehrt muss jene als bekannt vorausgesetzt
werden, wenn man die Breite durch eine Sonnenhöhe ausser dem
Meridian bestimmen will. Durch die Verbindung zweier Sonnenhöhen kann
man allerdings Zeit und Breite zugleich nach bekannten Methoden bestimmen:
allein, wenn das Resultat einige Schärfe haben soll, müssen jene Beobachtungen
\par\clearpage
\endgroup
\noindent\SourceLeaf{74}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries METHODUS PECULIARIS ELEVATIONEM POLI DETERMINANDI.\par}%
\makebox[12mm][r]{{\large\bfseries 69}}\par\nobreak\smallskip
\noindent nothwendig ziemlich weit von einander entfernt sein, wobei also eine gute Uhr
ein wesentliches Bedürfniss ist, und zur See ausserdem noch die Bewegung des
Schiffes in Betrachtung gezogen werden muss. Dagegen kann man aus der Verbindung
der beobachteten Höhe eines Sternes mit der (wenn man will, unmittelbar
nachher) beobachteten Höhe eines zweiten Sterns allemal Zeit und Breite zugleich
mit grosser Schärfe bestimmen, wenn nur die Sterne selbst schicklich gewählt
sind: der Gang der Uhr braucht dabei nur so weit zuverlässig bekannt zu
sein, dass man die Zwischenzeit zwischen den beiden Beobachtungen in Sternzeit
verwandeln kann. Die Auflösung dieses Problems lässt sich sogleich ohne
Mühe auf die Auflösung dreier sphärischer Dreiecke zurückführen, wobei indess
der numerische Calcul etwas weitläuftig wird. Hr. Prof. \textsc{Gauss} hat aber eine
merklich kürzere Auflösung bloss auf analytischem Wege entwickelt, welche zugleich
als eine Bestätigung angesehen werden kann, dass alles, was aus geometrischen
Betrachtungen geschlossen wird, immer wenigstens eben so einfach und
elegant durch die Analyse gefunden werden kann, wenn diese auf eine schickliche
Art angewandt wird. Auch zum practischen Gebrauch wird man die gegenwärtige
Auflösung weit bequemer finden, als diejenige welche Hr. \textsc{Kraft} im
13. Bande der \textit{Nova Acta Petropol.} für dasselbe Problem (nur mit der, jedoch
unwesentlichen, Einschränkung, dass die beiden Höhenmessungen gleichzeitig
sein sollen) gegeben hat: eine noch bequemere indirecte Auflösung verspricht der
Verfasser bei einer andern Gelegenheit mitzutheilen. Überdiess enthält die gegenwärtige
Abhandlung die Entwickelung der Umstände, auf welche man bei der
Wahl der Sterne zu sehen hat, damit die Resultate möglichst genau ausfallen,
und die Erläuterung des gelehrten Verfahrens durch die wirkliche Anwendung
auf ein paar auf der hiesigen Sternwarte gemessene Sternhöhen, aus denen die
Polhöhe mit der von \textsc{Tob. Mayer} festgesetzten auf $7^{\prime\prime}$ übereinstimmend, und die
Zeitbestimmung nur um eine halbe Zeitsecunde verschieden von der an demselben
Tage auf andere Art ausgemittelten abgeleitet wird.
\par\nobreak\vspace{.055\textheight}\nobreak
\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup

\thispagestyle{empty}
\noindent\SourceLeaf{75}\null\par
\clearpage
\thispagestyle{empty}
\SourceLeaf{76}
\pdfbookmark[0]{Verschiedene Aufsätze über Astronomie}{orig-astronomie-title}\hypertarget{orig-astronomie-title}{}\zlabel{orig-astronomie-title}
\vspace*{.265\textheight}
{\centering
{\Large VERSCHIEDENE AUFSÄTZE\par}
\vspace{.72in}
{\large ÜBER\par}
\vspace{.72in}
{\LARGE\leavevmode
\pdfliteral direct{/Span << /ActualText (ASTRONOMIE.) >> BDC}%
\textls[640]{ASTRONOMIE}.%
\pdfliteral direct{EMC}\par}
}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{77}\null\par
\clearpage

\fancyhead[L]{\small VERSCHIEDENE AUFSÄTZE ÜBER ASTRONOMIE}
\begingroup
\pagestyle{empty}
\fancypagestyle{gaussVIGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{10}}\hspace*{.18\textwidth}}}%
}
\SourceLeaf{78}%
\pdfbookmark[1]{Berechnung des Osterfestes}{orig-osterfest1800}
\vspace*{.11\textheight}
{\centering{\large BERECHNUNG DES OSTERFESTES.\par}}
\bigskip
\noindent\makebox[\linewidth][c]{%
  \parbox{.79\linewidth}{%
    \centering\fontsize{8.4}{11}\selectfont
    \hrule height .3pt\smallskip
    Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
    herausgegeben vom Freiherrn \textsc{von Zach}.\enspace August 1800.\par
    \smallskip\hrule height .3pt
  }%
}\par
\bigskip
Die Absicht dieses Aufsatzes ist nicht, das gewöhnliche Verfahren zur Be\-stimmung
des Osterfestes zu erörtern, das man in jeder Anweisung zur mathematischen
Chronologie findet, und das auch an sich leicht genug ist, wenn man
einmal die Bedeutung und den Gebrauch der dabei üblichen Kunstwörter, \textit{güldne
Zahl}, \textit{Epacte}, \textit{Ostergränze}, \textit{Sonnenzirkel} und \textit{Sonntagsbuchstaben} weiss, und die
nöthigen Hülfstafeln vor sich hat: sondern von dieser Aufgabe eine von jenen
Hülfsbegriffen unabhängige und blos auf den einfachsten Rechnungs-Operationen
beruhende rein analytische Auflösung zu geben. Hoffentlich wird dieselbe
nicht allein dem blossen Liebhaber, dem jene Methode nicht geläufig ist, oder
der wohl in den Fall kommt, die Bestimmung der Zeit des Osterfestes unter Umständen,
wo ihm die nöthigen Hülfsmittel nicht zur Hand sind, oder für ein Jahr,
worüber er keinen Kalender nachschlagen kann, auf der Stelle zu wünschen,
nicht unangenehm sein, sondern sich auch dem Kenner durch ihre Einfachheit
und Geschmeidigkeit empfehlen. Die folgenden Vorschriften, die jeder, der es
der Mühe werth hält, leicht wird ins Gedächtniss fassen können, gelten für zwei
Jahrhunderte, von 1700 bis 1899; sie können aber auch leicht, durch gehörige
Veränderung der darin vorkommenden beständigen Zahlen und mit Beifügung
einer unerheblichen Ausnahme, die eine Folge der Einrichtung unsers Kalenders
ist, und zufälliger Weise während jenes Zeitraumes nicht Statt findet, für jedes
andere gegebene Jahrhundert eingerichtet werden.

\thispagestyle{gaussVIGathering}
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\footnoterule}{\kern-3pt\hrule width .257\linewidth\kern2.6pt}
\thispagestyle{empty}
\noindent\SourceLeaf{79}%
\makebox[12mm][l]{{\large\bfseries 74}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\expandafter\def\csname HistoricalNoteText2\endcsname{Der Grund davon liegt darin, dass $a$ nur 19 verschiedene Werthe $(0,\ 1,\ 2\ldots18)$ bekommen
kann, und folglich auch $d$ nur eben so viele, unter welchen der Werth 29 nicht mit begriffen ist.}
I. Man dividire die Zahl des Jahres, für welches man Ostern berechnen
will, mit 19, mit 4 und mit 7, und nenne die Reste aus diesen Divisionen, respective
$a$, $b$ und $c$. Geht eine Division auf, so setzt man den zugehörigen Rest
$=0$; auf die Quotienten wird gar keine Rücksicht genommen. Eben das gilt
von den folgenden Divisionen.

II. Man dividire ferner $19a+23$ mit 30, und nenne den Rest $d$.

III. Endlich dividire man $2b+4c+6d+3$, oder $2b+4c+6d+4$, je
nachdem das vorgegebene Jahr zwischen 1700 und 1799, oder zwischen 1800
und 1899 inclus. liegt, mit 7, und nenne den Rest $e$.

Alsdann fällt Ostern auf den $22+d+e^{\mathrm{ten}}$ März, oder wenn $d+e$ grösser
als 9 ist, auf den $d+e-9^{\mathrm{ten}}$ April.

\textit{Beispiele.} Für das Jahr 1744 findet man bei der Division der Zahl 1744
mit 19 den Rest $15=a$; die Division mit 4 geht auf, also $b=0$; die Division
mit 7 gibt den Rest $1=c$. Hieraus wird $19a+23=308$, welches mit
30 dividirt den Rest $8=d$ gibt. Endlich gibt $2b+4c+6d+3=55$ mit 7
dividirt den Rest $6=e$. Folglich ist Ostern den $22+8+6^{\mathrm{ten}}$ März, oder den
$14-9$ d.\,i. den 5. April.

Für 1800 wird $a=14$, $b=0$, $c=1$; $19a+23=289$, also $d=19$;
$2b+4c+6d+4=122$, also $e=3$; mithin Ostern den $19+3-9$ d.\,i. den
13. April.

Für 1818 ist $a=13$, $b=2$, $c=5$; $19a+23=270$, also $d=0$;
$2b+4c+6d+4=28$, also $e=0$, folglich Ostern den 22. März.

In dem letzten Beispiele fällt Ostern auf den möglich frühesten Tag, denn
es ist einleuchtend. dass $d$ und $e$ hier ihre möglich kleinsten Werthe haben.
Von der andern Seite erhellt, dass Ostern nie später als den $22+29+6^{\mathrm{ten}}$ März,
d.\,i. den 26. April eintreten könne, da $d$ nicht grösser als 29, und $e$, nicht
grösser als 6 werden kann; allein in dem achtzehnten und neunzehnten Jahrhundert
kann nie $d=29$ werden\HistoricalNote{2}; der späteste Ostertag ist folglich, während
dieses Zeitraumes, der 25. April, welcher Statt hat, wenn zugleich $d=28$ und
$e=6$ wird. Diese beiden Bedingungen vereinigen sich in den Jahren 1734
und 1886. In andern Jahrhunderten könnte zwar $d=29$ werden, allein ge-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{80}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{{\large\bfseries 75}}\par\nobreak\medskip
\noindent rade in diesem Falle tritt die oben erwähnte Ausnahme ein, vermöge welcher alsdann
der Werth von $d$ wieder auf 28 heruntergebracht wird, so dass der 25.
April der absolut späteste Ostertag ist. Eine weitere Entwickelung dieses Umstandes
würde hier zu weitläuftig werden.

Die Analyse, vermittelst welcher obige Formel gefunden wird, beruhet eigentlich
auf Gründen der \textit{höhern Arithmetik}, in Rücksicht auf welche ich mich
gegenwärtig noch auf keine Schrift beziehen kann, und lässt sich daher freilich
in ihrer ganzen Einfachheit hier nicht darstellen: inzwischen wird doch folgendes
hinreichen, um sich von dem Grunde der Vorschriften einen Begriff zu machen
und von ihrer Richtigkeit zu überzeugen.

I. Die güldene Zahl eines Jahres unserer Zeitrechnung ist bekanntlich der
Rest, der entsteht. wenn man zu der Jahres-Zahl 1 addirt und die Summe mit 19
dividirt; nur muss derselbe $=19$ gesetzt werden, wenn die Division aufgeht.
Daraus folgt leicht, dass $a+1$ die güldene Zahl des vorgegebnen Jahres sein werde.

II. Die Oster-Gränze, das ist der Tag des Oster-Vollmonds, fällt im 18.
und 19. Jahrhundert für ein Jahr, dessen güldne Zahl 1 ist, auf den 13. April,
und alsdann den ganzen Zirkel von 19 Jahren hindurch, d.\,i. bis zum Jahre,
dessen güldne Zahl 19 ist, inclus., in jedem Jahre \textit{entweder} 11 Tage früher, \textit{oder}
19 Tage später, als in dem nächst vorhergehenden, je nachdem sie in diesem
\textit{entweder} in den April \textit{oder} in den März gefallen war, wie man sich leicht aus einer
Tafel der Oster-Gränzen überzeugen kann; folglich in dem Jahre, dessen
güldne Zahl 2 ist, auf den 2. April, in dem folgenden auf den 22. März, in dem
Jahre, dessen güldne Zahl 4 ist, auf den 10. April u.\,s.\,f. Hieraus folgt, dass
die Oster-Gränze nie \textit{vor} den 21. März und nie \textit{nach} dem 19. April fällt; nimmt
man also an, sie falle für das Jahr, dessen güldne Zahl $a+1$ ist, auf den
$21+D^{\mathrm{ten}}$ März (indem man die Tage des Aprils auf den März reducirt), so liegt
$D$ allemal zwischen Gränzen 0 und 29 inclus. Für $a=0$ ist also $D=23$,
für $a=1$ wird $D=23-11$, für $a=2$ wird $D=23-2\times11$, für $a=3$
wird $D=23-2\times11+19$ u.\,s.\,f.; und allgemein $D=23-11p+19q$, wo $p$
und $q$ durch die Bedingungen bestimmt werden, dass $p+q=a$ werde und $D$
zwischen die Gränzen 0 und 29 incl. falle. Es wird folglich $D=23+19a-30p$,
woraus man leicht schliesst, dass $D$ der Rest sei, der entsteht, wenn man
$23+19a$ mit 30 dividirt, folglich $D=d$, oder die Oster-Gränze fällt auf den
$21+d^{\mathrm{ten}}$ März.
\par
\fancypagestyle{gaussVIEasterGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][r]{%
    \normalsize\bfseries 10\textsuperscript{*}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIEasterGathering}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{81}%
\makebox[12mm][l]{{\large\bfseries 76}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
III. Ostern selbst fällt nur auf den \textit{ersten} Sonntag \textit{nach} der Oster-Gränze,
also wenigstens einen, höchstens sieben Tage später als diese, mithin gewiss
nicht vor den $22+d^{\mathrm{ten}}$ März. Nimmt man also an, Ostern falle auf den
$22+d+E^{\mathrm{ten}}$ März, so liegt $E$ zwischen den Gränzen 0 und 6 incl., und muss
durch die Bedingung bestimmt werden, dass dieser Tag ein Sonntag sei. Diese
Bedingung lässt sich rein arithmetisch auf folgende Art ausdrücken: die Zwischenzeit
zwischen dem $22+d+E^{\mathrm{ten}}$ März des vorgegebenen Jahres und irgend
einem bestimmten Sonntage muss eine durch 7 theilbare Zahl von Tagen (eine
volle Anzahl Wochen) ausmachen. Man muss also einen bestimmten Sonntag
annehmen; ich wähle dazu den 21. März 1700. Nennt man nun die Zahl des
vorgegebenen Jahres $A$, und $i$ die Anzahl der zwischen 1700 und dem Jahre $A$
enthaltenen Schaltjahre, dieses, wenn es eines ist, eingeschlossen, so wird $i$ zugleich
die Anzahl der zwischen den 21. März 1700 und Ostern des Jahres $A$ eingefallenen
Schalttage sein, und die Anzahl \textit{aller} Tage vom 21. März 1700 bis
zum $22+d+E^{\mathrm{ten}}$ März des Jahres $A$
\[
=1+d+E+i+365(A-1700)
\]
Eben so leicht erhellt, dass zwischen 1700 und 1799 sein werde
\[
i=\tfrac14(A-b-1700)
\]
zwischen 1800 und 1899 hingegen
\[
i=\tfrac14(A-b-1700)-1
\]
Zur Bestimmung von $E$ hat man also die Bedingung, dass
\[
1+d+E+365(A-1700)+\tfrac14(A-b-1700)
\]
oder
\[
d+E+365(A-1700)+\tfrac14(A-b-1700)
\]
durch 7 theilbar sein müsse, je nachdem das Jahr zwischen 1700 und 1799 oder
zwischen 1800 und 1899 fällt. Es muss also auch eine durch 7 theilbare Zahl
herauskommen, wenn man ein Vielfaches von 7 zu jener addirt, oder davon abzieht,
oder auch jene von einem Vielfachen von 7 abzieht. Ich addire zuvörderst,
um den Bruch wegzuschaffen, $\frac74(A-b-1700)$, welches, wie man leicht
sieht, durch 7 theilbar ist; daraus erhalte ich
\par\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\thispagestyle{empty}
\noindent\SourceLeaf{82}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{{\large\bfseries 77}}\par\nobreak\medskip
\[
1+d+E+367(A-1700)-2b
\]
oder
\[
d+E+367(A-1700)-2b
\]
Ich ziehe ferner ab $364(A-1700)$, so kommt
\[
d+E+3A-5099-2b
\]
oder
\[
d+E+3A-5100-2b
\]
Ferner 5096 addirt gibt
\[
d+E+3A-3-2b
\]
oder
\[
d+E+3A-4-2b
\]
Endlich $3A-3c$, welches offenbar durch 7 theilbar ist, abgezogen gibt
\[
d+E+3c-3-2b
\]
oder
\[
d+E+3c-4-2b
\]
Dies von $7c+7d$ abgezogen, kommt
\[
3+2b+4c+6d-E
\]
oder
\[
4+2b+4c+6d-E
\]
welches also durch 7 theilbar sein muss. Hieraus ist klar, dass $E$ der Rest
sein werde, den man erhält, wenn man
\[
3+2b+4c+6d
\]
oder
\[
4+2b+4c+6d
\]
mit 7 dividirt, folglich $E=e$.

Es fällt also Ostern auf den $22+d+e^{\mathrm{ten}}$ März, oder (welches einerlei ist)
auf den $d+e-9^{\mathrm{ten}}$ April. W. Z. B. W.

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{83}%
\makebox[12mm][l]{{\large\bfseries 78}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\itshape Ganz allgemeine Vorschriften zur Berechnung des Osterfestes\\
sowohl nach dem Julianischen, als nach dem Gregorianischen Kalender.
\end{center}
\begin{center}
\begin{tabular}{l|c|l}
Es entstehe aus der Division & mit & der Rest\\\hline
der Jahrzahl & 19 & $a$\\
der Jahrzahl & 4 & $b$\\
der Jahrzahl & 7 & $c$\\
der Zahl $19a+M$ & 30 & $d$\\
der Zahl $2b+4c+6d+N$ & 7 & $e$\\\hline
\end{tabular}\par
so fällt Ostern den $22+d+e^{\mathrm{ten}}$ März\par
oder den $d+e-9^{\mathrm{ten}}$ April
\end{center}

$M$ und $N$ sind Zahlen, die im Julianischen Kalender auf immer, im Gregorianischen
hingegen allemal wenigstens 100 Jahre hindurch unveränderliche
Werthe haben; und zwar ist in jenem $M=15$, $N=6$; in diesem, von der Einführung
desselben bis 1699, $M=22$, $N=2$
\begin{center}\small
\setlength{\tabcolsep}{4.5pt}\begin{tabular}{rrll|rrll}
von 1700 & bis 1799 & $M=23$, & $N=3$ & von 2100 & bis 2199 & $M=24$, & $N=6$\\
1800 & $\ldots$1899 & $M=23$, & $N=4$ & 2200 & $\ldots$2299 & $M=25$, & $N=0$\\
1900 & $\ldots$1999 & $M=24$, & $N=5$ & 2300 & $\ldots$2399 & $M=26$, & $N=1$\\
2000 & $\ldots$2099 & $M=24$, & $N=5$ & 2400 & $\ldots$2499 & $M=25$, & $N=1$
\end{tabular}
\end{center}

Allgemein findet man im Gregorianischen Kalender die Werthe von $M$
und $N$ für irgend ein gegebenes Jahrhundert von $100k$ bis $100k+99$ durch
folgende Regel:

Es gebe
\[
k\text{ mit }\left\{%
\right\}
\]
wobei auf die Reste keine Rücksicht genommen wird.
\par\noindent Dann ist
\[
\left\{%
\right\}
\text{ der \textit{Rest}, den man erhält, wenn man }
\left\{%
\right\}\text{ dividirt.}
\]
\par\indent \textit{Beispiel.} Für die 100 Jahre von 4700 bis 4799 ist $k=47$, $p=15$, $q=11$;
also $15+k-p-q=36$; $4+k-q=40$; also $M=6$, $N=5$. So ist z.\,B.
für das Jahr 4763
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{84}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{{\large\bfseries 79}}\par\nobreak\medskip
\begingroup
\fontsize{9.8}{12}\selectfont
\setlength{\tabcolsep}{5pt}
\noindent\begin{tabular}{@{}r|r|l@{}}
$a=13$ & $19a+M=253$ & $e=3$\\
$b=3$ & $d=13$ & Ostern den $13+3-9$ d.\,i. den 7. April\\
$c=3$ & $2b+4c+6d+N=101$ & \quad nach dem Greg. Kalender\\
\multicolumn{3}{@{}c@{}}{}\\[-4pt]
\multicolumn{2}{@{}l|}{Nach dem Julianischen hingegen} & \\
\multicolumn{2}{r|}{$19a+M=262$} & $e=2$\\
\multicolumn{2}{r|}{$d=22$} & Ostern den $22+2-9$ d.\,i. den\\
\multicolumn{2}{r|}{$2b+4c+6d+N=156$} & \quad 15. April
\end{tabular}\par
\endgroup

Von obigen Regeln finden im \textit{Gregorianischen Kalender} einzig und allein
folgende zwei Ausnahmen Statt.

I. Gibt die Rechnung Ostern auf den 26. April, so wird dafür \textit{allemal} der
19. April genommen. (z.\,B. 1609. 1989).

Man sieht leicht, dass dieser Fall nur dann vorkommen kann, wo die Rechnung
$d=29$ und $e=6$ gibt; den Werth 29 kann $d$ nur dann erhalten, wenn
$11M+11$ mit 30 dividirt einen Rest gibt, der \textit{kleiner} als 19 ist; zu dem Ende
muss $M$ einen von folgenden 19 Werthen haben
\[
\begin{gathered}
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29
\end{gathered}
\]
II. Gibt die Rechnung $d=28$, $e=6$, und kommt noch die Bedingung
hinzu, dass $11M+11$ mit 30 dividirt einen Rest gibt, der kleiner als 19 ist,
so fällt Ostern nicht, wie aus der Rechnung folgt, auf den 25., sondern auf den
18. April. --- Man überzeugt sich leicht, dass dieser Fall nur in denjenigen Jahrhunderten
eintreten könne, da $M$ einen von folgenden acht Werthen hat:
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29
\]
\par\indent\textit{Diese zwei Ausnahmen abgerechnet, sind obige Regeln völlig allgemein.}
\par\nobreak\medskip
\noindent\begin{minipage}{\linewidth}
\fontsize{10}{12}\selectfont
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.3pt}}\par\medskip
\noindent\hspace*{.055\linewidth}{[Handschriftliche Bemerkung:]}\par
\noindent\hspace*{.05\linewidth}$p$ wird bestimmt als Quotient bei der Division von $8k+13$ mit 25.\par
\smallskip
\GaussNewcommand{\arraystretch}{1.32}
\noindent\hspace*{.05\linewidth}\begin{tabular}{@{}l@{\hspace{8pt}}r@{\hspace{4pt}}l@{}}
Von Ostern bis Michaelis sind im Durchschnitt $\ .\ .$ & $173\frac{52}{95}$ & Tage\\
und (Ostern ein, Michaelis ausgeschlossen) $\ .\ .\ .$ & $25\frac{21}{95}$ & Sonntage\\
& $148\frac{31}{95}$ & Wochentage\\
Von Michaelis bis Ostern hingegen $\ .\ .\ .\ .\ .\ .$ & $164\frac{773}{950}$ & Wochentage
\end{tabular}\par\smallskip
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.3pt}}\par
\end{minipage}\par
\par\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}
\thispagestyle{empty}
\SourceLeaf{85}%
\vspace*{.23\textheight}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Berechnung des jüdischen Osterfestes}{orig-osterfest1802}
\begin{center}
BERECHNUNG DES JÜDISCHEN OSTERFESTES.
\end{center}
\begin{center}
\parbox{.78\linewidth}{%
  \centering\fontsize{8}{10}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{3pt}
  Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\\
  herausgegeben vom Freiherrn \textsc{von Zach}. Mai 1802.\par
  \vspace{3pt}\hrule height .3pt\relax
}
\end{center}
\par\indent Der 15. Nisan des jüdischen Jahrs $A$, an welchem die Juden ihr Osterfest
feiern, fällt in das Jahr $A-3760=B$ der christlichen Zeitrechnung; zur Bestimmung
des entsprechenden Monatstages dient folgende rein arithmetische
Regel:

Man dividire $12A+17$, oder welches hier einerlei ist, $12B+12$ mit 19,
und nenne den Rest $a$; ferner dividire man $A$ oder $B$ mit 4, und setze den
Rest $=b$. Man berechne den Werth
\begin{center}\small
\begin{tabular}{llc}
\multicolumn{1}{c}{von} & \multicolumn{1}{c}{oder von} & \shortstack{Werth der Decimalbrüche\\in gemeinen Brüchen}\\[5pt]
$32.0440932$ & $20.0955877$ & $32\frac{4343}{98496}\quad20\frac{9415}{98496}$\\[5pt]
$+1.5542418a$ & $+1.5542418a$ & $1\frac{272953}{492480}$\\[5pt]
$+0.25\quad b$ & $+0.25\quad b$ & $\frac14$\\[5pt]
$-0.003177794A$ & $-0.003177794B$ & $\frac{313}{98496}$
\end{tabular}
\end{center}
\noindent und setze ihn $=M+m$, so dass $M$ die ganze Zahl und $m$ den (Decimal-)
Bruch bedeute. Endlich dividire man $M+3A+5b+5$ oder $M+3B+5b+1$
mit 7, und setze den Rest $=c$. Nun hat man folgende vier Fälle zu unterscheiden:

I. Ist $c=2$ oder 4 oder 6, so fällt Ostern den $M+1^{\mathrm{ten}}$ März \textit{alten Styls},
wofür man den $M-30^{\mathrm{ten}}$ April schreibt, wenn $M>30$ wegen \textit{Adu}.
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{86}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DES JÜDISCHEN OSTERFESTES.\par}%
\makebox[12mm][r]{{\large\bfseries 81}}\par\nobreak\medskip
II. Ist $c=1$, zugleich $a>6$ und ausserdem $m\geqq0.63287037$
$(\frac{311676}{492480}=\frac{1367}{2160})$,
so fällt Ostern den $M+2^{\mathrm{ten}}$ März \textit{a. St.} wegen \textit{Getred}.

III. Ist $c=0$, zugleich $a>11$ und noch $m\geqq0.89772376$
$(\frac{442111}{492480}=\frac{23269}{25920})$,
so ist Ostern den $M+1^{\mathrm{ten}}$ März \textit{a. St.} wegen \textit{Batu Thakpad}.

IV. In allen übrigen Fällen ist Ostern den $M^{\mathrm{ten}}$ März alten Styls.

\begin{center}\rule{.225\linewidth}{.3pt}\end{center}

\textit{Erste Anmerk.} Diese Vorschriften dienen zugleich zur Bestimmung des
1 \textit{Tisri} oder Neujahrs, welches allezeit 163 Tage nach Ostern des vorhergehenden
Jahres einfällt.

\textit{Zweite Anmerk.} Das Jahr $A$ ist ein gemeines Jahr (von 12 Monaten), wenn
$a<12$, hingegen ein Schaltjahr (von 13 Monaten), wenn $a>11$.

\begin{center}\small
\begin{tabular}{@{}l@{\hspace{8pt}}l@{}c@{}l@{}}
\textit{Beispiel zu diesen Vorschriften:} & $A=5562$ & \hspace{14pt} & $B=1802$\\
& $12A+17=66761$ && $12B+12=21636$\\
\multicolumn{4}{c}{mit 19 dividirt gibt $a=14$}\\
\multicolumn{4}{c}{5562 oder 1802 mit 4 dividirt gibt $b=2$.}\\
Hieraus Werth obiger Formel: & $32.0440932$ && $20.0955877$\\
& $+21.7593852$ && $21.7593852$\\
& $+\phantom{0}0.5$ && $0.5$\\
& $-17.6748903$ && $-\phantom{0}5.7263848$\\\cline{2-2}\cline{4-4}
& $36.6285881$ && $36.6285881$
\end{tabular}
\end{center}
\noindent also $M=36,\quad m=0.6285881$,
\[
\begin{aligned}
M+3A+5b+5&=36+16686+10+5=16737\\
M+3B+5b+1&=36+\phantom{0}5406+10+1=\phantom{0}5453
\end{aligned}
\]
mit 7 dividirt gibt $c=0$.

Da $m$ hier kleiner als $0.89772376$, so kann die Regel III. hier nicht eintreten,
und es ist daher nach IV. Ostern den 36. März alten Styls oder den
48. März neuen Styls, d. i. den 17. April.

In den \textit{meisten} Fällen ist es hinreichend, von obiger Formel nur etwa 2
Decimalstellen zu berechnen.

\par\nobreak\medskip
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.3pt}}\par
\GaussVIGathering{VI.}{11}
\par\clearpage
\endgroup

\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\SourceLeaf{87}%
\vspace*{.26\textheight}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Noch etwas über die Bestimmung des Osterfestes}{orig-osterfest1807}
\begin{center}
NOCH ETWAS ÜBER DIE BESTIMMUNG DES OSTERFESTES.
\end{center}
\begin{center}
\parbox{.60\linewidth}{%
  \centering\fontsize{8}{10}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{3pt}
  Braunschweigisches Magazin. 1807. September 12.\par
  \vspace{3pt}\hrule height .3pt\relax
}
\end{center}
\par\indent Die cyclische Berechnung des Osterfestes, wovon einigemal in diesen Blättern
die Rede gewesen ist, obgleich an sich nicht schwer, beruhet doch auf Gründen,
die gerade nicht jedermann bekannt sind. Sie setzt ferner Hülfstafeln voraus,
die auch nicht in eines jeden Händen sind, und wie das Beispiel des Hrn.
Superint. \textsc{Helmuth} gezeigt hat, selbst in gedruckten Schriften fehlerhaft sein
können. Gleichwohl tritt nicht selten der Fall ein, wo man gern für ein künftiges
Jahr, oder für ein vergangenes, wofür man keinen Kalender zur Hand hat,
das Datum des Ostertages wissen möchte. Manchem wird daher die Kenntniss
eines besondern Verfahrens zur Bestimmung des Osterfestes nicht unwillkommen
sein, wobei man von den Gründen und Kunstwörtern der cyclischen Berechnungsart
gar nichts zu wissen braucht, keiner Hülfstafeln bedarf, und blos ein
Paar ganz einfache Rechnungsoperationen zu machen hat. Ich habe diese Methode
bereits vor sieben Jahren in des Hrn. \textsc{von Zach} \textit{Monatlicher Correspondenz}
(Augustheft 1800) mitgetheilt; da sie indess von den Lesern dieses Magazins wohl
nur wenigen bekannt geworden sein wird, so ist vielleicht diesem und jenem damit
gedient, hier das Nothwendigste von jenem Verfahren von neuem erklärt zu
finden. Ich begnüge mich indess, hier die Regeln zur Bestimmung des Osterfestes
im Gregorianischen Kalender für das gegenwärtige Jahrhundert, die nächst-
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{88}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.2}{10}\selectfont\bfseries NOCH ETWAS ÜBER DIE BESTIMMUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{{\large\bfseries 83}}\par\nobreak\medskip
\fontsize{10.7}{13}\selectfont
\noindent künftigen und die vergangenen, auf eine auch dem Ungeübtesten fassliche Art
vorzutragen, wozu ich noch die Regeln für dieselbe Rechnung im Julianischen
Kalender beifügen werde. Die Erweiterung der Regeln für die spätern Jahrhunderte,
so wie ihren Zusammenhang mit der ursprünglichen Einrichtung unsers
Kalenders muss man am angeführten Orte nachlesen. [S. 75. d. B.]

Zur Bestimmung des Osterfestes für jedes beliebige Jahr des gegenwärtigen
Jahrhunderts von 1800 bis 1899 incl. hat man folgende Regeln zu beobachten:

$1^{0}$. Die Jahrzahl wird mit 19 dividirt; auf den Quotienten wird gar keine
Rücksicht genommen, sondern nur der übrig bleibende Rest bemerkt, den wir,
um ihn von denjenigen Resten zu unterscheiden, die sich bei den folgenden Operationen
ergeben werden, den \textit{ersten} Rest nennen wollen. Falls die Division
aufgeht, wird 0 als Rest angenommen, was auch bei den übrigen Divisionen
zu bemerken ist.

$2^{0}$. Dieser erste Rest wird mit 19 multiplicirt, zum Producte 23 hinzugefügt,
und diese Summe mit 30 dividirt; auch hier wird blos der Rest bemerkt,
den wir den \textit{zweiten} Rest nennen.

$3^{0}$. Die Jahrzahl wird mit 4 dividirt; der Rest soll der \textit{dritte} Rest heissen.

$4^{0}$. Man mache eine Summe aus der vierfachen Jahrzahl, dem sechsfachen
zweiten Reste, dem doppelten dritten und der Zahl 4; diese Summe mit 7 dividirt,
gibt uns den \textit{vierten} Rest.

$5^{0}$. Die Summe des zweiten und vierten Restes zeigt nunmehr an, wie
viele Tage Ostern nach dem 22. März eintrifft. So oft also diese Summe nicht
über 9 geht, fällt Ostern noch in den März, und das Datum ergibt sich, wenn
man zu der gedachten Summe 22 addirt. Ist aber jene Summe grösser als 9,
so fällt Ostern in den April, und das Datum erhält man, indem man von der
erwähnten Summe 9 abzieht.

Ich will diese Regeln mit ein Paar Beispielen erläutern. Es sei zuerst
Ostern für das Jahr 1801 zu berechnen. Hier gibt

\textit{nach der ersten Regel} die Division mit 19 den Quotienten 94, um welchen
wir uns nicht bekümmern, und den Rest 15, welches also der erste Rest ist.

\textit{Nach der zweiten Regel} wird der neunzehnfache erste Rest 285; dazu 23
addirt, gibt 308; dies mit 30 dividirt, bleibt der zweite Rest 8.

\textit{Nach der dritten Regel} wird der dritte Rest 1.
\par\GaussVIGathering{}{11\textsuperscript{*}}
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{89}%
\makebox[12mm][l]{{\large\bfseries 84}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.2}{10}\selectfont\bfseries NOCH ETWAS ÜBER DIE BESTIMMUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip

\begin{center}\small
\begin{tabular}{@{}l@{\enspace}l@{\enspace}r@{}}
\textit{Nach der vierten Regel} & addiren wir die vierfache Jahrzahl & 7204\\
& \hspace{.14\linewidth}den sechsfachen zweiten Rest & 48\\
& \hspace{.14\linewidth}den doppelten dritten Rest\enspace . & 2\\
& \hspace{.14\linewidth}und die Zahl\enspace .\enspace .\enspace .\enspace .\enspace .\enspace . &
4\makebox[0pt][r]{\raisebox{-2.7pt}[0pt][0pt]{\rule{.18\linewidth}{.3pt}}}\\
& \hfill gibt Summe & 7258
\end{tabular}
\end{center}
Diese mit 7 dividirt, bleibt der vierte Rest 6.

\textit{Nach der fünften Regel} endlich haben wir die Summe des zweiten und vierten
Restes 14; da diese um 5 grösser ist als 9, so fällt Ostern den 5. April. —
Der grüne Donnerstag dieses Jahrs, dessen Andenken jetzt durch die Geschichte
des Tages wieder erneuert wird, fiel also auf den 2. April.

Für das Jahr 1808, welches dem Hrn. Superint. \textsc{Helmuth} zu seinem Aufsatze
Veranlassung gegeben hat, findet sich auf gleiche Weise

\begingroup\leftskip=1.5em\parindent=0pt
nach der ersten Regel der Rest 3.\par
\hangindent=1.1em nach der zweiten Regel das neunzehnfache des ersten Restes 57, dazu
23 gibt 80; hieraus der zweite Rest 20.\par
nach der dritten Regel der dritte Rest 0.\par
\endgroup

Nach der vierten Regel haben wir zu addiren 7232, 120, 0 und 4, gibt
die Summe 7356, also der vierte Rest 6.

Nach der fünften Regel erhalten wir die Summe 26; davon also 9 abgezogen,
ergibt sich der 17. April als das Datum des Ostertags.

Nach diesen Erläuterungen wird jeder, dem nur die vier Species bekannt
sind, die Rechnung für andere Jahre ohne Weiteres machen können.

So wie diese Regeln oben gegeben sind, gelten sie für die hundert Jahre
von 1800 bis 1899, für andere Jahrhunderte erleiden sie aber einige Abänderungen.
In dem vergangenen Jahrhundert von 1700 bis 1799 findet weiter kein
Unterschied Statt, als dass in derjenigen Summe, die nach der vierten Regel zu
machen ist, anstatt der Zahl 4 die Zahl 3 genommen werden muss. In dem
siebenzehnten Jahrhundert hingegen, oder vielmehr von 1583 (wo Ostern zum
erstenmal nach der neuen Einrichtung bestimmt wurde) bis 1699 muss nicht nur
in der ebengedachten vierten Regel anstatt der Zahl 4 die Zahl 2 gebraucht,
sondern noch ausserdem in der zweiten Regel zu dem 19fachen ersten Reste nicht
23 sondern 22 hinzugefügt werden. Alles übrige bleibt ungeändert. Blos eben
diese beiden Punkte betreffen nun auch die Abänderungen, die in den nächstkünftigen
Jahrhunderten zu machen sind. Nemlich statt der Zahl 23, die in der
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{90}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.2}{10}\selectfont\bfseries NOCH ETWAS ÜBER DIE BESTIMMUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{{\large\bfseries 85}}\par\nobreak\medskip
\noindent ersten Regel für das achtzehnte und neunzehnte Jahrhundert gilt, hat man im
zwanzigsten, ein und zwanzigsten und zwei und zwanzigsten die Zahl 24, im
drei und zwanzigsten 25, im vier und zwanzigsten 26, im fünf und zwanzigsten
wieder 25 zu setzen; und statt der Zahl 4, die bei der vierten Regel im neunzehnten,
oder 3, welche im achtzehnten Jahrhundert gebraucht wird, muss
man nehmen
\begin{center}\small
\begin{tabular}{@{}l@{\quad}r@{}}
\makebox[.77\linewidth][l]{im zwanzigsten und ein und zwanzigsten\hfill .\enspace .\enspace .\enspace .} & 5\\
\makebox[.77\linewidth][l]{im zwei und zwanzigsten\hfill .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .} & 6\\
\makebox[.77\linewidth][l]{im drei und zwanzigsten\hfill .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .} & 0\\
\makebox[.77\linewidth][l]{im vier und zwanzigsten und fünf und zwanzigsten} & 1\\
\end{tabular}
\end{center}
Die allgemeinen Regeln für diese Abänderungen findet man am angef. Orte
der Mon. Corresp. [S. 78. d. B.]

Ich habe nur noch zu bemerken, dass die Einrichtung der Epactentafel im
Gregorianischen Kalender so gemacht ist, dass in einzelnen Jahren von den obigen
Regeln zweierlei Ausnahmen Statt finden können. Die erste besteht darin,
dass allemal, wo der zweite Rest 29 und der vierte Rest 6 wird, und wo also
nach der fünften Regel Ostern den 26. April. sein sollte, dieses Fest eine Woche
früher gefeiert wird, also den 19. April. Dieser Fall ist aber bisher nur einmal
eingetreten, nemlich im Jahre 1609, und wird sich nicht eher wieder begeben
als im Jahr 1981. Die zweite Ausnahme kann Statt finden, wenn der zweite
Rest 28 und der vierte 6 wird, wo also nach der fünften Regel Ostern am $25^{\mathrm{sten}}$
April sein sollte, aber wirklich auf den 18. April versetzt wird, doch nur dann
wenn der erste Rest nicht unter 11 war, in welchem Fall die Ausnahme nicht
Statt findet, sondern Ostern auf dem 25. April bleibt. Diese zweite Ausnahme
ist aber bisher noch nie eingetreten, und wird zum erstenmale erst im Jahr 1954
vorkommen.

Alles Vorhergehende betrifft die Berechnung des Osterfestes im Gregorianischen
Kalender. Im Julianischen Kalender bedürfen die obigen fünf Regeln
weiter keiner Abänderung, als dass in der zweiten Regel statt der Zahl 23 die
Zahl 15, und in der vierten Regel statt 4 die Zahl 6 gebraucht werden muss.
Mit diesen Änderungen gelten die Regeln denn allgemein für alle Jahrhunderte.
Auch diese Rechnung will ich mit einem Beispiel erläutern. Für das Jahr 1808
hatten wir nach der ersten Regel, welche ungeändert bleibt, den ersten Rest 3.
Dieser mit 19 multiplicirt und 15 addirt gibt 72, also mit 30 dividirt, wird
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{91}%
\makebox[12mm][l]{{\large\bfseries 86}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.2}{10}\selectfont\bfseries NOCH ETWAS ÜBER DIE BESTIMMUNG DES OSTERFESTES.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent der zweite Rest 12. Der dritte Rest ist wie oben 0. Nach der vierten Regel
haben wir nun zu addiren 7232, 72, 0 und 6, welches gibt 7310, also der vierte
Rest 2. Dessen Summe mit dem zweiten Rest wird 14, wovon nach der fünften
Regel 9 abgezogen der Rest 5 bleibt. Ostern ist also den 5. April nach dem
Julianischen Styl, welches der 17. April nach dem Gregorianischen ist. In diesem
Jahr fällt also Ostern zufälligerweise in beiden Kalendern auf einerlei Tag,
obwohl der Julianische ein 12 Tage kleineres Datum zählt.

Es lässt sich übrigens zeigen, dass im 143. Jahrhundert, d. i. von 14200
bis 14299 Ostern in beiden Kalendern immer auf einerlei Datum fallen würde,
wenn dieselben so lange ungeändert im Gebrauch bleiben sollten, was freilich
nicht zu erwarten ist. Einerlei Datum würde aber alsdann in den beiden Kalendern
immer um 15 volle Wochen auseinander sein, und also die Julianischen
Ostern um 15 Wochen später eintreten als die Gregorianischen. Mit dem Jahre
14300 hört diese Übereinstimmung wieder auf, um 43200 von neuem anzufangen,
wo aber der Unterschied 46 Wochen betragen würde.

Schliesslich bemerke ich, dass im Maiheft der Mon. Corresp. 1802 [S. 80.
d. B.] auch eine rein arithmetische Regel für die Berechnung des jüdischen Osterfestes
gegeben ist, deren Anwendung von aller weitern Bekanntschaft mit der
Einrichtung des jüdischen Kalenders unabhängig ist.

\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\expandafter\def\csname HistoricalNoteText3\endcsname{Der analytischen Vollständigkeit wegen bemerke ich, dass in diesem Falle der Himmelskörper in
$\left\{\begin{array}{c}\AscendingNode\\\DescendingNode\end{array}\right\}$ ist, je nachdem $\sin(\odot-\alpha)$ und $\sin(\alpha-\AscendingNode)$
$\left\{\begin{array}{l}\text{einerlei}\\\text{entgegengesetzte}\end{array}\right\}$ Zeichen haben.}
\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\footnoterule}{\kern-3pt\hrule width .285\linewidth\kern2.6pt}
\GaussNewcommand{\footnotesize}{\fontsize{8.4}{10.6}\selectfont}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries #2}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\SourceLeaf{92}%
\pdfbookmark[1]{Vorschriften zur Bestimmung heliocentrischer Orte}{orig-vorschriften1802}
\vspace*{.045\textheight}
{\centering\fontsize{7.85}{10}\selectfont
VORSCHRIFTEN, UM AUS DER GEOCENTRISCHEN LÄNGE UND BREITE EINES\par
HIMMELSKÖRPERS, DEM ORTE SEINES KNOTENS, DER NEIGUNG DER BAHN, DER LÄNGE\par
DER SONNE UND IHREM ABSTANDE VON DER ERDE ABZULEITEN:\par
DES HIMMELSKÖRPERS HELIOCENTRISCHE LÄNGE IN DER BAHN, WAHREN ABSTAND\par
VON DER SONNE UND WAHREN ABSTAND VON DER ERDE.\par
}
\bigskip
\noindent\makebox[\linewidth][c]{%
  \parbox{.82\linewidth}{%
    \centering\fontsize{8.7}{11}\selectfont
    \hrule height .3pt\smallskip
    Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
    herausgegeben vom Freiherrn \textsc{von Zach}. Juni 1802.\par
    \smallskip\hrule height .3pt
  }%
}\par
\medskip
{\centering\textit{Bedeutung der Zeichen:}\par}
\noindent

\]
}

\textit{Anmerkung:} Da Winkel, die um $180^{0}$ verschieden sind, einerlei Tangenten
haben, so ist hier noch eine Vorschrift nöthig, wie die durch ihre Tangenten
bestimmten Winkel $A$, $B$, $C$ etc. und $\upsilon-\AscendingNode$ angesetzt werden müssen. Den
Winkel $\upsilon-\AscendingNode$ hat man allezeit zwischen 0 und $180^{0}$ anzunehmen, wenn $\varbeta$
\par\clearpage
\noindent\SourceLeaf{93}%
\makebox[12mm][l]{{\large\bfseries 88}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.05}{9.2}\selectfont\bfseries VORSCHRIFTEN UM AUS DER GEOCENTRISCHEN LÄNGE UND BREITE\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent positiv (nördlich) ist; ist hingegen die Breite südlich, so muss $\upsilon-\AscendingNode$ zwischen
$180^{0}$ und $360^{0}$, oder was einerlei ist, zwischen $-180^{0}$ und 0 fallen. Ist
$\varbeta=0$, so ist der Himmelskörper in einem Knoten, und man wird nie zweifelhaft
sein, ob es $\AscendingNode$ oder $\DescendingNode$ ist\HistoricalNote{3}. Die Hülfswinkel, $A$, $B$, $C$, $D$ aber, so wie
die folgenden $E$, $F$ etc., kann man in dieser Hinsicht ganz nach Belieben ansetzen;
wobei es sich jedoch von selbst versteht, dass man auf die Zeichen $\pm$
gehörige Rücksicht nehme; ich habe sie in folgendem Beispiele immer zwischen
$-90^{0}$ und $+90^{0}$ genommen. — Logarithmen, deren zugehörige Grössen negativ
sind, habe ich durch ein beigeschriebenes n ausgezeichnet.

{\centering II.\par}
{\fontsize{9}{11}\selectfont
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{6pt}
\setlength{\belowdisplayshortskip}{6pt}
\[
\begin{array}{@{}l@{\quad}r@{\;}l@{\qquad}r@{\;}l@{}}
5^{0} & \dfrac{\operatorname{tang}\varbeta}{\sin(\alpha-\AscendingNode)} & {}=\operatorname{tang}E & \dfrac{\sin E\sin(\odot-\AscendingNode)}{\sin(i-E)\sin(\upsilon-\AscendingNode)} & {}=\dfrac{r}{R}\\[4pt]
6^{0} & \operatorname{tang}i\sin(\alpha-\AscendingNode) & {}=\operatorname{tang}F & \dfrac{\cos F\sin(\odot-\AscendingNode)\sin\varbeta}{\sin(F-\varbeta)\sin(\upsilon-\AscendingNode)\cos i} & {}=\dfrac{r}{R}\\[4pt]
7^{0} & \cos i\operatorname{tang}(\upsilon-\AscendingNode) & {}=\operatorname{tang}G & \dfrac{\cos G\sin(\odot-\alpha)}{\sin(\alpha-\AscendingNode-G)\cos(\upsilon-\AscendingNode)} & {}=\dfrac{r}{R}\\[4pt]
8^{0} & \dfrac{\operatorname{tang}(\alpha-\AscendingNode)}{\cos i} & {}=\operatorname{tang}H & \dfrac{\sin H\sin(\odot-\alpha)}{\sin(H-(\upsilon-\AscendingNode))\sin(\alpha-\AscendingNode)} & {}=\dfrac{r}{R}\\[4pt]
9^{0} & \dfrac{\operatorname{tang}\varbeta}{\sin i\cos(\alpha-\AscendingNode)} & {}=\operatorname{tang}I & \dfrac{\sin I\cos(\odot-\AscendingNode)}{\sin(\upsilon-\AscendingNode-I)} & {}=\dfrac{r}{R}\\[4pt]
10^{0} & \sin i\cos(\alpha-\AscendingNode)\operatorname{tang}(\upsilon-\AscendingNode) & {}=\operatorname{tang}K & \dfrac{\cos K\sin\varbeta\cos(\odot-\AscendingNode)}{\sin(K-\varbeta)\cos(\upsilon-\AscendingNode)} & {}=\dfrac{r}{R}\\[4pt]
11^{0} & \dfrac{\sin C\sin(\odot-\alpha)}{\cos(C+\odot-\alpha)\operatorname{tang}(\odot-\AscendingNode)\cos i} & {}=\operatorname{tang}L & \dfrac{\sin L}{\sin(\upsilon-\AscendingNode-L)\cos(\odot-\AscendingNode)} & {}=\dfrac{r}{R}\\[4pt]
12^{0} & \dfrac{\sin D\cos(\odot-\AscendingNode)}{\cos(D+\odot-\AscendingNode)\cos i} & {}=\operatorname{tang}M & \dfrac{\sin M}{\sin(\upsilon-\AscendingNode-M)\cos(\odot-\AscendingNode)} & {}=\dfrac{r}{R}
\end{array}
\]
}
{\centering III.\par}
{\fontsize{9}{11}\selectfont
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{6pt}
\setlength{\belowdisplayshortskip}{6pt}
\[
\begin{array}{@{}l@{\quad}l@{}}
13^{0} & \dfrac{r\sin(\upsilon-\AscendingNode)\sin i}{\sin\varbeta}=\Delta\\[4pt]
14^{0} & \dfrac{R\sin E\sin(\odot-\AscendingNode)\sin i}{\sin(i-E)\sin\varbeta}=\dfrac{R\cos E\sin(\odot-\AscendingNode)\sin i}{\sin(i-E)\sin(\alpha-\AscendingNode)\cos\varbeta}=\Delta\\[4pt]
15^{0} & \dfrac{R\cos F\sin(\odot-\AscendingNode)\operatorname{tang}i}{\sin(F-\varbeta)}=\dfrac{R\sin F\sin(\odot-\AscendingNode)\sin(\alpha-\AscendingNode)}{\sin(F-\varbeta)}=\Delta
\end{array}
\]
}

Und so lassen sich noch mehrere Ausdrücke für $\Delta$ aus der Verbindung
von $13^{0}$ mit allen Formeln II ableiten.

\par\clearpage
\noindent\SourceLeaf{94}%
\parbox[t]{\dimexpr\linewidth-12mm\relax}{\centering\fontsize{6.2}{8.8}\selectfont\bfseries EINES HIMMELSKÖRPERS DEM ORTE SEINES KNOTENS DER NEIGUNG DER BAHN ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 89}}\par\nobreak\smallskip
{\centering\textit{Beispiel.}\par}
\[
\begin{array}{rlrrr}
\AscendingNode&=&80^{0}&59^{\prime}&12^{\prime\prime}07\\
\odot&=&281&1&34.99\\
\alpha&=&53&23&2.46\\
i&=&10&37&9.55
\end{array}
\]
\[
\begin{array}{@{}r@{\;}l@{\quad}l@{}}
\log\operatorname{tang}\varbeta & {}=8.7349698\,\mathrm n & \varbeta=-3^{0}\ 6^{\prime}\ 33^{\prime\prime}561\quad\text{negativ oder südlich}\\
\log R & {}=9.9926158 &
\end{array}
\]
\[
\begin{array}{rlrrr}
\text{Folglich }\odot-\AscendingNode&=&200^{0}&2^{\prime}&22^{\prime\prime}92\\
\odot-\alpha&=&227&38&32.53\\
\alpha-\AscendingNode&=&-27&36&9.61
\end{array}
\]

\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $1^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\operatorname{tang}\varbeta\enspace .\ .\ .\ .\ .$ & $8.7349698\,\mathrm n$ & & & & &\\
$\log\cos(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.9728762\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(\odot-\alpha)\enspace .$ & $0.1313827\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}A\enspace .\ .\ .\ .\ .$ & $8.8392287\,\mathrm n$ & folglich & $A=-$ & $3^{0}$ & $57^{\prime}$ & $2^{\prime\prime}136$\\
\cline{1-2}
$\log\sin A\enspace .\ .\ .\ .\ .$ & $8.8381955\,\mathrm n$ &  & $A+i=$ & $6$ & $40$ & $7.414$\\
$\log\operatorname{tang}(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.5620014$ & & & & &\\
$\text{Compl.}\ \log\sin(A+i)\enspace .$ & $0.9350608$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}(\upsilon-\AscendingNode)\enspace .\ .\ .$ & $9.3352577\,\mathrm n$ & ferner & $\upsilon-\AscendingNode=-$ & $12^{0}$ & $12^{\prime}$ & $37^{\prime\prime}942$\\
 &  & also & $\upsilon=.$ & $68$ & $46$ & $34.128$\\
\cline{3-7}
\end{tabular*}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $2^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\sin(\odot-\alpha)\enspace .\ .\ .\ .$ & $9.8686173\,\mathrm n$ & & & & &\\
$\log\operatorname{tang}i\enspace .\ .\ .\ .\ .$ & $9.2729872$ & & & & &\\
$\text{Compl.}\ \log\cos(\odot-\AscendingNode)\enspace .$ & $0.0271238\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}B\enspace .\ .\ .\ .\ .$ & $9.1687283$ & folglich & $B=$ & $8^{0}$ & $23^{\prime}$ & $21^{\prime\prime}888$\\
\cline{1-2}
$\log\cos B\enspace .\ .\ .\ .\ .$ & $9.9953277$ &  & $B+\varbeta=$ & $5$ & $16$ & $48.327$\\
$\log\sin\varbeta\enspace .\ .\ .\ .\ .\ .$ & $8.7343300\,\mathrm n$ & & & & &\\
$\log\operatorname{tang}(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.5620014$ & & & & &\\
$\text{Compl.}\ \log\sin(B+\varbeta)\enspace .$ & $1.0360961$ & & & & &\\
$\text{Compl.}\ \log\cos i\enspace .\ .\ .$ & $0.0075025$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}(\upsilon-\AscendingNode)\enspace .\ .\ .$ & $9.3352577\,\mathrm n$ & \multicolumn{5}{@{\quad}l@{}}{wie oben}\\
\end{tabular*}
\end{minipage}\par
\par\GaussVIGathering{VI.}{12}
\par\clearpage
\noindent\SourceLeaf{95}%
\makebox[12mm][l]{{\large\bfseries 90}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.05}{9.2}\selectfont\bfseries VORSCHRIFTEN UM AUS DER GEOGRAPHISCHEN LÄNGE UND BREITE\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $3^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\sin(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.5348776\,\mathrm n$ & & & & &\\
$\log\operatorname{tang}\varbeta\enspace .\ .\ .\ .\ .$ & $8.7349698\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(\odot-\alpha)\enspace .$ & $0.1313827\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\operatorname{tang}i\enspace .\ .\ .$ & $0.7270128$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}C\enspace .\ .\ .\ .\ .$ & $9.1282429\,\mathrm n$ & also & $C=-$ & $7^{0}$ & $39^{\prime}$ & $7^{\prime\prime}056$\\
\cline{1-2}
$\log\sin C\enspace .\ .\ .\ .\ .$ & $9.1243583\,\mathrm n$ &  & $C+\odot-\AscendingNode=$ & $192$ & $23$ & $15.864$\\
$\log\sin(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.5348776\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(C+\odot-\AscendingNode)$ & $0.6685194\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos i\enspace .\ .\ .$ & $0.0075025$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}(\upsilon-\AscendingNode)\enspace .\ .\ .$ & $9.3352578\,\mathrm n$ & \multicolumn{5}{@{\quad}l@{}}{wie vorhin.}\\
\end{tabular*}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $4^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\cos(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.9728762\,\mathrm n$ & & & & &\\
$\log\operatorname{tang}\varbeta\enspace .\ .\ .\ .\ .$ & $8.7349698\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos(\odot-\alpha)\enspace .$ & $0.1714973\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\operatorname{tang}i\enspace .\ .\ .$ & $0.7270128$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}D\enspace .\ .\ .\ .\ .$ & $9.6063561\,\mathrm n$ & also & $D=-$ & $21^{0}$ & $59^{\prime}$ & $51^{\prime\prime}182$\\
\cline{1-2}
$\log\sin D\enspace .\ .\ .\ .\ .$ & $9.5735295\,\mathrm n$ &  & $D+\odot-\alpha=$ & $205$ & $38$ & $41.348$\\
$\log\operatorname{tang}(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.5620014$ & & & & &\\
$\log\cos(\odot-\alpha)\enspace .\ .\ .\ .$ & $9.8285027\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(D+\odot-\alpha)$ & $0.3637217\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos i\enspace .\ .\ .$ & $0.0075025$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}(\upsilon-\AscendingNode)\enspace .\ .\ .\ .$ & $9.3352578\,\mathrm n$ & \multicolumn{5}{@{\quad}l@{}}{wie oben.}\\
\end{tabular*}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $5^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\operatorname{tang}\varbeta\enspace .\ .\ .\ .\ .$ & $8.7349698\,\mathrm n$ & & & & &\\
$\log\sin(\alpha-\AscendingNode)\enspace .\ .\ .\ .$ & $9.6658973\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}E\enspace .\ .\ .\ .\ .$ & $9.0690725$ & also & $E=$ & $6^{0}$ & $41^{\prime}$ & $12^{\prime\prime}412$\\
\cline{1-2}
$\log\sin E\enspace .\ .\ .\ .\ .$ & $9.0661081$ &  & $i-E=$ & $3$ & $55$ & $57.138$\\
$\log\sin(\odot-\AscendingNode)\enspace .\ .\ .\ .$ & $9.5348776\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(i-E)\enspace .$ & $1.1637907$ & & & & &\\
$\text{Compl.}\ \log\sin(\upsilon-\AscendingNode)\enspace .$ & $0.6746802\,\mathrm n$ & \multicolumn{5}{@{\quad}c@{}}{ferner}\\
\cline{1-2}
$\log\frac{r}{R}\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4394566$ & \multicolumn{5}{@{\quad}l@{}}{$\log r=\log R+\log\dfrac{r}{R}=0.4320724$}\\
\end{tabular*}
\end{minipage}\par
\par\clearpage
\noindent\SourceLeaf{96}%
\parbox[t]{\dimexpr\linewidth-12mm\relax}{\centering\fontsize{6.2}{8.8}\selectfont\bfseries EINES HIMMELSKÖRPERS DEM ORTE SEINES KNOTENS DER NEIGUNG DER BAHN ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 91}}\par\nobreak\smallskip
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $6^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\operatorname{tang}i\enspace .\ .\ .\ .\ .$ & $9.2729872$ & & & & &\\
$\log\sin(\alpha-\AscendingNode)\enspace .\ .\ .\ .$ & $9.6658973\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}F\enspace .\ .\ .\ .\ .$ & $8.9388845\,\mathrm n$ & daher & $F=-$ & $4^{0}$ & $57^{\prime}$ & $53^{\prime\prime}955$\\
\cline{1-2}
$\log\cos F\enspace .\ .\ .\ .\ .$ & $9.9983674$ &  & $F-\varbeta=-$ & $1$ & $51$ & $20.394$\\
$\log\sin\varbeta\enspace .\ .\ .\ .\ .\ .$ & $8.7343300\,\mathrm n$ & & & & &\\
$\log\sin(\odot-\AscendingNode)\enspace .\ .\ .\ .$ & $9.5348776\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(F-\varbeta)\enspace .$ & $1.4896990\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(\upsilon-\AscendingNode)\enspace .$ & $0.6746802\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos i\enspace .\ .\ .$ & $0.0075025$ & & & & &\\
\cline{1-2}
$\log\frac{r}{R}\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4394567$ & \multicolumn{5}{@{\quad}l@{}}{nahe wie vorher.}\\
\end{tabular*}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $7^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\cos i\enspace .\ .\ .\ .\ .\ .$ & $9.9924975$ & & & & &\\
$\log\operatorname{tang}(\upsilon-\AscendingNode)\enspace .\ .\ .$ & $9.3352577\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}G\enspace .\ .\ .\ .\ .$ & $9.3277552\,\mathrm n$ & also & $G=-$ & $12^{0}$ & $0^{\prime}$ & $27^{\prime\prime}118$\\
\cline{1-2}
$\log\cos G\enspace .\ .\ ,\ .\ .$ & $9.9903922$ &  & $\alpha-\AscendingNode-G=-$ & $15$ & $35$ & $42.492$\\
$\log\sin(\odot-\alpha)\enspace .\ .\ .\ .$ & $9.8686173\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(\alpha-\AscendingNode-G)$ & $0.5705092\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos(\upsilon-\AscendingNode)\enspace .$ & $0.0099379$ & & & & &\\
\cline{1-2}
$\log\frac{r}{R}\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4394566$ & \multicolumn{5}{@{\quad}l@{}}{wie oben.}\\
\end{tabular*}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $8^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\operatorname{tang}(\alpha-\AscendingNode)\enspace .\ .\ .$ & $9.7183744\,\mathrm n$ & & & & &\\
$\log\cos i\enspace .\ .\ .\ .\ .\ .$ & $9.9924975$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}H\enspace .\ .\ .\ .\ .$ & $9.7258769\,\mathrm n$ & folglich & $H=-$ & $28^{0}$ & $0^{\prime}$ & $39^{\prime\prime}879$\\
\cline{1-2}
$\log\sin H\enspace .\ .\ .\ .\ .$ & $9.6717672\,\mathrm n$ &  & $H-(\upsilon-\AscendingNode)=-$ & $15$ & $48$ & $1.937$\\
$\log\sin(\odot-\alpha)\enspace .\ .\ .\ .$ & $9.8686173\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(H-(\upsilon-\AscendingNode))$ & $0.5649695\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(\alpha-\AscendingNode)\enspace .$ & $0.3341027\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\frac{r}{R}\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4394567$ & \multicolumn{5}{@{\quad}l@{}}{wie vorher.}\\
\end{tabular*}
\end{minipage}\par
\par\GaussVIGathering{}{12\textsuperscript{*}}
\par\clearpage
\noindent\SourceLeaf{97}%
\makebox[12mm][l]{{\large\bfseries 92}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.05}{9.2}\selectfont\bfseries VORSCHRIFTEN UM AUS DER GEOCENTRISCHEN LÄNGE UND BREITE\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $9^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\operatorname{tang}\varbeta\enspace .\ .\ .\ .\ .$ & $8.7349698\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin i\enspace .\ .\ .$ & $0.7345153$ & & & & &\\
$\text{Compl.}\ \log\cos(\alpha-\AscendingNode)\enspace .$ & $0.0524771$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}I\enspace .\ .\ .\ .\ .$ & $9.5219622\,\mathrm n$ & hieraus & $I=-$ & $18^{0}$ & $23^{\prime}$ & $55^{\prime\prime}334$\\
\cline{1-2}
$\log\sin I\enspace .\ .\ .\ .\ .\ .$ & $9.4991749\,\mathrm n$ &  & $\upsilon-\AscendingNode-I=$ & $6$ & $11$ & $17.392$\\
$\log\cos(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.9728762\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(\upsilon-\AscendingNode-I)$ & $0.9674054$ & & & & &\\
\cline{1-2}
$\log\frac{r}{R}\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4394565$ & \multicolumn{5}{@{\quad}l@{}}{wie vorhin.}\\
\end{tabular*}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $10^{0}$.\par}
{\centering In der Nähe des Knotens weniger scharf.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\sin i\enspace .\ .\ .\ .\ .\ .$ & $9.2654847$ & & & & &\\
$\log\cos(\alpha-\AscendingNode)\enspace .\ .\ .\ .$ & $9.9475229$ & & & & &\\
$\log\operatorname{tang}(\upsilon-\AscendingNode)\enspace .\ .\ .\ .$ & $9.3352577\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}K\enspace .\ .\ .\ .\ .$ & $8.5482653\,\mathrm n$ & also & $K=-$ & $2^{0}$ & $1^{\prime}$ & $26^{\prime\prime}344$\\
\cline{1-2}
$\log\cos K\enspace .\ .\ .\ .\ .$ & $9.9997290$ &  & $K-\varbeta=$ & $1$ & $5$ & $7.217$\\
$\log\sin\varbeta\enspace .\ .\ .\ .\ .\ .$ & $8.7343300\,\mathrm n$ & & & & &\\
$\log\cos(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.9728762\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\sin(K-\varbeta)\enspace .$ & $1.7225836$ & & & & &\\
$\text{Compl.}\ \log\cos(\upsilon-\AscendingNode)\enspace .$ & $0.0099379$ & & & & &\\
\cline{1-2}
$\log\frac{r}{R}\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4394567$ & \multicolumn{5}{@{\quad}l@{}}{wie vorhin.}\\
\end{tabular*}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $11^{0}$.\par}
\[C+\odot-\alpha=219^{0}\ 59^{\prime}\ 25^{\prime\prime}474\]
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\sin C\enspace .\ .\ .\ .\ .$ & $9.1243583\,\mathrm n$ & & & & &\\
$\log\sin(\odot-\alpha)\enspace .\ .\ .\ .$ & $9.8686173\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos(C+\odot-\alpha)$ & $0.1156850\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\operatorname{tang}(\odot-\AscendingNode)$ & $0.4379986$ & & & & &\\
$\text{Compl.}\ \log\cos i\enspace .\ .\ .$ & $0.0075025$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}L\enspace .\ .\ .\ .\ .$ & $9.5541617\,\mathrm n$ & also & $L=-$ & $19^{0}$ & $42^{\prime}$ & $32^{\prime\prime}533$\\
\cline{1-2}
$\log\sin L\enspace .\ .\ .\ .\ .\ .$ & $9.5279439\,\mathrm n$ &  & $\upsilon-\AscendingNode-L=$ & $7$ & $29$ & $54.591$\\
$\text{Compl.}\ \log\sin(\upsilon-\AscendingNode-L)$ & $0.8843888$ & & & & &\\
$\text{Compl.}\ \log\cos(\odot-\AscendingNode)\enspace .$ & $0.0271238\,\mathrm n$ & & & & &\\
\cline{1-2}
$\log\frac{r}{R}\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4394565$ & \multicolumn{5}{@{\quad}l@{}}{wie zuvor.}\\
\end{tabular*}
\end{minipage}\par
\par\clearpage
\noindent\SourceLeaf{98}%
\parbox[t]{\dimexpr\linewidth-12mm\relax}{\centering\fontsize{6.2}{8.8}\selectfont\bfseries EINES HIMMELSKÖRPERS DEM ORTE SEINES KNOTENS DER NEIGUNG DER BAHN ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 93}}\par\nobreak\smallskip
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $12^{0}$.\par}
\[D+\odot-\AscendingNode=178^{0}\ 2^{\prime}\ 31^{\prime\prime}738\]
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular*}{\linewidth}{@{}l@{\enspace}l@{\extracolsep{\fill}\quad}l@{\extracolsep{0pt}\enspace}r@{\enspace}r@{\enspace}r@{\enspace}r@{}}
$\log\sin D\enspace .\ .\ .\ .\ .$ & $9.5735295\,\mathrm n$ & & & & &\\
$\log\cos(\odot-\AscendingNode)\enspace .\ .\ .$ & $9.9728762\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos(D+\odot-\AscendingNode)$ & $0.0002536\,\mathrm n$ & & & & &\\
$\text{Compl.}\ \log\cos i\enspace .\ .\ .$ & $0.0075025$ & & & & &\\
\cline{1-2}
$\log\operatorname{tang}(M=L)\enspace .\ .\ .$ & $9.5541618\,\mathrm n$ & \multicolumn{5}{@{\quad}l@{}}{wie oben in $11^{0}$.}\\
\end{tabular*}
\par\smallskip\hspace*{1.2em}Der übrige Theil der Rechnung eben so wie dort.
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
{\centering $13^{0}$.\par}
\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent\begin{tabular}{@{}l@{\enspace}l@{}}
$\log r\enspace .\ .\ .\ .\ .\ .\ .$ & $0.4320724$\\
$\log\sin(\upsilon-\AscendingNode)\enspace .\ .\ .\ .$ & $9.3253198\,\mathrm n$\\
$\log\sin i\enspace .\ .\ .\ .\ .\ .$ & $9.2654847$\\
$\text{Compl.}\ \log\sin\varbeta\enspace .\ .\ .$ & $1.2656700\,\mathrm n$\\
\hline
$\log\Delta\enspace .\ .\ .\ .\ .\ .\ .$ & $0.2885469$\\
\end{tabular}
\end{minipage}\par
\par\bigskip\bigskip
\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup

\expandafter\def\csname HistoricalNoteText4\endcsname{In einem Briefe an \textsc{Leibnitz}. Horrebowii Opera T. II p. 142.}
\expandafter\def\csname HistoricalNoteText5\endcsname{Dieser ist also dem Sinus der mittleren Horizontal-Parallaxe der Sonne gleich, wenn die mittlere
Entfernung der Erde von der Sonne als Einheit angenommen wird.}
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{99}%
\pdfbookmark[1]{Einige Bemerkungen zur Vereinfachung der Rechnung für die geocentrischen Örter der Planeten}{orig-bemerkungen1804}
\par\vspace*{9mm}
\begin{center}\normalsize EINIGE BEMERKUNGEN ZUR VEREINFACHUNG DER RECHNUNG\\FÜR DIE GEOCENTRISCHEN ÖRTER DER PLANETEN.\end{center}
\begin{center}\parbox{.78\linewidth}{\centering\fontsize{8.6}{10.5}\selectfont\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. Mai 1804.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Seit der Erfindung der Pendeluhren beziehen sich alle unsere Beobachtungen
der Fixsterne, Planeten und Cometen nicht auf ihre Lage gegen die Ecliptik,
sondern unmittelbar auf ihre Lage gegen den Äquator. In unsern neuesten
und besten Sternverzeichnissen und Sternkarten sind gleichfalls nicht Länge und
Breite, sondern Rectascension und Declination zum Grunde gelegt. Man hat
daher sehr häufig Veranlassung, für Planeten und Cometen ihre geocentrischen
Örter in Beziehung auf den Äquator aus ihren heliocentrischen Örtern in ihrer
Bahn zu berechnen; und man würde diese Veranlassung noch häufiger haben,
wenn man sich entschlösse, in den astronomischen Ephemeriden anstatt der wenig
nutzenden Längen und Breiten der Planeten durchgängig die in jeder practischen
Hinsicht viel brauchbarern geraden Aufsteigungen und Abweichungen anzusetzen.
Dies hat der vortreffliche \textsc{Römer} bereits vor hundert Jahren angerathen\HistoricalNote{4},
und besonders wird es ganz unentbehrlich für die beiden neuesten Planeten,
die so schwer zu beobachten, und nur vermittelst sehr detaillirter Himmelskarten
aus den sie umgebenden kleinen Fixsternen herauszufinden sind. Eben
so häufig würde die allgemeinere Befolgung eines andern Vorschlages zu jener
Rechnung Gelegenheit geben, nemlich bei Vergleichung des beobachteten Orts
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{100}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 95}}\par\nobreak\medskip
\begingroup\fontsize{10.65}{13.2}\selectfont
\noindent eines Planeten oder Cometen mit dem berechneten unmittelbar die beobachtete
gerade Aufsteigung und Abweichung zum Grunde zu legen, und nicht erst, wie
gewöhnlich geschieht, aus diesen eine sogenannte beobachtete Länge und Breite
abzuleiten. Die mit diesem Verfahren verbundenen Vortheile sind bereits von
einem competenten Richter im V. Bande der Mon. Corr. S. 594 erwähnt worden.

Aus diesem Gesichtspunkte hat man die geocentrische Länge und Breite
des Planeten nur als Mittelgrössen anzusehen, um seine Lage gegen den Äquator
zu finden. Es wird daher obigen Vorschlägen vielleicht zu einer Empfehlung
mehr dienen, dass man dieser Zwischenrechnung, ja selbst der Reduction des
heliocentrischen Orts in der Bahn auf den heliocentrischen Ort in Beziehung auf
die Ecliptik ganz überhoben sein, und durch sehr einfache und geschmeidige
Formeln, welche in gegenwärtigem Aufsatze entwickelt werden sollen, aus jenem
die geocentrische Rectascension und Declination unmittelbar ableiten kann. Zu
diesen Vortheilen kann man noch die grosse Leichtigkeit hinzufügen, womit sich
bei diesem Verfahren die \textit{Parallaxe} auch in dem Falle mit in Rechnung bringen
lässt, wenn der Planet sich ausser dem Meridiane des Beobachtungsorts befindet,
welches zwar seltener nöthig, dann aber auch bei andern Methoden ungleich beschwerlicher
ist.

Durch den Mittelpunkt der Sonne lege man drei auf einander senkrechte
Ebenen, die eine parallel mit dem Erd-Äquator, die zweite durch die Punkte
der Nachtgleichen, also die dritte durch die Punkte der Sonnenwenden. Es
heissen die senkrechten Abstände des Mittelpunkts der Erde von diesen drei
Ebenen respective $Z$, $Y$, $X$, und die Abstände eines Planeten von eben denselben
$z$, $y$, $x$. Diese Abstände sollen als positiv angenommen werden bei der ersten
Ebene auf der Seite, wo der Nordpol liegt, bei der zweiten auf der Seite
der Sommer-Sonnenwende, bei der dritten auf der Seite der Frühlings-Nachtgleiche.
Es werden demnach $z-Z$, $y-Y$, $x-X$ die auf ähnliche Art genommenen
senkrechten Abstände des Planeten von dreien, den obigen parallel durch
den Mittelpunkt der Erde gelegten Ebenen sein. Bezeichnet man also die geocentrische
gerade Aufsteigung des Planeten durch $\alpha$, seine Abweichung durch
$\delta$, den Abstand von der Erde durch $\Delta$, so wird
\[
\begin{aligned}
x-X&=\Delta\cos\delta\cos\alpha\\
y-Y&=\Delta\cos\delta\sin\alpha\\
z-Z&=\Delta\sin\delta
\end{aligned}
\]
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{101}%
\makebox[12mm][l]{{\large\bfseries 96}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Man findet folglich $\alpha$ durch die Formel $\operatorname{tang}\alpha=\frac{y-Y}{x-X}$, wo das positive oder
negative Zeichen des Zählers entscheiden muss, ob $\alpha$ in den beiden ersten oder
in den beiden letzten Quadranten anzunehmen ist. Sodann wird
\[
\Delta\cos\delta=\frac{x-X}{\cos\alpha}=\frac{y-Y}{\sin\alpha},\quad
\text{und}\quad\operatorname{tang}\delta=\frac{z-Z}{\Delta\cos\delta}
\]

Auf diese Weise erhält man also die Rectascension und Declination des
Planeten aus dem Mittelpunkte der Erde gesehen. Verlangt man dieselben, wie
sie aus einem Punkte auf der Oberfläche der Erde erscheinen, so ist in obigen
Formeln weiter keine Änderung nöthig, als dass man statt der Coordinaten des
Mittelpunkts $X$, $Y$, $Z$, die Abstände des Beobachtungsortes von den drei Fundamental-Ebenen
gebrauchen muss. Ist der Halbmesser der Erde $=\rho$\HistoricalNote{5}, die
Polhöhe des Beobachtungsorts $=\varphi$, und die Sternzeit, die derselbe im Augenblicke
der Beobachtung zählt, im Bogen, oder die gerade Aufsteigung des culminirenden
Punkts des Äquators $=\vartheta$: so werden jene Abstände, wie man leicht
übersehen wird:
\[
\begin{gathered}
X+\rho\cos\varphi\cos\vartheta\\
Y+\rho\cos\varphi\sin\vartheta\\
Z+\rho\sin\varphi
\end{gathered}
\]
Hiebei ist die Erde als eine Kugel angenommen. Fände man es nöthig, auch
auf die sphäroidische Gestalt der Erde Rücksicht zu nehmen (welcher Fall bei
Cometen eintreten könnte, die der Erde sehr nahe kämen), so dürfte man nur
für $\rho$ die Entfernung des Beobachtungsorts vom Mittelpunkte der Erde, und für
$\varphi$ seine sogenannte verbesserte Polhöhe setzen, die nach bekannten Regeln bestimmt
werden.

Man sieht jetzt also, dass es lediglich darauf ankommt, eine bequeme Methode
zur Bestimmung der Coordinaten $X$, $Y$, $Z$, $x$, $y$, $z$ aufzusuchen. In dieser
Absicht sei um die Sonne eine Kugelfläche mit unbestimmtem Halbmesser
beschrieben; auf derselben bezeichne $P$ den Nordpol der Ecliptik, $p$ den Nordpol
der Ebene der Planeten-Bahn; $K$ den Ort der Erde, $k$ den heliocentrischen
Ort des Planeten; endlich $\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ diejenigen Pole der drei Fundamental-Ebenen,
die auf der Seite liegen, wo die Abstände $x$, $y$, $z$ positiv genommen wer-\par\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}
\setlength{\jot}{2pt}
\thispagestyle{empty}
\noindent\SourceLeaf{102}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 97}}\par\nobreak\medskip
\noindent den: also $\mathfrak{z}$ den Nordpol des Äquators, $\mathfrak{x}$ den Punkt der Frühlings-Nachtgleiche,
$\mathfrak{y}$ den Punkt des Äquators, der $90^{0}$ Rectascension hat (eine Figur wird
sich hienach jeder, der es nöthig findet, leicht selbst entwerfen können). Setzen
wir nun den Abstand der Erde von der Sonne $=R$, so wird offenbar
\[
\begin{aligned}
X&=R\cos\mathfrak{x}K\\
Y&=R\cos\mathfrak{y}K\\
Z&=R\cos\mathfrak{z}K
\end{aligned}
\]
Folglich, da in dem sphärischen Dreiecke $\mathfrak{x}PK$ die Seite $PK=90^{0}$, also
$\cos\mathfrak{x}K=\sin\mathfrak{x}P\cos\mathfrak{x}PK$ ist,
\[
\begin{aligned}
X&=R\sin\mathfrak{x}P\cos\mathfrak{x}PK,\quad\text{und eben so}\\
Y&=R\sin\mathfrak{y}P\cos\mathfrak{y}PK\quad\text{und}\\
Z&=R\sin\mathfrak{z}P\cos\mathfrak{z}PK
\end{aligned}
\]

Ganz auf ähnliche Weise werden die Coordinaten des Planeten, wenn wir
dessen Abstand von der Sonne durch $r$ bezeichnen,
\[
\begin{aligned}
x&=r\sin\mathfrak{x}p\cos\mathfrak{x}pk\\
y&=r\sin\mathfrak{y}p\cos\mathfrak{y}pk\\
z&=r\sin\mathfrak{z}p\cos\mathfrak{z}pk
\end{aligned}
\]

Wir bemerken hier ein für allemal, dass wir den sphärischen Winkel
$\mathfrak{x}PK$ so verstanden wissen wollen, wie der Schenkel $PK$ auf den Schenkel
$P\mathfrak{x}$ \textit{nach der Ordnung der Zeichen folgt}, so dass also derselbe mit $KP\mathfrak{x}$ nicht
gleichbedeutend sein soll, sondern beide einander zu $360^{0}$ ergänzen. Eben so
soll jeder andere sphärische Winkel zu verstehen sein. Durch eine solche nähere
Bestimmung gewinnen wir den Vortheil, dass die Grundformeln der sphärischen
Trigonometrie sich ohne weiteres auch auf Dreiecke mit Winkeln über
$180^{0}$ ausdehnen lassen, und weichen so der sonst Statt findenden Nothwendigkeit
aus, mehrere einzelne Fälle unterscheiden zu müssen. Übrigens werden
Winkel, deren Unterschied $360^{0}$ oder ein Vielfaches davon beträgt, jederzeit
als gleichbedeutend angesehen werden.

Wir nehmen nun zuvörderst die Coordinaten $X$, $Y$, $Z$ vor, und setzen die
Schiefe der Ecliptik $=\varepsilon$, die heliocentrische Länge der Erde $=\lambda$ ($=$ geocentrische
Länge der Sonne $+180^{0}$). In obigen Formeln wird also $\mathfrak{x}P=90^{0}$,
$\mathfrak{y}P=90^{0}+\varepsilon$, $\mathfrak{z}P=\varepsilon$, $\mathfrak{x}PK=\lambda$, $\mathfrak{y}PK=\mathfrak{z}PK=\lambda-90^{0}$, folglich
\par\GaussVIGathering{VI.}{13}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{103}%
\makebox[12mm][l]{{\large\bfseries 98}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\[
\begin{aligned}
X&=R\cos\lambda\\
Y&=R\sin\lambda\cos\varepsilon\\
Z&=R\sin\lambda\sin\varepsilon
\end{aligned}
\]

Für den Planeten setzen wir Kürze halber $\mathfrak{x}p=a$, $\mathfrak{y}p=b$, $\mathfrak{z}p=c$, seine
Entfernung in der Bahn vom aufsteigenden Knoten auf der Ecliptik $=t$, und
die Winkel $\mathfrak{x}pP$, $\mathfrak{y}pP$, $\mathfrak{z}pP$ respective $=A$, $B$, $C$. Man wird leicht übersehen,
dass $Ppk=t-90^{0}$ (oder nach obiger Anmerkung $=t+270^{0}$), also
$\mathfrak{x}pk=A+t-90^{0}$, $\mathfrak{y}pk=B+t-90^{0}$, $\mathfrak{z}pk=C+t-90^{0}$. Es wird demnach
\[
\begin{aligned}
x&=r\sin a\sin(A+t)\\
y&=r\sin b\sin(B+t)\\
z&=r\sin c\sin(C+t)
\end{aligned}
\]

Es bleibt uns jetzt noch übrig, die Grössen $a$, $A$ u.\,s.\,w., die nur von der
Lage der Bahn des Planeten, nicht von seinem jedesmaligen Orte in derselben
abhängig sind, aus der Neigung der Ebene dieser Bahn und der Länge des aufsteigenden
Knotens abzuleiten; wir bezeichnen jene mit $i$, diese mit $\AscendingNode$. Die
Betrachtung des Dreiecks $\mathfrak{x}pP$ gibt uns folgende drei Gleichungen:
\[
\begin{aligned}
\operatorname{cotang}\mathfrak{x}pP&=\frac{\sin pP\operatorname{cotang}\mathfrak{x}P-\cos pP\cos pP\mathfrak{x}}{\sin pP\mathfrak{x}}\\
\cos\mathfrak{x}p&=\cos pP\cos\mathfrak{x}P+\sin pP\sin\mathfrak{x}P\cos pP\mathfrak{x}\\
\sin\mathfrak{x}p&=\frac{\sin\mathfrak{x}P\sin pP\mathfrak{x}}{\sin\mathfrak{x}pP}
\end{aligned}
\]

Eben so geben die Dreiecke $\mathfrak{y}pP$, $\mathfrak{z}pP$ jedes drei ähnliche Gleichungen,
welche hier herzusetzen unnöthig ist, da man, um sie zu erhalten, in den drei
obigen nur $\mathfrak{x}$ mit $\mathfrak{y}$ und $\mathfrak{z}$ zu vertauschen hat. Nun ist
\[
pP=i,\quad pP\mathfrak{x}=90^{0}-\AscendingNode,\quad pP\mathfrak{y}=pP\mathfrak{z}=180^{0}-\AscendingNode
\]
Mit diesen und den übrigen Substitutionen werden unsere neun Gleichungen diese:
\[
\begin{aligned}
\operatorname{cotang}A&=-\cos i\operatorname{tang}\AscendingNode\\
\cos a&=\sin i\sin\AscendingNode\\
\sin a&=\frac{\cos\AscendingNode}{\sin A}
\end{aligned}
\]
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{104}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 99}}\par\nobreak\medskip
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{-\sin i\operatorname{tang}\varepsilon+\cos i\cos\AscendingNode}{\sin\AscendingNode}\\
\cos b&=-\cos i\sin\varepsilon-\sin i\cos\varepsilon\cos\AscendingNode\\
\sin b&=\frac{\cos\varepsilon\sin\AscendingNode}{\sin B}\\
\operatorname{cotang}C&=\frac{\sin i\operatorname{cotang}\varepsilon+\cos i\cos\AscendingNode}{\sin\AscendingNode}\\
\cos c&=\cos i\cos\varepsilon-\sin i\sin\varepsilon\cos\AscendingNode\\
\sin c&=\frac{\sin\varepsilon\sin\AscendingNode}{\sin C}
\end{aligned}
\]

Die Unbestimmtheit, ob man $A$, $B$ und $C$ in den beiden ersten oder in
den beiden letzten Quadranten anzunehmen habe, wird man so entscheiden, dass
die Sinus von $a$, $b$ und $c$ positiv werden. Man nimmt also $A$ in den beiden
ersten Quadranten, wenn $\cos\AscendingNode$ positiv, $B$ und $C$ in eben denselben, wenn $\sin\AscendingNode$
positiv ist; in den entgegengesetzten Fällen aber in den beiden letzten Quadranten,
also $B$ und $C$ in den beiden ersten oder letzten, je nachdem $\AscendingNode$ in diesen
oder jenen liegt.

Die vierte, fünfte, siebente und achte dieser Gleichungen lassen sich durch
die Einführung von Hülfswinkeln noch bequemer einrichten. Dies kann auf
eine doppelte Weise geschehen:

\textit{Erstlich}, wenn man $\frac{\operatorname{tang}i}{\cos\AscendingNode}=\operatorname{tang}E$ und $\operatorname{tang}i\cos\AscendingNode=\operatorname{tang}F$ setzt, so wird
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{\sin i\cos(E+\varepsilon)}{\sin\AscendingNode\cos\varepsilon\sin E}=\frac{\cos i\cos(E+\varepsilon)}{\operatorname{tang}\AscendingNode\cos\varepsilon\cos E}\\
\cos b&=-\frac{\cos i\sin(F+\varepsilon)}{\cos F}=-\frac{\sin i\cos\AscendingNode\sin(F+\varepsilon)}{\sin F}\\
\operatorname{cotang}C&=\frac{\sin i\sin(E+\varepsilon)}{\sin\AscendingNode\sin\varepsilon\sin E}=\frac{\cos i\sin(E+\varepsilon)}{\operatorname{tang}\AscendingNode\sin\varepsilon\cos E}\\
\cos c&=\frac{\cos i\cos(F+\varepsilon)}{\cos F}=\frac{\sin i\cos\AscendingNode\cos(F+\varepsilon)}{\sin F}
\end{aligned}
\]

\textit{Zweitens}, macht man $\frac{\operatorname{tang}\varepsilon}{\cos\AscendingNode}=\operatorname{tang}G$, und $\operatorname{tang}\varepsilon\cos\AscendingNode=\operatorname{tang}H$, so wird:
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{\cos(G+i)}{\operatorname{tang}\AscendingNode\cos G}=\frac{\operatorname{tang}\varepsilon\cos(G+i)}{\sin\AscendingNode\sin G}\\
\cos b&=-\frac{\sin\varepsilon\sin(G+i)}{\sin G}=-\frac{\cos\AscendingNode\cos\varepsilon\sin(G+i)}{\cos G}\\
\operatorname{cotang}C&=\frac{\sin(H+i)}{\sin\AscendingNode\operatorname{tang}\varepsilon\cos H}=\frac{\sin(H+i)}{\operatorname{tang}\AscendingNode\sin H}\\
\cos c&=\frac{\cos\varepsilon\cos(H+i)}{\cos H}=\frac{\sin\varepsilon\cos\AscendingNode\cos(H+i)}{\sin H}
\end{aligned}
\]

\GaussVIGathering{}{13\textsuperscript{*}}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{105}%
\makebox[12mm][l]{{\large\bfseries 100}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Es wird wohl der Mühe werth sein, noch einige Relationen zwischen
den Grössen $A$, $a$ u.\,s.\,w. zu entwickeln. Das sphärische Dreieck $\mathfrak{x}p\mathfrak{y}$
gibt $\cos\mathfrak{x}\mathfrak{y}=\cos\mathfrak{x}p\cos\mathfrak{y}p+\sin\mathfrak{x}p\sin\mathfrak{y}p\cos\mathfrak{x}p\mathfrak{y}$. Allein $\mathfrak{x}\mathfrak{y}=90^{0}$ und
$\mathfrak{x}p\mathfrak{y}=\mathfrak{x}pP-\mathfrak{y}pP=A-B$. Also
\[
\cos(A-B)=-\operatorname{cotang}a\operatorname{cotang}b
\]
Eben so geben die Dreiecke $\mathfrak{y}p\mathfrak{z}$, $\mathfrak{z}p\mathfrak{x}$
\[
\begin{aligned}
\cos(B-C)&=-\operatorname{cotang}b\operatorname{cotang}c\\
\cos(C-A)&=-\operatorname{cotang}c\operatorname{cotang}a
\end{aligned}
\]

Ferner wird in dem Dreiecke $\mathfrak{x}p\mathfrak{y}$, $\cos a=\cos p\mathfrak{y}\mathfrak{x}\sin b$, und in dem
Dreiecke $\mathfrak{y}p\mathfrak{z}$, $\sin\mathfrak{z}\mathfrak{y}p=\sin\mathfrak{y}p\mathfrak{z}\sin c$. Da nun $\mathfrak{z}\mathfrak{y}p+p\mathfrak{y}\mathfrak{x}=\mathfrak{z}\mathfrak{y}\mathfrak{x}=90^{0}$,
so hat man $\cos a=\sin b\sin c\sin\mathfrak{y}p\mathfrak{z}$, oder da $\mathfrak{y}p\mathfrak{z}=B-C$ ist
\[
\sin(B-C)=\frac{\cos a}{\sin b\sin c}
\]
Ganz auf ähnliche Art findet man
\[
\begin{aligned}
\sin(C-A)&=\frac{\cos b}{\sin c\sin a}\\
\sin(A-B)&=\frac{\cos c}{\sin a\sin b}
\end{aligned}
\]

Die Verbindung dieser Gleichungen mit den vorigen gibt noch
\[
\begin{aligned}
\operatorname{cotang}(A-B)&=-\frac{\cos a\cos b}{\cos c}=\operatorname{tang}(F+\varepsilon)\cos a\\
\operatorname{cotang}(B-C)&=-\frac{\cos b\cos c}{\cos a}\\
\operatorname{cotang}(C-A)&=-\frac{\cos c\cos a}{\cos b}=\operatorname{cotang}(F+\varepsilon)\cos a
\end{aligned}
\]
\[
\begin{aligned}
\cos a^2&=\operatorname{cotang}(A-B)\operatorname{cotang}(C-A)\\
\cos b^2&=\operatorname{cotang}(B-C)\operatorname{cotang}(A-B)\\
\cos c^2&=\operatorname{cotang}(C-A)\operatorname{cotang}(B-C)
\end{aligned}
\]
und auf ähnliche Art lassen sich die Quadrate der Sinus und Tangenten der Seiten
$a$, $b$, $c$ durch die Winkel $A-B$, $B-C$, $C-A$ darstellen.

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{106}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 101}}\par\nobreak\medskip
Um den Gebrauch dieser Formeln zu erläutern, wollen wir einige derselben
auf die Pallas anwenden, und dabei die neuesten [VII.] Elemente dieses Planeten
für 1803 zum Grunde legen. Wir setzen also
\[
\begin{aligned}
i&=34^{0}\;38^{\prime}\;1^{\prime\prime}1\\
\AscendingNode&=172\;28\;13.7\\
\varepsilon&=23\;27\;55.8\quad\text{(mittlere Schiefe nach \textsc{Maskelyne} für 1803).}
\end{aligned}
\]

Mit diesen Elementen steht die Rechnung folgendermaassen (die den Logarithmen
beigesetzten n zeigen an, dass sie zu negativen Grössen gehören):

\begingroup
\fontsize{9.2}{12.4}\selectfont
\noindent\hspace*{.015\linewidth}%
\begin{tabular}{@{}l@{\hspace{3pt}}c@{\hspace{5pt}}l@{\hspace{5pt}}l@{\hspace{7pt}}l@{}}
$\log\cos i$ & $ .\quad .\quad .$ & $9.9152958$ &  & \\
$\log\operatorname{tang}\AscendingNode$ & $ .\quad .$ & $9.1211553\,\mathrm{n}$ &  & \\\cline{1-3}
$\log\operatorname{cotang}A$ & $.$ & $9.0364511$ & \hspace{.045\linewidth}also & $A=263^{0}\;47^{\prime}\;35^{\prime\prime}4$\\[8pt]
$\log\cos\AscendingNode$ & $ .\quad .\quad .$ & $9.9962390\,\mathrm{n}$ &  & \\
$\log\sin A$ & $ .\quad .\quad .$ & $9.9974467\,\mathrm{n}$ &  & \\\cline{1-3}
$\log\sin a$ & $ .\quad .\quad .$ & $9.9987923$ &  & \\[8pt]
$\log\sin i$ & $ .\quad .\quad .$ & $9.7545982$ &  & \\
$\log\sin\AscendingNode$ & $ .\quad .\quad .$ & $9.1173944$ &  & \\\cline{1-3}
$\log\cos a$ & $ .\quad .\quad .$ & $8.8719926$ & \hspace{.045\linewidth}hieraus & $a=85^{0}\;43^{\prime}\;44^{\prime\prime}8$\\[8pt]
$\log\operatorname{tang}i$ & $ .\quad .$ & $9.8393024$ &  & \\
$\log\cos\AscendingNode$ & $ .\quad .\quad .$ & $9.9962390\,\mathrm{n}$ & \hspace{.045\linewidth}also & \\\cline{1-3}
$\log\operatorname{tang}E$ & $ .\quad .$ & $9.8430634\,\mathrm{n},$ & $E=145^{0}\;8^{\prime}\;2^{\prime\prime}4;$ & $E+\varepsilon=168^{0}\;35^{\prime}\;58^{\prime\prime}2$\\
$\log\operatorname{tang}F$ & $ .\quad .$ & $9.8355414\,\mathrm{n},$ & $F=145\;35\;52.9;$ & $F+\varepsilon=169\;3\;48.7$\\[8pt]
$\log\cos i$ & $ .\quad .\quad .$ & $9.9152958$ &  & \\
Compl. $\log\operatorname{tang}\AscendingNode$ &  & $0.8788447\,\mathrm{n}$ &  & \\
Compl. $\log\cos E$ &  & $0.0859260\,\mathrm{n}$ &  & \\\cline{1-3}
$\log\mathrm{const}.$ & $ .\quad .$ & $0.8800665$ &  & \\[8pt]
$\log\cos(E+\varepsilon)$ & $.$ & $9.9913455\,\mathrm{n}$ &  & \\
Compl. $\log\cos\varepsilon$ &  & $0.0374886$ &  & \\\cline{1-3}
$\log\operatorname{cotang}B$ & $.$ & $0.9089006\,\mathrm{n}$ & \hspace{.045\linewidth}hieraus & $B=172^{0}\;58^{\prime}\;7^{\prime\prime}4$,
\end{tabular}\par
\endgroup
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{107}%
\makebox[12mm][l]{{\large\bfseries 102}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begingroup
\fontsize{9.2}{12.4}\selectfont
\noindent\hspace*{.05\linewidth}%
\begin{tabular}{@{}l@{\hspace{3pt}}c@{\hspace{5pt}}l@{\hspace{5pt}}l@{\hspace{7pt}}l@{}}
$\log\mathrm{const}.$ & $ .\quad .$ & $0.8800665$ &  & \\
$\log\sin(E+\varepsilon)$ & $.$ & $9.2959318$ &  & \\
Compl. $\log\sin\varepsilon$ &  & $0.3999023$ &  & \\\cline{1-3}
$\log\operatorname{cotang}C$ & $.$ & $0.5759006$ &  & $C=14^{0}\;52^{\prime}\;12^{\prime\prime}5$\\[8pt]
$\log\cos\varepsilon$ & $ .\quad .\quad .$ & $9.9625114$ &  & \\
$\log\sin\AscendingNode$ & $ .\quad .\quad .$ & $9.1173944$ &  & \\
Compl. $\log\sin B$ &  & $0.9121791$ &  & \\\cline{1-3}
$\log\sin b$ & $ .\quad .\quad .$ & $9.9920849$ &  & \\[8pt]
$\log\sin\varepsilon$ & $ .\quad .\quad .$ & $9.6000977$ &  & \\
$\log\sin n$ & $ .\quad .\quad .$ & $9.1173944$ &  & \\
Compl. $\log\sin C$ &  & $0.5906942$ &  & \\\cline{1-3}
$\log\sin c$ & $ .\quad .\quad .$ & $9.3081863$ &  & \\[8pt]
$\log\cos i$ & $ .\quad .\quad .$ & $9.9152958$ &  & \\
$\log\cos F$ & $ .\quad .$ & $9.9165035\,\mathrm{n}$ &  & \\\cline{1-3}
 &  & $9.9987923\,\mathrm{n}$ &  & \\[8pt]
$\log\sin(F+\varepsilon)$ & $.$ & $9.2781142$ &  & \\
$\log\cos(F+\varepsilon)$ & $.$ & $9.9920399\,\mathrm{n}$ &  & \\\cline{1-3}
$\log\cos b$ & $ .\quad .\quad .$ & $9.2769065$ & \makebox[.14\linewidth][l]{also} & $b=79^{0}\;5^{\prime}\;39^{\prime\prime}4$\\
$\log\cos c$ & $ .\quad .\quad .$ & $9.9908322$ &  & $c=11\;43\;52.8$
\end{tabular}\par
\endgroup

\par\indent Wenn man nur die Sinus von $a$, $b$, $c$ verlangt, so ist die Rechnung für
ihre Cosinus nicht nöthig, und man kann also auch den Hülfswinkel $F$ entbehren.
Will man aber auch $a$, $b$, $c$ selbst kennen, so dienen die Cosinus (wovon
nachher noch ein Gebrauch vorkommt) dazu, die Zweideutigkeiten, welche die
Sinus allein dabei übrig lassen, zu entscheiden. Auch geben sie dann, wenn
die Sinus näher bei 1 sind, eine schärfere Bestimmung, und zugleich eine Controle
für die Richtigkeit der Rechnung. Zu dieser letzten Absicht ist auch noch
der Umstand brauchbar, dass $\frac{\cos i}{\cos F}=\pm\sin a$ ist, wo das obere Zeichen gilt,
wenn $F$ mit $A$ zugleich in den beiden ersten oder letzten Quadranten liegt;
das untere, wenn $F$ in einer andern Hälfte des Umfanges angenommen ist als $A$.
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{108}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 103}}\par\nobreak\medskip
\noindent (Zur Entwickelung des Grundes davon dient die Bemerkung, dass $F$ im ersten
Falle mit dem Winkel $P\mathfrak{x}p$ einerlei, im zweiten $180^{0}$ davon verschieden
ist).

Die Grössen $\varepsilon$, $\AscendingNode$, $i$ sind Secularänderungen unterworfen: dasselbe wird
also auch der Fall mit den davon abhängigen $A$, $a$, $B$, $b$, $C$, $c$ sein. Sind die
jährlichen Änderungen von jenen bekannt, so können die Änderungen von $A$, $a$
u.\,s.\,w. durch leicht zu entwickelnde Differentialformeln berechnet werden, bei
welchen wir uns hier nicht aufhalten wollen. Man kann auch die Werthe von
$A$, $a$ u.\,s.\,w. für eine entferntere Epoche von neuem berechnen, und daraus ihre
jährlichen Änderungen ableiten.

Ausserdem erleiden diese Grössen wegen der Nutation noch periodische Änderungen,
die mit jedem Umlaufe der Mondsknoten wiederkehren. Da man nemlich
die geocentrische Lage des Planeten gegen den wahren Äquator verlangt, so
muss eigentlich für $\varepsilon$ nicht die mittlere, sondern die wahre Schiefe der Ecliptik,
und für $\AscendingNode$ die Entfernung des aufsteigenden Knotens vom wahren, nicht vom
mittlern Äquinoctialpunkte genommen werden. Die hieraus entspringenden periodischen
Änderungen können nach eben den Differentialformeln wie die Secularänderungen
berechnet, und in eine Tafel, deren Argument die Länge des Mondsknotens
ist, gebracht werden. Wenn man eine zahlreiche Menge geocentrischer
Örter für einen nicht zu grossen Zeitraum zu berechnen hat, wird man es in Ermangelung
einer solchen Tafel am bequemsten finden, für zwei Epochen zu Anfang
und Ende desselben die wahren Werthe von $A$, $a$ u.\,s.\,w. sogleich unmittelbar
aus den wahren Werthen von $\varepsilon$, $i$, $\AscendingNode$ zu berechnen, und für dazwischen liegende
Zeiten sie daraus durch einfache Interpolation abzuleiten. Ein Jahr hindurch
kann man ohne Bedenken diese Änderungen als gleichförmig ansehen.

Man könnte auch die von der Nutation abhängigen periodischen Änderungen
ganz übergehen, und sich der mittlern Werthe von $A$, $a$ u.\,s.\,w. bedienen:
dann müsste man aber auch bei der Erde für $\varepsilon$ die mittlere Schiefe der Ecliptik
gebrauchen, und von der Länge $\lambda$ die Nutation weglassen, um den Abstand
vom mittlern Äquinoctium zu haben. Der Erfolg davon ist sodann, dass man
die geocentrische Rectascension und Declination des Planeten in Beziehung auf
den \textit{mittlern} Äquator erhält, woraus man dann seine Lage gegen den \textit{wahren}
Äquator eben so ableitet, wie man den mittlern Ort eines Fixsterns durch Anbringung
der Nutation auf den scheinbaren reducirt.

\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{109}%
\makebox[12mm][l]{{\large\bfseries 104}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Wir haben jetzt nur noch einiges über die Perturbationen hinzuzufügen.
Die Störungen der Breite, von denen allein natürlich hier die Rede ist, sind
bei allen ältern Planeten so unbeträchtlich, dass man sie mit Recht ganz vernachlässigen
kann; blos bei der Ceres und Pallas wird es wegen der starken Neigung
der Bahnen dieser Planeten gegen die Jupitersbahn nothwendig, sie mit in
Rechnung zu nehmen. Es gibt dazu einen doppelten Weg. Man kann nemlich
entweder diejenigen Elemente, welche die Lage der Bahn bestimmen, die Neigung
und die Länge des Knotens, als veränderlich ansehen und ihre mittlern
Werthe durch periodische Gleichungen verbessern, oder auch gerade zu untersuchen,
wie viel der Planet aus der mittlern Ebene seiner Bahn herauszuweichen
durch fremde Kräfte genöthigt wird. Im ersten Falle wird man jene Änderungen
auch auf die Grössen $A$, $a$ u.\,s.\,w. übertragen, also diesen ausser den von
der Nutation abhängenden noch andere periodische Gleichungen beifügen, deren
Argumente mit denen für die Gleichungen der Neigung und der Länge des Knotens
übereinkommen werden. Dieses Verfahren ist jedoch bisher nicht üblich
gewesen. Bei der zweiten Methode hingegen werden die Störungstafeln die Perturbation
der heliocentrischen Breite angeben, welche aber eigentlich nichts anders
ist, als die heliocentrische Breite des Planeten über der mittlern Ebene seiner
Bahn. Es sei dieselbe $=\beta$, gegen den Nordpol zu als positiv, gegen den
Südpol zu als negativ angesehen. In dem sphärischen Dreiecke $\mathfrak{x}pk$ ist also
die Seite $pk$ nicht wie vorhin $=90^{0}$, sondern $=90^{0}-\beta$, folglich
\[
x=r\cos\mathfrak{x}k=r(\sin\beta\cos a+\cos\beta\sin a\sin(t+A))
\]
und eben so
\[
\begin{aligned}
y&=r(\sin\beta\cos b+\cos\beta\sin b\sin(t+B))\\
z&=r(\sin\beta\cos c+\cos\beta\sin c\sin(t+C))
\end{aligned}
\]

In so fern hier $\beta$ höchstens nur einige Minuten betragen kann, wird man
$\cos\beta=1$ und $\sin\beta=\beta$ setzen dürfen. Hieraus erhellt, dass man wegen der
Störungen zu den ohne sie gefundenen Werthen von $x$, $y$, $z$ nur noch die
Grössen $\beta r\cos a$, $\beta r\cos b$, $\beta r\cos c$ hinzuzusetzen habe, wo $\beta$ in Theilen des
Halbmessers ausgedrückt werden muss.

\medskip
[Handschriftliche Bemerkungen zu S.\,100.]
\[
\sin a^2=-\frac{\cos(B-C)}{\sin(A-B)\sin(C-A)}
\]
\clearpage\vspace*{13mm}
\thispagestyle{empty}
\noindent\SourceLeaf{110}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GEOCENTRISCHE ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 105}}\par\nobreak\medskip
\[
\operatorname{tang}a^2=-\frac{\cos(B-C)}{\cos(A-B)\cos(C-A)}
\]
\[
\cos a^2+\cos b^2+\cos c^2=1
\]
\[
-\frac{\cos a}{\cos b}=\operatorname{tang}(B-C)\cos=\frac{\operatorname{cotang}(C-A)}{\cos c}=\operatorname{tang}\AscendingNode^{\prime}\ \text{in plano ipsius }Z
\]
\[
\begin{aligned}
\sin\AscendingNode^{\prime}&=\sin b\sin(B-C)=\frac{\cos a}{\sin c}\\
\cos\AscendingNode^{\prime}&=-\frac{\cos b}{\sin c}
\end{aligned}
\]

\begin{center}Differentialänderungen:\end{center}
\[
2\mathrm{d}a=-\frac{\mathrm{d}A-\mathrm{d}B}{\sin(A-B)\operatorname{cotang}b}-\frac{\mathrm{d}C-\mathrm{d}A}{\sin(C-A)\operatorname{cotang}c}
\]

Um umgekehrt aus $a$, $b$, $c$; $\AscendingNode$ und $i$ zu finden, dienen die Formeln
\[
\begin{aligned}
\cos a&=\sin i\sin\AscendingNode\\
-\cos b\cos\varepsilon-\cos c\sin\varepsilon&=\sin i\cos\AscendingNode\\
-\cos b\sin\varepsilon+\cos c\cos\varepsilon&=\cos i
\end{aligned}
\]
\[
\begin{aligned}
\sin a&=k\\
\cos b&=k\cos\theta\\
\cos c&=k\sin\theta
\end{aligned}
\]
\[
\begin{aligned}
\cos a&=\sin i\sin\AscendingNode\\
-k\cos(\theta-\varepsilon)&=\sin i\cos\AscendingNode\\
k\sin(\theta-\varepsilon)&=\cos i
\end{aligned}
\]
\par\vspace{12mm}
\noindent\makebox[\linewidth][c]{\rule{.25\linewidth}{.3pt}}\par
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{111}%
\pdfbookmark[1]{Über die Grenzen der geocentrischen Örter der Planeten}{orig-grenzen1804}
\par\vspace*{9mm}
\begin{center}\fontsize{10}{12}\selectfont ÜBER DIE GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\end{center}
\begin{center}\parbox{.78\linewidth}{\centering\fontsize{8.6}{10.5}\selectfont\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. August 1804.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Von der Sonne aus gesehen erscheint die Bewegung jedes Planeten, in so
fern man auf die kleinen Störungen durch andere Himmelskörper nicht sieht,
stets in einem und demselben grössten Kreise am Fixsternhimmel. Eben so
würde sie auch von der Erde aus erscheinen, wenn die Ebene seiner Bahn mit
der Ecliptik zusammenfiele. Sind aber diese beiden Ebenen gegen einander geneigt,
so liegen alle mögliche geocentrische Örter des Planeten auf der Himmelskugel
nicht mehr, wie in jenem Falle, in einer nur nach einer Dimension ausgedehnten
Linie, sondern sie erfüllen einen Flächenraum, eine \textit{Zone}, die den
ganzen übrigen Himmel, wo der Planet von der Erde aus nie erscheinen kann,
in zwei Theile absondert, und füglich der \textit{Zodiacus} des Planeten heissen kann.
Auf diese Weise hat also jeder Planet im Grunde seinen eigenthümlichen Zodiacus,
dessen Grenzen (\textit{Limiten}) vollkommen scharf bestimmbar sind, in so fern
man seine und die Erd-Bahn als Kegelschnitte von unveränderlichen Elementen
ansieht. Die genaue Bestimmung dieser Grenzen ist an sich schon ein interessantes
analytisches Problem; aber die Anwendung desselben, besonders auf die
beiden neuen Planeten, deren Zodiacus eine beträchtliche Ausdehnung haben,
ist auch nicht ohne practische Wichtigkeit. Man weiss, dass zur Aufsuchung
und Beobachtung dieser merkwürdigen Himmelskörper sehr genaue und detaillirte
Sternkarten erfordert werden, und dass selbst die besten, welche wir bisher
\par\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries #2}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{112}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 107}}\par\nobreak\smallskip
\noindent besitzen, dazu bei weiten noch nicht hinlänglich sind. Wenn man daher nicht
jedes Jahr von den Gegenden, die diese Planeten durchlaufen, Special-Karten
entwerfen will, so muss man nothwendig auf einen eigenen, den ganzen Raum,
worin sie sich zeigen können, begreifenden Atlas denken. Die genaue Bestimmung
der Grenzen dieses Raums wird daher um so wünschenswerther, da man
sich bei einem solchen Unternehmen, das an sich schon von bedeutendem Umfange
ist, gern alle zu diesem Zwecke unnöthige Mühe ersparen wird. Gewiss
wird allen Freunden der Astronomie die Nachricht sehr willkommen sein, dass
der geschickte Lilienthaler Astronom \textsc{Harding}, von dem wir bereits verschiedene
vortreffliche Specialkarten besitzen, schon angefangen hat, sich dieser
grössern Arbeit zu unterziehen, die sich nicht nur durch ein sehr reiches Detail,
sondern auch durch die sorgfältigste, durchgehends auf Autopsie gegründete Kritik
sehr vortheilhaft auszeichnen wird.

Wir legen durch den Mittelpunkt der Sonne drei auf einander senkrechte,
übrigens willkürliche Ebenen, und nennen die senkrechten Abstände des beobachteten
Planeten von denselben $x$, $y$, $z$; die Abstände der Erde hingegen
$x^{\prime}$, $y^{\prime}$, $z^{\prime}$. Wir setzen ferner
\[
\begin{aligned}
x^{\prime}-x&=\Delta\cos\alpha\cos\varbeta\\
y^{\prime}-y&=\Delta\sin\alpha\cos\varbeta\\
z^{\prime}-z&=\Delta\sin\varbeta
\end{aligned}
\]
so dass $\Delta$ der Abstand des Planeten von der Erde, $\varbeta$ die Neigung der von dem
Planeten zur Erde gezogenen geraden Linie gegen eine, parallel mit der Ebene
der $z$, durch die Erde gelegte Ebene; $\alpha$ der Winkel der Projection jener geraden
Linie auf diese Ebene gegen eine, parallel mit der Ebene der $y$, durch die
Erde gelegten Ebene sein werden. Auf der Himmelskugel bestimmen also $\alpha$ und
$\varbeta$ die Lage des geocentrischen Orts des Planeten gegen die von den Ebenen der
$z$, $y$, $x$ (oder vielmehr ihnen parallel durch die Erde gelegten) gebildeten grössten
Kreise ganz eben so wie Länge und Breite die Lage gegen die Ecliptik und die
Coluren der Nachtgleichen und Sonnenwenden.

Vermöge der Beschaffenheit der Bahn des Planeten wird man zwischen
$x$, $y$, $z$ zwei Gleichungen haben, daher man diese drei veränderlichen Grössen
als Functionen \textit{einer} ansehen kann, die wir durch $t$ bezeichnen und übrigens noch
unbestimmt lassen wollen. Eben so sollen $x^{\prime}$, $y^{\prime}$, $z^{\prime}$ Functionen der veränderli-\par
\GaussVIGathering{}{14\textsuperscript{*}}
\clearpage
\noindent\SourceLeaf{113}%
\makebox[12mm][l]{{\large\bfseries 108}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent chen Grösse $t^{\prime}$ sein. Es sind also $\alpha$ und $\varbeta$ Functionen von beiden $t$, $t^{\prime}$, die
durch die Differentialgleichungen
\[
\mathrm{d}\alpha=p\mathrm{d}t+p^{\prime}\mathrm{d}t^{\prime},\qquad \mathrm{d}\varbeta=q\mathrm{d}t+q^{\prime}\mathrm{d}t^{\prime}
\]
bestimmt werden mögen.

Dies vorausgesetzt, ist offenbar, dass, wenn man $t$, $t^{\prime}$ sich zugleich so ändern
lässt, dass $\mathrm{d}t:\mathrm{d}t^{\prime}=-p^{\prime}:p$, dadurch $\alpha$ ungeändert bleibe, $\varbeta$ aber so
lange zu oder abnehmen werde, bis es einen grössten oder kleinsten Werth erreicht
hat. Dies geschieht offenbar, wenn $pq^{\prime}-qp^{\prime}=0$ wird. Nun ist klar,
dass die Combination \textit{aller} Werthe von $t$ und $t^{\prime}$ alle mögliche geocentrische Örter
des Planeten gibt; und dass von allen solchen Combinationen, die einerlei $\alpha$
geben, diejenige Statt finden muss, wo $\varbeta$ ein Grösstes oder Kleinstes wird, wenn
der geocentrische Ort in die Grenzen des Zodiacus des Planeten fallen soll. Hieraus
folgt also, dass diese Grenzen durch die Bedingungsgleichung $pq^{\prime}-qp^{\prime}=0$
bestimmt werden.

Die Differentiation obiger Gleichungen gibt
\[
\begin{aligned}
\mathrm{d}x^{\prime}-\mathrm{d}x&=\cos\alpha\cos\varbeta\,\mathrm{d}\Delta-\Delta\sin\alpha\cos\varbeta\,\mathrm{d}\alpha-\Delta\cos\alpha\sin\varbeta\,\mathrm{d}\varbeta\\
\mathrm{d}y^{\prime}-\mathrm{d}y&=\sin\alpha\cos\varbeta\,\mathrm{d}\Delta+\Delta\cos\alpha\cos\varbeta\,\mathrm{d}\alpha-\Delta\sin\alpha\sin\varbeta\,\mathrm{d}\varbeta\\
\mathrm{d}z^{\prime}-\mathrm{d}z&=\sin\varbeta\,\mathrm{d}\Delta+\Delta\cos\varbeta\,\mathrm{d}\varbeta
\end{aligned}
\]

Hieraus folgt leicht in Verbindung mit jenen Gleichungen
\[
\begin{gathered}
-\sin\alpha(\mathrm{d}x^{\prime}-\mathrm{d}x)+\cos\alpha(\mathrm{d}y^{\prime}-\mathrm{d}y)=\Delta\cos\varbeta\,\mathrm{d}\alpha\\
\begin{aligned}
-\cos\alpha\sin\varbeta(\mathrm{d}x^{\prime}-\mathrm{d}x)-\sin\alpha\sin\varbeta(\mathrm{d}y^{\prime}-\mathrm{d}y)&\\
{}+\cos\varbeta(\mathrm{d}z^{\prime}-\mathrm{d}z)&=\Delta\mathrm{d}\varbeta
\end{aligned}
\end{gathered}
\]

Es wird also, vermöge der partiellen Differentialien
\[
\begin{aligned}
\Delta\cos\varbeta\,p\mathrm{d}t&=\sin\alpha\,\mathrm{d}x-\cos\alpha\,\mathrm{d}y\\
\Delta\cos\varbeta\,p^{\prime}\mathrm{d}t^{\prime}&=-\sin\alpha\,\mathrm{d}x^{\prime}+\cos\alpha\,\mathrm{d}y^{\prime}\\
\Delta q\mathrm{d}t&=\cos\alpha\sin\varbeta\,\mathrm{d}x+\sin\alpha\sin\varbeta\,\mathrm{d}y-\cos\varbeta\,\mathrm{d}z\\
\Delta q^{\prime}\mathrm{d}t^{\prime}&=-\cos\alpha\sin\varbeta\,\mathrm{d}x^{\prime}-\sin\alpha\sin\varbeta\,\mathrm{d}y^{\prime}+\cos\varbeta\,\mathrm{d}z^{\prime}
\end{aligned}
\]

Diese Werthe von $p$, $p^{\prime}$, $q$, $q^{\prime}$ in der Bedingungsgleichung $pq^{\prime}=p^{\prime}q$ substituirt,
wird nach den gehörigen Reductionen
\[
\begin{aligned}
\cos\alpha\cos\varbeta(\mathrm{d}y^{\prime}\mathrm{d}z-\mathrm{d}y\,\mathrm{d}z^{\prime})&+\sin\alpha\cos\varbeta(\mathrm{d}z^{\prime}\mathrm{d}x-\mathrm{d}z\,\mathrm{d}x^{\prime})\\
&+\sin\varbeta(\mathrm{d}x^{\prime}\mathrm{d}y-\mathrm{d}x\,\mathrm{d}y^{\prime})=0
\end{aligned}
\]
\par\clearpage
\noindent\SourceLeaf{114}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 109}}\par\nobreak\smallskip
\noindent oder wenn man mit $\Delta$ multiplicirt
\[
\begin{aligned}
(x^{\prime}-x)(\mathrm{d}y^{\prime}\mathrm{d}z-\mathrm{d}y\,\mathrm{d}z^{\prime})&+(y^{\prime}-y)(\mathrm{d}z^{\prime}\mathrm{d}x-\mathrm{d}z\,\mathrm{d}x^{\prime})\\
&+(z^{\prime}-z)(\mathrm{d}x^{\prime}\mathrm{d}y-\mathrm{d}x\,\mathrm{d}y^{\prime})=0
\end{aligned}
\]
welche Gleichung sich noch besser in folgender Form darstellen lässt:
\[
\left.\begin{aligned}
\mathrm{d}x(y^{\prime}\mathrm{d}z^{\prime}-z^{\prime}\mathrm{d}y^{\prime})&+\mathrm{d}x^{\prime}(y\,\mathrm{d}z-z\,\mathrm{d}y)\\
{}+\mathrm{d}y(z^{\prime}\mathrm{d}x^{\prime}-x^{\prime}\mathrm{d}z^{\prime})&+\mathrm{d}y^{\prime}(z\,\mathrm{d}x-x\,\mathrm{d}z)\\
{}+\mathrm{d}z(x^{\prime}\mathrm{d}y^{\prime}-y^{\prime}\mathrm{d}x^{\prime})&+\mathrm{d}z^{\prime}(x\,\mathrm{d}y-y\,\mathrm{d}x)
\end{aligned}\right\}=0
\]

Diese Gleichung enthält allgemein die Relation zwischen den Örtern der
Erde und des Planeten, bei welchen der geocentrische Ort des letztern in die
Grenzen fällt, und man darf darin nur für $x$, $y$, $z$ ihre Werthe durch $t$, und
für $x^{\prime}$, $y^{\prime}$, $z^{\prime}$ ihre Werthe durch $t^{\prime}$, nach Beschaffenheit der Bahn, substituiren,
um eine endliche Gleichung zwischen $t$ und $t^{\prime}$ zu erhalten. Es schien der Mühe
werth, jene Gleichung durch eine allgemeine Analyse zu entwickeln; übrigens
aber ist es nicht schwer zu zeigen, dass sie zugleich die Bedingungsgleichung sei,
\textit{dass die Tangenten an den Örtern der Erde und des Planeten in Einer Ebene liegen},
und gerade diese Bedingung aus den Erfordernissen unserer Aufgabe abzuleiten.
Kürze halber halten wir uns indessen hiebei nicht länger auf.

Für die Grössen $t$, $t^{\prime}$, die wir bisher unbestimmt gelassen haben, nehmen
wir am bequemsten die heliocentrischen Winkel-Abstände des Planeten und der
Erde in ihren Bahnen von der gemeinschaftlichen Knotenlinie (und zwar vom
aufsteigenden Knoten der Planeten-Bahn auf der Erd-Bahn). Bezeichnen wir
nun die Entfernungen des Planeten und der Erde von der Sonne durch $r$, $r^{\prime}$, so
werden sich die Coordinaten auf folgende Art ausdrücken lassen:
\[
\begin{aligned}
x&=r\sin a\sin(t+A)\\
y&=r\sin b\sin(t+B)\\
z&=r\sin c\sin(t+C)\\
x^{\prime}&=r^{\prime}\sin a^{\prime}\sin(t^{\prime}+A^{\prime})\\
y^{\prime}&=r^{\prime}\sin b^{\prime}\sin(t^{\prime}+B^{\prime})\\
z^{\prime}&=r^{\prime}\sin c^{\prime}\sin(t^{\prime}+C^{\prime})
\end{aligned}
\]

Hievon, so wie von der Bedeutung der Constanten $a$, $A$ u.\,s.\,w. wird man
sich leicht durch Generalisirung der in der \textit{Mon. Corr.} Mai 1804 [S.\,98 d.\,B.]
vorgetragenen Untersuchung Rechenschaft geben können. Sind nun ferner $k$, $k^{\prime}$
\par\clearpage
\noindent\SourceLeaf{115}%
\makebox[12mm][l]{{\large\bfseries 110}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent die halben Parameter der Kegelschnitte. welche der Planet und die Erde beschreiben;
$e$, $e^{\prime}$ die Excentricitäten; $g$, $g^{\prime}$ die Winkel-Abstände der Sonnenfernen
von der Knotenlinie, so wird
\[
r=\frac{k}{1-e\cos(t-g)},\qquad r^{\prime}=\frac{k^{\prime}}{1-e^{\prime}\cos(t^{\prime}-g^{\prime})}
\]

Hieraus findet sich nach gehöriger Rechnung
\[
\mathrm{d}x=\frac{k\sin a\,\mathrm{d}t}{(1-e\cos(t-g))^2}\times(\cos(t+A)-e\cos(g+A))
\]

Die Werthe von $\mathrm{d}y$, $\mathrm{d}z$ haben eine ähnliche Gestalt, und man braucht,
um sie zu erhalten, nur $a$, $A$ mit $b$, $B$ oder mit $c$, $C$ zu vertauschen. Die
Werthe von $\mathrm{d}x^{\prime}$, $\mathrm{d}y^{\prime}$, $\mathrm{d}z^{\prime}$ erhält man aus denen von $\mathrm{d}x$, $\mathrm{d}y$, $\mathrm{d}z$, wenn man statt
der auf den Planeten sich beziehenden Grössen die analogen für die Erde setzt.

Die Entwickelung von $y\,\mathrm{d}z-z\,\mathrm{d}y$ geschieht bequemer aus den Werthen
von $y$, $z$, ehe man darin den Werth von $r$ substituirt hat: man erhält so
\[
y\,\mathrm{d}z-z\,\mathrm{d}y=rr\sin b\sin c\sin(B-C)\mathrm{d}t=rr\cos a\,\mathrm{d}t
\]
(man sehe den angeführten Aufsatz [S.\,100 d.\,B.]), und eben so
\[
\begin{aligned}
z\,\mathrm{d}x-x\,\mathrm{d}z&=rr\cos b\,\mathrm{d}t\\
x\,\mathrm{d}y-y\,\mathrm{d}x&=rr\cos c\,\mathrm{d}t
\end{aligned}
\]

Ganz ähnliche Werthe finden sich für die drei analogen, auf die Erde Bezug habenden
Ausdrücke.

Durch Substitution aller dieser Werthe wird die obige Bedingungsgleichung
nach den gehörigen Reductionen folgende
\[
\begin{aligned}
&k^{\prime}\cos a^{\prime}\sin a\,(\cos(t+A)-e\cos(g+A))\\
&{}+k^{\prime}\cos b^{\prime}\sin b\,(\cos(t+B)-e\cos(g+B))\\
&{}+k^{\prime}\cos c^{\prime}\sin c\,(\cos(t+C)-e\cos(g+C))\\
&{}+k\cos a\sin a^{\prime}\,(\cos(t^{\prime}+A^{\prime})-e^{\prime}\cos(g^{\prime}+A^{\prime}))\\
&{}+k\cos b\sin b^{\prime}\,(\cos(t^{\prime}+B^{\prime})-e^{\prime}\cos(g^{\prime}+B^{\prime}))\\
&{}+k\cos c\sin c^{\prime}\,(\cos(t^{\prime}+C^{\prime})-e^{\prime}\cos(g^{\prime}+C^{\prime}))=0
\end{aligned}
\]

Durch zweckmässige Reductionen lassen sich die drei ersten Theile dieser
Gleichung, wenn man die Neigung der Planetenbahn gegen die Erdbahn durch
$i$ bezeichnet, in $k^{\prime}\sin i\,(\cos t-e\cos g)$, die drei letzten in $-k\sin i\,(\cos t^{\prime}-e^{\prime}\cos g^{\prime})$
\par\clearpage
\noindent\SourceLeaf{116}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 111}}\par\nobreak\smallskip
\noindent verwandeln. Wir können indessen der Mühe, diese an sich zwar nicht schwierigen,
aber doch etwas weitläuftigen Reductionen zu entwickeln, hier um so eher
überhoben sein, da wir zu demselben Resultate viel bequemer gelangen können,
wenn wir die drei bisher unbestimmt gelassenen Fundamental-Ebenen, auf die
sich die Coordinaten beziehen, auf eine zweckmässige Art bestimmen. Wir wollen
nemlich für die Ebene der $z$ die Ecliptik, und die Ebenen der $x$, $y$ so annehmen,
dass der Pol der erstern in den aufsteigenden Knoten der Planeten-Bahn,
der Pol der zweiten hingegen $90^{0}$ weiter vorwärts in der Ecliptik falle.
Auf der Seite \textit{dieser} Pole, so wie auf der Nordseite der Ecliptik, sollen die Coordinaten
$x$, $y$, $z$ positiv gesetzt werden. Es ist leicht zu übersehen, dass unter
diesen Voraussetzungen
\[
\begin{array}{llll}
a=90^{0},&b=90^{0}+i,&c=i,&C=0\\
a^{\prime}=90^{0},&b^{\prime}=90^{0}.&c^{\prime}=0,&B^{\prime}=0
\end{array}
\]
werde, und mithin die obige Gleichung in folgende übergehe:
\[
k^{\prime}\sin i\,(\cos t-e\cos g)-k\sin i\,(\cos t^{\prime}-e^{\prime}\cos g^{\prime})=0
\]
oder
\[
k^{\prime}(\cos t-e\cos g)=k(\cos t^{\prime}-e^{\prime}\cos g^{\prime})
\]

Aus der Theorie der Kegelschnitte lässt sich leicht zeigen, dass $\frac{k}{\cos t-e\cos g}$
und $\frac{k^{\prime}}{\cos t^{\prime}-e^{\prime}\cos g^{\prime}}$ den Abstand zwischen der Sonne und den Durchschnittspunkten
der Knotenlinie der beiden Bahnen mit den Tangenten an den Örtern des Planeten
und der Erde ausdrücken. Die eben gefundene Gleichung zeigt daher an,
dass diese beiden Tangenten die Knotenlinie in einem und demselben Punkte
schneiden, welches mit der oben berührten Bedingung übereinkommt, nach der
sie in einer und derselben Ebene liegen sollen.

In Ansehung der Lage der Planetenbahn gegen die Erdbahn sind drei Fälle
zu unterscheiden. Entweder schliesst jene diese ein, oder diese jene, oder beide
einander (gleich Kettenringen). Der erste Fall findet Statt, wenn der Planet in
der Knotenlinie auf beiden Seiten weiter von der Sonne absteht, als die Erde;
der zweite, wenn diese auf beiden Seiten weiter absteht, als der Planet; der
dritte, wenn auf einer Seite der Planet, auf der andern die Erde weiter von der
Sonne entfernt ist. Von den bisher bekannten Planeten hat keiner eine solche
Lage gegen die Erde oder gegen einen andern Planeten, wie der dritte Fall er-\par
\clearpage
\noindent\SourceLeaf{117}%
\makebox[12mm][l]{{\large\bfseries 112}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent fordert; Cometen der Art aber gibts in Menge. Die analytische Bedingung für
den ersten Fall ist, dass $k-k^{\prime}$ positiv, und, ohne Rücksicht auf das Zeichen,
grösser sei, als $k^{\prime}e\cos g-ke^{\prime}\cos g^{\prime}$; für den zweiten, dass $k^{\prime}-k$ diese Eigenschaften
habe; für den dritten, dass $k-k^{\prime}$ oder $k^{\prime}-k$, ohne Rücksicht auf das
Zeichen, kleiner als $k^{\prime}e\cos g-ke^{\prime}\cos g^{\prime}$ sei.

In dem ersten dieser drei Fälle erhält man aus obiger Gleichung für jeden
beliebigen Werth von $t$, von $0^{0}$ bis $360^{0}$, zwei Werthe von $t^{\prime}$; im zweiten gibt
jeder Werth von $t^{\prime}$ zwei von $t$. Der eine Werth von $t^{\prime}$ (im ersten, oder von $t$
im zweiten Falle) wird nemlich allemal zwischen $0$ und $180$, der andere zwischen
$180$ und $360^{0}$ liegen, oder vielmehr innerhalb noch engerer Grenzen, deren
nähere Bestimmung keine Schwierigkeiten hat. Im ersten Falle also entsprechen
jedem heliocentrischen Orte des Planeten zwei heliocentrische Örter
der Erde, aber nicht umgekehrt, sondern nur in zwei von einander getrennten
Stücken der Erdbahn (wovon das eine unterhalb oder südlich von der Ebene der
Planetenbahn, das andere oberhalb oder nördlich von derselben liegt) kann die
Erde den Planeten in seinen Grenzen sehen, und zwar in der nördlichen Grenze
nur, wenn $t^{\prime}$ einen von seinen möglichen Werthen zwischen $0$ und $180$, in der
südlichen, wenn es einen zwischen $180$ und $360^{0}$ erhält. Eben so entsprechen
im zweiten Falle jedem heliocentrischen Orte der Erde zwei des Planeten, aber
nicht umgekehrt: sondern nur in zwei von einander getrennten Stücken seiner
Bahn, wovon das eine nördlich, das andere südlich von der Ecliptik liegt, kann
er der Erde in seinen Grenzen erscheinen, nemlich an der nördlichen für die zwischen
$0$ und $180$, in der südlichen für die zwischen $180$ und $360^{0}$ liegenden
Werthe.

Hingegen können im dritten Falle weder $t$ noch $t^{\prime}$ alle, sondern nur zwischen
gewissen Grenzen liegende Werthe erhalten; oder sowohl die Erde als der
Planet müssen jedes in einem bestimmten Stücke seiner Bahn sein, wenn obige
Bedingungsgleichung Statt haben soll.

Hieraus ergibt sich nun, dass die geocentrischen Örter des Planeten, die
aus allen möglichen, obiger Gleichung Genüge thuenden Combinationen zwischen
den heliocentrischen Örtern des Planeten und der Erde entspringen, im ersten
und zweiten Falle zwei von einander getrennte in sich selbst zurücklaufende Linien
auf der Himmelskugel bilden, zwischen denen im ersten Falle der die Ebene
der Planetenbahn vorstellende grösste Kreis, im zweiten die Ecliptik liegt; im
\par\clearpage
\noindent\SourceLeaf{118}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 113}}\par\nobreak\smallskip
\noindent dritten Falle hingegen bilden jene geocentrischen Örter (wie die nähere Betrachtung
des Falles ohne Mühe zeigt) nur \textit{eine} in sich zurückkehrende Linie.

Den vorhergehenden Untersuchungen zu Folge kann nun der Zodiacus des
Planeten keine andere Grenzen haben als eben diese Linien. Es scheint daher
natürlich, zu schliessen, dass in den beiden ersten Fällen der Zodiacus des Planeten
die zwischen jenen beiden Linien liegende Zone, und im dritten einer von
von den beiden Räumen sei, in welche jene Linie die ganze Kugelfläche scheidet.
Allein dieser Schluss würde für die beiden ersten Fälle nicht immer, und
für den dritten nie richtig sein. Man darf nemlich hier (so wie in vielen andern
Fällen beim Gebrauch der Analyse, wo man eine ähnliche Vorsicht nicht immer
genug beobachtet) nicht vergessen, dass unsere Schlussfolge sich ganz auf die
Voraussetzung gründet, dass der Zodiacus des Planeten wirklich beschränkt sei,
und dass dieser von der Erde aus nicht in jedem Punkte des Himmels erscheinen
könne. Diese Voraussetzung findet aber, wie sich schon aus Gründen der \textit{Geometrie
der Lage} darthun lässt, in dem dritten Falle nicht Statt, und die gefundene
Linie kann also hier nicht die Grenze des Planeten-Zodiacus sein, da dieser
den \textit{ganzen} Himmel einnimmt. Im ersten und zweiten Falle aber wird es
zwar allemal wenigstens auf einer Seite der gefundenen Zone Stellen am Himmel
geben, wo der Planet nie erscheinen kann, und folglich gewiss die eine Linie
eine Grenze sein; allein demungeachtet kann es sich ereignen, dass es \textit{nur} auf
einer Seite solche ausgeschlossene Stellen gibt, daher dann die andere Linie keine
Grenze abgibt, sondern der dadurch von der Zone abgeschiedene Raum des Himmels
eben so gut ganz zum Zodiacus gehört, als die Zone selbst. Indessen
ist es hier nicht der Ort, diese Untersuchung vollständig auszuführen, und es
zu entwickeln, was denn in solchen Fällen jene Linien, da sie keine Grenzen
sind, eigentlich bedeuten. Hier können wir uns um so eher begnügen, die
Freunde der Analyse auf diese paradox scheinenden Phänomene aufmerksam gemacht
zu haben, da es sich leicht zeigen lässt, dass alle bis jetzt bekannten Planeten,
die hier zunächst unser Augenmerk sind, nie weder im Nordpol noch im
Südpol der Ecliptik von der Erde aus erscheinen, und folglich die erwähnten
Ausnahmen dabei nicht Statt haben können; daher ihr Zodiacus wirkliche \textit{Zonen},
und die beiden gefundenen Linien ihre Grenzen sein müssen.

Wir wollen nun noch theils zur weitern Erläuterung, theils des practischen
Gebrauchs wegen unsere Resultate auf die \textit{Pallas} und \textit{Ceres} anwenden, und die
\par\GaussVIGathering{VI.}{15}
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{119}%
\makebox[12mm][l]{{\large\bfseries 114}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Grenzen ihrer Zodiacus so abstecken, dass man sie danach in die Sternkarten eintragen
könne. Wegen der Perturbationen werden zwar diese Grenzen noch einiger
Erweiterung, und wegen der Veränderung, die die Elemente in Zukunft
noch erleiden werden, einiger Änderungen bedürfen; allein in practischer Rücksicht
werden dieselben unerheblich, und, wenn die Beobachtungen nach Jahren
sie merklich machen werden, eben darum sogar interessant sein, weil sie dann
die nach und nach eintretende Unzulänglichkeit der hier zum Grunde gelegten
elliptischen Elemente auf eine in die Augen fallende Art zeigen werden.

Für die \textit{Pallas} setzen wir nach den neuesten Elementen für den Anfang
von 1803 (\textit{Mon. Corr.} 1804 März.)
\[
\begin{array}{rl@{\qquad}rl}
e&=0.2457396&\varphi&=14^{0}\;13^{\prime}\;31^{\prime\prime}966\\
k&=2.602122&&\\
g&=128^{0}\;49^{\prime}\;20^{\prime\prime}7&&\\
\AscendingNode&=172\;28\;13.7&i&=34\;38\;1.1
\end{array}
\]

Für die Erde hingegen
\[
\begin{array}{rl@{\qquad}rl}
e^{\prime}&=0.016792&\varphi&=0^{0}\;57^{\prime}\;43^{\prime\prime}802\\
k^{\prime}&=0.999718&&\\
g^{\prime}&=107^{0}\;5^{\prime}\;39^{\prime\prime}&&\\
\mathrm{Aph.}&=279\;33\;52.7&&
\end{array}
\]

Nach Substitution dieser Werthe wird unsere obige Gleichung
\[
\cos t^{\prime}=0.384193\cos t+0.0542514
\]

Hieraus folgt, dass die beiden äussersten Werthe von $\cos t^{\prime}$ diese sind
$+0.438444$ und $-0.329942$; es liegen also alle möglichen Werthe von $t^{\prime}$ einerseits
zwischen $63^{0}\;59^{\prime}\;43^{\prime\prime}$ und $109^{0}\;15^{\prime}\;55^{\prime\prime}$; andererseits zwischen $250^{0}\;44^{\prime}\;5^{\prime\prime}$
und $296^{0}\;0^{\prime}\;17^{\prime\prime}$; daher die \textit{Pallas} der Erde nur dann in ihren Grenzen erscheinen
kann, wenn die heliocentrische Länge jener zwischen $236^{0}\;28^{\prime}$ und $281^{0}\;44^{\prime}$
oder zwischen $63^{0}\;12^{\prime}$ und $180^{0}\;29^{\prime}$ fällt; also etwa vom 18.\,Mai bis 4.\,Juli, und
vom 26.\,November bis 9.\,Januar. In dem ersten Theile ihrer Bahn befindet sich
die Erde südlich, im andern nördlich von der Ebene der Pallas-Bahn; daher ihr
in jenem die \textit{Pallas} an der nördlichen, in diesem an der südlichen Grenze ihres
Zodiacus erscheinen wird. Auch ist es nicht schwer, zu zeigen, dass die \textit{Pallas}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{120}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 115}}\par\nobreak\medskip
\fontsize{10.4}{11.9}\selectfont
\noindent jedes Jahr zu den bestimmten Zeiten einmal die nördliche und einmal die südliche
Grenze streifen muss. — Um nun eine hinlängliche Anzahl von Punkten
aus beiden Grenzen zu erhalten, wollen wir für $t$ der Reihe nach alle Werthe
von $0$ bis $360^{0}$ von $10$ zu $10$ Grad annehmen, und aus der Verbindung jedes
derselben mit den beiden zugehörigen, aus obiger Formel zu bestimmenden Werthen
von $t^{\prime}$ die entsprechenden geocentrischen Örter sogleich in Rectascension
und Declination ableiten, in welcher Absicht das in dem oben erwähnten Aufsatze
erklärte Verfahren und die dabei bereits berechneten Constanten angewandt
werden können. Die Resultate dieser Rechnungen stellt folgende Tafel dar:

\begin{center}
\begingroup\fontsize{9.25}{9.65}\selectfont\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{r||rr|rrl||rr|rrl}
&\multicolumn{5}{c||}{Nördliche Grenze}&\multicolumn{5}{c}{Südliche Grenze}\\
$t$&\multicolumn{2}{c|}{Gerade Aufst.}&\multicolumn{3}{c||}{Abweichung}&\multicolumn{2}{c|}{Gerade Aufst.}&\multicolumn{3}{c}{Abweichung.}\\\hline
$0^{\circ}$&$148^{\circ}$&$4^{\prime}$&$12^{\circ}$&$56^{\prime}$&nördl.&$196^{\circ}$&$54^{\prime}$&$7^{\circ}$&$12^{\prime}$&südl.\\
$10$&$159$&$30$&$15$&$56$&&$205$&$54$&$4$&$26$&\\
$20$&$171$&$54$&$18$&$55$&&$214$&$15$&$2$&$11$&\\
$30$&$185$&$6$&$21$&$38$&&$222$&$3$&$0$&$23$&\\
$40$&$198$&$48$&$23$&$52$&&$229$&$27$&$1$&$1$&nördl.\\
$50$&$212$&$41$&$25$&$26$&&$236$&$32$&$2$&$4$&\\
\end{tabular}
\endgroup
\end{center}
\par\nobreak\smallskip\noindent\makebox[.84\linewidth][r]{{\normalsize\bfseries 15\textsuperscript{*}}}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{121}%
\makebox[12mm][l]{{\large\bfseries 116}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Zu grösserer Bequemlichkeit sind durch schickliche Interpolations-Methoden
zwischen diese $72$ Punkte folgende $144$ eingeschaltet, bei denen die Rectascensionen
von $5$ zu $5$ Grad zunehmen.

\begin{center}
\begingroup\fontsize{9.25}{9.65}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrl|rrl||r|rrl|rrl}
\multicolumn{14}{c}{\textit{Zodiacus der Pallas}}\\[4pt]
&\multicolumn{6}{c||}{Abweichung}&&\multicolumn{6}{c}{Abweichung}\\
\shortstack{Gerade\\Aufst.}&\multicolumn{3}{c|}{\shortstack{der nördlichen\\Grenze}}&\multicolumn{3}{c||}{\shortstack{der südlichen\\Grenze}}&\shortstack{Gerade\\Aufst.}&\multicolumn{3}{c|}{\shortstack{der nördlichen\\Grenze}}&\multicolumn{3}{c}{\shortstack{der südlichen\\Grenze}}\\\hline
$0^{\circ}$&$6^{\circ}$&$48^{\prime}$&nördl.&$17^{\circ}$&$56^{\prime}$&südl.&$180^{\circ}$&$20^{\circ}$&$38^{\prime}$&nördl.&$12^{\circ}$&$58^{\prime}$&südl.\\
$5$&$5$&$47$&&$19$&$32$&&$185$&$21$&$37$&&$11$&$12$&\\
$10$&$4$&$49$&&$21$&$4$&&$190$&$22$&$31$&&$9$&$29$&\\
$15$&$3$&$54$&&$22$&$33$&&$195$&$23$&$19$&&$7$&$49$&\\
$20$&$3$&$2$&&$23$&$59$&&$200$&$24$&$2$&&$6$&$13$&\\
\end{tabular}
\endgroup
\end{center}

Für die \textit{Ceres} haben wir, nach den letzten Elementen für 1803
\[
\begin{aligned}
e&=0.0788941.\\
k&=2.750681\\
g&=245^{0}\;34^{\prime}\;56^{\prime\prime}
\end{aligned}
\]
\par\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\noindent\SourceLeaf{122}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 117}}\par\nobreak\smallskip
\noindent für die Erde $e^{\prime}$ und $k^{\prime}$ wie oben, $g^{\prime}=198^{0}\;35^{\prime}\;31^{\prime\prime}$.\par
\noindent Hieraus wird die Bedingungsgleichung
\[
\cos t^{\prime}=.\,0.363444\cos t-0.004063
\]

Die Werthe von $t^{\prime}$ liegen also von $68^{0}\;56^{\prime}\;16^{\prime\prime}$ bis $111^{0}\;33^{\prime}\;43^{\prime\prime}$ und von
$248^{0}\;26^{\prime}\;17^{\prime\prime}$ bis $291^{0}\;3^{\prime}\;44^{\prime\prime}$, folglich die heliocentrische Länge der Erde von
$149^{0}\;55^{\prime}$ bis $192^{0}\;32^{\prime}$ und von $329^{0}\;25^{\prime}$ bis $12^{0}\;2^{\prime}$; daher die Erde etwa nur
vom 19.\,Februar bis 3.\,April die \textit{Ceres} in ihren nördlichen, und vom 23.\,August
bis 6.\,October in ihren südlichen Grenzen sehen kann. Vermittelst dieser Formel sind,
eben so wie vorhin bei der \textit{Pallas}, 36 Punkte in jeder Grenze des Zodiacus der
\textit{Ceres} in Rectascension und Declination berechnet worden, wobei in Beziehung
auf den mehr erwähnten Aufsatz für die Constanten $a$, $A$ u.\,s.\,w. folgende Werthe
gebraucht sind:
\[
\begin{array}{rcrrr}
a&=&79^{0}&30^{\prime}&5^{\prime\prime}\\
b&=&114&42&11\\
c&=&27&7&24\\
A&=&170&49&4\\
B&=&85&42&29\\
C&=&59&36&33
\end{array}
\]
so dass, wenn $v$ die wahre Anomalie der \textit{Ceres} bedeutet, die drei Coordinaten
durch folgende Formeln dargestellt werden:
\[
\begin{aligned}
x&=\frac{\alpha\sin(v+56^{0}\;24^{\prime}\;0^{\prime\prime})}{1-e\cos v}\\[8pt]
y&=\frac{\varbeta\sin(v+331^{0}\;17^{\prime}\;25^{\prime\prime})}{1-e\cos v}\\[8pt]
z&=\frac{\gamma\sin(v+305^{0}\;11^{\prime}\;29^{\prime\prime})}{1-e\cos v}
\end{aligned}
\]
wo
\[
\begin{aligned}
\log\alpha&=\log k\sin a=0.432108\\
\log\varbeta&=\log k\sin b=0.397758\\
\log\gamma&=\log k\sin c=0.098319
\end{aligned}
\]
\par\clearpage
\noindent\SourceLeaf{123}%
\makebox[12mm][l]{{\large\bfseries 118}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries GRENZEN DER GEOCENTRISCHEN ÖRTER DER PLANETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip

Anstatt dieser $72$ Punkte begnügen wir uns hier damit, nur die auf ähnliche Art wie
bei der \textit{Pallas} zwischen dieselben eingeschalteten $144$ in folgender Tafel beizufügen:

\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrl|rrl||r|rrl|rrl}
\multicolumn{14}{c}{\textit{Zodiacus der Ceres}}\\[4pt]
&\multicolumn{6}{c||}{Abweichung}&&\multicolumn{6}{c}{Abweichung}\\
\shortstack{Gerade\\Aufst.}&\multicolumn{3}{c|}{\shortstack{der nördlichen\\Grenze}}&\multicolumn{3}{c||}{\shortstack{der südlichen\\Grenze}}&\shortstack{Gerade\\Aufst.}&\multicolumn{3}{c|}{\shortstack{der nördlichen\\Grenze}}&\multicolumn{3}{c}{\shortstack{der südlichen\\Grenze}}\\\hline
$0^{\circ}$&$8^{\circ}$&$37^{\prime}$&südl.&$17^{\circ}$&$29^{\prime}$&südl.&$180^{\circ}$&$18^{\circ}$&$49^{\prime}$&nördl.&$8^{\circ}$&$17^{\prime}$&nördl.\\
$5$&$6$&$15$&&$15$&$13$&&$185$&$16$&$31$&&$5$&$56$&\\
$10$&$3$&$45$&&$12$&$51$&&$190$&$14$&$5$&&$3$&$28$&\\
$15$&$1$&$11$&&$10$&$26$&&$195$&$11$&$33$&&$0$&$55$&\\
$20$&$1$&$27$&nördl.&$7$&$56$&&$200$&$8$&$57$&&$1$&$41$&südl.\\
\end{tabular}
\endgroup
\end{center}

\clearpage
\SourceLeaf{124}%
\pdfbookmark[1]{Der Zodiacus der Juno}{orig-zodiacus1805}
\vspace*{.16\textheight}
{\centering
{\small DER ZODIACUS DER JUNO.\par}
\medskip
{\small (Ein Nachtrag zu dem Aufsatze im August-Hefte der \textit{M. C.} 1804, [S.\,106 d.\,B.])\par}
}
\bigskip
\noindent\makebox[\linewidth][c]{%
  \parbox{.82\linewidth}{%
    \centering\fontsize{8.7}{11}\selectfont
    \hrule height .3pt\smallskip
    Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
    herausgegeben vom Freiherrn \textsc{von Zach}. März 1805.\par
    \smallskip\hrule height .3pt
  }%
}\par
\medskip
Obgleich die Juno nur erst eine kurze Zeit hindurch beobachtet worden ist,
so scheinen doch die Elemente ihrer Bahn bereits einen hinlänglichen Grad
von Genauigkeit erlangt zu haben, um zum Behuf des von dem verdienstvollen
Entdecker dieses Planeten zu hoffenden Atlasses die Grenzen der Zone, worin er
uns erscheinen kann, abzustecken. Ich habe daher diese Arbeit, auf Ersuchen
meines Freundes \textsc{Harding}, um so lieber übernommen, da gerade die kleine
lichtschwache Juno in weniger günstigen Lagen, als sie dieses Jahr hatte, von
allen drei neuen Planeten am schwersten zu beobachten, und also detaillirter
Sternkarten am meisten bedürftig sein wird.

Meine IV. Elemente der Juno scheinen nach meinen letzten Beobachtungen
noch so gut mit dem Laufe derselben übereinzustimmen, dass ich noch keine
zuverlässige neue Verbesserung der Bahn zu unternehmen im Stande sein würde;
ich habe sie daher bei meinen Rechnungen zum Grunde gelegt, und in den
Zeichen des erwähnten Aufsatzes angenommen:
\[
\begin{aligned}
e&=0.25684\\
k&=2.49630\\
g&=62^{0}\;19^{\prime}\;35^{\prime\prime}\\
e^{\prime}&=0.01679\\
k^{\prime}&=0.999718\\
g^{\prime}&=108^{0}\;30^{\prime}\;1^{\prime\prime}
\end{aligned}
\]
\par\clearpage
\noindent\SourceLeaf{125}%
\makebox[12mm][l]{{\large\bfseries 120}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER ZODIACUS DER JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent Hieraus fand ich folgende Bedingungs-Gleichung:
\[
\cos t^{\prime}=0.400477\cos t-0.053103
\]

Die Werthe von $\cos t^{\prime}$ liegen also zwischen $+0.347374$ und $-0.453580$,
folglich die von $t^{\prime}$ einerseits zwischen $69^{0}\;40^{\prime}\;23^{\prime\prime}$ und $116^{0}\;58^{\prime}\;25^{\prime\prime}$; und
andererseits zwischen $234^{0}\;5^{\prime}\;47^{\prime\prime}$ und $281^{0}\;23^{\prime}\;49^{\prime\prime}$, also die heliocentrischen Örter
der Erde, wo Juno in den Limiten erscheinen kann, von $240^{0}\;45^{\prime}$ bis $288^{0}\;3^{\prime}$
und von $54^{0}\;6^{\prime}$ bis $101^{0}\;24^{\prime}$ Länge; die erstern fallen etwa vom 22.\,Mai bis 10.\,Julius,
wo Juno einmal in der nördlichen Limite erscheinen muss, die andern
vom 16.\,November bis 2.\,Januar, wo sie einmal an die südliche Grenze kommt.

Hienach wurden nun, gerade so wie bei der Ceres und Pallas, $36$ Punkte
in der nördlichen, und eben so viele in der südlichen Grenze bestimmt, wobei
zur unmittelbaren Berechnung der Rectascensionen und Declinationen folgende
Formeln und Constanten gebraucht werden:
\[
\begin{array}{rcrrr}
a&=&87^{0}&59^{\prime}&22^{\prime\prime}\\
b&=&100&32&38\\
c&=&10&44&17\\
A&=&261&18&7\\
B&=&171&40&35\\
C&=&160&38&2
\end{array}
\]
\[
v=\text{wahre Anomalie der Juno}
\]
\[
\begin{aligned}
x&=\frac{\alpha\sin(v+323^{0}\;37^{\prime}\;41^{\prime\prime})}{1-e\cos v}\\[8pt]
y&=\frac{\varbeta\sin(v+234^{0}\;0^{\prime}\;9^{\prime\prime})}{1-e\cos v}\\[8pt]
z&=\frac{\gamma\sin(v+222^{0}\;57^{\prime}\;37^{\prime\prime})}{1-e\cos v}
\end{aligned}
\]
\[
\begin{aligned}
\alpha&=k\sin a; &\log\alpha&=0.397030\\
\varbeta&=k\sin b; &\log\varbeta&=0.389902\\
\gamma&=k\sin c; &\log\gamma&=9.667556
\end{aligned}
\]

Zwischen diese $72$ Punkte wurden $144$ andere eingeschaltet, wo die Rectascensionen
von $5$ zu $5$ Graden zunehmen, und die in folgender Tafel dargestellt werden:
\par\clearpage
\noindent\SourceLeaf{126}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER ZODIACUS DER JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 121}}\par\nobreak\smallskip
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrl|rrl||r|rrl|rrl}
\multicolumn{14}{c}{Zodiacus der Juno.}\\[4pt]
&\multicolumn{6}{c||}{Declination}&&\multicolumn{6}{c}{Declination}\\
AR.&\multicolumn{3}{c|}{\shortstack{der nördlichen\\Grenze}}&\multicolumn{3}{c||}{\shortstack{der südlichen\\Grenze}}&AR.&\multicolumn{3}{c|}{\shortstack{der nördlichen\\Grenze}}&\multicolumn{3}{c}{\shortstack{der südlichen\\Grenze}}\\\hline
$0^{\circ}$&$4^{\circ}$&$23^{\prime}$&nördl.&$10^{\circ}$&$38^{\prime}$&südl.&$180^{\circ}$&$6^{\circ}$&$59^{\prime}$&nördl.&$3^{\circ}$&$9^{\prime}$&südl.\\
$5$&$5$&$13$&&$10$&$8$&&$185$&$6$&$5$&&$3$&$47$&\\
$10$&$6$&$3$&&$9$&$36$&&$190$&$5$&$11$&&$4$&$27$&\\
$15$&$6$&$51$&&$9$&$3$&&$195$&$4$&$17$&&$5$&$8$&\\
$20$&$7$&$39$&&$8$&$29$&&$200$&$3$&$23$&&$5$&$50$&\\
\end{tabular}
\endgroup
\end{center}
\par\bigskip\bigskip
\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{127}\null\par

\clearpage
\thispagestyle{empty}
\SourceLeaf{128}%
\pdfbookmark[0]{Allgemeine Tafeln für Aberration und Nutation}{orig-aberration1808}\hypertarget{orig-aberration1808}{}\zlabel{orig-aberration1808}
\vspace*{1.4in}
{\centering
{\Large ALLGEMEINE TAFELN\par}
\vspace{.6in}
{\large FÜR\par}
\vspace{.6in}
{\LARGE ABERRATION UND NUTATION.\par}
}
\vfill
\noindent\makebox[\linewidth][c]{%
  \parbox{.82\linewidth}{%
    \centering\fontsize{8.7}{11}\selectfont
    \hrule height .3pt\smallskip
    Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
    herausgegeben vom Freiherrn \textsc{von Zach}. April 1808.\par
    \smallskip\hrule height .3pt
  }%
}\par
\vspace*{.12\textheight}
\clearpage
\fancyhead[L]{\small ALLGEMEINE TAFELN FÜR ABERRATION UND NUTATION}
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{129}%
\makebox[12mm][l]{{\large\bfseries 124}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.25}{10}\selectfont\bfseries ALLGEMEINE TAFELN FÜR ABERRATION UND NUTATION.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\textit{Erste Tafel für die Aberration.}\par\medskip
Argument, Länge der Sonne $=\odot$\par\medskip
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r||r|rr||r|rr||r|rr||r}
&$0^{\mathrm z}$&\multicolumn{2}{c||}{$\mathrm{VI}^{\mathrm z}$}&$\mathrm I^{\mathrm z}$&\multicolumn{2}{c||}{$\mathrm{VII}^{\mathrm z}$}&$\mathrm{II}^{\mathrm z}$&\multicolumn{2}{c||}{$\mathrm{VIII}^{\mathrm z}$}&\\\cline{2-10}
Gr.&$\log a$&\multicolumn{2}{c||}{$A+$}&$\log a$&\multicolumn{2}{c||}{$A+$}&$\log a$&\multicolumn{2}{c||}{$A+$}&\\\hline
$0$&$1.2690$&$0^{\circ}$&$0^{\prime}$&$1.2790$&$2^{\circ}$&$11^{\prime}$&$1.2977$&$2^{\circ}$&$6^{\prime}$&$30$\\
$1$&$1.2690$&$0$&$5$&$1.2796$&$2$&$14$&$1.2983$&$2$&$3$&$29$\\
$2$&$1.2691$&$0$&$11$&$1.2802$&$2$&$16$&$1.2988$&$2$&$0$&$28$\\
$3$&$1.2692$&$0$&$16$&$1.2808$&$2$&$18$&$1.2993$&$1$&$57$&$27$\\
$4$&$1.2692$&$0$&$22$&$1.2815$&$2$&$20$&$1.2998$&$1$&$54$&$26$\\
$5$&$1.2693$&$0$&$27$&$1.2821$&$2$&$21$&$1.3003$&$1$&$51$&$25$\\
\end{tabular}
\endgroup
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{130}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.25}{10}\selectfont\bfseries ALLGEMEINE TAFELN FÜR ABERRATION UND NUTATION.\par}%
\makebox[12mm][r]{{\large\bfseries 125}}\par\nobreak\medskip
\begin{center}
\textit{Zweite Tafel für die Aberration.}\par\medskip
Argumente, Summe und Unterschied der Sonnenlänge\par
und der Declination des Sterns.\par\medskip
\begingroup\small\setlength{\tabcolsep}{8pt}
\begin{tabular}{r||cc|cc|cc||r}
&$0^{\mathrm z}$&$\mathrm{VI}^{\mathrm z}$&$\mathrm I^{\mathrm z}$&$\mathrm{VII}^{\mathrm z}$&$\mathrm{II}^{\mathrm z}$&$\mathrm{VIII}^{\mathrm z}$&\\
Gr.&$-$&$+$&$-$&$+$&$-$&$+$&\\\hline
$0$&\multicolumn{2}{c|}{$4^{\prime\prime}03$}&\multicolumn{2}{c|}{$3^{\prime\prime}49$}&\multicolumn{2}{c||}{$2^{\prime\prime}02$}&$30$\\
$1$&\multicolumn{2}{c|}{$4.03$}&\multicolumn{2}{c|}{$3.46$}&\multicolumn{2}{c||}{$1.96$}&$29$\\
$2$&\multicolumn{2}{c|}{$4.03$}&\multicolumn{2}{c|}{$3.42$}&\multicolumn{2}{c||}{$1.89$}&$28$\\
$3$&\multicolumn{2}{c|}{$4.03$}&\multicolumn{2}{c|}{$3.38$}&\multicolumn{2}{c||}{$1.83$}&$27$\\
$4$&\multicolumn{2}{c|}{$4.02$}&\multicolumn{2}{c|}{$3.34$}&\multicolumn{2}{c||}{$1.77$}&$26$\\
$5$&\multicolumn{2}{c|}{$4.02$}&\multicolumn{2}{c|}{$3.30$}&\multicolumn{2}{c||}{$1.70$}&$25$\\
\end{tabular}
\endgroup
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{131}%
\makebox[12mm][l]{{\large\bfseries 126}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.25}{10}\selectfont\bfseries ALLGEMEINE TAFELN FÜR ABERRATION UND NUTATION.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\textit{Allgemeine Tafel für die Nutation.}\par\medskip
Argument, Länge des aufsteigenden Knotens der Mondsbahn $=\AscendingNode$.\par\medskip
\begingroup\small\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{r||r|rr|r||r|rr|r||r|rr|r||r}
&\multicolumn{2}{c}{$0^{\mathrm z}$}&\multicolumn{2}{c||}{$\mathrm{VI}^{\mathrm z}$}&\multicolumn{2}{c}{$\mathrm I^{\mathrm z}$}&\multicolumn{2}{c||}{$\mathrm{VII}^{\mathrm z}$}&\multicolumn{2}{c}{$\mathrm{II}^{\mathrm z}$}&\multicolumn{2}{c||}{$\mathrm{VIII}^{\mathrm z}$}&\\\cline{2-13}
Gr.&$\log b$&\multicolumn{2}{c|}{\shortstack{$B$\\$-$}}&\shortstack{$c$\\$-\quad+$}&$\log b$&\multicolumn{2}{c|}{\shortstack{$B$\\$-$}}&\shortstack{$c$\\$-\quad+$}&$\log b$&\multicolumn{2}{c|}{\shortstack{$B$\\$-$}}&\shortstack{$c$\\$-\quad+$}&\\\hline
$0$&$0.9844$&$0^{\circ}$&$0^{\prime}$&$0^{\prime\prime}00$&$0.9588$&$6^{\circ}$&$45^{\prime}$&$8^{\prime\prime}27$&$0.8960$&$7^{\circ}$&$48^{\prime}$&$14^{\prime\prime}33$&$30$\\
$1$&$0.9844$&$0$&$15$&$0.29$&$0.9571$&$6$&$54$&$8.52$&$0.8939$&$7$&$40$&$14.47$&$29$\\
$2$&$0.9843$&$0$&$31$&$0.58$&$0.9554$&$7$&$3$&$8.77$&$0.8917$&$7$&$32$&$14.61$&$28$\\
$3$&$0.9842$&$0$&$46$&$0.87$&$0.9536$&$7$&$12$&$9.01$&$0.8896$&$7$&$23$&$14.74$&$27$\\
$4$&$0.9840$&$1$&$1$&$1.15$&$0.9518$&$7$&$20$&$9.25$&$0.8875$&$7$&$14$&$14.87$&$26$\\
$5$&$0.9837$&$1$&$16$&$1.44$&$0.9500$&$7$&$28$&$9.49$&$0.8854$&$7$&$4$&$14.99$&$25$\\
\end{tabular}
\endgroup
\end{center}
\par\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{132}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.25}{10}\selectfont\bfseries ALLGEMEINE TAFELN FÜR ABERRATION UND NUTATION.\par}%
\makebox[12mm][r]{{\large\bfseries 127}}\par\nobreak\medskip
\begin{center}\textit{Gebrauch der Tafeln.}\end{center}
\par\indent Die \textit{Aberration in gerader Aufsteigung} findet sich durch die Formel
\[
-a\sec\delta\cos(\odot+A-\alpha)
\]
wo $\alpha$ die Rectascension des Sterns, $\delta$ dessen Declination bedeutet, und $a$ und
$A$ mit dem Argument $\odot$ aus der ersten Tafel genommen werden.

Die \textit{Aberration in der Declination} besteht aus drei Theilen; den ersten gibt
die Formel
\[
-a\sin\delta\sin(\odot+A-\alpha)
\]
der zweite und dritte werden mit den Argumenten $\odot+\delta$ und $\odot-\delta$ aus der
zweiten Tafel genommen. Südliche Declination wird als negativ angesehen. folglich
ihre absolute Grösse durch positive Aberration vermindert.

Die \textit{Nutation in gerader Aufsteigung} wird bestimmt durch die Formel
\[
-b\operatorname{tang}\delta\cos(\AscendingNode+B-\alpha)+c
\]
wo $b$, $B$, $c$ mit dem Argument $\AscendingNode$ aus der Tafel genommen werden.

Die \textit{Nutation in Declination ist} $=-b\sin(\AscendingNode+B-\alpha)$

\textit{Beispiel.} Berechnung des scheinbaren Orts von $\alpha$ Cygni für den 17.\,De\-cember
1807. Mittlerer Ort $\alpha=308^{0}\;43^{\prime}\;15^{\prime\prime}75$, $\delta=+44^{0}\;35^{\prime}\;58^{\prime\prime}5$

\begin{center}
\textit{Aberration.}\par\medskip
$\odot=8^{\mathrm z}\;25^{0}\;9^{\prime},\qquad A=+24^{\prime},\qquad \odot+A-\alpha=316^{0}\;50^{\prime}$
\par\medskip
\begin{minipage}[t]{.48\textwidth}\centering\footnotesize
\begin{tabular}[t]{@{}lr@{}}
$\log(-a)\;.\;.\;.\;.\;.$&$1.3063\,\mathrm n$\\
$\log\cos(\odot+A-\alpha)\;.\;.$&$9.8629$\\
$\text{Compl.}\;\log\cos\delta\;.\;.\;.$&$0.1475$\\\hline
&$1.3167\,\mathrm n$\\
Aberr. in AR.\;.&$=-20^{\prime\prime}74$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering\footnotesize
\begin{tabular}[t]{@{}lr@{}}
$\log(-a)\;.\;.\;.\;.\;.$&$1.3063\,\mathrm n$\\
$\log\sin(\odot+A-\alpha)\;.\;.$&$9.8353\,\mathrm n$\\
$\log\sin\delta\;.\;.\;.\;.\;.\;.$&$9.8464$\\\hline
&$0.9880$\\
Zahl\;.\;.\;.\;.\;.\;.\;.&$+9^{\prime\prime}73$\\
$\odot+\delta=10^{\mathrm z}\;9^{0}\;45^{\prime}\;.\;.$&$-2.58$\\
$\odot-\delta=7\;10\;33\;.\;.$&$+3.06$\\\hline
Aberr. in Decl.\;.\;.&$=+10^{\prime\prime}21$
\end{tabular}
\end{minipage}
\end{center}
\par\clearpage
\vspace*{.18\textheight}
\thispagestyle{empty}
\noindent\SourceLeaf{133}%
\makebox[12mm][l]{{\large\bfseries 128}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.25}{10}\selectfont\bfseries ALLGEMEINE TAFELN FÜR ABERRATION UND NUTATION.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\textit{Nutation.}\par\medskip
$\AscendingNode=7^{\mathrm z}\;29^{0}\;18^{\prime},\qquad B=-7^{0}\;55^{\prime},\qquad \AscendingNode+B-\alpha=282^{0}\;42^{\prime}$
\par\medskip
\begin{minipage}[t]{.48\textwidth}\centering\footnotesize
\begin{tabular}[t]{@{}lr@{}}
$\log(-b)\;.\;.\;.\;.\;.$&$0.8976\,\mathrm n$\\
$\log\cos(\AscendingNode+B-\alpha)\;.\;.$&$9.3421$\\
$\log\operatorname{tang}\delta\;.\;.\;.\;.\;.$&$9.9939$\\\hline
&$0.2336\,\mathrm n$\\
Zahl\ .\ .\ .\ .\ .\ .&$-1^{\prime\prime}71$\\
$c\;.\;.\;.\;.\;.\;.\;.$&$+14.23$\\\hline
Nutation in AR.\ .&$=+12^{\prime\prime}52$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering\footnotesize
\begin{tabular}[t]{@{}lr@{}}
$\log(-b)\;.\;.\;.\;.\;.$&$0.8976\,\mathrm n$\\
$\log\sin(\AscendingNode+B-\alpha)\;.\;.$&$9.9892\,\mathrm n$\\\hline
&$0.8868$\\
Nutation in Decl.\ .&$=+7^{\prime\prime}71$
\end{tabular}
\end{minipage}
\par\nobreak\vspace{12pt}
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.3pt}}\par
\nobreak\vspace{16pt}
\begin{minipage}[t]{.48\textwidth}\centering\footnotesize
\begin{tabular}[t]{@{}lr@{}}
Mittl. AR.\ .\ .&$=308^{0}\;43^{\prime}\;15^{\prime\prime}75$\\
Aberration\ .\ .\ .\ .\ .&$-20.74$\\
Nutation\ .\ .\ .\ .\ .&$+12.52$\\\hline
Sch. AR.\ .\ .\ .&$=308^{0}\;43^{\prime}\;7^{\prime\prime}53$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering\footnotesize
\begin{tabular}[t]{@{}lr@{}}
Mittl. Decl.\ .&$=+44^{0}\;35^{\prime}\;58^{\prime\prime}50$\\
Aberration\ .\ .\ .\ .\ .&$+10.21$\\
Nutation\ .\ .\ .\ .\ .\ .&$+7.71$\\\hline
Sch. Declin.\ .&$=+44^{0}\;36^{\prime}\;16^{\prime\prime}42$
\end{tabular}
\end{minipage}
\end{center}
\par\nobreak\vspace{2.8\baselineskip}
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.3pt}}\par
\par\clearpage
\endgroup

\par\clearpage
\fancyhead[L]{\small ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE}
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\SourceLeaf{134}%
\vspace*{.24\textheight}
\Needspace{8\baselineskip}
\pdfbookmark[1]{Über eine Aufgabe der sphärischen Astronomie}{orig-sphaerisch1808}
\begin{center}
ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.
\end{center}
\begin{center}
\parbox{.78\linewidth}{%
  \centering\fontsize{8}{10}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{3pt}
  Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\\
  herausgegeben vom Freiherrn \textsc{von Zach}. October 1808.\par
  \vspace{3pt}\hrule height .3pt\relax
}
\end{center}
\par\indent Die tägliche Bewegung der Himmelskörper bietet eine grosse Mannigfaltigkeit
von Problemen dar, welche die Relationen zwischen Stundenwinkeln,
Höhen, Azimuthen, den Örtern der Himmelskörper und der Polhöhe zum Gegenstande
haben. \textsc{Maupertuis} und andere Astronomen haben sich mit verschiedenen
derselben beschäftigt, die indess von sehr ungleicher und zum Theil von
sehr geringer practischer Brauchbarkeit sind. Man hat dergleichen Aufgaben
besonders Seefahrern und Reisenden oder auch solchen Beobachtern empfohlen,
die nur mit wenigen und minder vollkommnen Werkzeugen versehen sind, um
zu den beiden nothwendigsten Beobachtungen, zur Zeit- und Ortsbestimmung,
zu dienen. Denn für die Astronomen, denen die vortrefflichsten Uhren, Mittags-Fernröhre,
Mauer-Quadranten, Vollkreise und Zenith-Sectoren zu Gebote stehen,
braucht nicht gesorgt zu werden: diese können ihre Zeit zu jeder Stunde
aufs schärfste und bequemste bestimmen; und über die zweckmässigsten Methoden
zur Festsetzung der geographischen Lage ihres Beobachtungsorts ist bei ihnen
keine Frage mehr. Diesen Astronomen bleibt natürlich auch die Bestimmung
der Sternpositionen und Sonnen-Örter allein vorbehalten, und der Beobachter
mit schlechtern Instrumenten wird diese immer von jenen entlehnen, wo
er sie braucht, und nicht aus seinen eignen unvollkommnern Beobachtungen ableiten
wollen. Daher ist also z.\,B. die Aufgabe, aus drei beobachteten Sternhö-\par
\GaussVIGathering{VI.}{17}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{135}%
\makebox[12mm][l]{{\large\bfseries 130}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent hen zugleich Polhöhe, Declination und Culminationszeit des Sterns zu bestimmen,
von gar keinem practischen Werthe, den einzigen nicht wohl gedenkbaren
Fall ausgenommen, wo man nur einen noch nicht gut bestimmten Stern zu beobachten
Gelegenheit hätte; jenes Verfahren könnte nur dann erträgliche Resultate
geben, wenn die Beobachtungen sehr weit von einander abständen, und zugleich
sowohl der Gang der Uhr während derselben. als die gemessenen Höhen selbst
sehr genau wären, und selbst dann wird man Polhöhe und Zeit immer \textit{viel} schärfer
aus zweien dieser Beobachtungen ableiten können, wenn man die Declination
des Sterns als gegeben ansieht.

Eine der allernützlichsten Aufgaben für Seefahrer und reisende Beobachter
ist die, aus zwei beobachteten Höhen zweier Sterne, deren Rectascensionen und
Declinationen als gegeben angesehen werden, und den entsprechenden Zeiten der
Uhr, die entweder nach Sternzeit geht oder deren Gang während der Beobachtungen
als bekannt angenommen wird, den Stand der Uhr und die Polhöhe zu
bestimmen. Hier sind die Sterne und die Höhen ganz willkürlich, und man
hat blos die einzige Bedingung zu beobachten, dass die Verticalkreise, in welchen
die Höhen gemessen sind, im Zenith weder einen zu spitzen, noch zu nahe
an $180^{0}$ fallenden Winkel machen. Auf diese Weise kann man die beiden Höhen
leicht innerhalb des Zeitraums von einigen Minuten messen, unstreitig ein
höchst wichtiger Umstand sowohl für den Seefahrer, der seinen Platz auf dem
Meere stets schnell verändert, als auch für den reisenden Beobachter zu Lande,
dessen Zeit beschränkt ist, oder der vom Wetter nur auf wenige Minuten begünstigt
wird, oder der sich auf den Gang seiner Uhr nicht lange verlassen kann.
Die sich leicht darbietende directe Auflösung dieser Aufgabe beruht auf der Berechnung
von drei sphärischen Dreiecken und ist freilich etwas weitläufig; man
kann aber die indirecte Methode sehr bequem und geschmeidig machen. Ich behalte
mir vor, auf diesen Gegenstand ein andermal zurückzukommen.

Wenn man sich bei Beobachtung von Sternhöhen eines Reflexions\-werkzeuges
und des künstlichen Horizonts bedient, so findet man es anfangs etwas schwierig,
die beiden Bilder ins Feld zu bringen; man erwirbt sich aber hierin bald
eine Fertigkeit, zumal wenn man sich auf die hellern Sterne einschränkt. Eine
vorläufige nur ganz rohe Berechnung der Höhe (falls man Polhöhe und Stand der
Uhr schon beiläufig kennt) erleichtert die Mühe, und wenn man Gelegenheit hat
von einem Stativ zu beobachten, so wird man nicht nur an Bequemlichkeit sehr
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{136}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{{\large\bfseries 131}}\par\nobreak\medskip
\noindent gewinnen, sondern auch die Berührungen weit schärfer und besser in der Mitte
des Gesichtsfeldes bemerken können, als wenn man aus freier Hand beobachten
muss. Inzwischen durch fleissige Übung wird man es auch hierin weit bringen
können.

Eine Unbequemlichkeit bei der vorhin beschriebenen Methode besteht darin,
dass man des Nachts bei Licht die feinen Abtheilungen des Sextanten nicht so
gut ablesen kann, als bei Tage. Wichtiger ist indessen der erst seit einiger Zeit
zur Sprache gekommene Umstand, dass wenigstens viele auch von den ersten
Meistern verfertigte Spiegel-Sextanten in Ansehung der Theilung nicht ganz den
Grad von Vollkommenheit haben, den man ohne weiteres ihnen zuzutrauen bisher
bei uns gewohnt war. Ich selbst besitze einen 10zolligen von \textsc{Troughton}
Nro.\,420, der zwar übrigens vortrefflich ist, aber ganz entschieden die Winkel
von $100$ bis $120^{0}$ um $50$ bis $60$ oder $70^{\prime\prime}$ zu klein gibt. Da übrigens alle Prüfungen
und Berichtigungen auf das sorgfältigste damit vorgenommen sind, so
kann ich dies blos einem Theilungsfehler zuschreiben. Auf dem Meere sind
zwar bei Breiten- und Zeitbestimmungen solche Fehler von gar keiner, und auf
dem festen Lande bei Örtern, deren Lage bis dahin noch ganz unbekannt war,
von geringer Bedeutung; allein in solchen Fällen, wo man grössere Schärfe zu
erreichen wünscht, darf man die Vollkommenheit der Theilung nicht auf Treue
und Glauben annehmen, man muss entweder erst die Theilungsfehler mit möglichster
Genauigkeit auszumitteln suchen, oder darauf Verzicht thun, durch Methoden,
die scharf gemessene Höhen voraussetzen, ganz zuverlässige Bestimmungen
zu machen.

Aus diesen Gründen wird vielen Beobachtern eine Methode nicht unwillkommen
sein, nach der man auch mit einem noch so schlecht oder allenfalls gar
nicht getheilten Instrumente in kurzer Zeit Polhöhe und Stand der Uhr mit
grosser Schärfe bestimmen und so auch die etwaigen Theilungsfehler des Instruments
selbst bestimmen kann. Die Genauigkeit der Resultate hängt hier also
lediglich von der Sorgfalt ab, womit man die Berührung der Bilder beobachtet
hat, indem bei dem heutigen Zustande unserer Sternverzeichnisse die anzuwendenden
Positionen der Sterne als vollkommen fehlerfrei betrachtet werden dürfen.
Diese Methode besteht darin, dass man die Zeiten abwartet, wo drei beliebige
Sterne in Verticalkreisen, die am Zenith nicht zu spitze Winkel machen, einerlei,
übrigens willkürliche, Höhe erreichen, welche selbst nicht bekannt zu sein\par
\GaussVIGathering{}{17\textsuperscript{*}}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{137}%
\makebox[12mm][l]{{\large\bfseries 132}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\noindent braucht. Die bequemste Art hieraus Polhöhe und Stand der Uhr abzuleiten,
wird folgende sein. Ich bezeichne mit
\begin{description}
\item[$\alpha,\alpha^{\prime},\alpha^{\prime\prime}$] die geraden Aufsteigungen der drei Sterne,
\item[$\delta,\delta^{\prime},\delta^{\prime\prime}$] die Abweichungen derselben, südlich als negativ betrachtet,
\item[$\theta,\theta^{\prime},\theta^{\prime\prime}$] die drei Zeiten an der Uhr, wo diese Sterne die Höhe $h$ erreichen,
\item[$k$] Voreilung der Uhr vor Sternzeit, welche ich für alle drei Beobachtungen
als gleich annehme; liefe die Uhr nicht nach Sternzeit, so könnte
man unter $k$ ihre Voreilung für irgend ein willkürliches Zeitmoment annehmen,
dann würden aber unter $\theta,\theta^{\prime},\theta^{\prime\prime}$ die Zeiten zu verstehen sein,
die die Uhr gezeigt haben würde, wenn sie zwischen den Beobachtungen
und jenem Zeitmoment genau Sternzeit gehalten hätte. Man könnte
also etwa unter $k$ die Voreilung bei der ersten Beobachtung verstehen,
und die andern beiden Zeitmomente gehörig vermehren oder vermindern,
wenn die Uhr langsamer oder schneller als Sternzeit liefe.
\item[$\varphi$] die Polhöhe des Ortes.
\end{description}
Offenbar werden also $\theta-k-\alpha$, $\theta^{\prime}-k-\alpha^{\prime}$, $\theta^{\prime\prime}-k-\alpha^{\prime\prime}$, in Bogen verwandelt,
die drei Stundenwinkel sein, und folglich wird man, wenn man
\[
\begin{aligned}
\theta-\alpha&=t\\
\theta^{\prime}-\alpha^{\prime}&=t^{\prime}\\
\theta^{\prime\prime}-\alpha^{\prime\prime}&=t^{\prime\prime}
\end{aligned}
\]
setzt, folgende drei Gleichungen haben:
\begin{flalign*}
&\mathrm{I.} & \sin h&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos(t-k) &&\phantom{\mathrm{III.}}\\
&\mathrm{II.} & \sin h&=\sin\varphi\sin\delta^{\prime}+\cos\varphi\cos\delta^{\prime}\cos(t^{\prime}-k) &&\\
&\mathrm{III.} & \sin h&=\sin\varphi\sin\delta^{\prime\prime}+\cos\varphi\cos\delta^{\prime\prime}\cos(t^{\prime\prime}-k) &&
\end{flalign*}

Zieht man I von II ab, so wird nach einer leichten Verwandlung
\[
\begin{aligned}
&2\sin\varphi\sin\tfrac12(\delta^{\prime}-\delta)\cos\tfrac12(\delta^{\prime}+\delta)\\
&\quad=2\cos\varphi\cos[\tfrac12(t+t^{\prime})-k]\cos\tfrac12(t^{\prime}-t)\sin\tfrac12(\delta^{\prime}-\delta)\sin\tfrac12(\delta^{\prime}+\delta)\\
&\qquad+2\cos\varphi\sin[\tfrac12(t+t^{\prime})-k]\sin\tfrac12(t^{\prime}-t)\cos\tfrac12(\delta^{\prime}-\delta)\cos\tfrac12(\delta^{\prime}+\delta)
\end{aligned}
\]
oder
\[
\begin{aligned}
\operatorname{tang}\varphi&=\cos[\tfrac12(t+t^{\prime})-k]\cos\tfrac12(t^{\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime}+\delta)\\
&\quad+\sin[\tfrac12(t+t^{\prime})-k]\sin\tfrac12(t^{\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime}-\delta)
\end{aligned}
\]
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{138}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{{\large\bfseries 133}}\par\nobreak\medskip
\noindent Man bestimme $A^{\prime}$ und $B^{\prime}$ so, dass
\[
\begin{aligned}
A^{\prime}\sin B^{\prime}&=\sin\tfrac12(t^{\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime}-\delta)\\
A^{\prime}\cos B^{\prime}&=\cos\tfrac12(t^{\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime}+\delta)
\end{aligned}
\]
wird, so verwandelt sich die vorige Gleichung, wenn man zugleich
\[
\tfrac12(t+t^{\prime})-B^{\prime}=C^{\prime}
\]
setzt, in folgende
\begin{flalign*}
&\mathrm{IV.} & \operatorname{tang}\varphi&=A^{\prime}\cos(C^{\prime}-k) &&\phantom{\mathrm{IV.}}
\end{flalign*}

Völlig auf gleiche Weise, oder bloss durch Vertauschung der Grössen, die
sich auf die zweite Beobachtung beziehen, mit denen, die sich auf die dritte beziehen,
übersieht man, dass, wenn $A^{\prime\prime}$ und $B^{\prime\prime}$ so bestimmt werden, dass
\[
\begin{aligned}
A^{\prime\prime}\sin B^{\prime\prime}&=\sin\tfrac12(t^{\prime\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime\prime}-\delta)\\
A^{\prime\prime}\cos B^{\prime\prime}&=\cos\tfrac12(t^{\prime\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime\prime}+\delta)
\end{aligned}
\]
wird, und man zugleich
\[
\tfrac12(t+t^{\prime\prime})-B^{\prime\prime}=C^{\prime\prime}
\]
setzt, folgende Gleichung sich ergeben wird
\begin{flalign*}
&\mathrm{V.} & \operatorname{tang}\varphi&=A^{\prime\prime}\cos(C^{\prime\prime}-k) &&\phantom{\mathrm{V.}}
\end{flalign*}

Aus der Verbindung von IV und V lässt sich nun leicht $k$ und $\varphi$ ableiten.
Man hat nemlich
\[
A^{\prime}\cos(C^{\prime}-k)=A^{\prime\prime}\cos(C^{\prime\prime}-k)
\]
folglich
\[
\begin{aligned}
&(A^{\prime\prime}-A^{\prime})\cos[\tfrac12(C^{\prime}+C^{\prime\prime})-k]\cos\tfrac12(C^{\prime\prime}-C^{\prime})\\
&=(A^{\prime}+A^{\prime\prime})\sin[\tfrac12(C^{\prime}+C^{\prime\prime})-k]\sin\tfrac12(C^{\prime\prime}-C^{\prime})
\end{aligned}
\]
Setzt man also
\[
\frac{A^{\prime}}{A^{\prime\prime}}=\operatorname{tang}\zeta
\]
wodurch
\[
\frac{A^{\prime\prime}-A^{\prime}}{A^{\prime\prime}+A^{\prime}}=\operatorname{tang}(45^{0}-\zeta)
\]
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{139}%
\makebox[12mm][l]{{\large\bfseries 134}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent wird, und bestimmt $\psi$ durch die Gleichung
\[
\operatorname{tang}(45^{0}-\zeta)\operatorname{cotang}\tfrac12(C^{\prime\prime}-C^{\prime})=\operatorname{tang}\psi
\]
so hat man
\[
k=\tfrac12(C^{\prime}+C^{\prime\prime})-\psi
\]
und nachher $\varphi$ durch eine der beiden Gleichungen IV oder V. Aus der gefundenen
Polhöhe und den Stundenwinkeln $t-k$, $t^{\prime}-k$, $t^{\prime\prime}-k$ kann man nachher,
wenn man will, durch die Formeln I, II, III oder durch andre bekannte
Methoden die Höhe $h$ ableiten, die aus allen drei Beobachtungen denselben
Werth erhalten muss.

Dieser Auflösung sind noch folgende Bemerkungen beizufügen:

1) Um aus zwei Gleichungen $A\sin B=M$, $A\cos B=N$, die Grössen
$A$ und $B$ zu bestimmen, bedient man sich der Formeln
\[
\begin{gathered}
\operatorname{tang}B=\frac{M}{N}\\
A=\frac{M}{\sin B}\quad\text{oder}\quad A=\frac{N}{\cos B}
\end{gathered}
\]
Den erstern Ausdruck für $A$ zieht man vor, wenn $M$ grösser ist als $N$, im entgegengesetzten
Falle den andern. Bei der Bestimmung des Winkels $B$ durch
seine Tangente bleibt die Wahl zwischen dem ersten und dritten Quadranten, wenn
die Tangente positiv, oder zwischen dem zweiten und vierten, wenn sie negativ
ist, willkürlich; man wählt denjenigen, wo der Sinus das Zeichen von $M$ und
der Cosinus das Zeichen von $N$ hat, wodurch $A$ positiv wird.

2) Die ähnliche Zweideutigkeit bei der Bestimmung von $\psi$ durch die Tangente
muss so entschieden werden, dass $\operatorname{tang}\varphi$ positiv wird; man nimmt also
$\psi$ zwischen $-90^{0}$ und $+90^{0}$, vorausgesetzt nemlich, dass die Beobachtungen
in der nördlichen Hemisphäre gemacht sind. In der südlichen wäre es umgekehrt.

Bei allen Methoden, die man dem practischen Astronomen zu seinem Gebrauche
vorschlägt, ist es eine unerlässliche Pflicht, dass man den Einfluss der
unvermeidlichen Beobachtungsfehler auf die Resultate würdige, damit man sich
überzeugen kann, ob sie überhaupt und unter welchen Umständen sie mit Sicherheit
anwendbar sind. Der Vernachlässigung dieser Pflicht hat man die vielen
unreifen Einfälle zuzuschreiben, über deren Unwerth die practischen Astronomen
klagen. Eine leichte, hier aber der Kürze wegen zu unterdrückende Un-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{140}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{{\large\bfseries 135}}\par\nobreak\medskip
\noindent tersuchung zeigt, dass, wenn $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ die den drei Beobachtungen entsprechenden
Azimuthe sind (vom Südpunkte an nach der Richtung der täglichen Bewegung
gezählt), ein Fehler von $\Delta$ Zeit-Secunden bei der ersten Berührung einen
Fehler von
\[
\frac{\Delta\sin\lambda\sin\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}\quad\text{Zeit-Secunden}
\]
bei der Zeitbestimmung, und von
\[
\frac{15\Delta\sin\lambda\cos\varphi\cos\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}\quad\text{Bogen-Secunden}
\]
bei der Polhöhe nach sich zieht; um diese Grössen müssen nemlich $k$ vermindert
und $\varphi$ vermehrt werden, wenn man die Berührung zu früh beobachtet hat.
Die Ausdrücke für den Einfluss der Fehler bei der zweiten und dritten Beobachtung
sind diesen ganz ähnlich und entstehen blos durch Vertauschung von $\lambda$ mit
$\lambda^{\prime}$ oder $\lambda^{\prime\prime}$. Da übrigens die Höhe des ersten Sterns in $\Delta$ Zeit-Secunden um
$15\Delta\sin\lambda\cos\varphi$ Raum-Secunden abnimmt, so lässt sich der Einfluss der Beobachtungsfehler
noch einfacher so ausdrücken: Wenn der erste Stern in dem Moment,
wo man seine Höhe mit der, auf welche das Instrument gestellt war, übereinstimmend
fand, wirklich noch oder schon um $D$ Raumsecunden höher war, so
erhält man $k$ in Raum-Secunden zu gross um
\[
\frac{D\sin\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\cos\varphi\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}
\]
und $\varphi$ zu klein um
\[
\frac{D\cos\tfrac12(\lambda^{\prime\prime}+\lambda)}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}
\]

Hieraus folgt nun, dass man blos dahin zu sehen hat, dass von den Sinussen
von $\tfrac12(\lambda^{\prime}-\lambda)$, $\tfrac12(\lambda^{\prime\prime}-\lambda)$, $\tfrac12(\lambda^{\prime\prime}-\lambda^{\prime})$ keiner zu klein wird, welches man
dadurch bewirkt, dass man nur Sterne auswählt, die die Höhe $h$ in ziemlich
ungleichen Azimuthen erreichen. Zweitens aber ist klar, dass Sterne, deren
Höhe sich langsam ändert, eben so brauchbar sind, als solche, die schnell steigen
oder fallen; es kommt bei jenen durchaus nicht darauf an, dass man den
Augenblick, wo sie die verlangte Höhe haben, haarscharf trifft, sondern nur,
dass sie in dem Augenblick, den man dafür annimmt, wirklich nicht merklich
davon abstehen. Man kann demnach auch ohne Bedenken Sterne nahe bei der
Culmination oder den Polarstern wählen, und gerade solche sind sehr zweck-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{141}%
\makebox[12mm][l]{{\large\bfseries 136}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent mässig, weil man da dem eben erwähnten Erforderniss mit Ruhe Genüge thun
kann. Einer von den drei Sternen wenigstens wird übrigens immer seine Höhe
schneller ändern, wenn die Bedingung der ungleichen Azimuthe erfüllt ist.

Ehe man diese Beobachtung vornimmt, ist es gut sich darauf vorzubereiten.
Man wird leicht in jeder Stunde einige kenntliche Sterne auffinden, die
bald nach einander gleiche Höhe erreichen. Blos mit einem Globus oder einer
stereographischen Projection der Himmelskugel wird man dies leicht bewerkstelligen
können. Weiss man die Zeitintervalle, wie die drei Beobachtungen auf
einander folgen, auf ein Paar Minuten voraus, so wird die Beobachtung desto
besser gelingen. Man müsste schlecht beobachtet haben, wenn man so nicht wenigstens
auf ein Paar Secunden den Stand der Uhr erhielte; durch Combination
mehrerer Sterne und durch Wiederholung an mehrern Abenden, wo man auch
dieselben Höhen von neuem messen kann, wird man es in seiner Gewalt haben
vermittelst dieser Methode einen sehr hohen Grad von Genauigkeit zu erreichen.
Übrigens lassen sich besonders für den Fall, wo man dieselben Sterne in derselben
oder fast derselben Höhe öfters beobachtet hat, mehrere Abkürzungen der
Rechnung geben, bei welchen ich mich aber hier nicht aufhalte.

Um diese Methode noch mehr zu erläutern, füge ich die Berechnung für
eine wirkliche Anwendung hier in extenso bei. Den 27. August d. J. beobachtete
ich auf dem Quecksilber-Horizont mit meinem auf die doppelte Höhe
$105^{0}\ 18^{\prime}\ 55^{\prime\prime}$ gestellten Sextanten aus freier Hand die Sterne $\alpha$ Andromeda,
$\alpha$ kleiner Bär, $\alpha$ Leyer an der genau nach Sternzeit gehenden \textsc{Shelton}schen
Pendel-Uhr, wie folgt:
\begin{center}
\begin{tabular}{lrrr}
$\alpha$ Andromeda $\ .\ .\ .\ .$&$21^{\mathrm u}$&$33^{\mathrm m}$&$26^{\mathrm s}$\\
$\alpha$ kleiner Bär $\ .\ .\ .\ .$&$21$&$47$&$30$\\
$\alpha$ Leyer $\ .\ .\ .\ .\ .\ .$&$22$&$5$&$21$
\end{tabular}
\end{center}
Die scheinbaren Stellungen der Sterne an diesen Tagen sind folgende:
\begin{center}
\small
\begin{tabular}{lcc}
&Gerade Aufsteigung&Nördl. Abweichung\\
$\alpha$ Andromeda&$23^{\mathrm u}\ 58^{\mathrm m}\ 33^{\mathrm s}33$&$28^{0}\ 2^{\prime}\ 14^{\prime\prime}8$\\
$\alpha$ kleiner Bär&$0\quad55\quad4.7$&$88\quad17\quad5.7$\\
$\alpha$ Leyer $\ .\ .$&$18\quad30\quad28.96$&$38\quad37\quad6.6$
\end{tabular}
\end{center}
Hieraus wird
\par\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{142}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{{\large\bfseries 137}}\par\nobreak\medskip
\begin{center}\small
\begin{tabular}{rcrcl}
&in Zeit&&&\multicolumn{1}{c}{in Bogen}\\
$t=$&$21^{\mathrm u}\ 34^{\mathrm m}\ 52^{\mathrm s}67$&$\ .\ .\ .$&&$323^{0}\ 43^{\prime}\ 10^{\prime\prime}05$\\
$t^{\prime}=$&$20\quad52\quad25.30$&$\ .\ .\ .$&&$313\quad6\quad19.50$\\
$t^{\prime\prime}=$&$3\quad34\quad52.04$&$\ .\ .\ .$&&$53\quad43\quad0.60$
\end{tabular}
\par\medskip
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$\tfrac12(t^{\prime}-t)=$&$-5^{0}\ 18^{\prime}\ 25^{\prime\prime}27$\\
$\tfrac12(t^{\prime}+t)=$&$318\quad24\quad44.77$\\[6pt]
$\tfrac12(\delta^{\prime}-\delta)=$&$30\quad7\quad25.45$\\
$\tfrac12(\delta^{\prime}+\delta)=$&$58\quad9\quad40.25$\\[6pt]
$\log\sin\tfrac12(t^{\prime}-t)\;.\;.$&$8.9661069\,\mathrm n$\\
$\log\cot\tfrac12(\delta^{\prime}-\delta)\;.\;.$&$0.2363974$\\[6pt]
$\log\cos\tfrac12(t^{\prime}-t)\;.\;.$&$9.9981343$\\
$\log\operatorname{tang}\tfrac12(\delta^{\prime}+\delta)\;.\;.$&$0.2069331$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$\tfrac12(t^{\prime\prime}-t)=$&$-135^{0}\ 0^{\prime}\ 4^{\prime\prime}72$\\
$\tfrac12(t^{\prime\prime}+t)=$&$188\quad43\quad5.32$\\[6pt]
$\tfrac12(\delta^{\prime\prime}-\delta)=$&$5\quad17\quad25.90$\\
$\tfrac12(\delta^{\prime\prime}+\delta)=$&$33\quad19\quad40.70$\\[6pt]
$\log\sin\tfrac12(t^{\prime\prime}-t)\;.\;.$&$9.8494751\,\mathrm n$\\
$\log\cot\tfrac12(\delta^{\prime\prime}-\delta)\;.\;.$&$1.0333869$\\[6pt]
$\log\cos\tfrac12(t^{\prime\prime}-t)\;.\;.$&$9.8494949\,\mathrm n$\\
$\log\operatorname{tang}\tfrac12(\delta^{\prime\prime}+\delta)\;.\;.$&$9.8179461$
\end{tabular}
\end{minipage}
\end{center}
\noindent Wir haben folglich
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$\log A^{\prime}\cos B^{\prime}\;.\;.\;.$&$0.2050674$\\
$\log A^{\prime}\sin B^{\prime}\;.\;.\;.$&$9.2025043\,\mathrm n$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$\log A^{\prime\prime}\cos B^{\prime\prime}\;.\;.\;.$&$9.6674410\,\mathrm n$\\
$\log A^{\prime\prime}\sin B^{\prime}\;.\;.\;.$&$0.8828620\,\mathrm n$
\end{tabular}
\end{minipage}
\end{center}
\noindent Woraus wir erhalten
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$B^{\prime}=$&$354^{0}\ 19^{\prime}\ 22^{\prime\prime}04$\\
$B^{\prime\prime}=$&$266\quad30\quad55.07$\\[6pt]
$C^{\prime}=$&$-35\quad54\quad37.27$\\
$C^{\prime\prime}=$&$-77\quad47\quad49.75$\\[6pt]
$\tfrac12(C^{\prime\prime}-C^{\prime})=$&$-20^{0}\ 56^{\prime}\ 36^{\prime\prime}24$\\
$\tfrac12(C^{\prime\prime}+C^{\prime})=$&$-56\quad51\quad13.51$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$\log A^{\prime}\;.\;.\;.$&$0.2072029$\\
$\log A^{\prime\prime}\;.\;.\;.$&$0.8836657$\\[6pt]
$\log\operatorname{tang}\zeta\;.\;.$&$9.3235372$\\
$\zeta=$&$11^{0}\ 53^{\prime}\ 41^{\prime\prime}28$\\[6pt]
$45^{0}-\zeta=$&$33\quad6\quad18.72$
\end{tabular}
\end{minipage}
\par\medskip
\begin{tabular}{lr}
$\log\operatorname{tang}(45^{0}-\zeta)\;.\;.$&$9.8142617$\\
$\log\cot\tfrac12(C^{\prime\prime}-C^{\prime})\;.\;.$&$0.4171063\,\mathrm n$\\\hline
$\log\operatorname{tang}\psi\;.\;.\;.\;.$&$0.2313680\,\mathrm n$\\
\multicolumn{2}{l}{$\psi=-59^{0}\ 35^{\prime}\ 14^{\prime\prime}71$}\\
\multicolumn{2}{l}{$k=+2\quad44\quad1.20$}
\end{tabular}
\end{center}
\noindent Die Uhr eilte also der Stern-Zeit vor um $10^{\mathrm m}\,56^{\mathrm s}08$, welches auf ein Paar Zehn-\par
\GaussVIGathering{VI.}{18}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{143}%
\makebox[12mm][l]{{\large\bfseries 138}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent theile mit dem übereinstimmt, was aus Stern-Durchgängen am Mauer-Quadranten
abgeleitet war.

Zur Bestimmung der Polhöhe haben wir
\begin{center}\small
\begin{tabular}{@{}lr@{}c@{}lr@{}}
\multicolumn{2}{@{}l@{}}{$C^{\prime}-k=-38^{0}\ 38^{\prime}\ 38^{\prime\prime}47$}&\hspace{.07\linewidth}&&\\
\multicolumn{2}{@{}l@{}}{$C^{\prime\prime}-k=-80\quad31\quad50.95$}&&&\\
$\log A^{\prime}\;.\;.\;.\;.$&$0.2072029$&&$\log A^{\prime\prime}\;.\;.\;.\;.$&$0.8836657$\\
$\log\cos(C^{\prime}-k)\;.$&$9.8926738$&&$\log\cos(C^{\prime\prime}-k)\;.$&$9.2162109$\\
\cline{1-2}\cline{4-5}
$\log\operatorname{tang}\varphi\;.\;.\;.$&$0.0998767$&&&$0.0998766$\\
\multicolumn{2}{@{}l@{}}{$\varphi=51^{0}\ 31^{\prime}\ 51^{\prime\prime}51$}&&&
\end{tabular}
\end{center}

Berechnet man mit diesen Resultaten die wahre Höhe der Sterne, so findet
man aus allen drei Sternen auf ein Hunderttheil einer Secunde übereinstimmend
\[
h=52^{0}\ 37^{\prime}\ 21^{\prime\prime}3
\]
Die Refraction, nach Barometer- und Thermometer-Stand verbessert, ist
$42^{\prime\prime}7$, also scheinbare Höhe $52^{0}\ 38^{\prime}\ 4^{\prime\prime}$. Der Collimationsfehler des Sextanten
ist $-3^{\prime}\ 30^{\prime\prime}$, also der gemessene Winkel $105^{0}\ 15^{\prime}\ 25^{\prime\prime}$, welcher also, weil der
wahre $105^{0}\ 16^{\prime}\ 8^{\prime\prime}$ ist, um $43^{\prime\prime}$ zu klein ist.

Am 25. August war der Sextant auf einen $5^{\prime\prime}$ grösseren Winkel, nemlich
$105^{0}\ 19^{\prime}\ 0^{\prime\prime}$ gestellt, dieselben drei Sterne wurden bei folgenden Uhrzeiten beobachtet:
\begin{center}
\begin{tabular}{lrrr}
$\alpha$ Andromeda $\ .\ .\ .\ .$&$21^{\mathrm u}$&$33^{\mathrm m}$&$29^{\mathrm s}$\\
$\alpha$ kleiner Bär $\ .\ .\ .\ .$&$21$&$47$&$38$\\
$\alpha$ Leyer $\ .\ .\ .\ .\ .\ .$&$22$&$5$&$22$
\end{tabular}
\end{center}
\par\indent Hieraus folgt:
\begin{center}
\begin{tabular}{@{}r@{\enspace}l@{}}
Voreilung der Uhr vor Sternzeit&$10^{\mathrm m}\,57^{\mathrm s}9$\\
$\varphi=$&$51^{0}\ 31^{\prime}\ 56^{\prime\prime}7$\\
$h=$&$52\quad37\quad29.15$
\end{tabular}
\end{center}
\noindent Doppelte scheinbare Höhe $105^{0}\ 16^{\prime}\ 25^{\prime\prime}5$; nach dem Sextanten $105^{0}\ 15^{\prime}\ 30^{\prime\prime}$,
also Fehler des Sextanten $-54^{\prime\prime}5$.

Im Mittel also: Fehler des Sextanten bei dem Winkel $105^{0}$, $-48^{\prime\prime}7$;
Polhöhe $51^{0}\ 31^{\prime}\ 54^{\prime\prime}1$. Einige Beobachtungen des Herrn Prof.\ \textsc{Harding} mit den-
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{144}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{{\large\bfseries 139}}\par\nobreak\medskip
\noindent selben Sternen, aber in einer etwas grössern Höhe, so wie eine frühere Beobachtung von mir mit $\alpha$ Andromeda, $\alpha$ Adler und $\alpha$ Leyer, geben für die Polhöhe bis auf ein Paar Secunden dasselbe Resultat.

Um den Einfluss der Beobachtungsfehler desto besser übersehen zu können, habe ich nach den Zahlen des hier entwickelten Beispiels die den drei Sternen entsprechenden Azimuthe berechnet und gefunden:
\begin{center}
\begin{tabular}{lcl}
$\alpha$ Andromeda & $.\ .\ .\ .$ & $293^{0}\ 45^{\prime}\ 15^{\prime\prime}$\\
$\alpha$ kleiner Bär & $.\ .\ .\ .$ & $182\quad9\quad9$\\
$\alpha$ Leyer & $.\ .\ .\ .\ .\ .$ & $90\quad17\quad52$
\end{tabular}
\end{center}
\par\indent Hieraus finde ich nach obigen Formeln, dass, wenn die drei Berührungen um $\Delta,\Delta^{\prime},\Delta^{\prime\prime}$ Zeit-Secunden zu früh beobachtet sind, die Voreilung der Uhr um
\[
+0.391\Delta+0.0066\Delta^{\prime}+0.603\Delta^{\prime\prime}
\]
Zeit-Secunden zu klein, und die Polhöhe um
\[
+3.808\Delta-0.2884\Delta^{\prime}-3.519\Delta^{\prime\prime}
\]
Raum-Secunden zu klein gefunden werden.

Irrt man also bei $\alpha$ kleiner Bär um $20^{\prime\prime}$, und bei jedem der beiden andern Sterne um $1^{\prime\prime}$, so kann der Fehler der Zeitbestimmung höchstens auf $1^{\mathrm{s}}1$, und der Fehler der Polhöhe höchstens auf $13^{\prime\prime}$ gehen, in so fern die Stellungen der Sterne selbst genau zuverlässig sind. Will man die möglichen Fehler der Endresultate nicht durch die Fehler der Zeiten, sondern durch die Fehler der Höhen bestimmen, so dienen dazu die andern oben gegebenen Formeln. Setzen wir nemlich, dass in den drei Beobachtungsmomenten die Höhen der Sterne um $D,D^{\prime},D^{\prime\prime}$ Raum-Secunden grösser waren, als die Stellung des Sextanten erforderte, so entspringt daraus ein Fehler von
\[
+0.0430D+0.0177D^{\prime}-0.0607D^{\prime\prime}
\]
Zeit-Secunden bei der Voreilung der Uhr, und von
\[
+0.446D-0{,}823D^{\prime}+0.377D^{\prime\prime}
\]
Raum-Secunden bei der Polhöhe, um welche beide zu gross ausfallen werden. Die letztern Formeln dienen zugleich, den Einfluss der etwa noch bei den Stern-\par
\GaussVIGathering{}{18\textsuperscript{*}}
\par\clearpage
\vspace*{.21\textheight}
\thispagestyle{empty}
\noindent\SourceLeaf{145}%
\makebox[12mm][l]{{\large\bfseries 140}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8.5}{10}\selectfont\bfseries ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent positionen Statt findenden Unsicherheiten zu schätzen; man braucht nur unter $D,D^{\prime},D^{\prime\prime}$ die Fehler dieser Positionen in der Richtung der drei Vertical-Kreise und in Secunden des grössten Kreises zu verstehen, um sogleich die gefundenen Formeln für den Einfluss derselben gebrauchen zu können. Es sind nemlich $D,D^{\prime},D^{\prime\prime}$ die Unterschiede der Höhen, die der Stellung des Sextanten entsprechen, von den Höhen derjenigen Punkte der Himmelskugel, welche die bei der Rechnung zum Grunde gelegten geraden Aufsteigungen und Abweichungen haben, und es ist begreiflich einerlei, ob sie bei völliger Übereinstimmung der Sterne mit diesen Punkten von den Fehlern der Beobachtungen, oder bei völlig genauen Beobachtungen von kleinen Unterschieden zwischen den Sternen und jenen Punkten herrühren. Schliesslich bemerke ich noch, dass die Summe der Coëfficienten in jeder der beiden Formeln für den Fehler der Polhöhe, so wie auch in der zweiten für den Fehler der Zeitbestimmung immer $=0$, hingegen in der ersten Formel für den Fehler der Zeitbestimmung $=1$ wird, wovon man den Grund bei einigem Nachdenken leicht finden wird.
\par\nobreak\vspace{2.6\baselineskip}
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.3pt}}\par
\par\clearpage
\endgroup

\par\clearpage
\fancyhead[L]{\small GAUSS AN VON LINDENAU}
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{146}%
\vspace*{.24\textheight}
\Needspace{10\baselineskip}
\pdfbookmark[1]{Gauss an von Lindenau}{orig-lindenau1808nov}
\begin{center}
GAUSS AN VON LINDENAU.
\end{center}
\begin{center}
\parbox{.78\linewidth}{%
  \centering\fontsize{8}{10}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{3pt}
  Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\\
  herausgegeben vom Freiherrn \textsc{von Zach}. Januar 1809.\par
  \vspace{3pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen, den 30. November 1808.\end{flushright}
\par\indent Für die mir von Ew. Hochwohlgeb. gütigst mitgetheilten Beobachtungen der Ceres und Juno statte ich Ihnen den verbindlichsten Dank ab. Auch für die Marseiller Cometen-Beobachtungen bin ich Ihnen verbunden, obwohl in denselben \emph{sehr} grosse Fehler begangen zu sein scheinen, und sich daher aus denselben nicht leicht etwas schliessen lassen wird. Heute ist meine Absicht, Ihnen noch einige Anmerkungen über das Problem mitzutheilen, worüber Sie meinen Aufsatz in das October-Heft der \emph{Monatl. Corresp.} aufgenommen haben. \emph{Dieses} Problem ist es eigentlich nicht, was ich \emph{reisenden} Beobachtern vorzüglich empfehlen möchte, sondern mehr dasjenige, welches ich im Anfange jenes Aufsatzes erwähnt und in einem vor kurzem hier gedruckten Programm behandelt habe, wovon ich ein Exemplar beizulegen mir das Vergnügen mache. Das in der \emph{Monatl. Corresp.} abgehandelte Problem wird vorzüglich für solche Beobachter brauchbar sein, die ihren Beobachtungs-Ort mit einem nicht ganz vollkommnen Werkzeuge möglichst scharf bestimmen und zugleich die Fehler des letztern ausmitteln wollen. In diesem Falle hat es gar keine Schwierigkeit, leicht für jede Stunde eine Menge brauchbarer Sterne auszumitteln, wenn man sich voraus für die kenntlichsten Sterne eine Tabelle für die Höhen berechnet, die auch sonst nützlich sein und sehr bequem in die Gestalt einer Karte gebracht werden kann. Man hat gar nicht nöthig sich auf Sterne erster Grösse einzuschränken. Sie se-
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{147}%
\makebox[10mm][l]{{\large\bfseries 142}}%
\parbox[t]{\dimexpr\linewidth-20mm\relax}{\centering\fontsize{7}{9}\selectfont\bfseries BESTIMMUNG DER ZEIT UND DER POLHÖHE AUS DER BEOBACHTUNG\par}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent hen aus meinem Beispiele, dass Sterne zweiter Grösse sich auch anwenden lassen, und bei einiger Übung kann man, wenn kein Mondschein ist, sogar Sterne dritter und vierter Grösse noch füglich beobachten, obwohl man dann freilich mehr Sorgfalt nöthig hat, \emph{Verwechslungen} zu vermeiden. Was nun meine Auflösung selbst betrifft, so ist es diejenige, auf die ich sofort von selbst verfiel, als ich ein zur wirklichen Ausübung möglichst bequemes Verfahren suchte, und es fiel mir nicht ein anderswo Auflösungen einer Aufgabe zu suchen, mit der meines Wissens sich noch Niemand beschäftigt hatte. Erst als ich meinen Aufsatz schon abgesandt hatte, fiel es mir auf, dass ein anderes dem Zwecke nach zwar sehr verschiedenes Problem, doch in Ansehung der Auflösung im Wesentlichen mit jenem ganz einerlei ist, das nemlich, wo aus drei \emph{heliocentrischen} Örtern eines Sonnenfleckens die Lage des Sonnen-Äquators und zugleich die Declination des Fleckens gesucht wird; letztere entspricht dann in unserer Aufgabe der Höhe $h$. Mit diesem Problem haben sich bekanntlich eine grosse Menge Geometer beschäftigt, unter denen indessen Niemand eine so zierliche Auflösung gegeben hat, wie \textsc{Cagnoli}. \textsc{La Lande} führt dieselbe in seiner Astronomie an. In Ansehung der Eleganz ziehe ich diese Auflösung der meinigen vor, obwohl ich glaube, dass die Auflösung selbst aus den drei Fundamentalgleichungen zierlicher abgeleitet werden kann, als \textsc{Cagnoli} sie entwickelt hat. Auch in Ansehung der practischen Bequemlichkeit stehen alle übrigen von \textsc{La Lande} angeführten Auflösungen der von \textsc{Cagnoli} weit nach. Die meinige würde noch etwas bequemer sein, wenn man blos $\varphi$ und $k$ sucht, hingegen würde die von \textsc{Cagnoli} etwas kürzer sein, wenn man auch $h$ mit verlangt; im ersten Falle brauche ich 18, \textsc{Cagnoli} 21, im zweiten ich 24, \textsc{Cagnoli} wieder nur 21 Logarithmen; doch ist zu bemerken, dass bei \textsc{Cagnoli} alle 21 zu fast eben so vielen, nemlich zu 19 \emph{verschiedenen} Winkeln gehören, da hingegen bei meiner Auflösung von vielen Winkeln, Sinus und Cosinus oder andere trigonometrische Functionen zugleich aufgesucht werden (so dass, wenn blos $\varphi$ und $k$ gesucht werden, an 14, und wenn auch $h$ mit verlangt wird, an 18 verschiedenen Stellen der Tafeln aufgeschlagen wird), welches allerdings einen Unterschied macht, zumal wenn man sich der schönen \textsc{Taylor}schen Tafeln bedient, wo die ganze Arbeit sich fast blos auf das Aufschlagen reducirt. Die Formeln für unsere Aufgabe nach \textsc{Cagnolis} Auflösung waren folgende:

Man berechne drei Hülfswinkel $A,A^{\prime},A^{\prime\prime}$ durch die Gleichungen
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{148}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DER ZEITEN GLEICHER HÖHE VON DREI STERNEN.\par}%
\makebox[12mm][r]{{\large\bfseries 143}}\par\nobreak\medskip
\fontsize{10.5}{11.75}\selectfont
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}
\GaussNewcommand{\footnoterule}{\kern-3pt\hrule width .225\columnwidth\kern2.6pt}
\interfootnotelinepenalty=10000
\[
\begin{aligned}
\operatorname{tang}A&=\frac{\sin\frac12(\delta^{\prime\prime}-\delta^{\prime})}{\cos\frac12(\delta^{\prime\prime}+\delta^{\prime})}\operatorname{cotang}\tfrac12(t^{\prime\prime}-t^{\prime})\\
\operatorname{tang}A^{\prime}&=\frac{\sin\frac12(\delta-\delta^{\prime\prime})}{\cos\frac12(\delta+\delta^{\prime\prime})}\operatorname{cotang}\tfrac12(t-t^{\prime\prime})\\
\operatorname{tang}A^{\prime\prime}&=\frac{\sin\frac12(\delta^{\prime}-\delta)}{\cos\frac12(\delta^{\prime}+\delta)}\operatorname{cotang}\tfrac12(t^{\prime}-t)
\end{aligned}
\]
mache sodann
\[
\operatorname{tang}B=\frac{\sin\frac12(\delta^{\prime}-\delta)}{\cos\frac12(\delta^{\prime}+\delta)}\operatorname{cotang}(A-A^{\prime})
\]
so ist
\[
k=\tfrac12(t^{\prime}+t)-B
\]
Man setze ferner $A^{\prime}+A^{\prime\prime}-A=C$ und mache
\[
\begin{aligned}
\operatorname{tang}D&=\frac{\cos\frac12(t-k+C)}{\cos\frac12(t-k-C)}\operatorname{tang}(45^{0}+\tfrac12\delta)\\
\operatorname{tang}E&=\frac{\sin\frac12(t-k-C)}{\sin\frac12(t-k+C)}\operatorname{cotg}(45^{0}+\tfrac12\delta)
\end{aligned}
\]
\expandafter\gdef\csname HistoricalNoteText6\endcsname{{[Handschriftliche Bemerkung:]}
\[
\begin{aligned}
\frac{\cos\varphi}{\cos h}\sin(t-k)&=\sin(A^{\prime}+A^{\prime\prime}-A)\\
\frac{\cos\varphi}{\cos h}\sin(t^{\prime}-k)&=\sin(A^{\prime\prime}+A-A^{\prime})\\
\frac{\cos\varphi}{\cos h}\sin(t^{\prime\prime}-k)&=\sin(A+A^{\prime}-A^{\prime\prime})
\end{aligned}
\]}
so ist\HistoricalNote{6}
\[
\varphi=D+E,\qquad h=D-E
\]

Eine Unbequemlichkeit bei dieser Methode ist, dass man nicht bequem im voraus eine bestimmte Regel geben kann (in so fern man blos nach den analytischen Formeln ohne eine Figur rechnet, ohne von den Beobachtungen etwas weiter als die Uhrzeiten zu entlehnen, also ohne im voraus zu wissen, auf welchen Seiten des Meridians die drei Sterne beobachtet sind), in welchem Halbkreise man die Winkel $A,A^{\prime},A^{\prime\prime},B,D,E$ nehmen müsse, welches bekanntlich die Bestimmung durch die Tangenten für sich unentschieden lässt. Indessen lässt sich zeigen, dass man hiebei einstweilen willkürlich verfahren darf, nur wird man dann in einigen Fällen noch folgende Änderungen machen müssen.

1) Muss man statt $k$, $k+180^{0}$ oder, welches hier einerlei ist, $k-180^{0}$ setzen, wenn man für $\varphi$ und $h$ solche Werthe erhalten hat, dass $\cos\varphi$ und $\sin h$ mit entgegengesetzten Zeichen afficirt sind.
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{149}%
\makebox[10mm][l]{{\large\bfseries 144}}%
\parbox[t]{\dimexpr\linewidth-20mm\relax}{\centering\fontsize{7.2}{9}\selectfont\bfseries BESTIMMUNG DER ZEIT UND DER POLHÖHE AUS DER BEOBACHTUNG\par}%
\makebox[10mm][r]{}\par\nobreak\medskip
\begingroup\fontsize{10.65}{12}\selectfont

2) Statt $h$ und $\varphi$, wenn man dafür ausserhalb der Grenzen $0$ und $90^{0}$ liegende Werthe finden sollte, setzt man ihren Unterschied von dem zunächst liegenden Vielfachen von $180^{0}$.

3) Die Polhöhe ist als nördlich oder südlich zu betrachten, je nachdem $\sin\varphi$ und $\sin h$ gleiche oder entgegengesetzte Zeichen erhalten haben.

Gäben also z.\ B. obige Formeln $\varphi=231^{0}$, $h=-127^{0}$, so wäre die wirkliche Polhöhe $51^{0}$ und die wirkliche Höhe $53^{0}$. Der Werth von $k$ hingegen bliebe ungeändert, hingegen hätte man gefunden $\varphi=231^{0}$, $h=+127^{0}$, so musste $k$ um $180^{0}$ vermehrt oder vermindert werden. Begreiflich ist dies blos der analytischen Vollständigkeit wegen bemerkt, denn wenn $k$ einer Änderung von $180^{0}$ bedarf, so ist dies ohnehin klar, da man beim Stande der Uhr um 12 Stunden nicht ungewiss ist.

Der Vergleichung wegen lege ich noch den numerischen Calcul für dasselbe Beispiel nach obigen Formeln bei.

\Needspace{17\baselineskip}
\begin{center}\emph{Berechnung des Beispiels nach Cagnolis Methode.}\end{center}
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$\tfrac12(\delta^{\prime\prime}-\delta^{\prime})=$&$-24^{0}\ 49^{\prime}\ 59^{\prime\prime}55$\\
$\tfrac12(\delta-\delta^{\prime\prime})=$&$-5\quad17\quad25.90$\\
$\tfrac12(\delta^{\prime}-\delta)=$&$+30\quad7\quad25.45$\\[10pt]
$\tfrac12(t^{\prime\prime}-t^{\prime})=$&$-129\quad41\quad39.45$\\
$\tfrac12(t-t^{\prime\prime})=$&$+135\quad0\quad4.72$\\
$\tfrac12(t^{\prime}-t)=$&$-5\quad18\quad25.27$
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering
\begin{tabular}[t]{@{}lr@{}}
$\tfrac12(\delta^{\prime\prime}+\delta^{\prime})=$&$63^{0}\ 27^{\prime}\ 6^{\prime\prime}15$\\
$\tfrac12(\delta+\delta^{\prime\prime})=$&$33\quad19\quad40.70$\\
$\tfrac12(\delta^{\prime}+\delta)=$&$58\quad9\quad40.25$
\end{tabular}
\end{minipage}
\par\medskip
\begin{tabular}[b]{@{}lr@{}}
$\log\sin\tfrac12(\delta^{\prime\prime}-\delta^{\prime})\;.\;.\;.$&$9.6232267\,\mathrm n$\\
$\mathrm{Compl.}\log\cos\tfrac12(\delta^{\prime\prime}+\delta^{\prime})\;.$&$0.3497391$\\
$\log\operatorname{cotang}\tfrac12(t^{\prime\prime}-t)\;.\;.\;.$&$9.9191030$\\\hline
$\log\operatorname{tang}A\;.\;.\;.\;.\;.\;.$&$9.8920688\,\mathrm n$
\end{tabular}
\qquad $A=142^{0}\quad2\quad50^{\prime\prime}70$
\par\medskip
\begin{tabular}[b]{@{}lr@{}}
$\log\sin\tfrac12(\delta-\delta^{\prime\prime})\;.\;.\;.\;.$&$8.9647590\,\mathrm n$\\
$\mathrm{Compl.}\log\cos\tfrac12(\delta+\delta^{\prime\prime})\;.$&$0.0780332$\\
$\log\operatorname{cotang}\tfrac12(t-t^{\prime})\;.\;.\;.$&$0.0000199\,\mathrm n$\\\hline
$\log\operatorname{tang}A^{\prime}\;.\;.\;.\;.\;.$&$9.0428121$
\end{tabular}
\qquad $A^{\prime}=6^{0}\ 17^{\prime}\ 51^{\prime\prime}34$
\end{center}
\par\clearpage
\endgroup
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{150}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DER ZEITEN GLEICHER HÖHE VON DREI STERNEN.\par}%
\makebox[12mm][r]{{\large\bfseries 145}}\par\nobreak\medskip
\begin{center}\begingroup\small\setlength{\tabcolsep}{2.5pt}
\sbox{0}{\begin{tabular}{@{}lr@{\hspace{16pt}}rl@{}}
$\log\sin\tfrac12(\delta^{\prime}-\delta)\;.\;.\;.\;.$&$9.7005892$&&\\
$\mathrm{Compl.}\log\cos\tfrac12(\delta^{\prime}+\delta)\;.$&$0.2777516$&&\\\cline{1-2}
$(*)\;.\;.\;.\;.\;.\;.\;.\;.$&$9.9783408$&&\\
$\log\operatorname{cotang}\tfrac12(t^{\prime}-t)\;.\;.\;.$&$1.0320274$&&\\\cline{1-2}
$\log\operatorname{tang}A^{\prime\prime}\;.\;.\;.\;.\;.$&$1.0103682\,\mathrm n$&$A^{\prime\prime}=$&$95^{0}\ 34^{\prime}\ 36^{\prime\prime}24$\\
&&$A-A^{\prime}=$&$135\quad44\quad59.36$\\
&&$C=$&$-40\quad10\quad23.12$\\[7pt]
$(*)\;.\;.\;.\;.\;.\;.\;.\;.$&$9.9783408$&&\\
$\log\operatorname{cotang}(A-A^{\prime})\;.\;.\;.$&$0.0113684\,\mathrm n$&&\\\cline{1-2}
$\log\operatorname{tang}B\;.\;.\;.\;.\;.$&$9.9897092\,\mathrm n$&$B=$&$315^{0}\ 40^{\prime}\ 43^{\prime\prime}55$\\
&&$\tfrac12(t+t^{\prime})=$&$318\quad24\quad44.78$\\\cline{3-4}
&&$k=$&$2\quad44\quad1.23$\\[4pt]
&&$\tfrac12(t-k+C)=$&$140\quad24\quad22.85$\\
&&$\tfrac12(t-k-C)=$&$180\quad34\quad45.97$\\
&&$45^{0}+\tfrac12\delta=$&$59\quad1\quad7.40$\\[7pt]
$\log\cos\tfrac12(t-k+C)\;.\;.$&$9.8868199\,\mathrm n$&&\\
$\mathrm{Compl.}\log\cos\tfrac12(t-k-C)$&$0.0000222\,\mathrm n$&&\\
$\log\operatorname{tang}(45^{0}+\tfrac12\delta)\;.\;.\;.$&$0.2215478$&&\\\cline{1-2}
$\log\operatorname{tang}D\;.\;.\;.\;.\;.$&$0.1083899$&$D=$&$52^{0}\ 4^{\prime}\ 36^{\prime\prime}35$\\[7pt]
$\log\sin\tfrac12(t-k-C)\;.\;.$&$8.0048736\,\mathrm n$&&\\
$\mathrm{Compl.}\log\sin\tfrac12(t-k+C)$&$0.1956297$&&\\
$\log\operatorname{cotang}(45^{0}+\tfrac12\delta)\;.\;.$&$9.7784522\,\mathrm n$&&\\\cline{1-2}
$\log\operatorname{tang}E\;.\;.\;.\;.\;.$&$7.9789555\,\mathrm n$&$E=$&$-0^{0}\ 32^{\prime}\ 45^{\prime\prime}02$\\
&&Also $\varphi=$&$51\quad31\quad51.33$\\
&&$h=$&$52\quad37\quad21.37$\\
\end{tabular}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\par\clearpage
\endgroup
\thispagestyle{empty}
\SourceLeaf{151}%
\vspace*{2\baselineskip}
\pdfbookmark[1]{Gauss an von Lindenau}{orig-lindenau1808aug}
\fancyhead[L]{\small GAUSS AN VON LINDENAU}
\begin{center}\large GAUSS AN VON LINDENAU.\end{center}
\begin{center}\parbox{.78\linewidth}{\centering\fontsize{8.2}{10.2}\selectfont\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. September 1808.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{flushright}Göttingen am 30. August 1808.\end{flushright}
\begin{center}\small
—\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —
\end{center}
\par\indent Ich nehme mir die Ehre, Ihnen hier für die \emph{Mon. Corresp.} [S.\ 141 d.\ B.] einen Aufsatz über eine Aufgabe zu schicken, deren practische Anwendung sehr empfohlen zu werden verdient. Es scheint mir, dass dieses Verfahren, die Pol-Höhe zu bestimmen, in der Ausübung eine sehr grosse Schärfe verträgt, und wenn man nicht mit Vervielfältigungs-Kreisen zu beobachten Gelegenheit hat, die zuverlässigsten Resultate gibt. Wenigstens fallen alle diejenigen Umstände weg, die bei dem gewöhnlichen Verfahren durch Sonnen-Höhen die Resultate zuweilen zweifelhaft machen können, Ablesen, Fehler des Sextanten, Blendgläser, Glasdach, Refraction. Zwar gibt jede Combination von drei Sternen immer nur ein Resultat, aber wenn man bei Meridian-Höhen der Sonne auch die Beobachtungen noch so sehr vervielfältigt, so bleiben doch die von den erwähnten Umständen herrührenden Fehler, den ersten ausgenommen, immer in ihrer ganzen Stärke zurück; auch hindert ja nichts, dieselben Beobachtungen in mehrern Nächten zu wiederholen und selbst in einer Nacht mehrere Combinationen zu machen, wenn man sie so auswählt, dass die drei Beobachtungen in nicht zu grossen Zwischenräumen auf einander folgen. In der gestrigen Nacht habe ich die drei Sterne, die im Reispiel der Abhandlung angeführt sind, noch einmal in
\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries #2}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\GaussNewcommand{\footnoterule}{\kern-3pt\hrule width .26\linewidth\kern2.6pt}
\thispagestyle{empty}
\noindent\SourceLeaf{152}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries BESTIMMUNG DER ZEIT UND DER POLHÖHE ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 147}}\par\nobreak\smallskip
\noindent\begin{minipage}{\linewidth}
\GaussNewcommand{\thempfootnote}{*)}
\setlength{\parindent}{1.2em}
\expandafter\def\csname HistoricalNoteText7\endcsname{Fehler des Sextanten bei $105^{0}\,52^{\prime}= -49^{\prime\prime}4$.}%
\noindent einer etwas verschiedenen Höhe beobachtet und für die Polhöhe $51^{0}\,31^{\prime}\,54^{\prime\prime}4$\HistoricalNote{7} gefunden. Die drei Resultate sind folgende:
\begin{center}
\begin{tabular}{@{}r@{\ }r@{\quad}c@{\quad}l@{}}
August & 25 & $.$ & $51^{0}\quad31^{\prime}\quad56^{\prime\prime}7$\\
       & 27 & $.$ & $51\quad31\quad51.5$\\
       & 30 & $.$ & $51\quad31\quad54.4$\\\cline{2-4}
\multicolumn{2}{@{}r@{\quad}}{im Mittel} & $.$ & $51\quad31\quad54.2$
\end{tabular}
\end{center}
\noindent genau wie \textsc{Mayer} unsere Polhöhe bestimmt hat. Wenn man auch diesen Grad von Übereinstimmung zum Theil hier zufällig halten muss, so glaube ich doch, dass man durch öftere Wiederholung und Vervielfältigung der Beobachtungen mit gut bestimmten Sternen sich der wahren Pol-Höhe immer auf wenige Secunden nähern kann. Alles hängt blos von der Vergrösserung und Deutlichkeit des Fernrohrs und der Achtsamkeit des Beobachters ab. Aus Meridian-Höhen der Sonne, die immer unter sich vortrefflich stimmten, hatte ich zur Zeit der Sonnenwende mehreremal mit einem Sextanten $51^{0}\,32^{\prime}\,32^{\prime\prime}$ gefunden, also über eine halbe Minute fehlerhaft. Ob der Fehler meines Sextanten blos daher rührt, dass der ganze Bogen zu gross ist, habe ich noch nicht hinlänglich geprüft; indess wird das gerade durch die von mir empfohlene Methode sehr leicht künftig geschehen können.
\end{minipage}
\par\bigskip\bigskip
\centerline{\rule{.25\textwidth}{.3pt}}

\expandafter\def\csname HistoricalNoteText8\endcsname{Als ich vor einiger Zeit die persönliche Bekanntschaft des Hrn Prof.\ \textsc{Gauss} zu machen das Glück hatte, sah ich unter dessen Papieren den hier folgenden schon vor mehreren Jahren entworfenen und noch nirgends bekannt gemachten Aufsatz, der die frühere Methode des Verfassers zu Bestimmung der Planetenbahnen enthält. Da ich mich bei der flüchtigen Durchsicht dieser summarischen Übersicht bald überzeugte, dass die hier von dem Verfasser entwickelte Methode zu erster genäherter Bestimmung zweier Distanzen des Planeten von der Erde wesentlich von der verschieden sei, die der Verfasser nun in seinem grössern Werk öffentlich dargelegt hat, so bat ich ihn um die Erlaubniss, diesen Aufsatz bekannt machen zu dürfen, in der Voraussetzung, dass es allen Kennern interessant sein muss, die verschiedenen Wege zu kennen, auf denen es dem Verfasser gelungen ist, zu der vollendeten Auflösung zu gelangen, von der wir unsern Lesern im vorigen Hefte eine Übersicht mitgetheilt haben. Ich hatte anfangs die Absicht, den Aufsatz mit einigen Bemerkungen zum Behuf einer Vergleichung der frühern und spätern Methode des Verfassers zu begleiten; allein da diese, hätten sie wirklich erläuternd sein sollen, etwas weitläufig und ohne Hinweisung auf das Werk selbst doch immer undeutlich geblieben wären, so schien es mir zweckmässiger, den ganzen Aufsatz (der denn doch mehr für Kenner bestimmt ist, die das Werk selbst dabei zur Hand haben), so wie er vor sechs Jahren vom Verfasser niedergeschrieben wurde, ohne allen fernern Beisatz, den astronomischen Lesern dieser Zeitschrift mitzutheilen.\hfill\textsc{von Lindenau.}}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{153}%
\par\vspace*{\baselineskip}
\noindent\begin{minipage}{\linewidth}
\GaussNewcommand{\thempfootnote}{*)}
\setlength{\parindent}{1.2em}
\pdfbookmark[1]{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden}{orig-summarische1809}
\begin{center}
{\fontsize{9.7}{12}\selectfont
SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par
DER BEIDEN NEUEN HAUPTPLANETEN ANGEWANDTEN METHODEN\HistoricalNote{8}.\par}
\end{center}
\begin{center}
\parbox{.78\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{2.5pt}
  Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
  herausgegeben vom Freiherrn \textsc{von Zach}. September 1809.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{center}1.\end{center}
\par\indent Die von Kreis- und Parabel-Hypothesen unabhängige Bestimmung der Bahn eines Himmelskörpers aus einer kurzen Reihe von Beobachtungen beruht auf zwei Forderungen: I. Muss man Mittel haben, die Bahn zu finden, die drei gegebenen vollständigen Beobachtungen Genüge thut. II. Muss man die so gefundene Bahn so verbessern können, dass die Differenzen der Rechnung von dem ganzen Vorrath der Beobachtungen so gering als möglich werden.

\end{minipage}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{154}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{6.9}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 149}}\par\nobreak\smallskip
\indent Die bequemste Art der II\textsuperscript{ten} Forderung Genüge zu leisten, scheint ihre Zurückführung auf die I\textsuperscript{ste} zu sein. Es seien für die Zeiten $t$, $t^{\prime}$, $t^{\prime\prime}$ u.\ s.\ w.\ die beobachteten Orte $m$, $m^{\prime}$, $m^{\prime\prime}$ (deren jeder zweifach sein wird); die nach bekannten Elementen $e$ (sechsfach anzusehn) berechneten Örter $p$, $p^{\prime}$, $p^{\prime\prime}$ u.\ s.\ w., endlich die nach (noch als unbestimmt anzusehenden) Elementen $f$ berechneten Örter $q$, $q^{\prime}$, $q^{\prime\prime}$ u.\ s.\ w.\ Die Differenzen der Elemente $e$ sind also
\[
p-m,\quad p^{\prime}-m^{\prime},\quad p^{\prime\prime}-m^{\prime\prime}\ \text{u.\ s.\ w.}
\]
Die Differenzen der Elemente $f$ hingegen
\[
(p-m)+(q-p),\quad(p^{\prime}-m^{\prime})+(q^{\prime}-p^{\prime}),\quad(p^{\prime\prime}-m^{\prime\prime})+(q^{\prime\prime}-p^{\prime\prime})\ \text{u.\ s.\ w.}
\]
Diese letztern sollen nun so klein als möglich werden und keine Regularität behalten.

Die Differenzen $q-p$, $q^{\prime}-p^{\prime}$ u.\ s.\ w.\ sind, in so fern man die Elemente $f$ als beständig ansieht, Functionen der Zeit, und da sie der Natur der Sache nach an sich klein sein werden, so darf man bei der kurzen Dauer der Beobachtungen voraussetzen, dass sie, wenn man sie für zwei äussere und eine mittlere als gegeben annimmt, für die zwischenliegenden Zeiten hinreichend genau durch Interpolation gefunden werden. Man bezeichne sie für jene drei Zeiten durch $x$, $y$, $z$ (jeder als zweifach anzusehen), so werden sie nach bekannten Gründen der Interpolationstheorie eine linearische Form haben $\alpha x+\varbeta y+\gamma z$, wo die Coëfficienten $\alpha$, $\varbeta$, $\gamma$ von der Zeit abhängen. Diese Differenzen der Elemente $f$ werden also für die Zeiten $t$, $t^{\prime}$, $t^{\prime\prime}$ u.\ s.\ w.\ die Gestalt haben:
\[
\begin{gathered}
p-m+\alpha x+\varbeta y+\gamma z\\
p^{\prime}-m^{\prime}+\alpha^{\prime}x+\varbeta^{\prime}y+\gamma^{\prime}z\\
p^{\prime\prime}-m^{\prime\prime}+\alpha^{\prime\prime}x+\varbeta^{\prime\prime}y+\gamma^{\prime\prime}z\ \text{u.\ s.\ w.}
\end{gathered}
\]
wo alles ausser $x$, $y$, $z$ bekannt ist. Man wird alsdann leicht beurtheilen können, welches die zweckmässigsten Werthe für $x$, $y$, $z$ sind. \emph{Es lässt sich zwar eine ganz methodische Anweisung geben, diese Werthe durch Rechnung zu finden;} allein ein gewisser Tact wird immer eben so sicher leiten.

Da also offenbar, so bald $x$, $y$, $z$ bestimmt sind, die II\textsuperscript{te} Forderung auf die erste zurückgeführt ist, so können wir uns blos auf diese einschränken.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{155}%
\makebox[12mm][l]{{\large\bfseries 150}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\begin{center}
\emph{Bestimmung der Bahn aus drei vollständigen Beobachtungen.}\par
2.
\end{center}
\par\indent Es würde zwar nicht schwer fallen, die Relation der sechs unbekannten Grössen zu den gegebenen in sechs Gleichungen darzustellen. Allein da dieselben viel zu unbehülflich ausfallen, um im geringsten brauchbar zu sein, so muss man sich begnügen, stufenweise zu derjenigen Bahn zu gelangen, die die drei Beobachtungen genau darstellt. Offenbar müssen alle überhaupt hiezu dienliche Methoden am Ende einerlei Resultat geben; die Güte des Endresultats ist also kein Maassstab für den Werth der Methode, sondern nur für die Schärfe der zum Grunde gelegten Beobachtungen. Der Werth der Methode kann nur nach der Anzahl und Bequemlichkeit der Stufen geschätzt werden, und eine Methode, wodurch man zu einer genauen Darstellung der drei Beobachtungen nicht allezeit nach Gefallen gelangen könnte, würde nicht eine schlechtere, sondern gar keine Methode sein.

Die Untersuchung zerfällt also in zwei Theile, eine \emph{erste Annäherung} und die \emph{Correctionsmethoden}. Jene wird sich auf gewisse aus der Natur des Problems geschöpfte, beinahe wahre Relationen gründen, welche von der Art sind, dass sie desto weniger fehlen, je näher die Beobachtungen einander liegen, und, mathematisch zu reden, für unendlich nahe Beobachtungen streng genau sind. Man weicht daher allerdings dem Einflusse ihrer Abweichung von der Wahrheit desto mehr aus, je nähere Beobachtungen man zum Grunde legt, wodurch die Correctionsmethoden desto mehr erleichtert oder gar entbehrlich gemacht werden. Allein dabei hat man zu erwägen, dass bei nahen Beobachtungen geringe Fehler der Beobachtungen sehr stark, zuweilen enorm auf die Elemente wirken, und daher die nachmalige Verbesserung nach der ganzen Beobachtungsreihe, die oben mit dem Namen der zweiten Forderung bezeichnet ist, desto schwieriger ausfällt. Allgemeine Regeln lassen sich über die zweckmässigste Auswahl der Beobachtungen nicht wohl geben. Es ist dabei die Güte derselben, ihre mehr oder weniger vortheilhafte Lage, die Art der Bahn selbst in Betracht zu ziehen. Bei der Ceres liessen sich mit gutem Erfolg sogleich die äussersten 41 Tage entfernten Beobachtungen zur ersten Annäherung anwenden, und die Correctionsrechnungen waren gar nicht beschwerlich. Auch bei Berechnung der II\textsuperscript{ten} Pallasbahn wurden die vorhergegangenen Näherungen nicht benutzt, sondern die erste
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{156}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 151}}\par\nobreak\smallskip
\noindent Annäherungsmethode sogleich von neuem auf die 27tägigen Beobachtungen angewandt. Bei Bahnen, die der Parabel näher kämen, und wo die geocentrische Bewegung sehr schnell ist, würde man wohl lieber mit etwas kürzern Zwischenzeiten den Anfang machen. Eine durch Erfahrung geübte Beurtheilung ist hier die beste Führerin.

\Needspace{10\baselineskip}
\begin{center}
\emph{Hauptmomente der ersten Annäherung.}\par\medskip
\textbf{Erstes Moment.}\par\smallskip
{\fontsize{9}{11}\selectfont\emph{Genäherte Bestimmung der Abstände von der Erde in den beiden äussern Beobachtungen.}\par}
\smallskip
3.
\end{center}
\par\indent Um bei der grossen Anzahl der in folgender Untersuchung nöthigen Zeichen die Übersicht zu erleichtern, sollen analoge Dinge bei der Erde $P$ und dem beobachteten Planeten $p$ durchaus mit einerlei Charakteren angedeutet werden, nur bei jener mit grossen, bei diesem mit kleinen. Kommt einerlei Buchstabe sowohl ohne Accent als mit einem und zweien vor, so hat man vorauszusetzen, dass der zweite und dritte eine ähnliche Beziehung auf eine zweite und dritte Beobachtung für die Zeiten $\tau^{\prime}$, $\tau^{\prime\prime}$ haben, wie der erste auf die Beobachtung von der Zeit $\tau$. Übrigens ist an sich nicht nöthig, dass die Zeit $\tau^{\prime}$ zwischen $\tau$ und $\tau^{\prime\prime}$ falle; inzwischen ist der Gebrauch der folgenden Vorschriften am vortheilhaftesten, wenn $\tau^{\prime}$ ungefähr zwischen $\tau$ und $\tau^{\prime\prime}$ in der Mitte liegt.

$S$ Ort der Sonne (im Raum) als unbeweglich betrachtet. $p$ Ort des Planeten $p$ zur Zeit $\tau$. Hieraus erklären sich $p^{\prime}$, $p^{\prime\prime}$, $P$, $P^{\prime}$, $P^{\prime\prime}$.

$\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ drei feste willkürliche Ebenen, die einander im Mittelpunkt der Sonne senkrecht schneiden.

$x$, $y$, $z$ die senkrechten Abstände des Planeten $p$ von diesen drei Ebenen zur Zeit $\tau$. Hieraus $x^{\prime}$, $y^{\prime}$, $z^{\prime}$; $x^{\prime\prime}$, $y^{\prime\prime}$, $z^{\prime\prime}$; $X$, $Y$, $Z$; $X^{\prime}$, $Y^{\prime}$, $Z^{\prime}$; $X^{\prime\prime}$, $Y^{\prime\prime}$, $Z^{\prime\prime}$.
\[
\left.\begin{aligned}
\xi&=x-X\\
\eta&=y-Y\\
\zeta&=z-Z
\end{aligned}\right|\quad\text{Hieraus }\xi^{\prime},\ \eta^{\prime},\ \zeta^{\prime};\ \xi^{\prime\prime},\ \eta^{\prime\prime},\ \zeta^{\prime\prime}
\]

Es sind also $\xi$, $\eta$, $\zeta$ die senkrechten Abstände des Planeten $p$ von drei beweglichen mit $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ parallel durch $P$ gelegten Ebenen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{157}%
\makebox[12mm][l]{{\large\bfseries 152}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\[
\begin{array}{c|c|c|c|c|l}
r&&\text{des }p&&S&\text{alle positiv.}\\
R&\text{Abstände}&\text{des }P&\text{von}&S&\text{Hieraus }r^{\prime}\ \text{u.\ s.\ w.}\\
\rho&&\text{des }p&&P&
\end{array}
\]
\[
\begin{array}{c|c|c|c|l}
b&&Sp&&\mathfrak{Z}\\
B&\text{Winkel der Linie}&SP&\text{mit der Ebene}&\mathfrak{Z}\\
\varbeta&&Pp&&\text{die }\mathfrak{Z}\text{ parallel ist}
\end{array}
\]
\[
\left.\begin{aligned}
d&=r\cos b\\D&=R\cos B\\\delta&=\rho\cos\varbeta
\end{aligned}\right|\quad
\begin{gathered}\text{d.\ i.\ projicirte Abstände auf die Ebene }\mathfrak{Z}\\\text{und die ihr parallele}\end{gathered}
\]
\[
\begin{array}{c|c|l}
l&&\mathfrak{Y}\\
L&\text{Winkel dieser Projection mit der Ebene}&\mathfrak{Y}\\
\lambda&&\text{die }\mathfrak{Y}\text{ parallel.}
\end{array}
\]
Die Winkel $b$ und $l$ sind auf eben den Seiten von $\mathfrak{Z}$ und $\mathfrak{Y}$ als positiv anzunehmen, auf welchen man $z$ und $y$ als positiv ansieht. Die Winkel $b$ kann man immer zwischen den Grenzen $-90^{0}$, $+90^{0}$ lassen (dass die $d$ u.\ s.\ w.\ immer positiv bleiben); die Winkel $l$ hingegen kann man von $0$ bis $360^{0}$ wachsen lassen, und zwar so, dass man sie da $\left\{\begin{smallmatrix}0\\180^{0}\end{smallmatrix}\right\}$ setzt, wo die $x$ $\left\{\begin{smallmatrix}\text{positiv}\\\text{negativ}\end{smallmatrix}\right\}$ sind. Auf die Weise hat man
\[
\left.\begin{aligned}
x&=r\cos b\cos l=d\cos l\\
y&=r\cos b\sin l=d\sin l\\
z&=r\sin b\phantom{\cos l}=d\operatorname{tang}b
\end{aligned}\right|\quad
\begin{gathered}\text{und ähnliche Gleichungen für}\\x^{\prime}\ \text{u.\ s.\ w.}\quad X\ \text{u.\ s.\ w.}\quad\xi\ \text{u.\ s.\ w.}\end{gathered}
\]

Die Bahnen von $p$ und $P$ nehmen wir in Ebenen an, indem wir von den fremden Einwirkungen, wodurch sie afficirt werden, abstrahiren. Wir setzen Länge von $p$ in der Bahn zur Zeit $\tau$, $=v$ (also $v^{\prime}$, $v^{\prime\prime}$; $V$, $V^{\prime}$, $V^{\prime\prime}$); und machen $\frac12r^{\prime}r^{\prime\prime}\sin(v^{\prime\prime}-v^{\prime})=f$, $\frac12r^{\prime\prime}r\sin(v-v^{\prime\prime})=f^{\prime}$, $\frac12rr^{\prime}\sin(v^{\prime}-v)=f^{\prime\prime}$. Es sind folglich $f$, $-f^{\prime}$, $f^{\prime\prime}$ die Flächen der Dreiecke $p^{\prime}Sp^{\prime\prime}$, $pSp^{\prime\prime}$, $pSp^{\prime}$ positiv (vorausgesetzt, dass $p$ rechtläufig ist und $\tau^{\prime}$ zwischen $\tau$ und $\tau^{\prime\prime}$ liegt; das Arrangement der Zeichen für andere Fälle hat keine Schwierigkeit). Auf ähnliche Art $F$, $F^{\prime}$, $F^{\prime\prime}$. Durch $g$, $-g^{\prime}$, $g^{\prime\prime}$, $G$, $-G^{\prime}$, $G^{\prime\prime}$ bezeichnen wir die Flächen der Ausschnitte aus der ganzen Bahn, die diesen Dreiecken entsprechen, deren Zeichen wir denen von $f$, $-f^{\prime}$, $f^{\prime\prime}$, $F$, $-F^{\prime}$, $F^{\prime\prime}$ gleich voraussetzen. Es sind daher $g$, $g^{\prime}$, $g^{\prime\prime}$ und $G$, $G^{\prime}$, $G^{\prime\prime}$ den Zeitintervallen $\tau^{\prime\prime}-\tau^{\prime}$, $\tau-\tau^{\prime\prime}$, $\tau^{\prime}-\tau$ proportional.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{158}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 153}}\par\nobreak\smallskip
\indent Die Bahnen von $p$ und $P$ sind Kegelschnitte, deren halbe grosse Achsen wir mit $a$, $A$ bezeichnen. Die Excentricität der Bahn von $p$ machen wir $=e=\sin\varphi$ (für eine Ellipse); daher $a\cos\varphi^2=k$ der halbe Parameter wird. Länge der Sonnenferne von $p$ in der Bahn $=\pi$. Mittlere Länge $=m$ (daher $m^{\prime}$, $m^{\prime\prime}$, $M$, $M^{\prime}$, $M^{\prime\prime}$). Andere Zeichen sollen im Verfolg der Untersuchung selbst angezeigt werden.

\Needspace{6\baselineskip}
\begin{center}4.\end{center}
\par\indent Daraus, dass $p$, $p^{\prime}$, $p^{\prime\prime}$ mit $S$ in einer Ebene sind, folgt nach einem bekannten Lehrsatz
\[
0=xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z
\]
und hieraus, dass von folgenden neun Grössen
\[
\begin{array}{ccc}
y^{\prime}z^{\prime\prime}-y^{\prime\prime}z^{\prime}&y^{\prime\prime}z-yz^{\prime\prime}&yz^{\prime}-y^{\prime}z\\
z^{\prime}x^{\prime\prime}-z^{\prime\prime}x^{\prime}&z^{\prime\prime}x-zx^{\prime\prime}&zx^{\prime}-z^{\prime}x\\
x^{\prime}y^{\prime\prime}-x^{\prime\prime}y^{\prime}&x^{\prime\prime}y-xy^{\prime\prime}&xy^{\prime}-x^{\prime}y
\end{array}
\]
die drei obern den drei mittlern und den drei untern resp.\ proportional sind. Man wird sich leicht überzeugen,

I. Dass eben diesen Grössen auch $f$, $f^{\prime}$, $f^{\prime\prime}$ proportional sind, da die drei obern, mittlern, untern nur das doppelte Areal der Projection der Dreiecke, deren Inhalt $f$, $f^{\prime}$, $f^{\prime\prime}$ sind, auf die Fundamental-Ebenen $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$, vorstellen und sich also zu diesen verhalten wie die doppelten Cosinus der Neigung der Bahn von $p$ gegen jene Ebene zur Einheit (In einer vollständigen Abhandlung würden hier noch Erinnerungen wegen der Zeichen nöthig sein, die man aber auch durch blossen Calcul leicht umgehen kann).

II. Dass, wenn man die drei obern, die drei mittlern oder die untern mit $x$, $x^{\prime}$, $x^{\prime\prime}$. mit $y$, $y^{\prime}$, $y^{\prime\prime}$ oder mit $z$, $z^{\prime}$, $z^{\prime\prime}$ multiplicirt, die Summe der Producte $=0$ wird. Hieraus lässt sich leicht schliessen
\[
\begin{array}{r|c|l}
0=fx+f^{\prime}x^{\prime}+f^{\prime\prime}x^{\prime\prime}&\text{Durch ganz}&0=FX+F^{\prime}X^{\prime}+F^{\prime\prime}X^{\prime\prime}\\
0=fy+f^{\prime}y^{\prime}+f^{\prime\prime}y^{\prime\prime}&\text{analoge Schlüsse}&0=FY+F^{\prime}Y^{\prime}+F^{\prime\prime}Y^{\prime\prime}\\
0=fz+f^{\prime}z^{\prime}+f^{\prime\prime}z^{\prime\prime}&\text{hat man}&0=FZ+F^{\prime}Z^{\prime}+F^{\prime\prime}Z^{\prime\prime}
\end{array}
\]
\GaussVIGathering{VI.}{20}
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries #2}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{159}%
\makebox[12mm][l]{{\large\bfseries 154}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Hieraus lassen sich leicht folgende drei Gleichungen ableiten
\[
\begin{aligned}
&(F+F^{\prime\prime})(f\xi+f^{\prime}\xi^{\prime}+f^{\prime\prime}\xi^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(X-X^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]X^{\prime}\\
&(F+F^{\prime\prime})(f\eta+f^{\prime}\eta^{\prime}+f^{\prime\prime}\eta^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(Y-Y^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]Y^{\prime}\\
&(F+F^{\prime\prime})(f\zeta+f^{\prime}\zeta^{\prime}+f^{\prime\prime}\zeta^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(Z-Z^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]Z^{\prime}
\end{aligned}
\]

Aus diesen drei Gleichungen leiten wir vier andere ab, indem wir sie respective
\[
\begin{array}{c|c|c|c|l}
\text{zuerst mit}&\text{dann mit}&\text{dann mit}&\text{endlich mit}&\text{multipli-}\\
\eta\zeta^{\prime\prime}-\eta^{\prime\prime}\zeta&\eta Z^{\prime}-Y^{\prime}\zeta&\eta^{\prime}Z^{\prime}-Y^{\prime}\zeta^{\prime}&\eta^{\prime\prime}Z^{\prime}-Y^{\prime}\zeta^{\prime\prime}&\text{ciren und}\\
\zeta\xi^{\prime\prime}-\zeta^{\prime\prime}\xi&\zeta X^{\prime}-Z^{\prime}\xi&\zeta^{\prime}X^{\prime}-Z^{\prime}\xi^{\prime}&\zeta^{\prime\prime}X^{\prime}-Z^{\prime}\xi^{\prime\prime}&\text{d.\ Producte}\\
\xi\eta^{\prime\prime}-\xi^{\prime\prime}\eta&\xi Y^{\prime}-X^{\prime}\eta&\xi^{\prime}Y^{\prime}-X^{\prime}\eta^{\prime}&\xi^{\prime\prime}Y^{\prime}-X^{\prime}\eta^{\prime\prime}&\text{addiren.}
\end{array}
\]

Zur bequemen Übersicht bezeichnen wir die Summen der Producte, die entstehen
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{.8pt}
\begin{tabular}{c|c|c|c|c|c}
&&&&&\shortstack{nach d.\ Multi-\\plication dieser\\Factoren mit}\\\hline
&$*$&$*$&$\delta^{\prime}\delta D^{\prime}[\pi^{\prime}\pi P^{\prime}]$&$\delta^{\prime\prime}\delta D^{\prime}[\pi^{\prime\prime}\pi P^{\prime}]$&$\xi,\quad\eta,\quad\zeta$\\
$[\pi\pi^{\prime}\pi^{\prime\prime}]$&$\delta\delta^{\prime}\delta^{\prime\prime}\times[\pi\pi^{\prime}\pi^{\prime\prime}]$&$\delta\delta^{\prime}D^{\prime}[\pi\pi^{\prime}P^{\prime}]$&$*$&$\delta^{\prime\prime}\delta^{\prime}D^{\prime}[\pi^{\prime\prime}\pi^{\prime}P^{\prime}]$&$\xi^{\prime},\quad\eta^{\prime},\quad\zeta^{\prime}$\\
&$*$&$\delta\delta^{\prime\prime}D^{\prime}[\pi\pi^{\prime\prime}P^{\prime}]$&$\delta^{\prime}\delta^{\prime\prime}D^{\prime}[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]$&$*$&$\xi^{\prime\prime},\quad\eta^{\prime\prime},\quad\zeta^{\prime\prime}$\\
$[\pi P\pi^{\prime\prime}]$&$\delta D\delta^{\prime\prime}[\pi P\pi^{\prime\prime}]$&$\delta DD^{\prime}[\pi PP^{\prime}]$&$\delta^{\prime}DD^{\prime}[\pi^{\prime}PP^{\prime}]$&$\delta^{\prime\prime}DD^{\prime}[\pi^{\prime\prime}PP^{\prime}]$&$X,\quad Y,\quad Z$\\
$[\pi P^{\prime}\pi^{\prime\prime}]$&$\delta D^{\prime}\delta^{\prime\prime}[\pi P^{\prime}\pi^{\prime\prime}]$&$*$&$*$&$*$&$X^{\prime},\quad Y^{\prime},\quad Z^{\prime}$\\
&$\delta D^{\prime\prime}\delta^{\prime\prime}[\pi P^{\prime\prime}\pi^{\prime\prime}]$&$\delta D^{\prime\prime}D^{\prime}[\pi P^{\prime\prime}P^{\prime}]$&$\delta^{\prime}D^{\prime\prime}D^{\prime}[\pi^{\prime}P^{\prime\prime}P^{\prime}]$&$\delta^{\prime\prime}D^{\prime\prime}D^{\prime}[\pi^{\prime\prime}P^{\prime\prime}P^{\prime}]$&$X^{\prime\prime},\quad Y^{\prime\prime},\quad Z^{\prime\prime}$
\end{tabular}\endgroup\end{center}
Es ist klar, dass in die hier mit $*$ ausgefüllten Stellen $0$ kommen müsse, und dass alle durch eingeklammerte Zeichen angedeuteten Grössen \emph{gegeben} sind. Nemlich
\[
\begin{aligned}\relax
[\pi\pi^{\prime}\pi^{\prime\prime}]&=\operatorname{tang}\varbeta\sin(\lambda^{\prime}-\lambda^{\prime\prime})+\operatorname{tang}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-\lambda)+\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda-\lambda^{\prime})\\\relax
[\pi P\pi^{\prime\prime}]&=\operatorname{tang}\varbeta\sin(L-\lambda^{\prime\prime})+\operatorname{tang}B\sin(\lambda^{\prime\prime}-\lambda)+\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda-L)\\
&\text{u.\ s.\ w.}
\end{aligned}
\]

Es ist nicht nöthig alle 16 Gleichungen herzusetzen, da sie alle auf analoge Art aus der ersten abgeleitet werden können, indem man nur $\varbeta$ mit
\expandafter\def\csname HistoricalNoteText9\endcsname{Ich erlaube mir diesen leicht verständlichen Ausdruck der Kürze wegen. Der positive Pol von $\mathfrak{X}$ liegt auf der Seite dieser Ebene, wo die $x$ positiv gezählt werden u.\ s.\ f.}%
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{160}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 155}}\par\nobreak\medskip
\noindent $\varbeta^{\prime}$, $\varbeta^{\prime\prime}$, $B$, $B^{\prime}$, $B^{\prime\prime}$ und $\lambda$ mit $\lambda^{\prime}$, $\lambda^{\prime\prime}$, $L$, $L^{\prime}$, $L^{\prime\prime}$ vertauscht, wenn an der Stelle von $\pi$ resp.\ $\pi^{\prime}$, $\pi^{\prime\prime}$, $P$, $P^{\prime}$, $P^{\prime\prime}$ steht u.\ s.\ f.\ Zugleich sieht man, dass die 16 Grössen sich auf 12 reduciren, da
\[
\begin{aligned}
+[\pi P^{\prime}\pi^{\prime\prime}]&=-[\pi\pi^{\prime\prime}P^{\prime}]=+[\pi^{\prime\prime}\pi P^{\prime}]\\\relax
[\pi\pi^{\prime}P^{\prime}]&=-[\pi^{\prime}\pi P^{\prime}]\\\relax
[\pi^{\prime\prime}\pi^{\prime}P^{\prime}]&=-[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]
\end{aligned}
\]

Ferner erkennt man leicht, dass der Ausdruck $[\pi\pi^{\prime}\pi^{\prime\prime}]$, multiplicirt in das Product aus den drei Cosinussen der darin vorkommenden Breiten, der sechsfache Inhalt einer Pyramide ist, deren Spitze in den Mittelpunkt und die drei Winkelpunkte der Basis in die Oberfläche einer mit dem Halbmesser $1$ beschriebenen Kugel so fallen, dass sie den drei geocentrischen Örtern von $p$ entsprechen, und zwar wird jenes Zeichen den sechsfachen Werth positiv oder negativ angeben, je nachdem jene drei geocentrischen Örter auf der Sphäre in entgegengesetzter oder gleicher Ordnung (sens) liegen, wie die positiven\HistoricalNote{9} Pole der Ebenen $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ resp.\ Und ganz ähnliche Dinge drücken die übrigen Zeichen aus.

Auf diese Weise entspringen folgende vier Gleichungen:
\[
\begin{aligned}
1)\quad &(F+F^{\prime\prime})f^{\prime}\delta^{\prime}[\pi\pi^{\prime}\pi^{\prime\prime}]\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi P\pi^{\prime\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}\pi^{\prime\prime}])\\
&\qquad+(F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime})D^{\prime}[\pi P^{\prime}\pi^{\prime\prime}]\\
2)\quad &(F+F^{\prime\prime})(f^{\prime}\delta^{\prime}[\pi\pi^{\prime}P^{\prime}]+f^{\prime\prime}\delta^{\prime\prime}[\pi\pi^{\prime\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi PP^{\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}P^{\prime}])\\
3)\quad &(F+F^{\prime\prime})(f\delta[\pi^{\prime}\pi P^{\prime}]+f^{\prime\prime}\delta^{\prime\prime}[\pi^{\prime}\pi^{\prime\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi^{\prime}PP^{\prime}]-D^{\prime\prime}[\pi^{\prime}P^{\prime\prime}P^{\prime}])\\
4)\quad &(F+F^{\prime\prime})(f\delta[\pi^{\prime\prime}\pi P^{\prime}]+f^{\prime}\delta^{\prime}[\pi^{\prime\prime}\pi^{\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi^{\prime\prime}PP^{\prime}]-D^{\prime\prime}[\pi^{\prime\prime}P^{\prime\prime}P^{\prime}])
\end{aligned}
\]

\begin{center}5.\end{center}
Wir wollen nun diese vier Gleichungen, die streng richtig sind, näher betrachten, um darauf die erste Annäherung zu gründen. Betrachten wir die Zwischenzeiten als unendlich kleine Grössen der ersten Ordnung, so sind $f$, $f^{\prime}$, $f^{\prime\prime}$, $G$, $G^{\prime}$, $G^{\prime\prime}$ und alle eingeklammerte Grössen von derselben ersten Ordnung mit Ausnahme von $[\pi\pi^{\prime}\pi^{\prime\prime}]$, welches von der dritten Ordnung ist. Die Beweise, so wie die sich leicht darbietenden Bemerkungen über specielle Ausnah-\par
\GaussVIGathering{}{20\textsuperscript{*}}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{161}%
\makebox[12mm][l]{{\large\bfseries 156}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent men, übergehe ich. Müsste man die Neigung der Bahnen von $p$ und $P$ gegen einander als Grössen der ersten Ordnung betrachten, so würden alle eingeklammerten Grössen eine Ordnung höher stehen. Ferner ist
\[
Ff^{\prime\prime}-F^{\prime\prime}f=\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}Gg^{\prime\prime}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg G^{\prime\prime}g
\]
oder (weil $Gg^{\prime\prime}=G^{\prime\prime}g$)
\[
=\left(\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg\right)Gg^{\prime\prime}
\]
Nun ist $G-F$ eine Grösse der dritten Ordnung, daher $1-\frac FG$ eine der zweiten u.\ s.\ w.\ und folglich auch $\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg$ eine der zweiten und mithin $Ff^{\prime\prime}-F^{\prime\prime}f$ von der vierten (es würde sogar von der fünften sein, wenn $\tau^{\prime}$ mitten zwischen $\tau$ und $\tau^{\prime\prime}$ fiele). Was daher oben in der zweiten, dritten und vierten Gleichung rechts steht, ist von der fünften Ordnung, von dem, was links steht, ist sowohl der erste als der zweite Theil von der dritten, man kann also zur ersten Annäherung setzen
\[
\begin{array}{ll}
\text{aus 2)}&f^{\prime}\delta^{\prime}[\pi\pi^{\prime}P^{\prime}]=-f^{\prime\prime}\delta^{\prime\prime}[\pi\pi^{\prime\prime}P^{\prime}]\\
\text{aus 4)}&f\delta[\pi\pi^{\prime\prime}P^{\prime}]=-f^{\prime}\delta^{\prime}[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]
\end{array}
\]
Was aus 3) folgt, ist mit diesen Resultaten identisch. Zur fernern Abkürzung können wir hier noch $\frac fg=\frac{f^{\prime\prime}}{g^{\prime\prime}}$ setzen, welche Grössen beide von der Einheit nur um die zweite Ordnung, und eben so viel von einander verschieden sind (fällt $\tau^{\prime}$ mitten zwischen $\tau$ und $\tau^{\prime\prime}$, so ist die Differenz nur von der dritten). Da nun: $g:-g^{\prime}:g^{\prime\prime}=\tau^{\prime\prime}-\tau^{\prime}:\tau^{\prime\prime}-\tau:\tau^{\prime}-\tau$, so wird
\[
\begin{aligned}
5)\qquad\delta&=\frac gf.\frac{f^{\prime}}{g^{\prime}}.\frac{\tau^{\prime\prime}-\tau}{\tau^{\prime\prime}-\tau^{\prime}}.\frac{[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]}{[\pi\pi^{\prime\prime}P^{\prime}]}.\delta^{\prime}\\
6)\qquad\delta^{\prime\prime}&=\frac{g^{\prime\prime}}{f^{\prime\prime}}.\frac{f^{\prime}}{g^{\prime}}.\frac{\tau^{\prime\prime}-\tau}{\tau^{\prime}-\tau}.\frac{[\pi\pi^{\prime}P^{\prime}]}{[\pi\pi^{\prime\prime}P^{\prime}]}.\delta^{\prime}
\end{aligned}
\]

Diese Formeln geben $\delta$ und $\delta^{\prime\prime}$ aus $\delta^{\prime}$ bis auf die zweite Ordnung richtig inclusive, wenn $\tau^{\prime}$ mitten zwischen $\tau$ und $\tau^{\prime\prime}$ liegt, sonst exclusive. Im letzten Falle kann man $\frac{f^{\prime}}{g^{\prime}}=1$ setzen, da der Unterschied nur von der zweiten Ordnung ist; im ersten hingegen ist es der Mühe nicht unwerth
\[
f^{\prime}=g^{\prime}+\tfrac43(f+f^{\prime}+f^{\prime\prime})\quad\text{oder}\quad\frac{f^{\prime}}{g^{\prime}}=1+\tfrac43\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}
\]
zu setzen, welches bald wird näher bestimmt werden und um 1 Ordnung genauer ist (Man sieht leicht, dass $f+f^{\prime}+f^{\prime\prime}$ dem Dreiecke zwischen den drei Örtern
\par\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries #2}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{162}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 157}}\par\nobreak\smallskip
\expandafter\def\csname HistoricalNoteText10\endcsname{Abhandlung über die leichteste Methode u.\ s.\ w.\ S.\ 45.}%
\noindent $p$, $p^{\prime}$, $p^{\prime\prime}$ gleich ist, also nach einer bekannten Annäherung $=\frac34\times$ Abschnitt der krummen Fläche zwischen der Sehne $pp^{\prime\prime}$ und dem Bogen). Übrigens folgt aus obigen Formeln
\[
\frac{\delta^{\prime\prime}}{\delta}=\frac{[\pi\pi^{\prime}P^{\prime}]}{[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]}.\frac{\tau^{\prime\prime}-\tau^{\prime}}{\tau^{\prime}-\tau}
\]
welches, wenn man für $\mathfrak{Z}$ die Ekliptik annimmt oder $B$, $B^{\prime}$, $B^{\prime\prime}=0$ setzt, sich in
\[
\frac{\delta^{\prime\prime}}{\delta}=\frac{\operatorname{tang}\varbeta\sin(\lambda^{\prime}-L^{\prime})-\operatorname{tang}\varbeta^{\prime}\sin(\lambda-L^{\prime})}{\operatorname{tang}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-L^{\prime})-\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda^{\prime}-L^{\prime})}.\frac{\tau^{\prime\prime}-\tau^{\prime}}{\tau^{\prime}-\tau}
\]
d.\ i.\ in die bekannte \textsc{Olbers}sche Formel\HistoricalNote{10} verwandelt.

\Needspace{6\baselineskip}
\begin{center}6.\end{center}
\par\indent Nachdem wir aus den Formeln 2.\ 3.\ 4.\ geschmeidige Näherungen abgeleitet haben, nehmen wir auf ähnliche Weise die erste vor. Bekanntlich ist
\[
\begin{aligned}
\frac1r&=\frac1k(1-e\cos(v-\pi))\\
\frac1{r^{\prime}}&=\frac1k(1-e\cos(v^{\prime}-\pi))\\
\frac1{r^{\prime\prime}}&=\frac1k(1-e\cos(v^{\prime\prime}-\pi))
\end{aligned}
\]

Hieraus folgt, wenn man mit $\sin(v^{\prime\prime}-v^{\prime})$, $\sin(v-v^{\prime\prime})$, $\sin(v^{\prime}-v)$ multiplicirt und addirt:
\[
\begin{aligned}
\frac{f+f^{\prime}+f^{\prime\prime}}{rr^{\prime}r^{\prime\prime}}&=\frac1k(\sin(v^{\prime\prime}-v^{\prime})+\sin(v-v^{\prime\prime})+\sin(v^{\prime}-v))\\
&=-\frac4k\sin\tfrac12(v^{\prime\prime}-v^{\prime})\sin\tfrac12(v-v^{\prime\prime})\sin\tfrac12(v^{\prime}-v)
\end{aligned}
\]
oder
\[
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}=-\frac{2r^{\prime}}k.\frac{\sin\tfrac12(v^{\prime\prime}-v^{\prime})\sin\tfrac12(v^{\prime}-v)}{\cos\tfrac12(v^{\prime\prime}-v)}
\]
Nach einem bekannten Lehrsatze aus der theorischen Astronomie ist
\[
\frac{\text{Beschriebener Raum}}{\text{Mittlere Bewegung}}=\frac{a^{\frac32}.\BareRoot{k}}2
\]
Mithin
\[
k=\frac{4gg^{\prime\prime}}{a^3(m^{\prime}-m)(m^{\prime\prime}-m^{\prime})}=\frac{4gg^{\prime\prime}}{A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}
\]
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{163}%
\makebox[12mm][l]{{\large\bfseries 158}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\begingroup\fontsize{10.65}{12}\selectfont
\abovedisplayskip=6pt\belowdisplayskip=6pt
\abovedisplayshortskip=3pt\belowdisplayshortskip=4pt
\expandafter\def\csname HistoricalNoteText11\endcsname{Hier ist nemlich wirkliche Subtraction, da $[\pi P\pi^{\prime\prime}]$, $[\pi P^{\prime\prime}\pi^{\prime\prime}]$ einerlei Zeichen haben; dies ist bei den Coëfficienten von $Ff^{\prime\prime}-F^{\prime\prime}f$ in den Gleichungen 2.\ 3.\ 4.\ nicht der Fall, sondern die Theile werden da eigentlich addirt. Eine tiefere Untersuchung wäre hier zu weitläuftig.}%
\noindent Also
\[
\begin{aligned}
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}&=-\frac{A^3(M^{\prime}-M)(M^{\prime\prime}-M)}{2\cos^2\tfrac12(v^{\prime\prime}-v)}.\frac1{r^{\prime3}}.\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}\\&\quad.\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g}.\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime\prime}}\\
\frac{f+f^{\prime}+f^{\prime\prime}}{g^{\prime}}&=-\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g}.\frac{rr^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v)}{g^{\prime}}.\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime\prime}}\\&\quad.\frac{A^3(M^{\prime}-M)(M^{\prime\prime}-M)}{2r^{\prime3}}.\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}
\end{aligned}
\]
Man folgert hieraus leicht, da
\[
\frac1{\cos\tfrac12(v^{\prime\prime}-v)},\qquad\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g},\qquad\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime}}
\]
und, wenn entweder $\tau^{\prime}$ in die Mitte von $\tau$ und $\tau^{\prime\prime}$ fällt oder man den Unterschied der Bahn des $p$ vom Kreise als von der ersten Ordnung betrachten kann, auch $\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}$ von der Einheit nur um Grössen der zweiten Ordnung abweichen, dass man näherungsweise setzen dürfe
\[
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}=-\frac{A^3}{2r^{\prime3}}(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})
\]
Auf gleiche Weise ist näherungsweise
\[
\frac{F+F^{\prime}+F^{\prime\prime}}{F^{\prime}}=-\frac{A^3}{2R^{\prime3}}(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})
\]

Die letztere Grösse kann man, wenn man will, auch genau berechnen, da alles dazu gegeben ist. Beide sind von der zweiten Ordnung und bis auf die vierte excl.\ bestimmt. — Wir haben also
\[
\begin{aligned}
F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}&=F^{\prime}(f+f^{\prime}+f^{\prime\prime})-(F+F^{\prime}+F^{\prime\prime})f^{\prime}\\
&=F^{\prime}f^{\prime}\tfrac12A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})\left(\frac1{R^{\prime3}}-\frac1{r^{\prime3}}\right)
\end{aligned}
\]
Grösse der vierten Ordnung bis auf die sechste excl.\ bestimmt. In der Gleichung 1 oben, ist der Theil linker Hand von der fünften Ordnung; von dem Theile rechter Hand ist das erste Glied von der sechsten oder siebten Ordnung, nemlich $Ff^{\prime\prime}-F^{\prime\prime}f$ ist von der vierten oder fünften und $D[\pi P\pi^{\prime\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}\pi^{\prime\prime}]$ ist von der zweiten\HistoricalNote{11}, das zweite von der fünften, wir lassen also jenes weg und bekommen dadurch
\[
\makebox[\displaywidth][l]{%
  \rlap{7)}%
  \makebox[\displaywidth][c]{$\displaystyle \frac{[\pi\pi^{\prime}\pi^{\prime\prime}]}{[\pi P^{\prime}\pi^{\prime\prime}]}.\frac2{A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}=\left(\frac1{R^{\prime3}}-\frac1{r^{\prime3}}\right)\frac R{\delta^{\prime}}$}%
}
\]
\par\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{164}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 159}}\par\nobreak\smallskip
\begingroup\fontsize{10.65}{12}\selectfont
\abovedisplayskip=6pt\belowdisplayskip=6pt
\abovedisplayshortskip=3pt\belowdisplayshortskip=4pt
\noindent bis auf Grössen der zweiten excl.\ richtig, wenn $\tau^{\prime}$ zwischen $\tau$ und $\tau^{\prime\prime}$ in die Mitte fällt; sonst nur um Grössen der ersten unrichtig. Diese Formel, welche folgende Gestalt erhält, wenn wir für $\mathfrak{Z}$ die Ekliptik nehmen, ist der wichtigste Theil der ganzen Methode und ihre erste Grundlage.
\[
\begin{aligned}
\left\{1-\left(\frac{R^{\prime}}{r^{\prime}}\right)^3\right\}.\frac{R^{\prime}}{\delta^{\prime}}&=\frac2{A^3.(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}\\
&\quad.\frac{\operatorname{tg}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-\lambda)-\operatorname{tg}\varbeta\sin(\lambda^{\prime\prime}-\lambda^{\prime})-\operatorname{tg}\varbeta^{\prime\prime}\sin(\lambda^{\prime}-\lambda)}{\operatorname{tg}\varbeta\sin(L^{\prime}-\lambda^{\prime\prime})-\operatorname{tg}\varbeta^{\prime\prime}\sin(L^{\prime}-\lambda)}
\end{aligned}
\]
$L^{\prime}$ ist Länge der Sonne $+180^{0}$.

Da das, was hier rechts steht, gegeben ist, so sieht man, dass aus der Verbindung dieser Gleichung mit folgender
\[
\frac{\frac{R^{\prime}}{\delta^{\prime}}}{\frac{R^{\prime}}{r^{\prime}}}=\BareRoot{(1+\operatorname{tang}\varbeta^{\prime2}+\frac{R^{\prime}R^{\prime}}{\delta^{\prime}\delta^{\prime}}+2\frac{R^{\prime}}{\delta^{\prime}}\cos(\lambda^{\prime}-L^{\prime}))}
\]
sich $r^{\prime}$ leicht finden lassen wird. Die indirecte Methode ist hier bei weitem die bequemste, man kommt nach wenigen Versuchen, wofür sich leicht zweckmässige Vorschriften geben lassen, sehr schnell zum Ziele. Man wird dabei auch allemal sehen können, ob es mehr als einen Werth für $r^{\prime}$ gibt, also mehr als eine Bahn, wodurch die Beobachtungen dargestellt werden, welches allerdings zuweilen der Fall sein kann. —

Sonst ist noch zu bemerken, dass eigentlich hiebei die Längen nicht von den beweglichen Äquinoctial-Punkten, sondern von einem festen Punkte an gezählt werden müssen; in der Anwendung ist indess der Unterschied von keiner Bedeutung. Drückt man die Zeit in Tagen aus, so hat man
\[
\log(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})=\log(\tau^{\prime}-\tau)+\log(\tau^{\prime\prime}-\tau^{\prime})+6.4711352(-10)
\]
($M$ etc.\ müssen nemlich nicht in Graden, sondern in Theilen des Halbmessers ausgedrückt werden).

Hat man $\delta^{\prime}$ und $r^{\prime}$, so lässt sich auch $\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}$ und sonach auch $\delta$ und $\delta^{\prime\prime}$ bestimmen. Übrigens lassen sich aus der Betrachtung der Formel 7) noch andere interessante Folgerungen ableiten, die hier übergangen werden müssen.

\Needspace{7\baselineskip}
\begin{center}
\textbf{Zweites Moment.}\par
\emph{Genäherte Bestimmung der Elemente.}\par
7.
\end{center}
\par\indent Die mittlere Beobachtung für die Zeit $\tau^{\prime}$ lassen wir nun ganz weg und gebrauchen dafür die Abstände $\delta$, $\delta^{\prime\prime}$, die im vorigen Moment näherungsweise be-\par
\par\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{165}%
\makebox[12mm][l]{{\large\bfseries 160}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent stimmt sind. Es ist klar, dass daraus nunmehr die heliocentrischen Längen, Breiten und Abstände abgeleitet werden können; hieraus die Länge des $\AscendingNode$ und Neigung der Bahn und die Längen in der Bahn. Es bleibt also noch das Problem übrig
\begin{center}
\begin{tabular}{@{}l@{\enspace}r@{\enspace}l@{}}
Aus zwei Längen in der Bahn & $.\quad.$ & $v,\ v^{\prime\prime}$\\
\quad den Abständen von der Sonne & $.$ & $r,\ r^{\prime\prime}$\\
\quad den zugehörigen Zeiten & $.\quad.\quad.$ & $\tau,\ \tau^{\prime\prime}$
\end{tabular}
\end{center}
die übrigen Elemente zu bestimmen; nemlich $a$, $e$, $\pi$ und die Epoche. Da die Relationen dieser Grössen zu den gegebenen transcendent sind, so muss man sich hier wieder an indirecte Methoden halten. Wir wollen hier drei betrachten.

\Needspace{7\baselineskip}
\par\medskip\noindent\hspace*{1.5em}\emph{Erste Methode.}\par\nobreak
\indent Wenn man $\pi$ als gegeben voraussetzt.\par
\indent Man setze
\[
\frac{r^{\prime\prime}+r}{r^{\prime\prime}-r}\operatorname{tang}\tfrac12(v^{\prime\prime}-v)=\operatorname{tang}\zeta
\]
so ist
\[
e=\frac{\cos\zeta}{\cos\tfrac12(v^{\prime\prime}-v)\cos[\pi-\tfrac12(v+v^{\prime\prime})-\zeta]}
\]
Am rathsamsten ist es, sodann $k$ auf doppelte Art zu berechnen
\[
k=r[1-e\cos(v-\pi)]=r^{\prime\prime}[1-e\cos(v^{\prime\prime}-\pi)]
\]
welches auch zur Prüfung der Rechnung dient. Setzt man $e=\sin\varphi$, so ist $a=\frac{k}{\cos\varphi^2}$. Aus den wahren Anomalien kann man sodann entweder nach den gewöhnlichen oder bequemer nach indirecten Methoden die excentrischen und mittlern Anomalien und Längen berechnen; hieraus und aus der durch $a$ gegebenen mittlern Bewegung erhält man eine doppelte Bestimmung der mittlern Länge für eine beliebige Epoche. Stimmen beide überein, so hat man den richtigen Werth von $\pi$ getroffen; wo nicht, so muss man mit einem etwas geänderten Werthe von $\pi$ die Rechnung wiederholen und den wahren durch Interpolation finden. ‘Rathsam ist es hiebei, die übrigen Elemente \emph{nicht} durch Interpolation, sondern durch neue Rechnung aus den corrigirten Werthen von $\pi$ zu suchen, und nicht eher aufzuhören, bis die beiden Werthe für die Epoche vollkommen übereinstimmen.’
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{166}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 161}}\par\nobreak\smallskip
\noindent\hspace*{1.5em}\emph{Zweite Methode.}\par\nobreak
\indent Wenn man $e$ voraussetzt.\par
\indent Hier ist die Rechnung ganz dieselbe, nur muss man, da hier $\pi$ durch die Gleichung
\[
\cos[\pi-\tfrac12(v+v^{\prime\prime})-\zeta]=\frac{\cos\zeta}{e\cos\tfrac12(v^{\prime\prime}-v)}
\]
gesucht werden muss, den wahren Werth schon beiläufig kennen, weil dem Cosinus zwei verschiedene Werthe zugehören.

Übrigens ist I der II vorzuziehen, und überhaupt sind beide Methoden nur dann zweckmässig, wenn der durchlaufene Bogen schon sehr gross ist, und man die Elemente schon beinahe kennt. Bei den ersten Annäherungen aus einer kurzen Reihe von Beobachtungen hält man sich allemal an folgende

\Needspace{8\baselineskip}
\par\medskip\noindent\hspace*{1.5em}\emph{Dritte Methode.}\par\nobreak
\indent Wenn $k$ vorausgesetzt wird.\par
\indent Man hat hier
\[
\begin{aligned}
\frac{\frac1{r^{\prime\prime}}-\frac1r}{2\sin\tfrac12(v^{\prime\prime}-v)}&=\frac ek\sin(\tfrac12(v+v^{\prime\prime})-\pi)\\
\frac{\frac2k-\frac1{r^{\prime\prime}}-\frac1r}{2\cos\tfrac12(v^{\prime\prime}-v)}&=\frac ek\cos(\tfrac12(v+v^{\prime\prime})-\pi)
\end{aligned}
\]
Die Division gibt also $\operatorname{tang}[\tfrac12(v+v^{\prime\prime})-\pi]$, hieraus $\pi$, und darnach aus einer von beiden Gleichungen $e$. Das übrige ist ganz wie bei den vorhergehenden Methoden.

Der Vorzug dieser dritten Methode besteht darin, dass man für $k$ sogleich einen sehr genäherten Werth finden kann, wenn der Bogen $v^{\prime\prime}-v$ nicht zu gross ist. Es ist nemlich der Ausschnitt zwischen den beiden Radiis Vectoribus d.\ i.
\[
g^{\prime}=\frac{a^{\frac32}\BareRoot{k}}2(m^{\prime\prime}-m)=\tfrac12A^{\frac32}(M^{\prime\prime}-M)\BareRoot{k}
\]
Nun ist $2g^{\prime}=\int rr\,\mathrm{d}w$ von $w=v$ bis $w=v^{\prime\prime}$.

Nun ist aber nach der bekannten \textsc{Cotes}ischen Näherungs-Integrations-Formel $\int\varphi w.\mathrm{d}w$ von $w=v$ bis $w=v^{\prime\prime}$
\[
=(\tfrac12\varphi v+\tfrac12\varphi v^{\prime\prime})(v^{\prime\prime}-v)
\]
\GaussVIGathering{VI.}{21}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{167}%
\makebox[12mm][l]{{\large\bfseries 162}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\noindent und noch genauer
\[
=(\tfrac16\varphi v+\tfrac23\varphi\tfrac12(v+v^{\prime\prime})+\tfrac16\varphi v^{\prime\prime})(v^{\prime\prime}-v)
\]
noch genauer
\[
=(\tfrac18\varphi v+\tfrac38\varphi(\tfrac23v+\tfrac13v^{\prime\prime})+\tfrac38\varphi(\tfrac13v+\tfrac23v^{\prime\prime})+\tfrac18\varphi v^{\prime\prime})(v^{\prime\prime}-v)\quad\text{u.\ s.\ w.}
\]
Es ist aber allemal hinreichend bei den ersten beiden stehen zu bleiben.

Nach der ersten hat man also
\[
2g^{\prime}=\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})(v^{\prime\prime}-v)\quad\text{und}\quad\BareRoot{k}=\frac{\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})}{A^{\frac32}}.\frac{v^{\prime\prime}-v}{M^{\prime\prime}-M}
\]
$A$ macht man gewöhnlich $=1$; $v^{\prime\prime}-v$ und $M^{\prime\prime}-M$ werden in Secunden ausgedrückt, so ist $\log(M^{\prime\prime}-M)=\log(\tau^{\prime\prime}-\tau)+3.5500073$. Zur Abkürzung der Rechnung macht man $\frac{r^{\prime}}r=\operatorname{tang}(45^{0}\pm\psi)$, wodurch $\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})=\frac1{\cos2\psi}$.

Nach der zweiten Integrations-Formel setze man den Radius Vector, der der Länge $\tfrac12(v^{\prime\prime}+v)$ zugehört, $=r^*$, so ist
\[
\frac1{r^*}=\tfrac12\left(\frac1r+\frac1{r^{\prime\prime}}\right)+\left[\tfrac12\left(\frac1r+\frac1{r^{\prime\prime}}\right)-\frac1k\right]\frac{2\sin\tfrac14(v^{\prime\prime}-v)^2}{\cos\tfrac12(v^{\prime\prime}-v)}
\]
Hienach kann man $r^*$ vermittelst des ersten Werthes von $k$ bestimmen. Sodann ist
\[
2g^{\prime}=\tfrac16(rr+r^{\prime\prime}r^{\prime\prime})+\tfrac23r^*r^*
\]
also der neue Werth von $k$
\[
=k\left\{1+\frac{\tfrac23(r^*r^*-\tfrac12(rr+r^{\prime\prime}r^{\prime\prime}))}{rr+r^{\prime\prime}r^{\prime\prime}}\right\}^2
\]

In der Ausübung ist es gewöhnlich genau genug und bequemer, den Logarithmen des neuen Werthes von $k$ dadurch zu suchen, dass man den Logarithmen des ersten um $\tfrac43\log\frac{r^*r^*}{\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})}$ vermehrt. Will man mit diesem neuen Werthe von $k$ den Werth von $\frac1{r^*}$ nach obiger Formel nochmals genauer bestimmen und darnach den Werth von $k$ abermals berichtigen, so werden fast immer die zuletzt entspringenden zweifachen Bestimmungen der Epoche so gut übereinstimmen, dass gar keine neue Voraussetzung nöthig sein wird. Bei der $\Ceres$ und $\Pallas$ stimmten sie, da $\tau^{\prime\prime}-\tau$ doch 41 und 42 Tage war, immer auf ein paar Hunderttheile von Secunden.
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{168}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.4}{9.2}\selectfont\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 163}}\par\nobreak\smallskip
\begin{center}
\emph{Verbesserungs-Methoden.}\par
8.
\end{center}
\par\indent Berechnet man nach den durch die vorhergehenden Methoden gefundenen genäherten Elementen den Ort für die Zeit $\tau^{\prime}$, und findet man denselben mit der Beobachtung übereinstimmend, so ist die Arbeit vollendet. Gewöhnlich wird die Übereinstimmung sehr gross sein (oft betrug der Unterschied bei meinen Rechnungen nur wenige Secunden), aber doch selten vollkommen, theils weil zum Theil nur genäherte Voraussetzungen zum Grunde liegen, theils \emph{weil selbst die Sonnen-Örter, die man dabei gebraucht, nicht elliptisch sind, sondern die kleinen Störungen mit einschliessen.} Man könnte nun zwar für die oben weggelassenen kleinen Grössen höherer Ordnungen aus den genäherten Elementen die Werthe sehr nahe bestimmen, und so die obigen Formeln und die Werthe von $\delta$, $\delta^{\prime\prime}$ darnach verbessern; allein ich bin der Meinung, dass diese Rechnung weit beschwerlicher sein würde, als eine von den folgenden Methoden.

Die allerleichteste erste Verbesserungs-Methode, auf die ich erst bei Veranlassung der $\Pallas$ verfiel, und die ich dabei, da die Zwischenzeiten noch kurz waren, mit dem glücklichsten Erfolg angewandt habe, ist folgende.

Gesetzt nach den genäherten Elementen, \emph{die auf obige Weise gefunden waren}, sei der berechnete Ort für die Zeit $\tau$ in Länge $=\lambda^{\prime}+\mathfrak{L}$, in Breite $=\varbeta^{\prime}+\mathfrak{B}$, da der beobachtete $\lambda^{\prime}$ und $\varbeta^{\prime}$ ist, so dass durch Conspiration aller kleinen Unrichtigkeiten in den Voraussetzungen die Länge um $\mathfrak{L}$, die Breite um $\mathfrak{B}$ zu gross ausfällt; so berechne man ganz von neuem und \emph{ganz auf dieselbe Art} die Bahn, indem man die Beobachtungen
\[
\begin{array}{ccc}
\lambda,&\lambda^{\prime}-\mathfrak{L},&\lambda^{\prime\prime}\\
\varbeta,&\varbeta^{\prime}-\mathfrak{B},&\varbeta^{\prime\prime}
\end{array}
\]
zum Grunde legt. Der Erfolg wird sein, dass der nach den daraus folgenden neuen Elementen berechnete Ort von $\lambda^{\prime}$, $\varbeta^{\prime}$ so wenig verschieden ist (bei meinen Erfahrungen nur in Theilen von Secunden), dass es keiner andern Verbesserung bedarf.

\Needspace{5\baselineskip}
\begin{center}9.\end{center}
\par\indent Das so eben angezeigte Verfahren gilt nur für den Fall, da man die Bahnbestimmung auf \emph{dieselben} Beobachtungen gründen will, die man zur ersten An-\par
\GaussVIGathering{}{21\textsuperscript{*}}
\clearpage
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{169}%
\makebox[12mm][l]{{\large\bfseries 164}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{7.5}{9}\selectfont\bfseries SUMMARISCHE ÜBERSICHT DER ZUR BESTIMMUNG DER BAHNEN\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\expandafter\def\csname HistoricalNoteText12\endcsname{V.\ Theoria motus corporum coelest.\ art.\ 83.}%
\noindent näherung angewandt hat. Wenn man aber nachher die Verbesserung der Elemente durch lauter oder zum Theil andere Beobachtungen sucht, so habe ich nach mancherlei andern Proben folgende zwei Methoden am brauchbarsten gefunden.

I. Man berechnet aus den zwei äussern geocentrischen Örtern die heliocentrischen nach 3 Hypothesen, indem man zuerst die genäherten Abstände für diese Beobachtungen voraussetzt, und nachher erst den einen, dann den andern ein wenig ändert. Nach den in allen 3 Hypothesen gefundenen Elementen berechnet man den Ort für die mittlere Beobachtung, den man mit dem beobachteten vergleicht. Durch Interpolation findet man sodann die corrigirten Abstände, und wenn man will, auch die corrigirten Elemente, doch ist es besser die Mühe nicht zu scheuen, diese durch besondere Rechnung aus den neuen Abständen zu berechnen, zumal wenn die Änderungen der Elemente noch sehr stark sind.

II\textsuperscript{a}. Man bedient sich ganz desselben Verfahrens, nur mit dem Unterschiede, dass man statt der genäherten Abstände in den äussern Beobachtungen die genäherte Bestimmung der Neigung und des $\AscendingNode$ gebraucht, und jede von diesen etwas ändert.

II\textsuperscript{b}. Man berechnet theils mit den genäherten theils mit etwas geänderten Bestimmungen der Neigung und des $\AscendingNode$ aus allen drei geocentrischen Örtern die heliocentrischen; aus den zwei äussern heliocentrischen die Elemente und aus diesen den mittlern heliocentrischen, den man mit dem aus dem beobachteten geocentrisch abgeleiteten vergleicht und dann die verbesserte Neigung und $\AscendingNode$ durch Interpolation sucht u.\ s.\ w.

Man könnte auch in II\textsuperscript{b} aus den \emph{drei heliocentrischen} Örtern nach bekannten Formeln die Ellipse bestimmen, ohne die Zeiten mit anzuwenden; aus den Dimensionen der Ellipse die 2 Zwischenzeiten berechnen und mit den wahren vergleichen und dann eben so wie vorher die corrigirte Neigung und $\AscendingNode$ durch Interpolation suchen. Allein dies Verfahren habe ich nach meiner Erfahrung verwerfen müssen. Man würde auf diesem Wege nur nach wiederholten Operationen mit weit mehr Mühe zu einer genauen Darstellung der Beobachtungen gelangen. Die Ursachen davon hier ausführlich zu untersuchen, würde zu weitläufig sein\HistoricalNote{12}. Ich bemerke daher nur, dass man auf diese Art die zweiten Dif-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{170}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DER BEIDEN NEUEN PLANETEN ANGEWANDTEN METHODEN.\par}%
\makebox[12mm][r]{{\large\bfseries 165}}\par\nobreak\medskip
\noindent ferentiale, von denen man sich gerade durch die im 5.\ und 6.\ Artikel ausgeführten Kunstgriffe losgemacht hat, wieder herbeiführt, und dass diese delicaten zweiten Differentiale durch eine nicht grosse Veränderung der Neigung und des $\AscendingNode$ \emph{ganz enorm} entstellt werden können. zumal wenn die Excentricität nicht gross ist. Es kann hier leicht kommen, dass ein paar Minuten Änderung im $\AscendingNode$ oder der Neigung eine Ellipse hervorbringen kann, die mit der vorhergehenden fast gar keine Ähnlichkeit hat, daher denn begreiflich der Interpolation nicht mehr getraut werden kann. Dies ist nicht der Fall bei unsern Methoden, wo immer nur zwei Beobachtungen zum Grunde gelegt werden. \emph{Sapienti sat.} — Nach meinen wiederholten Erfahrungen finde ich die Methode I am allerzweckmässigsten und allgemeinsten.

Übrigens gelten alle diese Methoden nur, so lange der Bogen noch mässig gross ist. Hat man schon Beobachtungen von 1 oder mehrern Jahren, so werden wieder andere nöthig sein, über die ich mich hier nicht weitläufig ausbreiten kann. In diesem Falle ist es im Allgemeinen nicht anzurathen, die Elemente auf drei vollständige Beobachtungen zu gründen, sondern es ist weit angemessener vier Längen und zwei Breiten zu gebrauchen. — Umfassen die Beobachtungen schon \emph{mehrere} Jahre, und sind die Elemente schon \emph{bis auf Kleinigkeiten} bestimmt, so halte ich den Gebrauch der Differential-Änderungen, wobei man eine beliebige Zahl von Beobachtungen zum Grunde legen kann, für das beste Mittel.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\par\clearpage
\endgroup
\thispagestyle{empty}
\SourceLeaf{171}%
\vspace*{2\baselineskip}
\pdfbookmark[1]{Tafel für die Mittags-Verbesserung}{orig-mittags1811}
\fancyhead[L]{\small TAFEL FÜR DIE MITTAGS-VERBESSERUNG}
\begin{center}\large TAFEL FÜR DIE MITTAGS-VERBESSERUNG.\end{center}
\begin{center}\parbox{.78\linewidth}{\centering\fontsize{8.2}{10.2}\selectfont\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. April 1811.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{flushright}Göttingen, im März 1811,\end{flushright}
\par\indent Die schönen Tafeln für die Mittags-Verbesserung, welche Herr \textsc{von Zach} im \emph{Januar-Heft der Monatl.\ Corresp.} mitgetheilt hat, veranlassen mich, Ihnen ähnliche Tafeln, so wie ich sie schon vor einiger Zeit zu meinem eignen Gebrauche berechnet hatte, hier mitzutheilen. Ich selbst hatte die meinigen nur von 5 zu 5 Minuten, und von 0 bis 3 Stunden halbe Zwischenzeit berechnet, da ich sehr selten correspondirende Höhen in grössern Zwischenzeiten nehme; allein ein geschickter Zuhörer von mir, Herr \textsc{Gerling}, der sich mit glücklichem Erfolg mit Astronomie beschäftigt, hat sie mit grosser Sorgfalt zehnmal so weit ausgedehnt. Herr v.\ \textsc{Zach} scheint seinen Hülfswinkel deswegen eingeführt zu haben, weil die Logarithmen ihrer Tangenten, die man eigentlich nur braucht, oder vielmehr der Logarithmus der Tangente des einen, bei 6 Stunden halber Zwischenzeit sich zu stark ändert. Allein wenn man nur auf die am häufigsten vorkommenden Fälle sehen will, so lassen sich die Tafeln zum Gebrauch noch geschmeidiger einrichten, wenn man die Hülfswinkel weg lässt, und lieber statt Länge der Sonne die Declination und deren Änderung beibehält, da man diese eben so leicht als jene aus den Ephemeriden entlehnt. Ich bediene mich also des folgenden Verfahrens.
\par\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\ifdefined\GaussVIMittagsFrameBox\else\newsavebox{\GaussVIMittagsFrameBox}\fi
\ifcsname GaussVIMittagsFrame\endcsname\expandafter\renewenvironment\else\expandafter\newenvironment\fi{GaussVIMittagsFrame}{%
  \par\noindent
  \begin{lrbox}{\GaussVIMittagsFrameBox}%
  \begin{minipage}{\dimexpr\linewidth-20pt\relax}%
  \centering
  \vspace*{9pt}%
  {\large\itshape Tafel für die Mittags-Verbesserung.\par}
  \smallskip
  {\large Argument: Halbe Zwischenzeit.\par}
  \smallskip
}{%
  \par\vspace*{17pt}%
  \end{minipage}%
  \end{lrbox}%
  {\setlength{\fboxrule}{1.8pt}\setlength{\fboxsep}{1.2pt}%
  \makebox[\linewidth][c]{\fbox{%
    \setlength{\fboxrule}{.4pt}\setlength{\fboxsep}{6pt}%
    \fbox{\usebox{\GaussVIMittagsFrameBox}}}}}%
  \par
}
\thispagestyle{empty}
\noindent\SourceLeaf{172}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries TAFEL FÜR DIE MITTAGS-VERBESSERUNG.\par}%
\makebox[12mm][r]{{\large\bfseries 167}}\par\nobreak\medskip
\indent Es sei
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[$\delta$] Declination der Sonne im Mittage,
\item[$\mu$] doppelte tägliche Änderung derselben, d.\ i.\ vom vorhergehenden bis zum folgenden Tage, als positiv oder negativ betrachtet, je nachdem die Sonne von Süden nach Norden, oder von Norden nach Süden geht,
\item[$\varphi$] Polhöhe,
\item[$h$] halbe Zwischenzeit (nach wahrer Sonnenzeit gemessen).
\end{list}
so ist bekanntlich die Mittags-Verbesserung in wahrer Sonnenzeit
\[
-\mu\operatorname{tang}\varphi\frac h{15.48^{\mathrm{st.}}\sin15h}+\mu\operatorname{tang}\delta\frac h{15.48^{\mathrm{st.}}\operatorname{tang}15h}
\]
Ich setze nun
\[
\frac h{720^{\mathrm{st.}}\sin15h}=A,\qquad\frac h{720^{\mathrm{st.}}\operatorname{tang}15h}=B
\]
und nehme in meinen Tafeln nichts auf als $\log A$ und $\log B$ für das Argument $h$, wodurch also die Mittags-Verbesserung wird
\[
-A\mu\operatorname{tang}\varphi+B\mu\operatorname{tang}\delta
\]

Es ist hiebei noch dreierlei zu bemerken:

1) Könnte man sich wundern, dass ich die 48stündige Änderung einführe. Eigentlich muss man die 24stündige Änderung als das Mittel der Änderung vom vorigen und der Änderung bis zum folgenden Mittage nehmen. Man erspart also nach meiner Manier die Division mit 2.

2) Die Mittags-Verbesserung ergibt sich nach wahrer Sonnenzeit. Geht die Uhr nach mittlerer Zeit, so kann man sich ohne Bedenken erlauben, jene ohne weiteres beizubehalten; geht sie aber nach Sternzeit, so muss man die Mittags-Verbesserung erst in Sternzeit verwandeln; man kann sich begnügen, sie mit $\frac{366}{365}$ zu multipliciren, oder auch zu $\log A$ und zu $\log B$ die Constante 0.0012 addiren.

3) Für eine bestimmte Polhöhe könnte man auch in der Tafel gleich $\log A+\log\operatorname{tang}\varphi$ ansetzen und sich so eine Addition ersparen.

Hier noch ein Beispiel:

Am 20. März beobachtete ich einige correspondirende Sonnenhöhen, wo die halbe Zwischenzeit im Mittel $1^{\mathrm{st.}}\ 43^{\prime}$ war.
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{173}%
\makebox[12mm][l]{{\large\bfseries 168}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries TAFEL FÜR DIE MITTAGS-VERBESSERUNG.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\indent Hier ist
\[
\mu=+2739^{\prime\prime};\qquad\delta=-7^{0}\ 26^{\prime}\ 4^{\prime\prime};\qquad\varphi=51^{0}\ 31^{\prime}\ 54^{\prime\prime}
\]
Also\par\nobreak
\begin{center}
\begin{tabular}{lr@{\qquad\qquad}lr}
$\log\mathrm{const.}$ & $0.0012$ & $\log\mathrm{const.}$ & $0.0012$\\
$\log A$ & $7.7394\,\mathrm n$ & $\log B$ & $7.6940$\\
$\log\mu$ & $3.4376$ & $\log\mu$ & $3.4376$\\
$\log\operatorname{tang}\varphi$ & $0.0999$ & $\log\operatorname{tang}\delta$ & $9.1156\,\mathrm n$\\\cline{2-2}\cline{4-4}
& $1.2781\,\mathrm n$ & & $0.2484\,\mathrm n$\\
Zahl & $-18^{\prime\prime}97$ & & $-1^{\prime\prime}77$
\end{tabular}
\end{center}
\noindent Also Mittags-Verbesserung $-20^{\prime\prime}74$.

Bei Herrn \textsc{von Zachs} Tafeln muss man 11 mal, bei den meinigen nur 7 mal eingehen, oder wenn man $\log\operatorname{tang}\varphi$ als gegeben ansieht, bei jenen 10 mal, bei meinen 6 mal.
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{174}%
\makebox[\linewidth][r]{{\large\bfseries 169}}\par\nobreak\smallskip
\begin{GaussVIMittagsFrame}
\begingroup\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{0pt}\setlength{\arrayrulewidth}{.35pt}
%
}
\end{tabular}\par
\endgroup
\end{GaussVIMittagsFrame}
\GaussVIGathering{}{22\textsuperscript{*}}
\par\clearpage
\endgroup

\par\clearpage
\fancyhead[L]{\small TAFEL FÜR DIE SONNEN-COORDINATEN}
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{177}%
\vspace*{.17\textheight}
\pdfbookmark[1]{Tafel für die Sonnen-Coordinaten}{orig-sonnen1812}
\begin{center}
TAFEL FÜR DIE SONNEN-COORDINATEN.
\end{center}
\begin{center}
\parbox{.79\linewidth}{%
  \centering\fontsize{8}{10}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{3pt}
  Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\\
  {herausgegeben vom Freiherrn \textsc{von Zach}. Januar 1812.}\par
  \vspace{3pt}\hrule height .3pt\relax
}
\end{center}
\par\indent Die von mir zuerst im Jahre 1804 vorgeschlagene und nachher in der \emph{Theoria motus corporum coelestium} vervollkommnete Methode, die geocentrischen Örter der Himmelskörper durch ihre \emph{unmittelbare} Beziehung auf den Äquator, vermittelst dreier rechtwinklichter Coordinaten zu berechnen, erleichtert die Arbeit in allen Fällen, wo \emph{viele} Örter zu berechnen sind, in einem so hohen Grade, dass sie von den sachkundigen Astronomen mit Beifall aufgenommen und bereits vielfach in Gebrauch gekommen ist. Die Fälle, wo \emph{viele} geocentrische Örter zu berechnen vorkommen, sind zwiefach: entweder will man viele während einer mässigen Zwischenzeit gemachte Beobachtungen eines Himmelskörpers mit den Elementen vergleichen, um daraus den mittlern Fehler der letztern mit aller möglichen Schärfe zu bestimmen, oder man will die geocentrische Bewegung eines Himmelskörpers zur Erleichterung der Beobachtungen oder zu andern Zwecken voraus berechnen. In dem letztern Fall bedarf es einer sehr grossen Schärfe nicht, man will nicht --- kann vielleicht auch nicht --- Secunden verbürgen, sondern begnügt sich mit ganzen Minuten, und hier ist es, wo die Methode durch eine Hülfstafel noch einer sehr bedeutenden Erleichterung fähig ist. Wenn man nemlich, was \emph{hier} erlaubt ist, die Störungen der Länge der Sonne und des Abstandes von der Erde vernachlässigt, und zuerst für Excentricität der Erdbahn, Länge des Perigäum und Schiefe der Ecliptik bestimmte Werthe zum Grunde
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{178}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries TAFEL FÜR DIE SONNEN-COORDINATEN.\par}%
\makebox[12mm][r]{{\large\bfseries 173}}\par\nobreak\medskip
\noindent legt, so sind die drei Coordinaten der Sonne blos von der mittlern Sonnenlänge abhängig, und lassen sich daher bequem in eine Tafel bringen. Eine solche Tafel habe ich zu meinem eigenen Gebrauche bereits vor mehreren Jahren berechnet, indem ich die Elemente der Sonnenbahn für 1800 zum Grunde legte und der Bequemlichkeit wegen die mittlere Sonnenlänge durch einzelne Decimal-Grade wachsen liess. Es brauchte so nur noch eine Tafel für die Epochen des Arguments zu Anfang jedes Jahres und dessen Änderung für einzelne Tage u.\ s.\ w.\ hinzuzukommen. So war die Tafel auf eine Reihe von Jahren hinreichend genau, so lange nemlich die Argumente der Sonnenbahn von denen von 1800 noch nicht zu sehr verschieden waren. Um die Tafel auch für entlegenere Zeiten brauchen zu können, berechnete ich noch eine Tafel für die Säcular-Änderungen der Coordinaten, welche durch die Säcularänderungen der Elemente der Sonnenbahn hervorgebracht werden. Auf diese Weise konnte meine Tafel mehrere Jahrhunderte hindurch dienen.

So wie sich die einfachsten Methoden nicht immer zuerst darbieten, so war es auch hier gewesen. Hätte ich die Argumente der Tafel nicht um Einen Decimal-Grad, sondern um die mittlere tägliche Bewegung der Sonne wachsen lassen, so würde der Gebrauch der Tafel dadurch noch bedeutend erleichtert worden sein. Die \emph{unmittelbar} in der Tafel gegebenen Coordinaten hätten dann (abgesehen von den Säcular-Veränderungen) in jedem bestimmten Jahre jede für ein bestimmtes Datum und \emph{alle für einerlei Stunde} gegolten, und dadurch würden die vorläufigen Rechnungen zur Bildung der Argumente so gut wie ganz weggefallen sein. Ich veranlasste daher den geschickten Herrn \textsc{Wachter}, die Tafel nach diesem Princip ganz neu zu berechnen, und rieth ausserdem, da das Jahr 1800 sich nun immer mehr von uns entfernt, lieber die Elemente für das Jahr 1820 zum Grunde zu legen, damit man vorerst eine Reihe von Jahren hindurch (etwa von 1810 bis 1830) gar nicht nöthig hätte, die Tafel für die Säcular-Veränderungen mit zu berücksichtigen. Die Argumente der Tafel schreiten also immer mit Incrementen von $59^{\prime}\ 8^{\prime\prime}33$ fort, sind aber so gewählt (der bequemern Berechnung wegen), dass sie nicht von 0 anfangen, sondern so dass die Länge des Perihels selbst ein Glied derselben wird. Diese von Hrn \textsc{Wachter} mit grosser Sorgfalt berechnete Tafel mache ich hier bekannt, und glaube dadurch den rechnenden Astronomen einen Dienst zu erweisen. Es bleibt mir nur übrig, einige Worte über den Gebrauch derselben hinzuzusetzen.
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{179}%
\makebox[12mm][l]{{\large\bfseries 174}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries TAFEL FÜR DIE SONNEN-COORDINATEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Die I.\ Tafel gibt die Epoche, d.\ i.\ die Stunden u.\ s.\ w.\ nach Pariser Meridian, für welche die Tafel II.\ bei dem als ihr Argument beigefügten Datum gilt. Man muss also die Epochen der ersten Tafel zu $0^{\mathrm h}$ des Datums hinzusetzen, (blos in den Jahren 1792, 1793, 1796, 1797 verwandelt sich die Addition in Subtraction), um die Zeitpunkte zu haben, wo die Tafel II.\ unmittelbar gilt. Bei Berechnung von Ephemeriden für Planeten und Cometen, wo es ziemlich gleichgiltig ist, welche Stunden man wählt, kann man es also immer so einrichten, dass man die Tafel II.\ unmittelbar ohne Interpolation gebrauchen kann. Oder man kann auch, um wenigstens eine \emph{bequeme} Interpolation zu haben, solche Zeiten wählen, die von denen, für welche die Tafel unmittelbar gilt, um $\frac12$, $\frac13$ oder $\frac14$ Tag abliegen.

Will man hingegen die Sonnen-Coordinaten für eine vorgeschriebene Stunde haben, so zieht man zuerst das, was die Epochentafel gibt, ab (welches also in den Jahren 1792, 1793, 1796, 1797 eine Addition wird) und geht mit dem Rest in die Tafel II.\ ein.

\Needspace{11\baselineskip}
\emph{Beispiel:} Man verlangt die Sonnen-Coordinaten für 1811 April 11 $7^{\mathrm h}47^{\mathrm m}18^{\mathrm s}$ M.\ Z.\ in Paris (durch Aberration verbesserte Beobachtungszeit für die erste Beobachtung des Cometen von Herrn \textsc{von Zach}). Man hat also
\begin{center}
\begin{tabular}{lr}
& April $11.\ 7^{\mathrm h}\ 47^{\mathrm m}18^{\mathrm s}=$ April $11.3245$\\
Epoche für 1811 & $.\quad.\quad.\quad1\quad5\quad7\quad26\quad.\quad.\quad.\quad.\quad.\quad.\quad1.2135$\\\cline{2-2}
& April $10\quad2\quad39\quad52=$ April $10.1110$
\end{tabular}
\end{center}
Damit gibt Herrn \textsc{Wachters} Tafel
\[
x=+9362.5,\qquad y=+3299.4,\qquad z=+1432.1
\]

Bei der III.\ Tafel, für die Säcular-Veränderung der Coordinaten, ist zu bemerken, dass ihre Zeichen nicht absolut, sondern algebraisch zu verstehen sind, also für ein Jahr \emph{nach} 1820 ein negatives $x$ durch die Säcular-Veränderung eine absolute Vergrösserung erleidet. Will man darauf in unserm Beispiele Rücksicht nehmen, so muss noch die Säcular-Veränderung mit $-\frac9{100}$ multiplicirt hinzugefügt werden, also
\[
\mathrm dx=+0.5,\qquad\mathrm dy=-0.1,\qquad\mathrm dz=-0.1
\]
folglich
\[
x=+9363.0,\qquad y=+3299.3,\qquad z=+1432.0
\]
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{180}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries TAFEL FÜR DIE SONNEN-COORDINATEN.\par}%
\makebox[12mm][r]{{\large\bfseries 175}}\par\nobreak\medskip
\par\indent Übrigens gibt die Tafel alles für die mittlere Distanz der Erde von der Sonne $=10000$, also nach gewöhnlicher Schreibart
\[
x=+0.93630,\qquad y=+0.32993,\qquad z=+0.14320
\]
Herr \textsc{von Lindenau} hat berechnet
\[
x=+0.936308,\qquad y=+0.329822,\qquad z=+0.143148
\]

Offenbar kann man für mehr als vier Decimalen nicht einstehen, und es wäre überflüssig gewesen, die Tafel II.\ mit mehrern Decimalen zu geben, da die periodischen Störungen sogar die vierte Decimale um eine oder zwei Einheiten afficiren können. Allein \emph{zu dem Zweck}, wozu die Tafel bestimmt ist, ist diese Genauigkeit auch vollkommen hinreichend, und für die Fälle, wo die Genauigkeit von Secunden verlangt wird, kann und soll sie nicht gelten.
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{181}%
\makebox[\linewidth][l]{{\large\bfseries 176}}\par\nobreak\smallskip
\ifdefined\GaussVIEpochFrameBox\else\newsavebox{\GaussVIEpochFrameBox}\fi
\begin{lrbox}{\GaussVIEpochFrameBox}
\begin{minipage}{\dimexpr\linewidth-20pt\relax}
\centering
\vspace*{9pt}
{\large\itshape Tafel für die Coordinaten der Sonne.\par}
\medskip
{\large I. Tafel.\quad Die Epochen.\par}
\smallskip
\begingroup\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrrr|r||r|rrrr|r}
&\multicolumn{5}{c||}{Mittlere Pariser Zeit.}& &\multicolumn{5}{c}{Mittlere Pariser Zeit.}\\\hline
$1790$ & $+0^{\mathrm d}$ & $3^{\mathrm h}$ & $1^{\mathrm m}$ & $22^{\mathrm s}$ & $+0^{\mathrm d}1260$ &  &  &  &  &  & \\
$1791$ & $+0$ & $8$ & $50$ & $14$ & $+0.3682$ & $1831$ & $+1^{\mathrm d}$ & $1^{\mathrm h}$ & $24^{\mathrm m}$ & $37^{\mathrm s}$ & $+1^{\mathrm d}0588$\\
$1792$ & $-0$ & $9$ & $20$ & $54$ & $-0.3895$ & $1832$ & $0$ & $7$ & $13$ & $29$ & $0.3010$\\
$1793$ & $-0$ & $3$ & $32$ & $3$ & $-0.1473$ & $1833$ & $0$ & $13$ & $2$ & $20$ & $0.5433$\\
$1794$ & $+0$ & $2$ & $16$ & $49$ & $+0.0950$ & $1834$ & $0$ & $18$ & $51$ & $12$ & $0.7855$\\
$1795$ & $+0$ & $8$ & $5$ & $40$ & $-0.3373$ & $1835$ & $1$ & $0$ & $40$ & $3$ & $1.0278$\\[3pt]
$1796$ & $-0$ & $10$ & $5$ & $28$ & $-0.4205$ & $1836$ & $0$ & $6$ & $28$ & $55$ & $0.2701$\\
\end{tabular}
\endgroup
\par\vspace*{16pt}
\end{minipage}
\end{lrbox}
{\setlength{\fboxrule}{1.8pt}\setlength{\fboxsep}{1.2pt}
\noindent\makebox[\linewidth][c]{\fbox{%
  \setlength{\fboxrule}{.4pt}\setlength{\fboxsep}{6pt}%
  \fbox{\usebox{\GaussVIEpochFrameBox}}}}}\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\ifdefined\GaussVISolarFrameBox\else\newsavebox{\GaussVISolarFrameBox}\fi
\ifcsname GaussVISolarFrame\endcsname\expandafter\renewenvironment\else\expandafter\newenvironment\fi{GaussVISolarFrame}{%
  \par\noindent
  \begin{lrbox}{\GaussVISolarFrameBox}%
  \begin{minipage}{\dimexpr\linewidth-20pt\relax}%
  \centering
  \vspace*{9pt}%
  {\large II. Tafel.\par}
  \smallskip
  {\large\itshape Die Sonnen-Coordinaten.\par}
  \medskip
  \rule{.95\linewidth}{.35pt}\par
  \medskip
}{%
  \par\vspace*{20pt}%
  \end{minipage}%
  \end{lrbox}%
  {\setlength{\fboxrule}{1.8pt}\setlength{\fboxsep}{1.2pt}%
  \makebox[\linewidth][c]{\fbox{%
    \setlength{\fboxrule}{.4pt}\setlength{\fboxsep}{6pt}%
    \fbox{\usebox{\GaussVISolarFrameBox}}}}}%
  \par
}
\thispagestyle{empty}
\noindent\SourceLeaf{182}%
\makebox[\linewidth][r]{{\large\bfseries 177}}\par\nobreak\smallskip
\begin{GaussVISolarFrame}
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{r|r|r|r|r||r|r|r|r|r||r|r|r|r||r|r|r|r}
\multicolumn{5}{c||}{Januar.}&\multicolumn{5}{c||}{Februar.}&\multicolumn{4}{c||}{März.}&\multicolumn{4}{c}{April.}\\[3pt]
\rotatebox{90}{Gemein Jahr}&\rotatebox{90}{Schalt-Jahr}&$x$&$y$&$z$&\rotatebox{90}{Gemein Jahr}&\rotatebox{90}{Schalt-Jahr}&$x$&$y$&$z$& &$x$&$y$&$z$& &$x$&$y$&$z$\\
&&$+$&$-$&$-$&&&$+$&$-$&$-$&&$+$&$\mp$&$\mp$&&$+$&$+$&$+$\\\hline
 & $0$ & $1614$ & $8897$ & $3862$ & $0$ & $1$ & $6598$ & $6718$ & $2916$ & $1$ & $9392$ & $2922$ & $1268$ & $1$ & $9783$ & $1918$ & $832$\\
$0$ & $1$ & $1786$ & $8869$ & $3850$ & $1$ & $2$ & $6727$ & $6611$ & $2869$ & $2$ & $9449$ & $2772$ & $1203$ & $2$ & $9748$ & $2072$ & $899$\\
$1$ & $2$ & $1958$ & $8839$ & $3836$ & $2$ & $3$ & $6855$ & $6502$ & $2822$ & $3$ & $9503$ & $2621$ & $1137$ & $3$ & $9711$ & $2226$ & $966$\\
$2$ & $3$ & $2129$ & $8805$ & $3822$ & $3$ & $4$ & $6980$ & $6391$ & $2774$ & $4$ & $9553$ & $2469$ & $1072$ & $4$ & $9671$ & $2379$ & $1033$\\
$3$ & $4$ & $2300$ & $8769$ & $3806$ & $4$ & $5$ & $7104$ & $6277$ & $2725$ & $5$ & $9602$ & $2316$ & $1005$ & $5$ & $9627$ & $2532$ & $1099$\\
\end{tabular}\endgroup
\end{GaussVISolarFrame}
\GaussVIGathering{VI.}{23}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{183}%
\makebox[\linewidth][l]{{\large\bfseries 178}}\par\nobreak\smallskip
\begin{GaussVISolarFrame}
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{1.9pt}
\begin{tabular}{r|r|r|r||r|r|r|r||r|r|r|r||r|r|r|r}
\multicolumn{4}{c||}{Mai.} & \multicolumn{4}{c||}{Juni.} & \multicolumn{4}{c||}{Juli.} & \multicolumn{4}{c}{August.}\\[3pt]
 & $x$ & $y$ & $z$ &  & $x$ & $y$ & $z$ &  & $x$ & $y$ & $z$ &  & $x$ & $y$ & $z$\\
 & $+$ & $+$ & $+$ &  & $\pm$ & $+$ & $+$ &  & $-$ & $+$ & $+$ &  & $-$ & $+$ & $+$\\\hline
$1$ & $7570$ & $6113$ & $2653$ & $1$ & $3271$ & $8811$ & $3824$ & $1$ & $1737$ & $9190$ & $3989$ & $1$ & $6443$ & $7188$ & $3120$\\
$2$ & $7458$ & $6231$ & $2705$ & $2$ & $3110$ & $8861$ & $3846$ & $2$ & $1903$ & $9162$ & $3977$ & $2$ & $6573$ & $7088$ & $3076$\\
$3$ & $7344$ & $6348$ & $2755$ & $3$ & $2949$ & $8909$ & $3867$ & $3$ & $2069$ & $9132$ & $3964$ & $3$ & $6700$ & $6985$ & $3032$\\
$4$ & $7228$ & $6462$ & $2805$ & $4$ & $2787$ & $8954$ & $3886$ & $4$ & $2234$ & $9099$ & $3949$ & $4$ & $6825$ & $6880$ & $2986$\\
$5$ & $7110$ & $6575$ & $2854$ & $5$ & $2624$ & $8996$ & $3905$ & $5$ & $2399$ & $9063$ & $3934$ & $5$ & $6949$ & $6773$ & $2940$\\
\end{tabular}%
\endgroup
\end{GaussVISolarFrame}
\GaussVIGathering{}{23\textsuperscript{*}}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{185}%
\makebox[\linewidth][l]{{\large\bfseries 180}}\par\nobreak\smallskip
\begin{center}
{\large III. Tafel.\par}
\smallskip
{\large\itshape Die Säcular-Änderungen der Sonnen-Coordinaten.\par}
\medskip
{\setlength{\tabcolsep}{9pt}
%
}
\par
\vspace{2.5\baselineskip}
\rule{.23\linewidth}{.35pt}
\end{center}
\par\clearpage
\endgroup

\par\clearpage
\fancyhead[L]{\small NEUE AUSSICHT ZUR ERWEITERUNG DER HIMMELSKUNDE}
\expandafter\def\csname HistoricalNoteText13\endcsname{\textsc{Piazzi}'s, \textsc{Calandrelli}'s und \textsc{Brinkley}'s Beobachtungen geben zwar eine kleine jährliche Parallaxe bei dem hellen Sterne in der Leier, allein die Beobachtungen sind noch Zweifeln unterworfen, und die Resultate stimmen nicht überein; auch folgt bei demselben Sterne aus \textsc{Bradley}'s Beobachtungen gar keine merkliche Parallaxe.}%
\expandafter\def\csname HistoricalNoteText14\endcsname{Vermittelst der Durchgänge von 1761 und 1769.}%
\expandafter\def\csname HistoricalNoteText15\endcsname{Mit Hülfe der einen von der Sonnenparallaxe abhangenden kleinen Ungleichheit in der Bewegung des Mondes.}%
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{186}%
\vspace*{.15\textheight}
\pdfbookmark[1]{Neue Aussicht zur Erweiterung des Gebiets der Himmelskunde}{orig-aussicht1813}
\begin{center}
{\small NEUE AUSSICHT\par}
\smallskip
ZUR ERWEITERUNG DES GEBIETS DER HIMMELSKUNDE.\par
\end{center}
\begin{center}
\parbox{.80\linewidth}{%
  \centering\fontsize{8}{10}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{3pt}
  Neues Göttingisches Taschenbuch zum Nutzen und Vergnügen fur das Jahr 1813.\\
  Göttingen, bei Heinrich Dieterich.\par
  \vspace{3pt}\hrule height .3pt\relax
}
\end{center}
\par\indent So weit die Geschichte reicht, war die Erde stets der unruhige Tummelplatz feindseliger Leidenschaften. Eine Völkerschaft verdrängt die andere, um früh oder spät wieder einer andern Platz zu machen; ein Reich erhebt sich auf den Trümmern des andern: Vergänglichkeit ist das Loos aller menschlichen Schöpfungen, deren Segen oder Fluch die Generationen, welche eben der Strom der Zeit an ihnen vorüber führt, theilen. Demüthigend und niederschlagend ist dieser ewige Wechsel aller Dinge auf der Erde, aber erhebend und erheiternd ist ein Blick auf das Schauspiel des steten Fortschreitens des menschlichen Geistes im Gebiete der Wahrheit, und in keinem Theile desselben mehr, als in der erhabensten der Naturwissenschaften, der Astronomie.

Seit zwei Jahrtausenden sehen wir die schöne Frucht des Beobachtens und des tiefen Nachdenkens, mitten in den Stürmen der Zeiten, von liebenden Händen der Geweihten gepflegt, sich entwickeln und wachsen; ein Jahrhundert übergibt dem andern das kostbare Vermächtniss, es weiter zu mehren. Immer mehr entschleiert die Himmlische von ihren wundervollen Geheimnissen. Gezählt sind die Sterne; gemessen ist die unermesslich scheinende Weite der Sonne und der sie umkreisenden Weltkörper; genau bestimmt sind ihre Bahnen: vollständig erklärt, aus Einer erhaben einfachen Grundkraft, alle ihre verwickelten Bewegungen und alle mannigfaltigen daraus hervorgehenden Erscheinungen. Gemessen,
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{187}%
\makebox[10mm][l]{{\large\bfseries 182}}%
\parbox[t]{\dimexpr\linewidth-20mm\relax}{\centering\fontsize{7}{8.5}\selectfont\bfseries NEUE AUSSICHT ZUR ERWEITERUNG DES GEBIETS DER HIMMELSKUNDE.\par}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent ja gewogen, sind Erde, Sonne, Planeten und Monden; gemessen ist die Schnelligkeit des Lichtstrahls. Verschwunden sind die Wahnbegriffe, die ehedem die Völker ängstigten. Auch dem Irdischen zu dienen, verschmäht die Himmlische nicht. Sie theilt und zählt dem Menschen seine Zeiträume, misst und zeichnet ihm Länder und Welttheile, und leitet seine Schiffe sicher über den Ocean.

Unser Sonnensystem ist der eigentliche Schauplatz unsrer bisherigen Astronomie: noch viele Jahrhunderte hindurch wird es unerschöpften Stoff zu neuen Forschungen geben. Aber noch viel weniger, als die Erde in unserm Sonnensystem, ist dieses im Weltall: ein Tropfen im Ocean. Das Heer von Fixsternen ist für uns bis jetzt nicht viel mehr, als eine Zahl fester Punkte, an die wir unsre Beobachtungen anknüpfen. Nur eine Ahnung haben wir von ihren unermesslichen Fernen: fast ganz verschwindet gegen diese die grösste Grundlinie, mit welcher wir sie zu messen unternehmen, der Durchmesser der jährlichen Erdbahn\hyperlink{native-187-note-13}{\textsuperscript{*)}}. Geben wir indess darum die Hoffnung, von diesen Weiten eine Kenntniss zu erhalten, nicht auf. Auch die Weite der Sonne hat man mit dem kleinen Erddurchmesser nicht unmittelbar gemessen, sondern statt jener unter günstigen Umständen, die nähere Venus gewählt\hyperlink{native-187-note-14}{\textsuperscript{**)}}, und später hat der Scharfsinn die schon länger bekannte Entfernung des Mondes zu einem Maassstabe für die Entfernung der Sonne zu gebrauchen gewusst\hyperlink{native-187-note-15}{\textsuperscript{***)}}. Vielleicht sind gerade die hellsten Fixsterne uns nicht die allernächsten: was bei jenen bisher noch nicht ganz hat gelingen wollen, glückt vielleicht besser bei einem unscheinbaren Stern von einer viel niedrigern Ordnung.

In der That gibt es für diese Vermuthung wichtige Gründe. Die sogenannten Fixsterne, zu welchen auch unsere Sonne gehört, sind im strengen Sinne des Worts nicht fest; wären sie auch einmal alle zugleich in Ruhe gewesen, so hätten sie es doch wegen ihrer gegenseitigen Einwirkungen nicht bleiben können. Auch in dem zahllosen Fixsternheere ist überall Bewegung, aber wie hier die Räume mit grossen Maassstäben gemessen werden müssen, so auch die Zeiten.
\par\nobreak\smallskip
\noindent\rule{.225\linewidth}{.3pt}\par\nobreak\smallskip
{\footnotesize
\indent\hypertarget{native-187-note-13}{}*)\enspace\csname HistoricalNoteText13\endcsname\par\nobreak
\indent\hypertarget{native-187-note-14}{}**)\enspace\csname HistoricalNoteText14\endcsname\par\nobreak
\indent\hypertarget{native-187-note-15}{}***)\enspace\csname HistoricalNoteText15\endcsname\par}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{188}%
\makebox[10mm][l]{}%
\parbox[t]{\dimexpr\linewidth-20mm\relax}{\centering\fontsize{7}{8.5}\selectfont\bfseries NEUE AUSSICHT ZUR ERWEITERUNG DES GEBIETS DER HIMMELSKUNDE.\par}%
\makebox[10mm][r]{{\large\bfseries 183}}\par\nobreak\medskip
\noindent Ein Jahrhundert bringt in ihre gegenseitigen Stellungen keine so grossen Änderungen, als ein Tag in die gegenseitigen Stellungen der Planeten. Aber merklich sind unsern heutigen feinen Beobachtungen diese veränderten Stellungen doch schon seit funfzig oder hundert Jahren bei einer beträchtlichen Anzahl von Sternen. Unter gleichen Umständen werden diese Änderungen bei den \emph{nächsten} Sternen am meisten in die Augen fallen, und sonderbar genug, sind sie bei einigen kleinen Sternen beträchtlicher, als bei den Sternen erster Grösse. \emph{Solche} Sterne, von denen man vielleicht noch mehrere entdecken wird, sollte man vorzüglich in Beziehung auf ihre jährliche Parallaxe, d.\ i.\ ihre verschiedene Stellung nach dem verschiedenen Stande der Erde in ihrer Bahn, recht sorgfältig beobachten.

Besonders ist ein Stern in dieser Rücksicht der höchsten Aufmerksamkeit würdig. Es ist derjenige im Sternbilde des Schwans, von der sechsten Grösse, welchen \textsc{Flamstead} mit der Zahl 61 bezeichnet hat. Unter allen Sternen, an welchen man bisher eine Verrückung wahrgenommen hat, zeigt dieser die stärkste, nemlich 8 Min.\ 52 Sec.\ in hundert Jahren. Eine so beträchtliche Veränderung der Stellung in Beziehung auf uns, setzt entweder ein sehr schnelles wirkliches Fortrücken im Weltraume voraus, oder eine verhältnissmässig geringere Entfernung. Wir verdanken jene wichtige Bemerkung Herrn \textsc{Bessel} in Königsberg, welchen die Vergleichung von \textsc{Bradley}'s Beobachtungen dieses Sterns mit Beobachtungen aus den letzten Jahren des vorigen Jahrhunderts darauf geführt hat.

Allein noch weit interessanter wird die beobachtete schnelle Bewegung dieses Sterns durch einen andern Umstand. Der Stern ist eigentlich ein sogenannter \emph{Doppelstern}, das heisst, durch gute Fernröhre sieht man, dass er aus zweien sehr nahe bei einander erscheinenden Sternen besteht (ihre Entfernung von einander beträgt 20 Secunden, und beide Sterne sind an Helligkeit nicht sehr verschieden). Dergleichen Doppelsterne gibt es am Himmel in grosser Menge, und die Astronomen waren bisher immer der Meinung, dass zwei Sterne uns nur zufällig als Doppelsterne erscheinen, indem sie mit uns beinahe in Einer geraden Linie liegen, wobei also ihre Entfernungen sehr ungleich sein können. Vor wenigen Jahren hat zuerst Hr.\ \textsc{Herschel} diese Meinung bestritten, und behauptet, die Doppelsterne stehen wirklich im Raume nahe bei einander und machen ein besonderes System aus. \textsc{Herschels} Gründe für diese Meinung sind freilich nicht entscheidend, aber an sich schon ist es in einem äusserst hohen Grade unwahr-
\par\clearpage
\endgroup
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{189}%
\makebox[10mm][l]{{\large\bfseries 184}}%
\parbox[t]{\dimexpr\linewidth-20mm\relax}{\centering\fontsize{7}{8.5}\selectfont\bfseries NEUE AUSSICHT ZUR ERWEITERUNG DES GEBIETS DER HIMMELSKUNDE.\par}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent scheinlich, dass der Zufall so viele Doppelsterne mit so sehr kleinem Zwischenraume gebildet haben sollte; es lässt sich viel eher für eine wirkliche Beziehung zwischen denselben wetten. Unser Stern im Schwan gibt nunmehr einen grossen Ausschlag für \textsc{Herschels} Meinung. Stehen beide Sterne in keiner weitern Verbindung mit einander, und verändern sie ihren Platz im Weltraume oder wir den unsrigen, so lässt sich mit höchster Wahrscheinlichkeit erwarten, dass sie bald aufhören werden, uns als ein Doppelstern zu erscheinen. So zeigen sich öfters am Himmel nahe beim Jupiter kleine Sterne; aber wie der Planet fortrückt, scheint er die Sterne zu verlassen, nur die ihm wirklich nahen Trabanten begleiten ihn beständig treu. Unser Doppelstern ist aber in 50 Jahren dreizehnmal so weit am Firmament fortgerückt, als der Zwischenraum zwischen beiden Sternen beträgt, und der Zwischenraum selbst ist fast unverändert geblieben, nur weniger schief stehen die Sterne jetzt gegen einander (im Jahre 1755 war der eine nordöstlich vom andern, jetzt fast ganz östlich). Es bleibt also kaum ein Zweifel, dass wir in ihnen eine neue Merkwürdigkeit des Weltbaus kennen gelernt haben, ein Sonnensystem, worin nicht Eine, sondern zwei Sonnen herrschen.

Ein blosses reines Herrschen findet in der Körperwelt nicht Statt, das Herrschende empfindet jedesmal mehr oder weniger die Rückwirkung des Beherrschten. Jene beiden Sonnen werden eine die andere wechselseitig beherrschen, die zweite wird nicht um die erste, die erste nicht um die zweite laufen, sondern beide um ihren gemeinschaftlichen Schwerpunkt. Ein solcher Wechselumlauf wird desto schneller vollendet werden, je näher beide einander sind, und je kräftiger sie auf einander einwirken. Wie weit sie von einander sind, werden wir beurtheilen können, wenn die Hoffnung gegründet ist, ihre Entfernung von uns noch messbar zu finden. Und die Dauer jenes Umlaufs, der vielleicht nur wenige Jahrhunderte beträgt, wird die Zeit schon lehren. Dann wird man einen grossen Schritt in der Kenntniss des Sternenhimmels weiter gekommen sein, man wird dann im Stande sein, jene Sterne \emph{abzuwägen}, wenn auch nicht sie einzeln, doch ihre Gesammtmasse. Der erste Schritt wird nicht der einzige bleiben. Aber wer zählt die Jahrtausende, die erst verfliessen müssen, bis unsere Kenntnisse vom Sternhimmel nur ein Schatten von denen werden können, die wir längst von \emph{unserm} so grossen und so kleinen Sonnensystem besitzen, und wie viel bleibt nicht noch in diesem immer Neues zu lernen übrig.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\clearpage
\thispagestyle{empty}
\SourceLeaf{190}%
\vspace*{2\baselineskip}
\pdfbookmark[1]{Refractionstafeln}{orig-refraction1822}
\fancyhead[L]{\small REFRACTIONSTAFELN}
\begin{center}\large REFRACTIONSTAFELN.\end{center}
\begin{center}\parbox{.79\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Sammlung von Hülfstafeln, herausgegeben von H.\ C.\ \textsc{Schumacher}.\par
Erstes Heft.\quad Copenhagen 1822.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent Auf pag.\ 32 \textsc{a} [186 d.\ B.] folgt eine zum Gebrauch äusserst bequeme Umformung desjenigen Theils der \textsc{Bessel}schen Tafel, der bei der Ausübung bei weitem am meisten gebraucht wird, nemlich bis zu $79^{0}$ Zenithdistanz herab. die ich der gütigen Mittheilung des Herrn Hofraths \textsc{Gauss} verdanke. Sie setzt Logarithmentafeln mit 5 Decimalen voraus, aus denen man den Logarithmen der Tangente der Zenithdistanz nimmt. `Wenn man die Zenithdistanz mit $\zeta$ bezeichnet, so ist der Logarithm der Refraction
\[
=a+\log.\operatorname{tang}\zeta+\lambda b-c-10t
\]

Hier wird $a$ aus der ersten, $b$ aus der zweiten, $c$ und $\lambda$ aus der dritten Tafel genommen; $t$ bedeutet die \textsc{Réaumur}schen Grade des innern Thermometers über dem Gefrierpunkt; $b$, $c$ und $10t$ werden als Einheiten der $5^{\mathrm{ten}}$ Decimale angegeben. Bei Zenithdistanzen unter $45^{0}$ ist der Factor $\lambda$ weggelassen, und mag statt $\lambda b$ blos $b$ genommen werden.'
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage
\begingroup
\pagestyle{empty}
\ifdefined\GaussVIRefractionBox\else\newsavebox{\GaussVIRefractionBox}\fi
\ifcsname GaussVIRefractionPlate\endcsname\expandafter\renewenvironment\else\expandafter\newenvironment\fi{GaussVIRefractionPlate}[1]{%
  \par\noindent
  \begin{lrbox}{\GaussVIRefractionBox}%
  \begin{minipage}[t][.87\textheight][t]{\dimexpr\linewidth-20pt\relax}%
  \centering
  \vspace*{8pt}%
  {\footnotesize\bfseries REFRACTIONSTAFELN.\par}%
  \smallskip\nointerlineskip
  \hbox to \linewidth{\hfil\rule{.92\linewidth}{.35pt}\hfil}%
  \smallskip
  {\normalsize #1\par}%
  \smallskip
}{%
  \par
  \end{minipage}%
  \end{lrbox}%
  {\setlength{\fboxrule}{1.8pt}\setlength{\fboxsep}{1.2pt}%
  \makebox[\linewidth][c]{\fbox{%
    \setlength{\fboxrule}{.4pt}\setlength{\fboxsep}{6pt}%
    \fbox{\usebox{\GaussVIRefractionBox}}}}}%
  \par
}
\thispagestyle{empty}
\noindent\SourceLeaf{191}%
\makebox[12mm][l]{{\large\bfseries 186}}%
\makebox[\dimexpr\linewidth-24mm\relax]{}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\begin{GaussVIRefractionPlate}{Tafel I.\quad Argument: Barometerstand in Pariser Maass.}
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
}
\end{GaussVIRefractionPlate}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{192}%
\makebox[12mm][l]{}%
\makebox[\dimexpr\linewidth-24mm\relax]{}%
\makebox[12mm][r]{{\large\bfseries 187}}\par\nobreak\smallskip
\begin{GaussVIRefractionPlate}{Tafel I.\quad Argument: Barometerstand in Pariser Maass.}
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
%
}
\end{GaussVIRefractionPlate}
\smallskip\noindent\makebox[.84\linewidth][r]{{\normalsize\bfseries 24\textsuperscript{*}}}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{193}%
\makebox[12mm][l]{{\large\bfseries 188}}%
\makebox[\dimexpr\linewidth-24mm\relax]{}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\begin{GaussVIRefractionPlate}{Tafel II.\quad Argument: Aeusseres Thermometer nach Réaumur.}
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{4pt}
%
}
\end{GaussVIRefractionPlate}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{194}%
\makebox[12mm][l]{}%
\makebox[\dimexpr\linewidth-24mm\relax]{}%
\makebox[12mm][r]{{\large\bfseries 189}}\par\nobreak\smallskip
\begin{GaussVIRefractionPlate}{Tafel II.\quad Argument: Aeusseres Thermometer nach Réaumur.}
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{6pt}
%
}
\end{GaussVIRefractionPlate}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{195}%
\makebox[12mm][l]{{\large\bfseries 190}}%
\makebox[\dimexpr\linewidth-24mm\relax]{}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\begin{GaussVIRefractionPlate}{Tafel III.\quad Argument: Scheinbare Zenith-Distanz $=\zeta$.}
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
%
}
\end{GaussVIRefractionPlate}
\clearpage
\endgroup

\clearpage
\thispagestyle{empty}
\SourceLeaf{196}%
\vspace*{2\baselineskip}
\Needspace{12\baselineskip}
\pdfbookmark[1]{Gauss an Schumacher, 1. April 1843}{orig-schumacher18430401}
\begin{center}\large GAUSS AN SCHUMACHER.\end{center}
\begin{center}
\parbox{.75\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont
  \hrule height .3pt\relax\vspace{2.5pt}
  Astronomische Nachrichten herausgegeben von H.\ C.\ \textsc{Schumacher}.\par
  Band 20.\ Nr.\ 474.\ S.\ 299.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen, 1843 April 1.\end{flushright}
\par\indent Um aus Elementen für eine gegebene Zeit einen Ort zu bestimmen, brauche ich zur Berechnung der Anomalie gern die \textsc{Burckhardt}'sche Tafel, die aber nur bis $163^{0}\ 45^{\prime}$ geht, und daher für den gegenwärtigen Stand des Cometen nach Herrn \textsc{Galles} Elementen unzureichend wird. \textsc{Barkers} Tafel reicht zwar überall aus, wird aber bei grossen Anomalien wegen des beschwerlichen Interpolirens sehr unbequem. In solchen Fällen pflege ich ein besonderes Verfahren anzuwenden, dessen Mittheilung Ihnen vielleicht angenehm sein wird. Ist $M$ die Zahl mit der (oder für grössere Werthe mit deren Logarithmen) man in die \textsc{Barker}'sche Tafel eingehen müsste, also $M=\frac{\text{Zwischenzeit}}{nq^{\frac32}}$ wo $\log n=0{,}0398723$, so setze ich $\log\frac{MM}{16875}=3P$, und suche in meiner kleinen Logarithmentafel, $A$ und $B$ in der dortigen Bedeutung genommen, der Gleichung $3A+2B=3P$ Genüge zu leisten, was immer, wenn $P$ gross ist, sehr schnell bewirkt wird. Ist dann $a$ die zum Logarithmen $A$ gehörige Zahl, so wird, die Anomalie $=v$ gesetzt,
\[
\operatorname{tang}\tfrac12v=\BareRoot{(3a)}\quad\text{oder}\quad
\log\operatorname{tang}\tfrac12v=\tfrac12(A+\log3)
\]

Auch der Logarithme des Radius Vector wird dann. äusserst bequem berechnet, indem man mit $A+\log3$ wieder in die erste Columne eingeht, oder $A+\log3=A^*$ und die dazu gehörige Grösse in der zweiten Columne $=B^*$ folgt, wodurch sogleich der Logarithme des Radius Vectors $=A^*+B^*+\log q$ wird.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{197}%
\makebox[12mm][l]{{\large\bfseries 192}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DER ANOMALIE.\par}%
\makebox[12mm][r]{}\par\nobreak\smallskip
\indent Die indirecte Auflösung jener Gleichung geschieht, wenigstens für die ersten Versuche, etwas bequemer und fast à vue in der Form $C=P+\frac13B$; man kann zuerst $P$ in der dritten Columne aufsuchen, oder $P=C^{\prime}$ und die dazu gehörige Grösse in der zweiten Columne $=B^{\prime}$ setzen, dann $P+\frac13B^{\prime}=C^{\prime\prime}$ und dazu aus der Tafel die Grösse der zweiten Columne $=B^{\prime\prime}$, dann (wo nöthig) $P+\frac13B^{\prime\prime}=C^{\prime\prime\prime}$ und dazu gehörig $B^{\prime\prime\prime}$ nehmen u.\ s.\ w., welche Rechnung sehr schnell zum Stillstand kommt. Will man sich mit der Genauigkeit, welche fünfzifrige Logarithmen geben, nicht begnügen, so kann man die \textsc{Matthiessen}'sche Tafel (welche ich sonst wegen der unzeitigen Oeconomie, womit sie ganz unnöthigerweise gedruckt ist, nicht gern gebrauche) hier mit Vortheil zu Hülfe nehmen, was ich aber lieber erst dann thue, wenn ich durch die kleinere Tafel die beiden Stellen, zwischen welchen der Definitivwerth von $A$ fällt schon bestimmt habe, und dann wende ich lieber die Gleichung in ihrer ursprünglichen Form $3A+2B=3P$ an.

Soll z.\ B.\ die Anomalie für Februar $48.33333$, oder für die Zeit nach der Sonnennähe $20^{\mathrm T}87663$ bestimmt werden, so ist nach \textsc{Galle}'s Elementen [Astr.\ Nachrichten Band 20.\ N.\ 474 Berlin 1843 März 25]
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r@{\ }r@{\qquad}r@{\ }r}
$q^{\frac32}\ .\ .\ .\ .\ .\ .$&$7.0809490$&$20.87663\ .\ .\ .\ .$&$1.3196604$\\
$n\BareRoot{16875}\ .\ .$&$2.1534942$&&$9.2344432$\\\cline{1-2}\cline{4-4}
Const.\ Logarithme $=$&$9.2344432$&&$2.0852172$\\[3pt]
&&Also $3P=$&$4.1704344$\\
&&$P=$&$1.3901448$
\end{tabular}}
\end{center}
Mit den kleinen Tafeln findet sich daraus
\[
\begin{array}{ll}
B^{\prime}=0.01806&\quad C^{\prime\prime}=1.39616\\
B^{\prime\prime}=0.01781&\quad C^{\prime\prime\prime}=1.39608
\end{array}
\]
womit die Rechnung schon steht, und $A=1.37827$ wird. \textsc{Matthiessen}'s Tafel gibt genauer $A=1.3782739$. Die weitere Rechnung wird dann
\begin{center}
\begin{tabular}{r@{\ }l}
$A=$&$1.3782739$\\
$3\ .\ .\ .\ .\ .$&$0.4771213$\\\cline{2-2}
&$1.8553952$\\[3pt]
&$0.9276976=\log\operatorname{tang}\ 83^{0}\ 15^{\prime}\ 49^{\prime\prime}53$\\
\multicolumn{2}{r}{und die wahre Anomalie $=\qquad166\ 31\ 39{,}06$}
\end{tabular}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{198}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BERECHNUNG DER ANOMALIE.\par}%
\makebox[12mm][r]{{\large\bfseries 193}}\par\nobreak\smallskip
\noindent Ferner gehört zu
\begin{center}
\begin{tabular}{r@{\ }r}
$A^*=$&$1.8553952$\\
$B^*=$&$0.0060170$\\
$q\ .\ .\ .\ .$&$8.0539660$\\\cline{1-2}
Logarithm des Radius Vector $=$&$9.9153782$
\end{tabular}
\end{center}

Man sieht übrigens, dass diese Methode nichts weiter ist, als eine indirecte Auflösung der bekannten cubischen Gleichung zwischen der Tangente der halben Anomalie und der Sectorfläche, und zugleich, dass meine, oder für schärfere Rechnung die \textsc{Matthiessen}'sche Logarithmentafel auf ganz ähnliche Weise zu einer sehr bequemen Auffindung aller reellen Wurzeln \textit{jeder algebraischen Gleichung, die nicht mehr als drei effective Glieder hat}, benutzt werden kann, wie ich in Beziehung auf die quadratische Gleichung unlängst bei der letzten Ausgabe der \textsc{Vega}'schen Logarithmentafel schon gezeigt habe.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage

\clearpage
\thispagestyle{empty}
\SourceLeaf{199}%
\vspace*{2\baselineskip}
\pdfbookmark[1]{Gauss an Schumacher, 23. November 1847}{orig-schumacher18471123}
\fancyhead[L]{\small GAUSS AN SCHUMACHER}
\begin{center}\large GAUSS AN SCHUMACHER.\end{center}
\begin{center}\parbox{.75\linewidth}{\centering\fontsize{8.2}{10.2}\selectfont\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten herausgegeben von H.\ C.\ \textsc{Schumacher}.\par
Band 27.\ Nr.\ 625.\ S.\ 1.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{flushright}Göttingen, 1847 November 23.\end{flushright}
\par\indent Da die in Nr.\ 615 der A.\ N.\ abgedruckten zweiten Elemente der Iris, welche Herr Prof.\ \textsc{Goldschmidt} gleich nach dem 19.\ September berechnet hatte, auch noch in den folgenden Monaten eine gute Übereinstimmung mit den Beobachtungen gezeigt haben (am 17.\ und 18.\ November war die Differenz von Herrn \textsc{Rümcker}'s Meridianbeobachtung $16^{\prime\prime}$ in ger.\ Aufst.\ und $2^{\prime\prime}$ in der Abweichung), so ist man berechtigt, sie als schon sehr genähert zu betrachten, und ich habe deshalb Herrn Prof.\ \textsc{Goldschmidt} veranlasst, danach den Zodiacus der Iris zu berechnen. Das Resultat dieser Arbeit, welches zur Erleichterung der Nachforschungen auf Identität in frühern Beobachtungen wird dienen können, lasse ich hier nachfolgen.

Indem ich bei dieser Veranlassung den Aufsatz wieder in die Hände nehme, in welchem ich vor 44 Jahren die allgemeine Methode zur Bestimmung der Limiten eines solchen Zodiacus gegeben habe, sehe ich, dass ich darin auch schon die Ausnahmsfälle angedeutet habe, wo das Feld der geocentrischen Erscheinung eines die Sonne nach \textsc{Kepler}'schen Gesetzen umkreisenden Himmelskörpers auf der Himmelskugel entweder gar keine oder nur Eine Limite hat, obgleich die Methode im erstern Falle eine in sich zurücklaufende Linie, im andern zwei solche Linien ergibt. Auch ist die Frage daselbst aufgeworfen, was denn in solchen Ausnahmsfällen diese durch Rechnung gefundenen Linien eigentlich
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{200}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries LIMITEN EINES ZODIACUS.\par}%
\makebox[12mm][r]{{\large\bfseries 195}}\par\nobreak\medskip
\noindent bedeuten. Ich habe mich damals auf diese Andeutungen beschränkt, weil eine weitere Ausführung dort ein Horsd'oeuvre gewesen wäre, und ich auch gern andern das Vergnügen lassen wollte, sich mit einer meiner Meinung nach nicht uninteressanten mathematischen Aufgabe zu beschäftigen. Da mir jedoch nicht bekannt geworden ist, dass ein anderer in der langen Zwischenzeit die mir inzwischen ganz aus dem Gedächtniss gekommene Frage aufgenommen hätte, so ergreife ich diese Gelegenheit, um wenigstens den Hauptnerv des zur Beantwortung nöthigen hier mitzutheilen.

Ein geocentrischer Ort des in Rede stehenden Planeten (oder Cometen) geht hervor, indem man einen Punkt der Bahn des letztern mit einem Punkt der Erdbahn combinirt; es kann aber auch einerlei geocentrischer Ort aus zwei, drei, oder vier verschiedenen Combinationen hervorgehen. Um die Vorstellungen zu fixiren, lege man durch die Sonne eine Ebene, gegen welche die einen vorgegebenen geocentrischen Ort, auf der Himmelskugel, repräsentirende gerade Linie normal ist, und projicire orthographisch auf diese Ebene sowohl die Erdbahn als die Planetenbahn. Beide Projectionen sind Ellipsen, oder allgemeiner Kegelschnitte, die sich entweder gar nicht, oder zweimal oder viermal schneiden werden; eine Berührung ist dabei wie das Verschmelzen zweier Schnitte zu betrachten. Durch jeden Schnitt wird ein geocentrischer Ort vorgestellt, der entweder mit dem vorgegebenen identisch, oder ihm auf der Himmelskugel entgegengesetzt ist, je nachdem von den beiden Punkten der Planetenbahn und der Erdbahn, deren Projection zusammenfällt, der erstere oder der andere höherliegend ist; als obere Seite der Projectionsebene diejenige betrachtet, auf welcher der vorgegebene geocentrische Ort liegt.

Es ist hieraus klar, dass wenn irgend ein Punkt der Himmelskugel. fragweise als geocentrischer Ort, aufgegeben wird, er dies entweder auf gar keine Weise oder auf Eine Art, oder auf zwei, drei oder vier Arten sein kann. Für einen gegebenen Planeten scheidet sich so die ganze Fläche der Himmelskugel in verschiedene Theile, und die nach der von mir gegebenen Methode bestimmten Linien sind, allgemein zu reden, nichts anders, als Scheidungen zwischen zwei Flächentheilen der Kugel, wo die auf der einen Seite liegenden Punkte auf zwei Arten mehr, geocentrische Örter sein können als die auf der andern. Die in den Scheidungslinien liegenden Punkte machen den Übergang, d.\ i.\ sie sind auf Eine Art mehr als die Punkte auf der einen Seite, und auf Eine Art weniger als die
\par\nobreak\smallskip\noindent\makebox[.84\linewidth][r]{{\normalsize\bfseries 25\textsuperscript{*}}}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{201}%
\makebox[12mm][l]{{\large\bfseries 196}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries LIMITEN EINES ZODIACUS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Punkte auf der andern Seite fähig geocentrische Örter zu sein. Übrigens lässt sich auch das Criterium angeben, wonach a priori entschieden wird, auf welcher Seite der Scheidungslinie zwei Auflösungen mehr Statt finden als auf der andern, wobei ich jedoch gegenwärtig mich nicht aufhalten will.

Alle bisher bekannten Planeten haben solche Bahnen, dass die durch die Theorie gefundenen Scheidungslinien immer wahre Limiten sind. Es sind nämlich zwei Scheidungslinien, die die Himmelskugel in drei Flächenräume abtheilen; zwei sind isolirte Flächen, in welche gar keine geocentrische Örter fallen, der dritte zwischen jenen, gürtelartig, enthält alle geocentrischen Örter, und jeder Punkt innerhalb des Gürtels kann auf zwei Arten, jeder Punkt auf der Limite auf Eine Art geocentrischer Ort sein.

Es lassen sich aber fingirte Bahnen denken (Cometenbahnen werden vielleicht mehrere in dem Fall sein, worüber ich jedoch bisher keine Nachforschungen gemacht habe), wo zwei Limiten die Himmelskugel auch in drei Stücke scheiden, und wo der eine Theil gar keine geocentrischen Örter enthält, der andere die geocentrischen zu zwei Arten, der dritte hingegen die Punkte die auf vier verschiedene Arten geocentrische Örter sein können.

Noch weitere Mannigfaltigkeit ergibt sich, wenn Eine Scheidungslinie sich selbst einmal oder zweimal schneidet, eine einfache oder doppelte Schleife bildet. Im ersten Fall wird sie zwei, im zweiten drei Flächenräume von dem gürtelförmigen Theile abtrennen, in denen resp.\ 4 und 0 oder 4, 0, 4 Auflösungsarten Statt finden.

Noch anders verhält es sich mit einer Bahn, die in die Erdbahn wie ein Kettenring eingreift. In einem solchen Fall ist nur Eine zusammenhängende Limitenlinie, also zwei geschiedene Flächentheile, wo die Punkte des einen Theils auf Eine Art, die des andern Theils auf drei Arten geocentrische Örter sein können.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}

\GaussNewcommand{\EarthSymbol}{\Earth}
\clearpage\thispagestyle{empty}\SourceLeaf{202}%
\begin{center}
\vspace*{.22\textheight}
{\Large BEOBACHTUNGEN\par}
\vspace{14mm}
UND\par
\vspace{14mm}
{\Large RECHNUNGEN.\par}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{203}\null\par
\clearpage

\expandafter\def\csname HistoricalNoteText16\endcsname{[Handschriftliche Bemerkung.] Am 31. Dec. schon fast 11 Grad vergl. p. 581 u. 647. [S. 203 d. B.]}
\par\clearpage
\expandafter\def\csname HistoricalNoteText17\endcsname{In den \textsc{Piazzi}'schen Original-Beobachtungen S.\ 565 des November-Stücks sind die Längen der Sonne am 13. Januar und 8. Februar um eine Minute zu gross; alle geocentrische Breiten gegen $10^{\prime\prime}$ zu klein, welches ohne Zweifel daher kommt, dass \textsc{Piazzi} bei der Reduction seiner Beobachtungen sich einer andern Schiefe der Ekliptik und wahrscheinlich jener aus der \textit{Conn.\ d.\ tems Année} IX. zu $23^{\circ}\ 28^{\prime}\ 1^{\prime\prime}$ bedient hat.}
\fancyhead[L]{\small [CERES.]}
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIPageNote}[2]{%
  \par\nobreak\smallskip
  \noindent\rule{.24\linewidth}{.3pt}\par\nobreak\smallskip
  {\footnotesize\indent\hypertarget{native-#1-note}{}*)\enspace
   \csname HistoricalNoteText#2\endcsname\par}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{204}%
\null\par\nobreak
\vspace*{1.5\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres. 1801 December}{orig-ceres180112}
\begin{center}
{\footnotesize
FORTGESETZTE NACHRICHTEN ÜBER DEN LÄNGST VERMUTHETEN NEUEN\\
HAUPT-PLANETEN UNSERES SONNEN-SYSTEMS.\\
{[CERES.]}\par}
\end{center}
\begin{center}
\parbox{.77\linewidth}{%
  \centering\fontsize{8}{10}\selectfont\frenchspacing
  \hrule height .3pt\relax\vspace{3pt}
  Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\\
  herausgegeben vom Freiherrn \textsc{von Zach}. Band III. 1801 December.\par
  \vspace{3pt}\hrule height .3pt\relax
}
\end{center}
\noindent\hspace*{\parindent}—\quad —\quad —\par\nobreak
\fontsize{10.5}{12}\selectfont
\indent Eine grosse Hoffnung der Hülfe und Erleichterung gewähren uns die uns jüngst mitgetheilten Untersuchungen und Berechnungen des Dr.\ \textsc{Gauss} in Braunschweig. Sie geben uns zugleich einen neuen und hohen Grad der Wahrscheinlichkeit, dass das von \textsc{Piazzi} entdeckte neue Gestirn ein wirklich planetarischer Weltkörper sei, welcher sich nach \textsc{Kepler}'schen Gesetzen zwischen der Mars- und Jupiters-Bahn fortbewegt.

Wir eilen mit der Mittheilung seiner Berechnungen um so mehr, da seine neue elliptische Bahn von der elliptischen des Dr.\ \textsc{Burckhardt}, und von den zwei Kreis-Bahnen des Dr.\ \textsc{Olbers} und P.\ \textsc{Piazzi}, welche wir in unseren vorigen Heften, mit hieraus im voraus berechneten Orten des Planeten, mitgetheilt haben, beträchtlich verschieden ist, und ihre Abweichung, in gegenwärtigem Monat, von den \textsc{Gauss}'schen Positionen sich auf 6 bis 7 Grade in geocentrischer Länge erstrecken kann. Es ist daher von Wichtigkeit, diese Bemerkungen den practischen Astronomen bald möglichst mitzutheilen, weil sie dadurch erfahren, dass sie \textit{nothwendig} den Raum am Himmel, worin sie dieses neue und so schwer zu findende Gestirn aufzusuchen haben, um 6 bis 7 Grade weiter nach Osten ausdehnen müssen. Denn 1) liegen nach Dr.\ \textsc{Gauss}'s Rechnung die \textsc{Piazzi}'schen Beobachtungen, wie Dr.\ \textsc{Burckhardt} und \textsc{Olbers} vorausgesetzt haben, weder nahe am Perihelium, noch nahe beim Aphelium, sondern fast mitten zwischen beiden.

2) Ist die Excentricität der Bahn nach seiner Rechnung nicht so ganz unbeträchtlich, wie P.\ \textsc{Piazzi} glaubt, daher denn die nach seinen elliptischen Elementen im voraus berechneten Längen von den nach Kreis-Hypothesen berechneten in gegenwärtigem Monat leicht um 7 Grade\hyperlink{native-204-note}{\textsuperscript{*)}} verschieden sein können.

3) Rechtfertigen die \textsc{Gauss}'schen Elemente die \textsc{Piazzi}'schen Beobachtungen vollkommen, und befreien sie ganz von dem Verdachte eines Mangels an Genauigkeit, wie Dr.\ \textsc{Burckhardt} und \textsc{Olbers} bei der Prüfung durch Differenzen vermuthet hatten.

Alles dieses beweist die \textsc{Gauss}'sche Ellipse. Welches Vertrauen sie daher erwecken muss, werden Astronomen aus der Genauigkeit erkennen, mit welcher sie die sämmtlichen \textsc{Piazzi}'schen Beobachtungen darstellt. Dr.\ \textsc{Gauss} ist zu diesen Berechnungen durch einige Untersuchungen über physische Astronomie
\GaussVIPageNote{204}{16}
\par\clearpage
\thispagestyle{empty}
\normalsize
\noindent\SourceLeaf{205}%
\makebox[12mm][l]{{\large\bfseries 200}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries [CERES].\enspace ELEMENTE I. II.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent veranlasst worden, welche ihn auf einige nicht unerhebliche Zusätze zur Theorie der Bestimmung der Himmelskörper in Kegelschnitten jeder Art geführt hat, und wovon er uns einiges mitzutheilen so gütig war. Wir hoffen unsere astronomischen Leser ein andermal damit zu unterhalten, da uns diese Auseinandersetzung hier zu weit von unserm Gegenstande ablenken würde; wir schränken uns daher blos auf das ein, was unmittelbar auf die Untersuchung der Bahn der \textit{Ceres Ferdinandea} Bezug hat.

Zuerst wählte Dr.\ \textsc{Gauss} zur Bestimmung der Bahn die drei Beobachtungen vom 2. und 22. Jan. und vom 11. Febr., wobei er diese Data ganz so angenommen hat, wie sie in dem Septbr.\ St.\ d.\ M.\ C.\ S.\ 280 gegeben sind. Nach einem eigenthümlichen Verfahren fand er sofort beim vierten Versuche folgende Elemente:
\begin{center}
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{.335\linewidth}l|p{.335\linewidth}l@{}}
Sonnenferne $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$330^{\circ}\ 14^{\prime}\ 33^{\prime\prime}$&\multicolumn{2}{c@{}}{\raisebox{-.5\baselineskip}[0pt][0pt]{Hieraus folgt:}}\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad8\ 50$&&\\
Neigung der Bahn $\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 32\ 19$&grösste Mittelpunkts-Gleichung $\ .\ .\ .$&$9^{\circ}\ 32^{\prime}\ 57^{\prime\prime}$\\
Logarithmus der halben grossen Axe $\ .\ .$&$0.4381058$&halbe grosse Axe $\ .\ .\ .\ .\ .\ .\ .\ .$&$2.74226$\\
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0832836$&siderische Umlaufszeit $\ .\ .\ .\ .\ .\ .$&$1658\frac23$ Tage\\
\multicolumn{2}{@{}p{.47\linewidth}|}{Epoche: 31. Dec. 1800 im mittl.\ Mittag zu Palermo}&tägliche siderische mittlere Bewegung&$781^{\prime\prime}.355$\\
mittlere heliocentrische Länge: $\ .\ .\ .$&$77^{\circ}\ 54^{\prime}\ 29^{\prime\prime}$&&
\end{tabular}}
\end{center}
\par\indent Diese Elemente stellen die beiden äussern Beobachtungen genau, die mittlere mit $2^{\prime\prime}$ Fehler in Länge und Breite dar. Auf Aberration und Präcession ist gehörig Rücksicht genommen worden.

Nach diesem ersten glücklichen Versuche unternahm Dr.\ \textsc{Gauss} eine zweite Berechnung dieser Bahn. Er liess die Beobachtungen vom 2. und 22. Jan. weg, und wählte anstatt derselben die vom 1. und 21. Jan., in Verbindung mit der vom 11. Febr., welche er nicht weglassen wollte, damit die Zwischenzeit so gross als möglich bliebe. Diese Rechnung hat ihm, bei der vierten Hypothese, folgende Elemente gegeben:
\begin{center}
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
}
\end{center}
\Needspace{15\baselineskip}
\par\indent Nach diesen Elementen stimmen sämmtliche im September-Hefte S.\ 280 angeführte \textsc{Piazzi}'sche Beobachtungen folgendermaassen:
\begin{center}
{\fontsize{8}{9.6}\selectfont\setlength{\tabcolsep}{1.08pt}
\setlength{\arrayrulewidth}{.3pt}\setlength{\doublerulesep}{1pt}
%
}
\end{center}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{206}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries [CERES].\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{{\large\bfseries 201}}\par\nobreak\medskip
\indent So vortrefflich diese Übereinstimmung ist, so hält es Dr.\ \textsc{Gauss} doch selbst für sehr möglich, dass seine Elemente sich von den wahren beträchtlich mehr entfernen können, als sie unter sich abweichen, da der durchlaufene Theil der Bahn so klein ist, und von der ersten bis zur letzten Beobachtung nur $9^{\circ}\ 15^{\prime}\ 35^{\prime\prime}$ beträgt. Indessen da diese Bahn doch \textit{möglich}, wo nicht \textit{höchst wahrscheinlich} ist: so haben practische Astronomen doppelt Ursache, auf dieselbe bei Aufsuchung dieses Gestirns Rücksicht zu nehmen und sie zu ihrem vorzüglichsten Leitfaden zu wählen, da von allen bisher versuchten und berechneten Bahnen keine eine solche nahe und genaue Vereinigung aller Beobachtungen darstellt, als eben diese \textsc{Gauss}'sche Ellipse.

Übrigens bemerken wir noch, dass Dr.\ \textsc{Gauss}, bei allen diesen Berechnungen sowol auf den im October-Hefte S.\ 365 angezeigten Druckfehler von einer Minute in dem Orte der Sonne, als auch auf einen zweiten beim 13. Jan., ebenfalls bei der Länge der Sonne vorgefallenen, Rücksicht genommen, und diese letzte zu $9^{\mathrm z}\ 23^{\circ}\ 13^{\prime}\ 13.^{\prime\prime}8$ vorausgesetzt habe.

So weit war Dr.\ \textsc{Gauss} in seinen Berechnungen der Bahn der \textit{Ceres Ferdinandea} gekommen, als er sie uns mitzutheilen so gütig war. Wir hatten indessen die \textsc{Piazzi}'sche Abhandlung, nebst seinen verbesserten Beobachtungen erhalten, wovon wir im November-Hefte einen getreuen Auszug mitgetheilt haben. So gering aber auch diese Veränderungen, worunter die um $15^{\prime\prime}$ verminderte gerade Aufsteigung vom 11. Febr. die beträchtlichste ist, und wodurch die vorigen Elemente nur wenig geändert werden: so haben sich doch hier und da einige bedeutendere Druck- und Rechnungsfehler bei der Reduction dieser Beobachtungen eingeschlichen; und da sich diese Fehler leicht wegschaffen, und die Elemente hiernach bald verbessern liessen: so theilten wir dem Dr.\ \textsc{Gauss} die sämmtlichen \textsc{Piazzi}'schen Beobachtungen in der Italienischen Originalschrift zu diesem Behufe mit. Allein ehe er noch unsere Zuschrift erhielt, hatte er bereits den Anfang mit der Berechnung einer neuen Bahn gemacht. So gering auch die Abweichungen seiner zweiten Elemente von den Beobachtungen schon waren: so hatten sie doch noch eine sehr auffallende Regularität, woraus sich mit Gewissheit vorhersehen liess, dass man die Fehler noch beträchtlicher vermindern könne. Er machte den Versuch, und da er beim Empfang der ihm zugeschickten verbesserten Beobachtungen, so wie sie \textsc{Piazzi} selbst reducirt und berechnet hatte, diese Arbeit schon grösstentheils zu Ende gebracht hatte: so hielt er es für gut, sie erst ganz zu vollenden, um so mehr, da er voraus wusste, dass die Länge nach den neuen Elementen für den 11. Febr. um $6^{\prime\prime}$ kleiner ausfallen, und sich also der berichtigten, ihm bis dahin natürlich unbekannten Angabe der Beobachtung schon von selbst fast um die Hälfte nähern würde. Auf diese Art fand er folgende \textit{dritte} Elemente:
\begin{center}
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{.335\linewidth}l|p{.335\linewidth}l@{}}
Sonnenferne $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$326^{\circ}\ 53^{\prime}\ 50^{\prime\prime}$&\multicolumn{2}{c@{}}{\raisebox{-.5\baselineskip}[0pt][0pt]{Hieraus ferner:}}\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad1\ 44$&&\\
Neigung der Bahn $\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 36\ 21$&Grösste Mittelpunkts-Gleichung $\ .\ .\ .$&$9^{\circ}\ 23^{\prime}\ 57^{\prime\prime}$\\
Logarithmus der halben grossen Axe $\ .$&$0.4414902$&Tägliche siderische mittl.\ hel.\ Bewegung&$772^{\prime\prime}275$\\
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0819603$&Tägliche tropische helioc.\ Bewegung $\ .$&$772.413$\\
Epoche $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$77^{\circ}\ 34^{\prime}\ 28^{\prime\prime}$&Tropische Umlaufszeit $\ .\ .\ .\ .\ .\ .$&$1677.8$ Tage
\end{tabular}}
\end{center}
\par\indent Diese Elemente stellen die von uns reducirten und im September-Hefte S.\ 280 angeführten \textsc{Piazzi}'schen Beobachtungen folgendermaassen dar:
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{207}%
\makebox[12mm][l]{{\large\bfseries 202}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries [CERES].\enspace ELEMENTE IV.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
{\fontsize{8}{9.6}\selectfont\setlength{\tabcolsep}{1.25pt}
\setlength{\arrayrulewidth}{.3pt}\setlength{\doublerulesep}{1pt}
\begin{tabular}{r|r|r|r|r||r|r|r|r|r}
\raisebox{-.5\baselineskip}[0pt][0pt]{1801}&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c||}{Fehler der}&\raisebox{-.5\baselineskip}[0pt][0pt]{1801}&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{Fehler der}\\
&Länge&Breite&Länge&Breite&&Länge&Breite&Länge&Breite\\\hline
Jan.\ 1&$53^{\circ}\ 23^{\prime}\ 2^{\prime\prime}34$&$3^{\circ}\ 6^{\prime}\ 43^{\prime\prime}63$&$+4^{\prime\prime}04$&$+1^{\prime\prime}53$&Jan.\ 23&$53^{\circ}\ 44^{\prime}\ 14^{\prime\prime}08$&$1^{\circ}\ 38^{\prime}\ 49^{\prime\prime}44$&$-1^{\prime\prime}62$&$-2^{\prime\prime}66$\\
2&$53\ 19\ 41.24$&$3\ 2\ 25.68$&$-3.06$&$+0.78$&28&$54\ 15\ 17.11$&$1\ 21\ 5.91$&$+1.41$&$-0.99$\\
3&$53\ 16\ 48.05$&$2\ 58\ 8.97$&$-10.35$&$-0.93$&30&$54\ 30\ 9.76$&$1\ 14\ 15.12$&$+0.76$&$-0.88$\\
4&$53\ 14\ 18.47$&$2\ 53\ 53.79$&$+2.97$&$-1.81$&31&$54\ 38\ 6.44$&$1\ 10\ 52.81$&$-0.86$&$-1.79$\\
10&$53\ 7\ 58.37$&$2\ 28\ 57.12$&$-0.73$&$-3.48$&Febr.\ 1&$54\ 46\ 23.22$&$1\ 7\ 32.54$&$+3.92$&$+1.64$\\
13&$53\ 10\ 21.60$&$2\ 16\ 52.89$&$-16.00$&$-6.81$&2&$54\ 54\ 59.71$&$1\ 4\ 14.30$&$+1.81$&$+3.80$\\
14&$53\ 11\ 57.70$&$2\ 12\ 55.36$&$-3.50$&$-1.34$&5&$55\ 22\ 44.30$&$0\ 54\ 31.72$&$+0.90$&$+2.82$\\
19&$53\ 26\ 0.59$&$1\ 53\ 38.01$&$+1.39$&$-0.19$&8&$55\ 53\ 17.01$&$0\ 45\ 6.65$&$-12.49$&$+1.63$\\
21&$53\ 34\ 21.99$&$1\ 46\ 9.53$&$+0.69$&$+3.53$&11&$56\ 26\ 34.10$&$0\ 35\ 58.96$&$-5.90$&$-3.94$\\
22&$53\ 39\ 6.69$&$1\ 42\ 28.45$&$+4.89$&$+0.35$&\multicolumn{5}{l}{}
\end{tabular}}
\end{center}
\Needspace{38\baselineskip}
\fontsize{10.5}{11.5}\selectfont
\par\indent Die von \textsc{Piazzi} angezeigten Fehler und Verbesserungen geben nunmehr folgende Abänderungen: Wegen der um $15^{\prime\prime}$ verminderten geraden Aufsteigung vom 11. Febr. wird, mit $23^{\circ}\ 28^{\prime}\ 12^{\prime\prime}$ Schiefe der Ekliptik, die Länge $56^{\circ}\ 26^{\prime}\ 26^{\prime\prime}1$, die Breite $35^{\prime}\ 59^{\prime\prime}7$: also Fehler der Länge $+8^{\prime\prime}0$, Fehler der Breite $-0^{\prime\prime}74$. Beim Nachrechnen der Reduction der geraden Aufsteigung und Abweichung bei denjenigen Beobachtungen, wo \textsc{Piazzi}'s Angaben beträchtlich von den unsrigen abweichen, fand Dr.\ \textsc{Gauss} die Länge am 8. Febr. $55^{\circ}\ 53^{\prime}\ 17^{\prime\prime}7$: folglich ist der Fehler $-0^{\prime\prime}7$\hyperlink{native-207-note}{\textsuperscript{*)}}. Das übrige, und auch selbst die bei \textsc{Piazzi} so stark abweichende Länge am 13. Januar findet Dr.\ \textsc{Gauss}, wie bei uns. Da diese Beobachtung sowohl von diesen letzten als auch von den vorigen Elementen gerade am meisten abweicht und sich nicht genau darstellen lässt, ohne den übrigen Beobachtungen Zwang anzuthun: so vermuthet Dr.\ \textsc{Gauss}, dass irgend dabei ein kleines Versehen vorgefallen sei. Übrigens sieht man leicht, dass die übrigen von \textsc{Piazzi} angegebenen kleinen Verbesserungen (Novembr.-St.\ S.\ 573) die Genauigkeit, womit die Beobachtungen durch diese letzten Elemente dargestellt werden, wenig ändert.

So gering indessen alle Fehler sind, so hat Dr.\ \textsc{Gauss} doch noch einen vierten Versuch gemacht, die Genauigkeit noch etwas zu vergrössern. Die Längenfehler sind bei diesen letzten Elementen im Februar sämmtlich positiv, wenn man die kleinen Verbesserungen von \textsc{Piazzi} noch in Betrachtung zieht; auch die Breitenfehler neigen sich gegen das Ende so ziemlich nach einer Seite. Dr.\ \textsc{Gauss} hat daher neue Elemente gesucht, wonach die berechneten Längen und Breiten im Februar etwas kleiner werden, indem die übrigen ungefähr dieselbe Grösse behalten. Ob er gleich diese Elemente mit den sämmtlichen Beobachtungen nicht verglichen hat, welches zum Theil auch ganz überflüssig ist: so glaubt er doch im voraus versichern zu können, dass sie zwischen den Beobachtungen, so viel sich thun lässt, das Mittel halten, und dass die Fehler bei keiner Beobachtung (die vom 3. und 13. Januar ausgenommen) über $5^{\prime\prime}$ in Länge und Breite gehen, gar keine Regularität mehr haben, sondern eine ganz irreguläre Abwechselung der Zeichen geben. Dr.\ \textsc{Gauss} zweifelt nicht ohne Grund, ob man \textit{bei eben den Datis} eine \textit{merklich grössere} Übereinstimmung bei andern Elementen finden könne, womit er indessen durchaus nicht sagen oder verstanden wissen will, dass andere erheblich verschiedene Elemente eine ähnliche Übereinstimmung nicht gewähren könnten; zumal wenn bei dieser delicaten Rechnung, wo wenige Secunden schon einen merklichen Ausschlag geben, etwas andere Bestimmungen von der Sonne gebraucht würden. So ist die Länge der Sonne bei \textsc{Piazzi} im Februar von der unsrigen um eine halbe Minute verschieden, wiewohl gerade hier in der Nähe der Quadratur der Einfluss der Sonnen-Länge geringer ist, als in andern Lagen. Dr.\ \textsc{Gauss} glaubt daher, dass es nicht undienlich wäre, wenn man die Fehler der Sonnen-
\GaussVIPageNote{207}{17}
\par\clearpage
\normalsize
\thispagestyle{empty}
\noindent\SourceLeaf{208}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries [CERES].\enspace ELEMENTE IV.\par}%
\makebox[12mm][r]{{\large\bfseries 203}}\par\nobreak\medskip
\noindent tafeln aus sehr genauen Beobachtungen für diese Zeiten bestimmmte, und die Örter der Sonne hienach verbesserte. Diese \textit{vierten} Elemente sind nun folgende:
\begin{center}
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{.335\linewidth}l|p{.335\linewidth}l@{}}
Sonnenferne $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$326^{\circ}\ 27^{\prime}\ 38^{\prime\prime}$&\multicolumn{2}{c@{}}{\raisebox{-.5\baselineskip}[0pt][0pt]{Hieraus:}}\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad0\ 44$&&\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 36\ 57$&grösste Mittelpunkts-Gleichung $\ .\ .\ .\ .$&$9^{\circ}\ 27^{\prime}\ 41^{\prime\prime}$\\
Logarithmus der halben grossen Axe $\ .$&$0.4420527$&\multicolumn{2}{@{\hspace{2pt}}l@{}}{tägliche mittlere helioc.\ tropische Bewe-}\\
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0825017$&\hspace*{.8em}gung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$770^{\prime\prime}914$\\
Epoche 1800 31. Dec.\ $\ .\ .\ .\ .\ .\ .\ .$&$77^{\circ}\ 36^{\prime}\ 34^{\prime\prime}$&&
\end{tabular}}
\end{center}
\par\indent Aus diesen Elementen hat Dr.\ \textsc{Gauss} folgende Örter der \textit{Ceres Ferdinandea} im voraus berechnet. Die Zeit ist mittlere für Mitternacht in \textit{Palermo}.
\begin{center}
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|r|r|r|r|r}
1801&\shortstack{Geocentri-\\sche Länge}&\shortstack{Geocentri-\\sche Breite\\nördlich}&\shortstack{Logarithm.\\des Ab-\\standes von\\der $\Earth$}&\shortstack{Logarithm.\\des Ab-\\standes von\\der $\odot$}&\shortstack{Verhält-\\niss der ge-\\sehenen\\Helligkeit}\\\hline
November 25&$5^{\mathrm z}\ 20^{\circ}\ 16^{\prime}$&$9^{\circ}\ 25^{\prime}$&$0.42181$&$0.40468$&$0.6102$\\
December 1&$5\ 22\ 15$&$9\ 48$&$0.40940$&$0.40472$&$0.6459$\\
7&$5\ 24\ 7$&$10\ 12$&$0.39643$&$0.40479$&$0.6855$\\
13&$5\ 25\ 51$&$10\ 37$&$0.38296$&$0.40488$&$0.7290$\\
19&$5\ 27\ 27$&$11\ 4$&$0.36902$&$0.40499$&$0.7770$\\
25&$5\ 28\ 53$&$11\ 32$&$0.35468$&$0.40512$&$0.8295$\\
31&$6\ 0\ 10$&$12\ 1$&$0.34000$&$0.40528$&$0.8869$
\end{tabular}}
\end{center}
\par\indent Sollte man den Ort des Planeten nach diesen Elementen genauer, oder auf eine längere Zeit berechnen wollen: so setzen wir zu diesem Behufe noch folgende Formeln hierher:

\begingroup\small
\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{3pt}
\Needspace{6\baselineskip}
\begin{center}1) Zur Berechnung der Mittelpunkts-Gleichung $=M$\end{center}
\[
\begin{aligned}
M={}&-34005^{\prime\prime}494\ \mathrm{Sin.\ Anom.\ med.}\\
&+1750^{\prime\prime}951\ \mathrm{Sin.}\ 2\ \mathrm{A.\ m.}-124^{\prime\prime}951\ \mathrm{Sin.}\ 3\ \mathrm{A.\ m}\\
&+10^{\prime\prime}192\ \mathrm{Sin.}\ 4\ \mathrm{A.\ m.}-0^{\prime\prime}901\ \mathrm{Sin.}\ 5\ \mathrm{A.\ m.}\\
&+0^{\prime\prime}083\ \mathrm{Sin.}\ 6\ \mathrm{A.\ m.}
\end{aligned}
\]
\Needspace{11\baselineskip}
\begin{center}2) Für den Radius Vector $=r$\end{center}
\[
\begin{aligned}
r={}&2.776695+0.2373586\ \mathrm{Cosin.\ Anom.\ med.}\\
&-0.0093752\ \mathrm{Cosin.}\ 2\ \mathrm{A.\ m.}\\
&+0.0005789\ \mathrm{Cosin.}\ 3\ \mathrm{A.\ m.}\\
&-0.0000423\ \mathrm{Cosin.}\ 4\ \mathrm{A.\ m.}\\
&+0.0000034\ \mathrm{Cosin.}\ 5\ \mathrm{A.\ m.}\\
&-0.0000003\ \mathrm{Cosin.}\ 6\ \mathrm{A.\ m.}
\end{aligned}
\]
\[
\text{Oder:}\quad r=\frac{7.60570}{2.767278\pm0.2283053\ \mathrm{Cosin.\ Anom.\ ver.}}
\]
\Needspace{4\baselineskip}
\begin{center}3) Für die heliocentrische Breite $=\lambda$.\end{center}
\[
\mathrm{Log.\ Sin.}\ \lambda=9.2653438+\mathrm{Log.\ Sin.\ Arg.\ Latit.}
\]
\Needspace{5\baselineskip}
\begin{center}4) Für die Reduction der heliocentr.\ Länge auf die Erdbahn $=\varepsilon$.\end{center}
\[
\begin{aligned}
\alpha)&\quad\mathrm{Log.\ Tang.}\ \varphi=9.9925025+\mathrm{Log.\ Tang.\ Arg.\ Latit.}\\
\beta)&\quad\varepsilon=\mathrm{Arg.\ Latit.}-\varphi.
\end{aligned}
\]
\Needspace{8\baselineskip}
\begin{center}5) Für die Reduction des Radius Vector, oder curtirte Distanz $=\rho$.\end{center}
\[
\rho=\mathrm{Cosin.\ Latit.\ helioc.}\times\mathrm{Distant.\ vera.}
\]
\begin{center}Oder für den Logarithm.\ der Verkürzung selbst $=\mathrm{Log.}\ \mu$.\end{center}
\[
\mathrm{Log.}\ \mu=10.000000-\mathrm{Log.\ Cosin.\ Latit.\ helioc.}
\]
\Needspace{5\baselineskip}
\begin{center}6) Für die Aberration des Lichts, in Länge, Breite, Grade Aufsteigung und Abweichung $=a$.\end{center}
\[
\begin{aligned}
\mathrm{Log.}\ a={}&\pm\mathrm{Log.\ Dist.}\ \text{à}\ \Earth+\mathrm{Log.\ mot.\ horar.\ geoc.}\\
&+\mathrm{Log.}\ 7.751007.
\end{aligned}
\]
\endgroup
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{209}%
\makebox[12mm][l]{{\large\bfseries 204}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries [CERES].\enspace ELEMENTE IV.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Wir beschliessen diese Nachricht mit einer Bemerkung des Dr.\ \textsc{Gauss} über die Neigung der Bahn der \textit{Ceres}, welche wegen ihrer Grösse vielen Astronomen so auffallend war. Ob er gleich mit dem Urtheil einiger Astronomen ganz einverstanden ist, dass wir durch keinen physischen Grund berechtigt werden, bei allen Weltkörpern unseres Sonnen-Systems, die eine kreisähnliche Bahn haben, auch eine geringe Neigung gegen die Ekliptik zu erwarten: so scheint ihm doch, dass das Paradoxe davon beträchtlich vermindert werde, und die Analogie sich doch einigermassen retten lasse, wenn man nur diese Planeten-Bahn, wie \textsc{La Place} bei den Bahnen der Uranus-Trabanten gethan hat (\textit{A.\ G.\ E.}\ II B.\ S.\ 259) auf ihre eigentliche Ebene, auf welche man sie beziehen muss, nämlich auf den Sonnen-Aequator, bezogen haben wird. Wenn wir die Ebenen der sämmtlichen Planeten unter einander vergleichen, so zeigt sich alsdann, dass die Bahn der \textit{Ceres} gegen die Bahn keines einzigen andern Planeten so gross ist, als gegen die Erdbahn. Vergleichen wir also die Bahn der \textit{Ceres} mit der Erdbahn, so vergleichen wir gerade die beiden Extreme unseres Sonnen-Systems. Denkt man sich aber eine Ebene, die zwischen den Ebenen sämmtlicher \textit{acht} Planeten-Bahnen ungefähr in der Mitte liegt: so sind die Neigungen gegen dieselbe alle klein genug. Es scheint sehr merkwürdig, dass gerade der Sonnen-Aequator ungefähr eine solche Lage hat; nur mit der Einschränkung, dass die Bahn der \textit{Ceres} nebst denen der Venus und des Mercur am wenigsten, etwa 3 bis 4 Grade, die Bahn der Erde hingegen gerade am meisten dagegen geneigt ist.
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachricht. Ceres. 1802 Februar}{orig-ceres180202}
\begin{center}\small
FORTGESETZTE NACHRICHT ÜBER DEN NEUEN HAUPT-PLANETEN.\par
[CERES.]\par
\end{center}
\begin{center}\parbox{.66\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. 1802 Februar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
—\quad —\quad —\quad „In der That bewundernswürdig ist die Übereinstimmung der Abweichungen der \textsc{Piazzi}'schen Beobachtungen, sowol unter sich, als mit der Rechnung, und gerade dies bestärkt meine Hoffnung, dass meine Elemente zur Auffindung hinreichend genau sein werden. Denn gerade die Breiten-Beobachtungen, die von den Abweichungen am meisten abhängen, haben auf die Zustimmung der Elemente den grössten Einfluss; eine Änderung von $20^{\prime\prime}$ in der Breite, wenn man sie bei den äussern Beobachtungen positiv und bei den mittleren negativ anbrächte, oder umgekehrt, würde die Ellipse total ändern. Mit dieser Bemerkung hängt eine andere zusammen, die aber dann erst ihren vollen Werth erhält, wenn die Wiederauffindung geglückt sein, und die aus den Beobachtungen abgeleiteten Elemente bestätigen wird, dass wir dieselbe in diesem Falle hauptsächlich der starken Neigung der Bahn verdanken werden. Fiele die Bahn mit der Ekliptik zusammen: so würde man wol darauf Verzicht thun müssen, wenigstens würde die Ungewissheit nach einem Jahr in der Länge ausserordentlich gross, und vielleicht ein Paar Zeichen betragen, obwol diese Zone alsdann fast gar keine Breite haben würde. Man sieht den Grund davon leicht ein, wenn man erwägt, dass alsdann zur Bestimmung der Ellipse nothwendig vier Längen erfordert würden, dass folglich zweien äussern und einer mittleren Beobachtung durch unendlich viele Ellipsen, und vielleicht auch Parabeln und Hyperbeln vollkommen Genüge geleistet werden könnte, und da bei der Kleinheit der Reihe der Beobachtungen leicht zu ermessen
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{210}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\quad ELEMENTE V.\par}%
\makebox[12mm][r]{{\large\bfseries 205}}\par\nobreak\medskip
\noindent „ist, dass Elemente, die zwei äussere und eine mittlere Beobachtung darstellen, auch von der ganzen Reihe wenig abweichen können: so würde folglich der Kegelschnitt fast ganz unbestimmt sein...“

Wie richtig Dr.\ \textsc{Gauss} hierin geurtheilt habe, liegt nun bei Wiederauffindung der \textit{Ceres} am Tage, und die nahe Übereinkunft seiner Elemente mit den jetzigen Beobachtungen bestätigt es. Ja, ohne die scharfsinnigen Bemühungen und Berechnungen des Dr.\ \textsc{Gauss} hätten wir die \textit{Ceres} vielleicht nicht wieder gefunden, der grössere und schönere Theil des Verdienstes gebührt daher ihm. Derselben Meinung ist auch der würdige Dr.\ \textsc{Olbers}; er schreibt an den Herausgeber: „Mit Vergnügen werden Sie bemerkt haben, wie genau Dr.\ \textsc{Gauss}'s Ellipse mit den Beobachtungen der \textit{Ceres} stimmt. Melden Sie doch dies diesem würdigen Gelehrten, unter Bezeugung meiner ganz besondern Hochachtung. Ohne seine mühsamen Untersuchungen über die elliptischen Elemente dieses Planeten würden wir diesen vielleicht gar nicht wiedergefunden haben. Ich wenigstens hätte ihn nicht so weit ostwärts gesucht.“
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres Ferdinandea. 1802 März}{orig-ceres180203}
\begin{center}\small
FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPT-PLANETEN.\par
CERES FERDINANDEA.\par
\end{center}
\begin{center}\parbox{.80\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band V. S. 263—282. 1802 März.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
—\quad —\quad —\quad „Ich kann nicht umhin, schreibt dieser verdienstvolle Gelehrte [\textsc{Gauss}], hier noch zu erwähnen, was für eine Wohlthat für die Astronomie bei dieser Gelegenheit das Dasein einer Zeitschrift, wie die M.\ C.\ gewesen ist. Mit welcher Lauigkeit und Gleichgültigkeit würde man nicht \textsc{Piazzi}'s Entdeckung aufgenommen haben, wenn Sie nicht durch Ihre Zeitschrift alle Nachrichten darüber gesammelt, auf das schnellste verbreitet, das allgemeine Interesse erweckt, Gründe und Gegengründe abgewogen, und den Planetismus dieses Gestirns zur höchsten Wahrscheinlichkeit gebracht hätten. Wahrscheinlich hätten nur wenige Astronomen sich die Mühe gegeben, es wieder aufzusuchen, da selbst aller jetzigen Astronomen Lehrer und Meister noch vor kurzem den neuen Planeten so stark bezweifelte?“ —\quad —\quad —

—\quad —\quad Wir haben unsern Lesern in dem December-Hefte vorigen Jahres S.\ 646 [S.\ 203 d.\ B.] alle nach und nach von Dr.\ \textsc{Gauss} berechnete und bis zum \textit{vierten mal} nach \textsc{Piazzi}'schen Beobachtungen verbesserte Elemente der Bahn mitgetheilt. In diesen \textit{vierten} Elementen hatte Dr.\ \textsc{Gauss} in der Folge noch folgende kleine Veränderungen gemacht:
\begin{quote}
$\AscendingNode\ 81^{\circ}\ 0^{\prime}\ 13^{\prime\prime}39$, Sonnenferne $326^{\circ}\ 27^{\prime}\ 41^{\prime\prime}93$, Epoche $77^{\circ}\ 36^{\prime}\ 38^{\prime\prime}35$, Neigung $10^{\circ}\ 37^{\prime}\ 1^{\prime\prime}98$.
\end{quote}
Das übrige blieb ungeändert. —\quad —

—\quad —\quad —\quad Wir haben es schon in dem vorhergehenden Februar-Hefte S.\ 178 erwähnt, dass uns Dr.\ \textsc{Gauss}, noch vor der Auffindung der \textit{Ceres}, eine zum \textit{fünften mal} verbesserte Bahn dieses Planeten zugeschickt hatte. Wir wollen daher auch diese vorerst zur historischen Kenntniss unserer astronomischen Leser gelangen lassen. Dr.\ \textsc{Gauss} unterwarf die \textsc{Piazzi}'schen Beobachtungen einer wiederholten sorgfältigen Berechnung der elliptischen Bahn, wobei er auf Nutation, Aberration und Parallaxe auf das genaueste Rücksicht nahm. Hieraus entstanden folgende fünfte Elemente:
\par\GaussVIGathering{VI.}{27}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{211}%
\makebox[12mm][l]{{\large\bfseries 206}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\quad ELEMENTE VI.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}(V)\end{center}
\begin{center}\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2.5pt}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
Sonnenferne $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$324^{\circ}\ 37^{\prime}\ 11^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$80\ 59\ 12$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 37\ 9^{\prime\prime}55$\\
Logarithmus der halben grossen Axe&$0.4446804$
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0879111$\\
tägliche mittl.\ helioc.\ mittl.\ Bewegung&$763^{\prime\prime}950$\\
Epoche 1800 31. December $\ .\ .\ .\ .$&$78^{\circ}\ 5^{\prime}\ 16^{\prime\prime}6$\\
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
Es wäre überflüssig, hier die schöne Übereinstimmung dieser Elemente mit den \textsc{Piazzi}'schen Beobachtungen zu zeigen, welche Dr.\ \textsc{Gauss} auf das sorgfältigste berechnet und bis auf ein Paar Secunden genau dargestellt hatte.

Als ich dem Dr.\ \textsc{Gauss} die Nachricht von der glücklichen Auffindung der so sehnlichst erwarteten \textit{Ceres}, und meine drei ersten Beobachtungen derselben mitgetheilt hatte, so war das erste, was er nach Empfang derselben that, dass er sie sogleich nach seinen oben angezeigten V\textsuperscript{ten} Elementen berechnete. Er fand den Fehler bei der ersten Beobachtung vom 7. December in AR $+24^{\prime}\ 8^{\prime\prime}$; bei der zweiten vom 11. Januar $+30^{\prime}\ 53^{\prime\prime}$; bei der dritten vom 16. Januar $+31^{\prime}\ 53^{\prime\prime}$. Nach seinen IV\textsuperscript{ten} (verbesserten) Elementen weichen sie nach einem Überschlage in folgender Ordnung ab: $+14\frac12$ Minuten $+19\frac34$ Minuten $+20\frac12$ Minuten. Dass diese IV Elemente der Wahrheit etwas näher kommen, als die V\textsuperscript{ten}, hält Dr.\ \textsc{Gauss} für Zufall; vielleicht ist es aber auch zum Theil Folge der Einwirkung der Planeten-Störungen bei den \textsc{Piazzi}'schen Beobachtungen, besonders auf die Breiten. Soviel Dr.\ \textsc{Gauss} aus den zwei ersten \textsc{Olbers}'schen Beobachtungen schliessen konnte, welche er inzwischen erhalten hatte, so stimmten die Breiten mit beiden Elementen bis auf ein Paar Minuten, und die Differenz in den Declinationen war hauptsächlich nur Folge von den Längen-Differenzen. Indessen ehe Dr.\ \textsc{Gauss} weitere Beobachtungen von mir erhielt, konnte er der Versuchung nicht widerstehen, eine provisorische Correction seiner Elemente vorzunehmen. Er hielt sich dabei an meine beiden geraden Aufsteigungen vom 7. December und 16. Januar, und so fand er folgende VI\textsuperscript{ten} Elemente, nach einer mit aller möglichen Sorgfalt geführten Rechnung, welche um so nöthiger war, da der geringste Fehler die ganze Arbeit unnütz gemacht hätte.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\sbox{0}{\begin{tabular}{@{}lll@{}}
Epoche 1801 Palermer Meridian $\ .\ .$&$77^{\circ}\ 24^{\prime}\ 55^{\prime\prime}9$&\\
—\quad1802\quad—\quad— $\ .\ .$&$155\ 33\ 35.1$&\\
Tägliche mittlere tropische Bewegung&$770^{\prime\prime}7376$&\\
Tropische Umlaufszeit $\ .\ .\ .\ .\ .\ .$&1681 Tage 12 St.\ 9 Min.&\\
Logarithmus der halben grossen Axe&$0.4421189$&\\
$\begin{array}[t]{@{}l@{}}\text{Sonnenferne}\ .\ .\ .\ .\ .\ .\ .\ .\ .\\
\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\end{array}$
&$\left.\begin{array}[t]{@{}l@{}}326^{\circ}\ 14^{\prime}\ 45^{\prime\prime}\\80\ 58\ 55\end{array}\right\}$
&\parbox[t]{.34\linewidth}{31. December 1800, siderisch ruhend angenommen}\\
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.08086253$&\\
grösste Mittelpunktsgleichung $\ .\ .\ .$&$9^{\circ}\ 16^{\prime}\ 23^{\prime\prime}$&\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 37\ 51$&\\
\end{tabular}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup
\end{center}
Es lag in der Natur der bei dieser Rechnung gebrauchten Methode, dass durch diese Elemente die \textsc{Piazzi}'schen Beobachtungen fast eben so scharf dargestellt werden, als durch die V\textsuperscript{ten} Elemente. Allein es war nicht zu erwarten, dass gleich durch diese erste Verbesserung die Fehler bei den beiden neuen Beobachtungen sogleich von einem halben Grad auf Null gebracht würden. Inzwischen als Dr.\ \textsc{Gauss} nach diesen neuen Elementen die beiden dabei zum Grunde gelegten geraden Aufsteigungen berechnet hatte, fand er doch die Übereinstimmung grösser, als er gehofft hatte. Der Fehler bei der ersten Beobachtung war nur $+3^{\prime\prime}0$, in der letzten $+9^{\prime\prime}9$. Dr.\ \textsc{Gauss} hatte nun ferner drei neue Beobachtungen von mir, welche ich ihm unterdessen zugeschickt hatte, nach diesen Elementen berechnet, und fand folgende Übereinstimmung der geraden Aufsteigungen.

\par\clearpage
\endgroup
\GaussNewcommand{\CeresSymbol}{\Ceres}
\global\let\CeresSymbol\CeresSymbol
\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{212}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace ELEMENTE VII.\par}%
\makebox[12mm][r]{{\large\bfseries 207}}\par\nobreak\medskip
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r}
\multicolumn{2}{c|}{Seeberg}&\shortstack{Berechnete\\Asc. rect. $\Ceres$}&\shortstack{Unter-\\schied}&\shortstack{Berechnete\\Abweichung}\\\hline
1801 December&7&$178^{\circ}\ 33^{\prime}\ 33^{\prime\prime}6$&$+3^{\prime\prime}0$&$11^{\circ}\ 47^{\prime}\ 33^{\prime\prime}$ N\\
1802 Januar&11&$186\ 46\ 9.3$&$+19.3$&$11\ 15\ 41$\\
—&; 16&$187\ 28\ 3.1$&$+9.9$&$11\ 26\ 40$\\
—&22&$188\ 6\ 45.9$&$+20.1$&$11\ 45\ 18$\\
—&25&$188\ 21\ 6.5$&$+27.3$&$11\ 56\ 49$
\end{tabular}}
\end{center}
Da bei Bestimmung dieser Elemente keine andere Breiten gebraucht worden als die \textsc{Piazzi}'schen, die alle sehr nahe beim Knoten liegen: so kann man von der Neigung noch keine grosse Schärfe fordern. Inzwischen glaubt Dr.\ \textsc{Gauss} nach einem Überschlag der \textsc{Olbers}'schen Declinationen, dass sie kaum mehr als eine Minute fehlerhaft sein dürfte. Dies ist auch ein neuer Beweis für die vorzügliche Güte der \textsc{Piazzi}'schen Declinationen.

Diese VI\textsuperscript{ten} Elemente werden in der Folge noch immer bedeutende Verbesserungen bedürfen; diese werden immer sicherer ausfallen, je entfernter die Beobachtungen von einander liegen, als wenn Dr.\ \textsc{Gauss} jetzt schon den vorhandenen Beobachtungen seine Elemente möglichst genau anpassen wollte. Indessen ist Dr.\ \textsc{Gauss} ein so fertiger und unermüdeter Rechner, dass ihm die Bestimmung neuer Elemente gar keine Mühe zu machen scheint; denn ehe ich michs versah, und ehe ich ihm meine Beobachtung vom 26. Januar zugeschickt hatte, überraschte er mich schon mit einer VII\textsuperscript{ten} Bahn der \textit{Ceres}, indem er dazu statt meiner Beobachtung vom 16., die vom 25. Januar gebrauchte, und damit folgende (VII) Elemente herausbrachte.
\Needspace{8\baselineskip}
\begin{center}
(VII)\par\smallskip
\begingroup\fontsize{7.65}{10}\selectfont\setlength{\tabcolsep}{1.6pt}
\endgroup
\end{center}
\Needspace{20\baselineskip}
Hierbei sind abermals keine andere, als \textsc{Piazzi}'sche Breiten gebraucht worden; auch stellen diese Elemente die sämmtlichen Palermer Beobachtungen möglichst genau dar, und schliessen sich nun auch besser an meine Beobachtungen an, wie gegenwärtige Übersicht zeigt:
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}
\expandafter\def\csname HistoricalNoteText18\endcsname{Um auch hier nichts zu verabsäumen, was zur möglich-längsten Beobachtung dieses Planeten beitragen, und die möglich-grösste Genauigkeit verschaffen kann, werden wir jetzt, da es noch Zeit ist, alle die, in jenem Theil der scheinbaren Bahn der \textit{Ceres} zu liegen kommende Sterne vorher sehr genau zu bestimmen suchen, wo man nämlich den Planeten nicht mehr im Mittagskreis, sondern in seiner westlichen Quadratur, nur mit Aequatorial-Instrumenten oder parallactischen Fernröhren wird beobachten können. Auf jene Beobachtungen ist auch deswegen eine grössere Aufmerksamkeit zu verwenden, weil sie zur Bestimmung des \textit{Radius vector} die günstigsten sein werden.}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{213}%
\makebox[12mm][l]{{\large\bfseries 208}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace ELEMENTE VII.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\indent Es wäre dem Dr.\ \textsc{Gauss} ein leichtes, obige geringe Abweichung der Rechnung von allen meinen bisher beobachteten geraden Aufsteigungen ganz und gar verschwinden zu machen. Allein da wir jetzt fast mit jeder Woche von der Verbesserung dieser Elemente einen grössern Grad von Genauigkeit hoffen können, und diese Elemente auf jeden Fall zur Auffindung der \textit{Ceres} auf lange Zeit hinlänglich genau sind: so glaubt Dr.\ \textsc{Gauss} selbst, dass es einstweilen am besten sein wird, die Vergleichung der Beobachtungen mit \textit{einerlei Elementen} erst noch eine Zeitlang fortzusetzen, und besonders erst noch eine etwas grössere Anzahl genauer Abweichungen abzuwarten. Selbst die geringe Abweichung, welche obige Tabelle darstellt, und die zu geringe Anzahl zuverlässiger Declinationen zeigen schon, dass es zur weiweitern Berichtigung der VII Elemente noch zu früh sei. Übrigens ist ja die Bahn der \textit{Ceres}, wegen der Perturbationen, welche sie von der Einwirkung der übrigen Planeten erleidet, keine vollkommene Ellipse. Diese Störungen müssen erst berechnet werden, ehe man die \textit{wahre} elliptische Bahn erhalten kann. —\quad —\quad —\quad Indessen, bei der jetzigen Lage der Dinge, wo die \textit{Ceres} bereits fast ein Viertel ihrer Bahn beschrieben hat, schmeichelt sich Dr.\ \textsc{Gauss}, dass der Unterschied zwischen diesen VII und den wahren Elementen der Bahn nicht sehr stark sein dürfte. Mit allen den Beobachtungen, die in diesem Jahre bis zum Unsichtbarwerden der \textit{Ceres} noch zu hoffen sind\HistoricalNote{18}, hofft er diese Elemente noch zu einem solchen Grade von Genauigkeit bringen zu können, dass man, wenn man 44 Jahre damit rückwärts bis zu \textsc{Mayer}'s Beobachtungen rechnet, nicht um einen Grad in der Länge, und nur wenige Minuten in der Breite, soll fehlen können. Sollte sich die \textit{Ceres} in keinem älteren Sternverzeichniss, so wie \textit{Uranus}, finden, so wird man freilich ihre mittlere Bewegung nur stufenweise genauer kennen lernen, und man wird dann noch lange Zeit hindurch jedes Jahr etwas hinzuzusetzen und zu verbessern haben. —\quad —\quad —

Um unsern astronomischen Lesern auch künftig die Aufsuchung der \textit{Ceres} zu erleichtern, so theilen wir ihnen hier abermals eine kleine \textit{Ephemeride} ihres Laufes für die nächsten zwei Monate mit, welche Dr.\ \textsc{Gauss} nach seinen letzten und VII Elementen berechnet hat. Mehr als eine Minute werden diese Stellungen hoffentlich im April vom Himmel nicht abweichen.
\Needspace{14\baselineskip}
\begin{center}
Stellungen der \textit{Ceres} im März und April 1802 für Mitternacht, mittlere Seeberger Zeit.\par\smallskip
\begingroup\fontsize{8.5}{10.5}\selectfont\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}l||l@{}}
\begin{tabular}[t]{@{}rr|r|r|r@{}}
\multicolumn{2}{c|}{1802}&\shortstack{AR. $\Ceres$\\in Graden}&Abweich.&AR. in Zeit\\\hline
März&1&$186^{\circ}\ 41^{\prime}$&$15^{\circ}\ 30^{\prime}$ N&$12^{\mathrm u}\ 26^{\mathrm m}\ 45^{\mathrm s}$\\
&4&$186\ 11$&$15\ 50$&$12\ 24\ 45$\\
&7&$185\ 39$&$16\ 10$&$12\ 22\ 36$\\
&10&$185\quad5$&$16\ 29$&$12\ 20\ 18$\\
&13&$184\ 28$&$16\ 47$&$12\ 17\ 53$\\
&16&$183\ 51$&$17\quad4$&$12\ 15\ 24$\\
&19&$183\ 13$&$17\ 19$&$12\ 12\ 50$\\
&22&$182\ 34$&$17\ 33$&$12\ 10\ 15$\\
&25&$181\ 55$&$17\ 44$&$12\quad7\ 40$
\end{tabular}&
\begin{tabular}[t]{@{}rr|r|r|r@{}}
\multicolumn{2}{c|}{1802}&\shortstack{AR. $\Ceres$\\in Graden}&Abweich.&AR. in Zeit\\\hline
März&28&$181^{\circ}\ 17^{\prime}$&$17^{\circ}\ 54^{\prime}$ N&$12^{\mathrm u}\quad5^{\mathrm m}\quad7^{\mathrm s}$\\
&31&$180\ 39$&$18\quad1$&$12\quad2\ 37$\\
April&3&$180\quad3$&$18\quad6$&$12\quad0\ 12$\\
&6&$179\ 29$&$18\quad9$&$11\ 57\ 54$\\
&9&$178\ 56$&$18\ 10$&$11\ 55\ 45$\\
&12&$178\ 26$&$18\quad9$&$11\ 53\ 46$\\
&15&$177\ 59$&$18\quad5$&$11\ 51\ 57$\\
&18&$177\ 35$&$17\ 59\frac12$&$11\ 50\ 20$
\end{tabular}
\end{tabular}\endgroup
\end{center}
Diesen Ephemeriden fügt Dr.\ \textsc{Gauss} noch folgende daraus abgeleitete wichtige Bemerkungen bei:

„Der Gegenschein des Planeten fällt den 17. März Nachmittags. Um diese Zeit wird er am vortheilhaftesten zu beobachten sein. Kurz vor der Opposition hat er den kleinsten Abstand von der Erde\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{214}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace ELEMENTE VII.\par}%
\makebox[12mm][r]{{\large\bfseries 209}}\par\nobreak\medskip
\noindent „erreicht $=1.6025$. Um dieselbe Zeit (etwas früher) fällt seine grösste nördliche geocentrische Breite $=17^{\circ}\ 9^{\prime}$, und etwas später seine schnellste rückläufige Bewegung, täglich etwa 13 Min.\ in AR. Die nördliche Abweichung nimmt noch bis Anfang April zu; ungefähr den 9. April wird der Lauf wieder südlich.“ —\quad —\quad —
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\bigskip\Needspace{16\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres Ferdinandea. 1802 April}{orig-ceres180204}
\begin{center}
{\small
FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPTPLANETEN.\par
CERES FERDINANDEA.\par}
\end{center}
\begin{center}
\parbox{.75\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont
  \hrule height .3pt\relax\vspace{2.5pt}
  Monatliche Correspondenz Band V. S.\ 379—404. 1802 April.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\indent —\quad —\quad —\quad Die \textsc{Gauss}'sche VII. elliptische Bahn des \textit{neuen Planeten} [S.\ 207 d.\ B.] stimmt fortdauernd genau mit unsern fortgesetzten Beobachtungen dieses planetarischen Weltkörpers, wie nachfolgende Berechnung und Vergleichung des Dr.\ \textsc{Gauss} zur Genüge beweist.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{\shortstack{Seeberg\\1802}}&\shortstack{Berechnete\\Ascensio\\recta $\Ceres$}&\shortstack{Unter-\\schied}&\shortstack{Berechnete\\Abweichung\\nördlich}&\shortstack{Unter-\\schied}\\\hline
Februar&19&$187^{\circ}\ 58^{\prime}\ 23^{\prime\prime}8$&$-4^{\prime\prime}1$&$14^{\circ}\ 20^{\prime}\ 24^{\prime\prime}0$&$+21^{\prime\prime}1$\\
—&26&$187\quad7\ 34.4$&$+1.0$&$15\quad9\ 20.1$&$+25.8$\\
—&27&$186\ 58\ 53.2$&$+5.8$&$15\ 16\ 20.2$&$+26.3$\\
—&28&$186\ 49\ 51.9$&$+3.7$&$15\ 23\ 19.1$&$+18.1$\\
März&1&$186\ 40\ 31.4$&$+3.5$&$15\ 30\ 16.0$&$+34.9$\\
—&2&$186\ 30\ 52.2$&$+3.3$&$15\ 37\ 10.6$&$\ .\ .\ .$\\
—&3&$186\ 20\ 55.1$&$+2.6$&$15\ 44\quad2.0$&$+19.7$
\end{tabular}}
\end{center}
Die geraden Aufsteigungen stimmen also noch immer vortrefflich, und der Fehler in der Abweichung scheint sich wenig oder gar nicht geändert zu haben. Mit Weglassung der vom 1. März wäre er im Mittel aus fünf Beobachtungen $+22^{\prime\prime}$. —\quad —\quad —

Der Oberamtmann Dr.\ \textsc{Schröter} fährt fort, den Durchmesser der \textit{Ceres} anhaltend zu beobachten. Folgendes sind einige seiner Beobachtungen, welche Dr.\ \textsc{Gauss} berechnet hat, und uns mitzutheilen so gütig war.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r l r l r}
\multicolumn{3}{c}{Scheinbarer Durchmesser}&\multicolumn{2}{c}{\shortstack{Berechneter Durchmesser\\in der Entfernung 1.}}\\[5pt]
1802 Januar 10&$\ .\ .\ .\ .$&$2^{\prime\prime}500$&$\ .\ .\ .\ .\ .\ .$&$5^{\prime\prime}16$\\
25&$\ .\ .\ .\ .$&$2.514$&$\ .\ .\ .\ .\ \raisebox{.5ex}{.}\ .$&$4.77$\\
26&$\ .\ .\ .\ .$&$2.687$&$\ .\ .\ .\ .\ .\ .$&$5.07$\\
28&$\ .\ .\ .\ .$&$2.774$&$\ .\ .\ .\ .\ .\ .$&$5.18$\\
31&$\ .\ .\ .\ .$&$2.930$&$\ .\ .\ .\ .\ .\ .$&$5.38$\\
Februar 5&$\ .\ .\ .\ .$&$3.120$&$\ .\ .\ .\ .\ .\ .$&$5.59$\\
10&$\ .\ .\ .\ .$&$3.342$&$\ .\ .\ .\ .\ .\ .$&$5.90$
\end{tabular}}
\end{center}
\GaussVIGathering{VI.}{28}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{215}%
\makebox[12mm][l]{{\large\bfseries 210}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace ELEMENTE VII.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\indent Das Mittel wäre $5^{\prime\prime}29=0.308$ von der Erde, oder 529 geographische Meilen, mit Einschluss des atmosphärischen Nebels. Nach \textsc{Schröter}'s Messung der scharf begrenzten Scheibe wäre der Durchmesser derselben nur $3^{\prime\prime}44$ in der Distanz $=1$, also fast genau $\tfrac15$ vom Durchmesser der Erde, oder beträchtlich kleiner, als unser Mond. Kein Wunder also, dass ein solches Planetchen uns so lange verborgen geblieben ist!

Da die \textsc{Gauss}'sche VII. Ellipse der \textit{Ceres}-Bahn die Beobachtungen dieses Planeten noch immerfort ziemlich genau darstellt, so theilen wir unsern astronomischen Lesern noch bei guter Zeit eine fortgesetzte \textit{Ephemeride} ihres Laufes für die künftigen drei Monate mit, deren Berechnung Dr.\ \textsc{Gauss} gütigst übernommen hat. Es ist zwar nicht glaubbar, dass \textit{Ceres} bis dahin sichtbar bleiben sollte; denn wir bemerken schon gegenwärtig, den 27. und 28. März, eine solche schnelle Lichtveränderung bei diesem Planeten, dass wir sie ganz andern Ursachen, als dem Zustande unseres Dunstkreises, oder seiner Entfernung von der Erde zuzuschreiben geneigt sind. Indessen, damit diejenigen Astronomen, welche mit Aequatorial- und parallactischen Instrumenten versehen sind, nichts unversucht lassen mögen, so werden sie sich die immer schwieriger werdende Aufsuchung der Ceres dadurch nicht wenig erleichtern.
\begin{center}
Stellungen der \textit{Ceres} im April, Mai und Juni 1802; für Mitternacht, mittlere Seeberger Zeit.\par\medskip
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
}
\end{center}

\Needspace{15\baselineskip}
\textit{Ceres} kommt zum Stillstande, und wird rechtläufig den 2. Mai in Länge $5^{\mathrm z}\ 19^{\circ}\ 45^{\prime}$, und den 9. Mai in AR $176^{\circ}\ 15^{\prime}$. Die Grösse des Rückganges beträgt diesmal in Länge $13^{\circ}\ 10^{\prime}$, und dauert 92 Tage, in AR $12^{\circ}\ 27^{\prime}$, und dauert 93 Tage. Das Verhältniss der Lichtstärke des Planeten, mit Vernachlässigung der Grösse der Phase, hat Dr.\ \textsc{Gauss} folgendermaassen berechnet:
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
%
}
\end{center}
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{216}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace ELEMENTE VII.\par}%
\makebox[12mm][r]{{\large\bfseries 211}}\par\nobreak\medskip
\Needspace{13\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres Ferdinandea. 1802 Mai}{orig-ceres180205}
\begin{center}
{\small
FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPT-PLANETEN.\par
CERES FERDINANDEA.\par}
\end{center}
\begin{center}
\parbox{.75\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont
  \hrule height .3pt\relax\vspace{2.5pt}
  Monatliche Correspondenz. Band V. S.\ 462—481. 1802 Mai.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\indent —\quad —\quad —\quad Bis zum 3. März haben wir im vorigen Hefte S.\ 389 [S.\ 209 d.\ B.] die Übereinstimmung unserer Beobachtungen mit den \textsc{Gauss}'schen Elementen angeführt. Seitdem hat Dr.\ \textsc{Gauss} diese Vergleichung, wie sie hier folgt, fortgesetzt.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{\shortstack{Seeberg\\1802}}&\shortstack{Berechnete\\AR der $\Ceres$}&\shortstack{Unter-\\schied}&\shortstack{Berechnete\\Abweich.\ der $\Ceres$}&\shortstack{Unter-\\schied}\\\hline
März&6&$185^{\circ}\ 49^{\prime}\ 23^{\prime\prime}3$&$+4^{\prime\prime}6$&$16^{\circ}\quad4^{\prime}\ 12^{\prime\prime}2$&$+23^{\prime\prime}0$\\
—&7&$185\ 38\ 22.0$&$+6.1$&$16\ 10\ 45.6$&$+29.7$\\
—&10&$185\quad3\ 57.2$&$+8.3$&$16\ 29\ 48.4$&$+29.5$\\
—&11&$184\ 52\quad5.2$&$+9.4$&$16\ 35\ 55.2$&$\ .\ .\ .\ .\ .$\\
—&15&$184\quad3\quad2.9$&$+10.9$&$16\ 58\ 58.2$&$+27.5$\\
—&16&$183\ 50\ 28.4$&$+9.4$&$17\quad4\ 20.6$&$+21.7$\\
—&17&$183\ 37\ 48.5$&$+13.7$&$17\quad9\ 32.6$&$+26.2$\\
—&18&$183\ 25\quad3.2$&$+12.5$&$17\ 14\ 34.4$&$+29.1$\\
—&19&$183\ 12\ 14.4$&$+15.8$&$17\ 19\ 25.1$&$+34.3$
\end{tabular}}
\end{center}

Auch zwei \textit{Greenwicher} Beobachtungen verglich Dr.\ \textsc{Gauss} mit seinen Elementen, und die geraden Aufsteigungen stimmen auf das allergenaueste mit den unsrigen, wenn man obige unbezweifelte Voraussetzung macht, dass bei der vom 19. Februar durch ein Versehen die Minute verschrieben sei.
\begin{center}
{\small\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{l r|r|r|r|r|r|r}
\multicolumn{2}{c|}{}&&\multicolumn{2}{c|}{Unterschied bei}&&\multicolumn{2}{c}{Unterschied bei}\\
\multicolumn{2}{c|}{\shortstack{Greenwich\\1802}}&\shortstack{Berechnete\\AR der $\Ceres$}&\shortstack{Dr.\ \textsc{Mas-}\\\textsc{kelyne}}&\textsc{v. Zach}&\shortstack{Berechnete\\Abweichung\\der $\Ceres$}&\shortstack{Dr.\ \textsc{Mas-}\\\textsc{kelyne}}&\textsc{v. Zach}\\\hline
Februar&19&$187^{\circ}\ 58^{\prime}\ 13^{\prime\prime}3$&$-4^{\prime\prime}3$&$-4^{\prime\prime}1$&$14^{\circ}\ 20^{\prime}\ 36^{\prime\prime}2$&$+35^{\prime\prime}3$&$+21^{\prime\prime}1$\\
März&6&$185\ 49\quad3.8$&$+5.0$&$+4.6$&$16\quad4\ 24.0$&$+34.5$&$+23.0$
\end{tabular}}
\end{center}

Diese Vergleichung zeigt nun offenbar an, dass sich die Beobachtungen des Planeten gegen Ende März zunehmend von der \textsc{Gauss}'schen Ellipse entfernen werden. Allein sollten sie auch, was doch nicht wahrscheinlich ist, im Juni um 5 Minuten fehlen, so wird dies doch \textit{gar nichts} auf sich haben, denn der Fehler kann sich nur allmählich anhäufen, und man wird ihn also, wenn man immer die vorhergehenden Beobachtungen mit den Elementen oder mit der Ephemeride vergleicht, allemal mit hinreichender Schärfe voraus wissen. Dr.\ \textsc{Gauss} schreibt uns auch, dass er bereits solche Vorbereitungen gemacht habe, dass er die Elemente gleich wieder so ändern könne, dass sie sich an die neuesten Beobachtungen auf das genaueste anschliessen, sobald der Fehler sich auf eine Minute anhäufen sollte, und man kann alsdann wieder auf eine geraume Zeit eine sehr genaue Übereinstimmung erwarten. Sobald aber die Beobachtungen für dies Jahr geendigt und beisammen sein werden, gedenkt er die wahre Ellipse mit allen ihren Perturbations-Gleichungen so genau als möglich zu bestimmen.
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{217}%
\makebox[12mm][l]{{\large\bfseries 212}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{14\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten über einen neuen von Dr. Olbers entdeckten Planeten. 1802 Juni}{orig-pallas180206}
\begin{center}
{\fontsize{7.4}{10}\selectfont
FORTGESETZTE NACHRICHTEN ÜBER EINEN NEUEN VON DR. OLBERS IN BREMEN\par
ENTDECKTEN ZWISCHEN MARS UND JUPITER SICH BEWEGENDEN HÖCHST MERKWÜRDIGEN\par
PLANETEN UNSERES SONNEN-SYSTEMS.\par}
\end{center}
\begin{center}
\parbox{.75\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont
  \hrule height .3pt\relax\vspace{2.5pt}
  Monatliche Correspondenz. Band V. S.\ 591—606. 1802 Juni.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
Als wir im vorhergehenden Hefte die erste Anzeige der merkwürdigen Entdeckung des neuen \textsc{Olbers}'schen Gestirns machten: so berechtigten uns die damals vorhandenen Beobachtungen, Berechnungen und gesammelten Erfahrungen noch nicht, diesen sonderbaren Wandelstern als einen, unserem Sonnen-Systeme angehörigen Planeten zu verkündigen; obgleich schon Vermuthungen, welche wir auch geäussert haben, vorhanden waren, dass dieses seiner Bewegung und seinem äussern Ansehen nach sich so sehr auszeichnende Gestirn nicht in die Classe der gewöhnlichen sogenannten Cometen zu setzen sei. So gross war indessen schon die Vermuthung eines \textit{Planetismus} gleich bei dem ersten Anblicke dieses Weltkörpers, dass ihr Entdecker es sogleich wagte, dessen Bahn, nicht etwa erst, wie es sonst zu geschehen pflegt, in einer Parabel, sondern in einem mit der Sonne concentrischen Kreise zu versuchen. Allein es liessen sich, wie wir schon S.\ 486 des vorigen Heftes angezeigt haben, die vorhandenen Beobachtungen durchaus in keiner Kreisbahn darstellen, und so gering auch ihre Anzahl war, so machte es die starke Bewegung dieses Gestirns in der Breite doch schon möglich, den Kreis bei künftigen Untersuchungen dieser Bahn auf immer auszuschliessen.

Dasselbe versuchte Dr.\ \textsc{Gauss}; auch er fand Dr.\ \textsc{Olbers} Erfahrung bestätigt, dass nämlich die Bewegung der \textit{Pallas} immer schneller war, als sie den \textsc{Kepler}'schen Gesetzen zu Folge in einem Kreise sein konnte. Sobald aber Dr.\ \textsc{Gauss} des Dr.\ \textsc{Olbers} Beobachtung dieses Gestirns vom 17. April erhalten hatte, unternahm er die Bestimmung des Kegelschnittes unabhängig von aller Hypothese, nach seiner eigenen Methode, deren Vorzüglichkeit schon \textit{Ceres} auf eine so glänzende Art bestätigt hat. Es liess sich zwar voraussehen, dass die kreismikrometrischen Beobachtungen zu dieser delicaten Rechnung nicht genau, und ihre Dauer nicht lang genug sei, zumal da \textit{Pallas} im Anfang Aprils in einer ungünstigen Lage war, indem die Tangente der geocentrischen Bewegung durch den Sonnenort ging. Inzwischen fand Dr.\ \textsc{Gauss} eine Ellipse, in ihren Hauptdimensionen von der, die nachher bestimmt wurde, nicht sehr verschieden, und das Resultat stimmte im allgemeinen dahin überein, dass: Pallas ein Planet zwischen Mars und Jupiter sei, dessen Bahn an einer Stelle der Ceres-Bahn sehr nahe kommt, und bei einer sehr starken Neigung eine beträchtliche Excentricität hat.

Die Excentricität war hiebei $0.3$; also stärker als bei allen andern Planeten, aber doch nicht gross genug, um der \textit{Pallas} den Namen eines Planeten verweigern zu können. Denn das Verhältniss der grossen zur kleinen Axe ist wie $1:\BareRoot{(1-(0.3)^2)}$; also ungefähr wie $1:0.95$; folglich die Ellipse noch nicht so platt, als die Jupiter-Scheibe.

Da die hiezu gebrauchten Beobachtungen natürlich bei weiten nicht so genau als Meridian-Beobachtungen sind, so setzte Dr.\ \textsc{Gauss} ein gegründetes Misstrauen in diese Elemente, und hielt ihre Bekanntmachung bis auf künftige Prüfung zurück. Erst wie er unsere \textit{Seeberger} Meridian-Beobachtungen dieses Gestirns vom 15. 18. 19. April, und nachher drei Pariser Beobachtungen vom 10. 12. 13. April erhielt, entschloss er sich, in Ermangelung einer längeren Reihe von genauen Beobachtungen, diese vor-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{218}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE I.\par}%
\makebox[12mm][r]{{\large\bfseries 213}}\par\nobreak\medskip
\noindent läufigen Elemente so zu verbessern, dass sie sich an sechs \textit{Seeberger} Beobachtungen vom 4. 5. 7. 15. 18. 19. April, und an die drei \textit{Pariser} anschlössen, und so fand er sofort beim ersten Versuch folgende
\expandafter\def\csname HistoricalNoteText19\endcsname{Eben die Voraussetzung, welche Dr.\ \textsc{Gauss} auch bei der \textit{Ceres} zum Grunde gelegt hatte, wo er das Aphel und den $\AscendingNode$ nicht in Beziehung auf unser Aequinoctium, sondern auf die Fixsterne als ruhend ansah.}
\Needspace{20\baselineskip}
\begin{center}
\textit{Elemente der Pallas} (I).\par\medskip
[Handschrift:] Heliocentrischer Bogen $4^{\circ}\ 11^{\prime}$\par\medskip
Bahn einer rechtläufigen Ellipse.\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\right\}\enspace$
zur Zeit der Epoche siderisch ruhend\footnotemark\enspace$\left\{%
}
\end{center}
\Needspace{26\baselineskip}
Mit diesen Elementen verglich nun Dr.\ \textsc{Gauss} sehr scharf sowol die \textit{Seeberger} Beobachtungen, welche er damals hatte, als auch die übrigen von uns erhaltenen, zugleich mit den \textit{Pariser} Beobachtungen und einer \textsc{Olbers}'schen, welche folgende Übereinstimmung gaben.
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
%
}
\end{center}
Die Unterschiede mit verkehrten Zeichen der Rechnung zugesetzt geben die Beobachtung.

Dr.\ \textsc{Gauss} behält auch hier, wie bei der \textit{Ceres}, seine alte Gewohnheit bei (welche Nachahmung verdient), die geraden Aufsteigungen und Abweichungen aus den Elementen selbst abzuleiten, und mit den beobachteten zu vergleichen, und nicht aus den beobachteten AR und Decl.\ \textit{beobachtete Längen und Breiten herzuleiten}. Der Grund dieses Verfahrens ist so einleuchtend, dass man sich wundern muss, dass\par
\GaussVIGathering{VI.}{29}
\clearpage
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{219}%
\makebox[12mm][l]{{\large\bfseries 214}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad ELEMENTE II.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent solches nicht schon längst allgemein eingeführt und befolgt worden ist. In Ansehung der Mühe ist es gleich viel, ob man mit der Beobachtung der Rechnung einen Schritt entgegen geht, oder die Rechnung ganz bis zur Beobachtung hinführt. Nach einem dem Dr.\ \textsc{Gauss} eigenen Verfahren wird diese Parallaxen-Rechnung vielmehr noch etwas einfachen. Man gewinnt aber dadurch hauptsächlich den Vortheil, das Gute von dem etwa weniger Zuverlässigen zu scheiden; sonst kann es leicht kommen, dass eine gute gerade Aufsteigung durch eine unrichtige Declination verdorben wird, und so nicht blos eine fehlerhafte Breite, sondern auch eine schlechte Länge herauskommt. Da bei dem obigen Vergleich der Beobachtungen mit den Elementen der Bahn die Unterschiede gegen Ende immer zunehmend werden, so liess sich voraussehen, dass bei der kurzen Dauer der Beobachtungen ein Unterschied von $25^{\prime\prime}$ noch einen sehr starken Einfluss auf die Bestimmung dieser Elemente haben müsse. Eine fortgesetzte Untersuchung, die Dr.\ \textsc{Gauss} nach dieser Vergleichung sogleich wieder vornahm, hatte ihm auch gezeigt, dass die 15tägigen Beobachtungen, auf welche sich seine vorigen Elemente gründeten, zwar nicht hinlänglich waren, eine schon genaue Bahn-Bestimmung zu liefern, aber doch die Natur des Gestirns schon ziemlich kenntlich anzeigten. Er hat nun sofort aus der ganzen Reihe unserer \textit{Seeberger} Beobachtungen neue Elemente bestimmt, die sich, so gut sichs thun liess, an diese Beobachtungen vom 4. April bis 1. Mai anschliessen, und da der auf der Bahn durchlaufene Bogen bereits $7^{\circ}\ 26^{\prime}$ beträgt, so dürfte man zum wenigsten über den Planetismus des \textsc{Olbers}'schen Gestirns wol keinen Zweifel mehr hegen. Die neue Ellipse dieses planetarischen Weltkörpers ist demnach folgende:
\begin{center}
\textit{Elemente der Pallas aus 27tägigen Seeberger Beobachtungen.}\par\medskip
(II.)\par\medskip
{\small\setlength{\tabcolsep}{2pt}
}
\end{center}

\Needspace{18\baselineskip}
Mit diesen Elementen verglich nun Dr.\ \textsc{Gauss} die ganze Reihe unserer \textit{Seeberger} Beobachtungen, und fand ihre Übereinstimmung, wie hier folgt.
\begin{center}\begingroup\fontsize{8}{11}\selectfont\setlength{\tabcolsep}{2.5pt}
\sbox{0}{%
%
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{220}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad ELEMENTE II.\par}%
\makebox[12mm][r]{{\large\bfseries 215}}\par\nobreak\medskip
\par\indent Sehr leicht hätte sich Dr.\ \textsc{Gauss} an die letzten geraden Aufsteigungen noch etwas genauer anschliessen können; aber wegen der, bei anrückender Dämmerung, weniger zuverlässigen Declinationen würde er doch nicht sicher gewesen sein, ob er dadurch wirklich eine \textit{Verbesserung} der Bahn erhielte. Er will daher noch spätere Beobachtungen abwarten, ehe er eine neue Correction dieser Elemente vornehmen wird.

Dem sei nun wie ihm wolle, so scheinen doch alle bisherige Beobachtungen, Berechnungen und Vergleichungen den Planetismus der \textit{Pallas} zu begründen, und uns gegen alle Zweifel, Bedenklichkeiten und unbestimmte Hypothesen zu schützen. Denn, wie Dr.\ \textsc{Gauss} in einem Schreiben ganz gut bemerkt: „Einem scharfen Calcul kann man doch nichts entgegensetzen, als einen eben so scharfen Calcul, und nicht leere Vermuthungen und vage Raisonnemens. Allerdings werden zu einer leichten Wiederauffindung der Pallas im Jahr 1803 meine II. Elemente noch ansehnliche Verbesserungen bedürfen, und hoffentlich auch erhalten, wenn nur noch hinlängliche Beobachtungen dazu glücken; allein \textit{ansehnlich} werden diese Verbesserungen nur in Rücksicht der Bestimmung des Orts für 1803 sein, aber nicht in Ansehung des \textit{Planetismus}, oder \textit{Nicht-Planetismus} der \textit{Pallas}.“

Schon bei den früher gefundenen Elementen fiel die Bahn der \textit{Pallas}, da wo ihr aufsteigender Knoten auf der Ceres-Bahn ist, sehr hart an die Ceres-Bahn. Dies brachte Dr.\ \textsc{Olbers} auf die Vermuthung eines wirklichen Schnittes der \textit{Pallas}- und \textit{Ceres-Bahn}; dass beide sich etwa in einander, wie zwei Glieder einer Kette, schlingen. Nach einem Überschlage, welchen Dr.\ \textsc{Gauss} für die Abstände der \textit{Pallas} und \textit{Ceres} in der Knotenlinie ihrer Bahnen gemacht hat, fand er für $\DescendingNode$ den Abstand der \textit{Pallas} von der Sonne $2.86$, und der \textit{Ceres} $2.93$; beim $\AscendingNode$ sind diese Abstände weniger gleich. Die Reihe der Beobachtungen ist aber noch zu kurz, um die Möglichkeit, dass die Distanzen an dieser Stelle vielleicht genau gleich sind, läugnen zu können. Dr.\ \textsc{Gauss} will der Rechnung ganz ihren Gang lassen, und schlechterdings nichts hypothetisches einmischen. Es ist freilich noch zu früh, Hypothesen nachzuhängen, da wir statt derselben, wenn künftiges Jahr die Wiederauffindung der \textit{Pallas} glückt, bald Gewissheit bekommen werden.

Indessen, zu welchen Speculationen über die Entstehung und Geschichte unseres Planetensystems wird dieser sonderbare Weltkörper nicht Anlass geben? Welch’ eine ganz unerwartet grosse Neigung für einen Planeten? und wie ganz auffallend die Lage seiner Bahn gegen die Ceres-Bahn? Diese brachte Dr.\ \textsc{Olbers} auf den Gedanken, dass beide Planeten wol nur \textit{Rudera} eines Einzigen, durch den Stoss eines Cometen zertrümmerten sein könnten. Wer hätte so etwas jemals in unserem Planetensysteme erwartet, und zu welchen neuen, wichtigen und grossen Aufschlüssen kann und wird uns dieser Weltkörper nicht führen, welcher in mehr als einer Rücksicht zu den allerwichtigsten, jemals gemachten astronomischen Entdeckungen gehört.

Eben so merkwürdig findet Dr.\ \textsc{Gauss} die grosse Übereinstimmung der mittlern Bewegung bei diesen beiden Planeten. Bis jetzt vermag man nicht mit Gewissheit zu entscheiden, ob sie vielleicht \textit{genau} gleich sind. Kennen wir doch die eigentliche tägliche. Bewegung der \textit{Ceres} noch nicht auf eine Secunde genau. So klein aber auch die Massen der \textit{Ceres} und \textit{Pallas} sind, so muss es doch für den Unterschied ihrer mittlern Bewegungen eine Gränze geben, innerhalb welche er nicht fallen kann, ohne durch die wechselseitige Einwirkung ganz auf Null gebracht zu werden. Nun sind aber diese mittleren Bewegungen nach den II. Elementen nur wenig verschieden, und vielleicht kommen sie bei genauerer Kenntniss der Bahnen einander noch viel näher. So könnte es doch vielleicht sein, dass \textit{Ceres} und \textit{Pallas} einerlei Umlaufszeit hätten, immer nicht sehr weit von einander entfernt wären, ohne doch einander jemals von Anbeginn an zu nahe gewesen zu sein, oder künftig zu nahe kommen zu können, da beim $\AscendingNode$ \textit{Pallas}, beim $\DescendingNode$ \textit{Ceres}, wegen der so sehr verschiedenen Mittelpunktsgleichung allemal voraus wäre. Man wird alsdann auch nach einer langen Reihe von Jahren aus Beobachtungen der \textit{Ceres} die
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{221}%
\makebox[12mm][l]{{\large\bfseries 216}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad ELEMENTE II.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Masse der \textit{Pallas}, aus Beobachtungen der \textit{Pallas} die Masse der \textit{Ceres} sehr gut bestimmen können. Dr.\ \textsc{Gauss} findet nach einem Überschlage, dass 12 Secunden Unterschied in der mittleren täglichen Bewegung eine synodische Revolution von beinahe drei hundert Jahren gibt.

\begingroup\rightskip=0pt plus1em\relax
Zu welchen Untersuchungen wird ein solches Phänomen, einzig in seiner Art, nicht Veranlassung geben? Welche neue Bedürfnisse der Wissenschaft wird es nicht wecken? Denn nach allen unseren bisherigen Kenntnissen hätten wir uns solcher ausserordentlicher Erscheinungen im Weltsystem nicht versehen! Wie werden uns unsere bisherigen üblichen Rechnungs-Methoden verlassen und unzureichend sein! z.\ B.\ wenn wir nur die Störungen dieses neuen Weltkörpers berechnen sollen. Bisher hat man, nach den allein üblichen Methoden, die Excentricität und Neigung der Bahnen gleichsam als unendlich kleine Grössen betrachtet, und die Entwickelung nach den Potenzen derselben, mit Vernachlässigung der höhern, vorgenommen. Dies wird aber nicht mehr der Fall sein können bei zwei so starken Elementen der Pallas-Bahn, deren höhere Potenzen gewiss nicht vernachlässigt werden dürfen. Daher gründet vielleicht auch die \textit{Pallas} nothwendig eine neue Epoche in der physischen Astronomie. Nur was wir durch strengen Calcul wissen, ist ja das einzige, was wir über den Weltbau \textit{wirklich wissen}. Aber der Calculator bedarf Erfahrungen und Beobachtungen; nur durch diese stempelt er Hypothesen zur Wahrheit. Die \textit{Pallas} ist daher von allen Astronomen mit eben so grossem Fleisse als Sorgfalt beobachtet worden. Wir theilen unseren Lesern die ganze gesammelte Reihe dieser kostbaren Beobachtungen mit. Unsere Zeitschrift war bisher das Archiv aller Beobachtungen der \textit{Ceres}; sie soll es auch für die \textit{Pallas} sein, und wir werden keine Mühe sparen, diese Sammlung so vollständig als möglich zu machen, damit die Astronomen hier alles beisammen finden, was sie nur aus zerstreuten Blättern mühsam zusammen suchen müssten, und nur zu spät, vielleicht auch nie, finden würden.\par\endgroup

—\quad —\quad —

\Needspace{25\baselineskip}
Um denjenigen Astronomen, welche mit grossen Aequatorial-Instrumenten versehen sind, das Aufsuchen der \textit{Pallas} zu erleichtern, hat Dr.\ \textsc{Gauss} nach seinen II. Elementen der Bahn nachstehende Ephemeride ihres Laufes berechnet. Ob es gleich etwas gewagt scheint, aus Elementen, welche sich nur auf 27tägige Beobachtungen gründen, den Ort des Planeten damit auf 2 Monate voraus bestimmen zu wollen: so kann es zwar nicht fehlen, dass diese Ephemeride gegen das Ende schon sehr merklich vom Himmel abweichen wird; da aber diese Abweichung wahrscheinlich nur einige Minuten betragen kann: so wird dies die Brauchbarkeit derselben zur bequemen Auffindung nicht hindern, zumal da man schon voraussehen kann, dass der Fehler in AR (und vermuthlich auch in der Declin.) negativ sein wird.
\Needspace{12\baselineskip}
\begin{center}
\textit{Ephemeride für die Pallas Olbersiana, für Mitternacht in Seeberg.}\par\medskip
\end{center}
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}
\sbox{0}{%
\begin{tabular}{@{}l||l@{}}
\begin{tabular}[t]{@{}lr|r|r@{}}
\multicolumn{2}{c|}{1802}&\shortstack{AR.\\der Pallas}&\shortstack{Declinat.\\der Pallas}\\\hline
Mai&24&$181^{\circ}\ 57^{\prime}$&$21^{\circ}\quad1^{\prime}$ N.\\
&27&$182\ 18$&$21\quad0$\\
&30&$182\ 41$&$20\ 57$\\
Juni&2&$183\quad6$&$20\ 52$\\
&5&$183\ 34$&$20\ 46$\\
&8&$184\quad5$&$20\ 38$\\
&11&$184\ 37$&$20\ 28$\\
\end{tabular}
&
\begin{tabular}[t]{@{}lr|r|r@{}}
\multicolumn{2}{c|}{1802}&\shortstack{AR.\\der Pallas}&\shortstack{Declinat.\\der Pallas}\\\hline
Juni&14&$185^{\circ}\ 12^{\prime}$&$20^{\circ}\ 17^{\prime}$ N.\\
&17&$185\ 48$&$20\quad5$\\
&20&$186\ 27$&$19\ 52$\\
&23&$187\quad7$&$19\ 37$\\
&26&$187\ 49$&$19\ 22$\\
&29&$188\ 32$&$19\quad6$\\
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{222}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES, PALLAS, STÖRUNGEN DURCH JUPITER.\par}%
\makebox[12mm][r]{{\large\bfseries 217}}\par\nobreak\medskip
\Needspace{12\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Pallas Olbersiana. 1802 Juli}{orig-pallas180207}
\begin{center}
{\small FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPT-PLANETEN\par
PALLAS OLBERSIANA.\par}
\end{center}
\begin{center}
\parbox{.75\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont
  \hrule height .3pt\relax\vspace{2.5pt}
  Monatliche Correspondenz. Band VI. S.\ 71—96. 1802 Juli.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\indent —\quad —\quad —\par
\indent „Der sehr lehrreiche Aufsatz vom Prof.\ \textsc{Wurm} in Ihrem Junius-Hefte (schreibt Dr.\ \textsc{Gauss} unterm 26. Junius) zeigt leider die Ungewissheit, die noch bei der Masse des Jupiter Statt findet, dass wir die Störungs-Gleichungen der \textit{Ceres} und der \textit{Pallas} noch nicht mit der Zuverlässigkeit werden bestimmen können, die wol zu wünschen wäre. Dagegen werden die Beobachtungen der \textit{Ceres}, und noch mehr die der \textit{Pallas} auch den grossen Nutzen haben, dass sich daraus nach einem oder ein Paar Umläufen jene Masse sehr gut wird bestimmen lassen, welches dann auf viele andere wichtige Punkte der Astronomie nicht anders als wohlthätig zurückwirken kann. So bietet in dieser erhabenen Wissenschaft, die der Himmel dem Menschen so recht zur Cultur seiner Kräfte, und zur Erhebung über das Irdische geschenkt zu haben scheint, immer eine Entdeckung der andern die Hand; die grossen Entdeckungen stehen niemals allein, sondern sind oft eben so wichtig in ihren Folgen, als an sich selbst. Eben jene Unbestimmtheit wird mir noch eine neue Veranlassung sein, meinem vormaligen schon erwähnten Vorsatze getreu zu bleiben; nemlich ausser der, mit genauester Rücksicht auf die Störungen Jupiters wenigstens zu berechnenden neuen Ellipse für die \textit{Ceres} noch eine andere, auf eben dieselben Beobachtungen gegründete \textit{reine} Ellipse ohne alle Störungen zu berechnen. Ich glaube, es müsste doch interessant sein zu sehen, in wie fern sich künftiges Jahr schon eine \textit{gewisse} Spur von den Einwirkungen Jupiters in die Bewegung der \textit{Ceres} zeigen wird, denn bis jetzt zeigt sich noch nicht die allergeringste, sondern die Beobachtungen von anderthalb Jahren werden sich ohne Zweifel recht gut ohne Zwang durch eine \textit{reine Ellipse} darstellen lassen. Dass die VII. Elemente im Mai $40^{\prime\prime}$ abweichen, darüber darf man sich gar nicht wundern, wenn man bedenkt, auf wie dürftige Beobachtungen sie gegründet waren. Ich hatte ja nur die Palermer Beobachtungen und ein Paar von Ihnen, wozu die Abweichungen fehlten. Aus dieser Ursache kann ich auch meine bisherige Meinung noch nicht fahren lassen, dass es eine ganz unnöthige Vermehrung der Arbeit gewesen sein würde, wenn ich schon damals auf die Störungen hätte Rücksicht nehmen wollen. Ich sehe in der That nicht, dass dadurch bisher etwas besser hätte gemacht werden können; wohl aber glaube ich, dass vieles schlechter gemacht wäre. Ich wenigstens würde schwerlich Geduld genug gehabt haben, eine so grosse Anzahl Beobachtungen mit den Elementen haarscharf zu vergleichen und eine Ephemeride für eine geraume Zeit zu berechnen, wenn ich noch jedesmal eine so grosse Anzahl von Gleichungen hätte berechnen müssen. Eine ohne Rücksicht auf die Störungen berechnete Ellipse, die sich genau an die Beobachtungen hält, muss eine geraume Zeit diese Störungen selbst mit einschliessen, und diese Ellipse muss uns, so lange es nur darauf ankommt, theils die Beobachtungen zu erleichtern, theils die gemachten zu erörtern, und ihren respectiven Werth zu würdigen, weit wichtiger sein, als eine \textit{mittlere Ellipse}, die erst dann interessant sein kann, wenn die Dauer der Beobachtungen lang genug ist, um sie mit einer solchen Sicherheit bestimmen zu können, dass man etwa eine Anzahl Jahre damit rückwärts gehen kann, um eine Nachsuchung in den ältern Sternverzeichnissen anzustellen. Jetzt kann man sich nun schon nach anderthalb Jahren etwas ziemlich zuverlässiges davon versprechen, und ich werde daher künftig, wenn ich erst den Schluss der Palermer
\par
\GaussVIGathering{VI.}{30}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{223}%
\makebox[12mm][l]{{\large\bfseries 218}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begingroup\emergencystretch=2.5em\looseness=1
\noindent „Beobachtungen habe, diese Rechnungen mit aller mir möglichen Sorgfalt anstellen. Aus diesen Gründen glaube ich auch, dass es wenig Nutzen haben würde, bei der \textit{Pallas} in diesem Jahre schon auf die Störungen Rücksicht zu nehmen, zumal da meiner Meinung nach die bei andern Planeten bisher üblichen Methoden bei diesem Planeten keinesweges die nöthige Schärfe geben würden. Nur dann, wenn die Lichtschwäche des Planeten, \textit{quod Deus avortat}, künftiges Jahr dessen Wiederauffindung vereiteln sollte, und man also zwei Jahre mit den Beobachtungen von diesem Jahre hinaus gehen müsste, würde es gut sein, von der Einwirkung des Jupiter Rechnung zu tragen, wiewol meines Erachtens auf einem andern als dem gewöhnlichen Wege.“\quad —\quad —\quad —\par\endgroup

\Needspace{14\baselineskip}
\begin{center}
\textit{Elemente der Pallas Olbersiana aus 42tägigen Seeberger und Greenwicher Meridian-Beobachtungen.}\par\medskip
(III.)\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Epoche 1802 März 31 Mittag in Seeberg $\ .\ .\ .\ .\ .\ .\ .$&$162^{\circ}\ 25^{\prime}\ 45^{\prime\prime}9$\\
tägliche mittlere tropische Bewegung $\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}547$\\
Logarithmus der halben grossen Axe $\ .\ .\ .\ .\ .\ .\ .\ .$&$0.4425664$
\end{tabular}
\par\smallskip
$\left.\begin{array}{l}\text{Sonnenferne}\\\text{Knoten}\quad .\end{array}\right\}\ \text{für die Epoche und siderisch ruhend}\left\{\begin{array}{lr}
.\ .&300^{\circ}\ 58^{\prime}\ 47^{\prime\prime}7\\
.\ .&172^{\circ}\ 28^{\prime}\ 17^{\prime\prime}9
\end{array}\right.$
\par\smallskip
\begin{tabular}{l r}
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.2476402$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 39^{\prime}\ 10^{\prime\prime}7$
\end{tabular}}
\end{center}

Es ist doch höchst merkwürdig, dass die mittlere tropische Bewegung der \textit{Pallas} jener der \textit{Ceres}, unabsichtlich und so ganz von selbst, immer näher kommt. Nach den IV. Elementen der Ceres-Bahn (December-Heft 1801 S.\ 647 [203 d.\ B.]) bestimmte Dr.\ \textsc{Gauss} diese mittlere Bewegung auf $770^{\prime\prime}914$; diese ist von obiger bei der \textit{Pallas} nur anderthalb Secunden verschieden. Allein da auf beiden Bewegungen noch einige Ungewissheit haftet, so kann man jetzt eigentlich noch gar keinen Unterschied angeben.

\Needspace{24\baselineskip}
Mit obigen III. Elementen verglich nun Dr.\ \textsc{Gauss} die Reihe nachstehender Beobachtungen, und fand ihre herrliche Übereinstimmung, wie folgende Tabelle zeigt.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
}
\end{center}
\expandafter\def\csname HistoricalNoteText20\endcsname{Bei der \textit{Greenwicher} Beobachtung der AR den 7. Mai scheint irgend ein Versehen vorgefallen zu sein, weil sie etwa $39^{\prime\prime}$ zu klein scheint.}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{224}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{{\large\bfseries 219}}\par\nobreak\medskip
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}

\Needspace{23\baselineskip}
\indent Aus dieser Vergleichung sieht man, dass man nach dieser ganzen Reihe von Beobachtungen nur wenig mehr an den Elementen würde ändern können, besonders da die letzten Greenwicher Declinationen im Mai, (welche einen grössern Einfluss auf die Elemente haben, als die geraden Aufsteigungen), noch sehr gut unter einander stimmen. Nur die berechneten Rectascensionen\footnotemark müssten gegen das Ende hin noch etwa $4^{\prime\prime}$ kleiner gemacht werden; die Elemente würden aber dadurch nur ganz unerheblich afficirt werden. In einem Schreiben vom 26. Junius benachrichtigt uns Dr.\ \textsc{Gauss}, dass er die \textsc{Olbers}'schen Beobachtungen dieses Planeten vom 19.\ 20.\ und 21.\ Junius mit seinen III. Elementen auch noch verglichen habe, und diese stimmten noch so schön, dass er mit Gewissheit gar nichts darnach ändern könne. Bei diesen III. Elementen der Bahn wird man es demnach bewenden lassen können, bis die Beobachtungen ganz geschlossen sein werden. Damit berechnete demnach Dr.\ \textsc{Gauss} folgende
\begin{center}
\textit{Ephemeride für die Pallas Olbersiana für Seeberger Mitternacht.}\par\medskip
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.4pt}
\begin{tabular}{@{}l||l@{}}
\begin{tabular}[t]{@{}rr|r|r|r|r@{}}
\multicolumn{2}{c|}{1802}&\shortstack{AR.\\der Pallas}&\shortstack{Declin.\\der Pallas}&\shortstack{Abstand\\von d.\ $\Earth$}&\shortstack{Abstand\\von d.\ $\odot$}\\\hline
Mai&18&$181^{\circ}\ 25^{\prime}$&$20^{\circ}\ 55^{\prime}$&$1.888$&$2.477$\\
&21&$181\ 40$&$20\ 59$&$1.930$&$2.484$\\
&24&$181\ 58$&$21\quad0$&$1.973$&$2.492$\\
&27&$182\ 19$&$20\ 59$&$2.016$&$2.500$\\
&30&$182\ 42$&$20\ 56$&$2.060$&$2.508$\\
Juni&2&$183\quad8$&$20\ 51$&$2.104$&$2.516$\\
&5&$183\ 36$&$20\ 44$&$2.148$&$2.524$\\
&8&$184\quad6\frac{1}{2}$&$20\ 36$&$2.192$&$2.532$
\end{tabular}&
\begin{tabular}[t]{@{}rr|r|r|r|r@{}}
\multicolumn{2}{c|}{1802}&\shortstack{AR.\\der Pallas}&\shortstack{Declin.\\der Pallas}&\shortstack{Abstand\\von d.\ $\Earth$}&\shortstack{Abstand\\von d.\ $\odot$}\\\hline
Juni&11&$184^{\circ}\ 39^{\prime}$&$20^{\circ}\ 26\frac{1}{2}^{\prime}$&$2.237$&$2{,}539$\\
&14&$185\ 14$&$20\ 15$&$2.281$&$2.547$\\
&17&$185\ 51$&$20\quad3$&$2.326$&$2.555$\\
&20&$186\ 30$&$19\ 50$&$2.370$&$2.563$\\
&23&$187\ 10$&$19\ 35$&$2.415$&$2.571$\\
&26&$187\ 52\frac{1}{2}$&$19\ 19\frac{1}{2}$&$2.459$&$2.579$\\
&29&$188\ 36$&$19\quad3$&$2.504$&$2.587$
\end{tabular}
\end{tabular}\endgroup
\end{center}

Für Anfang des künftigen Jahres berechnete Dr.\ \textsc{Gauss} den Stand der \textit{Pallas} beiläufig also: den 31. Dec.\ um $12^{\mathrm{u}}$ Mitternacht in Seeberg Länge $253^{\circ}\ 33^{\prime}$, Breite $26^{\circ}\ 10^{\prime}$, nördl.\ Abstand von der Erde $3.779$, von der Sonne $3.043$. Allein es bleibt sehr ungewiss, ob wir diesen Planeten wegen seiner Lichtschwäche\par
\footnotetext{\csname HistoricalNoteText20\endcsname}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{225}%
\makebox[12mm][l]{{\large\bfseries 220}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent in den nächsten beiden Jahren wieder sehen werden. Dr.\ \textsc{Olbers} hat die beiden folgenden Oppositionen der \textit{Pallas} nach den \textsc{Gauss}'schen II Elementen berechnet. Als er sie den 28. März entdeckte, war ihr Abstand von der Erde nur $=1.38$; mit Ende Mai war er $=2.00$, und am 15. Juni $=2.31$. Künftiges Jahr 1803 gegen Ende des Juni kommt \textit{Pallas} wieder in die Opposition mit der Sonne; sie wird über dem Cerberus in $9^{\mathrm{z}}\ 8^{\circ}$ Länge und $48^{\circ}$ nördl.\ Breite zu stehen kommen, aber ihr Abstand von der Erde wird $2.61$ sein. Dr.\ \textsc{Olbers} glaubt, dass sie schwerlich in diesem Abstande bei der hellen nördlichen Dämmerung aufzufinden sein dürfte. Etwas besser geht es in der Opposition von 1804, die sich gegen das Ende des August in $11^{\mathrm{z}}\ 3^{\circ}$ mit $19^{\circ}$ N.\ Breite, also im Kopfe des Pegasus ereignet. Zwar findet Dr.\ \textsc{Olbers} den Abstand von der Erde noch $2.40$, aber die Nächte sind doch schon vollkommen dunkel. Aber \textit{ganz gewiss}, glaubt Dr.\ \textsc{Olbers}, werden wir die \textit{Pallas} im Jahr 1805 wieder sehen, da sie bei der Opposition schon in den der Sonne näher liegenden Theil ihrer Bahn herabgekommen ist, und also auch der Erde viel näher sein wird. Indessen werden hoffentlich diese Betrachtungen keinen Astronomen abhalten, die \textit{Pallas}, sobald die Möglichkeit der Aufsuchung vorhanden sein wird, nach Kräften aufzuspühren. Denn grosse und lichtstarke Fernröhre könnten denn doch wol hinreichend sein, diesen Planeten, und wenn er auch nur als ein Stern zwölfter Grösse erscheinen sollte, noch zu entdecken; freilich wird dessen Aufsuchung mit etwas mehr Schwierigkeit verbunden sein. Gesetzt aber auch, dass 1803 und 1804 alle Versuche fehlschlagen sollten, so hofft Dr.\ \textsc{Gauss} doch, dass seine Elemente der Bahn für das Jahr 1805 einen noch hinreichenden Leitfaden abgeben werden, um die \textit{Pallas}, (freilich mit etwas mehr Mühe als bei der \textit{Ceres}) dennoch wieder zu finden.\quad —\quad —\quad —

Was die Kleinheit dieser beiden neuen planetarischen Weltkörper betrifft, so ist es in der That schwer zu begreifen, wie ein so kleiner scheinbarer Durchmesser mit Genauigkeit gemessen werden kann. \textsc{Herschel} und \textsc{Schröter}, beide geübte Beobachter, und mit den grössten und besten Sehwerkzeugen versehen, haben solche Messungen versucht; dieser hat \textit{Ceres} 18 mal, \textit{Pallas} 40 mal grösser als jener gefunden. Um die Schwierigkeit solcher Messungen darzustellen, hat Dr.\ \textsc{Gauss} nach seinen letzten Elementen der Bahnen folgende Berechnungen der scheinbaren Durchmesser dieser Weltkörper angestellt.
\begin{center}
\textit{Durchmesser der Ceres.}\par\medskip
{\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r r|r|c}
\multicolumn{2}{c|}{1802}&\shortstack{Abstand\\von der\\$\Earth$}&\shortstack{scheinbarer Durchmesser, den wahren\\nach Dr.\ \textsc{Herschel} $=35$ Deutsche\\Meilen gesetzt.}\\\hline
März&28&$1.621$&$0^{\prime\prime}22$
\end{tabular}}
\par\bigskip
\Needspace{10\baselineskip}
\textit{Durchmesser der Pallas.}\par\medskip
{\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r r|r|c}
\multicolumn{2}{c|}{1802}&\shortstack{Abstand\\von der\\$\Earth$}&\shortstack{Scheinb.\ Durchmesser, wenn man Dr.\\\textsc{Herschel}'s Resultat $=15$ Deutsche\\Meilen als richtig annimmt.}\\\hline
April&4&$1.407$&$0^{\prime\prime}11$\\
—&15&$1.386$&$0.10$\\
Juni&23&$2.415$&$0.06$
\end{tabular}}
\end{center}

Ob man solche kleine Durchmesser noch wirklich messen, selbst das reflectirte Licht von so kleinen Oberflächen noch sehen könne, überlassen wir andern zur Beurtheilung.\quad —\quad —\quad $=$
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{226}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{{\large\bfseries 221}}\par\nobreak\medskip
\Needspace{11\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. 1802 August}{orig-pallas180208}
\begin{center}\large PALLAS OLBERSIANA.\end{center}
\begin{center}
\parbox{.75\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont
  \hrule height .3pt\relax\vspace{2.5pt}
  Monatliche Correspondenz. Band VI. S.\ 187—196. 1802 August.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\indent —\quad —\quad —\quad Auch aus \textit{Vilna}, \textit{Prag}, \textit{Cremsmünster} und \textit{Padua} haben wir die Bestätigung erhalten, dass die \textit{Pallas} an diesen Orten nicht beobachtet worden sei. Einer Nachricht des Dr.\ \textsc{Gauss} zu Folge hatte Dr.\ \textsc{Maskelyne} seine Beobachtung dieses Planeten am 20. Juli noch nicht aufgegeben, und glaubt die \textit{Pallas} den 18. Juli als einen Stern 11. Grösse noch beobachtet zu haben, wovon er jedoch nicht ganz sicher war, ob es der Planet oder ein Fixstern war, welches die Berechnung oder die folgende Beobachtung ausweisen wird.

Die III. Elemente der \textit{Pallas}-Bahn des Dr.\ \textsc{Gauss} stimmen noch fort\-während gut mit den beobachteten Declinationen; nur die geraden Aufsteigungen entfernen sich jetzt um einige Secunden mehr. Dr.\ \textsc{Gauss} verglich die in Mailand von \textsc{Cesaris} an einem vortrefflichen \textsc{Ramsden}'schen achtfüssigen Mauerquadranten angestellten Beobachtungen, welche wir im vorigen Hefte S.\ 73 mitgetheilt haben, und erhielt folgende Übereinstimmung:
\begin{center}
\textit{Vergleichung der Mailänder Meridian-Beobachtungen der Pallas}\par
\textit{mit den }\textsc{Gauss}\textit{'schen III. Elementen.}\par\medskip
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mittl.\ Zeit\\in Mailand}&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{\shortstack{Unterschied\\R—B}}\\
\multicolumn{2}{c|}{}&&\shortstack{Gerade\\Aufsteigung}&\shortstack{Nördliche\\Abweichung}&in AR.&in Decl.\\\hline
Mai&4&$9^{\mathrm{u}}\ 15^{\mathrm{m}}\ 43^{\mathrm{s}}1$&$180^{\circ}\ 56^{\prime}\ 15^{\prime\prime}7$&$20^{\circ}\quad2^{\prime}\ 44^{\prime\prime}1$&$+15^{\prime\prime}7$&$-5^{\prime\prime}9$\\
&5&$9\ 11\ 45.3$&$180\ 55\ 56.8$&$20\quad8\ 38.1$&$+19.8$&$+5.1$\\
&6&$9\quad7\ 49.3$&$180\ 56\quad0.3$&$20\ 14\ 10.4$&$+16.3$&$+6.4$\\
&7&$9\quad3\ 55.6$&$180\ 56\ 24.8$&$20\ 19\ 22.1$&$+10.8$&$+2.1$\\
&8&$9\quad0\quad3.2$&$180\ 57\ 13.3$&$20\ 24\ 12.4$&$+8.3$&$+0.4$\\
&9&$8\ 56\ 12.1$&$180\ 58\ 21.9$&$20\ 28\ 43.1$&$+6.9$&$+0.1$\\
&10&$8\ 52\ 22.4$&$180\ 59\ 52.8$&$20\ 32\ 53.0$&$+7.8$&$-2.0$\\
&11&$8\ 48\ 34.3$&$181\quad1\ 45.2$&$20\ 36\ 43.4$&$+9.2$&$-3.6$\\
&12&$8\ 44\ 47.0$&$181\quad3\ 58.8$&$20\ 40\ 14{,}6$&$+7.8$&$-1.4$\\
&17&$8\ 26\ 12.9$&$181\ 20\ 17.1$&$20\ 53\ 18.0$&$+11.1$&$-4.0$\\
&18&$8\ 22\ 33.1$&$181\ 24\ 33.5$&$20\ 55\quad3.6$&$+15.5$&$+0.6$\\
&19&$8\ 18\ 55.8$&$181\ 29\quad9.4$&$20\ 56\ 30.8$&$+16.4$&$-0.2$\\
&20&$8\ 15\ 19.6$&$181\ 34\quad4.8$&$20\ 57\ 43.0$&$+14.8$&$-2.0$\\
&21&$8\ 11\ 44.6$&$181\ 39\ 18.6$&$20\ 58\ 39.5$&$+10.6$&$-1.5$\\
&22&$8\quad8\ 11.1$&$181\ 44\ 52.9$&$20\ 59\ 20.6$&$+6.9$&$-1.4$
\end{tabular}}
\end{center}

Auch Dr.\ \textsc{Olbers} Beobachtungen geben dieselbe Übereinstimmung. Die Harmonie derselben unter sich gibt zugleich den Beweis, welchen vorzüglichen Werth man diesen, obgleich nur am \textit{Kreismikrometer} angestellten Beobachtungen beilegen darf. Wer sich die Mühe nehmen will, sie so genau zu untersuchen, wie wir gethan haben, wird finden, dass sie den an Aequatorial-Sectoren angestellten nichts nachgeben, ihnen zur Seite stehen, mitunter auch vorzuziehen sind. Dieses beweist freilich mehr für die Geschicklichkeit des vortrefflichen Beobachters, als für die Güte des Werkzeuges, wie unsere Leser aus folgender Darstellung erkennen werden.
\par
\GaussNewcommand{\PallasSymbol}{\Pallas}
\global\let\PallasSymbol\PallasSymbol
\GaussVIGathering{VI.}{31}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{227}%
\makebox[12mm][l]{{\large\bfseries 222}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{15\baselineskip}
\begin{center}
\textit{Vergleichung der Dr.\ }\textsc{Olbers}\textit{'schen Beobachtungen der Pallas}\par
\textit{mit den III.\ }\textsc{Gauss}\textit{'schen Elementen.}\par\medskip
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mittl.\ Zeit\\in Bremen}&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{\shortstack{Unterschied\\R—B}}\\
\multicolumn{2}{c|}{}&&\shortstack{Gerade Auf-\\steig.\ der $\Pallas$}&\shortstack{Gerade Auf-\\steig.\ der $\Pallas$}&in AR.&in Decl.\\\hline
Juni&19&$11^{\mathrm{u}}\ 13^{\mathrm{m}}\ 55^{\mathrm{s}}$&$186^{\circ}\ 16^{\prime}\ 19^{\prime\prime}$&$19^{\circ}\ 54^{\prime}\ 17^{\prime\prime}$&$-6^{\prime\prime}$&$+17^{\prime\prime}$\\
&20&$11\quad7\ 51$&$186\ 29\ 12$&$19\ 49\ 39$&$-22$&$-1$\\
&21&$11\quad8\ 54$&$186\ 42\ 39$&$19\ 44\ 55$&$-20$&$-3$\\
&26&$11\ 18\ 34$&$187\ 52\quad3$&$19\ 19\ 31$&$-16$&$+8$\\
Juli&4&$11\ 28\ 14$&$189\ 52\ 12$&$18\ 33\ 39$&$-26$&$-5$\\
&8&$11\quad5\ 16$&$190\ 55\ 44$&$18\quad8\ 50$&$-25$&$-8$\\
&8&$11\ 13\ 20$&$190\ 55\ 50$&$18\quad8\ 48$&$-23$&$-10$\\
&9&$11\ 53\ 47$&$191\ 12\ 36$&$18\quad2\ 35$&$-28$&$+1$
\end{tabular}}
\end{center}

Aus allen diesen Vergleichungen und vortrefflichen Übereinstimmungen der Beobachtungen mit der \textsc{Gauss}'schen Ellipse (welche dieser geschickte Rechner der Wahrheit noch näher bringen wird) können wir der zuversichtlichen Hoffnung leben, dass wir mit dem Besitz dieses neuen Planeten selbst dann geborgen sein werden, wenn 1803 und 1804 seine Auffindung wegen seiner Lichtschwäche unmöglich werden sollte. Doch schöpfen wir schon gegenwärtig die gegründete Hoffnung, dass \textit{Pallas} künftiges Jahr sich unsern geschärften Blicken nicht entziehen wird. Dr.\ \textsc{Olbers}, welcher diesen Planeten noch zuletzt am 9. Juli gesehen hatte, ist selbst dieser Meinung und schreibt: „So schwer der Planet auch jetzt zu sehen ist, so bin ich doch überzeugt, dass Sie ihn künftiges Jahr an Ihrem Passagen-Instrumente sehen werden. Er ist alsdann in seiner Opposition der Erde etwas näher, als er ihr am 9. Juli war. Zwar steht er weiter von der Sonne und wird von dieser schwächer erleuchtet, allein dies wird überflüssig durch seine grössere Höhe über dem Horizont und die grössere Entfernung von der Dämmerung ersetzt.“

Auch Dr.\ \textsc{Gauss} hat die beste Hoffnung zur Wiederauffindung der \textit{Pallas} im künftigen Jahre. Er findet ihren Abstand von der Erde am 28. Jan.\ 1803 (etwa einen Tag vor der Opposition) $2.56$. Den Durchmesser dieses Planeten findet er aus Dr.\ \textsc{Herschel}'s eigener Messung etwas grösser. Den 22. April gibt Dr.\ \textsc{Herschel} nach einer ziemlich guten Messung den scheinbaren Durchmesser $=0^{\prime\prime}17$; hieraus berechnet Dr.\ \textsc{Gauss} den wahren Durchmesser $26\frac{1}{2}$ Deutsche Meile (den Abstand von der Erde $=1.562$). In seinem letzten Briefe äussert er sein Befremden über die so enorm verschiedenen Resultate von Dr.\ \textsc{Herschel}'s und Dr.\ \textsc{Schröter}'s Messungen dieser Durchmesser, die jedoch nach einerlei Methode sind gemacht worden. „Ich bin sehr neugierig, schreibt er, wie starke Vergrösserungen Dr.\ \textsc{Herschel} angewandt hat. 500malige Vergrösserung würde einen scheinbaren Durchmesser von $0^{\prime\prime}17$ wol noch nicht zur Scheibe machen?“ Ich wenigstens habe mit einer 300maligen Vergrösserung keine Spur von einer Scheibe weder an diesem \textsc{Olbers}'schen, noch an jenen \textsc{Piazzi}'schen Planeten wahrnehmen können. Auf eine Anfrage deshalb an Dr.\ \textsc{Olbers} erhielt ich die Antwort: „Auch ich habe nie mit den stärksten Vergrösserungen meines \textsc{Dollond}'schen Achromaten einen Unterschied zwischen diesen Planeten und Fixsternen von gleicher scheinbarer Grösse wahrnehmen können.“

Wir haben im vorigen Hefte S.\ 85 [S.\ 219 d.\ B.] eine \textsc{Gauss}'sche Ephemeride für die \textit{Pallas} mitgetheilt; hier folgt ihre Fortsetzung. Erscheint sie gleich zu spät, um noch die Beobachtungen erleichtern zu können: so wird sie doch dazu dienen, zu verhüten, dass etwa mit dem Planeten verwechselte Sterne nicht für die \textit{Pallas} ausgegeben werden. [Die Ephemeride ist ebenso eingerichtet, wie die auf S.\ 219 abgedruckte, enthält nur nicht den Abstand der Pallas von der Sonne und erstreckt sich bis 1802 Aug.\ 28. Die bis hieher in dieser Ausgabe von \textsc{Gauss} Werken mitgetheilten Ephemeriden werden als Beispiele der vom \textsc{Gauss} berechneten genügen, die übrigen aber zu Gunsten der Raumersparniss unberücksichtigt bleiben können.]
\expandafter\def\csname HistoricalNoteText21\endcsname{Die III. Elemente geben die AR.\ am 4. Febr.\ um $13^{\prime}$ und am 28. Juni um $32^{\prime}$ kleiner, die Decl.\ $2^{\prime}$ grösser.}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{228}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE IV.\par}%
\makebox[12mm][r]{{\large\bfseries 223}}\par\nobreak\medskip
\Needspace{12\baselineskip}
\pdfbookmark[1]{Gauss an Bode. 1802 Sept. 10}{orig-bode18020910}
\begin{center}\large GAUSS AN BODE.\end{center}
\begin{flushright}Braunschweig 1802 Sept.\ 10.\end{flushright}
\begin{center}
\parbox{.75\linewidth}{%
  \centering\fontsize{8.2}{10.2}\selectfont
  \hrule height .3pt\relax\vspace{2.5pt}
  Astronomisches Jahrbuch für 1805. Berlin 1802. Seite 227.\par
  \vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Die Elemente, nach denen die folgende Ephemeride für den 9ten Hauptplaneten: \textit{Pallas Olbersiana} berechnet ist, gründen sich auf die ersten Seeberger und letzten Greenwicher Merid.\ Beob.\ und Dr.\ \textsc{Olbers} Beob.\ vom 8. Juli und sind:
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Epoche 1802 März 31 Seeberger Meridian $\ .\ .\ .\ .\ .$&$162^{\circ}\ 55^{\prime}\quad6^{\prime\prime}8$\\
Tägliche tropische Bewegung $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}7263$\\
Logarithmus der halben grossen Axe $\ .\ .\ .\ .\ .\ .$&$0.4424992$\\
Sonnenferne $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$301^{\circ}\ 38^{\prime}\ 42^{\prime\prime}$\\
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.243888$\\
Knoten \(\AscendingNode\) $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$172^{\circ}\ 26^{\prime}\ 31^{\prime\prime}$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34\ 36\ 59$
\end{tabular}}
\end{center}
Wenn wir die Lichtstärke des Planeten am 8. Juli d.\ J.\ $=1$ setzen, so war sie
\begin{center}
\begin{tabular}{r l r}
am 4. April&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=4.23$\\
4. Mai&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=2.75$\\
26. Juli&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=0.80$\\
24. August&$\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=0.60$\\
\multicolumn{2}{l}{grösste Lichtstärke im nächsten Jahre}&$=0.653$
\end{tabular}
\end{center}

Dies zeigt, dass die Hoffnung, den Planeten 1803 wieder zu finden, noch nicht ganz zuverlässig sein kann. Die grosse Höhe über dem Horizont und die grössere Entfernung von der Dämmerung müssen das Abgehende ersetzen. Doch schmeichle ich mir, dass in den südlichen Klimaten, z.\ B.\ in Palermo, wo die Juninächte um Mitternacht ganz dunkel sind, die Auffindung leichter gelingen werde.

\Needspace{11\baselineskip}
\indent Wenn ich künftig auch eine Ephemeride der $\CeresReversed$ nach verbesserten Elementen berechnen werde, so werde ich nicht ermangeln, dieselbe Ew.\ — gleichfalls zuzusenden\footnotemark. [Die Ephemeride geht von Febr.\ 4 bis Juni 28 Mitternacht im Seeberger Meridian, 1803, und gibt mit Intervallen von drei Tagen AR.\ und Decl.\ bis auf Minuten genau.]
\begin{center}
\begin{tabular}{l}
\(\Opposition\) Juni 30. Nachmittag.\\
nach den III. Elementen Juni 30. Vormittag bürgerl.\ Zeit.
\end{tabular}
\end{center}
\footnotetext{\csname HistoricalNoteText21\endcsname}
\clearpage
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{229}%
\makebox[12mm][l]{{\large\bfseries 224}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\quad ELEMENTE VII.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\pdfbookmark[1]{Ceres Ferdinandea. 1802 Juni}{orig-ceres180206}
\begin{center}\large CERES FERDINANDEA.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band V. S. 576—590. 1802 Juni.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak

Auch Dr.\ \textsc{Gauss} hat, wie bisher, fortgefahren, unsere sämmtlichen Beobachtungen dieses Planeten mit den VII. Elementen seiner Bahn zu vergleichen. Diese Vergleichung bestätigt nicht allein, dass die Fehler dieser Elemente sich sehr wenig und langsam ändern, folglich den Ort des Planeten während der ganzen diesjährigen Sichtbarkeit überflüssig genau darstellen, sondern diese Vergleichung wird ihm auch künftig noch, bei einer feinern Correction dieser Elemente, und wenn die Störungs-Gleichungen mitgenommen werden, sehr zu Statten kommen. Bis zum 19. März hatte Dr.\ \textsc{Gauss} im Mai-Hefte S.\ 470 [S.\ 211 d.\ B.] diesen Vergleich fortgeführt; hier folgen nun die Resultate zwölf darauf folgender Beobachtungen.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mittl.\ Zeit\\in Seeberg}&\shortstack{Berechnete AR.\\der Ceres}&\shortstack{Berechnete\\Abweichung\\der Ceres}&\multicolumn{2}{c}{\shortstack{Unterschied\\R—B}}\\
\multicolumn{2}{c|}{}&&&&in AR.&in Decl.\\\hline
März&23&$12^{\mathrm{u}}\quad6^{\mathrm{m}}\ 28^{\mathrm{s}}9$&$182^{\circ}\ 20^{\prime}\ 39^{\prime\prime}9$&$17^{\circ}\ 36^{\prime}\ 51^{\prime\prime}4$&$+16^{\prime\prime}1$&$+23^{\prime\prime}5$\\
&27&$11\ 47\ 20.3$&$181\ 29\ 21.2$&$17\ 50\ 55.5$&$+20.1$&$+25.9$\\
&28&$11\ 42\ 33.7$&$181\ 16\ 41.4$&$17\ 53\ 52.9$&$+23.7$&$+29.8$\\
&29&$11\ 37\ 48.0$&$181\quad4\quad7.5$&$17\ 56\ 36.3$&$+18.3$&$+32.3$\\
&30&$11\ 33\quad2.5$&$180\ 51\ 40.3$&$17\ 59\quad5.5$&$+16.4$&$+36.5$\\
&31&$11\ 28\ 17.0$&$180\ 39\ 21.1$&$18\quad1\ 20.3$&$+24.1$&$+31.9$\\
April&1&$11\ 23\ 32.4$&$180\ 27\ 10.7$&$18\quad3\ 20.6$&$+25.2$&$+30.8$\\
&2&$11\ 18\ 48.7$&$180\ 15\ 10.1$&$18\quad5\quad6.2$&$+23.6$&$+31.4$\\
&3&$11\ 14\quad6.0$&$180\quad3\ 20.1$&$18\quad6\ 37.4$&$+17.7$&$+27.0$\\
&4&$11\quad9\ 24.1$&$179\ 51\ 41.7$&$18\quad7\ 53.5$&$+10.8$&$+24.1$\\
&5&$11\quad4\ 41.9$&$179\ 40\ 15.6$&$18\quad8\ 54.9$&$+21.5$&$+27.6$\\
&7&$10\ 55\ 21.3$&$179\ 18\quad3.9$&$18\ 10\ 12.5$&$+24.2$&$+25.4$
\end{tabular}}
\end{center}

Den Gegenschein des Planeten mit der Sonne berechnete Dr.\ \textsc{Gauss} aus unseren Beobachtungen vom 15.\ 16.\ 17.\ 18.\ 19.\ März, und fand, dass er sich den 17. März um $4^{\mathrm{u}}\ 21^{\mathrm{m}}\ 10^{\mathrm{s}}$ mittl.\ Seeberger Zeit ereignet habe, in $5^{\mathrm{s}}\ 26^{\circ}\ 21^{\prime}\ 27^{\prime\prime}3$ der Länge und $17^{\circ}\quad7^{\prime}\ 59^{\prime\prime}6$ der geocentr.\ Breite.
\par\noindent —\quad —\quad —\hfill [\textsc{von Zach}.]\par

\par\medskip
\Needspace{11\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. 1802 October}{orig-ceres180210}
\begin{center}\large CERES FERDINANDEA.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band VI. S. 382—389. 1802 October.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak

Die Störungen der Länge und des Abstandes der \textit{Ceres} durch Jupiter sind zwar schon von mehreren Astronomen in Rechnung genommen worden: allein solche verwickelte und schwierige Rechnungen können nicht genug wiederholt werden. Erst kürzlich schrieb uns Prof.\ \textsc{Wurm} über diesen Gegenstand, und bei Gelegenheit einiger eingeschickten Verbesserungen und erläuternden Zusätze zu den Formeln der
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\global\let\JupiterSymbol\JupiterSymbol
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{230}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\quad STÖRUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 225}}\par\nobreak\medskip
\noindent Mars-Störung, welche wir nächstens in unsern Heften mittheilen werden: Ich glaube überhaupt, wem auf diesem Wege der Störungs-Rechnungen nie Dornen vorgekommen sind, der hat gewiss den Weg selbst nie betreten, denn dass man bei solchen Untersuchungen hin und wieder unter Dornen geräth, und selbst auch etwa, bis man sich besser orientirt hat, ein kleines \textit{quid pro quo} setzt, ist nicht wol zu vermeiden.

Dr.\ \textsc{Gauss} hat daher diese Störungs-Rechnungen nach seinen VII. Elementen der Ceres-Bahn wiederholt, und hier und da kleine Unterschiede gefunden. Die analytischen Formeln, die er bei dieser Rechnung gebraucht, hat er sich alle erst selbst entwickelt; sie sind zum Theil von den \textsc{La Place}schen in der Form etwas verschieden ausgefallen.
\begin{center}
\textit{Störungen der Ceres Ferdinandea durch Jupiter, von Dr.\ }\textsc{Gauss}\textit{ berechnet.}\par\medskip
{\small\setlength{\tabcolsep}{3pt}
}
\par\bigskip
\textit{Periodische Gleichungen.}\par\medskip
1)\quad \textbf{Für die Länge in der Bahn.}
\end{center}
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\arraycolsep}{5pt}
\sbox{0}{$\displaystyle%
$}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\Needspace{13\baselineskip}
\begin{center}2)\quad \textbf{Für den Radius vector.}\end{center}
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\arraycolsep}{5pt}
\sbox{0}{$\displaystyle%
\end{array}$}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{231}%
\makebox[12mm][l]{{\large\bfseries 226}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\pdfbookmark[1]{Pallas Olbersiana. 1802 October}{orig-pallas180210}
\begin{center}\large PALLAS OLBERSIANA.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band VI. S. 390—396. 1802 October.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak

Dr.\ \textsc{Gauss}, welcher seine Elemente der Pallas-Bahn zum drittenmale verbessert hatte, hat nun eine \textit{vierte} Correction gewagt. Diese neuen Elemente sind aus unseren ersten \textit{Seeberger}, aus Dr.\ \textsc{Maskelyne}'s letzten \textit{Greenwicher} Meridian-Beobachtungen, und aus Dr.\ \textsc{Olbers} Beobachtung vom 8. Juli abgeleitet. Dr.\ \textsc{Gauss} will sie indessen noch eben nicht für sicherer als die III. Elemente ausgeben, da er eine viel genauere Verbesserung von den spätern Mailänder Beobachtungen erwartet; diese Elemente sind indessen folgende: [dieselben wie die oben in dem Briefe an \textsc{Bode} vom 10. Sept.\ S.\ 223 angegebenen, ebenfalls für die Epoche 1802 März 31 Mittag in Seeberg mit Hinzufügung bei Sonnenferne und Knoten ‘für die Epoche, siderisch ruhend’].

Mit diesen Elementen hat Dr.\ \textsc{Gauss} nachfolgende Ephemeride für diesen Planeten auf künftiges Jahr voraus berechnet. Es ist nützlich, sie noch bei guter Zeit bekannt zu machen, weil man indessen in der Gegend, welche \textit{Pallas} im J.\ 1803 durchwandern wird, zweifelhafte Sterne genauer bestimmen, sich in dieser Himmelsgegend im voraus orientiren und bekannt machen kann, wodurch uns das Auffinden mehr erleichtert werden wird. In der letzten Columne der Ephemeride, welche die Lichtstärke des Planeten enthält, ist diejenige zur Einheit angenommen worden, die der Planet am 8. Juli dieses Jahres hatte; nach eben diesem Massstabe war sie:
\begin{center}
\begin{tabular}{r l l r}
am 4. April&1802&$=$&$4.23$\\
4. Mai&—&&$2.75$\\
16. Juli&—&&$0.90$\\
26. Juli&—&&$0.80$\\
7. Aug.&—&&$0.70$\\
24. Aug.&—&&$0.60$
\end{tabular}
\end{center}
Hiebei ist aber die Grösse der Phase, die Höhe über dem Horizont und die Entfernung von der Dämmerung nicht in Betrachtung gezogen. Der erste Umstand ist ganz unerheblich, die beiden andern hängen von den Beobachtungsorten und den mächtigeren Fernröhren ab. Die grösste Lichtstärke, welche \textit{Pallas} im künftigen Jahre erreicht, wird $=0.656$ sein; dieselbe hatte sie in diesem 1802 Jahre am 14. Aug.\ \textsc{Oriani} \textit{beobachtete} diesen Planeten noch am 8. Aug., und \textit{sah} ihn mit Mühe den 17. und 18. dieses Monats, wozu aber wahrscheinlich die Dämmerung und der tiefe Stand des Planeten vieles beitrug. Es bleibt uns hienach noch immer die angenehme Hoffnung, dass wir künftiges Jahr die \textit{Pallas} zu Gesichte bekommen, und ihren Gegenschein mit der Sonne werden beobachten können, da wahrscheinlich der Planet schon vor dieser Epoche (30 Juni 1803) aufgefunden sein wird; denn mit der Zusammenkunft nimmt seine Sichtbarkeit oder Lichtstärke schon wieder ab. Im Meridian werden wir wol, wenigstens in unsern Breiten, vor der letzten Hälfte des Mai oder Anfang Juni wenig Hoffnung haben, diesen Planeten zu beobachten. [Die Ephemeride geht von Febr.\ 4. bis Juni 28. Mitternacht Seeberg 1803 gibt für jeden dritten Tag AR.\ und Abweichen bis auf Minuten genau, den Abstand von Erde in zwei, die Lichtstärke in drei Decimalstellen.]

Sollte es dem Dr.\ \textsc{Gauss} auch gelingen, wie es höchst wahrscheinlich ist, obige Elemente durch die Italienische Beobachtung noch zu verbessern: so wird es doch nicht nöthig sein, die beschwerliche

\par\clearpage
\endgroup
\expandafter\def\csname HistoricalNoteText22\endcsname{Observations on the two lately discovered celestial Bodies, by \textsc{William Herschel}. Read before the Royal Society. May 6. 1802. Aus den Philos.\ Transact.\ MDCCCII.}
\expandafter\def\csname HistoricalNoteText23\endcsname{[Vergl.\ Astronomisches Jahrbuch für 1790. \textsc{Wurm} an \textsc{Bode}, Leonberg 1787 Februar 27. Von möglichen Planeten und Cometen unsers Sonnensystems. S.\ 168.]}
\GaussNewcommand{\MercurySymbol}{\Mercury}
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{232}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace STÖRUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 227}}\par\nobreak\medskip
\noindent Rechnung einer neuen Ephemeride ganz danach zu wiederholen. Es wird alsdann hinreichend sein, \textit{einige} Örter des Planeten nachzurechnen; denn der Unterschied kann nicht sehr beträchtlich sein, und nur in langsamen Stufen regelmässig anwachsen. So hat schon Dr.\ \textsc{Gauss} es versucht, einige Orte der \textit{Pallas} nach seinen III. Elementen zu berechnen, und der Unterschied ist eben nicht so beträchtlich, dass dadurch die Auffindung des Planeten gehindert werden sollte, wie man aus beikommender Vergleichung ersehen kann, [welcher hier die Resultate für die Elemente V.\ aus der Handschrift beigefügt sind.]
\begin{center}
\begingroup\small\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{l|r|r|r|r|r|r|r|r}
&\multicolumn{2}{c|}{AR.\ der $\Pallas$}&&\multicolumn{2}{c|}{Abweich.\ der $\Pallas$}&&AR.&Decl.\\
1803&III. Elem.&IV. Elem.&Diff.&III. Elem.&IV. Elem.&Diff.&V. Elem.&V. Elem.\\\hline
Febr.\ 4&$267^{\circ}\ 35^{\prime}$&$267^{\circ}\ 48^{\prime}$&$13^{\prime}$&$5^{\circ}\ 41^{\prime}$&$5^{\circ}\ 38^{\prime}$&$3^{\prime}$&$267^{\circ}\ 45^{\prime}$&$5^{\circ}\ 39^{\prime}$\\
Juni 28&$275\ 45$&$276\ 17$&$32$&$23\ 12$&$23\ 10$&$2$&$276\ 9$&$23\ 11$
\end{tabular}\endgroup
\end{center}
Der Gegenschein dieses Planeten fällt nach den III. Elementen den 30. Juni bürgerl.\ Zeit Vormittags, nach den IV. Elementen an eben dem Tage Nachmittags. Der Unterschied in der Abweichung ist ganz unbedeutend. Nach V.\ Juni 30.\ $2^{\mathrm h}\ 53^{\mathrm m}$ In $277^{\circ}\ 45^{\prime}$ L.
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. 1802 November}{orig-ceres180211}
\begin{center}
CERES FERDINANDEA.
\end{center}
\GaussVICitation{.75}{Monatliche Correspondenz. Band VI. S. 492—498. 1802 November.}
\noindent\hspace*{\parindent}—\quad —\quad —\par\nobreak
\indent Dr.\ \textsc{Gauss} hat indessen fortgesetzt an der Bahn dieses Planeten gearbeitet. Mit Zuziehung der Störungen, so wie er sie (Oct.\ St.\ S.\ 387) [224 d.\ B.] nach seinen VII. Elementen berechnet hatte, in Verbindung mit den Breiten-Gleichungen, bei denen seine Rechnung mit der \textsc{Oriani}'schen (Jun.\ St.\ S.\ 586. Jul.\ St.\ S.\ 68) [1802. Juli S.\ 67—70. —\quad —\quad —\quad \textsc{Oriani} dieser geschickte, und in den verwickelten Störungsrechnungen so sehr gewandte Calculator, liess sich die Mühe nicht verdriessen, die ganze Perturbationsrechnung der \textit{Ceres} in einer andern Hypothese der mittlern Entfernung zu wiederholen, und dadurch zugleich seine erst erhaltenen Resultate nochmals zu prüfen. Hier ist das Resultat dieser ganzen geführten Rechnung, welche uns dieser grosse Astronom mitzutheilen die Güte hatte.
\[
\begin{aligned}
\text{Es sei }D&=\text{mittlere Länge der }\Ceres-\text{mittlere Länge des }\Jupiter;\\
A^{\prime}&=\text{mittl. Anomalie }\Jupiter;\\
A&=\text{mittl. Anomalie der }\Ceres.\\
H^{\prime}&=\text{mittl. Länge }\Jupiter-\text{mittl. Länge }\AscendingNode\Jupiter.\\
H&=\text{mittl. Länge }\Ceres-\text{mittl. Länge }\AscendingNode\Ceres.
\end{aligned}
\]
Ferner ist zu bemerken, dass man die Störungs-Gleichungen für jede andere Excentricität $e$ der Bahn erhält, wenn man die Glieder, welche $A$ enthalten, multiplicirt mit $\dfrac{e}{0.081406}$; die Glieder, welche $2A$ enthalten, multiplicirt mit $\left(\dfrac{e}{0.081406}\right)^2$; die Glieder, welche $3A$ enthalten. multiplicirt mit $\left(\dfrac{e}{0.081406}\right)^3$.

Die Störungs-Gleichungen der \textit{Ceres} durch Jupiter und ihre Änderungen sind alsdann wie folgt:
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{233}%
\makebox[12mm][l]{{\large\bfseries 228}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace STÖRUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\indent Die Störungen der heliocentrischen Breite sind:
\begin{center}
\begingroup\small
\endgroup
\end{center}
fast vollkommen harmonirt] bestimmte er sogleich folgende Elemente:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
%
\endgroup
\end{center}

Mit diesen Elementen berechnete nun Dr.\ \textsc{Gauss} die Störungen der $\Ceres$ durch $\Jupiter$ aufs neue, wie folgt.
\begin{center}\textit{Secular-Gleichungen.}\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}
\Needspace{14\baselineskip}
\begin{center}\textit{Periodische Gleichungen.}\par\medskip
\textbf{In der Länge:}\end{center}
\begin{center}
\begingroup\footnotesize
%
\endgroup
\end{center}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{234}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace STÖRUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 229}}\par\nobreak\medskip
\begin{center}\textbf{Im Radius vector:}\end{center}
\begin{center}
\begingroup\footnotesize
%
\endgroup
\end{center}
\begin{center}\textbf{In der Breite.}\end{center}
\begin{center}
\begingroup\footnotesize
%
\endgroup
\end{center}
Endlich berechnete Dr.\ \textsc{Gauss} nach diesen Formeln den numerischen Werth der Störungen für die zum Grunde gelegten Beobachtungen aufs neue, und fand damit folgende Elemente der Bahn, die wir künftig mit (VIII) bezeichnen werden.
\begin{center}
%
\endgroup
\end{center}
\Needspace{14\baselineskip}
Diese neuen Elemente sind von den vorhergehenden so sehr wenig verschieden, dass man eine neue Berechnung der Störungen nach denselben als überflüssig ansehen kann, da sie von den obigen nicht merklich verschieden ausfallen können. Aus Neugierde hat Dr.\ \textsc{Gauss} es versucht, wie viel diese neuen VIII. Elemente von den VII. gegen die Zeit der Zusammenkunft im künftigen Jahre abweichen werden. Er findet mit Übergehung der Aberration für Juni 28, 1803 um 12 Uhr mittl.\ Seeberger Zeit
\begin{center}
%
\end{center}
\par\GaussVIGathering{VI.}{33}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{235}%
\makebox[12mm][l]{{\large\bfseries 230}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\indent Dr.\ \textsc{Gauss} schliesst seine Berechnung mit folgender Bemerkung: „Bei der grossen Mühe, die die Berechnung eines Ortes des Planeten schon nach obigen Störungs-Gleichungen macht, scheint es wol noch eben nicht rathsam, ihre Anzahl schon jetzt durch die Saturns-Gleichungen und durch die von den Quadraten und Producten der Excentricitäten abhängigen beim Jupiter zu vermehren, deren Aufnahme übrigens weiter keine Schwierigkeit, als das \textit{Taedium} des mechanischen Calculs haben würde, zumal da wir nun beinahe nach einem halben Jahre mit Hülfe neuer Beobachtungen den Elementen einen viel grösseren Grad von Schärfe werden geben können. Da die Berechnung des jedesmaligen Betrags der Gleichungen so sehr beschwerlich ist: so wird es, wie mich dünkt, von Wichtigkeit sein, auf Abkürzung und Vereinfachung der Tafeln für dieselben zu denken, worüber ich Ihnen meine Ideen künftig nebst einem \textit{Specimen} vorlegen werde.“
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. 1802 November}{orig-pallas180211}
\begin{center}
PALLAS OLBERSIANA.
\end{center}
\GaussVICitation{.75}{Monatliche Correspondenz. Band VI. S. 499—505. 1802 November.}
\noindent\hspace*{\parindent}—\quad —\quad —\par\nobreak
\indent Dr.\ \textsc{Herschel} hat die Güte gehabt, uns einen besondern Abdruck seiner Abhandlung aus den \textit{Philosophischen Transactionen}\HistoricalNote{22} zuzuschicken, deren wesentlichen Inhalt wir bereits unseren Lesern im Auszug aus einem seiner Briefe im Juli-Stück S.\ 90 mitgetheilt haben. Nach nochmaliger aufmerksamer Durchlesung dieser Abhandlung finden wir uns nicht bewogen, unsere darüber schon geäusserte Meinung zu ändern; auch sehen wir aus unserm Briefwechsel, dass auch andere Astronomen, wie z.\ B.\ \textsc{La Lande}, \textsc{Oriani}, \textsc{Piazzi}, \textsc{Gauss} u.\ a.\ m.\ dieser seiner neuen vorgeschlagenen Classification nicht beipflichten. Besonders verdienen die Gründe und eine recht treffliche Bemerkung des Dr.\ \textsc{Gauss} gegen das angebliche sogenannte harmonische Gesetz, womit die Abstände der Planeten übereinstimmen sollen, wohl erwogen zu werden. Dieser scharfsinnige Messkünstler drückt sich hierüber in einem Schreiben vom 16. October auf folgende merkwürdige Art aus.

„Dr.\ \textsc{Herschel} will, wie mir Prof.\ \textsc{Huth} sagte, der ihn in England besucht hat, noch immer die neuen Planeten nicht toleriren, obgleich meines Wissens noch nicht ein einziger Astronom seinen Vorschlag gebilligt hat. Im Grunde hängt es, wie Sie so richtig bemerkt haben, nur von der Übereinkunft ab, ob wir die \textit{Ceres} und die \textit{Pallas} als Planeten ansehen wollen oder nicht, und es ist gar nicht die Rede davon, ob sie Planeten \textit{sind} oder nicht, sondern ob es \textit{schicklich} und \textit{passlich} ist, diese Weltkörper, die in einigen Punkten mit den \textit{bisher bekannten} Planeten übereinstimmen, in andern von ihnen abgehen, Planeten zu \textit{nennen}, oder nicht. Dass nun die letzteren Punkte (unter welchen bei der \textit{Ceres} die Neigung der Bahn gar nicht einmal gerechnet werden kann, wie Sie im December-Hefte des vorigen Jahres bemerkt haben) ganz unwesentlich sind, haben Sie zur Genüge im Juli-Heft dieses Jahrs gezeigt, und dass bei den Astronomen eine kreisähnliche Bahn, und die davon abhängige \textit{perennirende Gegenwart} immer als das Wesentliche gegolten habe, scheint der Umstand zu beweisen, dass
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{236}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MERCUR VOR DER SONNE.\par}%
\makebox[12mm][r]{{\large\bfseries 231}}\par\nobreak\medskip
\noindent „die Astronomen sogleich den Planetismus ohne weiteres anerkannt haben, sobald sie sich von jener Beschaffenheit der Bahn überzeugt hielten. Mich dünkt sogar, dass wir, wenn die Zukunft die Vermuthung unseres vortrefflichen \textsc{Olbers} \textit{Ceres} und \textit{Pallas} seien nur Stücke von einem zerstörten Planeten, durch die Auffindung anderer Stücke bestätigen sollte, selbst in diesem Falle noch eben nicht nothwendig von dem Namen Planeten abgehen müssen; es scheint mir nemlich bei der Untersuchung der Ansprüche auf den Titel eines Planeten mehr darauf anzukommen, \textit{ob} diese Weltkörper nach ihrer wesentlichen Eigenschaft Planeten sind, als \textit{wie} sie es \textit{geworden} sind.

„Sonderbar ist es, dass man das vom Prof.\ \textsc{Titius} angegebene sogenannte Gesetz als ein Argument gegen die beiden Planeten gebrauchen wollte. Dieses Verhältniss trifft bei den übrigen Planeten gegen die Natur aller Wahrheiten, die den Namen Gesetze verdienen, nur ganz beiläufig, und, was man noch nicht einmal bemerkt zu haben scheint\hyperlink{native-236-note}{\textsuperscript{*)}}, beim Mercur gar nicht zu. Es scheint mir sehr einleuchtend, dass die Reihe
\[
4,\ 4+3,\ 4+6,\ 4+12,\ 4+24,\ 4+48,\ 4+96,\ 4+192
\]
womit die Abstände übereinstimmen sollten, gar nicht einmal eine continuirliche Reihe ist. Das Glied, was vor $4+3$ hergeht, muss ja nicht $4$, das ist $4+0$, sondern $4+1\frac12$ sein. Also zwischen $4$ und $4+3$ sollten noch unendlich viele zwischen liegen, oder wie \textsc{Wurm} es ausdrückt (M.\ C.\ 1801 Juni St.\ S.\ 594) für Mercur oder für $n=1$ kommt aus $4+2^{n-2}\,3$ nicht $4$ sondern $5\frac12$.

„Es ist gar nicht zu tadeln, wenn man dergleichen ungefähre Übereinstimmungen in der Natur aufsucht. Die grössten Männer haben solchem \textit{lusus ingenii} nachgehängt. Aber so viel sich auch \textsc{Kepler} auf seine mit den Planeten-Distanzen in Übereinstimmung gebrachten regulären Körper zu gute that (er wollte, wie er sagte, die Ehre dieses Fundes nicht um das Churfürstenthum Sachsen geben): so hätte er doch gewiss den Planetismus des Uranus nicht damit angefochten (wenn diese Entdeckung zu seiner Zeit gemacht worden wäre), weil er nicht zu seinen Ideen passte. Er hätte vielmehr ohne allen Zweifel diese sogleich aufgegeben. Eben so hatten Sie es gemacht. Auch Sie haben über jenes Gesetz von \textsc{Titius} Betrachtungen angestellt; aber Sie haben sie nur Träume genannt, und sie sogleich fahren lassen, als sie anfingen, Thatsachen zu widersprechen.“
\par\nobreak\smallskip
\noindent\rule{.24\linewidth}{.3pt}\par\nobreak\smallskip
{\footnotesize\indent\hypertarget{native-236-note}{}*)\enspace\csname HistoricalNoteText23\endcsname\par}
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Vorübergang des Mercur vor der Sonne, den 3. November 1802}{orig-mercur18021103}
\begin{center}
VORÜBERGANG DES MERCUR VOR DER SONNE, DEN 3. NOVEMBER 1802.
\end{center}
\GaussVICitation{.75}{Monatliche Correspondenz. Band VI. S. 567—575. 1802 December.}
\noindent\hspace*{\parindent}—\quad —\quad —\par\nobreak
\indent In \textit{Braunschweig} beobachtete Dr.\ \textsc{Gauss} die \textit{innere} Berührung beim Austritt um $0^{\mathrm u}\ 39^{\mathrm m}\ 16^{\mathrm s}$, die \textit{äussere} um $0^{\mathrm u}\ 40^{\mathrm m}\ 48^{\mathrm s}$ wahre Zeit. [Handschrift: Austritt des $\Mercury$ beobachtet zu Braunschweig Nov.\ 9.\ $0^{\mathrm u}\ 23^{\mathrm m}\ 17^{\mathrm s}$ innere Berührung, $0^{\mathrm u}\ 24^{\mathrm m}\ 49^{\mathrm s}$ äussere Berührung Mittlere Zeit.] Er bediente sich dazu eines von \textsc{Baumann} verfertigten zweifüssigen Achromaten, in welchen Mercur und die schöne Gruppe von Sonnenflecken, an der er seinen Weg nahm, sehr gut ins Auge fiel. Aber leider war er nicht im Stande, eine so gute Zeitbestimmung zu machen, als er wohl gewünscht hatte. Diesen Unfall hat Dr.\ \textsc{Gauss}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{237}%
\makebox[12mm][l]{{\large\bfseries 232}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent bei gegenwärtiger Jahreszeit mit mehreren Astronomen gemein, welche mit keinem Passagen-Instrumente versehen sind. Indessen musste er sich mit einigen, nach 1 Uhr, auf einem unbedeckten Öl Horizont genommenen einzelnen Sonnenhöhen zur Zeitbestimmung begnügen. Aus dieser Ursache, und auch deswegen, weil dies die erste Beobachtung dieser Art ist, die er gemacht hat, bittet er um Nachsicht. wenn seine Beobachtung mit anderen nicht genau übereinstimmen sollte. Ausser dem Austritte hat er auch das Fernrohr als Kreis-Mikrometer zu brauchen versucht, und mehrere Ascensional-Differenzen zwischen Mercur und dem Mittelpunkte der Sonne genommen, welchen er aber selbst keinen grossen Grad von Genauigkeit zutrauet. Indessen können sie immer durch Rechnung geprüft werden.
\begin{center}
\begin{tabular}{r|r}
Wahre Zeit&\shortstack{Diff. AR.\\$\odot-\Mercury$}\\\hline
$23^{\mathrm u}\ 26^{\mathrm m}\ 6^{\mathrm s}$&$7^{\prime}\ 51^{\prime\prime}$\\
$23\ 42\ 30$&$9\ 29$\\
$23\ 50\ 28$&$10\ 3$\\
$0\ 3\ 25$&$11\ 37$\\
$0\ 25\ 14$&$13\ 41$
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}—\quad —\quad —\hfill[\textsc{von Zach.}]\par

\bigskip\Needspace{30\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. 1802 December}{orig-pallas180212}
\begin{center}
PALLAS OLBERSIANA.
\end{center}
\GaussVICitation{.75}{Monatliche Correspondenz. Band VI. S. 579—583. 1802 December.}
\noindent\hspace*{\parindent}—\quad —\quad —\par\nobreak
\indent Diese sämmtlichen Mailänder Beobachtungen \textsc{Oriani}'s hat nun Dr.\ \textsc{Gauss} mit seinen III. Elementen der Bahn [S.\ 218 d.\ B.] dieses Planeten verglichen und nachstehende Übereinstimmung gefunden.
\Needspace{22\baselineskip}
\begin{center}\textit{Vergleichung der \textsc{Oriani}'schen Beobachtungen am Mailänder Aequatorial-Sector mit Dr.\ \textsc{Gauss}'s III. Elementen der Bahn.}\end{center}
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}
\endgroup
\end{center}

Dr.\ \textsc{Gauss} hat zwar späterhin (October-St.\ S.\ 394.) [S.\ 223 d.\ B.] zum IV. mal verbesserte Elemente gegeben, aber obige Mailänder Beobachtungen nicht selbst damit verglichen; indessen hat er doch folgende Vergleichung angestellt, aus welcher sich beiläufig beurtheilen lässt, in wie fern diese IV. Elemente besser mit den Beobachtungen stimmen, als die III.
\begin{center}
Die IV. Elemente geben\par\medskip
\begin{tabular}{l|r|r}
1802&Die AR. grösser&Die Declination kleiner\\\hline
Juli 8&$24^{\prime\prime}$&$8^{\prime\prime}$\\
Aug.\ 4&$66$&$0$
\end{tabular}\par\medskip
als die III. Elemente.
\end{center}

So wie also die III. Elemente um die Zeit des Schlusses der Beobachtungen die AR. gegen 1 Minute zu klein geben, so geben die IV. Elemente dieselbe etwa $20^{\prime\prime}$ zu gross. Die Declinationen stimmen bei beiden, so weit es die Genauigkeit der Beobachtungen zulässt, ziemlich gut.

Dr.\ \textsc{Gauss} hat nun auch nach diesen letztern \textsc{Oriani}'schen Beobachtungen die Elemente dieser Bahn zum V. mal verbessert, und nachstehende Bestandtheile erhalten.
\Needspace{8\baselineskip}
\begin{center}\textit{V. Elemente der Pallas Olbersiana.}\end{center}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{.35\linewidth}l|p{.33\linewidth}l@{}}
Epoche 1802 März 31 Mittag in Seeberg&$162^{\circ}\ 46^{\prime}\ 58^{\prime\prime}2$&Logarithmus der halben grossen Axe&$0.4425529$\\
Sonnenferne $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$301\ 28\ 24.0$&Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.244976$\\
Aufsteigenden Knoten $\ .\ .\ .\ .\ .\ .$&$172\ 27\ 3.0$&Neigung der Bahn $\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 37^{\prime}\ 40^{\prime\prime}$\\
Tägliche mittl. tropische Bewegung $\ .$&$769^{\prime\prime}583$&&
\end{tabular}\endgroup
\end{center}

\Needspace{10\baselineskip}
Mit diesen Elementen verglich nun Dr.\ \textsc{Gauss} die späteste aller Beobachtungen von \textsc{Messier} (November-St.\ S.\ 502.) und fand:
\Needspace{6\baselineskip}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{l|c|c|c|c|c|c|c}
1802&\shortstack{Mittlere\\Zeit\\in Paris}&\shortstack{Berechnete\\AR. der\\Pallas}&\shortstack{Unter-\\schied\\R—B}&\shortstack{Berechnete\\Declination\\der Pallas}&\shortstack{Unter-\\schied\\R—B}&\shortstack{Abstand\\von der\\$\Earth$}&\shortstack{Licht-\\stärke}\\\hline
Sept.\ 21&$7^{\mathrm u}\ 28^{\mathrm m}$&$215^{\circ}\ 49^{\prime}\ 14^{\prime\prime}$&$+28^{\prime\prime}$&$9^{\circ}\ 0^{\prime}\ 16^{\prime\prime}\ \mathrm N.$&$+48^{\prime\prime}$&$3.518$&$0.485$
\end{tabular}\endgroup
\end{center}

Der Unterschied der Rechnung und Beobachtung ist also noch mässig. Dr.\ \textsc{Gauss} schreibt daher:
„Da diese \textsc{Messier}'sche Beobachtung in einer so wenig günstigen Lage gemacht worden ist (nach einer beiläufigen Rechnung hatte Pallas nur 13 Grad Höhe über dem Horizont), so bin ich ganz Ihrer Meinung, dass man von dieser \textit{einzelnen} Beobachtung nicht viel sicheres zur Verbesserung der Elemente hernehmen kann. Inzwischen würde die Verbesserung auf den Ort der \textit{Pallas} im künftigen Jahre wol eben keinen sehr bedeutenden Einfluss haben. Ich habe mehrere Örter nach den V. Elementen neu
\par\GaussVIGathering{VI.}{34}
\par\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{239}%
\makebox[12mm][l]{{\large\bfseries 234}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad ELEMENTE V.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent „berechnet, und die AR. für den 4. Febr., 24. März, 11. Mai, 28. Juni 1803 um $3\frac12$ Min., $5\frac12$ Min., $7\frac12$ Min., 9 Min. kleiner, die Abweichungen aber alle um ungefähr 1 Min. grösser gefunden, als in der nach den IV. Elementen berechneten Ephemeride.“ (October-St.\ S.\ 395.) [S.\ 224 d.\ B.]

Inzwischen um auch hier keinen Wunsch übrig zu lassen, so hat Dr.\ \textsc{Gauss} diese ganze Ephemeride des Laufes der Pallas im Jahr 1803 von neuem nach diesen V. Elementen berechnet, auch noch auf einen Monat weiter ausgedehnt. Da \textit{Pallas} am 3. April 1803 anfängt, eine grössere Lichtstärke zu erhalten, als sie am 21. September dieses Jahres hatte, und man sie sodann in einer viel grösseren Höhe über dem Horizont beobachten kann, so darf man jetzt wol nicht mehr daran zweifeln, dass sie sich unseren stärkeren Fernröhren nicht entziehen wird. Hier folgt demnach: [Die Ephemeride von Febr.\ 4 bis Aug.\ 9. 1803, welche AR und Decl. so wie Lichtstärke in der bisher angewandten Form enthalten.]

In der dritten Columne ist zur Einheit diejenige Lichtstärke angenommen, welche der Planet in der Entfernung 1 von der Sonne und Erde haben würde. Nach diesem Massstabe war sie 1802
\begin{center}\begingroup\fontsize{8.8}{11}\selectfont\setlength{\tabcolsep}{2.5pt}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}llrr@{}}
1802&April&4 $\ .\ .$&$0.08997$\\
&Mai&16 $\ .\ .$&$0.04740$\\
&Aug.&10 $\ .\ .$&$0.01455$\\
&Sept.&21 $\ .\ .$&$0.01030$\\
\end{tabular}
&
\begin{tabular}[t]{@{}lllrr@{}}
[Handschrift:] Genauer $0.09019$ & 1801&Jan.&1 $\ .\ .$&$0.03637$\\
 & &Febr.&11 $\ .\ .$&$0.02409$\\
 & &Dec.&7 $\ .\ .$&$0.02494$\\
 & 1802&Febr.&26 $\ .\ .$&$0.05633$
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\par\medskip
\Needspace{12\baselineskip}
\pdfbookmark[1]{Gauss an Bode. 1803 März 3}{orig-bode18030303}
\begin{center}\large GAUSS AN BODE.\end{center}
\begin{center}\parbox{.87\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1806. S. 179—180. Berlin 1803.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{flushright}Braunschweig 1803 März 3.\end{flushright}

Die wichtige Nachricht von der so frühen Wiederauffindung des \textsc{Olbers}'schen Planeten zu Lilienthal werden Ew. — vermuthlich schon von Hrn.\ \textsc{Harding} selbst erhalten haben. So werden Sie wahrscheinlich auch schon im Besitz von Dr.\ \textsc{Olbers} Beobachtungen sein. Ich schmeichle mir, dass es Ihnen nicht unlieb sein wird, auch die Resultate davon näher zu erfahren. Das Wetter ist seit dem 23. Febr. hier sehr schlecht gewesen; der Mondschein kommt jetzt dazu. Die Beobachtungen werden also wol noch etwas unterbrochen bleiben.

\Needspace{12\baselineskip}
Hier ist die Vergleichung der \textsc{Olbers}'schen Beobachtung mit meinen V. Elementen, wonach die Ephemeride im Decemberheft der M.\ C. berechnet worden ist.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r|r|r}
& &\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{Unterschied R—B}\\
1803&\shortstack{Mittl. Zeit\\in Bremen}&AR.&Declin.&AR.&Declin.\\\hline
Febr.\ 21&$17^{\mathrm u}\ 6^{\mathrm m}\ 10^{\mathrm s}$&$272^{\circ}\ 58^{\prime}\ 47^{\prime\prime}$&$7^{\circ}\ 30^{\prime}\ 40^{\prime\prime}$&$+2^{\prime}\ 2^{\prime\prime}$&$-34^{\prime\prime}$\\
23&$15\ 24\ 36$&$273\ 31\ 14$&$7\ 45\ 4$&$+2\ 35$&$-57$
\end{tabular}\endgroup
\end{center}

Ich habe meiner Begierde nicht widerstehen können, hienach eine vorläufige Verbesserung der Elemente vorzunehmen; ich behalte mir vor bessere zu geben, sobald zahlreichere und schärfere Beobachtungen vorhanden sein werden. Ew. — werden aus der Vergleichung mit den V. [S.\ 233 d.\ B.] sehen dass der Unterschied nur sehr gering ist:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{240}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\quad STÖRUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 235}}\par\nobreak\medskip
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
Epoche 1803 in Seeberg. Meridian $\ .\ .$&$221^{\circ}\ 28^{\prime}\ 54^{\prime\prime}0$\\
Jährliche trop. Bewegung (365 T.) $\ .\ .$&$78\ 0\ 36.9$\\
Tägliche $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}416$\\
Sonnenferne 1803 siderisch ruhend $\ .$&$301^{\circ}\ 24^{\prime}\ 13^{\prime\prime}$\\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Knoten $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$172^{\circ}\ 28^{\prime}\ 8^{\prime\prime}$\\
Excentricität $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.245619$\\
Logarithmus der halben grossen Axe&$0.4426160$\\
Neigung der Bahn $\ .\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 38^{\prime}\ 20^{\prime\prime}$
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}

Diese Elemente stellen die Beobachtung folgendermassen dar:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r|r}
&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{Unterschied R—B}\\
1803&AR.&Declin.&AR.&Declin.\\\hline
Febr.\ 21&$272^{\circ}\ 56^{\prime}\ 25^{\prime\prime}0$&$7^{\circ}\ 31^{\prime}\ 29^{\prime\prime}8$&$-20^{\prime\prime}0$&$+15^{\prime\prime}8$\\
23&$273\ 28\ 46.8$&$7\ 45\ 52.3$&$+7.8$&$-7.7$
\end{tabular}\endgroup
\end{center}
Man wird demnach den Planeten in diesem Jahre immer mit aller zu verlangenden Leichtigkeit finden können.

Hoffentlich wird auch die $\Ceres$ nun bald aufgefunden werden. Die Auffindung derselben wird diesmal wegen ihres niedrigen Standes am südlichen Himmel wol in Italien und Frankreich früher gelingen als bei uns.

\par\medskip
\Needspace{13\baselineskip}
\pdfbookmark[1]{Tafeln für die Störungen der Ceres. 1803 März}{orig-ceresstoerungen180303}
\begin{center}\large TAFELN FÜR DIE STÖRUNGEN DER CERES.\end{center}
\begin{center}\parbox{.87\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band VII. S. 259—262. 1803 März.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{center}\textsc{Gauss an von Zach.}\end{center}
\begin{flushright}Braunschweig, den 26. December 1802.\end{flushright}

Vor einiger Zeit schrieb ich Ihnen, dass ich auf eine Abkürzung der Tafeln für die Störungen der \textit{Ceres} gedacht habe und Ihnen davon eine Probe künftig vorlegen wolle. (Mon. Corr. VI. B. S.\ 498) [230 d.\ B.] Ich habe jetzt die Ehre, mich darüber näher zu erklären, und Ihnen nicht eine Probe, sondern eine Tafel \textit{in extenso} zu übersenden.

Die Anzahl der Gleichungen ist schon jetzt, da ich mich noch auf die Störungen durch Jupiter und auf die ersten Potenzen der Excentricitäten eingeschränkt habe, so ansehnlich, dass es äusserst beschwerlich sein würde, ihre numerischen Werthe für eine grosse Anzahl von Örtern ohne Tafeln aus den Formeln selbst zu berechnen. Aber auch mit Tafeln, nach der gewöhnlichen Art eingerichtet, ist die Arbeit wahrlich beschwerlich. Für \textit{alle} Gleichungen, die im November-Heft 1802 der M.\ C. [228 d.\ B.] abgedruckt sind, würden \textit{vierzig} Tafeln nöthig sein, und noch fast \textit{dreissig}, wenn man die kleinern Gleichungen, die einzeln unter $2^{\prime\prime}$ betragen, weglässt. So viele Argumente zu bilden, in so viele Tafeln einzugehen, und so viele Additionen zu machen, erfordert noch immer viel Geduld, wenn es oft kommt.
Ich habe daher diese Tafeln auf eine geschmeidigere Art abzukürzen gesucht. Die \textit{acht} ersten Gleichungen \textit{für die Länge} (wo beiläufig gesagt, der erste Coëfficient S.\ 495 [228] anstatt $230^{\prime\prime}00$, $231^{\prime\prime}00$ sein muss), kommen von selbst in \textit{eine} Tafel, deren Argument $\Ceres-\Jupiter$ ist. Aber die vierzehn übrigen würden eben so viele Tafeln erfordern. Man könnte sie in eine Tafel mit doppelten Eingängen bringen: die würde aber so weitläuftig, mühsam zu berechnen und beschwerlich zu gebrauchen sein, dass daran nicht zu denken ist. Ich habe daher folgendes Verfahren gewählt:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{241}%
\makebox[12mm][l]{{\large\bfseries 236}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES\quad STÖRUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Bezeichne ich Kürze halber $\Ceres-\Jupiter$ mit $D$, so sieht man bei einiger Aufmerksamkeit, dass jede dieser vierzehn Gleichungen sich unter die Form
\[
a\sin(iD-\Ceres-A)=a\sin(iD-A)\cos\Ceres-a\cos(iD-A)\sin\Ceres
\]
bringen lässt, wo $i$ positive und negative ganze Zahlen vorstellt. Die Summe aller Gleichungen wird also durch $P\cos\Ceres-Q\sin\Ceres$ ausgedrückt werden, wo $P$ und $Q$ Functionen von $D$ sind. Macht man
\[
\frac PQ=\operatorname{tang}\varphi,\quad
\frac P{\sin\varphi}=\frac Q{\cos\varphi}=R,
\]
so sind also auch $R$ und $\varphi$ blos von $D$ abhängig, und die Summe aller vierzehn Gleichungen
\[
=R\sin(\varphi-\Ceres)
\]
Man kann also in einer Tafel, deren Argument $D$ ist, für alle Werthe von $D$ die entsprechenden Werthe von $R$ und $\varphi$ ansetzen, und findet dadurch vermittelst einer sehr leichten Rechnung sogleich den Inbegriff aller jener Gleichungen. Ich habe indess vorgezogen, nicht $\varphi$ sondern $\varphi-2D$ anzusetzen, weil dieser Winkel sich nicht so stark ändert als $\varphi$, und innerhalb gewisser Gränzen nur periodische Oscillationen macht, während dass $D$ alle Werthe von $0$ bis $360^{\circ}$ durchläuft, da hingegen $\varphi$ unterdess zwei Umläufe machen würde. Dieses $\varphi-2D$ ist das, was in der dritten Tafel mit $B$ bezeichnet ist, so wie obiges $R$ mit $A$. Auf diese Weise ist also der Inbegriff aller von der einfachen Excentricität abhängigen Gleichungen der Länge
\[
A\sin(B+2D-\Ceres)=A\sin(B+\Ceres-2\Jupiter)
\]

Auf ähnliche Weise sind die von der Excentricität unabhängigen Gleichungen des Radius Vector in der Tafel II enthalten, und die von den einfachen Excentricitäten abhängigen in der Tafel IV unter die Form $A\sin(B+2\Ceres-3\Jupiter)$ gebracht; endlich unter dieselbe Form in Tafel V alle im November-Heft [S.\ 229 d.\ B.] aufgeführten Gleichungen der Breite.

Auf diese Art haben wir also nur fünf Tafeln, wobei freilich etwas trigonometrische Rechnung erforderlich ist, die aber mir wenigstens weit bequemer fällt, als wenn ich die einzelnen hier zusammengefassten Gleichungen alle aus besondern Tafeln nehmen müsste. Auch liessen sich dabei mit Vortheil noch einige Abänderungen treffen, wenn man z.\ B. statt $A$ gleich $\log A$ ansetzte, \textit{oder auch auf andere Weise}. Dieses will ich mir aber auf die Zukunft ersparen, da überhaupt diese Tafeln nur so lange dienen sollen, bis mit künftigen Beobachtungen die Elemente noch ferner berichtigt und die Störungen danach genauer und vollständiger berechnet sein werden. Vor der Hand denke ich, dass mir diese Tafeln, besonders bei der Berechnung der Beobachtungen des künftigen Jahres gute Dienste leisten sollen.

\Needspace{7\baselineskip}
\begin{center}\textit{Anmerkungen.}\end{center}
1.\quad $\Ceres$ und $\Jupiter$ bedeuten die mittlern heliocentrischen Längen der Ceres und des Jupiter.

2.\quad Die Störungen des Radius Vector sind in Million-Theilen des Halb\-messers der Erdbahn ausgedrückt.

3.\quad Bei den Störungen der Breite, und bei den zweiten Theilen der Störungen der Länge und des Radius Vector ist $A$ als positiv anzusehen, und bei dem Sinus von $B+\Ceres-2\Jupiter$ und $B+2\Ceres-3\Jupiter$ das Zeichen gehörig zu beobachten.

4.\quad Bei der Breite nimmt man $B$ aus der ersten Columne für die ersten sechs Zeichen des Arguments oder beim Niedersteigen; aus der dritten Columne hingegen in den sechs letzten Zeichen oder beim Aufsteigen; $A$ ist beiden gemeinschaftlich. Die Anordnung der Tafel zeigt dies schon von selbst.

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\ifdefined\GaussVICeresFrameBox\else\newsavebox{\GaussVICeresFrameBox}\fi
\ifcsname GaussVICeresFrame\endcsname\expandafter\renewenvironment\else\expandafter\newenvironment\fi{GaussVICeresFrame}[1]{%
  \par\noindent
  \begin{lrbox}{\GaussVICeresFrameBox}%
  \begin{minipage}{\dimexpr\linewidth-20pt\relax}%
  \centering
  \vspace*{8pt}
  {\small\bfseries STÖRUNGEN DER CERES DURCH JUPITER.\par}
  \medskip
  \rule{#1\linewidth}{.4pt}\par
  \medskip
}{%
  \par\vspace*{10pt}%
  \end{minipage}%
  \end{lrbox}%
  {\setlength{\fboxrule}{1.8pt}\setlength{\fboxsep}{1.2pt}%
  \makebox[\linewidth][c]{\fbox{%
    \setlength{\fboxrule}{.4pt}\setlength{\fboxsep}{6pt}%
    \fbox{\usebox{\GaussVICeresFrameBox}}}}}%
  \par
}
\GaussNewcommand{\GaussVICeresRule}{\hskip\tabcolsep\vrule width .7pt\hskip\tabcolsep}
\GaussNewcommand{\GaussVICeresInstruction}[1]{%
  \par\smallskip
  \rule{.91\linewidth}{.35pt}\par
  \smallskip
  {\small #1\par}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{242}%
\makebox[\linewidth][r]{{\large\bfseries 237}}\par\nobreak\smallskip
\begin{GaussVICeresFrame}{.95}
\par
\end{GaussVICeresFrame}
\GaussVIGathering{VI.}{35}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{243}%
\makebox[\linewidth][l]{{\large\bfseries 238}}\par\nobreak\smallskip
\begin{GaussVICeresFrame}{.92}
Tafel II.\enspace Für den zweiten Theil der Störung der \textit{Länge}.\par Argumentum $\Ceres-\Jupiter$.\par\medskip
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{.68pt}\GaussNewcommand{\arraystretch}{1.08}
%
\par}
\GaussVICeresInstruction{Diesen zweiten Theil erhält man, wenn man $A$ durch $\sin(B+\Ceres-2\Jupiter)$ multiplicirt.}
\end{GaussVICeresFrame}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{244}%
\makebox[\linewidth][r]{{\large\bfseries 239}}\par\nobreak\smallskip
\begin{GaussVICeresFrame}{.92}
Tafel II.\enspace Für den zweiten Theil der Störung der \textit{Länge}.\par Argumentum $\Ceres-\Jupiter$.\par\medskip
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.08}
%
\par}
\GaussVICeresInstruction{Diesen zweiten Theil erhält man, wenn man $A$ durch $\sin(B+\Ceres-2\Jupiter)$ multiplicirt.}
\end{GaussVICeresFrame}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{245}%
\makebox[\linewidth][l]{{\large\bfseries 240}}\par\nobreak\smallskip
\begin{GaussVICeresFrame}{.92}
Tafel IV.\enspace Für den zweiten Theil der Störung des \textit{Radius Vector}.\par Argumentum $\Ceres-\Jupiter$.\par\medskip
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.08}
%
\par}
\GaussVICeresInstruction{Diesen zweiten Theil erhält man, wenn man $A$ mit $\sin(B+2\Ceres-3\Jupiter)$ multiplicirt.}
\end{GaussVICeresFrame}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{246}%
\makebox[\linewidth][r]{{\large\bfseries 241}}\par\nobreak\smallskip
\begin{GaussVICeresFrame}{.92}
Tafel IV.\enspace Für den zweiten Theil der Störung des \textit{Radius Vector}.\par Argumentum $\Ceres-\Jupiter$.\par\medskip
{\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.08}
%
\par}
\GaussVICeresInstruction{Diesen zweiten Theil erhält man, wenn man $A$ durch $\sin(B+2\Ceres-3\Jupiter)$ multiplicirt.}
\end{GaussVICeresFrame}
\GaussVIGathering{VI.}{36}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{247}%
\makebox[\linewidth][l]{{\large\bfseries 242}}\par\nobreak\smallskip
\begin{GaussVICeresFrame}{.82}
Tafel V.\enspace Für die Störung der \textit{Breite}.\par Argumentum $\Ceres-\Jupiter$.\par\medskip
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.3pt}\GaussNewcommand{\arraystretch}{1.08}
\par}
\GaussVICeresInstruction{Diese Störung ist $A\sin(B+2\Ceres-3\Jupiter)$.}
\end{GaussVICeresFrame}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{248}%
\makebox[\linewidth][r]{{\large\bfseries 243}}\par\nobreak\smallskip
\begin{GaussVICeresFrame}{.82}
Tafel V.\enspace Für die Störung der \textit{Breite}.\par Argumentum $\Ceres-\Jupiter$.\par\medskip
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.3pt}\GaussNewcommand{\arraystretch}{1.08}
%
\par}
\GaussVICeresInstruction{Diese Störung ist $A\sin(B+2\Ceres-3\Jupiter)$.}
\end{GaussVICeresFrame}

\clearpage
\endgroup

\GaussNewcommand{\JunoSymbol}{\Juno}
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{249}%
\makebox[12mm][l]{{\large\bfseries 244}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad ELEMENTE VI.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\large PALLAS.\end{center}
\begin{center}\parbox{.92\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band VII. S. 369—375. S. 466—469. 1803 April u. Mai.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

[Das April-Heft gibt den Inhalt des Briefes an \textsc{Bode} vom 3.\ März V.\ oben S.\ 233. Das Mai-Heft enthält noch folgende Stelle:]

— — — Diese Beobachtungen [des Dr.\ \textsc{Olbers}] stimmen noch vortrefflich mit den VI.\ Elementen der Bahn des Dr.\ \textsc{Gauss}; hier ist die Vergleichung:

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{lrl}
\multicolumn{3}{l}{1803 März 4. $17^u\,11^m\,41^s$ m. Z. Br.} \\
Berechn. AR. $\Pallas$ & $275^{\circ}\,52^{\prime}\,35^{\prime\prime}9$ & Unterschied. R—B, $-2^{\prime\prime}1$ \\
Berechn. Decl. $\Pallas$ & $8\ 58\ 18.1$ & Unterschied. R—B, $-4.9$ \\
\end{tabular}\endgroup
\end{center}

Da der Fehler der vorhergehenden V.\ Elemente so klein und ausserdem immer hinreichend genau bekannt ist, so wird die in unserm December-Hefte gegebene Ephemeride in ihrer ganzen Dauer zur Auffindung vollkommen hinreichen. Die gerade Aufsteigung darin ist jetzt $2\tfrac{1}{2}$ Min.\ zu gross und wird am 9.\ August $4^{\prime}\,6^{\prime\prime}$ zu gross werden, in so fern man sich auf die fortwährende Übereinstimmung der neuen Element verlassen kann. — — — Dr.\ \textsc{Gauss} hat indessen [in der von ihm bisher angeordneten Form] die Ephemeride der \emph{Pallas} nach den neuen VI.\ Elementen [von Aug.\ 9] bis zum 23.\ Oct.\ 1803 fortgesetzt; länger wird man sie wol nicht verfolgen können, da sie schon den 18.\ Septemb.\ lichtschwächer zu werden anfängt, als sie bei ihrer Wiederentdeckung war.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\medskip
\Needspace{24\baselineskip}
\begin{center}\large PALLAS.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band VII. S. 556—560. 1803 Juni.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak

Dr.\ \textsc{Gauss} fährt unermüdet fort, die \textsc{Olbers}'schen Beobachtungen der \emph{Pallas} mit seinen VI.\ Elementen zu vergleichen; hier das Resultat der Observationen vom 16.\ März bis zum 13.\ April, woraus man mit Vergnügen ersehen wird, dass jene Elemente noch fortdauernd gut übereinstimmen, und dass die Unterschiede kaum grösser sind, als die bei den Beobachtungen selbst vorauszusetzenden Ungewissheiten, besonders in den Abweichungen, welche vom Dr.\ \textsc{Olbers} selbst als sehr unsicher angegeben werden:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
1803 & \shortstack{Mittlere Zeit\\in\\Bremen} & \shortstack{Berechnete\\gerade Aufsteig.\\der Pallas} & \shortstack{Berechnete\\Abweichung der\\Pallas nördlich} & \shortstack{Unterschied\\in AR.\\R—B} & \shortstack{in Declin.\\R—B} \\ \hline
März 16 & $14^u\,10^m\,28^s$ & $278^{\circ}\,37^{\prime}\,10^{\prime\prime}1$ & $10^{\circ}\,43^{\prime}\,18^{\prime\prime}7$ & $-5^{\prime\prime}9$ & $+57^{\prime\prime}7$ \\
21 & $13\,40\,47$ & $279\,37\,19.0$ & $11\,30\,22.1$ & $+14.0$ & $+19.1$ \\
22 & $13\,14\,22$ & $279\,48\,30.2$ & $11\,39\,49.6$ & $+20.2$ & $+64.6$ \\
24 & $13\,2\,12$ & $280\,10\,29.9$ & $11\,59\,11.0$ & $+4.9$ & $+28.0$ \\
31 & $13\,24\,25$ & $281\,20\,15.1$ & $13\,8\,54.8$ & $-2.9$ & $+4.8$ \\
April 11 & $12\,10\,9$ & $282\,43\,33.5$ & $15\,0\,59.4$ & $-16.5$ & $+9.4$ \\
12 & $12\,12\,18$ & $282\,49\,32.1$ & $15\,11\,21.3$ & $-11.9$ & $+4.3$ \\
13 & $12\,13\,41$ & $282\,55\,13.0$ & $15\,21\,42.8$ & $-2.0$ & $+24.8$ \\
\end{tabular}\endgroup
\end{center}

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{250}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\quad ELEMENTE IX.\par}%
\makebox[12mm][r]{{\large\bfseries 245}}\par\nobreak\medskip
\begin{center}\large PALLAS.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band VIII. S. 90—93. 1803 Juli.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak
{\rightskip=0pt plus 1em
Dr. \textsc{Gauss} hat die Vergleichung seiner VI. Elemente mit den \textsc{Olbers}'schen Beobachtungen fortgesetzt, und folgende Übereinstimmung erhalten:\par}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
1803 & \shortstack{Mittlere Zeit\\in\\Bremen} & \shortstack{Berechnete\\AR.\\der Pallas} & \shortstack{Berechnete\\Declination\\der Pallas} & \shortstack{Unterschied\\in AR.\\R—B} & \shortstack{in Declin.\\R—B} \\ \hline
April 15 & $12^u\,3^m\,34^s$ & $283^{\circ}\,5^{\prime}\,39^{\prime\prime}9$ & $15^{\circ}\,42^{\prime}\,20^{\prime\prime}3$ & $-\,1^{\prime\prime}1$ & $+\,9^{\prime\prime}3$ \\
20 & $12\,55\,28$ & $283\,26\,47.3$ & $16\,34\,18.4$ & $-\,8.7$ & $-\,32.6$ \\
24 & $11\,50\,56$ & $283\,38\,3.9$ & $17\,14\,30.4$ & $+\,20.9$ & $-\,16.6$ \\
25 & $12\,16\,41$ & $283\,40\,0.6$ & $17\,25\,0.7$ & $+\,15.6$ & $-\,30.3$ \\
Mai 11 & $11\,22\,17$ & $283\,29\,40.1$ & $19\,57\,28.6$ & $-\,12.9$ & $+\,26.6$ \\
12 & $11\,50\,10$ & $283\,26\,14.9$ & $20\,6\,23.9$ & $-\,15.1$ & $+\,19.9$ \\
20 & $11\,38\,40$ & $282\,48\,3.6$ & $21\,11\,25.3$ & $+\,4.6$ & $+\,4.3$ \\
31 & $10\,57\,47$ & $281\,24\,52.3$ & $22\,22\,35.8$ & $+\,2.3$ & $-\,10.2$ \\
Juni 1 & $10\,52\,5$ & $281\,15\,44.6$ & $22\,27\,49.1$ & $-\,8.4$ & $-\,8.9$ \\
1 & $11\,9\,33$ & $281\,15\,37.9$ & $22\,27\,52.9$ & $-\,1.3$ & $-\,13.1$ \\
\end{tabular}\endgroup
\end{center}

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\medskip
\Needspace{11\baselineskip}
\begin{center}\large CERES.\end{center}
\begin{center}\parbox{.94\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. B. VIII. S. 288—291 u. S. 369—371. 1803 Sept. u. Oct.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak
Dr. \textsc{Gauss} untersuchte indessen die, aus den Bremer und den drei im Julius-Stück S. 94 angegebenen Palermer Beobachtungen hervorgehende Correction seiner letzten (VIII) Elemente. Eine nur leichte Veränderung ist hinreichend gewesen, diese neuen Beobachtungen mit den alten zu vereinigen. Nur den Knoten musste er 3 Min. weiter rücken, als für die Beobachtungen in Palermo von 1801. Hoffentlich wird sich dies künftig bei vollständigerer Rechnung der Störungen rechtfertigen lassen. Hier sind indessen diese neuen (IX) Elemente.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche für Seeberg 1803 . . . . . . . . . . . . & $233^{\circ}\ 36^{\prime}\ 3^{\prime\prime}1$ \\
Tropische Bewegung in 365 Tagen . . . . . . . . . & $78\ 8\ 7.2$ \\
Tropische Bewegung in einem Tage . . . . . . . . & $770^{\prime\prime}650$ \\
Logarithmus der halben grossen Axe . . . . . . . . & $0.4421516$ \\
Sonnenferne 1803 . . . . . . . . . . . . . . . & $326^{\circ}\ 33^{\prime}\ 18^{\prime\prime}$ \\
Knoten 1803 . . . . . . . . . . . . . . . . . & $80\ 58\ 22$ \\
Excentricität . . . . . . . . . . . . . . . . & $0.0788941$ \\
Neigung . . . . . . . . . . . . . . . . . . & $10^{\circ}\ 37^{\prime}\ 54^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}
\fancypagestyle{gaussVIGatheringThirtySeven}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{\hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{37}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGatheringThirtySeven}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{251}%
\makebox[12mm][l]{{\large\bfseries 246}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad ELEMENTE VII.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Diese Elemente stimmen mit den erwähnten drei \textsc{Piazzi}'schen Beobachtungen so:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
1803 & \shortstack{Mittlere Zeit\\in Palermo} & \shortstack{Berechnete\\AR. der $\Ceres$} & \shortstack{Abweich der $\Ceres$} & \shortstack{Unterschied R—B\\in AR.} & \shortstack{in Decl.} \\ \hline
Mai 12 & $15^u\,53^m\,37^s7$ & $288^{\circ}\,19^{\prime}\,17^{\prime\prime}9$ & $24^{\circ}\,36^{\prime}\,22^{\prime\prime}0$ & $+\,2^{\prime\prime}9$ & $+\,9^{\prime\prime}0$ \\
--- 13 & $15\,49\,41.3$ & $288\,18\,57.3$ & $24\,39\,57.2$ & $-\,10.2$ & $-\,4.2$ \\
--- 14 & $15\,45\,41.9$ & $288\,18\,13.1$ & $24\,43\,36.7$ & $-\,1.9$ & $+\,5.6$ \\
\end{tabular}\endgroup
\end{center}

[Das October-Heft enthält die nach den IX. Elementen von \textsc{Gauss} berechnete Ephemeride von 1804 April 30. bis 1805 Januar 19 mit dreitägigen Zwischenräumen für Mitternacht in Seeberg, die Gerade Aufsteigung und Abweichung auf Minuten genau, die Lichtstärke in fünf Decimalstellen und auch die mittlere Zeit des Durchganges durch den Meridian.]

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\medskip
\Needspace{10\baselineskip}
\begin{center}\large CERES UND PALLAS.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band IX. S. 246—250. 1804. März.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
Wir haben schon im October-Hefte vorigen Jahrs S. 370 eine von Dr. \textsc{Gauss} nach seinen zum neuntenmal verbesserten Elementen der \emph{Ceres}-Bahn berechnete Ephemeride des geocentrischen Laufes dieses Planeten für das Jahr 1804 mitgetheilt und im December-Hefte S. 535 eine Karte dieses Laufes von dem Inspector \textsc{Harding} in Lilienthal versprochen. Diese Karte folgt nunmehr mit gegenwärtigem Hefte.

{\rightskip=0pt plus 1em
Dr. \textsc{Gauss} hat seitdem die Elemente der \emph{Pallas}-Bahn nach den spätesten Beobachtungen noch einmal corrigirt, und nach diesen zum VII. mal verbesserten Bestandtheilen dieser Bahn die nachstehende Ephemeride berechnet, welcher wir gleichfalls eine vom Inspector \textsc{Harding} entworfene Karte des geocentrischen Laufes dieses Planeten nachfolgen lassen werden. [Die Ephemeride geht von 1804 April 30 bis 1805 Januar 19 und gibt in der bisher angewandten Form Gerade Aufsteigung, Abweichung und Entfernung von der Erde und Lichtstärke.]\par}

An einigen Stellen ist der Unterschied von der vom Prof. \textsc{Bode} in dem Berl. Astr. J. B. 1806 S. 91 gelieferten Ephemeride beträchtlich. Die Beobachtungen der \emph{Pallas} werden in diesem Jahre nun schon wieder etwas leichter sein, als im vorigen. Die grösste Lichtstärke vom 20. Juni vor. J. erreicht sie in diesem Jahre am 23. Juli und wird am 7. Sept. noch mehr als $\frac{1}{4}$ heller, wozu noch die völlige Dunkelheit der Nächte und der Umstand kommt, dass der \emph{Pegasus} und \emph{Wassermann} nicht so sternreich sind, als die Gegend, worin der Planet sich voriges Jahr aufhielt. Die Lichtstärke, bei der er voriges Jahr zuerst aufgefunden wurde, erreichte er diesesmal schon am 5. Juni und am 18. Mai die vom 10. October 1803, bei der Dr. \textsc{Olbers} ihn zum letztenmal beobachtete.

Die neuesten und VII. Elemente, nach welchen Dr. \textsc{Gauss} obige Ephemeride der \emph{Pallas}-Bahn berechnet hat, sind folgende:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
Epoche (Seeberg) 1803 . . . . . . & $221^{\circ}\ 29^{\prime}\ 32^{\prime\prime}0$ \\
tägliche tropische Bewegung . . . & $770^{\prime\prime}0446$ \\
jährliche tropische Bewegung . . . & $78^{\circ}\ 4^{\prime}\ 26^{\prime\prime}3$ \\
Sonnenferne 1803 . . . . . . . & $301\ 17\ 34.4$ \\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Excentricität . . . . . . . . . & $0.2457396$ \\
Logarithmus der halben grossen Axe  & $0.4423790$ \\
Aufsteig. Knoten 1803 . . . . . . & $172^{\circ}\ 28^{\prime}\ 13^{\prime\prime}7$ \\
Neigung der Bahn . . . . . . . & $34\ 38\ 1.1$ \\
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi\endgroup
\end{center}
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{252}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\enspace 1804.\par}%
\makebox[12mm][r]{{\large\bfseries 247}}\par\nobreak\medskip
\par\indent So wie wir im letzten December-Hefte S. 536 ein kleines Verzeichniss derjenigen Sterne, welche sich auf dem Wege der \emph{Ceres} oder in ihrer Nähe befinden werden, aus \textsc{Piazzi}'s grossem Stern-Verzeichniss mitgetheilt haben, eben so geben wir auch hier einen kleinen Auszug derjenigen Sterne aus diesem Verzeichniss, welche mit der \emph{Pallas} sehr nahe zusammenkommen, und mit ihr verglichen werden können.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\bigskip
\Needspace{11\baselineskip}
\begin{center}
\large NEUER COMET.
\end{center}

\begin{center}
\parbox{.74\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band IX. S. 432—435. 1804 Mai.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Der von Dr. \textsc{Olbers} den 12. März entdeckte neue Comet wurde auch zu Marseille, auf der Sternwarte der Marine, den 7. März von \textsc{Pons} entdeckt. Den 10. März entdeckte ihn auch der Astronom der Pariser National-Sternwarte \textsc{Bouvard}, und fand um $15^u\ 57^m$ m. Z. dessen gerade Aufsteigung $220^{\circ}\ 4^{\prime}$, dessen südliche Abweichung $1^{\circ}\ 41^{\prime}$; den 11. März um $15^u\ 39^m$ m. Z, gerade Aufsteigung $220^{\circ}\ 10^{\prime}$, nördl. Abweichung $2^{\circ}\ 44^{\prime}$; den 29. März um $9^u$ m. Z., gerade Aufsteig. $218^{\circ}\ 40^{\prime}$, nördl. Abweichung $46^{\circ}\ 37^{\prime}$.

Auch \textsc{Messier} verfolgte diesen Cometen in Paris, und beobachtete den 17. März um $11^u\ 34^m\ 18^s$ w. Z. gerade Aufsteigung $220^{\circ}\ 29^{\prime}\ 45^{\prime\prime}$, nördl. Abweichung $26^{\circ}\ 18^{\prime}\ 24^{\prime\prime}$.

\Needspace{18\baselineskip}
Dr. \textsc{Olbers} beobachtete diesen Cometen zehn Tage bis zum 1. April. Aus diesen Beobachtungen hat Dr. \textsc{Gauss} folgende parabolische Elemente seiner Bahn herausgebracht:

\begin{center}
\begingroup\fontsize{8.5}{10.5}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrl@{}}
Zeit der Sonnennähe 1804 Febr. 13. . . . . . & $14^u\ 49^m\ 51^s$ & m. Seeb. Z. \\
Logarithmus des Abstandes . . . . . . . . & $0.0298575$ & \\
Länge der Sonnennähe . . . . . . . . . . & $148^{\circ}\ 44^{\prime}\ 51^{\prime\prime}$ &
\smash{\raisebox{-.55\baselineskip}{\(\left.\begin{array}{l}\vphantom{a}\\\vphantom{a}\end{array}\right\}\)}}\enspace beide vom mittl. \\
Länge des aufsteigenden Knotens . . . . . . & $176\ 47\ 58$ & \phantom{\}}\enspace Aequinoctium gezählt \\
Neigung der Bahn . . . . . . . . . . . & $56\ 28\ 40$ & \\
Bewegung . . . . . . . . . . . . . . & rechtläufig. & \\
\end{tabular}\endgroup
\end{center}

\Needspace{17\baselineskip}
\par\indent Nach diesen Elementen steht die Vergleichung mit den sämmtlichen \textsc{Olbers}'schen Beobachtungen folgendermassen:

\begin{center}
\begingroup\fontsize{8.2}{10.2}\selectfont\setlength{\tabcolsep}{1.5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l||l@{}}
\begin{tabular}{@{}r|r|r|r@{}}
 & & \multicolumn{2}{c@{}}{\shortstack{Unterschied der Rech-\\nung und Beobachtung}} \\
1804 & \shortstack{Mittl. Zeit\\Bremen} & in AR. & in Decl. \\ \hline
März 12 & $12^u\,56^m\,13^s$ & $+9^{\prime\prime}$ & $0^{\prime\prime}$ \\
13 & $11\,40\,43$ & $-19$ & $-7$ \\
14 & $12\,22\,26$ & $+22$ & $+92$ \\
15 & $8\,54\,41$ & $-31$ & $-79$ \\
20 & $9\,22\,52$ & $-247 ::$ & $+121 ::$ \\
\end{tabular} &
\begin{tabular}{@{}r|r|r|r@{}}
 & & \multicolumn{2}{c@{}}{\shortstack{Unterschied der Rech-\\nung und Beobachtung}} \\
1802 & \shortstack{Mittl. Zeit\\Bremen} & in AR. & in Decl. \\ \hline
März 22 & $8^u\,59^m\,13^s$ & $-143^{\prime\prime}$ & $+85^{\prime\prime}$ \\
27 & $8\,59\,43$ & $-55$ & $-152$ \\
28 & $8\,28\,2$ & $-27$ & $+32$ \\
29 & $8\,45\,41$ & $-26$ & $+33$ \\
April 1 & $9\,1\,52$ & $+28$ & $-1$ \\
\end{tabular}\\
\end{tabular}\endgroup
\end{center}

\noindent wo die Fehler besonders in der Declination so irregulair laufen, dass man sie füglich grossentheils den Beobachtungen zuschreiben kann. Die Beobachtung vom 20. März wird von Dr. \textsc{Olbers} selbst als ganz zweifelhaft angegeben.

\par\indent Bei dieser Vergleichung hat Dr. \textsc{Gauss} sowol auf. Nutation und Aberration als auf die Parallaxe Rücksicht genommen; letztere ist besonders bei den ersten Beobachtungen, wo der Abstand des Come-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{253}%
\makebox[12mm][l]{{\large\bfseries 248}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace BEOBACHTUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent ten von der Erde nur ein Viertel der Entfernung der Sonne war, nicht ganz unerheblich; er hat sie daher um so lieber mit in Betrachtung gezogen, da die Arbeit dadurch fast gar nicht vergrössert wird.
Er hat sich nemlich bei diesen Rechnungen des Verfahrens, welches in dem im gegenwärtigen Hefte S. 385 [S. 94 d. B.] abgedruckten vortrefflichen Aufsatze erklärt worden, bedient, und für die Constanten $A$, $B$, $C$, $a$, $b$, $c$ folgende Werthe zur unmittelbaren Berechnung der geraden Aufsteigung und Declination gefunden:
\[
A = 268^{\circ}\ 14^{\prime}\ 21^{\prime\prime}, \quad B = 176^{\circ}\ 29^{\prime}\ 48^{\prime\prime}, \quad C = 2^{\circ}\ 19^{\prime}\ 58^{\prime\prime}
\]
\[
a = 87\ \ 19\ \ 38, \quad b = 56\ \ 56\ \ 7, \quad c = 33\ \ 12\ \ 3
\]

\Needspace{22\baselineskip}
\indent Die \emph{Constanten} beziehen sich schon auf den wahren Aequator, und schliessen also die während einer so kurzen Zeit als unveränderlich anzusehende Nutation mit ein; ist also $v$ die wahre Anomalie des Cometen, so werden die Coordinaten $x$, $y$, $z$ sogleich durch folgende höchst einfache Formeln gefunden:

\[
\begin{aligned}
x &= \frac{\alpha \sin(v + 240^{\circ}\ 11^{\prime}\ 14^{\prime\prime})}{\cos\frac{1}{2}v^2}, \\[5pt]
y &= \frac{\varbeta \sin(v + 148^{\circ}\ 26^{\prime}\ 41^{\prime\prime})}{\cos\frac{1}{2}v^2}, \\[5pt]
z &= \frac{\gamma \sin(v + 334^{\circ}\ 16^{\prime}\ 51^{\prime\prime})}{\cos\frac{1}{2}v^2}
\end{aligned}
\]

\noindent und wo

\[
\log\alpha = 0.029384, \quad \log \varbeta = 9.953130, \quad \log \gamma = 9.768302
\]

\indent Die Grössen $\alpha$, $\varbeta$, $\gamma$ sind hier nemlich die Producte aus dem Abstande im Perihelium mit dem Sinus von $a$, $b$, $c$; und die Winkel $240^{\circ}\ 11^{\prime}\ 14^{\prime\prime}$ u.\,s.\,w. gleich den Winkeln $A$, $B$, $C$ weniger der Entfernung des Knotens von der Sonnennähe $=\,28^{\circ}\ 3^{\prime}\ 7^{\prime\prime}$. — — —

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\bigskip
\Needspace{22\baselineskip}
\begin{center}
\large GAUSS AN BODE.
\end{center}

\begin{center}
\parbox{.79\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1808. S. 187—190. Berlin 1808.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Braunschweig 1804 Sept. 30.
\end{flushright}

\par\indent Ew. --- nehme ich mir die Freiheit hier meine sämmtlichen bisherigen Beobachtungen der Juno vorzulegen. Ich habe sie, zwar nur am Kreismikrometer, aber mit möglichster Sorgfalt angestellt. Alle sind die Resultate aus sehr zahlreichen Vergleichungen theils mit Sternen aus \textsc{Piazzi}'s Catalog, theils mit solchen aus der Hist. Céleste, die ich nach diesem Catalog sorgfältig reducirt habe. Die 3 ersten ausgenommen, welche mit einem schlechtern Werkzeuge gemacht sind, wurden sie sämmtlich mit einem sehr guten \textsc{Short}'schen Spiegelteleskope angestellt.

\begin{center}
\begingroup\fontsize{8.1}{10.1}\selectfont\setlength{\tabcolsep}{1.2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l||l@{}}
\begin{tabular}{@{}r|rrr|rrr|rrr@{}}
 & \multicolumn{3}{c|}{} & \multicolumn{6}{c@{}}{Scheinbare} \\
1804 & \multicolumn{3}{c|}{Mittl. Zeit} & \multicolumn{3}{c|}{Gerade Aufst.} & \multicolumn{3}{c@{}}{Südl. Decl.} \\ \hline
Sept. 12 & $10^u$ & $35^m$ & $2^s$ & $0^{\circ}$ & $54^{\prime}$ & $31^{\prime\prime}$ & $1^{\circ}$ & $38^{\prime}$ & $15^{\prime\prime}$ \\
13 & $9$ & $41$ & $32$ &  & $45$ & $24$ &  & $50$ & $59$ \\
14 & $11$ & $38$ & $49$ &  & $35$ & $37$ & $2$ & $5$ & $1$ \\
15 & $10$ & $16$ & $17$ &  & $26$ & $53$ &  & $17$ & $35$ \\
16 & $10$ & $37$ & $4$ &  & $17$ & $17$ &  & $31$ & $20$ \\
17 & $11$ & $28$ & $59$ &  & $7$ & $23$ &  & $44$ & $29$ \\
\end{tabular} &
\begin{tabular}{@{}r|rrr|rrr|rrr@{}}
 & \multicolumn{3}{c|}{} & \multicolumn{6}{c@{}}{Scheinbare} \\
1804 & \multicolumn{3}{c|}{Mittl. Zeit} & \multicolumn{3}{c|}{Gerade Aufst.} & \multicolumn{3}{c@{}}{Südl. Decl.} \\ \hline
Sept. 18 & $11^u$ & $22^m$ & $16^s$ & $359^{\circ}$ & $57^{\prime}$ & $26^{\prime\prime}$ &  & $58^{\prime}$ & $3^{\prime\prime}$ \\
21 & $10$ & $24$ & $52$ &  & $28$ & $6$ & $3$ & $38$ & $0$ \\
24 & $10$ & $1$ & $2$ & $358$ & $57$ & $53$ & $4$ & $18$ & $6$ \\
25 & $8$ & $44$ & $25$ &  & $48$ & $12$ &  & $30$ & $44$ \\
27 & $10$ & $20$ & $29$ &  & $27$ & $20$ &  & $57$ & $47$ \\
28 & $8$ & $29$ & $4$ &  & $18$ & $20$ & $5$ & $10$ & $22$ \\
\end{tabular}\\
\end{tabular}\endgroup
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{254}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace ELEMENTE.\par}%
\makebox[12mm][r]{{\large\bfseries 249}}\par\nobreak\medskip
\par\indent Theils nach diesen Beobachtungen, theils nach denen unsers gemeinschaftlichen Freundes
Hr. Dr. \textsc{Olbers} und einigen des Frh. \textsc{von Zach} habe ich bereits eine erste Annäherung zu
den Elementen versucht, die ich die Ehre habe Ihnen hier mitzutheilen. Ich halte die
Planeten-Natur der Juno nunmehr bereits \emph{aus den Beobachtungen} für erwiesen und
schmeichle mir, dass auch die Elemente schon eine Idee von den genäherten Dimensionen
der Bahn zu geben zureichend sind,

\begin{center}
I\textsuperscript{te} Elemente der Juno-Bahn.
\end{center}

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche 1804. Sept. 5 $0^u$ M. Z. im Seeberger Meridian . & $20^{\circ}\ 38^{\prime}\ 56^{\prime\prime}$ \\
tägliche mittlere Bewegung . . . . . . . . . . & $779^{\prime\prime}80$ \\
Sonnenferne . . . . . . . . . . . . . . . . & $239^{\circ}\ 14^{\prime}\ 2^{\prime\prime}$ \\
Logar. der halben Axe . . . . . . . . . . . . . & $0.438682$ \\
Excentricität . . . . . . . . . . . . . . . & $0.287359$ \\
Aufsteigender Knoten . . . . . . . . . . . . . . & $171^{\circ}\ 15^{\prime}\ 35^{\prime\prime}$ \\
Neigung . . . . . . . . . . . . . . . . . . & $13\ 34\ 59$ \\
\end{tabular}\endgroup
\end{center}

Natürlich werden diese Elemente, da die bisherige Dauer der Beob. noch so kurz ist,
noch ansehnlicher Verbesserungen bedürfen, und namentlich ist die Ungewissheit bei der
mittl. Bewegung noch viel grösser als der kleine Unterschied von der mittl. Bewegung der
$\Ceres$ und $\Pallas$, daher es gar wol sein kann, dass alle 3 der Gleichheit noch viel näher kommen.

Um den entferntern Astronomen, denen etwa die Auffindung des Planeten noch nicht gelungen
ist, dieselbe nach meinem Vermögen zu erleichtern, habe ich nach obigen Elementen eine
kleine Ephemeride berechnet, die hoffentlich den Lauf desselben auf mehrere Wochen
hinreichend genau zur Auffindung darstellen wird.

\Needspace{27\baselineskip}
\begin{flushright}
Braunschweig 1804 November 12.
\end{flushright}

\par\indent Indem ich Ew. --- für die mir von Ihnen mitgetheilten Beobachtungen meinen
verbindlichsten Dank abstatte, fahre ich zugleich fort, Ihnen von den letzten
Resultaten meiner Untersuchungen über die Bahn der Juno Nachricht zu geben, obzwar
dieselben bereits vor 14 Tagen berechnet sind, und also bald einer neuen Verbesserung
fähig sein werden. Hier die

\begin{center}
III\textsuperscript{ten} Elemente der Juno.
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche 1805 im Mer. von Seeberg . . . . . . . . & $43^{\circ}\ 21^{\prime}\ 2^{\prime\prime}$ \\
Sonnenferne . . . . . . . . . . . . . . . . . & $233\ 56\ 6$ \\
Neigung . . . . . . . . . . . . . . . . . . & $12\ 52\ 48$ \\
Logarithmus der halben Axe . . . . . . . . . . & $0.426699$ \\
tägliche Bewegung . . . . . . . . . . . . . . & $812^{\prime\prime}754$ \\
Knoten . . . . . . . . . . . . . . . . . . & $171^{\circ}\ 0^{\prime}\ 0^{\prime\prime}$ \\
Excentricität . . . . . . . . . . . . . . . . & $0.263182$ \\
\end{tabular}\endgroup
\end{center}

Dass die mittlere Bewegung der Juno der der $\Ceres$ und $\Pallas$
nicht gleich, sondern grösser sei, sehe ich bereits als ausgemacht an.

\par\indent Bei Berechnung der III\textsuperscript{ten} Elemente hatte ich die Beob. des Hrn. \textsc{von Zach} bis 21. Oct. vor mir, mit denen sie bis auf ein paar Secunden übereinstimmen.
Dr. \textsc{Maskelynes} Beobachtungen habe ich bisher bis zum 17\textsuperscript{ten}. Nach den
spätern Beobachtungen aber ist es entschieden, dass diese Elemente die AR. jetzt zu
gross geben, wegen der Decl. aber kann ich noch nichts entscheiden. Hier die
Vergleichung der neuesten Beobachtungen.
\par
\GaussVIGathering{VI.}{38}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{255}%
\makebox[12mm][l]{{\large\bfseries 250}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace ELEMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip

\begin{center}\begin{tabular}{r|r|r||r|r|r}
 & \multicolumn{2}{c||}{Hr. Prof. \textsc{Bode}} & & \multicolumn{2}{c}{Hr. Dr. \textsc{Olbers}} \\
 & AR. & Decl. & & AR. & Decl. \\
\hline
Oct. 20 & $+33^{\prime\prime}$ & $+7^{\prime\prime}$ & Oct. 27 & $+21^{\prime\prime}$ & $+15^{\prime\prime}$ \\
Nov.\ 2 & $+48$ & $+5$ & 30 & $+34$ & $+12$ \\
5 & $+46$ & $-15$ & Nov.\ 2 & $+33$ & $-1$ \\
 & & & 5 & $+39$ & $+25$ \\
 & & & 6 & $+37$ & $+32$ \\
\end{tabular}\end{center}

\par\indent Den 20. Dec. kommen $\Ceres$ und $\Juno$ so nahe zusammen, dass man
sie zugleich im Fernrohr wird beobachten können.

\par\bigskip
\Needspace{14\baselineskip}
\hypertarget{native-255-lower}{}
\begin{center}
\normalsize ÜBER EINEN NEUEN VOM INSPECTOR HARDING IN LILIENTHAL ENTDECKTEN HÖCHST MERKWÜRDIGEN WANDEL-STERN.
\end{center}

\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band X. S. 371—385 1804 October.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent —\quad—\quad—\par
\par\indent Kaum hatte ich dem unermüdlichen und unvergleichlichen Dr. \textsc{Gauss} meine drei ersten
Beobachtungen dieses Gestirns vom 13. 14. und 15. Sept. mitgetheilt, als ich mit
umgehender Post den 23. Sept. schon folgende Antwort erhielt, welche alle unsere Leser
eben so sehr, als mich, in Erstaunen setzen wird. „Was werden Sie sagen“, schreibt
dieser tiefsinnige Geometer, „dass ich es gewagt habe, auf meine eigenen Beobachtungen,
in Verbindung mit den drei mir von Ihrer Güte mitgetheilten und ein paar früheren
von Dr. \textsc{Olbers}, die zusammen nur eine Zeit von 14 Tagen und einen heliocentrischen
Bogen von vier Graden befassen, dass ich es gewagt habe, auf diese schlüpfrigen
Hülfsmittel schon einen vorläufigen Versuch und elliptische Elemente einer Bahn ohne
alle hypothetische Voraussetzungen zu gründen? Das Resultat kann nicht anders, als
sehr \textit{precär} sein; doch bin ich geneigt zu hoffen, dass es nicht mehr
\textit{enorm} oder \textit{total} von der Wahrheit abweichen kann, sondern wenigstens
schon einen rohen Begriff von den Dimensionen der Bahn gibt. Mit noch mehr Zuversicht
schmeichle ich mir, dass es zureichen wird, um allenfalls einen Monat hindurch,
vielleicht noch länger, den Planeten darnach aufzufinden; und mit Gewissheit kann ich
behaupten, dass alle bisherigen Beobachtungen gut dadurch dargestellt werden. Hier
einstweilen das Resultat, nächstens die Vergleichung mit den Beobachtungen, wobei ich
dann zugleich bestimmen werde, ob ich es des Titels: \textit{Elemente I des
\textsc{Harding}'schen Planeten}, würdig erklären kann.

\begin{center}
\begingroup\fontsize{8.5}{10.5}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lr|lr@{}}
\shortstack[l]{Epoche Seeberger Merid.\\1804 Sept. 5} & $24^{\circ}\ 53^{\prime}\ 44^{\prime\prime}$ & halbe grosse Axe . . . . . . . . & $2.88208$ \\
Sonnenferne . . . . . . . . . . & $244\ 51\ 36$ & tägliche Bewegung . . . . . . . & $725^{\prime\prime}18$ \\
aufsteigender Knoten . . . . . . & $171\ 48\ 24$ & Neigung der Bahn . . . . . . . & $15^{\circ}\ 12^{\prime}\ 39^{\prime\prime}$ \\
Excentricität . . . . . . . . . & $0.313757$ & Bewegung . . . . . . . . . . & rechtläufig \\
\end{tabular}\endgroup
\end{center}

\par\indent „Was sagen Sie zu dieser sonderbaren Bahn, der grossen Excentricität, der grossen
Annäherung zur Ceres und Pallas, in Ansehung der Achse und mittlern Bewegung,
\textit{die gar leicht durch eine kleine Aenderung der Beobachtung zur völligen
Gleichheit werden kann}. Ich will aber meinem Grundsatze treu bleiben, den Rechnungen
schlechterdings nichts hypothetisches beizumischen, und künftigen Erfahrun-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{256}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace BEOBACHTUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 251}}\par\nobreak\medskip
\noindent „gen nicht vorzugreifen. In sehr kurzer Zeit werden wir schon viel weiter sein. Dass die
Bahn himmelweit von einer Parabel verschieden sei, und \textsc{Harding}'s Stern den
Planeten-Namen verdiene, daran lässt sich nun schon kaum mehr zweifeln; es wäre
daher zu wünschen, dass ihm bald ein Name beigelegt würde, natürlich muss das
Baptisations-Recht dem Entdecker allein vorbehalten bleiben u.\,s.\,w.

\par\indent Hier sind die Beobachtungen, welche Dr. \textsc{Gauss} in Braunschweig angestellt hat.

\begin{center}
\begingroup\fontsize{8.0}{10.0}\selectfont\setlength{\tabcolsep}{1.35pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l||l@{}}
\begin{tabular}{@{}r|r|r|r@{}}
1804 & \shortstack{Mittl. Zeit in\\Braunschweig} & \shortstack{Scheinbare ge-\\rade Aufsteig.} & \shortstack{Scheinbare\\südl. Declin.} \\ \hline
Sept. 12 & $10^{u}\,35^{m}\,2^{s}$ & $0^{\circ}\ 54^{\prime}\ 26^{\prime\prime}$ & $1^{\circ}\ 38^{\prime}\ 15^{\prime\prime}$ \\
13 & $9\ 41\ 32$ & $0\ 45\ 24$ & $1\ 50\ 59$ \\
14 & $11\ 38\ 49$ & $0\ 35\ 37$ & $2\ 5\ 1$ \\
15 & $10\ 16\ 17$ & $0\ 26\ 53$ & $2\ 17\ 42$ \\
16 & $10\ 37\ 4$ & $0\ 17\ 17$ & $2\ 31\ 20$ \\
17 & $11\ 28\ 59$ & $0\ 7\ 23$ & $2\ 44\ 7$ \\
\end{tabular} &
\begin{tabular}{@{}r|r|r|r@{}}
1804 & \shortstack{Mittl. Zeit in\\Braunschweig} & \shortstack{Scheinbare ge-\\rade Aufsteig.} & \shortstack{Scheinbare\\südl. Declin.} \\ \hline
18 & $11^{u}\,22^{m}\,16^{s}$ & $359^{\circ}\ 57^{\prime}\ 26^{\prime\prime}$ & $2^{\circ}\ 58^{\prime}\ 3^{\prime\prime}$ \\
21 & $10\ 24\ 52$ & $359\ 28\ 6$ & $3\ 37\ 59$ \\
24 & $10\ 1\ 2$ & $358\ 57\ 53$ & $4\ 18\ 6$ \\
25 & $8\ 44\ 25$ & $358\ 48\ 12$ & $4\ 30\ 44$ \\
27 & $10\ 20\ 29$ & $358\ 27\ 20$ & $4\ 57\ 47$ \\
28 & $8\ 29\ 4$ & $358\ 18\ 20$ & $5\ 10\ 22$ \\
\end{tabular}\\
\end{tabular}\endgroup
\end{center}

Er schreibt dazu: „Die drei ersten Beobachtungen sind mit einem schlechten, und
besonders schlecht montirten Achromaten gemacht, und verdienen daher wenig Vertrauen;
die nachfolgenden hingegen mit einem sehr guten Spiegel-Teleskop; diese werden daher
besser sein, wenigstens so gut, als es die Kreis-Mikrometer-Methode und meine
Gesichtsschärfe zulässt.“

Wenige Tage nach diesem Schreiben erhielt ich schon den 30. September die nähere
Bestätigung der Elemente dieser Planetenbahn. „Ich schicke Ihnen hier“, schreibt
Dr. \textsc{Gauss}, „neue und verbesserte Elemente, und schmeichle mir, dass sie schon eine
genäherte Bestimmung der wahren abgeben können, und wage es daher, sie als die
\textit{I. Elemente} anzukündigen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\endgroup
\end{center}

\Needspace{16\baselineskip}
Mit diesen neuen Elementen verglich nun Dr. \textsc{Gauss} die sämmtlichen Seeberger, Bremer
und Braunschweiger Beobachtungen; die Differenzen sind eben nicht grösser, als die
bei Kreis-Mikrometern möglichen Fehler, die zum Theil auch auf Rechnung der
verglichenen Sterne kommen mögen.

\begin{center}
\textit{Seeberger Beobachtungen:}
\end{center}

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

Auch Dr. \textsc{Olbers} hatte die Güte, uns seine fortgesetzten Beobachtungen des
merkwürdigen Fremdlings mitzutheilen:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

\Needspace{15\baselineskip}
\par\indent Dr. \textsc{Olbers} schreibt dabei: „Diese Beobachtungen bedürfen noch einer kleinen
Verbesserung, da alle Vergleichungen, eine einzige ausgenommen, mit kleinen Sternen der
\textit{Hist. cél.} haben geschehen müssen. Da \textsc{Harding}'s und meine Beobachtung
wahrscheinlich die ersten sind, die man über diesen neuen Planeten angestellt hat, so
wäre es sehr zu wünschen, dass Sie die Gewogenheit hätten, die genauere
Bestimmung dieser kleinen \textsc{La Lande}'schen Sterne zu machen. Die Sterne sind folgende:

\begin{center}
\begingroup\fontsize{8.2}{10.2}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll|l|l|l@{}}
S. 119 Hist. cél. & & 8 Grösse &
\shortstack[l]{dritter Fad. $0^u\ 8^m\ 53^s5$\\(soll sein $0^u\ 7^m\ 53^s5$)} &
Zen. Dist. $49^{\circ}\ 20^{\prime}\ 6^{\prime\prime}$ \\
\smash{\raisebox{-.55\baselineskip}{S. 131 Hist. cél.}} &
\smash{\raisebox{-.55\baselineskip}{\(\left\{\begin{array}{l}\vphantom{a}\\\vphantom{a}\end{array}\right.\)}} &
8\quad — & mittl. Fad. $0\ 3\ 40.5$ & —\quad —\quad $49\ 59\ 0$ \\
& & 8\quad — & —\quad —\quad $0\ 4\ 26.0$ & —\quad —\quad $50\ 15\ 12$ \\
\end{tabular}\endgroup
\end{center}
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{258}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace ENTDECKUNG.\par}%
\makebox[12mm][r]{{\large\bfseries 253}}\par\nobreak\medskip
\par\indent Diese drei Sterne habe ich auch so genau, als möglich, bestimmt, und es folgen hier ihre mittleren Positionen für den Anfang des Jahres 1804:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r}
Grösse & \shortstack{Mittlere gerade\\Aufsteigung\\1804} & \shortstack{Jährliche\\Verände-\\rung} & \shortstack{Mittlere südliche\\Abweichung\\1804} & \shortstack{Jährliche\\Verände-\\rung} \\ \hline
$8$ & $1^{\circ}\ 0^{\prime}\ 24^{\prime\prime}0$ & $+46^{\prime\prime}0$ & $1^{\circ}\ 7^{\prime}\ 19^{\prime\prime}6$ & $-20^{\prime\prime}0$ \\
$8$ & $1\ 11\ 52.7$ & $+46.0$ & $1\ 23\ 30.9$ & $-20.0$ \\
$8$ & $2\ 0\ 20.9$ & $+46.0$ & $0\ 28\ 15.7$ & $-20.0$ \\
\end{tabular}\endgroup
\end{center}

Es ist in der Geschichte der Astronomie aller Zeiten und aller Nationen beispiellos und es zeigt von der glänzenden Epoche der heutigen Sternkunde in Deutschland, dass ein Planet vorherverkündigt und in dem kurzen Zeitraum von drei Wochen zugleich entdeckt, beobachtet, seine Bahn berechnet und sein künftiger Lauf vorgezeichnet worden sei. Dies alles geschah jedoch durch die vereinten Kräfte vier Deutscher Astronomen, welche alles dieses schon geleistet hatten, ehe noch die Nachricht von der Existenz dieses neuen Weltkörpers unsere eifersüchtigen Nachbarn erreicht hatte.

Hier also zum Schluss eine Ephemeride des künftigen geocentr. Laufes dieses neuen Planeten, welche Dr. \textsc{Gauss} nach seinen obigen I. Elementen berechnet hat. So grosser Verbesserungen auch diese Elemente noch bedürfen mögen, so hofft Dr. \textsc{Gauss} doch mit Zuversicht, dass sie mehrere Wochen hindurch diesen Lauf genau darstellen werden: daher wird folgende Ephemeride denjenigen entfernten Astronomen sehr willkommen sein, welche diesen neuen Himmels-Gast noch nicht aufgefunden haben. Die Momente sind für Mitternacht in Seeberg gerechnet.

\begin{center}
\begingroup\fontsize{8.5}{10.5}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l||l@{}}
\begin{tabular}{@{}r|r|r@{}}
\shortstack{Mitter-\\nacht in\\Seeberg} & \shortstack{Gerade Aufst.\\des neuen\\Planeten} & \shortstack{Südl. Abw.\\des neuen\\Planeten.} \\ \hline
Sept. 5 & $1^{\circ}\ 52^{\prime}$ & $0^{\circ}\ 12^{\prime}$ \\
12 & $0\ 54$ & $1\ 39$ \\
19 & $359\ 47$ & $3\ 12$ \\
26 & $358\ 36$ & $4\ 55$ \\
30 & $357\ 56$ & $5\ 39$ \\
Octob. 3 & $357\ 27$ & $6\ 17$ \\
6 & $357\ 0$ & $6\ 54$ \\
9 & $356\ 35$ & $7\ 29$ \\
12 & $356\ 12$ & $8\ 2$ \\
15 & $355\ 51$ & $8\ 33$ \\
\end{tabular} &
\begin{tabular}{@{}r|r|r@{}}
\shortstack{Mitter-\\nacht in\\Seeberg} & \shortstack{Gerade Aufst.\\des neuen\\Planeten} & \shortstack{Südl. Abw.\\des neuen\\Planeten} \\ \hline
Octob. 18 & $355^{\circ}\ 35^{\prime}$ & $9^{\circ}\ 1^{\prime}$ \\
21 & $355\ 21$ & $9\ 27$ \\
24 & $355\ 11$ & $9\ 50$ \\
27 & $355\ 4$ & $10\ 11$ \\
30 & $355\ 2$ & $10\ 28$ \\
Nov. 2 & $355\ 4$ & $10\ 42$ \\
5 & $355\ 10$ & $10\ 54$ \\
8 & $355\ 20$ & $11\ 3$ \\
11 & $355\ 34$ & $11\ 8$ \\
14 & $355\ 53$ & $11\ 13$ \\
\end{tabular}\\
\end{tabular}\endgroup
\end{center}

\hfill[\textsc{von Zach.}]

\par\bigskip
\Needspace{15\baselineskip}
\hypertarget{native-258-lower}{}
\begin{center}
\normalsize EINIGE NACHRICHTEN ÜBER DEN NEUEN PLANETEN.
\end{center}

\begin{center}
\parbox{.74\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Braunschweigisches Magazin. Stück 40. 1804 October 6.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Die vor kurzen zu \emph{Lilienthal} gemachte Entdeckung eines neuen beweglichen Sterns, von welchem bereits einige Zeitungsnachrichten ins Publicum gekommen sind, hat die öffentliche Neugierde so sehr rege gemacht, dass wahrscheinlich einige bestimmtere Nachrichten über diese merkwürdige Entdeckung den Freunden der Fortschritte der Wissenschaften nicht unwillkommen sein werden; zumal da sich
\par
\GaussVIGathering{VI.}{39}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{259}%
\makebox[12mm][l]{{\large\bfseries 254}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\quad ENTDECKUNG.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent jetzt, nachdem der Lauf des Sterns seit drei Wochen beobachtet ist, schon ziemlich zuverlässige Resultate über seine wahre Bahn ziehen lassen, die sonst den meisten Lesern dieser Blätter erst weit später zu Gesicht kommen würden.

Herr \textsc{Harding}, Mitarbeiter des berühmten Justizraths \textsc{Schröter} zu Lilienthal arbeitete bereits seit einem halben Jahre an einem astronomischen Atlas eigener Art, welcher nur diejenigen Theile des Fixsternhimmels umfassen soll, in denen die beiden neuentdeckten Planete \emph{Ceres} und \emph{Pallas} sichtbar sein können. Die Aufsuchung und Beobachtung dieser kleinen Weltkörper erfordert durchaus sehr detaillirte Sternkarten, die wenigstens alle Sterne bis zur achten Grösse herab vollständig enthalten, und alle bisher vorhandenen Himmelskarten, ohne Ausnahme, sind dazu bei weitem nicht hinlänglich. Herrn \textsc{Harding}'s Unternehmen ist daher sehr verdienstlich, und von der grossen Sorgfalt und dem unermüdeten Fleisse, womit er dasselbe ausführt, sind einige schon von ihm gelieferte, zu Herrn von \textsc{Zach}'s Monatlicher Correspondenz gehörige vortreffliche Specialkarten Bürgen. Hr. \textsc{Harding} legt dabei hauptsächlich die Histoire céleste française von \textsc{Lalande} zum Grunde, ein unschätzbares Werk, das die zu Paris auf der Sternwarte der Militairschule,
 hauptsächlich von \textsc{Lalande}'s Neffen \textsc{Michel Lefrançais Lalande} binnen 10 Jahren gemachten Beobachtungen von 50000 Fixsternen enthält. Alle diese Sterne, so viele deren in die von Hr. \textsc{Harding} bearbeiteten Zonen fallen, trägt er in seine Karten ein; aber bei jedem einzelnen sieht er vorher selbst am Himmel nach, um sich seines wirklichen Vorhandenseins zu versichern, und die etwaigen bei einer so ungeheuren Arbeit unvermeidlichen Irrthümer, Beobachtungs-, Schreib- und Druckfehler zu verbessern. Aber damit begnügt sich Hr. \textsc{Harding} noch nicht. Überall, wo er noch kleinere Fixsterne, bis zur achten Grösse wenigstens, antrifft, die in der Histoire céleste nicht mit vorkommen, und solcher gibts noch eine grosse Menge, bestimmt er sie selbst, und trägt sie in seinen Karten nach.

Gerade bei einer solchen Durchmusterung einer Himmelsgegend war es, dass Hr. \textsc{Harding} am 1. September im Sternbilde der Fische einen Stern achter Grösse antraf, der nicht in der Histoire céleste steht, und den er daher, ohne Arges daraus zu haben, weil der Fall unzähligemale vorkommt, als einen Fixstern, vorläufig blos nach dem Augenmasse, in seine Karten eintrug. Allein drei Tage später, als er von neuem nachsah, stand auf jenem Platze kein Stern mehr; dagegen in der Nähe, etwa einen halben Grad südwestwärts davon, wo er sich nicht erinnerte, am 1. September einen Stern gesehen zu haben, zeigte sich ein ganz ähnlicher. Dies erregte grossen Verdacht, berechtigte aber noch zu keinem gewissen Schlusse, weil es vielleicht auch nur die Folge eines bei kleinen Fixsternen sehr gewöhnlichen Lichtwechsels, oder eines Irrthums sein konnte. Endlich am 5. September waren die beiden vorigen Plätze leer, und dagegen ein in proportionirter Distanz nach Südwesten gelegener besetzt. Herr \textsc{Harding} konnte nun an der Identität der an den drei Abenden wahrgenommenen Sterne nicht mehr zweifeln. Er beobachtete also den entdeckten beweglichen Stern förmlich, setzte an den folgenden Abenden seine Observationen, die eine ganz regelmässig rückläufige und zugleich nach Süden gehende Bewegung bestätigten, fort, und gab auswärtigen Astronomen von seiner wichtigen Entdeckung Nachricht.

Ich erhielt dieselbe am 11., wo Abends der Himmel hier ganz bedeckt war. Am 12. hingegen war es sehr heiter; ich fand den \textsc{Harding}'schen Stern sogleich und bestimmte seinen Ort durch eine gute Beobachtung. Seitdem habe ich ihn bis heute (den 30. Sept.) noch an eilf verschiedenen Abenden beobachten können, das letztemal am 28. Seine Bewegung ist noch immer rückläufig und nach Süden gehend, der bisherige Bogen kommt einer geraden Linie so nahe, dass die Krümmung kaum bemerkbar ist, die Geschwindigkeit hat aber merklich zugenommen. Diese Erscheinungen vertragen sich sehr gut mit der Voraussetzung, dass dieser Weltkörper wirklich eine planetarische Bahn beschreibe, berechtigen aber natürlich, so im allgemeinen genommen, nur erst zu Vermuthungen. Gewissheit kann uns nur ein\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{260}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\quad ENTDECKUNG.\par}%
\makebox[12mm][r]{{\large\bfseries 255}}\par\nobreak\medskip
\noindent mit so vieler Schärfe und Vorsicht geführter Calcul geben, als zu einer so delicaten und
schlüpfrigen Untersuchung nöthig sind.

Das äussere Ansehen dieses Sterns ist dem der Ceres und Pallas ganz ähnlich, nur übertrifft
er sie noch etwas an Helligkeit. Nach meiner Schätzung kommt er einem Fixstern $7^{ter}$ bis
$8^{ter}$ Grösse ziemlich gleich, und ich habe ihn selbst am 18. September, wo der fast volle
Mond nicht weit davon entfernt war, mit einem \textsc{Short}ischen Spiegelteleskope ohne die
geringste Anstrengung sehen und beobachten können. Von einem Nebel, wie bei Cometen, zeigt sich
bei diesem Sterne, auch durch die grossen Lilienthaler Instrumente nicht die mindeste Spur.

Von andern auswärtigen Astronomen, die diesen Stern schon beobachten, sind mir bisher nur
Hr. Dr. \textsc{Olbers}, Hr. von \textsc{Zach} und Hr. Prof. \textsc{Bode} bekannt; der erste hat
die Beobachtungen am 7. Hr. von \textsc{Zach} am 13. und Hr. \textsc{Bode} am 21. angefangen. Da
indessen der Stern noch bis wenigstens zum Januar 1805 sichtbar bleiben wird, so habe ich die
zuversichtliche Hoffnung, dass er noch auf allen europäischen Sternwarten wird beobachtet werden
können. So kurze Zeit auch bisher dieser merkwürdige Weltkörper beachtet worden ist, so habe
ich doch bereits den Versuch gemacht, grösstentheils nach meinen eigenen Beobachtungen eine erste
genäherte Bestimmung von den Hauptdimensionen seiner wahren Laufbahn zu machen. Dies dient
theils zu einer vorläufigen Befriedigung der sehr natürlichen allgemeinen Wissbegierde; einen
wesentlichern Nutzen aber schafft eine solche Arbeit dadurch, dass sie uns in den Stand setzt, den
Lauf des Sternes schon auf einige Zeit \emph{voraus} zu sagen, und dadurch entferntern Astronomen,
welche die Nachrichten vom zurückgelegten Laufe erst so spät erhalten können, dass sie
unmittelbar zur Auffindung nicht mehr zulänglich sind. den Ort, wo sie ihn zu suchen haben,
beiläufig anzuzeigen, und so vielleicht fruchtloses Nachsuchen zu ersparen.

Das merkwürdige Resultat dieser Untersuchung ist gewesen, dass der \textsc{Harding}'sche Stern,
gleich der Ceres und Pallas, eine planetarische Bahn zwischen dem Mars und Jupiter beschreibt;
dass die Umlaufszeit und mittlere Entfernung von der Sonne fast (oder ganz) genau dieselben sind,
wie bei jenen; dass die Excentricität noch etwas grösser ist, als bei der Pallas, die Neigung
der Bahn hingegen viel kleiner, als bei dieser, und nur wenig grösser, als bei der Ceres. Es
ergab sich nemlich: Umlaufszeit 1662 Tage; mittlere Entfernung 2.746; Excentricität 0.287;
Neigung der Bahn 13 Grad 35 Minuten; Länge der Sonnenferne 239 Grad 14 Min.; Länge des
aufsteigenden Knoten 171 Grad 16 Min.; Mittlere Länge in der Bahn den 5. Sept. um Mittag im
Meridian der Sternwarte Seeberg 20 Grad 39 Min.

Diesen Resultaten zufolge, lässt sich nun schon als ausgemacht ansehen, dass der
\textsc{Harding}'sche Stern, gerade so, wie die andern Planeten, seine regelmässigen Perioden
der Sichtbarkeit und Unsichtbarkeit haben, und von jetzt an ein beständiger Gegenstand unsrer
Beobachtung sein wird. Er verdient daher den Planetenrang mit allem Rechte, und Herr
\textsc{Harding} hat deshalb um ihn den ältern Planeten gleich zu stellen, bereits den Namen
\emph{Juno} für ihn vorgeschlagen; es ist kein Zweifel, dass alle Astronomen das Recht des
Entdeckers ehren und seiner Benennung beitreten werden. Als Zeichen der Juno ist ihr Scepter der
einen Stern trägt in Vorschlag gebracht worden.

Die Juno steht jetzt innerhalb des sehr kenntlichen Vierecks, welches die vier Sterne in den
Fischen bilden, die in \textsc{Flamsteeds} Verzeichniss mit 27, 29, 30, 33 bezeichnet sind: gute
Augen sehen diese Sterne bei heiterm Himmel ohne Fernrohr. Die Juno wird ihre Bewegung noch einige
Zeit in der bisherigen Richtung, aber mit schon jetzt wieder abnehmender Geschwindigkeit
fortsetzen: in der letzten Hälfte des Octobers wird die Krümmung des Weges gegen Südosten
immer merklicher: etwa den 30. October verwandelt sich die rückläufige Bewegung in eine
rechtläufige, und etwa am 17. November wo die Juno eine südliche Declination von
$11\frac{1}{4}$ Grad erreicht haben wird, fängt diese wieder an abzunehmen, und die Richtung des
Weges krümmt sich wieder nordwärts.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{261}%
\makebox[12mm][l]{{\large\bfseries 256}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\quad ELEMENTE II.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Da vielleicht unter den Lesern dieser Blätter auch dieser und jener ist, der hinlängliche Werkzeuge und Geschicklichkeit besitzt, um sich mit Aufspürung dieses neuen Planeten zu versuchen, und ihn auf seinem Laufe zu verfolgen, so füge ich noch die genaue Angabe, sowol der bisherigen Stellungen als seiner künftigen bei, jene nur von Woche zu Woche, diese von 3 zu 3 Tagen. Bei allen ist die Mitternachtsstunde zu verstehen. [Diese Ephemeride ist ein Auszug aus der oben S. 253 abgedruckten.]

\par\medskip
\Needspace{10\baselineskip}
\hypertarget{native-261-lower}{}
\begin{center}\large JUNO.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band X. S. 463—471. 1804 November.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak
Dr. \textsc{Gauss} verlangte von uns die Bestimmung eines Sterns, welcher am 28. Sept. sehr nahe bei der \emph{Juno} stand, und mit welchem er diese verglichen hatte. Wir fanden aus einem Mittel fünftägiger Beobachtungen folgende Position dieses Sterns, welche auch andern Beobachtern dienen kann.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r}
Grösse & \shortstack{Mittlere gerade\\Aufsteigung\\1804} & \shortstack{Jährliche\\Veränderung} & \shortstack{Mittl. südliche\\Abweichung\\1804} & \shortstack{Jährliche\\Veränderung}\\ \hline
8 & $358^{\circ}\ 19^{\prime}\ 34^{\prime\prime}42$ & $+46^{\prime\prime}1$ & $5^{\circ}\ 13^{\prime}\ 57^{\prime\prime}27$ & $-20^{\prime\prime}0$ \\
\end{tabular}\endgroup
\end{center}

Unermüdet fährt Dr. \textsc{Gauss} in seiner beschwerlichen und mühevollen Arbeit fort, die Elemente dieser neuen Planeten-Bahn zu verbessern. „Seit meinem letzten Briefe“, (schreibt dieser grosse Calculator) „habe ich zwar unsere \emph{Juno} noch immer fleissig beobachtet, ich mache aber von meinen eigenen Beobachtungen für die Elemente keinen Gebrauch mehr, da die Ihrigen, mir von ihrer Güte mitgetheilten nun schon einen ansehnlichen Bogen zu befassen anfangen. Inzwischen habe ich nach einem vergeblichen Versuche, bei einer neuen Verbesserung der Juno-Bahn die mittlere Bewegung der Ceres und Pallas auch für diese hypothetisch zum Grunde zu legen, eine zweite, von Hypothesen unabhängige Bestimmung der Elemente gemacht, wovon dieses die Resultate sind :“

\Needspace{8\baselineskip}
\begin{center}
\emph{II\textsuperscript{te} Elemente der Juno.}
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
Epoche 1804 Sept. 30. Um $0^{\mathrm u}$ mittl. Zeit  &  \\
\quad in Seeberg . . . . . . . . . & $21^{\circ}\ 17^{\prime}\ 47^{\prime\prime}$ \\
Tägliche mittlere Bewegung . . . . & $836^{\prime\prime}89$ \\
Sonnenferne . . . . . . . . . & $231^{\circ}\ 38^{\prime}\ 1^{\prime\prime}$ \\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Excentricität . . . . . . . . . & $0.254964$ \\
Logar. der halben Achse . . . . . & $0.4182255$ \\
Knoten . . . . . . . . . . . & $170^{\circ}\ 46^{\prime}\ 41^{\prime\prime}$ \\
Neigung der Bahn . . . . . . . & $12^{\circ}\ 19^{\prime}\ 43^{\prime\prime}$ \\
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi\endgroup
\end{center}

„Sind in meine Rechnungen keine Fehler eingeschlichen, so darf man es schon als ziemlich ausgemacht ansehen, dass die mittlere Bewegung der Juno der der Ceres
 und Pallas \emph{nicht gleich}, sondern \emph{beträchtlich grösser} ist, mithin Umlaufszeit und mittlere Entfernung von der Sonne kleiner. Die fortgesetzten Beobachtungen werden uns sehr bald Gewissheit darüber geben.“

Anfangs schien es, als ob Dr. \textsc{Gauss} auch für die \emph{Juno} dieselbe Umlaufszeit wie für die Ceres und Pallas finden würde. Dies würde Dr. \textsc{Olbers} Hypothese über die Entstehung dieses kleinen Plane%
-\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{262}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace ELEMENTE II.\par}%
\makebox[12mm][r]{{\large\bfseries 257}}\par\nobreak\medskip
\noindent ten sehr zuwider gewesen sein; denn, ob sich gleich zeigen lässt, dass, wenn man voraussetzt, alle diese
kleinen Planeten könnten vielleicht nur Trümmer und Bruchstücke eines zerstörten grössern Planeten
sein, die Umlaufszeiten dieser kleinen Trümmer nicht \emph{sehr ungleich} sein können, so war es doch sehr
unwahrscheinlich anzunehmen, dass alle die Stücke des zersprengten Planeten genau dieselbe Geschwindigkeit erhalten haben sollten; aber nun findet unser vortrefflicher \textsc{Gauss}, wie wir oben gesehen haben,
die mittlere Bewegung der \emph{Juno} viel schneller als die der Ceres und Pallas.

Dr. \textsc{Olbers} drückt sich hierüber folgendermaassen aus: „Die ganze Lage der Juno-Bahn hat nichts,
was nicht mit meiner Hypothese (die ich übrigens auch noch für weiter nichts als eine Hypothese ausgeben will) zu vereinigen wäre; ihre Knoten mit der Ceres-Bahn fallen jetzt etwa 24 Grade von dem
Knoten der Pallas-Bahn, allein bei den schon so verschiedenen Neigungen dieser Bahnen müssen sich
die Knoten durch die anziehende Kraft des Jupiter ungleichförmig verrücken. Jetzt liegt die Juno-Bahn beim niedersteigenden Knoten auf der Ceres-Bahn, bei der die Pallas-Bahn dieser so nahe ist,
weit innerhalb der Ceres-Bahn; aber da die Aphelien aller dieser Bahnen eine ganz andere Bewegung
haben, als die Knoten, die Lagen der Apsiden-Linien gegen die Knoten sich also immer verändern, und
da diese Bahnen fast gleich grosse Achsen, aber sehr ungleiche Excentricitäten haben, so folgt, dass
sich diese Bahnen zu gewissen Zeiten wirklich schneiden werden, und auch in ehemaligen Zeiten wirklich geschnitten haben. Nehme ich z.\,B. die von \textsc{Oriani} bestimmte jährliche Verrückung der Aphelien
für die Pallas $106^{\prime\prime}1$ und für die Ceres $120^{\prime\prime}9$ an, und setze die Knoten als siderisch ruhend und die
Neigungen unveränderlich, so folgt, dass sich die Bahnen der Ceres und Pallas beim niedersteigenden
Knoten der Pallas auf der Ceres-Bahn vor 7463 Jahren wirklich geschnitten und nach 282 Jahren wieder
schneiden werden; beim aufsteigenden Knoten wird ein solcher Durchschnitt in 925 Jahren erfolgen, und
so wird, wie jetzt die Pallas-Bahn in beiden Knoten innerhalb der Ceres-Bahn liegt, nach 1000 Jahren
die Ceres-Bahn innerhalb der Pallas-Bahn liegen. Doch können diese Betrachtungen zu nichts entscheidendem führen, bis die Perturbationen aller drei Bahnen völlig entwickelt sein werden.“

\Needspace{24\baselineskip}
Dr. \textsc{Gauss} fährt indessen, bis dieses geschehen kann, fort, die elliptischen Elemente der Bahn
zu verbessern, und sie mit den besten Meridian-Beobachtungen zu vergleichen. Hier folgt eine solche
Vergleichung dieser sämmtlichen Beobachtungen mit seinen zweiten Elementen der \emph{Juno}.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r|l}
 & \multicolumn{2}{c|}{Berechnete} & \multicolumn{2}{c|}{Differenz} & \\ 1804 & \shortstack{Gerade Aufstei-\\gung} & \shortstack{südliche Ab-\\weichung} & \shortstack{in der\\AR.} & \shortstack{in der\\Decl.} & Beobachter \\ \hline
Sept. 13 & $0^{\circ}\ 44^{\prime}\ 56^{\prime\prime}0$ & $1^{\circ}\ 52^{\prime}\ 37^{\prime\prime}6$ & $-0^{\prime\prime}4$ & $+0^{\prime\prime}6$ & von Zach \\
14 & $0\ 35\ 42.9$ & $2\ 5\ 40.3$ & $+1.9$ & $+4.8$ & — \\
15 & $0\ 26\ 19.8$ & $2\ 18\ 48.6$ & $-0.2$ & $+10.1$ & — \\
17 & $0\ 7\ 8.0$ & $2\ 45\ 18.8$ & $-0.1$ & $-5.7$ & — \\
18 & $359\ 57\ 20.9$ & $2\ 58\ 38.7$ & $+0.4$ & $+7.8$ & — \\
20 & $359\ 37\ 39.0$ & $3\ 25\ 24.7$ & $.\ .\ .\ .$ & $+21.2$ & — \\
23 & $359\ 7\ 17.4$ & $4\ 5\ 36.5$ & $+2.5$ & $+2.0$ & — \\
23 & $359\ 7\ 3.3$ & $4\ 5\ 55.0$ & $+3.3$ & $+8.0$ & Dr. Burckhardt \\
25 & $358\ 46\ 45.8$ & $4\ 32\ 41.4$ & $-2.2$ & $+13.2$ & Dr. Maskelyne \\
27 & $358\ 26\ 56.9$ & $4\ 58\ 43.7$ & $-3.7$ & $-12.8$ & von Zach \\
28 & $358\ 16\ 58.7$ & $5\ 11\ 49.3$ & $-7.9$ & $+5.5$ & — \\
29 & $358\ 6\ 48.0$ & $5\ 25\ 11.7$ & $-4.3$ & $+15.0$ & Dr. Maskelyne \\
30 & $357\ 57\ 18.2$ & $5\ 37\ 50.4$ & $-8.5$ & $+6.7$ & von Zach \\
Oct. 2 & $357\ 38\ 6.4$ & $6\ 2\ 59.7$ & $-9.6$ & $+0.2$ & — \\
4 & $357\ 19\ 34.8$ & $6\ 27\ 40.2$ & $-4.7$ & $+1.5$ & — \\
5 & $357\ 10\ 37.3$ & $6\ 39\ 43.7$ & $-4.2$ & $+3.8$ & — \\
6 & $357\ 1\ 52.8$ & $6\ 51\ 35.6$ & $-3.5$ & $+3.3$ & — \\
\end{tabular}\endgroup
\end{center}

\GaussVIGathering{VI.}{40}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{263}%
\makebox[12mm][l]{{\large\bfseries 258}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Nach denselben Elementen hat Dr. \textsc{Gauss} ferner für den künftigen Lauf der \emph{Juno} für Seeberger
Mitternacht folgende Ephemeride berechnet: [vom Oct. 15 bis Dec. 2 enthält sie ger. Aufsteigung und
Abweichung.]

\par\indent Ohngefähr den 18. December kommen Juno und Ceres geocentrisch nahe zusammen.

\par\indent —\quad—\quad—\par

\hfill[\textsc{von Zach.}]

\par\bigskip
\Needspace{12\baselineskip}
\begin{center}
\large BEOBACHTETE STERNBEDECKUNG.
\end{center}

\begin{center}
\parbox{.72\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band X. S. 481. 1804 November.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{samepage}
\par\indent In Braunschweig beobachtete Dr. \textsc{Gauss} den 16. October 1804, die Bedeckung von $\lambda$ in den Fischen:

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{llrll}
den Eintritt & um & $10^{\mathrm u}\ 31^{\mathrm m}\ 16^{\mathrm s}7$ & mittl. & Zeit \\
den Austritt & „ & $11\ 40\ 48.0$ & „ & „ \\
\end{tabular}\endgroup
\end{center}
\end{samepage}

\par\bigskip
\Needspace{27\baselineskip}
\hypertarget{native-263-lower}{}
\begin{center}
\large JUNO.
\end{center}

\begin{center}
\parbox{.78\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band X. S. 552—555. 1804 December.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent —\quad—\quad—\par
\par\indent Leider hinderte uns der seit dem 6. November hier stets umwölkte Himmel, die Juno fortdauernd
zu beobachten und dem Dr. \textsc{Gauss} neue Data zur Rectification seiner bereits berechneten Elemente zu
liefern; allein zwei von uns am 20. und 21. Oct. gemachte Beobachtungen, die wir ihm mittheilten, und
die $1\frac{1}{2}$ Minute von dessen II. Elementen abwichen, waren diesem eben so unermüdeten als scharfsinnigen Astronomen hinlängliche Veranlassung, sogleich neue III. Elemente für die Juno zu berechnen, die
er uns mit folgenden Bemerkungen begleitet überschickte: „Seit meinem letzten Briefe habe ich, mit
Hülfe Ihrer mir gütigst mitgetheilten Beobachtungen der Juno vom 20. und 21. Oct., die von den zweiten Elementen bereits $1\frac{1}{2}$ Minute differirten, folgende neue III. Elemente berechnet:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

„Ich habe diese Elemente mit Ihren sämmtlichen Beobachtungen verglichen, und folgende Übereinstimmung gefunden:
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{264}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{{\large\bfseries 259}}\par\nobreak\medskip
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Dr. \textsc{Maskelyne} hat mir noch folgende drei Beobachtungen mitzutheilen die Güte gehabt:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Damit und den frühern Beobachtungen stimmen die III. Elemente, wie folgt:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Nach den III. Elementen steht der künftige Lauf der \emph{Juno} folgendermassen: [von 1804 Nov. 2 bis
1805 Jan. 4 mit dreitägigen Zwischenzeiten, gerade Aufsteigung, Abweichung und Lichtstärke.]

„Bei der Lichtstärke ist diejenige zur Einheit angenommen worden, die der Planet in der Distanz 1 von der Sonne und Erde haben würde. Nach demselben Maassstabe war sie

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Es wird interessant sein, zu sehen, wie lange \emph{Juno} diesmal sichtbar bleiben wird. In der nächsten künftigen Opposition im Anfange März 1806, im Sternbilde des Löwen, erreicht sie nur ein Viertel von der grössten Helligkeit dieses Jahres. Für den 31. December 1805 finde ich ihren Ort
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{265}%
\makebox[12mm][l]{{\large\bfseries 260}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace ELEMENTE III.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
AR $176^{\circ}\ 45^{\prime}$\quad Decl. südl. $2^{\circ}\ 44^{\prime}$\quad Lichtstärke $0.0284$.
\end{center}

\Needspace{12\baselineskip}
\par\indent Sämmtliche Beobachtungen, die wir zu erhalten im Stande waren, sind folgende

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mittlere Zeit\\auf\\Seeberg} & \shortstack{Scheinbare\\gerade Aufsteig.\\der $\Juno$} & \shortstack{Scheinbare\\südl. Abweich.\\der $\Juno$}\\ \hline
Oct. 23 & $9^{\mathrm u}\ 33^{\mathrm m}\ 4^{\mathrm s}338$ & $355^{\circ}\ 19^{\prime}\ 23^{\prime\prime}69$ & $9^{\circ}\ 35^{\prime}\ 53^{\prime\prime}6$ \\
24 & $9\ 28\ 57.709$ & $355\ 16\ 42.51$ & $.\ .\ .\ .$ \\
30 & $9\ 4\ 54.644$ & $355\ 9\ 47.25$ & $10\ 18\ 43.8$ \\
Nov. 5 & $8\ 41\ 56.099$ & $355\ 19\ 2.57$ & $.\ .\ .\ .$ \\
18 & $7\ 55\ 51.375$ & $356\ 34\ 46.58$ & $10\ 58\ 16.2$ \\
\end{tabular}\endgroup
\end{center}

\hfill[\textsc{von Zach.}]

\par\bigskip
\Needspace{12\baselineskip}
\hypertarget{native-265-lower}{}
\begin{center}
\large JUNO.
\end{center}

\begin{center}
\parbox{.78\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XI. S. 184—193. 1805 Februar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent —\quad—\quad—\par
\par\indent Die interessantesten und wichtigsten Beiträge lieferte wie immer auch diesmal der mit ausdauerndem Fleisse fortarbeitende Dr. \textsc{Gauss}, und mit diesen fangen wir daher auch hier unsere Darstellung
der letzten Beobachtungen und Berechnungen, die Juno betreffend, an. Vergebens hatte dieser Astronom im Monat November 1804 auf Mittheilung guter Meridian-Beobachtungen der Juno gewartet, um
mittelst solcher fernere verbesserte Elemente der Juno liefern zu können; allein da er bis zum Decbr.
keine erhielt, und die aus den dritten Elementen berechneten Positionen einige Minuten von den beobachteten abwichen, so gründete er auf mehrere, theils selbst am Kreismikrometer gemachte, theils von
Dr. \textsc{Olbers} erhaltene Beobachtungen der Juno folgende IV. Elemente derselben.

\begin{center}
\emph{IV. Elemente der Juno-Bahn.}
\end{center}

\begin{center}
\begingroup\fontsize{8.6}{10.6}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lr|lr@{}}
Epoche 1805 . . . . . . . . . & $42^{\circ}\ 41^{\prime}\ 34^{\prime\prime}$ & tägliche Bewegung . . . . . . . . & $812^{\prime\prime}091$ \\
Sonnenferne . . . . . . . . . & $233\ 23\ 47$ & Logarithmus der halben Achse . . . . & $0.426935$ \\
aufsteigender Knoten . . . . . . & $171\ 4\ 12$ & Excentricität . . . . . . . . . . & $0.256841$ \\
Neigung . . . . . . . . . . . & $13\ 4\ 9$ & & \\
\end{tabular}\endgroup
\end{center}

\indent Nach diesen berechnete Dr. \textsc{Gauss} den geocentrischen Lauf derselben für die Monate Decbr. 1804,
Januar und Februar 1805. Die Ephemeride für den mittlern Monat theilten wir schon im vorigen Hefte
mit, und wir lassen daher hier nur die für den Decbr. und Febr. folgen [sind in diesem Werke nicht
abgedruckt.] —\quad—\quad—

\Needspace{9\baselineskip}
\par\indent Die von Dr. \textsc{Gauss} im Decbr. und Januar gemachten drei Beobachtungen waren folgende:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{l|r|r|r}
& mittl. Zeit & AR. $\Juno$ & \shortstack{Declinatio\\australis}\\ \hline
1804 December 29 & $6^{\mathrm u}\ 53^{\mathrm m}\ 43^{\mathrm s}$ & $7^{\circ}\ 23^{\prime}\ 11^{\prime\prime}$ & $7^{\circ}\ 28^{\prime}\ 2^{\prime\prime}$ \\
30 & $6\ 19\ 50$ & $7\ 44\ 5$ & $7\ 19\ 57$ \\
1805 Januar 5 & $5\ 6\ 57.5$ & $9\ 59\ 42$ & $6\ 30\ 56$ \\
\end{tabular}\endgroup
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{266}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO ELEMENTE IV.\enspace CERES ELEMENTE X.\par}%
\makebox[12mm][r]{{\large\bfseries 261}}\par\nobreak\medskip
\par\indent Er schrieb uns hierbei, dass ihm die letztere Beobachtung zwar an und für sich
gut scheine, allein dass sie durch die mit einem Stern aus der Histoire
céleste dabei angewandte Vergleichung sehr zweifelhaft werde. Dr. \textsc{Gauss}
verglich am 5. Januar die Juno achtmal mit dem Stern achter Grösse, dessen
Position in der Histoire céleste pag. 135,

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|r|r}
& AR. & Zenith-Dist.\\ \hline
8 & $0^{\mathrm u}\ 40^{\mathrm m}\ 14^{\mathrm s}$ & $55^{\circ}\ 19^{\prime}\ 15^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}

\noindent angegeben ist. Allein schon nach dem blossen Augenmass schien es ihm, als
mache dieser Stern mit drei andern, rhomboidalisch darüber stehenden eine
andere Configuration, als aus den Angaben in der Histoire céleste folge. Da
Dr. \textsc{Gauss} eine genauere Ortsbestimmung dieses Sterns wünschte, so benutzten
wir hierzu den ersten heitern Abend, und fanden die Vermuthung des letztern
völlig gegründet, indem wir die Declin. nicht $6^{\circ}\,28^{\prime}$, sondern
$6^{\circ}\,23^{\prime}\,9^{\prime\prime}$ südlich erhielten, wonach denn die am 5. Januar
beobachtete Declination der Juno $6^{\circ}\,25^{\prime}\,47^{\prime\prime}$ betragen würde. Aus den
IV. Elementen folgt für den

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{l|r|r}
& AR. $\Juno$ & Declinat.\\ \hline
1804 December 30 & $7^{\circ}\ 44^{\prime}\ 14^{\prime\prime}$ & $7^{\circ}\ 20^{\prime}\ 16^{\prime\prime}$ \\
1805 Januar 5 & $9\ 59\ 44$ & $6\ 25\ 58$ \\
\end{tabular}\endgroup
\end{center}

\noindent womit die beobachteten Positionen nach der letztern Reduction sehr gut
harmoniren. Doch müssen wir bei unserer Bestimmung jenes zweifelhaften
Sterns bemerken, dass die grosse Helligkeit, die bei dessen Culmination noch
Statt fand, diese Beobachtungen unter die ganz zuverlässigen gerade nicht
zählen lässt. —\quad—\quad—

\par\indent [Mit diesen IV. Elementen hat \textsc{Gauss} nach den oben Seite 106 abgedruckten
Vorschriften den Zodiacus der Juno berechnet, Mon. Corr. B. XI. S. 225—228.
1805 März.]

\hfill [\textsc{von Zach.}]

\par\bigskip
\Needspace{23\baselineskip}
\begin{center}
\large CERES.
\end{center}

\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XI. S. 283—292. 1805 März.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

{\rightskip=0pt plus 1em
\par\indent Auch bei der Ceres ist nun die Epoche ihrer Sichtbarkeit vorüber, und selbst
an grössern Aequatorial-Instrumenten dürfte ihre Beobachtung, da sie in
beträchtlicher Entfernung vom Meridian geschehen müsste, mit Schwierigkeiten
verknüpft sein. Wir müssen jetzt sechs bis sieben Monate darauf Verzicht
thun, diesen Wandelstern am Himmel zu verfolgen, und nur dahin streben, uns
bei der nächsten Wiedererscheinung seiner sogleich zu versichern. Dies wird
mittelst der von Dr. \textsc{Gauss} abermals verbesserten Elemente und danach
berechneten Ephemeride keine Schwierigkeit haben, da man jetzt die Bahn der
Ceres als sehr genau bestimmt annehmen kann, und wir liefern hier noch
alles, was künftig zu Erleichterung ihrer Beobachtung beitragen kann.\par}

\par\indent Da die nach den IX. Elementen berechnete Ephemeride des geocentrischen Laufs
der Ceres im September und October ihre gerade Aufsteigung um neun Minuten
zu klein und die Abweichung um vier Minuten zu gross angab, so nahm Dr.
\textsc{Gauss} die drei im Jahr 1802, 1803 und 1804 erfolgten Oppositionen der Ceres
zu Hülfe und gründete darauf folgende X. Elemente
\par
\GaussVIGathering{VI.}{41}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{267}%
\makebox[12mm][l]{{\large\bfseries 262}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES ELEMENTE X.\enspace PALLAS ELEMENTE VIII.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoche Seeberger Meridian 1804 . . . . . . . . & $312^{\circ}\ 1^{\prime}\ 33^{\prime\prime}5$ \\
Tägliche Bewegung . . . . . . . . . . . . . & $771^{\prime\prime}0524$ \\
Sonnenferne . . . . . . . . . . . . . . . & $326^{\circ}\ 26^{\prime}\ 3^{\prime\prime}1$ \\
Excentricität . . . . . . . . . . . . . . . & $0.0784757$ \\
Logarithmus der halben Axe . . . . . . . . . & $0.04420004$ \\
$\AscendingNode$ 1804 . . . . . . . . . . . . . . . . . & $80^{\circ}\ 59^{\prime}\ 12^{\prime\prime}$ \\
Neigung . . . . . . . . . . . . . . . . . & $10\ 37\ 45$ \\
\end{tabular}\endgroup
\end{center}

\indent Nach diesen berechnete Dr. \textsc{Gauss} den geocentrischen Lauf dieses Planeten vom 28. Juli 1805 bis
24. Mai 1806 [und gibt die gerade Aufsteigung so wie die Abweichung auf Minuten genau, den Abstand
von der Erde in drei Decimalstellen die Lichtstärke in fünf Decimalstellen für 12 Uhr Seeberger Zeit
von drei zu drei Tagen an.]

—\quad—\quad—

Er [\textsc{Gauss}] schrieb uns hierbei, dass \textsc{Bessel}, rühmlichst bekannt durch seine Abhandlung über
die Bahn des Cometen von 1607 (M. C. 1804 X. B. S. 425 f.) ihm bei Berechnung dieser Ephemeride dadurch
behülflich gewesen sei, dass er alle nöthige Sonnen-Örter dazu geliefert habe. Gewiss, jeder der
die Rechnungen kennt, die die Bestimmung der Elemente eines Planeten und dann jeder daraus herzuleitende
Ort erfordert, muss es bewundern, wie ein einzelner Mann in so kurzen Zeiträumen so vielfache
mühsame Rechnungen zu vollenden vermögend war. —\quad—\quad—

\hfill[\textsc{von Zach.}]

\par\bigskip
\Needspace{27\baselineskip}
\hypertarget{native-267-lower}{}
\begin{center}
\large PALLAS.
\end{center}

\begin{center}
\parbox{.73\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XI. S. 376—383. 1805 April.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Zwar konnte \emph{Pallas} schon seit mehrern Monaten nicht mehr beobachtet werden; allein der Fleiss
des Dr. \textsc{Gauss} setzt uns in Stand, unsern Lesern hier noch einiges über diesen neuen Planeten in theoretischer
Hinsicht mittheilen zu können, was vorzüglich dazu dienen wird, dessen Wiederauffindung bei
der nächsten, wahrscheinlich etwas entfernten Epoche von Sichtbarkeit zu erleichtern. Dr. \textsc{Gauss}, dessen
unermüdeter Arbeitsamkeit und anhaltendem Streben nach Vervollkommnung der berechneten Planetenbahnen
nur Mangel an Stoff Grenzen zu setzen vermag, äusserte mehrmal seine Unzufriedenheit
über die in so geringer Anzahl vorhandenen Beobachtungen der Pallas, die es ihm unmöglich machte,
eine fernere Berichtigung der VII. Elemente dieses Planeten zu unternehmen. Freilich war die Beobachtung
dieses lichtschwachen Weltkörpers mit mancherlei Schwierigkeiten verknüpft, und die von \textsc{Olbers},
\textsc{Oriani}, \textsc{David} und auf der hiesigen Sternwarte angestellten Beobachtungen sind die einzigen, die
im ganzen verflossenen Jahre gemacht wurden. Sehr erwünscht war ihm daher die zu \emph{Brera} am 30.
August 1804 beobachtete Opposition der Pallas, zu welcher Zeit der mittlere Fehler der VII. Elemente
in der Länge $-7^{\prime}\,28^{\prime\prime}3$ und in der Breite $+2^{\prime}\,14^{\prime\prime}7$ betrug, und er gründete hierauf und auf alle vorhandene
frühere Beobachtungen folgende VIII. Elemente der Pallas:
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{268}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS ELEMENTE VIII.\enspace JUNO ELEMENTE V.\par}%
\makebox[12mm][r]{{\large\bfseries 263}}\par\nobreak\medskip
\begin{center}
\begingroup\fontsize{8.5}{10.5}\selectfont\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}l|l@{}}
\vtop{\kern0pt\hbox{\begin{tabular}{@{}lr@{}}
\shortstack[l]{Epoche Seeberger\\Meridian} &
$\left\{\begin{array}{@{}lr@{}}
1803\ . & 221^{\circ}\ 31^{\prime}\ 23^{\prime\prime}2\\
1804\ . & 299\ 58\ 38.1
\end{array}\right.$\\
\shortstack[l]{tägliche tropische\\Bewegung . . .} & $771^{\prime\prime}6802$ \\
Sonnenferne 1803 . . . \raisebox{.3ex}{.} . . . & $301^{\circ}\ 1^{\prime}\ 44^{\prime\prime}1$ \\
\end{tabular}}} &
\vtop{\kern0pt\hbox{\begin{tabular}{@{}lr@{}}
\shortstack[l]{aufsteigender Knoten\\1803 . . . .} & $172^{\circ}\ 29^{\prime}\ 6^{\prime\prime}8$ \\
Excentricität . . . . . . . . . & $0.246101$ \\
\shortstack[l]{Logarithmus der\\halben Axe . . .} & $0.4417647$ \\
Neigung der Bahn . . . . . . . & $34^{\circ}\ 37^{\prime}\ 43^{\prime\prime}2$ \\
\end{tabular}}}\\
\end{tabular}\endgroup
\end{center}

\indent Hiernach berechnete Dr. \textsc{Gauss} ferner folgende Ephemeride für den geocentrischen Lauf der \emph{Pallas} [von 1805 Juli 28 bis 1806 April 30 und gibt die Örter in entsprechender Weise an wie die der Ceres für dieselben Jahre, d. B. S. 262.]

—\quad—\quad—

Dr. \textsc{Gauss} schrieb uns, dass sich diese Ephemeride noch einmal auf rein elliptische Elemente gründe, indem er glaube, dass es bei der Pallas jetzt noch nicht zweckmässig sei, auf die Störungen Rücksicht zu nehmen, da theils alle bisherige Beobachtungen sich noch ganz gut durch eine reine Ellipse darstellen lassen, theils die Bahn der Pallas, bei der kurzen Dauer ihrer Erscheinung, noch keine so genaue Bestimmung verstattete, um hoffen zu dürfen, durch die Entwickelung aller Perturbations-Gleichungen eine Genauigkeit zu erhalten, die für jene mühevolle Arbeit belohnen könnte. —\quad—\quad—\quad—\quad—\quad— Wäre die Masse der Ceres etwas beträchtlicher, so könnte diese, theils wegen der geringen gegenseitigen Entfernung, theils wegen der beinahe gleichen mittlern Bewegung beider Planeten, bedeutende Störungen in der Pallas-Bahn bewirken.

—\quad—\quad—

Inspector \textsc{Harding}, dem Dr. \textsc{Gauss} sogleich obige neue Ephemeride der Pallas mittheilte, beschäftigte sich mit der so verdienstlichen Arbeit, eine Sternkarte für ihren Lauf zu entwerfen. Leider wird es ihm hier oft an Sternbestimmungen fehlen, da er in diesen südlichen Zonen nicht so von der Histoire céleste unterstützt wird, als es von dieser schätzbaren Sammlung ausserdem der Fall ist.

\hfill[\textsc{von Zach.}]

\par\bigskip
\Needspace{21\baselineskip}
\hypertarget{native-268-lower}{}
\begin{center}
\large JUNO.
\end{center}

\begin{center}
\parbox{.72\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XI. S. 475—482. 1805 Mai.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Wir liefern hier eine kleine Nachlese von Beobachtungen der \emph{Juno}, die auf entferntern Sternwarten gemacht wurden und erst später zu unserer Kenntniss gelangten. Sie umfassen den letzten Zeitraum ihrer diesmaligen Sichtbarkeit, und konnten zum Theil schon nicht mehr im Meridian, sondern nur an Aequatorial-Instrumenten ausserhalb desselben gemacht werden. Vorzüglich war der helle Mondschein, der in den ersten Tagen des Februars Statt fand, Ursache, dass \emph{Juno} nicht mehr gesehen und dann nicht wieder aufgefunden werden konnte. Nur Dr. \textsc{Gauss} war noch am 20. Febr. so glücklich, eine Beobachtung der Juno zu erhalten, die letzte, die uns überhaupt mitgetheilt worden ist.

\par\indent Aus Palermo von \textsc{Piazzi} erhielten wir noch eine Reihe, an seinem ganzen Kreise gemachter Meridian-Beobachtungen, die wir hier folgen lassen:
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{269}%
\makebox[12mm][l]{{\large\bfseries 264}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO ELEMENTE V.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1805 & \shortstack{Mittlere Zeit\\in Palermo} & \shortstack{Scheinb. gerade\\Aufsteig. der $\Juno$} & \shortstack{Scheinb. südl.\\Abweich. der $\Juno$}\\ \hline
Nov. 22 & $7^{\mathrm u}\ 42^{\mathrm m}\ 39^{\mathrm s}9$ & $357^{\circ}\ 12^{\prime}\ 28^{\prime\prime}5$ & $.\ .\ .\ .\ .$ \\
24 & $7\ 36\ 12.5$ & $357\ 33\ 36.6$ & $10^{\circ}\ 49^{\prime}\ 34^{\prime\prime}9$ \\
25 & $7\ 33\ 1.5$ & $357\ 44\ 54.9$ & $10\ 47\ 21.5$ \\
26 & $7\ 29\ 52.3$ & $357\ 56\ 36.9$ & $10\ 44\ 49.9$ \\
28 & $7\ 23\ 37.0$ & $358\ 20\ 49.5$ & $10\ 38\ 59.5$ \\
29 & $7\ 20\ 31.4$ & $358\ 33\ 26.1$ & $10\ 35\ 43.2$ \\
Dec. 4 & $7\ 5\ 28.2$ & $359\ 42\ 42.3$ & $10\ 15\ 52.4$ \\
10 & $6\ 47\ 21.8$ & $1\ 5\ 11.9$ & $.\ .\ .\ .\ .$ \\
\end{tabular}\endgroup
\end{center}

\par\indent In der Beobachtung vom 10. Decemb. scheint ein Fehler zu liegen, indem sich diese beträchtlich von dem aus den Elementen berechneten Orte entfernt. Sorgfältig verglich Dr. \textsc{Gauss} diese Beobachtungen mit seinen IV. Elementen, und erhielt folgende Resultate:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r}
1805 & \shortstack{Berechn. gerade\\Aufsteigung\\der $\Juno$} & \shortstack{Berechn. südl.\\Abweichung\\der $\Juno$} & \multicolumn{2}{c}{\shortstack{Fehler der IV. Ele-\\mente des Dr. \textsc{Gauss}\\in AR\qquad in Decl.}}\\ \hline
Nov. 22 & $357^{\circ}\ 12^{\prime}\ 11^{\prime\prime}6$ & $.\ .\ .\ .\ .$ & $-16^{\prime\prime}9$ & $.\ .\ .$ \\
24 & $357\ 33\ 28.3$ & $10^{\circ}\ 49^{\prime}\ 47^{\prime\prime}3$ & $-8.3$ & $+12^{\prime\prime}4$ \\
25 & $357\ 44\ 42.4$ & $10\ 47\ 25.9$ & $-12.5$ & $+4.4$ \\
26 & $357\ 56\ 18.3$ & $10\ 44\ 55.0$ & $-18.6$ & $+5.1$ \\
28 & $358\ 20\ 39.6$ & $10\ 39\ 5.0$ & $-9.9$ & $+5.5$ \\
29 & $358\ 33\ 22.3$ & $10\ 35\ 55.8$ & $-3,8$ & $+12.6$ \\
Dec. 4 & $359\ 42\ 27.6$ & $10\ 16\ 9.3$ & $-14.7$ & $+16.9$ \\
10 &  &  &  &  \\
\end{tabular}\endgroup
\end{center}

\par\indent Ohnerachtet diese Abweichungen so gering sind, dass sie kaum eine Verbesserung der IV. Elemente der Juno zu erfordern scheinen, da alle unsere ältern Planeten-Tafeln in gerader Aufsteigung gleiche, vielleicht oft noch beträchtlichere Abweichungen zeigen, so gründete doch der fleissige Dr. \textsc{Gauss} auf diese Beobachtungen und eine, von ihm selbst am 20. Februar erhaltene, folgende verbesserte V. Elemente der Juno:

\Needspace{18\baselineskip}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoche 1805, Meridian von Seeberg . . . . & $42^{\circ}\ 32^{\prime}\ 36^{\prime\prime}$ \\
\multicolumn{2}{l}{$\left.\begin{array}{lr}\text{\AscendingNode\ 1805 . . . . . . . . . . . . . .}&171\ 4\ 15.6\\\text{Sonnenferne . . . . . . . . . . . . .}&233\ 11\ 39\end{array}\right\}\begin{array}{l}\text{siderisch ruhend}\\\text{vorausgesetzt}\end{array}$} \\
Neigung der Bahn . . . . . . . . . . & $13\ 3\ 38$ \\
tägliche tropische Bewegung . . . . . . . & $815^{\prime\prime}9595$ \\
Jährliche . . . . . . . . . . . . . . & $82^{\circ}\ 43^{\prime}\ 45^{\prime\prime}2$ \\
Excentricität . . . . . . . . . . . . & $0.254236$ \\
Logarithmus der halben Axe . . . . . . & $0.4256078$ \\
\end{tabular}\endgroup
\end{center}

\par\indent Die hier erwähnte Beobachtung von Dr. \textsc{Gauss} war folgende:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c}
Mittlere Zeit & AR $\Juno$ & Decl. bor. $\Juno$\\ \hline
1805, Febr. 20. $7^{\mathrm u}\ 11^{\mathrm m}\ 12^{\mathrm s}$ & $30^{\circ}\ 27^{\prime}\ 2^{\prime\prime}$ & $1^{\circ}\ 47^{\prime}\ 48^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}

\par\indent Der aus den IV. Elementen für diese Zeit berechnete Ort der \emph{Juno} war:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c|c}
& & \multicolumn{2}{c}{Unterschied}\\ AR $\Juno$ & Decl. bor. $\Juno$ & in AR & in Decl.\\ \hline
$30^{\circ}\ 27^{\prime}\ 41^{\prime\prime}6$ & $1^{\circ}\ 47^{\prime}\ 20^{\prime\prime}$ & $+39^{\prime\prime}6$ & $-27^{\prime\prime}7$ \\
\end{tabular}\endgroup
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{270}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ERSTER COMET VON 1805.\par}%
\makebox[12mm][r]{{\large\bfseries 265}}\par\nobreak\medskip
\par\indent Nach jenen fünften Elementen berechnete Dr. \textsc{Gauss} nachfolgende Ephemeride für den geocentrischen Lauf der Juno [von 1805 October 20 bis 1806 Juli 23 wie für Ceres und Pallas d. B. S. 262. 263].

[In dem übrigen Theil dieses Aufsatzes gibt von \textsc{Zach} noch Beobachtungen von \textsc{Oriani} in Mailand und von \textsc{Olbers} in Bremen so wie die Vergleichung dieser Beobachtungen mit \textsc{Gauss} IV. Elementen und auch die von Dr. \textsc{Burckhardt} berechneten Elemente der Bahn der Juno nach dem \emph{Moniteur} vom 28. Dec. 1804.]

[Die auf Berliner Zeit bezogenen von \textsc{Gauss} berechneten Elemente: die X\textsuperscript{ten} der Ceres die VIII\textsuperscript{ten} der Pallas und die V\textsuperscript{ten} der Juno hat \textsc{Bode} in dem Astronomischen Jahrbuch für 1808 Berlin 1805 S. 270 veröffentlicht.]

\par\medskip
\Needspace{10\baselineskip}
\begin{center}\large ERSTER COMET VOM JAHR 1805.\end{center}
\begin{center}\parbox{.85\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XIII. S. 79—83. 1806 Januar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak

Dr. \textsc{Gauss} berichtet uns vom 5. December aus Braunschweig, dass er, wiewohl vergeblich versucht habe, diese \textsc{Bessel}'schen Elemente den Frankfurter und Marseiller Beobachtungen anzupassen; allein diese Beobachtungen scheinen gar wenig genau zu sein. „Da diese Elemente“ schreibt Dr. \textsc{Gauss}, „mehrere Grade von \textsc{Huth}'s letzten Beobachtungen abweichen, so machte ich einen Versuch, sie nach diesen zu verbessern, obgleich \textsc{Huth}'s Angaben, die nur in runden Fünfern von Minuten gesetzt sind, blos Ocular-Schätzungen zu sein scheinen; dieses wollte aber nicht gelingen. Auch die mir von Ihnen gütigst mitgetheilten \textsc{Thulis}'schen Beobachtungen (November-Heft 1805 S. 502) scheinen nicht sonderlich zu sein, wenigstens habe ich auch damit zu keinem befriedigenden Resultate gelangen können; man sieht dies auch schon aus der Vergleichung mit \textsc{Olbers}' Beobachtungen, die am 29. October um sechs Minuten in gerader Aufsteigung und neun Min. in der Abweichung, am 31. October um eine Min. in gerader Aufsteigung und zwölf Minuten in der Abweichung mit diesen differiren, wenn man sie auf einerlei Zeit reducirt; indessen weichen \textsc{Bessel}'s Elemente am 9. November um 71 Minuten in der Länge von \textsc{Thulis}' Beobachtungen ab, welches doch mehr ist, als man Fehler der Beobachtung voraussetzen darf. Ich habe daher einen Versuch gemacht, den Fehler zu corrigiren, habe aber doch einen Fehler von beinahe 29 Minuten in der Breite nicht vermeiden können. Diese sind die Elemente

\Needspace{9\baselineskip}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Durchgang durch das Perihelium November . . . . & $17.746$ in Seeberg. \\
Länge des aufsteigenden Knotens . . . . . . . . & $340^{\circ}\ 11^{\prime}$ \\
Neigung der Bahn . . . . . . . . . . . . . & $17\ 34$ \\
Länge der Sonnennähe . . . . . . . . . . . . & $157\ 17$ \\
Logarithmus des kleinsten Abstandes . . . . . . . & $9.53969$ \\
Bewegung . . . . . . . . . . . . . . . . & rechtläufig \\
\end{tabular}\endgroup
\end{center}

„Diese Resultate verdienen indessen gleichfalls wenig Vertrauen.“
\par
\GaussVIGathering{VI.}{42}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{271}%
\makebox[12mm][l]{{\large\bfseries 266}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Wir haben alle diese Umstände blos deshalb angeführt, um andern Berechnern eine vergebliche Mühe zu ersparen, im Fall sie es versuchen wollten, die Frankfurter und Marseiller Beobachtungen zu irgend einer Übereinstimmung zu bringen. Da die \textsc{Bessel}'sche Bahn die \textsc{Olbers}'schen Beobachtungen bis zum 13. November so befriedigend darstellt, so dürfen diese Elemente als genau entwickelt angesehen werden, und wenn wir künftig in Besitz besserer und längerer Beobachtungen kommen sollten, nur sehr geringe Verbesserungen erleiden.

\hfill[\textsc{von Zach.}]

\par\medskip
\Needspace{10\baselineskip}
\begin{center}\large ZWEITER COMET VOM JAHR 1805.\end{center}
\begin{center}\parbox{.85\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XIII. S. 83—91. 1806 Januar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent ---\enspace---\enspace---\par\nobreak

Dr. \textsc{Gauss} beobachtete diesen Cometen den 8. December; er wurde mit 359 im Wassermann und einem andern Stern der \emph{Hist. célest.} verglichen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1805 & \shortstack{Mittl. Zeit in\\Braunschweig} & \shortstack{Scheinb. ger.\\Aufsteigung} & \shortstack{Scheinb. südl.\\Abweichung}\\ \hline
December 8 & $6^{\mathrm u}\ 55^{\mathrm m}\ 17^{\mathrm s}$ & $353^{\circ}\ 7^{\prime}\ 40^{\prime\prime}$ & $23^{\circ}\ 36^{\prime}\ 24^{\prime\prime}$ \\
8 & $7\ 58\ 3$ & $352\ 57\ 57$ & $24\ 6\ .\ .$ \\
\end{tabular}\endgroup
\end{center}

\par\indent Die zweite Declination ist blos Schätzung. Aus dieser Beobachtung, der ersten \textsc{Bouvard}'schen vom 16. November, und der obigen des Dr. \textsc{Olbers} vom 2. December berechnete Dr. \textsc{Gauss} folgende parabolische Elemente:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Durchgang durch das Perihelium den 31. December 1805 , & $7^{\mathrm u}\ 20^{\mathrm m}\ 39^{\mathrm s}$ Seeberger Zeit \\
Länge des Periheliums , . . . . . . . . . . . . & $109^{\circ}\ 23^{\prime}\ 40^{\prime\prime}$ \\
Länge des aufsteigenden Knotens . . . . . . . . . . & $250\ 33\ 14$ \\
Neigung der Bahn . , . . . . . \raisebox{.3ex}{.} . . . . . . . & $16\ 33\ 33$ \\
Logarithmus des kleinsten Abstandes . . . . . . . . & $9.9502477$ \\
Bewegung . . . . . . . . . . . . . . . . . . & rechtläufig. \\
\end{tabular}\endgroup
\end{center}

\par\indent Nach der Methode des Aufsatzes im Mai-Heft der M. C. 1804 [Seite 94 und 120 d. B.] werden die Coordinaten durch folgende Formeln dargestellt:

\[
\begin{gathered}
x = \frac{\alpha \sin(v + 198^{\circ}\,37^{\prime}\,20^{\prime\prime})}{\cos\frac{1}{2}v^2},\\[4pt]
y = \frac{\varbeta \sin(v + 103^{\circ}\,41^{\prime}\,12^{\prime\prime})}{\cos\frac{1}{2}v^2},\\[4pt]
z = \frac{\gamma \sin(v + 148^{\circ}\,41^{\prime}\,54^{\prime\prime})}{\cos\frac{1}{2}v^2}
\end{gathered}
\]

\noindent wo $v$ die Anomalie des Cometen bedeutet, und Log. $\alpha = 9.933968$, Log. $\varbeta = 9.930525$, Log. $\gamma = 9.551021$.

Den Abstand des Cometen von der Erde findet Dr. \textsc{Gauss} nach seinen Elementen mit Rücksicht auf die Parallaxe Nov. 16: 0.24990, Dec. 2: 0.08913, Dec. 8 I. Beob.: 0.04850, Dec. 8 II. Beob.: 0.04841.

Hingegen die Lichtstärke, wenn man die in der Distanz 1. von der Erde und Sonne zur Einheit annimmt November 16: 16.6, December 2: 117.8, December 8: 439.2.

\begin{center}
—\quad—\quad—
\end{center}

\hfill[\textsc{von Zach.}]

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{272}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES\enspace PALLAS\enspace JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 267}}\par\nobreak\medskip
\begin{center}
CERES, PALLAS, JUNO UND ZWEITER COMET VON 1805.
\end{center}
\GaussVICitation{.72}{Astronomisches Jahrbuch für 1809. S. 137—140. Berlin 1806.}

\begin{center}
GAUSS AN BODE.
\end{center}
\begin{flushright}
Braunschweig, den 14. März 1806.
\end{flushright}

\par\indent Mit Vergnügen theile ich Ew. --- einige im vorigen Winter von mir angestellte Beobachtungen mit, die Ihnen hoffentlich nicht unangenehm sein werden. Sie sind zwar nicht zahlreich; allein das schlechte Wetter, worüber alle meine astronomischen Correspondenten klagen, ist auch hier den ganzen Winter herrschend gewesen: ausserdem kann ich, bei meinen kärglichen Hülfsmitteln, die praktischen Beschäftigungen hier nur als Nebensache betreiben. Zuerst meine Beobachtungen der drei neuen Planeten:

\Needspace{13\baselineskip}
\begin{center}\emph{Ceres.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
\multicolumn{2}{c|}{Mittlere Zeit} & AR. & Decl.\\ \hline
\textsuperscript{1}805. October 24. & $11^{\mathrm u}\ 22^{\mathrm m}\ 32^{\mathrm s}$ & $109^{\circ}\ 28^{\prime}\ 29^{\prime\prime}$ & $23^{\circ}\ 27^{\prime}\ 0^{\prime\prime}$ Nord.\\
28. & $11\ 31\ 22$ & $110\ 7\ 7$ & $23\ 36\ 58$\\
November 14. & $9\ 22\ 30$ & $111\ 44\ 56$ & $24\ 32\ 1$\\
18. & $9\ 0\ 37$ & $111\ 50\ 48$ & $24\ 48\ 47$\\
\end{tabular}\endgroup
\end{center}

\Needspace{11\baselineskip}
\begin{center}\emph{Pallas.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
1806. Februar 14. & $8^{\mathrm u}\ 11^{\mathrm m}\ 16^{\mathrm s}$ & $70^{\circ}\ 16^{\prime}\ 31^{\prime\prime}$ & $19^{\circ}\ 59^{\prime}\ 13^{\prime\prime}$ Süd.\\
16. & $7\ 32\ 28$ & $70\ 42\ 39$ & $19\ 20\ 44$\\
17. & $8\ 52\ 38$ & $70\ 56\ 44$ & $19\ 1\ 8$\\
20. & $7\ 49\ 35$ & $71\ 39\ 2$ & $18\ 5\ 0$\\
\end{tabular}\endgroup
\end{center}

\Needspace{8\baselineskip}
\begin{center}\emph{Juno.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
1806. Februar 17. & $9^{\mathrm u}\ 42^{\mathrm m}\ 0^{\mathrm s}$ & $173^{\circ}\ 46^{\prime}\ 45^{\prime\prime}$ & $0^{\circ}\ 28^{\prime}\ 32^{\prime\prime}$ Nord.\\
20. & $11\ 24\ 15$ & $173\ 15\ 53$ & $0\ 54\ 30$\\
\end{tabular}\endgroup
\end{center}

\par\indent Diesen Beobachtungen zufolge gab meine Ephemeride für die Ceres die ger. Aufst. im Oct. 1805 um 4$\frac{1}{2}^{\prime}$, im Nov. um 5$\frac{1}{2}^{\prime}$ zu gross, die Declin. 1$^{\prime}$ zu klein; für die Pallas die ger. Aufst. um 27$\frac{1}{2}^{\prime}$ zu gross, die Decl. um 5$^{\prime}$ zu gross (d. i. zu nördlich); für die Juno die ger. Aufst. um 1$\frac{1}{2}^{\prime}$ zu gross, die Decl. um 1$^{\prime}$ zu klein (d. i. zu südlich). [Diese Beobachtungen der Ceres stehen auch Monatl. Corr. B. XIII. S. 189.]

\par\indent Der beträchtliche Unterschied bei der Pallas ist ohne Zweifel Folge der Störungen, die jetzt anfangen sichtbar zu werden: hingegen die über alle Erwartung schöne Übereinstimmung bei der Juno ein Beweis für die Genauigkeit meiner letzten Elemente und meiner Beob. vom 20. Febr. 1805, wonach jene bestimmt waren. Von der Pallas und Juno ist mir bisher gar niemand weiter bekannt, der sie dieses Jahr beobachtet oder gesehen hätte. Pallas ist sehr lichthell und einem Sterne 7., oder 7..8\textsuperscript{ter} Grösse gleich; und muss auch bei voller Erleuchtung sich gut haben im Passage-Instrument und Quadranten beobachten lassen; aber Juno ist freilich schwach an Licht; bei meinen Beobachtungen etwa 11\textsuperscript{ter} Grösse, und daher schwerlich in einem Fernrohre mit Beleuchtung zu beobachten. Ceres ist wie immer gut sichtbar, und ich habe meine Beobachtungen nur deswegen nicht weiter fortsetzen können, weil sie für mein Locale zu hoch kommt. Prof. \textsc{Harding} hat sie öfters gut am Mauerquadranten beobachtet. Mit Vergnügen werde ich Ihnen meine Resultate und den Lauf für die nächste Erscheinung zusenden.

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{273}%
\makebox[12mm][l]{{\large\bfseries 268}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip

\par\indent Den zweiten Cometen des vorigen Jahres habe ich nur am 8. December zweimal beobachtet, wo er auch dem blossen Auge, etwa mit der Helligkeit eines Sternes 3. oder 4. Grösse gut sichtbar war. Meine Beobachtungen sind diese:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
\multicolumn{2}{c|}{Mittlere Zeit} & Gerade Aufst. & Decl.\\ \hline
1805. December 8. & $6^{\mathrm u}\ 55^{\mathrm m}\ 17^{\mathrm s}$ & $353^{\circ}\ 7^{\prime}\ 40^{\prime\prime}$ & $23^{\circ}\ 36^{\prime}\ 24^{\prime\prime}$ Südl.\\
& $7\ 58\ 3$ & $352\ 57\ 57$ & $24\ 6$\\
\end{tabular}\endgroup
\end{center}

\par\indent Die parabolischen Elemente, die ich nach dieser Beobachtung, einer \textsc{Olbers}'schen vom 2. Dec. und der im Moniteur bekannt gemachten \textsc{Bouvard}'schen vom 16. Nov. berechnet habe, stehen im Januarheft der M. C. [Seite 266 d. B.]. Allein seitdem habe ich durch Hrn. \textsc{von Zach}'s Güte noch die ganze Reihe der \textsc{Thulis}'schen Originalbeobachtungen erhalten, und eine in Greenwich am 8. Dec. gemachte Meridianbeobachtung ist durch die Zeitungen bekannt geworden. Mit diesen Hülfsmitteln habe ich denn folgende verbesserte Elemente herausgebracht.

\Needspace{11\baselineskip}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Zeit der Sonnennähe 1805. Dec. 31. . . . . . & $6^{\mathrm u}\ 54^{\mathrm m}\ 35^{\mathrm s}$ Seeberg. M. Z.\\
Länge der Sonnennähe . . . . . . . . . & $109^{\circ}\ 21^{\prime}\ 50^{\prime\prime}5$\\
Länge des aufsteigenden Knotens . . . . . . & $250\ 33\ 34.9$\\
Neigung der Bahn . . . . . . . . . . . & $16\ 30\ 31.9$\\
Logarithmus des kleinsten Abstandes . . . . & $9.9503300$\\
Bewegung . . . . . . . . . . . . . . & rechtläufig.\\
\end{tabular}\endgroup
\end{center}

\par\indent Hier folgt nunmehro die Vergleichung sämmtlicher Beobachtungen mit diesen Elementen. Zwar habe ich noch ein paar andre von \textsc{Thulis} erhalten, allein, da die Sterne womit die Vergleichung gemacht war, in den Sternverzeichnissen und der Hist. Cél. nicht vorkommen, so habe ich diese Beobachtungen nicht reduciren können. [Die Zeit ist für \textsc{Gauss}, \textsc{Olbers}, \textsc{Thulis} bez. die in Braunschweig, Bremen, Marseille.]
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

\par\indent Die Elemente dieses Cometen nähern sich zwar sehr denen des Cometen von 1772, indessen ist doch, besonders bei dem kleinsten Abstande, die Differenz noch zu bedeutend. Eine eigne genaue Un-
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{274}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 269}}\par\nobreak\medskip
\noindent tersuchung der Beobachtungen des Kometen von 1772 hat mir auch gezeigt, dass man die beiderseitigen Elemente einander nicht erheblich näher bringen kann, ohne die Übereinstimmung mit den Beobachtungen zu entstellen. Der Komet von 1772 ist auch keinem Hauptplaneten nahe gekommen, um von dessen Störung eine grosse Änderung seiner Elemente zu leiden. [Diese Bemerkungen theilt \textsc{Gauss} nach \textsc{von Zach} mit unterm 21. Febr. 1806 (Monatl. Corr. B. XIII. S. 310—313. 1806 März.) und gibt zugleich einige vorläufige Andeutungen über Arbeiten, deren Resultate vollständiger in dem weiter unten S. 270 abgedruckten Briefe vom 20. Mai 1806 enthalten sind.]

\par\indent Ich bin jetzt mit meiner Methode, die Planetenbahnen aus den Beobachtungen zu bestimmen beschäftigt und werde in kurzem hoffentlich an die öffentliche Bekanntmachung denken können. Die mannigfaltigen Vervollkommnungen, die ich seit 1801 dabei einzuführen Gelegenheit gehabt habe, machen, dass sie in ihrer Gestalt, nach ihren verschiedenen Theilen ihrer ersten Beschaffenheit fast ganz unähnlich sieht, daher ich es mich nicht gereuen lasse, mit der Publication derselben nicht zu sehr geeilt zu haben.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-274-lower}{}
\begin{center}
\large PALLAS.\quad JUNO.
\end{center}
\GaussVICitation{.72}{Monatliche Correspondenz. Band XIII. S. 313—315. 1806 März.}

\par\indent Da uns bis jetzt von der \emph{Pallas} weiter keine Beobachtungen bekannt geworden sind, als die drei auf der Seeberger Sternwarte angestellten, und in dem vorigen Hefte, S. 189 angezeigten, von der \emph{Juno} hingegen noch gar keine, so eilen wir unsern Lesern folgende Nachricht mitzutheilen.

\par\indent Dr.\ \textsc{Gauss} hat die \emph{Pallas} zum erstenmal am 13. Februar wieder gesehen. Da aber diese Beobachtung nur einmal und blos zu dem Zwecke gemacht war, um den Planeten am nächsten heitern Abend durch seine Bewegung aus den übrigen nahe liegenden Sternen, die der Ungewissheit wegen alle mit bemerkt werden mussten, herauszufinden, so hat er uns dieselbe als sehr wenig genau gar nicht geschickt. Am folgenden Abend, den 14. Februar war es ihm nun nicht schwer die fortgerückte Pallas, die sich wie ein Stern 7\textsuperscript{ter} bis 8\textsuperscript{ter} Grösse zeigt, zu erkennen; er verglich sie diesen Abend mit 54 Eridani, so wie an den folgenden Abenden mit Sternen der Hist.\ cél. Hier diese Beobachtungen: [dieselben wie in diesem Bande Seite 267.]

\par\indent Diesen Beobachtungen zu Folge gibt Dr.\ \textsc{Gauss} Ephemeride in der M.\,C.\ XI.\ B.\ S.\ 376 [S.\ 263 d.\ B.] die gerade Aufsteigung dieses Planeten um 27 Minuten, die Abweichung um 5 Minuten zu gross: „Es ist sonderbar“, bemerkt Dr.\ \textsc{Gauss}, „dass erstere Differenz gerade auf die entgegengesetzte Seite fällt, wie nach Ihren Beobachtungen im November vorigen Jahres (siehe vorig. Heft, S. 189); in der Grösse des Fehlers zeigt sich nunmehr, wie ich glaube, der Einfluss der Störungen.“

\par\indent Die \emph{Juno} hat er am 16. Februar zuerst wieder gesehen, und am 17. Februar als \emph{solche} wieder beobachtet. Hier seine Beobachtungen [dieselben wie in diesem Bande Seite 267].

\par\indent Hienach gäbe Dr.\ \textsc{Gauss} Ephemeride (M.\,C.\ XI.\ B.\ S.\ 477 [S.\ 265 d.\ B.]) die gerade Aufsteigung um eine oder anderthalb Minuten zu gross, die Abweichung um eine Minute zu klein, welche, gerade nach einem Jahre Zwischenzeit, eine ganz unbedeutende Abweichung ist, und woraus man zugleich schliessen kann, dass Dr.\ \textsc{Gauss} letzte Beobachtung vom 20. Februar 1805, worauf sich seine V.\ Ele-
\par\GaussVIGathering{VI.}{43}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{275}%
\makebox[12mm][l]{{\large\bfseries 270}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent mente gründeten, vorzüglich gut gewesen sein muss. Dr.~\textsc{Gauss} schreibt bei dieser Gelegenheit: „die Juno ist sehr lichtschwach, ich schätze sie etwa einem Stern eilfter Grösse gleich, doch lässt sie sich bei heiterer Luft am Kreis-Micrometer noch gut beobachten, schwerlich wird dies aber am Passagen-Instrumente und Kreis oder Quadranten, wenn man beleuchten muss, möglich sein. Mir werden indess diese Beobachtungen gewöhnlich sehr beschwerlich, da ich nur ein Spiegel-Telescop von \textsc{Short} dazu anzuwenden habe, dessen Gesichtsfeld sehr klein ist, daher es die meiste Zeit an passenden und gut bestimmten Sternen fehlt, die nahe liegen und durch das enge Feld mit durchgehen, der oftmals auch nicht kleinen Schwierigkeit zu gedenken, solche kleine Planeten nur erst aufzufinden, wenn gar keine bekannten Sterne nahe dabei sind, um als Leitsterne zu dienen.“

\par\indent Mit diesen Nachrichten verbinden wir hier noch eine, unsern astronomischen Lesern gewiss höchst angenehme, dass nemlich Dr.~\textsc{Gauss} uns berichtet, dass er sich jetzt hauptsächlich mit verschiedenen einzelnen Materien seiner Methode, die Planetenbahnen zu bestimmen, beschäftige, und in kurzem hoffe, die Ausarbeitung, Vollendung und Herausgabe eines eigenen Werks darüber ernstlich betreiben zu können.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\Needspace{13\baselineskip}\bigskip
\hypertarget{native-275-lower}{}
\begin{center}
\large ZWEITER COMET VON 1805.
\end{center}
\GaussVICitation{.72}{Monatliche Correspondenz. Band XIV. S. 75—86. 1806 Juli.}

\begin{center}
GAUSS AN VON ZACH.
\end{center}
\begin{flushright}
Braunschweig, den 20. Mai 1806.
\end{flushright}

\par\indent --- --- --- Es ist schon geraume Zeit, dass Sie mir die Marseiller Original-Beobachtungen der beiden im vorigen Jahre erschienenen Cometen handschriftlich mitzutheilen die Güte hatten. Ich nahm gleich nach Empfang derselben den zweiten von neuem in Rechnung, und hätte Ihnen die Resultate davon also schon vor zwei Monaten schicken können. Inzwischen ist es nicht Nachlässigkeit gewesen, dass ich dies bisher noch nicht gethan habe, sondern die Ursache davon war, dass ich mir vorgenommen hatte, meiner Untersuchung eine grössere Ausdehnung zu geben, und gerade diese Arbeit wurde durch verschiedene andere Abhaltungen verzögert und unterbrochen. Jetzt nehme ich indess nicht länger Anstand, Ihnen meine bisherigen Untersuchungen vorzulegen, die, wenn sie gleich nicht zu dem Ziele geführt haben, das ich anfangs wünschte und hoffte, doch auch so schon zu manchen nicht uninteressanten Betrachtungen Anlass geben werden. Nach diesen Präliminarien will ich nun von meinen Rechnungen der Reihe nach Bericht erstatten.

\par\indent Die Beobachtungen des Hrn.~\textsc{Thulis} sind an sich alle sehr gut, allein seine an der parallactischen Maschine beobachteten Stern-Positionen sind grösstentheils sehr fehlerhaft, besonders die geraden Aufsteigungen. So ist z.~B. die vom 29. November um 25$^{\mathrm{s}}$ in Zeit zu klein, vom 6. December um 30$^{\mathrm{s}}$, und vom 8. December um 38$^{\mathrm{s}}$ zu klein; auch die Declinationen müssen zum Theil um mehrere Minuten geändert werden. Daher ist es kein Wunder, dass vielen Sternen die Anmerkung beigesetzt worden ist, sie seien nicht aufzufinden, ob ich gleich bei weitem den grössten Theil habe reduciren können. Ich habe sämmtliche Beobachtungen neu reducirt, ausgenommen die vom 11. und 22. November (wozu ich
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{276}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{{\large\bfseries 271}}\par\nobreak\medskip
\noindent die Sterne nirgends gefunden habe) und die vom 5. December, wo der Stern zwar bei \textsc{Bode} (64 Piscium)
aber nirgends in der Hist.\ cél.\ vorkommt. Ich habe also zur Nachweisung der Sterne noch folgende
Zusätze zu machen:

\begin{enumerate}
\item[1)] Die Sterne vom 15. und 16. November sind identisch. Hist.\ cél.\ pag.\ 477 (die Conn.\ des tems an
XI besitze ich nicht).
\item[2)] Der Stern vom 23. November steht in der Hist.\ cél.\ pag.\ 20.
\item[3)] Der Stern am 3. December ist 113 Piscium \textsc{Bode}, und steht in der Hist.\ cél.\ pag.\ 37 und 200.
\item[4)] Am 7. December ist 374 Aquarii \textsc{Bode}, 981 \textsc{Mayer}.
\item[5)] Am 8. December ist 359 Aquarii \textsc{Bode}, derselbe, mit welchem Dr.\ \textsc{Olbers} und ich an diesem Abend
den Cometen verglichen haben.
\end{enumerate}

{\rightskip=0pt plus 1em
\par\indent Nachdem ich nunmehr die Beobachtungen sorgfältig reducirt hatte, verbesserte ich darnach meine
parabolischen Elemente. Es fand sich bei dieser Arbeit, dass sich die drei zum Grunde gelegten Örter
in der Parabel nicht ganz so genau, als man wol hätte wünschen können, darstellen liessen; es wurde
also nothwendig, die Differenzen so gut als möglich auf alle drei Beobachtungen zu vertheilen. Dies
habe ich auf's sorgfältigste gethan, und zwar nach einer eignen Methode, die ich auch in mein Werk
mit aufzunehmen denke. Auf diese Weise sind also folgende neue parabolische Elemente des zweiten
Cometen entstanden: Seeberger Zeit. Bewegung rechtläufig.\par}

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\GaussNewcommand{\arraystretch}{1.12}
\endgroup\end{center}

\Needspace{24\baselineskip}
\par\indent Hier folgt nunmehr die Vergleichung dieser Elemente mit den sämmtlichen Beobachtungen:

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup\end{center}

\par\indent Diese Vergleichung ist in aller Schärfe geführt, auf Aberration, Nutation und Parallaxe gehörig
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{277}%
\makebox[12mm][l]{{\large\bfseries 272}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Rücksicht genommen, und die Theile von Secunden, die grösserer Genauigkeit wegen mit beobachtet
sind, erst am Ende der Rechnung weggelassen. [Die Zeit ist die an den Beobachtungsorten.]

\par\indent Obgleich die Differenzen an sich nicht viel grösser sind, als gewöhnlich Beobachtungs-Fehler bei
Cometen wol sein können, so zeigt sich doch in ihrem Gange eine unverkennbare Regelmässigkeit, die
ein Beweis für die Güte der \textsc{Thulis}'schen Beobachtungen zu sein scheint. In der That
schimmerte nach meiner eigenen Erfahrung vom 8. December der Kern so bestimmt durch, dass sich
dieser Comet mit ziemlicher Schärfe hat müssen beobachten lassen, und es ist sehr zu bedauern, dass
nicht mehrere Meridian-Beobachtungen bekannt sind, als die Greenwicher vom 8. December (aus den
Zeitungen) und die Marseiller vom 9\textsuperscript{ten}. Aus dieser Regelmässigkeit liess sich
voraus sehen, dass man durch eine ohne die parabolische Hypothese bestimmte Bahn, sie mochte nun
eine Ellipse oder eine Hyperbel werden, wenigstens eine bedeutend grössere Übereinstimmung mit den
Beobachtungen würde erreichen können. Ich habe daher diese Arbeit um so lieber übernommen, da ich
gerade um diese Zeit mit einigen wichtigen Abänderungen und Zusätzen zu meiner Methode beschäftigt
war, wovon ich eine practische Anwendung zu haben wünschte, zumal da eben \emph{dieses} Beispiel
etwas Eigenthümliches hat, was bei den Asteroiden Ceres, Pallas und Juno, nicht vorkommen kann, und
worüber hier nicht der Ort ist, mich weitläuftiger zu erklären.

\par\indent Das Resultat dieser Arbeit ist wirklich von mehr als einer Seite merkwürdig genug. Ich erhielt
nämlich folgende \emph{elliptische} Bahn:

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\GaussNewcommand{\arraystretch}{1.12}
\endgroup\end{center}

\Needspace{28\baselineskip}
\par\indent Diese Elemente stimmen mit den Beobachtungen folgendermaassen:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup\end{center}
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{278}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{{\large\bfseries 273}}\par\nobreak\medskip
\par\indent Bei der Vergleichung dieser Differenzen mit den obigen in der Parabel gefundenen
zeigt sich auf den ersten Blick, dass die Ellipse um \emph{sehr vieles} besser
harmonirt. Unter \textsc{Thulis} Beobachtungen findet sich lediglich nur die
gerade Aufsteigung vom 4. December, wo die Differenz über $50^{\prime\prime}$ geht, und an
diesem Tage war ein Stern gebraucht, den ich aus der Conn. des tems, An. XIII,
genommen habe, von dem ich aber in der Hist. cél. keine Beobachtungen finden
konnte. Vielleicht bedarf dieser einer Berichtigung. Dr. \textsc{Olbers} hatte
selbst seine Declination vom 3. December als sehr zweifelhaft angegeben, und am
8. December konnte man die Rechnung mit Dr. \textsc{Olbers} Declinationen nicht
in Übereinstimmung bringen, ohne sich von der Greenwicher Meridian-Beobachtung,
womit auch \textsc{Thulis} und ich bis auf Kleinigkeiten harmoniren, um 3
Minuten zu entfernen. Auch die Declination am 9. December stimmt, wenn man sie
durch Refraction auf scheinbare bringt, mit \textsc{Thulis} Schätzung besser in
der Ellipse, als in der Parabel.

\par\indent Hieraus lassen sich nun folgende Folgerungen ziehen:

\par\indent Die Beobachtungen des Cometen lassen sich durch alle Ellipsen, die von der
obigen den Übergang zur Parabel machen, oder deutlicher, sie lassen sich in der
Ellipse mit \emph{jeder} mittlern Entfernung, die nur grösser als 2.82 ist,
immer noch besser darstellen, als in irgend einer Parabel, wiewol successive
immer weniger gut, so wie sie sich mehr von obiger Ellipse entfernt. Auch auf
der andern Seite wird man mit einer noch kleinern mittlern Entfernung als 2.82
bis auf eine gewisse Gränze die Beobachtungen noch besser darstellen können,
als in der Parabel, da die Differenzen zu beiden Seiten des Minimum nur nach
und nach anwachsen. Ich habe zwar hierüber keine Rechnung angestellt, glaube
aber doch, dass selbst die mittlere Distanz 2.0 oder eine Umlaufszeit von
weniger als drei Jahren sich noch eben so gut mit allen Beobachtungen
vertrage, als die Parabel.

\par\indent Ich habe schon öfters gedacht und geäussert, dass unter den hundert bisher
berechneten Cometen, wo man immer ohne weiteres die parabolische Hypothese
anwendet, und schon zufrieden ist, wenn sich diese mit den Beobachtungen
verträgt, bei weitem der grössere Theil wol von der Art sein möchte, dass sich
aus den Beobachtungen allein noch nicht einmal gewiss beweisen liesse, dass
ihre Bahn der Parabel sehr nahe kommen müsste. Es wäre daher zu wünschen, dass
man bei jedem berechneten Cometen eine Idee davon hätte, wie weit die
Schranken von einander liegen, innerhalb deren die Bahn liegen muss, wenn die
Rechnung sich nicht zu sehr von der Beobachtung entfernen soll. In dieser
Rücksicht ist meiner Meinung nach unser Comet, der in 24 Tagen eine
geocentrische Bewegung von beinahe 80 Graden gezeigt hat, ein sehr
merkwürdiges Beispiel, wie sehr wir über die wahren Dimensionen der Bahn in
Ungewissheit bleiben. Indessen gestehe ich gern, dasss wenn der Comet noch bis in den Januar hinein gut beobachtet worden wäre (was
in der südlichen Hemisphäre sehr gut hätte geschehen können), sich schon
etwas ziemlich Entschiedenes über seine wahre Bahn müsste sagen lassen. Es
würde mir in dieser Hinsicht schon willkommen sein, wenn Sie mir
\textsc{Thulis} Original-Beobachtungen vom 10. und 12. November verschaffen
könnten, so wie, früh oder spät, eine genaue Bestimmung der am 11. November
verglichenen Sterne. Eine um fünf Tage verlängerte Dauer der Beobachtung hat
hier schon einigen Werth.

\par\indent Bei aller dieser Ungewissheit schien doch die um so vieles bessere
Übereinstimmung der obigen Ellipse es einigermaassen wahrscheinlich zu
machen, dass sich dieser Comet wirklich in einer Ellipse von einer nicht gar
zu grossen Umlaufszeit bewege. Hiezu kam noch die Ähnlichkeit mit dem Cometen
vom Jahre 1772. \textsc{Bessel} hatte zwar durch seine Rechnungen gefunden,
dass, wenn man jeden dieser Cometen in einer Ellipse von 33 Jahren
Umlaufszeit darstelle, die übrigen Elemente doch eben keine grössere
Übereinstimmung zeigen, als bei den Parabeln Statt gefunden hatte. Indessen
blieb es nach obiger Untersuchung immer noch möglich, dass ein und derselbe
Comet in diesen 33 Jahren vielleicht zwei, drei
\par\GaussVIGathering{VI.}{44}
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{279}%
\makebox[12mm][l]{{\large\bfseries 274}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1808.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent oder mehrere Umläufe gemacht hätte. Die Lichtschwäche dieses im vorigen Jahre nur durch seine grosse
Nähe so augenfällig gewordenen Cometen würde es leicht erklären, dass er bei den übrigen Durchgängen
durch's Perihelium, die vielleicht unter ungünstigen Umständen geschahen, nicht bemerkt wurde.
Allein meine hierüber angestellten Rechnungen ergeben, dass auch dieses nicht angehen wird. Ich finde
nemlich, dass man den Beobachtungen der zwei Cometen zugleich einerlei kleinsten und grössten Abstand
von der Sonne nicht anpassen kann, ohne bei den übrigen Elementen (als Länge der Sonnennähe,
Neigung der Bahn und Länge des Knotens) eine zu bedeutende Differenz zu erhalten.

\par\indent Hier ist das Tableau von zweierlei Elementen des Cometen von 1772; erstens in einer Parabel,
wo ich den kleinsten Abstand so gross genommen hatte, als er in meinen (frühern) parabolischen Elementen
des vorjährigen Cometen war; zweitens in einer Ellipse von derselben kleinsten und grössten
Distanz, wie in der obigen. Die respective Vergleichung dieser Elemente mit denen für den vorjährigen
Cometen zeigt, dass man bei dem Cometen von 1772, unter der Voraussetzung, dass die grösste und
kleinste Entfernung dieselbe wie bei dem von 1805 sei, immer die Länge der Sonnennähe ansehnlich
kleiner, die Länge des Knotens ansehnlich grösser, und auch die Neigung $4^{\circ}$ bis $5^{\circ}$ grösser findet, als
bei letzterem.

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l|c|c}
& \multicolumn{2}{c}{Elemente des Cometen vom Jahre 1772.} \\
 & parabolische & elliptische \\
\hline
Durchgang durch das Perihelium & d. 9. Febr. 1772. $5^{\mathrm{u}}$ & d. 8. Febr. 1772. $1^{\mathrm{u}}$ \\
Länge des Periheliums . . . . & $90^{\circ}\,17^{\prime}$ & $97^{\circ}\,21^{\prime}$ \\
Länge des aufsteigenden Knotens & $261\ \ 9$ & $263\ \ 24$ \\
Neigung der Bahn . . . . . & $20\ \ 28$ & $17\ \ 39$ \\
kleinster Abstand . . . . . . & $0.8918$ & $0.9118$ \\
grösster Abstand . . . . . . & $\infty$ & $4.7326$ \\
\end{tabular}\endgroup\end{center}

\par\indent Diese Elemente gründen sich nur auf die beiden äussern \textsc{Messier}'schen Beobachtungen (zwei Beobachtungen
sind immer hinreichend, wenn zwei Stücke der Elemente als gegeben angesehen werden);
und dann ergab sich bei der mittlern Beobachtung eine Differenz von 6 Minuten bei der Parabel, und
von 3 Min. bei der Ellipse in der Länge; die Breite stimmte bei beiden gut. Durch Vertheilung würden
sich indess diese Differenzen etwa auf die Hälfte reduciren lassen, ohne dass dadurch die Elemente selbst
\emph{stark} geändert werden könnten.

\par\indent Dessen ungeachtet will ich jetzt noch nicht über die Möglichkeit der Identität der beiden Cometen
absprechen. Die bisherigen Untersuchungen zeigen allerdings, dass sich beider Bewegungen nicht
befriedigend durch einerlei Bahn darstellen lassen; allein noch bleibt die Möglichkeit übrig, dass sich
die Elemente durch eine fremdartige Störung ansehnlich geändert haben. Zwar findet sich, wenn man
dem Cometen von 1772 eine Umlaufszeit von 33 Jahren gibt, so dass er 1805 wieder in's Perihelium
kommen musste, nicht, dass er einem Hauptplaneten nahe gekommen wäre; allein noch bleibt die Möglichkeit
übrig, dass sowohl der Ellipse, aus deren Perihelium er 1772 ging, als der, in deren Perihelium er
1805 ankam, ganz verschiedene Umlaufszeiten zugehören, und dass er irgend einmal in der Zwischenzeit
einem Hauptplaneten so nahe gekommen ist, dass dieser die erste Ellipse in die zweite verwandeln konnte,
es sei nun, dass er in dieser Zeit einen oder mehrere Umläufe gemacht hat. Es bleibt also noch die
freilich etwas weitläuftige Untersuchung übrig, ob unter allen den elliptischen Bahnen, wodurch sich die
Bewegungen der beiden Cometen darstellen lassen (und die, wie wir bestimmt wissen, in so weite Gränzen
eingeschlossen sind), sich nicht zwei von der Art finden, dass jeder Comet durch die seinige für irgend
einen Tag zwischen 1772 und 1805 einen und denselben Ort erhalten, bei welchem sich an eben dem Tage
ein Hauptplanet sehr nahe befand. In einem solchen Falle musste dieser Hauptplanet einen starken Ein-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{280}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{{\large\bfseries 275}}\par\nobreak\medskip
\noindent fluss auf die Elemente haben, der aber sehr verschieden ausfallen musste, je nachdem die relative Bewegung so oder anders war; woraus eine, wie auch immer beschaffene Änderung der Elemente leicht erklärlich gemacht werden könnte. Hierüber denke ich künftig noch Untersuchungen anzustellen. --- --- ---

\par\bigskip
\Needspace{12\baselineskip}
\hypertarget{native-280-lower}{}
\begin{center}\large ZWEITER COMET VOM JAHR 1805.\end{center}
\begin{center}\parbox{.84\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XIV. S. 181—186. 1806 August.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{center}
\textsc{Gauss an von Zach.}
\end{center}

\begin{flushright}
Braunschweig, den 8. Juli 1806.
\end{flushright}

\noindent --- --- --- Über den Cometen von 1805 habe ich nach dem, was ich Ihnen bereits geschrieben habe, nichts weiter gearbeitet, als die Vergleichung der mir gütigst mitgetheilten \textsc{Bouvard}'schen Beobachtungen mit meinen Elementen, sowol den parabolischen (M.\,C. Juli-Heft 1806. S. 77) [d.\,B. S. 271] als den elliptischen (ebendas. S. 79) [d.\,B. S. 272]. Diese Vergleichung steht so: [Differenz ist R---B.]

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l||c|c|c|c||c|c|c|c}
\shortstack{Zeit d. Beobacht.} & \multicolumn{2}{c|}{\shortstack{In d. Parabel\\berechnete}} & \multicolumn{2}{c||}{\shortstack{Differenz\\in der}} & \multicolumn{2}{c|}{\shortstack{In d. Ellipse\\berechnete}} & \multicolumn{2}{c}{\shortstack{Differenz\\in der}} \\
Paris 1805. & Länge & Breite & Länge & Breite & Länge & Breite & Länge & Breite \\
\hline
Nov. 16.\,45203 & $29^{\circ}\,21^{\prime}\,30^{\prime\prime}$ & $30^{\circ}\,2^{\prime}\,32^{\prime\prime}$ & $-2^{\prime}\,7^{\prime\prime}$ & $-8^{\prime\prime}$ & $29^{\circ}\,22^{\prime}\,48^{\prime\prime}$ & $30^{\circ}\,1^{\prime}\,18^{\prime\prime}$ & $-0^{\prime}\,49^{\prime\prime}$ & $-1^{\prime}\,22^{\prime\prime}$ \\
17.\,36386 & $28\,51\,5$ & $29\,49\,40$ & $-0\,18$ & $+48$ & $28\,51\,55$ & $29\,48\,47$ & $+0\,32$ & $-0\,4$ \\
18.\,39927 & $28\,14\,28$ & $29\,32\,42$ & $+0\,10$ & $-2$ & $28\,14\,43$ & $29\,32\,8$ & $+0\,25$ & $-0\,36$ \\
23.\,32241 & $24\,41\,33$ & $27\,25\,5$ & $+0\,29$ & $-30$ & $24\,39\,54$ & $27\,25\,31$ & $-1\,10$ & $-0\,4$ \\
30.\,51095 & $15\,43\,40$ & $19\,25\,32$ & $+4\,0$ & $+4$ & $15\,42\,3$ & $19\,26\,26$ & $+2\,23$ & $+0\,58$ \\
Dec. 5.\,29581 & $2\,7\,19$ & $3\,20\,5$ & $+0\,8$ & $-40$ & $2\,7\,20$ & $3\,21\,26$ & $+0\,9$ & $+0\,40$ \\
\end{tabular}\endgroup\end{center}

\par\indent Diese Vergleichung zeigt, dass die Ellipse mit diesen Beobachtungen nicht ganz so gut stimmt, wie mit den Marseiller Beobachtungen; allein es scheint zugleich zu erhellen, 1) dass letztere Beobachtungen besser sind, und 2) dass auch bei erstern die Parabel grössere Differenzen gibt, als die Ellipse. Doch muss ich hiebei noch bemerken, dass die Differenzen, die hier bei der Ellipse angesetzt sind, eigentlich nicht die wahren sind, sondern noch ansehnlicher Veränderungen bedürfen. Die \emph{berechneten} Längen und Breiten sind hier nemlich nicht mit Parallaxe und Aberration behaftet, und diejenigen, womit ich sie verglichen habe, sind die beobachteten, nachdem sie von Parallaxe und Aberration befreit sind (so wie Sie mir solche mitgetheilt haben). Diese Reduction, die schon gemacht war, hängt aber von den Abständen des Cometen von der Erde ab, und zwar steht die Reduction, die von der Parallaxe abhängt, in umgekehrtem, hingegen die, welche von der Aberration abhängt, in geradem Verhältnisse des Abstandes. Nun aber fallen die Abstände in der Parabel und Ellipse sehr verschieden aus; so ist z.\,B.

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{rlll}
Abstand in der Parabel: & Nov. 16 $=0.2489$, & Nov. 23 $=0.1761$, & Dec. 5 $=0.0638$ \\
in der Ellipse: & $=0.1794$ & $=0.1269$ & $=0.0460$ \\
\end{tabular}\endgroup\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{281}%
\makebox[12mm][l]{{\large\bfseries 276}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZWEITER COMET VON 1805.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Die Reduction der Parallaxe, die hier vorzüglich beträchtlich ist, fällt also in der Ellipse ungefähr in dem Verhältnisse von 7:5 grösser aus, als in der Parabel, hingegen die wegen der Aberration in demselben Verhältnisse kleiner. Da nun in den Beobachtungen diese beiden Reductionen nicht einzeln angegeben sind, sondern sich aus den Angaben nur ihre Summe abnehmen lässt, und zwar auch nur bei den vier letzten, so müsste man die Reductionen für die Ellipse von neuem berechnen, welche Mühe ich mir nicht gegeben habe. Die Reductionen in der Parabel hingegen werden eben so ausfallen, wie \textsc{Legendre} sie angenommen hat, da meine parabolischen Elemente so wenig von den seinigen abweichen. So viel kann man indessen durch blosse Schätzung schon übersehen, dass die Beobachtung vom 5. December, die einzige, welche eine Meridian-Beobachtung zu sein scheint, durch die genauere Reduction noch viel besser mit den elliptischen Elementen harmoniren würde. Sollte ich noch \textsc{Bouvard}'s Original-Rectascensionen und Declinationen zu Gesichte bekommen, so werde ich diese noch auf dieselbe Art, wie ich es bei den \textsc{Thulis}'schen gethan habe, mit meinen Elementen vergleichen. Vor der Hand habe ich diese Rechnungen bei Seite gelegt, da sich doch nichts entschiedeneres über den Cometen wird sagen lassen, so lange nicht Beobachtungen bekannt werden, die den Zeitraum noch erweitern.

\par\indent \textsc{Legendre}'s Werk, das Sie bei dieser Gelegenheit erwähnen, habe ich noch nicht gesehen. Ich hatte mit Fleiss mir deswegen keine Mühe gegeben, um bei der Arbeit an meiner Methode ganz in der Kette meiner eigenen Ideen zu bleiben. Durch ein paar Worte, die \textsc{de la Lande} in der letztern \emph{Histoire de l'Astronomie}, 1805, fallen lässt, \emph{méthode des moindres quarrés}, gerathe ich auf die Vermuthung, dass ein Grundsatz, dessen ich mich schon seit zwölf Jahren bei mancherlei Rechnungen bedient habe, und den ich auch in meinem Werke mit gebrauchen werde, ob er wol zu meiner Methode eben nicht wesentlich gehört, --- dass dieser Grundsatz auch von \textsc{Legendre} benutzt ist. Übrigens können eben nicht viele Berührungspunkte vorkommen, da unsere Arbeiten sehr verschiedene Gegenstände haben, denn die Bestimmung einer Cometenbahn, wo man eine Parabel voraussetzt, und die Bestimmung einer Planetenbahn, wo man von aller Hypothese abstrahiren soll, erfordern eine ganz verschiedene Behandlung. Letzterm Probleme ist aber mein Werk \emph{eigentlich} gewidmet, obgleich vieles auch über das erstere mit vorkommen wird, was mir eigenthümlich ist.

\par\indent Es ist mir übrigens überaus lieb, dass ich nicht schon 1802 meine Methode, wie ich die Ceres- und Pallas-Bahn berechnet hatte, bekannt gemacht habe, so viele Aufforderungen auch deshalb an mich gelangten. Denn seitdem habe ich noch immer an der Vervollkommnung der Methode selbst gearbeitet, besonders in dem vorigen Winter, und ihre jetzige Gestalt sieht ihrer ersten fast gar nicht mehr ähnlich. Um hievon eine Probe zu geben, will ich nur \emph{eines} Umstandes erwähnen. Da das Problem so sehr verwickelt ist, so ist es der Natur der Sache nach nicht anders möglich, als dass bei der allerersten Annäherung einige Voraussetzungen gemacht werden müssen, die nur näherungsweise richtig sind (wie z. B. bei Dr. \textsc{Olbers}' Methode die ist, dass die Chorden bei der Erde und dem Cometen durch die mittleren radii vectores im Verhältnisse der Zwischenzeiten geschnitten werden). Voraussetzungen von dieser Art liegen also auch nach meiner Methode bei der ersten Annäherung zum Grunde, und zwar solche, die desto weniger von der Wahrheit abweichen, je kleiner die Zwischenzeiten sind. Man darf also die Beobachtungen, auf die man die erste Annäherung gründet, nicht gar zu weit von einander entfernt annehmen, weil man sonst vermöge der näherungsweise wahren Voraussetzung bei der ersten Rechnung gar zu weit von der Wahrheit zurückbleiben, und daher zu viele und beschwerliche Wiederholungen der Verbesserungs-Methoden machen müsste. Doch konnte ich, wie meine Methode 1802 war, bei der Pallas sogleich Beobachtungen anwenden, die 27 Tage auseinander waren; viel weiter hätte ich indess doch nicht gehen mögen. Dagegen ist jetzt meine Methode so beschaffen, dass ich neulich, als ich die mir von Ihnen gütigst mitgetheilten Beobachtungen \textsc{Oriani}'s von 1805 zu einem für mein Werk
\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{282}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS ELEMENTE IX.\par}%
\makebox[12mm][r]{{\large\bfseries 277}}\par\nobreak\medskip
\noindent bestimmten \emph{Exempel} benutzen wollte, und also dieselben so behandeln musste, als wenn ich von der
Pallas-Bahn noch gar nichts wüsste, sogleich und zwar mit dem allerglücklichsten Erfolge die äussersten
71 Tage von einander entfernten Beobachtungen zum Grunde legen konnte, und es leidet gar keinen
Zweifel, dass ich darin noch beträchtlich weiter hätte gehen können.

\par\bigskip
\Needspace{11\baselineskip}
\begin{center}
\large GAUSS AN VON ZACH.
\end{center}

\begin{center}
\parbox{.75\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XIV. S. 187—192. 1806 August.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Braunschweig, den 8. Juli 1806.
\end{flushright}

\par\indent --- --- --- Mit Hülfe der mir gütigst überschickten Mailänder Beobachtungen des Planeten
\emph{Pallas} (M. C. Juli-Heft 1806. S. 90) habe ich neue Elemente (IX.) dieser Planeten-Bahn berechnet, die
sich an die \textsc{Oriani}'schen Beobachtungen möglichst genau anschliessen, und aus diesen die Opposition
hergeleitet, was mit den zu stark abweichenden VIII. Elementen nicht so gut hätte geschehen können;
nemlich:

\begin{center}
1805. Novbr. 29.\ \ $11^{\mathrm{u}}\,18^{\mathrm{m}}\,17^{\mathrm{s}}$ M. Z. in Seeberg.

Länge:\quad $67^{\circ}\,20^{\prime}\,42^{\prime\prime}9$

südl. geoc. Breite:\quad $54\;\;30\;\;54.9$
\end{center}

\par\indent Zum Behuf einer Ephemeride für die nächste Erscheinung der \emph{Pallas} habe ich nun auf die drei
Oppositionen von 1803, 1804, 1805 und die Beobachtungen von 1802 meine neuen Elemente gegründet.
Es zeigte sich hiebei, dass diese verschiedenen Örter sich nicht mehr ganz genau durch eine reine Ellipse darstellen liessen, was ohne Zweifel Folge der noch vernachlässigten Störungen ist, doch äussert
sich diese Discordanz immer noch als eine Kleinigkeit, die kaum eine Minute übersteigen mag. Namentlich
folgt aus den Beobachtungen von 1803 die Neigung der Bahn $44^{\prime\prime}$ grösser, und aus denen von 1805 um
so viel kleiner, als das bei den folgenden Elementen angesetzte Mittel, und der Knoten erscheint nach
den Beobachtungen von 1802 etwa $45^{\prime\prime}$ weiter zurück, und nach denen von 1804 nur eben so viel weiter
vorwärts, als in dem angesetzten Mittel. Hier sind die neuen Elemente (IX.), wonach die folgende Ephemeride berechnet worden ist:

\par\indent Epoche im Meridian von Seeberg\par\nobreak
\begin{center}\begingroup
\fontsize{8.6}{10.6}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rr|lr@{}}
1802. & $143^{\circ}\,24^{\prime}\,1^{\prime\prime}1$ & tägliche mittlere tropische Bewegung .\ .\ . & $770^{\prime\prime}7816$ \\
1803. & $221\;32\;56.4$ & Länge der Sonnenferne 1805 .\ .\ .\ . & $301^{\circ}\,11^{\prime}\,31^{\prime\prime}1$ \\
1804. & $299\;54\;42.5$ & Länge des aufsteigenden Knotens 1805 . & $172\;30\;5.8$ \\
1805. & $18\;3\;37.8$ & Excentricität .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.2453840$ \\
1806. & $96\;12\;33.2$ & Logarithm der mittlern Entfernung .\ .\ . & $0.4421021$ \\
1807. & $174\;21\;18.5$ & Neigung der Bahn .\ .\ .\ .\ .\ .\ .\ . & $34^{\circ}\,37^{\prime}\,8^{\prime\prime}1$ \\
\end{tabular}\endgroup\end{center}

\par\indent Die nächste Opposition würde nach diesen Elementen 1807 den 4. Mai um 21 Uhr in $223^{\circ}\,53^{\prime}$ Länge,
und $42^{\circ}\,18^{\prime}$ nördl. geoc. Breite eintreten. Die Zeit wird lehren, in wie fern diese Rechnung zutreffen
wird. Meine Ephemeride habe ich sogleich an Hrn. Prof. \textsc{Harding} geschickt, er wird darnach eine
Karte zeichnen, und ich hoffe, Sie werden uns bald durch die M. C. mit derselben beschenken.
\par
\GaussVIGathering{VI.}{45}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{283}%
\makebox[12mm][l]{{\large\bfseries 278}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace PALLAS ELEMENTE IX.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Meine nächste Arbeit wird nun die \emph{Juno} betreffen; viel wird an meinen V. Elementen nicht zu
verbessern sein. Ich habe auch diese Rechnung bereits angefangen. Hier ist vorläufig meine Vergleichung der V. Elemente mit den drei letztern von Hrn. \textsc{Bessel} im Mai angestellten Beobachtungen:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l|l|l|l|l}
& \multicolumn{2}{c|}{Berechnete} & \multicolumn{2}{c}{Unterschied in der} \\
\shortstack{Mittlere Zeit\\in Lilienthal} & \shortstack{gerade\\Aufsteigung} & \shortstack{nördliche\\Abweichung} & \shortstack{geraden\\Aufsteigung} & \shortstack{Abwei-\\chung} \\
\hline
1806. Mai 17.\ $11^{\mathrm{u}}\,47^{\mathrm{m}}\,59^{\mathrm{s}}$ & $165^{\circ}\;4^{\prime}\;11^{\prime\prime}$ & $9^{\circ}\;30^{\prime}\;36^{\prime\prime}$ & $+0^{\prime}\,51^{\prime\prime}$ & $+38^{\prime\prime}$ \\
19.\ $11\;\;1\;\;38$ & $165\;\;16\;\;34$ & $9\;\;29\;\;23$ & $+0\;\;33$ & $-4$ \\
23.\ $11\;\;31\;\;\;2$ & $165\;\;44\;\;57$ & $9\;\;25\;\;13$ & $+1\;\;11$ & $0$ \\
\cline{3-5}
& & Mittel & $+52^{\prime\prime}$ & $+11^{\prime\prime}$ \\
\end{tabular}\endgroup\end{center}

\par\indent Sobald ich die Elemente der \emph{Juno} verbessert habe, werde ich sogleich auch für diese eine Ephemeride berechnen und sie Ihnen und Hrn. Prof. \textsc{Harding} mittheilen. Zuletzt werde ich dieselbe Arbeit
noch für die \emph{Ceres} vornehmen, da ich hoffe, dass bis dahin noch mehrere Beobachtungen um die Zeit
der Opposition bekannt werden, als bis jetzt da sind. [Der geocentrische Lauf der Pallas nach den IX.
Elementen ist vom 7. Dec. 1806 bis 21. Sept. 1807 mit drei Tagen Zwischenräumen für 12 U. Mitternacht
in Seeberg angegeben, die gerade Aufsteigung und Abweichung in Minuten der Abstand von der Erde
in drei, die Lichtstärke in vier Decimalstellen.]

\par\bigskip
\Needspace{11\baselineskip}
\hypertarget{native-283-lower}{}
\begin{center}
\large GAUSS AN BODE.
\end{center}

\begin{center}
\parbox{.79\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1809. S. 215—219. Berlin 1806.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Braunschweig, den 30. Juli 1806.
\end{flushright}

\par\indent In meinem letzten Briefe habe ich Ew. --- das Versprechen gegeben, Ihnen die Resultate meiner
neuesten Rechnungen über die neuen Planeten mitzutheilen, sobald ich damit fertig sein würde; ich eile
jetzt dasselbe zu erfüllen.

\par\indent Meine im Februar d. J. gemachten Beobachtungen der Pallas habe ich Ihnen bereits angezeigt
(S. Seite 137 [S. 267 d. B.]). Zu der letzten Verbesserung der Elemente habe ich mich indess nur der zu
Mailand gemachten Beobachtungen bedient, die nun auch im Juli-Heft der M. C. abgedruckt sind. Dies
sind demnach meine neuesten elliptischen Elemente der Pallas.

\Needspace{10\baselineskip}
\begin{center}
\emph{Elemente der Pallas.} (IX.)
\end{center}
\noindent Epochen der Länge, Meridian von Seeberg.\par\nobreak
\begin{center}\begingroup
\fontsize{8.6}{10.6}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rr|lr@{}}
1802. & $143^{\circ}\,24^{\prime}\,1^{\prime\prime}1$ & tägliche mittlere Bewegung .\ .\ .\ .\ . & $770^{\prime\prime}7816$ \\
1803. & $221\;32\;56.4$ & Sonnenferne 1806 .\ .\ .\ .\ .\ .\ .\ . & $301^{\circ}\,12^{\prime}\,21^{\prime\prime}$ \\
1804. & $299\;54\;42.5$ & aufsteigender Knoten 1806 .\ .\ .\ . & $172\;30\;56$ \\
1805. & $18\;3\;37.8$ & Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $34\;37\;8$ \\
1806. & $96\;12\;33.2$ & Excentricität .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.245384$ \\
1807. & $174\;21\;28.5$ & Logarithm der halben Axe .\ .\ .\ .\ . & $0.4421021$ \\
\end{tabular}\endgroup\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{284}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO ELEMENTE VI.\par}%
\makebox[12mm][r]{{\large\bfseries 279}}\par\nobreak\medskip
\par\indent Nach diesen Elementen habe ich den Lauf der Pallas für ihre nächste Erscheinung berechnet,
welche Ephemeride ich hier beizufügen die Ehre habe. Prof. \textsc{Harding} hat abermals eine Karte dazu
verfertigt, die Hr. \textsc{v. Zach} für die M. C. stechen lassen wird. Von Prof. \textsc{Harding}'s Atlas, der für die
Beobachtung der Asteroiden so sehr nothwendig ist, werden nächstens schon ein paar Blätter erscheinen.

\par\indent Auch von der Juno habe ich Ihnen die hier gemachten Beobachtungen bereits mitgetheilt (S.
Seite 137 [S. 267 d. B.]); so viel ich bis jetzt sehe, waren es die ersten in diesem Jahre. Auch hier habe
ich zur Verbesserung der Elemente die \textsc{Oriani}'schen Beobachtungen, die im Juli-Hefte der M. C. abgedruckt sind, hauptsächlich gebraucht.

\begin{center}
VI. \emph{Elemente der Juno.}\par
\smallskip
Epochen der mittlern Länge. Meridian von Seeberg.\par
\smallskip
1805. $42^{\circ}\,35^{\prime}\,7^{\prime\prime}3$.\qquad
1806. $125^{\circ}\,11^{\prime}\,20^{\prime\prime}1$.\qquad
1807. $207^{\circ}\,47^{\prime}\,33^{\prime\prime}0$
\end{center}
\begin{center}\begingroup
\fontsize{8.3}{10.3}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lr|lr@{}}
Länge der Sonnenferne 1806 .\ .\ . & $233^{\circ}\,17^{\prime}\,1^{\prime\prime}$ & tägliche mittl. tropische Bewegung . & $814^{\prime\prime}720$ \\
\shortstack[l]{Länge des aufsteigenden\\Knotens 1806} & $171\;4\;57$ & Excentricität .\ .\ .\ .\ .\ .\ .\ .\ . & $0.2549441$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $13\;3\;28^{\prime\prime}4$ & Logarithm der halben Axe .\ .\ .\ . & $0.4260480$ \\
\end{tabular}\endgroup\end{center}

\par\indent Die nach diesen Elementen berechnete Ephemeride habe ich auch schon Hrn. Prof. \textsc{Harding} mitgetheilt, um danach die Karte zu zeichnen: Sie erhalten hiebei eine Abschrift davon. Es wird im nächsten Jahre aber äusserst schwer halten, die Juno zu beobachten: schon in diesem Jahre war sie äusserst
lichtschwach, und im nächsten wird sie nicht einmal halb so hell erscheinen als in diesem\,\hyperlink{native-284-note-1}{\textsuperscript{*)}}. [Der Lauf
der Juno vom 7. Dec. 1806 bis 21. Sept. 1807 ist mit dreitägigen Zwischenräumen für 12 Uhr Seeberg bis
auf Minuten der Geraden Aufsteigung und der Abweichung genau angegeben.] Die $\Opposition$ der $\Pallas$ trifft hienach ein 1807 den 4. Mai um 21 Uhr im $223^{\circ}\,53^{\prime}$ Länge und $42^{\circ}\,18^{\prime}$ nördl. Breite. 

\par\indent Über die Ceres habe ich dieses Jahr noch keine weitere Rechnungen angestellt; es fehlt mir noch
an guten Beobachtungen in der Nähe der Opposition. Da die $\Ceres$ eine so günstige Lage hatte, so zweifle
ich nicht, dass diese $\Opposition$ an mehreren Orten gut beobachtet sein wird. Sollten Sie im Besitz von
dergleichen Beobachtungen sein, so erzeigen Sie mir eine Gefälligkeit, wenn Sie mir dieselben \emph{bald} mittheilen. Gern werde ich Ihnen dann auch die Resultate davon zuschicken\,\hyperlink{native-284-note-2}{\textsuperscript{**)}}.

\par\nobreak\smallskip
\begingroup
\footnotesize
\hrule width .24\linewidth height .3pt\relax
\smallskip
\noindent\hspace*{1.2em}\hypertarget{native-284-note-1}{}*) Die Juno erreicht am Ende des Aprils 1807 ihre Sonnenferne.\par\nobreak
\noindent\hspace*{1.2em}\hypertarget{native-284-note-2}{}**) Ich theilte hierauf Hrn. Dr. \textsc{Gauss} meine Beobachtungen der Ceres am M. Q. vom 10. und 12. Jan. mit, so wie noch einige von Hrn. Dr. \textsc{Koch} in Danzig angestellten, die nachher folgen. \textsc{Bode.}\par
\endgroup

\par\bigskip
\Needspace{11\baselineskip}
\begin{center}
\large GAUSS AN VON ZACH.
\end{center}

\begin{center}
\parbox{.75\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XIV. S. 377—382. 1806. October.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Braunschweig, den 25. August 1806.
\end{flushright}

\par\indent --- --- --- Beigehend erhalten Sie die Ephemeride für die Juno. Sie ist zwar schon seit einiger Zeit fertig gewesen, allein immer hoffte ich, dass ich zugleich auch die für die \emph{Ceres} würde mit
beifügen können, von der ich aber immer noch keine ganz zuverlässigen Beobachtungen aus der Nähe
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{285}%
\makebox[12mm][l]{{\large\bfseries 280}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO ELEMENTE VI.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent der Opposition habe. --- Sollte ich nicht bald gute Beobachtungen derselben erhalten, so werde ich
doch einstweilen die Verbesserung der Elemente mit den Beobachtungen von \textsc{Pasquich}, die nach seinem
eignen Urtheil nicht sehr zuverlässig sind, machen müssen. \textsc{Harding}'s und ein paar mir von \textsc{Bode} mitgetheilte Beobachtungen liegen schon etwas weiter von der Opposition ab. Sollte dieselbe nicht auch
in Mailand beobachtet sein?

\par\indent Die Elemente, wonach die Ephemeride der \emph{Juno} berechnet ist, sind folgende:

\begin{center}
VI. \emph{Elemente der Juno.}
\end{center}
\begin{center}\begingroup
\fontsize{8.3}{10.3}\selectfont
\setlength{\tabcolsep}{1.1pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l|l@{}}
\vtop{\kern0pt\hbox{\begin{tabular}{@{}lr@{}}
\shortstack[l]{Epoche der Länge\\im Meridian von Seeberg} &
$\left\{\begin{array}{@{}lr@{}}
1805. & 42^{\circ}\,35^{\prime}\,7^{\prime\prime}3\\
1806. & 125\;11\;20.1\\
1807. & 207\;47\;33.0
\end{array}\right.$\\
\shortstack[l]{tägliche mittlere\\tropische Bewegung} & $814^{\prime\prime}7201$ \\
Länge der Sonnenferne 1806 .\ .\ . & $233^{\circ}\,17^{\prime}\,1^{\prime\prime}$ \\
\end{tabular}}} &
\vtop{\kern0pt\hbox{\begin{tabular}{@{}lr@{}}
\shortstack[l]{Länge des aufsteigenden\\Knotens 1806} & $171^{\circ}\,4^{\prime}\,57^{\prime\prime}4$ \\
Excentricität .\ .\ .\ .\ .\ .\ .\ .\ . & $0.254944$ \\
Logarithm der halben Axe .\ .\ .\ . & $0.4260480$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $13^{\circ}\,3^{\prime}\,28^{\prime\prime}4$ \\
\end{tabular}}}\\
\end{tabular}\endgroup\end{center}

\par\indent Prof. \textsc{Harding} schreibt mir, dass er beide Karten schon grösstentheils vollendet habe, eine Unpässlichkeit verzögere nur noch die Vergleichung mit dem Himmel selbst. Er hofft sie Ihnen bald zuschicken zu können.

\Needspace{15\baselineskip}
\par\indent Die Lichtstärke der \emph{Juno} im nächsten Jahre habe ich in meiner Ephemeride nicht mit angeführt,
weil ich sie diesmal nach einer neuen ganz vorzüglich bequemen Methode berechnet habe, bei der aber
der Abstand des Planeten von der Sonne in der Rechnung gar nicht vorkommt. Zur Übersicht setze ich
aber doch drei berechnete Grössen für die Lichtstärke her, woraus erhellt, wie ausserordentlich schwer
die Beobachtung der Juno im nächsten Jahre sein wird:

\begin{center}
1807 Januar 12 .\ .\ $0.00661$,\qquad
Mai 18 .\ .\ $0.01600$,\qquad
Septbr. 21 .\ .\ $0.00709$
\end{center}

\par\indent In diesem Jahre war im März die grösste Lichtstärke doch noch $0.03983$ (M. C. XI. B. S. 478. [S. 265
d. B.]), also 1807, wenn sie am grössten ist, nicht einmal halb so gross. --- Die Abkürzung der Rechnung bei der eben gedachten neuen Methode ist so gross, dass ich auf eine gewöhnliche Octavseite 15
vollständige Rechnungen bringe, wenn die Sonnen-Örter als schon gegeben angesehen werden.

\par\indent [Der geocentrische Lauf der Juno von 1807 Jan. 12 bis Sept. 21 ist mit dreitägigen Zwischenräumen für 12 U. Mitternacht in Seeberg dargestellt, die Gerade Aufsteigung und Abweichung bis auf Minuten, der Abstand von der Erde bis auf drei Decimalen genau.]

\par\bigskip
\Needspace{13\baselineskip}
\begin{center}
\large GAUSS AN VON ZACH.
\end{center}

\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XV. S. 152—157. 1807 Februar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Braunschweig, den 3. Januar 1807.
\end{flushright}

\par\indent --- --- --- Ich habe die Ehre, Ihnen hier die Ephemeride für den Lauf der \emph{Ceres} einzusenden
die Elemente zur Berechnung derselben hatte ich aus Ermangelung anderer\footnote{Die auf der Mailänder Sternwarte angestellte und von Herrn \textsc{Oriani} uns gütigst überschickte Beobachtung der Opposition dieses Planeten, welche wir hier zunächst folgen lassen, war zu jener Zeit,} nur auf Herrn Professor
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{286}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace CERES ELEMENTE XI.\par}%
\makebox[12mm][r]{{\large\bfseries 281}}\par\nobreak\medskip
\noindent \textsc{Pasquich}'s Beobachtung der letzten Opposition (M. C. XIII. B. S. 192; XIV. B. S. 92.) gründen
können, und muss mir also ihre fernere Verbesserung bis zum Empfang zuverlässigerer vorbehalten.
Es waren folgende:

\begin{center}
XI. \emph{Elemente.}
\end{center}

\begin{center}\begingroup
\fontsize{8.3}{10.3}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lr|lr@{}}
\multicolumn{2}{@{}l|}{Epoche der Länge im Meridian von} & \shortstack[l]{Mittlere jährliche\\tropische Bewegung} & $78^{\circ}\,9^{\prime}\,23^{\prime\prime}3$ \\
\quad Seeberg 1806 .\ .\ .\ .\ .\ .\ .\ . & $108^{\circ}\,19^{\prime}\,34^{\prime\prime}7$ & \shortstack[l]{Mittlere tägliche\\tropische Bewegung .} & $770^{\prime\prime}8584$ \\
Länge der Sonnenferne 1806 .\ .\ . & $326\;37\;59$ & Excentricität .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0783486$ \\
\shortstack[l]{Länge des aufsteigenden\\Knotens$\cdot$1806} & $80\;53\;23$ & Logar. der halben Achse .\ .\ .\ .\ .\ . & $0.4420728$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $10\;37\;33.7$ & & \\
\end{tabular}\endgroup\end{center}

\par\indent Mein Werkchen über die Bestimmung der Planeten-Bahnen u.\,s.\,w., dem ich den grössten Theil
meiner Zeit gewidmet habe, naht sich seiner Vollendung; ich habe bisher 22 Bogen Manuscript
ausgearbeitet und bin eben jetzt beschäftigt, die ausführlichen Beispiele einzutragen. Eins ist von
der \emph{Juno} hergenommen, wo die Zwischenzeit 22 Tage ist; bei dem zweiten von der \emph{Pallas} ist
sie 71 Tage; das dritte von der \emph{Ceres}, wo sie 118 Tage war, habe ich wieder cassirt, um durch ein
anderes, wo sie 260 Tage beträgt, die grosse Allgemeinheit der Methode noch besser in's Licht zu
setzen. In allen diesen Beispielen lässt sie sich unmittelbar so anwenden, dass noch gar nichts von
der Bahn als bekannt angesehen wird. Das Ganze wird etwa 30 Bogen im Druck betragen. Bei den
jetzigen Zeitumständen, fürchte ich, wird es vielleicht in Deutschland einige Mühe kosten, einen
soliden Verleger zu finden. --- --- --- [Der geocentrische Lauf der Ceres vom 19. Dec. 1806 bis
21. Sept. 1807 ist ebenso wie ich oben Seite 278 d. B. für die Pallas angedeutet habe, dargestellt,
nur ist die Lichtstärke bis auf fünf statt dort auf vier Delimalen genau bestimmt.]

\par\bigskip
\Needspace{21\baselineskip}
\hypertarget{native-286-lower}{}
\begin{center}
\large GAUSS AN VON ZACH.
\end{center}

\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XV. S. 377. 378. 1807 April.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Braunschweig, den 10. März 1807.
\end{flushright}

\par\indent Hiebei habe ich die Ehre, Ihnen meine ersten Beobachtungen der \emph{Pallas} in diesem Jahre zu
übersenden. Das schlechte Wetter hat bisher die Fortsetzung gehindert.

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l|l|l}
1807 & Mittl. Zeit & \shortstack{Scheinb. gerade\\Aufsteigung $\Pallas$} & \shortstack{Scheinb. nörd-\\liche Abw. $\Pallas$} \\
\hline
Februar 28 & $11^{\mathrm u}\,55^{\mathrm m}\,42^{\mathrm s}$ & $236^{\circ}\;48^{\prime}\;6^{\prime\prime}$ & $8^{\circ}\;10^{\prime}\;15^{\prime\prime}$ \\
März \phantom{0}3 & $12\;\;55\;\;25$ & $237\;\;15\;\;5$ & $8\;\;54\;\;19$ \\
--- \phantom{0}5 & $12\;\;22\;\;2$ & $237\;\;30\;\;41$ & $9\;\;24\;\;52$ \\
\end{tabular}\endgroup\end{center}

\par\indent Die beiden ersten Beobachtungen sind weniger zuverlässig, besonders in Ansehung der Declinationen; hingegen ist die dritte unter günstigern Umständen gemachte, so genau, als es meine Hülfs-%
\begingroup
\GaussNewcommand{\thefootnote}{}%
\makeatletter
\long\def\@makefntext#1{\noindent#1}%
\makeatother
\interfootnotelinepenalty=10000
\footnotetext[0]{als sich Hr. Dr. \textsc{Gauss} mit Berechnung der neuen Elemente beschäftigte, wegen des durch die Kriegsumstände verursachten unordentlichen Postenlaufs noch nicht angelangt. Der Brief, welcher sie enthielt, war beinahe sechs Wochen unterwegs. [\textsc{von Zach.}]}%
\endgroup
\par
\GaussVIGathering{VI.}{46}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{287}%
\makebox[12mm][l]{{\large\bfseries 282}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS BEOBACHTUNGEN.\enspace VESTA ENTDECKUNG.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent mittel zulassen. Zur Vergleichung dienten am fünften März zwei Sterne neunter Grösse aus der
\emph{Hist. cél.}, deren scheinbare Positionen angenommen wurden wie folgt

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l}
Gerade Aufsteig. & Nördl. Abweich. \\
\hline
$237^{\circ}\;19^{\prime}\;12^{\prime\prime}$ & $9^{\circ}\;27^{\prime}\;50^{\prime\prime}$ \\
$237\;\;31\;\;13$ & $9\;\;28\;\;8$ \\
\end{tabular}\endgroup\end{center}

\par\indent Meine Ephemeride gibt hienach die Declinationen genau, die geraden Aufsteigungen 12 bis 13
Min. zu gross; letztere Differenz scheint noch im Zunehmen zu sein. Für die Mailänder Beobachtungen
der \emph{Ceres} von 1806 danke ich verbindlichst; ich habe dadurch nun auch diese Opposition in gewünschter Schärfe. Nur finde ich, dass die Declination am 4. Januar um 1 Min. zu klein ist und $29^{\circ}\;21^{\prime}\;29^{\prime\prime}3$
sein sollte (Februar-Heft 1807 S. 159). Dies ist kein Schreibfehler, denn auch die Breite ist zu klein,
und Herr \textsc{Carlini} muss sich zufälligerweise auch bei der aus den Elementen berechneten Breite um
1 Min. geirrt haben. Machen Sie diesen geschickten Astronomen doch gelegentlich aufmerksam darauf.
Mein letztes Resultat stimmt fast genau mit dem von Herrn \textsc{Carlini} berechneten überein. Ich finde die
Opposition den 3. Jan. 1806, $12^{\mathrm u}\,20^{\mathrm m}\,12^{\mathrm s}$ M.\,Z. in Mailand in $103^{\circ}\;1^{\prime}\;9^{\prime\prime}4$ wahrer Länge und
$6^{\circ}\;28^{\prime}\;32^{\prime\prime}4$ geoc. nördl. Breite. Mit Benutzung dieses Resultats werde ich nun warten, bis auch die
heurige Opposition beobachtet sein wird.

\par\medskip
\Needspace{9\baselineskip}
\begin{center}
{\large VESTA.\par}\smallskip
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XV. S. 502—508. 1807 Mai.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent --- --- ---

\par\indent „Sobald ich mit einiger Gewissheit glauben konnte“, (schreibt uns Dr. \textsc{Olbers} unterm 22. April)
„wirklich der erste Entdecker dieses neuen Planeten zu sein, bat ich unsern unvergleichlichen \textsc{Gauss},
der sich so ausnehmende Verdienste um alle diese kleinen Planeten erworben hat, ihm Namen und
Zeichen zu bestimmen. Dr. \textsc{Gauss} hat meine Bitte erfüllt; `Sie legen mir, antwortete er, die Ehre, bei
Ihrem Planeten Pathenstelle zu vertreten, so dringend an's Herz, dass ich mich derselben nicht entziehen kann, so wenig ich auch Anspruch darauf habe. Es sei also darum; ich weiss dem Planeten keinen schönern Namen zu geben, als den der Göttin, die die Völker der alten Zeit zur Schutzgöttin der
reinen Sitten, der makellosen Tugend und des häuslichen Glückes machten. Finden Sie also meine
Wahl nicht unschicklich: so heisse Ihr Töchterchen: \emph{Vesta!}' Ich finde diesen Namen sehr glücklich
gewählt. Als Zeichen hat Herr Dr. \textsc{Gauss} die symbolische Vorstellung des auf dem Altare der Göttin
brennenden heiligen Feuers \VestaAltarBody{} bestimmt, und auch dies scheint mir in aller Absicht seinem Endzweck
zu entsprechen.“

\par\nopagebreak[4]\noindent\hfill[\textsc{von Zach.}]\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{288}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 283}}\par\nobreak\medskip
\begin{center}
\large GAUSS AN BODE.
\end{center}

\begin{center}
\parbox{.71\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1810. S. 210-\kern.06em-214. Berlin 1807.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Braunschweig, den 8. Mai 1807.
\end{flushright}

\par\indent Ew. --- sage ich vielen Dank für die mir gütigst mitgetheilten Beobachtungen der Vesta. Ich
würde Ihnen die Resultate, die ich schon vor 18 Tagen gefunden hatte, geschickt haben, wenn ich
nicht anfangs Mistrauen in dieselben setzen, und hernach die Aussicht hätte haben müssen, sie bald
verbessern zu können. Das letztre ist auch jetzt noch nicht thunlich, wie Sie aus dem folgenden
sehen werden.

\par\indent Beobachtet habe ich die Vesta nur zwei Abende; die Beobachtungen wurden mir bald durch den
hohen Stand des Planeten erschwert, und ich konnte sie nachher um so eher aufgeben, da die Herren
\textsc{Olbers} und \textsc{Harding} die Güte gehabt haben, mir immer posttäglich ihre Beobachtungen zuzuschicken.
Hier sind meine beiden:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l|l}
& \multicolumn{2}{c}{Scheinbare} \\
& Ger. Aufst. \VestaAltarRA{} & Abweich. \VestaAltarDecl{} \\
\hline
1807. April 6. $8^{\mathrm u}\,22^{\mathrm m}\,45^{\rlap{\raisebox{-.32ex}{\hspace{.10em}\rule{.12em}{.28pt}}}\mathrm s}$ M.\,Z. & $182^{\circ}\;21^{\prime}\;54^{\prime\prime}6$ & $12^{\circ}\;28^{\prime}\;0^{\prime\prime}9$ \\
\phantom{1807. April} 8. $\;\;8\;\;\;\;28\;\;\;\;49$ & $181\;\;\;56\;\;\;51.0$ & $12\;\;\;35\;\;\;45.8$ \\
\end{tabular}\endgroup\end{center}

\par\indent Am 20. April, als ich Dr. \textsc{Olbers} Beobachtung vom 17., und somit ein Zeitintervall von 19 Tagen
erhalten hatte, unternahm ich die erste Bestimmung der Bahn dieses neuen Planeten. Ich theilte
auch bereits am 21. die gefundenen Elemente Hrn. Dr. \textsc{Olbers} mit, konnte es aber bei der so kurzen
Zwischenzeit, der beschränkten Genauigkeit der Beobachtungen, die grösstentheils nur am Kreismikrometer angestellt waren, und dem hier eintretenden der genauen Bestimmung nachtheiligen
Umstande, dass die Neigung der Bahn nicht gross ist, noch nicht wagen, diese Resultate auch nur
für Annäherungen mit Zuverlässigkeit auszugeben. Ich behielt mir daher vor, sie zu verbessern,
sobald ich durch spätere Beobachtungen dazu in den Stand gesetzt würde. Allein die nachher
erhaltenen Beobachtungen stimmten fortwährend mit den Elementen so genau überein, dass sich der
Unterschied noch gar nicht ausmitteln liess, und da es also eigentlich eben so gut ist, als wenn die
Elemente unmittelbar mit auf die späteren Beobachtungen gegründet waren, so glaube ich jetzt, dass
man jene nun doch mit Zuversicht als erste Annäherung gelten lassen darf. Erst mit dem Ende des
Aprils und dem Anfange dieses Monats hat die Differenz angefangen merklich zu werden, und man
sieht nun wenigstens so viel, dass jetzt die berechneten Rectascensionen etwas zu gross, die Declinationen etwas zu klein sind, aber die eigentliche Grösse dieser Differenzen ist noch zu klein und
wird durch die Beobachtungen noch zu schwankend angedeutet, als dass jetzt schon eine zweite
Berechnung der Bahn mit Nutzen vorgenommen werden könnte. Sobald der Fehler etwas beträchtlicher geworden sein wird, soll dies geschehen. Hier also meine \emph{Elemente} I. \emph{der Vesta.} (Sie stehen
schon oben S. 198 dieses Jahrbuches, \textsc{Bode}.) [Sie sind in diesem Bande auf S. 286 abgedruckt.]
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{289}%
\makebox[12mm][l]{{\large\bfseries 284}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA ELEMENTE I.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\small\textbf{Vergleichung mit sämmtlichen bis jetzt mir bekannt gewordenen Beobachtungen.}\end{center}

\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.10}
\endgroup

\par\indent Ich freue mich, dass die von mir gewählte Benennung und Bezeichnung der \emph{Vesta} Ihren Beifall
erhalten hat. [Die mittleren Zeiten sind die der Beobachtungsorte.]

\expandafter\def\csname HistoricalNoteText27\endcsname{Dieses Werk über die Bestimmung der Planetenbahnen wird nun bald erscheinen. Dr. \textsc{Gauss} schreibt uns, dass die \textsc{Perthes}'sche Buchhandlung in Hamburg den Verlag davon übernommen habe. Das Manuscript ist zwar ganz vollendet; da Dr. \textsc{Gauss} aber dem Wunsche des Herr Verlegers zu Folge, um das Werk auch solchen Ausländern lesbar zu machen, die der deutschen Sprache nicht kundig sind, dasselbe nun lateinisch herausgibt, so verursacht dies noch einigen Aufenthalt; in ein paar Monaten wird aber der Druck anfangen können.}
\par\medskip
\Needspace{5\baselineskip}
\hypertarget{native-289-lower}{}
\begin{flushright}
Braunschweig, den 23. August 1807.
\end{flushright}

\par\indent Verzeihen Ew. es gütigst, dass ich Ihnen seit der Mittheilung meiner ersten Elemente der Vesta
noch keine weitern Nachrichten von meinen spätern Untersuchungen über diesen Gegenstand eingesandt habe.
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{290}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 285}}\par\nobreak\medskip
\noindent Eine in diesem Sommer nach Bremen gemachte Reise, und eine mir nachher zugestossene Krankheit haben mich, sowie in meinen Arbeiten überhaupt, so auch in meiner Correspondenz etwas zurückgesetzt: jetzt eile ich aber um so mehr das Versäumte nachzuholen, damit Sie noch nach Gefallen von meinen Mittheilungen in Ihrem neuen Jahrbuche Gebrauch machen können.

\par\indent Meine zweiten Elemente der \VestaBodyTwoNinety{} und deren Uebereinstimmung mit sehr vielen Beobachtungen werden Ihnen bereits aus der M.\,C. bekannt sein.

\par\indent Zur Berechnung der \emph{dritten} Elemente habe ich ausser den frühern Beobachtungen, noch die Pariser und Mailänder Meridianbeobachtungen und die letzten Bremer und Lilienthaler --- welche bis zum 11. Juli reichen --- benutzt. Hier diese dritten Elemente:

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
\shortstack[l]{Epoche der Länge 1807. März 31.\\$0^{\text{u}}$ in Bremen} .\ .\ . & $192^{\circ}\,23^{\prime}\,30^{\prime\prime}1$ \\
Sonnenferne .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $69\;50\;31.9$ \\
Knoten .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $103\;18\;28.0$
\end{tabular}\endgroup\end{center}

\noindent Beide für obige Epoche und siderisch ruhend vorausgesetzt.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
Neigung der Bahn .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $7\;8\;10.7$ \\
Excentricität .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0855050$ \\
Logarithmus der halben Axe .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.3720160$ \\
Tägliche mittlere tropische Bewegung .\ .\ .\ .\ .\ . & $981^{\prime\prime}7087$
\end{tabular}\endgroup\end{center}

\par\indent Ich füge hier zugleich die nach diesen Elementen berechnete Ephemeride für das nächste Jahr bei.

[Vom 2. Mai 1808 bis 18. März 1809 mit viertägigen Zwischenräumen für Mitternacht in Seeberg sind AR. und Decl. auf Minuten genau gegeben.]

\par\bigskip
\Needspace{9\baselineskip}
\begin{center}\large VESTA.\end{center}
\begin{center}\parbox{.82\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XV. S. 590—600. 1807 Juni.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

--- --- ---

\par\indent Herr Dr. \textsc{Gauss} in Braunschweig machte folgende zwei Beobachtungen, die sich auf zahlreiche Vergleichungen mit dem \textsc{Piazzi}'schen Stern, AR. $180^{\circ}\,51^{\prime}\,27^{\prime\prime}5$, nördl. Abweich. $12^{\circ}\,35^{\prime}\,14^{\prime\prime}0$ gründen.

\begin{center}\begingroup
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|c|c|c}
1807. & \shortstack{Mittl. Zeit in\\Braunschweig} & \shortstack{Scheinb. gerade\\Aufsteigung \VestaRATwoNinety{}} & \shortstack{Scheinb. nördl.\\Abweichung \VestaDecTwoNinety{}} \\ \hline
April 6 & $8^{\text{u}}\,22^{\text{m}}\,45^{\text{s}}$ & $182^{\circ}\,21^{\prime}\,54^{\prime\prime}6$ & $12^{\circ}\,28^{\prime}\,0^{\prime\prime}9$ \\
8 & $8\ \ 28\ \ 49$ & $181\ \ 56\ \ 51.0$ & $12\ \ 35\ \ 45.8$
\end{tabular}\endgroup\end{center}

\par\indent Es war zu erwarten, dass der bewunderungswürdige Dr. \textsc{Gauss}, welcher sich so ausschliesslich Verdienste um alle neu entdeckte kleine Planeten erworben hat, diese auch bei der \emph{Vesta} einzig behaupten würde. Allein diesmal hat sich dieser grosse Geometer selbst übertroffen. „Unsern vortrefflichen \textsc{Gauss} habe ich schon oft bewundert, (schreibt uns Dr. \textsc{Olbers} unterm 20. April) aber diesmal hat er mich doch in Erstaunen gesetzt. Er erhielt meine Beobachtung der \emph{Vesta} vom 17. April am 20. April Abends um $9\tfrac{1}{2}$ Uhr und am 21. April Nachmittags um 5 Uhr konnte er mir schon die berechneten elliptischen Elemente und die Vergleichung mit allen Beobachtungen schicken. Zu diesem allen-\par
\GaussVIGathering{VI.}{47}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{291}%
\makebox[12mm][l]{{\large\bfseries 286}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA ELEMENTE I.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent „hat er nur zehn Stunden gebraucht. Zugleich ein Beweis der grossen Geschmeidigkeit seiner neuen so sehr vervollkommneten Methode\HistoricalNote{27}, Planetenbahnen zu bestimmen.“

\par\indent Dr. \textsc{Gauss} schreibt uns hierüber selbst folgendes: „Die erste Bestimmung der Bahn unternahm ich am 20. April, als ich Dr. \textsc{Olbers} Beobachtung vom 17. April erhalten hatte, wodurch die Zwischenzeit auf 19 Tage angewachsen war. Die Resultate übersandte ich am 21. April an Dr. \textsc{Olbers}. Da aber die Zwischenzeit noch so klein, die Beobachtungen fast alle nur mit dem Kreismicrometer gemacht waren und ausserdem die kleine Neigung der Bahn dieses Planeten auch noch dazu beiträgt, die Resultate verhältnissmässig weniger zuverlässig zu machen, so wagte ich es noch nicht, sie schon für eine wirkliche Annäherung zur Wahrheit auszugeben und hielt sie daher mit dem Vorsatz zurück, sie erst noch einmal durch spätere Beobachtungen zu verbessern. Erst gestern (27. April) sind mir neuere Beobachtungen zugekommen, womit ich nun gleich eine neue Berechnung zu machen dachte; allein zu meinem grossen Vergnügen finde ich, dass meine ersten Resultate damit noch so genau übereinstimmen, dass ich eigentlich mit Zuverlässigkeit noch gar nichts daran zu ändern wüsste. Indem ich also diese neue Rechnung so lange aufschiebe, bis der Fehler zu einer entschiedenen merklichen Grösse angewachsen sein wird, warte ich nun nicht länger, Ihnen die I. Elemente der \emph{Vesta} mitzutheilen.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\endgroup\end{center}

\noindent Alle drei vom mittlern Aequinoctium gezählt und die beiden letztern als tropisch ruhend betrachtet.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
%
\endgroup\end{center}

\par\indent „Hier nun die Vergleichung mit sämmtlichen bekannt gewordenen Beobachtungen.

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup\end{center}
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{292}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA\quad ELEMENTE I UND II.\par}%
\makebox[12mm][r]{{\large\bfseries 287}}\par\nobreak\medskip
\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|c|c|c|c|c|c}
1807 & \shortstack{Mittlere Zeit\\am\\Beob.-Orte} & \shortstack{Berechn. gerade\\Aufsteigung\\\VestaRATwoNinetyTwo{}} & \shortstack{Unter-\\schied.} & \shortstack{Berechn. nördl.\\Abweichung\\\VestaDecTwoNinetyTwo{}} & \shortstack{Unter-\\schied.} & Beobachter. \\ \hline
April 9 & $8^{\text{u}}\,30^{\text{m}}\,46^{\text{s}}$ & $181^{\circ}\,44^{\prime}\,25^{\prime\prime}6$ & $+8^{\prime\prime}6$ & $12^{\circ}\,39^{\prime}\,19^{\prime\prime}8$ & $+5^{\prime\prime}7$ & Olbers \\
   & $10\ \ 57\ \ 58$ & $181\ \ 43\ \ 13.8$ & $+11.5$ & $12\ \ 39\ \ 39.6$ & $+3.5$ & Harding \\
12 & $8\ \ 27\ \ 20$ & $181\ \ \ 9\ \ 25.6$ & $-8.4$ & $12\ \ 48\ \ \ 7.4$ & $-8.7$ & Olbers \\
13 & $10\ \ 39\ \ 14$ & $180\ \ 57\ \ 28.3$ & $+11.3$ & $12\ \ 50\ \ 41.5$ & $-1.5$ & Bode \\
14 & $8\ \ 19\ \ 51$ & $180\ \ 47\ \ 36.3$ & $-21.7$ & $12\ \ 52\ \ 37.2$ & $-10.9$ & Olbers \\
   & $10\ \ 34\ \ 33$ & $180\ \ 46\ \ 39.2$ & $-0.7$ & $12\ \ 52\ \ 44.4$ & $+4.7$ & Harding \\
17 & $8\ \ 12\ \ 35$ & $180\ \ 17\ \ 21.6$ & $-5.2$ & $12\ \ 57\ \ 18.3$ & $+2.3$ & Olbers \\
23 & $8\ \ 30\ \ 52$ & $179\ \ 26\ \ 39.7$ & $-1.3$ & $12\ \ 59\ \ 20.4$ & $+0.4$ & \\
25 & $9\ \ 53\ \ 49$ & $179\ \ 13\ \ \ 0.6$ & $-18.4$ & $12\ \ 57\ \ 52.4$ & $-5.6$ & \\
   & $9\ \ 49\ \ 26$ & $179\ \ 12\ \ 57.1$ & $+8.1$ & $12\ \ 57\ \ 51.9$ & $-14.1$ &
\end{tabular}\endgroup\end{center}

\par\indent Diese Übereinstimmung ist so gut, als sie sich bei diesen Beobachtungen nur erwarten lässt, und da nunmehr die Zwischenzeit 27 Tage beträgt, so ist Dr. \textsc{Gauss} der Meinung, dass diese Elemente wenigstens eine Idee von den Haupt-Dimensionen der Bahn geben. Die Umlaufszeit der Bahn wäre demnach bei der \emph{Vesta} viel schneller, als bei den andern kleinen Planeten, die Neigung der Bahn von allen am kleinsten, die Excentricität mässig; der letzte Umstand und die grosse Helligkeit des Planeten geben Dr. \textsc{Gauss} sehr grosse Hoffnung, dass wir von diesem neuen Planeten ältere Beobachtungen auffinden werden, vielleicht selbst bei \textsc{Flamsteed}. Sobald die Elemente nur mit etwas grösserer Zuverlässigkeit bekannt sein werden, wird Dr. \textsc{Gauss} darüber Nachsuchungen anstellen.

\par\indent Unterm 18. Mai schreibt uns dieser unvergleichliche Astronom: „Meine erste Ihnen schon vor einiger Zeit übersandten Elemente der \emph{Vesta}, die auf 19tägige Beobachtungen gegründet waren, stimmten bis gegen das Ende des Aprils fortwährend sehr gut mit den Beobachtungen überein: im Mai aber fing der Unterschied an, einigermaassen merklich zu werden und war am 6. Mai bis zu $+33^{\prime\prime}$ in gerader Aufsteigung und $-41^{\prime\prime}$ in Declination angewachsen. Nicht gerade, weil eine Verbesserung der Elemente nun schon nöthig gewesen wäre, sondern hauptsächlich, weil ich einiger mir verdächtig gewordener Sterne aus älteren Catalogen wegen ungeduldig war, eine Idee davon zu erhalten, wie grosse Änderungen die Elemente etwa noch erfordern würden, unternahm ich am 9. Mai, als ich Dr. \textsc{Olbers} Beobachtung vom $6^{\text{ten}}$ erhalten hatte, eine zweite Berechnung der Bahn, von der ich hier die Resultate mitzutheilen die Ehre habe.

\Needspace{16\baselineskip}
\begin{center}
II. \emph{Elemente der Vesta}
\end{center}

\begin{center}
auf 38tägige Beobachtungen gegründet.
\end{center}

\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
\shortstack[l]{Epoche der Länge, 1807, März 29. $12^{\text{u}}$\\M.\,Z. in Bremen} .\ .\ .\ .\ .\ . & $192^{\circ}\,9^{\prime}\,53^{\prime\prime}9$ \\
Sonnenferne .\ .\ .\ .\ .\ .\ .\ .\ . & $69\;57\;52$ \\
Aufsteigender Knoten .\ .\ .\ .\ .\ . & $103\;18\;34$ \\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Tägliche mittlere tropische Bewegung  & $980^{\prime\prime}707$ \\
Excentricität .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0872230$ \\
Logarithm der mittl. Entfernung . & $0.3723521$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $7^{\circ}\,8^{\prime}\,6^{\prime\prime}8$
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}

\par\indent „Diese Elemente stimmen noch bis zum $11^{\text{ten}}$, als so weit meine erhaltenen Beobachtungen reichen, auf's schönste mit diesen überein; ich habe bisher zusammen 68 Beobachtungen verglichen; die Übereinstimmung ist durchgehends so, dass sich nirgends eine entschiedene Differenz zwischen dem berechneten und dem wahren Orte angeben lässt.“

\par\indent „Meine Hoffnung, dass wir Beobachtungen der \emph{Vesta} in der \emph{Historia coelestis} antreffen werden, ist noch immer sehr gross, aber bei denjenigen vermissten Sternen, die ich gleich anfangs als verdächtig angezeichnet hatte, ist die Hoffnung grösstentheils verschwunden. Blos über 91 \emph{Virginis} nach
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{293}%
\makebox[12mm][l]{{\large\bfseries 288}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\quad ELEMENTE III.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent „\textsc{Flamsteed} will ich noch nicht absprechen, die Länge würde sich mit dem Orte der \emph{Vesta} sehr gut vereinigen lassen, wenn die mittlere tägliche Bewegung nur etwa $6^{\prime\prime}$ grösser wäre, als nach den II. Elementen; aber die Breite \emph{scheint} etwas zu gross. Bald werden wir hierüber bestimmter urtheilen können.“

\par\indent ---\ ---\ ---\par
\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-293-lower}{}
\begin{center}
\large VESTA.
\end{center}
\GaussVICitation{.78}{Monatliche Correspondenz. Band XVI. S. 83—92. 1807 Juli.}

\par\indent Kaum ist seit der ersten zum drittenmal einem Deutschen gelungenen Entdeckung eines neuen Planeten, der \emph{Vesta}, ein Zeitraum von drei Monaten verflossen, und schon wurde dieses kleine Gestirn auf den meisten in- und ausländischen Sternwarten aufgefunden, beobachtet, und so dem Geometer die Data geliefert, um die Bahn des neuen Irrsterns zu erforschen und in engere Grenzen einzuschliessen. Wenn die schnelle Vermehrung dieser schwierigen Beobachtungen, wenn die systematische nicht zufällige Art der Entdeckung dieses neuen Planeten eine neue merkwürdige glänzende Epoche in dem praktischen Zustande der beobachtenden Astronomie bezeichnet, so muss es auf der andern Seite den Mathematiker, der bekannt ist mit frühern Bemühungen über Methoden zu Bestimmung von Planeten-Bahnen, bekannt mit den weitläuftig ermüdenden Rechnungen, die alle zeither gegebene directe und indirecte Verfahrungs-Arten erforderten, in ein freudiges Erstaunen versetzen, wenn er sieht, wie die ersten Elemente dieses Planeten, nach einer nur 10stündigen Arbeit, schon als sehr genähert, und bald darauf die zweiten, aus einem durchlaufenen kleinen heliocentrischen Bogen von noch nicht $11^{\circ}$ mit einer Sicherheit und Schärfe dargestellt werden, dass die nach diesen II. Elementen berechneten Örter der \emph{Vesta} mit 84 beobachteten, auf eine Art harmoniren, wie es kaum bei ältern Planeten-Tafeln der Fall immer ist.

\par\indent Meine zweiten Elemente der \emph{Vesta}, schreibt uns unterm 7. Juni der Geometer, dem Bestimmung von Planeten-Bahnen nur leichtes Spiel zu sein scheint, die ich Ihnen vor einiger Zeit überschickte, haben sich so brav gehalten, dass ich bisher noch keine Veranlassung gehabt habe, etwas daran zu verbessern. Die Beobachtungen seit der Mitte des Mai zeigen zwar, dass die Elemente die Rectascensionen etwas zu gross geben, allein diese Differenz ist noch in sehr engen Grenzen geblieben. Die Declinationen stimmen fortdauernd vortrefflich. Wahrscheinlich werden die Elemente bis zu dem Zeitpunkte, wo die \emph{Vesta} für dieses Jahr unsichtbar werden wird, sich um etwa $1^{\prime}$ von den Beobachtungen entfernen können, daher ich es für überflüssig halte, früher eine neue Bestimmung der Bahn vorzunehmen. Für diesmal schicke ich Ihnen also nur die sorgfältig gemachte Vergleichung aller mir bekannt gewordenen Beobachtungen mit den zweiten Elementen; die Differenzen bis etwa zum 6. Mai wird man dreist dem grössern Theile nach auf die respectiven Beobachtungen schieben können. Die meisten dieser Beobachtungen (34) sind zu \emph{Bremen} angestellt, 15 zu \emph{Göttingen}, 12 zu \emph{Lilienthal}, 10 in \emph{Berlin}, 5 in \emph{Greenwich}, 3 in \emph{Paris}, 3 in \emph{Prag}, 2 in \emph{Braunschweig}, zusammen 84.
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{294}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA\quad ELEMENTE II.\par}%
\makebox[12mm][r]{{\large\bfseries 289}}\par\nobreak\medskip
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.10}

\endgroup
\smallskip
\par\indent „\textsc{Harding}'s Declination vom 6. April und \textsc{Olbers} Declinationen vom 1. und 19. Mai
scheinen fehlerhaft zu sein. Bei verschiedenen Beobachtungen von \textsc{Olbers}, \textsc{Harding} und
\textsc{Bessel} ist die Vergleichung nach einigen spätern Berichtigungen gemacht, daher die Ihnen vielleicht
früher mitgetheilten Angaben etwas differiren werden.“ — [\textsc{Groombridge} und \textsc{Maskeline}
machten Meridian-Beobachtungen.]

\smallskip
\par\indent ---\ ---\ ---\par

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-295-lower}{}
\begin{center}
\large VESTA.
\end{center}
\GaussVICitation{.77}{Monatliche Correspondenz. Band XVI. S. 285—291. 1807 September.}

\par\indent ---\ ---\ ---\par\nobreak\smallskip
\par\indent „Mit dem 8. Juli, schreibt uns Dr. \textsc{Olbers}, habe ich meine Beobachtungen geschlossen, da der
niedere Stand des Planeten, Mondschein und Dämmerung sie zu sehr erschwerten. Die sechs letztern
Beobachtungen sind in Gegenwart unseres vortrefflichen Freundes, \textsc{Gauss}, angestellt worden, der mich
mit einem Besuch erfreut hat. Dieser vortreffliche Astronom wird uns nun sehr bald die III. Elemente
der \emph{Vesta} geben. Indessen werden die zweiten Elemente nur unbedeutende Correctionen erleiden, da sie
auch die letzten Beobachtungen noch so genau darstellen, und die AR. nur etwa $1^{\prime}$ zu gross, die Declinat.
noch keine $30^{\prime\prime}$ zu klein geben. Nach den II. Elementen habe ich gefunden, dass \emph{Vesta} am 25. März
1796 in der Zone stand, die damals nach der \emph{Hist. Cél.} beobachtet wurde. Doch kann ein kleiner sehr
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{296}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA\quad ELEMENTE III.\par}%
\makebox[12mm][r]{{\large\bfseries 291}}\par\nobreak\medskip
\noindent möglicher Fehler in der halben grossen Achse, und also in der mittlern Bewegung der \emph{Vesta}, die Declination derselben für diesen Tag noch sehr ändern. Ob ein beobachteter Stern in dieser Zone jetzt fehlt,
weiss ich nicht, weil der Theil derselben, in dem die \emph{Vesta} stehen konnte, jetzt unter den Sonnenstrahlen verborgen ist.“

\par\indent Diese \emph{dritten Elemente}, zu denen Dr. \textsc{Gauss} ausser allen in dieser Zeitschrift schon bekannt gemachten Beobachtungen auch noch eine Reihe Pariser Beobachtungen vom 13. April bis 22. Mai, die ihm
Hr. \textsc{Bouvard} mitgetheilt, benutzt hatte, erhielten wir vor wenig Tagen, und wir lassen solche hier
folgen:

\smallskip

\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
Epoche 31. März 1807 Mittag in Bremen  & $192^{\circ}\;23^{\prime}\;30^{\prime\prime}1$ \\
Tägliche tropische Bewegung .\ .\ . & $981^{\prime\prime}8459$ \\
\shortstack[l]{Sonnenferne; für die Epoche siderisch\\ruhend} .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $69^{\circ}\;50^{\prime}\;31^{\prime\prime}9$ \\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Aufsteigender Knoten .\ .\ .\ .\ . & $103^{\circ}\;18^{\prime}\;28^{\prime\prime}$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $7\;8\;10.7$ \\
Excentricität .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0855050$ \\
Logarithm des mittlern Abstandes .\ . & $0.3720160$ \\
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\par\indent Die Differenz dieser Elemente von den zweiten ist nur unbedeutend, doch wird durch diese der
geocentrische Ort der \emph{Vesta} zur Zeit der nächsten Opposition im September 1808 um $22^{\prime}$ grösser. Zugleich hatte Dr. \textsc{Gauss} die Güte, uns jene Reihe Pariser Beobachtungen nebst den Differenzen der beobachteten Positionen mit den nach den II. Elementen berechneten zu überschicken.

\smallskip
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{center}
\end{center}\endgroup

\par\indent Die Zeiten sind hier von Mitternacht gezählt, und die Declination vom 21. April ist offenbar um
eine Minute zu klein. Allein wer erstaunt nicht über diese ganz vortreffliche Übereinstimmung der II.
Elemente mit dem Himmel?

\par\indent „Die Ephemeride für den Lauf der \emph{Vesta} im nächsten Jahr, schreibt uns Dr. \textsc{Gauss} ferner, folgt
hiebei. Ein grosser Theil des diesmaligen Laufs der \emph{Vesta} fällt auf die \textsc{Harding}'sche Karte für die Bewegung der \emph{Ceres} 1804, die der M. Corr. beigefügt ist. Herr Prof. \textsc{Harding} wird dasjenige Blatt seines
Atlasses, welches das übrige enthält, nächstens dem Kupferstecher übergeben. Diese nützliche Unternehmung kann nicht genug empfohlen und unterstützt werden. Das erste sehr nett gestochene Blatt
habe ich bereits in \emph{Bremen} gesehen.“

\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{297}%
\makebox[12mm][l]{{\large\bfseries 292}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO\quad ELEMENTE VII.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Leider wird nach beifolgender Ephemeride die \emph{Vesta} erst im Mai oder Juni des folgenden Jahres
wieder sichtbar werden. [Lauf der Vesta von 1808 Mai 2. bis 1809 März 18. mit viertägigen Zwischenräumen nach den III. Elementen AR. und Decl. auf Minuten log. des Abstandes in vier Decimalen.]

\par\indent Bei den jetzt schon ziemlich genäherten Elementen der \emph{Vesta}-Bahn wird es interessant sein, ihre
Aufsuchung in ältern Stern-Verzeichnissen zu versuchen. Unsere Bemühung eine Beobachtung der \emph{Vesta}
unter \textsc{Mayer}'s Beobachtungen aufzufinden war bis jetzt vergeblich.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\Needspace{10\baselineskip}\bigskip
\begin{center}
\large COMET 1807.
\end{center}
\GaussVICitation{.73}{Monatliche Correspondenz. Band XVI. S. 562—567. 1807 December.}
\par\indent ---\ ---\ --- Dr. \textsc{Gauss} der die Bahn keines am Himmel erscheinenden Fremdlings unbeachtet lässt,
schrieb uns unterm 16. November: „Aus Bremer und Lilienthaler Beobachtungen bis zum 5. November
habe ich folgende parabolische Elemente des Cometen abgeleitet

\smallskip

\begin{center}\begin{tabular}{lr}
Durchgang duchs Perihelium 18. Sept. .\ .\ .\ .\ . & $19^{\text{u}}\;6^{\text{m}}$ in Paris \\
Longit. Perihelii .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $271^{\circ}\;0^{\prime}\;13^{\prime\prime}3$ \\
$\AscendingNode$ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $266\;38\;31.2$ \\
\multicolumn{2}{l}{beide vom scheinbaren Aequinoct ab gezählt} \\
Log. des kleinsten Abstandes .\ .\ .\ .\ .\ . & $9.8114927$ \\
{}[Neigung der Bahn .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $63^{\circ}\;12^{\prime}\;35^{\prime\prime}6$] \\
\multicolumn{2}{l}{Bewegung rechtläufig}
\end{tabular}\end{center}

\par\indent Diese Elemente sind nur unbedeutend verschieden von denen, die ich schon früher aus einigen
Berliner Beobachtungen berechnet hatte, und ebenso weichen sie nur wenig von denen ab, welche Hr.
\textsc{Bessel} aus einer kürzern Reihe von Beobachtungen abgeleitet hat. Von Göttingen aus werde ich Ihnen
mehr darüber schreiben.“

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\par\Needspace{10\baselineskip}\bigskip
\begin{center}
\large JUNO. ELEMENTE VII.
\end{center}
\GaussVICitation{.73}{Göttingische gelehrte Anzeigen. Stück 14. S. 129. 130. 1808 Januar 23.}

\par\indent Von der \emph{Juno} sind aus dem verwichenen Jahre keine Beobachtungen bekannt geworden als diejenigen, welche Hr. Inspector \textsc{Bessel} in Lilienthal im März, April und Mai mit dem Kreis-Micrometer
angestellt hat. Es ist auch wahrscheinlich, dass die überaus geringe Lichtstärke dieses Planeten nirgends Beobachtungen an fixen Instrumenten erlaubt haben wird: überdies waren die meisten Astronomen zur Zeit seiner Sichtbarkeit zu sehr mit der neu entdeckten \emph{Vesta} beschäftigt, worüber die Juno
etwas vernachlässigt sein mag. Unser Hr. Prof. \textsc{Gauss} hat daher keinen Anstand genommen, jene Beobachtungen zur Verbesserung der letzten Elemente der Juno anzuwenden, zumal da Hr. \textsc{Bessel} mit
\par\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{298}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO\quad ELEMENTE VII.\quad COMET VON 1707.\par}%
\makebox[12mm][r]{{\large\bfseries 293}}\par\nobreak\medskip
\begingroup\fontsize{10.5}{12.3}\selectfont
\noindent einem vortrefflichen Telescop beobachtet hat, und in Behandlung des Kreis-Micrometers eine
ausgezeichnete Fertigkeit besitzt. Zuerst wurde vermittelst der Beobachtungen aus dem Mai die
Opposition bestimmt, wofür sich folgendes Resultat ergab:

\[
\begin{array}{l}
1807.\ \text{Mai}\ 17.\quad 12^{\text{u}}\,27^{\text{m}}\,41^{\text{s}}\ \text{m.\,Z. in Göttingen}\\[2pt]
\text{wahre Länge}\ .\ .\ .\ .\ .\ 236^{\circ}\ 4^{\prime}\ 57^{\prime\prime}6.\\[2pt]
\text{wahre geocentrische Breite}\quad 16\;56\;0.1\ \text{nordl.}
\end{array}
\]\par\indent Aus der Verbindung dieser Opposition mit denen von 1804 und 1806, und andern Oertern von 1804,
1805 und 1806, wurden dann folgende neue Elemente (VII.) berechnet, wodurch die sämmtlichen
zum Grunde gelegten Beobachtungen möglichst genau dargestellt werden: [Sie stehen in diesem
Abdrucke auf Seite 294 als Theil des Briefes an \textsc{Bode} vom 24. Januar 1808.]\par\indent Die Ephemeride für die nächste Erscheinung der Juno nach diesen neuen Elementen ist bereits
vollendet, und die Astronomen werden dieselbe in der Monatlichen Correspondenz des Freiherrn
\textsc{von Zach} finden. Diese Rechnung war um so nothwendiger, da die von Hrn. Prof. \textsc{Bode} im Jahrbuche
für 1810 nach den VI. Elementen construirte Ephemeride um die Zeit der nächsten Opposition die
Rectascensionen um mehr als $\frac{3}{4}$ Grad zu gross gibt, und die Aufsuchung und
Beobachtung der Juno durch ihre auch diesmal noch sehr geringe Lichtstärke sehr erschwert
werden wird.

\par\medskip
\Needspace{10\baselineskip}
\hypertarget{native-298-lower}{}
\begin{center}
{\large GAUSS AN BODE.\par}\smallskip
\parbox{.78\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1811. S. 135—139. Berlin 1808.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\noindent\hfill Göttingen 1808. Januar 24.\par\smallskip

{\rightskip=0pt plus 1em\par\indent Anfangs die mit der Veränderung meines Aufenthalts; verbundenen Unruhen, und nachher die
durch eine höchst ungünstige Witterung vereitelte Hoffnung, Ihre communicirten
Cometenbeobachtungen durch zahlreiche hiesige erwidern zu können, werden mein langes
Stillschweigen entschuldigen. Hier haben Ew. --- indess die wenigen Beobachtungen des
Cometen, die ich dem hier fast ununterbrochen bedeckten Himmel habe abgewinnen können.\par}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{lrrrl}
& M. Z. in Göttingen. & AR. & Decl. & \\
1807. Dec. 17. & $11^{\text{u}}\,24^{\text{m}}\,44^{\text{s}}$ & $305^{\circ}\;54^{\prime}\;0^{\prime\prime}$ & $45^{\circ}\;4^{\prime}\;30^{\prime\prime}$ & \\
29. & $7\;59\;21$ & $318\;57\;41$ & $46\;41\;48$ & \\
& $11\;36\;33$ & $319\;6\;35$ & $46\;43\;11$ & \\
1808. Jan. 4. & $7\;22\;12$ & $325\;11\;19$ & $47\;12\;46$ & \smash{\raisebox{16.5pt}{$\left.\vphantom{\begin{array}{c}0\\0\\0\\0\end{array}}\right\}$ von mir.}}\\
& $9\;13\;57$ & $325\;15\;53$ & & \\
& $17\;30\;26$ & $325\;36\;38$ & & von Hrn. Prof. \textsc{Harding}.\\
\end{tabular}
\end{center}

\Needspace{3\baselineskip}
\par\indent Die parabolische Bahn des Cometen hatte ich bereits im Anfang November aus einigen Bremer
und Lilienthaler Beobachtungen berechnet; da dieselben bisher noch nicht bekannt geworden
sind, so theile ich sie Ihnen hier mit.

\par\endgroup
\GaussVIGathering{VI.}{49}
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{299}%
\makebox[12mm][l]{{\large\bfseries 294}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\enspace PALLAS.\enspace JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begingroup\fontsize{10.5}{12.3}\selectfont
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\multicolumn{2}{@{}l}{Durchgang durch das Perihelium 18. Sept. $19^{\text{u}}\,16^{\text{m}}\,0^{\text{s}}$ Merid. von Paris.}\\
Länge des Perihelium .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271^{\circ}\;0^{\prime}\;13^{\prime\prime}3.$ \\
Logarithm des kleinsten Abstandes , .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9.8114927$ \\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266^{\circ}\;38^{\prime}\;31^{\prime\prime}2.$ \\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63\;12\;35.6.$ \\
\multicolumn{2}{@{}l}{Bewegung rechtläufig.}
\end{tabular}\end{center}

\par\indent Diese Elemente wichen Ende November und Anfang December gegen $1^{\prime}$ von den Beobachtungen ab,
nachher aber hat der Fehler wieder abgenommen. Sollte es mir gelingen noch einige
Beobachtungen des Cometen zu erhalten, so werde ich danach obige Bahn noch einmal verbessern,
die Correctionen werden aber gewiss sehr klein sein. Ueber die Abweichung der Bahn von der
Parabel, die nicht beträchtlich sein kann, wird sich aus den Beobachtungen schwerlich etwas
entscheiden lassen.

\par\indent Meine neuen (X.) Elemente der \emph{Pallas} sind folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche 1808 Meridian von Göttingen .\;.\;.\;.\;.\;.\;.\; & $252^{\circ}\;32^{\prime}\;28^{\prime\prime}5$ \\
Tägliche tropische Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $770^{\prime\prime}2143$ \\
Logarithm der halben grossen Axe .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.4423149$ \\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2450198$ \\
Perihelium 1803 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $121^{\circ}\;3^{\prime}\;11^{\prime\prime}4$ \\
$\AscendingNode\;1803$ .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $172\;28\;56.9$ \\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $34\;37\;41.0$ \\
\end{tabular}\end{center}

\par\indent Die Elemente der \emph{Juno} habe ich vor Kurzem nach Hrn. \textsc{Bessel}'s im vorigen Jahre
angestellten Beobachtungen verbessert. Hier die neuen (VII.) Elemente:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche, Meridian von Göttingen 1805 .\;.\;.\;.\;.\;.\;.\; & $42^{\circ}\;37^{\prime}\;3^{\prime\prime}7$ \\
1806 .\;.\;.\;.\;.\;.\;.\; & $125\;7\;57.8$ \\
1807 .\;.\;.\;.\;.\;.\;.\; & $207\;38\;51.8$ \\
1808 .\;.\;.\;.\;.\;.\;.\; & $290\;23\;19.8$ \\
Mittlere tägliche tropische Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\; & $813^{\prime\prime}8468$ \\
Tropische Umlaufszeit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $1592\;\text{Tage}\;10\tfrac12\;\text{St.}$ \\
Sonnennähe 1805 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $53^{\circ}\;19^{\prime}\;0^{\prime\prime}2$ \\
Aufsteigender Knoten 1805 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $171\;4\;28.2$ \\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2554996$ \\
Logarithm der halben grossen Axe .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.4263781$ \\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $13^{\circ}\;4^{\prime}\;26.2$ \\
\end{tabular}\end{center}

\par\indent Die hienach berechnete Ephemeride für 1808 ist folgende: [Sie gibt für Mitternacht in
Göttingen vom 16. April bis 28. December mit vier Tagen Zwischenräumen AR. und Decl. auf
Minuten genau.]

\par\indent Mein Werk über die Bestimmung der Bahnen der Himmelskörper ist jetzt unter der Presse; auf
Ostern hoffe ich wird es erscheinen können.

\par\endgroup
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{300}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\enspace VESTA.\enspace PALLAS.\enspace JUPITERSTRABANTEN.\par}%
\makebox[12mm][r]{{\large\bfseries 295}}\par\nobreak\medskip
\begin{flushright}
Göttingen 1808 Juli 23.
\end{flushright}

\par\indent Ew. --- Wunsche zufolge theile ich Ihnen hier meine Beobachtungen mit, die ich seither an
den neuen Planeten habe machen können. Sie sind alle am Kreismicrometer gemacht; an unserm
Mauerquadranten wird dies Jahr blos die Vesta beobachtet werden können, und diese culminirt
noch bei Tage.

\Needspace{9\baselineskip}
\begin{center}\emph{Beobachtungen der Juno.}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittl. Zeit\\in Göttingen} & \shortstack{Gerade\\Aufsteigung} & \shortstack{südliche\\Abweichung}\\
Juni 20 & $11^{\text{u}}\,49^{\text{m}}\,0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
Juli 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\begin{center}\emph{Beobachtungen der Vesta.}\end{center}

\begin{center}\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrl}
Juni 22 & $13^{\text{u}}\,46^{\text{m}}\,25^{\text{s}}$ & $353^{\circ}\;12^{\prime}\;17^{\prime\prime}$ & $9^{\circ}\;12^{\prime}\;16^{\prime\prime}$ & \\
Juli 1 & $14\;38\;57$ & $354\;28\;3$ & $9\;9\;39$ & \\
2 & $12\;50\;2$ & $355\;7\;7$ & & (v. Hrn. Prof. \textsc{Harding}).\\
13 & $13\;22\;37$ & $356\;35\;27$ & $9\;27\;40$ & \\
\end{tabular}\end{center}

\Needspace{7\baselineskip}\begin{center}\emph{Beobachtungen der Pallas.}\end{center}

\begin{center}\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrl}
Juli 13 & $12^{\text{u}}\,3^{\text{m}}\,17^{\text{s}}$ & $300^{\circ}\;21^{\prime}\;49^{\prime\prime}$ & $18^{\circ}\;41^{\prime}\;44^{\prime\prime}$ Nordl. & \\
15 & $12\;1\;28$ & $299\;57\;3$ & $18\;32\;40$ & (v. Hrn. Prof. \textsc{Harding}).\\
\end{tabular}\end{center}

\par\indent Die Vesta hat jetzt schon die $7^{\text{te}}$ Grösse; aber Juno und Pallas sind sehr
lichtschwach und kaum $10^{\text{ter}}$ Grösse zu schätzen. Ceres habe ich noch nicht
gesehen. Die Beobachtungen der Pallas werden nicht sehr zuverlässig sein, da sie nur mit
einem schwächern Instrumente haben gemacht werden können, indem der Planet für das
Herschelsche Telescop jetzt zu hoch steht. --- Wegen der Elemente beziehe ich mich auf
No. 14. 40. 107. unsrer gel. Anzeigen [Seite 292. 299. 300 dieses Bandes]. Ephemeriden für
das nächste Jahr werde ich erst nach neuer Verbesserung der Elemente besorgen. Bei der
Vesta finde ich um so weniger eine nöthig, da sie, wenn sie im März 1809 unsichtbar
geworden, erst im Oct. oder Nov. 1809 wieder sichtbar werden wird. --- Hier noch einige
Jupitertrabanten-Eintritte:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lccl}
$2^{\text{ter}}$ Trab. Juni 22. & $12^{\text{u}}\,45^{\text{m}}\,9^{\text{s}}$ & & \textsc{Harding} $3\tfrac12$f. \textsc{Dollond}.\\
& $12\;45\;32$ & & \textsc{Gauss} $10$f. \textsc{Herschel}.\\
$1^{\text{ster}}$ Trab. Juli 13. & $13\;45\;36$ & & \textsc{Harding} $4$f. \textsc{Dollond}.\\
& $13\;45\;38$ & & \textsc{Thiarks} $3\tfrac12$f. \textsc{Dollond}.\\
& $13\;45\;38$ & & \textsc{Gauss} $10$f. \textsc{Herschel}.\\
\end{tabular}

Austritte.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lccl}
$4^{\text{ter}}$ Trab. Juli 14. & $13\;35\;16$ & & \textsc{Harding} $10$f. \textsc{Herschel}.\\
& $13\;35\;56$ & & \textsc{Thiarks} $3\tfrac12$f. \textsc{Dollond}.\\
$2^{\text{ter}}$ Trab. Juli 24. & $12\;32\;13$ & & \textsc{Thiarks} $3\tfrac14$f. \textsc{Dollond}.\\
& $12\;32\;27$ & & \textsc{Harding} $4$f. \textsc{Dollond}.\\
\end{tabular}
\end{center}

\Needspace{8\baselineskip}\par\indent Ferner 2 Sternbedeckungen.

\smallskip
\noindent Juni 4.\quad $9^{\text{u}}\,3^{\text{m}}\,39^{\text{s}}0$\quad Eintritt von $\iota$ Virginis. \textsc{Gauss} und \textsc{Harding} in derselben Secunde.

\smallskip
\noindent Juli 6.\quad $10\;39\;6.2$\quad Eintritt von $\mu$ Sagittarii. \textsc{Gauss}.

\smallskip
{\rightskip=0pt plus 3em\par\indent Kürzlich ist der Instrumentenvorrath unsrer Sternwarte durch ein Geschenk des Königs mit
einem Spiegeltelescop von \textsc{Chevalier} und einem \textsc{Berthoud}'schen Zeithalter vermehrt. --- Der
Druck meines\par}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{301}%
\makebox[12mm][l]{{\large\bfseries 296}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\quad VESTA.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
{\rightskip=0pt plus 3em\noindent Werks über die Bestimmung der Planetenbahnen ist noch nicht vollendet. Erst 12 Bogen sind
bis jetzt fertig, das Ganze wird etwa 30 halten. Von Hrn. Prof. \textsc{Hardings} Karten erwarten
wir posttäglich das $4^{\text{te}}$ Blatt. Möchte nur dieses kostbare Unternehmen auch eine
hinlängliche Unterstützung bei dem Publicum finden! ---\par}

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-301-lower}{}
\begin{center}\large GAUSS AN VON LINDENAU.\end{center}
\begin{center}\parbox{.87\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XVII. S. 182—188. 1808 Februar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{flushright}
Göttingen, am 25. Januar 1808.
\end{flushright}

\par\indent Entschuldigen Sie durch ein beispiellos schlechtes Wetter meinen vereitelten Wunsch, Ihnen
eine Reihe guter hiesiger Cometen-Beobachtungen mitschicken zu können. In der ganzen Zeit,
dass ich hier bin (seit dem 21. November) sind mehr nicht als 3 Abende gewesen, wo ich dem
ungünstigen Himmel einige kärgliche Beobachtungen habe abgewinnen können, die ich hier
nebst den Unterschieden meiner Elemente folgen lasse: [es sind die Beobachtungen vom
Dec. 17. 29. Jan. 4., die weiter unten Seite 298 im Abdruck des Aufsatzes vom 25. Febr.
1808 der Gött. gel. Anzeigen stehen.]

\par\indent Auf die Beobachtungen vom 29. December ist weniger zu rechnen, da das Instrument, womit
sie angestellt wurden, schlecht montirt ist. Die beiden ersten Beobachtungen vom 4. Januar
sind blos einzelne zwischen Wolken gemachte Bestimmungen, die ich aber an sich für gut
halte; die letzte ist von meinem würdigen Collegen, Hrn. Prof. \textsc{Harding}, und das Mittel aus
einigen gut harmonirenden Vergleichungen. Uebrigens vertragen die Beobachtungen des
Cometen in der letzten Zeit keine grosse Genauigkeit, da seine geringe Lichtstärke und die
Unkenntlichkeit seines Kerns nicht mehr so scharfe Beobachtung der Ein- und Austritte
erlauben. Im December-Heft der M.\,C. [S. 292 d. B.] ist übrigens bei meinen Elementen die
Neigung der Bahn vergessen, welche $63^{\circ}\;12^{\prime}\;35^{\prime\prime}6$ ist. Ich sehe dies in dem so
eben mir communicirten Exemplare des Hrn. Hofrath \textsc{Blumenbach}.

\par\indent Für die mir gütigst mitgetheilten Mailänder Beobachtungen der \VestaAltarThreeOhOne{} bin ich Ihnen sehr verpflichtet. Mein vortrefflicher Freund, Hr. \textsc{Bessel}, hat die
Gefälligkeit gehabt, die letzten auf das schärfste mit gehöriger Rücksicht auf Refraction
zu reduciren. Hier die Resultate dieser Reductionen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrrr}
& & & & \multicolumn{2}{c}{Differenzen}\\
1807 & Mittl. Zeit & AR. & Declination & AR. & Declin.\\\hline
Sept. 5 & $7^{\text{u}}\,21^{\text{m}}\,13^{\text{s}}0$ & $211^{\circ}\;29^{\prime}\;4^{\prime\prime}5$ & $8^{\circ}\;2^{\prime}\;49^{\prime\prime}9$ Südl. & $-46^{\prime\prime}6$ & $-53^{\prime\prime}0$\\
8 & $7\;14\;47.5$ & $212\;49\;55.4$ & $8\;38\;18.1$ & $-54.0$ & $-59.3$\\
8 & $7\;29\;44.8$ & $212\;50\;11.5$ & $8\;38\;16.0$ & $-53.2$ & $-49.9$\\
10 & $7\;13\;14.9$ & $213\;44\;31.7$ & $9\;1\;45.8$ & $-65.5$ & $-61.4$\\
21 & $7\;4\;10.8$ & $218\;51\;35.2$ & $11\;7\;42.5$ & $-82.4$ & $-64.5$\\
26 & $6\;53\;51.8$ & $221\;15\;21.1$ & $12\;2\;59.3$ & $-99.5$ & $-66.9$\\
\end{tabular}\end{center}

\par\indent Herr Prof. \textsc{Harding} hat die Güte gehabt, diese Beobachtungen mit meinen III. Elementen zu
vergleichen. Hieraus haben sich folgende Differenzen ergeben: [die in diesem Abdruck oben
den Beobachtungen beigesetzt sind.]

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{302}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 297}}\par\nobreak\medskip
\par\indent Ich halte es für überflüssig, hienach jetzt noch einmal die III. Elemente zu verbessern. Die
Correctionen würden nur sehr klein sein, und die Ephemeride im September-Heft der M.\,C. wird zur
Auffindung hinreichen.

\par\indent Die neuen Elemente der \emph{Pallas}, wonach die Ephemeride im December-Heft der M.\,C. berechnet
war, sind folgende:

\begin{center}
X$^{\text{te}}$ Elemente
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}[b]{@{}c|r@{}}
Epoche & \shortstack{Meridian von\\Göttingen}\\\hline
1802 & $143^{\circ}\;33^{\prime}\;58^{\prime\prime}7$\\
1803 & $221\;39\;26.9$\\
1804 & $299\;57\;45.4$\\
1805 & $18\;3\;13.6$\\
1806 & $96\;8\;41.8$\\
1807 & $174\;14\;10.0$\\
1808 & $252\;32\;28.5$\\
\end{tabular}\quad
\begin{tabular}[b]{@{}lr@{}}
Tägliche tropische Bewegung .\;.\;.\;.\;.\; & $770^{\prime\prime}2143$\\
Logarithm der halben grossen Achse .\;.\; & $0.4423149$\\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2450198$\\
Perihelium 1803 .\;.\;.\;.\;.\;.\;.\; & $121^{\circ}\;3^{\prime}\;11^{\prime\prime}4$\\
$\AscendingNode$, 1803 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $172\;28\;56.9$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\; & $34\;37\;41.0$\\
\end{tabular}\end{center}

\par\indent Diese Elemente gründen sich blos auf die vier Oppositionen von 1803. 1804. 1805 und 1807; auf die
Beobachtungen von 1802 ist gar nicht Rücksicht genommen, da sie zur scharfen Bestimmung der
Opposition nicht brauchbar sind. Von jenen Oppositionen werden alle Längen genau dargestellt,,
die Breiten lassen sich zwar nicht genau vereinigen, doch gehen die Differenzen nicht auf $\frac12$
Minute. Übrigens wird die Pallas 1808 schwieriger zu beobachten sein als je, da sie sich gerade in
ihrem Aphelium befindet.

\Needspace{19\baselineskip}
\par\indent Vor einiger Zeit habe ich denn auch die Elemente der \emph{Juno} verbessert. Die Resultate und die
darnach berechnete Ephemeride für 1808 finden Sie beiliegend. Ich bemerke also nur noch, dass Herr
Prof. \textsc{Harding} die Güte gehabt hat, die neuen VII$^{\text{ten}}$ Elemente mit den
Beobachtungen des Herrn \textsc{Bessel} sorgfältig (jedoch mit Vernachlässigung der Parallaxe) zu
vergleichen.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|r|r|r|r|r}
1807 & \shortstack{Mittlere Zeit\\Lilienthal} & \shortstack{Berechnete\\AR.} & \shortstack{Untersch.\\R--B} & \shortstack{Berechn. südl.\\Declination} & \shortstack{Untersch.\\R--B}\\\hline
Mai 5 & $12^{\text{u}}\,46^{\text{m}}\,4^{\text{s}}$ & $240^{\circ}\;5^{\prime}\;11^{\prime\prime}4$ & $+26^{\prime\prime}6$ & $3^{\circ}\;44^{\prime}\;27^{\prime\prime}1$ & $+7^{\prime\prime}8$\\
7 & $12\;25\;33$ & $239\;42\;31.0$ & $+3.6$ & $3\;34\;18.0$ & $+17.6$\\
8 & $11\;30\;29$ & $239\;31\;22.3$ & $+5.6$ & $3\;29\;29.4$ & $+0.1$\\
19 & $12\;8\;26$ & $237\;17\;26.9$ & $-5.6$ & $2\;40\;34.5$ & $-3.8$\\
23 & $11\;51\;8$ & $236\;28\;5.2$ & $-9.5$ & $2\;26\;12.1$ & $+5.9$\\
24 & $11\;14\;57$ & $236\;16\;7.4$ & $-5.2$ & $2\;22\;59.9$ & $-0.2$\\
25 & $11\;54\;26$ & $236\;3\;31.0$ & $-2.6$ & $2\;19\;44.7$ & $-2.3$\\
26 & $11\;50\;58$ & $235\;51\;11.4$ & $-5.7$ & $2\;16\;41.9$ & $-16.0$\\
\end{tabular}\end{center}

\par\indent Bei der Ephemeride für die $\Pallas$ finde ich den Druckfehler zu verbessern, dass die letzte Columne
nicht die Abstände der Pallas von der Erde, sondern die Logarithmen der Abstände angibt.

\par\indent Mein Werk über die Bestimmung der Bahnen der Weltkörper ist jetzt unter der Presse und wird
hoffentlich bald nach Ostern erscheinen können.

\par\indent Beigehend schicke ich Ihnen noch kleine Aberrations- und Nutations-Tafeln, welche ich schon vor
vier Jahren berechnet und mehrern Freunden mitgetheilt hatte, die dieselben bequem gefunden und
sich an ihren Gebrauch gewöhnt haben. Mir deucht, man rechnet damit unter allen Generaltafeln am
schnellsten und kürzesten. Dass dabei Sinus- und Logarithmen-Tafeln nöthig sind, kommt nicht in
Betracht, denn diese hat ja ohnehin jeder Astronom immer auf seinem Schreibtische. Das Exemplar
die-\par
\GaussVIGathering{VI.}{50}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{303}%
\makebox[12mm][l]{{\large\bfseries 298}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent ser Tafeln, das ich Ihnen hier überschicke, ist nach den neuesten numerischen Angaben des Herrn
\textsc{von Zach} ganz neu berechnet. [Seite 123..128 dieses Bandes.]

\par\indent [Der geocentrische Lauf der Juno ist für Mitternacht in Göttingen vom 16. April bis 28. December
1808 mit viertägigen Zwischenräumen und zwar Gerade Aufsteigung und Abweichung auf Minuten genau,
der Logarithm des Abstandes von der Erde in vier Decimalen angegeben.]

\par\bigskip
\Needspace{9\baselineskip}
\begin{center}
\large COMET VON 1807.
\end{center}

\begin{center}
\parbox{.77\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 32. Seite 313..315. 1808 Februar 25.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Die diesen ganzen Winter hindurch herrschend gewesene ungünstige Witterung hat auf der hiesigen
Sternwarte nur wenige Beobachtungen des letzten Cometen, und meistens nur unter nicht
vortheilhaften Umständen, erlaubt. Da dieselben jetzt überall zu Ende sein werden, so stellen wir
hier alle diejenigen zusammen, die seit der Ankunft des Hrn. Prof. \textsc{Gauss} hier haben
gemacht werden können.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr|r|r||r|r}
& & \multicolumn{2}{c||}{Scheinbare} & \multicolumn{2}{c}{Unterschied}\\
\multicolumn{2}{c|}{Mittlere Zeit} & \shortstack{gerade Aufstei-\\gung} & \shortstack{nordliche Ab-\\weichung} & \shortstack{gerade\\Aufsteig.} & \shortstack{Abwei-\\chung}\\\hline
1807 Dec. 17. & $11^{\text{u}}\,24^{\text{m}}\,44^{\text{s}}$ & $305^{\circ}\;54^{\prime}\;0^{\prime\prime}$ & $45^{\circ}\;4^{\prime}\;30^{\prime\prime}$ & $+49$ & $-28$\\
29 & $7\;59\;21$ & $318\;57\;41$ & $46\;41\;48$ & $+6$ & $-25$\\
29 & $11\;36\;33$ & $319\;6\;35$ & $46\;43\;11$ & $+49$ & $-55$\\
1808 Jan. 4 & $7\;22\;12$ & $325\;11\;19$ & $47\;12\;46$ & $-18$ & $-21$\\
4 & $9\;13\;57$ & $325\;15\;53$ & & $-6$ & \\
4 & $17\;30\;26$ & $325\;36\;38$ & & $+18$ & \\
31 & $9\;31\;34$ & $349\;46\;43$ & $48\;9\;26$ & $-84$ & $+24$\\
\end{tabular}\end{center}

\par\indent Alle diese Beobachtungen wurden mit dem Kreismicrometer durch Vergleichung mit Sternen der
\emph{histoire céleste} angestellt, die letzte ausgenommen, wo ein bisher nicht bestimmter Stern
siebenter Grösse zur Vergleichung angewandt wurde, für dessen Stellung erst am 14. Februar eine
Beobachtung erhalten werden konnte. Diese gab

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
scheinbare gerade Aufsteigung des Sterns .\;.\;.\;.\; & $350^{\circ}\;14^{\prime}\;38^{\prime\prime}$\\
scheinbare nördliche Abweichung .\;.\;.\;.\;.\;.\;.\; & $48\;4\;33$\\
\end{tabular}\end{center}

\noindent Nach dieser künftig noch zu berichtigenden Stellung ist obige Beobachtung reducirt.

\par\indent Die bereits durch die Monatliche Correspondenz bekannten parabolischen Elemente des Cometen,
welche Hr. Prof. \textsc{Gauss} schon im Anfange Novembers berechnet hatte, stimmten mit diesen
spätern Beobachtungen folgender Maassen überein [die Unterschiede sind in diesem Abdruck den
Beobachtungen oben beigefügt.]

\par\indent Es würde kaum der Mühe werth sein, nach diesen Beobachtungen jene Elemente nochmals zu verbessern,
zumal da die letzten Beobachtungen schon wegen des schwachen Lichtes des Cometen, dessen Ein- und
Austritte am 31. Januar nur mit Mühe beobachtet werden konnten, keiner vorzüglichen Genauigkeit
fähig waren. Sollte man auf andern Sternwarten nicht viel glücklicher gewesen sein, so wird sich
schwerlich über die Abweichung der Bahn dieses Cometen von der Parabel, seiner langen Sichtbar-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{304}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES ELEMENTE XII.\par}%
\makebox[12mm][r]{{\large\bfseries 299}}\par\nobreak\medskip
\noindent keit ungeachtet, ein entscheidender Ausspruch thun lassen: gewiss ist's indess auf alle Fälle,
dass dieselbe nur sehr klein sein kann.

\par\indent Am 14. Februar war der Comet im \textsc{Herschel}'schen Telescop nur noch eben zu sehen, allein an
eine eigentliche Beobachtung war nicht mehr zu denken.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-304-lower}{}
\begin{center}
\large CERES ELEMENTE XII.
\end{center}

\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 40. Seite 393..395. 1808 März 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Die Ausbeute der vorigjährigen Beobachtungen der neuen Planeten, Vesta, Pallas und Juno, ist
bereits in den Händen des astronomischen Publicums: die die Juno betreffenden Resultate wurden
erst neuerlich in diesen Blättern mitgetheilt. Es ist also nur noch die Ceres übrig, über welche
Hr. Prof. \textsc{Gauss} seine Untersuchungen so eben geendigt hat. Ausser den vom Hrn. Prof.
\textsc{Harding} im April und Mai 1807 auf der hiesigen Sternwarte angestellten und einigen
Berliner Beobachtungen konnte Hr. Prof. \textsc{Gauss} noch eine schöne Reihe handschriftlich
mitgetheilter Mailänder Beobachtungen benutzen, aus welchen allen sich für die letzte Opposition
folgendes Resultat ergab:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{@{}lrl@{}}
Zeit der Opposition 1807, Mai 3. .\;.\; & $4^{\text{u}}\,12^{\text{m}}\,44^{\text{s}}$ & Meridian von Göttingen\\
Wahre Länge .\;.\;.\;.\;.\;.\;.\;,\;.\; & $222^{\circ}\;14^{\prime}\;9^{\prime\prime}1$ & \\
Wahre geocentrische Breite .\;.\;.\;.\; & $10\;40\;15.9$ & nordlich.\\
\end{tabular}\end{center}

\noindent Dies ist die \emph{fünfte} Opposition, die seit Entdeckung der \emph{Ceres} beobachtet ist.

\par\indent Die letzten, auch in diesen Blättern (1806 S. 1946) [von \textsc{Harding}] mitgetheilten,
Elemente weichen zwar von diesem Resultate nur 3 Minuten in der Länge, und nur 13 Secunden in der
heliocentrischen Breite ab; inzwischen gibt jener Unterschied, so klein er ist, doch einen
entscheidenden Beweis, dass diejenigen Störungen, worauf Hr. Prof. \textsc{Gauss} sich bisher
eingeschränkt hat, nicht mehr zureichen, alle vorhandenen Beobachtungen genau darzustellen:
bisher sind nemlich blos die vom Jupiter herrührenden Störungen in Betrachtung gezogen, und auch
hier diejenigen ausgeschlossen, welche von den höheren Potenzen der Excentricitäten abhängen. Um
also die bisherigen und künftigen Beobachtungen genau vereinigen zu können, werden besonders die
letzten Störungen nachzuholen sein, obwohl es aus mehr als einer Ursache rathsam sein wird, zu
dieser Arbeit noch eine oder ein paar neue Oppositionen abzuwarten. Diesmal hat also Hr. Prof.
\textsc{Gauss} sich noch begnügt, blos mit Zuziehung derjenigen Störungen der Länge und des
Radius Vectors, die im Märzhefte der Monatlichen Correspondenz von 1803 in Tafeln gebracht sind,
jedoch mit vollständiger berechneten Breitenstörungen (welche bisher noch nicht gedruckt worden),
die letzten Elemente so zu verbessern, dass die Differenzen unter alle fünf Oppositionen nach
Möglichkeit vertheilt werden. Das Resultat dieser Untersuchung sind folgende neue Elemente (der
Zahl nach Nr. XII), die, wie man bemerken wird, von den letzten nur sehr wenig verschieden sind.
Die Epochen gelten für den Meridian von Göttingen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{305}%
\makebox[12mm][l]{{\large\bfseries 300}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES ELEMENTE XII.\enspace COMET VON 1807.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\fontsize{8.5}{10.5}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}[b]{@{}l|r|r@{}}
& Mittlere Länge & Sonnennähe\\\hline
1802 & $155^{\circ}\;28^{\prime}\;15^{\prime\prime}7$ & $146^{\circ}\;30^{\prime}\;22^{\prime\prime}1$\\
1803 & $233\;38\;7.1$ & $32\;23.3$\\
1804 & $312\;0\;49.5$ & $34\;24.9$\\
1805 & $30\;10\;40.9$ & $36\;26.1$\\
1806 & $108\;20\;32.3$ & $38\;27.4$\\
1807 & $186\;30\;23.7$ & $40\;28.6$\\
1808 & $264\;53\;6.1$ & $42\;30.2$\\
\end{tabular}\quad
\begin{tabular}[b]{@{}lr@{}}
Tägliche mittlere Bewegung .\;.\;.\;.\;.\; & $770^{\prime\prime}9354$\\
Excentricität 1806 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.0785251$\\
Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\; & $0.00000583$\\
Logarithm. d. halben grossen Axe .\;.\;.\; & $0.4420439$\\
Aufsteigender Knoten 1806 .\;.\;.\;.\; & $80^{\circ}\;53^{\prime}\;24^{\prime\prime}6$\\
Jährliche Bewegung .\;.\;.\;.\;.\;.\;.\;.\; & $+1^{\prime\prime}48$\\
Neigung der Bahn 1806 .\;.\;.\;.\;.\;.\; & $10^{\circ}\;37^{\prime}\;33^{\prime\prime}2$\\
Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\; & $-0^{\prime\prime}44$\\
\end{tabular}\end{center}

\par\indent Mit den fünf bisherigen Oppositionen stimmen diese Elemente folgender Massen überein:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c||c|c}
& \multicolumn{2}{c||}{Unterschied} & \multicolumn{2}{c}{}\\
& \shortstack{heliocentr. Länge\\in der Bahn} & \shortstack{heliocentrische\\Breite} & \multicolumn{2}{c}{\shortstack{Nach den\\XIII. Elementen}}\\\hline
1802 & $-24^{\prime\prime}1$ & $+1^{\prime\prime}2$ & $-0^{\prime\prime}5$ & $-1^{\prime\prime}9$\\
1803 & $+40.9$ & $-9.6$ & $+22.1$ & $-5.3$\\
1804 & $-21.0$ & $-3.1$ & $-34.9$ & $-1.2$\\
1806 & $+7.8$ & $0$ & $+26.7$ & $-3.6$\\
1807 & $-9.5$ & $-11.3$ & $-26.9$ & $-11.7$\\
1808 & $+62.7$ & & $+20.8$ & $-6.0$\\
\end{tabular}\end{center}

\par\indent [Die Vergleichung mit der Opposition v. 1808 und die Unterschiede für die Elemente Nr. XIII. ist
von \textsc{Gauss} handschriftlich beigefügt. \textsc{Schering}.]

\par\bigskip
\Needspace{9\baselineskip}
\begin{center}
\large COMET VON 1807.
\end{center}

\begin{center}
\parbox{.77\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 53. Seite 521..523. 1808 April 2.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Hr. Inspector \textsc{Bessel} in Lilienthal ist, einem vom 18. März datirten Schreiben an Hrn.
Professor \textsc{Gauss} zufolge, so glücklich gewesen, den letzten Cometen noch bis gegen Ende
des Februars zu verfolgen. Wir eilen, hier diese schätzbaren Beobachtungen mitzutheilen.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|r|r|r}
1808 & Mittlere Zeit & \shortstack{Scheinbare\\ger. Aufsteigung} & \shortstack{Scheinbare\\nordl. Abweich.}\\\hline
Jan. 4 & $9^{\text{u}}\,49^{\text{m}}\,40^{\text{s}}$ & $325^{\circ}\;17^{\prime}\;16^{\prime\prime}1$ & $47^{\circ}\;13^{\prime}\;11^{\prime\prime}1$\\
4 & $11\;34\;32$ & $325\;21\;47.6$ & $47\;13\;40.9$\\
12 & $6\;58\;59$ & $333\;3\;58.2$ & $47\;40\;58.8$\\
21 & $7\;26\;15$ & $341\;19\;13.0$ & $47\;59\;15.3$\\
23 & $6\;49\;6$ & $343\;2\;37.9$ & $48\;2\;5.2$\\
Febr. 19 & $7\;20\;6$ & $3\;43\;35.7$ & $48\;21\;17.1$\\
20 & $7\;23\;15$ & $4\;24\;3.7$ & $48\;21\;33.5$\\
24 & $7\;35\;16$ & $7\;3\;11.1$ & $48\;23\;38.3$\\
\end{tabular}\end{center}

\par\indent Unter den im Februar beobachteten Declinationen ist, nach Hrn. \textsc{Bessel}'s eigenem Urtheile,
die vom 20. die einzige, die Vertrauen verdient.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{306}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 301}}\par\nobreak\medskip
\par\indent Wir fügen diesen Beobachtungen auch noch die späteste, von Hrn. Dr. \textsc{Olbers} in Bremen
gemachte, bei; die frühern dieses Astronomen sind bereits durch die Monatl. Correspondenz
bekannt geworden:

\begin{quote}
Febr. 14. $7^{\text{u}}\,30^{\text{m}}\,36^{\text{s}}$ mittl. Z.\quad ger. Aufsteig. $0^{\circ}\;15^{\prime}\;53^{\prime\prime}$,\quad nordl. Abweichung $48^{\circ}\;18^{\prime}\;10^{\prime\prime}$
\end{quote}

\par\indent Hr. \textsc{Bessel} hat diese spätesten Beobachtungen benutzt, um seine parabolischen Elemente
nochmals zu verbessern, und folgende Resultate gefunden, die von den Elementen des Herrn
Prof. \textsc{Gauss} wenig verschieden sind:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\shortstack[l]{Durchgang durch die Sonnennähe,\\Pariser Zeit 1807 September} .\;.\;.\; & $18{,}82718$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63^{\circ}\;14^{\prime}\;28^{\prime\prime}1$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266\;36\;51{,}7$\\
Sonnennähe .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271\;6\;7{,}5$\\
\multicolumn{2}{l}{(beide vom mittlern Aequinoctium gezählt)}\\
Logarithm des kleinsten Abstandes .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9{,}8122168$\\
Logarithm der mittlern Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2418031$\\
\end{tabular}\end{center}

\par\indent Diese Elemente lassen bei den Breiten zu Anfang Decembers noch eine Abweichung von Einer
Minute zurück: durch Vertheilung würde sich dieser Fehler noch beträchtlich vermindern
lassen. Hr. \textsc{Bessel} hat indess lieber, mit Beisetzung der parabolischen Hypothese, die
Beobachtungen durch eine elliptische Bahn möglich genau vereinigen wollen, und wenn es
gleich in der Natur der Sache liegt, dass die Dimensionen derselben keiner scharfen
Bestimmung fähig sind, so scheint hieraus doch ziemlich zuverlässig hervorzugehen, dass
die Bahn wirklich elliptisch, und nicht hyperbolisch ist. Es gibt wenig Cometen, wo man
auch nur so viel mit entschiedener Gewissheit nach Einer Erscheinung behaupten kann. Die
Elemente der von Hrn. \textsc{Bessel} bestimmten elliptischen Bahn sind folgende:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Durchgangszeit durch die Sonnennähe September .\;.\;.\;.\;.\;.\; & $18{,}74986$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63^{\circ}\;10^{\prime}\;53^{\prime\prime}2$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266\;46\;3{,}1$\\
Sonnennähe .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271\;56\;0{,}1$\\
\multicolumn{2}{l}{(beide vom mittlern Aequinoctium gezählt.)}\\
Logarithm des kleinsten Abstandes .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9{,}8105558$\\
Logarithm der mittlern Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2442946$\\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}9958626$\\
Halbe grosse Axe .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $156{,}253$\\
Umlaufszeit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $1953{,}2\text{ Jahre.}$\\
\end{tabular}\end{center}

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-306-lower}{}
\begin{center}
\large GAUSS AN VON LINDENAU.
\end{center}

\begin{center}
\parbox{.72\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XVIII. S. 83..86. 1808 Juli.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Göttingen, am 27. Juni 1808.
\end{flushright}

\par\indent —\;—\;— Der Druck meines Werkes, obgleich es schon im Messcatalog stand, ist leider bis jetzt
noch nicht einmal zur Hälfte vollendet. Es geht damit sehr langsam, da ich mir die einzelnen
\par
\GaussVIGathering{VI.}{51}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{307}%
\makebox[12mm][l]{{\large\bfseries 302}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\enspace JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Bogen zur letzten Revision zuschicken lasse, Bei Gelegenheit einer Aufgabe, die den
Gegenstand eines Abschnittes dieses Werkes ausmacht, nemlich aus \emph{vier}
geocentrischen Örtern eines Planeten, (wovon zwei unvollständig sein können) dessen
Bahn zu bestimmen, habe ich, um ein recht ausgesuchtes Beispiel zu geben, schon vor
langer Zeit noch eine Berechnung der \emph{Vesta}-Bahn gemacht, wobei eine der letzten
Mailänder Beobachtungen mit benutzt ist. Obgleich nun der Natur der Sache nach diese
Bahn nicht das möglich genaueste Resultat der vorhandenen Beobachtungen sein konnte
und sollte (weil alle angewandte Örter \emph{einzelne} Beobachtungen sind, ohne vorher
von dem wahrscheinlichsten Beobachtungsfehler befreit zu sein), so liess sich doch
voraussehen, dass diese Elemente viel genauer sein mussten, als die III$^{\text{ten}}$,
die im September schon $1^{\prime}$ von den Beobachtungen abwichen. Da diese neuen Elemente
bisher noch nicht bekannt geworden sind, so theile ich Ihnen solche hier mit.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche, Meridian von Paris 1807 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;10^{\prime}\;47^{\prime\prime}6$\\
Tägl. mittl. tropische Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $978^{\prime\prime}8588$\\
\shortstack[l]{Sonnenferne für die Epoche\\siderisch ruhend} .\;.\;.\;.\;.\;.\;.\;.\; & $69^{\circ}\;57^{\prime}\;6^{\prime\prime}5$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $103\;11\;57^{\prime\prime}3$\\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}0880158$\\
Logarithmus des mittl. Abstandes .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}3728980$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $7^{\circ}\;8^{\prime}\;20^{\prime\prime}8$\\
\end{tabular}\end{center}

\par\indent Am 22. Juni haben wir hier die Vesta wieder aufgefunden. Seitdem haben wir zwar noch
keine heitere Nacht wieder gehabt; indess da der beobachtete Stern fast genau auf dem
Platze stand, wo die Vesta erwartet werden musste, da dieser Stern die achte Grösse
hatte (wie ungefähr der Planet jetzt sein muss), da kein anderer kenntlicher Stern in
der Nähe war, der die Vesta hätte sein können, da Hr. Professor \textsc{Harding} bei seiner
frühern Revision dieser Gegend hier keinen nicht beobachteten Fixstern bemerkt hat,
endlich da meine Beobachtungen selbst während ungefähr einer Stunde schon ziemlich
unverkennbar das Fortrücken in AR. anzuzeigen scheinen, so bleibt wohl kein Zeifel,
dass es wirklich die Vesta gewesen ist. Die erste heitere Nacht wird uns darüber volle
Gewissheit geben. Die Juno haben wir schon am 20. Juni wieder aufgefunden und
beobachtet, ob wir gleich an diesem Abend eher in einem andern Sterne 10. Grösse sie
zu erkennen glaubten, der aber am 21$^{\text{sten}}$ unverrückt seinen Platz behauptet
hatte. Am 22$^{\text{sten}}$ gab die Beobachtung volle Gewissheit. Die Juno hat kaum
die 10. Grösse, doch hoffe ich, dass Sie sie am Passagen-Instrumente beobachten werden,
da man sie 1806 bei ungefähr gleicher Lichtschwäche zu Mailand am Mauer-Quadranten
beobachtet hat.

\Needspace{10\baselineskip}
\par\indent Hier meine Beobachtungen der Juno und Vesta:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|r|r|r|r}
& 1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinb. gerade\\Aufsteigung} & \shortstack{Scheinb. südl.\\Abweichung}\\\hline
$\Juno$ & Juni 20 & $11^{\text{u}}\,49^{\text{m}}\,0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
$\Juno$ & 22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;20$\\
\VestaAltarThreeOhSeven & 22 & $13\;46\;25$ & $353\;12\;17$ & $9\;11\;55$\\
\end{tabular}\end{center}

\par\indent Bei der Juno geben also die 7$^{\text{ten}}$ Elemente (Gött. gelehrte Anz. 1808, St.
14, Monatl. Corresp. 1808, Febr.) die Rectascension um $11^{\prime}$ zu klein, die Declination
um $2^{\prime}$ zu gross; bei der Vesta geben die dritten Elemente die Rectascension um $8^{\prime}$ zu
klein, die Declination um $3^{\prime}$ zu gross. Die obigen Elemente hingegen geben berechnete
AR. $353^{\circ}\;14^{\prime}\;30^{\prime\prime}$, Declination $9^{\circ}\;12^{\prime}\;26^{\prime\prime}$, also jene um $2^{\prime}\;13^{\prime\prime}$, diese
um $31^{\prime\prime}$ zu gross. Uebrigens ist die beobachtete Declination ziemlich unsicher, da der
verglichene Stern eine sehr unvortheilhafte Lage hatte.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{308}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries STERNBEDECKUNG.\enspace JUPITER-TRABANT.\enspace VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 303}}\par\nobreak\medskip
\par\indent Noch ein paar in diesem Monat gemachte Beobachtungen kann ich Ihnen hier mittheilen.

\par\indent Eintritt von i Virginis am dunkeln Mondsrand 4. Juni $9^{\text{u}}\,3^{\text{m}}\,39^{\text{s}}0$ M. Z.
von mir und Herrn Prof. \textsc{Harding} in Einer Secunde.

\Needspace{8\baselineskip}
\par\indent Eintritt des II$^{\text{ten}}$ Jupiter-Trabanten den 22. Juni:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll}
$12^{\text{u}}\,45^{\text{m}}\,9^{\text{s}}$ M. Z. & \textsc{Harding} am $3\frac{1}{2}$füss. \textsc{Dollond}.\\
$12\;45\;32$\quad — & \textsc{Gauss} am 17füss. \textsc{Herschel}.\\
\end{tabular}\end{center}

\par\indent Von Hrn. Prof. \textsc{Hardings} Himmels-Charten erwarten wir nächstens das vierte Blatt.

\par\bigskip
\Needspace{9\baselineskip}
\begin{center}
\large VESTA.\enspace JUNO.\enspace PALLAS.\enspace CERES.
\end{center}

\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 107. Seite 1065..1068. 1808 Juli 4.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent In der Nacht vom 22. auf den 23. Juni wurde der neue Planet \emph{Vesta}, nachdem er
bei uns fast ein ganzes Jahr unsichtbar gewesen war, auf der hiesigen Sternwarte
wieder aufgefunden, und zum ersten Male wieder beobachtet. Er gleicht bereits
vollkommen einem Stern achter Grösse, und während der eine Stunde hindurch bis Tages
Anbruch fortgesetzten Beobachtungen zeigte sich schon die Ortsveränderung ganz
merklich. Das Mittel aus allen Vergleichungen mit einem Stern achter Grösse, dessen
scheinbarer Ort aus der Hist. céleste reducirt und zu

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{@{}l@{\qquad}l@{}}
$352^{\circ}\;44^{\prime}\;1^{\prime\prime}$ gerade Aufsteigung, & $8^{\circ}\;58^{\prime}\;9^{\prime\prime}$ südliche Abweichung
\end{tabular}\end{center}

\noindent angesetzt wurde, gab folgendes Resultat:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|r|r|r}
1808 & \shortstack{Mittlere Zeit\\in\\Göttingen} & \shortstack{Scheinb. gerade\\Aufsteigung\\der Vesta} & \shortstack{Südliche\\Abweichung\\der Vesta}\\\hline
Juni 22 & $13^{\text{u}}\,46^{\text{m}}\,25^{\text{s}}$ & $353^{\circ}\;12^{\prime}\;17^{\prime\prime}$ & $9^{\circ}\;11^{\prime}\;55^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent Die nach Hrn. Prof. \textsc{Gauss} dritten Elementen berechnete und im September-Heft der
Monatl. Correspondenz 1807 abgedruckte Ephemeride gibt die gerade Aufsteigung um $8^{\prime}$
zu klein, die Declination um $3^{\prime}$ zu gross. Jene Elemente waren schon im Juli des
vorigen Jahres berechnet, und dazu alle damals vorhandenen Beobachtungen benutzt,
wovon die letzte am 11. Juli in Lilienthal gemacht war. Die Beobachtungen der
Mailändischen Astronomen, welche den Planeten noch viel länger (bis zum 26. Sept.)
verfolgten, würden nach der Hand eine noch viel genauere Bestimmung der Bahn möglich
gemacht haben: allein obgleich diese letzten Beobachtungen nach Hrn. Prof. \textsc{Harding}'s
Berechnung sich schon über eine Minute von den dritten Elementen entfernten, so
hielt doch Herr Prof. \textsc{Gauss} damals eine neue Correction der Elemente für unnöthig,
und die schon berechnete Ephemeride zur Wiederauffindung für überflüssig genau, wie
dies nun auch der Erfolg bestätigt hat. Inzwischen hat Hr. Prof. \textsc{Gauss} nachher doch
noch eine Veranlassung zu einer neuen Berechnung der Elemente gefunden, nicht in der
Absicht, das möglich genaueste Endresultat der Beobachtungen des vorigen Jahres
auszumitteln, sondern um einen Abschnitt seines unter der Presse befindlichen Werks
über die Bahnen der Himmelskörper mit einem ausgesuchten Beispiele zu erläutern.
Hiebei wurde denn eine der letzten Mailändi-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{309}%
\makebox[12mm][l]{{\large\bfseries 304}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\quad JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent schen Beobachtungen mit angewandt, freilich der Absicht, warum diese Rechnung
angestellt wurde, gemäss, \emph{ohne} vorher von dem wahrscheinlichen
Beobachtungsfehler befreit zu sein. Dessen ungeachtet liess sich voraussehen, dass
das Resultat beträchtlich genauer sein würde, als die dritten Elemente: wir fügen
daher dasselbe, da es anderswo noch nicht gedruckt ist, hier bei:

\begin{center}
\emph{Elemente der Vesta.}
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche 1807 Meridian von Paris .\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;10^{\prime}\;47^{\prime\prime}6$\\
Tägliche tropische mittlere Bewegung .\;.\;.\;.\;.\;.\;.\;.\; & $978^{\prime\prime}8588$\\
Sonnennähe .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $249^{\circ}\;57^{\prime}\;6^{\prime\prime}5$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;,\;.\;.\; & $103\;11\;57$\\
\multicolumn{2}{l}{\quad beide für 1807, und siderisch ruhend}\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $7\;8\;21$\\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;,\;.\;.\;.\;.\;.\; & $0{,}0880158$\\
Logarithm des mittlern Abstandes .\;.\;.\;\hspace{.5em}.\;.\;.\;.\; & $0{,}3728980$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}
\par\indent Der nach \emph{diesen} Elementen berechnete Ort für die Zeit der obigen Beobachtung
ist:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrr}
gerade Aufsteigung & Unterschied & Abweichung & Unterschied\\\hline
$353^{\circ}\;14^{\prime}\;30^{\prime\prime}$ & $+2^{\prime}\;13^{\prime\prime}$ & $9^{\circ}\;12^{\prime}\;26^{\prime\prime}$ & $+31^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent Es muss übrigens hiebei noch bemerkt werden, dass die Lage des verglichenen Sterns
zur Bestimmung der Declination sehr ungünstig war, daher diese nicht sehr
zuverlässig ist; die gerade Aufsteigung glauben wir aber um so mehr verbürgen zu
können, da von dem verglichenen Sterne zwei Beobachtungen in der Hist. cél.
vorkommen, die sehr gut übereinstimmende Resultate gaben; auf die Refraction hat
Hr. Prof. \textsc{Gauss} bei der Reduction nach einem eigenthümlichen Verfahren Rücksicht
genommen.

\par\indent Schon am 20. Juni wurde hier auch die \emph{Juno} wieder aufgefunden; sie ist noch
sehr lichtschwach, und gleicht nur einem Sterne 10..11. Grösse. Folgende
Beobachtungen haben bisher gemacht werden können: [stehen oben Seite 302 in dem
Briefe an \textsc{von Lindenau} 1808 Juni 27.]

\par\indent Die Stellung des verglichenen Sterns wurde aus der Histoire céleste bestimmt:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
gerade Aufsteigung $315^{\circ}\;24^{\prime}\;58^{\prime\prime}$\\
südliche Abweichung $2^{\circ}\;4^{\prime}\;20^{\prime\prime}$
\end{tabular}\end{center}

\par\indent Hienach weichen die siebenten, im 14. St. dieser Anzeigen mitgetheilten, Elemente
um $11^{\prime}$ in gerader Aufsteigung, und um $2^{\prime}$ in der Declination von der Beobachtung ab;
erstere gibt die Ephemeride (Monatl. Corresp. Februar) zu klein, letztere zu gross.
Man kann diese Differenzen schon zum Theil der Einwirkung der Störungen zuschreiben.

\par\indent Die \emph{Pallas} war schon den 20. Mai wieder aufgefunden; schlechtes Wetter,
Mondschein und zu grosse Entfernung von gut bestimmten Sternen haben aber bisher
noch keine Beobachtungen verstattet. Nach einer ungefähren Schätzung schien die
Ephemeride im December-Heft der Monatl. Corresp. die Declination gut, die
Rectascension um $2^{\prime}$ zu klein zu geben.

\par\indent Die \emph{Ceres} stand bisher noch zu tief in der Morgendämmerung, wir hoffen
indess, auch von dieser bald Beobachtungen mittheilen zu können.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{310}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\enspace PALLAS.\enspace JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 305}}\par\nobreak\medskip
\begin{center}\large GAUSS AN VON LINDENAU.\end{center}
\begin{center}\parbox{.87\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XVIII. S. 173..175. 1808 August.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{flushright}
Göttingen, den 6. August 1808.
\end{flushright}

\par\indent Seit meinem letzten Briefe habe ich die Beobachtungen der neuen Planeten, so oft die Umstände
es erlaubten, fortgesetzt, und ich mache mir das Vergnügen Ihnen hier mitzutheilen, was ich bisher
erhalten habe. \emph{Juno}, \emph{Vesta} und \emph{Pallas} konnten bisher nur mit dem Kreismicrometer beobachtet werden.
Die Beobachtungen der Vesta habe ich aber seit dem 13. Juli nicht fortgesetzt, da sie von jetzt an schon
im Meridian wird beobachtet werden können. Von der \emph{Ceres} ist Hrn. Prof. \textsc{Harding} auch eine Beobachtung am Quadranten gelungen, die ich Ihnen künftig mittheilen werde [handschriftliche Bemerkung:
Juli 25. $13^{\text{u}}\,14^{\text{m}}\,29^{\text{s}}$ \quad $322^{\circ}\,8^{\prime}\,57^{\prime\prime}6$ \quad $27^{\circ}\,52^{\prime}\,11^{\prime\prime}5$]

\par\indent Die \emph{Pallas} steht jetzt leider die ganze Nacht für unser Local zu hoch; ich habe nur einige Beobachtungen erhalten können, wobei aber die Declinationen zweifelhaft sind.

\par\indent Die Beobachtung der \emph{Vesta} vom 2. Juli und die der \emph{Pallas} vom 15. Juli sind von Hrn. \textsc{Harding},
die übrigen alle von mir. Der Fehler der Ephemeride bei der \emph{Pallas} ist $-4^{\prime}$ in gerader Aufsteigung,
die Declination auf die $1^{\prime}$ richtig; die Differenz bei der \emph{Juno} ist jetzt auf $13^{\prime}$ in gerader Aufsteigung
angewachsen. Die vier letzten Beobachtungen der \emph{Juno} halte ich alle für sehr gut, in so fern die verglichenen Sterne in der Hist. Cél. gut beobachtet sind.

\Needspace{13\baselineskip}
\begin{center}
\emph{Beobachtungen der Pallas.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\AR.} & \shortstack{Scheinbare\\Declination}\\\hline
Juli 13 & $12^{\text{u}}\;3^{\text{m}}\;17^{\text{s}}$ & $300^{\circ}\;21^{\prime}\;49^{\prime\prime}$ & $18^{\circ}\;41^{\prime}\;44^{\prime\prime}$ N.\\
15 & $12\;1\;28$ & $299\;57\;3$ & $18\;32\;40$\\
25 & $10\;9\;44$ & $297\;57\;37$ & $17\;40\;10$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}
\begin{center}
\emph{Beobachtungen der Juno.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\AR.} & \shortstack{Scheinbare\\Declination}\\\hline
Juni 20 & $11^{\text{u}}\;49^{\text{m}}\;0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$ S.\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
Juli 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
30 & $10\;51\;17$ & $309\;38\;9$ & $3\;57\;13$\\
31 & $11\;40\;57$ & $309\;24\;53$ & $4\;3\;48$\\
Aug. 4 & $10\;42\;53$ & $308\;33\;44$ & $4\;30\;32$\\
5 & $10\;53\;46$ & $308\;20\;39$ & $4\;37\;36$\\
\end{tabular}\end{center}

\par\indent [Im Original sind noch Beobachtungen der \emph{Vesta} von Juni 22. Juli 1. 2. 13., beigefügt, die sich
aber auch in der weiter unten S. 309 abgedruckten Mittheilung der Gött. gel. Anz. 1808 Nov. 10 finden.]

\par\indent Ich habe bereits levi calamo aus meinen Beobachtungen die Opposition der \emph{Juno} berechnet und
die Elemente vorläufig verbessert. Eine nur kleine Änderung, die vornehmlich nur in einer kleinen
Verminderung der Länge der Sonnennähe und einer kleinen Vergrösserung der mittlern Bewegung besteht, reicht hin, alle vier bisher beobachteten Oppositionen in einer reinen Ellipse sehr genau darzustellen. Nächstens hievon mehr.

\par\indent Unsere Sternwarte hat von dem Könige mehrere astronomische Instrumente zum Geschenk erhalten, wovon ein Gregorianisches Telescop von \textsc{Chevalier} und eine Seeuhr von \textsc{Louis Berthoud} bereits an-\par
\GaussVIGathering{VI.}{52}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{311}%
\makebox[12mm][l]{{\large\bfseries 306}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent gekommen sind. Letztere hat, so viel sich aus den bisherigen Erfahrungen schliessen lässt, einen ziemlich gleichförmigen Gang. Freilich ist derselbe bisher nur bei beständiger Ruhe beobachtet worden.
Nächstens werden wir den Versuch einer Längenbestimmung damit machen. [Diese Mittheilung über
die Instrumente ist auch in den Gött. gel. Anzeigen Stück 127. Seite 1265. 1808 August 8. abgedruckt
mit dem Zusatze „Die übrigen Instrumente welche bisher in Paris befindlich waren, dürfen wir gleichfalls bald erwarten.“ \textsc{Schering}.]

\par\bigskip
\Needspace{9\baselineskip}
\begin{center}\large JUNO ELEMENTE VIII.\end{center}
\begin{center}\parbox{.90\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 136. Seite 1353..1355. 1808 August 25.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Die ersten, in diesem Jahre auf der hiesigen Sternwarte gemachten Beobachtungen der \emph{Juno} sind
bereits im 107. Stück dieser Blätter [S. 303 d. B.] angezeigt: seitdem sind die Beobachtungen fortgesetzt,
so oft die Umstände dazu günstig waren, freilich nur mit dem Kreismicrometer, da der kleine Planet
in dem lichtschwachen Fernrohre unsers Mauerquadranten beständig unsichtbar blieb. Man hat diesen
Mangel durch zahlreiche und möglichst sorgfältige Vergleichungen zu ersetzen gesucht, und besonders
die vier Beobachtungen in der Nähe der Opposition dürfen für so genau gehalten werden, als es nur
immer die angewandte Methode verstattet. Da die Beobachtung vom 22. Juni noch eine kleine Correction erlitten hat, so stellen wir hier die ersten beiden Bestimmungen noch einmal mit allen bisher
gemachten späteren zusammen: [stehen oben Seite 305 in dem Briefe an \textsc{von Lindenau}. 1808 Aug. 6.]

\par\indent Der Fehler der Ephemeride ist hienach bei den letzten Beobachtungen auf 13 Minuten in gerader Aufsteigung angewachsen; der Fehler der Declination ist ziemlich unverändert $1\frac{1}{2}$ Minute. Auswärtige Beobachtungen sind bisher noch nicht bekannt geworden.

\par\indent Hr. Prof. \textsc{Gauss} hat die vier letzten, vorzüglich gut ausgefallenen Beobachtungen zur Bestimmung der Opposition benutzt, und folgendes Resultat gefunden:

\begin{center}
1808. August 2. $9^{\text{u}}\,30^{\text{m}}\,43^{\text{s}}$ mittlere Zeit in Göttingen\\
wahre Länge .\;.\;.\;.\;.\;.\;.\;.\;.\; $310^{\circ}\,16^{\prime}\,31^{\prime\prime}5$\\
wahre geocentrische Breite .\;.\;.\;.\; $13\;53\;56,2$ nordl.
\end{center}

\par\indent Die Verbindung dieser Opposition, der \emph{vierten} bisher beobachteten, mit denen von 1804, 1806 und
1807 hat hienächst zur Bestimmung folgender neuen Elemente (VIII) gedient, wodurch die sämmtlichen
bisherigen Beobachtungen noch sehr gut dargestellt werden.

\begin{center}\fontsize{8.2}{11}\selectfont\setlength{\tabcolsep}{2.4pt}\GaussNewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
\multicolumn{2}{c}{Epoche der mittlern Länge}\\
\multicolumn{2}{c}{für den Meridian von Göttingen:}\\
1804 .\;.\;.\;.\;.\;.\;.\;.\; & $320^{\circ}\;1^{\prime}\;20^{\prime\prime}1$\\
1805 .\;.\;.\;.\;.\;.\;.\;.\; & $42\;35\;8.4$\\
1806 .\;.\;.\;.\;.\;.\;.\;.\; & $125\;8\;56.7$\\
1807 .\;.\;.\;.\;.\;.\;.\;.\; & $207\;42\;45.0$\\
1808 .\;.\;.\;.\;.\;.\;.\;.\; & $290\;30\;7.6$\\
1809 .\;.\;.\;.\;.\;.\;.\;.\; & $13\;3\;55.8$\\
1810 .\;.\;.\;.\;.\;.\;.\;.\; & $95\;37\;44.1$\\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Tägliche mittlere tropische Bewegung .\;.\; & $814^{\prime\prime}324$\\
Tropische Umlaufszeit .\;.\; & 1591 Tage 12 Stunden\\
Sonnennähe 1805 .\;.\;.\;.\;.\;.\;.\; & $53^{\circ}\;10^{\prime}\;53^{\prime\prime}9$\\
Aufsteigender Knoten 1805 .\;.\;.\;.\; & $171\;4\;11{,}3$\\
\multicolumn{2}{l}{\quad Beide siderisch ruhend vorausgesetzt.}\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\; & $13\;4\;11{,}0$\\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2554521$\\
Logarithm der halben grossen Axe .\;.\;.\; & $0{,}4261883$\\
\end{tabular}
\end{tabular}\end{center}

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{312}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 307}}\par\nobreak\medskip
\par\indent Die nächste Opposition, wo die Juno wieder ansehnlich heller sein wird, fällt nach diesen Elementen 1810 Januar 30; in $130^{\circ}\,2^{\prime}$ Länge und $14^{\circ}\,51^{\prime}$ südlicher Breite, am Kopf der Wasserschlange.

\par\Needspace{11\baselineskip}\bigskip
\begin{center}
\large GAUSS AN VON LINDENAU.
\end{center}
\GaussVICitation{.83}{Monatliche Correspondenz. Band XVIII. S. 269..273. 1808 September.}

\begin{flushright}
Göttingen, am 30. August 1808.
\end{flushright}

\par\indent Auf das verbindlichste danke ich Ihnen für die gütige Mittheilung der Nachrichten von den beiden letzten Cometen und Ihrer Beobachtungen der neuen Planeten. Es ist Schade, dass erstere nicht
früher bekannt geworden sind, jetzt ist natürlich an die Aufsuchung nicht mehr zu denken. Die letzteren Resultate der hiesigen Juno-Beobachtungen erlauben Sie mir, Ihnen auf beiliegendem Blatte unserer gel. Anz. vorlegen zu dürfen. Die Beobachtungen waren folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinb. gerade\\Aufst. der Juno} & \shortstack{Südl. Abweich.\\der Juno}\\\hline
Juni 20 & $11^{\text{u}}\;49^{\text{m}}\;0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
Juli 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
30 & $10\;51\;17$ & $309\;38\;0$ & $3\;57\;13$\\
31 & $11\;40\;57$ & $309\;24\;53$ & $4\;3\;48$\\
Aug. 4 & $10\;42\;53$ & $308\;33\;44$ & $4\;30\;32$\\
5 & $10\;53\;46$ & $308\;20\;39$ & $4\;37\;36$\\
\end{tabular}\end{center}

\Needspace{11\baselineskip}
\par\indent Der Fehler der Ephemeride ist hienach bei den letzten Beobachtungen auf $13^{\prime}$ in gerader Aufsteigung angewachsen; der Fehler der Declination ist ziemlich unverändert $1^{\prime}5$. Auswärtige Beobachtungen sind bisher noch nicht bekannt geworden. Die vier letzten Beobachtungen geben für die Opposition folgendes Resultat:

\begin{center}
1808 August 2. $9^{\text{u}}\,30^{\text{m}}\,43^{\text{s}}$ mittlere Zeit in Göttingen\\
Wahre Länge .\;.\;.\;.\;.\;.\;.\;.\;.\; $310^{\circ}\,16^{\prime}\,31^{\prime\prime}5$\\
Wahre geocentrische Breite .\;.\;.\;.\; $13\;53\;56,5$ nordl. \end{center}

\par\indent Die Verbindung dieser Opposition, der vierten bisher beobachteten, mit denen von 1804, 1806 und
1807, hat hienächst zur Bestimmung folgender neuen Elemente (VIII) gedient, wodurch die sämmtlichen
bisherigen Beobachtungen noch sehr gut dargestellt werden, [sie sind oben Seite 306 aus den Gött. gel.
Anzeigen 1808 Aug. 25 abgedruckt.]

\par\indent Die Vesta haben wir schon achtmal seit dem 12. August im Meridian beobachtet; die Beobachtungen sind aber noch nicht alle berechnet.

\par\indent [Den fernern Theil des Briefes enthaltend die Ankündigung des Aufsatzes über die Bestimmung
der Polhöhe habe ich oben nach jenem Aufsatze Seite 146 dieses Bandes wiedergegeben. \textsc{Schering}.]

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{313}%
\makebox[12mm][l]{{\large\bfseries 380}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\quad CERES.\quad COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\large VESTA.\quad CERES.\quad COMET.
\end{center}
\GaussVICitation{.90}{Göttingische gelehrte Anzeigen. Stück 180. Seite 1793..1795. 1808 November 10.}

Von Hrn. Prof. \textsc{Bode} sind uns folgende schätzbare, auf der Berliner Sternwarte angestellte, Beobachtungen der \emph{Vesta} mitgetheilt worden:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Berlin} & \shortstack{Scheinb. gerade\\Aufsteigung} & \shortstack{Scheinb. südl.\\Abweichung}\\
\hline
Aug. 24 & $11^{\text{u}}\;16^{\text{m}}\;16^{\text{s}}$ & $354^{\circ}\;34^{\prime}\;59^{\prime\prime}$ & $13^{\circ}\;50^{\prime}\;22^{\prime\prime}$\\
Sept. 1 & $12\;48\;0.7$ & $352\;57\;27$ & $14\;49\;41$\\
5 & $11\;8\;0$ & $352\;5\;20$ & $15\;20\;11$\\
13 & $11\;50\;1.0$ & $350\;15\;10$ & $16\;15\;59$\\
15 & $11\;40\;21.7$ & $349\;48\;2$ & $16\;28\;2$\\
20 & $11\;16\;26.7$ & $348\;42\;5$ & $16\;54\;35$\\
Oct. 6 & $10\;1\;55.2$ & $345\;49\;31$ & $17\;42\;7$\\
9 & $9\;48\;36.0$ & $345\;26\;47$ & $17\;44\;4$\\
14 & $9\;26\;57.3$ & $344\;56\;58$ & $17\;42\;30$\\
\end{tabular}\end{center}

\par\indent Alle diese Beobachtungen, die erste und dritte ausgenommen, sind am Mauerquadranten gemacht.

\par\indent Die \emph{Ceres} blieb am Mauerquadranten stets unsichtbar: folgende drei Beobachtungen sind mit dem
Kreismicrometer gemacht:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Berlin} & \shortstack{Scheinb. gerade\\Aufsteigung} & \shortstack{Scheinb. südl.\\Abweichung}\\
\hline
Aug. 29 & $10^{\text{u}}\;52^{\text{m}}\;49^{\text{s}}$ & $314^{\circ}\;45^{\prime}\;57^{\prime\prime}$ & $30^{\circ}\;34^{\prime}\;28^{\prime\prime}$\\
Sept. 16 & $7\;46\;36$ & $312\;26\;31$ & $30\;39\;58$\\
17 & $9\;12\;43$ & $312\;22\;24$ & $30\;40\;4$\\
\end{tabular}\end{center}

\par\indent Die folgenden, zu Petersburg von den Herren \textsc{Schubert} und \textsc{Wisniewsky} angestellten, Beobachtungen des letzten Cometen, welche uns gleichfalls durch die Güte des Hrn. Prof. \textsc{Bode} mitgetheilt sind
erhalten dadurch ein besonderes Interesse, dass sie die spätesten sind, die irgendwo haben gemacht werden können. Bei den letzten war der Comet so schwach, dass nur ein sehr scharfes Auge ihn im Fernrohre erkennen konnte. Die Beobachtungen sind mit dem Kreismicrometer gemacht, aber bei der Reduction hat man Refraction, Nutation und Aberration nicht in Betracht gezogen. Die verglichenen
Sterne hat man nicht bezeichnet.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Petersburg} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung}\\
\hline
Jan. 15 & $6^{\text{u}}\;49^{\text{m}}\;30^{\text{s}}$ & $335^{\circ}\;50^{\prime}\;2^{\prime\prime}$ & $47^{\circ}\;47^{\prime}\;27^{\prime\prime}$\\
26 & $7\;2\;25$ & $345\;33\;24$ & $48\;4\;6$\\
Febr. 15 & $8\;45\;44$ & $2\;36\;58$ & $48\;44\;20$\\
25 & $9\;17\;3$ & $9\;21\;23$ & $48\;50\;48$\\
März 1 & $9\;53\;5$ & $12\;33\;34$ & $48\;51\;59$\\
22 & $9\;24\;29$ & $23\;6\;39$ & $48\;48\;25$\\
27 & $10\;54\;20$ & $25\;48\;51$ & $48\;53\;49$\\
\end{tabular}\end{center}

\par\indent Wir fügen bei dieser Gelegenheit auch noch die auf der hiesigen Sternwarte in diesem Jahre angestellten Beobachtungen der \emph{Vesta} bei; die erste, welche überhaupt die früheste in diesem Jahre ge-
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{314}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 309}}\par\nobreak\medskip
\noindent machte zu sein scheint, ist bereits im 107. St. dieser Blätter [S. 303. d. Bandes] angezeigt. Vom 10. August an sind die Beobachtungen am Mauerquadranten gemacht; zufällige Hindernisse haben die Fortsetzung im October unterbrochen.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent Einige dieser Beobachtungen sind von Hrn. \textsc{Tiarks}, welcher sich bei uns den mathematischen Wissenschaften mit glücklichem Erfolge widmet, und im astronomischen Calcul bereits viele Fertigkeit besitzt, mit denjenigen Elementen verglichen, welche wir im 107. St. dieser Anz. [S. 303 d. B.] mitgetheilt haben, woraus folgende Differenzen hervorgegangen sind:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\Needspace{10\baselineskip}\bigskip
\begin{center}
\large VESTA.
\end{center}
\GaussVICitation{.89}{Göttingische gelehrte Anzeigen. Stück 55. Seite 537..540. 1809. April 8.}

\par\indent Wir haben in einigen frühern Blättern unsrer Gel. Anz. die ersten, vom Juni bis September des vorigen Jahres auf der hiesigen Sternwarte, wie auch die in Berlin von Hrn. Prof. \textsc{Bode} angestellten, Beobachtungen der Vesta mitgetheilt (1808 S. 1793) [Nov. 10. S. 308 d. B.]: vor kurzem hat Hr. Prof. \textsc{Gauss} auch die auf der kaiserl. Sternwarte zu Paris gemachten Beobachtungen dieses Planeten von Hrn.
\par
\GaussVIGathering{VI.}{53}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{315}%
\makebox[12mm][l]{{\large\bfseries 310}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent\textsc{Bouvard} mitgetheilt erhalten, durch deren frühere Bekanntmachung wir den Astronomen einen Dienst zu erweisen glauben.

\begin{center}
Beobachtungen der Vesta in Paris:
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Paris} & \shortstack{Scheinbare gerade\\Aufsteigung} & \shortstack{Scheinbare südl.\\Abweichung}\\
\hline
Aug. 26 & $13^{\text{u}}\;16^{\text{m}}\;23^{\text{s}}5$ & $354^{\circ}\;11^{\prime}\;28^{\prime\prime}80$ & $14^{\circ}\;1^{\prime}\;20^{\prime\prime}3$\\
28 & $13\;6\;56.1$ & $353\;47\;30.30$ & $14\;17\;43.4$\\
Sept. 16 & $11\;35\;23.2$ & $349\;34\;9.45$ & $16\;34\;8.7$\\
19 & $11\;20\;57.3$ & $348\;54\;30.00$ & $16\;50\;16.0$\\
22 & $11\;6\;37.0$ & $348\;16\;15.00$ & $17\;4\;24.0$\\
24 & $10\;57\;7.7$ & $347\;51\;49.80$ & $17\;12\;48.5$\\
25 & $10\;52\;24.5$ & $347\;39\;55.35$ & $17\;16\;36.0$\\
26 & $10\;47\;42.1$ & $347\;28\;18.75$ & $17\;20\;10.0$\\
Oct.  4 & $10\;10\;48.6$ & $346\;6\;32.55$ & $17\;39\;50.5$\\
5 & $10\;6\;18.0$ & $345\;57\;50.25$ & $17\;41\;6.7$\\
6 & $10\;1\;48.7$ & $345\;49\;27.75$ & $17\;42\;20.0$\\
13 & $9\;31\;7.4$ & $345\;1\;51.75$ & $17\;43\;36.3$\\
\end{tabular}\end{center}

{\rightskip=0pt plus 1em \par\indent Aus diesen und den übrigen vorhandenen Beobachtungen hat Hr. Prof. \textsc{Gauss} den Gegenschein der Vesta bestimmt, den \emph{ersten}, der bisher beobachtet worden ist.\par}

\Needspace{7\baselineskip}
\begin{center}Opposition der Vesta:

1808 September 8. $7^{\text{u}}\;52^{\text{m}}\;57^{\text{s}}$ Mittl. Zeit in Göttingen.
\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}

Wahre Länge .\;.\;.\;.\;.\;.\;.\;.\;.\; & $345^{\circ}\;53^{\prime}\;38^{\prime\prime}5$\\
Wahre geocentrische Breite .\;.\;.\;.\; & $11\;0\;25.8$ südl.\\
\end{tabular}\end{center}

\par\indent Auf der hiesigen Sternwarte wurden die Meridianbeobachtungen der Vesta bis zum November fortgesetzt, dann aber aufgegeben, da bei dem abnehmenden Lichte des Planeten die geringe Öffnung des Fernrohrs an unserm Mauerquadranten keine sehr genaue Bestimmung mehr erlaubte, und weniger genaue Beobachtungen aus dieser Zeit doch für die Verbesserung der Elemente von wenigem Nutzen gewesen sein würden. Erst gegen das Ende der diesmaligen Sichtbarkeit wurden desshalb die Beobachtungen mit dem Kreismicrometer wieder angefangen: das unbeständige Wetter hat zwar nur zwei Beobachtungen zu machen verstattet, die aber vorzüglich gut ausgefallen sind, und daher um so mehr hier
mitgetheilt zu werden verdienen, da sie wahrscheinlich die spätesten diesmal gemachten sind.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1809 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare gerade\\Aufsteig. der Vesta} & \shortstack{Scheinbare südl.\\Abweichung}\\
\hline
Febr. 8 & $7^{\text{u}}\;8^{\text{m}}\;25^{\text{s}}$ & $9^{\circ}\;26^{\prime}\;51^{\prime\prime}3$ & $2^{\circ}\;9^{\prime}\;28^{\prime\prime}8$\\
16 & $7\;16\;56$ & $12\;25\;20.0$ & $0\;41\;32.4$\\
\end{tabular}\end{center}

\par\indent Die im 107. Stück unsrer vorigjährigen Anzeigen [1808. Juli 4. S. 302 d. B.] abgedruckten Elemente weichen von diesen letzten Beobachtungen um 4 Min. in der Länge, und nur wenige Secunden in der Breite ab. Jene Elemente haben daher nur einer mässigen Verbesserung bedurft, um mit den Beobachtungen 1807, 1808 und 1809 in Übereinstimmung gebracht zu werden. Folgendes sind die neuen Elemente, welche Hr. Prof. \textsc{Gauss} neuerlich bestimmt hat.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{316}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\quad CERES.\par}%
\makebox[12mm][r]{{\large\bfseries 311}}\par\nobreak\medskip
\begin{center}
IV. \emph{Elemente der Vesta.}
\end{center}

\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
\multicolumn{2}{c}{Epochen der mittlern Länge.}\\
\multicolumn{2}{c}{Meridian von Göttingen.}\\
1807 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;16^{\prime}\;35^{\prime\prime}5$\\
1808 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $267\;39\;28.6$\\
1809 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $6\;46\;4.2$\\
1810 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $105\;52\;39.7$\\
1811 .\;.\;.\;.\;.\;.\;.\;.\;\textsuperscript{.}\; & $204\;59\;15.3$\\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Sonnennähe 1807, siderisch ruhend .\; & $249^{\circ}\;52^{\prime}\;23^{\prime\prime}8$\\
Aufst. Knoten 1807, siderisch ruhend  & $103\;13\;11{,}2$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\; & $7\;8\;18{,}8$\\
Tägliche mittl. tropische Bewegung .\;.\; & $977^{\prime\prime}5221$\\
Tropische Umlaufszeit .\;.\; & 1325 Tage 19 Stunden\\
Excentricität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}0887809$\\
Logarithm der halben grossen Axe .\;.\; & $0{,}3732940$\\
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}

\par\indent Die zweite Opposition der Vesta haben wir nach diesen Elementen den 1. Januar 1810 Nachmittags in $100^{\circ}\;43^{\prime}$ Länge, und $0^{\circ}\;31^{\prime}$ südlicher geocentrischer Breite zu erwarten.

\par\indent Vielleicht sind einigen unsrer Leser auch die Resultate über die verschiedene relative Lichtstärke dieses Planeten nicht uninteressant, welche Hr. Prof. \textsc{Gauss} bei diesen Rechnungen im Vorbeigehen mit entwickelt hat. Diejenige Lichtstärke als Einheit angenommen, welche der Planet in der Distanz 1 von der Erde und Sonne zeigen würde, war die Lichtstärke am Tage der ersten Entdeckung, den 29. März 1807, wo der Planet sich als ein Stern von 5..6. Grösse zeigte, $= 0,11815$; sie war damals schon im Abnehmen, und am 26. September 1807, wo die Mailänder Astronomen den Planeten zuletzt beobachteten, bis zu 0.02699 herabgesunken. Am 22. Juni 1808, wo der Planet auf unsrer Sternwarte zuerst als ein Stern 8. oder 7..8. Grösse wiedergefunden wurde, war die Lichtstärke schon wieder $= 0.05492$; der Planet wurde immer heller, und glich im September, wo seine Lichtstärke in der Opposition auf 0,09513 angewachsen war, einem Sterne 6. oder 6..7. Grösse. Jetzt nahm die Lichtstärke wieder ab, so dass sie am 16. Februar, wo doch der Planet noch reichlich die Helligkeit eines Sterns 9. Grösse hatte, auf 0,01629 gesunken war. In der nächsten Opposition wird sie nur bis auf 0,06435 anwachsen, und daher der Planet nur in dem Lichte eines Sterns 7. Grösse zu erwarten sein.

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-316-lower}{}
\begin{center}
\large GAUSS AN VON LINDENAU.
\end{center}
\GaussVICitation{.85}{Monatliche Correspondenz. Band XIX. Seite 501..503. 1809. Mai.}

\begin{flushright}Göttingen, am 20. Mai 1809.\end{flushright}

\par\indent In der Anlage überschicke ich Ihnen die Resultate meiner zum Theil bereits seit einiger Zeit beendigten Rechnungen über die Verbesserung der Elemente der neuen Planeten. Bei der Ceres werden Sie einige Unterschiede zwischen meinen und \textsc{Santini}'s Resultaten (Monatl. Corresp. Febr. S. 191) wahrnehmen. Wahrscheinlich haben sie ihren Grund zum Theil darin, dass \textsc{Santini} bei der Vergleichung der \emph{einzelnen} Beobachtungen mit den XI. Elementen nicht auf die Störungen Rücksicht genommen hat, welches ich nicht billigen kann, weil diese Störungen 22 Tage hindurch keinesweges einen gleichen Einfluss auf die geocentrischen Örter haben, daher die mittlere Differenz nicht als die wahre angenommen werden darf. Auch bei der nachherigen Berechnung der Störungen scheint Herr \textsc{Santini} einige Fehler begangen zu haben; ich finde nach meinen Tafeln Störung der Länge $+6^{\prime}\;6^{\prime\prime}4$, im Radius Vector $+0{,}001570$. Sie werden bemerken, dass diese Zahlen mit den \textsc{Santini}schen fast keine Ähnlichkeit haben;
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{317}%
\makebox[12mm][l]{{\large\bfseries 312}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent die Störung der Breite, die sich freilich mit der \textsc{Santini}'schen nicht vergleichen lässt, weil ich nach vollständigern Gleichungen gerechnet habe, ist $+56^{\prime\prime}8$. — Auf beiliegendem Blatte schicke ich Ihnen zugleich die Ephemeriden der Ceres, Juno und Vesta für ihre nächste Sichtbarkeit. Die für die Juno hat Herr Professor \textsc{Harding} berechnet nach den schon früher in der Monatl. Corresp. abgedruckten Elementen. Die Ephemeride der Vesta nach den IV Elementen ist von Herrn Doctor \textsc{Schumacher}, welcher sich jetzt bei uns aufhält. Die für die Ceres habe ich selbst übernommen. [\textsc{Von Lindenau} hat diese Ephemeride, welche mit viertägigen Zwischenräumen für Mitternacht in Göttingen von 1809 Juli 18 bis 1810 März 16 die geocentrische gerade Aufsteigung und Abweichung auf Minuten den Logarithmus des Abstandes in vier Decimalen angibt in dem Aufsatze ,,Fortgesetzte Nachrichten u.\,s.\,f.“ Mon. Corr. 1809 Mai-Heft Seite 504 bis 515 aufgenommen.] Es fehlt also nur noch die Pallas. Leider habe ich von dieser noch keine brauchbaren Beobachtungen aus dem vorigen Jahre zu Gesicht bekommen und daher noch keine Rechnungen über dieselbe anstellen können.

\par\indent Zu der Anzeige meines Programms im Februar-Heft [worin von einem nicht genannten Verfasser ,,in dieser Zeitschrift die hauptsächlichsten Formeln, auf denen die Methode beruht kurz dargestellt“ und die Numerirungen der Formeln und Bezeichnungsweise der \textsc{Gauss}schen Schrift, Methodus peculiaris elevationem poli determinandi, Seite 39 u.\,f. dieses Bandes ungeändert aufgenommen worden sind] muss ich noch bemerken, dass dort irriger Weise (S. 136) von gleichen Höhen die Rede ist; eine solche Bedingung ist der Aufgabe ganz fremd. Ferner verdient noch folgender Zusatz angehängt zu werden: ,,Bei der Bestimmung von $\lambda$ durch die Tangente nach der Formel 9, bleibt die Zweideutigkeit zurück, ob man $\lambda$ im ersten oder zweiten Halbkreise nehmen müsse; diese wird durch Formel 4 gehoben, welche zeigt, dass $\lambda$ in demselben Halbkreise genommen werden muss, in welchem $u$ liegt, weil offenbar $\cos\varphi$ und $\cos h$ ihrer Natur nach positive Grössen sind.“

\par\indent Es versteht sich übrigens, dass dieser Zusatz blos der analytischen Vollständigkeit wegen noch nöthig war, denn man würde doch nicht zweifelhaft sein können, welcher Werth von $\lambda$ der rechte sei, da der zweite Werth den Stand der Uhr um 12 Stunden falsch und die Polhöhe mit dem unrechten Zeichen geben würde. Auch aus Ihrem Auszuge wird jeder sich die geometrischen Erörterungen, welche das Programm selbst enthält, leicht ergänzen und die Bedeutung der gebrauchten Zeichen auf der Sphäre nachweisen können. Übrigens hat Herr Prof. \textsc{Harding} für das astronomische Jahrbuch eine deutsche Übersetzung davon veranstaltet.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-317-lower}{}
\begin{center}
\large CERES.
\end{center}
\GaussVICitation{.87}{Göttingische gelehrte Anzeigen. Stück 87. S. 857..860. 1809. Juni 3.}

\par\indent Im 40. Stück unserer vorigjährigen Anzeigen [S. 299. d. B.] haben wir die zwölften Elemente der \emph{Ceres} mitgetheilt, welche Hr. Prof. \textsc{Gauss} auf die Beobachtungen vom Jahre 1807 gegründet hatte; wir fahren fort, diejenigen Resultate zu geben, welche nach den so eben geschlossenen Rechnungen aus den Beobachtungen des Jahrs 1808 hervorgegangen sind. Der tiefe Stand des Planeten im Steinbocke hat die Beobachtungen für unsere nordlichen Gegenden sehr erschwert; auf der hiesigen Sternwarte konnte nur eine einzige Beobachtung im Meridian angestellt werden, die überdiess nicht für vorzüglich gut gelten kann.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr} 1808 Mittl. Zeit Juli 25. & $13^{\text{u}}\;14^{\text{m}}\;29^{\text{s}}$.\\ Gerade Aufst. & $322^{\circ}\;8^{\prime}\;57^{\prime\prime}6$.\\ Südl. Abweich. & $27^{\circ}\;52^{\prime}\;12^{\prime\prime}5$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{318}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\par}%
\makebox[12mm][r]{{\large\bfseries 313}}\par\nobreak\medskip
\par\indent Weiter sind bisher keine Beobachtungen bekannt geworden, als die, welche Hr. v. \textsc{Lindenau} auf der Seeberger Sternwarte, und Hr. \textsc{Santini} in Padua angestellt haben. Mit diesen Hülfsmitteln hat Hr. Prof. \textsc{Gauss} die Opposition von 1808, den Fehler der XII. Elemente und die Correctionen bestimmt, welche diesen Elementen zugefügt werden müssen, um mit allen bisher beobachteten sechs Oppositionen in die möglich genaueste Uebereinstimmung gebracht zu werden. Wir hoffen, dass den Astronomen die Mittheilung dieser Resultate in unsern Blättern bei der jetzt so sehr erschwerten Correspondenz nicht unwillkommen sein wird.

\par\indent Die Opposition wurde nach möglich sorgfältigster Discussion der Beobachtungen gefunden, wie folgt:

\begin{center} 1808 Aug. 5. \quad $11^{\text{u}}\ 30^{\text{m}}\ 13^{\text{s}}$ mittl. Zeit in Göttingen

wahre Länge der Ceres .\;.\;.\;\ $313^{\circ}\ 13^{\prime}\ 40^{\prime\prime}2$

wahre geocentrische Breite .\;.\;\ $12\ 43\ 44{,}8$ südlich
\end{center}

\par\indent Die XII. Elemente weichen diesmal nur Eine Minute in der Länge, und ein paar Secunden in der Breite ab: ein ganz unbedeutender Unterschied, wenn man bedenkt, dass die angewandten Störungen noch nicht vollständig sind, und daher eine vollkommene Vereinigung aller in dem Zeitraume von beinahe acht Jahren gemachten Beobachtungen ohnehin als unmöglich angesehen werden muss. Hr. Prof. \textsc{Gauss}, welcher für die künftige vollständigere Berechnung der Störungen alles Nöthige bereits entworfen hat, aber freilich die Zeit der wirklichen Ausführung dieser eben so delicaten als weitläuftigen Arbeit noch nicht festsetzen kann, hat es inzwischen für interessant gehalten, zu untersuchen, wie genau sich die sämmtlichen sechs beobachteten Oppositionen noch mit seinen im Jahre 1802 berechneten Störungstafeln vereinigen lassen, und der Erfolg zeigt, dass auch diesmal die Differenzen noch so sehr unerheblich sind, dass um ihretwillen die vollständigern Störungen immer noch eine Zeitlang entbehrt werden können. Man darf doch hiebei nicht vergessen, dass künftig, wenn diese Störungen vollständig zugezogen werden müssen, die Berechnung Eines Planetenorts gewiss vier Mal so viele Zeit und Arbeit kosten wird, als jetzt. Die neuen Elemente der Ceres, welche von den XII. nur äusserst wenig abweichen, sind folgende, wo die Epochen für den Meridian von Göttingen gelten:

\Needspace{12\baselineskip}
\begin{center} XIII. \emph{Elemente der Ceres.}
\end{center}

\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\sbox{0}{%
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}c|r|r@{}}
& Mittlere Länge. & Sonnennähe.\\\hline 1801 & $77^{\circ}\;18^{\prime}\;36^{\prime\prime}5$ & $146^{\circ}\;26^{\prime}\;0^{\prime\prime}1$\\ 1802 & $155\;28\;23.4$ & $\phantom{146}\;28\;1.4$\\ 1803 & $233\;38\;10.3$ & $\phantom{146}\;30\;2.6$\\ 1804 & $312\;0\;48.1$ & $\phantom{146}\;32\;4.2$\\ 1805 & $30\;10\;35.0$ & $\phantom{146}\;34\;5.4$\\ 1806 & $108\;20\;21.8$ & $\phantom{146}\;36\;6.6$\\ 1807 & $186\;30\;8.7$ & $\phantom{146}\;38\;7.9$\\ 1808 & $264\;52\;46.5$ & $\phantom{146}\;40\;9.5$\\ 1809 & $343\;2\;33.4$ & $\phantom{146}\;42\;10.7$\\
\end{tabular}
&
\begin{tabular}[t]{@{}lr@{}}
Tägliche mittlere tropische Bewegung .\; & $770^{\prime\prime}9230$\\ Excentricität 1806 .\;.\;.\;.\;.\;.\;.\;.\; & $0.0785028$\\ Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\; & $0.00000583$\\ Logarithm der halben grossen Axe .\;.\; & $0.4420486$\\ Aufsteigender Knoten 1806 .\;.\;.\;.\; & $80^{\circ}\;53^{\prime}\;41^{\prime\prime}3$\\ Jährliche Bewegung .\;.\;.\;.\;.\;.\;.\;.\; & $+1{,}48$\\ Neigung der Bahn 1806 .\;.\;,\;.\;.\; & $10^{\circ}\;37^{\prime}\;31^{\prime\prime}2$\\ Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}44$\\
\end{tabular}
\end{tabular}%
}%
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}

\par\indent Folgendes ist die Uebereinstimmung dieser neuen Elemente mit allen sechs bisher beobachteten Oppositionen.

\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{319}%
\makebox[12mm][l]{{\large\bfseries 314}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\quad PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center} Unterschied:
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{crr}  & \shortstack{heliocentrische Länge\\in der Bahn} & \shortstack{heliocentrische\\Breite}\\\hline 1802 & $-0^{\prime\prime}5$ & $-1^{\prime\prime}9$\\ 1803 & $+22.1$ & $-5.3$\\ 1804 & $-34.9$ & $-1.2$\\ 1806 & $+26.7$ & $-3.6$\\ 1807 & $-26.9$ & $-11.7$\\ 1808 & $+20.8$ & $-6.0$\\
\end{tabular}\end{center}

\par\noindent Es muss hierbei bemerkt werden, dass die Störungen der Länge und des Radius Vectors bei dieser Rechnung aus den Störungstafeln entlehnt sind, welche Hr. Prof. \textsc{Gauss} im Märzhefte der Monatl. Corresp. [1803 März. Seite 235 u. f. dieses Bandes] bekannt gemacht hat; die Breitenstörungen hingegen sich auf eine spätere vollständigere Entwickelung gründen, deren Resultate bisher noch nicht gedruckt sind. Die Geringfügigkeit der Unterschiede bei den Breiten darf man als eine Bestätigung ansehen, dass bei jener Bestimmung keine erhebliche Glieder übersehen sind. [Der Inhalt dieser Mittheilung ist in der Monatlichen Correspondenz Band XIX. Seite 504\,..\,512. 1809 Mai wiedergegeben. Dort sind auch die von \textsc{Gauss} berechneten Ephemeriden, für Ceres 1809 Juli 18 bis 1810 April 16, für Juno von 1809 September 4 bis 1810 Mai 10 abgedruckt. Sie enthalten für Mitternacht in Göttingen mit viertägigen Zwischenräumen geocentrische Gerade Aufsteigung und geocentrische Abweichung mit Minuten, den Abstand von der Erde auf vier Decimalen genau.]

\par\bigskip
\Needspace{9\baselineskip}
\begin{center}\large GAUSS AN VON LINDENAU.\end{center}
\begin{center}\parbox{.80\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XX. S. 78, 79. 1809 Juli.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{flushright} Göttingen, den 14. August 1809.
\end{flushright}

\par\indent ---\enspace---\enspace--- Was ich Ihnen heute mittheilen kann, sind ein paar Beobachtungen der neuen Planeten, welche ich in diesen Tagen gemacht habe. Vorzüglich war es mir darum zu thun, die Pallas bei Zeiten aufzusuchen, weil ich voriges Jahr in Ermangelung guter \emph{vollständiger} Beobachtungen (noch jetzt fehlen mir zuverlässigere \emph{Declinationen}, und ich fürchte fast, dass ich keine anderen als meine eignen und die in Mailand am Aequatorialsector beobachteten werde benutzen können) die Elemente nicht hatte verbessern können, und wir uns also diesmal mit der Ephemeride behelfen müssen, welche Hr. Prof.
\textsc{Bode} im Jahrbuche 1811 nach den im Jahr 1807 bestimmten Elementen berechnet hat. --- Indess hat es eben keine Mühe gekostet den Planeten darnach aufzufinden. Am 8. Aug. hatte Hr. Prof.
\textsc{Harding} die Gegend in den Fischen durchmustert, wo er stehen musste, und am 9. Aug. erkannten wir ihn sofort in einem Sterne 9. Grösse, der sich merklich nach Süden bewegt hatte. Den 10. Aug. wurde diese Wiederauffindung zur völligen Gewissheit gebracht. Hier sind die Resultate meiner Beobachtungen von diesen Tagen.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr} 1809 & \shortstack{Mittlere Zeit\\in Göttingen.} & \shortstack{Scheinb. gerade\\Aufsteig. der $\Pallas$} & \shortstack{Scheinb. nördl.\\Abweichung.}\\\hline Aug. 9 & $11^{\text{u}}\;42^{\text{m}}\;48^{\text{s}}$ & $7^{\circ}\;51^{\prime}\;44^{\prime\prime}$ & $2^{\circ}\;41^{\prime}\;6^{\prime\prime}$\\ 10 & $11\;9\;58$ & $7\;50\;35$ & $2\;32\;37$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{320}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace CERES.\enspace VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 315}}\par\nobreak\medskip
\par\indent Es erhellet hieraus, dass die Ephemeride im astron. Jahrbuche die Declinationen jetzt gut, aber die Rectascensionen um $20^{\prime}$ zu klein gibt.

\par\indent Am 10. Aug. habe ich auch die Ceres aufgefunden; ein paar noch nicht vollständig reducirte Beobachtungen zeigen wenigstens, dass meine Ephemeride im Maiheft der M. C. den Ort auf die Minute genau darstellt. Die Ceres ist 8. bis 9. Grösse.

\par\indent In der Nacht vom 12. auf den 13. glaubte Hr. Prof. \textsc{Harding} auch bereits die Vesta als einen Stern 9. bis 10. Grösse sehr nahe auf dem Platze zu erkennen, welchen die vom Hrn. Dr.
\textsc{Schumacher} berechnete Ephemeride angibt; dies bedarf indess erst noch der Bestätigung, wozu die erste heitere Nacht benutzt werden wird.

\par\bigskip
\Needspace{9\baselineskip}
\begin{center}\large PALLAS. CERES. VESTA.\end{center}
\begin{center}\parbox{.90\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 136. Seite 1348..1350. 1809 August 26.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Von der in der Nacht vom 9. auf den 10. August auf der hiesigen Sternwarte geschehenen Wiederauffindung der \emph{Pallas} wird eine kurze Nachricht in unsern Blättern den Astronomen nicht unwillkommen sein, zumal da der Mangel an brauchbaren Beobachtungen aus dem vorigen Jahre den Hrn. Prof. \textsc{Gauss} abgehalten hatte, eine Verbesserung der Elemente vorzunehmen, und man sich daher zur Wiederauffindung des Planeten noch an die ältern Elemente halten muss, nach welchen Hr. Prof.
\textsc{Bode} im astronomischen Jahrbuche für 1811 eine kleine Ephemeride berechnet hat. Schon am 8. August wurde die Gegend, wo die Pallas erwartet wurde, durchmustert, und am folgenden Abend zeigte sich einer von den aufgezeichneten Sternen beträchtlich nach Süden vorgerückt. Am 10. August bestätigte es sich vollkommen, dass dies die Pallas gewesen sei. Folgende zwei Beobachtungen sind bisher vom Hrn. Prof. \textsc{Gauss} angestellt worden: [dieselben wie die an von \textsc{Lindenau} im Briefe vom 14. Aug. 1809 mitgetheilten S. 314 d. B.] Die erste Declination ist nicht ganz so zuverlässig, als die zweite; die Rectascensionen können beide für gut gelten. Hiernach gibt die erwähnte Ephemeride von Hrn. Prof. \textsc{Bode} die Declination gut, aber die Rectascension um 20 Min. zu klein. Die Pallas erscheint übrigens bereits vollkommen mit der Helligkeit eines Sterns neunter Grösse.

\par\indent Am 10. August wurde auch die \emph{Ceres} wieder aufgefunden, und vom Hrn. Prof. \textsc{Gauss} einige Mal mit nahe stehenden Sternen verglichen. Diese Beobachtungen sind aber noch nicht vollständig reducirt. Inzwischen ist es hinreichend, zu bemerken, dass dieser Planet bis auf die Minute genau auf dem Platze gefunden wurde, wo er nach den XIII. Elementen (s. das 87. St. dieser gel. Anz. d. J.) [1809 Juni 3. S. 313 d. B.] und der darnach berechneten Ephemeride (im Mai-Hefte der Monatl. Correspondenz) erwartet wurde. Die Ceres erscheint gleichfalls in dem Lichte eines Sterns neunter Grösse.

\par\indent Auch die \emph{Vesta} glaubte Hr. Prof. \textsc{Harding} bereits am 12. August in einem feinen Sternchen neunter Grösse zu erkennen, sehr nahe bei dem Platze, wo sie nach den IV. Elementen (s. das 55. St. dieser Anz.) [1809 April 8. S. 311 d. B.] und der darnach vom Hrn. Doctor \textsc{Schumacher} berechneten Ephemeride (Monatl. Corresp. am angef. O.) stehen soll. Jedoch hat seitdem die Witterung noch nicht erlaubt, dies näher zu bestätigen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{321}%
\makebox[12mm][l]{{\large\bfseries 316}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip

\begin{center}\large GAUSS AN VON LINDENAU.\end{center}
\begin{center}\parbox{.85\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band. XXI. S. 276..280. 1810 März.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{flushright}Göttingen, den 23. Febr. 1810.\end{flushright}

\par\indent ---\enspace---\enspace--- Ich habe so eben einige Rechnungen über die beiden letzten Oppositionen der Pallas beendigt, deren Resultate ich in Nr. 32 der Göttinger gelehrten Zeitungen [S. 317 d. B.] habe abdrucken lassen und die ich Ihnen hier mittheile. ---\enspace---

Ich habe auch schon einige andere Resultate in Rücksicht der Elemente darauf gegründet, und bin jetzt mit noch einigen Rechnungen darüber beschäftigt: dies zusammen, nebst einer Auseinandersetzung verschiedener Kunstgriffe, welche ich schon seit vielen Jahren bei Anwendung der im 3. Abschnitt des 2ten Buches meiner \emph{Theoria} entwickelten Methode (\emph{des moindres carrés}) gebraucht habe, bestimme ich zu einem Aufsatz für unsere Societät, aus welchem ich Ihnen, sobald die Arbeit vollendet ist, einen Auszug schicken werde.

Die hiesigen Beobachtungen der \emph{Vesta}, welche alle vom Prof. \textsc{Harding} am Mauerquadranten gemacht sind, füge ich hier bei.

\Needspace{12\baselineskip}\begin{center}\emph{Vesta Beobachtungen.}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1810 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare AR.\\der Vesta} & \shortstack{Scheinbare\\nördl. Declin.}\\
Januar 13 & $11^{\text{u}}\;1^{\text{m}}\;27^{\text{s}}7$ & $98^{\circ}\;5^{\prime}\;44^{\prime\prime}5$ & $23^{\circ}\;19^{\prime}\;17^{\prime\prime}6$\\
15 & $10\;51\;30.1$ & $97\;34\;57.0$ & $23\;26\;14.3$\\
28 & $9\;49\;13.7$ & $94\;46\;15.2$ & $24\;7\;33.7$\\
Februar 2 & $9\;26\;32.7$ & $94\;0\;51.3$ & $24\;20\;51.7$\\
3 & $9\;22\;7.4$ & $93\;53\;19.2$ & $24\;23\;37.8$\\
6 & $9\;8\;56.1$ & $93\;32\;33.2$ & $24\;31\;1.9$\\
\end{tabular}\end{center}

\par\indent Hier sind auch unsere Beobachtungen der Bedeckung des Jupiter vom 8. Febr. Die Austritte sind ganz unsicher, weil der Mond sehr niedrig stand.

\Needspace{15\baselineskip}
\begin{center}\fontsize{8.8}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lrl@{}}
\multicolumn{3}{c}{\emph{Eintritte.}}\\
1. Trabant & $8^{\text{u}}\;58^{\text{m}}\;2^{\text{s}}9$ & \textsc{Harding}\\
 & $3.3$ & \textsc{Gauss}\\
2. Trabant & $8\;58\;26.2$ & G.\\
 & $28.7$ & H.\\
$\Jupiter$ I. R. & $9\;0\;16.4$ & H.\\
 & $17.4$ & G.\\
$\Jupiter$ II. R. & $9\;2\;26.0$ & G.\\
 & $26.7$ & H.\\
3. Trabant & $9\;7\;55.5$ & G.\\
 & $56.4$ & H.\\
4. Trabant & $9\;14\;35.3$ & H.\\
 & $37.0$ & G.\\
\end{tabular}
&
\begin{tabular}[t]{@{}lrl@{}}
\multicolumn{3}{c}{\emph{Austritte.}}\\
1. Trabant & $9^{\text{u}}\;30^{\text{m}}\;59^{\text{s}}$ & \textsc{Gauss} schon ausgetreten\\
$\Jupiter$ I. R. & $9\;33\;37.9$ & H.\\
II. R. & $9\;35\;19.6$ & G.\\
 & $36.1$ & H.\\
3. Trabant & $9\;43\;39.3$ & H.\\
\end{tabular}
\end{tabular}\end{center}

\par\indent Für die Notirung der Druckfehler in meiner Theoria, bin ich Herrn \textsc{Oriani} sehr verbunden. Er hat ganz Recht, dass ich pag. 129 hinzu zu fügen vergessen habe, dass $B, B^{\prime}, B^{\prime\prime} = 0$, vorausgesetzt
\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{322}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 317}}\par\nobreak\medskip
\noindent werden müssen, wenn die Bedingungsgleichung, bei welcher die Gleichung [7] unbrauchbar ist, die dort angegebene Gestalt haben soll. Es ist übrigens klar, dass wenn auch nicht $B, B^{\prime}, B^{\prime\prime}=0$ sind, doch die Gleichung [7] unbrauchbar sein kann, wenn nemlich  der 12 gliedrige Ausdruck, welchen \textsc{Oriani} entwickelt hat, zufällig $=0$ oder sehr klein wird. Dass \textsc{Euler} schon das Theorem gefunden hat, woraus der schöne von mir \textsc{La Place} beigelegte Lehrsatz sehr leicht abgeleitet werden kann, fiel mir selbst schon früher ein, als aber die Stelle pag. 212 schon abgedruckt war: ich wollte es aber nicht unter die Errata setzen, weil \textsc{La Place} wenigstens das obige Theorem doch erst in der dort gebrauchten Form aufgestellt hat. Die meisten der von \textsc{Oriani} angezeigten Druckfehler hatte ich mir auch schon notirt. Hier sind noch drei andere von ihm übersehene:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrlrlllll}
Pag. & 1 & Zeile & 4 & v. u. & statt & inversa & l. & composita\\
--- & 65 & --- & 2 & --- & --- & $\cos\theta$. & l. & $\cos\zeta$\\
--- & 195 & --- & 16 &  & --- & $\lambda^{\prime\prime\prime}$ & l. & $=\lambda^{\prime\prime\prime}$.\\
\end{tabular}\end{center}

\par\indent Den Druckfehler $380^{\circ}$ statt $180^{\circ}$ S. 4 finde ich in meinem Exemplare nicht. Statt der zwei Druckfehler pag. 83 könnte einer nemlich $\zeta+45$ statt $\zeta-45^{\circ}$ gesetzt werden.
\par\bigskip
\Needspace{9\baselineskip}
\begin{center}\large PALLAS.\end{center}
\begin{center}
\parbox{.81\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 32. Seite 305..308. 1810 Februar 24.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Die \emph{Pallas} war im Jahre 1808 nur auf wenigen Sternwarten, und nur unvollkommen, beobachtet: daher auch seit 1807 keine Berichtigung der Elemente hatte unternommen werden können. Auf der hiesigen Sternwarte hatte die grosse Lichtschwäche des Planeten alle Beobachtungen am Mauerquadranten unmöglich gemacht, und die wenigen am Kreismicrometer angestellten Beobachtungen konnten, besonderer Umstände wegen, auf grosse Genauigkeit keinen Anspruch machen. Auf der Seeberger Sternwarte beobachtete zwar Hr. \textsc{von Lindenau} den Planeten am Passageninstrumente mit gewohnter Schärfe: allein Declinationen konnten auch dort nicht beobachtet werden. Die in Mailand am Aequatorealsector gemachten Bestimmungen fangen erst am 22. August an, und konnten daher nicht wohl mehr für die Opposition gebraucht werden. Erst durch das Astron. Jahrbuch für 1812 sind nun noch einige um die Zeit der Opposition zu Prag von Hrn. \textsc{David} angestellte vollständige Beobachtungen bekannt geworden, von denen Hr. Prof. \textsc{Gauss} die Declinationen benutzt hat, um daraus, in Verbindung mit den auf der Seeberger Sternwarte bestimmten geraden Aufsteigungen die Opposition abzuleiten. Leider hat die Untersuchung jener Prager Beobachtungen gezeigt, dass sie schlecht harmoniren, da z.\,B. die verschiedenen Declinationen Resultate geben, welche beinahe Eine Minute von einander abweichen. Da es inzwischen an bessern Declinationen durchaus fehlt, so blieb nichts übrig, als das, was da war, so gut wie möglich, zu benutzen, und so ergab sich für die Opposition von 1808, die fünfte, welche bisher beobachtet wurde, folgendes Resultat:

\Needspace{5\baselineskip}
\begin{center}
Opposition der Pallas 1808 Juli 26. $21^{\text{u}}\;17^{\text{m}}\;32^{\text{s}}$ Meridian von Göttingen\par
\begin{tabular}{@{}lcll@{}}
Wahre Länge & $.\;.\;.\;.\;.$ & $304^{\circ}\;2^{\prime}\;59^{\prime\prime}7$ & \\
Wahre geocentrische Breite & & $37\;33\;54$ & Nordlich
\end{tabular}
\end{center}

\GaussVIGathering{VI.}{55}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{323}%
\makebox[12mm][l]{{\large\bfseries 318}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Im Jahre 1809 scheinen die auf der hiesigen Sternwarte gemachten Beobachtungen der Pallas (s. Gel. Anz. 1809 S. 1348) [1809 Aug. 26 Seite 314 dieses Bandes] die frühesten gewesen zu sein. Von auswärtigen Sternwarten hat Hr. Prof. \textsc{Gauss} durch die gefällige Mittheilung der Herren \textsc{von Lindenau} und \textsc{Bouvard} eine schätzbare Reihe Seeberger und Pariser Meridianbeobachtungen erhalten. Die letztern, die sonst erst nach einigen Jahren bekannt werden, lassen wir hier folgen: die mittlern Zeiten, welche von Hrn. \textsc{Bouvard} nicht beigefügt waren, hat Hr. Prof. \textsc{Gauss} selbst hinzugesetzt.

\Needspace{18\baselineskip}\begin{center}\emph{Beobachtungen der Pallas zu Paris.}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1809 & Mittlere Zeit & \shortstack{Scheinbare gerade\\Aufsteigung} & \shortstack{Scheinbare südl.\\Abweichung}\\\hline
Sept. 12 & $12^{\text{u}}\;51^{\text{m}}\;39^{\text{s}}6$ & $4^{\circ}\;30^{\prime}\;25^{\prime\prime}80$ & $4^{\circ}\;20^{\prime}\;10^{\prime\prime}4$\\
15 & $12\;37\;41.7$ & $3\;57\;48.75$ & $5\;5\;16.4$\\
28 & $11\;36\;52.6$ & $1\;31\;50.25$ & $8\;20\;23.4$\\
29 & $11\;32\;11.1$ & $1\;20\;24.30$ & $8\;34\;57.3$\\
Octob. 2 & $11\;18\;7.1$ & $0\;46\;15.30$ & $9\;18\;22.5$\\
5 & $11\;4\;5.9$ & $0\;12\;35.25$ & $10\;0\;21.0$\\
6 & $10\;59\;25.5$ & $0\;1\;37.50$ & $10\;14\;6.9$\\
7 & $10\;54\;46.2$ & $359\;50\;44.55$ & $10\;27\;36.8$\\
8 & $10\;50\;7.1$ & $359\;39\;54.90$ & $10\;40\;1.5$\\
9 & $10\;45\;28.7$ & $359\;29\;16.50$ & $10\;54\;5.5$\\
13 & $10\;27\;2.2$ & $358\;48\;26.25$ & $11\;54\;59.5$\\
\end{tabular}\end{center}

\par\indent Die hier abgedruckten Zahlen stimmen genau mit den Angaben in Hrn. \textsc{Bouvard}'s Schreiben überein: allein die Discussion dieser Bestimmung hat gezeigt, dass die gerade Aufsteigung vom 12. Sept. um etwa $1^{\prime}\,15^{\prime\prime}$ in Bogen zu gross (die geraden Aufsteigungen waren blos in Zeit angegeben); die Declination vom 8. Oct. um 1 Minute zu klein, die Declination vom 13. Oct. um 10 Minuten zu gross ist. Das Resultat aus diesen Beobachtungen sind folgende Bestimmungen für die sechste Opposition der Pallas:

\Needspace{5\baselineskip}
\begin{center}
Zeit der Opposition 1809 Sept. 22. $16^{\text{u}}\;10^{\text{m}}\;20^{\text{s}}$ Meridian von Göttingen\par
\begin{tabular}{@{}lcll@{}}
Wahre Länge der Pallas & $.\;.$ & $359^{\circ}\;40^{\prime}\;4^{\prime\prime}4$ & \\
Wahre geocentrische Breite & , & $7\;22\;10.1$ & südlich
\end{tabular}
\end{center}

\par\indent Die von Hrn. Prof. \textsc{Gauss} aus diesen beiden Oppositionen, in Verbindung mit den vier frühern, abgeleiteten Resultaten werden bei einer andern Gelegenheit bekannt gemacht werden.

Wir lassen hier noch, eben so wie im vorigen Jahre, ein uns unlängst zur Bekanntmachung zugesandtes Verzeichniss einiger im Jahre 1810 sichtbarer und in den astronomischen Ephemeriden entweder gar nicht oder nicht richtig angezeigter Sternbedeckungen, welche Hr. \textsc{Wisniewsky} für den Meridian und Horizont von Berlin im voraus berechnet hat, abdrucken. --- ---

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-323-lower}{}\label{native-323-lower}
\begin{center}\large AUSZUG AUS EINEM SCHREIBEN DES HRN. PROF. GAUSS.\end{center}
\begin{center}
\parbox{.72\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XVIII. S. 289. 290. 1810 September.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen, den 17. August 1810.\end{flushright}

\par\indent ---\enspace---\enspace--- Dass unser König jetzt die Fortsetzung des Baues unserer neuen Sternwarte decretirt und mit wahrhaft königl. Freigebigkeit 200000 Franken dazu bewilligt hat, werden Sie bereits wissen
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{324}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 319}}\par\nobreak\medskip
\noindent Hoffentlich werden Sie den Bau, wenn Sie diesen Herbst noch zu uns kommen, bereits wieder angefangen finden.

Am 8. August war ich in Münden, zum Theil in der Absicht, um den Einfluss des Fahrens auf den Gang unsers Chronometers zu finden. Ich wurde indessen vom Wetter sehr schlecht begünstigt und konnte Vormittags zwischen 10 und 11 Uhr nur einige schlechte Sonnenhöhen erhalten. Mittags war die Sonne ganz unsichtbar, und erst nach 1 Uhr erhielt ich einige zuverlässige Höhen, aus denen ich verbunden mit einigen andern gleichfalls guten, gegen 6 Uhr genommenen, die Polhöhe $51^{\circ}\ 25^{\prime}\ 22^{\prime\prime}$ und den Längenunterschied von \emph{Göttingen} $1^{\text{m}}9^{\text{s}}3$ westlich in Zeit gefunden habe. Der Chronometer hat sich vortrefflich gehalten, und sein täglicher Gang vom 7\,..\,9. August auf $0^{\text{s}}1$, derselbe wie vorher. Da meine Sonnenhöhen so weit vom Mittage ab lagen, so will ich über die Genauigkeit meiner Bestimmung nicht eher urtheilen, als bis ich einmal Gelegenheit habe, sie zu wiederholen; doch muss ich bemerken, dass meine neun Sonnenhöhen gut unter einander harmoniren. Mein Beobachtungsplatz war der sogenannte \emph{Freitagswerder}, beim Zusammenfluss der \emph{Fulda} und \emph{Werra} gleich nordlich  vor der Stadt. Professor \textsc{Seyffer} fand 1794 auf einem vermuthlich etwas \emph{südlicher} liegenden Punkte die Polhöhe $51^{\circ}\ 26^{\prime}\ 52^{\prime\prime}$, jedoch nur aus einer einzelnen Höhe.
\par\medskip
\Needspace{10\baselineskip}
\begin{center}
{\large GAUSS AN BODE.\par}\smallskip
\parbox{.70\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1813. Seite 236..238. Berlin 1810.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\noindent\hfill Göttingen, den 2. September 1810.\par\smallskip

\par\indent ---\enspace---\enspace---

\par\indent Die Elemente, nach welchen diese Ephemeride [der Pallas für 1810 Sept. 16 bis 1811 Juli 1 von \textsc{Gauss}] berechnet ist, gründen sich nur auf die 4 letzten Oppositionen, und werden hinreichend sein, den Planeten diesmal aufzufinden. Ich habe aber auch vor einiger Zeit diejenigen Elemente berechnet, welche sich so genau als möglich an alle 6 bisher beobachteten Oppositionen anschliessen, und welche nun am schicklichsten zur Berechnung der Störungen werden zum Grunde gelegt werden können. Letztere fangen nach gerade an, sehr sichtbar zu werden. Ich werde über diese Rechnungen nächstens ein Memoir unsrer Societät der Wissenschaften vorlegen. Dass unser Gouvernement sehr viel für die Astronomie thun will, werden Sie bereits wissen 200000 Franken sollen zu dem Bau der neuen Sternwarte verwandt werden. Hr. Prof. \textsc{Harding} hat eine Gratification von 4000 Franken zu einer Reise nach Paris erhalten, um dort die Lücken der Histoire céleste auszufüllen und seine Sternkarten zu completiren.

Die mir neulich erzeigte Ehre der Aufnahme in Ihre Akademie der Wissenschaften ist mir sehr schätzbar.
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{325}%
\makebox[12mm][l]{{\large\bfseries 320}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\large NEUE PALLASELEMENTE.\end{center}
\begin{center}
\parbox{.72\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXII. S. 400..403. 1810 October.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Da \emph{Pallas} von den neuen Planeten zuerst sichtbar und wegen ihrer grossen Erdnähe eine bedeutende Lichtstärke haben wird, die für unsere nördlichen Zonen nur vielleicht durch ihre starke südliche Abweichung gemindert werden dürfte, so eilen wir, unsern Lesern die kürzlich von Herrn Prof. \textsc{Gauss} berechnete Ephemeride ihres Laufes hier mitzutheilen. Mit Anfang November wird sich der Planet wahrscheinlich schon im Meridian beobachten lassen.

Die Elemente, auf denen die nachfolgende Ephemeride beruht, wurden aus den Oppositionen von 1805, 7, 8 und 9 hergeleitet, und sind folgende:

\Needspace{10\baselineskip}\begin{center}\emph{Göttinger Meridian.}\par\medskip\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcl@{\hspace{.6em}}|@{\hspace{.6em}}lcl}
Mittlere Länge 1803 & .\;.\;. & $221^{\circ}\;23^{\prime}\;24^{\prime\prime}6$ & Neigung & .\;.\;,\;.\;.\;.\;. & $34^{\circ}\;36^{\prime}\;49^{\prime\prime}4$\\
mittlere tägliche Bewegung &  & $770^{\prime\prime}9365$ & Excentricität & .\;.\;.\;.\;. & $0.2446335$\\
1803 Perihelium & .\;.\;.\;. & $120^{\circ}\;58^{\prime}\;4^{\prime\prime}8$ & Log. halbe Axe & .\;.\;.\;. & $0.4420473$\\
--- $\AscendingNode$ & .\;.\;.\;.\;.\;. & $172\;27\;52.4$ & & & \\
\end{tabular}\end{center}

\par\indent [Der Lauf der Pallas 1810 und 1811 ist für Mitternacht in Göttingen von vier zu vier Tagen angegeben, AR. und Decl. in Minuten log Dist. von der Erde in vier Decimalen]

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-325-lower}{}\label{native-325-lower}
\begin{center}\large PALLAS.\end{center}
\begin{center}
\parbox{.72\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXII. S. 591..595. 1810 December.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent „Ich eile, schrieb Herr Professor \textsc{Gauss}, Ihnen theuerster Freund, eine wichtige Nachricht mitzutheilen. Ich schrieb Ihnen schon neulich, dass ich mit Berechnungen der Störungen beschäftigt sei, die Pallas in den Jahren 1803\,..\,1811 vom Jupiter erlitten hatte. Wie wenig rein elliptische Elemente alle bisher beobachteten sechs Oppositionen darzustellen vermögen, habe ich in der Abhandlung gezeigt, deren ich schon einigemal gegen Sie erwähnt habe. Es war also, nachdem ich vor einigen Tagen die Arbeit über jene Störungen vollendet hatte, eine äusserst angenehme Satisfaction für mich, zu finden, dass nun mit Berücksichtigung jener Störungen alle sechs Oppositionen über meine Erwartung genau sich vereinigen liessen. Hier das Tableau der Abweichungen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|r|r}
 & \shortstack{Mittlere\\Länge} & \shortstack{Heliocentr.\\Breite}\\\hline
1803 & $+1^{\prime\prime}3$ & $-1^{\prime\prime}0$\\
1804 & $-3.8$ & $+4.1$\\
1805 & $+3.9$ & $+6.0$\\
1807 & $-3.3$ & $+3.9$\\
1808 & $+3.2$ & $-17.0$\\
1809 & $-1.4$ & $-3.9$\\
\end{tabular}\end{center}
\noindent (Die Breite 1808 war bekanntlich sehr schlecht bestimmt.)

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{326}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 321}}\par\nobreak\medskip
\par\indent „Da 1809 bei der heliocentrischen Conjunction mit dem Jupiter die Elemente sich \emph{sehr stark} geändert hatten, so war ich neugierig zu sehen, wie viel meine Ephemeride im October-Hefte der \emph{Monatl. Corresp.} wohl fehlen könne, und berechnete nach meinen neuen Resultaten mit Rücksicht auf die Störungen einen Ort. Hier fand ich nun für 1811 den 9. Januar Mittag in Göttingen

{\fontsize{10}{12}\selectfont\[
\]}

\noindent Ich habe jetzt eben noch einen zweiten Ort berechnet, 1810 den 26. October Mittag in Göttingen

{\fontsize{10}{12}\selectfont\[%
\]}

\Needspace{15\baselineskip}\noindent Wünschen Sie selbst einzelne Oerter zu berechnen, so können Sie sich dazu folgender Elemente bedienen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Noch einen Ort kann ich vor Abschickung hinzufügen 1810 den 15. Dec. Mittag in Göttingen.

{\fontsize{10}{12}\selectfont\[%
\]}

\par\indent „Ich bitte Sie nun, die erstere heitere Nacht zur Aufsuchung der Pallas anzuwenden. Hier ist es bisher immer unmöglich gewesen. Mit welcher Ungeduld ich die Bestätigung dieses merkwürdigen Resultates erwarte, das bisher bei den neuen Planeten noch nicht vorgekommen ist, können Sie leicht denken.

\par\indent „Die Verbesserung der Ephemeride im Octoberheft durch Interpolation ist folgende:
\Needspace{12\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent So merkwürdige Resultate und der Wunsch unseres verehrtesten Freundes, waren Aufforderung genug, um mit möglichstem Fleisse die Aufsuchung der Pallas zu versuchen. Leider vereitelte der seit sechs Wochen höchst ungünstige Himmel fast alle unsere Bemühungen. Am 18. December wurde es etwas helle, und im parallactischen Instrument sahen wir Morgens zwei Uhr drei Sterne im Felde des Fernrohrs, von denen einer höchst wahrscheinlich die Pallas war; allein eine bestimmte Beobachtung wurde unmöglich, da sich der Himmel bald wieder umzog. Auch haben wir von jenen drei Sternen nirgends weder im \emph{Piazzi} noch in der \emph{Histoire céleste} eine Bestimmung auffinden können. Am 19. De-\par
\GaussVIGathering{VI.}{56}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{327}%
\makebox[12mm][l]{{\large\bfseries 322}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent cember gelang uns endlich eine Meridian-Beobachtung. Genau an der Stelle, wo die verbesserte Ephemeride den Pallas-Ort gab, beobachteten wir einen Stern 7...8. Grösse, welcher höchst wahrscheinlich die Pallas war.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1809 & \shortstack{mittlere\\Seeberger Zeit} & AR. app. $\Pallas$ & \shortstack{Declination\\austr.}\\\hline
December 19 & $16^{\text{u}}\;9^{\text{m}}\;7^{\text{s}}3$ & $150^{\circ}\;20^{\prime}\;13^{\prime\prime}5$ & $22^{\circ}\;58^{\prime\prime}7$\\
\end{tabular}\end{center}

\par\indent Die Declination konnte freilich nur am Passage-Instrument beobachtet werden, und ist auf die Minute ungewiss. Die AR. dagegen ist genau und diese stimmt mit der verbesserten Bestimmung ganz vortrefflich überein. Im Fernrohr des Quadranten war Pallas durchaus nicht sichtbar. Ein kleiner in der Nähe der Pallas befindliche Stern, dessen Ort wir fanden
\[\text{AR. }149^{\prime\prime}\;28^{\prime}\;36^{\prime\prime}.\quad\text{Decl. austr. }21^{\circ}\;59^{\prime}\]
\noindent hatte unverrückt seine Lage behalten. Wir standen an, diese isolirte Beobachtung Herrn Prof. \textsc{Gauss} mitzutheilen, in der Hoffnung, bald durch eine zweite es constatiren zu können, dass es wirklich Pallas war. Allein leider gestattete der Himmel uns diese Freude bis jetzt nicht, und wir theilen daher ersterm unsern vermutheten Pallas-Ort mit. \textsc{Gauss} der unserer Vermuthung beitritt, schrieb uns darauf folgendes:

\par\indent „Sehr freue ich mich, dass meine Rechnung über die Pallas-Störungen sich so schön belohnt. Denn obgleich bisher das Wetter es mir unmöglich gemacht hat, den Planeten aufzusuchen, so zweifle ich doch nicht mehr, dass der von Ihnen beobachtete Stern die Pallas gewesen ist. \textsc{Harding} hat auf seiner Karte an dem Platz keinen Stern, aber den andern, welchen Sie am 18. Dec. mit sahen, hat er, obwohl er in der \emph{Histoire céleste} nicht vorkömmt, angemerkt.“

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-327-lower}{}\label{native-327-lower}
\GaussNewcommand{\ObservedDeclinationMark}{\hbox{\vrule width0pt height6.625000bp depth0pt\pdfliteral{q 0 g 0.333333 6.625000 m 0.333333 3.791667 l 0.166667 3.750000 l 0.125000 3.541667 l 0.000000 3.541667 l 0.000000 3.041667 l 0.125000 3.041667 l 0.166667 2.875000 l 0.333333 2.833333 l 0.333333 0.916667 l 0.166667 0.875000 l 0.166667 0.166667 l 0.291667 0.166667 l 0.333333 0.000000 l 0.833333 0.000000 l 0.875000 0.166667 l 1.041667 0.166667 l 1.041667 0.875000 l 0.833333 0.916667 l 0.833333 2.833333 l 1.041667 2.875000 l 1.083333 3.041667 l 3.000000 3.041667 l 3.041667 2.875000 l 3.541667 2.875000 l 3.583333 3.041667 l 3.916667 3.041667 l 3.916667 3.208333 l 4.083333 3.250000 l 4.083333 3.375000 l 4.250000 3.416667 l 4.250000 3.541667 l 4.083333 3.583333 l 4.083333 3.750000 l 1.416667 3.750000 l 1.375000 3.541667 l 1.083333 3.541667 l 1.041667 3.750000 l 0.833333 3.791667 l 0.833333 6.083333 l 1.041667 6.125000 l 1.041667 6.458333 l 0.875000 6.458333 l 0.833333 6.625000 l h f* Q}\kern4.250000bp}}

\begin{center}\large PALLAS.\end{center}
\begin{center}
\parbox{.77\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 8 u. 9. Seite 73..77. 1811 Jan. 14.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Wir haben im 198. St. unserer Gel. Anz. vom vor. Jahre [S. 61 d. B.] eine Nachricht von einer Urtersuchung des Hrn Prof. \textsc{Gauss} über die bisher beobachteten sechs Oppositionen der Pallas gegeben, welche sich nicht mehr durch eine rein elliptische Bewegung darstellen lassen. In der Ueberzeugung, dass die nun immer beträchtlicher werdenden Unterschiede eine Folge der Störungen sind, welche die Pallas besonders vom Jupiter erleidet, unternahm Hr. Prof. \textsc{Gauss} bereits im October des vorigen Jahrs die Berechnung der vom Jupiter herrührenden Störungen während der Jahre 1803..1811, theils um zu sehen, um wie viel sich nach Anbringung dieser Perturbationen die Oppositionen besser vereinigen lassen würden, als vorher, theils um dadurch die künftige Entwickelung der allgemeinen Theorie dieser Störungen vorzubereiten. Nach Vollendung dieser delicaten und schwierigen Arbeit fand sich ein so befriedigendes Resultat, als man kaum hätte erwarten dürfen: alle sechs Oppositionen liessen sich sowohl nach der Länge, als nach der Breite bis auf wenige Secunden genau vereinigen. Da nun gegen Ende des Jahrs 1810 Pallas wieder sichtbar werden musste, so schien es interessant, im voraus zu bestimmen, \par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{328}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 323}}\par\nobreak\medskip
\noindent wie viel die nach rein elliptischen Elementen berechnete Ephemeride für diese nächste Erscheinung durch die mit Rücksicht auf die Jupitersstörungen verbesserte Theorie des Planeten abgeändert werden würde, um so mehr, da der Einfluss des Jupiters bei der heliocentrischen Conjunction 1809 vorzüglich bedeutend gewesen war, und die Elemente sehr ansehnlich abgeändert hatte: vorzüglich war nemlich die Excentricität und mittlere Bewegung stark verkleinert, die mittlere Entfernung vergrössert, und die Apsidenlinie zurückgegangen. Es ergab sich hieraus, nach angestellter Rechnung, eine Abänderung der Ephemeride, weit grösser, als in irgend einem der vorhergehenden Jahre Statt gefunden hatte; die gerade Aufsteigung fiel gegen Ende des Octobers um \emph{drei Viertelgrad} kleiner aus, und die südliche Declination um \emph{sechs Minuten} grösser, als in der Ephemeride, die in der Monatl. Corresp. October 1810 abgedruckt ist, und diese Unterschiede nahmen immer mehr zu, wie folgende Übersicht zeigt.
\Needspace{15\baselineskip}
\begin{center}Correction der Ephemeride der Pallas wegen der Störungen:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llrr|r|r}
 &  &  &  & \shortstack{gerade\\Aufsteigung} & Declination\\\hline
1810. & Oct. & 26 & $0^{\text{u}}$ & $-45^{\prime}$ & $+6^{\prime}$\\
 & Nov. & 7 & 12 & $-52$ & $+7$\\
 & --- & 20 & 0 & $-59$ & $+9$\\
 & Dec. & 2 & 12 & $-67$ & $+11$\\
 & --- & 15 & 0 & $-75$ & $+12$\\
 & --- & 27 & 12 & $-84$ & \SourceUncertain{\ObservedDeclinationMark}{\ensuremath{+}}\,$13$\\
1811 & Jan. & 9 & 0 & $-94$ & $+14$\\
 & --- & 21 & 12 & $-103$ & $+14$\\
 & Febr. & 3 & 0 & $-112$ & $+14$\\
\end{tabular}\end{center}

\par\indent Ein so bedeutender Unterschied war für die Aufsuchung der Pallas von der grössten Wichtigkeit, und Hr. Prof. \textsc{Gauss} theilte deshalb diese Resultate sofort mehreren auswärtigen Astronomen mit, da das ungewöhnlich ungünstige Wetter hier die Aufsuchung nicht verstattete. Um indess in dieser wichtigen Angelegenheit ganz sicher zu gehen, hielt Hr. Prof. \textsc{Gauss} es für gut, die ganze Rechnung für die Perturbationen nochmals zu wiederholen, theils weil es so leicht möglich war, dass bei dieser weitläufigen Arbeit hier und da Fehler sich eingeschlichen haben konnten, theils weil schon an sich von der zweiten Rechnung, bei welcher schon die verbesserte Theorie zum Grunde gelegt werden konnte, noch zuverlässigere Resultate sich erwarten liessen. Inzwischen fanden sich nur unbedeutende Unterschiede von wenigen Secunden, die Uebereinstimmung der sechs Oppositionen blieb eben so gut, und die nothwendige Aenderung der Ephemeride bis auf Kleinigkeiten eben so gross. Um die jetzige Uebereinstimmung der sechs Oppositionen desto besser schätzen, und mit den grossen Unterschieden bei rein elliptischen Elementen (s. unsere Anz. 1810 S. 1971) [S. 63 d. B.] vergleichen zu können, setzen wir dieselbe hier her:
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|r|r}
 & \multicolumn{2}{c}{Unterschied der}\\
 & \shortstack{mittlere\\Länge} & \shortstack{heliocentr.\\Breite}\\\hline
1803 & $+7^{\prime\prime}3$ & $+1^{\prime\prime}6$\\
1804 & $-6.8$ & $-4.0$\\
1805 & $+1.5$ & $-4.1$\\
1807 & $-3.3$ & $-3.8$\\
1808 & $-3.9$ & $-16.9$\\
1809 & $+5.0$ & $+3.5$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{329}%
\makebox[12mm][l]{{\large\bfseries 324}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Die Breite 1808 war bekanntlich schlecht beobachtet. Man ist berechtigt, hieraus zu schliessen, dass die Störungen, welche die andern Planeten, besonders Saturn und Mars, auf die Bewegung der Pallas ausüben, gegen die Störungen vom Jupiter ganz unbedeutend sind, und vor der Hand noch ganz vernachlässigt werden dürfen.

Auch die auswärtigen Astronomen, denen diese Resultate mitgetheilt waren, wurden von der Witterung nicht begünstigt; nur Hr. v. \textsc{Lindenau} beobachtete am 19. Dec. auf der Seeberger Sternwarte einen kleinen Stern am Passage-Instrumente.
\[\begin{gathered}16^{\text{u}}\;9^{\text{m}}\;7^{\text{s}}1\ \text{M. Z.}\quad\text{Ger. Aufst. }150^{\circ}\;20^{\prime}\;12^{\prime\prime}45\\\text{geschätzte Declination }20^{\circ}\;58^{\prime}\text{ südl.}\end{gathered}\]
{\rightskip=0pt plus 1em \noindent also auf die Minute übereinstimmend mit dem Platze, wo, nach der verbesserten Ephemeride, die Pallas stehen musste. Inzwischen gab diese einzelne Beobachtung, welche nachher noch nicht hatte bestätigt werden können, noch keine völlige Gewissheit, ob dies auch wirklich die Pallas gewesen sei.\par}

\par\indent Auf der hiesigen Sternwarte war die Nacht vom 4. zum 5. Januar nach einem Zwischenraume von beinahe zwei Monaten die erste, wo sich die Aufsuchung der Pallas versuchen liess. Da Hr. Prof. \textsc{Gauss} dazu nur bewegliche Instrumente anwenden konnte, so wurde das Aufsuchen durch den Mondschein und die strenge Kälte (11 Grad) ungemein erschwert. Indessen sah doch Hr. Prof. \textsc{Gauss} seine Anstrengungen von einem glücklichen Erfolge belohnt; er fand nicht allein die Pallas wieder auf dem Platze, wo er sie nach seiner verbesserten Ephemeride erwartete, sondern es gelangen ihm auch ein paar Vergleichungen mit Sternen der Histoire céleste, woraus er, mit Vorbehalt einer künftigen schärfern Reduction, folgende Stellung des Planeten ableitete:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
1811 Mittl. Zeit & gerade Aufsteigung & südl. Abweichung\\\hline
Jan. 4 $15^{\text{u}}\;4^{\text{m}}\;42^{\text{s}}$ & $151^{\circ}\;40^{\prime}\;5^{\prime\prime}$ & $22^{\circ}\;22^{\prime}\;36^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent Der Planet hatte übrigens erst die 8 bis 9. Grösse.

\Needspace{17\baselineskip}{\rightskip=0pt plus 1em \par\indent Auswärtige Astronomen werden vermittelst der eben angeführten Verbesserung der Ephemeride den Planeten leicht auffinden; will man dieselbe weiter ausdehnen, oder schärfer berechnen, so kann man sich dazu folgender Elemente bedienen, welche gegenwärtig die Bewegung des Planeten darstellen:\par}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittlern Länge\\im Meridian von Göttingen 1811} & .\;. & $126^{\circ}\;33^{\prime}\;6^{\prime\prime}$\\
Länge der Sonnennähe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $120\;55\;8$\\
Länge des aufsteigenden Knoten & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $172\;32\;40$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $34\;35\;14$\\
Tägliche mittlere tropische Bewegung & .\;.\;.\;.\;.\;.\;.\;,\;.\;. & $768^{\prime\prime}980$\\
Excentricität & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.24160$\\
Logarithm der halben grossen Axe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.44278$\\
\end{tabular}\end{center}

\par\indent Hr. Prof. \textsc{Gauss} glaubt durch die ungesäumte Bekanntmachung dieser Resultate den practischen Astronomen, die auf die Beobachtung der Pallas ausgehen wollen, einen Dienst zu erweisen, und behält sich eine vollständige Darlegung seiner Arbeit über die Störungen der Pallas auf eine andere Gelegenheit vor.
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{330}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 325}}\par\nobreak\medskip
\begin{center}\large GAUSS AN VON LINDENAU.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXIII. Seite 97. 98. 1811. Januar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{flushright}Göttingen, den 14. Januar 1811.\end{flushright}
\par\indent --- --- --- Auf der hiesigen Sternwarte war die Nacht vom 4. zum 5. Januar, nach einem Zwischenraum von beinahe zwei Monaten, die erste, wo sich die Aufsuchung der \emph{Pallas} versuchen liess. Da ich dazu nur bewegliche Instrumente anwenden konnte, so wurde das Aufsuchen durch den Mondschein und die strenge Kälte (11$^{\circ}$ Réaum.) ungemein erschwert. Indessen sah ich meine Bemühungen von einem glücklichen Erfolge belohnt, indem ich die \emph{Pallas} nicht allein auf dem Platze, wo sie nach meiner verbesserten Ephemeride sich befinden musste, auffand, sondern es gelangen mir auch ein paar Vergleichungen mit Sternen der \emph{Histoire céleste}, woraus ich mit Vorbehalt einer künftigen schärfern Reduction, folgende Stellung des Planeten ableitete:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1811 & Mittlere Zeit & \shortstack{gerade Aufsteig.\\der Pallas} & \shortstack{Südliche\\Declination}\\\hline
4 Januar & $15^{\text{u}}\;4^{\text{m}}\;42^{\text{s}}$ & $151^{\circ}\;40^{\prime}\;5^{\prime\prime}$ & $22^{\circ}\;22^{\prime}\;36^{\prime\prime}$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\par\indent Meine neu revidirten Störungsrechnungen haben mir nun folgende Elemente der \emph{Pallas} gegeben, die von den Ihnen zuletzt mitgetheilten (Dec. Heft 1810 S. 592) [S. 321 d. B.] nur unbedeutend abweichen.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittl. Länge\\im Meridian von Göttingen} & .\;.\;. & $126^{\circ}\;33^{\prime}\;6^{\prime\prime}$\\
Länge der Sonnennähe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $120\;55\;8$\\
Länge des aufsteigenden Knotens & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $172\;32\;40$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $34\;35\;14$\\
Tägliche mittlere tropische Bewegung & .\;.\;.\;.\;.\;.\;.\;.\;. & $768.980$\\
Excentricität & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.24160$\\
Logarithmus der halben grossen Axe & .\;.\;.\;.\;.\;.\;.\;.\;. & $0.44278$\\
\end{tabular}\end{center}

\par\indent Hier ist noch die berechnete Fortsetzung der Ephemeride: [vom 3. Febr. bis 12. April 1811].

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-330-lower}{}\label{native-330-lower}
\begin{center}\large JUNO.\end{center}
\begin{center}\parbox{.89\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 92. 93. S. 913..914. 1811. Juni 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Die letzten Nachrichten über die Juno finden sich im 136. Stück unserer Anz. vom Jahre 1808, [S. 305 d. B.] woselbst die auf der hiesigen Sternwarte von Hrn. Prof. \textsc{Gauss} im Jahre 1808 angestellten Beobachtungen dieses Planeten, die Bestimmung der vierten Opposition, und die achten Elemente mitgetheilt sind. Die fünfte, im Januar 1810 eingetretene, Opposition ist nirgends beobachtet: das erste Mal, dass durch eine allgemeine Versäumniss aller Astronomen die Bestimmung der Opposition eines der vier neuen Planeten verloren gegangen ist. Um so wichtiger war es, zu verhüten, dass auch die\par
\GaussVIGathering{VI.}{57}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{331}%
\makebox[12mm][l]{{\large\bfseries 326}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\quad COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent \emph{sechste}, im April d. J. einfallende,  Opposition unbeobachtet bleibe, und die wenigen, bei dem äusserst geringen Lichte des Planeten nur am Kreismicrometer von Hrn. Prof. \textsc{Gauss} angestellten, Beobachtungen werden demnach desto schätzbarer sein, da sie allem Anschein nach die einzigen sein werden, welche dieses Mal irgendwo gemacht worden sind. Zur Vergleichung wurden $\varphi$ Librae und einige andere in der Nähe befindliche Sterne der Histoire céleste angewandt, nach deren künftiger schärferer Bestimmung die folgenden Resultate noch einer kleinen Berichtigung bedürftig sein werden.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1811 & \shortstack{mittlere Zeit\\in Göttingen} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Südliche\\Declination}\\\hline
April 22 & $9^{\text{u}}\;51^{\text{m}}\;35^{\text{s}}$ & $216^{\circ}\;41^{\prime}\;50^{\prime\prime}1$ & $0^{\circ}\;58^{\prime}\;16^{\prime\prime}$\\
24 & $10\;32\;55$ & $216\;17\;58.7$ & $0\;46\;50$\\
25 & $10\;19\;22$ & $216\;6\;3.6$ & $0\;40\;4$\\
26 & $10\;17\;30$ & $215\;54\;7.3$ & $0\;33\;51$\\
\end{tabular}\end{center}

\par\indent Die Declination vom 22. April ist zweifelhaft, und die vom 24. April auch nicht so zuverlässig, als die beiden folgenden, wo der Planet eine bequemere Lage hatte.

\Needspace{8\baselineskip}\par\indent Für die Opposition hat Hr. Prof. \textsc{Gauss} aus diesen Beobachtungen folgendes Resultat gefunden:
\begin{center}1811 April 24. $19^{\text{u}}\;20^{\text{m}}\;12^{\text{s}}$ mittl. Zeit in Göttingen\\$214^{\circ}\;8^{\prime}\;48^{\prime\prime}3$ wahre heliocentrische Länge\\$12\;55\;2.0$ wahre geocentrische Breite, nordl.\end{center}
\Needspace{20\baselineskip}\par\indent In der starken Abweichung dieses Ortes von den auf die vier ersten Oppositionen gegründeten Elementen erkennt man nunmehr auch bei der Juno den Einfluss der Störungen, welche besonders der Jupiter ausübt, und deren Berechnung bei der Juno eine eben so ungeheure Arbeit erfordern wird, wie bei der Pallas: es ist billig, dass diese Arbeit bei der früher entdeckten Pallas zuerst beseitigt sein müsse, daher Hr. Prof. \textsc{Gauss} sich einstweilen begnügt hat, neue elliptische Elemente auf die Oppositionen von 1806, 1807, 1808, 1811, zu gründen, welche wir hier folgen lassen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittlerm Länge, 1811,\\Meridian von Göttingen} & .\;. & $177^{\circ}\;48^{\prime}\;1^{\prime\prime}8$\\
Tägliche mittlere tropische Bewegung & .\;.\;.\;.\;.\;.\;.\;.\;.\;. & $813^{\prime\prime}2486$\\
Länge der Sonnennähe 1811 & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $53^{\circ}\;14^{\prime}\;32^{\prime\prime}4$\\
Länge des aufsteigenden Knoten 1811 & .\;.\;.\;.\;.\;.\;.\;.\;.\;. & $171\;9\;13.5$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $13\;4\;27.0$\\
Excentricität & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $=\sin14\;44\;9.1$\\
Logarithm der halben grossen Axe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.4265711.$\\
\end{tabular}\end{center}
\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-331-lower}{}\label{native-331-lower}
\begin{center}\large GAUSS AN VON LINDENAU.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXIV. Seite 180..182. 1811. August.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{flushright}Göttingen, den 3. August 1811.\end{flushright}
\par\indent Ich habe in diesen Tagen aus den Beobachtungen des Cometen, die Herr \textsc{von Zach} angestellt hat, und die Sie an Herrn Prof. \textsc{Harding} geschickt hatten, vorläufig folgende parabolische Elemente abgeleitet:
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{332}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\quad PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 327}}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont Durchgang durch die Sonnennähe 1811 Sept. 10\\$0^{\text{u}}\;51^{\text{m}}\;21^{\text{s}}$ Merid. von Göttingen.\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{15\baselineskip}\par\indent Nach der Mitte dieses Monats kann man schon anfangen, diesen merkwürdigen Weltkörper am nordlichen Himmel aufzusuchen; ich habe zu dem Ende nach obigen Elementen folgende Positionen berechnet:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{20\baselineskip}\par\indent Diese Resultate können indess nur als vorläufige gelten, da die bisher langsame heliocentrische Bewegung (vom 11. April bis 2. Juni nur $15^{\circ}$) eine sehr scharfe Bestimmung der Elemente noch nicht erlaubt. Die Lichtstärke (die in der Distanz 1 von Erde und Sonne zur Einheit genommen) war

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent und wird sein

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Erst gegen den Februar wird er im Wassermann unsichtbar, und vielleicht im April oder Mai daselbst von neuem sichtbar werden, falls sein Licht nicht gar zu schwach ist. Für den 2. Juli 1812 habe ich flüchtig berechnet:
\begin{center}AR. $336^{\circ}$\quad Decl. $22^{\circ}$ südl.\quad Lichtstärke $0.005$.\end{center}
\par\indent [Handschriftl. Bemerk. Nach verbesserten Elementen 1812 Juni $3.22^{\mathrm u}$ $337^{\circ}\,49^{\prime}$ --- $11^{\circ}\,41^{\prime}$ --- $0.5435$ $0.0057$.]

\par\indent Die Störungen der \emph{Pallas} habe ich nun bis Ende 1812 fortgesetzt, und in einigen Tagen hoffe ich Ihnen die Ephemeride, welche jetzt von Hrn. \textsc{Nicolai}, einem sehr geübten jungen Mann berechnet wird, schicken zu können.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-332-lower}{}\label{native-332-lower}
\begin{center}
\large PALLAS.\quad COMET.
\end{center}
\GaussVICitation{.89}{Göttingische gelehrte Anzeigen. Stück 130. Seite 1289..1293. 1811. August 17.}

\par\indent Im 8. Stück unserer Anzeigen von d. J. [S. 322 d. B.] ist von der Arbeit des Hrn. Prof. \textsc{Gauss} über die Störungen der Pallas seit ihrer ersten Entdeckung Nachricht gegeben. Auch ist daselbst die
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{333}%
\makebox[12mm][l]{{\large\bfseries 328}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent erste, am 4. Januar auf der hiesigen Sternwarte gemachte Beobachtung mitgetheilt, wodurch die Resultate jener Arbeit mit einer kaum erwarteten Genauigkeit bestätigt wurden. Da der Planet zu lichtschwach war, um auf unserer Sternwarte im Meridian beobachtet werden zu können, so wurden die Beobachtungen hier nicht weiter fortgesetzt, sondern nur auswärtige Astronomen, denen stärkere Instrumente zu Gebote stehen, zeitig genug benachrichtigt. So hat Hr. Prof. \textsc{Gauss} für die Zeit der Opposition, welche im Februar eintrat, von fünf Sternwarten her, nemlich von Paris, Mannheim, Seeberg, Berlin und Hamburg, sehr schätzbare Beobachtungen erhalten, die ihm zur Grundlage seiner weitern Untersuchungen gedient haben. Die auf der Seebergen und Mannheimer Sternwarte von den Herren \textsc{von Lindenau}, \textsc{Barry} und \textsc{Harding} angestellten Beobachtungen sind bereits in der Monatlichen Correspondenz abgedruckt, die übrigen theilen wir hier mit.

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Beobachtungen der Pallas zu Paris. von Hrn. \textsc{Bouvard}.


\end{center}

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Beobachtungen zu Berlin, von Hrn. Prof. \textsc{Bode}.

%
\end{center}

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Beobachtungen zu Hamburg, von Hrn. Professor \textsc{Schumacher}.

%
\end{center}

\Needspace{8\baselineskip}\noindent Hieraus leitete Hr. Prof. \textsc{Gauss} folgendes Resultat für die Opposition ab:
\begin{center}1811 Febr. 21. $19^{\mathrm u}\,25^{\mathrm m}\,31^{\mathrm s}$ mittlere Zeit in Göttingen\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\par\indent Die Übereinstimmung dieser Opposition mit den sechs vorhergehenden, nach gehöriger Anbringung der Störungen von dem Jupiter, wie Hr. Prof. \textsc{Gauss} sie entwickelt hatte, ist in der That bewundernswürdig. Nachdem nur einige äusserst unbedeutende Correctionen an die schon vor der Auffindung bestimmten Elemente angebracht waren, ergaben sich die Unterschiede zwischen der Beobachtung und Rechnung, wie folgt:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{334}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 329}}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Unterschied der

\begin{tabular}{c|c|c}
 & mittleren Länge & heliocentrischen Breite \\
\hline
1803 & $+8^{\prime\prime}7$ & $-1^{\prime\prime}1$ \\
1804 & $-7.0$ & $-10.2$ \\
1805 & $+1.4$ & $-3.5$ \\
1807 & $-1.2$ & $-2.4$ \\
1808 & $-3.1$ & $-21.4$ \\
1809 & $+4.5$ & $-2.1$ \\
1811 & $-2.2$ & $-12.1$ \\
\end{tabular}
\end{center}

\Needspace{21\baselineskip}\par\indent Hiernächst wurde die Berechnung der Störungen noch ein Jahr weiter fortgesetzt. Hr. Prof. \textsc{Gauss} wurde bei dieser beschwerlichen Arbeit unterstützt von Hrn. \textsc{Nicolai}, welcher sich bei uns den mathematischen Wissenschaften mit grossem Eifer widmet, und unter Hrn. Prof. \textsc{Gauss} Aufsicht den grössern Theil der numerischen Rechnungen mit eben so viel Fleiss als Geschicklichkeit ausgeführt hat. Den Resultaten dieser Rechnung zufolge, wird die Bewegung der Pallas um die Zeit der Opposition des nächsten Jahres sich durch folgende elliptische, die Störungen bereits einschliessende, Elemente darstellen lassen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittlern Länge 1812 Junius 10 Mittag\\im Meridian von Göttingen} & . & $239^{\circ}\,4^{\prime}\,46^{\prime\prime}1$\\
Länge des Perihels für dieselbe Zeit &  & $121\;0\;48.5$\\
Länge des aufsteigenden Knoten & . & $172\;32\;44.5$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;. & $34^{\circ}\,34^{\prime}\,54^{\prime\prime}7$\\
Tägliche mittlere tropische Bewegung &  & $768^{\prime\prime}5746$\\
Excentricität & .\;.\;.\;.\;.\;. & $=\sin13^{\circ}\,59^{\prime}\,1^{\prime\prime}8$\\
Logarithm. der halben grossen Axe & . & $0.4429321$\\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\par\indent Nach eben diesen Elementen hat Hr. \textsc{Nicolai} auch eine Ephemeride für die Erscheinung der Pallas im Jahre 1812 berechnet, die ihrer Ausdehnung wegen hier nicht Platz finden kann, und in der Monatl. Correspondenz und im Astronom. Jahrbuche abgedruckt werden wird. Wir setzen nur noch die gleichfalls von Hrn. \textsc{Nicolai} \emph{im voraus} berechnete nächste Opposition (die achte) her, die zu ihrer Zeit zur Prüfung der Genauigkeit unserer Resultate wird dienen können:
\begin{center}1812 Juni 10. $3^{\mathrm u}\,32^{\mathrm m}$ mittlere Zeit in Göttingen.\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Heliocentrische Länge der Pallas & .\;.\;.\;.\;.\;.\;.\;. & $259^{\circ}\,28^{\prime}\,53^{\prime\prime}$\\
Heliocentrische Breite, nordlich & .\;.\;.\;.\;.\;.\;.\;. & $34\;32\;37$\\
Geocentrische Breite & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $48\;16\;36$\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\shortstack[l]{Logarithm. der Entfernung der Pallas\\von der Sonne} & $0.504259$\\
\shortstack[l]{Logarithm. der Entfernung der Pallas\\von der Erde} & $0.384915$\\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\par\indent Bei dieser Gelegenheit fügen wir noch die parobolischen  Elemente des im März dieses Jahres von \textsc{Flaugergues} entdeckten Cometen bei, welche Hr. Prof. \textsc{Gauss} soeben aus einigen Beobachtungen des Hrn. v. \textsc{Zach} zu Marseille vorläufig berechnet hat, und die zur Erleichterung der Wiederauffindung dieses merkwürdigen Cometen gegen Ende August werden dienen können:
\begin{center}Durchgang durchs Perihelium 1811 Sept. 10. $0^{\mathrm u}\,51^{\mathrm m}$\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Länge des Perihelium & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73^{\circ}\,14^{\prime}\,35^{\prime\prime}$\\
Logarithm. des kleinsten Abstandes & .\;.\;.\;.\;.\;.\;. & $9.99153$\\
Länge des aufsteigenden Knoten & .\;.\;.\;.\;.\;.\;.\;. & $141^{\circ}\,4^{\prime}\,59^{\prime\prime}$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;48\;2$\\
Bewegung \emph{rückläufig} &  & \\
\end{tabular}\end{center}

\GaussVIGathering{VI.}{58}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{335}%
\makebox[12mm][l]{{\large\bfseries 330}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\quad JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Folgende Stellungen sind nach diesen Elementen berechnet:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|cc|c}
Mitternacht & Gerade Aufst. & Nordl. Abw. & Lichtstärke \\
\hline
1811 Aug. 11 & $142^{\circ}\,43^{\prime}$ & $29^{\circ}\,54^{\prime}$ & $0.194$ \\
\phantom{1811 }\phantom{Aug. }26 & $152\;\;19$ & $36\;\;15$ & $0.294$ \\
Sept. 10 & $167\;\;34$ & $43\;\;14$ & $0.434$ \\
\phantom{Sept. }25 & $194\;\;22$ & $48\;\;35$ & $0.576$ \\
Octob. 10 & $232\;\;28$ & $44\;\;52$ & $0.595$ \\
\end{tabular}
\end{center}

\par\indent Nach demselben Massstabe war die Lichtstärke (unter der Voraussetzung, dass der Comet sein Licht blos von der Sonne erhält) am 11. April $0.035$, und am 2. Juni $0.052$; er wird also zu Anfang Octobers 17 mal so hell sein, als am 11. April, und sich daher in ganz vorzüglichem Glanze am nordlichen Himmel zeigen. Nachher wird er noch mit abnehmendem Lichte die Sternbilder des Herkules und des Adlers durchlaufen, und im Anfange des nächsten Jahres im Wassermann unsichtbar werden. Hindert sein dann allmählig gar zu schwach gewordenes Licht es nicht, so kann er vielleicht im April noch einmal im Wassermann wieder sichtbar, und mit sehr starken Telescopen noch eine geraume Zeit verfolgt werden. Aber wenn dies auch nicht gelingen sollte, so wird er doch wegen seines ausgezeichneten Glanzes im Herbste dieses Jahrs und wegen seiner langen Sichtbarkeit, die gewiss an zehn Monate betragen wird, in den Annalen der Cometographie eine der allermerkwürdigsten Erscheinungen bleiben.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-335-lower}{}\label{native-335-lower}
\begin{center}
\large JUNO.
\end{center}
\GaussVICitation{.86}{Monatliche Correspondenz. Band XXIV. Seite 186..188. 1811. August.}

\par\indent Die zum achtenmal vom Herrn Prof. \textsc{Gauss} verbesserten Elemente der \emph{Juno} theilten wir unsern Lesern im Septemberheft 1808 dieser Zeitschrift [S. 307 d. B.] mit, und seitdem konnte eine neue Verbesserung nicht füglich vorgenommen werden, da die fünfte im Januar 1810 eingetretene Opposition der \emph{Juno} nirgends beobachtet wurde. Desto wichtiger war es daher, die diesjährige im April statt findende Opposition nicht zu versäumen; wegen ungemeiner Lichtschwäche des Planeten, war die Beobachtung mit vorzüglichen Schwierigkeiten verknüpft, und wahrscheinlich ist Herr Prof. \textsc{Gauss} der einzige, dem die Beobachtung dieses Gegenscheins gelungen ist. Hier war der Planet in dem so lichtstarken Mittagsfernrohr der Seeberger Sternwarte nie sichtbar, und die wenigen, bei dem äusserst geringen Lichte des Planeten nur am Kreis-Micrometer von Herrn Prof. \textsc{Gauss} angestellten Beobachtungen, sind um so schätzbarer. Zur Vergleichung wurden $\varphi$ Librae und einige andere in der Nähe befindliche Sterne der \emph{Histoire céleste} angewandt, nach deren künftiger schärferer Bestimmung die folgenden Resultate noch einer kleinen Berichtigung bedürftig sein werden.
\Needspace{10\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Südliche\\Declination} \\
\hline
April 22 & $9^{\mathrm u}\,51^{\mathrm m}\,35^{\mathrm s}$ & $216^{\circ}\,41^{\prime}\,50^{\prime\prime}1$ & $0^{\circ}\,58^{\prime}\,16^{\prime\prime}$ \\
\phantom{April }24 & $10\;\;32\;\;55$ & $216\;\;17\;\;58.7$ & $0\;\;46\;\;50$ \\
\phantom{April }25 & $10\;\;19\;\;22$ & $216\;\;6\;\;3.6$ & $0\;\;40\;\;4$ \\
\phantom{April }26 & $10\;\;17\;\;30$ & $215\;\;54\;\;7.3$ & $0\;\;33\;\;51$ \\
\end{tabular}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{336}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\quad PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 331}}\par\nobreak\medskip
\par\indent Die Declination vom 22. April ist zweifelhaft, und die vom 24. auch nicht so zuverlässig als die beiden folgende, wo der Planet eine bequemere Lage hatte. Für die Opposition hat Herr Prof. \textsc{Gauss} aus diesen Beobachtungen folgendes Resultat gefunden:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l}
$\Opposition$ 1811. 24. April $19^{\mathrm u}\,20^{\mathrm m}\,12^{\mathrm s}$ Mittlere Zeit in Göttingen \\
$214^{\circ}\,8^{\prime}\,48^{\prime\prime}3$ wahre heliocentrische Länge \\
$12\;\;55\;\;2.0$ wahre geocentrische Breite nordl. \\
\end{tabular}
\end{center}

\Needspace{20\baselineskip}\par\indent In der starken Abweichung dieses Ortes von den auf die vier ersten Oppositionen gegründeten Elementen, erkennt man nunmehr auch bei der Juno den Einfluss der Störungen, welche besonders der \emph{Jupiter} ausübt und deren Berechnung bei der Juno eine eben so ungeheure Arbeit erfordern wird, wie bei der Pallas; es ist billig, dass diese Arbeit bei der früher entdeckten Pallas zuerst beseitigt sein müsse, daher Herr Prof. \textsc{Gauss} sich einstweilen begnügt hat, neue elliptische Elemente auf die Oppositionen von 1806, 1807, 1808, 1811 zu gründen, welche wir hier folgen lassen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittlern Länge 1811\\Meridian von Göttingen} & .\;.\;.\;.\;. & $177^{\circ}\,48^{\prime}\,1^{\prime\prime}8$\\
tägliche mittlere tropische Bewegung &  & $813^{\prime\prime}2486$\\
Länge der Sonnennähe 1811 & .\;.\;. & $53^{\circ}\,14^{\prime}\,32^{\prime\prime}4$\\
Länge des aufsteigenden Knoten 1811 &  & $171^{\circ}\,9^{\prime}\,13^{\prime\prime}5$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;. & $13\;4\;27.0$\\
Excentricität & .\;.\;.\;.\;.\;. & $=\mathrm{Sin}\;14\;44\;9.1$\\
Log. der halben grossen Axe &  & $=0.4265711.$\\
\end{tabular}\end{center}

\par\indent Nach diesen Elementen hat Herr \textsc{Wachter}, ein geschickter Schüler des Herrn Professor \textsc{Gauss}, folgende Ephemeride für den Lauf der \emph{Juno} im Jahre 1812 berechnet. [vom 23. Febr. bis 5. Novemb.]
\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-336-lower}{}\label{native-336-lower}
\begin{center}
\large PALLAS.
\end{center}
\GaussVICitation{.77}{Astronomisches Jahrbuch für 1814. Seite 246..249. Berlin 1811.}

\begin{flushright}Göttingen den 10. Februar 1811.\end{flushright}
\par\indent Unterm 14. Jan. c. habe ich in unsere gel. Anzeigen eine kurze Nachricht über die Störungen der Pallas vom Jupiter einrücken lassen. Es ist dies freilich noch nicht die \emph{allgemeine} Theorie jener Störungen; diese wird erst noch viel mehr Arbeit kosten, wenn sie alles, was zu wünschen ist, leisten soll. Ich habe damit auch schon einen Anfang gemacht, indessen pressirt es damit noch nicht, da die Art, wie ich die Störungen in meiner neulichen Arbeit behandelt habe, sich noch viele Jahre eben so fortsetzen lässt. Sobald die Opposition des gegenwärtigen Jahres beobachtet ist, werde ich diese Fortsetzung unternehmen, vielleicht dann auf eine ähnliche Art auch die Juno und Vesta behandeln. Ich ersuche Sie, die $\Opposition$ der Pallas, die nächstens eintritt, sorgfältig zu beobachten; zur Erleichterung hier die verbesserte Ephemeride, denn die Harmonie meiner neuen Resultate hat sich vollkommen bestätigt.
\Needspace{14\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lll}
Febr. 11 & AR. $148^{\circ}\,3^{\prime}$ & Decl. $15^{\circ}\,43^{\prime}$ S.\\
\phantom{Febr. }15 & $147\;\;20$ & $14\;\;16$\\
\phantom{Febr. }19 & $146\;\;37$ & $12\;\;42$\\
\phantom{Febr. }23 & $145\;\;55$ & $11\;\;3$\\
\phantom{Febr. }27 & $145\;\;17$ & $9\;\;19$\\
März \phantom{1}3 & AR. $144^{\circ}\,43^{\prime}$ & Decl. $7^{\circ}\,32^{\prime}$ S.\\
\phantom{März }7 & $144\;\;13$ & $5\;\;44$\\
11 & $143\;\;49$ & $3\;\;57$\\
15 & $143\;\;31$ & $2\;\;11$\\
19 & $143\;\;20$ & $0\;\;29$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{337}%
\makebox[12mm][l]{{\large\bfseries 332}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad VESTA\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Prof. \textsc{Harding} hat in Manheim folgende Beobachtungen der Pallas gemacht:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 Januar 20 & $14^{\mathrm u}\,6^{\mathrm m}\,38^{\mathrm s}6$ & $151^{\circ}\,10^{\prime}\,36^{\prime\prime}2$ & $-21^{\circ}\,7^{\prime}\,39^{\prime\prime}7$ \\
\phantom{1811 Januar }21 & $14\;\;2\;\;18.1$ & $151\;\;4\;\;53.5$ & $-20\;\;57\;\;27.7$ \\
\phantom{1811 Januar }22 & $13\;\;57\;\;58.4$ & & $-20\;\;47\;\;51.7$ \\
\phantom{1811 Januar }23 & $13\;\;53\;\;38.6$ & $150\;\;52\;\;48.2$ & $-20\;\;37\;\;58.8$ \\
\phantom{1811 Januar }24 & $13\;\;49\;\;16.4$ & $150\;\;46\;\;0.6$ & $-20\;\;27\;\;9.7$ \\
\phantom{1811 Januar }25 & $13\;\;44\;\;53.0$ & $150\;\;39\;\;9.9$ & $-20\;\;16\;\;9.4$ \\
\end{tabular}
\end{center}

\par\indent Der Planet ist jetzt ziemlich hell, doch schien mir die Ceres, die sehr nahe auf dem Platze ihrer Ephemeride steht, noch etwas mehr Licht zu haben.
\par\Needspace{18\baselineskip}\bigskip
\begin{flushright}Göttingen den 29. August 1811.\end{flushright}
\par\indent Beigehend, Verehrtester Freund, habe ich das Vergnügen, Ihnen die Ephemeriden für \emph{Pallas}, \emph{Juno} und \emph{Vesta} für ihre nächste Erscheinung zu übersenden. Drei geschickte Schüler von mir haben sich in diese Rechnung getheilt. In Rücksicht der Pallas finden Sie noch das Nähere in Nr. 8 und 130 der Göttingischen Gelehrten Anzeigen [S. 327 d. B] angeführt; Hr. \textsc{Nicolai} hat unter meiner Aufsicht die Störung der Pallas durch Jupiter jetzt noch ein Jahr weiter fortgesetzt, und ist jetzt beschäftigt, die Ephemeride für 1813 zu berechnen. Das Nähere in Betreff der Juno steht in Nr. 92 unserer gel. Anz. [Seite 325 d. B.] Die Elemente der Vesta sind erst vorläufig und werden noch einer kleinen Verbesserung bedürfen. Inzwischen setze ich Ihnen die hiesigen am Mauerquadranten von mir gemachten Beobachtungen her.
\Needspace{9\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 Mai 20 & $12^{\mathrm u}\,27^{\mathrm m}\,45^{\prime\prime}1$ M.\,Z. & $244^{\circ}\,42^{\prime}\,0^{\prime\prime}9$ & $-12^{\circ}\,28^{\prime}\,10^{\prime\prime}1$ \\
\phantom{1811 Mai }24 & $12\;\;8\;\;3.4$ & $243\;\;42\;\;26.1$ & $-12\;\;30\;\;1.8$ \\
\phantom{1811 Mai }25 & $12\;\;3\;\;7.6$ & $243\;\;27\;\;25.3$ & $-12\;\;30\;\;47.8$ \\
\phantom{1811 Mai }29 & $11\;\;43\;\;22.9$ & $242\;\;27\;\;0.7$ & $-12\;\;35$ \\
\phantom{1811 Mai }30 & $11\;\;38\;\;27.3$ & $242\;\;12\;\;3.0$ & $-12\;\;35\;\;52.8$ \\
\end{tabular}
\end{center}

\par\indent Ich habe aus diesen Beobachtungen, welche ich alle für gut halte, die Opposition folgendermassen abgeleitet: 1811 Mai 15. $12^{\mathrm u}\,44^{\mathrm m}\,30^{\mathrm s}$ M.\,Z. in Göttingen, $243^{\circ}\,48^{\prime}\,43^{\prime\prime}9$ wahre Länge, $8^{\circ}\,33^{\prime}\,59^{\prime\prime}5$ geocentr. nordl. Breite. Was die Veränderungen betrifft, welche Hr. Dr. \textsc{Triesnecker} an meinen Resultaten einiger Ceresoppositionen nach dem Jahrbuche von 1813 anbringen zu müssen geglaubt hat, so bemerke ich

\par\indent 1) Dass ich in der Berechnung der Opposition für 1807 aus den Mailänder Beobachtungen, so weit ich solche bisher nachgesehen, keine Fehler gefunden habe, sondern bei meinem Resultate 3. Mai $8^{\mathrm u}\,42^{\mathrm m}\,28^{\mathrm s}$ Par Z. und $222^{\circ}\,14^{\prime}\,9^{\prime\prime}1$ Länge bleiben muss; inzwischen will ich die ganze Rechnung nochmals wiederholen, sobald ich dazu kommen kann, die Elemente nach den beiden Oppositionen von 1809 und 1811 (die noch nicht benutzt sind), zu berechnen.

\par\indent 2) Die Conjectur des Hrn. Dr. \textsc{Triesnecker}, bei der Opposition von 1808 die geoc. Breite $12^{\circ}\,43^{\prime}\,44^{\prime\prime}8$ in $12^{\circ}\,45^{\prime}\,44^{\prime\prime}8$ zu verwandeln, ist durchaus unstatthaft und eben so muss die Länge der Knotenlinie nothwendig $80^{\circ}\,53^{\prime}\,23^{\prime\prime}$ bleiben, und keinesweges um $5^{\prime}$ grösser angenommen werden. Hr. Tr. ist zu seiner Conjectur lediglich dadurch veranlasst worden, dass die Elemente mit meinen Perturbationstafeln sonst nicht so gut mit der Breite stimmen, aber ich wundere mich sehr, dass er hierbei übersehen hat, was ich doch ausdrücklich bemerkt habe, dass bei Berechnung der Breiten nicht meine alten Tafeln, sondern die späterhin von mir entwickelten vollständigen Störungsgleichungen angewandt sind, welche bisher noch nicht gedruckt wurden, und die ich deshalb Ihnen, so wie sie im Jahre 1805 berechnet sind, hier mittheile.
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{338}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 333}}\par\nobreak\medskip
\begin{center}\emph{Störungen der Breite der Ceres durch Jupiter.}

($\Jupiter$ mittl. Länge des $\Jupiter$, $\CeresReversed$ mittl. Länge der $\CeresReversed$)
\end{center}
\[
\setlength{\arraycolsep}{7pt}
\begin{array}{@{}l|l@{}}
\begin{array}[t]{@{}l@{}}
-9^{\prime\prime}65\,\sin(\Jupiter-74^{\circ}\,13^{\prime})\\
-14.17\,\sin(\CeresReversed-2\Jupiter+78^{\circ}\,35^{\prime})\\
+27.47\,\sin(2\CeresReversed-3\Jupiter+78\;35)\\
-4.62\,\sin(3\CeresReversed-4\Jupiter+78\;35)\\
+5.51\,\sin(2\CeresReversed-\Jupiter-78\;35)\\
+0.99\,\sin(3\CeresReversed-2\Jupiter-78\;35)\\
+1.91
\end{array}
&
\begin{array}[t]{@{}l@{}}
+8.61\,\sin(\CeresReversed-\Jupiter+95\;26)\\
-10.31\,\sin(2\CeresReversed-2\Jupiter+94\;10)\\
-6^{\prime\prime}16\,\sin(3\CeresReversed-3\Jupiter+112^{\circ}\,26^{\prime})\\
-13.69\,\sin(2\Jupiter-57^{\circ}\,21^{\prime})\\
-6.77\,\sin(3\Jupiter-\CeresReversed-61\;25)\\
+4.30\,\sin(2\CeresReversed-4\Jupiter+72\;24)\\
-22.51\,\sin(3\CeresReversed-5\Jupiter+70\;27)\\
+1.65\,\sin(3\Jupiter-56^{\circ}\,9^{\prime})
\end{array}
\end{array}
\]
\par\indent Die sechs ersten Gleichungen sind die alten, aber verbessert, hingegen die neun übrigen, die Eine Minute betragen können, sind ganz neu hinzugekommen, und es ist daher nicht zu verwundern, dass bei Zuziehung aller die Lage des Knotens eine Veränderung von $5^{\prime}$ erlitt. — Diese 15 Breitengleichungen sind noch zu ertragen, aber bei der Pallas habe ich über 40, die über $1^{\prime\prime}$ gehen.\par
\indent Den Cometen haben wir am 22. Aug. zuerst wiedergesehn, allein erst heute früh hat Prof. \textsc{Harding} einige Abstände desselben von Fixsternen gemessen, welche aber noch nicht reducirt sind.

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-338-lower}{}\label{native-338-lower}
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.79}{Astronomisches Jahrbuch für 1814. Seite 254..256. Berlin 1811.}

\begin{flushright}Göttingen den 10. September 1811.\end{flushright}
\par\indent Den Cometen haben wir hier zuerst den 22. August in der Abenddämmerung gesehen, allein die von der Stadt begrenzte Aussicht unserer Sternwarte erlaubte erst im September Beobachtungen zu machen. Ich habe mich dazu der Abstände von Fixsternen bedient, die sich mit dem Sextanten vom Stativ sehr gut beobachten lassen. Alle bisher gemachten Beobachtungen haben noch nicht reducirt werden können; ich kann heute blos erst folgende drei mittheilen, denen Abstände von $\alpha$ Lyrae und $\alpha$ Aurigae zum Grunde liegen.
\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|c|c|c}
1811 & Mittlere Zeit & Gerade Aufst. & Nördl. Abw.\\
\hline
Septbr. 4 & $8^{\mathrm u}\,28^{\mathrm m}\,47^{\mathrm s}$ & $158^{\circ}\,25^{\prime}\,24^{\prime\prime}$ & $39^{\circ}\,18^{\prime}\,2^{\prime\prime}$\\
6 & $8\;48\;38$ & $160\;23\;16$ & $40\;14\;16$\\
7 & $8\;57\;6$ & $161\;26\;10$ & $40\;41\;54$\\
\end{tabular}\end{center}

\par\indent Ich habe hienach und nach neuen Beobachtungen des Hrn. v. \textsc{Zach} meine vorläufigen parabolischen Elemente, die im 130. Stück uns. gel. Anz. [S. 327 d. B.] abgedruckt sind, folgendermassen verbessert.
\Needspace{11\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch das Perihelium 1811 Sept. 12\\
\quad $5^{\mathrm u}\,21^{\mathrm m}\,15^{\mathrm s}$ Mittl. Zeit in Göttingen\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Logarithm. des kleinsten Abstandes & .\;.\;.\;.\;.\;.\;.\;.\;. & $0.017060$\\
Länge des Perihels & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $75^{\circ}\,17^{\prime}\,34^{\prime\prime}$\\
Länge des aufsteigenden Knoten & .\;.\;.\;.\;.\;.\;.\;.\;.\;. & $140\;24\;13$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;7\;17$\\
\end{tabular}\end{center}
\noindent Bewegung rückläufig.

\GaussVIGathering{VI.}{59}
\clearpage
\endgroup
\GaussNewcommand{\ObservedNumeratorMark}{\hbox{\vrule width0pt height2.291667bp depth0pt\pdfliteral{q 0 g 1.208333 0.833333 m 1.083333 0.833333 l 1.041667 1.000000 l 0.708333 1.000000 l 0.708333 0.875000 l 0.541667 0.833333 l 0.541667 0.708333 l 0.375000 0.666667 l 0.333333 0.500000 l 0.000000 0.500000 l 0.000000 0.000000 l 0.500000 0.000000 l 0.541667 0.166667 l 0.875000 0.166667 l 0.875000 0.291667 l 1.041667 0.333333 l 1.041667 0.500000 l 1.208333 0.541667 l h 0.000000 2.083333 m 0.000000 1.958333 l 0.125000 1.958333 l 0.166667 1.791667 l 1.041667 1.791667 l 1.083333 1.583333 l 1.375000 1.583333 l 1.375000 2.083333 l 1.208333 2.125000 l 1.208333 2.291667 l 0.166667 2.291667 l 0.166667 2.125000 l h f* Q}\kern1.375000bp}}

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{339}%
\makebox[12mm][l]{{\large\bfseries 334}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Ich habe hienach den geocentrischen Lauf auf 4 Monate vorausberechnet, wie folgt:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rr|c|c|c|c}
\multicolumn{2}{c|}{Göttinger Zeit} & \shortstack{Gerade\\Aufsteig.} & \shortstack{Nördliche\\Abweich.} & \shortstack{Log. der Dist.\\von der Erde} & \shortstack{Licht-\\stärke.}\\
\hline
1811 Sept. 12 & $5^{\mathrm u}$ & $166^{\circ}\,54^{\prime}$ & $42^{\circ}\,58^{\prime}$ & $0.2079$ & $0.355$\\
17 & $5$ & $173\;46$ & $45\;15$ & $0.1836$ & $0.394$\\
22 & $6$ & $182\;2$ & $47\;17$ & $0.1594$ & $0.432$\\
Octob. 2 & $7$ & $203\;24$ & $49\;34$ & $0.1160$ & $0.490$\\
12 & $8$ & $228\;45$ & $47\;15$ & $0.0911$ & $0.492$\\
22 & $9$ & $251\;23$ & $39\;56$ & $0.0963$ & $0.421$\\
Nov. 1 & $10$ & $267\;58$ & $30\;32$ & $0.1312$ & $0.310$\\
11 & $11$ & $279\;38$ & $22\;18$ & $0.1851$ & $0.208$\\
21 & $12$ & $288\;13$ & $14\;55$ & $0.2415$ & $0.138$\\
Dec. 1 & $13$ & $294\;54$ & $9\;42$ & $0.2976$ & $0.093$\\
11 & $14$ & $300\;24$ & $5\;49$ & $0.3487$ & $0.064$\\
21 & $15$ & $303\;22$ & $3\;0$ & $0.3848$ & $0.048$\\
\end{tabular}\end{center}

\par\indent Von der Mondfinsterniss am 2. Sept. kam hier wegen sehr ungünstigen Wetters nicht viel zu Gesicht, aber die während derselben eingetretene Bedeckung von $\lambda$ \emph{Aquarii} (im Jahrbuch etwa 1 Stunde zu früh angegeben) wurde sehr gut beobachtet. Ein- und Austritt geschahen am verfinsterten, aber doch noch sichtbaren Mondrande, und letzterer konnte um so besser beobachtet werden, da einer meiner Zuhörer diese Bedeckung voraus berechnet hatte, und wir also darauf vorbereitet waren.

\par\indent Eintritt $\lambda$ Aquarii Mittl. Zeit $10^{\mathrm u}\,16^{\mathrm m}\,17^{\mathrm s}4$. Austritt $10^{\mathrm u}\,51^{\mathrm m}\,40^{\mathrm s}5$.

\par\indent Noch füge ich Ihrem Wunsche zufolge einen kleinen Zusatz zu meiner Theoria motus corporum coelestium bei.
\Needspace{16\baselineskip}\begin{center}\emph{Zusatz zu Art. 90 und 100 der Theoria motus corporum coelestium, vom Verfasser.}\end{center}
\par\indent Zur Auflösung der wichtigen Aufgabe, aus zweien Radiis vectoribus und dem eingeschlossenen Winkel die elliptischen oder hyperbolischen Elemente zu bestimmen, habe ich mich mit grossem Vortheil einer Hülfsgrösse $\xi$ bei der Ellipse, $\zeta$ bei der Hyperbel bedient, für welche ich jenem Werke eine Tafel angehängt habe. Berechnet ist diese Tafel nach einem dort angeführten continuirten Bruche, dessen vollständige Ableitung aber dort nicht gegeben ist, und zu dessen theoretischer Entwickelung, die mit andern Untersuchungen zusammenhängt, ich bisher noch nicht Gelegenheit gefunden habe. Es wird daher manchem lieb sein, hier einen andern Weg angezeigt zu finden, auf welchem man jene Hülfsgrösse eben so bequem hätte berechnen können.

\par\indent Wir haben (Art. 90)
\[
\xi=x-\frac{5}{6}+\frac{10}{9X}=\frac{xX-\dfrac{5}{6}X+\dfrac{10}{9}}{X}
\]
\par\indent Der Zähler dieses Bruchs verwandelt sich leicht, wenn man für $X$ die dort gegebene Reihe substituirt, in

\[
\begin{aligned}
&\frac{8}{105}xx\bigl(1+\frac{2\mathord{.}8}{9}x+\frac{3\mathord{.}8\mathord{.}10}{9\mathord{.}11}xx\\
&\qquad+\frac{4\mathord{.}8\mathord{.}10\mathord{.}12}{9\mathord{.}11\mathord{.}13}x^3+\frac{5\mathord{.}8\mathord{.}10\mathord{.}12\mathord{.}14}{9\mathord{.}11\mathord{.}13\mathord{.}15}x^4+\text{etc.}\bigr)
\end{aligned}
\]
\par\indent Setzt man also die Reihe
\[
1+\frac{2\mathord{.}8}{9}x+\frac{3\mathord{.}8\mathord{.}10}{9\mathord{.}11}xx+\text{etc.}=A
\]
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{340}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 335}}\par\nobreak\medskip
\noindent so wird
\[
xX-\frac{5}{6}X+\frac{10}{9}=\frac{8}{105}Axx
\]
\[
X=\frac{\dfrac{4}{3}\bigl(1-\dfrac{12}{175}Axx\bigr)}{1-\dfrac{6}{5}x}
\]
\[
\xi=\frac{\dfrac{\mathord{\raisebox{7bp}{\SourceUncertain{\ObservedNumeratorMark}{\text{unidentified raised mark}}}\,}2}{35}Axx\bigl(1-\dfrac{6}{5}x\bigr)}{1-\dfrac{12}{175}Axx}
\]
\noindent nach welcher Formel man $\xi$ immer bequem und sicher berechnen kann. Für $\zeta$ braucht man nur $-z$ statt $x$ zu setzen.

\par\indent Ich bemerke nur noch, dass man $A$ noch bequemer nach folgender Formel berechnen kann

\[
\begin{aligned}
A={}&(1-x)^{-\frac{3}{2}}\bigl(1+\frac{1\mathord{.}5}{2\mathord{.}9}x+\frac{1\mathord{.}3\mathord{.}5\mathord{.}7}{2\mathord{.}4\mathord{.}9\mathord{.}11}xx\\
&\qquad+\frac{1\mathord{.}3\mathord{.}5\mathord{.}5\mathord{.}7\mathord{.}9}{2\mathord{.}4\mathord{.}6\mathord{.}9\mathord{.}11\mathord{.}13}x^3+\text{etc.}\bigr)
\end{aligned}
\]
\noindent allein die Ableitung dieser Reihe aus der vorigen beruht auf Gründen, die hier nicht ausgeführt werden können.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-340-lower}{}\label{native-340-lower}
\begin{center}\large COMET.\end{center}
\begin{center}\parbox{.86\linewidth}{\centering\footnotesize\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXIV. S. 304..307. 1811 September.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent ---\;---\;--- Interessante Resultate der Beobachtung und der Rechnung theilte uns Herr Professor \textsc{Gauss} mit. Aus einigen seiner Briefe heben wir das hieher gehörige aus: ---\;---\;--- Göttingen am 8. Sept. „Den Cometen, welchen ich zuerst am 22. August gesehen habe, konnte ich, da die Aussicht auf der Sternwarte nach Norden durch die Stadt sehr beschränkt ist, erst am 3. September zum erstenmal beobachten. Ich habe versucht, seinen Ort durch Abstände mit dem Sextanten zu bestimmen, welches mit dem schönen Stativ, was sie uns durch den geschickten Mechanicus \textsc{Körner} in Weimar besorgt haben, eine sehr bequeme und wie es scheint auch verhältnissmässig sehr genaue Beobachtungsart ist. Die Beobachtungen vom 3. Sept. habe ich noch nicht reducirt, aber die Beobachtungen der folgenden Tage, wobei zur Vergleichung, immer $\alpha$ Aurigae und $\alpha$ Lyrae genommen wurden, habe ich mit aller Sorgfalt berechnet und folgende Resultate gefunden:
\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|c|c|c}
1811 & \shortstack{Mittlere Zeit\\in Göttingen} & AR. Comet. & \shortstack{Nördliche\\Abweichung}\\\hline
Septbr. 4 & $8^{\mathrm u}\,28^{\mathrm m}\,47^{\mathrm s}$ & $158^{\circ}\,25^{\prime}\,24^{\prime\prime}$ & $39^{\circ}\,18^{\prime}\,2^{\prime\prime}$\\
6 & $8\;48\;38$ & $160\;23\;16$ & $40\;14\;16$\\
7 & $8\;57\;6$ & $161\;26\;10$ & $40\;41\;54$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{341}%
\makebox[12mm][l]{{\large\bfseries 336}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Ich habe nach diesen und neun Beobachtungen des Herrn von \textsc{Zach} meine parabolischen Elemente\footnote{Monatl. Corresp. 1811 August-Heft S. 180. [S. 326 d. B.]} verbessert, und so die folgenden herausgebracht:
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Zeit der Sonnennähe 1811 Sept. 12\\
\quad $5^{\mathrm u}\,21^{\mathrm m}\,15^{\mathrm s}$ Mittlere Zeit in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Logarithm. des kleinsten Abstandes & .\;.\;.\;.\;.\;.\;.\;. & $0.017060$\\
Länge der Sonnennähe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $75^{\circ}\,17^{\prime}\,34^{\prime\prime}$\\
Länge des aufsteigenden Knoten & .\;.\;.\;.\;.\;.\;.\;.\;. & $140\;24\;13$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;7\;16$\\
\end{tabular}\end{center}

\par\indent Von Ellipticität der Bahn scheint jetzt noch keine sichere Spur zu sein. Ich habe mir bisher nur ein paarmal die Zeit genommen, den Cometen mit einem grossen Telescope zu betrachten; am 7. Sept. war die Form des Schweifes sehr merkwürdig. Er bog sich in zwei Aeste vom Cometen ab, aber diese beiden Aeste gingen nicht vom Cometen selbst aus, sondern hingen in einer kleinen Entfernung von diesem, durch einen dunkeln Zwischenraum getrennt, zusammen, so dass sie den Comet wie eine Parabel ihren Brennpunkt einschlossen. Gewiss ist dieser Comet in mehr als einer Rücksicht einer der merkwürdigsten, die jemals beobachtet sind. Von einem eigentlichen Kern im Cometen, konnte ich eben so wenig, als Herr Prof. \textsc{Harding} eine Spur wahrnehmen.“ ---\quad Göttingen am 16. Sept. Ich werde nun, da Sie den Cometen im Meridian beobachten, meine Beobachtungen heute Abend schliessen. Hier was ich seit meinem letzten Brief erhielt:
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|c|c|c}
 & \shortstack{Mittlere Zeit\\in Göttingen} & AR. Cometae & \shortstack{Nördliche\\Declination}\\\hline
Sept. 9 & $8^{\mathrm u}\,37^{\mathrm m}\,53^{\mathrm s}$ & $163^{\circ}\,35^{\prime}\,5^{\prime\prime}$ & $41^{\circ}\,39^{\prime}\,13^{\prime\prime}$\\
14 & $8\;45\;5$ & $169\;44\;58$ & .\quad.\quad.\quad.\\
15 & $7\;39\;57$ & $171\;3\;58$ & $44\;24\;57$\\
16 & $7\;57\;16$ & $172\;31\;4$ & $44\;51\;23$\\
\end{tabular}\end{center}

\Needspace{24\baselineskip}\par\indent Für den Lauf des Cometen bis Ende December habe ich nach meinen verbesserten Elementen folgende Ephemeride berechnet:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rr|c|c|c|c}
\multicolumn{2}{c|}{\shortstack{Mittlere Zeit\\in Göttingen}} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nördliche\\Abweichung} & \shortstack{Log. d. Entf.\\des Cometen\\von der Erde} & \shortstack{Licht-\\stärke}\\\hline
1811 Sept. 12 & $5^{\mathrm u}$ & $166^{\circ}\,54^{\prime}$ & $42^{\circ}\,58^{\prime}$ & $0.2079$ & $0.355$\\
17 & $0$ & $173\;46$ & $45\;15$ & $0.1836$ & $0.394$\\
22 & $6$ & $182\;2$ & $47\;17$ & $0.1594$ & $0.432$\\
.27 & $6$ & $192\;19$ & $48\;48$ & $0.1366$ & $0.465$\\
Oct. 2 & $7$ & $203\;24$ & $49\;34$ & $0.1160$ & $0.490$\\
7 & $7$ & $215\;58$ & $49\;7$ & $0.1004$ & $0.501$\\
12 & $8$ & $228\;45$ & $47\;16$ & $0.0911$ & $0.492$\\
22 & $9$ & $251\;23$ & $39\;46$ & $0.0963$ & $0.421$\\
Nov. 1 & $10$ & $267\;58$ & $30\;32$ & $0.1312$ & $0.310$\\
11 & $11$ & $279\;38$ & $22\;18$ & $0.1851$ & $0.208$\\
21 & $12$ & $288\;13$ & $14\;55$ & $0.2415$ & $0.138$\\
Dec. 1 & $13$ & $294\;54$ & $9\;42$ & $0.2976$ & $0.093$\\
11 & $14$ & $300\;24$ & $5\;49$ & $0.3487$ & $0.064$\\
21 & $15$ & $305\;7$ & $2\;55$ & $0.3938$ & $0.046$\\
31 & $16$ & $309\;16$ & $0\;48$ & $0.4330$ & $0.034$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\par\indent Eine ganz flüchtige Vergleichung meiner Beobachtungen und der ersten \textsc{Olbers}schen mit meinen Elementen, hat mir folgende Resultate gegeben;
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{342}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 337}}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr|r|r}
 & & AR. & Decl.\\\hline
Aug. & 23 & $+127^{\prime\prime}$ & $+18^{\prime\prime}$\\
Sept. & 4 & $+30$ & $-9$\\
 & 6 & $+9$ & $-11$\\
 & 7 & $-54$ & $+20$\\
 & 9 & $-65$ & $-64$\\
 & 14 & $-140$ & .\;.\;.\;.\\
 & 15 & $-195$ & $-76$\\
\end{tabular}\end{center}

\par\indent Ist der hier sich zeigende schnell anwachsende Unterschied in AR. gegründet, so wäre ich geneigt, dies schon als eine Spur von Ellipticität der Bahn zu betrachten.“

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-342-lower}{}\label{native-342-lower}
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.87}{Göttingische gelehrte Anzeigen. Stück 151. Seite 1497..1499. 1811 Sept. 21.}

\par\indent Der grosse diesjährige Comet, dessen Wiedererscheinen wir im 130. Stück unserer Gel. Anz. [S. 327 d. B.] im Voraus angekündigt hatten, wurde hier von unsern Astronomen zum ersten Male den 22. August tief in der Abenddämmerung gesehen, aber eigentliche Beobachtungen konnten erst später angestellt werden, da die Aussicht von der Sternwarte auf der Nordseite durch die Gebäude der Stadt zu sehr beschränkt ist. Es wurden Distanzen des Cometen von Fixsternen gemessen, welche Methode bei diesem hellen Cometen sehr wohl anwendbar ist, und besonders wenn die Beobachtungen vom Stativ gemacht werden, viele Genauigkeit gibt. Bis jetzt (10. September) sind indess von den auf diese Weise angestellten Beobachtungen nur erst folgende des Hrn. Prof. \textsc{Gauss} vollständig reducirt:

\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c}
\multicolumn{2}{c|}{1811} & Mittlere Zeit & ger. Aufsteigung & Nordl. Abweich. \\\hline
Sept. & 4 & $8^{\mathrm u}\,28^{\mathrm m}\,47^{\mathrm s}$ & $158^{\circ}\;25^{\prime}\;24^{\prime\prime}$ & $39^{\circ}\;18^{\prime}\;2^{\prime\prime}$ \\
 & 6 & $8\;\;48\;\;38$ & $160\;\;\;23\;\;\;16$ & $40\;\;\;14\;\;\;16$ \\
 & 7 & $8\;\;57\;\;\;6$ & $161\;\;\;26\;\;\;10$ & $40\;\;\;41\;\;\;54$ \\
\end{tabular}
\end{center}

\par\indent Hr. Prof. \textsc{Gauss} hat nach diesen Beobachtungen seine vorläufigen, am angef. O. mitgetheilten, parabolischen Elemente verbessert und folgende Resultate gefunden:

\Needspace{13\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch die Sonnennähe 1811 Sept. 12.\\
\quad $5^{\mathrm u}\,21^{\mathrm m}\,15^{\mathrm s}$ m. Z. in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Länge der Sonnennähe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $75^{\circ}\,17^{\prime}\,34^{\prime\prime}$\\
Kleinster Abstand von der Sonne & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $1.04006$\\
Länge des aufsteigenden Knoten & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $140^{\circ}\,24^{\prime}\,13^{\prime\prime}$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;7\;16$\\
\end{tabular}\end{center}
\noindent Bewegung \emph{rückläufig}.

\par\indent Von einer Ellipticität der Bahn ist bisher noch keine Spur zu erkennen.

\par\indent Um den Lauf des Cometen während der nächsten Monate desto besser übersehen zu können, hat Hr. Prof. \textsc{Gauss} nach obigen verbesserten Elementen eine kleine Ephemeride berechnet, woraus erhellt, dass der Comet den 15. October der Erde am nächsten kömmt, aber dann noch fast um den vierten Theil weiter von ihr absteht, als die Sonne. Seine grösste Lichtstärke erreicht er, falls er überhaupt nur durch
\par
\GaussVIGathering{VI.}{60}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{343}%
\makebox[12mm][l]{{\large\bfseries 338}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent entlehntes Licht sichtbar ist, am 7. October, und er ist dann etwa funfzehn Mal so hell, als er am 11. April war. Den 3. October kommt der Comet dem Stern $\eta$ im grossen Bär, und den 3. December dem Stern $\alpha$ im Adler bis auf weniger als Einen Grad nahe.

\Needspace{15\baselineskip}\begin{center}
Lauf des Cometen während der letzten Monate dieses Jahres:\par
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c|c}
\multicolumn{2}{c|}{1811} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung} & \shortstack{Abstand\\v. d. Erde} & \shortstack{Licht-\\stärke} \\\hline
Sept. & 12\ $5^{\mathrm u}$ & $166^{\circ}\;54^{\prime}$ & $42^{\circ}\;58^{\prime}$ & 1.614 & 0.355 \\
 & 22\ $6$ & $182\;\;\;2$ & $47\;\;\;17$ & 1.443 & 0.432 \\
Octob. & 2\ $7$ & $203\;\;\;24$ & $49\;\;\;34$ & 1.306 & 0.490 \\
 & 12\ $8$ & $228\;\;\;45$ & $47\;\;\;16$ & 1.233 & 0.492 \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}\begin{center}
Lauf des Cometen während der letzten Monate dieses Jahres:\par
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c|c}
\multicolumn{2}{c|}{1811} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung} & \shortstack{Abstand\\v. d. Erde} & \shortstack{Licht-\\stärke} \\\hline
Octob. & 22\ $0^{\mathrm u}$ & $251^{\circ}\;23^{\prime}$ & $39^{\circ}\;56^{\prime}$ & 1.248 & 0.421 \\
Nov. & 1\ $10$ & $267\;\;\;58$ & $30\;\;\;32$ & 1.353 & 0.310 \\
 & 11\ $11$ & $279\;\;\;38$ & $22\;\;\;18$ & 1.531 & 0.208 \\
 & 21\ $12$ & $288\;\;\;13$ & $14\;\;\;55$ & 1.744 & 0.138 \\
Dec. & 1\ $13$ & $294\;\;\;54$ & $9\;\;\;42$ & 1.984 & 0.093 \\
 & 11\ $14$ & $300\;\;\;24$ & $5\;\;\;49$ & 2.232 & 0.064 \\
 & 21\ $15$ & $303\;\;\;22$ & $3\;\;\;0$ & 2.426 & 0.048 \\
\end{tabular}
\end{center}

{\rightskip=0pt plus 1em\par\indent Sonderbar ist die Form des \emph{Schweifes}, der sich um den Cometen herumbiegt, ohne mit ihm selbst zusammen zu hängen, und in zwei gegen einander geneigte Aeste ausläuft. Von einem eigentlichen \emph{Kerne} ist übrigens in dem Cometen gar keine Spur zu sehen.\par}

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-343-lower}{}\label{native-343-lower}
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.82}{Monatliche Correspondenz. Band XXIV. S. 406..411. 1811 October.}

\par\indent Die im vorigen Heft geäusserte Hoffnung, dass wir im Stande sein würden, in diesem Stück etwas bestimmtes über die Umlaufszeit des Cometen unsern Lesern mittheilen zu können, ist unerfüllt geblieben. So wahrscheinlich es anfangs war, dass die immer zunehmende starke Abweichung der Beobachtungen von den parabolischen Elementen, in einer reellen Abweichung der Bahn von der Parabel begründet sei, so zeigte es sich doch späterhin, dass eine kleine Correction jener völlig hinreichend war, um eine befriedigende Übereinstimmung beider zu erhalten. Da es nicht ohne Interesse ist zu sehen, wie durch die successiven Änderungen der Elemente, diese zu einer immer bessern Übereinstimmung mit dem Himmel gebracht werden, so fangen wir heute damit an, ein Tableau der Vergleichung sämmtlicher bis zum 11. October gemachten Beobachtungen mit den zum erstenmal verbesserten \textsc{Gauss}ischen Elementen (Mon. Corresp. Sept.-Heft S. 305) [S. 335 d. B.] darzulegen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{344}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 339}}\par\nobreak\medskip
\begin{center}
Vergleichung sämmtlicher Cometen-Beobachtungen mit \textsc{Gauss} parabolischen Elementen.\par
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.6pt}
\GaussNewcommand{\arraystretch}{1.05}
\\
\end{tabular}
\end{center}

\par\indent Herr Professor \textsc{Gauss}, der uns in den letzten Tagen des Septembers und Anfang October das grosse Vergnügen gewährte, einen 14tägigen Aufenthalt auf der hiesigen Sternwarte zu machen, war sehr geneigt, in diesen Abweichungen die Spur einer elliptischen oder hyperbolischen Laufbahn zu sehen, und fing schon hier einige auf deren Bestimmung Bezug habende Rechnungen an, ohne jedoch zu einem bestimmten Resultat darüber zu gelangen. Allein schon am zweiten Tage nach seiner Rückkunft in Göttingen, theilte er uns seine erhaltenen interessanten Resultate mit, die wir hier mit dessen eigenen Worten folgen lassen: „d. d. Göttingen, am 14. October. Meine letzten Rechnungen über den Cometen habe ich sofort nachgesehen, und wie ich voraus vermuthete, bald einen Schreibfehler von 10 Minuten darinnen entdeckt, nach dessen Verbesserung das Resultat ganz anders und zwar dahin ausgefallen ist,

\begin{center}
\emph{dass von einer Ellipticität der Bahn noch gar keine sichere Spur zu bemerken ist.}
\end{center}

\noindent Meine verbesserten parabolischen Elemente sind folgende:

\Needspace{12\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch das Perihel 1811 Sept. 12\\
\quad $5^{\mathrm u}\,32^{\mathrm m}\,46^{\mathrm s}$ M. Z. in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Länge des Perihels & .\;.\;.\;.\;.\;.\;. & $75^{\circ}\,4^{\prime}\,43^{\prime\prime}$\\
Log. des Abstandes im Perihel & .\;.\;. & $0.015530$\\
Länge des aufsteigenden Knoten & . & $140^{\circ}\,21^{\prime}\,40^{\prime\prime}$\\
Neigung der Bahn & .\;.\;.\;.\;.\;. & $73\;4\;18$\\
\end{tabular}\end{center}
\noindent Bewegung rückläufig

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{345}%
\makebox[12mm][l]{{\large\bfseries 340}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Die Constanten für die Coordinaten in Beziehung auf den Aequator finde ich so

\[
\begin{array}{ll}
x = \dfrac{\alpha.\sin(v+348^{\circ}\,50^{\prime}\,38^{\prime\prime})}{\cos\frac{1}{2}v} & \log \alpha = 9.91435 \\[2ex]
y = \dfrac{\varbeta.\sin(v+171^{\circ}\,56^{\prime}\,51^{\prime\prime})}{\cos\frac{1}{2}v} & \log \varbeta = 9.80148 \\[2ex]
z = \dfrac{\gamma.\sin(v+80^{\circ}\;0^{\prime}\;3^{\prime\prime})}{\cos\frac{1}{2}v} & \log \gamma = 0.01538 \\
\end{array}
\]

\par\indent Diese Elemente sind übrigens nur flüchtig berechnet und würden sich leicht den Beobachtungen noch besser anpassen lassen; ich hielt es aber nicht der Mühe werth, dies schon jetzt zu thun, da sie hinreichen, die Beobachtungen noch einige Zeit damit zu vergleichen, und die bis jetzt Statt findende Unmöglichkeit, etwas sicheres über die Ellipticität der Bahn zu sagen, zeigen. Ich glaube nicht, dass die Umlaufszeit, wenn die Bahn elliptisch ist, unter 1000 Jahr sein kann. Ich habe so eben diese Elemente mit Ihren und meinen Beobachtungen verglichen, wodurch das, was ich vorhin sagte bestätigt wird.

\Needspace{25\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c|c}
 & \multicolumn{4}{c}{Unterschied}\\
 & \multicolumn{2}{c|}{in gerader Aufst.} & \multicolumn{2}{c}{in Abweichung} \\
1811 & v. L. & G. & v. L. & G. \\\hline
Septemb. 4 & --- & $+5^{\prime\prime}$ & --- & $+23^{\prime\prime}$ \\
6 & --- & $-7$ & --- & $+28$ \\
7 & --- & $-58$ & --- & $+61$ \\
9 & --- & $-38$ & --- & $-18$ \\
10 & $-69^{\prime\prime}$ & & $+26^{\prime\prime}$ & \\
11 & $-70$ & & $+39$ & \\
14 & $-12$ & $-9$ & $+26$ & \\
15 & $+5$ & $-17$ & $+7$ & $-18$ \\
16 & $-37$ & $-36$ & $+10$ & $+35$ \\
17 & $-43$ & & $+33$ & \\
18 & $+4$ & & $+16$ & \\
19 & $-27$ & & $+1$ & \\
26 & $-47$ & & $+63$ & \\
30 & --- & $-50$ & $+76$ & \\
October 2 & --- & $-29$ & & $+19$ \\
\end{tabular}
\end{center}

\par\indent Die Elemente geben also --- wie es scheint während der ganzen Zeit dieser Beobachtungen --- die Rectascensionen etwa eine halbe Minute zu klein. Die Declinationen ungefähr eben so viel zu gross, welcher Unterschied sich leicht wegschaffen liesse, ohne die Parabel zu verlassen und ohne die Übereinstimmung mit den von \textsc{Zach}schen Beobachtungen zu verschlechtern. \textsc{Olbers} hat mir in einem hier vorgefundenen Briefe von seiner sinnreichen Hypothese über den Cometen-Schweif eine kurze Nachricht gegeben. Er nimmt einen Stoff an, welcher vom Cometen erzeugt, von diesem und von der Sonne abgestossen, sich da anhäuft, wo beide Repulsionskräfte eine Art von Gleichgewicht halten, und sich in eine Art von hohler parabolischer Conoide formirt. \textsc{Olbers} wird Ihnen darüber ausführlicher schreiben.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{346}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 341}}\par\nobreak\medskip
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.83}{Monatliche Correspondenz. Band XXIV. S. 507..517. 1811 November.}

\begin{flushright}Göttingen den 15. November.\end{flushright}
\par\indent Nach dem was \textsc{Pingré} von europäischen und chinesischen Beobachtungen des Cometen von 1301 anführt, \emph{kann dieser mit dem gegenwärtigen nicht identisch sein.} Denn es ist unmöglich, dass letzterer am 16. Sept. unter einer Länge von 110$^{\circ}$ und eben so unmöglich, dass er am 30. Sept. unter einer Länge von 231$^{\circ}$ und \emph{nur} 26$^{\circ}$ nördl. Breite erschienen wäre.

\par\indent Theils ungünstiges Wetter, theils andere Geschäfte, haben mir seit meinem letzten Brief nur eine Beobachtung des Cometen erlaubt, die ich Ihnen hier mittheile:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\par\indent Ich habe diese Beobachtungen mit meinen letzten parabolischen Elementen verglichen, so wie Herr \textsc{Nicolai} die letzten \textsc{Olbers}schen und Seeberger Beobachtungen. Folgendes sind die Resultate:

\begin{center}
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.05}%
\end{center}

\Needspace{19\baselineskip}\par\indent Doctor \textsc{Olbers} hat mir die ersten Beobachtungen des Herrn \textsc{Flaugergues} mitgetheilt, denen ich Herrn \textsc{Nicolai}s Berechnung der Unterschiede von den Elementen beifüge

\Needspace{15\baselineskip}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\GaussVIGathering{VI.}{61}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{347}%
\makebox[12mm][l]{{\large\bfseries 342}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Herrn \textsc{Flaugergues} erste Beobachtung war in frühern Nachrichten in AR. um $10^{\prime}$ grösser angegeben, und dann wäre der Unterschied nur $259^{\prime\prime}$. Ich enthalte mich noch über die grossen Differenzen zu urtheilen, bis ich einmal Zeit gewinne, selbst wieder über den Cometen Rechnungen anzustellen, wozu ich jetzt noch nicht kommen kann.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-347-lower}{}\label{native-347-lower}
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.90}{Göttingische gelehrte Anzeigen. Stück 201. Seite 2001..2004. 1811 Decemb. 19.}

\par\indent Im 151 Stück dieser Blätten [S. 337 d. B.] haben wir die ersten hiesigen Beobachtungen des grossen diesjährigen Cometen, nebst den ersten verbesserten parabolischen Elementen, angezeigt. Letztere waren nur als vorläufige angegeben; sie fingen bald an, sich einige Minuten von den Beobachtungen zu entfernen, und zu Anfang October war dieser Unterschied bereits auf einen Viertelsgrad angewachsen. Eine leichte Verbesserung der parabolischen Elemente reichte indessen hin, diesen Fehler wegzuschaffen: diese zweiten verbesserten Elemente sind im Octoberheft der Monatl. Correspondenz [S. 338 d. B.] bekannt gemacht. Anfangs November war der Fehler dieser Elemente, bei deren Berechnung nur einige einzelne Beobachtungen zum Grunde gelegen hatten, wieder auf einige Minuten angewachsen: und Hr. Prof. \textsc{Gauss} hielt es daher für interessant, zu untersuchen, in wie fern man dies schon als einen Beweis von Ellipticität der Bahn ansehen könne. Er liess die hierzu nöthigen Rechnungen unter seiner Aufsicht von Hrn. \textsc{Nicolai} ausführen, von dessen ausgezeichneter Geschicklichkeit und Sorgfalt im astronomischen Calcul wir schon früher in diesen Blättern Proben mitgetheilt haben. Es wurden der grösste Theil der sämmtlichen Beobachtungen des Hrn. von \textsc{Zach}, in der ersten Periode der Sichtbarkeit des Cometen, und eine grosse Anzahl neuerer Beobachtungen, die bis zum 6. November reichten, zum Grunde gelegt, und aus deren Vergleichung mit den letzten Elementen des Hrn. Prof. \textsc{Gauss} vier Normalörter abgeleitet. Das Resultat war, dass mit Hülfe einer nur sehr kleinen Correction der letztern Elemente, die neuern Beobachtungen sich genau darstellen liessen, während bei den ältern Beobachtungen nur kleine Differenzen zurück blieben, nemlich $16^{\prime\prime}$ in der Länge, und $28^{\prime\prime}$ in der Breite bei dem ersten Normalorte vom 16. April, und $51^{\prime\prime}$ in Länge, und $120^{\prime\prime}$ in der Breite den 18. Mai bei dem zweiten. Obgleich nicht anzunehmen ist, dass der letztere Normalort, das Mittel aus einer grossen Anzahl freilich nicht sehr genauer Beobachtungen, wirklich ganz mit einem so grossen Fehler behaftet sei, so ist derselbe doch noch zu klein, um bei der Ungewissheit, ein wie grosser Theil davon noch auf Rechnung des Normalorts selbst zu setzen sei, eine einigermassen zuverlässige Bestimmung der Ellipse gründen zu können. Daher hielt Hr. Prof. Gauss es für besser, dieses Geschäft noch zu verschieben, bis spätere Beobachtungen Etwas zu entscheiden in den Stand setzen. Auf alle Fälle ist die Umlaufszeit weit über 1000 Jahre. Die verbesserten parabolischen Elemente nach Hrn. \textsc{Nicolai}'s Rechnung sind folgende:

\Needspace{18\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch die Sonnennähe 1811. 12. Sept.\\
\quad $6^{\mathrm u}\;30^{\mathrm m}\;55^{\mathrm s}$ Mittl. Z. in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Logarithm. des kleinsten Abstandes &  & $0.0151048$\\
Länge der Sonnennähe & .\;.\;.\;.\;. & $75^{\circ}\;1^{\prime}\;44^{\prime\prime}3$\\
Länge des aufsteig. Knoten & .\;.\;. & $140\;21\;57.5$\\
\end{tabular}\end{center}
\noindent Beide siderisch ruhend, und von der Nachtgleiche des 12. September gezählt.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Neigung der Bahn & .\;.\;.\;.\;.\;.\;. & $73^{\circ}\;4^{\prime}\;30^{\prime\prime}9$\\
\end{tabular}\end{center}
\noindent Bewegung rückläufig.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{348}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 343}}\par\nobreak\medskip
\par\indent Zur Erleichterung der Beobachtungen im Januar des nächsten Jahres hat Hr. \textsc{Nicolai} noch folgende Ephemeride berechnet, welche wir ganz hiehersetzen, wenn gleich die Sichtbarkeit des Cometen früher aufhören wird. \mbox{--- --- ---}

\par\indent Vorstehendes war bereits zum Abdruck niedergeschrieben, als Hr. Prof. \textsc{Gauss} in einem Schreiben des Hrn. v. \textsc{Lindenau} die Nachricht erhielt, dass Hr. \textsc{Pons} in Marseille den 16. November noch einen neuen Cometen im Eridanus entdeckt habe. Folgende Beobachtungen des Hrn. von \textsc{Zach} zu Marseille waren dem Schreiben beigefügt:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1811 & \shortstack{Mittlere Zeit\\in Marseille} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Südliche\\Abweichung} \\ \hline
Novemb. 17 & $10^{\mathrm u}\;23^{\mathrm m}$ & $67^{\circ}.25^{\prime}$ & $25^{\circ}\,52^{\prime}$ \\
18 & $11\;\;11\;\;17^{\mathrm s}3$ & $67\;\;14\;\;39^{\prime\prime}8$ & $25\;\;24\;\;\;8^{\prime\prime}6$ \\
19 & $\;9\;\;59\;\;32.8$ & $67\;\;\;4\;\;59.6$ & $24\;\;54\;\;\;8.5$ \\
20 & $10\;\;\;8\;\;37.7$ & $.66\;\;56\;\;\;8.2$ & $24\;\;18\;\;\;9.2$ \\
21 & $10\;\;14\;\;45.5$ & $66\;\;46\;\;53.0$ & $23\;\;41\;\;47.8$ \\
\end{tabular}
\end{center}

\Needspace{22\baselineskip}\par\indent Gleich am Abend des 9. Decembers, wo diese Nachricht eingegangen war, begünstigte ein sehr heiterer Himmel die Aufsuchung des Cometen auf hiesiger Sternwarte. Hr. Prof. \textsc{Harding} nahm ihn auch sofort mit einem Cometensucher in der Nähe eines Sterns siebenter Grösse wahr, mit welchem Hr. Prof. \textsc{Gauss} ihn mehrere Male am Kreismicrometer verglich. Die scheinbare Position des Sterns wurde aus der \emph{Histoire céleste} zu $64^{\circ}\,11^{\prime}\,23^{\prime\prime}1$ gerader Aufsteigung, $10^{\circ}\,22^{\prime}\,2^{\prime\prime}5$ südl. Abweichung bestimmt, woraus folgende Position des Cometen sich ergab:

\Needspace{9\baselineskip}
\begin{quote}\raggedright 1811 Dec. 9. $10^{\mathrm u}\;6^{\mathrm m}\;52^{\mathrm s}$ ger. Aufst. $63^{\circ}\;49^{\prime}\;41^{\prime\prime}4$, südliche Abweichung $10^{\circ}\;21^{\prime}\;55^{\prime\prime}5$\par\medskip Am 11. Dec. $10^{\mathrm u}\;34^{\mathrm m}\;1^{\mathrm s}$ M. Z. wurde gefunden: ger. Aufst. $63^{\circ}\;33^{\prime}\;20^{\prime\prime}5$, südl. Abw. $8^{\circ}\;39^{\prime}\;54^{\prime\prime}7$\end{quote}

\par\indent Dieser neue Comet ist übrigens bis jetzt sehr klein und lichtschwach, etwa so hell wie ein Stern achter Grösse; er scheint indess, da seine Bewegung sich beschleunigt, der Erde näher zu kommen; auch lässt er sich, weil er einen bestimmtern Mittelpunkt zeigt, als der grosse, am Kreismicrometer besser beobachten.

\par\indent Den 12. December.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-348-lower}{}\label{native-348-lower}
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.83}{Monatliche Correspondenz. Band XXIV. S. 595..598. 1811 December.}

\par\indent In Göttingen ward der Comet sogleich am 9. December, wo mein Brief dort einging, am Abend von den Herren \textsc{Gauss} und \textsc{Harding} aufgefunden. Am Kreismicrometer machte \textsc{Gauss} folgende Beobachtungen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
 & Mittlere Zeit & AR. Comet & Decl. Austr. \\
 & in Göttingen & & \\ \hline
Decemb. 9 & $10^{\mathrm u}\;\;6^{\mathrm m}\;52^{\mathrm s}$ & $63^{\circ}\;49^{\prime}\;41^{\prime\prime}4$ & $10^{\circ}\;21^{\prime}\;55^{\prime\prime}5$ \\
11 & $10\;\;34\;\;\;\;1$ & $63\;\;33\;\;18.0$ & $8\;\;39\;\;46.4$ \\
12 & $\;\;8\;\;\;\;5\;\;52$ & $63\;\;26\;\;25.3$ & $7\;\;54\;\;25.9$ \\
\end{tabular}
\end{center}

\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{349}%
\makebox[12mm][l]{{\large\bfseries 344}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent „Hier, schrieb uns \textsc{Gauss}, Göttingen, am 15. Dec. 1811, auch meine vorläufigen Elemente, die freilich nur als eine Annäherung anzusehen sind, aber doch zeigen, dass der Comet ein \emph{neuer} ist, und an Licht nicht mehr zunehmen wird.

\Needspace{16\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}
\noindent Bewegung rechtläufig

\par\indent „Der Comet kann noch \emph{sehr} lange sichtbar sein, wenn seine Lichtstärke es nicht hindert. Ich finde 1812 Januar 31 $10^{\mathrm u}$ AR $67\frac{1}{2}^{\circ}$ Decl. $25\frac{1}{2}^{\circ}$ Nördl. Lichtstärke 0.178.

\begin{center}
%
\end{center}

\Needspace{20\baselineskip}\par\indent Herr \textsc{Gerling}, der mit diesen Elementen alle seither bekannt gewordenen Beobachtungen verglich, fand folgende Resultate:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Um die künftigen Beobachtungen des Cometen zu erleichtern, berechnete Herr \textsc{Nicolai} nach obigen Elementen folgende Ephemeride:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Hiernach nimmt die Lichtstärke des Cometen schon wieder sehr merklich ab, und da der Mondschein nun eine Zeitlang seine Sichtbarkeit hindern wird, so bleibt es wohl noch zweifelhaft, ob es gelingen wird, noch eine Reihe guter Beobachtungen dieses Cometen zu erhalten. Allein die schöne Übereinstimmung mit allen Beobachtungen zeigt, dass schon jetzt sein Lauf durch obige Elemente sehr genähert bestimmt ist, so dass er bei einer dereinstigen Wiedererscheinung von unsern Nachkommen ohne Mühe wieder erkannt werden kann.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{350}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 345}}\par\nobreak\medskip
\begin{center}\large COMET.\end{center}
\begin{center}\parbox{.84\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXV. Seite 94..97. 1812. Januar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent [Der Inhalt dieser Briefe ist bis auf den letzten Absatz auch in dem Artikel vom 25. Januar 1812 der Gött. gel. Anz. wiedergegeben, nur steht hier Perihel Zeit .\;.\;.\;.\;. 1811 Nov. 11,392108 Merid. von Göttingen.]

\par\indent Die Bedeckung von $\lambda$ Aquarii hat Hr. \textsc{Wachter} neuerlich auch berechnet und folgende verbesserte Conjunctionszeiten gefunden:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc}
Göttingen & $10^{\text{u}}$ & $22^{\text{m}}$ & $29^{\text{s}}69$ \\
Mannheim & 10 & 16 & 38.01 \\
Cronach & 10 & 28 & 3.50 \\
\end{tabular}
\end{center}

\noindent Die beiden ersten stimmen gut mit Ihnen, aber bei der letzten ist ein Unterschied von 10 Secunden. Da er die Rechnung doppelt nach zwei verschiedenen Methoden geführt hat, so halten Sie es vielleicht der Mühe nicht unwerth, Ihre letzte Rechnung noch einmal nachzusehen.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-350-lower}{}\label{native-350-lower}
\begin{center}\large COMET.\end{center}
\begin{center}\parbox{.90\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 15. Seite 147..149. 1812. Januar 25.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Die seit länger als einem Monate ungewöhnlich ungünstige Witterung hat seit den ersten, in diesen Blättern (St. 201 von vor. J. [S. 342 d. B.]) angezeigten, Beobachtungen des \emph{neuen} Cometen nur noch drei Beobachtungen auf hiesiger Sternwarte verstattet, die wir zugleich mit den erstern, in der Reduction etwas verbessert, mittheilen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
 & \shortstack{Mittlere\\Zeit} & \shortstack{Gerade\\Aufsteig.} & Abweichung \\
\hline
1811 Decemb. 9 & $10^{\text{u}}6^{\text{m}}52^{\text{s}}$ & $63^{\circ}49^{\prime}41^{\prime\prime}4$ & $10^{\circ}21^{\prime}55^{\prime\prime}5$ S. \\
11 & $10\;\;34\;\;1$ & $63\;\;33\;\;18.0$ & $8\;\;39\;\;46.4$ \\
12 & $8\;\;5\;\;52$ & $63\;\;26\;\;25.3$ & $7\;\;54\;\;25.9$ \\
1812 Januar 3 & $7\;\;1\;\;30$ & $62\;\;37\;\;6.4$ & $9\;\;47\;\;14.7$ N. \\
4 & $6\;\;53\;\;59$ & $62\;\;40\;\;38.6$ & $10\;\;29\;\;57.8$ \\
\end{tabular}
\end{center}

\noindent Schon am 13. December hatte Hr. Prof. \textsc{Gauss} aus seinen ersten Beobachtungen und denen des Hrn. v. \textsc{Zach}, welche wir gleichfalls a.\,a.\,O. mitgetheilt haben, vorläufige parabolische Elemente berechnet, die im Westphälischen Moniteur Nr.\,301 und im Decemberheft der Monatl. Correspondenz abgedruckt sind. Natürlich konnten diese auf so dürftige Data gegründeten Elemente nur genäherte sein, welche indessen am 3. Jan. nur erst 8 Min. von der Beobachtung abwichen. Hr. Prof. \textsc{Gauss} übertrug nun, nachdem er seine Beobachtung vom 4. Jan. gemacht hatte, die Verbesserung der parabolischen Elemente Hrn. \textsc{Nicolai}, welcher diese Arbeit mit grösster Sorgfalt und dem besten Erfolge ausgeführt hat. Fol-
\par
\fancypagestyle{gaussVIGathering62}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{62}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering62}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{351}%
\makebox[12mm][l]{{\large\bfseries 346}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent gendes sind die verbesserten Elemente, welche dieser geschickte Rechner herausgebracht hat, und die gewiss nur noch unbedeutender Verbesserungen fähig sein werden.

\Needspace{15\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Zeit der Sonnennähe 1811 Nov. 11\\
\quad $9^{\mathrm u}\;24^{\mathrm m}\;38^{\mathrm s}$ Merid. von Göttingen.\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Abstand in der Sonnennähe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $1.589198$\\
Länge der Sonnennähe & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $47^{\circ}\;39^{\prime}\;36^{\prime\prime}1$\\
Länge des aufsteigenden Knoten & .\;.\;.\;.\;.\;.\;.\;.\;. & $92\;53\;44.2$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $31\;32\;38.7$\\
\end{tabular}\end{center}
\noindent Bewegung rechtläufig.

\par\indent Die Constanten, vermittelst welcher nach Hrn. Prof. \textsc{Gauss} Methode die Coordinaten des Cometen in Beziehung auf den Aequator berechnet werden, sind folgende:

\Needspace{13\baselineskip}
\[
\begin{aligned}
x\cos\tfrac{1}{2}\upsilon^2&=\alpha\sin(\upsilon+138^{\circ}\;9^{\prime}\;39^{\prime\prime}6)\\
y\cos\tfrac{1}{2}\upsilon^2&=\varbeta\sin(\upsilon+59\;53\;53.5)\\
z\cos\tfrac{1}{2}\upsilon^2&=\gamma\sin(\upsilon+355\;26\;5.4)\\
\log\alpha&=0.1319477\\
\log\varbeta&=0.1784770\\
\log\gamma&=9.9865984
\end{aligned}
\]

\Needspace{35\baselineskip}\par\indent Ausser den oben angeführten Beobachtungen sind Hrn. Prof. \textsc{Gauss} noch einige auf der Seeberger Sternwarte von Hrn. v. \textsc{Lindenau}, zu Bremen von Hrn. Dr. \textsc{Olbers}, und zu Paris von Hrn. \textsc{Burckhardt} angestellte mitgetheilt worden; letztere sind Meridianbeobachtungen. Mit diesen sämmtlichen Beobachtungen verglich Hr. \textsc{Nicolai} seine Elemente, und erhielt folgende schöne Uebereinstimmung, die kaum noch Etwas zu wünschen übrig lässt.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|l}
 & \multicolumn{2}{c|}{Unterschied} & \\
 & \shortstack{in gerader\\Aufsteigung} & \shortstack{in der\\Abweichung} & Beobachter \\
\hline
1811 Nov. 18 & $-12^{\prime\prime}4$ & $-138^{\prime\prime}4$ & v. Zach \\
19 & $+34.7$ & $+19.5$ & v. Zach \\
20 & $-11.9$ & $-5.5$ & v. Zach \\
21 & $-45.0$ & $+4.9$ & v. Zach \\
Dec. 8 & $+9.7$ & .\;.\;.\;. & v. Lindenau \\
9 & $+1.0$ & $-51.4$ & Olbers \\
9 & $+4.9$ & $+22.6$ & v. Lindenau \\
9 & $-5.0$ & $+3.4$ & Gauss \\
11 & $+2.9$ & $-32.7$ & Gauss \\
12 & $+8.5$ & $-27.6$ & Gauss \\
14 & $+23.5$ & $-34.4$ & Olbers \\
14 & $+18.9$ & $-6.7$ & Burckhardt \\
16 & $+28.7$ & $-18.1$ & Olbers \\
22 & $+20.8$ & $+2.4$ & Burckhardt \\
25 & $+25.1$ & $-3.1$ & Burckhardt \\
1812 Jan. 3 & $+2.7$ & $-21.1$ & Olbers \\
3 & $-5.5$ & $+12.9$ & Gauss \\
4 & $+2.8$ & $-12.7$ & Gauss \\
6 & $-35.6$ & $-1.5$ & Olbers \\
\end{tabular}
\end{center}

\par\indent Der Comet hat seit den ersten hiesigen Beobachtungen, wo seine Lichtstärke am grössten und etwa $= 0.7$ war, merklich an Licht abgenommen, doch liess er sich am 3. und 4. Januar noch eben so gut, wie vorher, beobachten. Er würde noch sehr lange sichtbar bleiben, wenn nicht zu befürchten \par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{352}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 347}}\par\nobreak\medskip
\noindent wäre, dass sein nun immer mehr abnehmendes Licht ihn wohl schon im Februar unsern Augen entziehen wird. Inzwischen werden die Beobachtungen sehr durch folgende Ephemeride erleichtert werden die gleichfalls von Hrn. \textsc{Nicolai} berechnet ist, und welcher zufolge der Comet, nachdem er bereits mitten durch die Hyaden gegangen ist, aus dem Stier in den Fuhrmann treten und dort wahrscheinlich unsichtbar werden wird.

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-352-lower}{}\label{native-352-lower}
\begin{center}\large COMET.\end{center}
\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXV. Seite 206..207. 1812. Februar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}Göttingen, den 1. März.\end{flushright}
\par\indent Das schlechte Wetter und der Mondschein haben mir seit dem vierten Januar nur eine Beobachtung des Cometen möglich gemacht, bei welcher noch dazu die Declination zweifelhaft ist: ich habe jetzt nur noch schwache Hoffnung, ihn in diesen Tagen noch einmal zu beobachten, da das Wetter fortdauernd ganz ungünstig ist, und der Comet schon sehr schwach geworden sein muss.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\begin{tabular}{l|c|c}
 & AR. & Decl. \\
\hline
1812 Febr. 2 \quad $11^{\mathrm{u}}51^{\mathrm{m}}52^{\mathrm{s}}$ M.\,Z. & $68^{\circ}9^{\prime}17^{\prime\prime}9$ & $26^{\circ}1^{\prime}34^{\prime\prime}$ N. \\
\end{tabular}
\end{center}

\Needspace{24\baselineskip}\par\indent Sternbedeckungen kann ich folgende mittheilen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{1.8pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrrllll}
1812 Febr. 1 & $12^{\mathrm u}$ & $21^{\mathrm m}$ & $26^{\mathrm s}7$ & M.\,Z. & Eintritt & $\eta$ Virginis & Gauss\\
19 & $7$ & $22$ & $15.0$ &  & Austritt & $\gamma$ Tauri & Gerling\\
19 & $9$ & $56$ & $3.4$ &  & Eintr. & 71 Tauri & —\\
 &  &  & $3.8$ &  & — & — & Harding\\
 &  &  & $3.9$ &  & — & — & Gauss\\
19 & $10$ & $58$ & $56.9$ &  & Eintr. & $\theta^1$ Tauri & Harding\\
 &  &  & $57.4$ &  & — & — & Gauss\\
 &  &  & $57.9$ &  & — & — & Gerling\\
 & $11$ & $55$ & $34.6$ &  & Austr. & $\theta^1$ Tauri & Gauss\\
 &  &  & $38.6$ &  & — & — & Harding\\
19 & $10$ & $58$ & $12.0$ &  & Eintr. & $\theta^2$ Tauri & Gauss u. Harding zugl.\\
 & $11$ & $59$ & $6.6$ &  & Austr. & $\theta^2$ Tauri & Gauss\\
 &  &  & $8.6$ &  & — & — & Harding\\
19 & $12$ & $3$ & $39.5$ &  & Eintr. & 160 Mayer & —\\
19 &  &  & $40.0$ &  & — & — & Gauss\\
19 & $12$ & $26$ & $27.0$ &  & Eintr. & 162 Mayer & Harding\\
 &  &  & $27.5$ &  & — & — & Gauss\\
\end{tabular}\end{center}

\par\indent Professor \textsc{Harding} observirte mit einem schwächern Instrumente als ich, daher seine Eintritte etwas früher, die Austritte später beobachtet sind, als die meinigen; nur bei 162 \textsc{Mayer} ist Prof. \textsc{Hardings} Beobachtung der meinigen vorzuziehen, da ich zufällig im Augenblick der Beobachtung etwas gestört wurde.
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{353}%
\makebox[12mm][l]{{\large\bfseries 348}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BEOBACHTUNG.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{10\baselineskip}\par\indent Noch einige \emph{Eintritte} am 20. Februar.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrrlll}
1812 Febr. 20 & $11^{\mathrm u}$ & $7^{\mathrm m}$ & $46^{\mathrm s}8$ & M.\,Z. & 111 Tauri & Gerling\\
— & $11$ & $36$ & $54.0$ &  & Anonyma & Harding\\
— & $13$ & $0$ & $25.0$ &  & 117 Tauri & Gerling\\
— &  &  & $25.1$ &  & —\quad — & Harding\\
\end{tabular}\end{center}

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-353-lower}{}\label{native-353-lower}
\begin{center}\large BEOBACHTUNG.\end{center}
\begin{center}
\parbox{.77\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 38. S. 369..370. 1812. März 7.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Eine so seltene Beobachtung, wie die von \emph{neun} Sternbedeckungen in zwei Abenden, verdient wohl, in diesen Blättern aufgezeichnet zu werden.

\Needspace{27\baselineskip}\par\indent Am 19. Februar d. J. wurden auf hiesiger Sternwarte folgende sechs Occultationen beobachtet:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrll}
$\gamma$ Tauri, Austritt & $7^{\mathrm u}$ & $22^{\mathrm m}$ & $15^{\mathrm s}0$ & m.\,Z. & Hr. Gerling\\
71 Tauri, Eintritt & $9$ & $56$ & $3.8$ & — & Pr. Harding\\
 & $9$ & $56$ & $3.9$ & — & Pr. Gauss\\
 & $9$ & $56$ & $3.4$ & — & Hr. Gerling\\
$\theta^1$ Tauri, Eintritt & $10$ & $58$ & $56.9$ & — & Pr. Harding\\
 & $10$ & $58$ & $57.4$ & — & Pr. Gauss\\
 & $10$ & $58$ & $57.9$ & — & Hr. Gerling\\
Austritt & $11$ & $55$ & $34.6$ & — & Pr. Gauss\\
 & $11$ & $55$ & $38.6$ & — & Pr. Harding\\
$\theta^2$ Tauri, Eintritt & $10$ & $58$ & $12.0$ & — & Pr. Gauss u. Harding zugleich\\
Austritt & $11$ & $59$ & $6.6$ & — & Pr. Gauss\\
 & $11$ & $59$ & $8.6$ & — & Pr. Harding\\
16c Mayer, Eintritt & $12$ & $3$ & $39.5$ & — & Pr. Harding\\
160 Mayer, Eintritt & $12$ & $3$ & $40.0$ & — & Pr. Gauss\\
162 Mayer, Eintritt & $12$ & $26$ & $27.0$ & — & Pr. Gauss\\
 & $12$ & $26$ & $27.5$ & — & Harding\\
\end{tabular}\end{center}

\par\indent Prof. \textsc{Gauss} beobachtete mit dem 10füssigen \textsc{Herschelschen}, Prof. \textsc{Harding} mit einem 5füssigen Telescop, Hr. Gerling mit dem 5füssigen Dollond.

\Needspace{13\baselineskip}\par\indent Am 20. Februar wurden noch folgende 3 Bedeckungen beobachtet, wobei Hr. Prof. \textsc{Harding} sich des 5füssigen, Hr. \textsc{Gerling} des 10füssigen Telescops bediente.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrll}
111 Tauri, Eintritt & $11^{\mathrm u}$ & $7^{\mathrm m}$ & $46^{\mathrm s}8$ & m.\,Z. & Hr. Gerling\\
Anonyma, Eintritt & $11$ & $36$ & $54.0$ & — & Pr. Harding\\
117 Tauri, Eintritt & $13$ & $0$ & $25.0$ & — & Hr. Gerling\\
 & $13$ & $0$ & $25.1$ & — & Pr. Harding\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{354}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 349}}\par\nobreak\medskip
\begin{center}\large PALLAS.\end{center}
\begin{center}
\parbox{.76\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXV. Seite 389. 1812. April.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}Göttingen, den 15. April 1812.\end{flushright}
\par\indent Mit grosser Ungeduld erwartete ich dies Jahr die Wiedererscheinung der Pallas, um zu sehen, ob die Störungsrechnungen sich diesmal eben so schön bestätigen würden, wie im vorigen Jahre. Mondschein und schlechtes Wetter erlaubten mir aber nicht, früher sie zu sehen, als am 4. April; auch konnte ich sie an diesem nur kurze Zeit heitern Abend blos sehen, und erst am 9. April gelang mir eine Beobachtung, bei der aber die Declination blos geschätzt ist.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
1812 April 9\quad $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ AR. $\Pallas\;269^{\circ}\;6^{\prime}\;6^{\prime\prime}7$.\quad Decl. $16^{\circ}\;38^{\prime}$
\end{tabular}\end{center}

\par\indent Diese Beobachtung zeigt wenigstens, dass die von Hrn. \textsc{Nicolai} berechnete Ephemeride vollkommen zutrifft. Es ist sehr zu wünschen, dass man die am 10. Juni einfallende Opposition nicht versäumen möge: allein die Beobachtung mit fixen Instrumenten wird wegen der Lichtschwäche des Planeten nicht leicht sein. Jetzt hat er nur die 11. Grösse.

\par\indent Die erste Berechnung der periodischen und Säcularstörungen durch Jupiter habe ich jetzt ganz vollendet, die Anzahl aller entwickelten Gleichungen steigt nahe an 400, wovon die grösste von $5\,\Jupiter-2\,\Pallas$ abhängende ungefähr 56 Min. beträgt. Es ist eine Arbeit von mehrern Tagen, nur einen einzigen Ort der Pallas zu berechnen. Von den Resultaten dieser Arbeit sind einige von hohem Interesse.

\par\indent Von der gestern vorgefallenen Bedeckung $\alpha$ Tauri konnte wegen bedeckten Himmels hier nichts gesehen werden.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-354-lower}{}\label{native-354-lower}
\begin{center}\large PALLAS.\end{center}
\begin{center}
\parbox{.83\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 67. Seite 657..660. 1812 April 25.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Schon einige Male ist in unsern Blättern von der Arbeit des Prof. \textsc{Gauss} über die Störungen der Pallas die Rede gewesen (man s. die Stücke 8 und 130 vom vor. J. [S. 322 und 327 d. B.]). Die dort angedeuteten Resultate dieser Untersuchungen haben jetzt abermals eine schöne Bestätigung erhalten. Am 4. April erlaubte das Wetter zum ersten Mal in diesem Jahre, den Planeten aufzusuchen. Genau auf dem Platze, den die vom Hrn. \textsc{Nicolai} nach der Störungstheorie berechnete Ephemeride anwies, war ein Sternchen eilfter Grösse sichtbar, welches am 9. April diesen Platz verlassen, und sich, wie gehörig, fortbewegt hatte. Ein paar Vergleichungen mit 93 Herculis gaben folgende Stellung, wobei indessen die Declination blos geschätzt ist.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l@{\quad}r@{\enspace}l}
April 9. $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ M. Z. & Gerade Aufsteigung der Pallas & $269^{\circ}\;6^{\prime}\;6^{\prime\prime}7$\\
 & Nordliche Abweichung & $16\;38$
\end{tabular}\end{center}
\GaussVIGathering{VI.}{63}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{355}%
\makebox[12mm][l]{{\large\bfseries 350}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{13\baselineskip}\par\indent Hienach stimmt der Stand des Planeten vollkommen mit jener Ephemeride überein. Gleich nachher erhielt Prof. \textsc{Gauss} vom Hrn Dr. \textsc{Olbers}, welchen er zur Aufsuchung des Planeten aufgefordert hatte, die Nachricht, dass ihm diese schon am 3. April geglückt sei. Die beiden folgenden Bremer Beobachtungen stimmen gleichfalls aufs genaueste mit der Ephemeride des Hrn. \textsc{Nicolai}:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
Mittlere Zeit & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung} \\
\hline
April 3 \quad $11^{\mathrm u}\;26^{\mathrm m}\;44^{\mathrm s}$ & $268^{\circ}\;42^{\prime}\;23^{\prime\prime}1$ & $15^{\circ}\;25^{\prime}\;4^{\prime\prime}9$ \\
\phantom{April} 4 \qquad\quad $12\;2\;33$ & $268\;47\;12.5$ & $15\;37\;41.1$ \\
\end{tabular}
\end{center}

\par\indent Wir eilen, diese Stellungen des durch seine Lichtschwäche in diesem Jahre äusserst schwer zu beobachtenden Planeten bekannt zu machen, und fordern alle Astronomen angelegentlich auf, ihn besonders um die Zeit der Opposition (10. Juni) sorgfältig zu observiren.

\par\indent Auch die \emph{erste vorläufige} Berechnung der \emph{allgemeinen} Theorie der Pallasstörungen hat Prof. \textsc{Gauss} seit kurzem vollendet. Die Anzahl aller periodischen Gleichungen von der Einwirkung Jupiters, die noch merklich sind, steigt an \emph{Vier hundert}. Unter den sehr merkwürdigen, schon hieraus fliessenden, Resultaten ist besonders eins von höchstem Interesse. Aus Gründen legen wir es hier in folgender Chiffre nieder, wozu wir zu seiner Zeit den Schlüssel geben werden:

\begin{center}
1111000100101001
\end{center}

\par\indent Wir fügen bei dieser Gelegenheit noch zwei andere interessante astronomische Mittheilungen bei, aus einem Briefe des Hrn. Prof. \textsc{Bessel} in Königsberg an den Prof. \textsc{Gauss}, vom 26. März.

\par\indent Bekanntlich hat schon \textsc{Herschel} die Meinung aufgestellt, dass diejenigen Sterne, welche uns als Doppelsterne erscheinen, nicht durch Zufall mit uns in Einer geraden Linie, sondern wirklich nahe beisammen stehen, und jedes Paar ein eigenes System ausmachen. Wenn auch \emph{diejenigen Gründe}, aus welchen dieser berühmte Beobachter diesen Schluss zog, noch erheblichen Einwürfen unterliegen, so sprechen doch andere Beobachtungen sehr stark für die Meinung selbst. Es ist nemlich aus Gründen der Wahrscheinlichkeitsrechnung höchst unwahrscheinlich, dass \emph{der Zufall} aus den Sternen bis zu einer gewissen Ordnung auch nur ein einziges Paar Doppelsterne gebildet haben sollte, geschweige denn so viele, als sich wirklich am Himmel vorfinden. Jetzt hat aber diese Meinung durch eine sehr interessante Bemerkung des Hrn. Prof. \textsc{Bessel} eine sehr einleuchtende Bestätigung erhalten. Seine wichtige Bearbeitung der \textsc{Bradley}ischen Beobachtungen, mit welcher er sich schon seit mehreren Jahren beschäftigt, hat ihm mehrere Fixsterne kenntlich gemacht, die eine sehr starke eigene Bewegung haben. Unter diesen ist am merkwürdigsten der Doppelstern 61 Cygni, dessen eigene Bewegung von allen bekannten die stärkste ist. Diese Bewegung ist beiden Sternen gemeinschaftlich, und ihre Richtung auf den Hercules zu, welcher Richtung auch alle starken eigenen Bewegungen sehr nahe folgen. Für 1755 findet Hr. \textsc{Bessel} aus \textsc{Bradley}'s Beobachtungen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung} \\
\hline
61 Cygni & $313^{\circ}\;59^{\prime}\;11^{\prime\prime}3$ & $37^{\circ}\;33^{\prime}\;29^{\prime\prime}7$ \\
Sequens & $313\;59\;25.7$ & $47\;33\;45.7$ \\
\end{tabular}
\end{center}

\noindent \textsc{Piazzi}'s Angabe konnte nicht benutzt werden, weil das Jahr der Bobachtung unbekannt ist; allein zwei Beobachtungen der \emph{Histoire céleste} geben die jährliche Bewegung des Hauptsterns

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
$+5^{\prime\prime}250$ in gerader Aufsteigung;\quad $+2^{\prime\prime}321$ in Declination.
\end{tabular}\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{356}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 351}}\par\nobreak\medskip
\noindent Könnte man die jährliche Parallaxe dieses Doppelsterns durch Beobachtungen ausmitteln, so würde in Zukunft, sobald die Bewegung der beiden Sterne um ihren gemeinschaftlichen Schwerpunkt bekannt sein wird, das Verhältniss der Summe ihrer Massen zu der Masse unserer Sonne daraus abgeleitet werden können. Man sieht hieraus, wie sehr dieser merkwürdige Stern die höchste Aufmerksamkeit der Astronomen verdient.

\Needspace{25\baselineskip}\par\indent Eine zweite Mittheilung des Hrn. Prof. \textsc{Bessel} betrifft den grossen Cometen des vorigen Jahres. Schon vor acht Monaten (s. unsere gel. Anz. vom vor. J. S. 1293 [S. 329 d. B.]) bemerkten wir, dass Hoffnung da sei, diesen Cometen noch zum dritten Male im April und den folgenden Monaten im Wassermann wieder auffinden zu können. Man hat noch keine Ursache, diese Hoffnung aufzugeben, da der Comet unter der Voraussetzung, dass seine Helligkeit nicht durch physische Ursachen modificirt werde, doch noch ein Fünftel so viel Licht haben wird, als zu Anfang Januars, wo man ihn noch mit blossen Augen erkannte. Folgende kleine, vom Hrn Prof. \textsc{Bessel} berechnete, Ephemeride wird bei dieser Aufsuchung gute Dienste leisten:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
\shortstack{M. Pariser Zeit\\$1812\;16^{\mathrm u}$} & \shortstack{Gerade\\Aufsteig.} & \shortstack{Südliche\\Abweich.} & Lichtstärke \\
\hline
April 12 & $335^{\circ}\;44^{\prime}$ & $6^{\circ}\;52^{\prime}$ & 0.0068 \\
16 & $336\;14$ & $7\;6$ & 0.0067 \\
20 & $336\;42$ & $7\;21$ & 0.0065 \\
24 & $337\;6$ & $7\;37$ & 0.0064 \\
28 & $337\;28$ & $7\;55$ & 0.0063 \\
Mai\ \ 2 & $337\;46$ & $8\;14$ & 0.0062 \\
6 & $338\;1$ & $8\;35$ & 0.0061 \\
10 & $338\;12$ & $8\;57$ & 0.0061 \\
14 & $338\;20$ & $9\;21\tfrac{1}{2}$ & 0.0060 \\
18 & $338\;23$ & $9\;48$ & 0.0060 \\
22 & $338\;23$ & $10\;16$ & 0.0059 \\
26 & $338\;18$ & $10\;46$ & 0.0059 \\
30 & $338\;10$ & $11\;19$ & 0.0058 \\
\end{tabular}
\end{center}

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-356-lower}{}\label{native-356-lower}
\begin{center}\large GAUSS AN BODE.\end{center}
\begin{center}
\parbox{.70\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1815. Seite 190\qquad194. Berlin 1812.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}Göttingen den 5. Mai 1812.\end{flushright}
\par\indent Der Wunsch, von Ihnen, eben so wie im vorigen Jahre, auch in diesem einige Pallasbeobachtungen um die Zeit der Opposition (10. Juni) zu erhalten, veranlasst mich, Sie hierauf besonders aufmerksam zu machen, und was ich in dieser Beziehung bisher beobachtet habe, mitzutheilen. Am 4. April habe ich diesen Planeten zum erstenmal wieder gesehen, aber erst am 9ten beobachtet. Die gestrige war eben so wie die Beobachtung vom 9. April für Declination nicht vortheilhaft, daher ich diese ganz weglasse. Der Planet hat nicht viel mehr als die 10te Grösse.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & AR. $\Pallas$ & Abw. Nordl. \\
\hline
April\ \ 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $169^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & \\
Mai\ \ 2 & $10\;36\;6$ & $268\;42\;5.3$ & $21^{\circ}\;4^{\prime}\;37^{\prime\prime}7$ \\
4 & $10\;24\;16$ & $268\;32\;27.4$ & \\
\end{tabular}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{357}%
\makebox[12mm][l]{{\large\bfseries 352}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Hr. \textsc{Nicolai} findet aus der Vergleichung mit den Elementen, nach welchen er seine Ephemeride berechnet hat, folgende Unterschiede:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & AR. & Decl. \\
\hline
April\ \ 9 & $+30^{\prime\prime}6$ & \\
Mai\ \ 2 & $+57.6$ & $-5^{\prime\prime}4$ \\
4 & $+49.4$ & \\
\end{tabular}
\end{center}

\par\indent Meine Beobachtungen halte ich für gut, die Vergleichung geschah mit 93, 96, 95 Herkules nach \textsc{Piazzi}'s Catalog. Den Unterschied in der ger. Aufst. bin ich geneigt den Störungen vom Saturn und Mars zuzuschreiben, die bei meinen Rechnungen noch vernachlässigt sind, die ich aber bald auch vornehmen werde. Die Anzahl aller periodischen von mir berechneten Störungen, die von Jupiter herrühren, beläuft sich auf 400, wobei alle weggelassen sind, die unter $1^{\prime\prime}$ betragen. Mehrere merkwürdige Resultate haben sich bei dieser Gelegenheit dargeboten, die ich aber vorerst noch zurückhalten muss. Denn meine ganze Rechnung kann nur als eine vorläufige angesehen werden, die noch einmal und in noch grösserer Ausdehnung wiederholt werden muss.

\par\indent Von den andern neuen Planeten habe ich noch keine beobachtet. Blos die Gegend, wo die Juno steht, habe ich gestern Abend in sehr geringer Höhe, wo die kleinen Sterne noch schlecht zu sehen waren, ins Fernrohr gebracht, wo es mir schien, als wenn der Platz, wo Juno nach der Ephemeride stehen sollte, leer, hingegen unter einer etwa $25^{\prime}$ kleinern AR. ein Stern 9ter bis 10ter Grösse befindlich war, welches vielleicht die Juno gewesen ist. Dies aber nur zur vorläufigen Notiz, was sich bald näher bestimmen lassen wird.

\par\indent Ich theile Ihnen bei dieser Gelegenheit noch einige andere astronomische Beobachtungen mit. — Von der Erscheinung des 2ten Cometen wurde ich am 9ten Dec. v. J. durch Hrn. v. \textsc{Lindenau} benachrichtigt, und an demselben Tage fand ich ihn sogleich. Hier meine sämmtlichen Beobachtungen desselben, die ich alle für gut halte, die letzte Declination ausgenommen, die nicht ganz so zuverlässig ist.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{15\baselineskip}\par\indent Gleich nach meiner Beobachtung vom 12. Dec. berechnete ich die parabolischen Elemente, die ich indessen weglasse, um statt ihrer die vom Hrn. \textsc{Nicolai} verbesserten zu geben, welche dieser sehr geschickte Rechner gleich nach meiner Beobachtung vom 4. Januar herausgebracht hat.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Die Vergleichung dieser Elemente mit meinen Beobachtungen gab nach Hrn. \textsc{Nicolai}'s Rechnung folgende Resultate.
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{358}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 353}}\par\nobreak\medskip
\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Hr. \textsc{Nicolai} will nächstens seine Elemente noch einmal nach den letzten im Februar gemachten
Beobachtungen verbessern.

\Needspace{30\baselineskip}\par\indent Hier noch einige Beobachtungen von Sternbedeckungen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Die Bedeckung von $\eta\;\Virgo$ am 23. April fand hier in Göttingen gar nicht statt.

\par\indent Noch habe ich eine Beobachtung von der Bedeckung $\lambda\;\Aquarius$ vom 2. Sept. 1811 nachzuholen, die
mir Hr. Obrist v. \textsc{Tischleder} mit dem Auftrage, sie Ihnen mitzutheilen, zugesandt hat.

\par\indent Feste Rosenberg ob Cronach: Eintr. $\lambda$ Aquarii 1811 Sept. 2 $10^{\mathrm u}$ $25^{\mathrm m}$ $5^{\mathrm s}4$ M. Z.

\par\indent Hr. \textsc{Wachter} hat hieraus und aus den Beobachtungen von Göttingen und Mannheim folgende
Conjunctionszeiten berechnet: Mannheim $10^{\mathrm u}$ $16^{\mathrm m}$ $38^{\mathrm s}01$, Göttingen $10^{\mathrm u}$ $22^{\mathrm m}$ $29^{\mathrm s}69$, Cronach $10^{\mathrm u}$ $28^{\mathrm m}$ $3^{\mathrm s}50$.

\par\indent Es ist also die Länge von Cronach aus der Vergleichung mit

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll}
Göttingen & $35^{\mathrm m}$ $55^{\mathrm s}81$ \\
Mannheim & 35 \quad $57.49$ \\
im Mittel & 35 \quad $56.65$ oder in Graden $28^{\circ}$ $59^{\prime}$ $10^{\prime\prime}$ \\
\end{tabular}
\end{center}
\GaussVIGathering{VI.}{64}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{359}%
\makebox[12mm][l]{{\large\bfseries 354}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Die Polhöhe setzt der Obrist $=50^{\circ}$ $14^{\prime}$ $42^{\prime\prime}6$.

\par\indent An unserer neuen Sternwarte wird auch diesen Sommer thätig gearbeitet. Nächstens erwarte ich
einen 12zölligen Multiplicationskreis v. \textsc{Reichenbach}. Hr. Dr. \textsc{Gerling} kommt als Lehrer der Mathematik
an das Lyceum in Cassel. Er wird seine Stelle im September antreten. Seine Geschicklichkeit und
sein Eifer machen es wünschenswerth, dass er auch dort noch sich astronomischen Beschäftigungen möge
unterziehen können. Seine Probeschrift über Sternbedeckungen und Finsternisse und besonders über die
bei uns (aber nicht in Berlin) ringförmige Sonnenfinsterniss von 1820 (7. Sept.) wird jetzt gedruckt.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-359-lower}{}\label{native-359-lower}
\begin{center}\large PALLAS.\end{center}
\begin{center}\parbox{.85\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXVI. S. 199..203. 1812. August.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{flushright}Göttingen den 4. August 1812.\end{flushright}
\par\indent Ich habe Ihnen bereits vor einiger Zeit die erste Auffindung der \emph{Pallas} in diesem Jahre gemeldet.
Meiner eigenen Beobachtungen seitdem sind nur wenige. Um die Zeit der Opposition stand der
Planet die ganze Nacht hindurch für unser Locale zu hoch, um mit unserm besten Instrument micrometrische
Vergleichungen zu machen: am Mauerquadranten wurde er, da er nur zehnte Grösse hatte,
gar nicht sichtbar; ich habe mich also begnügt, ihn nur einmal mit einem schwächern Instrument um
diese Zeit am Kreismicrometer zu beobachten, wo dann die Declination wenig zuverlässig war.

\Needspace{11\baselineskip}\par\indent Meine sämmtlichen Beobachtungen sind folgende:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & Gerade Aufsteig. & Nördl. Abw. \\
\hline
April 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $269^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & $16^{\circ}\;38^{\prime}\;0^{\prime\prime}\!:\,:$ \\
Mai 2 & 10 \quad 36 \quad 6 & 268 \quad 42 \quad 5.3 & 21 \quad 4 \quad 31.7 \\
4 & 10 \quad 44 \quad 44 & 268 \quad 31 \quad 38.0 & 21 \quad 25 \quad 4.3 \\
Juni 7 & 11 \quad 13 \quad 51 & 262 \quad 50 \quad 51.1 & 25 \quad 2 \quad 56.6 \\
\end{tabular}
\end{center}

\Needspace{9\baselineskip}\par\indent Dr. \textsc{Olbers} hatte in Bremen folgende zwei Beobachtungen gemacht:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & Gerade Aufsteig. & Nördl. Abw. \\
\hline
April 3 & $11^{\mathrm u}\;26^{\mathrm m}\;44^{\mathrm s}$ & $268^{\circ}\;42^{\prime}\;23^{\prime\prime}1$ & $15^{\circ}\;25^{\prime}\;4^{\prime\prime}9$ \\
4 & 12 \quad 2 \quad 33 & 268 \quad 47 \quad 12.5 & 15 \quad 37 \quad 41.1 \\
\end{tabular}
\end{center}

\Needspace{12\baselineskip}\par\indent Von Paris aus hatte derselbe die Güte, mir folgende vier Meridianbeobachtungen des Dr. \textsc{Burkhardt}
mitzutheilen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & Gerade Aufsteig. & Nördl. Abw. \\
\hline
Juni 5 & $12^{\mathrm u}\;35^{\mathrm m}\;57^{\mathrm s}4$ & $263^{\circ}\;15^{\prime}\;24^{\prime\prime}0$ & $24^{\circ}\;58^{\prime}\;28^{\prime\prime}5$ \\
6 & 12 \quad 33 \quad 10.5 & 263 \quad 2 \quad 35. & 25 \quad 0 \quad 30. \\
8 & 12 \quad 21 \quad 37.0 & 262 \quad 37 \quad 6.5 & 25 \quad 3 \quad 57.7 \\
11 & 12 \quad 7 \quad 15.7 & 261 \quad 58 \quad 37.8 & 25 \quad 6 \quad 29.3 \\
\end{tabular}
\end{center}

\par\indent Die zweite Beobachtung war als weniger genau angegeben. Dieses sind alle Beobachtungen von
diesem Jahre, die mir bekannt geworden sind. Hr. \textsc{Nicolai} hat sie sämmtlich mit den Elementen verglichen
und folgende Übereinstimmung gefunden:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{360}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 355}}\par\nobreak\medskip
\begin{center}
\emph{Unterschied.}
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c||c|c|c|c}
1812 & AR. & Decl. & Beobachter & 1812 & AR. & Decl. & Beobachter\\\hline
April 3 & $+30^{\prime\prime}3$ & $-\!-10^{\prime\prime}7$ & Olbers & Juni 5 & $+51^{\prime\prime}4$ & $+6^{\prime\prime}1$ & Burckhardt\\
4 & $+33.3$ & $-16.8$ & Olbers & 6 & $+59.4$ & $+11.7$ & Burckhardt\\
9 & $+30.6$ &  & Gauss & 7 & $+56.7$ & $-34.0$ & Gauss\\
Mai 2 & $+57.6$ & $-5.4$ & Gauss & 8 & $+59.6$ & $+2.4$ & Burckhardt\\
4 & $+49.4$ & $+6.6$ & Gauss & 11 & $+62.0$ & $+8.2$ & Burckhardt\\
\end{tabular}\end{center}

\par\indent Dass die Elemente, bei welchen auf die Störungen durch den Jupiter auf das genaueste Rücksicht
genommen ist und die sich an alle sieben ersten Oppositionen so genau anschlossen, in der diesjährigen
Opposition 1 Minute abweichen, schreibe ich hauptsächlich dem Einfluss von Saturn und Mars
zu. Die vom erstern herrührenden Störungen hat Herr \textsc{Nicolai} unter meiner Aufsicht bereits einmal
vorläufig berechnet, und eine zweite schärfere Rechnung wird bald entweder von diesem ungemein geschickten
und fertigen Rechner oder von mir selbst vorgenommen werden, von deren Erfolg ich dann
zu seiner Zeit umständlicher sprechen werde.

\par\indent Die Opposition hat Herr \textsc{Nicolai} aus den Beobachtungen im Juni folgendermassen bestimmt.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{18\baselineskip}\par\indent Ich habe einstweilen versucht, wie genau sich sämmtliche acht bisher beobachtete Oppositionen
noch vereinigen lassen, wenn man blos auf die Störungen durch den Jupiter Rücksicht nimmt. Folgende
Verbesserungen an den Elementen müssen zu dem Behuf angebracht werden:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\noindent Hiernach stimmen alle acht Oppositionen folgendermassen:

\begin{center}
\emph{Unterschied}
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Ich bemerke hierbei nur noch, dass wo hier mitgetheilte Zahlen von den anderswo schon gedruckten
etwas differiren, dieses eine Folge einer später berichtigten Rechnung ist.

\par\indent Für das nächste Jahr hat Hr. \textsc{Nicolai} die Opposition wie folgt \emph{im Voraus} berechnet:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{361}%
\makebox[12mm][l]{{\large\bfseries 356}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Zeit 1813 Aug. 18\quad $8^{\mathrm u}\;50^{\mathrm m}\;5^{\mathrm s}$\\Mittlere Zeit in Göttingen
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $325^{\circ}\;24^{\prime}\;17^{\prime\prime}9$\\
Geocentr. Breite & $.\;.\;.\;,\;.\;.\;.\;.$ & $24\;37\;23.8\;\mathrm{N}.$\\
\end{tabular}\end{center}

\par\indent Die \emph{Juno}, welche dieses Jahr überaus lichtschwach war, habe ich auch mehreremale beobachtet;
von den daraus gefolgerten Resultaten werde ich in meinem nächsten Briefe eine umständliche Nachricht,
nebst einer von Herrn \textsc{Wachter} berechneten Ephemeride auf das nächste Jahr, mittheilen.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-361-lower}{}\label{native-361-lower}
\begin{center}\large PALLAS.\end{center}
\begin{center}\parbox{.90\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 127. Seite 1257..1259. 1812 Aug. 8.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Im 67. Stück dieser Blätter [S. 349 d. B.] ist bereits die erste Auffindung der Pallas in diesem
Jahre und die schöne Uebereinstimmung ihrer Stellung mit der nach der Störungstheorie berechneten
Ephemeride angezeigt. Die Anzahl der seitdem auf der hiesigen Sternwarte angestellten Beobachtungen
ist nur klein, und besonders verstattete um die Zeit der Opposition ungünstiges Wetter, Mondschein und
der hohe, für das Local unbequeme, Stand des Planeten nur eine einzige. Die sämmtlichen in diesem
Jahre vom Prof. \textsc{Gauss} auf unserer Sternwarte gemachten Beobachtungen sind folgende:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung} \\
\hline
April 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $269^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & $16^{\circ}\;38^{\prime}\;0^{\prime\prime}$ \\
Mai 2 & 10 \quad 36 \quad 6 & 268 \quad 42 \quad 5.3 & 21 \quad 4 \quad 31.7 \\
— 4 & 10 \quad 44 \quad 44 & 268 \quad 31 \quad 38.0 & 21 \quad 25 \quad 4.3 \\
Juni 7 & 11 \quad 13 \quad 51 & 262 \quad 50 \quad 51.1 & 25 \quad 2 \quad 56.6 \\
\end{tabular}
\end{center}

\par\indent Bei der letzten Beobachtung hatte der Planet die zehnte Grösse.

\par\indent Prof. \textsc{Gauss} hatte mehrere seiner auswärtigen astronomischen Freunde, denen bessere Hülfsmittel
zu Gebote stehen, zur Beobachtung der Pallas um die Zeit der Opposition eingeladen: den bereits eingegangenen
Nachrichten zufolge ist dies indess weder auf der kaiserl. Sternwarte in Paris, noch in
Marseille und Berlin geglückt: man darf sich darüber nicht wundern, da der dies Jahr so lichtschwache
Planet an den fixen Instrumenten kaum die geringste Beleuchtung verträgt. Blos Hr. \textsc{Burckhardt} war
so glücklich, auf der Sternwarte der Militärschule in Paris folgende Meridianbeobachtungen zu erhalten:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung} \\
\hline
Juni 5 & $12^{\mathrm u}\;35^{\mathrm m}\;57^{\mathrm s}4$ & $263^{\circ}\;15^{\prime}\;24^{\prime\prime}0$ & $24^{\circ}\;58^{\prime}\;28^{\prime\prime}5$ \\
6 & 12 \quad 33 \quad 10.5 & 263 \quad 2 \quad 35 & 25 \quad 0 \quad 30 \\
8 & 12 \quad 21 \quad 37.0 & 262 \quad 37 \quad 6.5 & 25 \quad 3 \quad 57.7 \\
11 & 12 \quad 7 \quad 15.7 & 261 \quad 58 \quad 37.8 & 25 \quad 6 \quad 29.3 \\
\end{tabular}
\end{center}

\par\indent Prof. \textsc{Gauss} übergab diese Beobachtungen Hrn. \textsc{Nicolai}, um daraus die Opposition zu berechnen.
Sein Resultat ist folgendes:
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{362}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 357}}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Opposition der Pallas 1812 Juni 10. $3^{\mathrm u}\;2^{\mathrm m}\;48^{\mathrm s}$\\mittl. Zeit im Meridian von Göttingen
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $259^{\circ}\;37^{\prime}\;51^{\prime\prime}7$\\
Wahre geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $48\;16\;26.1\;\mathrm{N}.$\\
\end{tabular}\end{center}

\par\indent Dies ist nunmehr die \emph{achte} beobachtete Opposition der Pallas seit ihrer
Entdeckung. Von der vor einem Jahre von Hrn. \textsc{Nicolai} im voraus geführten
Rechnung weicht das Resultat um 29 Minuten in der Zeit, 1 Minute in der
Länge, und 10 Secunden in der Breite ab (s. Gött. gel. Anz. 1811 S. 1292
[S. 329 d. B.]). Prof. \textsc{Gauss} glaubt in diesen, obwohl geringen,
Unterschieden schon ganz sicher den Einfluss der bisher noch nicht
untersuchten Störungen durch den Saturn und Mars zu erkennen: zur
Berechnung der erstern sind bereits alle Einleitungen getroffen, und wir
werden davon zu seiner Zeit umständlicher Rechenschaft geben. Einstweilen
hat Prof. \textsc{Gauss} untersucht, wie genau die sämmtlichen acht bisher
beobachteten Oppositionen sich noch darstellen lassen, wenn blos die
Störungen durch den Jupiter in Betracht gezogen werden. Das Resultat ist,
dass man, um die möglichste Uebereinstimmung zu erhalten,

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
\shortstack[l]{die Epoche der mittlern Länge\\am 10. Juni 1812 um} & $.\;.\;.\;.$ & $-26^{\prime\prime}95$\\
die tägliche mittlere Bewegung um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-0^{\prime\prime}01225$\\
die Logarithm. der halben Axe um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+0.0000046$\\
die Länge des Perihels um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-18^{\prime\prime}84$\\
den Excentricitätswinkel um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-3^{\prime\prime}92$\\
die Länge des Knoten um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+0^{\prime\prime}80$\\
die Neigung der Bahn um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-1^{\prime\prime}21$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\noindent ändern müsse. Die Uebereinstimmung der beobachteten und berechneten
Opposition ist dann folgende:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & \multicolumn{2}{c}{Unterschied in} \\
Opposition & mittlere Länge & heliocentr. Breite \\
\hline
1803 & $+$\ 6$^{\prime\prime}$4  & $-$\ 2$^{\prime\prime}$8 \\
1804 & $-$10.9 & $-$9.7 \\
1805 & $-$13.8 & $-$0.7 \\
1807 & $+$10.2 & $-$5.8 \\
1808 & $+$19.1 & $+$11.7 \\
1809 & $+$16.1 & $-$1.5 \\
1811 & $+$14.2 & $-$9.5 \\
1812 & $-$22.3 & $+$6.1 \\
\end{tabular}
\end{center}

\par\indent Die \emph{neunte} Opposition wird, nach Hrn. \textsc{Nicolai}'s Rechnung, eintreten
1813 Aug. 18. $9^{\mathrm u}$, in $325^{\circ}\;24^{\prime}$ Länge, $24^{\circ}\;37^{\prime}$
N. geocentr. Breite.

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-362-lower}{}\label{native-362-lower}
\begin{center}
\large GAUSS AN BODE.
\end{center}
\GaussVICitation{.77}{Astronomisches Jahrbuch für 1815. Seite 245..249. Berlin 1812.}

\begin{flushright}Göttingen den 22. August 1812.\end{flushright}
\par\indent Die erste Auffindung der Pallas habe ich Ihnen, wenn ich nicht irre, bereits
angezeigt. Die Anzahl der hiesigen Beobachtungen ist diesmal nur klein. Um
die Zeit der Opposition war der Stand des
\par
\GaussVIGathering{VI.}{65}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{363}%
\makebox[12mm][l]{{\large\bfseries 358}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Planeten für unser Locale zu hoch, um ihn noch mit dem gewöhnlichen
Instrument am Kreismicrometer zu observiren; ich habe mich daher eines
andern, schlechtern Instruments bedienen müssen, und auch so hat mir
schlechtes Wetter und Mondschein nur Eine Beobachtung verstattet. Meine
sämmtlichen Beobachtungen sind folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
& Mittlere Zeit & Scheinb. Aufsteig. & Abweichung N.\\\hline
April 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $269^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & $16^{\circ}\;38^{\prime}$\\
Mai 2 & $10\;36\;6$ & $268\;42\;5.3$ & $21\;4\;31^{\prime\prime}7$\\
— 4 & $10\;44\;44$ & $268\;31\;38.0$ & $21\;25\;4.3$\\
Juni 7 & $11\;13\;51$ & $262\;50\;51.1$ & $25\;2\;56.6$\\
\end{tabular}\end{center}

\par\indent Von auswärtigen Beobachtungen sind mir ausser zwei frühern vom Hrn. Dr.
\textsc{Olbers}, nur vier Meridianbeobachtungen des Herrn Dr. \textsc{Burckhardt} auf der
Sternwarte der Militairschule zu Paris mitgetheilt, die ich in Nr. 127
unsrer gel. Anz. [S. 356 d. B.] habe abdrucken lassen. Aus diesen Datis hat
Hr. \textsc{Nicolai}, dessen Geschicklichkeit im Rechnen Sie bereits kennen, die
Opposition berechnet:

\Needspace{10\baselineskip}1812 Juni 10. $3^{\mathrm u}\;2^{\mathrm m}\;48^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $259^{\circ}\;27^{\prime}\;51^{\prime\prime}7$\\
Wahre geoc. Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $48\;16\;26.1\;\mathrm{N}.$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent Nachdem nur kleine Correctionen an die letzten Elemente angebracht waren,
nemlich

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rl}
$-13^{\prime\prime}29$ & bei der Epoche der Länge 1810\\
$-0.01200$ & bei der tägl. Bewegung\\
$-17.57$ & bei der Länge des Perihels\\
$-4.09$ & beim Excentricitätswinkel\\
$+0^{\prime\prime}80$ & bei der Länge des Knoten\\
$-1.21$ & bei der Neigung der Bahn\\
$+0.0000045$ & beim Log. der halben grossen Axe;\\
\end{tabular}\end{center}

\Needspace{17\baselineskip}\noindent war die möglich genaueste Uebereinstimmung derselben folgende.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
& \multicolumn{2}{c}{Differenz}\\
Oppos. & Mittl. Länge & hel. Breite\\\hline
$1803$ & $-5^{\prime\prime}06$ & $-2^{\prime\prime}78$\\
$1804$ & $-12.95$ & $-9.66$\\
$1805$ & $-15.20$ & $-0.67$\\
$1807$ & $+8.28$ & $-5.77$\\
$1808$ & $+16.04$ & $+11.67$\\
$1809$ & $+13.00$ & $-1.48$\\
$1811$ & $+11.73$ & $-9.53$\\
$1812$ & $-25.92$ & $+6.15$\\
\end{tabular}\end{center}

\par\indent Ich schreibe diese Unterschiede hauptsächlich den Störungen durch Saturn
und Mars zu, da bisher blos die Störungen durch den Jupiter in Betracht
gezogen wurden. Letztere sind indess bei weitem die erheblichsten. Die
erste Berechnung derselben hat mir ungefähr 400 Gleichungen gegeben. Bei
einer zweiten vollständigern Rechnung, wozu ich einen kleinen Anfang
gemacht habe, werden ungefähr 1000 entwickelt werden, die über $0^{\prime\prime}1$
betragen. Die nächste künftige Opposition wird nach Hrn. \textsc{Nicolai}'s
Rechnung eintreten

\Needspace{10\baselineskip}1813 August 18. $8^{\mathrm u}\;50^{\mathrm m}\;5^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $325^{\circ}\;24^{\prime}\;18^{\prime\prime}$\\
Wahre geocentrische Breite & $.\;.\;.\;.\;.\;.\;.$ & $24\;37\;24\;\mathrm{N}..$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{364}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 359}}\par\nobreak\medskip
\par\indent Die Beobachtungen der \emph{Juno} waren in diesem Jahre überaus schwierig,
und schon das blosse Auffinden war in der von kleinen Sternen wimmelnden
Milchstrasse bei der grossen Lichtschwäche des Planeten, der nur etwa die
11te, und später noch nicht die 10te Grösse erreichte, mit vieler Mühe
verbunden. Ich habe indess doch das Glück gehabt, nachdem ich sie einmal
herausgefunden hatte, 4 gute Beobachtungen zu machen, die ich Ihnen hier
mittheile.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent Nach einer mir eigenthümlichen Methode, die entferntere Beobachtungen mit
anzuwenden erlaubt, als das gewöhnliche Verfahren, und deren Erklärung
ich mir auf eine andere Gelegenheit aufsparen muss, hat aus diesen
Beobachtungen Hr. \textsc{Wachter} die Opposition folgendermassen bestimmt:

\Needspace{10\baselineskip}1812 Juni 29. $19^{\mathrm u}\;51^{\mathrm m}\;43^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{14\baselineskip}\par\indent Die Unterschiede meiner letzten Elemente von den Beobachtungen sind auf
gewöhnliche Weise angestellt. Es sind nach Hrn. \textsc{Wachter}'s Berechnung
folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent Derselbe geschickte Rechner hat ferner die Elemente der 4 letzten
Oppositionen nach meiner im I. Bande der Neuen Comment. der hiesigen
K. Societät [S. 1. d. B.] erklärten Methode angepasst, und folgende
Resultate gefunden:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Endlich hat er auch auf das nächste Jahr die Ephemeride für die Juno
berechnet, wovon ich das Vergnügen habe, Ihnen eine Copie beizulegen. Es
scheint übrigens nicht, dass die Juno in diesem Jahre noch anderswo
beobachtet wäre.

\par\indent Die Vesta hat Hr. Prof. \textsc{Harding} ein paarmal am Kreismikrometer beobachtet:
die Ephemeride gab die AR. etwa $11^{\prime}$ zu klein. Ohne Zweifel wird ihre
$\Opposition$
sehr gut durch Meridianbeobachtungen bestimmt werden können. Eher habe ich
keine neue Rechnungen darüber vornehmen lassen wollen; auch wird es
hinreichend sein, wenn eine neue Ephemeride etwa mit dem Schluss des Jahres
1813 anfängt, daher also für das Jahrb. 1815 noch keine nöthig sein
wird.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{365}%
\makebox[12mm][l]{{\large\bfseries 360}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Auch die Ceres ist zur Zeit der
$\Opposition$
hier einigemal in und ausser dem Meridian beobachtet; es sind indess noch
keine Rechnungen darüber angestellt.

\par\indent Den in den Zeitungen angekündigten neuen Cometen haben Prof. \textsc{Harding} und
ich einen Abend umsonst gesucht.

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-365-lower}{}\label{native-365-lower}
\begin{center}
\large JUNO.
\end{center}
\GaussVICitation{.84}{Monatliche Correspondenz. Band XXVI. Seite 297..299. 1812 September.}

\begin{flushright}Göttingen den 9. Sept. 1812.\end{flushright}
\par\indent Heute will ich meine \emph{Juno}-Beobachtungen nachholen. Das Auffinden
dieses kleinen Planeten machte dieses Jahr überaus viel Mühe, da er
kaum die 11te Grösse hatte und gerade in der Milchstrasse stand. Dazu kam
noch, dass die Aufsuchung durch Mondschein und schlechtes Wetter
unterbrochen wurde. So habe ich nur vier Beobachtungen erhalten, die ich
aber alle für sehr gut halte.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1812 & Mittlere Zeit & AR. & Declination\\\hline
Juni 7 & $12^{\mathrm u}\;21^{\mathrm m}\;0^{\mathrm s}$ & $282^{\circ}\;21^{\prime}\;24^{\prime\prime}5$ & $4^{\circ}\;41^{\prime}\;44^{\prime\prime}6$ südl.\\
13 & $12\;51\;12$ & $281\;16\;32.9$ & $4\;33\;39.6$\\
Juli 12 & $11\;35\;28$ & $275\;5\;10.3$ & $5\;6\;11.2$\\
13 & $11\;28\;12$ & $274\;52\;49.9$ & $5\;9\;20.0$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent Meine X Elemente geben folgende Unterschiede:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
& AR. & Declinat.\\\hline
Juni 7 & $+21^{\prime\prime}8$ & $-35^{\prime\prime}9$\\
13 & $+31.0$ & $-34.7$\\
Juli 12 & $+22\;4$ & $-46.9$\\
13 & $+26.2$ & $-45.0$\\
\end{tabular}\end{center}

\par\indent Herr \textsc{Wachter} übernahm die Arbeit, aus diesen Beobachtungen die Opposition
zu rechnen. Ich empfahl ihm hierzu eine Methode, welcher ich mich schon
seit langer Zeit zu dieser Absicht bedient habe, und die den Vortheil
gewährt, dass man dabei ohne Bedenken auch etwas entfernter liegende
Beobachtungen für die Opposition benutzen kann; ich werde Ihnen ein
andermal etwas umständlicher über dieses Verfahren schreiben. Herrn
\textsc{Wachter}'s Resultat ist folgendes:

\Needspace{8\baselineskip}\begin{center}
\emph{Opposition der Juno} 1812.
\end{center}

den 29. Juni $19^{\mathrm u}\;51^{\mathrm m}\;43^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $278^{\circ}\;15^{\prime}\;21^{\prime\prime}3$\\
wahre geocentrische Breite & $.\;.\;.\;.\;.\;.$ & $18\;36\;56.9$\\
\end{tabular}\end{center}

\par\indent Herr \textsc{Wachter} hat ferner aus den vier letzten beobachteten Oppositionen,
(die von 1810 ist bekanntlich versäumt) die Elemente corrigirt, nach der
im I. Bd. der \emph{Comment. Nov. Soc. Sc. Götting.} [S. 1. d. B.]
vorgetragenen Methode, und gefunden:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{366}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\quad VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 361}}\par\nobreak\medskip
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoche 1813 Meridian von Göttingen & $.\;.\;.\;.\;.\;.\;.$ & $342^{\circ}\;56^{\prime}\;32^{\prime\prime}2$\\
Tägliche mittlere tropische Bewegung & $.\;.\;.\;.\;.\;.$ & $813^{\prime\prime}25748$\\
Perihelium 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;16^{\prime}\;52^{\prime\prime}3$\\
Knoten 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;10\;58.9$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;17.2$\\
Excentricitäts-Winkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;58.1$\\
Logarithm. der halben grossen Axe & $.\;.\;.\;.\;.\;.\;.$ & $0.4265679$\\
\end{tabular}\end{center}

\par\indent Da jetzt die Säcularänderungen der Elemente der Ceres- und Pallasbahn, so weit sie vom Jupiter
herrühren (gegen dessen Wirkung die übrigen Planeten ganz unbedeutend sind) bekannt sind, so
veranlasste ich Herrn \textsc{Enke}, einen talentvollen jungen Mann und eben so geschickten als sorgfältigen
Rechner, zu untersuchen, ob der Abstand der Ceres- und Pallasbahn, der bekanntlich beim aufsteigenden
Knoten der Ceresbahn auf der Pallasbahn ziemlich klein ist, — wodurch eben Herr Dr. \textsc{Olbers} auf seine
bekannte Hypothese geleitet wurde — jetzt im Abnehmen oder Zunehmen sei, d.\,i. ob die Bahnen auf einen
wirklichen Schnitt zugehen, oder davon herkommen. Das letztere würde offenbar \textsc{Olbers} Hypothese günstig
sein, allein das Resultat ist gerade umgekehrt. Die Distanz ist ehemals grösser gewesen, als sie jetzt
ist. Herr \textsc{Enke} findet die Radios vectores

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c||c|c|c}
& \multicolumn{3}{c||}{\shortstack{im $\AscendingNode$ der Ceresbahn auf der\\Pallasbahn}} & \multicolumn{3}{c}{\shortstack{im $\DescendingNode$ der Ceresbahn auf der\\Pallasbahn}}\\
Jahr & Ceres & Pallas & Unterschied & Ceres & Pallas & Unterschied\\\hline
$808$ & $2.82294$ & $2.70322$ & $-0.11972$ & $2.67612$ & $2.37780$ & $-0.29832$\\
$1808$ & $2.92427$ & $2.84945$ & $-0.07482$ & $2.59569$ & $2.40346$ & $-0.19223$\\
$3475$ & $2.95374$ & $2.95743$ & $+0.00369$ & $2.57987$ & $2.49163$ & $-0.08824$\\
\end{tabular}\end{center}

\par\indent Hiernach würde etwa um das Jahr 3397 ein wirklicher Schnitt im $\AscendingNode$ erfolgen, welches man immer
als näherungsweise richtig betrachten darf. Freilich wird auch einmal ein Schnitt Statt gefunden haben;
allein aus dem Gange der Zahlen in der vierten und sechsten Columne lässt sich wenigstens schliessen,
dass dies nur zu einer viele Jahrtausende entfernten Epoche möglich gewesen sein könne. Wenn man also
Dr. \textsc{Olbers} Hypothese über den Ursprung der neuen Planeten annehmen will, so fällt derselbe in eine
noch gar nicht zu berechnende Ferne vor die Zeiten, wohin unsre Geschichte reicht.

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-366-lower}{}\label{native-366-lower}
\begin{center}
\large VESTA.
\end{center}
\GaussVICitation{.88}{Göttingische gelehrte Anzeigen. Stück 205. Seite 2041..2045. 1812 Decemb. 24.}

\par\indent Im October d.\,J. kam der jüngste der neuen Planeten, die Vesta, zum vierten Male seit seiner
Auffindung, mit der Sonne in Opposition. Da immer für die Theorie eines neuen Planeten gerade die
vierte Opposition in so fern eine besondere Wichtigkeit hat, als sie es zuerst möglich macht, die
Bestimmung der Bahn blos auf Oppositionen zu gründen, so wurde auf der hiesigen Sternwarte die Vesta
um die Zeit des Gegenscheins so oft im Meridian beobachtet, als es das ungünstige Wetter erlaubte.
Prof. \textsc{Gauss} richtete dabei sein Augenmerk besonders auf die Declinationen, und die geraden Aufstei-
\par
\GaussVIGathering{VI.}{66}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{367}%
\makebox[12mm][l]{{\large\bfseries 362}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent gungen wurden daher nur beiläufig mit beobachtet, weil man diese doch von andern Sternwarten her
besser zu erhalten hoffen konnte, als sie sich am Mauerquadranten beobachten lassen. Diese Beschränkungen
auf das, was der Mauerquadrant gut geben kann, war desto nothwendiger, da der Planet bei weitem weniger
als die Hälfte der Helligkeit in der vorigjährigen Opposition hatte, und also diesmal an dem
lichtschwachen Instrumente sich oft nicht ohne Mühe beobachten liess. Die Vesta wurde in allem fünf
Mal beobachtet; die Beobachtungen vom 24. und 27. Octob. waren indess, bei sehr ungünstiger Luft,
mehr Schätzungen. Die drei Declinationen vom 25. Octob., 28. Octob. und 1. November sind aber als
sehr gut zu betrachten. Am 1. November war die gerade Aufsteigung nur beiläufig an Einem Faden
beobachtet.

\medskip
\Needspace{12\baselineskip}\begin{center}
\emph{Beobachtung der Vesta in Göttingen.}\par
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{13\baselineskip}\par\indent Auf der Seeberger Sternwarte konnte der Planet nur zwei Mal beobachtet werden. Diese dem Prof. \textsc{Gauss}
von Hrn. v. \textsc{Lindenau} mitgetheilten Beobachtungen waren folgende:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\par\indent Endlich machte Hr. v. \textsc{Zach} auf seiner Sternwarte bei Marseille folgende Meridianbeobachtungen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Bei der Vergleichung dieser sämmtlichen Beobachtungen mit den neuesten Elementen, welche in der
Monatl. Corresp. Band XXIV. S. 502 mitgetheilt worden sind, wurde, um eine bessere Uebereinstimmung
zu erhalten, die Epoche um $12^{\prime}\,47^{\prime\prime}3$ vermehrt, wodurch sich folgende Unterschiede ergaben.

\medskip
\Needspace{14\baselineskip}\begin{center}
\emph{Beobachtungen in Göttingen.}\par
Unterschied

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{368}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 363}}\par\nobreak\medskip
\begin{center}
\emph{Beobachtungen auf der Seeberger Sternwarte.}\par
Unterschied.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\medskip
\Needspace{15\baselineskip}\begin{center}
\emph{Beobachtungen zu Lacapellete bei Marseille.}\par
Unterschied.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Man sieht, dass die Rectascensionen eine schöne Uebereinstimmung geben, weniger gut aber ist dieselbe
bei den Declinationen. Prof. \textsc{Gauss} glaubte sich hier hauptsächlich an die drei hiesigen, welche unter
sich sehr gut übereinstimmen, halten zu müssen. Bei der Beobachtung des Hrn. von \textsc{Zach} am 23. Octob.
scheint ein Fehler von 4 Minuten begangen zu sein; unter dieser Voraussetzung stimmen wenigstens die
vier Beobachtungen vom 23., 24., 26. und 29. auch ziemlich gut unter einander überein, und nahe mit
der hiesigen. So wurde endlich für die Opposition folgendes Resultat herausgebracht:

\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{22\baselineskip}\par\indent Die Berichtigung der Elemente nach den vier bisher beobachteten Oppositionen übertrug hiernächst
Prof. \textsc{Gauss} dem Hrn. \textsc{Enke}, welcher sich bei uns dem Studium der Astronomie mit ausgezeichnetem Erfolge
widmet, und im astronomischen Calcul bereits grosse Geschicklichkeit besitzt. Sein Resultat ist
folgendes:

\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent Die nächste Opposition fällt nach diesen Elementen, Hrn. \textsc{Enke}'s Rechnung zufolge, 1814 Febr. 13.
$10^{\mathrm u}\;21^{\mathrm m}\;26^{\mathrm s}$ in $144^{\circ}\,37^{\prime}\,51^{\prime\prime}$ Länge, und $8^{\circ}\,2^{\prime}\,19^{\prime\prime}$
N. Br., wo des Planeten Lichtstärke $= 0.08698$ sein wird. In den vier ersten Oppositionen war sie

\medskip
\begin{center}%
\end{center}

\medskip
\noindent Eine vollständige Ephemeride für 1813 und 1814, von Hrn. \textsc{Enke} berechnet, wird an einem
andern Orte erscheinen.

\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{369}%
\makebox[12mm][l]{{\large\bfseries 364}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Wir benutzen diese Gelegenheit, um hier noch eine kurze Nachricht von einer wichtigen Arbeit
mitzutheilen, welche Hr. \textsc{Nicolai} so eben über den zweiten Cometen des Jahres 1811 vollendet hat.
Es ist von diesem Cometen schon früher zwei Mal in diesen Blättern (1811 Stück 201, und 1812
Stück 15 [S. 342 und 345 d. B.]) die Rede gewesen; im letztern Blatte wurden die Resultate der
Rechnungen des Hrn. \textsc{Nicolai} mitgetheilt. Die vorzügliche Schärfe, welche die Beobachtungen dieses
Cometen verstatten, und ihre nicht unbeträchtliche Dauer, schienen dem Professor \textsc{Gauss} hinreichend,
Etwas über die Ellipticität der Bahn entscheiden zu können; er munterte daher Hrn. \textsc{Nicolai} zu
dieser interessanten Untersuchung auf, und der Erfolg hat jenes Urtheil vollkommen bestätigt. Von
allen Cometen, deren Umlaufszeit aus einer einzigen Erscheinung berechnet worden ist, gehört sicher
dieser mit zu den am besten bestimmten. Hrn. \textsc{Nicolai}'s Resultat ist folgendes:

\Needspace{22\baselineskip}\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch die Sonnennähe 1811 Nov. 11.\\$0^{\mathrm u}\;26^{\mathrm m}\;4^{\mathrm s}$
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge der Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $47^{\circ}\;27^{\prime}\;27^{\prime\prime}1$\\
Länge des aufsteigenden Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $93\;1\;52.1$\\
\end{tabular}\end{center}
\noindent beide vom mittlern Aequinoctium des 1. Jan. 1812 gezählt
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;17^{\prime}\;11^{\prime\prime}0$\\
Logarithm. des kleinsten Abstandes & $.\;.\;.\;.\;.\;.\;.$ & $0.1992359$\\
Excentricität & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.98271088$\\
Halbe grosse Axe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $91.5088$\\
Siderische Umlaufszeit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $875.4\;\text{Jahre.}$\\
\end{tabular}\end{center}

\par\indent Eine ausführliche Darlegung dieser Arbeit, welche die treffliche Uebereinstimmung dieser Ellipse mit
den Beobachtungen und die Unmöglichkeit, diese mit einer parabolischen Bahn zu vereinigen, zeigt,
behält Hr. \textsc{Nicolai} sich für einen andern Ort vor.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-369-lower}{}\label{native-369-lower}
\begin{center}\large COMET.\end{center}
\begin{center}\parbox{.85\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXVII. Seite 388..389. 1813 April.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\GaussNewcommand{\CometThreeSixNineA}{\hbox{\vrule width0pt height8.041667bp depth0pt\pdfliteral{q 0 g 8.583333 7.500000 m 8.083333 7.500000 l 8.083333 7.375000 l 7.916667 7.333333 l 7.916667 7.208333 l 7.750000 7.166667 l 7.750000 7.000000 l 7.541667 6.958333 l 7.541667 6.833333 l 7.375000 6.791667 l 7.333333 6.625000 l 7.000000 6.625000 l 7.000000 6.458333 l 6.833333 6.416667 l 6.833333 6.291667 l 6.666667 6.250000 l 6.625000 6.083333 l 6.458333 6.083333 l 6.458333 5.916667 l 6.291667 5.875000 l 6.250000 5.708333 l 6.125000 5.708333 l 6.125000 5.375000 l 5.958333 5.333333 l 5.916667 5.166667 l 5.750000 5.166667 l 5.750000 5.041667 l 5.583333 5.000000 l 5.541667 4.833333 l 5.208333 4.833333 l 5.208333 4.666667 l 5.041667 4.625000 l 5.041667 4.500000 l 4.875000 4.458333 l 4.833333 4.291667 l 4.500000 4.291667 l 4.500000 4.125000 l 4.333333 4.083333 l 4.291667 3.916667 l 4.125000 3.916667 l 4.125000 3.791667 l 3.958333 3.750000 l 3.916667 3.541667 l 3.791667 3.541667 l 3.750000 3.750000 l 3.541667 3.791667 l 3.541667 4.083333 l 3.750000 4.125000 l 3.791667 4.333333 l 4.083333 4.333333 l 4.083333 4.458333 l 4.291667 4.500000 l 4.291667 4.625000 l 4.458333 4.666667 l 4.458333 4.833333 l 4.625000 4.875000 l 4.666667 5.041667 l 4.833333 5.041667 l 4.875000 5.208333 l 5.166667 5.208333 l 5.208333 5.375000 l 5.375000 5.375000 l 5.375000 5.541667 l 5.541667 5.583333 l 5.541667 5.708333 l 5.708333 5.750000 l 5.750000 5.916667 l 5.916667 5.916667 l 5.916667 6.083333 l 6.083333 6.125000 l 6.083333 6.250000 l 6.250000 6.291667 l 6.291667 6.458333 l 6.625000 6.458333 l 6.625000 6.625000 l 6.791667 6.666667 l 6.791667 6.791667 l 6.958333 6.833333 l 7.000000 7.000000 l 7.166667 7.000000 l 7.208333 7.208333 l 7.500000 7.208333 l 7.541667 7.375000 l 7.708333 7.375000 l 7.708333 7.708333 l 7.541667 7.708333 l 7.500000 7.875000 l 6.666667 7.875000 l 6.666667 7.750000 l 6.458333 7.708333 l 6.458333 7.541667 l 6.291667 7.500000 l 6.291667 7.375000 l 6.125000 7.333333 l 6.083333 7.166667 l 5.958333 7.166667 l 5.958333 7.000000 l 5.750000 6.958333 l 5.750000 6.833333 l 5.583333 6.791667 l 5.541667 6.625000 l 5.416667 6.625000 l 5.416667 6.458333 l 5.208333 6.416667 l 5.208333 6.291667 l 5.041667 6.250000 l 5.000000 6.083333 l 4.875000 6.083333 l 4.875000 5.916667 l 4.666667 5.875000 l 4.666667 5.750000 l 4.500000 5.708333 l 4.458333 5.541667 l 4.333333 5.541667 l 4.291667 5.333333 l 4.125000 5.333333 l 4.125000 5.041667 l 3.958333 5.000000 l 3.916667 4.833333 l 3.583333 4.833333 l 3.583333 4.666667 l 3.416667 4.625000 l 3.375000 4.458333 l 3.041667 4.458333 l 3.041667 4.333333 l 2.875000 4.291667 l 2.833333 4.333333 l 2.833333 4.625000 l 3.000000 4.666667 l 3.000000 4.833333 l 3.208333 4.875000 l 3.250000 5.041667 l 3.541667 5.041667 l 3.583333 5.208333 l 3.750000 5.208333 l 3.750000 5.333333 l 3.916667 5.375000 l 3.916667 5.541667 l 4.083333 5.583333 l 4.125000 5.750000 l 4.291667 5.750000 l 4.291667 5.875000 l 4.458333 5.916667 l 4.458333 6.083333 l 4.625000 6.125000 l 4.666667 6.291667 l 4.833333 6.291667 l 4.833333 6.416667 l 5.000000 6.458333 l 5.000000 6.625000 l 5.166667 6.666667 l 5.208333 6.833333 l 5.375000 6.833333 l 5.375000 6.958333 l 5.541667 7.000000 l 5.541667 7.166667 l 5.708333 7.208333 l 5.708333 7.500000 l 5.916667 7.541667 l 5.916667 7.875000 l 5.750000 7.875000 l 5.708333 8.041667 l 5.041667 8.041667 l 5.000000 7.875000 l 4.666667 7.875000 l 4.666667 7.750000 l 4.500000 7.708333 l 4.500000 7.375000 l 4.333333 7.333333 l 4.291667 7.166667 l 4.125000 7.166667 l 4.125000 7.000000 l 3.958333 6.958333 l 3.958333 6.666667 l 3.791667 6.625000 l 3.750000 6.416667 l 3.583333 6.416667 l 3.583333 6.125000 l 3.416667 6.083333 l 3.416667 5.916667 l 3.250000 5.875000 l 3.208333 5.708333 l 3.041667 5.708333 l 3.041667 5.583333 l 2.875000 5.541667 l 2.833333 5.333333 l 2.708333 5.333333 l 2.708333 5.041667 l 2.500000 5.000000 l 2.500000 4.875000 l 2.333333 4.833333 l 2.333333 4.666667 l 2.166667 4.625000 l 2.125000 4.458333 l 1.791667 4.458333 l 1.750000 4.291667 l 1.250000 4.291667 l 1.208333 4.083333 l 0.916667 4.083333 l 0.916667 3.958333 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.541667 3.583333 l 0.375000 3.541667 l 0.375000 3.041667 l 0.166667 3.000000 l 0.166667 1.958333 l 0.000000 1.916667 l 0.000000 1.416667 l 0.166667 1.375000 l 0.166667 1.083333 l 0.333333 1.083333 l 0.375000 0.875000 l 0.500000 0.875000 l 0.541667 0.708333 l 0.708333 0.666667 l 0.708333 0.541667 l 0.875000 0.541667 l 0.916667 0.375000 l 1.208333 0.375000 l 1.250000 0.166667 l 1.750000 0.166667 l 1.791667 0.000000 l 3.208333 0.000000 l 3.208333 0.125000 l 3.375000 0.166667 l 3.375000 0.333333 l 3.541667 0.375000 l 3.583333 0.541667 l 3.750000 0.541667 l 3.750000 0.666667 l 3.916667 0.708333 l 3.958333 0.875000 l 4.083333 0.875000 l 4.083333 1.375000 l 4.291667 1.416667 l 4.291667 2.666667 l 4.083333 2.708333 l 4.083333 3.208333 l 4.125000 3.250000 l 4.458333 3.250000 l 4.500000 3.416667 l 4.833333 3.416667 l 4.833333 3.541667 l 5.000000 3.583333 l 5.041667 3.791667 l 5.375000 3.791667 l 5.375000 3.916667 l 5.541667 3.958333 l 5.583333 4.125000 l 5.916667 4.125000 l 5.916667 4.291667 l 6.083333 4.333333 l 6.125000 4.500000 l 6.416667 4.500000 l 6.458333 4.666667 l 6.625000 4.666667 l 6.625000 4.833333 l 6.791667 4.875000 l 6.791667 5.000000 l 6.958333 5.041667 l 7.000000 5.208333 l 7.166667 5.208333 l 7.166667 5.333333 l 7.333333 5.375000 l 7.333333 5.541667 l 7.500000 5.583333 l 7.541667 5.750000 l 7.875000 5.750000 l 7.875000 5.875000 l 8.041667 5.916667 l 8.041667 6.083333 l 8.250000 6.125000 l 8.250000 6.250000 l 8.416667 6.291667 l 8.458333 6.458333 l 8.583333 6.458333 l h 1.625000 3.583333 m 2.666667 3.583333 l 2.708333 3.416667 l 3.000000 3.416667 l 3.041667 3.250000 l 3.208333 3.250000 l 3.250000 3.041667 l 3.416667 3.000000 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.625000 l 3.041667 1.583333 l 3.041667 1.416667 l 2.875000 1.375000 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.500000 1.041667 l 2.458333 0.833333 l 1.625000 0.833333 l 1.583333 1.041667 l 1.458333 1.041667 l 1.416667 1.208333 l 1.250000 1.208333 l 1.208333 1.375000 l 1.041667 1.416667 l 1.041667 1.583333 l 0.875000 1.625000 l 0.875000 1.750000 l 0.666667 1.791667 l 0.666667 2.458333 l 0.875000 2.500000 l 0.875000 2.833333 l 1.041667 2.875000 l 1.041667 3.000000 l 1.208333 3.041667 l 1.208333 3.208333 l 1.416667 3.250000 l 1.416667 3.375000 l 1.583333 3.416667 l h f* Q}\kern8.583333bp}}
\GaussNewcommand{\CometThreeSixNineB}{\hbox{\vrule width0pt height8.083333bp depth0pt\pdfliteral{q 0 g 8.416667 7.541667 m 8.083333 7.541667 l 8.083333 7.375000 l 7.916667 7.333333 l 7.916667 7.208333 l 7.750000 7.166667 l 7.708333 7.000000 l 7.583333 7.000000 l 7.541667 6.791667 l 7.375000 6.791667 l 7.333333 6.625000 l 7.041667 6.625000 l 7.000000 6.666667 l 7.000000 7.000000 l 7.166667 7.041667 l 7.208333 7.208333 l 7.541667 7.208333 l 7.541667 7.333333 l 7.708333 7.375000 l 7.708333 7.708333 l 7.583333 7.708333 l 7.541667 7.875000 l 6.666667 7.875000 l 6.625000 7.708333 l 6.291667 7.708333 l 6.250000 7.541667 l 5.958333 7.541667 l 5.916667 7.708333 l 5.750000 7.708333 l 5.708333 7.875000 l 5.541667 7.916667 l 5.541667 8.083333 l 5.208333 8.083333 l 5.166667 7.875000 l 4.875000 7.875000 l 4.833333 7.708333 l 4.666667 7.708333 l 4.666667 7.583333 l 4.500000 7.541667 l 4.500000 7.375000 l 4.333333 7.333333 l 4.291667 7.166667 l 4.125000 7.166667 l 4.125000 7.041667 l 3.958333 7.000000 l 3.958333 6.833333 l 3.791667 6.791667 l 3.750000 6.625000 l 3.583333 6.625000 l 3.583333 6.291667 l 3.416667 6.250000 l 3.416667 6.125000 l 3.250000 6.083333 l 3.208333 5.916667 l 3.041667 5.916667 l 3.041667 5.750000 l 2.875000 5.708333 l 2.875000 5.416667 l 2.708333 5.375000 l 2.708333 5.208333 l 2.541667 5.166667 l 2.500000 5.000000 l 2.333333 5.000000 l 2.333333 4.875000 l 2.166667 4.833333 l 2.125000 4.666667 l 2.000000 4.666667 l 1.958333 4.458333 l 1.791667 4.458333 l 1.750000 4.291667 l 1.250000 4.291667 l 1.208333 4.125000 l 0.916667 4.125000 l 0.916667 3.958333 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.500000 3.583333 l 0.375000 3.583333 l 0.375000 3.250000 l 0.166667 3.208333 l 0.166667 2.708333 l 0.000000 2.666667 l 0.000000 1.625000 l 0.166667 1.583333 l 0.166667 1.250000 l 0.333333 1.250000 l 0.375000 1.083333 l 0.541667 1.041667 l 0.541667 0.708333 l 0.666667 0.708333 l 0.708333 0.541667 l 1.041667 0.541667 l 1.083333 0.375000 l 1.250000 0.333333 l 1.250000 0.208333 l 1.458333 0.166667 l 1.458333 0.000000 l 3.000000 0.000000 l 3.000000 0.166667 l 3.208333 0.208333 l 3.208333 0.333333 l 3.375000 0.375000 l 3.375000 0.500000 l 3.541667 0.541667 l 3.583333 0.708333 l 3.750000 0.708333 l 3.750000 0.875000 l 3.916667 0.916667 l 3.958333 1.083333 l 4.083333 1.083333 l 4.083333 1.416667 l 4.291667 1.458333 l 4.291667 2.500000 l 4.083333 2.541667 l 4.083333 3.041667 l 4.291667 3.083333 l 4.333333 3.250000 l 4.625000 3.250000 l 4.666667 3.416667 l 5.166667 3.416667 l 5.166667 3.583333 l 5.375000 3.625000 l 5.416667 3.791667 l 5.708333 3.791667 l 5.708333 3.916667 l 5.916667 3.958333 l 5.916667 4.125000 l 6.083333 4.166667 l 6.083333 4.291667 l 6.250000 4.333333 l 6.291667 4.500000 l 6.458333 4.500000 l 6.458333 4.666667 l 6.625000 4.708333 l 6.625000 4.833333 l 6.791667 4.875000 l 6.833333 5.041667 l 7.000000 5.041667 l 7.000000 5.166667 l 7.166667 5.208333 l 7.166667 5.375000 l 7.333333 5.416667 l 7.375000 5.583333 l 7.541667 5.583333 l 7.541667 5.708333 l 7.708333 5.750000 l 7.750000 5.958333 l 8.041667 5.958333 l 8.083333 6.125000 l 8.250000 6.125000 l 8.250000 6.250000 l 8.416667 6.291667 l 8.416667 6.458333 l 8.583333 6.500000 l 8.583333 6.791667 l 8.791667 6.833333 l 8.791667 7.166667 l 8.625000 7.166667 l 8.583333 7.333333 l 8.416667 7.375000 l h 1.458333 3.625000 m 2.125000 3.625000 l 2.166667 3.416667 l 2.833333 3.416667 l 2.875000 3.250000 l 3.000000 3.250000 l 3.041667 3.083333 l 3.208333 3.083333 l 3.250000 2.875000 l 3.416667 2.833333 l 3.416667 2.541667 l 3.250000 2.500000 l 3.250000 1.625000 l 3.041667 1.583333 l 3.041667 1.458333 l 2.875000 1.416667 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.166667 1.041667 l 2.125000 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 1.041667 1.083333 l 1.041667 1.416667 l 0.916667 1.416667 l 0.875000 1.583333 l 0.666667 1.625000 l 0.666667 1.958333 l 0.500000 2.000000 l 0.500000 2.500000 l 0.666667 2.541667 l 0.666667 2.833333 l 0.875000 2.875000 l 0.875000 3.041667 l 1.041667 3.083333 l 1.041667 3.208333 l 1.208333 3.250000 l 1.250000 3.416667 l 1.416667 3.416667 l h 3.916667 5.416667 m 3.958333 5.375000 l 3.958333 5.041667 l 3.791667 5.000000 l 3.750000 4.833333 l 3.583333 4.833333 l 3.541667 4.666667 l 3.250000 4.666667 l 3.250000 4.500000 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.000000 l 3.375000 5.041667 l 3.416667 5.208333 l 3.750000 5.208333 l 3.750000 5.375000 l h 6.833333 6.458333 m 6.833333 6.291667 l 6.666667 6.250000 l 6.666667 6.125000 l 6.500000 6.083333 l 6.458333 5.916667 l 6.291667 5.916667 l 6.291667 5.750000 l 6.125000 5.708333 l 6.125000 5.583333 l 5.958333 5.541667 l 5.916667 5.375000 l 5.750000 5.375000 l 5.708333 5.166667 l 5.416667 5.166667 l 5.375000 5.000000 l 5.208333 5.000000 l 5.208333 4.875000 l 5.041667 4.833333 l 5.000000 4.666667 l 4.875000 4.666667 l 4.875000 4.500000 l 4.666667 4.458333 l 4.666667 4.333333 l 4.500000 4.291667 l 4.500000 4.166667 l 4.333333 4.125000 l 4.333333 3.958333 l 4.125000 3.916667 l 4.125000 3.791667 l 3.958333 3.750000 l 3.916667 3.583333 l 3.583333 3.583333 l 3.541667 3.750000 l 3.375000 3.791667 l 3.375000 3.916667 l 3.541667 3.958333 l 3.541667 4.125000 l 3.750000 4.166667 l 3.791667 4.333333 l 4.083333 4.333333 l 4.125000 4.500000 l 4.291667 4.500000 l 4.333333 4.708333 l 4.625000 4.708333 l 4.666667 4.875000 l 4.833333 4.875000 l 4.833333 5.000000 l 5.000000 5.041667 l 5.041667 5.208333 l 5.166667 5.208333 l 5.166667 5.375000 l 5.375000 5.416667 l 5.375000 5.541667 l 5.541667 5.583333 l 5.541667 5.708333 l 5.708333 5.750000 l 5.708333 5.916667 l 5.916667 5.958333 l 5.916667 6.083333 l 6.083333 6.125000 l 6.125000 6.291667 l 6.458333 6.291667 l 6.500000 6.500000 l 6.791667 6.500000 l h 5.541667 7.041667 m 5.583333 7.000000 l 5.583333 6.666667 l 5.416667 6.625000 l 5.375000 6.458333 l 5.208333 6.458333 l 5.208333 6.291667 l 5.041667 6.250000 l 5.041667 6.125000 l 4.875000 6.083333 l 4.833333 5.916667 l 4.666667 5.916667 l 4.666667 5.750000 l 4.500000 5.708333 l 4.500000 5.583333 l 4.333333 5.541667 l 4.291667 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 4.083333 5.583333 l 4.083333 5.916667 l 4.291667 5.958333 l 4.333333 6.125000 l 4.625000 6.125000 l 4.625000 6.250000 l 4.833333 6.291667 l 4.833333 6.458333 l 5.000000 6.500000 l 5.000000 6.625000 l 5.166667 6.666667 l 5.208333 6.833333 l 5.375000 6.833333 l 5.416667 7.041667 l h f* Q}\kern8.791667bp}}
\GaussNewcommand{\CometThreeSixNineC}{\hbox{\vrule width0pt height8.250000bp depth0pt\pdfliteral{q 0 g 8.625000 7.541667 m 8.458333 7.541667 l 8.416667 7.708333 l 8.125000 7.708333 l 8.125000 7.583333 l 7.916667 7.541667 l 7.875000 7.375000 l 7.583333 7.375000 l 7.583333 7.041667 l 7.375000 7.000000 l 7.333333 6.833333 l 7.041667 6.833333 l 7.041667 6.666667 l 6.833333 6.625000 l 6.833333 6.500000 l 6.666667 6.458333 l 6.625000 6.291667 l 6.500000 6.291667 l 6.500000 6.125000 l 6.291667 6.083333 l 6.291667 5.958333 l 6.125000 5.916667 l 6.083333 5.750000 l 5.958333 5.750000 l 5.958333 5.583333 l 5.750000 5.541667 l 5.750000 5.416667 l 5.583333 5.375000 l 5.541667 5.208333 l 5.416667 5.208333 l 5.416667 5.041667 l 5.250000 5.000000 l 5.208333 4.833333 l 5.041667 4.833333 l 5.000000 4.666667 l 4.875000 4.666667 l 4.833333 4.458333 l 4.500000 4.458333 l 4.500000 4.333333 l 4.333333 4.291667 l 4.291667 4.125000 l 4.166667 4.125000 l 4.125000 3.916667 l 3.958333 3.916667 l 3.916667 3.750000 l 3.625000 3.750000 l 3.583333 3.916667 l 3.375000 3.958333 l 3.416667 4.166667 l 3.583333 4.166667 l 3.625000 4.333333 l 3.916667 4.333333 l 3.958333 4.500000 l 4.125000 4.500000 l 4.125000 4.666667 l 4.291667 4.708333 l 4.291667 4.833333 l 4.458333 4.875000 l 4.500000 5.041667 l 4.666667 5.041667 l 4.666667 5.208333 l 4.833333 5.250000 l 4.875000 5.416667 l 5.208333 5.416667 l 5.208333 5.541667 l 5.375000 5.583333 l 5.375000 5.750000 l 5.541667 5.791667 l 5.541667 5.916667 l 5.708333 5.958333 l 5.750000 6.125000 l 5.916667 6.125000 l 5.916667 6.291667 l 6.083333 6.333333 l 6.083333 6.458333 l 6.250000 6.500000 l 6.291667 6.666667 l 6.458333 6.666667 l 6.500000 6.875000 l 6.791667 6.875000 l 6.833333 7.041667 l 7.000000 7.041667 l 7.000000 7.166667 l 7.166667 7.208333 l 7.166667 7.375000 l 7.333333 7.416667 l 7.375000 7.583333 l 7.708333 7.583333 l 7.708333 7.708333 l 7.541667 7.750000 l 7.541667 8.083333 l 6.666667 8.083333 l 6.625000 7.916667 l 6.291667 7.916667 l 6.291667 7.750000 l 6.125000 7.708333 l 6.083333 7.541667 l 5.916667 7.583333 l 5.916667 7.916667 l 5.750000 7.916667 l 5.708333 8.083333 l 5.541667 8.125000 l 5.541667 8.250000 l 5.041667 8.250000 l 5.000000 8.083333 l 4.708333 8.083333 l 4.666667 7.916667 l 4.500000 7.916667 l 4.500000 7.583333 l 4.333333 7.541667 l 4.333333 7.416667 l 4.166667 7.375000 l 4.166667 7.208333 l 3.958333 7.166667 l 3.958333 7.041667 l 3.791667 7.000000 l 3.750000 6.833333 l 3.625000 6.833333 l 3.625000 6.500000 l 3.416667 6.458333 l 3.416667 6.333333 l 3.250000 6.291667 l 3.250000 6.125000 l 3.083333 6.083333 l 3.041667 5.916667 l 2.875000 5.916667 l 2.833333 5.750000 l 2.708333 5.750000 l 2.708333 5.416667 l 2.541667 5.375000 l 2.500000 5.208333 l 2.333333 5.208333 l 2.333333 5.041667 l 2.166667 5.000000 l 2.166667 4.875000 l 2.000000 4.833333 l 1.958333 4.666667 l 1.625000 4.666667 l 1.583333 4.458333 l 1.083333 4.458333 l 1.083333 4.333333 l 0.916667 4.291667 l 0.875000 4.125000 l 0.708333 4.125000 l 0.708333 3.958333 l 0.541667 3.916667 l 0.500000 3.750000 l 0.375000 3.750000 l 0.375000 3.458333 l 0.208333 3.416667 l 0.208333 2.708333 l 0.000000 2.666667 l 0.000000 1.458333 l 0.166667 1.458333 l 0.208333 1.291667 l 0.375000 1.250000 l 0.375000 0.916667 l 0.500000 0.916667 l 0.541667 0.750000 l 0.708333 0.708333 l 0.708333 0.541667 l 0.916667 0.500000 l 0.916667 0.375000 l 1.416667 0.375000 l 1.458333 0.208333 l 1.958333 0.208333 l 2.000000 0.000000 l 2.833333 0.000000 l 2.833333 0.166667 l 3.041667 0.208333 l 3.083333 0.375000 l 3.375000 0.375000 l 3.416667 0.541667 l 3.583333 0.541667 l 3.583333 0.708333 l 3.750000 0.750000 l 3.750000 1.041667 l 3.916667 1.083333 l 3.958333 1.291667 l 4.125000 1.291667 l 4.125000 1.791667 l 4.291667 1.833333 l 4.291667 2.500000 l 4.125000 2.541667 l 4.125000 2.875000 l 3.958333 2.875000 l 3.916667 3.041667 l 4.125000 3.083333 l 4.125000 3.208333 l 4.291667 3.250000 l 4.291667 3.416667 l 4.458333 3.458333 l 4.500000 3.625000 l 4.666667 3.625000 l 4.708333 3.791667 l 5.000000 3.791667 l 5.041667 3.958333 l 5.375000 3.958333 l 5.375000 4.125000 l 5.541667 4.166667 l 5.541667 4.291667 l 5.708333 4.333333 l 5.750000 4.500000 l 5.916667 4.500000 l 5.916667 4.666667 l 6.083333 4.708333 l 6.125000 4.875000 l 6.458333 4.875000 l 6.458333 5.000000 l 6.625000 5.041667 l 6.625000 5.208333 l 6.791667 5.250000 l 6.833333 5.416667 l 7.166667 5.416667 l 7.166667 5.541667 l 7.333333 5.583333 l 7.333333 5.750000 l 7.541667 5.791667 l 7.541667 5.916667 l 7.708333 5.958333 l 7.750000 6.125000 l 7.875000 6.125000 l 7.916667 6.333333 l 8.250000 6.333333 l 8.250000 6.458333 l 8.416667 6.500000 l 8.458333 6.666667 l 8.625000 6.666667 l h 1.458333 3.791667 m 2.500000 3.791667 l 2.541667 3.625000 l 2.833333 3.625000 l 2.875000 3.458333 l 3.208333 3.458333 l 3.250000 3.416667 l 3.250000 3.083333 l 3.416667 3.041667 l 3.416667 2.541667 l 3.250000 2.500000 l 3.250000 1.833333 l 3.083333 1.791667 l 3.041667 1.583333 l 2.875000 1.583333 l 2.875000 1.291667 l 2.708333 1.250000 l 2.666667 1.041667 l 1.250000 1.041667 l 1.208333 1.250000 l 1.083333 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 1.791667 l 0.666667 1.833333 l 0.666667 3.041667 l 0.875000 3.083333 l 0.875000 3.208333 l 1.041667 3.250000 l 1.041667 3.416667 l 1.208333 3.458333 l 1.250000 3.625000 l 1.416667 3.625000 l h 5.750000 7.375000 m 5.750000 7.041667 l 5.583333 7.000000 l 5.541667 6.833333 l 5.416667 6.833333 l 5.416667 6.666667 l 5.250000 6.625000 l 5.208333 6.458333 l 5.041667 6.458333 l 5.041667 6.333333 l 4.875000 6.291667 l 4.875000 6.125000 l 4.708333 6.083333 l 4.666667 5.916667 l 4.500000 5.916667 l 4.500000 5.791667 l 4.333333 5.750000 l 4.333333 5.583333 l 4.166667 5.541667 l 4.125000 5.375000 l 3.958333 5.375000 l 3.958333 5.250000 l 3.791667 5.208333 l 3.791667 5.041667 l 3.625000 5.000000 l 3.583333 4.833333 l 3.416667 4.833333 l 3.375000 4.666667 l 2.875000 4.666667 l 2.833333 4.708333 l 2.833333 4.833333 l 3.041667 4.875000 l 3.041667 5.000000 l 3.208333 5.041667 l 3.208333 5.208333 l 3.375000 5.250000 l 3.416667 5.416667 l 3.583333 5.416667 l 3.583333 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.916667 5.791667 l 3.958333 5.958333 l 4.125000 5.958333 l 4.125000 6.083333 l 4.291667 6.125000 l 4.291667 6.291667 l 4.458333 6.333333 l 4.500000 6.500000 l 4.666667 6.500000 l 4.666667 6.625000 l 4.833333 6.666667 l 4.833333 6.833333 l 5.000000 6.875000 l 5.041667 7.041667 l 5.208333 7.041667 l 5.250000 7.208333 l 5.541667 7.208333 l 5.583333 7.416667 l h f* Q}\kern8.625000bp}}
\GaussNewcommand{\CometThreeSixNineD}{\hbox{\vrule width0pt height8.250000bp depth0pt\pdfliteral{q 0 g 8.416667 7.708333 m 8.083333 7.708333 l 8.083333 7.583333 l 7.916667 7.541667 l 7.916667 7.375000 l 7.750000 7.333333 l 7.708333 7.166667 l 7.541667 7.166667 l 7.541667 7.041667 l 7.375000 7.000000 l 7.375000 6.833333 l 7.208333 6.791667 l 7.166667 6.625000 l 6.833333 6.625000 l 6.833333 6.500000 l 6.666667 6.458333 l 6.666667 6.291667 l 6.458333 6.250000 l 6.458333 6.125000 l 6.291667 6.083333 l 6.250000 5.916667 l 6.125000 5.916667 l 6.125000 5.750000 l 5.958333 5.708333 l 5.916667 5.541667 l 5.750000 5.541667 l 5.750000 5.416667 l 5.583333 5.375000 l 5.583333 5.208333 l 5.416667 5.166667 l 5.375000 5.000000 l 5.208333 5.000000 l 5.208333 4.875000 l 5.041667 4.833333 l 5.041667 4.666667 l 4.875000 4.625000 l 4.833333 4.458333 l 4.500000 4.458333 l 4.500000 4.333333 l 4.333333 4.291667 l 4.333333 4.125000 l 4.125000 4.083333 l 4.125000 3.958333 l 3.958333 3.916667 l 3.916667 3.750000 l 3.583333 3.750000 l 3.541667 3.791667 l 3.541667 4.083333 l 3.750000 4.125000 l 3.791667 4.333333 l 4.083333 4.333333 l 4.125000 4.500000 l 4.291667 4.500000 l 4.291667 4.625000 l 4.458333 4.666667 l 4.458333 4.833333 l 4.625000 4.875000 l 4.666667 5.041667 l 4.833333 5.041667 l 4.833333 5.166667 l 5.000000 5.208333 l 5.000000 5.375000 l 5.166667 5.416667 l 5.208333 5.583333 l 5.375000 5.583333 l 5.375000 5.708333 l 5.541667 5.750000 l 5.541667 5.916667 l 5.708333 5.958333 l 5.750000 6.125000 l 5.916667 6.125000 l 5.958333 6.291667 l 6.250000 6.291667 l 6.250000 6.458333 l 6.416667 6.500000 l 6.458333 6.666667 l 6.625000 6.666667 l 6.625000 6.791667 l 6.791667 6.833333 l 6.791667 7.000000 l 6.958333 7.041667 l 7.000000 7.208333 l 7.166667 7.208333 l 7.166667 7.333333 l 7.333333 7.375000 l 7.375000 7.583333 l 7.500000 7.583333 l 7.500000 8.041667 l 6.833333 8.041667 l 6.833333 7.916667 l 6.666667 7.875000 l 6.625000 7.708333 l 6.291667 7.708333 l 6.291667 7.583333 l 6.125000 7.541667 l 6.125000 7.375000 l 5.958333 7.333333 l 5.958333 7.041667 l 5.750000 7.000000 l 5.750000 6.833333 l 5.583333 6.791667 l 5.583333 6.666667 l 5.416667 6.625000 l 5.375000 6.458333 l 5.041667 6.458333 l 5.041667 6.291667 l 4.875000 6.250000 l 4.833333 6.083333 l 4.666667 6.083333 l 4.666667 5.958333 l 4.500000 5.916667 l 4.500000 5.750000 l 4.333333 5.708333 l 4.291667 5.541667 l 4.125000 5.541667 l 4.125000 5.416667 l 3.958333 5.375000 l 3.958333 5.208333 l 3.791667 5.166667 l 3.750000 5.000000 l 3.583333 5.000000 l 3.583333 4.666667 l 3.541667 4.625000 l 3.250000 4.625000 l 3.208333 4.458333 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.166667 l 3.375000 5.208333 l 3.375000 5.375000 l 3.541667 5.416667 l 3.583333 5.583333 l 3.916667 5.583333 l 3.916667 5.708333 l 4.083333 5.750000 l 4.083333 5.916667 l 4.291667 5.958333 l 4.291667 6.083333 l 4.458333 6.125000 l 4.500000 6.291667 l 4.625000 6.291667 l 4.625000 6.458333 l 4.833333 6.500000 l 4.833333 6.625000 l 5.000000 6.666667 l 5.000000 7.000000 l 5.166667 7.041667 l 5.208333 7.208333 l 5.375000 7.208333 l 5.375000 7.333333 l 5.541667 7.375000 l 5.541667 7.541667 l 5.708333 7.583333 l 5.750000 7.750000 l 5.916667 7.750000 l 5.916667 8.041667 l 5.750000 8.041667 l 5.708333 8.250000 l 5.208333 8.250000 l 5.166667 8.041667 l 4.875000 8.041667 l 4.833333 7.875000 l 4.666667 7.875000 l 4.666667 7.750000 l 4.500000 7.708333 l 4.458333 7.541667 l 4.333333 7.541667 l 4.333333 7.208333 l 4.125000 7.166667 l 4.125000 7.041667 l 3.958333 7.000000 l 3.958333 6.833333 l 3.791667 6.791667 l 3.750000 6.625000 l 3.583333 6.625000 l 3.583333 6.291667 l 3.416667 6.250000 l 3.416667 6.125000 l 3.250000 6.083333 l 3.208333 5.916667 l 3.041667 5.916667 l 3.041667 5.750000 l 2.875000 5.708333 l 2.875000 5.583333 l 2.708333 5.541667 l 2.666667 5.375000 l 2.500000 5.375000 l 2.500000 5.041667 l 2.333333 5.000000 l 2.291667 4.833333 l 2.166667 4.833333 l 2.166667 4.666667 l 1.958333 4.625000 l 1.916667 4.458333 l 1.416667 4.458333 l 1.375000 4.291667 l 1.083333 4.291667 l 1.083333 4.125000 l 0.916667 4.083333 l 0.875000 3.916667 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.500000 3.541667 l 0.375000 3.541667 l 0.375000 3.083333 l 0.166667 3.041667 l 0.166667 2.708333 l 0.000000 2.666667 l 0.000000 1.625000 l 0.166667 1.583333 l 0.166667 1.250000 l 0.375000 1.208333 l 0.375000 0.916667 l 0.541667 0.875000 l 0.541667 0.708333 l 0.666667 0.708333 l 0.708333 0.541667 l 1.041667 0.541667 l 1.083333 0.375000 l 1.375000 0.375000 l 1.416667 0.166667 l 2.125000 0.166667 l 2.166667 0.000000 l 2.666667 0.000000 l 2.708333 0.166667 l 3.000000 0.166667 l 3.041667 0.375000 l 3.375000 0.375000 l 3.375000 0.500000 l 3.541667 0.541667 l 3.583333 0.708333 l 3.750000 0.708333 l 3.750000 0.875000 l 3.916667 0.916667 l 3.958333 1.083333 l 4.083333 1.083333 l 4.083333 1.583333 l 4.291667 1.625000 l 4.291667 2.666667 l 4.083333 2.708333 l 4.083333 3.208333 l 4.291667 3.250000 l 4.291667 3.375000 l 4.458333 3.416667 l 4.500000 3.583333 l 4.833333 3.583333 l 4.833333 3.750000 l 5.000000 3.791667 l 5.000000 3.916667 l 5.166667 3.958333 l 5.208333 4.125000 l 5.541667 4.125000 l 5.541667 4.291667 l 5.708333 4.333333 l 5.750000 4.500000 l 5.916667 4.500000 l 5.958333 4.666667 l 6.250000 4.666667 l 6.250000 4.833333 l 6.416667 4.875000 l 6.458333 5.041667 l 6.625000 5.041667 l 6.625000 5.166667 l 6.791667 5.208333 l 6.833333 5.416667 l 7.166667 5.416667 l 7.166667 5.541667 l 7.333333 5.583333 l 7.375000 5.750000 l 7.500000 5.750000 l 7.500000 5.916667 l 7.708333 5.958333 l 7.708333 6.083333 l 7.875000 6.125000 l 7.916667 6.291667 l 8.041667 6.291667 l 8.083333 6.500000 l 8.416667 6.500000 l 8.416667 6.625000 l 8.583333 6.666667 l 8.583333 7.541667 l 8.458333 7.541667 l h 1.625000 3.791667 m 2.125000 3.791667 l 2.166667 3.583333 l 2.833333 3.583333 l 2.875000 3.416667 l 3.041667 3.375000 l 3.041667 3.250000 l 3.208333 3.250000 l 3.250000 3.083333 l 3.416667 3.041667 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.791667 l 3.041667 1.750000 l 3.041667 1.458333 l 2.875000 1.416667 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.166667 1.041667 l 2.125000 0.875000 l 1.416667 0.875000 l 1.375000 1.041667 l 1.250000 1.041667 l 1.208333 1.208333 l 1.041667 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 1.750000 l 0.666667 1.791667 l 0.666667 2.833333 l 0.875000 2.875000 l 0.875000 3.041667 l 1.041667 3.083333 l 1.041667 3.375000 l 1.083333 3.416667 l 1.375000 3.416667 l 1.416667 3.583333 l 1.583333 3.583333 l h f* Q}\kern8.583333bp}}

\par\indent Durch Kreismicrometer erhielt Herr Professor \textsc{Gauss} fünf Orte des Cometen;
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}
\Needspace{8\baselineskip}\par\indent Von \textsc{Harding} erhielten wir eine Meridianbeobachtung des Cometen
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{370}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE\par}%
\makebox[12mm][r]{{\large\bfseries 365}}\par\nobreak\medskip
\par\indent Aus den Beobachtungen vom 7. 9. 11. April berechnete Prof. \textsc{Gauss} und sein geschickter Schüler Hr. \textsc{Enke} folgende Elemente:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent Bald nachher erhielten wir von \textsc{Gauss} zweite, aus den Beobachtungen vom 7. 11. und 14. April berechnete Elemente:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Bewegung rückläufig.

\par\indent Auch diese Elemente, schrieb uns letzterer bei deren Übersendung, bedürfen schon wieder einer Verbesserung, da sie am 21. April schon $9^{\prime}$ differirten. Herr \textsc{Enke} ist jetzt mit dieser Verbesserung beschäftigt.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-370-lower}{}\label{native-370-lower}
\begin{center}\large INSTRUMENTE.\end{center}
\begin{center}\parbox{.90\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 75. Seite 745..752. 1813. Mai 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent In der Sitzung der königl. Societät der Wissenschaften am 3. April, in welcher der Professor \textsc{Eichhorn} die Vorlesung hielt, ertheilte der Professor \textsc{Gauss} eine Nachricht von zwei neuen astronomischen Instrumenten, welche die hiesige Sternwarte aus der Werkstatt des berühmten Künstlers Hrn. Salinenrath \textsc{Reichenbach} in München seit einigen Monaten besitzt, und legte zugleich die Erstlinge der damit angestellten Beobachtungen vor.

\par\indent Das \emph{erstere} ist ein Repetitionskreis mit zwei Fernröhren, von 12 Zoll Durchmesser. Man bewundert an diesem Kunstwerke eben so sehr die Feinheit und Genauigkeit der Theilung, die fast unglaubliche Empfindlichkeit der Libellen, die Vollkommenheit der Fernröhre, als die Accuratesse und Schönheit der Ausarbeitung aller einzelnen Theile des Instruments, die Leichtigkeit aller der vielfältigen Bewegungen und die mancherlei sinnreich angeordneten Vorrichtungen, wodurch der geniale Künstler für die Bequemlichkeit des Beobachters gesorgt hat.

\par\indent Der Hauptkreis ist auf eingelegtem Silber unmittelbar von 5 zu 5 Minuten getheilt, und jeder der vier Nonien theilt einen solchen Theil wiederum in 75 Theile, also von 4 zu 4 Secunden. Diese Nonien, unter rechten Winkeln von einander abstehend, befinden sich, in derselben Ebene mit dem Gradbogen, auf einem vollständigen zweiten Kreise, der sich innerhalb des erstern so vollkommen concentrisch bewegt, dass er, obgleich mit blossen Augen gar kein Zwischenraum wahrgenommen wird,
\par
\fancypagestyle{gaussVIGathering67}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{67}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering67}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{371}%
\makebox[12mm][l]{{\large\bfseries 366}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent doch jenen nirgends berührt, und daher die Bewegung mit grösster Leichtigkeit von statten
geht. Auch durch die absichtlich etwas schief gestellten Microscope bemerkt man diesen
Zwischenraum nicht, sondern die Striche der Nonien scheinen unmittelbar an die Striche des
Gradbogens zu stossen. Dadurch wird die Genauigkeit des Ablesens sehr befördert, so wie
durch eine zweckmässige Beleuchtung, und durch ungemeine Zartheit und Gleichheit der
Theilstriche, und man kann füglich 2, ja allenfalls einzelne Secunden, schätzen. Die vier
Nonien weichen nie mehr als ein paar Secunden von einander ab, wodurch sich sowohl die
Abwesenheit aller merklichen Excentricität, als die unübertreffliche Genauigkeit der
Eintheilung selbst beweist.

\begingroup\rightskip=0pt plus 1em \par\indent Die drei zum Kreise gehörigen Libellen sind von ausserordentlicher Empfindlichkeit.
Das Haupt-Niveau am hintern Fernrohr gibt auf eine Secunde Neigung einen Ausschlag von mehr
als Einer Pariser Linie. Diese so äusserst geringe und doch gleichförmige Krümmung im
Innern der Glasröhre, welche einen Halbmesser von mehr als 1400 Fuss voraussetzt, konnte nur
durch eine sehr künstliche und delicate Bearbeitung erhalten werden, und die Glasröhren sind
daher, um diese Krümmung nicht wieder zu verlieren, an ihren beiden Enden nicht
zugeschmolzen, sondern mit genau eingeschliffenen Glasstöpseln, worüber noch eine
Blasenhaut gezogen ist, auf das vollkommenste verschlossen.\par\endgroup

\par\indent Die beiden Fernröhre sind, obgleich sie nur eine Länge von 16 Zoll und eine
Oeffnung von 15 Linien haben, doch von ganz ausgezeichneter Güte, aufs vollkommenste
achromatisch, und vertragen bei ihrer ungemeinen Präcision starke Vergrösserungen. Das
Pointiren auf den feinen, im Brennpunkt eingezogenen, Spinnefäden geschieht daher mit
grosser Schärfe. Das vordere Fernrohr hat ein prismatisches Ocular, so dass beim
Höhenmessen das Auge immer durch horizontale Strahlen sieht, und daher hohe Sterne sich
eben so bequem, wie niedrige, beobachten lassen. Der Verlust an Licht ist dabei fast ganz
unmerklich.

\par\indent Alle die Schrauben, welche zur feinern Stellung dienen, sind mit grösster
Accuratesse gearbeitet. Auf die leiseste Berührung sprechen sie sogleich gehörig an, und
durch besondere Bremsschrauben ist auch auf die Zukunft allem todten Gange vorgebeugt.
Ihre Feinheit ist so gross, dass über 100 Gänge auf die Länge eines Zolls gehen.

\par\indent Wir übergehen, da hier nicht der Ort zu einer vollständigen Beschreibung des
Instruments ist, mehrere eben so sinnreiche als zweckmässige Vorrichtungen, welche den
\textsc{Reichenbach}schen Kreisen eigenthümlich sind, z.\,B. die Mittel, die Ebene des
Kreises auf das genaueste vertical zu stellen, die Gegenstände mit Leichtigkeit
aufzufinden und in das Gesichtsfeld zu bringen und dergl.

\par\indent Mehrere Umstände verzögerten den Anfang der astronomischen Beobachtungen mit
diesem Kreise bis zur Mitte des März. Von den Beobachtungen, welche seitdem Prof.
\textsc{Gauss}, mit Beihülfe des Hrn. Prof. \textsc{Harding}, der die Einstellung des
Niveaus besorgte, gemacht hat, theilen wir hier als Probe die Resultate für die Polhöhe
mit, die sich aus den beobachteten untern Culminationen des Polarsterns ergeben haben,
und deren schöne Uebereinstimmung am besten für die Vortrefflichkeit des Instruments
zeugt.

\Needspace{13\baselineskip}\begin{center}Polhöhe der Göttinger Sternwarte aus Beobachtungen des Polarsterns, in der untern Columination\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|r}
& 1813 & \shortstack{Anzahl der\\Beobachtungen} &\\\hline
März & 20 & 10 & $51^{\circ}\;31^{\prime}\;54^{\prime\prime}86$\\
& 22 & 18 & $55.73$\\
& 26 & 18 & $57.41$\\
& 31 & 18 & $56.25$\\
April & 3 & 18 & $56.55$\\
& 7 & 32 & $55.20$\\
& 8 & 22 & $57.33$\\
\end{tabular}\end{center}

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{372}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{{\large\bfseries 367}}\par\nobreak\medskip
\par\indent Das Mittel aus allen 136 Beobachtungen ist $51^{\circ}\,31^{\prime}\,56^{\prime\prime}20$, wovon das äusserste Resultat nur $1^{\prime\prime}34$ abweicht. Hievon geht noch ab $0^{\prime\prime}16$ Reduction auf den Mittelpunkt der Sternwarte, deren Polhöhe folglich $51^{\circ}\,31^{\prime}\,56^{\prime\prime}04$ wird, nur $2^{\prime\prime}$ grösser, als sie \textsc{Tob. Meyer} bestimmt hat. Dies Resultat ist noch abhängig von der Declination des Polarsterns, welche nach Hrn. von \textsc{Zach}'s Bestimmung zum Grunde gelegt ist, und wird daher vielleicht, wenn der Polarstern erst in der obern Culmination beobachtet werden kann, noch eine, aber gewiss sehr kleine, Modification erleiden. Hätte man für die Declination das Mittel aus von \textsc{Zach}'s, \textsc{Oriani}'s, \textsc{Bouvard}'s und \textsc{Pond}'s Bestimmungen (deren Extreme nur $\frac{3}{4}$ Secunden von einander abweichen) zum Grunde gelegt, oder \textsc{Pond}'s Bestimmung allein, welche mit diesem Mittel genau übereinstimmt, so wäre die Polhöhe noch um $0^{\prime\prime}44$ kleiner ausgefallen.

\par\indent Das \emph{zweite} Instrument, in seiner Art ein eben so bewundernswürdiges Meisterwerk, ist ein Repetitionstheodolith von 8 Zoll Durchmesser. Der Horizontalkreis ist unmittelbar von 10 zu 10 Minuten getheilt; jeder der vier Nonien gibt $10^{\prime\prime}$; kleinere Theile lassen sich noch schätzen. Auch hier sind die Nonien auf einer vollständigen Kreisscheibe innerhalb des getheilten Kreises, und mit diesem in derselben Ebene. Der innere oder Noniuskreis trägt zwei Stützen, auf welchen das Hauptfernrohr von 12 Zoll Länge und 13 Linien Oeffnung, gerade wie ein Passageninstrument, an einer horizontalen, in zwei vollkommen gleiche cylindrische stählerne Zapfen auslaufenden, Axe aufgehängt ist, und dessen Gesichtslinie auch, gerade wie die eines Mittagsfernrohres, durch Umlegen auf das genaueste auf diese Axe senkrecht gebracht werden kann. Um die Ebene des Kreises horizontal, und die erwähnte Axe ihr parallel zu stellen, dient ein an der Axe anzuhängendes Niveau, bei welchem 1 Secunde einen Ausschlag von einer halben Linie gibt. Das Fernrohr kann, ehe es den Horizontalkreis berührt, bis zu $40^{\circ}$ über und unter den Horizont geneigt werden, und diese Neigung wird an einem besondern Verticalkreise von 5 Zoll Durchmesser gemessen, dessen Nonius einzelne Minuten gibt, und an welchem halbe oder Drittelminuten sich noch schätzen lassen. Das zweite, untere Fernrohr ist dem obern ganz gleich, dient aber nur als Versicherungsfernrohr für den unbeweglichen Stand des Instruments. Es erregt Erstaunen, wie genau sich mit einem so kleinen Instrumente Winkel messen. lassen. Einzelne Messungen geben die Winkel allemal bis auf wenige Secunden genau, und durch Repetition kann man sich der wahren Werthe der Winkel bis auf $1^{\prime\prime}$, höchstens $2^{\prime\prime}$, versichern. Vorzüglich wichtig für den astronomischen Gebrauch ist die Leichtigkeit und Genauigkeit, womit man, vermittelst Beobachtung der Sonne oder der Fixsterne (wovon man die von der ersten Grösse mit Leichtigkeit am hellen Tage sieht), Azimuthe irdischer Gegenstände bestimmen kann, so wie diese, wenn sie für einen gewissen Standplatz einmal scharf ausgemittelt sind, wiederum zu bequemen und von der Refraction unabhängigen Zeitbestimmungen dienen können: ein Vortheil, der besonders in den Wintermonaten auf einer Sternwarte, welche kein Passageninstrument besitzt, sehr hoch anzuschlagen ist.

\par\indent Besonders erfreulich ist, dass die schönen Fernröhre an diesen Instrumenten, welche an Vollkommenheit den besten englischen von gleichen Dimensionen nichts nachgeben, sondern sie eher noch übertreffen, ganz deutschen Ursprunges sind: das Flintglas zu den Objectiven wird in Benedictbeuern verfertigt. --- [Dieser Anzeige hat \textsc{Gauss} ein Verzeichniss der Preise der in dem optischen Institute von \textsc{Reichenbach}, \textsc{Frauenhofer} und von \textsc{Utzschneider} verfertigten Sehwerkzeuge beigefügt, das hier in der Ausgab seiner Werke nicht mit aufgenommen ist.]

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{373}%
\makebox[12mm][l]{{\large\bfseries 368}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\enspace PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\large COMET.\end{center}
\begin{center}
\parbox{.73\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXVIII. Seite 97..99. 1813 Juli.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\GaussNewcommand{\CometThreeSevenThree}{\hbox{\vrule width0pt height7.875000bp depth0pt\pdfliteral{q 0 g 8.625000 7.125000 m 8.458333 7.125000 l 8.416667 7.333333 l 8.125000 7.333333 l 8.125000 7.166667 l 7.916667 7.125000 l 7.916667 7.000000 l 7.750000 6.958333 l 7.708333 6.791667 l 7.583333 6.791667 l 7.541667 6.583333 l 7.208333 6.583333 l 7.208333 6.458333 l 7.041667 6.416667 l 7.000000 6.250000 l 6.875000 6.250000 l 6.875000 6.083333 l 6.666667 6.041667 l 6.666667 5.916667 l 6.500000 5.875000 l 6.458333 5.708333 l 6.333333 5.708333 l 6.333333 5.541667 l 6.125000 5.500000 l 6.125000 5.375000 l 5.958333 5.333333 l 5.916667 5.166667 l 5.791667 5.166667 l 5.750000 4.958333 l 5.416667 4.958333 l 5.416667 4.833333 l 5.250000 4.791667 l 5.208333 4.625000 l 5.041667 4.625000 l 5.041667 4.500000 l 4.875000 4.458333 l 4.875000 4.291667 l 4.708333 4.250000 l 4.666667 4.083333 l 4.500000 4.083333 l 4.458333 3.916667 l 4.166667 3.916667 l 4.166667 3.750000 l 3.958333 3.708333 l 3.916667 3.541667 l 3.416667 3.541667 l 3.375000 3.583333 l 3.375000 3.916667 l 3.583333 3.958333 l 3.583333 4.083333 l 3.750000 4.125000 l 3.791667 4.291667 l 3.916667 4.291667 l 3.958333 4.500000 l 4.291667 4.500000 l 4.291667 4.791667 l 4.333333 4.833333 l 4.666667 4.833333 l 4.666667 4.958333 l 4.833333 5.000000 l 4.833333 5.166667 l 5.000000 5.208333 l 5.041667 5.375000 l 5.375000 5.375000 l 5.375000 5.500000 l 5.541667 5.541667 l 5.541667 6.041667 l 5.750000 6.083333 l 5.750000 6.250000 l 5.916667 6.291667 l 5.958333 6.458333 l 6.291667 6.458333 l 6.333333 6.625000 l 6.833333 6.625000 l 6.833333 6.791667 l 7.000000 6.833333 l 7.000000 6.958333 l 7.166667 7.000000 l 7.208333 7.166667 l 7.541667 7.166667 l 7.541667 7.666667 l 6.500000 7.666667 l 6.500000 7.541667 l 6.333333 7.500000 l 6.291667 7.333333 l 6.125000 7.333333 l 6.125000 7.166667 l 5.958333 7.125000 l 5.916667 6.958333 l 5.791667 6.958333 l 5.791667 6.625000 l 5.583333 6.583333 l 5.583333 6.458333 l 5.416667 6.416667 l 5.375000 6.250000 l 5.250000 6.250000 l 5.208333 6.041667 l 5.041667 6.041667 l 5.000000 5.875000 l 4.708333 5.875000 l 4.666667 5.708333 l 4.500000 5.708333 l 4.500000 5.541667 l 4.333333 5.500000 l 4.333333 5.375000 l 4.166667 5.333333 l 4.125000 5.166667 l 3.958333 5.166667 l 3.958333 5.000000 l 3.791667 4.958333 l 3.791667 4.833333 l 3.625000 4.791667 l 3.583333 4.625000 l 3.416667 4.625000 l 3.416667 4.500000 l 3.250000 4.458333 l 3.208333 4.250000 l 2.916667 4.250000 l 2.875000 4.291667 l 2.875000 4.625000 l 3.041667 4.666667 l 3.041667 4.791667 l 3.208333 4.833333 l 3.208333 4.958333 l 3.375000 5.000000 l 3.375000 5.166667 l 3.583333 5.208333 l 3.583333 5.333333 l 3.750000 5.375000 l 3.791667 5.541667 l 3.916667 5.541667 l 3.958333 5.750000 l 4.125000 5.750000 l 4.125000 5.875000 l 4.291667 5.916667 l 4.333333 6.083333 l 4.458333 6.083333 l 4.500000 6.291667 l 4.833333 6.291667 l 4.833333 6.416667 l 5.000000 6.458333 l 5.000000 6.791667 l 5.208333 6.833333 l 5.208333 6.958333 l 5.375000 7.000000 l 5.416667 7.166667 l 5.541667 7.166667 l 5.583333 7.375000 l 5.750000 7.375000 l 5.750000 7.875000 l 5.041667 7.875000 l 5.041667 7.708333 l 4.875000 7.666667 l 4.875000 7.541667 l 4.708333 7.500000 l 4.666667 7.333333 l 4.500000 7.333333 l 4.500000 7.166667 l 4.333333 7.125000 l 4.333333 7.000000 l 4.166667 6.958333 l 4.125000 6.791667 l 3.958333 6.791667 l 3.958333 6.625000 l 3.791667 6.583333 l 3.750000 6.416667 l 3.625000 6.416667 l 3.625000 6.083333 l 3.416667 6.041667 l 3.416667 5.916667 l 3.250000 5.875000 l 3.208333 5.708333 l 3.083333 5.708333 l 3.083333 5.541667 l 2.916667 5.500000 l 2.875000 5.333333 l 2.708333 5.333333 l 2.666667 5.166667 l 2.541667 5.166667 l 2.541667 5.000000 l 2.375000 4.958333 l 2.375000 4.666667 l 2.166667 4.625000 l 2.166667 4.500000 l 2.000000 4.458333 l 1.958333 4.250000 l 1.458333 4.250000 l 1.416667 4.083333 l 1.083333 4.083333 l 1.083333 3.958333 l 0.916667 3.916667 l 0.916667 3.750000 l 0.750000 3.708333 l 0.708333 3.541667 l 0.541667 3.541667 l 0.500000 3.375000 l 0.375000 3.375000 l 0.375000 3.041667 l 0.208333 3.000000 l 0.208333 2.500000 l 0.000000 2.458333 l 0.000000 1.416667 l 0.208333 1.375000 l 0.208333 1.041667 l 0.333333 1.041667 l 0.375000 0.875000 l 0.541667 0.833333 l 0.541667 0.708333 l 0.708333 0.708333 l 0.750000 0.500000 l 0.875000 0.500000 l 0.916667 0.333333 l 1.250000 0.333333 l 1.291667 0.166667 l 1.583333 0.166667 l 1.625000 0.000000 l 2.875000 0.000000 l 2.916667 0.166667 l 3.208333 0.166667 l 3.208333 0.291667 l 3.375000 0.333333 l 3.416667 0.500000 l 3.583333 0.500000 l 3.583333 0.666667 l 3.750000 0.708333 l 3.750000 0.833333 l 3.916667 0.875000 l 3.958333 1.041667 l 4.125000 1.041667 l 4.125000 1.541667 l 4.291667 1.583333 l 4.291667 2.083333 l 4.125000 2.125000 l 4.125000 2.833333 l 3.958333 2.833333 l 3.916667 3.000000 l 4.125000 3.041667 l 4.125000 3.166667 l 4.291667 3.208333 l 4.333333 3.416667 l 4.666667 3.416667 l 4.708333 3.583333 l 5.000000 3.583333 l 5.000000 3.708333 l 5.208333 3.750000 l 5.208333 3.916667 l 5.375000 3.958333 l 5.416667 4.125000 l 5.750000 4.125000 l 5.791667 4.291667 l 6.083333 4.291667 l 6.083333 4.458333 l 6.291667 4.500000 l 6.291667 4.625000 l 6.458333 4.666667 l 6.458333 4.791667 l 6.625000 4.833333 l 6.666667 5.000000 l 6.833333 5.000000 l 6.833333 5.166667 l 7.000000 5.208333 l 7.041667 5.375000 l 7.375000 5.375000 l 7.416667 5.541667 l 7.708333 5.541667 l 7.708333 5.708333 l 7.875000 5.750000 l 7.916667 5.916667 l 8.083333 5.916667 l 8.083333 6.041667 l 8.250000 6.083333 l 8.250000 6.250000 l 8.416667 6.291667 l 8.458333 6.458333 l 8.625000 6.458333 l h 1.833333 3.750000 m 2.125000 3.750000 l 2.166667 3.583333 l 2.666667 3.583333 l 2.708333 3.416667 l 2.875000 3.416667 l 2.916667 3.208333 l 3.041667 3.208333 l 3.083333 3.041667 l 3.208333 3.041667 l 3.250000 2.875000 l 3.416667 2.833333 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.958333 l 3.083333 1.916667 l 3.083333 1.583333 l 2.916667 1.541667 l 2.916667 1.250000 l 2.708333 1.208333 l 2.708333 1.041667 l 2.541667 1.000000 l 2.500000 0.833333 l 1.291667 0.833333 l 1.250000 1.000000 l 1.083333 1.000000 l 1.041667 1.208333 l 0.875000 1.250000 l 0.875000 1.541667 l 0.708333 1.583333 l 0.708333 1.916667 l 0.500000 1.958333 l 0.500000 2.458333 l 0.708333 2.500000 l 0.708333 3.000000 l 0.875000 3.041667 l 0.916667 3.208333 l 1.041667 3.208333 l 1.083333 3.416667 l 1.416667 3.416667 l 1.458333 3.583333 l 1.791667 3.583333 l h f* Q}\kern8.625000bp}}

\begin{flushright}
Göttingen den 5. und 12. Juli 1813.
\end{flushright}

\par\indent --- --- --- Mit Vergnügen theile ich Ihnen, bester Freund, das \textsc{Pond}'sche durch Herrn Dr. \textsc{Olbers} erhaltene Verzeichniss von Stern-Declinationen hier mit: --- --- ---

\Needspace{16\baselineskip}\par\indent Hier schicke ich Ihnen noch Dr. \textsc{Olbers} Beobachtnngen
 des Cometen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mittlere Zeit\\in Bremen} & AR. \CometThreeSevenThree & \shortstack{Südliche Abwei-\\chung}\\\hline
April 14 & $13^{\mathrm u}\;31^{\mathrm m}\;4^{\mathrm s}$ & $266^{\circ}\;42^{\prime}\;51^{\prime\prime}2$ & $0^{\circ}\;34^{\prime}\;22^{\prime\prime}8$\\
15 & $12\;14\;29$ & $265\;48\;47.9$ & $1\;46\;4.5$\\
19 & $11\;38\;0$ & $260\;40\;39.1$ & $8\;15\;23.7$\\
21 & $12\;0\;35$ & $256\;51\;59.3$ & $12\;42\;54.3$\\
24 & $11\;58\;38$ & $248\;43\;57.7$ & $21\;25\;9.8$\\
25 & $11\;41\;30$ & $245\;8\;18.0$ & $24\;49\;2.4$\\
25 & $12\;5\;38$ & $245\;4\;3.0$ & $24\;54\;16.4$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\par\indent Herr \textsc{Enke} hat aus meinen Beobachtungen folgende Elemente abgeleitet:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{@{}lcll@{}}
Zeit des Perihel. 1813 Mai & $.\;.\;.\;.\;.\;.\;.$ & $19.44658$ & Mittl. Zeit in Göttingen.\\
Log. perih. Distanz & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.084969$ & \\
Länge des Perihels & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $197^{\circ}\;43^{\prime}\;45^{\prime\prime}6$ & \\
$\AscendingNode$ & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $42\;40\;39.6$ & \\
Neigung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $81\;2\;28.2$ & \\
\multicolumn{4}{@{}l@{}}{Bewegung rückläufig.}\\
\end{tabular}\end{center}

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-373-lower}{}\label{native-373-lower}
\begin{center}\large PALLAS.\end{center}
\begin{center}
\parbox{.73\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXVIII. Seite 197..198. 1813 August.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Göttingen, den 31. Aug. 1813.
\end{flushright}

\par\indent --- --- --- Ich übersende Ihnen hier meine in diesem Jahre erhaltenen \emph{Pallas}-Beobachtungen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mittlere Zeit\\in Göttingen} & AR. $\Pallas$ & Decl.\\\hline
Juni 28 & $11^{\mathrm u}\;37^{\mathrm m}\;2^{\mathrm s}$ & $327^{\circ}\;2^{\prime}\;13^{\prime\prime}3$ & $+14^{\circ}\;5^{\prime}\;43^{\prime\prime}4$\\
Aug. 16 & $10\;36\;23$ & $319\;50\;54.7$ & $.\;.\;.\;.\;.$\\
19 & $9\;31\;0$ & $319\;17\;10.6$ & $10\;0\;8.4$\\
26 & $9\;23\;7$ & $317\;59\;52.0$ & $8\;44\;35.3$\\
\end{tabular}\end{center}

\par\indent Herrn \textsc{Nicolai}'s Vergleichung mit den letzten Elementen gibt folgende Resultate:\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{374}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 369}}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
 & \multicolumn{2}{c}{Unterschied}\\
1813 & in AR. & in Declin.\\\hline
Juni 28 & $+23^{\prime\prime}6$ & $+22^{\prime\prime}4$\\
Aug. 16 & $+35.6$ & $.\;.\;.\;.$\\
19 & $+28.5$ & $+4.5$\\
26 & $+22.4$ & $-4.3$\\
\end{tabular}\end{center}

\par\indent Ich bemerke dabei, dass die AR. vom 16. Aug. nur auf einer einzigen Vergleichung beruht,
hingegen die Bestimmungen vom 19. und 26. sich auf zahlreiche und vortrefflich harmonirende
Vergleichungen gründen.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-374-lower}{}\label{native-374-lower}
\begin{center}\large PALLAS.\end{center}
\begin{center}
\parbox{.80\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 176. Seite 1753..1755. 1813. November 4.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Die schöne Bestätigung, welche die auf die Störungsrechnungen gegründete Vorausbestimmung
der Bewegung der \emph{Pallas} durch die Beobachtungen des vorigen Jahres erhielt, und von der
wir damals im 67. und 127. Stück dieser Blätter [S. 349 u. 356 d. B.] Rechenschaft gegeben
haben, erhöhete das Interesse, womit die Astronomen die Wiedererscheinung dieses Planeten im
gegenwärtigen Jahre erwarteten. Auf der hiesigen Sternwarte wurde der Planet zum ersten Male
den 28. Juni wieder beobachtet, und genau auf dem Platze der schon zwei Jahre zuvor durch
Hrn. \textsc{Nicolai} berechneten Ephemeride gefunden. Um die Zeit der Opposition. suchte
Prof. \textsc{Gauss} so viele Beobachtungen, als nur möglich war, zu erhalten: allein das im
verwichenen Sommer so ausgezeichnet ungünstige Wetter erlaubte nur eine kärgliche Ausbeute.
Inzwischen sind diese Beobachtungen, wenn gleich bei dem schwachen Lichte des Planeten ---
auch diesesmal nur von der 10. Grösse --- nur am Kreismicrometer angestellt, vorzüglich gut
ausgefallen. Die sämmtlichen Beobachtungen des Prof. \textsc{Gauss} sind folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{18\baselineskip}\par\indent Ausserdem wurden dem Prof. \textsc{Gauss} durch Hrn. \textsc{Burckhardt} und Hrn.
\textsc{von Lindenau} noch folgende schätzbare Beobachtungen mitgetheilt:

\begin{center}Meridianbeobachtungen der Pallas auf der Sternwarte der Militärschule in Paris.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\GaussVIGathering{VI.}{68}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{375}%
\makebox[12mm][l]{{\large\bfseries 370}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{11\baselineskip}\begin{center}Beobachtungen der Pallas auf der Seeberger Sternwarte:\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{25\baselineskip}\par\indent Prof. \textsc{Gauss} übergab diese Beobachtungen dem Hrn. \textsc{Nicolai}. Dieser
geschickte junge Astronom, welcher nunmehr als Gehülfe des Hrn. \textsc{von Lindenau} bei der
Seeberger Sternwarte angestellt ist, verglich sie zuvörderst mit den zuletzt verbesserten
Elementen auf das sorgfältigste, und fand folgende schöne Uebereinstimmung:

\begin{center}Unterschied der Rechnung:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|l}
1813 & \shortstack{Gerade\\Aufsteig.} & \shortstack{Abwei-\\chung} & Beobachter\\\hline
Juni 28 & $+23^{\prime\prime}6$ & $+22^{\prime\prime}4$ & Gauss\\
Aug. 4 & $+36.9$ & $-5.9$ & Burckhardt\\
9 & $.\;.\;.\;.$ & $+5.1$ & Burckhardt\\
11 & $.\;.\;.\;.$ & $+6.2$ & Burckhardt\\
15 & $+26.9$ & $+3.7$ & Burckhardt\\
16 & $+35.6$ & $.\;.\;.\;.$ & Gauss\\
17 & $+28.2$ & $-6.6$ & Burckhardt\\
19 & $+28.5$ & $+4.5$ & Gauss\\
19 & $+24.8$ & $-7.4$ & Burckhardt\\
26 & $+22.4$ & $-4.3$ & Gauss\\
26 & $+18.3$ & $+11.1$ & Burckhardt\\
Sept. 1 & $+22.8$ & $.\;.\;.\;.$ & v. Lindenau\\
3 & $+20.9$ & $.\;.\;.\;.$ & v. Lindenau\\
4 & $+49.9$ & $.\;.\;.\;.$ & v. Lindenau\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent Aus den Beobachtungen vom 15., 17. und 19. August leitete Hr. \textsc{Nicolai} folgendes
Resultat für die Opposition ab:

\begin{center}\emph{Neunte beobachtete Opposition der Pallas.}\end{center}
\begin{center}1813 August 18. $8^{\mathrm u}\;41^{\mathrm m}\;5^{\mathrm s}$ mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge der Pallas & $.\;.\;.\;.\;.\;.\;.\;.$ & $325^{\circ}\;23^{\prime}\;56^{\prime\prime}5$\\
Wahre geocentrische Breite & $.\;.\;.\;.\;.\;.\;.$ & $24\;37\;36.1\ \mathrm{N.}$\\
\end{tabular}\end{center}

\noindent Man vergleiche damit die Vorausbestimmung im 127. Stück dieser Anz. vom vorigen Jahre
[S. 356 d. B.].

\par\indent Eine neue Verbesserung der Elemente, um sie auch dieser Opposition noch besser anzupassen,
schien dem Prof. \textsc{Gauss} unter diesen Umständen nicht der Mühe werth zu sein.

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-375-lower}{}\label{native-375-lower}
\begin{center}\large JUNO.\end{center}
\begin{center}
\parbox{.77\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XXVIII. Seite 574..578. 1813. December.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}Göttingen, den 8. 9. und 16. Dec. 1813.\end{flushright}
\par\indent --- --- --- Dem Beobachten ist das Wetter, wie gewöhnlich in dieser Jahrszeit, sehr ungünstig
gewesen. Meine Zeitbestimmung mache ich jetzt, da correspondirende Sonnenhöhen jetzt nie
gelingen,\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{376}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 371}}\par\nobreak\medskip
\noindent indem es nur auf einzelne Stunden zuweilen sich etwas aufklärt, durch Sternazimuthe, die ich
(am Tage) mit dem Theodolithen beobachte. Ich vergleiche $\alpha$ Aurigae jetzt gegen
Sonnenuntergang mit einem 4000 Meter entfernten Thurm, dessen Azimuth im Sommer bestimmt
wurde, und es geht recht gut damit.

\Needspace{12\baselineskip}\par\indent Die Juno habe ich nur ein einzigesmal beobachten können, aber die Beobachtung ist an sich
sehr gut, und am Tage der Opposition selbst gemacht. Der Planet hatte die achte Grösse.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Gerade\\Aufsteigung $\Juno$} & \shortstack{Südliche\\Abweichung $\Juno$}\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\mathrm s}$ & $60^{\circ}\;30^{\prime}\;35^{\prime\prime}0$ & $3^{\circ}\;5^{\prime}\;9^{\prime\prime}3$\\
\end{tabular}\end{center}
\Needspace{7\baselineskip}\par\indent Die scheinbare Position des verglichenen Sterns wurde aus der \emph{Hist. Cél.} bestimmt
\begin{center}AR. $=60^{\circ}\;47^{\prime}\;50^{\prime\prime}0$\quad Decl. $=3^{\circ}\;0^{\prime}\;16^{\prime\prime}0$ südl.\end{center}

\Needspace{12\baselineskip}\par\indent Ich habe aus dieser Beobachtung ganz unbedenklich die Opposition abgeleitet, da schwerlich
anderswoher Beobachtungen eintreffen werden.
\begin{center}\emph{Achte Opposition der Juno:}\end{center}
\begin{center}1813 November 19. $18^{\mathrm u}\;11^{\mathrm m}\;25^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;33^{\prime}\;58^{\prime\prime}0$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.8\ \text{südl.}$\\
\end{tabular}\end{center}
\Needspace{6\baselineskip}\begin{center}\emph{Fortsetzung vom 9. December $10^{\mathrm u}$.}\end{center}
\par\indent Heute Abend habe ich, bei starkem Nebel und Mondschein, zwar noch nicht den Platz, wo ich
die Juno am 19. November beobachtet habe, wieder nachgesehen, aber die Juno selbst wieder
aufgesucht. \emph{Verhältnissmässig} schien sie heute \emph{heller} als am 19. November,
wenigstens war sie bedeutend heller, als der Stern achter Grösse, womit sie heute verglichen
wurde, da sie am 19. November dem verglichenen Sterne achter Grösse kaum gleich kam. Ich
ersuche Herrn \textsc{Nicolai}, die Beobachtungen zu reduciren, und mit den nachher folgenden
Elementen zu vergleichen. Die Beobachtung beruht zwar nur auf drei kümmerlichen
Vergleichungen mit einem Sterne der \emph{Hist. Cél.}, welcher am 20. Januar 1798 am zweiten
Faden $3^{\mathrm u}\;42^{\mathrm m}\;48^{\mathrm s}5$ beobachtet ist, kann aber doch zur
Controle dienen.
\begin{center}
1813 Decemb. 9. $0^{\mathrm u}\;22^{\mathrm m}\;2^{\mathrm s}$ St. Z., $\Juno$ folgt auf den Stern
$3^{\mathrm m}\;49^{\mathrm s}75$ Zeit $=57^{\prime}\;26^{\prime\prime}25$ Bogen

$0^{\mathrm u}\;32^{\mathrm m}\;4^{\mathrm s}$ --- $\Juno$ ist südlicher $5^{\prime}\;0^{\prime\prime}9$.
\end{center}
\noindent Ungefähr folgt daraus
\begin{center}AR. $=56^{\circ}\;56\tfrac12^{\prime}$\quad Decl. $=3^{\circ}\;56\tfrac12^{\prime}$ südl.\end{center}

\Needspace{15\baselineskip}\par\indent Die Elemente, auf die Oppositionen von 1810, 1811, 1812, 1813 gegründet, sind folgende (X):
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoche 1814, Meridian von Göttingen & $.\;.\;.\;.\;.\;.$ & $65^{\circ}\;19^{\prime}\;23^{\prime\prime}8$\\
Tägliche tropische Bewegung & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}709$\\
Logarithm. der halben Axe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.4267631$\\
Perihelium (1814) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;10^{\prime}\;0^{\prime\prime}40$\\
Excentricitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;7.97$\\
Aufsteigender Knoten (1814) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;10\;33.00$\\
Neigung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12.03$\\
\end{tabular}\end{center}
\par\indent Die Vergleichung dieser Elemente, besonders der mittlern Bewegung, mit den Elementen (VIII),
welche auf die Oppositionen von 1804, 1806, 1807, 1808 gegründet waren, zeigt, wie stark
sich die Jupiterstörungen äussern.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{377}%
\makebox[12mm][l]{{\large\bfseries 372}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{flushright}Göttingen, den 16. December 1813.\end{flushright}
\par\indent --- --- --- Ich habe mir doch die Mühe gegeben, auch der letzten IX. Opposition der Pallas die
Elemente anzupassen. Die Correctionen sind äusserst gering, nemlich:
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr@{\hspace{.7em}}|@{\hspace{.7em}}lcr}
Länge des Knotens & $.\;.\;.\;.\;.\;.$ & $-2^{\prime\prime}7$ & Epoche 1810 & $.\;.\;.\;.\;.\;.\;.$ & $-4.2$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.$ & $-1.4$ & Tägliche Bewegung & $.\;.\;.\;.$ & $-0^{\prime\prime}00569$\\
Länge des Perihels & $.\;.\;.\;.\;.\;.$ & $-9.4$ & Logarithm. der halben Axe & $.$ & $+0.0000021$\\
Excentricitätswinkel & $.\;.\;.\;.\;.\;.$ & $+1.8$ & & & \\
\end{tabular}\end{center}
\Needspace{16\baselineskip}\par\indent Die Uebereinstimmung der 9 Oppositionen mit den verbesserten Elementen ist nun folgende:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
 & \multicolumn{2}{c}{Unterschied:}\\
Oppos. & \shortstack{Mittlere\\Länge} & \shortstack{Heliocentr.\\Breite.}\\\hline
I & $-1^{\prime\prime}3$ & $-5^{\prime\prime}3$\\
II & $-12.9$ & $-11.9$\\
III & $-20.4$ & $-0.4$\\
IV & $+2.5$ & $-6.8$\\
V & $+23.5$ & $+9.0$\\
VI & $+21.5$ & $-3.1$\\
VII & $+14.1$ & $-7.2$\\
VIII & $-16.1$ & $+4.0$\\
IX & $-10.9$ & $-0.0$\\
X & $-14.0$ & $+2.4$\\
\end{tabular}\end{center}
\par\indent Ich bin sehr neugierig, wie die Unterschiede ausfallen werden. wenn erst die
Saturnsstörungen dazu kommen. [Die Angabe für Oppos. X ist eine handschriftliche Bemerkung.
\textsc{Schering}.]

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-377-lower}{}\label{native-377-lower}
\begin{center}\large JUNO.\end{center}
\begin{center}
\parbox{.82\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 204. Seite 2033..2034. 1813. December 23.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Die Jahrszeit, in welcher in diesem Jahre die \emph{Juno} in der \emph{Georgsharfe} mit der Sonne in Opposition kam, pflegt bei uns den astronomischen Beobachtungen nicht günstig zu sein: nur eine einzige Beobachtung dieses Planeten konnte Prof. \textsc{Gauss} um diese Zeit erhalten:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & Mittlere Zeit & Gerade Aufsteig. & Abweichung\\\hline
Novemb. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\prime\prime}$ & $60^{\circ}\;30^{\prime}\;35^{\prime\prime}0$ & $3^{\circ}\;5^{\prime}\;9^{\prime\prime}3\ \text{Südl.}$\\
\end{tabular}\end{center}
\par\indent Obgleich der Planet diesmal zugleich sehr nahe bei seinem Perihelium, und also in Rücksicht seiner Erleuchtung in der allervortheilhaftesten Lage war, hatte er doch kaum die 8. Grösse.

\par\indent Da auswärtige Beobachtungen gänzlich fehlen, und gegenwärtig von entfernten Sternwarten, falls der Planet noch sonst wo beobachtet sein sollte, keine erwartet werden können, so musste sich Prof. \textsc{Gauss} entschliessen, die Berechnung der Opposition auf obige einzelne Beobachtungen zu gründen; das Resultat ist folgendes:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{378}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 373}}\par\nobreak\medskip
\begin{center}\emph{Achte Opposition der Juno.}\end{center}
\begin{center}1813 November 19. $18^{\mathrm u}\;11^{\mathrm m}\;5^{\mathrm s}$ Mittlere Zeit in Göttingen.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;33^{\prime}\;58^{\prime\prime}0$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.8\ \text{Südl.}$\\
\end{tabular}\end{center}
\Needspace{20\baselineskip}\par\indent Zum Behuf einer für die nächste Sichtbarkeitsperiode des Planeten zu berechnenden Ephemeride, welche an einem andern Orte mitgetheilt werden wird, leitete Prof. \textsc{Gauss} aus der fünften, sechsten, siebenten und achten Opposition neue elliptische Elemente ab.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
\shortstack[l]{Epoche der mittlern Länge 1810\\im Meridian von Göttingen} &  & $95^{\circ}\;29^{\prime}\;56^{\prime\prime}$\\
Tägliche tropische mittlere Bewegung & $.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}709$\\
Tropische Umlaufszeit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1594\ \text{Tage}\ 16\ \text{Stunden}$\\
Länge des Perihelium (1810) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;6^{\prime}\;40^{\prime\prime}$\\
Länge des aufsteigenden Knoten (1810) & $.\;.\;.\;.\;.\;.\;.$ & $171\;7\;13$\\
Excentricitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;8$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12$\\
Logarithm. der halben grossen Axe & $.\;.\;.\;.\;.\;.\;.\;.$ & $0.4267670$\\
\end{tabular}\end{center}
\par\indent Die Vergleichung dieser Elemente mit denen, welche auf die vier \emph{ersten} Oppositionen gegründet waren (s. St. 136 dieser Anz. von 1808 [S. 306 d. B.]), zeigt den starken Einfluss der fremden Störungen auch bei diesem Planeten sehr sichtbar, besonders auffallend ist der Unterschied der mittlern Bewegung: die frühern Oppositionen gaben die Umlaufszeit um 3 Tage 4 Stunden kleiner. Ohne die Störungen hätte dieser Unterschied keine halbe Stunde betragen können.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-378-lower}{}\label{native-378-lower}
\begin{center}\large COMET.\end{center}
\begin{center}
\parbox{.77\linewidth}{%
\centering\fontsize{8.2}{10.2}\selectfont
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 19. S. 185..189. 1814. Januar 31.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Aus einem Schreiben des Hrn. Prof. \textsc{Bessel} in Königsberg an den Prof. \textsc{Gauss} vom 30. December v. J. heben wir hier einiges aus, was die astronomischen Leser unsrer Blätter gern früh zu ihrer Kenntniss gebracht sehen werden. Es ist bereits aus verschiedenen Nachrichten bekannt, dass die auch in unsern Anzeigen mehrere Male angedeutete Aussicht (man vergl. 1811, St. 130 und 1812, St. 67 [S. 327 und 349 d. B.]), der grosse Comet von 1811 könne wohl noch einmal im Sommer des Jahrs mit vorzüglichen Instrumenten und unter günstigen Umständen wieder gesehen und beobachtet werden, nicht grundlos gewesen ist. Allein nicht den, wenn gleich sorgfältigen, Bemühungen der Astronomen auf den Europäischen Sternwarten ist dies Glück zu Theil geworden, eine Folge theils der in jener Jahrszeit zu starken nächtlichen Dämmerung, theils des weniger günstigen Climas, womit die meisten dieser Astronomen zu kämpfen haben. Vom Caucasus her, aus \emph{Neu-Tscherkask} erhalten die Astronomen die in ihrer Art einzigen Beobachtungen des merkwürdigen Cometen, fast ein Jahr nach seinem Durchgange durch die Sonnennähe von Herrn von \textsc{Wisniwsky} angestellt, welcher schon seit mehrern Jahren jene entlegenen Gegenden bereist. Hr. Prof. \textsc{Bessel}, welcher sich bekanntlich um die Theorie dieses Cometen schon in mehr als einer Hinsicht verdient gemacht, und eine elliptische Bahn für denselben berechnet hatte, er-\par
\GaussVIGathering{VI.}{69}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{379}%
\makebox[12mm][l]{{\large\bfseries 374}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent hielt diese wichtigen Beobachtungen von Petersburg aus mitgetheilt, und wird dieselben künftig zur feinsten Ausfeilung der Bahn benutzen. Folgende vorläufige Resultate verdienen indess schon jetzt bekannt gemacht zu werden.

\Needspace{14\baselineskip}\par\indent Herr von \textsc{Wisniwsky} beobachtete den Cometen vom 8. bis 27. August, er erhielt in dieser Zeit 29 Durchgänge durch das Kreismikrometer, dessen Feld er äusserst genau durch mehrere Sternenpaare bestimmte. Die Sterne, mit welchen er ihn verglich, sind folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{15\baselineskip}\par\indent Die Stellungen des Cometen gegen diese Sterne ergeben sich nach Hrn. Prof. \textsc{Bessel}'s Reduction, wie folgt:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent Von den Sternen selbst kommen nur drei (II, IV, V) in der \emph{Histoire céleste} vor. Herr Prof. \textsc{Bessel} reducirte die Angabe derselben, nach seinen eigenen Reductionselementen auf das Jahr 1812 und fand:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{7\baselineskip}\par\indent Die Rectascensionen von II und IV bestimmte er überdies auch noch aus eignen Beobachtungen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Indem diese vorzugsweise zum Grunde gelegt wurden, ergaben sich also folgende beobachtete Oerter des Cometen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Die Vergleichung dieser Beobachtungen mit den rein elliptischen Elementen gab Hrn. Prof. \textsc{Bessel} folgende Differenzen
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{380}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 375}}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Diese Uebereinstimmung, nach einer Zwischenzeit von mehr als drei Vierteljahren, beweist, wie gut Hr. \textsc{Bessel} die Beobachtungen zu benutzen gewusst hat, unter welchen besonders diejenigen, welche er selbst mit einem vortrefflichen Heliometer angestellt hatte, von ausgezeichneter Genauigkeit waren. Man sieht überdies sogar, dass Hr. \textsc{Bessel} selbst eine noch etwas bessere Uebereinstimmung erhalten haben würde, wenn er seine Elemente noch einmal nach den spätetsen 
damaligen Beobachtungen auszufeilen der Mühe schon damals werth gehalten hätte, da diese schon etwas in demselben Sinn von den Elementen abzuweichen anfingen. Man sieht zugleich, dass die Störungen nur einen sehr kleinen Einfluss auf die Bewegung des Cometen geäussert haben können, mit dessen Berechnung Hr. \textsc{Bessel} gegenwärtig beschäftigt ist.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-380-lower}{}\label{native-380-lower}
\begin{center}\large JUNO.\end{center}
\begin{center}\parbox{.88\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 19. Seite 189. 1814 Jan. 31.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Noch fügen wir als Nachtrag zu der neulich gegebenen Nachricht über die Juno (m. s. St. 204 v. v. J.) drei Beobachtungen dieses Planeten von Hrn. Prof. \textsc{Bessel} bei:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|c}
1812 & \shortstack{Mittlere Zeit\\in Königsberg} & \multicolumn{3}{c|}{\shortstack{Gerade\\Aufsteigung}} & \shortstack{Südliche\\Abweichung}\\\hline
Nov. 18 & $12^{\mathrm u}\;12^{\mathrm m}\;26^{\mathrm s}5$ & $60^{\circ}$ & $41^{\prime}$ & $21^{\prime\prime}5$ & ---\quad---\\
21 & $11\;58\;20.4$ & 60 & 6 & 42.5 & ---\quad---\\
Dec. 11 & $10\;25\;54.9$ & 56 & 39 & 0.8 & $3^{\circ}\;53^{\prime}\;27^{\prime\prime}2$\\
\end{tabular}\end{center}

\par\indent Dies sind die Erstlinge von der neuen Königsberger Sternwarte, deren Bau vor drei Jahren angefangen wurde, und welche Hr. \textsc{Bessel} schon im vorigen Herbst bezogen hat. Die Astronomie ist der Regierung den lebhaftesten Dank schuldig, die dieses für die Wissenschaft so wichtige Institut gegründet, mit vortrefflichen Instrumenten ausgerüstet, und selbst in diesen drangvollen Jahren so rasch vollendet hat: in der That wäre jeder Monat, um welchen ein Astronom wie \textsc{Bessel} später in seine volle Wirksamkeit gesetzt wäre, ein Verlust für die Wissenschaft gewesen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{381}%
\makebox[12mm][l]{{\large\bfseries 376}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\large PALLAS.\end{center}
\begin{center}\parbox{.80\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1817. Seite 212..215. Berlin 1814.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{flushright}
Göttingen den 29. Mai 1814.
\end{flushright}

\par\indent Ich habe Ihnen Verehrtester Freund noch meinen verbindlichsten Dank nachzuholen für das schätzbare Geschenk Ihres astronomischen Jahrbuchs für 1816; ich habe denselben aufgeschoben, weil ich ihn mit einigen Beiträgen für das neue Jahrbuch zu begleiten wünschte; indessen ist die Beendigung dessen, was ich Ihnen über die letzte Vestaopposition schicken wollte, bisher noch aufgehalten, ich werde dies aber künftig noch nachholen.

\Needspace{14\baselineskip}\par\indent Ueber die letzte Junoopposition habe ich Ihnen zwar schon einiges gemeldet, da ich aber jetzt noch verschiedenes darüber beifügen kann, und nicht genau mehr weiss, wie viel ich Ihnen schon geschrieben habe, so will ich hier alles Wesentliche zusammen stellen. Das Wetter erlaubte mir nur eine Beobachtung um die Zeit der Opposition, die ich indess für sehr gut halte; erst beinahe drei Wochen nachher konnte ich zur Controlle noch eine zweite machen, welche letztere ich nach Herrn \textsc{Nicolai}'s Reduction beifüge:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|rrr}
1813 & Mittlere Zeit & \multicolumn{3}{c|}{Scheinbare AR.} & \multicolumn{3}{c}{Südl. Abweich.}\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\mathrm s}$ & $60^{\circ}$ & $30^{\prime}$ & $35^{\prime\prime}0$ & $3^{\circ}$ & $5^{\prime}$ & $9^{\prime\prime}3$\\
Dec. 9 & $7\;9\;38$ & 56 & 56 & 47.4 & 3 & 56 & 35.3\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}\par\indent Ich hatte zwar schon auf meine erste Beobachtung die vorläufige Berechnung der Opposition gegründet, allein da theils meine Rechnung nur flüchtig gemacht war, theils mir nachher noch von \textsc{Bessel} seine Meridianbeobachtungen mitgetheilt wurden (welche Sie ohne Zweifel von ihm selbst erhalten haben werden), so veranlasste ich einen geschickten und talentvollen Zuhörer von mir, Hrn. \textsc{Möbius}, die Resultate hiernach neu zu berichtigen. Er findet die Opposition:

\begin{center}1813 November 19. $18^{\mathrm u}\;12^{\mathrm m}\;0^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;34^{\prime}\;2^{\prime\prime}1$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.1\;\mathrm{S.}$\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}\par\indent Er hat zugleich dieser und den drei vorhergehenden Oppositionen von 1810, 1811, 1812 die Elemente angepasst, und folgendes Resultat erhalten:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoche 1810 Meridian von Göttingen & $.\;.\;.\;.\;.\;.\;.$ & $95^{\circ}\;29^{\prime}\;53^{\prime\prime}2$\\
Tägliche mittlere tropische Bewegung & $.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}7140$\\
Länge der Sonnennähe (1810 sid. ruh.) & $.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;6^{\prime}\;43^{\prime\prime}0$\\
Länge des aufsteigenden Knoten (1810) & $.\;.\;.\;.\;.\;.$ & $171\;6\;45.0$\\
Excentricitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;9.5$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12.9$\\
Logarithm. der halben grossen Axe & $.\;.\;.\;.\;.\;.\;.$ & $0.4267616$\\
\end{tabular}\end{center}

\par\indent Ueberdies hat dieser geschickte Rechner für die nächste Erscheinung der Juno eine Ephemeride berechnet, wovon ich das Vergnügen habe, Ihnen eine Abschrift beizulegen.

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{382}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\quad VESTA.\par}%
\makebox[12mm][r]{{\large\bfseries 377}}\par\nobreak\medskip
\par\indent Für die Pallas hat Hr. \textsc{Nicolai} (welcher seit einem halben Jahre als Gehülfe bei der
Seeberger Sternwarte angestellt ist) gleichfalls eine Ephemeride berechnet, und mir beiliegende
Copie davon für Ihr Jahrbuch geschickt. Zum Auffinden des Planeten (der ohnehin diesmal ziemlich
hell sein wird) ist dieselbe gewiss überflüssig genau, ob sie gleich nach den frühern Elementen
berechnet ist, ohne deren Aenderung durch die fortwirkenden Störungen Jupiters zu berücksichtigen.
Inzwischen ist es doch interessant, den Einfluss welchen diese haben werden \emph{im Voraus}
anzugeben, und ich habe daher Hrn. \textsc{Möbius} diese ziemlich mühsame Arbeit aufgetragen. Das
Resultat ist, dass um die Zeit der Opposition die gerade Aufsteigung in Hrn. \textsc{Nicolai}'s
Ephemeride um 1$\frac{1}{2}$ Minuten vermindert werden muss, während die Declination nur eine
Verminderung von wenigen Secunden erleidet. Für die Opposition selbst erhält er im Voraus
folgendes:

\begin{center}1814 October 25. $12^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}$ Göttinger Zeit.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;28^{\prime\prime}4$\\
Heliocentrische Breite & $.\;.\;.\;.\;.\;.\;.$ & $23\;38\;32.7\;\mathrm{S.}$\\
\end{tabular}\end{center}

\noindent (die geocentrische hat er vergessen mir mitzutheilen, und ich kann sie daher, da er sich jetzt
nicht mehr hier aufhält, zur Vergleichung mit Hrn. \textsc{Nicolai}'s Resultat nicht beifügen.)

\par\indent Ich habe jetzt angefangen, auch die Störungen der Pallas durch Mars zu berechnen. Sie werden
zwar fast alle sehr klein, allein doch zahlreich. Alle Gleichungen durch Jupiter, Saturn und
Mars, die über $0^{\prime\prime}1$ gehen, werden eine Anzahl von mehr als 1000 ausmachen.

\Needspace{10\baselineskip}\par\indent Vor ein Paar Tagen habe ich aus München einen trefflichen Heliometer von 43 Zoll Brennweite,
34 Linien Oeffnung erhalten. Der geniale Künstler hat unter andern die wichtige Verbesserung
angebracht, dass er ihn zum Repetiren eingerichtet hat, indem er beide Objectivhälften
unabhängig von einander beweglich gemacht hat. Man vermeidet dadurch ganz den nachtheiligen
Einfluss, welchen kleine locale Ungleichheiten der Schraube hervorbringen. Die Präcision des
Fernrohrs, ist, wie man dies von \textsc{Frauenhofer}'s Arbeiten gewohnt ist, ausserordentlich
gross.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-382-lower}{}\label{native-382-lower}
\begin{center}
\large VESTA.
\end{center}
\GaussVICitation{.89}{Göttingische gelehrte Anzeigen. Stück 129. Seite 1281..1284. 1814. August 13.}

\par\indent Wir haben noch eine kurze Anzeige von der letzten Opposition der \emph{Vesta} im Februar d. J.
und einigen dadurch veranlassten Rechnungen nachzuholen. Auf der hiesigen Sternwarte waren von
dem Prof. \textsc{Gauss} folgende Beobachtungen am Mauerquadranten gemacht worden:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|rrr}
1814 & \shortstack{Mittlere Zeit\\in Göttingen} & \multicolumn{3}{c|}{\shortstack{Scheinbare gerade\\Aufsteigung}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Abweichung}}\\\hline
Febr. 12 & $12^{\mathrm u}\;30^{\mathrm m}\;15^{\mathrm s}$ & $149^{\circ}$ & $56^{\prime}$ & $48^{\prime\prime}3$ & $20^{\circ}$ & $47^{\prime}$ & $3^{\prime\prime}3$ N.\\
14 & $12\;20\;26$ & 149 & 27 & 22.8 & 21 & 3 & 3.3\\
15 & $12\;15\;31$ & 149 & 12 & 35.5 & 21 & 10 & 55.7\\
20 & $11\;50\;55$ & 147 & 58 & 14.3 & 21 & 47 & 35.5\\
\end{tabular}\end{center}

{\rightskip=0pt plus 1em \par\indent Bei der sehr geringen Beleuchtung, die der Planet in dem lichtschwachen Fernrohr vertrug, kann
diesen Beobachtungen nur eine mittelmässige Genauigkeit beigelegt werden.\par}

\GaussVIGathering{VI.}{70}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{383}%
\makebox[12mm][l]{{\large\bfseries 378}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Von auswärtigen Sternwarten erhielt Prof. \textsc{Gauss} folgende Beobachtungen mitgetheilt:

\Needspace{14\baselineskip}\begin{center}\emph{Beobachtungen der Vesta auf der Seeberger Sternwarte von Hrn.} \textsc{Nicolai}.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|c}
1814 & \shortstack{Mittlere Seeberger\\Zeit} & \multicolumn{3}{c|}{\shortstack{Scheinbare gerade\\Aufsteigung}} & \shortstack{Scheinbare\\Abweichung}\\\hline
Febr. 12 & $12^{\mathrm u}\;30^{\mathrm m}\;16^{\mathrm s}0$ & $149^{\circ}$ & $57^{\prime}$ & $0^{\prime\prime}0$ & $\cdot\quad\cdot\quad\cdot$\\
15 & $12\;15\;31.6$ & 149 & 12 & 42.0 & $\cdot\quad\cdot\quad\cdot$\\
20 & $11\;50\;55.1$ & 147 & 58 & 15.9 & $21^{\circ}\;47^{\prime}\;28^{\prime\prime}$ N.\\
25 & $11\;26\;25.1$ & 146 & 45 & 26.8 & $\cdot\quad\cdot\quad\cdot$\\
26 & $11\;21\;32.7$ & 146 & 31 & 17.7 & $\cdot\quad\cdot\quad\cdot$\\
28 & $11\;11\;50.7$ & 146 & 3 & 39.9 & $\cdot\quad\cdot\quad\cdot$\\
\end{tabular}\end{center}
\Needspace{17\baselineskip}\begin{center}\emph{Beobachtungen der Vesta auf der Königsberger Sternwarte von Hrn. Prof.} \textsc{Bessel}.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|rrr|rrr|rrr}
1814 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Königsberg}} & \multicolumn{3}{c|}{\shortstack{Scheinbare gerade\\Aufsteigung}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Abweichung}} \\
\hline
Jan.\ 31  & $13^{\mathrm u}$ & $28^{\mathrm m}$ & $25^{\mathrm s}$ & $152^{\circ}$ & $40^{\prime}$ & $16^{\prime\prime}8$ & $19^{\circ}$ & $6^{\prime}$  & $38^{\prime\prime}4$ N. \\
Febr.\ 9  & 12 & 45 & 5  & 150 & 40 & 49.2 & 20 & 22 & 8.3 \\
13        & 12 & 25 & 30 & 149 & 42 & 44.3 & 20 & 54 & 38.2 \\
14        & 12 & 20 & 35 & 149 & 27 & 56.6 & 21 & 2  & 37.9 \\
19        & 11 & 55 & 58 & 148 & 13 & 33.3 & 21 & 40 & 19.8 \\
21        & 11 & 46 & 8  & 147 & 43 & 51.5 & 21 & 54 & 27.8 \\
22        & 11 & 41 & 13 & 147 & 29 & 9.1  & 22 & 1  & 9.7  \\
25        & 11 & 26 & 33 & 146 & 45 & 47.0 & 22 & 20 & 34.1 \\
26        & 11 & 21 & 40 & 146 & 31 & 36.8 & 22 & 26 & 34.1 \\
\end{tabular}\end{center}

\par\indent Die Polhöhe der neuen Königsberger Sternwarte hat Hr. Prof. \textsc{Bessel} aus 69 mit dem
2fussigen \textsc{Cary}'schen Kreise beobachteten Culminationen des Polarsterns zu
$54^{\circ}\,42^{\prime}\,50^{\prime\prime}31$ bestimmt.

\Needspace{28\baselineskip}\par\indent Hr. Dr. \textsc{Gerling} in Cassel übernahm die Vergleichung dieser sämmtlichen Beobachtungen
mit den letzten Elementen, bei welchen, um eine bessere Uebereinstimmung zu erhalten, die
Epoche abgeändert und für den 13. Februar $12^{\mathrm u}$ M.\,Z.\ in Göttingen zu
$154^{\circ}\,54^{\prime}\,8^{\prime\prime}39$ angenommen wurde. Diese Rechnung gab folgende Unterschiede

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|l}
& \shortstack{in gerader\\Aufsteigung} & \shortstack{in der\\Abweichung} & Beobachter \\
\hline
Jan.\ 31 & $-11^{\prime\prime}15$ & $+4^{\prime\prime}44$  & Bessel \\
Febr.\ 9 & $-6.05$   & $+5.08$   & Bessel \\
12       & $-6.75$   & $\cdot\;\cdot\;\cdot\;\cdot$ & Nicolai \\
12       & $-16.45$  & $+10.42$  & Gauss \\
13       & $-3.16$   & $-0.11$   & Bessel \\
14       & $-3.13$   & $+5.62$   & Bessel \\
14       & $-11.23$  & $+16.76$  & Gauss \\
15       & $-8.95$   & $+22.86$  & Gauss \\
15       & $-0.46$   & $\cdot\;\cdot\;\cdot\;\cdot$ & Nicolai \\
19       & $+4.77$   & $+4.42$   & Bessel \\
20       & $+2.53$   & $+6.57$   & Nicolai \\
20       & $+2.98$   & $+0.21$   & Gauss \\
21       & $+2.61$   & $+6.97$   & Bessel \\
22       & $+2.48$   & $+0.93$   & Bessel \\
25       & $+3.60$   & $+5.05$   & Bessel \\
25       & $+6.28$   & $\cdot\;\cdot\;\cdot\;\cdot$ & Nicolai \\
26       & $+1.76$   & $+0.66$   & Bessel \\
26       & $+5.58$   & $\cdot\;\cdot\;\cdot\;\cdot$ & Nicolai \\
28       & $+7.92$   & $\cdot\;\cdot\;\cdot\;\cdot$ & Nicolai \\
\end{tabular}\end{center}

\par\indent Hiernächst leitete Hr. Doctor \textsc{Gerling} aus diesen Resultaten die Opposition selbst
ab, und bestimmte dann neue Elemente, welche die vier Oppositionen von 1810, 1811, 1812,
1814 darstellen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{384}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VESTA.\quad PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 379}}\par\nobreak\medskip
\begin{center}\emph{Fünfte beobachtete Opposition der Vesta.}\end{center}

\begin{center}1814 Februar 13. $9^{\mathrm u}\;5^{\mathrm m}\;40^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $144^{\circ}\;34^{\prime}\;54^{\prime\prime}47$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $8\;2\;8.55\;\mathrm{N.}$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\begin{center}\emph{Neue Elemente der Vesta.}\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoche der mittlern Länge 1814 Febr. 13. & & $12^{\mathrm u}$\\
in Göttingen & & $154^{\circ}\;55^{\prime}\;27^{\prime\prime}83$\\
Länge des Perihel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $249\;38\;6.69$\\
Länge des aufsteigenden Knoten & $.\;.\;.\;.\;.\;.\;.\;.$ & $103\;11\;30.51$\\
\multicolumn{3}{c}{Beide für die Zeit der Epoche}\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $7\;8\;16.01$\\
Excentricitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $5\;8\;30.75$\\
Logarithm. des mittlern Abstandes & $.\;.\;.\;.\;.\;.\;.$ & $0.3731261$\\
Mittlere tägliche tropische Bewegung & $.\;.\;.\;.\;.\;.$ & $977^{\prime\prime}95156$\\
\end{tabular}\end{center}

{\rightskip=0pt plus 1em \par\indent Derselbe geschickte Astronom ist jetzt mit der Berechnung einer Ephemeride für die nächste
Erscheinung der Vesta beschäftigt, welche demnächst an einem andern Orte bekannt gemacht
werden wird.\par}

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-384-lower}{}\label{native-384-lower}
\begin{center}
\large PALLAS.
\end{center}
\GaussVICitation{.88}{Göttingische gelehrte Anzeigen. Stück 199. Seite 1985..1990. 1814. Dec. 12.}

\par\indent Die schon öfters in unsern Blättern erwähnte Arbeit des Herrn Prof. \textsc{Gauss} über die
verwickelte Theorie der Bewegungen der Pallas hat durch die Beobachtungen der im October d. J.
eingetretenen Opposition dieses Planeten — der \emph{zehnten} seit seiner Entdeckung — abermals
eine schöne Bestätigung erhalten. Wir theilen hier diese Beobachtungen und die \emph{zunächst}
daraus abgeleiteten Resultate mit, indem wir uns die weitern Folgerungen in Beziehung auf die
Theorie für eine andere Gelegenheit vorbehalten. Da bei der vor länger als einem Jahre durch
Herrn \textsc{Nicolai}, Adjunct der Seeberger Sternwarte, geführten Vorausberechnung des Laufs
für die diesmalige Sichtbarkeit blos die osculirenden Elemente der neunten Opposition zum
Grunde gelegt waren (was allerdings zur Auffindung vollkommen hinreichend sein musste), so
hatte Hr. Prof. \textsc{Gauss} es für interessant gehalten, dass die Verbesserung dieser
Elemente durch die fortwährende Einwirkung des Jupiter von der neunten bis zur zehnten
Opposition noch vor der Wiedererscheinung des Planeten bestimmt wurde, und diese nicht
unbedeutende Arbeit unter seiner Leitung schon zu Anfang dieses Jahres durch Hrn.
\textsc{Möbius} ausführen lassen, welcher sich damals bei uns mit ausgezeichnetem Eifer den
mathematischen und astronomischen Studien widmete. Von den Resultaten dieser Rechnung, die man
ausführlicher auch schon in dem so eben erschienenen astronomischen Jahrbuche für 1817
abgedruckt findet, setzen wir hier nur, zur Vergleichung mit dem, was die wirklichen
Beobachtungen gegeben haben, die Vorausbestimmung der Opposition selbst her.

\begin{center}1814 October 25. $12^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}5$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;28^{\prime\prime}4$\\
Heliocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;38\;32.7\;\mathrm{S.}$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{385}%
\makebox[12mm][l]{{\large\bfseries 380}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Auf der hiesigen Sternwarte wurde folgende Beobachtung mit dem Kreismicrometer gemacht.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|ccc|ccc|ccc}
1814 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Göttingen}} & \multicolumn{3}{c|}{\shortstack{Scheinbare gerade\\Aufsteigung}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Abweichung}} \\
\hline
Sept.\ 16 & $12^{\mathrm u}$ & $1^{\mathrm m}$ & $1^{\mathrm s}$ & $46^{\circ}$ & $16^{\prime}$ & $23^{\prime\prime}4$ & $11^{\circ}$ & $4^{\prime}$ & $20^{\prime\prime}9$ S. \\
\end{tabular}\end{center}

\par\indent Da sich hiedurch die Richtigkeit der Ephemeride bestätigte, und nicht zu zweifeln war, dass
auf andern Sternwarten der Planet mit festen Instrumenten würde beobachtet werden können, so
wäre die weitere Fortsetzung der Kreismikrometerbeobachtungen ohne Zweck gewesen. Uebrigens
gründete sich obige Beobachtung auf zahlreiche Vergleichungen, und war im Tagebuche als sehr
gut bezeichnet.

\Needspace{19\baselineskip}\par\indent Auf der \emph{Seeberger} Sternwarte beschränkte man sich mit Recht auf die Beobachtungen am
Mittagsfernrohr, da der Planet zu lichtschwach war, um von dem \textsc{Dollond}schen Quadranten
zuverlässige Declinationen erwarten zu können. Die von Hrn. von \textsc{Lindenau} und Hrn.
\textsc{Nicolai} beobachteten geraden Aufsteigungen sind folgende:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{14\baselineskip}\par\indent Die von Hrn. \textsc{Schumacher} auf der \emph{Mannheimer} Sternwarte mit dem achtfüssigen
Mauerquadranten angestellten Beobachtungen wurden vollständig im Original eingesandt, und
hier von Hrn. \textsc{Encke} auf das sorgfältigste reducirt. Es ergab sich daraus folgendes:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Bei den beiden letzten Beobachtungen war der Planet so lichtschwach, dass er sich nur mit
Mühe erkennen liess.

\Needspace{18\baselineskip}\par\indent Auf der neuen \emph{Königsberger} Sternwarte (von deren grosser Thätigkeit unsre Blätter
schon mehrere Proben gegeben haben), machte Hr. Prof. \textsc{Bessel} folgende
Beobachtungen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{386}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 381}}\par\nobreak\medskip
\par\indent Auch dieser vortreffliche Beobachter beklagt sich über die Schwierigkeiten, die die Lichtschwäche des Planeten den Beobachtungen entgegenstellte.

\Needspace{31\baselineskip}\par\indent Die Resultate der Vergleichung dieser sämmtlichen Beobachtungen mit den zuletzt gefundenen Elementen gibt folgende Uebersicht (wobei nur zu bemerken ist, dass die angewandte Epoche der mittleren Länge einige Secunden abweicht, vermöge eines dem Hrn.\ Prof.\ \textsc{Gauss} eigenthümlichen und an einem andern Orte umständlicher zu rechtfertigenden Verfahrens):

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{10\baselineskip}\par\indent Das aus diesen Beobachtungen gezogene Resultat für die \emph{zehnte Opposition} selbst ist endlich folgendes:

\begin{center}1814 Octob. 25. $12^{\mathrm u}\;33^{\mathrm m}\;22^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{21\baselineskip}\par\indent Die scharfe Vergleichung dieses Resultats mit den zuletzt gefundenen und durch die Jupiterstörungen gehörig berichtigten Elementen gab nur so kleine Unterschiede, dass die Grundelemente darnach keiner weitern Verbesserung bedürfen. Wir setzen also nur noch die Uebersicht der Uebereinstimmung sämmtlicher bisher beobachteten Oppositionen mit der Theorie des Hrn.\ \textsc{Gauss} hierher.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}
\GaussVIGathering{VI.}{71}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{387}%
\makebox[12mm][l]{{\large\bfseries 382}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.81}{Göttingische gelehrte Anzeigen. Stück 45. Seite 441. 1815 März 20.}

\par\indent In einem Schreiben an den Herrn Prof.\ \textsc{Gauss} vom 7.\ März theilte Hr.\ Doctor \textsc{Olbers} die Nachricht mit, dass er am 6.\ März im Perseus einen neuen Cometen entdeckt habe. Den 6.\ März $10^{\mathrm u}\,55^{\mathrm m}$ mittl.\ Zeit war seine gerade Aufsteigung $49^{\circ}\,7^{\prime}$, nordliche Abweichung $32^{\circ}\,7^{\prime}$. Den 7.\ März $7^{\mathrm u}\,40^{\mathrm m}$ die gerade Aufsteigung $49^{\circ}\,22^{\prime}$, nordliche Abweichung $32^{\circ}\,32^{\prime}$. Es lässt sich hiernach erwarten, dass dieser Comet noch ziemlich lange sichtbar bleiben werde. Uebrigens ist er sehr klein, hat einen schlecht begrenzten Kern, und einen sehr blassen durchsichtigen Nebel, und ist dem zweiten Cometen von 1811, wie dieser im Februar 1812 erschien, an Licht und Form ähnlich.

\par\indent Gleich nach Eingang dieses Briefes am 13.\ März wurde dieser neue Comet auf der hiesigen Sternwarte aufgesucht. Nur auf wenige Minuten klärte sich der Himmel so weit auf, dass der Comet zwischen 159 und 164 im Perseus (nach \textsc{Bodens} Catalog) bemerkt werden konnte. Allein zu schnell folgten schon wieder Regenwolken, so dass auch nicht einmal eine Schätzung möglich war.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-387-lower}{}\label{native-387-lower}
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.86}{Göttingische gelehrte Anzeigen. Stück 55. Seite 537..538. 1815 April 8.}

\par\indent Vom 13.\ bis 31.\ März waren hier nur vier heitere Abende, wo der neue Comet beobachtet werden konnte. Folgendes ist daher die ganze auf der hiesigen Sternwarte bisher erhaltene Ausbeute von Beobachtungen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1815 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{3}{c|}{\shortstack{Scheinb. gerade\\Aufsteigung}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Abweichung}} \\

\hline
März 20 & $10^{\mathrm u}$ & $33^{\mathrm m}$ & $6^{\mathrm s}$ & $54^{\circ}$ & $7^{\prime}$ & $1^{\prime\prime}$ & $39^{\circ}$ & $7^{\prime}$ & $47^{\prime\prime}$ N. \\
21 & 10 & 11 & 37 & 54 & 33 & 21 & 39 & 36 & 57 \\
21 & 10 & 57 & 0 & 54 & 34 & 21 & 39 & 38 & 8 \\
25 & 9 & 46 & 38 & 56 & 28 & 50 & 41 & 38 & 5 \\
30 & 9 & 50 & 57 & 59 & 13 & 3 & 44 & 10 & 27 \\
\end{tabular}\end{center}

\par\indent Die zweite Beobachtung vom 21.\ März ist von Hrn.\ \textsc{Enke}, von dessen Geschicklichkeit in practisch-astronomischen Geschäften diese Blätter schon öfters Beweise gegeben haben. Weitere auswärtige Beobachtungen sind noch nicht eingegangen.

\Needspace{19\baselineskip}\par\indent Die vorläufige genäherte Bestimmung der Bahn dieses Cometen, welche Hr.\ Prof.\ \textsc{Gauss} nach diesen freilich nur dürftigen Beobachtungen gemacht hat, ist folgende:

\begin{center}\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{.51\linewidth}|p{.45\linewidth}@{}}
Durchgang durch die Sonnennähe & Neigung der Bahn\dotfill $45^{\circ}\;8^{\prime}\;55^{\prime\prime}$ \\
\quad Mittl. Zeit in Göttingen 1815 April 24.\newline
\hfill $16^{\mathrm u}\;37^{\mathrm m}\;34^{\mathrm s}$ &
Kleinster Abstand von der Sonne\newline \hfill $1.24738$ \\
Länge der Sonnennähe\dotfill $246^{\circ}\;7^{\prime}\;2^{\prime\prime}$ & Bewegung rechtläufig. \\
Aufsteigender Knoten\dotfill $82\;43\;4$ & \\
\end{tabular}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{388}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 383}}\par\nobreak\medskip
\par\indent Es lässt sich aus dieser Bestimmung bereits voraussehen, dass der Comet bis gegen Ende Aprils noch etwas an Licht zunehmen wird. Diese Zunahme ist aber sehr gering; er wird dem blossen Auge unsichtbar bleiben, und daher \emph{nur für die Astronomen} interessant sein. Er wird durch den Fahrmann und Luchs in den grossen Bär gehen, und dort, wegen seines immer mehr abnehmenden Lichts, im Juni sich dem Auge entziehen.

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-388-lower}{}\label{native-388-lower}
\begin{center}
\large PALLAS.
\end{center}
\GaussVICitation{.77}{Astronomisches Jahrbuch für 1818. Seite 167..173. Berlin 1815.}

\begin{flushright}
Göttingen, den 1.\ Februar 1815.
\end{flushright}

\par\indent Die auch im letzten Jahrbuche vorkommenden Berechnungen für die \emph{Pallas} haben sich wiederum auf das beste bestätigt. Ich selbst habe zwar den Planeten nur Einmal mit dem Kreismikrometer beobachtet

\begin{center}
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1814 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{3}{c|}{Gerade Aufsteig.} & \multicolumn{3}{c}{Abweichung} \\
\hline
Sept.\ 16 & $12^{\mathrm u}$ & $1^{\mathrm m}$ & $1^{\mathrm s}$ & $146^{\circ}$ & $16^{\prime}$ & $23^{\prime\prime}4$ & $11^{\circ}$ & $4^{\prime}$ & $20^{\prime\prime}9$ S. \\
\end{tabular}
\end{center}

\noindent allein durch eine schätzbare Reihe von Meridianbeobachtungen von den Herren von \textsc{Lindenau}, \textsc{Bessel} und \textsc{Schumacher} wurde ich in den Stand gesetzt die Opposition gut zu berechnen. Wegen der Details beziehe ich mich auf die Gött.\ gel.\ Anz.\ St.\ 199 [S.\ 379 d.\ B.] und führe hier blos das Endresultat an:

\begin{center}1814 Octob. 25. $12^{\mathrm u}\;33^{\mathrm m}\;22^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;11^{\prime\prime}3$\\
Geocentrische Breite, südl. & $.\;.\;.\;.\;.\;.\;.\;.$ & $37\;20\;53.2$\\
\end{tabular}\end{center}

\par\indent Die sämmtlichen 10 bisherigen Oppositionen werden durch meine Theorie bis auf wenige Sekunden dargestellt.

\Needspace{12\baselineskip}\par\indent Hr.\ \textsc{Enke} hat die verdienstliche Arbeit über sich genommen, die Rechnungen für die nächste Erscheinung im Voraus zu machen. Ich setze hier sein Resultat für die XI.\ Opposition her:

\begin{center}1816 April 9. $2^{\mathrm u}\;14^{\mathrm m}\;24^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $199^{\circ}\;34^{\prime}\;40^{\prime\prime}5$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $28\;6\;16.3\;\text{Nordl.}$\\
\end{tabular}\end{center}

\Needspace{8\baselineskip}\par\indent In der nächsten Opposition wird die \emph{Pallas} heller sein, als sie seit mehreren Jahren gewesen ist. Hier die verglichene Lichtstärke

\begin{center}\fontsize{9}{11}\selectfont
1812\ .\ 0.01666,\quad 1813\ .\ 0.01475,\quad 1814\ .\ 0.05476,\quad 1816\ .\ 0.05997
\end{center}

\par\indent Von der Ephemeride, welche derselbe geschickte junge Astronom berechnet hat, habe ich das Vergnügen Ihnen hier eine Abschrift beizulegen.

\par\indent Für die Beobachtungen des Wintersolstitium war in diesem Jahre das Wetter ungewöhnlich günstig. Ich habe nichts unterlassen, um diesen Beobachtungen alle mögliche Genauigkeit zu geben. Dazu
\par
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{389}%
\makebox[12mm][l]{{\large\bfseries 384}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent gehört, dass ein eigner Schirm blos auf das Objectiv Licht fallen liess, und alle andern Strahlen abhielt. Da bei meinen Beobachtungen früherer Solstitien diese Einrichtung noch nicht angebracht war, so wollte ich denselben kein vollkommenes Vertrauen schenken; inzwischen kann ich doch eigentlich nicht sagen, dass die Beobachtungen vor Anbringung des Schirms eine schlechtere Uebereinstimmung gegeben hätten. Das Resultat in Beziehung auf die Schiefe der Ekliptik ist nun ganz übereinstimmend mit dem des Hrn.\ \textsc{von Zach}, nemlich durch das Wintersolstitium finden sich $10^{\prime\prime}$ weniger als durch das Sommersolstitium. Ich möchte indessen dieses Phänomen lieber so ausdrücken: Wenn man für die Schiefe der Ekliptik den mittlern Werth zum Grunde legt, so geben Sonnenbeobachtungen immer eine im Durchschnitt $5^{\prime\prime}$ kleinere Polhöhe als Circumpolarsterne, denn nach meinen Erfahrungen gilt dies zu \emph{jeder} Jahrszeit. Dies sonderbare Phaenomen ist noch ein astronomisches Räthsel. Läge in dem Instrument irgend ein Grund, der uns berechtigte anzunehmen, dass es alle Zenithdistanzen um $2^{\prime\prime}5$ zu klein gebe, so würde es gelöst sein. Allein ich kann durchaus nichts entdecken, was einen Fehler immer in einerlei Sinn hervorbrächte. Besonders will ich noch ausdrücklich bemerken, dass die Gesichtslinie des Fernrohrs mit der Ebene des Instruments auf das genaueste nach einem mir eigenthümlichen Verfahren parallel gestellt ist. Dass zugleich auf genaue Verticalität der Ebene gesehen ist, und dass bei der Berechnung nichts versäumt ist (z.\,B.\ sind allemal die vom Biquadrat abhängenden Glieder mit in Betracht gezogen), brauche ich nicht zu erinnern: allerdings macht die Vernachlässigung jeder dieser Vorsichtsregeln die Zenithdistanz zu klein. Meine Beobachtungen des letzten Solstitiums waren folgende:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l l ccc l}
1814 Dec.\ 17 & W.\ Z.\ D.\ & $74^{\circ}$ & $53^{\prime}$ & $48^{\prime\prime}53$ & 12 Beob. \\
19 & & 74 & 57 & 35.13 & 14 \\
21 & & 74 & 59 & 24.02 & 14 \\
22 & & 74 & 59 & 38.63 & 14 \\
23 & & 74 & 59 & 21.10 & 14 \\
24 & & 74 & 58 & 36.74 & 14 \\
25 & & 74 & 57 & 22.29 & 14 \\
29 & & 74 & 57 & 51.39 & 12 \\
\end{tabular}
\end{center}

\par\indent An jedem Tage waren die Beobachtungen in 2 oder 3 Reihen getheilt, die einzeln meistens kaum eine, nie zwei Secunden vom Mittel abwichen.

\par\indent Zur ganz scharfen Berechnung dieser Beobachtungen hat es mir noch an Zeit gefehlt. Vorläufig aber folgt daraus, die Z.\ D.\ im Solstitium $74^{\circ}\,59^{\prime}\,36^{\prime\prime}6$, welches mit der Polhöhe $51^{\circ}\,31^{\prime}\,55^{\prime\prime}0$ eine Schiefe gibt, die $5^{\prime\prime}$ kleiner ist als sie in unsern besten Tafeln angenommen wird. Die Polhöhe gründet sich auf mehr als 200 Beobachtungen des Polarsterns in der obern und untern Culmination. Letztere gab $51^{\circ}\,31^{\prime}\,55^{\prime\prime}5$, erstere $51^{\circ}\,31^{\prime}\,54^{\prime\prime}5$, wenn ich Hrn.\ \textsc{Bessel}'s Tafeln zum Grunde legte.

\Needspace{17\baselineskip}\begin{flushright}
Göttingen, den 24.\ April
\end{flushright}

\par\indent Den \textsc{Olbers}'schen Cometen werden Sie nun ohne Zweifel selbst längst aufgefunden und beobachtet haben. Ich fand ihn zwar gleich am 13.\ März, wo ich die erste Nachricht von seiner Entdeckung erhielt, auf; allein das äusserst ungünstige Wetter erlaubte nicht eher als am 20.\ eine wirkliche Beobachtung. Meine Beobachtungen aus dem März sind folgende:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1815 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{3}{c|}{\shortstack{Scheinb. ger.\\Aufsteigung}} & \multicolumn{3}{c}{\shortstack{Scheinb. Abw.\\Nordlich}} \\

\hline
März 20 & $10^{\mathrm u}$ & $33^{\mathrm m}$ & $6^{\mathrm s}$ & $54^{\circ}$ & $7^{\prime}$ & $1^{\prime\prime}$ & $39^{\circ}$ & $7^{\prime}$ & $47^{\prime\prime}$ \\
21 & 10 & 11 & 37 & 54 & 33 & 21 & 39 & 36 & 57 \\
21 & 10 & 57 & 0 & 54 & 34 & 21 & 39 & 38 & 8 \\
25 & 9 & 46 & 38 & 56 & 28 & 50 & 41 & 38 & 5 \\
30 & 9 & 50 & 57 & 59 & 14 & 3 & 44 & 10 & 27 \\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{390}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 385}}\par\nobreak\medskip
\par\indent Die zweite Beobachtung vom 21. ist von Hrn. \textsc{Enke}, welcher auch die sämmtlichen Vergleichungs-Sterne
aus der \emph{Histoire Céleste} reducirt hat. Meine Beobachtungen vom April sind noch nicht reducirt. ---
Den 31. März berechnete ich aus obigen Beobachtungen folgende vorläufige parabolische Elemente,
welche auch noch jetzt nicht viel abweichen werden.

\begin{center}\fontsize{9}{11}\selectfont $\text{Sonnennähe}\left\{\begin{array}{lcr}
\text{Zeit 1815. April 24.} & .\;.\;.\;. & 16^{\mathrm u}\;37^{\mathrm m}\;34^{\mathrm s}\;\text{Göttinger Zeit}\\
\text{Länge} & .\;.\;.\;.\;.\;.\;.\;.\;. & 146^{\circ}\;7\;2\\
\text{Abstand} & .\;.\;.\;.\;.\;.\;.\;. & 1.24738\\
\end{array}\right.$\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.$ & $82\;43\;4$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $45\;8\;55$\\
\end{tabular}\end{center}
\noindent Bewegung rechtläufig.

\par\indent Ich hoffe, dass dieser Comet noch bis zum Juli sich beobachten, und demnächst seine Bahn mit
vieler Zuverlässigkeit elliptisch berechnen lassen wird.

\par\indent Die Juno war um die Zeit ihrer Opposition nur 9. bis 10. Grösse; ich habe sie zweimal gut
beobachtet, aber die Beobachtungen noch nicht reducirt.

\par\indent Von unserm trefflichen Heliometer hat bisher, wegen Mangels einer festen Aufstellung, noch
wenig Gebrauch gemacht werden können. Vorgestern ist endlich das seit beinahe einem Jahre
bestellte, und äusserst schön und sinnreich von \textsc{Frauenhofer} ausgeführte parallatische Stativ
angekommen.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-390-lower}{}\label{native-390-lower}
\begin{center}\large COMET.\end{center}
\begin{center}\parbox{.90\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 105. Seite 1041..1043. 1815 Juli 3.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Im 55. Stück dieser Blätter [S. 382 d. B.] sind die ersten auf der hiesigen Sternwarte
angestellten Beobachtungen des jetzt sichtbaren Cometen mitgetheilt worden: wir können denselben
jetzt noch folgende zwei vom Hrn. Prof. \textsc{Gauss} beifügen, den zufällige Umstände zu einer etwas
langen Unterbrechung genöthigt hatten.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & Mittlere Zeit & Gerade Aufst. & Abweichung.\\\hline
April 2 & $9^{\mathrm u}\;11^{\mathrm m}\;55^{\mathrm s}$ & $61^{\circ}\;2^{\prime}\;27^{\prime\prime}$ & $45^{\circ}\;39^{\prime}\;57^{\prime\prime}\;\mathrm{N.}$\\
Juni 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
\end{tabular}\end{center}

\par\indent Von zahlreichen Beobachtungen, welche von auswärtigen Astronomen mitgetheilt sind, führen wir
hier nur diejenigen an, welche auf der Sternwarte zu Padua von Hrn. \textsc{Santini} angestellt und durch
den Secretär der dortigen Section des K. K. Instituts Hrn. Ritter \textsc{Brera} in einem Schreiben vom 19.
Mai an Hrn Prof. \textsc{Gauss} eingesandt sind.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{391}%
\makebox[12mm][l]{{\large\bfseries 386}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mittlere Zeit\\in Padua} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung}\\\hline
April 24 & $9^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}$ & $80^{\circ}\;49^{\prime}\;33^{\prime\prime}$ & $56^{\circ}\;3^{\prime}\;16^{\prime\prime}$\\
28 & $8\;57\;49$ & $85\;57\;54$ & $57\;37\;53$\\
Mai 1 & $8\;57\;22$ & $90\;16\;13$ & $58\;41\;7$\\
2 & $9\;8\;51$ & $91\;47\;15$ & $59\;0\;32$\\
2 & $9\;40\;22$ & $91\;48\;48$ & $59\;0\;40$\\
6 & $9\;29\;48$ & $98\;13\;9:$ & $\text{wolkig}$\\
8 & $9\;10\;55$ & $101\;40\;4$ & $60\;35\;36$\\
8 & $9\;45\;26$ & $101\;42\;13$ & $60\;37\;0$\\
10 & $9\;9\;11$ & $105\;14\;41$ & $60\;59\;45:$\\
11 & $8\;37\;5$ & $107\;4\;0$ & $61\;6\;4$\\
11 & $9\;22\;30$ & $107\;7\;18$ & $61\;7\;30$\\
12 & $9\;3\;20$ & $108\;57\;37$ & $61\;16\;32:$\\
12 & $9\;48\;15$ & $109\;2\;11$ & $61\;16\;7$\\
17 & $10\;15\;15$ & $118\;47\;45$ & $61\;30\;45$\\
17 & $10\;31\;5$ & $118\;49\;35$ & $61\;30\;47$\\
\end{tabular}\end{center}

\par\indent Diese Beobachtungen wurden mit einem Kreismicrometer am \textsc{Adams}schen Quadranten angestellt.

\par\indent Mehrere Astronomen haben seitdem neue parabolische Elemente bestimmt, welche alle von den
ersten des Hrn. Prof. \textsc{Gauss}, welche a. a. O. mitgetheilt sind, wenig abweichen. So gut aber immer
die frühern Beobachtungen durch alle diese Elemente dargestellt wurden, so hatten diese doch das
Schicksal gemein, dass die spätern Beobachtungen sich schneller und stärker davon entfernten, als
man es sonst bei dergleichen Rechnungen gewohnt ist. Dies deutete schon auf eine merkliche
Verschiedenheit der Bahn von einer Parabel hin. Da der Comet jetzt immer lichtschwächer, und die
Beobachtungen immer schwieriger werden, so hielt Herr Prof. \textsc{Gauss} es für nützlich, zur
Erleichterung der noch zu machenden Beobachtungen noch eine Correction der parabolischen Elemente
vorzunehmen. Er fand aus den Beobachtungen vom 6. März, 25. April (beide von Hrn. Dr. \textsc{Olbers}) und
vom 12. Juni folgende Resultate:

\Needspace{12\baselineskip}\begin{center}\fontsize{10}{12}\selectfont Durchgang durch die Sonnennähe April 25.\par $11^{\mathrm u}\;41^{\mathrm m}\;19^{\mathrm s}$ M. Z. in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge der Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $147^{\circ}\;35^{\prime}\;55^{\prime\prime}$\\
Kleinster Abstand & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.23024$\\
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $82^{\circ}\;43^{\prime}\;6^{\prime\prime}$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;43\;13$\\
\end{tabular}\end{center}\begin{center}Bewegung rechtläufig.\end{center}

\par\indent Diese Elemente stellen die drei Beobachtungen vollständig sehr nahe dar: dessen ungeachtet
entfernen sie sich sehr stark (in den geraden Aufsteigungen \emph{bis auf eilf Minuten}) von den
dazwischen liegenden Beobachtungen. Diese Erscheinung, die oft vorkommen kann, darf nicht
befremden. Es folgt daraus einerseits, dass die Bahn bedeutend von einer Parabel abweicht,
anderseits, dass zur Bestimmung des Kegelschnitts obige drei Beobachtungen nicht geeignet sind,
indem sie allein ihn gewissermassen unbestimmt lassen (Der eigentliche Grund dieses Phänomens
liegt in dem Umstande, dass um die Zeit der mittlern Beobachtung die Richtung der geocentrischen
Bewegung nahe zusammenfiel mit der Richtung eines vom Cometen nach der Sonne gezogenen grössten
Kreises. M. s. die letzten Artikel im ersten Abschnitte des zweiten Buchs der \emph{Theor. Mot.
C. C.}). Es lässt sich daher erwarten, dass folgende kleine nach diesen parabolischen Elementen
berechnete Ephemeride auch sofort merklich von der wirklichen Bewegung abweichen wird, und zwar
wird sie die geraden Aufsteigungen zu klein, die Declinationen zu gross geben; inzwischen wird
dieselbe doch zur blossen leichtern Auffindung genau genug sein:

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{392}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 387}}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
\shortstack{$10^{\mathrm u}\;53^{\mathrm m}$\\in Göttingen} & \shortstack{Gerade\\Aufsteigung} & Abweichung\\\hline
Juni 20 & $174^{\circ}\;46^{\prime}$ & $46^{\circ}\;47^{\prime}\;\mathrm{N.}$\\
24 & $178\;55$ & $43\;56$\\
28 & $182\;41$ & $41\;3$\\
Juli 2 & $186\;7$ & $38\;8$\\
6 & $189\;16$ & $35\;16$\\
10 & $192\;11$ & $32\;25$\\
14 & $194\;53$ & $29\;40$\\
\end{tabular}\end{center}

\par\indent Die Lichtstärke ist am 20. Juni noch $\frac{3}{10}$, am 14. Juli hingegen nur die Hälfte von
derjenigen, welche der Comet am Tage seiner Entdeckung hatte.

\par\indent Obgleich es zu einer genauen Bestimmung der wahren Bahn des Cometen jetzt noch zu früh ist, so
hielt doch Herr Prof. \textsc{Gauss} es für interessant, eine vorläufige Bestimmung zu machen, die
wenigstens eine ungefähre Vorstellung von der unerwartet grossen Abweichung der Bahn von der
Parabel gibt, und ausserdem zur Discussion und Vorbereitung der Beobachtungen zur schärfern
Bestimmung dienen kann. Diese Rechnung ist, der Absicht gemäss, nur flüchtig gemacht, bloss auf
fünf isolirte Beobachtungen gegründet, und dabei auf Praecession, Aberration, Nutation und
Parallaxe gar keine Rücksicht genommen. Eine ängstliche Berücksichtigung dieser Umstände würde
bei einer solchen ersten Bestimmung verlorne Arbeit gewesen sein.

\Needspace{13\baselineskip}\begin{center}
Vorläufige \emph{elliptische} Elemente des Cometen von 1815.
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch die Sonnennähe April 26 $0^{\mathrm u}\;21^{\mathrm m}\;25^{\mathrm s}$\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge der Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $148^{\circ}\;58^{\prime}\;48^{\prime\prime}$\\
Abstand in der Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.21349$\\
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $83\;26\;21$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;30\;43$\\
Excentricität & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.933149$\\
\end{tabular}\end{center}

\par\indent Es folgt hieraus noch der Abstand in der Sonnenferne 35.091, Umlaufszeit $77\frac{1}{8}$ Jahre,
nahe eben so gross wie die des \textsc{Halley}schen Cometen. Durch diese Elemente sind alle jene groben
Abweichungen der parabolischen Bahn ganz weggeschafft, und Herr Prof. \textsc{Gauss} glaubt daher, sie
immer schon als eine Annäherung zur Wahrheit betrachten zu dürfen. Sollte vielleicht auch bei
künftiger schärferer Rechnung die Umlaufszeit merklich grösser ausfallen, so wird sie doch
schwerlich über 100 Jahre betragen können, und man kann daher diesen Cometen schon jetzt als eine
der merkwürdigsten Erscheinungen in den Annalen der Astronomie betrachten.

\par\Needspace{11\baselineskip}\bigskip
\hypertarget{native-392-lower}{}\label{native-392-lower}
\begin{center}
\large GAUSS AN BODE.
\end{center}
\GaussVICitation{.76}{Astronomisches Jahrbuch für 1818. Seite 229..232. Berlin 1815.}

\begin{flushright}
Göttingen den 9. Aug. 1815.
\end{flushright}

\par\indent Mit Vergnügen theile ich Ihnen hier meine sämmtlichen Cometenbeobachtungen mit; das so höchst
ungünstige Wetter und der Mondschein werden, fürchte ich, es wohl hindern, ihnen noch neue
beizufügen, obgleich der Comet sonst noch einige Wochen ganz gut würde beobachtet werden können.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{393}%
\makebox[12mm][l]{{\large\bfseries 388}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinb. gerade\\Aufsteigung} & \shortstack{Scheinb. Nordl.\\Abweichung}\\\hline
März 20 & $10^{\mathrm u}\;33^{\mathrm m}\;6^{\mathrm s}$ & $54^{\circ}\;7^{\prime}\;1^{\prime\prime}$ & $39^{\circ}\;7^{\prime}\;47^{\prime\prime}$\\
21 & $10\;11\;37$ & $54\;33\;21$ & $39\;36\;57$\\
25 & $9\;46\;38$ & $56\;28\;50$ & $41\;38\;5$\\
30 & $9\;50\;57$ & $59\;13\;2$ & $44\;10\;27$\\
April 2 & $9\;11\;55$ & $61\;2\;27$ & $45\;39\;57$\\
Juni 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
30 & $10\;49\;12$ & $184\;39\;24$ & $39\;22\;5$\\
Juli 13 & $10\;57\;20$ & $194\;32\;52$ & $29\;53\;54$\\
27 & $10\;4\;59$ & $203\;0\;56$ & $20\;37\quad:$\\
29 & $10\;13\;58$ & $204\;6\;3$ & $19\;24\;13$\\
Aug. 4 & $10\;14\;7$ & $207\;14\;8$ & $15\;53\;49$\\
\end{tabular}\end{center}

\par\indent Am 13. und 27. Juli so wie am 4. August wurden Sterne aus \textsc{Piazzis} Catalog (XII, 268; 1 Boot.;
XIII, 264. 265. 284) verglichen; an allen übrigen Tagen Sterne aus der Histoire Céleste und den
Mem. 1790. Die Beobachtungen sind alle am Kreismikrometer des 10füssigen \textsc{Herschel}schen Teleskops
angestellt, ausgenommen die vom 12. Juni, wo der Comet am \textsc{Frauenhofer}schen auf einer
vortrefflichen parallatischen Maschine aufgestellten Heliometer mit 219 Ursae majoris \textsc{Bode} (aus
den Mem. 1790 berechnet) verglichen wurde vermittelst der Distanz und des unmittelbar vom
Instrument angegebenen Positionswinkels. So vortreffliche Resultate indessen auch diese Methode
bei hellern Cometen geben mag, so ziehe ich doch in gegenwärtigem Falle (wo der lichtschwache
Comet vor dem mehr als 5mal hellern Sterne ganz verlosch, und nur erkannt werden konnte, wenn die
eine Objectivhälfte grösstentheils bedeckt war) gute Kreismikrometerbeobachtungen vor.

\Needspace{23\baselineskip}\par\indent Meine schon zu Ende März berechneten parabolischen Elemente glaube ich Ihnen schon früher
mitgetheilt zu haben. Die Abweichung derselben von der Bewegung des Cometen in den folgenden
Monaten zeigt sich beträchtlicher, als man es sonst in dergleichen Fällen gewohnt ist. Gleich
nachdem ich die Beobachtung vom 12. Juni erhalten hatte, berechnete ich aus dieser und zwei
Beobachtungen von \textsc{Olbers} vom 6. März und 25. April neue parabolische Elemente, die ich hieher
setze:

\Needspace{12\baselineskip}\begin{center}\fontsize{10}{12}\selectfont Durchgang durch die Sonnennähe 1815 April 25.\par $11^{\mathrm u}\;41^{\mathrm m}\;19^{\mathrm s}$ M. Z. in Göttingen\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge der Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $147^{\circ}\;35^{\prime}\;55^{\prime\prime}$\\
Länge des aufsteigenden Knoten & $.\;.\;.\;.\;.\;.\;.\;.$ & $82\;43\;6$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;43\;13$\\
Kleinster Abstand von der Sonne & $.\;.\;.\;.\;.\;.\;.\;.$ & $1.23024$\\
\end{tabular}\end{center}\begin{center}Bewegung rechtläufig.\end{center}

\par\indent Diese Elemnnte 
stellen zwar die drei zum Grunde gelegten Beobachtungen vollständig und fast genau
dar, allein demungeachtet weichen sie von den zwischenliegenden Beobachtungen beträchtlich ab (in
der geraden Aufsteigung bis auf 11 Minuten). Eine solche Erscheinung kann oft vorkommen, dass
drei vollständige Beobachtungen zur Bestimmung des Kegelschnitts nicht ausreichen, worüber ich in
den letzten Artikeln des ersten Abschnitts des zweiten Buches der Theoria Motus C. C.
umständlicher gesprochen habe. Da indessen durch die Abweichung der parabolischen Elemente von den
andern Beobachtungen entschieden war, dass die Bahn stark von der Parabel verschieden sein müsse,
so schien es mir interessant, eine vorläufige hypothesenfreie Berechnung der Bahn zu machen. Ich
legte dabei 5 Beobachtungen zu Grunde, die durch die herausgebrachte Ellipse bis auf Kleinigkeiten
dargestellt wurden. Auch haben diese (um die Mitte Juni berechneten und im 105. Stück der
hiesigen Gel. Anz. [S. 385 d. B.] abgedruckten) Elemente bis auf meine letzten Beobachtungen
fortwährend gute Uebereinstimmung
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{394}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 389}}\par\nobreak\medskip
\noindent behalten. Hr. \textsc{Nicolai} hat seitdem dieselben bereits einmal durch schärfere Rechnung und Benutzung
mehrerer Beobachtungen verbessert, und nur kleine Abänderungen erhalten. Mit Vergnügen sehe ich
auch, dass unser vortrefflicher \textsc{Bessel} sehr nahe übereinstimmende Resultate erhalten hat. Die weitere
Ausfeilung werde ich diesen geschickten Händen überlassen. Die Resultate werden ein kostbares Vermächtniss für unsere Enkel sein, die die Wiederkunft dieses höchst merkwürdigen Cometen feiern werden.

\Needspace{14\baselineskip}\begin{center}
\emph{Elliptische Elemente des Cometen von} 1815.
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch die Sonnennähe April 26.\par $0^{\mathrm u}\;21^{\mathrm m}\;25^{\mathrm s}$ in Göttingen.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge der Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $148^{\circ}\;58^{\prime}\;48^{\prime\prime}$\\
Abstand von der Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.21349$\\
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $83^{\circ}\;26^{\prime}\;21^{\prime\prime}$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;30\;43$\\
Excentricität & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.933149$\\
\end{tabular}\end{center}

\par\indent Hieraus folgt noch Abstand in der Sonnenferne $35.0911$ Umlaufszeit $77\tfrac12$ Jahre. Diese Umlaufszeit
kann nur um wenige Jahre ungewiss sein, und wahrscheinlich ist sie noch etwas zu gross.

\Needspace{9\baselineskip}\par\indent Von der Juno, welche in der diesjährigen Opposition nur die 10. Grösse hatte, habe ich folgende
drei Beobachtungen gemacht, vielleicht die einzigen, die überhaupt diesmal angestellt sind.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llrccc}
1815 & März & 1. & $10^{\mathrm u}\;22^{\mathrm m}\;0^{\mathrm s}$ & $\mathrm{AR}=197^{\circ}\;7^{\prime}\;56^{\prime\prime}8$ & $\mathrm{Decl.}=2^{\circ}\;19^{\prime}\;3^{\prime\prime}0\;\mathrm{S.}$\\
 & & 29. & $10\;8\;57$ & $192\;31\;51.8$ & $1\;32\;38.1\;\mathrm{N.}$\\
 & April & 8. & $9\;27\;43$ & $190\;34\;51.9$ & $2\;53\;24.2$ ---\\
\end{tabular}\end{center}

\par\indent In Rücksicht des \textsc{Frauenhofer}schen Heliometers, wozu ich in dem letzten Frühjahr das überaus
schöne parallatische Stativ erhalten habe, bemerke ich, dass eine etwas ausführlichere Beschreibung
ohne eine genaue Zeichnung nicht wohl verständlich sein würde. Ich bin überzeugt, dass, wenn dem
Instrument eine sehr solide Aufstellung gegeben werden könnte, man bei den Bewegungen der parallatischen Maschine immer auf $\tfrac12$ Bogenminute sicher sein würde (die Verniers geben sogar $10^{\prime\prime}$ an); allein
dies erlaubt mein gegenwärtiges Local nicht. Ich muss das Instrument bald in diese bald in jene Thür
stellen; inzwischen habe ich Mittel gefunden, überall dem Instrument in sehr kurzer Zeit sogleich bis
auf 1 oder höchstens $2^{\prime}$ seine richtige Stellung zu geben, und finde dann z.\,B. bei günstiger Luft den
Polarstern, den Merkur etc. bei Tage mit leichter Mühe.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-394-lower}{}\label{native-394-lower}
\begin{center}
\large COMET.
\end{center}
\GaussVICitation{.89}{Göttingische gelehrte Anzeigen. Stück 149. Seite 1473..1476. 1815 Septemb. 18.}

\par\indent Die Beobachtungen des so höchst merkwürdigen Cometen, von welchem wir mehrere Male in
diesen Blättern Nachrichten mitgetheilt haben, sind auf der hiesigen Sternwarte von dem Herrn Prof.
\textsc{Gauss} länger fortgesetzt worden, als sich anfangs hoffen liess. Da sie gegenwärtig geschlossen sind, so
stellen wir sie hier vollständig zusammen.

\GaussVIGathering{VI.}{73}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{395}%
\makebox[12mm][l]{{\large\bfseries 390}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinb. gerade\\Aufsteigung} & \shortstack{Scheinbare\\Abweichung}\\\hline
März 20 & $10^{\mathrm u}\;33^{\mathrm m}\;6^{\mathrm s}$ & $54^{\circ}\;7^{\prime}\;1^{\prime\prime}$ & $39^{\circ}\;7^{\prime}\;47^{\prime\prime}\;\mathrm{N.}$\\
21 & $10\;11\;37$ & $54\;33\;21$ & $39\;36\;57$\\
25 & $9\;46\;38$ & $56\;28\;50$ & $41\;38\;5$\\
30 & $9\;50\;57$ & $59\;13\;3$ & $44\;10\;27$\\
April 2 & $9\;11\;55$ & $61\;2\;27$ & $45\;39\;57$\\
Juni 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
30 & $10\;49\;12$ & $184\;39\;24$ & $39\;22\;5$\\
Juli 13 & $10\;57\;20$ & $194\;32\;52$ & $29\;53\;54$\\
27 & $10\;4\;59$ & $203\;0\;56$ & $20\;37\quad:$\\
29 & $10\;13\;58$ & $204\;6\;3$ & $19\;24\;13$\\
Aug. 4 & $10\;14\;7$ & $207\;14\;8$ & $15\;53\;49$\\
25 & $9\;1\;44$ & $217\;1\;31$ & $5\;33\;36$\\
\end{tabular}\end{center}

\par\indent Wir bemerken dabei noch, dass am 13. und 27. Juli und 4. August Sterne aus \textsc{Piazzis} Cataloge
zur Vergleichung angewandt sind, an allen übrigen Tagen hingegen Sterne, deren Positionen aus der
\emph{Histoire Céleste} oder den \emph{Mémoires de l'Ac. de Paris} 1790 reducirt sind. Die Beobachtungen sind alle
am Kreismikrometer des 10füssigen \textsc{Herschel}schen Teleskops angestellt, die vom 12. Juni ausgenommen,
wo der Abstand von 219 im grossen Bär nach \textsc{Bode} und der Richtungswinkel mit einem vortrefflichen
\textsc{Frauenhofer}schen Heliometer gemessen wurden.

\par\indent Die elliptische Bahn, welche Hr. Prof. \textsc{Gauss} um die Mitte des Juni bestimmt hatte, und die im
105. Stück dieser Blätter [S. 385 d. B.] mitgetheilt ist, hat auch mit allen spätern Beobachtungen eine
gute Uebereinstimmung beibehalten. Spätere und auf sorgfältigere Discussion der Beobachtungen gegründete Bestimmungen dieser Bahn, welche die Hrn. \textsc{Bessel} und \textsc{Nicolai} ausgeführt haben, weichen
gleichfalls nur wenig von jener ab, und die kurze Umlaufszeit dieses Cometen kann jetzt nur noch um
eine kleine Grösse ungewiss sein. Wir stellen hier diese Bestimmungen zusammen.

\Needspace{21\baselineskip}\begin{center}
\emph{Elliptische Elemente des Cometen berechnet vom Hrn. Prof.} \textsc{Bessel.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch die Sonnennähe April 26.\par $0^{\mathrm u}\;5^{\mathrm m}\;14^{\mathrm s}5$ Mittlere Zeit in Paris\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{21\baselineskip}\begin{center}
\emph{Elliptische Elemente des Cometen, berechnet von Hrn.} \textsc{Nicolai}, \emph{auf der Seeberger Sternwarte.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch die Sonnennähe April 26.\par $0^{\mathrm u}\;55^{\mathrm m}\;32^{\mathrm s}$ M. Z. der Seeberger Sternwarte\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{396}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 391}}\par\nobreak\medskip
\begingroup\setlength{\rightskip}{0pt plus 1em}\par\indent Die Vergleichung der letztern Elemente mit den spätesten hiesigen Beobachtungen gab folgende\par\endgroup

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{9pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Wir holen bei dieser Gelegenheit auch noch die Anzeige der Beobachtungen der \emph{Juno} nach,
welche vom Hrn. Prof. \textsc{Gauss} um die Zeit der Opposition gemacht sind. Es scheint nicht, dass dieser
diesmal ungemein lichtschwache Planet auf einer andern Sternwarte beobachtet wäre.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{14\baselineskip}\par\indent Hr. \textsc{Nicolai} übernahm die Vergleichung dieser Beobachtungen mit den letzten durch Hrn. \textsc{Möbius}
berechneten Elementen (S. Mon. Corresp. 1813. Bd. XXVIII. S. 577), und fand, nachdem er die Epoche
um $4^{\prime}$ $55^{\prime\prime}$ vergrössert hatte, folgende

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent und hieraus die Opposition mit der Sonne

\begin{center}1815 März 31.\quad $12^{\mathrm u}\;56^{\mathrm m}\;43^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{21\baselineskip}\par\indent Ferner erhielt dieser geschickte Astronom durch Verbindung dieser Opposition mit den drei vorhergehenden folgende

\Needspace{18\baselineskip}\begin{center}
\emph{Neue Elemente der Juno.}
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Eine nach diesen Elementen von Hrn \textsc{Nicolai} berechnete Ephemeride wird in dem astronomischen Jahrbuche für 1818 bekannt gemacht werden.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{397}%
\makebox[12mm][l]{{\large\bfseries 392}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\large GAUSS AN BODE.
\end{center}
\GaussVICitation{.76}{Astronomisches Jahrbuch für 1819. Seite 219..221. Berlin 1816.}
\begin{flushright}Göttingen den 10. August 1816.\end{flushright}

\par\indent Ihrem Wunsche zufolge, habe ich das Vergnügen, Ihnen, verehrtester Freund, beigehend Ephemeriden für die nächste Erscheinung der Pallas und Juno zu übersenden, die ich mit einigen Anmerkungen begleite.

\par\indent Die Ephemeride für die Pallas ist von Hrn \textsc{Westphal} aus Schwerin berechnet, welcher sich hier gegenwärtig mit Eifer der Astronomie widmet. Es ist dabei — wie immer seit 5 Jahren — auf die Störungen nach meiner Theorie Rücksicht genommen, und daher die genaueste Uebereinstimmung zu erwarten. Die nächste Opposition hat Hr. \textsc{Westphal}, wie folgt, im Voraus berechnet:
\begin{center}\fontsize{10}{12}\selectfont
1817 Juli 11. $8^{\mathrm u}\;45^{\mathrm m}\;5^{\mathrm s}$ Mittlere Zeit in Göttingen\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $289^{\circ}\;3^{\prime}\;22^{\prime\prime}$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $43\;33\;1$\\
\end{tabular}\end{center}

\par\indent An Licht wird die Pallas im nächsten Jahre sehr schwach sein, und nur 10—11. Grösse haben. Folgendes ist die Uebersicht der Lichtstärke in den letzten und der künftigen Opposition:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{11pt}\begin{tabular}{lr|lr}
1812 & $0.01666$ & 1816 & $0.05997$\\
1813 & $0.01475$ & 1817 & $0.01289$\\
1814 & $0.05476$ & 1818 & $0.02122$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\par\indent Die Juno habe ich selbst zweimal am Kreismikrometer beobachtet:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\begin{tabular}{l|c|c|c}
1816 & Mittlere Zeit & Gerade Aufsteig. & Südl. Abweich.\\\hline
Juni 12 & $10^{\mathrm u}\;47^{\mathrm m}\;27^{\mathrm s}5$ & $251^{\circ}\;46^{\prime}\;8^{\prime\prime}0$ & $3^{\circ}\;42^{\prime}\;4^{\prime\prime}7$\\
13 & $10\;27\;34.7$ & $251\;33\;47.6$ & $3\;41\;11.7$\\
\end{tabular}\end{center}

\Needspace{11\baselineskip}\par\indent Bei dem so ungewöhnlich schlechten Wetter, welches im vorigen Frühjahr herrschte, konnten nicht mehr Beobachtungen gemacht werden. Ich habe daraus folgende Resultate für die Opposition abgeleitet:
\begin{center}\fontsize{10}{12}\selectfont
1816 Juni 3. $4^{\mathrm u}\;20^{\mathrm m}\;20^{\mathrm s}$ Mittlere Zeit in Göttingen\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $252^{\circ}\;51^{\prime}\;39^{\prime\prime}2$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $18\;34\;3.1$ Nördl.\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\par\indent Hr. \textsc{Enke}, welcher nachher diese Rechnung wiederholt und dabei auch die Wilnaer Beobachtungen mit benutzt hat, fand
\begin{center}\fontsize{10}{12}\selectfont
Juni 3 \quad $4^{\mathrm u}\;17^{\mathrm m}\;31^{\mathrm s}$ \quad Mittlere Zeit in Göttingen\par
$252^{\circ}\;51^{\prime}\;32^{\prime\prime}6$\par
$18\;34\;14.6$
\end{center}

\par\indent Aus der Combination der vier letzten Oppositionen leitete ich folgende Elemente ab:
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{398}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries JUNO.\par}%
\makebox[12mm][r]{{\large\bfseries 393}}\par\nobreak\medskip
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Mittlere Länge 1817 Sept. 6. $0^{\mathrm u}$ in Göttingen & $.\;.$ & $8^{\circ}\;51^{\prime}\;41^{\prime\prime}$\\
Sonnennähe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53\;16\;46$\\
Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;9\;41$\\
Neigung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;3\;49$\\
Excentricitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;46\;0$\\
Tägliche mittlere tropische Bewegung & $.\;.\;.\;.$ & $812^{\prime\prime}40187$\\
Logarithm der halben grossen Axe & $.\;.\;.\;.\;.\;.$ & $0.4269223$\\
\end{tabular}\end{center}

\par\indent (Es ist wohl überflüssig zu bemerken, dass diese Elemente blos zu dem Zweck berechnet sind, zu der Berechnung der nächsten Ephemeride zu dienen: so lange die Störungen noch nicht entwickelt sind, ist dies Verfahren das bequemste und genaueste.)
\par\indent Nach diesen Elementen hat Hr. Prof. \textsc{Harding} eine Ephemeride für die nächste Erscheinung berechnet, von welcher ich Ihnen hier eine Abschrift beilege. Dieselbe Rechnung ist auch von Hrn. \textsc{Posselt} ausgeführt, dessen Ephemeride von der gegenwärtigen überall nur in den Secunden abweichend in Hrn. \textsc{von Lindenau}'s Zeitschrift abgedruckt wird. Die nächste Opposition fällt nach Hrn. Professor \textsc{Harding}'s Rechnung aus obigen Elementen.
\begin{center}\fontsize{10}{12}\selectfont
1817 Sept. 6. $4^{\mathrm u}\;10^{\mathrm m}\;30^{\mathrm s}$ mittlere Zeit in Göttingen.\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $343^{\circ}\;37^{\prime}\;36^{\prime\prime}$\\
Geocentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $3\;6\;9$ Nördl.\\
Die Lichtstärke 1816 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.01747$\\
\hfill1817 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.11398$\\
\end{tabular}\end{center}

\par\indent Erlauben Sie mir noch ein Paar Bemerkungen über veränderliche Sterne. Dem von Herrn Prof. \textsc{Harding} gefundenen in der Jungfrau legt Hr. \textsc{Koch} im Jahrbuche 1818 eine Periode von 295 Tagen bei, ohne anzugeben, worauf sich dieselbe gründet: allein mit den Beobachtungen des Hrn. Prof. \textsc{Harding} verträgt sich diese Periode nicht. — Einen zweiten veränderlichen Stern hat Hr. Prof. \textsc{Harding} im Jahre 1811 im Wassermann südlich unter $\omega^2$ bemerkt, der von der sechsten Grösse allmählich, und zwar in ungefähr $2\frac12$ Monaten zur völligen Unsichtbarkeit übergeht, dessen Lichtwechsel überhaupt aber sich in keine regelmässige Periode zu fügen scheint. Seine mittlere Stellung 1800 war
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Gerade Aufsteigung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $353^{\circ}\;21^{\prime}\;48^{\prime\prime}5$\\
Jährliche. Ver. & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+46.56$\\
Südliche Abweichung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $16^{\circ}\;23^{\prime}\;13^{\prime\prime}4$\\
Jährliche Abnahme & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $19.88$.\\
\end{tabular}\end{center}

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-398-part-lower}{}\label{native-398-part-lower}
\begin{center}\parbox{.98\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
V. \textsc{Lindenau} u. \textsc{Bohnenberger} Zeitschrift für Astronomie u. verwandte Wiss.\par
Band IV. Seite 119..131. Juli u. August. 1817.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{flushright}Göttingen, den 18. Juli 1817.\end{flushright}
\par\indent Wenn ich nicht irre, habe ich Ihnen, theuerster Freund, meine Beobachtungen des Polarsterns am zwölfzolligen \textsc{Reichenbach}schen Kreise noch nicht vollständig mitgetheilt: ich freue mich, dass ich
\par
\fancypagestyle{gaussVIGathering74}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{74}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering74}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{399}%
\makebox[12mm][l]{{\large\bfseries 394}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries POLARSTERN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent jetzt eine Reihe Solstitialbeobachtungen damit verbinden kann, die in diesem Jahre durch das schönste Wetter mehr als je begünstigt wurden. Diese Beobachtungen sind auf der neuen Sternwarte gemacht, deren Bau übrigens, wie Sie wissen, noch nicht ganz vollendet ist, und deren eigentliche Thätigkeit erst von der Zeit datiren wird, wo die neuen Meridian-Instrumente angelangt und aufgestellt sein werden. Die Mitte der neuen Sternwarte liegt nach meiner geodätischen Bestimmung $6^{\prime\prime}11$ südlich, und $1^{\mathrm s}90$ östlich von der Mitte der alten. Der Platz, wo ich den Polarstern beobachtete, liegt $0^{\prime\prime}12$ nördlich, der Platz der Sonnenbeobachtungen $0^{\prime\prime}16$ südlich von der Mitte.

\par\indent Sie erinnern sich, dass in einigen meiner frühern Briefe von der Muthmassung die Rede gewesen ist, der so viel besprochene Unterschied der Polhöhe aus Beobachtungen der Circumpolarsterne und aus Sonnenbeobachtungen könne bei den kleinern Vervielfältigungskreisen seinen Grund in einer Biegung der Objectivseite des Fernrohrs haben, da man am Objectiv als Gegengewicht nicht blos für das prismatische Ocular, sondern auch für die Klammer einen starken messingenen Ring vorsteckt. Falls dadurch eine nachtheilige Biegung hervorgebracht werden sollte, so müsste nach \textsc{Reichenbachs} Rathe dies vorgesteckte Gewicht so viel vermindert werden, dass dadurch blos das Fernrohr gehörig äquilibrirt würde, und die Klammer durch ein am Alhidadenkreise angeschraubtes Gewicht zu balanciren. Zu meiner Absicht war es jedoch noch zweckmässiger, jenes vorgesteckte Gewicht ganz wegzunehmen, und das ganze Gleichgewicht durch ein am Alhidadenkreise angeschraubtes Gewicht zu bewirken. Denn es ist klar, dass, wenn jene Vermuthung gegründet gewesen wäre, nunmehr durch die nicht aufgehobene Biegung der Ocularseite des Fernrohrs ein Fehler im entgegengesetzten Sinn hervorgehen müsste. Wenn vorher wegen einer Biegung alle Zenithdistanzen zu klein gemessen wären, so müssten sie nun alle zu gross werden und Polarstern-Beobachtungen eine zu kleine, die Sonne eine zu grosse Polhöhe geben. Allein der Erfolg hat dies durchaus nicht bestätigt; die auf der neuen Sternwarte aus dem Polarstern, bei angeschraubtem Gewicht, bestimmte Polhöhe ist fast haarscharf dieselbe, die aus der Uebertragung der mit angestecktem Gewicht auf der alten Sternwarte beobachteten folgt, und die Sonnenbeobachtungen weichen in demselben Sinn und um dieselbe Grösse ab wie vorher. Ich hatte anfangs, ehe das Wetter zusammenhängende astronomische Beobachtungen erlaubte, einen andern Weg gewählt, jene Muthmassung zu prüfen. Ich hatte nemlich mehrere Reihen Zenithdistanzen eines terrestrischen Gegenstandes beobachtet, einige mit vorgestecktem, die andern mit angeschraubtem Gewicht. Die ersten Reihen gaben wirklich einen Unterschied in dem Sinn und ungefähr von der Grösse wie er sein müsste, wenn jene Quelle die wahre gewesen wäre. Allein bei den nachfolgenden Reihen verschwand dieser Unterschied fast ganz, und überhaupt gaben diese Beobachtungen des irdischen Gegenstandes, auf welchem sich nicht so scharf pointiren liess wie auf Objecte am Himmel, keine so gute Harmonie unter sich, wie zu dieser Prüfung nöthig gewesen wäre.

{\rightskip=0pt plus 1em \par\indent Ist dieser äusserst merkwürdige Unterschied dem Instrument zu\-zuschreiben, so muss in seinem Bau etwas sein, was bewirkt, dass wir die Zenithdistanzen damit zu klein beobachten. Jenes Gewicht war nicht schuld; mehrere andere Umstände, die ich in Verdacht zu ziehen geneigt war, habe ich gleichfalls nach sorgfältiger Prüfung einflusslos gefunden. Ich gestehe, dass ich bis jetzt keinen gefunden habe, dem ich eine \emph{solche} Wirkung beimessen könnte. Eine Wirkung \emph{entgegengesetzter} Art würde viel leichter zu erklären sein, und kann allerdings, wenn man nicht auf seiner Hut ist, statt finden. Ich selbst habe, wie Sie wissen, im vorigen Winter eine solche Erfahrung gemacht. Der Kreis war von mir ganz zerlegt, gereinigt und wieder zusammengesetzt worden. Meine ersten Beobachtungen des Polarsterns gaben mir wiederholt eine um $20^{\prime\prime}$ zu kleine Polhöhe. Es war also etwas da, was die Zenithdistanzen vermehrte. Ich fand nach mehreren andern Prüfungen die Quelle des Fehlers bald in einer Biegung der Ocularröhre, die an ihrem äussersten Ende im Fernrohr durch die Feder fest gedrückt
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{400}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries POLARSTERN.\par}%
\makebox[12mm][r]{{\large\bfseries 395}}\par\nobreak\medskip
\noindent wird. Diese mochte etwas lahm geworden sein; nachdem ihr durch einige Biegung die nöthige Spannkraft wiedergegeben war, fiel der Fehler sogleich weg. Auch wenn der Faden, an dem die Zenithdistanzen beobachtet werden, nicht gehörig gespannt ist, wird derselbe Fehler erfolgen. Der Faden hängt dann in der Mitte durch sein eignes Gewicht nieder; und man beobachtet offenbar die Zenithdistanzen zu gross. Es braucht wohl nicht erinnert zu werden, dass hier nicht von groben Fehlern die Rede ist; allein wenn der schlaffe Faden in der Mitte ein Paar Secunden niederhängt, während seine ganze Länge vielleicht über einen Grad beträgt, so erkennt das Auge noch keine Krümmung, es sei denn, dass man das Bild einer vollkommen geraden horizontalen Linie aus einer schicklichen Entfernung sich auf den Faden projiciren lässt.\par}

\par\indent Es ist aber gewiss, dass man das Instrument nicht fehlerfrei sprechen kann, ohne den entgegengesetzten Fehler andern Instrumenten aufzubürden, die einen solchen Unterschied zwischen den Stern- und Sonnenbeobachtungen gar nicht, oder von geringerer Grösse geben. Hat der 12zollige Kreis Recht, so geben die dreifüssigen Kreise mit stehender Säule und \textsc{Bessels} Kreis die Zenithdistanzen zu gross; hat der dreifüssige Kreis Recht, so gibt der zwölfzollige die Zenithdistanzen zu klein und der \textsc{Bessel}sche zu gross; hat der letzte Recht, so geben alle \textsc{Reichenbach}sche Kreise zu kleine Zenithdistanzen. Allein mit \emph{Gewissheit} kann man keinem Instrumente Recht geben, wenn man nicht entweder die mögliche Fehlerquelle an den andern Instrumenten bestimmt und unläugbar nachgewiesen, oder auch anderswoher die Unrichtigkeit der mit den andern Instrumenten gefundenen Resultate \emph{entschieden} dargelegt hat. Wie die Sachen jetzt liegen, müssen wir, däucht mir, noch gestehen, dass kein bestimmter Ausspruch zu thun ist. Die relative \emph{Wahrscheinlichkeit} wird jeder Astronom nach subjectiven Gründen vielleicht anders abwägen, denn ich finde es allerdings natürlich, dass wenn gleich gegen alle Instrumente kein bestimmter Vorwurf gerichtet werden kann, man dies am lebendigsten in Beziehung auf dasjenige fühlt, womit man selbst beobachtet und womit man also am meisten vertraut ist.

\par\indent Zwei Bemerkungen aber kann ich doch nicht umhin, hier noch beizufügen.

\par\indent \emph{Erstlich} scheint mir, dass man das Zeugniss der zwölfzolligen Kreise nicht \emph{deswegen} unbedingt verwerfen kann, \emph{weil} sie die kleinsten von diesen Instrumenten sind, wenn man nicht nachweisen kann, dass sie \emph{wegen ihrer Kleinheit} constante Fehler, die immer in demselben Sinn wirken, hervorbringen. Zufällige Fehler, die bald so bald anders wirken, könnte man eher wegen der Kleinheit erwarten, und doch zeigt die Erfahrung, dass sie eine eben so gute, oder wenigstens nicht viel schlechtere Harmonie geben, wie die grössern Instrumente. Ich weiss nicht, ob man \emph{im Allgemeinen} nicht bei grössern Instrumenten wegen ihrer Grösse wenigstens eben so sehr auf seiner Hut vor constanten Fehlern sein muss.

\par\indent \emph{Zweitens} gestehe ich, dass, ohne alle Rücksicht auf andere Umstände, ein Instrument \emph{deswegen}, \emph{weil} es gar keinen Unterschied zwischen Stern- und Sonnenbeobachtungen gibt, mir noch keine Präsumtion für sich zu haben scheint. Nicht zu gedenken, dass es doch noch nicht ganz ausgemacht ist, ob die Refraction für die Sonne und für die Fixsterne \emph{genau} dieselbe ist, so kommt hier noch ein anderer wichtiger Umstand in Betracht, worüber ich mit Ihnen, wie Sie sich erinnern, schon vor mehrern Jahren mich unterhalten habe, und den ich als eine mögliche Erklärungsart des Räthsels damals aufstellte, ohne eben sehr viel Gewicht darauf legen zu wollen. Ich wiederhole hier diesen Gegenstand, da bisher, so viel ich weiss, noch nicht öffentlich die Rede davon gewesen ist. Wir \emph{beobachten} den Mittelpunkt der Figur der Sonne; die Anziehungskraft der Sonne hingegen wird auf die Planeten proxime so wirken, als wäre sie im Schwerpunkt vereinigt, und der Schwerpunkt der Sonne, nicht der Mittelpunkt der Figur wird in der Ebene der Erdbahn liegen. Man darf nicht annehmen, dass beide in mathematischer Schärfe zusammenfallen, da ohne Zweifel der Sonnenkörper keine \emph{ganz} gleichartige Masse ist. Fiele der Schwerpunkt etwas südlich vom Mittelpunkt der Figur, so würde letzterer immer
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{401}%
\makebox[12mm][l]{{\large\bfseries 396}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries POLARSTERN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent eine kleine nördliche Breite haben, und in so fern man diese ignorirt, müsste aus
Sonnenbeobachtungen auf der nördlichen Erdhemisphäre immer eine zu kleine Polhöhe
folgen. So leicht und natürlich inzwischen diese Erklärungsart scheint, so ist sie
doch noch mit ihren Schwierigkeiten verbunden. Man müsste erst in eine tiefere
Untersuchung eingehen, in wie fern eine solche Zusammensetzung des Sonnenkörpers
möglich ist, wobei der Schwerpunkt um $\frac{1}{100}$ oder um $\frac{1}{1000}$ des
Sonnendurchmessers südlich vom Mittelpunkt der Figur fiele, ohne dass die Oberfläche
des Sonnenkörpers, nach den Bedingungen des Gleichgewichts, mehr von der Kugelgestalt
abwiche, als es nach den Beobachtungen der Fall ist. Auch die beobachteten
Mercurs-Durchgänge kommen hier in Betracht. Da die aus denselben abgeleiteten Breiten
des Mercurs sich auf die Voraussetzung gründen, dass der Mittelpunkt der Figur der
Sonne in der Ebene der Ecliptik selbst ist, so würden alle beobachteten Breiten zu
südlich sein. Die daraus abgeleitete Länge des aufsteigenden Knotens würde zu gross,
die des niedersteigenden zu klein ausfallen, und beide würden nicht übereinstimmen.
Die von Ihnen in der Mercurstheorie mitgetheilten Zahlen deuten in der That auf so
etwas hin, scheinen sich aber nicht mit einem so grossen Unterschiede, wie die
zwölfzolligen Kreise geben, zu vertragen. Freilich sind die beobachteten Durchgänge
durch den niedersteigenden Knoten in zu geringer Anzahl. Und da Sie über die von
Ihnen gewählten Beobachtungen und die Art, wie die Breiten daraus gefolgert sind,
kein Detail mitgetheilt haben, so lässt sich über den Grad der Genauigkeit, welchen
man jeder einzelnen Breite beilegen muss, nicht urtheilen. Es wäre aber wohl der
Mühe werth, die Mercurs-Durchgänge aus diesem Gesichtspunkte noch einmal auf das
sorgfältigste zu discutiren.

\par\indent Es würde ungemein interessant sein, wenn wir Beobachtungen der Sonne und der
südlichen Circumpolarsterne mit Repetitionskreisen aus der südlichen Erdhemisphäre
hätten. Die südliche Breite müsste aber so gross sein, dass die Refraction bei den
Circumpolarsternen keine erhebliche Ungewissheit hervorbringen könnte.

\par\indent Ich bemerke noch bei dieser Gelegenheit, dass Hr. Prof. \textsc{Schumacher} mir die
von seinem Bruder, Hrn. Capitain \textsc{Schumacher} in Friedrichsmark mit einem
\textsc{Reichenbach}schen, dem Ihrigen ganz ähnlichen, astronomischen Theodolithen
beobachtete Polhöhe mitgetheilt hat, welche aus Beobachtungen des Polarsterns
$=55^{\circ}\,58^{\prime}\,41^{\prime\prime}3$, aus Sonnenbeobachtungen $=55^{\circ}\,58^{\prime}\,36^{\prime\prime}6$ folgte.
Der Unterschied ist fast genau derselbe wie bei meinen Beobachtungen.

\Needspace{16\baselineskip}\par\indent\emph{Beobachtungen des Polarsterns in der untern Culmination auf der Göttinger
neuen Sternwarte.}

\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}
\begin{tabular}{l|c|c|c|c|c|c}
1817 & \begin{tabular}{c}Anz. d.\\Beob.\end{tabular}
& \begin{tabular}{c}Scheinbare\\Zenithdistanz\end{tabular}
& Barometer & \begin{tabular}{c}Thermo-\\meter\end{tabular}
& \begin{tabular}{c}Re-\\fraction\end{tabular}
& \begin{tabular}{c}Refr. n.\\Bessel\end{tabular} \\
\hline
März 28 & 16 & $40^{\circ}\,7^{\prime}\,22^{\prime\prime}40$ & $27^{\mathrm z}\,8^{\mathrm l}2$ & $-0^{\circ}5$ & $50^{\prime\prime}78$ & $50^{\prime\prime}25$ \\
April\ \ 1 & 22 & $24.98$ & $14.9$ & $+3.0$ & $50.88$ & \\
\ \ \ \ \ \ \ \ 2 & 24 & $23.38$ & $13.3$ & $+3.7$ & $50.49$ & \\
\ \ \ \ \ \ \ \ 8 & 28 & $26.36$ & $7\;2$ & $+4.4$ & $49.40$ & $48.87$ \\
\ \ \ \ \ \ \ 11 & 26 & $25.00$ & $9.3$ & $-1.4$ & $51.16$ & \\
\ \ \ \ \ \ \ 13 & 12 & $29.83$ & $8.5$ & $0$ & $50.68$ & \\
Mai\ \ \ 7 & 30 & $34.68$ & $10.9$ & $+7.5$ & $49.22$ & $48.67$ \\
\end{tabular}
\end{center}

\Needspace{12\baselineskip}\par\indent Hieraus folgt:

\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & wahre Zenithdist. & Scheinb. Polardist. & Polhöhe \\
\hline
März 28 & $40^{\circ}\,8^{\prime}\,13^{\prime\prime}18$ & $1^{\circ}\,40^{\prime}\,2^{\prime\prime}51$ & $51^{\circ}\,31^{\prime}\,49^{\prime\prime}33$ \\
April\ \ 1 & $15.86$ & $3.70$ & $47.84$ \\
\ \ \ \ \ \ \ \ 2 & $13.87$ & $4.00$ & $50.13$ \\
\ \ \ \ \ \ \ \ 8 & $15.76$ & $5.79$ & $50.03$ \\
\ \ \ \ \ \ \ 11 & $16.12$ & $6.97$ & $50.51$ \\
\ \ \ \ \ \ \ 13 & $20.51$ & $7.26$ & $46.75$ \\
Mai\ \ \ 7 & $23.90$ & $13.50$ & $49.67$ \\
\end{tabular}
\end{center}

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{402}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries POLARSTERN.\par}%
\makebox[12mm][r]{{\large\bfseries 397}}\par\nobreak\medskip
\par\indent Also im Mittel aus 158 Beobachtungen $51^{\circ}\,31^{\prime}\,49^{\prime\prime}42$, oder auf die Mitte der Sternwarte reducirt

\begin{center}\fontsize{10}{12}\selectfont $51^{\circ}\,31^{\prime}\,49^{\prime\prime}30$ [$-0.644\,Q$ Handschriftliche Aufzeichnung.]\end{center}

\par\indent Die Refraction ist aus \textsc{Carlinis}, die Polardistanz aus \textsc{Bessels} Tafeln entlehnt. Meine Beobachtungen des Polarsterns der untern Culmination von 1813 auf der alten Sternwarte, nach denselben Tafeln berechnet, geben mir die Polhöhe derselben $51^{\circ}\,31^{\prime}\,55^{\prime\prime}48$, also auf die neue Sternwarte reducirt, 136 Beobachtungen,

\[ 51^{\circ}\,31^{\prime}\,49^{\prime\prime}37 \]

\par\indent Die Veränderung des Balancirgewichts hat also gar keinen Einfluss auf die Beobachtungen gehabt.

\par\indent Die obere Culmination des Polarsterns habe ich noch nicht beobachten können. Am 19. Februar beobachtete ich 6 Zenith-Distanzen, 2 Stunden von der obern Culmination entfernt, deren Berechnung ich hier als ein Beispiel noch beifügen will, um mein Versprechen in der M.\,C. 1813 S. 484 zu erfüllen. Ich sehe mit Vergnügen aus dem letzten Stück Ihrer Zeitschrift, dass auch Hr. \textsc{Littrow} diese Beobachtungsart mit Vortheil angewandt hat.

\Needspace{11\baselineskip}\par\indent Meine Beobachtungszeiten nach der Uhr waren

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{ccc}
$2^{\mathrm u}$ & $54^{\mathrm m}$ & $19^{\mathrm s}5$\\
 & $59$ & $55.0$\\
$3$ & $4$ & $57.0$\\
 & $8$ & $36.0$\\
 & $13$ & $24.0$\\
 & $15$ & $31.0$\\
\end{tabular}\end{center}

\par\indent (Die grossen Intervalle waren Folge des ungünstigen Wetters, das im ganzen Winter nur in einzelnen Augenblicken Sterne sichtbar werden liess). Der durchlaufene Bogen war $222^{\circ}\,23^{\prime}\,53^{\prime\prime}$, Barometer $27^{\mathrm z}\,10^{\mathrm l}3$, Thermometer $+4^{\circ}5$, Culminationszeit des Sterns $0^{\mathrm u}\,55^{\mathrm m}\,23^{\mathrm s}59$. Mein Berechnungsverfahren will ich hier blos practisch erklären.

\par\indent Das Mittel aller Uhrzeiten ist $3^{\mathrm u}\,6^{\mathrm m}\,7^{\mathrm s}08$; die Unterschiede von demselben ohne Rücksicht auf das Zeichen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{cc}
$11^{\mathrm m}$ & $47^{\mathrm s}58$\\
$6$ & $12.08$\\
$1$ & $10.08$\\
$2$ & $48.92$\\
$7$ & $16.92$\\
$9$ & $23.92$\\
\end{tabular}\end{center}

\par\indent Mit diesen Unterschieden gehe ich in die bekannte Correctionstafel der Circummeridianhöhen ein (ich bediene mich der des Hr. v. \textsc{Zach} in der Attraction des montagnes), woraus ich erhalte

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{c}
$273^{\prime\prime}01$\\
$75.50$\\
$2.68$\\
$15.56$\\
$104.11$\\
$173.42$\\
\end{tabular}\end{center}

\noindent das Mittel hieraus ist $107^{\prime\prime}38$, welchem in derselben Tafel das Argument $7^{\mathrm m}\,23^{\mathrm s}73$ entspricht. Ich schliesse hieraus (vermöge eines kleinen Kunstgriffs, dessen Grund man sich leicht selbst suppliren kann oder in den Götting. gel. Anz. 1815 S. 454 [März 23 S. bei den weiter unten folgenden Anzeigen in d.\,B.]\par
\GaussVIGathering{VI.}{75}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{403}%
\makebox[12mm][l]{{\large\bfseries 398}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries SONNENBEOBACHTUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent nachsehen mag), dass das Mittel der \emph{berechneten} Zenithdistanzen für die \emph{sechs} wirklichen Beobachtungszeiten proxime gleich sei dem Mittel der für die \emph{zwei} Uhrzeiten

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{ccccccccccc}
$3^{\mathrm u}$ & $6^{\mathrm m}$ & $7^{\mathrm s}08$ & $-$ & $7^{\mathrm m}$ & $23^{\mathrm s}73$ & $=$ & $2^{\mathrm u}$ & $58^{\mathrm m}$ & $43^{\mathrm s}35$\\
$3$ & $6$ & $7.08$ & $+$ & $7$ & $23.73$ & $=$ & $3$ & $13$ & $30.81$\\
\end{tabular}\end{center}

\Needspace{12\baselineskip}\noindent welchen die Stundenwinkel $30^{\circ}\,49^{\prime}\,56^{\prime\prime}9$ und $34^{\circ}\,31^{\prime}\,48^{\prime\prime}3$ entsprechen. Die für diese Stundenwinkel mit der aus \textsc{Bessels} Tafel entlehnten Declination $88^{\circ}\,20^{\prime}\,7^{\prime\prime}53$ und der Polhöhe $51^{\circ}\,31^{\prime}\,47^{\prime\prime}0$ nach bekannten Formeln berechneten Zenithdistanzen sind

\begin{center}\fontsize{10}{12}\selectfont\begin{tabular}{lrrr}
& $37^{\circ}$ & $2^{\prime}$ & $57^{\prime\prime}31$\\
& $37$ & $6$ & $32.75$\\\cline{2-4}
also das Mittel & $37$ & $4$ & $45.03$\\
\end{tabular}\end{center}
\noindent oder mit Rücksicht auf die durch $d\delta$, $d\varphi$ zu bezeichnenden Correctionen der zum Grunde gelegten Declination und Polhöhe\footnote{Die Coëfficienten sind mit dem mittlern Stundenwinkel aus einer von Hrn. \textsc{Westphal} für die hiesige Polhöhe berechneten Tafel entlehnt.}

\[ = 37^{\circ}\,4^{\prime}\,45^{\prime\prime}03 - 1.00\,d\varphi + 0.83\,d\delta \]

\par\indent Das Mittel der beobachteten Zenithdistanz ist $37^{\circ}\,3^{\prime}\,58^{\prime\prime}83$, oder von der Refraction $44^{\prime\prime}64$ befreiet

\[ = 37^{\circ}\,4^{\prime}\,43^{\prime\prime}47 \]

\par\indent Hieraus folgt also $d\varphi = +1^{\prime\prime}56 + 0.83\,d\delta$ oder die Polhöhe $= 51^{\circ}\,31^{\prime}\,48^{\prime\prime}56 + 0.83\,d\delta$. Die Beobachtungen der untern Culmination haben $51^{\circ}\,31^{\prime}\,49^{\prime\prime}42 - d\delta$ gegeben, woraus $d\delta = +0^{\prime\prime}47$ folgen würde, und die Polhöhe $51^{\circ}\,31^{\prime}\,48^{\prime\prime}95$. (Natürlich ist dies nur Beispiels halber hinzugefügt; um die Polhöhe von der zum Grunde gelegten Declination unabhängig zu machen, müssten die Beobachtungen in der Nähe der obern Culmination viel zahlreicher sein, und die Resultate würden dann nach der Methode der kleinsten Quadrate combinirt werden müssen). Man könnte auch eine Correction der zum Grunde gelegten geraden Aufsteigung mit einführen, allein man thut besser dies zu unterlassen, da dies Element gegenwärtig, Dank sei es Ihren und unsers \textsc{Bessels} Bemühungen, jetzt so scharf bestimmt ist.

\Needspace{22\baselineskip}\par\indent Ich lasse nunmehr meine Sonnenbeobachtungen folgen.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{404}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries SONNENBEOBACHTUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 399}}\par\nobreak\medskip
\Needspace{23\baselineskip}\par\indent Hieraus finde ich ferner

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}%
\end{center}

\par\indent Im Mittel aus 214 Beobachtungen

\[ = 28^{\circ}\,3^{\prime}\,52^{\prime\prime}15 \]

\par\indent Meine Wahrscheinlichkeitstheorie gibt mir den wahrscheinlichen Fehler dieses Resultats $= \pm 0^{\prime\prime}32$. Nach den Mailänder Ephemeriden (woraus auch Hr. Capitain \textsc{Schumacher} bei der Reduction seiner oben erwähnten Beobachtungen die Sonnendeclinationen entlehnte) ist die scheinbare Schiefe der Ekliptik $= 23^{\circ}\,27^{\prime}\,52^{\prime\prime}9$, also Polhöhe $51^{\circ}\,31^{\prime}\,45^{\prime\prime}05$ oder auf den Mittelpunkt reducirt

\begin{center}\fontsize{10}{12}\selectfont $50^{\circ}\,31^{\prime}\,45^{\prime\prime}21$ [$+0.472\,Q$ Handschriftliche Aufzeichnung.]\end{center}

\noindent um $4^{\prime\prime}09$ kleiner als aus dem Polarstern. Nach \textsc{Bessels} Schiefe der Ekliptik wäre der Unterschied noch anderthalb Secunden grösser.

\par\indent Ich muss noch bemerken, dass der Thermometerstand am Barometer nicht mit aufgezeichnet ist. Bei so mässigen Zenithdistanzen kann die Vernachlässigung der Reduction auf eine Normaltemperatur oder auf die Temperatur der Luft im Freien nur einen sehr kleinen Bruch von einer Secunde Unterschied geben. Sollte jemand die Beobachtungen nach andern Refractionstafeln und mit Rücksicht auf eine solche Refraction berechnen wollen, so wird es wenig fehlen, wenn er jedesmal bei den Sonnenbeobachtungen die Temperatur des Quecksilbers $2^{\circ}$ niedriger, bei den Polarsternbeobachtungen $2^{\circ}$ höher voraussetzt als die Temperatur im Freien. Zu dieser Bemerkung veranlasst mich die an sich sehr gegründete Erinnerung des Hrn. Prof. \textsc{Pasquich} in dem mir eben jetzt eingehändigten neuen Heft der Zeitschrift. [Handschriftlich: $51^{\circ}\,30^{\prime}\,48^{\prime\prime}26 - 0.966\,Q$ Wintersolst. 1817.]

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-404-part-lower}{}\label{native-404-part-lower}
\begin{center}\large GAUSS AN BODE.\end{center}
\begin{center}
\parbox{.69\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1820. Seite 201..205. Berlin 1817.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen, den 17. März 1817.\end{flushright}
\par\indent Da die Theorie der Pallasbewegung hinlänglich ausgebildet ist, so habe ich Hrn. Dr. \textsc{Tittel} aus Erlau, welcher sich anderthalb Jahre hier aufgehalten, veranlasst, die Ephemeride für 1818..1819 schon\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{405}%
\makebox[12mm][l]{{\large\bfseries 400}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries NORDSTERN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent jetzt zu berechnen. Ich habe das Vergnügen, Ihnen dieselbe hier für Ihr nächstes Jahrbuch in Abschrift beizulegen.

\par\indent Ist der Himmel im vorigen Winter bei Ihnen den Beobachtungen eben so ungünstig gewesen, wie hier? Höchst selten war die Sonne oder ein Stern zu erblicken. Am ganzen 19. Nov. v.\,J. schneiete es, und von der Sonnenfinsterniss war nichts zu sehen. Einige Abnahme der Tagshelle war um die Mitte der Finsterniss zu spüren, die jedoch nichts ausserordentliches hatte; wenigstens da es seitdem, selbst um Mittag, bei Schneegestöber, auch ohne Sonnenfinsterniss, öfters eben so dunkel gewesen. Bei der Mondfinsterniss vom 4. Dec. war der Himmel etwas weniger ungünstig. Anfang und Ende blieben zwar unsichtbar, allein folgende Phasen habe ich zum Theil zwischen fliegenden Wolken ganz gut beobachtet.

\Needspace{15\baselineskip}\par\indent 1816. December 4 auf der neuen Sternwarte.

\par\indent Eintritte.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{llrrrl}
Tycho 1. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  $8^{\mathrm u}$ & $17^{\mathrm m}$ & $2^{\mathrm s}$ & W. Z.\\
Tycho 2. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $18$ & $44$ & —\\
Kepler Mitte & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $29$ & $24$ & —\\
Copernicus 1. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $40$ & $28$ & —\\
Copernicus 2. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $45$ & $11$ & —\\
Aristarch 1. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $50$ & $28$ & —\\
Dionysius Mitte & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  $9$ & $0$ & $46$ & —\\
Censorinus Mitte & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $5$ & $44$ & —\\
\end{tabular}\end{center}

\Needspace{7\baselineskip}\begin{flushright}Göttingen, den 15. August 1817.\end{flushright}

\par\indent Der Bau der hiesigen neuen Sternwarte ist zwar noch nicht ganz, aber doch so weit vollendet, dass in zwei Zimmern beobachtet werden kann. Bis zur Ankunft und Aufstellung der neuen festen Meridianinstrumente werden die Beobachtungen mit dem 12z. \textsc{Reichenbach}schen Wiederholungskreise das Erheblichste sein. Ich theile Ihnen davon die Resultate der Beobachtungen des Nordsterns, und der Sonne im letzten Solstitium mit. Zuvörderst muss ich bemerken, dass nach meinen geodätischen Messungen die Mitte der neuen Sternwarte $6^{\prime\prime}1$ südlicher, und $1^{\mathrm s}90$ in Zeit östlicher liegt, als die Mitte der alten Sternwarte. Ferner, dass ich an dem Instrument selbst eine kleine Abänderung vorgenommen habe. Bei meinen frühern Beobachtungen bediente ich mich durchgehends des messingenen Ringes, der an der Objectivseite des Fernrohrs vorgesteckt wird, und nicht blos das Uebergewicht des prismatischen Oculars, sondern zugleich die Klammer balancirt. Man hatte vermuthet, dass durch diesen Ring eine Biegung des Fernrohrs (oder genauer zu reden, eine grössere Biegung der Objectivseite desselben, als durch das Ocular an der andern Seite erfolgt) hervorgebracht werden könnte. Die Folge davon würde sein, dass das Instrument alle Zenithdistanzen zu \emph{klein} geben müsste, und man muthmasste, dass dies vielleicht die Ursache von dem Unterschiede sei, den man bei Bestimmung der Polhöhe findet, je nachdem man Circumpolarsterne oder die Sonne beobachtet. Wäre jene Vermuthung gegründet, so müsste der Unterschied verschwinden, wenn man jenes Gegengewicht wegnimmt, oder vielmehr der Unterschied müsste dadurch ins Entgegengesetzte übergehen, da entschieden jetzt die Ocularseite des Fernrohrs ein Uebergewicht hat. Allein meine neuen Beobachtungen, wo jenes Gewicht weggenommen, und dagegen ein Gewicht an den Alhidadenkreis selbst geschraubt ist, sprechen ganz dagegen, und scheinen mir vollkommen zu beweisen, dass die Biegung des Fernrohrs durchaus unmerklich ist. Theils geben die neuen Beobachtungen des Nordsterns und der Sonne wieder ganz denselben Unterschied der Pol-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{406}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries NORDSTERN.\par}%
\makebox[12mm][r]{{\large\bfseries 401}}\par\nobreak\medskip
\noindent höhe, und in demselben Sinn, wie die andern; theils ist die absolute Bestimmung der Polhöhe der
neuen Sternwarte ganz einerlei mit der von der alten Sternwarte übertragenen.

\Needspace{15\baselineskip}\par\indent\emph{Beobachtungen des Nordsterns in der untern Culmination.}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & Anzahl & \shortstack{Wahre Zenithdi-\\stanz im Meridian} & Polhöhe \\
\hline
März 28 & 16 & $40^{\circ}\ 8^{\prime}\ 13^{\prime\prime}18$ & $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}33$ \\
April\ \ 1 & 22 & $15.86$ & $47.84$ \\
\ \ \ \ \ \ \ \ 2 & 24 & $13.87$ & $50.13$ \\
\ \ \ \ \ \ \ \ 8 & 28 & $15.76$ & $50.03$ \\
\ \ \ \ \ \ \ 11 & 26 & $16.16$ & $50.51$ \\
\ \ \ \ \ \ \ 13 & 12 & $20.51$ & $46.75$ \\
Mai\ \ \ 7 & 30 & $23.90$ & $49.60$ \\
Mittel & 158 & $\cdot\ \cdot\ \cdot\ \cdot\ \cdot$ & $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}42$ \\
\end{tabular}
\end{center}

\par\indent Bei Berechnung der Refraction ist \textsc{Carlini}'s Tafel, für die Declination des Nordsterns die
\textsc{Bessel}sche zum Grunde gelegt. Der Beobachtungsplatz liegt $0^{\prime\prime}12$ nördlich von der Mitte; die
Polhöhe von dieser ist also, aus obigen Beobachtungen $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}3$.

\par\indent Meine Beobachtungen des Nordsterns in der untern Culmination von 1813 geben mit denselben
Elementen reducirt die Polhöhe der alten Sternwarte $51^{\circ}\ 31^{\prime}\ 55^{\prime\prime}48$; die Uebertragung
gibt also dasselbe was die unmittelbaren Beobachtungen geben.

\par\indent Die Beobachtungen des Sommer-Sonnenstillstandes wurden in diesem Jahre von der Witterung mehr
als je begünstigt: der Beobachtungsplatz liegt $0^{\prime\prime}16$ südlich von der Mitte.

\Needspace{23\baselineskip}\par\indent\emph{Beobachtungen des Sonnenstillstandes.}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & Anzahl & \shortstack{Wahre Zenithdi-\\stanz im Meridian} & Im Solstitium \\
\hline
Juni\ 13 & 10 & $28^{\circ}\ 18^{\prime}\ 11^{\prime\prime}30$ & $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}26$ \\
\ \ \ \ \ \ 16 & 16 & $9\ \ 51.80$ & $48.63$ \\
\ \ \ \ \ \ 17 & 20 & $7\ \ 57.26$ & $55.30$ \\
\ \ \ \ \ \ 18 & 16 & $6\ \ 19.03$ & $53.46$ \\
\ \ \ \ \ \ 19 & 12 & $5\ \ \ 8.69$ & $54.66$ \\
\ \ \ \ \ \ 20 & 20 & $4\ \ 18.74$ & $51.41$ \\
\ \ \ \ \ \ 21 & 12 & $3\ \ 54.41$ & $48.91$ \\
\ \ \ \ \ \ 22 & 10 & $4\ \ \ 0.64$ & $52.10$ \\
\ \ \ \ \ \ 23 & 12 & $4\ \ 28.17$ & $51.77$ \\
\ \ \ \ \ \ 24 & 16 & $5\ \ 20.62$ & $51.62$ \\
\ \ \ \ \ \ 25 & 10 & $6\ \ 36.39$ & $49.96$ \\
\ \ \ \ \ \ 26 & 14 & $8\ \ 20.16$ & $51.61$ \\
\ \ \ \ \ \ 27 & 22 & $10\ 28.75$ & $53.49$ \\
\ \ \ \ \ \ 29 & 16 & $15\ 54.34$ & $51.86$ \\
\ \ \ \ \ \ 30 & 8 & $19\ 16.59$ & $53.88$ \\
\multicolumn{3}{l}{Mittel aus 214 Beobachtungen} & $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}15$ \\
\end{tabular}
\end{center}

\par\indent Die Zenithdistanz in der ersten Columne ist blos auf den Meridian reducirt und von der
Refraction befreit; die letzte Columne ist von Parallaxe und dem Einfluss der Sonnenbreite
befreit und auf den Augenblick der Sonnenwende reducirt. Für den Mittelpunkt der Sternwarte
erhalte ich also $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}31$. Mit der Schiefe der Ekliptik aus den Mailänder
Ephemeriden $23^{\circ}\ 27^{\prime}\ 52^{\prime\prime}9$ folgt hieraus die Polhöhe $51^{\circ}\ 31^{\prime}\ 45^{\prime\prime}21$, um $4^{\prime\prime}1$
kleiner, als aus dem Polarstern, oder umgekehrt, wenn die Polhöhe aus dem Polarstern zum Grunde
gelegt wird, folgt die Schiefe $4^{\prime\prime}1$ grösser als nach \textsc{Carlini}, nach \textsc{Bessel}
würde der Unterschied noch anderthalb Secunden grösser sein. Nach Allem, was bisher über dieses\par
\GaussVIGathering{VI.}{76}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{407}%
\makebox[12mm][l]{{\large\bfseries 402}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent merkwürdige Phänomen gesagt ist, scheint es nicht, dass wir der Erklärung
desselben näher gekommen wären. Wünschenswerth wäre es gewiss, wenn einmal
unter einer nicht zu geringen Breite auf der \emph{südlichen} Hemisphäre
ähnliche Beobachtungen der Sonne und südlicher Circumpolarsterne mit
\textsc{Reichenbach}schen Repetitionskreisen von einem geübten Beobachter
angestellt würden. Für \emph{Reisen} in ferne Weltgegenden, zu astronomischen
Zwecken, wodurch früher so manche wichtige Erfahrungen und Aufschlüsse uns
geworden sind, ist in der That von den Regierungen seit geraumer Zeit gar
nichts geschehen, so sehr dieselben sonst auch in Europa die Wissenschaft
unterstützen.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-407-part-middle}{}\label{native-407-part-middle}
\begin{center}\large GAUSS AN BODE.\end{center}
\begin{center}
\parbox{.68\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1821 Seite 232. Berlin 1818.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\indent Beobachtete Sternbedeckungen, unterm 8. März 1818 eingesandt.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
1818 Januar 27. & $\begin{array}{rrrl}11^{\mathrm u}&25^{\mathrm m}&27^{\mathrm s}0&\text{W. Z.}\end{array}$ & Austritt $1\;\Virgo$.\\[3pt]
Februar 13. & $\left.\begin{array}{rrrll}6&47&24.5&\text{—}&\text{\textsc{Gauss}}\\&&24.6&\text{—}&\text{\textsc{Harding}}\end{array}\right\}$ & Eintritt $1\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}8&10&26.4&\text{— H.}\end{array}$ & Austritt $1\;A\;\Taurus$.\\[3pt]
\hfill — & $\left.\begin{array}{rrrll}7&10&21.5&\text{—}&\text{G.}\\&&21.6&\text{—}&\text{H.}\end{array}\right\}$ & Eintritt $2\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}8&26&2.4&\text{— G.}\end{array}$ & Austritt $2\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}7&11&32.4&\text{— H.}\end{array}$ & Eintritt Stern 8. Grösse.\\[3pt]
\hfill — & $\begin{array}{rrrl}11&42&27.1&\text{— H.}\end{array}$ & Eintritt 100 \emph{Lacaille}.\\[3pt]
\hfill — & $\begin{array}{rrrl}12&30&59.9&\text{— H.}\end{array}$ & Eintritt Stern 8. Grösse.\\[3pt]
Februar 17. & $\begin{array}{rrrl}9&47&28.7&\text{— H.}\end{array}$ & Eintritt Stern 6. Grösse.\\
\end{tabular}\end{center}
\par\bigskip
\Needspace{11\baselineskip}
\hypertarget{native-407-part-lower}{}\label{native-407-part-lower}
\begin{center}\large COMET.\end{center}
\begin{center}
\parbox{.84\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
V. \textsc{Lindenau} u. \textsc{Bohnenberger} Zeitschrift für Astronomie u. verwandte Wiss.\par
Band V. Seite 276..277. März und April 1818.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\indent Aus den Beobachtungen des Cometen von Dr. \textsc{Olbers} vom 3. bis 28. März
habe ich dieser Tage folgende parabolische Elemente abgeleitet, die von den von
\textsc{Olbers} selbst aus seinen Beobachtungen vom 3. und 13. März und der mir noch
unbekannten Marseiller vom 18. Januar erhaltenen, nur wenig abweichen.

\begin{center}\fontsize{10}{12}\selectfont
Durchgang durch das Perihel 1818. Februar 26,8991 Göttinger Zeit.
\par\smallskip\begin{tabular}{lrr}
Logarithm. des Abstandes im Perihel & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $0.07937$\\
Neigung der Bahn & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $90^{\circ}\;0^{\prime}\;0^{\prime\prime}$\\
Aufsteigender Knoten & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $70\;5\;12$\\
\end{tabular}
\par\smallskip Länge des Perihels, die Bewegung als rechtläufig betrachtet $183\;22\;58$
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{408}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 403}}\par\nobreak\medskip
\par\indent Die senkrechte Lage der Bahn gegen die Ekliptik ergab sich ungezwungen aus den
Beobachtungen, wird aber wohl nach fortgesetzten Beobachtungen einige
Modification erhalten. Dann erst wird man sehen, ob die Bewegung in Beziehung
auf die Ekliptik rechtläufig oder rückläufig ist. Ich habe zur Erleichterung
der Beobachtungen aus diesen Elementen folgende Ephemeride berechnet. Die
Zeit ist $14^{\mathrm u}20^{\mathrm m}$ in Göttingen. Die Columne für die
Lichtstärke setzt erborgtes Licht voraus, $=1$ in der Distanz 1 von Erde und
Sonne.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{ll|ll|lll|l}
\multicolumn{2}{c|}{1818} & \multicolumn{2}{c|}{AR.} & \multicolumn{3}{c|}{Decl.} & Lichtstärke \\
\hline
April & 6  & $298^{\circ}$ & $58^{\prime}$ & $12^{\circ}$ & $57^{\prime}$ & N. & 0.396 \\
      & 10 & 297 & 50 & 11 & 2  &    & 0.418 \\
      & 14 & 296 & 27 & 8  & 54 &    & 0.443 \\
      & 18 & 294 & 47 & 6  & 30 &    & 0.471 \\
      & 22 & 292 & 44 & 3  & 48 &    & 0.503 \\
      & 26 & 290 & 17 & 0  & 43 &    & 0.535 \\
      & 30 & 287 & 21 & 2  & 46 & S. & 0.568 \\
Mai   & 4  & 283 & 53 & 6  & 41 &    & 0.596 \\
      & 8  & 279 & 47 & 10 & 58 &    & 0.616 \\
      & 12 & 275 & 4  & 15 & 33 &    & 0.621 \\
\end{tabular}
\end{center}

\par\indent Länger werden wegen des Mondscheins die Beobachtungen wohl nicht fortgesetzt
werden können, und wenn dieser aufhört, wird der Comet für uns wenigstens zu
weit nach Süden fortgerückt sein.

\par\indent Ich selbst habe den Cometen bis jetzt erst einmal beobachtet, und mit einem
Stern 9\textsuperscript{ter} Grösse verglichen, der in der Hist. cél. nicht vorkommt. Ich
behalte mir vor, dessen Ort künftig zu bestimmen; ungefähr wird er
$300^{\circ}\,3^{\prime}$ AR., $15^{\circ}\,9^{\prime}$ Declination haben.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lrrrll}
April 1. & $15^{\mathrm u}$ & $45^{\mathrm m}$ & $28^{\mathrm s}$ & Sternzeit, & \shortstack[l]{der Comet folgt dem Stern\\$14^{\prime\prime}98$ in Zeit}\\
& $15$ & $44$ & $56$ & — & \shortstack[l]{der Comet ist $4^{\prime}\,22^{\prime\prime}$\\südlicher als der Stern.}\\
\end{tabular}\end{center}

\par\indent Die Declination möchte wohl beträchtlich weniger genau sein, als die
Rectascension.

\Needspace{8\baselineskip}\par\indent [Handschrift:] Beobachtungen dieses Sterns
\begin{center}\fontsize{10}{12}\selectfont\begin{tabular}{lrl}
1819 August & 27 & $20^{\mathrm u}\;0^{\mathrm m}\;11^{\mathrm s}49$\\
Sept. & 4 & $11.48$\\
& 7 & $11.38$\\
& 24 & $11.30$\\
\end{tabular}\end{center}

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-408-part-lower}{}\label{native-408-part-lower}
\begin{center}\large COMET.\end{center}
\begin{center}
\parbox{.80\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 60. Seite 593..594. 1818. April 13.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\indent Zur Erleichterung der Beobachtung des vom Hrn. \textsc{Pons} Ende vorigen Jahrs
entdeckten Cometen hat Hr. Hofr. \textsc{Gauss} für die noch übrige Zeit
seiner Sichtbarkeit den Lauf desselben im Voraus berechnet; wir glauben durch
die Bekanntmachung dieser Resultate den Beobachtern einen Dienst zu
erweisen. Die parabolischen Elemente, nach denen diese Ephemeride berechnet
ist, gründen sich auf die Beobachtungen des Hrn. Doctor \textsc{Olbers} vom
3. bis 28. März und sind folgende:

\begin{center}\fontsize{10}{12}\selectfont
Zeit des Durchgangs durch die Sonnennähe
\par 1818 Febr. 26. $21^{\mathrm u}\;34^{\mathrm m}\;42^{\mathrm s}$ Zeit im Mer. von Göttingen
\par\smallskip\begin{tabular}{lrr}
Kleinster Abstand von der Sonne & $\cdot\;\cdot\;\cdot\;\cdot$ & $1.20053$\\
Aufsteigender Knoten & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $70^{\circ}\;5^{\prime}\;12^{\prime\prime}$\\
Neigung der Bahn & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $90\;0\;0$\\
Länge der Sonnennähe & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $183\;22\;58$\\
\end{tabular}\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{409}%
\makebox[12mm][l]{{\large\bfseries 404}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BORDA’S KREIS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Die künftige Verbesserung dieser Elemente nach mehrern Beobachtungen wird erst lehren, ob
die Neigung merklich vom rechten Winkel abweicht, und in welchem Sinn; bis jetzt bleibt
unbestimmt, ob die Bewegung in Beziehung auf die Ekliptik rechtläufig oder rückläufig ist.
Die Zeit der Ephemeride ist $14^{\mathrm u}\,20^{\mathrm m}$ im Meridian von Göttingen. [Die Dphemeride ist
in dem vorhergehenden Aufsatze abgedruckt.]

\par\indent Obgleich der Comet schon weit über seine Sonnennähe hinaus ist, so wird doch sein Licht
wegen der noch abnehmenden Entfernung von der Erde noch immer zunehmen, so dass es am
12. Mai doppelt so gross sein wird als am 13. März; allein da dasselbe an sich so
ausserordentlich schwach ist, so wird der Comet doch nur durch gute Fernröhre zu beobachten
sein.

\par\indent Die auf der hiesigen Sternwarte angestellten Beobachtungen dieses Cometen werden bei einer
andern Gelegenheit bekannt gemacht werden.

\par\bigskip\Needspace{10\baselineskip}
\hypertarget{native-409-part-lower}{}\label{native-409-part-lower}
\begin{center}\large BORDA’S KREIS.\end{center}
\begin{center}\parbox{.98\linewidth}{\centering\small\frenchspacing
\hrule height .3pt\relax\vspace{2.5pt}
V. \textsc{Liadenau} u. \textsc{Bohnenberger}, Zeitschrift für Astronomie u. verwandte Wiss.\par
Band V. Seite 198..211. März und April 1818.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\par\indent Ihrem Wunsche zufolge, verehrtester Herr Professor, habe ich das Vergnügen, Ihnen hier diejenige Methode mitzutheilen, deren ich mich zur Parallelstellung der Gesichtslinie mit der Kreisebene bedient habe, und die, wie eine oft wiederholte Erfahrung mich gelehrt hat, einer sehr grossen Schärfe fähig ist.

\par\indent Um mich kurz und bestimmt ausdrücken zu können, bezeichne ich die verschiedenen Axen des Instruments auf folgende Weise. Diejenige Axe, die bei Höhenmessungen vertikal gestellt werden muss, und die man auch bei jedem andern Gebrauch wenigstens nicht viel von dieser Lage abweichen lässt, nenne ich die \emph{erste Axe}. Die Bewegung um diese Axe wird auf dem Azimuthkreise gemessen; da jedoch dieser nur Einen Index hat, dessen Vernier nur Minuten angibt, obwohl noch Theile von Minuten sich schätzen lassen, und man nicht sicher ist, ob nicht eine kleine Excentricität vorhanden ist, so kann eine Berichtigung der Gesichtslinie, vermittelst dieses Azimuthalkreises (indem man bei zwei entgegengesetzten vertikalen Lagen des Hauptkreises das Azimuth eines irdischen Gegenstandes, nöthigenfalls mit Rücksicht auf seine Parallaxe, wenn er nicht sehr entfernt ist, bestimmt) noch nicht alle erreichbare oder wünschenswerthe Genauigkeit geben; inzwischen mag man sich dieses bequemen und einfachen Verfahrens zur ersten vorläufigen Berichtigung bedienen.

\par\indent Nahe senkrecht zur ersten Axe ist diejenige, die ich die \emph{zweite} nenne; diese ist also jederzeit nahe horizontal. Durch Drehung um dieselbe wird der Kreis in die vertikale, schiefe oder horizontale Lage gebracht. An den \textsc{Reichenbach}schen Kreisen ist keine Theilung, um die Grösse dieser Drehung zu messen. Für die meisten Beobachtungen ist dies auch überflüssig; es gibt aber doch einige Fälle, wo es wünschenswerth wäre, namentlich würde man ohne Mühe Winkel zwischen Fixsternen und irdischen Objecten bei Tage messen können, was jetzt entweder gar nicht oder nur mit grosser Schwierigkeit zu bewerkstelligen ist.

\par\indent Wiederum fast senkrecht zur zweiten Axe ist die, um welche sich der ganze Kreis dreht, welche Bewegung am Trommelkreise gemessen wird. Da mit letzterer Axe, im mathematischen Sinn, dieje-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{410}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BORDA’S KREIS.\par}%
\makebox[12mm][r]{{\large\bfseries 405}}\par\nobreak\medskip
\noindent nige, um welche der Alhidadenkreis sich bewegt, zusammenfällt, so werden diese beiden Axen nur als Eine betrachtet, die ich die \emph{dritte} nenne. Diese dritte Axe ist auf der Kreisebene genau senkrecht, und wenn $a$ den Winkel der Gesichtslinie mit der Kreisebene bedeutet (welchen ich positiv setze, wenn die Objectivseite weiter von der Kreisfläche abliegt, als die Okularseite), so ist $90^{\circ}{-}a$ der Winkel der Gesichtslinie mit der dritten Axe, jene nach der Objectivseite, diese abwärts von der getheilten Fläche genommen.

\par\indent Für den Gebrauch des Instruments ist nicht nothwendig, dass die zweite Axe mit der Kreisebene genau parallel, und zur ersten Axe genau senkrecht sei; die Unterschiede werden jedoch gewiss klein sein, und eine oft wiederholte Erfahrung an dem hiesigen 12zolligen \textsc{Reichenbach}schen Kreise hat mich gelehrt, dass sie Jahre lang, und selbst, nachdem das Instrument auseinandergenommen gewesen, unveränderlich bleiben. Ich nenne $b$ die Neigung der zweiten Axe gegen die Kreisebene, positiv genommen, wenn der linke Arm\footnote{insofern man hinter dem senkrecht vorausgesetzten Kreise sich befindet.} von jener dem Kreise näher ist. Endlich nenne ich $c$ die Neigung der zweiten Axe gegen eine auf der ersten Axe senkrechten Ebene (wofür man die Ebene des Azimuthalkreises halten kann), positiv genommen, wenn der linke Arm mehr über dieselbe erhaben ist.

\par\indent Es seien noch $M$ und $N$ die Schnitte der dritten Axe mit der zweiten und mit der Gesichtslinie und $O$ ein gut zu sehendes Object. Die Entfernung $MN$ hat an jedem Kreise eine bestimmte, durch Abmessung oder auf andere Weise anzugebende Grösse, an dem hiesigen $\frac{1}{8}$ Meter. Insofern die Gesichtslinie auf das Object $O$ gerichtet ist, bezeichne ich den Winkel $MON$ mit $p$; die genaue Formel dafür ist

\[ \sin p = \frac{MN}{MO}\cdot\cos a \]

\noindent wofür man jederzeit $p = \dfrac{MN}{MO}\cdot 206265^{\prime\prime}$ annehmen darf. Es wird nicht schwer sein, $MO$ so genau zu erfahren, dass $p$ auf die Sekunde genau bekannt wird. Bei Objecten in bedeutender Entfernung wird $p$ ganz unmerklich; dies ist aber kein Grund, sie nähern bei der folgenden Berichtigungsmethode vorzuziehen, wenn letztere bessere Zielpuncte abgeben.

\par\indent Ich setze voraus, dass bei allen hier zu beschreibenden Operationen der Kreis selbst um die dritte Axe gar nicht bewegt wird, also die Hemmung an der Trommel fest angezogen ist, und die Stellschraube an derselben gar nicht berührt wird. Man kann, wenn man will, auch die Pressmutter am hintern Theile der dritten Axe etwas stärker als gewöhnlich anziehen.

\par\indent Ich nenne Kürze halber $I$ den Winkel zwischen einer Ebene durch die zweite und dritte Axe mit der Ebene durch die erste und zweite, welcher mithin die Grösse der Drehung des Kreises um die zweite Axe bestimmt. Der Bau des Instruments verstattet nur Werthe dieses Winkels von $0$ bis $90^{\circ}$, und etwas auf beiden Seiten über diese Grenzen hinaus; dass an den Reichenbachschen Kreisen keine Theilung zur Messung dieses Winkels sich befindet, habe ich schon oben bemerkt.

\par\indent Das Wesentliche meiner Methode beruht darauf, dass, wenn bei irgend einer Lage des Instruments die Gesichtslinie auf ein Object gerichtet ist, durch Verbindung einer Drehung um die zweite Axe mit einer Drehung des Alhidadenkreises um die dritte, die Gesichtslinie zum zweitenmale auf das Object geführt werden kann. Ich nehme an, es sei $I = i$, wenn die dritte Axe mit der zweiten und der geraden Linie $MO$ in Eine Ebene gebracht ist, der Index des Alhidadenkreises hingegen zeige $k$, wenn die Gesichtslinie mit der zweiten und der dritten Axe in Einer Ebene sich befindet, so dass die Gesichtslinie mit der zweiten Axe (linker Arm) auf der Ebene des Kreises einerlei Projection haben
\par
\fancypagestyle{gaussVIGathering77}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{77}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering77}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{411}%
\makebox[12mm][l]{{\large\bfseries 406}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BORDA’S KREIS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Man überzeugt sich leicht, dass wenn bei der Richtung der Gesichtslinie auf das Object der Index des Alhidadenkreises auf $k-\varkappa$ steht, und $I=i-\eta$ ist, die Gesichtslinie wiederum auf dieses Object gerichtet sein wird, wenn $I=i+\eta$ gemacht, und der Index des Alhidadenkreises auf $k+\varkappa$ gestellt wird; diese zweite Stellung wird natürlich nur dann physisch möglich sein, wenn der zweite Werth von $I$ innerhalb der Grenzen fällt, die die Einrichtung des Instruments zulässt. Es lässt sich ferner leicht darthun, dass nach aller Strenge folgende Gleichung Statt findet:

\[ \sin b \cos\varkappa = \cos b\, \mathrm{tang}(a+p) + \mathrm{cotang}\,\eta \sin\varkappa \]

\noindent und dass der Cosinus des Winkels der zweiten Axe mit der Linie $MO$

\[ = \sin b \sin(a+p) + \cos b \cos(a+p) \cos\varkappa \]

\noindent wird. Hieraus folgert man leicht, dass $\varkappa$ entweder sehr klein, oder sehr nahe $180^{\circ}$ sein wird; im ersten Fall wird der gedachte Winkel sehr klein, im zweiten nahe $180^{\circ}$ sein, d.\,i. im ersten Fall wird das Object nahe in der Richtung des linken Arms der zweiten Axe, im zweiten nahe in der Richtung des rechten liegen müssen.

\par\indent Man hat daher hinreichend genau

\noindent im ersten Fall \[ b - a - p = \frac{\varkappa}{\mathrm{tang}\,\eta} \]

\noindent im zweiten Fall \[ b + a + p = \frac{\varkappa - 180^{\circ}}{\mathrm{tang}\,\eta} \]

\par\indent Durch zwei solche Versuche erhält man daher, insofern man sich eine Kenntniss von $\eta$ verschaffen kann, die Werthe von $b-a-p$ und von $b+a+p$, und folglich von $b$ und $a+p$, oder, insofern $p$ als bekannt anzusehen ist, von $a$; zugleich erhält man offenbar aus jedem solchen Versuch (ohne $\eta$ nöthig zu haben) eine Bestimmung von $k$. Da $\eta$ hiebei willkührlich ist, so ist es am vortheilhaftesten, es so gross wie möglich zu machen. Indessen würde man doch nicht viel über $45^{\circ}$ hinaus gehen können, und da man an \textsc{Reichenbach}'schen Kreisen die Werthe von $I$ nicht ablesen kann, so muss man sich auf solche beschränken, wofür man die Stellung auf anderm Wege erhalten kann. Ich werde unten zeigen, wie man die Stellung, wofür $I=0$ ist, d.\,i. wo die erste. zweite und dritte Axe in Einer Ebene liegen, mit grösster Schärfe effectuiren kann. Man kann ferner die Kreisebene mit der ersten Axe parallel machen, indem man auf bekannte Weise beide vertikal stellt; man kann diese beiden Stellungen durch zwei auf dem Quadranten, an dem sich die Hemmung für die Drehung um die zweite Axe befindet, an der Kante der einen der Stützen, die die zweite Axe tragen, gezogene Striche bezeichnen, um sie immer schnell und hinreichend genau wieder finden zu können. Ich werde die erste Stelle Kürze halber die \emph{horizontale}, die zweite die \emph{vertikale} nennen. Für letztere ist nach aller Schärfe

\[ \cos I = -\,\mathrm{tang}\,b\,.\,\mathrm{tang}\,c \]

\noindent Es wird daher $I$ nicht merklich von $90^{\circ}$ verschieden sein, und da der Unterschied $=2\eta$ gesetzt ist, so wird genau

\[ \mathrm{tang}\,\eta = \BareRoot{\dfrac{1+\mathrm{tang}\,b\,.\,\mathrm{tang}\,c}{1-\mathrm{tang}\,b\,.\,\mathrm{tang}\,c}} = \BareRoot{\dfrac{\cos(b-c)}{\cos(b+c)}} \]

\noindent also nur unmerklich von $\eta$ verschieden sein.

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{412}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BORDA’S KREIS.\par}%
\makebox[12mm][r]{{\large\bfseries 407}}\par\nobreak\medskip
\par\indent Hieraus folgt also, dass wenn bei dem ersten Versuch, wo das Object nahe in der Richtung des linken Arms der zweiten Axe sich befunden hat, bei der horizontalen Stellung des Kreises der Index des Alhidadenkreises $h$, bei der vertikalen $\upsilon$ gezeigt hat, im zweiten Versuch hingegen, wo das Object sich nahe in der Richtung des rechten Arms der zweiten Axe befand, der Index des Alhidadenkreises respectiv $180^{\circ}+h^{\prime}$, $180^{\circ}+\upsilon^{\prime}$ zeigte, man haben wird:

\[ \begin{aligned} b-a-p &= \upsilon-k = k-h = \tfrac{1}{2}(\upsilon-h) \\ b+a+p &= \upsilon^{\prime}-k = k-h^{\prime} = \tfrac{1}{2}(\upsilon^{\prime}-h^{\prime}) \end{aligned} \]

\noindent folglich

\[ \begin{aligned} a &= \tfrac{1}{4}(\upsilon^{\prime}-h^{\prime}-\upsilon+h)-p \\ b &= \tfrac{1}{4}(\upsilon^{\prime}-h^{\prime}+\upsilon-h) \end{aligned} \]

\noindent Zugleich hat man für $k$ die doppelten Werthe

\[ \tfrac{1}{2}(\upsilon+h) \quad\text{und}\quad \tfrac{1}{2}(\upsilon^{\prime}+h^{\prime}) \]

\noindent deren nahe Uebereinstimmung zur Bestätigung der Richtigkeit der Operationen dienen wird.

\par\indent Der Gang bei meinem Verfahren ist demnach folgender. Das Object, welches ich dabei wähle, muss einen scharfen Zielpunct darbieten und höchstens einige Grade vom Horizont entfernt sein. Ich stelle das Instrument so auf, dass der eine Fuss desselben mit der ersten Axe und dem Object nahe in Einer Ebene liegt, in welche ich sodann auch nach dem Augenmaass durch Azimuthalbewegung die zweite Axe bringe, sodass zuerst deren linker Arm dem Object zugekehrt ist. Hiernächst stelle ich den Kreis horizontal, und bringe durch die Schraube an dem erwähnten Fusse und durch Alhidadenbewegung die Gesichtslinie auf das Object. Sodann wird der Kreis vertikal gestellt, und die Gesichtslinie durch Azimuthal- und Alhidadenbewegung von neuem auf das Object gebracht. Hiedurch ist die erste grobe Stellung vollendet. Der Kreis wird von neuem horizontal gestellt, und falls die Alhidadenbewegung nicht hinreicht, um die Gesichtslinie auf das Object zu führen, an der Fussschraube nachgeholfen. Dann wird der Kreis wiederum vertikal gestellt, und die Gesichtslinie durch Alhidadenbewegung, nöthigenfalls mit Nachhülfe an der Azimuthalschraube, auf das Object gebracht. Mit diesen beiden Operationen wird abwechselnd so lange fortgefahren, bis die blosse Alhidadenbewegung in horizontaler Lage zum scharfen Pointiren hinreicht. Die Ablesungen am Alhidadenkreise geben $h$ und $\upsilon$.

\par\indent Hiernächst wird nach der letzten Vertikalstellung die Azimuthalhemmung gelöst, der Kreis $180^{\circ}$ um die erste Axe bewegt, so dass jetzt der rechte Arm der zweiten Axe nahe auf das Object gerichtet ist; durch Alhidadenbewegung (die nahe $180^{\circ}$ betragen wird) und feine Stellung an der Azimuthalschraube die Gesichtslinie scharf auf das Object gebracht; auch hier lese ich den Index des Alhidadenkreises ab, welcher $180^{\circ}+V$ geben mag. Dies ist der Anfang der zweiten Operationsreihe. Der Kreis wird horizontal gelegt, und durch Stellung an der Fussschraube und Alhidadenbewegung pointirt; bei der neuen Vertikalstellung wird Azimuthal- und Alhidadenbewegung angewandt. So wird wieder wechselsweise fortgefahren, bis die blosse Alhidadenbewegung zureicht, das Object in beiden Lagen zu treffen. Die Ablesungen am Alhidadenkreise geben hier $180^{\circ}+h^{\prime}$ und $180^{\circ}+\upsilon^{\prime}$. Die Messungen sind hiermit vollendet.

\par\indent Die vorhin angeführte Ablesung $180^{\circ}+V$ dient noch dazu, auch die Grösse $c$ zu bestimmen. Offenbar wird, bei vertikaler Stellung des Kreises, die Gesichtslinie mit der ersten und dritten Axe in Einer Ebene, und zwar nach oben zu gerichtet, sein, wenn der Index des Alhidadenkreises auf $\tfrac{1}{2}(\upsilon+V)-90^{\circ}$ steht, oder die Projection der Gesichtslinie auf der Kreisebene wird dann mit der ersten Axe parallel sein. Die Projection der zweiten Axe (linker Arm) auf eben dieser Ebene macht also mit dem Radius, der der ersten Axe parallel ist, den Winkel $k+90^{\circ}-\tfrac{1}{2}(\upsilon+V)$. Es ist daher

\clearpage
\noindent\SourceLeaf{413}%
\makebox[12mm][l]{{\large\bfseries 408}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BORDA’S KREIS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent \[ \sin c = \cos b\,\sin\bigl(\tfrac{1}{2}(\upsilon+V)-k\bigr) \]

\noindent wofür man

\[ c = \tfrac{1}{2}(\upsilon+V)-k = \tfrac{1}{2}(V-h) \]

\noindent setzen darf.

\par\indent Dieses Verfahren führt also zur Kenntniss des Fehlers $a$ in Sekunden. Will man ihn wegschaffen, so muss das Fadenkreuz, insofern $a$ positiv ist, abwärts vom Kreise geschoben werden, oder, wenn man sich des prismatischen Okulars bedient, in der Richtung vom Objectiv zum Okular. Um die Grösse der Verschiebung anschaulich vor sich zu haben, kann man sich entweder einer Schätzung des Verhältnisses zu einem schicklichen Object von bekanntem Durchmesser nach dem Augenmaass bedienen, oder zuerst die Gesichtslinie scharf auf ein feines Object bringen, und dann den Alhidadenkreis um die Grösse $a$ verschieben, wo dann das Fadenkreuz soviel verrückt werden muss, bis das Object in der Diagonale erscheint. Dass man bei dieser delikaten Operation vorsichtig zu Werke gehen und alle Verrückung des Kreises selbst, während derselben, vermeiden muss, versteht sich von selbst. Immer bietet aber die Wiederholung der vorstehenden Methode das Mittel dar, sich zu versichern, ob man seinen Zweck erreicht habe.

\par\indent Es bleibt mir jetzt noch übrig, zu zeigen, wie die horizontale Stellung des Kreises, wo $I=0$, zu effectuiren sei. Insofern $c$ und $b$ nicht beträchtlich sind, kommt es freilich so genau nicht darauf an, und man könnte sich mit dem Augenmaasse begnügen. Allein durch folgendes Verfahren lässt sich dieses mit äusserster Schärfe erreichen.

\par\indent Nachdem bei festem Stande der Trommel $k$ bestimmt ist, lege man zuerst nach dem Augenmaass den Kreis horizontal, stelle den Index des Alhidadenkreises auf $k+l$, wo $l$ einen beliebigen Winkel, am besten $90^{\circ}$, bedeutet, und bringe durch Azimuthal- und Fussbewegung ein gut zu sehendes Object auf die Gesichtslinie. Hierauf stelle man den Index des Alhidadenkreises auf $k-l$; hat man die Horizontalstellung zufällig genau getroffen, so wird durch blosse Azimuthalbewegung die Gesichtslinie wieder genau auf das Object geführt werden können, sonst aber darüber oder darunter weggehen. Nachdem man dann durch die Azimuthalbewegung dies Object der Gesichtslinie so nahe wie möglich (d. i. auf den der dritten Axe parallelen, oder bei prismatischem Okular auf den mit dem Fernrohr parallelen Faden) geführt hat, bringe man durch Drehung des Kreises um die zweite Axe das Object der Gesichtslinie um die Hälfte näher und corrigire die andere Hälfte durch eine Fussschraube, nöthigenfalls mit einer Nachhülfe der Azimuthalschraube, so dass das Object wieder scharf auf der Gesichtslinie steht. Um die Genauigkeit der Halbirung zu prüfen, stelle man von neuem den Index des Alhidadenkreises auf $k+l$ und versuche, ob jetzt die Azimuthalbewegung allein das Object genau auf die Gesichtslinie zurückführt, wo nicht, so corrigirt man wieder die Hälfte des jetzt gewiss viel kleinern Fehlers an der Schraube ohne Ende, wodurch die feine Bewegung um die zweite Axe geschieht. Mit dieser Operation fährt man so lange fort, bis man vollkommen befriedigt ist.

\par\indent Wäre die erste, nach dem Augenmaasse gemachte, Stellung gar zu schlecht gerathen, so würde es schwer sein, die erste Halbirung leidlich genau zu machen, weil die Azimuthalbewegung, insofern $l$ gross angenommen wurde, das Object gar nicht in das Gesichtsfeld bringen würde. Um sich also vieles Probiren zu ersparen, nehme man Anfangs $l$ lieber klein, etwa $=10^{\circ}$, und bringe den Kreis nach vorgeschriebener Methode in die verlangte Stellung, welche denn durch Wiederholung des Verfahrens bei einem grossen Werth von $l$ fein berichtigt werden kann.

\par\indent Wenn an einem Instrument zufällig $b=c$ ist, so wird die Kreisebene bei horizontaler Stellung genau auf die erste Axe senkrecht sein, und ein Object, welches einmal auf der Gesichtslinie ist, wird bei jeder veränderten Alhidadenstellung durch blosse Azimuthalbewegung auf dieselbe zurückgebracht.\par
\clearpage
\noindent\SourceLeaf{414}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BORDA’S KREIS.\par}%
\makebox[12mm][r]{{\large\bfseries 409}}\par\nobreak\medskip
\noindent Sind aber $b$ und $c$ ungleich, so überzeugt man sich leicht, dass dies unmöglich ist; die Kreisebene kann dann im \emph{eigentlichen} Sinne nicht genau horizontal gestellt werden, wenn nicht die erste Axe etwas geneigt wird. Bei dem hiesigen \textsc{Reichenbach}schen Kreise ist $c=+5^{\prime}40^{\prime\prime}$, $b=+28^{\prime\prime}$ im Mittel aus mehrern Versuchen.

\par\indent Uebrigens ist schon oben bemerkt, dass die Bestimmung von $k$ von der Kenntniss bestimmter Werthe von $I$ ganz unabhängig ist. Man braucht bloss, ohne Azimuthal- und Trommelschraube zu berühren, durch Verbindung von Alhidadenbewegung und Drehung um die zweite Axe ein Object zweimal auf die Gesichtslinie zu führen und das Mittel aus beiden Stellungen des Index des Alhidadenkreises zu nehmen. Am zweckmässigsten ist es hiebei, es so einzurichten, dass die Drehung um die zweite Axe so gross wie möglich wird. Um dies zu erhalten, mache ich vorläufig die oben gelehrte grobe Stellung, und wenn dann, bei ungefähr horizontaler Stellung des Kreises, das Object genau auf der Gesichtslinie ist, drehe ich den Kreis um die zweite Axe, bis die Bogenbewegung, die das Object hiedurch im Gesichtsfelde erhält, dasselbe wieder auf den Faden führt, der mit der Kreisebene parallel ist (bei prismatischem Okular auf den, welcher diesen repräsentirt, d. i. senkrecht zum Fernrohr steht), und bringe durch Alhidadenbewegung dann das Object genau auf das Kreuz. \emph{Bliebe} bei der Drehung um die zweite Axe das Object genau auf dem Kreuz, so wäre dies ein Beweis, dass das Object in der zweiten Axe selbst läge, dass folglich $b=a+p$, und die Stellung des Index selbst $=k$.

\par\indent Ich will bei dieser Gelegenheit noch des Verfahrens erwähnen, dessen ich mich mit Vortheil bediene, um die Kreisebene genau vertikal zu stellen. Bei \textsc{Reichenbach}s Kreisen ist dazu eigentlich die Hänglibelle bestimmt, die zwar grosse Genauigkeit geben kann, deren Gebrauch aber, weil das Fernrohr abgenommen werden muss, etwas umständlich ist, eine sehr solide Aufstellung und sehr viel Behutsamkeit erfordert. Ich bediene mich des Quecksilberhorizonts, wähle ein Object, so hoch, wie möglich (es braucht übrigens nicht entfernt zu sein, da es bei dieser Operation nichts schadet, wenn man auch die Okularröhre, um es deutlich zu sehen, weit herausziehen muss), bringe den nach dem Augenmaass vertikal gestellten Kreis in dessen Vertikalebene, und pointire genau auf dasselbe. Hierauf wird das Fernrohr heruntergeführt, bis man das Bild des Objects im Quecksilberhorizont sieht. Kommt die Gesichtslinie genau auf dasselbe, so steht die Kreisebene vertikal; wo nicht, so corrigirt man die eine Hälfte entweder an einer Fussschraube, oder an der Schraube ohne Ende, die andere an der Azimuthalschraube. Hat man die Halbirung genau getroffen; so wird die Gesichtslinie des wieder hinaufgeführten Fernrohrs das Object selbst genau treffen, sonst wird abermals die eine Hälfte der Abweichung an der Fussschraube oder der Schraube ohne Ende, die andere an der Azimuthalschraube corrigirt. Ist die Elevation des Objects nicht zu klein, und dieses scharf genug zu pointiren, so lässt sich auf diesem Wege auch eine sehr grosse Genauigkeit erreichen, und eine viel grössere, als nöthig ist, wenn man nicht \emph{sehr} kleine Zenithdistanzen messen will. Auf \emph{gar zu kleine} Zenithdistanzen ist es aber bekanntlich nicht rathsam, den \textsc{Borda}schen Kreis anzuwenden.

\clearpage
\noindent\SourceLeaf{415}%
\makebox[12mm][l]{{\large\bfseries 410}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\Large INSTRUMENTE.
\end{center}

\GaussVICitation{.90}{Göttingische gelehrte Anzeigen. Stück 127. Seite 1257..1267. 1818. August 8.}

\par\indent Von unserer \emph{neuen Sternwarte}, diesem grossen und sprechenden Denkmal der Liebe unserer Regierung für die Wissenschaft, ist bisher in unsern Blättern noch keine besondere Erwähnung geschehen, obgleich das Gebäude bereits seit anderthalb Jahren in dem Maasse vollendet ist, dass der Instrumentenvorrath der alten Sternwarte in dasselbe aufgenommen, und unterbrochen in einer Abtheilung des Gebäudes beobachtet werden konnte. Allein der Natur der Sache nach konnten diese Beobachtungen nur zu der Gattung derjenigen gehören, dergleichen auch auf der alten Sternwarte schon sich anstellen liessen, und es schien uns nicht passend, davon in diesen Blättern besondere Anzeige zu machen; verschiedene davon sind bereits in astronomischen Zeitschriften bekannt gemacht. Die neue Sternwarte, bestimmt, keiner nachzustehen, kann in den ihr gebührenden Rang erst durch den Besitz der \emph{festen Meridian-Instrumente} treten, und die Zeit ist jetzt nahe, wo sie vollständig ausgerüstet sein wird. --- Ueber das Aeussere des Gebäudes, welches der Würde seiner Bestimmung entspricht und der geschickten und geschmackvollen Ausführung unsers Hrn. Universitäts-Baumeisters \textsc{Müller} zur Ehre gereicht, werden wir hier nichts sagen. Auch eine vollständige Beschreibung der innern Einrichtung wird einem andern Orte vorbehalten bleiben. Aber die neuen Hauptinstrumente, welche dem Gebäude erst seinen wahren wissenschaftlichen Werth geben, sollen, so wie sie nach und nach ankommen und aufgestellt werden, durch diese Blätter näher angezeigt, und in die Bekanntschaft der Verehrer der Himmelskunde eingeführt werden. --- Das erste der neuen Meridianinstrumente, der \emph{Repsoldsche Meridiankreis}, kam im April d.\,J. an und wurde von dem Künstler selbst aufgestellt. Dieses bereits vor längerer Zeit von Hrn. \textsc{Repsold} in Hamburg ursprünglich zu seinem eignen Gebrauch verfertigte, und in dessen Privatsternwarte auf dem Hamburger Walle aufgestellt gewesene Instrument, ist den Freunden der Astronomie nicht unbekannt, indem verschiedene Auszüge aus Hrn. \textsc{Repsolds} Tagebüchern in der Monatlichen Correspondenz abgedruckt sind; auch in unsern Blättern (1811 S. 1290 [S. 327 d. B.]) haben wir einige von Hrn. Professor \textsc{Schumacher} an diesem Kreise gemachten Beobachtungen angezeigt. Da Hrn. \textsc{Repsolds} Sternwarte in der für Hamburg so unglücklichen Periode demolirt war, und der Besitzer demnach das Instrument unbenutzt lassen musste, so genehmigte unsere Regierung den Vorschlag des Hrn. Hofrath \textsc{Gauss}, dasselbe für unsere neue Sternwarte anzukaufen. Der Künstler übernahm dabei mehrere so wichtige und bedeutende Vervollkommnungen an dem Instrumente, dass dieses gewissermassen ein ganz neues geworden ist. Die durch manche unvorhergesehene Umstände oft unterbrochene Arbeit an diesen neuen Einrichtungen ist die Ursache, dass die Ablieferung des Instruments sich so lange verzögert hat, zu dessen Aufstellung auf der Sternwarte bereits seit anderthalb Jahren alles vorbereitet war. --- Die Einrichtung dieses Instruments verdient um so mehr eine umständlichere Beschreibung, da sie, ganz aus den eignen Ideen des genialen Künstlers hervorgegangen, bis jetzt einzig ist. Es vereinigt in sich ein vollkommnes Mittagsfernrohr mit einem Kreise, der dem neuen Greenwicher Mauerkreise sehr ähnlich ist. Das Fernrohr von $7\frac{1}{2}$ Pariser Fuss Länge, $6\frac{3}{4}$ Fuss Brennweite und 46 Linien Oeffnung, befindet sich an einer Axe von 4 Fuss Länge, die wie bei andern Mittagsfernröhren zwischen zwei steinernen Pfeilern von $6\frac{1}{2}$ Fuss Höhe und 22 Zoll im Quadrat, aufgehängt ist. Durch drei besondere Balancirungen wird sowohl die Biegung des Fernrohrs, als die der Axe aufgehoben und das Gewicht des Ganzen so weit getragen, dass die Pfannen nur einen Druck von einigen Lothen erleiden. Die Pfan-\par
\clearpage
\noindent\SourceLeaf{416}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{{\large\bfseries 411}}\par\nobreak\medskip
\noindent nen selbst sind von Bergkrystall, die vollkommen cylindrischen und gleich dicken Zapfen von
Glockenmetall; an letztern kann, wenn sie nach langem Gebrauch durch die geringe Reibung doch etwas
abgenutzt werden sollten, durch eine besondere Einrichtung eine andere Stelle zum Aufliegen gebracht
werden. Die Ocularröhre ist parallel mit der Axe verschiebbar, um jeden Faden in die Mitte des
Gesichtsfeldes bringen zu können; die Beleuchtung der Fäden geht durch die Axe. Die stärkste
Vergrösserung, welche gewöhnlich gebraucht wird, ist eine 96malige. Bei günstiger Luft lassen sich
Sterne bis zur dritten Grösse bei Tage ohne Mühe beobachten. Die Hänglibelle, wodurch die Axe
horizontal gestellt wird, ist höchst sorgfältig gearbeitet, und lässt Theile von Secunden mit
Sicherheit erkennen. Den beiden Pfeilern dient Eine grosse Platte zur gemeinschaftlichen Unterlage,
welche selbst durch grosse Quadern 12 Fuss tief im Boden fundirt ist. Die Solidität dieser Einrichtung
hat sich seit der Aufstellung auf das vollkommenste bewährt; Azimuth, Horizontalität und
Collimationslinie zeigen bis jetzt wenigstens eine fast absolute Unwandelbarkeit. --- Auf der Axe,
nahe dem einen Ende, sitzt der Kreis fest, der bei der Theilung $3\frac{1}{2}$ Fuss im Durchmesser hält.
Die Theilung ist mit einer bewundernswürdigen Genauigkeit durch sehr saubere Striche von 5 zu 5
Minuten gemacht, während der Kreis auf der Axe selbst sass, wodurch alle Excentricität vermieden ist.
Zur Versendung musste er freilich wieder abgenommen werden; durch die an Ort und Stelle geschehene
Wiederaufsetzung ist nur eine fast unmerkliche Excentricität entstanden, die nach der sorgfältigen
Prüfung des Hrn. Hofr. \textsc{Gauss} $0^{\prime\prime}8$ beträgt. Die Ablesung geschieht durch drei vortreffliche
mikrometrische Mikroskope, deren Träger an den schiebbaren Theilen der Lager so befestigt sind, dass
ihre Entfernung von der Kreisfläche, auch wenn diese von der Ebene etwas abweichen sollte,
vollkommen beständig bleibt; das eine Mikroskop sitzt unten, die beiden andern seitwärts $90^{\circ}$
von jenem entfernt. Ein viertes festes Mikroskop anzubringen verstattete der Bau des Instruments nicht
(früher war nur ein einziges da). Da die Wirkung einer Excentricität durch die beiden Seitenmikroskope
ganz aufgehoben wird, so bleibt bei der Ablesung aller, nur der dritte Theil davon übrig, der nur auf
$0^{\prime\prime}3$ sich belaufen, und wo es nöthig scheint mit in Rechnung gebracht werden kann. Ein viertes
\emph{bewegliches} Mikroskop zur Prüfung der Theilung selbst, wird der Künstler auf den Wunsch des Hrn.
Hofr. \textsc{Gauss} noch nachliefern. Die Läufer in den Mikroskopen, welche durch äusserst
gleichförmige von allem todten Gange durch die bekannte \textsc{Ramsden}sche Erfindung frei gemachte
Schrauben bewegt werden, führen ein kreisrundes Loch, in welchem die Bissection der Theilstriche mit
einer solchen Schärfe erkannt werden kann, dass man auf Theile von Secunden sicher ist. Der Kreis hat
neun Speichen, zwischen einem Paar derselben befindet sich ein kupferner Cylinder, welcher durch eine
ebenfalls höchst vortreffliche Libelle auf eine halbe Secunde genau horizontal gestellt werden kann.
Hierdurch werden nicht allein die etwanigen Veränderungen in der Stellung der Mikroskope bemerkbar,
sondern, da die Neigung der Gesichtslinie gegen diesen Cylinder durch Beobachtungen in gewechselter
Lage des Instruments bekannt wird, so erhält man auch absolute Zenithdistanzen. --- Bei der Ankunft
des Instruments war das Fadennetz im Fernrohr noch dasselbe, welches bei der ersten Verfertigung
eingezogen war, und aus drei Verticalen, und zwei horizontalen $21^{\prime\prime}$ von einander abstehenden
Spinnenfäden bestand. Da Hr. \textsc{Repsold} Ende Mai wiederum nach Göttingen zurückkam, so
vertauschte er dieses Fadennetz mit einem neuen, wodurch das Pointiren an Genauigkeit beträchtlich
gewonnen hat. Das neue Fadennetz besteht aus fünf verticalen und zwei horizontalen ausgesuchten
Spinnenfäden; letztere sind vollkommen parallel, und stehen $12^{\prime\prime}7$ von einander ab. Beim Beobachten
wird in der Regel der Stern in die Mitte zwischen diese beiden Fäden gebracht, welches mit sehr
grosser Schärfe geschehen, und wobei man die Antritte an die verticalen Fäden immer leicht und scharf
beobachten kann. Die Zwischenzeiten zwischen den einzelnen Verticalfäden betragen für Sterne im
Aequator etwas über 16 Secunden. --- Die Beobachtungen des Polarsterns gehören auf jeder wohlbe-\par
\clearpage
\noindent\SourceLeaf{417}%
\makebox[12mm][l]{{\large\bfseries 412}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent stellten Sternwarte aus bekannten Gründen zu den täglichen; bei einem neuen Mittagsfernrohr sind sie
aber doppelt wichtig, da auf dieselben die Hauptberichtigungen gegründet werden müssen. Hr. Hofr.
\textsc{Gauss} hat daher, so oft es das im Juni sehr günstige Wetter erlaubte, alle obern und untern Culminationen
dieses Sterns sorgfältig beobachtet. Wir geben hier als eine Probe von dem, was das Instrument
leistet, die bisher beobachteten geraden Aufsteigungen, nebst der Vergleichung mit der von Hrn.
\textsc{Bessel} im astronomischen Jahrbuche 1817 gegebenen und im folgenden Jahrgange verbesserten Hülfstafel.
Der Bruch des Tages ist von der untern Culmination, welche zu dem angesetzten Datum gehört,
gezählt. Die letzte Columne drückt das Quadrat der Genauigkeit jedes einzelnen Resultats aus, nach
Massgabe der Anzahl der concurrirenden Fadenantritte, welches Quadrat von einigen Astronomen ganz
schicklich das Gewicht der Beobachtung genannt ist; als Einheit liegt dabei diejenige Genauigkeit zum
Grunde, die eine aus zwei einander folgenden Culminationen, die jede nur an Einem Faden beobachtet
sind, geschlossene Bestimmung hat. Die folgenden 19 Bestimmungen gründeten sich auf 41 beobachtete
Culminationen, von denen immer zwei oder drei unmittelbar auf einander folgende zu Einem Resultate
verbunden wurden.

\begin{center}
\begin{tabular}{r@{\hspace{4pt}}l|c c c|c|c}
\multicolumn{2}{c}{1818} & \multicolumn{3}{c}{\shortstack{Beob. gerade\\Aufsteigung}} & \shortstack{Correction\\der Tafel} & Gewicht \\
\hline
Juni & 3.25  & $0^{\mathrm{u}}$ & $55^{\mathrm{m}}$ & $58^{\mathrm{s}}65$ & $+3^{\mathrm{s}}93$ & 2.67 \\
     & 4.25  & & & 58.19 & $+2.80$ & 5.00 \\
     & 5.25  & & & 58.56 & $+2.45$ & 5.00 \\
     & 6.25  & & & 58.91 & $+2.22$ & 4.00 \\
     & 8.50  & $0$ & $56$ & $1.14$ & $+2.97$ & 6.40 \\
     & 10.25 & & & 2.58 & $+3.20$ & 3.75 \\
     & 11.25 & & & 2.68 & $+2.59$ & 1.67 \\
     & 12.50 & & & 3.31 & $+2.36$ & 4.29 \\
     & 16.75 & & & 6.11 & $+2.13$ & 4.44 \\
     & 18.25 & & & 7.31 & $+2.26$ & 5.00 \\
     & 19.25 & & & 8.29 & $+2.51$ & 2.86 \\
     & 21.25 & & & 10.49 & $+3.26$ & 5.00 \\
     & 22.75 & & & 12.02 & $+3.60$ & 1.33 \\
     & 26.25 & & & 13.49 & $+2\ 60$ & 1.60 \\ 
     & 27.25 & & & 14.77 & $+3.14$ & 4.44 \\
     & 29.50 & & & 16.71 & $+3.42$ & 3.43 \\
Juli & 7.50  & & & 22.51 & $+3.31$ & 6.00 \\
     & 8.25  & & & 22.97 & $+3.22$ & 1.67 \\
     & 9.25  & & & 23.89 & $+3.40$ & 3.75 \\
\end{tabular}
\end{center}

\par\indent Das Mittel der durch diese 19 Beobachtungen gefundenen Correctionen der Tafel ist $+2^{\mathrm{s}}88$. In
so fern man sich erlaubt, den Tafelfehler während dieser Zeit als beständig zu betrachten, gibt die Anwendung
der Wahrscheinlichkeitstheorie des Hrn. Hofrath \textsc{Gauss} den wahrscheinlichen Fehler einer
Beobachtung, deren Genauigkeit 1 ist, $=0^{\mathrm{s}}64$, und den wahrscheinlichen Fehler des Endresultats
$=0^{\mathrm{s}}076$. Wir fügen ferner, als eine zweite Probe, die Beobachtungen des Uranus bei, welche Hr. Hofr.
\textsc{Gauss} zur Zeit der Opposition dieses Planeten angestellt hat. Die Declinationen gründen sich auf die
Vergleichung mit der unmittelbar vorausgegangenen untern und der unmittelbar folgenden obern Culmination
des Nordsterns, blos die vom 7ten und 13ten Juni ausgenommen, wo blos die untere Culmination
beobachtet war, und wo die Declination des Nordsterns aus \textsc{Bessels} Tafel zum Grunde gelegt
ist. Die Refractionen sind aus \textsc{Bessels} Tafel, die sich auf die \textsc{Bradley}schen Beobachtungen gründet,
genommen; würden dieselben aus \textsc{Carlinis} Tafel entlehnt, so würden die Declinationen des Uranus $3^{\prime\prime}$
südlicher ausfallen. Wenn in Zukunft erst eine hinlängliche Anzahl schicklicher Beobachtungen beisammen
sein wird, wird sich zeigen, welche von beiden Tafeln dem hiesigen Clima am angemessensten ist.

\clearpage
\noindent\SourceLeaf{418}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{{\large\bfseries 413}}\par\nobreak\medskip
\begin{center}
\setlength{\tabcolsep}{3pt}

\end{center}

\Needspace{18\baselineskip}\par\indent Hr. Hofr. \textsc{Gauss} übertrug die Vergleichung dieser Beobachtungen mit den \textsc{Delambre}schen Uranustafeln Hrn. \textsc{Dirksen}, welcher sich bei uns dem Studium der Astronomie mit ausgezeichnetem Eifer widmet. Die Resultate dieser Vergleichung sind folgende:

\begin{center}
%
\end{center}

\Needspace{15\baselineskip}\par\indent Hieraus ergab sich, nach Hrn. \textsc{Dirksens} Rechnung:

\begin{center}
Zeit der Opposition 1818 Juni 9.\\
$5^{\mathrm u}\,30^{\mathrm m}\,43^{\mathrm s}$ Mittlere Zeit in Göttingen
\end{center}
\begin{center}
%
\end{center}

\noindent und der Fehler der \textsc{Delambre}schen Tafeln

\begin{center}
%
\end{center}

\par\indent Wir können diese Anzeige nicht schliessen, ohne zugleich der \textsc{Shelton}schen Pendeluhr zu erwähnen, die zwar schon seit 47 Jahren auf der alten Sternwarte im Gebrauch gewesen war, deren Vortrefflichkeit aber erst jetzt ganz gewürdigt werden kann, da früher die Sternwarte kein Mittel zur allerschärfsten Zeitbestimmung besass. Wir fügen zum Beweise nur das Register ihres Ganges von einem Monat bei, und bemerken, dass dieselbe Gleichförmigkeit während der ganzen Zeit statt gefunden hat, wo das \textsc{Repsold}sche Instrument zur Bestimmung des Ganges gedient hat. Das Datum bezieht sich auf Sonnentage, und die Stunden der Uhrzeit sind, um die Uebersicht zu erleichtern jedesmal über 24 hinaus bis zum nächsten Mittage fortgezählt; die letzte Columne enthält die Anzahl der Sterne des \textsc{Maskelyne}schen Fundamentalcatalogs, auf welche die Zeitbestimmung gegründet ist.

\GaussVIGathering{VI.}{79}
\clearpage
\noindent\SourceLeaf{419}%
\makebox[12mm][l]{{\large\bfseries 414}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\begin{tabular}{ll|c|c|c}
 & & Uhrzeit & \shortstack{Stand gegen\\Sternzeit} & \shortstack{Verglichene\\Sterne} \\
\hline
Juni & 15 & $15^{\mathrm u}\;22^{\mathrm m}$ & $+0^{\mathrm s}41$ & 4 \\
 & 17 & $20\;\;50$ & $+0.28$ & 2 \\
 & 18 & $11\;\;37$ & $+0.29$ & 2 \\
 & 20 & $12\;\;28$ & $+0.11$ & 2 \\
 & 21 & $11\;\;37$ & $-0.06$ & 2 \\
 & 22 & $7\;\;\;30$ & $-0.59$ & 1 \\
 & 23 & $11\;\;40$ & $-0.90$ & 1 \\
 & 26 & $14\;\;54$ & $-1.78$ & 5 \\
 & 27 & $16\;\;15$ & $-1.86$ & 4 \\
 & 28 & $14\;\;41$ & $-1.99$ & 1 \\
 & 29 & $18\;\;\;\;1$ & $-2.32$ & 6 \\
 & 30 & $16\;\;\;\;9$ & $-2.43$ & 5 \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{ll|c|c|c}
 & & Uhrzeit & \shortstack{Stand gegen\\Sternzeit} & \shortstack{Verglichene\\Sterne} \\
\hline
Juli & 1 & $14^{\mathrm u}\;7^{\mathrm m}$ & $-2^{\mathrm s}92$ & 1 \\
 & 2 & $14\;\;51$ & $-3.11$ & 2 \\
 & 6 & $25\;\;17$ & $-3.87$ & 4 \\
 & 7 & $22\;\;31$ & $-3.90$ & 7 \\
 & 8 & $16\;\;36$ & $-4.03$ & 4 \\
 & 9 & $28\;\;\;7$ & $-4.21$ & 4 \\
 & 10 & $15\;\;\;3$ & $-4.28$ & 3 \\
 & 13 & $29\;\;24$ & $-4.53$ & 2 \\
 & 14 & $29\;\;14$ & $-4.62$ & 4 \\
 & 15 & $15\;\;56$ & $-4.73$ & 5 \\
 & 16 & $14\;\;41$ & $-4.93$ & 1 \\
\end{tabular}
\end{center}

\par\indent Hiebei darf nicht unerwähnt bleiben, dass die Aufstellung der Uhr erst noch provisorisch ist. Sie ruht zwar auf einem besondern steinernen Fundament, aber nur vermittelst ihres Gehäuses, ohne unmittelbar an den steinernen Pfeiler, neben welchem dieses gestellt ist, befestigt zu sein. Sie geht einen Monat in Einem Aufzuge; um die Mitte dieser Zeit kommt das Gewicht der Linse gegenüber zu stehen, welches man sonst wohl für nachtheilig gehalten und durch mancherlei Einrichtungen zu vermeiden gesucht hat. Allein das Register der \textsc{Shelton}schen Uhr zeigt um diese Zeit gar keine spürbare Veränderung im Gange, der überhaupt viel regelmässiger ist, als der mancher andern Uhren auf den ersten Sternwarten, auch solcher, die man unmittelbar an einen steinernen Pfeiler befestigt hat. Sollte man nicht hieraus schliessen, dass beide Umstände von viel geringerer Wichtigkeit sind, als man bisher gewöhnlich geglaubt hat?

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-419-part-lower}{}\label{native-419-part-lower}
\begin{center}
\Large GAUSS AN BODE.
\end{center}

\GaussVICitation{.78}{Astronomisches Jahrbuch für 1821. Seite 212..216. Berlin 1818.}

\begin{flushright}Göttingen, den 7. Sept. 1818.\end{flushright}

\par\indent Ihrem Wunsche gemäss übersende ich Ihnen, hochverehrter Freund, beigehend abermals eine Ephemeride für die Pallas vom August 1819 bis Juni 1820. Sie ist vom Hrn. \textsc{Dirksen} berechnet, welcher sich hier mit Eifer den mathematischen Wissenschaften widmet. Eben derselbe hat auch die Berechnung der Opposition des laufenden Jahres noch einmal wiederholt nach denselben Elementen, nach welchen Hr. Dr. \textsc{Tittel} gerechnet hatte, und ein etwas abweichendes Resultat gefunden, nemlich:

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c}
 & Hr. Dirksen & Hr. Dr. Tittel \\
\hline
Zeit in Göttingen . & \shortstack{Sept. 8\\$15^{\mathrm u}\;17^{\mathrm m}\;5^{\mathrm s}$} & \shortstack{Sept. 8\\$18^{\mathrm u}\;44^{\mathrm m}\;12^{\mathrm s}$} \\
Wahre Länge . . & $345^{\circ}\;47^{\prime}\;18^{\prime\prime}$ & $345^{\circ}\;55^{\prime}\;34^{\prime\prime}$ \\
Geocentrische Breite & $6\;47\;25$ & $6\;47\;11$ \\
\end{tabular}
\end{center}

\par\indent Welches die Entstehung dieses Rechnungsfehlers sei, kann ich nicht sagen; er ist aber auf die Berechnung der Opposition eingeschränkt, da mehrere von Hrn. \textsc{Dirksen} nachgerechnete Oerter der\par
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{420}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{{\large\bfseries 415}}\par\nobreak\medskip
\noindent Ephemeride vollkommen mit Hrn. Dr. \textsc{Tittels} Angaben übereinstimmen (deren Richtigkeit auch durch meine nachher anzuführenden Beobachtungen bereits bestätigt wird).

\par\indent Seit Ende Aprils d. J. beobachte ich nunmehro an dem trefflichen Meridiankreise von \textsc{Repsold}, welches Instrument Sie ohne Zweifel früher selbst gesehen haben, woran aber jetzt so viele wichtige Verbesserungen angebracht sind, dass es für ein ganz neues gelten kann. Es hat eine ganz neue Theilung erhalten, drei Ablesungen statt der frühern einzigen, neue Zapfenlager von Bergkrystall, die Zapfen selbst sind neu abgedreht und centrirt u.s.w. Verschiedene andere neue Vorrichtungen dazu erwarte ich noch von Hrn. \textsc{Repsold}. Als Probe von der Vortrefflichkeit des Instruments, insofern es Mittagsfernrohr ist, mögen folgende Bestimmungen der Ger. Aufsteig. des Nordsterns dienen; die letzte Columne unter der Ueberschrift Gewicht drücken das Quadrat der Genauigkeit nach Massgabe der Zahl der concurrirenden Fäden aus, wenn die Genauigkeit einer Bestimmung aus einem Fadenantritt in der obern und einem Fadenantritt in der untern Culmination zur Einheit genommen wird. Die Formel dafür ist
\[
\frac{2ab}{a+b}
\]
\noindent wenn, bei einer auf zwei Culminationen gegründeten Bestimmung $a$ und $b$ die Anzahl der beobachteten Antritte in jeder ausdrücken, und
\[
\frac{8abc}{ab+4ac+bc}
\]
\noindent bei einer Bestimmung aus drei auf einander folgenden Culminationen, wo $c$ Fädenantritte in der dritten beobachtet sind. Im ersten Falle setzt man voraus, dass die Pfeiler 12 Stunden unverrückt gestanden; im letztern nur, dass ihre etwanigen Veränderungen während 24 Stunden gleichförmig gewesen sind. Die Zeiten jeder Rectascensionsbestimmung sind von der untern Culmination jedes Tages an gezählt.

\begin{center}
\begin{tabular}{l|r|c|c}
1818 & \shortstack{Beob. Ger. Aufst.\\des Nordsterns} & \shortstack{Correction von\\\textsc{Bessels} Tafel} & Gewicht \\
\hline
Juni 3.25 & $0^{\mathrm u}\,55^{\mathrm m}\,58^{\mathrm s}65$ & $+3^{\mathrm s}93$ & 2.67 \\
4.25 & 58.19 & $+2.80$ & 5.00 \\
5.25 & 58.56 & $+2.45$ & 5.00 \\
6.25 & 58.91 & $+2.22$ & 4.00 \\
8.50 & $0\,\;56\;\;1.14$ & $+2.97$ & 6.40 \\
10.25 & 2.58 & $+3.20$ & 3.75 \\
11.25 & 2.68 & $+2.59$ & 1.67 \\
12.50 & 3.31 & $+2.36$ & 4.29 \\
16.75 & 6.11 & $+2.13$ & 4.44 \\
18.25 & 7.31 & $+2.26$ & 5.00 \\
19.25 & 8.29 & $+2.51$ & 2.86 \\
21.25 & 10.49 & $+3.26$ & 5.00 \\
22.75 & 12.02 & $+3.60$ & 1.33 \\
26.25 & 13.49 & $+2.60$ & 1.60 \\
27.25 & 14.77 & $+3.14$ & 4.44 \\
29.50 & 16.71 & $+3.42$ & 3.43 \\
Juli 7.50 & 22.51 & $+3.31$ & 6.00 \\
8.25 & 22.97 & $+3.22$ & $1\;67$ \\
9.25 & 23.89 & $+3.40$ & 3.75 \\
Sept. 3.75 & 57.44 & $+2.35$ & 2.86 \\
\end{tabular}
\end{center}

\par\indent In sofern man die Correction von \textsc{Bessels} Tafel während dieser Zeit als constant annimmt, wäre dieselbe im Mittel
\[
= +2^{\mathrm s}86
\]

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{421}%
\makebox[12mm][l]{{\large\bfseries 416}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Noch füge ich meine Beobachtungen des Uranus, des Saturn und der Pallas bei; die Oppositionen der beiden letzten Planeten werden erst in den nächsten Tagen eintreten.

\begin{center}
\emph{Beobachtungen des Uranus.}

\setlength{\tabcolsep}{2.2pt}\begin{tabular}{l|ccc|ccc|ccc}
1818 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{3}{c|}{Gerade Aufsteig.} & \multicolumn{3}{c}{Abweichung} \\
\hline
Juni 3 & $12^{\mathrm u}$ & $22^{\mathrm m}$ & $17^{\mathrm s}5$ & $257^{\circ}$ & $23^{\prime}$ & $28^{\prime\prime}3$ & $23^{\circ}$ & $1^{\prime}$ & $41^{\prime\prime}6$ Südl. \\ 
4 & 12 & 18 & 10.9 & & 20 & 47.8 & & 1 & 29.0 \\
5 & 12 & 14 & $4\;6$ & & 18 & 9.9 & & 1 & 14.4 \\
7 & 12 & 5 & 51.6 & & 12 & 54.6 & & 0 & 50.5 \\ 
8 & 12 & 1 & 45.1 & & 10 & 15.0 & & 0 & 38.4 \\
9 & 11 & 57 & 38.6 & & 7 & 36.4 & & 0 & 27.4 \\
10 & 11 & 53 & $32\;1$ & & 4 & 56.5 & & 0 & 12.6 \\
11 & 11 & 49 & 25.7 & & 2 & 18.0 & & 0 & 2.9 \\
12 & 11 & 45 & 19.2 & 256 & 59 & 33.9 & 22 & 59 & 50.9 \\
13 & 11 & 41 & 12.7 & & 57 & 0.4 & & 59 & 40.5 \\
\end{tabular}
\end{center}

\begin{center}
\emph{Beobachtungen des Saturn.}

\setlength{\tabcolsep}{2.2pt}\begin{tabular}{l|ccc|ccc|ccc}
Aug. 31 & $12^{\mathrm u}$ & $31^{\mathrm m}$ & $25^{\mathrm s}0$ & $347^{\circ}$ & $24^{\prime}$ & $5^{\prime\prime}2$ & $7^{\circ}$ & $48^{\prime}$ & $6^{\prime\prime}2$ Südl. \\
Sept. 1 & 12 & 27 & 12.0 & & 19 & 49.3 & & 49 & 55.8 \\
3 & 12 & 18 & 47.0 & & 11 & 30.1 & & 53 & 37.4 \\
4 & 12 & 14 & 34.1 & & 7 & 14.1 & & 55 & 27.4 \\
6 & 12 & 6 & 8.7 & 346 & 58 & 50.2 & & 59 & 7.0 \\
\end{tabular}
\end{center}

\begin{center}
\emph{Beobachtungen der Pallas.}

\setlength{\tabcolsep}{2.2pt}\begin{tabular}{l|ccc|ccc|ccc}
Aug. 31 & $12^{\mathrm u}$ & $25^{\mathrm m}$ & $8^{\mathrm s}7$ & $345^{\circ}$ & $49^{\prime}$ & $45^{\prime\prime}1$ & $2^{\circ}$ & $23^{\prime}$ & $2^{\prime\prime}4$ Nordl. \\
Sept. 4 & 12 & 6 & 26.8 & & 5 & 5.8 & 1 & 32 & 43.4 \\
\end{tabular}
\end{center}

\par\indent Die Beobachtungen so lichtschwacher Gestirne wie die Pallas werden sehr dadurch erschwert, dass die äusserst zarten Fäden (die natürlichen Spinnfäden sind mehreremale gespalten), welche übrigens besonders für Tag-Beobachtungen so vortreffliche Dienste leisten, kaum bei derjenigen Beleuchtung sichtbar gemacht werden können, welche jene Gestirne vertragen. Ich werde in Zukunft für dergleichen Zwecke noch besondere dickere Fäden einziehen.

\Needspace{22\baselineskip}\par\indent Die Boobachtungen des Uranus hat Hr. \textsc{Dirksen} mit den \textsc{de Lambre}schen Uranus-Tafeln verglichen und folgende Unterschiede gefunden: 

\begin{center}
\begin{tabular}{l|c|c}
 & Ger. Aufst. & Abweich. \\
\hline
Juni 3 & $-54^{\prime\prime}1$ & $+10^{\prime\prime}3$ \\
4 & $-52.1$ & $+10.6$ \\
5 & $-52.9$ & $+12.9$ \\
7 & $-55.8$ & $+12.3$ \\
8 & $-55.9$ & $+12.0$ \\
\end{tabular}
\par\medskip
\begin{tabular}{l|c|c}
 & Ger. Aufst. & Abweich. \\
\hline
Juni 9 & $-56^{\prime\prime}8$ & $+10^{\prime\prime}5$ \\
10 & $-56.4$ & $+12.9$ \\
11 & $-57.2$ & $+10.1$ \\
12 & $-52.4$ & $+9.4$ \\
13 & $-58.1$ & $+7.4$ \\
Mittel & $-55.2$ & $+10.8$ \\
\end{tabular}
\end{center}

\Needspace{16\baselineskip}\par\indent Hieraus berechnete Hr. \textsc{Dirksen} die Opposition folgendermassen:

\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{1818 Juni 9. $5^{\mathrm u}\,30^{\mathrm m}\,43^{\mathrm s}$} \\
\multicolumn{2}{l}{Mittlere Zeit in Göttingen.} \\
Wahre Länge . . . . . . . . . . . . . & $258^{\circ}\;10^{\prime}\;34^{\prime\prime}5$ \\
\end{tabular}\par\smallskip
\begin{tabular}{ll}
Geocentrische Breite . . . . . . . . . . . & $0\;4\;12.1$ \\
Heliocentrische . . . . . . . . . . . . . & $0\;3\;58.7$ \\
\end{tabular} $\left.\rule{0pt}{2.2em}\right\}$ Südl.
\end{center}

\noindent und den Fehler jener Tafeln heliocentrisch

\begin{center}
\begin{tabular}{ll}
Länge . . . . . . . . . . . . . . . . & $-45^{\prime\prime}3$ \\
Breite . . . . . . . . . . . . . . . . & $+14.6$ \\
\end{tabular}
\end{center}

\par\indent Von meinen zahlreichen Fixsternbeobachtungen ist erst ein Theil reducirt, und ich behalte mir die Mittheilung der Resultate auf die Zukunft vor.
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{422}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 417}}\par\nobreak\medskip
\begin{center}
\Large COMET.
\end{center}
\begin{center}
\parbox{.76\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 28. Seite 273..278. 1819 Febr. 18.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Ueber die beiden von \textsc{Pons} in Marseille im November des vorigen Jahrs entdeckten
Cometen theilen wir hier einige Nachrichten um so lieber mit, da diese Cometen in
mehreren Beziehungen zu den vorzüglich merkwürdigen gehören. Der eine scheint in
Deutschland zuerst auf der Mannheimer Sternwarte beobachtet zu sein. Die
Beobachtungen, welche daselbst von Hrn. Prof. \textsc{Nicolai} angestellt und in einem
Schreiben an den Hrn. Hofrath \textsc{Gauss} vom 8. Januar mitgetheilt sind, waren folgende:

\begin{center}
\setlength{\tabcolsep}{2.2pt}

\end{center}

\Needspace{10\baselineskip}\par\indent Zugleich waren folgende parabolische Elemente beigefügt, welche Hr. Prof. \textsc{Nicolai}
vorläufig aus den Beobachtungen vom 22., 25. und 29. December berechnet hatte.

\begin{center}
%
\end{center}

\Needspace{14\baselineskip}\par\indent Auf der hiesigen Sternwarte wurden durch Hrn. Prof. \textsc{Harding} folgende Beobachtungen
gemacht:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\Needspace{11\baselineskip}\par\indent Auf der Seeberger Sternwarte beobachtete Hr. Prof. \textsc{Encke} diesen Cometen fünfmal:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\GaussVIGathering{VI.}{80}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{423}%
\makebox[12mm][l]{{\large\bfseries 418}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\expandafter\def\csname HistoricalNoteText423\endcsname{wahrscheinlich Seeberger Zeit, was von Hrn. \textsc{Encke} nicht ausdrücklich bemerkt war.}
\par\indent Die Resultate welche Hr. Prof. \textsc{Encke} aus seinen eignen und den Mannheimer
Beobachtungen herausgebracht, und Hrn. Hofr. \textsc{Gauss} in einem Schreiben vom 5. Febr.
mitgetheilt hat, verdienen die grösste Aufmerksamkeit. Obgleich diese Beobachtungen nur
einen Zeitraum von drei Wochen umfassen, so liessen sie sich doch nicht in einer Parabel
ohne Fehler von mehreren Minuten darstellen, Fehler, die bei diesen Beobachtungen nicht
zulässig waren. Nach mehreren Versuchen fand Hr. \textsc{Encke}, unter Zuziehung der freilich nur
sehr rohen \textsc{Pons}schen Angaben, eine elliptische Bahn von 3 Jahren und 7 Monaten
Umlaufszeit, welche alle Beobachtungen auf das trefflichste vereinigte.

\Needspace{16\baselineskip}\par\indent Folgendes ist die Uebersicht der Unterschiede der in Mannheim und Seeberg beobachteten
Oerter von den berechneten:

\begin{center}
\begin{tabular}{c|c|c|l}
& Ger. Aufst. & Abweich. & Beobachter \\
\hline
Dec. 22 & $+\ 7^{\prime\prime}6$  & $-\ 4^{\prime\prime}7$  & Nicolai \\
     23 & $+\ 0.3$   & $+17.3$    & --- \\
     24 & $-\ 1.0$   & $+11.7$    & --- \\
     25 & $+11.2$    & $-\ 5.5$   & --- \\
     29 & $+14.6$    & $-\ 1.8$   & --- \\
Jan.  1 & $+15.6$    & $+14.8$    & Encke \\
      4 & $+26.5$    & $+27.2$    & --- \\
      5 & $+30.6$    & $+12.9$    & --- \\
      6 & $+36.1$    & $+23.8$    & --- \\
     12 & $+\ 7.1$   & $+\ 3.0$   & --- \\
\end{tabular}
\end{center}

\par\indent Ohne auf die \textsc{Pons}schen Angaben Rücksicht zu nehmen, würde sich eine noch merklich
bessere Uebereinstimmung haben erreichen lassen.

\Needspace{14\baselineskip}\par\indent Diese elliptischen Elemente sind folgende:

\begin{center}
\begin{tabular}{ll}
Zeit der Sonnennähe 1819. Januar . . & $27.13417$\footnotemark \\
Länge der Sonnennähe . . . . . & $156^{\circ}\;14^{\prime}\;8^{\prime\prime}$ \\
Länge des Knotens . . . . . . . & $334\;18\;8$ \\
\multicolumn{2}{l}{(beide auf das mittlere Aequinoctium von 1819 bezogen)} \\
\end{tabular}\par\smallskip
\begin{tabular}{ll}
Neigung der Bahn . . . . . . . & $13^{\circ}\;42^{\prime}\;30^{\prime\prime}$ \\
Logarithm der halben grossen Axe . & $0.3697758$ \\
Excentricitätswinkel . . . . . . & $58^{\circ}\;57^{\prime}\;24^{\prime\prime}$ \\
\end{tabular}
\end{center}
\footnotetext{\csname HistoricalNoteText423\endcsname}

\par\indent Hoffentlich werden in Zukunft noch frühere \emph{gute} Beobachtungen aus Frankreich
oder Italien bekannt werden, wodurch die Ungewissheit der Bahnbestimmung in engere
Grenzen gebracht werden wird. Noch wichtiger würde es sein, wenn noch einige gute
Beobachtungen nach dem Durchgange durch die Sonnennähe in südlichen Gegenden gemacht
werden könnten. In unsern Breiten, wo der Comet sich nur noch wenig über den südlichen
Horizont erheben wird, ist dazu keine Hoffnung.

\Needspace{15\baselineskip}\par\indent Höchst merkwürdig ist die grosse Uebereinstimmung dieser Elemente mit denen des ersten
Cometen vom Jahr 1805. Zur Vergleichung setzen wir dieselben, so wie sie damals von Hrn.
Prof. \textsc{Bessel} in einer Parabel berechnet wurden, hier her, und bemerken nur noch, dass
schon damals die Vergleichung der Beobachtungen mit der Rechnung fast unverkennbare
Spuren einer Abweichung der Bahn jenes Cometen von der Parabel zeigte, die jedoch von
keinem Astronomen weiter verfolgt zu sein scheinen.

\begin{center}
\begin{tabular}{l l}
\multicolumn{2}{l}{Durchgang durch die Sonnennähe 1818 November} \\
\multicolumn{2}{l}{18.13782 Pariser Zeit} \\
Länge der Sonnennähe . . . . . . . . . . . . & $147^{\circ}$ $51^{\prime}$ $28^{\prime\prime}$ \\
Länge des aufsteigenden Cometen . . . . . . . . & 344\ \ 37\ \ 19 \\
Neigung der Bahn . . . . . . . . . . . . . . & 15\ \ 36\ \ 36 \\
Logarithm des kleinsten Abstandes . . . . . . . & 9.57820 \\
\end{tabular}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{424}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 419}}\par\nobreak\medskip
\noindent (Bei den \textsc{Encke}schen Elementen des Cometen von 1818. 1819 wird dieser Logarithm
9.52579). Gewiss verdient die Frage, ob der jetzige Comet seit dem Jahr 1805 solche
Störungen erlitten haben kann, dass die Unterschiede in den Elementen sich dadurch
erklären lassen, und ob demnach beide Cometen für identisch zu halten sind, eine
sorgfältige Untersuchung.

\par\indent Den andern von \textsc{Pons} entdeckten Cometen fand seinerseits auch Hr. Prof. \textsc{Bessel} am 22.
December auf der Königsberger Sternwarte auf.

\Needspace{17\baselineskip}\par\indent Folgende Beobachtungen theilte dieser Astronom in einem Schreiben vom 14. Januar dem
Hrn. Hofr. \textsc{Gauss} mit:

\begin{center}
\setlength{\tabcolsep}{2.2pt}

\end{center}

\Needspace{12\baselineskip}\par\indent Folgende von Hrn. Prof. \textsc{Bessel} auf die Beobachtungen vom 22. und 27. December und vom
2. Januar gegründete vorläufige parabolische Elemente waren diesem Schreiben
beigefügt:

\begin{center}
%
\end{center}

\Needspace{14\baselineskip}\par\indent Nach Anleitung dieser Elemente wurde dieser Comet vom Hrn. Hofr. \textsc{Gauss} sogleich als
ein sehr blasser Nebelfleck aufgefunden; die Elemente gaben die gerade Aufsteigung
gegen 40, die Abweichung aber $10^{\prime}$ zu gross. Hierauf wurden durch Hrn. Prof. \textsc{Harding}
noch folgende Beobachtungen auf der hiesigen Sternwarte angestellt:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\par\indent Bei der immer zunehmenden Lichtschwäche dieses durch seine starke geocentrische
Bewegung seit der ersten Entdeckung merkwürdigen Cometen werden schwerlich noch
spätere Beobachtungen zu erwarten sein. Ob auch bei diesem Cometen die vorhandenen
Beobachtungen zur Bestimmung der Abweichung der Bahn von der Parabel hinreichend, und
welches die Resultate sein werden, wird eine künftige Untersuchung lehren.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{425}%
\makebox[12mm][l]{{\large\bfseries 420}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\Large COMET.
\end{center}
\begin{center}
\parbox{.77\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 83. Seite 825..829. 1819 Mai 24.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\par\indent Im 28. Stück dieser Anzeigen [S. 417 d. B.] haben wir eine Nachricht über die beiden
Cometen vom vorigen Jahre mitgetheilt, und dabei bereits die Wahrscheinlichkeit der
Identität des einen dieses Cometen mit dem ersten von 1805 angedeutet. Diese
Wahrscheinlichkeit ist durch die spätern Rechnungen des Hrn. Prof. \textsc{Encke} so sehr
erhöhet worden, dass kaum noch ein Zweifel an der Identität statt finden kann. Wir
tragen kein Bedenken, diese Bereicherung der Kenntniss unsers Sonnensystems zu den
merkwürdigsten Entdeckungen des neunzehnten Jahrhunderts zu zählen, und theilen hier
darüber das Hauptsächlichste, aus einigen Briefen jenes Astronomen an Hrn Hofr.
\textsc{Gauss}, mit. Da noch immer von dem Cometen von 1818 keine weitern brauchbaren
Beobachtungen, als die im angeführten Blatte
abgedruckten, bekannt geworden sind, so hielt Hr. Prof. \textsc{Encke} vorerst für das
Rathsamste, eine neue Discussion der Beobachtungen des Cometen von 1805 vorzunehmen.
Es zeigt sich hier das überraschende Resultat, dass eine Ellipse mit einer
Umlaufszeit von 3.42 Jahren die Beobachtungen am besten darstelle; für den Cometen
von 1818 hatte er nach den angeführten Elementen eine Umlaufszeit von 3.59 Jahren
gefunden: beide Angaben involvirten natürlich noch einige Unzuverlässigkeit. Da nun
zwischen den beiden beobachteten Durchgangszeiten durch die Sonnennähe 13.19 Jahre
verflossen sind, so war unter der Voraussetzung der Identität das Wahrscheinlichste,
dass der Comet in der Zwischenzeit vier Umlaufe gemacht habe (Dass der, wenn auch
nicht zu den allerschwächsten gehörende, doch nur telescopische Comet, bei seiner
dreimaligen Wiederkunft zur Sonnennähe 1809, 1812 und 1815 unbemerkt geblieben ist,
kann keinen Unterrichteten befremden). Mit einer diesem Schlusse gemäss abgeänderten
Umlaufszeit berechnete Hr. Prof. \textsc{Encke} neue elliptische Elemente nach den
Beobachtungen von 1805, wodurch diese auf das befriedigendste dargestellt wurden.
Ueberraschend angenehm war hiebei, dass diese neue Bahn in den einzelnen Elementen
der aus den Beobachtungen von 1818 berechneten ungemein viel näher gekommen war.
Hr. \textsc{Encke} entschloss sich, nach diesem aufmunternden Erfolge, die Störungen, welche
jene Elemente während der ganzen 13 Jahre durch die Einwirkung des Jupiter erleiden
mussten, nach der Methode des Hrn. Hofrath \textsc{Gauss} zu berechnen. Auch diese mühsame
Arbeit blieb nicht unbelohnt: eine noch bessere Uebereinstimmung war die Folge davon.
Wir setzen hier diese Elemente her, wie sie also, bloss auf die Beobachtungen von
1805 gegründet, und nur in Rücksicht der
grossen Axe so bestimmt, dass nach vier Umläufen die Durchgangszeit durch die
Sonnennähe mit der 1819 beobachteten zusammenfiel, nach den Einwirkungen des Jupiter
für den Anfang des Jahrs 1819 durch Hrn. \textsc{Encke}'s Rechnung gefunden worden sind:

\begin{center}
\begin{tabular}{l l}
\multicolumn{2}{l}{Durchgang durch die Sonnennähe 1819 Jan. 27.27} \\
Länge der Sonnennähe . . . . . . . . . . . . & $156^{\circ}$ $59^{\prime}$ $30^{\prime\prime}$ \\
Länge des aufsteigenden Knoten . . . . . . . . . & 334\ \ 31\ \ \ 0 \\
\multicolumn{2}{l}{\quad beide vom mittlern Aequinoctium von 1819 gezählt} \\
Neigung der Bahn . . . . . . . . . . . . . . & 13\ \ 36\ \ 35 \\
Excentricitätswinkel . . . . . . . . . . . . . & 58\ \ \ 2\ \ 58 \\
Logarithm der halben grossen Axe . . . . . . . . & 0.3451979 \\
\end{tabular}
\end{center}

\par\indent Endlich machte Hr. \textsc{Encke} noch eine neue Bestimmung der Bahn blos aus den Beobachtungen\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{426}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 421}}\par\nobreak\medskip
\noindent von 1818..1819, indem er den Logarithm der halben grossen Axe $= 0.345$ voraussetzte, und fand, dass
damit die Beobachtungen sich noch viel besser darstellen liessen, als in der früher berechneten Bahn.
Diese neuen Elemente sind:

\begin{center}
\begin{tabular}{l l}
Zeit der Sonnennähe 1819 Januar . . . . . . . . & 27.27545 Seeberger Zeit \\
Länge der Sonnennähe . . . . . . . . . . . . & $157^{\circ}\,5^{\prime}\,53$: \\ 
Länge des Knoten . . . . . . . . . . . . . . & $334\;\;43\;\;37$ \\
Neigung der Bahn . . . . . . . . . . . . . . & $13\;\;38\;\;42$ \\
Excentricitätswinkel . . . . . . . . . . . . . & $58\;\;6\;\;45.52$ \\
\end{tabular}
\end{center}

\par\indent Die Uebereinstimmung dieser Elemente mit den aus den Beobachtungen von 1805 abgeleiteten ist
so gross, dass die Wahrscheinlichkeit der Identität beider Cometen derjenigen, die man bei nicht rein
mathematischen Gegenständen Gewissheit nennt, gleich kommt.

\par\indent Wünschen könnte man nun noch, mit Bestimmtheit zu sehen, in wie fern diese herrliche Uebereinstimmung
von der vorausgesetzten Anzahl von \emph{vier} Umläufen abhängig ist, und es scheint uns von Wichtigkeit zu
sein, dass auch noch die Bahnen bestimmt werden, wobei nur drei Umläufe vorausgesetzt werden.
Voraussehen lässt sich, dass sowohl die Beobachtungen von 1805, als die von 1818 durch Ellipsen von
4.4 Jahren Umlaufszeit auch noch recht gut sich werden darstellen lassen; allein nach einem vorläufigen
Ueberschlage des Hrn. Hofr. \textsc{Gauss} wird die Uebereinstimmung beider Bahnen bedeutend geringer sein,
als die der oben angeführten. Wir hoffen, dass Hr. \textsc{Encke}, der sich durch die bisherigen Rechnungen
schon ein so grosses Verdienst erworben hat, sich auch dieser Untersuchung unterziehen werde, und wir
sind geneigt zu glauben. 
dass das Resultat so ausfallen werde, dass man auch ohne die Störungen
vollständig zu berechnen über die Unstatthaftigkeit der Voraussetzung einer andern Anzahl von Umläufen
als vier, werde urtheilen können. Unnöthig würde übrigens diese Discussion werden, wenn man in diesem
Jahre den Cometen noch einmal beobachten könnte. In unsern nördlichen Gegenden ist dazu freilich wenig
oder gar keine Hoffnung; allein in Italien, bei Anwendung sehr lichtstarker Instrumente, scheint es doch
nicht ganz unmöglich zu sein. Wir theilen daher zur Erleichterung solcher Versuche hier noch eine von
Hrn. \textsc{Encke} berechnete Ephemeride für die nächsten Monate mit. Die Zeiten sind $4^{\mathrm{u}}\,26^{\mathrm{m}}$ Minuten
Seeberger Zeit.
\nopagebreak[4]
\begin{center}
\begin{tabular}{c|c|c|c}
1819 & Gerade & Südliche & L. der Entf. \\
 & Aufsteigung & Abweichung & von d. Erde \\
\hline
Mai\quad 31 & $336^{\circ}\,28^{\prime}$ & $19^{\circ}\,43^{\prime}$ & 0.2277 \\
Juni\quad 10 & $335\;\;27$ & $20\;\;22$ & 0.2168 \\
\phantom{Juni\quad} 20 & $333\;\;30$ & $21\;\;19$ & 0.2070 \\
\phantom{Juni\quad} 30 & $330\;\;36$ & $22\;\;28$ & 0.2004 \\
Juli\quad 10 & $326\;\;49$ & $23\;\;43$ & 0.1991 \\
\phantom{Juli\quad} 20 & $322\;\;26$ & $24\;\;54$ & 0.2049 \\
\phantom{Juli\quad} 30 & $317\;\;47$ & $25\;\;51$ & 0.2189 \\
Aug.\quad 9 & $313\;\;17$ & $26\;\;30$ & 0.2408 \\
\phantom{Aug.\quad} 19 & $309\;\;20$ & $26\;\;47$ & 0.2691 \\
\phantom{Aug.\quad} 29 & $306\;\;11$ & $26\;\;48$ & 0.3020 \\
Sept.\quad 8 & $303\;\;54$ & $26\;\;35$ & 0.3374 \\
\phantom{Sept.\quad} 18 & $302\;\;29$ & $26\;\;13$ & 0.3737 \\
\end{tabular}
\end{center}

\Needspace{7\baselineskip}\par\indent Dabei ist noch zu bemerken, dass diese Ephemeride nach den frühern Elementen berechnet ist.
Eine Vorstellung, wie viel die neuern davon abweichen, geben folgende zwei nach diesen berechnete Oerter:

\begin{center}
\begin{tabular}{c|c|c|c}
Juli\quad 30 & $320^{\circ}\,32$ & $24^{\circ}\,36^{\prime}$ & 0.2097 \\
Aug.\quad\;\;9 & $315\;\;59$ & $25\;\;21$ & 0.2294 \\
\end{tabular}
\end{center}

\GaussVIGathering{VI.}{81}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{427}%
\makebox[12mm][l]{{\large\bfseries 422}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\par\indent Wir schliessen diese Anzeige mit dem Wunsche, dass die höchst merkwürdige Entdeckung die
Freunde der Astronomie zu einem verdoppelten Eifer in Aufsuchung von Cometen anfeuern möge: denn
alles lässt vermuthen, dass jene nur der Anfang zu einer unermesslichen und nach und nach reifenden
Erndte sein wird.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-427-part-lower}{}
\begin{center}
\Large INSTRUMENTE.
\end{center}
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 167. Seite 1665..1669. 1819. October 18.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

So wie wir im 127. Stück dieser Blätter vom vorigen Jahr [S. 410 d. B.] eine Beschreibung des
\textsc{Repsold}schen Meridiankreises und einige der ersten damit auf der hiesigen Sternwarte angestellten
Beobachtungen mitgetheilt haben, geben wir jetzt eine kurze Nachricht von dem \textsc{Reichenbach}schen
\emph{Mittagsfernrohr}, als dem zweiten Hauptinstrumente, dessen Aufstellung seit kurzem vollendet ist. Da
die Einrichtung der Mittagsfernröhre, so wie sie bei dem gegenwärtigen Zustande der Beobachtungskunst
angewandt werden, in allen wesentlichen Beziehungen immer dieselbe ist, so dürfen wir uns hier auf
dasjenige beschränken, was dem hiesigen eigenthümlich ist. Das Fernrohr hat sechs Pariser
Fuss Brennweite und 52 Linien Oeffnung, und wird also in letzterer Rücksicht nur von dem neuen Mittagsfernrohr
der Greenwicher Sternwarte übertroffen, welches bei 10 Fuss Brennweite eine Oeffnung von
5 Engl. Zollen hat. Die Axe hält 37 Zoll, die Zapfen von Stahl ruhen in Pfannen von Glockenmetall.
Oculare sind 4, welche nach einer vorläufigen Bestimmung 80, 110, 150 und 210 mal vergrössern. Auch
die stärkste Vergrösserung gibt vollkommen scharfe Bilder. Hr. Hofr. \textsc{Gauss} bedient sich derselben gewöhnlich,
obwohl sie, da das Gesichtsfeld dabei nur 9 Minuten im Durchmesser hält, eine etwas sorgfältigere
Stellung der Höhe erfordert. Das Netz besteht aus Spinnenfäden; der verticalen sind sieben,
deren Zwischenräume von Sternen im Aequator in 10 Secunden durchlaufen werden. Hat man die Fertigkeit,
welche das Beobachten bei diesen kleinen Intervallen erfordert, einmal erworben, so findet man
es überaus angenehm, in kurzer Zeit eine so grosse Anzahl Antritte beobachten zu können, so wie es
bei dieser grössern Fädenzahl auch weniger auf sich hat, wenn, absichtlich oder zufällig, an einem
oder einigen Fäden kein Antritt beobachtet worden ist. Hr. Hofr. \textsc{Gauss} findet den sogenannten wahrscheinlichen
Fehler des beobachteten Antritts an einem Faden, aus mehreren hundert von ihm gemachten Beobachtungen von Sternen, die nicht zu weit vom Aequator
abstehen, $=0^{\mathrm s}095$. An der Libelle,
mit welcher die Axe horizontal gemacht wird, entspricht ein Ausschlag von einem Pariser Zoll einer
Neigung von 20 Secunden. Das Stellen des Fernrohrs für jede vorgeschriebene Declination geschieht
vermittelst eines kleinen am Fernrohr selbst nahe beim Ocularende befestigten, unmittelbar in Viertelsgrade
und durch den Vernier in Minuten getheilten Kreises, auf dem sich eine Alhidade mit einer
kleinen Libelle dreht; der Index an der Alhidade gibt sofort die Declination an. Diese Einrichtung
gewährt den grossen Vortheil, auch bei umgekehrter Lage des Instruments mit gleicher Leichtigkeit
auf jede Höhe richten zu können; durch einen zweiten ähnlichen auf der andern Seite anzubringenden
Kreis, welchen der Künstler noch nachliefern wird, wird noch der neue Vortheil erreicht werden, zwei
schnell nach einander durch die Mittagsfläche gehende Sterne ohne Zeitverlust beobachten zu können. ---
Die optische Vollkommenheit des Fernrohrs ist bewundernswürdig. Einige Proben, die wir hier aus den
Beobachtungen des Hrn. Hofr. \textsc{Gauss} anführen, mögen zeigen, was gute, jedoch nicht gerade ungewöhn-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{428}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{{\large\bfseries 423}}\par\nobreak\medskip
\noindent lich scharfe Augen, in unserm Clima bei günstigem aber doch keinesweges ausserordentlichem Zustande
der Luft, bei gehöriger Aufmerksamkeit, aber ohne peinliche Anstrengung, zu erkennen vermögen. Bei
\emph{voller Fadenbeleuchtung} ist ein Saturnstrabant, öfters zwei, gut zu erkennen und zu beobachten.
Eben so der Nebenstern des Nordsterns. Der kleine Stern, welcher jetzt nur 5 Minuten vom Pole absteht,
verträgt noch hinlängliche Beleuchtung, um gut beobachtet zu werden; schon in der Dämmerung, wo die
Fäden noch gar keiner Beleuchtung bedürfen, lässt er sich erkennen und beobachten. Bei Tage sind die
Sterne bis 3. Grösse, wenn sie weder zu tief, noch zu nahe bei der Sonne stehen, meistens mit
Leichtigkeit zu beobachten. Bei günstiger Luft und unter Anwendung einiger Vorsichtsregeln sind auch
Sterne vierter, ja selbst fünfter Grösse noch bei Tage recht gut zu erkennen. So hat z. B. Hr. Hofr.
\textsc{Gauss} die Sterne fünfter Grösse $\gamma^{\prime}$ im kleinen Bär, $e$ im grossen Bär, $1$ im Drachen
nach Hevel, $g$ im grossen Bär (Alcor) bei hellem Tage, letztern selbst im Mittage beobachtet. Die
Schwierigkeit, dergleichen kleine Sterne bei Tage zu observiren, liegt eigentlich nur darin, dass die
Natur des Instruments kein ganz scharfes Einstellen verstattet: wo \emph{diese} Schwierigkeit wegfällt,
und das Auge also nur einen sehr kleinen Theil des Gesichtsfeldes zu fixiren braucht, erkennt man
Sterne 5ter Grösse, ja selbst noch kleinere, leicht. Dies ist der Fall bei Doppelsternen; z. B. der
Begleiter von $\zeta$ im grossen Bär, dem die Sternverzeichnisse nur die sechste Grösse beilegen, ist
am hellen Mittage sehr schön zu sehen; eben so ist der noch kleinere Begleiter von $\alpha$ im
Hercules, gegenwärtig, wo er Nachmittags um 4 Uhr culminirt, sehr gut zu erkennen. Uebrigens sind die
mannichfaltigen Vortheile, welche die Möglichkeit, auch kleinere Sterne bei Tage gut beobachten zu
können, gewährt, Kennern von selbst einleuchtend. Wir erwähnen hier nur des einen, sehr wichtigen,
dass man zur Berichtigung des Instruments durch Circumpolarsterne, die bekanntlich die einzige eines
solchen Instruments würdige, und so oft als möglich anzustellen ist, nicht auf den Nordstern
beschränkt bleibt, dessen eine Culmination oft in eine unbequeme Nachtstunde fällt, oder dessen
Beobachtung durch ungünstige Umstände vereitelt wird.

\par\indent Eine besondere Erwähnung verdient noch die Vorrichtung zum Ausheben und Umlegen des Instruments.
Aus den Lagern gehoben wird das Fernrohr vermittelst eines Seils, welches oben über eine Rolle geht,
und bis zu einer unten an der Mauer befestigten Winde geführt ist. Das Fernrohr wird dann frei in der
Luft schwebend ohne alle Erschütterung umgewandt, und wieder eingelegt. Die ganze Operation erfordert
nur einige Minuten, die über dem Fernrohre der Decke des Zimmers befindliche Rolle wird nach
vollendetem Geschäft, um beim Beobachten von Zenithalsternen nicht hinderlich zu sein, durch einen
Zug an die Seite geschoben. 
Dieser ganze schöne Apparat ist von dem hiesigen Hrn. Inspector \textsc{Rumpf} sehr zweckmässig und
solide ausgeführt.

\par\indent Wir fügen hier zur Probe noch einige von den ersten mit diesem Instrumente gemachten Beobachtungen
bei, und bemerken nur, dass die Declinationen diesmal nicht haben beobachtet werden können, weil der
\textsc{Repsold}sche Meridiankreis in diesem Monat abgenommen gewesen war.

\Needspace{27\baselineskip}
\begin{center}
\emph{Beobachtungen des Saturn.}

\small
\setlength{\tabcolsep}{5pt}

\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{429}%
\makebox[12mm][l]{{\large\bfseries 424}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{22\baselineskip}
\emph{Beobachtungen der Vesta.}

\begin{center}
%
\end{center}

\Needspace{27\baselineskip}
\par\indent Da diese Beobachtungen noch nicht mit Tafeln oder Elementen verglichen sind, so setzen wir auch noch die Beobachtungen eines Fixsterns her, nebst der Reduction auf den mittlern Ort für den Anfang des Jahrs 1820.

\begin{center}
\emph{Gerade Aufsteigung von 85 Pegasi.}
\end{center}

\begin{center}
%
\end{center}

\par\indent Dieser Stern zeichnet sich durch eine starke eigene Bewegung aus; die Vergleichung seiner aus diesen Beobachtungen hervorgehenden geraden Aufsteigung mit der \textsc{Bradley}schen für 1755 gibt die eigne Bewegung in 64.7 Jahren $+54^{\prime\prime}65$, also in Einem Jahre $+0^{\prime\prime}845$.

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-429-part-lower}{}
\begin{center}{\Large INSTRUMENTE.}\end{center}
\begin{center}\parbox{.80\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1822. Seite 235..241. Berlin 1819.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\par\indent Den Cometen habe ich zuerst am 2ten Juli in Lauenburg beobachtet, an welchem Abend derselbe daselbst von dem Lieutenant \textsc{Zartmann} aufgefunden wurde. Ich habe indessen diese Beobachtungen (durch Distanzen von Sternen mit Spiegelsextanten gemessen) nicht scharf reducirt, da ich bald nachher erfuhr, dass der Comet um dieselbe Zeit auch schon an andern Orten entdeckt und im Meridian beobachtet war. Nach meiner Zurückkunft habe ich ihn hier bei seiner untern Culmination im Meridian beobachtet; zuerst bis zum 26sten Juli am \textsc{Repsold}schen Kreise, wo jedoch die Antritte an die feinen Fäden anfingen, sich schwer beobachten zu lassen, während die Zenithdistanzen noch mehr Schärfe zu erlauben. 
Da ich inmittelst das \textsc{Reichenbach}sche Mittagsfernrohr (welches bei beträchtlich grösserer optischer Kraft etwas stärkere Fäden hat) in beobachtungsfertigen Stand gesetzt hatte, so beobachtete ich die geraden Aufsteigungen vom 27sten Juli an mit diesem Instrument; während Hr. Prof. \textsc{Harding} noch die Zenithdistanz am \textsc{Repsold}schen Kreise einstellte. Seit dem 4ten August habe ich noch verschiedene Abende (zuletzt am 21sten August) den Cometen am Mittagsfernrohr gesehen; da aber die \par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{430}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE\par}%
\makebox[12mm][r]{{\large\bfseries 425}}\par\nobreak\medskip
\noindent Antritte mehr geahnt als wirklich beobachtet waren, so unterdrücke ich sie lieber, als keines Vertrauens würdig. Inzwischen bestätigen sie doch die fortdauernde gute Uebereinstimmung der \textsc{Dircksen}schen Elemente.

\Needspace{18\baselineskip}
\begin{center}
\emph{Beobachtungen des Cometen.}
\end{center}

\begin{center}

\end{center}

\Needspace{13\baselineskip}
\par\indent Herr \textsc{Dircksen} hat nach diesen und den ersten Beobachtungen des Herrn Prof. \textsc{Struve} in Dorpat folgende parabolische Elemente berechnet.

\begin{center}
%
\end{center}

\Needspace{17\baselineskip}
\par\indent Die Vergleichung obiger Beobachtungen mit diesen Elementen giebt folgende Unterschiede:

\begin{center}
%
\end{center}

\Needspace{18\baselineskip}
\par\indent Die Vergleichung einiger früheren auswärtigen Beobachtungen giebt folgende Unterschiede:

\begin{center}
%
\end{center}

\par\indent Das sechsfüssige Mittagsfernrohr von \textsc{Reichenbach} ist nun seit Ende Juli in täglichem Gebrauche; eine kurze Nachricht von diesem Instrumente wird Ihnen nicht unlieb sein. Das Objectiv von \textsc{Frauenhofer}
 hat 52 Pariser Linien Oeffnungen; 4 Oculare vergrössern (nach meiner erst vorläufigen Schätzung) 80, 100, 140, 200 mal. Ich bediene mich gewöhnlich der stärksten, wobei freilich eine sorgfältige Einstellung nöthig ist, um die Sterne nicht zu verfehlen, da der Halbmesser des Gesichtsfeldes nur $4\tfrac{1}{2}$ Minute hält. Vertikalfäden sind 7 eingezogen, deren Intervalle von Aequatorsternen binnen $10^{\mathrm s}$ durchlaufen werden. An diese kleinen Intervalle gewöhnt man sich, nach einiger Uebung, leicht; es geht ganz füglich an, während der Zwischenzeit die Beobachtungen aufzuschreiben, das Ocular zu schieben, \par
\fancypagestyle{gaussVIGathering82}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{82}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering82}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{431}%
\makebox[12mm][l]{{\large\bfseries 426}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent und früh genug fertig zu sein, um mit völliger Ruhe die zwei Schläge der Uhr zu erwarten, zwischen
welche der nächste Antritt fällt. Nur muss man gewöhnt sein, während dieser Operationen die Schläge
der Uhr immer sicher fortzuzählen, falls man sie nicht durch einen Gehülfen zählen lassen kann. Sobald
man diese Fertigkeit erworben hat, findet man es überaus angenehm, in kurzer Zeit eine grössere
Menge von Bestimmungen zu erhalten. Den Beweis, dass unter jener Voraussetzung die grössere Anzahl und Nähe der Fäden der Genauigkeit der einzelnen Beobachtungen keinen Eintrag thun, liefern
meine Erfahrungen bereits selbst. Ich finde aus fast 300 beobachteten Antritten von $\gamma$, $\alpha$ und $\beta$ im
Adler den wahrscheinlichen Fehler \emph{eines} Antritts $= 0^{\mathrm{s}}090$, noch etwas kleiner, als bei meinen Beobachtungen am \textsc{Repsold}schen Kreise, wo die 5 Fäden über $16^{\mathrm{s}}$ in Zeit von einander abstehen. — Die Stellung des Fernrohrs geschieht vermittelst eines kleinen an der Seite des Rohrs, nahe beim Ocular, befestigten auf Viertelsgrade getheilten Kreises, auf dem sich eine Alhidade mit einer Libelle bewegt.
Der Vernier an dieser Alhidade giebt einzelne Minuten an. Diese Einrichtung ist der am neuen Greenwicher Mittagsfernrohr ähnlich; sie gewährt den grossen Vortheil, dass man bei umgelegtem Instrument die Stellung mit gleicher Leichtigkeit machen kann, auch bringt man das Rohr, wenn die Alhidade einmal gestellt ist, schneller wieder in die rechte Lage, falls es durch einen Zufall etwas verrückt
wird. Dagegen scheint die Stellung, da sie \emph{zwei} Operationen nöthig macht, ein wenig mehr Zeit zu
erfordern, als bei der gewöhnlichen Einrichtung; auch kann man bei Nacht nicht gut ohne einen Gehülfen fertig werden. Hr. \textsc{von Reichenbach} wird mir jedoch noch einen zweiten Kreis mit etwas veränderter Einrichtung liefern, wodurch letztere Unbequemlichkeit gehoben und noch der Vortheil gewonnen wird, dass man gleich auf zwei Sterne die beiden Kreise im Voraus stellen und sie also, auch wenn
sie sehr schnell auf einander folgen, doch bequem beobachten kann. Ich theile Ihnen noch meine Beobachtungen der letzten Jupitersopposition mit, wo ich die geraden Aufsteigungen am Mittagsfernrohr
beobachtete, während Hr. Prof. \textsc{Harding} die Zenithdistanzen am \textsc{Repsold}schen Kreise einstellte. Diese
Beobachtungen können jedoch noch nicht als Maassstab für die Genauigkeit, die sich mit dem Mittagsfernrohr erreichen lässt, dienen, weil damals die gebrauchte Uhr einige Unregelmässigkeiten im Gange
zeigte.

\begin{center}
\begin{tabular}{r|ccc|cc|cc}
1819 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{2}{c|}{} & \multicolumn{2}{c}{} \\
\hline
Juli 30 & $12^{\mathrm{u}}$ & $31^{\mathrm{m}}$ & $46^{\mathrm{s}}4$ & $315^{\circ}\,42^{\prime}$ & $47^{\prime\prime}3$ & $-17^{\circ}\,47^{\prime}$ & $50^{\prime\prime}8$ \\
Aug.\ 1 & 12 & 22 & 52.5 & $27$ & 13.2 & $52$ & 34.8 \\
3 & 12 & 13 & 58.7 & $11$ & 41.1 & $57$ & 12.1 \\
4 & 12 & 9 & 31.7 & $3$ & 53.5 & $59$ & 35.9 \\
5 & 12 & 5 & 4.5 & $314\,56$ & 3.1 & $18\,1$ & 49.3 \\
13 & 11 & 29 & 29.1 & $313\,53$ & 50.7 & $19$ & 56.1 \\
\end{tabular}
\end{center}

\par\indent Im vorigen Herbst erhielt ich von Hrn. \textsc{Repsold} eine neue höchst vortreffliche Libelle, die unmittelbar auf das Fernrohr gesetzt wird. Die Vergleichung der Beobachtungen, die in entgegengesetzten Lagen des Instruments gemacht werden, gibt den Winkel, welchen die nivellirte Linie mit der Gesichtslinie macht. Seit jener Zeit habe ich die Beobachtungen von etwa 50 Circumpolarsternen zu einem Hauptgeschäft gemacht, und etwa 1200 Beobachtungen erhalten. Die Resultate für die Polhöhe
und die Declinationen dieser Sterne werde ich bei einer andern Gelegenheit bekannt machen, es müssen aber erst noch mehrere andere Prüfungen vorangehen. Theils werde ich erst, mit Hülfe eines besondern Apparats, der jetzt an den Pfeilern angebracht ist, die Theilung auf das sorgfältigste durchprüfen, theils werde ich noch eine andere Reihe von Beobachtungen machen, die ich für unerlässlich
halte, wenn die \emph{absoluten} Zenithdistanzen Zuverlässigkeit erhalten sollen. Vielfache Erfahrungen der
neuern Zeit, an Declinationen von Sternen und bei der Schiefe der Ekliptik haben gezeigt, dass wir \par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{432}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\par}%
\makebox[12mm][r]{{\large\bfseries 427}}\par\nobreak\medskip
\noindent über die wahren absoluten Zenithdistanzen noch durchaus in Ungewissheit sind, ein Instrument giebt
sie so, das andere anders. Da wir die Einwirkung der \emph{Schwere} auf die Theile des Instruments
nicht aufheben können, so entstehen nach Maassgabe des Baues des Instruments durch Biegung u. s. w.
\emph{Fehler}, die nach den Zenithdistanzen verschieden sind, und von denen man annehmen darf, dass
sie die Form $a\sin z+b\cos z$ haben. Bei solchen Instrumenten, die sich umwenden lassen, und an denen
jeder Stern in beiden Lagen beobachtet wird, ist der zweite Theil $b\cos z$ unschädlich, er bewirkt
blos einen nach der Zenithdistanz ungleich ausfallenden Collimationsfehler, ohnehin wird aber auch ein
solcher Theil bei einem gut ausgeführten Instrument noch immer merklich sein. Allein anders verhält
es sich mit dem ersten Theil $a\sin z$, alle Zenithdistanzen werden dadurch verfälscht, die kleinen
wenig, die grössern mehr. In dieser Beziehung ist jedes Instrument ein Individuum, und wenn gleich
durch den Künstler dieser Fehler sehr vermindert werden kann, so halte ich es doch für unmöglich,
ihn mit Sicherheit ganz wegzuschaffen, und es bleibt nichts übrig, als ihn durch Beobachtungen zu
bestimmen. Die Vergleichung von den Declinationen südlicher Sterne, welche Herr \textsc{Littrow} aus
\textsc{Bessel}s Beobachtungen abgeleitet hat, mit den \textsc{Pond}schen, zeigt mir, dass die Differenz
der Werthe von $a$ bei \textsc{Pond}s und bei \textsc{Bessel}s Kreise etwa $=3^{\prime\prime}$ gesetzt werden muss,
um die Resultate am besten in Uebereinstimmung zu bringen, allein wie gross die Werthe einzeln sind,
bleibt unentschieden. Wüsste man \emph{gewiss}, dass der Mittelpunkt der Figur der Sonne einen
grössten Kreis beschreibt, und dass die Refraction für Sonnen- und Sternlicht genau dasselbe ist, so
würde man berechtigt sein, jenen Unterschied ganz oder grösstentheils auf \textsc{Pond}s Kreis
zu schieben; allein da jene Voraussetzungen unerwiesen sind, so würde dieser Schluss eine petitio
principii sein. Ich bemerke nur noch, dass aus Vergleichung meiner Beobachtungen mit den
\textsc{Pond}schen folgt, dass der Werth von $a$ an \textsc{Repsold}s Kreise von dem des
\textsc{Pond}schen um $1^{\prime\prime}5$ abweicht, und zwar auf der entgegengesetzten Seite von \textsc{Bessel}s
Kreise, so dass dieser vom \textsc{Repsold}schen $4^{\prime\prime}5$ differirt. Man darf sich darüber gar nicht
wundern, nach mehreren Erfahrungen bewirkt an \textsc{Repsold}s Kreise das Auflegen eines Gewichts
von 1 Loth bei dem Objectiv eine Biegung, wodurch die Zenithdistanzen im Horizont um $1^{\prime\prime}$ vermindert
werden. Die Balancirungen am Fernrohr, die \textsc{Repsold} und \textsc{Reichenbach} angebracht haben,
machen zwar diese Biegung sehr klein, können aber keine Gewähr leisten, dass sie ganz aufgehoben ist.
Das einzige Mittel, den Werth von $a$ zu erfahren, scheint mir zu sein, dass man eine hinreichend
grosse Anzahl Beobachtungen aus einem Quecksilberhorizont macht. Ich habe bisher nur erst einigemal
Beobachtungen dieser Art gemacht, und zwar am Polarstern; diese geben zwar fast haarscharf im Mittel
$a=0$, allein die Beobachtungen müssten erst viel zahlreicher sein, um mich dabei beruhigen zu
können. Doch kann ich schon glauben, dass der Werth von $a$ an \textsc{Repsold}s Kreise fast $5^{\prime\prime}$
betragen könnte. Diese Beobachtungen haben übrigens, besonders bei einem grossen Instrument, manche
praktische Schwierigkeit.

\par\indent Von meinen Beobachtungen am \textsc{Repsold}schen Kreise führe ich hier noch die geraden
Aufsteigungen des Nordsterns an, die ich im vorigen Mai bestimmt habe. Der Decimalbruch des Tages ist
von der untern Culmination des Datum an gezählt, 
die Vergleichung ist mit \textsc{Bessel}s \emph{neuen} Tafeln gemacht\footnote{Jedoch mit
Weglassung der beiden kleinen Gleichungen.} (die Unterschiede der Beobachtungen im vorigjährigen
Jahrbuche bezogen sich auf \textsc{Bessel}s ältere Tafeln). Wegen der Columne mit der Ueberschrift
Gewicht, beziehe ich mich auf das vorigjährige Jahrbuch (S. 214 [S. 415 d. B.]).

\clearpage
\noindent\SourceLeaf{433}%
\makebox[12mm][l]{{\large\bfseries 428}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\enspace SATURN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\begin{tabular}{r|l|l|l}
1819  &  \shortstack{Scheinb.\\AR.}  &  \shortstack{Verb. Diff. v.\\Bessels Taf.}  &  Gewicht  \\
\hline
 &  $0^{\mathrm u}\,55^{\mathrm m}$  &   &   \\
Mai 1.\,0  &  $51^{\mathrm s}03$  &  $+0^{\mathrm s}07$  &  5.52  \\
2.75  &  51.27  &  $-$0.40  &  3.43  \\
3.25  &  52.39  &  $+$0.51  &  4.44  \\
6.00  &  52.97  &  $-$0.09  &  3.56  \\
7.25  &  54.33  &  $+$0.72  &  3.75  \\
\hline
 1819  &  \shortstack{Scheinb.\\AR.}  &  \shortstack{Verb. Diff. v.\\Bessels Taf.}  &  Gewicht  \\
\hline
  &  $0^{\mathrm u}\,55^{\mathrm m}$  &   &   \\
 Mai 8.25  &  $54^{\mathrm s}83$  &  $+0^{\mathrm s}76$  &  3.43  \\
 9.75  &  54.95  &  $+$0.17  &  3.00  \\
 10.75  &  53.29  &  $-$1.98  &  3.40  \\
 16.50  &  57.21  &  $-$1.06  &  3.00  \\
 21.25  &  60.96  &  $+$0.03  &  2.67  \\
\end{tabular}
\end{center}

Im Mittel wäre hiernach die Correction nur $= -0^{\mathrm s}03$.

\par\indent Seit kurzem ist nun auch der \textsc{Reichenbach}sche Meridiankreis angelangt, welcher auch bald wird aufgestellt werden können. In Beziehung auf das Mittagsfernrohr bemerke ich noch, dass seine optische Kraft ungemein gross ist. Den kleinen Stern, welcher $5^{\prime}$ vom Pol absteht, sehe ich in der Dämmerung, wo noch keine Fadenbeleuchtung nöthig ist. Das Umlegen geschieht vermittelst eines von dem hiesigen Hrn. Inspector \textsc{Rumpf} sehr schön ausgeführten Apparats in der Luft. Durch ein Seil, welches oben über eine Rolle, von da nach der Seite zu einer zweiten Rolle geht, und dann unten auf die Welle einer Winde mit Sperrung u.\,s.\,w. gewickelt ist, hebt man das Instrument etwa nur 1 Zoll in die Höhe, worauf es freischwebend umgedreht und in der entgegengesetzten Lage wieder eingelassen wird. Die Rolle wird nach gemachtem Gebrauch durch den blossen Zug an einer Schnur seitwärts geschoben, um bei Zenithbeobachtungen nicht zu hindern. Das ganze Geschäft dauert etwa 5--6 Minuten, so dass ich, wenn ich während der Nordstern Culmination umlege, von 7 Fäden nur einen verliere: wenn ich erst den zweiten Stellungskreis erhalten haben werde, wird dies Geschäft leicht so schnell ausgeführt werden können, dass gar kein Faden verloren geht. Beim \textsc{Repsold}schen Kreise kostet das Umlegen immer über eine halbe Stunde. Bei dem \textsc{Reichenbach}schen Kreise wird es auf eine andere Art, vermittelst einer besondern Maschine, geschehen, und der Künstler glaubt, dass 8 Minuten jedesmal zureichend sein werden.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-433-part-lower}{}
\begin{center}
{\Large GAUSS AN BODE.}
\end{center}
\GaussVICitation{.77}{Astronomisches Jahrbuch für 1823. Seite 160..161. Berlin 1820.}

\hfill Göttingen den 21. März 1820.

\begin{center}
\emph{Saturn.}
\end{center}

\begin{center}

\end{center}

\par\indent Die Beobachtungen der \textit{Ceres} habe ich noch nicht reducirt. Es ist hiebei noch zu bemerken,
dass die Beobachtungen vom 17. Jan. an (incl.) mit \textsc{Bessels} neuer Tafel für die scheinbaren
geraden Aufsteigungen der \textsc{Maskelyn}ischen Sterne reducirt sind.

{\rightskip=0pt plus 3em
\par\indent Ueber den \textsc{Reichenbach}schen Meridiankreis, welcher seit dem 21. Februar in täglichem
Gebrauch ist, ein andermal.\par}

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-434-part-lower}{}
\begin{center}
{\Large MERIDIANKREIS.}
\end{center}
\GaussVICitation{.88}{Göttingische gelehrte Anzeigen. Stück 91. Seite 905..912. 1820. Juni 5.}

Der neue \textsc{Reichenbach}sche Meridiankreis, welchen unsere Sternwarte im vorigen Jahre erhalten
hat, ist zwar schon seit geraumer Zeit aufgestellt, und im Gebrauch: wir haben aber, ehe wir von
demselben eine öffentliche Nachricht gäben, erst eine beträchtliche Reihe von Erfahrungen abwarten
zu müssen geglaubt, um nach diesen desto sicherer über das, was dieses Instrument, von einer bisher
noch nicht angewandten Einrichtung, leistet, urtheilen zu können.

Das Instrument ist zugleich Mittagsfernrohr und Höhenmesser. Alle zu der erstern Bestimmung
gehörigen Einrichtungen hat es mit den vollkommensten einfachen Mittagsfernröhren gemein, und
bedürfen daher jene keiner ausführlichen Beschreibung. Das Fernrohr hat 5 Pariser Fuss Brennweite,
und 4 Pariser Zoll Oeffnung. Die vier Oculareinsätze vergrössern 68, 86, 120 und 170 mal: Hr.
Hofrath \textsc{Gauss} bedient sich fast ausschliesslich der stärksten. Das Fadennetz musste, weil
einige der Fäden schlaff geworden waren, hier erneuert werden. Es besteht jetzt aus sieben
verticalen und zwei horizontalen Spinnenfäden: die Zwischenräume zwischen jenen werden von Sternen
im Aequator in $\cdot 14$ Secunden durchlaufen; die horizontalen sind nur $7^{\prime\prime}6$ von einander
entfernt.

Die Axe von 33 Pariser Zoll Länge trägt auf der einen Seite zwei concentrische Kreise, deren vom
Fernrohr abgekehrte Flächen fast in Einer Ebene liegen. Der äussere Kreis, welcher auf der Axe
\textit{fest} ist, und sich also mit dem Fernrohr zugleich dreht, hat die Theilung, die unmittelbar
von 3 zu 3\par
\GaussVIGathering{VI.}{83}
\clearpage
\noindent\SourceLeaf{435}%
\makebox[12mm][l]{{\large\bfseries 430}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MERIDIANKREIS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Minuten geht. Der innere Kreis (Alhidaden-Kreis) würde sich ohne eine an dem Pfeiler angebrachte
Hemmung um die Axe drehen lassen: diese aber verstattet ihm nur eine kleine feine Bewegung, um die
an ihm feste Wasserwaage einzustellen. Auf diesem Alhidadenkreise sind die vier Indices, je
$45^{\circ}$ von der Verticallinie entfernt, mit ihren Verniers, welche die Haupttheile wieder in 90
Theile, also von 2 zu 2 Secunden abtheilen; kleinere Theile lassen sich noch schätzen. Der
Durchmesser der Kreise bei der Ablesung ist 35 Pariser Zoll. Dass beide Kreise, ohne einander zu
berühren, doch nur durch einen kaum merklichen Zwischenraum getrennt, und dass desswegen die
Ablesungsmicroscope absichtlich etwas schief gestellt sind, indem die Fläche des getheilten Kreises
etwas, obwohl nur äusserst wenig, über die Fläche des Alhidadenkreises hervorragt, sind
Einrichtungen, die dieses Instrument mit andern \textsc{Reichenbach}schen gemein hat. Drei
Balancirungen, für das ganze Instrument, für den Alhidadenkreis und für das Fernrohr, haben den
Zweck, den Druck der Zapfen auf die Pfannen und des Alhidadenkreises auf die Axe, so wie die
Biegung des Rohrs aufzuheben. An der Hänglibelle, womit die Axe nivellirt wird, beträgt ein
Ausschlag von einem Pariser Zoll $22^{\prime\prime}$, an der Hauptlibelle $17^{\prime\prime}6$. Letztere dient, den
Alhidadenkreis immer in unverrückter Lage zu erhalten, oder sehr kleine Verrückungen zu messen und
in Rechnung zu bringen (Hr. Hofr. \textsc{Gauss} pflegt die Correctionsschraube nur dann zu
berühren, wenn die Verstellung über $2^{\prime\prime}$ beträgt, welches selten der Fall ist).

Die Umlegung des Instruments, die vermittelst einer sehr zweckmässig eingerichteten Maschine
leicht und sicher ausgeführt wird, dient demnächst, in Beziehung auf das Höhenmessen, den
Collimationsfehler auszumitteln, und die gemessenen Zenithdistanzen in absolute zu verwandeln.
Inzwischen kann es bedenklich scheinen, den Collimationsfehler auf längere Zeit und bei
beträchtlichem Temperaturwechsel als ganz unveränderlich anzusehen, und daher wird es, falls man
nicht das Instrument sehr oft umlegt, vortheilhafter sein, die Beobachtungen auf den Pol, als sie
auf das Zenith zu beziehen. Den Ort des Pols auf dem Kreise kann man durch Circumpolarsterne um so
leichter bestimmen, da die optische Kraft des Fernrohrs bewundernswürdig gross ist. Dieses steht
darin dem Fernrohr am \textsc{Reichenbach}schen Passage-Instrument (d. Anz. 1819 [S. 422 d. B.])
kaum nach, obgleich letzteres bei einer grössern Brennweite auch eine etwas grössere Oeffnung hat,
und der etwa noch vorhandene kleine Unterschied wird dadurch aufgewogen, dass man den
Meridiankreis vorher auf das genaueste einstellen kann, und so allemal seine ganze Aufmerksamkeit
nur auf einen sehr kleinen Theil des Gesichtsfeldes zu richten braucht. Unter den von Hrn. Hofrath
\textsc{Gauss} bei Tage beobachteten Sternen finden sich eine Menge von der vierten Grösse; 1 Draconis \textsc{Hevelii} und $\omega$ Cephei \textsc{Hevelii}, welche auch bei Tage und in der
Nähe des Mittags beobachtet wurden, sind sogar nur von der fünften. Die Einrichtung des
Fadennetzes bringt es aber mit sich, dass die Tagesbeobachtungen so feiner Pünktchen, sobald sie
nur überhaupt sichtbar sind, dieselbe Zuverlässigkeit haben, wie die der grössern Sterne.

\par\indent Wir setzen hier als eine Probe der herrlichen mit diesem Instrument zu erreichenden
Uebereinstimmung die Resultate aller von Eröffnung des Tagebuches bis zur ersten Umlegung gemachten
Bestimmungen des Orts des Pols auf dem Instrumente, aus allen unmittelbar nach einander beobachteten
entgegengesetzten Culminationen von Circumpolarsternen her. Die Harmonie der Resultate aus einem und
demselben Sterne beweist die Feinheit, womit sich die Beobachtungen anstellen lassen, und die
während jener Zeit bewahrte Unveränderlichkeit des Collimationsfehlers: die eben so grosse
Uebereinstimmung der Resultate aus verschiedenen Sternen hingegen beweist die Vortrefflichkeit der
\textsc{Reichenbach}schen Theilung, die um so mehr Bewunderung verdient, wenn man die mässige
Grösse des Kreises in Betrachtung zieht.

\clearpage
\noindent\SourceLeaf{436}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MERIDIANKREIS.\par}%
\makebox[12mm][r]{{\large\bfseries 431}}\par\nobreak\medskip
\begin{center}
\begin{tabular}{l|l|c|c}
1820 & Name der Sterne & Grösse & Ort des Pols \\
\hline
Febr. 26 & $\alpha$ Cephei & 3 & $321^{\circ}\,29^{\prime}\,32^{\prime\prime}14$ \\
 & $\beta$ Cephei & 3 & $31.89$ \\
 & $\delta$ Draconis & 3 & $32.29$ \\
 & $\eta$ Cephei & 3.4 & $32.24$ \\
 & $\alpha$ Cephei & 3 & $31.16$ \\
 & $\beta$ Cephei & 3 & $31.65$ \\
27 & $\delta$ Draconis & 3 & $31.39$ \\
 & $\eta$ Cephei & 3.4 & $31.90$ \\
 & $\delta$ Draconis & 3 & $31.54$ \\
 & $\eta$ Cephei & 3.4 & $31.63$ \\
28 & $\gamma$ Cephei & 3 & $31.54$ \\
 & $\tau$ Cephei & 4 & $32.74$ \\
 & $\delta$ Cephei & 4 & $31.12$ \\
März 9 & $\delta$ Draconis & 3 & $31.18$ \\
 & $\beta$ Cephei & 3 & $32.18$ \\
 & $\tau$ Cephei & 4 & $31.42$ \\
 & $\iota$ Cephei & 4 & $31.52$ \\
10 & $\beta$ Cephei & 3 & $32.05$ \\
11 & 1 Dracon. Hev. & 5 & $31.97$ \\
18 & 1 Dracon. Hev. & 5 & $32.04$ \\
 & 3 Lacertae & 4 & $32.32$ \\
 & $\alpha$ Ursae maj. & 2 & $31.62$ \\
19 & $\alpha$ Ursae min. & 2 & $32.81$ \\
\end{tabular}
\end{center}

\par\indent Das Mittel ist $321^{\circ}\,29^{\prime}\,31^{\prime\prime}84$, von welchem auch nicht eine einzige dieser 23
Bestimmungen eine volle Secunde abweicht.

\par\indent In so fern die Beobachtungen an diesem Instrument nicht auf das Zenith, sondern auf den Pol bezogen
werden, ist im Grunde die genaueste Kenntniss der Polhöhe etwas untergeordnetes, und da man, wo es
die einzelne Secunde oder gar Theile von Secunden gilt, die grösste Behutsamkeit anzuwenden hat, und
eine \textit{so grosse} Unveränderlichkeit des Collimationsfehlers wie die obige Uebersicht zeigt,
doch nicht auf immer zu erwarten ist, so wird es für die schärfste Bestimmung der Polhöhe
zweckmässig sein, nur solche Beobachtungen zu verbinden, die dem Umlegen zunächst vorhergingen und
zunächst darauf folgten. Hr. Hofr. \textsc{Gauss} wagt daher nicht, seine bisherigen Beobachtungen
zu \textit{dieser} Bestimmung anzuwenden, da nach dem ersten Umlegen ziemlich lange anhaltendes
ungünstiges Wetter eintrat, und beim zweiten am 13. April ein zufälligerweise vorgekommenes kleines
Derangement des Fadennetzes die \textit{völlige} Gleichheit des Collimationsfehlers etwas
zweifelhaft machte, obwohl übrigens die Resultate aus jenen Beobachtungen sehr nahe unter sich und
mit einem auf einem andern Wege erhaltenen, welches wir sogleich anführen wollen, übereinstimmen.
Die Verbindung des Orts des Pols im ersten Zeitraum, mit dem im zweiten ($38^{\circ}\,25^{\prime}\,53^{\prime\prime}\!54$)
gibt nämlich die Polhöhe $51^{\circ}\,31^{\prime}\,49^{\prime\prime}\!15$; und die Verbindung von 13
Circumpolarsternbeobachtungen unmittelbar vor dem zweiten Umlegen mit den unmittelbar nach dem
Umlegen beobachteten entgegengesetzten Culminationen derselben Sterne gibt
$51^{\circ}\,31^{\prime}\,47^{\prime\prime}\!86$.

Bekanntlich hat seit einigen Jahren ein Umstand in einem hohen Grade die Aufmerksamkeit der
Astronomen auf sich gezogen, der, wenn gleich es dabei nur ein paar Secunden gilt, doch für die
Beobachtungskunst sowohl als für die mannichfaltigen astronomischen Resultate von höchster
Wichtigkeit ist. Wir meinen die kleinen Unterschiede, welche sich in Bestimmung von
Sterndeclinationen, Schiefe der Ekliptik und Polhöhen bei Anwendung verschiedener, wenn gleich
übrigens höchst vortrefflicher, Instrumente gezeigt haben. Es leidet keinen Zweifel, dass diese
Unterschiede von der \emph{Einwirkung der Schwerkraft} auf die verschiedenen Theile jedes
Instruments herrühren, wenn man gleich bis\par
\clearpage
\noindent\SourceLeaf{437}%
\makebox[12mm][l]{{\large\bfseries 432}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MERIDIANKREIS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent jetzt weder die Art der Einwirkung vollständig und mit Gewissheit nachweisen, noch bestimmt
urtheilen kann, welches Instrument das richtige und welches das unrichtige Resultat gegeben habe.
Ueber das Quantitative der Biegung der Metalle wissen wir im Grunde noch sehr wenig, und es scheint
uns zu gewagt, bei irgend einem Instrumente, es sei gebaut wie es wolle, die Möglichkeit eines
merklichen Einflusses der Schwere auf die Theile desselben und dadurch auf die Beobachtungen
abzuläugnen, ohne eine solche Behauptung durch hinlängliche anderweitige Beweise zu begründen. Bei
dem hiesigen Meridiankreise hat zwar der grosse Künstler alles gethan, um die Biegung des Fernrohrs
durch eine sinnreiche Balancirung aufzuheben. Inzwischen könnte man doch immer noch zweifeln, ob
dadurch alle Flexion weggeschafft, oder in ihren Wirkungen vollkommen unmerklich gemacht sei. Das
einzige directe Mittel, dieses zu prüfen, scheint die Verbindung unmittelbarer Beobachtungen eines
Himmelskörpers mit solchen zu sein, die an dem aus einem künstlichen Horizont gesehenen Bilde
desselben gemacht werden, wobei sich von selbst versteht, dass dergleichen Beobachtungen oftmals
wiederholt werden müssen, um diesen delicaten Gegenstand ins Klare zu bringen. Einen Anfang mit
solchen Beobachtungen hat Hr. Hofr. \textsc{Gauss} bereits gemacht, indem er den Nordstern aus
einem Wasserspiegel beobachtete: den glänzendsten Beweis von der erstaunlichen optischen Kraft des
Fernrohrs gibt wohl der Umstand, dass auch die bei Tage einfallende obere Culmination auf diese
Weise recht gut beobachtet werden konnte. Das Resultat der ersten \textit{vollständigen}
Beobachtung dieser Art war folgendes:

\Needspace{22\baselineskip}
{\rightskip=0pt plus 3em \textit{Zenithdistanz des Nordsterns} (frei von Strahlenbrechung, aber einschliesslich des
Culminationsfehlers)\par}

\begin{center}
1820 Mai 13.
\end{center}

\begin{center}
\begin{tabular}{l c l}
Untere Culmination, direct & . . . . . . . . . . & $319^{\circ}\,50^{\prime}\,20^{\prime\prime}\!73$ \\
Untere Culmination, reflectirt & . . . . . . . . . & $220\ \ 5\ \ 3.94$ \\
Obere Culmination, direct & . . . . . . . . . . & $323\ \ 8\ 41.51$ \\
Obere Culmination, reflectirt & . . . . . . . . . & $216\ 46\ 44.31$ \\
\end{tabular}
\end{center}

\begin{center}
Hieraus folgt die \textit{wahre} Zenithdistanz
\end{center}

\begin{center}
\begin{tabular}{l c l}
in der untern Culmination & . . . . . . . . . . & $40\ \ 7\ 21.60$ \\
in der obern Culmination & . . . . . . . . . . & $36\ 49\ \ 1.40$ \\
\end{tabular}
\end{center}

\noindent und hieraus, indem die 12stündige Aenderung der Declination $-0^{\prime\prime}10$ ist, die Polhöhe für den
Platz des Wassergefässes $51^{\circ}\,31^{\prime}\,48^{\prime\prime}\!45$, oder für den Mittelpunkt des Kreises
$51^{\circ}\,31^{\prime}\,48^{\prime\prime}\!40$.

\par\indent Da diese Bestimmung fast mitten zwischen die zwei oben angeführten fällt, so wird es hiedurch
bereits sehr wahrscheinlich, dass die Wirkung der Schwere auf die Beobachtungen mit diesem
Instrument entweder völlig unmerklich, oder doch äusserst gering sein muss. Die Declination des
Nordsterns aus obigen Beobachtungen ist $0^{\prime\prime}42$ kleiner als aus \textsc{Bessels} Tafeln (die
sämmtlichen bisherigen Beobachtungen des Hrn. Hofr. \textsc{Gauss} geben diese Correction $=
-0^{\prime\prime}67$).

\Needspace{17\baselineskip}
Um auch noch eine Probe von dem, was das Instrument als Mittagsfernrohr leistet, zu geben, setzen
wir hier noch einige Beobachtungen des Mars her, welche Hr. Hofr. \textsc{Gauss} um die Zeit der
Quadratur dieses Planeten gemacht hat.

\begin{center}
\begin{tabular}{l|c|c|c}
1820 & Mittlere Zeit & \shortstack{G. Aufst.\\d. 1. Rand.} & \shortstack{Abw. d.\\Mittelp.} \\
\hline
März 29 & $7^{\mathrm u}\,10^{\mathrm m}\,16^{\mathrm s}3$ & $114^{\circ}\,37^{\prime}\,49^{\prime\prime}3$ & $24^{\circ}\,16^{\prime}\,47^{\prime\prime}3$ N. \\
30 & $7\,7\,40.7$ & $114\,57\,57.7$ & $24\,12\,7.1$ \\
31 & $7\,5\,6.8$ & $115\,18\,30.1$ & $24\,7\,18.1$ \\
April 5 & $6\,52\,37.3$ & $117\,6\,19.9$ & $23\,42\,5.4$ \\
10 & $6\,40\,40.4$ & $119\,2\,17.5$ & $23\,14\,30.6$ \\
11 & $6\,38\,20\,3$ & $119\,26\,18.3$ & $23\,8\,41.0$ \\
12 & $6\,36\,1.6$ & $119\,50\,41.5$ & $23\,2\,48.0$ \\
13 & $6\,33\,43.7$ & $120\,15\,15.0$ & $22\,56\,44.8$ \\
26 & $6\,5\,16.8$ & $125\,56\,10.0$ & $21\,29\,12.8$ \\
\end{tabular}
\end{center}

\clearpage
\noindent\SourceLeaf{438}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 433}}\par\nobreak\medskip
Die Vergleichung dieser Beobachtungen mit den Marstafeln des Hrn. von \textsc{Lindenau}
wurde durch Hrn. von \textsc{Staudt} gemacht, welcher sich gegenwärtig bei uns mit
ausgezeichnetem Eifer und Erfolg dem Studium der mathematischen und astronomischen
Wissenschaften widmet. Es ergaben sich folgende

\begin{center}
Unterschiede

\begin{tabular}{ll|r|r}
 & & Ger. Aufst. & Abweich. \\
\hline
März & 29 & $-0^{\prime\prime}7$ & $+5^{\prime\prime}1$ \\
 & 30 & $-0.5$ & $+3.9$ \\
 & 31 & $-2.1$ & $+6.1$ \\
April & 5 & $-1.3$ & $+3.9$ \\
 & 10 & $-4.9$ & $+2.9$ \\
 & 11 & $-1.9$ & $+3.6$ \\
 & 12 & $-4.8$ & $+1.9$ \\
 & 13 & $-1.8$ & $+4.2$ \\
 & 26 & $-1.5$ & $+1.5$ \\
\end{tabular}
\end{center}

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-438-part-lower}{}
\begin{center}
{\large GAUSS AN BODE.}
\end{center}
\GaussVICitation{.77}{Astronomisches Jahrbuch für 1823 Seite 228..230. Berlin 1820.}

\hfill Göttingen, den 3. Sept. 1820.

\par\indent Ihrem Wunsche zufolge übersende ich Ihnen hier die Ephemeride für den Lauf der
\emph{Pallas} während ihrer Sichtbarkeit im Jahre 1821. Sie ist diesmal von Hrn. \textsc{von Staudt} berechnet, einem jungen Manne von ausgezeichneten Talenten, welcher sich
hier dem Studium der Mathematik und Astronomie widmet. Da die Berechnung derselben erst
heute fertig geworden ist, und Sie dieselbe sobald als möglich zu erhalten wünschten, so
kann ich die noch nicht vollendete genaue Vorausberechnung der am 19. Mai 1821
einfallenden Opposition nicht beifügen, weil sonst die Absendung erst einen Posttag
später geschehen könnte.

Von dem \textsc{Reichenbach}schen Meridiankreise habe ich in unsern gel. Anz. eine
ausführliche Beschreibung gegeben, und es wird daher unnöthig sein, hier etwas davon zu
wiederholen. Die Anzahl meiner vom 21. Febr. bis jetzt damit gemachten Beobachtungen mag
etwa 1200 betragen, von denen aber bis jetzt erst ein Theil ganz vollständig reducirt
ist. Ich schreibe Ihnen diesmal meine bis zum 15. Juli beobachteten
Sonnendeclinationen her (von den gleichzeitig am Mittagsfernrohr beobachteten
Rectascensionen ist erst ein Theil reducirt). Der Ort des Pols auf dem Instrument ist
dabei bereits nach der Gesammtheit der dazu dienlichen Beobachtungen auf das schärfste
bestimmt, und die Beobachtungen sind von der Refraction nach \textsc{Bessels} Tafel und
von der Parallaxe, die mittlere Horizontalparallaxe $=8^{\prime\prime}60$ angenommen, befreit. Auf
Flexion ist aber keine Rücksicht genommen. Nach meinen bisherigen Versuchen scheint
dieselbe fast ganz unmerklich zu sein, und wenn sie doch vielleicht \emph{einige
Zehntheile der Secunde} betragen sollte, so kann diese Grösse erst durch eine lange
Reihe von Beobachtungen ausgemittelt werden.

\GaussVIGathering{}{84}
\clearpage
\noindent\SourceLeaf{439}%
\makebox[12mm][l]{{\large\bfseries 434}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\emph{Beobachtete Declinationen der Sonne} 1820.

O obern \quad U untern Rand
\end{center}

\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{Südlich} \\
Febr. & 22 & $10^{\circ}$ & $12^{\prime}$ & $36^{\prime\prime}5$ & O \\
 & 27 & $8$ & $54$ & $23.0$ & U \\
 & 28 & $7$ & $59$ & $29.9$ & O \\
 & 29 & $8$ & $9$ & $11.3$ & U \\
März & 5 & $6$ & $14$ & $26.5$ & U \\
 & 11 & $3$ & $53$ & $5.3$ & U \\
 & 14 & $2$ & $11$ & $0.0$ & O \\
 & 19 & $0$ & $44$ & $37.2$ & U \\
\multicolumn{6}{c}{Nördlich} \\
April & 3 & $5$ & $38$ & $52.1$ & O \\
 & 4 & $6$ & $1$ & $48.2$ & O \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}
\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{Nördlich} \\
April & 12 & $9^{\circ}$ & $0^{\prime}$ & $52^{\prime\prime}2$ & O \\
 & 13 & $8$ & $50$ & $43.1$ & U \\
 & 16 & $9$ & $55$ & $14.7$ & U \\
 & 18 & $11$ & $9$ & $15.3$ & O \\
 & 21 & $12$ & $11$ & $13.2$ & O \\
 & 22 & $11$ & $59$ & $26.2$ & U \\
 & 23 & $12$ & $19$ & $29.7$ & O \\
 & 24 & $13$ & $11$ & $9.9$ & O \\
 & 26 & $13$ & $50$ & $10.3$ & O \\
 & 27 & $13$ & $37$ & $30.7$ & U \\
Mai & 6 & $16$ & $19$ & $13.5$ & U \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}
\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{Nördlich} \\
Mai & 11 & $18^{\circ}$ & $11^{\prime}$ & $25^{\prime\prime}9$ & O \\
 & 19 & $20$ & $4$ & $23.5$ & O \\
 & 27 & $21$ & $4$ & $11.3$ & U \\
 & 31 & $21$ & $41$ & $11.8$ & U \\
Juni & 6 & $22$ & $25$ & $19.1$ & U \\
 & 20 & $23$ & $43$ & $27.5$ & O \\
 & 25 & $23$ & $50$ & $30.6$ & O \\
 & 27 & $23$ & $4$ & $58.1$ & U \\
Juli & 11 & $22$ & $23$ & $0.0$ & O \\
 & 12 & $22$ & $14$ & $51.1$ & O \\
 & 15 & $21$ & $16$ & $29.3$ & U \\
\end{tabular}
\end{center}

Noch theile ich Ihnen die Resultate meiner Beobachtungen von 20 Zenithalsternen mit,
d. i. die auf den Anfang von 1820 reducirten mittlern Zenithdistanzen. Zur Reduction
sind dieselben Elemente gebraucht, die \textsc{Bessels} Tafeln für den Nordstern zum
Grunde liegen. Es sind dies dieselben Sterne, welche Herr Prof. \textsc{Schumacher} mit
dem \textsc{Ramsden}schen Zenithsector 1819 in Lauenburg und in d. J. in Skagen
beobachtet hat, und woraus die Krümmung der verschiedenen Stücke des Meridianbogens von
Skagen bis Göttingen werden abgeleitet werden. Ich kann diese aber noch nicht angeben,
da mir die \emph{Endresultate} der \textsc{Schumacher}schen Beobachtungen noch nicht
bekannt sind. Ich bemerke nur noch, dass ich jeden Stern \emph{wenigstens} dreimal in
der einen und dreimal in der andern Lage des Kreises beobachtet habe. Bei der Reduction
auf den Anfang von 1820 ist auf die eigne Bewegung der Sterne keine Rücksicht genommen,
diese kann aber mit grösster Genauigkeit aus der Vergleichung meiner Bestimmungen mit
den \textsc{Brandley}schen
abgeleitet werden, wozu die Polhöhe der hiesigen Sternwarte $=51^{\circ}\,31^{\prime}\,48^{\prime\prime}7$
anzunehmen ist. Das Mittel meiner Beobachtungen fällt in die ersten Tage des August.

\Needspace{27\baselineskip}
\begin{center}
\begin{tabular}{l|l|l}
Sterne. & M. Z. D. 1820. & Coll. Fehler. \\
\hline
$\eta$ Cephei & $9^{\circ}\,36^{\prime}\,44^{\prime\prime}28$ N. & $2^{\prime}\,15^{\prime\prime}50$ \\
\emph{Piazzi XX.} 222. & $8\;\;17\;\;7.34$ & $16.65$ \\
$\iota$ Draconis & $8\;\;4\;\;11.09$ & $16.78$ \\
47 Draconis & $7\;\;38\;\;26.35$ & $17.19$ \\
Cephei 2 Hev. & $6\;\;50\;\;16.06$ & $16.96$ \\
48 Draconis & $6\;\;2\;\;55.95$ & $17.36$ \\
53 Draconis & $5\;\;1\;\;32.34$ & $17.06$ \\
33 Cygni & $4\;\;29\;\;25.71$ & $18.35$ \\
49 Draconis & $3\;\;52\;\;25.79$ & $17.18$ \\
46 Draconis & $3\;\;49\;\;49.51$ & $16.62$ \\
\emph{Piazzi XX.} 391. & $2\;\;17\;\;59.29$ & $17.64$ \\
51 Draconis & $1\;\;35\;\;38.56$ & $16.96$ \\
$\kappa$ Cygni & $1\;\;30\;\;37.18$ & $17.20$ \\
\emph{Piazzi XXI.} 32. & $1\;\;18\;\;6.93$ & $16.27$ \\
20 Cygni & $1\;\;0\;\;18.21$ & $17.54$ \\
$\iota$ Cygni & $0\;\;10\;\;46.28$ S. & $17.06$ \\
$c^{\prime}$ Cygni Praec. & $1\;\;25\;\;6.27$ & $18.03$ \\
$c^{\prime}$ Cygni Sequ. & $1\;\;25\;\;33.33$ & $16.37$ \\
$\theta$ Cygni & $1\;\;43\;\;15.97$ & $17.79$ \\
$\omega^{\prime}$ Cygni & $2\;\;44\;\;22.59$ & $17.71$ \\
\multicolumn{2}{r|}{Mittlerer Werth des C. F. . .} & $2^{\prime}\,17^{\prime\prime}22$ \\
\end{tabular}
\end{center}

Sie sehen, dass nur bei zwei Sternen die Bestimmung des Collimationsfehlers über $1^{\prime\prime}$
vom mittlern Werthe abweicht.
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{440}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries INSTRUMENTE.\enspace COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 435}}\par\nobreak\medskip
\Needspace{8\baselineskip}
\begin{center}
{\large INSTRUMENTE.}
\end{center}

\begin{center}\parbox{.86\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 187. Seite 1865..1866. 1820. November 20.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Se Königl. Hoheit der Herzog von \textsc{Clarence} hat der Universität einen Beweis
seines gnädigen Andenkens gegeben, indem Er die Bibliothek mit einer kostbaren Sammlung
von Seecharten in 182 Blättern beschenkt hat. Es sind dies die in London in dem
Hydrographical Office erscheinenden, und mit dessen Stempel bezeichneten Charten; die
nicht in den Buchhandel kommen, sondern nur für den Gebrauch der Königl. Marine bestimmt
sind. Die Sammlung umfasst nicht bloss die Europäischen Gewässer, sondern auch den
grössten Theil der Küsten von Africa, America, Ost- und Westindien, von denen der
Herzog, selber Seemann, viele aus eigner Ansicht kennt. Mehr wird es nicht bedürfen,
sowohl ihren Werth als unsre Dankbarkeit zu bezeichnen, da ein Verzeichniss der
Einzelnen dem Zweck dieser Blätter nicht angemessen sein würde.

Auch von Sr. Königl. Hoheit dem Herzog von \textsc{Sussex} erhielt die Universität einen
Beweis seiner huldreichen Erinnerung, durch zwei Geschenke, welche Höchstdieselben der
Sternwarte gemacht haben. Es bestehen diese in einer von \textsc{Hardy} in London
verfertigten Tertienuhr, von einer besondern Einrichtung und vorzüglich schöner Arbeit,
und in einem Apparat, den man ein verkehrtes Pendel nennen könnte, und wodurch die
Anwendbarkeit einer sinnreichen Idee ins Licht gesetzt wird. So wie das gewöhnliche
Pendel oben befestigt ist und an der Feder \emph{hängt}, so ist dieses unten fest, und
\emph{steht} auf der verhältnissmässig etwas starken Feder. Die Pendelstange ist ein 5
Zoll langer Cylinder, auf welchem oben ein kleines kugelförmiges Gewicht aufgeschraubt
ist. Oben endigt sich die Stange in eine feine Spitze, die auf einem in 20 Theile
getheilten, Einen Zoll grossen Gradbogen spielt. Jeder dieser Theile beträgt also
eigentlich etwas über 34 Minuten, allein die auf der Sternwarte gemachten Versuche haben
ergeben, dass schon eine Neigung des Apparats von 57 Secunden einen Ausschlag von einem
Theile gibt, oder dass dieses Pendel eine eben so grosse Empfindlichkeit hat, wie ein
gewöhnliches von 15 Fuss Länge. Da das Kügelchen höher und tiefer geschraubt werden
kann, so kann man, wenn man will, es leicht so abgleichen, dass der Ausschlag Eines
Theils genau Einer Minute entspreche. Man sieht hieraus, dass dieser Apparat, mit den
nöthigen Correctionsschrauben versehen, und mit gehöriger Vorsicht angewandt, in manchen
Fällen mit Vortheil die Stelle einer Libelle oder eines Loths vertreten kann.

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-440-part-lower}{}
\begin{center}
{\large COMET.}
\end{center}

\begin{center}\parbox{.86\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 23. Seite 217. 1821 Februar 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Der von Herrn \textsc{Nicolet} in Paris am 21. Januar d. J. entdeckte Comet wurde auf
der hiesigen Sternwarte am 30. Januar von Hrn. Hofr. \textsc{Gauss} aufgefunden und
beobachtet. Um $7^{\mathrm{u}}\,34^{\mathrm{m}}\,32^{\mathrm{s}}$ Mittlere Zeit war des
Cometen

\begin{center}
\begin{tabular}{ll}
Gerade Aufsteigung . . . . . . . . & $359^{\circ}\;27^{\prime}\;7^{\prime\prime}$ \\
Die nördliche Abweichung . . . . . . & $16\quad4\quad36$ \\
\end{tabular}
\end{center}

Dieser Comet ist dem blossen Auge unsichtbar, aber schon im Cometensucher gut zu
erkennen, wo sich auch der Schweif in der Länge von einigen Graden zeigt. Von einem
begrenzten Kern ist keine Spur.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{441}%
\makebox[12mm][l]{{\large\bfseries 436}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries HELLER FLECK IM MOND.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{8\baselineskip}
\begin{center}
{\large [HELLER FLECK IM MOND.]}
\end{center}

\begin{center}\parbox{.86\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 46. Seite 449..452. 1821. März 22.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Ueber eine von Hrn. Dr. \textsc{Olbers} am 5 Febr. d. J. am dunkeln Theile der
Mondoberfläche beobachtete Erscheinung theilen wir hier einen Auszug aus einem Briefe
desselben an Hrn. Hofrath \textsc{Gauss}, vom 27. Februar, um so lieber mit, da die von
jenem genialen Astronomen beigefügten höchst sinnreichen Vermuthungen über das an sich
schon so seltene als merkwürdige Phänomen die aufmerksamste Beachtung verdienen und zu
einer ganz neuen und fruchtbaren Ansicht führen.

Am 5. Februar (schreibt Hr. Dr. \textsc{Olbers}) habe ich die Erscheinung im Monde
gesehen, die man einen Mondsvulkan genannt hat. Was ich in meinem Tagebuche darüber
sogleich niedergeschrieben habe, ist wörtlich folgendes: `Am fünften war es sehr heiter,
aber schon Mondschein. In dem dunkeln Theile des Mondes sah ich noch nie das Phänomen,
das man für einen brennenden Vulkan im Monde gehalten hat, so deutlich und auffallend,
wie diesen Abend. Es schien, wie gewöhnlich, im Aristarch zu sein. Es war klein, aber
ganz \emph{auffallend} heller, als der übrige Theil des von der Sonne nicht erleuchteten
Mondes, ganz sternähnlich, und hatte eben das Ansehen, wie ein Nordost vom Monde
stehender Fixstern 3ter Grösse.'

Da es am 6. Februar trübe war, hat Hr. Dr. \textsc{Olbers} sich nicht weiter nach dieser
Erscheinung umgesehen. Inzwischen haben, bald nachher, Englische öffentliche Blätter
angezeigt, dass der Capitain \textsc{Kater} am 7. Februar der Königl. Societät zu London
eine Nachricht über einen von ihm im Monde gesehenen Vulkan mitgetheilt habe. Er habe
sich durch fortgesetzte Beobachtungen wirklich überzeugt, dass es ein im Ausbruch
begriffener Vulkan sei.

Es scheint also (fährt Hr. Dr. \textsc{Olbers} fort), dass Hr. \textsc{Kater} dieselbe
Erscheinung gesehen, nur sie weiter verfolgt habe, die auch mir am 5. Februar auffiel.
Ich kenne zwar seine Ueberzeugungsgründe, dass dies wirklich ein brennender Vulkan
gewesen, nicht: allein nach allem, was wir von der Beschaffenheit des Mondes, und seiner
so zweifelhaften Atmosphäre wissen, scheint ein brennender Vulkan fast unmöglich.
`Vielmehr glaube ich, dass sich die Erde in einer ebenen merklich glatten fast einer
polirten Fläche ähnlichen Seitenwand einer zum Aristarch gehörenden grossen Felsklippe
wirklich abspiegelte.' Das so abgespiegelte Bild eines Theiles der Erde musste ganz
ungleich heller sein, als alles übrige bloss von der Erde erleuchtete, da dieses das
Erdenlicht nach allen Richtungen zerstreut, jenes dasselbe nur in \emph{einer} Richtung
zurückwirft. Wenn jene unvollkommene Spiegelung auch nur ein Zehntel des Erdlichts
zurückwarf (da unsre wirklichen Spiegel etwa die Hälfte des auf sie fallenden Lichtes
zurückwerfen) und die Seitenwand nur $2^{\prime\prime}$ im Durchmesser hatte, so konnte sie immer so
hell wie ein Stern sechster Grösse erscheinen. --- Nach dieser Vorstellung wird es
erklärlich: \emph{erstens}, warum wir die vulkanartigen Erscheinungen immer nur an
bestimmten Stellen des Mondes sehen. \emph{Zweitens}, warum sie nicht in jeder
Lunation, sondern nur selten zu Gesichte kommen: die Libration muss nemlich bis auf etwa
$2^{\circ}$ dieselbe sein. --- Die Möglichkeit, dass es solche mehr oder weniger
spiegelartig das Licht zurückwerfende Seitenwände der Mondsklippen geben könne, lässt
sich wohl nicht bezweifeln. Auf unsrer Erde mag es grosse Gletscherflächen geben, die
auch als unvollkommene Spiegel Licht zurückwerfen können. Ich führe dieses nur als etwas
analoges an: denn Gletscher sind im Monde eben so\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{442}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 437}}\par\nobreak\medskip
\noindent unwahrscheinlich, wie brennende Vulkane. Aber dass es unter den auch im Monde wahrscheinlich nach
Crystallisationsgesetzen gebildeten Gebirgen einzelne geben könne, die ebene, glatte, fast einer Politur
ähnliche Seitenflächen haben, scheint sehr gedenkbar. Es mag ihrer vielleicht viele im Monde geben,
aber selten mögen sie gerade die Lage haben, dass sie uns unter bestimmter Libration gerade das Bild
der Erde zurückspiegeln können, auch die Sonne scheint sich zuweilen auf ähnlichen Klippenwänden
im Monde abzuspiegeln. Noch vor etwa 8 Wochen sah ich im Mare Imbrium ausser der Lichtgrenze
zwei von der Sonne beschienene Bergköpfe, so ungewöhnlich hell, scintillirend, Siriusähnlich, dass es
mir unmöglich schien, hier bloss nach gewöhnlichen Zerstreuungsgesetzen zurückgeworfenes Sonnenlicht
anzunehmen. Ich kann nicht bestimmt sagen, ob der eine dieser Berge vielleicht der auch im Mare
Imbrium gelegene Lahire (nach \textsc{Schröter}) war, bei welchem \textsc{Schröter} ganz ähnliche Erscheinungen
wahrgenommen hat.

In einem spätern Briefe bemerkt Hr. Dr. \textsc{Olbers} noch, dass diese Hypothese über die Ursache
des Phänomens sich leicht prüfen lassen werde, weil, wenn sie die wahre Erklärung enthalte, bei derselben Libration immer dieselbe Erscheinung wieder statt haben müsse. Felsenwände, die ein Bild der
Erde oder der Sonne, mehr oder weniger unvollkommen zurückspiegeln können, seien im Monde um
so gedenkbarer, da dort wahrscheinlich nicht wie auf der Erde eine Verwitterung der äussern Oberfläche der Gebirge und Klippen durch atmosphärische Einwirkung statt finde. Die zurückspiegelnde
Klippenwand brauche auch nicht ganz eben zu sein, wenn sich nur die zurückspiegelnden Theile in parallelen Ebenen befinden, wie dies bei solchen Bergen, die nach Crystallisationsgesetzen gebildet sind,
leicht statt finden könne. Hr. Dr. \textsc{Olbers} erinnert hiebei an unsere Basaltberge, deren einzelne grosse
Crystalle noch sehr wohl dem entfernten Auge vereint ein unvollkommenes Sonnenbild zurückspiegeln
könnten, wenn ihre Oberflächen nicht längst durch Luft, Dünste, Regen u.\,s.\,w. die wahrscheinlich ursprünglich vorhanden gewesene Politur und Glätte verloren hätten.

Am 6. März, wo die Nachtseite des Mondes vortrefflich zu sehen war, konnte Hr. Dr. \textsc{Olbers}
mit seinem \textsc{Dollond}schen Fernrohr, alle Flecken, z.\,B. Grimaldi, Copernicus, Kepler, Maeilius, Menelaus u.\,s.\,w. sehr deutlich erkennen. Aristarch zeichnete sich wieder vor allen andern, auch, wie es
schien, \emph{mehr als gewöhnlich}, aus. Allein so \emph{hell} und so \emph{fixsternähnlich} wie am 5. Februar fand ihn Hr.
Dr. \textsc{Olbers} diesmal nicht.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-442-part-lower}{}
\begin{center}
{\large COMET.}
\end{center}
\begin{center}
\parbox{.76\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 78. Seite 769..771. 1821 Mai 17.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Wir haben mit der Anzeige der sämmtlichen auf hiesiger Sternwarte gemachten Beobachtungen
des diesjährigen Cometen bis jetzt gezögert, weil wir hofften, dass die auf dieselben gegründeten Resultate durch viel spätere auswärtige Beobachtungen noch würden vervollkommnet werden können.
Da diese Hoffnung unerfüllt geblieben ist, so theilen wir nunmehro die sämmtlichen hiesigen Beobachtungen hier mit.

\GaussVIGathering{VI.}{85}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{443}%
\makebox[12mm][l]{{\large\bfseries 438}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{14\baselineskip}
\begin{center}

\end{center}

\Needspace{14\baselineskip}
Hr von \textsc{Staudt}, von dessen ausgezeichneter Geschicklichkeit im astronomischen Calcül wir schon öfters Proben mitgetheilt haben, gründet auf diese Beobachtungen folgende \emph{parabolische Elemente}.

\begin{center}
\small
%
\end{center}

\Needspace{17\baselineskip}
Diese Elemente stellen die sämmtlichen uns bekannt gewordenen Beobachtungen so schön dar, dass keine weitere Verbesserung, und noch weniger eine Bestimmung der Ellipticität, gemacht werden kann, wenn nicht noch viel spätere gute Beobachtungen von andern Orten bekannt werden. Wir können des beschränkten Raums wegen hier nur die Vergleichung der Elemente mit den hiesigen Beobachtungen beifügen:

\begin{center}
%
\end{center}

\Needspace{11\baselineskip}
Dieser Comet zeichnet sich durch seine grosse Annäherung an die Sonne vor andern aus, und musste daher um die Zeit des Perihelium eine sehr grosse Lichtstärke erreichen. Das Licht des Cometen als erborgtes Sonnenlicht betrachtet, gab Hrn. \textsc{von Staudts} Rechnung die Lichtstärke:

\begin{center}
%
\end{center}

Die Zahlen vom 18. März an gelten für die Culminationszeit in Göttingen. In den ersten Tagen
des März konnte der Comet sehr bequem mit blossen Augen gesehen werden und glich an Helligkeit
fast einem Sterne 3ter Grösse. Es war daher allerdings die grösste Hoffnung, dass der Comet zur Zeit
seiner grössten Helligkeit mit lichtstarken Instrumenten trotz seiner nahen Stellung bei der Sonne, bei
Tage im Meridian würde beobachtet werden können. Auf der hiesigen Sternwarte erlaubte inzwischen
der bedeckte Himmel vom 19. bis 23. März keinen Versuch; am 18. und 24. hingegen, wo um die Cul-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{444}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 439}}\par\nobreak\medskip
\noindent minationszeit des Cometen der Himmel klar war, konnte keine Spur des Cometen bemerkt werden, obgleich dessen Ort genau voraus berechnet war. Nach den Nachrichten, welche Hr. Hofr. \textsc{Gauss} von
verschiedenen andern Sternwarten erhalten hat, sind daselbst die Nachsuchungen um die Zeit der grössten Helligkeit des Cometen gleichfalls durch ungünstige Witterung vereitelt worden.

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-444-part-lower}{}
\begin{center}
{\large GAUSS AN BODE.}
\end{center}
\begin{center}
\parbox{.72\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisches Jahrbuch für 1825. Seite 103..105. Berlin 1821.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{flushright}
Göttingen, den 26. Dec. 1821.
\end{flushright}

Sie werden mich wegen meines so langen Stillschweigens entschuldigt halten, wenn ich Ihnen
sage, dass ich den grössten Theil des Jahres von hier abwesend gewesen bin und selbst noch im Spätherbst eine Reise nach Altona zur Empfangnahme des \textsc{Ramsden}schen Zenithsectors gemacht habe, von
wo ich erst vor kurzem hieher zurückgekommen bin.

Bei meiner Triangulation, wo ich bisher an fünf Dreieckspunkten die Winkel gemessen habe,
habe ich die Dreiecke so gross wie möglich zu machen gesucht. Ueber das neue, von mir zu diesem
Behuf angewandte Hülfsmittel, den \emph{Heliotrop}, und die ersten damit gemachten, ins Grosse gehenden
Versuche, werden Sie die Nachricht in Nr. 126. der hiesigen gelehrten Anzeigen [B.\,IV.\,d.\,W.] gelesen
haben. Seit der Zeit habe ich davon beständig Gebrauch gemacht, nicht allein als Zielpunkt beim Winkelmessen, sondern auch mit nicht weniger glücklichem Erfolg zu telegraphischen Signalisirungen. Die
gewaltige Wirkung des reflectirten Sonnenlichts von einem Spiegel von 2 Zoll Breite und $1\tfrac{1}{4}$ Zoll Höhe,
welches in Entfernungen von 5, 6, $7\tfrac{1}{2}$, ja einmal von $9\tfrac{1}{3}$ geographischen Meilen mit \emph{blossen Augen} gesehen wurde, pflegt diejenigen, die sie zum ersten male erfahren, und nicht durch theoretische Berechnung darauf vorbereitet sind, gewöhnlich in Erstaunen zu setzen. Bei einem nur einigermassen günstigen Zustande der Luft giebt es jetzt für die Grösse der Dreiecksseiten keine Grenzen mehr, als die
die Krümmung der Erde setzt, zumal wenn man, wie ich es bei zwei neu angefertigten Heliotropen von
ganz verschiedener Construction gethan habe, den Spiegeln noch etwas grössere Dimensionen giebt.

Die erwähnten Beschäftigungen haben mich bis jetzt gehindert, die Berechnung einer Ephemeride
für die nächste Erscheinung der Pallas zu besorgen und die früheren von mir hier gemachten Beobachtungen für Ihr Jahrbuch in Ordnung zu bringen. Nur meine Beobachtungen des Cometen von
diesem Jahre kann ich Ihnen jetzt hier beifügen.

\Needspace{15\baselineskip}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|rrr|rrr|rrr}
1821 & \multicolumn{3}{c|}{\begin{tabular}{c}Mittlere Zeit\\ in Göttingen\end{tabular}} & \multicolumn{3}{c|}{Gerade Aufsteigung} & \multicolumn{3}{c}{Nordliche Abweichung} \\
\hline
Jan. 30 & 7\textsuperscript{u} & 34\textsuperscript{m} & 42\textsuperscript{s} & $359^{\circ}$ & $27^{\prime}$ & $7^{\prime\prime}$ & $16^{\circ}$ & $4^{\prime}$ & $36^{\prime\prime}$ \\
Febr. 3 & 7 & 3 & 56 & 359 & 3 & 54 & 15 & 46 & 3 \\
 7 & 6 & 42 & 38 & 358 & 45 & 5 & 15 & 29 & 49 \\
 9 & 6 & 42 & 30 & 358 & 36 & 24 & 15 & 21 & 22 \\
 10 & 6 & 52 & 27 & 358 & 32 & 19 & 16 & 17 & 50 \\
 11 & 7 & 12 & 0 & 358 & 28 & 27 & 15 & 14 & 26 \\
März 1 & 7 & 18 & 7 & 357 & 13 & 34 & 14 & 8 & 37 \\
 5 & 7 & 5 & 28 & 356 & 54 & 11 & 13 & 43 & 5 \\
\end{tabular}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{445}%
\makebox[12mm][l]{{\large\bfseries 440}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\Needspace{18\baselineskip}
Die parabolischen Elemente, velche Hr. von \textsc{Staudt} hiernach berechnet hat, sind folgende:

\begin{center}
\small

\end{center}

Herr von \textsc{Staudt} hat diese Elemente nicht blos mit meinen Beobachtungen, sondern auch mit allen andern damals bekannt gewordenen verglichen; die Resultate dieser Vergleichung lege ich hier für Ihr Jahrbuch von seiner eigenen Hand bei, da die Zeit zu kurz ist, sie abzuschreiben.

\Needspace{34\baselineskip}
\begin{center}
%
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{446}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MONDSBEOBACHTUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 441}}\par\nobreak\medskip
\begin{center}
{\large MONDSBEOBACHTUNGEN.}
\end{center}
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band I. Nr. 7. Seite 105. 1822 Februar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Die mir für die nächsten Lunationen zur Vergleichung mit dem Monde von Herrn Professor \textsc{Encke} übersandten Sterne theile ich hier mit. Von den vorigen habe ich von Herrn Hofrath und Ritter \textsc{Gauss} folgende Beobachtungen aus Göttingen erhalten.

\begin{center}
\begin{tabular}{l|l|l|l}
1822 Januar 2 & Piazzi I. 243 & $-12^{\mathrm{m}}\;35^{\mathrm{s}}13$ & 7 Fäden \\
 & 73 Mayer & $-8\quad32.26$ & 6 \\
 & Piazzi II. 12 & $-3\quad30.69$ & 7 \\
 & Mond & & 7 \\
Januar 3 & $\varepsilon$ Arietis & $-18\quad4.28$ & 7 \\
 & 52 Arietis & $-12\quad5.90$ & 4 \\
 & $\zeta$ Arietis & $-2\quad26.01$ & 7 \\
 & Mond & & 5 \\
\end{tabular}
\end{center}

\begin{flushright}
\textsc{Schumacher}.
\end{flushright}

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-446-part-lower}{}
\begin{center}
{\large MONDSBEOBACHTUNGEN.}
\end{center}
\begin{center}
\parbox{.76\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band 1. Nr. 12. Seite 189. 1822 April.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Von Herrn Hofrath und Ritter \textsc{Gauss} habe ich folgende AR. Differenzen des Mondes mit den bestimmten Sternen auf der Göttinger Sternwarte beobachtet erhalten.

\begin{center}
\begin{tabular}{l|l|l|l}
1822 März 1 & Mond 1 R & & 7 Fäden \\
 & PV, 287 & $+9^{\mathrm{m}}\;54^{\mathrm{s}}73$ & 7 \\
 & V, 303 & $+12\quad55.11$ & 7 \\
 & V, 319 & $+15\quad23.77$ & 7 \\
März 3 & 309 Mayer & $-13\quad3.60$ & 7 \\
 & Mond & & 7 \\
 & $\mu$ Cancri & $+9\quad55.94$ & 6 \\
März 4 & 351 Mayer & $-15\quad25.29$ & 7 \\
 & 44 Cancri & $-9\quad58.83$ & 7 \\
 & $\delta$ Cancri & $-8\quad25.67$ & 7 \\
 & 371 Mayer & $-2\quad24\;57$ & 7 \\
 & Mond & & 7 \\
\end{tabular}
\end{center}

Zu den Beobachtungen des Herrn Capitain v. \textsc{Caroc} in Copenhagen auf der Sternwarte der Gradmessung auf Holkens Bastion ist noch zu fügen

\begin{center}
\begin{tabular}{l|l|l|l}
März 9 & Mond 2 R & & 3 Fäden \\
 & 56 Virginis & $+20^{\mathrm{m}}\;17^{\mathrm{s}}91$ & 5 \\
 & XIII, 56 & $+25\quad59.83$ & 5 \\
\end{tabular}
\end{center}

\begin{flushright}
\textsc{Schumacher}.
\end{flushright}
\GaussVIGathering{VI.}{86}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{447}%
\makebox[12mm][l]{{\large\bfseries 442}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
{\large COMET.}
\end{center}
\begin{center}
\parbox{.76\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 26. Seite 249..251. 1823 Febr. 15.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Ein Schreiben des Herrn \textsc{Rümker} aus Paramatta in New South Wales an Herrn Hofr. \textsc{Gauss} vom
August 1822 enthält ausser vielen andern daselbst angestellten astronomischen Beobachtungen,
deren Bekanntmachung für einen andern Ort aufgespart wird, auch die Beobachtungen des
\textsc{Encke}schen Cometen, welche Hr. \textsc{Rümker} im Juni v.\,J. angestellt hat. Bekanntlich war die
Hoffnung, dass dieser Comet bei seiner im Jahr 1822 erfolgten Wiederkehr zur Sonne in Europa
observirt werden könnte, sehr schwach, und in der That sind auch alle Bemühungen europäischer
Astronomen, ihn zu sehen, ganz fruchtlos gewesen. Dagegen rechnete man darauf, dass er den
Beobachtern in der südlichen Hemisphäre nicht entgehen würde: allein, da man bereits Nachricht
hat, dass die Nachforschungen der englischen Astronomen auf dem Vorgebirge der guten Hoffnung
\emph{nicht gelungen} sind, so sah man um so sehnlicher den Nachrichten aus Neuholland entgegen,
und wir freuen uns daher um so mehr, in unsern Blättern, die im 83. Stück von 1819 [S.~420 d.~B.]
die erste Nachricht von Hrn. \textsc{Encke}'s so höchst merkwürdiger Entdeckung gegeben haben, nun die
durch unsern geschickten Landsmann gewonnene Bestätigung derselben mittheilen zu können.
Folgendes sind die \emph{sämmtlichen} Beobachtungen, die Herr \textsc{Rümker} gemacht hat, da nach dem
23. Juni der Mondschein hinderlich, und nach dem Vollmonde der Comet zu lichtschwach war, um
noch ferner beobachtet werden zu können.

\Needspace{23\baselineskip}
\begin{center}
Beobachtungen des \textsc{Encke}schen Cometen in \emph{Paramatta}.
\end{center}

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|ccc|ccc|ccc}
\multicolumn{1}{c|}{1822} & \multicolumn{3}{c|}{Sternzeit} & \multicolumn{3}{c|}{Mittlere AR.} & \multicolumn{3}{c}{Mittlere Declination} \\
\hline
Juni 2 & $10^{\mathrm{u}}$ & $39^{\mathrm{m}}$ & $25^{\mathrm{s}}$ & $92^{\circ}$ & $43^{\prime}$ & $51^{\prime\prime}3$ & $17^{\circ}$ & $39^{\prime}$ & $46^{\prime\prime}3$ Nordl. \\
3 & 11 & --- & --- & 93 & 46 & 20.7 & 16 & 53 & 7.5 \\
4 & 11 & 3 & 0 & 94 & 46 & 0.0 & 16 & 4 & 36.7 \\
6 & 11 & 7 & 38 & 96 & 42 & 11.6 & 14 & 22 & 42.0 \\
7 & 11 & 3 & 10 & 97 & 38 & 15 & 13 & 26 & 5 \\
8 & 11 & 17 & 25 & 98 & 33 & 47.7 & 12 & 31 & 18.6 \\
10 & 11 & 20 & 0 & 100 & 24 & 43.8 & 10 & 29 & 49.5 \\
11 & 11 & 24 & 39 & 101 & 19 & 44.5 & 9 & 26 & 4.6 \\
12 & 11 & 40 & 0 & 102 & 17 & 52 & 8 & 18 & 30 \\
13 & 11 & 42 & 4 & 103 & 15 & 2 & 7 & 6 & 30 \\
14 & 11 & 55 & 0 & 104 & 15 & 40 & 5 & 52 & 27 \\
15 & 11 & 40 & 48 & 105 & 17 & 0.5 & 4 & 33 & 40 \\
19 & 12 & 13 & 38 & 109 & 54 & 36.4 & 1 & 29 & 43.7 Südl. \\
20 & 12 & 16 & 53 & 111 & 14 & 26.9 & 3 & 14 & 29.1 \\
22 & 13 & 18 & 46 & 114 & 12 & 20.5 & 7 & 8 & --- \\
23 & 12 & 53 & 55 & 115 & 47 & 41.7 & 9 & 9 & 48.4 \\
\end{tabular}
\end{center}

Ob der Zusatz \emph{mittlere} Rectascension und Declination auf ein Mittel mehrerer
Beobachtungen, oder auf eine Befreiung von der Nutation Bezug haben soll, wird nicht bemerkt.
Zur Vergleichung sind Sterne aus \textsc{Piazzi}'s Catalog und aus der \emph{Histoire Céleste} gebraucht,
worüber Hr. \textsc{Rümker} das nähere mit erster Gelegenheit nachzuliefern verspricht.

Die Polhöhe der Sternwarte in Paramatta findet Herr \textsc{Rümker} aus den beiden Solstitien von
December 1821 und von Juni 1822

\[
33^{\circ}\,48^{\prime}\,41^{\prime\prime}97
\]

Aus einer Bedeckung von $\alpha$ Scorpii, am 10. April 1822, wo\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{448}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MONDSTERN.\par}%
\makebox[12mm][r]{{\large\bfseries 443}}\par\nobreak\medskip
\begin{center}
\small
\begin{tabular}{l l}
der Eintritt \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $18^{\mathrm{u}}\;35^{\mathrm{m}}\;47^{\mathrm{s}}4$ Mittlere Zeit \\
der Austritt \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $19\quad14\quad27.9$
\end{tabular}
\end{center}

\noindent beobachtet wurde, findet Hr. \textsc{Rümker}, die Mondsörter aus dem Nautical Almanac entlehnend, die Länge von Paris
\begin{center}
\begin{tabular}{l l}
10 St. $3^{\mathrm{m}}\;56^{\mathrm{s}}3$ & aus dem Eintritt \\
$10\quad4\quad7.3$ & aus dem Austritt.
\end{tabular}
\end{center}

\par\bigskip
\Needspace{11\baselineskip}
\hypertarget{native-448-mondsterne}{}
\begin{center}
{\large MONDSTERNE.}
\end{center}

\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band II. Nr. 26. Seite 17..20. 1823 Februar.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}
Berechnung der Meridiandifferenz zweier Orte aus correspondirenden Mondsculminationen.\\
Von Herrn Professor \textsc{Nicolai}, Director der Sternwarte in Mannheim [an \textsc{Schumacher.}].
\end{center}

Ihrer gütigen Aufforderung, Ihnen die Art mitzutheilen, wie ich aus den correspondirenden
Mondsculminationen die Meridiandifferenz berechne, will ich heute durch diese Zeilen
nachzukommen suchen.

Diese Methode beruht, wie bekannt, darauf, dass an zwei Orten der wahre
Rectascensions-Unterschied des einen Mondsrandes und einiger vorher verabredeter Fixsterne
beobachtet wird. Es sei der Unterschied der wahren geraden Aufsteigung des Mondsrandes und
eines Fixsterns (positiv angenommen, wenn die Rectascension des Monds grösser ist als die des
Sterns) an dem westlichen Beobachtungsorte $=t$ an dem östlichen $=\tau$, so wird $t-\tau$ der
wahre Rectascensions-Unterschied des Mondsrandes für die zwischen beiden Beobachtungen
verflossene Zeit sein. Sind mehrere Fixsterne an beiden Orten verglichen worden, so wird man
aus den verschiedenen $t-\tau$ das arithmetische Mittel nehmen in so fern sie an beiden Orten
mit gleicher Genauigkeit beobachtet worden sind. Wie man zu verfahren hat, wenn dieses
rücksichtlich der Zahl der beobachteten Fäden nicht der Fall ist, werden wir weiter unten
sehen. --- Offenbar kommt es nun aber darauf an, den wahren Rectascensions-Unterschied des
\emph{Mittelpunkts} des Mondes zu haben, welcher von dem vorhin erhaltenen um etwas
verschieden sein wird, indem der Halbmesser des Mondes in AR. in der Zwischenzeit der
Beobachtungen sich ändert, theils durch die Aenderung des wahren Mondshalbmessers selbst,
theils durch die Aenderung der Declination des Mondes. Bezeichnet man für die Culminationszeit
des Mondes an dem westlichen Beobachtungsorte den \emph{wahren} (vom Mittelpunkt der Erde aus
gesehenen) Halbmesser desselben mit $r$, seine wahre Declination mit $d$, und für die
Culminationszeit an dem östlichen Orte eben diese Grösse mit $\rho$ und $\delta$, so wird

\[
t-\tau \mp \tfrac{1}{15}\left(\frac{r}{\cos d}-\frac{\rho}{\cos\delta}\right) = \Delta
\]
\noindent der wahre Rectascensionsunterschied des Mondsmittelpunkts für die beiden
Beobachtungsmomente sein. Das untere Zeichen in diesem Ausdrucke gilt, wenn der westliche
oder erste, das obere, wenn der östliche oder zweite Mondsrand beobachtet ist. In allen den
Fällen, wo die Meridiandifferenz der beiden Beobachtungsorte nicht sehr gross ist, wird man
diese Correction ganz vernachlässigen können; auch\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{449}%
\makebox[12mm][l]{{\large\bfseries 444}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MONDSTERN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent sieht man leicht, dass man die absoluten Werthe von $r$ und $d$ nicht in grosser Schärfe zu
kennen braucht, da es hier nur auf die \emph{Aenderung} dieser Grössen in der Zwischenzeit der
Beobachtungen ankommt.

Um aus $\Delta$ den Meridianunterschied der beiden Beobachtungsorte zu erhalten, bedürfen wir
nur eines einzigen Elementes, nemlich der stündlichen Bewegung des Mondes in AR. Bezeichnet
man diese durch $h$, die Meridiandifferenz in Zeit durch $x$, so ist

\[
x = \left(\frac{1}{h}\,m\cdot 15\cdot 3600 - 1\right)\Delta = n\Delta
\]
\noindent wenn man den Factor $\frac{1}{h}m\cdot15\cdot3600-1=n$ setzt. In diesem Ausdrucke hängt der
Factor $m$ von derjenigen Zeitart ab, für welche $h$ berechnet ist. Bedeutet nemlich $h$ die
Bewegung für eine Sternzeitstunde, so ist $m=1$; ist $h$ die Bewegung für eine mittlere
Sonnenstunde, so bezeichnet $m$ das Verhältniss des mittleren Sonnentages zum Sterntage, oder
ist $=1.00274$; ist endlich $h$ die Bewegung für eine wahre Sonnenstunde, so bedeutet $m$ das
jedesmalige Verhältniss des wahren Sonnentages zum Sterntage. --- Was nun die Berechnung der
stündlichen Bewegung $h$ betrifft, so ist hier zu bemerken, dass es nicht vortheilhaft sein
würde, wenn man sie aus den Mondstafeln durch unmittelbare Berechnung zweier Mondsörter,
welche nur eine Stunde von einander abstehen, herleiten wollte. Denn obgleich die Mondstafeln
auf Zehntheile von Secunden berechnet sind, so kann man doch, wegen der grossen Anzahl der zu
summirenden Gleichungen, einen aus ihnen berechneten Mondsort nie bis auf eine Secunde
verbürgen, und es ist demnach klar, dass die auf diese Art berechnete stündliche Bewegung
öfters merklich fehlerhaft erhalten werden würde. Weit sicherer, und in der That mit grosser
Schärfe, verfährt man daher, wenn man mehrere Mondsörter in \emph{beträchtlichen}
Zwischenräumen, z.\,B. von 12 zu 12 Stunden, berechnet, und aus diesen, vermittelst einer
\emph{scharfen Interpolation}, die stündliche Bewegung ableitet, wodurch sich die bei den
einzelnen Oertern noch statt findenden kleinen Fehler gleichmässig vertheilen werden. Zu
dieser Operation kann man sich nun ohne Bedenken der in den Ephemeriden von 12 zu 12 Stunden
berechneten Mondsörter bedienen. --- Bei der \emph{Veränderlichkeit} der stündlichen Bewegung
selbst, ist nun noch zu berücksichtigen, dass man das zu der Bestimmung der Meridiandifferenz
anzuwendende $h$ \emph{für das Mittel der beiden auf einerlei Meridian reducirten
Beobachtungszeiten} berechne. Es sei $A$ die gerade Aufsteigung des Mondes für die Stunde
$\theta$ unter einem gewissen Meridian, $A^{\prime}$ dieselbe für die Stunde $\theta+1$ unter dem
nemlichen Meridian, so wird $A^{\prime}-A$ oder $h$ die stündliche Bewegung des Mondes in
Rectascension für die Zeit $\theta+30^{\rm m}$ sein. Man wird also für den Meridian der Tafeln
oder Ephemeriden mehrere auf einander folgende stündliche Bewegungen berechnen, die beiden
Beobachtungszeiten vermittelst des beiläufig bekannten Meridianunterschiedes auf diesen
Meridian der Tafeln oder Ephemeriden reduciren, und für das Mittel der letztern aus jenen das
anzuwendende $h$ durch Interpolation erhalten.

Da die Vergleichungssterne sowohl als der Mond nicht an jedem Abend und von jedem Beobachter
immer an allen Fäden des Mittagsfernrohres beobachtet werden können, so ist klar, dass nicht
allen Resultaten eine gleiche Genauigkeit beigemessen werden kann, welche daher mit zu
berücksichtigen ist. Die Ausdrücke für die relative Genauigkeit der einzelnen Resultate wurden
mir früher schon von Herrn Hofrath \textsc{Gauss} gütigst mitgetheilt; sie ergeben sich leicht aus der
Methode der kleinsten Quadrate. Es sei der Mond an einem Orte an $l$, am andern an $l^{\prime}$ ferner
seien die verschiedenen Sterne an einem Orte an $a, b, c$ etc. am andern an $a^{\prime}, b^{\prime}, c^{\prime}$ etc.
Fäden beobachtet. Man setze

\[
\frac{l\,l^{\prime}}{l+l^{\prime}}=\lambda,\qquad \frac{a\,a^{\prime}}{a+a^{\prime}}=\alpha,\qquad \frac{b\,b^{\prime}}{b+b^{\prime}}=\varbeta,\qquad \frac{c\,c^{\prime}}{c+c^{\prime}}=\gamma,
\]
\noindent etc. Nun hat man das Mittel der Resultate aus den einzelnen Vergleichungssternen so zu nehmen,
dass man ihnen resp. das Gewicht (Quadrat der Genauigkeit) $\alpha, \varbeta, \gamma$ etc.
beilegt; das so erhaltene Resultat\par
\clearpage
\endgroup
\fancyhead[L]{\small MONDSTERNE.}
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{450}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MONDSTERNE.\enspace FADENINTERVALLE.\par}%
\makebox[12mm][r]{{\large\bfseries 445}}\par\nobreak\medskip
\noindent für $t-\tau$ oder für $\Delta$ hat alsdann das Gewicht $\dfrac{\sigma\lambda}{\sigma+\lambda}$, wenn man
$\alpha+\varbeta+\gamma+\text{etc.}=\sigma$ setzt. Bezeichnet man nun den Coëfficienten, womit $\Delta$
multiplicirt wird, um die Meridiandifferenz zu erhalten, wie oben, mit $n$, so ist das Gewicht des
Resultates für diese letztere $=\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}$, und das Gewicht des
Resultates aus allen Bestimmungen $=\Sigma\cdot\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}$, oder der
wahrscheinliche Fehler des Endresultates, wenn man den wahrscheinlichen Fehler eines
Fadenantrittes $=\varepsilon$ setzt, ist

\[
=\frac{\varepsilon}{\BareRoot{\Sigma\,\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}}}
\]

Wie man sieht, ist bei dieser Berechnung des wahrscheinlichen Fehlers vorausgesetzt, dass man allen
beobachteten Antritten gleiche Zuverlässigkeit beilegt, ohne weder Mond noch Sterne, noch die
verschiedenen Declinationen, noch die Beobachter zu unterscheiden. Es würde keine Schwierigkeit
haben, auf alle diese Umstände Rücksicht zu nehmen, wenn man die betreffenden Coëfficienten kennte.
Doch möchte alles dieses wol unerheblich sein. Was die verschiedenen Declinationen anbelangt, so
kann man ohne Bedenken alle im Zodiacus des Mondes beobachtete Antritte als gleich genau betrachten,
zumal, da die jedesmaligen Nebenumstände der Beobachtung, den Zustand der Luft, der tiefere oder
höhere Stand des Mondes und der Sterne u.\,s.\,w., hier weit mehr auf die Genauigkeit der Antritte
influiren werden, als die grösseren oder kleineren Declinationen. Uebrigens wird es zweckmässig sein,
für $s$ einen \emph{mittleren} Werth aus allen im Zodiacus des Mondes beobachteten Antritten in
obiger Endformel zum Grunde zu legen.

\begin{center}
{\small ---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---}
\end{center}

Diese ganze Rechnung ist, wie Sie sehen, äusserst einfach, und auch, seitdem uns die Conn.\ de Tems
die Mühe der eignen Berechnung der Mondsrectascensionen erspart, sehr bequem und kurz. ---
Schliesslich bemerke ich noch, dass der Werth von $x+\Delta$ in \emph{vollkommener Strenge} aus
$\Delta$ eigentlich durch eine Reihe erhalten wird, die nach den ungeraden Potenzen von $\Delta$
fortläuft, und von welcher $\dfrac{1}{h}m\cdot15\cdot3600\Delta$ ($h$ für das Mittel der beiden
Beobachtungszeiten genommen) das erste Glied ist; indess ist das zweite von $\Delta^3$ abhängige
Glied schon so gering, dass es erst bei einer Meridiandifferenz von zwei bis dritthalb Stunden etwa
$0^{\mathrm{s}}1$ beträgt. 
Bei einem \emph{sehr grossen} Längenunterschiede würde ich aber ein \emph{indirectes} Verfahren
vorziehen, nemlich mit einer \emph{supponirten} Meridiandifferenz den ihr entsprechenden Unterschied
der Mondsrectascensionen berechnen, diesen berechneten mit dem wirklich beobachteten vergleichen, und
aus der Abweichung beider von einander, mittelst der stündlichen Bewegung, die an jene supponirte
Meridiandifferenz noch anzubringende Correction bestimmen.

\begin{flushright}
\textsc{Nicolai.}
\end{flushright}

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-450-fadenintervalle}{}
\begin{center}
{\large FADENINTERVALLE.}
\end{center}

\begin{center}\parbox{.86\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band II. Nr. 43. Seite 371\,..\,376. 1823 November.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\begin{center}
Neue Methode, die gegenseitigen Abstände der Fäden in Meridian-Fernröhren zu bestimmen.
\end{center}

Die Bestimmungsart der Fadenintervalle in Meridian-Fernröhren, welche ausschliesslich im Gebrauch zu
sein scheint, nemlich aus beobachteten Durchgängen des Nordsterns, oder anderer dem Pole
\par
\fancypagestyle{gaussVIGathering87}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{87}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering87}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{451}%
\makebox[12mm][l]{{\large\bfseries 446}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries FADENINTERVALLE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent naher Sterne von bekannter Declination, vereinigt zwar Bequemlichkeit und grosse Schärfe, in so fern
sie unter günstigen Umständen ausgeübt werden kann. In den Jahreszeiten, wo ungünstiges Wetter
herrschend zu sein pflegt, muss man oft lange warten und manchen vergeblichen Versuch machen, bis
man nur Einen vollständigen Durchgang beobachten kann, und wenn die Gestirne, wie es so häufig der
Fall ist, nicht ganz ruhig, sondern mit starkem Zittern durch das Gesichtsfeld gehen, ist auch das
Verfahren nur einer viel geringern Genauigkeit fähig. Diese Rücksichten würden indessen viel von
ihrer Wichtigkeit verlieren, wenn man immer die definitive Bestimmung der Intervalle bis auf die Zeit
verschieben dürfte, wo die Umstände zur Anwendung jener Methode ganz vorzüglich günstig sind. Allein
theils wünscht man doch gern, die Reductionen, wozu die Kenntniss der Fadenintervalle nöthig ist, früh
machen zu können, theils kann auch das Aufschieben gefährlich werden, da besonders ein Netz von
zarten Spinnenfäden so leicht beschädigt werden kann. Ich selbst bin zuweilen in den Fall gekommen,
wegen Schlaffwerdens oder zufälligen Zerreissens eines Fadens das Netz in kurzen Fristen wiederholt
erneuern zu müssen, selbst ehe auch nur ein einziger vollständiger Durchgang des Nordsterns bei
günstiger Luft beobachtet werden konnte. Auf die Identität der Distanzen, auch wenn die neuen Fäden
in dieselben vorgerissenen Einschnitte gelegt werden, ist durchaus nicht zu rechnen, wie mich die
Erfahrung öfters gelehrt hat. Diese Gründe haben mich veranlasst, auf ein neues Mittel zur Bestimmung
der Fadenintervalle zu denken, welches neben dem gewöhnlichen, und bei ungünstigen Umständen anstatt
desselben mit Vortheil angewandt werden könnte. Dasjenige, womit ich vor kurzem eine Probe angestellt
habe, scheint dem Zwecke zu entsprechen.

So wie alle Lichtstrahlen, die unter sich parallel das Objectiv treffen, sich in Einem Punkte in der
Ebene, in welcher das Netz sich befinden soll, vereinigen, so werden umgekehrt alle Strahlen, welche
in entgegengesetzter Richtung von Einem Punkte dieser Ebene ausgehen und das Objectiv treffen, nach
dem Durchgange durch dasselbe parallel; die von verschiedenen Punkten ausgegangenen hingegen
bekommen nach dem Durchgange durch das Objectiv genau dieselben Neigungen gegen einander, die der
Entfernung jener Punkte von einander, wie sie beim Gebrauch des Instruments in der Form eines
Winkels anzusetzen ist, gleich ist. Wenn also die Ocularseite des Fernrohrs gegen den Himmel oder
sonst gegen eine helle Fläche gekehrt ist, so würde ein weitsichtiges Auge durch das Objectiv das
Fadennetz deutlich und in gehöriger Distanz (so wie eben erwähnt ist verstanden) sehen, wenn es für
so zarte Gegenstände Empfindlichkeit genug hätte: allein was dem blossen Auge unmöglich ist, wird
möglich beim Gebrauch eines zweiten Fernrohrs, wobei das Ocular eben so gestellt ist, wie es das Auge
bei sehr entfernten Gegenständen erfordert: in der That sieht man so die im Brennpunkte eines
\textsc{Frauenhofer}schen Objectivs eingezogenen Fäden mit der grössten Deutlichkeit und Reinheit. 
Auf diese Art lassen sich nun auch die Distanzen der Fäden mit grosser Präcision messen. Ich bediente
mich dazu desselben 12zolligen Theodolithen von \textsc{Ertel}, womit ich die Winkel bei der
Gradmessung beobachtet habe, und dessen eignes Netz aus einem horizontalen und zwei parallelen eine
halbe Minute von einander entfernten Fäden besteht. Bei einem neuen Ocular, welches \textsc{Repsold}
dazu verfertigt hat, sind diese Fäden von einer erstaunlichen Feinheit, und es giebt eine sehr nette
Messung, wenn man die Fäden des Meridianinstruments, durch beide Objective gesehen, mitten zwischen
jene Parallelfäden fasst.

Dass man bei dieser Operation das Ocular des Meridianfernrohrs ganz wegnehmen, oder wenigstens nur
eins mit schwächerer Vergrösserung vorsetzen muss, durch welches die Fäden, deren Intervalle gemessen
werden sollen, zugleich sichtbar sind, versteht sich von selbst.

Die Entfernung, in welcher der Theodolith von dem Objective steht, ist zwar gleichgültig; man wird
sie aber lieber nicht zu gross nehmen, um nicht einige Strahlen zu nahe am Rande des Objectivs oder
gar nur durch halbes Licht zu erhalten.

\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{452}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries FADENINTERVALLE.\par}%
\makebox[12mm][r]{{\large\bfseries 447}}\par\nobreak\medskip
Da der Theodolith, in so fern er gehörig nivellirt ist, nicht die wirklichen, sondern die auf den
Horizont projicirten Winkel gibt, so müssen die unmittelbar gemessenen Werthe noch auf die wahren
Winkel reducirt werden. Bei so kleinen Distanzen, wie an meinen Meridianinstrumenten, ist zu diesem
Zweck die blosse Multiplication mit dem Cosinus des Neigungswinkels hinlänglich. Ist von einem
Meridiankreise die Rede, so gibt dieser denselben schon mit grösster Schärfe. Bei einem blossen
Mittagsfernrohr, welches die Neigung höchstens auf eine Minute genau angibt, kann man sie eben so
gut von dem kleinen Höhenkreise des Theodolithen entlehnen, und wird dann wohl thun, eine zu grosse
Neigung zu vermeiden.

Die folgenden Messungen sind nur als ein erster Probeversuch zu betrachten; es sind dabei noch
keinesweges alle Vorsichtsregeln angewandt, welche zu beobachten rathsam sein wird. Der Theodolith
stand mit dem hölzernen Stativ bloss auf dem bretternen Fauxplancher zwischen den Pfeilern der
Meridianinstrumente nicht unabhängig vom Stuhl des Beobachters, dessen Stellung bei der
beträchtlichen Neigung etwas genirt war, und das Licht war zum Ablesen nicht besonders günstig.
Bei Vermeidung dieser Inconvenienzen wird man daher eher eine noch bessere Uebereinstimmung zu
erwarten befugt sein. Jede Zahl ist allemal das Resultat einer 10maligen Repetition. 

\emph{Distanzen des mittelsten Fadens im Fernrohre des \textup{\textsc{Reichenbach}}schen Meridiankreises,
von den 6 übrigen.}

\begin{center}
1823 Oct.\ 23. \quad Neigung $=23^{\circ}\,58^{\prime}\,52^{\prime\prime}$

\begingroup\GaussNewcommand{\arraystretch}{1.1}

\endgroup
\end{center}

Die Fadenintervalle wurden auch aus drei beobachteten Durchgängen des Nordsterns berechnet, wovon
jedoch nur der eine vollständig hatte beobachtet werden können. Der Zustand der Luft war dabei
weder besonders günstig noch besonders ungünstig; die beiden ersten Durchgänge waren untere bei
Tage, der dritte ein oberer bei Nacht.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}

Wenn man auf die mit dem Theodolithen gemachten Bestimmungen die in meiner Theoria
Combinationis Observationum entwickelten Grundsätze anwendet, so findet sich der mittlere Fehler
eines Fadenintervalls aus 10 Repetitionen $= 0^{\prime\prime}67$; die Anwendung auf die
Nordstern-Durchgänge hingegen gibt den mittlern Fehler aus Einem Durchgange $= 1^{\prime\prime}38$, wonach
folglich die erstere Bestimmung eine doppelt so grosse Genauigkeit oder das vierfache Gewicht haben
würde. Inzwischen ist die Anzahl der\par
\clearpage
\noindent\SourceLeaf{453}%
\makebox[12mm][l]{{\large\bfseries 448}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries FADENINTERVALLE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent beiderseitigen Messungen zu gering, um den mittlern Fehler mit grosser Zuverlässigkeit daraus
schliessen zu können, und in Beziehung auf den Nordstern gilt er ohnehin nur für einen ähnlichen
Luftzustand, da er bei vorzüglich schöner Luft bedeutend kleiner ausfallen würde. Im Allgemeinen aber
bestätigt sich dadurch wenigstens die Brauchbarkeit des neuen Verfahrens hinlänglich.

Eine andere nicht weniger interessante Anwendung kann man von den obigen Grundsätzen auf die
Bestimmung der Vergrösserung der Fernröhre machen, die ich jedoch hier nur kurz andeute. Insofern das
Ocular für ein weitsichtiges Auge gestellt ist, erscheinen die Gegenstände durch das Fernrohr von
hinten eben so viel verkleinert, wie dasselbe beim gewöhnlichen Gebrauche vergrössert, und zwar in
grosser Deutlichkeit, so dass sie eine Wiedervergrösserung durch ein zweites Fernrohr vollkommen
vertragen. Man kann also den Winkel zwischen zwei so betrachteten Objecten mit dem Theodolithen durch
Repetition messen, und mit dem Winkel zwischen den Richtungen von der Mitte des Oculars nach den
Objecten selbst vergleichen. Die Objecte brauchen gar nicht sehr entfernt zu sein, allenfalls, bei
etwas starker Vergrösserung, nur wenige Fuss; grösserer Schärfe wegen wird man aber, wenn die Winkel
am Ocular etwas beträchtlich sind, darauf gehörig Rücksicht zu nehmen haben, dass nicht die Winkel
selbst den Vergrösserungen proportional sind, sondern genauer, die Tangenten ihrer Neigungen gegen
die optische Axe. Man wählt also am bequemsten die Objecte so, dass zwischen den Richtungen von der
Mitte des Oculars nach denselben die Richtung der optischen Axe sehr nahe in die Mitte fällt, und
vergleicht die Tangente des halben Winkels am Ocular mit der Tangente des halben Winkels, der aus der
Beobachtung mit dem Theodolithen nach gehöriger Reduction auf den wahren Werth hervorgeht. Anstatt des
Theodolithen kann man sich auch des Heliometers bedienen, der unmittelbar den wahren Werth angibt. 
Dieses Verfahren ist einer ungleich grössern Schärfe fähig, als die andern, welche man sonst zu
gleichem Zwecke angewandt hat.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-453-sternbedeckung}{}
\begin{center}
{\large STERNBEDECKUNG.}
\end{center}

\GaussVICitation{.87}{Astronomische Nachrichten. Band III. Nr. 50. Seite 22. 1824 Februar.}

\begin{center}
Bedeckung der Plejaden am 29. August 1820.
\end{center}

Dieselbe Bedeckung ist in Göttingen, Bremen, Altona, Hamburg, Berlin, Wien und Modena beobachtet.

\begin{center}
Göttingen (in einem Briefe von \textsc{Gauss} [an \textsc{Bessel}] gefälligst mitgetheilt).

\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{c l c c c | c c l}
$p$ & Austritt & $9^{\mathrm u}$ & $46^{\mathrm m}$ & $42^{\mathrm s}49$ & $10^{\mathrm u}$ & $5^{\mathrm m}$ & $26^{\mathrm s}78 - 1.582x$ \\
$\eta$ & --- & $9$ & $51$ & $37.37$ & $10$ & $8$ & $22.89 - 1.265x$ \\
$f$ & Eintritt & $9$ & $40$ & $4.77$ & $10$ & $46$ & $56.01 + 0.219x$ \\
$h$ & --- & $9$ & $44$ & $11.60$ & $10$ & $49$ & $18.09 + 0.795x$ \\
\end{tabular}
\endgroup
\end{center}

\noindent [wo $x$ die Verbesserung der Breitendifferenz des Mondes und Sterns bezeichnet.]

\clearpage
\noindent\SourceLeaf{454}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 449}}\par\nobreak\medskip

\begin{center}
{\large GAUSS AN BODE.}
\end{center}

\GaussVICitation{.77}{Astronomisches Jahrbuch für 1827. Seite 128..130. Berlin 1824.}

\begin{flushright}
Göttingen den 21. April 1824.
\end{flushright}

Bei allen diesen Beobachtungen war der Comet so lichtschwach, dass er gar keine
Fadenbeleuchtung vertrug, Comet und Fadennetz konnten daher nur bei
abwechselndem Schliessen und Oeffnen der Beleuchtung sichtbar gemacht werden.
Unter diesen Umständen waren die Beobachtungen, besonders die Rectascensionen,
nur geringer Genauigkeit fähig. Die beigesetzten Zeiten beziehen sich auf das
Mittel der beobachteten oder vielmehr geschätzten Antritte, und sind also an
solchen Tagen, wo nicht alle Faden beobachtet wurden, von der wahren
Culminationszeit etwas verschieden.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

Einige frühere ausser dem Meridian, mit Kreismikrometer oder Heliometer von mir
gemachte Beobachtungen, habe ich noch nicht reducirt, da ich die in der
Histoire Céleste nicht vorkommenden Vergleichungs-Sterne erst selbst bestimmen
muss.

Hr. Dr. \textsc{Schmidt}, ein junger Mann von ausgezeichneten mathematischen
Kenntnissen, hat nach diesen und einigen andern Beobachtungen folgende
parabolische Elemente berechnet:

\begin{center}
\begingroup\small
%
\endgroup
\end{center}

Die Vergleichung dieser Elemente mit den bisher bekannt gewordenen
Beobachtungen gab folgende Unterschiede:

\clearpage
\noindent\SourceLeaf{455}%
\makebox[12mm][l]{{\large\bfseries 450}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip

\begin{center}
%
\end{center}

Bei der Rectascension der Altonaer Beobachtung vom 2. Februar scheint ein
Fehler von Einer Zeit-Minute vorgefallen zu sein.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-455-comet}{}
\begin{center}
{\large COMET.}
\end{center}

\GaussVICitation{.87}{Astronomische Nachrichten. Band III. Nr. 59. Seite 179..182. 1824 Juni.}

\begin{center}
Beobachtungen des Cometen von 1824 in Göttingen.
\end{center}

Diese Beobachtungen sind zwar alle am Meridiankreise gemacht, bei den obern
Culminationen; allein die grosse Lichtschwäche des Cometen machte es
unmöglich, ihn bei der geringsten Fadenbeleuchtung zu sehen, so dass
wechselweise die Fäden beim Oeffnen und der Comet beim Schliessen der
Beleuchtung gesehen werden mussten. Dieser Umstand ist Schuld, dass die
Beobachtungen lange nicht so genau sein können, als sie unter günstigern
Verhältnissen gewesen sein würden. Die Beobachtung aller frühern
Culminationen, obgleich ich jedesmal mich dazu in Bereitschaft gesetzt hatte,
wurden vom Wetter vereitelt. Ich bemerke noch, dass nicht immer Antritte an
allen 7 Fäden beobachtet oder geschätzt sind, und dass daher die angesetzte
Zeit, welche immer dem Mittel der beobachteten Antritte entspricht, und auf
welche die Declinationen, falls sie nicht gleichzeitig eingestellt waren,
reducirt worden sind, nicht immer mit den Durchgängen durch den Meridian
selbst übereinstimmen.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|c}
\multicolumn{2}{c|}{} & \shortstack{Göttingen\\Mittlere Zeit} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Abweichung\\Nordlich.} \\
\hline
Januar & 31 & $13^{\rm u}\,28^{\rm m}\,20^{\rm s}5$ & $152^{\circ}\,16^{\prime}\,29^{\prime\prime}1$ & $72^{\circ}\,38^{\prime}\,35^{\prime\prime}3$ \\
Februar & 3 & $11\quad35\quad7.1$ & $131\quad23\quad10$ & $69\quad14\quad8.6$ \\
 & 7 & $10\quad38\quad2.8$ & $116\quad12\quad49.6$ & $63\quad14\quad55.9$ \\
 & 8 & $10\quad24\quad5.3$ & $113\quad50\quad49.2$ & $61\quad46\quad15.0$ \\
 & 19 & $8\quad52\quad23.5$ & $101\quad49\quad31.2$ & $48\quad48\quad51.1$ \\
 & 20 & $8\quad48$ &  & $47\quad55$ \quad :\,: \\
 & 27 & $8\quad11\quad46.1$ & .\,$99\quad26\quad50.5$ & $42\quad48\quad49.0$ \\
 & 28 & $8\quad6\quad47.2$ & $99\quad18\quad7.7$ & $42\quad12\quad46.2$ \\
März & 2 & $7\quad53\quad59.0$ & $99\quad0\quad39.4$ & $40\quad32\quad2.5$ \\
\end{tabular}
\endgroup
\end{center}

\clearpage
\noindent\SourceLeaf{456}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 451}}\par\nobreak\medskip

\begin{center}
{\large GAUSS AN BODE.}
\end{center}

\GaussVICitation{.77}{Astronomisches Jahrbuch für 1828. Seite 171..172. Berlin 1825.}

\begin{flushright}
Göttingen, den 5. August 1825.
\end{flushright}

Diese Beobachtungen gewinnen vielleicht dadurch an Interesse, dass diese
Planeten 1825 zum erstenmale wieder sehr nahe in derselben Gegend waren, wo
sie 1802 resp. entdeckt und wieder aufgefunden wurden, auch ist vielleicht
wenigstens die Pallas sonst nirgends beobachtet, da die bekannt gemachte
Ephemeride so sehr viel abweicht: mir selbst hatte diesmal die Zeit gefehlt,
nach meiner Theorie eine solche zu berechnen.

\begin{center}
\emph{Meridian-Beobachtungen der Pallas auf der Sternwarte in Göttingen.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

\begin{center}
\emph{Meridian-Beobachtungen der Ceres auf der Sternwarte in Göttingen.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}

\par\Needspace{9\baselineskip}\bigskip
\hypertarget{native-456-comet}{}
\begin{center}
{\large COMET.}
\end{center}

\GaussVICitation{.88}{Göttingische gelehrte Anzeigen. Stück 57. Seite 561..565. 1826. April 10.}

Von der wichtigen Entdeckung, die uns einen Cometen von nur dreijähriger
Umlaufszeit kennen gelehrt hat (nach dem Astronomen, welcher sich um seine
Theorie so sehr verdient gemacht hat, der\par
\clearpage
\noindent\SourceLeaf{457}%
\makebox[12mm][l]{{\large\bfseries 452}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent \textsc{Encke}sche Comet genannt), hatten unsere Blätter im Jahre 1819 St. 28 und 83.
[S. 417 u. 420 d. B.] die erste öffentliche Nachricht gegeben, die sich mit
dem Wunsche schloss, dass \emph{diese höchst merkwürdige Entdeckung die
Freunde der Astronomie zu verdoppeltem Eifer in Aufsuchung von Cometen
anfeuern möchte, da alles vermuthen lasse, dass jene nur der Anfang einer
unermesslichen nach und nach reifenden Erndte sein werde.} In welchem Grade
jener \emph{Wunsch} in Erfüllung gegangen ist, beweisen 14 seitdem
beobachtete und berechnete neue Cometen: mit einem hohen Grade von
Wahrscheinlichkeit können wir jetzt auch die erste Bestätigung der
\emph{Vermuthung} anzeigen. Der Herr Hauptmann \textsc{Biela} in Josephsstadt in
Böhmen entdeckte am 28. Februar d.\,J. im Sternbilde des Widders einen
kleinen, dem blossen Auge unsichtbaren Cometen, welcher auf die von ihm
gemachte Anzeige auch an mehrern andern Orten, auch bisher zweimal auf
hiesiger Sternwarte durch Hrn. Prof. \textsc{Harding}, beobachtet worden ist;
denselben Cometen hat auch einige Tage später Herr \textsc{Gambard} in Marseille für
sich entdeckt. Bei der grossen Menge neuer Cometen, die in den letzten Jahren
aufgefunden sind, würden wir des gegenwärtigen in diesen Blättern nicht
besonders erwähnen, wenn nicht schon die ersten von mehrern verschiedenen
Berechnern, auch auf verschiedenen Beobachtungen gegründeten Rechnungen über
seine Bahn ein höchst merkwürdiges Resultat gegeben hätten. Hr. Hofr. \textsc{Gauss}
hat die parabolischen von fünf Astronomen, dem Hrn. Hauptmann von \textsc{Biela}
selbst, dem Hrn. \textsc{Clausen} in Altona, Hrn. Prof. \textsc{Encke} in Berlin, Hrn.
Dr. \textsc{Olbers} in Bremen und Hrn. Prof. \textsc{Schwerdt} in Speyer mitgetheilt erhalten,
die wir hier zusammenstellen:

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rlll}
\multicolumn{4}{l}{Durchgang durch die Sonnennähe} \\
1826. März & 15.45653 & v. B. & \\
 & 15.75422 & Cl. & \\
 & 18.2432 & Göttinger Z. & E. \\
 & 18.33773 & --- & O. \\
 & 17.620 & Sch. & \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Länge der Sonnennähe} \\
$96^{\circ}\quad27^{\prime}\quad33$ & v. B. \\
$95\quad48\quad15$ & Cl. \\
$107\quad55\quad31$ & E. \\
$112\quad39\quad24$ & O \\
$100\quad51\quad57$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Aufsteigender Knoten} \\
$245^{\circ}\quad57^{\prime}\quad0^{\prime\prime}$ & v. B. \\
$245\quad16\quad40$ & Cl. \\
$248\quad41\quad59$ & E. \\
$250\quad44\quad21$ & O. \\
$246\quad34\quad52$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Neigung der Bahn} \\
$15^{\circ}\quad28^{\prime}\quad23^{\prime\prime}$ & v. B. \\
$15\quad45\quad19$ & Cl. \\
$13\quad12\quad37$ & E. \\
$12\quad18\quad31$ & O. \\
$15\quad7\quad5$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Logarithm des kleinsten Abstandes} \\
0.00506 & v. B. \\
0.0114369 & Cl. \\
9.96474 & E. \\
9.94460 & O. \\
9.99565 & Sch. \\
\end{tabular}
\endgroup
\end{center}
\noindent Bewegung rechtläufig.

Die Unterschiede dieser Resultate sind nicht bedeutend, in so fern man die
Dürftigkeit der ihnen zum Grunde liegenden Data erwägt, und werden sich bald
ausgleichen lassen.

Sogleich höchst auffallend ist nun die grosse Aehnlichkeit, welche diese
Elemente durchgehends mit denen des zweiten vom Jahre 1805 haben. Wenn schon
diese allein eine ungemein grosse Wahrscheinlichkeit für die Identität beider
Cometen begründet, so wird diese Wahrscheinlichkeit noch ausserordentlich
durch die Umstände verstärkt, die den Cometen von 1805 betreffen. Hr. Hofr.
\textsc{Gauss}, welcher über dessen Erscheinung eine sehr ausgedehnte Untersuchung
ausgeführt hatte, fand, dass die\par
\clearpage
\noindent\SourceLeaf{458}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 453}}\par\nobreak\medskip
\noindent Beobachtungen sehr auffallend auf eine kurze Umlaufszeit hinwiesen, obgleich sie nicht
zureichten, solche aus dieser Erscheinung allein mit einiger Genauigkeit festzusetzen:
am besten liessen sich die Beobachtungen mit einer Umlaufszeit von $4\frac{3}{4}$ Jahren
vereinigen; aber eine ein Jahr kürzere oder einige Jahre längere Umlaufszeit, hätte sich,
jenen Untersuchungen zufolge, gleichfalls noch sehr gut und viel besser als die
parabolische Bewegung mit den Beobachtungen in Uebereinstimmung bringen lassen.
Ausserdem hatte sich bei den Elementen des Cometen von 1805 eine grosse Aehnlichkeit
mit denen des Cometen von 1772 gezeigt, und auf die Vermuthung geführt, dass beide
identisch sein möchten; inzwischen war der Unterschied doch noch so beträchtlich, dass
einige Astronomen die Identität für unwahrscheinlich oder selbst die Verschiedenheit für
gewiss hielten. Hr. Hofr. \textsc{Gauss} zeigte aber schon damals, dass dies Urtheil nicht
hinlänglich begründet, und dass die Möglichkeit einer vollkommenen Erklärung jenes
Unterschieds keineswegs ausgeschlossen sei, und wenn gleich er in der Zwischenzeit
nicht dazu gekommen ist, die weitläuftigen zur Entscheidung nöthigen Rechnungen zu
unternehmen, so ist ihm doch fortwährend die Identität beider Cometen wahrscheinlich
geblieben. Unter diesen Umständen ist es nun höchst merkwürdig, dass die Zwischenzeiten
einerseits zwischen den Durchgängen der Cometen von 1772 und 1805 durch ihre
Sonnennähe, und andererseits zwischen den Durchgängen der Cometen von 1805 und
1826 nahe im Verhältnisse der Zahlen 5 und 3 stehen.

Mit hoher Wahrscheinlichkeit dürfen wir daher vermuthen, dass alle drei Cometen
identisch sind, dass dieser Comet von 1772 bis 1826 zusammen acht Umläufe gemacht,
jeden im Durchschnitt von 6 Jahren und 9 Monaten, und dass die Unterschiede in den
Elementen von 1772 und 1805, durch welche einige Astronomen an der vermutheten
Identität irre geworden waren, hauptsächlich eine Folge der Störungen durch den
Jupiter gewesen sind, dem der Comet in der Zwischenzeit sehr nahe gekommen ist. Ohne
diesen letzten Umstand würde es sonst für den Augenblick noch eben so wahrscheinlich
sein, dass der Comet in der Zwischenzeit 10 und 6, also zusammen 16 jeden von
$3\frac{3}{8}$ Jahren gemacht hätte.

Es ist sehr zu wünschen, dass der von Hrn. v. \textsc{Biela} entdeckte Comet, dessen
Beobachtungen in der Mitte des März durch den Mondschein unterbrochen wurden, nach
Aufhören desselben noch wiederholt irgendwo gut beobachtet werden möge. Sollte dies
aber auch nicht gelingen, so werden selbst die schon gewonnenen Beobachtungen, wenn
sie erst einer angemessenen Behandlung unterworfen werden, schon zureichen, über die
sich so unwiderstehlich aufdringende Vermuthung der Identität dieser drei Cometen zu
entscheiden.

\par\Needspace{9\baselineskip}\bigskip
\hypertarget{native-458-hardy}{}
\begin{center}{\large HARDY’S PENDELUHR.}\end{center}

\GaussVICitation{.91}{Göttingische gelehrte Anzeigen. Stück 101. Seite 1001\,..\,1002. 1826. Juni 26.}

Se. Königl. Hoheit der Herzog von \textsc{Sussex} hat abermals der Universität einen Beweis
Seines gnädigen Wohlwollens gegeben, durch ein kostbares Geschenk an die Sternwarte.
Es besteht in einer astronomischen Pendeluhr von \textsc{Hardy}. Schon seit einigen Monaten
dient sie als Hauptuhr bei den Meridianbeobachtungen, und die Erwartung, welche der
Name des Künstlers und die Vollkommenheit der Arbeit erregten, hat sich dadurch
vollkommen bestätigt. Wir fügen hier die Uebersicht ihres bisherigen Ganges bei, dessen
Gleichförmigkeit nichts zu wünschen übrig lässt. Die Compensation wird auf\par
\GaussVIGathering{VI.}{89}
\clearpage
\noindent\SourceLeaf{459}%
\makebox[12mm][l]{{\large\bfseries 454}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent die allereinfachste Art bewirkt, indem die Pendelstange an ihrem untern Ende anstatt der
sonst gewöhnlichen Linse einen Rahmen trägt, in den ein mit Quecksilber beinahe
angefülltes gläsernes cylindrisches Gefäss von $6\frac{1}{2}$ Zoll Höhe und 2 Zoll Weite gestellt
ist. Wird die Compensation zu schwach befunden, so muss etwas Quecksilber
zugeschüttet, im entgegengesetzten Fall etwas herausgenommen werden, und so wird die
Compensation, wenn der Gang der Uhr erst bei den äussersten Temperaturzuständen
beobachtet ist, einer sehr feinen Regulirung fähig. Die folgende Uebersicht gibt zu
erkennen, dass bei zunehmender Wärme der tägliche Gang ganz allmählig um eine halbe
Secunde retradirt,
 und die Compensation also bisher noch etwas zu schwach ist.

\begin{center}
\emph{Stand und Gang des \textup{\textsc{Hardy}}schen Regulators gegen Sternzeit, auf den Mittag reducirt.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{lr|r|r}
 & & Stand & täglicher Gang \\
\hline
1826 & März 9 & $+0^{\mathrm s}83$ & $+0.42$ \\
 & 11 & $1.67$ & $+0.52$ \\
 & 14 & $3.22$ & $+0.45$ \\
 & 19 & $5.46$ & $+0.35$ \\
 & April 20 & $16.55$ & $+0.14$ \\
 & 21 & $16.69$ & $+0.07$ \\
 & 22 & $16.76$ & $+0.21$ \\
 & Mai 2 & $19.09$ & $+0.16$ \\
 & 8 & $20.05$ & $+0.18$ \\
 & 9 & $20.23$ & $+0.25$ \\
 & 11 & $20.74$ & $+0.01$ \\
\end{tabular}
\par\medskip
\begin{tabular}{lr|r|r}
 & & Stand & täglicher Gang \\
\hline
1826 & Mai 14 & $+20^{\mathrm s}78$ & $+0.08$ \\
 & 16 & $20.94$ & $+0.21$ \\
 & 18 & $21.37$ & $+0.15$ \\
 & 20 & $21.68$ & $+0.02$ \\
 & 23 & $21.73$ & $+0.10$ \\
 & 26 & $22.03$ & $-0.06$ \\
 & 30 & $21.78$ & $-0.18$ \\
 & Juni 11 & $19.57$ & $-0.22$ \\
 & 16 & $18.45$ & $-0.18$ \\
 & 17 & $18.27$ &  \\
\end{tabular}
\endgroup
\end{center}

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-459-bode}{}
\begin{center}{\large GAUSS AN BODE.}\end{center}

\GaussVICitation{.77}{Astronomisches Jahrbuch für 1829. Seite 144\,..\,145. Berlin 1826.}

\begin{flushright}
Göttingen, den 10. Juli 1826.
\end{flushright}

\begingroup\rightskip=0pt plus 1em\relax
Hieneben übersende ich Ihnen, mein hochverehrter Freund, meine Meridian-Beobachtungen
der Pallas und Ceres um die Zeit ihrer diesjährigen Oppositionen zu beliebigem Gebrauch
für Ihr Jahrbuch.
\par\endgroup

\begin{center}
\emph{Beobachtungen der Pallas} 1826.
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|c}
 & & \shortstack{M. Z. in\\Göttingen} & \shortstack{Gerade\\Aufsteig.} & \shortstack{Abweich.\\nördl.} \\
\hline
Juni & 21 & $12^{\mathrm u}11^{\mathrm m}35^{\mathrm s}4$ & $272^{\circ} 31^{\prime} 4^{\prime\prime}9$ & $23^{\circ} 52^{\prime} 19^{\prime\prime}4$ \\
 & 22 & $12\ \ 6\ \ 48.7$ & $272\ \ 18\ \ 21.3$ & $23\ \ 51\ \ 24.1$ \\
 & 23 & $12\ \ 2\ \ \ 2.9$ & $272\ \ \ 5\ \ 50.8:$ & $23\ \ 50\ \ \ 1.9$ \\
 & 24 & $11\ 57\ 16.2$ & $271\ 53\ \ 7.0$ & $23\ 48\ 32.4$ \\
 & 25 & $11\ 52\ 30.0$ & $271\ 40\ 30.6$ & $23\ 46\ 39.4$ \\
 & 26 & $11\ 47\ 43.6$ & $271\ 27\ 51.1$ & $23\ 44\ 24.3$ \\
 & 27 & $11\ 42\ 58.0$ & $271\ 15\ 23.9:$ & ---\quad---\quad--- \\
 & 28 & $11\ 38\ 12.4$ & $271\ \ 2\ 55.8$ & $23\ 39\ 10.5$ \\
\end{tabular}
\endgroup
\end{center}

Das schwache Licht des Planeten erschwerte die Beobachtungen und verminderte ihre
Genauigkeit. Am 27. wurde ich durch einen nur eine Minute von der Pallas entfernt
stehenden Stern 10ter Grösse
 irre, und darüber wurde die Zenithdistanz nicht auf den bedeutend schwächern Planeten
eingestellt, auch letzterer nur an zwei Fäden unzuverlässig beobachtet.

\clearpage
\endgroup
\fancyhead[L]{\small GAUSS AN BODE.}
\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{460}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES.\par}%
\makebox[12mm][r]{{\large\bfseries 455}}\par\nobreak\medskip

\begin{center}
\emph{Beobachtungen der Ceres} 1826.
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|c}
 & & \shortstack{M. Z. in\\Göttingen} & \shortstack{Gerade\\Aufsteig.} & \shortstack{Abweich.\\südl.} \\
\hline
Juni & 24 & $12^{\mathrm u}30^{\mathrm m}16^{\mathrm s}6$ & $280^{\circ} 9^{\prime} 33^{\prime\prime}0:$ & $27^{\circ} 40^{\prime} 54^{\prime\prime}6$ \\
 & 25 & $12\ 25\ 22.6$ & $279\ 54\ 59.5$ & $27\ 45\ 11.6$ \\
 & 26 & $12\ 20\ 29.0$ & $279\ 40\ 32.7$ & $27\ 49\ 20.4$ \\
 & 27 & $12\ 15\ 35.2$ & $279\ 26\ \ 1.5$ & $27\ 53\ 25.9$ \\
 & 28 & $12\ 10\ 41.1$ & $279\ 11\ 26.4$ & $27\ 57\ 26.8$ \\
 & 30 & $12\ \ 0\ 52.3$ & $278\ 42\ \ 7.6$ & $28\ \ 5\ 20.8$ \\
Juli & \ 2 & $11\ 51\ \ 3.6$ & $278\ 12\ 49.0$ & $28\ 12\ 57.7$ \\
 & \ 3 & $11\ 46\ \ 9.3$ & $277\ 58\ 11.1$ & $28\ 16\ 37.1$ \\
\end{tabular}
\endgroup
\end{center}

Die Ceres hatte reichlich die 8te Grösse, und die Beobachtungen sind sämmtlich gut: blos
die erste Rectascension gründet sich blos auf zwei Fäden, und war dabei die schwächste
Vergrösserung gebraucht.

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-460-chronometric}{}
\begin{center}{\large CHRONOMETRISCHE LÄNGENBESTIMMUNGEN.}\end{center}

\begin{center}\parbox{.86\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band V. Nr. 110. Seite 227\,..\,234. 1826 November.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Es seien $\theta, \theta^{\prime}, \theta^{\prime\prime}\ldots$ die Zeiten (zusammen an der Zahl $n$), wo der Chronometer
vor den Zeiten der Oerter, deren Längen $x, x^{\prime}, x^{\prime\prime}$ etc. sind, um die Unterschiede
$a, a^{\prime}, a^{\prime\prime}$ etc. voraus war. Die Angaben $\theta, \theta^{\prime}, \theta^{\prime\prime}$ etc. setze ich schon auf Einen Ort
reducirt voraus. Ist also der tägliche Gang des Chronometers $=u$, so würde man, wenn
der Chronometer vollkommen wäre, die $n-1$ Gleichungen haben.

\[
a-\theta u-x = a^{\prime}-\theta^{\prime} u-x^{\prime} = a^{\prime\prime}-\theta^{\prime\prime} u-x^{\prime\prime} = a^{\prime\prime\prime}-\theta^{\prime\prime\prime} u-x^{\prime\prime\prime} = \text{etc.}
\]

\begingroup\rightskip=0pt plus 1em
Damit diese Gleichungen zureichen, um die unbekannten Grössen $u, x, x^{\prime}, x^{\prime\prime}$ etc. zu
bestimmen, wird theils eine der Grössen $x, x^{\prime}, x^{\prime\prime}$ etc. als gegeben angesehen, theils
vorausgesetzt, dass wenigstens an Einem Orte zweimal beobachtet ist, also zwei der
Grössen $x, x^{\prime}, x^{\prime\prime}$ etc. identisch sind. Falls nun nicht mehr als zwei identisch sind, wird
die Aufgabe ganz bestimmt sein. Im entgegengesetzten Fall ist sie überbestimmt; und man
wird dann die unbekannten Grössen so bestimmen müssen, dass den $n-1$ Gleichungen\par\endgroup

\[
\begin{aligned}
0 &= a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
0 &= a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}\\
0 &= a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u-x^{\prime\prime}+x^{\prime\prime\prime} \quad \text{etc.}
\end{aligned}
\]
\noindent so genau wie möglich Genüge geleistet werde, da die immer stattfindenden
Unvollkommenheiten aller Chronometer nicht verstatten werden, Allen genau Genüge zu
leisten. Offenbar aber darf diesen Gleichungen nicht gleiches Gewicht beigelegt werden;
denn in der That drücken die Grössen

\[
\begin{aligned}
&a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
&a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}
\end{aligned}
\]
\noindent bloss die Aggregate aller Abweichungen vom mittlern Gange aus, die der Chronometer in
den Zwischenzeiten $\theta^{\prime}-\theta$, $\theta^{\prime\prime}-\theta^{\prime}$ u.\,s.\,w. gehabt hat, und wenn von einem guten
Chronometer die Rede ist, dem man wirklich einen mittlern, keinen allmählig in einerlei
Sinn zunehmenden Aenderungen unterworfenen Gang beilegen kann, so wird der
mittlere zu befürchtende Werth eines solchen Aggregats der Quadratwurzel der
Zwischenzeit proportional gesetzt werden müssen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{461}%
\makebox[12mm][l]{{\large\bfseries 456}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Demzufolge wird man also den obigen Gleichungen, indem man sie den Vorschriften der
Methode der kleinsten Quadrate gemäss behandelt, ungleiche Gewichte, die den
Zwischenzeiten $\theta^{\prime}-\theta$, $\theta^{\prime\prime}-\theta^{\prime}$, $\theta^{\prime\prime\prime}-\theta^{\prime\prime}$ etc. umgekehrt proportional sind,
beilegen müssen.

Die Auflösung hat dann keine Schwierigkeit, und man erhält sowohl die plausibelsten
Werthe von $u, x, x^{\prime}, x^{\prime\prime}$ etc. als ihre relative Zuverlässigkeit. Hiebei mache ich noch ein
Paar Bemerkungen.

1) Wenn die erste und letzte Beobachtung an Einerlei Orte gemacht sind, so ist der
plausibelste Werth von $u$ genau derselbe, der bloss aus der Vergleichung der beiden
äussersten Beobachtungen folgt. Die Rechnung wird dann ausserordentlich einfach, da es
nach einem leicht zu beweisenden Lehrsatz erlaubt ist, diesen plausibelsten Werth von
$u$ sogleich in den Gleichungen zu substituiren, oder, was dasselbe ist, die sämmtlichen
beobachteten Chronometerzeiten auf die eines fingirten zu reduciren, dessen Voreilung
$=0$ wäre.

2) Hat man den Gleichungen schlechtweg die Gewichte $\dfrac{1}{\theta^{\prime}-\theta}$, $\dfrac{1}{\theta^{\prime\prime}-\theta^{\prime}}$
beigelegt, so liegt den Gewichten, welche man für die Endresultate der
Längenbestimmungen findet, als Einheit die Genauigkeit zum Grunde, die man mit
\emph{diesem} Chronometer zu erwarten hätte, wenn man, bei bekanntem Gange, einen
Längenunterschied nach einem Zeitintervall von einem Tage bestimmte (insofern die
Zeiten $\theta, \theta^{\prime}, \theta^{\prime\prime}$ in Tagen ausgedrückt sind). Allein damit man die Resultate
\emph{verschiedener} Chronometer von ungleicher Güte vergleichen kann, muss noch ein
Factor hinzukommen, der von der Güte jedes einzelnen Chronometers abhängig ist.
Diesen zu finden, setze man die Werthe der Grössen

\[
\begin{aligned}
&a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
&a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}\\
&a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u-x^{\prime\prime}+x^{\prime\prime\prime} \quad \text{etc.}
\end{aligned}
\]
\noindent indem man für $u, x, x^{\prime}, x^{\prime\prime}$ etc. die gefundenen plausibelsten Werthe substituirt,
$=\lambda, \lambda^{\prime}, \lambda^{\prime\prime}$ etc. und

\[
\frac{\lambda\lambda}{\theta^{\prime}-\theta} + \frac{\lambda^{\prime}\lambda^{\prime}}{\theta^{\prime\prime}-\theta^{\prime}} + \frac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{\theta^{\prime\prime\prime}-\theta^{\prime\prime}} + \text{etc.} = S
\]

Es sei ferner $\nu$ die Anzahl der sämmtlichen unbekannt gewesenen Grössen, und
$m=\BareRoot{\dfrac{S^{\prime}}{n-\nu-1}}$, dann ist jener specifische Factor für jeden einzelnen Chronometer
der Grösse $\dfrac{1}{mm}$ oder $\dfrac{n-\nu-1}{S}$ proportional. Man kann $m$ als die mittlere zu
befürchtende Abweichung vom mittlern Gange nach Einem Tage Zwischenzeit ansehen.

3) Die obigen Vorschriften gelten für einen Chronometer, der keine erhebliche
progressive Abänderung seines Ganges zeigt. Wo das Gegentheil eintritt, kann man,
insofern die Reihe der Beobachtungen nicht übermässig lang ist, sich damit begnügen,
eine der Zeit proportionirte Abänderung des täglichen Ganges anzunehmen, so dass noch
eine unbekannte Grösse mehr einzuführen ist und die Gleichungen diese Gestalt haben:

\[
\begin{aligned}
0 &= a-a^{\prime}+(\theta^{\prime}-\theta)u+(\theta^{\prime}\theta^{\prime}-\theta\theta)v-x+x^{\prime}\\
0 &= a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u+(\theta^{\prime\prime}\theta^{\prime\prime}-\theta^{\prime}\theta^{\prime})v-x^{\prime}+x^{\prime\prime}\\
0 &= a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u+(\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}-\theta^{\prime\prime}\theta^{\prime\prime})v-x^{\prime\prime}+x^{\prime\prime\prime}\\
&\text{u.\,s.\,w.}
\end{aligned}
\]

4) Dieses noch weiter zu treiben und also noch eine unbekannte Grösse mehr und
Glieder der Form $(\theta^{\prime3}-\theta^3)w$ einzuführen, möchte kaum rathsam sein. Chronometer, die
starke entschiedene Abänderungen des mittlern Ganges zeigen, die aber selbst wieder
unregelmässig sind, würde ich, neben andern, lieber ganz ausschliessen, da ihre
Resultate theils viel weniger genau werden, theils die Ge-\par
\clearpage
\endgroup
\expandafter\def\csname HistoricalNoteText462\endcsname{[beobachtet von Herrn Doctor \textsc{Tiarks} bei der von der Englischen Admiralität im Jahre 1824
veranstalteten Expedition zur chronometrischen Bestimmung der Längsunterschiede zwischen Altona,
Bremen, Helgoland und Greenwich. \textsc{Schering}.]}
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{462}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CHRONOMETRISCHE LÄNGENBESTIMMUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 457}}\par\nobreak\medskip
\noindent nauigkeit sich viel schwerer in Zahlen zur Vergleichung angeben lässt. Ich halte mich daher hier bei
der viel verwickeltern Theorie solcher Fälle nicht auf, da in dem vorliegenden Fall das obige zureichend
sein wird.

4) Was die Auflösung der Gleichungen nach der Methode der kleinsten Quadrate betrifft, so ist
vielleicht nicht überflüssig in Erinnerung zu bringen, dass man in den meisten Fällen wohl thut, die
unbekannten Grössen aus einem bekannten (möglich genäherten) und einem unbekannten (also sehr
kleinen) Theile zusammenzusetzen. Dieser Rath ist zwar theils sonst schon wiederholt gegeben, theils
ist der Vortheil dieser Manier von selbst einleuchtend, allein es schien gut, ihn wieder in Erinnerung
zu bringen, da ich sehe, dass er häufig vergessen wird, wodurch die numerischen Rechnungen unnöthigerweise erschwert und Fehler leichter möglich werden.

Von den 36 Chronometern\HistoricalNote{462} habe ich folgende 5 berechnet.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}

\endgroup
\end{center}

Ich setze die Rechnung für \emph{Breguet} 3056 zur Probe her. Die Länge von Helgoland sei $=0$, die
von Greenwich $=-x$, die von Altona $=+y$; Bremen schliesse ich hier aus, da es ohnehin, weil nur
einmal daselbst beobachtet ist, keine Controlle darbietet.

Die Zeiten rechne ich von der ersten Vergleichung der englischen Chronometer an (Greenwich
Jun. 30. $3^{\rm u}22^{\rm m}$).

Ich finde so, indem ich einen fingirten Chronometer vom Gange $=0$ substituire, dessen Stand.

\begin{center}
%
\end{center}

\GaussVIGathering{VI.}{90}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{463}%
\makebox[12mm][l]{{\large\bfseries 458}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CHRONOMETRISCHE LÄNGENBESTIMMUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Die obigen Gleichungen fallen nun hier so aus, dass $x$ und $y$ gar nicht gemischt sind, wodurch
die weitere Rechnung noch bequemer wird. Wir haben nemlich für $x$ vier Bestimmungen.

\[
%
\]

Ebenso findet man

\[
y=+494^{\rm s}12 \quad \text{Gewicht } =3.83
\]
\noindent substituirt man diese Werthe, so ist der Stand des fingirten Chronometers gegen Helgolander Zeit

\begin{center}
\begingroup\small\GaussNewcommand{\arraystretch}{1.25}
%
\endgroup
\end{center}

Also $S=6.00$, $m=\BareRoot{\dfrac{6.00}{13-3}}$. Hieraus der mittlere zu befürchtende Fehler
bei $x$: $0^{\rm s}75$ bei $y$: $0^{\rm s}40$

Die sämmtlichen von mir berechneten 5 Chronometer geben

\begin{center}
%
\end{center}

Uebrigens ist zwar hier in die letzte Columne unter der Ueberschrift Gewicht $\dfrac{1}{\text{Quadr. (E.\,m.)}}$
gesetzt, also als Einheit die Genauigkeit verstanden, wo der mittlere zu befürchtende Fehler $=1^{\rm s}$
ist, so dass also z.\,B. für Altona der mittlere zu befürchtende Fehler $=\dfrac{1^{\rm s}}{\BareRoot{58.01}}=0^{\rm s}13$
wird; inzwischen wird es rathsamer sein, die Zahlen der letzten Columne blos als Verhältnisszahlen
zu betrachten und die absolute Genauigkeit aus den Unterschieden der aus den einzelnen Chronometern
für $x$ und $y$ gefundenen Werthe von den Endresultaten abzuleiten. Inzwischen wird so die
Genauigkeit des Endresultats\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{464}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 459}}\par\nobreak\medskip
\noindent noch immer etwas grösser scheinen, als sie wirklich ist, da die Zeitbestimmungen in Greenwich, Helgoland und Altona keine \emph{absolute} Genauigkeit haben, und also offenbar, wenn die Anzahl der Chronometer
auch noch so gross wäre, doch immer die aus jener Quelle entsprungenen Fehler in den Endresultaten nachwirken müssen.

Die Längenbestimmung von Bremen kann auf folgende Art gemacht werden. Setzt man die
Länge $=z$ östlich von Helgoland, so giebt die Vergleichung des \textsc{Breguet}sschen Chronometers

\[
-165^{\rm s}52+z
\]

\begin{center}\small
\begin{tabular}{p{0.42\linewidth} r l r}
Also aus der vorhergenden Vergleichung & $z=225.40$ & Gewicht & $\dfrac{1}{1.4}=0.7$ \\[5pt]
aus der folgenden Vergleichung & $z=224.76$ & & $\dfrac{1}{4.5}=0.2$ \\[8pt]
\cline{2-2}\cline{4-4}
 & $225.24$ & & $0.9$ \\
\end{tabular}
\end{center}

Das Gewicht $0.9$ ist noch mit $\dfrac{10}{6.00}$ zu multipliciren. So geben die 5 Chronometer

\begin{center}
\begin{tabular}{l|l|l}
 & & Gewicht \\
\hline
Breguet & $225.24$ & $1.5$ \\
Kessels & $225.84$ & $1.9$ \\
Barraud & $225.39$ & $3.6$ \\
Engl. 1 & $226.04$ & $2.9$ \\
---\quad 4 & $224.86$ & $4.3$ \\
\hline
 & $225.42$ & $14.2$ \\
\end{tabular}
\end{center}

Allein die Länge von Bremen, die hienach gegen Altona $268^{\rm s}54$ westlich ausfällt, bleibt natürlich immer von der Zeitbestimmung in Bremen abhängig und dieser Unterschied scheint mehrere Secunden zu klein zu sein. Nach meinen Dreiecken ist der Ansgariusthurm $273^{\rm s}51$ in Zeit westlich von
Göttingen, also \textsc{Olbers} Observatorium $271^{\rm s}9$.

\par\bigskip
\Needspace{11\baselineskip}
\hypertarget{native-464-comet}{}
\begin{center}{\large COMET.}\end{center}

\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten Band VI. Nr. 123. Seite 43\,..\,44. 1827 September.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}Beobachtungen des von \textsc{Pons} im Luchs entdeckten Cometen.\end{center}

Herr Hofr. \textsc{Gauss} hat mir folgende von Ihm gemachte Meridianbeobachtungen gesandt.

\begin{center}
\begin{tabular}{l|l|l|l}
 & & AR. Com. & $\delta$ Com. \\
\hline
1827 Aug. 20 & $10^{\rm u}28^{\rm m}11^{\rm s}1$ & $125^{\circ}29^{\prime}41^{\prime\prime}9$ & $+56^{\circ}21^{\prime}56^{\prime\prime}1$ \\
\hfill 21 & $37\;53.0$ & $128\;54\;42.5$ & $54\;58\;38.2$ \\
\hfill 22 & $47\;27.0$ & $132\;17\;54.6$ & $53\;23\;1.1$ \\
\end{tabular}
\end{center}

Aus diesen Beobachtungen hat Herr \textsc{Peters} folgende Bahn berechnet:

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{465}%
\makebox[12mm][l]{{\large\bfseries 460}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PALLAS.\enspace GRÖSSTE SONNENHÖHE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Zeit des Prihels 1827 September $12.2632$ Altona.

\begin{center}
\begin{tabular}{l l l}
$P$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $255^{\circ}25^{\prime}50^{\prime\prime}$ \\
$\AscendingNode$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $150\;11\;40$ \\
$i$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $54\;27\;5\mathrm{c}$ \\
$\log q$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9.21395$ \\
\end{tabular}
\end{center}

Rückläufig.

Diese stellen die mittlere Beobachtung auf $+5^{\prime\prime}$ in Länge und $-4^{\prime\prime}$ in Breite dar.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\par\bigskip
\Needspace{11\baselineskip}
\hypertarget{native-465-pallas}{}
\begin{center}{\large PALLAS.}\end{center}

\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten Band VI. Nr. 124 Seite 67\,..\,68. 1827 October.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}Pallasbeobachtungen.\end{center}

Herr Hofrath \textsc{Gauss} hat mir folgende von Ihm gemachte Pallasbeobachtungen mitgetheilt.

\begin{center}
\begin{tabular}{l|l|l|l}
 & & AR. & $\delta$ \\
\hline
1827 Aug. 31 & $11^{\rm u}16^{\rm m}2^{\rm s}0$ & $328^{\circ}19^{\prime}54^{\prime\prime}6$ & $+5^{\circ}52^{\prime}27^{\prime\prime}4$ \\
\hfill Sept. 2 & $11\;6\;42.2$ & $327\;57\;51.4$ & $5\;28\;38.2$ \\
\hfill 3 & $11\;2\;2.8$ & $327\;46\;57.4$ & $5\;16\;31.8$ \\
\hfill 4 & $10\;57\;24.2$ & $327\;36\;14.9$ & $5\;4\;21.3$ \\
\end{tabular}
\end{center}

Die erste Beobachtung ist weniger zuverlässig, da wegen der grossen Ungleichheit der Temperatur aussen und innen der Planet äusserst schwer zu sehen war; bei den 3 andern waren die Fenster lange vorher geöffnet, und Herr Hofrath \textsc{Gauss} hält diese Beobachtungen für sehr gut.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-465-sunheight}{}
\begin{center}{\large GRÖSSTE SONNENHÖHE.}\end{center}

\begin{center}
\parbox{.80\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Hülfstafeln herausg. von \textsc{Schumacher} für 1827 Seite 92.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Bekanntlich erreicht die Sonne wegen ihrer Veränderung in Declination nicht im Meridian ihre grösste Höhe, sondern in den aufsteigenden Zeichen \emph{nach}, in den niedersteigenden Zeichen \emph{vor} ihrem Durchgange durch den Meridian. Der Augenblick dieser grössten Höhe wird dadurch merkwürdig, dass er nach Herrn Hofraths \textsc{Gauss} sinnreicher Bemerkung, bei Beobachtungen von Circummeridianhöhen\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{466}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BEOBACHTUNGEN.\par}%
\makebox[12mm][r]{{\large\bfseries 461}}\par\nobreak\medskip
\noindent der Sonne dem Berechner die Mühe erspart, die Veränderung der Declination während der Beobachtungszeit in Rechnung zu ziehen. Er braucht dazu nur die Stundenwinkel, die als Argumente der Correctionen dienen, durch die man ausser dem Mittage gemessene Höhen auf die Mittagshöhe reducirt, nicht vom wahren Mittage wie gewöhnlich, sondern von dem Augenblicke zu rechnen, in dem die Sonne ihre grösste Höhe erreicht, und hat dann, durch diese einfache Veränderung des Nullpunktes der Stundenwinkel, den Einfluss der Veränderung der Declination für die ganze Ausdehnung seiner Beobachtungsreihe in Rechnung gezogen. --- Die folgende Tafel enthält für jeden zehnten Tag, und für alle Polhöhen von Gibraltar bis Petersburg (von $36^{\circ}$ bis $60^{\circ}$) das, was man zu dem Augenblicke des wahren Mittags hinzuzufügen, oder davon abzuziehen hat, um den Augenblick zu erhalten, in dem die Sonne die grösste Höhe erreicht. \textsc{Schumacher.}

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-466-letter}{}
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten Band VII. Nr. 145. Seite 15. 1828 September.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}[\textsc{Gauss} an \textsc{Schumacher.}]\quad 1827 Oct. 11.\end{center}

Hier meine bisherigen \emph{Sonnenzenithdistanzen}, die nur von der Refraction befreit sind. In der folgenden Columne steht die Parallaxe (sie ist für das Centrum berechnet, oder vielmehr aus der ausgefüllten Columne Hülfstafeln 1821 entlehnt; es ist genauer sie für den beobachteten Rand zu nehmen, der Unterschied ist aber nur $\pm0^{\prime\prime}03$ und gleicht sich aus), dann die mit der Polhöhe $51^{\circ}31^{\prime}48^{\prime\prime}$, und dem Sonnenhalbmesser aus den Hülfstafeln von 1821 berechnete Declination, dann die Differenz mit den Hülfstafeln, dann die Differenz wenn, wie aus allen sich ergibt, $\mathrm{d}r=-0^{\prime\prime}77$ gesetzt wird.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|l|l|l|l|l}
1827 Sept. 11 & U & $47^{\circ}0^{\prime}51^{\prime\prime}03$ & $6^{\prime\prime}21$ & $+4^{\circ}46^{\prime}58^{\prime\prime}75$ & $+3^{\prime\prime}65-\mathrm{d}r$ & $+4^{\prime\prime}42$ \\
\hfill 15 & U & $48\;32\;42.39$ & $6.37$ & $+3\;15\;8.57$ & $+1.85-\mathrm{d}r$ & $+2.60$ \\
\hfill 21 & O & $50\;20\;23.69$ & $6.61$ & $+0\;55\;32.74$ & $+5.36+\mathrm{d}r$ & $+4.59$ \\
\hfill 22 & O & $50\;43\;46.00$ & $6.65$ & $+0\;32\;10.20$ & $+4.90+\mathrm{d}r$ & $+4.13$ \\
\hfill 23 & O & $51\;7\;8.48$ & $6.70$ & $+0\;8\;47.50$ & $+3.40+\mathrm{d}r$ & $+2.67$ \\
\hfill Oct. 3 & U & $55\;33\;0.97$ & $7.05$ & $-3\;45\;4.43$ & $+3.63-\mathrm{d}r$ & $+4.40$ \\
\hfill 4 & U & $55\;56\;13.95$ & $7.08$ & $-4\;8\;17.11$ & $+1.91-\mathrm{d}r$ & $+2.68$ \\
\hfill 5 & O & $55\;47\;23.33$ & $7.12$ & $-4\;31\;30.25$ & $+3.55+\mathrm{d}r$ & $+2.78$ \\
\end{tabular}
\endgroup
\end{center}

Die $0^{\prime\prime}77$, um welche ich den Sonnenhalbmesser vermindern muss, können vielleicht zum Theile davon abhängen, dass bei dem Urtheil über die Halbirung des Fadenintervalls, wo die eine Hälfte hell, die andere dunkel ist, etwas individuelles mit unterlaufen mag.

Ich übersende Ihnen ferner hier meine Ceresbeobachtungen.

\begin{center}
\begin{tabular}{l|l|l|l}
1827 Sept. 27 & $12^{\rm u}11^{\rm m}28^{\rm s}7$ M. Z. & $8^{\circ}50^{\prime}36^{\prime\prime}1$ & $-13^{\circ}14^{\prime}56^{\prime\prime}1$ \\
\hfill Oct. 3 & $11\;42\;50.2$ & $7\;34\;37.6$ & $-13\;41\;34.8$ \\
\hfill 4 & $11\;38\;3.7$ & $7\;21\;56.4$ & $-13\;45\;6.0$ \\
\hfill 5 & $11\;33\;17.7$ & $7\;9\;22.8$ & $-13\;48\;24.9$ \\
\hfill 6 & $11\;28\;31.9$ & $9\;56\;52.9$ & $-13\;51\;37.1$ \\
\end{tabular}
\end{center}

\GaussVIGathering{VI.}{91}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{467}%
\makebox[12mm][l]{{\large\bfseries 462}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CERES PALLAS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\parbox{.72\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten Band VII. Nr. 161. Seite 329. 1829 Juni.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}[Beobachtungen der \emph{Ceres} in Göttingen von \textsc{Gauss.}]\end{center}

\begin{center}
\begin{tabular}{l|l|l|l}
1829 & Mittlere Zeit & Gerade Aufsteig. & Abweich. Nordl. \\
\hline
Januar 22 & $10^{\rm u}21^{\rm m}46^{\rm s}2$ & $97^{\circ}24^{\prime}25^{\prime\prime}0$ & $30^{\circ}22^{\prime}0^{\prime\prime}4$ \\
\hfill 25 & $10\;7\;41.4$ & $96\;50\;4.0$ & $30\;30\;8.3$ \\
Februar 11 & $8\;52\;51.7$ & $94\;49\;55.8$ & $30\;58\;55.4$ \\
\hfill 19 & $8\;20\;52.8$ & $94\;41\;58.8$ & $31\;4\;46.7$ \\
März 5 & $7\;29\;47.9$ & $95\;41\;35.9$ & $31\;6\;19.2$ \\
\hfill 14 & $6\;59\;57.5$ & $97\;5\;4.0$ & $31\;2\;42.0$ \\
\hfill 16 & $6\;53\;37.2$ & $97\;27\;56.7$ & \\
\hfill 18 & $6\;47\;22.3$ & $97\;52\;14.5$ & $30\;59\;55.9$ \\
\end{tabular}
\end{center}

Die Beobachtung der Opposition war durch die anhaltend ungünstige Witterung vereitelt.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-467-letter}{}
\begin{center}
\parbox{.72\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten Band VIII. Nr. 185. Seite 321. 1830 August.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}Auszug aus einem Schreiben des Herrn Hofraths \textsc{Gauss} an den Herausgeber.\quad Göttingen 1830. Juli 20.\end{center}

Hiebei übersende ich Ihnen meine bei den diesjährigen Oppositionen angestellten Beobachtungen der \emph{Ceres} und Pallas.

\begin{center}
\emph{Ceres.}

\begin{tabular}{l|l|l|l}
1830 & Mittlere Zeit & Gerade Aufsteig. & Abweichung \\
\hline
April 24 & $12^{\rm u}39^{\rm m}21^{\rm s}9$ & $222^{\circ}20^{\prime}25^{\prime\prime}8$ & $4^{\circ}18^{\prime}27^{\prime\prime}6$ S. \\
\hfill 25 & $34\;33.0$ & $7\;9.1$ & $16\;45.0$ \\
\hfill 26 & $29\;44.3$ & $221\;53\;54.1$ & $15\;9.0$ \\
\hfill 27 & $24\;54.7$ & $40\;27.3$ & $13\;38.8$ \\
\hfill 28 & $20\;5.0$ & $26\;58.3$ & $12\;14.6$ \\
\hfill 29 & $15\;15.3$ & $13\;28.8$ & $10\;52.4$ \\
\hfill 30 & $10\;25.1$ & $220\;59\;52.5$ & $9\;37.2$ \\
Mai 2 & $0\;44.7$ & $32\;39.1$ & $7\;29.2$ \\
\hfill 5 & $11\;46\;14.9$ & $219\;52\;0.7$ & $5\;2.0$ \\
\end{tabular}
\end{center}

\begin{center}
Beobachtungen der \emph{Pallas} in Göttingen.

\begin{tabular}{l|l|l|l}
1830 & Mittlere Zeit & Gerade Aufsteig. & Abweichung \\
\hline
April 24 & $13^{\rm u}0^{\rm m}9^{\rm s}1$ & $227^{\circ}33^{\prime}5^{\prime\prime}2$ & $22^{\circ}38^{\prime}1^{\prime\prime}6$ N. \\
\hfill 25 & $12\;55\;26.1$ & $21\;17.4$ & $49\;48.7$ \\
\hfill 26 & $50\;42.4$ & $9\;17.7$ & $23\;1\;16.3$ \\
\hfill 27 & $45\;58.5$ & $226\;57\;15.4$ & $12\;19.4$ \\
\hfill 28 & $41\;14.1$ & $45\;6.1$ & $22\;58.4$ \\
\hfill 29 & $36\;29.3$ & $32\;51.7$ & $33\;23.1$ \\
\hfill 30 & $81\;44.3$ & $20\;33.1$ & $43\;21.8$ \\
\end{tabular}
\end{center}

Von der neulich bei Tage gesehenen Bedeckung des Aldebaran habe ich den Eintritt sehr gut beobachtet:

\begin{center}Juli 16. Eintritt $\alpha$ Tauri am hellen M. R. $0^{\rm u}44^{\rm m}44^{\rm s}0$ M. Z.\end{center}

Gleich nachher verdunkelten Wolken den Himmel, und der Mond kam nicht wieder zu Gesicht.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{468}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries STERNBEDECKUNG.\par}%
\makebox[12mm][r]{{\large\bfseries 463}}\par\nobreak\medskip
\begin{center}
\parbox{.74\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band X. Nr. 225. Seite 143. 1832 Juli 3.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}[\textsc{Gauss} an \textsc{Schumacher.}]\quad Göttingen 1832 Mai 12.\end{center}

{\rightskip=0pt plus 1em Bei dem letzten Mercursdurchgang habe ich am Eintritt die erste Berührung durch eine Wolke, die zweite durch einen Zufall verloren. Den Austritt hingegen habe ich beobachtet\par}

\begin{center}
\begin{tabular}{ll}
innere Berührung bei dem Austritt \mbox{.\,.\,.\,.\,.\,.\,.} & $4^{\rm u}25^{\rm m}32^{\rm s}1$ \\
äussere Berührung \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4\;28\;22.5$ \\
\end{tabular}
\end{center}

Ausserdem habe ich seine Culmination am Meridiankreise beobachtet

\medskip
\noindent Mai 5. AR.\quad $2^{\rm u}49^{\rm m}50^{\rm s}36$\par
\noindent $\delta+16^{\circ}28^{\prime}43^{\rm s}6$ der Nullpunkt aus dem Nadir bestimmt.\par
\noindent\hspace*{1em}---\quad ---\quad $44.4$ der Nullpunkt aus $\alpha$ Can. min. mit $\alpha$ Decl. aus \textsc{Enckes} \mbox{I. B.}

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-468-pallas}{}
\begin{center}
\parbox{.75\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XI. Nr. 262. Seite 403. 1834 Juli 9.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}Opposition der \emph{Pallas} 1834.\end{center}

Von Herrn Hofrath \textsc{Gauss} in Göttingen habe ich folgende von ihm am Meridiankreise gemachte Beobachtungen der Pallas erhalten. Wir haben hier keine erhalten.

\begin{center}
\begin{tabular}{l|l|l}
1834 Febr. 6 & $8^{\rm u}41^{\rm m}47^{\rm s}02$ & $-20^{\circ}44^{\prime}23^{\prime\prime}7$ \\
\hfill 9 & $8\;39\;39.10$ & $-19\;41\;52.9$ \\
\hfill 10 & $8\;38\;57.80$ & $-19\;20\;0.3$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-468-occultation}{}
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XVI. Nr. 361. Seite 5. 1838 October 18.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}\emph{Sternbedeckung} beobachtet auf der Göttinger Sternwarte.\end{center}

\begin{center}
\begin{tabular}{llll}
Eintritt $\chi$ Leonis 1838 Juni 27. & $10^{\rm u}9^{\rm m}17^{\rm s}7$ & M. Z. & \textsc{Gauss.} \\
 & $10\;9\;16.9$ & --- & \textsc{Goldschmidt.} \\
\end{tabular}
\end{center}

Durch die Güte des Herrn Hofraths und Ritters \textsc{Gauss} mitgetheilt.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{469}%
\makebox[12mm][l]{{\large\bfseries 464}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BEOBACHTUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XVI. Nr. 378. Seite 303. 1839 Mai 30.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Herr Hofrath \textsc{Gauss} hat in Göttingen nur den Anfang dieser Sonnenfinsterniss um
\begin{center}1838 März 15.\quad $3^{\rm u}59^{\rm m}9^{\rm s}6$ mittlere Zeit\end{center}
\noindent beobachten können. Von der Mitte der Finsterniss an wurde die Sonne durch Wolken unsichtbar gemacht.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\par\bigskip
\Needspace{7\baselineskip}
\hypertarget{native-469-occultation}{}
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XVIII. Nr. 430. Seite 367. 1841 August 5.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Herr Hofrath \textsc{Gauss} hat am 23. Mai 1841 in Göttingen, da das ungünstige Wetter die Beobachtung des Eintritts verhinderte, den Austritt von $42\omega^{\prime}$ Gemin. um $9^{\rm u}32^{\rm m}10^{\rm s}6$ m. Z. beobachtet. Herr Dr. \textsc{Goldschmidt} beobachtete diesen Austritt $0^{\rm s}3$ früher.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\par\bigskip
\Needspace{7\baselineskip}
\hypertarget{native-469-notice1842}{}
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XX. Nr. 465. Seite 160. 1842 Januar 5.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

[Mittheilung der von \textsc{Goldschmidt} ausgeführten Beobachtungen des \emph{Cometen.}]

\par\bigskip
\Needspace{7\baselineskip}
\hypertarget{native-469-notice1844}{}
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXI. Nr. 494. Seite 221. 222. 1844 Januar 18.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

[Mittheilung der von Dr. \textsc{Goldschmidt} berechneten elliptischen Elemente des Cometen.]

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-469-letter}{}
\begin{center}
\parbox{.79\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomisehe Nachrichten. Band XXI. Nr. 495. S. 235..238. 1844 Februar 8.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}[\textsc{Gauss} an \textsc{Schumacher.}]\quad Göttingen 1844 Januar 17.\end{center}

Anbei übersende ich Ihnen eine Ephemeride des \emph{Cometen}, welche Hr. Dr. \textsc{Goldschmidt} nach seinen zweiten Elementen berechnet hat. Ich zweifle nicht, dass man ihn damit immer leicht wird auffinden können, wenn nicht das gar zu schwach werdende Licht des Cometen die Sichtbarkeit hindert.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{470}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 465}}\par\nobreak\medskip
Eine Vergleichung dieser zweiten Elemente mit den sämmtlichen ihm bekannt gewordenen Beobachtungen wird Hr. Dr. \textsc{Goldschmidt} unverzüglich beendigen.

Meine eigene Beobachtung vom 11. Januar steht so:
\begin{center}
\begin{tabular}{l|l|l|l}
1844 Januar 11 & $9^{\rm u}23^{\rm m}41^{\rm s}.8$ & $77^{\circ}8^{\prime}49^{\prime\prime}4$ & ---\quad ---\quad --- \\
 & $9\;23\;47.5$ & ---\quad ---\quad --- & $+3^{\circ}32^{\prime}26^{\prime\prime}7$ \\
\end{tabular}
\end{center}

Die Declination bleibt etwas ungewiss. Der geringe Unterschied zwischen den Zeiten, für welche die Gerade Aufsteigung und die Abweichung gelten, rührt daher, dass jene sich auf drei, letztere auf zwei Beobachtungen gründet, und dass die dritte blos für Gerade Aufsteigung brauchbare Beobachtung \emph{nahe}, aber \emph{nicht genau}, mitten zwischen den beiden andern liegt.

Ich habe jetzt die Chronometer von einem Hannoverschen Künstler hier zur Prüfung, jedoch erst seit 4 oder 5 Tagen. In dieser Zeit ist der Gang vortrefflich gleichförmig, obwohl eine so kurze Zeit noch nicht viel entscheiden kann.

Schliesslich bemerke ich noch, dass meine Beobachtung vom 13. December in der neuen Reduction eine kleine Aenderung erlitten hat, aber nur in Folge eines bei der \emph{Sternreduction} vorgefallenen Irrthums. Sie steht jetzt so:
\begin{center}
\begin{tabular}{l|l|l|l}
1842 December 13 & $9^{\rm u}35^{\rm m}15^{\rm s}.9$ & ---\quad ---\quad --- & $+3^{\circ}39^{\prime}28^{\prime\prime}6$ \\
 & $9\;43\;13.7$ & $78^{\circ}45^{\prime}38^{\prime\prime}0$ & ---\quad ---\quad --- \\
\end{tabular}
\end{center}

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-470-report}{}
\begin{center}
\parbox{.77\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXI. Nr. 496. Seite 247. 1844 Februar 17.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Herr Hofrath \textsc{Gauss} hat mir in einem Briefe vom 16. folgende Beobachtungen des Cometen gesandt:
\begin{center}
\begin{tabular}{l|l|l|l}
1844 Januar 15 & $8^{\rm u}18^{\rm m}17^{\rm s}8$ m. Z. & AR.: $77^{\circ}20^{\prime}59^{\prime\prime}6$ & $\delta$: ---\quad ---\quad --- \\
 & $8\;10\;44.5$\quad --- & AR.: ---\quad ---\quad --- & $\delta$: $+3^{\circ}49^{\prime}47^{\prime\prime}3$ \\
\end{tabular}
\end{center}

Der Comet ging einem Sterne, dessen Position für diesen Tag Dr. \textsc{Goldschmidt} zu $78^{\circ}17^{\prime}2^{\prime\prime}3$ $+3^{\circ}51^{\prime}2^{\prime\prime}9$ berechnet hatte um $8^{\rm u}18^{\rm m}17^{\rm s}8$ vor $3^{\prime}34^{\prime\prime}18$, und war um $8^{\rm u}10^{\rm m}44^{\rm s}5$ m. Z. $1^{\prime}15^{\prime\prime}6$ südlicher. Herr Hofrath \textsc{Gauss} hält diese Beobachtung für so gut, als er sie bei der grossen Lichtschwäche des Cometen mit dem Kreismicrometer machen konnte, wenn, wie es sich von selbst versteht, der Stern gut bestimmt ist.

In einem spätern Brief vom 21. hat Herr Hofrath \textsc{Gauss} mir gefälligst die Vergleichung mit den zweiten \textsc{Goldschmidt}schen Elementen mitgetheilt.
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{471}%
\makebox[12mm][l]{{\large\bfseries 466}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 506. Seite 31. 1844 Juni 20.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}
Beobachtung der Mondfinsterniss vom 31. Mai 1844 zu Göttingen.\\
Die Zeiten sind in Sternzeit angesetzt.
\end{center}

\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}
\endgroup\end{center}

Während der totalen Verfinsterung erschien der vom Mittelpunkt des Schattens entfernte Mondrand in schönem lichten Blau, das übrige in dunklem Kupferroth.
\begin{flushright}\textsc{Gauss.}\end{flushright}

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-471-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 511. Seite 111. 112. 1844 August 1.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Beobachtungen und Elemente des \emph{Cometen.}\end{center}

Herr Hofrath \textsc{Gauss} hat auf der Göttinger Sternwarte bei ganz günstiger Luft, folgende Beobachtung des Cometen erhalten:

\clearpage
\endgroup
\GaussNewcommand{\CometFourSevenTwoDecl}{\hbox{\vrule width0pt height8bp depth0pt\pdfliteral{q 0 g 4.909091 8.000000 m 4.000000 7.090909 l 4.000000 6.909091 l 3.818182 6.727273 l 3.818182 6.545455 l 1.818182 4.545455 l 1.454545 4.545455 l 1.272727 4.363636 l 1.090909 4.363636 l 0.363636 3.636364 l 0.363636 3.454545 l 0.181818 3.272727 l 0.181818 3.090909 l 0.000000 2.909091 l 0.000000 1.636364 l 0.181818 1.454545 l 0.181818 1.272727 l 1.090909 0.363636 l 1.818182 0.363636 l 2.000000 0.181818 l 2.181818 0.181818 l 2.363636 0.363636 l 3.272727 0.363636 l 3.636364 0.727273 l 3.818182 0.727273 l 4.181818 1.090909 l 4.181818 1.818182 l 4.363636 2.000000 l 4.363636 2.181818 l 4.181818 2.363636 l 4.181818 2.545455 l 4.000000 2.727273 l 4.000000 3.090909 l 4.181818 3.272727 l 4.363636 3.272727 l 4.909091 3.818182 l 5.272727 3.818182 l 5.454545 4.000000 l 5.636364 4.000000 l 6.000000 4.363636 l 6.000000 4.545455 l 6.363636 4.909091 l 6.545455 4.909091 l 6.727273 5.090909 l 6.909091 5.090909 l 7.818182 6.000000 l 8.000000 6.000000 l 8.000000 6.181818 l 8.181818 6.363636 l 8.363636 6.363636 l 8.545455 6.545455 l 8.545455 6.727273 l 8.727273 6.909091 l 8.545455 7.090909 l 8.727273 7.272727 l 8.545455 7.454545 l 8.000000 7.454545 l 7.636364 7.818182 l 6.545455 7.818182 l 6.363636 7.636364 l 6.181818 7.818182 l 6.000000 7.818182 l 5.818182 8.000000 l h 1.454545 3.636364 m 1.636364 3.818182 l 2.363636 3.818182 l 2.545455 3.636364 l 2.909091 3.636364 l 3.272727 3.272727 l 3.272727 2.909091 l 3.454545 2.727273 l 3.454545 2.181818 l 3.272727 2.000000 l 3.272727 1.818182 l 3.090909 1.636364 l 3.090909 1.454545 l 2.545455 0.909091 l 1.636364 0.909091 l 1.454545 1.090909 l 1.272727 1.090909 l 0.727273 1.636364 l 0.727273 3.090909 l 1.272727 3.636364 l h 3.272727 5.090909 m 3.454545 5.272727 l 3.636364 5.272727 l 3.818182 5.090909 l 3.818182 4.909091 l 3.272727 4.363636 l 2.909091 4.363636 l 2.727273 4.545455 l 2.727273 4.727273 l 3.090909 5.090909 l h 7.090909 7.272727 m 7.454545 7.272727 l 7.636364 7.090909 l 4.727273 4.181818 l 4.545455 4.181818 l 3.818182 3.454545 l 3.636364 3.454545 l 3.272727 3.818182 l 3.818182 4.363636 l 4.000000 4.363636 l 4.545455 4.909091 l 4.727273 4.909091 l 4.909091 5.090909 l 4.909091 5.272727 l 5.272727 5.636364 l 5.454545 5.636364 l h 5.454545 7.272727 m 5.818182 7.272727 l 6.000000 7.090909 l 4.727273 5.818182 l 4.545455 5.818182 l 4.363636 5.636364 l 4.181818 5.636364 l 4.000000 5.818182 l h f* Q}\kern8.909091bp}}
\GaussNewcommand{\CometFourSevenTwoAR}{\hbox{\vrule width0pt height8bp depth0pt\pdfliteral{q 0 g 5.454545 8.000000 m 5.272727 7.818182 l 4.909091 7.818182 l 4.363636 7.272727 l 4.363636 7.090909 l 1.636364 4.363636 l 1.272727 4.363636 l 1.090909 4.181818 l 0.909091 4.181818 l 0.181818 3.454545 l 0.181818 2.909091 l 0.000000 2.727273 l 0.000000 1.636364 l 0.181818 1.454545 l 0.181818 1.272727 l 1.090909 0.363636 l 1.454545 0.363636 l 1.636364 0.181818 l 2.545455 0.181818 l 2.727273 0.363636 l 3.090909 0.363636 l 3.272727 0.545455 l 3.454545 0.545455 l 4.000000 1.090909 l 4.000000 1.636364 l 4.181818 1.818182 l 4.181818 2.363636 l 4.000000 2.545455 l 4.000000 2.909091 l 4.545455 3.454545 l 4.727273 3.454545 l 5.090909 3.818182 l 5.454545 3.818182 l 6.000000 4.363636 l 6.181818 4.363636 l 6.363636 4.545455 l 6.363636 4.727273 l 6.909091 5.272727 l 7.090909 5.272727 l 7.272727 5.454545 l 7.454545 5.454545 l 7.454545 5.636364 l 8.363636 6.545455 l 8.545455 6.545455 l 8.727273 6.727273 l 8.727273 7.272727 l 8.363636 7.636364 l 8.181818 7.636364 l 8.000000 7.454545 l 7.818182 7.454545 l 7.454545 7.818182 l 6.727273 7.818182 l 4.909091 6.000000 l 4.909091 5.818182 l 4.363636 5.272727 l 4.181818 5.272727 l 3.454545 4.545455 l 3.272727 4.545455 l 2.909091 4.181818 l 2.727273 4.181818 l 2.545455 4.363636 l 2.545455 4.545455 l 3.272727 5.272727 l 3.454545 5.272727 l 4.545455 6.363636 l 4.545455 6.545455 l 5.272727 7.272727 l 5.454545 7.272727 l 5.636364 7.454545 l 5.818182 7.454545 l 6.000000 7.636364 l 6.000000 7.818182 l 5.818182 8.000000 l h 1.636364 3.636364 m 1.818182 3.818182 l 2.545455 3.818182 l 3.454545 2.909091 l 3.454545 2.181818 l 3.272727 2.000000 l 3.272727 1.636364 l 3.090909 1.454545 l 3.090909 1.272727 l 2.727273 0.909091 l 1.454545 0.909091 l 0.545455 1.818182 l 0.545455 2.545455 l 0.727273 2.727273 l 0.727273 2.909091 l 1.454545 3.636364 l h 7.090909 7.090909 m 7.272727 7.272727 l 7.454545 7.272727 l 7.636364 7.090909 l 7.636364 6.909091 l 6.000000 5.272727 l 5.818182 5.272727 l 4.727273 4.181818 l 4.545455 4.181818 l 4.181818 3.818182 l 4.181818 3.636364 l 3.818182 3.272727 l 3.636364 3.272727 l 3.272727 3.636364 l 5.272727 5.636364 l 5.454545 5.636364 l 6.909091 7.090909 l h f* Q}\kern8.909091bp}}

\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVICitation}[2]{%
  \begin{center}
  \parbox{#1\linewidth}{%
    \centering\footnotesize\frenchspacing
    \hrule height .3pt\relax\vspace{2.5pt}
    #2\par
    \vspace{2.5pt}\hrule height .3pt\relax
  }%
  \end{center}
  \par\nobreak\medskip
}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{472}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 467}}\par\nobreak\medskip
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Juli 23. & $10^{\rm u}\ 46^{\rm m}\ 32^{\rm s}$ m. Z. & Decl. \CometFourSevenTwoDecl & $=+36^{\circ}\ 29^{\prime}\ 51^{\prime\prime}2$ \\
 & $10\ 56\ 4$\quad --- & AR. \CometFourSevenTwoAR & $=226\ 7\ 13.8$ \\
\end{tabular}
\end{center}

Die Gerade Aufsteigung beruhet auf 4 Vergleichungen, die Declination nur auf Einer.

\par\Needspace{6\baselineskip}\bigskip
\hypertarget{native-472-notice}{}
\GaussVICitation{.9}{Astronomische Nachrichten. Band XXII. Nr. 512. Seite 115. 116. 1844 August 17.}

[Mittheilung der von Dr. \textsc{Goldschmidt} berechneten Elemente des Cometen.]

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-472-august}{}
\GaussVICitation{.9}{Astronomische Nachrichten. Band XXII. Nr. 513. Seite 141..144. 1844 August 22.}
\begin{flushright}Göttingen, 1844 Aug. 8.\end{flushright}

Seit dem 23. v. M. habe ich zwar an mehreren Abenden den Cometen auf kurze Zeit gesehen, aber erst gestern wieder eine Beobachtung erhalten können; aber auch schon bei der dritten Vergleichung kamen wieder Wolken, die weitere Beobachtungen unmöglich machten. Was ich erhalten habe, ist folgendes, wobei zwei Sterne aus \textsc{Bessels} Zone Nr. 364 zur Vergleichung benutzt wurden.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Aug. 7. & $9^{\rm u}\ 16^{\rm m}\ 29^{\rm s}$ M. Z. & A. R. & $=213^{\circ}\ 52^{\prime}\ 6^{\prime\prime}8$ \\
 & $9\ 24\ 48\mathord{\cdot}$\quad --- & Decl. & $=+24\ 50\ 21.5$ \\
\end{tabular}
\end{center}

{\rightskip=0pt plus 1em Nach einer flüchtigen Ueberschlagung geben Dr. \textsc{Goldschmidts} parabolische Elemente die G. A. um $10^{\prime\prime}$ grösser, die Abweichung um $16^{\prime\prime}$ kleiner.\par}

\begin{flushright}Göttingen, 1844. Aug. 10.\end{flushright}

Ich übersende Ihnen abermals eine Ortsbestimmung des Cometen, die ich gestern Abend gemacht habe. Zur Vergleichung dienten 2 Sterne aus \textsc{Bessels} Zone 364, der erste auch aus Zone 460.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Aug. 9. & $9^{\rm u}\ 36^{\rm m}\ 54^{\rm s}$ M. Z. & G. R. & $212^{\circ}\ 40^{\prime}\ 23^{\prime\prime}8$ \\
 & $9\ 35\ 8$\quad --- & Abw. & $23\ 18\ 16.6$ \\
\end{tabular}
\end{center}

\textsc{Goldschmidts} Elemente geben die G. A. $5^{\prime\prime}$ grösser, die Declination $16^{\prime\prime}$ kleiner.

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-472-lower}{}
\GaussVICitation{.88}{Astronomische Nachrichten. Band XXII. Nr. 514. Seite 165. 166. 1844 Aug. 18.}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen 1844 August 18.\end{center}

Ich sende Ihnen noch ein Paar bei dem stets ungünstigen Wetter nur mit Mühe dürftig erhaltene Cometenbeobachtungen:

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|c|c|c}
1844 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Nordliche\\Abweichung} \\\hline
Aug. 11 & $9^{\rm u}\ 28^{\rm m}\ 16^{\rm s}$ & $211^{\circ}\ 34^{\prime}\ 13^{\prime\prime}6$ & ---\quad ---\quad --- \\
 & $9\ 31\ 48$ & ---\quad ---\quad --- & $21^{\circ}\ 48^{\prime}\ 12^{\prime\prime}6$ \\
17 & $8\ 34\ 23$ & $208\ 42\ 2.3$ & ---\quad ---\quad --- \\
 & $8\ 36\ 8$ & ---\quad ---\quad --- & $17\ 28\ 22.6$ \\
\end{tabular}
\end{center}

\clearpage
\noindent\SourceLeaf{473}%
\makebox[12mm][l]{{\large\bfseries 468}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Am 11. hatten drei dem Cometen folgende Sterne zur Vergleichung gedient, wovon der zweite mit dem in \textsc{Bessels} Zone 460 auf folgende Art.
\[
\begin{array}{c|c|c|c}
8.\,9 & 4 & 14^{\rm u}\ 7^{\rm m}\ 50^{\rm s}54 & 21^{\circ}\ 50^{\prime}\ 21^{\prime\prime}9
\end{array}
\]
\noindent angesetzten identisch sein wird, wenn man annimmt, dass die Beobachtung nicht am vierten sondern am dritten Faden gemacht, und also die Uhrzeit irriger Weise um den Betrag des Fadenintervalls vermindert, abgedruckt ist. Meine obige Rectascension gründet sich auf diese Hypothese, deren Richtigkeit ich noch nicht habe bestätigen können, und auf die Voraussetzung, dass die von \textsc{Bessel} angewandte Reductionszahl $15^{\rm s}46$, oder die unmittelbar beobachtete Antrittszeit $14^{\rm u}\ 8^{\rm m}\ 6^{\rm s}0$ gewesen ist. Würde aber dieser zweite Stern ganz ausgeschlossen, so würde die Rectascension des Cometen um $4^{\prime\prime}2$ grösser, also zu $211^{\circ}\ 34^{\prime}\ 17^{\prime\prime}8$ angesetzt werden müssen. Dr. \textsc{Goldschmidts} Parabel stimmt noch immer recht gut mit den Beobachtungen überein.

Am 17. August war Piazzi XIII. 280 zur Vergleichung angewandt. Die Rectascension ist aber nur Resultat einmaliger Vergleichung.

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-473-lower}{}
\GaussVICitation{.9}{Astronomische Nachrichten. Band XXII. Nr. 516. Seite 189..192. 1844 October 3.}
\begin{flushright}1844 September 1.\end{flushright}

Gestern Abend habe ich nach langer Unterbrechung wieder ein Paar Vergleichungen des Cometen mit benachbarten Fixsternen machen können. Sie waren aber nur zur Bestimmung der geraden Aufsteigung tauglich

\begin{center}
1844 August 31.\quad $8^{\rm u}\ 25^{\rm m}\ 57^{\rm s}$ m. Z.\quad ger. Aufst. $203^{\circ}\ 45^{\prime}\ 8^{\rm u}3$
\end{center}

Dr. \textsc{Goldschmidts} Parabel stimmt damit noch auf eine Secunde genau überein.

Ich bemerke noch, dass bei \textsc{Goldschmidts} Formeln zur Berechnung der Coordinaten, wie sie in Nr. 512 der A. N. abgedruckt sind, noch der Radius Vector als Factor hinzugefügt werden muss.

\begin{flushright}Göttingen, Sept. 3.\end{flushright}

Ich schicke Ihnen noch eine Cometenbeobachtung.

\begin{center}
1844 Sept. 2.\quad $8^{\rm u}\ 27^{\rm m}\ 11^{\rm s}$\quad G. A. $=203^{\circ}\ 11^{\prime}\ 0^{\prime\prime}2$\\[2pt]
Abw. $=+7^{\circ}\ 6^{\prime}\ 32^{\prime\prime}1$
\end{center}

Sie gründet sich auf zwei Vergleichungen mit einem Sterne 9. Grösse aus \textsc{Bessels} Zonen 83 und 160, und mit den beiden \textsc{Piazzi}schen Sternen XIII, 194 und 208. --- Bei dem zweiten Sterne (XIII, 194) hat mir die Rectascension einige Bedenklichkeit gemacht und es scheint fast, dass eine eigene Bewegung dabei Statt findet. Der Unterschied in Zeit zwischen dem zweiten und dritten Sterne findet sich

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
in der Hist. Céleste & $2^{\rm m}\ 26^{\rm s}00$ & \\
in \textsc{Zachs} Catalog & $2\ 26.11$ & \\
in \textsc{Piazzis} Cat. 1. Ausg. & $2\ 26.04$ & jeder Stern 4 mal \\
\hphantom{in \textsc{Piazzis} Cat. }2. Ausg. & $2\ 26.31$ & jeder Stern 10 mal beob. \\
in \textsc{Bessels} Zone 160. & $2\ 27.00$ & \\
meine beiden Drchg. geben & $2\ 27.64$ & \\
\end{tabular}
\end{center}

\clearpage
\noindent\SourceLeaf{474}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 469}}\par\nobreak\medskip
\noindent Der Unterschied scheint also zuzunehmen, obgleich die Präcession für XIII. 208 jährlich um ein paar Hunderttheile einer Bogensecunde kleiner ist als für XIII, 194. --- Ich habe für obige Ortsbestimmung des Cometen blos die \textsc{Bessel}schen Beobachtungen der drei Sterne angewandt und das Mittel aus allen Resultaten angesetzt. Schlösse ich für die Rectascensionen das Resultat aus XIII, 194 aus, so würde hervorgehen
\[
203^{\circ}\ 10^{\prime}\ 57^{\prime\prime}2
\]
\noindent Uebrigens ist bei der Reduction die Refraction genau berücksichtigt. --- \textsc{Goldschmidts} Parabel gibt die G. A. noch gut, aber die Declination um 1 Minute zu klein.

\begin{flushright}Göttingen, Sept. 6.\end{flushright}

Auch gestern habe ich den Cometen beobachtet, aber blos Einen Durchgang erhalten können, der auch nur für die \emph{Declination} zu benutzen war. Das unter Berücksichtigung der Rectascension beobachtete Resultat war

\begin{center}
1844 Sept. 5.\quad $7^{\rm u}\ 56^{\rm m}\ 56^{\rm s}$ m. Z.\quad Abw. des Com. $+5^{\circ}\ 21^{\prime}\ 20^{\prime\prime}2$
\end{center}

\textsc{Goldschmidts} Parabel gibt $1^{\prime}\ 5^{\prime\prime}$ weniger.

\begin{flushright}Göttingen, Sept. 8.\end{flushright}

Heute schicke ich Ihnen meine Cometenbeobachtung von vorgestern:

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
1844 Sept. 6. & $8^{\rm u}\ 1^{\rm m}\ 53^{\rm s}$ & Gerade Aufsteig. $202^{\circ}\ 7^{\prime}\ 6^{\prime\prime}7$ \\
 & $8\ 8\ 7$ & Nördl. Abweich. $4\ 46\ 25.6$ \\
\end{tabular}
\end{center}

Die gerade Aufsteigung beruhet auf vier, die Abweichung auf zwei Vergleichungen.

Gestern Abend war der Himmel bedeckt.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-474-lower}{}
\GaussVICitation{.93}{Astronomische Nachrichten. Band XXII. Nr. 521. Seite 277. 278. 1844 November 28.}
\begin{flushright}Göttingen 15. October und 11. November 1844.\end{flushright}

Von dem \emph{Cometen} habe ich am 6. October ein paar Vergleichungen mit Ceti 200 \textsc{Bode}, aus denen nur die Rectascension sich mit Sicherheit ableiten lässt.

\begin{center}
1844 October 6.\quad $10^{\rm u}\ 40^{\rm m}\ 32^{\rm s}$ m. Z.\quad Gerade Aufsteig. $18^{\circ}\ 50^{\prime}\ 51^{\prime\prime}1$
\end{center}

Indem ich für die Sterne, mit welchen ich am 14. October den Cometen verglichen habe, in Folge der verschiedenen neueren Meridianbeobachtungen folgende scheinbare Positionen am Beobachtungstage zum Grunde lege:

\begin{center}
\setlength{\tabcolsep}{3pt}

\end{center}
\noindent finde ich den Cometenort

\begin{center}
\setlength{\tabcolsep}{3pt}
%
\end{center}

\GaussVIGathering{VI.}{93}
\clearpage
\noindent\SourceLeaf{475}%
\makebox[12mm][l]{{\large\bfseries 470}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Dr. \textsc{Goldschmidt} hat für den Cometen folgende elliptische Elemente berechnet:

\begin{center}
Durchgang durch das Perihel 1844 Sept. 2.49152 mittl. Berliner Zeit.
\end{center}
{\small
\[
\left.%
\end{center}

Die aus diesen Elementen folgende siderische Umlaufszeit ist 2400.339 Tage. Die Elemente stellen die 3 zum Grunde gelegten Beobb. (Aug. 23, Sept. 21, Oct. 15) genau dar; Dr. \textsc{Goldschmidt} wird demnächst sämmtliche bekannt gewordene Beobachtungen damit vergleichen; vorläufig hat er die Vergleichung mit den drei Beobb. vom 14. Oct., 1. Nov., 2. Nov. durchgeführt, wobei sich die Unterschiede ergeben haben:

\begin{center}
%
\end{center}

Die folgende Ephemeride ist nach diesen Elementen berechnet.

\par\Needspace{7\baselineskip}\bigskip
\hypertarget{native-475-lower}{}
\GaussVICitation{.89}{Astronomische Nachrichten Band XXII. Nr. 526. Seite 353. 354. 1845 Januar 25.}

Am 11. verglich Herr \textsc{Petersen} den Cometen mit zwei Sternen der Hist. Cél. p. 237 u. 295, deren scheinbare Oerter für die Beobachtungszeit er annahm

\begin{center}
%
\end{center}
\noindent Er fand:

\begin{center}
Jan. 11.\quad $9^{\rm u}\ 16^{\rm m}\ 7^{\rm s}$ Alt. m. Z.\quad $289^{\circ}\ 37^{\prime}\ 35^{\prime\prime}6$\quad $+41^{\circ}\ 58^{\prime}\ 40^{\prime\prime}7$.
\end{center}

Aus zwei Vergleichungen mit denselben Sternen fand Herr Hofrath \textsc{Gauss}

\begin{center}
%
\end{center}

Die Declination beruht blos auf dem zweiten Sterne, die AR. auf dem Mittel aus beiden. Herr Hofrath \textsc{Gauss} wünscht, dass die Sterne in der unteren Culmination jetzt bestimmt werden mögen.

Am Schlusse dieses Artikels erhalte ich noch von Herrn Hofrath \textsc{Gauss} eine Göttinger Beobachtung, von Herrn \textsc{Rümker} folgende Elemente, die er früher geliefert haben würde, wenn nicht die Geschäfte der Navigationsschule, bei denen ihm mehr Hülfe zu wünschen wäre, jetzt fast alle seine Zeit in Anspruch nähmen, und von Herrn \textsc{Sievers} die Verbesserung seiner früheren Bahn.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
1845 Jan. 12. & $5^{\rm u}\ 51^{\rm m}\ 11^{\rm s}0$ M. Z. Göttingen & AR. $289^{\circ}\ 14^{\prime}\ 45^{\prime\prime}5$ \\
 & $5\ 54\ 59.5$ & D. $42\ 22\ 15.4$ N. \\
\end{tabular}
\end{center}

\clearpage
\noindent\SourceLeaf{476}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries COMET.\par}%
\makebox[12mm][r]{{\large\bfseries 471}}\par\nobreak\medskip
Zur Vergleichung dienten 3 Sterne, deren aus der Hist. Cél. abgeleitete Positionen, für den Beobachtungstag folgende sind:

\begin{center}
\begin{tabular}{rr}
$288^{\circ}\ 54^{\prime}\ 5^{\prime\prime}4$ & $+42^{\circ}\ 15^{\prime}\ 49^{\prime\prime}7$ \\
$289\ 1\ 5.6$ & $42\ 23\ 59.7$ \\
$290\ 7\ 35.2$ & $42\ 29\ 48.2$ \\
\end{tabular}
\end{center}

Der letzte dieser Sterne ist in \textsc{Hardings} Charte bedeutend zu nördlich eingezeichnet.
\begin{flushright}\textsc{Schumacher}.\end{flushright}

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-476-middle}{}
\GaussVICitation{.89}{Astronomische Nachrichten Band XXIII. Nr. 543. Seite 225. 226. 1845 August 7.}

\begin{center}Meridianbeobachtung des von Herrn \textsc{Colla} entdeckten Cometen in Göttingen.\end{center}

Herr Geheimer Hofrath \textsc{Gauss} hat mir folgende am Göttinger Meridiankreise gemachte Beobachtung des Cometen in der unteren Culmination gefälligst mitgetheilt.

\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{l|r|r|r}
 & Mittlere Zeit & AR. & Nordl. Abw. \\
\hline
1845 Juni 12 & $13^{\rm u}\ 12^{\rm m}\ 59^{\rm s}9$ & $99^{\circ}\ 26^{\prime}\ 5^{\prime\prime}4$ & $43^{\circ}\ 56^{\prime}\ 53^{\prime\prime}6$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher}.\end{flushright}

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-476-planet}{}
\GaussVICitation{.93}{Astronomische Nachrichten Band XXV. Nr. 581. Beilage. Seite 82. 1846 October 22.}

\begin{center}Erste Beobachtungen von \textsc{Le Verrier}'s Planeten.\end{center}

Herr Geheimer Hofrath \textsc{Gauss} hat mir folgende Meridianbeobachtungen gesandt.

\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{lr|r|r|r}
\multicolumn{2}{l|}{} & M. Z. in Göttingen & & \\
\hline
Sept. & 27 & $9^{\rm u}\ 27^{\rm m}\ 57^{\rm s}1$ & $328^{\circ}\ 14^{\prime}\ 35^{\prime\prime}8$ & $-13^{\circ}\ 25^{\prime}\ 54^{\prime\prime}0$ \\
Octob. & 6 & $8\ 51\ 56.5$ & $5\ 12.6$ & $-\phantom{13^{\circ}\ }29\ 6.0$ \\
 & 10 & $8\ 35\ 58.8$ & $1\ 40.7$ & $-\phantom{13^{\circ}\ }30\ 17.8$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher}.\end{flushright}

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-476-letter}{}
\GaussVICitation{.86}{Astronomische Nachrichten. Band XXV. Nr. 582. Seite 95. 1846 November 5.}
\begin{flushright}Göttingen 1846 October 22.\end{flushright}

Gestern Abend habe ich den \textsc{Le Verrier}'schen Planeten am Meridiankreise beobachtet, und ich verfehle nicht, Ihnen das Resultat mitzutheilen:

\begin{center}
1846 Octob. 21.\quad $7^{\rm u}\ 52^{\rm m}\ 13^{\rm s}7$\par
G. A. $=327^{\circ}\ 54^{\prime}\ 7^{\prime\prime}8$\qquad Abw. $-13^{\circ}\ 32^{\prime}\ 50^{\prime\prime}1$
\end{center}

Die Beobachtungen stimmten noch immer sämmtlich sehr gut mit einer Kreisbahn.

\clearpage
\noindent\SourceLeaf{477}%
\makebox[12mm][l]{{\large\bfseries 472}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries NADIRPUNKT.\enspace NEPTUN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\GaussVICitation{.91}{Astronomische Nachrichten. Band XXV. Nr. 579. Seite 43. 44. 1846 December 10.}
\begin{flushright}Göttingen 1846 October 31.\end{flushright}

Wenn man den Nadirpunkt durch das vom Quecksilberhorizonte reflectirte Bild der Fäden bestimmen will, so wünscht man namentlich das Gesichtsfeld einigermassen gleichförmig beleuchtet zu haben. Das war aber früher bei dem Gebrauche einer Lampe nie der Fall. Es zeigte sich vielmehr nur ein etwas undeutliches Bild der Lichtflamme in dem sonst äusserst schwach erhellten Felde.

Ich habe früher mir dadurch geholfen, dass ich das Ocular etwas seitwärts schraubte, so dass nicht der mittelste Faden in der Mitte, sondern seitwärts von der Mitte erschien, etwa so, dass der nächste Faden in der Mitte des Gesichtsfeldes stand. Dadurch erlangte ich den Vortheil, dass jenes Flammenbild die Beobachtungen nicht mehr bedeutend störte. Es ging so besser, als wenn das Ocular concentrisch stand, aber immer noch nicht so gut wie man wünschen konnte. Es war dies also nur ein Palliativ. Radical wird auf folgende Art geholfen.

\begin{center}
\begingroup
\setlength{\unitlength}{1bp}

\endgroup

\end{center}

Durch Versuche überzeugte ich mich bald, dass jenes undeutliche Lichtflammenbild blos durch Reflexion der Lichtflamme von der Linse B entsteht. Dies Bild trägt aber gar nichts dazu bei, die Fäden oder deren von Quecksilber reflectirtes Bild sichtbar zu machen, sondern erschwert dies nur in hohem Grade. Ich nehme also die Linse B ganz heraus. Das Ocular vergrössert dann allerdings etwas weniger, aber immer noch genug, und gibt herrliche scharfe Bilder. Das Ocular z. B. welches ich am Meridiankreise anwende, vergrössert mit A und B 134 mal, mit A allein 96 mal.

Ich habe so, mag ich Lampe oder Tageslicht (letzteres etwa nur vermittelst eines in freier Hand gehaltenen Spiegelstücks) gebrauchen, ein kleines, aber immer noch genügendes, gleichförmig beleuchtetes Feld. Der wesentliche Punkt ist, dass zwischen dem unter $45^{\circ}$ geneigten Spiegel und dem Fadensystem kein Glas sein darf.

\par\Needspace{10\baselineskip}\bigskip
\hypertarget{native-477-lower}{}
\GaussVICitation{.91}{Astronomische Nachrichten. Band XXVI. Nr. 610. Seite 153. 154. 1847 August 30.}
\begin{flushright}Göttingen, 1847 Aug. 15.\end{flushright}

\begin{center}Beobachtungen des Neptun am Meridiankreise von \textsc{Gauss}.\end{center}

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r}
 & Mittlere Zeit & Gerade Aufsteig. & Abweichung \\\hline
1847 Aug. 12 & $12^{\rm u}\ 43^{\rm m}\ 5^{\rm s}9$ & $331^{\circ}\ 34^{\prime}\ 57^{\prime\prime}1$ & $-12^{\circ}\ 18^{\prime}\ 12^{\prime\prime}1$ \\
\hfill 13 & $12\ 39\ 3.8$ & $331\ 33\ 27.0$ & $-12\ 18\ 44.6$ \\
\hfill 14 & $12\ 35\ 1.3$ & $331\ 31\ 50.1$ & $-12\ 19\ 19.5$ \\
\end{tabular}
\end{center}

\clearpage
\noindent\SourceLeaf{478}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries IRIS.\par}%
\makebox[12mm][r]{{\large\bfseries 473}}\par\nobreak\medskip
\GaussVICitation{.95}{Nachrichten der Königl. Gesellsch. d. Wiss. zu Göttingen. Nr. 11. 1847 September 13.}

Von der am 13. August durch Hrn. \textsc{Hind} in London gemachten Entdeckung eines neuen Planeten erhielt ich die erste Kenntniss aus einem Pariser Zeitungsblatt vom 16 August und beobachtete ihn in Folge dieser Mittheilung den 21. August im Meridian. Da jene Nachricht nur zwei um Eine Stunde von einander abliegende Positionen enthalten hatte, so blieb anfangs einige Ungewissheit wegen der Identität, die jedoch bald nachher nach Eingang weiterer englischer Beobachtungen vom 14. und 15 August beseitigt wurde. Seitdem ist der Planet, welchem bekanntlich der Name Iris beigelegt ist, an jedem Abend, wo die Witterung es erlaubt hat, von mir am Meridiankreise beobachtet. Folgende Positionen habe ich bisher erhalten.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|r|r|r}
\multicolumn{2}{c|}{1847} & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Gerade\\Aufsteigung} & \shortstack{Südliche\\Abweichung} \\\hline
August & 21 & $9^{\rm u}\ 52^{\rm m}\ 54^{\rm s}1$ & $297^{\circ}\ 47^{\prime}\ 20^{\prime\prime}8$ & $13^{\circ}\ 42^{\prime}\ 19^{\prime\prime}9$ \\
 & 28 & $9\ 21\ 16.6$ & $296\ 45\ 38.2$ & $13\ 54\ 47.9$ \\
 & 29 & $9\ 16\ 53.3$ & $296\ 38\ 46.6$ & $13\ 56\ 34.2$ \\
Sept. & 4 & $8\ 51\ 12.0$ & $296\ 7\ 14.1$ & $14\ 6\ 3.8$ \\
 & 6 & $8\ 42\ 54.5$ & $296\ 0\ 46.5$ & $14\ 8\ 56.1$ \\
\end{tabular}
\end{center}

Der Planet erschien in diesen Beobachtungen (bei meistens nicht besonders günstiger Luft) nur mit der Helligkeit eines Sternes 9ter Grösse.

Gleich nachdem die Beobachtung vom 28. August reducirt war, unternahm Hr. Prof. \textsc{Goldschmidt} die Berechnung der elliptischen Elemente, wobei er meine beiden Beobachtungen vom 21. und 28. August und eine in Cambridge von Hrn \textsc{Challis} gemachte vom 14. August zum Grunde legte. Folgendes sind seine Resultate.

\begin{center}
\small
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{llr}
\multicolumn{2}{l}{\shortstack[l]{Mittlere Anomalie 1847 August 14. $0^{\rm u}$,\\Mittl. Göttinger Zeit}} & $288^{\circ}\ 53^{\prime}\ 21^{\prime\prime}9$ \\
Länge des Perihels & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $44\ 6\ 49.3$ \\
Länge des aufsteigenden Knoten & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} & $260\ 27\ 58.8$ \\
\multicolumn{3}{l}{beide vom scheinbaren Aequinoctium des 14. August an gerechnet} \\
Mittlere tägliche siderische Bewegung & \mbox{.\ .\ .\ .\ .\ .\ .} & $982^{\prime\prime}5907$ \\
Logarithm der halben grossen Axe & \mbox{.\ .\ .\ .\ .\ .\ .\ .} & $0.3717560$ \\
Excentricität & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $0.2135543$ \\
Neigung der Bahn & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $5^{\circ}\ 29^{\prime}\ 55^{\prime\prime}8$ \\
\end{tabular}
\end{center}

Hr. \textsc{Gould} aus Boston, der sich bei uns mit grossem Eifer den astronomischen Studien widmet, hat gleichfalls aus denselben Beobachtungen eine elliptische Bahn berechnet, die von der obigen wenig verschieden ist. Auch stimmt diese mit den spätern bis jetzt gemachten Beobachtungen noch sehr gut überein.

Zweierlei ist hieraus bereits zu schliessen. Erstens ist die planetarische Natur der Iris, und dass ihre Bahn, eben so wie die der Ceres, Pallas, Juno, Vesta, Asträa und Hebe, zwischen den Bahnen des Mars und des Jupiter liegt, zur Gewissheit gebracht. Zweitens wird voraussichtlich der Planet bei seiner Erscheinung im Jahr 1848 bedeutend heller sein, als im gegenwärtigen.

\noindent Göttingen, den 7. September 1847.\hfill\textsc{Gauss}.

\clearpage
\noindent\SourceLeaf{479}%
\makebox[12mm][l]{{\large\bfseries 474}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries IRIS.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\GaussVICitation{.89}{Astronomische Nachrichten. Band XXVI. Nr. 611. Seite 173. 174. 1847 Sept. 16.}
\begin{center}[Beobachtungen am Meridiankreise von \textsc{Gauss}.]\end{center}

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
Iris: 1847 Aug. 21. & $9^{\rm u}\ 52^{\rm m}\ 54^{\rm s}1$ Gött. m. Z. & $297^{\circ}\ 47^{\prime}\ 20^{\prime\prime}8$ & $-13^{\circ}\ 42^{\prime}\ 20^{\prime\prime}4$ \\
\end{tabular}
\end{center}

Die Antritte an den einzelnen Fäden stimmten nicht besonders, da wegen ziehender Wolken das Gestirn schwer zu sehen war. Unmittelbar darauf dehnten sich die Wolken noch weiter aus, so dass die Culmination von $\alpha$ Steinbock nicht beobachtet werden konnte.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
Neptun 1847 Aug. 17. & $12^{\rm u}\ 22^{\rm m}\ 55^{\rm s}2$ & $331^{\circ}\ 27^{\prime}\ 14^{\prime\prime}1$ & $-12^{\circ}\ 21^{\prime}\ 5^{\prime\prime}0$ \\
\end{tabular}
\end{center}

\par\Needspace{9\baselineskip}\bigskip
\hypertarget{native-479-lower}{}
\GaussVICitation{.91}{Astronomische Nachrichten. Band XXVI. Nr. 613.Seite 193..208. 1847 October 14.}
\begin{center}[Beobachtungen der \emph{Iris} am Meridiankreis von \textsc{Gauss}.]\end{center}
\begin{flushright}Göttingen 1847 Sept. 5.\end{flushright}

Herr \textsc{Gould} hat mir eben die aus meinen Beobb. der Iris vom 21. 28. August, in Verbindung mit der Cambridger vom 14. abgeleiteten Elemente geschickt, die ich Ihnen mitzutheilen eile. --- --- --- ---

Gestern Abend habe ich Iris noch am Meridiankreise beobachtet.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
 & Göttinger M. Z. & AR. & Declination \\\hline
1847 Sept. 4 & $8^{\rm u}\ 51^{\rm m}\ 12^{\rm s}0$ & $296^{\circ}\ 7^{\prime}\ 14^{\prime\prime}1$ & $-14^{\circ}\ 6^{\prime}\ 3^{\prime\prime}8$ \\
\hfill 6 & $8\ 42\ 54.5$ & $296\ 0\ 46.5$ & $-14\ 8\ 56.1$ \\
\hfill 10 & $8\ 26\ 43.6$ & $295\ 53\ 59.8$ & $-14\ 13\ 59.5$ \\
\end{tabular}
\end{center}

Der Planet erschien bei dieser Beobachtung lichtschwächer als bei irgend einer früheren. Die Fäden blieben ganz undeutlich, wenn der Planet sichtbar sein sollte. Viel mag an dem Zustande der Luft gelegen haben, denn alle Sterne erschienen (dem blossen Auge), während der Himmel ganz wolkenfrei war, in mattem nebelichten Lichte.

\begin{center}
\begin{tabular}{l|r|r|r}
Sept. 12 & $8^{\rm u}\ 18^{\rm m}\ 50^{\rm s}5$ & $295^{\circ}\ 53^{\prime}\ 37^{\prime\prime}8$ & $-14^{\circ}\ 16^{\prime}\ 16^{\prime\prime}3$ \\
\end{tabular}
\end{center}

Din Luft war an diesem Abend günstiger als am 10. Dagegen war am 13. die Iris nur im ganz verdunkelten Felde eben zu sehen, und eine Beobachtung unmöglich. Der um etwa $1^{\rm m}\ 40^{\rm s}$ vorangehende auf fast gleichem Parallel stehende Stern 7. 8. Grösse hatte sich noch bei nothdürftiger Beleuchtung beobachten lassen.

\begin{center}
\begin{tabular}{l|r|r|r}
Sept. 19 & $7^{\rm u}\ 52^{\rm m}\ 19^{\rm s}9$ & $296^{\circ}\ 8^{\prime}\ 51^{\prime\prime}1$ & $-14^{\circ}\ 22^{\prime}\ 30^{\prime\prime}0$ \\
\end{tabular}
\end{center}

\clearpage
\noindent\SourceLeaf{480}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries IRIS.\par}%
\makebox[12mm][r]{{\large\bfseries 475}}\par\nobreak\medskip
\GaussVICitation{.95}{Astronomische Nachrichten. Band XXVI. Nr. 616. Seite 241. u. 255. 1847 November 8.}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen 1847 October 11.\end{center}

Ich kann Ihnen heute doch noch eine Meridianbeobachtung der \emph{Iris} mittheilen, nach einer Unterbrechung von vollen drei Wochen. Der Planet war aber wegen seiner Lichtschwäche sehr schwer zu beobachten.

\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{1847 Oct. 10.\quad $6^{\rm u}\ 42^{\rm m}\ 2^{\rm s}6$ M. Z.} \\
Ger. Aufst. & $299^{\circ}\ 13^{\prime}\ 32^{\prime\prime}7$ \\
Abweichung südl. & $14^{\circ}\ 19^{\prime}\ 38^{\prime\prime}6$ \\
\end{tabular}
\end{center}

\textsc{Goldschmidts} Elemente stimmen noch sehr gut. Von der \emph{Sonnenfinsterniss} habe ich nur das Ende beobachten können.

\begin{center}
1847 Oct. 8.\quad $21^{\rm u}\ 39^{\rm m}\ 33^{\rm s}7$ Mittl. Zeit.\\
Herr Prof. \textsc{Goldschmidt} $2^{\rm s}4$ später.
\end{center}

Ausserdem habe ich noch den Eintritt eines Fleckens, d. i. Anfang des Eintritts, oder erste Berührung aufgezeichnet $19^{\rm u}\ 3^{\rm m}\ 40^{\rm s}8$, aber bei so stark wallender Luft, dass das deutliche Sehen sehr dadurch beeinträchtigt wurde. Prof. \textsc{Goldschmidt} hatte $3^{\rm s}7$ weniger.

In einem späteren Schreiben fügte der Herr Geheime Hofrath noch folgende Meridianbeobachtungen der \emph{Iris} hinzu:

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1847 & Mittlere Zeit & Gerade Aufsteig. & Südl. Abweich. \\\hline
October 11 & $6^{\rm u}\ 39^{\rm m}\ 0^{\rm s}6$ & $299^{\circ}\ 27^{\prime}\ 3^{\prime\prime}6$ & $14^{\circ}\ 18^{\prime}\ 39^{\prime\prime}3$ \\
\hfill 13 & $6\ 33\ 1.5$ & $299\ 55\ 18.2$ & $14\ 16\ 11.0$ \\
\hfill 14 & $6\ 30\ 4.2$ & $300\ 9\ 59.4$ & $14\ 14\ 44.5$ \\
\end{tabular}
\end{center}

\par\Needspace{5\baselineskip}\bigskip
\hypertarget{native-480-october21}{}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen 1847 October 21.\end{center}

Ich kann Ihnen noch drei Meridianbeobachtungen der \emph{Iris} schicken; ich schreibe jedoch auch die Beobachtungen vom 13ten und 14ten noch einmal hieher, da die Declinationen in Folge der neuen Nadirbestimmungen eine geringe Aenderung erlitten haben, und ich nicht weiss, ob dieselbe an den Ihnen früher mitgetheilten Zahlen schon angebracht war. Die Angaben von 10 und 11 werden davon nicht afficirt.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1847 & Mittlere Zeit & Gerade Aufsteig. & Südl. Abweich. \\\hline
October 13 & $6^{\rm u}\ 33^{\rm m}\ 1^{\rm s}5$ & $299^{\circ}\ 55^{\prime}\ 18^{\prime\prime}1$ & $14^{\circ}\ 16^{\prime}\ 11^{\prime\prime}4$ \\
\hfill 14 & $6\ 30\ 4.2$ & $300\ 9\ 59.4$ & $14\ 14\ 45.1$ \\
\hfill 15 & $6\ 27\ 8.2$ & $300\ 25\ 1.5$ & $14\ 13\ 17.2$ \\
\hfill 16 & $6\ 24\ 13.9$ & $300\ 40\ 27.1$ & $14\ 11\ 50.3$ \\
\hfill 17 & $6\ 21\ 20.8$ & $300\ 56\ 12.1$ & $14\ 10\ 9.1$ \\
\end{tabular}
\end{center}

Seitdem ist es um die Culminationszeit immer trübe gewesen, was ich um so mehr bedauert habe da ich dadurch verhindert bin, den Planeten in sehr naher Zusammenkunft mit einem Sterne 9ter Grösse aus \textsc{Bessels} Zonen zu sehen (20, 101 \textsc{Weisse}, dem der Planet am 18ten fast auf eine halbe Minute nahe gekommen sein muss). Uebrigens war der Planet wegen seiner grossen Lichtschwäche immer sehr schwer zu beobachten, ich kann aber nicht sagen, dass die grosse Nähe des Mondes am 17ten die Schwierigkeit des Beobachtens grösser gemacht hat, als sie an den frühern Abenden war.

\clearpage
\noindent\SourceLeaf{481}%
\makebox[12mm][l]{{\large\bfseries 476}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries FLORA.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\GaussVICitation{.86}{Astronomische Nachrichten. Band XXVI. Nr. 622. Seite 352. 1848 Januar 10.}

Von Herrn Geheimen Hofrath \textsc{Gauss} habe ich folgende Beobachtungen der \emph{Flora} am Göttinger Meridiankreise erhalten.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r r r|r|r}
Dec. 10 & $11^{\rm u}$ & $11^{\rm m}$ & $4^{\rm s}0$ & $66^{\circ}\ 47^{\prime}\ 26^{\prime\prime}2$ & $+14^{\circ}\ 22^{\prime}\ 50^{\prime\prime}1$ \\
\hfill 11 & & $6$ & $7.9$ & $66\ 32\ 5.4$ & $14\ 25\ 42.6$ \\
\hfill 12 & & $1$ & $11.0$ & $66\ 16\ 59.9$ & $14\ 28\ 40.0$ \\
\end{tabular}
\end{center}

Der Herr Geheime Hofrath \textsc{Gauss} bemerkt, dass die AR. am 10. etwas weniger zuverlässig als die am 11. sei, und dass Flora viel heller als Iris erscheine. Die Beobachtungen konnten mit voller Beleuchtung gemacht werden, und der Planet gewährt über $\rho$ Tauri, welcher einige Minuten nördlicher ihm um $7^{\rm s}$ folgte, einen schönen Anblick.

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-481-january4}{}
\GaussVICitation{.86}{Astronomische Nachrichten. Band XXVI. Nr. 623. Seite 367. 1848 Januar 17.}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen 1848 Januar 4.\end{center}

Nach langer Unterbrechung hatte sich gestern der Himmel, obwohl nur auf kurze Zeit aufgeklärt, und ich bin dadurch in den Stand gesetzt worden, wieder eine Meridianbeobachtung der \emph{Flora} zu machen, die ich Ihnen hier mittheile.

\begin{center}
Beobachtung der Flora.\\[3pt]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 & M. Z. in Göttingen & Ger. Aufsteig. & Abweichung \\\hline
Januar 3 & $9^{\rm u}\ 20^{\rm m}\ 4^{\rm s}2$ & $62^{\circ}\ 37^{\prime}\ 13^{\prime\prime}8$ & $+15^{\circ}\ 59^{\prime}\ 24^{\prime\prime}6$ \\
\end{tabular}
\end{center}

Prof. \textsc{Goldschmidts} Elemente weichen davon ab (nach seiner Rechnung)

\begin{center}
$+18^{\prime\prime}2$ in gerader Aufsteigung.\qquad $+2^{\prime\prime}4$ in der Declination.
\end{center}

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-481-january10}{}
\GaussVICitation{.89}{Astronomische Nachrichten. Band XXVII. Nr. 625. Seite 13..16. 1848 Januar 29.}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen 1848 Januar 10.\end{center}

Flora habe ich am 5ten im Meridian beobachtet.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 Januar 5 & $9^{\rm u}\ 11^{\rm m}\ 44^{\rm s}8$ & $62^{\circ}\ 30^{\prime}\ 18^{\prime\prime}1$ & $+16^{\circ}\ 9^{\prime}\ 45^{\prime\prime}2$ \\
\end{tabular}
\end{center}

Die Abweichung der \textsc{Goldschmidt}schen Elemente ist $+16^{\prime\prime}4$, $+3^{\prime\prime}5$. Am 3ten fand ich sie zwar bedeutend schwächer als im December v. J., aber doch noch hell genug, dass sie wohl fast volle Beleuchtung ertragen haben würde. Am 5ten musste ich die Beleuchtung sehr dämpfen. In der That vertrug der Planet kaum nur geringe Feldbeleuchtung, was ich dem Zustande der Luft zuschrieb, da auch die Fixsterne sehr unreine und unruhige Bilder gaben. Jedenfalls steht die Beobachtung vom 5ten der vom 3ten an Genauigkeit nach.
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{482}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GRAHAM’S PLANET.\par}%
\makebox[12mm][r]{{\large\bfseries 477}}\par\nobreak\medskip
\begin{center}
\parbox{.80\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXVII. Nr. 639. Seite 235. 236. 1848 Juni 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen 1848 Mai\raisebox{.35ex}{,} 22.\end{flushright}

Den neuen Planeten habe ich gleich am Tage des Empfanges Ihrer Benachrichtigung am Meridiankreise beobachtet, und auch zwei Tage nachher noch einmal. Das erste mal war der Planet sehr lichtschwach, aber das zweite mal, wo die Luft mit Moorrauch erfüllt war, war diese Schwäche so gross, dass die Beobachtung nur wenig Vertrauen verdient. Indessen setze ich doch beide her.

\begin{center}
\textsc{Graham}'s Planet.\\[3pt]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 & Göttinger m. Z. & AR. & Decl. \\\hline
Mai 9 & $11^{\rm u}\ 31^{\rm m}\ 3^{\rm s}95$ & $220^{\circ}\ 38^{\prime}\ 6^{\prime\prime}6$ & $-11^{\circ}\ 57^{\prime}\ 48^{\prime\prime}2$ \\
\hfill 11 & $11\ 21\ 14.7$ & $220\ 8\ 40.5$ & $-11\ 53\ 10.3$ \\
\end{tabular}
\end{center}

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-482-june4}{}
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXVII. Nr. 641. Seite 265. 266. 1848 Juni 29.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen 1848 Juni 4.\end{flushright}

Meinen beiden Ihnen am 22. Mai übersandten Beobachtungen des \textsc{Graham}schen Planeten kann ich nur noch eine, gleichfalls am Meridiankreise gemachte, beifügen:

\begin{center}
1848 Mai 24.\quad $10^{\rm u}\ 18^{\rm m}\ 39^{\rm s}0$ M. Z.\\
G. A. $217^{\circ}\ 15^{\prime}\ 58^{\prime\prime}8$\qquad Abw. $11^{\circ}\ 29^{\prime}\ 29^{\prime\prime}65$ Südl.
\end{center}

Der Planet war fast noch schwerer zu beobachten als am 11ten. Da jedoch nun der Zeitraum fast verdoppelt war, so habe ich den Herrn Professor \textsc{Goldschmidt} sogleich nachher zu einer neuen Berechnung der Bahn veranlasst, wovon folgende Elemente das Resultat sind:

\begin{center}
\textsc{Graham}'s Planet.\\[3pt]
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche, Mittl. Länge 1848 Mai 1. $0^{\rm u}$ M. Z. Berl. \mbox{.\ .} & $215^{\circ}\ 23^{\prime}\ 57^{\prime\prime}6$ \\
Perihel \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $71\ 41\ 23.9$ \\
Aufsteigender Knoten \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $68\ 29\ 31.5$ \\
\multicolumn{2}{l}{\quad Alle drei vom mittl. Aequinoctium 1848 Mai 1 gezählt.} \\
Neigung der Bahn \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $5\ 35\ 23.2$ \\
Excentricitätswinkel \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $7\ 6\ 17.7$ \\
Logarithmus der halben grossen Axe \mbox{.\ .\ .\ .\ .\ .\ .} & $0.3776396$ \\
Mittlere tägliche siderische Bewegung \mbox{.\ .\ .\ .\ .\ .} & $962^{\prime\prime}8247$ \\
\end{tabular}
\end{center}

Gegründet waren diese Elemente auf die \textsc{Graham}'sche Beobachtung vom 26. April, die Berliner vom 11. Mai, und die meinige vom 24. Mai. Herr Prof. \textsc{Goldschmidt} hat diese Elemente mit allen mir bisher bekannt gewordenen Meridianbeobachtungen verglichen; ich lege diese Vergleichung auf einem besondern Blatt bei. In meinen Beobachtungen am Meridiankreise ist ein Stillstand eingetreten, da das Instrument einer daran vorzunehmenden Abänderung wegen jetzt abgenommen ist.
\par\GaussVIGathering{VI.}{95}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{483}%
\makebox[12mm][l]{{\large\bfseries 478}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VICTORIA.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\parbox{.85\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXVIII. Nr. 650. Seite 23. 1848 November 2.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen, 1848 August 19.\end{flushright}

Den Meridiankreis habe ich erst Ende Juli wieder aufstellen können, und die Zeit wahrgenommen, wo es noch möglich war, den \textsc{Hind}schen Stern im Meridian zu beobachten. Meine Beobachtung gab:

\begin{center}
1848 Juli 30.\quad Ger. Aufst. $16^{\rm u}\ 51^{\rm m}\ 1^{\rm s}77$\\
Südl. Abw. $12^{\circ}\ 39^{\prime}\ 10^{\prime\prime}6$
\end{center}

Prof. \textsc{Goldschmidt} hatte schon aus frühern den mittleren Ort bestimmt

\begin{center}
für 1848 Jan. 1.\quad Ger. Aufst. $16^{\rm u}\ 50^{\rm m}\ 59^{\rm s}06$\\
Abw. $-12^{\circ}\ 39^{\prime}\ 17^{\prime\prime}3$
\end{center}

und hat jetzt sämmtliche uns bekannt gewordene Beobachtungen damit verglichen; \mbox{---\quad---\quad---}

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-483-parthenope}{}
\begin{center}
\parbox{.79\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXX. Nr. 719. Seite 374. 1850 Juni 20.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{center}Beobachtungen und Elemente der Parthenope.\end{center}

Herr Geh. Hofrath \textsc{Gauss} hat Parthenope am Meridiankreise der Göttinger Sternwarte beobachtet,

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
 & Mittlere Zeit & AR. & Südl. Abw. \\\hline
Mai 31 & $10^{\rm u}\ 27^{\rm m}\ 38^{\rm s}$ & $225^{\circ}\ 52^{\prime}\ 38^{\prime\prime}4$ & $9^{\circ}\ 48^{\prime}\ 3^{\prime\prime}7$ \\
\end{tabular}
\end{center}

Die Luft war in den dem Horizonte näheren Schichten etwas trübe, und unter schwächster Fadenbeleuchtung waren die Antritte nur schwer zu erkennen.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
Juni 2 & $10^{\rm u}\ 18^{\rm m}\ 1^{\rm s}6$ & $225^{\circ}\ 30^{\prime}\ 3^{\prime\prime}6$ & $9^{\circ}\ 45^{\prime}\ 59^{\prime\prime}8$ \\
\end{tabular}
\end{center}

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-483-victoria}{}
\begin{center}
\parbox{.77\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXXI. Nr. 740. Seite 305. 1850. Nov. 22.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{flushright}Göttingen 1850 October 31.\end{flushright}

Ich übersende Ihnen, mein theuerster Freund, meine drei Meridianbeobachtungen der \emph{Victoria}, deren Schärfe, abgesehen von der Schwierigkeit des Beobachtens im, wenn auch nur wenig, beleuchteten Felde, dadurch etwas beeinträchtigt ist, dass die Reductionselemente immer erst aus entferntern Beobachtungen genommen werden konnten.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r}
1850 & Göttinger m. Z. & Gerade Aufsteig. & Abweichung \\\hline
Sept. 30 & $10^{\rm u}\ 54^{\rm m}\ 19^{\rm s}7$ & $352^{\circ}\ 52^{\prime}\ 43^{\prime\prime}4$ & $11^{\circ}\ 16^{\prime}\ 48^{\prime\prime}3$ N. \\
Oct. 12 & $10\ 0\ 49.7$ & $351\ 17\ 39.6$ & $9\ 5\ 23.0$ \\
\hfill 20 & $9\ 27\ 25.9$ & $350\ 48\ 27.6$ & $7\ 45\ 38.6$ \\
\end{tabular}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{484}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries SONNENFINSTERNISS.\enspace PSYCHE.\par}%
\makebox[12mm][r]{{\large\bfseries 479}}\par\nobreak\medskip
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXXIII. Nr. 771. Seite 47. 1851 August 28.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{center}Beobachtung der \emph{Sonnenfinsterniss} 1851 Juli 28. auf der Göttinger Sternwarte.\end{center}

\begin{center}
\begin{tabular}{lrl}
Anfang & $2^{\rm u}\ 53^{\rm m}\ 37^{\rm s}4$ & \textsc{Gauss} \\
 & \mbox{---\quad---}\quad $39.4$ & \textsc{Westphal} \\
 & \mbox{---\quad---}\quad $40.4$ & \textsc{Klinkerfues} \\
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{lrl}
Ende & $5^{\rm u}\ 0^{\rm m}\ 0^{\rm s}6$ & \textsc{Gauss} \\
 & \mbox{---\quad---}\quad $1.6$ & \textsc{Westphal} \\
 & \mbox{---\quad---}\quad $2.6$ & \textsc{Klinkerfues} \\
\end{tabular}
\end{center}

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-484-psyche}{}
\begin{center}
\parbox{.83\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten. Band XXXV. Nr. 818. Seite 17. 1852 Juli 27.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{center}Elemente der \emph{Psyche} nebst Bemerkungen über die Bestimmung der Bahn dieses Planeten.\end{center}

Für die Psyche ist, wegen der so sehr geringen Neigung der Bahn, eine Bestimmung aus drei Beobachtungen durchaus nicht geeignet scharfe Resultate zu geben, wie dies auch die von verschiedenen Rechnern auf diese Art erhaltenen Elemente bestätigen. Ich habe daher Herrn \textsc{Klinkerfues} veranlasst, eine neue Bestimmung auf vier Oerter zu gründen, nach der in der Th. M. C. C. entwickelten, aber wie es scheint bisher wenig oder gar nicht zur Anwendung gebrachten Methode. Ich lege seine Elemente hier bei, zugleich mit der Vergleichung mit allen uns bekannt gewordenen Beobachtungen.

Interessant ist die nahe Uebereinstimmung mit \textsc{Hind}'s Schätzung vom 29. Januar, so dass an der Identität des damals von \textsc{Hind} gesehenen Sterns mit dem 7 Wochen später von \textsc{Gasparis} entdeckten Planeten nicht mehr zu zweifeln ist. Wenn Herr \textsc{Hind} etwas näheres über seine damalige Aufzeichnung mittheilen wollte, namentlich über die Stunde und über den Grad von Genauigkeit, welchen er seiner Schätzung beilegt, so würde wahrscheinlich die Mitzuziehung dieser Wahrnehmung zu einer neuen Berechnung die Genauigkeit des Resultats noch merklich erhöhen können.

\Needspace{17\baselineskip}
\begin{center}
Elemente der Psyche.\\
Epoche: März 31.0 mittlere Zeit Berlin.
\end{center}
\[
\text{Mittlere Länge}=151^{\circ}\ 32^{\prime}\ 5^{\prime\prime}56
\]
\[
\left.\begin{array}{rcl}
\pi &=& 6\ 20\ 2.86 \\
\AscendingNode &=& 150\ 33\ 5.86
\end{array}\right\}\quad\text{Mittl. Aequin. 1852.0}
\]
\[
\begin{array}{rcl}
i &=& 3\ 2\ 16.06 \\
\varphi &=& 6\ 38\ 32.80 \\
\log e &=& 9.0632320 \\
\log a &=& 0.4693195 \\
\mu &=& 701^{\prime\prime}4993
\end{array}
\]

Vorstehende Elemente sind aus 4 Normal-Oertern von März 19, April 14, April 30 und Mai 14 berechnet.

Unter den unten [hier nicht abgedruckten] mit diesem Systeme verglichenen Beobachtungen befindet sich auch die von Herrn \textsc{Hind} am 29. Januar gemachte Schätzung. Bei Unkenntniss der Zeit, welcher sie entspricht, ist angenommen, dieselbe sei etwa Berliner Mitternacht gewesen. Für diese Zeit ist die stündliche Bewegung des Planeten $22^{\prime\prime}75$ nach West und $10^{\prime\prime}25$ nach Nord.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{485}%
\makebox[12mm][l]{{\large\bfseries 480}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PSYCHE.\enspace COMETEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent[Die in den Astronomischen Nachrichten abgedruckten Auszüge aus späteren Briefen von \textsc{Gauss}

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llrlrlll}
nemlich & Band & 36 & Nr. & 864 & Göttingen & 1853 & Juni 12 \\
 & & 37 & & 875 & & 1853 & September 3 \\
 & & 37 & & 885 & & 1853 & December 2 \\
 & & 37 & & 888 & & 1853 & December 16 \\
 & & 38 & & 910 & & 1854 & Juni 30 \\
\end{tabular}
\end{center}

\noindent enthalten Mittheilungen der von \textsc{Klinkerfues}, \textsc{Westphal} und \textsc{Winnecke} auf der Sternwarte in Göttingen zu jener Zeit ausgeführten Beobachtungen so wie der Entdeckungen von Cometen durch \textsc{Klinkerfues}.

\begin{flushright}\textsc{Schering}.]\end{flushright}
\par\vspace{3\baselineskip}
\begin{center}
\rule{.26\linewidth}{.3pt}
\end{center}

\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Beurtheilungen und Anzeigen nicht eigner Schriften}{orig-beurtheilungen}\hypertarget{orig-beurtheilungen}{}\zlabel{orig-beurtheilungen}
\SourceLeaf{486}
\begin{center}
\vspace*{.22\textheight}
{\Large BEURTHEILUNGEN UND ANZEIGEN\par}
\vspace{14mm}
NICHT EIGNER\par
\vspace{14mm}
{\Large S C H R I F T E N.\par}
\end{center}
\GaussVIGathering{VI.}{96}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{487}\null\par
\clearpage
\thispagestyle{empty}
\SourceLeaf{488}
\begin{center}
{\large ROHDE. UEBER DIE MASSEN DER PLANETEN.\par}
\end{center}
\begin{center}
\parbox{.84\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
v. \textsc{Zach}. Monatliche Correspondenz. Band XII. Seite 413 . . 419. 1805. October.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\begin{center}Gutachten eines andern Recensenten über die Abhandlung des Hauptmann \textsc{Rohde} über die Massen der Planeten, aus einem Briefe desselben gezogen.\end{center}

\noindent --- --- --- Die --- --- --- Vertheidigung des Hauptmanns \textsc{Rohde}, die Sie mir gefälligst mitgetheilt haben, hat mir zwar als ein Muster einer, für eine schlechte Sache noch viel schlechtern Vertheidigung einigen Spass gemacht; indessen bedaure ich doch, dass ich gewissermassen mit Schuld bin, einen so undankbaren Streit veranlasst zu haben. Meine Hoffnung, dass eine Zurechtweisung den Hauptmann \textsc{Rohde} wenigstens vorsichtiger machen würde, ist nicht eingetroffen, und seine unüberlegte Antwort, die er so voreilig hat drucken lassen, ist wieder voll neuer Beweise seiner --- --- --- --- --- Nicht um Ihrer Antwort vorzugreifen (denn wahrscheinlich haben Sie diese bereits vollendet, und die Gründlichkeit und überall hervorleuchtende innige Selbstüberzeugung in jener Recension sind Bürge, dass niemand diese besser vertreten kann, als Sie selbst), sondern hauptsächlich weil Sie meine Meinung über diese Antikritik zu wissen verlangen, will ich mich noch einmal mit Ihnen über diese Sache unterhalten.

Meine Ansicht von diesem Streite ist folgende: Sie haben in Ihrer Recension, ohne bestreiten zu wollen, dass \textsc{Rohde}'s Methode, die Planeten-Massen zu bestimmen, in abstracto oder blos theoretisch genommen, richtig und zuverlässig sein könne, behauptet und bewiesen,

1) dass \textsc{Rohde} sie bei der Ceres und Pallas ganz falsch angewandt habe, und also schon um deswillen seine Resultate dafür gar nichts werth sein können;

2) dass es bei dem heutigen Zustande der practischen Astronomie nicht möglich ist, die mittlern Abstände der Planeten so genau zu bestimmen, als zu dieser Methode erforderlich wäre, ausser wenn man sie aus der Umlaufszeit mit Rücksicht auf ihre Massen berechnet.

Eine Vertheidigung, wie die des Hauptmanns \textsc{Rohde} gegen 1) ist mir doch noch nie vorgekommen; sie heisst mit andern Worten: \emph{`da meine Methode, wie der Recensent in 2) bewiesen hat, doch ganz unbrauchbar und ohne practischen Werth ist, so wäre es lächerlich gewesen, bei ihrer Anwendung noch besondere Sorgfalt aufzuwenden.'} Unglücklicher Weise hat er hierbei wieder einen neuen schülerhaften Fehler begangen; er schliesst so: das Vorrücken der Nachtgleichen beträgt in einem Jahre 0.01419 in Zeit, also in 1684 Tagen noch nicht 0.07 Tage. So etwas würde man einem Anfänger in der Astronomie nicht verzeihen: das Vorrücken der Nachtgleichen in einem Jahre ist 50$^{\prime\prime}$ und die Sonne braucht 0.014 Tage, um es nachzuholen, also braucht diese 0.07 Tage, um das Vorrücken von 1684 Tagen einzubrin-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{489}%
\makebox[12mm][l]{{\large\bfseries 484}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BEURTHEILUNG.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent gen; aber die Ceres braucht dazu mehr, als 0.3 Tage, und so viel ist der siderische Umlauf länger als der tropische.

Alles, was \textsc{Rohde} gegen 2) vorbringt, ist durchaus nichts sagendes Geschwätz, was gar nicht zur Sache gehört; er meint, da die Beobachtungskunst heutiges Tages so sehr vervollkommnet sei, dass die sechste Decimale bei den mittlern Abständen als zuverlässig angesehen werden könne; allein es ist eine bekannte Sache, dass alle in den astronomischen Werken vorkommende Angaben von mittlern Distanzen der Planeten sowohl als des \textsc{Halley}'schen Cometen aus den Umlaufszeiten berechnet sind, entweder mit oder ohne Rücksicht auf die Massen. Die in \textsc{La Place} \emph{Exposition du Système du Monde} etc. befindlichen Angaben durfte also \textsc{Rohde} gar nicht brauchen, und es ist demnach eine leere Einbildung, wenn er behauptet, die Uebereinstimmung seiner Resultate bei denjenigen Planeten, die Trabanten haben, mit den hieraus gefundenen, bestätige die Gültigkeit seiner Methode.

Uebrigens scheint \textsc{Rohde} die Nichtigkeit seiner Antwort selbst gefühlt zu haben (das Gegentheil wäre auch, wenn man nicht die sonderbarsten Voraussetzungen annehmen wollte, unbegreiflich), denn er sucht einzulenken, und den Schein anzunehmen, als habe er gar nicht zur Absicht gehabt, bessere Bestimmungen der Planetenmassen zu liefern, sondern er habe blos eine gegen jeden Einwurf sichere, streng richtige Methode gesucht, ohne sich darum zu bekümmern, ob die Elemente und Data dazu jetzt schon mit hinreichender Genauigkeit durch die Beobachtungen gefunden werden könnten. Hierüber sind nun drei Bemerkungen zu machen:

\noindent I) \emph{Ist dieses Vorgeben nicht wahr}, denn der H. \textsc{Rohde} behauptet zu Ende seiner Abhandlung ganz deutlich, alle Perturbations-Rechnungen, die man bisher in Ansehung der Planeten Mercur, Mars und Venus angestellt hat, seien nichts werth, theils weil man ihre Massen ganz unrichtig angenommen, theils weil man die ohne Vergleich grossen Einwirkungen der Ceres, Pallas und Juno habe vernachlässigen müssen; ferner, er habe nicht durch langsame Mittheilung im Manuscript, sondern auf dem schnellen Wege des Druckes die Astronomen von seiner wichtigen Entdeckung benachrichtigen wollen, damit ja gleich alles, was rechnen könnte, sich vereinigte, mit seinen neuen Massen-Angaben die Perturbationsrechnungen ganz umzugestalten, \emph{pour accélérer de tous côtés la récolte, à laquelle les forces d'un seul homme ne suffisent pas, et les miennes point du tout} (gewiss das wahrste in der ganzen Abhandlung), \emph{vû la grande quantité de combinaisons analytiques nouvelles etc.}

\noindent II) Nicht blos, um den mittlern Abstand eines Planeten, ohne ihn aus der Umlaufszeit zu berechnen, sondern überhaupt, um irgend einen Abstand aus Beobachtungen zu finden, gibt es kein anderes Mittel, als dass man ihn in dem allbekannten Dreiecke, wo die drei Winkel die Commutation, Elongation und jährliche Parallaxe und dabei die Entfernung der Sonne von der Erde als bekannte Seite angenommen werden, trigonometrisch berechnet; die Winkel findet man durch die Länge der Sonne und durch die geocentrische und heliocentrische Länge des Planeten, letztere muss aus den Tafeln berechnet werden; bekanntlich kann man aber bei keinem Planeten die Richtigkeit dieser berechneten Länge auf 5$^{\prime\prime}$ und mehr verbürgen; eben so wenig ist die geocentrische beobachtete Länge der Sonne und der Planeten innerhalb ein paar Secunden erhalten; diese Angaben sind nur sehr geringe angeschlagen und leicht kann man hieraus für die verschiedenen Planeten die Resultate ziehen, die zeigen, dass die hieraus bei den Distanzen entstehenden Fehler gegen die erforderliche Genauigkeit enorm sind, und \textsc{Rohde}'s Methode ganz unbrauchbar machen.

Ist \textsc{Rohde} aus diesem Schlupfwinkel vertrieben, so wird er sich begnügen zu sagen, dass seine Methode doch theoretisch richtig sei, und dass doch vielleicht nach Jahrtausenden, wenn die Beobachtungen zehn oder hundertmal genauer sind, als jetzt, ihre Anwendung möglich sein würde. Dagegen bemerke ich nun

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{490}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ROHDE.\enspace ÜBER DIE MASSEN DER PLANETEN.\par}%
\makebox[12mm][r]{{\large\bfseries 485}}\par\nobreak\medskip
III) \textsc{Rohde}'s Methode ist auch theoretisch genommen, falsch, führt in unvermeidliche Zirkel und ist folglich ganz und gar unbrauchbar.

Ich habe schon vorhin bemerkt, dass, um den Abstand eines Planeten aus Beobachtungen zu finden, nothwendig der gleichzeitige Abstand der Sonne von der Erde erfordert wird, und je genauer jener sein soll, je genauer muss auch dieser bekannt sein; daher müssen nicht nur die Elemente des Sonnenlaufs aufs genaueste bekannt sein, sondern auch alle Störungen, die den Abstand der Sonne von der Erde afficiren, also namentlich auch die durch den Planeten selbst, dessen Abstand man bestimmen will, also (und dieses ist die \emph{Pointe} der Sache) muss dessen Masse schon bekannt sein; ist sie es nicht, so sind die Störungsgleichungen für den Abstand der Sonne von der Erde unvollständig, so ist dieser Abstand falsch, so ist der berechnete Abstand des Planeten von der Sonne falsch, so ist der mittlere Abstand falsch, der auf einen oder mehrere wahre gebaut ist. Ein Beispiel wird die Sache einleuchtend machen.

Gesetzt, es wollte jemand nach \textsc{Rohde}'s Methode die Masse des Mars bestimmen; um dessen mittlern Abstand aus Beobachtungen zu bestimmen, müsste er einen oder mehrere wahre haben, dazu braucht er die Sonnenabstände von der Erde. In unsern ältern Sonnentafeln fehlen nun aber, weil die Masse des Mars unbekannt, alle von diesem Planeten abhängige Gleichungen, (in Freiherrn von \textsc{Zach}'s neuesten Sonnentafeln Arg. IV. u. Arg. XV). Also blos wegen dieses Mangels würde der Abstand der Erde von der Sonne um $0.0000058 + 0.0000011 = 0.0000069$ fehlerhaft sein können, der daraus entspringende Fehler beim Abstand des Mars von der Sonne würde in demselben Verhältniss grösser sein, als dieser Abstand jenen übertrifft, also über $0.00001$ betragen. Man muss es dem Hauptmann \textsc{Rohde} selbst zu berechnen überlassen, welchen Einfluss ein solcher Fehler im Abstande auf die Masse haben würde; auch schweige ich davon, dass man, um nach \textsc{Rohde}'s Methode die Masse eines Planeten zu finden, nicht nur diese selbst schon haben müsste, sondern auch die aller andern Planeten, weil man sonst weder eine genaue Theorie der Erde haben könnte (um den Abstand der Sonne von der Erde zu berechnen) noch eine genaue Theorie des Planeten selbst, dessen heliocentrische Länge man aus den Tafeln nehmen müsste, und dessen wirkliche Abstände man nicht anders zur Findung des mittlern brauchen könnte, als wenn sie vorher von dem Einfluss aller fremden Perturbationen degagirt und so rein elliptisch gemacht wären. Doch genug und schon viel zu viel über dieses unreife Product.

\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-490-lower}{}
\label{native-490-lower}
\begin{center}
\parbox{.70\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XIV. Seite 56. 57. 1806 Juli.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}
Ueber \textsc{La Place}'s Ausdruck für Höhenmessungen durch Barometer. Aus einem Schreiben eines \emph{alten} Recensenten [v. \textsc{Lindenau}.]
\end{center}

\begin{flushright}
--- --- --- 1806 Mai 18.
\end{flushright}

--- --- Ueber Ungereimtheiten fällt mir \textsc{Rohde}'s letzte in der M.\,C. recensirte Abhandlung wieder bei, über welche ich und N.\,N. in unsern Urtheilen differirten und wo N.\,N. die ganze Methode auch theoretisch für falsch erklärte, was ich nicht that. Hierüber schreibt er [\textsc{Gauss}] mir nun folgendes:

`Auf einen in Ihrem vorletzten Briefe geäusserten Zweifel muss ich noch einmal zurückkommen. Sie finden nemlich meine Gründe, warum ich \textsc{Rohde}'s Methode auch theoretisch für falsch erklärt habe, zwar einleuchtend, indessen äussern Sie doch, dass der Umstand, dass \textsc{Rohde}'s Ausdruck mit einem bekannten übereinstimme, Sie bedenklich gemacht hätte, die Methode unbedingt für falsch zu erklären.
\par
\GaussVIGathering{VI.}{97}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{491}%
\makebox[12mm][l]{{\large\bfseries 486}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BEURTHEILUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Mir deucht, dass hier blos ein kleiner Missverstand zum Grunde liege. Ich habe nemlich nicht die von \textsc{Rohde} gebrauchte Formel für falsch erklärt, sondern sein Unternehmen mit Hülfe einer zwar wahren Formel ein Element zu bestimmen. was sich durch diese Formel nicht bestimmen lässt.'

Hiemit bin ich nun auch mit N. N. einverstanden. Ich hätte diesen Umstand nicht erwähnt, wenn Hauptmann \textsc{Rohde} nicht wieder Gelegenheit dazu gegeben hätte etc.

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-491-lindenau}{}
\label{native-491-lindenau}
\begin{center}
[VON LINDENAU AN GAUSS.]

[In \textsc{Gauss} Nachlass.]
\end{center}

\begin{flushright}Altenburg den 17. Febr. 1806.\end{flushright}

--- --- --- Ich theilte den Brief, in dem Ew. Wohlgeboren mir Ihr Gutachten über die \textsc{Rohden}'sche Antikritik zu communiciren die Güte hatten, Hrn. Obh. \textsc{von Zach} mit, der sich, wie Sie aus der M. C. werden ersehen haben, veranlasst fand, den ganzen Brief einzurücken, was, wie ich hoffe, Ihrer Willensmeinung nicht entgegen sein wird. --- ---

Noch muss ich eines kleinen Zweifels erwähnen, der mir bei dieser Gelegenheit beigegangen ist. Ew. Wohlgeb. erklären \textsc{Rohdens} Methode auch in \emph{theoretischer} Hinsicht für falsch, und die von Ihnen hiefür beigebrachten Gründe sind mir allerdings ganz einleuchtend. Bedenke ich dagegen auf der andern Seite, dass \textsc{Rohdens} Ausdruck, wie ich in meiner Beantwortung gezeigt habe, mit dem bekannten Verhältniss zwischen Massen, Umlaufszeiten und mittlern Entfernungen, analog ist, so machte mich dies wieder bedenklich jene Methode unbedingt für falsch zu erklären. --- ---

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-491-zach}{}
\label{native-491-zach}
\begin{center}
VON ZACH AN GAUSS.
\end{center}

\begin{flushright}Eisenberg den 6. April 1807.\end{flushright}

Sie haben mich, verehrungswürdigster Freund, durch die gefällige Uebersendung der \textsc{Güssmann}schen Broschüre unendlich aber noch mehr durch Ihre gründliche Beurtheilung verpflichtet. Ich werde solche in das unter der Presse befindliche Maiheft, jedoch wie Sie wünschen, mit Verschweigung Ihres Namens bringen, so gern ich meinerseits gewünscht hätte diesen ausstellen zu dürfen; allein natürlich muss und werde ich jederzeit Ihren Willen und Ihre Ruhe respectiren. Ich bin schon zufrieden, dass Sie meiner Bitte Gehör gegeben, und meine Vorstellung gegründet finden, dass man so böse und boshafte Menschen, wie die Socii unseres P. \textsc{Güssmann}'s sind, in ihrer wahren Gestalt darstellen muss, um manchen verdienten Mann bei Ehren zu erhalten, und bei nicht gehörig unterrichteten Personen vor Nachtheil und Schaden zu bewahren. Ein solches verdienstliches und gutes Werk haben Sie, Verehrtester, nicht nur für die gute Sache, sondern auch für Ihre guten Freunde unternommen. Nicht nur diese, sondern alle wohldenkenden Menschen werden Ihnen dieses ewig Dank wissen. --- --- ---

\expandafter\def\csname HistoricalNoteText491\endcsname{\emph{Ueber die Berechnung der Cometenbahnen.} \emph{Von} \textsc{Franz Güssmann}. \emph{Wien, bei Joh. Thom. Edlen von Trattnern}, 1803. 4to. 43 Seiten; mit einer Kupferplatte. Eigentlich hätte wohl eine so armselige}
\par\bigskip
\Needspace{10\baselineskip}
\hypertarget{native-491-lower}{}\label{native-491-lower}
\begin{center}\parbox{.85\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Monatliche Correspondenz. Band XV. Seite 452..460. 1807 Mai.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}
\begin{center}Auszug aus einem Schreiben.\end{center}
\begin{flushright}--- --- --- den 10. März 1807.\end{flushright}

--- --- --- Hierbei habe ich die Ehre, Ihnen die verlangte Brochüre\HistoricalNote{491} von \textsc{Güssmann} zu übersen-\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{492}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GÜSSMANN.\enspace COMETENBAHNEN.\par}%
\makebox[12mm][r]{{\large\bfseries 487}}\par\nobreak\medskip
\noindent den. Einer ausführlichen und detaillirten Beantwortung ist sie wohl nicht werth; diese könnte nur dadurch interessant werden, dass man zwischen den Methoden von \textsc{Olbers} und \textsc{Boscovich} eine Parallele zöge und die Vorzüge, welche die erstere vor der letztern in Ansehung der grössern Bequemlichkeit hat, in's Licht stellte. Man kann von diesen Vorzügen, \textsc{Boscovich}'s Ruhm unbeschadet, sehr überzeugt sein, allein von diesem Ruhme kommt natürlich seinem Ordensbruder nichts zu gut. Die Würdigung von des letztern Brochüre, die keineswegs dazu geeignet ist, bei dieser Untersuchung mit in Betrachtung zu kommen, wird also wohl schicklicher davon getrennt bleiben.

Auf die ungezogenen, armseligen, zur Sache gar nicht gehörenden Einfälle sich nur mit einem Worte einzulassen, würde Ihrer und des Dr. \textsc{Olbers} sehr unwürdig sein. Ich begnüge mich, nur die Hauptpunkte heraus zu heben, womit er Unkundigen etwas gegen Dr. \textsc{Olbers} Methode gesagt zu haben scheinen könnte.

\textsc{Güssmann}'s vornehmster Angriff ist gegen Dr. \textsc{Olbers} Formel gerichtet, womit das Verhältniss der curtirten Abstände in der ersten und dritten Beobachtung bestimmt wird. \textsc{Güssmann} gibt dann in \emph{seiner Manier} eine Ableitung, worin er denn eine Menge Ungereimtheiten und Fehler findet; allein eine solche Ableitung wird Dr. \textsc{Olbers} nicht für die seinige erkennen, und jeder, der des letztern klaren Vortrag mit \textsc{Güssmann}'s wunderlicher Confusion der Begriffe vergleicht, wird dazwischen gar keine Uebereinstimmung finden. Ich weiss nicht, ob ich diese durchgängige Entstellung des \textsc{Olbers}'schen Vortrags für \emph{absichtlich} halten, oder glauben soll, dass \textsc{Güssmann} ihn selbst nicht verstanden habe. Gleich im 1., 2. und nachher im 21. §. wird \textsc{Olbers} die Voraussetzung \emph{angedichtet}, dass die Bewegung des Cometen als geradlinig angesehen werde. Zwischen Dr. \textsc{Olbers} einziger Voraussetzung, dass die Chorden der zwischen der ersten und letzten Beobachtung durchlaufenen Bogen der Cometen- und Erdbahn von den mittlern \emph{Radiis vectoribus} im Verhältnisse der Zeiten geschnitten werden, und der, welche \textsc{Güssmann} ihm \emph{aufdringen} will, dass der Comet und die Erde sich in der Chorde selbst bewegen, ist ein so grosser Unterschied, dass eine Gedankenlosigkeit oder — eine Unverschämtheit ohne Gleichen dazu gehört, ihn unwissend oder wissend zu übersehen. \textsc{Olbers} Ableitung des oben gedachten Verhältnisses ($M$) ist so lichtvoll, als irgend ein Leser, dem seine Schrift bestimmt ist, erwarten kann. Es seien $k$ und $i$ die äussern geocentrischen Oerter des Cometen auf der Himmelskugel; $h$ der Ort, wo der Comet der Erde erscheinen würde, wenn jener und diese in denjenigen Punkten der zwischen den äussern Oertern gezogenen Chorden stünden, wo diese von den mittlern \emph{Radiis vectoribus} geschnitten werden; $h^*$ der wirkliche geocentrische Ort in der mittlern Beobachtung auf der Himmelskugel; $g$ der mittlere Ort der Sonne: Dann liegen einerseits $g$, $h$, $h^*$ in einem grössten Kreise, andererseits auch $k$, $h$, $i$. Das erstere, weil offenbar jene fingirte Gesichtslinie in einer Ebene mit der Sonne und den mittlern Oertern der Erde und des Cometen liegt. Das andere ist eine leichte — aber von \textsc{Olbers} mit Recht seinen Lesern zur Entwickelung überlassene — Folge der Voraussetzung, dass die Stücke, worin die Chorden der Erdenbahn und Planetenbahn von den mittlern \emph{Radiis vectoribus} geschnitten werden, einander proportional sind. Hierauf gründet nun \textsc{Olbers} eine leichte Methode, die Lage von $h$ auf der Himmelskugel zu bestimmen; dann wird hiermit das Verhältniss der curtirten Abstände in den äussern Beobachtungen $M$ bestimmt; und endlich zeigt \textsc{Olbers}, wie man auch der vorläufigen Bestimmung von%
\begingroup
\GaussNewcommand{\thefootnote}{}%
\makeatletter
\long\def\@makefntext#1{\noindent#1}%
\makeatother
\interfootnotelinepenalty=10000
\footnotetext[0]{mit Kuttenwitz ausgeschmückte Schmähschrift gar keine Erwähnung verdient, wenn nicht der Umstand, dass es gut sei, einen Menschen in seiner wahren Gestalt und Blösse darzustellen, welcher nur umherschleicht, um verdienten Männern bei nicht gehörig unterrichteten Personen zu schaden, Rücksicht verdiente. Von jeher hat dieser neidische und hämische Jesuit nichts als Schmähschriften, \emph{à la Valencia}, geschrieben; auf welche gewissenhafte und einsichtsvolle Art dieser heilige und gelehrte Mann dieses thut, davon hat man hier oben ein Pröbchen, dergleichen wir, wenn es der Mühe lohnte, noch mehrere aufstellen könnten.}%
\endgroup
\par
\clearpage
\noindent\SourceLeaf{493}%
\makebox[12mm][l]{{\large\bfseries 488}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BEURTHEILUNGEN.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent $h$ ganz überhoben sein und unmittelbar $M$ aus den Datis des Problems berechnen könne. Dieses letztere hätte analytisch durch die schon vorher gefundenen Formeln geschehen können; \textsc{Olbers} hat aber für anschaulicher gehalten, es mit Hülfe einer Projection zu entwickeln. Man vergleiche nun diesen lichtvollen Vortrag mit \textsc{Güssmann}'s abenteuerlicher Confusion. Im 6. §. und in der Fig. II. bezeichnet er, wie ich, die äussern Oerter durch $k$, $i$, aber durch $h$ bezeichnet er erst den \emph{wahren Ort}: und behauptet, \textsc{Olbers} setze voraus, $h$ läge mit $k$ und $i$ in einerlei grösstem Kreise; dies ist abermals eine unverschämte Unwahrheit, denn das hat \textsc{Olbers} nirgends gesagt; aber gleich nachher nimmt er $h$ für den oben so bezeichneten fingirten Ort. Eine solche Verwechslung bringt ihn nun ganz in Verwirrung. Er meint, durch \textsc{Olbers} Verfahren müsse man für $c^{\prime\prime}$, d.\,i. die Länge des Punktes $h$, immer die Länge des Punktes $h^*$, die durch $a^{\prime\prime}$ bezeichnet ist, wieder erhalten; zu welchem sonderbaren Urtheile ihn nur die \emph{willkührliche} Verwechslung der Punkte $h$ und $h^*$, und die ganz ungegründete Voraussetzung, dass die drei geocentrischen Oerter in einem grössten Kreise liegen, gebracht hat. Er kann überhaupt die Möglichkeit gar nicht begreifen, die Reduction $c^{\prime\prime}-a^{\prime\prime}$ aus den Beobachtungen unmittelbar zu berechnen, weil dieselbe von zwei noch unbekannten Elementen abhänge, nemlich von den Abständen des Cometen und der Erde von der Sonne. Dies ist allerdings richtig; aber die Sache erklärt sich leicht daraus, dass von \emph{eben} diesen Elementen auch die Ausweichung des mittlern Ortes von dem durch die äussern gelegten grössten Kreise abhängig ist, und dass gerade diese Abweichung eigentlich dient, um $c^{\prime\prime}-a^{\prime\prime}$ zu bestimmen; dass jene Ausweichung gewöhnlich sehr klein ist, thut hier nichts zur Sache, denn $c^{\prime\prime}-a^{\prime\prime}$ ist damit von einerlei Ordnung. Die Vorstellung, die \textsc{Güssmann} im 7. §. von \textsc{Olbers} Gebrauch der orthographischen Projection gibt, ist wieder ganz unrichtig. In seiner Fig. III haben die Punkte $b$, $i$, $r$ gar nichts mit unserer Sache zu thun, sondern blos $z$ und $n$. Die von $z$ nach $n$ gezogene Linie bezieht sich auf den erwähnten fingirten Ort, aber nicht die von $b$ nach $r$ gezogene. Die Neigung der Projection der Gesichtslinie $z\,n$ ist es, die \textsc{Olbers} durch $b^{\prime\prime}$ bezeichnet und für die also nothwendig
$\operatorname{tang} b^{\prime\prime} = \dfrac{\operatorname{tang} \gamma^{\prime\prime}}{\sin(A^{\prime\prime}-c^{\prime\prime})}$
wird. Dass nun aber $\dfrac{\operatorname{tang} \gamma^{\prime\prime}}{\sin(A^{\prime\prime}-c^{\prime\prime})} = \dfrac{\operatorname{tang} \varbeta^{\prime\prime}}{\sin(A^{\prime\prime}-a^{\prime\prime})}$, folgt unmittelbar daraus, dass die Projectionen von $z\,n$ und von $\mathfrak{S}\,m$ zusammenfallen. Wenn \textsc{Güssmann} nachher im 9. §. meint, \textsc{Olbers} Formel müsse eigentlich $\dfrac{t^{\prime\prime}\sin(a^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-a^{\prime\prime})}$ sein, so ist dies immer die Folge seiner unbegreiflichen Vermengung der Punkte $h$ und $h^*$; wenn er aber die Verschiedenheit der \textsc{Olbers}'schen Formel von diesem Ausdrucke daraus erklärt, dass \textsc{Olbers} alle drei Breiten $\varbeta^{\prime}$, $\varbeta^{\prime\prime}$, $\varbeta^{\prime\prime\prime}$ aufnimmt, die alle drei zusammen für eine gerade Linie und zwar auf bestimmte Punkte derselben aus bestimmten Punkten der Erdchorde nicht passen können, so urtheilt \textsc{Güssmann} hier völlig richtig und gibt dadurch, ohne es zu wissen, den Grund an, warum \textsc{Olbers} Formel richtig, hingegen der Ausdruck $\dfrac{t^{\prime\prime}\sin(a^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-a^{\prime\prime})}$, welcher sich auf die Voraussetzung der geradlinigen Bewegung gründet, unrichtig ist. Denn in der That lässt sich zeigen — wozu aber nicht hier der Ort ist, dass diese letzte Formel nur dann eine brauchbare Annäherung geben kann, wenn die Distanzen der Erde und des Cometen von der Sonne nicht sehr ungleich sind. Dieser Umstand findet zufälligerweise bei \textsc{Olbers} beiden Beispielen Statt und blos daher kommt es, dass die Werthe von $M$ nach dem erwähnten Ausdrucke berechnet, von den nach der \textsc{Olbers}'schen Formel berechneten nicht mehr verschieden sind, als \textsc{Güssmann} im 9. §. findet. Eben diesem Umstand ist es zuzuschreiben, dass \textsc{Güssmann} in seinem Exempel §. 24. nach jenem Ausdrucke noch erträglich richtige Resultate findet. Die trivialen Bemerkungen, die \textsc{Güssmann} im 11. §. macht, sind gewiss auch dem Dr. \textsc{Olbers} nicht entgangen. Dass $M$ eben so sicher bei kleinen als bei grossen Werthen von $a^{\prime\prime\prime}-c^{\prime\prime}$ und $c^{\prime\prime}-a^{\prime}$ durch $\dfrac{t^{\prime\prime}\sin(c^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-c^{\prime\prime})}$ bestimmt werde, wenn man $c^{\prime\prime}$ in vollkommener Schärfe hat, ist allerdings wahr; aber bei der begränzten Genauigkeit aller auf die Sinustafeln gegründeten Rechnungen bleibt bei dem berechneten Werthe von $c^{\prime\prime}$ immer eine Ungewissheit übrig; \textsc{Olbers} wollte\par
\clearpage
\noindent\SourceLeaf{494}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries GÜSSMANN.\enspace COMETENBAHNEN.\par}%
\makebox[12mm][r]{{\large\bfseries 489}}\par\nobreak\medskip
\noindent blos sagen, dass diese Ungewissheit, möchte sie auch unter $0^{\prime\prime}1$ sein, in Fällen, wo $a^{\prime\prime\prime}\!-c^{\prime\prime}$, $c^{\prime\prime}\!-a^{\prime}$ sehr klein sind, den Werth von $M^{\prime}$ entstellen könnte. Eben so ist \textsc{Güssmann}'s zweite Bemerkung, dass die Vernachlässigung des Unterschiedes zwischen $c^{\prime\prime}$ und $a^{\prime\prime}$, den \textsc{Güssmann} mit $\delta$ bezeichnet, auch da, wo die Zwischenzeiten noch so klein sind, theoretisch genommen, nicht verstattet werden dürfe, ganz recht; aber unrecht hat er, wenn er glaubt, dass $\delta$ ein um so beträchtlicherer Theil von $a^{\prime\prime}\!-a^{\prime}$ sei, je kleiner die Zwischenzeit ist; dies verhält sich gerade umgekehrt, denn $a^{\prime\prime}\!-a^{\prime}$ ist eine Grösse der ersten, $\delta$ aber eine der zweiten Ordnung. Dass aber dessenungeachtet auch für sehr kleine Zwischenzeiten die Vernachlässigung von $\delta$ einen bedeutenden Einfluss auf die Resultate haben könne, wusste \textsc{Olbers} sehr wohl, und wenn er diese Vernachlässigung dennoch in diesem Falle erlaubte, so geschah es, weil dieser Einfluss abstrahirt von seiner absoluten Grösse in Vergleichung gegen die aus den unvermeidlichen Beobachtungsfehlern entspringenden Unrichtigkeiten um so kleiner ist, je kleiner die Zwischenzeiten sind. In solchen Fällen, wo die Unsicherheit der Beobachtungen doch einmal nur eine rohe Bestimmung der Bahn erlaubt, würde man sehr unrecht thun, durch ängstliche Rücksicht auf solche Umstände, deren Einfluss viel geringer ist, als jene Unsicherheit, sich die Arbeit zu erschweren und dadurch eine Genauigkeit affectiren, die die Umstände nicht erlauben. In wie fern es übrigens in solchen Fällen zweckmässiger sein kann, die Rechnung lieber ganz zu unterlassen, als unsichere Resultate zu entwickeln, bleibt immer den verständigen Astronomen aus den speciellen Umständen selbst zu beurtheilen überlassen.

Hiermit schliesse ich meine Bemerkungen; es genügt mir, über die von \textsc{Güssmann} in theoretischen Rücksichten gemachten Angriffe gesprochen zu haben. Wer die Kürze und Bequemlichkeit der \textsc{Olbers}'schen Methode mit den von \textsc{Güssmann} nachher angestellten weitschweifigen und doch nur zu grob genäherten Resultaten führenden Rechnungen, zu vergleichen Lust hat, wird über diesen Punkt auch leicht ein Urtheil fällen. Die Sache spricht für sich; dass \textsc{Güssmann} \S.\,16. Herr \textsc{von Pacassi} wegen der nach \textsc{Boscovich}'s Methode berechneten aber ganz fehlerhaften Bahn des Cometen von 1779 damit rechtfertigt, dass es sehr leicht sei, in einer sehr \emph{weitläuftigen} Rechnung einen Fehler zu begehen, der hernach ein unrichtiges Resultat verursache --- dies ist doch ein sprechender Beweis für den Vorzug, den Dr. \textsc{Olbers} Methode in dieser Rücksicht unstreitig hat. Es sind bekannte Thatsachen, dass nicht einer, sondern viele, auch nicht Mathematiker von Profession, nicht solche, die auf den Namen von vorzüglich geübten Rechnern darum Anspruch machten, sich mit Leichtigkeit die \textsc{Olbers}'sche Methode zu eigen gemacht und Cometenbahnen sicher und richtig darnach berechnet haben.

\par\Needspace{9\baselineskip}\bigskip
\hypertarget{native-494-lower}{}\label{native-494-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 2. Seite 18..24. 1808. Januar 2.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Tabulae speciales aberrationis et nutationis in ascensionem rectam et in declinationem ad supputandas stellarum fixarum positiones, sive apparentes, sive veras, una cum insigniorum 494 stellarum zodiacalium catalogo novo in specula astronomica Ernestina ad initium anni \textup{1800} constructo, cum aliis tabulis eo spectantibus, auctore} \textsc{Franc. Lib. Bar. de Zach}. Vol. I. 1806. 208 und \textsc{clvi} S. Vol. II. 1807. 508 S. gr. Octav.

Die Erscheinung dieses wichtigen, die kostbaren Früchte vieljähriger Arbeit enthaltenden, Werks wird allen practischen Astronomen, die dasselbe schon seit mehreren Jahren erwarteten, höchst willkommen sein. Sein Hauptgegenstand bezieht sich auf die kleinen, von Präcession, Aberration und Nu-\par
\GaussVIGathering{VI.}{98}
\clearpage
\noindent\SourceLeaf{495}%
\makebox[12mm][l]{{\large\bfseries 490}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent tation herrührenden, Veränderungen der Lage der Fixsterne. Diese Lage ist bekanntlich die Basis der meisten astronomischen Beobachtungen: die Berechnung von jenen kleinen Aenderungen gehört daher zu den täglich wiederkehrenden Beschäftigungen des practischen Astronomen. Um diese hat sich also der berühmte Verfasser durch ein Werk sehr verdient gemacht, das die geschmeidigsten und brauchbarsten Formeln für jene Veränderungen aufstellt, durch die sorgfältigsten Erörterungen nach den neuesten und bewährtesten Untersuchungen und Beobachtungen die zuverlässigsten numerischen Werthe der dabei zum Grunde liegenden Grössen entwickelt, und durch zweckmässige und bequeme Hülfstafeln die Arbeit so viel als möglich abkürzt, also, mit Einem Worte, alles erschöpft, was über diesen Gegenstand nur gewünscht werden kann. So sehr schätzbar alles dieses ist, so möchte Rec. doch einen andern beträchtlichen Theil des Werks, der auf dem Titel nicht einmal erwähnt ist, noch höher anschlagen, nemlich das Verzeichniss von 1830 Zodiacal-Sternen, ein monumentum aere perennius von zwei Sternwarten, welche die Zierde von Deutschland waren, und jetzt, leider! beide unbenutzt stehen. Einem Werke von dieser Wichtigkeit müssen wir eine ausführlichere Anzeige widmen.

Die mehr als die Hälfte des ersten Bandes einnehmende Einleitung macht mit der Präcession den Anfang. Nach einer vorausgeschickten kurzen Erzählung der ersten Entdeckung derselben, und der theoretischen Arbeiten von \textsc{Newton}, \textsc{d'Alembert}, \textsc{Euler}, \textsc{Lagrange} und \textsc{Laplace} wird eine Tafel für die Ungleichheit der Präcession in den verschiedenen Jahrhunderten gegeben; hierauf Formeln, und durch einen dem Verf. eigenthümlichen Kunstgriff bequem eingerichtete Hülfstafeln für die Säcularänderung der Breite, und denjenigen Theil der Säcular-Aenderung der Länge, der für verschiedene Sterne verschieden ist. Hierauf folgen die Formeln für die Präcession in Rectascension und Declination, nebst einer Tafel für die Werthe der Constanten vom J. 1450 bis 1950. Die Fundamentalwerthe hat der Verfasser durch eigne sehr sorgfältige Vergleichungen ausgemittelt, wozu er mit Recht blos die neuern Beobachtungen gebraucht hat. Denn \textsc{Hipparch}'s und \textsc{Tycho}'s Beobachtungen können, der grössern Zwischenzeit ungeachtet, doch ihrer viel geringern Vollkommenheit wegen, bei weitem keine so zuverlässige Resultate geben, als die mit den besten Mauerquadranten angestellten von \textsc{Mayer} und \textsc{Bradley}. Auch selbst \textsc{Flamsteed}'s Beobachtungen stehen diesen noch zu sehr nach, und würden auf alle Fälle, wenn etwas Brauchbares aus ihnen gefolgert werden sollte, nothwendig einer ganz neuen Reduction bedürfen. Dass indess die etwa noch vorhandene kleine Ungewissheit in der Abnahme der Schiefe der Ekliptik und in der eignen Bewegung der Fixsterne bei entferntern Beobachtungen mehr betrage, als bei nähern, würde Rec. unter den Gründen, warum die \textsc{Flamsteed}'schen Beobachtungen ausgeschlossen wurden, nicht angeführt haben. Aus der Vergleichung von 175 Declinationen von \textsc{Bradley} mit denen von \textsc{Barry} leitet der Verf. die ganze jährliche Präcession $50^{\prime\prime}1670$ ab; aus Vergleichung der Declinationen von \textsc{Mayer} und \textsc{Barry} $49^{\prime\prime}9140$; ferner gaben 350 Rectascensionen von \textsc{Mayer}, verglichen mit des Verf. eigner Bestimmung, $50^{\prime\prime}0718$, und endlich 222 Rectascensionen von \textsc{Bradley} mit denen des Verf. $50^{\prime\prime}0631$, also im Mittel aus allen Bestimmungen $50^{\prime\prime}0540$, welcher Werth bei allen Formeln und Tafeln des Werks zum Grunde gelegt ist. Wir berühren nur die hierauf folgenden Untersuchungen über die eignen Bewegungen der Sterne, wo man unter andern mit Vergnügen eine ganz neue Reduction aller Beobachtungen der Declination des Polarsternes von \textsc{Flammsteed} finden wird, woraus sich blos eine Säcular-Zunahme von $3^{\prime\prime}$ ergibt. Zur Berechnung der Declination aus Länge und Breite gebraucht hier der Verf. Tafeln mit 10 Decimalstellen: dies ist freilich nothwendig, wenn man die Declination durch den Sinus bestimmt, allein dieser Inconvenienz kann man ganz bequem ausweichen, und mit den gewöhnlichen Tafeln eben so weit reichen. Eine Tafel für die mittlere Rectascension und Declination des Polarsterns für alle einzelnen Jahre von 1790 bis 1820 macht den Beschluss dieser reichhaltigen Abhandlung.

\begingroup\rightskip=0pt plus 1em
Zur Bestimmung der Constante der \emph{Aberration} hat der Verf. die sämmtlichen \textsc{Bradley}'schen Ori-\par
\clearpage
\noindent\SourceLeaf{496}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VON ZACH.\enspace TABULAE ABERRATIONIS ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 491}}\par\nobreak\medskip
\noindent ginalbeobachtungen aufs neue in grösster Schärfe discutirt: er findet dieselbe $20^{\prime\prime}232$, welches von dem aus den Verfinsterungen der Jupiterstrabanten von \textsc{Delambre} bestimmten Resultate, nemlich $20^{\prime\prime}255$, nur ganz unbedeutend abweicht. Letztern Werth hat der Verfasser bei einer am Ende des zweiten Bandes befindlichen Generaltafel für die Aberration zum Grunde gelegt. Diese Tafel nimmt nur zwei Seiten ein; ihr Gebrauch erfordert aber Multiplication durch einen Sinus und eine Secante. Auch dieser kleinen Unbequemlichkeit hat der Verf. durch einen eignen Kunstgriff abgeholfen, so dass der Gebrauch einer andern, in die Einleitung eingerückten, Generaltafel blos Additionen erfordert. Hierauf folgen noch Formeln und Tafeln für die Aberration, mit Rücksicht auf die elliptische Bewegung der Erde, und für die Aberration, wegen der täglichen Bewegung; endlich Formeln und Tafeln für die Veränderung der Aberration bei $1^{\circ}$ Aenderung in Rectascension und Declination des Sterns, wonach sich die Dauur der Brauchbarkeit von Specialtafeln schätzen lässt.\par\endgroup

Auch für die \emph{Nutation} hat der Verf. ausser den Formeln, zwei Generaltafeln geliefert. Die eine am Ende des zweiten Bandes, wo die halbe grosse und kleine Axe der Nutationsellipse nach \textsc{Laplace} zu $10^{\prime\prime}056$ und $7^{\prime\prime}486$ vorausgesetzt sind, erfordert Multiplication durch eine Tangente: diese Unbequemlichkeit wird in der andern der Einleitung einverleibten vermieden, wo aber Hr. \textsc{von Zach} jene halben Axen zu $9^{\prime\prime}648$ und $7^{\prime\prime}182$ angenommen hat, weil er die von \textsc{Laplace} zum Grunde gelegte Mondmasse etwas vermindern zu müssen glaubte. Ferner findet man in diesem Abschnitte Vorschriften zur Berechnung des von der Sonnenlänge abhängigen Theils der Nutation, und Formeln und Tafeln für die Aenderung der Nutation bei veränderter Lage des Sterns.

Den übrigen Theil der Einleitung füllen Vorschriften zur richtigen Stellung des Passageinstruments; Erklärung der in diesem Bande vorkommenden Verzeichnisse und Tafeln; Untersuchungen und Tafeln in Beziehung auf die Aberration der Planeten, ihre Parallaxe und Durchmesser. Die Behauptung S. 203, dass die (unsrer Meinung nach allen andern vorzuziehende) Art, über die Aberration der Planeten Rechnung zu führen, indem man nemlich nur die Zeit ändert, --- blos den von der Bewegung des Planeten abhängigen Theil der Aberration gebe, können wir nicht beipflichten, wohlverstanden, dass auch der dabei anzuwendende Ort der Erde dem geänderten Zeitmoment entsprechen muss.

\begingroup\rightskip=0pt plus 1em
Uebrigens sind alle in dieser gehaltreichen Einleitung gegebenen Vorschriften durch zahlreiche wohlgewählte Beispiele so erläutert, dass auch der Ungeübteste bei ihrer Anwendung keinen Anstoss finden wird, und überall die Schriften, wo man sich über die abgehandelten Materien weiter belehren kann, nachgewiesen.\par\endgroup

Von den nun folgenden Tafeln selbst zeigen wir nur summarisch den Inhalt an. Die geraden Aufsteigungen und Abweichungen der 36 vornehmsten Sterne nach \textsc{Maskelyne}'s neuester Bestimmung, nebst speciellen Aberrations- und Nutationstafeln für jeden derselben; ähnliche Tafeln für den Polarstern für 1790, 1800, 1810 und 1820; ein Verzeichniss von Fixsternen von fast gleichen Rectascensionen und fast gleichen aber entgegengesetzten Declinationen zum Behuf der Berichtigung der Stellung des Passageinstruments. Hierauf folgt der kostbarste Theil des ganzen Werks, nemlich die auf der Seeberger Sternwarte bestimmten Rectascensionen von 1830 Zodiacalsternen für das Jahr 1800, nebst den Unterschieden von \textsc{Piazzi}'s Catalog; diese Unterschiede sind meistens nur klein, und werden in der Regel noch viel kleiner, wenn man \textsc{Piazzi}'s Rectascensionen die Verbesserung von $3^{\prime\prime}8$ hinzufügt; immer aber wird man berechtigt sein, den mit dem prächtigen 8füssigen Seeberger Mittagsfernrohr gemachten Bestimmungen den Vorzug zu geben. Die Declinationen sind hier, blos um die Sterne zu designiren, nur in Minuten angegeben; bei einigen Sternen fehlen sie aber ganz; es wäre zu wünschen, dass Jemand die Mühe übernähme, diese Lücke auszufüllen, wobei meistens die Histoire céleste schon ausreichen würde, insofern nicht zufällig mehrere Sterne im Zodiacus auf eine Zeitsecunde in der geraden Auf-\par
\clearpage
\noindent\SourceLeaf{497}%
\makebox[12mm][l]{{\large\bfseries 492}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent steigung übereinstimmen; viele von diesen Sternen scheinen sogar in dem gleichfolgenden \textsc{Barry}'schen Declinationsverzeichnisse vorzukommen (z.\,B. in der Jungfrau 921 und 963). Um nun auch eine hinlängliche Anzahl von scharf bestimmten Declinationen zu geben, hat Hr. \textsc{von Zach} ein zweites blos diese nebst der beiläufigen Rectascension enthaltendes Verzeichniss von etwa 1200 Zodiacalsternen beigefügt, welches das Resultat von den auf der Mannheimer Sternwarte von \textsc{Barry} und \textsc{Henry} mit einem 8füssigen \textsc{Bird}'schen Mauerquadranten gemachten Beobachtungen darstellt. Die zugleich beigefügten Unterschiede von \textsc{Piazzi}'s Cataloge zeigen, dass jenes Verzeichniss diesem wohl zur Seite gesetzt zu werden verdient. Auch in diesem Verzeichnisse fehlen bei verschiedenen Sternen die Rectascensionen ganz; dieser Mangel ist hier aber weniger von Bedeutung, da in den meisten Fällen schon die Ordnung zur Erkennung des Sterns dienen kann.

Der noch übrige Theil des ersten Bandes enthält eine allgemeine Tafel für die Präcession in gerader Aufsteigung; Tafeln für die mittlern Refractionen und ihre Verbesserung wegen des Barometer- und Thermometerstandes, nach denselben Grundsätzen, wie die Tafeln bei \textsc{Delambre}'s neuen Sonnentafeln, nur auf die bisher allgemein üblichen Maasse reducirt; Sonnenparallaxe; Verwandlung der Sternzeit in mittlere und wahre Sonnenzeit, und einige andere kleinere Tafeln.

Den \emph{zweiten Band} füllen fast ganz die speciellen Aberrations- und Nutationstafeln für 494 Zodiacalsterne, nebst ihren Positionen für 1800 nach dem Verf. u. a. Astronomen. Wie höchst schätzbar dieses Hülfsmittel den practischen Astronomen sei, haben wir schon oben erwähnt; es bleibt uns also blos zu bemerken übrig, dass dieser zweite Band schon früher gedruckt ist, als der erste, und daher in verschiedenen Punkten von diesem abweicht. Die von dem Verf. herrührenden Sternpositionen müssen daher sämmtlich gegen die in dem grossen Catalog des Bandes befindlichen vertauscht werden, welche nach \textsc{Maskelyne}'s Verbesserung seines Fundamentalverzeichnisses berichtigt sind. Sollen ferner die Präcessionen, Aberrationen und Nutationen mit den neuesten Bestimmungen im ersten Bande ganz übereinstimmend gemacht werden, so müssen die ersten um $\frac{1}{124}$ vermindert, die zweiten um $\frac{1}{78}$ vermehrt, die dritten um $\frac{1}{92}$ vermehrt werden.

Den Beschluss des zweiten Bandes machen die schon oben erwähnten Generaltafeln für Aberration und Nutation, und eine Tafel für die Länge des aufsteigenden Knoten der Mondbahn nach den \textsc{Bürg}'schen Mondtafeln.

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-497-lower}{}\label{native-497-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 56. 57. Seite 553..562. 1808. April 7.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Connoissance des tems, ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an} 1808, publiée par le bureau des longitudes. Paris. De l'imprimerie impériale. 1806. 502 Seiten in Octav. --- Dieselbe für das Jahr 1809. Ebendas. 1807. 502 Seiten in Octav.

Mit diesen Jahrgängen der mit Recht so sehr geschätzten astronomischen Ephemeriden ist man wieder zu der gewöhnlichen Zeitrechnung zurück gekommen, nachdem 12 Jahrgänge (vom J. IV. bis XII.) in der Form des nun vergessenen republikanischen Kalenders erschienen waren. Die auch hier unverändert beibehaltene Einrichtung des astronomischen Kalenders selbst, und der damit verbundenen stehenden Artikel ist zu bekannt, als dass es nöthig wäre, uns dabei aufzuhalten. Nur in Ansehung der Tafel für die geographische Lage der vornehmsten Oerter der Erde --- die gewöhnlich von Zeit zu Zeit einige Zusätze und Verbesserungen erhält, obwohl noch nicht überall auch ganz bekannte Bestimmun-\par
\clearpage
\noindent\SourceLeaf{498}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 493}}\par\nobreak\medskip
\noindent gen benutzt sind, und manche grobe Druckfehler von einem Jahrgange zum andern fortgepflanzt werden --- bemerken wir die mit dem J. 1809 gemachte Veränderung, dass dieselbe nicht mehr, wie bisher, nach den Ländern geordnet ist, sondern für die ganze Erde alphabetisch in Einem fortläuft. Rec. würde hier der bisherigen Einrichtung vor dieser Neuerung den Vorzug geben, da es bei manchen Gelegenheiten bequem ist, die von einem Lande vorhandenen guten Ortsbestimmungen gleich beisammen zu haben. Wir wenden uns also sogleich zu den \emph{Zusätzen}, die immer aus einer grossen Anzahl schätzbarer Abhandlungen, Beobachtungen und interessanter Notizen bestehen, und den Ephemeriden einen bleibenden Werth für den Astronomen geben.

Die Redaction der Zusätze, welche bisher von \textsc{Lalande} besorgt war, hat vom J. 1808 an \textsc{Delambre} übernommen. Man hat zugleich mit diesem Jahre angefangen, und wird künftig fortfahren, sie mit den auf der Pariser kaiserl. Sternwarte von \textsc{Bouvard} angestellten Beobachtungen zu eröffnen. Diese regelmässige Mittheilung der eben so zahlreichen als schätzbaren Beobachtungen, in derselben Manier, wie die Greenwicher bekannt gemacht werden, muss den Astronomen sehr willkommen sein, und erhöhet den Werth der Connoissance des tems nicht wenig. Im Jahrgange 1808 nehmen die Beobachtungen vom 24. September 1803 bis 21. September 1804, nach einer kurzen Beschreibung der Instrumente, 83 Seiten ein. Das vortreffliche Passage-Instrument von \textsc{Berge} hat $2\frac{1}{2}$ Meter (92 Pariser Zoll) Brennweite, und 11 Centimeter (4 Zoll) Oeffnung, und ist im September 1803 aufgestellt. Die Uhr ist von \textsc{Louis Berthoud}; der achtfussige, mit achromatischem Fernrohre versehene, Mauerquadrant von \textsc{Bird} ist derselbe, der ehemals \textsc{Lemonnier} zugehörte. Unter den Beobachtungen finden wir auch zahlreiche, bisher noch nicht benutzte, von der Ceres und Pallas. Angehängt sind Beobachtungen und parabolische Elemente des Kometen von 1804, und der beiden von 1805; von letztern jedoch nur die reducirten Längen und Breiten. An dieses astronomische Journal von \textsc{Bouvard} schliessen sich an, Beobachtungen von \textsc{Flaugerques} zu Viviers, und von \textsc{Vidal} zu Toulouse;  letztere bestehen in Culminationen des Mercur und der Venus, zum Theil in derselben Minute mit der Sonne von diesem scharfsehenden Astronomen beobachtet. Sonnenfinsternisse, Planeten- und Sternbedeckungen, von \textsc{Scarpellizi} zu Rom beobachtet, und zum Theil von \textsc{Lalande} berechnet. Von \textsc{Lalande} Beobachtungen der untern Conjunctionen der Venus von 1802 und 1804, und der Sonnenfinsterniss vom 1. Februar 1804 von mehreren Orten. Von \emph{eben demselben} ein neues Verzeichniss der eignen Bewegung von 500 Sternen; Rec. zählt darunter 28, wo die jährliche eigne Bewegung in gerader Aufsteigung, und 15, wo sie in der Abweichung eine halbe Raum-Secunde übersteigt. Allein es scheint, dass \textsc{Lalande} auf die Ungleichheit der Präcession nicht gehörig Rücksicht genommen hat, obgleich er es ausdrücklich versichert; wenigstens finden wir, dass dies beim Polarstern nicht geschehen, sondern schlechthin aus der \textsc{Lacaille}'schen Position von 1750 mit der \textsc{von Zach}'schen von 1800 die jährliche beobachtete Bewegung in gerader Aufsteigung $173^{\prime\prime}18$ geschlossen, und diese mit der für 1800 (nicht, wie es sein sollte, für 1775) berechneten Bewegung $207^{\prime\prime}52$ verglichen ist, wornach denn die jährliche eigne Bewegung ganz falsch $34^{\prime\prime}34$ gesetzt wird. --- Von \textsc{Prony} eine Abhandlung über die Berechnung der geographischen Längen und Breiten aus den Abständen vom Meridian, und Perpendikel auf dem elliptischen Sphäroid; seine Formeln sind zwar nur auf mässige Abstände anwendbar, empfehlen sich aber durch ihre Einfachheit. Von \textsc{Delambre} eine neue sinnreiche Methode, die Configuration der Jupiterstrabanten blos durch Rechnung vermittelst gewisser Hülfstafeln zu finden, wozu bisher gewöhnlich mechanische Hülfsmittel angewandt wurden. Von \emph{demselben} die Geschichte der Astronomie für 1804 und 1805. Die Entdeckung der \emph{Juno} nimmt hier, wie billig, den ersten Platz ein. Das Urtheil, dass jeder Astronom sich immer glücklich preisen würde, eine so grosse Entdeckung mit einem ganzen Jahre --- vor Entdeckung der Ceres hätte gewiss Niemand Bedenken getragen, zu sagen, mit einem ganzen Leben --- angestrengter Arbeit zu erkaufen, macht dem Französi-\par
\GaussVIGathering{VI.}{99}
\clearpage
\noindent\SourceLeaf{499}%
\makebox[12mm][l]{{\large\bfseries 494}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent schen Astronomen Ehre. Dadurch, dass die Astronomie während sechs Jahren vier Mal so glücklich gewesen ist, eine so unschätzbare Bereicherung zu erhalten, kann wahrlich der Werth derselben im Preise nicht sinken: vielmehr müssen diese, hauptsächlich für Deutschland so glorreichen, Ereignisse den Muth und die Thätigkeit der Astronomen noch mehr anfeuern, da sie die Hoffnung auch zu künftigen ähnlichen glücklichen Erfolgen so sehr vermehren. Um so befremdender und mit jenem Urtheile gar nicht übereinstimmend ist die Kälte, mit welcher \textsc{Delambre} von dem vor sieben Jahren, noch vor Entdeckung der Ceres, in Lilienthal besonders von Herrn \textsc{von Zach} entworfenen Plane, den ganzen Himmel unter eine Anzahl Astronomen zur fortgesetzten Nachforschung zu vertheilen, sich ausdrückt, woran Theil zu nehmen auch er eingeladen war. Er hält eine solche Vergleichung für höchst beschwerlich und langweilig, wo man jede Nacht stundenlang maschinenmässig am unbeweglichen Fernrohr stehen und Sterne zählen müsste; er glaubt, Jeder, der Beruf zur Astronomie fühle, müsse dadurch ganz davon zurückgeschreckt werden; nur etwa \emph{beiläufig}, so oft man den Mond, die andern Planeten und die grössern Fixsterne beobachtet, solle man eine Begünstigung des Zufalls abwarten; nur der \emph{verdiene} eine solche Entdeckung zu machen, dem sie glücke, ohne darauf ausgegangen zu sein, während er sich mit einem grossen und \emph{wirklich nützlichen} Zweck beschäftige u. s. w. Aeusserungen dieser Art von einem Manne, der seiner vielen verdienstlichen Arbeiten wegen so grosse Achtung verdient, dürfen nicht mit Stillschweigen übergangen werden. Männer. deren Name als eine Autorität gilt, sollten sich, dünkt uns, um so mehr vor Urtheilen hüten, die im Geiste unsers engherzigen frivolen Jahrhunderts gesprochen zu sein scheinen könnten, wo man die Musen zu ehren glaubt, indem man sie blos zu Mägden unserer Bedürfnisse herabwürdigt, oder, wie einer unsrer geistreichsten Schriftsteller sich ausdrückt, wo man in der erhabensten Astronomie die Gestirne nur als Schrittzähler und Wegweiser für Pfefferflotten schätzt. Wer nicht lebendig genug von der Wissenschaft erwärmt ist, um das Grosse der Entdeckung eines bisher unbekannten, gleich der Erde unsere Sonne regelmässig umkreisenden, Weltkörpers zu fühlen, mit dessen Erscheinungen die Himmelsbeobachter noch nach Jahrtausenden sich beschäftigen werden; wessen erster Gedanke dabei ist, wozu wird eine solche Entdeckung nützen, dem haben wir weiter nichts zu sagen, als unsre Ueberzeugung, dass eben die neuen Planeten die Veranlassung eines ganz neuen Schwunges der theoretischen und physischen Astronomie sein werden. Wer aber andre Ansichten hat, und in den vom glücklichsten Erfolge gekrönten Nachforschungen unserer \textsc{Olbers} und \textsc{Harding} einen Grund zu der nicht chimärischen Hoffnung sieht, dass noch manche ähnliche glückliche Erfolge zu erwarten sind, der muss nothwendig lebhaft wünschen, dass jener Plan, welcher allein in einer von einzelnen Astronomen nicht zu umfassenden Unternehmung uns vom Zufall unabhängig machen kann, bald zur Ausführung kommen möge; dem wird es sehr erwünscht sein, zu hören, dass ein wichtiger Schritt dazu bereits geschehen ist. Mit wahrem Vergnügen geben wir die Nachricht, dass die Himmelskarten unsers Hrn. Prof. \textsc{Harding}, wodurch der Unternehmung so vortrefflich vorgearbeitet ist, der für die Wissenschaften bei uns so bedrängten Zeitumstände ungeachtet, ihrer endlichen Erscheinung sehr nahe sind. Es ist übrigens eine ganz ungegründete Vorstellung \textsc{Delambre}'s, wenn er die Arbeit bei solchen Nachforschungen für so beschwerlich, zeitraubend und langweilig hält. Werden sie nur auf eine zweckmässige Art angestellt, nicht mit feststehenden Instrumenten, sondern mit guten lichtstarken Nachtfernröhren, so kann man in kurzer Zeit, so bald einmal vollständige Karten entworfen sind, eine beträchtliche Strecke durchmustern, und wird gewiss immer in dieser Beschäftigung eine angenehme Erholung von andern mechanischen Arbeiten der beobachtenden und rechnenden Astronomie finden, auch ist es keinesweges nothwendig, diese Durchmusterung jede Nacht vollständig zu wiederholen.

Nach dieser Abschweifung, die uns ein Wort zu seiner Zeit schien, kommen wir auf die übrigen Artikel jenes Aufsatzes zurück. Ueber die Cometen von 1804 und 1805; \textsc{Schröter}'s und \textsc{Harding}'s\par
\clearpage
\noindent\SourceLeaf{500}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 495}}\par\nobreak\medskip
\noindent Beobachtungen des Saturnringes; \textsc{Schröter}'s und \textsc{Herschel}'s Bestimmungen der Durchmesser der neuen Planeten; \textsc{Piazzi}'s Beobachtungen der Parallaxe einiger Fixsterne. Einige aus den Berliner astronomischen Jahrbüchern entlehnte Formeln von \textsc{Camerer} und \textsc{Olbers}. Ueber \textsc{Bowditch}'s und \textsc{Mendoza}'s Verfahren, scheinbare Mondabstände auf die wahren zu reduciren. Nachrichten aus dem zweiten Bande der \emph{Asiatic Researches} über die Methoden der Hindus, die Sinustafeln zu berechnen. Die übrigen kleinern Artikel dieses Jahrganges enthalten Anzeigen verschiedener neuer astronomischer Werke; die officiellen Verhandlungen wegen Abschaffung des republikanischen, und Wiedereinführung des Gregorianischen Kalenders; Beobachtungen der Sonnenfinsterniss vom 16.\ Juni 1806, und des letzten Merkurdurchganges; das Programm wegen des auf die Berechnung der Störungen der Pallas gesetzten Preises; einige Verbesserungen der Tafeln bei \textsc{Lalande}'s Astronomie, und einen Auszug aus den meteorologischen Beobachtungen zu Paris vom Jahr XII.

In dem \emph{Jahrgange} für 1809 nehmen die auf der kaiserlichen Sternwarte vom 23.\ Sept.\ 1804 bis zu Ende des Jahres 1805 angestellten Beobachtungen 108 S.\ ein. Die neuen Planeten, Ceres, Pallas und Juno, wurden 1804 fleissig im Meridian beobachtet, letztere bis zum 24.\ December; allein ungern vermissen wir Beobachtungen der Pallas und Ceres vom Ende des Jahres 1805. Von den beiden Cometen des Jahres 1805 finden wir hier die Original-Beobachtungen. Hierauf folgen fünfjährige astronomische Beobachtungen \textsc{Messier}'s, von 1760\mbox{. . . .}1764, an welche sich die schon in frühern Bänden der Connoissance des tems mitgetheilten anschliessen.  Man findet hier eine Sonnenfinsterniss, zwei Mondfinsternisse, mehrere Bedeckungen von Fixsternen, auch eine des Mars, und eine grosse Menge Verfinsterungen der Jupiterstrabanten. Für Liebhaber der Meteorologie heben wir die Bemerkung aus, dass am 19.\ Juli 1760 zwischen vier und fünf Uhr Nachmittags das Quecksilber-Thermometer in Paris auf 32 Grad stieg. --- Astronomische Beobachtungen zu Viviers von \textsc{Flaugerques}. --- Von \textsc{Burckhardt} Einrichtung des Räderwerks zur Darstellung der Bewegungen der Planeten; einige Bemerkungen, um bei verschiedenen Gelegenheiten den Gebrauch des \textsc{Borda}ischen Kreises schärfer, allgemeiner und bequemer zu machen; Untersuchungen über die eigne Bewegung unsers Sonnensystems aus Vergleichung der beobachteten eignen Bewegungen der Fixsterne: das Resultat davon ist, dass sich darüber noch wenig Befriedigendes ausmachen lässt. Einige ältere Chinesische Beobachtungen von Solstitien, aus einem vom Pater \textsc{Gaubil} an \textsc{Delisle} ehemals eingeschickten, und auf der kaiserl.\ Bibliothek verwahrten Manuscripte. Noch von \textsc{Burckhardt}, Vorschlag einer neuen Einrichtung der Spiegel-Telescope; er fängt die vom grossen Spiegel zurückgeworfenen Strahlen in der halben Brennweite mit einem auf der Axe senkrechten Planspiegel auf, der sie auf die Oculare in dem durchbrochenen Hohlspiegel zurückschickt. Diese Einrichtung hat vor der \textsc{Newton}'schen den Vortheil, dass das ganze Teleskop bei einerlei Brennweite des Spiegels nur halb so lang wird; dagegen wird dem grossen Spiegel durch den kleinen (der im Durchmesser halb so gross sein muss) ein Viertel des in die Röhre fallenden Lichtes entzogen: der Künstler \textsc{Caroché} wird die Ausführung des Vorschlags versuchen. --- Bemerkungen über eine von \textsc{Ducum} in Bordeaux vorgeschlagene Methode, die Breite zur See durch zwei ausser dem Meridian gemessene Höhen zu bestimmen, denen der Berichterstatter auch verschiedene eigne Zusätze über dies Problem und die \textsc{Douwes}'sche Auflösung beigefügt hat. --- Von \textsc{Oltmanns} eine schätzbare Untersuchung über die Länge von Quito, nach Mondsabständen und Verfinsterungen von Jupiterstrabanten von Hrn.\ \textsc{v. Humboldt} und verschiedenen ältern Beobachtungen; sein Resultat für diese bisher so schwankend bestimmte Länge ist $5^{\mathrm u}\,24^{\mathrm m}\,20^{\mathrm s}$ westlich von Paris. --- Ueber eine Stelle in Ptolemäus Geographie, die Projectionsart des Marinus von Tyrus betreffend, worin man sehr mit Unrecht schon die Spur von Mercators Projection zu erkennen geglaubt hatte. --- Beobachtungen der Ceres, Pallas und Juno, von \textsc{Poczobut} und \textsc{Keschka} zu Wilna. --- Von \textsc{Henry} strenge Formeln für die Parallaxe der Länge und\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{501}%
\makebox[12mm][l]{{\large\bfseries 496}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Breite. --- Eine neue Art Mikrometer, von \textsc{Prony}. Die Idee, die hierbei zum Grunde liegt, ist so einfach, als sinnreich, und kann auch bei andern Gelegenheiten mit Nutzen angewandt werden. Um nemlich dem beweglichen Faden (dem Läufer) eine sehr langsame Bewegung zu geben, ohne dazu einer Schraube mit sehr feinen Gängen zu bedürfen, die nicht leicht auszuführen ist, und bald wandelbar wird, lässt er jenen durch eine Schraube mit ziemlich grossen Gängen bewegen, allein auf beiden Seiten dieser Gänge gibt er der Schraube auf derselben Axe andre, etwas Weniges engere oder weitere, unter sich gleiche, Gänge, wozu die Muttern in der Büchse festsitzen; auf diese Art wird die wahre Bewegung des Läufers nur von dem Unterschiede der beiden Arten von Gängen abhängen. --- Auszüge aus einigen neuen astronomischen Schriften; interessant sind die Auszüge aus einer Abhandlung von \textsc{Monteiro} über die Berechnung der Finsternisse im vierten Bande der Ephemeriden von Coimbra. --- Geschichte der Astronomie für 1807: betrifft hauptsächlich die Entdeckung der Vesta; deutsche Leser werden darüber hier nichts Neues antreffen. Von dem neuesten Cometen finden wir hier noch die ersten Beobachtungen von \textsc{Thulis} von 21. und 22. September; die Declinationen nur in ganzen Minuten. --- Einige geographische Bestimmungen im Mittelländischen Meere und an dessen Küste, von \textsc{Dionisio Alcala Galeano}. --- Den Beschluss dieses Jahrganges macht hier wieder ein Auszug aus \textsc{Bouvard}'s meteorologischen Beobachtungen vom Jahr XIII.

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-501-lower}{}\label{native-501-lower}
\begin{center}\parbox{.85\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 77. Seite 761..763. 1808 Mai 14.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\emph{Catalogue de \textup{501} étoiles suivi des tables relatives d'Aberration et de Nutation, par Antoine Cagnoli.} Modena 1807. 280 Seiten in Quart.

Dieses Sternverzeichniss war schon im X. Bande der \emph{Memorie di Matematica e di Fisica della Societa Italiana} abgedruckt, und erscheint hier verbessert und vermehrt. Jener erste Abdruck war auch von historischen Nachrichten über die Entstehung des Catalogs begleitet, wovon wir hier Einiges ausheben. \textsc{Cagnoli} hatte die Verfertigung eines Sternverzeichnisses aus eignen Beobachtungen schon im Jahre 1783 an seinem damaligen Aufenthaltsorte Paris angefangen, und nachher diese Arbeit in den Jahren 1788\mbox{. . .}1792 zu Verona mit denselben Instrumenten vollendet. Der Plan, welchen er sich dabei vorgesetzt hatte, ging dahin, nördlich vom Aequator in jeder Zone von einem halben Grad Ausdehnung in der Declination wenigstens vier zuverlässige Bestimmungen von Sternen zu geben, die in der geraden Aufsteigung ungefähr 6 Stunden von einander abständen. Hieraus ist die anfangs auffallende Auswahl der Sterne zu erklären, da keineswegs die hellsten in jedem Sternbilde ausgehoben sind, sondern statt dieser sich oft Sterne bis zur sechsten Grösse in dem Verzeichnisse befinden. Ganz konnte indessen \textsc{Cagnoli} doch diesem Plane nicht treu bleiben, theils weil nicht überall schickliche Sterne zu finden waren, theils weil Gesundheitsumstände und andre Störungen ihn daran hinderten. \textsc{Cagnoli} wollte bei seinem Verzeichniss nichts von Andern entlehnen; er bestimmte also, um die absoluten geraden Aufsteigungen zu erhalten, die von $\alpha$ im Fuhrmann durch 24 unmittelbare Vergleichung mit der Sonne, und fand hieraus ein mit \textsc{Maskelyne}'s neuester Angabe bis auf $1^{\prime\prime}$ stimmendes Resultat. Die Instrumente, womit die ganze Arbeit ausgeführt ist, sind ein beweglicher Quadrant von drei Fuss Halbmesser, dessen achromatisches Fernrohr zwei Zoll Oeffnung hat; ein achromatisches 3$\frac{1}{2}$fussiges Mittagsfernrohr mit 28 Linien Oeffnung, beide von \textsc{Megnié}, und eine vortreffliche, von \textsc{Robins} in Paris verfer-\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{502}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PASQUICH.\enspace STERNWARTE IN OFEN.\par}%
\makebox[12mm][r]{{\large\bfseries 497}}\par\nobreak\medskip
\noindent tigte, Pendeluhr. Alle diese Instrumente befinden sich gegenwärtig auf der Sternwarte zu Mailand. Einige Sterne sind übrigens nach Beobachtungen von \textsc{Cesaris} in Mailand bestimmt, und im Catalog durch ein besonderes Zeichen unterschieden.

Von den 501 Sternen des Verzeichnisses sind die meisten nördliche, nur 28 sind südliche. Ihre Stellungen sind für 1800 angegeben, und jeder Rectascension und Declination ist die Anzahl der Beobachtungen und der Unterschied der am meisten abweichenden mit beigefügt. Die Unterschiede von \textsc{Piazzi}'s Bestimmungen gehen bei dem grössern Theile der Sterne nur auf wenige Secunden, und es ist wirklich ein Beweis von vorzüglicher Geschicklichkeit und Sorgfalt, dass \textsc{Cagnoli} mit seinen, für einen solchen Zweck doch nur mittelmässigen, Hülfsmitteln diesen Grad von Schärfe hat erreichen können. Am Ende des Verzeichnisses sind sämmtliche Sterne noch einmal nach ihren Abständen vom Nordpol geordnet, welches für diejenigen, die diese Sterne zur Vergleichung anwenden wollen, sehr bequem ist.

Vorzüglich schätzbar sind die dem neuen Abdruck des Catalogs beigefügten speciellen Aberrations- und Nutations-Tafeln für die meisten dieser Sterne; erstere sind bereits nach der neuesten Bestimmung der Constante der Aberration von \textsc{Delambre} ($20^{\prime\prime}25$) berechnet, letztere hingegen gründen sich noch auf die Annahme der halben grossen und kleinen Axe der Nutations-Ellipse zu $9^{\prime\prime}0$ und $6^{\prime\prime}7$, und alle Zahlen derselben müssen demnach um den neunten oder vierzehnten Theil vergrössert werden, wenn sie mit \textsc{Laplace}'s oder \textsc{von Zach}'s neuesten Angaben in Uebereinstimmung gebracht werden sollen.

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-502-lower}{}\label{native-502-lower}
\begin{center}
\parbox{.77\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 85. Seite 841..843. 1808 Mai 28.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Unter dem Titel: \emph{Rechenschaft von meinen Vorschlägen zur Beförderung der Astronomie auf der königl. Universitäts-Sternwarte in Ofen}, hat der Director dieser Sternwarte, Hr. \textsc{Joh. Pasquich}, eine kleine Schrift drucken lassen, die über das zu hoffende künftige Aufblühen der Astronomie in Ungarn sehr erfreuliche Nachrichten enthält.

{\rightskip=0pt plus 3em Die seit 1780 in Ofen befindliche Sternwarte ist weder in Rücksicht der Bauart, noch der Instrumente, die sie besitzt, dem heutigen Zustande der Astronomie angemessen: dies war um so mehr zu bedauern, da den Statuten der Universität nach für die Sternwarte ausser dem Director noch zwei Adjuncten und ein Wärter unterhalten werden müssen. Die königliche Ungarische Statthalterei, an deren Spitze der erleuchtete Erzherzog Palatinus steht, sah ein, wie wichtig dieses Etablissement für die Wissenschaft und das Land werden könne, wenn hier thätige und ganz für ihre Wissenschaft lebende Männer mit bessern Hülfsmitteln ausgerüstet würden. Hr. Prof. \textsc{Pasquich} erhielt daher gleich nach seiner Anstellung als Astronom bei dieser Sternwarte den höchsten Befehl, Vorschläge zur Anschaffung neuer Instrumente zu thun: er that dies nach dem Grundsatze, dass es hier wirklich auf echte Beförderung der Wissenschaft abgesehen sei, zu welcher alle cultivirten Nationen Europas beizutragen sich verpflichtet halten. Seine Vorschläge wurden auch sowohl von dem Erzherzog Palatinus und der königl Statthalterei, als von dem Kaiser selbst, sogleich ohne alle Einschränkung genehmigt, und die ungesäumte Bestellung der Instrumente befohlen. Er wandte sich deshalb an den Artillerie-Hauptmann \textsc{Reichenbach} in München, der bekanntlich seit einigen Jahren dort eine Werkstätte zur Verfertigung mathematischer Instrumente errichtet hat, und nach mehreren Proben den ersten englischen Künstlern den Rang streitig machen zu können scheint. Es wurden bestellt: ein dreifussiger Repetitionskreis mit dreissigzolligem Azimutalkreise und silbernem Limbus, ein sechsfussiges Mittagsfernrohr, eine astronomische Secunden-Pendeluhr, eine astronomische Reise-Halbesecunden-Pendeluhr, ein achtzehnzolliger\par
\GaussVIGathering{VI.}{100}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{503}%
\makebox[12mm][l]{{\large\bfseries 498}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent astronomischer Kreis, ein zwölfzolliger Kreis zu terrestrischen Messungen, ein achtfussiges Fernrohr, ein Aequatoreal; welches alles, einige Reparaturen an andern Instrumenten noch mit inbegriffen, zu dem mässigen Preise von 7210 kaiserl. Gulden oder 8652 Gulden Reichswährung bedungen wurde. Ausserdem wurde noch eine astronomische Secunden-Pendeluhr bei dem Bergrath \textsc{Seyffert} in Dresden zu 360 Thaler bestellt. Die Ausführung jener Instrumente wurde durch den Krieg zwar unterbrochen, ist aber jetzt bis auf das achtfussige Fernrohr und das Aequatoreal ganz vollendet, und ein Theil der Instrumente bereits in Ofen angelangt, die übrigen werden täglich erwartet.\par}

Es bleibt daher jetzt nichts zu wünschen übrig, als dass dieser schöne Apparat bald ein würdiges Local finden möge, um zum Besten der Wissenschaft und zur Ehre der Ungrischen Nation und der hohen Beförderer angewandt werden zu können. Hr. \textsc{Pasquich} hat bereits einen schicklichen Platz für die neue Sternwarte vorgeschlagen, und nur einige besondre Umstände machen es noch ungewiss, ob man sich für denselben entscheiden wird. Auf alle Fälle darf man sicher erwarten, dass in kurzem Ungarn mit einem Tempel der Urania geschmückt sein wird, wozu man der Ungrischen Nation und der Wissenschaft selbst wird Glück wünschen können.

\par\bigskip
\Needspace{7\baselineskip}
\hypertarget{native-503-lower}{}\label{native-503-lower}
\GaussNewcommand{\SeebergResidualMark}{\hbox{\vrule width0pt height3.272222bp depth0pt\pdfliteral{q 0 g 2.927778 1.377778 m 2.927778 1.205556 l 2.755556 1.033333 l 2.755556 0.172222 l 2.927778 0.000000 l 3.100000 0.172222 l 3.100000 1.377778 l h 0.172222 3.272222 m 0.000000 3.100000 l 0.000000 2.927778 l 0.172222 2.755556 l 1.205556 2.755556 l 1.377778 2.927778 l 2.066667 2.927778 l 2.238889 2.755556 l 2.755556 2.755556 l 2.927778 2.583333 l 2.927778 2.411111 l 3.100000 2.411111 l 3.100000 2.583333 l 3.444444 2.927778 l 6.027778 2.927778 l 6.200000 3.100000 l 6.027778 3.272222 l 3.961111 3.272222 l 3.788889 3.100000 l 3.616667 3.100000 l 3.444444 3.272222 l 2.583333 3.272222 l 2.411111 3.100000 l 0.516667 3.100000 l 0.344444 3.272222 l h f* Q}\kern6.200000bp}}
\GaussNewcommand{\SeebergMoon}{\MoonLeft}

\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 106. Seite 1049..1052. 1808 Juli 2.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Ueber den gegenwärtigen Zustand der berühmten Sternwarte \emph{Seeberg} ist uns kürzlich von Hrn. \textsc{von Lindenau} eine authentische Nachricht in einem besondern Aufsatze zugesandt worden, woraus ein Auszug den Verehrern der Himmelskunde um so willkommner sein wird, da hierüber seit einiger Zeit aus trüben Quellen manche ungegründete Nachrichten ins Publicum gebracht waren. Die Kriegsunruhen, verbunden mit einigen am Dache der Sternwarte erforderlich gewordenen Reparaturen, hatten im Jahre 1806 die Abnahme der Instrumente nothwendig gemacht: mancherlei Umstände, deren Aufzählung nicht hieher gehört, erlaubten erst zu Anfang dieses Jahres, wegen Wiederaufstellung derselben die nöthigen Anstalten zu treffen. Hr. \textsc{von Lindenau}, welcher schon einmal, in Abwesenheit des Hrn. \textsc{von Zach}, die Aufsicht über die Sternwarte geführt hatte, wurde von des Herzogs von Sachsen-Gotha Durchl. mit jenem Geschäfte beauftragt, und nahm am 9. April auf der Sternwarte seine Wohnung. Erst am 20. April konnte, der widrigen Witterung wegen, mit der Wiederaufstellung der Instrumente der Anfang gemacht werden: inzwischen wurde nachher dies Geschäft von mehreren hellen Nächten so gut begünstigt, dass Ende Aprils Passage-Instrument, Quadrant und Regulator in beobachtungsfertigem Zustande war. Wie vollkommen dem Hrn. \textsc{von Lindenau} die Berichtigung der Instrumente sogleich gelungen ist, beurkundet eine schöne Reihe zahlreicher, vom 29. April bis 9. Mai angestellter und uns mitgetheilter, Beobachtungen, von denen wir hier, des beschränkten Raumes dieser Blätter wegen, nur einige wiedergeben können:

\begin{center}
\emph{Beobachtungen der Sonne.}

\smallskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrr|rrr|r}
1808 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Seeberg}} & \multicolumn{3}{c|}{\shortstack{Gerade Aufsteigung\\der Sonne}} & \shortstack{Fehler der\\Tafeln} \\
\hline
April 30 & $23^{\mathrm{u}}$ & $57^{\mathrm{m}}$ & $4^{\mathrm{s}}16$ & $37^{\circ}$ & $29^{\prime}$ & $4^{\prime\prime}2$ & $+3^{\prime\prime}8$ \\
Mai 3 & 23 & 56 & 42.06 & 40 & 20 & 57.4 & $+1.0$ \\
5 & 23 & 56 & 29.87 & 42 & 16 & 9.9 & $+2.5$ \\
6 & 23 & 56 & 24.89 & 43 & 14 & 3.3 & $-2.0$ \\
7 & 23 & 56 & 20.06 & 44 & 11 & 59.0 & $-0.5$ \\
9 & 23 & 56 & 11.73 & 46 & 8 & 15.5 & $+\,2.6$ \\
\hline
\multicolumn{7}{r|}{Fehler der Tafeln im Mittel} & $+1.8$ \\
\end{tabular}}
\end{center}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{504}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VON LINDENAU.\enspace STERNWARTE SEEBERG.\par}%
\makebox[12mm][r]{{\large\bfseries 499}}\par\nobreak\medskip
\begin{center}
\emph{Beobachtungen des Mondes.}

\smallskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrr|rrr|r}
1808 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Seeberg}} & \multicolumn{3}{c|}{\shortstack{Ger. Aufsteig. des\\westl. $\MoonLeft$randes}} & \shortstack{Fehler der\\Tafeln.} \\
\hline
Mai 2 & $5^{\mathrm{u}}$ & $20^{\mathrm{m}}$ & $37^{\mathrm{s}}63$ & $120^{\circ}$ & $34^{\prime}$ & $0^{\prime\prime}3$ & $+2^{\prime\prime}5$ \\
3 & 6 & 10 & 48.31 & 134 & 7 & 50.4 & $+0.6$ \\
4 & 7 & 0 & 59.58 & 147 & 41 & 52.8 & $+5.7$ \\
5 & 7 & 51 & 44.20 & 161 & 24 & 15.9 & $+6.2$ \\
6 & 8 & 43 & 44.35 & 175 & 25 & 30.6 & $+3.1$ \\
7 & 9 & 37 & 44.89 & 189 & 57 & 4.3 & $+2.3$ \\
8 & 10 & 13 & 19.15 & 205 & 7 & 5.8 & $+6.7$ \\
\hline
\multicolumn{7}{r|}{Mittlerer Fehler der Tafeln} & $+3^{\prime\prime}9$ \\
\end{tabular}}
\end{center}

Die Tafeln, womit die Beobachtungen verglichen wurden, sind die neuen Sonnentafeln des Hrn. \textsc{von Zach}, und die Mondstafeln von \textsc{Bürg}.

Ausserdem theilte uns Hr. \textsc{von Lindenau} noch 8 beobachtete Oerter des \emph{Uranus} mit, 11 Oerter des \emph{Saturn}, 6 Oerter des \emph{Jupiter}, 9 Oerter der Venus, 8 Oerter des \emph{Merkur}: wir begnügen uns, hier nur die von Hrn. \textsc{von Lindenau} daraus gezogenen Endresultate anzuführen. Der mittlere Fehler der \textsc{de Lambre}'schen Uranustafeln für diese Epoche war $-0^{\prime\prime}8$ in der Länge, und $-16^{\prime\prime}$ in der Breite, der mittlere Fehler der Saturnstafeln in der Länge $+9^{\prime\prime}1$, in der Breite $-4^{\prime\prime}3$; die Opposition des Saturn 1808, Mai 9, $8^{\mathrm{u}}25^{\mathrm{m}}47^{\mathrm{s}}2$ mittl. Zeit in Seeberg; der mittlere Fehler der Jupiterstafeln in der Länge $-1^{\prime\prime}6$, in der Breite $-1^{\prime\prime}9$. Die Beobachtungen der Venus und des Mercur hat Hr. \textsc{von Lindenau} nicht verglichen, weil er die Tafeln dieser Planeten dem heutigen Zustande der Astronomie nicht mehr angemessen fand. Seit einem Jahre beschäftigt er sich selbst mit Sammlung von Materialien zu neuen Venustafeln, wozu er schon mehr als 200 gute Beobachtungen zusammengebracht hat; hiedurch, und mit Benutzung der von \textsc{la Place} entwickelten Störungsgleichungen, hofft er bald etwas Vollkommneres, als die bisherigen Tafeln, liefern zu können.

Als Hauptgegenstand seiner practischen Beschäftigungen während seines Aufenthalts auf der Seeberger Sternwarte hat sich Hr. \textsc{von Lindenau} die Bestimmung der Refractionen und der jährlichen Parallaxe der Fixsterne in gerader Aufsteigung vorgesetzt. Wenn es gegründet ist, dass $\alpha$ Lyrae eine Declinations-Parallaxe von $4\ldots5^{\prime\prime}$ zeigt, so muss die Parallaxe in gerader Aufsteigung $7^{\prime\prime}$ betragen, also der Unterschied des positiven und negativen Maximum fast auf eine Zeitsecunde steigen. Wird also ein solcher Stern mit mehreren in der Nähe befindlichen kleinen verglichen, so darf man hoffen, dass eine solche Differenz dem so vortrefflichen 8füssigen \textsc{Ramsden}schen Passage-Instrument nicht entgehen wird. Freilich wird die Vergleichung mit kleinen Sternen im positiven und negativen Maximum bedeutenden \emph{practischen} Schwierigkeiten unterworfen sein.

Die Beobachtungen der Refractionen hat Hr. \textsc{von Lindenau} bereits angefangen: obgleich es noch zu früh ist, ein bestimmtes Resultat schon jetzt daraus zu ziehen, so vereinigen sie sich doch alle dahin, bei einem Barometerstande von 28 Zoll und einer Temperatur von $10^{\circ}$ Reaumür eine Horizontalrefraction von $37\ldots40^{\prime}$ zu geben. (Wir bemerken bei dieser Gelegenheit, dass auch Hr. Inspector \textsc{Bessel} aus einer sehr sorgfältigen Discussion der \textsc{Bradley}'schen Beobachtungen die Nothwendigkeit, die gewöhnliche Angabe der Horizontalrefraction beträchtlich vergrössern zu müssen, geschlossen hat). — Ueberhaupt wird Hr. \textsc{von Lindenau} nach Jahresfrist die Resultate seines Aufenthalts auf der Seeberger Sternwarte den Astronomen umständlich vorlegen.

Das ganze, zur eigentlichen Sternwarte gehörige, Gebäude ist jetzt völlig wieder hergestellt, und an der Wiedererbauung des Wohngebäudes wird gearbeitet, so dass es hoffentlich ebenfalls noch im Laufe dieses Sommers vollendet sein wird.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{505}%
\makebox[12mm][l]{{\large\bfseries 500}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\parbox{.83\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 119. Seite 1185..1192. 1808. Juli 23.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Exposition du système du monde, par} M. \textsc{Laplace}, \emph{chancelier du Senat-Conservateur etc. Troisième édition, revue et augmentée par l'auteur. Chez Courcier,} 1808. 405 Seiten in Quart. Mit dem Bildnisse des Verfassers.

Der Gegenstand, der Plan, die Behandlungsart und der Werth dieses in seiner Art classischen Werks, wovon die frühern Ausgaben sich in Jedermanns Händen befinden, sind zu bekannt, als dass wir uns jetzt noch dabei aufhalten dürften; von dem Inhalte findet man auch schon im 97. u. 131. Stück dieser Blätter vom Jahr 1798, nach der Deutschen Uebersetzung der ersten Ausgabe, eine ausführliche Anzeige. Die zweite Ausgabe, welche 1799 erschien, hatte eben keine bedeutende Aenderungen erlitten. Wir begnügen uns also hier, nur die vornehmsten Aenderungen und Zusätze zu berühren, wodurch diese dritte Ausgabe sich von den frühern unterscheidet. Dass die Vermehrungen erheblich sein müssen, zeigt schon die grössere Seitenzahl, da die zweite Ausgabe nur 351 S. hatte. Diese Vermehrungen bestehen theils aus einigen grössern Zusätzen, theils aus einer grossen Menge kleinerer, wodurch der Inhalt der abgehandelten Materien grössere Vollständigkeit, und ihre Darstellung noch innigern Zusammenhang, noch mehr Evidenz, Fruchtbarkeit und Interesse erhält. Ein besonderer Vorzug dieses Werks besteht darin, dass von den numerischen Resultaten der Astronomie, in so fern sie in eine allgemeine Darstellung der Umrisse gehören können, die neuesten und bewährtesten Bestimmungen mitgetheilt werden, in welcher Rücksicht es um so mehr als Autorität gelten kann, da sehr viele davon durch die eigenen tiefen Untersuchungen des Verf. begründet oder veranlasst sind. Wir glauben Manchem einen angenehmen Dienst zu erweisen, wenn wir die vornehmsten davon, die seit der 2. Ausgabe neue Verbesserungen erhalten haben, in dieser Anzeige ausheben. 

Das \emph{erste Buch}, welches sich mit den \emph{scheinbaren} Bewegungen der Himmelskörper beschäftigt, hat zwei neue Kapitel erhalten, nemlich \emph{das zehnte} über die teleskopischen Planeten, Ceres, Pallas, Juno und Vesta, und \emph{das eilfte} über die Bewegung der Planeten um die Sonne, wogegen das zweite des zweiten Buchs mit der gleichen Ueberschrift weggeblieben ist. In der That gewinnt die Darstellung der Gründe für die wahre Weltordnung dadurch an Evidenz, wenn schon vorher ausgeführt ist, dass die Bewegungen der Planeten uns genau so erscheinen, als geschähen sie in Epicykeln, deren Mittelpunkt stets mit der Sonne zusammenfiele, und mit dieser sich um die Erde bewegte. Dies lässt sich bei Venus und Merkur aus ihren Phasen in Verbindung mit den successiven Veränderungen ihrer scheinbaren Durchmesser, bei Jupiter und Saturn aus den Verfinsterungen der Trabanten und den Verschwindungen des Ringes beweisen. Diese Folgerungen aus den Thatsachen gehören also allerdings in den ersten Abschnitt, da sie von der Wahl des Weltsystems unabhängig sind; aber vor Erfindung der Fernröhre waren diese Thatsachen freilich unbekannt, und \textsc{Ptolemaeus} konnte daher in seinem Systeme bei jedem Planeten nur das Verhältniss der Halbmesser der Cirkel und Epicykel angeben, und musste ihre absoluten Grössen unbestimmt lassen.

Von verbesserten Angaben numerischer Resultate in diesem Buche bemerken wir folgende, wobei wir uns auf die Seitenzahl der zweiten Ausgabe beziehen: dass dabei überall die neuen Decimaleintheilungen zum Grunde liegen, brauchen wir nicht zu erinnern. S. 6 Schiefe der Ekliptik für 1801, $26^{\circ}\,07315$, Säcularabnahme derselben (S. 11) für gegenwärtiges Jahrhundert $160^{\prime\prime}85$, S. 16 der siderische Tag 0.997269672 des mittlern Sonnentages. S. 17 das tropische Jahr jetzt 365.242264 Tage. S. 20 Sideralumlauf des Mondes 27.3216610716 Tage für den Anfang des 19. Jahrh., Sideralumlauf der Erdnähe 3232.58075\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{506}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries LAPLACE.\enspace EXPOSITION DU SYSTÈME DU MONDE.\par}%
\makebox[12mm][r]{{\large\bfseries 501}}\par\nobreak\medskip
\noindent Tage, des Knoten 6793.42118 Tage; die Epoche für 1801 (Mitternacht vor dem 1. Januar in Paris) für die mittlere Länge des Mondes $124^{\circ}01299$, für die Erdnähe $295^{\circ}66824$, für den aufsteigenden Knoten $17^{\circ}6933$. Ferner, Excentricität der Mondbahn 0.0548553, Neigung $5^{\circ}7222$, synodischer Umlauf des Mondes 29.58058817896 Tage. Die sich auf die Planeten beziehenden neuen Bestimmungen werden wir weiter unten zusammenstellen. S. 51 die grosse Axe der Nutationsellipse $59^{\prime\prime}56$, die kleine in Theilen des Parallelkreises $111^{\prime\prime}30$. S. 55 der nordische Grad unter der mittlern Breite $73^{\circ}7$, welcher nach den Franz. Astronomen 100696 Meter hatte, wird nach der neuen Schwed. Gradmessung nur 100316.1 Meter. Vielleicht würde auch der von \textsc{Lacaille} am Cap gemessene Grad, auf welchen man wohl etwas zu viel Gewicht gelegt zu haben scheint, um die Unregelmässigkeit der Figur der Erde zu beweisen, bei wiederholter Messung eine nicht unbeträchtliche Aenderung erleiden. Der Erzählung der vornehmsten Methoden, die Länge zu bestimmen, hat \textsc{Laplace} den Wunsch beigefügt, dass alle Nationen sich dahin vereinigen möchten, die Länge, anstatt von der vornehmsten Landessternwarte, von irgend einem physisch vorzüglich ausgezeichneten Punkte zu zählen, wozu sich besonders der Pik von Teneriffa gut eignen würde. S. 81 das Verhältniss des specifischen Gewichts der atmosphärischen Luft zu dem des Quecksilbers bei 0.76 Barometerstande und beim schmelzenden Eise wie 1 zu 10477.9. Der ganze Abschnitt über die Höhenmessungen mit dem Barometer und über die Strahlenbrechung ist mit mehr Ausführlichkeit behandelt.

Im \emph{zweiten Buche}, von den wahren Bewegungen der Himmelskörper, finden wir wenige Aenderungen, als dass im VI. (jetzt V.) Capitel die Schätzung der Wahrscheinlichkeit, dass zwei beobachtete Cometen von beinahe gleichen Elementen nur Einer sind, weggeblieben ist, und dagegen einige Vermuthungen über die Verwendung der Sonnenwärme auf den Cometen gewagt sind. Gänzlich umgearbeitet ist hingegen die Tafel der Bestimmungsstücke der sämmtlichen Planeten, die wir daher ihrer Wichtigkeit wegen hier ganz aufnehmen. Dass \textsc{Laplace} jetzt die Epoche von der Mitternacht zwischen dem 31. December und 1. Januar zählt, ist bereits erwähnt.

\begin{center} \Needspace{140pt}
{\small\setlength{\tabcolsep}{6pt}
} \end{center}

Die Elemente der vier neuen Planeten, welche hier gegeben werden, sind bei der Ceres die 11., bei der Pallas die 9., bei der Juno die 6. von \textsc{Gauss}, bei der Vesta diejenigen, welche Hr. \textsc{Burkhardt} in der Connoissance des tems 1809 gegeben hat, und bei denen nur erst wenige Beobachtungen benutzt waren. Wir lassen sie daher hier weg, da in Deutschland längst genauere bekannt sind (Monatl. Corresp. Febr. 1808; Gött. gel. Anz. 1808 St. 14. 40. 107).

Auch das \emph{dritte Buch}, über die Gesetze der Bewegung, hat nur ein paar kleine Zusätze erhalten, die sich auf die Darstellung der ersten Grundsätze der Dynamik in Gleichungen, auf das Princip der kleinsten Wirkung, auf den Begriff \emph{Masse}, und die beiden Arten des Gleichgewichts beziehen.

Im \emph{vierten Buche}, über die Theorie der allgemeinen Schwere, ist das Kapitel über die Störungen der elliptischen Bewegungen der Planeten das zweite geworden; zwei neue Kapitel, über die Trabanten des Saturn und Uranus, und über diejenige Anziehung der kleinsten Theile der Körper, welche nur in unmerklichen Entfernungen merklich ist (attraction moléculaire), sind hinzugekommen. Dieses letztere Kapitel gibt eine Uebersicht dieser Theorie, die \textsc{Laplace} in zweien Supplementen zu seiner Mécanique céleste (De l'action capillaire, und Supplément à la théorie de l'action capillaire) entwickelt, und mit so überraschend glücklichem Erfolge zu einer mathematischen Erklärung der Strahlenbrechung, der Phänomene der Haarröhren, des Anziehens und Abstossens kleiner, auf einer Flüssigkeit schwimmenden, Körper, des Zusammenhängens einer Scheibe mit einer Flüssigkeit, des Schwimmens kleiner fester Körper in einer specifisch leichtern Flüssigkeit u.s.w. angewandt hat. Diese Entdeckungen machen Epoche in der Physik: sie brechen die Bahn zu einer Wissenschaft, die für die Natur in Beziehung auf die kleinsten Theile der Körper das sein wird, was die Gravitationslehre für die Natur im Grossen ist. Eine ausführlichere Anzeige davon müssen wir uns aber auf eine andere Gelegenheit versparen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{508}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries LAPLACE.\enspace EXPOSITION DU SYSTÈME DU MONDE.\par}%
\makebox[12mm][r]{{\large\bfseries 503}}\par\nobreak\medskip
Von kleinern Abänderungen und Zusätzen bemerken wir ’aus diesem Abschnitt noch folgende: Die grosse Gleichung des Saturn steigt auf $9111^{\prime\prime}41$, und ihre Periode ist von $921\frac{1}{2}$ Jahren; die grosse Gleichung des Jupiter ist $3720^{\prime\prime}36$. Das Verhältniss der Massen der Planeten zu der Masse der Sonne ist wie 1 zu den Zahlen 2025810 bei Merkur; 356632 bei Venus; 337086 bei der Erde; 2546320 bei Mars; 1067.09 bei Jupiter; 3534.08 bei Saturn; 19504 bei Uranus. Der scheinbare Jupitersdurchmesser in der Distanz 1 ist $599^{\prime\prime}151$; das Verhältniss der Schwere eines Körpers unter dem Erdäquator, unter dem Jupitersäquator, und unter dem Sonnenäquator wie die Zahlen 1000, 2566, 27933. Bei der Theorie des Mondes sind mehrere Zusätze eingeschaltet, über die Ungleichheiten, welche von der Abplattung der Erde und von der Parallaxe der Sonne abhängen, ferner über die Säcularungleichheiten in der Bewegung des Knoten und der Apsiden, und über die vor einigen Jahren entdeckte Gleichung, deren Periode von 184 Jahren ist. --- Auch der Abschnitt über die Jupiterstrabanten hat verschiedene weitere Ausführungen erhalten.

Das \emph{fünfte Buch} enthält die Geschichte der Astronomie: auch hier nur Umrisse, die aber, von einer solchen Hand gezeichnet, für den Kenner wie für den Liebhaber ein hohes Interesse haben. Le tableau des progrès de la plus sublime des sciences naturelles, sagt \textsc{Laplace}, toujours croissans au milieu même des révolutions des empires, pourra consoler des malheurs dont les récits remplissent les annales de tous les peuples. Auch dieser Theil des Werks ist mit manchen Zusätzen und interessanten Reflexionen bereichert. Dahin gehören die Bemerkungen über die Spuren von astronomischen Kenntnissen, die man bei den Eingebornen von Mexico und Peru antraf. Jene hatten eine sehr genaue Kenntniss von der Länge des tropischen Jahrs; sie bedienten sich einer Einschaltungsmethode, wobei dasselbe zu $365\frac{25}{104}$ Tagen oder 365 Tagen 5 Stunden 46 Min. 9 Sec. vorausgesetzt wird. Dabei ist es sehr merkwürdig, dass ihnen die Zeitabtheilung in Wochen, welche man bei allen Völkern der alten Welt findet, unbekannt war, und dass sie statt derselben eine Periode von fünf Tagen hatten.

Am Schlusse des Werks finden sich noch sechs historische Anmerkungen. Die erste bezieht sich auf ein paar Chinesische Beobachtungen von \textsc{Tcheou-Kong}, wonach ungefähr um das Jahr 1100 vor unsrer Zeitrechnung die Schiefe der Ekliptik $26^{\circ}5563$, und die gerade Aufsteigung des Sterns $\varepsilon$ im Wassermann $297^{\circ}8096$ war; nach \textsc{Laplace}'s Formeln sollte für jenes Jahr jene $26^{\circ}5161$, und diese $298^{\circ}7265$ sein; um die letztern Zahlen in völlige Uebereinstimmung zu bringen, brauchte man nur noch 54 Jahre weiter zurück zu gehen. Die zweite betrifft eine Nachricht, die uns \textsc{Geminus} über die Kenntnisse der Chaldäer vom Mondslaufe aufbehalten hat. Die dritte Note betrifft \textsc{Pytheas} Beobachtung des Solstitiums zu Marseille; die vierte vergleicht \textsc{Hipparchs} Angaben für die Bewegung des Mondes in Beziehung auf die Sonne, die Erdnähe und den Knoten mit den Bestimmungen, die aus \textsc{Laplace}'s Theorie der Säcularungleichheiten folgen; die fünfte vergleicht die grösste Mittelpunktsgleichung der Sonne, die Lage der Sonnenferne, die Länge des Jahrs und die Schiefe der Ekliptik nach den Bestimmungen der Araber, mit den neuesten Angaben; endlich die sechste stellt die Bestimmungen der Schiefe der Ekliptik von \textsc{Tcheou-Kong} 1100 J. vor Chr. Geb., von \textsc{Pytheas} 350 vor Chr. Geb., von \textsc{Ibn Junis} im J. 1000, von \textsc{Cocheou-Kong} im Jahr 1280, von \textsc{Ulug-Beigh} im Jahr 1437, und die neuesten von 1801 mit den Resultaten der Theorie zusammen.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{509}%
\makebox[12mm][l]{{\large\bfseries 504}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}
\parbox{.83\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 155. Seite 1545..1552. 1808. September 26.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Bei dem Verfasser, und in Commission bei \textsc{Fr. Braunes}: \emph{Astronomisches Jahrbuch für das Jahr} 1810, \emph{nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen und Nachrichten. Von} \textsc{J. E. Bode}. 1807. 268 Seiten in Octav, und eine Kupfertafel. Berlin.

Die Einrichtung des ersten Theils dieses geschätzten und jedem Astronomen unentbehrlichen Jahrbuches, der den astronomischen Kalender enthält, ist dieselbe, wie in dem vorhergehenden Jahrgange. Da indess der würdige Hr. Herausgeber von jeher unermüdet die Brauchbarkeit desselben zu erhöhen bemühet gewesen ist, und dahin abzweckende Vorschläge und Wünsche nicht unbeachtet gelassen hat; so erlauben wir uns hier einige solche Wünsche darzulegen, die, wie wir bestimmt wissen, auch mehrere andere Astronomen längst gehegt haben. Die ausführliche Erläuterung des Kalenders und seines Gebrauchs ist seit dem Jahrgange 1800 nicht wieder abgedruckt; wir finden dies sehr lobenswerth, da dieser ziemlich starke Aufsatz einen besser zu nützenden Platz einnehmen würde, und man ausserdem \emph{das Meiste}, was er enthält, ohnedies bei jedem als bekannt voraussetzen darf, der sich mit Beobachtung des Himmels beschäftigen will. Allein Einiges aus dieser Erklärung, was nemlich das Willkührliche und sich nicht von selbst Verstehende bei dem Kalender bestrifft, sollte doch wirklich zum stehenden Artikel gemacht, oder sonst auf irgend eine Art dem Kalender einverleibt werden. Dass z. B. die Planetenörter alle für Mitternacht wahre Berliner Zeit angesetzt sind, mit Ausnahme der Venus und des Merkur, deren Stellungen für den Mittag gelten, ist Etwas, das Niemand von selbst erräth, und worüber Jeder in Ungewissheit bleibt, der nicht Gelegenheit hat, den Jahrgang von 1800 nachzuschlagen. Eben so, dass die Bedeckungen der Fixsterne vom Monde für wahre, und nicht für die jetzt bei fast allen Astronomen gebräuchliche mittlere Zeit gelten. Bei der scheinbaren Schiefe der Ekliptik wird die Nutation immer mit verändertem Zeichen angegeben: ohne Erklärung versteht sich dies doch nicht von selbst, und man sollte eher glauben, dass man, da doch die scheinbare Schiefe, die mit der Nutation behaftet ist, von jener diese abziehen müsste, um die mittlere zu erhalten, da es sich doch mit der im Jahrbuch angesetzten umgekehrt verhält. Auch können wir es nicht billigen, dass Hr. \textsc{Bode} die Schiefe der Ekliptik noch immer nach Hrn. \textsc{von Zach}'s ältern Sonnentafeln angibt, die nach den neuern, schon seit vielen Jahren von Englischen, Französischen und Italiänischen Astronomen angestellten, Beobachtungen um $8^{\prime\prime}$ zu gross ist, daher auch alle Declinationen der Sonne im Jahrbuche zu gross sind, und also nach Verschiedenheit der Jahreszeiten unrichtige Polhöhen geben, wenn man sich auf dieselben verlässt. Zu wünschen wäre es auch, dass Hr. \textsc{Bode} die unbequeme Angabe der Zeit nach Vormittags- und Nachmittagsstunden mit der bei den Astronomen üblichen vertauschen möchte. Es sind uns mehrere Beispiele bekannt, dass Sternbedeckungen und Jupiterstrabanten-Verfinsterungen blos wegen der Angabe nach bürgerlicher Zeit verfehlt sind. Bei den Stellungen der Planeten hat Hr. \textsc{Bode} nach einem Wunsche, den ein Recensent im 41. Stück der Literaturzeitung 1797 geäussert hatte, seit dem J. 1800 auch die heliocentrischen Längen und Breiten aufgenommen, aber dafür die geraden Aufsteigungen weggelassen: wir sind damit nie zufrieden gewesen, und glauben, dass die geocentrische gerade Aufsteigung und Abweichung das Allerwesentlichste in einer astronomischen Ephemeride ist; wir würden lieber alle übrigen sich auf die Planeten beziehenden Columnen entbehren, als diese beiden nothwendigen Stücke; lieb würde es gewiss in mancher Rücksicht jedem Astronomen sein, wenn die Abstände von der Erde beigefügt würden, die zur Bestimmung der Aberration unentbehrlich sind. Die Gründe, warum die heliocentrischen Oerter von jenem Rec. gewünscht wurden, scheinen uns so erheb-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{510}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE.\enspace ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 505}}\par\nobreak\medskip
\noindent lich nicht, und wir glauben, dass von diesen beiden Columnen wenig Gebrauch gemacht werden kann, zumal da Hr. \textsc{Bode} unter den monatlichen Erscheinungen die Oppositionen und Conjunctionen der Planeten angibt, welche sich allenfalls eben so leicht aus den geocentrischen ableiten lassen. Wir könnten hier noch manche andre Wünsche beifügen, die ein vieljähriger Gebrauch der astronomischen Ephemeriden veranlasst hat; da sich indessen dieselben nicht wohl ohne grössere Abänderungen in der Gestalt und Einrichtung derselben ausführen liessen, so schränken wir uns hier nur auf einen ein, durch dessen Erfüllung der verdienstvolle Herausgeber alle diejenigen sehr verpflichten würde, die viel mit Planeten- und Cometenrechnungen zu thun haben, und denen die Berechnung von Sonnenörtern immer einen sehr grossen Zeitaufwand verursacht. Dieser könnte in sehr vielen Fällen ganz vermieden werden, wenn die Abstände der Sonne von der Erde, oder deren Logarithmen, allenfalls sogar mit Einer Decimalstelle weniger, als Hr. \textsc{Bode} in den vier letzten Jahrgängen geliefert hat, für alle einzelne Tage des Jahrs gegeben würden; für die dadurch etwas vergrösserte Arbeit könnte der Herausgeber sich durch Weglassung der Secunden bei den Längen und Breiten des Mondes schadlos halten, deren Berechnung eine ungeheure Arbeit kostet, und von denen, wie wir glauben behaupten zu können, doch wenig oder gar kein Gebrauch gemacht wird.

Nach diesen Bemerkungen über die Einrichtung des Jahrbuchs, zu denen uns blos unser aufrichtiger Wunsch, die Brauchbarkeit desselben noch erhöhet zu sehen, veranlasst hat, wenden wir uns zu den Abhandlungen, wodurch das astronomische Jahrbuch einen dauernden Werth erhält. Diese sind: 1) Untersuchung der wahren elliptischen Bewegung des Cometen von 1769, von \textsc{Fr. W. Bessel}. Diese Schrift wurde zur Concurrenz um einen Preis von 30 Friedrichsd'or eingesandt, welchen ein Ungenannter auf die beste astronomische Abhandlung oder die merkwürdigste Entdeckung gesetzt hatte; man erkannte aber Hrn. \textsc{Bessel} nur die eine Hälfte zu, und die andere Hrn. \textsc{Huth}, als Mitentdecker der beiden Cometen des J. 1805. Die elliptische Bahn jenes Cometen hatte schon mehrere Astronomen beschäftigt, unter denen der Pater \textsc{Asklepi} diese Untersuchung am sorgfältigsten behandelt hatte. Indess verdiente dieser Gegenstand allerdings eine neue Bearbeitung, wozu besonders die grossen Reformen unsrer Sternverzeichnisse und Sonnentafeln einluden, mit deren Hülfe man viel zuverlässigere Resultate zu erhalten hoffen durfte. Hr. \textsc{Bessel} hat ihn jetzt so musterhaft behandelt und erschöpft, dass nichts zu wünschen übrig bleibt. Wenn man zugestehen darf, dass die von Hrn. \textsc{Bessel} aus einer neuen höchst sorgfältigen Discussion der sämmtlichen guten Beobachtungen abgeleiteten Fundamentalpositionen auf $5^{\prime\prime}$ in gerader Aufsteigung und Abweichung zuverlässig sind, so wird des Cometen Umlaufszeit zwischen die Grenzen $1691\frac{3}{5}$ und 2673 Jahren eingeschlossen. Eine besondere Aufmerksamkeit verdient Hrn. \textsc{Bessel}'s Verfahren, die Wirkung der Refraction zu berechnen, nur Schade, dass die hiezu gehörigen Formeln durch mehrere Druckfehler ganz entstellt, und daher ohne Zuziehung eines spätern ausführlichen Aufsatzes über diesen Gegenstand in der Mon. Corresp. gar nicht zu gebrauchen sind. 2) Ueber die geographische Länge von Havanna, von Hrn. \textsc{Oltmanns}; nach Beobachtungen von \textsc{Churrucca}, \textsc{Robredo}, \textsc{v. Humboldt} und \textsc{Galiano} im Mittel $5^{\mathrm u}\,38^{\mathrm m}\,51^{\mathrm s}5$ westlich von Paris. 3) Tafeln zur Reduction der Höhen des Polarsterns auf die Meridianhöhe, für die Breite von Berlin. 4) Scheinbare Lichtveränderungen des Algol für die Jahre 1808, 1809, 1810, von Hrn. Prof. \textsc{Wurm}. 5) Drittes und viertes Verzeichniss der verglichenen Lichtstärke der Fixsterne, von Hrn. \textsc{Herschel}. 6) Ueber die wahre geographische Länge des in Peru gemessenen Breitengrades, von Hrn. \textsc{Oltmanns}; aus Beobachtungen von \textsc{Humboldt}'s, \textsc{Ulloa}'s und der Franz. Akademiker im Mittel die Länge von Quito $5^{\mathrm u}\,24^{\mathrm m}\,20^{\mathrm s}$, wofür der letzte Band der Connoissance des tems für 1809 noch $5^{\mathrm u}\,21^{\mathrm m}\,0^{\mathrm s}$ nach \textsc{Bouguer} angab. 7) Tafeln zur Berechnung der jährlichen Veränderung der geraden Aufsteigung und Abweichung der Fixsterne. In diesen Aufsatz haben sich mehrere Unrichtigkeiten eingeschlichen. Nicht die Wirkung der Sonne und des Mondes bringt die jähr-\par
\GaussVIGathering{VI.}{102}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{511}%
\makebox[12mm][l]{{\large\bfseries 506}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent liche Aenderung $50^{\prime\prime}15$ in der Länge hervor, die durch die Veränderung der Schiefe der Ekliptik um $0^{\prime\prime}135$ noch vermehrt wird (wie der Verf. des Aufsatzes sich ausdrückt), sondern die durch die Wirkung der Sonne und des Mondes erzeugte (so genannte Luni-solar-)Präcession wird durch die Verrückung der Ekliptik, die mit der Abnahme der Schiefe zwar einerlei Ursache hat, aber nicht damit verwechselt werden darf, wieder etwas vermindert, und dadurch auf $50^{\prime\prime}15$, oder nach schärfern Bestimmungen auf $50^{\prime\prime}10$ heruntergebracht, welches die beobachtete ist. Die Coefficienten des veränderlichen Theils der Präcession in gerader Aufsteigung und die Formel für die Veränderung der Abweichung sollten nicht verschieden, sondern ganz gleich sein; auch die Regel zur Berechnung der Veränderung der jährlichen Variation ist falsch. 8) Beitrag zu den Methoden, eine Reihe Mondsdistanzen für die geographischen Längen in Rechnung zu nehmen, von Hrn. \textsc{Jabbo Oltmanns} (Der Unterschied des scheinbaren und wahren Abstandes wird für drei Zeitmomente berechnet, und daraus für alle Beobachtungen durch Interpolation bestimmt). 9) Astronomische Beobachtungen in Prag 1806, von Hrn. \textsc{David} und \textsc{Bittner}. 10) Methode, durch Hülfe beobachteter Azimuthe, Erhöhungswinkel und relativer Erhöhung irdischer Gegenstände, die geographische Position derselben zu bestimmen, nebst einigen zur Berechnung barometrischer Höhenmessungen dienlichen Hülfstafeln, von Hrn. \textsc{Jabbo Oltmanns}. Viel Genauigkeit kann freilich dies Verfahren nicht geben: indess ist es in ganz unbekannten Gegenden, wenn es an andern Beobachtungen fehlt, nicht zu verwerfen. 11) Ueber das \textsc{Troughton}sche röhrenförmige Pendel, von Hrn. \textsc{Schnitter} in Aachen. In dem Jahrbuche für 1808 war jene \textsc{Troughton}sche Erfindung so beschrieben, dass, sogar nach des Erfinders eigner Angabe für die Ausdehnung des Messings und Stahls, die richtige Compensation nicht herauskam: Hr. \textsc{Schnitter} verdient Dank, hierauf und auf die Nothwendigkeit aufmerksam gemacht zu haben, dass alle abwärts sich ausdehnenden Stangen von Stahl sein müssen, um eine vollkommene Compensation zu erhalten. Inzwischen glaubt Rec., der \textsc{Troughton}'s Originalaufsatz (\textsc{Nicholson}'s philosophical journal. vol. IX.) vor sich hat, bemerken zu müssen, dass der Irrthum blos in der falschen Uebersetzung des Jahrbuchs liegt, und dass \textsc{Troughton}'s Vorschrift gerade so ist, wie sie nach Hrn. \textsc{Schnitter}'s Angabe sein muss. 12) Astronomische Beobachtungen und Bemerkungen von Hrn. \textsc{van Beeck Calkoen}. 13) Beobachtung der Bedeckung von $\alpha$ Scorpion den 2c.\ März 1805, und der Sonnenfinsterniss 16. Juni 1806 auf der Insel Leon bei Cadix, von Hrn. \textsc{Canelas}. 14) Astronomische Beobachtungen zu Wien 1806, von Hrn. \textsc{Triesnecker}. 15) Entdeckung und Beobachtung eines vierten neuen Planeten von Hrn. Dr. \textsc{Olbers}. 16) Beobachtung und Berechnung der Bahn des Cometen von 1806; Beobachtungen der Vesta und Juno, und Sternbedeckungen, von Hrn. F. W. \textsc{Bessel}. 17) Messung der scheinbaren Grösse der Vesta, von Hrn. \textsc{Schröter} (den 26. April 1807 war der scheinbare Durchmesser $0^{\prime\prime}488$, woraus der wahre Durchmesser 68 Meilen folgt). 18) Beobachtung der Vesta, und Berechnung der Elemente ihrer Bahn und ihres Laufs für 1808, von Hrn. Dr. \textsc{Gauss}. 19) Beobachtungen der Vesta zu Berlin, vom Herausgeber. 20) Astronomische Beobachtungen und Bemerkungen von Hrn. \textsc{Fritsch} in Quedlinburg. Die Beobachtung der Planeten (auch die der Juno im J. 1807, wo sie sehr schwer zu beobachten war) gereichen Hrn. \textsc{Fritsch} zur Ehre, wenn sie schon für den Astronomen wegen Mangels einer gehörigen Zeitbestimmung nicht brauchbar sind. 21) Ueber ein Merkurial-Pendel von Hrn. \textsc{Th. Blacker} in London. 22) Astronomische Beobachtungen von Hrn. \textsc{Lalande}. 23) Beobachtungen über die Climate und Atmosphäre des Saturn von Hrn. Dr. \textsc{Herschel}. Die von Hrn. Dr. H. bemerkten Aenderungen in der Farbe der Polargegenden des Saturn scheinen periodisch zu sein, und Hr. H. sieht sie als einen Beweis vom Dasein einer Atmosphäre an. Astronomische Beobachtungen auf der Berliner Sternwarte 1806; die Kriegsunruhen im Herbste dieses Jahres veranlassten dabei mancherlei Störungen und Unterbrechungen. 25) Lauf der Pallas und Juno im J. 1808 (voraus berechnet). 26) Ueber bemerkte Unterschiede in den scheinbaren Grössen einiger Sterne, von Hrn. Dr. \textsc{Koch} in Danzig. 27) Astronomische Beobachtun-\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{512}%
\makebox[12mm][l]{{}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PICOT.\enspace SUR LES COMÈTES.\par}%
\makebox[12mm][r]{{\large\bfseries 507}}\par\medskip
\noindent gen in Spanien (aus einigen Spanischen Schriften gezogen). 28) Einige physisch-astronomische Bemerkungen, von Hrn. \textsc{Huth} in Frankfurt an der Oder. 29) Beitrag zu geographischen Längenbestimmungen, von Hrn. \textsc{Oltmanns}. 30) Vorschlag einer Methode zur Auflösung einer astronomischen Aufgabe, von Hrn. Grafen \textsc{von Platen}, beruht im Wesentlichen auf der Verwandlung von Producten aus Sinus in Summen, deren sich die Astronomen vor Erfindung der Logarithmen wohl bedienten. Jetzt rechnet man in den meisten Fällen bequemer mit den Logarithmen, und gerade in denjenigen, wovon der Verfasser spricht, findet Rec. jenes Verfahren nicht bequem. 31) Vorschlag einer Methode, die Horizontal-Refraction durch die geographische Länge zu bestimmen, von Hrn. \textsc{Oltmanns} (durch Mondsabstände von der niedrig stehenden Sonne). 32) Hrn. \textsc{Fischer}'s Zusatz zu der Abhandlung über die beste Gestalt der Objectiv-Spiegel im Jahrbuch 1806; Hr. F. nimmt hier seine irrige Behauptung, dass sphärische Spiegel den parabolischen vorzuziehen seien, zurück. 33) Verschiedene astronomische Beobachtungen und Nachrichten. Aufmerksamkeit verdient die Anzeige von einem in Remplin von Hrn. \textsc{Hecker} bei $\alpha$ im Füllen den 17. August 1804 beobachteten Stern fünfter Grösse, der nachher nicht wieder gesehen wurde; nur wundern wir uns, dass Hr. \textsc{Hecker} diese Anzeige nicht gleich gemacht hat, wo sie vielleicht von Nutzen hätte sein können.

\par\bigskip
\hypertarget{native-512-lower}{}\label{native-512-lower}
\Needspace{8\baselineskip}
\begin{center}\parbox{.85\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 164. Seite 1639..1640. 1808 October 13.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Genf. In der Bibliothèque Britannique Mai 1808 finden wir unter der Aufschrift: \emph{Sur les vingt-une dernières Comètes et les nouvelles planètes; par le Prof.} \textsc{P. Picot}, einen Auszug aus einem Briefe von \textsc{Olbers}, worin einige (bei uns hinlänglich bekannte) Nachrichten von dem letzten Cometen und von den vier neuen Planeten gegeben werden. Schätzbar ist die Zusammenstellung der parabolischen Elemente von den 21 letzten, seit 1790 erschienenen, Cometen, nach den zuverlässigsten Bestimmungen; \emph{neun} davon sind von \textsc{Olbers} selbst. Zugleich gibt dieser vortreffliche Astronom Hoffnung zu einer eignen Schrift über seine bekannte Hypothese von der Entstehung der Asteroiden. --- Ferner: \emph{Demonstration de la création immédiate de la terre en état solide, et de l'impossibilité des causes physiques pour la formation de sa figure, par Mr. l'Abbé} \textsc{Sigorgne}. Weil sowohl der von \textsc{Lacaille} am Vorgebirge der guten Hoffnung, als die verschiedenen in der nördl. Halbkugel gemessenen Breitengrade eine unregelmässige Gestalt der Erde bewiesen hätten, könnte die Erde weder flüssig noch weich gewesen sein, als sie ihre Umdrehungsbewegung erhielt; sie hätte schon damals ein fester Körper, mithin auch schon vorher an den Polen abgeplattet sein müssen. Rec. hält weder die Prämissen für entschieden, noch die Schlussfolge für richtig. Der \textsc{Lacaille}'sche Breitengrad möchte wohl eben so sehr einer neuen Verbesserung bedürftig sein, als der Lappländische war, selbst der in Peru gemessene ist noch Zweifeln unterworfen. Wenn gleich indess sich nicht bezweifeln lässt, dass der Erdkörper in gewissem Grade unregelmässig ist, so kann man hieraus doch keinesweges auf die Unmöglichkeit einer Bildung aus physischen Ursachen schliessen; ein ganz regelmässiger Körper hätte die Erde nur dann werden können, wenn alle Theile der Masse, woraus sie sich bildete, vollkommen flüssig gewesen und so lange geblieben wären, bis sie sich nach hydrostatischen Gesetzen geordnet hätten.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{513}%
\makebox[12mm][l]{{\large\bfseries 508}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{{}}\par\medskip
\Needspace{8\baselineskip}
\begin{center}\parbox{.85\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 177. Seite 1761..1764. 1808 November 5.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

Chez Courcier: \emph{Tables astronomiques publiées par le bureau des longitudes de France. Nouvelles tables de Jupiter et de Saturne calculées d'après la théorie de M. }\textsc{Laplace}, \emph{et suivant la division decimale de l'angle droit; par M.} \textsc{Bouvard}. 1808. 4. Paris.

Diese Tafeln, welche als die Fortsetzung der im J. 1806 herausgegebenen und bereits im 95. Stück dieser Blätter von 1807 angezeigten Sonnen- und Mondtafeln angesehen werden müssen, sind die köstliche Frucht von den mehr als 20 Jahre hindurch fortgesetzten und immer mehr vervollkommneten Untersuchungen \textsc{Laplace}'s über die Störungen, wodurch die Bewegungen der beiden grössten Planeten unsers Sonnensystems so verwickelt werden. Mit welchem glücklichen Erfolge dieser grosse Geometer hier, so wie in allen andern Theilen der physischen Astronomie, die er zum Gegenstande seiner Forschungen machte, alle Schwierigkeiten besiegt, und die widerspenstigen Bewegungen dem Calcul unterworfen hat, ist bekannt; ihm verdanken wir es, dass wir jetzt diese Bewegung fast völlig eben so genau berechnen als beobachten können. Die auf die ersten \textsc{Laplace}'schen Untersuchungen gegründeten Jupiters- und Saturnstafeln, welche \textsc{Delambre} berechnet hatte, wichen schon selten um eine halbe Minute vom Himmel ab; allein die seitdem von \textsc{Laplace} noch viel weiter getriebene Berechnung der Störungen, und die neue Bestimmung der elliptischen Elemente, welche von \textsc{Bouvard}, mit Zuziehung von jenen, aus der sorgfältigsten Discussion aller seit einem halben Jahrhundert beobachteten Oppositionen entwickelt sind, haben eine drei Mal so grosse Uebereinstimmung zur Folge gehabt. Die letzten Resultate dieser Arbeit, nemlich die in Formeln gebrachten Bewegungen des Jupiter und Saturn, sind schon in dem 8. Theile der Mécanique céleste S. 337 bekannt gemacht: im gegenwärtigen Werke finden wir nun dieselben in Tafeln gebracht, über deren Einrichtung wir nur noch wenig hinzu zu setzen haben, da sie in den meisten Stücken mit derjenigen übereinstimmt, die schon aus den \textsc{Delambre}'schen Sonnentafeln bekannt ist. Die Zeiten werden nicht vom Mittage, sondern von der Mitternacht an gezählt; die Anomalien von der Sonnennähe, und die Gleichungen sind dadurch alle positiv gemacht, dass man zu jeder eine beständige Grösse hinzusetzte, und die Summe aller dieser Vermehrungen wieder von der Mittelpunktsgleichung (die, wo es nöthig war, durch Hinzufügung von 400 Decimalgraden positiv gemacht wurde), dem elliptischen Radius Vector, und dem statt der Breite eingeführten Abstande vom Nordpol wieder abzog. Alle diese Einrichtungen (die neue, ohne irgend einen sichtbaren Nutzen angenommene, Art, die Zeit zu zählen, abgerechnet) haben längst den Beifall der Astronomen erhalten. Die Befolgung der Decimaleintheilung des Quadranten in diesen 'Tafeln soll ein Versuch sein die Astronomen nach und nach daran zu gewöhnen: so lange indess zugleich Sonnen- und Sinustafeln nach der alten Eintheilung gebraucht werden müssen, ist dies mehr eine Unbequemlichkeit, als Erleichterung.

Die Einleitung, welche den Tafeln vorgesetzt ist, gibt zuvörderst die Beschreibung der einzelnen Tafeln; hiernächst die Formeln, wonach sie berechnet sind, und die von den in der Mécanique céleste a. a. O. gegebenen weiter nicht verschieden sind, als dass man alle Epochen und veränderliche Coëfficienten von 1750 auf 1800 reducirt hat, endlich die vollständige Berechnung einer am 2. April 1806 gemachten Jupitersbeobachtung, wo die Tafeln um $20^{\prime\prime}0$ in der Länge, und um $19^{\prime\prime}7$ in der Breite abweichen ($6^{\prime\prime}8$ und $6^{\prime\prime}4$ nach der Sexagesimaleintheilung). Dies ist der Fehler für den geocentrischen Ort: es wird hierauf noch gezeigt, wie man daraus den Fehler des heliocentrischen ableiten kann; da inzwischen hier der berechnete Radius Vector als vollkommen genau angesehen werden muss, so hätte die Erinnerung hier nicht fehlen dürfen, dass man dieses Verfahren nur dann mit einiger Sicherheit anwen-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{514}%
\makebox[12mm][l]{{}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries HUMBOLDT.\enspace CONSPECTUS LONGITUDINUM ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 509}}\par\medskip
\noindent den darf, wo ein mässiger Fehler im Radius Vector nur einen sehr geringen Einfluss auf die Länge und Breite hat, also nur bei den entfernten Planeten oder in der Nähe der Opposition, so wie bei mässigen Neigungen, oder in der Nähe der Knoten.

Da diese Jupiters- und Saturnstafeln lediglich auf die neuern Beobachtungen gegründet sind, so ist es interessant, zu sehen, mit welcher Genauigkeit ältere Beobachtungen dadurch dargestellt werden. Vorzüglich merkwürdig ist in dieser Rücksicht die am 31. October 1007 zu Cairo von \textsc{Ibn Junis} beobachtete Zusammenkunft jener beiden Planeten; nach \textsc{Bouvard}'s Rechnung findet sich hier zwischen den Tafeln und der Beobachtung ein Unterschied von $11^{\prime}\,25^{\prime\prime}$ in der Länge, und von $6^{\prime}\,56^{\prime\prime}$ in der Breite (Sexagesimal-Eintheilung), welcher allerdings den möglichen Beobachtungsfehler kaum übersteigt. Inzwischen bemerken wir hier noch, dass nach Erscheinung der gegenwärtigen Tafeln sich bei der grossen Gleichung, sowohl für den Jupiter als für den Saturn, ein kleiner Fehler gefunden hat, indem ein Glied mit unrechtem Zeichen genommen war. Diese Veränderung in der grossen Gleichung macht aber zugleich eine kleine Aenderung bei den Epochen und mittlern Bewegungen nothwendig: das Resultat davon ist, dass zu $q^{\mathrm{IV}}$ (Mécan. cél. Band 4 S. 338) noch hinzugefügt werden muss:
\[
\begin{aligned}
&51^{\prime\prime}98 + t.0^{\prime\prime}4156\\
&{}- (73^{\prime\prime}58 - t.0^{\prime\prime}0103)\sin(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})\\
&{}+ (47^{\prime\prime}63 + t.0^{\prime\prime}0287)\cos(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})
\end{aligned}
\]
und zu $q^{\mathrm{V}}$ (ebendas.)
\[
\begin{aligned}
&-127^{\prime\prime}13 - t.1^{\prime\prime}0212\\
&{}+ (179^{\prime\prime}952 - t.0^{\prime\prime}025192)\sin(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})\\
&{}- (116^{\prime\prime}541 + t.0^{\prime\prime}070196)\cos(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})
\end{aligned}
\]
Hiedurch wird der obige Fehler in der Länge auf $5^{\prime}\,22^{\prime\prime}$ reducirt, also so klein, dass er ohne Bedenken der Beobachtung zugeschrieben werden darf.

\par\bigskip
\hypertarget{native-514-lower}{}\label{native-514-lower}
\Needspace{8\baselineskip}
\begin{center}\parbox{.85\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 193. Seite 1928. 1808 December 3.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\emph{Conspectus longitudinum et latitudinum geographicarum, per decursum annorum} 1799 \emph{ad} 1804 \emph{in plaga aequinoctiali ab} \textsc{Alex. de Humboldt} \emph{astronomice observatarum, calculo subjecit} \textsc{Jabbo Oltmans}. 16 Seiten in Folio. Bei \textsc{F. Schöll} und \textsc{J. G. Cotta} in Paris und Tübingen.

Der kostbaren Ausbeute, welche die Geographie der Amerikanischen Tropenländer durch die Reise des Hrn. \textsc{von Humboldt} erhalten hat, wird bekanntlich eine eigne Abtheilung seines grossen Werks gewidmet, worin wir nicht blos alle seine zahlreichen astronomischen Beobachtungen in extenso, sondern zugleich eine sehr sorgfältige Discussion derselben von dem bereits vortheilhaft bekannten Hrn. \textsc{Jabbo Oltmans} zu erwarten haben. Da indess der Druck dieses Werks eine beträchtliche Zeit erfordern wird, so ist einstweilen gegenwärtige summarische Zusammenstellung der vornehmsten Ortsbestimmungen veranstaltet worden, welche blos die letzten Resultate enthält. Nahe an dreihundert Bestimmungen werden hier geliefert, die grösstentheils auf Hrn. \textsc{von Humboldts} eigne Beobachtungen gegründet sind. Man kann nicht umhin, die Thätigkeit und Vielseitigkeit des Mannes zu bewundern, der so viele verschiedenartige Zwecke zugleich umfassend, jeden so zu erreichen wusste, als wenn er ihm seine Zeit und Kräfte ungetheilt hätte widmen können.
\fancypagestyle{gaussVIGathering103}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{103}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering103}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{515}%
\makebox[12mm][l]{{\large\bfseries 510}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{{}}\par\medskip
\Needspace{8\baselineskip}
\begin{center}\parbox{.85\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 61. Seite 601..607. 1809 April 17.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\textsc{K. L. Harding}. \emph{Neuer Himmelsatlas}. \emph{Erste Lieferung}, enthaltend die Blätter I. II. V und IX. Bei dem Verfasser und in Commission bei \textsc{Friedrich Perthes} in Hamburg, 1809.

Mit Vergnügen zeigen wir die Erstlinge von einer Unternehmung an, deren Ausführung Kenner und Liebhaber der Astronomie seit mehreren Jahren mit Verlangen entgegen sahen, welcher der Druck der Zeiten zwar schwere Hindernisse in den Weg legte, aber doch glücklicher Weise ihren Fortgang nicht gehemmt hat. Das Bedürfniss möglichst genauer und sehr detaillirter Himmelskarten, welches zwar schon früher, besonders bei der Erscheinung von Cometen, oft genug gefühlt wurde, ist seit Entdeckung der Ceres und der drei andern verschwisterten neuen Planeten für Jeden, der diese so merkwürdigen Weltkörper beobachten oder auch nur sehen will, so dringend nothwendig geworden, dass jedem Freunde der Sternkunde die Ausfüllung dieser Lücke, und eine solche Ausfüllung, wie diese vier ersten Blätter beurkunden, nicht anders als höchst willkommen sein kann. Den Entschluss zu dieser Unternehmung hatte unser verdienstvoller College bereits vor mehr als fünf Jahren, bald nach Entdeckung der Ceres und Pallas, gefasst: anfangs freilich nach einem etwas beschränkteren Plane, nach welchem nur diejenigen Zonen des Himmels bearbeitet werden sollten, in denen jene beiden Planeten uns erscheinen können: die Absteckung dieser Zonen gab damals zu einem interessanten analytischen Problem Veranlassung, welches Hr. Prof. \textsc{Gauss} in der Monatlichen Correspondenz (1804, August [S. 106 d. B.]) aufgelöst hat. Hr. Prof. \textsc{Harding} fing seine Arbeit unter den glücklichsten Auspicien an; die Entdeckung eines dritten neuen Planeten ({\LatitudeSymbols οὐ τύχης ἀλλ' ἀρετῆς εὐτυχούσης ἔργον}, wie \textsc{Delambre} mit Plutarchs Worten sagt) lohnte gleichsam im Voraus die ausgedehnte Arbeit, welcher er sich unterzog. Aber eben diese Entdeckung, und die 1807 dem Doctor \textsc{Olbers} geglückte Auffindung eines vierten Planeten, machten schon die Erweiterung des Plans nothwendig, und die Ueberzeugung von der Wichtigkeit der Sache, verbunden mit den vielfältig von andern Astronomen geäusserten Wünschen, bestimmten den Hrn. Prof. \textsc{Harding}, jene ursprünglichen Beschränkungen ganz fallen zu lassen und die Unternehmung auf den ganzen Fixsternhimmel auszudehnen, so weit er den Europäischen Beobachter interessirt, und so weit adäquate Hülfsmittel zu seiner Bearbeitung vorhanden sind. Von jenem ersten eingeschränkten Plane sind daher weiter keine Spuren zurückgeblieben, als in der Numerirung und Disposition der Karten, so wie es denn natürlich auch denen, welche sich für diese neue Darstellung des Sternhimmels interessiren, am gelegensten sein muss, dass diejenigen Blätter zuerst erscheinen, auf denen Stücke des Zodiakus der neuen Planeten vorkommen, um dem nothwendigsten Bedürfnisse so früh als möglich abzuhelfen.

Aufgenommen hat Hr. Prof. \textsc{Harding} in seine Karten \emph{alle} Sterne, von denen \emph{zuverlässige} Bestimmungen oder Beobachtungen vorhanden sind; eine beträchtliche Anzahl von Sternen, die noch in keinem Verzeichnisse vorkommen, hat er überdies noch nach eigenen Beobachtungen eingetragen, welche Bestimmungen er demnächst diesem Atlas beifügen wird. Wenn man erwägt, wie sehr viel für die bessere Kenntniss des Fixsternhimmels, besonders in den letzten Zeiten, geschehen ist, so wird man schon von selbst beurtheilen können, wie sehr dieser neue Atlas an Reichhaltigkeit alle seine Vorgänger übertreffen muss. So hat z. B. das Sternbild des Wassermanns in den \textsc{Flamsteed}'schen Himmelskarten 108 Sterne, in den grossen \textsc{Bode}'schen Himmelskarten 343, während wir auf Hrn. Prof. \textsc{Harding}'s Karten, Blatt IX und VIII (welches letztere zwar erst zur zweiten Lieferung bestimmt, aber jetzt auch bereits gestochen in unsern Händen ist) 1444 Sterne zählen. Es ist schwer zu entscheiden, ob dieser Reichthum selbst, oder die beispiellose Gewissenhaftigkeit, womit derselbe benutzt ist, für den grösse-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{516}%
\makebox[12mm][l]{{}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries HARDING.\enspace HIMMELSATLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 511}}\par\medskip
\noindent ren Vorzug dieser Karten zu halten ist. Alle bisherigen Bearbeiter von Himmelskarten haben immer die Sterne so eingetragen, wie diejenigen Quellen, welche man für die besten hielt, sie angeben, und wenn sie auch, wie Hr. Prof. \textsc{Bode} bei seinem Atlas, durch sorgfältige Vergleichungen, Conjecturen und scharfsinnige Kritik eine Menge von Fehlern aller Art, welche in den Fixsternverzeichnissen bei einer so ungeheuren Menge Zahlen unvermeidlich waren, glücklich wegräumten: so konnte es doch nicht fehlen, dass sehr viele Unrichtigkeiten, zu deren Aufspürung jene Mittel nicht hinreichten, unbemerkt blieben, und in die Karten mit übergingen. Daher die vielen Sterne in den bisherigen Himmelskarten, die gar nicht am Himmel stehen und nie gestanden haben, dergleichen z. B. Hr. Prof. \textsc{Harding} unter den 343 \textsc{Bode}'schen Sternen des Wassermanns nicht weniger als 15, und in manchen andern Sternbildern verhältnissmässig noch weit mehr bemerkt hat. Das einzige Mittel, diesen Fehlern zu entgehen, bestand in einer sorgfältigen Revision \emph{sämmtlicher} Sterne \emph{am Himmel selbst}, bevor sie in die Karten aufgenommen wurden: freilich ein Mittel, was bei einem Unternehmen von diesem Umfange die Kräfte Eines Menschen beinahe zu übersteigen schien, aber welches nichts desto weniger Hr. Prof. \textsc{Harding} bei der Bearbeitung eines neuen Atlasses für unerlässlich hielt. So ist also in die gegenwärtigen Himmelskarten auch nicht ein einziger Stern aufgenommen worden, von dessen wirklichem Vorhandensein an seinem Platze Hr. Prof. \textsc{Harding} sich nicht vorher selbst überzeugt hätte.

Nach diesen allgemeinen Bemerkungen über den Geist, in welchem dies Unternehmen ausgeführt wird, woraus man auf dessen wissenschaftlichen Werth von selbst leicht den Schluss machen kann, wollen wir noch einige Worte über das Aeussere der Karten hinzusetzen. Hr. Prof. \textsc{Harding} hat geglaubt ein bei weitem kleineres Format, als das der \textsc{Bode}'schen Karten ist, vorziehen zu müssen, theils des bequemern Gebrauchs wegen, theils um den Preis nicht zu sehr erhöhen zu müssen: beides Rücksichten - die bei den Astronomen sehr in Betracht kommen. Die Blätter haben $16\frac{3}{4}$ Pariser Zoll Höhe, und $20\frac{1}{2}$ Zoll Breite, also nur etwa ein Drittel so viel Oberfläche, als die \textsc{Bode}'schen Karten. Bei den vier ersten Blättern, wo die Declinationen nicht über 30 Grad nördlich und südlich hinausgehen, schien es mit Recht überflüssig, eine eigentliche Projection zu wählen; die Grade der geraden Aufsteigung und der Abweichung sind also durchgehends gleich gross angenommen (etwa $5\frac{6}{7}$ Pariser Linien), welches auch für den Gebrauch noch einige Bequemlichkeiten darbietet, welche die kleine, doch selbst bei den grössten Declinationen kaum merkliche, Defiguration weit überwiegen. Jedes Blatt enthält so 42 Grad in der geraden Aufsteigung, und $34\frac{1}{2}$ Grad in der Abweichung; das erste Blatt geht in jener von $359^{\circ}$ bis $41^{\circ}$, das zweite von $39^{\circ}$ bis $81$ u.\,s.\,w., so dass an das neunte von $319^{\circ}$ bis $1^{\circ}$ das erste sich wieder anschliesst. Das Netz für die einzelnen Grade der Rectascension und Declination ist des bequemern Gebrauchs wegen stehen geblieben. Aber ausser diesem Netze und den Grenzen und Namen der Sternbilder enthalten die Karten nun durchaus weiter nichts, als das, was der, der sie nicht als eine Sammlung hübscher Bilder, sondern zum wirklichen Gebrauche anschafft, auf ihnen sucht, nemlich die Sterne, und diejenigen Bezeichnungen derselben, welche allgemein angenommen sind, d.\,i. die \textsc{Bayer}'schen Buchstaben oder die \textsc{Flamsteed}'schen Zahlen. Figuren der Sternbilder selbst, die bei dem heutigen Zustande der Wissenschaft ganz ausser Gebrauch sind, und also den Grund der Karten in den Augen des Kenners nur verunstaltet haben würden, sind mit Recht ganz weggeblieben, und dadurch eben die deutliche und reinliche Darstellung eines solchen Reichthums von Sternen möglich gemacht. Im Durchschnitt wird man auf jedes Blatt über 2000 Sterne zählen können, und wenn also, des Verf. Plane zufolge, das Ganze aus 24 Blättern bestehen wird (von denen der grössere Theil in der Zeichnung bereits ganz vollendet ist), so wird man in diesem Himmelsatlas ungefähr 50000 Sterne besitzen.

Vielleicht wird Mancher wünschen, dass es dem Verf. gefallen haben möchte, ausser dem Netze für Rectascension und Declination auch noch das Netz für die Längen- und Breitengrade hinzu zu fügen,\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{517}%
\makebox[12mm][l]{{\large\bfseries 512}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent um besonders Planetenörter bequemer eintragen zu können, die in den astronomischen Ephemeriden gewöhnlich nur nach Länge und Breite angesetzt zu werden pflegen. Dies Netz ist indess mit gutem Vorbedacht weggeblieben, damit nemlich der Eindruck, den die Configurationen der Sterne in den Karten auf das Auge machen, so wenig als möglich durch das Gerüste schwarzer Linien gestört werde. Zum Ersatz wird aber Hr. Prof. \textsc{Harding} in dem am Ende beizufügenden Texte eine sehr geschmeidige, sorgfältig berechnete Tabelle mittheilen, wonach jeder Liebhaber jenes Netz in sein Exemplar mit der Feder sehr leicht selbst eintragen kann, und zwar nach Gefallen etwa mit einer andern Farbe, um beide Zwecke zugleich erreichen zu können. Vielleicht wäre der Verf. nicht abgeneigt, diese nützliche Tafel auch schon früher an einem schicklichen Orte für die Besitzer der ersten Lieferung mitzutheilen.

Es bleibt uns nichts übrig, als nun noch die Theile des Himmels namhaft zu machen, welche auf den vier Blättern der ersten Lieferung vorgestellt werden. Da die Vertheilung der Karten nicht nach den Sternbildern, sondern, um den Raum möglichst zu sparen, und unnöthige Wiederholungen zu vermeiden, nach den Graden der Rectascension und Declination gemacht ist, so erscheinen die meisten Sternbilder zerstückelt; dem unterrichteten Liebhaber braucht nicht erst gesagt zu werden, dass dies etwas durchaus Gleichgültiges ist. Das Blatt Nr. I., welches sich in Declination von $13^{\circ}$ nördl. bis $21\frac{1}{2}^{\circ}$ südl. erstreckt; enthält also einen Theil der Fische, des Widders, den grössten Theil des Wallfisches, und einen kleinen Theil des Eridanus; auf dem Blatt Nr. II. von $28\frac{1}{2}^{\circ}$ nördl. bis $6^{\circ}$ südl. findet man grössten Theils das Uebrige vom Widder und Wallfisch, fast den ganzen Stier und die Georgsharfe, Stücke vom Eridanus und Orion; das Blatt Nr. V. von $27^{\circ}$ nördl. bis $7\frac{1}{4}^{\circ}$ südl. gibt einen grossen Theil des Löwen, Stücke vom kleinen Löwen und Becher, den grössern Theil der Jungfrau und des Haars der Berenice; endlich liefert das Blatt Nr. IV. von $5^{\circ}$ nördl. bis $29\frac{1}{4}^{\circ}$ südl. einen Theil des Steinbocks, des Luftballons, des südlichen Fisches, der Bildhauerwerkstätte, des Wallfisches, der Fische, des Pegasus und des Füllens, und den grössten Theil des Wassermanns. -- Wir beschliessen diese Anzeige mit dem Wunsche, dass nun auch von allen, denen das Gedeihen der Wissenschaften und die Ermunterung einer echt-deutschen Beharrlichkeit in wahrhaft nützlichen Arbeiten am Herzen liegt, diese nicht genug zu empfehlende Unternehmung unterstützen und aufrecht erhalten werden, und diese zur besten Belohnung des würdigen Urhebers für die erhabene Wissenschaft künftig reichliche Früchte tragen möge.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-517-lower}{}\label{native-517-lower}
\begin{center}\parbox{.85\linewidth}{\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 91. Seite 898..904. 1809 Juni 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}\end{center}

\emph{Voyage} \textsc{de Humboldt} \emph{et} \textsc{Bonpland}. \emph{Quatrième Partie, Astronomie et Magnetisme. Premier Volume, contenant un recueil d'observations astronomiques, d'opérations trigonométriques, et de mesures barométriques, faites pendant le cours d'un voyage aux régions équinoxiales du Nouveau-Continent, depuis} 1799 \emph{jusqu'en} 1803. I. Lieferung 1808, II. Lieferung 1809. gr. Quart 279 Seiten. Bei \textsc{Schöll} und \textsc{Cotta} in Paris und Tübingen.

Die Wichtigkeit und die erstaunliche Menge der geographischen Ortsbestimmungen, welche unser berühmter Landsmann \textsc{von Humboldt} auf seiner Reise in die Amerikanischen Tropenländer gemacht hat, würden allein schon hinreichen, dieser Reise unter den gelehrten Expeditionen nach der neuen Welt einen der ersten Plätze anzuweisen: der Umstand, dass so ungemein viel \emph{von Einem Manne} geleistet ist, und wiederum, dass alles dies nur Einer von den Zwecken war, die dieser seltene Mann mit gleicher Wärme umfasst, machen die Unternehmung einzig. Nichts war daher mehr zu wünschen, als dass der Schatz von Beobachtungen, welche Hr. \textsc{von Humboldt} nach Europa zurückgebracht hat, nicht flüch-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{520}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VOYAGE DE HUMBOLDT ET BONPLAND.\par}%
\makebox[12mm][r]{{\large\bfseries 513}}\par\nobreak\medskip
\noindent tig und oberflächlich, sondern mit aller möglichen Gewissenhaftigkeit und Sorgfalt discutirt und benutzt werden möchte. Glücklicherweise fand Hr. \textsc{von Humboldt} in Hrn. \textsc{Oltmanns} einen Mann, der diesem weitläuftigen und beschwerlichen Geschäfte gewachsen war und sich ihm mit musterhafter Treue und ausdauerndem Fleisse unterzogen hat. Hr. \textsc{Oltmanns} hat schon früher von diesen rühmlichen Eigenschaften schätzbare Proben abgelegt: Hr. \textsc{von Humboldt} konnte ohne Bedenken die Ableitung der Resultate aus seinen Beobachtungen diesem jungen Astronomen anvertrauen. Allein Hr. \textsc{von Humboldt} hat sich damit nicht begnügt: er hat vielmehr, damit Jedermann im Stande sei, die Güte seiner Beobachtungen, die Richtigkeit der \textsc{Oltmanns}'schen Rechnungen und die verhältnissmässige Zuverlässigkeit der Resultate selbst zu würdigen, den Entschluss gefasst, seine sämmtlichen Originalbeobachtungen in extenso neben den Hauptmomenten der \textsc{Oltmanns}'schen Rechnungen durch den Druck bekannt zu machen. Gewiss sind diese seltenen, für die Geographie Amerika's so wichtigen und unter so ungewöhnlichen Beschwerden und Gefahren errungenen Beobachtungen dieser Ehre sehr würdig, wenn auch \emph{die meisten} derselben nicht von einer solchen Natur sind, dass man in Zukunft noch merklich genauere Resultate aus ihnen ziehen zu können hoffen dürfte, als sich schon jetzt aus ihnen ziehen lassen.

Von den Instrumenten, welche Hr. \textsc{von Humboldt} auf seiner Reise mit sich führte, gibt dieser, einer Nachricht des Hrn. \textsc{Oltmanns} zufolge, in der Einleitung zu gegenwärtigem Werke selbst die nöthige Auskunft. Wir wissen nicht, ob diese Einleitung bereits gedruckt ist, und sehen also nur aus einigen gelegentlich beigebrachten Notizen, dass ein Chronometer von \textsc{Berthoud} und ein Sextant von \textsc{Ramsden} die am meisten gebrauchten Instrumente waren; zuweilen wurde von einem kleinen zweizolligen \textsc{Troughton}'schen Sextanten Gebrauch gemacht, und einige male finden wir auch eines kleinen \textsc{Bird}schen Quadranten erwähnt. Die Breitenbestimmungen gründen sich am häufigsten auf Sonnenhöhen, seltener auf Sternhöhen: die Längenbestimmungen sind grösstentheils chronometrisch, bei den wichtigern Punkten aber sind auch Jupiterstrabantenverfinsterungen und Mondsdistanzen, in Cumana auch einmal eine Sonnenfinsterniss, beobachtet. Begreiflich können also die gemessenen Breiten nicht auf den Grad von Genauigkeit Anspruch machen, den man mit festen Instrumenten oder mit Multiplicationskreisen erreicht, und unter den Längenbestimmungen wird keine sich bis auf eine Minute in Bogen ganz verbürgen lassen. Allein dies kann natürlich den Werth dieser Beobachtungen in einem Lande nicht schmälern, wo die Lage vieler der vom Hrn. \textsc{von Humboldt} bestimmten Oerter bisher auf mehrere Grade ungewiss, und bei den meisten noch niemals bestimmt war.

Da es dem Zwecke unsrer Gel. Anz. nicht angemessen sein würde, unserm Reisenden Schritt vor Schritt zu folgen, und alle seine Bestimmungen umständlich zu erzählen, so begnügen wir uns, den Inhalt der drei Bücher, aus welchen vorliegende zwei Lieferungen bestehen, summarisch anzuzeigen. Das \emph{erste Buch} begreift den Aufenthalt in Spanien und die Ueberfahrt nach Südamerika: Hr. \textsc{von Humboldt} bestimmte hier folgende Punkte: Barcellona, Montserrat, Col de Balaquet, Venta de la Sienita, Valencia, Ruinen von Sagunt, Madrid, Aranjuez, Corunna und St. Croix auf Teneriffa. Von einigen dieser Punkte sind auch bereits gute Bestimmungen durch andre Beobachter vorhanden, deren vortreffliche Uebereinstimmung mit den \textsc{von Humboldt}'schen beweiset, wie viel Vertrauen letztere verdienen. Hr. \textsc{Oltmanns} hat hier, wie in der Folge bei allen Oertern, von denen andre, ältere oder neuere, Bestimmungen da waren, diese mit den \textsc{Humboldt}'schen zusammengestellt, um sie durch diese zu bestätigen oder zu berichtigen. Besonders wichtig und schätzbar sind diese Erörterungen bei denjenigen Oertern, welche als die Cardinalpunkte von allen in Südamerika gemachten Längenbestimmungen angesehen werden müssen, nemlich Cumana und Caraccas: diese Untersuchungen machen daher einen beträchtlichen Theil des \emph{zweiten} und \emph{dritten Buches} aus. Die Resultate, welche \textsc{Oltmanns} nach einer sehr sorgfältigen Discussion der \textsc{Humboldt}'schen Beobachtungen für diese beiden wichtigen Punkte herausbringt, sind folgende:
\par
\fancypagestyle{gaussVIGathering104}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries\textls[90]{104}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIGathering104}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{521}%
\makebox[12mm][l]{{\large\bfseries 514}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center} \begin{tabular}{@{}lll@{}} \textit{Cumana}, Länge & $4^{\mathrm h}\,26^{\mathrm m}\,0^{\mathrm s}$ & Br. $10^{\circ}\,27^{\prime}\,52^{\prime\prime}$ nordl. \\ \textit{Caraccas}, Länge & $4\quad 37\quad 40$ & Br. $10\quad 30\quad 50$ nordl. \\ \end{tabular} \end{center}
\noindent Den übrigen Theil des zweiten Buchs füllen die Bestimmungen der Inseln Tabago und Trinidad, die die Mündungen des Orinoko und verschiedene Oerter an der Küste von Neu-Andalusien, so wie der übrige Theil des dritten Buchs die grosse Reise ins Innere von Südamerika zum Gegenstande hat, auf welcher Hr. \textsc{von Humboldt} eine grosse Anzahl merkwürdiger Punkte am Orinoko und Cassiquiare bestimmte und die Verbindung des erstern durch letztern und den Rio Negro mit dem Amazonenflusse ausser Zweifel setzte. Dieser Theil der \textsc{Humboldt}'schen Reise ist um so wichtiger, da alle bisherigen Karten von diesen Gegenden im höchsten Grade fehlerhaft waren und zum Theil sogar die Breiten um mehr als 4 Grade unrichtig angaben.

Den Werth astronomischer Beobachtungen aus diesen Theilen von Amerika kann man erst dann gehörig würdigen, wenn man die mannigfaltigen Schwierigkeiten erwägt, mit denen dort der Beobachter zu kämpfen hat. In Caraccas ist das Wetter so unbeständig, dass man es als ein höchst seltenes Glück ansehen muss, wenn einmal eine erwartete Beobachtung gelingt. Von sieben und zwanzig Nächten, welche Hr. \textsc{von Humboldt} zu durchwachen die Geduld hatte, um Verfinsterungen von Jupiterstrabanten zu beobachten, waren die meisten ganz verloren. Zuweilen ist der Himmel 5 Minuten vor einer erwarteten Erscheinung noch ganz klar, und augenblicklich überzogen. Den 16. Dec. 1799, wo ein Trabant verfinstert werden sollte, hatte Hr. \textsc{von Humboldt} den Planeten bei völlig heiterem Himmel bereits im Felde des Fernrohrs, sein Gehülfe \textsc{Bonpland} zählte schon die Secunden, nur Eine Minute noch, und die Beobachtung wäre gemacht gewesen: allein auf einmal entsteht ein so dichter Nebel, dass von dem Planeten selbst nichts mehr zu sehen ist. In den Wüsteneien des Orinoko ist die Lage des Beobachters noch ausserordentlicher. Während der Nacht, schreibt Hr. \textsc{von Humboldt}, wurden wir ringsum von dem Gebrüll der Tiger geängstigt, welches von dem Geheul unsrer Hunde accompagnirt wurde. Die Crocodile, angelockt von dem Feuer, welches unsre Indianischen Führer am Ufer angezündet hatten, richteten sich mit halbem Leibe aus dem Wasser empor, als wollten sie uns beobachten. Aber selbst gegen diese Scenen wird man endlich durch häufige Gewohnheit gleichgültig.

Dem zweiten Buche ist noch unter dem Titel: \emph{Essai sur les refractions dans la zone torride}, eine Abhandlung des Hrn. \textsc{von Humboldt} angehängt, worin die interessante Frage, ob in den verschiedenen Climaten einerlei Refractionstafel angewandt werden dürfe? aus verschiedenen, zum Theil neuen Gesichtspunkten betrachtet wird. Hr. \textsc{von Humboldt} zieht zuerst den Einfluss des verschiedenen Mischungsverhältnisses der Bestandtheile der atmosphärischen Luft und ihren hygrometrischen Zustand in Betrachtung und zeigt, dass man keine Ursache habe, hieraus eine verschiedene Refraction für verschiedene Climate zu vermuthen. Wichtiger ist der Einfluss des Gesetzes der Wärmeabnahme in den höheren Luftschichten auf die Refractionen in kleinen Höhen und im Horizont. Die Frage, ob dieses Gesetz in den verschiedenen Erdzonen dasselbe sei, ist daher von der grössten Wichtigkeit. Hr. \textsc{von Humboldt} hat hierüber mehrere sehr merkwürdige unmittelbare Versuche angestellt, die in Ansehung jener Wärmeabnahme in der heissen Zone eine überraschend grosse Uebereinstimmung geben; das Resultat aus allen ist 122 Toisen Höhe für die Wärmeabnahme von 1 Grad Reaumur: dies ist fast gar nicht verschieden von dem, was \textsc{Gay-Lussac} in einem Luftball in einer Höhe von 6980 Meter über Paris fand. Es scheint daher, dass, in der warmen Jahrszeit, dieses Gesetz in der gemässigten Zone ganz dasselbe ist, wie in der heissen. Bei tieferem Thermometerstande hingegen scheint die Wärme nach oben zu langsamer abzunehmen: in Ermangelung directer Beobachtungen hierüber fügt Hr. \textsc{von Humboldt} diejenigen Resultate bei, welche Hr. \textsc{Mathieu} aus zwei bekannten, in Torneå bei sehr starker Kälte ange-\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{522}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNOISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 515}}\par\nobreak\medskip
\noindent stellten, Beobachtungen mit Hülfe der \textsc{Laplace}'schen Hypothese über die Abnahme der Dichtigkeit der Luft abgeleitet hat, und welche für die Höhe, wo die Wärme 1 Grad Reaumur abnimmt, $156\frac{1}{2}$ Toisen geben. Nach diesem Resultate sollte man also glauben, dass nicht die Refractionen in der heissen Zone, sondern die in der kalten, eine andere Tafel erfordern, als in der gemässigten, was gerade das Gegentheil von dem ist, was einerseits \textsc{Bouguer}, und andrerseits \textsc{Maupertuis} und \textsc{Lemonnier} behauptet haben. Indess weiss man, dass \textsc{Bouguer} selbst an seinen Beobachtungen geändert hat, um sie mit den vermeinten kleinern Refractionen in Uebereinstimmung zu bringen; ferner sind auch \textsc{Legentil}'s ebenfalls in der heissen Zone, in Pondichery, angestellte und von \textsc{Delambre} aufs neue berechnete Beobachtungen dagegen, welche sich recht gut mit \textsc{Bradley}'s, aber nicht mit \textsc{Bouguer}'s, Tafel vertragen; und endlich hat Hr. \textsc{von Humboldt} selbst mehrere Beobachtungen über die Refraction in Cumana, Caraccas, Acapulco und auf der Insel Cuba angestellt, welche durchgehends grössere Zahlen geben, als die \textsc{Bouguer}'sche Tafel. Nach allen diesen Gründen scheint es allerdings das beste zu sein, so lange, bis einmal in der heissen Zone von einem geübten Beobachter, und mit Werkzeugen, wie sie der neuern Beobachtungskunst angemessen sind, ein Cursus von zahlreichen, und die verschiedensten Zustände der Atmosphäre umfassenden, Beobachtungen angestellt sein wird, die in der gemässigten Zone construirte Refractionstafel auch in der heissen Zone beizubehalten. Dagegen wird in der gemässigten und kalten Zone der Umstand, dass die Abnahme der Wärme in den höheren Luftschichten desto langsamer ist, je tiefer das Thermometer in der untersten Luftschicht steht, die Nothwendigkeit einer Modification der Art, wie bei unsern Refractionstafeln auf die Temperatur Rücksicht genommen wird, nach sich ziehen. Leider! wird freilich die Hoffnung, hier je ins Klare zu kommen, durch die Bemerkung \textsc{Delambre}'s sehr niedergeschlagen, dass die Horizontalrefractionen bei fast ungeändertem Barometer- und Thermometerstande öfters Veränderungen von 4 Minuten leiden, ohne dass man irgend einen Grund davon anzugeben weiss.

Bemerken müssen wir noch, dass der Druck dieses \textsc{Humboldt}'schen Werkes mit einer dem innern Werthe desselben angemessenen äussern Eleganz ausgeführt ist. Wir wünschten, dies auch von der Genauigkeit des Drucks selbs in den Zahlangaben rühmen zu können: allein ungern haben wir bemerkt, dass in dieser Hinsicht die Correctur ziemlich nachlässig gemacht ist. Da der Abdruck von Originalbeobachtungen nur in so fern Werth hat, als man in alle Zahlen Vertrauen setzen kann, so ist zu erwarten, dass der Herausgeber noch einmal eine sorgfältige Vergleichung mit der Handschrift machen und alle Druckfehler am Ende gewissenhaft anzeigen werde.

\par\Needspace{8\baselineskip}\bigskip
\hypertarget{native-522-lower}{}\label{native-522-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 95. Seite 939..943. 1809. Juni 17.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1810; \emph{publiée par le bureau des longitudes. De l'imprimerie impériale} 1808. gr. Octav. Paris.

Wir übergehen den Kalender und die übrigen stehenden Artikel, die in ihrer Einrichtung ungeändert geblieben sind, mit Stillschweigen, und bemerken nur, dass die Tafel der geopraphischen Längen und Breiten diesmal wieder einige nicht unbedeutende Bereicherungen erhalten hat, vornehmlich\par
\clearpage
\noindent\SourceLeaf{523}%
\makebox[12mm][l]{{\large\bfseries 516}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent mehrere schätzbare neue Bestimmungen aus der Insel Cypern, Arabien und dem rothen Meere. Die \emph{Additions}, um deren willen wir eigentlich diese Anzeige geben, werden, wie in den beiden vorigen Jahrgängen, mit den Beobachtungen des Hrn. \textsc{Bouvard} auf der kaiserl. Sternwarte, während des Jahres 1806, eröffnet. Sie füllen 80 Seiten: wir finden darunter, ausser der Sonne und dem Monde, auch die sämmtlichen ältern Planeten, aber diesmal gar keine von Ceres, Pallas oder Juno. Der von \textsc{Pons} im November zu Marseille entdeckte Comet wurde von \textsc{Bouvard} vom 21. November bis 19. December beobachtet. Verfinsterungen von Jupiterstrabanten ziemlich zahlreich; Sternbedeckungen zusammen fünf, und zwar blos Eintritte ($g$ Löwen den 9. Januar, $\zeta$ Krebs den 1. März, $\theta$ Ophiuchus den 1. Juni, $\xi$ Zwillinge den 8. September, 19 Fische den 20. November). — Hierauf folgen Chinesische Beobachtungen seit dem Jahre 147 vor unsrer Zeitrechnung, eingesandt von P. \textsc{Gaubil} im Jahre 1749; diese Beobachtungen beschränken sich auf nahe Zusammenkünfte und Bedeckungen des Mondes und der Planeten unter einander und mit Fixsternen, ohne nähere Umstände, und grössten Theils nur mit Angabe des Tages, ohne die Stunde: eigentlicher Nutzen wird also wenig daraus zu ziehen sein. — Eine literarische Notiz über \textsc{Hevel}'s und \textsc{Dörfel}'s Verdienste um die Theorie der Bewegung der Cometen, von \textsc{J. C. Burckhardt}. — Sechste und letzte Sammlung der Beobachtungen \textsc{Messier}'s, von 1752 bis Ende 1759: zwei Mondsfinsternisse, viele Sternbedeckungen vom Monde, noch viel zahlreichere Verfinsterungen von Jupiterstrabanten, zwei Cometen, wovon der eine, der \textsc{Halley}'sche, am 21. Januar 1759 zuerst aufgefunden wurde: auf Verlangen seines Lehrers \textsc{Delisle} musste \textsc{Messier} diese Auffindung bis Anfang April geheim halten. — Beobachtung der obern Zusammenkunft des Mercur und der untern der Venus im September und October 1807, von \textsc{Vidal} zu Mirepoix. — Beobachtung des grossen Cometen von 1807, von demselben, vom 27. November bis 4. März 1808. — Beobachtungen desselben Cometen auf der königl. Lissaboner Sternwarte von \textsc{Paul Ciera} (vom 7. October bis 29. November), und zu Bremen von \textsc{Olbers} (vom 8. October bis 14. Februar 1808). — Messung eines Erdmeridianbogens und eines auf den Meridian senkrechten Grades in Ostindien, vom Brigademajor \textsc{William Lambton}: ein Auszug aus den Memoirs von Calcutta. Die Basis hielt 40006 Engl. Fuss, die Endpunkte des gemessenen Meridianbogens waren

\begin{center}\begin{tabular}{@{}lll@{}}\emph{Paudree} & Breite & $13^{\circ}\,19^{\prime}\,49^{\prime\prime}018$ \\ \emph{Trivandepcrum} & Breite & $11\quad44\quad52.\,59$ \\ \end{tabular}\end{center}
\noindent Man leitete daraus den Breitengrad ab zu 60495 Fathoms oder 56763 Toisen; den Längengrad fand man 61061 Fathoms oder 57294 Toisen. Aus einem wie grossen Bogen lezterer bestimmt wurde, ist nicht angegeben, daher wir über den Grad der Genauigkeit, welcher ihm beigelegt werden darf, nicht urtheilen können. Die Vergleichung beider gäbe die zu starke Abplattung $\frac{1}{205,67}$, mit der Französischen Gradmessung verglichen, gäbe der Breitengrad die Abplattung $\frac{1}{817}$. — Beobachtungen auf der Lissaboner Sternwarte, von \textsc{Paul Ciera} (ausser drei Bedeckungen des Sterns $\alpha^2$ Krebs vom Monde, 1807 Februar 20, April 16, October 14, blos Jupiterstrabanten-Verfinsterungen). — Methode zur Berechnung der Correctionen der Durchgänge am Mittagsfernrohr, von \textsc{Delambre}: ein sehr weitläuftiger Aufsatz, der indess für weniger geübte Practiker seinen Nutzen haben mag. Dass das Mittagsfernrohr blos durch Vergleichung mehrerer Durchgänge mit den Rectascensionen, ohne Zuziehung des Niveaus oder der absoluten Sternzeit, oder sonst Etwas, was sich auf das Zenith des Beobachters bezieht, nicht in den Meridian, sondern blos in einen Stundenkreis gebracht werden könne, scheint Hr. \textsc{Delambre} für eine neue Bemerkung zu halten; wir können aber nicht glauben, dass etwas so Offenbares je einem nachdenkenden Astronomen entgangen sein könne. — Die Mondfinsterniss vom 4. Januar 1806, beobachtet von \textsc{Vidal} zu Mirepoix. — Beobachtungen auf der kaiserl. Sternwarte zu Marseille, von \textsc{Thulis}, von 1796..\par
\clearpage
\noindent\SourceLeaf{524}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VON LINDENAU.\enspace UNTERSUCHUNGEN ÜBER DEN DURCHMESSER DER SONNE.\par}%
\makebox[12mm][r]{{\large\bfseries 517}}\par\nobreak\medskip
\noindent 1806. — Beobachtung des grossen Cometen 1807 zu Montauban, von \textsc{Duc-la Chapelle}. — Beobachtungen zu Viviers, von \textsc{Flaugergues}, im Jahre 1807. — Die allgemeinen Aberrations- und Nutationstafeln des Hrn. \textsc{von Zach}, aus dessen bekanntem Werke abgedruckt. Eben so die allgemeinen Aberrations- und Nutationstafeln von \textsc{Gauss}, aus der Monatl. Correspondenz abgedruckt, nebst einer Entwickelung der Formeln, auf denen sie beruhen. — Geschichte der Astronomie für 1808: besteht diesmal blos in Auszügen aus neu erschienenen astronomischen Werken: \textsc{von Zach}'s \emph{Tabulae speciales}, wo Hr. \textsc{Delambre} Gelegenheit nimmt, die Formeln, auf denen seine in jenem Werke wieder benutzten Aberrationstafeln für die Planeten beruhen, mitzutheilen; \textsc{Cagnoli}'s \emph{Sternverzeichniss}; \textsc{Monteiro-da-Rocha}'s \emph{Mémoires sur l'astronomie pratique}, aus dem Portugiesischen ins Französische übersetzt; die Französische Uebersetzung von \textsc{Cagnoli}'s Trigonometrie, nach der zweiten Ausgabe; die erste Lieferung des astronomischen Theils von \textsc{Alexander von Humboldt}'s Reise; \textsc{L. W. Pfaff} \emph{de tubo Culminatorio Dorpatensi brevis narratio}, \emph{Dorpati} 1808; \emph{Efemeridi astronomiche di Milano per l'anno} 1809. Man sieht aus dieser Aufzählung, dass die \emph{Connoissance des tems}, wenn gleich dieser Band an Originalaufsätzen nicht ganz so reich ist, wie manche seiner Vorgänger, doch noch immer fortfährt, ein den Astronomen sehr schätzbares Repertorium zu sein, worin man Nachrichten über alles das Wissenswürdigste, was in der Astronomie geschieht, nicht umsonst suchen wird. — Auf diese Auszüge folgt noch ein Bericht von den Endresultaten der bis zur Insel Formentera fortgesetzten Französischen Gradmessung, wobei ein Dreieck gebraucht wurde, dessen eine Seite 82555 Toisen hielt. Der ganze Bogen von Dünkirchen bis Formentera ist dadurch bis auf $13^{\circ}\,12^{\prime}\,22^{\prime\prime}$ angewachsen, und der Meter wird dadurch von 443,296 Linien auf 443,2958 Linien vermindert, d. i. so gut als gar nicht verändert. Den Beschluss dieses Bandes machen einige Verbesserungen zu den vom Bureau des Longitudes herausgegebenen Sonnen- und Mondtafeln, eine neu berechnete Tafel für die Zeitgleichung auf 1800, nebst den Säcularänderungen, und die von \textsc{Bouvard} im Jahr 1806 angestellten meteorologischen Beobachtungen.

\par\Needspace{7\baselineskip}\bigskip
\hypertarget{native-524-lower}{}\label{native-524-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 113. Seite 1121..1126. 1809 Juli 17.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

In einem Schreiben an unsern Hrn. Prof. \textsc{Gauss} vom 8. Juni hat Hr. \textsc{von Lindenau} die \emph{Resultate von Untersuchungen über den Durchmesser der Sonne} mitgetheilt, welche eine besondere Aufmerksamkeit verdienen. Hr. \textsc{von Lindenau} wurde zu diesen Untersuchungen veranlasst, als er bei dem Versuche, mit Hülfe einer ziemlich beträchtlichen Anzahl auf der Seeberger Sternwarte beobachteter Culminationen der Sonne den Sonnendurchmesser aus der Dauer der Durchgänge zu bestimmen, Unterschiede fand, welche er blos Beobachtungsfehlern zuzuschreiben Bedenken trug, da sie sehr deutlich einer bestimmten \emph{Periode} zu folgen schienen. Er entschloss sich also, zu diesem Behuf die sämmtlichen Greenwicher Beobachtungen von 1750 bis 1786 zu discutiren, und die Resultate dieser Untersuchung sind in der That sehr merkwürdig. Hr. \textsc{von Lindenau} fasste zuvörderst die Resultate für die durchgehends auf die mittlere Distanz der Erde von der Sonne reducirten Durchmesser der Sonne nach den verschiedenen einzelnen Jahren zusammen, wie folgendes Tableau zeigt:

\GaussVIGathering{VI}{105}
\clearpage
\noindent\SourceLeaf{525}%
\makebox[12mm][l]{{\large\bfseries 518}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c||c|c|c}
\shortstack{Jahr der\\Beobach-\\tung}&\shortstack{Mittleres Resul-\\tat für den Son-\\nenhalbmesser in\\der mittlern Ent-\\fernung}&\shortstack{Anzahl der\\Beobach-\\tungen}&\shortstack{Jahr der\\Beobach-\\tung}&\shortstack{Mittleres Resul-\\tat für den Son-\\nenhalbmesser in\\der mittlern Ent-\\fernung}&\shortstack{Anzahl der\\Beobach-\\tungen}\\ \hline
1750 & $962^{\prime\prime}63$ & 37 & 1773 & $961^{\prime\prime}42$ & 56 \\
1751 & $961.82$ & 42 & 1774 & $961.22$ & 32 \\
1752 & $961.61$ & 61 & 1775 & $960.86$ & 62 \\
1753 & $961.81$ & 53 & 1776 & $960.75$ & 53 \\
1754 & $962.30$ & 71 & 1777 & $960.45$ & 81 \\
1755 & $961.81$ & 46 & 1778 & $960.36$ & 71 \\
1765 & $962.44$ & 65 & 1779 & $960.92$ & 41 \\
1766 & $962.70$ & 46 & 1780 & $960.80$ & 37 \\
1767 & $961.57$ & 77 & 1781 & $960.09$ & 50 \\
1768 & $961.53$ & 72 & 1782 & $960.26$ & 37 \\
1769 & $961.23$ & 65 & 1783 & $959.84$ & 42 \\
1770 & $961.66$ & 47 & 1785 & $959.93$ & 65 \\
1771 & $961.82$ & 64 & 1786 & $959.65$ & 55 \\
1772 & $961.84$ & 56 & & & \\
\end{tabular}\end{center}

Es ist sehr auffallend, dass hier der Sonnenhalbmesser stufenweise immer abnimmt: inzwischen ist doch eine in so kurzer Zeit so beträchtliche Verminderung des Sonnenkörpers selbst, die für 3 Secunden Verminderung des Sonnenhalbmessers beinahe ein Hunderttheil des ganzen körperlichen Inhalts betragen würde, durchaus nicht denkbar, und man kann daher wohl den Grund dieses Phänomen nirgends anders suchen, als im Fernrohre, oder in dem Auge des Beobachters, oder in der Beobachtungsmanier. — Eben so auffallende Resultate gab die Zusammenstellung der einzelnen Bestimmungen nach den verschiedenen Jahreszeiten. Es zeigten sich hier, diese ganze Reihe von Jahren hindurch, und nur mit wenigen Ausnahmen, unverkennbare, periodisch wiederkehrende, Aenderungen: die mittlern Werthe für die einzelnen Monate, durchgehends auf den 15. reducirt, waren folgende:

\begin{center}\begin{tabular}{l|c||l|c}
&\shortstack{Halbmesser\\der Sonne}&&\shortstack{Halbmesser\\der Sonne}\\ \hline
Januar & $960^{\prime\prime}17$ & Juli & $960^{\prime\prime}14$ \\
Februar & $961.16$ & August & $961.00$ \\
März & $961.52$ & September & $961.70$ \\
April & $961.22$ & October & $961.80$ \\
Mai & $961.20$ & November & $961.16$ \\
Juni & $960.00$ & December & $960.43$ \\
\end{tabular}\end{center}

Es zeigten sich hier zwei Maxima, die man auf den Anfang Aprils und Octobers, und zwei Minima, die man auf den Anfang Januars und Julis setzen kann: der Unterschied der Extreme kann für den Halbmesser zu anderthalb, also für den Durchmesser zu drei Secunden angeschlagen werden. Es dürfte Manchem freilich etwas misslich scheinen, über so kleine Grössen durch \emph{Zeitbeobachtungen}, die einzeln genommen, oft viel grössere Differenzen zeigen, entscheiden zu wollen; von der andern Seite aber spricht die grosse Genauigkeit, mit welcher in Greenwich von \textsc{Bradley} und \textsc{Maskelyne} immer beobachtet worden ist, die so ungemein grosse Anzahl der Beobachtungen, und die Regularität in den Aenderungen der Resultate wieder zu sehr dagegen, jene Unterschiede blos für zufällig und für Folgen von Beobachtungsfehlern zu halten. Man könnte vielleicht zuerst darauf fallen, sie dem Einfluss der Jahreszeiten auf die Atmosphäre, also einer Modification der Irradiation, oder einem Einflusse auf die Empfindlichkeit des Auges, zuzuschreiben: allein dann müssten doch allem Anschein nach auf die Zeiten der grössten Wärme und Kälte die beiden verschiedenen Extreme fallen, anstatt dass die Beobach-\par
\clearpage
\noindent\SourceLeaf{518}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VON LINDENAU.\enspace UNTERSUCHUNGEN ÜBER DEN DURCHMESSER DER SONNE.\par}%
\makebox[12mm][r]{{\large\bfseries 519}}\par\nobreak\medskip
\noindent tungen für beide Zeiten einerlei Durchmesser geben. Sehr ungezwungen würde sich hingegen das Phänomen durch eine \emph{elliptische Gestalt des Sonnenkörpers} erklären lassen. Nimmt man an, dass die Sonne ein durch Umdrehung um ihre Rotationsaxe erzeugtes Ellipsoid sei, und bezeichnet den Halbmesser des Sonnenäquators mit $a$, die halbe Axe mit $b$; bezeichnet man ferner die Neigung des Sonnenäquators gegen den Erdäquator mit $i$, die Rectascension des aufsteigenden Knotens jener Ebene auf dieser mit $N$, und die Rectascension der Sonne mit $A$, endlich den scheinbaren Halbmesser einer Kugel vom Halbmesser $a$, aus der Entfernung $1$ gesehen, mit $r$, so zeigt eine einfache Entwickelung, dass der aus der beobachteten Culminationszeit abgeleitete und auf die mittlere Entfernung reducirte Halbmesser sein werde

\[ r\left(1-\tfrac{1}{2}\left(1-\frac{bb}{aa}\right)\cos(A-N)^2\sin i^2\right) \]

Aus der von frühern Astronomen bestimmten Lage des Sonnenäquators, dessen aufsteigenden Knoten auf der Ekliptik in $78^{\circ}$ Länge, und die Neigung gegen die Ekliptik zu $7\tfrac{1}{2}$ Grad angenommen wird, folgt $i = 26^{\circ} \, 2^{\prime}$, $N = 16^{\circ} \, 55^{\prime}$. Die äussersten Werthe des Halbmessers werden also Statt haben, wenn $A-N$ entweder $0$, oder $90^{\circ}$, oder $180^{\circ}$, oder $270^{\circ}$ ist; im ersten und dritten Fall, d. i. den 8. April und 12. October, wird jener Halbmesser sein $= r\left(1-\left(1-\dfrac{bb}{aa}\right).\,0{,}09631\right)$, im zweiten und vierten Fall hingegen, also am 8. Juli und 6. Januar, wird man den Halbmesser $= r$ finden: jener wird der kleinere oder grössere sein, je nachdem die Sonne ein abgeplattetes oder längliches Sphäroid ist. Sehr sonderbar ist es, dass die beobachteten Phänomene bei dieser Erklärungsart die letztere Hypothese erfordern. In der That werden dieselben sehr gut dargestellt, wenn man $\dfrac{bb}{aa}-1 = \tfrac{1}{58}$, oder $\dfrac{b}{a} = \tfrac{17}{116}$ setzt oder die Aequatorialabplattung des Sonnenkörpers $\tfrac{1}{117}$. Hr. \textsc{von Lindenau} findet etwas weniger, nemlich $\tfrac{1}{140}$. — Um zu sehen, was directe Messungen über diese Gestalt entscheiden würden, hat Hr. \textsc{von Lindenau} nun auch die verticalen Sonnendurchmesser aus den Unterschieden der Zenithdistanzen der beiden Ränder mit Hülfe einer eben so grossen Anzahl von Beobachtungen abgeleitet. Folgendes sind hiervon die Resultate:

\begin{center}\begin{tabular}{c|c||c|c}
Jahr & \shortstack{Mittlerer Son-\\nenhalbmesser} & Jahr & \shortstack{Mittlerer Son-\\nenhalbmesser} \\ \hline
1765 & $963^{\prime\prime}81$ & 1775 & $963^{\prime\prime}15$ \\
1766 & $964.28$ & 1776 & $962.71$ \\
1767 & $963.88$ & 1777 & $961.74$ \\
1768 & $963.40$ & 1778 & $962.47$ \\
1769 & $964.07$ & 1779 & $962.85$ \\
1770 & $963.31$ & 1780 & $962.63$ \\
1771 & $962.89$ & 1781 & $961.94$ \\
1772 & $963.36$ & 1782 & $961.84$ \\
1773 & $963.16$ & 1783 & $961.52$ \\
1774 & $963.46$ & & \\
\end{tabular}\end{center}

Auch hier zeigt sich also eben so, wie bei den horizontalen Durchmessern, eine successive Verminderung, und durchgehends sind die verticalen um einige Secunden (im Mittel um $3^{\prime\prime}65$) grösser, als jene. Hr. \textsc{von Lindenau} berechnete hieraus eine Aequatorialabplattung von $\tfrac{1}{288}$; Hr. Prof. \textsc{Gauss} findet noch etwas weniger, nemlich $\tfrac{1}{420}$. Man sieht also, dass sowol die Vergleichung der zu verschiedenen Jahrszeiten gemessenen horizontalen Sonnendurchmesser unter sich, als die Vergleichung der mittlern horizontalen mit den mittlern verticalen, in so fern man sich auf die Schärfe der Messungen selbst verlassen kann, sich vereinigen, der Sonne eine längliche Gestalt zu geben, obwohl die Verhältnisse der Ellipticität nicht harmoniren. Je weniger, bei einer solchen Gestalt des Sonnenkörpers, die Möglichkeit eines Zustandes von Gleichgewicht auf seiner Oberfläche begriffen wird, um so begieriger wird\par
\clearpage
\noindent\SourceLeaf{519}%
\makebox[12mm][l]{{\large\bfseries 520}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent man sein, das nähere Detail dieser interessanten Untersuchung des Hrn. \textsc{von Lindenau} bald kennen zu lernen.

Wir benutzen noch diese Gelegenheit, ein von dem Herrn \textsc{von Wisniewski}, ausserordentlichem Mitgliede der Petersburgischen Akademie der Wissenschaften, aus Astracan an den Hrn. Dr. \textsc{Olbers} eingesandtes und von diesem uns mitgetheiltes Verzeichniss einiger noch in diesem Jahre vorfallenden und in \textsc{Bode}'s Astronomischem Jahrbuche nicht angezeigten Sternbedeckungen vom Monde hier mitzutheilen, um die Beobachter auf dieselben aufmerksam zu machen, und so vielleicht zu den von Hrn. \textsc{von Wisniewski} im Russischen Reiche anzustellenden Beobachtungen einige correspondirende zu verschaffen. Das Verzeichniss ist für den Horizont eines Orts unter der Breite $52^{\circ}\,31^{\prime}$, und der östlichen Länge von Greenwich $2^{\mathrm u}\,0^{\mathrm m}$ berechnet. — —

Mehrere dieser Bedeckungen sind bereits in der Connoissance des tems angezeigt.

\par\Needspace{9\baselineskip}\bigskip
\hypertarget{native-519-lower}{}\label{native-519-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 167. Seite 1657..1663. 1809 October 21.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Voyage de} \textsc{Dentrecasteaux}\emph{, envoyé à la recherche de la Pérouse. Publié par ordre de Sa Majesté l'Empereur et Roi.} \emph{Rédigé par} M. \textsc{de Rossel}\emph{, ancien capitaine de vaisseau.} \emph{Tome second.} \emph{A Paris} 1808. 692 Seiten in Quart. Paris. Der erste Theil dieses Werks, welcher die Reise selbst enthält, ist bereits (oben S. 1065) in diesen Blättern angezeigt. Dieser zweite Band ist ganz den astronomisch-nautischen Beobachtungen gewidmet und zerfällt in zwei Hauptabtheilungen, wovon die erstere die Beschreibung der Instrumente und allgemeine Untersuchungen über den damit zu erreichenden Grad von Genauigkeit und die Umstände, wo die Beobachtungen am vortheilhaftesten anzustellen sind, enthält; die andere hingegen die während der Reise auf der Fregatte La Recherche, zum Theil auch die auf der andern Fregatte, L'Esperance, gemachten astronomischen Beobachtungen im grössten Detail, tabellarisch geordnet, aufstellt. Da die für die Sicherheit der Schifffahrt höchst wichtigen astronomischen Beobachtungen und das Geschäft, Breiten- und Längenbestimmungen daraus abzuleiten, meistens Personen zufällt, die keine eigentlich mathematische Bildung erhalten, sondern sich gewöhnlich wenig mehr als eine mechanische Fertigkeit in Beobachtungen und Rechnungen erworben haben, so ist der Tractat, welcher die erstere Abtheilung ausmacht. von einem solchen sachverständigen und erfahrnen Beobachter, wie der Capitän \textsc{Rossel}, gewiss eine sehr schätzbare Arbeit, und das Studium desselben angehenden Seemännern, zur Schärfung der Beurtheilung des 'den Beobachtungen beizulegenden Werths, sehr zu empfehlen. Auch Liebhaber, die zu Lande beobachten, werden denselben mit Nutzen lesen. Nur wäre zu wünschen, dass dieser Tractat nicht einen Theil eines so theuern Werks ausmachte, mit dem er eigentlich in keiner unmittelbaren Verbindung steht, oder dass er doch wenigstens durch einen besondern Abdruck mehreren Lesern zugänglich gemacht würde. Auch hätten wir wohl gewünscht, dass durch kleinere Unterabtheilungen für eine bequemere Uebersicht gesorgt wäre: es sind zwar Paragraphen da, aber Paragraphen von 119 S. Länge. Von den zwei Capiteln, in welche die Abhandlung zerfällt, handelt das erste von den Instrumenten, womit die beiden Fregatten ausgerüstet waren, und erläutert zugleich die jedem Instrumente eigenthümlichen Vorzüge. Jede Fregatte hatte, ausser mehreren \textsc{Bordai}'schen Reflexionskreisen, einen astronomischen Repetitionskreis für den Gebrauch zu Lande, eine Seeuhr, eine astronomische Uhr, einen Zähler, ein achromatisches Fernrohr, eine Inclinationsbous-\par
\clearpage
\noindent\SourceLeaf{526}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VOYAGE DE DENTRECASTEAUX.\par}%
\makebox[12mm][r]{{\large\bfseries 521}}\par\nobreak\medskip
\noindent sole nach einer neuen Einrichtung, und einen Azimuthalcompass. Mit den Inclinations-Boussolen wurden auch an mehreren Orten Versuche über die Dauer der Oscillationen der Nadel im magnetischen Meridiane angestellt, und \textsc{Rossel} fügt eine Tafel zur Reduction der Oscillationen auf unendlich kleine bei; der ganze Apparat befand sich in einem mit Glasscheiben verschlossenen Gehäuse, welches aber bei diesen Versuchen geöffnet werden musste, daher \textsc{Rossel} glaubt, dass zuweilen die Bewegung der Luft die Versuche etwas ungewiss gemacht haben könne. Endlich wird noch die Einrichtung eines astronomischen Zeltes beschrieben, dergleichen jedes Schiff eins führte, um bei den Beobachtungen zu Lande gebraucht zu werden. — Das zweite Kapitel entwickelt die Natur und Grenzen der Fehler, die von den Werkzeugen, von den Beobachtungen selbst oder von den Tafeln herrühren, und die Mittel, sie zu verbessern oder wenigstens nach Möglichkeit zu vermindern. Die verschiedenen Gattungen von Beobachtungen werden hier in 9 Paragraphen abgehandelt. §. I. über die Zeitbestimmung durch einzelne Höhen. Der Verf. macht hier unter andern auf den Einfluss der bei Bestimmung der Depression des Horizonts begangenen Fehler aufmerksam und empfiehlt daher, immer in einer so grossen Höhe über dem Spiegel der Meeresfläche, als es thunlich ist, zu beobachten: offenbar gilt dieselbe Bemerkung bei allen zur See beobachteten Höhenwinkeln. §. II. Breitenbestimmungen durch Meridianhöhen. Sonnenhöhen nahe beim Zenith hält \textsc{Rossel} nur auf 2..3 Minuten genau: der Grund, warum er unter solchen Umständen die Messung für weniger zuverlässig hält, weil nemlich beim Wiegen des Reflexionskreises das Bild der Sonne sich nur sehr langsam vom Seehorizonte trennt, und daher der eigentliche Verticalkreis der Berührung nicht genau bestimmt werden kann, ist uns nicht recht einleuchtend. Sternhöhen zur See zu nehmen, wollte nie gelingen, auch bei den günstigsten Umständen waren Fehler bis zu 5 Minuten nicht zu vermeiden: vielleicht liegt das zum Theil an der Unvollkommenheit des optischen Theils der französischen Werkzeuge, wo die Fernröhre eine gar zu kleine Oeffnung haben. Breitenbestimmungen durch Mondshöhen setzt \textsc{Rossel} bei Tage auf 3, bei Nacht auf 4 Minuten genau: dabei ist aber 1 Minute als Fehler der Declination des Mondes aus den Ephemeriden eingerechnet, welcher sich leicht vermeiden liesse, wenn man sich die Mühe nicht verdriessen lässt, die Declination aus der Länge und Breite zu berechnen, welche in den Ephemeriden auf Secunden angegeben zu werden pflegen. §. III. Breitenbestimmung aus zwei Sonnenhöhen ausser dem Meridian. Mit Recht werden die indirecten Auflösungsmethoden vorzugsweise empfohlen, wenn auch die directe Auflösung nicht nothwendig so sehr weitläuftige und beschwerliche Rechnungen und die verwickelte Unterscheidung vieler Fälle erfordert, wie \textsc{Rossel} glaubt. Ueber die Auflösung selbst findet man zwar hier nichts Neues; aber sehr umständlich ist der Einfluss der Fehler in den Beobachtungen, in der Schätzung der Fortbewegung des Schiffes zwischen den Beobachtungen, und im Gange der Uhr erörtert. Das Endresultat ist, dass man durch dies Verfahren auch im schlimmsten Falle, wenn alle Fehler in Einem Sinne conspiriren, doch immer die Breite auf 4 bis 5 Minuten genau bestimmen könne, wenn man bei der Auswahl der Beobachtungen die nöthigen Vorsichtsregeln anwendet. Was über die grössere oder geringere Genauigkeit der verschiedenen indirecten Rechnungsmethoden gesagt wird, dürfte bei den in der Ausübung vorkommenden Fällen ziemlich überflüssig sein. §. IV. Beobachtung des Azimuths der Sonne zur Bestimmung der Abweichung der Magnetnadel. \textsc{Rossel} macht hier aufmerksam darauf, dass zuweilen die Abweichung an der Küste am Bord des Schiffs von der in geringer Entfernung davon am Lande gefundenen beträchtlich verschieden ausfällt, wovon die Beobachtungen bei Teneriffa, welche wir weiter unten anführen werden, ein merkwürdiges Beispiel geben. §. V. Längenbestimmungen aus gemessenen Abständen des Mondes von der Sonne und von Fixsternen. Man findet hier manche schätzbare praktische Bemerkung, die als die Frucht einer langen Erfahrung um so mehr Gewicht hat. Denn gewiss mit Recht sagt der Verf.: Tout ce qui peut faciliter une observation aussi délicate, est précieux; nous n'en con-\par
\GaussVIGathering{VI.}{106}
\clearpage
\noindent\SourceLeaf{527}%
\makebox[12mm][l]{{\large\bfseries 522}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent noissons pas qui exige plus de dispositions naturelles: aussi nous sommes bien convaincus que, lorsque les savans auront fait, pour la perfection de cette méthode, tout ce que leur génie pourra leur inspirer, le talent de l'observateur aura encore beaucoup à y ajouter. — Bei Berechnung der Mondsparallaxe nimmt \textsc{Rossel}, zum Behuf der Reduction der gemessenen Abstände, auf die sphäroidische Gestalt der Erde nur in so fern Rücksicht, als die Horizontalparallaxe nach der Breite des Beobachtungsortes kleiner ist als die Aequatorealparallaxe, und vernachlässigt die Neigung der Verticale gegen den zum Mittelpunkte der Erde gehenden Halbmesser. Dies hat nun freilich bei Beobachtungen, wie sie mit gewöhnlichen französischen Spiegelkreisen gemacht werden können, nicht viel zu bedeuten: allein den Einfluss dieses letztern Umstandes hat \textsc{Rossel}, nach unserer Meinung, nicht richtig beurtheilt. Er nimmt nemlich nur darauf Rücksicht, dass die Parallaxe nach einer falschen \emph{Höhe} berechnet wird, und vergisst, dass auch die \emph{Richtung} der Parallaxe dadurch afficirt wird. Daher halten wir diesen Schluss, das Resultat werde am meisten durch diese nicht ganz richtige Rechnungsart entstellt, wenn der Mond nahe bei der Culmination sei, für irrig, indem in der Regel der Fehler gerade am grössten wird, wenn der Mond sich nahe beim ersten Vertical befindet. §. VI. Längenbestimmungen durch Seeuhren. §. VII. Ueber die Art, wie die durch Mondsdistanzen bestimmten Längen mit den durch Seeuhren erhaltenen Längenunterschieden verbunden werden müssen. §. VIII. Längenbestimmungen aus Sternbedeckungen und Finsternissen der Jupiterstrabanten. §. IX. Bestimmungen der Azimuthe terrestrischer Gegenstände (relevemens).

Die zweite Abtheilung des Werks enthält das Beobachtungs-Journal selbst, welchem eine Tafel der Fehler der \textsc{Mason}'schen Mondstafeln nach gleichzeitigen Greenwicher Beobachtungen, und die daraus abgeleiteten Verbesserungen der während der Reise gemachten Längenbestimmungen vorausgeschickt wird. Von den für die Geographie des Südmeers sehr wichtigen Resultaten der Beobachtungen hier Etwas auszuheben, würde gegen den Plan dieser Gel. Anz. sein, auch um so unnöthiger, da man einen sehr vollständigen Auszug der geographischen Bestimmungen bereits in der Monatl. Correspondenz findet. Inzwischen wird es doch vielleicht manchem Leser angenehm sein, wenn wir hier die wenigen an der Magnetnadel gemachten Bestimmungen mittheilen, welche in jener Zeitschrift übergangen sind. Zu \emph{Brest} fand man am 20. September 1791 die Neigung der Nadel gegen Norden $71^{\circ}\,30^{\prime}$, die Dauer einer unendlich kleinen Schwingung $2^{\mathrm s}02$. Zu \emph{Santa Cruz} auf Teneriffa war am 21. October 1791 die Neigung gegen Norden $62^{\circ}\,25^{\prime}$; die mittlere Schwingungsdauer $2^{\mathrm s}081$; die Declination der Nadel am Bord der Recherche $18^{\circ}\,7^{\prime}$ N. W., beim Observatorium $21^{\circ}\,33^{\prime}$, und auf dem Molo $23^{\circ}\,43^{\prime}$. Im \emph{Port du Nord} auf Van Diemensland den 11. Mai 1792 die Inclination $70^{\circ}\,50^{\prime}$ südlich, die mittlere Schwingungsdauer $1^{\mathrm s}869$, die Abweichung $8^{\circ}\,1^{\prime}\,12^{\prime\prime}$ N. O. Auf der Insel \emph{Amboina} den 9. October 1792 Neigung $20^{\circ}\,37^{\prime}$ südlich, Schwingungsdauer $2^{\mathrm s}403$. Im \emph{Port au Sud} auf Van Diemensland den 7. Februar 1793 die Abweichung mit der einen Nadel $2^{\circ}\,33^{\prime}\,47^{\prime\prime}$ N. O., mit der andern $3^{\circ}\,10^{\prime}\,24^{\prime\prime}$; die Neigung $72^{\circ}\,22^{\prime}$ und $70^{\circ}\,48^{\prime}$ südlich; die Schwingungsdauer $1^{\mathrm s}8498$ und $1^{\mathrm s}817$. In \emph{Sourabaya} auf der Insel Java den 9. Mai 1794 die Neigung $25^{\circ}\,40^{\prime}$ südlich, und die Schwingungsdauer mit der einen Nadel $2^{\mathrm s}429$, mit der andern $2^{\mathrm s}485$. Aus den verschiedenen Beobachtungen der Dauer der Oscillationen scheint also hervorzugehen, dass die Intensität der magnetischen Kraft unter dem Aequator beträchtlich schwächer ist, als in höheren Breiten.

\clearpage
\noindent\SourceLeaf{528}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries REGNER.\enspace DE PARALLAXEOS SOLARIS INVENTIONE.\par}%
\makebox[12mm][r]{{\large\bfseries 523}}\par\nobreak\medskip
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 17. Seite 161..166. 1810 Januar 29.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

Hr \textsc{Lars Regner}, Professor der Astronomie zu Upsala, Mitglied der dortigen königl. Societät der Wissenschaften, hat unter der Ueberschrift: \emph{Supplementum ad historiam de Parallaxeos Solaris inventione, illustriss.\ scientiarum Societatis regiae Gottingensis dijudicationi subjectum}, einen Aufsatz eingesandt, wovon Folgendes im Wesentlichen der Inhalt ist. Hr. \textsc{Regner} erzählt zuerst, er sei schon im Jahre 1806 von der Unrichtigkeit der von den Astronomen angenommenen Sonnenparallaxe überzeugt gewesen, und habe im Anfange des folgenden Jahres eine kleine Schrift darüber an die Petersburger Academie der Wissenschaften eingesandt. Hr. \textsc{Fuss}, als Secretär dieser Academie, habe geantwortet, dass die Abhandlung Hrn. \textsc{Schubert} zur Beurtheilung übergeben und von diesem als irrig und falsch befunden sei; er selbst zweifle auch gar nicht, dass die blosse Andeutung der Quelle der Fehler hinlänglich sein werde, Hrn. \textsc{Regner} davon zu überführen; überdies erbiete er sich zur Mittheilung des ganzen Berichts selbst. Diesen wartete aber Hr. \textsc{Regner} nicht ab, sondern liess, in der Ueberzeugung, dass der angedeutete Tadel ungerecht sei, seine Schrift mit einigen Erläuterungen in Upsala drucken, und sandte sie dann von neuem nach Petersburg. Hierauf schickte ihm Hr. \textsc{Fuss} ohne Weiteres den Bericht des Hrn. \textsc{Schubert} selbst.

Hr. \textsc{Regner} lässt nun einen Auszug aus seiner (uns sonst nicht bekannt gewordenen) Druckschrift folgen. Das Wesentliche davon ist die Bemerkung, dass, wenn man die Parallaxe der Sonne zwischen $8^{\prime\prime}5$ und $8^{\prime\prime}9$ voraussetzt, die Attraction der Sonne auf den Mond beträchtlich grösser ist, als die Attraction der Erde auf denselben. Aus dieser (allerdings richtigen) Bemerkung glaubt Hr. \textsc{Regner} schliessen zu müssen, dass jene Parallaxe unmöglich richtig sein könne, weil der Mond von der Sonne stärker, als von der Erde, angezogen (nach Hrn. \textsc{Regner}'s Vorstellung), diese verlassen, und seine eigene Bahn um die Sonne beschreiben müsste. Ja, wenn man auch nur annähme, dass der Mond von der Sonne nur eben so stark angezogen würde, wie von der Erde, so würden im Neumonde beide Anziehungen einander vollkommen aufheben, der Mond nach der Tangente fortgehen, und dadurch sofort in eine überwiegende Attractionssphäre der Sonne gerathen. Diese letztere Behauptung will Hr. \textsc{Regner} durch eine Figur deutlich machen, wo er die Erde, den Mond und die Sonne in einer geraden Linie durch $T$, $b$, $S$ bezeichnet, und dann zeigt, dass die Punkte der in $b$ errichteten senkrechten geraden Linie sich von $T$ schneller entfernten, als von $S$. (Wie konnte Hr. Prof. \textsc{Regner} vergessen, dass die Erde, während der Mond in der Tangente fortginge, ja nicht in $T$ bleibt, sondern vermöge ihrer Tangential-Geschwindigkeit von selbst nachrückt, also keinesweges der Abstand des Mondes von ihr nothwendig abzunehmen braucht? Eben so liegt in einer \emph{grössern} Anziehung nach der Sonne zu nichts Widersprechendes. Es folgt \emph{blos}, dass die Mondbahn im absoluten Raume zur Zeit des Neumondes gegen die Sonne zu concav werden muss; und dass sie dies wirklich ist, davon kann man sich leicht überzeugen, wenn man sie auch nur mit Vernachlässigung der Ungleichheiten der Bewegung der Erde und des Mondes als eine Epicycloide betrachtet.)

Hr. \textsc{Regner} fügt jetzt einen Auszug aus Hrn. \textsc{Schubert}'s Bericht bei. Hr. \textsc{Regner} müsse, urtheilt \textsc{Schubert}, die Abhandlung entweder in grosser Eile oder aus Scherz geschrieben haben; denn wäre es ernstlich damit gemeint, so würde folgen, dass der Verfasser weder die Methode, wodurch die Sonnenparallaxe bestimmt worden ist, noch die \emph{ersten Grundsätze} des Problems der drei Körper kenne. Die erstere Behauptung rechtfertigt \textsc{Schubert} damit, dass man in den Beobachtungen des Venusdurchganges einen Fehler von 27 Minuten annehmen muss, wenn die Sonnenparallaxe 21 Secunden wäre, welche Hr.\par
\clearpage
\noindent\SourceLeaf{529}%
\makebox[12mm][l]{{\large\bfseries 524}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent \textsc{Regner} seiner vorhin erwähnten Vorstellung nach, für die kleinste zulässige hält. Zur Bekräftigung der zweiten Behauptung zeigt \textsc{Schubert}, dass Hr. \textsc{Regner} die absolute Bewegung des Mondes mit der relativen um die Erde verwechselt habe, indem es, wenn man letztere betrachtet, nicht auf die Attraction des Mondes von der Sonne, sondern lediglich darauf ankömmt, wie viel diese anders ist, als die Attraction der Erde von der Sonne: dieser Unterschied aber gegen die Attraction des Mondes von der Erde nur gering sei. (Eine weitere Auseinandersetzung dieser \textsc{Schubert}'schen Entwickelung werden Leser, die in den Anfangsgründen der physischen Astronomie nicht ganz fremd sind, uns gern erlassen.)

Hierauf lässt nun endlich Hr. \textsc{Regner} folgen: Animadversiones in relationem D\textsuperscript{nı} \textsc{Schubert} ad Scient. Imperial. Petropolitanam de Scripto parallaxin Solis tractante. Wir übergehen die langen Klagen über Ungerechtigkeit, wodurch er sich von Hrn. \textsc{Schubert} gekränkt und beschimpft glaubt, um nur noch kürzlich dasjenige anzuzeigen, womit Hr. \textsc{Regner} die Beschuldigungen von sich abzuwälzen sucht. Er bemüht sich zuvörderst, die Genauigkeit der Beobachtungen bei den Durchgängen der Venus 1761 und 1769, welche \textsc{Lalande} auf ein paar Secunden in Zeit, oder auf ein paar Zehntheile einer Secunde in Bogen, gesetzt hatte, verdächtig zu machen; eine solche Genauigkeit sei mit den damals angewandten Fernröhren schlechterdings unerreichbar gewesen, und \emph{deswegen} müsse man eine Anhäufung von Beobachtungsfehlern bis auf 27 Zeitminuten ganz wohl für möglich halten, und die damals gemachten Beobachtungen zur Bestimmung der Sonnenparallaxe für ganz untauglich erklären! (Wir können uns unmöglich entschliessen, über eine solche Art, sich zu rechtfertigen, Etwas hinzu zu setzen.)

Hr. \textsc{Regner} glaubt nun, dass ihm nichts weiter übrig sei, als noch Hrn. \textsc{Schubert}'s zweite Beschuldigung zu entkräften. Er fängt mit einigen Gemeinplätzen über die Nachtheile der blinden Unterwerfung unter Auctorität und hergebrachte Irrthümer in den Wissenschaften an, zu denen, seiner Meinung nach, eben hier der Ort sei. Nemlich blos auf \textsc{Newton}'s Wort hin glaube man seitdem, dass die Wirkung der Attraction der Sonne auf die Erde und auf den Mond in gleichen Abständen gleich gross sei; allein dieser Satz sei ganz falsch, und Hr. \textsc{Regner} setzt an dessen Stelle folgenden: Wenn zwei Körper von ungleichen Massen durch gleiche Kräfte sollicitirt werden, so bekommen sie ungleiche und den Massen verkehrt proportionale Geschwindigkeiten. (Warum muss man dem Hrn. Professor \textsc{Regner} hier in Erinnerung bringen, dass dieser Satz nur dann wahr sein kann, wenn von gleicher \emph{bewegender} Kraft die Rede ist, wie man sie in der Mechanik von beschleunigender Kraft unterscheidet; und dass die Sonne auf die Weltkörper nur in so fern bewegende Kraft ausübt, als sie auf deren einzelne Theile wirkt, also desto mehr bewegende Kraft auf das Ganze, je mehr Theile angezogen werden?) Hr. \textsc{Regner} läugnet, um diesen Satz zu vertheidigen, geradezu die Beweiskraft der Versuche, die mit fallenden Körpern unter der Glocke der Luftpumpe gemacht worden, weil theils die Fallzeiten zu kurz seien, theils doch nie die Luft \emph{ganz} herausgeschafft werden könne. Dass unter der Glocke die Feder eben so geschwind fällt, als der Ducaten, kömmt, nach Hrn. \textsc{Regner}'s Meinung, blos daher, weil die noch übrige Luft der Feder mehr Widerstand entgegen setze, als dem Goldstück, und im völlig leeren Raume würde die Feder so viel schneller fallen, als sie weniger Masse habe. Eben so glaubt er, das Phänomen, dass zwei Kugeln von gleichem Volumen und ungleichen Massen, an gleich langen Fäden aufgehängt, gleich schnelle Pendelschwingungen machen (was übrigens, in so fern der Widerstand der Luft noch merklich ist, gar nicht wahr ist), beweise gerade seinen Satz unwidersprechlich, weil die kleinere Masse von einer so viel grössern Kraft sollicitirt sein müsse, um denselben Widerstand eben so leicht zu überwinden und eben so schnell zu fallen. Zuletzt findet Hr. \textsc{Regner} noch einen Beweis seines Satzes in dem Gleichgewichte zweier Körper von ungleichen Massen an ungleichen und diesen umgekehrt proportionalen Armen des Hebels, weil die Virtualgeschwindigkeiten hier im umgekehrten Verhältnisse der Massen stehen. Indem nun Hr. \textsc{Regner} durch dies alles es als ausgemacht ansieht, dass\par
\clearpage
\noindent\SourceLeaf{530}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries VON LINDENAU.\enspace SONNENDURCHMESSER.\par}%
\makebox[12mm][r]{{\large\bfseries 525}}\par\nobreak\medskip
\noindent die Wirkung der Attraction der Sonne auf den Mond und auf die Erde bei jenem um so viel grösser ist, als bei dieser, als die Masse des erstern kleiner ist, als die der andern, findet er es leicht, die Unzulässigkeit von Hrn. \textsc{Schubert}s Schlüssen zu zeigen.

Weder der Raum, noch die Bestimmung dieser Blätter erlauben uns, Etwas weiter als diese Darlegung zu geben, und unsern Lesern in den Folgerungen, die sie leicht selbst daraus ziehen werden, vorzugreifen.

\par\Needspace{7\baselineskip}\bigskip
\hypertarget{native-530-lower}{}\label{native-530-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 95. Seite 937..940. 1810 Juni 16.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

Wir haben im 113. Stücke dieser Gel. Anzeigen vom vorigen Jahre [S. 517 d. B.] die merkwürdigen Resultate mitgetheilt, welche Hr. \textsc{von Lindenau} aus den Greenwicher Beobachtungen von 1750... 1786 über den Sonnendurchmesser gezogen hatte. Seitdem hat dieser Astronom seine Untersuchungen auch auf die neuern Beobachtungen von 1787... 1798 ausgedehnt und die Resultate davon unserm Hrn. Prof. \textsc{Gauss} in einem Schreiben vom 23. Mai mitgetheilt. Es ist interessant, dass dieselben mit den früheren sehr gut harmoniren, und sie verdienen daher um so mehr wenigstens in praktischer Hinsicht alle Aufmerksamkeit. Zuvörderst findet sich auch hier wieder eine Art von periodischer Ungleichheit in den auf die mittlere Entfernung reducirten Halbmessern nach den verschiedenen Jahreszeiten, wie folgende Uebersicht zeigt.

\begin{center} \begin{tabular}{l|c||l|c} & Sonnenhalbmesser & & Sonnenhalbmesser \\ \hline Januar & $959^{\prime\prime}70$ & Juli & $959^{\prime\prime}22$ \\ Februar & $959.99$ & August & $959.98$ \\ März & $960.41$ & September & $960.19$ \\ April & $959.80$ & October & $960.10$ \\ Mai & $959.81$ & November & $960.07$ \\ Juni & $959.00$ & December & $958.75$ \\ \end{tabular} \end{center}

Diese Beobachtungen lassen sich ganz gut darstellen, wenn man in der Formel am angeführten Orte S. 1125 [S. 519 d. B.] (wo übrigens durch einen Druckfehler 0.9631 statt 0.09631 steht) $\frac{bb}{aa} - 1 = \frac{1}{92}$ setzt, also etwas kleiner, als der dort bestimmte Werth, jedoch auch positiv.

Die mittlern Sonnenhalbmesser aus allen einzelnen Beobachtungen der verschiedenen Jahre findet Hr. \textsc{von Lindenau}, wie folgt:

\begin{center} \begin{tabular}{l|c|c} & \begin{tabular}{c}Sonnenhalb-\\messer\end{tabular} & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} \\ \hline 1787 & $959^{\prime\prime}26$ & 62 \\ 1788 & $959.10$ & 75 \\ 1789 & $959.68$ & 95 \\ 1790 & $959.33$ & 80 \\ 1791 & $959.51$ & 91 \\ 1792 & $960.24$ & 65 \\ 1793 & $959.59$ & 75 \\ 1794 & $959.96$ & 62 \\ 1795 & $960.05$ & 64 \\ 1796 & $960.02$ & 48 \\ 1797 & $959.99$ & 70 \\ 1798 & $960.03$ & 72 \\ \end{tabular} \end{center}

\GaussVIGathering{VI.}{107}
\clearpage
\noindent\SourceLeaf{531}%
\makebox[12mm][l]{{\large\bfseries 526}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Ueber die scheinbare successive Abnahme des Sonnenhalbmessers gibt die Zusammenstellung der drei und dreissigjährigen \textsc{Maskelyne}'schen Beobachtungen nach drei Epochen folgende Resultate:

\begin{center} \begin{tabular}{c|c} & Sonnenhalbmesser \\ \hline 1765... 1775 & $961^{\prime\prime}66$ \\ 1776... 1786 & $960.22$ \\ 1787... 1798 & $959.77$ \\ \end{tabular} \end{center}

Aus 116 von \textsc{Piazzi} in den Jahren 1791... 1793 beobachteten horizontalen Sonnenhalbmessern findet Hr. \textsc{von Lindenau} $961^{\prime\prime}21$, so wie aus \textsc{Bradley}'s Beobachtungen von 1755... 1760, $961^{\prime\prime}86$. Die nahe Uebereinstimmung dieser Messungen aus so verschiedenen Zeiten bestätigt die Unveränderlichkeit der Grösse des Sonnenkörpers; hingegen von der successiven Abnahme in dem langen Zeitraume der \textsc{Maskelyne}'schen Beobachtungen findet Hr. \textsc{von Lindenau} den Grund in der veränderten Beschaffenheit der Gesichtskraft des Beobachters, wo bei zunehmenden Jahren die Irradiation kleiner geworden zu sein scheint. Hr. \textsc{von Lindenau} erklärt dies selbst nur für eine weiterer Untersuchung nicht unwerthe Vermuthung.

Der ansehnliche Unterschied zwischen den horizontalen und verticalen Halbmessern findet sich auch in den neuern Beobachtungen wieder. Folgendes sind die Resultate der Berechnungen des Hrn. \textsc{von Lindenau} hierüber:

\begin{center}\small\setlength{\tabcolsep}{3pt} \begin{tabular}{l|c|c||l|c|c} & \begin{tabular}{c}Verticalhalb-\\messer\end{tabular} & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} & & \begin{tabular}{c}Verticalhalb-\\messer\end{tabular} & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} \\ \hline 1787 & $962^{\prime\prime}42$ & 72 & 1793 & $963^{\prime\prime}22$ & 49 \\ 1788 & $962.44$ & 102 & 1794 & $963.13$ & 72 \\ 1789 & $963.10$ & 91 & 1795 & $963.22$ & 60 \\ 1790 & $963.03$ & 66 & 1796 & $962.40$ & 61 \\ 1791 & $963.10$ & 57 & 1797 & $962.25$ & 50 \\ 1792 & $963.30$ & 48 & 1798 & $962.10$ & 53 \\ \end{tabular} \end{center}

Das arithmetische Mittel aus allen ist $962^{\prime\prime}82$, also um $2^{\prime\prime}96$ grösser, als das Mittel aus den horizontalen Halbmessern. Aus den Beobachtungen von 1765... 1786 folgte dieser Unterschied $2^{\prime\prime}80$. Aus 71 \textsc{Piazzi}'schen Beobachtungen findet Hr. \textsc{von Lindenau} den mittlern verticalen Halbmesser $963^{\prime\prime}01$, und den horizontalen um $1^{\prime\prime}80$ kleiner. Auch Beobachtungen von \textsc{Bouvard} gaben Hrn. \textsc{von Lindenau} eine ähnliche Differenz.

Sehr auffallend ist diese Uebereinstimmung der Resultate aus den Beobachtungen von drei verschiedenen Beobachtern allerdings. Wenn indess eine länglich-ellipsoidische Gestalt des Sonnenkörpers aus andern überwiegenden Gründen nicht wol für zulässig gehalten werden kann, so möchte man eher geneigt sein, den Grund jenes Unterschiedes anderswo, und vielleicht am füglichsten in der Beobachtungsmanier, zu suchen, in so fern man gewöhnlich bei Messung der Zenithdistanzen den Sonnenrand mit dem Horizontalfaden \emph{von aussen} in Berührung bringt, und daher die Zenithdistanz des obern Sonnenrandes um die halbe Fadendicke zu klein, die des untern um dieselbe Grösse zu gross finden muss; daher denn die auf diese Art bestimmten Sonnendurchmesser um die ganze Fadendicke zu gross ausfallen müssen.
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{532}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{CONNAISSANCE DES TEMS.}}%
\makebox[10mm][r]{\textbf{527}}\par\nobreak\medskip
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 153. Seite 1526..1528. 1810 September 24.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Connaissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1811, \emph{publiée par le bureau des longitudes.} 1809. Octav. Paris.

Wir übergehen den Kalender, dessen Einrichtung unverändert geblieben ist, um nur den Inhalt der Zusätze anzuzeigen. Drei Viertel davon machen die astronomischen, auf der kaiserl. Sternwarte zu Paris in den Jahren 1807 und 1808 angestellten, Beobachtungen aus, deren Wichtigkeit wir hier nicht erst zu rühmen brauchen. Ausser der Sonne, dem Monde und den vornehmsten Fixsternen wurden die sämmtlichen ältern Planeten sehr fleissig beobachtet; von den neuen finden sich im Jahre 1807 auch zahlreiche Beobachtungen, besonders von der Vesta und Ceres: die Pallas wurde verschiedene Male beobachtet, Juno gar nicht. Im Jahre 1808 finden wir von den neuen Planeten blos Vesta und Juno beobachtet, letztere nur Ein Mal. Auffallend sind uns in diesem Beobachtungs-Journale die zuweilen Statt findenden sehr beträchtlichen Ungleichheiten im Gange der Pendeluhr, denen man durch öfteres Verrücken der Linse abzuhelfen suchte. An der parallatischen Maschine wurden die Vesta und der grosse Comet von 1807 beobachtet; von letzterem theilt \textsc{Bouvard} seine Elemente mit. Hierauf folgt ein Aufsatz von \textsc{Laplace} über die Abnahme der Schiefe der Ekliptik, nach alten Beobachtungen. Besonders interessant ist hier die Erörterung einiger alten Chinesischen Beobachtungen, wovon die älteste 1100 Jahre vor unserer Zeitrechnung gemacht ist, und welche alle eben so, wie die Griechischen, Arabischen und Persischen Bestimmungen, mit der von \textsc{Laplace} aus der Theorie bestimmten Abnahme so gut zusammentreffen, als sich nur immer erwarten lässt. Ein anderer Aufsatz von \textsc{Laplace} betrifft die Rotation des Saturnringes, worüber bekanntlich \textsc{Schröter}'s Beobachtungen ein von den \textsc{Herschel}'schen ganz verschiedenes und mit der Theorie unvereinbares Resultat gegeben haben. \textsc{Laplace} erklärt die erstern, nach welchen auf dem Ringe Ungleichheiten zu sein schienen, die ihren Platz nicht änderten, durch die sinnreiche Hypothese, dass der Ring eigentlich aus vielen concentrischen, aber in verschiedenen Ebenen liegenden, Ringen bestehe, die allerdings solche Ungleichheiten zeigen konnten. So lange die Ebenen der einzelnen Ringe ihre Lage nicht merklich änderten, würden diese Ungleichheiten freilich, wenn sie gleich rotirten, unverändert erscheinen; nur bleibt hierbei noch unerklärt, warum beide Ansen nicht einerlei Anblick darboten. Man darf hoffen, dass die künftige Wiederholung dieser delicaten Beobachtungen hierüber Aufschluss geben wird. — Eine hierauf folgende Abhandlung von \textsc{Delambre} über die Breiten- und Zeitbestimmung aus den beobachteten Höhen zweier bekannter Sterne, ist hauptsächlich zu einem Commentar über ein auch in unsern Blättern angezeigtes Programm von \textsc{Gauss} (s. Gött. gel. Anz. 1808 S. 1945 [S. 37 d. B.]) bestimmt, obwohl \textsc{Delambre} diese kleine Schrift nur aus dem in der Monatlichen Correspondenz befindlichen Auszuge gekannt zu haben scheint, und daher den Zweck derselben nicht ganz richtig beurtheilt. Auch die in der Monatl. Correspondenz von \textsc{Mollweide} mitgetheilte Auflösung desselben Problems führt \textsc{Delambre} an und rühmt an ihr, obwohl er sie aus andern Rücksichten der trigonometrischen nachsetzt, die Leichtigkeit, womit bei derselben von den beiden Wurzeln der Gleichung die rechte ausgewählt werden könne. Diesem Urtheil können wir nicht beipflichten: denn das von \textsc{Mollweide} angeführte Kriterium ist zwar einfach, aber unstatthaft, und der Aufgabe fremd. — Berechnung der Beobachtungen der Sonnenfinsterniss vom 16. Juni 1806 zu Utrecht, Mailand, München und Lilienthal von \textsc{van Beek Calkoen}. — \textsc{Burckhardt} über die verschiedenen, von den Astronomen in Anwendung gebrachten, Arten, die Sonne zu beobachten. — Von demselben Astronomen noch drei kleine Aufsätze über die Cometen von 1701 und 1772, und über das rostförmige Pen-\par
\clearpage
\SourceLeaf{533}
\noindent\makebox[10mm][l]{\textbf{528}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent del. — Von Werken, welche in die Astronomie einschlagen, ist diesmal blos die Reise von \textsc{d'Entrecasteaux} angezeigt. — Ein Auszug aus dem auf der Sternwarte von \textsc{Bouvard} im Jahre 1807 geführten meteorologischen Journal macht den Beschluss.

\par\bigskip
\hypertarget{native-533lower}{}\label{native-533lower}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 179. Seite 1777..1782. 1810 November 10.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Versuch einer genauen Darstellung des Progressionsverhältnisses der Planeten- und Trabantenabstände von ihren Centralkörpern.} Von \textsc{Ferdinand Knitlmayer}, Hauptmann in der kaiserl. königl. Oesterreichischen Armee. 1808. 48 Seiten in Octav. Brünn.

Der glückliche Erfolg, womit auf dem Wege der Erfahrung oder des Versuchens verschiedene Wahrheiten und Verhältnisse in der Astronomie gleichsam errathen worden sind, die sich nachher vollkommen bestätigt und zu wichtigen und grossen Folgerungen geführt haben, ist für viele Personen eine Aufmunterung gewesen, zwischen mancherlei in unserm Sonnensystem vorkommenden Zahlverhältnissen auf gut Glück Vergleichungen anzustellen und einen Zusammenhang zwischen ihnen zu suchen. Es gehören hieher hauptsächlich die mittlern Abstände der Planeten von der Sonne. In so fern die Planeten als einzelne schon gebildete Körper betrachtet werden, sind allerdings die Entfernungen derselben von dem Centralkörper sowohl, als alle übrigen Bestimmungsstücke ihrer Bahnen, als ganz von einander unabhängig und willkührlich anzusehen, und man hat durchaus keinen Grund, Relationen zwischen ihnen vorauszusetzen. Nimmt man indess an, dass unser Sonnensystem mechanischen Ursachen seine ursprüngliche Bildung verdanke, so liesse sich freilich die Möglichkeit denken, dass es zwischen Elementen der einzelnen Planeten und etwa ihren Massen und Dichtigkeiten Verhältnisse geben könnte, und falls man dergleichen wirklich entschieden wahrnähme, liesse sich vielleicht daraus mit Glück auf eine erste Entstehungsart unsers Planetensystems zurückschliessen, über welche wir eigentlich gar nichts haben, als vage, unzulässige Hypothesen. Inzwischen haben alle Bemühungen dieser Art, womit manche Liebhaber der Astronomie sich gequält haben, zu gar Nichts geführt, und schwerlich wird irgend ein mathematischer Astronom darin mehr, als eine verzeihliche, aber unfruchtbare Spielerei erkennen.

In Deutschland hat man eine Zeit lang viel Gewicht auf ein vermeintes Gesetz gelegt, in welches man die Planetenabstände zwingen wollte, indem man sie als Aggregate einer Constante und der Glieder einer geometrischen Progression betrachtete, die von Planet zu Planet auf das Doppelte steige. Inzwischen erhielt man dadurch keine Uebereinstimmung, sondern nur eine rohe Näherung; den Merkur musste man von der Reihe ganz absondern, da sein Abstand sich nicht jenem Aggregate, sondern der Constante selbst näherte, und für den Platz zwischen Mars und Jupiter haben sich sogar vier Prätendenten gefunden, von denen der am spätesten bekannt gewordene, der aber bei weitem der glänzendste, und wahrscheinlich der grösste von allen ist, die Vesta, gerade am beträchtlichsten von der Progression abweicht.

Die vorliegende kleine Schrift hat zur Absicht, ein anderes Gesetz aufzustellen, nach welchem die Planetenabstände sich nicht näherungsweise, sondern genau richten sollen. Hr. \textsc{Knitlmayer} geht von einer geometrischen Progression aus und nimmt an, dass die wirklichen mittlern Abstände der einzelnen Planeten sich von den Gliedern dieser Progression desto mehr entfernen, je grösser die Massen und je grösser der Unterschied der Dichtigkeit von der Dichtigkeit der Sonne sind, so dass die mittlern Abstände der verschiedenen Planeten durch die Formel
\par
\clearpage
\SourceLeaf{534}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{KNITLMAYER PLANETENABSTÄNDE.}}%
\makebox[10mm][r]{\textbf{529}}\par\nobreak\medskip

\[ a \,.\, 2^n + b\,m + c\,(D - \mathrm{1}) \]
dargestellt werden sollen, wo $m$ die Masse jedes Planeten; $D$ seine Dichtigkeit, die der Sonne als Einheit angenommen; $a$, $b$, $c$ constante Coëfficienten, und $n$ für Merkur 1, für Venus 2, für die Erde 3, für den Mars 4, für die neuen Planeten 5, für Jupiter 6, Saturn 7, Uranus 8 bedeuten.

Zur Prüfung einer solchen, an und für sich doch auf Nichts a priori gegründeten, sondern, um es mit dem rechten Worte zu bezeichnen, aus der Luft gegriffenen, Hypothese, sollte man denken, müssten die Werthe der Constanten $a$, $b$, $c$ aus den mittlern Entfernungen dreier Planeten, bei welchen Masse und Dichtigkeit am besten bekannt sind, also der Erde, des Jupiter und des Saturn, durch Elimination bestimmt, und dann die Formel an Planeten, wo Masse und Dichtigkeit leidlich genau bekannt sind, geprüft werden; also bei der Venus und dem Uranus; wobei man denn doch, weil wir von der Venus und vom Uranus die Dichtigkeit eigentlich nur obenhin kennen, immer noch sich hüten müsste, auf eine etwaige Uebereinstimmung zu viel Gewicht zu legen. Allein der Verfasser ist weit entfernt, auf eine solche Weise zu Werke zu gehen. Vielmehr nimmt er sofort $a = \mathrm{0{,}075}$ an, ohne dass dazu weiter ein Grund abgesehen werden kann, als weil man dieselbe geocentrische Progression bei der oben erwähnten Hypothese zum Grunde gelegt hatte. Die Coëfficienten $b$ und $c$ sind von ihm aus den mittlern Distanzen der Erde und des Jupiter bestimmt, und zwar, wenn wir die von ihm gebrauchte, grösstentheils sehr confuse, Darstellungsform in die unsrige übersetzen, so, dass $b = \mathrm{427{,}435}$, $c = \mathrm{0{,}135143}$ (die Masse der Sonne $= \mathrm{1}$ gesetzt). Bei den Planeten Venus, Mars, Saturn und Uranus nimmt er dann die Massen so an, wie \textsc{Wurm} und \textsc{Laplace} sie angegeben haben, und berechnet daraus nach seiner hypothetischen Formel die Dichtigkeiten, und daraus, in Verbindung mit den Massen, den körperlichen Inhalt und den scheinbaren Halbmesser in der Distanz 1. Dass diese, so wie sie vom Verf. berechnet sind, mit den beobachteten ziemlich nahe zusammenstimmen, sieht er als einen Beweis von der Richtigkeit seiner Hypothese an, und dann wird es ihm nicht schwer, bei dem Merkur und den vier neuen Planeten die an sich unbekannten Massen und Dichtigkeiten aus den von \textsc{Schröter} bestimmten scheinbaren Durchmessern abzuleiten. Beim ersten Anblick könnte jene angebliche Uebereinstimmung vielleicht für Manchen etwas Blendendes haben. Wir wollen daher nur die Art anführen, wie der Verf. bei seinen Rechnungen zu Werke geht. Bei der Vesta, dem Saturn und dem Uranus findet sich, nach der obigen Formel, für $D - \mathrm{1}$ ein negativer Werth $= -p$, daher der Verf. diese Planeten für weniger dicht erklärt, als die Sonne: allein anstatt nun die Dichtigkeit $= \mathrm{1} - p$ zu setzen, rechnet er so, als ob sie $= -\dfrac{1}{1+p}$ wäre. Nach dieser Probe von des Verf. mathematischen Kenntnissen wird man uns alle weitere Bemerkungen wohl erlassen.

Der Verf. wendet hierauf seine Hypothese auch auf die Trabantensysteme der Hauptplaneten an, und zwar, wenn wir nicht seinem eignen, zum Theil unverständlichen und widersprechenden, Vortrage folgen, sondern seine eigentliche Idee aus den wirklichen Anwendungen, die er davon gibt, aufklären, auf folgende Art. Er nimmt an, die mittlern Abstände der einzelnen zu Einem Hauptplaneten gehörenden Trabanten müssen gleichfalls durch die Formel
\[ \mathrm{0{,}075} \,.\, 2^n + \mathrm{427{,}435}\, m + \mathrm{0{,}135143}\,(D - \mathrm{1}) \]
dargestellt werden (wo $m$ die Masse, $D$ die Dichtigkeit, $n$ die Ordnungszahl jedes Trabanten bedeutet), nur müsse dann nicht, wie oben, die mittlere Distanz der Erde von der Sonne als Längeneinheit angenommen werden, sondern bei jedem Planeten eine andere, und zwar nach des Verf. Vorschrift $\dfrac{A\BareRoot[3]{M}}{B}$, wo $A$ den mittlern Abstand des Merkur, $B$ den des vom Trabanten begleiteten Hauptplaneten von der Sonne, $M$ des letztern Masse bedeutet (die Masse der Sonne immer $= \mathrm{1}$ gesetzt). Der Verf. scheint diesen Werth der Längeneinheit so gewählt zu haben, dass daraus eine leidliche Uebereinstim-\par
\vfill
\noindent{\small VI.}\hfill{\small 108}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{535}
\noindent\makebox[10mm][l]{\textbf{530}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent mung bei dem Trabanten der Erde erhalten wird. Allein da derselbe weiter keinen theoretischen Grund hat, und die Trabanten der andern Planeten, wo uns eine Kenntniss ihrer Dichtigkeit ganz abgeht, zu einer Prüfung der Hypothese nicht gebraucht werden können, so können wir in der ganzen Anwendung der Hypothese auf die Trabantensysteme nichts weiter, als ein leeres Spiel mit Zahlen, erkennen.

\par\bigskip
\hypertarget{native-535lower}{}\label{native-535lower}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 26. Seite 250..256. 1811 Februar 16.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Untersuchungen über die scheinbare und wahre Bahn des im Jahre \textup{1807} erschienenen grossen Cometen, von} F. W. \textsc{Bessel}, Professor der Astronomie in Königsberg. Bei \textsc{Friedr. Nicolovius}. Königsberg. 82 Seiten in Quart.

Der Comet von 1807, glänzender, als seit vielen Jahren einer sichtbar gewesen war, galt bekanntlich für eines der merkwürdigsten himmlischen Phänomene; noch interessanter aber war er den Astronomen wegen seiner langen Sichtbarkeit, welche die Beobachter gleichsam wetteifernd zu einer recht vollständigen und scharfen Bestimmung seiner scheinbaren Bewegung benutzten. Auch die Berechnung seiner parabolischen Bahn beschäftigte mehrere Astronomen: Niemand hat indessen auf die Untersuchung der Theorie dieses Cometen so viele Sorgfalt verwandt, als der Verfasser der vorliegenden Schrift, welcher bekanntlich sich auch schon um verschiedene ältere Cometen, besonders den von 1769, sehr verdient gemacht hatte. Ein grosser Theil der Untersuchungen des Verfassers über den Cometen von 1807 war schon durch die Monatliche Crrespondenz und das Astronomische Jahrbuch bekannt gemacht; gegenwärtige Schrift hat zum Zwecke, alles dieses im Zusammenhange, und zugleich die spätern Arbeiten vorzutragen, wodurch er die letzte Hand an die Bestimmung der Theorie dieses Cometen legte. Diese Schrift gibt einen neuen Beweis sowohl von dem jetzigen Zustande der Beobachtungskunst, als von der Kraft des Calculs, wenn eine so geschickte Hand ihn leitet.

Der \emph{erste Abschnitt} beschäftigt sich mit der scheinbaren Bahn des Cometen am Himmel. Es war nicht Hrn. \textsc{Bessels} Absicht, alle Beobachtungen des Cometen zu sammeln, sondern nur so viele mit Sorgfalt angestellte zu vereinigen, als zu einer hinreichenden Darstellung der scheinbaren Bewegung des Cometen während seiner ganzen Sichtbarkeit vom 22. September 1807 bis 27. März 1808 erforderlich waren. Er theilt daher zuvörderst seine eigenen, in Lilienthal mit dem Kreismicrometer gemachten, Beobachtungen mit, die bei der gewissenhaften Sorgfalt und der hierin ausgezeichneten Geschicklichkeit des Verfassers ein besonderes Vertrauen verdienen. Verschiedene bei dieser Gelegenheit mitgetheilte Vorsichtsregeln und Bemerkungen über diese Gattung von Beobachtungen werden vielen Lesern sehr willkommen sein. Den Durchmesser des Gesichtsfeldes bestimmte \textsc{Bessel} durch solche Sternpaare, deren Declinationen genau bekannt und beinahe um jenen Durchmesser verschieden sind. Dieses Verfahren ist sehr zu empfehlen, und man kann dann, wie Bessel thut, den Durchmesser des Feldes durch eine einfache Reihe darstellen. Sobald indessen jener den Declinations-Unterschied der Sterne um mehr als eine Minute übertrifft, gebraucht doch Rec. lieber die Formeln \[
\frac{a^{\prime}-a}{2d}=\mathrm{tang}\,\varphi,\qquad \frac{a^{\prime}+a}{2d}=\mathrm{tang}\,\psi,\qquad \frac{d}{\cos\varphi\cos\psi}=D
\] wo $a$, $a^{\prime}$ die beiden Chorden, $d$ den Declinations-Unterschied der Sterne, $D$ den Durchmesser des Gesichtsfeldes bedeutet. \textsc{Bessel}'s eigene Beobachtungen gehen vom 4. October 1807 bis zum 24. Februar\par
\clearpage
\SourceLeaf{536}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{BESSEL. COMETENBAHN.}}%
\makebox[10mm][r]{\textbf{531}}\par\nobreak\medskip
\noindent 1808, und es ist bei ihrer Mittheilung die sehr lobensverthe Manier gebraucht, so viel von ihrem Detail beizufügen, dass man sie künftig bei genauerer Kenntniss der verglichenen und grössten Theils aus der Histoire céleste entlehnten Sterne einer neuen Reduction unterwerfen kann. Hierauf folgen die Beobachtungen des Dr. \textsc{Olbers} in Bremen, die vom 8. October 1807 bis zum 14. Februar 1808 gehen; \textsc{Thulis} Beobachtungen in Marseille vom 22. September bis 2. October; \textsc{Wisniewsky}'s Beobachtungen in Petersburg vom 18. bis 27. März, jene sowohl als diese, vom Verfasser neu reducirt, und endlich, um die im Februar 1808 noch zurückgebliebene Lücke auszufüllen, \textsc{Orianis} Beobachtungen in Mailand vom 13. zum 28. Februar.

Der \emph{zweite Abschnitt} ist der Bestimmung der wahren Bahn des Cometen gewidmet, und zerfällt wieder in drei Abtheilungen. Die \emph{erste Abtheilung} gibt parabolische und rein elliptische Elemente des Cometen. Die ersten parabolischen Elemente berechnete der Verfasser schon am 23. October; die Fortsetzung der Beobachtungen erlaubte am 6. November schon eine Verbesserung derselben, und im März 1808 berechnete er ein drittes System von parabolischen Elementen, die sich an die ersten und letzten ihm damals bekannten Beobachtungen, und an die Rectascensionen der mittleren, möglichst genau anschlossen. Bei den mittleren Declinationen aber blieb noch ein Unterschied von Einer Minute zurück, der sich zwar unter die fünf übrigen Stücke noch sehr würde haben vertheilen lassen, aber doch zu gross geblieben sein würde, um nicht daraus auf das Vorhandensein einer merklichen Abweichung von der Parabel schliessen zu müssen. \textsc{Bessel} liess demnach die parabolische Hypothese fahren und bestimmte, unabhängig von derselben, ein viertes System von Elementen, die eine Ellipse von 1953 Jahren Umlaufszeit ergeben, und deren Vergleichung mit allen Lilienthalschen und Bremischen Beobachtungen nirgends andere Unterschiede bemerken liessen, als so unregelmässig laufende, dass sie nur den Fehlern der einzelnen Beobachtungen zur Last gelegt werden konnten. Bald nachher zeigten doch die ersten Marseiller Beobachtungen, dass jene Elemente die Rectascensionen etwas zu gross gaben, wodurch er zur Berechnung eines fünften Systems von Elementen veranlasst wurde: die Umlaufszeit wurde dadurch auf 1483 Jahre vermindert. Diese Elemente stellten alle Beobachtungen, 91 an der Zahl, so gut dar, dass sich nirgends mehr mit Sicherheit ein entschiedener Unterschied angeben liess, und so war hierdurch die Bahn so genau bestimmt, als es durch rein elliptische Elemente möglich war.

Indessen war es zu erwarten, dass die Berücksichtigung der Störungen, welche der Comet während seiner Sichtbarkeit von den Planeten unsers Sonnensystems erleiden musste, eine um so beträchtlichere Modification dieser Resultate hervorbringen würde, weil die Umlaufszeit so stark von dem kleinen Unterschiede der Excentricität von der Einheit abhängt, und eine auch an sich kleine Aenderung dieses Unterschiedes die Umlaufszeit enorm ändern kann. Es war daher eine interessante Arbeit, diese Störungen gehörig mit in Rechnung zu nehmen, weil sich sonst über die Grenzen, innerhalb welcher man die Umlaufszeit einschliessen dürfe, durchaus gar nicht urtheilen liess. Auf diesen Zweck beziehen sich die beiden folgenden Abtheilungen. In der \emph{zweiten Abtheilung} nemlich entwickelt der Verfasser im Allgemeinen die Methode, die Störungen des Cometen zu berechnen. Bekanntlich ist es hierbei am zweckmässigsten, die Bahn des Cometen als eine veränderliche Ellipse zu behandeln, die täglichen Aenderungen der einzelnen Bestimmungsstücke durch die störenden Kräfte numerisch zu berechnen, und das Collect derselben durch mechanische Quadraturen zu bestimmen. Die Formeln für die augenblickliche Aenderung der Elemente einer elliptischen Bahn durch störende Kräfte sind zwar bereits von mehreren Geometern entwickelt: indess wird man die neue Entwickelung, die \textsc{Bessel} in dieser Abtheilung mit grosser analytischer Eleganz gibt, um so mehr mit Vergnügen lesen, da bei einer Ellipse von so grosser Excentricität zum Theil eine Abänderung nöthig war. Statt der Epoche der mittlern Länge oder Anomalie wurde nemlich die Durchgangszeit durch das Perihelium gewählt, und der sich leicht erge-\par
\clearpage
\SourceLeaf{537}
\noindent\makebox[10mm][l]{\textbf{532}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent bende Ausdruck für die augenblickliche Störung derselben, welcher durch obigen Umstand zur Rechnung nicht gut angewandt werden konnte, bedurfte erst einer besondern Umformung.

In der \emph{dritten Abtheilung} macht endlich der Verfasser die Anwendung dieser Methode auf den Cometen von 1807, indem er zuerst die Summe der störenden Kräfte für sieben gleich weit von einander abliegende Zeitpunkte vom 22.\ September 1807 bis 20.\ März 1808 berechnet. Er sagt nicht ausdrücklich, ob er alle, oder wie viele der Planeten er dabei berücksichtigt habe; Rec.\ hätte gewünscht, den Betrag jedes einzelnen Planeten dabei besonders erwähnt zu finden, da eine Uebersicht dieses Verhältnisses nicht uninteressant gewesen wäre. Hierauf berechnet er für jene sieben Zeitpunkte den Betrag der täglichen Aenderung der einzelnen sechs Elemente. Indem er nun sein zuletzt gefundenes System von Elementen als für den 22.\ September 1807 gültig ansah, berechnete er, nach vorgängiger mechanischer Integration der augenblicklichen Aenderungen derselben, ihre Werthe für sechs verschiedene Zeitmomente vom 28.\ September 1807 bis 23.\ März 1808, für welche er zugleich die geocentrischen Oerter jedesmal aus allen benachbarten beobachteten mit grösster Sorgfalt bestimmt hatte. Die Vergleichung dieser Oerter mit der Rechnung nach jenen veränderlichen Elementen, nebst den numerisch entwickelten Differentialverhältnissen zwischen den einzelnen Elementen und den berechneten geocentrischen Längen und Breiten, gab ihm sodann 12 linearische Gleichungen zwischen den noch zu bestimmenden Correctionen der Elemente, woraus die Werthe dieser Correctionen, mit gebührender Rücksicht auf den comparativen Werth der einzelnen Positionen, nach der Methode der kleinsten Quadrate abgeleitet wurden. So fanden sich endlich die Definitiv-Elemente für den 22.\ September, wovon wir hier nur die halbe grosse Axe $= 143{,}195$, und die Umlaufszeit $= 1713\tfrac{1}{2}$ Jahre, anführen. Diese Umlaufszeit wird indessen durch die fortwirkenden Störungen immerfort abgeändert, so dass sich, wenn auch übrigens dieses Resultat vollkommene Zuverlässigkeit hätte, doch noch ohne eine endlos weitläuftige Rechnung die Zeit der wirklichen Wiederkehr nicht würde angeben lassen. Nach einem Ueberschlage der Störungen durch den Jupiter in den Jahren 1808..1815, wogegen die Störungen durch die andern Planeten unmerklich werden, findet \textsc{Bessel} schon eine Verkürzung der Umlaufszeit von 170 Jahren.

Zum Schluss stellt der Verfasser noch eine Untersuchung über den Grad der Genauigkeit, welchen man diesen Resultaten beilegen darf. Wenn man bei den drei ersten Normalörtern am 28.\ September, 22.\ October und 11.\ November einen Fehler von $5^{\prime\prime}$ bei der Länge und Breite bei den Oertern vom 8.\ December und 21.\ Februar einen doppelt, und bei dem Orte vom 23.\ März einen vier Mal so grossen voraussetzt, so könnte bei der ungünstigsten Combination derselben die Umlaufszeit auf 2157 Jahre vermehrt, oder auf 1404 Jahre vermindert werden; eine solche Combination ist aber nur möglich, allein höchst unwahrscheinlich. Auch ist, da \textsc{Bessel} so zahlreiche Beobachtungen mit solcher Sorgfalt zur Bestimmung der Normalörter benutzte, kaum zu fürchten, dass noch grössere Fehler bei denselben, als die eben angenommenen, zurückgeblieben sein sollten. Und so ist man wohl befugt, zu hoffen, dass die vorhin bestimmte Umlaufszeit auf hundert Jahre genau sein, und der Comet ungefähr im vierunddreissigsten Jahrhundert unserer Zeitrechnung wiederkehren werde. Dankbar werden sich dann unsere späten Nachkommen an \textsc{Bessel}'s Arbeit erinnern.

Diese letztern Betrachtungen führen nun zugleich auf eine leichte Art zu der vollkommenen Ueberzeugung, dass der Comet \emph{gewiss} eine Ellipse, und keine Parabel oder Hyperbel beschreibt; um eine nicht elliptische Bahn für möglich zu halten, müsste man \emph{wenigstens} siebenfach grössere Fehler bei den Normalörtern zulassen, und dies kann man ohne Bedenken geradezu für unmöglich erklären. So gehört also (bei der jetzigen Vollkommenheit der \emph{practischen Astronomie}) der Comet von 1807 zu den wenigen, von denen wir mit Gewissheit behaupten können, dass, wenn nicht andere Kräfte als die, welche wir kennen, auf sie einwirken, sie dereinst gewiss wiederkehren werden.

\clearpage
\SourceLeaf{538}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{SEYFFER SUPER LONGITUDINE GEOGRAPHICA.}}%
\makebox[10mm][r]{\textbf{533}}\par\nobreak\medskip
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 21. Seite 305..306. 1811 Februar 23.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Darstellung des Weltsystems. Ein Leitfaden für den Unterricht in der Astronomie auf Schulen. Abgefasst und zur Erleichterung des eigenen weitern Studiums der Sternwissenschaft, mit den nöthigsten literärischen Anmerkungen und Nachweisungen versehen von} G. L. \textsc{Schulze}, Prediger in Polenz und Ammelshayn bei Leipzig. Mit 4 Kupfertafeln. 1811. 390 Seiten in Octav. Leipzig, Baumgärtner.

Wenn gleich die tieferen Kenntnisse der Astronomie ihrer Natur nach nur das Eigenthum weniger Eingeweihten sein können, so enthält doch diese Wissenschaft einen solchen Reichthum jedem gebildeten Menschen zugänglicher und höchst interessanter Wahrheiten, dass jeder darin für das ganze Leben eine Quelle mannigfaltiger Genüsse und erhebender Ansichten finden kann, und es stets dankbar erkennen muss, wenn er früh Gelegenheit gehabt hat, sich die Wege dazu bahnen zu lassen. Ein zweckmässiger Unterricht darin für das jugendliche Alter ist daher in dieser Hinsicht etwas sehr Schätzbares, und es ist nicht zu bezweifeln, dass durch eine allgemeinere Verbreitung desselben, als bisher bei uns üblich gewesen ist, selbst manches Talent geweckt und zur künftigen weitern Ausbildung angereizt werden könne. Das vorliegende Lehrbuch hat, unsers Erachtens, eine zu dieser Absicht sehr zweckmässige Einrichtung. Es hält eine glückliche Mittelstrasse zwischen den beiden Klippen, woran man sonst so leicht scheitert, der zu abstracten abschreckenden Trockenheit und der seichten Oberflächlichkeit, die nur das Halbwissen befördert und den Aufflug des eigenen Nachdenkens lähmt. Ein besonderes Lob verdient die Nachweisung der vorzüglichsten astronomischen Schriften bei allen abgehandelten einzelnen Materien, wo Jeder, der weitere Belehrung sucht, seine Wissbegierde befriedigen kann. Bei einem Werke dieser Art mehr ins Einzelne zu gehen, verstattet der Zweck unserer Blätter nicht: aber gestehen müssen wir, dass es uns eine erfreuliche Erscheinung gewesen ist, bei einem Manne, dessen Berufsgeschäfte von ganz anderer Art sind, so gründliche Kenntnisse der Astronomie und eine so vertraute Bekanntschaft mit den besten astronomischen Schriften anzutreffen.

\par\bigskip
\hypertarget{native-538Seyffer}{}\label{native-538Seyffer}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 78. Seite 773..775. 1811 Mai 18.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Super longitudine geographica speculae astronomicae regiae, quae Monachii est, ex triginta septem defectionibus Solis observatis et ad calculos revocatis nunc primum definita a} \textsc{Carolo Felice Seyffer}. 1810. 104 Seiten in Quart. München.

{\rightskip=0pt plus 1em Nicht aus 37 Sonnenfinsternissen, wie man aus dem Titel schliessen sollte, sondern aus der zu München gemachten Beobachtung Einer Sonnenfinsterniss (vom 16. Juni 1806), verglichen mit 36 Beobachtungen an andern Orten, leitet Hr. \textsc{Seyffer} in dieser Abhandlung, die aus den Denkschriften der königl. Baierischen Academie der Wissenschaften besonders abgedruckt ist, die Länge von München ab. Die verglichenen Orte sind: \emph{Rom} (zwei Beobachtungen), \emph{Padua, Mailand, Madrid, Aranjues, Pampelona, Rinderhook, Fort Orange} (beide in den vereinigten Staaten von Nordamerika), \emph{Amsterdam, Utrecht,}\par
\vfill
\noindent{\small VI.}\hfill{\small 109}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{539}
\noindent\makebox[10mm][l]{\textbf{534}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent \emph{Zürich, Ochsenhausen, Leipzig, Breslau, Ofen, Cracau, Erlau} (in Ungarn), \emph{Schweidnitz, Hamburg, Luck} (in Polen), \emph{Bourg en Bresse}, Insel \emph{Leon} (bei Cadiz), \emph{Montauban, Toulouse, Paris, Prag, Lilienthal, Reikevich} (auf Island), \emph{Göttingen, Neapel, Brünn. Berlin, Regensburg, Cremsmünster.} In so fern es nur die Längenbestimmung von München galt, wäre es freilich nicht nöthig gewesen, so viele Orte in Rechnung zu nehmen: als ein Beitrag zur Bestimmung der Längen dieser Orte selbst ist indess diese Arbeit, von welcher Hr. \textsc{Seyffer} das ganze Detail aller Rechnungen hat abdrucken lassen, schätzbar.\par}

Nachdem Hr. \textsc{Seyffer} aus denjenigen Beobachtungen, die vollständig waren, die Correctionen der Mondsbreite, der Horizontal-Parallaxe und der Summe der Halbmesser discutirt hat, findet er die Länge von München im Mittel aus 15 Vergleichungen $37^{\mathrm m}5^{\mathrm s}6$ östlich von Paris. In dem neuesten Bande der Connoissance des tems, wo München unter den Oertern mit aufgeführt wird, deren Längen Hr. \textsc{Burckhardt} von neuem discutirt hat, ist sie $37^{\mathrm m}0^{\mathrm s}$ angesetzt.

\par\bigskip
\hypertarget{native-539Nouet}{}\label{native-539Nouet}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 79. Seite 780..781. 1811 Mai 18.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Description de l'Egypte. Tome premier à Paris de l'imprimerie impériale} 1809. \raisebox{-0.3ex}{,}\emph{Mémoire premier. Observations astronomiques faites en Egypte pendant les années} VI. VII \emph{et} VIII (1798. 1799. 1800) \emph{par} M. \textsc{Nouet} \emph{astronome de la commission des sciences et arts d'Egypte.}

Die Instrumente, deren sich \textsc{Nouet} bediente, waren ein Multiplicationskreis von 25 Centimeter Durchmesser mit Decimaleintheilung (weiter hin wird auch ein Quadrant von 35 Centimeter Halbmesser erwähnt), eine Seeuhr von \textsc{Louis Berthoud} und ein achromatisches Fernrohr von \textsc{Dollond}, mit 63 Millimeter Oeffnung. In Kairo erhielt er von \textsc{Beauchamp}, welchen er daselbst traf, noch einen zweiten Chronometer. In das Detail der Beobachtungen, deren Ausbeute die Bestimmung der Breiten und Längen von 36 verschiedenen Punkten ist, weiter einzugehen, erlaubt der Raum und die Absicht unserer Blätter nicht; wir begnügen uns, nur Einiges davon auszuheben. Die südlichsten Punkte sind die Insel \emph{Philä} oberhalb der Catarracten des Nils, in $24^{\circ}\,1^{\prime}\,34^{\prime\prime}$ Breite, und \emph{Syene} in $24^{\circ}\,5^{\prime}\,23^{\prime\prime}$ Breite. Von letzterem Orte kennt man die Sage, dass zur Zeit der Sommer-Sonnenwende ein Brunnen bis auf den Grund erleuchtet worden sei. \textsc{Nouet} berechnet nach \textsc{Laplace}'s Formel den Zeitpunkt, wo die Schiefe der Ekliptik jener Breite gleich gewesen ist, auf 3430 Jahre vor unserer Zeitrechnung, und glaubt deshalb jener Sage ein so hohes Alter beilegen zu müssen. Allein dieser Schluss scheint doch nicht begründet genug, da ein solches Phänomen noch Statt finden konnte, wenn auch der \emph{Mittelpunkt} der Sonne dem Zenith in geringer Entfernung südlich vorbeiging. Die Längenbestimmungen sind grösstentheils chronometrisch; doch hat \textsc{Nouet} auch Gelegenheit gehabt, vier Ocultationen zu beobachten, nemlich die Bedeckung der Venus 1798 December 13 zu Ssalehhiyeh, die Bedeckung von $\delta$ im Scorpion 1799 April 21 zu Kairo, die Bedeckung der Venus 1799 November 23 ebendaselbst, und die Bedeckung von $\alpha$ im Scorpion 1800 Juli 28 zu Alexandrien; überdies noch zu Kairo eine beträchtliche Anzahl Verfinsterungen von Jupiterstrabanten. Die Abweichung der Magnetnadel zu Alexandrien im Mittel aus 26 Beobachtungen, deren Datum aber nicht beigefügt ist. fand sich $13^{\circ}\,6^{\prime}$ N.\,W., und die Neigung im Mittel aus 12 Beobachtungen $47^{\circ}\,30^{\prime}$ Nordl.

\clearpage
\SourceLeaf{540}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{PASQUICH. ASTRONOMIA SPHAERICA.}}%
\makebox[10mm][r]{\textbf{535}}\par\nobreak\medskip
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 144. Seite 1433..1436. 1811 September 9.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

{\rightskip=0pt plus 1em \emph{Epitome elementorum astronomiae sphaerico-calculatoriae auctore} \textsc{Joanne Pasquich}, directore observatorii astronomici regiae universitatis hungaricae. \emph{Pars prima. Elementa {\addfontfeatures{LetterSpace=10}theoretica} astronomiae sphaerico-calculatoriae. Pars secunda, Elementa {\addfontfeatures{LetterSpace=10}practica} astronomiae sphaerico-calculatoriae.} 1811. 160 und 166 Seiten in Quart. Wien, Schaumann u. Comp.\par}

Der Verf. erklärt in der Vorrede, dass diese Schrift bei Gelegenheit von astronomischen, auf der Ofener Universität gehaltenen, Vorlesungen entstanden, dass sie nicht für geübte Astronomen, sondern nur für erste Anfänger bestimmt sei, die dadurch nicht sowohl eine vollständige Anleitung zu allen mannigfaltigen astronomischen Vorrichtungen erhalten, als vielmehr nur zu dem dort bisher zu sehr vernachlässigten Studium dieser Wissenschaft angelockt und aufgemuntert werden sollen, um demnächst einen weiter gehenden Unterricht zu empfangen, und dass man hiermit die sonst auffallende Dürftigkeit des Buches zu entschuldigen habe. Es gereicht dem Verf. zur Ehre, dass er diesen Zweck nicht durch ein oberflächliches Abschöpfen unterhaltender Resultate zu erreichen sucht (wodurch das ernste Studium nicht gefördert wird), sondern von einer gründlichen Vorbereitung in den Anfangsgründen ausgeht. Der erste, theoretische, Theil enthält in fünf Abschnitten folgende Lehren. Der \emph{erste} Abschnitt unter dem Titel: Grundbegriff und Grundgesetze der täglichen Bewegung der Gestirne und der jährlichen Bewegung der Sonne, zerfällt in vier Kapitel, welche die ersten Grundbegriffe von der Sphäre und den darauf gezogenen Kreisen, so wie die trigonometrischen Formeln zur Bestimmung der relativen Lage der Gestirne gegen jene Kreise, darlegen. Der gleichfalls in vier Kapitel zerfallende \emph{zweite} Abschnitt beschäftigt sich mit den verschiedenen Arten von Zeit und dem darauf sich beziehenden Gebrauch der geraden Aufsteigungen, so wie mit den Unterschieden der Meridiane. Bei der sonst überall herrschenden Gründlichkeit des Vortrags könnte man doch wünschen, dass hier bei einem oder andern Punkte noch etwas tiefer eingedrungen wäre. So ist z. B. der Begriff von mittlerer Sonnenzeit als \emph{Zeitdauer} zwar ganz klar, aber der Begriff mittlere Sonnenzeit als \emph{Zeitpunkt} bleibt noch schwankend, da man nicht sieht, von wo aus man die mittlere Bewegung der Sonne mit der wahren zugleich auslaufend annehmen soll. Der \emph{dritte} Abschnitt handelt in drei Kapiteln von den Beziehungen zwischen der Bewegung der Sonne in der Ekliptik und ihren Rectascensionen, Declinationen und Positionswinkeln; von den Höhen, Stundenwinkeln und Azimuthen der Gestirne. Im \emph{vierten} Abschnitte wird in vier Kapiteln von der Gestalt und Grösse der Erde, von der Parallaxe und von der astronomischen Strahlenbrechung gehandelt. Im \emph{fünften} Abschnitte lehrt der Verf., in fünf Kapiteln, die ersten Gründe der elliptischen Bewegung der Planeten und der davon abhängenden Erscheinungen, die Wirkungen der Präcession, Nutation und Aberration, womit der theoretische Theil beendigt wird. Man sieht aus dieser Inhaltsanzeige, dass die Absicht des Verf. mehr dahin gegangen ist, ein Repertorium brauchbarer Rechnungsformeln zu geben, als eine Ordnung des Vortrags zu wählen, wodurch man zu einer belehrenden und befriedigenden Einsicht in die Art, wie die Wahrheiten der Astronomie gefunden sind oder gefunden werden könnten, ohne mündliche Nachhülfe gelangen könnte, welcher also Vieles überlassen bleiben muss.

Der \emph{zweite Theil} des Werks ist keinesweges als ein vollständiges Handbuch der rechnenden Astronomie anzusehen, sondern beschränkt sich nur auf solche practische Vorschriften, deren etwa der beobachtende Astronom am häufigsten bedarf. Er enthält drei Abschnitte. Im \emph{ersten} wird die Einrichtung astronomischer Tafeln im Allgemeinen, und der Sonnentafeln besonders, der Gebrauch der astronomi-\par
\clearpage
\SourceLeaf{541}
\noindent\makebox[10mm][l]{\textbf{536}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent schen Ephemeriden, der Fixsternverzeichnisse und die Berechnung der Nutation und Aberration practisch erläutert. Im \emph{zweiten} Abschnitte wird die Vergleichung der verschiedenen astronomischen Zeiten unter einander und die Zeitbestimmungen durch beobachtete Culminationen und correspondirende Höhen gelehrt. Im \emph{dritten} Abschnitt werden vornehmlich der Gebrauch beobachteter Circummeridianhöhen zu Breitenbestimmungen gezeigt, und die Art, wie die Stellungen der Himmelskörper aus den Beobachtungen abzuleiten sind, beschrieben.

Zu obigem Werke gehört noch: Appendix ad Joannis Pasquich epitomen elementorum practicorum astronomiae sphaerico-calculatoriae, complectens tabulas auxiliares. Viennae apud Schaumburg et Soc. 1811. 42 Seiten in Quart. Diese Tafeln sind: Die \textsc{Delambre}'schen Sonnentafeln, abgekürzt; die allgemeine Tafel für die Mittagsverbesserung nach der gewöhnlichen Einrichtung; eine Hülfstafel zur Reduction ausser dem Meridian gemessener Zenithdistanzen; eine andere Hülfstafel zur Reduction der Zenithdistanzen des Polarsterns; eine Tafel zur Bestimmung der Präcession in gerader Aufsteigung und Abweichung; Tafeln für die Refraction, Aberration und Nutation; der neueste \textsc{Piazzi}'sche Catalog von 121 Fundamentalsternen. Rec. hätte gewünscht, dass einigen dieser Tafeln, deren Einrichtung für sich nicht verständlich ist (wie den Tafeln für die Reduction der Zenithdistanzen), die Erklärung beigefügt wäre, da vielleicht Mancher sich die Tafeln ohne die Epitome anschaffen möchte.

\par\bigskip
\hypertarget{native-541-lower}{}\label{native-541-lower}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 192 u. 193. Seite 1913..1916. 1811 December 2.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Die Sternwarte zu Mannheim, beschrieben von ihrem Curator, dem Staats- und Kabinetsrath} \textsc{Klüber}. Mit einer Abbildung der Sternwarte in Steindruck. 1811. klein Folio 62 Seiten. In Commission bei \textsc{Gottlieb Braun}. Mannheim und Heidelberg.

{\rightskip=0pt plus 1em
Die Mannheimer Sternwarte ist gegenwärtig unstreitig von allen in Deutschland am reichsten mit Instrumenten versehen; Jeder, dem die Astronomie werth ist, nimmt ein lebhaftes, warmes Interesse an ihr, und es kann daher eine ausführliche Erzählung von ihrer Entstehung, ihrem Fortgange und ihrem gegenwärtigen Zustande nicht anders als willkommen sein. Doppelt erfreulich ist der Bericht aus der Feder des Curators der Sternwarte, dem der Ruhm und das Beste des Instituts so sehr am Herzen liegt, und der davon bereits so thätige Beweise gegeben hat.\par}

Der Grund zu dem durchaus massiven Gebäude wurde im Jahre 1772 unter dem Churfürsten von der Pfalz, \textsc{Carl Theodor}, nach dem Plane des bekannten Astonomen P. \textsc{Mayer} gelegt, und, den Bau vollkommen dauerhaft und schön auszuführen, wurden keine Kosten gespart; sie beliefen sich über 70000 Gulden. Man wird sich darüber nicht wundern, wenn man die ansehnliche Höhe des Gebäudes, 111 Fuss, erwägt, die damals für nothwendig gehalten wurden, aber freilich bei der gegenwärtigen Beobachtungsart als ein wesentlicher Fehler in der Anlage betrachtet werden muss, da sie das Beobachten eben so sehr erschwert, als der Zuverlässigkeit desselben schadet. Die Sternwarte wurde mit Instrumenten von den besten Engl. Künstlern versehen. Ein vortrefflicher achtfussiger Mauerquadrant von \textsc{Bird} wurde schon 1775 aufgestellt; im Jahre 1778 erhielt die Sternwarte einen zwölffussigen Zenith-Sector von \textsc{Sisson} und einen \textsc{Arnold}'schen Regulator. Späterhin lieferte \textsc{Ramsden} (für $145\tfrac{1}{2}$ Guineen) das sechsfussige Mittagsfernrohr. Ein dreifussiger Multiplicationskreis von \textsc{Reichenbach} in München wurde erwartet, und ist gegenwärtig, Privatnachrichten zufolge, bereits wirklich angekommen. Der erste Astronom, \textsc{Christian Mayer}, starb 1783 (sein durch Specialtafeln für Aberration und Nutation be-\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\noindent\SourceLeaf{542}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNOISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 537}}\par\nobreak\medskip
\noindent kannter Gehülfe, \textsc{Joh. Metzger}, starb 1780); vom Jahre 1784 bis 1786 stand der Sternwarte \textsc{Carl König}, in den Jahren 1786 und 1787 \textsc{Joh. Nepomuk Fischer} vor, dessen designirter Nachfolger, \textsc{Peter Ungeschick}, vor Antritt der Stelle starb; endlich seit 1788 ist \textsc{Roger Barry} (eine Zeit lang gemeinschaftlich mit \textsc{Henry}) Astronom der Sternwarte. Der Krieg war den Arbeiten sehr ungünstig, und zu Ende des Jahrs 1794 mussten alle Instrumente abgenommen und in Kisten eingepackt werden, worin sie 6 Jahre blieben Mehrere Male wurde die Sternwarte sogar bei dem Bombardement Mannheims von Haubitzen getroffen, ohne doch wesentlich beschädigt zu werden, und der Astronom sah sich persönlichen Misshandlungen und Verfolgungen ausgesetzt, denen er sich nur durch die Flucht entziehen konnte. Nach dem Lüneviller Frieden, wo Mannheim an das Haus Baden fiel, wurden zwar mehrere wissenschaftliche und Kunstsammlungen von Mannheim nach München gebracht, allein die kostbaren astronomischen Instrumente wurden jener Stadt erhalten und 1801 wieder aufgestellt. Erst später wurden die nothwendigsten Kosten zur Bestreitung der Unterhaltung der Sternwarte und zur Besoldung des Astronomen angewiesen.

Im Jahre 1808 wurde die Sternwarte der nähern Fürsorge des Staatsraths \textsc{Klüber} übergeben, der alles that, ihr wieder aufzuhelfen. Die erforderlichen Kosten zur Unterhaltung, Verschönerung und Möblirung des Gebäudes, um auch gelegentlich fremden Astronomen zum Aufenthalt dienen zu können, ferner für Beleuchtung, Heizung, für Correspondenz, für eine Bibliothek und andere kleine Bedürfnisse wurden bewilligt: ein schöner Obelisk zur Mire méridienne wurde auf der Nordseite aufgeführt, und ein zweiter wird auf der Südseite gegenwärtig errichtet. Zum Druck des grossen Stern-Catalogs, an welchem \textsc{Barry} seit vielen Jahren arbeitet, hat die Regierung die Kosten angewiesen, ein Multiplicationskreis von \textsc{Reichenbach} ist, wie bereits oben bemerkt wurde, erst neulich angeschafft, und dem Astronomen selbst wurde eine ansehnliche Gehaltserhöhung zu Theil, und ihm zugleich ein besoldeter Aufwärter beigegeben, so wie man jetzt auf einen Adjuncten für den Astronomen bedacht ist.

Gewiss verdient die Badensche Regierung und der würdige Curator der Sternwarte wegen dieser freigebigen Unterstützung einer schönen, der praktischen Astronomie gewidmeten, Anstalt den Dank aller Freunde dieser Wissenschaft, und man darf mit Recht von einer thätigen und einsichtsvollen Benutzung derselben reiche Früchte hoffen.

Der übrige Theil der vorliegenden Schrift gibt noch eine Uebersicht über die bisherigen Ortsbestimmungen der Sternwarte, deren Länge von Paris auf $24^{\mathrm m}31^{\mathrm s}8$, so wie die Breite auf $49^{\circ}\,29^{\prime}\,16^{\prime\prime}$ festgesetzt wird; ein Verzeichniss der sämmtlichen vorhandenen Instrumente; biographische Nachrichten von den bisherigen Astronomen der Sternwarte, und ein vollständiges Verzeichniss ihrer Schriften.

\par\bigskip
\hypertarget{native-542-lower}{}\label{native-542-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 199. Seite 1978..1987. 1811 December 14.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour l'an} 1812, \emph{publiée par le bureau des longitudes. Juillet} 181c. Paris bei \textsc{Courcier}. 415 Seiten gr. Octav.

Die Tafel für die Längen und Breiten der vornehmsten Oerter der Erde hat bei diesem Jahrgange erhebliche Verbesserungen erhalten; es sind, besonders aus \textsc{Monteiro}'s Ephemeriden von Coimbra und aus den \textsc{Oltmanns}'schen Untersuchungen über die Geographie des neuen Continents über hundert neue Artikel hinzu gekommen, so dass die Anzahl aller jetzt nahe an 1500 beträgt. Auch hat Hr. \textsc{Burckhardt} die Längen von 50 Sternwarten oder sonst durch astronomische Beobachtungen merkwürdi-\par
\GaussVIGathering{VI.}{110}
\clearpage
\noindent\SourceLeaf{543}%
\makebox[12mm][l]{{\large\bfseries 538}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent ger Punkte in Europa von neuem mit Sorgfalt discutirt; ob indess die Worte il a comparé et calculé de nouveau \emph{toutes} les observations tant anciennes que modernes ganz buchstäblich zu verstehen sind, lassen wir dahin gestellt sein; auf alle Fälle wäre zu wünschen, dass Hr. \textsc{Burckhardt} die Details dieser nützlichen Arbeit umständlicher bekannt machte. \textsc{Bouvard}'s Beobachtungen auf der kaiserl. Sternwarte im Jahre 1809 machen diesmal beinahe die Hälfte der \emph{Additions} aus. Man weiss, wie schätzbar die Sonnen-, Monds-, Planeten- und Sternbeobachtungen sind; wir haben in diesem Jahrgange mit Vergnügen eine Anzahl beobachteter Durchgänge des Polarsterns durch den Meridian bemerkt, nur Schade, dass es immer blos untere Culminationen sind, wobei der vielfache Nutzen, welchen zahlreiche Beobachtungen des Polarsterns, \emph{in beiden Culminationen zugleich}, leisten können, freilich wegfällt. Für Ceres und Pallas, um die Zeit ihrer Opposition, finden sich ziemlich viele Beobachtungen. Eben so zahlreiche Verfinsterungen von Jupiterstrabanten, aber nur drei unvollständig beobachtete Sternbedeckungen, nemlich der Austritt von $\gamma$ Scorpii den 28. Mai $12^{\mathrm u}\,3^{\mathrm m}\,53^{\mathrm s}$ Mittlere Zeit, Austritt von $2\delta$ Tauri den 28. Sept. $9^{\mathrm u}\,43^{\mathrm m}\,0^{\mathrm s}$, Eintritt von $1\delta$ Tauri den 25. Octob. $18^{\mathrm u}\,17^{\mathrm m}\,15^{\mathrm s}2$. --- Leichtes Mittel, Oerter des Mondes näherungsweise zu berechnen, von J. C. \textsc{Burckhardt}. Hr. B. braucht dazu die bekannte Chaldäische Periode von 18 Jahren oder 223 Lunationen, nach deren Verlauf die Argumente der Mondsungleichheiten wieder nahe die vorigen Werthe erhalten, und berechnet die Aenderungen der Länge und Breite, wovon die beträchtlichsten in fünf Tafeln gebracht sind. Aus einer Ephemeride des Mondslaufes für ein gegebenes Jahr kann man so mit sehr weniger Mühe und mit ziemlicher Genauigkeit eine ähnliche Ephemeride für ein um Eine Periode späteres Jahr berechnen. Wir wünschten, dass Hr. \textsc{Burckhardt} zugleich die Aenderung der Horizontalparallaxen auf eine ähnliche Art behandelt hätte. --- Ueber ein neues Mittel die Pendeluhren zu vervollkommnen, von eben demselben. Um den Rost an den Zapfen der Räder zu verhüten, schlägt Hr. \textsc{Burckhardt} vor, sie im Feuer zu vergolden und dann von neuem zu härten. Die wirkliche Ausführung dieses Vorschlags wird am besten lehren können, ob man dabei gewinnt. --- Tafeln für die Aberration, Nutation und Präcession der 36 \textsc{Maskelyne}'schen Fundamentalsterne, von demselben. Mit der Aberration ist zugleich die Solarnutation vereinigt. --- Ueber die Depression des Quecksilbers in den Barometerröhren vermöge der Capillarität, von \textsc{Laplace}. Nach \textsc{Laplace}'s Theorie bewirkt nicht die Capillar-Action des Glases, sondern die einer auch beim sorgfältigen Auskochen des Quecksilbers noch an der Glasfläche zurückbleibenden äusserst feinen Haut von Feuchtigkeit die convexe Oberfläche des Quecksilbers, und damit die Depression desselben in der Röhre. Die Bestimmung der Gestalt der Oberfläche, von welcher die Relation zwischen der Weite der Röhre und der Depression des Quecksilbers abhängt, hat \textsc{Laplace} durch eine mühsame, auf mechanische Quadratur gegründete, Integration der in dem Supplemente zur Mécanique céleste aufgestellten Grundgleichung bestimmt (wobei, nach unserer Meinung, eine etwas weiter getriebene Entwickelung in Reihen vielleicht noch einige Erleichterung verstattet haben würde), und so für den practischen Gebrauch eine hier mitgetheilte Tafel berechnet; wir wünschten, dass die bei dieser Berechnung sich ergebende Höhe des convexen Theils des Quecksilbers auch mit beigefügt wäre. --- Ueber die (in der Monatl. Correspondenz Septemberheft 1808) vom \textsc{Gauss} gegebene Auflösung einer Aufgabe der sphärischen Astronomie, wo aus drei gleichen Höhen bekannter Sterne zugleich die Polhöhe des Orts, der Stand der Uhr und der Fehler des Instruments bestimmt werden, von \textsc{Delambre}. Die Behandlung der Aufgabe, welche Hr. \textsc{Delambre} hier aufstellt, ist im \emph{Wesentlichen} von der von \textsc{Gauss} gegebenen nicht verschieden, hat aber, nach unserer Meinung, an Einfachheit und Concinnität verloren. Hr. \textsc{Delambre} hat das ganze Beispiel einer Beobachtung, womit \textsc{Gauss} damals die Berechnung erläuterte, wieder mit vieler Weitläuftigkeit durchgerechnet; wenn er aber dem von \textsc{Gauss} gefundenen Resultate über den Einfluss der Beobachtungsfehler auf die Genauigkeit der Breitenbestimmung\par
\clearpage
\noindent\SourceLeaf{544}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNOISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 539}}\par\nobreak\medskip
\noindent \[ \mathrm{d}\varphi = 3{,}8077\Delta - 0{,}2884\Delta^{\prime} + 3{,}5193\Delta^{\prime\prime} \] die Bemerkung beifügt: Cette dernière formule prouve que dans la pratique la méthode n'aurait qu'une exactitude assez bornée: so lässt sich dies unpassende Urtheil nicht anders erklären, als dass er, kaum begreiflicher Weise, übersehen hat, dass $\Delta$, $\Delta^{\prime}$, $\Delta^{\prime\prime}$ in Zeitsecunden, und $\mathrm{d}\varphi$ in Bogensecunden ausgedrückt sind. Eben so zeigt der Zusatz, dans une nuit, où l'on pourroit observer trois étoiles à la même hauteur, on verroit très probablement passer au méridien quelque étoile connue qui donneroit la latitude avec moins de peine et plus de précision, et l'heure de la pendule par une simple hauteur, dass Hr. \textsc{Delambre} abermals vergessen hat, dass diese Methode für alle Fälle bestimmt ist, wo man sich auf sein Instrument in Ansehung der absoluten Höhen nicht verlassen kann, und was die \emph{Genauigkeit} betrifft, so ist die Bemerkung ohne allen Grund. --- Es folgt dann noch Einiges über das bekannte, aber in der Ausübung so gut wie ganz unbrauchbare, Problem, aus drei Höhen Eines Sterns zugleich dessen Declinationen, Stundenwinkel und die Polhöhe zu bestimmen. Hr. \textsc{Delambre} kömmt hierauf noch einmal auf die kleine Abhandlung von \textsc{Gauss} zurück, worin die Beobachtung zweier Höhen zweier bekannter Sterne zur Zeit- und Breitenbestimmung vorgeschlagen war, und wovon er in dem vorhergehenden Bande der Connaissance des tems gesprochen hatte. Wir finden in dem, was er darüber und über den Vorzug der Synthese vor der Analyse sagt, einen neuen Beweis unsers bei Anzeige jenes Bandes der Connoissance des tems geäusserten Urtheils, dass Hr. \textsc{Delambre} den Zweck jener Schrift ganz unrichtig aufgefasst habe. Dieser an seinem Orte ganz deutlich ausgesprochene Zweck war, eine \emph{Combination} von Beobachtungen zur Bestimmung der Polhöhe zu empfehlen, die dazu unter manchen Umständen sehr brauchbar ist, und, so viel der Verfasser wusste und bis diese Stunde weiss, dazu in der Allgemeinheit noch nicht vorgeschlagen war, daher er sie eine \emph{neue} Methode nannte. Die \emph{Berechnung} solcher Beobachtungen gründet sich dann, wie \textsc{Gauss} damals gleichfalls zeigte, auf ein Problem, dessen geometrische Auflösung seit \textsc{Tycho}'s Zeiten bekannt ist; wenn daher der Verf., nachdem er diese mit wenig Worten vollständig angedeutet hatte, noch zwei Seiten verwandte, zu zeigen, dass sich dieselbe Auflösung kurz und elegant auch auf rein analytischem Wege finden lasse, so geschah dies nur, weil er glaubte, dass Freunden der Analyse eine solche sich gerade nicht von selbst darbietende und einige Kunst erfordernde Entwickelung angenehm sein könnte, ohne sich träumen zu lassen, dass Jemand dies so auslegen könnte, als ob damit alle geometrische Behandlung, deren Werth bekannt und entschieden genug ist, verdrängt werden sollte. Hrn. \textsc{Delambre}'s Bemerkungen über die gegenseitigen Vorzüge des analytischen und geometrischen Verfahrens vor einander, sind daher, wenn auch meistens völlig gegründet, doch durchaus nicht an ihrem Platze. --- Ueber die verschiedenen, von den Astronomen angewandten, Mittel, die Sonnenfinsternisse zu beobachten, von \textsc{Delambre}. Es wird hier eine merkwürdige Stelle aus \textsc{Appians} Astronomicum Caesareum, gedruckt 1540, angeführt, worin zuerst gefärbte Gläser zu Sonnenbeobachtungen vorgeschlagen werden, obwohl Hr. \textsc{Delambre} aus triftigen Gründen es wahrscheinlich findet, dass \textsc{Appian} seinen Vorschlag selbst auszuführen nicht versucht habe. --- Hierauf folgt ein weitläuftiger, 50 Seiten füllender, Auszug aus Gauss \emph{Theoria motus corporum coelestium}. Hr. \textsc{Delambre} hat den grössten Theil der darin enthaltenen Formeln, meist ohne die Beweise, excerpirt, die numerischen erläuternden Beispiele, obwohl mit geringerer Präcision, als in dem Werke selbst, wieder durchgerechnet, und dies mit hin und wieder eingestreueten Anmerkungen hier abdrucken lassen. So empfehlenswerth eine solche Art, dergleichen Werke zu studiren, ist, so wenig scheinen doch solche Excerpte sich zum Abdruck zu qualificiren. Von den Anmerkungen können wir, wegen des beschränkten Raums, hier nur einige berühren. Die Methode, die Berechnung der geocentrischen Oerter der Planeten durch rechtwinklichte Coordinaten sogleich auf den Aequator zu beziehen, hat Hr. \textsc{Delambre} auf \emph{Ein} Beispiel angewandt, und dabei den Vorzug jenes\par
\clearpage
\noindent\SourceLeaf{545}%
\makebox[12mm][l]{{\large\bfseries 540}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Verfahrens vor dem gewöhnlichen nicht recht einsehen können. Allein das ist ganz gegen den Geist jener Methode, die blos für die Fälle bestimmt ist, wo \emph{viele} geocentrische Oerter berechnet werden sollen. Hätte Hr. \textsc{Delambre}, anstatt Eines Planetenortes, ein Dutzend nach jener Methode berechnet, so würde er dasselbe gefunden haben, was schon so manche andere Rechner fanden, dass man dabei nicht halb so viele Zeit und Mühe nöthig hat, als bei dem gewöhnlichen Verfahren. Die vier Formeln der sphärischen Trigonometrie, wovon in der Theoria motus so vielfacher Gebrauch gemacht ist, hat Hr. \textsc{Delambre} seinerseits auch gefunden, allein ihren Vorzug vor dem gewöhnlichen Verfahren nicht erkannt. Sollen z.\,B. aus zwei Seiten und dem eingeschlossenen Winkel eines sphärischen Dreiecks alle übrigen Stücke bestimmt werden, so hat man nach den neuen Formeln an sechs verschiedenen Stellen der Sinustafeln zusammen 12 Logarithmen aufzusuchen, und dann hat man zugleich eine Controlle der Rechnung und allemal scharfe, nie zweideutige, Resultate; dagegen muss man bei dem gewöhnlichen, von Hrn. \textsc{Delambre} vorgezogenen, Verfahren, wenn man gleichfalls eine Controlle der Rechnung haben will, zusammen 13 Logarithmen an 11 verschiedenen Stellen der Tafel aufsuchen, und erhält dann die dritte Seite durch ihren Sinus, also, wenn sie nahe am rechten Winkel fällt, nicht scharf, ja vielleicht sogar zweideutig, ohne dass sie es im Problem selbst ist. Der Vorzug der neuen Formeln ist daher ganz entschieden, und erheblich genug, wenn man viele dergleichen Operationen zu machen hat, und es ist daher zu verwundern, wie Hr. \textsc{Delambre} ihn hat übersehen können. Einer Berichtigung bedarf der Ausdruck, dessen sich Hr. \textsc{Delambre} S.\,357 in Betreff der zweiten \textsc{Gauss}ischen Auflösung des Problems, aus zwei Abständen eines Planeten von der Sonne, dem eingeschlossenen Winkel und der Zwischenzeit die Elemente zu bestimmen, bedient, dass sie \emph{sehr lange} Entwickelungen erfordere, die der Verfasser nicht gegeben habe, und zum Theil auf ihm eigenthümliche Theorien, die er noch nicht bekannt gemacht habe, gegründet sei. Man sollte hiernach glauben, dass jene Auflösung einer der wichtigsten Aufgaben des ganzen Werks so vorgetragen sei, dass Leser, die nicht vorzüglich geübt sind, gar nicht damit fertig werden, und selbst Kenner doch keine ganz vollständige Einsicht in dieselben erhalten können. Beides ist aber unrichtig. Rec. weiss aus vielfachen Beispielen, dass bei den unbedeutenden, kleinen Entwickelungen, die, wenn man nicht ein durch widerliche Weitläuftigkeit ungeniessbares Buch schreiben will, immer dem Leser überlassen bleiben müssen, selbst Anfänger nirgends Anstoss gefunden haben, und mit den dem Verfasser eigenthümlichen Theorien, deren Entwickelung, hier nicht an ihrem Platze, er sich auf eine andere Gelegenheit vorbehalten musste, hängt in dieser Auflösung nichts zusammen, als die Rechnungsvortheile, die er selbst angewandt hat, um die Hülfstafel zu construiren, und die hierbei durchaus nicht wesentlich sind. Bei der Hauptgleichung in der grossen Aufgabe, die Bahn aus drei geocentrischen Oertern zu bestimmen, hatte \textsc{Gauss} die indirecte Auflösung als vorzüglich bequem empfohlen, aber über die Art, wie dieselbe auszuführen sei, nichts weiter hinzu gefügt, weil theils die dabei anzuwendenden Kunstgriffe an sich bekannt genug sind, theils die in der Theoria gegebene Auflösung des \textsc{Kepler}'schen Problems dabei gewisser Massen als Muster dienen kann. Die Art indess, wie Hr. \textsc{Delambre} die numerische indirecte Auflösung der Hauptgleichung in dem von ihm im grössten Detail wieder durchgerechneten Beispiele angreift, und die, obwohl er selbst sie noch für bequem genug hält, doch mehr als drei Mal zu lang ist, da man mit zwei Versuchen weiter reichen kann, als Hr. \textsc{Delambre} mit sieben, zeigt, dass es doch nicht unzweckmässig sein würde, wenn der Verfasser gelegentlich an einem schicklichen Orte auf die in der indirecten Auflösung anzuwendenden kleinen Kunstgriffe nochmals aufmerksam machte. --- Nach der langen Anzeige der Theoria, bei welcher Hr. \textsc{Delambre} sich nur auf das erste Buch, und den ersten Abschnitt des zweiten, beschränkt hat, folgen noch: Neue Bemerkungen über die Parallaxenrechnung und über die Formeln der Herren \textsc{Olbers} und \textsc{Littrow}, von \textsc{Delambre}, worin derselbe von neuem erklärt, dass er solche Auflösungen von Aufgaben, die sich auf die\par
\clearpage
\noindent\SourceLeaf{546}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries HARDING.\enspace HIMMELS ATLAS.\par}%
\makebox[12mm][r]{{\large\bfseries 541}}\par\nobreak\medskip
\noindent Beziehung der Lage der Punkte im Raume auf drei rechtwinklichte Coordinaten gründen, und wobei die Entwickelungen rein analytisch geschehen, immer für weniger einfach hält, als solche, wobei blos die sphärische Trigonometrie angewandt wird: ein sehr einseitiges Urtheil, mit welchem wenige Mathematiker übereinstimmen werden. Eine Formel, worin die Längenparallaxe durch eine Reihe dargestellt wird, die nach den Sinus der Vielfache des Abstandes des Mondes vom Nonagesimus fortläuft, hatte \textsc{Olbers} dem Hrn. \textsc{Rohde} zugeschrieben; Hr. \textsc{Delambre} reclamirt sie hier als seine Erfindung, die er schon in der Connoissance des tems für 1793 bekannt gemacht habe. Allein eigentlich gehört sie \textsc{Lagrange} zu, der sie schon, noch etwas allgemeiner gefasst, in den Nouveaux Mémoires de l'académie de Berlin a. 1776 p. 231 bekannt gemacht hatte. --- Mittel, um eine Uhr die Sternzeit und mittlere Zeit zeigen zu lassen, von \textsc{Burckhardt}, gründet sich auf das genäherte Verhältniss beider Zeiten, wie 51.79 zu 49.82, welches in einem ganzen Jahre nur 4 Secunden fehlt. Von \emph{demselben}, über den zweiten Cometen von 1737, nach Beobachtungen in China, die in der Monatl. Corresp. bekannt gemacht worden sind. --- Die meteorologischen Beobachtungen auf der Pariser kaiserl. Sternwarte im Jahre 1808, und das Verzeichniss der Mitglieder des Längenbüreau, machen, wie gewöhnlich, den Beschluss dieses Bandes.

\par\bigskip
\hypertarget{native-546-middle}{}\label{native-546-middle}
\begin{center}
\parbox{.86\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 102. Seite 1009..1010. 1812 Juni 27.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Decouverte de l'orbite de la terre du point central de l'orbite du soleil, leur situation et leur forme; de la section du zodiaque, par le plan de l'équateur, et du mouvement concordant des deux globes. Avec figures. Par Mr.} \textsc{C. J. E. H. d'Aguila}, \emph{ancien élève du génie.} 1806. 432 Seiten in Octav. Paris. \emph{De l'imprimerie de Délance.}

Auf Verlangen holen wir hier eine kurze Anzeige dieses zwar schon vor 6 Jahren erschienenen, uns aber erst seit kurzem bekannt gewordenen, Buches nach. Wir haben hier einen neuen Anti-Copernicaner, der die Sonne jährlich einen Kreis um die Erde beschreiben und die Planeten sich um jene bewegen lässt (wiewol von diesen nur beiläufig und mit wenigen Worten die Rede ist). Der Erde hingegen ertheilt er ausser der Rotationsbewegung noch eine jährliche gleichförmige Bewegung in einem excentrischen Kreise in der Ebene des Aequators, und dieses Kreises Halbmesser setzt er $\frac{1}{59}$ von dem Halbmesser der jährlichen Sonnenbahn. Diese wichtige Entdeckung, welche der Verf. selbst unbegreiflich nennt und einer unmittelbaren Inspiration zuschreibt, daher er sie auch Gott selbst dedicirt, soll das neunzehnte Jahrhundert verherrlichen, und die Secten von \textsc{Copernicus}, \textsc{Kepler} und \textsc{Newton}, auf welche der Verf. mit tiefer Verachtung herabsieht, vernichten. Dies mag genug sein, um das Buch neugierigen Lesern, wenn auch nur als eine psychologische Merkwürdigkeit, zu empfehlen.

\par\bigskip
\hypertarget{native-546-lower}{}\label{native-546-lower}
\begin{center}
\parbox{.86\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 158. Seite 1569..1571. 1812 October 3.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

Die beiden ersten, in den Jahren 1809 und 1810 erschienenen, Lieferungen des grossen Himmelsatlasses unsers Hrn. Prof. \textsc{Harding} sind zu ihrer Zeit in unsern Blättern angezeigt; wir holen jetzt die Anzeige der dritten, im Jahre 1811 ausgegebenen, Lieferung nach, und verbinden damit zugleich die\par
\GaussVIGathering{VI.}{111}
\clearpage
\noindent\SourceLeaf{547}%
\makebox[12mm][l]{{\large\bfseries 542}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Anzeige der vierten, welche so eben erschienen ist. Da wir über den Plan und das Eigenthümliche dieser Arbeit bereits bei der ersten Lieferung ausführlich berichtet haben, so brauchen wir hier nur zu versichern, dass die folgenden Lieferungen ganz in demselben Geiste und mit derselben Sorgfalt ausgearbeitet sind, und an Reichhaltigkeit und Nettigkeit des Stichs die erste Lieferung zum Theil noch übertreffen.

Die \emph{dritte} Lieferung besteht aus den Blättern VII, XVI, XVII und XVIII. Das Blatt Nr. VII erstreckt sich in gerader Aufsteigung von $239^{\circ}$ bis $281^{\circ}$, in der Abweichung von $2^{\circ}$ nordlich bis $32^{\circ}$ südlich, und enthält also Stücke von den Sternbildern Scorpion Schütze, Ophiuchus, Schlange und Sobieskisches Schild. Das Blatt Nr. XVI hat in der geraden Aufsteigung dieselbe Ausdehnung, wie Nr. VII, und geht in der Declination von $1^{\circ}$ südlich bis $33^{\circ}$nordlich; es enthält, ausser dem grössten Theile des Hercules, Stücke von der Schlange, dem Ophiuchus, dem Poniatovsky'schen Stier und der Leyer. Das ausgezeichnet reichhaltige Blatt Nr. XVII, zu welchem Hr. \textsc{von Lindenau} eine beträchtliche Anzahl Sternbestimmungen dem Verfasser geliefert hat, schliesst sich an das vorige, mit welchem es gleiche Ausdehnung nach der Declination hat, an, und geht bis $321^{\circ}$ gerader Aufsteigung. Es enthält, ausser dem ganzen Delphin, dem Pfeil und dem Fuchs mit der Gans, den grössten Theil des Füllen und des Adlers und Antinous, so wie Stücke vom Poniatovsky'schen Stier, der Schlange, dem Hercules, der Leyer, dem Schwan, Pegasus und Wassermann. Auf gleiche Weise schliesst sich wiederum das Blatt Nr. XVIII an das vorige und geht bis zur geraden Aufsteigung $1^{\circ}$. Wir finden darauf beinahe den ganzen Pegasus, nebst Stücken vom Schwan, Füllen, Wassermann, den Fischen und der Andromeda.

Die \emph{vierte Lieferung} gibt uns lauter südliche Zonen, wozu der Verf. bei seinem Aufenthalte auf der Mannheimer Sternwarte viele ergänzende Sterne selbst beobachtet hat, und besteht aus den Blättern XI, XII, XIII und XIV. Diese Blätter gehen alle von $1^{\circ}$ nordlich bis $33^{\circ}$ südlich, und schliessen sich so an einander, dass sie die Zone von $39^{\circ}$ bis $201^{\circ}$ in der geraden Aufsteigung umfassen. Wir haben also darauf, theilweise oder ganz, den Wallfisch, die Georgsharfe, das Laboratorium, den Eridanus, den Brandenburgischen Scepter, die Bildhauerwerkstatt, den Orion, Hasen, die Taube, den grossen Hund, das Schiff Argo, das Einhorn, die Buchdruckerwerkstatt, den Compass, die Luftpumpe, Hydra, den Sextanten, Löwen, die Jungfrau, den Becher, Raben und Centaur. Wir bemerken nur noch, dass von jetzt an die \textsc{Vandenhoeck}'sche Buchhandlung den Verschliess der Karten übernommen hat.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-547-lower}{}\label{native-547-lower}
\begin{center}
\parbox{.9\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 190. Seite 1889..1891. 1812 November 28.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Methodi proiectionis orthographicae usum ad calculos parallacticos facilitandos explicavit, simulque eclipsin solarem die VII. Sept. \textup{1820} apparituram hoc modo tractatam mappaque geographica illustratam tamquam exemplum proposuit} \textsc{Chr. Lud. Gerling}. 46 Seiten in Quart. Göttingen. Gedruckt bei \textsc{I. C. Baier}.

Zur Bestimmung der Umstände der Erscheinungen einer Sternbedeckung oder Sonnenfinsterniss für alle Punkte der Erde, wo dieselbe sichtbar ist, bedienen sich bekanntlich die Astronomen der orthographischen Projection auf eine Ebene, auf welcher die gerade Linie vom Mittelpunkte des bedeckten oder verfinsterten Gestirns senkrecht ist. Dies Verfahren gibt eine leichte und klare Vorstellung von den verschiedenen Punkten des Raumes, mit denen man es hierbei zu thun hat, und bahnt so einen bequemen Weg zur Auflösung der dabei vorkommenden Aufgaben, man möge sich der Zeichnung, oder des schärfsten aller Instrumente des Calculs bedienen wollen. Die vorliegende kleine Abhandlung, welche\par
\clearpage
\noindent\SourceLeaf{548}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CARLINI.\enspace TAVOLE ASTRONOMICHE.\par}%
\makebox[12mm][r]{{\large\bfseries 543}}\par\nobreak\medskip
\noindent von ihrem Verfasser --- ehemals unser gelehrter Mitbürger, jetzt Lehrer der Mathematik am königl. Lyceum in Cassel --- der hiesigen philosophischen Facultät bei Gelegenheit seiner Promotion als Probeschrift eingereicht wurde, gibt zu dieser Methode eine, gründliche Kenntnisse zeigende, fassliche Anleitung. Die Entwickelungen sind fast durchgehends analytisch ausgeführt, so dass der Verfasser gar nicht einmal eine Figur beizufügen nöthig gefunden hat. Dass dies ohne Schaden der Deutlichkeit unterlassen werden konnte, so dass jeder nur einigermassen Geübte den Schlüssen des Verfassers leicht folgen kann, ist ein Beweis der innern eigenthümlichen Klarheit der analytischen Methode bei geometrischen Aufgaben, wenn sie auf eine zweckmässige Art angewandt wird.

Die Sonnenfinsterniss vom 7. September 1820, auf welche, als Beispiel, der Verfasser die Methode anwendet, wird für unsere Gegend von Europa auf lange Zeit eine der merkwürdigsten sein. Die Oerter, für welche sie central ist, liegen in einer Linie, welche im nördlichsten Theile von Amerika anhebt, nördlich über Grönland und Island weg durch die Nordsee in der Richtung von Emden bis Triest durch Deutschland geht, sich dann durch das Adriatische Meer seiner Länge nach, über Morea und die nordlichste Spitze des rothen Meeres, zieht, und beim Untergange der Sonne in Arabien sich endigt. Für diese ganze Linie, und eine ziemlich breite Zone oberhalb und unterhalb derselben, ist die Finsterniss ringförmig, auch bei uns in Göttingen, wo der Ring, nach des Verfassers Rechnung, von 2 Uhr 40 Min. 41 Sec. bis 2 Uhr 46 Min. 0 Sec. wahrer Zeit dauern wird. Auch für Bremen, Seeberg, Berlin, Wien und Mannheim hat der Verfasser die Hauptumstände der Finsterniss hier mitgetheilt, und für eine noch grössere Anzahl von Puncten verspricht er, sie an einem andern Orte nachzuholen.

\par\bigskip
\hypertarget{native-548-lower}{}\label{native-548-lower}
\begin{center}
\parbox{.88\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 193. Seite 1921..1928. 1812 December 3.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Esposizione di un nuovo metodo di costruire le tavole astronomiche applicuto alle tavole del sole di} \textsc{Francesco Carlini}. 1810. \emph{Dalla reale stamperia.} LXI und 92 Seiten klein Quart. Mailand.

Durch die Arbeiten \textsc{Laplace}'s, \textsc{Delambre}'s und \textsc{von Zach}'s haben unsere neuesten Sonnentafeln einen solchen Grad von Genauigkeit erhalten, dass in dieser Hinsicht wenig mehr zu wünschen übrig bleibt. Wohl aber war für das so oft auszuführende und dem rechnenden Astronomen so viele Zeit kostende Geschäft, für die Berechnung von Sonnenörtern, noch mehr \emph{Bequemlichkeit} zu wünschen. Bei \textsc{von Zach}'s Tafeln war es weniger auf diese, als vielmehr darauf angesehen, die Tafeln in einen kleinen Raum zusammen zu drängen. Etwas mehr hat \textsc{Delambre} für den bequemen Gebrauch gesorgt, indem er die mittlern Bewegungen für alle Tage des Jahres, eine sehr detaillirte Tafel für die Mittelpunktsgleichung, und Tafeln zu doppelten Eingängen für die Störungen durch die andern Planeten lieferte. Dessen ungeachtet lassen diese Tafeln noch viel zu wünschen übrig; auch ohne Hauptänderungen zu erleiden, hätten sie an Bequemlichkeit gewonnen, wenn es ihrem Verfasser beliebt hätte, die Störungen durch den Mond vorher umzuschmelzen; mehrere kleine Tafeln nicht durch eine sehr unzeitige Sparsamkeit von ihrem wahren Platze zu versetzen, wodurch man jedesmal zu einem lästigen Hin- und Herblättern genöthigt wird; die Störungen des Radius vector zu Störungen seines Logarithmen umzuformen. Dazu kommt noch, dass die Störungen des Radius vector durch den Jupiter unrichtig und nach einer unvollständigen Formel construirt sind, wodurch man genöthigt wird, in sein Exemplar erst noch eine Correctionstafel nachzutragen.

\clearpage
\noindent\SourceLeaf{549}%
\makebox[12mm][l]{{\large\bfseries 544}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
Wir freuen uns, in der vorliegenden Arbeit \textsc{Carlini}'s den Astronomen neue Sonnentafeln ankündigen zu können, die in Hinsicht auf Bequemlichkeit alles übertreffen, was man bisher gehabt, ja selbst alles, was man nur gewünscht hat. Man kann sagen, dass ihr Verfasser mit raffinirter Kunst alles gethan hat, was zur Erleichterung des Gebrauchs nur möglich war: fast jedem Wunsche ist zuvor gekommen. Die Berechnung eines Sonnenortes ist dadurch zu einem leichten Spiel geworden, wobei man kaum eine Ziffer mehr zu schreiben hat, als unumgänglich nöthig ist. Von einem solchen Werke, wofür die rechnenden Astronomen dem Verfasser den grössten Dank schuldig sind, können wir nicht umhin, eine etwas ausführlichere Anzeige zu geben.

Die Hauptidee, wovon \textsc{Carlini} einen so glücklichen Gebrauch gemacht hat, besteht darin, die Winkelargumente, wovon eine Tafel abhängt, nicht nach Graden oder nach Tausendtheilchen des Umfanges, wie es sonst üblich war, sondern nach \emph{Tagen} fortschreiten zu lassen. So lässt sich die Mittelpunktsgleichung der Sonne für eine bestimmte Excentricität (\textsc{Carlini} hat die für 1810 gewählt) in einer Tafel angeben, deren Argument die Zahl der seit dem letzten Durchgange durchs Perigeum verflossenen Tage ist; wir wollen, da von dem Zeitpunkte eines solchen Durchganges noch öfters die Rede sein muss, ihn Kürze halber mit $T$ bezeichnen. Dieses Argument wird sich ohne alle Mühe bilden, wenn man die Anzahl von Tagen kennt, die zu Anfange jeden Jahres (\textsc{Carlini} nimmt immer den Mittag des zunächst vorhergegangenen 31. December, Mailänder Meridian, dafür, ohne die Schaltjahre auszunehmen) seit dem letzten $T$ verflossen waren, oder auch bis zum nächsten $T$ noch verfliessen mussten. Für jedes Jahr kann dieses Zeitintervall, welches im ersten Falle als positiv, im zweiten als negativ betrachtet werden kann, als eine Art Epacte in einer besondern Tafel angesetzt werden, die, weil zufälliger Weise $T$ immer nahe beim Anfange des Jahres fällt, durch eine kleine Zahl vorgestellt wird. \textsc{Carlini} hat sie, um sie immer positiv zu machen, um zwei Einheiten vermehrt, und so in der Tafel II. unter der Ueberschrift A. angesetzt. Also $g$ Tage nach Anfang eines Jahres sind $g+A-2$ Tage nach dem nächsten $T$, und die dazu gehörige Mittelpunktsgleichung, sofort vereinigt mit der mittlern Bewegung während dieser $g+A-2$ Tage, findet man neben dem Argument $g+A$ in der Tafel III., unter der Ueberschrift: Prima equazione della longitudine del Sole. Hierzu braucht man also nur die Länge des Perigeum zur Zeit $T$, welche sich auf den Anfang des vorgegebenen Jahres bezieht, und die in der Tafel II. als Termine constante della longitudine del Sole mit vorkommt, zu addiren, um sofort die elliptische Länge der Sonne zu erhalten. Das eben Gesagte würde die vollständige Erklärung der beiden zuletzt genannten Rubriken in Tafel III. und II. sein, wenn die Bewegung der Sonne keine andere Ungleichheiten hätte, und die Excentricität unveränderlich wäre; allein da sich dies nicht so verhält, leiden dieselben noch einige Modificationen, welche wir jetzt erklären wollen. Die Säcular-Aenderung der Excentricität macht eine Verbesserung der Mittelpunktsgleichung nothwendig, welche durch die Formel $(t+f-1810)c$, vorgestellt werden kann, wo $t$ die Jahrzahl, $f$ der Bruch des Jahrs, $c$ eine von der mittlern Anomalie abhängige Grösse ist, welche zwischen den Grenzen $+0^{\prime\prime}173$ und $-0^{\prime\prime}173$ liegt, so dass $c = c^1 - 0^{\prime\prime}173$ gesetzt, $c^1$ immer positiv wird, und die ganze Correction \[ = (t-1810)c^1 - (t-1810)0^{\prime\prime}173 + fc \] der Theil $-(t-1810)0^{\prime\prime}173$ ist sogleich mit der Länge des Perigeum vereinigt in dem Termine constante der Tafel II. mit enthalten; der Theil $fc$ ist mit der Prima equazione der Tafel III. verbunden; auf diese Weise braucht also nur noch $(t-1810)c^1$ hinzugefügt zu werden, wozu man das immer positive $c^1$ in der Tafel IV. unter der Ueberschrift: Variazione annua della prima equazione, mit dem Argument der dritten Tafel $g+A$ findet. Ueberdies ist mit der Prima equazione in Tafel III. noch derjenige Theil der Nutation vereinigt, welcher von der Länge der Sonne abhängt. Die Tafel selbst geht\par
\clearpage
\noindent\SourceLeaf{550}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CARLINI.\enspace TAVOLE ASTRONOMICHE.\par}%
\makebox[12mm][r]{{\large\bfseries 545}}\par\nobreak\medskip
\noindent von Zehntheil zu Zehntheil des Tages bis 370 und verstattet also, da die erste Differenz nicht über $367^{\prime\prime}$ geht, und die zweite ganz verschwindet, eine sehr bequeme Interpolation.

Mit Erklärung der beiden Rubriken der Tafel II. sind wir noch nicht ganz fertig. Sehr sinnreich ist die Art, wie \textsc{Carlini} die Berechnung der Aberration mit Rücksicht auf ihren veränderlichen Theil ausführt. Die bisherigen Tafeln sind so eingerichtet, dass die berechnete Sonnenlänge den constanten Theil dieser Aberration $-20^{\prime\prime}25$ mit einschliesst; in ihnen ist also eigentlich \emph{sowohl} die Epoche der mittlern Länge, als die Länge des Perigeum schon um $20^{\prime\prime}25$ vermindert, und man muss dann, wenn man anders die scheinbare Länge der Sonne sucht, noch den veränderlichen Theil der Aberration aus einer besondern Tafel hinzusetzen. Diese letztere Operation hätte man, nach \textsc{Carlini}'s Bemerkung, erspart, wenn man die Länge des Perigeum nur um die Hälfte, nemlich $10^{\prime\prime}12$, vermindert hätte, indem man die um $20^{\prime\prime}25$ verminderte Länge der mittlern Länge beibehielt. Deswegen musste \textsc{Carlini} die Zahlen in der Columne der II. Tafel, die Termine constante überschrieben sind, um $10^{\prime\prime}1$ vermehren und die Zahlen $A$ derselben Tafel um 0,00286 Tag vermindern. So erhält man ohne Weiteres die mit der Aberration afficirte Sonnenlänge. Verlangt man hingegen die wahre Sonnenlänge, so hat man nichts weiter zu thun, als $10^{\prime\prime}1$ zum Termine constante, und 0,00286 Tag zu $A$ zu addiren. Endlich schliesst der Termine constante noch die Grösse $-56^{\prime\prime}6$ ein, um die Summa aller Constanten, wodurch \textsc{Carlini} die sogleich näher zu betrachtenden Störungsgleichungen positiv macht, und die $+56^{\prime\prime}6$ beträgt, wieder gut zu machen.

Auf ähnlichen Gründen, wie die Tafel für die Mittelpunktsgleichung, beruhen auch die Tafeln für die kleinen Ungleichheiten der Sonnenlänge. Die vom Monde herrührenden sind durch eine zweckmässige Verwandlung auf Gleichungen mit einfachen Argumenten zurück geführt, von welchen \textsc{Carlini} die beiden grössten, im Maximum $7^{\prime\prime}5$ und $0^{\prime\prime}5$ betragenden, beibehalten hat. In diesen Tafeln sowohl, als in der Tafel für die Nutation, ist das Argument in Tagen ausgedrückt, welche also eigentlich die Zwischenzeit bedeuten zwischen dem Tage, für welchen man rechnet, und demjenigen, wo das Argument jeder Tafel 0 war. Wie viel jedes so ausgedrückte Argument zu Anfang jeden Jahres, von 1750 bis 1900 beträgt, ist gleich in der Tafel II. mit angegeben.

Ganz vorzüglich bequem sind endlich die Tafeln für die Störungen durch die Planeten. \textsc{Carlini} hat sie zu doppelten Eingängen berechnet, welche bekanntlich die mittlere Länge der Erde und die mittlere heliocentrische Elongation des Planeten von der Erde bedeuten. Beide lassen sich wiederum durch Tage ausdrücken: aber \textsc{Carlini} hat die Tafel so angeordnet, dass man statt des ersten Arguments nur mit der Zahl von Tagen, die seit dem Anfange des Jahrs verflossen sind, und statt des zweiten mit demjenigen Werthe einzugehen hat, den eben dieses zu Anfang des Jahres hatte, und der ebenfalls für die Störungen durch jeden der Planeten, Venus, Jupiter, Mars und Saturn, in Tafel II. angegeben ist. Das ganze Jahr hindurch bleibt also das zweite Argument dasselbe, und man thut am besten, aus den Tafeln die Gleichungen nicht für den Tag selbst zu nehmen, wofür man rechnet, sondern für den nächst vorhergehenden und nächst nachfolgenden, die sich unmittelbar vorfinden (wodurch also die Tafeln nur Tafeln zu einfachen Eingängen werden), und nachher zwischen die Aggregate aller vier Störungen zu interpoliren. In Beziehung auf diese trefflich angeordneten Störungstafeln sei es uns erlaubt, ein paar Kleinigkeiten zu bemerken. \textsc{Carlini} hat sie in der Voraussetzung berechnet, dass die mittlere Länge der Erde zu Anfange des Jahrs $= 100^{\circ}$ sei. Das heisst nun eigentlich so viel, man muss, \emph{wenn man es ganz strenge nehmen will,} in sie eingehen 1) mit der Anzahl von Tagen, die nicht seit dem Anfange des Jahrs, sondern seit dem Augenblick verflossen sind, wo die mittlere Länge der Sonne $= 100^{\circ}$ war; und 2) mit dem Werthe, den die mittlere Elongation des störenden Planeten, auch nicht zu Anfang des Jahrs, sondern in eben diesem Augenblick hatte. Der Unterschied ist allerdings nie irgend erheblich,\par
\GaussVIGathering{VI.}{112}
\clearpage
\noindent\SourceLeaf{551}%
\makebox[12mm][l]{{\large\bfseries 546}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent inzwischen hätte man doch wünschen können, es immer nach Gefallen in seiner Gewalt zu haben, die genau richtigen Argumente zu wählen; in Ansehung des ersten Arguments hätte dieses durch eine besondere Correctionstafel sich thun lassen, dergleichen wir zu unserm Gebrauch unserm Exemplare beigefügt haben, und das zweite Argument hätte eben so leicht für den genau richtigen Augenblick in Tafel II. angesetzt werden können, als für den Anfang des Jahres. Im Jahre 1804 ist z.\,B. die Correction des ersten Arguments 1.09, und die genauen Werthe von $E$, $F$, $G$, $H$, sind: \[ \begin{array}{r|l@{\;}l} E = 36.66 & \text{in der Tafel} & E = 36.55\\ F = 28.45 & & F = 28.34\\ G = 13.13 & & G = 13.09\\ H = 10.1 & & H = 10.1 \end{array} \]

Zweitens hätten wir die Tafel selbst noch um 10 Tage weiter ausgedehnt gewünscht, nemlich auf 370 Tage anstatt 360. Es wäre dadurch für den Fall, wo man für die letzten Tage des Decembers einen Sonnenort berechnen will, die (freilich nur kleine) Mühe erspart, die Argumente $E$, $F$, $G$, $H$, zugleich für das nächstfolgende Jahr mit auszuschreiben.

Wir haben, um unsern Lesern eine Idee von der grossen Bequemlichkeit dieser Tafeln zu geben, die Einrichtung derjenigen, welche zur Berechnung der Länge dienen, mit einiger Ausführlichkeit beschrieben. Der beschränkte Raum verstattet uns nicht, bei den übrigen Tafeln eben so umständlich zu Werke zu gehen. Wir bemerken also nur, dass die Tafeln zur unmittelbaren Berechnung des Logarithmen des \emph{Abstandes} der Sonne von der Erde, und die zur Berechnung der \emph{Breite} der Sonne, eben so geschmeidig angeordnet sind, wie die für die Länge. Ausserdem sind noch ein paar Tafeln für die Reduction der Ekliptik auf den Aequator, für die mittlere Rectascension der Sonne in Zeit, und zur Reduction der Sonnenörter vom mittleren Mittag auf den wahren, angehängt.

Die den Tafeln vorgesetzte Einleitung entwickelt ihre Einrichtung mit Klarheit und Eleganz. Aber einen vorzüglich hohen Werth erhält sie durch die Mittheilung vieler sinnreicher Kunstgriffe, um die Berechnung einer Ephemeride für die Sonnenörter auf ein ganzes Jahr möglichst zu erleichtern. In das Detail derselben einzugehen, erlaubt uns hier der Raum nicht: allein wir halten es für Pflicht, allen Astronomen, welche viel Sonnenörter zu berechnen haben, das Studium und die Benutzung dieser Vortheile angelegentlich zu empfehlen.

\par\bigskip
\Needspace{9\baselineskip}
\hypertarget{native-551-lower}{}\label{native-551-lower}
\begin{center}
\parbox{.88\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 196. Seite 1956..1960. 1812 December 7.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}
\par\nobreak\medskip

\emph{Nouvelles tables d'aberration et de nutation pour quatorze cent quatre étoiles, avec une table générale d'aberration pour les planètes et les comètes, précédées d'une instruction qui renferme l'explication de l'usage de ces tables, suivies de plusieurs nouvelles tables destinées à faciliter les calculs astronomiques, par le Baron} \textsc{de Zach}. De l'imprimerie de Madame Mine et Comp. Marseille. 52 und 136 Seiten in Octav.

Seit der Entdeckung der Aberration und Nutation haben die Astronomen auf vielfache Weise die lästige und dem beobachtenden Astronomen täglich wiederkehrende Berechnung dieser kleinen Ungleichheiten zu erleichtern gesucht. Man hat mancherlei mehr oder weniger glücklich angeordnete allgemeine Tafeln dafür, man hat für einzelne Sterne specielle Tafeln, welche die Aberration und Nutation nach der jedesmaligen Stellung der Sonne und des Mondsknoten unmittelbar geben. Die Tafeln\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{552}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ZACH.\enspace TABLES D'ABERRATION.\par}%
\makebox[12mm][r]{{\large\bfseries 547}}\par\medskip
\noindent der letztern Gattung von \textsc{Mezger}, \textsc{von Zach} und \textsc{Cagnoli} sind in den Händen aller practischen Astronomen, beschränken sich aber noch auf eine zu kleine Anzahl von Sternen, als dass man nicht am häufigsten zu den allgemeinen Tafeln zurück zu kehren genöthigt wäre. Hr. \textsc{von Zach} hat jetzt in der vorliegenden Schrift für eine beträchtlich grössere Zahl von Sternen zwar keine eigentliche Specialtafeln geliefert, als welche viel zu voluminös und kostbar ausfallen würden, aber doch die Rechnung noch etwas mehr zu erleichtern gesucht, als es selbst durch die am zweckmässigsten eingerichteten allgemeinen Tafeln möglich ist. Die Idee davon ist sehr einfach und in Beziehung auf Aberration auch schon früher von andern Astronomen benutzt. Die Aberration der geraden Aufsteigung eines jeden Sterns lässt sich leicht in die Form bringen $m\sin(\odot+A)$, wo $m$ die grösste positive Aberration des Sterns, $\odot$ die jedesmalige Länge der Sonne, und $A$ das Complement derjenigen bestimmten Sonnenlänge zu $360^{\circ}$ ausdrückt, bei welcher die Aberration verschwindet und aus dem negativen in den positiven Werth übergeht. Die Grössen $m$ und $A$ hängen von der mittlern Stellung des Sterns ab, und da es bei ihnen auf sehr grosse Genauigkeit nicht ankommt, kann man sich der einmal bestimmten Werthe eine ziemliche Reihe von Jahren hindurch unverändert bedienen. Ganz eben so verhält es sich mit der Aberration der Declination, der Nutation in gerader Aufsteigung, und der Nutation in der Declination, nur dass $m$ und $A$ natürlich für jedes dieser Elemente andere Werthe haben. Diese vier Werthe von $A$ und die Logarithmen von der dazu gehörenden $m$ liefert Hr. \textsc{von Zach}, jene auf Minuten, diese auf vier Decimalen für 1404 der vornehmsten Sterne aus allen in Europa sichtbaren Sternbildern nach ihren mittlern Positionen für 1800, auf 94 Seiten, wodurch sich also das ganze Geschäft auf das Aufschlagen von vier Sinus-Logarithmen und vier Zahlen aus den Logarithmen reducirt. Man hat so die logarithmischen Tafeln an vier Stellen nachzuschlagen, also einmal mehr, als bei dem Gebrauche der \emph{allgemeinen} Tafeln von \textsc{Gauss}, aber doch zusammen weniger zu schreiben, als bei diesen, und wird also die neuen \textsc{von Zach}'schen Tafeln für alle Sterne, die man in ihnen findet, den allgemeinen gern vorziehen. In der übrigens sehr lehrreichen Einleitung des Hrn. \textsc{von Zach} hat sich bei der theoretischen Entwickelung eine kleine Unrichtigkeit eingeschlichen, indem dem Hülfsmittel $A$ eine falsche Bedeutung beigelegt ist. --- Nach diesen Tafeln für 1404 Sterne folgen die 36 so genannten \textsc{Maskelyne}'schen Sterne noch einmal, zuerst ihre geraden Aufsteigungen nach \textsc{Maskelyne}, nebst $A$ und $\log m$ in Zeit für Aberration und Nutation, sodann von denselben Sternen die Declinationen nach \textsc{Piazzi}, nebst den beiden sich darauf beziehenden Werthen von $A$ und $\log m$, alles für 1802. Wir bemerken hier einige, an sich freilich unbedeutende, Differenzen mit der ersten Tafel, welche sich aus der blossen Veränderung der Epoche nicht erklären lassen, sondern Rechnungsfehler zu sein scheinen. So ist z. B. bei der Declination von $\alpha$ Tauri \[ \begin{array}{r@{}l|c|c} \multicolumn{2}{c|}{} & \text{erste Tafel} & \text{zweite Tafel}\\ \text{Aberration}\; & \left\{\begin{array}{l}\log m\\ A\end{array}\right. & \begin{array}{c}0\,5806\\7^{\mathrm s}\;23^{\circ}\;26^{\prime}\end{array} & \begin{array}{c}0.5772\\7^{\mathrm s}\;23^{\circ}\;15^{\prime}\end{array}\\ \text{Nutation}\; & \left\{\begin{array}{l}\log m\\ A\end{array}\right. & \begin{array}{c}0.9673\\3^{\mathrm s}\;18^{\circ}\;18^{\prime}\end{array} & \begin{array}{c}0.9682\\3^{\mathrm s}\;18^{\circ}\;6^{\prime}\end{array} \end{array} \]

Eine ähnliche Tafel folgt hierauf für die Sterne $\alpha$ und $\beta$ im kleinen Bär nach ihren Stellungen in den Jahren 1790, 1800, 1810 und 1820.

Obgleich die Grössen $m$ und $A$ eigentlich nur für das Jahr gelten, für welches sie berechnet sind, so kann man doch, ohne einen erheblichen Fehler zu begehen, sie für eine ziemlich lange Reihe von Jahren, vor und nach jener Epoche beibehalten. Der Verf. gibt ein paar besondere Tafeln, um zu überschlagen, wie viel gerade Aufsteigung und Abweichung sich ändern dürfen, ehe der Fehler, welcher daraus entspringt, auf 1 Secunde wächst. Diese Tafel dient zugleich, zu beurtheilen, in wie fern\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{553}%
\makebox[12mm][l]{{\large\bfseries 548}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent man für einen Stern, welcher sich nicht unter den 1404 der grossen Tafel findet, die Constanten eines benachbarten Sterns aus derselben zu gebrauchen sich erlauben dürfe. Einige hierauf folgende Tafeln für Aberration, Nutation, Präcession und Verbesserung des Mittags aus correspondirenden Sonnenhöhen, welche der Verf. auch schon an andern Orten gegeben hatte, übergehen wir hier als bekannt mit Stillschweigen. --- Bequem ist die Tafel XX, um die Sonnenlänge als Aberrationsargument für den Tag eines Jahrs zu finden, wofür man keinen astronomischen Kalender zur Hand hat; sie gibt an, wie viel in jedem einzelnen Jahre von 1700 bis 1827 die Epoche der mittlern Sonnenlänge grösser ist, als im Jahre 1803. Für den angezeigten Zweck genau genug, kann man diese Zahlen zugleich als die Unterschiede der wahren Längen an gleichnamigen Tagen betrachten, und so leicht die Sonnenlängen für jedes jener Jahre aus denen irgend eines andern, wofür man eben einen astronomischen Kalender zur Hand hat, ableiten. Eben so liefert Hr. \textsc{von Zach} hier noch eine für die Länge des Mondsknoten beim Anfang aller Jahre, von 1700 bis 1827, um die Ephemeriden für irgend eines dieser Jahre auf ein anderes übertragen zu können. Zum Schluss folgt noch eine Tafel zur Verwandlung der Sternzeit in mittlere Sonnenzeit, noch etwas bequemer eingerichtet, als die bekannten, zu demselben Zweck berechneten, kleinen Tafeln des Verf., welche in den Händen aller Astronomen sind. Es ist dabei zugleich eine kleine Tafel für denjenigen Theil der Nutation beigefügt, welcher von der Sonnenlänge abhängt; dieser hätte allerdings sogleich mit der Tafel XXII vereinigt werden können, wodurch die Rechnung noch ein wenig verkürzt wäre. Vermuthlich hat der Verf. es absichtlich unterlassen, damit man in dieser Tafel die reinen mittlern Sonnen-Rectascensionen habe; denn aus demselben Grunde scheint die Hinzufügung einer negativen Constante unterblieben zu sein, die man sonst anwendet, um die Monds-Nutation immer positiv zu machen.

Man sieht aus dieser kurzen Inhaltsanzeige, dass der verdiente Verf. sich durch die Sammlung von Tafeln abermals neue Ansprüche auf den Dank aller practischen Astronomen erworben habe, denen jede Erleichterung ihrer mühsamen, täglich wiederkehrenden, Rechnungen sehr willkommen sein muss.

\par\bigskip
\hypertarget{native-553-lower}{}\label{native-553-lower}
\begin{center}
\parbox{.79\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 22. Seite 209..220. 1813 Februar 6.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Astronomisches Jahrbuch für das Jahr} 1814, nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten, berechnet und herausgegeben von J. E. \textsc{Bode}, königl. Astronom und Miglied der Akademie der Wissenschaften. 1811. Bei dem Verfasser, und in Commission bei J. E. \textsc{Hitzig}. Berlin. 275 Seiten in Octav, u. Kupfertafel.

Astronomisches Jahrbuch für das Jahr 1815 u. s. w. Eben daselbst 1812. Gleichfalls 275 Seiten in Octav und eine Kupfertafel.

Ohne die Bemerkungen zu wiederholen, welche wir über die Einrichtung des astronomischen Kalenders bereits bei der Anzeige früherer Bände dieses Jahrbuchs gemacht haben, schränken wir uns hier blos auf die Anzeige der angehängten Abhandlungen ein. Der Jahrgang von 1814 enthält folgende 34 Artikel. 1) Die mittlere astronomische Strahlenbrechung, nach \textsc{Laplace}. 2) Astronomische Beobachtungen in den Jahren 1809 und 1810 auf der königl. Sternwarte zu Kopenhagen angestellt von \textsc{Bugge}, betreffen die Ceres, Vesta, den Uranus, Saturn, Jupiter, Verfinsterungen von dessen Trabanten, und Sternbedeckungen. 3) Ueber eine Methode, die Zeit zu bestimmen durch Messung einer Distanz der Sonne von einem festen und bekannten Punkt am Horizonte, von Hrn. J. F. \textsc{von Beek Calkoen}. Dies\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{554}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE.\enspace ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 549}}\par\medskip
\noindent Methode kann, bei gehöriger Vorsicht, brauchbare Resultate geben: allein sie muss nicht auf Gegenstände am Horizonte beschränkt, und die Refraction und Parallaxe nicht vernachlässigt werden. Man kann auf beides gehörig Rücksicht nehmen, ohne das Verfahren sehr weitläufig zu machen. 4) Astronomische Beobachtungen, auf der kaiserl. Sternwarte zu Wien angestellt von Hrn. Doctor \textsc{Triesnecker} und Hrn. Professor \textsc{Bürg}, enthalten Trabantenverfinsterungen, Sternbedeckungen, Planeten- und Sonnenbeobachtungen. 5) Ideen zur Perturbationsrechnung, nach \textsc{Kepler}, nebst Anmerkungen, von Hrn. J. W. \textsc{Pfaff}, verdienen zum Theil beachtet zu werden, obwohl uns Manches unreif oder übereilt scheint. 6) Astronomische Beobachtungen, auf der königl. Sternwarte zu Prag angestellt im Jahre 1810 von Hrn. Prof. \textsc{David} und Hrn. Adjunct \textsc{Bittner}. Der Art, wie hier und in den vorhergehenden Bänden dieses Jahrbuchs beobachtete Sternhöhen zu einer vermeintlichen Correction der Refractionstafeln angewandt sind, können wir unsern Beifall nicht geben. Wer über diesen delicaten Punkt arbeiten will, muss zuerst die Polhöhe seines Beobachtungsortes fester begründen, und die Beobachtungen überhaupt weit mehr vervielfältigen, als es Hr. \textsc{David} gethan hat, und darf sich nicht begnügen, die Stern-Declinationen von andern Astronomen zu entlehnen. 7) Aus einem Schreiben des Hrn. Prof. \textsc{Littrow} aus Kasan. Es ist erfreulich, daraus das Aufblühen der Astronomie an der Grenze von Asien zu ersehen. 8) Genauere Bestimmung der Lichtänderungs-Periode des Sterns $\eta$ Antinoi, vom Hrn. Prof. \textsc{Wurm}. Aus eignen Beobachtungen, welche einen Zeitraum von 24 Jahren umfassen, findet Hr. \textsc{Wurm} die Periode $7{,}1761$ Tage. Man hätte hier eine weniger willkührliche Art, die Beobachtungen zu combiniren, etwa nach der Methode der kleinsten Quadrate, und nachher eine Vergleichung mit den einzelnen Beobachtungen, wünschen können. 9) Beobachtungen des Cometen von 1807, und der totalen Sonnenfinsterniss vom 16. Juni 1806, zu Salem in den vereinigten Nordamerikanischen Staaten, von Hrn. \textsc{Bowditch}. Aus dem letzten Bande der \emph{Memoirs of the American Academy of Arts and Sciences}. Interessant ist besonders die Erzählung der die totale Sonnenfinsterniss begleitenden Umstände. 10) Nachricht von der Mannheimer Sternwarte, vom Hrn. Staatsrath \textsc{Klüber}, Curator der Sternwarte. Das hier Gesagte ist durch die seitdem erschienene besondere Schrift des Hrn. \textsc{Klüber} bereits umständlicher bekannt. 11) Astronomische Beobachtungen, auf der königl. Sternwarte zu Berlin angestellt im Jahre 1810. Wir heben aus ihnen die Bestimmung der Polhöhe der Berliner Sternwarte mit dem zweifussigen Troughtonschen Kreise aus, welche Hr. \textsc{Bode} im Mittel $52^{\circ}\,31^{\prime}\,15^{\prime\prime}$ findet. 12) Ueber den Cometen von 1795, vom Hrn. Dr. \textsc{Olbers}. Die Beobachtungen dieses Cometen sind sehr dürftig, und die von verschiedenen Astronomen herausgebrachten Elemente weichen beträchtlich von einander ab. Hr. Dr. \textsc{Olbers} gründete eine neue Bestimmung der Elemente theils auf eine früher noch nicht benutzte Beobachtung \textsc{Herschel}'s, theils auf eine von neuem reducirte Beobachtung von Hrn. \textsc{Bode}. 13) Resultate einer Untersuchung über die Lage der Ebene des Saturnsringes, die Theorie des vierten Satelliten, die Massen des Planeten und des Ringes, und beobachtete Sternbedeckungen, von Hrn. Prof. \textsc{Bessel}. Die ausführliche Untersuchung über den vierten Saturnstrabanten ist bereits im dritten Hefte des Königsberger Archivs erschienen; die wichtigen Resultate verdienen die Aufmerksamkeit aller Astronomen. 14) Berechnung der Bahn des Cometen von 1810, von demselben. 15) Astronomische Beobachtungen, zu Kremsmünster im Jahre 1809 und 1810 angestellt von Hrn. \textsc{Derfflinger}. Bei dem Eintritte des Aldebaran am 18. September 1810 schien Hrn. \textsc{Derfflinger} der Stern ein paar Secunden hindurch mit verändertem Lichte auf dem hellen Mondsrande zu verweilen. Eben dies bemerkte auch \textsc{Bugge}, \textsc{Bode} und \textsc{David}, und einige Astronomen haben dies als etwas Ausserordentliches betrachtet. Auf der hiesigen Sternwarte, wo dieselbe Bedeckung gleichfalls beobachtet wurde, ist nichts der Art bemerkt. Wir lassen es daher dahin gestellt sein, ob dies etwas Anderes, als Irradiation des Mondsrandes bei vielleicht schon etwas ermüdetem Auge gewesen sei. 16) Beobachtung und Berechnung der Bedeckung des Aldebaran vom Monde am 18. September 1810,\par
\GaussVIGathering{VI.}{113}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{555}%
\makebox[12mm][l]{{\large\bfseries 550}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent zu Dorpat angestellt vom Hrn. Prof. \textsc{Knorre}. Von dem eben erwähnten Phänomen ist hier nichts gesagt. 17) Ueber das Höhenmessen vermittelst des Barometers, vom Hrn. Prof. \textsc{Benzenberg}. Dieser an sich lobenswerthe Versuch, diesen Gegenstand populär darzustellen, ist hier wohl nicht ganz an seinem Platze. 18) Beobachtungen der Juno und Vesta im Jahre 1811 auf der kaiserl. Sternwarte zu Wilna, von Hrn. Prof. \textsc{Sniadecki}. 19) Aus einem Schreiben des Hrn. Dr. \textsc{Pansner} in Petersburg. Dieser Artikel enthält Nachrichten von einer trigonometrischen Vermessung der Küste des Finnischen Meerbusens, deren Vollendung sehr zu wünschen ist. 20) Ueber die Genauigkeit des \textsc{Baumann}'schen Verticalkreises, von Hrn. Dr. \textsc{Pottgiesser} in Eberfeld: ein mit vieler practischer Einsicht geschriebener Aufsatz. Ausser einer Schätzung der Fehler aus der Beschaffenheit des Instruments selbst, hat der Verfasser die Genauigkeit desselben auch durch einige wirkliche Beobachtungen geprüft, welche sehr vortheilhaft dafür sprechen. Wir hätten nur gewünscht, dass dieselben zahlreicher und mannigfaltiger wären, da neuere Erfahrungen einige Bedenklichkeiten gegen die Kreise mit stehenden Säulen angeregt haben. 21) Längen- und Breitenbestimmungen einiger Oerter im Oestreichischen, nebst beobachteten Sternbedeckungen, von der Frau Reichsfreiin von \textsc{Matt}. 22) Beobachtungen über die jährliche Parallaxe von $\alpha$ Leyer, von Hrn. \textsc{Calandrelli} in Rom. Es wird hier eine jährliche Parallaxe von $5^{\prime\prime}8$ gefolgert, gegen deren Zuverlässigkeit sich aber doch noch Mehreres erinnern liesse. Der Sector, womit die Beobachtungen angestellt sind, wurde nicht umgewandt, sondern vorausgesetzt, dass sein Collimationsfehler das ganze Jahr hindurch unveränderlich geblieben sei. 23) Entwurf einer Sonnenuhr, welche die zwölfte Mittagsstunde mittlerer Zeit angibt. Durch 36 Punkte wird die in Form einer 8 geschlungene Curve gezeichnet, welche das Ende des Schattens des Zeigers auf einer Verticaluhr im mittlern Mittage in den verschiedenen Monaten des Jahrs bildet. Der Gebrauch der mittlern Zeit bei öffentlichen Uhren hat allerdings viel für sich; da indessen die Personen, welchen die Stellung der Uhren auf dem Lande oder an kleinern Oertern obliegt, selten darüber gehörig unterrichtet sind, so wird dabei der grosse Vortheil der \emph{Uebereinstimmung} der öffentlichen Uhren, an welcher doch besonders auf Poststrassen viel gelegen sein, und die beim Gebrauch der wahren Zeit leichter erhalten werden kann, leicht verloren. 24) Astronomische Ortsbestimmungen, vom Hrn. Oberprediger \textsc{Fritsch} in Quedlinburg. Hr. \textsc{Fritsch} bestimmte auf einer Reise nach Schlesien im Sommer 1810 die Polhöhe von Ballenstedt, Werningerode, Oschatz, Bischofswerda und mehrerer Punkte in Schlesien. 25) Ueber den Cometen vom Jahre 1811 und dessen Wiederkunft im August, von Hrn. Dr. \textsc{Olbers}. 26) Astronomische Beobachtungen und Bemerkungen, vom Hrn. Prof. \textsc{Gauss}, enthalten Beobachtungen der Pallas und Vesta, und Berichtigungen einiger Bemerkungen des Hrn. Dr. \textsc{Treisnecker} im Jahrbuche für 1813. Die drei folgenden Artikel geben die Ephemeriden für die Pallas, Juno und Vesta von den Herren \textsc{Nicolai}, \textsc{Wachter} und \textsc{Gerling}. 30) Beobachtungen und Elemente der Bahn des Cometen von 1811, und Zusatz zu der Theoria motus corporum coelestium vom Hrn. Prof. \textsc{Gauss}. In dem \emph{Zusatz} bemerken wir einen Druckfehler, indem S. 257 Z. 5 statt $z$ gelesen werden muss $-z$. 31) Beobachtungen des Cometen von 1811, die Elemente seiner Bahn, und Sternbedeckungen, von Hrn. Prof. \textsc{Bessel}. 32) Aus einem Schreiben des Hrn. Dr. \textsc{Koch} in Danzig. Bemerkungen über einige Fixsterne, und Bestimmung der Abweichung der Magnetnadel in Danzig ($13^{\circ}\,48^{\prime}$). 33) Beobachtungen des Cometen von 1811 auf der königl. Sternwarte in Berlin. Bei der beigefügten Zeichnung der wahren Bahn des Cometen muss bemerkt werden, dass sie keine Projection ist. --- Unter den kleinen astronomischen Notizen, welche den letzten Artikel ausmachen, heben wir nur die Nachricht aus einem Schreiben des Hrn. Dr. B\dots\ (\textsc{Brinkley}?) aus, welcher mit einem achtfussigen Kreise die jährliche Parallaxe von $\alpha$ Leyer $2^{\prime\prime}52$ gefunden hat, welches noch nicht die Hälfte von dem oben angeführten Resultate \textsc{Calandrelli}'s ist.

Der Jahrgang 1815 liefert 31 Artikel. Den Anfang machen Bemerkungen über des Hrn. Prof.\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{556}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE.\enspace ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 551}}\par\medskip
\noindent \textsc{Gauss} Theoria motus corporum coelestium, von Hrn. Prof. \textsc{Littrow}. Sie beziehen sich auf die Aufgabe, aus drei geocentrischen Oertern eines Planeten seine Bahn zu bestimmen, wo Hr. \textsc{Littrow} für den freilich sehr seltenen, Fall, dass drei Hypothesen nicht ausreichen, im Gange der Rechnung der vierten Hypothese eine kleine Abänderung macht. Diese besteht darin, dass er durch denselben Kunstgriff, wodurch \textsc{Gauss} die neuen Werthe von $P$ und $Q$ bestimmt, sogleich $r, r^{\prime}, f, f^{\prime}, f^{\prime\prime}$ berechnet. Obgleich dies Verfahren zuweilen einigen Vortheil geben kann, so möchten wir es doch nicht unbedingt anrathen. Man ist im Allgemeinen nicht berechtigt, davon genauere Resultate zu erwarten, als von dem in der Theoria angewandten, und die Verkürzung des Weges wird dadurch zum Theil wieder aufgehoben, dass man die Lage der Ebene der Bahn dadurch nicht mit erhält, auf welche eben jenen Kunstgriff auch sofort anzuwenden doch zuweilen etwas misslich sein kann. Die hierauf folgende, von demselben Astronomen angegebene, Methode zur Bestimmung einer Kreisbahn aus zwei geocentrischen Oertern, halten wir für sehr zweckmässig, nur glauben wir nicht, dass es vortheilhaft sei, sie zur vorläufigen Bestimmung der Abstände bei \emph{Cometenbahnen} anzuwenden. Noch finden wir von dem Verfasser eine leichte Deduction der Aberration für Länge und Breite, und ein paar Reihenausdrücke für die Refraction, wovon der eine nicht genug erklärt ist, um darüber ein Urtheil fällen zu können. 2) Astronomische Beobachtungen, zu Pisa, Mailand und Padua angestellt (aus dem XV. Bande der Memorie di Matematica e di Fisica della Società Italiana ausgehoben). 3) Astronomische Nachrichten und Bemerkungen, physische Beobachtung des grossen Cometen von 2811, geographische Bestimmungen u.\,s.\,w. von Hrn. Prof. \textsc{Huth} in Dorpat. 4) Beobachtung des grossen Cometen von 1811, Berechnung seiner Bahn, Sternbedeckungen u.\,s.\,w. von Hrn. Prof. \textsc{Bessel}. 5) Ueber die Entdeckung eines neuen Cometen im November 1811, Beobachtungen desselben und des grossen Cometen von 1811, Beobachtung der Pallas von Hrn. Dr. \textsc{Olbers}. 6) Beobachtungen des Cometen von 1807 und die Elemente seiner Bahn, von Hrn. \textsc{Niccolo Cacciatore}, Gehülfen bei der königl. Sternwarte zu Palermo: ein sehr schätzbarer, bisher auf dem festen Lande noch. nicht bekannter, Nachtrag für die scheinbare Bahn jenes Cometen. 7) Beobachtete und berechnete Gegenscheine des Mars, der Vesta, des Jupiter und Saturn, Jupiterstrabanten-Verfinsterungen, Sternbedeckungen, im Jahre 1811, Elemente des Cometen von 1810, Beobachtung des grossen Cometen von 1811, und Berechnung seiner Bahn, von Hrn Dr. \textsc{Triesnecker}. 8) Beobachtungen des Uranus, Saturn, Mars, der Ceres, Jupiterstrabanten-Verfinsterungen, Sternbedeckungen und des grossen Cometen von 1811, auf der kaiserl. Sternwarte zu Wilna angestellt von Hrn. Prof. \textsc{Sniadecki}. 9) Astronomische Nachrichten und Beobachtungen, geographische Ortsbestimmungen u.\,s.\,w. von Hrn. Prof. \textsc{Jabbo Oltmanns}. Beobachtete Sternbedeckungen in Amsterdam und Greenwich, Beobachtungen in Südamerika, Ortsbestimmungen in Spanien und Portugal. 10) Andenken an den \textsc{Halley}ischen Cometen, von Hrn. Prof. J. W. \textsc{Pfaff} in Nürnberg. Der Verfasser überlässt sich hier der Aussicht auf die vielfachen Aufschlüsse, welche die wiederholt beobachtete Wiederkehr der Cometen einst geben wird. Freilich werden erst noch Jahrhunderte vergehen müssen, ehe auch nur ein Theil dieser Hoffnungen sich wird realisiren können. 11) Astronomische Beobachtungen, auf der königl. Sternwarte zu Berlin angestellt im Jahre 1811. 12) Beobachtungen über Jupiterstrabanten-Verfinsterungen, Mondfinsternisse, Sternbedeckungen, Refraction, Planeten-Gegenscheine und den grossen Cometen von 1811, auf der Prager Sternwarte angestellt von Hrn. Prof. \textsc{David}. 13) Beobachtungen der Pallas, des zweiten Cometen von 1811 und Elemente seiner Bahn, Sternbedeckungen u.\,s.\,w. von Hrn. Prof. \textsc{Gauss}. 14) Ueber das Zusammentreffen der Erde und des Mondes an einem und demselben Orte. Vorausberechnung der Fälle, wo die Erde einige Stunden nachher an den Platz kommt, den vorher der Mond eingenommen hatte, und umgekehrt, für die Jahre 1812--1815, Lichtenberg hatte bekanntlich einmal die Frage aufgeworfen, ob sich vielleicht im ersteren Falle auffallende Witterungsveränderungen zeigten. Wir gestehen, dass\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{557}%
\makebox[12mm][l]{{\large\bfseries 552}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent wir (eben so wie Hr. \textsc{Bode} selbst) nichts davon erwarten, und bemerken nur noch, dass die Rechnung selbst sich auf die unzulässige Voraussetzung der absoluten Ruhe des Sonnensystems gründet. 15) Beobachtungen der Ceres, und der Gegenscheine des Uranus und Mars im Jahre 1811, auf der Sternwarte zu Kremsmünster angestellt von Hrn. \textsc{Derfflinger}. 16) Astronomische Bemerkungen, von Hrn. Dr. \textsc{Lamberti} in Dorpat. 17) Ueber die scheinbare Bahn des grossen Cometen von 1811, nebst einer Zeichnung. 18) Ueber die Bewegung des Doppelsterns 61 im Schwan, von Hrn. Prof. \textsc{Bessel}. Ueber diesen merkwürdigen Gegenstand ist bereits an mehreren andern Orten, und zuerst in unsern Blättern (1812 April 25 St. 67 [S. 349 d. B.]) Nachricht gegeben. 19) Verbesserung der Bestimmung der Polhöhe von Riga, von Hrn. Prof. \textsc{Sandt}. 20) Astronomische Beobachtungen, zu Paris und Greenwich angestellt in den Jahren 1805--1809, mitgetheilt an Hrn. Prof. \textsc{Oltmanns}. 21) Nachricht von sehr vollkommenen Parallelspiegeln, die vom Hrn. Mechanicus \textsc{Duve} in Berlin verfertigt werden, von Hrn. Prof. \textsc{Fischer} in Berlin. Die Wichtigkeit des Umstandes, dass bei Reflexions-Instrumenten die Glasspiegel vollkommen ebene und parallele Flächen haben, macht die Bemühungen des Hrn. \textsc{Duve}, welche nach Hrn. \textsc{Fischer} wohl gelungen sind, sehr schätzbar. Bemerkenswerth ist die hier erzählte Erfahrung, dass ein solcher Parallelspiegel seine vorige Vollkommenheit verloren hatte, als durch einen Zufall ein kleines Stück davon abgebrochen war. 22) Astronomische Beobachtungen und Bemerkungen, von Hrn. Joseph \textsc{Bayr} zu Kloster Hradisch bei Ollmütz. Geographische Bestimmung von Hradisch, und Polhöhe von Troppau. 23) Ueber den Einfluss der \textsc{Dalton}'schen Theorie auf das Höhenmessen und auf die Strahlenbrechung, von Hrn. Dr. \textsc{Benzenberg}. Das Urtheil über die zwar sinnreiche, aber bis jetzt doch noch zu problematische, Hypothese \textsc{Dalton}'s gehört vor das Forum des Physikers, und nicht vor das des Astronomen. Ob das, was Hr. \textsc{Benzenberg} auf Hrn. \textsc{Tralles} Einwürfe gegen jene Theorie erwidert, zulässig sei oder nicht, müsste doch, däucht uns, die Chemie leicht entscheiden können. Vor der Hand aber wäre es zu voreilig, jene Hypothese als ausgemachte Wahrheit bei den barometrischen Höhenmessungen zum Grunde zu legen. 24) Zufällige Gedanken über die Oberfläche des Mondes, von Hrn. Lieutenant \textsc{von Boguslawski}. Obgleich wir auf der Oberfläche des Mondes kein Wasser wahrnehmen, so könnte es doch, nach Hrn. \textsc{von Boguslawski}'s Meinung, dort vorhanden sein, nur auf der Tagseite von der Sonnenwärme in unsichtbare luftförmige Dämpfe verwandelt, die nach dem Untergang der Sonne nach und nach, wie sie die Wärme verlieren, in Nebel, Thau und Eis übergehen. Gegen diese Hypothese scheint uns das augenblickliche Verschwinden der Fixsterne, wenn sie vom dunklen Mondsrande bedeckt werden, ein wichtiger Einwurf zu sein. 25) Beobachtung der Pallas und Juno, Berechnung ihrer Gegenscheine, die Elemente der Bahn des letztern u.\,s.\,w. von Hrn. Prof. \textsc{Gauss}. Die beiden folgenden Artikel geben die Ephemeriden der Pallas und Juno für 1813 von den Herren \textsc{Nicolai} und \textsc{Wachter}. 28) Noch etwas über den wandelbaren Doppelstern 61 Schwan, Beobachtung des grossen Cometen von 1811, Sternbedeckungen und astronomische Nachrichten, von Hrn. Prof. \textsc{Bessel}. 29) Astronomische Beobachtungen und Bemerkungen, von Hrn. Dr. \textsc{Koch} in Danzig. 30) Ueber den neuen Cometen vom Jahre 1812. Der letzte Artikel gibt unter der Aufschrift: Vermischte astronomische Nachrichten, noch Beobachtungen des grossen Cometen von 1811 zu Petersburg von Hrn. \textsc{Schubert}; die Preise der astronomischen Instrumente, welche Hr. \textsc{Baumann} in Stuttgart verfertigt, und verschiedene andere astronomische Notizen. --- Wir schliessen diese Anzeige des an Reichhaltigkeit und Interesse sich immer gleich bleibenden Jahrbuches mit dem Wunsche, dass der würdige Herausgeber auch künftig bei seiner mühsamen Unternehmung kräftig unterstützt werden und uns noch lange alljährlich mit der Fortsetzung dieses Jahrbuches erfreuen möge.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{558}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BURCKHARDT.\enspace TABLES DE LA LUNE.\par}%
\makebox[12mm][r]{{\large\bfseries 553}}\par\medskip
\begin{center}
\parbox{.83\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 39. Seite 388..392. 1813 März 8.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Tables astronomiques publiées par le bureau des longitudes de France. Tables de la lune, par} M. \textsc{Burckhardt}, \emph{membre de l'institut impérial, du bureau des longitudes de France et de plusieurs autres sociétés savantes. Décembre} 1812. Paris. Bei Madame Courcier. 88 Seiten in Quart.

Die Berechnung der Mondsörter hat durch die \textsc{Bürg}'schen Tafeln einen so hohen Grad von Genauigkeit erhalten, dass es ein gewagtes Unternehmen scheint, diese berühmten Tafeln noch übertreffen zu wollen. Inzwischen ist die möglichste Vollkommenheit der Mondstafeln in vielfacher Beziehung von so hoher Wichtigkeit, dass man allerdings einem so geschickten Astronomen, wie der Verfasser der vorliegenden Tafeln ist, für seine Bemühungen, diese Vollkommenheit noch zu erhöhen, den grössten Dank schuldig ist. Arbeiten dieser Art sind um so verdienstlicher, da ihnen nicht einige Monate, sondern \emph{Jahre} geopfert werden müssen, und sie, der Natur der Sache nach, nicht mehr durch \emph{glänzende} Erfolge belohnt werden können.

Der Verfasser hatte bei seiner Unternehmung einen doppelten Zweck. Zunächst nemlich wollte er den Tafeln eine etwas veränderte, bequemere und einfachere \emph{Form} geben: allein um diesen Zweck zu erreichen, begnügte er sich nicht damit, blos die Elemente der \textsc{Bürg}'schen Mondstafeln umzuschmelzen, sondern er gründete vielmehr die seinigen auf die eigene neue Bearbeitung von mehr als vier tausend Beobachtungen, so dass diese Tafeln als wahres alleiniges Eigenthum des Herrn \textsc{Burckhardt} anzusehen sind. Mit Recht konnte er hoffen, dass auf diese Weise die neuen Tafeln auch in Rücksicht auf \emph{Genauigkeit} noch einigen Vorzug erhalten würden, und in der That bestätigt dies die Vergleichung von drei hundert Beobachtungen, welche das Französische Büreau der Meereslänge sowohl mit den \textsc{Burckhardt}'schen, als mit den \textsc{Bürg}'schen Tafeln anstellen liess. 167 zu Greenwich und auf der kaiserlichen Sternwarte zu Paris beobachtete Längen gaben die Summe der Quadrate der Fehler nach den \textsc{Burckhardt}'schen Tafeln $= 4602^{\prime\prime}$, nach den \textsc{Bürg}'schen hingegen $= 7083^{\prime\prime}$; 137 andere in Paris auf der kaiserl. Sternwarte und auf der Militairschule beobachtete Längen gaben die Summe der Quadrate der Fehler nach \textsc{Burckhardt}'s Tafeln $4182^{\prime\prime}$, nach \textsc{Bürg}'s Tafeln $6439^{\prime\prime}$. Auch die Breiten stimmten, wie der Verfasser versichert, besser mit seinen eigenen Tafeln, als mit den \textsc{Bürg}'schen: die Grösse der Abweichung ist aber hier nicht angegeben. Wir hätten gewünscht, die Resultate dieser sämmtlichen Vergleichungen hier einzeln abgedruckt zu finden; theils wäre dadurch die Ueberzeugung von der hohen gegenwärtigen Vollkommenheit der Mondstafeln noch anschaulicher geworden, theils würde dadurch die künftige Prüfung, ob diese Vollkommenheit durch Hinzufügung einer oder der andern neuen Gleichung noch Etwas gewinnt, ungemein erleichtert sein. Ueberhaupt hätten wir in der Einleitung vor diesen Tafeln etwas mehr Ausführlichkeit gewünscht; wir sind zwar übrigens keineswegs für die weitläufigen Anweisungen, in welchen manche Verfasser von Tafeln allbekannte Dinge zum Ueberdruss wiederholen: aber das, was neuen Tafeln eigenthümlich ist, in der Kürze, aber doch vollständig und ausdrücklich, angezeigt zu finden, scheint uns doch ein billiger Wunsch, wenn es gleich nicht schwer ist, dies durch Analysirung der Tafeln selbst heraus zu finden.

Der vornehmste Unterschied der Form dieser Tafeln von derjenigen, welche seit \textsc{Tobias Meyer} von \textsc{Mason}, \textsc{Triesnecker} und \textsc{Bürg} beibehalten war, besteht darin, dass nicht die wahren, sondern die mittleren Sonnenlängen zum Grunde liegen. Auch Länge des Knoten und Perigeum werden hier nicht erst durch eine von der Sonnen-Anomalie abhängige Gleichung verbessert. Dagegen ist die Evection von den übrigen kleinen Gleichungen getrennt. Die Anzahl der kleinen Gleichungen, deren Argumente\par
\GaussVIGathering{VI}{114}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{559}%
\makebox[12mm][l]{{\large\bfseries 554}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent alle, unabhängig von einander, unmittelbar aus der Tafel leicht entnommen werden, beträgt, die Nutation und zwei Störungsgleichungen von der Venus und dem Jupiter eingeschlossen, jetzt 32; hiermit wird das mittlere Argument der Evection verbessert; die Summe jener 32 Gleichungen und der Evection verbessert die Anomalie; die Summe der 32 Gleichungen, der Evection und der Mittelpunktsgleichung verbessert das Argument der Variation; und diese nebst den vorigen 34 Gleichungen, mit der mittlern Länge vereinigt, gibt die wahre Länge in der Bahn, die dann noch auf die Ekliptik reducirt wird. Bei den Argumenten der Evection, der Mittelpunktsgleichung, der Variation und bei der mittlern Länge muss zugleich noch die Säculargleichung zugezogen werden; mit der letztern ist die bekanntlich empirisch bestimmte kleine Ungleichheit von langer Periode in den Epochen für das 19. Jahrhundert vereinigt; bei andern Jahrhunderten muss man beide nach einer am Ende hinzugefügten besondern Tafel getrennt berechnen. In Rücksicht dieser kleinen Gleichung hält \textsc{Laplace} jetzt für das wahrscheinlichste, dass sie dem Cosinus der doppelten Länge des Mondsknoten, plus der Länge des Perigäum proportional sei, die Länge der Periode ist sonach 175 Jahre, der Coëfficient wird $= 12^{\prime\prime}5$ gesetzt, und ihr Ursprung liegt in einer vorausgesetzten Ungleichheit der nördlichen und südlichen Erd-Hemisphäre. Es ist zu wünschen, dass die Theorie in Beziehung auf diesen wichtigen Punkt noch mehr vervollkommnet werden möge. In den \textsc{Bürg}'schen Mondstafeln war diese Gleichung dem Sinus jenes Arguments weniger der dreifachen Länge des Sonnenperigäum proportional, und ihr Coëfficient $= 14^{\prime\prime}$ angenommen. Bei der Horizontal-Parallaxe hat sich Hr. \textsc{Burckhardt} ganz an die \textsc{Laplace}'sche Theorie gehalten; das Verhältniss derselben zum Horizontalhalbmesser des Mondes gründet sich auf die in den Vollmonden beobachtete Dauer der Durchgänge durch den Meridian. --- Am Schlusse des Werks sind noch ein Paar von Hrn. \textsc{Burckhardt} neu entwickelte Formeln angehängt, die mit Vortheil zur Berechnung der Neu- und Vollmonde angewandt werden können.

\par\bigskip
\hypertarget{native-559-lower}{}\label{native-559-lower}
\begin{center}
\parbox{.76\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 8. Seite 873..876. 1813 Juni 3.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Connaissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1813, publiée par le bureau des longitudes. Juillet 1811. Paris. 228 Seiten in Octav.

\emph{Connaissance des tems etc.} pour l'an 1814. Avril 1812. 240 Seiten.

Die Tafel für die geographische Lage der vornehmsten Oerter der Erde hat besonders durch die Benutzung der auf den Reisen von \textsc{Dentrecasteaux}, von \textsc{Humboldt} und von \textsc{Krusenstern} gemachten Bestimmungen an Umfang wieder beträchtlich gewonnen, so dass sie in dem Jahrgange für 1814 über 1600 Artikel, und folglich über 100 mehr enthält, als in dem Jahrgange für 1812. Die \emph{Zusätze} zu diesen beiden Jahrgängen sind diesmal nicht zahlreich. Der Jahrgang 1813 enthält blos zwei kleine Aufsätze von \textsc{Laplace}. In dem ersteren gibt er eine wichtige Bereicherung der Theorie der so genannten Methode der kleinsten Quadrate, indem er durch eine künstliche Analyse zeigt, dass bei derjenigen Combination der Grundgleichungen, welche diese Methode vorschreibt, der zu befürchtende mittlere Fehler in den Resultaten ein Minimum wird, so bald die Anzahl der Grundgleichungen sehr gross ist, das Gesetz der Wahrscheinlichkeit der Fehler sei, welches es wolle. Umständlicher ist diese Untersuchung in dem unlängst erschienenen grössern Werke des Verf. über die Wahrscheinlichkeitsrechnung ausgeführt. Der andere Zusatz betrifft die Mondsgleichung von langer Periode, deren Nothwendigkeit man aus der Disharmonie zwischen den für 1692, 1756, 1779 und 1801 herausgebrachten Epochen der mittleren Mondslänge\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{560}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 555}}\par\medskip
\noindent geschlossen hat, ohne sie bisher ganz befriedigend in der Theorie nachweisen zu können. In den \textsc{Bürg}schen Mondstafeln war sie dem Producte des Sinus der doppelten Länge des Mondsknoten plus der Länge des Mondsperigeum weniger der dreifachen Länge des Sonnenperigeum proportional, und ihr Coëfficient $= -14^{\prime\prime}$ angenommen worden. \textsc{Laplace} kündigt jetzt an, dass er überwiegende Gründe habe (über welche er sich aber nicht näher erklärt), sie dem Cosinus der doppelten Länge des Mondsknoten plus der Länge des Mondsperigeum proportional zu setzen, und bestimmt ihren Coëfficienten $= -13^{\prime\prime}96$. (\textsc{Burckhardt} hat in seinen neuen Mondstafeln, wie wir bereits bei deren Anzeige bemerkten. dieselbe Form zum Grunde gelegt und den Coëfficienten $= -12^{\prime\prime}5$ angenommen.) Wir sehen mit Verlangen der ausführlicheren Darstellung der theoretischen Untersuchungen des Verf. über diese delicate Frage entgegen.

Die Zusätze zu dem Jahrgange 1814 sind folgende: 1) Ueber den Ursprung der Cometen, von \textsc{Lagrange}. Der grosse (den Wissenschaften seitdem, wenn gleich in hohem Alter, doch noch immer zu früh, durch den Tod entrissene) Geometer dehnt hier die bekannte \textsc{Olbers}'sche Hypothese über den Ursprung der neuen Planeten auf die Cometen aus, und entwickelt mit derjenigen Eleganz, die man immer von ihm gewohnt war, die Bedingungen, unter denen ein von einem Planeten, der sich in einer Kreisbahn bewegte, fortgeschleudertes Fragment eine parabolische Bahn beschreibt. Die Grenzen der relativen Geschwindigkeit, womit der werdende Comet fortgestossen wird, sind, wie man leicht sich überzeugt (\textsc{Lagrange} hat es indess nicht bestimmt ausgesprochen), $\BareRoot{2}-1$ und $\BareRoot{2}+1$, die Geschwindigkeit des Planeten als Einheit angesehen; merkwürdig ist aber der hier von \textsc{Lagrange} aufgestellte (gleichfalls leicht zu beweisende) Satz, dass die Geschwindigkeit $\BareRoot{3}$ die Scheidewand zwischen den rechtläufigen und rückläufigen Cometen bildet, so dass ein (in Beziehung auf die Bahn des Planeten) rechtläufiger eine kleinere, der rückläufige eine grössere erfordert. Denkt man sich einen Planeten in einer hundert Mal so grossen Entfernung, wie unsere Erde, der durch die Wirkung eines in seinem Innern plötzlich, durch was immer für Ursachen, frei werdenden elastischen Fluidum in mehrere Stücke zersprengt würde, so brauchte die Explosion nur so stark zu sein, dass sie eine zwölf oder funfzehn Mal so grosse Geschwindigkeit, wie die einer 24pfündigen Kanonenkugel, ertheilen könnte, um elliptische oder parabolische Cometen nach allen möglichen Dimensionen und nach \emph{allen möglichen Richtungen hervorzubringen}. Dieser letztern Behauptung müssen wir indess widersprechen; es könnten auf diese Art nur solche Cometen entstehen, deren Knotenlinie auf der vorigen Planetenbahn mit der Apsidenlinie sehr nahe zusammenfällt, wenn sie in ihrer Sonnennähe bis in die Region der Erdbahn herabkommen sollen. Allein von den sämmtlichen bisher berechneten Cometenbahnen ist nur ein kleiner Theil von der Art, dass die Möglichkeit einer solchen Entstehungsart zugestanden werden könnte. Praktische Astronomen werden überhaupt schwerlich geneigt sein, in Cometen, deren ganzes Ansehen auf eine durchaus verschiedene physische Beschaffenheit hindeutet, Stücke von festen Planetenkörpern zu erkennen. 2) Einige Notizen aus \textsc{Krusenstern}'s Reise um die Welt. 3) Eine sehr bequem angeordnete Tafel zur Verwandlung der Sternzeit in mittlere Sonnenzeit, von \textsc{Burckhardt}. 4) Auszug aus den meteorologischen Beobachtungen zu Paris im Jahre 1809. Am Schlusse beider Jahrgänge, wie gewöhnlich, das Verzeichniss der Mitglieder des Längen-Büreau.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{561}%
\makebox[12mm][l]{{\large\bfseries 556}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\begin{center}
\parbox{.84\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 95. Seite 945..952. 1813 Juni 14.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Effemeridi astronomiche di Milano per l'anno bisestile} 1812 \emph{calcolate da} \textsc{Francesco Carlini e Carlo Brioschi}. \emph{Con appendice.} 1811. Della reale stamperia. Milano. Der Kalender 124 Seiten, die Zusätze eben so viel, in klein Quart.

\emph{Effemeridi astronomiche di Milano per l'anno} 1813 u. s. f. 1812. Der Kalender 95 Seiten, die Zusätze 136 Seiten in klein Quart.

Wenig bekannt sind bei uns die Mailänder astronomischen Ephemeriden, obgleich dieselben sowohl durch ihre musterhafte Einrichtung, als durch ihre gehaltreichen Zusätze allen ähnlichen, gegenwärtig erscheinenden, Werken den Rang streitig machen. Schade nur, dass sie immer nur kurze Zeit vor Anfang des Jahres, für welches sie bestimmt sind, erscheinen, und daher bei uns gewöhnlich erst im Laufe desselben anlangen. Möchten doch in dieser Hinsicht sich die Herausgeber Hrn. \textsc{Bode} zum Muster nehmen, welcher seine Jahrbücher immer mehr als zwei Jahre vorher erscheinen lässt!

Die Einrichtung des Kalenders ist folgende. Vorausgeschickt sind, ausser dem Schlüssel der Abbreviaturen und einigen Notizen, die sich auf die Zeitrechnung und Kirchenfeste beziehen, eine allgemeine Anzeige der Finsternisse, die scheinbare Schiefe der Ekliptik, und die Nutation der Aequinoctialpunkte in der Länge, beide mit Inbegriff der Solarnutation. Dann folgen die einzelnen Monate, jedem sind 6 Seiten gewidmet. Die erste Seite liefert die Mondsphasen, die Zusammenkunft des Mondes mit Fixsternen, wirkliche Bedeckungen derselben vom Monde, nahe Zusammenkünfte der Planeten mit Fixsternen, und sonst merkwürdige Momente im Planeten- und Sonnenlauf; endlich die Finsternisse der Jupiterstrabanten in mittlerer Zeit. Die zweite Seite zeigt den Abstand der Tage vom Anfang des Jahres, und die Wochentage, mittlere und Sternzeit im wahren Mittage, Sternzeit im mittleren Mittage, Aufgang und Untergang der Sonne. Die dritte Seite enthält die Länge der Sonne, auf Zehntel von Secunden mit grösster Sorgfalt berechnet, die gerade Aufsteigung der Sonne in Bogen, ihre Declination, und die Logarithmen ihres Abstandes von der Erde mit sechs Decimalen, letztern für alle einzelne Tage, welches ein sehr grosser, diesen Ephemeriden eigenthümlicher, Vorzug ist. Die vierte und fünfte Seite ist dem Monde gewidmet, und liefert Länge, Breite, Horizontalparallaxe und Durchmesser desselben sowohl für Mittag als für Mitternacht, die Culminationszeit, Aufgang und Untergang (nur in Zeitminuten), und die Declination für den Durchgang durch den Meridian in Bogenminuten. Auf der sechsten Seite endlich sind für die einzelnen Tage des Monats die Configurationen der Jupiterstrabanten abgebildet. Dann folgen Halbmesser der Sonne, Culminationsdauer derselben und Länge des Mondsknoten von 6 zu 6 Tagen durch das ganze Jahr fortlaufend, und hierauf die Bewegungen der einzelnen zehn Planeten: dass letztere nicht stückweise nach den einzelnen Monaten, sondern in Einer Uebersicht für das ganze Jahr zusammengestellt sind, finden wir sehr zweckmässig. Mercur, Venus, Mars füllen jeder zwei Seiten, da die Angaben für dieselben von 6 zu 6 Tagen durch das ganze Jahr fortlaufen; Ceres, Pallas, Juno, Vesta, Jupiter, Saturn und Uranus nur halb so viel, indem die Oerter der vier erstern nur für die Zeit ihrer Sichtbarkeit, die der letztern nur von 12 zu 12 Tagen angesetzt sind. Bei jedem einzelnen Planeten wird (auf Minuten) angegeben Länge, Breite, gerade Aufsteigung (in Zeitminuten), Declination, Aufgang, Culmination und Untergang. Dürften wir uns hierbei noch einen Wunsch erlauben, so wäre es, dass die geraden Aufsteigungen bis auf Bogenminuten genau angesetzt sein möchten (welches besonders bei den neuen Planeten von Wichtigkeit ist), und dass ausserdem den Abständen der Planeten von der Erde eine eigene Columne gewidmet wäre, die besonders für die Berechnung der Aberration, so wie für die\par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[2]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries #1}\hfill
      {\normalsize\bfseries\textls[90]{#2}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{562}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries EFFEMERIDI ASTRONOMICHE\par}%
\makebox[12mm][r]{{\large\bfseries 557}}\par\nobreak\medskip
\noindent Parallaxe, scheinbaren Durchmesser und andere Zwecke nützlich sein würden, und wofür, um Raum zu gewinnen, der Aufgang und der Untergang der Planeten, je nachdem sie in den Abend- oder Frühstunden culminiren, wegfallen könnte, so wie die Columne für die Länge etwas schmaler ausfallen würde, wenn diese nicht in Zeichen, Graden und Minuten, sondern nur in Graden und Minuten abgedruckt wäre. Noch bemerken wir, dass die geraden Aufsteigungen der Pallas im Jahre 1813, sowie die davon abhängenden Culminations-Zeiten, durch einen Rechnungsfehler alle falsch sind, und dass für jene die Complemente zu 42 Stunden genommen werden müssen. --- Zuletzt sind noch die Bedeckungen der Fixsterne nach den Rechnungen der Florenzer Astronomen mitgetheilt, eben so, wie sie alljährlich auch in der Monatl. Correspondenz abgedruckt werden. Ausser diesen stehenden Artikeln sind, in dem Jahrgange für 1812, dem Kalender noch beigefügt: Ein Verzeichniss aller in Mailand sichtbaren Sterne über der fünften Grösse, nach \textsc{Piazzi} auf 181c reducirt (zusammen 596), und die \textsc{Gauss}ischen Tafeln für Aberration und Nutation, nebst einer kleinen Tafel für die Solarnutation.

Unter den \emph{Zusätzen} zum Jahrgange 1812 nehmen die Beobachtungen von Zenithdistanzen der Sonne und Fixsterne im Meridian, mit einem neuen Wiederholungskreise, von \textsc{Barnabas Oriani}, den ersten Platz ein. Voraus geschickt ist eine lehrreiche Beschreibung des unvergleichlichen Instruments, eines dreifüssigen \textsc{Reichenbach}'schen Kreises mit stehender Säule (Preis 3000 Gulden). Die zweijährigen, mit diesem Instrumente angestellten und in den beiden Jahrgängen 1812 und 1813 abgedruckten, Beobachtungen enthalten für die Sterndeclinationen, für die Theorie der Bewegung der Sonne, und für die Theorie der astronomischen Strahlenbrechung, einen Schatz von Erfahrungen, den wir bald ganz so, wie er es verdient, benutzt wünschen. --- Beobachtungen zur Bestimmung der Solstitien und der Schiefe der Ekliptik in den Jahren 1810 und 1811, von \textsc{Angelo Cesaris}. Während \textsc{Oriani} das Wintersolstitium von 1810, und das Sommersolstitium von 1811, mit dem dreifüssigen \textsc{Reichenbach}'schen Kreise beobachtete, bediente sich \textsc{Cesaris} zu demselben Zwecke des achtfüssigen Mauerquadranten. So wie die beiderseitigen Resultate hier mitgetheilt sind, stimmen sie innerhalb einiger Zehntel der Secunde überein; wir hätten nur dabei eine Erklärung darüber gewünscht, auf welchem Wege der Collimationsfehler des Quadranten ausgemittelt worden ist, welchen \textsc{Cesaris} in beiden Solstitien $= -1^{\prime\prime}5$ annimmt. Auch deuten diese Beobachtungen auf keine Verschiedenheit der Schiefe in dem Winter- und Sommersolstitium hin, welche einige Astronomen gefunden haben wollen, da die von \textsc{Cesaris} unter Voraussetzung von einerlei Schiefe abgeleitete Polhöhe $45^{\circ} 28^{\prime} 0^{\prime\prime}20$ sehr nahe mit der auf anderem Wege gefundenen übereinstimmt. --- Ueber den Grad der Convergenz der verschiedenen Reihen, welche die Ungleichheiten der Mondslänge darstellen, von \textsc{Franz Carlini}. Ein ungemein schätzbarer Aufsatz! Es werden hier drei Ausdrücke für die Mondsungleichheiten zusammengestellt; der erste nach \textsc{Tobias Mayer}'s Form, wonach die \textsc{Bürg}'schen Tafeln berechnet sind; der zweite, aus dem ersten von \textsc{Laplace} abgeleitet, in der Form, wie \textsc{Laplace}'s Theorie diese Ungleichheiten gegeben hat, d. i. als Functionen der wahren Mondslänge; der dritte, von \textsc{Carlini} aus dem ersten berechnete, in der Form, in welche schon \textsc{Lambert} und \textsc{Schulze} die \textsc{Mayer}'schen und \textsc{Mason}'schen Gleichungen gebracht hatten, d. i. blos als Functionen der mittlern Bewegungen. Wir würden diese letztere Form allen andern vorziehen, wenngleich der Ausdruck etwas langsamer convergirt, als die beiden ersten. Es wäre zu wünschen, dass \emph{alle} Coëfficienten desselben unmittelbar aus einigen Tausend Beobachtungen abgeleitet würden, was freilich nur die Astronomen mit Vortheil ausführen könnten, denen die Vorarbeiten \textsc{Bürg}'s oder \textsc{Burckhardt}'s dabei zu Gebote ständen: an 100 aus Sternbedeckungen abgeleiteten Mondsörtern hat \textsc{Carlini} die Prüfung selbst vorgenommen und durchaus gute Uebereinstimmung gefunden. Merkwürdig ist die hier von \textsc{Carlini} gefundene Bestätigung einer neuen, schon früher von \textsc{Burckhardt} aufgestellten, aber jetzt nicht in dessen neuen Tafeln aufgenommenen, Gleichung, die sich zuerst in der Gestalt einer Ungleichheit der Excen-\par
\GaussVIGathering{VI.}{115}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{563}%
\makebox[12mm][l]{{\large\bfseries 558}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent tricität mit einer langen Periode ankündigt. --- Ueber den Einfluss der Aenderungen der Temperatur auf die Bewegungen des Pendels, von \textsc{Carl Brioschi}. Eine Untersuchung, die der Verfasser mit einem grössern Aufwande von Kunst durchgeführt hat, als sie bedurft hätte. Im Wesentlichen besteht das Resultat doch nur darin, dass in einem gewissen Zeitintervall ein Pendel, dessen Länge bei veränderlicher Temperatur eine veränderliche Länge hat, gerade eben so viele Schwingungen macht, als es mit constanter Länge bei dem mittlern Thermometerstande gemacht haben würde. --- Zuletzt noch einige in Mailand und Rom von \textsc{Carlini} und \textsc{Oriani} in den Jahren 1808 und 1810 beobachtete Sternbedeckungen.

Die Zusätze zu dem Jahrgange 1813 fangen an mit der schon oben erwähnten Fortsetzung der mit dem dreifüssigen \textsc{Reichenbach}'schen Kreise beobachteten Zenithdistanzen. --- Ueber das periodische Schwanken der Gebäude, von \textsc{Angelo Cesaris}. Man weiss längst, wie wenig man sich auf die unverrückte Lage solcher astronomischen Instrumente, die eine feste Aufstellung erfordern, verlassen könne, wenn sie zumal in beträchtlicher Erhöhung über der Erde mit den Aussenmauern des Gebäudes in Verbindung stehen, auf welche Temperatur und Feuchtigkeit ihre unmittelbaren Einwirkungen äussern, und wie wichtig es daher bei Anlegung einer neuen Sternwarte sei, solchen Instrumenten zu ebener Erde eine vollkommen feste, von den äussern Mauern ganz unabhängige, Basis zu geben. Die übrigens mit so vortrefflichen Instrumenten ausgerüstete Sternwarte Brera in Mailand hat diesen Vorzug nicht, und die Schwankungen des Gebäudes zeigen sich an dem Mauerquadranten und Passageninstrumente sehr bestimmt und stark. Wenn das in einer Entfernung von 3000 Toisen errichtete Meridianzeichen von dem Verticalfaden des Passageninstruments Morgens vor Sonnenaufgang berührt wird, so entfernt sich späterhin dieser immer mehr östlich von jenem bis nach Mittag, wo der Abstand an heitern Wintertagen auf 5 bis 6 Secunden, an heitern Sonnentagen aber auf 30 Secunden geht. Unter übrigens gleichen Umständen ist die Veränderung bei bedecktem Himmel und sich fast gleich bleibender Temperatur am geringsten oder ganz unmerklich, hingegen am grössten bei Sonnenschein und starker Temperaturveränderung. --- Ueber die Formeln für die Parallaxe und Breite des Mondes, von \textsc{Franz Carlini}: eine Fortsetzung des Aufsatzes im vorhergehenden Bande. Die Formel für die Parallaxe wird auf ähnliche Art, wie die für die Ungleichheiten der Länge, in eine andere verwandelt, die blos von mittlern Bewegungen abhängt; einen ähnlichen Ausdruck hat \textsc{Carlini} für den Logarithmen der Parallaxe entwickelt. Hingegen hat er den Ausdruck der Breite nicht auch auf dieselbe Art umgeformt, weil diese gar zu ungeschmeidig und langsam convergirend ausgefallen sein würde, und \textsc{Carlini} begnügt sich damit, ein sehr einfaches Verfahren anzugeben, wie Tafeln bequem für die \textsc{Laplace}'sche Form (in Functionen der wahren Länge) eingerichtet werden könnten. Aus mehreren Gründen hätten wir doch gewünscht, dass Carlini auch bei diesem Element, \emph{nur mit Ausschluss der beiden ersten Glieder} 
\[
18540^{\prime\prime}25\sin\delta + 12^{\prime\prime}56\sin 3\delta
\]
jene Verwandlung vorgenommen hätte; jene Unbequemlichkeit wäre alsdann weggefallen, und die Analogie zwischen den Formeln für die Ungleichheiten des Mondes und denen für die Ungleichheiten der Planeten wäre dadurch vollständig geworden. Inzwischen kann diese Verwandlung leicht nachgeholt werden. --- Opposition des Saturn im Jahre 1811, beobachtet von \textsc{Carl Brioschi}. --- Auszug aus den meteorologischen Beobachtungen auf der Mailänder Sternwarte im Jahre 1809, von \textsc{Angelo Cesaris}.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{564}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries DE LINDENAU:\enspace MERCUR.\par}%
\makebox[12mm][r]{{\large\bfseries 559}}\par\nobreak\medskip
\begin{center}
\parbox{.80\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 107. Seite 1065..1069. 1813 Juli 5.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Herr \textsc{von Lindenau}, correspondirendes Mitglied der königl. Societät der Wissenschaften, welcher sich bereits durch seine Venus- und Marstafeln um die Planetentheorie verdient gemacht hat, ertheilte in einem Schreiben vom 20. Juni d. J. an den Professor \textsc{Gauss} eine vorläufige Nachricht von einer ähnlichen, nicht weniger wichtigen, dritten Arbeit über den \emph{Mercur}, welche er seit kurzem vollendet hat. Es haben zwar die verdienstlichen Bemühungen von \textsc{Lalande}, \textsc{Oriani} und \textsc{Triesnecker} die Theorie der Mercursbahn bereits zu einem hohen Grade von Vollkommenheit gebracht. Allein dessen ungeachtet war es wegen mancher Hülfsmittel, die, in practischer und theoretischer Hinsicht, theils nicht benutzt worden, theils neu hinzugekommen sind, nicht unwahrscheinlich, dass eine neue Bearbeitung dieses Gegenstandes, mit sorgfältiger Berücksichtigung alles dessen, was die heutige Astronomie zu diesem Behuf Dienliches darbietet, noch Aenderungen und Verbesserungen der vorhandenen Bestimmungen gewähren werde. Dieser Grund, verbunden mit der Hoffnung, durch eine genaue Vergleichung der durch die Theorie gegebenen Störungen der elliptischen Mercursbahn mit den aus den Beobachtungen folgenden eine neue und zuverlässige Bestimmung der Venusmasse herleiten zu können, war es hauptsächlich, was Hrn. \textsc{von Lindenau} zu seiner neuen Bearbeitung dieses Gegenstandes veranlasste. Die Details dieser Untersuchungen, wovon wir hier nur einige Endresultate beibringen, werden den Astronomen in einem, in wenig Wochen im Druck erscheinenden, Werke dargelegt werden, unter dem Titel: \emph{Investigatio nova orbitae a Mercurio circa Solem descriptae: accedunt tabulae Planetae ex elementis recens correctis et ex theoria gravitatis ill. de la Place constructae, auctore} \textsc{Bernhardo de Lindenau}.

Dem vorher angedeuteten Zwecke der Untersuchung gemäss, zerfällt diese in vier Abschnitte. In den beiden ersten werden die seit 1631 beobachteten Mercursdurchgänge, in den letztern neuere geocentrische Beobachtungen, discutirt und zur Bahnbestimmung benutzt. Ein doppeltes Verfahren ward auf die Mercursdurchgänge in Anwendung gebracht. Erstens konnte daraus Knoten, Knotenbewegung und Neigung bestimmt werden, und dann erlaubte zweitens das Eigenthümliche der Mercursbahn, vermöge dessen alle Durchgänge in einerlei Knoten nahe in denselben Punkten der Bahn Statt finden, die durch die Durchgänge gegebenen heliocentrischen Längen in der Ekliptik auf mittlere in der Bahn zu reduciren, ohne dass die Differenzen zweier durch andere Elemente, als durch die mittlere jährliche Bewegung und die jährliche Aenderung des Aphelium afficirt und wesentlich irrig gemacht werden könnten. Doch muss man zu Anwendung dieses Verfahrens allerdings eine schon genäherte Kenntniss der Mercursbahn besitzen, wie dies denn jetzt wirklich der Fall war. Zu der erstern Bestimmung, die vorzüglich eine genaue Kenntniss der geocentrischen Breite erforderte, konnten nur zwölf Durchgänge benutzt werden, und aus den siebenzehn, die überhaupt von dem Verfasser discutirt und berechnet worden sind, wurden funfzehn Combinationen gebildet, die ihm zu numerischer Entwickelung und Anwendung des zweiten Verfahrens am vortheilhaftesten geeignet schienen. Die Vergleichung der hieraus erhaltenen jährlichen Aenderungen des Knotens und der Sonnenferne mit den durch die Theorie gegebenen, deren Werthe hauptsächlich von der Venusmasse abhängen, gab die beiden ersten Gleichungen zu deren Bestimmung an die Hand.

Die aus den nur erwähnten siebenzehn Durchgängen hergeleiteten heliocentrischen Mercurslängen, nebst hundert von \textsc{Maskelyne} und \textsc{Piazzi} beobachteten geocentrischen Längen, dienten zur Bestimmung der eigentlich elliptischen Elemente der Mercursbahn. Da für Neigung und Knoten schon vorher genäherte Werthe erhalten worden waren, so konnten diese, auf die Reduction nur geringen\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{565}%
\makebox[12mm][l]{{\large\bfseries 560}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Einfluss habenden, Elemente zuerst ohne Bedenken unberücksichtigt bleiben. Die Differenzen der beobachteten und berechneten Längen wurden durch eine Function der Correctionen der Epoche, der mittlern Bewegung, der Excentricität, der Sonnenferne und der Venusmasse ausgedrückt, und so 117 Bedingungsgleichungen formirt, aus denen die Correctionen der zum Grunde gelegten Elemente nach der Methode der kleinsten Quadrate hergeleitet wurden. Daraus ergab sich dann auch die dritte Gleichung für den Werth der Venusmasse. Die Formation der Bedingungsgleichungen aus den geocentrischen Längen erforderte Vorsicht und Schärfe, indem hier, wo der heliocentrische Fehler in den grössten Elongationen (in denen Mercur hauptsächlich und fast einzig beobachtet ist), durch Reduction auf den geocentrischen Ort sehr vermindert wird, kleine Fehler in den beobachteten geocentrischen Längen die gesuchten Correctionen der Elemente stark ändern. Diesen Einfluss der Beobachtungsfehler glaubt der Verf. durch die Anzahl der Beobachtungen eliminirt, und den der Sonnenörter auf die berechneten Längen durch jedesmalige Verbesserung der Sonnentafeln aus gleichzeitigen Beobachtungen, vermieden zu haben.

Mit diesen verbesserten Elementen wurden die beobachteten geocentrischen Breiten auf heliocentrische reducirt, und aus deren Vergleichung mit den berechneten hundert Bedingungsgleichungen formirt, welche Neigung und Knoten gaben. Der Wunsch, die Neigung für eine frühere Epoche zu bestimmen, und sonach aus deren beobachteter Säcularänderung noch eine vierte Gleichung für die Venusmasse zu erhalten, wurde durch Mangel tauglicher Beobachtungen vereitelt.

Die Endresultate dieser Untersuchungen waren folgende:

Wird die Venusmasse, wie sie \textsc{Laplace} (Mécan. Céleste T.\,3. p.\,61) annimmt, $= 1$ gesetzt, so ist die verbesserte, wie sie aus den erwähnten drei Gleichungen folgt, $= 1{,}0974 = \frac{1}{849132}$ der Sonnenmasse. Mit dieser Masse sind alle periodischen und Säcularstörungen berechnet worden.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l c r@{\;}r@{\;}r@{}}
Epoche 1750 Meridian von Seeberg & $.\;.\;.\;.\;.\;.$ & $253^{\circ}$ & $5^{\prime}$ & $17^{\prime\prime}1$\\
Mittlere jährliche Bewegung & $.\;.\;.\;.\;.\;.\;.\;.$ & $53$ & $43$ & $3.613$\\
Sonnenferne 1750 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $253$ & $33$ & $24.3$\\
Excentricität 1800 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$0.2056163$}\\
Halbe grosse Axe & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$0.3870988$}\\
Knoten 1750 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $75^{\circ}$ & $22^{\prime}$ & $0^{\prime\prime}96$\\
Neigung der Bahn 1800 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $7$ & $0$ & $5.9$\\
Säcularänderung der Sonnenferne & $.\;.\;.\;.\;.\;.\;.$ & $+1$ & $33$ & $22.9$\\
\quad —\quad —\quad des Knoten & $.\;.\;.\;.\;.\;.\;.\;.$ & $+1$ & $10$ & $15.1$\\
\quad —\quad —\quad der Excentricität & $.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$+0^{\prime\prime}791$}\\
\quad —\quad —\quad der Neigung & $.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$+18.380$}\\
\end{tabular}\end{center}

{\rightskip=0pt plus 3em Sämmtliche hundert in die Bedingungsgleichungen aufgenommene beobachtete geocentrische Oerter werden durch diese Elemente äusserst befriedigend dargestellt, und eben dies ist bei funfzig neuern, von \textsc{Bouvard} in Paris und vom Verf. selbst auf der Seeberger Sternwarte angestellten Mercursbeobachtungen, die nicht mit zur Begründung der Elemente dienten, der Fall, so dass man zu der Hoffnung vollkommen berechtigt ist, dass diese Bestimmungen die Mercursbewegungen auch in den nächsten Jahrzehnten mit dem Himmel übereinstimmend darstellen werden.\par}

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{566}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PHILOSOPHICAL TRANSACTIONS.\par}%
\makebox[12mm][r]{{\large\bfseries 561}}\par\nobreak\medskip
\begin{center}
\parbox{.86\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 19. Seite 188..189. 1814 Januar 31.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Die königl. Academie der Wissenschaften in Berlin hatte die genaueste Bestimmung der Grösse der Präcession zum Gegenstande einer Preisfrage gemacht: sie hat der Arbeit des Hrn. \textsc{Bessel} darüber den Preis zuerkannt. Niemand konnte auch in der That diese Bestimmung mit glücklicherm Erfolg übernehmen, als Hr. \textsc{Bessel}, welcher seit sechs Jahren an einer vielseitigen Discussion der \textsc{Bradley}-schen Beobachtungen gearbeitet hat. Er hat zu diesem Behuf 4585 Sternbestimmungen angewandt, und wir glauben den Astronomen einen wichtigen Dienst zu leisten, wenn wir das von ihm gefundene Endresultat für eine Grösse, welche sie täglich nöthig haben, hier mittheilen.

\begin{center}\fontsize{8}{11}\selectfont\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l@{\hspace{4pt}}l@{}}
Lunisolarpräcession $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $= 50^{\prime\prime}35330 - 0^{\prime\prime}0002435890\,(t-1800)$ \\
Beobachtete allgemeine Präcession $.\;.\;.\;.\;.\;.$ & $50.18924 + \mathrm{c}.0002442966\,(t-1800)$ \\
Constante bei der Präcession in Gerader Aufsteigung & $46.01058 + 0.0003590677\,(t-1800)$ \\
Constante bei der Präcession in Declination $.\;.$ & $20.04966 - 0.0002135621\,(t-1800)$ \\
\end{tabular}\end{center}

Von der von \textsc{Triesnecker} bemerkten Erscheinung, dass die Bewegungen an einigen Punkten des Himmels auf eine ungleiche Präcession deuten sollen, hat Herr \textsc{Bessel} keine deutliche Spur bemerkt.

\par\bigskip
\GaussNewcommand{\ObservedWollastonDenominator}{\hbox{\vrule width0pt height4.600000bp depth0pt\pdfliteral{q 0 g 2.453333 4.600000 m 2.146667 4.293333 l 2.453333 3.986667 l 2.453333 3.373333 l 1.840000 2.760000 l 1.226667 2.760000 l 1.226667 2.453333 l 0.613333 1.840000 l 0.306667 1.840000 l 0.000000 1.533333 l 0.000000 0.613333 l 0.613333 0.000000 l 3.373333 0.000000 l 3.986667 0.613333 l 3.986667 0.920000 l 4.293333 1.226667 l 4.293333 1.533333 l 3.986667 1.840000 l 3.986667 2.146667 l 3.680000 2.146667 l 3.373333 2.453333 l 3.373333 3.066667 l 3.680000 3.373333 l 3.680000 3.986667 l 3.066667 4.600000 l h 1.226667 2.146667 m 1.533333 2.453333 l 1.840000 2.453333 l 2.453333 1.840000 l 2.453333 1.226667 l 1.840000 0.613333 l 1.226667 1.226667 l h f* Q}\kern4.293333bp}}

\hypertarget{native-566-lower}{}
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 27. Seite 269..272. 1814 Februar 14.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Philosophical Transactions of the Royal Society of London} for the Jear 1813. 
IV und 304 Seiten. Meteorological Journal und 8 Seiten Index in Quart.

\emph{Beobachtung der Sommersolstitien von} 1812 \emph{und} 1813, \emph{und des Wintersolstitiums} 1812, \emph{auf der königl. Sternwarte zu Greenwich}, von J. \textsc{Pond} (drei Aufsätze). Das Instrument, womit diese Beobachtungen angestellt wurden, ist ein von \textsc{Troughton} verfertigter sechsfussiger Muralkreis, von welchem Herr \textsc{Pond} in der Folge eine ausführliche Beschreibung zu geben verspricht. Aus den wenigen Notizen, die hier davon mitgetheilt werden, sieht man, dass das Charakteristische desselben darin besteht, die Bögen des himmlischen Meridians ohne eine Beziehung auf das Zenith zu messen, daher er auch weder ein Bleiloth noch ein Niveau hat. Die Bestimmung der Stellung des Zenithpunkts im Meridian wird lediglich dem Zenithsector vorbehalten. Was hier von der Genauigkeit der Messungen mit diesem Instrument (welches einer über Paris erhaltenen Privatnachricht zufolge 1600 Guineas kosten soll) gerühmt wird, scheint eine neue Epoche für diesen Theil der practischen Astronomie zu versprechen. Die Resultate dieser Bestimmungen für die mittlere Schiefe der Ekliptik sind:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l c r@{\;}r@{\;}r@{}}
Sommersolstitium von 1812 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23^{\circ}$ & $27^{\prime}$ & $50^{\prime\prime}5$\\
Wintersolstitium von 1812 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23$ & $27$ & $47.35$\\
Sommersolstitium von 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23$ & $27$ & $49.5$\\
\end{tabular}\end{center}

{\rightskip=0pt plus 3em Bei Berechnung der Beobachtungen hat sich Hr. \textsc{Pond} der \textsc{Bradley}'schen Refractionstafeln bedient.\par}

\emph{Verzeichniss der Nordpolabstände von} 44 \emph{der vornehmsten Fixsterne}, für den Anfang des J. 1813, und in einem spätern Aufsatze \emph{ein ähnliches Verzeichniss für} 84 \emph{Fixsterne} von J. \textsc{Pond}. Das erstere die-\par
\GaussVIGathering{VI.}{116}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{567}%
\makebox[12mm][l]{{\large\bfseries 562}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent ser Verzeichnisse ist auch in Deutschland schon früher bekannt geworden: das zweite ist als eine vermehrte und verbesserte Ausgabe zu betrachten. Die Anzahl der Beobachtungen, worauf sich diese Bestimmungen gründen, geht bei einigen Sternen bis auf 100, beim Polarstern sogar auf 200. Bei einigen der vornehmsten Sterne gibt Herr \textsc{Pond} zugleich die Resultate aus den einzelnen Beobachtungsreihen (jede von zehn Beobachtungen), deren Uebereinstimmung von der Vortrefflichkeit des Instruments zeugt und alles übertrifft, was man bisher in dieser Art gekannt hat. Bei vielen Sternen hielt Herr \textsc{Pond} seine Bestimmung auf $\frac{1}{4}$ Secunde zuverlässig, so weit sie blos vom Instrument abhängt. Eine Auswahl von 30 der vornehmsten Sterne nordwärts vom Aequator hat Herr \textsc{Pond} noch in einem besondern Verzeichniss zusammengestellt, welches er den Normalcatalog (Standard catalogue) nennt, und dem er als Seitenstück des \textsc{Maskelyne}schen Catalogs für die geraden Aufsteigungen eine immer grössere Vollkommenheit zu geben gedenkt.

Noch stehen mit der practischen Astronomie in Verbindung zwei Aufsätze von \textsc{William Hyde Wollaston}. Der erstere gibt eine Methode, äusserst feine Metalldrähte zu ziehen. Sie besteht darin, in das Innere eines anfangs dicken Silberdrahts einen Draht von Gold oder Platina zu bringen (indem man entweder den ersten hohl bohrt, oder den Platindraht in einer Form mit geschmolzenem Silber umgiesst), diesen Doppeldraht auf bekannte Weise auszudehnen, und endlich das Silber durch warme Salpetersäure wieder abzulösen. Mit Platina gelangen diese Versuche am besten. Er erhielt auf diese Weise Fäden von $\frac{1}{1000}$ und $\frac{1}{8000}$ Zoll Dicke, die zur Einspannung im Brennpunkte astronomischer Fernrohre vortreffliche Dienste zu leisten geschickt waren. Diese Fäden sind schon weit dünner als die feinsten Spinnfäden. (Rec. fand durch Messungen, dass die Dicke eines in einem 16zolligen Fernrohre im Brennpunkte eingezogene Spinnefadens einen Bogen von $7^{\prime\prime}8$ deckte; demzufolge wäre die Dicke dieses Fadens $\frac{1}{1630}$ Zoll). Allein Herr \textsc{Wollaston} trieb die Sache noch viel weiter und stellte Fäden von fast unglaublicher Feinheit (obwohl nur in kleinen Stücken) dar. Verhältnissmässig hatten sie noch viel Stärke; ein Platinafaden von $\frac{1}{18000}$ Zoll Dicke trug noch $1\frac{1}{3}$ Gran. Um die Dicke so äusserst zarter Gegenstände mit einem gewissen Grade von Genauigkeit messen zu können, bediente er sich einer besoneern Vorrichtung, welche er in dem andern Aufsatze unter dem Namen Single-lens micrometer beschreibt. Das Wesentliche besteht in einer Linse von sehr kurzer Brennweite ($\frac{1}{12}$ Zoll), in deren Brennpunkt das Object gebracht wird. Die Oeffnung dieser Linse ist so klein, dass neben der Linse in den Messingplättchen, in welches sie gefasst ist, in einer Entfernung von $\frac{1}{23}$ Zoll vom Mittelpunkt ein kleines Loch angebracht werden kann, und die Pupille zugleich von dem Object durch die Linse und von einer verschiebbaren Scale durch das Loch Licht erhält. Die Scale wird so weit entfernt, bis das Object genau einen oder einige Theile derselben deckt; die Entfernung der Scale und die Anzahl der Theile bestimmen dann die Grösse des Objects.

Noch gehört hieher: \emph{Ueber die Lichtstärke des Cassegrainschen Teleskop verglichen mit dem Gregoryschen} von H. \textsc{Kater}. Zwei Paare solcher Teleskope, von Einem Künstler (Hrn. \textsc{Crickmore} in Ipswich) verfertigt, wurden mit einander verglichen, und dabei die Verschiedenheit des Flächeninhalts der grossen Spiegel und der Abgang durch die kleinern Spiegel nebst den Armen, die sie trugen, in Rechnung gebracht. Bei dem einen Paar war das Verhältniss der Lichtstärke wie 7 zu 3, bei dem andern wie 3 zu 2, beide Male zu Gunsten des \textsc{Cassegrain}'schen Teleskops; beim ersten Paar hatte der Spiegel des \textsc{Cassegrain}'schen, beim andern der des \textsc{Gregory}'schen den Vorzug einer etwas vollkommnern Politur, daher der Verfasser glaubt, dass unter ganz gleichen Umständen das \textsc{Cassegrain}'sche Teleskop etwa doppelt so viel Licht habe, als das \textsc{Gregory}sche. Wenn wir voraussetzen dürfen, dass die Oeffnung, an welche unmittelbar das Auge angebracht wurde, in allen vier Teleskopen die gehörige Grösse hatte, um alles Licht von den grossen Spiegeln durchzulassen, — der Verfasser berührt diesen Punkt nicht, allein Rec.\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{568}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE.\enspace ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 563}}\par\nobreak\medskip
\noindent hat verschiedene \textsc{Gregory}'sche Teleskope unter Händen gehabt, bei welchen diese Oeffnung zu klein war — so sind diese Erfahrungen sowohl dem Astronomen als dem Physiker höchst merkwürdig, und man möchte geneigt sein, der Erklärung des Verf. beizutreten, der den Grund des sonderbaren Phänomens in dem Umstande sucht, dass im \textsc{Gregory}'schen Teleskop zwei wirkliche Bilder zu Stande gebracht werden, im \textsc{Cassegrain}'schen hingegen nur eines, und daraus den Schluss zieht, dass das Kreuzen der Strahlen in einem Punkt oder die Formation eines wirklichen Bildes einen gewissen Lichtverlust bewirkt. Er glaubt, dass hiermit vielleicht die Erfahrung in Verbindung stehe, dass \textsc{Galilei}'sche Fernröhre unter gleichen Umständen mehr Wirkung thun, als astronomische.

\par\bigskip
\hypertarget{native-568-lower}{}
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 40. Seite 393..400. 1814 März 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Astronomisches Jahrbuch für das Jahr} 1816, \emph{nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten. Berechnet und herausgegeben von} J.\,E. \textsc{Bode} königl. Astronom und Mitglied der Akademie. 1813. 268 Seiten in Octav.

Das Jahr 1816 zeichnet sich durch eine grosse Sonnenfinsterniss aus (19. November), welche in einem Theile von Europa total mit Dauer sein wird, z.\,B. in Danzig, Warschau. Die Einrichtung des Kalenders ist in diesem Jahre ganz dieselbe, wie in dem vorhergehenden, nur sind jetzt für Sonnendurchmesser und Schiefe der Ekliptik die neuesten Bestimmungen zum Grunde gelegt, und bei den Verfinsterungen der Jupiterstrabanten, welche noch nach den \textsc{Wargentin}'schen Tafeln berechnet sind, ist der Gang der Unterschiede dieser Tafeln von den \textsc{Delambre}'schen im Allgemeinen beigefügt. Von der Menge und Reichhaltigkeit der \emph{Zusätze}, welche auch diesen Band begleiten, wurden wir um so angenehmer überrascht, da wir der Zeitumstände wegen kaum gehofft hatten, das Jahrbuch überhaupt zur gewöhnlichen Zeit erscheinen zu sehen. Den Anfang macht ein chronologisches Verzeichniss der berühmtesten (verstorbenen) Astronomen seit dem dreizehnten Jahrhundert, ihrer Verdienste, Schriften und Entdeckungen, in welchen man nicht leicht einen in der Geschichte der Astronomie nur irgend merkwürdigen Namen vermissen wird. — Astronomische Beobachtungen auf der königl. Sternwarte zu Kopenhagen in den Jahren 1811 und 1812 angestellt, von Herrn Staatsrath und Ritter \textsc{Bugge}. Oppositionen des Uranus 1811 und 1812, des Saturn 1811 und 1812, der Ceres 1811, der Vesta 1812, des Mars 1811, Beobachtungen des grossen Cometen von 1811, Sternbedeckungen und Verfinsterungen der Jupiterstrabanten. — Beobachtete Jupiterstrabanten-Verfinsterungen und Sternbedeckungen auf der Greenwicher Sternwarte in den Jahren 1809 und 1810 (aus der gedruckten Sammlung der \textsc{Maskelyne}'schen Beobachtungen gezogen). — Beobachtungen des veränderlichen Sterns $\eta$ im Antinous, und Tafeln zur Berechnung seines grössten Lichts von Hrn. Prof. \textsc{Wurm}, eine Fortsetzung des Aufsatzes im Jahrbuche für 1814. Wir wünschten, dass dieser verdiente Astronom uns auch bald mit einer ähnlichen Arbeit über den veränderlichen Stern im Wallfisch beschenken möchte. — Astronomische Beobachtungen auf der königl. Sternwarte zu Berlin angestellt, im Jahre 1812. — Beobachtungen der Jupiterstrabanten. — Verfinsterungen, Sternbedeckungen, Gegenscheine der Ceres, Pallas, Juno, Vesta, des Cometen von 1812 auf der Wiener Sternwarte angestellt von Hrn. \textsc{Triesnecker}. Meridianbeobachtungen der Ceres und Vesta, des Mars, Saturn und Jupiter im Jahre 1811 angestellt von Hrn. \textsc{Groombridge}. — Ueber die Bestimmung der Theilungsfehler eines Spiegelsextanten von Hrn. Dr. \textsc{Benzenberg}. Dass man sich auf die absoluten Grössen der mit diesen Werkzeugen gemessenen Winkel nicht unbedingt verlassen dürfe, ist sehr gegründet, wenn es gleich in ein-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{569}%
\makebox[12mm][l]{{\large\bfseries 564}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent zelnen Fällen unentschieden bleiben mag, wie viel von dieser Ungewissheit auf Rechnung wirklicher Theilungsfehler, oder einer kleinen Excentricität oder einer kleinen Abweichung der beiden Flächen des grossen Spiegels von der parallelen Lage komme. Das von Hrn. B. vorgeschlagene Verfahren, die Fehler des Instruments in eine Tafel zu bringen, verträgt indess nur in sehr ebnen Gegenden eine Anwendung, wenn man nicht zugleich ein Instrument zum Messen kleiner Höhen hat; auch ist es wohl nicht überflüssig, dabei eine besondere Vorsicht zu empfehlen, damit alle Winkel genau aus Einem Punkt gemessen oder wenigstens darauf reducirt werden. — Verschiedene astronomische Beobachtungen, von Hrn. \textsc{Lee} aus London mitgetheilt. Beobachtungen des grossen Cometen von 1811 im Ostindischen Ocean am Bord eines Schiffes vom 17. Mai bis 15. Juni; ferner verschiedene astronomische Beobachtungen aus Port Jackson auf Neuholland und aus Calcutta. — Astronomische Beobachtungen im Jahre 1812 auf der Prager Sternwarte von den Hrn. \textsc{David} und \textsc{Bittner}. — Beobachtete Scheitelabstände der Sonne und Sternbedeckungen zu St. Gallen in der Schweiz, von Hrn. \textsc{von Scherer}, woraus Herr \textsc{Triesnecker} zugleich die geographische Lage dieses Orts ableitet. — Sichtbare Lichtveränderungen des Algol in den Jahren 1814, 1815 und 1816, vorausberechnet von Hrn. \textsc{Wurm}. — Beobachtungen des grossen Cometen von 1811 vom 6. September bis 19. October, Oppositionen des Saturn 1811 und Sternbedeckungen von Hrn. \textsc{Derflinger} in Kremsmünster. — Neue Refractionstafel, aus \textsc{Bradley}'s Beobachtungen der Circumpolarsterne abgeleitet, von Hrn. Prof. \textsc{Bessel}. Diese Tafel ist aus einer Abhandlung des Verf. im vierten Heft des Königsberger Archivs gezogen; allein es fehlt dabei eine Anweisung zum Gebrauch, um so mehr, da das Rechnungsbeispiel nicht ganz im Geist des Verf. ausgeführt ist. — Beobachtungen des grossen Cometen im Jahre 1811, nebst Bemerkungen über den Bau seiner verschiedenen Theile, von Herrn Dr. \textsc{Herschel}; und nachher Beobachtungen des zweiten Cometen vom Jahre 1811 nebst Bemerkungen über seinen Bau; von demselben Verf. sind Auszüge aus zwei Abhandlungen in den neuesten Bänden der \emph{Philosophical Transactions}, von denen wir hier einer umständlichen Anzeige um so mehr uns überheben, da die Originalabhandlungen bereits früher in diesen Blättern von einem andern Rec. angezeigt sind. Wir bemerken daher nur, dass, so schätzbar die Beobachtungen \textsc{Herschel}'s über diese Cometen sind, es uns jetzt noch viel zu früh scheint, Resultate über die Naturgeschichte dieser merkwürdigen Weltkörper feststellen zu wollen. Der Erfahrungen sind noch viel zu wenige, sie haben selbst bei weitem nicht den Grad von Zuverlässigkeit, wie astronomische Beobachtungen anderer Art, und unsrer Ueberzeugung nach werden erst die künftigen Jahrhunderte, die die jetzt beobachteten Cometen werden wiederkehren sehen, über das, was jetzt nur vage Hypothese sein kann, entscheiden können. Herr \textsc{Herschel} stellt unter andern die Vermuthung auf, dass der Comet von 1807, ehe er diesmal in sein Perihelium gelangte, früher sich einmal einem andern Fixsterne genähert habe und dadurch gleichsam zu einer frühern Reife gekommen sei als der von 1811, und glaubt, dass Cometen um andere Sonnen als die unsrige laufen mögen, werde durch den Umstand sehr wahrscheinlich, dass wir unter der grossen Anzahl der bis jetzt beobachteten erst von einem einzigen die Rückkehr mit Gewissheit kennen. Allein hiebei übersieht er offenbar, dass nach allen bisherigen Resultaten die Umlaufszeiten der Cometen in der Regel eher noch nach Jahrtausenden als nach Jahrhunderten gemessen werden müssen, und dass erst seit ein Paar Jahrhunderten die Cometen ordentlich beobachtet und seit nicht viel mehr als einem Jahrhundert berechnet werden; und was namentlich den Cometen von 1807 betrifft, so weiss man, dass dessen grösste Distanz von der Sonne, eben so wie die grösste Distanz aller andern, deren Bahn elliptisch hat berechnet werden können, nicht viel mehr als Nichts ist gegen die Distanz der nächsten Fixsterne. — Sternbedeckungen, Jupiterstrabanten-Verfinsterungen, Mondfinsterniss, Vesta, Uranus und Mars beobachtet auf der Sterwarte in Wilna in den Jahren 1811, 1812, 1813, von Hrn. \textsc{Joh. Sniadecky}, — Beobachtungen des grossen Cometen von 1811 auf der Sternwarte zu Palermo und Berech-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{570}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE.\enspace ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 565}}\par\nobreak\medskip
\noindent nung der Elemente seiner Bahn von Hrn. \textsc{Piazzi} aus dessen gedruckter Abhandlung. — Aus einem Schreiben des Hrn. Prof. \textsc{David} in Prag; bezieht sich auf die abweichenden Resultate, welche die Hrn. \textsc{Vent}, \textsc{Bode} und \textsc{David} zu verschiedenen Zeiten für die Polhöhe der Böhmischen Riesenkuppe gefunden hatten, worüber natürlich uns hier kein Urtheil zustehen kann. — Nachtrag zu dem im Jahrbuche 1813 befindlichen Verzeichnisse sichtbarer Sternbedeckungen im Jahre 1813 von Hrn. \textsc{von Wisniewsky}. — Verzeichniss der Länge und Breite von neun der vornehmsten Fixsterne nach den neuesten Beobachtungen, aus dem \emph{Nautical Almanac} für 1815 entlehnt. — Geographische Lage verschiedener Oerter im mittlern Amerika, bestimmt von Hrn. \textsc{von Humboldt} (aus dessen \emph{Recueil d'observations astronomiques etc.}). — Projectionsmethode einer allgemeinen Himmelskarte. Sie besteht darin, die Abstände vom Nordpol in der Projection den Tangenten von $\frac{2}{5}$ der Abstände auf der Kugel proportional zu setzen, indess bekanntlich in der stereographischen Projection jene den Tangenten der halben Abstände auf der Kugel proportional sind. Nach dieser neuen Art hat der Verf. die Himmelskarte bei der neuesten Ausgabe seiner geschätzten Anleitung zur Kenntniss des gestirnten Himmels entworfen, deren früheren Ausgaben eine ähnliche Karte nach der stereographischen Projection beigegeben war. Er wählte diese Abänderung, damit die Grade nach dem Südpol zu nicht so unverhältnissmässig stark gegen die nördlichen anwachsen, aber freilich gehen dadurch manche Vortheile der stereographischen Entwerfungsart verloren; das Bild bleibt dem Original nicht mehr in \emph{den kleinsten Theilen} ähnlich, alle schief gegen den Aequator liegenden Kreise werden nicht mehr durch Kreise dargestellt, sondern durch Curven höherer Ordnung, die nur mühsam durch einzelne Punkte construirt werden können, und die Winkel, unter welchen sie sich schneiden, sind denen auf der Kugel nicht mehr gleich. — Geocentrischer Lauf der Pallas vom 1. August 1814 bis 1. Februar 1815, und der Vesta vom 18. October 1813 bis 9. Juli 1814. — Planetenbeobachtungen auf der Greenwicher Sternwarte 1809 und 1810 von Dr. \textsc{Maskelyne}. — Beobachtungen der beiden im Jahre 1813 erschienenen Cometen. Es sind hier blos vier Pariser Beobachtungen des ersten Cometen aufgeführt, und über den andern (von Hrn. Prof. \textsc{Harding} auf der hiesigen Sternwarte und zugleich von Hrn. \textsc{Pons} in Marseille entdeckten) nur einige allgemeine Nachrichten gegeben. — Die elliptischen Elemente der Planetenbahnen, für die ältern Planeten aus der dritten Ausgabe der \textsc{Laplace}\emph{'schen exposition du système du monde} (wovon 1812 eine vierte Ausgabe erschienen ist), die der neuern nach den neuesten (dem Herausgeber damals bekannten) Bestimmungen von \textsc{Gauss}; dieser Artikel würde jetzt bereits eine fast gänzliche Umarbeitung vertragen, da die Theorien der meisten Planeten seitdem neu bearbeitet sind. — Fernere Beobachtungen des grossen Cometen von 1811 nebst astronomischen Bemerkungen von Hrn. Prof. \textsc{Bessel}, eine neue Reduction der wichtigen \textsc{von Zach}'schen Beobachtungen dieses Cometen im ersten Zweige seiner Bahn. — Beobachtungen des Cometen von 1812 nebst Elementen seiner Bahn von \textsc{Bouvard}. — Methode zur Bestimmung der Abweichung eines Passageinstruments vom Meridian aus Beobachtungen der obern und untern Culminationen zweier nordlichen in der geraden Aufsteigung beinahe entgegengesetzten Sterne, nebst einem Verzeichniss solcher Sterne. Wir halten diese Methode für die allerzweckmässigste, besonders wenn der eine Stern der Polarstern selbst ist, und bemerken nur, dass in diesem Falle der andere Stern ohne Nachtheil auch von beinahe \emph{gleicher} Rectascension sein darf. — Planetenbeobachtungen auf der Pariser Sternwarte im Jahre 1809 von Hrn. \textsc{Bouvard} (aus der \emph{Connoissance des tems} für 1812). — Unter den am Schluss beigefügten verschiedenen kleinen astronomischen Notizen bezeichnen wir hier nur diejenigen, welche die vortrefflichen aus der \textsc{Reichenbach}'sche Werkstatt in München hervorgegangenen astronomischen Instrumenten betreffen, worunter ein 24fussiger Achromat mit 8 Zoll Oeffnung. — Noch sind zwei Nachträge zu diesem Bande zu bemerken, wovon der erstere die Originalbeobachtungen des grossen Cometen von 1811, von \textsc{Wisniewsky} im August 1812 angestellt, der andere, das \textsc{Pond}'sche Fixsternverzeichniss (obwohl nicht\par
\GaussVIGathering{VI.}{117}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{571}%
\makebox[12mm][l]{{\large\bfseries 566}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent das allerneueste) enthält. — Wir können nicht umhin, dem verdienstvollen Herausgeber für den unermüdeten Eifer zu danken, womit er so vielfache dem Astronomen wichtige Materialien zusammengetragen hat, unter denen auch dasjenige, was aus andern, dem bei weiten grössten Theile der Leser ohnehin jetzt meistens nicht zugänglichen, Schriften entlehnt ist, nicht anders als willkommen sein kann.

\par\bigskip
\hypertarget{native-571-lower}{}
\begin{center}
\parbox{.79\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 48. Seite 475..478. 1814 März 24.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

{\rightskip=0pt plus 3em \emph{Effemeridi astronomiche di Milano per l'anno} 1814, \emph{calcolate da} \textsc{Francesco Carlini}. \emph{Dalla stamperia reale. Con appendice} 120 und 140 Seiten in klein Quart.\par}

Da wir von der zweckmässigen Einrichtung dieser vortrefflichen astronomischen Ephemeriden und von den \emph{stehenden} Artikeln, welche ihm beigegeben sind, bereits bei der Anzeige der vorhergehenden Jahrgänge Rechenschaft gegeben haben (m.\,s. St. 95 vom vorigen Jahre [S. 556 d.\,B.]), so schränken wir uns jetzt auf die Anzeige des auch bei diesem Jahrgange sehr reich ausgestatteten Anhangs ein. Wir finden zuerst die Beobachtungen des ersten Cometen des Jahrs 1811 von \textsc{Barnabas Oriani}. Diese Beobachtungen reichen vom 29. August 1811 bis 21. Januar 1812; es werden sowohl die Originalvergleichungen am Aequatorealsector als die daraus abgeleiteten Stellungen mitgetheilt, auch parabolische Elemente, wodurch diese sehr gut, aber nicht so genau die ältern \textsc{von Zach}'schen Beobachtungen dargestellt werden. Was \textsc{Oriani} über das äussere Ansehen dieses merkwürdigen Cometen sagt, ist übereinstimmend mit den Beobachtungen anderer Astronomen; er stellt auch eine Vergleichung mit dem Cometen von 1744 an, welcher in dieser Beziehung mit dem von 1811 viel ähnliches hatte, allein mit Recht bemerkt dieser einsichtsvolle Astronom, dass die Anzahl grösserer mit Fernröhren beobachteter Cometen noch viel zu klein, uns es daher zu misslich sei, auf einige bei drei oder vier Cometen im äussern Ansehen wahrgenommene Aehnlichkeit Theorien gründen zu wollen, die auf eine plausible Art den Ursprung der verschiedenen seltsamen Erscheinungen ihrer Atmosphären und Schweife erklären könnten. Am 24. December glaubte \textsc{Oriani} \emph{mitten} in dem Kopfnebel des Cometen einen hellen Kern zum ersten Male zu bemerken, allein da derselbe in den folgenden Tagen sich nicht wieder unterscheiden liess, so wurde er hierüber wieder zweifelhaft und hielt es für wahrscheinlich, dass jener vermeinte Kern vielmehr ein Fixstern 9. oder 10. Grösse gewesen sei. Es scheint uns wohl der Mühe werth, dass deshalb an dem Platze, wo der Comet den 24. December stand, (ger. Aufst. $306^{\circ}\,16^{\prime}\,21^{\prime\prime}$, Abw. $1^{\circ}\,54^{\prime}\,6^{\prime\prime}$ Nordl.) einmal wieder nachgesehen werde (in der gegenwärtigen Jahreszeit ist dieser Theil des Himmels nicht sichtbar). Hierauf folgen in gleichem Detail die Beobachtungen des zweiten Cometen von 1811, von demselben Astronomen, auch parabolische Elemente, welche indessen keine sehr gute Uebereinstimmung geben. Bekanntlich hat Herr \textsc{Nicolai} die Bahn dieses Cometen in einer Ellipse berechnet, wodurch auch die \textsc{Oriani}'schen Beobachtungen, ohne vorher mit benutzt gewesen zu sein, doch recht gut dargestellt werden. --- Beobachtungen des Cometen vom Jahre 1812 von \emph{Ebendemselben} (vom 1. bis 25. Sept.) nebst parabolischen Elementen. --- Es folgen hierauf in einer Reihe von Aufsätzen mehrere beobachtete Planetenpositionen von \textsc{Oriani} und \textsc{Santini}, die wir hier nur kurz berühren können. Von \textsc{Oriani} sind die Gegenscheine des Uranus 1811, des Mars 1811, der Vesta 1811 und der Vesta 1812, die drei erstern am \textsc{Ramsden}'schen Mauerquadranten, die vierte am Aequatorealsector; von \textsc{Santini} in Padua die Opposition der Juno 1810 und die des Uranus 1810, beide am \textsc{Ramsden}'schen Mauerquadranten. --- \par
\clearpage
\endgroup
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{572}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{MOLLWEIDE. COMMENTATIONES MATHEMATICAE.}}%
\makebox[10mm][r]{\textbf{567}}\par\nobreak\medskip
\noindent Sternbedeckungen in den Jahren 1812 und 1813 und Sonnenfinsterniss vom 31. Januar 1813, beobachtet von \textsc{Oriani}, nebst einer ausführlichen Berechnung der Bedeckung von $\alpha$ Stier 22. October 1812, um die Fehler der neuen \textsc{Burckhardt}'schen Mondstafeln zu bestimmen. Es wird manchem lieb sein, hier die nöthigen Vorschriften in zierlicher Form zusammengestellt und practisch erläutert zu sehen; vielleicht wäre indess für manche Leser die Bemerkung nicht ganz überflüssig gewesen, dass eben in dem gegenwärtigen Fall das Resultat für den Breitenfehler der Tafeln nicht sehr scharf ausfallen konnte. --- Ein Brief des Hrn. \textsc{Joseph Piazzi} an \textsc{Oriani} vom 4. Juli 1812, welcher noch einige Verbesserungen seines grossen Sterncatalogs und des kleinern im Libro Sesto della specola astronomica, und ausserdem die angenehme Nachricht enthält, dass jener berühmte Beobachter eine ganz neue Bearbeitung des grossen Catalogs der Vollendung schon ganz nahe gebracht hat, die die Astronomen nicht anders als mit Ungeduld erwarten können. --- Betrachtungen über die astronomischen Uhren von \textsc{Angelo Cesaris} enthalten neben dem Bekannten einige nicht uninteressante Bemerkungen über verschiedene von Italienischen Künstlern versuchte Abänderungen des Echappements und anderer Theile, welchen Bemerkungen man nur etwas mehr Ausführlichkeit wünschen möchte. --- Noch einige beobachtete und berechnete Oppositionen der neuen Planeten von \textsc{Francesco Carlini}, nemlich Beobachtungen der Ceres 1811 und 1812 und der Pallas 1811, und Berechnung der Oppositionen der Ceres von 1809, 1811 und 1812, der Vesta 1810, der Juno 1810 und der Pallas 1811. Alle diese Resultate, so wie die oben angeführten, sind, da sie von sehr geübten Beobachtern herrühren und sich auf Beobachtungen mit vortrefflichen Werkzeugen gründen, für die Planetentheorie von sehr hohem Werthe. --- Den Schluss machen die dreijährigen von \textsc{Cesaris} auf der Mailänder Sternwarte angestellten meteorologischen Beobachtungen (1810---1812), worüber wir hier uns nur die einzige Bemerkung erlauben, dass der in den nördlichen Gegenden von Europa so ungewöhnlich heisse Sommer von 1811 es in Mailand in bei weitem geringerm Grade war; während der letzten Hälfte des Juli war der höchste Thermometerstand nur $25^{\circ}\,4$, und plötzliche Abänderungen hatten gar nicht statt, da hingegen z. B. in Göttingen das Thermometer im Schatten den 19. Juli auf $27^{\circ}$, und den 20. sogar auf $29^{\circ}$ stieg, und dann auf einmal sehr tief herunter ging: eine niederschlagende Bemerkung für die Liebhaber allgemeiner Wettertheorien!

\par\bigskip
\hypertarget{native-572-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 71. Seite 705..710. 1814 Mai 2.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius Virgilii, alterius Platonis itemque examinationem duorum mensurarum praeceptorum Columellae. Adjecta est epistola ad v. cl.} J. G. \textsc{Schneider} \emph{de excerptis geometricis Epaphroditi et Vitruvii Rufi scripta ab auctore harum commentationum} \textsc{Carolo Brandano Mollweide}, astron. in acad. Lipsiensi professore. 1813. Leipzig. Bei Cnobloch. 122 Seiten in Octav, nebst einer Kupfertafel.

Je seltener sich gründliche mathematische Kenntnisse und eine innig vertraute Bekanntschaft mit den Schriftstellern und Sprachen des Alterthums in Einer Person vereinigt finden, desto willkommener müssen die Aufklärungen sein, welche der gelehrte Verf. der vorliegenden Aufsätze mit Hülfe der Mathematik über verschiedene dunkle Stellen bei alten Schriftstellern verbreitet. Der erste Aufsatz betrifft die bekannte Stelle in Virgils Gedicht vom Landbau über die Zeiten der zweifachen Honigernte.

\par
\clearpage
\SourceLeaf{573}
\noindent\makebox[10mm][l]{\textbf{568}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\begin{quote}\small Bis gravidos cogunt fetus: duo tempora messis \\ Taygete simul os terris ostendit honestum \\ Pleias, et oceani spretos pede repulit amnes, \\ Aut eadem sidus fugiens ubi piscis aquosi \\ Tristior hibernas coelo descendit in undas.

\hfill Georg. IV. 231---235. \end{quote}

Die meisten Ausleger sind darüber einig, dass die Jahrszeit, welche in den zwei letzten Versen bezeichnet wird, der Herbst sei, wo die Plejaden des Morgens untergehen, und dass daher bei dem descendit in undas der \emph{cosmische} Untergang verstanden werden müsse: allein über die Worte sidus fugiens piscis aquosi sind eine Menge verschiedener Erklärungen versucht, ohne dass eine sich allgemeinen Beifall hätte erwerben können, und einige Ausleger haben geradezu gestanden, dass sie so wie sie da stehen unerklärbar sein. Herr \textsc{Mollweide} hatte seine Ansicht von dieser Stelle schon vor geraumer Zeit in der Monatl. Corresp. (1802 Mai) vorgetragen; späterhin lieferte er bei Gelegenheit seiner Ernennung zum Professor der Astronomie in Leipzig in einer besonders gedruckten kleinen Schrift eine Umarbeitung jenes Aufsatzes, welche jetzt mit neuen Vermehrungen in der vorliegenden Sammlung erscheint. Er versteht unter piscis aquosus nicht wie die meisten andern Ausleger die Fische im Thierkreise, sondern den südlichen Fisch, obwohl er einen Hauptgrund, womit er in dem ersten Aufsatz diese Meinung unterstützte (dass nemlich das Beiwort aquosus, welches bei den Fischen im Thierkreise etwas müssig zu stehen scheine, sich auf die Stellung des Sterns erster Grösse im südlichen Fisch am Wasserguss des Wassermanns beziehe), in den spätern Umarbeitungen wieder hat fallen lassen (vermuthlich deswegen, weil sich andere Stellen finden, wo piscis mit demselben Beiworte entschieden den Fisch im Thierkreise bedeutet), und jetzt dieses Beiwort nur als eine Anspielung auf die nasse Jahrszeit nimmt. Das \emph{Fliehen} der Plejaden vor dem südlichen Fisch erklärt er dadurch, dass der cosmische Untergang der Plejaden und der acronychische Aufgang des südlichen Fisches ziemlich nahe zusammenfallen, und zum Beweise, dass das Bild einer Flucht in einem solchen Sinne gebraucht werden könne, bezieht er sich auf eine andere Stelle desselben Gedichts:

\begin{quote}\small Vere fabis satio; tum te quoque, Medica, putres \\ Accipiunt sulci, et milio venit annua cura, \\ Candidus auratis aperit quum cornibus annum \\ Taurus, et adverso \emph{cedens} canis occidit astro.

\hfill Georg. I. 215---218. \end{quote}

\noindent wo cedens dieselbe Bedeutung hat, wie fugiens in der obigen Stelle, und nach Hrn. \textsc{Mollweide} das nahe Zusammentreffen des Abend-Untergangs des Hundes mit dem Früh-Aufgange des Stiers andeutet. Mit so vieler Erudition auch Herr \textsc{Mollweide} seine Erklärung unterstützt, so kann Rec. doch nicht leugnen, dass nach seinem Gefühl das Gezwungene in derselben nicht ganz weggeschafft ist. So gern er diese Erklärung der zweiten Stelle gelten lassen mag und in dem Zusammentreffen des Abenduntergangs eines Sterns mit dem Frühaufgange eines andern, wenn es ein Fliehen des erstern vor dem zweiten genannt wird, \emph{trotz der verschiedenen} Tagszeit ein schönes und wahres poetisches Bild erkennt, so hart scheint es ihm, dasselbe Bild bei dem umgekehrten Fall (der hier in Rede steht) anzuwenden, wo der fliehende Stern des Morgens untergeht und der vertreibende des Abends aufgeht. Im Frühjahr fängt das Sternbild des grossen Hundes, welches bis dahin jeden Abend am westlichen Himmel geglänzt hatte, an, ganz unsichtbar zu werden, ungefähr um die Zeit, wo der Stier, welcher seinerseits eine Zeitlang ganz unsichtbar gewesen war, anfängt, wieder sichtbar zu werden und immer mehr in den Frühstunden den östlichen Himmel zu schmücken: was kann man dagegen haben, wenn ein Dich-\par
\clearpage
\SourceLeaf{574}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ZACH. L’ATTRACTION DES MONTAGNES.}}%
\makebox[10mm][r]{\textbf{569}}\par\nobreak\medskip
\noindent ter dies ein Fliehen des Hundes vor dem Stier nennt? Aber wo bleibt die Wahrheit und Anschaulichkeit des poetischen Bildes, wenn der Dichter den Plejaden eine Flucht vor dem Fomahand beilegt in einer Jahrszeit, wo die Erscheinungen eigentlich auf folgende Art einander folgen: des Abends nach Sonnenuntergang, so bald überhaupt Sterne sichtbar werden, sind beide schon aufgegangen, freilich Fohamond beinahe eine halbe Stunde früher als die Plejaden; allein Fomahand erhebt sich nur wenig über den Horizont, und ist lange vor Mitternacht schon wieder untergegangen, während die Plejaden die ganze Nacht hoch am Himmel glänzen und erst in dem Augenblick unter den Horizont gehen, wo die Sonne aufgeht. So scheint es, wenn obige Stelle als Parallelstelle gebraucht werden darf, würde sie natürlicher die Erklärungsart des Bischofs \textsc{Horsley} rechtfertigen, welcher in den zwei letzten Versen die Gleichzeitigkeit des Abenduntergangs der Plejaden mit dem Früh-Aufgange der Fische (im Frühjahr) findet, wenn nicht dieser Auslegung andere nicht unerhebliche Bedenklichkeiten im Wege ständen. [Die Anzeigen der zweiten und dritten Abhandlung und die Briefe finden sich im IV. Bande dieser Werke unter den Anzeigen von Schriften, die Gegenstände aus dem Gebiete der Geometrie behandeln].

\par\bigskip
\hypertarget{native-574-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 210. Seite 2089..2100. 1814 December 31.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{L'attraction des montagnes, et ses effets sur les fils à plomb ou sur les niveaux des
instrumens d'astronomie, constatés et determinés par des observations astronomiques et
géodésiques faites en} 1810, \emph{à l'ermitage de notre dame des anges, sur le mont de Mimet, et
au fanal de l'isle de Planier près de Marseille; suivis de la description géométrique de la
ville de Marseille et de son territoire. Par le baron} \textsc{de Zach}. 1814.
Avignon. Bei \textsc{Seguin} dem Aeltern. XX und 716 Seiten in gross Octav.

Die von \textsc{Bouguer} und \textsc{Condamine} im Jahre 1738 am Chimborasso, und von
\textsc{Maskelyne} im Jahre 1774 am Shehallien
 in Schottland über den Einfluss grosser Gebirgsmassen auf die Richtung der Schwere
angestellten Beobachtungen waren bis jetzt die einzigen directen Versuche in Beziehung auf
diesen interessanten Gegenstand gewesen. Die erstern hatten für die Ablenkung des Loths von
seiner natürlichen Richtung $7^{\prime\prime}5$, die andern $5^{\prime\prime}8$ gegeben. Allein eigentlich haben nur
die Beobachtungen in Schottland eine entschiedene Zuverlässigkeit, keinesweges aber die
unter zu ungünstigen Umständen und mit verhältnissmässig zu unvollkommenen Werkzeugen
ausgeführten Beobachtungen in Peru. Die Wichtigkeit des Gegenstandes macht es daher höchst
wünschenswerth, dass diese interessanten Erfahrungen bei dem gegenwärtig so sehr
vervollkommneten Zustande der practischen Astronomie mehr vervielfältigt werden mögen, und
die vorliegende Arbeit eines der ersten Beobachter ist demnach als ein wahrer Gewinn für die
Wissenschaft zu betrachten. Das Werk, welchem diese Anzeige gewidmet ist, enthält die
sämmtlichen zu dieser Operation gehörigen Beobachtungen bis ins kleinste Detail, entwickelt
ausführlich die angewandten Beobachtungs- und Rechnungsmethoden, und gibt ausserdem eine
Menge mit Sorgfalt berechneter Hülfstafeln, die auch sonst mit grossem Vortheil benutzt
werden können. Dass es überdies noch einen Reichthum an mancherlei practischen Bemerkungen
und Urtheilen, so wie an gelehrten Notizen und Nebenuntersuchungen enthält, ist ein
Vorzug, den man an den Schriften des Verfassers schon gewohnt ist.

\par
\vfill
\noindent{\small VI.}\hfill{\small 118}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{575}
\noindent\makebox[10mm][l]{\textbf{570}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
In der Einleitung führt der Verf. den Leser zuvörderst auf den Standpunkt, von welchem das Phänomen der Anziehung der Berge und die Beobachtungen, wodurch es sichtbar wird, betrachtet werden müssen, erzählt dann die darauf Bezug habenden bisher gemachten Erfahrungen, und gibt endlich eine allgemeine Uebersicht von seinen eignen Operationen. Hier mag es genug sein, in Erinnerung zu bringen, dass da die Schwere nur die Gesammtwirkung ist, welche alle Bestandtheilchen des Erdkörpers nach dem allgemeinen Anziehungsgesetze auf die an der Oberfläche der Erde befindlichen Körper ausüben, modificirt durch die aus der Rotation der Erde entstehende Centrifugalkraft, die astronomische Polhöhe, als der Winkel der Richtung der Schwere gegen die Ebene des Aequators, beim Aufsteigen vom Aequator nach dem Pole regelmässig und nach Gesetzen, die aus Vergleichungen der verschiedenen Gradmessungen abgeleitet werden, zunehmen muss, in so fern die Erde als ein regelmässiger Körper betrachtet wird; dass aber dies regelmässige Fortschreiten gestört wird da, wo grosse Abweichungen der Oberfläche der Erde von der Normalgestalt merkliche Ablenkungen der Schwere von der natürlichen Richtung hervorbringen. Der Unterschied der Polhöhen zweier Oerter, an deren einem die Richtung der Schwere von Norden nach Süden oder von Süden nach Norden durch eine nahe Bergmasse afficirt wird, wo hingegen an dem andern der Einfluss derselben entweder nicht mehr merklich ist, oder seine Wirkung in entgegengesetzter Richtung äussert, wird durch astronomische Beobachtungen anders gefunden werden, als durch die Rechnung aus der gegenseitigen Lage und Entfernung beider Oerter, und diese Verschiedenheit gibt uns die Grösse der Ablenkung im erstern Fall, oder die Summe beider Ablenkungen in andern zu erkennen. Offenbar ist also der zweite Fall, welcher bei \textsc{Maskelyne}'s Beobachtungen eintrat, der vortheilhaftere, und im erstern Fall das Geschäft doppelt schwieriger, indem die ganze Ablenkung immer nur sehr wenige Secunden beträgt, und die Beobachtungen daher von der grössten Feinheit sein müssen. Das Locale, wo Herr \textsc{von Zach} seine Operation ausführte, verstattete wahrscheinlich die Anwendung jenes vortheilhaftern Verfahrens nicht. Seine beiden Beobachtungspunkte waren, der eine am südlichen Abhange des Berges Mimet, des höchsten (400 Toisen über der Meeresfläche) in einer von Ost nach West laufenden Reihe von Kalkbergen, etwa zwei Meilen nördlich von Marseille, der andre der Leuchtthurm auf der sehr kleinen Insel Planier, ein Paar Meilen S. W. von Marseille. An dem erstern Orte, in der Höhe von 250 Toisen bei einem verfallenen Kloster Notre-Dame des Anges, musste der Berg eine Ablenkung der Richtung der Schwere nach Norden, folglich eine verminderte Polhöhe, bewirken: an dem andern Orte könnte der Einfluss der Berganziehung, wegen der grossen Entfernung, als unmerklich angesehen werden. Die beobachteten astronomischen Polhöhen mussten also einen kleinern Unterschied geben, als die unter Voraussetzung des regelmässigen Fortschreitens geführte Rechnung aus der durch geodätische Messungen bestimmten Lage beider Oerter. Zur Bestimmung der Polhöhen wendet man gern an beiden Oertern dieselben Sterne an; der Unterschied der Polhöhen, auf welchen allein es hier ankommt, wird dadurch unabhängig von der absoluten Richtigkeit der Declinationen der Sterne: man kann selbst die absoluten Polhöhen aus dem Spiele lassen, und anstatt ihres Unterschiedes sich an die Differenz der beobachteten Zenithdistanzen der Sterne halten, nachdem man sie von den kleinen periodischen Ungleichheiten befreiet und auf einerlei Zeitpunkt reducirt hat.

Von den acht Abschnitten, in welche Herr \textsc{von Zach} das vorliegende Werk getheilt hat, enthalten die beiden ersten die sämmtlichen bei Notre-Dame des Anges und auf der Insel Planier angestellten astronomischen Beobachtungen. Diese waren von dreierlei Art: Beobachtungen der Zenithdistanzen der drei Sterne $\alpha$ Ophiuchus, $\zeta$ Adler und $\alpha$ Adler; Beobachtungen von Pulversignalen zur Bestimmung der Längenunterschiede mit der Marseiller Sternwarte; und Beobachtungen von Azimuthen zur Orientirung des Dreiecksnetzes, wodurch die beiden Beobachtungsorte verbunden wurden. Die Zeitbestimmungen\par
\clearpage
\SourceLeaf{576}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ZACH. L’ATTRACTION DES MONTAGNES.}}%
\makebox[10mm][r]{\textbf{571}}\par\nobreak\medskip
\noindent geschahen an drei \textsc{Emery}'schen Chronometern mit Hülfe der correspondirenden Sonnenhöhen; die Zenithdistanzen wurden mit einem zwölfzolligen Vervielfältigungskreise von \textsc{Reichenbach} beobachtet, die Azimuthe mit einem achtzolligen Theodolithen von demselben Künstler. Schätzbar für die Beobachter mit Vervielfältigungskreisen ist die hier mitgetheilte allgemeine Reductionstafel für die ausser der Culmination beobachteten Zenithdistanzen, schärfer und vollständiger berechnet, als man sie anderswo findet. Der dritte Abschnitt enthält die terrestrischen Messungen. Eine Basis von 1182,4 Toisen wurde auf der Strasse von Marseille nach Aix mit hölzernen Messstangen gemessen, über deren geringe Veränderlichkeit der Verf. hier merkwürdige Erfahrungen beibringt. Die horizontalen Winkel der sieben Dreiecke des Netzes, das die beiden Hauptpunkte mit der Basis verband, wurden gleichfalls mit dem Theodolithen beobachtet, und meistens zehnmal, einige öfter, repetirt; die grösste Abweichung der Summe der drei Winkel in einem Dreieck war $4^{\prime\prime}9$. Im vierten Abschnitt leitet der Verf. aus diesen geodätischen Messungen, indem er die sphäroidische Gestalt der Erde, die Abplattung $\frac{1}{310}$, und den Halbmesser des Erdäquators 3271604 Toisen zum Grunde legt, nach den von \textsc{Delambre} in den Méthodes analytiques pour la détermination d'un arc du méridien gegebnen Formeln, den Unterschied der Breite und Länge für die beiden Beobachtungsorte ab: jener findet sich $12^{\prime}\,3^{\prime\prime}11$; dieser $15^{\prime}\,46^{\prime\prime}46$. Auch für diese Rechnungen theilt der Verf. verschiedene Hülfstafeln mit. Diese Rechnungsresultate werden nun im fünften Abschnitt mit den Resultaten der astronomischen Beobachtungen verglichen. Für den Unterschied der Polhöhen gaben

\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
598 Beobachtungen von $\alpha$ Ophiuchus $.\;.\;.\;.$ & $12^{\prime}\,0^{\prime\prime}84$ \\
518 Beobachtungen von $\zeta$ Adler $.\;.\;.\;.\;.$ & $12\phantom{^{\prime}}\,1.26$ \\
654 Beobachtungen von $\alpha$ Adler $.\;.\;.\;.\;.$ & $12\phantom{^{\prime}}\,1.30$ \\
\end{tabular}\end{center}
\noindent also im Mittel 1770 Beobachtungen $12^{\prime}\,1^{\prime\prime}13$, so dass $1^{\prime\prime}98$ als das letzte Resultat für die Wirkung der Anziehung des Mimet an dem Beobachtungsplatze Notre-Dame des Anges zu betrachten ist. Durch die Beobachtungen der Pulversignale hatte sich der Längenunterschied gefunden zwischen der Marseiller Sternwarte und

\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Notre-Dame des Anges $.\;.\;.\;.\;.\;.\;.\;.$ & $7^{\prime}\,29^{\prime\prime}25$ \\
Leuchtthurm auf der Insel Planier $.\;.\;.\;.$ & $8\phantom{^{\prime}}\,5.70$ \\
\end{tabular}\end{center}
\noindent ersterer aus 63 Beobachtungen von 11 verschiedenen Tagen, letzterer aus 53 Beobachtungen von 12 Tagen, (wobei fünf Beobachtungen eines Tages ohne andern Grund, als weil sie ein von den übrigen zu abweichendes Resultat gaben, $7^{\prime}\,38^{\prime\prime}1$, ausgeschlossen waren). Der ganze Längenunterschied zwischen Notre-Dame des Anges und der Insel Planier wird also aus diesen Beobachtungen $15^{\prime}\,34^{\prime\prime}95$, oder auf die Punkte reducirt, auf welche sich die geodätischen Messungen beziehen, $15^{\prime}\,35^{\prime\prime}79$, also um $10^{\prime\prime}67$, oder wenn man gar keine Beobachtung ausschliesst, um $13^{\prime\prime}05$ kleiner, als durch die geodätischen Messungen. Allein diesen Unterschied ist man keinesweges berechtigt, auch der Berganziehung zuzuschreiben, sondern vielmehr, wenigstens grösstentheils, den unvermeidlichen Beobachtungsfehlern der astronomischen Bestimmung des Längenunterschiedes, die, abhängig von der Zeit, bei weitem nicht des Grades von Genauigkeit fähig war, wie die Beobachtung der Zenithdistanzen. Uebrigens war die ganze Längenbestimmung nur eine untergeordnete, zum Hauptgeschäft gar nicht wesentliche Operation, und es ist schon genug, dass wir dadurch belehrt werden, welchen Fehlern auch der geübteste Beobachter bei dem angewandten Verfahren noch ausgesetzt bleibt. Eine ähnliche Belehrung geben die Vergleichungen der verschiedenen beobachteten Azimuthe. Wenn die auf der Insel Planier gemachten Azimuthalbestimmungen auf den Punkt Notre-Dame des Anges übertragen werden, so ergeben sich zwischen\par
\clearpage
\SourceLeaf{577}
\noindent\makebox[10mm][l]{\textbf{572}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent den so abgeleiteten und den daselbst unmittelbar beobachteten Azimuthen Unterschiede von 7 und 21
Secunden, Abweichungen, welche durch eine billige Vertheilung auf die Azimuthalbestimmungen und die
terrestrischen Winkelbeobachtungen füglich erklärt werden können. Wir können jedoch nicht umhin
hier einen kleinen Umstand zu erwähnen, der gerade bei Vergleichungen \emph{dieser} Art nicht
unwichtig ist. Es ist uns aufgefallen, dass beim Centriren der Winkel die Distanzen der
Beobachtungsplätze von den Dreieckspunkten, welche der Verf. in Zehntausendtheilen von Toisen
angegeben hat, wenn sie auf metrisches Mass reducirt werden, fast sämmtlich nur Zehntheile vom
Meter, also runde Decimeter geben. Dies scheint doch kein Zufall zu sein, sondern der Verf. scheint
jene Distanzen mit einem metrischen Massstabe gemessen und kleinere Theile unbeachtet gelassen zu
haben. Inzwischen ändert bei mehrern Winkeln ein Fehler von Einem Decimeter (etwa 4 Zoll) die
Reduction um $3^{\prime\prime}$. Bei dem Hauptzweck des Verf. ist dies freilich etwas sehr unbedeutendes: allein
wenn man die Uebertragung eines Azimuths auf einen andern entfernten Orts und die Vergleichung mit
einem am letztern unmittelbar beobachteten benutzen will, um über die Gestalt der Erde neue
Aufschlüsse zu erhalten, so wird man auch bei diesem Geschäft des Centrirens eine desto grössere
Sorgfalt anwenden müssen, je grösser die Anzahl der Zwischen-Dreiecke ist. Der Verf. selbst
empfiehlt mit Wärme, die Ausführung einer solchen Operation mit \textsc{Reichenbach}'schen
Instrumenten, und schlägt dazu die Liparischen Inseln vor. Wir wünschen nichts mehr, als diese
Unternehmung von dem Verf. selbst ausgeführt zu sehen, wozu wir bei der Veränderung seines
bisherigen Aufenthalts um so mehr Hoffnung haben dürfen.

Der sechste Abschnitt ist der gehaltreichste des ganzen Werks. Der Verf. untersucht
zuvörderst den Einfluss, welchen die möglichen Fehler der einzelnen Operationen auf das
Endresultat haben können. Man begreift leicht, dass die Beobachtungen der Zenithdistanzen bei
weitem der delicateste Theil des Ganzen sind, und in der That könnte mancher bei der
ausserordentlichen Kleinheit des Endresultats, dessen Zuverlässigkeit eine Genauigkeit selbst bis
auf Theile von Secunden bei jenen voraussetzt, um so eher Bedenklichkeit haben, da der Verfasser
selbst früher bei anderer Gelegenheit erklärt hat, dass man bei allen mit Hülfe von
Repetitionskreisen bestimmten absoluten Polhöhen immer einer Ungewissheit von mehrern Secunden
ausgesetzt bleibe. Freilich gründete sich diese Behauptung auf die Erfahrung, dass solche
Bestimmungen durch \emph{verschiedene} Kreise gemacht dergleichen Unterschiede zeigten, während die
Resultate durch jeden einzelnen Kreis unter sich vortrefflich übereinstimmten. Bei der
gegenwärtigen Operation hingegen sind alle Beobachtungen mit einem und demselben Instrumente
gemacht, sie haben unter sich die schönste Uebereinstimmung, und es kommt hier nicht auf die
absoluten Bestimmungen selbst, sondern nur auf kleine Unterschiede an. Herr \textsc{von Zach}
benutzt zu einer weitern Bestätigung seiner Resultate die zahlreichen astronomischen
Beobachtungen, welche er theils auf der Königl. Sternwarte zu Marseille, theils auf seinen eignen
Sternwarten La Capellette und St. Peyre angestellt hat. Die Unterschiede zwischen den dadurch
bestimmten Polhöhen dieser drei Punkte (welche von der Gebirgsanziehung nicht mehr merklich
afficirt werden) 
und der Polhöhe der Insel Planier stimmen äusserst nahe mit den Resultaten der geodätischen
Messungen überein, wodurch er die Verbindung mit seinem Dreiecknetze bewirkt hat: während eine
ähnliche Vergleichung mit Notre-Dame des Anges wieder ziemlich übereinstimmend jenen Unterschied
von zwei Secunden herbeiführt. Man könnte die Zulässigkeit dieses Bestätigungsgrundes vielleicht in
Zweifel ziehen, in so fern sich diese fünf Polhöhen auf verschiedene Sterne gründen (Notre-Dame des
Anges und die Insel Planier auf $\alpha$ Adler, hingegen die drei andern auf $\alpha$ und $\beta$
im kleinen Bär). Allein wenn man gehörig erwägt, dass die dabei angewandten Declinationen gerade
diejenigen sind, welche Herr \textsc{von Zach} selbst mit eben diesem Instrumente an einem nicht
sehr viel nordlicher liegenden Orte, Mailand, bestimmt hat, so überzeugt man sich leicht von der
Nichtigkeit dieses Zweifels, in so fern man nur die Voraussetzung gelten lässt, dass die\par
\clearpage
\SourceLeaf{578}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ZACH. L’ATTRACTION DES MONTAGNES.}}%
\makebox[10mm][r]{\textbf{573}}\par\nobreak\medskip
\noindent etwaigen Fehler, die bei den mit dem Kreise bestimmten absoluten Zenithdistanzen Statt finden mögen, für bestimmte Zenithdistanzen unveränderlich, und für wenig verschiedene Zenithdistanzen sehr nahe gleich sind. Was man auch immer von den Ursachen der merkwürdigen von Hrn. \textsc{von Zach} mit \emph{verschiedenen} Kreisen gefundenen Differenzen urtheilen mag, so ist doch nicht zu leugnen, dass ohne die erwähnte Voraussetzung die bleibende Harmonie der mit einerlei Kreise gefundenen Resultate sich nicht erklären lasse. Nach allen diesen Gründen darf man annehmen, dass in der That der gefundene Unterschied von 2 Secunden sehr nahe die Anziehung des Berges Mimet darstellt, dabei wird jedoch kein praktischer Astronom in Abrede sein, dass in diesem Resultate immer noch eine Ungewissheit von einer halben Secunde (wo nicht mehr) zurückbleibe, und sich also dasselbe in keine engeren Grenzen als $1^{\prime\prime}5$ bis $2^{\prime\prime}5$ einschränken lasse. Man muss daher allerdings bedauern, dass eine so schöne und so sorgfältig ausgeführte Operation nur eine so kleine Grösse hervorgebracht hat, gegen welche die unvermeidliche Ungewissheit in einem so bedeutenden Verhältnisse steht. Es ist also um so mehr Schade, dass der zweite Beobachtungsort nicht, anstatt auf der Insel Planier, auf der Nordseite unmittelbar am Berge Mimet genommen ist. Herr \textsc{von Zach} erklärt sich nicht über die Gründe, welche ihn davon abgehalten haben: allein ein so einsichtsvoller Astronom hätte gewiss nicht auf einen Vortheil, der die Wirkung vielleicht verdoppelt hätte, Verzicht geleistet, wenn nicht das Local unübersteigliche Hindernisse dargeboten hätte. Wäre die Wirkung des Mimet bedeutender ausgefallen, so würden wir auch noch sehr eine vollständigere Kenntniss von den körperlichen Abmessungen dieses Berges gewünscht haben: allein unter den obwaltenden Umständen würden doch die Schlüsse, welche man daraus auf die comparative Dichtigkeit des Minet und des ganzen Erdkörpers machen könnte, eine zu beschränkte Genauigkeit geben. Immer aber gewähren die \textsc{von Zach}'schen Messungen, indem sie wenigstens die ausserordentliche Kleinheit des Einflusses einer so bedeutenden Bergmasse beweisen, den wichtigen Nutzen, dass sie uns gegen eine zu voreilige Berufung auf den möglichen Einfluss von Localattractionen, wenn die Messungen nicht zusammenpassen wollen, etwas misstrauischer machen.

Ausser den angezeigten Untersuchungen enthält der sechste Abschnitt ferner die Prüfung einiger Bestimmungen von \textsc{Cassini de Thury} in der Méridienne vérifiée, die von denen des Verf. merklich abweichen. Noch viel grössere und in der That bis zur Entstellung gehende Fehler finden sich in \textsc{Cassini}'s description géometrique de la France und in seiner grossen Charte von Frankreich. --- Endlich gibt der Verf. noch eine Uebersicht der Resultate, welche für die Stellungen verschiedener Sterne theils aus seiner gegenwärtigen Arbeit, theils aus seinen eignen frühern Beobachtungen, theils aus einer kritischen Discussion der Beobachtungen anderer Astronomen folgen. Wir erwähnen davon hier nur die in vielfacher Beziehung so wichtige gerade Aufsteigung des Polarsterns, für welche \textsc{Mathieu}'s Beobachtungen im Jahre 1812 eine Vermehrung von 5 Zeitsecunden gegeben haben. Um hiemit \textsc{von Zach}'s Bestimmung von 1790 in Uebereinstimmung zu bringen, muss man eine eigne Bewegung voraussetzen, und diese findet Herr \textsc{von Zach} durch die Vergleichung mit \textsc{Lacaille}'s Beobachtungen von 1750 auch vollkommen bestätigt, und setzt sie auf $+3^{\prime\prime}177$ in Bogen jährlich. (Die schärfste Bestimmung der gegenwärtigen Rectascension des Polarsterns werden uns die zahlreichen seit fünf Jahren auf der Seeberger Sternwarte angestellten Beobachtungen des Hrn. \textsc{von Lindenau} geben, wovon wir schon vorläufig sagen können, dass sie die von \textsc{Mathieu} gefundene Vergrösserung bestätigen.)

Der beschränkte Raum unserer Blätter erlaubt uns den Inhalt der übrigen Abschnitte des \textsc{von Zach}'schen Werks nur noch kurz zu berühren. Der siebente Abschnitt bestimmt die Höhe der Dreieckspunkte und einiger anderer Oerter über dem mittelländischen Meere. Der achte Abschnitt enthält die Lage einer grossen Anzahl von Punkten in der Stadt Marseille und der umliegenden Gegend nach ihrem Abstande vom Meridian und Perpendikel der dortigen Königl. Sternwarte und nach ihrer Länge\par
\vfill
\noindent{\small VI.}\hfill{\small 119}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{579}
\noindent\makebox[10mm][l]{\textbf{574}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent und Breite, und überdies noch mehrere andere interessante kritische Untersuchungen über
verschiedene Punkte in Marseille, welche in der Geschichte der Astronomie merkwürdig geworden
sind. Endlich gibt Herr \textsc{von Zach} in einem Anhange noch eine neue Berechnung der
sämmtlichen von \textsc{Maskelyne} am Shehallien angestellten astronomischen Beobachtungen,
wodurch indessen das von \textsc{Maskelyne} selbst gefundene Endresultat keine Veränderung
leidet.

\par\bigskip
\hypertarget{native-579-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 10. Seite 89..93. 1815 Januar 19.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

{\setlength{\rightskip}{0pt plus 3em}\emph{Effemeridi astronomiche di Milano per l'anno} 1815 \emph{calcolate da} \textsc{Francesco Carlini}.
\emph{Con appendice. Dalla r.\,c. stamperia di governo.} Mailand 1814. Der Kalender 128, der
Anhang 118 Seiten in Octav.\par}

Die stehenden Artikel, welche dem in seiner musterhaften Einrichtung unverändert gebliebenen
astronomischen Kalender beigegeben sind, und die wir bei Gelegenheit der frühern Jahrgänge
angezeigt haben, sind diesmal durch einen sehr schätzbaren Zusatz vermehrt. Dies ist das
Verzeichniss der 34 \textsc{Maskelyne}'schen Sterne aus \textsc{Piazzi}'s neuem Cataloge
entlehnt, zugleich mit der für 1800 und 1850 berechneten Präcession, der eignen Bewegung, und
den Constanten, welche zur Berechnung der Aberration und Nutation nach Hrn. \textsc{von Zach}'s
Manier nöthig sind, so dass man alles vollständig beisammen hat, was zur Bestimmung des
scheinbaren Orts für das ganze gegenwärtige und selbst für das vorhergehende Jahrhundert
erforderlich ist. Der Anhang enthält folgende wichtige Abhandlungen. Breite der Sternwarte Brera
aus den Beobachtungen der Circumpolarsterne von \textsc{Barnabas Oriani}. Nach einer
wohlgeschriebenen Uebersicht der Beobachtungsmethoden, die in der neuern practischen Astronomie
nach und nach bis jetzt zur schärfsten Bestimmung der Polhöhen überhaupt in Anwendung gebracht
worden sind, kommt der vortreffliche Astronom auf die Mailänder Sternwarte insbesondere, und
erzählt die verschiedenen Versuche, ihre Polhöhe immer schärfer zu berichtigen, unter denen die
neuesten von \textsc{Carlini} mit einem 16zolligen \textsc{Lenoir}'schen Repetitionskreise —
demselben, welchen \textsc{Mechain} in Barcellona und Montjoui gebraucht hatte — angestellten
Beobachtungen noch eine Ungewissheit von einigen Secunden zurückliessen. Seit dem Ende des
Jahres 1810 besitzt nun jene Sternwarte einen 3fussigen Kreis mit stehender Säule von
\textsc{Reichenbach}, mit welchem während eines Zeitraums von einem Jahre eine ununterbrochene
Reihe von Beobachtungen gemacht wurden, die in den Jahrgängen der Mailänder Ephemeriden von 1812
und 1813 vollständig abgedruckt sind. Wir erhalten nun gegenwärtig die erste Ausbeute dieses
reichen Schatzes, nemlich die vollständigen Resultate der Beobachtungen vom Polarstern, $\delta$
Cassiopea und $\varepsilon$ im grossen Bär. Die Uebersicht dieser einzelnen Resultate zeigt immer
noch kleine Unterschiede von einem Tage zum andern, die auf mehrere Secunden gehen, und theils
den unvermeidlichen Beobachtungsfehlern, theils Veränderungen in der Atmosphäre, welche durch
Barometer und Thermometer nicht angezeigt werden, zuzuschreiben sein mögen, wenn man nicht einen
Theil davon der Einrichtung des Instruments selbst beimessen will, an welcher die Verbindungsart
des Kreises mit der Säule bekanntlich einige Bedenklichkeiten veranlasst hat. \textsc{Oriani}
wird, der letztern wegen, noch eine bewegliche Libelle am Kreise selbst anbringen lassen, und es
wird höchst interessant sein, die Wirkung dieser Abänderung zu sehen. Der Polarstern wurde an 159
Tagen unter dem Pole, und an 143 Tagen über dem Pole beobachtet. Es ist merkwürdig, dass die
Beobachtungen bei Tage eine schlechtere Uebereinstimmung, zugleich aber eine kleinere
Zenithdistanz geben, als die Beobachtungen bei Nacht. \textsc{Oriani} hat daher jene ganz
ausgeschlossen, und so aus den übrigen abgeleitet
\par
\clearpage
\SourceLeaf{580}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{CARLINI. EFFEMERIDI ASTRONOMICHE.}}%
\makebox[10mm][r]{\textbf{575}}\par\nobreak\medskip

\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Polhöhe der Sternwarte Brera $.\;.\;.\;.$ & $49^{\circ}\,28^{\prime}\,0^{\prime\prime}713$ \\
Declination des Polarsterns für 1811 $.\;.$ & $88\phantom{\circ}\,17\phantom{^{\prime}}\,59.494$ \\
\end{tabular}\end{center}
\noindent Nähme man aus \emph{sämmtlichen} Beobachtungen das Mittel, so fände sich nach unsrer Rechnung
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Polhöhe der Sternwarte $.\;.\;.\;.\;.\;.\;.$ & $49^{\circ}\,28^{\prime}\,1^{\prime\prime}242$ \\
Declination 1811 $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $88\phantom{\circ}\,17\phantom{^{\prime}}\,59.583$ \\
\end{tabular}\end{center}
\noindent \textsc{Oriani} hat jenen Weg gewählt, weil er die Unterschiede der Tagbeobachtungen besondern Modificationen der Atmosphäre zuschreibt. Allein ein Theil derselben mag wohl immer auf Rechnung der jährlichen Parallaxe gesetzt werden. Dürften wir von fremden Einflüssen, die am Tage immer oder wenigstens überwiegend in einerlei Sinn wirken, abstrahiren, so würden wir geneigt sein, auf das aus unsrer Rechnung hervorgehende Resultat einer Declinationsparallaxe von $0^{\prime\prime}7$ im Maximum einiges Gewicht zu legen: es würde dieser eine Rectascensionsparallaxe von $1^{\mathrm{s}}5$ in Zeit entsprechen, welche man um so leichter für zulässig halten könnte, da \textsc{Piazzi} aus den Palermer Beobachtungen sogar das Doppelte gefunden hat. --- Der Stern $\delta$ Cassiopea war in 95 obern und 54 untern, so wie $\varepsilon$ des grossen Bär in 26 obern und 55 untern Culminationen beobachtet, und zwar immer nur bei Nacht oder in der Dämmerung, weshalb \textsc{Oriani} hier keine Beobachtungen auszuschliessen für nöthig fand. Die Polhöhe ergab sich hiernach
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
aus $\delta$ Cassiopea $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $45^{\circ}\,28^{\prime}\,0^{\prime\prime}975$ \\
aus $\varepsilon$ des grossen Bär $.\;.\;.\;.\;.\;.\;.$ & $45\phantom{\circ}\,28\phantom{^{\prime}}\,0.\,28$ \\
\end{tabular}\end{center}
\noindent und die Declinationen für 1811
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
von $\delta$ Cassiopea $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $59^{\circ}\,14^{\prime}\,53^{\prime\prime}415$ \\
von $\varepsilon$ im grossen Bär $.\;.\;.\;.\;.\;.\;.$ & $56\phantom{\circ}\,59\phantom{^{\prime}}\,15.\,19$ \\
\end{tabular}\end{center}
\noindent Genau genommen liegt indessen in jener nahen Uebereinstimmung nicht sowohl eine Bestätigung der Polhöhe, als ein Beweis für die Güte der bei den Rechnungen angewandten \textsc{Carlini}'schen Refractionstafel, von der wir wünschten, dass sie gleichfalls einen stehenden Artikel der Ephemeriden ausmachen möchte. \textsc{Oriani} fügt am Schluss noch ein Verzeichniss der Declinationen von 3c Circumpolarsternen bei (die obigen drei mitgerechnet), ohne indessen von diesen die Resultate der einzelnen Beobachtungen zu geben. In Rücksicht der Polhöhe stimmen auch die andern Sterne, wie uns \textsc{Oriani} versichert, alle bis auf einige Zehntel einer Secunde mit dem oben gegebenen Resultate durch den Polarstern überein.

Der \emph{zweite} Aufsatz, gleichfalls von \textsc{Oriani}, bestimmt die Opposition des Mars 1813, wo \textsc{Carlini} die geraden Aufsteigungen am Mittagsfernrohr, \textsc{Oriani} die Abweichungen am Kreise beobachtet hatte. Der mittlere Fehler der \textsc{von Lindenau}'schen Marstafeln wurde $-4^{\prime\prime}8$ in der Länge, $+18^{\prime\prime}8$ in der Breite, geocentrisch, gefunden. --- Hierauf folgt eine schätzbare Reihe Meridianbeobachtungen der Sonne am Mauerquadranten von \textsc{Angelo Cesaris} von Anfang 1808 bis Ende 1811 als Fortsetzung der in den Jahrgängen 1809 und 1810 gelieferten. --- Der hierauf folgende Aufsatz von \textsc{Carlini} liefert Tafeln für die Mittelpunktsgleichung der Ceres und für die Reduction dieses Planeten auf die Ekliptik. Jene ist für die Excentricität $0.0784$, diese für die Neigung $10^{\circ}\,37^{\prime}\,40^{\prime\prime}$ berechnet; zugleich sind die Aenderungen für $0.0001$ Aenderungen der Excentricität und $10^{\prime\prime}$ Aenderung der Neigung beigefügt. Aehnliche Tafeln für die Pallas, Juno und Vesta werden für den nächsten Jahrgang versprochen. Wir gestehen, dass wir bei der Pallas und Juno dergleichen Tafeln nicht ganz zweckmässig finden können, insofern die Theorie dieser Planeten auch in Zukunft doch die Form \emph{veränderlicher} Elemente wird behalten müssen, und die Veränderungen viel zu gross sind, um durch solche Tafeln Bequemlichkeit für die Rechnung gewinnen zu können. Um von der Grösse dieser Veränderlichkeit einen Begriff zu geben, bemerken\par
\clearpage
\SourceLeaf{581}
\noindent\makebox[10mm][l]{\textbf{576}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent wir, dass bei der Opposition des Jahrs 1803 die Excentricität der Pallasbahn $=0.24554$, bei der
Opposition des Jahrs 1814 hingegen $=0.24135$ gewesen ist. Bei der gegenwärtigen Gestalt der
Berechnung der Planetenbewegungen kann man auch dieser Tafeln sehr füglich entbehren. Die
meteorologischen Beobachtungen auf der Mailänder Sternwarte im Jahre 1813 beschliessen den Band:
welch ein glückliches Clima für die praktische Astronomie, wo in Einem Jahre 188 heitere Tage
gezählt werden!

\par\bigskip
\hypertarget{native-581-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 28. Seite 265..277. 1815 Februar 18.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Astronomisches Jahrbuch für das Jahr} 1817 \emph{nebst einer Sammlung der neuesten in die
astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten.
Berechnet und herausgegeben von} J. E. \textsc{Bode}, \emph{Königl. Astronomen und Mitglied der
Academie.} Beim Verfasser und in Commission bei J. E. \textsc{Hitzig}. 
Berlin 1814. 260 Seiten in Octav, nebst einer Kupfertafel.

Das Jahr 1817 hat nur zwei in Europa nicht sichtbare Sonnenfinsternisse. Unter den Phänomenen,
die die besondere Aufmerksamkeit der Astronomen verdienen, zeichnen wir eine sehr nahe
Zusammenkunft der Venus mit dem Regulus aus, die nach Hrn. \textsc{Bode}'s Berechnung den
28. September $14^{\mathrm{u}}$ Berliner Zeit Statt haben wird, und sich demnach in dem
östlichen Theile von Europa sehr gut wird beobachten lassen. Nach Hrn. \textsc{Bode}'s Rechnung
geht die Venus nur Eine Minute dem Stern südlich vorbei, so dass zu einer wirklichen Bedeckung
nur sehr wenig fehlen wird. Dergleichen Phänomene verdienen im Voraus nach aller Schärfe berechnet
zu werden, und \emph{wirkliche} Bedeckungen der grössern Sterne von der Venus, besonders wenn
diese näher bei der untern Conjunction mit der Sonne sich befindet, verdienten unsrer Ueberzeugung
nach eben so sehr, dass ihretwegen grosse Reisen unternommen würden, wie die Durchgänge der Venus
vor der Sonne. Merkwürdig ist auch eine eben so nahe aber in Europa unsichtbare Zusammenkunft des
Mars mit dem Saturn den 18. April $7^{\mathrm{u}}$, die der Sternwarte auf Botanybay zur
Beobachtung zu empfehlen sein würde.

Die \emph{Zusätze} zu dem vorliegenden Bande des Jahrbuches fangen mit Ephemeriden für die Pallas
von Hrn. \textsc{Nicolai}, für die Juno von Hrn. \textsc{Möbius} und für die Vesta von Hrn.
\textsc{Gerling} an. Es folgen Beobachtungen und parabolische Elemente des zweiten Cometen vom
Jahre 1813 von Hrn. Dr. \textsc{Olbers}. --- Astronomische Beobachtungen auf der Prager Sternwarte
im Jahre 1813 von den Hrn. \textsc{David} und \textsc{Bittner}. Die hier empfohlene Methode,
Azimuthe durch correspondirende horizontale Abstände von einem Sterne bei gleichen Höhen ohne
Zuziehung der Zeit zu bestimmen, ist an sich sehr gut, und würde auch, bei Anwendung eines
Instruments, an dem beide, der horizontale und der verticale Kreis hinlängliche Grösse und
Eintheilung haben, zu sehr genauen Bestimmungen geeignet sein. Allein bei Anwendung eines
Theodolithen, dessen Höhenkreis, oder eines Kreises, dessen Azimuthalkreis nur in Minuten
getheilt ist, kann natürlich nur eine beschränktere Genauigkeit davon erwartet werden. Bei dem
erstern Instrument würde jenem nachtheiligen Umstande zwar ausgewichen, wenn man das Fernrohr auf
der beobachteten Höhe unverrückt stehen liesse, dann fiele aber dagegen der Vortheil der
Vervielfältigung weg. Bei Anwendung des Kreises würden ausserdem noch kleine Fehler in der
Berichtigung der Querlibelle und des Parallelismus der Gesichtslinie mit der Ebene des
Instruments, (die nicht wohl ganz zu vermeiden, aber bei der eigentlichen Bestimmung des Instruments
unschädlich sind) in ihrer ganzen Stärke auf das Resultat wirken: diese Fehler lassen sich
indessen aufheben, wenn man am folgenden Tage dieselben Beobachtungen bei einer entgegengesetzten
Lage des Kreises wiederholt, da sie sodann
\par\clearpage
\endgroup
\par
\clearpage
\begingroup\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{582}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE. ASTRONOMISCHES JAHRBUCH.}%
\makebox[12mm][r]{\large\bfseries 577}\par\nobreak\medskip
\noindent auch in entgegengesetztem Sinn wirken müssen. --- Noch einige Bemerkungen und Zusätze zu den Beobachtungen über $\eta$ Antinous im astronomischen Jahrbuche 1816 von Hrn. Prof. \textsc{Wurm}. Mit Zuziehung von zehn ältern Beobachtungen von \textsc{Pigott}, welche Hrn. \textsc{Wurm} bisher entgangen waren, und noch einigen eigenen, so wie mit Anwendung der Methode der kleinsten Quadrate bestimmte dieser geschickte Astronom die Periode nunmehro auf 7,17604 Tage, und die Epoche 1800 Januar 4,504. Zugleich werden nach dieser Bestimmung neue Tafeln mitgetheilt. --- Verschiedene schätzbare astronomische Beiträge von Hrn. Prof. \textsc{Littrow} in Kasan betreffen die Entwickelung der Mittelpunktsgleichung in eine Reihe; die Theorie der Epicykel, durch die, wie der Verf. sehr gut zeigt, die elliptischen Bewegungen zugleich in Beziehung auf die Länge und den Radius Vector sich nicht darstellen lassen; eine Methode die Kreisbahn eines Planeten aus zwei Beobachtungen zu bestimmen, welche zwar allgemeiner und der Form nach einfacher ist, als die von demselben Verfasser im Jahrbuch 1816 entwickelte; aber bei mässigen Bewegungen wegen des eingeführten Cosinus derselben in der Ausübung geringere Genauigkeit geben würde, obwohl freilich gegenwärtig die ganze Aufgabe nur ein theoretisches Interesse hat; ferner (wovon dieselbe Bemerkung gilt) Bestimmung einer geradlinigen Bahn aus vier beobachteten Längen (dieser Aufsatz ist nur durch Druckfehler ganz entstellt); dieselbe Aufgabe für drei vollständige Beobachtungen, wo der Verf. die aus der \emph{Theoria motus corporum coelestium} entlehnte Auflösung auf drei Vestabeobachtungen anwendet (an sich ist die Voraussetzung wie in dem angeführten Werke, Art. 131 gezeigt ist, auch nicht einmal als Näherung statthaft, wiewohl Herr \textsc{Littrow} sie auch nur vorschlägt, um einen neu entdeckten Himmelskörper nach kurzer Unterbrechung leichter wieder zu finden, zu welchem Zweck indessen auch schon die gewöhnlichen Interpolationsmethoden hinreichen werden). Ferner giebt Herr \textsc{Littrow} eine indirecte Auflösung der Aufgabe, aus den Höhen zweier Sterne die Zeit und Polhöhe zu finden, die zwar an sich zweckmässig ist, aber an Bequemlichkeit noch gewinnt, wenn man sich dabei der logarithmischen Differenzen bedient; ausserdem muss auch noch bemerkt werden, dass so oft die Stundenwinkel $\alpha$, $\alpha^{\prime}$ kleiner als $90^{\circ}$ sind, man besser thut, $\frac{1}{2}\alpha$ und $\frac{1}{2}\alpha^{\prime}$ durch ihre Sinus nach den bekannten Formeln zu bestimmen. Die neue Methode, Circummeridianhöhen zu berechnen, würden wir der gewöhnlichen nachsetzen; die Vergrösserung der Genauigkeit ist zu unbedeutend, da doch der Fehler von derselben Ordnung bleibt, wie bei der letztern, wenn man sich mit dem ersten Gliede begnügt. Eben so ziehen wir bei der letzten auf das Erdsphäroid sich beziehenden Aufgabe den hier gegebenen Reihen die ihnen gleichgültigen endlichen Ausdrücke vor. --- Es folgen hierauf astronomische Beobachtungen auf der Sternwarte zu Wien von den Hrn. \textsc{Triesnecker} und \textsc{Bürg} und auf der Sternwarte zu Cremsmünster von Hrn. \textsc{Derfflinger}. --- Beobachtungen zur Bestimmung der geographischen Lage von Port Jackson, aus \textsc{Malaspinas} Papieren berechnet von Hrn. J. \textsc{Oltmanns}. Es wird uns hier Hoffnung gemacht zu einer vollständigen Bearbeitung sämmtlicher Beobachtungen. --- Die Ideen zur Perturbationsrechnung nach \textsc{Keppler} von Hrn. Prof. J. W. \textsc{Pfaff} in Nürnberg, scheinen uns doch zu oberflächlich, um irgend ein Resultat zu geben. Die hier aufgestellte Form für die Störungsgleichungen des Knoten und der Neigung (oder vielmehr für ihre Differentialänderungen) scheint uns ganz unfruchtbar, und es folgen namentlich keine solche Beziehungen daraus, wie Herr \textsc{Pfaff} glaubt, da z. B. Gleichungen von einerlei Periode aus den Gliedern $Fxx^{\prime}$ und $Gyy^{\prime}$ hervorgehen. --- Beobachtungen auf der Wilnaer Sternwarte von Hrn. Prof. \textsc{Sniadecky}. --- Bemerkungen über angestellte geographische Ortsbestimmungen in Ungarn, Oesterreich und Bayern, vom Hrn. Prof. \textsc{Bürg}, enthalten eine Rechtfertigung gegen einen Aufsatz der monatlichen Correspondenz, in welchem man besonders die zu Wien gemachten Azimuthalbestimmung zweifelhaft zu machen gesucht hatte. --- Ueber den Cometen 1558 von Hrn. Dr. \textsc{Olbers}. Man kannte von diesem Cometen bisher nur drei Beobachtungen des Landgrafen \textsc{Wilhelm} vom 20., 21. und 23. September, und eine des \textsc{Cornelius Gemma} vom 20. September, welche letztere von
\par
\vfill\noindent{\small VI.}\hfill{\small 120}\hspace*{.18\linewidth}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{583}%
\makebox[12mm][l]{\large\bfseries 578}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent der gleichzeitigen des Landgrafen sehr verschieden war. Durch eine sehr glückliche Verbesserung des
Textes bei \textsc{Gemma}, indem statt distabat 20 die gelesen wird, distabat eo die hebt Herr Dr. \textsc{Olbers} diesen Widerspruch auf das befriedigendste. \textsc{Gemma}'s Beobachtung gilt nun für den 17. August, und macht
eine wenigstens einigermassen genäherte Bestimmung der Bahn des Cometen, welche hier mitgetheilt
wird, möglich. --- Einige physisch-astronomische Beobachtungen des Saturn, Mars, des Mondes, der
Venus und Sonne von Hrn. Dr. \textsc{Gruithusen} in München geben merkwürdige Beweise von der Vortrefflichkeit der \textsc{Fraunhofer}'schen Fernröhre. --- Noch von Hrn. Prof. \textsc{Oltmanns} ein Beitrag zur Längenbestimmung von \textsc{Quito} aus verschiedenen von den Französischen Academikern gemachten Beobachtungen;
und die Berechnung der unlängst zur Sprache gebrachten totalen Sonnenfinsterniss zu Mirabeau in der
Provence den 3. Juni 1239. Herr \textsc{Oltmanns} macht davon eine glückliche Anwendung auf die Bewegung
des Mondsknoten, die so wie sie in Hrn. \textsc{Oltmanns} Tafeln angesetzt war, hienach eine Verringerung
von $1^{\prime}40^{\prime\prime}$ auf 100 Jahre nöthig hat. Mit Zuziehung von zwei andern ähnlichen Beobachtungen findet
Herr \textsc{Oltmanns} im Mittel diese Verminderung der hundertjährigen Bewegung $1^{\prime}14^{\prime\prime}$. --- Die Tafeln für
die scheinbaren Oerter des Polarsterns von Hrn. Prof. \textsc{Bessel}, sind für die beobachtenden Astronomen
ein ungemein schätzbares Geschenk. Es ist schade, dass der Verfasser dabei die neuern Beobachtungen
der geraden Aufsteigung dieses Sterns von verschiedenen Astronomen noch nicht benutzen konnte, die
übereinstimmend die Nothwendigkeit einer Vergrösserung (von etwa 4 Secunden in Zeit gegenwärtig)
beweisen. Wir hätten gewünscht, dass auch die reinen mittlern Stellungen für jedes Jahr beigefügt
wären, um die Bestimmungen anderer Astronomen bequemer vergleichen zu können. Von Hrn. Prof.
\textsc{Bürg} Bemerkungen über die Revision seiner frühern Mondberechnungen. Hr. \textsc{Bürg} hat angefangen, zum
Behuf einer nochmaligen Verbesserung seiner Mondtafeln, die Greenwicher Beobachtungen seit 1765
mit denselben zu vergleichen: die Resultate dieser mühsamen Arbeit, wie sie auch immer ausfallen
mögen, werden gewiss interessant und lehrreich sein. --- Beobachtungen der Juno und neue Elemente
ihrer Bahn; Berechnung der nächsten Opposition der Pallas und andere astronomische Nachrichten von
Hrn. Prof. \textsc{Gauss}. --- Etwas über die Erwartung neuer Entdeckungen am Himmel durch Fernröhre. Es
werden hier die Schwierigkeiten entwickelt, die der fortschreitenden Verbesserung der Sehwerkzeuge
Grenzen setzen: wir gestehen indess, dass wir dadurch doch nicht von der völligen Unüberwindlichkeit
dieser Hindernisse überzeugt sind. In wie fern die Brauchbarkeit der Vorschläge, das Fernrohr durch
ein Uhrwerk der Bewegung der Sterne folgen zu lassen, durch die hier hervorgehobenen Mängel gemindert oder gar aufgehoben werde, müssen wir auf sich beruhen lassen, auch verstehen wir nicht ganz,
wie S.\,218 behauptet werden kann, dass bei dem beständigen Hin- und Herfliegen des Bildes eine ruhige Wahrnehmung \emph{während der wenigen Secunden seines Durchganges} unmöglich sei, da ja eben die
Vorrichtung die Wirkung hat, das Bild auf lange Zeit im Felde zu erhalten. Sollte indess die Erfahrung das Gewicht dieses Vorwurfs bestätigen, so würde, däucht uns, die Mechanik wohl Mittel finden
können, auch ohne Zahn und Getriebe. dem Fernrohr eine höchst sanfte und gleichförmige Bewegung
zu geben. Das Haupthinderniss, die Wirkung der Sehwerkzeuge immer weiter zu treiben, möchte wohl
in den atmosphärischen Oscillationen liegen, die desto merklicher werden, je mehr jene vergrössern. ---
Ueber zwei veränderliche Sterne im Herkules von Hrn. Dr. \textsc{Koch} in Danzig. Leider ist auch die Danziger Sternwarte, aus der so manche nützliche Beobachtungen hervorgegangen sind, ein Opfer der letzten Belagerung geworden. Der in der Anmerkung von Hrn. \textsc{Bode} mit $m$ bezeichnete Stern, der noch
in keinem Verzeichnisse steht, ist übrigens schon von unserm Hrn. Prof. \textsc{Harding} bestimmt worden, und
befindet sich auf dem XVI. Blatt von dessen Himmelskarten. --- Die mittlern Stellungen von 28 der
vornehmsten Sterne aus den Plejaden nach \textsc{Piazzi}'s neuem Sternkatalog; aus eben demselben die mittlern
Stellungen der 36 \textsc{Maskelyne}'schen Fundamentalsterne, und endlich die des Polarsterns. Sehr merkwür-
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{584}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE. ASTRONOMISCHES JAHRBUCH.}%
\makebox[12mm][r]{\large\bfseries 579}\par\nobreak\medskip
\noindent dig ist bei letzterm die aus den Beobachtungen des Hrn \textsc{Cacciatore} folgende Rectascensionsparallaxe von
$2^{\mathrm{s}}885$ in Zeit, die uns indessen zu gross scheint, und sich mit den zahlreichen von Hrn. \textsc{von Lindenau}
auf der Seeberger Sternwarte angestellten Beobachtungen nicht vereinigen lässt. Aus \textsc{Oriani}'s beobachteten
Zenithdistanzen hatten wir nur eine halb so grosse Parallaxe abgeleitet (M. s. das 10. St. dieser Blätter
[S. 574 d. B.]), die freilich auch keine absolute Zuverlässigkeit hat. Die jährliche eigne Bewegung des
Polarsterns in gerader Aufsteigung findet \textsc{Piazzi} aus Vergleichung

\begin{center}
\small\begin{tabular}{@{}l@{\hspace{8pt}}c@{\hspace{8pt}}r@{}}
mit Hevel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+6^{\mathrm{s}}82$\\
Flamstead & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+9.03$\\
La Caille & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+3.96$\\
Bradley & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+1.62$\\
\end{tabular}
\end{center}
\noindent in Zeit; Herr \textsc{von Zach} hatte aus Vergleichung der Bestimmungen von \textsc{La Caille} und \textsc{Mathieu} gefunden
$+3^{\mathrm{s}}177$. Es wäre sehr zu wünschen, dass dieser wichtige Gegenstand einmal sorgfältig untersucht
würde, wobei aber alle Originalbeobachtungen vorher auf eine gleichförmige Art reducirt werden müssten. ---
Astronomische Beobachtungen auf der Königl Sternwarte zu Berlin im Jahre 1813. --- Beobachtungen auf der
Sternwarte zu Dorpat von Herrn Prof. \textsc{Struve} in den Jahren 1812, 1813 und 1814. --- Noch verschiedene
Beobachtungen zu Cremsmünster. --- Ferner Nachrichten über den Doppelstern 61 Cygni aus \textsc{Piazzi}'s Libro
sesto del reale osservatorio (wo die merkwürdige eigne Bewegung dieses Doppelsterns zuerst angezeigt war)
und aus dem neuen grossen Sterncatalog dieses Astronomen. --- Nachweisung, dass von acht am Himmel vermissten
Fixsternen keiner die Ceres, Pallas, Juno oder Vesta war. Wir bemerken hiebei, dass alle diese Sterne bis auf
den in der nordlichen Krone, bereits im neunten Bande der monatlichen Correspondenz (S. 153. 151. 241. 155.
243. 241. 246) discutirt, und namentlich alle hier angeführten \textsc{Mayer}'schen Sterne aus den Originalpapieren
bereits befriedigend erklärt sind. ---

Unter den vermischten Bemerkungen und Nachrichten, die wie gewöhnlich am Schlusse des Jahrbuches angehängt
sind, heben wir hier nur eine aus, nemlich eine Stelle aus einem Briefe des Hrn. Dr. \textsc{Reche} in Mühlheim
am Rhein vom 6. Mai 1814, welcher zufolge Herr Prof. \textsc{Kramp} in Strassburg während der Blockade dieser
Stadt das Problem, die Bahn eines Cometen aus drei Beobachtungen zu bestimmen, auf eine neue Weise aufgelöst
und gefunden hat, dass alle von ihm berechneten Cometenbahnen, die man bisher für Parabeln angesehen hatte,
\emph{ganz gewiss und bestimmt} Hyperbeln sind. Da eine solche Ankündigung sehr auffallend sein muss, und die
Arbeit des Hrn. \textsc{Kramp} seitdem im Julistück der mathematischen Zeitschrift erschienen ist, die zu Nimes
unter dem Titel Annales de mathématiques pures et appliquées seit einigen Jahren herauskommt, so wird es
hier der Ort sein, mit der vorstehenden Anzeige noch die Beurtheilung dieser Abhandlung zu verbinden.

Es kommt hier auf zwei Umstände an, theils auf den Werth der Methode an sich, theils auf die Art ihrer
Anwendung auf wirklich beobachtete Cometen, und die Zuverlässigkeit der daraus hervorgehenden Resultate.
Wir wollen zuerst einiges über die letzteren bemerken. In dieser Abhandlung ist nur von der Anwendung auf
Einen Cometen die Rede, nemlich auf den von 1781, wo Herr \textsc{Kramp} aus den Beobachtungen vom 14, 19. und
25. November eine Hyperbel ableitet, deren Excentricität $= 4,580652$, und Periheldistanz $1,048364$. Wer
nur einige Erfahrung in Berechnung von Cometenbahnen hat, dem würde die kurze Zwischenzeit schon hinreichen,
um die Zuverlässigkeit dieses Resultats zu würdigen. Wir müssen indessen noch hinzusetzen, dass weit
entfernt, die gefundenen Elemente an andern Beobachtungen zu prüfen, sie nicht einmal mit den drei zum
Grunde liegenden Beobachtungen selbst verglichen werden, und dass eine solche Prüfung demjenigen, der sie
etwa selbst vornehmen wollte, dadurch wenigstens sehr erschwert ist, dass Herr \textsc{Kramp} die Berechnung
der Elemente nicht einmal zu
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{585}%
\makebox[12mm][l]{\large\bfseries 580}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Ende geführt hat, so dass Länge des Perihel und Durchgangszeit fehlen. Wenn man nun endlich noch bemerkt,
dass die Erdbahn bei der ganzen Rechnung als ein Kreis betrachtet ist, so wird man es wohl für eine
überflüssige Mühe halten, noch besonders zu untersuchen, ob vielleicht auch in der numerischen
Rechnung selbst noch Fehler begangen sind, wofür der \emph{bedeutende} Unterschied zwischen dem Werthe der
Grösse
\[
P\!\cdot\!Q^{\prime\prime} - P^{\prime\prime}Q = 0.4614411
\]
und der Summe der beiden Grössen
\[
\begin{aligned}
PQ^{\prime} - P^{\prime}Q &= 0.2133547\\
P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime} &= 0.2495918
\end{aligned}
\]
welche Summe eigentlich, als Folge der Methode, jener ersten Grössen \emph{genau} gleich werden sollte, zu
sprechen scheint. (Herr \textsc{Kramp} urtheilt hierüber anders, und nennt diese beträchtliche Verschiedenheit
eine egalité presque rigoureuse, aber wozu mit sieben Decimalen rechnen, wenn man nicht einmal die dritte
verbürgen könnte?) Wir sagen \emph{scheint}, weil es vielleicht möglich wäre, dass dieser Unterschied
eine Folge der Weglassungen S. 13 wäre.

Wir wenden uns nun zu der Methode selbst. Es ist schon erinnert, dass Herr \textsc{Kramp} (in der That ohne
alle Noth) die Excentricität der Erdbahn ganz vernachlässigt. Das Wesentliche der Methode lässt sich
mit wenigen Worten angeben. Herr \textsc{Kramp} bezeichnet die halbe grosse Axe der Bahn des Himmelskörpers
mit $b$; die Coordinaten seiner drei Oerter in der Bahn und auf die Knotenlinie als Abscissenlinie bezogen
mit $bP$, $bP^{\prime}$, $bP^{\prime\prime}$; $bQ$, $bQ^{\prime}$, $bQ^{\prime\prime}$. Diese sechs Grössen lassen sich durch die Beobachtungsdata,
die Neigung der Bahn $\beta$ und die Länge des aufsteigenden Knoten $\delta$ (wie bekannt ist) leicht
bestimmen. Von der andern Seite findet hingegen Herr \textsc{Kramp}, durch Combination der Formeln die sich
auf die \textsc{Kepler}'schen Gesetze beziehen, und indem er die Unterschiede der excentrischen Anomalien
ihren Sinus gleich setzt, die drei Grössen
\[
\begin{gathered}
PQ^{\prime} - P^{\prime}Q\\
P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime}\\
PQ^{\prime\prime} - P^{\prime\prime}Q
\end{gathered}
\]
resp. den Zwischenzeiten $t$, $t^{\prime}$, $t+t^{\prime}$ proportional, so dass man die Gleichung hat
\[
0 = PQ^{\prime} - P^{\prime}Q + P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime} + P^{\prime\prime}Q - PQ^{\prime\prime}
\]
welche Herr \textsc{Kramp} eine équation essentielle et très remarquable par sa simplicité nennt. ---
Indem nun Herr \textsc{Kramp} in den beiden Gleichungen
\[
\begin{aligned}
(t+t^{\prime})(PQ^{\prime}-P^{\prime}Q) &= t(PQ^{\prime\prime}-P^{\prime\prime}Q)\\
(t+t^{\prime})(P^{\prime}Q^{\prime\prime}-P^{\prime\prime}Q^{\prime}) &= t^{\prime}(PQ^{\prime\prime}-P^{\prime\prime}Q)
\end{aligned}
\]
für $P$, $P^{\prime}$, $P^{\prime\prime}$, $Q$, $Q^{\prime}$, $Q^{\prime\prime}$ ihre Werthe durch $\beta$ und $\delta$ substituirt (wo $b$ offenbar
herausfällt), erhält er zwei Gleichungen zwischen $\beta$ und $\delta$, aus denen er mit Weglassung von
ein Paar Gliedern, durch Elimination von $\beta$ endlich eine kubische Gleichung für $\operatorname{tang}\delta$ ableitet.
Aus dieser wird $\delta$ bestimmt, sodann aus einer der beiden eben gedachten Gleichungen (oder beiden)
$\beta$, sodann die Grössen $bP$, $bP^{\prime}$, $bP^{\prime\prime}$, $bQ$, $bQ^{\prime}$, $bQ^{\prime\prime}$, und aus vier dieser Grössen, nach
Methoden die wir Kürze halber hier übergehen, die übrigen Elemente des Kegelschnittes.

Es wird sehr leicht sein, die gänzliche Unstatthaftigkeit dieser Methode zu beweisen. Wir sehen hier an
die Stelle der Bewegungsgesetze die Proportionalität der mehrmals erwähnten drei Grössen zu den
Zwischenzeiten treten. Blos auf diese Proportionalität oder die ihr gleichgeltenden zwei Gleichun-
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{586}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.}%
\makebox[12mm][r]{\large\bfseries 581}\par\nobreak\medskip
\noindent gen und den Satz, dass die drei Oerter in Einer Ebene liegen, wird die ganze Auflösung gegründet. Die
drei Grössen
\[
bb(PQ^{\prime}-P^{\prime}Q), \quad bb(P^{\prime}Q^{\prime\prime}-P^{\prime\prime}Q^{\prime}), \quad bb(PQ^{\prime\prime}-P^{\prime\prime}Q)
\]
sind, wie man sogleich bemerken wird, nichts anderes als die drei in der Theoria motus Corporum Coelestium
art. 112. mit $n^{\prime\prime}$, $n$, $n^{\prime}$ bezeichneten Grössen. Es ist aber dort im Art. 114. bewiesen, dass die
Distanzen von der Erde \emph{linearisch} bestimmt werden, sobald das Verhältniss dieser drei Grössen als
bekannt angesehen wird. Es ist folglich ein Fehler, wenn Herr \textsc{Kramp} eine Aufgabe, deren \emph{strenge}
Auflösung blos eine Gleichung des ersten Grades erfordert, auf eine cubische Gleichung bringt, selbst mit
Vernachlässigung einiger Glieder, mit deren Zuziehung bei Hrn. \textsc{Kramp}'s Behandlung sogar eine
biquadratische Gleichung hervorgegangen wäre. Doch dies ist noch weniger wichtig, als der zweite Umstand,
dass in dem angeführten Werke im Art. 131. schon ausführlich die Unstatthaftigkeit bewiesen ist, jene
drei Grössen $n^{\prime\prime}$, $n$, $n^{\prime}$ \emph{zugleich} den Zwischenzeiten $t$, $t^{\prime}$, $t+t^{\prime}$ proportional zu setzen,
indem das Resultat auch nicht einmal als Annäherung gelten darf.

War Hrn. \textsc{Kramp}, wie es fast scheint, die Theoria motus corporum coelestium, welche fünf Jahre vor
der Blokade von Strassburg erschienen ist, unbekannt, so hätte er sich doch leicht überzeugen können,
dass der wahre Geist seiner Methode eigentlich auf einem Princip beruhet, dessen Verwerflichkeit schon seit
langer Zeit bekannt ist. Die oben erwähnten drei Grössen sind nemlich, wie einige Aufmerksamkeit sogleich
zeigt, nichts weiter als die doppelten Flächen der Dreiecke zwischen dem ersten und zweiten, zweiten und
dritten, ersten und dritten Radius Vector; diese drei Grössen also \emph{zugleich} den drei Zwischenzeiten
proportional setzen, heisst nichts weiter, als die drei Oerter des Cometen in Einer geraden Linie annehmen,
deren beide Stücke den Zwischenzeiten proportional sind. Und so ist auch Hrn. \textsc{Kramp}'s sogenannte
équation essentielle durchaus nichts weiter, als die Bedingungsgleichung für die Lage der drei Oerter in
Einer geraden Linie. Dass aber in dem Cometenproblem diese Voraussetzung theils auf eine Auflösung führen
muss, die nur Gleichungen des ersten Grades erfordert, theils aber wirklich auch nicht einmal als Näherung
zulässig ist, dies sind längst bekannte Wahrheiten, worüber man auch besonders in \textsc{Olbers}
vortrefflicher und von Hrn. \textsc{Kramp} selbst in gegenwärtiger Abhandlung angeführten Schrift einen
eben so gründlichen als lichtvollen Beweis findet.

\par\bigskip
\GaussNewcommand{\ObservedVenusFraction}{\hbox{\vrule width0pt height7.600000bp depth0pt\pdfliteral{q 0 g 0.205405 4.313514 m 0.000000 4.108108 l 0.000000 3.902703 l 0.205405 3.697297 l 0.821622 3.697297 l 1.027027 3.902703 l 1.232432 3.902703 l 1.437838 3.697297 l 1.437838 3.286486 l 1.232432 3.081081 l 1.027027 3.081081 l 0.821622 2.875676 l 0.821622 2.054054 l 1.232432 1.643243 l 1.232432 1.232432 l 1.027027 1.027027 l 1.027027 0.205405 l 1.232432 0.000000 l 1.437838 0.000000 l 1.643243 0.205405 l 1.848649 0.205405 l 2.054054 0.000000 l 2.464865 0.000000 l 2.670270 0.205405 l 2.875676 0.205405 l 3.697297 1.027027 l 3.697297 2.670270 l 3.081081 3.286486 l 3.081081 3.697297 l 3.286486 3.902703 l 3.697297 3.902703 l 3.902703 3.697297 l 4.724324 3.697297 l 4.929730 3.902703 l 4.929730 4.108108 l 4.724324 4.313514 l 3.286486 4.313514 l 3.081081 4.108108 l 1.027027 4.108108 l 0.821622 4.313514 l h 2.259459 7.600000 m 1.027027 6.367568 l 1.027027 6.162162 l 1.232432 5.956757 l 1.437838 5.956757 l 1.848649 5.545946 l 1.848649 5.135135 l 2.259459 4.724324 l 2.875676 4.724324 l 3.081081 4.929730 l 3.081081 5.135135 l 2.875676 5.340541 l 2.875676 7.394595 l 2.670270 7.600000 l h f* Q}\kern4.929730bp}}

\Needspace{8\baselineskip}
\hypertarget{native-586-lower}{}
\begin{center}\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 40. Seite 385..396. 1815 März 11.\par\smallskip
\rule{\linewidth}{.3pt}}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour
l'an} 1816; \emph{ publiée par le bureau des longitudes.} Paris. Bei der Witwe Courcier. November 1813. 360 Seiten
in gross Octav.

Wir übergehen den astronomischen Kalender und die stehenden Artikel mit Stillschweigen, um nur von den
\emph{Zusätzen} eine Anzeige zu geben, welche seit mehreren Jahren fast ganz gefehlt hatten und bei dem
vorliegenden Jahrgange wieder zahlreich und interessant sind. Zuerst ein merkwürdiger Aufsatz über die
Cometen vom Grafen \textsc{Laplace}. Dieser grosse Geometer erklärt sich hier für diejenige Hypothese,
nach welcher jene wunderbaren Weltkörper aus Verdichtung desselben Stoffs entstehen, der die Nebelsterne
bildet und im ganzen Weltraume so allgemein verbreitet zu sein scheint. Hiernach ständen also die Cometen
mit unserm Sonnensysteme nur in derselben zufälligen Beziehung, wie die
\par
\vfill\noindent{\small VI.}\hfill{\small 121}\hspace*{.18\linewidth}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{587}%
\makebox[12mm][l]{\large\bfseries 582}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent Aërolithen nach der Meinung einiger Naturforscher mit der Erde. Kommen sie so weit in den Bereich unsrer
Sonne, dass die Anziehung derselben überwiegend wird, so werden sie genöthigt, elliptische oder
hyperbolische Bahnen um diese zu beschreiben. Es erklärt sich hieraus von selbst die grosse
Mannichfaltigkeit oder vielmehr die völlige Planlosigkeit in der \emph{Lage} der beobachteten
Cometenbahnen. Nur scheint eine Bedenklichkeit gegen diese Hypothese aus dem Umstande hervorzugehen, dass
wir unter allen bisher berechneten Bahnen, deren Anzahl schon weit über hundert geht, noch gar keine
entschieden hyperbolische erkannt haben, da doch die Art des Kegelschnitts, von der ursprünglichen
Geschwindigkeit des Cometen an der Stelle des Eintritts in die Sphäre der überwiegenden Sonnenanziehung
abhängig, eben so gut eine Hyperbel als eine Ellipse werden zu können scheint. Der Zweck des Aufsatzes
geht nun dahin, aus Gründen der strengen Wahrscheinlichkeitsrechnung zu beweisen, dass unter den Bahnen
aller Cometen, die uns nahe genug kommen, um beobachtet werden zu können, nur ein äusserst geringer Theil
Hyperbeln von einer so kleinen Axe sind, dass sie durch die Beobachtungen für Hyperbeln erkannt werden
können. \textsc{Laplace} findet für das Verhältniss der Wahrscheinlichkeit einer solchen Hyperbel, wo
die halbe grosse Axe 100 Halbmesser der Erdbahn nicht übersteigt, zu der Wahrscheinlichkeit der übrigen
Fälle, nemlich einer Hyperbel von grösserer Axe, einer Parabel oder einer Ellipse, den Ausdruck (I)
\[1 : \frac{\pi-2}{10}\BareRoot{\frac{r(r+200)}{2D}} - 1\]
wo $\pi$ den halben Kreisumfang für den Halbmesser 1, $D$ das Maximum des Perihelabstandes für noch zu
beobachtende Cometen, $r$ den Halbmesser der Sphäre der überwiegenden Sonnenanziehung bedeuten. Indem
er hier setzt $r = 100000$, $D = 2$, Voraussetzungen, die man füglich gelten lassen kann, findet sich, dass
man 56 gegen 1 wetten könne, dass unter hundert beobachteten Cometenbahnen keine erkennbare Hyperbel
vorkomme. Hiebei ist vorausgesetzt, dass alle Periheldistanzen von 0 bis 2 gleich möglich sind: nimmt man
an, dass für zunehmende Periheldistanzen die Wahrscheinlichkeit immer mehr abnimmt, so wird obiges
Verhältniss noch grösser, und nach einer sehr plausibeln Hypothese für die abnehmende Wahrscheinlichkeit
der zunehmenden Periheldistanzen berechnet \textsc{Laplace}, dass man 82 gegen eins auf das Nichtvorkommen
einer erkennbaren Hyperbel unter hundert beobachteten Bahnen wetten könne.

Die Wichtigkeit des Gegenstandes und der Name des Verfassers rechtfertigen das längere Verweilen bei einem
Aufsatze von nur wenigen Seiten. Das Vorstehende sollte dessen Inhalt und Zweck nur historisch berichten:
was wir noch hinzusetzen werden, ist nur für diejenigen unsrer mathematischen Leser bestimmt, die den
Aufsatz selbst studiren und vor sich haben. So gern wir der Hypothese selbst vor allen andern, die über
diese räthselhaften Himmelskörper aufgestellt sind, und namentlich vor der \textsc{Lagrange}'schen in der
Connaissance des tems 1814, den Vorzug zugestehen: so können wir doch nicht umhin, bei dem mathematischen
Theile des Aufsatzes zwei Erinnerungen zu machen. Erstlich scheint es uns eine Uebereilung zu sein, wenn
\textsc{Laplace} S. 216 sagt `la plus petite valeur de $V$ est celle qui rend nulle la quantité renfermée
sous le radical précédent.' Vielmehr ist 0 der kleinste Werth von $V$, allein die Richtigkeit des
Ausdrucks (II)
\[1{}^{\displaystyle -}\frac{\BareRoot{(1-\frac{D}{r})}}{rV}\cdot\BareRoot{(rrVV(1+\frac{D}{r})-2D)}\]
für die Wahrscheinlichkeit, dass die Periheldistanz zwischen 0 und $2D$ falle, fängt nicht von $V=0$,
sondern erst von dem von \textsc{Laplace} als kleinsten Werth bezeichneten Werthe von $V$ an; für kleinere
Werthe von $V$ ist jene Wahrscheinlichkeit nicht imaginär, wie der Ausdruck (II) geben würde, son-
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{588}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.}%
\makebox[12mm][r]{\large\bfseries 583}\par\nobreak\medskip
\noindent dern $= 1$, d.\,i. \emph{Gewissheit}; diese kleineren Werthe von $V$ hat \textsc{Laplace} unsrer Einsicht nach mit
Unrecht unbeachtet gelassen. Zu dem von \textsc{Laplace} entwickelten Integrale muss also noch
$1\times\int dV$ von $V = 0$ bis $V = \BareRoot{\dfrac{2D}{1+\dfrac{D}{r}}}$ genommen, d.\,i. eben
die Grösse $\BareRoot{\dfrac{2D}{1+\dfrac{D}{r}}}$ selbst, hinzugefügt werden, und hiernach würden wir,
wenn wir übrigens \textsc{Laplace}'s Entwickelungen ungeändert beibehielten, anstatt des oben gegebnen
Ausdrucks (I) folgendes Verhältniss erhalten:
\[1 : \frac{\pi}{10}\BareRoot{\frac{r(r+200)}{2D}} - 1\]
so dass man anstatt 56 wirklich 157 gegen 1 wetten könnte, was mithin für die Hypothese noch viel
günstiger wäre. Allein wir haben noch eine zweite Bemerkung zu machen, wodurch ein sehr verändertes
Resultat hervorgebracht wird. \textsc{Laplace} entwickelt S.\,217 den von ihm S.\,216 gefundenen
Integralausdruck (b) in eine Reihe, und erhält (III)
\[\frac{(\pi-2)\BareRoot{2D}}{2r} - \frac{D}{ir\BareRoot{r}}\]
wofür also nach unsrer ersten Bemerkung
\[
\frac{\pi\BareRoot{2D}}{2r} - \frac{D}{ir\BareRoot{r}}
\]
zu setzen wäre. Diese Ausdrücke nähern sich also endlichen Grenzen, indem $i$ ins unendliche wächst,
was nicht sein kann, wie man sich aus dem strengen Integral, oder selbst aus dem Differential vor
der Integration leicht überzeugen kann. In der That findet man, wenn man die Entwickelung weiter
treibt, noch hinzuzusetzen (IV)
\[+\,\frac{iDD}{2rr\BareRoot{r}}\]
Indem \textsc{Laplace} diesen Theil nicht beachtete, konnte er sein Endresultat von $U$ dadurch unabhängig
machen, dass er diese Grösse als unendlich betrachtet (welches \textsc{Laplace} eigentlich stillschweigend
dadurch voraussetzt, dass er S.\,217 $i$ unendlich gross nimmt). Allein wollte man dieselbe
Voraussetzung, dass eigentlich für die ursprünglichen Geschwindigkeiten jeder Werth ohne
Einschränkung gleich möglich sei --- noch ferner gelten lassen, indem man das Glied (IV) mit
beachtet, so würde das Endresultat nunmehr gänzlich verschieden ausfallen; es würde unendlich wenig
wahrscheinlich werden, dass unter einer endlichen Anzahl von beobachteten Cometenbahnen irgend eine
Ellipse, Parabel oder der Parabel nahe kommende Hyperbel sich befinden sollte, vielmehr würden alle
der Wahrscheinlichkeit nach von geraden Linien nicht zu unterscheidende Hyperbeln sein. Allein
offenbar ist die Voraussetzung selbst, da sie jeder endlichen Geschwindigkeit unendlich wenig
Wahrscheinlichkeit liesse, an sich unzulässig: man \emph{muss} eine endliche Grenze für $U$
annehmen; da aber nunmehr das Endresultat ganz von $U$ abhängig bleibt, und wir keinen
Entscheidungsgrund haben, darüber etwas festzusetzen, so bleibt die Aufgabe eigentlich unauflösbar.
Wenn inzwischen die Wahrscheinlichkeitsrechnung auch gleich keinen entscheidenden Beweis
\emph{für} die Hypothese liefern kann, so entscheidet sie doch, eben wegen unsrer Unwissenheit über
die Grenze $U$, auch durchaus nichts gegen die Hypothese. Jene Rechnung lehrt selbst, dass so lange
man nicht \emph{sehr} grosse Werthe für $U$ annimmt, erkennbar hyperbolische Bahnen immer sehr
selten bleiben müssen. Nach einem angestellten Ueberschlage finden wir, dass man wenigstens
$U = 1083$ annehmen müsse (die Einheit ist die mittlere Geschwindigkeit der Erde in ihrer Bahn), um
zu der Erwartung berechtigt zu sein, unter hundert Cometenbahnen eine wenigstens entschieden
hyperbolisch zu finden.
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{589}%
\makebox[12mm][l]{\large\bfseries 584}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\nobreak\medskip
Bei der Anzeige der übrigen Aufsätze werden wir uns kürzer fassen dürfen. Der gelehrte Herausgeber der C. d. T. untersucht in dem nächstfolgenden die Frage, ob \textsc{Hipparch} in Alexandrien beobachtet hat, und macht es wahrscheinlich, dass dieser grösste Astronom des Alterthums entweder niemals in Alexandrien gewesen sei, oder doch höchstens einen vorübergehenden Aufenthalt daselbst gehabt habe. --- Von demselben über die von \textsc{Tycho} zu Uranienburg gemachten Azimuthalbeobachtungen (die freilich ziemlich fehlerhaft sind, aber nur aus der ersten Zeit seines Aufenthalts auf der Insel Hveen herrühren, und uns nicht berechtigen, die richtige Aufstellung seiner Meridianinstrumente in Zweifel zu ziehen). --- Merkwürdige Auszüge aus der Handschrift von \textsc{Ptolemäus} Optik, welche sich auf der Pariser Bibliothek befindet. --- Auszug aus \textsc{Don Joseph Rodriguez} Abhandlung über die Englische Gradmessung, nebst einigen Anmerkungen. Herr \textsc{Rodriguez} suchte zu beweisen, dass wir aus den partiellen Disharmonien, welche sich bei den verschiedenen Gradmessungen gezeigt haben, doch noch nicht berechtigt sind, eine unregelmässige Gestalt des Erdkörpers als entschieden anzusehen. Hr. \textsc{Delambre} bemerkt dagegen mit Recht, dass auch das Gegentheil nicht bewiesen ist; allein was dieser Astronom in Beziehung auf \textsc{Mechain}'s Beobachtungen in Barcellona und Montjouy hinzusetzt, scheint uns durchaus das Resultat aus diesen Beobachtungen nicht zu entkräften, dass nemlich die mit den \textsc{Lenoir}'schen Kreisen bestimmten Polhöhen Ungewissheiten von mehreren Secunden übrig lassen. Um diese merkwürdigen Beobachtungen, welche zu vielem Hin- und Herreden Gelegenheit gegeben haben, gehörig würdigen zu können, muss man eigentlich die Resultate auf folgende Weise vergleichen. Der Meridianbogen zwischen Montjouy und Barcellona, welchen die geodätischen Messungen $=59^{\prime\prime}53$ gegeben haben, folgt nach den astronomischen Beobachtungen
\begin{center}
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}l c r@{}}
aus $\beta$ Zwillinge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\prime\prime}20$\\
$\zeta$ grosser Bär obere Culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $61.59$\\
$\zeta$ grosser Bär untere Culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $64.66$\\
$\beta$ kleiner Bär obere Culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $62.75$\\
$\beta$ kleiner Bär untere Culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $63.39$\\
$\alpha$ kleiner Bär obere Culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $62.42$\\
$\alpha$ kleiner Bär untere Culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $63.12$\\
\end{tabular}
\end{center}
Also finden wir hier unabhängig von allen Localattractionen zwischen den Resultaten aus verschiedenen Sternen Unterschiede bis zu $7^{\prime\prime}46$, die man nur der Beobachtung und dem Instrumente zuschreiben kann. --- Noch einiges über Hrn. \textsc{Olbers} bekannte Parallaxenformeln von Hrn. \textsc{Delambre}, und noch von demselben eine Anzeige seines Abrégé de l'astronomie und der Uebersetzung des Almagests von Halma. --- Verbesserte Elemente der Jupitersbewegungen von Hrn. \textsc{Bouvard}, wonach wir bald neue Tafeln zu erwarten haben. --- Verschiedenes über das Höhenmessen mit dem Barometer von Hrn. \textsc{Prony}. Nachahmung verdient eine neue hier beschriebene Art, die Genauigkeit des Ablesens zu vergrössern. Bei mehrern hier angeführten Beobachtungsreihen weichen die äussersten Resultate für den Höhenunterschied im Mittel nur 2 bis 3 Meter ab. --- Ueber die von den Spanischen Seefahrern an vielen Punkten der Erde angestellten Pendelversuche von Hrn. \textsc{Mathieu}. --- Ueber die neuen Mondstafeln von Hrn. \textsc{Burckhardt}. Was wir bei der Anzeige dieser vortrefflichen Tafeln gewünscht hatten, nemlich die vollständigen einzelnen Resultate der Vergleichung mit den Beobachtungen, finden wir hier. Merkwürdig scheint uns, dass die negativen Breitenfehler merklich überwiegend sind; wir verstehen dies so (was aber nicht ausdrücklich bemerkt ist), dass die Tafeln im Durchschnitt die Breite um $2^{\prime\prime}29$ südlicher geben, als die Beobachtungen. Dies deutet auf die Nothwendigkeit einer kleinen Correction bei den Rechnungselementen hin; wie viel davon aber etwa auf Rechnung der Constante der Parallaxe, oder des
\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{590}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.}%
\makebox[12mm][r]{\large\bfseries 585}\par\nobreak\medskip
\noindent Collimationsfehlers, oder der Refraction, oder der Polhöhe komme, wird schwer zu entscheiden sein. --- Ueber die Massen der Planeten von demselben. Als Vorbereitung zu der Construction von neuen Mars- Venus- und Mercurstafeln, die wir, wie wir hieraus sehen, von diesem vortrefflichen Astronomen zu erwarten haben, hat derselbe die Elemente der Bewegung der Erde aus beinahe 4000 Beobachtungen von neuem discutirt, von welcher Arbeit wir hier die Hauptresultate erhalten. Merkwürdig ist, dass daraus eine Verminderung der Venusmasse von ungefähr $\frac{1}{9}$ folgt, während Herr \textsc{von Lindenau} aus den Mercursbewegungen eine ungefähr eben so starke Vergrösserung gefunden hat. --- Bemerkungen über die Vervielfältigungskreise von Hrn. \textsc{Arago}. Allen Astronomen sind die Bedenklichkeiten bekannt, welche Herr \textsc{von Zach} gegen die Kreise mit festem Niveau an der Axe aufgestellt hat. Herr \textsc{Arago} sucht dieselben in diesem Aufsatze zu beseitigen. Dass die Verbindung des Kreises mit der Säule durch die Manipulationen der geraden Beobachtungen eine kleine Veränderung erleiden könne, welche durch das Niveau nicht sichtbar werden kann, scheine zwar nach der Theorie gegründet; allein man müsse hierüber die Künstler selbst als Schiedsrichter befragen, und diese glauben nicht, dass eine merkliche Verrückung erfolgen könne, wenn die Klammer nur die gehörige Grösse, und die Alhidade auf dem Limbus eine sanfte Bewegung habe. (Nicht sowohl die Klammer, als vielmehr die Stellschraube, welche am Ende doch allein den Kreis mit der Säule verbindet, ist der Gegenstand der Bedenklichkeit. Es scheint uns, dass man über \emph{diesen} Zweifel eine Aufklärung erhalten würde, wenn man bei einigen Beobachtungsreihen eines und desselben Sterns in den geraden Beobachtungen immer wie gewöhnlich das Fernrohr durch das Zenith, bei andern Reihen hingegen mit einer entgegengesetzten Bewegung durch das Nadir auf den Stern zurückführte. Bewirkte wirklich die Bewegung des Fernrohrs eine merkliche Verrückung des Kreises selbst, so müsste man erwarten, dass die Resultate der ersten Reihen von denen der andern in einerlei Sinn abweichen.) Die von Hrn. \textsc{von Zach} zum Nachtheil der Kreise mit festem Niveau angeführten Erfahrungen seien hier desswegen nicht entscheidend, weil diese von andern Beobachtern, die so vortrefflich unter sich harmonirenden Beobachtungen an Kreisen mit beweglichem Niveau hingegen von Hrn. \textsc{von Zach} selbst herrühren. Hr. \textsc{Arago} nimmt ferner die von Hrn. \textsc{von Zach} gemissbilligte Beobachtungsmethode in Schutz, welche darin besteht, bei den geraden Beobachtungen nicht den Stand der Säule selbst zu berichtigen, sondern immer nur die Stellung der Blase gegen die Theile der Scale aufzuzeichnen und dem zu Folge das Endresultat zu corrigiren. Herr \textsc{Arago} hat den Werth der Theile der Niveauscale an dem dreifüssigen \textsc{Reichenbach}'schen Kreise, welchen die Pariser Sternwarte als Geschenk des Grafen \textsc{Laplace} besitzt, zweimal bei sehr verschiedenen Temperaturen untersucht und fast genau übereinstimmende Resultate erhalten. Inzwischen wird hiedurch doch \emph{der} Zweifel nicht gehoben, ob man berechtigt sei. das Innere der Niveauröhre für so durchaus gleichförmig gekrümmt zu halten, dass \emph{jedem einzelnen} Theile der Scale genau gleiche Werthe beizulegen sein. Wenn man überlegt, wie ganz ausserordentlich kleine Abweichungen von der regelmässigen Krümmung hier schon hinreichen, um Unterschiede von mehreren Secunden hervorzubringen, so wird man den Zweifel nicht für ungegründet halten, ob auch der allergeschickteste Künstler diese ganz vermeiden könne, und so würden wir auf alle Fälle, so lange man hierüber keine vollkommene Gewissheit hat, es für sicherer halten, jedesmal durch Correction der Säule bei den geraden Beobachtungen die Luftblase genau wieder an den Platz bei der vorhergegangenen ungeraden zu bringen.

Herr \textsc{Arago} kommt auch noch auf die merkwürdige Behauptung des Hrn. \textsc{von Zach}, dass alle Beobachtungen mit Repetitionskreisen in Rücksicht der absoluten Genauigkeit der Resultate doch immer noch eine Ungewissheit von mehreren Secunden übrig lassen, wenn sie gleich unter sich noch so schön übereinstimmen, indem \emph{verschiedne} Kreise von einander verschiedne Resultate geben. Da dieser berühmte Beobachter selbst die Quelle dieser Unterschiede noch für ein Räthsel erklärt hat, so könnte
\par
\vfill\noindent{\small VI.}\hfill{\small 122}\hspace*{.18\linewidth}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{591}%
\makebox[12mm][l]{\large\bfseries 586}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\nobreak\medskip
\noindent noch weniger ein anderer Astronom, der nicht einmal von allen Nebenumständen unterrichtet ist, hierüber etwas entscheiden. Herr \textsc{Arago} bringt indessen hier einige ähnliche eigene Erfahrungen bei und glaubt die Quelle davon in einem Umstande zu finden, worüber wir hier noch einiges hinzusetzen müssen. Aus 422 Beobachtungen des Polarsterns mit einem \textsc{Fortin}'schen Kreise mit festem Niveau, die aus vier unter sich vortrefflich übereinstimmenden Reihen bestanden, ergab sich die Breite von Formentera $38^{\circ}\ 39^{\prime}\ 56^{\prime\prime}05$. Hierauf wurde das Objectiv etwas verrückt, um ein vollkommneres Sehen zu erhalten, und sieben andere wiederum vortrefflich unter sich harmonirende Reihen gaben durch 570 Beobachtungen $38^{\circ}\ 39^{\prime}\ 53^{\prime\prime}91$. Aehnliche Unterschiede fanden sich nachher mit demselben Instrumente in Paris, wo die Polhöhe zwischen $48^{\circ}\ 50^{\prime}\ 11^{\prime\prime}$ bis $48^{\circ}\ 50^{\prime}\ 15^{\prime\prime}$ schwankte, je nachdem man das Objectiv so oder anders stellte, obgleich bei einer bestimmten Stellung immer äusserst genau übereinstimmende Resultate hervorgingen. Das Resultat stand immer in genauem Zusammenhange mit der Stellung des Objectivs, obwohl bei verschiedenen Beobachtern nicht auf gleiche Weise. Herr \textsc{Arago} schliesst hieraus, dass diese Anomalien lediglich von der Art den Mittelpunkt des Sterns zu schätzen herrühren. Die Fernrohre zeigen das Bild des Sterns immer viel zu gross, und Hr. \textsc{Arago} zweifelt, ob der Mittelpunkt des scheinbaren Bildes zugleich der Mittelpunkt des wahren sei. Jeder Beobachter habe nun seine eigenthümliche Weise den Mittelpunkt zu schätzen, und so erkläre sich das Phänomen auf eine sehr natürliche Art. Wir müssen gestehen, dass wir diese Erklärung nicht statthaft finden können. Wenn wir auch zugeben wollten, dass die erwähnte Verschiedenheit der beiden Mittelpunkte gegründet wäre, so müsste doch offenbar, wenn das Fernrohr halb um seine Axe gedrehet würde, derjenige Mittelpunkt, der vorher der obere war, jetzt der untere werden. Eben das muss bei der Beobachtungsart mit den Repetitionskreisen erfolgen, wo das Fernrohr bei der geraden und ungeraden Beobachtung entgegengesetzte Lagen erhält, und also die Fehler des Pointirens sich aufheben müssen. Und wenn selbst das Fernrohr ein Bild von ganz unregelmässiger Form hervorbrächte, so würde es doch ganz gleichgültig sein, auf welchen bestimmten Punkt desselben man pointirte, wenn man nur immer bei ungeraden und geraden Beobachtungen einen und denselben wählte. Darf man das Factum, so wie es berichtet wird, als ganz entschieden annehmen, so möchte man fast geneigt sein zu vermuthen, dass durch Verrückung des Objectivs die Fäden ausserhalb seines Brennpunktes kamen, also Parallaxe hatten, wo es denn freilich darauf ankam wie der Beobachter sein Auge vor das Ocular zu halten gewohnt war. Ueberhaupt ist es auffallend, dass das Fernrohr die Einrichtung hatte, das deutliche Sehen durch Verrückung des Objectivs bewirken zu müssen. Interessant sind noch in diesem Aufsatze die Resultate, welche der dreifüssige oben erwähnte \textsc{Reichenbach}'sche Kreis für die Polhöhe aus Zenithdistanzen gegeben hat, wobei man nur noch hätte wünschen können, die Rechnungselemente mitgetheilt zu sehen, damit diese Beobachtungen zugleich zur Bestimmung sowohl der Declination als Retascension des Polarsterns mit dienen könnten. Vielleicht erhalten wir indessen diese Beobachtungen ausführlicher im nächsten Bande der Connoissance des tems, für welchen auch eine Abbildung des vortrefflichen Instruments versprochen wird.
\par\clearpage\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[1]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
      {\normalsize\bfseries\textls[90]{#1}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{592}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries SOLDNER.\enspace AZIMUTHE ZU REDUCIREN.\par}%
\makebox[12mm][r]{{\large\bfseries 587}}\par\medskip
\begin{center}
\parbox{.82\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 46. Seite 449..456. 1815 März 23.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

I. \emph{Neue Methode, beobachtete Azimuthe zu reduciren. Von} J. \textsc{Soldner}. München. 14 S. in Quart. (Aus den Denkschriften der Münchner Academie für 1813 besonders gedruckt.)

II. \emph{Beiträge zur Berechnung beobachteter Azimuthe von} \textsc{Anton von Stefenelli}. Ebendaselbst. Gedruckt mit Stornoschen Schriften. 30 S. in Quart.

Wegen der ungleichförmigen Aenderung der Azimuthe ist es nicht erlaubt, das Mittel aus einer Reihe von Azimuthalunterschieden zwischen einem irdischen Gegenstande und einem Himmelskörper demjenigen Azimuthalunterschiede gleich zu setzen, welcher dem Mittel aller Beobachtungszeiten entspricht. Ist freilich nach jeder einzelnen Beobachtung abgelesen, so wird man auch die Mühe nicht scheuen, jede einzeln zu berechnen, um eben so viele besondere Resultate zu haben. Allein in der Regel pflegt man nur am Ende einer Beobachtungsreihe abzulesen, um lieber die Beobachtungen desto zahlreicher zu machen; die einzelne Berechnung einer grossen Menge von Beobachtungen würde eine abschreckend weitläuftige Arbeit werden, und die Verwechslung des Mittels aller beobachteten Azimuthalunterschiede mit dem Azimuthalunterschiede für das Mittel aller Beobachtungszeiten, würde Fehler hervorbringen, welche bei der Feinheit der Beobachtungen mit Theodolithen, wie sie von \textsc{Reichenbach} gegenwärtig geliefert werden, nicht übersehen werden dürfen. Zum Theil wegen dieses Umstandes schlug daher ein berühmter praktischer Astronom vor, diese Beobachtungen nur um die Zeit der Culmination anzustellen, wo allerdings die Aenderung des Azimuths als gleichförmig betrachtet werden darf, und wo man noch den Vortheil hat, dass Fehler in der Polhöhe oder in der Declination des Gestirns nur einen ganz unmerklichen Einfluss auf das Resultat haben. Indessen treten bei diesem Verfahren wieder andere nachtheilige Umstände ein. Je grösser die Höhe des beobachteten Gestirns ist, desto grösser wird der Einfluss kleiner Fehler bei der Berichtigung des Instruments, die an sich schon sehr delicat ist, und leicht wieder etwas gestört wird, wenn man nicht dem Instrumente eine sehr feste Aufstellung geben kann; ein Fehler in der Zeitbestimmung wirkt hier nachtheiliger auf das Azimuth, als bei kleinen Höhen; bei Beobachtung der Sonne ist man, in so fern das Fernrohr nur bis zu $40^{\circ}$ geneigt werden kann, in unsern oder südlichern Breiten auf die Wintermonate beschränkt; Fixsterne erster Grösse lassen sich zwar auch bei Tage mit jenen Werkzeugen beobachten, allein wenn man die Zeitbestimmung von correspondirenden Sonnenhöhen hernehmen muss, so kommt dann auch noch der etwaige Fehler der Sonnentafeln in Betracht, ist man hingegen in Besitz eines guten Passageninstruments, so wird es in den meisten Fällen der Azimuthalbeobachtungen gar nicht bedürfen, da man mit Hülfe dieses Instruments leicht und mit grosser Schärfe ein künstliches Object in die Mittagsfläche bringen kann. Aus diesen Gründen würden wir den Azimuthalbestimmungen ausser der Culmination und in mässigen Höhen den Vorzug geben. In dem Falle, wo bei der Polhöhe oder der Declination des Gestirns noch eine kleine Ungewissheit vorhanden ist, kann man diese leicht unschädlich machen, wenn man nur Beobachtungen auf beiden Seiten und in beinahe gleichen Entfernungen vom Meridian verbindet; und eben so wenig kann die vorhin erwähnte Ungleichförmigkeit der Azimuthaländerungen hier in Betracht kommen, da sich dieselbe leicht und mit grösster Schärfe in Rechnung bringen lässt. In der That ist klar, dass das Azimuth, welches dem Stundenwinkel $t+\theta$ entspricht, sich nach \textsc{Taylor}'s Lehrsatze in eine Reihe $A+B\theta+C\theta\theta+D\theta^3+\text{etc.}$ entwickeln lässt, von welcher, in so fern $\theta$ nur innerhalb enger Grenzen liegt, wenige Glieder hinreichend sein werden. Sind also zusammen $n$ Beobachtungen gemacht, denen die Stundenwinkel $t+\theta$, $t+\theta^{\prime}$, $t+\theta^{\prime\prime}$, $t+\theta^{\prime\prime\prime}$ u. s. w. entsprechen, so wird of-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{593}%
\makebox[12mm][l]{{\large\bfseries 588}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent fenbar das Mittel aller Azimuthe
\[
\begin{aligned}&= A + \frac{\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}}{n}\cdot B\\[3pt]
&+ \frac{\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}+\text{etc.}}{n}\cdot C\\[3pt]
&+ \text{etc.}\end{aligned}
\]
Da es willkürlich ist, welchen Werth von $t$ man hier zum Grunde legen will, so wird es am einfachsten sein, denjenigen zu wählen, welcher dem Mittel aller Beobachtungszeiten entspricht, wodurch $\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}=0$ wird, und folglich das Mittel aller Azimuthe die Form enthält.
\[
A + \frac{1}{n}\,C\,\Sigma\theta\theta + \frac{1}{n}\,D\,\Sigma\theta^3
\]
denn weiter als bis zu den Gliedern der dritten Ordnung wird man in der Ausübung niemals zu gehen brauchen, ja bei weitem in den meisten Fällen wird es an der Correction der zweiten Ordnung $\frac{1}{n}\,C\,\Sigma\theta\theta$ genug sein, statt welcher man sich offenbar auch erlauben darf zu nehmen
\[
2\,C \times \frac{\Sigma\,2\sin\frac{1}{2}\theta^2}{n}
\]
indem der Fehler nur von der vierten Ordnung wird. Man erhält dadurch den Vortheil, die bekannte Hülfstafel zur Reduction von Circummeridianhöhen benutzen zu können, welche sofort $2\sin\frac{1}{2}\theta^2$ in Secunden ausgedrückt gibt. Dass man bei dem dritten Gliede, so wie $D$ aus der Entwickelung nach \textsc{Taylors} Lehrsatz folgt, noch den Factor $\frac{15^3}{206265^2}$ oder $\frac{900^3}{206265^2}$ oder $\frac{9000^3}{206265^2}$ hinzufügen muss, wenn man $\theta$ in Zeit-Secunden, oder Zeit-Minuten, oder Zehnern von Zeit-Minuten ausdrückt, ist von selbst klar.

Das hier kürzlich beschriebene Verfahren ist es, was Herr \textsc{Soldner} in der vorliegenden Abhandlung vorträgt. Es ist so einfach und liegt so nahe, dass man sich wundern muss, dass es mehrern praktischen Astronomen bei derselben oder bei ganz ähnlichen Veranlassungen entgangen ist. Eben deswegen aber verdient Hr. \textsc{Soldner} für die Bekanntmachung desselben den Dank der praktischen Astronomen, um so mehr, da die Entwickelungen auf eine geschickte und elegante Art durchgeführt, und die Endresultate, d. i. die Ausdrücke für die Coëfficienten $B$, $C$, $D$ (denn so weit hat Hr. \textsc{Soldner} die Entwicklung getrieben), in eine ganz geschmeidige Form gebracht sind.

\begingroup\rightskip=0pt plus 3em
Recensent, welcher bei häufigen mit einem \textsc{Reichenbach}'schn
 Theodolithen seit ein Paar Jahren gemachten Azimuthalbeobachtungen eben dieses Verfahren angewandt hat, ohne jedoch das in der Ausübung meistens überflüssige Glied der dritten Ordnung mit in Betracht zu ziehen, hofft, dass es den astronomischen Lesern nicht unlieb sein wird, hier noch einige Bemerkungen über diesen Gegenstand zu finden. Er bediente sich dabei der Formel
\[
2\,C = -\,\frac{\cos\varphi\cdot \operatorname{tang}\,\delta\cdot \sin A^2}{\sin t}
\left(1 + \frac{2\cos\varphi\cdot \sin 2A}{\sin t\cdot \sin 2\delta}\right)
\]
wo $\varphi$, $\delta$, $t$, $A$ Polhöhe, Declination, Stnndenwinkel
 und Azimuth bedeuten, und die man auch so darstellen kann:
\[
a = \frac{\cos\varphi\cdot \operatorname{tang}\,\delta\cdot \sin A^2}{\sin t}, \qquad
2\,C = -\,a\left(1 + \frac{2a}{\operatorname{tang}\,A\cdot \sin\delta^2}\right)
\]
Diese Formel ist eigentlich identisch mit einer auch von Hrn. \textsc{Soldner} S. 12 angeführten, welche dort auch nur für den Fall empfohlen wird, wo man das Glied der dritten Ordnung nicht mit in Rechnung nehmen will. Nur ist dort nicht bemerkt, dass es \emph{unter dieser Voraussetzung} bequemer ist, zur Berechnung des Azimuths selbst, anstatt der \textsc{Neper}'schen Formeln folgende (an sich bekannte) zu gebrauchen:\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{594}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries SOLDNER.\enspace AZIMUTHE ZU REDUCIREN.\par}%
\makebox[12mm][r]{{\large\bfseries 589}}\par\medskip
\[
\begin{gathered}
\frac{\operatorname{tang}\delta}{\cos t}=\operatorname{tang}\psi\\[5pt]
\frac{\cos\psi\cdot\operatorname{tang}t}{\sin(\varphi-\psi)}=\operatorname{tang}A
\end{gathered}
\]
Soll hingegen das Glied der dritten Ordnung mit beachtet werden, so wird man sich für $C$ und $D$ der \textsc{Soldner}'schen Formeln S. 9 bedienen, an deren Form man auch noch eine kleine unten zu berührende Abänderung anbringen kann.\par\endgroup

So oft man sich mit der Correction der zweiten Ordnung begnügen kann, lässt sich selbst die Berechnung des Coëfficienten $C$ ganz umgehen, vermittelst eines kleinen Kunstgriffs, von welchem man auch bei mancherlei andern Gelegenheiten mit Vortheil Gebrauch machen kann, und den wir hier noch anführen wollen. Es sei, wie vorhin, $t$ der Stundenwinkel für das Mittel aller Beobachtungszeiten, oder $\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}=0$, und
\[
\tau=\BareRoot{\frac{\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}+\text{etc.}}{n}}
\]
Das Mittel aller $n$ Azimuthe ist dann gleich zu setzen dem Mittel aus den zwei Azimuthen, welche den Stundenwinkeln $t-\tau$ und $t+\tau$ entsprechen, und die man ungefähr eben so leicht direct berechnen kann, als das eine Azimuth $A$ und den Coëfficienten $C$. Zur leichtern Bestimmung von $\tau$ darf man sich ohne Bedenken der schon oben erwähnten Reductionstafel bedienen, in welcher zu $\tau$ in Zeit ausgedrückt das Mittel der einzelnen $n$ Grössen gehören wird, die in derselben den Argumenten $\theta$, $\theta^{\prime}$, $\theta^{\prime\prime}$, $\theta^{\prime\prime\prime}$ u. s. w. in Zeit entsprechen. Dies Verfahren empfiehlt sich auch dadurch, dass man dabei, ohne weitere Vergrösserung der Arbeit, auf allerlei Nebenumstände Rücksicht nehmen kann, z. B. bei gegenwärtiger Aufgabe, wenn von der Sonne die Rede ist, auf deren Declinationsänderung. Unmittelbar ist übrigens dieser Kunstgriff nur dann anwendbar, wenn die Stundenwinkel bekannt sind, und die Azimuthe gesucht werden; bei der Anwendung beobachteter Azimuthalunterschiede zur Zeitbestimmung müssten noch andere Hülfsmittel beigefügt werden, zu deren Auseinandersetzung hier nicht der Ort ist.

Betrachtet man die von Hrn. \textsc{Soldner} abgehandelte Untersuchung aus einem blos mathematischen Gesichtspunkte, so gibt sie eigentlich die Auflösung folgender Aufgabe: Wenn in einem sphärischen Dreiecke zwei Seiten unveränderlich sind, die endlichen Aenderungen eines anliegenden Winkels durch eine nach den Potenzen der endlichen Aenderungen des eingeschlossenen Winkels fortlaufende Reihe auszudrücken. Das Gegenstück zu dieser Aufgabe wäre die, unter denselben Bedingungen die endlichen Aenderungen der dritten Seite auf eine ähnliche Art darzustellen, eine Aufgabe, deren Auflösung gleichfalls zur scharfen Reduction von Beobachtungen mit Vervielfältigungswerkzeugen bei mehrern Gelegenheiten nothwendig ist. Mit diesen beiden Aufgaben und verschiedenen Anwendungen beschäftigt sich die Schrift Nro. II. Ihrem Verfasser war die Abhandlung von Hrn. \textsc{Soldner} schon bekannt, wie man aus verschiedenen zum Theil sehr unpassenden Aeusserungen über dieselbe sieht. Dahin gehört S. 29 die seltsame Behauptung, dass das \textsc{Soldner}'sche Verfahren nichts weiter sei, als die von \textsc{Svanberg} angewandte Methode, ein Urtheil, dessen Grundlosigkeit jedem, der beide Methoden vergleicht, zu einleuchtend ist, als dass wir dabei länger verweilen sollten. In Rücksicht der Ausführung können wir der \textsc{Stefenelli}'schen Schrift nicht dasselbe Lob beilegen wie der \textsc{Soldner}'schen. Die beiden Reihen, wodurch Herr \textsc{Stefenelli} die beiden Aufgaben aufzulösen glaubt, und die, wenn wir uns recht erinnern, schon vor einiger Zeit in einem gelehrten Blatt unter dem unpassenden Titel von neuen Entdeckungen angekündigt wurden, sind beide schon in den Gliedern der dritten Ordnung \emph{unrichtig}. Es ist keine Entschuldigung für den Verf., dass diese Glieder in der Ausübung meistens unbedeutend sind; er mochte sich auf die Glieder der zweiten Ordnung beschränken, aber wenn er es einmal unternahm, darüber\par
\GaussVIGathering{123}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{595}%
\makebox[12mm][l]{{\large\bfseries 590}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent hinaus zu gehen, so fordert man richtige Resultate, um so mehr, da die eine Aufgabe schon von Hrn.
\textsc{Soldner} bis zur dritten Ordnung vollständig aufgelöst war, und überhaupt das ganze Verdienst
dieser an sich gar nicht schweren Entwicklungen lediglich in ihrer Richtigkeit und Geschmeidigkeit
besteht. Das einzige, was wir zum Lobe der \textsc{Stefenelli}'schen Schrift anführen können, ist,
dass dort das noch richtige Glied der zweiten Ordnung (bei der ersten Aufgabe, welche bei Hrn.
\textsc{Stefenelli} die zweite ist) eine etwas bequemere Gestalt hat, als bei Hrn. \textsc{Soldner};
Hr. \textsc{Stefenelli} muss aber nicht bemerkt haben, dass sich der \textsc{Soldner}'schen Reihe
durch die leichten und auf bekannten Gleichungen beruhenden Substitutionen
\[
\begin{gathered}
\sin\varphi+\sin\delta=\frac{2\cos\frac{1}{2}z^2\cdot\sin2\gamma}{\sin t}\\[5pt]
\sin\varphi-\sin\delta=\frac{2\sin\frac{1}{2}z^2\cdot\sin2\beta}{\sin t}
\end{gathered}
\]
sogleich dieselbe Form geben lässt: denn hätte er dies bemerkt, so würde er sich bei der
Vergleichung des Gliedes der dritten Ordnung von der Unrichtigkeit des seinigen haben belehren
können. Man begreift kaum, wie er übersehen konnte, dass die Verwechslung von Bögen mit ihren
Sinus und Tangenten S.\,3 nothwendig schon Fehler der dritten Ordnung hervorbringen musste.

\begingroup\rightskip=0pt plus 3em
Einer Schlussanmerkung zu Folge hat Hr. \textsc{Stefenelli} einen Theil seiner Schrift der
mathematisch-physischen Classe der Münchner Academie vorgelegt, wie es scheint, selbst mit der
Erwartung, dieselbe in die Denkschriften der Academie aufgenommen zu sehen. Dies ist nun freilich
nicht geschehen: ob die Academie ein Urtheil darüber abgegeben hat, wird nicht gesagt. Wir würden
bei Anzeige derselben weniger strenge gewesen sein, oder sie lieber ganz ignorirt haben, da sie so
viel wir wissen des Verfassers erster Versuch zu sein scheint, wenn nicht sein unüberlegter Ausfall
auf die \textsc{Soldner}'sche Abhandlung eine ernstliche Rüge verdiente. Um des Verfassers selbst
willen ist es zu bedauern, dass er nicht veranlasst wurde seinem Versuche erst mehr Reife zu geben,
ehe er damit öffentlich auftrat.\par\endgroup

\par\bigskip
\hypertarget{native-595-lower}{}
\begin{center}
\parbox{.80\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 91. Seite 903..904. 1815 Juni 10.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana ab anno} 1792 \emph{ad annum} 1813. \emph{Ex regia typographia militari.} Palermo 1814. 187 Seiten in Folio. (Preis, in Florenz bei Molini, Landi und Co., 30 Lire.)

Seit der Erscheinung des berühmten \textsc{Piazzi}'schen Sternverzeichnisses von 1803, der Frucht einer ununterbrochenen zehnjährigen angestrengten Arbeit, waren die Fixsternbeobachtungen auf der Palermer Sternwarte theils von \textsc{Piazzi} selbst, theils von seinem geschickten Gehülfen \textsc{Nicolao Cacciatore}, beständig fortgesetzt, erweitert und selbst neu begründet, indem die Fundamentalrectascensionen von $\alpha$ im Adler und $\alpha$ im kleinen Hund durch unmittelbare Vergleichung mit der Sonne fest gestellt wurden. Der vorliegende neue Catalog liefert nun die vollständige Ausbeute der ganzen zwanzigjährigen Arbeit, die Stellungen von 7646 Fixsternen mit aller der Schärfe bestimmt, welche der heutigen beobachtenden Astronomie erreichbar ist.

Eine besondere Sorgfalt hat \textsc{Piazzi} in diesem classischen Werke auch der eignen Bewegung der Sterne gewidmet. Er hat dabei vorzüglich die Beobachtungen von \textsc{Mayer} und \textsc{Bradley} zum Grunde gelegt, sehr häufig auch die Vergleichung seiner eignen Beobachtungen unter sich mit zu Rathe gezo-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{596}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries MÜLLER.\enspace BERECHNUNG DER SONNENFINSTERNISSE.\par}%
\makebox[12mm][r]{{\large\bfseries 591}}\par\medskip
\noindent gen. Die Stellungen von 1041 Sternen für 1756, wie sie ein anderer Gehülfe \textsc{Piazzi}'s \textsc{Joseph Pilati} zu diesem Behuf aus \textsc{Bradley}'s Beobachtungen reducirt hat, sind am Schlusse des Werks beigefügt.

Die jährliche Präcession der Sterne wurde nach folgenden Formeln berechnet:
\begin{center}\small\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l@{\hspace{8pt}}l@{}}
in gerader Aufsteigung $.\;.\;.\;.\;.\;.$ & $46^{\prime\prime}0395+20^{\prime\prime}0642\sin\alpha\operatorname{tang}\delta$ \\
in Declination $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $20^{\prime\prime}0642\cos\alpha$ \\
\end{tabular}\end{center}
welche Zahlen die jährliche Lunisolarpräcession in der Länge $50^{\prime\prime}388$, die jährliche Bewegung der Aequinoctialpunkte auf dem Aequator vermöge der Planetarischen Einwirkungen $0^{\prime\prime}1814$ und die mittlere Schiefe der Ekliptik für 1800, $23^{\circ}\;27^{\prime}\;55^{\prime\prime}5$ zum Grunde liegen. Diese Bestimmungen kommen sehr nahe mit denen von \textsc{Bessel} überein. (M. s. das 19. Stück unsrer Blätter 1814 [S. 561 d. B.]).

Das Aeussere des Werks ist zwar des innern Werthes nicht unwürdig, jedoch der Druck etwas öconomischer eingerichtet als bei dem Verzeichniss von 1803. Die scharfe Angabe der geraden Aufsteigungen ist blos in Bogen angesetzt, die in Zeit blos auf Minuten. Alle Sterne sind nach ihren geraden Aufsteigungen geordnet, in 24 Stunden abgetheilt, und in jeder einzelnen Stunde mit fortlaufenden Zahlen bezeichnet. Bei allen Sternen, die besondere Namen haben, sind diese vorzüglich aus \textsc{Ulugh Beighs} Verzeichniss beigefügt, dagegen aber bei solchen Sternen alle weitere Bezeichnung weggeblieben. Dies letztere will uns nicht gefallen, und wir glauben, dass alle Astronomen es unbequem finden werden, statt der ihnen geläufigen \textsc{Bayer}'schen Buchstaben und \textsc{Flamstead}'schen Zahlen nur die ihnen fast sämmtlich fremden Arabischen Namen anzutreffen.

Am Schluss jeder einzelnen Stunde finden sich immer reichhaltige Anmerkungen über eine Menge der darin vorkommenden Sterne.

Nachdem der Catalog schon ganz vollendet und selbst abgedruckt war, machte \textsc{Piazzi} noch die Vergleichung mit den Verzeichnissen der Zodiakalsterne von \textsc{Zach} und \textsc{Barry}'s; die Uebereinstimmung mit dem erstern war fast durchgehends sehr gross; hingegen fanden sich bei den Mannheimer Declinationen häufigere und bedeutendere Unterschiede, wovon indessen nur die grössten in ganze Minuten gehenden hier angeführt sind.

\par\bigskip
\hypertarget{native-596-lower}{}
\begin{center}
\parbox{.79\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 20. Seite 200. 1816 Februar 3.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Ausführliche Anleitung zur trigonometrischen Berechnung der an einem gegebenen Ort der Erdfläche sichtbaren Sonnenfinsternisse}, nach zwei verschiedenen sehr genauen Methoden, erläutert durch die Bestimmungen der Erscheinungen der grossen Sonnenfinsterniss des 19. Novembers 1816 für den Nürnberger Meridian, von \textsc{Johann Wolfgang Müller}, Professor der Mathematik am Königl. Gymnasium zu Nürnberg. Sulzbach. In des Commerzienraths J. E. \textsc{Seidel} Kunst- und Buchhandlung. 128 Seiten in Octav, nebst einer Kupfertafel.

Der Verfasser hat die Hauptphasen der merkwürdiegen Sonnenfinsterniss des gegenwärtigen Jahrs für den Nürnberger Horizont, wo ihre Grösse 10 Zoll 38 Minuten betragen wird, mit vieler Sorgfalt nach der trigonometrischen Methode des Neunzigsten im Voraus berechnet, einmal ganz nach \textsc{Tob. Mayer}'s Anordnung, und zweitens nach einem etwas, obwohl eigentlich nicht wesentlich, abgeänderten Gange der Rechnung, und die sämmtlichen Operationen bis ins kleinste Detail in vorliegender kleinen Schrift abdrucken lassen. Anfängern und ungeübten Liebhabern, welche gern eine ähnliche Rechnung für ihren Wohnort ausführen möchten, kann sie als eine brauchbare und fassliche Vorschrift empfohlen werden.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{597}%
\makebox[12mm][l]{{\large\bfseries 592}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\GaussNewcommand{\ObservedLibelleDenominator}{\hbox{\vrule width0pt height4.600000bp depth0pt\pdfliteral{q 0 g 2.146667 4.600000 m 2.146667 4.293333 l 2.453333 3.986667 l 2.453333 3.680000 l 1.840000 3.066667 l 1.533333 3.066667 l 0.613333 2.146667 l 0.000000 2.146667 l 0.000000 0.613333 l 0.306667 0.613333 l 0.613333 0.306667 l 1.226667 0.306667 l 1.533333 0.000000 l 3.066667 0.000000 l 3.986667 0.920000 l 3.986667 1.840000 l 3.066667 2.760000 l 3.066667 3.066667 l 3.680000 3.680000 l 3.680000 3.986667 l 3.066667 4.600000 l h 1.533333 2.146667 m 1.840000 2.453333 l 2.453333 1.840000 l 2.453333 1.533333 l 1.840000 0.920000 l 1.533333 1.226667 l h f* Q}\kern3.986667bp}}

\begin{center}
\parbox{.85\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 47. Seite 457..46c. 1816 März 23.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Effemeridi astronomiche di Milano per l’anno bisestile} 1816, \emph{calcolate da} \textsc{Francesco Carlini}. \emph{Con appendice. Dalla cesarea regia stamperia.} Mailand 1815. Octav. Die Ephemeriden 108 Seiten, der Anhang 100 Seiten.

Die Zusätze, welche diesmal den astronomischen Kalender begleiten, sind 1) das Verzeichniss der 34 Fundamentalsterne nebst ihren jährlichen Präcessionen und den Constanten für die Berechnung ihrer Aberration und Nutation, wie im Jahrgange für 1815 (m. s. unsere Anzeigen vom v. J. S. 89 [S. 574 d. B.]). 2) Die \textsc{Carlini}'sche Refractionstafel. Diese Tafel, welche auf die \textsc{Laplace}'sche Hypothese über den Zustand der Atmosphäre und die daraus abgeleitete Theorie der Refraction gegründet ist, jedoch nach einer neuen auf eignen Beobachtungen beruhenden Bestimmung der dabei vorkommenden Constanten, war schon im Jahrgange der Ephemeriden für 1808 abgedruckt. Da Rec. diesen nicht zur Hand hat, so kann er nicht angeben, ob die gegenwärtige Tafel ein blos unveränderter Abdruck ist. 3) Verzeichniss von Fixsternbedeckungen im Jahre 1816 für den Meridian und die Polhöhe von Florenz von den Florenzer Astronomen berechnet.

Der Anhang enthält folgende Aufsätze. 1) Beobachtete Refraction bei kleinen Höhen über dem Horizont, von \textsc{Barnabas Oriani}. Unter den in den vorhergehenden Jahrgängen bekannt gemachten Beobachtungen mit dem dreifussigen \textsc{Reichenbach}'schen Multiplicationskreise befinden sich 19 im Jahre 1811 beobachtete untere Culminationen der Capella, welcher Stern in Mailand in einer Höhe von $1^{\circ}\;36^{\prime}$, nur wenige Minuten über den den Horizont begrenzenden Bergen durchgeht. Ueberdies waren im Jahr 1811 noch 14 obere Culminationen beobachtet, woraus mit der Polhöhe $45^{\circ}\;28^{\prime}\;0^{\prime\prime}7$ die mittlere Declination $45^{\circ}\;47^{\prime}\;28^{\prime\prime}5$ für den Anfang des Jahrs 1811 abgeleitet wurde. Die untern Culminationen wurden von Hrn. \textsc{Oriani} nach den vornehmsten Refractionstafeln berechnet, nemlich den Tafeln von \textsc{Bradley}, \textsc{Tob. Mayer}, \textsc{Piazzi}, \textsc{Delambre}, \textsc{Carlini} und \textsc{Bessel}, unter denen die von \textsc{Carlini} am besten und bis auf ein paar Secunden übereinstimmten, in sofern nemlich die vermeinte Verbesserung für die nordliche Hälfte des Meridians, die \textsc{Carlini} früherhin für nöthig gehalten hatte, weggelassen wurde. 2) Fortsetzung der Beobachtungen über das periodische Schwanken der Gebäude, von \textsc{Angelo Cesaris}. Die schon im Jahrgange der Ephemeriden für 1813 mitgetheilten Erfahrnngen über diesen Gegenstand (m. s. unsre Anzeigen 1813 S. 951 [S. 556 d. B.]) werden hier mit andern nicht weniger merkwürdigen vermehrt. Dort war von einer Bewegung die Rede, die gleichsam wie eine Rotation der Mauern, an welchen Mauerquadrant und Mitagsfernrohr aufgehängt sind, um eine verticale Axe angesehen werden können: die neuen Erfahrungen beziehen sich auf eine Rotation um eine horizontale von Osten nach Westen gerichtete Axe. Diese Bewegung wurde sichtbar gemacht durch eine vortreffliche \textsc{Reichenbach}sche am Mauerquadranten angebrachte Libelle von einer solchen Empfindlichkeit, dass eine Veränderung von Einer Secunde einen Ausschlag von $1\frac{2}{3}$ Linien gab. Dieselben Veränderungen, welche sich an dieser Libelle zeigten, liessen sich auch an der mit dem Mauerquadranten beobachteten Zenithdistanz, so wie auch an einer zweiten an der entgegengesetzten Seite der Mauer angebrachten Libelle erkennen. Die hier mitgetheilten Erfahrungen deuten sehr bestimmt auf einen Zusammenhang mit dem Wetter und mit der Stärke der Erwärmung des Gebäudes durch das Sonnenlicht. Am regelmässigsten sind die Veränderungen von Vormittags bis Nachmittags. Bei heiterm Wetter bewegt sich die Blase in der Libelle nach Süden zu; die Grösse der Bewegung ist im Durchschnitt etwa $2^{\prime\prime}$, und bei bedecktem Himmel fällt sie ganz weg. 3) Tafel für die Mittelpunktsgleichung der Vesta (Excentricität $=0.0889$) und\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{598}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries HARDING.\enspace HIMMELSKARTEN.\par}%
\makebox[12mm][r]{{\large\bfseries 593}}\par\medskip
\noindent für die Reduction auf die Ekliptik (Neigung der Bahn $=7^{\circ}\;8^{\prime}\;20^{\prime\prime}$, von \textsc{Carlini}. 4) Sternbedeckungen, beobachtet zu Mailand in den Jahren 1811--1815 von demselben, und zu Florenz in den Jahren 1810--1813 von den dortigen Astronomen. --- 5) Schiefe der Ekliptik aus den mit dem \textsc{Reichenbach}'schen dreifussigen Kreise angestellten Solstitialbeobachtungen, von \textsc{Barnabas Oriani}. Die Beobachtungen im Wintersolstitium 1810 und in den beiden Solstitien von 1811 waren bereits in den frühern Jahrgängen mitgetheilt: hier erhalten wir die ausführlichen Beobachtungen in den fünf folgenden Solstitien, und die aus allen gezogenen Resultate. Es ist sehr interessant, nun auch den Ausspruch der grössern \textsc{Reichenbach}'schen Vervielfältigungskreise über diesen vielbesprochenen Gegenstand zu erhalten. Die vier Wintersolstitien geben die mittlere Schiefe der Ekliptik auf den Anfang von 1812 reducirt $=23^{\circ}\;27^{\prime}\;48^{\prime\prime}20$, die vier Sommersolstitien $23^{\circ}\;27^{\prime}\;50^{\prime\prime}77$, also noch immer einen obwohl viel kleinern Unterschied, als die zwölfzolligen \textsc{Reichenbach}'schen Kreise und andere Instrumente gegeben haben. Zur Reduction der Beobachtungen wurden \textsc{Carlini}'s Refractionstafeln gebraucht: mit den \textsc{Delambre}'schen Refractionstafeln würde der Unterschied etwas grösser sein und $3^{\prime\prime}71$ betragen. --- 6) Meteorologische Beobachtungen im Jahr 1814, von \textsc{Angelo Cesaris}, nebst einer Uebersicht des gefallenen Regens in den Jahren 1764--1814. Die mittlere Quantität des gefallenen Regens aus allen 51 Jahren findet sich 35 Zoll 3,92 Linien: die Quantität in den einzelnen Jahren läuft natürlich sehr unordentlich; nimmt man sie aber für eine längere Reihe von Jahren zusammen, so zeigt sich im Ganzen eine stete Zunahme. \textsc{Cesaris} schreibt dies der immer mehr verbreiteten Bewässerung der Felder zu, wodurch eine grosse Quantität Wasser über eine viel grössere Oberfläche verbreitet einer stärkern Verdunstung ausgesetzt werde und so wieder in häufigern Regen zurückkommen müsse. Die Anzahl der Jahre ist indess wohl noch zu klein, und der Erfolg vom Wechsel des Zufalls zu abhängig, um sichere allgemeine Resultate ziehen zu können. Ganz ausgezeichnet feucht war das letzte Jahr 1814, wo die Menge des gefallenen Regens 58 Zoll 11,58 Linien betrug; die kleinste Quantität im Jahre 1771 war 25 Zoll 11,6 Linien.

\par\bigskip
\hypertarget{native-598-lower}{}
\begin{center}
\parbox{.79\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 5. Seite 41..45. 1817 Januar 9.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

Von den Himmelskarten unsers Herrn Prof. \textsc{Harding}, wovon wir die letzten Lieferungen im 158. Stück dieser Blätter von 1812 [S. 541 d. B.] angezeigt haben, ist jetzt wiederum in Commission der Vandenhoeck-Ruprechtschen Buchhandlung eine neue, die \emph{fünfte}, Lieferung von vier Blättern erschienen, nemlich die Nummern VI, X, XIX und XXV. Um leichter zu übersehen, ein wie grosser Theil dieser nützlichen Arbeit jetzt vollendet ist, und wie viel noch fehlt, bringen wir hier nur kürzlich die Veranlassung und den Plan derselben in Erinnerung. Die Entdeckung der Planeten Ceres und Pallas, die nie grösser als wie Fixsterne achter Ordnung, oft noch viel kleiner, erscheinen, machte zuerst weit detaillirtere Sternkarten, als wir bis dahin besassen, von denjenigen Theilen des Himmels, in welchen jene interessanten Himmelskörper sich zeigen können, unentbehrlich. Um nicht alle Jahre für dieselben besonderer Karten zu bedürfen, war ein eigener Atlas für den Zodiakus dieser Planeten wünschenswerth, den der Verfasser zu bearbeiten beschloss. Eine mässige Anzahl von Blättern (10 oder 11) würde hiezu hingereicht haben. Allein während der Verf. diese Arbeit bereits verfolgte, und zum Theil eben durch diese Arbeit veranlasst, kam noch die Entdeckung zweier andern neuen Planeten hinzu, die eine Erweiterung des Planes nothwendig machten. Der mannichfaltige Nutzen, welchen detaillirte Stern-\par
\GaussVIGathering{124}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{599}%
\makebox[12mm][l]{{\large\bfseries 594}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent karten auch in andern Beziehungen verschaffen, bewog den Verfasser, seinen Atlas, von welchem inzwischen schon einige Blätter vollendet waren, über den ganzen nördlichen Himmel, und denjenigen Theil des südlichen, der in unsern Gegenden von Europa noch gut beobachtet werden kann, und wozu noch die Materialien vorhanden sind, auszudehnen, also bis etwas mehr als $30^{\circ}$ südliche Abweichung. Neun Blätter, jedes von $40^{\circ}$ Ausdehnung in der geraden Aufsteigung, sollten also diesen südlichen Theil des Himmels, und eben so neun Blätter, jedes von ähnlicher Ausdehnung, den Theil des nördlichen Himmels vom Aequator bis zu $32^{\circ}$ nördlicher Abweichung umfassen. Diese 18 Blätter sind jetzt, nachdem die bisher noch fehlenden VI und X in vorliegender Lieferung hinzugekommen sind, ganz vollendet. Nur wird in Zukunft das Blatt Nr. I., welches zu Anfang und noch nach dem beschränkten Plane ausgearbeitet, von beinahe $22^{\circ}$ südlicher bis fast $13^{\circ}$ nördlicher Abweichung sich erstreckt, und dessen nördlicher Theil auch auf dem neuen Blatt Nr. X. mit enthalten ist, ausgeschlossen und durch ein anderes bis $32^{\circ}$ südliche Abweichung gehendes ersetzt werden, welches demnächst den Besitzern des Atlasses von dem Verfasser unentgeldlich nachgeliefert werden wird.

Der Raum des Himmels, welchen diese 18 Blätter umfassen, ist für die Astronomen in so fern der interessanteste, weil alle Planeten und der Mond nie über denselben hinausgehen, und desshalb glaubte der Verfasser mit Recht, diesen zuerst vollenden zu müssen. Allein eine eben so detaillirte Bearbeitung des nördlichen Himmels von $32^{\circ}$ Abweichung bis zum Pole würde schon wegen der so häufig denselben durchstreifenden Cometen als ein wesentliches Bedürfniss angesehen werden müssen, da so manche Cometen \emph{nur} teleskopisch sind, und selbst die grössern immer noch mit Fernröhren eine Zeitlang verfolgt werden können, wenn ihre zunehmende Entfernung sie bereits dem unbewaffneten Auge entzogen hat. Bei solchen Veranlassungen muss der Beobachter in Ermangelung gestochener Sternkarten immer sich der zeitraubenden Arbeit unterziehen, sich selbst von der Gegend, die der Comet durchläuft, eine Karte zu entwerfen. Die Blätter des vorliegenden Atlasses XIX und XXV machen den Anfang, diesem Bedürfnisse abzuhelfen. Der Plan zur Abtheilung des nördlichen Himmels, der hiebei befolgt wird, ist folgender: Da die Grade der Parallelkreise näher nach dem Pole zu immer kleiner werden, so konnte ein Blatt von derselben Grösse, wie die ersten 18, mehr in Rectascension fassen. Acht Blätter, jedes unten von etwas über $45^{\circ}$ Ausdehnung in gerader Aufsteigung, und in der Mitte von $30^{\circ}$ bis fast $65^{\circ}$ Abweichung sich erstreckend, werden zuerst folgen; der noch übrige Theil des Himmels von $64^{\circ}$ Abweichung bis zum Pole wird dann bei nur wenig verkleinertem Massstabe in zwei Blättern abzuthun sein, auf denen die Ecken, in welchen sonst schon auf den Blättern vorgekommene Theile des Himmels wiederholt werden müssten, zur Darstellung interessanter Sterngruppen, wie der Plejaden, der Krippe und anderer, verwandt werden sollen. In 28 Blättern wird also der ganze Athas vollendet sein, und die jetzt noch fehlenden acht Blätter, die schon grösstentheils gezeichnet sind, werden hoffentlich in kurzer Zeit geliefert werden können.

Bei den ersten 18 Blättern war eine künstlichere Projectionsart überflüssig; das Netz aus blossen Quadraten bestehend erleichterte nicht allein die Zeichnung, sondern gewährt auch bei dem Gebrauche manche Bequemlichkeit, wogegen die kleine ohnehin kaum merkliche Abweichung von dem wahren Verhältniss der Rectascensions- und Declinationsgrade, gegen die Grenze zu, in gar keinen Betracht kam. Allein bei grössern Declinationen war dies nicht mehr anwendbar. Für die acht Blätter XIX bis XXVI hat also der Verf. eine ihm von Hrn. Hofr. \textsc{Gauss} dazu vorgeschlagene Projectionsart gewählt, bei welcher die Declinationskreise gerade Linien, die Parallelkreise concentrische Kreise sind, deren abnehmende Halbmesser nach aller Schärfe so bestimmt sind, dass überall die Rectascensionsgrade zu den Declinationsgraden ihr richtiges Verhältniss bekommen. Bei dieser Darstellung ist also die Abbildung dem Himmel in den kleinsten Theilen vollkommen ähnlich, welches die wesentlichste Bedingung ist,\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{600}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 595}}\par\medskip
\noindent Die Declinationsgrade sind freilich genau genommen, nicht durchaus von gleicher Grösse. Allein dieser, der Natur der Sache nach unvermeidliche Umstand ist hier vollkommen gleichgültig, zumal da der Unterschied so gering ist, dass er kaum bemerkt wird: auf dem 64sten und 3osten Grade der Declination beträgt nemlich ein Declinationsgrad 13,07 Millimeter, in der Mitte auf dem 47sten Grade hingegen 12,38 Millimeter.

Da die Vertheilung des Himmels auf die Karten nur durch die geraden Aufsteigungen und Abweichungen bestimmt ist, so erscheinen natürlich manche Sternbilder zerstückelt. Das Blatt Nr.\ VI enthält nemlich theilweise die Jungfrau, Waage, den Scorpion, die Schlange, den Wolf, Centaur, Schwanz der Hydra und den ganzen Vogel Einsiedler; das Blatt Nr.\ X theilweise die Fische, die Andromeda, die Dreiecke, den Widder, Wallfisch und Pegasus; das Blatt Nr.\ XIX theilweise den Cepheus, die Cassiopea, den Erntehüter, Camelopard, Perseus, die Andromeda, die Fische, die Dreiecke und den Widder; das Blatt Nr.\ XXV theilweise den Drachen, den Herkules, die Leyer, den Schwan und den Cepheus. Papier und Stich stehen an Schönheit den frühern Lieferungen nicht nach.

\par\bigskip
\hypertarget{native-600-lower}{}
\GaussNewcommand{\ObservedJupiterErrorMark}{\hbox{\vrule width0pt height4.000000bp depth0pt\pdfliteral{q 0 g 0.500000 4.000000 m 0.000000 3.500000 l 0.000000 3.250000 l 0.750000 2.500000 l 0.750000 2.250000 l 1.000000 2.000000 l 1.000000 1.750000 l 0.750000 1.500000 l 0.250000 1.500000 l 0.000000 1.250000 l 0.000000 0.500000 l 0.250000 0.250000 l 1.250000 0.250000 l 1.500000 0.000000 l 2.000000 0.000000 l 2.250000 0.250000 l 2.500000 0.250000 l 3.250000 1.000000 l 3.250000 1.250000 l 2.500000 2.000000 l 2.500000 2.500000 l 3.000000 3.000000 l 3.000000 3.250000 l 2.250000 4.000000 l 1.750000 4.000000 l 1.500000 3.750000 l 1.250000 3.750000 l 1.000000 4.000000 l h f* Q}\kern3.500000bp}}

\begin{center}
\parbox{.76\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 54. Seite 531..536. 1817 April 5.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an \textup{1818}; publiée par le bureau des longitudes.} Paris 1815. Bei der Witwe Courcier. 412 Seiten in Octav.

Die Einrichtung des astronomischen Kalenders hat in diesem Jahrgange einige kleine Veränderungen erlitten. Die gerade Aufsteigung des Mondes, welche sonst nur in Bogenminuten angesetzt wurde, ist jetzt für Mittag und Mitternacht auf Secunden berechnet, wogegen die Declinationen, die sonst von 6 zu 6 Stunden angegeben wurden, jetzt, in Minuten, nur für Mittag und Mitternacht angesetzt sind. Diese Abänderung muss denjenigen Astronomen angenehm sein, welche durch correspondirende Beobachtungen von Mondsculminationen den Unterschied ihrer geographischen Längen bestimmen wollen. Ferner sind die einzelnen Phänomene, welche sonst bei jedem Monat besonders aufgeführt wurden, jetzt zweckmässiger am Ende des Kalenders zusammengestellt. Der dadurch gewonnene Platz ist zur Angabe der heliocentrischen Längen und Breiten der Planeten, und ihrer geraden Aufsteigungen in Zeit verwandt. Es ist nur zu bedauern, dass man letztere blos auf Minuten (also Viertelsgrade in Bogen) angesetzt hat; es ist sehr oft wünschenswerth, um die Stellung der Planeten gegen benachbarte Fixsterne im voraus beurtheilen zu können, ihren Platz auf die Bogenminute genau vorher zu wissen, und anstatt der heliocentrischen Oerten, welche in der Ephemeride wenig oder gar keinen Nutzen haben, wäre die Ansetzung des Abstandes von der Erde bei weitem wichtiger. Es ist sehr zu bedauern, dass keine einzige unsrer astronomischen Ephemeriden dies Element mittheilt, obgleich dasselbe für Aberration, Parallaxe und Reduction der gemessenen Durchmesser gleich wichtig ist.

Unter den beigefügten Aufsätzen machen einige Auszüge, welche Herr \textsc{Delambre} aus verschiedenen Englischen Schriften gemacht hat, den Anfang. Da diese auf dem festen Lande doch noch immer in wenige Hände kommen, so werden diese Auszüge manchem Leser angenehm sein: auch die beigefügten Anmerkungen von einem so erfahrnen Praktiker liest man gern, wenn gleich derselbe sich oft wiederholt. Mit ermüdender und unnöthiger Weitschweifigkeit ist dagegen der folgende Aufsatz geschrieben, über eine Aufgabe von \textsc{Regiomontan}, die Umstände anzugeben, unter denen zwei Punkte der Ekliptik in Länge eben so viel verschieden sind, wie in gerader Aufsteigung: diese unbedeutende und\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{601}%
\makebox[12mm][l]{{\large\bfseries 596}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent leichte Aufgabe hätte in der Connoissance des tems keine 10 Seiten verdient. --- Neue Tafeln für die Aberration der Planeten in Länge und Breite von \textsc{Puissant}. Diese Tafeln haben eine so bequeme Einrichtung, wie es die Natur des Gegenstandes erlaubt, und mögen in dem Falle mit Nutzen angewandt werden, wo die Entfernung des Planeten von der Erde ganz unbekannt ist. Bei den Formeln, wonach die Tafeln berechnet sind, bemerkt der Verfasser: Ces formules sont \emph{complètes}; il est remarquable en outre, qu'elles sont exactes, \emph{aux quantités près du troisième ordre}; car les termes en $\mathrm{e}^2$ se detruisent mutuellement, comme je m'en suis assuré. Vermuthlich soll diese etwas dunkel ausgedrückte Stelle bedeuten, dass der Verf. die Aberration nach den Potenzen der Excentricität entwickelt hat, und dass die von der Excentricität unabhängigen Glieder, eben so wie die von der ersten Ordnung der Excentricität vollständig sind. Ist diese Auslegung (ohne welche die unterstrichenen Ausdrücke im Widerspruch zu stehen scheinen) die richtige, so scheint dem Verf. entgangen zu sein, dass seine Formeln in der That nicht blos bis zu den Grössen der dritten Ordnung der Excentricität genau sind, sondern \emph{absolute} Vollständigkeit haben. --- Von demselben Verf. eine Anmerkung zu einem Aufsatze von \textsc{Lagrange}, die Parallaxenrechnung bei den Finsternissen betreffend, wo Herr \textsc{Puissant} den von \textsc{Lagrange} für die scheinbare Entfernung der Mittelpunkte der Sonne und des Mondes gegebenen Formeln durch Einführung von Hülfsmitteln eine für die numerische Rechnung geschmeidigere Gestalt zu geben sucht: bequemer ist jedoch hier die Anwendung der Tafel, aus der man sofort die Logarithmen der Summen und Differenzen von Grössen findet, die unmittelbar durch ihre Logarithmen gegeben sind. --- Die neue allgemeine Tafel für die parabolische Bewegung der Cometen von \textsc{Burckhardt} verdient den Vorzug vor der gewöhnlichen Tafel sowohl, als auch selbst vor der \textsc{Barker}'schen; sie unterscheidet sich von jener, dass nicht die Zeit, die seit dem Durchgange durch das Perihelium verflossen ist, sondern der Logarithme dieser Zeit ihr Argument ist. Verglichen mit der gewöhnlichen Tafel erspart sie das Aufschlagen eines Logarithmen; eben den Vorzug hat sie vor der \textsc{Barker}'schen Tafel bis zu $45^{\circ}$ wahrer Anomalie, auch ist das Interpoliren in der \textsc{Burckhardt}'schen Tafel meistens etwas bequemer. --- Neue Bestimmung der Bahn der Vesta von \textsc{Daussy}. Herr \textsc{Daussy} hat sich durch die Berechnung der Störungen der Bewegung der Vesta durch Jupiter, Saturn und Mars nach der \textsc{Laplace}'schen Methode, welche bei der mässigen Excentricität und Neigung jenes Planeten als zulänglich betrachtet werden kann, sehr verdient gemacht, und die ersten sieben Oppositionen zeigen in der That eine sehr befriedigende Uebereinstimmung. --- Ueber einen neuen Apparat zur Vergleichung linearischer Masse von \textsc{Prony}. Das vornehmste Stück dieses Apparats ist ein auf Glas in 100 Theile eingetheilter Millimeter; mehrere Französische Künstler liefern diese Theilung mit einer in der That bewundernswürdigen Feinheit und Genauigkeit. Von den zu vergleichenden Massen müssen solche Zusammensetzungen gemacht werden, dass ihr Unterschied höchstens ein Paar Millimeter beträgt, und blos dieser Unterschied wird durch den Apparat bestimmt, dessen vollständigere Beschreibung hier zu weitläuftig sein würde. --- Ueber die Ebbe und Fluth des Meeres von \textsc{Laplace}. Dieser kleine Aufsatz ist die Einleitung zu neuen interessanten Untersuchungen, welche dieser grosse Geometer über die zu Brest angestellten Beobachtungen der Ebbe und Fluth gemacht hat, und muss auf das nähere Detail dieser Untersuchungen sehr begierig machen. Besonders merkwürdig ist die daraus abgeleitete Bestimmung der Mondsmasse $(= \frac{1}{68.7})$, und der Nutationsconstante $(= 9^{\prime\prime}65)$, um so mehr, da die von Hrn. \textsc{von Lindenau} mit so grosser Sorgfalt discutirten Beobachtungen des Polarsterns einen beträchtlich kleinern Werth der letztern gegeben haben. --- Die beiden folgenden Aufsätze von demselben Verfasser über die Anwendung der Wahrscheinlichkeitsrechnung auf die Naturwissenschaft beschäftigen sich mit der Theorie der Genauigkeit der nach der Methode der kleinsten Quadrat gefundenen Resultate, und der Bestimmung der Genauigkeit der Beobachtungen selbst. Die Resultate dieser Untersuchung kommen im Grunde mit dem, was von \textsc{Gauss} in der Theoria Motus\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{602}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries SCHUMACHER.\enspace DE LATITUDINE SPECULAE MANHEMIENSIS.\par}%
\makebox[12mm][r]{{\large\bfseries 597}}\par\medskip
\noindent Corporum Coelestium, und in einem Aufsatze in der Zeitschrift für Astronomie entwickelt ist, ganz überein, obgleich \textsc{Laplace} den Gegenstand aus einem etwas verschiedenen Gesichtspunkte betrachtet hat. Es werden hier zugleich mehrere interessante Anwendungen dieser Theorie gegeben. Eine davon ist die Bestimmung der Jupitersmasse aus den Störungen, welche Saturn durch die Einwirkung des Jupiter erleidet. Das aus dieser Quelle von \textsc{Bouvard} abgeleitete Resultat ist $\frac{1}{1070.5}$, und der wahrscheinliche Fehler dieser Bestimmung findet sich $= \pm \frac{1}{723}$ desselben, d. i. es ist gerade eben so wahrscheinlich, dass der wahre Werth zwischen $\frac{1}{1069}$ und $\frac{1}{1072}$ liegt, als dass er ausserhalb dieser Grenzen fällt. \textsc{Laplace} hat vorgezogen, die ungemein grosse Unwahrscheinlichkeit von etwas weitern Grenzen anzugeben: man kann 1 gegen fast eine Million wetten, dass der Fehler nicht mehr als $\frac{1}{100}$ des Ganzen beträgt. Hier ereignet sich nun der höchst merkwürdige Umstand, dass die von \textsc{Gauss} aus seiner Theorie der Pallasstörungen durch Jupiter abgeleitete Masse des Jupiter doch beträchtlich von jener Bestimmung verschieden ist, und weit ausserhalb jener Grenzen fällt, und was die Hauptsache ist, dass die Wahrscheinlichkeitstheorie auf diese Bestimmung angewandt, ihr sehr nahe eine eben so kleine Ungewissheit beilegt; über letzteres darf man sich nicht wundern, da bei den Bewegungen der Pallas die noch nicht so grosse Anzahl der Beobachtungen durch den weit stärkern Einfluss des Jupiter schon jetzt ersetzt wird. Wie soll man nun diesen Widerspruch ausgleichen, und welches ist die wahre Masse des Jupiter? Die fortgesetzten Beobachtungen der Pallas und die Untersuchung der Störungen der Juno werden in Zukunft hierüber weitere Auskunft geben. Erlaubt aber scheint ein Zweifel, ob die \textsc{Laplace}'sche Methode die Störungen zu berechnen, auf den Saturn angewandt, ganz so genaue Resultate gebe, als zu einer so delicaten Untersuchung erfordert werden. --- Ueber \textsc{Nonius} Formeln für die Dämmerung von \textsc{Delambre}. Das Verdienst von \textsc{Nonius} um die Aufgaben, die sich auf die Dauer der Dämmerung beziehen, war bisher nicht genug gewürdigt. Hr. \textsc{Delambre} zeigt in dieser sehr ausführlichen Abhandlung, dass in der That \textsc{Nonius} alle dahin gehörigen Aufgaben sehr gut und zum Theil besser als seine Nachfolger aufgelöst hat. Wir haben diese Abhandlung als eine Probe eines grossen Werks anzusehen, welches Hr. \textsc{Delambre} unter dem Titel einer Geschichte der Astronomie herausgeben will, und worin alle bekannten Bücher, wenigstens diejenigen, welche irgend etwas nützliches oder merkwürdiges enthalten, excerpirt, commentirt, zuweilen neu abgedruckt, aber immer wenigstens in neuer Einkleidung geliefert werden sollen. --- Der letzte Aufsatz dieses Jahrganges enthält die Elemente und Störungsgleichungen, nach welchen \textsc{Bouvard}'s neue Saturnstafeln berechnet sind, und die Vergleichung derselben mit allen seit 1747 beobachteten Oppositionen und Quadraturen dieses Planeten, zusammen 130. Wir hätten sehr gewünscht, dass alle diese den Tafeln zum Grunde liegenden beobachteten Oerter mit abgedruckt wären; so gut auch die Beobachtungen durch die Tafeln dargestellt werden, so wird man doch über kurz oder lang neue Verbesserungen zu suchen haben, wobei man auch auf alle jene Oppositionen wieder zurückkommen muss.

\par\bigskip
\hypertarget{native-602-lower}{}
\begin{center}
\parbox{.82\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 76. Seite 753..756. 1817 Mai 12.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{De latitudine speculae Manhemiensis autore} H.\,C.\ \textsc{Schumacher},
\emph{astronomiae professore et regiae societatis scientiarum Havniensis
socio.} Copenhagen 1816. Gedruckt bei J. F. Schulz. 56 Seiten in gr. Quart.

Die Sternwarte in Mannheim besitzt, zur Messung der Zenithdistanzen, einen
achtfussigen Mauer-\par
\GaussVIGathering{125}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{603}%
\makebox[12mm][l]{{\large\bfseries 598}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent quadranten von \textsc{Bird}, einen neunfussigen Zenithsector von \textsc{Sisson}, und seit dem Jahr 1811 auch einen
dreifussigen Vervielfältigungskreis von \textsc{Reichenbach}. Zur Aufstellung des letztern Instruments sind aber
bisher noch keine Veranstaltungen getroffen, und der Verf., von 1813 bis 1815 Director jener Sternwarte,
war daher, um die Polhöhe derselben so genau als es sich mit den vorhandenen Hülfsmitteln thun liess,
zu bestimmen, auf die beiden ersten Instrumente beschränkt. Der Zenithsector diente zur Ausmittlung
des Collimationsfehlers des Mauerquadranten; allein da dieser nach Süden gerichtet ist und nicht umgehängt werden kann, so war eine selbstständige Bestimmung der Polhöhe durch Fixsterne unmöglich,
und es blieb nichts übrig, als die Declinationen der beobachteten Fixsterne nach den zuverlässigsten
und neuesten Bestimmungen anderer Astronomen zum Grunde zu legen. Einhundert und zwei und funfzig am Zenithsector vom 27. Januar 1814 bis 4. März 1815 angestellte Beobachtungen dienten dazu, von
achtzehn Sternen die mittleren auf den Anfang des Jahrs 1815 reducirten Zenithdistanzen zu bestimmen.
Diese bedurften jedoch einer Correction, da sich nach angestellter Prüfung ergab, dass die Grade auf
dem Zenithsector zu klein, mithin die gemessenen Zenithdistanzen zu gross waren. Um das Gesetz dieser Correctionen auszumitteln, mass der Verf. mit einem Stangenzirkel die Chorden von mehrern Bögen auf dem Limbus des Sectors und zugleich die Entfernung von dem Mittelpunkte der Bewegung.
Die aus diesen Datis von Hrn. \textsc{Bessel} in Königsberg abgeleitete Formel für die Correction
\[
1^{\prime\prime}3892\,z
\]
wo $z$ die Zenithdistanz in Graden bedeutet, stellt jene Messungen ziemlich gut dar, und die kleinen
Differenzen können füglich als Fehler der Messungen angesehen werden. Der Verf. hat inzwischen die
Formel
\[
0^{\prime\prime}4225\left(z+\tfrac{1}{10}zz+\tfrac{1}{20}z^{3}\right)
\]
vorgezogen, die eine noch bessere Uebereinstimmung zeigt. Hiebei ist also angenommen, dass die Grade
des Zenithsectors nicht blos zu klein, sondern auch von ungleicher Grösse sind; genau genommen ist
jedoch das zweite Glied aus dem Grunde hier nicht zulässig, weil alle die Bögen, deren Chorden gemessen wurden, vom Nullpunkte halbirt werden; auch würde die Formel
\[
0^{\prime\prime}585\left(z+\tfrac{1}{28}z^{3}\right)
\]
eine eben so gute Uebereinstimmung gegeben haben: übrigens ist es für das Endresultat fast ganz gleichgültig, welcher von diesen Correctionsformeln man sich bediene. Die so gefundenen Zenithdistanzen
dienten nun zur Bestimmung des Collimationsfehlers des Mauerquadranten, an welchem dieselben Sterne
beobachtet worden waren, und hiermit wurden die Zenithdistanzen von 36 andern am Mauerquadranten
beobachteten Sterne berechnet, deren Vergleichung mit den von \textsc{Piazzi}, \textsc{Pond} und \textsc{Oriani} bestimmten
Declinationen für die Polhöhe der Mannheimer Sternwarte, als Resultat aus 284 Beobachtungen $49^{\circ}\,29^{\prime}\,13^{\prime\prime}5$
gaben. Von den 18 am Zenithsector beobachteten Sternen selbst konnte der Verf. nur neun auf gleiche
Weise benutzen, da ihm gleich zuverlässige Declinationsbestimmungen der übrigen fehlten. Jene gaben
ihm aus 87 Beobachtungen die Polhöhe $49^{\circ}\,29^{\prime}\,14^{\prime\prime}2$. Recens. hat die Beobachtungen der übrigen neun,
nach den Declinationsbestimmungen in \textsc{Piazzi}'s neuem Catalog (welchen der Verf. noch nicht benutzen
konnte) berechnet, und folgende Resultate gefunden:
\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c||l|c|c}
 & Polhöhe & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} & & Polhöhe & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} \\
\hline
$\sigma$ Perseus & $49^{\circ}\,29^{\prime}\,10^{\prime\prime}4$ & 8 & 725 Perseus & $49^{\circ}\,29^{\prime}\,11^{\prime\prime}5$ & 9 \\
$\psi$ Perseus & 8.3 & 9 & 7 Perseus & 8.2 & 8 \\
$\chi$ gr. Bär & 8 3 & 5 & $F$ gr. Bär & 9.8 & 5 \\
$\theta$ Perseus & 15.2 & 5 & $\gamma$ Perseus & 8.2 & 13 \\
$\iota$ gr. Bär & 8.0 & 5 & \multicolumn{3}{|l}{} \\
\end{tabular}
\end{center}
\clearpage
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[1]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
      {\normalsize\bfseries\textls[90]{#1}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{604}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries TAVOLE DELLE PARALLASSI DI ALTEZZA ETC.\par}%
\makebox[12mm][r]{{\large\bfseries 599}}\par\medskip
\noindent Für den von dem Verf. als 725 Perseus bezeichneten Stern, dessen Designation nicht aufzufinden war, wurde in \textsc{Piazzi}'s Catalog II, 253 angenommen. Diese 65 Beobachtungen geben also im Mittel $49^{\circ}\,29^{\prime}\,9^{\prime\prime}8$; folglich alle 152 Beobachtungen am Zenithsector im Mittel $49^{\circ}\,29^{\prime}\,12^{\prime\prime}3$, also die sämmtlichen 436 Fixsternbeobachtungen im Mittel $49^{\circ}\,29^{\prime}\,13^{\prime\prime}1$. Die von dem Verf. im Jahre 1814 angestellten Beobachtungen der Sonne, 66 an der Zahl, geben im Mittel nur einige Zehntel der Secunde mehr; sie können jedoch wegen einiger localen Ursachen nicht auf gleiche Zuverlässigkeit Anspruch machen. Dies Resultat aus den Beobachtungen des Verf. wird nun für das sicherste gelten müssen, bis der \textsc{Reichenbach}'sche Kreis aufgestellt und zu der einer solchen Sternwarte eigentlich allein würdigen neuen Bestimmung der Polhöhe durch Circumpolarsterne benutzt sein wird  Uebrigens kommt obiges Resultat zwar genau mit \textsc{Barry}'s letzter Angabe überein; allein da dieser Astronom die Art, wie er diese Bestimmung erhalten hat, nicht bekannt gemacht hatte, und man daher über den Grad der Genauigkeit derselben kein Urtheil fällen konnte, so verdient Hr. \textsc{Schumacher} für die vollständige Bekanntmachung seiner Beobachtungen den Dank aller Astronomen.

\par\bigskip
\hypertarget{native-604-lower}{}
\begin{center}
\parbox{.84\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 108. Seite 1073..1077. 1817 Juli 7.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Tavole delle parallassi di altezza, di longitudine e di latitudine calcolate dagli astronomi dell' osservatorio dell' università Gregoriana nel collegio romano.} Rom 1816. Nella stamperia de Romanis. XXXIV und 122 Seiten in Folio.

Die Bedeckungen der Fixsterne vom Monde und die Sonnenfinsternisse sind für die Astronomie und Geographie von so grosser Wichtigkeit, dass jeder Beitrag zur Erleichterung der darauf Bezug habenden Rechnungen mit Dank aufgenommen zu werden verdient. Die sogenannte Methode des Neunzigsten ist noch immer bei den Astronomen zur Berechnung jener Phänomene am meisten im Gebrauch, und die Berechnung der Längen- und Breitenparallaxe des Mondes macht einen Haupttheil derselben aus. Vorliegende Tafeln sind dazu bestimmt, diese Berechnung der Parallaxen abzukürzen. Der Plan dazu rührt von \textsc{Andreas Conti} her, einem der Astronomen der Römischen Sternwarte; bei der Ausführung dieser weitläufigen Arbeit wurde er von seinen Collegen \textsc{Joseph Calandrelli} und \textsc{Jacob Reichenbach} unterstützt.

Um unsere Leser in den Stand zu setzen, sich von der Einrichtung und dem Gebrauche dieser Tafeln, und von dem dadurch zu erreichenden Gewinn eine Vorstellung zu machen, müssen wir sie einzeln näher zergliedern. Der Tafeln sind eigentlich \emph{drei}; die erste enthält 93, die zweite und dritte jede 12 Seiten. Dazu kommen noch auf einem besondern Blatt einige kleine Hülfstafeln. Die erste Tafel enthält nichts anderes, als die Producte der halben Horizontalparallaxe in die Cosinus aller Winkel. Sie hat also doppelte Eingänge. Das eine Argument ist die Horizontalparallaxe, deren 50 Werthe von $53^{\prime}\,20^{\prime\prime}$ bis $61^{\prime}\,30^{\prime\prime}$ von 10 zu 10 Secunden fortlaufen. Die sämmtlichen Winkel des Quadranten von 10 zu 10 Minuten sind das zweite Argument. Jede Seite ist gespalten; die grössere Hälfte enthält die eben genannten Producte, die andere kleinere Hälfte gibt unter dem Titel, Supplement der ersten Tafel, die Producte derselben Cosinus in die halben Horizontalparallaxen der Planeten (von $1^{\prime\prime}$ bis $40^{\prime\prime}$); und ausserdem nochmals die Producte dieser Cosinus in alle einzelnen Minuten von $1^{\prime}$ bis $9^{\prime}$, und in die Zehner von Minuten von $10^{\prime}$ bis $90^{\prime}$. Der Raum ist also, wie man sieht, nicht gespart.

\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{605}%
\makebox[12mm][l]{{\large\bfseries 600}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
Die zweite Tafel ist gleichfalls mit doppeltem Eingange; sie gibt uns den Werth des Products
$\alpha(\sec L - 1)$ für die Argumente $L$ und $\alpha$, jenes von 0 bis $6^{\circ}$ durch alle Zehner von Minuten, dieses von
0 bis $60^{\prime}\,30^{\prime\prime}$ von halber zu halber Minute, und dann noch von $1^{\prime\prime}$ bis $35^{\prime\prime}$ durch alle ungeraden Secunden
genommen.

Die dritte Tafel enthält 12 Fixsterne, die vom Monde häufig bedeckt werden, den Werth eines
Hülfswinkel $\varphi$, welcher theils von der Breite des Fixsterns, theils von einem unten zu erklärenden
Winkel $D - \tfrac{1}{2}\Pi$ abhängig ist: die Werthe dieses Winkels laufen durch den ganzen Quadranten von
20 zu 2c Minuten.

Die drei kleinen Hülfstafeln enthalten noch: den Unterschied zwischen der Tangente und dem
Bogen, Verwandlung der Secunden in Decimaltheile der Minute und den Werth des Products,
$\operatorname{tang} \tfrac{1}{2}(D+\tfrac{1}{2}\Pi)\cdot\sin L^{\prime}$, wo das erste Argument $D+\tfrac{1}{2}\Pi$ alle Winkel des Quadranten, das zweite $L^{\prime}$
die Winkel von 0 bis $6^{\circ}$ von Grad zu Grad umfasst.

Dies ist der Inhalt der Tafeln; es bleibt uns noch übrig, den Gebrauch, welcher davon gemacht
werden soll, zu erklären.

Die Höhenparallaxe erhält man sofort durch Verdoppelung dessen, was die erste Tafel gibt, wenn
man in dieselbe mit der Horizontalparallaxe und der scheinbaren Höhe eingeht. Ist nicht diese, sondern die wahre Höhe gegeben, so wird man das Gesuchte durch wiederholte Annäherung erhalten; dieselbe Bemerkung gilt auch für das Folgende, in so fern die anzuwendenden Argumente nicht unmittelbar gegeben sind.

Die Parallaxe der Länge $\Pi$ wird, immer hinreichend genau, durch die Formel
\[
\Pi = \dfrac{P \sin h \sin(D+\Pi)}{\cos L}
\]
bestimmt, wo $P$ die Horizontalparallaxe, $h$ die Höhe des Neunzigsten, $D$ wahre Länge weniger Länge
des Neunzigsten, $L$ die wahre Breite bedeutet. Ist $\alpha$ die Differenz der Resultate der ersten Tafel, wenn
man in dieselbe einmal mit $P$ und $D-h+\Pi$, und dann mit $P$ und $D+h+\Pi$ eingeht, so wird $\Pi$
gleich sein dem Aggregat von $\alpha$ und dem Resultate der zweiten Tafel, wenn man in diese mit den Argumenten $\alpha$ und $L$ eingeht.

Die Breitenparallaxe $\pi$ ergibt sich hinreichend genau aus der Formel:
\[
\pi = -P[\cos h \cos(L+\pi) - \sin h \sin(L+\pi)\cos(D+\tfrac{1}{2}\Pi)]
\]
oder aus dieser
\[
\pi = -\dfrac{P\cos(h+\varphi)\cos(L+\pi)}{\cos\varphi}
\]
wo $\varphi$ einen durch die Formel
\[
\operatorname{tang} \varphi = \operatorname{tang}(L+\pi)\cdot\cos(D+\tfrac{1}{2}\Pi)
\]
bestimmten Hülfswinkel bedeutet. Da die letzte Formel für $\pi$ dieselbe Gestalt hat, wie die Formel für
$\Pi$, so sieht man leicht, wie zu ihrer Berechnung die erste und zweite Tafel angewandt werden können.

Die Hülfsmittel $\varphi$ gibt die dritte Tafel, wenn die Bedeckung eines der zwölf Sterne derselben
nach \textsc{Carlini}'s Methode berechnet werden soll; allgemein aber findet man ihn durch das Supplement der
ersten Tafel verbunden mit der ersten Hülfstafel. Da der Hülfswinkel $\varphi$ von der scheinbaren Breite
abhängt, so wird, wenn nicht diese, sondern die wahre Breite gegeben ist, folgendes Verfahren vorgeschrieben. Setzt man wie oben:
\[
P \sin h \sin(D+\Pi) = \alpha
\]
und zugleich\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{606}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries EFFEMERIDI ASTRONOMICHE.\par}%
\makebox[12mm][r]{{\large\bfseries 601}}\par\medskip
\[
\sin(L+\pi)\,\operatorname{tang}\tfrac{1}{2}(D+\tfrac{1}{2}\Pi) = M
\]
so ist, hinreichend genau,
\[
\pi = -P\cos(h+\lambda+\pi) - \alpha M
\]
wo $M$ durch die letzte Hülfstafel, und $\alpha$ und $P\cos(h+\lambda+\pi)$ mit Hülfe der ersten Tafel gefunden werden. Wiederholte Annäherung ist auch hier unvermeidlich.

Sollen wir nun unser Urtheil über diese Tafeln offen erklären, so müssen wir gestehen, dass wir eine Erleichterung der Parallaxenrechnungen durch dieselben nicht finden können, sondern die Rechnung mit den gewöhnlichen trigonometrischen Tafeln zum wenigsten für eben so bequem halten, als die Anwendung dieser Specialtafeln. Druck und Papier sind übrigens schön, und so, wie man es allen Zahlenwerken wünschen möchte.

Merkwürdig ist noch die Zueignung dieses Werks an den Papst. Man freut sich über die Unterstützung, welche dieser der Römischen Sternwarte angedeihen lässt. Aber was soll man denken von dem leidenschaftlichen Eifern der Römischen Astronomen gegen `die Gottlosen, welche von der Astronomie den schändlichsten und schrecklichsten Missbrauch machen, das Herz verderben, die wahren Gläubigen verhöhnen und als unsinnige Anbeter der Sonne verspotten.' Wer versteht diese seltsamen Beschuldigungen, und wer würde, ohne eine unzweideutige Hindeutung in dieser Zueignung, errathen haben, dass sie einem grossen Geometer gelten sollen, welcher gewagt hat, eine Hypothese zur physischen Erklärung der Bildung des Sonnensystems aufzustellen?

\par\bigskip
\hypertarget{native-606-lower}{}
\begin{center}
\parbox{.83\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 144. Seite 1433..1438. 1817 September 8.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

{\setlength{\rightskip}{0pt plus 3em}\emph{Effemeridi astronomiche di Milano per l'anno \textup{1817} calcolate da} \textsc{Francesco Carlini} \emph{ed} \textsc{Enrico Brambilla}. \emph{Con Appendice.} Aus der K. K. Druckerei. Mailand 1816. 108 und 116 Seiten in Octav.\par}

Da die Einrichtung des Kalenders in diesem Jahrgange, und die beigefügten Zusätze ganz dieselben sind, wie bei dem vorhergehenden, so haben wir diesmal blos die Aufsätze des Anhanges anzuzeigen. In dem ersten liefert uns Herr \textsc{Oriani} das Verzeichniss der Declinationen von 40 Sternen aus den in frühern Jahrgängen der Ephemeriden abgedruckten Beobachtungen mit dem dreifussigen \textsc{Reichenbach}'schen Vervielfältigungskreise. Die beigefügte Vergleichung mit den Angaben von \textsc{Maskelyne}, \textsc{Piazzi} und \textsc{Pond} ist wegen der von diesen Astronomen angewandten Instrumente merkwürdig; in Rücksicht auf die erreichbare Genauigkeit setzt Hr. \textsc{Oriani} den dreifussigen \textsc{Reichenbach}'schen Wiederholungskreis dem fünffussigen \textsc{Troughton}'schen Mauerkreis in Greenwich ungefähr gleich, und in Rücksicht auf die Bequemlichkeit des Beobachtens räumt er gleichfalls letzterm Instrumente keinen Vorzug ein, indem das, was ein viermaliges Wiederholen an Zeit mehr kostet, durch das am Wiederholungskreise bequemere Ablesen ersetzt werde. Hierbei ist freilich der zur Berechnung der ausser dem Meridian gemachten Beobachtungen erforderliche Zeitaufwand nicht in Anschlag gebracht. --- Der zweite Aufsatz, von \textsc{Ottaviano Fabrizio Mossotti}, neue Analyse der Aufgabe, die Bahnen der Himmelskörper zu bestimmen, verdient wegen der Wichtigkeit des Gegenstandes eine etwas umständliche Erwähnung. Die ganze Behandlung ist rein analytisch und mit Geschicklichkeit durchgeführt: inzwischen wird durch die grosse Menge der Zeichen die Festhaltung des Fadens, die Uebersicht des Ganzen und die klare Auffassung dessen, worauf es eigentlich ankommt, etwas erschwert. Das Wesentliche beruht auf folgendem: Wenn die halben Parameter der zu bestimmenden Bahn und der Erdbahn mit $p$ und $P$; die Producte von $\BareRoot{p}$\par
\GaussVIGathering{126}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{607}%
\makebox[12mm][l]{{\large\bfseries 602}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent in die Cosinus der Neigung der Ebene der unbekannten Bahn gegen drei feste willkührliche Ebnen mit
$c$, $c^{\prime}$, $c^{\prime\prime}$, und eben so die Producte von $\BareRoot{P}$ in die Cosinus der Neigungen der Erdbahn gegen dieselben
Fundamentalebenen mit $C$, $C^{\prime}$, $C^{\prime\prime}$ bezeichnet werden, so findet Herr \textsc{Mossotti} drei linearische Gleichungen von der Form
\[
A(c-C)+A^{\prime}(c^{\prime}-C^{\prime})+A^{\prime\prime}(c^{\prime\prime}-C^{\prime\prime}) = 0
\] 
wo die Coëfficienten bekannte Grössen sind. Diese Gleichungen sind jedoch nur näherungsweise richtig,
in so fern die Zwischenzeiten nicht unendlich klein sind, und gründen sich eigentlich blos darauf, dass
die drei Flächensegmente, welche entstehen, wenn die drei Oerter paarweise durch Sehnen verbunden
werden, sowohl bei der unbekannten Bahn, als bei der Erdbahn sehr nahe den Würfeln der Zwischenzeiten proportional sind. Eben deswegen, weil jene Gleichungen nur genähert wahr sind, ist es nicht
verstattet, sie so zu combiniren, dass eine der Grössen $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$, eliminirt würde, sondern
es lässt sich zeigen, dass alle drei Gleichungen eigentlich nur für Eine gelten dürfen, und Herr \textsc{Massotti} behält daher auch nur Eine von ihnen bei. Da nun diese für sich allein nicht weiter führen kann,
so nimmt Herr \textsc{Massotti} eine vierte Beobachtung zu Hülfe, die, mit zweien der vorigen verbunden, eine
ganz ähnliche Gleichung liefert, deren Verbindung mit der aus den drei ersten Beobachtungen gefolgerten allerdings rechtmässig ist, und zur Bestimmung des Verhältnisses der drei Grössen $c-C$, $c^{\prime}-C^{\prime}$,
$c^{\prime\prime}-C^{\prime\prime}$ unter einander benutzt wird, so dass die Resultate in dieser Gestalt erscheinen
\[
c^{\prime}-C^{\prime} = M(c-C), \quad c^{\prime\prime}-C^{\prime\prime} = N(c-C)
\]
Durch Benutzung des oben ausgesprochenen Princips findet hernach Herr \textsc{Massotti} auch das Verhältniss
der drei Abstände des Himmelskörpers von der Erde zu einer der drei Grössen $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$,
und endlich die absoluten Werthe dieser drei Grössen selbst. Da nun $C$, $C^{\prime}$, $C^{\prime\prime}$ für sich bekannt sind,
so ergeben sich die Werthe von $c$, $c^{\prime}$, $c^{\prime\prime}$, und damit $p = cc+c^{\prime}c^{\prime}+c^{\prime\prime}c^{\prime\prime}$, so wie aus
\[
\frac{c}{\BareRoot{p}}, \quad \frac{c^{\prime}}{\BareRoot{p}}, \quad \frac{c^{\prime\prime}}{\BareRoot{p}}
\]
die Grössen, von welchen die Lage der Bahn des Himmelskörpers abhängt. Die weitere Bestimmung
der übrigen Elemente beruhet auf bekannten Sätzen und hat nichts Eigenthümliches.

Sollen wir nun unser Urtheil über diese neue Methode hier abgeben, so erkennen wir zuvörderst
mit Vergnügen an, dass die erwähnte linearische Gleichung zwischen $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$ merkwürdig, und dass es interessant ist, die Möglichkeit einer durchgehends blos linearischen Bestimmung einer unbekannten Bahn entwickelt zu sehen. Eine andere Frage ist nun aber, ob eine solche Methode
zur wirklichen practischen Anwendung zu empfehlen sei. Es ist klar, dass hier nicht alles benutzt ist,
und nicht benutzt werden sollte, was in der Theorie der Bewegung in Kegelschnitten liegt, und zwar
wird namentlich, um es im Geiste einer Näherungsmethode auszusprechen, die Bedingung ganz ignorirt, dass die Quotienten, wenn jene Segmente mit den Würfeln der Zwischenzeiten dividirt werden,
sehr nahe gleich sein müssen der Grösse $\dfrac{k^3}{12r^3}$, wo $k$ in der Bedeutung der Theoria Motus Corporum
Coelestium zu nehmen ist, und $r$ den Abstand des Himmelskörpers von der Sonne bedeutet. Daher
also die Nothwendigkeit, eine vierte Beobachtung zu Hülfe zu nehmen bei einer Aufgabe, wo drei
Beobachtungen schon die vollständige Auflösung einschliessen. Auch abgesehen davon, dass dies in
theoretischer Rücksicht nicht geziemend ist, wird dies Verfahren in practischer Hinsicht deswegen sehr
misslich, weil eigentlich hier die Bestimmung der Bahn auf Grössen der \emph{dritten} Ordnung beruhet, und
daher die unvermeidlichen Beobachtungsfehler einen unverhältnissmässigen Einfluss auf die Resultate
äussern müssen, der desto grösser sein wird, weil die Methode, als blosse Näherungsmethode, nur kurze\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{608}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries TABLES ÉCLIPTIQUES DES SATELLITES DE JUPITER.\par}%
\makebox[12mm][r]{{\large\bfseries 603}}\par\medskip
\noindent Zwischenzeiten anzuwenden gestatten kann. Diese Methode wird daher im Allgemeinen nur wenig zuverlässige Resultate geben können, wo die vollständige Benutzung dreier Beobachtungen schon zu einer sehr genäherten Bestimmung führen kann.

Endlich müssen wir noch bemerken, dass, wenn man einmal blos von jenem Princip der Proportionalität der Segmente zu den Würfeln der Zwischenzeiten ausgehen will, man denselben Erfolg einer blos linearischen Bestimmung der Bahn aus vier Beobachtungen auf eine einfachere Art haben kann. Jenes Princip gibt nämlich aus drei Beobachtungen mit leichter Mühe eine gleichfalls linearische Gleichung zwischen zwei Abständen von der Erde, und zwischen denselben Abständen findet man auf dieselbe Weise eine zweite ähnliche Gleichung, indem man die zugehörigen beiden Beobachtungen mit einer vierten Beobachtung verbindet: die Elimination gibt dann diese Abstände selbst, eben so genau wie die Werthe, welche dieselben bei der Anwendung von \textsc{Mossotti}'s Methode erhalten, oder vielmehr eigentlich dieselben Werthe. Sobald diese Abstände bekannt sind, hat die Bestimmung der ganzen Bahn bekanntlich keine Schwierigkeit. Die weitere Entwickelung dieses Gegenstandes, wozu natürlich hier nicht der Ort ist, müssen wir auf eine andere Gelegenheit versparen. Nur das Eine müssen wir noch bemerken, dass der im vorliegenden Jahrgange der Ephemeriden abgedruckte 80 Seiten starke Aufsatz nur das Theoretische von \textsc{Mossotti}'s Methode enthält, und also eine versprochene Anwendung auf den \textsc{Halley}'schen Cometen wahrscheinlich im nächsten Jahrgange nachfolgen wird. --- Den Schluss des vorliegenden Jahrganges macht ein kleiner Artikel von \textsc{Carlini}, worin einige Fehler in \textsc{Delambre}'s Tafeln für die Jupiterssatelliten berichtigt werden.

\par\bigskip
\hypertarget{native-608-lower}{}
\begin{center}
\parbox{.83\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 45. Seite 441..443. 1818 März 19.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Tables écliptiques des satellites de jupiter, d'après la théorie de M. le marquis de \textup{\textsc{Laplace}}, et la totalité des observations faites depuis \textup{1662} jusqu'à l'an \textup{1802}; par M. \textup{\textsc{Delambre}}, chevalier de St. Michel etc.} Paris 1817. Bei der Wittwe Courcier. Die Einleitung 58 Seiten, die Tafeln 32 halbe Bogen. 4.

Die vor beinahe 30 Jahren vom Hrn. \textsc{Delambre} nach \textsc{Laplace}'s Theorie berechneten, und in der dritten Ausgabe von \textsc{Lalande}'s Astronomie abgedruckten Tafeln für die Verfinsterungen der Jupiterstrabanten, sind bekanntlich von den Astronomen mit verdientem Beifall aufgenommen und in allgemeinen Gebrauch gekommen. Jener arbeitsame und unverdrossene Rechner hat seitdem die vervielfältigten Beobachtungen und die noch grössere Vervollkommnung der Theorie benutzt, um die Grundlagen seiner Tafeln von neuem zu verbessern, und so sind die vorliegenden neuen Tafeln entstanden, welche bereits vor mehrern Jahren gedruckt, aber erst jetzt ausgegeben sind. Der grosse Geometer, unter dessen Leitung diese mühsame Arbeit ausgeführt ist, hat ihr bereits das ehrenvolle Zeugniss gegeben: `\textsc{Delambre} a exécuté ce travail important avec le plus grand succès; et ses tables qui réprésentent les observations avec l'exactitude des observations mêmes offrent au navigateur un moyen sûr et facile pour avoir sur le champ, par les eclipses des satellites, et surtout par celles du premier, la longitude des lieux où il atterre.' Die Einrichtung der Tafeln ist wenig von der der frühern verschieden, und die Einleitung gibt eine sehr ausführliche Anleitung zum Gebrauche derselben. Gewünscht hätten wir nur, dass der Verf. von den Resultaten seiner Verbesserungsarbeit mehr Detail mitgetheilt hätte, so dass man in den Stand gesetzt wäre, die Veränderungen, welche die einzelnen constanten durch die Beobachtungen auszumittelnden Grundlagen (deren Anzahl, die Geschwindigkeit des Lichts mitgezählt, sich be-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{609}%
\makebox[12mm][l]{{\large\bfseries 604}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent kanntlich auf zwei und dreissig beläuft) erlitten haben, klar und leicht zu übersehen, und den Grad
der ihnen beizulegenden Genauigkeit zu beurtheilen. Aus einer Stelle der Einleitung lässt sich schliessen,
dass diese Veränderungen alle sehr gering gewesen sind. Er erklärt, dass obgleich die Fehler der neuen
Tafeln im Allgemeinen geringer sind, als die der frühern `ce que nous avons gagné ne vaut peut-être
pas le travail qu'il a couté', ganz im Geiste der Ansicht, den Werth einer solchen Arbeit nur nach
dem practischen Nutzen für die geographischen Längenbestimmungen zu würdigen. Nur von dem Coëfficienten
der Lichtgleichung, welchen Hr. \textsc{Delambre} zu $493^{\prime\prime}2$ annimmt, bemerkt er, dass diese Bestimmung
sich auf mehr als 1000 Beobachtungen des ersten Trabanten gründe, und dass die nicht merklich
davon verschiedene frühere Bestimmung auf 500 Beobachtungen beruhet habe. Es ist doch sehr merkwürdig,
dass dieser Coëfficient die Aberrationsconstante $20^{\prime\prime}25$ gibt, während dieselbe aus den Rectascensionen
des Polarsterns bestimmt, etwas grösser ausfällt; es möchte indessen zu voreilig sein, hieraus
schon auf eine Verschiedenheit der Geschwindigkeit des Fixsternlichts und des Trabantenlichts, oder
auf eine verschiedene Geschwindigkeit des Lichts am Umfang der Erdbahn von der näher nach der
Sonne schliessen zu wollen. Doch verdient dieser Umstand gewiss fortgesetzte Aufmerksamkeit.

\par\bigskip
\hypertarget{native-609-lower}{}
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 70. Seite 692..694. 1818 Mai 2.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Nova Acta regiae societatis scientiarum Upsaliensis.} Vol. VII. Upsala. 394 Seiten in Quart.

Den Anfang dieser Sammlung macht eine von dem verstorbenen Prof. \textsc{Erich Prosperin} nachgelassene Abhandlung über die Bahnen, welche die Nebenplaneten um die Sonne beschreiben würden,
wenn ihre Hauptplaneten plötzlich vernichtet würden, oder auf jene zu wirken aufhörten. Den Umständen nach können diese Bahnen Ellipsen, Parabeln oder Hyperbeln werden, rechtläufig oder rückläufig. Die Gattung des Kegelschnitts wird theils durch die Entfernung des Nebenplaneten von seinem
Hauptplaneten, theils durch den Platz bedingt, wo eben jener bei der vorausgesetzten Vernichtung des
Hauptplaneten sich in seiner Bahn befindet. Wenn man, mit dem Verf., die Ellipticität der Bahn des
Hauptplaneten um die Sonne und die der ursprünglichen Bahn des Nebenplaneten um seinen Hauptplaneten vernachlässigt, und das Product der Entfernung des Hauptplaneten von der Sonne in die Masse
von jenem (die der Sonne zur Einheit genommen) $= d$ setzt, die Entfernung des Nebenplaneten vom
Hauptplaneten hingegen $= D$, so wird die neue Bahn des Nebenplaneten um die Sonne, nach der Vernichtung des Hauptplaneten, immer eine Ellipse sein, wenn $D$ grösser ist als $(3+\BareRoot{8})d$; sie wird immer eine Hyperbel werden, wenn $D$ kleiner ist als $(3-\BareRoot{8})d$; zwischen beiden Grenzen kann sie Ellipse, Parabel oder Hyperbel werden. Ist $D$ grösser als $d$, so kann die neue Bahn nicht rückläufig
werden; ist $D$ grösser als $d\BareRoot{\tfrac{1}{2}}$, so kann sie wenigstens keine rückläufige Hyperbel werden; endlich ist
$D$ kleiner als $d\BareRoot{\tfrac{1}{8}}$, 
so kann sie keine rechtläufige Ellipse bleiben. Bei diesen Sätzen ist vorausgesetzt,
dass die Masse des Hauptplaneten gegen die der Sonne sehr klein ist, und dass die ursprüngliche Bewegung des Nebenplaneten in der Ebene des Hauptplaneten geschieht; ohne diese Voraussetzungen bedürfen jene einiger Modificationen. Hr. \textsc{Prosperin} hat alle einzelnen Nebenplaneten unsers Sonnensystems besonders betrachtet und sich die Mühe gegeben, sehr ausgedehnte Tabellen dafür zu berechnen.
Die Bahn unsers Mondes würde, wo auch immer er die Erde plötzlich verlöre, eine rechtläufige Ellipse
bleiben; die Jupiters-, Saturns- und Uranustrabanten hingegen könnten den Umständen nach auch parabolische oder hyperbolische Bahnen erhalten. Offenbar lassen sich diese Sätze nun auch umkehren;\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{610}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 605}}\par\medskip
\noindent ein in einer parabolischen oder hyperbolischen Bahn in die Nähe des Jupiter, Saturn oder Uranus gelangender Weltkörper, würde um den Planeten eine kreisförmige Bahn antreten, wenn die Einwirkung des Planeten erst nach schon geschehener Annäherung \emph{mit einem Male} anfinge. Da dies aber nicht der Fall der Natur ist, so bleibt die ganze Untersuchung eigentlich nichts, als ein mathematisches Spielwerk. Jenen Umstand hat der Verf. zwar nicht ganz übersehen, aber nicht genug beherzigt, denn es ist gerade eben so \emph{unmöglich}, dass durch die blossen Anziehungskräfte ein zufällig in die Nähe eines Hauptplaneten kommender Comet zu einem Trabanten desselben werden könne, als dass ein schon vorhandener Nebenplanet seinen Hauptplaneten verlasse, um in einer parabolischen oder hyperbolischen Bahn davon zu gehen.

\par\bigskip
\hypertarget{native-610-lower}{}
\begin{center}
\parbox{.78\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Göttingische gelehrte Anzeigen. Stück 81 u. 82. Seite 801..810. 1818 Mai 21.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\emph{Astronomisches Jahrbuch für das Jahr {\upshape 1820}, nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten. Mit Genehmhaltung der k. Acad. d. W. berechnet und herausgegeben von} Dr. I. E. \textsc{Bode}, königl. Astronom u. s. w. Berlin. Bei dem Verfasser, und in Comm. bei F. Dümmler. 256 Seiten in Octav, nebst einer Kupfertafel.

Das Jahr 1820 zeichnet sich durch mehrere merkwürdige astronomische Erscheinungen aus. Ausser der grossen Sonnenfinsterniss vom 7. September, welche auch in unserer Gegend ringförmig sein wird, kommen auch mehrere Planetenbedeckungen vom Monde vor, unter denen eine des Mars am 28. Januar, und zwei des Jupiter am 4. Juni und 18. October in Berlin sichtbar sein werden. --- Den Anfang der Zusätze machen die astronomischen Beobachtungen auf der Berliner Sternwarte im Jahre 1816, wovon wir die Beobachtung der Sonnenfinsterniss vom 19. November, und die der Mondfinsterniss vom 4. December auszeichnen. --- Beobachtungen in Halberstadt vom Hauptmann von \textsc{Wahl}. Die Breite von Halberstadt (Moritzplan), wurde durch Sonnenbeobachtungen mit einem 18zolligen \textsc{Troughton}'schen Spiegelkreise gefunden $51^{\circ}\,54^{\prime}\,5^{\prime\prime}9$. Die Länge berechnet Hr. \textsc{von Wahl} aus einer Sonnenfinsterniss und einer Bedeckung des Aldebaran $1^{\prime}\,17^{\prime\prime}6$ in Zeit östlich von der Seeberger Sternwarte; die hier nach Herrn \textsc{von Wahl}'s Rechnung bestimmten Conjunctionszeiten für mehrere verglichene Oerter weichen einige Secunden von den Resultaten anderer Berechner ab. --- Sichtbare Lichtveränderungen Algols in den Jahren 1817---1819 berechnet vom Prof. \textsc{Wurm}. --- Astronomische Anzeigen und Beobachtungen des Gegenscheins des Jupiter 1816 vom Astronomen \textsc{Derflinger} zu Kremsmünster. --- Astronomische Bemerkungen und Berechnung des Gegenscheins der Vesta 1815 und der Sonnenfinsterniss von 1820, vom Doctor \textsc{Gerling} in Cassel. Dieser Artikel enthält auch eine Berichtigung eines im Jahrbuch für 1819 vorkommenden übereilten Urtheils über die atmosphärische Refraction. --- Ueber das \textsc{Kepler}'sche Problem vom Staatsrath und Ritter \textsc{von Schubert}. Dieser Aufsatz ist gewissermassen eine ausführliche Entwicklung der \textsc{Laplace}'schen Auflösung der Aufgabe, durch eine nach den Sinussen der Vielfachen der mittlern Anomalie fortschreitende unendliche Reihe, deren Coëfficienten selbst wieder in der Form unendlicher nach den Potenzen der Excentricität fortlaufender Reihen erscheinen; in einem weiterhin folgenden Nachtrage hat der Verf. die allerdings sehr mühsame Entwicklung bis zur 13ten Potenz der Excentricität getrieben. In so fern diese Entwicklung in mathematischer Rücksicht interessant ist, muss man dem Verf. dafür Dank wissen, wenn man gleich über den astronomischen Werth der Auflösung durch eine solche unendliche Reihe, verglichen mit sogenannten indirecten Auflösungen, ganz anders urtheilt als jener, und gerade dasjenige, was er zur Empfehlung der erstern auf Kosten der andern geltend ma-\par
\GaussVIGathering{127}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{611}%
\makebox[12mm][l]{{\large\bfseries 606}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent chen will, nur im umgekehrten Sinn anwendbar findet. Denn gerade bei dem Gebrauch der Reihe kann man die Genauigkeit nicht weiter treiben, als man die Werthe der numerischen Coëfficienten entwickelt hat, während die Genauigkeit der sogenannten indirecten Methode lediglich durch die Genauigkeit der gebrauchten Sinustafeln bedingt wird. Dass letztere, wenn sie zweckmässig eingerichtet sind, bei etwas beträchtlichen Excentricitäten, ohne Vergleich bequemer sind, ist ohnehin bekannt genug. --- Astronomische Beobachtungen auf der Sternwarte zu Wien 1816 von \textsc{Triesnecker} und \textsc{Bürg}; Beobachtungen von Jupiterstrabanten-Verfinsterungen, Sternbedeckungen und einigen Planetenoppositionen, der Mondfinsterniss vom 9. Juni und der Sonnenfinsterniss vom 18. November. --- Ueber die Verbesserung des Mittagsfernrohrs vom Prof. \textsc{Littrow}. Dieser Aufsatz beschäftigt sich mit der Aufgabe, die Lage des Mittagsfernrohrs aus beobachteten Durchgängen zu bestimmen, wenn die Fehler eine endliche Grösse haben. Eigentlich hat diese Aufgabe mehr ein mathematisches, als ein astronomisches Interesse, da in der Ausübung nur solche Fehler vorkommen, die als unendlich klein zu betrachten sind. Ueberdies ist die Anwendung dieser Methode von der Kenntniss der wahren Culminationszeiten abhängig, die man nur mit Hülfe eines andern Instruments erhalten kann; zu einer selbstständigen Berichtigung des Mittagsfernrohrs dürfte man nur die Unterschiede der wahren Culminationszeiten als bekannt ansehen, und muss dann die Axe des Instruments als berichtigt, oder die Neigung als gegeben voraussetzen. Freilich ist auch dies Verfahren nur für untergeordnete Mittagsfernröhre passend, und zur Berichtigung eines Instruments vom ersten Range eine von der Kenntniss der Rectascensionen abhängige Berichtigung unzulässig. --- Aus einem Schreiben desselben Astronomen wird ein Auszug einer zur Bestimmung der die Bewegung der Erde störenden Planetenmassen abzweckenden Untersuchung gegeben, über welche wir, da sie in der Zeitschrift für Astronomie ausführlich abgedruckt ist, uns einige Bemerkungen erlauben. Die Vergleichung mit letzterer zeigt, dass in vorliegendem Auszuge ein Druckfehler die Unsicherheit (richtiger den wahrscheinlichen Fehler) der Venusmasse zehnfach zu gross gemacht hat. Der Verf. hat 189 Greenwicher Sonnenbeobachtungen mit den \textsc{von Zach}'schen Sonnentafeln verglichen und durch gruppenweise Zusammenfassung, 43 Bedingungsgleichungen entwickelt, die 11 unbekannte Grössen enthalten Er schränkt sich jedoch darauf ein, nur von einer derselben, nemlich von den Verbesserungen der Epoche, der Venusmasse, der Marsmasse und der Mondsmasse die Werthe nach der Methode der kleinsten Quadrate zu bestimmen. Wir sehen jedoch den Grund nicht recht ein, warum eben die Epoche von den elliptischen Elementen allein, vorzugsweise vor der Länge des Perigäum und der Excentricität berücksichtigt ist. Auch bedürfte wohl der Ausdruck, dass die Epoche nicht leicht mit einiger Schärfe anzugeben sei, einer Berichtigung. Ferner ist das Urtheil (Zeitschrift S. 285), dass die Nutation aus Sonnenbeobachtungen mit mehr Sicherheit als die Venusmasse zu bestimmen sei, unhaltbar, wenigstens wenn von Sonnenlängen die Rede ist, die durch beobachtete Rectascensionen bestimmt sind, denn das unmittelbar Beobachtete besteht aus Rectascensionsunterschieden der Sonne und der Fundamentalfixsterne, welche Unterschiede nur schwach von der Nutation afficirt werden; die Sonnenlängen selbst involviren schon schon die bei den Fixsternen berechnete Nutation, und man wird daher immer nur fast genau dieselbe Nutation wieder finden müssen, die man bei der Rechnung zum Grunde gelegt hatte. Was nun endlich die Resultate selbst betrifft, die Hr. \textsc{Littrow} für die erwähnten vier Grössen selbst herausgebracht hat, so ist eine Wiederholung der Rechnung deswegen sehr zu wünschen, weil in derselben mehrere Fehler sichtbar sind, von denen sich nicht wohl entscheiden lässt, ob es Druckfehler, Schreibfehler oder Rechnungsfehler sind. Die Natur der Methode der kleinsten Quadrate bringt es mit sich, dass die Coëfficienten von $\mu^{\prime\prime\prime}$ in der ersten und von $\mu$ in der dritten Gleichung S. 292 gleich sein müssen, da sie hier ganz verschieden sind; auch die Coëfficienten von $\mu^{\prime\prime\prime}$ in der zweiten und von $\mu^{\prime}$ in der dritten Gleichung sollen ganz dieselben sein. Die Summen der Quadrate der Fehler, vor Anbringung\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{612}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 607}}\par\medskip
\noindent der gefundenen Verbesserung fand Hr. \textsc{Littrow} 973, nach derselben 727; es scheint uns aber, dass diese Verminderung beträchtlich stärker hätte ausfallen müssen. Dass es zweckmässiger sei, die Fehler mit ihren Zeichen selbst, als deren Quadrate zu addiren, ist nicht anzunehmen; denn dass jene Summe verschwindet, beweist \emph{blos} für die Wirksamkeit der Verbesserung der Epoche, und gar nichts für die andern Verbesserungen. Wir wünschen, dass der Verf. diese Bemerkungen, als ein Zeichen der Aufmerksamkeit, womit wir seiner schätzbaren Untersuchung gefolgt sind, ansehen, und diese, seinem Versprechen zufolge, bald nach einem grössern Maassstabe ausführen möge. --- Astronomische Beobachtungen vom Jahr 1816 auf der Prager und auf der Wilnaer Sternwarte; unter jenen befindet sich die vollständige Beobachtung der Sonnenfinsterniss vom 18. November, und die Opposition der Ceres, unter diesen die Opposition der Pallas. --- Vorzüglich schätzbar sind die Beobachtungen vom Prof. \textsc{Bessel} auf der Königsberger Sternwarte, die sechs Planetenoppositionen, fünf Sternbedeckungen, die Mondfinsterniss vom 4. Dec. 1816, die Zenithdistanzen der Sonne in beiden Solstitien, und die gerade Aufsteigung des Polarsterns befassen. --- Bemerkungen bei Gelegenheit der grossen Sonnenfinsterniss am 19. Nov. 1816. Da eine grosse Sonnenfinsterniss eine von den seltenen Gelegenheiten ist, wo der Zustand der Witterung von einer grossen Anzahl von Oertern zur öffentlichen Kenntniss kommt, so hatte der Herausgeber den glücklichen Gedanken, alle die Oerter zusammenzustellen, wo ein heiterer Himmel die vollständige Beobachtung erlaubte, ferner die, wo abwechselndes Wetter nur unterbrochen etwas von der Finsterniss zu bemerken möglich machte, und endlich die, wo ganz trüber Himmel gar nichts davon zu Gesicht kommen liess. Der Erfolg zeigt, dass alle diese Oerter ohne Zusammenhang und Regelmässigkeit bunt durch einander liegen, und ist daher sehr geeignet, den Glauben an specielle Wetterprophezeiungen etwas niederzuschlagen. Noch fügt der Verf. einige Bemerkungen über die Erfahrung bei, dass gewöhnlich bei totalen Finsternissen die Dunkelheit nicht so gross ist, wie man erwartet; was er aber als Versuch einer Erklärung des um den Mond bei totalen Finsternissen zuweilen bemerkten Ringes anführt, ist uns nicht ganz klar geworden. --- Beobachtungen der Jupiterstrabantenverfinsterungen und Sternbedeckungen auf der Greenwicher Sternwarte von 1811---1814, und die eben daselbst angestellten Beobachtungen des grossen Cometen von 1811. --- Neue Elemente der Vestabahn vom Prof. \textsc{Gerling}. --- Astronomische Beobachtungen auf der Göttinger Sternwarte vom Prof. \textsc{Gauss}; Mondfinsterniss vom 4. Decemb. 1816, Polhöhe der neuen Sternwarte aus 158 Beobachtungen des Nordsterns, und Beobachtungen des Sommersolstitium von 1817. Bei diesen Beobachtungen ergab sich dasselbe Resultat, welches seit mehreren Jahren die Astronomen in Verlegenheit gesetzt hat, dass nemlich die Polhöhe aus Circumpolarsternen um mehrere Secunden grösser ausfällt, als aus Sonnenbeobachtungen, obgleich die erwähnten Beobachtungen ohne das am Objectiv sonst angesteckte und von einigen als mögliche Ursache jenes Unterschiedes in Verdacht gezogene Gegengewicht angestellt waren. Seitdem diese Beobachtungen, welche die Unzulässigkeit dieser Vermuthung beweisen, durch die Zeitschrift für Astronomie bekannt gemacht sind, hat Hr. Prof. \textsc{Bohnenberger} eine neue Hypothese zur Erklärung des räthselhaften Phänomens aufgestellt, auf deren Veranlassung an dem \textsc{Reichenbach}'schen Kreise, mit welchem obige Beobachtungen angestellt sind, eine Abänderung angebracht ist, deren Wirkung bei den Beobachtungen des letzten Wintersolstitium der Richtigkeit der \textsc{Bohnenberger}'schen Hypothese günstig zu sein scheint; ob aber diese hinlänglich ist, das Phänomen \emph{ganz} zu erklären, oder ob nicht vielmehr eine Conspiration \emph{mehrerer} Ursachen angenommen werden müsse, wird an einem andern Ort in Untersuchung gezogen werden. --- Beobachtung der Sonnenfinsterniss vom 19. Nov. 1816 zu Glatz vom General \textsc{von Lindener}. --- Nachrichten über des verstorbenen \textsc{Triesnecker}'s Lebensumstände vom Prof. \textsc{Bürg}. --- Bestimmungen für den Polarstern vom Baron \textsc{von Lindenau}. Die sehr verdienstliche Discussion von achthundert Beobachtungen des Polarsterns hat mehrere interessante Resultate gegeben; eine neue Bestimmung der Ab-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{613}%
\makebox[12mm][l]{{\large\bfseries 608}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent errationsconstante zu $20^{\prime\prime}44861$ (wahrscheinlicher Fehler nach der \textsc{Gauss-Laplace}'schen Wahrscheinlichkeitstheorie $\pm0^{\prime\prime}032$), der Nutationsconstante zu $8^{\prime\prime}97707$ (wahrscheinlicher Fehler $\pm0^{\prime\prime}04421$), und der Parallaxe des Polarsterns zu $0^{\prime\prime}14444$ (wahrscheinlicher Fehler $\pm0^{\prime\prime}05568$). Aus der Nutationsconstante verbunden mit der Präcessionsconstante hat Hr. \textsc{von Lindenau} vermittelst einiger Formeln der Mécanique Céleste und einer ihm von \textsc{Gauss} mitgetheilten Bedingungsgleichung, auch noch die Abplattung der Erde und die Mondsmasse abzuleiten versucht, und für erstere nahe $\tfrac{1}{316}$ gefunden; allein es haben sich in die angewandten Formeln und in die Rechnung mehrere Fehler eingeschlichen, deren Berichtigung durch Hrn \textsc{von Lindenau} selbst an einem schicklichen Orte zu erwarten ist. Es ist ein blosser Zufall, dass obiges Resultat der Wahrheit so nahe kommt; wenn alle Fehler gehörig verbessert werden, ergibt sich die Abplattung etwa zu $\tfrac{1}{203}$, wobei jedoch bemerkt werden muss, dass die von \textsc{Gauss} gegebene Bedingungsgleichung (aus der, so wie sie hier abgedruckt ist, der Coëfficient $\tfrac{3}{5}$ weggelassen werden muss) in so fern hypothetisch ist, als dabei die Aehnlichkeit der Lagen von gleicher Dichtigkeit im Erdsphäroid vorausgesetzt ist. --- Beobachtete Oppositionen vom Jupiter und Uranus 1817 auf der Seeberger Sternwarte vom Adjunct \textsc{Enke}; letztere ist besonders deswegen wichtig, weil Uranus noch nie so nahe bei seinem Knoten beobachtet worden ist. --- Ueber die Verbesserung einer schon beiläufig bekannten Cometenbahn, vom Dr. \textsc{Olbers}. Es wird hier ein unpassendes Urtheil, welches ein Astronom über die von \textsc{Olbers} zu dem angegebenen Zweck vorgeschlagene Methode gefällt hatte, berichtigt, und zugleich gezeigt, wie diese Methode durch Hinzufügung einer vierten Hypothese, zur Bestimmung der elliptischen Bahn eingerichtet werden könne, ein brauchbares Verfahren, welches neben andern empfohlen zu werden verdient. Der Verf. bemerkt übrigens mit Recht, dass es eine nicht zu billigende Verschwendung von Kraft und Zeit sein würde, wenn man bei \emph{allen} Cometen die Bahn elliptisch zu berechnen unternehmen wollte. Dies Urtheil darf jedoch niemanden, der die Kräfte dazu hat, abschrecken, die Bahn eines Cometen, dessen beobachtete Bewegung entschieden von der Parabel abweicht, mit aller Sorgfalt zu bestimmen; auch wird der hochverdiente Verf. es gewiss nicht missbilligen, wenn angehende Astronomen, ihre Kräfte zu einem Geschäfte, welches doch nicht Jedermanns Sache ist, zu üben, sich etwa auch an einem Cometen versuchen, bei dem der Erfolg am Ende nur eine in ziemlich schwankende Grenzen eingeschlossene Abweichung von der Parabel zeigt. --- Neue Berechnung der Säcularänderungen der Elemente der Erdbahn, vom Prof. \textsc{Nicolai}. Diese sehr verdienstliche Arbeit wurde durch die Vermuthung veranlasst, dass der Unterschied zwischen der Bestimmung der Venusmasse, welche Hr. \textsc{von Lindenau} durch die Mercurstheorie gefunden hat, und derjenigen, welche aus der Abnahme der Schiefe der Ekliptik nach \textsc{Laplace}'s Theorie gefolgert ist, in dem Umstande seinen Grund haben könnte, dass letzter blos eine genäherte Bestimmung der Säcularänderungen gibt. Der Verf. hat daher die Säcularänderungen sämmtlicher Elemente der Erdbahn nach der neuen (noch nicht öffentlich bekannt gemachten) \textsc{Gauss}'schen Methode, die vollkommen streng ist, mit grösster Sorgfalt neu berechnet; der Erfolg hat indessen jene Vermuthung nicht bestätigt, da die neuen Resultate von den ältern doch nicht bedeutend verschieden ausgefallen sind. --- Von demselben Astronomen Beobachtung der Oppositionen der Vesta, Pallas, des Jupiter und des Uranus 1817 auf der Mannheimer Sternwarte. --- Geometrischer Lauf 1817---1818 der Vesta berechnet vom Prof. \textsc{Gerling} in Marburg, und der Pallas vom Dr. \textsc{Tittel} in Göttingen. --- Auszug aus einem Schreiben des Dr. \textsc{Struve} in Dorpat gibt unter andern Nachricht von einer vorzunehmenden trigonometrischen Vermessung Lieflands. --- Preisverzeichniss astronomischer Instrumente im Institut des Hrn. \textsc{von Utzschneider} in Benediktbeuern. --- Die vermischten astronomischen Beobachtungen, Bemerkungen und Nachrichten, welche diesen Jahrgang beschliessen, enthalten auch noch mehrere astronomische und geographische Bestimmungen, die wir des beschränkten Raumes wegen hier nicht einzeln namhaft machen können.

\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{614}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{CONNAISSANCE DES TEMS.}}%
\makebox[10mm][r]{\textbf{609}}\par\nobreak\medskip
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 40. 41. Seite 402..408. 1819 März 11.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\noindent\emph{Connaissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an {\upshape 1820}, publiée par le bureau des longitudes.} Paris 1818. Bei Witwe Courcier. 446 Seiten. gr.~8.

In der Einrichtung des Kalenders finden wir bei diesem Jahrgange nur die Eine Abänderung, dass die Heiligen-Namen, welche sonderbar genug, seit ein paar Jahren zwischen die astronomischen Rubriken gesetzt waren, wieder weggeblieben sind; den dadurch gewonnenen Platz hat man dazu verwandt, beim Abstande des Widderpunktes von der Sonne und bei der Declination der Sonne eine Differenzcolumne beizufügen, statt deren wohl etwas Brauchbareres hätte gewählt werden können. Bei der Tafel für die geographische Lage der vornehmsten Punkte der Erde wird versichert, dass sie von neuem nachgesehen sei, und dass man diese neueste Ausgabe als die genaueste und zuverlässigste anzusehen habe. Allein diese Versicherung ist ein stehender Artikel, und es bedarf bei diesem Bande wie bei seinen Vorgängern, eben keines langen Suchens, um sich zu überzeugen, dass dies Verzeichniss mit vieler Nachlässigkeit redigirt wird. So finden wir z.\,B. die Polhöhen von Ofen um $32^{\prime\prime}$, die von Göttingen um $24^{\prime} 26^{\prime\prime}$ zu gross, die von Königsberg um $38^{\prime\prime}$ zu klein, die von Mannheim um $5^{\prime\prime}$ zu gross: bei dem ersten und dritten dieser Oerter mögen andere Punkte als die gegenwärtigen Sternwarten zu Grunde liegen; dies hätte aber wenigstens nicht sein sollen. Von den Zusätzen berühren wir hier nur die Originalaufsätze, indem wir die auch bei diesem Bande sehr zahlreichen weitläuftigen Auszüge aus andern Büchern und Abhandlungen mit Stillschweigen übergehen. Den Anfang machen die schätzbaren Tafeln der Vesta von \textsc{Daussy}, die sich auf die im Jahrgange 1818 abgedruckten Elemente und Störungsformeln gründen. Hierauf folgt eine lehrreiche Abhandlung über den Apparat zur Bestimmung der Länge des Secundenpendels, von \textsc{Laplace}, worin besonders der Einfluss des Umstandes untersucht wird, dass die Schneide, auf der das Pendel schwingt, nicht in aller Schärfe eine mathematische Linie, sondern ein Stück einer kleinen Cylinderfläche ist. Die vortrefflichen \textsc{Borda}'schen Versuche über diesen Gegenstand verdienten diese subtile Berücksichtigung. --- Ueber die Bestimmung des Perpendikels auf den Erdmeridian, und über verschiedene andre sich darauf beziehende Aufgaben von \textsc{Puissant}. Nach unserm Dafürhalten ist die ganze bisherige Behandlungsart dieser Gegenstände noch nicht die rechte; und erst, wenn man dieselben aus neuen Gesichtspunkten betrachten wird (was hier nicht geschehen ist), darf man hoffen, Vollständigkeit und Schärfe mit Einfachheit und Geschmeidigkeit in den Rechnungsoperationen zu vereinigen. Es scheint um so wünschenswerther, dass die Geometer hierauf ihre Aufmerksamkeit richten, da gegenwärtig von mehrern Regierungen grosse Messungen veranstaltet werden, die, mit den besten Hülfsmitteln ausgeführt, neue und wichtige Aufschlüsse über die Gestalt der Erde hoffen lassen. Nach einer von Hrn. \textsc{Puissant} hier gegebenen Nachricht hat auch das Französische Gouvernement eine neue Triangulirung beschlossen, die an die Mittagslinie von Dünkirchen und an das Perpendikel von Brest nach Strassburg geknüpft und über das ganze Königreich ausgedehnt werden soll. --- Ueber die elliptische Bahn des Cometen von 1783 und ihre Aehnlichkeit mit der Bahn des Cometen von 1793, von \textsc{Burckhardt}. Die geringe Uebereinstimmung der Beobachtungen des Cometen von 1783 mit den von verschiedenen Astronomen versuchten parabolischen Elementen veranlasste Hrn. \textsc{Burckhardt}, diese Bahn als elliptisch zu berechnen. Hr. \textsc{Burckhardt} brachte eine Ellipse mit einer Umlaufszeit von $5\tfrac{1}{2}$ Jahren heraus, welche die Beobachtungen bei weitem besser darstellt. Auch eine Ellipse von 10 Jahren gab noch eine ganz gute Uebereinstimmung. Da diese Elemente einige Aehnlichkeit mit denen des zweiten Cometen von 1793 haben, so schien es denkbar, dass beide Cometen identisch wären, wesshalb\par
\vfill
\noindent{\small VI.}\hfill{\small 128}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{615}
\noindent\makebox[10mm][l]{\textbf{610}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent Hr. \textsc{Burckhardt} auch die Beobachtungen des Cometen von 1793, welche bisher noch nicht gedruckt waren, einer neuen Berechnung unterwarf. Leider sind diese Beobachtungen wenig genau. Es ist nicht wol möglich, nach den hier gelieferten Resultaten ein bestimmtes Urtheil zu fällen, zumal da wahrscheinlich Druckfehler dabei eingeschlichen sind, deren Verbesserung sich nicht errathen lässt (die Länge des Knoten, welche \textsc{Saron} in einer parabolischen Bahn $83^{\circ}\,55^{\prime}$ gefunden hatte, wird von Hrn. \textsc{Burckhardt}, in der einen elliptischen Bahn gesetzt $359^{\prime}\,4^{\prime}\,48^{\prime\prime}$ (sic), und bei einer zweiten elliptischen Bahn ganz ausgelassen). Inzwischen verdient Hr. \textsc{Burckhardt} Dank, die Aufmerksamkeit der Astronomen auf diesen Cometen gelenkt und die \textsc{Messier}'schen Beobachtungen desselben hier zuerst bekannt gemacht zu haben. --- Auszug aus einem Schreiben des Hrn. \textsc{Schumacher} an Hrn. \textsc{Delambre}. Die Unterschiede zwischen \textsc{Tycho}'s und \textsc{Picard}'s Azimuthalbestimmungen auf der Insel Hueen werden hier aus einer Abhandlung \textsc{Augustin}'s befriedigend aufgeklärt. Von Helsingborg hatte \textsc{Picard} nicht den rechten Thurm, sondern einen erst nach \textsc{Tycho}'s Zeit erbauten beobachtet, und übrigens hatte \textsc{Tycho} anfangs, mit unvollkommnen Instrumenten, seine Mittagslinien um einen Viertelsgrad falsch gezogen, welchen Fehler er aber schon selbst einige Jahre später zufolge der Historia Coelestis bemerkt und berichtigt hatte. --- Ueber einen Aufsatz des Hrn. \textsc{Littrow} über die thermometrische Correction der Strahlenbrechung. Hr. \textsc{Delambre} rechtfertigt hier sehr weitläuftig seine eigne Tafel, die Hr. \textsc{Littrow} der Ungenauigkeit beschuldigt hatte. Allein obgleich diese Rechtfertigung 10 Seiten einnimmt, findet man doch nicht klar hervorgehoben, worin eigentlich Hrn. \textsc{Littrow}'s Versehen bestand. Es war dieses, dass Hr. \textsc{Littrow} durch Uebereilung vorausgesetzt hatte, wenn die Dichtigkeit der Luft, die beim Gefrierpunkt als Einheit angenommen für die Temperatur von $\alpha$ Grad über denselben durch die Formel 
\[
\frac{1}{1+0.0046875\,\alpha}
\]
 ausgedrückt wird, \emph{dieselbe} Formel gültig bleibe, wenn die Dichtigkeit für $8^{\circ}$ als Einheit betrachtet wird, und dann $\alpha$ den Thermometerstand über $8^{\circ}$ bedeutet, welches offenbar unrichtig ist. --- Ueber ein neues Mittel, die Dauer der Pendelschwingungen zu reguliren, von Hrn. \textsc{Prony}. Die Pendelstange ist etwas nach oben verlängert; an derselben ist eine sehr dünne kurze Querstange auf Reibung so befestigt, dass sie sich in einer auf jener senkrechten Ebene drehen lässt; an jedem Ende trägt diese Querstange ein Kügelchen von Platina. Offenbar wird das Moment der Trägheit dieses Pendels, in Beziehung auf die Schwingungsaxe, am kleinsten, wenn die Querstange mit dieser Axe parallel ist, am grössten hingegen, wenn beide einen rechten Winkel mit einander machen. Im ersten Fall werden daher die Schwingungen am schnellsten, im andern am langsamsten. Bei schicklich gewählten Dimensionen des Apparats ist hiedurch eine sehr feine Regulirung möglich, wobei ein nicht unwichtiger Vortheil der ist, dass man den Gang corrigiren kann, ohne die Uhr anzuhalten. --- Ueber mehrere unter den \textsc{Flamstead}'schen Sternen gefundene Beobachtungen des Planeten Uranus, von Hrn. \textsc{Burckhardt}. Ganz zufällig fand Hr. \textsc{Burckhardt} bei Gelegenheit anderer Nachsuchungen in \textsc{Flamstead}'s Historia Coelestis noch \emph{fünf} Uranusbeobachtungen (1712 März 22; 1715 Febr. 21. 22. 25 und April 18, alles nach altem Styl). Dieser Fund ist um so unerwarteter, da alle Astronomen diesen Gegenstand durch Hrn. \textsc{Bode}'s Nachforschung erschöpft glaubten, und um so schätzbarer, weil die Beobachtungen von 1715 eine sehr gute Bestimmung der Opposition liefern, während die isolirte Beobachtung von 1690 noch einer Ungewissheit ausgesetzt sein kann. \textsc{Flamstead} hat also unbewusster Weise den Planeten nicht weniger als sechsmal beobachtet, und die Entdeckung hätte ihm selbst gar nicht entgehen können, wenn er die Gewohnheit gehabt hätte, seine Beobachtungen immer gleich auf der Stelle wenn auch nur oberflächlich zu revidiren, und unter sich zu vergleichen. --- Ueber die kleinen Gleichungen in der Jupitersbewegung von \emph{ebendemselben}. Hr. \textsc{Burckhardt} gibt die numerischen Werthe mehrerer von \textsc{Laplace} übergangener Gleichungen der zwei-\par
\clearpage
\SourceLeaf{616}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{BODE. ASTRONOMISCHES JAHRBUCH.}}%
\makebox[10mm][r]{\textbf{611}}\par\nobreak\medskip
\noindent ten bis sechsten Ordnung, unter denen einige doch nicht ganz unerheblich sind. Da die ähnlichen in der Theorie der Saturnsbewegung übergangenen Gleichungen noch beträchtlich grösser sein müssen, so wäre es wohl möglich, dass dieser Umstand mit zu dem auffallenden Unterschiede beigetragen hat, der bekanntlich bei Bestimmung der Jupitersmasse aus der Saturns- und aus der Pallasbewegung sich ergeben hat. --- Von \emph{demselben}, Bemerkungen über verschiedene Fixsterne. --- Cometenbeobachtungen auf der Königl. Sternwarte in Paris von 1811---1815 (grösstentheils schon anderwärts gedruckt), nebst Elementen, die durch Hrn. \textsc{Nicollet} daraus abgeleitet sind. --- Anwendung der Wahrscheinlichkeitsrechnung auf die geodätischen Operationen von \textsc{Laplace}. Die Wahrscheinlichkeitsrechnung findet da ihre Anwendung, wo mehr als das unumgänglich nöthige beobachtet ist, wenn die Beobachtungen keine absolute Genauigkeit haben. Sie lehrt die vortheilhafteste Combination der Beobachtungen und die Bestimmung der relativen Zuverlässigkeit der Resultate. Hr. \textsc{Laplace} betrachtet hier den Fall, wo auf der Oberfläche einer Kugel zwei Punkte durch ein Netz von Dreiecken verbunden, in den Dreiecken alle Winkel beobachtet, und \emph{zwei} Grundlinien, eine zu Anfang, die andere beim Ende des Netzes gemessen sind. Die Winkelmessungen werden als mit Fehlern behaftet, die Grundlinie als fehlerfrei betrachtet, und gesucht werden die Länge des die zwei Punkte verbindenden Bogens, und die Winkel, welche er mit der ersten und letzten Dreiecksseite macht. Man sieht, dass diese Aufgabe nur sehr speciell, und die Anwendung der Wahrscheinlichkeitstheorie auf höhere Geodäsie dadurch keinesweges erschöpft ist.

\par\bigskip
\hypertarget{native-616-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 80. Seite $793\;\therefore\;800$. 1819 Mai 20.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Astronomisches Jahrbuch für das Jahr {\upshape 1821} nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, \emph{Königl. Astronom u. s. w.} Berlin 1818. Bei dem Verfasser und in Commission bei Ferd. Dümmler. 250 Seiten in Octav, nebst einer Kupfertafel.

Da die Einrichtung des astronomischen Kalenders unverändert geblieben ist, so haben wir nur von den begleitenden Aufsätzen Anzeige zu machen. Der erste vom Prof. \textsc{Degen} in Kopenhagen hat das \textsc{Kepler}'sche Problem zum Gegenstande und entwickelt die Coëfficienten der Reihe für die Mittelpunktsgleichung noch auf zwei Ordnungen weiter, als der im vorhergehenden Jahrgange enthaltene Aufsatz von \textsc{Schubert} über dieselbe Aufgabe. Wir beziehen uns dabei auf dasjenige, was wir bei Anzeige des letztern erinnert haben. --- Beobachtete Trabantenverfinsterungen, Sternbedeckungen und Planetenoppositionen vom Prof. \textsc{Bürg} auf der Wiener Sternwarte. --- Beobachtete Solstitien in den Jahren 1812---1817 auf der Turiner Sternwarte von \textsc{Plana}. Auch diese an einem \textsc{Reichenbach}'schen Multiplicationskreise mit stehender Säule, von 18 Zoll Durchmesser, angestellten Beobachtungen geben die Schiefe der Ekliptik aus den Wintersolstitien um 4 Secunden kleiner als aus den Sommersolstitien. Wenn der Herausgeber in einer Anmerkung sagt, dass dies so merkwürdige Phänomen bereits von Astronomen und Physikern in Untersuchung genommen und erklärt sei, und S. 197 noch bestimmter behauptet, dass dasselbe von \textsc{Bessel} \emph{durch eine verbesserte Refractionstafel} beseitigt sei, so beruhet dieses auf einem Irrthum, da jener Unterschied bei Anwendung der \textsc{Bessel}'schen Refractionstafel keinesweges gehoben wird, sondern eher noch etwas grösser ausfällt, als bei Anwendung anderer Refractionstafeln. --- Beobachtete Planetenoppositionen in Kremsmünster von \textsc{Derflinger}. --- Ueber verschiedene astronomische Gegen-\par
\clearpage
\SourceLeaf{617}
\noindent\makebox[10mm][l]{\textbf{612}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent stände von \textsc{Littrow}. Der Kürze wegen schränken wir uns hier auf einige Bemerkungen über die Resultate ein, die Hr. \textsc{Littrow} aus den Königsberger Beobachtungen gezogen hat. Es ist hier das schon früher in der Zeitschrift für Astronomie mitgetheilte Verzeichniss der von Hrn. \textsc{Littrow} aus den Königsberger Beobachtungen abgeleiteten Polardistanzen von 23 Fixsternen wieder abgedruckt. Bekanntlich sind diese Polardistanzen alle um mehrere Secunden grösser, als diejenigen, welche \textsc{Piazzi}, \textsc{Oriani} und \textsc{Pond} mit grosser Uebereinstimmung aus ihren Beobachtungen abgeleitet haben. Es steht zu hoffen, dass in Zukunft die Quelle dieses auffallenden Unterschiedes wird aufgefunden und für die praktische Astronomie lehrreich gemacht werden. Allein so sehr wir der ausgezeichneten Sorgfalt, womit der vortreffliche Königsberger Astronom die Theilungsfehler seines Kreises bestimmt hat, Gerechtigkeit widerfahren lassen, so scheint uns doch das Urtheil Hrn. \textsc{Littrow}'s, dass die Königsberger Beobachtungen vor allen andern von allen constanten Fehlern gänzlich frei zu sprechen sind, zu voreilig und gewagt. Hr. \textsc{Littrow} theilt hier ferner die von ihm aus den beiden ersten Jahrgängen der Königsberger Beobachtungen abgeleiteten Rectascensionsunterschiede der 36 \textsc{Maskelyne}'schen Fundamentalsterne mit, mit Beifügung der diesen Bestimmungen beizulegenden Gewichte und wahrscheinlichen Fehler. Hätten diese Bestimmungen wirklich eine solche Zuverlässigkeit, wie ihnen hier zugeschrieben wird, so ist kein Zweifel, dass sie alles, was wir in dieser Art bisher besassen, weit übertreffen würden. Allein eben diese unerhörte Genauigkeit, welche man sonst mit den bisherigen Hülfsmitteln nur durch Beobachtungen von einem Menschenalter würde erreichen können, und die angeblich aus zweijährigen Beobachtungen erreicht sein soll, macht eine schärfere Prüfung um so nothwendiger, da dieser Gegenstand für die praktische Astronomie von höchster Wichtigkeit ist. Das neueste Heft der Zeitschrift für Astronomie, worin Hr. \textsc{Littrow} sein Verfahren näher angegeben hat, gibt das Mittel zu dieser Prüfung. Wir sehen daraus, dass Hrn. \textsc{Littrow}'s Behandlung der Beobachtungen für sich schon dem Geiste der Methode der kleinsten Quadrate nicht gemäss, aber was noch viel wichtiger ist, dass seine Bestimmung des Gewichts der Resultate demselben in mehrern wesentlichen Stücken ganz entgegen und dadurch illusorisch ist. Hr. \textsc{Littrow} setzt (Zeitschrift für Astronomie 6. Band S. 23) das Gewicht der Bestimmung des Rectascensionsunterschiedes zweier Sterne, aus den Unterschieden derselben von einem dritten, wenn letztre Bestimmungen die Gewichte $p$ und $q$ haben, $=\dfrac{4pq}{p+q}$, welches falsch ist; die richtige Formel ist nur $\dfrac{pq}{p+q}$. Hierdurch allein schon würden die Gewichte seiner Endresultate fast auf ein Viertel ihres angeblichen Werths reducirt werden. Allein noch einflussreicher ist der von Hrn. \textsc{Littrow} übersehene Umstand, dass die Verbindung der partiellen Resultate zu einem Endresultate und die Bestimmung des Gewichts des letztern nur unter der Voraussetzung gültig sind, dass jene alle ganz unabhängig von einander sein müssen, was hier keinesweges statt findet. Hrn. \textsc{Littrow}'s grosse Zahlen werden hiedurch so sehr heruntergebracht, dass z.\,B. die Bestimmung des Rectascensionsunterschiedes von $\gamma$ im Pegasus und $\alpha$ im Schwane, welche angeblich das Gewicht von 1507 einzelnen Vergleichungen haben soll, schwerlich viel mehr als das Gewicht von 40 einzelnen Vergleichungen behalten möchte. Auch gegen einige andere Momente von Hrn. \textsc{Littrow}'s Rechnung liessen sich Erinnerungen machen, die wir hier aber der Kürze wegen übergehen müssen. --- Gegenschein der Pallas 1816, und andere astronomische Beobachtungen 1817 von \textsc{David} und \textsc{Bittner} auf der Prager Sternwarte. Wir setzen hier nur einige Bemerkungen her über die, an einem 12zolligen Multiplicationskreise von \textsc{Reichenbach} beobachteten, Zenithdistanzen der Sonne und von Fixsternen, dergleichen auch in mehrern der frühern Bände des Jahrbuchs mitgetheilt sind. Es wäre zu wünschen gewesen, dass diese Beobachtungen mehr in einer tabellarischen Form zusammengestellt wären, die die Uebersicht dessen, was sich daraus etwa schliessen lässt, erleichterte. Hr. \textsc{David} hat die Gewohnheit, die beobachtete Zenithdistanz mit derjenigen, die er mit der als bekannt angenommenen Polhöhe und mit der aus Sternverzeichnissen oder den Sonnentafeln ent-\par
\clearpage
\SourceLeaf{618}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{BODE. ASTRONOMISCHES JAHRBUCH.}}%
\makebox[10mm][r]{\textbf{613}}\par\nobreak\medskip
\noindent lehnten Declination des Gestirns berechnet, zu vergleichen, den Unterschied als die beobachtete Refraction, und die Abweichung dieser von der Tafelrefraction als eine Correction der letztern zu betrachten, ein Verfahren, das wir nicht billigen können. Die Polhöhe von Prag hat Hr. \textsc{David}, so viel wir wissen, nach der \textsc{Hell}'schen Methode bestimmt, durch Sterne, die in Norden und Süden in beinahe gleicher Höhe culminiren, und deren Declinationen er aus den Sternverzeichnissen entlehnt. Das Verfahren ist gut, aber blos für untergeordnete Sternwarten und Instrumente; wer eine so äusserst delicate Sache, wie die Verbesserung der Refractionstafeln, unternimmt, von dem fordert man, dass er seine Polhöhe zuvor selbständig und unabhängig von fremden Bestimmungen festsetze. Was Hr. \textsc{David} als Fehler der Refractionstafeln betrachtet, ist aus der Conspiration des Fehlers der Polhöhe, der Fehler der Declinationen, der Fehler des Instruments, der Fehler der Beobachtungen, Fehler der Aberrations- und übrigen Reductionen und vielleicht zu einem sehr kleinen Theile Fehler der Refractionstafeln entstanden. Diese Fehler von einander zu sondern, dazu reichen nicht einige wenige isolirte Beobachtungen hin; es wird dazu eine Jahrelang mit den besten Instrumenten planmässig ausgeführte und benutzte Reihe von Beobachtungen erfordert. Hr. \textsc{David} glaubt, wenn man auch die absolute Richtigkeit der Abstände selbst bezweifeln wolle, so zeige sich doch in den relativen Verhältnissen der beobachteten Zenithdistanzen der Einfluss der nach den Temperaturänderungen veränderlichen Refractionen. Allein auf diese Aenderungen wird ja schon bei Anwendung der Tafeln selbst Rücksicht genommen; es ist theoretisch bewiesen, dass, wie auch immer die Dichtigkeit der Luftschichten sich ändere, bei so mässigen Zenithdistanzen die Refraction blos von der Dichtigkeit der untersten Luftschicht abhängt, vorausgesetzt, dass alle Schichten horizontal sind. Dass diese Voraussetzung nicht immer strenge wahr ist, leidet zwar keinen Zweifel, allein der Erfolg \emph{davon} ist nicht eine den Temperaturänderungen folgende, sondern eine unregelmässige keinem Calcül zu unterwerfende Refraction, deren Nachtheile nur durch häufige Beobachtungen und durch Ausschliessung solcher, wo die Gestirne besonders unruhige Bilder gaben, zu heben ist. Wir erkennen daher in den erwähnten Unterschieden nur das Spiel der unvermeidlichen Irregularitäten der Beobachtungen. Noch ist uns aufgefallen, dass Hr. \textsc{David} die mit dem Crystallwürfel (Prisma) beobachteten Zenithdistanzen immer um $1^{\prime\prime}$ vermindert; wir können diese angebliche Correction nicht billigen, da wir in der Natur des Instruments keinen Grund finden, der zur Voraussetzung eines für alle Zenithdistanzen constanten Fehlers berechtigte. --- Noch von derselben Sternwarte Beobachtungen des Jupiter, Uranus, Saturn und der Ceres. --- Comet vom 1. Nov. 1817, welcher vom Dr. \textsc{Olbers} entdeckt, aber nur ein einzigesmal beobachtet wurde. --- Beobachtungen des (ersten) Cometen von 1818 vom Dr. \textsc{Olbers}. --- Ueber einige merkwürdige Stellen der Milchstrasse von Dr. \textsc{Herschel} (Auszug aus den Philosoph. Transact.). --- Beobachtungen von Planetenoppositionen u. s. w. in Wilna von \textsc{Sniadecki}. --- Beobachtungen und Bestimmungen der Bahn des ersten Cometen von 1818, von \textsc{Enke}. Merkwürdig ist an diesem Cometen seine Lichtschwäche, welche zunahm, als sein Licht (mochte man es als eignes oder erborgtes betrachten) nach der Rechnung noch hätte wachsen sollen; wahrscheinlich erlitt der Comet während der Dauer seiner Sichtbarkeit bedeutende innere Veränderungen. --- Beobachtete Trabantenverfinsterungen, Sternbedeckungen und Sonnenflecke im Jahre 1817, von \textsc{Hallashka} in Prag. --- Formeln zur Berechnung des Orts eines Gestirns, aus beobachteten Allignements mit vier Sternen von \textsc{Bessel}. Sie beruhen, dem Wesentlichen nach, auf der vorgängigen Bestimmung der Durchschnittspunkte der beiden grössten Kreise, in welchen die zwei bekannten Sternpaare liegen, mit dem Aequator (oder der Ekliptik), obwohl die zierliche Einkleidung der Auflösung rein analytisch ist. --- Von demselben Astronomen Beobachtungen von Planetenoppositionen, Sternbedeckungen, Solstitien und dem Polarstern im J. 1817. --- Auszug aus den astronomischen Beobachtungen auf der Berliner Sternwarte in demselben Jahre. --- Bestimmung der Polhöhe von Krakau. Mit\par
\vfill
\noindent{\small VI.}\hfill{\small 129}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{619}
\noindent\makebox[10mm][l]{\textbf{614}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent einem \textsc{Reichenbach}'schen multiplicirenden Theodolithen fand Hr. Kreiscommissarius \textsc{Lorenz} aus Beobachtungen des Nordsterns $50^{\circ}\,3^{\prime}\,57^{\prime\prime}7$, aus Sonnenbeobachtungen $50^{\circ}\,3^{\prime}\,50^{\prime\prime}$; mit dem Mittel stimmt sehr nahe Hrn. \textsc{Sniadecky}'s ältere Bestimmung überein, die später, und, wie aus den neuen Beobachtungen hervorzugehen scheint, mit Unrecht, durch \textsc{Littrow} um $17^{\prime\prime}$ vermindert war. --- Ueber die Genauigkeit der astronomischen Beobachtungen und Berechnungen. Dieser Aufsatz hat zum Zweck, anschaulich zu machen, wie sehr viel es heutzutage schwerer ist, in der Astronomie neue Fortschritte zu thun, als vormals, wo die Forderungen an den beobachtenden und rechnenden Astronomen so viel geringer waren. Man möchte, sagt der Verf., die Lage der ältern Astronomen beneiden. Sie konnten mit weit weniger Anstrengung den Himmelslauf beobachten und berechnen, da noch keine grosse oder die grösste Genauigkeit erwartet werden konnte, und wurden nichts destoweniger bei ihren Zeitgenossen und bei der Nachwelt berühmt u.\,s.\,w. So wahr das ist, wenn wir die Leistungen der ältern Astronomen aus \emph{unserm} Standpunkte betrachten, so darf man doch auch nicht aus der Acht lassen, wie unbehülflich und unvollkommen ihre Instrumente, wie beschwerlich ihre Beobachtungsmethoden, wie unausgebildet der Calcul war. Nimmt man darauf billige Rücksicht, so möchte wohl z.\,B. ein \textsc{Tycho} seine verdiente Celebrität als praktischer Astronom nicht wohlfeiler gehabt haben, als ein \textsc{Piazzi}. Ueber einzelne Aeusserungen dieses Aufsatzes, die heutige praktische Astronomie betreffend, liesse sich doch noch manches erinnern. Nachdem z.\,B. der Verf. berechnet hat, dass bei einem Kreise von 12 Zoll Halbmesser ein Strich, den hundertsten Theil einer Linie dick, schon über 14 Secunden deckt, fragt er: Sollte eine Menschenhand eine Duodecimallinie noch in 100 kenntliche Striche oder Punkte einzutheilen im Stande sein? Allein die wirkliche Eintheilung der Decimallinie durch 100 Striche wird ja nicht verlangt: dass aber die Eintheilung in diejenige Anzahl von Theilen, die zweckmässig ist, mit einer solchen Genauigkeit von den ersten Künstlern ausgeführt werden könne, dass die Fehler \emph{viel} weniger als den hundertsten Theil einer Linie erreichen, beweisen die Meisterwerke eines \textsc{Reichenbach}, \textsc{Repsold}, \textsc{Troughton} \emph{durch die That}. --- Neue Elemente der Junobahn, Beobachtungen dieses Planeten und der Sonne und andere astronomische Nachrichten von \textsc{Nicolai}; in den letztern wird des \textsc{Repsold}'schen Kreises auf der hiesigen Sternwarte erwähnt, wo aber der vielleicht durch einen Druckfehler zu 5 Fuss angegebene Durchmesser dieses Instruments auf $3\tfrac{1}{2}$ Pariser Fuss zu berichtigen ist. --- Beobachtung der Mondfinsterniss vom 20. April 1818 in Dresden. --- Gerade Aufsteigungen von 35 der vornehmsten Sterne für 1818, nach \textsc{Maskelyne}'s letzten Beobachtungen, aus dem Nautical Almanac für 1820. (Wir bemerken hiebei, dass im Jahrgange des Nautical Almanac für 1821 ein noch ausgedehnteres und auf \textsc{Pond}'s Beobachtungen mit dem neuen Mittagsfernrohr gegründetes Verzeichniss sich findet.) Beobachtungen der scheinbaren Grösse verschiedner Sterne, von den Jahren 1704---1709 (aus des Berliner Astronomen \textsc{Gottfr. Kirch} nachgelassenen Papieren). --- Ueber den \textsc{Repsold}'schen Meridiankreis, nebst verschiedenen astronomischen Beobachtungen von \textsc{Gauss}. --- Beobachtungen der Sonnenfinsterniss vom 5. Mai 1818 ven \textsc{Struve}. --- Beobachtung der Opposition der Vesta im Jahr 1818 von \textsc{Enke}. --- Dann ferner Ephemeriden für die Vesta, Juno und Pallas von \textsc{Enke}, \textsc{Posselt}, \textsc{Nicolai} und \textsc{Dirksen}. --- Die übrigen kleinern Artikel und Notizen hier einzeln anzuführen, verstattet der Raum nicht.

\clearpage
\SourceLeaf{620}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{CONNAISSANCE DES TEMS.}}%
\makebox[10mm][r]{\textbf{615}}\par\nobreak\medskip
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 191. Seite 1905..1910. 1819 November 29.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\noindent\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an {\upshape 1821}. Publiée par le bureau des longitudes.} Paris 1818. Bei der Witwe Courcier. 336 S. gr. Octav.

Der Anhang des vorliegenden Jahrganges der Connaissance des tems zeichnet sich durch mehrere gehaltreiche Aufsätze von Frankreichs ersten Geometern vorzüglich aus. Zuerst Resultate einer theoretischen Untersuchung über die Libration des Mondes von \textsc{Poisson}. Es werden hier auch neuere Beobachtungen des Mondsflecken Manilius, von \textsc{Bouvard}, erwähnt, aus denen die Neigung des Mondsäquators $1^{\circ}\,27^{\prime}\,40^{\prime\prime}$ folge (\textsc{Tobias Mayer} hatte 1749 aus Beobachtungen desselben Flecken $1^{\circ}\,29^{\prime}$ gefunden). Die Vervielfältigung ähnlicher Beobachtungen wäre unstreitig sehr zu wünschen. --- Neue Methode, die Cometenbahnen zu bestimmen von \textsc{Lagrange}. Diese Abhandlung war schon in dem Berliner astronomischen Jahrbuch für 1783 deutsch erschienen. Die Methode setzt sechs vollständige Beobachtungen voraus, die paarweise nahe bei einander liegen müssen. Da, wenn die Lage der Ebne der Bahn bekannt ist, aus dem geocentrischen Orte der heliocentrische sich ableiten lässt, und zwei heliocentrische, einander nahe liegende Oerter bekanntlich eine sehr einfache Bestimmung des halben Parameters geben, so erhellet, dass jedes Paar einander nahe liegender geocentrischer Oerter eine Bedingungsgleichung zwischen der Neigung der Bahn, der Länge des aufsteigenden Knotens und dem halben Parameter gibt; die sechs vollständigen Beobachtungen geben daher drei solcher Bedingungsgleichungen, und durch die Elimination von zweien der unbekannten Grössen gelangt man denn endlich zu einer Gleichung des siebenten Grades. Bei dem heutigen Zustande dieses Theils des astronomischen Calculs wird man keine Veranlassung haben, von dieser Methode Gebrauch zu machen. --- Ueber die Rotation der Erde, von \textsc{Laplace}. Dieser Aufsatz enthält mehrere interessante Entwicklungen über die freie Drehungsaxe des Erdkörpers, in so fern er mit einer an ihrer Oberfläche im Gleichgewicht befindlichen Flüssigkeit bedeckt ist, und über die Veränderung der Lage von jener durch die Anziehung des Mondes und der Sonne. --- Den letzten Gegenstand behandelt gleichfalls auf ähnliche Weise die hierauf folgende Abhandlung von \textsc{Poisson} über die Präcession der Nachtgleichen mit der Concinnität, die man an diesem trefflichen Geometer gewohnt ist. --- Ueber den Einfluss der grossen Gleichung des Jupiter und Saturn auf die Bewegung der Körper des Sonnensystems von \textsc{Laplace}. Nur bei den eignen Trabanten jener Planeten wird dieser Einfluss merklich gefunden, wo er sich in der Gestalt einer Ungleichheit von ähnlicher Form, wie die grossen Gleichungen selbst offenbart: beim vierten Jupiterstrabanten findet \textsc{Laplace} den grössten Werth 14 Secunden. --- Geographische Lage einer grossen Anzahl von Punkten des mittelländischen Meeres, die in den Jahren 1816 und 1817 von dem Fregattencapitain \textsc{Gauttier} bestimmt sind. --- Ueber das Gesetz der Schwere, wenn das Erdsphäroid als homogen und von gleicher Dichtigkeit wie das Meer angenommen wird, von \textsc{Laplace}. Es ist merkwürdig, dass unter dieser Voraussetzung, die freilich nicht der Fall der Natur ist, die Schwere an der Oberfläche der Erde, sei es auf dem Meere, oder auf einer Insel oder dem festen Lande, von der Gestalt des über das Meer hervorragenden festen Landes unabhängig wird. --- Nach einer von dem Verf. später gemachten Bemerkung, ist dies Resultat von der Voraussetzung, dass das Erdsphäroid \emph{dieselbe} Dichtigkeit, wie das Meer, habe, unabhängig und setzt \emph{blos} die gleichförmige Dichtigkeit des erstern voraus. Und da die für die Schwere gefundene Formel eine merklich geringere Zunahme, vom Aequator nach dem Pol, gibt, als die Erscheinungen über die Pendelschwingungen, so wird dadurch bewiesen, dass die Dichtigkeit der Erde,\par
\clearpage
\SourceLeaf{621}
\noindent\makebox[10mm][l]{\textbf{616}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent von der Oberfläche nach dem Mittelpunkt, zunimmt; es ist selbst nothwendig, dass diese Zunahme der Dichtigkeit sich bis zu einer bedeutenden Tiefe erstrecke. --- Ueber die Stellungen der Fixsterne, von welchen in den Ephemeriden die Mondsdistanzen angesetzt werden, von \textsc{Bouvard}. Aus dem \textsc{Bessel}-\textsc{Bradley}'schen Catalog für 1755 und dem \textsc{Piazzi}'schen für 1800 (indem jedoch die Rectascensionen des letztern, wie angegeben wird, nach Pariser Beobachtungen, ein wenig abgeändert sind) werden die Stellungen auf das Jahr 1830 übertragen, diese Reduction scheint jedoch nicht durchgängig genau gerechnet zu sein. --- Untersuchungen über vier ältere Cometen, von \textsc{Burckhardt}. Für den zweiten Cometen von 1766 findet Hr. \textsc{Burckhardt} mit Zuziehung der auf der Insel Bourbon von \textsc{Lanux} gemachten Beobachtungen eine elliptische Bahn mit einer Umlaufszeit von 5 Jahren; die Bewegungen der Cometen von 1774, 1723, 1729 lassen sich besser durch hyperbolische, als durch parabolische Bahnen darstellen. --- Von demselben Astronomen eine Tafel zur Bestimmung der Zeit, bei der parabolischen Bewegung, aus zwei Abständen von der Sonne und dem dazwischen enthaltenen Winkel; ferner kritische Bemerkungen über verschiedene von \textsc{Bradley} nur einmal beobachtete Sterne. --- Ueber die Englische Expedition nach dem Nordpol. --- Auszug aus der Beschreibung der Expedition des Capitain \textsc{Tuckey} zur Untersuchung des Flusses Zaire. --- Ueber die Gestalt der Erde, und das Gesetz der Schwere an ihrer Oberfläche von \textsc{Laplace}. Das hier abgedruckte enthält eine Uebersicht der Hauptresultate einer Abhandlung, welche der Verfasser in der Königl. Academie vorgelesen hat, und wovon ein vollständiger Abdruck vor uns liegt. Die Aufgabe ist darin auf eine vollständigere und naturgemässere Art behandelt, als bisher je geschehen war, und sowohl die Neuheit und Fruchtbarkeit der darin gebrauchten Methoden, als die Wichtigkeit der Resultate für die Geologie, machen sie zu einer der schönsten Arbeiten dieses grossen Geometers. --- Auszug eines Briefes des Hrn. W. \textsc{Lambton} an Hrn. \textsc{Delambre}, betreffend die Ostindische Gradmessung, die damals (im September 1817) bereits einen Meridianbogen von fast 10 Grad umfasste und noch immer weiter fortgesetzt wurde. Hr. \textsc{Lambton} gibt die Breite des südlichen Endpunkts Runnä zu $8^{\circ}\,9^{\prime}\,38^{\prime\prime}4$, die des nördlichen Darumgedda zu $18^{\circ}\,3^{\prime}\,23^{\prime\prime}26$, und die Länge des Bogens zu 598610 Fathoms bei $62^{\circ}$ Fahrenheit an und findet durch Vergleichung mit der Französischen Gradmessung die Abplattung $\frac{1}{309.5}$, aus der Englischen $\frac{1}{313.54}$, aus der Schwedischen $\frac{1}{307.15}$; hingegen aus Vergleichung des ganzen Bogens mit dem ganzen Bogen von Dünkirchen bis Montjouy, nach einer Formel von \textsc{Playfair} $\frac{1}{355}$ (diese starke Verschiedenheit hat ihren Grund in einer unrichtigen Verwandlung des Französischen Bogens aus Toisen in Fathoms). --- Auszug einiger Ortsbestimmungen in Schweden aus den Abhandlungen der Stockholmer Academie. --- Ueber den Cometen von 1818 von \textsc{Nicollet}. --- Auszug aus \textsc{Lemonniers} Beobachtungsjournal, in dem sich nicht weniger als 12 Uranusbeobachtungen finden, die erste vom 14. October 1750, die letzte am 18. December 1771. Im Jahr 1769 hatte dieser Astronom in 8 Tagen, vom 15. bis 23. Januar, den Planeten 6 mal unbewusst beobachtet, und man begreift kaum, wie ihm selbst die Entdeckung entgangen sein kann. Hr. \textsc{Bouvard}, welcher uns mit diesen Beobachtungen bekannt macht, ist beschäftigt, neue Uranus-Tafeln zu construiren. Uebrigens haben die Beobachtungen selbst bei der Beschaffenheit des Instruments, der Uhr und der geringen Sorgfalt des Beobachters keinen grossen Werth. --- Ueber die Refraction bei geringen Höhen von \textsc{Groombridge}. Dies ist ein Nachtrag zu einer frühern Abhandlung dieses Astronomen, in welcher er bei jedem einzelnen Stern nur das Mittel der Abweichung von seinen Tafeln angesetzt hatte; hier werden auch die äussersten Unterschiede mitgetheilt. Dies kann zwar einigermassen zur Beurtheilung des Grades der Uebereinstimmung der Beobachtungen unter sich dienen; allein in Beziehung auf die wichtige Frage, über welche die Meinungen der Astronomen bisher getheilt sind, ob es angemessen sei, bei der Reduction das äussere oder das innere Thermometer oder ein Mittel aus beiden anzuwenden, wäre zu wünschen, dass alle einzelnen Beobachtungen bekannt gemacht würden. Noch sind die Beobachtungen von vier Solstitien, von 1816---\par
\clearpage
\SourceLeaf{622}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{PIAZZI. LEZIONI DI ASTRONOMIA.}}%
\makebox[10mm][r]{\textbf{617}}\par\nobreak\medskip
\noindent 1818 beigefügt; das Mittel der zwei Bestimmungen der Schiefe der Ekliptik auf den zwei Sonnensolstitien weicht hier nicht merklich von dem Mittel aus den zwei Wintersolstitien ab, und das Mittel aus allen gibt, für die Zeit der Herbstnachtgleiche von 1817, die mittlere Schiefe $23^{\circ}\,27^{\prime}\,48^{\prime\prime}29$.

\par\bigskip
\hypertarget{native-622-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 4. Seite 33..37. 1820 Januar 6.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\noindent\emph{Lezioni elementari di astronomia ad uso del real osservatorio di Palermo. Palermo {\upshape 1817}. Dalla stamperia reale.} Tomo I, 240 S.; Tomo II, 446 S. in kl. 4.

Der Verf. dieses Lehrbuchs, der berühmte und verdiente \textsc{Piazzi}, erklärt in der Vorrede, dass dasselbe zunächst auf Veranlassung der Vorlesungen, welche von ihm auf der Palermer Sternwarte gehalten worden, entstanden und eigentlich nicht für das Publicum bestimmt gewesen sei, und dass auf den dringenden Wunsch der Schüler die Vorgesetzten des öffentlichen Unterrichts die Bekanntmachung befohlen haben. Von Schriften dieser Art erwartet man keine eigentliche Erweiterung der Wissenschaft selbst; eine klare, gründliche, der Bestimmung angemessene Anordnung des Vortrags ist die Hauptsache. Die Bedürfnisse des Vortrags sind wieder nach Massgabe der Vorkenntnisse und Absichten der Schüler sehr verschieden; anders für blosse Dilettanten, anders für mathematisch gebildete; anders für den, welcher Sinn dafür hat, in der Wissenschaft eines der vollkommensten und edelsten Producte des menschlichen \emph{Geistes} zu verehren, der Nichts auf Treue und Glauben annimmt, sondern überall streng logischen Zusammenhang verlangt, und dem die vollendetste Darstellung die liebste ist, wenn sie auch mehr als gewöhnliche Anstrengung und Hülfskenntnisse erfordert, und endlich wieder anders für den, welcher nur nach dem niedern Ziele strebt, sich zur Beobachtung und Berechnung himmlischer Phänomene, so viel es eine beschränktere mathematische Vorbildung gestattet, geschickt zu machen. Der Verf. gibt zwar nicht ausdrücklich an, für welche Classe von Schülern er dieses Buch eigentlich bestimmt; allein es scheint doch, dass er sich vornehmlich solche, die zur letzten Classe gehören, gedacht habe. Von einem Astronomen, wie \textsc{Piazzi}, der um mehrere Theile der Astronomie so grosse Verdienste hat, liess sich übrigens erwarten, dass auch ein elementarisches Werk dieser Art eine Menge eigenthümlicher Ansichten, merkwürdiger Aeusserungen und Urtheile enthalten musste, und in dieser Beziehung ist es auch selbst für Astronomen nicht ohne Interesse.

Der Verf. hat sein Werk in sieben Bücher abgetheilt, wovon das erste eine allgemeine Uebersicht über die himmlischen Erscheinungen gibt, so weit man dazu blos durch rohe Beobachtung, ohne Instrumente und ohne besondere mathematische Kenntnisse gelangen kann. Es wird hier also gehandelt von der allgemeinen täglichen Bewegung, von den auf der Himmelskugel angenommenen Punkten und Kreisen, von der Gestalt der Erde, von dem Unterschiede zwischen Fixsternen und Planeten, von der Sonne, dem Monde, den Planeten und Cometen, von der Ekliptik und den übrigen dadurch bestimmten Kreisen der Himmelskugel, vom Thierkreise und den Sternbildern, von der Vorrückung der Nachtgleichen, von den Finsternissen, von den ersten Ungleichheiten der Planeten und ihrer Erklärung durch die Kopernicanische Weltordnung. Das zweite Buch beschäftigt sich mit Vorkenntnissen der neuen Astronomie. Wir finden hier etwas über die Auflösung sphärischer Dreiecke, eine Uebersicht der vornehmsten, heutzutage gebräuchlichen astronomischen Werkzeuge, als Fernrohre, Loth, Libelle, Verniers, Micrometer, Mittagsfernrohr, Uhr, Vollkreis, Quadrant, Zenithsector, Aequatoreal und Vervielfältigungskreise (über letztere urtheilt \textsc{Piazzi} nicht günstig; indessen scheint er doch das, was zu ihrem Nach-\par
\vfill
\noindent{\small VI.}\hfill{\small 130}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{623}
\noindent\makebox[10mm][l]{\textbf{618}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent theile gesagt werden kann und auch von andern gesagt ist, etwas übertrieben zu haben. Hätte er selbst, sagt \textsc{Piazzi}, mit einem Instrument dieser Art beobachten sollen, so würde er \emph{nicht den hundertsten Theil} dessen, was er gethan, geleistet haben). Hiernächst wird von der Refraction, der Parallaxe, der Aberration und Nutation gehandelt, in so fern rücksichtlich dieser Umstände die Beobachtungen einer Verbesserung bedürfen; dann von der Zeit, und den Methoden der Zeitbestimmung; endlich von den Beobachtungen, die zur Bestimmung der Polhöhe, der Schiefe der Ekliptik und der Stellung der Gestirne gegen Aequator und Ekliptik dienen. Das dritte Buch beschäftigt sich dann ausschliesslich mit den Fixsternen. Sehr ausführlich über die Berechnung der Präcession, Nutation und Aberration, dann über die jährliche Parallaxe der Fixsterne, ihre eigene Bewegung, über die Sternverzeichnisse und die eigenthümlichen Merkwürdigkeiten der Fixsterne. Einen sonderbaren Misgriff bei Bestimmung der Grösse der jährlichen Präcession können wir hier nicht unbemerkt lassen. \textsc{Piazzi} zieht von der beobachteten jährlichen Aenderung der Länge von 15 Fixsternen, die aus der Vergleichung von \textsc{Bradley}'s Bestimmung für 1755 mit \textsc{Piazzi}'s eigner für 1805 folgt, theils die Wirkung der Verrückung der Ekliptik, theils die der \emph{eignen Bewegung} ab, und nimmt dann aus allen (übrigens sehr ungleich ausfallenden) Resultaten das Mittel. Dies ist ein offenbarer logischer Cirkel, indem es kein anderes Mittel gibt, die eigne Bewegung der einzelnen Sterne zu erkennen, als wenn man die beobachtete Bewegung mit der schon als bekannt angenommenen Präcession vergleicht. Bei einer folgerechten Rechnung hätten alle Sterne einerlei Resultat, und zwar dasselbe wieder geben sollen, wovon man ausgegangen war, um die eigenen Bewegungen zu finden.

Der Gegenstand des vierten Buches ist die elliptische Bewegung der Planeten, grösstentheils aus der Theoria motus corporum coelestium entlehnt, jedoch mit Weglassung aller Beweise.

Im 5ten Buche werden die Himmelskörper unsers Sonnensystems einzeln betrachtet. Merkwürdig ist die Art, wie \textsc{Piazzi} sich S. 182 über die Bestimmung der Rotationszeit der Venus durch den verstorbenen \textsc{Schröter} äussert. `Niente di meno non manca, chi non poco dubiti di tali scoperte, e le consideri come non molto dissimili dall' altra del satellite, che \textsc{Short} e qualche altro credeva di aver veduto intorno a quaesta pianeta. Una illusione ottica, un fenomeno non bene osservato, accompagnati da un poco di immaginazione, hanno talora fatto avanzare delle congetture, e sognare delle esseri, che ben presto son poi caduti in piena dimenticanza (\textsc{Piazzi} scheint hier doch vergessen zu haben, dass er selbst S. 46 des ersten Bandes das Dasein eines Venus-Trabanten für sehr wahrscheinlich erklärt hatte, an den jetzt schwerlich irgend ein anderer Astronom noch glaubt). Eben so erklärt er sich S. 230 gegen die von einigen Astronomen angeblich gesehenen brennenden Mondvulkane.

Im sechsten Buche wird von den Finsternissen, Sternbedeckungen und Vorübergängen der untern Planeten vor der Sonnenscheibe gehandelt, und endlich im siebenten von den Cometen, zu deren Bahnbestimmung hier nur die indirecte Methode in derselben höchst unvollkommenen und man kann sagen, planlosen Gestalt gegeben wird, die die Astronomen zu ihrer Verwunderung in einem bekannten, vor einigen Jahren erschienenen Lehrbuche der Astronomie gefunden haben.
\par\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{624}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{BODE. ASTRONOMISCHES JAHRBUCH.}}%
\makebox[10mm][r]{\textbf{619}}\par\nobreak\medskip
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 17. Seite 167..168. 1820 Januar 29.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Elementa eclipsium quas patitur tellus, luna eam inter et solem versante, ab a. {\upshape 1816} usque ad a. {\upshape 1860}, ex tabulis astronomicis recentissime conditis et calculo parallactico deducta, typo ecliptico et tabulis projectionis geographicis collustraia, a} \textsc{Cassiano Hallaschka} Prag 1816. Typis Theophili Haase. 107 Seiten in 4. nebst 20 Kupfertafeln.

Bei weitem den grössten Theil dieser Schrift nimmt eine an den Sonnenfinsternissen von 1816 und 1818 practisch gelehrte und bei ersterer mit dem ganz ausführlichen Rechnungsdetail begleitete Anleitung zur parallactischen Berechnung und orthographischen Entwerfung der Sonnenfinsternisse ein. Für die ersten Anfänger kann diese, nur auf den gewöhnlichen kunstlosen Methoden beruhende, Anweisung ihren Nutzen haben, in welcher Rücksicht jedoch der Verf. bei den vorausgeschickten Vorschriften etwas mehr Sorgfalt auf einen deutlichen und richtigen Vortrag hätte verwenden sollen. Auf den letzten 18 Seiten gibt der Verf. noch die Hauptmomente der in Brünn vom Jahr 1818 bis 1860 sichtbaren Finsternisse an, so wie die beigefügten Kupfertafeln die allgemeine Darstellung derselben für die ganze Erde liefern. Es sind darunter drei partiale, fünf ringförmige und vier totale. Für den Horizont von Brünn ist die vom 8ten Juli 1842 die grösste, und die Grösse der Verfinsterung beträgt daselbst 11 Zoll $13^{\prime}$. Auf die Zeichnung selbst scheint nicht durchaus die grösste Sorgfalt gewandt zu sein: so finden wir bei der erwähnten Finsterniss die Punkte, wo Anfang oder Ende bei Aufgang oder Untergang der Sonne eintritt, als Eine zusammenhängende Linie gezeichnet, da sie doch nothwendig zwei getrennte und durch die Linie des Contactus limborum solis australis et lunae borealis verbundene Linien bilden mussten. Die Rechnungen sind nach \textsc{Triesnecker}'s Mondstafeln in den Wiener Ephemeriden für 1803 und nach handschriftlichen Sonnentafeln desselben Astronomen geführt. Der erste Meridian ist nicht, wie es sonst üblich ist, $20^{\circ}$ sondern $19^{\circ}\,53^{\prime}\,45^{\prime\prime}$ westlich von Paris gesetzt.

\par\bigskip
\hypertarget{native-624-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 23. Seite 225..232. 1820 Februar 7.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Astronomisches Jahrbuch für das Jahr {\upshape 1822}, nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, \emph{Kön. Astronomen u.s.w.} Berlin. Bei dem Verf. und in Comm. bei F. Dümmler. 260 Seiten in 8. nebst einer Kupfertafel.

\begingroup\rightskip=0pt plus 1em
Von zwei Sonnen- und zwei Mondfinsternissen, die sich im Jahr 1822 ereignen, ist in Europa nur die eine Mondfinsterniss sichtbar; auch der am 5. November statt findende Durchgang des Mercur kann in Europa nicht beobachtet werden. Die Einrichtung des Jahrbuchs ist dieselbe geblieben, wie bei den vorhergehenden Jahrgängen; nur die Jupiterstrabanten-Verfinsterungen sind, zur Erleichterung der Arbeit, nach den \textsc{Wargentin}'schen Tafeln berechnet, und blos bei den ersten Trabanten hin und wieder die \textsc{Delambre}'schen Tafeln mit zu Hülfe genommen.\par\endgroup

Unter den Abhandlungen, welche der Anhang enthält, macht den Anfang ein Versuch, die astrognostischen Namen einzelner Sterne zu befestigen, von Hrn. Prof. \textsc{Buttmann}. Dieser gelehrte Philologe\par
\clearpage
\SourceLeaf{625}
\noindent\makebox[10mm][l]{\textbf{620}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent stellt hier ein Verzeichniss von 80 Sternnamen auf, grösstentheils aus der Arabischen Sprache entlehnt, von denen einige schon sonst gangbar oder doch nicht unbekannt, andere berichtigt oder an eine andere Stelle gesetzt, und noch andere ganz neu gebildet sind (z. B. Clavus für $\beta$ im Stier, Meion für $\varkappa$ im Orion, 
Sectatrix für $\beta$ im Fuhrmann). Bei den Astronomen ist eigentlich nur eine sehr kleine Anzahl von eignen Namen für die Fixsterne \emph{wirklich gangbar} (etwa ein Dutzend), und die Versuche einiger, ältere Arabische Namen wieder einzuführen, haben keinen Beifall gefunden. Wollte man aber doch einmal eine grössere Anzahl in Gebrauch bringen, so würde es wohl am zweckmässigsten sein, sich schlechtweg und \emph{ohne alle Abänderung} an die Namen zu halten, die \textsc{Piazzi} in seinen neuen Sterncatalog aufgenommen hat. Jede willkürliche Abänderung könnte, statt zur Verbesserung, nur zur Sprachverwirrung führen. --- Jupiterstrabanten-Verfinsterungen, Sternbedeckungen, Mondfinsternisse und Oppositionen der Vesta, des Uranus, Jupiter, Saturn und der Pallas im Jahre 1818 beobachtet von Hrn. Prof. \textsc{Bürg}. --- Algols Lichtperiode aus neuern Beobachtungen bestimmt und Berechnung des kleinsten Lichts desselben für 1820 bis 1822 vom Hrn. Prof. \textsc{Wurm}. Diese Untersuchung zeigt, dass die Länge der Periode, seit der Entdeckung der Veränderlichkeit des Sterns, durchaus keine merkliche Veränderung erlitten hat. --- Astronomische Beobachtungen auf der Prager Sternwarte, von den Herren \textsc{David} und \textsc{Bittner}. --- Noch von Hrn. Prof. \textsc{Bürg} Beobachtungen der Juno, und Sternbedeckungen 1819, nebst astronomischen Nachrichten. Die hier vorkommende Verantwortung gegen einen Angriff oder eine falsche Auslegung eines Zeitungsartikels, den einen Cometen von 1818 betreffend, welche sich in der in Genua herauskommenden Correspondance astronomique befindet, veranlasst den Wunsch, dass Persönlichkeiten von astronomischen Verhandlungen immer entfernt bleiben mögen. --- Beobachtete Sternbedeckungen und Jupiterstrabanten-Verfinsterungen in Prag von Hrn. Prof. \textsc{Hallaschka}. --- Aeltere Beobachtungen des Uranus von \textsc{Lemonnier} (s. Jahrg. 1819 S. 1909). --- Ueber die Sonnenfinsterniss vom 7ten Sept. 1820 für Deutschland und die angrenzenden Länder von Hrn. Prof. \textsc{Littrow}. Es wird hier Anfang und Ende für 230 Oerter in Deutschland und den benachbarten Ländern, auch die nördliche und südliche Grenzlinie der Zone, innerhalb welcher die Finsterniss ringförmig erscheinen wird, durch eine Anzahl Punkte bestimmt, angegeben. Der grössere Theil von Deutschland liegt innerhalb dieser Zone; die südliche Grenze geht nahe bei Aachen, Strassburg, Freiburg uud Zürich, die nördliche nahe bei Schwerin, Wittenberg und Tabor in Böhmen vorbei. Es wird sehr wünschenswerth sein, dass die Dauer der ringförmigen Finsterniss an recht vielen Orten, besonders solchen, die den Grenzen nahe liegen, beobachtet werde, wozu nichts weiter als ein gutes Fernrohr und eine Secundenuhr erforderlich ist. --- Beobachtungen der Vesta, Pallas, des Uranus, Saturn und Jupiter, und der Sonnenfinsterniss im Jahr 1818, zu Wilna von Hrn. Prof. \textsc{Sniadecky}. --- Ueber die geographische Länge der Berliner Sternwarte. Diese Länge ist früher immer zu den sehr schwankenden gezählt; allein seit dem die Sternwarte mit bessern Hülfsmitteln zur Zeitbestimmung versehen ist, geben auch die Beobachtungen eine mehr befriedigende Uebereinstimmung. Aus 23 Sternbedeckungen und 4 Sonnenfinsternissen, die von 1802 bis 1815 beobachtet sind, folgt im Mittel die Länge $44^{\mathrm{m}}10^{\mathrm{s}}5$ von Paris. --- Beobachtete Gegenscheine des Mars, Uranus und Jupiter 1817, 1818, ferner der Sonnenfinsterniss von 1818 und des \textsc{Enke}'schen Cometen, von Hrn. \textsc{Derflinger} in Kremsmünster. --- Beobachtung einer Bedeckung des Mars vom Monde, in Wien von Hrn. Prof. \textsc{Bürg}. --- Astronomische Beobachtungen auf der Berliner Sternwarte im Jahr 1818. Eine Berichtigung bedarf die hier vorkommende übereilte Behauptung, dass die Bestimmung des heliocentrischen Orts aus einem nahe bei der Opposition beobachteten geocentrischen wegen der Kleinheit der Winkel des Dreiecks unsicher werde, und dass es sogar vortheilhafter sei, von der Opposition entferntere Beobachtungen zum Grunde zu legen. --- Beobachtungen eines Cometen 1818 und 1819 von Hrn. Prof. \textsc{Bessel}; ferner Planetenoppositionen, Sonnenfinsterniss und Sonnenwenden. --- Von Hrn. Dr. \textsc{Olbers} über die höchst merkwürdige\par
\clearpage
\SourceLeaf{626}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{BODE. ASTRONOMISCHES JAHRBUCH.}}%
\makebox[10mm][r]{\textbf{621}}\par\nobreak\medskip
\noindent von Hrn. Prof. \textsc{Enke} gemachte, und in unsern Blättern (St. 28 u. 83 v. v. J. [S. 417 u.f. d. B.]) zuerst angezeigte Entdeckung der Identität des einen Cometen von 1805 mit dem einen von 1818. Hr. Dr. \textsc{Olbers} fügte dieser grossen Entdeckung die nicht weniger wichtige Bemerkung bei, dass theils auch der Comet von 1795 höchst wahrscheinlich derselbe Comet gewesen ist, theils auch die in der Connaissance des tems 1819 bekannt gemachten zwei Cometen-Beobachtungen von 1786 eben demselben Cometen angehören. Ferner theilt hier dieser treffliche Astronom seine ersten Beobachtungen des im Juli d. J. erschienenen Cometen mit. --- Der folgende schöne Aufsatz des Hrn. Prof. \textsc{Enke} gibt nun einen ausführlichen Bericht über seine Arbeit, jenen Cometen von kurzer Umlaufszeit betreffend, und erhebt die obige wahrscheinliche Vermuthung des Hrn. Dr. \textsc{Olbers} zur moralischen Gewissheit. In der Mitte Mais 1822 wird nun dieser Comet abermals in seine Sonnennähe kommen; allein unglücklicherweise wird er vorher, seiner Stellung gegen die Erde wegen, nur äusserst lichtschwach sein, so dass es Noth haben wird, ihn bis dahin zu beobachten. Nach dem Durchgang durch die Sonnennähe hingegen wird er zwar hell genug sein, allein zu weit südlich stehen, um in Europa sichtbar zu werden. Mit Leichtigkeit aber wird er alsdann auf der südlichen Hälfte der Erdkugel beobachtet werden können, wenn es nur nicht dort an Beobachtern fehlen wird. Bei Gelegenheiten, wie diese, eben so wie bei so vielen andern, macht sich das Bedürfniss einer \emph{südlichen} Sternwarte recht fühlbar, und wir fühlen uns bei dieser Veranlassung gedrungen, unsre innige Ueberzeugung auszusprechen, dass nach den grossen Unterstützungen, welche die Astronomie in den neuesten Zeiten in Europa erhalten hat, dieser Wissenschaft kein grösserer Dienst mehr geleistet werden könnte, als durch Errichtung einer wohlausgerüsteten und mit einem einsichtsvollen, erfahrnen und thätigen Astronomen zu besetzenden Sternwarte in der südlichen Hemisphäre, etwa auf dem Vorgebirge der guten Hoffnung. --- Von demselben Astronomen Beobachtungen des Cometen von 1819, und Elemente seiner Bahn, ferner Beobachtungen des Uranus, Saturn, Jupiter, der Ceres und Juno 1818 und 1819. --- Auflösung der Aufgabe, die Declination eines Gestirns ohne Winkelinstrument blos vermittelst eines Fernrohrs zu finden, von Hrn. Prof. \textsc{Fischer} (aus der Dauer eines solchen Durchganges durch das Gesichtsfeld, wobei Eintritt und Austritt an den Endpunkten eines Durchmessers geschehen). --- Geometrischer Lauf der Ceres 1819 und 1820, berechnet von Hrn. Dr. \textsc{Westphal}; und geocentrischer Lauf der Juno 1820 berechnet von Hrn. Prof. \textsc{Nicolai}. --- Beobachtungen des Cometen vom Juli 1819 auf der Berliner Sternwarte (gehen vom 2. bis 27. Juli). --- Von Hrn. Prof. \textsc{Nicolai}, Beobachtungen der Juno auf der Mannheimer Sternwarte, und neue Elemente der Bahn aus diesen und Göttinger Beobachtungen abgeleitet. Ferner die ersten Beobachtungen mit dem wiederhergestellten dreifussigen \textsc{Reichenbach}'schen Multiplicationskreise vom Nordstern, welche mit einer sehr schönen Uebereinstimmung die Polhöhe der Mannheimer Sternwarte $49^{\circ}\,29^{\prime}\,12^{\prime\prime}95$ geben. Endlich Beobachtungen und Elemente des Cometen von 1819. --- Die hierauf folgenden Bemerkungen über den Gebrauch der Libelle und des Loths zur Rectification astronomischer Werkzeuge von einem Ungenannten enthalten nichts neues, und beweisen nur, dass es nicht gleichgültig ist, auf welche Art Libellen an einem Instrument angebracht sind, dass sie einen ihrer Bestimmung angemessenen Grad von Empfindlichkeit haben müssen, und dass sie einen vorsichtigen Beobachter erfordern. Der hier gemachte Vorschlag, Veränderlichkeit oder Unveränderlichkeit der Richtung der Schwere durch ein in einem Brunnen aufgehängtes Loth zu prüfen, möchte schwerlich zu etwas anderm führen, als die \emph{Unerreichbarkeit absoluter Festigkeit} bei jeder Aufstellung von Messungsapparaten zu beweisen. --- Auszug aus einem Schreiben des Hrn. General von \textsc{Lindener} aus Glatz. Da bei dem im Juli d. J. erschienenen Cometen durch einen glücklichen Zufall die untere Conjunction Vormittags am 26. Juni mit dem Durchgang durch den aufsteigenden Knoten zusammenfiel, so war es sehr erwünscht, dass dieser eifrige Liebhaber der Astronomie gerade zu dieser Zeit die Sonne wirklich beobachtet hatte, und so das durch wirkliche Erfahrung\par
\vfill
\noindent{\small VI.}\hfill{\small 131}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{627}
\noindent\makebox[10mm][l]{\textbf{622}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent bestätigen konnte, was man auch, nach unsern übrigen gegenwärtigen Kenntnissen, nicht anders erwarten konnte, dass nemlich von dem lockern Cometenkörper, obgleich er gewiss und genau zwischen der Erde und Sonne stand, doch auf der Sonnenscheibe auch nicht die allergeringste Spur erkannt wurde. Wir erinnern uns in öffentlichen Blättern gelesen zu haben, dass noch ein anderer Beobachter in Wien, welcher in derselben Stunde gleichfalls die Sonne beobachtete, gar nichts besonderes wahrgenommen hat. --- Beobachtungen dieses Cometen in der letzten Hälfte des August, von Hrn. Dr. \textsc{Olbers}, wie auch Elemente seiner Bahn von Hrn. \textsc{Bouvard} und von Hrn. \textsc{Dirksen}. --- Ueber die Aufgabe, den Ort eines Gestirns aus beobachteten Allignements zu finden, von Hrn. Dr. \textsc{Olbers}. Im Jahrbuche für 1821 findet sich eine Auflösung dieser Aufgabe von \textsc{Bessel}: bei der von \textsc{Olbers} gewählten Einkleidung braucht man noch zwei Logarithmen weniger. Doch muss erinnert werden, dass die zu dieser erforderlichen 20 Logarithmen an eben so viel verschiedenen Stellen stehen, während die bei der \textsc{Bessel}'schen Form nöthigen 22 nur an 17 verschiedenen Stellen aufzuschlagen sind. Auch bemerken wir noch, dass, wenn man die bekannte Hülfstafel für Logarithmen von Summen und Differenzen mit gebraucht, man mit 18 Logarithmen an 16 Stellen, oder mit 20 Logarithmen an 14 Stellen ausreichen kann. --- Beobachtungen des Cometen vom Juli 1819, Beschreibung des sechsfussigen \textsc{Reichenbach}'schen Mittagsfernrohrs; Beobachtung der Jupiters-Opposition, und des Polarsterns, von Hrn. Hofr. \textsc{Gauss}. Wir machen, bei dem, was hier über die absolute Zuverlässigkeit der Zenithdistanzen gesagt ist, auf zwei den Sinn ganz verfälschende Druckfehler aufmerksam; S. 239 [S. 427] oben muss nemlich statt merklich, \emph{unmerklich}, und in der 5ten Zeile von unten muss statt doch kann ich schon glauben, gelesen werden, \emph{doch kann ich schwer glauben}. --- Beobachtungen des Cometen vom Juli 1819 auf der Krakauer Sternwarte, von Hrn. Prof. \textsc{Leski}. --- Verzeichniss der genauen Länge und Breite von neun der vornehmsten Fixsterne, von denen die Mondsabstände in dem Nautical Almanac und in der Connoissance des tems vorkommen, aus letzterer für 1821 entlehnt (s. vorigjähr. Anz. S. 1907 [S. 615 d. B.]). --- Marseiller Beobachtungen eines neuen Cometen, und dessen Elemente der Bahn berechnet von Hrn. Prof. \textsc{Enke}. Dieser Comet wurde, so viel bisher bekannt ist, blos in Marseille im Juni 1819 beobachtet, und es ist sehr merkwürdig, dass sich die Beobachtungen weit besser in einer Ellipse von einer $2\frac{1}{2}$jährigen 
Umlaufszeit, als in einer Parabel darstellen lassen. --- Beobachtungen des (andern) Cometen von 1819 auf der Greenwicher Sternwarte, und daraus von Hrn. \textsc{Rumker} abgeleitete parabolische Elemente. --- Die zum Schluss noch folgenden kurzen Nachrichten enthalten noch mehrere astronomische Beobachtungen und Notizen, die hier nicht besonders angeführt werden können. Auf der beigefügten Kupfertafel ist der geocentrische Lauf des Cometen vom Juli 1819, und eine Projection seiner wahren Bahn, wie auch die des \textsc{Enke}'schen und des andern vom November 1818 bis Januar 1819 beobachteten Cometen vorgestellt.

\par\bigskip
\hypertarget{native-627-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 103. Seite 1025..1030. 1820 Juni 26.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

Göttingen. Ueber die am 7. Sept. d. J. einfallende grosse Sonnenfinsterniss hat Hr. Prof. \textsc{Gerling} in Marburg, welcher dieselbe bereits vor acht Jahren in seiner Inaugural-Dissertation behandelt hatte (s. unsre Anz. 1812 S. 1889 [S. 542 d. B.]), in einem Schreiben an den Hrn. Hofr. \textsc{Gauss}, vom 23. Mai, die Resultate seiner wiederholten und weiter ausgeführten Untersuchungen mitgetheilt. Da diese Finsterniss im grössten Theile von Deutschland ringförmig erscheinen und für diese Gegenden, auf lange Zeit, das merkwürdigste Phänomen dieser Art sein wird, so glauben wir vielen Lesern dieser Blätter\par
\clearpage
\SourceLeaf{628}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{GERLING. SONNENFINSTERNISS.}}%
\makebox[10mm][r]{\textbf{623}}\par\nobreak\medskip
\noindent durch die Bekanntmachung eines Auszuges aus jenen Mittheilungen einen willkommenen Dienst zu erweisen.

Folgende aus den \textsc{Carlini}'schen Sonnentafeln und den \textsc{Bürg}'schen Mondtafeln entlehnten Sonnen- und Mondsörter dienten der Rechnung zur Grundlage:

1820 September 7. Pariser mittl. Zeit.

\begin{center}
\small\setlength{\tabcolsep}{2pt}

\end{center}

Für folgende einzelne Oerter hat Hr. Prof. \textsc{Gerling} zur Erleichterung der Beobachtungen die Hauptmomente der Erscheinung im Voraus berechnet:

\begin{center}\small\setlength{\tabcolsep}{3pt}
%
\end{center}

Die Zeiten sind hier und in der folgenden Tafel in \emph{wahrer Sonnenzeit} angesetzt.

\begin{center}\small\setlength{\tabcolsep}{3pt}
%
\end{center}

Es bezeichnet hier $P$ den Punkt des Sonnenrandes, wo beim Anfang der Finsterniss der Mond zuerst eingreift, indem man die Grade vom nördlichsten Punkte (in Beziehung auf den Verticalkreis) nach\par
\clearpage
\SourceLeaf{629}
\noindent\makebox[10mm][l]{\textbf{624}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent Westen zu zählt; $D$ hingegen gibt in Bogensecunden die scheinbare Entfernung der Mittelpunkte der Sonne und des Mondes, für das Mittel der Finsterniss, an. Die Abplattung ist bei allen Rechnungen zu $\tfrac{1}{300}$ angenommen.

Die Hauptmomente der Finsterniss für andere Oerter in Deutschland können näherungsweise aus denjenigen, welche in obiger ersten Tafel für einen zuächst liegenden angesetzt sind, vermittelst folgender Formeln abgeleitet werden, wo d$L$ den Längenunterschied beider Oerter in Zeitsecunden, d$B$ den Breitenunterschied in Bogensecunden und d$Z$ die Aenderung bedeutet, die den Angaben der Tafel beigefügt werden muss. Hiebei ist d$L$ positiv zu nehmen, wenn der Ort, für welchen man die Bestimmung wünscht, östlich von dem gewählten Ort der Tafel liegt, und d$B$ gleichfalls positiv, wenn jener nördlich von diesem ist.

Für den Anfang
\[
\mathrm{d}Z = +1.313\,\mathrm{d}L - 0.0296\,\mathrm{d}B
\]
Für das Mittel
\[
\mathrm{d}Z = +1.242\,\mathrm{d}L - 0.0343\,\mathrm{d}B
\]
Für das Ende
\[
\mathrm{d}Z = +1.118\,\mathrm{d}L - 0.0363\,\mathrm{d}B
\]

Besonders wichtig ist die Kenntniss der Grenzlinien der Zone, innerhalb welcher die Finsterniss ringförmig erscheint. Hr. Prof. \textsc{Gerling} hat folgende Punkte in diesen Grenzlinien durch Rechnung bestimmt, wo die Längen von Ferro an gerechnet sind.

\begin{center}
\begin{tabular}{c|c|c|c|c}
\shortstack{Wahre\\Zeit in\\Paris.} & \multicolumn{2}{c|}{\shortstack{Berührung der\\südl. Ränder}} & \multicolumn{2}{c}{\shortstack{Berührung der\\nördl. Ränder.}} \\
 & Breite. & Länge. & Breite. & Länge. \\
\hline
$2^{\mathrm u}\ 4^{\mathrm m}$ & & & $52^{\circ}\ 59^{\prime}$ & $22^{\circ}\ 43^{\prime}$ \\
6 & & & $52\ \ 15$ & $23\ \ 15$ \\
8 & $54^{\circ}\ 12^{\prime}$ & $28^{\circ}\ 50^{\prime}$ & $51\ \ 31$ & $23\ \ 46$ \\
10 & $53\ \ 26$ & $29\ \ 18$ & $50\ \ 47$ & $24\ \ 17$ \\
12 & $52\ \ 40$ & $29\ \ 47$ & $50\ \ \ 4$ & $24\ \ 48$ \\
14 & $51\ \ 55$ & $30\ \ 16$ & $49\ \ 21$ & $25\ \ 19$ \\
16 & $51\ \ 10$ & $30\ \ 46$ & $48\ \ 39$ & $25\ \ 49$ \\
18 & $50\ \ 26$ & $31\ \ 15$ & $47\ \ 57$ & $26\ \ 19$ \\
20 & $49\ \ 42$ & $31\ \ 45$ & $47\ \ 15$ & $26\ \ 49$ \\
22 & $48\ \ 58$ & $32\ \ 15$ & $46\ \ 34$ & $27\ \ 20$ \\
24 & $48\ \ 15$ & $32\ \ 46$ & $45\ \ 53$ & $27\ \ 50$ \\
26 & $47\ \ 32$ & $33\ \ 17$ & & \\
28 & $46\ \ 50$ & $33\ \ 49$ & & \\
\end{tabular}
\end{center}

Verbindet man diese Punkte auf einer Landkarte durch gerade Linien, so trifft man folgende Oerter, von denen keiner mehr als etwa $2\tfrac{1}{2}$ Meilen von den Grenzlinien entfernt liegt. Die durch den Druck ausgezeichneten Oerter liegen der Grenze am nächsten.

Für die Berührung der \emph{südlichen} Ränder: Heiligenhafen, Neustadt, Grevesmühlen, Wismar, Schwerin, Parchim, Grabow, \emph{Perleberg}, Werben, Havelberg, \emph{Arneburg}, Tangermünde, Rathenow, Genthin, Ziesar, Coswig, Wittenberg, \emph{Kemberg}, Düben, Torgau, Wurzen, Oschatz, Döbeln, \emph{Freiberg}, Seyda, Kommotau, \emph{Rakonitz}, Przibram, \emph{Teyn}, Budweis, \emph{Grazen}, \emph{Ips}, \emph{Oberndorf}, Tirnitz, Fürstenfeld u.\,s.\,w.

Für die Berührung der \emph{nördlichen} Ränder: Staveren, Medenblick, Harderwyk, Amersfort, \emph{Barneveld}, Arnheim, \emph{Nimwegen}, Cleve, Grave, \emph{Genep}, Geldern, \emph{Venloo}, Crefeld, Roermunde, \emph{Erkelens}, Jülich, \emph{Nidegen}, Münster-Eiffel, Aldenau, Mondheim, \emph{Zell}, Trarbach, Kirchberg, \emph{Oberstein}, Münchweiler, Kai-\par
\clearpage
\SourceLeaf{630}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{BODE. ASTRONOMISCHES JAHRBUCH.}}%
\makebox[10mm][r]{\textbf{625}}\par\nobreak\medskip
\noindent serslautern, Bergzabern, Hagenau, \emph{Stollhofen}, Achern, Freydenstadt, Hornberg, Rottweil, Villingen, \emph{Geisingen}, Schaffhausen, \emph{Stein}, \emph{Frauenfeld}, Winterthur, Chur u.\,s.\,w.

Es ist sehr zu wünschen, dass in der Nähe der Grenzlinien recht viele Beobachtungen angestellt werden, die schon dadurch einen Werth erhalten, dass unter Angabe des Beobachtungsplatzes bemerkt wird, ob sich ein Ring gebildet habe oder nicht, und im ersten Falle, wie lange die Erscheinung des Ringes gedauert habe. Da hier nur von Abmessung eines sehr kurzen Zeitraums die Rede ist, so kann allenfalls dabei der Mangel einer Secundenuhr durch das Abzählen der Schläge einer gewöhnlichen Taschenuhr oder der Schwingungen einer an einem Faden aufgehängten schweren Kugel ersetzt werden, wenn nur im ersten Fall die Anzahl der auf eine Minute gehenden Schläge, und im zweiten die Länge des Fadens und die Grösse der Kugel in irgend einem bekannten Masse mit angezeigt werden. Mit einem guten Fernrohr müsste aber doch eine solche Beobachtung angestellt sein, wenn sie einen Werth haben soll.

Da auch an den Orten, wo die Finsterniss ringförmig erscheint, noch völlig ein Achtel der Sonnenscheibe unverfinstert bleibt, so ist eine starke Abnahme des Tageslichts nicht zu erwarten, noch weniger, dass Sterne dem unbewaffneten Auge sichtbar werden sollten. Zum Besten solcher Personen, die während der grössten Verfinsterung einige der der Sonne nächsten und hellsten Fixsterne mit Fernröhren aufzusuchen oder mit guten Reflexionswerkzeugen ihre Distanzen vom Mondsrande zu messen versuchen möchten, hat Hr. Prof. \textsc{Gerling} noch folgende Angaben beigefügt, die zur Erleichterung dieser Aufsuchung dienen können.

\begin{center}
\begin{tabular}{lcc}
Für Regulus & $P = 65\tfrac{3}{4}^{\circ}$ Westl., & $D = 17\tfrac{1}{2}^{\circ}$ \\
Für $\varbeta$ Löwe & $P = 41\tfrac{3}{4}^{\circ}$ Oestl., & $D = 13^{\circ}$ \\
Für Spica & $P = 116^{\circ}$ Oestl., & $D = 36\tfrac{1}{2}^{\circ}$. \\
\end{tabular}
\end{center}

Es bedeutet hier $D$ die Entfernung des Sterns vom Mittelpunkt der Sonne, und $P$ den Winkel, welchen der grösste Kreis vom Sonnenmittelpunkt zum Stern mit dem grössten Kreise vom Sonnenmittelpunkt zum Nordpol macht. Die Angaben sind für $2^{\mathrm u}\ 15^{\mathrm m}$ W.\,Z. in Paris berechnet, können aber in ganz Deutschland für die Zeit der grössten Verfinsterung dienen.

\par\bigskip
\hypertarget{native-630-lower}{}
\begin{center}
\parbox{.92\linewidth}{\centering\small
\rule{\linewidth}{.3pt}\par\smallskip
Göttingische gelehrte Anzeigen. Stück 5. Seite 41..48. 1821 Januar 8.\par\smallskip
\rule{\linewidth}{.3pt}}
\end{center}
\par\medskip

\emph{Astronomisches Jahrbuch für das Jahr \textup{1823}, nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, Königl. Astronom u. s. w. Berlin 1820. Bei dem Verfasser, und in Comm. bei F. Dümmler. 252 Seiten in Octav, nebst einer Kupfertafel.

Das astronomische Jahrbuch ist gegenwärtig den Freunden der Astronomie jedesmal doppelt willkommen, da es, nachdem die von den Herren von \textsc{Lindenau} und \textsc{Bohnenberger} herausgegebene astronomische Zeitschrift aufgehört hat, in Deutschland den einzigen Vereinigungspunkt für diese Wissenschaft darbietet. Die dem vorliegenden Jahrgange beigefügten Aufsätze sind folgende. Versuch über die physische Beschaffenheit der Cometen, und besonders ihres Schweifes von Hrn. Prof. \textsc{Fischer}. Man sieht hier mit Vergnügen dasjenige zusammengestellt, was die zuverlässigsten Beobachtungen und geläuterte Ansichten über diesen Gegenstand gelehrt haben. Gegen einige einzelne Behauptungen möchte sich je-\par
\vfill
\noindent{\small VI.}\hfill{\small 132}\hspace*{.18\textwidth}\par
\clearpage
\SourceLeaf{631}
\noindent\makebox[10mm][l]{\textbf{626}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent doch noch manches erinnern lassen. So sind bekanntlich die Meinungen der Astronomen über die Frage, ob die Cometen mit eignem Licht oder mit reflectirtem Sonnenlicht leuchten, noch getheilt, und ein um die Theorie der Cometen vielfach und hochverdienter Astronom hat in einem früheren Aufsatze so ziemlich alles, was sich nach dem gegenwärtigen Bestand unsrer Kenntnisse darüber sagen lässt, erschöpft. Der Verf. erklärt sich für die erstere Meinung, weil das Licht der kleinsten Fixsterne selbst durch die dichtern Theile der Cometenschweife dringt, und nach einigen Erfahrungen Fixsterne selbst durch den Kern gesehen sein sollen. Allein es scheint, dass er mit Unrecht hieraus schliesst, die Cometenmasse könne das Sonnenlicht gar nicht merklich reflectiren, und das Licht, damit wir die Cometen sehen, müsse nothwendig ganz deren eignes sein. Jene Erfahrung beweist nur, dass die Cometenmasse bei weitem mehr Licht durchlässt als reflectirt; aber wenn man in Erwägung zieht, wie ausserordentlich viel blässer als Planetenscheiben selbst die glänzendsten Cometen erscheinen, so hat man, auch wenn nur ein äusserst geringer Theil des Sonnenlichts zurückgeworfen wird, noch immer nicht nöthig, eignes Licht der Cometen zu Hülfe zu nehmen. Indem der Verf. annimmt, dass die Cometenmassen Stoffe enthalten, die negativ gegen die Sonne gravitiren, scheint ihm entgangen zu sein, dass die Bewegungen solcher Cometen dann nicht genau den \textsc{Kepler}'schen Gesetzen folgen würden. Inzwischen, wenn wir gleich die Möglichkeit nicht abläugnen, dass in der That das eine \textsc{Kepler}'sche Gesetz bei den Cometenbewegungen einige Modification leiden könne, und dass eigentlich dieser Umstand bei keinem Cometen methodisch untersucht sei, so lässt sich doch aus allen bisher geführten Rechnungen schliessen, dass eine solche Modification nur äusserst klein sein dürfte. --- Beobachtungen des Cometen vom Jahre 1819 auf der Sternwarte Bogenhausen bei München von Hrn. Steuerrath \textsc{Soldner}. --- Geographische Ortsbestimmungen in Ostfriesland, durch Hrn. Prof. \textsc{Oltmanns}. --- Ueber die Länge von Pisa aus astronomischen Beobachtungen von Hrn. Prof. \textsc{Wurm}. Das Resultat dieser schätzbaren Untersuchung ist, dass der \emph{Unterschied} zwischen der von \textsc{Inghirami} aus geodätischen Messungen und der aus den astronomischen Beobachtungen gefolgerten Länge wegen der schlechten Beschaffenheit der letztern eigentlich gar nichts beweisen kann. --- Von demselben Astronomen Beiträge zu geographischen Längenbestimmungen aus Beobachtungen der Sonnenfinsternisse vom 18. November 1816, und 4. Mai 1818. --- Astronomische Beobachtungen zu Wilna von Hrn. Prof. \textsc{Sniadecky}; zu Palermo von Hrn. \textsc{Cacciatore} (die Cometen von 1819 betreffend); zu Prag von den Herren Prof. \textsc{David} und \textsc{Bittner}. --- Noch etwas über den grossen Cometen und seinen Vorübergang vor der Sonne von Hrn. Doctor \textsc{Olbers}. Die schon im astronomischen Jahrbuche für 1822 angeführte Beobachtung des Hrn. General \textsc{von Lindener}, der am 26. Juni 1819 in der. Stunde, wo der Comet bestimmt vor der Sonnenscheibe stehen musste, die Sonne ganz ohne Flecken gesehen hatte, schien das, was ohnehin höchst wahrscheinlich war, vollkommen zu beweisen, dass nemlich die lockere Cometenmasse viel zu wenig Sonnenlicht auffangen könnte, um die mindeste Trübung zu verursachen. Dennoch zeigt dieser Vorfall auf eine merkwürdige Art, wie leicht in solchen Fällen, wo keine besonders geschärfte Aufmerksamkeit statt findet, Irrthum möglich ist. Mehrere andere Beobachter haben nemlich doch an demselben Tage wirkliche Sonnenflecken gesehen, der Hr. Prof. \textsc{Schumacher}, damals in Altona, und der Hr. Prof. \textsc{Brandes} in Breslau: die Beobachtungen des Hrn. \textsc{von Lindener} verliert daher freilich ihre Beweiskraft. Denn wenn die wirklichen Sonnenflecken ihm entgangen sind, so konnte er noch weniger den Cometen bemerken, wenn auch derselbe stärkern Instrumenten oder einer mehr gesteigerten Aufmerksamkeit erkennbar gewesen wäre. Und wirklich könnte man beinahe durch zwei andere Beobachtungen das letztere anzunehmen bewogen werden, wenn nicht dabei einige Nebenumstände wären, die die Sache wieder ganz ungewiss machten. Hr. Dr. \textsc{Gruithuisen} in München sah nemlich an eben diesem Tage und in der Stunde, wo der Comet vor der Sonne stand, ausser zwei andern gewöhnlichen Sonnenflecken noch einen sehr kleinen unbegrenzten, den er an frü-\par
\clearpage
\SourceLeaf{632}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{BODE. ASTRONOMISCHES JAHRBUCH.}}%
\makebox[10mm][r]{\textbf{627}}\par\nobreak\medskip
\noindent hern Tagen nicht bemerkt hatte. Allein Hr. Dr. \textsc{Gruithuisen} spricht davon als von einem \emph{schwarzen} Punkte, und so konnte sich dieser Comet doch nicht zeigen, daher wir eher geneigt sein möchten, diese Erscheinung für einen gewöhnlichen erst kurz vorher entstandenen Sonnenfleck zu halten, der in den schwächern Fernröhren der Herren \textsc{Schumacher} und \textsc{Brandes} unsichtbar blieb. Ausserdem hat auch Hr. Prof. \textsc{Wildt} in Hannover um dieselbe Morgenstunde einen sehr verwaschenen Flecken in der Sonne bemerkt, ist aber rücksichtlich des Datum selbst ungewiss, da er die Nachricht erst viel später blos aus dem Gedächtniss mitgetheilt hat. Die Hauptfrage bleibt unter diesen Umständen noch immer unentschieden, und wird es vielleicht, da Conjuncturen der Art so äusserst selten sind, noch lange bleiben. --- Die Ephemeride für den Nordstern, für alle obern Culminationen des Jahrs 1821 wird allen practischen Astronomen, die die kleine Druckschrift der Herren \textsc{Struve} und \textsc{Walbeck}, woraus sie entlehnt ist, nicht selbst besitzen, sehr willkommen sein, nur hätte dieselbe wohl eine Seite mehr verdient, damit nicht die lezte Decimale hätte wegbleiben müssen. --- Astronomische Beobachtungen in Wien von Hrn. Prof. \textsc{Bürg}; in Prag von Hrn. Prof. \textsc{Hallaschka} und in Berlin von dem Hrn. Herausgeber. --- Ueber die beobachtete Existenz einer Photosphäre der Venus im Jahr 1820 von Hrn. Geh. Rath \textsc{Pastorf}. Hr. P. sah im April d.\,J. die Venus (und späterhin auch den Jupiter) mit einem kreisförmigen sehr scharf begrenzten Lichtschimmer umgeben, welchen er als eine dem Planeten selbst angehörige Lichtsphäre betrachtet. Diese Erscheinung verdient genauer untersucht zu werden, da bei Gegenständen dieser Art so leicht optische Täuschung einfliessen kann. Hr. \textsc{Pastorf} hat den Durchmesser dieses Lichtschimmers, der ein ähnliches Ansehn hat, wie die Nachtseite des Mondes im Erdlichte, im April 16 Minuten gross gefunden. Bei der von Hrn. \textsc{Pastorf} am. 27. April beobachteten Erscheinung, wo ein kleiner teleskopischer Stern oben am \emph{östlichen} Rande der Lichtsphäre der Venus eintrat, \emph{einige Minuten} unsichtbar blieb, und dann an der \emph{Westseite} wieder erschien, ist der Umstand etwas bedenklich, dass an diesem Tage das Fortrücken der Venus in jeder Minute nur 3 Raumsecunden betrug. Ueber die Hypothese des Hrn. \textsc{Pastorf}, dass die Venus einen Trabanten haben könne, der nicht über die Lichtsphäre hinauskomme, und der, wie Hr. \textsc{Pastorf} glaubt, wenn er nur einen Durchmesser von 3 Secunden habe, uns dann im reflectirten Sonnenlicht immer unsichtbar bleiben müsse, ausser dass er zuweilen wie ein dunkler Flecken vor der Venus erscheine, wollen wir dem Urtheile unsrer Leser nicht vorgreifen. --- Beobachtete gerade Aufsteigungen des Saturn und der Vesta im Jahr 1819, der Pallas und des Mars im Jahr 1820 am Mittagsfernrohr der Göttinger Sternwarte von Hrn. Hofr. \textsc{Gauss}. --- Beschreibung des auf der Königsberger Sternwarte aufgestellten \textsc{Reichenbach}'schen Meridiankreises, von Hrn. Prof. \textsc{Bessel}. --- Beobachtungen des Cometen von 1819, nebst Sternbedeckungen von Hrn. Prof. \textsc{Struve}. --- Bestimmung der Schiefe der Ekliptik mit einem \textsc{Reichenbach}'schen Meridiankreise auf der Sternwarte Bogenhausen bei München von Hrn. \textsc{Soldner}. Die hiezu angewandten Beobachtungen geben zugleich die Bestimmung des Sonnenhalbmessers, und zwar $16^{\prime}\,0^{\prime\prime}93$ für die mittlere Entfernung. Wir bemerken bei dieser Gelegenheit, dass dieser Halbmesser aus 271 am \textsc{Reichenbach}'schen Mittagsfernrohr der hiesigen Sternwarte vom Januar bis Juli 1820 beobachteten Fadenantritten sich fast genau eben so gross, nemlich zu $16^{\prime}\,1^{\prime\prime}01$ ergeben hat. --- Astronomische Beobachtungen zu Kremsmünster von Hrn. \textsc{Derflinger}. --- Beobachtungen der Juno, Pallas, Ceres, des Mars und Uranus, wie auch der Schiefe der Ekliptik von Hrn. Prof. \textsc{Nicolai} in Mannheim. Letztere mit dem dreifussigen \textsc{Reichenbach}'schen Repetitionskreise bestimmt ergibt sich aus dem Wintersolstitium um $6^{\prime\prime}$ kleiner, als aus dem Sommersolstitium, wodurch; so wie durch die mit demselben Instrumente bestimmten Sterndeclinationen aufs neue bestätigt wird, dass in Rücksicht auf die Einwirkung der Schwerkraft auf die Theile der astronomischen Instrumente ein jedes wie ein Individuum betrachtet werden müsse. --- Ueber die Genauigkeit der Beobachtungen am Mittagsfernrohre von Hrn. Dr. \textsc{Walbeck}. Es wird hier zum erstenmal die richtige Behandlungsart dieses wich-\par
\clearpage
\SourceLeaf{633}
\noindent\makebox[10mm][l]{\textbf{628}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{ANZEIGE.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\noindent tigen Gegenstandes gelehrt und auf die trefflichen Dorpater Beobachtungen angewandt. S.\,186 Z.\,3 von unten ist durch einen Druckfehler tang $\delta$ statt sec $\delta$ gesetzt. --- Astronomische Beobachtungen zu Hamburg von Hrn. \textsc{Rümker}. --- Ueber die geographische Lage von Dresden von Hrn. Dr. \textsc{Raschig}. --- Astronomische Bemerkungen von Hrn. Prediger \textsc{Luthmer} in Hannover. --- Ueber das wahre Datum der nächtlichen Schlacht am Halys von Hrn. Prof. \textsc{Oltmanns}. In dieser trefflichen Abhandlung, von der wir ungern alle Citate und Anmerkungen der Raumersparniss wegen weggelassen sehen, wird mit grosser Evidenz gezeigt, dass die vielbesprochene, während der berühmten Schlacht eingetretene Sonnenfinsterniss keine andere gewesen sein könne, als die vom 30. September 609 vor Chr. --- Ueber die Bahn des Ponsschen (\textsc{Enke}'schen) Cometen, nebst Berechnung seines Laufs bei seiner nächsten Wiederkehr im Jahr 1822, von Hrn. Prof. \textsc{Enke}. Die wiederholte und vollständige geführte Berechnung der Störungen, welche dieser Comet von 1786--1819 erlitten hat, gibt die befriedigendste Darstellung der Beobachtungen in den vier bisherigen Erscheinungen, nur zeigt sich eine merkwürdige durch die Rechnung noch nicht zu erklärende Beschleunigung der Bewegung, indem aus den drei Umläufen von 1786--1795 eine um einen halben Tag grössere, und aus den vier Umläufen von 1805--1819 eine um einen halben Tag kleinere Umlaufszeit hervorgeht, als aus den dreien von 1795--1805. Ueber die Ursache dieses Phänomens werden sich, wenn die nächste Wiedererscheinung des Cometen ein ähnliches Resultat geben sollte, wahrscheinliche Vermuthungen angeben lassen. Für die leichtere Wiederauffindung im Jahre 1822, wo der Comet am 24. oder 25. Mai durch seine Sonnennähe gehen wird, hat Hr. Prof. \textsc{Enke} durch eine bequeme Ephemeride bestens gesorgt. Auf der südlichen Halbkugel wird die Beobachtung im Juni und Juli keine Schwierigkeiten haben; allein in Europa wird er um diese Zeit wegen seiner südlichen Lage gar nicht zu sehen sein, und früher wird seine gar zu grosse Lichtschwäche die Erkennung wenn nicht unmöglich, doch höchst schwierig machen. Doch damit nichts unversucht bleibe, wünschen wir, dass der um diesen Cometen so hoch verdiente Astronom die am 25. Februar anfangende Ephemeride noch ein paar Monat weiter rückwärts fortsetzen möge, da früher wenn gleich bei noch grösserer Lichtschwäche doch wegen des hohen Standes bei dunkler Nacht vielleicht noch etwas mehr Hoffnung statt zu finden scheint, als da, wo nach geendigter Dämmerung der Comet dem Horizont schon so nahe steht. --- Auch für den kleinern Cometen des Jahrs 1819 hat Hr. Prof. \textsc{Enke} eine elliptische Bahn mit einer Umlaufszeit von nur $5\tfrac{1}{2}$ Jahren gefunden, die sowohl die Marseiller als die erst später bekannt gewordenen Mailänder Beobachtungen vortrefflich darstellt. --- Von derselben Opposition der Vesta 1819 und Ephemeride für die nächste Erscheinung dieses Planeten. --- Ephemeriden für die Juno und Pallas 1821 von Hrn. Prof. \textsc{Nicolai}, und von Hrn. \textsc{von Staudt} in Göttingen. --- Astronomische Beobachtungen im Jahr 1820 von Hrn. Hofrath \textsc{Gauss}. --- Ueber die Bestimmung der geographischen Breite vermittelst des Polarsterns von Hrn. Prof. \textsc{Dirksen} in Berlin (Analyse einer bequemen zu diesem Zweck von Hrn. Prof. \textsc{Schumacher} gegebenen Tafel). --- Noch Beobachtungen von Sternbedeckungen, Jupiterstrabanten-Verfinsterungen und der grossen Sonnenfinsterniss vom 7. Sept. 1820 durch Hrn. Prof. \textsc{Rümker} in Hamburg, wie auch von letzterer durch Hrn. Prof. \textsc{Nicolai} und Hrn. \textsc{von Heiligenstein} in Mannheim. --- Von den am Schlusse dieses Bandes befindlichen kurzen Nachrichten zeichnen wir hier noch die von der in Abo erbaueten neuen Sternwarte und von der in den Russischen Ostsee-Provinzen vorzunehmenden Gradmessung aus. --- Die Kupfertafel stellt ausser den Sternbedeckungen und den beiden Mondfinsternissen des Jahrs 1823 noch den berechneten Vorübergang des grossen Cometen von 1819 vor der Sonne, die beobachtete geocentrische Bewegung des \textsc{Enke}'schen Cometen 1818 und 1819, und die Venus mit einem von Hrn. \textsc{Pastorff} beobachteten Flecken dar.
\par\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\GaussNewcommand{\GaussVIGathering}[1]{%
  \fancypagestyle{gaussVIGathering}{%
    \fancyhf{}%
    \GaussNewcommand{\headrulewidth}{0pt}%
    \GaussNewcommand{\footrulewidth}{0pt}%
    \fancyfoot[C]{\makebox[\textwidth][l]{%
      \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
      {\normalsize\bfseries\textls[90]{#1}}\hspace*{.18\textwidth}}}%
  }%
  \thispagestyle{gaussVIGathering}%
}
\thispagestyle{empty}
\noindent\SourceLeaf{634}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BRAMBILLA.\enspace EFFEMERIDI ASTRONOMICHE.\par}%
\makebox[12mm][r]{{\large\bfseries 629}}\par\medskip
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 64. Seite 633..637. 1823 April 21.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Effemeridi Astronomiche di Milano per l'anno \textup{1823} calcolate da} \textsc{Enrico Brambilla}. \emph{Con Appendice.} Mailand 1822. Die Ephemeriden selbst 112 Seiten, der Anhang 88 Seiten Octav.

Man ist von den Mailändischen Ephemeriden längst gewohnt, dass sie mit einigen Aufsätzen ausgestattet sind, welche ihnen einen über das Jahr ihrer Erscheinung ausreichenden Werth geben und sie auch für solche Personen interessant machen, die nicht in dem Fall sind, von dem astronomischen Kalender Gebrauch zu machen. Von letzterm brauchen wir nichts zu sagen, als dass seine beifallswürdige Einrichtung unverändert geblieben ist: der Anhang enthält folgende Aufsätze.

Geographische Lage einiger von Mailand aus sichtbarer Berge von \textsc{Barnabas Oriani}. Dieser hochverdiente Astronom theilt uns hier ein Verzeichniss von 49 Punkten in Oberitalien und der Schweiz mit, welches ihre Breite und Länge, ihre relative Lage gegen die Cathedrale von Mailand, und ihre Höhe über der Meeresfläche enthält. Diese Bestimmungen sind grösstentheils auf die Messungen gegründet, welche die Mailänder Astronomen in den Jahren 1788---1791 auf Befehl des Oesterreichischen und in den Jahren 1803---1806 auf Befehl des Italienischen Gouvernements ausgeführt haben. Diese Messungen haben sich nicht bis zum Meere hin erstreckt, die Höhenbestimmungen sind daher nur relative gewesen, und ihrer Reduction auf die Meeresfläche ist die barometrische Höhenbestimmung von Mailand untergelegt. Bei einigen Bestimmungen des Verzeichnisses liegen Messungsoperationen aus der neuesten Zeit zum Grunde, welche hier etwas umständlicher mitgetheilt und von besonderm Interesse sind. Der Monte Viso im Piemontesischen wurde durch Messungen von Turin und Mailand aus niedergelegt, von welchem letztern Orte er 96380 Toisen (25 geographische Meilen) entfernt ist; die von beiden Orten aus gemachten Höhenmessungen vereinigen sich am besten, wenn man die terrestrische Refraction zu 0.08 der Krümmung des terrestrischen Bogens annimmt, und die Höhe über der Meeresfläche wird demzufolge von \textsc{Oriani} zu 1968 Toisen angesetzt. Die Höhenbestimmung des Monte Cimone in den Apenninen, unweit Lucca, zu 1112 Toisen, ist besonders merkwürdig, da sie sich auf unmittelbare Messung der Depression des Meereshorizonts gründet, und zwar sowohl des Mittelländischen als des Adriatischen Meeres: diese Messungen sind von \textsc{Brioschi} im Jahr 1817 ausgeführt. Die Höhe des Monte Rosa wird zu 2385, die des Finsterarhorn zu 2203, die des Simplon zu 1805 Toisen angesetzt. --- Nachrichten von den im Jahre 1822 ausgeführten Operationen, um die Längenunterschiede mehrerer Oerter in Italien, durch Pulversignale auf dem Monte Cimone, zu bestimmen, von \textsc{Francesco Carlini}. Durch die Triangulirungen in Frankreich und den Oestreichischen Staaten wird man, wenn sie vollendet und verknüpft sein werden, in den Besitz der Messung eines überaus grossen Bogens des mittlern Parallelkreises kommen, der vom Atlantischen Meere bis Orsova gegen 24 Grad betragen wird. Wie wichtig diese Messungen durch Verbindung mit zweckmässigen astronomischen Operationen für die vollkommenere Kenntniss der Gestalt der Erde werden können, fällt in die Augen. Die Beschaffenheit der Landstriche selbst, durch welche dieser Bogen geht, ist den Operationen, durch welche der Längenunterschied der Endpunkte bestimmt werden muss, besonders günstig, da auf dieser Strecke so viele hohe Berge liegen, die eine ungeheuer weite Aussicht beherrschen, so dass man mit einer verhältnissmässig sehr kleinen Anzahl von Zwischenpunkten wird ausreichen können. Ein erster Versuch dieser Art wurde schon im Sept. 1821 gemacht, indem der Längenunterschied zwischen der Mailänder Sternwarte und dem Hospiz auf dem Mont Cenis durch Pulversignale auf der 1792 Toisen hohen und 86000 Toisen von Mailand entfernten Rocca Melone bestimmt wurde. Man wünschte, aufgemuntert durch den glücklichen Erfolg dieses Versuchs, zu einer\par
\GaussVIGathering{133}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{635}%
\makebox[12mm][l]{{\large\bfseries 630}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent umfassendern Verbindung fortzuschreiten. Die Französischen Geographen brachten dazu einen kühnen Plan in Vorschlag, nach welchem man vermittelst dreier Zwischenpunkte, nemlich des oben erwähnten Monte Viso, des Monte Cero bei Padua und des Monte Maggiore im Friaul in Einer Nacht die Verbindung zwischen der Ostküste des Adriatischen Meeres und des Mont d'Or bei Clermont mitten in Frankreich bewirken zu können meinte. Man stand jedoch wieder davon ab, weil man die Schwierigkeiten für zu gross hielt. Es ist noch ungewiss, ob der Monte Viso überhaupt zu ersteigen ist, noch mehr, ob man auf seiner höchsten steilen Spitze während der Nacht einen Aufenthalt machen kann. Und gesetzt auch, dass diese Schwierigkeiten sich überwinden liessen, fürchtet man, dass das Licht von Pulverblitzen bei der ungeheuern Entfernung vom Monte Cero (50 geogr. Meilen) selbst den stärksten Fernröhren unsichtbar bleiben würde (Nach diesen Aeusserungen scheint dieser riesenhafte Plan noch nicht unbedingt aufgegeben zu sein; allein Ref. findet aus den Angaben für die Höhen dieser beiden Punkte und für ihre Entfernung, dass sie gar nicht einer über den physischen Horizont des andern erhoben sein können; ohne diesen Umstand würde sich den beiden letzten Schwierigkeiten durch die Anwendung grosser Heliotrope begegnen lassen). Man entschloss sich daher einstweilen zu einer beschränktern Operation, indem man auf dem Monte Cimone im Anfang Mai 1822 mehrere Nächte hindurch Pulversignale geben liess, die auf dem Monte Cero, in Mailand und auf verschiedenen andern italienischen Sternwarten beobachtet werden sollten. Allein das ungünstige Wetter vereitelte den Erfolg dieser Operationen in der Hauptsache; weder in Mailand noch auf dem Monte Cero wurden die Pulversignale gesehen. In Parma, Modena, Bologna und Florenz wurden sie indessen beobachtet; allein die zum Theil beträchtlichen Unterschiede der Resultate von denjenigen Längendifferenzen, welche die geodätischen Operationen gegeben hatten, scheinen zu beweisen, dass die Zeitbestimmung nicht an allen diesen Orten die nöthige Genauigkeit hatte. Ganz besonders merkwürdig ist noch, dass Hr. \textsc{Carlini} aus seinen Beobachtungen mit einem 18zolligen \textsc{Reichenbach}'schen Repetitionskreise die Polhöhe von Parma um $22^{\prime\prime}6$ grösser gefunden hat, als sie sich aus der geodätischen Verbindung mit Mailand ergeben hat. Da sich ähnliche Anomalien bei mehrern andern Oertern Oberitaliens schon früher gezeigt haben, so ist es schwer, deren Realität in Zweifel zu ziehen, und es ist sehr zu wünschen, dass alle Hauptdreiecke der Oestreichischen Triangulirungen bald vollständig bekannt gemacht werden mögen. --- Die übrigen Artikel des Anhangs enthalten noch: die von \textsc{Angelo Cesaris} in den Jahren 1817 und 1818 beobachteten Oppositionen des Uranus; die von demselben Astronomen beobachteten Oppositionen des Jupiter und Saturn im Jahr 1821; beobachtete Sternbedeckungen und Jupiters-Trabanten-Verfinsterungen von \textsc{Hallaschka} in Prag; Beobachtungen des ersten Cometen von 1822 von demselben; endlich die meteorologischen Beobachtungen in Mailand vom Jahre 1820 von A. \textsc{Cesaris}.

\par\bigskip
\hypertarget{native-635-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 2. Seite 17..24. 1824 Januar 3.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr \textup{1826} nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen, Beobachtungen und Nachrichten. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, \emph{Königl. Astronom u. s. w.} Berlin 1823. Bei dem Verfasser und in Commission bei Ferd. Dümmler. 256 Seiten in Octav, nebst einer Kupfertafel.

Mit diesem Jahrgange fängt das zweite halbe Hundert in einer Reihe an, wodurch zur Verbreitung astronomischer Kenntnisse in Deutschland viel beygetragen ist, und der wir noch langen Fortgang\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{636}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE.\enspace ASTRONOMISCHES JAHRBUCH.\par}%
\makebox[12mm][r]{{\large\bfseries 631}}\par\medskip
\noindent unter der Leitung des würdigen Herausgebers wünschen. Unter den Ereignissen am Himmel im Jahre 1826, die ein allgemeineres Interesse haben, zeichnen wir eine totale Mondfinsterniss (am 14. November), eine partiale Sonnenfinsterniss (am 29. November) und eine Bedeckung des Saturn vom Monde (am 16. Februar) aus.

Die Abhandlungen und Nachrichten im Anhange nehmen 168 Seiten ein. Zuerst einige Resultate aus der Triangulirung im Königreiche Hannover von Hrn. Hofr. \textsc{Gauss}. Es wird hier zuerst die geographische Lage von 22 ausgewählten Punkten mitgetheilt, wie sie, aus dem vorläufigen Anschlusse an die von \textsc{Zach}'sche Basis, im Herbst 1822 abgeleitet ist. Wir können hier die Bemerkung hinzufügen, dass der seitdem ausgeführte Anschluss an die von Hrn. \textsc{Schumacher} in Holstein gemessene Grundlinie, diese Resultate gar nicht bemerkbar abändert; nur die nordlichern Breiten werden ein Zehntheil einer Secunde vermindert. Die drei Thürme in Hildesheim, welche in diesem Verzeichniss ohne Namen vorkommen, können jetzt namhaft gemacht werden: der erste ist der Andreas-, der zweite der Michaelis-, der dritte der Jacobi-Thurm. Dann die Uebersicht der aus den gegenseitigen Zenithdistanzen auf 28 Linien in dem Dreieckssystem gefolgerten terrestrischen Refractionen. Das Mittelverhältniss der Krümmung des terrestrischen Bogens zu der beobachteten ganzen Refraction ist wie 1 zu 0.1306. Durch die im Jahr 1823 neuhinzugekommenen Messungen wird das Resultat noch ein wenig kleiner, nemlich wie 1 zu 0.1278. Dieses Resultat ist bedeutend kleiner, als das Verhältniss, welches man bisher anzunehmen pflegte, wo man die halbe Refraction (gewöhnlich, obgleich nicht ganz richtig, schlechtweg Refraction genannt) zu 0.08 der Krümmung des irdischen Bogens ansetzte. Inzwischen scheint jene Bestimmung, wo bei den Beobachtungen fast durchgängig Heliotroplicht den Zielpunkt abgegeben hat, und wo so viele grosse Distanzen vorkommen (die grösste ist $11\tfrac{1}{2}$ Meile) mehr Zutrauen zu verdienen, als andere, bei denen das Visiren auf terrestrische Zielpunkte schon an sich keine so grosse Genauigkeit in den beobachteten Zenithdistanzen verstattete, und wo überdies die Entfernungen gewöhnlich viel kleiner waren. Bei kleinen Entfernungen sind, auch nach diesen Erfahrungen, die Anomalien immer am grössten, und besonders in den Vormittagsstunden, um Mittag und in den frühern Nachmittagsstunden, wo, jenen zufolge, an sonnigen Sommertagen in flachen Gegenden und bei kleinern Entfernungen, das nahe über den Erdboden wegstreichende Licht gewöhnlich eine negative Refraction erleidet. --- Beiträge zu geographischen Längenbestimmungen aus beobachteten Sonnenfinsternissen und Sternbedeckungen von Hrn. Prof. \textsc{Wurm}. --- Beobachtungen von Planeten-Oppositionen, Verfinsterungen der Jupiterstrabanten und Sternbedeckungen, angestellt auf der Sternwarte in Wilna von Hrn. \textsc{Sniadecky}. --- Verschiedene Beobachtungen des Hrn. \textsc{Rümker} in Paramatta: die wichtigsten derselben, nemlich die des \textsc{Enke}'schen Cometen im Juni 1822, sind bereits im 26. Stück dieser Blätter Jahrgang 1823 [S. 442 d. B.] mitgetheilt. --- Der hierauf folgende interessante Aufsatz des Hrn. Dr. \textsc{Olbers} berührt die erhabenste Seite der Astronomie, die Frage nemlich, ob das Weltall Grenzen habe, oder nicht. Bei dem Bewusstsein unsers Unvermögens, den Schleier aufzuheben, welcher dieses Geheimniss deckt, beschäftigen wir uns doch gern mit der Aufklärung solcher Zweifel, welche die Annahme, das Weltall sei unendlich, mit unsern sonstigen Einsichten in Widerspruch zu stellen scheinen könnten. Auf einen solchen Zweifel, wenigstens an der unendlichen Anzahl von Sonnen, führt die Erwägung, dass, bei Annahme derselben, \emph{jede} vom Auge ausgehende Richtung irgendwo in kleinerer oder grösserer Ferne auf einen Sonnenkörper treffen, und daher das ganze Himmelsgewölbe in nirgends unterbrochenem Sonnenglanz erscheinen würde. Dieser Schluss ist an sich vollkommen richtig: allein ein gleichförmiger Glanz würde nur dann Statt finden können, wenn der Weltraum absolut durchsichtig wäre, und also das Licht, indem es ihn durchdringt, gar nichts an Intensität verlöre. Diese Voraussetzung ist aber durchaus unerwiesen und in der That schon an sich höchst unwahrscheinlich. Hr. Dr. \textsc{Olbers} zeigt nun, dass eine\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{637}%
\makebox[12mm][l]{{\large\bfseries 632}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent verhältnissmässig nur sehr geringe Undurchsichtigkeit angenommen zu werden braucht, um den scheinbaren Widerspruch der Erfahrung mit einer unendlichen Zahl von Sonnen aufzuheben. Ist die Schwächung des Lichts auf seinem Wege vom Sirius zu uns nur $\frac{1}{800}$, so würde eine hohle Kugel mit einem Halbmesser von, 30000 Siriusweiten, in deren Mitte wir uns befänden und deren ganze innere Fläche Sonnenglanz ausströmte, uns nur $\frac{1}{700000}$ so hell erscheinen, als der Himmelsgrund in einer heitern Vollmondsnacht, also gewiss gar keinen merklichen Eindruck auf unsere Augen hervorbringen. --- Fixsternverzeichniss von Hrn. \textsc{Pond}, mitgetheilt von Hrn. Prof. \textsc{Tralles}. Der Sinn dieses Verzeichnisses und der daraus gezogenen Folgerung ist uns nicht ganz verständlich. --- Fortgesetzte Nachrichten über den \textsc{Pons}'schen (\textsc{Enke}'schen) Cometen von Hrn. Prof. \textsc{Enke}. Die neuen Beobachtungen dieses Weltkörpers im Jahre 1822 bestätigen das schon aus den frühern folgende merkwürdige Phänomen, dass neben den durch die Planetenstörungen erklärbaren Veränderungen der Umlaufszeit noch eine successive Abnahme derselben, die von einem Umlauf zum andern jetzt etwas über drei Stunden beträgt, Statt findet. Wahrscheinlich haben wir hierin die erste sichere Erfahrung von dem wirklichen Dasein eines Widerstandes, welchen die Cometen bei ihrer Bewegung im Weltraume erleiden. Hoffentlich wird dieser Weltkörper schon bei seiner nächsten Annäherung zur Sonne im August 1825 wieder in Europa beobachtet werden können; wenigstens wird über den Platz, wo er zu suchen sein wird, nach der Bearbeitung des eben so geschickten als unermüdeten Rechners, gar keine Ungewissheit Statt finden. --- Astronomische Beobachtungen auf der Prager Sternwarte von den Hrn. \textsc{David} und \textsc{Bittner}; ähnliche Beobachtungen in Kremsmünster von Hrn. \textsc{Derflinger} und in Prag von Hrn. \textsc{Hallaschka}. --- Originalbeobachtungen des dritten Cometen von 1822 von Hrn. Dr. \textsc{Olbers}. --- Einige mechanische Untersuchungen über die Entstehungen der Cometenschweife von Hrn. Dr. \textsc{Lehmann}. Dass alle Versuche, diesen räthselhaften Gegenstand befriedigend zu erklären, bisher ohne erheblichen Erfolg gewesen sind, darf uns nicht wundern. Erfahrungen von einer solchen Bestimmtheit, dass daraus scharfe Resultate zur Grundlage strenger Rechnungen gewonnen werden könnten, fehlen uns gänzlich; über die Beschaffenheit der dabei thätigen Kräfte wissen wir wenig gewisses, und die strenge mathematische Behandlung des Erfolgs von hypothetisch angenommenen Kräften hat sehr grosse Schwierigkeiten. Dieser Versuch des Hrn. \textsc{Lehmann}, die Cometenschweife blos aus den bekannten Kräften, ohne Zuziehung von Repulsivkräften zu erklären, bleibt zwar (wie alle andern versuchten Erklärungen) auch noch viel zu sehr an der Oberfläche des Problems, und hält sich noch viel zu sehr an inadäquate Vorstellungen im Allgemeinen, als dass sich so auch nur über die Möglichkeit einer Erklärung auf diesem Wege absprechen liesse; indessen ist er nicht ohne sinnreiche Ansichten, und man kann nicht läugnen, dass jenes auch von den bisherigen Versuchen mit Repulsivkräften gilt, deren Nothwendigkeit noch nicht als entschieden betrachtet werden darf. --- Astronomische Beobachtungen auf der königl. Sternwarte in Berlin im Jahre 1822. --- Ein stärker vergrössernder Ocular-Ansatz für achromatische Fernröhre, erfunden von Hrn. W. \textsc{Kitchner} in London, So viel man aus der sehr unvollständigen und unklaren Angabe schliessen kann, besteht die Erfindung nur darin, die Oculargläser gegen einander beweglich zu stellen, um damit veränderliche Vergrösserungen zu erhalten. --- Beobachtungen und Elemente des Cometen vom September 1822 von Hrn. \textsc{Rümker} in Paramatta. Diese Beobachtungen gehen bis gegen die Mitte des November, also beträchtlich weiter, als die Europäischen, und verdienen daher, mit diesen verbunden zu werden. Ferner Beobachtung des Merkur-Durchganges am 5. November 1822 von demselben. --- Geographische Ortsbestimmungen in der Altmark und anderen Grenzen von Hrn. Musik-Director \textsc{Stöpel} in Tangermünde. Dieses schätzbare Verzeichniss enthält 134 Ortsbestimmungen nach trigonometrischen Messungen, die sich an die Dreiecksseite in der grossen von \textsc{Müffling}'schen Triangulirung von Magdeburg zum Hagelsberg anschliessen. Wir hätten gewünscht, dass Hr. \textsc{Stöpel} zugleich einiges über seine Hülfsmittel und seine\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{638}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries BODE.\enspace ASTRONOMISCHES JAHRBUCH\par}%
\makebox[12mm][r]{{\large\bfseries 633}}\par\medskip
\noindent Beobachtungsart mitgetheilt und sich nicht blos deswegen auf ein auswärts unbekanntes Provinzialblatt bezogen hätte. --- Beobachtung einer Sternbedeckung von Mars, von Hrn. Pr. \textsc{Tralles}, um so merkwürdiger, je seltener solche Erscheinungen sind. Der Stern wurde nach seinem Austritt erst in einer Entfernung von mehr als einem Planetendurchmesser wieder sichtbar, anfangs sehr schwach, dann aber schnell an Licht zunehmend; das Fernrohr hatte $3\tfrac{1}{2}$ Zoll Oeffnung. Hr. \textsc{Tralles} schliesst daraus auf das Dasein einer bedeutenden Marsatmosphäre. --- Ueber die von Hrn. G. R. \textsc{Pastorf} entdeckte Photosphäre der Planeten von Hrn. \textsc{Ritz}. Hr. \textsc{Ritz} erklärt diese Erscheinung aus einer doppelten Reflexion zwischen den Objectivlinsen. Rec. hat immer dieselbe Ansicht gehabt und sich durch Rechnung nach den wirklichen Dimensionen von \textsc{Frauenhofer}'schen Fernröhren überzeugt, dass diese durch die gedachte Reflexion ein solches Phänomen, wie das beobachtete ist, erzeugen müssen. Eine wesentliche Bedingung der Entstehung ist, dass die Krümmungen der beiden einander zugekehrten Flächen \emph{beinahe} gleich sein müssen, wie es bei der Construction der \textsc{Frauenhofer}'schen Objective wirklich der Fall ist. --- Bemerkungen über den vorigen Gegenstand von Hrn. Justiz-Commissionsrath \textsc{Kunovsky}. Hr. \textsc{Kunovsky} gibt der Erklärungsart des Hrn. \textsc{Ritz}, dessen Aufsatz vor dem Abdruck ihm zur Einsicht mitgetheilt zu sein scheint, seinen Beifall; Rec. gesteht indessen, dass ihm vorgekommen ist, als habe Hr. \textsc{Kunovsky} den Geist der Erklärung nicht richtig aufgefasst, da beinahe alles was er als eine Bestätigung anführt, wenn man es als factisch bewiesen ansehen dürfte, in Widerspruch damit stehen oder wenigstens einer ganz anderen besondern Erklärung bedürfen würde. Hr. \textsc{Kunovsky} behauptet, die Erscheinung mit \emph{allen} Fernröhren, die er auf die Probe gestellt hat, bemerkt zu haben, obgleich bekannt ist, dass die englischen Objective ganz anders construirt sind, als die \textsc{Frauenhofer}'schen; er findet die Lichtsphäre bei verschiedenen Fernröhren nahe der Oeffnung des Objectivs proportional, was im Geist der obigen Erklärung nur von \emph{Einem und demselben} Fernrohre gilt, insofern dem Objectiv bald eine grössere, bald eine geringere Oeffnung gelassen wird; bei verschiedenen Fernröhren, deren Dimensionen ungleich, aber in \emph{allen} Stücken einander proportional wären, müsste die Lichtsphäre durchaus gleich gross erscheinen; endlich hat Hr. \textsc{Kunovsky} bei Anwendung von viel stärkern Vergrösserungen die Lichtsphäre des Jupiter, wie es sein muss, viel blässer werden sehen, während die Lichtsphäre von $\alpha$ in der Leyer durch stärkere Vergrösserung fast gar nichts von ihrer Helligkeit verloren haben soll, was auch wiederum mit obiger Erklärung unverträglich sein würde. Sehr brauchbar ist übrigens die von Hrn. \textsc{Kunovsky} angedeutete Prüfung der Reinheit des Glases der Objective. --- Aus einem Schreiben des Hrn. Prof. \textsc{Bürg} werden einige Resultate seiner neuern Untersuchungen über die Mondstheorie mitgetheilt. --- Fragmente zur Erklärung des Aratus, von Hrn. Prof. \textsc{Schaubach}. --- Beobachtung der totalen Mondfinsterniss am 26. Januar 1823 und einer Sternbedeckung von Hrn. \textsc{Rümker} im Paramatta. --- Einige Beobachtungen auf der Dorpater Sternwarte. --- Aehnliche auf der Sternwarte in Krakau von Hrn. Prof. \textsc{Leski}. --- Ueber die astronomische Strahlenbrechung von Hrn. Prof. \textsc{Bessel}. --- Astronomische Nachrichten von Hrn. Prediger \textsc{Luthmer} in Hannover; \textsc{Herschel}'s Grabschrift. --- Neue Elemente der Junobahn von Hrn. Prof. \textsc{Nicolai}. Dies sind die sehr schätzbaren Resultate einer mühsamen, auf Quadraturen gegründeten Berechnung der Störungen, welche Jupiter seit 1804 auf die Bewegung der Juno ausgeübt hat, und der Discussion von 15 seit der Entdeckung beobachteten Oppositionen. Diese werden durch die Rechnung mit vieler Genauigkeit dargestellt. Die noch übrig bleibenden kleinen Unterschiede ist Hr. \textsc{Nicolai} geneigt einer von ihm vermutheten Unzulänglichkeit des \textsc{Newton}'schen Gravitationsgesetzes zuzuschreiben, indem er es nemlich für möglich hält, dass bei gleicher Entfernung Jupiter eine andere Attraction auf die Sonne als auf die Juno ausübt. Für absolut unmöglich kann man freilich eine solche auch schon von andern aufgestellte Hypothese nicht erklären, allein sehr unwahrscheinlich ist sie doch schon deswegen, weil es factisch bewiesen ist, dass die Attraction der Sonne auf alle Haupt- und Nebenplaneten\par
\GaussVIGathering{134}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{639}%
\makebox[12mm][l]{{\large\bfseries 634}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent gleich gross ist, eben so wie die Gravitation der verschiedensten Körper auf der Erdoberfläche gegen die Erde: nach Rec. Ansicht, darf man daher zu einer der Analogie so sehr widersprechenden Voraussetzung nur dann erst seine Zuflucht nehmen, wenn dafür entscheidende Beweise vorhanden sind, was bis jetzt keinesweges der Fall ist. --- Beobachtete Sternbedeckungen auf der Wiener Sternwarte von Hrn. Prof. \textsc{Littrow}. --- Verzeichniss von 795 Doppelsternen aus Hrn. \textsc{Struve}'s Astr. Beobachtungen, Band 3. --- Unter den kürzeren astronomischen Nachrichten und Bemerkungen findet sich auch noch manches interessante, obwohl sich über verschiedene Artikel noch Erinnerungen machen liessen. So sieht z. B. Rec. nicht recht ein, in wie fern der Umstand, dass bei dem \textsc{Halley}'schen Cometen die Unterschiede der beobachteten Umlaufszeiten \emph{untereinander} viel grösser sind, als bei dem \textsc{Enke}'schen Cometen, einen Beweis von den grossen Fortschritten der Beobachtungskunst und des Calculs geben soll, so unläugbar letztere an sich sind. Selbst dass der Unterschied zwischen der \emph{berechneten} Umlaufszeit und der beobachteten bei dem \textsc{Halley}'schen Cometen viel grösser war, als bei dem \textsc{Enke}'schen, beweist an sich noch wenig für die Fortschritte des Calculs, da die Umstände bei beiden Cometen so sehr verschieden waren.

\par\bigskip
\hypertarget{native-639-lower}{}
\expandafter\def\csname HistoricalNoteText35\endcsname{Der Collimationsfehler des Königsberger Meridiankreises beträgt beinahe 2 Grad. Gewöhnlich bringen die Künstler bei den Instrumenten Vorrichtungen an, die Collimationsfehler wegzuschaffen: der Astronom weiss es ihnen keinen Dank. Dass an einigen Meridiankreisen das Fadennetz auch im verticalen Sinn beweglich ist, hat man nicht wie eine Vollkommenheit anzusehen.\hfill G.}
\expandafter\def\csname HistoricalNoteText36\endcsname{Bei der ersten Beobachtung habe ich mich an den Stundenwinkel gehalten, da die Rectascension offenbar durch einen Druck- oder Schreibfehler entstellt ist, und anstatt $357^{\circ}\,49^{\prime}\,14^{\prime\prime}5$ sein sollte $357^{\circ}\,49^{\prime}\,4^{\prime\prime}5$.}
\begin{center}\small Astronomische Nachrichten. Band III. Nr. 53. Seite 77..84. 1824 März 3.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}
\begin{center}\emph{Ehrenrettung.}\end{center}

In einem der letzten Stücke der in Genua erscheinenden Correspondance Astronomique ist der Professor \textsc{Pasquich} angeklagt, diejenigen Positionen des Cometen von 1821, welche in Nr. 2 der Astr. Nachr. abgedruckt sind, nicht aus Beobachtungen am Aequatoreal, wie \textsc{Pasquich} selbst versichert hat, abgeleitet, sondern sie erdichtet, d. i. aus Elementen berechnet zu haben. Zur Begründung dieser Anklage wird nicht etwa behauptet, dass an den Tagen, für welche die Cometen-Positionen bekannt gemacht waren, auf der Ofener Sternwarte gar nicht, oder dass unrichtig beobachtet wäre, sondern im Gegentheil, der Ankläger ist selbst ein Theilnehmer an den Beobachtungen gewesen, und er bringt selbst einen Theil der Originalbeobachtungen aus \textsc{Pasquich}'s eigner vom Notarius beglaubigten Handschrift bei. Auch beweiset und, genau genommen, behauptet der Ankläger nicht einmal, dass aus den Originalbeobachtungen, wenn sie richtig und vollständig reducirt würden, andere Positionen folgten, als die von \textsc{Pasquich} bekannt gemachten. Worauf ist denn also, wird man fragen, eine Anklage gegründet, wodurch der Untergebene seinen Vorgesetzten als eines Verbrechens schuldig darstellt, welches das entehrendste ist, das einem Astronomen vorgeworfen werden kann? Lediglich darauf, dass das Instrument gar nicht berichtigt gewesen sei, dass aus Beobachtungen an einem nicht berichtigten Instrumente keine richtigen Positionen abgeleitet werden können, und dass also die von \textsc{Pasquich} bekannt gemachten Positionen, deren Richtigkeit sofort durch die Rechnung des Dr. \textsc{Ursin} bestätigt war, auf eine unredliche Art fingirt sein müssten.

Es bedarf für Astronomen blos dieser einfachen Darstellung, oder einer nur einigermassen aufmerksamen Durchlesung der Anklage selbst, um einzusehen, dass diese durchaus aller Begründung ermangelt. Jeder Astronom weiss, dass aus Beobachtungen an einem nicht berichtigten Instrumente ebenso zuverlässige Positionen abgeleitet werden können, wie aus Beobachtungen an einem vollkommen berichtigten. Man bestimmt die Grösse der Abweichungen des Instruments vom vollkommen berichtigten Zustande durch schickliche Beobachtungen und bringt die daraus folgenden Correctionen bei allen andern Beobachtungen in Rechnung. Der Calcul ist allemal die schärfste Berichtigungsart. Ob die Cor-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{640}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PASQUICH.\enspace EHRENRETTUNG.\par}%
\makebox[12mm][r]{{\large\bfseries 635}}\par\medskip
\noindent rectionen einige Secunden oder einige Minuten betragen, ist für die Ge\-nauigkeit der Resultate gleichgültig. Nicht um dieser willen, sondern der Bequemlichkeit wegen, zieht man im Allgemeinen vor, nur mit kleinen Berichtigungen zu thun zu haben, und bei den immer gleich viel wirkenden 'Abweichungen ist auch hieran so viel wie gar nichts gelegen\HistoricalNote{35}.

Die Behauptung des Anklägers, man könne aus Beobachtungen an einem nicht berichtigten Instrumente keine richtige Positionen ableiten, läuft demnach nur auf ein Geständniss hinaus, welches keines Commentars bedarf. Seinem Vorgesetzten, der seit langer Zeit als Mathematiker vortheilhaft bekannt ist, konnte natürlich eine Correctionsrechnung nicht schwer fallen, die ja im Bereich eines nur einigermassen geübten Anfängers ist.

Wenn man die Anklage nur oberflächlich liest, könnte man vielleicht glauben, dass das Instrument sehr weit von dem vollkommen berichtigten Zustande entfernt gewesen sei. Allein

\emph{Erstens} folgt dies nicht aus den angeblichen Beweisen. Es wird erzählt, dass einst in der Dämmerung \textsc{Pasquich} den Cometen mit dem Aequatoreal nicht finden konnte, als der Ankläger ihn schon im Cometensucher sah. Dies beweist gar nichts. Der Comet konnte wirklich im Felde, und doch, eben wegen der Dämmerung, mit der starken Vergrösserung noch nicht erkennbar sein, als ein lichtstarker Cometensucher mit schwächerer Vergrösserung ihn schon zeigte; eben so beweisen des Anklägers Rechnungen, die er über die Beobachtungen geführt hat, an sich noch gar nichts für eine mangelhafte Berichtigung: in der That hätte er mit \emph{solchen} Rechnungen eine Abweichung finden müssen, wenn gar keine vorhanden war. Er vernachlässigt nemlich ganz die Refraction und macht sich, in seiner Art, lustig über \textsc{Pasquich}'s Versicherung, diese bei der Reduction der Beobachtungen berücksichtigt zu haben, die nach des Anklägers Behauptung im Maximum weder bei der Differenz der Rectascensionen, noch bei der der Declinationen auf zwei Secunden steigen könne. Wusste der Ankläger auch diese leichte Rechnung nicht zu führen? Die Differenz beträgt am 27sten Februar bei beiden über eine Minute.

\emph{Zweitens} aber lässt sich wirklich aus den aufgestellten Beobachtungen hinreichend erkennen, dass die Abweichung des Instruments keinesweges so enorm gross gewesen ist.

Die wenigen Beobachtungen von $\gamma$ Pegasi, welche der Ankläger zu unserer Kenntniss gebracht hat, sind zwar unzulänglich zu einer scharfen und vollständigen Bestimmung der Corrections-Elemente des Instruments; sie reichen aber hin, um zu beweisen, dass die Abweichungen nicht so gross sind, um das Auffinden von Sternen zu erschweren; sie reichen ferner hin, um die Cometenbeobachtungen selbst sehr nahe zu reduciren. Ich theile die Resultate meiner darüber geführten Rechnung mit desto grösserem Vergnügen mit, da daraus mit aller nur zu wünschenden Evidenz hervorgeht, dass die Beschuldigung mehr als grundlos, dass sie falsch ist.'

Die Discussion aller 5 Beobachtungen von $\gamma$ Pegasi gab mir
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l r@{}}
Entfernung des Pols des Instruments vom wahren Weltpol & $=5^{\prime}\;5^{\prime\prime}56$\\
Stundenwinkel des erstern . . . . . . . . . . . & $212^{\circ}\;27^{\prime}\;27^{\prime\prime}$\\
Correction des Index für den Stundenwinkel . . . . . & $3^{\prime}\;41^{\prime\prime}57$\\
für die Declination . . . . . . . . . . . . . . & $4\;57.55$
\end{tabular}\end{center}

Ob und wie viel die optische Axe von dem Parallelismus mit dem Declinationskreise, und dieser von der Verticalität zum Aequatorskreise abweiche, lässt sich aus den Beobachtungen Eines Sterns nicht\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{641}%
\makebox[12mm][l]{{\large\bfseries 636}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent bestimmen; auf die Reduction der Cometenörter kann 'dies aber bei der geringen Verschiedenheit der Declinationen keinen bemerkbaren Einfluss haben.

Die 5 Beobachtungen von $\gamma$ Pegasi werden mit diesen Elementen folgendermaassen
dargestellt:

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}

\end{center}

Wendet man dieselben Elemente zur Reduction der Cometenbeobachtungen an, so erhält
man

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\emph{Für den Stundenwinkel}
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\emph{Für die Declination}
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

Für jeden, welcher im astronomischen Calcul kein Fremdling ist, müssen diese
Abweichungen der klarste Beweis sein, dass \textsc{Pasquich}'s Positionen wirklich
aus den Beobachtungen durch gehörige Reductions-Rechnung abgeleitet waren.
Freilich enthält, wie vorhin gezeigt, die ganze Anklage gar keinen Grund, dies zu
bezweifeln; freilich ist, auch ganz abgesehen von dieser Anklage, gar kein Grund zu
einem solchen Zweifel vorhanden, der in sich selbst schon darum ungereimt wäre,
weil es viel weniger Arbeit kostet, die wirklichen Beobachtungen zu reduciren, als
die Cometenörter aus Elementen zu berechnen. Allein diesmal giebt wirklich die
Beobachtung selbst den evidentesten Beweis des ächten Ursprunges der von
\textsc{Pasquich} bekannt gemachten Cometenpositionen. Für die meisten Leser wird
schon die Geringfügigkeit der oben gefundenen Abweichungen ein solcher Beweis
sein; allein ein viel\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{642}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries PASQUICH.\enspace EHRENRETTUNG.\par}%
\makebox[12mm][r]{{\large\bfseries 637}}\par\medskip
\enlargethispage{1pt}
\noindent stärkerer liegt noch in ihrem \emph{regelmässigen Gange}. Unsre Reductionselemente können bedeutend
verschieden sein von den wahren; das wird einigen, obwohl immer nur einen kleinen, Einfluss auf die
Cometenpositionen haben müssen. Die Vergleichung der Resultate der Rechnung nach zwei verschiedenen
Systemen von Reductionselementen, auf eine und dieselbe Reihe von Beobachtungen angewandt, wird
also kleine Unterschiede zeigen, aber Unterschiede, die nothwendig einem regelmässigen Gange
folgen. Die Vergleichung von Positionen hingegen, die aus Elementen berechnet wären, mit solchen,
die aus wirklichen Beobachtungen abgeleitet sind, würde Unterschiede geben, die in Rücksicht des
Absoluten von den Fehlern der Elemente, und in Rücksicht des Relativen von den unordentlichen
Beobachtungsfehlern (verbunden mit den etwa absichtlich und willkührlich angebrachten kleinen
Abänderungen, wenn man solche annehmen wollte) die sichere Spur zeigen müssten, und es wäre mehr
als ein Wunder, wenn jemand, der so unvernünftig wäre, nach Elementen Positionen zu erdichten,
während er gute leicht zu reducirende Beobachtungen vor sich hat, bei einem solchen thörichten
Betruge solch eine Quinterne aus dem Glückstopfe zöge, dass er haarscharf dasselbe träfe, was ihm
die Reduction seiner Beobachtungen gegeben haben würde. Wie gross übrigens die Regelmässigkeit in
dem Gange der obigen Unterschiede ist, wird man am besten übersehen, wenn man die
Reductionselemente nicht aus den Beobachtungen von $\gamma$ Pegasi sondern aus denen des Cometen
selbst, verglichen mit den bekannt gemachten Positionen, ableitet, und zwar nur aus zwei
Beobachtungen des Cometen, um dann nachzusehen, wie die dritte damit harmonirt. Man findet auf diese Weise\HistoricalNote{36}:

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l r@{}}
Abstand des Pols des Instruments vom wahren Weltpole & $2^{\prime}\;32^{\prime\prime}41$\\
Stundenwinkel des erstern . . . . . . . . . . & $170^{\circ}\;25\;17^{\prime\prime}$\\
Correction des Index für den Stundenwinkel . . . & $-3\;23.47$\\
Correction des Index für die Declination . . . . . & $-1\;34.38$
\end{tabular}\end{center}

Die auf ähnliche Art wie oben ausgeführte Reduction der Beobachtungen des Cometen gibt hienach

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{r | r r | r | r r | r}
 & \multicolumn{2}{c|}{Stundenwinkel} & nach \textsc{Pasquich} & \multicolumn{2}{c|}{Declination} & nach \textsc{Pasquich} \\
\hline
Febr. 22 & $74^{\circ}\,44^{\prime}$ & $8^{\prime\prime}99$ & $74^{\circ}\,44^{\prime}\,9^{\prime\prime}$ & $14^{\circ}\,38^{\prime}$ & $9^{\prime\prime}82$ & $14^{\circ}\,38^{\prime}\,10^{\prime\prime}$ \\
26 & $81$ & $6\ \ 32.98$ & $81\ \ 6\ \ 33$ & $14$ & $23\ \ 13.36$ & $14\ \ 23\ \ 13$ \\
27 & $85$ & $10\ \ 10.03$ & $85\ \ 10\ \ 10$ & $14$ & $18\ \ 44.81$ & $14\ \ 18\ \ 45$ \\
\end{tabular}\end{center}

also wirklich \emph{vollkommene} Uebereinstimmung, da \textsc{Pasquich} keine Brüche von Secunden
angesetzt hat.

Dieses System von Reductionselementen stellt die Beobachtungen von $\gamma$ Pegasi,
wenn auch nicht ganz so nahe, wie das obige, doch immer noch nahe genug dar: die Unterschiede
werden

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{r | r | r}
 & \shortstack{im Stunden-\\winkel} & \shortstack{in der\\Declination} \\
\hline
Febr. 20 & $+3^{\prime\prime}51$ & $-0^{\prime\prime}39$ \\
22 & $+12.47$ & $-10.32$ \\
22 & $+4.08$ & $-9.82$ \\
27 & $+10.81$ & $-11.42$ \\
27 & $-6.80$ & $-5.10$ \\
\end{tabular}\end{center}

Die von \textsc{Pasquich} wirklich angewandten Reductionselemente kennen wir nicht; sie können
bedeutend verschieden sein von den eben angeführten, da es zu misslich ist, aus den Correctionen auf\par
\GaussVIGathering{135}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{643}%
\makebox[12mm][l]{{\large\bfseries 638}}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries ANZEIGE.\par}%
\makebox[12mm][r]{}\par\medskip
\noindent deren Elemente zurückzuschliessen, zumal da wir die Correctionen wegen des Instruments nicht von der Refraction getrennt aus den bekannt gemachten Datis erhalten können, und \textsc{Pasquich} vermuthlich die Refractionen nach andern Tafeln und vielleicht nach andern Methoden berechnet hat. Auch gehört die Frage, ob die Reductionselemente, welche \textsc{Pasquich} angewandt hat, die möglich genauesten gewesen sind, gar nicht zur Sache; oder vielmehr, diese Frage blos aufwerfen, heisst schon, \textsc{Pasquich} von der ihm gemachten Beschuldigung frei sprechen. Indessen erkläre ich gern, dass ich gar keinen Grund sehe, zu bezweifeln, dass \textsc{Pasquich} seine Reductions-Elemente mit gutem Vorbedacht aus wahrscheinlich viel zahlreichern und vielleicht ganz andern Beobachtungen abgeleitet habe, da eben aus obiger Berechnung selbst vollkommen erhellt, dass \textsc{Pasquich} wirklich seine Beobachtungen als absolute und nicht als Differential-Beobachtungen reducirt hat.

Ich habe bisher die Sache blos in wissenschaftlicher Beziehung betrachtet, wie könnte man aber unterlassen, sie auch aus dem Gesichtspunkte der Ehre und Rechtlichkeit anzusehen und ganz die gerechte Indignation zu theilen, die der edle \textsc{Olbers} so treffend ausgesprochen hat!

\noindent Göttingen 1824 März 3. \hfill C.\,F.\ \textsc{Gauss}.

[Handschriftliche Bemerkung: \textsc{Daniel Kmeth}, geb. zu Bries (Brezno Bamja) in Ungarn 1783 Jan. 15, starb in Kaschau 1825 Juni 20.]

\par\bigskip
\hypertarget{native-643-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 80. Seite 793..796. 1824 Mai 17.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an \textup{1826}. Publiée par le bureau des longitudes.} Paris 1823. Bei Bachelier. Die stehenden Artikel 216 Seiten, die Zusätze 110 Seiten. gr. 8.

Zie Zusätze zu diesem Jahrgange bestehen in folgenden Artikeln. Uebersicht der astronomischen Beobachtungen, die in den Jahren 1820..1822 auf der Marseiller Sternwarte angestellt sind von \textsc{Gambart} d.\,J. Die Marseiller Sternwarte ist bisher mit wenigen und mittelmässigen Instrumenten versehen gewesen, und Hr. \textsc{Gambart} hat sich daher mit Recht auf solche Beobachtungen beschränkt, die diesem Umstande angemessen sind. Der fast immer heitere Himmel von Marseille ist besonders einladend zum Aufsuchen neuer Cometen, und das Glück, welches dabei früher den dadurch berühmt gewordenen \textsc{Pons} so sehr begünstigt hat, scheint auch \textsc{Gambart} treu zu bleiben, der von den drei Cometen des Jahrs 1822 einen ganz zuerst, und einen wenigstens ohne von der frühern Entdeckung in Marlia zu wissen, selbst entdeckt hat. \textsc{Gambart}'s schätzbare Beobachtungen dieser beiden Cometen sind hier mit aller Ausführlichkeit, die man wünschen konnte, abgedruckt. Auch an dem zweiten Cometen des Jahrs 1822 hat \textsc{Gambart} zwei Beobachtungen gemacht, die um so schätzbarer sind, da dieser Comet übrigens nur noch von \textsc{Caturegli} in Bologna beobachtet ist. Die übrigen Beobachtungen bestehen in Verfinsterungen von Jupiterstrabanten, Sternbedeckungen und der Mondsfinsterniss vom 2. August 1822. --- Ueber die Vertheilung der Wärme in einem homogenen Ringe, dessen Dicke überall dieselbe ist, und der sich in einem Raume befindet, in dessen verschiedenen Punkten ungleiche Temperatur Statt hat [von \textsc{Poisson}]. Obgleich dieser schöne Aufsatz, wegen der feinen mathematischen Behandlung, hauptsächlich den Geometer interessirt, so ist er doch auch nicht ohne Interesse für die praktische Astronomie, insofern Kreis-Instrumente sich beim Beobachten nicht selten in solchen Umständen befinden, wie hier zum Grunde gelegt\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{644}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\footnotesize\bfseries CONNAISSANCE DES TEMS.\par}%
\makebox[12mm][r]{{\large\bfseries 639}}\par\medskip
\noindent sind, und es wünschenswerth ist, von der daraus entstehenden Defiguration der Instrumente bestimmte Vorstellungen zu erhalten. --- Ueber die Geschwindigkeit des Schalles [von \textsc{Poisson}]; eine eben so gründliche als lichtvolle Darstellung der durch \textsc{Laplace} zuerst vollendeten Theorie dieses Gegenstandes: die Benutzung des Verhältnisses der specifischen Wärme der Luft bei gleichbleibendem Druck zu der specifischen Wärme bei gleichbleibendem Volumen, wie solches aus dem interessanten Versuche von \textsc{Clement} und \textsc{Delorme} hervorgeht, bringt die Theorie der Geschwindigkeit des Schalles mit den Resultaten der Erfahrung in beinahe vollkommene Uebereinstimmung. --- Beobachtungen des ersten und dritten Cometen vom Jahr 1822 auf der Pariser Sternwarte, der letztere war von Hrn. \textsc{Bouvard} selbst, obwohl einige Tage später als von \textsc{Pons} und \textsc{Gambart}, entdeckt. --- Resultate aus Beobachtungen mit unveränderlichen Pendeln berechnet von Hrn. \textsc{Mathieu}. Der Schiffslieutenant \textsc{Duperrey}, welcher in den Jahren 1822 und 1823 mit der Corvette Lacoquille eine Reise um die Welt machte, führte zwei unveränderliche Pendel mit sich, deren Schwingungen vor der Abreise in Paris, und von Hrn. \textsc{Duperrey} bei einer Landung auf den Malouinen beobachtet wurden. Da die südliche Breite der letztern nur $2^{\circ}\,41^{\prime}$ grösser ist, als die nördliche Breite von Paris, so lässt sich aus diesen Versuchen, die übrigens mit vieler Sorgfalt discutirt sind, eigentlich nur das folgern, dass sie mit einer Abplattung von $\frac{1}{308}$ nicht im Widerspruch sind. Wichtiger sind die hier gleichfalls berechneten Versuche mit einem unveränderlichen Pendel, welche \textsc{Brisbane} und \textsc{Rümker} zuerst in London und nachher in Paramatta auf Neuholland angestellt haben, und aus denen hier die Abplattung $\frac{1}{206}$ berechnet wird. --- Ueber die Wirkung des Mondes auf die Atmosphäre, von Hrn. \textsc{de Laplace}. Seit dem Jahr 1815 wird auf der Pariser Sternwarte die Barometerhöhe täglich viermal, nemlich Vormittags um 9 Uhr, Mittags, Nachmittags 3 Uhr und 9 Uhr beobachtet. Die tägliche Variation des Barometerstandes tritt aus den zufälligen Schwankungen doch so bestimmt hervor, dass der Unterschied zwischen dem Stande Vormittags 9 Uhr und Nachmittags 3 Uhr, nach seinem Mittelwerthe für jeden einzelnen Monat während sechsjähriger Beobachtungen auch nicht ein einzigesmal sein Zeichen geändert hat (im Mittel ist dieser Unterschied 0.801 Millimeter, und zwar die vormittägige Höhe die grössere). Dies veranlasste den Versuch, aus einer zweckmässigen Auswahl dieser Beobachtungen auch den Einfluss des Mondes auf den Barometerstand auszumitteln. Es wurden, zu diesem Zwecke, die Beobachtungen in der Nähe der Syzygien mit denen in der Nähe der Quadraturen verglichen; das Resultat dieser Vergleichung war eine kleine periodische Ungleichheit, deren Periode ein halber Mondstag ist, und deren Maximum nur 0.0272 Millimeter beträgt, und am Tage der Syzygien um $3^{\rm u}18^{\rm m}36^{\rm s}$ Statt findet. Da in den numerischen Theil dieser Untersuchung einige Unrichtigkeiten eingeschlichen zu sein scheinen, so wurde Ref. hiedurch und durch das Interesse des Gegenstandes veranlasst, diese Rechnungen theils schärfer, theils nach andern Methoden zu wiederholen. Das Resultat ist aber fast dasselbe, wie das von \textsc{Laplace} erhaltene; Ref. findet nemlich das Maximum 0.0269 Millimeter, dessen Zeit $3^{\rm u}11^{\rm m}49^{\rm s}$, und den mittlern bei der ersten Bestimmung zu befürchtenden Fehler 0.0264 Millimeter. --- Den Beschluss dieses Jahrganges macht ein kleiner Aufsatz von Hrn. \textsc{Puissant} über die Berechnung der mit einem Repetitions-Theodolithen gemessenen Azimuthe. Das hier vorgeschlagene Verfahren ist nicht neu, sondern im wesentlichen ganz einerlei mit dem, welches Hr. \textsc{Soldner} in den Denkschriften der Münchner Akademie für 1813 abgehandelt hat, und worüber auch unsre Blätter Jahrg. 1815 S. 449 ff. [S. 587 d. B.] nachgesehen werden können.

\clearpage
\endgroup

\clearpage
\begingroup\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{645}%
\makebox[12mm][l]{\large\bfseries 640}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\medskip

\begin{center}\small Göttingische gelehrte Anzeigen. Stück 23. Seite 225..227. 1825 Februar 7.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tables de la lune, formées par la seule théorie de l'attraction, et suivant la division de la circonférence en \textup{400} degrés. Par le Baron \textup{\textsc{de Damoiseau}}, Lieutenant Colonel etc.} Paris 1824. Bei Bachelier 90 Seiten in 4.

So gross die Vollkommenheit ist, welche die Mondstafeln durch die Arbeiten von \textsc{Tobias Mayer}, \textsc{Bürg} und \textsc{Burckhardt} erhalten haben, so blieb ihr empirischer Ursprung doch gewissermaassen ein Vorwurf für die theoretische Astronomie. Die Genauigkeit, mit welcher man die Ungleichheiten der Mondsbewegung aus dem Princip der allgemeinen Schwere bisher ableiten konnte, blieb noch bedeutend hinter derjenigen zurück, welche man auf empirischem Wege erreicht hatte. Es war hier durch geschicktes Angreifen sehr verwickelter analytischer Rechnungen und durch sorgfältiges unermüdetes Durchführen derselben noch ein ehrenvoller Kranz zu erringen. Die Pariser Akademie munterte dazu auf, indem sie diese Rechnungen zum Gegenstand einer Preisaufgabe machte, und veranlasste dadurch die erfolgreichen Arbeiten von \textsc{Damoiseau}, \textsc{Carlini} und \textsc{Plana}. Hoffentlich werden wir bald die theoretischen Untersuchungen dieser verdienten Astronomen erhalten. Zuerst haben wir hier vor uns die auf \textsc{Damoiseau}'s Entwickelungen gegründeten Tafeln, die schon deren glücklichen Erfolg beurkunden.

Die Einrichtung dieser Tafeln weicht von der bisher gebrauchten darin ab, dass für die Länge des Mondes in der Ekliptik und für die Horizontal-Parallaxe sämmtliche Argumente der Zeit proportional sich ändern, während für die Breite die durch die Ungleichheiten schon verbesserte Länge zum Grunde liegt. Durch jene Einrichtung wird zwar die Convergenz bedeutend vermindert, und eine grössere Anzahl von Gleichungen erforderlich (sie sind für die Länge in 46 Tafeln gebracht, mit Einfluss zweier für die Störungen durch die Venus und den Jupiter), allein durch den ganz gleichförmigen Gang, welchen jetzt alle Rechnungen haben, wird dieses wohl ziemlich compensirt, obwohl das Zusammenfassen vieler kleiner Gleichungen in Tafeln mit doppelten Eingängen beim Gebrauch doch immer etwas unbequemes hat. Hätten die Tafeln mit doppelten Eingängen ganz vermieden werden sollen, so würde bei der Länge die Anzahl allen Tafeln auf 67 gestiegen sein. Die Benutzung der von \textsc{Carlini} in seinen Sonnentafeln gewählten Einrichtungen, die tägliche Aenderung der gleichförmig wachsenden Argumente zu ihrer Einheit anzunehmen, würde wohl den Gebrauch der Tafeln um vieles erleichtern.

Um die Genauigkeit, welche durch \textsc{Damoiseau}'s Mondstheorie erreicht ist, beurtheilen und mit der der frühern Tafeln vergleichen zu können, ist am Schluss des Werks die Vergleichung von 50 Beobachtungen, die während eines anderthalbjährigen Zeitraums 1802 und 1803 auf der Greenwicher Sternwarte angestellt sind, mit den \textsc{Bürg}'schen, \textsc{Burckhardt}'schen und \textsc{Damoiseau}'schen Tafeln beigefügt. Der blosse Anblick zeigt schon, dass die letzten die Beobachtungen nicht schlechter darstellen, als die erstern. Um indessen ein bestimmteres Urtheil fällen zu können, hat Ref. sich die Mühe gegeben, daraus den sogenannten mittlern Fehler abzuleiten, welcher sich
\begin{center}
\begin{tabular}{l|c|c}
bei den Tafeln von & in der Länge & in der Breite \\
\hline
Bürg & $5^{\prime\prime}80$ & $9^{\prime\prime}18$ \\
Burckhardt & $5.37$ & $7.82$ \\
Damoiseau & $5.23$ & $7.12$ \\
\end{tabular}
\end{center}
\noindent ergeben hat. So viel sich also aus dieser verhältnissmässig noch kleinen Anzahl von
Vergleichungen schliessen lässt, hat jetzt wirklich die Theorie dem Empirismus den Rang
abgewonnen. Ein nicht ganz\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{646}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries OBSERVATIONS ASTRONOMIQUES.}%
\makebox[12mm][r]{\large\bfseries 641}\par\medskip
\noindent unbeträchtlicher Theil der Abweichungen mag übrigens wohl den Beobachtungen selbst zuzuschreiben sein; allein nachdem die Bahn einmal so weit gebrochen ist, scheint die Hoffnung nicht eitel zu sein, dass durch unermüdetes Fortschreiten auf demselben Wege die Vollkommenheit der Tafeln noch immer mehr vergrössert und die Darstellung der Mondsbewegung fast mit derselben Schärfe, deren die verfeinerte Beobachtungskunst fähig ist, erreicht werden wird.

\par\bigskip
\hypertarget{native-646-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 129. Seite 1281..1284. 1826 August 14.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Observations astronomiques faites à l'observatoire royal de Paris, publiées par le bureau des longitudes.} Paris 1825. Bei Bachelier. 402 Seiten in Folio.

Die Beobachtungen, welche auf der Pariser Sternwarte in den Jahren 1800..1809 angestellt sind, sind in den Bänden der Connaissance des tems 1808..1812 und 1823..1825 bekannt gemacht; die spätern sollen nach einem Beschluss des Bureau des longitudes besonders gedruckt werden, und der vorliegende erste Band enthält, mit Ausschluss der Beobachtungen am dreifussigen \textsc{Reichenbach}'schen Repetitionskreise, diejenigen, die in den Jahren 1810..1819 von vier Beobachtern, den Hrn. \textsc{Bouvard}, \textsc{Arago}, \textsc{Mathieu} und \textsc{Nicollet} angestellt sind. Die zu den Beobachtungen angewandten Instrumente werden in der Einleitung beschrieben. Das Mittagsfernrohr, angefangen von \textsc{Ramsden} und vollendet von \textsc{Berge}, wurde im August 1803 aufgestellt. Es hat $7\frac{1}{2}$ Fuss Brennweite und 4 Zoll Oeffnung; die Länge der Axe ist 4 Fuss; die Vergrösserung nicht ganz eine hundertmalige. Seitenbeweglichkeit des Oculars und Beleuchtung durch die Axe, wie jetzt allgemein gewöhnlich ist. Zur Berichtigung des Mittagsfernrohrs sind zwei Meridianzeichen errichtet, das nördliche in der Entfernung von 1364 Meter auf dem Palais du Luxembourg, das südliche an einer Pyramide in der Ebne von Montrouge, 1840 Meter entfernt. Zu Zielpunkten dienen kreisrunde Löcher in Metallplatten, die in horizontaler Richtung verschiebbar sind, von $2\frac{1}{4}$ Zoll $\cdot$ Durchmesser; das nördliche projicirt sich gegen eine dahinter gestellte weissgefärbte Platte von Eisenblech, das südliche gegen den Himmel; die Durchmesser erscheinen $9^{\prime\prime}07$ und $7^{\prime\prime}1$ gross. Verticalfäden sind fünf, deren Zwischenräume als genau gleich angesehen und von Sternen im Aequator in $17^{\rm s}36$ durchlaufen werden; aus welcher Materie sie bestehen, wird nicht erwähnt. Die Beobachtungen an diesem Instrumente nehmen mehr als die Hälfte des Bandes ein; ihre Gegenstände sind die Sonne, der Mond, und die meisten Planeten und die \textsc{Maskelyne}'schen Fixsterne, selten andere; von den Cometen von 1811 und 1819 kommen einige untere Culminationen vor. Was übrigens die Beobachtungen selbst betrifft, so werden die Forderungen, die die neuere Astronomie an selbstständige Beobachtungen mit Instrumenten von so ausgezeichneten Dimensionen macht, nicht ganz befriedigt; sie bieten keine zureichende Mittel dar, zur Untersuchung, mit welchem Grade von Genauigkeit die Meridianzeichen in der Mittagsfläche sich befinden; bei der geringen Entfernung dieser Zeichen und der grossen Brennweite des Fernrohrs müssen sie mit grosser Parallaxe gegen die Fäden und geringer Deutlichkeit erscheinen. .Dazu kommt, dass sie im Ganzen nicht oft zur Prüfung angewandt sind, z. B. im Jahre 1810, nachdem in den frühern Monaten öfters bemerkt ist, dass der Nebel gehindert habe sie zu sehen, zum ersten Male den 11. Mai. Wenn die ungünstige Localität die Benutzung der Meridianzeichen so selten verstattete, so wäre eine häufige Beobachtung von Circumpolarsternen doppelt nothwendig gewesen; allein nur selten ist einmal der Polarstern, und noch seltener sind aufeinanderfolgende Culminationen\par
\noindent{\small VI.}\hfill{\small 136}\hspace*{.18\linewidth}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{647}%
\makebox[12mm][l]{\large\bfseries 642}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\medskip
\noindent oberhalb und unterhalb des Pols beobachtet. Die Horizontalität der Axe ist zwar öfters geprüft; allein Mittel zur Prüfung, ob die beiden Zapfen gleiche Dicke haben, was man selbst bei den Instrumenten von den ersten Künstlern nicht voraussetzen darf, fehlen gänzlich. Auch die Rechtwinklichkeit der optischen Axe zur Drehungsaxe ist selten geprüft. Beobachtungen von Sternbedeckungen, die in diesem Tagebuche der Beobachtungen am Mittagsfernrohr eingeschaltet sind, kommen in grosser Anzahl vor; man muss um so mehr bedauern, dass die angeführten Umstände immer einige kleine Ungewissheit in der Bestimmung der absoluten Zeit zurücklassen, da die Astronomen gewohnt sind, die Angabe der geographischen Länge immer auf die Pariser Sternwarte zu beziehen.

\begingroup\rightskip=0pt plus 1em Den zweiten Abschnitt des Werks machen die Beobachtungen an $7\frac{1}{2}$fussigen \textsc{Bird}'schen Mauerquadranten aus. Das Fernrohr ist gleichfalls $7\frac{1}{2}$ Fuss lang, hat $2\frac{1}{4}$ Zoll Oeffnung und vergrössert 70..80 Mal. Die Beobachtungsgegenstände sind dieselben, wie am Mittagsfernrohr. Den Collimationsfehler hat man für eine Anzahl von Punkten aus zahlreichen Beobachtungen von Fixsternen zu bestimmen gesucht, indem man für deren Declinationen ein Mittel aus den Angaben mehrerer Astronomen zum Grunde legte. Es ist überflüssig, den Rang anzudeuten, welchen die Beobachtungen mit diesem Instrumente bei dem gegenwärtigen Zustande der praktischen Astronomie haben. Dieser Quadrant dient für die südliche Hälfte des Meridians; an der Nordseite ist ein zweiter fünffussiger von \textsc{Sisson} aufgehängt, derselbe, welchen einst \textsc{Lalande} in Berlin gebrauchte. Der vorliegende Band enthält jedoch keine Beobachtungen mit diesem Instrumente. --- Seit dem Jahr 1823 ist ein Mauerkreis von \textsc{Fortin} im Gebrauch, dessen Beschreibung wir im nächsten Bande zu erwarten haben.\par\endgroup

Der dritte Abschnitt enthält die Beobachtungen an der parallactischen Maschine von \textsc{Bellet}, welche in einem abgesonderten Theile der Sternwarte aufgestellt ist. Die Durchmesser der beiden Kreise derselben sind 13 Zoll. Das Fernrohr hat drei Fuss Länge, beinahe $2\frac{1}{2}$ Zoll Brennweite und vergrössert 40..50 Mal. Die Beobachtungen betreffen theils die in dem Zeitraum von 1810..1819 erschienenen Cometen, theils den Mondsflecken Manilius, behuf einer Untersuchung der Libration des Mondes, deren sehr schätzbare Resultate bekanntlich schon vor mehreren Jahren in der Connaissance des tems bekannt gemacht sind. Dieses Instrument ist im Jahre 1823 an die Sternwarte in Marseille abgegeben, und statt desselben ein grosses Aequatoreal von \textsc{Gambey} aufgestellt, dessen Beschreibung im nächsten Bande folgen soll.

\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-647-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 201. Seite 2001..2004. 1826 December 18.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Observations of the apparent distances and positions of \textup{380} double and triple stars made in the years \textup{1821}, \textup{1822} and \textup{1823}, and compared with those of other astronomers.} London 1825. By \textsc{J. F. W. Herschel} and \textsc{James South}. 412 Seiten in 4., nebst 4 Kupfertafeln.

\emph{Observations of the apparent distances and positions of \textup{458} double and triple stars made in the years \textup{1823}, \textup{1824} and \textup{1825}.} Ebendaselbst 1826. By \textsc{James South}. 391 und XVIII Seiten in 4.

Die Geschichte der Astronomie lässt uns oft bemerken, \raisebox{.9ex}{.}dass wichtige unerwartete Aufschlüsse aus Beobachtungen erhalten wurden, die lange vorher mit mühsamem Fleiss, ohne einen solchen Erfolg zu ahnen, angestellt und aufgezeichnet waren. Die Doppelsterne sind ein merkwürdiges Beispiel dieser Art. Vor \textsc{Herschel} kannte man zwar schon eine, obwohl vergleichungsweise nur kleine, Anzahl von Doppelsternen, doch ohne sie einer besondern Aufmerksamkeit zu würdigen, indem man von der Mei-
\par\clearpage\thispagestyle{empty}
\fancyhead[L]{}
\SourceLeaf{648}
\noindent\makebox[12mm][l]{\large\bfseries }\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries HERSCHEL AND SOUTH. OBSERVATIONS OF DOUBLE STARS.}\makebox[12mm][r]{\large\bfseries 643}\par\nobreak\medskip\noindent nung ausging, dass das Phänomen eines Doppelsterns nur das Spiel eines Zufalls sei, der zwei Fixsterne mit unserm Sonnensysteme beinahe in einerlei Richtung gestellt habe, wobei die wirklichen Entfernungen im allgemeinen sehr ungleich sein möchten. \textsc{Herschel} machte zuerst auf die Vortheile aufmerksam, die die fortgesetzte Beobachtung eines Doppelsterns für die Bestimmung der jährlichen Parallaxe gewähren könnte, eine Methode, deren Brauchbarkeit offenbar ganz von jener Voraussetzung abhängig ist. \textsc{Herschel} zeichnete bei seiner Durchmusterung des gestirnten Himmels alle ihm vorkommenden Doppelsterne auf, beobachtete die gegenseitigen Stellungen mit vieler Genauigkeit, und brachte so ein Verzeichniss von mehr als 700 Doppelsternen und vielfachen Sternen zusammen, unter denen freilich viele sind, denen man wegen der beträchtlichen Entfernung der einzelnen Sterne von einander den Namen Doppelsterne nur uneigentlich beilegen kann, obwohl die Natur der Sache, in Rücksicht auf diese Entfernung, scharfe Grenzen zu ziehen nicht verstattet.

Zwanzig Jahre später unterwarf \textsc{Herschel} die Doppelsterne einer neuen Revision und bemerkte bei vielen derselben in der gegenseitigen Stellung der einzelnen Sterne solche Veränderungen, welche zu der Ueberzeugung führten, dass die frühere Ansicht einer zufälligen Bildung der Doppelsterne nicht allgemein zulässig, und dass wenigstens viele derselben \emph{wirklich} nahe zusammenstehende Sternpaare sein möchten, die nach bestimmten in den Naturkräften gegründeten Gesetzen sich um einander bewegen.

Diese höchst wichtige Folgerung erhielt durch die so sehr grosse Anzahl von Doppelsternen, welche am Himmel bemerkt werden, eine sehr verstärkte Wahrscheinlichkeit. Man kann aber dreist behaupten, dass es eigentlich alles dessen kaum bedurft hätte, um die frühere Voraussetzung in ihrer Blösse zu zeigen. In der That, wenn wir z. B. nur den einen Doppelstern, Castor, in Erwägung nehmen, welcher aus zwei Sternen besteht, die an Helligkeit nicht sehr viel verschieden, beide etwa zur dritten Grösse gehörig, ungefähr fünf Secunden von einander abstehen, so finden wir die Wahrscheinlichkeit der Bildung eines solchen Doppelsterns unter Voraussetzung einer ganz zufälligen Vertheilung sämmtlicher Fixsterne bis zur dritten Grösse auf der Himmelskugel so ausserordentlich klein, dass wir im gewöhnlichen Leben, bei Ereignissen, wo etwas ähnliches Statt findet, es für ungereimt halten, an einer \emph{nicht} zufälligen Entstehung zu zweifeln. Unmöglich ist es freilich nicht, dass unter der grossen Menge der Doppelsterne vielleicht einige von zufälliger Entstehung sein mögen; aber man muss nothwendig annehmen, dass $\cdot$die meisten der näher zusammenstehenden wirklich zusammengehörende Systeme bilden, deren gegenseitige Bewegungen ein neues Feld von interessanten Beobachtungen eröffnet haben. Diese Bewegungen sind aber so langsam, dass bei den meisten selbst in einem Menschenalter die Verrückung nur gering ist: doch haben sich auch einige Doppelsterne gefunden, wo dieselbe verhältnissmässig schon in sehr kurzen Fristen sichtbar wird, und auf alle Fälle ist klar, dass es um den künftigen Jahrhunderten den Stoff zu höchst erweiterter Kenntniss des Weltgebäudes vorzubereiten, von grosser Wichtigkeit ist, die Doppelsterne von Zeit zu Zeit einer neuen Revision zu unterwerfen.

Dies haben nun die Herren \textsc{Herschel} d. J., Sohn des berühmten Beobachters, und \textsc{South} in den vorliegenden Werken auf eine musterhafte Art gethan. Das erstere Werk enthält diejenigen Beobachtungen, welche diese beiden Astronomen gemeinschaftlich, mit einem fünffussigen und einem siebenfussigen Aequatoreal angestellt haben; das zweite diejenigen, welche der letztere Astronom allein, theils mit beiden Instrumenten in England, theils mit dem siebenfussigen Aequatoreal in Frankreich, in einer zu Passy interimistisch errichteten Sternwarte, gemacht hat. Wir haben hier also einen reichen Schatz von Beobachtungen über 838 Doppelsterne aus den Jahren 1821..1825, und zugleich ihre Zusammenstellung mit den frühern Beobachtungen des ältern \textsc{Herschel} zum Theil aus dem handschriftlichen Nachlass berichtigt und ergänzt, und den nicht minder schätzbaren von \textsc{Struve}. Bei den meisten Doppelsternen sind die bisher beobachteten Veränderungen in den Stellungen zwar nur klein, wenn gleich entschie-
\par\clearpage\thispagestyle{empty}
\fancyhead[L]{}
\SourceLeaf{649}
\noindent\makebox[12mm][l]{\large\bfseries 644}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries ANZEIGE.}\makebox[12mm][r]{\large\bfseries }\par\nobreak\medskip\noindent den: die Umlaufszeit einer Sonne um die andere wird im Allgemeinen nach Jahrhunderten gemessen. Inzwischen finden sich bei manchen schon so bedeutende Aenderungen, dass wir dadurch eine genäherte Vorstellung von der Grösse der Periode erhalten; bei dem merkwürdigen Sterne 61 Schwan z. B. hat die Veränderung des Richtungswinkels vom J. 1753 bis 1825 schon 53 Grad betragen; bei Castor von 1759 bis ebendahin 63 Grad; bei $\sigma$ Krone, seit 1781, 90 Grad; bei $\xi$ im grossen Bär in derselben Zwischenzeit 259 Grad; bei 70 Ophiuchus seit 1779 sogar 302 Grad. Der beschränkte Raum verbietet uns, noch manches andere Merkwürdige auszuheben, von Sternen, die früher doppelt erschienen und gegenwärtig einander vollkommen decken; von dreifachen Sternen, die Ein System bilden und sich gegenseitig bewegen; von Sternen, die zwölf Minuten von einander abstehend doch sehr wahrscheinlich nur Ein System bilden u. dergl. [S. Neue Aussicht zur Erweiterung u. s. f. oben S. 181. \textsc{S\raisebox{.9ex}{.}chering}.]

\par\medskip
\hypertarget{native-649-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 160. Seite 1585..1588. 1827 October 6.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical observations made at Göttingen from \textup{1756} to \textup{1761} by \textup{\textsc{Tobias Mayer}}. In two parts. Published by order of the commissioners of latitude.} London 1826. Die erste Abtheilung 92 Seiten, die zweite 62 Seiten in Folio.

Nach siebenzig Jahren ist den Beobachtungen des grossen Göttinger Astronomen \textsc{Tobias Mayer} noch die Auszeichnung zu Theil geworden, auf Kosten einer ausländischen Behörde, welche die grossen ihr zu Gebote stehenden Mittel gern zum Vortheil der Astronomie anwendet, gedruckt zu werden. Die Handschrift der Beobachtungen von den Jahren 1757..1761 war schon vor langer Zeit in den Besitz des Herrn von \textsc{Zach} gekommen, und von diesem der englischen Commission für die Meereslänge mitgetheilt: die Handschrift der Beobachtungen des ersten Jahres befand sich noch in dem Archiv der hiesigen königl. Societät und wurde zu dem beabsichtigten Abdrucke hergeliehen.

Der bei weitem grösste Theil der Beobachtungen ist an dem \textsc{Bird}'schen Mauerquadranten gemacht. \textsc{Mayer} hatte sein Hauptaugenmerk auf die Verfertigung des Verzeichnisses der Zodiakalsterne gerichtet, und die Beobachtungen dieser Sterne sind daher auch der Hauptinhalt des Tagebuchs. Sie fangen mit dem 8. Februar 1756 an; zuerst bis zum 23. Mai finden sich blos die Durchgangszeiten, und zwar schon auf den mittlern Faden reducirt; vom 23. Mai an hingegen erscheinen die Beobachtungen vollständig im Originale. Die Beobachtungen des Jahrs 1756 füllen die ganze erste Abtheilung aus; der Jahrgang 1757 nimmt in der zweiten Abtheilung 35 Seiten ein; dann 6 Seiten bis in die Mitte des Jahrs 1758. Hiermit hören eigentlich \textsc{Mayers} Beobachtungen am Mauerquadranten fast ganz auf; am 5. April 1759 übergab er sein Verzeichniss der Zodiakalsterne der Königlichen Societät. Aus den ersten Tagen des Mais 1759 Beobachtungen des \textsc{Halley}'schen Cometen an einem parallactisch aufgestellten Fernrohr. Aus dem Juni und Juli 1760 Beobachtungen am Mauerquadranten von \textsc{Mayers} würdigem Schüler \textsc{Niebuhr}; endlich vom 6. Juni 1761 die Beobachtung des Durchganges der Venus durch die Sonne. Neben den Beobachtungen der Zodiakalsterne finden wir, in den ersten Jahren, noch sehr viele Beobachtungen der Sonne, mehrere von der Venus und dem Monde, und einige wenige vom Mars, Jupiter und Saturn, auch verschiedene Sternbedeckungen.

Man sieht aus diesem Inhalt, dass eine neue von Grund aus gemachte Bearbeitung dieser Beobachtungen keine so umfassende Ausbeute liefern könnte, wie die gleichzeitigen Beobachtungen von \textsc{Bradley} durch \textsc{Bessels} vortreffliche Bearbeitung gegeben haben. \textsc{Mayer} hatte sich ein beschränktes Haupt-
\par\clearpage\thispagestyle{empty}
\fancyhead[L]{}
\SourceLeaf{650}
\noindent\makebox[12mm][l]{\large\bfseries }\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries CONNAISSANCE DES TEMS.}\makebox[12mm][r]{\large\bfseries 645}\par\nobreak\medskip\noindent ziel vorgesetzt, die Anfertigung eines Zodiakalsternenverzeichnisses, und dieses hat er selbst auf seine Beobachtungen gegründet. Auch darf nicht übersehen werden, dass die Dürftigkeit von \textsc{Mayer}'s Hülfsmitteln, für die Reduction der Beobachtungen als absoluter, grosse Hindernisse in den Weg legt, und dass uns jetzt die Kenntniss von einigen Nebenhülfsmitteln, die er noch benutzte, abgeht. \textsc{Mayer} hatte kein Mittagsfernrohr; die Reduction der am Mauerquadranten beobachteten geraden Aufsteigungen setzt die Kenntniss der unregelmässigen Abweichungen des Instruments vom Meridian voraus, wozu \textsc{Mayer} auch correspondirende Sonnenhöhen an einem kleinen beweglichen Quadranten benutzte; allein nur von zwei Tagen finden wir diese aufbewahrt. Aehnliche Schwierigkeiten finden sich bei den Zenithdistanzen. \textsc{Mayer} hatte keinen Zenithsector. Eine zuverlässige Kenntniss des Collimationsfehlers konnte daher nur durch Umhängen erlangt werden, und dies Umhängen ist nur Einmal geschehen. Alle vor dem Umhängen beobachteten Zenithdistanzen verlieren noch durch die von \textsc{Mayer} selbst gemachte Bemerkung an Zuverlässigkeit, dass der Centralzapfen lose sitzend befunden wurde. Es liessen sich noch mehrere andere Bemerkungen beifügen, wozu aber hier nicht der Ort ist.

Dagegen werden noch oft einzelne Fälle eintreten können, wo es den Astronomen sehr willkommen sein wird, die Originalbeobachtungen benutzen zu können, wenn auch nur als Differentialbeobachtungen. Bekanntlich hat schon einmal die Handschrift den grossen Nutzen geleistet, eine frühe Beobachtung des Uranus zu liefern, den \textsc{Mayer} am 25. Sept. 1756 unbewussterweise als Fixstern beobachtete.

In der Einleitung sind noch zwei Aufsätze der Opera inedita wieder abgedruckt, nemlich \textsc{Mayer}'s Vorlesung Observationes astronomicae quadrante murali habitae, und \textsc{Lichtenberg}'s Bemerkungen über das von \textsc{Mayer} gebrauchte Thermometer; und am Schluss findet sich ein vom Hrn. Prof. \textsc{Bessel} eingeliefertes Druckfehlerverzeichniss zu \textsc{Bradley}'s Beobachtungen.

\par\medskip
\hypertarget{native-650-lower}{}
\expandafter\def\csname HistoricalNoteText37\endcsname{Gegenwärtige Anzeige ist im August v. J. geschrieben.}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 6. Seite 49..56. 1828 Januar 10.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an \textup{1829}. Publiée par le bureau des longitudes.} Paris 1826. Bei Bachelier. 382 S. gr. Octav. 

Die Einrichtung des astronomischen Kalenders ist noch unverändert dieselbe, wie in den frühern Jahrgängen. Das Verzeichniss der geographischen Längen und Breiten, welches gegen 2000 Oerter enthält, möchte einer strengen Revision oder Umarbeitung bedürftig sein, welche auch nach einer, in den letzten Jahrgängen stehend gewordenen Bemerkung, vom Längenbureau einer besondern Commission aufgetragen ist, und deren Resultate wir in Kurzem zu erwarten haben. --- Die \emph{Zusätze} füllen 163 Seiten und enthalten folgende Artikel. Tafel zur Abkürzung der Berechnung der mit Hülfe des Polarsterns beobachteten Polhöhen und Azimuthe von \textsc{Puissant}. Zur Berechnung dieser nicht unbequemen Hülfstafeln haben die astronomischen Beobachtungen, die an vielen Punkten des trigonometrischen Netzes für die neue Karte von Frankreich angestellt sind, Veranlassung gegeben. Sie beziehen sich auf keine bestimmte Declination, und würden daher auch für Beobachtungen anderer vom Pole nicht zu weit entfernter Sterne, ausser dem Meridian, sich anwenden lassen. --- Bericht an die K. Academie der Wissenschaften über einen Aufsatz des Hrn. \textsc{Puissant}, die Bestimmung der Gestalt der Erde aus geodätischen und astronomischen Messungen betreffend, von \textsc{Legendre} und \textsc{Mathieu}. Der Aufsatz bezieht sich zunächst auf die in Frankreich gemessenen Stücke von zwei Parallelkreisen, und enthält dem Bericht \par\vfill\noindent\textbf{VI.}\hfill\textbf{137}\hspace*{.17\linewidth}\par
\par\clearpage\thispagestyle{empty}
\fancyhead[L]{}
\SourceLeaf{651}
\noindent\makebox[12mm][l]{\large\bfseries 646}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries ANZEIGE.}\makebox[12mm][r]{\large\bfseries }\par\nobreak\medskip\noindent zufolge Rechnungsmethoden für die dabei vorkommenden Aufgaben. Da der Aufsatz erst künftig in dem Memorial du dépôt de la guerre gedruckt werden soll, und der Bericht nicht ins Einzelne eingeht, so können wir über den Werth der vom Hrn. \textsc{Puissant} aufgestellten Vorschriften noch nicht urtheilen. Blos in Beziehung auf die Ausgleichung der Winkel eines Dreieckssystems, welches zwei gemessene Grundlinien mit einander verbindet, und wo der berechnete Werth der zweiten Grundlinie etwas verschieden von dem Gemessenen ausfällt, wird Hrn. \textsc{Puissants} Verfahren angeführt. Dieses läuft darauf hinaus, die an den Winkeln eines jeden Dreiecks anzubringenden Correctionen dem Fehler der Summe der drei Winkel proportional zu setzen. Die Berichterstatter bemerken, dass dieses Princip in der Anwendung bequem, aber der Beweis der Rechtmässigkeit noch nicht geführt sei. Wir setzen hinzu, dass die \emph{richtige} Auflösung jener Aufgabe nach den Grundsätzen der Wahrscheinlichkeitsrechnung leicht gefunden, und dadurch die Unzulässigkeit jenes Princips erwiesen wird. --- Ueber die beiden grossen Ungleichheiten in der Bewegung des Jupiter und Saturn von \textsc{Laplace}. Dieser Aufsatz betrifft diejenigen Theile dieser Ungleichheiten, welche vom Quadrate der störenden Kräfte abhängig sind. Nach einer vom Hrn. \textsc{Plana} gemachten Bemerkung ist es unrichtig, zwischen diesem zweiten Theile der grossen Gleichung in der Saturnsbewegung und dem zweiten Theile der grossen Gleichung in der Bewegung des Saturn, dasselbe Verhältniss anzunehmen, welches zwischen den Haupttheilen (die von der ersten Potenz der störenden Masse abhängen) Statt findet. \textsc{Laplace} entwickelt hier die Relation dieser Theile genauer, allein das Resultat ist unvereinbar mit den von \textsc{Plana} gefundenen numerischen Werthen: es scheint also dieser Gegenstand noch weiterer Untersuchung bedürftig zu sein, und es wäre zu wünschen, dass die ganze Theorie der gegenseitigen Störungen des Jupiter und Saturn von Grund aus auf eine von der bisherigen ganz verschiedene Art behandelt würde. --- Bemerkungen über verschiedene Gegenstände der Mécanique Céleste, von demselben, betreffen (zum Theil als Erwiderungen einiger dagegen gemachten Erinnerungen von Hrn. \textsc{Plana}) die Bewegung der Bahn des äussersten Saturnstrabanten, eine periodische Gleichung des Merkur, und die Wirkung der Fixsterne auf das Sonnensystem. --- Ueber die Messung eines Bogens des Parallelkreises in der Breite von $45^{\circ}$ von \textsc{Brousseaud} und \textsc{Nicollet}. Dieser sehr interessante Aufsatz gibt Nachricht von der Operation, durch welche, vermittelst Pulversignale, der astronomische Längenunterschied zwischen dem Mont-Cenis und dem Thurm von Marennes, an der Mündung der Garonne, in den Jahren 1822 u. 1823 bestimmt worden ist. Der ganze Bogen umfasst 8 Längengrade und die Pulversignale wurden an fünf Zwischenpunkten gegeben. Im Jahre 1822 wurde auf diese Weise der Längenunterschied zwischen dem Mont-Cenis und dem Puy d'Isson im Departement des Puy de Dome unter Zusammenwirken der gedachten französischen Beobachter und der italiänischen Astronomen \textsc{Carlini} und \textsc{Plana} bestimmt; im Jahre 1823, von den französischen Beobachtern allein, das westliche blos auf französischem Gebiete liegende Stück. Der Aufsatz enthält theils alle französischer Seits gemachten astronomischen Beobachtungen, theils die daraus folgenden Resultate für die Längenunterschiede; die letztern sind noch vermittelst der ähnlichen in den Jahren 1821 und 1824 von den italiänischen Astronomen ausgeführten und zum Theil bereits öffentlich bekannt gemachten Operationen bis zur Sternwarte von Padua ausgedehnt. So umfasst diese grosse Unternehmung bereits einen Bogen von 13 Längengraden; später ist derselbe noch bis Fiume erweitert, und es ist Hoffnung zu einer noch weitern Verlängerung vorhanden. Die geodätische Bestimmung des Bogens von Marennes bis Fiume beruht auf 106 Dreiecken erster Ordnung, wovon 90 von französischen, die übrigen von österreichischen und sardinischen Ingenieurs gemessen sind. Es ist sehr zu wünschen, dass auch diese Dreiecke bald ausführlich bekannt gemacht werden, und wir haben dazu gegründete Hoffnung, da nach einer am Schluss des Aufsatzes gemachten Anzeige \emph{alles} auf die Messung dieses Parallelkreisbogens Bezug habende im 9ten Bande des Mémorial du dépôt de la guerre gedruckt werden soll. Ueber die in gegenwärtigem Aufsatze ent-
\par\clearpage\thispagestyle{empty}
\fancyhead[L]{}
\SourceLeaf{652}
\noindent\makebox[12mm][l]{\large\bfseries }\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries CONNAISSANCE DES TEMS.}\makebox[12mm][r]{\large\bfseries 647}\par\nobreak\medskip\noindent haltenen Beobachtungen bieten sich noch einige Bemerkungen dar. Die Zeitbestimmung wurde auf absolute mit \textsc{Bordaischen} Repetitionskreisen beobachtete Zenithdistanzen von Sternen gegründet, deren scheinbare Positionen aus \textsc{Schumacher}'s Hülfstafeln entlehnt wurden. Da bei dem in Rede stehenden Geschäft die grösste Genauigkeit der Zeitbestimmung von höchster Wichtigkeit ist, so muss man bedauern, dass statt jenes Verfahrens nicht lieber an den Beobachtungsplätzen transportable Mittagsfernröhre aufgestellt wurden; bei so wichtigen weitumfassenden Operationen hätte die daraus entstehende Vermehrung der Kosten nicht in Betracht kommen können. Bei den Zeitbestimmungen aus Sternen auf verschiedenen Seiten des Meridians finden sich Unterschiede, die über drei Zeitsecunden gehen, wobei es bedenklich bleibt, blos den Mittelwerth zu nehmen. Auch scheint bei einigen Punkten die Anzahl der Abende, wo die Pulversignale beobachtet wurden, zu klein, um über die absolute Zuverlässigkeit der Resultate völlige Beruhigung zu geben. So wurde der Längenunterschied zwischen Solignat und La Jonchere an drei Abenden, jedesmal durch 10 Pulversignale bestimmt, nemlich 

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
August & 12 & . . . . . . . . . . . . . . . . . & $6^{\mathrm m}\ 47^{\mathrm s}86$ \\
 & 19 & . . . . . . . . . . . . . . . . . & $6\quad49.81$ \\
 & $22^{\prime}$ & . . . . . . . . . . . . . . . . . & $6\quad50.17$ \\
\end{tabular}\end{center}
\noindent Man konnte durchaus keine Ursache ausfindig machen, die beträchtliche Abweichung des ersten Resultats von den beiden andern zu erklären; man schloss jenes ganz aus, und hielt sich nur an das Mittel von diesen. Die Messung des Bogens zwischen La Jonchere und Saint Preuil beruht sogar nur auf den Beobachtungen der Pulversignale einer einzigen Nacht, da der Berg Puy Cogneux, wo letztere gegeben wurden, in St. Preuil, wie es scheint, nur bei stärkerer terrestrischer Refraction sichtbar war. Man war hier bei der Auswahl der Plätze nicht genug auf seiner Hut gewesen; da die grosse Veränderlichkeit der terrestrischen Refraction eine bekannte und bei grossen geodätischen Operationen täglich in die Augen fallende Erscheinung ist, so hätte, ehe St. Preuil zum Beobachtungsplatze gewählt wurde, die Möglichkeit der Gefahr, dass das zwischenliegende hohe Terrain den Signalplatz bei kleinerer oder mittlerer Refraction verdecken könne, allerdings berücksichtigt werden sollen. Zur Entschuldigung dient inzwischen das für so ausgedehnte Operationen zu kleine Personal und die beschränkte Zeit. Immer aber bleibt es auffallend, dass der in St. Preuil angestellte Beobachter anfangs sogar ohne eine \emph{genaue} Kenntniss der Richtung des Signalplatzes war, zu welcher Kenntniss, da Puy Cogneux ein Hauptdreieckspunkt gewesen war, die Mittel doch leicht zu finden sein mussten. Der Werth des Längengrades des Parallelkreises in $45^{\circ}\,43^{\prime}\,12^{\prime\prime}$ Breite wird zuletzt aus dem ganzen Bogen von Marennes bis Padua zu 77865,75 Meter berechnet; den mittlern in diesem Resultate zu befürchtenden Fehler findet Ref. aus der Vergleichung der einzelnen sechs Bestandtheile 25 Meter; allein in Rücksicht der vorhin erwähnten Umstände möchte die zurückbleibende Unzuverlässigkeit eher noch grösser, und daher die Resultate, welche für die Abplattung des Erdsphäroids aus der Vergleichung dieses Längengrades mit verschiedenen gemessenen Breitegraden gezogen werden, noch immer nicht von sehr grossem Gewicht sein. — Ueber die Länge von Port-Praslin in Neu-Irland, von dem Fregatten-Capitain Duperrey. Eine neue Berechnung der von Veron im Jahr 1768 beobachteten Sonnenfinsterniss nach \textsc{Burckhardt}'s und \textsc{Damoiseau}'s Tafeln, und eine von dem Verfasser auf der Coquille gemachte chronometrische Bestimmung gab sehr übereinstimmende Resultate. — Ueber ein Mittel die Wirkung der Capillarität bei den Barometern aufzuheben, von \textsc{Laplace}. Da das Quecksilber im Gefässe nach dem Rande zu convex ist, so kann man dem die Oberfläche dieses Quecksilbers berührenden Stifte, dessen unteres Ende dem Nullpunkte der Scale entspricht, einen solchen Platz geben, dass die Wirkung der Capillarität aufgehoben wird: Herr \textsc{Brunard} hat dazu eine Hülfstafel gegeben. — Ueber die Veränderung, welche die Constante der 
\par\clearpage\thispagestyle{empty}
\fancyhead[L]{}
\SourceLeaf{653}
\noindent\makebox[12mm][l]{\large\bfseries 648}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries ANZEIGE.}\makebox[12mm][r]{\large\bfseries }\par\nobreak\medskip\noindent Praecession in Folge des Königsberger Katalogs der Fundamentalsterne erleidet, von \textsc{Bessel}. Der Inhalt dieses Aufsatzes ist bereits aus den astronomischen Nachrichten bekannt. --- Beobachtungen und Elemente des am 19. Mai 1825 entdeckten Cometen, von \textsc{Gambart}. --- Ueber die Anziehung der Sphäroide von \textsc{Poisson}. Dieser gehaltreiche Aufsatz besteht aus zwei Abtheilungen. Die erste beschäftigt sich mit der Entwickelung der Kugelfunctionen (so möchten wir die Functionen zweier veränderlichen Grössen, die allgemein jeden Punkt einer Kugelfläche bestimmen, nennen) in Reihen, die nach einem bekannten von den Analysten vielfach behandelten Gesetze fortschreiten, und ist mit der diesem grossen Geometer eigenthümlichen Eleganz durchgeführt. Der für das Fundamentaltheorem dieser Verwandlung schon sonst gegebene Beweis hat hier, um einigen dagegen gemachten Entwürfen zu begegnen, noch einen Zusatz erhalten, der, richtig verstanden, allerdings alle Schwierigkeiten hebt, obwohl eine vollständigere Unterscheidung der dabei vorkommenden unendlich kleinen Grössen die Evidenz des Beweises noch vollkommener machen würde; wenigstens zeigt das, was neuerlich\HistoricalNote{37} von einem berühmten englischen Geometer im Maistück des Philosophical Magazine gegen die neue \textsc{Poisson}'sche Darstellung vorgebracht ist, wenn es auch das Wesen derselben gar nicht trifft, dass diese Darstellung noch missverstanden werden konnte. Die zweite Abtheilung enthält allgemeine Untersuchungen über die Anziehung beliebiger Körper, mit vieler analytischer Kunst und tiefer als sonst bisher geschehen war, ausgeführt: doch beruht alles auf Entwickelung in Reihen, und Resultate ergeben sich nur in so fern, als die Abweichung des Körpers von der Kugelgestalt als klein vorausgesetzt wird. Für den Fall, wo diese Bedingung wegfällt, ist, nach des Verfassers Ausdruck ‘die Gestalt des Gleichgewichts von den Geometern noch nicht bestimmt, und wenn das Ellipsoid die einzige Figur wäre, wobei das Gleichgewicht möglich ist, so würde die sonderbare Folgerung nothwendig sein, dass das Gleichgewicht unmöglich wird für eine Geschwindigkeit der Rotationsbewegung, die doch noch nicht diejenige ist, bei welcher die Flüssigkeit anfängt sich zu zerstreuen.’ Wir würden uns lieber so ausdrücken, dass wir noch keinen mathematisch strengen Beweis besitzen, dass das Ellipsoid die einzig mögliche Figur für das Gleichgewicht ist: denn in der That enthält jene Folgerung durchaus nichts widersprechendes.

\par\medskip
\Needspace{8\baselineskip}
\hypertarget{native-653-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 169. Seite 1688. 1833 October 21.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Mercurius in Sole visus, of Overgang van Mercurius over de Zon; den 5 Mei \textup{1832} te Utrecht waargenomen door} G. \textsc{Moll}. Amsterdam 1833. Bei C. G. Sulpke. 43 Seiten. 4.

Wir finden in dieser kleinen Schrift die Beobachtungen des letzten Mercursdurchganges in Utrecht auf der Sternwarte, und in der Wohnung des Herrn \textsc{Van Beek}, wie auch in Leiden, Amsterdam und Nimwegen; ferner eine Zusammenstellung aller Beobachtungen früherer Durchgänge, die in Holland oder durch Holländische Astronomen gemacht sind; endlich die in Utrecht und Leyden angestellten Beobachtungen der Bedeckung des Saturn vom Monde am 8ten Mai 1832. Eine ausführlichere Anzeige würde hier überflüssig sein, da das Wesentliche des Inhalts aus Briefen des Hrn. Prof. \textsc{Moll} an Hrn. Etatsrath \textsc{Schumacher} bereits im 229. Stück der Astronomischen Nachrichten bekannt gemacht ist.
\par\clearpage\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\noindent\SourceLeaf{654}%
\makebox[12mm][l]{}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\bfseries STEINHEIL.\enspace PRISMENPHOTOMETER.}%
\makebox[12mm][r]{{\large\bfseries 649}}\par\medskip
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 34. 35. Seite 329..337. 1835 März 5.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Göttingen. Zur Beantwortung der auf den November 1834 von der Mathematischen Classe der Königlichen Societät aufgegebene Hauptpreisfrage, deren Termin aber nach St. 149 dieser Anz. vom v. J. bis Ende December verlängert war, waren drei Concurenzschriften eingelaufen, eine in lateinischer Sprache mit dem Motto: Opinionum commenta delet dies, naturae iudicia confirmat; die zweite in deutscher Sprache mit der Aufschrift: Suum cuique; die dritte gleichfalls deutsch mit den Worten: Nur gleichartige Eindrücke sind vergleichbar.

Die Abhandlung Nr. 2, mit der Aufschrift: Suum cuique, enthält nur die Meinungen ihres Verf. über die Bildung und Naturbeschaffenheit der Himmelskörper, und gar nichts, was auf die Lösung der von der Societät gestellten Aufgabe Bezug hätte. Eine besondere Beurtheilung jener Meinungen ist daher unnöthig, da solche mit der Preisfrage in gar keinem Zusammenhange stehen.

Der Verf. der Schrift Nr. 1, Opinionum commenta u. s. w. hat hingegen die Frage richtig aufgefasst, einen Apparat zur Vergleichung der Lichtstärke zweier Sterne angegeben und ausführen lassen, auch einige Versuche der Anwendung auf wirkliche Lichtmessungen mitgetheilt. Das Instrument ist ein Fernrohr mit solchen Vorrichtungen, dass beide Sterne zugleich im Felde neben einander gesehen werden können, der eine direct, der andere durch Reflexion. Letztere wird durch einen vor dem Objectiv angebrachten Spiegel bewirkt, der sich in die dem Winkelabstande beider Sterne entsprechende Neigung gegen die Gesichtslinie durch Drehung um eine die Gesichtslinie rechtwinklicht schneidende Axe bringen lässt; der äussere Rand des Spiegels fällt mit dieser Drehungsaxe zusammen, daher der Spiegel in jeder Lage die Hälfte des Spiegels für directes Licht verschattet. Es ist nun aber noch unmittelbar vor dem Objectiv eine halbkreisförmige Blendung angebracht, welche nur die Hälfte des Objectivs offen lässt und ganz herumgedreht werden kann. Die Grösse dieser Drehung wird auf einem eingetheilten Ringe (so wie die Grösse der Spiegeldrehung auf einem Gradbogen) gemessen. Steht der Index des Ringes auf dem Nullpunkt, so kommt gar kein directes, nach einer halben Umdrehung hingegen kommt gar kein reflectirtes Licht in das Fernrohr: bei jeder Zwischenlage theilt sich das reflectirte und das directe Licht im Verhältniss der Abweichung von jenen beiden Stellungen in die offene Hälfte des Objectivs. Man übersieht so leicht, dass, wenn man durch Drehung der Objectivblendung bewirkt hat, dass beide Sterne gleich hell erscheinen, sich, vorbehältlich eines noch unbekannten von der Schwächung des Lichts durch die Reflexion abhängigen Factors, das Verhältniss der Lichtstärke beider Sterne berechnen lässt: dieser unbekannte Factor wird gefunden oder eliminirt durch Zuziehung einer zweiten Beobachtung, wobei blos die Sterne vertauscht werden. Für gewisse Fälle hat der Verf. noch einen zweiten Spiegel beigefügt, so dass der eine Stern durch doppelte Reflexion gesehen wird, was übrigens in der Methode keinen Unterschied macht. Die Bequemlichkeit des Gebrauchs wird durch ein parallactisches Stativ sehr erhöht.

Man muss bedauern, dass der späte Empfang dieses Instruments aus den Händen des Verfertigers den Verfasser gehindert hat, eine durchgreifende Prüfung durch zahlreiche Messungen auszuführen. Er hat das Lichtverhältniss von sieben Sternpaaren, zusammen aus nur 44 Beobachtungen, die jedoch nur summarisch angezeigt werden, bestimmt. Die Resultate, die zuerst gesetzten Sterne jedesmal als Einheit betrachtet, sind folgende:
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{655}%
\makebox[12mm][l]{{\large\bfseries 650}}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\medskip
\begin{center}
\begin{tabular}{lc}
Sterne & Lichtverhältniss\\[3pt]
Rigel, Procyon & $0.8501$\\
Rigel, $\beta$ kl. Hund & $0.1258$\\
Sirius. Rigel & $0.2875$\\
Sirius, Procyon & $0.2756$\\
Procyon, Regulus & $0.3781$\\
Procyon, Nordstern & $0.4369$\\
Regulus, Nordstern & $0.5720$
\end{tabular}
\end{center}

Die Höhen der Sterne, oder die Grössen, wovon sie abhangen, fehlen. Die wahrscheinlichen Fehler dieser Bestimmungen, so weit sie aus der Vergleichung der einzelnen Beobachtungen unter sich festgesetzt werden können, würden nach den Anführungen des Verf. zwischen $\frac{1}{16}$ und $\frac{1}{64}$ des Ganzen schwanken. Vergleicht man nun aber die erste, dritte und vierte Bestimmung unter sich, so zeigt sich die Nothwendigkeit viel stärkerer Correctionen, und die drei letzten Bestimmungen lassen sich gar nicht vereinigen. Der Verf. gesteht selbst, dass er diesen Widerspruch nicht zu erklären wisse, und wenn man gleich hoffen muss, dass es ihm in Zukunft nach viel umfassenderen Versuchen gelingen werde, die Quelle solcher Fehler aufzufinden, so bleibt doch gegenwärtig die Tauglichkeit des Apparats zur Messung der Helligkeit leuchtender Punkte noch unverbürgt.

Der Verf. der dritten Abhandlung mit dem Motto: \emph{Nur gleichartige Eindrücke sind vergleichbar}, hat zwei ganz verschiedene Apparate angegeben und ausgeführt: den einen nennt er den Ocularapparat, den andern das Prismenphotometer. Obwohl beide zu dem vorgegebenen Zweck angewandt werden können, so ist doch eigentlich der erstere weniger zur Vergleichung der Lichtstärke leuchtender Punkte, als zur Vergleichung der specifischen Helligkeit ausgedehnterer Flächen, z. B. des Himmelsgrundes, bestimmt, und es wird daher hinreichen, hier nur die Hauptmomente des zweiten Apparats anzugeben. Der Grundgedanke für dieses Instrument ist die bekannte Erfahrung, dass ein Stern, welcher dem unbewaffneten Auge, oder in einem zum deutlichen Sehen gestellten Fernrohr wie ein untheilbarer leuchtender Punkt erscheint, sich in ein kreisförmigs Bild ausbreitet, wenn man dem Ocular eine andere Stellung gibt, als das deutliche Sehen erfordert. Dieses Bild ist desto grösser, aber eben deshalb in seinen Theilen desto lichtschwächer, je weiter das Ocular von seiner Normalstellung absteht. Für ungleich helle Sterne muss man daher das Ocular in ungleiche Entfernung von der Normalstellung bringen, um die Bilder in gleicher Flächenhelligkeit erscheinen zu lassen. Es lässt sich so die Lichtstärke zweier Sterne schon einigermassen vergleichen, wenn man undeutliche Bilder von ihnen \emph{nach einander} beobachtet, ihre Flächenhelligkeit, so viel der Gedächtnisseindruck verstattet, gleich macht und die entsprechenden Ocularstellungen abmisst. Natürlich erwartet man von einem so rohen Verfahren wenig Genauigkeit und findet sich daher überrascht, dass die von dem Verf. angeführten Versuche eine doch viel grössere Uebereinstimmung darbieten, als man hätte erwarten mögen: dies erweckt schon ein günstiges Vorurtheil für den von dem Verf. kunstreich angeordneten Apparat, womit man derartige Bilder zweier Sterne \emph{zugleich} sehen und zu gleicher Flächenhelligkeit bringen kann.

Das Objectiv ist in zwei gleiche Hälften zerschnitten, die sich nicht neben einander, wie am Heliometer, sondern längs ihrer gemeinschaftlichen Axe, jede für sich, verschieben lassen. Die Mitte der Verschiebungen, die durch Scalen an der Aussenseite des Rohrs scharf gemessen werden, entspricht, wenn die Ocularröhre ganz eingeschoben ist, ungefähr derjenigen Stellung gegen letzteres, die zum deutlichen Sehen erfordert wird. Die beiden Objectivhälften erhalten ihr Licht durch Spiegel, deren reflectirende Flächen $45^{\circ}$ gegen die Axe des Rohrs geneigt sind, und von denen der eine (vom Objectiv weiter abstehende) um diese Axe messbar gedreht werden kann. Diese Axe ist also beim Beobachten zweier Sterne immer gegen den einen Pol des sie verbindenden grössten Kreises zu richten. Die Spie-\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{656}%
\makebox[12mm][l]{}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\bfseries STEINHEIL.\enspace PRISMENPHOTOMETER.}%
\makebox[12mm][r]{{\large\bfseries 651}}\par\medskip
\noindent gel selbst sind Glasprismen, in welche das Licht senkrecht einfällt, und senkrecht aus ihnen
austritt. Zwischen den Objectivhälften und den zu ihnen gehörenden Prismenspiegeln sind
Diaphragmen angebracht, die durch zwei Schieberpaare gebildet werden: jedes Schieberpaar wird
durch Eine Schraube mit entgegengesetzt geschnittenen Gewinden so bewegt, dass die Mitte der
Hypotenuse des zu einem grössern oder kleinern rechtwinkligen Dreiecke sich bildenden Diaphragma
unverrückt bleibt.

Vermöge dieser Einrichtung sieht man bei gehöriger Stellung des Rohrs und der Spiegel zwei Sterne
zugleich, und zwar jeden wie eine rechtwinklige Dreiecksfläche, wenn die Objectivhälften von der
Normallage zum Ocular abweichen: von dieser Abweichung hängt sowohl die scheinbare Grösse des
Dreiecks, als dessen Flächenhelligkeit ab, aber jene zugleich mit von der Diaphragmenöffnung, diese
von der eigenthümlichen Helligkeit jedes Sterns: man kann daher durch Aenderung der einen
Abweichung die Flächenhelligkeiten beider Bilder, und wenn man will, durch Abänderung einer
Diaphragmenöffnung, auch ihre Grösse, zur Gleichheit bringen. Dass so das Verhältniss der
Lichtstärke zweier Sterne gefunden, und dabei auch etwaige Ungleichheiten in den Objectivhälften
und Prismenspiegeln durch umgekehrte Combination eliminirt werden können, bedarf nun keiner
weitern Ausführung.

Der Verf. hat seinen Apparat einer strengen Prüfung unterzogen, aber geflissentlich nicht an
Sternen, sondern an künstlich hervorgebrachten sternähnlich leuchtenden Punkten. Diese künstlichen
Sterne erhielt er durch den Reflex des Tageslichts von zwei nahe gleichen gut polirten Stahlkugeln,
etwa $\frac{1}{2}$ Zoll im Durchmesser. Das Tageslicht, für beide Kugeln von einerlei Stelle des
Himmelsgrundes herrührend, gelangte zu den Kugeln durch kreisrunde Blendungen von verschiedener
Weite, und es war Sorge getragen, dass kein fremdes Licht weder die Kugeln noch das Auge des
Beobachters treffen konnte. Es wurden überhaupt vier Blendungen gebraucht, die engste 7, die
weiteste 20 Linien im Durchmesser; durch die sechs verschiedenen Combinationen konnte man also
künstliche Sterne von sechs verschiedenen Lichtverhältnissen erhalten; die grösste Ungleichheit,
wie 1 zu 8, entspricht nach des Verf. eigenen Untersuchungen nahe dem Mittelverhältnisse zweier
Sterne, die um zwei Ordnungen von einander abstehen. Diese künstlichen Sterne erscheinen wirklich
ganz ähnlich, aber ohne den Wechsel und das Wallen, wodurch die Beobachtungen wirklicher Sterne
oft so unsicher werden: überdies hatten sie den höchst wichtigen Vorzug, dass ihr
Helligkeitsverhältniss aus den Blendungsöffnungen a priori bekannt war. Der Verf. theilt die
grosse Zahl der Messungen ihrer Lichtstärke mit dem Prismenphotometer im ausführlichen Detail mit,
ohne diejenigen zu verschweigen, bei welchen sich anfangs einige Unregelmässigkeiten zeigten, deren
Ursachen jedoch entdeckt und weggeräumt wurden. Der wahrscheinliche Fehler Einer Vergleichung
ergibt sich aus der Gesammtheit der Messungen als $\frac{1}{32}$
der ganzen Helligkeit, diese möge gross oder klein sein, und die Verhältnisse der verschiedenen
künstlichen Sterne zeigen eine vollkommen befriedigende Uebereinstimmung mit den
Blendungsöffnungen.

Die Tauglichkeit des Apparats zu scharfer Vergleichung der Helligkeit leuchtender Punkte ist
hierdurch auf eine genügende Art erwiesen, und wenn man auch ungern Anwendungen auf wirkliche
Sterne vermisst, so hat man doch Grund genug, auch bei diesen befriedigende Resultate zu erwarten,
wenn man nur, wie der Verf. mit Recht verlangt, die Beobachtungen auf besonders günstige
atmosphärische Zustände beschränkt, wo man, bei der leichten Handhabung des Instruments, in
wenigen Stunden mehr ausrichten wird, als unter ungünstigen Umständen an vielen Tagen. Uebrigens
enthält die Abhandlung noch manche andere photometrische Untersuchungen und Ansichten von
bedeutendem Interesse, die jedoch, als zur Hauptsache nicht wesentlich nothwendig, hier mit
Stillschweigen übergangen werden können. Einige Anwendungen der Wahrscheinlichkeitsrechnung im
letzten Abschnitt würden einer Berichtigung bedürfen, was jedoch für den Hauptgegenstand selbst
ganz unwesentlich ist.

Endlich kann noch bemerkt werden, dass das Prismenphotometer, obwohl auf ein ganz anderes\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{657}%
\makebox[12mm][l]{{\large\bfseries 652}}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\bfseries ANZEIGE.}%
\makebox[12mm][r]{}\par\medskip
\noindent Princip gegründet, als das der Abhandlung Nr. 1 zum Grunde liegende, doch zugleich die
Möglichkeit darbietet, Sterne nach dem andern Princip zu vergleichen, nemlich durch zugleich
erscheinende \emph{deutliche} Bilder bei messbar verengter Objectivöffnung, und dass selbst bei
dieser Beobachtungsart, welche übrigens der Verf. nach seinen Erfahrungen für verwerflich hält,
die Einrichtung des Prismenphotometers Vorzüge vor der bei Abhandlung 1. beschriebenen haben
würde.

Da die Abhandlung 3. die Aufgabe am vollkommensten und auf eine solche Art gelöst hat, dass ein
schätzbarer Fortschritt in diesem Theile der praktischen Astronomie dadurch begründet wird, so hat
die königl. Societät ihr den Preis, der Abhandlung 1. hingegen, die ebenfalls sehr verdienstvoll
ist, das Accessit zuerkannt.

Der Verfasser der gekrönten Abhandlung ist, nach dem in der öffentlichen Sitzung der Societät vom
14. Februar entsiegelten Zettel,

\begin{center}
Dr. \textsc{Steinheil} in München.
\end{center}

Der Zettel zu der Abhandlung Nr. 2. wurde in derselben Sitzung uneröffnet verbrannt.

\par\bigskip
\hypertarget{native-657-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 137. Seite 1361..1365. 1841. August 30.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Beiträge zur physischen Kenntniss der himmlischen Körper im Sonnensysteme von} \textsc{Wilhelm Beer}, \emph{k. preuss. geheimen Commerzienrathe, und Dr.} J. H. \textsc{Mädler}, \emph{kais. russ. Hofrathe.} Weimar 1841. Bei B. F. Voigt. 152 Seiten in Quart, nebst 7 Kupfertafeln.

\emph{Fragments sur les corps célestes du système solaire par} \textsc{Guillaume Beer} \emph{et} \textsc{Jean Henri Mädler.} Paris 1840. Chez Bachelier. 216 Seiten in Quart, mit 7 Tafeln.

Aus denselben Händen, denen wir die classische, vor vier Jahren erschienene, Selenographie verdanken, erhalten wir hier in deutscher und französischer Sprache eine Sammlung kleiner Aufsätze, wovon einige theilweise schon früher bekannt gemacht waren. Sie beziehen sich meistens auf die physische Beschaffenheit des Mondes und der Planeten, und, indem sie das Gepräge sorgfältiger Beobachtung, strenger Prüfung und gesunder Beurtheilung tragen, liefern sie uns manche schätzbare Erweiterung unserer Kenntnisse. Die Gegenstände der einzelnen Aufsätze sind folgende. I. \emph{Ueber die jenseitige Mondhalbkugel.} Die von uns abgekehrte Hälfte der Mondoberfläche zerfällt in zwei Theile, einen, der bei geeigneten Librationsverhältnissen uns sichtbar wird, den andern, der von der Erde aus niemals gesehen werden kann. Die Gestalt dieses zweiten Theils wird hier so beschrieben, er werde von einer Ellipse begrenzt, die eine doppelte Seitenabplattung habe, und seine Grösse wird zu 0.4243 der ganzen Mondoberfläche angegeben. Ref. findet, dass die Gestalt ein \emph{Viereck} ist, und dessen Inhalt 0.4118. Von der physischen Beschaffenheit dieses Theils können wir nun zwar niemals irgend eine positive Kenntniss erhalten: allein die Verff. bemerken mit Recht, dass gar kein Grund vorhanden ist, eine wesentliche Ungleichheit in jener Beziehung zwischen den beiden Hälften des Mondes zu vermuthen, zumal da der durch die Libration sichtbar werdende Theil der jenseitigen Hälfte ganz ähnliche Formationen zeigt, wie die diesseitige. Der einzige Unterschied zwischen den beiden Hälften, den wir mit Gewissheit kennen, ist die Ungleichheit der Beleuchtungsverhältnisse, welche die Verff. mit grosser Ausführlichkeit entwickeln, selbst bis auf die Vortheile für die beobachtende Astronomie, welche die jenseitige Halbkugel des Mondes, wenn der Astronom in Gedanken sich auf dieselbe versetzt, vor anderen Standpunkten voraus haben würde. II. \emph{Ueber die Rillen in der Mondfläche.} Nach \textsc{Schröter}, der zuerst vor 50\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{658}%
\makebox[12mm][l]{}%
\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\fontsize{8}{10}\selectfont\bfseries BEER UND MÄDLER.\enspace PHYSISCHE KENNTNISS DER HIMMLISCHEN KÖRPER.}%
\makebox[12mm][r]{{\large\bfseries 653}}\par\medskip
\noindent Jahren die beiden Rillen beim Hyginus und Ariadäus entdeckt hat, sind noch eine Anzahl anderer von \textsc{Pastorf}, \textsc{Gruithuysen} und besonders von \textsc{Lohrmann} wahrgenommen; aber diese ganze Anzahl ist unbedeutend gegen die grosse Menge ähnlicher Formationen, welche die Verff. bei Gelegenheit der Bearbeitung ihrer Mondskarte aufgefunden haben: das hier mitgetheilte Verzeichniss enthält deren 92. III. \emph{Ueber Mondfinsternisse.} Formeln zur Berechnung derselben, besonders in Beziehung auf die Vergrösserung, welche man an dem Halbmesser des Schattenkegels anbringen muss, um die Beobachtungen mit der Rechnung in Uebereinstimmung zu bringen. Die Anwendung auf drei Finsternisse, vom 26. December 1833, 10. Juni 1835 und 13. October 1837 gibt sehr ungleiche Resultate, die erste $\frac{1}{65.4}$, die zweite $\frac{1}{28.3}$, -die dritte $\frac{1}{54.0}$. Als Ursache dieser Erscheinung pflegt man die Atmosphäre der Erde zu betrachten, welche nur einen geringen Theil der Sonnenstrahlen durchgehen lässt und so den Durchmesser des undurchsichtigen Erdkörpers und mithin auch des Schattenkegels vergrössert. Allein diese Erklärungsart ist jedenfalls sehr unbefriedigend, wenn man das Quantitative in der Erscheinung genauer betrachtet. Eine starke Lichtabsorbtion kann nur für die unteren, dichteren Luftschichten eingeräumt werden, während das durch die höheren Luftschichten durchgehende Licht immer weniger geschwächt wird und zugleich vermöge der Refraction den Durchmesser des Schattenkegels vielmehr vermindert. Um die Erscheinung, wie sie in der Mondfinsterniss vom 10. Juni 1835 beobachtet ist, aus jener Ursache zu erklären, müsste man eine undurchsichtige Atmosphäre von 23 Meilen Höhe annehmen. Ohne also jener Ursache eine Mitwirkung abzusprechen, müssen wir zugeben, dass die Beobachter einer Mondfinsterniss das Eintreten eines Punktes der Mondscheibe in den vollen Schatten schon zu sehen glauben, wenn er wirklich noch von einem kleinen Theile der Sonnenscheibe Licht erhält. In dem in Rede stehenden Falle ergibt die Rechnung, dass ohne Berücksichtigung der Schwächung durch die Erdatmosphäre den an der scheinbaren Grenze des Kernschattens liegenden Punkten noch $\frac{1}{43}$ der Sonnenscheibe unbedeckt blieb; unter derselben Einschränkung findet sich $\frac{1}{178}$ für die Finsterniss von 1833, und $\frac{1}{126}$ für die von 1837. Die Aufsätze IV und V enthalten schätzbare Monographien interessanter Mondslandschaften, der Gegend des Kraters \textsc{Schröter} und der Umgegend des Mondnordpols. Der Aufsatz V bezieht sich auf den Saturn und enthält einen sehr verdienstlichen Versuch, die Bahnen der beiden innern Trabanten aus \textsc{Herschel}'s einer neuen Bearbeitung unterzogenen Beobachtungen von 1789 zu bestimmen; eine Entwickelung der Erscheinungen des Saturnringes vom Planeten aus gesehen, und eine Bemerkung über den grauen Aequatorialstreifen auf dem Saturn. Die Verff. deuten auf die Vermuthung hin, dass derselbe vielleicht eine wasserähnliche Flüssigkeit sein könne, die mit der vom Ringe ausgehenden Anziehungskraft in Verbindung stehe. Allein der Behauptung, dass der Ring in den Gegenden, die ihn im Zenith haben, eine viele tausend Mal grössere constante Fluth, als die auf der Erde statt findende, \emph{nothwendig} hervorbringen müsse, können wir nicht beistimmen. In der That hängt das Dasein oder Nichtdasein einer solchen constanten Fluth wesentlich von der Gestalt des festen Theils des Planeten selbst ab, und wenn sich diese, wie wir nach der Analogie für wahrscheinlich halten müssen, unter dem Einflusse aller zu dem Saturnssysteme gehörenden Kräfte, also auch der der Anziehung des Ringes zuzuschreibenden, gebildet hat, so kann eigentlich von einer constanten Fluth gar keine Rede sein. VII. Jupiter; neue Bestimmung seiner Rotationszeit; relative Helligkeit der Trabanten; Messungen des Aequatorial- und Polardurchmessers. VIII. Mars; besonders über die weissen Polarflecken. IX. Venus. Achtzehn Zeichnungen der Gestalt der Lichtgrenze zeigen eigentlich nur, wie schwer es ist, etwas Genaues über die Rotationszeit auszumachen, in Beziehung auf welche die Angaben von \textsc{Cassini} und \textsc{Bianchini} so enorm verschieden sind: die Verff. finden jedoch in jenen Beobachtungen, so wenig sie auch zu einer Entscheidung geeignet sind, eher eine Hindeutung auf die kürzere Rotationszeit. Ueber eine eigenthümliche strahlende Erscheinung, die Hr. \textsc{Mädler} am 7. April 1833 an der Venus bemerkte, lässt sich auf den\par\nobreak\smallskip
\noindent{\footnotesize VI.}\hfill{\normalsize\bfseries\textls[90]{139}}\hspace*{.18\linewidth}\par
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{659}%
\makebox[12mm][l]{{\large\bfseries 654}}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\bfseries BEMERKUNGEN VON SCHERING.}%
\makebox[12mm][r]{}\par\medskip
\noindent Grund des davon mitgetheilten kein Urtheil fällen. X. Merkur; Messung seines Durchmessers bei dem Vorübergange vor der Sonne 4. Mai 1832. XI. Heliometrische Messungen an einigen Doppelsternen.

\par\bigskip
\hypertarget{native-659-middle}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 194. Seite 1937..1938. 1842 December 5.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{De annulo Saturni commentatus est} \textsc{Elto Martini Beima}, \emph{mus. hist. nat. publ. conservator.} Leyden 1842. Bei S. und J. Luchtmans. 252 Seiten in Quart, nebst 4 Kupfertafeln.

In dieser Monographie über einen der interessantesten Gegenstände unseres Sonnensystemes ist mit vielem Fleisse. alles gesammelt, was die Geschichte der Entdeckung des Saturnsringes betrifft, und was die Astronomen über seine Lage, Gestalt, Dimensionen, \textperiodcentered{}Masse, physicalische Beschaffenheit, Rotation und Ursprung, so wie über die Kräfte, welche ihn erhalten, und über die Erscheinungen, welche er für seinen Hauptplaneten darbietet, bisher beobachtet, berechnet oder vermuthet haben. Höhere Ansprüche, als auf den Rang einer mit Fleiss gearbeiteten und aus den Quellen geschöpften Compilation kann die Schrift nicht machen, aber dieses Lob kann man ihr beilegen, wenn man gegen eine sehr incorrecte und vernachlässigte Sprache nachsichtig ist, die stellenweise kaum ohne Zuziehung der Quellen, aus welchen übersetzt ist, verständlich wird.

\par\bigskip
\noindent\makebox[\linewidth][c]{\rule{.255\linewidth}{.35pt}}\par\medskip
\hypertarget{native-659-lower}{}
\begin{center}\textsc{Bemerkungen.}\end{center}

Dieser VI. Band von \textsc{Gauss} Werken enthält die von \textsc{Gauss} der Oeffentlichkeit übergebenen Abhandlungen, Aufsätze, Beobachtungen und Recensionen, in so fern sie den Astronomischen Wissenschaften angehören. Der Band ist dadurch schon stärker geworden als jeder der übrigen Bände dieses Werkes. Die im Nachlasse befindlichen dieses Gebiet betreffenden Handschriften, insbesondere eine Theorie der Planetarischen Störungen und die Pallastafeln konnten also nicht wol noch angeschlossen, sondern müssen von diesem Bande getrennt gedruckt werden.

Da die Briefe an \textsc{Zach} und \textsc{Lindenau} nicht mehr vorhanden sind, so habe ich aus den Zusammenstellungen, welche die Herausgeber der Monatlichen Correspondenz für Erd- und Himmelskunde von den Nachrichten über die kleinen Planeten veröffentlichten, diejenigen Stellen hier abdrucken lassen, welche \textsc{Gauss} betreffen und grossen Theils aus seinen Briefen entnommen waren, ausserdem nur noch solche Stellen, welche zum Verständniss der ersteren nothwendig erschienen. Die Ephemeriden habe ich nur in einzelnen wenigen Beispielen wiedergegeben. Bei den Vergleichungen von Elementen mit Beobachtungen habe ich diese letzteren beigefügt, wenn sie an anderen Orten in der Monatlichen Correspondenz sich finden. Für die aus dieser Zeitschrift entnommenen Beurtheilungen nichteigner Schriften ist der Name des Berichterstatters durch Briefe von \textsc{Lindenau} an \textsc{Gauss} bestätigt, für die aus den Göttinger gelehrten Anzeigen entnommenen durch die Rechnungsbücher der Königlichen Gesellschaft der Wissenschaften.

Göttingen 1874 November. \hfill \textsc{Ernst Schering}.\par\smallskip
\noindent\makebox[\linewidth][c]{\rule{.24\linewidth}{.35pt}}\par
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\SourceLeaf{660}
\begingroup
\raggedright
\begin{center}\textbf{INHALT.}\par\medskip
\textbf{GAUSS WERKE BAND VI. ASTRONOMISCHE ABHANDLUNGEN.}\par\medskip
\rule{.07\textwidth}{.3pt}\end{center}
\par\medskip
\noindent\textit{Abhandlungen.}\par\smallskip\nopagebreak[4]
\noindent\hangindent=1em Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum 1803, 1804, 1805, 1807, 1808, 1809 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Novbr. 25}\quad\mbox{Seite 1}\par\smallskip
\noindent\hangindent=1em Observationes cometae secundi a. 1813 in observatorio Gottingensi factae, adjectis nonnullis adnotationibus circa calculum orbitarum parabolicarum \hfill\mbox{1813 Sept. 10}\quad\mbox{--- 25}\par\smallskip
\noindent\hangindent=1em Methodus peculiaris elevationem poli determinandi \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808}\quad\mbox{--- 37}\par\smallskip
\par\medskip
\noindent\textit{Anzeigen eigner Schriften.}\par\smallskip\nopagebreak[4]
\noindent\hangindent=1em Theoria motus corporum coelestium in sectionibus conicis Solem ambientium \hfill\mbox{1809 Juni 17}\quad\mbox{--- 53}\par\smallskip
\noindent\hangindent=1em Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum 1803, 1804, 1805, 1807, 1808, 1809 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Dec. 10}\quad\mbox{--- 61}\par\smallskip
\noindent\hangindent=1em Observationes cometae secundi a. 1813 in observatorio Gottingensi factae, adjectis nonnullis adnotationibus circa calculum orbitarum parabolicarum \hfill\mbox{1814 Jan. 3}\quad\mbox{--- 65}\par\smallskip
\noindent\hangindent=1em Methodus peculiaris elevationem poli determinandi \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Dec. 5}\quad\mbox{--- 68}\par\smallskip
\par\medskip
\noindent\textit{Verschiedene Aufsätze über Astronomie.}\par\smallskip\nopagebreak[4]
\noindent\hangindent=1em Berechnung des Osterfestes \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1800 Aug.}\quad\mbox{--- 73}\par\smallskip
\noindent\hangindent=1em Berechnung des jüdischen Osterfestes \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Mai}\quad\mbox{--- 80}\par\smallskip
\noindent\hangindent=1em Noch etwas über die Bestimmung des Osterfestes \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Sept. 12}\quad\mbox{--- 82}\par\smallskip
\noindent\hangindent=1em Vorschriften, um aus der geocentrischen Länge und Breite eines Himmelskörpers, dem Orte seines Knotens, der Neigung der Bahn, der Länge der Sonne und ihrem Abstande von der Erde abzuleiten: Des Himmelskörpers heliocentrische Länge in der Bahn, wahren Abstand von der Sonne und wahren Abstand von der Erde \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Juni}\quad\mbox{--- 87}\par\smallskip
\noindent\hangindent=1em Einige Bemerkungen zur Vereinfachung der Rechnung für die geocentrischen Oerter der Planeten \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1804 Mai}\quad\mbox{--- 94}\par\smallskip
\noindent\hangindent=1em Ueber die Grenzen der geocentrischen Oerter der Planeten \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1804 Aug.}\quad\mbox{. --- 106}\par\smallskip
\noindent\hangindent=1em Der Zodiacus der Juno \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1805 März}\quad\mbox{--- 119}\par\smallskip
\endgroup

\clearpage
\SourceLeaf{661}
\noindent\makebox[10mm][l]{\textbf{656}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{GAUSS WERKE. BAND VI.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em Allgemeine Tafeln für Aberration und Nutation \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 April}\quad\mbox{Seite 123}\par\smallskip
\noindent\hangindent=1em Ueber eine Aufgabe der sphaerischen Astronomie \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Octob.}\quad\mbox{--- 129}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau} [Zusatz zum vorhergehenden Aufsatz] \mbox{.\ .\ .\ .\ .} \hfill\mbox{1808 Novbr. 30}\quad\mbox{--- 141}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau} [Polhöhe-Bestimmung] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Aug. 30}\quad\mbox{--- 146}\par\smallskip
\noindent\hangindent=1em Summarische Uebersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Sept.}\quad\mbox{--- 148}\par\smallskip
\noindent\hangindent=1em Tafeln für die Mittags-Verbesserung \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 März}\quad\mbox{--- 166}\par\smallskip
\noindent\hangindent=1em Tafel für die Sonnen-Coordinaten \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Jan.}\quad\mbox{--- 172}\par\smallskip
\noindent\hangindent=1em Neue Aussicht zur Erweiterung des Gebiets der Himmelskunde \mbox{.\ .\ .\ .\ .} \hfill\mbox{1813}\quad\mbox{--- 181}\par\smallskip
\noindent\hangindent=1em Refractionstafeln \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1822}\quad\mbox{--- 185}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Schumacher} [Berechnung der wahren Anomalie eines Cometen] \mbox{.} \hfill\mbox{1843 April 1}\quad\mbox{--- 191}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Schumacher} [Limiten eines Zodiacus] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1847 Nov. 23}\quad\mbox{--- 194}\par\smallskip
\par\medskip
\noindent\textit{Beobachtungen und Rechnungen.}\par\smallskip\nopagebreak[4]
\noindent\hangindent=1em Fortgesetzte Nachrichten über den längst vermutheten neuen Haupt-Planeten unseres Sonnen-Systems [Ceres Elemente I. II. III. IV.] \mbox{.\ .\ .\ .} \hfill\mbox{1801 Dec.}\quad\mbox{--- 199}\par\smallskip
\noindent\hangindent=1em Fortgesetzte Nachrichten über den neuen Haupt-Planeten [Ceres. Wiederauffindung] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Febr.}\quad\mbox{--- 204}\par\smallskip
\noindent\hangindent=1em Fortgesetzte Nachrichten über den neuen Haupt-Planeten. Ceres Ferdinandea [Ceres Elemente V. VI. VII.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 März}\quad\mbox{--- 205}\par\smallskip
\noindent\hangindent=1em Fortgesetzte Nachrichten. [Ceres. Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 April}\quad\mbox{--- 209}\par\smallskip
\noindent\hangindent=1em Fortgesetzte Nachrichten. [Ceres. Verglichene Beobachtungen] \mbox{.\ .\ .\ .} \hfill\mbox{1802 Mai}\quad\mbox{--- 211}\par\smallskip
\noindent\hangindent=1em Fortgesetzte Nachrichten. [Pallas. Elemente I. II.] \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Juni}\quad\mbox{--- 212}\par\smallskip
\noindent\hangindent=1em Fortgesetzte Nachrichten. [Pallas. Elemente III.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Juli}\quad\mbox{--- 217}\par\smallskip
\noindent\hangindent=1em Pallas Olbersiana [Vergleichung mit den Elementen III.] \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Aug.}\quad\mbox{--- 221}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas. Elemente IV.] \mbox{.\ .\ .\ ,\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Sept. 10}\quad\mbox{--- 223}\par\smallskip
\noindent\hangindent=1em Ceres Ferdinandea. [Beobachtungen und Vergleichungen] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1802 Juni}\quad\mbox{--- 224}\par\smallskip
\noindent\hangindent=1em Ceres Ferdinandea. [Störungen durch Jupiter. Länge und Radius Vector. Elemente VIII.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Octob.}\quad\mbox{--- 224}\par\smallskip
\noindent\hangindent=1em Pallas Olbersiana. [Ephemeride] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Octob.}\quad\mbox{--- 226}\par\smallskip
\noindent\hangindent=1em Ceres Ferdinandea. [Störung durch Jupiter. Länge, Radius Vector und Breite] \hfill\mbox{1802 Nov.}\quad\mbox{--- 227}\par\smallskip
\noindent\hangindent=1em Pallas Olbersiana. [Abstände der Planeten von der Sonne] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1802 Nov.}\quad\mbox{--- 230}\par\smallskip
\noindent\hangindent=1em Vorübergang des Mercur vor der Sonne, den 3. November 1802 \mbox{.\ .\ .\ .\ .} \hfill\mbox{1802 Dec.}\quad\mbox{--- 231}\par\smallskip
\noindent\hangindent=1em Pallas Olbersiana. [Elemente V. und Vergleichungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Dec.}\quad\mbox{--- 232}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas. Elemente VI.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1803 März 3}\quad\mbox{--- 234}\par\smallskip
\noindent\hangindent=1em Tafeln für die Störungen der Ceres durch Jupiter \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1802 Dec. 26}\quad\mbox{--- 235}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1803 April u. Mai}\quad\mbox{--- 244}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1803 Juni}\quad\mbox{'--- 244}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen verglichen mit Elementen VI.] \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1803 Juli}\quad\mbox{--- 245}\par\smallskip
\noindent\hangindent=1em Ceres. [Elemente IX.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1803 Sept. u. Oct.}\quad\mbox{--- 245}\par\smallskip
\noindent\hangindent=1em Ceres und Pallas. [Pallas Elemente VII.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1804 März}\quad\mbox{--- 246}\par\smallskip
\noindent\hangindent=1em Neuer Comet [von 1804. Elemente] \mbox{.\ .\ ,\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1804 Mai}\quad\mbox{--- 247}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Juno. Elemente I. III.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1804 Sept. 30 u. Nov. 12}\quad\mbox{--- 248}\par\smallskip
\noindent\hangindent=1em Ueber einen Wandelstern. [Juno. Elemente I.) \mbox{.\ .\ ,\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1804 Octob.}\quad\mbox{--- 250}\par\smallskip
\noindent\hangindent=1em Einige Nachrichten über den neuen Planeten. [Juno] \mbox{.\ .\ ,\ .\ ,\ .\ .\ .} \hfill\mbox{1804 Octob. 6}\quad\mbox{--- 253}\par\smallskip
\endgroup

\clearpage
\SourceLeaf{662}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{INHALT.}}%
\makebox[10mm][r]{\textbf{657}}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em Juno. [Elemente II.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1804 Nov.}\quad\mbox{Seite 256}\par\smallskip
\noindent\hangindent=1em Beobachtete Sternbedeckung \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1804 Nov.}\quad\mbox{--- 258}\par\smallskip
\noindent\hangindent=1em Juno. [Elemente III.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \raisebox{-.3ex}{.}\ ,\ .\ .\ .\ .\ .} \hfill\mbox{1804 Dec.}\quad\mbox{--- 258}\par\smallskip
\noindent\hangindent=1em Juno. [Elemente IV.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1805 Febr.}\quad\mbox{--- 260}\par\smallskip
\noindent\hangindent=1em Ceres. [Elemente X.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1805 März}\quad\mbox{--- 261}\par\smallskip
\noindent\hangindent=1em Pallas. [Elemente VIII.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1805 April}\quad\mbox{--- 262}\par\smallskip
\noindent\hangindent=1em Juno. [Elemente V.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1805 Mai}\quad\mbox{--- 263}\par\smallskip
\noindent\hangindent=1em Erster Comet vom Jahr 1805 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1806 Jan.}\quad\mbox{---\textperiodcentered{} 265}\par\smallskip
\noindent\hangindent=1em Zweiter Comet vom Jahr 1805 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ ,\ .} \hfill\mbox{1806 Jan.}\quad\mbox{--- 266}\par\smallskip
\noindent\hangindent=1em Ceres, Pallas, Juno und zweiter Comet von 1805 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1806 März 14}\quad\mbox{--- 267}\par\smallskip
\noindent\hangindent=1em Pallas, Juno \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1806 März}\quad\mbox{--- 269}\par\smallskip
\noindent\hangindent=1em Zweiter Comet von 1805. [Elliptische Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1806 Mai 20}\quad\mbox{--- 270}\par\smallskip
\noindent\hangindent=1em Zweiter Comet vom Jahr 1805. [Vergleichung von Beobachtungen] \mbox{.\ .\ .} \hfill\mbox{1806 Juli 8}\quad\mbox{--- 275}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Zach}. [Pallas Elemente IX] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1806 Juli 8}\quad\mbox{--- 277}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas Elemente IX. Juno Elemente VI.] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1806 Juli 30}\quad\mbox{--- 278}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Zach}. [Juno Elemente VI] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1806 Aug. 25}\quad\mbox{--- 279}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Zach}. [Ceres Elemente XI.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Jan. 3}\quad\mbox{--- 280}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Zach}. [Pallas Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 März 10}\quad\mbox{--- 281}\par\smallskip
\noindent\hangindent=1em Vesta. [Namen von \textsc{Gauss} gegeben] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Mai}\quad\mbox{--- 282}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Vesta Elemente I.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Mai 8}\quad\mbox{--- 283}\par\smallskip
\noindent\hangindent=1em Vesta. [Elemente I. II.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Juni}\quad\mbox{--- 285}\par\smallskip
\noindent\hangindent=1em Vesta. [Vergleichungen mit den Elementen II.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Juli}\quad\mbox{--- 288}\par\smallskip
\noindent\hangindent=1em Vesta. [Elemente III.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Sept.}\quad\mbox{--- 290}\par\smallskip
\noindent\hangindent=1em Comet 1807. [Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1807 Dec.}\quad\mbox{--- 292}\par\smallskip
\noindent\hangindent=1em Juno. Elemente VII. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Jan. 23}\quad\mbox{--- 292}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Comet. Pallas Elemente X. Juno Elemente VII.] \mbox{.\ .\ .} \hfill\mbox{1808 Jan. 24}\quad\mbox{--- 293}\par\smallskip
\noindent\hangindent=1em \hspace{1em}[Beobachtungen der Juno, Vesta, Pallas, Jupiterstrabanten] \mbox{.\ .\ .\ .} \hfill\mbox{1808 Juli 23}\quad\mbox{--- 295}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Comet, Vesta: Beobachtungen. Pallas: Elemente X. Juno: Vergleichung mit Elementen VII.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Jan. 25}\quad\mbox{--- 296}\par\smallskip
\noindent\hangindent=1em Comet [von 1807. Beobachtungen.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Febr. 25}\quad\mbox{--- 298}\par\smallskip
\noindent\hangindent=1em Ceres Elemente XII. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 März 10\,\raisebox{.4ex}{\rotatebox{20}{--}}}\quad\mbox{--- 299}\par\smallskip
\noindent\hangindent=1em Comet von 1807. [\textsc{Bessel}: Elliptische Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 April 2}\quad\mbox{--- 300}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Vesta: Elemente IV. Juno. Verschied. Beobachtungen] \hfill\mbox{1808 Juni 27}\quad\mbox{--- 301}\par\smallskip
\noindent\hangindent=1em Vesta, Juno. Pallas. Ceres \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Juli 4}\quad\mbox{--- 303}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Pallas, Juno, Vesta: Beobachtungen] \mbox{.\ .\ .\ .} \hfill\mbox{1808 Aug. 6}\quad\mbox{--- 305}\par\smallskip
\noindent\hangindent=1em Juno: Elemente VIII. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Aug. 25}\quad\mbox{--- 306}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Juno: Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Aug. 30}\quad\mbox{--- 307}\par\smallskip
\noindent\hangindent=1em Vesta, Ceres, Comet. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Nov. 10}\quad\mbox{--- 308}\par\smallskip
\noindent\hangindent=1em Vesta. [Elemente IV.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 April 8}\quad\mbox{--- 309}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau} \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Mai 20}\quad\mbox{--- 311}\par\smallskip
\noindent\hangindent=1em Ceres. [Elemente XII. XIII.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ '\ .\ .\ .\ .} \hfill\mbox{1809 Juni 3}\quad\mbox{--- 312}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Pallas, Ceres: Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Aug. 14}\quad\mbox{--- 314}\par\smallskip
\noindent\hangindent=1em Pallas, Ceres, Vesta \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Aug. 26}\quad\mbox{--- 315}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Vesta: Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Febr. 23}\quad\mbox{--- 316}\par\smallskip
\endgroup
\par\vfill
\noindent{\small VI.}\hfill{\small 140}\hspace*{.18\textwidth}\par

\clearpage
\SourceLeaf{663}
\noindent\makebox[10mm][l]{\textbf{658}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{GAUSS WERKE. BAND VI.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em Pallas. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Febr. 24}\quad\mbox{Seite 317}\par\smallskip
\noindent\hangindent=1em Auszug aus einem Schreiben des Hrn. Prof. \textsc{Gauss} \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Aug. 17}\quad\mbox{--- 318}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Sept. 2}\quad\mbox{--- 319}\par\smallskip
\noindent\hangindent=1em Neue Pallaselemente \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Octob.}\quad\mbox{--- 320}\par\smallskip
\noindent\hangindent=1em Pallas. [Fortgesetzte Nachrichten] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Dec.}\quad\mbox{--- 320}\par\smallskip
\noindent\hangindent=1em Pallas. [Fortgesetzte Nachrichten] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Jan. 14}\quad\mbox{--- 322}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Pallas: Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Jan. 14}\quad\mbox{--- 325}\par\smallskip
\noindent\hangindent=1em Juno. [Beobachtungen. Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Juni 10}\quad\mbox{--- 325}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an von \textsc{Lindenau}. [Comet: Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Aug. 3}\quad\mbox{--- 326}\par\smallskip
\noindent\hangindent=1em Pallas. Comet \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Aug. 17}\quad\mbox{--- 327}\par\smallskip
\noindent\hangindent=1em Juno \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Aug.}\quad\mbox{--- 330}\par\smallskip
\noindent\hangindent=1em Pallas. [Juno. Vesta] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{$\left\{\begin{array}{l@{\quad}l}\text{1811 Febr. 10}&\text{— 331}\\\text{1811 Aug. 29}&\text{— 332}\end{array}\right.$}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen. Parabolische Elemente \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Sept. 10}\quad\mbox{--- 333}\par\smallskip
\noindent\hangindent=1em Zusatz zu Art. 90 und 100 der Theoria motus corporum coelestium \mbox{.\ .\ .} \hfill\mbox{1811 Sept. 10}\quad\mbox{--- 334}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen. Elemente. Ephemeride] \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Sept.}\quad\mbox{--- 335}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen. Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Sept. 21}\quad\mbox{--- 337}\par\smallskip
\noindent\hangindent=1em Comet. [Vergleichung von Beobachtungen. Elemente] \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Octob.}\quad\mbox{--- 338}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtung. Vergleichungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Nov. 15}\quad\mbox{--- 341}\par\smallskip
\noindent\hangindent=1em Comet. [Verbesserte parabolische Elemente. Neuer Comet] \mbox{.\ .\ .\ .\ .} \hfill\mbox{1811 Dec. 19}\quad\mbox{--- 342}\par\smallskip
\noindent\hangindent=1em Comet. [Auffinden des neuen Cometen. Beobachtungen] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1811 Dec.}\quad\mbox{--- 343}\par\smallskip
\noindent\hangindent=1em Comet. [Sternbedeckung] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Jan.}\quad\mbox{--- 345}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen des neuen Cometen. \textsc{Nicolai}'s Elemente] \mbox{.\ .\ .} \hfill\mbox{1812 Jan. 25}\quad\mbox{--- 345}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen des Cometen und einer Sternbedeckung] \mbox{.\ .\ .} \hfill\mbox{1812 März 1}\quad\mbox{--- 347}\par\smallskip
\noindent\hangindent=1em Beobachtung [von Sternbedeckungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 März 7}\quad\mbox{--- 348}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtung] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 April 15}\quad\mbox{--- 349}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtung] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 April 25}\quad\mbox{--- 349}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Beobachtungen der Pallas und des zweiten Cometen von 1811. \textsc{Nicolai}'s Elemente, Sternbedeckungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Mai 5}\quad\mbox{--- 351}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen. \textsc{Nicolai}'s Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Aug. 4}\quad\mbox{--- 354}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen. \textsc{Nicolai}'s Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Aug. 8}\quad\mbox{--- 356}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas, Juno: Beobachtungen. Juno: Elemente berechnet von \textsc{Wachter}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Aug. 22}\quad\mbox{--- 357}\par\smallskip
\noindent\hangindent=1em Juno. [Beobachtungen. Elemente berechnet von \textsc{Wachter}, Elemente der Pallas und Ceres berechnet von \textsc{Enke}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Sept. 9}\quad\mbox{--- 360}\par\smallskip
\noindent\hangindent=1em Vesta. [Beobachtungen. Elemente von \textsc{Enke}. Zweiter Comet von 1811: Elemente von \textsc{Nicolai}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Dec. 24\raisebox{.2ex}{\rotatebox{-20}{-}}}\quad\mbox{--- 361}\par\smallskip
\noindent\hangindent=1em Comet [von 1813: Beobachtungen und Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 April}\quad\mbox{--- 364}\par\smallskip
\noindent\hangindent=1em Instrumente. [Repetitionskreise von \textsc{Reichenbach}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Mai 10}\quad\mbox{--- 365}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen von \textsc{Olbers}, Elemente von \textsc{Enke}] \mbox{.\ .\ .\ .\ .} \hfill\mbox{1813 Juli 5.12}\quad\mbox{--- 368}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Aug. 31}\quad\mbox{--- 368}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Nov. 4}\quad\mbox{--- 369}\par\smallskip
\noindent\hangindent=1em Juno. [Beobachtungen und Elemente X. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Dec. 9}\quad\mbox{--- 370}\par\smallskip
\noindent\hangindent=1em \hspace{1em}Pallas Elemente \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Dec. 16}\quad\mbox{--- 372}\par\smallskip
\endgroup

\clearpage
\SourceLeaf{664}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{INHALT.}}%
\makebox[10mm][r]{\textbf{659}}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em Juno. [Beobachtungen und Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Decbr. 23}\quad\mbox{Seite 372}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 Jan. ,31\raisebox{.9ex}{\rotatebox{-20}{-}}}\quad\mbox{--- 373}\par\smallskip
\noindent\hangindent=1em Juno. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 Jan. 31}\quad\mbox{--- 375}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen und Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 Mai 29}\quad\mbox{--- 376}\par\smallskip
\noindent\hangindent=1em Vesta. [Beobachtungen. Elemente von \textsc{Gerling}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 Aug. 13}\quad\mbox{--- 377}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 Dec. 12}\quad\mbox{--- 379}\par\smallskip
\noindent\hangindent=1em Comet [entdeckt von \textsc{Olbers}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 März 20}\quad\mbox{--- 382}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen und Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 April 8}\quad\mbox{--- 382}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen. Opposition 1814 Octob.] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 Febr. 1}\quad\mbox{--- 383}\par\smallskip
\noindent\hangindent=1em \hspace{1em}[Comet von \textsc{Olbers}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 April 24}\quad\mbox{--- 384}\par\smallskip
\noindent\hangindent=1em Comet. [Parabolische und elliptische Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 Juli 3}\quad\mbox{--- 385}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Comet: Beobachtungen. Parabolische und elliptische Elemente. Juno: Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 Aug. 9}\quad\mbox{--- 387}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen. Elemente von \textsc{Bessel} und \textsc{Nicolai}. Juno: Elemente] \hfill\mbox{1815 Sept. 18}\quad\mbox{--- 389}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas: Opposition für 1817. Juno: Beobachtungen, Opposition und Elemente. Veränderliche Sterne] \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1816 Aug. 10}\quad\mbox{--- 392}\par\smallskip
\noindent\hangindent=1em [Solstitium und Polarstern beobachtet mit Repetitionskreisen] \mbox{.\ .\ .\ .\ .} \hfill\mbox{1817 Juli 18}\quad\mbox{--- 393}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Mondfinsterniss beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1817 März 17}\quad\mbox{--- 399}\par\smallskip
\noindent\hangindent=1em \hspace{1em}Nordstern und Sonnenstillstand beobachtet \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1817 Aug. 15}\quad\mbox{--- 400}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Sternbedeckungen beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 März 8}\quad\mbox{--- 402}\par\smallskip
\noindent\hangindent=1em Comet. [Elemente. Ephemeride] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 März}\quad\mbox{--- 402}\par\smallskip
\noindent\hangindent=1em Comet. [Parabolische Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 April 13}\quad\mbox{--- 403}\par\smallskip
\noindent\hangindent=1em \textsc{Borda}'s Kreis \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 März,April}\quad\mbox{--- 404}\par\smallskip
\noindent\hangindent=1em Instrumente. [\textsc{Repsold}'s Meridiankreis. Uranus, Saturn, Pallas beobachtet] \hfill\mbox{1818 Aug. 8}\quad\mbox{--- 410}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas, Ephemeride. Instrumente] \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 Sept. 7}\quad\mbox{--- 414}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen und Elemente von \textsc{Nicolai}. Beobachtungen von \textsc{Enke}. Beobachtungen und Elemente von \textsc{Bessel}] \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1819 Febr. 18}\quad\mbox{--- 417}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen und Elemente von \textsc{Encke}] \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1819 Mai 24}\quad\mbox{--- 420}\par\smallskip
\noindent\hangindent=1em Instrumente. [\textsc{Reichenbach}'s Mittagsfernrohr. Saturn, Vesta, Sterne beobachtet] \hfill\mbox{1819 Oct. 18}\quad\mbox{--- 422}\par\smallskip
\noindent\hangindent=1em Instrumente. [Comet beobachtet. \textsc{Reichenbach}'s Mittagsfernrohr und \textsc{Repsold}'s Meridiankreis. Nordstern beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1819}\quad\mbox{--- 424}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Saturn, Vesta, Pallas, Mars beobachtet] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1820 März 21}\quad\mbox{--- 428}\par\smallskip
\noindent\hangindent=1em Meridiankreis [\textsc{Reichenbach}'s] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1820 Juni 5}\quad\mbox{--- 429}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Sonne, Sterne beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1820 Sept. 3}\quad\mbox{--- 433}\par\smallskip
\noindent\hangindent=1em Instrument. [\textsc{Hardy}'s Tertienuhr. Umgekehrtes Pendel] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1820 Nov. 20}\quad\mbox{--- 435}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1821 Febr. 10}\quad\mbox{--- 435}\par\smallskip
\noindent\hangindent=1em [Heller Fleck im Mond] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1821 März 22}\quad\mbox{--- 436}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen. Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1821 Mai 17}\quad\mbox{--- 437}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Comet beobachtet. Elemente] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1821 Dec. 26}\quad\mbox{--- 439}\par\smallskip
\noindent\hangindent=1em Mondsbeobachtungen. [Mondsterne] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1822 Febr.}\quad\mbox{--- 441}\par\smallskip
\noindent\hangindent=1em Mondsbeobachtungen. [Mondsterne] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1822 April}\quad\mbox{--- 441}\par\smallskip
\noindent\hangindent=1em Comet. [\textsc{Encke}'s: beobachtet von \textsc{Rümker}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1823 Febr. 15}\quad\mbox{--- 442}\par\smallskip
\noindent\hangindent=1em Mondsterne \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1823 Febr.}\quad\mbox{--- 443}\par\smallskip
\noindent\hangindent=1em Fadenintervalle \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1823 Nov.}\quad\mbox{--- 445}\par\smallskip
\endgroup

\clearpage
\SourceLeaf{665}
\noindent\makebox[10mm][l]{\textbf{660}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{GAUSS WERKE. BAND VI.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em Sternbedeckung \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1824 Febr.}\quad\mbox{Seite 448}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode} [Comet von 1824: Beobachtungen und Elemente] \mbox{.\ .\ .\ .} \hfill\mbox{1824 April 21}\quad\mbox{--- 449}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1824 Juni}\quad\mbox{--- 450}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode} [Pallas, Ceres: Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1825 Aug. 5}\quad\mbox{--- 451}\par\smallskip
\noindent\hangindent=1em Comet [\textsc{Biela}'s vom Jahre 1826: Vergleichung von Beobachtungen] \mbox{.\ .\ .} \hfill\mbox{1826 April 10}\quad\mbox{--- 451}\par\smallskip
\noindent\hangindent=1em \textsc{Hardy}'s Pendeluhr \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1826 Juni 26}\quad\mbox{--- 453}\par\smallskip
\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode} [Pallas, Ceres beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1826 Juli 10}\quad\mbox{--- 454}\par\smallskip
\noindent\hangindent=1em Chronometrische Längenbestimmungen \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1826 Novbr.}\quad\mbox{--- 455}\par\smallskip
\noindent\hangindent=1em Comet. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1827 Sept.}\quad\mbox{--- 459}\par\smallskip
\noindent\hangindent=1em Pallas. [Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\raisebox{.8ex}{\rotatebox{20}{-}}\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1827 Octob.}\quad\mbox{--- 460}\par\smallskip
\noindent\hangindent=1em Grösste Sonnenhöhe \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\raisebox{.3ex}{.}\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1827}\quad\mbox{--- 460}\par\smallskip
\noindent\hangindent=1em [Sonnenbeobachtungen. Ceres beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1827 Oct. 11}\quad\mbox{--- 461}\par\smallskip
\noindent\hangindent=1em [Ceres beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1829 Juni}\quad\mbox{--- 462}\par\smallskip
\noindent\hangindent=1em [Ceres, Pallas beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1830 Juli 20}\quad\mbox{--- 462}\par\smallskip
\noindent\hangindent=1em [Mercursdurchgang beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1832 Juli 3}\quad\mbox{--- 463}\par\smallskip
\noindent\hangindent=1em [Pallas beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1834 Juli 9}\quad\mbox{--- 463}\par\smallskip
\noindent\hangindent=1em [Sternbedeckung beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1838 Oct. 18}\quad\mbox{--- 463}\par\smallskip
\noindent\hangindent=1em [Sonnenfinsterniss beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1839 Mai 30}\quad\mbox{--- 464}\par\smallskip
\noindent\hangindent=1em [Sternbedeckung beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1841 Aug. 5}\quad\mbox{--- 464}\par\smallskip
\noindent\hangindent=1em [Comet beobachtet von \textsc{Goldschmidt}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1842 Jan. 5}\quad\mbox{--- 464}\par\smallskip
\noindent\hangindent=1em [Comet: Elemente von \textsc{Goldschmidt}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Jan. 18}\quad\mbox{--- 464}\par\smallskip
\noindent\hangindent=1em [Comet: Beobachtung] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Febr. 8}\quad\mbox{--- 464}\par\smallskip
\noindent\hangindent=1em [Comet: Beobachtungen] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Febr. 17}\quad\mbox{--- 465}\par\smallskip
\noindent\hangindent=1em [Mondfinsterniss beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Juni 20}\quad\mbox{--- 466}\par\smallskip
\noindent\hangindent=1em [Comet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Aug. 1}\quad\mbox{--- 466}\par\smallskip
\noindent\hangindent=1em [Elemente des Cometen von \textsc{Goldschmidt}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Aug. 17}\quad\mbox{--- 467}\par\smallskip
\noindent\hangindent=1em [Comet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Aug. 8}\quad\mbox{--- 467}\par\smallskip
\noindent\hangindent=1em [Comet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Aug. 18}\quad\mbox{--- 467}\par\smallskip
\noindent\hangindent=1em [Comet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Sept. 1}\quad\mbox{--- 468}\par\smallskip
\noindent\hangindent=1em [Comet beobachtet. Elemente von \textsc{Goldschmidt}] \mbox{.\ ,\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1844 Octob. 15}\quad\mbox{--- 469}\par\smallskip
\noindent\hangindent=1em [Comet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1845 Jan. 25}\quad\mbox{--- 470}\par\smallskip
\noindent\hangindent=1em [\textsc{Colla}'s Comet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1845 Aug. 7}\quad\mbox{--- 471}\par\smallskip
\noindent\hangindent=1em [\textsc{Le Verrier}'s Planet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1846 Octob. 22}\quad\mbox{--- 471}\par\smallskip
\noindent\hangindent=1em [\textsc{Le Verrier}'s Planet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1846 Octob. 22}\quad\mbox{--- 471}\par\smallskip
\noindent\hangindent=1em [Bestimmung des Nadirpunktes] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1846 Octob. 31}\quad\mbox{--- 472}\par\smallskip
\noindent\hangindent=1em [Neptun beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1847 Aug. 15}\quad\mbox{--- 472}\par\smallskip
\noindent\hangindent=1em [Iris beobachtet. Elemente von \textsc{Goldschmidt}] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1847 Sept. 13}\quad\mbox{--- 473}\par\smallskip
\noindent\hangindent=1em [Iris beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1847 Sept. 16}\quad\mbox{--- 474}\par\smallskip
\noindent\hangindent=1em [Iris beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1847 Octob. 14}\quad\mbox{--- 474}\par\smallskip
\noindent\hangindent=1em [Iris beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1847 Nov. 8}\quad\mbox{--- 475}\par\smallskip
\noindent\hangindent=1em [Flora beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1848 Jan. 10}\quad\mbox{--- 476}\par\smallskip
\noindent\hangindent=1em [Flora beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1848 Jan. 17}\quad\mbox{--- 476}\par\smallskip
\noindent\hangindent=1em [Flora beobachtet] \mbox{.\ .\ .\ ,\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1848 Jan. 29}\quad\mbox{--- 476}\par\smallskip
\noindent\hangindent=1em [\textsc{Graham}'s Planet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1848 Juni 10}\quad\mbox{--- 477}\par\smallskip
\endgroup

\clearpage
\SourceLeaf{666}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{INHALT.}}%
\makebox[10mm][r]{\textbf{661}}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em [\textsc{Grahm}'s Planet beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\raisebox{.5ex}{\rotatebox{25}{-}}\ .\ .\ .} \hfill\mbox{1848 Juni 10}\quad\mbox{Seite 477}\par\smallskip
\noindent\hangindent=1em [\textsc{Graham}'s Planet beobachtet. Elemente von \textsc{Goldschmidt}] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1848 Juni 29}\quad\mbox{--- 477}\par\smallskip
\noindent\hangindent=1em [\textsc{Hind}'s Stern beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1848 Nov. 2}\quad\mbox{--- 478}\par\smallskip
\noindent\hangindent=1em [Parthenope beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1850 Juni 20}\quad\mbox{--- 478}\par\smallskip
\noindent\hangindent=1em [Victoria beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1850 Nov. 22}\quad\mbox{--- 478}\par\smallskip
\noindent\hangindent=1em [Sonnenfinsterniss beobachtet] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1851 Aug. 28}\quad\mbox{--- 479}\par\smallskip
\noindent\hangindent=1em [Psyche] \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1852 Juli 27}\quad\mbox{--- 479}\par\smallskip
\bigskip\noindent\textit{Beurtheilungen und Anzeigen nicht eigner Schriften.}\par\medskip
\noindent\hangindent=1em \textsc{Rohde}: Ueber die Massen der Planeten \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1805 October}\quad\mbox{--- 483}\par\smallskip
\noindent\hangindent=1em Ueber \textsc{La Place}'s Ausdruck für Höhenmessungen durch Barometer \mbox{.\ .\ .} \hfill\mbox{1806 Mai 18}\quad\mbox{--- 485}\par\smallskip
\noindent\hangindent=1em Nachlass: von \textsc{Lindenau} an \textsc{Gauss} \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1806 Febr. 17}\quad\mbox{--- 486}\par\smallskip
\noindent\hangindent=1em Nachlass: von \textsc{Zach} an \textsc{Gauss} \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hspace{.6em}\ .\ .\ .} \hfill\mbox{1807 April 6}\quad\mbox{--- 486}\par\smallskip
\noindent\hangindent=1em Auszug aus einem Schreiben [Ueber \textsc{Güssmann}: Cometenbahnen] \mbox{.\ .\ .\ .} \hfill\mbox{1807 März 10}\quad\mbox{--- 486}\par\smallskip
\noindent\hangindent=1em \textsc{De Zach}: Tabulae speciales aberrationis et nutationis in ascensionem rectam et in declinationem ad supputandas stellarum fixarum positiones, sive apparentes, sive veras, una cum insigniorum 494 stellarum zodiacalium catalogo novo in specula astronomica Ernestina ad initium anni 1800 constructo, cum aliis tabulis eo spectantibus \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Jan. 2}\quad\mbox{--- 489}\par\smallskip
\noindent\hangindent=1em Connoissance des tems, ou des mouvements célestes à l'usage des astronomes et des navigateurs pour l'an 1808 publiée par le bureau des longitudes. Paris 1806. Pour l'an 1809. Paris 1807 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 April 7}\quad\mbox{--- 492}\par\smallskip
\noindent\hangindent=1em \raisebox{.4ex}{\rotatebox{-45}{-}}Antoine Cagnoli: Catalogue de 501 étoiles suivi des tables relatives d'Aberration et de Nutation. Modena 1807 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Mai 14}\quad\mbox{--- 496}\par\smallskip
\noindent\hangindent=1em \textsc{Pasquich}: Rechenschaft von meinen Vorschlägen zur Beförderung der Astronomie auf der königl. Universitäts-Sternwarte in Ofen \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1808 Mai 28}\quad\mbox{--- 497}\par\smallskip
\noindent\hangindent=1em \textsc{von} \textsc{Lindenau}: Ueber den gegenwärtigen Zustand der Sternwarte Seeberg \mbox{.} \hfill\mbox{1808 Juli 2}\quad\mbox{--- 498}\par\smallskip
\noindent\hangindent=1em \textsc{Laplace}: Exposition du système du monde. Troisième édition. 1808 \mbox{.\ .\ .} \hfill\mbox{1808 Juli 23}\quad\mbox{--- 500}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1810. Berlin 1807 \mbox{.\ .\ .\ .\ .} \hfill\mbox{1808 Sept. 26}\quad\mbox{--- 504}\par\smallskip
\noindent\hangindent=1em \textsc{Picot}: Sur les vingt-une dernières comètes et les nouvelles planètes. Bibliothèque britannique 1808 Mai. Genf \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1808 Octob. 13}\quad\mbox{--- 507}\par\smallskip
\noindent\hangindent=1em \textsc{Bouvard}: Tables astronomiques publiées par le bureau des longitudes de France. Nouvelles tables de Jupiter et de Saturne calculées d'après la théorie de M. \textsc{Laplace}, et suivant la division decimale de l'angle droit. Paris 1808 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ ,\ .\ .\ .\ .} \hfill\mbox{1808 Nov. 5}\quad\mbox{--- 508}\par\smallskip
\noindent\hangindent=1em \textsc{Jabbo Oltmans}: Conspectus longitudinum et latitudinum geographicarum, per decursum annorum 1799 ad 1804 in plaga aequinoctiali ab \textsc{Alex. de Humboldt} astronomice observatarum, calculo subjecit. Paris u. Tübingen  \hfill\mbox{1808 Decbr. 3}\quad\mbox{--- 509}\par\smallskip
\noindent\hangindent=1em \textsc{Harding}: Neuer Himmelsatlas. Erste Lieferung. 1809. Hamburg bei Perthes  \hfill\mbox{1809 April 17}\quad\mbox{--- 510}\par\smallskip
\noindent\hangindent=1em Voyage \textsc{de Humboldt} et \textsc{Bonpland}. Quatrième Partie, Astronomie et Magnetisme. Premier volume, contenant un recueil d'observations astronomiques, d'opérations trigonométriques, et de mésures barométriques, faites pendant le cours d'un voyage aux régions équinoxiales du Nouveau-Continent, depuis 1799 jusqu'en 1803. I. Lieferung 1808. II. Lieferung 1809. Paris und Tübingen \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Juni 10}\quad\mbox{--- 512}\par\smallskip
\endgroup
\par\vfill
\noindent{\small VI.}\hfill{\small 141}\hspace*{.18\textwidth}\par

\clearpage
\SourceLeaf{667}
\noindent\makebox[10mm][l]{\textbf{662}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{GAUSS WERKE. BAND VI.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an 1810; publiée par le bureau des longitudes. De l'imprimerie impériale 1808. Paris \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Juni 17}\quad\mbox{Seite 515}\par\smallskip
\noindent\hangindent=1em \textsc{von Lindenau}: Resultate von Untersuchungen über den Durchmesser der Sonne \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Juli 17}\quad\mbox{--- 517}\par\smallskip
\noindent\hangindent=1em \textsc{De Rossel}: Voyage de \textsc{Dentrecasteaux}, envoyé à la recherche de la Pérouse. Publié par ordre de Sa Majesté l'Empereur et Roi. Tome second. Paris 1808 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1809 Oct. 21}\quad\mbox{--- 520}\par\smallskip
\noindent\hangindent=1em \textsc{Regner}: Supplementum ad historiam de Parallaxeos Solaris inventione \mbox{.\ .} \hfill\mbox{1810 Jan. 29}\quad\mbox{--- 523}\par\smallskip
\noindent\hangindent=1em \textsc{von Lindenau}: [Greenwicher Sonnen-Beobachtungen von 1787---1798] \mbox{.\ .\ .} \hfill\mbox{1810 Juni 16}\quad\mbox{--- 525}\par\smallskip
\noindent\hangindent=1em Connoissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs, pour l'an 1811, publiée par le bureau des longitudes. Paris 1809 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Sept. 24}\quad\mbox{--- 327}\par\smallskip
\noindent\hangindent=1em \textsc{Knitlmayer}: Versuch einer genauen Darstellung des Progressionsverhältnisses der Planeten- und Trabantenabstände von ihren Centralkörpern. Brünn 1808 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1810 Nov. 10}\quad\mbox{--- 528}\par\smallskip
\noindent\hangindent=1em \textsc{Bessel}: Untersuchungen über die scheinbare und wahre Bahn des im Jahre 1807 erschienenen grossen Cometen. Königsberg \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Febr. 16}\quad\mbox{--- 530}\par\smallskip
\noindent\hangindent=1em \textsc{Schulze}: Prediger in Polenz: Darstellung des Weltsystems. Ein Leitfaden für den Unterricht in der Astronomie auf Schulen. Leipzig 1811 \mbox{.\ .} \hfill\mbox{1811 Febr. 23}\quad\mbox{--- 533}\par\smallskip
\noindent\hangindent=1em \textsc{Seyffer}: Super longitudine geographica speculae astronomicae regiae, quae Monachii est, ex triginta septem defectionibus Solis observatis et ad calculos revocatis nunc primum definita. München 1810 \mbox{.\ .\ .\ .\ .} \hfill\mbox{1811 Mai 18}\quad\mbox{--- 533}\par\smallskip
\noindent\hangindent=1em \textsc{Nouet}: Description de l'Egypte. Tome premier à Paris de l'imprimerie impériale 1809. Mémoire premier. Observations astronomiques, faites en Egypte pendant les années VI, VII et VIII \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Mai 18}\quad\mbox{--- 534}\par\smallskip
\noindent\hangindent=1em \textsc{Pasquich}: Epitome elementorum astronomiae sphaerico-calculatoriae.\par\noindent\hangindent=1em\hspace{1em}Pars prima: Elementa theoretica astronomiae sphaerico-calculatoriae.\par\noindent\hangindent=1em\hspace{1em}Pars secunda: Elementa practica astronomiae sphaerico-calculatoriae. Wien 1811 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1811 Sept. 9}\quad\mbox{--- 535}\par\smallskip
\noindent\hangindent=1em \textsc{Klüber}: Die Sternwarte zu Mannheim. Mannheim, Heidelberg 1811 \mbox{.\ .\ .} \hfill\mbox{1811 Decbr. 2}\quad\mbox{--- 536}\par\smallskip
\noindent\hangindent=1em Connoissance des tems, etc.\ .\ .\ . pour l'an 1812. Paris 1810 \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1811 Decbr. 14}\quad\mbox{--- 537}\par\smallskip
\noindent\hangindent=1em D'Aquila: Decouverte de l'orbite de la terre du point central de l'orbite du soleil, leur situation et leur forme; de la section du zodiaque, par le plan de l'équateur, et du mouvement concordant des deux globes. Paris 1806 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Juni 27}\quad\mbox{--- 541}\par\smallskip
\noindent\hangindent=1em \textsc{Harding}: Himmelsatlass. Lieferung III. und IV. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Octob. 3}\quad\mbox{--- 541}\par\smallskip
\noindent\hangindent=1em \textsc{Gerling}: Methodi projectionis orthographicae usum ad calculos parallacticos facilitandos explicavit, simulque eclipsin solarem die VII. Sept. 1820 apparituram hoc modo tractatam mappaque geographica illustratam tamquam exemplum proposuit. Göttingen \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Nov. 28}\quad\mbox{--- 542}\par\smallskip
\noindent\hangindent=1em \textsc{Carlini}: Esposizione di un nuovo methodo di costruire le tavole astronomiche applicato alle tavole del sole. Mailand 1810. \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Decbr. 3}\quad\mbox{--- 543}\par\smallskip
\noindent\hangindent=1em \textsc{De Zach}: Nouvelles tables d'aberration et de nutation pour quatorze cent\par
\clearpage
\SourceLeaf{668}
\noindent\makebox[10mm][l]{}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{INHALT.}}%
\makebox[10mm][r]{\textbf{663}}\par\nobreak\medskip
\noindent\hangindent=1em\hangafter=0 quatre étoiles, avec une table générale d'aberration pour les planètes et les comètes, précédées d'une instruction qui renferme l'explication de l'usage de ces tables, suivies de plusieurs nouvelles tables destinées à faciliter les calculs astronomiques. Marseille \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1812 Decbr. 7}\quad\mbox{Seite 546}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1814. Berlin 1811\par\noindent\hangindent=1em\hspace{1em}Astronomisches Jahrbuch für das Jahr 1815. Berlin 1812 \mbox{.\ .\ .\ .\ .} \hfill\mbox{1813 Febr. 6}\quad\mbox{--- 548}\par\smallskip
\noindent\hangindent=1em Tables astronomiques publiées par le bureau des longitudes de France.\par\noindent\hangindent=1em \textsc{Burckhardt}: Tables de la lune. Paris 1812. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 März 8}\quad\mbox{--- 553}\par\smallskip
\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1813. Paris 1811.\par\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1814. Paris 1812 \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1813 Juni 3}\quad\mbox{--- 554}\par\smallskip
\noindent\hangindent=1em \textsc{Carlini} e \textsc{Brioschi}: Effemeridi astronomische di Milano per l'anno bisestile 1812. Milano 1811.\par\noindent\hangindent=1em\hspace{1em}Effemeridi astronomiche di Milano per l'anno 1813 \mbox{.\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Juni 14}\quad\mbox{--- 556}\par\smallskip
\noindent\hangindent=1em \textsc{De Lindenau}: Investigatio nova orbitae a Mercurio circa Solem descriptae: accedunt tabulae Planetae ex elementis recens correctis et ex theoria gravitatis ill. de la Place constructae \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1813 Juli 5}\quad\mbox{--- 559}\par\smallskip
\noindent\hangindent=1em \textsc{Bessel}: Bestimmung der Praecession [Berliner Preisschrift] \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1814 Jan. 31}\quad\mbox{--- 561}\par\smallskip
\noindent\hangindent=1em \textsc{Pond}: Beobachtung der Sommersolstitien von 1812 und 1813, und des Wintersolstitium 1812 auf der königlichen Sternwarte zu Greenwich. Philosophical Transactions of the Royal Society of London for the Jear 1813 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 Febr. 14}\quad\mbox{--- 561}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1816 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 März 10}\quad\mbox{--- 563}\par\smallskip
\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1814 \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1814 März 24}\quad\mbox{--- 566}\par\smallskip
\noindent\hangindent=1em \textsc{Mollweide}: Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius Virgilii, alterius Platonis itemque examinationem duorum mensurarum praeceptorum Columellae. Leipzig 1813' \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1814 Mai 2}\quad\mbox{--- 567}\par\smallskip
\noindent\hangindent=1em \textsc{De Zach}: L'attraction des montagnes, et ses effets sur les fils à plomb ou sur les niveaux des instrumens d'astronomie,\ .\ .\ .\ . Avignon 1814 \mbox{.\ .} \hfill\mbox{1814 Dec. 31}\quad\mbox{--- 569}\par\smallskip
\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1815 \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1815 Jan. 19}\quad\mbox{--- 574}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1817 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 Febr. 18}\quad\mbox{--- 576}\par\smallskip
\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1816 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1815 März 11}\quad\mbox{--- 581}\par\smallskip
\noindent\hangindent=1em \textsc{Soldner}: Neue Methode, beobachtete Azimuthe zu reduciren \mbox{.\ .\ .\ .\ .} \hfill\mbox{1815 März 23}\quad\mbox{--- 587}\par\smallskip
\noindent\hangindent=1em \textsc{Stefenelli}: Beiträge zur Berechnung beobachteter Azimuthe \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1815 März 23}\quad\mbox{--- 587}\par\smallskip
\noindent\hangindent=1em \textsc{Piazzi}: Praecipuarum stellarum inerrantium positiones etc. Palermo 1814 \mbox{.} \hfill\mbox{1815 Juni 10}\quad\mbox{--- 590}\par\smallskip
\noindent\hangindent=1em \textsc{Müller}: Berechnung der Sonnenfinsternisse \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1816 Febr. 3}\quad\mbox{--- 591}\par\smallskip
\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno bisestile 1816 \mbox{.\ .\ .} \hfill\mbox{1816 März 23}\quad\mbox{--- 592}\par\smallskip
\noindent\hangindent=1em \textsc{Harding}: Himmelsatlas. Lieferung V. \mbox{.\ .\ .\ .\raisebox{.4ex}{\rotatebox{-60}{-}}\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1817 Jan. 9}\quad\mbox{--- 593}\par\smallskip
\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1818 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1817 April 5}\quad\mbox{--- 595}\par\smallskip
\noindent\hangindent=1em \textsc{Schumacher}: De latitudine speculae Manhemiensis. Copenhagen 1816 \mbox{.\ .} \hfill\mbox{1817 Mai 12}\quad\mbox{--- 597}\par\smallskip
\noindent\hangindent=1em Tavole delle parallassi, di altezza e di latitudine calcolate dagli astronomi dell' osservatorio\ .\ .\ . nel collegio Romano. Rom 1816 \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1817 Juli 7}\quad\mbox{--- 599}\par\smallskip
\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1817. Mailand 1816 \mbox{.} \hfill\mbox{1817 Sept. 8}\quad\mbox{---\textperiodcentered{} 601}\par\smallskip
\endgroup

\clearpage
\SourceLeaf{669}
\noindent\makebox[10mm][l]{\textbf{664}}%
\parbox[b]{\dimexpr\textwidth-20mm\relax}{\centering\small\textbf{GAUSS WERKE. BAND VI. INHALT.}}%
\makebox[10mm][r]{}\par\nobreak\medskip
\begingroup
\raggedright
\noindent\hangindent=1em \textsc{Delambre}: Tables écliptiques .des; satellites de Jupiter, d'après la théorie de M. le marquis de \textsc{Laplace}, etc. Paris 1817 \mbox{.\ .\ .\raisebox{-.3ex}{.}\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 März 19}\quad\mbox{Seite 603}\par\smallskip
\noindent\hangindent=1em \textsc{Prosperin}: Bahnen der Nebenplaneten um die Sonne etc.\ .\ .\ . Nova acta. regiae societatis scientiarum Upsaliensis \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 Mai 2}\quad\mbox{--- 604}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1820 \mbox{.\ \raisebox{.25ex}{-}\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1818 Mai 21}\quad\mbox{--- 605}\par\smallskip
\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1820. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1819 März 11}\quad\mbox{--- 609}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1821 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1819 Mai 20}\quad\mbox{--- 611}\par\smallskip
\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1821 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1819 Nov. 29}\quad\mbox{--- 615}\par\smallskip
\noindent\hangindent=1em \textsc{Piazzi}: Lezioni elementari di astronomia \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1820 Jan. 6}\quad\mbox{--- 617}\par\smallskip
\noindent\hangindent=1em \textsc{Hallaschka}: Elementa eclipsium, quae potitur tellus etc. \mbox{.\ .\ .\ .\ .\ .\ .} \hfill\mbox{1820 Jan. 29}\quad\mbox{--- 619}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1822 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1820 Febr. 7}\quad\mbox{--- 619}\par\smallskip
\noindent\hangindent=1em \textsc{Gerling}: Sonnenfinsterniss 1820 Sept. 7 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1820 Juni 26}\quad\mbox{--- 622}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1823 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1821 Jan. 8}\quad\mbox{--- 625}\par\smallskip
\noindent\hangindent=1em \textsc{Brambilla}: Effemeridi astronomiche di Milano per l'anno 1823 \mbox{.\ .\ .\ .\ .} \hfill\mbox{1823 April 21}\quad\mbox{--- 629}\par\smallskip
\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1826 \mbox{.\ \raisebox{.25ex}{-}\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1824 Jan. 3}\quad\mbox{--- 630}\par\smallskip
\noindent\hangindent=1em \textsc{Pasquich}'s Ehrenrettung \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hspace{.6em}\ .\ .\ .\ .\ .\ .} \hfill\mbox{1824 März 3}\quad\mbox{--- 634}\par\smallskip
\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1826 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1824 Mai 17}\quad\mbox{--- 638}\par\smallskip
\noindent\hangindent=1em \textsc{Damoiseau}: Tables de la lune etc.\ .\ .\ . Paris 1824 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1825 Febr. 7}\quad\mbox{--- 640}\par\smallskip
\noindent\hangindent=1em Observations astronomiques. faites à l'observatoire royal de Paris. Paris 1825 \hfill\mbox{1826 Aug. 14}\quad\mbox{--- 641}\par\smallskip
\noindent\hangindent=1em J. F. W. \textsc{Herschel} and \textsc{James}. \textsc{South}: Observations of 380 double and triple stars, made in the. years 1821, 1822 and 1823.\ \raisebox{.15ex}{.} London \mbox{.\ .\ .\ .\ .\ .} \hfill\mbox{1826 Dec. 18}\quad\mbox{--- 642}\par\smallskip
\noindent\hangindent=1em Astronomical observations .made at Göttingen from 1756 to 1761 by \textsc{Tobias Mayer}. Published by order of the commissioners of latitude. London 1826 \hfill\mbox{1827 Oct. 6}\quad\mbox{--- 644}\par\smallskip
\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1829 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1828 Jan. 10}\quad\mbox{--- 645}\par\smallskip
\noindent\hangindent=1em \textsc{Moll}: Mercurius in Sole visus. 1832 Mai 5. Utrecht. Amsterdam 1833 \mbox{.\ .} \hfill\mbox{1833 Oct. 21}\quad\mbox{--- 648}\par\smallskip
\noindent\hangindent=1em \textsc{Steinheil}: Preisschrift über zwei neue Photometer \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1835 März 5}\quad\mbox{--- 649}\par\smallskip
\noindent\hangindent=1em \textsc{Beer} und \textsc{Mädler}: Beiträge zur physischen Kenntniss der himmlischen Körper im Sonnensysteme. Weimar 1841. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}\par\smallskip
\noindent\hangindent=1em Fragments sur les corps célestes du système solaire. Paris 1840 \mbox{.\ .\ .\ .} \hfill\mbox{1841 Aug. 30}\quad\mbox{--- 652}\par\smallskip
\noindent\hangindent=1em \textsc{Beima}: De annulo Saturni. Leyden 1842 \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{1842 Dec. 5}\quad\mbox{--- 654}\par\smallskip
\noindent\hangindent=1em \emph{Bemerkungen von Schering} \mbox{.\ .\raisebox{-.3ex}{.}\ .\ .\ .\ .\raisebox{-.3ex}{.}\ .\raisebox{-.3ex}{.}\ .\ .\ .\ \raisebox{.1ex}{\rotatebox{35}{-}}\ .\ .\ .\ .\ .\ .\raisebox{-.3ex}{.}\ .\ .\ .\ .\ .\ .\ .\ .} \hfill\mbox{}\quad\mbox{--- 654}\par\smallskip
\endgroup
\begin{center}\rule{.25\textwidth}{.3pt}\end{center}
\vspace{1.5\baselineskip}
\bigskip
\begin{center}
GÖTTINGEN,\par\medskip
{\small GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-DRUCKEREI}\par\smallskip
{\footnotesize W. FR. KAESTNER.}
\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\pagestyle{empty}
\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}
\setlength{\parskip}{.65\baselineskip}
\pdfbookmark[0]{Modern edition notice}{orig-modern-edition-notice}\hypertarget{orig-modern-edition-notice}{}\zlabel{orig-modern-edition-notice}
\begin{center}
{\Large Modern edition notice}
\end{center}

Carl Friedrich Gauss, \emph{Werke}, sechster Band (Göttingen, 1874), issued by the Königliche Gesellschaft der Wissenschaften zu Göttingen. The historical text preserves the printed attributions, including Ernst Schering's concluding remarks.

The inherited LaTeX transcription and typesetting are credited to OpenAI GPT-6 Astra at reasoning effort max. Source comparisons and LaTeX corrections are AI-produced, including work by GPT-6.1 Sol at reasoning effort ultra.

The reader follows source leaves 2--669 (through printed page 664), including the historical titles, portrait, concluding remarks, contents and printer's imprint. Twelve leaves without historical print appear as blank pages. Material omitted by the collected edition is outside this transcription. The LaTeX reader uses modern type. Some source marks have qualified readings.

\textbf{Principal digital source.} Niedersächsische Staats- und Universitätsbibliothek Göttingen, \emph{Astronomische Abhandlungen}, 1874, \emph{Werke}, Band VI; GDZ digital edition dated 15 April 2002, identifier PPN236007467. The portrait is reproduced from this digitization.
\href{https://resolver.sub.uni-goettingen.de/purl?PPN236007467}{GDZ digitization}.

\textbf{Supplementary witnesses for selected readings}

\begin{itemize}
\item The University of California Libraries copy of \emph{Werke}, Band VI (1874), digitized by the Internet Archive, identifier \texttt{werkecarlf06gausrich}.
\href{https://archive.org/details/werkecarlf06gausrich}{Internet Archive copy}.
\item \emph{Göttingische gelehrte Anzeigen}, digitized by SUB Göttingen. \href{https://resolver.sub.uni-goettingen.de/purl?PPN319721507_1812}{1812}, pp.~1009--1010 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN319721507_1818}{1818}, p.~808 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN319721507_1819}{1819}, pp.~403, 800, 1905--1906 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN319721507_1820}{1820}, pp.~35--36, 226, 227, 228, 230, 232, 1025, 1027, 1028 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN385030444_1823_1}{1823}, pp.~633--635 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN385030444_1824_2}{1824}, p.~794 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN319721507_1827}{1827}, pp.~1585--1588 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN385030444_1833_2}{1833}, pp.~1687--1688 / \href{https://resolver.sub.uni-goettingen.de/purl?PPN385030444_1835_1}{1835}, pp.~329--331.
\item Giuseppe Piazzi, \emph{Lezioni elementari di astronomia ad uso del real osservatorio di Palermo}, tomo II (Palermo: dalla Stamperia Reale, 1817), p.~182. ETH-Bibliothek Zürich, Rar 15813; e-rara digitization, online since 27 September 2016.
\href{https://doi.org/10.3931/e-rara-49276}{E-rara digitization}.
\item J.~E. Bode, \href{https://www.digitale-sammlungen.de/en/view/bsb10538437?page=218}{\emph{Astronomisches Jahrbuch für das Jahr 1810}} (Berlin, 1807), p.~210, and \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=302}{\emph{Monatliche Correspondenz}}, vol.~XVI (September 1807), p.~288. Bayerische Staatsbibliothek, MDZ.
\end{itemize}

\clearpage
\pdfbookmark[0]{Digitization source notice}{orig-digitization-source-notice}\hypertarget{orig-digitization-source-notice}{}\zlabel{orig-digitization-source-notice}
\begin{center}
{\Large Digitization source notice}
\end{center}

The following notice and contact information appear on the metadata leaf of the principal SUB Göttingen source PDF, PPN236007467. They are reproduced as a source notice, separately from the historical text.

\textbf{Terms and Conditions}

The Goettingen State and University Library provides access to digitized documents strictly for noncommercial educational, research and private purposes and makes no warranty with regard to their use for other purposes. Some of our collections are protected by copyright. Publication and/or broadcast in any form (including electronic) requires prior written permission from the Goettingen State- and University Library.

Each copy of any part of this document must contain there Terms and Conditions. With the usage of the library's online system to access or download a digitized document you accept the Terms and Conditions.

Reproductions of material on the web site may not be made for or donated to other repositories, nor may be further reproduced without written permission from the Goettingen State- and University Library.

For reproduction requests and permissions, please contact us. If citing materials, please give proper attribution of the source.

\textbf{Contact}

Niedersächsische Staats- und Universitätsbibliothek Göttingen\par
Georg-August-Universität Göttingen\par
Platz der Göttinger Sieben 1\par
37073 Göttingen\par
Germany\par
Email: \href{mailto:gdz@sub.uni-goettingen.de}{gdz@sub.uni-goettingen.de}
\clearpage
\endgroup

%% file: gauss_werke_06_english.tex
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small ELLIPTIC ELEMENTS OF PALLAS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\SourceGathering}[1]{\marginpar{\raggedright\scriptsize\bfseries #1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{palladis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\ensuremath{\mathord{\text{\GaussWasy{19}}}}}
\GaussNewcommand{\MeanMotionGlyph}{\mathord{7}}
\providecommand{\LatitudeSymbols}{}
\GaussNewcommand{\ApproxBeta}{\beta}
\GaussNewcommand{\ObservedBeta}{\varbeta}
\GaussNewcommand{\DescendingNode}{\mathord{\text{\GaussWasy{20}}}}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\GaussNewcommand{\Opposition}{\mathord{\text{\GaussWasy{87}}}}
\GaussNewcommand{\MoonLeft}{\mathord{\text{\GaussWasy{37}}}}
\GaussNewcommand{\Mercury}{\mathord{\text{\GaussWasy{39}}}}
\GaussNewcommand{\Earth}{\mathord{\text{\GaussWasy{38}}}}
\GaussNewcommand{\Jupiter}{\mathord{\text{\GaussWasy{88}}}}
\GaussNewcommand{\Taurus}{\mathord{\text{\GaussWasy{93}}}}
\GaussNewcommand{\Virgo}{\mathord{\text{\GaussWasy{96}}}}
\GaussNewcommand{\Aquarius}{\mathord{\text{\GaussWasy{101}}}}
\GaussNewcommand{\Ceres}{\mathord{\text{\GaussGlyph{26B3}{GaussCeres.pdf}}}}
\GaussNewcommand{\Pallas}{\mathord{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}}
\GaussNewcommand{\Juno}{\mathord{\text{\GaussGlyph{26B5}{GaussJuno.pdf}}}}
\GaussNewcommand{\CeresReversed}{\mathord{\text{\reflectbox{\GaussGlyph{26B3}{GaussCeres.pdf}}}}}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\clearpage
\thispagestyle{empty}
\SourceLeaf{2}
\pdfbookmark[0]{Carl Friedrich Gauss, Works. Volume VI}{en-half-title}\hypertarget{en-half-title}{}\zlabel{en-half-title}
\vspace*{.357\textheight}
{\centering
{\fontsize{16.2}{20}\selectfont\bfseries CARL FRIEDRICH GAUSS WORKS\par}
\vspace{35pt}
{\fontsize{11}{14}\selectfont\bfseries VOLUME VI.\par}
}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{3}\null\par
\clearpage
%
\thispagestyle{empty}
\SourceLeaf{4}
\pdfbookmark[0]{Carl Friedrich Gauss, Works. Sixth Volume. 1874}{en-full-title}\hypertarget{en-full-title}{}\zlabel{en-full-title}
\vspace*{28pt}
{\centering
{\fontsize{21.2}{25}\selectfont\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{33pt}
{\fontsize{24}{29}\selectfont\bfseries WORKS\par}
\vspace{48pt}
{\fontsize{10}{13}\selectfont\leavevmode
\pdfliteral direct{/Span << /ActualText (SIXTH VOLUME.) >> BDC}%
\textls[550]{SIXTH VOLUME}.%
\pdfliteral direct{EMC}\par}
\vspace{51pt}
\includegraphics[height=2.05in]{en_native004_portrait.png}\par
\vfill
{\fontsize{8.4}{11}\selectfont\leavevmode
\pdfliteral direct{/Span << /ActualText (EDITED) >> BDC}%
\textls[355]{EDITED}%
\pdfliteral direct{EMC}\par}
\vspace{11pt}
{\fontsize{5.8}{8}\selectfont\bfseries BY THE\par}
\vspace{9pt}
{\fontsize{9.35}{12}\selectfont\bfseries ROYAL SOCIETY OF SCIENCES\par}
\vspace{10pt}
{\fontsize{5.8}{8}\selectfont\bfseries IN\par}
\vspace{9pt}
{\fontsize{10.4}{13}\selectfont\bfseries\textls[120]{GÖTTINGEN}\par}
\vspace{10pt}
{\fontsize{9}{11}\selectfont\bfseries 1874.\par}
}
\vspace*{21pt}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{5}\null\par
\clearpage
%
\thispagestyle{empty}
\pdfbookmark[0]{Edition and Sources}{en-translation-sources}\hypertarget{en-translation-sources}{}\zlabel{en-translation-sources}
\begin{center}\textbf{Edition and Sources}\end{center}
\noindent This AI-translated edition presents the astronomical writings collected in Carl Friedrich Gauss’s \textit{Werke}, vol.~VI (Göttingen, 1874): papers, observations, excerpts from correspondence and reviews. The historical title pages and portrait accompany the text, together with Ernst Schering’s own editorial remarks. The translations follow the collected text, including its historical editorial selections and notes. References to pages of the original collected volume retain its 1874 pagination. Sources and translation parallels are identified in the accompanying notes. The title-page vignette is reproduced from the copy digitized by \href{https://archive.org/details/werkecarlf06gausrich/page/n8/mode/1up}{University of California Libraries}.
\par\medskip\noindent\textbf{Elliptic Elements of Pallas}
\par\smallskip
\noindent This AI translation covers all fifteen articles and the tables of Gauss’s \textit{Disquisitio de elementis ellipticis Palladis}. It follows the Latin text in \textit{Werke}, vol.~VI (Göttingen, 1874), including the paper’s historical title. The volume title pages and portrait also come from that edition. The paper was presented on 25 November 1810 and printed in volume~I of the \textit{Commentationes societatis regiae scientiarum Gottingensis recentiores} in 1811. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Göttingen digitization}.
\par\smallskip\noindent Historical parallels include the German \href{https://www.digitale-sammlungen.de/de/view/bsb10538613?page=463}{editorial extract of November 1811}, the German version of parts of Articles~10--15 edited and translated by Anton Börsch and Paul Simon (Berlin, 1887, pp.~118--128), and Hale F. Trotter’s \href{https://www.york.ac.uk/depts/maths/histstat/gausspallas.htm}{English excerpt} from Joseph Bertrand’s French, in Princeton Technical Report No.~5 (1957). The Börsch and Simon collection has a foreword by Helmert. German orbital terminology was also compared with E. F. M. Jochim’s \textit{Satellitenbewegung}, vol.~III, version of 9 February 2022, pp.~60 and 63.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage
%
\thispagestyle{empty}
\SourceLeaf{6}
\pdfbookmark[0]{Investigation of the Elliptic Elements of Pallas. Title}{en-palladis-title}\hypertarget{en-palladis-title}{}\zlabel{en-palladis-title}
\vspace*{.122\textheight}
{\centering
{\fontsize{13.4}{17}\selectfont\bfseries\leavevmode
\pdfliteral direct{/Span << /ActualText (INVESTIGATION) >> BDC}%
\textls[190]{INVESTIGATION}%
\pdfliteral direct{EMC}\par}
\vspace{16pt}
{\fontsize{6.8}{9}\selectfont\bfseries OF THE\par}
\vspace{8pt}
{\fontsize{14.9}{18}\selectfont\bfseries ELLIPTIC ELEMENTS OF PALLAS\par}
\vspace{20pt}
{\fontsize{6.8}{9}\selectfont\bfseries FROM THE\par}
\vspace{9pt}
{\fontsize{10.2}{13}\selectfont\bfseries
OPPOSITIONS OF 1803, 1804, 1805, 1807, 1808, 1809\par}
\vspace{60pt}
{\fontsize{6.7}{9}\selectfont\bfseries\leavevmode
\pdfliteral direct{/Span << /ActualText (BY) >> BDC}%
\textls[260]{BY}%
\pdfliteral direct{EMC}\par}
\vspace{40pt}
{\fontsize{9.55}{12}\selectfont\bfseries\textls[70]{CARL FRIEDRICH GAUSS}\par}
\vspace{45pt}
{\fontsize{6.8}{9}\selectfont\bfseries SUBMITTED TO THE ROYAL SOCIETY ON XXV. NOV. MDCCCX.\par}
}
\vfill
{\centering
\rule{.63\linewidth}{.3pt}\par
\vspace{4pt}
{\fontsize{9.1}{12}\selectfont
Commentationes societatis regiae scientiarum Gottingensis recentiores.\enspace Vol.~\textsc{i}.\par
\vspace{5pt}
Göttingen \textsc{mdcccxi}.\par}
\vspace{5pt}
\rule{.63\linewidth}{.3pt}\par
}
\nobreak\vspace{30pt}
\noindent{\footnotesize\bfseries VI.\hfill 1}\hspace*{.183\linewidth}\par
\vspace*{.108\textheight}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{7}\null\par
\clearpage
%
\SourceLeaf{8}
\pdfbookmark[0]{Investigation of the Elliptic Elements of Pallas}{en-palladis}\hypertarget{en-palladis}{}\zlabel{en-palladis}
\begin{center}
{\large INVESTIGATION}\par\medskip
{\Large OF THE ELLIPTIC ELEMENTS OF PALLAS}\par\medskip
FROM THE OPPOSITIONS OF 1803, 1804, 1805, 1807, 1808, 1809.
\par\medskip
\rule{.09\linewidth}{.3pt}
\end{center}
\Article{1}
The primary planet Pallas, discovered in March 1802, has had seven periodic apparitions so far. But since the planet had already passed opposition with the Sun on the day it was first discovered, only six oppositions have been counted to date; most of these were observed fairly well at several observatories and could therefore be determined with sufficient precision. The opposition of 1808 alone must be excepted. In that year the planet was at the aphelion of its orbit, and its faint light caused considerable difficulties for observers. To tell the truth, astronomers neglected it somewhat. The distinguished \textsc{von Lindenau} did provide quite a large number of right ascensions, observed with his usual care around the time of opposition with the excellent meridian telescope of the Seeberg Observatory. From elsewhere, however, I could obtain only a few declinations, and these were much less certain. It was therefore impossible to establish this opposition with the same precision as the others, and the latitude in particular remained too uncertain.
\Article{2}
As soon as the observations for any apparition had ended, I made a practice each year of collecting them all, examining them carefully, and combining them with the observations of preceding years so as to obtain a still \SourceLeaf{9}\SourceGathering{1\textsuperscript{*}}more accurate determination of the elliptic elements. The last calculation of this kind, carried out toward the end of 1807, yielded the elements published in the January 1808 issue of Vol. XVII of the distinguished \textsc{von Zach}’s Commercium literarium astronomicum. They agreed very well with all four oppositions observed up to that time. The next year, after the fifth opposition, the scarcity of reliable observations deterred me from making new calculations. I returned to them only when the observations made in 1809 around the sixth opposition allowed me to undertake the calculation of both oppositions together. I announced it in our Learned Notices of 24 February 1810.

Here is an overview of all six oppositions observed so far:
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r r|r|r|r}
\multicolumn{3}{c|}{\shortstack{Time of opposition at the\\Göttingen meridian}}&\shortstack{Days from the start\\of 1803}&\shortstack{Heliocentric\\longitude}&\shortstack{Geocentric\\latitude}\\\hline
1803 June&30.&$0^{\mathrm h}\;27^{\mathrm m}\;32^{\mathrm s}$&181.019120&$277^{0}\;39^{\prime}\;24^{\prime\prime}0$&$+46^{0}\;26^{\prime}\;36^{\prime\prime}0$\\
1804 Aug.&30.&$4\;58\;27$&608.207257&$337\;0\;36.1$&$+15\;1\;49.8$\\
1805 Nov.&29.&$11\;15\;4$&1064.468796&$67\;20\;42.9$&$-54\;30\;54.9$\\
1807 May&4.&$14\;37\;41$&1585.609502&$223\;37\;27.7$&$+42\;11\;25.6$\\
1808 July&26.&$21\;17\;32$&2034.887176&$304\;2\;59.7$&$+37\;43\;53.7$\\
1809 Sept.&22.&$16\;10\;20$&2457.673843&$359\;40\;4.4$&$-7\;22\;10.1$
\end{tabular}\end{center}
\Article{3}
If Pallas moved exactly in an ellipse and followed \textsc{Kepler}’s laws, the latest elements, which agree very well with the four oppositions of 1803, 1804, 1805, 1807, could still contain only very slight errors, and they would surely have to agree with the next oppositions as well to within one or two minutes of arc. In fact the agreement fell so far short of this that those elements already showed a discrepancy of up to four minutes of arc at the fifth opposition and were twelve minutes of arc off at the sixth. Our planet is subject to such large perturbations from the other planets, especially Jupiter, that exact and lasting agreement between the phenomena and purely elliptic motion cannot be obtained. It is also clear from this that different elements will result according to which four oppositions are taken as the basis. This was confirmed by calculating two other sets of elements, one of which I recently derived from the oppositions \SourceLeaf{10}of 1804, 1805, 1807, 1808, and the other from those of 1805, 1807, 1808, 1809. To make it easier to compare these different sets of elements, I give each of them here.

\Needspace{14\baselineskip}
\begin{center}I.\quad\textit{Elliptic elements of Pallas from the oppositions of}\par
1803, 1804, 1805, 1807.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent
\par\endgroup

\Needspace{13\baselineskip}
\begin{center}II.\quad\textit{Elliptic elements of Pallas from the oppositions of}\par
1804, 1805, 1807, 1808.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent%
\par\endgroup

\Needspace{13\baselineskip}
\begin{center}III.\quad\textit{Elliptic elements of Pallas from the oppositions of}\par
1805, 1807, 1808, 1809.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent%
\par\endgroup
\SourceLeaf{11}
\Article{4}
I showed in Section II of Book II of the Theoria motus corporum coelestium how the elliptic orbit of a planet can be determined from four observations, only two of which are complete. The solution given there treats the problem in the greatest generality. For the special case in which the four observations are oppositions, however, it is preferable to use another method. I hope astronomers will welcome an account of it. This method does require approximate knowledge of each of the elements, or at least of the four given by the inclination of the orbit, the longitude of the node, the longitude of the perihelion, and the eccentricity. But nothing prevents us from assuming that we already have this knowledge from an earlier calculation. The essential point depends on solving the problem below.
\begin{quote}\itshape
‘Given four longitudes of the planet in its orbit corresponding to given times, find the longitude of the perihelion, the eccentricity, the mean daily motion, and the epoch of mean longitude’
\end{quote}
I shall give the solution in the next article.
\Article{5}
Since the longitude of the perihelion is assumed to be approximately known already, subtract it from the longitudes in the orbit to obtain the approximate true anomalies $v$, $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$. That longitude may either be treated as constant or, if its annual variation is known, adjusted to each time as appropriate. Let $e=\sin\varphi$ be the approximate eccentricity. Using it, compute by the known methods the mean anomalies $M$, $M^{\prime}$, $M^{\prime\prime}$, $M^{\prime\prime\prime}$ corresponding to the true anomalies $v$, $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$. Now denote the times by $t$, $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$. Their differences $t^{\prime}-t$, $t^{\prime\prime}-t^{\prime}$, $t^{\prime\prime\prime}-t^{\prime\prime}$ would have to be proportional to the differences $M^{\prime}-M$, $M^{\prime\prime}-M^{\prime}$, $M^{\prime\prime\prime}-M^{\prime\prime}$ if we had started from the true values of the longitude of the perihelion and of the angle $\varphi$. Otherwise, the corrections to be applied to these quantities will be found as follows. On setting
\[
\begin{aligned}
m&=-\frac{\cos\varphi^3}{(1+e\cos v)^2},&n&=\frac{m(2+e\cos v)\sin v}{\cos\varphi^{\prime}}\\[6pt]
m^{\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime})^2},&n^{\prime}&=\frac{m^{\prime}(2+e\cos v^{\prime})\sin v^{\prime}}{\cos\varphi}\\[6pt]
m^{\prime\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime\prime})^2},&n^{\prime\prime}&=\frac{m^{\prime\prime}(2+e\cos v^{\prime\prime})\sin v^{\prime\prime}}{\cos\varphi}\\[6pt]
m^{\prime\prime\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime\prime\prime})^2},&n^{\prime\prime\prime}&=\frac{m^{\prime\prime\prime}(2+e\cos v^{\prime\prime\prime})\sin v^{\prime\prime\prime}}{\cos\varphi}
\end{aligned}
\]
\noindent\SourceLeaf{12}
it follows from Article 15 of the Theoria Motus Corporum Coelestium that if we imagine the perihelion corrected by the small increment $\mathrm d\Pi$ and the angle $\varphi$ by the increment $\mathrm d\varphi$, the corrected values of the mean anomalies become
\[
\begin{gathered}
M+m\mathrm d\Pi+n\mathrm d\varphi\\
M^{\prime}+m^{\prime}\mathrm d\Pi+n^{\prime}\mathrm d\varphi\\
M^{\prime\prime}+m^{\prime\prime}\mathrm d\Pi+n^{\prime\prime}\mathrm d\varphi\\
M^{\prime\prime\prime}+m^{\prime\prime\prime}\mathrm d\Pi+n^{\prime\prime\prime}\mathrm d\varphi
\end{gathered}
\]
provided that powers and products of the corrections $\mathrm d\Pi$, $\mathrm d\varphi$ can be neglected. We thus obtain three expressions for the mean daily motion relative to the perihelion, namely
\[
\begin{gathered}
\frac{M^{\prime}-M}{t^{\prime}-t}+\frac{m^{\prime}-m}{t^{\prime}-t}\mathrm d\Pi+\frac{n^{\prime}-n}{t^{\prime}-t}\mathrm d\varphi\\[5pt]
\frac{M^{\prime\prime}-M^{\prime}}{t^{\prime\prime}-t^{\prime}}+\frac{m^{\prime\prime}-m^{\prime}}{t^{\prime\prime}-t^{\prime}}\mathrm d\Pi+\frac{n^{\prime\prime}-n^{\prime}}{t^{\prime\prime}-t^{\prime}}\mathrm d\varphi\\[5pt]
\frac{M^{\prime\prime\prime}-M^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}+\frac{m^{\prime\prime\prime}-m^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}\mathrm d\Pi+\frac{n^{\prime\prime\prime}-n^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}\mathrm d\varphi
\end{gathered}
\]
from whose equality the unknowns $\mathrm d\Pi$, $\mathrm d\varphi$ will be obtained. Substituting them into one of the expressions yields the corrected mean motion, from which the semimajor axis too will be determined by the known method. Finally, substituting the values of the corrections $\mathrm d\Pi$, $\mathrm d\varphi$ into the expression for any one of the mean anomalies gives its corrected value and hence the epoch of mean longitude, to be transferred to an arbitrary time.

It is also easy to see how account may be taken of both periodic and secular perturbations, if necessary. The given longitudes in the orbit need only be cleared of the periodic perturbations before they enter the calculation. The secular perturbations must be used to transfer the longitude of the perihelion and the eccentricity assumed for an arbitrary epoch to the individual times $t$, $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$.
\Article{6}
Let us now see how this can be used to determine the orbit from four observed oppositions. At the first opposition, let the longitude of the planet in the ecliptic be $\alpha$, the geocentric latitude $\varbeta$, the distance of the Earth from the Sun $R$, the approximate longitude of the ascending node $\AscendingNode$, and the approximate inclination of the orbital plane to the ecliptic $i$. For the quantities at the other oppositions I use the corresponding symbols with one, two, or three primes. From $\alpha$, $\AscendingNode$, $i$ we obtain the longitude in the orbit by the known
\SourceLeaf{13}formula, and a similar calculation is based on the other three longitudes in the ecliptic. From these four longitudes in the orbit we obtain the elliptic elements by the instructions in the preceding article, and from these in turn the four radius vectors $r$, $r^{\prime}$, $r^{\prime\prime}$, $r^{\prime\prime\prime}$ by the known formulas. Now set
\[
\frac{R\sin\varbeta}{r}=\sin(\varbeta-\gamma),\qquad \frac{R^{\prime}\sin\varbeta^{\prime}}{r^{\prime}}=\sin(\varbeta^{\prime}-\gamma^{\prime})\quad\text{etc.}
\]
Then $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ will evidently be the four heliocentric longitudes derived from the geocentric latitudes. Let us derive them also from the longitudes by setting
\[
\operatorname{tang}i\sin(\alpha-\AscendingNode)=\operatorname{tang}\delta,\qquad \operatorname{tang}i\sin(\alpha^{\prime}-\AscendingNode)=\operatorname{tang}\delta^{\prime}\ \text{etc.}
\]
It is clear that $\gamma=\delta$, $\gamma^{\prime}=\delta^{\prime}$, $\gamma^{\prime\prime}=\delta^{\prime\prime}$, $\gamma^{\prime\prime\prime}=\delta^{\prime\prime\prime}$ would have to hold if the true values had been taken for $\AscendingNode$ and $i$, provided that the same ellipse could satisfy all four oppositions, which make the problem overdetermined. If it turns out otherwise, the corrections $\mathrm d\AscendingNode$, $\mathrm di$ to be applied to $\AscendingNode$, $i$ are obtained as follows. Insofar as these corrections are treated as small quantities of the first order, whose powers and products may be neglected, the values $\AscendingNode+\mathrm d\AscendingNode$, $i+\mathrm di$ will evidently yield, in place of the latitudes $\gamma$, $\delta$, $\gamma^{\prime}$, $\delta^{\prime}$ and so on, others of this form
\[
\begin{array}{ll}
\gamma+a\mathrm d\AscendingNode+b\mathrm di,&\delta+c\mathrm d\AscendingNode+f\mathrm di\\
\gamma^{\prime}+a^{\prime}\mathrm d\AscendingNode+b^{\prime}\mathrm di,&\delta^{\prime}+c^{\prime}\mathrm d\AscendingNode+f^{\prime}\mathrm di\quad\text{etc.}
\end{array}
\]
where the coefficients $c$, $f$, $c^{\prime}$, $f^{\prime}$ and so on are found from the formulas
\[
\begin{array}{ll}
c=-\frac12\sin2\delta\operatorname{cotang}(\alpha-\AscendingNode),&f=\dfrac{\sin2\delta}{\sin2i}\\[5pt]
c^{\prime}=-\frac12\sin2\delta^{\prime}\operatorname{cotang}(\alpha^{\prime}-\AscendingNode),&f^{\prime}=\dfrac{\sin2\delta^{\prime}}{\sin2i}\quad\text{etc.}
\end{array}
\]
We could also determine the coefficients $a$, $b$ and so on by analytical operations, but I prefer the following method. I repeat the calculation just described, replacing the longitude of the node $\AscendingNode$ by another value that differs from it by a small amount chosen at will. This readily gives the numerical values of the coefficients $a$, $a^{\prime}$ and so on. Repeating the same calculation again with a slightly different inclination similarly gives the values of the coefficients $b$, $b^{\prime}$ and so on. At the same time, this shows how large the corrections to the elliptic elements will be when the quantities $\AscendingNode$, $i$ are corrected by small amounts.

\SourceLeaf{14}
This gives \textit{four} equations for determining the corrections $\mathrm d\AscendingNode$, $\mathrm di$
\[
\begin{gathered}
\gamma-\delta+(a-c)\mathrm d\AscendingNode+(b-f)\mathrm di=0\\
\gamma^{\prime}-\delta^{\prime}+(a^{\prime}-c^{\prime})\mathrm d\AscendingNode+(b^{\prime}-f^{\prime})\mathrm di=0\\
\gamma^{\prime\prime}-\delta^{\prime\prime}+(a^{\prime\prime}-c^{\prime\prime})\mathrm d\AscendingNode+(b^{\prime\prime}-f^{\prime\prime})\mathrm di=0\\
\gamma^{\prime\prime\prime}-\delta^{\prime\prime\prime}+(a^{\prime\prime\prime}-c^{\prime\prime\prime})\mathrm d\AscendingNode+(b^{\prime\prime\prime}-f^{\prime\prime\prime})\mathrm di=0
\end{gathered}
\]
The unavoidable errors in the observations will hardly allow these equations to be satisfied exactly. The most suitable values of the unknowns $\mathrm d\AscendingNode$, $\mathrm di$ will therefore be determined by the principles explained in Section III of Book II of the Theoria Motus Corporum Coelestium. From these values the corrections to the other elements are readily derived as just described,
\Article{7}
Let me add a few observations to these instructions.

I. It hardly needs pointing out that our formulas also apply when the nodes are not regarded as stationary. One need only reduce the assumed longitude of the node from its epoch to the four times as appropriate and use these four different values for the respective four positions in those formulas. The same holds for the inclination, provided that its secular variation is known and seems worth taking into account. If we also wish to include the perturbations of the heliocentric latitude in the calculation, they must evidently be either subtracted from $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ or added to $\delta$, $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ in the preceding equations.

III. Whenever the orbital inclination and eccentricity are moderate, the coefficients $a$, $b$, $a^{\prime}$, $b^{\prime}$ and so on become so small that they can be neglected and the second and third calculations prescribed above can therefore be dispensed with. After finding the corrections $\mathrm d\AscendingNode$, $\mathrm di$, unless they happen to be very small, one must then calculate the longitudes in the orbit afresh from the corrected values of the longitude of the node and the inclination, namely $\AscendingNode+\mathrm d\AscendingNode$, $i+\mathrm di$. If the corrected longitudes in the orbit differ from the earlier uncorrected values by several seconds of arc, the elliptic elements must be calculated again according to Article 5. In any case it will hardly ever be necessary to recalculate the coefficients $m$, $n$, $m^{\prime}$ and so on, as their values are already found accurately enough under the first hypothesis.
\SourceLeaf{15}\SourceGathering{VI.~2}
\Article{8}
To make the preceding instructions clearer, I give here the complete calculation by which the third set of elements was determined from the oppositions of 1805, 1807, 1808, 1809. I assumed the longitude of the ascending node for the beginning of 1803 to be $172^{0}\,28^{\prime}\,46^{\prime\prime}8=\AscendingNode$ and the orbital inclination to be $34^{0}\,37^{\prime}\,31^{\prime\prime}5$. I reduced the longitude to the times of the individual oppositions by adding the precession $2^{\prime}\,26^{\prime\prime}01$, $3^{\prime}\,37^{\prime\prime}50$, $4^{\prime}\,39^{\prime\prime}12$, $5^{\prime}\,37^{\prime\prime}11$. I then used the longitudes to derive the heliocentric latitudes
\[
\begin{array}{rrr}
\delta=-33^{0}&40^{\prime}&50^{\prime\prime}63\\
\delta^{\prime}=+28&14&51.24\\
\delta^{\prime\prime}=+27&20&55.86\\
\delta^{\prime\prime\prime}=-4&52&28.44
\end{array}
\]
\[
\begin{array}{ll}
c=+0.1252,&f=-0.9870\\
c^{\prime}=-0.3366.&f^{\prime}=+0.8917\\
c^{\prime\prime}=+0.3609.&f^{\prime\prime}=+0.8727\\
c^{\prime\prime\prime}=+0.6803,&f^{\prime\prime\prime}=-0{,}1811
\end{array}
\]
We also obtain the arguments of latitude
\[
\begin{array}{rrr}
257^{0}&25^{\prime}&6^{\prime\prime}73\\
56&24&5.96\\
126&2&55.07\\
188&36&2.69
\end{array}
\]
from which the elliptic elements are to be obtained. For this purpose I set the angle $\varphi=14^{0}\,10^{\prime}\,4^{\prime\prime}08$, as it was found in the second set of elements, and the longitude of the perihelion for the beginning of 1803 at $=121^{0}\,5^{\prime}\,22^{\prime\prime}1$. The perihelion, like the node, is assumed to be fixed relative to the fixed stars, so its distance from the ascending node is constant, $=308^{0}\,36^{\prime}\,35^{\prime\prime}3$. The known formulas then give the following.
\[
\begin{array}{rrr@{\quad}rrr}
v=308^{0}&48^{\prime}&31^{\prime\prime}43,&M=328^{0}&15^{\prime}&45^{\prime\prime}08\\
v^{\prime}=107&47&30.66,&M^{\prime}=79&46&27.05\\
v^{\prime\prime}=177&26&19.77,&M^{\prime\prime}=175&54&28.87\\
v^{\prime\prime\prime}=239&59&27.39,&M^{\prime\prime\prime}=266&29&57.59
\end{array}
\]
\SourceLeaf{16}
\[
\begin{array}{ll}
m=-0.68517,&n=+1.18569\\
m^{\prime}=-1.06482,&n=-2.01318\\
m^{\prime\prime}=-1.59701,&n=-0.12921\\
m^{\prime\prime\prime}=-1.18352,&n=+1.93947
\end{array}
\]
Denoting the correction to the longitude of the perihelion by $\mathrm d\Pi$ and the correction to the angle $\varphi$ by $\mathrm d\varphi$, we obtain the mean sidereal motion

from the first to the second opposition, in $521.140706$ days
\[
111^{0}\,30^{\prime}\,41^{\prime\prime}97-0.37965\mathrm d\Pi-3.19887\mathrm d\varphi
\]
from the second to the third opposition, in $449.277674$ days
\[
96^{0}\,8^{\prime}\,1^{\prime\prime}82-0.53219\mathrm d\Pi+1.88397\mathrm d\varphi
\]
from the third to the fourth opposition, in $422.786667$ days
\[
90^{0}\,35^{\prime}\,28^{\prime\prime}72+0.41349\mathrm d\Pi+2.06868\mathrm d\varphi
\]
This gives three expressions for the mean daily sidereal motion
\[
\begin{gathered}
770^{\prime\prime}31398-0.0007285\mathrm d\Pi-0.0061382\mathrm d\varphi\\
770.30718-0.0011845\mathrm d\Pi+0.0041933\mathrm d\varphi\\
771.37892+0.0009780\mathrm d\Pi+0.0048930\mathrm d\varphi
\end{gathered}
\]
whose comparison gives the following equations:
\[
\begin{gathered}
0=0^{\prime\prime}00680+0.0004560\mathrm d\Pi-0.0103315\mathrm d\varphi\\
0=-1.07174-0.0021625\mathrm d\Pi-0.0006997\mathrm d\varphi
\end{gathered}
\]
from which $\mathrm d\Pi=-488^{\prime\prime}82$, $\mathrm d\varphi=-20^{\prime\prime}92$, and hence
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}p{.69\linewidth}@{\enspace}r@{}}
corrected longitude of the perihelion at the beginning of 1803,&$120^{0}\,57^{\prime}\,13^{\prime\prime}28$,\\
and corrected value of the angle\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$\varphi=14^{0}\,9^{\prime}\,43^{\prime\prime}16$\\
The mean daily sidereal motion then becomes\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$770^{\prime\prime}7985$\\
corrected mean anomaly for the first opposition\hfill\mbox{.}&$328^{0}\,20^{\prime}\,55^{\prime\prime}20$\\
mean longitude for the same epoch\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$89^{0}\,20^{\prime}\,34^{\prime\prime}49$
\end{tabular}}\par\nobreak\smallskip
Finally the mean sidereal motion gives the logarithm of the semimajor axis $0.4420439$, and hence the logarithm of the semiparameter $0.4152361$. Now that we have the corrected values of the true anomalies
\SourceLeaf{17}\SourceGathering{2\textsuperscript{*}}
\[
\begin{array}{rrr}
v=308^{0}&56^{\prime}&40^{\prime\prime}25\\
v^{\prime}=107&55&39.48\\
v^{\prime\prime}=177&34&28.59\\
v^{\prime\prime\prime}=240&7&36.21
\end{array}
\]
we calculate the logarithms of the radius vectors
\[
\begin{aligned}
\log r&=0.3531088\\
\log r^{\prime}&=0.4492406\\
\log r^{\prime\prime}&=0.5369700\\
\log r^{\prime\prime\prime}&=0.4716739
\end{aligned}
\]
From the solar tables we also have
\[
\begin{aligned}
\log R&=9.9937332\\
\log R^{\prime}&=0.0039862\\
\log R^{\prime\prime}&=0.0065917\\
\log R^{\prime\prime\prime}&=0.0011160
\end{aligned}
\]
from which we finally deduce
\[
\begin{array}{rrr}
\gamma=-33^{0}&39^{\prime}&48^{\prime\prime}15\\
\gamma^{\prime}=+28&15&0.73\\
\gamma^{\prime\prime}=+27&20&9.07\\
\gamma^{\prime\prime\prime}=-4&52&53.99
\end{array}
\]

To obtain the coefficients $a$, $b$ and so on, I form a \textit{second hypothesis}, retaining the inclination but increasing the longitude of the node by one minute of arc, so that at the beginning of 1803 it is $172^{0}\,29^{\prime}\,46^{\prime\prime}8$. Then, setting the longitude of the perihelion for the same epoch at $=121^{0}\,5^{\prime}\,22^{\prime\prime}1$ as in the first hypothesis, we find the true anomalies
\[
\begin{array}{rrr}
v=308^{0}&48^{\prime}&40^{\prime\prime}93\\
v^{\prime}=107&47&34.06\\
v^{\prime\prime}=177&26&22.25\\
v^{\prime\prime\prime}=239&59&15.00
\end{array}
\]
and from these, also setting $\varphi=14^{0}\,10^{\prime}\,4^{\prime\prime}08$, the mean anomalies
\SourceLeaf{18}
\[
\begin{array}{rrr}
M=328^{0}&15^{\prime}&51^{\prime\prime}59\\
M^{\prime}=79&46&30.67\\
M^{\prime\prime}=175&54&32.83\\
M^{\prime\prime\prime}=266&29&42.93
\end{array}
\]
(For this calculation the usual method is unnecessary. It suffices to add to the values of the mean anomalies found under the first hypothesis the products of the coefficients $m$, $m^{\prime}$, $m^{\prime\prime}$, $m^{\prime\prime\prime}$, taken as positive, and the differences between the corresponding values of the true anomalies in the two hypotheses, namely
\[
\begin{aligned}
+9^{\prime\prime}50\times0.68517&=+6^{\prime\prime}51\\
+3.40\times1.06482&=+3.62\\
+2.48\times1.59701&=+3.96\\
-12.39\times1.18352&=-14.66)
\end{aligned}
\]
\Needspace{6\baselineskip}
Keeping the values of the coefficients $m$, $n$ and so on then gives
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}p{.20\linewidth}@{\enspace}p{.70\linewidth}@{}}
$\mathrm d\Pi=-468^{\prime\prime}21$,&longitude of the perihelion at the beginning of 1803, $120^{0}\,57^{\prime}\,33^{\prime\prime}89$\\
$\mathrm d\varphi=-20^{\prime\prime}62$,&\hspace*{.30\linewidth}$\varphi=14^{0}\,9^{\prime}\,43^{\prime\prime}46$
\end{tabular}}\par\nobreak\smallskip
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}l@{\enspace}l@{}}
mean daily sidereal motion&$=770^{\prime\prime}7761$\\
logarithm of the semimajor axis&$=0.4420523$\\
mean longitude at the first opposition&$=89^{0}\,20^{\prime}\,47^{\prime\prime}85$
\end{tabular}}\par\nobreak\smallskip
\[
\begin{array}{rrr}
\gamma=-33^{0}&39^{\prime}&51^{\prime\prime}10\\
\gamma^{\prime}=+28&15&1.27\\
\gamma^{\prime\prime}=+27&20&10.97\\
\gamma^{\prime\prime\prime}=-4&52&54.66
\end{array}
\]

Finally I form a \textit{third hypothesis} by setting $\AscendingNode=172^{0}\,28^{\prime}\,46^{\prime\prime}6$, $i=34^{0}\,38^{\prime}\,31^{\prime\prime}5$. From this we deduce, just as before,
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont\begin{tabular}[t]{@{}l@{\enspace}r@{\,}l@{}}
longitude of the perihelion for the beginning of 1803,&&$\phantom{=}\,120^{0}\,55^{\prime}\,34^{\prime\prime}46$\\
&$\varphi$&$=14^{0}\,9^{\prime}\,52^{\prime\prime}63$\\
mean daily sidereal motion&&$=770^{\prime\prime}8398$\\
logarithm of the semimajor axis&&$=0.4420283$\\
mean longitude at the first opposition&&$=89^{0}\,20^{\prime}\,20^{\prime\prime}65$
\end{tabular}}\par
\SourceLeaf{19}
\[
\begin{array}{rrr}
\gamma=-33^{0}&39^{\prime}&35^{\prime\prime}63\\
\gamma^{\prime}=+28&15&5.20\\
\gamma^{\prime\prime}=+27&20&9.32\\
\gamma^{\prime\prime\prime}=-4&52&52.65
\end{array}
\]

Comparison of the values of the heliocentric latitudes $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ found in the three hypotheses yields
\[
\begin{array}{ll}
a=-0.0492,&b=+0.2087\\
a^{\prime}=+0.0212,&b^{\prime}=+0.0745\\
a^{\prime\prime}=+0.0317,&b^{\prime\prime}=+0.0042\\
a^{\prime\prime\prime}=-0.0112,&b^{\prime\prime\prime}=+0.0223
\end{array}
\]
We thus obtain four equations
\[
\begin{gathered}
+62^{\prime\prime}48-0.1744\mathrm d\AscendingNode+1.1957\mathrm di=0\\
+9.49+0.3578\mathrm d\AscendingNode-0.8172\mathrm di=0\\
-46.79-0.3292\mathrm d\AscendingNode-0.8685\mathrm di=0\\
-25.55-0.6915\mathrm d\AscendingNode+0.2034\mathrm di=0
\end{gathered}
\]
from which we deduce by the principle of least squares
\[
\begin{aligned}
\mathrm d\AscendingNode&=-54^{\prime\prime}41\\
\mathrm di&=-42.06
\end{aligned}
\]
\Needspace{6\baselineskip}
so that we obtain
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}p{.69\linewidth}@{\quad}r@{}}
longitude of the ascending node for the beginning of 1803,&$172^{0}\,27^{\prime}\,52^{\prime\prime}39$\\
orbital inclination\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$34\quad36\quad49.44$
\end{tabular}
\end{center}

The remaining elements can be obtained by comparing the results of the three hypotheses or, more accurately, by recalculating the longitudes in the orbit and repeating the operations explained in Article 5. The first method gives
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}p{.69\linewidth}@{\quad}r@{}}
longitude of the perihelion 1803\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$120^{0}\,58^{\prime}\,3^{\prime\prime}86$\\
angle $\varphi$\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$14\quad9\quad36.25$\\
mean longitude at the first opposition\hfill\mbox{.\hspace{.76em}.}&$89\quad20\quad32.08$\\
mean daily sidereal motion\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$770^{\prime\prime}7899$\\
logarithm of the semimajor axis.\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em},\hspace{.76em}.\hspace{.76em}.}&$0.4420471$
\end{tabular}
\end{center}
\SourceLeaf{20}
The other method gives
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}p{.69\linewidth}@{\quad}r@{}}
longitude of the perihelion 1803\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$120^{0}\,58^{\prime}\,4^{\prime\prime}81$\\
angle $\varphi$\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$14\quad9\quad36.63$\\
mean longitude at the first opposition\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$89\quad20\quad31.81$\\
mean daily sidereal motion\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$770^{\prime\prime}7893$\\
logarithm of the semimajor axis\hfill\mbox{.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.\hspace{.76em}.}&$0.4420473$
\end{tabular}
\end{center}
These elements agree with those I gave above in Article 3.
\Article{9}
However great the perturbations Pallas undergoes from the other planets, experience shows that elliptic elements fitted to four oppositions match the planet’s motion fairly well throughout that interval. In fact they also differ little from its earlier and later motion, provided the time interval is not taken too large. For example, the second set of elements given in Article 3 differed from the observed heliocentric longitude by three minutes of arc at the opposition of 1803 and by five minutes at the opposition of 1809. This being so, in constructing an ephemeris for the planet’s future motion, it always seems most convenient to me to use purely elliptic elements derived from the four immediately preceding oppositions. The equations arising from perturbations will certainly become so numerous that calculating even one heliocentric position of the planet must turn out to be almost as laborious as calculating the elliptic elements by the instructions given above. One can thus always safely predict the geocentric position of the planet within an error of a few minutes of arc, which is precise enough to find it.
\Article{10}
Yet the dignity of science demands that we seek a more lasting agreement, which clearly cannot be obtained until perturbations are included in the calculation. In my judgment, such a lengthy and tedious calculation would have been premature as long as the available observations covered too short a time and the perturbations from the other planets scarcely made themselves felt. Now that elliptic motion no longer suffices to reconcile all the observed positions, the time seems to have come when we can think about a more accurate theory. I shall soon explain in more detail elsewhere how, in my view, to calculate the perturbations that Pallas undergoes, especially from Jupiter,
\SourceLeaf{21}
as conveniently and accurately as possible. The methods used for other planets can scarcely, if at all, be applied here because of the excessive eccentricity and inclination. Here I shall go on to discuss the elliptic elements that seem best suited as a basis for calculating the perturbations. My aim is to obtain elliptic elements that do not fit one or another of the oppositions exactly, but fit all those observed so far as closely as possible. I already gave a brief description of a method for carrying out this task in Article 187 of the Theoria Motus Corporum Coelestium. The things I treated there in general admit some shortcuts in the special case where the observed positions are oppositions. That work also leaves out some practical devices that I have long used to make the method of least squares easier to apply. I hope, therefore, that astronomers will welcome a somewhat fuller account of these calculations here. The whole task consists in determining the \textit{corrections} to be added to approximate elements that are assumed to differ little from all the observed positions. All the work thus depends on two steps. First the linear equations supplied by the individual observed positions must be formed. Then the most suitable values of the unknowns must be obtained from these equations.
\Article{11}
For the approximate elements, the symbols denote the following quantities.
\begin{description}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[$L$] the mean longitude of the planet for an arbitrary epoch
\item[$t$] the number of days elapsed from the epoch to the instant of observation
\item[$\MeanMotionGlyph$] the mean daily sidereal motion in seconds of arc
\item[$\Pi$] the longitude of the perihelion
\item[$e=\sin\varphi$] the eccentricity
\item[$a$] the semimajor axis
\item[$r$] the radius vector
\item[$v$] the true anomaly
\item[$E$] the eccentric anomaly
\item[$\AscendingNode$] the longitude of the ascending node
\item[$i$] the orbital inclination
\item[$u$] the argument of latitude
\item[$\lambda$] the heliocentric longitude
\SourceLeaf{22}
\item[$\gamma$] the heliocentric latitude
\item[$\beta$] the geocentric latitude
\item[$R$] the distance of the Earth from the Sun.
\end{description}
From the observation, however, I assume the following values.
\begin{description}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[$\alpha$] the heliocentric longitude
\item[$\varbeta$] the geocentric latitude.
\end{description}
Finally, by $\mathrm dL$, $\mathrm d\MeanMotionGlyph$, $\mathrm d\Pi$ and so on I denote the corrections to the quantities $L$, $\MeanMotionGlyph$, $\Pi$ and so on. Thus $\mathrm dL+t\mathrm d\MeanMotionGlyph$ is the correction to the mean longitude,
$\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi$ is the correction to the mean anomaly,
and hence by Articles 15 and 16 of the Theoria Motus Corp. Coel.
\[
\begin{aligned}
\mathrm dv&=\frac{aa\cos\varphi}{rr}(\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi)+\frac{aa}{rr}(2-e\cos E-ee)\sin E\mathrm d\varphi\\
\mathrm dr&=\frac ra\mathrm da+a\operatorname{tang}\varphi\sin v(\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi)-a\cos\varphi\cos v\mathrm d\varphi
\end{aligned}
\]
Furthermore, the correction to the argument of latitude is $\mathrm du=\mathrm dv+\mathrm d\Pi-\mathrm d\AscendingNode$,
and by Article 52 of the Theoria Motus C. C. the correction to the heliocentric longitude is given by
\[
\mathrm d\lambda=\mathrm d\AscendingNode-\operatorname{tang}\gamma\cos(\lambda-\AscendingNode)\mathrm di+\frac{\cos i}{\cos\gamma^2}\mathrm du
\]
From this we obtain
\[
\begin{aligned}
\mathrm d\lambda={}&\frac{aa\cos\varphi\cos i}{rr\cos\gamma^2}\mathrm dL\\
&+\frac{taa\cos\varphi\cos i}{rr\cos\gamma^2}\mathrm d\MeanMotionGlyph\\
&+\left(\frac{\cos i}{\cos\gamma^2}-\frac{aa\cos\varphi\cos i}{rr\cos\gamma^2}\right)\mathrm d\Pi\\
&+\frac{aa\cos i}{rr\cos\gamma^2}(2-e\cos E-ee)\sin E\mathrm d\varphi\\
&+\left(1-\frac{\cos i}{\cos\gamma^2}\right)\mathrm d\AscendingNode\\
&-\operatorname{tang}\gamma\cos(\lambda-\AscendingNode)\mathrm di
\end{aligned}
\]
Furthermore, since we have
\[
\begin{aligned}
a^{\frac32}\MeanMotionGlyph&=\mathrm{Const.}\\
r\sin(\beta-\gamma)&=R\sin\beta\\
\operatorname{tang}\gamma&=\operatorname{tang}i\sin(\alpha-\AscendingNode)
\end{aligned}
\]
differentiation gives
\SourceLeaf{23}\SourceGathering{VI.~3}
\[
\begin{gathered}
\frac{\mathrm da}{a}=-\frac{2\mathrm d\MeanMotionGlyph}{3\MeanMotionGlyph}\\[1.5pt]
\frac{\mathrm dr}{r}+\operatorname{cotang}(\varbeta-\gamma).(\mathrm d\beta-\mathrm d\gamma)=\operatorname{cotg}\beta\mathrm d\beta,\quad\text{or}\\[1.5pt]
\mathrm d\beta=\frac{\sin\beta\cos(\beta-\gamma)}{\sin\gamma}\mathrm d\gamma-\frac{\sin\beta\sin(\beta-\gamma)}{r\sin\gamma}\mathrm dr\\[1.5pt]
\mathrm d\gamma=\frac{\sin2\gamma}{\sin2i}\mathrm di-\tfrac12\sin2\gamma\operatorname{cotang}(\alpha-\AscendingNode)\mathrm d\AscendingNode
\end{gathered}
\]
from which, using the expression for $\mathrm dr$ developed above, we obtain
\[
\begin{aligned}
\mathrm d\beta={}&-\frac{a\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\mathrm dL\\
&+\left\{\frac{2\sin\beta\sin(\beta-\gamma)}{3\MeanMotionGlyph\sin\gamma}-\frac{at\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\right\}\mathrm d\MeanMotionGlyph\\
&+\frac{a\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\mathrm d\Pi\\
&+\frac{a\sin\beta\sin(\beta-\gamma)\cos\varphi\cos v}{r\sin\gamma}\mathrm d\varphi\\
&+\frac{2\sin\beta\cos(\beta-\gamma)\cos\gamma}{\sin2i}\mathrm di\\
&-\sin\beta\cos(\beta-\gamma)\cos\gamma\operatorname{cotang}(\alpha-\AscendingNode)\mathrm d\AscendingNode
\end{aligned}
\]
The heliocentric longitude and geocentric latitude obtained from the corrected values of the elements are therefore $\lambda+\mathrm d\lambda$, $\beta+\mathrm d\beta$, and so each opposition supplies two equations
\[
\begin{aligned}
\alpha&=\lambda+\mathrm d\lambda\\
\varbeta&=\beta+\mathrm d\beta
\end{aligned}
\]
\Article{12}
Applying these instructions to the six oppositions of Pallas given in Article 2,
and basing the calculation on the second set of elements outlined in Article 3, we obtain the following twelve equations.

\GaussNewcommand{\PallasOpposition}[3]{%
  \noindent\begin{tabular}{@{}p{.69\linewidth}@{\enspace}l@{}}%
    \raggedright #1 & ${}=#2$,\\
    \raggedleft geocentric latitude & ${}=#3$:
  \end{tabular}\par\nobreak
}
\par\Needspace{9\baselineskip}
\PallasOpposition{From the \textit{first} opposition, where the longitude was found by calculation to be}{277^{0}\,36^{\prime}\,20^{\prime\prime}07}{+46^{0}\,26^{\prime}\,29^{\prime\prime}19}
\[
\begin{aligned}
0={}&-183^{\prime\prime}93+0.79363\mathrm dL+143.66\mathrm d\MeanMotionGlyph+0.39493\mathrm d\Pi+0.95920\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.18856\mathrm d\AscendingNode+0.17387\mathrm di\\[1.5pt]
0={}&-6^{\prime\prime}81-0.02658\mathrm dL+46.71\mathrm d\MeanMotionGlyph+0.02658\mathrm d\Pi-0.20858\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.15946\mathrm d\AscendingNode+1.25782\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\SourceLeaf{24}
\PallasOpposition{From the \textit{second} opposition, where the calculated longitude is}{337^{0}\,0^{\prime}\,36^{\prime\prime}04}{+15^{0}\,1^{\prime}\,46^{\prime\prime}71}
\[
\begin{aligned}
0={}&-0^{\prime\prime}06+0.58880\mathrm dL+358.12\mathrm d\MeanMotionGlyph+0.26208\mathrm d\Pi-0.85234\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.14912\mathrm d\AscendingNode+0.17775\mathrm di\\[1.4pt]
0={}&-3^{\prime\prime}09+0.01318\mathrm dL+28.39\mathrm d\MeanMotionGlyph-0.01318\mathrm d\Pi-0.07861\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.91704\mathrm d\AscendingNode+0.54365\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{From the \textit{third} opposition, where the calculated longitude is}{67^{0}\,20^{\prime}\,42^{\prime\prime}88}{-54^{0}\,31^{\prime}\,3^{\prime\prime}88}
\[
\begin{aligned}
0={}&-0^{\prime\prime}02+1.73436\mathrm dL+1846.17\mathrm d\MeanMotionGlyph-0.54603\mathrm d\Pi-2.05662\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.18833\mathrm d\AscendingNode-0.17445\mathrm di\\[1.4pt]
0={}&-8^{\prime\prime}98-0.12606\mathrm dL-227.42\mathrm d\MeanMotionGlyph+0.12606\mathrm d\Pi-0.38939\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.17176\mathrm d\AscendingNode-1.35441\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{From the \textit{fourth} opposition, where the calculated longitude is}{223^{0}\,37^{\prime}\,25^{\prime\prime}39}{+42^{0}\,11^{\prime}\,28^{\prime\prime}07}
\[
\begin{aligned}
0={}&-2^{\prime\prime}31+0.99584\mathrm dL+1579.03\mathrm d\MeanMotionGlyph+0.06456\mathrm d\Pi+1.99545\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.06040\mathrm d\AscendingNode-0.33750\mathrm di\\[1.4pt]
0={}&+2^{\prime\prime}47-0.08089\mathrm dL-67.22\mathrm d\MeanMotionGlyph+0.08089\mathrm d\Pi-0.09970\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.46359\mathrm d\AscendingNode+1.22803\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{From the \textit{fifth} opposition, where the calculated longitude is}{304^{0}\,2^{\prime}\,59^{\prime\prime}71}{+37^{0}\,44^{\prime}\,31^{\prime\prime}82}
\[
\begin{aligned}
0={}&+0^{\prime\prime}01+0.65311\mathrm dL+1329.09\mathrm d\MeanMotionGlyph+0.38994\mathrm d\Pi-0.08439\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.04305\mathrm d\AscendingNode+0.34268\mathrm di\\[1.4pt]
0={}&+38^{\prime\prime}12-0.00218\mathrm dL+38.47\mathrm d\MeanMotionGlyph+0.00218\mathrm d\Pi-0.18710\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.47301\mathrm d\AscendingNode-1.14371\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{From the \textit{sixth} opposition, where the calculated longitude is}{359^{0}\,34^{\prime}\,46^{\prime\prime}67}{-7^{0}\,20^{\prime}\,12^{\prime\prime}13}
\[
\begin{aligned}
0={}&-317^{\prime\prime}73+0.69957\mathrm dL+1719.32\mathrm d\MeanMotionGlyph+0.12913\mathrm d\Pi-1.38787\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.17130\mathrm d\AscendingNode-0.08360\mathrm di\\[1.4pt]
0={}&+117^{\prime\prime}97-0.01315\mathrm dL-43.84\mathrm d\MeanMotionGlyph+0.01315\mathrm d\Pi+0.02929\mathrm d\varphi\\
&\hspace{.11\linewidth}+1.02138\mathrm d\AscendingNode-0.27187\mathrm di
\end{aligned}
\]
Of these twelve equations, however, we shall reject the tenth altogether, since the observed geocentric latitude is too uncertain.
\SourceLeaf{25}\SourceGathering{3\textsuperscript{*}}
\Article{13}
Since we cannot determine the six unknowns $\mathrm dL$, $\mathrm d\MeanMotionGlyph$ and so on in such a way that all eleven equations are satisfied exactly, that is, that each of the functions of the unknowns on the right is simultaneously $=0$, we shall find the values for which the sum of the squares of these functions is as small as possible. It is easy to see that if the following linear functions of the unknowns $p$, $q$, $r$, $s$ and so on are given in general
\[
\begin{aligned}
n+ap+bq+cr+ds+\text{etc.}&=w\\
n^{\prime}+a^{\prime}p+b^{\prime}q+c^{\prime}r+d^{\prime}s+\text{etc.}&=w^{\prime}\\
n^{\prime\prime}+a^{\prime\prime}p+b^{\prime\prime}q+c^{\prime\prime}r+d^{\prime\prime}s+\text{etc.}&=w^{\prime\prime}\\
n^{\prime\prime\prime}+a^{\prime\prime\prime}p+b^{\prime\prime\prime}q+c^{\prime\prime\prime}r+d^{\prime\prime\prime}s+\text{etc.}&=w^{\prime\prime\prime}
\end{aligned}
\]
etc., the equations of condition for $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+w^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}=\Omega$ to be a minimum are these
\[
\begin{aligned}
aw+a^{\prime}w^{\prime}+a^{\prime\prime}w^{\prime\prime}+a^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
bw+b^{\prime}w^{\prime}+b^{\prime\prime}w^{\prime\prime}+b^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
cw+c^{\prime}w^{\prime}+c^{\prime\prime}w^{\prime\prime}+c^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
dw+d^{\prime}w^{\prime}+d^{\prime\prime}w^{\prime\prime}+d^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
\text{etc.\quad or}&
\end{aligned}
\]
using the following short notation
\[
\begin{array}{ll}
an+a^{\prime}n^{\prime}+a^{\prime\prime}n^{\prime\prime}+a^{\prime\prime\prime}n^{\prime\prime\prime}+\text{etc.}&\text{by }[an]\\
aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+a^{\prime\prime\prime}a^{\prime\prime\prime}+\text{etc.}&\text{by }[aa]\\
ab+a^{\prime}b^{\prime}+a^{\prime\prime}b^{\prime\prime}+a^{\prime\prime\prime}b^{\prime\prime\prime}+\text{etc.}&\text{by }[ab]\\
\text{etc.}&\\
bb+b^{\prime}b^{\prime}+b^{\prime\prime}b^{\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}+\text{etc.}&\text{by }[bb]\\
bc+b^{\prime}c^{\prime}+b^{\prime\prime}c^{\prime\prime}+b^{\prime\prime\prime}c^{\prime\prime\prime}+\text{etc.}&\text{by }[bc]\\
\text{etc. etc.}&
\end{array}
\]
$p$, $q$, $r$, $s$ and so on must be determined by elimination from the equations
\[
\begin{aligned}{}
{[an]}+[aa]p+[ab]q+[ac]r+[ad]s+\text{etc.}&=0\\
{[bn]}+[ab]p+[bb]q+[bc]r+[bd]s+\text{etc.}&=0\\
{[cn]}+[ac]p+[bc]q+[cc]r+[cd]s+\text{etc.}&=0\\
{[dn]}+[ad]p+[bd]q+[cd]r+[dd]s+\text{etc.}&=0\\
\text{etc.}&
\end{aligned}
\]
\SourceLeaf{26}
Whenever the number of unknowns $p$, $q$, $r$, $s$ and so on is somewhat larger, however, elimination requires a very lengthy and tedious calculation, which can be considerably shortened as follows. In addition to the coefficients $[an]$, $[aa]$, $[ab]$ and so on, whose number is $=\tfrac12(ii+3i)$ if the number of unknowns is $=i$, I also assume that the following sum has been calculated, $nn+n^{\prime}n^{\prime}+n^{\prime\prime}n^{\prime\prime}+n^{\prime\prime\prime}n^{\prime\prime\prime}+\text{etc.}=[nn]$. It is then easy to see that
\[
\begin{aligned}
\Omega={}&[nn]+2[an]p+2[bn]q+2[cn]r+2[dn]s+\text{etc.}\\
&+[aa]pp+2[ab]pq+2[ac]pr+2[ad]ps+\text{etc.}\\
&\qquad+[bb]qq+2[bc]qr+2[bd]qs+\text{etc.}\\
&\qquad\qquad+[cc]rr+2[cd]rs+\text{etc.}\\
&\qquad\qquad\qquad+[dd]ss+\text{etc.}\\
&\qquad\qquad\qquad\qquad\text{etc.}
\end{aligned}
\]
If we therefore denote
\[
{[an]}+[aa]p+[ab]q+[ac]r+[ad]s+\text{etc.}\quad\text{by}\quad A
\]
it is clear that all the parts of $\dfrac{A^2}{[aa]}$ involving the factor $p$ are contained in $\Omega$, so that $\Omega-\dfrac{A^2}{[aa]}$ is a function independent of $p$. Hence, setting
\[
\begin{aligned}{}
{[nn]}-\frac{[an]^2}{[aa]}&=[nn,1]\\
{[bn]}-\frac{[an].[ab]}{[aa]}&=[bn,1]\\
{[cn]}-\frac{[an].[ac]}{[aa]}&=[cn,1]\\
{[dn]}-\frac{[an].[ad]}{[aa]}&=[dn,1]\quad\text{etc.}\\
{[bb]}-\frac{[ab]^2}{[aa]}&=[bb,1]\\
{[bc]}-\frac{[ab].[ac]}{[aa]}&=[bc,1]\\
{[bd]}-\frac{[ab].[ad]}{[aa]}&=[bd,1]\quad\text{etc. etc.: we get}
\end{aligned}
\]
\[
\begin{aligned}
\Omega-\frac{A^2}{[aa]}={}&[nn,1]+2[bn,1]q+2[cn,1]r+2[dn,1]s+\text{etc.}\\
&+[bb,1]qq+2[bc,1]qr+2[bd,1]qs+\text{etc.}\\
&\qquad+[cc,1]rr+2[cd,1]rs+\text{etc.}\\
&\qquad\qquad+[dd,1]ss+\text{etc.}\\
&\qquad\qquad\qquad\text{etc.}
\end{aligned}
\]
which is the function we shall denote by $\Omega^{\prime}$.

\SourceLeaf{27}
Similarly, setting
\[
{[bn,1]}+[bb,1]q+[bc,1]r+[bd,1]s+\text{etc.}=B
\]
makes $\Omega^{\prime}-\dfrac{B^2}{[bb,1]}$ a function independent of $q$, which we shall set $=\Omega^{\prime\prime}$. In the same way we set
\[
\begin{aligned}{}
{[nn,1]}-\frac{[bn,1]^2}{[bb,1]}&=[nn,2]\\
{[cn,1]}-\frac{[bn,1].[bc,1]}{[bb,1]}&=[cn,2]\\
{[cc,1]}-\frac{[bc,1]^2}{[bb,1]}&=[cc,2]\\
\text{etc. etc.\quad and}&
\end{aligned}
\]
\[
{[cn,2]}+[cc,2]r+[cd,2]s+\text{etc.}=C
\]
so that $\Omega^{\prime\prime}-\dfrac{C^2}{[cc,2]}$ is a function independent of $r$ as well. We proceed in the same way until we reach a term in the sequence $\Omega$, $\Omega^{\prime}$, $\Omega^{\prime\prime}$ and so on that is independent of all the unknowns. It will be $[nn,\mu]$ if the number of unknowns $p$, $q$, $r$, $s$ and so on is denoted by $\mu$. We thus have
\[
\Omega=\frac{A^2}{[aa]}+\frac{B^2}{[bb,1]}+\frac{C^2}{[cc,2]}+\frac{D^2}{[dd,3]}+\text{etc.}+[nn,\mu]
\]
Now since $\Omega=ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}\text{ etc.}$ by its nature cannot take a negative value, it is easily shown that the divisors $[aa]$, $[bb,1]$, $[cc,2]$, $[dd,3]$ and so on must necessarily be \textit{positive} (for brevity, however, I do not give this proof in detail here). It follows at once that the minimum value of $\Omega$ is obtained by setting $A=0$, $B=0$, $C=0$, $D=0$ and so on. From these $(\mu)$ equations, then, we must determine the unknowns $p$, $q$, $r$, $s$ and so on. This can very easily be done in reverse order, since the last equation evidently involves just one unknown, the next to last two, and so on. At the same time this method has the advantage that it gives the minimum value of the sum $\Omega$ directly, since it is evidently $=[nn,\mu]$.
\Article{14}
Let us now apply these instructions to our example, where $p$, $q$, $r$, $s$ and so on are $\mathrm dL$, $\mathrm d\MeanMotionGlyph$, $\mathrm d\Pi$, $\mathrm d\varphi$, $\mathrm d\AscendingNode$, $\mathrm di$. After carrying out the calculation carefully, I found the following numerical values.
\SourceLeaf{28}
{\fontsize{9}{11}\selectfont
\[

\end{array}
\]
}
We thus have the following six equations for determining the unknowns.
\[
\begin{aligned}
0={}&+17^{\prime\prime}11+5.42383\mathrm di\\
0={}&+75^{\prime\prime}23+2.22346\mathrm d\AscendingNode-0.37766\mathrm di\\
0={}&+25^{\prime\prime}66+9.29213\mathrm d\varphi-0.36175\mathrm d\AscendingNode-0.57384\mathrm di\\
0={}&-115^{\prime\prime}81+0.71612\mathrm d\Pi+1.11063\mathrm d\varphi-0.06392\mathrm d\AscendingNode+0.25868\mathrm di\\
0={}&-13854^{\prime\prime}+2458225\mathrm d\MeanMotionGlyph+62.13\mathrm d\Pi-510.58\mathrm d\varphi+213{,}84\mathrm d\AscendingNode\\
&\phantom{-13854^{\prime\prime}+2458225\mathrm d\MeanMotionGlyph+62.13\mathrm d\Pi-510.58\mathrm d\varphi}+73.45\mathrm di\\[4pt]
0={}&-371^{\prime\prime}09+5.91569\mathrm dL+7203.91\mathrm d\MeanMotionGlyph-0.09344\mathrm d\Pi-2.28516\mathrm d\varphi\\
&\phantom{-371^{\prime\prime}09+5.91569\mathrm dL+7203.91\mathrm d\MeanMotionGlyph}-0.34664\mathrm d\AscendingNode-0.18194\mathrm di
\end{aligned}
\]
\SourceLeaf{29}
from which we obtain
\[
\begin{aligned}
\mathrm di&=-3^{\prime\prime}15\\
\mathrm d\AscendingNode&=-34^{\prime\prime}37\\
\mathrm d\varphi&=-4^{\prime\prime}29\\
\mathrm d\Pi&=+166^{\prime\prime}44\\
\mathrm d\MeanMotionGlyph&=+0^{\prime\prime}054335\\
\mathrm dL&=-3^{\prime\prime}06
\end{aligned}
\]

The corrected elliptic elements that fit all six oppositions as closely as possible are therefore the following.
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}p{.74\linewidth}@{\hspace{5pt}}r@{}}
Epoch of mean longitude 1803, at the Göttingen meridian&$221^{0}\,34^{\prime}\,53^{\prime\prime}64$\\
Mean tropical daily motion\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$770^{\prime\prime}5010$\\
Longitude of perihelion 1803\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$121^{0}\,8^{\prime}\,8^{\prime\prime}54$\\
Longitude of ascending node 1803\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$172\quad28\quad12.43$\\
Inclination of orbit\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34\quad37\quad28.35$\\
Eccentricity $=\sin14^{0}\,9^{\prime}\,59^{\prime\prime}79$\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.2447424$\\
Logarithm of semimajor axis\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.4422071$
\end{tabular}\end{center}
\Article{15}
Substituting the values just found for the corrections $\mathrm dL$, $\mathrm d\MeanMotionGlyph$ and so on into the twelve equations of Article 12, we obtain the following differences between the observed and computed values of the heliocentric longitudes and geocentric latitudes.
\GaussNewcommand{\PallasDifference}[2]{%
  \makebox[11pt][c]{$#1$}\makebox[39pt][r]{$#2$}%
}
\begin{center}\begin{tabular}{c|c|c}
At the opposition&\multicolumn{2}{c}{Difference}\\
of the year&\multicolumn{1}{c|}{in longitude}&\multicolumn{1}{c}{in latitude}\\\hline
1803&\PallasDifference{-}{111^{\prime\prime}00}&\PallasDifference{-}{8^{\prime\prime}31}\\
1804&\PallasDifference{+}{59.18}&\PallasDifference{-}{36.67}\\
1805&\PallasDifference{+}{19.92}&\PallasDifference{+}{0.07}\\
1807&\PallasDifference{+}{85.77}&\PallasDifference{+}{25.01}\\
1808&\PallasDifference{+}{135.88}&\PallasDifference{+}{28.72}\\
1809&\PallasDifference{-}{216.54}&\PallasDifference{+}{83.01}
\end{tabular}\end{center}
%
%
\begingroup
\pagestyle{empty}
\fancypagestyle{gaussVICometTitleGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries 4}\hspace*{.18\textwidth}}}%
}
\SourceLeaf{30}
\pdfbookmark[0]{Observations of the Second Comet of 1813. Title}{en-cometa1813-title}\hypertarget{en-cometa1813-title}{}\zlabel{en-cometa1813-title}
\vspace*{.185\textheight}
{\centering
{\Large OBSERVATIONS\par}
\vspace{9pt}
{\fontsize{16}{19}\selectfont OF THE SECOND COMET OF 1813\par}
\vspace{9pt}
{\large MADE AT THE GÖTTINGEN OBSERVATORY\par}
\vspace{10pt}
{\small WITH\par}
\vspace{8pt}
{\small SOME NOTES ON THE CALCULATION OF\par
PARABOLIC ORBITS\par}
\vspace{37pt}
{\small\leavevmode
\pdfliteral direct{/Span << /ActualText (BY) >> BDC}%
\textls[260]{BY}%
\pdfliteral direct{EMC}\par}
\vspace{29pt}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{27pt}
{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES\par ON 10 SEPTEMBER 1813.\par}
}
\vfill
\centerline{\rule{.62\linewidth}{.3pt}}\smallskip
{\centering\fontsize{8.9}{11}\selectfont
Commentationes societatis regiae scientiarum Gottingensis recentiores.\enspace Vol.~\textsc{ii}.\par
Göttingen \textsc{mdcccxiii}.\par}
\smallskip\centerline{\rule{.62\linewidth}{.3pt}}\medskip
\thispagestyle{gaussVICometTitleGathering}
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{31}\null\par
\clearpage
%
\SourceLeaf{32}
\fancyhead[L]{\small OBSERVATIONS OF THE SECOND COMET OF 1813}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-cometae-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Observations of the Second Comet of 1813}{en-cometae}\hypertarget{en-cometae}{}\zlabel{en-cometae}
\begin{center}
{\large OBSERVATIONS}\par\medskip
{\Large OF THE SECOND COMET OF 1813}\par\medskip
MADE AT THE GÖTTINGEN OBSERVATORY\par\medskip
WITH\par\medskip
SOME NOTES ON THE CALCULATION OF PARABOLIC ORBITS.\par\smallskip
\rule{.09\linewidth}{.3pt}
\end{center}

I began my own observations of the comet at our observatory on 7 April. My dear colleague, the distinguished \textsc{Harding}, had discovered it on 3 April of this year in the constellation of Poniatowski’s Bull. Here are the determinations I was able to make with a circular micrometer fitted to a ten-foot telescope:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&Gött. mean time&App. R.A.&\multicolumn{2}{c}{App. decl.}\\\hline
Apr. 7&$13^{\mathrm h}\;12^{\mathrm m}\;2^{\mathrm s}$&$271^{0}\;7^{\prime}\;19^{\prime\prime}3$&$5^{0}\;34^{\prime}\;36^{\prime\prime}7$&N.\\
9&$13\;35\;40$&$270\;10\;33.5$&$4\;11\;3.4$&—\\
11&$13\;17\;43$&$269\;1\;19.9$&$2\;33\;0.7$&—\\
14&$13\;7\;36$&$266\;44\;5.5$&$0\;33\;0.8$&S.\\
21&$14\;23\;0$&$256\;39\;19.3$&$12\;57\;56.0$&—
\end{tabular}\end{center}

The distinguished \textsc{Harding} later made the following observations with the mural quadrant:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
Apr. 21&$15^{\mathrm h}\;7^{\mathrm m}\;21^{\mathrm s}$&$256^{0}\;34^{\prime}\;19^{\prime\prime}6$&$13^{0}\;2^{\prime}\;26^{\prime\prime}5$&S.\\
24&$14\;22\;50$&$248\;23\;21$&$21\;45\;2$&\\
25&$14\;4\;21$&$244\;44\;42$&$25\;10\;42$&
\end{tabular}\end{center}

On 24 and 25 April the comet was very conspicuous even to the naked eye. On the following nights the sky was covered with clouds, and soon the comet’s rapid descent southward put an end to the observations.

\SourceLeaf{33}\SourceGathering{4\textsuperscript{*}}
It seems unnecessary to repeat here the parabolic elements that I had myself derived from the first three observations at the very outset. I entrusted the task of refining them to a highly experienced and skilled calculator, Dr. \textsc{Gerling}, to whom we owe the following corrected elements. They were fitted as closely as possible to all the observations, both our own and those sent by the distinguished \textsc{Olbers}.
\par\medskip
\noindent\begin{minipage}{.975\linewidth}\small
\noindent\makebox[\linewidth][s]{Logarithm of the perihelion distance\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$0.0849212$}\par
\noindent Time of passage through perihelion, for the Göttingen meridian\par
\noindent\makebox[\linewidth][r]{1813 May $19.44507$}\par
\noindent\makebox[\linewidth][s]{Longitude of perihelion\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$197^{0}\;43^{\prime}\;7^{\prime\prime}7$}\par
\noindent\makebox[\linewidth][s]{Longitude of the ascending node\hfill.\hfill.\hfill.\hfill.\hfill,\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$42\;40\;15.2$}\par
\noindent\makebox[\linewidth][s]{Orbital inclination\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$81\;2\;11.8$}\par
\noindent \textit{Retrograde} motion.\par
\end{minipage}\par\medskip

\Needspace{11\baselineskip}
The distinguished \textsc{Olbers} made the following observations:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&Bremen mean time&App. R.A.&\multicolumn{2}{c}{App. decl.}\\\hline
Apr. 14&$13^{\mathrm h}\;31^{\mathrm m}\;4^{\mathrm s}$&$266^{0}\;42^{\prime}\;51^{\prime\prime}2$&$0^{0}\;34^{\prime}\;22^{\prime\prime}8$&S.\\
15&$12\;14\;29$&$265\;48\;47.9$&$1\;46\;4.5$&\\
19&$11\;38\;0$&$260\;40\;39.1$&$8\;15\;23.7$&\\
21&$12\;0\;35$&$256\;51\;59.3$&$12\;42\;54.3$&\\
24&$11\;58\;38$&$248\;43\;57.7$&$21\;25\;9.8$&\\
25&$11\;41\;30$&$245\;8\;18.0$&$24\;49\;2.4$&\\
&$12\;5\;38$&$245\;4\;3.0$&$24\;54\;16.4$&
\end{tabular}\end{center}

There was also an observation by the distinguished \textsc{Bouvard}, made at the Imperial Observatory in Paris:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&Paris mean time&App. R.A.&\multicolumn{2}{c}{App. decl.}\\\hline
Apr. 13&$16^{\mathrm h}\;22^{\mathrm m}\;2^{\mathrm s}$&$267^{0}\;27^{\prime}\;18^{\prime\prime}$&$0^{0}\;24^{\prime}\;46^{\prime\prime}$&N.
\end{tabular}\end{center}

The distinguished \textsc{Gerling}’s calculations show how closely the elements given above agree with each of these observations:
\SourceLeaf{34}
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r|r|r|l}
&\multicolumn{2}{c|}{Difference}&\\
&R.A.&Decl.&Observer\\\hline
Apr. 7&$+3^{\prime\prime}8$&$+8^{\prime\prime}5$&Gauss\\
9&$+2.0$&$+34.3$&Gauss\\
11&$-5.3$&$-17.7$&Gauss\\
13&$-1.6$&$-0.4$&Bouvard\\
14&$-7.4$&$-28.6$&Gauss\\
&$+2.7$&$-8.4$&Olbers\\
15&$-0.9$&$+28.7$&Olbers\\
19&$-25.1$&$+103.9$&Olbers\\
21&$-56.6$&$-59.2$&Olbers\\
&$-30.1$&$-5.2$&Gauss\\
&$-22.8$&$-24.1$&Harding\\
24&$-45.2$&$-41.4$&Olbers\\
&$+0.4$&$-11.6$&Harding\\
25&$-23.3$&$-67.8$&Olbers\\
&$-9.4$&$-27.4$&Olbers\\
&$+9.7$&$+1.4$&Harding
\end{tabular}\end{center}

In this comparison, proper allowance was made for both aberration and parallax.
\par\nobreak\smallskip
\noindent\makebox[\linewidth][c]{\rule{.225\linewidth}{.3pt}}\par\medskip

Let me add a few shortcuts in calculation that I have often found useful in the first determination of a parabolic orbit by the distinguished \textsc{Olbers}’s method. They seem to make this already efficient method even shorter or better suited to numerical calculation. They concern the calculation of the radius vectors and, above all, the chord between the first and last positions. For this purpose the distinguished \textsc{Olbers} uses expressions of the form $\BareRoot{(f+g\rho+h\rho\rho)}$. He determines the coefficients $f$, $g$, $h$ by fairly simple operations, but in most cases these cannot give sufficient precision unless they are carried out with the larger tables of logarithms, calculated to seven or at least six decimal places. I have substituted other expressions that seem somewhat easier to calculate in their own right and have the further advantage that five decimal places, and hence the smaller tables of logarithms, suffice for every operation. The essentials are as follows. Let
\SourceLeaf{35}
\par\noindent\hspace*{.06\linewidth}%
\begin{tabular}[t]{@{}l@{\enspace}p{.70\linewidth}@{}}
  $\odot$, $\odot^{\prime}$, $\odot^{\prime\prime}$ & the longitudes of the Sun at the first, second and third observations\\
  $R$, $R^{\prime}$, $R^{\prime\prime}$ & the distances of the Sun from the Earth\\
  $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ & the geocentric longitudes, and\\
  $\varbeta$, $\varbeta^{\prime}$, $\varbeta^{\prime\prime}$ & the geocentric latitudes of the comet\\
  $r$, $r^{\prime}$, $r^{\prime\prime}$ & its distances from the Sun\\
  $\rho$, $\rho^{\prime}$, $\rho^{\prime\prime}$ & its projected distances from the Earth\\
  $t$, $t^{\prime}$, $t^{\prime\prime}$ & the times of the observations\\
  \multicolumn{2}{@{}l@{}}{$k$\quad the chord between the first and third positions of the comet}\\
  \multicolumn{2}{@{}l@{}}{$M=\frac{\rho^{\prime\prime}}{\rho}$}
\end{tabular}\par\medskip

With these definitions it is easy to see that
\[
\begin{aligned}{}
{[1]}\quad r&=\BareRoot{[(\rho\cos\alpha-R\cos\odot)^2}\\
&\qquad +(\rho\sin\alpha-R\sin\odot)^2+\rho\rho\operatorname{tang}\varbeta^2]\\
{[2]}\quad r^{\prime\prime}&=\BareRoot{[(M\rho\cos\alpha^{\prime\prime}-R^{\prime\prime}\cos\odot^{\prime\prime})^2}\\
&\qquad +(M\rho\sin\alpha^{\prime\prime}-R^{\prime\prime}\sin\odot^{\prime\prime})^2\\
&\qquad +MM\rho\rho\operatorname{tang}{\varbeta^{\prime\prime}}^2]\\
{[3]}\quad k&=\BareRoot{[(M\rho\cos\alpha^{\prime\prime}-\rho\cos\alpha-R^{\prime\prime}\cos\odot^{\prime\prime}+R\cos\odot)^2}\\
&\qquad +(M\rho\sin\alpha^{\prime\prime}-\rho\sin\alpha-R^{\prime\prime}\sin\odot^{\prime\prime}+R\sin\odot)^2\\
&\qquad +(M\rho\operatorname{tang}\varbeta^{\prime\prime}-\rho\operatorname{tang}\varbeta)^2]
\end{aligned}
\]
Equations 1 and 2 take the following form
\[
\begin{aligned}
r&=\BareRoot{\left(\frac{\rho\rho}{\cos\varbeta^2}-2\rho R\cos(\alpha-\odot^{\prime\prime})+RR\right)}\\
r^{\prime\prime}&=\BareRoot{\left(\frac{MM\rho\rho}{\cos{\varbeta^{\prime\prime}}^2}-2M\rho R^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})+R^{\prime\prime}R^{\prime\prime}\right)}
\end{aligned}
\]
Thus, if we set
\[
\begin{aligned}
\cos\varbeta\cos(\alpha-\odot)&=\cos\psi, & R\sin\psi&=B\\
\cos\varbeta^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})&=\cos\psi^{\prime\prime}, & R^{\prime\prime}\sin\psi^{\prime\prime}&=B^{\prime\prime}
\end{aligned}
\]
we obtain
\[
\begin{aligned}
r&=\BareRoot{\left[\left(\frac{\rho}{\cos\varbeta}-R\cos\psi\right)^2+BB\right]}\\
r^{\prime\prime}&=\BareRoot{\left[\left(\frac{M\rho}{\cos\varbeta^{\prime\prime}}-R^{\prime\prime}\cos\psi^{\prime\prime}\right)^2+B^{\prime\prime}B^{\prime\prime}\right]}
\end{aligned}
\]

Further, if we determine the five auxiliary quantities $g$, $G$, $h$, $H$, $\zeta$ so that
\SourceLeaf{36}
\[
\begin{aligned}
R^{\prime\prime}\cos\odot^{\prime\prime}-R\cos\odot&=g\cos G\\
R^{\prime\prime}\sin\odot^{\prime\prime}-R\sin\odot&=g\sin G\\
M\cos\alpha^{\prime\prime}-\cos\alpha&=h\cos\zeta\cos H\\
M\sin\alpha^{\prime\prime}-\sin\alpha&=h\cos\zeta\sin H\\
M\operatorname{tang}\varbeta^{\prime\prime}-\operatorname{tang}\varbeta&=h\sin\zeta
\end{aligned}
\]
formula 3 takes the following form
\[
\begin{aligned}
k&=\BareRoot{[(\rho h\cos\zeta\cos H-g\cos G)^2}\\
&\qquad +(\rho h\cos\zeta\sin H-g\sin G)^2+\rho\rho hh\sin\zeta^2]\\
&=\BareRoot{(\rho\rho hh-2\rho hg\cos\zeta\cos(G-H)+gg)}
\end{aligned}
\]
So if we set
\[
\cos\zeta\cos(G-H)=\cos\varphi,\quad g\sin\varphi=A
\]
we have
\[
k=\BareRoot{[(\rho h-g\cos\varphi)^2+AA]}
\]
or, if we also set $\rho h-g\cos\varphi=u$,
\[
k=\BareRoot{(uu+AA)}
\]

We think many readers will welcome it if we give all the operations involved in these transformations again, in their proper order, and also add every remaining operation, so that everything needed for the first calculation of a parabolic orbit can be found together here. We will also illustrate these instructions with numerical values for our comet. We therefore choose our observations of 7, 14 and 21 April. Reducing them gives the following \textit{data}:
\[
\begin{array}{rcrrr@{\qquad}rcrrr}
t&=&\multicolumn{3}{l}{7.55002}&&&&&\\
t^{\prime}&=&\multicolumn{3}{l}{14.54694}&&&&&\\
t^{\prime\prime}&=&\multicolumn{3}{l}{21.59931}&&&&&\\
\alpha&=&271^{0}&16^{\prime}&38^{\prime\prime}&\varbeta&=&+29^{0}&2^{\prime}&0^{\prime\prime}\\
\alpha^{\prime}&=&266&27&22&\varbeta^{\prime}&=&+22&52&18\\
\alpha^{\prime\prime}&=&256&48&8&\varbeta^{\prime\prime}&=&+9&53&12\\
\odot&=&17&47&41&\log R&=&\multicolumn{3}{l}{0.00091}\\
\odot^{\prime}&=&24&38&45&\log R^{\prime}&=&\multicolumn{3}{l}{0.00175}\\
\odot^{\prime\prime}&=&31&31&25&\log R^{\prime\prime}&=&\multicolumn{3}{l}{0.00260}
\end{array}
\]

\SourceLeaf{37}
I. The \textit{first} operation is to determine an approximate value of $M$, given by the formula
\[
M=\frac{t^{\prime\prime}-t^{\prime}}{t^{\prime}-t}.\frac{\operatorname{tang}\varbeta^{\prime}\sin(\alpha-\odot^{\prime})-\operatorname{tang}\varbeta\sin(\alpha^{\prime}-\odot^{\prime})}{\operatorname{tang}\varbeta^{\prime\prime}\sin(\alpha^{\prime}-\odot^{\prime})-\operatorname{tang}\varbeta^{\prime}\sin(\alpha^{\prime\prime}-\odot^{\prime})}
\]
In our example we find $\log M=9.75799$.

II. Next, determine the quantities $g$, $G$, $h$, $H$, $\zeta$ by the following formulas. These are evidently equivalent to those given above and are easier to use in calculation.
\[
\begin{aligned}
R^{\prime\prime}\cos(\odot^{\prime\prime}-\odot)-R&=g\cos(G-\odot)\\
R^{\prime\prime}\sin(\odot^{\prime\prime}-\odot)&=g\sin(G-\odot)\\
M-\cos(\alpha^{\prime\prime}-\alpha)&=h\cos\zeta\cos(H-\alpha^{\prime\prime})\\
\sin(\alpha^{\prime\prime}-\alpha)&=h\cos\zeta\sin(H-\alpha^{\prime\prime})\\
M\operatorname{tang}\varbeta^{\prime\prime}-\operatorname{tang}\varbeta&=h\sin\zeta
\end{aligned}
\]

In our example this gives
\[
\begin{array}{rcrrr}
G&=&113^{0}&43^{\prime}&57^{\prime\prime}\\
\log g&=&\multicolumn{3}{l}{9.38029}\\
H&=&109^{0}&5^{\prime}&49^{\prime\prime}\\
\zeta&=&44&13&9\\
\log h&=&\multicolumn{3}{l}{9.81477}
\end{array}
\]

III. Next we set
\[
\begin{aligned}
\cos\zeta\cos(G-H)&=\cos\varphi\\
\cos\varbeta\cos(\alpha-\odot)&=\cos\psi\\
\cos\varbeta^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})&=\cos\psi^{\prime\prime}\\[5pt]
g\sin\varphi&=A\\
R\sin\psi&=B\\
R^{\prime\prime}\sin\psi^{\prime\prime}&=B^{\prime\prime}
\end{aligned}
\]
If the cosines of the angles $\varphi$, $\psi$, $\psi^{\prime\prime}$ happen to differ little from unity in this calculation, it is advisable to use six or even seven places. There is no need to express the angles $\varphi$, $\psi$, $\psi^{\prime\prime}$ themselves in degrees, minutes and seconds, since it is enough to pass directly from the logarithms of the cosines to those of the sines.

\SourceLeaf{38}
In our example this gives
\[
\begin{aligned}
\log A&=9.22527\\
\log B&=9.98706\\
\log B^{\prime\prime}&=9.86038
\end{aligned}
\]

IV. Finally, set
\[
\begin{aligned}
h\cos\varbeta&=b\\
\frac{h\cos\varbeta^{\prime\prime}}{M}&=b^{\prime\prime}\\
g\cos\varphi-bR\cos\psi&=c\\
g\cos\varphi-b^{\prime\prime}R^{\prime\prime}\cos\psi^{\prime\prime}&=c^{\prime\prime}
\end{aligned}
\]
In our example
\[
\begin{aligned}
\log b&=9.75645\\
\log b^{\prime\prime}&=0.05028\\
c&=+0.31365\\
c^{\prime\prime}&=+0.95443
\end{aligned}
\]

V. With these preparations, the radius vectors $r$, $r^{\prime\prime}$ and the chord $k$ depend on the unknown $u$ as follows
\[
\begin{aligned}
r&=\BareRoot{\left[\left(\frac{u+c}{b}\right)^2+BB\right]}\\
r^{\prime\prime}&=\BareRoot{\left[\left(\frac{u+c^{\prime\prime}}{b^{\prime\prime}}\right)^2+B^{\prime\prime}B^{\prime\prime}\right]}\\
k&=\BareRoot{(uu+AA)}
\end{aligned}
\]
The unknown must be determined by trial so as to satisfy the equation
\[
(r+r^{\prime\prime}+k)^{\frac32}-(r+r^{\prime\prime}-k)^{\frac32}=\frac{t^{\prime\prime}-t}{m}
\]
Here $m$ denotes a time of $9.6887401$ days, and
\[
\log m=0.9862673
\]
The quantity $(r+r^{\prime\prime}-k)^{\frac32}$ would have to be preceded by the sign $+$ if the heliocentric motion of the comet during the time $t^{\prime\prime}-t$ exceeded an angle of $180^{0}$. This case cannot occur under the assumptions on which this first determination of the orbit rests. It scarcely needs saying that in calculating $r$ numerically one should introduce an auxiliary angle $\theta$ such that
\SourceLeaf{39}\SourceGathering{VI.~5}
\[
\frac{bB}{u+c}=\operatorname{tang}\theta
\]
This gives $r=\frac{B}{\sin\theta}$, and likewise for $r^{\prime\prime}$ and $k$. Anyone will also readily see that in all these operations our table for finding the logarithms of sums and differences directly can be used to great advantage.

In our example we have $\log\frac{t^{\prime\prime}-t}{m}=0.16139$, and a few trials give
\[
u=0.24388
\]

VI. Once $u$ has been found, we have
\[
\rho=\frac{u+g\cos\varphi}{h},\quad\rho^{\prime\prime}=M\rho
\]
\begin{center}(in our example $\log\rho=9.80364$, $\log\rho^{\prime\prime}=9.56163$).\end{center}

The remaining operations are familiar enough, but for completeness it seemed worth adding the other formulas we generally use. Let
\begin{description}
\setlength{\itemsep}{1.2pt}
\setlength{\parsep}{0pt}
\item[$\lambda$, $\lambda^{\prime\prime}$] the heliocentric longitudes of the comet at the first and third observations
\item[$\beta$, $\beta^{\prime\prime}$] the heliocentric latitudes
\item[$\upsilon$, $\upsilon^{\prime\prime}$] the longitudes in the orbit
\item[$\AscendingNode$] the longitude of the ascending node
\item[$i$] the orbital inclination, taken between $0$ and $90^{0}$ if we distinguish direct and retrograde motion in the usual way
\item[$\Pi$] the longitude of perihelion
\item[$T$] the time of passage through perihelion
\item[$q$] the perihelion distance.
\end{description}

VII. The heliocentric positions are found by the formulas
\[
\begin{aligned}
\rho\cos(\alpha-\odot)-R&=r\cos\beta\cos(\lambda-\odot)\\
\rho\sin(\alpha-\odot)&=r\cos\beta\sin(\lambda-\odot)\\
\rho\operatorname{tang}\varbeta&=r\sin\beta\\
\rho^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})-R^{\prime\prime}&=r^{\prime\prime}\cos\beta^{\prime\prime}\cos(\lambda^{\prime\prime}-\odot^{\prime\prime})\\
\rho^{\prime\prime}\sin(\alpha^{\prime\prime}-\odot^{\prime\prime})&=r^{\prime\prime}\cos\beta^{\prime\prime}\sin(\lambda^{\prime\prime}-\odot^{\prime\prime})\\
\rho^{\prime\prime}\operatorname{tang}\varbeta^{\prime\prime}&=r^{\prime\prime}\sin\beta^{\prime\prime}
\end{aligned}
\]

\SourceLeaf{40}
The agreement of the values for the radius vectors $r$, $r^{\prime\prime}$ obtained here with those previously derived from $u$ will serve as a check on the calculation. The motion is direct or retrograde according as $\lambda^{\prime\prime}$ is greater or less than $\lambda$.

In our example we find
\[
\begin{aligned}
\lambda&=225^{0}\;4^{\prime}\;22^{\prime\prime},&\beta&=+14^{0}\;51^{\prime}\;39^{\prime\prime},&\log r&=0.13896\\
\lambda^{\prime\prime}&=223\;6\;55,&\beta^{\prime\prime}&=+2\;49\;28,&\log r^{\prime\prime}&=0.11068
\end{aligned}
\]

The comet’s motion is therefore retrograde.

VIII. To find the longitude of the node and the inclination, use the formulas:
\[
\begin{aligned}
\pm\operatorname{tang}\beta&=\operatorname{tang}i.\sin(\lambda-\AscendingNode)\\
\pm\frac{\operatorname{tang}\beta^{\prime\prime}-\operatorname{tang}\beta.\cos(\lambda^{\prime\prime}-\lambda)}{\sin(\lambda^{\prime\prime}-\lambda)}&=\operatorname{tang}i.\cos(\lambda-\AscendingNode)
\end{aligned}
\]
where the upper signs refer to direct motion and the lower signs to retrograde motion. The longitudes in the orbit are then obtained from the formulas
\[
\begin{aligned}
\frac{\operatorname{tang}(\lambda-\AscendingNode)}{\cos i\cdot}&=\operatorname{tang}(\upsilon-\AscendingNode)\\
\frac{\operatorname{tang}(\lambda^{\prime\prime}-\AscendingNode)}{\cos i}&=\operatorname{tang}(\upsilon^{\prime\prime}-\AscendingNode)
\end{aligned}
\]
where $\upsilon-\AscendingNode$, $\upsilon^{\prime\prime}-\AscendingNode$ must be taken in the same quadrants as $\lambda-\AscendingNode$, $\lambda^{\prime\prime}-\AscendingNode$, respectively.

For our comet we find
\[
\begin{array}{rcrrr}
\AscendingNode&=&42^{0}&40^{\prime}&8^{\prime\prime}\\
i&=&81&1&3\\
\upsilon&=&237&43&7\\
\upsilon^{\prime\prime}&=&225&31&32
\end{array}
\]

IX. The longitude of perihelion and the perihelion distance are given by the formulas
\[
\begin{gathered}
\frac{1}{\BareRoot r}=\frac{1}{\BareRoot q}.\cos\tfrac12(\upsilon-\Pi)\\
\frac{\operatorname{cotg}\tfrac12(\upsilon^{\prime\prime}-\upsilon)}{\BareRoot r}-\frac{1}{\sin\tfrac12(\upsilon^{\prime\prime}-\upsilon).\BareRoot{r^{\prime\prime}}}=\frac{1}{\BareRoot q}.\sin\tfrac12(\upsilon-\Pi)
\end{gathered}
\]
For our comet, $\Pi=197^{0}\;37^{\prime}\;51^{\prime\prime}$, $\log q=0.08469$.

\SourceLeaf{41}\SourceGathering{5\textsuperscript{*}}
X. Finally, take from \textsc{Barker}’s table the mean motions corresponding to the true anomalies $\upsilon-\Pi$, $\upsilon^{\prime\prime}-\Pi$ or $\Pi-\upsilon$, $\Pi-\upsilon^{\prime\prime}$, and call them $M$, $M^{\prime\prime}$. Then
\[
T=t\mp Mnq^{\frac32}=t^{\prime\prime}\mp M^{\prime\prime}nq^{\frac32}
\]
where the upper signs apply if $\upsilon>\Pi$, $\upsilon^{\prime\prime}>\Pi$ in direct motion, or if $\upsilon<\Pi$, $\upsilon^{\prime\prime}<\Pi$ in retrograde motion. The lower signs apply in the opposite cases. The quantity $n$ is constant, with logarithm $=0.0398723$. Agreement of the two values of $T$ provides a second check on the calculation.

In our example we find
\[
\begin{aligned}
T&=49.518\\
T&=49.517
\end{aligned}
\]
so that May $19.5175$ can be taken as the time of passage through perihelion.

If the geocentric position at the time of the middle observation is calculated from these elements, the result is a longitude of $266^{0}\;27^{\prime}\;15^{\prime\prime}$ and a latitude of $22^{0}\;52^{\prime}\;18^{\prime\prime}$ north. The longitude differs from the observed value by $7^{\prime\prime}$, and the latitude agrees exactly.
\par\nobreak\medskip
\centerline{\rule{.25\linewidth}{.3pt}}
%
%
\clearpage
\thispagestyle{empty}
\SourceLeaf{42}
\pdfbookmark[0]{A Particular Method for Determining the Elevation of the Pole. Title}{en-poli1808-title}\hypertarget{en-poli1808-title}{}\zlabel{en-poli1808-title}
\vspace*{.13\textheight}
{\centering
{\fontsize{13}{16}\selectfont\bfseries A PARTICULAR METHOD\par}
\vspace{16pt}
{\fontsize{13}{17}\selectfont\bfseries FOR DETERMINING THE\par ELEVATION OF THE POLE\par}
\vspace{46pt}
{\fontsize{9.2}{11}\selectfont IS EXPLAINED\par}
\vspace{43pt}
{\fontsize{10.5}{13}\selectfont AND AT THE SAME TIME HIS LECTURES\par
\vspace{7pt}
TO BE GIVEN IN THE COMING SEMESTER\par}
\vspace{53pt}
{\fontsize{8.8}{11}\selectfont ARE ANNOUNCED\par}
\vspace{46pt}
{\large BY DR. CARL FRIEDRICH GAUSS.\par}
}
\vfill
\centerline{\rule{.60\linewidth}{.3pt}}
\medskip
{\centering\fontsize{9.5}{12}\selectfont GÖTTINGEN, MDCCCVIII.\par}
\vspace*{.105\textheight}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{43}\null\par
\clearpage
%
\SourceLeaf{44}
\fancyhead[L]{\small DETERMINING THE ELEVATION OF THE POLE}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{en-poli1808-art-#1}\begin{center}\textbf{#1.}\end{center}\nobreak}
\pdfbookmark[0]{A Particular Method for Determining the Elevation of the Pole}{en-poli1808-body}\hypertarget{en-poli1808-body}{}\zlabel{en-poli1808-body}
\begin{center}\large A PARTICULAR METHOD\par\medskip
FOR DETERMINING THE ELEVATION OF THE POLE.\par\medskip\rule{.09\linewidth}{.3pt}\end{center}
\Article{1}
The methods most commonly used by traveling observers to determine geographical position are known to rely on observations of the Sun. Corresponding altitudes serve to determine the time, and altitudes at or near the meridian serve to determine the elevation of the pole. This kind of observation has several advantages, especially for those who measure altitudes with Hadley’s sextant. With this instrument it is much easier to observe the Sun’s altitude accurately than the altitudes of the stars, and the divisions on the graduated limb are harder to read by night than by day. Moreover, the calculation from corresponding altitudes and those near the meridian is so simple that anyone can readily learn it, even with little mathematical experience. --- If clouds or other obstacles make it impossible to obtain corresponding altitudes, observations close to culmination are usually combined with others farther from it. The difference between the clock and the true time, as well as the altitude of the pole, is generally derived from them by indirect methods, such as the one named after \textsc{Cornelis Douwes}.

Although there is no doubt that observations of the Sun are preferable to nighttime observations whenever they can be made, we think the latter deserve attention too. Often, after a cloudy day, the sky clears as night falls or at least allows occasional glimpses of
\SourceLeaf{45}the stars. Often, too, a traveler who had no time for observations during the day because he was intent on continuing his journey could render a service by determining the geographical position of the place where he spends the night, provided he has acquired enough skill in observing the stars. Add to this the uncertainty of observations of the Sun in the winter months, when in our regions the Sun rises scarcely above the haze on the horizon, and the more frequent interference from intrusive onlookers and the jolts that passing vehicles give an artificial horizon, especially a mercury horizon. In the quiet of the night you are better protected from such disturbances. We must admit that observations of the stars are well worth cultivating more carefully and putting to use.

The benefit this kind of observation can offer \textit{on voyages at sea} is evident when one considers how important it is to ascertain a ship’s position, daily if possible. People’s safety and lives often depend on knowing it. Nighttime observations at sea admittedly have difficulties of their own, since the sea horizon, from which the altitudes must be measured, is harder to make out at night. This difficulty can be remedied, however, by fitting the sextant with a telescope of wider aperture.
\Article{2}
The arguments in favor of stellar observations given in the preceding article carry even more weight when we consider that this method can determine both the altitude of the pole and the time with remarkable precision in a very short interval, for example from observations made within the first few minutes. For this purpose one need only observe the altitudes of any two different stars whose positions are assumed known and note the corresponding readings of the clock. The daily rate of the clock need be known only accurately enough to convert the time interval into sidereal time with sufficient precision. Unless we are mistaken, this problem surely ranks among the most useful in nautical astronomy, and it is rather surprising that those who have written on the subject seem to have neglected it entirely. The distinguished \textsc{Kraft} showed in \textit{Actis novis Acad. Petropol.}, vol.~XIII, how to determine the elevation of the pole from the altitudes of two stars. For a reason I do not know, he restricted the general problem by imposing a special condition, namely that the two observations were
\SourceLeaf{46}made at exactly the same instant. This calls for two observers, two instruments, and exact simultaneity of the observations, which is certainly rather difficult to achieve. Yet this condition is quite useless and superfluous. A well-equipped ship surely has a clock that can measure an interval of a few minutes accurately, and the ship’s motion over so short a time cannot produce an appreciable change in its geographical position. Finally, this condition makes the calculation for solving the problem no simpler, as we shall show at once.
\Article{3}
It is easy to see that the problem, in the form treated by the distinguished \textsc{Kraft}, can also be stated as follows. ``Given the positions of two points on a spherical surface relative to a great circle (here the equator), find the position of a third point whose distances from those points are given.'' The first two points are given by the positions of the two observed stars on the celestial sphere, for instance by their right ascensions and declinations. The third point corresponds to the zenith of the place of observation. Its declination determines the elevation of the pole, and its right ascension determines the culminating point of the equator and hence the sidereal time. The solution that suggests itself at once uses three spherical triangles. In the first, formed by the two given points and the pole of the equator, two sides and the included angle are given. From them we obtain the third side and either of the two remaining angles, for example the one at the first point. In the second triangle, formed by the two given points and the third point sought, all the sides are already given. From them we obtain one of the angles, namely the one again at the first point if we chose the angle at that point in the first triangle. The sum or difference of these two angles is the known angle in the third triangle, formed by the first and third points and the pole of the equator. The two sides adjacent to this angle are also known. Finally, from these we obtain the angle at the pole and the distance of the third point from the pole, which is the complement of the elevation of the pole. Astronomers were already using this method in the sixteenth century. See, for example, \textit{Tychonis Astronomiae instauratae progymnasmata}, p.~211 and following, where the positions of a great many stars, including the new star in Cassiopeia, are determined from their distances from pairs of stars of known position.

\SourceLeaf{47}\SourceGathering{VI.~6}It is also clear from this that, strictly speaking, the problem always admits two solutions. For if two circles are drawn on the spherical surface about the two given points as centers, with radii equal to the respective given distances, the circles will generally intersect at two points, and either intersection may be taken as the third point sought. In practice, however, this cannot give rise to ambiguity. Imagine the great circle drawn through the first and second points, dividing the spherical surface into two hemispheres. There can be no doubt whether the third point, the zenith itself, and the north pole must lie in the same hemisphere or in opposite ones. The first case must apply if the excess of the right ascension of the star that was on the left of the other during the observation over the right ascension of the other star, which was to its right, lies, with $360$ degrees added if necessary, between $0$ and $180^{0}$. The second case applies if this excess lies between $180^{0}$ and $360^{0}$.

The lengthy calculation that burdens the direct solution is due to this very ambiguity, which is inherent in the problem itself. In what follows, however, we shall show how to shorten it considerably. If we are willing to use an indirect solution, a fairly quick one can be devised. We reserve its explanation for another occasion.

So far we have discussed the special case in which the two observations are simultaneous. The general problem reduces to this case in the following way. In place of the star observed second, imagine a fictitious star with the same declination and a right ascension reduced by the sidereal time elapsed between the first and second observations. This fictitious star would clearly have reached at the time of the first observation the same altitude that the star actually observed had at the time of the second observation. Once the fictitious star has been substituted for the actual one, the calculation can be based on simultaneous observations.

All this was drawn from readily apparent but geometric considerations. We therefore hope that a direct solution based solely on analytic operations will be welcome to many readers. It will surely offer further confirmation that hardly anything can be obtained from geometric considerations that cannot be obtained just as neatly by analysis, if handled skillfully.
\SourceLeaf{48}
\begingroup
\GaussNewcommand{\GaussVIPoliLabel}[3]{%
  \makebox[0pt][l]{[#2]}%
  \makebox[#1\linewidth][r]{$\displaystyle #3$}%
}
\GaussNewcommand{\GaussVIPoliAligned}[1]{%
  \[\makebox[\linewidth][l]{$\displaystyle\begin{aligned}#1\end{aligned}$}\]%
}
\GaussNewcommand{\GaussVIPoliSingle}[2]{%
  \[\makebox[\linewidth][l]{%
    \makebox[0pt][l]{[#1]}%
    \makebox[\linewidth][c]{$\displaystyle #2$}}\]%
}
\Article{4}
Let $\varphi$ be the elevation of the pole, $\alpha$ and $\alpha^{\prime}$ the right ascensions, $\delta$ and $\delta^{\prime}$ the declinations of the two stars, and $\gamma$ and $\gamma^{\prime}$ the right ascensions of the culminating points of the equator at the times of the first and second observations, respectively, or equivalently the sidereal times themselves converted to degrees. Finally, let $h$ be the observed altitude of the first star and $h^{\prime}$ the altitude of the second. Evidently $\gamma-\alpha$ and $\gamma^{\prime}-\alpha^{\prime}$ are the hour angles corresponding to the two observations. We shall set $\gamma-\alpha=\lambda$ and $\gamma^{\prime}-\alpha^{\prime}=\lambda-\theta$. Then $\theta=\alpha^{\prime}-\alpha-(\gamma^{\prime}-\gamma)$ is known, since $\gamma^{\prime}-\gamma$ equals the interval between the two observations converted to sidereal time and then to degrees. The solution of the problem is therefore to be based on these two equations:
\GaussVIPoliAligned{
\GaussVIPoliLabel{.30}{1}{\sin h}&=\sin\delta\sin\varphi+\cos\delta\cos\varphi\cos\lambda\\
\GaussVIPoliLabel{.30}{2}{\sin h^{\prime}}&=\sin\delta^{\prime}\sin\varphi+\cos\delta^{\prime}\cos\varphi\cos(\lambda-\theta)
}
If we tried to eliminate either the unknown $\lambda$ or the unknown $\varphi$ from these equations, we would arrive at an overly complicated equation. The distinguished \textsc{Kraft} took the former course in the paper cited above. In our judgment, however, the solution he obtained this way is even longer and more laborious than the one derived directly from the three triangles, even though his solution determines only $\varphi$ and leaves the time undetermined. It is therefore better to introduce a new unknown and use it to eliminate both $\varphi,\lambda$. The following observation will guide us in choosing it. We have
\[
\begin{aligned}
&(\sin\delta\sin\varphi+\cos\delta\cos\varphi\cos\lambda)^2+(\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda)^2\\
&\qquad=\sin\varphi^2+\cos\varphi^2\cos\lambda^2=1-\cos\varphi^2\sin\lambda^2
\end{aligned}
\]
and hence by equation $1$
\[
(\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda)^2+\cos\varphi^2\sin\lambda^2=\cos h^2,
\]
or
\[
\left(\frac{\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda}{\cos h}\right)^2+\left(\frac{\cos\varphi\sin\lambda}{\cos h}\right)^2=1
\]

We may therefore set
\GaussVIPoliAligned{
\GaussVIPoliLabel{.56}{3}{\dfrac{\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda}{\cos h}}&=\cos u\\[4pt]
\GaussVIPoliLabel{.56}{4}{\dfrac{\cos\varphi\sin\lambda}{\cos h}}&=\sin u
}

\SourceLeaf{49}\SourceGathering{6\textsuperscript{*}}Now, combining equation $3$ with $1$ gives
\GaussVIPoliAligned{
\GaussVIPoliLabel{.34}{5}{\sin\varphi}&=\sin\delta\sin h+\cos\delta\cos h\cos u\\
\GaussVIPoliLabel{.34}{6}{\cos\varphi\cos\lambda}&=\cos\delta\sin h-\sin\delta\cos h\cos u
}

Let us write equation $2$ in the form
\[
\sin h^{\prime}=\sin\delta^{\prime}\sin\varphi+\cos\theta\cos\delta^{\prime}\cos\varphi\cos\lambda+\sin\theta\cos\delta^{\prime}\cos\varphi\sin\lambda
\]
and substitute for $\sin\varphi$, $\cos\varphi\cos\lambda$, $\cos\varphi\sin\lambda$ their values from equations $5,\ 6,\ 4$, which gives
\[
\begin{aligned}
&\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime}-\cos u\cos h\cos\delta\sin\delta^{\prime}\\
&\quad+\cos u\cos h\cos\theta\sin\delta\cos\delta^{\prime}-\sin u\cos h\sin\theta\cos\delta^{\prime}=0
\end{aligned}
\]

If we set
\GaussVIPoliSingle{7}{\frac{\cos\delta\sin\delta^{\prime}-\cos\theta\sin\delta\cos\delta^{\prime}}{\sin\theta\cos\delta^{\prime}}=\operatorname{cotang}v}
this equation becomes
\[
\begin{aligned}
&\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime}\\
&\qquad-\cos h\sin\theta\cos\delta^{\prime}(\cos u\operatorname{cotang}v+\sin u)=0
\end{aligned}
\]

So if we set $v-u=w$, we have
\GaussVIPoliSingle{8}{\cos w=\frac{\sin v(\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime})}{\cos h\sin\theta\cos\delta^{\prime}}}
which determines $w$ and hence $u=v-w$.

Once the angle $u$ has been found, $\lambda$ is obtained by combining equations $4$ and $6$, which gives
\GaussVIPoliSingle{9}{\operatorname{tang}\lambda=\frac{\cos h\sin u}{\cos\delta\sin h-\sin\delta\cos h\cos u}}

From $\lambda$ we obtain $\gamma=\alpha+\lambda$. Converting this angle to time gives the clock error. Finally, combining equations $4$ and $5$ gives
\GaussVIPoliSingle{10}{\operatorname{tang}\varphi=\frac{\sin\lambda\,(\sin\delta\sin h+\cos\delta\cos h\cos u)}{\cos h\sin u}}
If desired, equation $4$ itself can be used alongside this formula to check the calculation.
\SourceLeaf{50}\Article{5}
We add a few observations about the solution given in the preceding article.

Formula $8$ gives two values for the angle $w$, as determined by its cosine, one positive and the other negative. Clearly this gives two different solutions, as we already noted above. It is easy, however, to tell which one is the true solution in the following way. It can be shown that the sine of the difference between the azimuth of the vertical circle in which the first star was observed and that of the vertical circle in which the second star was observed, or more precisely the sine of the excess of the former azimuth over the latter, measured from left to right, is
\[
=\frac{\sin\theta\cos\delta^{\prime}\sin w}{\cos h^{\prime}\sin v}
\]
Now since $\cos\delta^{\prime},\ \cos h^{\prime}$ are by their nature positive quantities, clearly $\sin w$ must have either the same sign as $\frac{\sin\theta}{\sin v}$ or the opposite sign, according as the first vertical circle lay to the right or to the left of the second. There can be no uncertainty about this, since observations made in vertical circles that nearly coincide or are nearly opposite are quite unsuitable in practice and must therefore be carefully avoided, as we shall explain more fully below.

The solution can be shortened a little further and made more suitable for numerical calculation by introducing two auxiliary angles. In fact, if the angle $F$ is determined by the equation
\GaussVIPoliSingle{11}{\operatorname{tang}F=\frac{\operatorname{tang}\delta^{\prime}}{\cos\theta}}
equations $7$ and $8$ become
\GaussVIPoliAligned{
\GaussVIPoliLabel{.34}{12}{\operatorname{tang}v}&=\dfrac{\cos F\operatorname{tang}\theta}{\sin(F-\delta)}\\[5pt]
\GaussVIPoliLabel{.34}{13}{\cos w}&=\dfrac{\cos v\operatorname{tang}h}{\operatorname{tang}(F-\delta)}\left(\dfrac{\sin h'\sin F}{\sin h\sin\delta'\cos(F-\delta)}-1\right)
}

Likewise, if we introduce an auxiliary angle $G$ such that
\GaussVIPoliSingle{14}{\operatorname{tang}G=\frac{\operatorname{tang}h}{\cos u}}
equations $9$ and $10$ will become
\GaussVIPoliAligned{
\GaussVIPoliLabel{.34}{15}{\operatorname{tang}\lambda}&=\dfrac{\cos G\operatorname{tang}u}{\sin(G-\delta)}\\[5pt]
\GaussVIPoliLabel{.34}{16}{\operatorname{tang}\varphi}&=\cos\lambda\operatorname{cotang}(G-\delta)
}
\SourceLeaf{51}\Article{6}
Practical astronomers often complain that methods proposed by theorists are sometimes unsuitable for practical use, or at least fall short of what they expected from them. To dispel any such suspicion about our method and at the same time illustrate how to use the preceding instructions, it will be useful to work through an example from actual observations in some detail. On August $21$ of this year, at our observatory, I observed the uncorrected double altitude of the star $\alpha$ Aquilae with a Troughton sextant with a radius of ten inches. It was $91^{0}\ 34^{\prime}\ 10^{\prime\prime}$ when the Shelton clock showed $20^{\mathrm h}\ 40^{\mathrm m}\ 8^{\mathrm s}$. The star $\alpha$ Andromedae reached the same altitude at the clock reading $20^{\mathrm h}\ 46^{\mathrm m}\ 59^{\mathrm s}$. The first star was observed in the vertical circle to the right, the second in the one to the left. The daily rate of the clock agreed exactly with true sidereal time. Removing the index error from the observed angle gives the true angle $91^{0}\ 31^{\prime}\ 36^{\prime\prime}$ and thus the apparent altitude $45^{0}\ 45^{\prime}\ 48^{\prime\prime}$, from which we obtain the true altitude $45^{0}\ 44^{\prime}\ 52^{\prime\prime}6=h=h^{\prime}$. With aberration and nutation duly applied, the positions of the stars were found to be as follows:
\[

\]
The time difference $6^{\prime}\ 51^{\prime\prime}$ converted to an arc gives $\gamma^{\prime}-\gamma=1^{0}\ 42^{\prime}\ 45^{\prime\prime}$, whence $\theta=62^{0}\ 33^{\prime}\ 26^{\prime\prime}9$. The calculation itself then runs as follows (the factor $\frac{\sin h^{\prime}}{\sin h}$ in formula $13$ clearly drops out here because the altitudes are equal).
\[
\GaussNewcommand{\arraystretch}{.87}
%
\]

This elevation of the pole differs from the true one by only a few seconds of arc. From $\lambda$ we further find $\gamma=307^{0}\ 17^{\prime}\ 24^{\prime\prime}91$, or $20^{\mathrm h}\ 29^{\mathrm m}\ 9^{\mathrm s}66$ in time. The resulting lead of the clock over true sidereal time is $=+10^{\mathrm m}\ 58^{\mathrm s}34$, which agrees to within half a second with the determination made from other observations on the same day.
\Article{7}
Our investigation would certainly be incomplete unless we also show how large an error in the determination of the unknown quantities can result from the small, unavoidable errors made in measuring the altitudes. This will also show what kind of stars should preferably be chosen so that the determinations are as accurate as possible. For this purpose let us regard the altitudes $h,h^{\prime}$ and the quantities $\varphi$ and $\lambda$ as variable. Differentiation of equation $1$ then gives
\SourceLeaf{53}
\expandafter\def\csname HistoricalNoteText1\endcsname{We always assume that azimuths are counted from the south to the right through west, north, and so on, from $0$ to $360^{0}$.}
\begingroup
\GaussNewcommand{\GaussVIPoliDifferential}[3]{%
  \[\makebox[\linewidth][l]{%
    \makebox[0pt][l]{[#1]}%
    \makebox[.325\linewidth][r]{$\displaystyle #2$}\enspace
    $\displaystyle {}=#3$}\]%
}
\[
\cos h\,\mathrm dh=(\sin\delta\cos\varphi-\cos\delta\sin\varphi\cos\lambda)\mathrm d\varphi-\cos\delta\cos\varphi\sin\lambda\,\mathrm d\lambda
\]
Now it is known that if the azimuth of the vertical circle in which the first star was observed is set $=A$, we have\HistoricalNote{1}
\[
\begin{aligned}
\sin\delta\cos\varphi-\cos\delta\sin\varphi\cos\lambda&=-\cos h\cos A\\
\cos\delta\sin\lambda&=\cos h\sin A
\end{aligned}
\]
so the preceding equation becomes
\GaussVIPoliDifferential{17}{\mathrm dh}{-\cos A\,\mathrm d\varphi-\cos\varphi\sin A\,\mathrm d\lambda}
In exactly the same way, if the azimuth of the second star in the second observation is set $=A^{\prime}$, differentiation of equation $2$ gives
\GaussVIPoliDifferential{18}{\mathrm dh^{\prime}}{-\cos A^{\prime}\,\mathrm d\varphi-\cos\varphi\sin A^{\prime}\,\mathrm d\lambda}
Combining these equations gives the following equations.
\GaussVIPoliDifferential{19}{\mathrm d\varphi}{-\frac{\sin A^{\prime}}{\sin(A^{\prime}-A)}\mathrm dh+\frac{\SourceUncertain{\sin A\;{}^{\prime}}{\sin A}}{\sin(A^{\prime}-A)}\mathrm dh^{\prime}}
\GaussVIPoliDifferential{20}{\cos\varphi\,\mathrm d\lambda}{\frac{\cos A^{\prime}}{\sin(A^{\prime}-A)}\mathrm dh-\frac{\cos A}{\sin(A^{\prime}-A)}\mathrm dh^{\prime}}
\endgroup

It follows at once that even the slightest errors in the observed altitudes can lead to quite considerable errors in determining both the elevation of the pole and the time if $\sin(A^{\prime}-A)$ is very small, that is, if the second vertical circle is very close to the first or to the circle opposite it. We must therefore take care to avoid pairing two stars in such a position. It is also clear that whenever $\sin(A^{\prime}-A)$ has a considerable positive or negative value, the observational errors can certainly increase only slightly in the determination of the elevation of the pole. The same holds for the determination of the time, whose precision also depends on the elevation of the pole itself. This arises from the nature of the problem itself, irrespective of the method, since the time is always determined with less precision at higher latitudes than in places closer to the equator. — The best choice would always be to select %
\SourceLeaf{54}stars such that $A^{\prime}-A$ or $A-A^{\prime}$ is approximately $=90^{0}$, that is, such that the two vertical circles intersect approximately at right angles. In this case it is easy to show that the maximum value of $\mathrm d\varphi$ is $=\BareRoot{(\mathrm dh^2+\mathrm dh^{\prime2})}$ and that for the other maximum we have $\mathrm d\lambda=\frac{\BareRoot{(\mathrm dh^2+\mathrm dh^{\prime2})}}{\cos\varphi}$. Thus if we could be sure of each altitude to within $10^{\prime\prime}$, the maximum error in determining latitude would be $=14^{\prime\prime}$ and the maximum error in determining the angle $\lambda$ would be $\frac{14^{\prime\prime}}{\cos\varphi}$. In our regions the maximum error in determining the time would therefore be $=1^{\prime\prime}5$ of time. It is hardly necessary to point out that in this estimate of the errors we consider only the effect of errors made in the observations. This is quite sufficient, since in our day the positions of the brighter stars themselves can be given with such precision that their errors can be disregarded.

\medskip\centerline{\rule{.22\textwidth}{.3pt}}\medskip
In the lectures I shall give in the coming winter semester

\noindent\textit{publicly}, at hour IX, I shall explain the theory of the parabolic motion of comets.

\noindent\hangindent=.12\linewidth\hangafter=1\relax\textit{privately}, at hour X, I shall teach \textit{Astronomy}, also giving those attending the opportunity to do practical exercises both in observation and in astronomical calculation.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
%
%
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{55}\null\par
\clearpage
\begingroup
\fancypagestyle{gaussVIPoliReviewsTitle}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][r]{%
    {\normalsize\bfseries 7\textsuperscript{*}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIPoliReviewsTitle}
\SourceLeaf{56}
\pdfbookmark[0]{Reviews of His Own Works}{en-anzeigen-title}\hypertarget{en-anzeigen-title}{}\zlabel{en-anzeigen-title}
\begin{center}
\vspace*{1.4in}
{\Large REVIEWS\par}
\vspace{.6in}
{\large OF HIS OWN\par}
\vspace{.6in}
{\LARGE WORKS.\par}
\end{center}
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{57}\null\par
\clearpage
%
\SourceLeaf{58}
\fancyhead[L]{\small REVIEWS OF HIS OWN WORKS}
\pdfbookmark[1]{Theoria motus corporum coelestium. Review of 1809}{en-anzeige-theoria1809}
\begin{center}\rule{.75\textwidth}{.3pt}\\
Göttingische gelehrte Anzeigen. 17 June 1809.\\
\rule{.75\textwidth}{.3pt}\end{center}
\textit{Theoria motus corporum coelestium in sectionibus conicis Solem ambientium.} By \textsc{Carl Frid. Gauss.} Hamburg, 1809. Published by \textit{Frid. Perthes} and \textit{J. H. Besser.} XII pages of preface, 228 pages of text and 20 pages of tables, with a copperplate. Large quarto.

Many writers are known to have worked on the branch of theoretical astronomy that deals with the parabolic and elliptic motion of celestial bodies. Among them were even mathematicians of the first rank, who devoted works of their own to it. After such predecessors, only a strong reason could justify treating the field anew. Astronomers proper know that reason well enough. It is only for those friends of astronomy who do not make it their main occupation, and who in these last fateful years may have lost sight of the affairs of heaven amid the affairs of earth, that we wish to recall briefly the circumstances that immediately prompted the present work. The problem is to determine with sufficient accuracy the orbit of a celestial body from its motions as observed from Earth over only a moderately long period, knowing nothing more about it than that it moves around the Sun in a conic section according to \textsc{Kepler}’s laws. Until now this problem had never really been
\SourceLeaf{59}tackled in earnest. There are, to be sure, some investigations bearing on it. Without overlooking the ingenuity and analytical skill of which some of them show traces, one must deny the proposed methods everything that practical usefulness requires. At best they give a rough approximation in place of the greatest accuracy possible, or offer a confused heap of undeveloped formulas that would put off even the most tireless calculator in place of a flexible procedure shaped for practical use. Or, finally, they are made wholly useless by errors much smaller than those unavoidable in observation, when they should be applicable to observations such as practical astronomy in its present state allows. This neglect of a problem undoubtedly of great interest in its own right seems to be due in part to the fact that the mathematicians who worked on it were insufficiently familiar with the capabilities and needs of practical astronomy. The main reason, however, is probably that the history of astronomy had yet to present a case where an adequate solution was urgently needed and its benefit would have been keenly felt. Indeed, when \textsc{Kepler}, after discovering his laws, undertook to determine the dimensions of the orbits of the planets known at the time, he had at his disposal both the mean motions, already known with great accuracy, and a wealth of good observations made by \textsc{Tycho} over many years. He had only to select from them whatever he needed for each application of his elegant, though special and comparatively simple, methods. The same resources, indeed greater ones, were available to \textsc{Kepler}’s successors, who, as the art of observation advanced, undertook to determine still more accurately the already fairly well known elements of the planetary orbits.

The case was different with comets, whose motion after \textsc{Newton}’s discoveries was recognized as only a special case of \textsc{Kepler}’s general laws. These celestial bodies are usually visible only briefly. The appearance of their motions depends on the positions that Earth happens to occupy during that time, and the mathematician who sets out to determine the orbits from those appearances
\SourceLeaf{60}has little choice among the observations. He must take them as he finds them, as chance has supplied them. Only very rarely does he have observations made under the circumstances he would wish for in applying special methods. The problem of determining a comet’s parabolic orbit from a few observations was thus as important as it was difficult. \textsc{Newton} himself recognized the difficulties and knew how to overcome them. The zeal and success with which people have pursued this problem from \textsc{Newton}’s time to our own are well known. But there is a fundamental difference between this problem and the one we mentioned above. In the former, the kind of conic section is \textit{prescribed}. In the latter, it must be determined from the infinite variety of possible conic sections, of which the parabola is only one kind, using the observations themselves alone and making no hypothetical assumptions. This restriction understandably simplifies the former problem greatly. For most comets it was a simplification one could and had to allow, since the usually rather low accuracy of the observations and their short duration hardly ever suffice to establish that there is a deviation from a parabola and determine its size. Admittedly, for some comets such a determination was indeed attempted, but, and this is essential, always after a parabolic orbit had already been calculated to serve as an approximation to the ellipse or hyperbola to be determined. Thus here, too, our more general problem remained to some extent dispensable.

Even the discovery of a new enduring celestial body in 1781 did not yet make the need for a solution to this problem felt. Once a parabolic orbit was found inadequate, a circle was tried. Because the planet’s orbit happened to have a rather small eccentricity, the circle represented its motion tolerably well for several years. Its very slow motion, its small distance from the ecliptic and its still fairly bright light meant there was no \textit{danger in delay}. It was found again from one year to the next without any trouble. To determine the deviation from the circle, or the true ellipse, one could therefore wait until the observations could be selected at one’s convenience.

\SourceLeaf{61}Matters were quite different with Ceres, discovered in 1801. This celestial body appears only as a little star of the eighth magnitude. It is difficult to pick it out from the countless host of very similar fixed stars and requires exact knowledge of its position at the time. Its discoverer had observed it for only 41 days. By the time the discovery became known in the rest of Europe, Ceres was already lost in the Sun’s rays and would not be visible again until a year later, in a completely different part of the sky. It was now necessary to predict as accurately as possible where to look for it again. This prediction had to rest solely on the few available observations and rigorous calculation, without uncertain hypotheses. Several astronomers tried the simplest hypothesis, a circular orbit. Admittedly the observations could be brought into only imperfect agreement with it, so whether it would suffice to find the planet again remained at best highly uncertain. Indeed, the outcome later confirmed that by the end of 1801 the circular hypothesis already differed by eleven degrees from the planet’s true position. The astronomers who had the good fortune to find it again themselves declared that recovering it on the basis of so erroneous a hypothesis would have been impossible.

In the summer of 1801, while occupied with something quite different, the author of the present work had come upon some ideas that seemed capable of leading him to a solution of the general problem mentioned above. At another time he might not have immediately pursued and developed these ideas, which initially held only a theoretical appeal for him. But at that very moment \textsc{Piazzi}’s discovery had caught everyone’s attention and his observations had just been made public, so the author could not resist testing the practical applicability of those ideas on them. The outcome of this work is known. It had never been suspected that a short series of observations of a planet could yield a determination of its orbit already very close to the true one and more than accurate enough to find it again after a considerable interval. That possibility was beautifully demonstrated, and the method used proved its worth. Any doubts that might still have remained about how generally useful it was were entirely removed by equally
%
\SourceLeaf{62}fortunate successes with three other new planets discovered since then.

Those methods are the original foundations of the work under review. In continuing to work on the subject, however, the author had the opportunity to make so many successive additions, changes and improvements to them that almost no trace of their original form remains. He therefore hopes that the astronomers who expressed a keen interest in these investigations from the outset and wished to see them published soon will have no reason to be dissatisfied with the delay. We leave it to competent readers of the work itself to judge how well founded that hope is and confine ourselves here to a very brief account of its plan and contents.

The problem mentioned repeatedly above was indeed the occasion for the present work and its chief aim, but in carrying it out the problem could occupy only part of it, and indeed the smaller part. It is easy to guess that an adequate solution could not be given without presupposing a host of truths about the motion of celestial bodies in conic sections that had yet to be developed. These new relations, already very interesting in themselves, were so numerous and so closely connected that they had to be presented together. The entire first part of the work is therefore devoted to them. Their arrangement follows a very simple plan. This first part is divided into four sections. The first and second contain relations concerning a single position of the celestial body, whether in its orbit or in space, while the third and fourth develop relations between two or more positions. Including the most important relations already known alongside the new ones throughout was hardly avoidable. Readers will find, however, that the known ones are usually developed in a form peculiar to the author. The limited space of these pages does not allow even an overview of all the subjects treated here. We confine ourselves to touching on a few of the more extensive investigations. In the first section there is a digression
\SourceLeaf{63}\SourceGathering{VI.~8}on the degree of accuracy attainable in numerical calculation with tables of all kinds. The same section also presents a new method for reducing motion in ellipses and hyperbolas that approach a parabola to motion in the latter. The second section gives a procedure for determining the geocentric positions of celestial bodies by means of three coordinates. As is well known, the author had already written a paper on it, and here the procedure is substantially improved. The same section also shows how to determine the differential changes in the geocentric position from the differential changes in the individual elements. The third section treats in exceptional detail the extremely important problem of determining the elements from two positions of a celestial body in its orbit. The second solution in particular provided an opportunity to develop a great many new relations. To show the practical usefulness of the methods more clearly and make them easier for the less experienced to study, the more important results are illustrated throughout with examples drawn from actual cases, most of them related to one another. Motion in a hyperbola, which can in fact also occur in comets, is treated almost as fully as motion in an ellipse or parabola for its analytical interest alone.

The investigations presented in the first part are, as it were, the material from which the second part constructs the solution to the great problem of determining the orbit of the celestial body itself by analyzing its geocentric appearances. This undertaking in fact involves several quite different demands. Finding a first approximation to a celestial body’s still entirely unknown orbit requires one kind of work. Refining elements already known approximately on the basis of a longer series of observations, perhaps spanning many years, calls for another. The first task requires greater skill, the other more labor. For the first one uses only as many observations as are needed, generally three. The first section of the second part is devoted to the problem of determining the orbit of a celestial body from three complete observations, in a sense the most important problem
\SourceLeaf{64}in the whole work. The solution itself cannot be abridged here. As an indication of how widely applicable it is, we mention only that in the three illustrative examples it is applied with equal success to observations 22 days apart, to ones 71 days apart and to ones 260 days apart. One distinctive feature is that, if desired, the small changes due to parallax and aberration can be taken into account \textit{at once}, without making the work significantly harder, so they do not require the calculation to be done twice.

Under certain circumstances, especially if the plane of the orbit is only slightly inclined to the ecliptic, it would be inadvisable to base the determination of the elements on three complete observations. Four observations must be used, of which only two need be complete. This gives rise to a new problem, to which the second section is devoted. An example taken from Vesta illustrates the method, with 162 days between the first and last observations. Here too, if desired, parallax and aberration can be taken into account \textit{at once}.

Refining the elements of a celestial body calls for the opposite procedure. The smallest possible number of observations gives way to as many as are available. The third section shows how to proceed. This was the place to set out the main points of a question of the highest importance for every application of mathematics to the physical world. Given the imperfection of our senses and instruments, observations and measurements always inevitably contain errors, however small. How are they best combined to establish results? The principles developed here, which the author had already been using for 14 years and had shared some considerable time ago with several of his friends in astronomy, lead to the method that \textsc{Legendre} also presented a few years ago in his \textit{Nouvelles méthodes pour la détermination des orbites des comètes} under the name \textit{Méthode des moindres carrés}. The justification that the author gives for the method is
\SourceLeaf{65}\SourceGathering{8\textsuperscript{*}}entirely his own. A fuller treatment from him is to be expected in due course.

To achieve \textit{lasting} agreement between the elements and the motions of a planet, one must go beyond purely elliptic motion and necessarily take into account the perturbations produced by the other planets. Calculating the perturbations themselves was of course outside the plan of a work devoted solely to motion according to \textsc{Kepler}’s laws. The fourth and final section does, however, at least indicate the main steps needed to improve a planetary orbit by taking account of perturbations already calculated, and so, as it were, to put the finishing touches to it.

We close this review with the wish that this work, the fruit of seven years spent on these investigations, may help win more friends for this most important and most beautiful part of theoretical astronomy and ease the work of astronomers themselves, whose tasks are growing in scope as the science steadily advances.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage
\SourceLeaf{66}
\pdfbookmark[1]{Disquisitio de elementis ellipticis Palladis. Review of 1810}{en-anzeige-palladis1810}
\begin{center}\rule{.75\textwidth}{.3pt}\\
Göttingische gelehrte Anzeigen. 13 December 1810.\\
\rule{.75\textwidth}{.3pt}\end{center}
On 25 November Professor \textsc{Gauss} presented a paper to the Royal Society of Sciences:
\begin{center}
\textit{Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum}\\
1803, 1804, 1805, 1807, 1808, 1809.
\end{center}
For three years the author had made no new calculations of the orbit of Pallas. Because the planet was so faint, the observations of 1808 had been very scanty and defective, and some of them only became known later. It therefore seemed hardly worth improving the elements on their basis at the time. Only after Professor \textsc{Gauss} had received the 1809 observations of Pallas made by \textsc{Bouvard} at the Imperial Observatory in Paris did he calculate both the opposition of 1809 and that of 1808 (see this journal, 24 February 1810). Further analysis of all six oppositions observed so far showed that an elliptic orbit no longer suffices to represent them all accurately. This is a consequence of the large perturbations that this planet experiences from the others, particularly from Jupiter. Professor \textsc{Gauss} demonstrated this in two ways. First he calculated three sets of elliptic elements, each from four oppositions, the first from those of 1803, 1804, 1805 and 1807,
\SourceLeaf{67}%
the second from those of 1804, 1805, 1807 and 1808, and the third from the oppositions of 1805, 1807, 1808 and 1809. Only small differences should have appeared among these sets if the motion were purely elliptic. We set the three sets side by side here:
\par\nobreak
\begingroup
\GaussNewcommand{\GaussVIAngle}[6]{%
  \makebox[17pt][r]{$#1$}\makebox[4pt][l]{${}#2$}\hspace{2pt}%
  \makebox[12pt][r]{$#3$}\makebox[4pt][l]{${}#4$}\hspace{2pt}%
  \makebox[12pt][r]{$#5$}\makebox[18pt][l]{${}#6$}%
}
{\centering\small
\setlength{\tabcolsep}{8pt}
\begin{tabular}{c|l|l|l}
& \multicolumn{1}{c|}{I.} & \multicolumn{1}{c|}{II.} & \multicolumn{1}{c}{III.}\\\hline
$A$ & \GaussVIAngle{221}{^{0}}{39}{^{\prime}}{30}{^{\prime\prime}4} & \GaussVIAngle{221}{^{0}}{34}{^{\prime}}{56}{^{\prime\prime}7} & \GaussVIAngle{221}{^{0}}{23}{^{\prime}}{24}{^{\prime\prime}6}\\
$B$ & \multicolumn{1}{r|}{$770.2143$} & \multicolumn{1}{r|}{$770.4467$} & \multicolumn{1}{r}{$770.9265$}\\
$C$ & \GaussVIAngle{121}{}{3}{}{11}{.4} & \GaussVIAngle{121}{}{5}{}{22}{.1} & \GaussVIAngle{120}{}{58}{}{4}{.8}\\
$D$ & \GaussVIAngle{172}{}{28}{}{56}{.9} & \GaussVIAngle{172}{}{28}{}{46}{.8} & \GaussVIAngle{172}{}{27}{}{52}{.4}\\
$E$ & \GaussVIAngle{34}{}{37}{}{41}{.0} & \GaussVIAngle{34}{}{37}{}{31}{.5} & \GaussVIAngle{34}{}{36}{}{49}{.4}\\
$F$ & $0.2450198$ & $0.2447624$ & $0.2446335$\\
$G$ & $0.4423149$ & $0.4422276$ & $0.4420473$
\end{tabular}\par}
\begin{samepage}\small
where the symbols stand for the following quantities
\par\noindent\hspace*{.06\linewidth}%
\begin{tabular}{@{}l@{\enspace}p{.74\linewidth}@{}}
  $A$ & epoch of the mean longitude in 1803 for the Göttingen meridian\\
  $B$ & mean daily tropical motion\\
  $C$ & longitude of perihelion in 1803\\
  $D$ & longitude of the ascending node in 1803\\
  $E$ & orbital inclination\\
  $F$ & eccentricity\\
  $G$ & logarithm of the semi-major axis\\
\end{tabular}\par\smallskip
\end{samepage}
It will be necessary to take into account the perturbations of Pallas by the other planets if one seeks lasting agreement between appearances and calculation. For certain purposes, however, one will still prefer a purely elliptic orbit if it avoids the intolerably lengthy computations that the great number of perturbation equations would otherwise require. In particular, when the aim is merely to find the planet again, it is certainly more convenient to base purely elliptic elements on the four immediately preceding oppositions and to construct the ephemeris from them. Even after a year the ephemeris cannot differ very much from what is seen in the sky. For this reason Professor \textsc{Gauss} used set III of the elements above to calculate the ephemeris for the motion of Pallas in its next apparition, printed in the October issue of the \textit{Monatliche Correspondenz}.

\SourceLeaf{68}%
The second way in which Professor \textsc{Gauss} demonstrated the effect of the perturbations was to calculate purely elliptic elements that fit \textit{all} six oppositions \textit{as closely as possible} and nevertheless deviate considerably from the individual observed positions. We give this \textit{fourth} set of elements here as well:
\begin{center}\small
\GaussNewcommand{\GaussVIElementLeaders}{%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.%
}
\begin{tabular}{cll}
$A$ & \GaussVIElementLeaders & \GaussVIAngle{221}{^{0}}{34}{^{\prime}}{53}{^{\prime\prime}64}\\
$B$ & \GaussVIElementLeaders & \multicolumn{1}{r}{$770.5010$}\\
$C$ & \GaussVIElementLeaders & \GaussVIAngle{121}{}{8}{}{8}{.54}\\
$D$ & \GaussVIElementLeaders & \GaussVIAngle{172}{}{28}{}{12}{.43}\\
$E$ & \GaussVIElementLeaders & \GaussVIAngle{34}{}{37}{}{28}{.35}\\
$F$ & \GaussVIElementLeaders & $0.2447424$\\
$G$ & \GaussVIElementLeaders & $0.4422071$
\end{tabular}
\end{center}
\endgroup
The following table shows the errors of these elements:
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\GaussVIError}[2]{\makebox[11pt][c]{$#1$}\makebox[39pt][r]{$#2$}}
\begin{tabular}{c|c|c}
Opposition & \multicolumn{2}{c}{Difference}\\
of & in heliocentric longitude & in geocentric latitude\\\hline
1803 & \GaussVIError{-}{111^{\prime\prime}00} & \GaussVIError{-}{8^{\prime\prime}31}\\
1804 & \GaussVIError{+}{59.18} & \GaussVIError{-}{36.67}\\
1805 & \GaussVIError{+}{19.92} & \GaussVIError{+}{0.07}\\
1807 & \GaussVIError{+}{85.77} & \GaussVIError{+}{25.01}\\
1808 & \GaussVIError{+}{135.88} & \GaussVIError{+}{28.72}\\
1809 & \GaussVIError{-}{216.54} & \GaussVIError{+}{83.01}
\end{tabular}\end{center}
The present paper is chiefly concerned with developing the methods by which these different sets of elements were found. In this respect it may be regarded as a kind of supplement to some sections of the \textit{Theoria motus corporum coelestium}. The problem of determining the orbit of a celestial body from four observed positions had already been discussed at length in that work, and two solutions were given, one for the case in which the orbit is still entirely unknown and one for the case in which the orbit, already known approximately, is to be improved. The latter could therefore also have been used to determine the three sets of elements given above. But in this particular case, where the four observations are oppositions, Professor \textsc{Gauss} found it more advantageous to use a quite different method, which the paper
\SourceLeaf{69}%
explains in detail and further illustrates by an example, the actual calculation of the third set of elements. Space here does not permit a closer description of this method.

The fourth set of elements was calculated according to the principles developed in Section 3 of Book 2 of the \textit{Theoria motus corporum coelestium}. The present paper also gives several additions in this respect that will, it is hoped, be welcome to astronomers. First comes a convenient way to calculate the differential changes in the heliocentric longitude and the geocentric latitude from the differential changes in the individual elements. Then comes a special procedure for determining the unknown quantities in accordance with the principle mentioned above. Let $w,w^{\prime},w^{\prime\prime}$ and so on be the given linear functions of the unknown quantities $p,q,r$ and so on, and suppose that the aggregate $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+$ and so on is to attain a minimum. It is then easy to obtain as many linear equations as there are unknowns, from which the unknowns must be determined by elimination. But when the number of unknowns is somewhat large, this elimination is extremely laborious because each equation contains all the unknowns. Professor \textsc{Gauss} has greatly shortened this work. Although he too reduces the solution to as many linear equations as there are unknowns, his equations are such that only the first contains all the unknowns. The second is free of $p$, the third of $p$ and $q$, the fourth of $p,q$ and $r$, and so on. Thus determining the unknowns in reverse order takes little effort. This method has the further advantage that one can state the least value of $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+$ and so on in advance and use it as a check on the calculation by comparing it with the value computed afterwards, when the values found for the unknowns are substituted in $w,w^{\prime},w^{\prime\prime}$, etc.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage
\SourceLeaf{70}
\pdfbookmark[1]{Observationes cometae secundi a. 1813. Review of 1814}{en-anzeige-cometae1814}
\begin{center}\rule{.75\textwidth}{.3pt}\\
Göttingische gelehrte Anzeigen. 3 January 1814.\\
\rule{.75\textwidth}{.3pt}\end{center}
We still owe a review of a short paper that Professor \textsc{Gauss} presented to the Royal Society on 10 September of last year, entitled
\begin{center}
\textit{Observationes cometae secundi a.} 1813 \textit{in observatorio Gottingensi factae, adiectis
nonnullis adnotationibus circa calculum orbitarum parabolicarum.}
\end{center}
As is well known, it was our Professor \textsc{Harding} who discovered this comet on 3 April of last year in Poniatowski’s Bull. The observations made at our observatory run from 9 to 25 April. They are given \textit{in full} in the paper. Since most have already been published elsewhere, we pass over them here in silence and give only the parabolic orbit that Professor \textsc{Gauss} asked Dr. \textsc{Gerling} in Cassel to calculate from our observations and some from Bremen and Paris.
\begin{center}\small
Time of passage through perihelion, 19 May 1813, $10^{\mathrm h}\;24^{\mathrm m}\;5^{\mathrm s}$\\
Göttingen mean time
\end{center}
\begin{center}\small
\begin{tabular}{@{}l@{\qquad}r@{}}
Longitude of perihelion $\quad.\;.\;.\;.$ & $197^{0}\;43^{\prime}\;7^{\prime\prime}7$\\
Longitude of the ascending node $\quad,$ & $42\;40\;15.2$\\
Orbital inclination $\quad.\;.\;.\;.\;.\;.$ & $81\quad2\;11.8$\\
Logarithm of the least distance & $0.0849212$\\
\multicolumn{2}{l}{Motion \textit{retrograde.}}
\end{tabular}\end{center}

\SourceLeaf{71}\SourceGathering{VI.~9}%
Only a few decades ago, few people in all of Europe could calculate a comet’s orbit. Improved methods have now made the work so much easier and simpler that an otherwise capable person can learn it without difficulty and determine a comet’s orbit in fewer hours than the number of days formerly required. For the \textit{first} calculation of an orbit from three observations, Dr. \textsc{Olbers}’s convenient method leaves almost nothing to be desired, provided one can choose observations for which the direction of the geocentric motion does not come too close to the direction of the great circle drawn on the celestial sphere through the middle geocentric position of the comet and the corresponding position of the Sun. The second part of the present paper aims to simplify a few points of this elegant method still further and make them still more convenient for numerical calculation. The attempt concerns the indirect procedure for determining approximate values of the comet’s distances from the Sun and of the chord between the two outermost positions. Only someone inexperienced in astronomical calculation could fault the method for being indirect. But the form that \textsc{Olbers} gave it has this inconvenience. In most cases the smaller five-decimal tables would yield errors that are too large even if, as is reasonable for a first approximation, one does not seek the utmost precision in the calculation. This is because several quantities that are very small by nature occur as differences of other quantities that become nearly equal. Professor \textsc{Gauss} sought to meet this difficulty by introducing several auxiliary quantities that can always be determined with sufficient accuracy from the small tables. He thereby gave the formulas for the distances from the Sun and for the chord a different form that also seems to make the subsequent trials of the indirect solution somewhat easier. These transformations do not lend themselves to an extract unless we are willing to copy this part of the paper out in full. We therefore refer readers to the second volume of the Society’s \textit{Commentationes}, which is to appear shortly and in which the entire paper is already printed.

The author thought it would be a service to some readers if, alongside his own changes to the method, he provided
%
\SourceLeaf{72}%
a concise overview of all the remaining operations needed for a first determination of a comet’s orbit. We note that some of the other formulas also appear here in a form different from the usual one. The calculation is a little shorter in that form only if one uses the table the author published a year ago for calculating the logarithms of sums and differences directly. In this way everything needed to calculate a comet’s orbit, apart from the tables, is gathered here on two or three pages. The whole procedure is also illustrated by an example using the latest comet, in which the author derives elements from his observations of 7, 14 and 21 April. They differ only slightly from the elements given above, which are based on all the observations.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage
\SourceLeaf{73}%
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 5 December 1808.}{en-review1808}
\begin{center}\small Göttingische gelehrte Anzeigen. 5 December 1808.\end{center}
\medskip
\enlargethispage{-9\baselineskip}
The recently published programme in which Professor \textsc{Gauss} announces his lectures for the current winter term is chiefly intended to draw astronomers’ attention to the advantages of using \textit{stellar altitudes} to determine time and latitude. These observations are now unduly neglected. There is no denying that this kind of observation, especially with reflecting instruments, is harder and calls for more practice than observations of the Sun. Yet it is equally certain that these difficulties can be overcome and that in very many cases the effort is repaid many times over. Stellar altitudes are particularly worth recommending to travelling observers and seafarers. They can often take the place of solar-altitude observations when these are thwarted, as often happens, and they offer an important advantage that is lost if one confines oneself to solar altitudes. A single solar altitude gives the time only when the latitude is already known. Conversely, the time must be assumed known if one is to determine the latitude from a solar altitude outside the meridian. Combining two solar altitudes does allow time and latitude to be determined together by known methods. But if the result is to have some precision, those observations
\SourceLeaf{74}%
must be fairly far apart in time. A good clock is therefore essential, and at sea the motion of the ship must also be taken into account. By contrast, combining the observed altitude of one star with that of a second star, which may be observed immediately afterward if desired, always allows time and latitude to be determined together with great precision, provided the stars themselves are suitably chosen. The rate of the clock need be known only with enough certainty to convert the interval between the two observations into sidereal time. The problem can at once be reduced without difficulty to solving three spherical triangles, though the numerical calculation then becomes somewhat lengthy. Professor \textsc{Gauss}, however, has developed a noticeably shorter solution by purely analytical means. This may also be seen as confirmation that everything inferred from geometrical considerations can always be found at least as simply and elegantly by analysis when it is suitably applied. For practical use as well, the present solution will be found far more convenient than the one Mr. \textsc{Kraft} gave in volume 13 of the \textit{Nova Acta Petropol.} for the same problem, subject only to the immaterial restriction that the two altitude measurements must be simultaneous. The author promises to give an even more convenient indirect solution on another occasion. The present paper also explains what to consider when choosing the stars so that the results are as accurate as possible, and illustrates the method by actually applying it to a pair of stellar altitudes measured at the local observatory. The pole elevation derived from them agrees with that established by \textsc{Tob. Mayer} to within $7^{\prime\prime}$, and the time derived from them differs by only half a second of time from that determined on the same day by another method.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage\thispagestyle{empty}
\noindent\SourceLeaf{75}\null\par
\clearpage\thispagestyle{empty}\SourceLeaf{76}
\pdfbookmark[0]{Miscellaneous Papers on Astronomy}{en-astronomie-title}\hypertarget{en-astronomie-title}{}\zlabel{en-astronomie-title}
\begin{center}
\vspace*{1.4in}
{\Large MISCELLANEOUS PAPERS\par}
\vspace{.6in}
{\large ON\par}
\vspace{.6in}
{\LARGE ASTRONOMY.\par}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{77}\null\par
\clearpage
%
\clearpage
\fancyhead[L]{\small MISCELLANEOUS PAPERS ON ASTRONOMY}
\SourceLeaf{78}%
\pdfbookmark[1]{Calculation of Easter}{en-osterfest1800}
\begin{center}
{\large CALCULATION OF EASTER.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. August 1800.\par}
\medskip\hrule
\end{center}
\medskip
This paper leaves aside the usual procedure for determining the date of Easter. That procedure can be found in any guide to mathematical chronology and is easy enough in itself once one knows the meaning and use of the customary technical terms \textit{golden number}, \textit{epact}, \textit{Paschal full-moon date}, \textit{solar cycle} and \textit{dominical letter}, and has the necessary tables at hand. The aim here is to give a purely analytical solution to the problem, independent of those auxiliary concepts and based solely on the simplest operations of arithmetic. Hopefully the solution will be welcome to the amateur who is unfamiliar with that method or who may want to determine the date of Easter on the spot, in circumstances where the necessary aids are unavailable or for a year whose calendar cannot be consulted, and will commend itself to the expert by its simplicity and flexibility. The following rules, which anyone who thinks them worth the trouble will easily be able to learn by heart, apply to the two centuries from 1700 to 1899. They can easily be adapted to any other given century by changing their constants as appropriate and adding a minor exception that follows from the arrangement of our calendar and happens to have no occasion to arise during that period.

\SourceLeaf{79}%
\expandafter\def\csname HistoricalNoteText2\endcsname{The reason is that $a$ can take only 19 different values $(0,\ 1,\ 2\ldots18)$, and therefore $d$ can take only as many, among which the value 29 is absent.}
I. Divide the number of the year for which Easter is to be calculated by 19, by 4 and by 7, and call the remainders of these divisions $a$, $b$ and $c$, respectively. If the division is exact, set the corresponding remainder $=0$. Ignore the quotients altogether. The same applies to the following divisions.

II. Next divide $19a+23$ by 30 and call the remainder $d$.

III. Finally divide $2b+4c+6d+3$ or $2b+4c+6d+4$ by 7, according as the given year lies between 1700 and 1799 or between 1800 and 1899, inclusive, and call the remainder $e$.

Easter then falls on the $22+d+e^{\mathrm{th}}$ of March or, if $d+e$ is greater than 9, on the $d+e-9^{\mathrm{th}}$ of April.

\textit{Examples.} For the year 1744, dividing 1744 by 19 gives the remainder $15=a$. The division by 4 is exact, so $b=0$. Dividing by 7 gives the remainder $1=c$. This gives $19a+23=308$, which on division by 30 leaves the remainder $8=d$. Finally $2b+4c+6d+3=55$, divided by 7, gives the remainder $6=e$. Thus Easter falls on the $22+8+6^{\mathrm{th}}$ of March, or the $14-9$, that is, the 5th of April.

For 1800 the values are $a=14$, $b=0$, $c=1$. Then $19a+23=289$, so $d=19$. Next $2b+4c+6d+4=122$, so $e=3$. Easter therefore falls on the $19+3-9$, that is, the 13th of April.

For 1818, $a=13$, $b=2$, $c=5$. Then $19a+23=270$, so $d=0$. Next $2b+4c+6d+4=28$, so $e=0$. Easter therefore falls on the 22nd of March.

In the last example Easter falls on the earliest possible day, for $d$ and $e$ clearly have their smallest possible values here. On the other hand, Easter can never fall later than the $22+29+6^{\mathrm{th}}$ of March, that is, the 26th of April, since $d$ cannot exceed 29 and $e$ cannot exceed 6. In the eighteenth and nineteenth centuries, however, $d=29$ can never occur\HistoricalNote{2}. The latest possible date for Easter during this period is therefore the 25th of April, which occurs when $d=28$ and $e=6$ hold at the same time. These two conditions come together in the years 1734 and 1886. In other centuries $d=29$ could occur, but %
\SourceLeaf{80}%
this is precisely the case in which the exception mentioned above applies, bringing the value of $d$ back down to 28, so that the 25th of April is the latest possible date of all. A fuller treatment of this point would go too far here.

The analysis by which the formula above is found rests, in fact, on principles of \textit{higher arithmetic} for which I cannot yet refer to any publication. The analysis therefore cannot be presented here in all its simplicity. Even so, what follows will suffice to give an idea of the basis of the rules and to show that they are correct.

I. As is well known, the golden number of a year in our reckoning of time is the remainder obtained by adding 1 to the year number and dividing the sum by 19. For exact division, however, the remainder must be set $=19$. It follows readily that $a+1$ is the golden number of the given year.

II. The Paschal full-moon date is the day of the Paschal full moon. In the 18th and 19th centuries, in a year whose golden number is 1, it falls on the 13th of April. Then throughout the full cycle of 19 years, that is, up to and including the year whose golden number is 19, in each year it falls \textit{either} 11 days earlier \textit{or} 19 days later than in the immediately preceding year, according as it fell in \textit{either} April \textit{or} March in that year, as one can readily see from a table of Paschal full-moon dates. Thus it falls on the 2nd of April in the year whose golden number is 2, on the 22nd of March in the following year, in the year whose golden number is 4, on the 10th of April, and so on. It follows that the Paschal full-moon date never falls \textit{before} the 21st of March or \textit{after} the 19th of April. So if, in the year whose golden number is $a+1$, it is taken to fall on the $21+D^{\mathrm{th}}$ of March (counting the days of April as a continuation of March), $D$ always lies between 0 and 29 inclusive. Thus for $a=0$ the value is $D=23$, for $a=1$ it is $D=23-11$, for $a=2$ it is $D=23-2\times11$, for $a=3$ it is $D=23-2\times11+19$, and so on. In general $D=23-11p+19q$, where $p$ and $q$ are determined by the conditions that $p+q=a$ and that $D$ lie between 0 and 29 inclusive. Thus $D=23+19a-30p$, from which one readily concludes that $D$ is the remainder obtained by dividing $23+19a$ by 30. Consequently $D=d$, or the Paschal full-moon date falls on the $21+d^{\mathrm{th}}$ of March.

\SourceLeaf{81}%
III. Easter itself falls only on the \textit{first} Sunday \textit{after} the Paschal full-moon date, hence at least one and at most seven days later, and therefore certainly no earlier than the $22+d^{\mathrm{th}}$ of March. If Easter is taken to fall on the $22+d+E^{\mathrm{th}}$ of March, $E$ lies between 0 and 6 inclusive and must be determined by the condition that this day be a Sunday. This condition can be stated in purely arithmetical terms. The interval between the $22+d+E^{\mathrm{th}}$ of March in the given year and some fixed Sunday must be a number of days divisible by 7 (a whole number of weeks). A particular Sunday must therefore be fixed, and I choose the 21st of March 1700. Now call the number of the given year $A$, and let $i$ be the number of leap years between 1700 and the year $A$, including that year if it is a leap year. Then $i$ is also the number of leap days that have occurred between the 21st of March 1700 and Easter in the year $A$, and the number of \textit{all} days from the 21st of March 1700 to the $22+d+E^{\mathrm{th}}$ of March in the year $A$
\[
=1+d+E+i+365(A-1700)
\]
It is just as easy to see that between 1700 and 1799
\[
i=\tfrac14(A-b-1700)
\]
whereas between 1800 and 1899
\[
i=\tfrac14(A-b-1700)-1
\]
To determine $E$, then, the condition is that
\[
1+d+E+365(A-1700)+\tfrac14(A-b-1700)
\]
or
\[
d+E+365(A-1700)+\tfrac14(A-b-1700)
\]
must be divisible by 7, according as the year falls between 1700 and 1799 or between 1800 and 1899. Thus the result must also be divisible by 7 if a multiple of 7 is added to that number or subtracted from it, or if that number is subtracted from a multiple of 7. To remove the fraction, I first add $\frac74(A-b-1700)$, which is readily seen to be divisible by 7. This gives me
%
\SourceLeaf{82}%
\[
1+d+E+367(A-1700)-2b
\]
or
\[
d+E+367(A-1700)-2b
\]
I then subtract $364(A-1700)$, which gives
\begingroup\postdisplaypenalty=10000
\[
d+E+3A-5099-2b
\]
\endgroup
or
\[
d+E+3A-5100-2b
\]
Adding 5096 next gives
\[
d+E+3A-3-2b
\]
or
\[
d+E+3A-4-2b
\]
Finally, subtracting $3A-3c$, which is clearly divisible by 7, gives
\[
d+E+3c-3-2b
\]
or
\[
d+E+3c-4-2b
\]
Subtracting this from $7c+7d$ gives
\[
3+2b+4c+6d-E
\]
or
\[
4+2b+4c+6d-E
\]
which must therefore be divisible by 7. From this it is clear that $E$ is the remainder obtained by dividing
\[
3+2b+4c+6d
\]
or
\[
4+2b+4c+6d
\]
by 7. Consequently $E=e$.

Easter therefore falls on the $22+d+e^{\mathrm{th}}$ of March or, which is the same thing, on the $d+e-9^{\mathrm{th}}$ of April. W. Z. B. W.

\SourceLeaf{83}%
\begin{center}\textit{Fully General Rules for Calculating Easter\\
in Both the Julian and the Gregorian Calendar.}\end{center}
\begin{center}
\par
Easter then falls on the $22+d+e^{\mathrm{th}}$ of March\par
or on the $d+e-9^{\mathrm{th}}$ of April
\end{center}

$M$ and $N$ are numbers whose values are constant for all time in the Julian calendar and for at least 100 years at a time in the Gregorian calendar. In the former, $M=15$ and $N=6$. In the latter, from its introduction through 1699, $M=22$ and $N=2$.

\begin{center}\small
\setlength{\tabcolsep}{5pt}%
\end{center}

In general, the values of $M$ and $N$ in the Gregorian calendar for any given century from $100k$ to $100k+99$ are found by the following rule.

Let
\[
k\text{ divided by }\left\{%
\right\}
\]
with the remainders disregarded.
Then
\[
\left\{%
\right\}
\text{ is the }\text{\textit{remainder}}\text{ obtained by dividing }
\left\{%
\right\}\text{.}
\]
\textit{Example.} For the 100 years from 4700 to 4799, $k=47$, $p=15$, $q=11$. Thus $15+k-p-q=36$ and $4+k-q=40$, so $M=6$ and $N=5$. For the year 4763, for instance, this gives
\SourceLeaf{84}%
\begin{center}\small
\begingroup\setlength{\tabcolsep}{5pt}
%
\endgroup
\end{center}

In the \textit{Gregorian calendar} the only exceptions to the above rules are the following two.

I. If the calculation gives the 26th of April for Easter, the 19th of April is \textit{always} taken instead. (E.g. 1609. 1989).

It is easy to see that this case can occur only when the calculation gives $d=29$ and $e=6$. The value of $d$ can be 29 only when dividing $11M+11$ by 30 gives a remainder \textit{less} than 19. For this to happen, $M$ must have one of the following 19 values.
\[
\begin{gathered}
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29
\end{gathered}
\]
\Needspace{7\baselineskip}
II. If the calculation gives $d=28$, $e=6$, and if dividing $11M+11$ by 30 also gives a remainder less than 19, then the calculation gives the 25th of April, but Easter falls on the 18th of April. --- It is easy to see that this case can occur only in centuries in which $M$ has one of the following eight values.
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29
\]
\textit{Apart from these two exceptions, the above rules are completely general.}
\par\Needspace{9\baselineskip}\bigskip\centerline{\rule{.24\textwidth}{.3pt}}\medskip
[Handwritten remark:]

$p$ is determined as the quotient when $8k+13$ is divided by 25.
\begin{center}\small
\begin{tabular}{lrl}
From Easter to Michaelmas there are on average $\ .\ .$ & $173\frac{52}{95}$ & days\\
and (including Easter, excluding Michaelmas) $\ .\ .\ .$ & $25\frac{21}{95}$ & Sundays\\
& $148\frac{31}{95}$ & weekdays\\
From Michaelmas to Easter, however $\ .\ .\ .\ .\ .\ .$ & $164\frac{773}{950}$ & weekdays
\end{tabular}
\end{center}
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage\SourceLeaf{85}%
\pdfbookmark[1]{Calculation of Passover}{en-osterfest1802}
\begin{center}
{\large CALCULATION OF PASSOVER.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. May 1802.\par}
\medskip\hrule
\end{center}\medskip
The 15th of Nisan in the Jewish year $A$, on which Jews celebrate Passover, falls in the year $A-3760=B$ of the Christian era. The following purely arithmetical rule determines the corresponding day of the month.

Divide $12A+17$, or equivalently here $12B+12$, by 19, and call the remainder $a$. Then divide $A$ or $B$ by 4 and set the remainder $=b$. Calculate the value
\begin{center}\small
\begin{tabular}{lll}
\multicolumn{1}{c}{of} & \multicolumn{1}{c}{or of} & \shortstack{Decimal values\\as ordinary fractions}\\[5pt]
$32.0440932$ & $20.0955877$ & $32\frac{4343}{98496}\quad20\frac{9415}{98496}$\\[5pt]
$+1.5542418a$ & $+1.5542418a$ & $1\frac{272953}{492480}$\\[5pt]
$+0.25\quad b$ & $+0.25\quad b$ & $\frac14$\\[5pt]
$-0.003177794A$ & $-0.003177794B$ & $\frac{313}{98496}$
\end{tabular}
\end{center}
and set it $=M+m$, so that $M$ denotes the whole-number part and $m$ the (decimal) fractional part. Finally, divide $M+3A+5b+5$ or $M+3B+5b+1$ by 7 and set the remainder $=c$. The following four cases must now be distinguished.

I. If $c=2$, or if it is 4 or 6, Passover falls on the $M+1^{\mathrm{th}}$ of March \textit{Old Style}. Write this as the $M-30^{\mathrm{th}}$ of April when $M>30$ because of \textit{Adu}.
\SourceLeaf{86}%

II. If $c=1$, and if $a>6$ and $m\geqq0.63287037$
$(\frac{311676}{492480}=\frac{1367}{2160})$ both hold, Passover falls on the $M+2^{\mathrm{th}}$ of March \textit{O.S.} because of \textit{Getred}.

III. If $c=0$, and if $a>11$ and $m\geqq0.89772376$
$(\frac{442111}{492480}=\frac{23269}{25920})$ both hold, Passover falls on the $M+1^{\mathrm{th}}$ of March \textit{O.S.} because of \textit{Batu Thakpad}.

IV. In all other cases Passover falls on the $M^{\mathrm{th}}$ of March Old Style.

\begin{center}\rule{.25\linewidth}{.3pt}\end{center}

\textit{First remark.} These rules also determine the date of 1 \textit{Tisri}, or New Year’s Day, which always falls 163 days after Passover of the preceding year.

\textit{Second remark.} The year $A$ is a common year (of 12 months) if $a<12$, and a leap year (of 13 months) if $a>11$.

\Needspace{13\baselineskip}
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l@{\hspace{8pt}}l@{}p{14pt}@{}l@{}}
\textit{Example of applying these rules:} & $A=5562$ & & $B=1802$\\
& $12A+17=66761$ & & $12B+12=21636$\\
\multicolumn{4}{c}{Dividing by 19 gives $a=14$}\\
\multicolumn{4}{c}{Dividing 5562 or 1802 by 4 gives $b=2$.}\\
Hence the values from the formula above & $32.0440932$ & & $20.0955877$\\
& $+21.7593852$ & & $21.7593852$\\
& $+\phantom{0}0.5$ & & $0.5$\\
& $-17.6748903$ & & $-\phantom{0}5.7263848$\\\cline{2-2}\cline{4-4}
& $36.6285881$ & & $36.6285881$
\end{tabular}
\end{center}
so $M=36,\quad m=0.6285881$,
\[
\begin{aligned}
M+3A+5b+5&=36+16686+10+5=16737\\
M+3B+5b+1&=36+\phantom{0}5406+10+1=\phantom{0}5453
\end{aligned}
\]
and division by 7 gives $c=0$.

Since $m$ is less than $0.89772376$ here, rule III cannot apply. By rule IV, then, Passover falls on the 36th of March Old Style or the 48th of March New Style, that is, the 17th of April.

In \textit{most} cases it suffices to calculate the formula above to only about 2 decimal places.

\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
%
%
\clearpage\SourceLeaf{87}%
\pdfbookmark[1]{Further Remarks on Determining the Date of Easter}{en-osterfest1807}
\begin{center}
{\large FURTHER REMARKS ON DETERMINING THE DATE OF EASTER.\par}
\medskip\hrule\medskip
{\small Braunschweigisches Magazin. 1807. September 12.\par}
\medskip\hrule
\end{center}\medskip
The cyclic calculation of Easter has been discussed several times in these pages. It is easy enough in itself, though it rests on principles some readers may be unfamiliar with. It also presupposes auxiliary tables that some readers may lack and, as Superintendent \textsc{Helmuth}’s example has shown, can contain errors even in printed works. Yet it is quite common to want to know the date of Easter for a future year, or for a past year for which no calendar is at hand. Many readers may therefore welcome a special procedure for determining Easter that requires no knowledge of the principles and technical terms of the cyclic method, dispenses with auxiliary tables, and calls for only a couple of very simple operations of arithmetic. I presented this method seven years ago in Mr.~\textsc{von Zach}’s \textit{Monatliche Correspondenz} (the August issue of 1800). Since it will probably have come to the attention of few readers of this magazine, some of them may find it helpful to have the essentials of that procedure explained here again. I shall confine myself here, however, to presenting the rules for determining Easter in the Gregorian calendar for the present century, the immediately %
\SourceLeaf{88}%
following ones and the past ones in a way that even the least experienced reader can understand. I shall also give the rules for the same calculation in the Julian calendar. The extension of the rules to later centuries, and their connection with the original arrangement of our calendar, can be read at the place cited. [P.~75 of this vol.]

To determine Easter for any year of the present century, from 1800 to 1899 inclusive, follow these rules.

$1^{0}$. Divide the year number by 19. Ignore the quotient altogether and record only the remainder. To distinguish it from the remainders that arise in the following operations, we shall call it the \textit{first} remainder. If the division is exact, take 0 as the remainder. The same applies to the other divisions.

$2^{0}$. Multiply this first remainder by 19, add 23 to the product, and divide the sum by 30. Here again record only the remainder, which we call the \textit{second} remainder.

$3^{0}$. Divide the year number by 4. Call the remainder the \textit{third} remainder.

$4^{0}$. Form the sum of four times the year number, six times the second remainder, twice the third, and the number 4. Dividing this sum by 7 gives us the \textit{fourth} remainder.

$5^{0}$. The sum of the second and fourth remainders now shows how many days after the 22nd of March Easter falls. Whenever this sum is at most 9, Easter is still in March, and its date is obtained by adding 22 to that sum. If the sum is greater than 9, Easter falls in April, and its date is obtained by subtracting 9 from the sum.

I shall illustrate these rules with a couple of examples. First, consider the calculation of Easter for the year 1801. Here

\textit{under the first rule}, division by 19 gives the quotient 94, which we can disregard, and the remainder 15, which is therefore the first remainder.

\textit{Under the second rule}, nineteen times the first remainder is 285. Adding 23 gives 308. Dividing this by 30 leaves 8 as the second remainder.

\textit{Under the third rule}, the third remainder is 1.
\SourceLeaf{89}%

\begin{center}\small
\begin{tabular}{llr}
\textit{Under the fourth rule} & we add four times the year number &7204\\
& six times the second remainder &48\\
& twice the third remainder\quad . &2\\
& and the number\quad .\ .\ .\ .\ .\ . &4\\\cline{3-3}
&\hfill giving the sum &7258
\end{tabular}
\end{center}
Dividing this by 7 leaves 6 as the fourth remainder.

\textit{Under the fifth rule}, finally, we have 14 as the sum of the second and fourth remainders. Since this is 5 greater than 9, Easter falls on the 5th of April. — Thus Maundy Thursday of that year, which the events of the day now bring back to mind, fell on the 2nd of April.

For the year 1808, which prompted Superintendent \textsc{Helmuth} to write his paper, the same procedure gives the following.

Under the first rule, the remainder is 3.

Under the second rule, nineteen times the first remainder is 57. Adding 23 gives 80, so the second remainder is 20.

Under the third rule, the third remainder is 0.

Under the fourth rule, we add 7232, 120, 0 and 4. The sum is 7356, so the fourth remainder is 6.

Under the fifth rule, we obtain the sum 26. Subtracting 9 from it gives the 17th of April as the date of Easter.

After these explanations, anyone who knows the four basic operations of arithmetic will be able to carry out the calculation for other years without difficulty.

As given above, these rules apply to the hundred years from 1800 to 1899. For other centuries some changes are needed. In the past century, from 1700 to 1799, the only difference is that in forming the sum under the fourth rule, the number 4 must be replaced by 3. In the seventeenth century, however, or more precisely from 1583 (when Easter was first determined under the new arrangement) to 1699, the fourth rule just mentioned requires that 4 be replaced by 2. In addition, under the second rule, the amount added to 19 times the first remainder must change from 23 to 22. Everything else remains the same. The changes to be made for the centuries immediately ahead also concern these two points alone. Namely, in place of the number 23, which in the %
\SourceLeaf{90}%
first rule applies to the eighteenth and nineteenth centuries, use the number 24 in the twentieth, twenty-first and twenty-second centuries, 25 in the twenty-third, 26 in the twenty-fourth, and 25 again in the twenty-fifth. For the number 4 used in the fourth rule in the nineteenth century, or the 3 used in the eighteenth, take
\begin{center}\small
\begin{tabular}{lr}
in the twentieth and twenty-first\quad .\ .\ .\ . &5\\
in the twenty-second\quad .\ .\ .\ .\ .\ .\ .\ .\ . &6\\
in the twenty-third\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ . &0\\
in the twenty-fourth and twenty-fifth &1
\end{tabular}
\end{center}
The general rules for these changes can be found in the passage cited from the Mon. Corresp. [P.~78 of this vol.]

I have only to add that the epact table in the Gregorian calendar is arranged in such a way that two kinds of exception to the rules above can occur in particular years. The first is that whenever the second remainder is 29 and the fourth is 6, so that by the fifth rule Easter ought to be on the 26th of April, the feast is celebrated one week earlier, on the 19th of April. So far this case has occurred only once, in the year 1609, and it will not recur before 1981. The second exception can occur when the second remainder is 28 and the fourth is 6. By the fifth rule Easter would then fall on the $25^{\mathrm{th}}$ of April, but is actually moved to the 18th of April, and only if the first remainder was not below 11, in which case the exception does not apply and Easter remains on the 25th of April. This second exception has never yet occurred, and will occur for the first time only in the year 1954.

All the foregoing concerns the calculation of Easter in the Gregorian calendar. For the Julian calendar the five rules above require only two changes. In the second rule the number 23 is replaced by 15, and in the fourth rule 4 is replaced by 6. With these changes the rules apply generally to all centuries. I shall illustrate this calculation too with an example. For the year 1808 the first rule, which remains the same, gave us the first remainder 3. Multiplying this by 19 and adding 15 gives 72, so division by 30 leaves %
\SourceLeaf{91}%
12 as the second remainder. The third remainder is 0, as above. Under the fourth rule we now add 7232, 72, 0 and 6. This gives 7310, so the fourth remainder is 2. Adding it to the second remainder gives 14. Subtracting 9 under the fifth rule leaves 5. Easter is therefore on the 5th of April in the Julian style, which is the 17th of April in the Gregorian. So in this year Easter happens to fall on the same day in both calendars, although the Julian calendar gives a date 12 days lower.

\Needspace{9\baselineskip}
It can also be shown that in the 143rd century, that is, from 14200 to 14299, Easter would always fall on the same date in the two calendars if they were to remain in use unchanged for that long, which of course is hardly to be expected. The same date in the two calendars would then always be 15 full weeks apart, so that Julian Easter would come 15 weeks later than Gregorian Easter. This agreement ceases again in the year 14300 and resumes in 43200, when the difference would be 46 weeks.

Finally, I note that the May issue of the Mon. Corresp. for 1802 [p.~80 of this vol.] also gives a purely arithmetical rule for calculating Passover, which can be applied without any further knowledge of how the Jewish calendar is arranged.

\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
%
%
\expandafter\def\csname HistoricalNoteText3\endcsname{For analytical completeness, I note that in this case the celestial body is at
$\left\{\begin{array}{c}\AscendingNode\\\DescendingNode\end{array}\right\}$ depending on whether $\sin(\odot-\alpha)$ and $\sin(\alpha-\AscendingNode)$ have
$\left\{\begin{array}{l}\text{the same}\\\text{opposite}\end{array}\right\}$ signs.}
\clearpage\SourceLeaf{92}%
\pdfbookmark[1]{Rules for determining heliocentric positions}{en-vorschriften1802}
\begin{center}
{\small RULES FOR DERIVING, FROM A CELESTIAL BODY’S GEOCENTRIC LONGITUDE AND LATITUDE,
THE POSITION OF ITS NODE, THE INCLINATION OF ITS ORBIT, THE LONGITUDE OF THE SUN,
AND THE SUN’S DISTANCE FROM THE EARTH, THE BODY’S HELIOCENTRIC LONGITUDE
IN ITS ORBIT, ITS TRUE DISTANCE FROM THE SUN, AND ITS TRUE DISTANCE
FROM THE EARTH.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. June 1802.\par}
\medskip\hrule
\end{center}\medskip
\begin{center}\textit{Meaning of the symbols:}\end{center}
\noindent\begin{minipage}[t]{.48\textwidth}\small
\begin{center}\textit{Given;}\end{center}
\begin{tabular}{@{}lp{.78\linewidth}@{}}
$\AscendingNode$ & \raggedright Longitude of the ascending node.\tabularnewline
$\odot$ & \raggedright Longitude of the Sun.\tabularnewline
$\alpha$ & \raggedright Geocentric longitude of the celestial body.\tabularnewline
$\varbeta$ & \raggedright Geocentric latitude.\tabularnewline
$i$ & \raggedright Inclination of the orbit.\tabularnewline
$R$ & \raggedright Distance of the Sun from the Earth.
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}\small
\begin{center}\textit{To be determined:}\end{center}
\begin{tabular}{@{}lp{.78\linewidth}@{}}
$\upsilon$ & \raggedright Heliocentr. longitude of the celestial body in its orbit.\tabularnewline
$r$ & \raggedright True distance from the Sun.\tabularnewline
$\Delta$ & \raggedright True distance from the Earth.
\end{tabular}
\[
\left.\begin{array}{l}A\\B\\C\ \text{etc.}\end{array}\right\}\text{ Auxiliary angles.}
\]
\end{minipage}

\begin{center}I.\end{center}
\[
\begin{aligned}
1^{0}\quad\frac{\cos(\odot-\AscendingNode)\operatorname{tang}\varbeta}{\sin(\odot-\alpha)}&=\operatorname{tang}A\\[5pt]
\frac{\sin A\operatorname{tang}(\odot-\AscendingNode)}{\sin(A+i)}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
2^{0}\quad\frac{\sin(\odot-\alpha)\operatorname{tang}i}{\cos(\odot-\AscendingNode)}&=\operatorname{tang}B\\[5pt]
\frac{\cos B\sin\varbeta\operatorname{tang}(\odot-\AscendingNode)}{\sin(B+\varbeta)\cos i}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
3^{0}\quad\frac{\sin(\odot-\AscendingNode)\operatorname{tang}\varbeta}{\sin(\odot-\alpha)\operatorname{tang}i}&=\operatorname{tang}C\\[5pt]
\frac{\sin C\sin(\odot-\AscendingNode)}{\sin(C+\odot-\AscendingNode)\cos i}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
4^{0}\quad\frac{\cos(\odot-\AscendingNode)\operatorname{tang}\varbeta}{\cos(\odot-\alpha)\operatorname{tang}i}&=\operatorname{tang}D\\[5pt]
\frac{\sin D\operatorname{tang}(\odot-\AscendingNode)\cos(\odot-\alpha)}{\sin(D+\odot-\alpha)\cos i}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\textit{Remark:} Since angles that differ by $180^{0}$ have the same tangent, a further
rule is needed for choosing the angles $A$, $B$, $C$, etc., and $\upsilon-\AscendingNode$
from their tangents. The angle $\upsilon-\AscendingNode$ must always be taken
between 0 and $180^{0}$ if $\varbeta$
\SourceLeaf{93}%
is positive (northern). If, however, the latitude is southern, $\upsilon-\AscendingNode$
must lie between $180^{0}$ and $360^{0}$ or, equivalently, between $-180^{0}$ and 0. If
$\varbeta=0$, the celestial body is at a node, and there will never be any doubt
whether it is $\AscendingNode$ or $\DescendingNode$\HistoricalNote{3}. In this respect
the auxiliary angles $A$, $B$, $C$, $D$, as well as the subsequent $E$, $F$, etc.,
can be chosen entirely at will, with due regard, of course, to the signs $\pm$.
In the following example I have always taken them between $-90^{0}$ and $+90^{0}$.
— I have marked logarithms whose corresponding quantities are negative by writing an n beside them.

\begin{center}II.\end{center}
\[
\begin{aligned}
5^{0}\quad\frac{\operatorname{tang}\varbeta}{\sin(\alpha-\AscendingNode)}&=\operatorname{tang}E\\[5pt]
\frac{\sin E\sin(\odot-\AscendingNode)}{\sin(i-E)\sin(\upsilon-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
6^{0}\quad\operatorname{tang}i\sin(\alpha-\AscendingNode)&=\operatorname{tang}F\\[5pt]
\frac{\cos F\sin(\odot-\AscendingNode)\sin\varbeta}{\sin(F-\varbeta)\sin(\upsilon-\AscendingNode)\cos i}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
7^{0}\quad\cos i\operatorname{tang}(\upsilon-\AscendingNode)&=\operatorname{tang}G\\[5pt]
\frac{\cos G\sin(\odot-\alpha)}{\sin(\alpha-\AscendingNode-G)\cos(\upsilon-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
8^{0}\quad\frac{\operatorname{tang}(\alpha-\AscendingNode)}{\cos i}&=\operatorname{tang}H\\[5pt]
\frac{\sin H\sin(\odot-\alpha)}{\sin(H-(\upsilon-\AscendingNode))\sin(\alpha-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
9^{0}\quad\frac{\operatorname{tang}\varbeta}{\sin i\cos(\alpha-\AscendingNode)}&=\operatorname{tang}I\\[5pt]
\frac{\sin I\cos(\odot-\AscendingNode)}{\sin(\upsilon-\AscendingNode-I)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
10^{0}\quad\sin i\cos(\alpha-\AscendingNode)\operatorname{tang}(\upsilon-\AscendingNode)&=\operatorname{tang}K\\[5pt]
\frac{\cos K\sin\varbeta\cos(\odot-\AscendingNode)}{\sin(K-\varbeta)\cos(\upsilon-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
11^{0}\quad\frac{\sin C\sin(\odot-\alpha)}{\cos(C+\odot-\alpha)\operatorname{tang}(\odot-\AscendingNode)\cos i}&=\operatorname{tang}L\\[5pt]
\frac{\sin L}{\sin(\upsilon-\AscendingNode-L)\cos(\odot-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
12^{0}\quad\frac{\sin D\cos(\odot-\AscendingNode)}{\cos(D+\odot-\AscendingNode)\cos i}&=\operatorname{tang}M\\[5pt]
\frac{\sin M}{\sin(\upsilon-\AscendingNode-M)\cos(\odot-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\begin{center}III.\end{center}
\[
13^{0}\quad\frac{r\sin(\upsilon-\AscendingNode)\sin i}{\sin\varbeta}=\Delta
\]
\[
\begin{aligned}
14^{0}\quad\frac{R\sin E\sin(\odot-\AscendingNode)\sin i}{\sin(i-E)\sin\varbeta}&\\[5pt]
&=\frac{R\cos E\sin(\odot-\AscendingNode)\sin i}{\sin(i-E)\sin(\alpha-\AscendingNode)\cos\varbeta}\\[5pt]
&=\Delta
\end{aligned}
\]
\[
\begin{aligned}
15^{0}\quad\frac{R\cos F\sin(\odot-\AscendingNode)\operatorname{tang}i}{\sin(F-\varbeta)}&\\[5pt]
&=\frac{R\sin F\sin(\odot-\AscendingNode)\sin(\alpha-\AscendingNode)}{\sin(F-\varbeta)}\\[5pt]
&=\Delta
\end{aligned}
\]
In this way still more expressions for $\Delta$ can be derived by combining
$13^{0}$ with all the formulas in II.

\SourceLeaf{94}%
\begin{center}\textit{Example.}\end{center}
\[
\par}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
\begin{center}$10^{0}$.\end{center}
\begin{center}Less accurate near the node.\end{center}
{\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent%
\par}

The rest of the calculation proceeds as in that case.

\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
\begin{center}$13^{0}$.\end{center}
\begin{center}\small
%
\end{center}
\par\medskip\noindent\rule{.3\textwidth}{.3pt}

\end{minipage}\par
%
%
\expandafter\def\csname HistoricalNoteText4\endcsname{In a letter to \textsc{Leibnitz}. Horrebowii Opera T. II p. 142.}
\expandafter\def\csname HistoricalNoteText5\endcsname{It is therefore equal to the sine of the Sun’s mean horizontal parallax if the mean
distance of the Earth from the Sun is taken as the unit.}
\clearpage\SourceLeaf{99}%
\pdfbookmark[1]{Remarks on simplifying the calculation of geocentric positions of the planets}{en-bemerkungen1804}
\begin{center}
{\small SOME REMARKS ON SIMPLIFYING THE CALCULATION
OF THE GEOCENTRIC POSITIONS OF THE PLANETS.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. May 1804.\par}
\medskip\hrule
\end{center}\medskip
Since the invention of pendulum clocks, all our observations of fixed stars,
planets, and comets have been referred directly to the equator rather than to the
ecliptic. Our latest and best star catalogues and charts likewise take right
ascension and declination as their basis instead of longitude and latitude. There is
therefore very often occasion to calculate the geocentric positions of planets and
comets relative to the equator from their heliocentric positions in their orbits.
There would be occasion to do so still more often if astronomers decided to use right
ascensions and declinations throughout the astronomical ephemerides, in place of
the planets’ relatively unhelpful longitudes and latitudes. Right ascensions and
declinations are far more useful in every practical respect. The excellent
\textsc{Römer} already recommended this a hundred years ago\HistoricalNote{4}, and it
becomes quite indispensable, in particular, for the two most recently discovered
planets, which are so difficult to observe and can be picked out from the faint
fixed stars around them only with the help of very detailed star charts. Wider
adoption of another proposal would give occasion for this calculation just as
often. When comparing the observed position
\SourceLeaf{100}%
of a planet or comet with its calculated position, take the observed right
ascension and declination directly as the basis instead of first deriving from
them, as is usually done, a so-called observed longitude and latitude. A
competent judge has already mentioned the advantages of this procedure in
vol. V of the Mon. Corr., p. 594.

From this point of view, the planet’s geocentric longitude and latitude are
merely intermediate quantities for finding its position relative to the equator.
It may therefore count in favour of the proposals above that one can dispense
with this intermediate calculation and even with reducing the heliocentric
position in the orbit to the heliocentric position relative to the ecliptic.
Very simple and flexible formulas, to be developed in this paper, give the
geocentric right ascension and declination directly from the position in the
orbit. Another advantage is the great ease with which this method can take
\textit{parallax} into account even when the planet is outside the meridian
of the place of observation. This is less often necessary, but when it is,
other methods make it far more troublesome.

Pass three mutually perpendicular planes through the centre of the Sun,
the first parallel to the Earth’s equator, the second through the equinoctial
points, and hence the third through the solstitial points. Let $Z$, $Y$, $X$
be the perpendicular distances of the centre of the Earth from these planes,
respectively, and $z$, $y$, $x$ the distances of a planet from those same planes.
Take the distances as positive on the side of the first plane toward the North
Pole, of the second toward the summer solstice, and of the third toward the
vernal equinox. Accordingly, $z-Z$, $y-Y$, $x-X$ will be the perpendicular
distances of the planet, taken in the same way, from three planes parallel to
those above and passing through the centre of the Earth. If, then, $\alpha$
denotes the geocentric right ascension of the planet, $\delta$ its declination,
and $\Delta$ its distance from the Earth, we have
\[
\begin{aligned}
x-X&=\Delta\cos\delta\cos\alpha\\
y-Y&=\Delta\cos\delta\sin\alpha\\
z-Z&=\Delta\sin\delta
\end{aligned}
\]
\SourceLeaf{101}%
Thus $\alpha$ is found from the formula $\operatorname{tang}\alpha=\frac{y-Y}{x-X}$.
The sign of the numerator, positive or negative, must determine whether
$\alpha$ is taken in the first two quadrants or the last two. Then we obtain
\[
\Delta\cos\delta=\frac{x-X}{\cos\alpha}=\frac{y-Y}{\sin\alpha},\quad
\text{and}\quad\operatorname{tang}\delta=\frac{z-Z}{\Delta\cos\delta}
\]

In this way we obtain the planet’s right ascension and declination as seen from the
centre of the Earth. To obtain them as they appear from a point on the Earth’s surface,
the only change needed in the formulas above is to use the distances of the place
of observation from the three fundamental planes in place of the coordinates
$X$, $Y$, $Z$ of the centre. Let the radius of the Earth be $=\rho$\HistoricalNote{5},
the elevation of the pole at the place of observation $=\varphi$, and the sidereal
time there at the instant of observation, expressed as an arc, or the right ascension
of the culminating point of the equator, $=\vartheta$. Then, as is easy to see,
those distances are
\[
\begin{gathered}
X+\rho\cos\varphi\cos\vartheta\\
Y+\rho\cos\varphi\sin\vartheta\\
Z+\rho\sin\varphi
\end{gathered}
\]
Here the Earth is treated as a sphere. If it were found necessary to take the
spheroidal shape of the Earth into account as well, as might happen with comets
that come very close to the Earth, one need only substitute for $\rho$ the distance
from the place of observation to the Earth’s centre, and for $\varphi$ its
so-called corrected elevation of the pole. These are determined by known rules.

We now see that all that remains is to find a convenient method of determining
the coordinates $X$, $Y$, $Z$, $x$, $y$, $z$. For this purpose, describe a sphere
of unspecified radius around the Sun. On this sphere let $P$ denote the north pole
of the ecliptic, $p$ the north pole of the plane of the planet’s orbit, $K$ the
position of the Earth, $k$ the heliocentric position of the planet, and finally
$\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ the poles of the three fundamental planes
on the sides where the distances $x$, $y$, $z$ are taken as positive.
\SourceLeaf{102}%
Thus $\mathfrak{z}$ denotes the north pole of the equator, $\mathfrak{x}$ the point
of the vernal equinox, and $\mathfrak{y}$ the point on the equator whose right
ascension is $90^{0}$. Anyone who needs a figure will find it easy to draw one from
this description. Now, if we put the distance of the Earth from the Sun $=R$,
we clearly have
\[
\begin{aligned}
X&=R\cos\mathfrak{x}K\\
Y&=R\cos\mathfrak{y}K\\
Z&=R\cos\mathfrak{z}K
\end{aligned}
\]
Thus, since in the spherical triangle $\mathfrak{x}PK$ the side $PK=90^{0}$,
and hence $\cos\mathfrak{x}K=\sin\mathfrak{x}P\cos\mathfrak{x}PK$, we have
\[
\begin{aligned}
X&=R\sin\mathfrak{x}P\cos\mathfrak{x}PK,\quad\text{and likewise}\\
Y&=R\sin\mathfrak{y}P\cos\mathfrak{y}PK\quad\text{and}\\
Z&=R\sin\mathfrak{z}P\cos\mathfrak{z}PK
\end{aligned}
\]

In just the same way, if we denote the planet’s distance from the Sun by $r$,
its coordinates will be
\[
\begin{aligned}
x&=r\sin\mathfrak{x}p\cos\mathfrak{x}pk\\
y&=r\sin\mathfrak{y}p\cos\mathfrak{y}pk\\
z&=r\sin\mathfrak{z}p\cos\mathfrak{z}pk
\end{aligned}
\]

We stipulate here once and for all that the spherical angle $\mathfrak{x}PK$
is to be understood in the sense in which the ray $PK$ comes after the ray
$P\mathfrak{x}$, \textit{following the order of the symbols}. Thus it is distinct from
$KP\mathfrak{x}$, and together the two angles make $360^{0}$. Every other
spherical angle is to be understood in the same way. This more precise
convention has the advantage that the basic formulas of spherical trigonometry
extend directly to triangles with angles greater than $180^{0}$. We thereby avoid
having to distinguish several separate cases. Throughout, angles whose
difference is $360^{0}$ or a multiple of it are regarded as equivalent.

We now turn first to the coordinates $X$, $Y$, $Z$. Put the obliquity of the
ecliptic $=\varepsilon$ and the heliocentric longitude of the Earth $=\lambda$
($=$ geocentric longitude of the Sun $+180^{0}$). In the formulas above we thus have
$\mathfrak{x}P=90^{0}$, $\mathfrak{y}P=90^{0}+\varepsilon$, $\mathfrak{z}P=\varepsilon$,
$\mathfrak{x}PK=\lambda$, $\mathfrak{y}PK=\mathfrak{z}PK=\lambda-90^{0}$, and hence
\SourceLeaf{103}%
\[
\begin{aligned}
X&=R\cos\lambda\\
Y&=R\sin\lambda\cos\varepsilon\\
Z&=R\sin\lambda\sin\varepsilon
\end{aligned}
\]

For the planet we put, for brevity, $\mathfrak{x}p=a$, $\mathfrak{y}p=b$,
$\mathfrak{z}p=c$, its distance along its orbit from the ascending node on the
ecliptic $=t$, and the angles $\mathfrak{x}pP$, $\mathfrak{y}pP$, $\mathfrak{z}pP$
respectively $=A$, $B$, $C$. It is easy to see that $Ppk=t-90^{0}$ (or, by the
remark above, $=t+270^{0}$), and so $\mathfrak{x}pk=A+t-90^{0}$,
$\mathfrak{y}pk=B+t-90^{0}$, $\mathfrak{z}pk=C+t-90^{0}$. We thus obtain
\[
\begin{aligned}
x&=r\sin a\sin(A+t)\\
y&=r\sin b\sin(B+t)\\
z&=r\sin c\sin(C+t)
\end{aligned}
\]

It remains to derive the quantities $a$, $A$, and so on, which depend only
on the orientation of the planet’s orbit and are independent of its position
in that orbit at any particular time. They are to be derived from the inclination
of the orbital plane and the longitude of the ascending node. We denote the
former by $i$, the latter by $\AscendingNode$. The triangle $\mathfrak{x}pP$
gives us the following three equations
\[
\begin{aligned}
\operatorname{cotang}\mathfrak{x}pP&=\frac{\sin pP\operatorname{cotang}\mathfrak{x}P-\cos pP\cos pP\mathfrak{x}}{\sin pP\mathfrak{x}}\\
\cos\mathfrak{x}p&=\cos pP\cos\mathfrak{x}P+\sin pP\sin\mathfrak{x}P\cos pP\mathfrak{x}\\
\sin\mathfrak{x}p&=\frac{\sin\mathfrak{x}P\sin pP\mathfrak{x}}{\sin\mathfrak{x}pP}
\end{aligned}
\]

Likewise, the triangles $\mathfrak{y}pP$, $\mathfrak{z}pP$ each give three
similar equations. There is no need to write them out here, since they are
obtained from the three above simply by replacing $\mathfrak{x}$ with
$\mathfrak{y}$ and $\mathfrak{z}$, respectively. Now we have
\[
pP=i,\quad pP\mathfrak{x}=90^{0}-\AscendingNode,\quad pP\mathfrak{y}=pP\mathfrak{z}=180^{0}-\AscendingNode
\]
With these and the other substitutions, our nine equations become
\[
\begin{aligned}
\operatorname{cotang}A&=-\cos i\operatorname{tang}\AscendingNode\\
\cos a&=\sin i\sin\AscendingNode\\
\sin a&=\frac{\cos\AscendingNode}{\sin A}
\end{aligned}
\]
\SourceLeaf{104}%
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{-\sin i\operatorname{tang}\varepsilon+\cos i\cos\AscendingNode}{\sin\AscendingNode}\\
\cos b&=-\cos i\sin\varepsilon-\sin i\cos\varepsilon\cos\AscendingNode\\
\sin b&=\frac{\cos\varepsilon\sin\AscendingNode}{\sin B}\\
\operatorname{cotang}C&=\frac{\sin i\operatorname{cotang}\varepsilon+\cos i\cos\AscendingNode}{\sin\AscendingNode}\\
\cos c&=\cos i\cos\varepsilon-\sin i\sin\varepsilon\cos\AscendingNode\\
\sin c&=\frac{\sin\varepsilon\sin\AscendingNode}{\sin C}
\end{aligned}
\]

To decide whether $A$, $B$ and $C$ are to be taken in the first two or the
last two quadrants, choose them so that the sines of $a$, $b$ and $c$ are
positive. Thus take $A$ in the first two quadrants if $\cos\AscendingNode$
is positive, and $B$ and $C$ in those same quadrants if $\sin\AscendingNode$
is positive. In the opposite cases take them in the last two quadrants.
Thus $B$ and $C$ lie in the first two or the last two quadrants according
as $\AscendingNode$ lies in the former or the latter.

The fourth, fifth, seventh and eighth of these equations can be put in
a more convenient form by introducing auxiliary angles. This can be done
in two ways.

\textit{First}, put $\frac{\operatorname{tang}i}{\cos\AscendingNode}=\operatorname{tang}E$
and $\operatorname{tang}i\cos\AscendingNode=\operatorname{tang}F$. This gives
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{\sin i\cos(E+\varepsilon)}{\sin\AscendingNode\cos\varepsilon\sin E}=\frac{\cos i\cos(E+\varepsilon)}{\operatorname{tang}\AscendingNode\cos\varepsilon\cos E}\\
\cos b&=-\frac{\cos i\sin(F+\varepsilon)}{\cos F}=-\frac{\sin i\cos\AscendingNode\sin(F+\varepsilon)}{\sin F}\\
\operatorname{cotang}C&=\frac{\sin i\sin(E+\varepsilon)}{\sin\AscendingNode\sin\varepsilon\sin E}=\frac{\cos i\sin(E+\varepsilon)}{\operatorname{tang}\AscendingNode\sin\varepsilon\cos E}\\
\cos c&=\frac{\cos i\cos(F+\varepsilon)}{\cos F}=\frac{\sin i\cos\AscendingNode\cos(F+\varepsilon)}{\sin F}
\end{aligned}
\]

\textit{Second}, put $\frac{\operatorname{tang}\varepsilon}{\cos\AscendingNode}=\operatorname{tang}G$
and $\operatorname{tang}\varepsilon\cos\AscendingNode=\operatorname{tang}H$. This gives
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{\cos(G+i)}{\operatorname{tang}\AscendingNode\cos G}=\frac{\operatorname{tang}\varepsilon\cos(G+i)}{\sin\AscendingNode\sin G}\\
\cos b&=-\frac{\sin\varepsilon\sin(G+i)}{\sin G}=-\frac{\cos\AscendingNode\cos\varepsilon\sin(G+i)}{\cos G}\\
\operatorname{cotang}C&=\frac{\sin(H+i)}{\sin\AscendingNode\operatorname{tang}\varepsilon\cos H}=\frac{\sin(H+i)}{\operatorname{tang}\AscendingNode\sin H}\\
\cos c&=\frac{\cos\varepsilon\cos(H+i)}{\cos H}=\frac{\sin\varepsilon\cos\AscendingNode\cos(H+i)}{\sin H}
\end{aligned}
\]

\SourceLeaf{105}%
It will probably be worth deriving a few more relations between the quantities
$A$, $a$, and so on. The spherical triangle $\mathfrak{x}p\mathfrak{y}$ gives
$\cos\mathfrak{x}\mathfrak{y}=\cos\mathfrak{x}p\cos\mathfrak{y}p+\sin\mathfrak{x}p\sin\mathfrak{y}p\cos\mathfrak{x}p\mathfrak{y}$.
But $\mathfrak{x}\mathfrak{y}=90^{0}$ and
$\mathfrak{x}p\mathfrak{y}=\mathfrak{x}pP-\mathfrak{y}pP=A-B$. Hence
\[
\cos(A-B)=-\operatorname{cotang}a\operatorname{cotang}b
\]
Likewise, the triangles $\mathfrak{y}p\mathfrak{z}$, $\mathfrak{z}p\mathfrak{x}$ give
\[
\begin{aligned}
\cos(B-C)&=-\operatorname{cotang}b\operatorname{cotang}c\\
\cos(C-A)&=-\operatorname{cotang}c\operatorname{cotang}a
\end{aligned}
\]

Furthermore, in the triangle $\mathfrak{x}p\mathfrak{y}$,
$\cos a=\cos p\mathfrak{y}\mathfrak{x}\sin b$, and in the triangle
$\mathfrak{y}p\mathfrak{z}$, $\sin\mathfrak{z}\mathfrak{y}p=\sin\mathfrak{y}p\mathfrak{z}\sin c$.
Now $\mathfrak{z}\mathfrak{y}p+p\mathfrak{y}\mathfrak{x}=\mathfrak{z}\mathfrak{y}\mathfrak{x}=90^{0}$,
so we have $\cos a=\sin b\sin c\sin\mathfrak{y}p\mathfrak{z}$ or, since
$\mathfrak{y}p\mathfrak{z}=B-C$,
\[
\sin(B-C)=\frac{\cos a}{\sin b\sin c}
\]
In much the same way we find
\[
\begin{aligned}
\sin(C-A)&=\frac{\cos b}{\sin c\sin a}\\
\sin(A-B)&=\frac{\cos c}{\sin a\sin b}
\end{aligned}
\]

Combining these equations with the preceding ones also gives
\[
\begin{aligned}
\operatorname{cotang}(A-B)&=-\frac{\cos a\cos b}{\cos c}=\operatorname{tang}(F+\varepsilon)\cos a\\
\operatorname{cotang}(B-C)&=-\frac{\cos b\cos c}{\cos a}\\
\operatorname{cotang}(C-A)&=-\frac{\cos c\cos a}{\cos b}=\operatorname{cotang}(F+\varepsilon)\cos a
\end{aligned}
\]
\[
\begin{aligned}
\cos a^2&=\operatorname{cotang}(A-B)\operatorname{cotang}(C-A)\\
\cos b^2&=\operatorname{cotang}(B-C)\operatorname{cotang}(A-B)\\
\cos c^2&=\operatorname{cotang}(C-A)\operatorname{cotang}(B-C)
\end{aligned}
\]
and in a similar way the squares of the sines and tangents of the sides
$a$, $b$, $c$ can be expressed in terms of the angles $A-B$, $B-C$, $C-A$.

\SourceLeaf{106}%
To illustrate the use of these formulas, we shall apply some of them to
Pallas, taking as our basis the latest [VII.] elements of this planet for
1803. We therefore set
\[
\begin{aligned}
i&=34^{0}\;38^{\prime}\;1^{\prime\prime}1\\
\AscendingNode&=172\;28\;13.7\\
\varepsilon&=23\;27\;55.8\quad\text{(mean obliquity according to \textsc{Maskelyne} for 1803).}
\end{aligned}
\]

With these elements the calculation is as follows. The n next to a
logarithm indicates that the corresponding quantity is negative.

\begin{center}
\begingroup
\fontsize{9.2}{12.4}\selectfont

\endgroup
\end{center}

If only the sines of $a$, $b$, $c$ are wanted, there is no need to compute
their cosines, so the auxiliary angle $F$ can be dispensed with as well.
If we want $a$, $b$, $c$ themselves too, the cosines, which will also be
used later, resolve the ambiguities left by the sines alone. When the sines
are closer to 1, the cosines also give a more precise determination and
at the same time a check on the calculation. For this last purpose it is
also useful that $\frac{\cos i}{\cos F}=\pm\sin a$. The upper sign applies
when $F$ and $A$ are both in the first two quadrants or both in the last
two. The lower sign applies when $F$ is taken in the other half of the
circle from $A$.
\SourceLeaf{108}%
(To see the reason for this, note that in the first case $F$ is equal to
the angle $P\mathfrak{x}p$, and in the second it differs from that angle by
$180^{0}$.)

The quantities $\varepsilon$, $\AscendingNode$, $i$ are subject to secular
changes. The same will therefore hold for the quantities $A$, $a$, $B$, $b$,
$C$, $c$ that depend on them. If the annual changes in the former are known,
the changes in $A$, $a$, and so on can be calculated from differential formulas
that are easy to derive and that we shall leave aside here. One can also
calculate the values of $A$, $a$, and so on afresh for a more distant epoch,
and deduce their annual changes from these values.

In addition, these quantities undergo periodic changes due to nutation, which
recur with each revolution of the Moon’s nodes. Since the planet’s geocentric
position is wanted relative to the true equator, one should in fact take the
true obliquity of the ecliptic for $\varepsilon$ instead of the mean obliquity,
and for $\AscendingNode$ the distance of the ascending node from the true
equinox instead of the mean equinox. The resulting periodic changes can be
calculated from the same differential formulas as the secular changes and
entered in a table whose argument is the longitude of the Moon’s node. If
many geocentric positions are needed for a period of moderate length and
there is no such table, it is most convenient to calculate the true values
of $A$, $a$, and so on for two epochs at the beginning and end of the period
directly from the true values of $\varepsilon$, $i$, $\AscendingNode$, and
then obtain the values at intervening times by simple interpolation. Over
one year these changes may safely be regarded as uniform.

One could also omit the periodic changes due to nutation altogether and use
the mean values of $A$, $a$, and so on. In that case, for the Earth one would
also have to use the mean obliquity of the ecliptic for $\varepsilon$ and omit
nutation from the longitude $\lambda$ to obtain the distance from the mean
equinox. This gives the planet’s geocentric right ascension and declination
relative to the \textit{mean} equator. Its position relative to the
\textit{true} equator can then be found in the same way as a fixed star’s
mean position is reduced to its apparent position by applying nutation.

\SourceLeaf{109}%
We have only a few remarks on perturbations to add. The perturbations in
latitude, which of course are all that concern us here, are so slight for
all the older planets that they can rightly be disregarded altogether.
They need to be included only for Ceres and Pallas, because of the large
inclination of their orbits to Jupiter’s orbit. There are two ways of doing
this. One can treat the elements that determine the orientation of the
orbit, its inclination and the longitude of its node, as variable and
correct their mean values by periodic equations. Or one can determine
directly how far the planet is forced out of the mean plane of its orbit by
external forces. In the first case one carries these changes over to the
quantities $A$, $a$, and so on, and thus adds other periodic equations
besides those due to nutation. Their arguments will agree with those of the
equations for the inclination and the longitude of the node. This procedure,
however, has not been customary so far. With the second method, by contrast,
the perturbation tables give the perturbation in heliocentric latitude,
which is in fact simply the heliocentric latitude of the planet above the
mean plane of its orbit. Let this be $=\beta$, taken as positive toward
the north pole and negative toward the south pole. In the spherical triangle
$\mathfrak{x}pk$, then, the side $pk$ is $=90^{0}$ in the earlier case and
$=90^{0}-\beta$ here. Hence
\[
x=r\cos\mathfrak{x}k=r(\sin\beta\cos a+\cos\beta\sin a\sin(t+A))
\]
and likewise
\[
\begin{aligned}
y&=r(\sin\beta\cos b+\cos\beta\sin b\sin(t+B))\\
z&=r(\sin\beta\cos c+\cos\beta\sin c\sin(t+C))
\end{aligned}
\]

Since $\beta$ here can amount to only a few minutes at most,
one may put $\cos\beta=1$ and $\sin\beta=\beta$.
Thus to allow for the perturbations, one need only take the values of $x$,
$y$, $z$ found without them and add the quantities $\beta r\cos a$,
$\beta r\cos b$, $\beta r\cos c$. Here $\beta$ must
be expressed in parts of the radius.

\medskip
[Handwritten remarks on p.\,100.]
\[
\sin a^2=-\frac{\cos(B-C)}{\sin(A-B)\sin(C-A)}
\]
\SourceLeaf{110}%
\[
\operatorname{tang}a^2=-\frac{\cos(B-C)}{\cos(A-B)\cos(C-A)}
\]
\[
\cos a^2+\cos b^2+\cos c^2=1
\]
\[
\begin{aligned}
-\frac{\cos a}{\cos b}&=\operatorname{tang}(B-C)\cos=\frac{\operatorname{cotang}(C-A)}{\cos c}\\
&=\operatorname{tang}\AscendingNode^{\prime}\ \text{in plano ipsius }Z
\end{aligned}
\]
\[
\begin{aligned}
\sin\AscendingNode^{\prime}&=\sin b\sin(B-C)=\frac{\cos a}{\sin c}\\
\cos\AscendingNode^{\prime}&=-\frac{\cos b}{\sin c}
\end{aligned}
\]

\begin{center}Differential changes:\end{center}
\[
2\mathrm{d}a=-\frac{\mathrm{d}A-\mathrm{d}B}{\sin(A-B)\operatorname{cotang}b}-\frac{\mathrm{d}C-\mathrm{d}A}{\sin(C-A)\operatorname{cotang}c}
\]

Conversely, from $a$, $b$, $c$, one can find $\AscendingNode$ and $i$
using the formulas
\[
\begin{aligned}
\cos a&=\sin i\sin\AscendingNode\\
-\cos b\cos\varepsilon-\cos c\sin\varepsilon&=\sin i\cos\AscendingNode\\
-\cos b\sin\varepsilon+\cos c\cos\varepsilon&=\cos i
\end{aligned}
\]
\[
\begin{aligned}
\sin a&=k\\
\cos b&=k\cos\theta\\
\cos c&=k\sin\theta
\end{aligned}
\]
\[
\begin{aligned}
\cos a&=\sin i\sin\AscendingNode\\
-k\cos(\theta-\varepsilon)&=\sin i\cos\AscendingNode\\
k\sin(\theta-\varepsilon)&=\cos i
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
%
%
\clearpage\SourceLeaf{111}%
\pdfbookmark[1]{On the Limits of the Geocentric Positions of the Planets}{en-grenzen1804}
\begin{center}
{\small ON THE LIMITS OF THE GEOCENTRIC POSITIONS OF THE PLANETS.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. August 1804.\par}
\medskip\hrule
\end{center}\medskip
Seen from the Sun, the motion of every planet always appears to follow
one and the same great circle in the sky of the fixed stars, provided
the small perturbations caused by other celestial bodies are disregarded.
It would appear the same from the Earth if the plane of its orbit
coincided with the ecliptic. But if these two planes are inclined to
each other, all the possible geocentric positions of the planet no
longer lie along a line on the celestial sphere, extending in one
dimension as in the former case. Instead they fill an area, a
\textit{zone}, which divides all the rest of the sky, where the planet
can never be seen from the Earth, into two parts, and which may therefore
be called the planet’s \textit{zodiac}. Thus each planet in fact has its
own zodiac, whose boundaries (\textit{limits}) can be determined with
complete precision, provided its orbit and the Earth’s orbit are treated
as conic sections with unchanging elements. The exact determination of
these boundaries is in itself an interesting analytical problem. Its
application, especially to the two new planets, whose zodiacs cover a
considerable area, is also of some practical importance. It is well known
that finding and observing these remarkable celestial bodies requires
very precise and detailed star charts, and that even the best we have
\SourceLeaf{112}%
at present are still far from sufficient for the purpose. Thus, unless
one wishes to draw up detailed charts each year of the regions these
planets pass through, one must consider making a dedicated atlas covering
the whole area in which they can appear. The exact determination of its
boundaries is all the more desirable, since in an undertaking already
of considerable scope one would gladly save any work unnecessary for
the purpose. The news will surely be very welcome to all friends of
astronomy that the skilful Lilienthal astronomer \textsc{Harding}, to
whom we already owe several excellent detailed charts, has begun to
undertake this larger work. It will stand out both for its wealth of
detail and for its exceptionally careful critical scrutiny, based
throughout on firsthand observation.

Through the centre of the Sun we pass three mutually perpendicular
planes, otherwise chosen arbitrarily. We call the perpendicular
distances of the planet under observation from them $x$, $y$, $z$, and
the distances of the Earth $x^{\prime}$, $y^{\prime}$, $z^{\prime}$. We then put
\[
\begin{aligned}
x^{\prime}-x&=\Delta\cos\alpha\cos\varbeta\\
y^{\prime}-y&=\Delta\sin\alpha\cos\varbeta\\
z^{\prime}-z&=\Delta\sin\varbeta
\end{aligned}
\]
so that $\Delta$ is the distance of the planet from the Earth,
$\varbeta$ the inclination of the straight line drawn from the
planet to the Earth to a plane through the Earth parallel to the plane
of the $z$ coordinates, and $\alpha$ the angle between the projection
of that line onto this plane and a plane through the Earth parallel to
the plane of the $y$ coordinates. On the celestial sphere, then, $\alpha$
and $\varbeta$ determine the geocentric position of the planet
relative to the great circles formed by the planes of the $z$, $y$, $x$
coordinates (or, more precisely, by planes drawn through the Earth
parallel to them), just as longitude and latitude determine position
relative to the ecliptic and the equinoctial and solstitial colures.

The nature of the planet’s orbit gives two equations between $x$, $y$,
$z$. We can therefore regard these three variables as functions of
\textit{one} variable, which we denote by $t$ and otherwise leave
unspecified. Likewise let $x^{\prime}$, $y^{\prime}$, $z^{\prime}$ be functions of the variable
\SourceLeaf{113}%
$t^{\prime}$. Thus $\alpha$ and $\varbeta$ are functions of both $t$, $t^{\prime}$.
We may specify them by the differential equations
\[
\mathrm{d}\alpha=p\mathrm{d}t+p^{\prime}\mathrm{d}t^{\prime},\qquad \mathrm{d}\varbeta=q\mathrm{d}t+q^{\prime}\mathrm{d}t^{\prime}
\]

On this assumption, it is clear that if we let $t$, $t^{\prime}$ vary together
in such a way that $\mathrm{d}t:\mathrm{d}t^{\prime}=-p^{\prime}:p$, then $\alpha$ stays
unchanged while $\varbeta$ increases or decreases until it has
reached a greatest or least value. This clearly happens when
$pq^{\prime}-qp^{\prime}=0$. Now the combination of \textit{all} values of $t$ and $t^{\prime}$
gives all possible geocentric positions of the planet. Of all the
combinations giving the same $\alpha$, the one for which $\varbeta$
is greatest or least must occur if the geocentric position is to fall
on the limits of the planet’s zodiac. It follows that these limits are
determined by the condition $pq^{\prime}-qp^{\prime}=0$.

Differentiating the equations above gives
\[
\begin{aligned}
\mathrm{d}x^{\prime}-\mathrm{d}x&=\cos\alpha\cos\varbeta\,\mathrm{d}\Delta-\Delta\sin\alpha\cos\varbeta\,\mathrm{d}\alpha-\Delta\cos\alpha\sin\varbeta\,\mathrm{d}\varbeta\\
\mathrm{d}y^{\prime}-\mathrm{d}y&=\sin\alpha\cos\varbeta\,\mathrm{d}\Delta+\Delta\cos\alpha\cos\varbeta\,\mathrm{d}\alpha-\Delta\sin\alpha\sin\varbeta\,\mathrm{d}\varbeta\\
\mathrm{d}z^{\prime}-\mathrm{d}z&=\sin\varbeta\,\mathrm{d}\Delta+\Delta\cos\varbeta\,\mathrm{d}\varbeta
\end{aligned}
\]

Combining this with those equations, we readily obtain
\[
\begin{gathered}
-\sin\alpha(\mathrm{d}x^{\prime}-\mathrm{d}x)+\cos\alpha(\mathrm{d}y^{\prime}-\mathrm{d}y)=\Delta\cos\varbeta\,\mathrm{d}\alpha\\
\begin{aligned}
-\cos\alpha\sin\varbeta(\mathrm{d}x^{\prime}-\mathrm{d}x)-\sin\alpha\sin\varbeta(\mathrm{d}y^{\prime}-\mathrm{d}y)&\\
{}+\cos\varbeta(\mathrm{d}z^{\prime}-\mathrm{d}z)&=\Delta\mathrm{d}\varbeta
\end{aligned}
\end{gathered}
\]

The partial differentials thus give
\[
\begin{aligned}
\Delta\cos\varbeta\,p\mathrm{d}t&=\sin\alpha\,\mathrm{d}x-\cos\alpha\,\mathrm{d}y\\
\Delta\cos\varbeta\,p^{\prime}\mathrm{d}t^{\prime}&=-\sin\alpha\,\mathrm{d}x^{\prime}+\cos\alpha\,\mathrm{d}y^{\prime}\\
\Delta q\mathrm{d}t&=\cos\alpha\sin\varbeta\,\mathrm{d}x+\sin\alpha\sin\varbeta\,\mathrm{d}y-\cos\varbeta\,\mathrm{d}z\\
\Delta q^{\prime}\mathrm{d}t^{\prime}&=-\cos\alpha\sin\varbeta\,\mathrm{d}x^{\prime}-\sin\alpha\sin\varbeta\,\mathrm{d}y^{\prime}+\cos\varbeta\,\mathrm{d}z^{\prime}
\end{aligned}
\]

Substituting these values of $p$, $p^{\prime}$, $q$, $q^{\prime}$ into the condition
$pq^{\prime}=p^{\prime}q$ and carrying out the requisite reductions gives
\[
\begin{aligned}
\cos\alpha\cos\varbeta(\mathrm{d}y^{\prime}\mathrm{d}z-\mathrm{d}y\,\mathrm{d}z^{\prime})&+\sin\alpha\cos\varbeta(\mathrm{d}z^{\prime}\mathrm{d}x-\mathrm{d}z\,\mathrm{d}x^{\prime})\\
&+\sin\varbeta(\mathrm{d}x^{\prime}\mathrm{d}y-\mathrm{d}x\,\mathrm{d}y^{\prime})=0
\end{aligned}
\]
\SourceLeaf{114}%
or, on multiplying by $\Delta$,
\[
\begin{aligned}
(x^{\prime}-x)(\mathrm{d}y^{\prime}\mathrm{d}z-\mathrm{d}y\,\mathrm{d}z^{\prime})&+(y^{\prime}-y)(\mathrm{d}z^{\prime}\mathrm{d}x-\mathrm{d}z\,\mathrm{d}x^{\prime})\\
&+(z^{\prime}-z)(\mathrm{d}x^{\prime}\mathrm{d}y-\mathrm{d}x\,\mathrm{d}y^{\prime})=0
\end{aligned}
\]
This equation is better expressed in the following form.
\[
\left.\begin{aligned}
\mathrm{d}x(y^{\prime}\mathrm{d}z^{\prime}-z^{\prime}\mathrm{d}y^{\prime})&+\mathrm{d}x^{\prime}(y\,\mathrm{d}z-z\,\mathrm{d}y)\\
{}+\mathrm{d}y(z^{\prime}\mathrm{d}x^{\prime}-x^{\prime}\mathrm{d}z^{\prime})&+\mathrm{d}y^{\prime}(z\,\mathrm{d}x-x\,\mathrm{d}z)\\
{}+\mathrm{d}z(x^{\prime}\mathrm{d}y^{\prime}-y^{\prime}\mathrm{d}x^{\prime})&+\mathrm{d}z^{\prime}(x\,\mathrm{d}y-y\,\mathrm{d}x)
\end{aligned}\right\}=0
\]

This equation gives in general the relation between the positions of the
Earth and the planet for which the planet’s geocentric position falls on
the limits. One need only substitute for $x$, $y$, $z$ their values in
terms of $t$, and for $x^{\prime}$, $y^{\prime}$, $z^{\prime}$ their values in terms of $t^{\prime}$, as
determined by the orbits, to obtain a finite equation between $t$ and $t^{\prime}$.
It seemed worth deriving this equation by a general analysis. It is, however,
easy to show that it is also the condition \textit{that the tangents at the
positions of the Earth and the planet lie in one plane}, and to derive
this very condition from the requirements of our problem. For brevity’s
sake, however, we shall dwell on this no longer here.

For the quantities $t$, $t^{\prime}$ that we have so far left unspecified, it
is most convenient to take the heliocentric angular distances of the
planet and the Earth in their orbits from the common line of nodes
(specifically, from the ascending node of the planet’s orbit on the
Earth’s orbit). If we now denote the distances of the planet and the
Earth from the Sun by $r$, $r^{\prime}$, their coordinates can be expressed
as follows:
\[
\begin{aligned}
x&=r\sin a\sin(t+A)\\
y&=r\sin b\sin(t+B)\\
z&=r\sin c\sin(t+C)\\
x^{\prime}&=r^{\prime}\sin a^{\prime}\sin(t^{\prime}+A^{\prime})\\
y^{\prime}&=r^{\prime}\sin b^{\prime}\sin(t^{\prime}+B^{\prime})\\
z^{\prime}&=r^{\prime}\sin c^{\prime}\sin(t^{\prime}+C^{\prime})
\end{aligned}
\]

This, and the meaning of the constants $a$, $A$, and so on, are
readily understood by generalizing the investigation presented in the
May 1804 \textit{Mon. Corr.} [p.\,98 of this volume]. Now let $k$, $k^{\prime}$
\SourceLeaf{115}%
be the semi-parameters of the conic sections described by the planet
and the Earth, $e$, $e^{\prime}$ their eccentricities, and $g$, $g^{\prime}$ the angular
distances of their aphelia from the line of nodes. Then
\[
r=\frac{k}{1-e\cos(t-g)},\qquad r^{\prime}=\frac{k^{\prime}}{1-e^{\prime}\cos(t^{\prime}-g^{\prime})}
\]

Carrying out the calculation then gives
\[
\mathrm{d}x=\frac{k\sin a\,\mathrm{d}t}{(1-e\cos(t-g))^2}\times(\cos(t+A)-e\cos(g+A))
\]

The values of $\mathrm{d}y$, $\mathrm{d}z$ have a similar form. To
obtain them one need only replace $a$, $A$ by $b$, $B$ or by $c$, $C$.
The values of $\mathrm{d}x^{\prime}$, $\mathrm{d}y^{\prime}$, $\mathrm{d}z^{\prime}$ are obtained
from those of $\mathrm{d}x$, $\mathrm{d}y$, $\mathrm{d}z$ by replacing the
quantities referring to the planet with their counterparts for the Earth.

It is more convenient to work out $y\,\mathrm{d}z-z\,\mathrm{d}y$
from the values of $y$, $z$ before substituting the value of $r$.
One thus obtains
\[
y\,\mathrm{d}z-z\,\mathrm{d}y=rr\sin b\sin c\sin(B-C)\mathrm{d}t=rr\cos a\,\mathrm{d}t
\]
(see the cited paper [p.\,100 of this volume]), and likewise
\[
\begin{aligned}
z\,\mathrm{d}x-x\,\mathrm{d}z&=rr\cos b\,\mathrm{d}t\\
x\,\mathrm{d}y-y\,\mathrm{d}x&=rr\cos c\,\mathrm{d}t
\end{aligned}
\]

Very similar values are obtained for the three corresponding
expressions for the Earth.

Substituting all these values and carrying out the requisite
reductions gives the following form of the condition above:
\[
\begin{aligned}
&k^{\prime}\cos a^{\prime}\sin a\,(\cos(t+A)-e\cos(g+A))\\
&{}+k^{\prime}\cos b^{\prime}\sin b\,(\cos(t+B)-e\cos(g+B))\\
&{}+k^{\prime}\cos c^{\prime}\sin c\,(\cos(t+C)-e\cos(g+C))\\
&{}+k\cos a\sin a^{\prime}\,(\cos(t^{\prime}+A^{\prime})-e^{\prime}\cos(g^{\prime}+A^{\prime}))\\
&{}+k\cos b\sin b^{\prime}\,(\cos(t^{\prime}+B^{\prime})-e^{\prime}\cos(g^{\prime}+B^{\prime}))\\
&{}+k\cos c\sin c^{\prime}\,(\cos(t^{\prime}+C^{\prime})-e^{\prime}\cos(g^{\prime}+C^{\prime}))=0
\end{aligned}
\]

By suitable reductions, if we denote the inclination of the planet’s
orbit to the Earth’s by $i$, the first three terms of this equation
can be reduced to $k^{\prime}\sin i\,(\cos t-e\cos g)$ and the last three to
$-k\sin i\,(\cos t^{\prime}-e^{\prime}\cos g^{\prime})$.
\SourceLeaf{116}%
These reductions are in themselves easy, though somewhat lengthy. We
can all the more readily spare ourselves the trouble of developing
them here, since we can reach the same result much more conveniently
by choosing suitably the three fundamental planes to which the
coordinates refer, which we have so far left unspecified. We take
the ecliptic for the plane of the $z$ coordinates and choose the
planes of the $x$, $y$ coordinates so that the pole of the first
lies at the ascending node of the planet’s orbit, and that of the
second lies $90^{0}$ farther forward in the ecliptic. We take the
coordinates $x$, $y$, $z$ as positive on the side of \textit{these}
poles and on the north side of the ecliptic. It is easy to see that
the following relations hold under these assumptions:
\[
\begin{array}{llll}
a=90^{0},&b=90^{0}+i,&c=i,&C=0\\
a^{\prime}=90^{0},&b^{\prime}=90^{0}.&c^{\prime}=0,&B^{\prime}=0
\end{array}
\]
The equation above therefore becomes
\[
k^{\prime}\sin i\,(\cos t-e\cos g)-k\sin i\,(\cos t^{\prime}-e^{\prime}\cos g^{\prime})=0
\]
or
\[
k^{\prime}(\cos t-e\cos g)=k(\cos t^{\prime}-e^{\prime}\cos g^{\prime})
\]

It is easy to show from the theory of conic sections that
$\frac{k}{\cos t-e\cos g}$ and $\frac{k^{\prime}}{\cos t^{\prime}-e^{\prime}\cos g^{\prime}}$ express the
distances from the Sun to the points where the tangents at the
positions of the planet and the Earth meet the line of nodes of
the two orbits. The equation just obtained thus says that the two
tangents meet the line of nodes at one and the same point, in
agreement with the condition mentioned above that they lie in one
and the same plane.

There are three cases to distinguish in the position of the planet’s
orbit relative to the Earth’s. Either the planet’s orbit encloses the
Earth’s, or the Earth’s encloses the planet’s, or the two enclose one
another like links of a chain. The first case occurs when the planet
is farther from the Sun than the Earth on both sides along the line
of nodes. The second occurs when the Earth is farther from the Sun
than the planet on both sides. The third occurs when the planet is
farther from the Sun on one side and the Earth on the other. None of
the planets known so far is situated relative to the Earth or to
another planet in the way the third case requires.
\SourceLeaf{117}%
Comets of this kind, however, are plentiful. The analytical condition
for the first case is that $k-k^{\prime}$ be positive and, irrespective of
sign, greater than $k^{\prime}e\cos g-ke^{\prime}\cos g^{\prime}$. In the second case $k^{\prime}-k$
must have these properties. In the third case $k-k^{\prime}$ or $k^{\prime}-k$ must,
irrespective of sign, be less than $k^{\prime}e\cos g-ke^{\prime}\cos g^{\prime}$.

In the first of these three cases, the equation above gives, for any
value of $t$ from $0^{0}$ to $360^{0}$, two values of $t^{\prime}$. In the
second case each value of $t^{\prime}$ gives two of $t$. One value of $t^{\prime}$
(in the first case, or of $t$ in the second) will always lie between
$0$ and $180$, the other between $180$ and $360^{0}$, or rather within
still narrower limits that are easy to determine more precisely.
In the first case, then, two heliocentric positions of the Earth
correspond to every heliocentric position of the planet. The converse
fails, since the Earth can see the planet at its limits only in two
separate parts of the Earth’s orbit, one below or south of the plane
of the planet’s orbit, the other above or north of it. The planet
appears at its northern limit only when $t^{\prime}$ takes one of its possible
values between $0$ and $180$, and at its southern limit when it takes
one between $180$ and $360^{0}$. Likewise, in the second case, two
heliocentric positions of the planet correspond to every heliocentric
position of the Earth. The converse fails here too, since the planet
can appear to the Earth at its limits only in two separate parts of
its orbit, one north of the ecliptic and the other south of it. It
appears at the northern limit for values between $0$ and $180$, and
at the southern limit for values between $180$ and $360^{0}$.

In the third case, however, both $t$ and $t^{\prime}$ can take values only
within certain limits. In other words, the Earth and the planet
must each be in a particular part of its orbit if the condition
above is to hold.

It follows that the geocentric positions of the planet arising from
all combinations of heliocentric positions of the planet and the
Earth that satisfy the equation above form, in the first and second
cases, two separate curves on the celestial sphere, each returning
into itself. Between them lies the great circle representing the
plane of the planet’s orbit in the first case, and the ecliptic in the
second case.
\SourceLeaf{118}%
In the third case, however, those geocentric positions form only
\textit{one} curve returning into itself, as a closer look at the
case readily shows.

According to the foregoing investigations, the planet’s zodiac can
have no boundaries other than these curves. It therefore seems natural
to conclude that in the first two cases the planet’s zodiac is the
zone between the two curves, and in the third case one of the two
regions into which the curve divides the entire surface of the sphere.
Yet this conclusion would sometimes fail in the first two cases
and would always fail in the third. Here, as in many other uses of
analysis where a similar precaution is sometimes overlooked, we
must remember that our reasoning rests entirely on the assumption that
the planet’s zodiac really is bounded and that the planet cannot
appear from the Earth at every point in the sky. In the third case,
however, that assumption fails, as can already be shown on grounds
of \textit{geometry of position}. The curve we found can therefore
provide no boundary for the planet’s zodiac in this case, since its
zodiac occupies the \textit{whole} sky. In the first and second cases,
there will indeed always be places in the sky on at least one side
of the zone we found where the planet can never appear, so one of the
curves is certainly a boundary. Yet it can happen that such excluded
places occur on \textit{only} one side. The other curve then gives
no boundary. The region of the sky it cuts off from the zone belongs
to the zodiac in its entirety, just as the zone itself does. This
is hardly the place to pursue the investigation in full and to
explain what those curves actually mean in cases where they give
no boundaries. We can all the more readily content ourselves here
with drawing the attention of those interested in analysis to these
seemingly paradoxical phenomena, since it is easy to show that none
of the planets known so far, which are our immediate concern here,
ever appears from the Earth at either pole of the ecliptic. The
exceptions mentioned therefore cannot occur for these planets.
Their zodiacs must therefore be genuine \textit{zones}, and the two
curves found must be their boundaries.

We shall now apply our results to \textit{Pallas} and \textit{Ceres},
partly for further illustration and partly for practical use.
\SourceLeaf{119}%
We shall mark out the limits of their zodiacs so that they can be
entered on star charts. The perturbations will indeed require some
extension of these limits, and the changes the elements will undergo
in the future will call for some alterations. In practice, however,
these changes will be insignificant. If after some years observations
make them perceptible, they will be particularly interesting for that
very reason, since they will then show conspicuously how the elliptic
elements used here gradually cease to suffice.

For \textit{Pallas} we take the following values from the latest
elements for the beginning of 1803 (\textit{Mon. Corr.}, March 1804).
\[
\begin{array}{rl@{\qquad}rl}
e&=0.2457396&\varphi&=14^{0}\;13^{\prime}\;31^{\prime\prime}966\\
k&=2.602122&&\\
g&=128^{0}\;49^{\prime}\;20^{\prime\prime}7&&\\
\AscendingNode&=172\;28\;13.7&i&=34\;38\;1.1
\end{array}
\]

For the Earth, on the other hand,
\[
\begin{array}{rl@{\qquad}rl}
e^{\prime}&=0.016792&\varphi&=0^{0}\;57^{\prime}\;43^{\prime\prime}802\\
k^{\prime}&=0.999718&&\\
g^{\prime}&=107^{0}\;5^{\prime}\;39^{\prime\prime}&&\\
\mathrm{Aph.}&=279\;33\;52.7&&
\end{array}
\]

Substituting these values gives the following form of our equation above.
\[
\cos t^{\prime}=0.384193\cos t+0.0542514
\]

It follows that the two extreme values of $\cos t^{\prime}$ are $+0.438444$
and $-0.329942$. Thus all possible values of $t^{\prime}$ lie either between
$63^{0}\;59^{\prime}\;43^{\prime\prime}$ and $109^{0}\;15^{\prime}\;55^{\prime\prime}$ or between $250^{0}\;44^{\prime}\;5^{\prime\prime}$
and $296^{0}\;0^{\prime}\;17^{\prime\prime}$. Hence \textit{Pallas} can appear to the Earth
at its limits only when the Earth’s heliocentric longitude is
between $236^{0}\;28^{\prime}$ and $281^{0}\;44^{\prime}$ or between $63^{0}\;12^{\prime}$ and
$180^{0}\;29^{\prime}$, that is, roughly from 18\,May to 4\,July and from
26\,November to 9\,January. In the first part of its orbit the Earth
is south of the plane of Pallas’s orbit, and in the other it is
north of it. Thus \textit{Pallas} will appear to the Earth at the
northern limit of its zodiac in the first part and at the southern
limit in the other. It is also easy to show that \textit{Pallas}
\SourceLeaf{120}%
must touch the northern limit once and the southern limit once each
year at the specified times. --- To obtain enough points from both
limits, we shall take for $t$ in succession all values from $0$ to
$360^{0}$, from one multiple of $10$ degrees to the next in steps of
$10$ degrees. By combining each with the two corresponding values of $t^{\prime}$ determined from the formula above, we shall obtain
the corresponding geocentric positions directly in right ascension
and declination. For this purpose we can use the method explained
in the paper mentioned above and the constants already calculated
there. The following table gives the results of these calculations.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}

\endgroup
\end{center}
\SourceLeaf{121}%
For greater convenience, suitable interpolation methods were used
to insert between these $72$ points the following $144$ points. The
right ascensions increase in steps of $5$ degrees, from one multiple
of $5$ degrees to the next.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}

For \textit{Ceres}, according to the latest elements for 1803, we have
\[
\begin{aligned}
e&=0.0788941.\\
k&=2.750681\\
g&=245^{0}\;34^{\prime}\;56^{\prime\prime}
\end{aligned}
\]
\SourceLeaf{122}
For the Earth, $e^{\prime}$ and $k^{\prime}$ are as above, and $g^{\prime}=198^{0}\;35^{\prime}\;31^{\prime\prime}$.
This gives the following condition.
\[
\cos t^{\prime}=.\,0.363444\cos t-0.004063
\]

The values of $t^{\prime}$ therefore range from $68^{0}\;56^{\prime}\;16^{\prime\prime}$ to
$111^{0}\;33^{\prime}\;43^{\prime\prime}$ and from $248^{0}\;26^{\prime}\;17^{\prime\prime}$ to $291^{0}\;3^{\prime}\;44^{\prime\prime}$.
The Earth’s heliocentric longitude thus ranges from $149^{0}\;55^{\prime}$
to $192^{0}\;32^{\prime}$ and from $329^{0}\;25^{\prime}$ to $12^{0}\;2^{\prime}$. The Earth can
therefore see \textit{Ceres} at its northern limits only roughly
from 19\,February to 3\,April, and at its southern limits from
23\,August to 6\,October. This formula was used, just as before
for \textit{Pallas}, to calculate 36 points on each limit of the
zodiac of \textit{Ceres} in right ascension and declination. In
connection with the paper already mentioned several times, the
following values were used for the constants $a$, $A$, and so on.
\[
\begin{array}{rcrrr}
a&=&79^{0}&30^{\prime}&5^{\prime\prime}\\
b&=&114&42&11\\
c&=&27&7&24\\
A&=&170&49&4\\
B&=&85&42&29\\
C&=&59&36&33
\end{array}
\]
Thus, if $v$ denotes the true anomaly of \textit{Ceres}, the three
coordinates are given by the following formulas.
\[
\begin{aligned}
x&=\frac{\alpha\sin(v+56^{0}\;24^{\prime}\;0^{\prime\prime})}{1-e\cos v}\\[8pt]
y&=\frac{\varbeta\sin(v+331^{0}\;17^{\prime}\;25^{\prime\prime})}{1-e\cos v}\\[8pt]
z&=\frac{\gamma\sin(v+305^{0}\;11^{\prime}\;29^{\prime\prime})}{1-e\cos v}
\end{aligned}
\]
where
\[
\begin{aligned}
\log\alpha&=\log k\sin a=0.432108\\
\log\varbeta&=\log k\sin b=0.397758\\
\log\gamma&=\log k\sin c=0.098319
\end{aligned}
\]
\SourceLeaf{123}

In place of these $72$ points, we content ourselves here with giving
in the following table only the $144$ points inserted between them
in much the same way as for \textit{Pallas}.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}

\endgroup
\end{center}
%
%
\clearpage\SourceLeaf{124}%
\pdfbookmark[1]{The Zodiac of Juno}{en-zodiacus1805}
\begin{center}
{\small THE ZODIAC OF JUNO.\par}
\medskip
{\small (A supplement to the paper in the August 1804 issue of \textit{M. C.} [p.\,106 of this volume])\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. March 1805.\par}
\medskip\hrule
\end{center}\medskip
Although Juno has been observed for only a short time, the elements of
its orbit already seem accurate enough to mark out the limits of the
zone in which the planet can appear to us, for the atlas one may hope
to see from the planet’s distinguished discoverer. At the request of my friend
\textsc{Harding}, I was all the more glad to undertake this work
because small, faint Juno, in positions less favourable than those
it occupied this year, will be the hardest of the three new planets
to observe and will therefore have the greatest need for detailed
star charts.

According to my latest observations, my fourth set of elements for
Juno still seems to agree so well with its motion that I would be
unable to make a reliable further improvement to the orbit at this
point. I have therefore used these elements as the basis of my
calculations and taken the following values in the notation of the
paper mentioned above.
\[
\begin{aligned}
e&=0.25684\\
k&=2.49630\\
g&=62^{0}\;19^{\prime}\;35^{\prime\prime}\\
e^{\prime}&=0.01679\\
k^{\prime}&=0.999718\\
g^{\prime}&=108^{0}\;30^{\prime}\;1^{\prime\prime}
\end{aligned}
\]
\SourceLeaf{125}%
From this I found the following equation for the condition.
\[
\cos t^{\prime}=0.400477\cos t-0.053103
\]

The values of $\cos t^{\prime}$ therefore lie between $+0.347374$ and
$-0.453580$. The values of $t^{\prime}$ consequently lie between
$69^{0}\;40^{\prime}\;23^{\prime\prime}$ and $116^{0}\;58^{\prime}\;25^{\prime\prime}$ on the one hand, and between
$234^{0}\;5^{\prime}\;47^{\prime\prime}$ and $281^{0}\;23^{\prime}\;49^{\prime\prime}$ on the other. The heliocentric
positions of the Earth from which Juno can appear at its limits thus
lie between longitudes $240^{0}\;45^{\prime}$ and $288^{0}\;3^{\prime}$, and between
$54^{0}\;6^{\prime}$ and $101^{0}\;24^{\prime}$. The former occur roughly from 22\,May to
10\,July, when Juno must appear once at its northern limit. The
latter occur from 16\,November to 2\,January, when it reaches its
southern limit once.

On this basis, just as for Ceres and Pallas, $36$ points were
determined on the northern limit and the same number on the southern
limit. The following formulas and constants are used to calculate
the right ascensions and declinations directly.
\[
\begin{array}{rcrrr}
a&=&87^{0}&59^{\prime}&22^{\prime\prime}\\
b&=&100&32&38\\
c&=&10&44&17\\
A&=&261&18&7\\
B&=&171&40&35\\
C&=&160&38&2
\end{array}
\]
\[
v=\text{true anomaly of Juno}
\]
\[
\begin{aligned}
x&=\frac{\alpha\sin(v+323^{0}\;37^{\prime}\;41^{\prime\prime})}{1-e\cos v}\\[8pt]
y&=\frac{\varbeta\sin(v+234^{0}\;0^{\prime}\;9^{\prime\prime})}{1-e\cos v}\\[8pt]
z&=\frac{\gamma\sin(v+222^{0}\;57^{\prime}\;37^{\prime\prime})}{1-e\cos v}
\end{aligned}
\]
\[
\begin{aligned}
\alpha&=k\sin a; &\log\alpha&=0.397030\\
\varbeta&=k\sin b; &\log\varbeta&=0.389902\\
\gamma&=k\sin c; &\log\gamma&=9.667556
\end{aligned}
\]

Between these $72$ points, $144$ others were inserted. Their
right ascensions increase from one multiple of $5$ degrees to the
next, in steps of $5$ degrees. They are shown in the following table.
\SourceLeaf{126}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}

\endgroup
\end{center}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{127}\null\par
\clearpage
%
%
\begingroup
\clearpage\SourceLeaf{128}%
\pdfbookmark[0]{General Tables for Aberration and Nutation}{en-aberration1808}\hypertarget{en-aberration1808}{}\zlabel{en-aberration1808}
\thispagestyle{empty}
\begin{center}
\vspace*{1.4in}
{\Large GENERAL TABLES\par}
\vspace{.5in}
{\large FOR\par}
\vspace{.5in}
{\Large ABERRATION AND NUTATION.\par}
\vfill
\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. April 1808.\par}
\medskip\hrule
\end{center}
\clearpage
\SourceLeaf{129}%
\fancyhead[L]{\small GENERAL TABLES FOR ABERRATION AND NUTATION}
\begin{center}
\textit{First Table for Aberration.}\par\medskip
Argument, longitude of the Sun $=\odot$\par\medskip
\begingroup\small\setlength{\tabcolsep}{5pt}

\endgroup
\end{center}
\clearpage\SourceLeaf{130}
\begin{center}
\textit{Second Table for Aberration.}\par\medskip
Arguments, sum and difference of the Sun’s longitude\par
and the star’s declination.\par\medskip
\begingroup\small\setlength{\tabcolsep}{8pt}
%
\endgroup
\end{center}
\clearpage\SourceLeaf{131}
\begin{center}
\textit{General Table for Nutation.}\par\medskip
Argument, longitude of the ascending node of the Moon’s orbit $=\AscendingNode$.\par\medskip
\begingroup\small\setlength{\tabcolsep}{2.4pt}
%
\endgroup
\end{center}
\clearpage\SourceLeaf{132}
\begin{center}\textit{Use of the Tables.}\end{center}
The \textit{aberration in right ascension} is found from the formula
\[
-a\sec\delta\cos(\odot+A-\alpha)
\]
where $\alpha$ denotes the star’s right ascension and $\delta$ its declination.
The values of $a$ and $A$ are taken from the first table with the argument $\odot$.

The \textit{aberration in declination} consists of three parts. The first is given
by the formula
\[
-a\sin\delta\sin(\odot+A-\alpha)
\]
The second and third parts are taken from the second table with the arguments
$\odot+\delta$ and $\odot-\delta$. A southern declination is treated as negative.
Positive aberration therefore reduces its absolute magnitude.

The \textit{nutation in right ascension} is determined from the formula
\[
-b\operatorname{tang}\delta\cos(\AscendingNode+B-\alpha)+c
\]
where $b$, $B$, $c$ are taken from the table with the argument $\AscendingNode$.

The \textit{nutation in declination is} $=-b\sin(\AscendingNode+B-\alpha)$

\textit{Example.} Calculation of the apparent place of $\alpha$ Cygni for 17\,December
1807. Mean place $\alpha=308^{0}\;43^{\prime}\;15^{\prime\prime}75$, $\delta=+44^{0}\;35^{\prime}\;58^{\prime\prime}5$

\begin{center}
\textit{Aberration.}\par\medskip
$\odot=8^{\mathrm z}\;25^{0}\;9^{\prime},\qquad A=+24^{\prime},\qquad \odot+A-\alpha=316^{0}\;50^{\prime}$
\par\medskip
\begin{minipage}[t]{.48\textwidth}\centering\footnotesize

\end{minipage}
\end{center}

\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{134}%
\pdfbookmark[1]{On a Problem of Spherical Astronomy}{en-sphaerisch1808}
\fancyhead[L]{\small ON A PROBLEM OF SPHERICAL ASTRONOMY}
\begin{center}
{\small ON A PROBLEM OF SPHERICAL ASTRONOMY.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. October 1808.\par}
\medskip\hrule
\end{center}\medskip
The daily motion of celestial bodies gives rise to a great variety of problems concerning the relations among hour angles, altitudes, azimuths, the positions of celestial bodies, and the elevation of the pole. \textsc{Maupertuis} and other astronomers have studied several of these problems, which vary greatly in practical usefulness and in some cases have very little. Such problems have been recommended especially to seafarers and travelers, and also to observers equipped with only a few, less refined instruments, to help with the two most essential observations, determining the time and the position. Astronomers who have the finest clocks, transit instruments, mural quadrants, full circles, and zenith sectors at their disposal need no provision of this kind. At any hour they can determine the time with the greatest precision and ease, and for them the question of which methods are best suited to establishing the geographical position of their observing site is already settled. Naturally, determining the positions of the stars and the Sun also remains the province of these astronomers alone. An observer with poorer instruments will always take those positions from them when needed and will have no wish to derive them from his own less exact observations. So, for example, the problem of determining from three observed stellar altitudes
\SourceLeaf{135}%
the elevation of the pole, the declination of the star, and the time of its culmination all at once has no practical value at all, except in the one hardly conceivable case in which there would be an opportunity to observe only a single star whose position had yet to be well determined. That procedure could give passable results only if the observations were very widely spaced in time and both the clock’s rate during them and the measured altitudes themselves were very accurate. Even then, one can always derive the elevation of the pole and the time \textit{much} more precisely from two of those observations by treating the star’s declination as given.

One of the most useful problems of all for seafarers and traveling observers is to determine the clock offset and the elevation of the pole from two observed altitudes of two stars and the corresponding clock readings. The stars’ right ascensions and declinations are treated as given, and the clock either keeps sidereal time or is assumed to have a known rate during the observations. The stars and the altitudes are entirely at one’s choice, subject only to the condition that the vertical circles in which the altitudes are measured form an angle at the zenith that is neither too acute nor too close to $180^{0}$. In this way the two altitudes can easily be measured within a few minutes. This is undoubtedly of the greatest importance both for the seafarer, whose position at sea is always changing rapidly, and for the observer traveling on land, whose time is limited, who may have favorable weather for only a few minutes, or who cannot rely on the rate of his clock for long. The direct solution, which readily suggests itself, rests on calculating three spherical triangles and is admittedly somewhat lengthy. The indirect method can be made very convenient and flexible. I reserve the subject for another occasion.

When observing stellar altitudes with a reflecting instrument and an artificial horizon, one finds it somewhat difficult at first to bring both images into the field of view. One soon acquires the knack, especially by keeping to the brighter stars. A very rough preliminary calculation of the altitude helps, if the elevation of the pole and the clock offset are already known approximately. If one can observe from a stand,
\SourceLeaf{136}%
it is much more convenient, and one can see the contact of the images much more precisely and closer to the center of the field of view than when observing with the instrument held in the hand. With diligent practice one can nevertheless get quite far at this too.

One inconvenience of the method just described is that the fine graduations of the sextant cannot be read as well by artificial light at night as they can by day. A more important point, which has come to attention only recently, is that many reflecting sextants, even among those made by the finest makers, have graduations that fall somewhat short of the perfection we have hitherto been accustomed to assume as a matter of course. I myself own a 10-inch reflecting sextant by \textsc{Troughton}, No.\,420. It is excellent in other respects, yet it quite decidedly reads angles from $100$ to $120^{0}$ too small by $50$ to $60$ or $70^{\prime\prime}$. All the other tests and adjustments have been carried out on it with the greatest care, so I can attribute this only to an error in the graduations. Such errors are of no importance when determining latitude and time at sea and of little importance on land at sites whose positions were previously quite unknown. In cases where greater precision is desired, however, one cannot take the perfection of the graduations on trust. One must first try to ascertain their errors as accurately as possible, or give up making fully reliable determinations by methods that require precisely measured altitudes.

For these reasons, many observers should welcome a method by which they can determine the elevation of the pole and the clock offset very precisely in a short time, however poorly graduated the instrument may be, or even if it has no graduations at all. In this way they can also determine any graduation errors in the instrument itself. The accuracy of the results thus depends solely on how carefully one observes the contact of the images, since the positions of the stars used may be regarded as entirely free from error in the present state of our star catalogs. The method consists in waiting for the times when three stars of one’s choice reach the same altitude in vertical circles that do not form too acute an angle at the zenith. The altitude itself can be chosen at will and need not
\SourceLeaf{137}%
be known. The following will be the most convenient way to derive the elevation of the pole and the clock offset from these observations. I use the following symbols.
\begin{description}
\item[$\alpha,\alpha^{\prime},\alpha^{\prime\prime}$] the right ascensions of the three stars,
\item[$\delta,\delta^{\prime},\delta^{\prime\prime}$] their declinations, with southern declinations taken as negative,
\item[$\theta,\theta^{\prime},\theta^{\prime\prime}$] the three clock readings when these stars reach altitude $h$,
\item[$k$] the amount by which the clock is ahead of sidereal time, which I assume to be the same for all three observations. If the clock did not keep sidereal time, one could take $k$ to be its advance at any chosen instant. In that case $\theta,\theta^{\prime},\theta^{\prime\prime}$ would mean the times the clock would have shown had it kept exact sidereal time between that instant and the observations. One might, for instance, take $k$ to be its advance at the first observation and increase or decrease the other two times by the appropriate amounts if the clock were running slower or faster than sidereal time.
\item[$\varphi$] the elevation of the pole at the site.
\end{description}
The three hour angles are evidently $\theta-k-\alpha$, $\theta^{\prime}-k-\alpha^{\prime}$, $\theta^{\prime\prime}-k-\alpha^{\prime\prime}$, converted from time to arc. Thus, if one sets
\[
\begin{aligned}
\theta-\alpha&=t\\
\theta^{\prime}-\alpha^{\prime}&=t^{\prime}\\
\theta^{\prime\prime}-\alpha^{\prime\prime}&=t^{\prime\prime}
\end{aligned}
\]
one obtains the following three equations.
\[
\begin{aligned}
\mathrm{I.}\qquad&\sin h=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos(t-k)\\
\mathrm{II.}\qquad&\sin h=\sin\varphi\sin\delta^{\prime}+\cos\varphi\cos\delta^{\prime}\cos(t^{\prime}-k)\\
\mathrm{III.}\qquad&\sin h=\sin\varphi\sin\delta^{\prime\prime}+\cos\varphi\cos\delta^{\prime\prime}\cos(t^{\prime\prime}-k)
\end{aligned}
\]

Subtracting I from II and making a simple transformation gives
\[
\begin{aligned}
&2\sin\varphi\sin\tfrac12(\delta^{\prime}-\delta)\cos\tfrac12(\delta^{\prime}+\delta)\\
&\quad=2\cos\varphi\cos[\tfrac12(t+t^{\prime})-k]\cos\tfrac12(t^{\prime}-t)\sin\tfrac12(\delta^{\prime}-\delta)\sin\tfrac12(\delta^{\prime}+\delta)\\
&\qquad+2\cos\varphi\sin[\tfrac12(t+t^{\prime})-k]\sin\tfrac12(t^{\prime}-t)\cos\tfrac12(\delta^{\prime}-\delta)\cos\tfrac12(\delta^{\prime}+\delta)
\end{aligned}
\]
or
\[
\begin{aligned}
\operatorname{tang}\varphi&=\cos[\tfrac12(t+t^{\prime})-k]\cos\tfrac12(t^{\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime}+\delta)\\
&\quad+\sin[\tfrac12(t+t^{\prime})-k]\sin\tfrac12(t^{\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime}-\delta)
\end{aligned}
\]
\SourceLeaf{138}%
If one determines $A^{\prime}$ and $B^{\prime}$ so that
\[
\begin{aligned}
A^{\prime}\sin B^{\prime}&=\sin\tfrac12(t^{\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime}-\delta)\\
A^{\prime}\cos B^{\prime}&=\cos\tfrac12(t^{\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime}+\delta)
\end{aligned}
\]
and also sets
\[
\tfrac12(t+t^{\prime})-B^{\prime}=C^{\prime}
\]
the preceding equation takes the form
\[
\mathrm{IV.}\qquad\operatorname{tang}\varphi=A^{\prime}\cos(C^{\prime}-k)
\]

In exactly the same way, or simply by exchanging the quantities relating to the second observation with those relating to the third, one sees that if $A^{\prime\prime}$ and $B^{\prime\prime}$ are determined so that
\[
\begin{aligned}
A^{\prime\prime}\sin B^{\prime\prime}&=\sin\tfrac12(t^{\prime\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime\prime}-\delta)\\
A^{\prime\prime}\cos B^{\prime\prime}&=\cos\tfrac12(t^{\prime\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime\prime}+\delta)
\end{aligned}
\]
and if one also sets
\[
\tfrac12(t+t^{\prime\prime})-B^{\prime\prime}=C^{\prime\prime}
\]
the following equation results
\[
\mathrm{V.}\qquad\operatorname{tang}\varphi=A^{\prime\prime}\cos(C^{\prime\prime}-k)
\]

It is now easy to derive $k$ and $\varphi$ by combining IV and V. The equations give
\[
A^{\prime}\cos(C^{\prime}-k)=A^{\prime\prime}\cos(C^{\prime\prime}-k)
\]
hence
\[
\begin{aligned}
&(A^{\prime\prime}-A^{\prime})\cos[\tfrac12(C^{\prime}+C^{\prime\prime})-k]\cos\tfrac12(C^{\prime\prime}-C^{\prime})\\
&=(A^{\prime}+A^{\prime\prime})\sin[\tfrac12(C^{\prime}+C^{\prime\prime})-k]\sin\tfrac12(C^{\prime\prime}-C^{\prime})
\end{aligned}
\]
Thus, if one sets
\[
\frac{A^{\prime}}{A^{\prime\prime}}=\operatorname{tang}\zeta
\]
which gives
\[
\frac{A^{\prime\prime}-A^{\prime}}{A^{\prime\prime}+A^{\prime}}=\operatorname{tang}(45^{0}-\zeta)
\]
\SourceLeaf{139}%
and determines $\psi$ from the equation
\[
\operatorname{tang}(45^{0}-\zeta)\operatorname{cotang}\tfrac12(C^{\prime\prime}-C^{\prime})=\operatorname{tang}\psi
\]
one obtains
\[
k=\tfrac12(C^{\prime}+C^{\prime\prime})-\psi
\]
and then $\varphi$ from either equation IV or equation V. From the resulting elevation of the pole and the hour angles $t-k$, $t^{\prime}-k$, $t^{\prime\prime}-k$, one can then, if desired, derive the altitude $h$ by formulas I, II, III or by other known methods. Its value must be the same from all three observations.

The following remarks should be added to this solution.

1) From the two equations $A\sin B=M$, $A\cos B=N$, one determines $A$ and $B$ using the formulas
\[
\begin{gathered}
\operatorname{tang}B=\frac{M}{N}\\
A=\frac{M}{\sin B}\quad\text{or}\quad A=\frac{N}{\cos B}
\end{gathered}
\]
The first expression for $A$ is preferred when $M$ is greater than $N$, and the other in the opposite case. When determining the angle $B$ from its tangent, one is free to choose between the first and third quadrants if the tangent is positive, or between the second and fourth if it is negative. One chooses the quadrant in which the sine has the sign of $M$ and the cosine the sign of $N$, which makes $A$ positive.

2) The similar ambiguity in determining $\psi$ from the tangent must be resolved in such a way that $\operatorname{tang}\varphi$ is positive. One therefore takes $\psi$ between $-90^{0}$ and $+90^{0}$, assuming, of course, that the observations were made in the northern hemisphere. In the southern hemisphere it would be the other way around.

For every method proposed for use by practical astronomers, it is an indispensable duty to assess the effect of unavoidable observational errors on the results. That is how one can tell whether the method can be used reliably at all, and under what circumstances. Neglect of this duty accounts for the many half-baked ideas whose uselessness practical astronomers complain about. A simple investigation, omitted here for brevity,
\SourceLeaf{140}%
shows the following. Let $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ be the azimuths corresponding to the three observations, reckoned from the south point in the direction of the daily motion. An error of $\Delta$ seconds of time in the first contact then entails an error of
\[
\frac{\Delta\sin\lambda\sin\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}\quad\text{seconds of time}
\]
in the determination of the time and of
\[
\frac{15\Delta\sin\lambda\cos\varphi\cos\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}\quad\text{seconds of arc}
\]
in the elevation of the pole. Indeed, if the contact was observed too early, $k$ must be decreased and $\varphi$ increased by these amounts. The expressions for the effect of errors in the second and third observations are quite similar and are obtained simply by exchanging $\lambda$ with $\lambda^{\prime}$ or $\lambda^{\prime\prime}$. Since the altitude of the first star decreases in $\Delta$ seconds of time by $15\Delta\sin\lambda\cos\varphi$ seconds of arc, the effect of the observational errors can be expressed even more simply. Suppose that at the instant when the first star’s altitude was found to agree with the setting of the instrument, it was in fact still or already $D$ seconds of arc higher. The value obtained for $k$, in seconds of arc, is then too large by
\[
\frac{D\sin\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\cos\varphi\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}
\]
and that for $\varphi$ too small by
\[
\frac{D\cos\tfrac12(\lambda^{\prime\prime}+\lambda)}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}
\]

It follows that one need only make sure that none of the sines of $\tfrac12(\lambda^{\prime}-\lambda)$, $\tfrac12(\lambda^{\prime\prime}-\lambda)$, $\tfrac12(\lambda^{\prime\prime}-\lambda^{\prime})$ becomes too small. This is done by choosing only stars that reach altitude $h$ at fairly different azimuths. Second, it is clear that stars whose altitudes change slowly are just as useful as those that rise or fall rapidly. With the former there is no need to pinpoint the instant when they reach the required altitude. All that matters is that at the instant taken for it, they are in fact at no appreciable distance from that altitude. One can therefore choose stars near culmination or the Pole Star without hesitation. Such stars are especially suitable,
\SourceLeaf{141}%
because there is no hurry in meeting the requirement just mentioned. At least one of the three stars will in any case always change its altitude more quickly if the condition of differing azimuths is satisfied.

It is good to prepare before making the observation. At any hour one will easily find some recognizable stars that reach the same altitude in quick succession. A globe or a stereographic projection of the celestial sphere is all one needs to do this easily. The observation will go all the better if one knows beforehand, to within a couple of minutes, the intervals at which the three observations follow one another. One would have to have observed poorly if this failed to give the clock offset to within a couple of seconds at least. By combining several stars and repeating the observation on several evenings, when the same altitudes can be measured again, one will be able to achieve a very high degree of accuracy with this method. There are also several ways to shorten the calculation, particularly when the same stars have often been observed at the same or nearly the same altitude. I do not go into these here.

To illustrate this method further, I give the full calculation for an actual application. On 27 August of this year I used a mercury horizon and set my sextant to twice the altitude, $105^{0}\ 18^{\prime}\ 55^{\prime\prime}$. Holding the sextant in my hand, I observed the stars $\alpha$ Andromedae, $\alpha$ Ursae Minoris, and $\alpha$ Lyrae, using the \textsc{Shelton} pendulum clock, which ran at the exact sidereal rate. The readings were as follows.
\begin{center}

\end{center}
The apparent positions of the stars on those days were as follows.
\begin{center}
\small
%
\end{center}
From these we obtain the following.
\SourceLeaf{142}%
\begin{center}\small
%
\end{minipage}
\end{center}
We therefore have
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
%
\end{minipage}
\end{center}
From which we obtain
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
%
\end{center}
The clock was therefore ahead of sidereal time by $10^{\mathrm m}\,56^{\mathrm s}08$.
\SourceLeaf{143}%
This agrees within a couple of tenths with the value derived from stellar transits observed with the mural quadrant.

To determine the elevation of the pole, we have
\begin{center}\small
%
\end{center}

Using these results to calculate the true altitudes of the stars gives the same value from all three to within a hundredth of a second.
\[
h=52^{0}\ 37^{\prime}\ 21^{\prime\prime}3
\]
Refraction, corrected for the barometer and thermometer readings, is $42^{\prime\prime}7$, so the apparent altitude is $52^{0}\ 38^{\prime}\ 4^{\prime\prime}$. The sextant’s collimation error is $-3^{\prime}\ 30^{\prime\prime}$, so the measured angle is $105^{0}\ 15^{\prime}\ 25^{\prime\prime}$. Since the true angle is $105^{0}\ 16^{\prime}\ 8^{\prime\prime}$, the measured angle is too small by $43^{\prime\prime}$.

On 25 August the sextant was set to an angle $5^{\prime\prime}$ larger, namely $105^{0}\ 19^{\prime}\ 0^{\prime\prime}$. The same three stars were observed at the clock readings below.
\begin{center}
\begin{tabular}{lrrr}
$\alpha$ Andromedae $\ .\ .\ .\ .$&$21^{\mathrm u}$&$33^{\mathrm m}$&$29^{\mathrm s}$\\
$\alpha$ Ursae Minoris $\ .\ .\ .\ .$&$21$&$47$&$38$\\
$\alpha$ Lyrae $\ .\ .\ .\ .\ .\ .$&$22$&$5$&$22$
\end{tabular}
\end{center}
This gives the following results.
\begin{center}
\begin{tabular}{lr}
Clock advance over sidereal time&$10^{\mathrm m}\,57^{\mathrm s}9$\\
$\varphi=$&$51^{0}\ 31^{\prime}\ 56^{\prime\prime}7$\\
$h=$&$52\quad37\quad29.15$
\end{tabular}
\end{center}
Twice the apparent altitude is $105^{0}\ 16^{\prime}\ 25^{\prime\prime}5$. The sextant gives $105^{0}\ 15^{\prime}\ 30^{\prime\prime}$, so its error is $-54^{\prime\prime}5$.

On average, then, the sextant error at the angle $105^{0}$ is $-48^{\prime\prime}7$, and the elevation of the pole is $51^{0}\ 31^{\prime}\ 54^{\prime\prime}1$. Some observations by Professor \textsc{Harding}
\SourceLeaf{144}%
of the same stars, but at a somewhat greater altitude, and an earlier observation of my own with $\alpha$ Andromedae, $\alpha$ Aquilae, and $\alpha$ Lyrae, give the same result for the elevation of the pole within a couple of seconds.

To see the effect of the observational errors more clearly, I used the numbers of the example worked out here to calculate the azimuths corresponding to the three stars. I obtained the values below.
\begin{center}
\begin{tabular}{lcl}
$\alpha$ Andromedae & $.\ .\ .\ .$ & $293^{0}\ 45^{\prime}\ 15^{\prime\prime}$\\
$\alpha$ Ursae Minoris & $.\ .\ .\ .$ & $182\quad9\quad9$\\
$\alpha$ Lyrae & $.\ .\ .\ .\ .\ .$ & $90\quad17\quad52$
\end{tabular}
\end{center}
From this I find, using the formulas above, that if the three contacts were observed $\Delta,\Delta^{\prime},\Delta^{\prime\prime}$ seconds of time too early, the computed advance of the clock is too small by
\[
+0.391\Delta+0.0066\Delta^{\prime}+0.603\Delta^{\prime\prime}
\]
seconds of time, and the computed elevation of the pole is too small by
\[
+3.808\Delta-0.2884\Delta^{\prime}-3.519\Delta^{\prime\prime}
\]
seconds of arc.

Thus if the observation of $\alpha$ Ursae Minoris is off by $20^{\prime\prime}$, and that of each of the other two stars by $1^{\prime\prime}$, the error in the time determination can be at most $1^{\mathrm{s}}1$, and that in the elevation of the pole at most $13^{\prime\prime}$, provided the positions of the stars themselves are exactly reliable. The other formulas given above serve to determine the possible errors in the final results from errors in the altitudes instead of errors in the times. Let us suppose that at the three instants of observation the altitudes of the stars were $D,D^{\prime},D^{\prime\prime}$ seconds of arc greater than required by the setting of the sextant. This gives an error of
\[
+0.0430D+0.0177D^{\prime}-0.0607D^{\prime\prime}
\]
seconds of time in the advance of the clock, and of
\[
+0.446D-0{,}823D^{\prime}+0.377D^{\prime\prime}
\]
seconds of arc in the elevation of the pole. Both values come out too large by these respective amounts. The latter formulas also serve to estimate the effect of any remaining uncertainty in the positions of the stars.
\SourceLeaf{145}%
One need only take $D,D^{\prime},D^{\prime\prime}$ to be the errors in these positions in the directions of the three vertical circles, in seconds of arc along a great circle, to apply the formulas at once. For $D,D^{\prime},D^{\prime\prime}$ are the differences between the altitudes corresponding to the sextant setting and the altitudes of the points on the celestial sphere with the right ascensions and declinations used in the calculation. It obviously makes no difference whether they arise from observational errors when the stars coincide exactly with these points, or from small differences between the stars and those points when the observations are perfectly accurate. Finally, I note that the sum of the coefficients is always $=0$ in each of the two formulas for the error in the elevation of the pole, as well as in the second formula for the error in the determination of the time. In the first formula for the error in the determination of the time it is $=1$. With a little thought one will easily see why.

\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{146}%
\pdfbookmark[1]{Gauss to von Lindenau}{en-lindenau1808nov}
\fancyhead[L]{\small GAUSS TO VON LINDENAU}
\begin{center}
{\small GAUSS TO VON LINDENAU.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. January 1809.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, 30 November 1808.\end{flushright}
My warmest thanks for the observations of Ceres and Juno that you were so kind as to send me. I am also grateful for the comet observations from Marseille, although some \emph{very} large errors seem to have been made in them, so it will be hard to draw any conclusions from them. Today I would like to send you a few more remarks on the problem I discussed in the paper you included in the October issue of the \emph{Monatl. Corresp.} For \emph{traveling} observers, the problem I would especially recommend is different from \emph{this} one. I mentioned it at the beginning of that paper and discussed it in a programme printed here recently, a copy of which I am pleased to enclose. The problem treated in the \emph{Monatl. Corresp.} will be particularly useful to observers who want to determine the position of their observing site as precisely as possible with an instrument that is less than perfect, and at the same time determine the errors of the instrument. In that case it is quite easy to find plenty of suitable stars for any hour if one has calculated a table of altitudes in advance for the most readily recognizable stars. The table may be useful in other ways too and can very conveniently be put on a chart. There is no need to restrict oneself to stars of the first magnitude.
\SourceLeaf{147}%
You can see from my example that stars of the second magnitude can also be used. With some practice, if there is no moonlight, one can even observe stars of the third and fourth magnitudes readily enough, although of course more care is then needed to avoid \emph{mistaking one star for another}. As for my solution itself, it is the one I hit on at once on my own when I looked for a method as convenient as possible to use in practice. It did not occur to me to look elsewhere for solutions to a problem that, as far as I knew, no one had tackled before. Only after I had sent off my paper did I notice that another problem, though very different in purpose, is essentially identical as far as the solution goes. It is the problem of finding the orientation of the Sun’s equator and at the same time the declination of a sunspot from three \emph{heliocentric} positions of the spot. The latter quantity corresponds to the altitude $h$ in our problem. Many geometers, as is well known, have tackled this problem, but none has given so elegant a solution as \textsc{Cagnoli}. \textsc{La Lande} gives it in his \textit{Astronomie}. For elegance I prefer this solution to my own, although I believe the solution itself can be derived from the three fundamental equations more elegantly than \textsc{Cagnoli} derived it. For ease of practical use, too, all the other solutions that \textsc{La Lande} gives fall well short of \textsc{Cagnoli}’s. Mine would be a little more convenient if one wanted only $\varphi$ and $k$, while \textsc{Cagnoli}’s would be a little shorter if one wanted $h$ as well. In the first case I need 18 logarithms and \textsc{Cagnoli} 21. In the second I need 24 and \textsc{Cagnoli} again only 21. It is worth noting, though, that in \textsc{Cagnoli}’s solution all 21 refer to almost as many angles, namely 19 \emph{different} angles. In my solution, by contrast, for many angles one looks up the sine and cosine, or other trigonometric functions, together. (Thus one looks at 14 different places in the tables if only $\varphi$ and $k$ are wanted and at 18 if $h$ is wanted as well.) That certainly makes a difference, especially when using \textsc{Taylor}’s excellent tables, with which almost the whole job comes down to looking things up. The formulas for our problem according to \textsc{Cagnoli}’s solution were as follows.

Compute the three auxiliary angles $A,A^{\prime},A^{\prime\prime}$ from the equations
\SourceLeaf{148}%
\[
\begin{aligned}
\operatorname{tang}A&=\frac{\sin\frac12(\delta^{\prime\prime}-\delta^{\prime})}{\cos\frac12(\delta^{\prime\prime}+\delta^{\prime})}\operatorname{cotang}\tfrac12(t^{\prime\prime}-t^{\prime})\\
\operatorname{tang}A^{\prime}&=\frac{\sin\frac12(\delta-\delta^{\prime\prime})}{\cos\frac12(\delta+\delta^{\prime\prime})}\operatorname{cotang}\tfrac12(t-t^{\prime\prime})\\
\operatorname{tang}A^{\prime\prime}&=\frac{\sin\frac12(\delta^{\prime}-\delta)}{\cos\frac12(\delta^{\prime}+\delta)}\operatorname{cotang}\tfrac12(t^{\prime}-t)
\end{aligned}
\]
then set
\[
\operatorname{tang}B=\frac{\sin\frac12(\delta^{\prime}-\delta)}{\cos\frac12(\delta^{\prime}+\delta)}\operatorname{cotang}(A-A^{\prime})
\]
which gives
\[
k=\tfrac12(t^{\prime}+t)-B
\]
Next set $A^{\prime}+A^{\prime\prime}-A=C$ and take
\[
\begin{aligned}
\operatorname{tang}D&=\frac{\cos\frac12(t-k+C)}{\cos\frac12(t-k-C)}\operatorname{tang}(45^{0}+\tfrac12\delta)\\
\operatorname{tang}E&=\frac{\sin\frac12(t-k-C)}{\sin\frac12(t-k+C)}\operatorname{cotg}(45^{0}+\tfrac12\delta)
\end{aligned}
\]
\expandafter\def\csname HistoricalNoteText6\endcsname{[Handwritten remark:]
\[
\begin{aligned}
\frac{\cos\varphi}{\cos h}\sin(t-k)&=\sin(A^{\prime}+A^{\prime\prime}-A)\\
\frac{\cos\varphi}{\cos h}\sin(t^{\prime}-k)&=\sin(A^{\prime\prime}+A-A^{\prime})\\
\frac{\cos\varphi}{\cos h}\sin(t^{\prime\prime}-k)&=\sin(A+A^{\prime}-A^{\prime\prime})
\end{aligned}
\]}
which gives\HistoricalNote{6}
\[
\varphi=D+E,\qquad h=D-E
\]

One inconvenience of this method is that it is hard to give a definite rule in advance for which semicircle to take the angles $A,A^{\prime},A^{\prime\prime},B,D,E$ in, if one calculates from the analytical formulas alone without a diagram and uses only the clock readings from the observations, so that one does not know in advance on which sides of the meridian the three stars were observed. As is well known, the tangents alone leave the choice undecided. It can be shown, however, that the choice can be made arbitrarily at first. In some cases one will then have to make the following changes.

1) Replace $k$ by $k+180^{0}$ or, which amounts to the same thing here, $k-180^{0}$, if the values obtained for $\varphi$ and $h$ give $\cos\varphi$ and $\sin h$ opposite signs.
\SourceLeaf{149}%

2) If the values found for $h$ and $\varphi$ are outside the limits $0$ and $90^{0}$, use their differences from the nearest multiple of $180^{0}$.

3) Take the elevation of the pole as north or south according as $\sin\varphi$ and $\sin h$ have the same or opposite signs.

For instance, if the formulas above gave $\varphi=231^{0}$, $h=-127^{0}$, the actual elevation of the pole would be $51^{0}$ and the actual altitude $53^{0}$. The value of $k$ would stay as it was. If instead one found $\varphi=231^{0}$, $h=+127^{0}$, one would have to increase or decrease $k$ by $180^{0}$. This point is of course mentioned solely for analytical completeness. If $k$ needs to be changed by $180^{0}$, it will already be clear, since the clock offset is never uncertain by as much as 12 hours.

For comparison I also enclose the numerical calculation for the same example using the formulas above.

\clearpage\begin{center}\emph{Calculation of the Example by Cagnoli’s Method.}\end{center}
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{151}%
\pdfbookmark[1]{Gauss to von Lindenau}{en-lindenau1808aug}
\fancyhead[L]{\small GAUSS TO VON LINDENAU}
\begin{center}
{\small GAUSS TO VON LINDENAU.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. September 1808.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, 30 August 1808.\end{flushright}
\begin{center}\small
—\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —
\end{center}
I have the honour of sending you a paper for the \emph{Mon. Corresp.} [p.\ 141 of this volume] on a problem whose practical application deserves to be strongly recommended. It seems to me that this method of determining the elevation of the pole allows very high precision in practice and gives the most reliable results when there is no opportunity to observe with repeating circles. At least it avoids all the circumstances that can sometimes make the results of the usual method using solar altitudes doubtful. These are the reading of the instrument, errors of the sextant, dark glasses, the glass roof, and refraction. Admittedly, each combination of three stars always gives only one result. But however many observations one makes of the meridian altitudes of the Sun, the errors due to the circumstances I have mentioned, apart from the first, always remain in full force. And there is nothing to prevent one from repeating the same observations on several nights or even making several combinations in a single night, provided the combinations are chosen so that the three observations follow one another at intervals that are not too long. Last night I observed the three stars listed in the example in the paper once again at
\SourceLeaf{152}%
\expandafter\def\csname HistoricalNoteText7\endcsname{Error of the sextant at $105^{0}\,52^{\prime}= -49^{\prime\prime}4$.}%
a somewhat different altitude and found $51^{0}\,31^{\prime}\,54^{\prime\prime}4$\HistoricalNote{7} for the elevation of the pole. The three results are as follows:
\begin{center}
\begin{tabular}{@{}r@{\ }r@{\quad}c@{\quad}l@{}}
August & 25 & $.$ & $51^{0}\quad31^{\prime}\quad56^{\prime\prime}7$\\
       & 27 & $.$ & $51\quad31\quad51.5$\\
       & 30 & $.$ & $51\quad31\quad54.4$\\\cline{2-4}
\multicolumn{2}{@{}r@{\quad}}{mean} & $.$ & $51\quad31\quad54.2$
\end{tabular}
\end{center}
exactly the value \textsc{Mayer} found for our elevation of the pole. Although this degree of agreement must in part be considered accidental in this instance, I nevertheless believe that, by repeating the observations more often and taking more of them with well-determined stars, one can always come within a few seconds of the true elevation of the pole. Everything depends solely on the magnification and clarity of the telescope and the observer's care. From meridian altitudes of the Sun that were always in excellent agreement with one another, I had obtained $51^{0}\,32^{\prime}\,32^{\prime\prime}$ several times with a sextant at the time of the solstice, so the result was in error by more than half a minute. I have yet to examine closely enough whether my sextant's error comes solely from the entire arc being too large. The very method I recommend will, however, make that very easy to check in future.

\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\expandafter\def\csname HistoricalNoteText8\endcsname{When I had the good fortune some time ago to meet Professor \textsc{Gauss} in person, I saw among his papers the essay that follows, drafted several years earlier and still unpublished. It contains the author’s earlier method of determining planetary orbits. On a quick reading of this overview I soon became convinced that the method the author develops here for obtaining an initial approximation to two distances of the planet from the Earth differs substantially from the one he has now presented publicly in his larger work. I therefore asked his permission to publish the essay, assuming that anyone familiar with the subject would find it interesting to know the different routes by which the author succeeded in reaching the complete solution that we outlined for our readers in the preceding issue. At first I intended to accompany the essay with some remarks comparing the author’s earlier and later methods. But if those remarks were really to clarify the matter, they would have to be somewhat lengthy and would still remain unclear without reference to the work itself. It therefore seemed better to give the astronomical readers of this journal the whole essay, which is intended chiefly for readers familiar with the subject who have the work itself at hand, exactly as the author wrote it six years ago, without further additions.\hfill\textsc{von Lindenau.}}
\clearpage\SourceLeaf{153}%
\pdfbookmark[1]{An Outline of the Methods Used to Determine the Orbits of the Two New Primary Planets}{en-summarische1809}
\fancyhead[L]{\small OUTLINE OF METHODS FOR DETERMINING ORBITS}
\begin{center}
{\small AN OUTLINE OF THE METHODS USED TO DETERMINE THE ORBITS OF THE TWO NEW PRIMARY PLANETS\HistoricalNote{8}.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. September 1809.\par}
\medskip\hrule
\end{center}\medskip
\begin{center}1.\end{center}
Determining the orbit of a celestial body from a short series of observations without assuming a circle or a parabola rests on two requirements. I. One must have a means of finding the orbit that fits three given complete observations. II. One must be able to refine the orbit thus found so that the differences between the calculated positions and the full set of observations are as small as possible.

\SourceLeaf{154}%
The easiest way to meet the II\textsuperscript{nd} requirement seems to be to reduce it to the I\textsuperscript{st}. At times $t$, $t^{\prime}$, $t^{\prime\prime}$, and so on, let the observed positions be $m$, $m^{\prime}$, $m^{\prime\prime}$ (each of which will have two components). Let the positions calculated from the known elements $e$ (which are to be regarded as six in number) be $p$, $p^{\prime}$, $p^{\prime\prime}$, and so on. Finally, let the positions calculated from the elements $f$ (which are still to be regarded as undetermined) be $q$, $q^{\prime}$, $q^{\prime\prime}$, and so on. The differences for the elements $e$ are thus
\[
p-m,\quad p^{\prime}-m^{\prime},\quad p^{\prime\prime}-m^{\prime\prime}\ \text{and so on}
\]
For the elements $f$, however, the differences are
\[
(p-m)+(q-p),\quad(p^{\prime}-m^{\prime})+(q^{\prime}-p^{\prime}),\quad(p^{\prime\prime}-m^{\prime\prime})+(q^{\prime\prime}-p^{\prime\prime})\ \text{and so on}
\]
The latter are to be made as small as possible, with no regular pattern left.

The differences $q-p$, $q^{\prime}-p^{\prime}$, and so on are functions of time insofar as the elements $f$ are treated as constant. Since by the nature of the problem these differences will themselves be small, given the short span of the observations one may assume that, if the differences are given for two outer times and one middle time, interpolation will give them accurately enough for the intervening times. Denote them at those three times by $x$, $y$, $z$ (each with two components). By familiar principles of interpolation theory they will then have the linear form $\alpha x+\varbeta y+\gamma z$, where the coefficients $\alpha$, $\varbeta$, $\gamma$ depend on time. Thus the differences for the elements $f$ will have the following form at times $t$, $t^{\prime}$, $t^{\prime\prime}$, and so on.
\[
\begin{gathered}
p-m+\alpha x+\varbeta y+\gamma z\\
p^{\prime}-m^{\prime}+\alpha^{\prime}x+\varbeta^{\prime}y+\gamma^{\prime}z\\
p^{\prime\prime}-m^{\prime\prime}+\alpha^{\prime\prime}x+\varbeta^{\prime\prime}y+\gamma^{\prime\prime}z\ \text{and so on}
\end{gathered}
\]
Here everything except $x$, $y$, $z$ is known. It will then be easy to judge which values of $x$, $y$, $z$ are most suitable. \emph{A fully systematic procedure can indeed be given for calculating these values.} But a certain feel for the problem will always guide one just as surely.

Since the II\textsuperscript{nd} requirement is evidently reduced to the first as soon as $x$, $y$, $z$ have been determined, we can restrict ourselves to the first.

\SourceLeaf{155}%
\begin{center}\emph{Determining the orbit from three complete observations.}\end{center}
\begin{center}2.\end{center}
It would be easy enough to express the relation of the six unknown quantities to the given ones in six equations. These equations, however, would be much too unwieldy to be of any use. One must therefore be content to proceed in stages to the orbit that reproduces the three observations exactly. Clearly every method that serves this purpose must eventually give the same result. The quality of the final result therefore measures the precision of the observations used. It gives no measure of the merit of the method. A method can be judged only by how many stages it takes and how easily they can be carried out. If a method could not always reproduce the three observations exactly whenever desired, then calling it a poorer method would already concede too much. It would be no method at all.

The investigation thus falls into two parts, a \emph{first approximation} and the \emph{methods of correction}. The former will rest on certain nearly exact relations drawn from the nature of the problem. They are increasingly accurate the closer together the observations are and, mathematically speaking, are strictly exact for observations infinitely close together. Thus, the closer the observations on which one bases the calculation, the less the departure of these relations from the truth affects it. This makes the correction methods easier to use or even makes them unnecessary. One must bear in mind, however, that when the observations are close together, small errors in them have a very strong and sometimes enormous effect on the elements. The subsequent refinement using the whole series of observations, which was called the second requirement above, therefore becomes all the more difficult. It is hard to give general rules for choosing the most suitable observations. Their quality, whether their positions are more or less favourable, and the nature of the orbit itself all have to be taken into account. For Ceres the outermost observations, 41 days apart, could be used successfully right away for the first approximation. The correction calculations were no trouble at all. In calculating the II\textsuperscript{nd} orbit of Pallas, the previous approximations were likewise left aside, and the first
\SourceLeaf{156}%
approximation method was applied afresh straight away to the observations spanning 27 days. For orbits closer to a parabola, in which the geocentric motion is very fast, it would probably be preferable to start with somewhat shorter intervals. Judgment sharpened by experience is the best guide here.

\begin{center}
\emph{Main stages of the first approximation.}\par\medskip
First stage.\par\smallskip
\emph{Finding approximate distances from the Earth at the two outer observations.}
\end{center}
\begin{center}3.\end{center}
To make it easier to keep track of the many symbols needed in the following investigation, the same letters will be used for corresponding quantities of the Earth $P$ and the observed planet $p$ throughout, with capitals for the Earth and lowercase letters for the planet. If a letter occurs unprimed as well as with one and two primes, the second and third forms are to be understood as referring to the second and third observations at times $\tau^{\prime}$, $\tau^{\prime\prime}$ in the same way as the first form refers to the observation at time $\tau$. The time $\tau^{\prime}$ need not in itself fall between $\tau$ and $\tau^{\prime\prime}$. It is most advantageous, however, to use the following rules when $\tau^{\prime}$ is approximately midway between $\tau$ and $\tau^{\prime\prime}$.

$S$ is the position of the Sun (in space), regarded as fixed. $p$ is the position of the planet $p$ at time $\tau$. This explains $p^{\prime}$, $p^{\prime\prime}$, $P$, $P^{\prime}$, $P^{\prime\prime}$.

$\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ are three arbitrary fixed planes that intersect one another at right angles at the centre of the Sun.

$x$, $y$, $z$ are the perpendicular distances of the planet $p$ from these three planes at time $\tau$. Hence $x^{\prime}$, $y^{\prime}$, $z^{\prime}$; $x^{\prime\prime}$, $y^{\prime\prime}$, $z^{\prime\prime}$; $X$, $Y$, $Z$; $X^{\prime}$, $Y^{\prime}$, $Z^{\prime}$; $X^{\prime\prime}$, $Y^{\prime\prime}$, $Z^{\prime\prime}$.
\[
\left.\begin{aligned}
\xi&=x-X\\
\eta&=y-Y\\
\zeta&=z-Z
\end{aligned}\right|\quad\text{Hence }\xi^{\prime},\ \eta^{\prime},\ \zeta^{\prime};\ \xi^{\prime\prime},\ \eta^{\prime\prime},\ \zeta^{\prime\prime}
\]

Thus $\xi$, $\eta$, $\zeta$ are the perpendicular distances of the planet $p$ from three moving planes drawn parallel to $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ through $P$.

\SourceLeaf{157}%
\[
\begin{array}{c|c|c|c|c|l}
r&&\text{of }p&&S&\text{all positive.}\\
R&\text{distances}&\text{of }P&\text{from}&S&\text{Hence }r^{\prime}\ \text{and so on}\\
\rho&&\text{of }p&&P&
\end{array}
\]
\[
\begin{array}{c|c|c|c|l}
b&&Sp&&\mathfrak{Z}\\
B&\text{angle of the line}&SP&\text{with the plane}&\mathfrak{Z}\\
\varbeta&&Pp&&\text{parallel to }\mathfrak{Z}
\end{array}
\]
\[
\left.\begin{aligned}
d&=r\cos b\\D&=R\cos B\\\delta&=\rho\cos\varbeta
\end{aligned}\right|\quad
\begin{gathered}\text{that is, distances projected onto the plane }\mathfrak{Z}\\\text{and the plane parallel to it}\end{gathered}
\]
\[
\begin{array}{c|c|l}
l&&\mathfrak{Y}\\
L&\text{angle of this projection with the plane}&\mathfrak{Y}\\
\lambda&&\text{parallel to }\mathfrak{Y}\text{.}
\end{array}
\]
The angles $b$ and $l$ are to be taken as positive on the same sides of $\mathfrak{Z}$ and $\mathfrak{Y}$ on which $z$ and $y$ are taken as positive. One can always keep the angles $b$ between the limits $-90^{0}$, $+90^{0}$ (so that the $d$ and so on always remain positive). The angles $l$, on the other hand, can be allowed to increase from $0$ to $360^{0}$, taking them as $\left\{\begin{smallmatrix}0\\180^{0}\end{smallmatrix}\right\}$ where the $x$ are $\left\{\begin{smallmatrix}\text{positive}\\\text{negative}\end{smallmatrix}\right\}$. In this way one obtains
\[
\left.\begin{aligned}
x&=r\cos b\cos l=d\cos l\\
y&=r\cos b\sin l=d\sin l\\
z&=r\sin b\phantom{\cos l}=d\operatorname{tang}b
\end{aligned}\right|\quad
\begin{gathered}\text{and similar equations for}\\x^{\prime}\ \text{and so on}\quad X\ \text{and so on}\quad\xi\ \text{and so on}\end{gathered}
\]

We take the orbits of $p$ and $P$ to lie in planes, disregarding the external influences that affect them. We put the longitude of $p$ in its orbit at time $\tau$ $=v$ (hence $v^{\prime}$, $v^{\prime\prime}$; $V$, $V^{\prime}$, $V^{\prime\prime}$) and put $\frac12r^{\prime}r^{\prime\prime}\sin(v^{\prime\prime}-v^{\prime})=f$, $\frac12r^{\prime\prime}r\sin(v-v^{\prime\prime})=f^{\prime}$, $\frac12rr^{\prime}\sin(v^{\prime}-v)=f^{\prime\prime}$. Accordingly $f$, $-f^{\prime}$, $f^{\prime\prime}$ are the positive areas of the triangles $p^{\prime}Sp^{\prime\prime}$, $pSp^{\prime\prime}$, $pSp^{\prime}$ (assuming that $p$ moves prograde and that $\tau^{\prime}$ lies between $\tau$ and $\tau^{\prime\prime}$. The signs are easy to assign in other cases). Similarly for $F$, $F^{\prime}$, $F^{\prime\prime}$. By $g$, $-g^{\prime}$, $g^{\prime\prime}$, $G$, $-G^{\prime}$, $G^{\prime\prime}$ we denote the areas of the sectors of the full orbit corresponding to these triangles, and take their signs to agree with those of $f$, $-f^{\prime}$, $f^{\prime\prime}$, $F$, $-F^{\prime}$, $F^{\prime\prime}$. Thus $g$, $g^{\prime}$, $g^{\prime\prime}$ and $G$, $G^{\prime}$, $G^{\prime\prime}$ are proportional to the time intervals $\tau^{\prime\prime}-\tau^{\prime}$, $\tau-\tau^{\prime\prime}$, $\tau^{\prime}-\tau$.

\SourceLeaf{158}%
The orbits of $p$ and $P$ are conic sections, and we denote their semimajor axes by $a$, $A$. We set the eccentricity of the orbit of $p$ $=e=\sin\varphi$ (for an ellipse), so that $a\cos\varphi^2=k$ is the half parameter. Longitude of the aphelion of $p$ in its orbit $=\pi$. Mean longitude $=m$ (hence $m^{\prime}$, $m^{\prime\prime}$, $M$, $M^{\prime}$, $M^{\prime\prime}$). Other symbols will be introduced in the course of the investigation.

\begin{center}4.\end{center}
Since $p$, $p^{\prime}$, $p^{\prime\prime}$ and $S$ lie in one plane, a familiar theorem gives
\[
0=xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z
\]
and from this it follows that of the following nine quantities
\[
\begin{array}{ccc}
y^{\prime}z^{\prime\prime}-y^{\prime\prime}z^{\prime}&y^{\prime\prime}z-yz^{\prime\prime}&yz^{\prime}-y^{\prime}z\\
z^{\prime}x^{\prime\prime}-z^{\prime\prime}x^{\prime}&z^{\prime\prime}x-zx^{\prime\prime}&zx^{\prime}-z^{\prime}x\\
x^{\prime}y^{\prime\prime}-x^{\prime\prime}y^{\prime}&x^{\prime\prime}y-xy^{\prime\prime}&xy^{\prime}-x^{\prime}y
\end{array}
\]
the upper three are proportional, respectively, to the middle three and to the lower three. It is easy to see the following.

I. The quantities $f$, $f^{\prime}$, $f^{\prime\prime}$ are also proportional to these same quantities. The upper, middle and lower sets of three are simply twice the areas of the projections of the triangles whose areas are $f$, $f^{\prime}$, $f^{\prime\prime}$ onto the fundamental planes $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$. In each case, twice the projected areas thus stand to the original areas as twice the cosine of the inclination of the orbit of $p$ to the corresponding plane stands to unity. (A full treatment would still need some remarks here about the signs, but these can easily be dispensed with by direct calculation.)

II. If one multiplies the upper three, the middle three or the lower three by $x$, $x^{\prime}$, $x^{\prime\prime}$, by $y$, $y^{\prime}$, $y^{\prime\prime}$ or by $z$, $z^{\prime}$, $z^{\prime\prime}$, respectively, the sum of the products becomes $=0$. From this one readily concludes
\[
\begin{array}{r|c|l}
0=fx+f^{\prime}x^{\prime}+f^{\prime\prime}x^{\prime\prime}&\text{By exactly}&0=FX+F^{\prime}X^{\prime}+F^{\prime\prime}X^{\prime\prime}\\
0=fy+f^{\prime}y^{\prime}+f^{\prime\prime}y^{\prime\prime}&\text{analogous reasoning}&0=FY+F^{\prime}Y^{\prime}+F^{\prime\prime}Y^{\prime\prime}\\
0=fz+f^{\prime}z^{\prime}+f^{\prime\prime}z^{\prime\prime}&\text{one obtains}&0=FZ+F^{\prime}Z^{\prime}+F^{\prime\prime}Z^{\prime\prime}
\end{array}
\]
\SourceLeaf{159}%
From these one can readily derive the following three equations
\[
\begin{aligned}
&(F+F^{\prime\prime})(f\xi+f^{\prime}\xi^{\prime}+f^{\prime\prime}\xi^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(X-X^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]X^{\prime}\\
&(F+F^{\prime\prime})(f\eta+f^{\prime}\eta^{\prime}+f^{\prime\prime}\eta^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(Y-Y^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]Y^{\prime}\\
&(F+F^{\prime\prime})(f\zeta+f^{\prime}\zeta^{\prime}+f^{\prime\prime}\zeta^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(Z-Z^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]Z^{\prime}
\end{aligned}
\]

From these three equations we derive four others as follows
\[

\]

For ease of reference, we denote the sums of products that arise
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{.8pt}
%
\endgroup\end{center}
It is clear that the places marked here with $*$ must be filled with $0$, and that all the quantities denoted by bracketed symbols are \emph{given}. Specifically,
\[
\begin{aligned}\relax
[\pi\pi^{\prime}\pi^{\prime\prime}]&=\operatorname{tang}\varbeta\sin(\lambda^{\prime}-\lambda^{\prime\prime})+\operatorname{tang}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-\lambda)+\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda-\lambda^{\prime})\\
[\pi P\pi^{\prime\prime}]&=\operatorname{tang}\varbeta\sin(L-\lambda^{\prime\prime})+\operatorname{tang}B\sin(\lambda^{\prime\prime}-\lambda)+\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda-L)\\
&\text{and so on}
\end{aligned}
\]

There is no need to write down all 16 equations, since they can all be derived from the first in the same way simply by replacing $\varbeta$ by
\expandafter\def\csname HistoricalNoteText9\endcsname{For brevity I take the liberty of using this readily understood expression. The positive pole of $\mathfrak{X}$ lies on the side of this plane on which the $x$ are counted as positive, and so on.}%
\SourceLeaf{160}%
$\varbeta^{\prime}$, $\varbeta^{\prime\prime}$, $B$, $B^{\prime}$, $B^{\prime\prime}$ and $\lambda$ by $\lambda^{\prime}$, $\lambda^{\prime\prime}$, $L$, $L^{\prime}$, $L^{\prime\prime}$ when $\pi$ is replaced by $\pi^{\prime}$, $\pi^{\prime\prime}$, $P$, $P^{\prime}$, $P^{\prime\prime}$, respectively, and so on. At the same time, one sees that the 16 quantities reduce to 12, since
\[
\begin{aligned}
+[\pi P^{\prime}\pi^{\prime\prime}]&=-[\pi\pi^{\prime\prime}P^{\prime}]=+[\pi^{\prime\prime}\pi P^{\prime}]\\
[\pi\pi^{\prime}P^{\prime}]&=-[\pi^{\prime}\pi P^{\prime}]\\
[\pi^{\prime\prime}\pi^{\prime}P^{\prime}]&=-[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]
\end{aligned}
\]

Furthermore, it is easy to see that the expression $[\pi\pi^{\prime}\pi^{\prime\prime}]$, multiplied by the product of the three cosines of the latitudes occurring in it, is six times the volume of a pyramid whose apex lies at the centre of a sphere of radius $1$ and whose three base vertices lie on its surface so as to correspond to the three geocentric positions of $p$. That symbol gives six times the volume with a positive or negative sign according as the three geocentric positions on the sphere lie in the opposite or the same order (sens) as the positive\HistoricalNote{9} poles of the planes $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$, respectively. The other symbols express entirely analogous quantities.

In this way we obtain the following four equations:
\[
\begin{aligned}
1)\quad &(F+F^{\prime\prime})f^{\prime}\delta^{\prime}[\pi\pi^{\prime}\pi^{\prime\prime}]\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi P\pi^{\prime\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}\pi^{\prime\prime}])\\
&\qquad+(F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime})D^{\prime}[\pi P^{\prime}\pi^{\prime\prime}]\\
2)\quad &(F+F^{\prime\prime})(f^{\prime}\delta^{\prime}[\pi\pi^{\prime}P^{\prime}]+f^{\prime\prime}\delta^{\prime\prime}[\pi\pi^{\prime\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi PP^{\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}P^{\prime}])\\
3)\quad &(F+F^{\prime\prime})(f\delta[\pi^{\prime}\pi P^{\prime}]+f^{\prime\prime}\delta^{\prime\prime}[\pi^{\prime}\pi^{\prime\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi^{\prime}PP^{\prime}]-D^{\prime\prime}[\pi^{\prime}P^{\prime\prime}P^{\prime}])\\
4)\quad &(F+F^{\prime\prime})(f\delta[\pi^{\prime\prime}\pi P^{\prime}]+f^{\prime}\delta^{\prime}[\pi^{\prime\prime}\pi^{\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi^{\prime\prime}PP^{\prime}]-D^{\prime\prime}[\pi^{\prime\prime}P^{\prime\prime}P^{\prime}])
\end{aligned}
\]

\begin{center}5.\end{center}
We shall now examine these four equations, which are strictly correct, more closely so as to base the first approximation on them. If we regard the intervals between observations as infinitesimal quantities of the first order, then $f$, $f^{\prime}$, $f^{\prime\prime}$, $G$, $G^{\prime}$, $G^{\prime\prime}$ and all the bracketed quantities are of that same first order, except for $[\pi\pi^{\prime}\pi^{\prime\prime}]$, which is of the third order. I omit the proofs and the readily suggested remarks on particular excep%
\SourceLeaf{161}%
tions. If the mutual inclination of the orbits of $p$ and $P$ had to be regarded as a quantity of the first order, all the bracketed quantities would be one order higher. Furthermore,
\[
Ff^{\prime\prime}-F^{\prime\prime}f=\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}Gg^{\prime\prime}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg G^{\prime\prime}g
\]
or (since $Gg^{\prime\prime}=G^{\prime\prime}g$)
\[
=\left(\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg\right)Gg^{\prime\prime}
\]
Now $G-F$ is a quantity of the third order, so $1-\frac FG$ is of the second order, and so on. Consequently $\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg$ is also of the second order, and hence $Ff^{\prime\prime}-F^{\prime\prime}f$ is of the fourth order (it would even be of the fifth order if $\tau^{\prime}$ fell midway between $\tau$ and $\tau^{\prime\prime}$). Thus the right-hand side of the second, third and fourth equations above is of the fifth order, while the first and second parts on the left-hand side are each of the third order. For a first approximation, one can therefore set
\[
\begin{array}{ll}
\text{from 2)}&f^{\prime}\delta^{\prime}[\pi\pi^{\prime}P^{\prime}]=-f^{\prime\prime}\delta^{\prime\prime}[\pi\pi^{\prime\prime}P^{\prime}]\\
\text{from 4)}&f\delta[\pi\pi^{\prime\prime}P^{\prime}]=-f^{\prime}\delta^{\prime}[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]
\end{array}
\]
What follows from 3) is identical with these results. To shorten the calculation further, we can also put $\frac fg=\frac{f^{\prime\prime}}{g^{\prime\prime}}$ here. Both quantities differ from unity only by a quantity of the second order and differ from each other by the same order (if $\tau^{\prime}$ falls midway between $\tau$ and $\tau^{\prime\prime}$, the difference is only of the third order). Since $g:-g^{\prime}:g^{\prime\prime}=\tau^{\prime\prime}-\tau^{\prime}:\tau^{\prime\prime}-\tau:\tau^{\prime}-\tau$, we obtain
\[
\begin{aligned}
5)\qquad\delta&=\frac gf.\frac{f^{\prime}}{g^{\prime}}.\frac{\tau^{\prime\prime}-\tau}{\tau^{\prime\prime}-\tau^{\prime}}.\frac{[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]}{[\pi\pi^{\prime\prime}P^{\prime}]}.\delta^{\prime}\\
6)\qquad\delta^{\prime\prime}&=\frac{g^{\prime\prime}}{f^{\prime\prime}}.\frac{f^{\prime}}{g^{\prime}}.\frac{\tau^{\prime\prime}-\tau}{\tau^{\prime}-\tau}.\frac{[\pi\pi^{\prime}P^{\prime}]}{[\pi\pi^{\prime\prime}P^{\prime}]}.\delta^{\prime}
\end{aligned}
\]

These formulas give $\delta$ and $\delta^{\prime\prime}$ from $\delta^{\prime}$ correctly up to and including the second order if $\tau^{\prime}$ lies midway between $\tau$ and $\tau^{\prime\prime}$, and up to but excluding the second order otherwise. In the latter case one can put $\frac{f^{\prime}}{g^{\prime}}=1$, since the difference is only of the second order. In the former case, however, it is worth setting
\[
f^{\prime}=g^{\prime}+\tfrac43(f+f^{\prime}+f^{\prime\prime})\quad\text{or}\quad\frac{f^{\prime}}{g^{\prime}}=1+\tfrac43\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}
\]
which will soon be specified more precisely and is accurate to 1 order higher. (It is easy to see that $f+f^{\prime}+f^{\prime\prime}$ equals the area of the triangle between the three positions
\SourceLeaf{162}%
\expandafter\def\csname HistoricalNoteText10\endcsname{Abhandlung über die leichteste Methode u.\ s.\ w., p.\ 45.}%
$p$, $p^{\prime}$, $p^{\prime\prime}$, so by a familiar approximation it is $=\frac34\times$ the area of the segment bounded by the chord $pp^{\prime\prime}$ and the arc.) The formulas above also give
\[
\frac{\delta^{\prime\prime}}{\delta}=\frac{[\pi\pi^{\prime}P^{\prime}]}{[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]}.\frac{\tau^{\prime\prime}-\tau^{\prime}}{\tau^{\prime}-\tau}
\]
which, if one takes the ecliptic for $\mathfrak{Z}$ or sets $B$, $B^{\prime}$, $B^{\prime\prime}=0$, reduces to
\[
\frac{\delta^{\prime\prime}}{\delta}=\frac{\operatorname{tang}\varbeta\sin(\lambda^{\prime}-L^{\prime})-\operatorname{tang}\varbeta^{\prime}\sin(\lambda-L^{\prime})}{\operatorname{tang}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-L^{\prime})-\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda^{\prime}-L^{\prime})}.\frac{\tau^{\prime\prime}-\tau^{\prime}}{\tau^{\prime}-\tau}
\]
that is, to the familiar \textsc{Olbers} formula\HistoricalNote{10}.

\begin{center}6.\end{center}
Having derived convenient approximations from formulas 2.\ 3.\ 4., we now turn to the first in the same way. As is well known,
\[
\begin{aligned}
\frac1r&=\frac1k(1-e\cos(v-\pi))\\
\frac1{r^{\prime}}&=\frac1k(1-e\cos(v^{\prime}-\pi))\\
\frac1{r^{\prime\prime}}&=\frac1k(1-e\cos(v^{\prime\prime}-\pi))
\end{aligned}
\]

Multiplying by $\sin(v^{\prime\prime}-v^{\prime})$, $\sin(v-v^{\prime\prime})$, $\sin(v^{\prime}-v)$ and adding the results gives
\[
\begin{aligned}
\frac{f+f^{\prime}+f^{\prime\prime}}{rr^{\prime}r^{\prime\prime}}&=\frac1k(\sin(v^{\prime\prime}-v^{\prime})+\sin(v-v^{\prime\prime})+\sin(v^{\prime}-v))\\
&=-\frac4k\sin\tfrac12(v^{\prime\prime}-v^{\prime})\sin\tfrac12(v-v^{\prime\prime})\sin\tfrac12(v^{\prime}-v)
\end{aligned}
\]
or
\[
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}=-\frac{2r^{\prime}}k.\frac{\sin\tfrac12(v^{\prime\prime}-v^{\prime})\sin\tfrac12(v^{\prime}-v)}{\cos\tfrac12(v^{\prime\prime}-v)}
\]
By a familiar theorem of theoretical astronomy,
\[
\frac{\text{Area swept out}}{\text{Mean motion}}=\frac{a^{\frac32}.\BareRoot{k}}2
\]
Consequently,
\[
k=\frac{4gg^{\prime\prime}}{a^3(m^{\prime}-m)(m^{\prime\prime}-m^{\prime})}=\frac{4gg^{\prime\prime}}{A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}
\]
\SourceLeaf{163}%
\expandafter\def\csname HistoricalNoteText11\endcsname{This really is subtraction, since $[\pi P\pi^{\prime\prime}]$, $[\pi P^{\prime\prime}\pi^{\prime\prime}]$ have the same sign. By contrast, the terms in the coefficients of $Ff^{\prime\prime}-F^{\prime\prime}f$ in equations 2.\ 3.\ 4.\ are in effect added. A more detailed investigation would take us too far here.}%
Thus,
\[
\begin{aligned}
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}&=-\frac{A^3(M^{\prime}-M)(M^{\prime\prime}-M)}{2\cos^2\tfrac12(v^{\prime\prime}-v)}.\frac1{r^{\prime3}}.\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}\\&\quad.\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g}.\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime\prime}}\\
\frac{f+f^{\prime}+f^{\prime\prime}}{g^{\prime}}&=-\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g}.\frac{rr^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v)}{g^{\prime}}.\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime\prime}}\\&\quad.\frac{A^3(M^{\prime}-M)(M^{\prime\prime}-M)}{2r^{\prime3}}.\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}
\end{aligned}
\]
It follows readily from this that the quantities
\[
\frac1{\cos\tfrac12(v^{\prime\prime}-v)},\qquad\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g},\qquad\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime}}
\]
and also, if either $\tau^{\prime}$ falls midway between $\tau$ and $\tau^{\prime\prime}$ or the departure of the orbit of $p$ from a circle can be regarded as being of the first order, $\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}$ differ from unity only by quantities of the second order. One may therefore put, approximately,
\[
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}=-\frac{A^3}{2r^{\prime3}}(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})
\]
Similarly, one has approximately
\[
\frac{F+F^{\prime}+F^{\prime\prime}}{F^{\prime}}=-\frac{A^3}{2R^{\prime3}}(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})
\]

The latter quantity may also be calculated exactly if desired, since everything needed for it is given. Both are of the second order and are determined up to but excluding the fourth order. We therefore have
\[
\begin{aligned}
F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}&=F^{\prime}(f+f^{\prime}+f^{\prime\prime})-(F+F^{\prime}+F^{\prime\prime})f^{\prime}\\
&=F^{\prime}f^{\prime}\tfrac12A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})\left(\frac1{R^{\prime3}}-\frac1{r^{\prime3}}\right)
\end{aligned}
\]
This quantity is of the fourth order and is determined up to but excluding the sixth. In equation 1 above, the left-hand side is of the fifth order. On the right-hand side, the first term is of the sixth or seventh order, since $Ff^{\prime\prime}-F^{\prime\prime}f$ is of the fourth or fifth order and $D[\pi P\pi^{\prime\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}\pi^{\prime\prime}]$ is of the second\HistoricalNote{11}. The second term is of the fifth order. We therefore drop the first term and obtain
\[
7)\qquad\frac{[\pi\pi^{\prime}\pi^{\prime\prime}]}{[\pi P^{\prime}\pi^{\prime\prime}]}.\frac2{A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}=\left(\frac1{R^{\prime3}}-\frac1{r^{\prime3}}\right)\frac R{\delta^{\prime}}
\]
\SourceLeaf{164}%
with accuracy up to but excluding the second order if $\tau^{\prime}$ falls midway between $\tau$ and $\tau^{\prime\prime}$. Otherwise the error is only of the first order. This formula, which takes the following form if we take the ecliptic for $\mathfrak{Z}$, is the most important part of the whole method and its first foundation.
\[
\begin{aligned}
\left\{1-\left(\frac{R^{\prime}}{r^{\prime}}\right)^3\right\}.\frac{R^{\prime}}{\delta^{\prime}}&=\frac2{A^3.(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}\\
&\quad.\frac{\operatorname{tg}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-\lambda)-\operatorname{tg}\varbeta\sin(\lambda^{\prime\prime}-\lambda^{\prime})-\operatorname{tg}\varbeta^{\prime\prime}\sin(\lambda^{\prime}-\lambda)}{\operatorname{tg}\varbeta\sin(L^{\prime}-\lambda^{\prime\prime})-\operatorname{tg}\varbeta^{\prime\prime}\sin(L^{\prime}-\lambda)}
\end{aligned}
\]
$L^{\prime}$ is the longitude of the Sun $+180^{0}$.

Since the right-hand side is given, one can see that combining this equation with the following one
\[
\frac{\frac{R^{\prime}}{\delta^{\prime}}}{\frac{R^{\prime}}{r^{\prime}}}=\BareRoot{(1+\operatorname{tang}\varbeta^{\prime2}+\frac{R^{\prime}R^{\prime}}{\delta^{\prime}\delta^{\prime}}+2\frac{R^{\prime}}{\delta^{\prime}}\cos(\lambda^{\prime}-L^{\prime}))}
\]
will make it easy to find $r^{\prime}$. The indirect method is by far the most convenient here. A few trials, for which suitable rules are easy to give, lead very quickly to the result. One can also always see whether there is more than one value of $r^{\prime}$ and hence more than one orbit that represents the observations, as can indeed sometimes happen. —

One should also note that the longitudes ought properly to be measured from a fixed point in place of the moving equinoctial points. In practice, however, the difference is immaterial. If time is expressed in days, one has
\[
\log(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})=\log(\tau^{\prime}-\tau)+\log(\tau^{\prime\prime}-\tau^{\prime})+6.4711352(-10)
\]
(The quantities $M$ and so on must be expressed in parts of the radius in place of degrees.)

Once $\delta^{\prime}$ and $r^{\prime}$ are known, one can also determine $\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}$, and hence $\delta$ and $\delta^{\prime\prime}$. Examination of formula 7) also yields further interesting consequences, which must be passed over here.

\begin{center}Second stage.\\\emph{Finding approximate orbital elements.}\end{center}
\begin{center}7.\end{center}
We now leave out the middle observation at time $\tau^{\prime}$ altogether and use the distances $\delta$, $\delta^{\prime\prime}$ found approximately in the previous stage in its place. %
\SourceLeaf{165}%
Clearly, from these we can now derive the heliocentric longitudes, latitudes and distances, and from these in turn the longitude of $\AscendingNode$, the inclination of the orbit and the longitudes in the orbit. This leaves the task of determining
\begin{center}\begin{tabular}{ll}
from two longitudes in the orbit $\quad.\quad.$&$v,\ v^{\prime\prime}$\\
\quad the distances from the Sun $\quad.$&$r,\ r^{\prime\prime}$\\
\quad the corresponding times $\quad.\quad.\quad.$&$\tau,\ \tau^{\prime\prime}$
\end{tabular}\end{center}
the remaining elements, namely $a$, $e$, $\pi$ and the epoch. Since the relations of these quantities to the given ones are transcendental, one must again turn to indirect methods. We shall consider three here.

\par\medskip\emph{First method.}\par
Assume $\pi$ is given.

Set
\[
\frac{r^{\prime\prime}+r}{r^{\prime\prime}-r}\operatorname{tang}\tfrac12(v^{\prime\prime}-v)=\operatorname{tang}\zeta
\]
Then
\[
e=\frac{\cos\zeta}{\cos\tfrac12(v^{\prime\prime}-v)\cos[\pi-\tfrac12(v+v^{\prime\prime})-\zeta]}
\]
It is then best to calculate $k$ in two ways
\[
k=r[1-e\cos(v-\pi)]=r^{\prime\prime}[1-e\cos(v^{\prime\prime}-\pi)]
\]
This also serves to check the calculation. If we set $e=\sin\varphi$, then $a=\frac{k}{\cos\varphi^2}$. The eccentric and mean anomalies and longitudes can then be calculated from the true anomalies by the usual methods or, more conveniently, by indirect methods. From these and the mean motion given by $a$, one obtains two determinations of the mean longitude for any chosen epoch. If they agree, one has found the correct value of $\pi$. Otherwise the calculation must be repeated with a slightly different value of $\pi$ and the true value found by interpolation. ‘It is advisable here to calculate the remaining elements afresh from the corrected values of $\pi$, \emph{without} interpolation, and to continue until the two values for the epoch agree completely.’
\SourceLeaf{166}%
\par\medskip\emph{Second method.}\par
Assume $e$ is given.

The calculation here is exactly the same, except that because $\pi$ must be found from the equation
\[
\cos[\pi-\tfrac12(v+v^{\prime\prime})-\zeta]=\frac{\cos\zeta}{e\cos\tfrac12(v^{\prime\prime}-v)}
\]
one must already know the true value approximately, since two different values correspond to the cosine.

Method I is preferable to II. In general, both methods are suitable only when the arc already traversed is very large and the elements are already nearly known. For the first approximations from a short series of observations, one always uses the following method.

\Needspace{6\baselineskip}\par\medskip\emph{Third method.}\par
Assume $k$ is given.

Here one has
\[
\begin{aligned}
\frac{\frac1{r^{\prime\prime}}-\frac1r}{2\sin\tfrac12(v^{\prime\prime}-v)}&=\frac ek\sin(\tfrac12(v+v^{\prime\prime})-\pi)\\
\frac{\frac2k-\frac1{r^{\prime\prime}}-\frac1r}{2\cos\tfrac12(v^{\prime\prime}-v)}&=\frac ek\cos(\tfrac12(v+v^{\prime\prime})-\pi)
\end{aligned}
\]
Division thus gives $\operatorname{tang}[\tfrac12(v+v^{\prime\prime})-\pi]$, from this $\pi$, and then $e$ from either equation. The rest is exactly as in the preceding methods.

The advantage of the third method is that one can find a close approximation for $k$ immediately when the arc $v^{\prime\prime}-v$ is not too large. Indeed, the sector between the two radius vectors is given by
\[
g^{\prime}=\frac{a^{\frac32}\BareRoot{k}}2(m^{\prime\prime}-m)=\tfrac12A^{\frac32}(M^{\prime\prime}-M)\BareRoot{k}
\]
Now $2g^{\prime}=\int rr\,\mathrm{d}w$ from $w=v$ to $w=v^{\prime\prime}$.

By the familiar \textsc{Cotes} formula for approximate integration, $\int\varphi w.\mathrm{d}w$ from $w=v$ to $w=v^{\prime\prime}$ is
\[
=(\tfrac12\varphi v+\tfrac12\varphi v^{\prime\prime})(v^{\prime\prime}-v)
\]
\SourceLeaf{167}%
and more accurately
\[
=(\tfrac16\varphi v+\tfrac23\varphi\tfrac12(v+v^{\prime\prime})+\tfrac16\varphi v^{\prime\prime})(v^{\prime\prime}-v)
\]
more accurately still
\[
=(\tfrac18\varphi v+\tfrac38\varphi(\tfrac23v+\tfrac13v^{\prime\prime})+\tfrac38\varphi(\tfrac13v+\tfrac23v^{\prime\prime})+\tfrac18\varphi v^{\prime\prime})(v^{\prime\prime}-v)\quad\text{and so on}
\]
It is always enough, however, to stop at the first two.

The first therefore gives
\[
2g^{\prime}=\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})(v^{\prime\prime}-v)\quad\text{and}\quad\BareRoot{k}=\frac{\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})}{A^{\frac32}}.\frac{v^{\prime\prime}-v}{M^{\prime\prime}-M}
\]
One usually sets $A$ $=1$. With $v^{\prime\prime}-v$ and $M^{\prime\prime}-M$ expressed in seconds of arc, one has $\log(M^{\prime\prime}-M)=\log(\tau^{\prime\prime}-\tau)+3.5500073$. To shorten the calculation one puts $\frac{r^{\prime}}r=\operatorname{tang}(45^{0}\pm\psi)$, giving $\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})=\frac1{\cos2\psi}$.

To use the second integration formula, set the radius vector corresponding to longitude $\tfrac12(v^{\prime\prime}+v)$ to $=r^*$. Then
\[
\frac1{r^*}=\tfrac12\left(\frac1r+\frac1{r^{\prime\prime}}\right)+\left[\tfrac12\left(\frac1r+\frac1{r^{\prime\prime}}\right)-\frac1k\right]\frac{2\sin\tfrac14(v^{\prime\prime}-v)^2}{\cos\tfrac12(v^{\prime\prime}-v)}
\]
From this one can determine $r^*$ using the first value of $k$. One then has
\[
2g^{\prime}=\tfrac16(rr+r^{\prime\prime}r^{\prime\prime})+\tfrac23r^*r^*
\]
so the new value of $k$ is
\[
=k\left\{1+\frac{\tfrac23(r^*r^*-\tfrac12(rr+r^{\prime\prime}r^{\prime\prime}))}{rr+r^{\prime\prime}r^{\prime\prime}}\right\}^2
\]

In practice it is usually accurate enough and more convenient to find the logarithm of the new value of $k$ by increasing the logarithm of the first value by $\tfrac43\log\frac{r^*r^*}{\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})}$. If one uses this new value of $k$ to determine $\frac1{r^*}$ more accurately once again by the formula above and then corrects $k$ once more, the two resulting determinations of the epoch will nearly always agree so closely that no fresh assumption will be needed. For $\Ceres$ and $\Pallas$, even though $\tau^{\prime\prime}-\tau$ was 41 and 42 days, the two determinations always agreed to within a couple of hundredths of a second.
\SourceLeaf{168}%
\Needspace{8\baselineskip}
\begin{center}\emph{Refinement methods.}\end{center}
\begin{center}8.\end{center}
If one calculates the position at time $\tau^{\prime}$ from the approximate elements found by the preceding methods and finds it agrees with the observation, the work is finished. The agreement will usually be very close (in my calculations the difference was often only a few seconds of arc), though it will rarely be perfect, partly because some of the underlying assumptions are approximate and partly \emph{because even the solar positions used in the calculation depart from an ellipse and include the small perturbations}. One could use the approximate elements to determine very closely the values of the small higher-order quantities omitted above and refine the above formulas and the values of $\delta$, $\delta^{\prime\prime}$ accordingly. In my view, however, this calculation would be far more laborious than one of the following methods.

The easiest method of all for a first refinement is the following. It only occurred to me while working on $\Pallas$, and I applied it there with the greatest success, since the intervals were still short.

Suppose that, from the approximate elements \emph{found in the way described above}, the position calculated for time $\tau$ is in longitude $=\lambda^{\prime}+\mathfrak{L}$ and in latitude $=\varbeta^{\prime}+\mathfrak{B}$, whereas the observed values are $\lambda^{\prime}$ and $\varbeta^{\prime}$. All the small inaccuracies in the assumptions thus conspire to make the longitude too large by $\mathfrak{L}$ and the latitude by $\mathfrak{B}$. One should then calculate the orbit all over again and \emph{in exactly the same way}, using the following observations as the basis
\[
\begin{array}{ccc}
\lambda,&\lambda^{\prime}-\mathfrak{L},&\lambda^{\prime\prime}\\
\varbeta,&\varbeta^{\prime}-\mathfrak{B},&\varbeta^{\prime\prime}
\end{array}
\]
The position calculated from the resulting new elements will differ so little from $\lambda^{\prime}$, $\varbeta^{\prime}$ (in my experience only by fractions of a second of arc) that no further refinement is needed.

\begin{center}9.\end{center}
The procedure just described applies only when the orbit is to be determined from the \emph{same} observations that were used for the first approx%
\SourceLeaf{169}%
\expandafter\def\csname HistoricalNoteText12\endcsname{See \textit{Theoria motus corporum coelest.}, art.\ 83.}%
imation. If one later wishes to refine the elements using observations that are entirely or partly different, then of the various procedures I have tried I have found the following two methods the most useful.

I. One calculates the heliocentric positions from the two outer geocentric positions under 3 hypotheses. First one assumes the approximate distances for these observations, then changes first one distance and then the other slightly. Using the elements found under each of the 3 hypotheses, one calculates the position for the middle observation and compares it with the observed position. Interpolation then yields the corrected distances and, if desired, the corrected elements. It is better, however, to take the trouble to calculate the elements separately from the new distances, especially while the changes in the elements are still very large.

II\textsuperscript{a}. The procedure is exactly the same, with the sole difference that one uses the approximate determinations of the inclination and $\AscendingNode$ in place of the approximate distances for the outer observations, and varies each of these slightly.

II\textsuperscript{b}. One calculates the heliocentric positions from all three geocentric positions, using partly the approximate determinations of the inclination and $\AscendingNode$ and partly slightly altered determinations. From the two outer heliocentric positions one calculates the elements, and from these the middle heliocentric position. One compares this with the position derived from the observed geocentric position, then seeks the improved inclination and $\AscendingNode$ by interpolation, and so on.

In II\textsuperscript{b} one could also use familiar formulas to determine the ellipse from the \emph{three heliocentric} positions without using the times, calculate the 2 intervals from the dimensions of the ellipse and compare them with the actual intervals, then find the corrected inclination and $\AscendingNode$ by interpolation just as before. My experience has forced me to reject this procedure, however. It would take repeated operations and much more effort to represent the observations accurately in this way. To examine the reasons in detail here would take us too far\HistoricalNote{12}. I will only remark that in this way one brings back the second differen%
\SourceLeaf{170}%
tials that were dispensed with precisely by the devices used in Articles 5.\ and 6. These delicate second differentials can be distorted \emph{enormously} by even a modest change in the inclination and $\AscendingNode$, especially when the eccentricity is small. A change of a few minutes of arc in $\AscendingNode$ or the inclination can easily produce an ellipse with scarcely any resemblance to the preceding one. Interpolation, understandably, can then no longer be trusted. This does not happen with our methods, which are always based on only two observations. \emph{Sapienti sat.} — From repeated experience I find method I the most suitable and most general of all.

All these methods apply only while the arc is still of moderate size. Once one has observations from 1 year or more, other methods are needed, which I cannot go into at length here. In that case it is generally inadvisable to base the elements on three complete observations. It is far more appropriate to use four longitudes and two latitudes. — If the observations already span \emph{several} years and the elements have already been determined \emph{apart from small details}, I consider the use of differential corrections, which can be based on any number of observations, the best means.
\par\nobreak\vskip6pt\nobreak\nointerlineskip\hbox to\linewidth{\hfil\rule{2.65cm}{0.4pt}\hfil}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{171}%
\pdfbookmark[1]{Table for the Correction to Noon}{en-mittags1811}
\fancyhead[L]{\small TABLE FOR THE CORRECTION TO NOON}
\begin{center}
{\small TABLE FOR THE CORRECTION TO NOON.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. April 1811.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, March 1811,\end{flushright}
The excellent tables for the correction to noon that Mr.~\textsc{von Zach} published in the \emph{January issue of the Monatl.\ Corresp.} prompt me to send you similar tables, which I calculated some time ago for my own use. I myself had calculated mine only at intervals of 5 minutes and for half intervals from 0 to 3 hours, since I very rarely observe equal altitudes at longer intervals. But an able student of mine, Mr.~\textsc{Gerling}, who pursues astronomy with good results, has taken great care to extend them tenfold. Mr.~v.~\textsc{Zach} seems to have introduced his auxiliary angle because the logarithms of their tangents, which are all one really needs, or rather the logarithm of the tangent of one of them, varies too sharply when the half interval is 6 hours. If we consider only the cases that occur most often, however, the tables can be made even easier to use by leaving out the auxiliary angles and keeping the declination and its change in place of the longitude of the Sun, since the former are just as easy to obtain from the ephemerides as the latter. I therefore use the following procedure.
\SourceLeaf{172}%

Let
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[$\delta$] be the declination of the Sun at noon,
\item[$\mu$] twice its daily change, that is, the change from the preceding day to the following day, taken as positive or negative according as the Sun moves from south to north or from north to south,
\item[$\varphi$] the altitude of the pole,
\item[$h$] half the interval (measured in apparent solar time).
\end{list}
Then, as is well known, the correction to noon in apparent solar time is
\[
-\mu\operatorname{tang}\varphi\frac h{15.48^{\mathrm{st.}}\sin15h}+\mu\operatorname{tang}\delta\frac h{15.48^{\mathrm{st.}}\operatorname{tang}15h}
\]
I now set
\[
\frac h{720^{\mathrm{st.}}\sin15h}=A,\qquad\frac h{720^{\mathrm{st.}}\operatorname{tang}15h}=B
\]
and include only $\log A$ and $\log B$ in my tables for the argument $h$. The correction to noon thus becomes
\[
-A\mu\operatorname{tang}\varphi+B\mu\operatorname{tang}\delta
\]

Three further points are worth noting.

1) One might wonder why I introduce the change over 48 hours. Strictly speaking, the change over 24 hours must be taken as the mean of the change since the preceding noon and the change up to the following noon. My procedure therefore saves a division by 2.

2) The correction to noon is given in apparent solar time. If the clock runs on mean time, one can safely use that correction as it stands. If it runs on sidereal time, the correction to noon must first be converted to sidereal time. It is enough to multiply it by $\frac{366}{365}$, or to add the constant 0.0012 to $\log A$ and to $\log B$.

3) For a given altitude of the pole, one could also enter $\log A+\log\operatorname{tang}\varphi$ directly in the table and save an addition.

Here is an example.

On 20 March I observed several pairs of equal solar altitudes for which the mean half interval was $1^{\mathrm{st.}}\ 43^{\prime}$.
\SourceLeaf{173}%

Here we have
\[
\mu=+2739^{\prime\prime};\qquad\delta=-7^{0}\ 26^{\prime}\ 4^{\prime\prime};\qquad\varphi=51^{0}\ 31^{\prime}\ 54^{\prime\prime}
\]
This gives
\begin{center}
\begin{tabular}{lr@{\qquad\qquad}lr}
$\log\mathrm{const.}$ & $0.0012$ & $\log\mathrm{const.}$ & $0.0012$\\
$\log A$ & $7.7394\,\mathrm n$ & $\log B$ & $7.6940$\\
$\log\mu$ & $3.4376$ & $\log\mu$ & $3.4376$\\
$\log\operatorname{tang}\varphi$ & $0.0999$ & $\log\operatorname{tang}\delta$ & $9.1156\,\mathrm n$\\\cline{2-2}\cline{4-4}
& $1.2781\,\mathrm n$ & & $0.2484\,\mathrm n$\\
Value & $-18^{\prime\prime}97$ & & $-1^{\prime\prime}77$\\
\end{tabular}
\end{center}
The correction to noon is therefore $-20^{\prime\prime}74$.

Mr.~\textsc{von Zach}'s tables require 11 lookups and mine only 7. If $\log\operatorname{tang}\varphi$ is taken as given, his require 10 and mine 6.
\clearpage\SourceLeaf{174}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{6pt}\fbox{\begin{minipage}{.83\linewidth}\centering
\emph{Table for the Correction to Noon.}\par\medskip
Argument: Half the interval.\par\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}

\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{175}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{6pt}\fbox{\begin{minipage}{.83\linewidth}\centering
\emph{Table for the Correction to Noon.}\par\medskip
Argument: Half the interval.\par\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
%

\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{176}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{6pt}\fbox{\begin{minipage}{.83\linewidth}\centering
\emph{Table for the Correction to Noon.}\par\medskip
Argument: Half the interval.\par\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
%

\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{177}%
\pdfbookmark[1]{Table for the Sun’s Coordinates}{en-sonnen1812}
\fancyhead[L]{\small TABLE FOR THE SUN’S COORDINATES}
\begin{center}
{\small TABLE FOR THE SUN’S COORDINATES.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
edited by Baron \textsc{von Zach}. January 1812.\par}
\medskip\hrule
\end{center}\medskip
I first proposed in 1804, and later perfected in the \emph{Theoria motus corporum coelestium}, a method for calculating the geocentric positions of celestial bodies by referring them \emph{directly} to the equator using three rectangular coordinates. It makes the work so much easier whenever \emph{many} positions have to be calculated that astronomers familiar with the subject have welcomed it and already used it widely. There are two cases in which \emph{many} geocentric positions have to be calculated. Either one wants to compare many observations of a celestial body made over a moderate interval with its elements, in order to determine the mean error of those elements as precisely as possible, or one wants to calculate the geocentric motion of a celestial body in advance to facilitate observations or for other purposes. In the latter case there is no need for very high precision. One does not aim to guarantee arcseconds, and perhaps cannot, but is content with whole arcminutes. It is here that an auxiliary table can make the method much easier still. If, as is permissible \emph{here}, one neglects the perturbations of the Sun’s longitude and of its distance from the Earth, and initially adopts
\SourceLeaf{178}%
fixed values for the eccentricity of the Earth’s orbit, the longitude of perigee and the obliquity of the ecliptic, the Sun’s three coordinates depend only on the mean solar longitude and are therefore easy to tabulate. I calculated such a table for my own use several years ago, taking the elements of the Sun’s orbit for 1800 as a basis and, for convenience, increasing the mean solar longitude by one decimal degree at a time. All that then remained was to add a table of the epochs of the argument at the beginning of each year and of its change for individual days, etc. The table was thus sufficiently accurate for a number of years, as long as the arguments of the Sun’s orbit still differed little from those of 1800. To make the table usable for more distant times as well, I calculated a further table of the secular changes in the coordinates brought about by the secular changes in the elements of the Sun’s orbit. In this way my table could serve for several centuries.

The simplest methods do not always suggest themselves first, and so it was here. If I had increased the arguments of the table by the Sun’s mean daily motion instead of by one decimal degree, the table would have been considerably easier to use. The coordinates given \emph{directly} in the table would then (apart from the secular changes) each have applied to a particular date in any given year, and \emph{all to the same hour}. The preliminary calculations for obtaining the arguments would thus have been almost entirely dispensed with. I therefore had the skilled Mr.\ \textsc{Wachter} recalculate the entire table on this principle. Since the year 1800 is now receding further and further from us, I also advised taking the elements for 1820 as the basis, so that for the time being there would be no need at all to take the table of secular changes into account for a number of years (approximately from 1810 to 1830). The arguments of the table thus proceed in increments of $59^{\prime}\ 8^{\prime\prime}33$, but are chosen (for ease of calculation) to start at a point other than 0 and to include the longitude of perihelion itself as one of their terms. I publish here this table, which Mr.\ \textsc{Wachter} has calculated with great care, and I believe that in doing so I am rendering a service to astronomers who carry out these calculations. It remains only for me to add a few words on how to use it.
\SourceLeaf{179}%

Table I gives the epoch, that is, the hours, etc., referred to the Paris meridian, for which Table II applies at the date given as its argument. One must therefore add the epochs in Table I to $0^{\mathrm h}$ on the date in question (only in the years 1792, 1793, 1796 and 1797 does addition become subtraction) to obtain the times for which Table II applies directly. When calculating ephemerides for planets and comets, it makes little difference which hours one chooses, so one can always arrange to use Table II directly without interpolation. Alternatively, to make the interpolation at least \emph{easy}, one can choose times $\frac12$, $\frac13$ or $\frac14$ of a day away from those for which the table applies directly.

If, on the other hand, one wants the Sun’s coordinates for a specified hour, one first subtracts the amount given by the table of epochs (which thus becomes an addition in the years 1792, 1793, 1796 and 1797) and enters Table II with the remainder.

\emph{Example.} The Sun’s coordinates are wanted for 1811 April 11 at $7^{\mathrm h}47^{\mathrm m}18^{\mathrm s}$ Paris mean time (the time of Mr.\ \textsc{von Zach}’s first observation of the comet, corrected for aberration). Thus we have
\begin{center}
\begin{tabular}{lr}
& April $11.\ 7^{\mathrm h}\ 47^{\mathrm m}18^{\mathrm s}=$ April $11.3245$\\
Epoch for 1811 & $.\quad.\quad.\quad1\quad5\quad7\quad26\quad.\quad.\quad.\quad.\quad.\quad.\quad1.2135$\\\cline{2-2}
& April $10\quad2\quad39\quad52=$ April $10.1110$
\end{tabular}
\end{center}
Mr.\ \textsc{Wachter}’s table then gives
\[
x=+9362.5,\qquad y=+3299.4,\qquad z=+1432.1
\]

The signs in Table III, which gives the secular changes in the coordinates, must be understood algebraically. They apply to the signed values rather than to their magnitudes. Thus, for a year \emph{after} 1820, the secular change increases the magnitude of a negative $x$. To take this into account in our example, we must also add the secular change multiplied by $-\frac9{100}$, giving
\[
\mathrm dx=+0.5,\qquad\mathrm dy=-0.1,\qquad\mathrm dz=-0.1
\]
hence
\[
x=+9363.0,\qquad y=+3299.3,\qquad z=+1432.0
\]
\SourceLeaf{180}%

Furthermore, the table gives all values for a mean Earth–Sun distance $=10000$, so in the usual notation
\[
x=+0.93630,\qquad y=+0.32993,\qquad z=+0.14320
\]
Mr.\ \textsc{von Lindenau} calculated
\[
x=+0.936308,\qquad y=+0.329822,\qquad z=+0.143148
\]

Clearly, one cannot vouch for more than four decimal places, and it would have been superfluous to give Table II to more decimal places, since the periodic perturbations can affect even the fourth decimal place by one or two units. But for \emph{the purpose} for which the table is intended, this accuracy is entirely sufficient, and the table cannot and should not apply when accuracy to within arcseconds is required.
\clearpage
\SourceLeaf{181}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}{.96\linewidth}\centering
\emph{Table for the Sun’s Coordinates.}

\medskip
Table I. The Epochs.

\medskip
\begingroup\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{3pt}
\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage
\SourceLeaf{185}%
\begin{center}
Table III.

\medskip\emph{The Secular Changes in the Sun’s Coordinates.}\medskip

%
\end{center}
\begin{center}\rule{0.18\linewidth}{0.4pt}\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{186}%
\pdfbookmark[1]{A New Prospect for Extending the Scope of Astronomy}{en-aussicht1813}
\fancyhead[L]{\small A NEW PROSPECT FOR ASTRONOMY}
\begin{center}
{\small A NEW PROSPECT\par
FOR EXTENDING THE SCOPE OF ASTRONOMY.\par}
\medskip\hrule\medskip
{\small Neues Göttingisches Taschenbuch zum Nutzen und Vergnügen für das Jahr 1813.\par
Göttingen, published by Heinrich Dieterich.\par}
\medskip\hrule
\end{center}\medskip
As far back as history reaches, the Earth has always been a restless arena of hostile passions. One people displaces another, only to give way to another in turn, sooner or later. One empire rises on the ruins of another. All human creations are destined to pass away, and the generations that the current of time happens to carry past them share in their blessing or curse. This perpetual change in all things on Earth is humbling and disheartening. Yet it lifts our spirits and cheers us to see the human mind steadily advancing in the realm of truth, nowhere more so than in astronomy, the most sublime of the natural sciences.

For two millennia we have watched the beautiful fruit of observation and deep reflection develop and grow amid the storms of the ages, tended by the loving hands of those devoted to astronomy. Each century passes on this precious inheritance for the next to add to. The heavenly one unveils more and more of her marvelous secrets. The stars have been counted. The seemingly immeasurable distance of the Sun and the bodies that circle it has been measured. Their orbits have been determined precisely, and a single, sublimely simple fundamental force fully explains all their intricate motions and all the varied phenomena that arise from them. Measured,
\expandafter\def\csname HistoricalNoteText13\endcsname{The observations of \textsc{Piazzi}, \textsc{Calandrelli} and \textsc{Brinkley} do give a small annual parallax for the bright star in Lyra. But the observations are still open to doubt, and the results do not agree. Moreover, \textsc{Bradley}’s observations yield no appreciable parallax at all for the same star.}%
\expandafter\def\csname HistoricalNoteText14\endcsname{By means of the transits of 1761 and 1769.}%
\expandafter\def\csname HistoricalNoteText15\endcsname{With the aid of the one small inequality in the Moon’s motion that depends on the solar parallax.}%
\SourceLeaf{187}%
indeed weighed, are the Earth, the Sun, the planets and the moons. The speed of a ray of light has been measured. The delusions that once frightened whole peoples have vanished. The heavenly one does not disdain to serve earthly affairs as well. She divides and counts out periods of time for us, surveys and maps countries and continents, and guides our ships safely across the ocean.

Our solar system has been the main stage of astronomy so far. For many centuries to come it will provide inexhaustible material for new investigations. Yet our solar system is far less in the universe than the Earth is in our solar system. It is a drop in the ocean. The host of fixed stars has so far been little more to us than a set of fixed points to which we refer our observations. We have only an inkling of their immense distances. The longest baseline with which we attempt to measure them, the diameter of the Earth’s annual orbit\HistoricalNote{13}, almost disappears by comparison. Yet let us keep hoping to gain some knowledge of these distances. In measuring the distance of the Sun, the small diameter of the Earth gave no direct measurement. Under favorable circumstances observers chose the nearer Venus instead{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{14}}, and ingenuity later found a way to use the distance of the Moon, which had long been known, as a yardstick for the distance of the Sun{\GaussNewcommand{\thefootnote}{***)}\HistoricalNote{15}}. Perhaps the very brightest of the fixed stars are not the ones nearest to us. What has so far never quite worked with those stars may succeed more readily with an inconspicuous star of much lower magnitude.

There are indeed good reasons for this conjecture. The so-called fixed stars, which include our Sun, are not fixed in the strict sense of the word. Even if they had all once been at rest at the same time, their effects on one another would have made it impossible for them to remain so. There is motion everywhere even in that countless host of fixed stars. Here time as well as space must be measured on a large scale.
\SourceLeaf{188}%
A century brings less change to their positions relative to one another than a day brings to the relative positions of the planets. Yet with the precision of our observations today we can already discern these changes over fifty or a hundred years in a considerable number of stars. Other conditions being equal, the changes will be most noticeable in the \emph{nearest} stars. Curiously enough, they are greater in some fainter stars than in stars of the first magnitude. \emph{Such} stars, more of which may yet be discovered, deserve especially careful observation for their annual parallax, that is, for the way their position changes with the Earth’s position in its orbit.

One star in particular deserves the closest attention in this respect. It is the star of the sixth magnitude in Cygnus, the Swan, which \textsc{Flamstead} designated by the number 61. Of all the stars in which a shift has so far been observed, this one shows the largest, 8 arcminutes and 52 arcseconds in a hundred years. So large a change in its position relative to us implies either very rapid actual motion through space or a comparatively smaller distance. We owe this important observation to Mr.\ \textsc{Bessel} in Königsberg, who was led to it by comparing \textsc{Bradley}’s observations of this star with observations made in the last years of the preceding century.

Another circumstance makes this star’s observed rapid motion much more interesting still. It is actually what is called a \emph{double star}. A good telescope shows that it consists of two stars that appear very close together (they are 20 arcseconds apart and differ little in brightness). The sky contains many such double stars. Until recently astronomers had always held that two stars appear double to us by chance alone, because they lie almost on a single straight line with us, so their distances from us may differ greatly. A few years ago Mr.\ \textsc{Herschel} was the first to challenge this view and argued that the stars in such pairs are actually close together in space and form a system of their own. \textsc{Herschel}’s reasons for this view are admittedly inconclusive. But even on the face of it, it is extremely unlikely
\SourceLeaf{189}%
that chance should have formed so many double stars with so small a separation. It is a much better bet that there is a real connection between them. Our star in the Swan now weighs heavily in favor of \textsc{Herschel}’s view. If the two stars have no further connection with each other, and they change their position in space or we change ours, we can expect with the highest probability that they will soon cease to appear to us as a double star. Small stars often appear in the sky near Jupiter. As the planet moves on, it seems to leave the stars behind. Only the satellites that are actually close to it keep it faithful company. Yet in 50 years our double star has moved across the firmament thirteen times as far as the distance between its two stars, and that distance itself has hardly changed. Only their alignment is less oblique now (in 1755 one was northeast of the other, and now it is almost due east). There can therefore hardly be any doubt that in them we have come to know a new wonder of the structure of the universe, a solar system in which two suns reign in place of one.

In the physical world nothing rules outright. Whatever rules always feels to some degree the effect of what it rules. Those two suns will rule over each other. The second will not orbit the first, and the first will not orbit the second. Both will orbit their common center of mass. The closer they are to each other and the more strongly they act on each other, the sooner they will complete such a mutual revolution. We will be able to judge how far apart they are if our hope that their distance from us can yet be measured proves well founded. Time will tell how long that revolution takes, perhaps only a few centuries. Then we will have taken a great step forward in our knowledge of the starry sky. We will be able to \emph{weigh} those stars, at least to determine their total mass if we cannot weigh them individually. The first step will be followed by others. But who can count the millennia that must first pass before our knowledge of the starry sky can amount to even a shadow of what we have long known about \emph{our} solar system, so vast and so small? And how much there still is to learn even there, always something new.
\begin{center}\rule{0.24\linewidth}{0.4pt}\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{190}%
\pdfbookmark[1]{Refraction Tables}{en-refraction1822}
\fancyhead[L]{\small REFRACTION TABLES}
\begin{center}
{\small REFRACTION TABLES.\par}
\medskip\hrule\medskip
{\small Sammlung von Hülfstafeln, edited by H.\ C.\ \textsc{Schumacher}.\par
First issue.\quad Copenhagen 1822.\par}
\medskip\hrule
\end{center}\medskip
On p.\ 32 \textsc{a} [186 of this volume] there follows a recasting, extremely convenient to use, of the part of \textsc{Bessel}’s table that is by far the most frequently used in practice, namely down to a zenith distance of $79^{0}$. which I owe to Court Councillor \textsc{Gauss}, who kindly communicated it to me. It requires five-place logarithm tables, from which one takes the logarithm of the tangent of the zenith distance. `If the zenith distance is denoted by $\zeta$, the logarithm of the refraction is
\[
=a+\log.\operatorname{tang}\zeta+\lambda b-c-10t
\]

Here $a$ is taken from the first table, $b$ from the second, and $c$ and $\lambda$ from the third. The symbol $t$ stands for the indoor thermometer reading in degrees \textsc{Réaumur} above the freezing point. The values $b$, $c$, and $10t$ are given in units of the $5^{\mathrm{th}}$ decimal place. At zenith distances below $45^{0}$, the factor $\lambda$ is omitted, and in place of $\lambda b$ one may take $b$ alone.'
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage\SourceLeaf{191}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRACTION TABLES.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Table I.\quad Argument: Barometer reading in Paris measure.
\medskip

{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{192}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRACTION TABLES.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Table I.\quad Argument: Barometer reading in Paris measure.
\medskip
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{193}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRACTION TABLES.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Table II.\quad Argument: Outdoor thermometer on the Réaumur scale.
\medskip
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{4pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{194}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRACTION TABLES.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Table II.\quad Argument: Outdoor thermometer on the Réaumur scale.
\medskip
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{6pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{195}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRACTION TABLES.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Table III.\quad Argument: Apparent zenith distance $=\zeta$.
\medskip
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{196}%
\pdfbookmark[1]{Gauss to Schumacher, 1 April 1843}{en-schumacher18430401}
\fancyhead[L]{\small GAUSS TO SCHUMACHER}
\begin{center}
{\small GAUSS TO SCHUMACHER.\par}
\medskip\hrule\medskip
{\small Astronomische Nachrichten edited by H.\ C.\ \textsc{Schumacher}.\par
Vol.\ 20.\ No.\ 474.\ p.\ 299.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, 1 April 1843.\end{flushright}
To determine a position at a given time from orbital elements, I prefer to use \textsc{Burckhardt}’s table to calculate the anomaly. It goes only as far as $163^{0}\ 45^{\prime}$ and therefore no longer suffices for the comet’s present position according to Mr.\ \textsc{Galle}’s elements. \textsc{Barker}’s table covers the whole range, but the laborious interpolation makes it very inconvenient for large anomalies. In such cases I usually use a particular procedure that you might be glad to hear about. If $M$ is the number with which one would enter \textsc{Barker}’s table (or, for larger values, with their logarithms), so that $M=\frac{\text{elapsed time}}{nq^{\frac32}}$ where $\log n=0{,}0398723$, I set $\log\frac{MM}{16875}=3P$ and try, using my small logarithm table and taking $A$ and $B$ in the sense used there, to satisfy the equation $3A+2B=3P$. This can always be done very quickly when $P$ is large. If $a$ is then the number corresponding to the logarithm $A$, setting the anomaly $=v$ gives
\[
\operatorname{tang}\tfrac12v=\BareRoot{(3a)}\quad\text{or}\quad
\log\operatorname{tang}\tfrac12v=\tfrac12(A+\log3)
\]

The logarithm of the radius vector can then. also be calculated very easily. One goes back into the first column with $A+\log3$, or $A+\log3=A^*$, and the corresponding quantity in the second column $=B^*$ follows, immediately giving the logarithm of the radius vector $=A^*+B^*+\log q$.

\SourceLeaf{197}%
At least for the first trials, it is somewhat easier to solve that equation indirectly, almost by inspection, in the form $C=P+\frac13B$. One can first look up $P$ in the third column, or set $P=C^{\prime}$ and set the corresponding quantity in the second column $=B^{\prime}$, then take $P+\frac13B^{\prime}=C^{\prime\prime}$ and the corresponding quantity from the second column of the table $=B^{\prime\prime}$, and then (where needed) take $P+\frac13B^{\prime\prime}=C^{\prime\prime\prime}$ and the corresponding $B^{\prime\prime\prime}$, and so on. The calculation comes to a halt very quickly. If the accuracy of five-figure logarithms is insufficient, \textsc{Matthiessen}’s table can be used to advantage here (I generally dislike using it because of the misplaced economy with which it was so needlessly printed). But I prefer to use it only after I have used the smaller table to find the two entries between which the final value of $A$ falls. I then prefer to use the equation in its original form $3A+2B=3P$.

\Needspace{9\baselineskip}
If, for example, the anomaly is to be determined for February $48.33333$, or for the time since perihelion $20^{\mathrm T}87663$, then according to \textsc{Galle}’s elements [Astr.\ Nachrichten vol.\ 20.\ No.\ 474 Berlin 25 March 1843]
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r@{\ }r@{\qquad}r@{\ }r}
$q^{\frac32}\ .\ .\ .\ .\ .\ .$&$7.0809490$&$20.87663\ .\ .\ .\ .$&$1.3196604$\\
$n\BareRoot{16875}\ .\ .$&$2.1534942$&&$9.2344432$\\\cline{1-2}\cline{4-4}
Const.\ logarithm $=$&$9.2344432$&&$2.0852172$\\[3pt]
&&Thus $3P=$&$4.1704344$\\
&&$P=$&$1.3901448$
\end{tabular}}
\end{center}
The small tables give
\[
\begin{array}{ll}
B^{\prime}=0.01806&\quad C^{\prime\prime}=1.39616\\
B^{\prime\prime}=0.01781&\quad C^{\prime\prime\prime}=1.39608
\end{array}
\]
which already settles the calculation and gives $A=1.37827$. \textsc{Matthiessen}’s table gives the more accurate value $A=1.3782739$. The calculation then proceeds as follows
\begin{center}
\begin{tabular}{r@{\ }l}
$A=$&$1.3782739$\\
$3\ .\ .\ .\ .\ .$&$0.4771213$\\\cline{2-2}
&$1.8553952$\\[3pt]
&$0.9276976=\log\operatorname{tang}\ 83^{0}\ 15^{\prime}\ 49^{\prime\prime}53$\\
\multicolumn{2}{r}{and the true anomaly $=\qquad166\ 31\ 39{,}06$}
\end{tabular}
\end{center}

\SourceLeaf{198}%
Furthermore, the corresponding values are
\begin{center}
\begin{tabular}{r@{\ }r}
$A^*=$&$1.8553952$\\
$B^*=$&$0.0060170$\\
$q\ .\ .\ .\ .$&$8.0539660$\\\cline{1-2}
Logarithm of the radius vector $=$&$9.9153782$
\end{tabular}
\end{center}

One can also see that this method is simply an indirect solution of the familiar cubic equation relating the tangent of half the anomaly to the area of the sector. At the same time, one can see that my logarithm table, or \textsc{Matthiessen}’s for more precise calculations, can be used in much the same way to find very easily all the real roots of \textit{any algebraic equation with at most three effective terms}, as I recently showed for the quadratic equation in the latest edition of \textsc{Vega}’s logarithm table.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{199}%
\pdfbookmark[1]{Gauss to Schumacher, 23 November 1847}{en-schumacher18471123}
\fancyhead[L]{\small GAUSS TO SCHUMACHER}
\begin{center}
{\small GAUSS TO SCHUMACHER.\par}
\medskip\hrule\medskip
{\small Astronomische Nachrichten edited by H.\ C.\ \textsc{Schumacher}.\par
Vol.\ 27.\ No.\ 625.\ p.\ 1.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, 23 November 1847.\end{flushright}
The second set of elements for Iris, printed in no.\ 615 of the A.\ N., was calculated by Prof.\ \textsc{Goldschmidt} just after 19 September. It continued to agree well with the observations in the following months (on 17 and 18 November the difference from Mr.\ \textsc{Rümcker}’s meridian observation was $16^{\prime\prime}$ in right ascension and $2^{\prime\prime}$ in declination). One is therefore justified in regarding the elements as already a close approximation. I accordingly asked Prof.\ \textsc{Goldschmidt} to use them to calculate the zodiac of Iris. I give the result of this work below, as it may make it easier to establish whether earlier observations were of the same object.

Taking another look on this occasion at the paper in which I gave the general method for determining the boundaries of such a zodiac 44 years ago, I see that I already indicated there the exceptional cases where the region on the celestial sphere in which a body orbiting the Sun according to \textsc{Kepler}’s laws can appear geocentrically has either no boundary at all or only \textit{one}, although in the first case the method gives a line that returns into itself and in the other two such lines. I also raised the question there of what, in such exceptional cases, these lines found by calculation actually
\SourceLeaf{200}%
mean. I confined myself to those hints at the time because going into more detail there would have been an hors d’oeuvre, and because I wanted to leave others the pleasure of working on a mathematical problem that I thought was not uninteresting. But I have heard of no one taking up the question in the long interval, during which it had quite slipped my mind. So I take this opportunity to set out at least the backbone of what is needed to answer it.

A geocentric position of the planet (or comet) in question is obtained by combining a point on its orbit with a point on the Earth’s orbit. But two, three, or four different combinations can also give the same geocentric position. To make this easier to picture, pass a plane through the Sun, perpendicular to the straight line that represents a given geocentric position on the celestial sphere. Project both the Earth’s orbit and the planet’s orbit orthographically onto this plane. Both projections are ellipses, or more generally conic sections, which will intersect either not at all, twice, or four times. A tangency is to be treated as the merging of two intersections. Each intersection represents a geocentric position that is either identical with the given one or opposite it on the celestial sphere, depending on whether the first or the second of the two points on the planet’s orbit and the Earth’s orbit whose projections coincide lies higher. Take the upper side of the projection plane to be the side on which the given geocentric position lies.

It is clear from this that if any point on the celestial sphere. is proposed as a possible geocentric position, there may be no way at all to obtain it as such a position, or there may be \textit{one}, two, three, or four ways. For a given planet, the whole surface of the celestial sphere thus falls into different regions. In general, the lines determined by the method I gave separate two regions of the sphere’s surface such that the points on one side can be geocentric positions in two more ways than those on the other side. The points on the dividing lines mark the transition. That is, they can be geocentric positions in \textit{one} more way than the points on one side and in \textit{one} fewer way than the
\SourceLeaf{201}%
points on the other side. It is also possible to give a criterion for deciding a priori on which side of the dividing line there are two more solutions than on the other side, though I will leave that aside for now.

The orbits of all planets known so far are such that the dividing lines found by the theory are always actual boundaries. There are two dividing lines that divide the celestial sphere into three regions. Two are isolated regions containing no geocentric positions at all. The third lies between them like a belt and contains all the geocentric positions. Every point inside the belt can be a geocentric position in two ways, and every point on its boundary in \textit{one} way.

But one can imagine hypothetical orbits (several comet orbits may be cases in point, though I have made no investigations so far) where two boundaries likewise divide the celestial sphere into three regions. One contains no geocentric positions at all, another contains the geocentric positions obtainable in two ways, and the third contains points that can be geocentric positions in four different ways.

Further variety arises when \textit{one} dividing line crosses itself once or twice, forming a single or a double loop. In the first case it cuts off two regions from the belt-shaped part, and in the second three, with respectively 4 and 0 or 4, 0, 4 ways of obtaining solutions.

An orbit that links with the Earth’s orbit like a link in a chain behaves differently again. In that case there is only \textit{one} connected boundary line and thus two separate regions of the surface. The points of one region can be geocentric positions in \textit{one} way, and those of the other in three ways.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup
\GaussNewcommand{\EarthSymbol}{\Earth}
\clearpage\thispagestyle{empty}\SourceLeaf{202}%
\pdfbookmark[0]{Observations and Calculations}{en-observations-calculations}\hypertarget{en-observations-calculations}{}\zlabel{en-observations-calculations}
\begin{center}
\vspace*{.22\textheight}
{\Large OBSERVATIONS\par}
\vspace{14mm}
AND\par
\vspace{14mm}
{\Large CALCULATIONS.\par}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{203}\null\par
\clearpage
%
%
\begingroup
\expandafter\def\csname HistoricalNoteText16\endcsname{[Handwritten remark.] On 31 Dec. already almost 11 degrees. Compare pp. 581 and 647. [P. 203 of this volume.]}
\clearpage\SourceLeaf{204}%
\pdfbookmark[1]{Further Report. Ceres. December 1801}{en-ceres180112}
\fancyhead[L]{\small [CERES.]}
\begin{center}
{\small FURTHER REPORT ON THE LONG-SUSPECTED NEW MAJOR PLANET OF OUR SOLAR SYSTEM.\par}
[CERES.]\par
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde, edited by Baron \textsc{von Zach}. Vol. III. December 1801.\par}
\medskip\hrule
\end{center}\medskip
\noindent —\quad —\quad —\par
The investigations and calculations that Dr.\ \textsc{Gauss} in Brunswick recently shared with us give us great hope of help and relief. At the same time they give us new grounds for thinking it highly probable that the new object discovered by \textsc{Piazzi} is indeed a planetary body moving between the orbits of Mars and Jupiter according to \textsc{Kepler}'s laws.

We are all the more eager to share his calculations because his new elliptical orbit differs considerably from the elliptical orbit of Dr.\ \textsc{Burckhardt} and the two circular orbits of Dr.\ \textsc{Olbers} and Father \textsc{Piazzi}, which we presented in previous issues along with the positions of the planet predicted from them. This month their positions may differ from \textsc{Gauss}'s by as much as 6 to 7 degrees in geocentric longitude. It is therefore important to pass these remarks on to practical astronomers as soon as possible. They will then learn that they \textit{must} extend the region of the sky in which they are to look for this new and elusive object by another 6 to 7 degrees to the east. For 1) according to Dr.\ \textsc{Gauss}'s calculation, \textsc{Piazzi}'s observations lie almost midway between perihelion and aphelion, whereas Drs.\ \textsc{Burckhardt} and \textsc{Olbers} had supposed them to lie near one or the other.

2) According to his calculation the eccentricity of the orbit is more appreciable than Father \textsc{Piazzi} believes. The longitudes predicted from his elliptical elements can therefore easily differ by 7 degrees\HistoricalNote{16} this month from those calculated under the circular hypotheses.

3) \textsc{Gauss}'s elements fully vindicate \textsc{Piazzi}'s observations and entirely clear them of the suspicion of inaccuracy that Drs.\ \textsc{Burckhardt} and \textsc{Olbers} had entertained when testing the observations by differences.

\textsc{Gauss}'s ellipse demonstrates all this. Astronomers will see from the accuracy with which it represents all of \textsc{Piazzi}'s observations how much confidence it must inspire. Dr.\ \textsc{Gauss} was led to these calculations by some investigations in physical astronomy
\SourceLeaf{205}%
that brought him to some additions of no small importance to the theory of determining the motion of celestial bodies in conic sections of every kind. He was kind enough to share some of these with us. We hope to entertain our astronomical readers with them on another occasion, since an account of them here would take us too far from our subject. We therefore confine ourselves to what bears directly on the investigation of the orbit of \textit{Ceres Ferdinandea}.

Dr.\ \textsc{Gauss} first chose the three observations of 2 and 22 January and 11 February to determine the orbit. He took these data exactly as given on p.\ 280 of the September issue of the M.\ C. Using a procedure of his own, he found the following elements as early as the fourth trial:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphelion $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$330^{\circ}\ 14^{\prime}\ 33^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad8\ 50$\\
Orbital inclination $\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 32\ 19$\\
Logarithm of the semimajor axis $\ .\ .$&$0.4381058$\\
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0832836$\\
\multicolumn{2}{l}{Epoch: 31 Dec. 1800 at mean noon in Palermo}\\
mean heliocentric longitude: $\ .\ .\ .$&$77^{\circ}\ 54^{\prime}\ 29^{\prime\prime}$\\[4pt]
\multicolumn{2}{c}{Hence:}\\[3pt]
greatest equation of the centre $\ .\ .\ .$&$9^{\circ}\ 32^{\prime}\ 57^{\prime\prime}$\\
semimajor axis $\ .\ .\ .\ .\ .\ .\ .\ .$&$2.74226$\\
sidereal period $\ .\ .\ .\ .\ .\ .$&$1658\frac23$ days\\
mean daily sidereal motion&$781^{\prime\prime}.355$
\end{tabular}}
\end{center}
These elements represent the two outer observations exactly and the middle one with an error of $2^{\prime\prime}$ in longitude and latitude. Due account was taken of aberration and precession.

After this first successful trial Dr.\ \textsc{Gauss} undertook a second calculation of the orbit. He left out the observations of 2 and 22 January and chose those of 1 and 21 January instead, along with the observation of 11 February, which he wished to keep so that the interval would be as long as possible. On the fourth hypothesis this calculation gave him the following elements:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
}
\end{center}
\Needspace{16\baselineskip}
With these elements all of \textsc{Piazzi}'s observations listed on p.\ 280 of the September issue agree as follows:
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}
\SourceLeaf{206}%
Excellent as this agreement is, Dr.\ \textsc{Gauss} himself considers it quite possible that his elements may depart considerably more from the true ones than they differ among themselves, since the portion of the orbit traversed is so small and amounts to only $9^{\circ}\ 15^{\prime}\ 35^{\prime\prime}$ from the first to the last observation. Yet since this orbit is \textit{possible}, if not \textit{highly probable}, practical astronomers have doubly good reason to take it into account in looking for this object and to choose it as their principal guide. None of the orbits tried and calculated so far brings all the observations into such close and exact agreement as this ellipse of \textsc{Gauss}.

We should also mention that in all these calculations Dr.\ \textsc{Gauss} allowed both for the one-minute misprint in the position of the Sun pointed out on p.\ 365 of the October issue and for a second misprint on 13 Jan., likewise in the longitude of the Sun. He took the latter longitude to be $9^{\mathrm z}\ 23^{\circ}\ 13^{\prime}\ 13.^{\prime\prime}8$.

This was how far Dr.\ \textsc{Gauss} had got in calculating the orbit of \textit{Ceres Ferdinandea} when he was kind enough to share his calculations with us. In the meantime we had received \textsc{Piazzi}'s paper together with his corrected observations, and we gave a faithful extract in the November issue. These changes were slight, the most substantial being the reduction of $15^{\prime\prime}$ in the right ascension for 11 Feb., and they made little difference to the preceding elements. Yet some more significant printing and calculation errors had crept into the reduction of these observations here and there. Since these errors could readily be removed and the elements soon improved accordingly, we sent Dr.\ \textsc{Gauss} all of \textsc{Piazzi}'s observations in the original Italian publication for this purpose. But he had already started to calculate a new orbit before receiving our letter. Slight as the deviations of his second set of elements from the observations already were, they still displayed a striking regularity, from which it could be predicted with certainty that the errors could be reduced considerably further. He tried it, and when he received the corrected observations that had been sent to him, as reduced and calculated by \textsc{Piazzi} himself, he had already done most of the work. He thought it best to finish it first, especially since he knew in advance that the longitude for 11 Feb. given by the new elements would be $6^{\prime\prime}$ smaller and would thus of itself come almost halfway toward the corrected observed value, which of course was still unknown to him. In this way he found the following \textit{third} set of elements:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphelion $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$326^{\circ}\ 53^{\prime}\ 50^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad1\ 44$\\
Orbital inclination $\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 36\ 21$\\
Logarithm of the semimajor axis $\ .$&$0.4414902$\\
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0819603$\\
Epoch $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$77^{\circ}\ 34^{\prime}\ 28^{\prime\prime}$\\[4pt]
\multicolumn{2}{c}{Hence also:}\\[3pt]
Greatest equation of the centre $\ .\ .\ .$&$9^{\circ}\ 23^{\prime}\ 57^{\prime\prime}$\\
Mean daily sidereal heliocentric motion&$772^{\prime\prime}275$\\
Daily tropical heliocentric motion $\ .$&$772.413$\\
Tropical period $\ .\ .\ .\ .\ .\ .$&$1677.8$ days
\end{tabular}}
\end{center}
These elements represent \textsc{Piazzi}'s observations, as reduced by us and listed on p.\ 280 of the September issue, as follows:
\expandafter\def\csname HistoricalNoteText17\endcsname{In \textsc{Piazzi}'s original observations on p.\ 565 of the November issue, the longitudes of the Sun on 13 January and 8 February are one minute too large. All geocentric latitudes are about $10^{\prime\prime}$ too small. This is undoubtedly because \textsc{Piazzi} used a different obliquity of the ecliptic in reducing his observations, probably that of $23^{\circ}\ 28^{\prime}\ 1^{\prime\prime}$ from the \textit{Conn.\ d.\ tems Année} IX.}
\SourceLeaf{207}%
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r|r}
1801&\multicolumn{2}{c|}{Calculated}&\multicolumn{2}{c}{Errors in}\\
&Longitude&Latitude&Longitude&Latitude\\\hline
January 1&$53^{\circ}\ 23^{\prime}\ 2^{\prime\prime}34$&$3^{\circ}\ 6^{\prime}\ 43^{\prime\prime}63$&$+4^{\prime\prime}04$&$+1^{\prime\prime}53$\\
2&$53\ 19\ 41.24$&$3\ 2\ 25.68$&$-3.06$&$+0.78$\\
3&$53\ 16\ 48.05$&$2\ 58\ 8.97$&$-10.35$&$-0.93$\\
4&$53\ 14\ 18.47$&$2\ 53\ 53.79$&$+2.97$&$-1.81$\\
10&$53\ 7\ 58.37$&$2\ 28\ 57.12$&$-0.73$&$-3.48$\\
13&$53\ 10\ 21.60$&$2\ 16\ 52.89$&$-16.00$&$-6.81$\\
14&$53\ 11\ 57.70$&$2\ 12\ 55.36$&$-3.50$&$-1.34$\\
19&$53\ 26\ 0.59$&$1\ 53\ 38.01$&$+1.39$&$-0.19$\\
21&$53\ 34\ 21.99$&$1\ 46\ 9.53$&$+0.69$&$+3.53$\\
22&$53\ 39\ 6.69$&$1\ 42\ 28.45$&$+4.89$&$+0.35$
\end{tabular}
\par\medskip
\begin{tabular}{r|r|r|r|r}
1801&\multicolumn{2}{c|}{Calculated}&\multicolumn{2}{c}{Errors in}\\
&Longitude&Latitude&Longitude&Latitude\\\hline
January 23&$53^{\circ}\ 44^{\prime}\ 14^{\prime\prime}08$&$1^{\circ}\ 38^{\prime}\ 49^{\prime\prime}44$&$-1^{\prime\prime}62$&$-2^{\prime\prime}66$\\
28&$54\ 15\ 17.11$&$1\ 21\ 5.91$&$+1.41$&$-0.99$\\
30&$54\ 30\ 9.76$&$1\ 14\ 15.12$&$+0.76$&$-0.88$\\
31&$54\ 38\ 6.44$&$1\ 10\ 52.81$&$-0.86$&$-1.79$\\
February 1&$54\ 46\ 23.22$&$1\ 7\ 32.54$&$+3.92$&$+1.64$\\
2&$54\ 54\ 59.71$&$1\ 4\ 14.30$&$+1.81$&$+3.80$\\
5&$55\ 22\ 44.30$&$0\ 54\ 31.72$&$+0.90$&$+2.82$\\
8&$55\ 53\ 17.01$&$0\ 45\ 6.65$&$-12.49$&$+1.63$\\
11&$56\ 26\ 34.10$&$0\ 35\ 58.96$&$-5.90$&$-3.94$
\end{tabular}}
\end{center}
The errors and corrections indicated by \textsc{Piazzi} now give the following changes. With the right ascension of 11 Feb. reduced by $15^{\prime\prime}$ and with $23^{\circ}\ 28^{\prime}\ 12^{\prime\prime}$ for the obliquity of the ecliptic, the longitude becomes $56^{\circ}\ 26^{\prime}\ 26^{\prime\prime}1$ and the latitude $35^{\prime}\ 59^{\prime\prime}7$. Thus the error in longitude is $+8^{\prime\prime}0$ and the error in latitude $-0^{\prime\prime}74$. In recalculating the reduction of right ascension and declination for those observations where \textsc{Piazzi}'s figures differ considerably from ours, Dr.\ \textsc{Gauss} found the longitude on 8 Feb. to be $55^{\circ}\ 53^{\prime}\ 17^{\prime\prime}7$. The error is therefore $-0^{\prime\prime}7$\HistoricalNote{17}. For the rest, and even for the longitude of 13 January, which differs so greatly in \textsc{Piazzi}, Dr.\ \textsc{Gauss} obtains the same results as we do. This particular observation deviates the most from both these latest elements and the preceding ones, and it cannot be represented exactly without forcing the other observations. Dr.\ \textsc{Gauss} therefore suspects that some small oversight occurred in connection with it. It is easy to see, moreover, that the other small corrections given by \textsc{Piazzi} (November issue, p.\ 573) make little difference to the accuracy with which the observations are represented by these latest elements.

Slight as all the errors are, Dr.\ \textsc{Gauss} nevertheless made a fourth attempt to increase the accuracy a little further. With these latest elements all the longitude errors in February are positive if \textsc{Piazzi}'s small corrections are also taken into account. Toward the end the latitude errors also tend mostly to one side. Dr.\ \textsc{Gauss} therefore sought new elements for which the calculated longitudes and latitudes in February would be somewhat smaller while the others would remain approximately the same. Though he has not compared these elements with all the observations, a comparison that is also in part entirely unnecessary, he believes he can say in advance that they strike a balance between the observations as far as possible, and that the errors for every observation (apart from those of 3 and 13 January) stay within $5^{\prime\prime}$ in longitude and latitude, cease to show any regularity and instead change sign quite irregularly. Dr.\ \textsc{Gauss} has good reason to doubt whether with \textit{the very same data} one could obtain \textit{noticeably closer} agreement using other elements. He emphatically does not mean to say or to be understood as saying that other, substantially different elements could not give similar agreement, especially if somewhat different determinations for the Sun were used in this delicate calculation, where even a few seconds make a perceptible difference. Thus \textsc{Piazzi}'s longitude of the Sun in February differs from ours by half a minute, although here, close to quadrature, the influence of the Sun's longitude is smaller than in other positions. Dr.\ \textsc{Gauss} therefore thinks it might be useful to determine the errors in the
\SourceLeaf{208}%
solar tables for these times from very accurate observations and to improve the positions of the Sun accordingly. This \textit{fourth} set of elements is as follows:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphelion $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$326^{\circ}\ 27^{\prime}\ 38^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad0\ 44$\\
Inclination $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 36\ 57$\\
Logarithm of the semimajor axis $\ .$&$0.4420527$\\
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0825017$\\
Epoch 1800 31 Dec. $\ .\ .\ .\ .\ .\ .\ .$&$77^{\circ}\ 36^{\prime}\ 34^{\prime\prime}$\\[4pt]
\multicolumn{2}{c}{Hence:}\\[3pt]
greatest equation of the centre $\ .\ .\ .\ .$&$9^{\circ}\ 27^{\prime}\ 41^{\prime\prime}$\\
\multicolumn{2}{l}{mean daily heliocentric tropical motion}\\
$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$770^{\prime\prime}914$
\end{tabular}}
\end{center}
From these elements Dr.\ \textsc{Gauss} has calculated in advance the following positions of \textit{Ceres Ferdinandea}. The time is mean time for midnight in \textit{Palermo}.
\begin{center}
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|r|r|r|r|r}
1801&\shortstack{Geocentric\\longitude}&\shortstack{Geocentric\\latitude\\north}&\shortstack{Logarithm\\of the distance\\from $\Earth$}&\shortstack{Logarithm\\of the distance\\from $\odot$}&\shortstack{Ratio of\\apparent\\brightness}\\\hline
November 25&$5^{\mathrm z}\ 20^{\circ}\ 16^{\prime}$&$9^{\circ}\ 25^{\prime}$&$0.42181$&$0.40468$&$0.6102$\\
December 1&$5\ 22\ 15$&$9\ 48$&$0.40940$&$0.40472$&$0.6459$\\
7&$5\ 24\ 7$&$10\ 12$&$0.39643$&$0.40479$&$0.6855$\\
13&$5\ 25\ 51$&$10\ 37$&$0.38296$&$0.40488$&$0.7290$\\
19&$5\ 27\ 27$&$11\ 4$&$0.36902$&$0.40499$&$0.7770$\\
25&$5\ 28\ 53$&$11\ 32$&$0.35468$&$0.40512$&$0.8295$\\
31&$6\ 0\ 10$&$12\ 1$&$0.34000$&$0.40528$&$0.8869$
\end{tabular}}
\end{center}
If anyone wishes to calculate the position of the planet more precisely from these elements, or for a longer period, we add the following formulas for this purpose:

\begin{center}1) To calculate the equation of the centre $=M$\end{center}
\[
\begin{aligned}
M={}&-34005^{\prime\prime}494\ \mathrm{Sin.\ Anom.\ med.}\\
&+1750^{\prime\prime}951\ \mathrm{Sin.}\ 2\ \mathrm{A.\ m.}-124^{\prime\prime}951\ \mathrm{Sin.}\ 3\ \mathrm{A.\ m}\\
&+10^{\prime\prime}192\ \mathrm{Sin.}\ 4\ \mathrm{A.\ m.}-0^{\prime\prime}901\ \mathrm{Sin.}\ 5\ \mathrm{A.\ m.}\\
&+0^{\prime\prime}083\ \mathrm{Sin.}\ 6\ \mathrm{A.\ m.}
\end{aligned}
\]
\begin{center}2) For the radius vector $=r$\end{center}
\[
\begin{aligned}
r={}&2.776695+0.2373586\ \mathrm{Cosin.\ Anom.\ med.}\\
&-0.0093752\ \mathrm{Cosin.}\ 2\ \mathrm{A.\ m.}\\
&+0.0005789\ \mathrm{Cosin.}\ 3\ \mathrm{A.\ m.}\\
&-0.0000423\ \mathrm{Cosin.}\ 4\ \mathrm{A.\ m.}\\
&+0.0000034\ \mathrm{Cosin.}\ 5\ \mathrm{A.\ m.}\\
&-0.0000003\ \mathrm{Cosin.}\ 6\ \mathrm{A.\ m.}
\end{aligned}
\]
\[
\text{Or:}\quad r=\frac{7.60570}{2.767278\pm0.2283053\ \mathrm{Cosin.\ Anom.\ ver.}}
\]
\begin{center}3) For the heliocentric latitude $=\lambda$.\end{center}
\[
\mathrm{Log.\ Sin.}\ \lambda=9.2653438+\mathrm{Log.\ Sin.\ Arg.\ Latit.}
\]
\begin{center}4) To reduce the heliocentric longitude to the Earth's orbit $=\varepsilon$.\end{center}
\[
\begin{aligned}
\alpha)&\quad\mathrm{Log.\ Tang.}\ \varphi=9.9925025+\mathrm{Log.\ Tang.\ Arg.\ Latit.}\\
\beta)&\quad\varepsilon=\mathrm{Arg.\ Latit.}-\varphi.
\end{aligned}
\]
\begin{center}5) For the reduction of the radius vector, or the shortened distance $=\rho$.\end{center}
\[
\rho=\mathrm{Cosin.\ Latit.\ helioc.}\times\mathrm{Distant.\ vera.}
\]
\begin{center}Or for the logarithm of the shortening itself $=\mathrm{Log.}\ \mu$.\end{center}
\[
\mathrm{Log.}\ \mu=10.000000-\mathrm{Log.\ Cosin.\ Latit.\ helioc.}
\]
\begin{center}6) For the aberration of light in longitude, latitude, right ascension and declination $=a$.\end{center}
\[
\begin{aligned}
\mathrm{Log.}\ a={}&\pm\mathrm{Log.\ Dist.}\ \text{à}\ \Earth+\mathrm{Log.\ mot.\ horar.\ geoc.}\\
&+\mathrm{Log.}\ 7.751007.
\end{aligned}
\]

\SourceLeaf{209}%
We conclude this report with a remark of Dr.\ \textsc{Gauss} on the inclination of the orbit of \textit{Ceres}, the magnitude of which struck many astronomers. He agrees entirely with some astronomers that no physical reason entitles us to expect all bodies in our solar system with nearly circular orbits also to be slightly inclined to the ecliptic. Yet it seems to him that the paradox would be considerably diminished and that the analogy could still be preserved to some extent if this planet's orbit were referred to its proper reference plane, namely the Sun's equator, as \textsc{La Place} did for the orbits of the satellites of Uranus (\textit{A.\ G.\ E.}\ vol.\ II, p.\ 259). If we compare the orbital planes of all the planets with one another, it then turns out that the orbit of \textit{Ceres} has a greater inclination to the Earth's orbit than to the orbit of any other planet. So when we compare the orbit of \textit{Ceres} with the Earth's orbit, we are comparing the two very extremes of our solar system. If, however, we imagine a plane lying approximately midway among the orbital planes of all \textit{eight} planets, the inclinations to that plane are all small enough. It seems quite remarkable that the Sun's equator itself lies approximately in such a position, with only the qualification that the orbits of \textit{Ceres}, Venus and Mercury are the least inclined to it, by about 3 to 4 degrees, whereas the Earth's orbit is the most inclined.
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES.]}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Further Report. Ceres. February 1802}{en-ceres180202}
\begin{center}
{\small FURTHER REPORT ON THE NEW MAJOR PLANET.\par}
[CERES.]\par
\medskip\hrule\medskip
Monatliche Correspondenz. February 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad “The agreement of the declinations in \textsc{Piazzi}'s observations, both with one another and with the calculation, really is admirable, and it is precisely this that strengthens my hope that my elements will be accurate enough for us to find it. For it is precisely the latitude observations, which depend most on the declinations, that have the greatest influence on the agreement of the elements. A change of $20^{\prime\prime}$ in latitude, if applied positively to the outer observations and negatively to the middle ones, or the other way around, would change the ellipse completely. Another remark goes with this one. It will gain its full value only when the recovery has succeeded and confirmed the elements derived from the observations. In that event we will owe the recovery chiefly to the large inclination of the orbit. If the orbit coincided with the ecliptic, we would probably have to give up on the recovery. At any rate, after a year the uncertainty in longitude would be extraordinarily large and might amount to a couple of signs, although this zone would then have hardly any width at all. It is easy to see why. In that case four longitudes would be needed to determine the ellipse, so that two outer observations and one middle observation could be satisfied perfectly by infinitely many ellipses, and perhaps also by parabolas and hyperbolas. Given the short series of observations, it is easy to see
\SourceLeaf{210}%
that elements representing two outer observations and one middle observation can also depart little from the whole series. Thus the conic section would be almost entirely undetermined...”

Now that \textit{Ceres} has been recovered, it is evident how sound Dr.\ \textsc{Gauss}'s judgment was in this matter, and the close agreement of his elements with the present observations confirms it. Indeed, without Dr.\ \textsc{Gauss}'s ingenious efforts and calculations we might not have found \textit{Ceres} again. The greater and finer share of the credit therefore belongs to him. The worthy Dr.\ \textsc{Olbers} is also of this opinion. He writes to the editor, “You will have noticed with pleasure how closely Dr.\ \textsc{Gauss}'s ellipse agrees with the observations of \textit{Ceres}. Do tell this worthy scholar, with an expression of my very special esteem. Without his laborious investigations into the elliptical elements of this planet, we might not have recovered it at all. I, at least, would not have looked for it so far to the east.”
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTS V--VII.]}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Further Report. Ceres Ferdinandea. March 1802}{en-ceres180203}
\begin{center}
{\small FURTHER REPORT ON THE NEW MAJOR PLANET.\par}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol.\ V. pp.\ 263—282. March 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad “I cannot help mentioning here, writes this distinguished scholar [\textsc{Gauss}], what a benefit it has been to astronomy on this occasion to have a journal like the M.\ C.\ How lukewarmly and indifferently would \textsc{Piazzi}'s discovery have been received if you had not gathered all the reports about it in your journal, circulated them as quickly as possible, aroused general interest, weighed the arguments for and against, and made it as probable as could be that this object was a planet. Probably only a few astronomers would have taken the trouble to look for it again, since even the teacher and master of all present-day astronomers had so strongly doubted the new planet only a short time before?” —\quad —\quad —

—\quad —\quad In the December issue of last year, p.\ 646 [p.\ 203 of this volume], we gave our readers all the orbital elements that Dr.\ \textsc{Gauss} had calculated in succession and improved up to the \textit{fourth time} on the basis of \textsc{Piazzi}'s observations. Dr.\ \textsc{Gauss} later made the following small changes to this \textit{fourth} set of elements:
\begin{quote}
$\AscendingNode\ 81^{\circ}\ 0^{\prime}\ 13^{\prime\prime}39$, aphelion $326^{\circ}\ 27^{\prime}\ 41^{\prime\prime}93$, epoch $77^{\circ}\ 36^{\prime}\ 38^{\prime\prime}35$, inclination $10^{\circ}\ 37^{\prime}\ 1^{\prime\prime}98$.
\end{quote}
The rest remained as it was. —\quad —

—\quad —\quad —\quad In the preceding February issue, p.\ 178, we already mentioned that before \textit{Ceres} was found, Dr.\ \textsc{Gauss} had sent us an orbit of this planet improved for the \textit{fifth time}. So we wish for now to acquaint our astronomical readers with this orbit as well, for the historical record. Dr.\ \textsc{Gauss} subjected \textsc{Piazzi}'s observations to a repeated, careful calculation of the elliptical orbit, taking the most precise account of nutation, aberration and parallax. This yielded the following fifth set of elements:
\SourceLeaf{211}%
\begin{center}
(V)\par\smallskip
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphelion $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$324^{\circ}\ 37^{\prime}\ 11^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$80\ 59\ 12$\\
Inclination $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 37\ 9^{\prime\prime}55$\\
Logarithm of the semimajor axis&$0.4446804$\\
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0879111$\\
mean daily heliocentric mean motion&$763^{\prime\prime}950$\\
Epoch 1800 31 December $\ .\ .\ .\ .$&$78^{\circ}\ 5^{\prime}\ 16^{\prime\prime}6$
\end{tabular}}
\end{center}
It would be superfluous to show here how well these elements agree with \textsc{Piazzi}'s observations, which Dr.\ \textsc{Gauss} had calculated with the greatest care and represented to within a couple of seconds.

When I told Dr.\ \textsc{Gauss} the good news that the long-awaited \textit{Ceres} had been found and sent him my first three observations of it, the first thing he did on receiving them was to calculate them at once from his V\textsuperscript{th} elements given above. For the first observation, on 7 December, he found an error in right ascension of $+24^{\prime}\ 8^{\prime\prime}$; for the second, on 11 January, one of $+30^{\prime}\ 53^{\prime\prime}$; for the third, on 16 January, one of $+31^{\prime}\ 53^{\prime\prime}$. By a rough calculation with his IV\textsuperscript{th} (improved) elements, the deviations in the same order are $+14\frac12$ minutes $+19\frac34$ minutes $+20\frac12$ minutes. Dr.\ \textsc{Gauss} takes it to be a coincidence that these IV elements come somewhat closer to the truth than the V\textsuperscript{th}; perhaps it is also partly due to the effect of planetary perturbations on \textsc{Piazzi}'s observations, especially on the latitudes. As far as Dr.\ \textsc{Gauss} could tell from the first two observations by \textsc{Olbers}, which he had received in the meantime, the latitudes agreed with both sets of elements to within a couple of minutes, and the difference in declinations was mainly just a consequence of the differences in longitude. Before receiving further observations from me, however, Dr.\ \textsc{Gauss} could not resist the temptation to make a provisional correction to his elements. He used my two right ascensions of 7 December and 16 January and thus found the following VI\textsuperscript{th} elements after a calculation carried out with all possible care. Such care was all the more necessary since the slightest error would have made the whole work useless.
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l l}
Epoch 1801 Palermo meridian $\ .\ .$&$77^{\circ}\ 24^{\prime}\ 55^{\prime\prime}9$\\
—\quad1802\quad—\quad— $\ .\ .$&$155\ 33\ 35.1$\\
Mean daily tropical motion&$770^{\prime\prime}7376$\\
Tropical period $\ .\ .\ .\ .\ .\ .$&1681 days 12 hr. 9 min.\\
Logarithm of the semimajor axis&$0.4421189$
\end{tabular}
\par\smallskip
$\left.\begin{array}{lr}
\text{Aphelion}\ .\ .\ .\ .\ .\ .\ .\ .\ .&326^{\circ}\ 14^{\prime}\ 45^{\prime\prime}\\
\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&80\ 58\ 55
\end{array}\right\}\quad\begin{gathered}
\text{31 December 1800,}\\
\text{assumed fixed with respect to the stars}
\end{gathered}$
\par\smallskip
\begin{tabular}{l r}
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.08086253$\\
greatest equation of the centre $\ .\ .\ .$&$9^{\circ}\ 16^{\prime}\ 23^{\prime\prime}$\\
Inclination $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 37\ 51$
\end{tabular}}
\end{center}
It was in the nature of the method used in this calculation that these elements represent \textsc{Piazzi}'s observations almost as precisely as the V\textsuperscript{th} elements. But it was not to be expected that this first improvement would bring the errors in the two new observations from half a degree down to zero at once. Still, when Dr.\ \textsc{Gauss} had calculated from these new elements the two right ascensions on which they were based, he found the agreement closer than he had hoped. The error in the first observation was only $+3^{\prime\prime}0$, and in the last it was $+9^{\prime\prime}9$. Dr.\ \textsc{Gauss} had also calculated from these elements three new observations of mine that I had sent him in the meantime, and he found the following agreement in right ascension.

\GaussNewcommand{\CeresSymbol}{\Ceres}
\SourceLeaf{212}%
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r}
\multicolumn{2}{c|}{Seeberg}&\shortstack{Calculated\\R.A. $\Ceres$}&Difference&\shortstack{Calculated\\declination}\\\hline
1801 December&7&$178^{\circ}\ 33^{\prime}\ 33^{\prime\prime}6$&$+3^{\prime\prime}0$&$11^{\circ}\ 47^{\prime}\ 33^{\prime\prime}$ N\\
1802 January&11&$186\ 46\ 9.3$&$+19.3$&$11\ 15\ 41$\\
—&; 16&$187\ 28\ 3.1$&$+9.9$&$11\ 26\ 40$\\
—&22&$188\ 6\ 45.9$&$+20.1$&$11\ 45\ 18$\\
—&25&$188\ 21\ 6.5$&$+27.3$&$11\ 56\ 49$
\end{tabular}}
\end{center}
Since the only latitudes used to determine these elements were \textsc{Piazzi}'s, all of which lie very close to the node, we cannot yet expect great precision in the inclination. Still, after a rough calculation using \textsc{Olbers}'s declinations, Dr.\ \textsc{Gauss} believes the inclination is likely to be in error by scarcely more than a minute. This is also further evidence of the excellent quality of \textsc{Piazzi}'s declinations.

These VI\textsuperscript{th} elements will still need considerable improvement later. The farther apart the observations are, the more certain the improvements will be than if Dr.\ \textsc{Gauss} were already to fit his elements as closely as possible to the observations now available. Yet Dr.\ \textsc{Gauss} is so skilled and tireless a calculator that finding new elements seems to cost him no effort at all. Before I knew it, and before I had sent him my observation of 26 January, he surprised me with a VII\textsuperscript{th} orbit of \textit{Ceres}. For this he used, in place of my observation of the 16th, the one of 25 January and so obtained the following (VII) elements.
\begin{center}
(VII)
\par\smallskip
{\small
$\text{Epoch 1801}\ \left\{
}
\end{center}
Here again only \textsc{Piazzi}'s latitudes were used. These elements also represent all the Palermo observations as precisely as possible, and now agree more closely with my observations as well, as the following comparison shows:
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}
\expandafter\def\csname HistoricalNoteText18\endcsname{To leave nothing undone here either that might help us observe this planet for as long as possible and attain the greatest possible accuracy, we will now, while there is still time, try to determine very precisely in advance all the stars that will lie in that part of the apparent orbit of \textit{Ceres} where the planet can no longer be observed in the meridian and can be observed at its western quadrature only with equatorial instruments or parallactic telescopes. These observations also deserve greater attention because they will be the most favorable for determining the \textit{radius vector}.}
\SourceLeaf{213}%
It would be easy for Dr.\ \textsc{Gauss} to make the small difference above between the calculation and all my observed right ascensions to date disappear entirely. But we can now hope that improving these elements will give us a greater degree of accuracy almost every week, and in any case they are accurate enough to find \textit{Ceres} for a long time. So Dr.\ \textsc{Gauss} himself believes it best for now to continue comparing the observations with \textit{one and the same set of elements} for a while longer and, in particular, to wait for a somewhat larger number of accurate declinations. Even the small discrepancy shown by the table above, together with the insufficient number of reliable declinations, already shows that it is too soon for a fur-further correction of the VII elements. Moreover, the orbit of \textit{Ceres} is no perfect ellipse because of the perturbations it suffers from the action of the other planets. These perturbations must first be calculated before the \textit{true} elliptical orbit can be obtained. —\quad —\quad —\quad Nevertheless, as things now stand, with \textit{Ceres} having already traversed almost a quarter of its orbit, Dr.\ \textsc{Gauss} flatters himself that the difference between these VII elements and the true elements of the orbit is likely to be small. With all the observations we may still hope for this year before \textit{Ceres} becomes invisible\HistoricalNote{18}, he hopes to bring these elements to such a degree of accuracy that, when one calculates back 44 years with them to \textsc{Mayer}'s observations, one should be unable to miss by as much as a degree in longitude and should miss by only a few minutes in latitude. If \textit{Ceres} should fail to turn up in any older star catalogue as \textit{Uranus} did, we will of course learn its mean motion more accurately only by degrees, and for a long time there will still be something to add and improve each year. —\quad —\quad —

To help our astronomical readers find \textit{Ceres} in the future as well, we give them here another short \textit{ephemeris} of its course for the next two months, which Dr.\ \textsc{Gauss} calculated from his latest and VII elements. In April these positions will hopefully differ from the sky by no more than a minute.
\begin{center}
Positions of \textit{Ceres} in March and April 1802 at midnight, mean Seeberg time.
\par\smallskip
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A. $\Ceres$\\in degrees}&Decl.&R.A. in time\\\hline
March&1&$186^{\circ}\ 41^{\prime}$&$15^{\circ}\ 30^{\prime}$ N&$12^{\mathrm u}\ 26^{\mathrm m}\ 45^{\mathrm s}$\\
&4&$186\ 11$&$15\ 50$&$12\ 24\ 45$\\
&7&$185\ 39$&$16\ 10$&$12\ 22\ 36$\\
&10&$185\quad5$&$16\ 29$&$12\ 20\ 18$\\
&13&$184\ 28$&$16\ 47$&$12\ 17\ 53$\\
&16&$183\ 51$&$17\quad4$&$12\ 15\ 24$\\
&19&$183\ 13$&$17\ 19$&$12\ 12\ 50$\\
&22&$182\ 34$&$17\ 33$&$12\ 10\ 15$\\
&25&$181\ 55$&$17\ 44$&$12\quad7\ 40$
\end{tabular}
\par\smallskip
\begin{tabular}{r r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A. $\Ceres$\\in degrees}&Decl.&R.A. in time\\\hline
March&28&$181^{\circ}\ 17^{\prime}$&$17^{\circ}\ 54^{\prime}$ N&$12^{\mathrm u}\quad5^{\mathrm m}\quad7^{\mathrm s}$\\
&31&$180\ 39$&$18\quad1$&$12\quad2\ 37$\\
April&3&$180\quad3$&$18\quad6$&$12\quad0\ 12$\\
&6&$179\ 29$&$18\quad9$&$11\ 57\ 54$\\
&9&$178\ 56$&$18\ 10$&$11\ 55\ 45$\\
&12&$178\ 26$&$18\quad9$&$11\ 53\ 46$\\
&15&$177\ 59$&$18\quad5$&$11\ 51\ 57$\\
&18&$177\ 35$&$17\ 59\frac12$&$11\ 50\ 20$
\end{tabular}}
\end{center}
Dr.\ \textsc{Gauss} adds to these ephemerides the following important remarks derived from them:

“The planet's opposition falls on the afternoon of 17 March. That will be the best time to observe it. Shortly before opposition it has reached its least distance from the Earth
\SourceLeaf{214}%
$=1.6025$. At about the same time (a little earlier) it attains its greatest northern geocentric latitude $=17^{\circ}\ 9^{\prime}$, and a little later its fastest retrograde motion, about 13 min. of right ascension per day. The northern declination continues to increase until the beginning of April; about 9 April the motion will turn south again.” —\quad —\quad —
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTS VII.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Further Report. Ceres Ferdinandea. April 1802}{en-ceres180204}
\begin{center}
{\small FURTHER REPORT ON THE NEW MAJOR PLANET.\par}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz Vol. V. pp.\ 379—404. April 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad \textsc{Gauss}'s elliptic orbit VII for the \textit{new planet} [p.\ 207 of this volume] continues to agree closely with our ongoing observations of this planetary body, as the following calculation and comparison by Dr.\ \textsc{Gauss} amply demonstrate.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{\shortstack{Seeberg\\1802}}&\shortstack{Calculated\\right ascension\\$\Ceres$}&Difference&\shortstack{Calculated\\northern\\declination}&Difference\\\hline
February&19&$187^{\circ}\ 58^{\prime}\ 23^{\prime\prime}8$&$-4^{\prime\prime}1$&$14^{\circ}\ 20^{\prime}\ 24^{\prime\prime}0$&$+21^{\prime\prime}1$\\
—&26&$187\quad7\ 34.4$&$+1.0$&$15\quad9\ 20.1$&$+25.8$\\
—&27&$186\ 58\ 53.2$&$+5.8$&$15\ 16\ 20.2$&$+26.3$\\
—&28&$186\ 49\ 51.9$&$+3.7$&$15\ 23\ 19.1$&$+18.1$\\
March&1&$186\ 40\ 31.4$&$+3.5$&$15\ 30\ 16.0$&$+34.9$\\
—&2&$186\ 30\ 52.2$&$+3.3$&$15\ 37\ 10.6$&$\ .\ .\ .$\\
—&3&$186\ 20\ 55.1$&$+2.6$&$15\ 44\quad2.0$&$+19.7$
\end{tabular}}
\end{center}
The right ascensions therefore remain in excellent agreement, and the error in declination seems to have changed little, if at all. With the observation of 1 March left out, its mean over five observations would be $+22^{\prime\prime}$. —\quad —\quad —

Oberamtmann Dr.\ \textsc{Schröter} continues to observe the diameter of \textit{Ceres} regularly. Here are some of his observations, which Dr.\ \textsc{Gauss} calculated and was kind enough to share with us.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r l r l r}
\multicolumn{3}{c}{Apparent diameter}&\multicolumn{2}{c}{\shortstack{Calculated diameter\\at distance 1.}}\\[5pt]
1802 January 10&$\ .\ .\ .\ .$&$2^{\prime\prime}500$&$\ .\ .\ .\ .\ .\ .$&$5^{\prime\prime}16$\\
25&$\ .\ .\ .\ .$&$2.514$&$\ .\ .\ .\ .\ \raisebox{.5ex}{.}\ .$&$4.77$\\
26&$\ .\ .\ .\ .$&$2.687$&$\ .\ .\ .\ .\ .\ .$&$5.07$\\
28&$\ .\ .\ .\ .$&$2.774$&$\ .\ .\ .\ .\ .\ .$&$5.18$\\
31&$\ .\ .\ .\ .$&$2.930$&$\ .\ .\ .\ .\ .\ .$&$5.38$\\
February 5&$\ .\ .\ .\ .$&$3.120$&$\ .\ .\ .\ .\ .\ .$&$5.59$\\
10&$\ .\ .\ .\ .$&$3.342$&$\ .\ .\ .\ .\ .\ .$&$5.90$
\end{tabular}}
\end{center}
\SourceLeaf{215}%

The mean would be $5^{\prime\prime}29=0.308$ of the Earth, or 529 geographical miles, including the. atmospheric haze. According to \textsc{Schröter}'s measurement of the sharply bounded disk, its diameter would be only $3^{\prime\prime}44$ at distance $=1$, so almost exactly $\tfrac15$ of the Earth's diameter, or considerably smaller than our Moon. No wonder, then, that such a little planet remained hidden from us for so long!

Since \textsc{Gauss}'s ellipse VII for the orbit of \textit{Ceres} still represents the observations of this planet fairly accurately, we are giving our astronomical readers, while there is still time, a continuation of the \textit{ephemeris} of its motion for the next three months. Dr.\ \textsc{Gauss} very kindly undertook the calculation. It is hard to believe that \textit{Ceres} will remain visible until then. Already, on 27 and 28 March, we are noticing such a rapid change in the light of this planet that we are inclined to attribute it to causes quite different from the state of our atmosphere or the planet's distance from the Earth. Still, for astronomers equipped with equatorial and parallactic instruments who wish to leave nothing untried, this will make the increasingly difficult search for Ceres considerably easier.
\begin{center}
Positions of \textit{Ceres} in April, May and June 1802 at midnight, mean Seeberg time.\par\medskip
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
}
\end{center}

\textit{Ceres} comes to a standstill and resumes direct motion on 2 May in longitude at $5^{\mathrm z}\ 19^{\circ}\ 45^{\prime}$, and on 9 May in R.A. at $176^{\circ}\ 15^{\prime}$. This time the retrograde motion amounts to $13^{\circ}\ 10^{\prime}$ in longitude and lasts 92 days. In R.A. it amounts to $12^{\circ}\ 27^{\prime}$ and lasts 93 days. Dr.\ \textsc{Gauss} calculated the relative brightness of the planet as follows, disregarding the magnitude of the phase.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
%
}
\end{center}
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTS VII.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\SourceLeaf{216}%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Further Report. Ceres Ferdinandea. May 1802}{en-ceres180205}
\begin{center}
{\small FURTHER REPORT ON THE NEW MAJOR PLANET.\par}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. V. pp.\ 462—481. May 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad Through 3 March our observations agreed with \textsc{Gauss}'s elements, as we reported in the previous issue, p.\ 389 [p.\ 209 of this volume]. Since then Dr.\ \textsc{Gauss} has continued the comparison, as shown below.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{\shortstack{Seeberg\\1802}}&\shortstack{Calculated\\R.A. of $\Ceres$}&Difference&\shortstack{Calculated\\decl. of $\Ceres$}&Difference\\\hline
March&6&$185^{\circ}\ 49^{\prime}\ 23^{\prime\prime}3$&$+4^{\prime\prime}6$&$16^{\circ}\quad4^{\prime}\ 12^{\prime\prime}2$&$+23^{\prime\prime}0$\\
—&7&$185\ 38\ 22.0$&$+6.1$&$16\ 10\ 45.6$&$+29.7$\\
—&10&$185\quad3\ 57.2$&$+8.3$&$16\ 29\ 48.4$&$+29.5$\\
—&11&$184\ 52\quad5.2$&$+9.4$&$16\ 35\ 55.2$&$\ .\ .\ .\ .\ .$\\
—&15&$184\quad3\quad2.9$&$+10.9$&$16\ 58\ 58.2$&$+27.5$\\
—&16&$183\ 50\ 28.4$&$+9.4$&$17\quad4\ 20.6$&$+21.7$\\
—&17&$183\ 37\ 48.5$&$+13.7$&$17\quad9\ 32.6$&$+26.2$\\
—&18&$183\ 25\quad3.2$&$+12.5$&$17\ 14\ 34.4$&$+29.1$\\
—&19&$183\ 12\ 14.4$&$+15.8$&$17\ 19\ 25.1$&$+34.3$
\end{tabular}}
\end{center}

Dr.\ \textsc{Gauss} also compared two \textit{Greenwich} observations with his elements, and the right ascensions agree extremely closely with ours if one accepts the assumption stated above, which is beyond doubt, that the minute in the observation of 19 February was written down incorrectly by oversight.
\begin{center}
{\small\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{l r|r|r|r|r|r|r}
\multicolumn{2}{c|}{}&&\multicolumn{2}{c|}{Difference for}&&\multicolumn{2}{c}{Difference for}\\
\multicolumn{2}{c|}{\shortstack{Greenwich\\1802}}&\shortstack{Calculated\\R.A. of $\Ceres$}&\shortstack{Dr.\ \textsc{Mas-}\\\textsc{kelyne}}&\textsc{v. Zach}&\shortstack{Calculated\\declination\\of $\Ceres$}&\shortstack{Dr.\ \textsc{Mas-}\\\textsc{kelyne}}&\textsc{v. Zach}\\\hline
February&19&$187^{\circ}\ 58^{\prime}\ 13^{\prime\prime}3$&$-4^{\prime\prime}3$&$-4^{\prime\prime}1$&$14^{\circ}\ 20^{\prime}\ 36^{\prime\prime}2$&$+35^{\prime\prime}3$&$+21^{\prime\prime}1$\\
March&6&$185\ 49\quad3.8$&$+5.0$&$+4.6$&$16\quad4\ 24.0$&$+34.5$&$+23.0$
\end{tabular}}
\end{center}

This comparison now clearly indicates that observations of the planet will depart increasingly from \textsc{Gauss}'s ellipse toward the end of March. Yet even if they were off by 5 minutes in June, which is unlikely, that would be of \textit{no consequence at all}. The error can only build up gradually, so by always comparing the preceding observations with the elements or with the ephemeris, one will always know it in advance with. sufficient precision. Dr.\ \textsc{Gauss} also writes to us that he has already made preparations to adjust the elements again at once so that they match the latest observations as closely as possible, should the error build up to one minute. One can then expect very close agreement again for a considerable time. But as soon as the observations for this year are finished and gathered together, he intends to determine the true ellipse with all its perturbation equations as precisely as possible.
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\SourceLeaf{217}%
\bigskip\Needspace{12\baselineskip}
\pdfbookmark[1]{Further Report on a New Planet Discovered by Dr. Olbers. June 1802}{en-pallas180206}
\fancyhead[L]{\small PALLAS}
\begin{center}
{\small FURTHER REPORT ON A NEW AND MOST REMARKABLE PLANET OF OUR SOLAR SYSTEM, DISCOVERED BY DR. OLBERS IN BREMEN AND MOVING BETWEEN MARS AND JUPITER.\par}
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. V. pp.\ 591—606. June 1802.\par
\medskip\hrule
\end{center}\medskip
When we first reported the remarkable discovery of \textsc{Olbers}'s new celestial body in the preceding issue, the observations, calculations and experience gathered up to that point did not yet entitle us to announce this strange wandering star as a planet belonging to our solar system. We had, however, already voiced the conjecture that this body, so distinctive in its motion and appearance, did not belong to the class of ordinary so-called comets. Yet the suspicion of a \textit{planetary nature} was already so strong at the very first sight of this celestial body that its discoverer ventured at once to try to fit its orbit to a circle concentric with the Sun, without first trying a parabola as is usually done. But as we already reported on p.\ 486 of the previous issue, no circular orbit could represent the available observations at all. Few as they were, the body's large motion in latitude already made it possible to rule out the circle for good in future investigations of its orbit.

Dr.\ \textsc{Gauss} tried the same thing. He too confirmed Dr.\ \textsc{Olbers}'s finding that \textit{Pallas} was always moving faster than \textsc{Kepler}'s laws would allow it to move in a circle. But as soon as Dr.\ \textsc{Gauss} received the observation of this body that Dr.\ \textsc{Olbers} had made on 17 April, he undertook to determine the conic section independently of any hypothesis, using his own method, whose excellence \textit{Ceres} had already confirmed so brilliantly. It was foreseeable that the observations made with the ring micrometer would lack the accuracy and duration needed for this delicate calculation, especially since \textit{Pallas} was in an unfavorable position at the beginning of April, with the tangent to its geocentric motion passing through the position of the Sun. Nevertheless, Dr.\ \textsc{Gauss} found an ellipse whose main dimensions differed little from those of the one determined later. The result was in broad agreement with the later one, showing that Pallas was a planet between Mars and Jupiter whose orbit at one point comes very close to the orbit of Ceres and has a considerable eccentricity as well as a very large inclination.

The eccentricity in this case was $0.3$, greater than that of all the other planets, yet too small to justify denying \textit{Pallas} the name of a planet. The ratio of the major to the minor axis is $1:\BareRoot{(1-(0.3)^2)}$, or approximately $1:0.95$, so the ellipse is still less flattened than Jupiter's disk.

Since the observations used for this purpose are naturally far less accurate than meridian observations, Dr.\ \textsc{Gauss} had good grounds to distrust these elements and withheld their publication until they could be checked further. Only after he received our \textit{Seeberg} meridian observations of this body on 15, 18 and 19 April, and later three Paris observations on 10, 12 and 13 April, did he decide, in the absence of a longer series of accurate observations, to improve these prelimi%
\SourceLeaf{218}%
nary elements so that they would fit six \textit{Seeberg} observations on 4, 5, 7, 15, 18 and 19 April as well as the three \textit{Paris} observations. In this way he found the following at once on his first attempt
\expandafter\def\csname HistoricalNoteText19\endcsname{Dr.\ \textsc{Gauss} used exactly the same assumption for \textit{Ceres}. He treated the aphelion and $\AscendingNode$ as fixed relative to the fixed stars rather than to our equinox.}
\Needspace{20\baselineskip}
\begin{center}
\textit{Elements of Pallas} (I).\par\medskip
[Handwriting:] Heliocentric arc $4^{\circ}\ 11^{\prime}$\par\medskip
Orbit in a prograde ellipse.\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\right\}\quad
\text{\shortstack{at the epoch\\fixed relative to the stars\footnotemark}}\left\{%
}
\end{center}
Dr.\ \textsc{Gauss} now compared these elements very closely with the \textit{Seeberg} observations he had at the time and those he received from us later, as well as with the \textit{Paris} observations and one by \textsc{Olbers}. The table below shows how closely they agreed.
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
%
}
\end{center}
Adding the differences with their signs reversed to the calculated values gives the observations.

Here, as with \textit{Ceres}, Dr.\ \textsc{Gauss} keeps to his old practice, which deserves to be followed. He derives the right ascensions and declinations from the elements themselves and compares them with the observed ones, without using the observed R.A. and declination \textit{to derive observed longitudes and latitudes}. The reason for this procedure is so evident that one has to wonder why
\SourceLeaf{219}%
it has not long since been universally adopted and followed. The effort is the same whether one takes the observation a step toward the calculation or carries the calculation all the way to the observation. Using a procedure of Dr.\ \textsc{Gauss}'s own, this parallax calculation in fact becomes somewhat simpler. The chief advantage, however, is that one can separate the good observations from those that may be less reliable. Otherwise an inaccurate declination can easily spoil a good right ascension and give both an erroneous latitude and a poor longitude. Since the differences in the above comparison of the observations with the orbital elements keep increasing toward the end, one could foresee that, given the short span of the observations, a difference of $25^{\prime\prime}$ must still have a very strong effect on the determination of these elements. The further investigation that Dr.\ \textsc{Gauss} undertook immediately after this comparison had also shown him that the 15 days of observations on which his previous elements were based were insufficient to determine the orbit accurately at that point, though they already indicated the nature of the body fairly clearly. He then immediately determined new elements from the whole series of our \textit{Seeberg} observations, fitting them as closely as possible to those observations from 4 April to 1 May. As the arc already traversed along the orbit amounts to $7^{\circ}\ 26^{\prime}$, at least as far as its planetary nature is concerned, there is probably no longer any reason for doubt about \textsc{Olbers}'s celestial body. The new ellipse of this planetary body is accordingly as follows.
\begin{center}
\textit{Elements of Pallas from 27 days of Seeberg observations.}\par\medskip
(II.)\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\right\}\ \text{fixed relative to the stars}\left\{%
}
\end{center}

\Needspace{18\baselineskip}
Dr.\ \textsc{Gauss} then compared the whole series of our \textit{Seeberg} observations with these elements and found the agreement shown below.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
%
}
\end{center}
\SourceLeaf{220}%

Dr.\ \textsc{Gauss} could very easily have obtained a slightly closer fit to the last right ascensions. But because the declinations were less reliable as twilight drew near, he could not have been sure that this would really yield an \textit{improvement} in the orbit. He therefore intends to wait for later observations before correcting these elements again.

Be that as it may, all the observations, calculations and comparisons so far seem to establish the planetary nature of \textit{Pallas} and to protect us against all doubts, misgivings and indefinite hypotheses. As Dr.\ \textsc{Gauss} aptly remarks in a letter, “A precise calculation can be countered only by an equally precise calculation. Empty conjectures and vague reasoning cannot answer it. To find Pallas again easily in 1803, my elements II will of course still need considerable improvements, which they will hopefully receive if only enough further observations can be made. But these improvements will be \textit{considerable} only for determining the position in 1803. They have no such significance for the \textit{planetary} or \textit{nonplanetary nature} of \textit{Pallas}.”

Even with the earlier elements, the orbit of \textit{Pallas} came very close to that of Ceres where its ascending node lies on the Ceres orbit. This led Dr.\ \textsc{Olbers} to conjecture that the orbits of \textit{Pallas} and \textit{Ceres} actually intersect, perhaps looping into one another like two links of a chain. From a rough calculation of the distances of \textit{Pallas} and \textit{Ceres} along the line of nodes of their orbits, Dr.\ \textsc{Gauss} found that at $\DescendingNode$ the distance from the Sun was $2.86$ for \textit{Pallas} and $2.93$ for \textit{Ceres}. At $\AscendingNode$ the distances are less nearly equal. But the series of observations is still too short to rule out the possibility that the distances at this point may be exactly equal. Dr.\ \textsc{Gauss} intends to let the calculation take its full course without introducing anything hypothetical at all. It is of course too early to dwell on hypotheses, since if we manage to find \textit{Pallas} again next year, we will soon have certainty in their place.

Meanwhile, what speculations about the origin and history of our planetary system will this strange celestial body give rise to? What an unexpectedly large inclination for a planet! And how striking the position of its orbit relative to the orbit of Ceres! This suggested to Dr.\ \textsc{Olbers} that the two planets might perhaps be mere \textit{remnants} of a single planet shattered by the impact of a comet. Who would ever have expected such a thing in our planetary system? And what new, important and far-reaching insights can and will this celestial body lead us to? In more than one respect it ranks among the most important astronomical discoveries ever made.

Dr.\ \textsc{Gauss} finds the close agreement between the mean motions of these two planets just as remarkable. So far it is impossible to decide with certainty whether they might be \textit{exactly} equal. After all, we still do not know the actual daily. motion of \textit{Ceres} to within one second. Yet small as the masses of \textit{Ceres} and \textit{Pallas} are, there must be a limit within which the difference between their mean motions cannot fall without being reduced entirely to zero by their mutual action. According to elements II, these mean motions differ only slightly, and perhaps a more accurate knowledge of the orbits will bring them much closer together. It might therefore be that \textit{Ceres} and \textit{Pallas} have the same orbital period and are never very far from each other, yet have never been too close since the beginning and cannot come too close in the future. Because their equation of the center is so different, at $\AscendingNode$ \textit{Pallas} would always be ahead, and at $\DescendingNode$ \textit{Ceres} would always be ahead. After a long series of years one will then also be able to determine very well, from observations of \textit{Ceres}, the
\SourceLeaf{221}%
mass of \textit{Pallas}, and from observations of \textit{Pallas}, the mass of \textit{Ceres}. Dr.\ \textsc{Gauss} finds from a rough calculation that a difference of 12 seconds in the mean daily motion gives a synodic revolution of nearly three hundred years.

\begingroup\rightskip=0pt plus1em\relax
What investigations will such a unique phenomenon prompt? What new needs will it awaken in science? For all we knew before, we would never have expected such extraordinary phenomena in the system of the world! How our customary methods of calculation will fail us and prove inadequate! For example, consider even just the calculation of the perturbations of this new celestial body. In the only methods in use up to now, the eccentricity and inclination of orbits have been treated as if they were infinitesimal quantities. The expansion was made in their powers, neglecting the higher ones. This will no longer be possible for two such large elements of the Pallas orbit, whose higher powers certainly cannot be neglected. Perhaps \textit{Pallas} therefore necessarily opens a new epoch in physical astronomy as well. What we know by rigorous calculation is, after all, the only thing we \textit{really know} about the structure of the world. But the person doing the calculations needs experience and observations. Only through them can one stamp hypotheses as truth. Hence all astronomers have observed \textit{Pallas} with as much diligence as care. We give our readers the whole collected series of these precious observations. Our journal has so far been the archive of all observations of \textit{Ceres}. It is to serve the same purpose for \textit{Pallas}, and we will spare no effort to make this collection as complete as possible, so that astronomers may find everything together here that they would otherwise have to hunt for in scattered publications, and would find only too late, or perhaps never.\par\endgroup

—\quad —\quad —

To make it easier for astronomers equipped with large equatorial instruments to find \textit{Pallas}, Dr.\ \textsc{Gauss} has used his orbital elements II to calculate the following ephemeris of its motion. It may seem somewhat bold to try to use elements based on only 27 days of observations to determine the position of the planet 2 months in advance. The ephemeris is sure to differ quite noticeably from the sky toward the end. But since the discrepancy is likely to be only a few minutes, it will still be useful for finding the planet easily, especially since one can already foresee that the error in R.A. (and presumably also in declination) will be negative.
\Needspace{12\baselineskip}
\begin{center}
\textit{Ephemeris for Pallas Olbersiana, for midnight at Seeberg.}\par\medskip
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r@{\qquad}r r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\of Pallas}&\shortstack{Declination\\of Pallas}&\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\of Pallas}&\shortstack{Declination\\of Pallas}\\\hline
May&24&$181^{\circ}\ 57^{\prime}$&$21^{\circ}\quad1^{\prime}$ N.&June&14&$185^{\circ}\ 12^{\prime}$&$20^{\circ}\ 17^{\prime}$ N.\\
&27&$182\ 18$&$21\quad0$&&17&$185\ 48$&$20\quad5$\\
&30&$182\ 41$&$20\ 57$&&20&$186\ 27$&$19\ 52$\\
June&2&$183\quad6$&$20\ 52$&&23&$187\quad7$&$19\ 37$\\
&5&$183\ 34$&$20\ 46$&&26&$187\ 49$&$19\ 22$\\
&8&$184\quad5$&$20\ 38$&&29&$188\ 32$&$19\quad6$\\
&11&$184\ 37$&$20\ 28$&&&&
\end{tabular}}
\end{center}
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\SourceLeaf{222}%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Further Report. Pallas Olbersiana. July 1802}{en-pallas180207}
\begin{center}
{\small FURTHER REPORT ON THE NEW PRIMARY PLANET\par}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 71—96. July 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

“The very instructive paper by Prof.\ \textsc{Wurm} in your June issue (Dr.\ \textsc{Gauss} writes on 26 June) unfortunately shows that, given the uncertainty that still surrounds Jupiter’s mass, we will be unable as yet to determine the perturbation equations of \textit{Ceres} and \textit{Pallas} with the reliability one might wish for. On the other hand, the observations of \textit{Ceres}, and still more those of \textit{Pallas}, will also be of great use because they will allow that mass to be determined very well after one or a couple of revolutions. That in turn can only have a beneficial effect on many other important points in astronomy. Thus in this sublime science, which heaven seems to have bestowed on humankind expressly to cultivate its powers and lift it above earthly things, one discovery always holds out its hand to another. Great discoveries never stand alone and are often as important in their consequences as they are in themselves. That very uncertainty will give me another reason to keep to the intention I mentioned earlier. Besides the new ellipse for \textit{Ceres}, which is at least to be calculated with the closest attention to Jupiter’s perturbations, I intend to calculate another, \textit{pure} ellipse, based on exactly the same observations and free of all perturbations. I think it would be interesting to see to what extent a \textit{definite} trace of Jupiter’s effects will already appear in the motion of \textit{Ceres} next year. For the present there is not the slightest trace, and the observations of a year and a half will no doubt be represented quite well by a \textit{pure ellipse} without forcing the fit. That elements VII are off by $40^{\prime\prime}$ in May need not surprise anyone at all, considering how scanty the underlying observations were. After all, I had only the Palermo observations and a couple from you for which the declinations were missing. For that reason I still cannot abandon my earlier opinion that taking the perturbations into account even then would have added quite needlessly to the work. I really do not see how it could have made anything better up to now, but I do believe that it would have made a great deal worse. I at least would hardly have had the patience to compare so many observations with the elements down to a hair and to calculate an ephemeris for a considerable time, if I had also had to calculate so many equations every time. An ellipse calculated without regard to the perturbations, which fits the observations exactly, must itself include those perturbations for a considerable time. As long as our only concern is to facilitate observations, examine those already made and assess their respective worth, this ellipse must be far more important to us than a \textit{mean ellipse}. That will only become interesting once the observations span enough time for it to be determined with sufficient certainty to go back a number of years with it and search the older star catalogues. After a year and a half one can now already expect something fairly reliable from it. Accordingly, once I have the last of the Palermo
\SourceLeaf{223}%
observations, I will carry out these calculations with all the care I can. For these reasons I also think that there would be little benefit in taking perturbations into account for \textit{Pallas} as early as this year, especially because in my opinion the methods used hitherto for other planets would by no means give the required precision for this one. Only if the faintness of the planet, \textit{quod Deus avortat}, should prevent its being found again next year, so that we would have to project two years ahead with this year’s observations, would it be advisable to take Jupiter’s effect into account, though, in my view, by a method other than the usual one.”\quad —\quad —\quad —

\Needspace{14\baselineskip}
\begin{center}
\textit{Elements of Pallas Olbersiana from 42 days of meridian observations at Seeberg and Greenwich.}\par\medskip
(III.)\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Epoch 1802 March 31, noon at Seeberg $\ .\ .\ .\ .\ .\ .\ .$&$162^{\circ}\ 25^{\prime}\ 45^{\prime\prime}9$\\
mean daily tropical motion $\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}547$\\
Logarithm of the semimajor axis $\ .\ .\ .\ .\ .\ .\ .\ .$&$0.4425664$
\end{tabular}
\par\smallskip
$\left.\begin{array}{l}\text{Aphelion}\\\text{Node}\quad .\end{array}\right\}\ \text{for the epoch and fixed relative to the stars}\left\{\begin{array}{lr}
.\ .&300^{\circ}\ 58^{\prime}\ 47^{\prime\prime}7\\
.\ .&172^{\circ}\ 28^{\prime}\ 17^{\prime\prime}9
\end{array}\right.$
\par\smallskip
\begin{tabular}{l r}
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.2476402$\\
Inclination $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 39^{\prime}\ 10^{\prime\prime}7$
\end{tabular}}
\end{center}

It is indeed most remarkable that the mean tropical motion of \textit{Pallas} is coming ever closer to that of \textit{Ceres}, without anyone intending it and entirely of its own accord. From elements IV of the orbit of Ceres (December 1801 issue, p.\ 647 [203 of this volume]), Dr.\ \textsc{Gauss} determined this mean motion to be $770^{\prime\prime}914$. It differs from that given above for \textit{Pallas} by only one and a half seconds. But since some uncertainty still attaches to both motions, one cannot really state any difference at all as yet.

\Needspace{27\baselineskip}
Dr.\ \textsc{Gauss} then compared the following series of observations with elements III above and found the splendid agreement shown in the following table.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
}
\end{center}
\expandafter\def\csname HistoricalNoteText20\endcsname{There seems to have been some oversight in the \textit{Greenwich} observation of the R.A. on 7 May, since it seems to be about $39^{\prime\prime}$ too small.}
\SourceLeaf{224}%
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}

This comparison shows that, on the basis of this entire series of observations, little further change could be made to the elements, especially since the last Greenwich declinations in May (which have a greater influence on the elements than the right ascensions) still agree very well with one another. Only the calculated right ascensions\HistoricalNote{20} would need to be reduced by about $4^{\prime\prime}$ toward the end, and that would have only a negligible effect on the elements. In a letter of 26 June, Dr.\ \textsc{Gauss} informs us that he had also compared \textsc{Olbers}’s observations of this planet on 19, 20 and 21 June with his elements III. They still agreed so beautifully that he could make no change at all with confidence on their basis. We can therefore keep these orbital elements III until the observations are fully concluded. Dr.\ \textsc{Gauss} accordingly used them to calculate the following
\Needspace{15\baselineskip}
\begin{center}
\textit{Ephemeris for Pallas Olbersiana for midnight at Seeberg.}\par\medskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\of Pallas}&\shortstack{Decl.\\of Pallas}&\shortstack{Distance\\from the $\Earth$}&\shortstack{Distance\\from the $\odot$}\\\hline
May&18&$181^{\circ}\ 25^{\prime}$&$20^{\circ}\ 55^{\prime}$&$1.888$&$2.477$\\
&21&$181\ 40$&$20\ 59$&$1.930$&$2.484$\\
&24&$181\ 58$&$21\quad0$&$1.973$&$2.492$\\
&27&$182\ 19$&$20\ 59$&$2.016$&$2.500$\\
&30&$182\ 42$&$20\ 56$&$2.060$&$2.508$\\
June&2&$183\quad8$&$20\ 51$&$2.104$&$2.516$\\
&5&$183\ 36$&$20\ 44$&$2.148$&$2.524$\\
&8&$184\quad6\frac{1}{2}$&$20\ 36$&$2.192$&$2.532$
\end{tabular}
\par\medskip
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\of Pallas}&\shortstack{Decl.\\of Pallas}&\shortstack{Distance\\from the $\Earth$}&\shortstack{Distance\\from the $\odot$}\\\hline
June&11&$184^{\circ}\ 39^{\prime}$&$20^{\circ}\ 26\frac{1}{2}^{\prime}$&$2.237$&$2{,}539$\\
&14&$185\ 14$&$20\ 15$&$2.281$&$2.547$\\
&17&$185\ 51$&$20\quad3$&$2.326$&$2.555$\\
&20&$186\ 30$&$19\ 50$&$2.370$&$2.563$\\
&23&$187\ 10$&$19\ 35$&$2.415$&$2.571$\\
&26&$187\ 52\frac{1}{2}$&$19\ 19\frac{1}{2}$&$2.459$&$2.579$\\
&29&$188\ 36$&$19\quad3$&$2.504$&$2.587$
\end{tabular}}
\end{center}

For the beginning of the coming year, Dr.\ \textsc{Gauss} calculated the approximate position of \textit{Pallas} as follows. On 31 Dec.\ at $12^{\mathrm{u}}$ midnight at Seeberg, longitude $253^{\circ}\ 33^{\prime}$, latitude $26^{\circ}\ 10^{\prime}$, N., distance from the Earth $3.779$, from the Sun $3.043$. Given the faintness of this planet, however, it remains very uncertain whether we will see it again
\SourceLeaf{225}%
in the next two years. Dr.\ \textsc{Olbers} calculated the next two oppositions of \textit{Pallas} from \textsc{Gauss}’s elements II. When he discovered it on 28 March, its distance from the Earth was only $=1.38$. At the end of May it was $=2.00$, and on 15 June $=2.31$. Next year, in 1803, toward the end of June, \textit{Pallas} will again be in opposition to the Sun. It will be above Cerberus at longitude $9^{\mathrm{z}}\ 8^{\circ}$ and $48^{\circ}$ north latitude, but its distance from the Earth will be $2.61$. Dr.\ \textsc{Olbers} thinks that it will hardly be possible to find it at this distance in the bright northern twilight. The opposition of 1804 is somewhat more favorable. It occurs toward the end of August at $11^{\mathrm{z}}\ 3^{\circ}$ with latitude $19^{\circ}$ N., thus in the head of Pegasus. Dr.\ \textsc{Olbers} still finds the distance from the Earth to be $2.40$, but the nights are already completely dark. Dr.\ \textsc{Olbers} believes, however, that we will \textit{most certainly} see \textit{Pallas} again in 1805, since at opposition it will already have descended into the part of its orbit nearer the Sun and thus will also be much nearer the Earth. Meanwhile, we hope these considerations will deter no astronomer from doing their utmost to track down \textit{Pallas} as soon as a search is possible. For large telescopes with high light-gathering power might still be enough to detect this planet, even if it appears only as a star of the twelfth magnitude. Finding it will of course be somewhat more difficult. But even supposing that all attempts fail in 1803 and 1804, Dr.\ \textsc{Gauss} still hopes that his orbital elements for 1805 will be a sufficient guide for finding \textit{Pallas} again (with somewhat more trouble, admittedly, than in the case of \textit{Ceres}).\quad —\quad —\quad —

\Needspace{30\baselineskip}
As for the small size of these two new planetary bodies, it is indeed difficult to see how so small an apparent diameter can be measured accurately. \textsc{Herschel} and \textsc{Schröter}, both practiced observers equipped with the largest and best optical instruments, have attempted such measurements. Schröter found \textit{Ceres} 18 times and \textit{Pallas} 40 times as large as Herschel did. To show the difficulty of such measurements, Dr.\ \textsc{Gauss} used his latest orbital elements to make the following calculations of the apparent diameters of these bodies.
\begin{center}
\textit{Diameter of Ceres.}\par\medskip
{\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r r|r|c}
\multicolumn{2}{c|}{1802}&\shortstack{Distance\\from the\\$\Earth$}&\shortstack{Apparent diameter, taking the true diameter,\\according to Dr.\ \textsc{Herschel}, as $=35$ German miles.}\\\hline
March&28&$1.621$&$0^{\prime\prime}22$
\end{tabular}}
\par\bigskip
\textit{Diameter of Pallas.}\par\medskip
{\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r r|r|c}
\multicolumn{2}{c|}{1802}&\shortstack{Distance\\from the\\$\Earth$}&\shortstack{Apparent diameter, assuming that\\Dr.\ \textsc{Herschel}'s result $=15$ German\\miles is correct.}\\\hline
April&4&$1.407$&$0^{\prime\prime}11$\\
—&15&$1.386$&$0.10$\\
June&23&$2.415$&$0.06$
\end{tabular}}
\end{center}

We leave it to others to judge whether such small diameters can actually be measured, or whether one can even see the light reflected from such small surfaces.\quad —\quad —\quad $=$
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTS III.]}
\SourceLeaf{226}%
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. August 1802}{en-pallas180208}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 187—196. 1802 August.\par
\medskip\hrule
\end{center}\medskip
\begingroup\emergencystretch=2em
—\quad —\quad —\quad We have also received confirmation from \textit{Vilna}, \textit{Prague}, \textit{Kremsmünster} and \textit{Padua} that \textit{Pallas} was not observed at those places. According to a report from Dr.\ \textsc{Gauss}, Dr.\ \textsc{Maskelyne} had still not given up observing this planet on 20 July. He believes that on 18 July he still managed to observe \textit{Pallas} as a star of the 11th magnitude, though he was not quite sure whether it was the planet or a fixed star. Calculation or the next observation will show which it was.\par\endgroup

Dr.\ \textsc{Gauss}’s elements III for the orbit of \textit{Pallas} still agree well with the observed declinations. Only the right ascensions now differ by a few seconds more. Dr.\ \textsc{Gauss} compared the observations that \textsc{Cesaris} made in Milan with an excellent eight-foot mural quadrant by \textsc{Ramsden}. We published them on p.\ 73 of the previous issue. He found the following agreement.
\begin{center}
\textit{Comparison of the Milan meridian observations of Pallas}\par
\textit{with }\textsc{Gauss}\textit{’s elements III.}\par\medskip
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mean time\\in Milan}&\multicolumn{2}{c|}{Calculated}&\multicolumn{2}{c}{\shortstack{Difference\\R—B}}\\
\multicolumn{2}{c|}{}&&\shortstack{Right\\ascension}&\shortstack{Northern\\declination}&in R.A.&in decl.\\\hline
May&4&$9^{\mathrm{u}}\ 15^{\mathrm{m}}\ 43^{\mathrm{s}}1$&$180^{\circ}\ 56^{\prime}\ 15^{\prime\prime}7$&$20^{\circ}\quad2^{\prime}\ 44^{\prime\prime}1$&$+15^{\prime\prime}7$&$-5^{\prime\prime}9$\\
&5&$9\ 11\ 45.3$&$180\ 55\ 56.8$&$20\quad8\ 38.1$&$+19.8$&$+5.1$\\
&6&$9\quad7\ 49.3$&$180\ 56\quad0.3$&$20\ 14\ 10.4$&$+16.3$&$+6.4$\\
&7&$9\quad3\ 55.6$&$180\ 56\ 24.8$&$20\ 19\ 22.1$&$+10.8$&$+2.1$\\
&8&$9\quad0\quad3.2$&$180\ 57\ 13.3$&$20\ 24\ 12.4$&$+8.3$&$+0.4$\\
&9&$8\ 56\ 12.1$&$180\ 58\ 21.9$&$20\ 28\ 43.1$&$+6.9$&$+0.1$\\
&10&$8\ 52\ 22.4$&$180\ 59\ 52.8$&$20\ 32\ 53.0$&$+7.8$&$-2.0$\\
&11&$8\ 48\ 34.3$&$181\quad1\ 45.2$&$20\ 36\ 43.4$&$+9.2$&$-3.6$\\
&12&$8\ 44\ 47.0$&$181\quad3\ 58.8$&$20\ 40\ 14{,}6$&$+7.8$&$-1.4$\\
&17&$8\ 26\ 12.9$&$181\ 20\ 17.1$&$20\ 53\ 18.0$&$+11.1$&$-4.0$\\
&18&$8\ 22\ 33.1$&$181\ 24\ 33.5$&$20\ 55\quad3.6$&$+15.5$&$+0.6$\\
&19&$8\ 18\ 55.8$&$181\ 29\quad9.4$&$20\ 56\ 30.8$&$+16.4$&$-0.2$\\
&20&$8\ 15\ 19.6$&$181\ 34\quad4.8$&$20\ 57\ 43.0$&$+14.8$&$-2.0$\\
&21&$8\ 11\ 44.6$&$181\ 39\ 18.6$&$20\ 58\ 39.5$&$+10.6$&$-1.5$\\
&22&$8\quad8\ 11.1$&$181\ 44\ 52.9$&$20\ 59\ 20.6$&$+6.9$&$-1.4$
\end{tabular}}
\end{center}

\Needspace{22\baselineskip}
Dr.\ \textsc{Olbers}’s observations show the same agreement. Their consistency with one another also shows the exceptional value of these observations, even though they were made with only a \textit{ring micrometer}. Anyone who takes the trouble to examine them as closely as we have will find that they are in no way inferior to those made with equatorial sectors, that they stand alongside them and that they are sometimes even preferable. This, of course, says more for the skill of the excellent observer than for the quality of the instrument, as our readers will see from the following comparison.
\GaussNewcommand{\PallasSymbol}{\Pallas}
\SourceLeaf{227}%
\Needspace{15\baselineskip}
\begin{center}
\textit{Comparison of Dr.\ }\textsc{Olbers}\textit{’s observations of Pallas}\par
\textit{with }\textsc{Gauss}\textit{’s elements III.}\par\medskip
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mean time\\in Bremen}&\multicolumn{2}{c|}{Calculated}&\multicolumn{2}{c}{\shortstack{Difference\\R—B}}\\
\multicolumn{2}{c|}{}&&\shortstack{Right ascension\\of $\Pallas$}&\shortstack{Right ascension\\of $\Pallas$}&in R.A.&in decl.\\\hline
June&19&$11^{\mathrm{u}}\ 13^{\mathrm{m}}\ 55^{\mathrm{s}}$&$186^{\circ}\ 16^{\prime}\ 19^{\prime\prime}$&$19^{\circ}\ 54^{\prime}\ 17^{\prime\prime}$&$-6^{\prime\prime}$&$+17^{\prime\prime}$\\
&20&$11\quad7\ 51$&$186\ 29\ 12$&$19\ 49\ 39$&$-22$&$-1$\\
&21&$11\quad8\ 54$&$186\ 42\ 39$&$19\ 44\ 55$&$-20$&$-3$\\
&26&$11\ 18\ 34$&$187\ 52\quad3$&$19\ 19\ 31$&$-16$&$+8$\\
July&4&$11\ 28\ 14$&$189\ 52\ 12$&$18\ 33\ 39$&$-26$&$-5$\\
&8&$11\quad5\ 16$&$190\ 55\ 44$&$18\quad8\ 50$&$-25$&$-8$\\
&8&$11\ 13\ 20$&$190\ 55\ 50$&$18\quad8\ 48$&$-23$&$-10$\\
&9&$11\ 53\ 47$&$191\ 12\ 36$&$18\quad2\ 35$&$-28$&$+1$
\end{tabular}}
\end{center}

All these comparisons and the excellent agreement of the observations with \textsc{Gauss}’s ellipse (which this skilful calculator will bring still closer to the truth) give us grounds to hope with confidence that we will keep this new planet even if its faintness makes it impossible to find in 1803 and 1804. Even now, however, we have sound reason to hope that \textit{Pallas} will not escape our keen eyes next year. Dr.\ \textsc{Olbers}, who last saw the planet on 9 July, is himself of this opinion and writes, “However hard the planet is to see now, I am convinced that you will see it next year with your transit instrument. At opposition it will then be a little closer to the Earth than it was on 9 July. It is farther from the Sun and is more faintly illuminated by it, but its greater height above the horizon and its greater distance from the twilight more than make up for this.”

\Needspace{23\baselineskip}
Dr.\ \textsc{Gauss} is also very hopeful of finding \textit{Pallas} again next year. He finds its distance from the Earth on 28 Jan.\ 1803 (about one day before opposition) to be $2.56$. From Dr.\ \textsc{Herschel}’s own measurement he finds a somewhat larger diameter for this planet. On 22 April, Dr.\ \textsc{Herschel} gives the apparent diameter as $=0^{\prime\prime}17$, based on a fairly good measurement. From this Dr.\ \textsc{Gauss} calculates the true diameter as $26\frac{1}{2}$ German miles (the distance from the Earth being $=1.562$). In his latest letter he expresses surprise at the enormous difference between the results of Dr.\ \textsc{Herschel}’s and Dr.\ \textsc{Schröter}’s measurements of these diameters, even though they used the same method. “I am very curious,” he writes, “what magnifications Dr.\ \textsc{Herschel} used. Surely 500 times magnification would still not make an apparent diameter of $0^{\prime\prime}17$ show up as a disk?” At 300 times magnification I, at least, could see no trace of a disk on either this planet of \textsc{Olbers} or that of \textsc{Piazzi}. I asked Dr.\ \textsc{Olbers} about it and received this reply. “I too have never been able, even with the highest magnifications of my \textsc{Dollond} achromat, to see a difference between these planets and fixed stars of the same apparent magnitude.”

In the previous issue, p.\ 85 [p.\ 219 of this volume], we published an ephemeris for \textit{Pallas} by \textsc{Gauss}. Here is its continuation. It appears too late to help with the observations, but it will still help prevent any stars mistaken for the planet from being reported as \textit{Pallas}. [The ephemeris is arranged in the same way as the one printed on p.\ 219, except that it omits the distance of Pallas from the Sun and runs through 28 August 1802. The ephemerides included so far in this edition of \textsc{Gauss}’s works will suffice as examples of those he calculated. The rest may be left out to save space.]
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTS IV.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\expandafter\def\csname HistoricalNoteText21\endcsname{On 4 Feb. elements III give a right ascension smaller by $13^{\prime}$, and on 28 June one smaller by $32^{\prime}$. They give a declination greater by $2^{\prime}$.}
\SourceLeaf{228}%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Gauss to Bode. 1802 Sept. 10}{en-bode18020910}
\begin{center}GAUSS TO BODE.\end{center}
\begin{flushright}Braunschweig 1802 Sept.\ 10.\end{flushright}
\begin{center}
\medskip\hrule\medskip
Astronomisches Jahrbuch for 1805. Berlin 1802. Page 227.\par
\medskip\hrule
\end{center}\medskip

The elements used to calculate the following ephemeris for the 9th primary planet, \textit{Pallas Olbersiana}, are based on the earliest meridian observations at Seeberg and the latest at Greenwich, and on Dr.\ \textsc{Olbers}’s observations of 8 July. They are given below.
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Epoch 1802 March 31, Seeberg meridian $\ .\ .\ .\ .\ .$&$162^{\circ}\ 55^{\prime}\quad6^{\prime\prime}8$\\
Daily tropical motion $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}7263$\\
Logarithm of the semimajor axis $\ .\ .\ .\ .\ .\ .$&$0.4424992$\\
Aphelion $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$301^{\circ}\ 38^{\prime}\ 42^{\prime\prime}$\\
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.243888$\\
Node \(\AscendingNode\) $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$172^{\circ}\ 26^{\prime}\ 31^{\prime\prime}$\\
Inclination $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34\ 36\ 59$
\end{tabular}}
\end{center}
If we set the brightness of the planet on 8 July of this year $=1$, it was as follows.
\begin{center}
\begin{tabular}{r l r}
on 4 April&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=4.23$\\
4 May&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=2.75$\\
26 July&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=0.80$\\
24 August&$\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=0.60$\\
\multicolumn{2}{l}{greatest brightness next year}&$=0.653$
\end{tabular}
\end{center}

This shows that we cannot yet be quite sure of finding the planet again in 1803. Its great height above the horizon and its greater distance from the twilight will have to make up for the loss. Still, I flatter myself that it will be easier to find in southern climates, for example in Palermo, where the June nights are completely dark at midnight.

If I later calculate an ephemeris of $\CeresReversed$ from improved elements, I shall be sure to send it to Your — as well\HistoricalNote{21}. [The ephemeris covers Feb.\ 4 to June 28 at midnight on the Seeberg meridian in 1803. It gives R.A. and declination to the nearest minute at intervals of three days.]
\begin{center}
\begin{tabular}{l}
\(\Opposition\) June 30. Afternoon.\\
according to elements III, June 30. Morning, civil time.
\end{tabular}
\end{center}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTS VII.]}
\SourceLeaf{229}%
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. June 1802}{en-ceres180206}
\begin{center}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. V. pp.\ 576—590. June 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Gauss} too has continued, as before, to compare all our observations of this planet with elements VII of its orbit. This comparison confirms that the errors in these elements change very little and do so slowly, so the elements give the planet’s position with more accuracy than is needed throughout this year’s period of visibility. The comparison will also be of great use to him later, when he refines the elements further and takes the perturbation equations into account. Up to 19 March Dr.\ \textsc{Gauss} had carried out this comparison in the May issue, p.\ 470 [p.\ 211 of this volume]. Here are the results for the next twelve observations.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mean time\\at Seeberg}&\shortstack{Calculated R.A.\\of Ceres}&\shortstack{Calculated\\declination\\of Ceres}&\multicolumn{2}{c}{\shortstack{Difference\\R—B}}\\
\multicolumn{2}{c|}{}&&&&in R.A.&in decl.\\\hline
March&23&$12^{\mathrm{u}}\quad6^{\mathrm{m}}\ 28^{\mathrm{s}}9$&$182^{\circ}\ 20^{\prime}\ 39^{\prime\prime}9$&$17^{\circ}\ 36^{\prime}\ 51^{\prime\prime}4$&$+16^{\prime\prime}1$&$+23^{\prime\prime}5$\\
&27&$11\ 47\ 20.3$&$181\ 29\ 21.2$&$17\ 50\ 55.5$&$+20.1$&$+25.9$\\
&28&$11\ 42\ 33.7$&$181\ 16\ 41.4$&$17\ 53\ 52.9$&$+23.7$&$+29.8$\\
&29&$11\ 37\ 48.0$&$181\quad4\quad7.5$&$17\ 56\ 36.3$&$+18.3$&$+32.3$\\
&30&$11\ 33\quad2.5$&$180\ 51\ 40.3$&$17\ 59\quad5.5$&$+16.4$&$+36.5$\\
&31&$11\ 28\ 17.0$&$180\ 39\ 21.1$&$18\quad1\ 20.3$&$+24.1$&$+31.9$\\
April&1&$11\ 23\ 32.4$&$180\ 27\ 10.7$&$18\quad3\ 20.6$&$+25.2$&$+30.8$\\
&2&$11\ 18\ 48.7$&$180\ 15\ 10.1$&$18\quad5\quad6.2$&$+23.6$&$+31.4$\\
&3&$11\ 14\quad6.0$&$180\quad3\ 20.1$&$18\quad6\ 37.4$&$+17.7$&$+27.0$\\
&4&$11\quad9\ 24.1$&$179\ 51\ 41.7$&$18\quad7\ 53.5$&$+10.8$&$+24.1$\\
&5&$11\quad4\ 41.9$&$179\ 40\ 15.6$&$18\quad8\ 54.9$&$+21.5$&$+27.6$\\
&7&$10\ 55\ 21.3$&$179\ 18\quad3.9$&$18\ 10\ 12.5$&$+24.2$&$+25.4$
\end{tabular}}
\end{center}

Dr.\ \textsc{Gauss} calculated the planet’s opposition to the Sun from our observations of 15, 16, 17, 18 and 19 March. He found that it occurred on 17 March at $4^{\mathrm{u}}\ 21^{\mathrm{m}}\ 10^{\mathrm{s}}$ mean Seeberg time, at longitude $5^{\mathrm{s}}\ 26^{\circ}\ 21^{\prime}\ 27^{\prime\prime}3$ and geocentric latitude $17^{\circ}\quad7^{\prime}\ 59^{\prime\prime}6$.
\par\noindent —\quad —\quad —\hfill [\textsc{von Zach}.]\par

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. PERTURBATIONS.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. October 1802}{en-ceres180210}
\begin{center}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 382—389. October 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Several astronomers have already calculated Jupiter’s perturbations of the longitude and distance of \textit{Ceres}, but such intricate and difficult calculations cannot be repeated often enough. Prof.\ \textsc{Wurm} wrote to us only recently on this subject, when he sent some corrections and explanatory additions to the formulas for the
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\SourceLeaf{230}%
perturbation by Mars, which we will publish in forthcoming issues: I generally believe that anyone who has never come across thorns along this path of perturbation calculations has surely never set foot on it. In work of this kind one can hardly avoid getting caught among thorns now and then, or even making a small \textit{quid pro quo} before one has found one’s bearings.

Dr.\ \textsc{Gauss} has therefore repeated these perturbation calculations using his elements VII of the orbit of Ceres and found small differences here and there. He first worked out all the analytical formulas he uses in this calculation himself. Some of them turned out to differ slightly in form from \textsc{La Place}’s.
\begin{center}
\textit{Perturbations of Ceres Ferdinandea by Jupiter, calculated by Dr.\ }\textsc{Gauss}\textit{.}\par\medskip
{\small\setlength{\tabcolsep}{3pt}
}
\par\Needspace{14\baselineskip}\bigskip
\textit{Periodic equations.}\par\medskip
1)\quad \textbf{For the longitude along the orbit.}
\end{center}
\noindent\begin{minipage}[t]{.46\linewidth}\vspace{0pt}\small\setlength{\arraycolsep}{2pt}
\[
%
\]
\end{minipage}\par
\Needspace{15\baselineskip}
\begin{center}2)\quad \textbf{For the radius vector.}\end{center}
\noindent\begin{minipage}[t]{.46\linewidth}\vspace{0pt}\small\setlength{\arraycolsep}{2pt}
\[
%
\]
\end{minipage}\par
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS.]}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\SourceLeaf{231}%
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. October 1802}{en-pallas180210}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 390—396. October 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Gauss}, who had improved his elements of the orbit of Pallas for the third time, has now ventured a \textit{fourth} correction. These new elements are derived from our first observations at \textit{Seeberg}, Dr.\ \textsc{Maskelyne}’s last meridian observations at \textit{Greenwich}, and Dr.\ \textsc{Olbers}’s observation of 8 July. Dr.\ \textsc{Gauss} is still unwilling to present them as more reliable than elements III, since he expects a much more accurate correction from the later Milan observations. Here, however, are the elements. [The same as those given above in the letter to \textsc{Bode} of 10 September, p.\ 223, also for the epoch of 31 March 1802 at noon at Seeberg, with “for the epoch, fixed relative to the stars” added for the aphelion and the node.]

Using these elements, Dr.\ \textsc{Gauss} calculated the following ephemeris for the planet’s motion next year. It is useful to publish it in good time. In the meantime, in the region through which \textit{Pallas} will pass in 1803, one can determine the positions of doubtful stars more accurately and get to know and find one’s way around this part of the sky in advance. That will make the planet easier for us to find. The last column of the ephemeris contains the planet’s brightness, with its brightness on 8 July of this year taken as the unit. On the same scale, it was:
\begin{center}
\begin{tabular}{r l l r}
on 4 April&1802&$=$&$4.23$\\
4 May&—&&$2.75$\\
16 July&—&&$0.90$\\
26 July&—&&$0.80$\\
7 Aug.&—&&$0.70$\\
24 Aug.&—&&$0.60$
\end{tabular}
\end{center}
The size of the phase, the altitude above the horizon and the interval from twilight are left out of account here. The first circumstance is entirely negligible. The other two depend on the observing sites and the more powerful telescopes. The greatest brightness \textit{Pallas} will reach next year will be $=0.656$. It had the same brightness this year, 1802, on 14 August. \textsc{Oriani} still \textit{observed} the planet on 8 August and barely \textit{saw} it on the 17th and 18th of that month. Twilight and the planet’s low position probably had much to do with the difficulty. We can therefore still entertain the pleasant hope that we will catch sight of \textit{Pallas} next year and be able to observe its opposition to the Sun. The planet will probably already have been found before then (30 June 1803), for its visibility or brightness already begins to diminish again at that encounter. As for meridian observations, we will probably have little hope of observing this planet before the latter half of May or the beginning of June, at least in our latitudes. [The ephemeris runs from 4 February to 28 June, midnight at Seeberg, 1803. For every third day it gives the R.A. and declination to the nearest minute, the distance from Earth to two decimal places and the brightness to three.]

Even if Dr.\ \textsc{Gauss} succeeds in improving the above elements further with the Italian observation, as is most likely, there will be no need to repeat the laborious
\SourceLeaf{232}%
calculation of an entirely new ephemeris on that basis. It will then be enough to recalculate \textit{some} positions of the planet, since the difference cannot be very considerable and can grow regularly only in slow stages. Dr.\ \textsc{Gauss} has already tried calculating some positions of \textit{Pallas} from his elements III, and the difference is hardly so considerable that it should hinder the recovery of the planet, as the accompanying comparison shows. [The results for elements V have been added here from the manuscript.]
\begin{center}
\begingroup\small\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{l|r|r|r|r|r|r|r|r}
&\multicolumn{2}{c|}{R.A. of $\Pallas$}&&\multicolumn{2}{c|}{Decl. of $\Pallas$}&&R.A.&Decl.\\
1803&III. Elem.&IV. Elem.&Diff.&III. Elem.&IV. Elem.&Diff.&V. Elem.&V. Elem.\\\hline
4 Feb.&$267^{\circ}\ 35^{\prime}$&$267^{\circ}\ 48^{\prime}$&$13^{\prime}$&$5^{\circ}\ 41^{\prime}$&$5^{\circ}\ 38^{\prime}$&$3^{\prime}$&$267^{\circ}\ 45^{\prime}$&$5^{\circ}\ 39^{\prime}$\\
28 June&$275\ 45$&$276\ 17$&$32$&$23\ 12$&$23\ 10$&$2$&$276\ 9$&$23\ 11$
\end{tabular}\endgroup
\end{center}
According to elements III, the opposition of this planet falls on the morning of 30 June in civil time, and according to elements IV on the afternoon of the same day. The difference in declination is entirely insignificant. According to V. 30 June. $2^{\mathrm h}\ 53^{\mathrm m}$ In $277^{\circ}\ 45^{\prime}$ long.
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. PERTURBATIONS.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. November 1802}{en-ceres180211}
\begin{center}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 492—498. November 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Gauss} has meanwhile continued working on the orbit of this planet. Taking into account the perturbations as he calculated them (October issue, p.\ 387) [p.\ 224 of this volume] from his elements VII, together with the latitude equations, for which his calculation and \textsc{Oriani}’s (June issue, p.\ 586. July issue, p.\ 68) [1802. July pp.\ 67—70. —\quad —\quad —\quad \textsc{Oriani}, a skilled calculator so well versed in intricate perturbation calculations, took the trouble to repeat the entire perturbation calculation for \textit{Ceres} with a different assumption about the mean distance and thereby check his original results again. Here is the outcome of this entire calculation, which this great astronomer kindly shared with us.
\[
\begin{aligned}
\text{Let }D&=\text{mean longitude of }\Ceres-\text{mean longitude of }\Jupiter;\\
A^{\prime}&=\text{mean anomaly of }\Jupiter;\\
A&=\text{mean anomaly of }\Ceres.\\
H^{\prime}&=\text{mean longitude of }\Jupiter-\text{mean longitude of }\AscendingNode\Jupiter.\\
H&=\text{mean longitude of }\Ceres-\text{mean longitude of }\AscendingNode\Ceres.
\end{aligned}
\]
It should also be noted that the perturbation equations for any other eccentricity $e$ of the orbit are obtained by multiplying the terms containing $A$ by $\dfrac{e}{0.081406}$, the terms containing $2A$ by $\left(\dfrac{e}{0.081406}\right)^2$, the terms containing $3A$. by $\left(\dfrac{e}{0.081406}\right)^3$.

\Needspace{24\baselineskip}
The resulting equations for the perturbations of \textit{Ceres} by Jupiter, with their changes, are given below.
\SourceLeaf{233}%
The following table gives the perturbations of the heliocentric latitude.
\begin{center}
\begingroup\small
\endgroup
\end{center}
agree almost perfectly], he at once determined the following elements.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}

With these elements Dr.\ \textsc{Gauss} then calculated the perturbations of $\Ceres$ by $\Jupiter$ anew, as follows.
\begin{center}\textit{Secular equations.}\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}
\Needspace{19\baselineskip}
\begin{center}\textit{Periodic equations.}\par\medskip
\textbf{In longitude.}\end{center}
\par\noindent\begin{minipage}[t]{.48\linewidth}\small
\[
\begin{aligned}
&-231^{\prime\prime}00\sin(\Ceres-\Jupiter)\\
&+492.37\sin2(\Ceres-\Jupiter)\\
&+43.85\sin3(\Ceres-\Jupiter)\\
&+10.00\sin4(\Ceres-\Jupiter)\\
&+3.03\sin5(\Ceres-\Jupiter)\\
&+1.04\sin6(\Ceres-\Jupiter)\\
&+0.40\sin7(\Ceres-\Jupiter)\\
&+0.16\sin8(\Ceres-\Jupiter)\\
&-58.90\sin(\Jupiter+16^{\circ}\ 56^{\prime}\ 37^{\prime\prime})\\
&-598.69\sin(\Ceres-2\Jupiter-26^{\circ}\ 6^{\prime}\ 58^{\prime\prime})\\
&-437.75\sin(2\Ceres-3\Jupiter-10^{\circ}\ 54^{\prime}\ 25^{\prime\prime})
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[t]{.515\linewidth}\small
\[
\begin{aligned}
&+54^{\prime\prime}90\sin(3\Ceres-4\Jupiter-10^{\circ}\ 32^{\prime}\ 23^{\prime\prime})\\
&+10.28\sin(4\Ceres-5\Jupiter-10\quad21\quad35^{\prime\prime})\\
&+3.19\sin(5\Ceres-6\Jupiter-10\quad15\quad2^{\prime\prime})\\
&+1.20\sin(6\Ceres-7\Jupiter-10\quad10\quad20^{\prime\prime})\\
&+0.50\sin(7\Ceres-8\Jupiter-10\quad6\quad24^{\prime\prime})\\
&+22.72\sin(2\Ceres-\Jupiter+36\quad0\quad12^{\prime\prime})\\
&-51.80\sin(3\Ceres-2\Jupiter+32\quad47\quad57^{\prime\prime})\\
&-5.74\sin(4\Ceres-3\Jupiter+30\quad41\quad32^{\prime\prime})\\
&-1.65\sin(5\Ceres-4\Jupiter+28\quad53\quad58^{\prime\prime})\\
&-0.69\sin(6\Ceres-5\Jupiter+28\quad13\quad52^{\prime\prime})\\
&-0.26\sin(7\Ceres-6\Jupiter+26\quad41\quad16^{\prime\prime})
\end{aligned}
\]
\end{minipage}\par
\SourceLeaf{234}%
\Needspace{19\baselineskip}
\begin{center}\textbf{In the radius vector.}\end{center}
\par\noindent\begin{minipage}[t]{.48\linewidth}\small
\[
\begin{aligned}
&-0.0000943\\
&+0.0010261\cos(\Ceres-\Jupiter)\\
&-0.0037679\cos2(\Ceres-\Jupiter)\\
&-0.0004176\cos3(\Ceres-\Jupiter)\\
&-0.0001069\cos4(\Ceres-\Jupiter)\\
&-0.0000347\cos5(\Ceres-\Jupiter)\\
&-0.0000127\cos6(\Ceres-\Jupiter)\\
&-0.0000050\cos7(\Ceres-\Jupiter)\\
&-0.0000021\cos8(\Ceres-\Jupiter)\\
&-0.0000614\cos(\Ceres+24^{\circ}\ 13^{\prime}\ 37^{\prime\prime})\\
&+0.0002398\cos(\Jupiter+22\quad58\quad33^{\prime\prime})\\
&+0.0008325\cos(\Ceres-2\Jupiter-23^{\circ}\ 54^{\prime}\ 51^{\prime\prime})
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[t]{.515\linewidth}\small
\[
\begin{aligned}
&+0.0025560\cos(2\Ceres-3\Jupiter-10^{\circ}\ 39^{\prime}\ 20^{\prime\prime})\\
&-0.0004698\cos(3\Ceres-4\Jupiter-10\quad51\quad24^{\prime\prime})\\
&-0.0001048\cos(4\Ceres-5\Jupiter-10\quad46\quad51^{\prime\prime})\\
&-0.0000358\cos(5\Ceres-6\Jupiter-10\quad40\quad14^{\prime\prime})\\
&-0.0000142\cos(6\Ceres-7\Jupiter-10\quad34\quad4^{\prime\prime})\\
&-0.0000061\cos(7\Ceres-8\Jupiter-10\quad28\quad56^{\prime\prime})\\
&-0.0001313\cos(2\Ceres-\Jupiter+37\quad11\quad18^{\prime\prime})\\
&+0.0002928\cos(3\Ceres-2\Jupiter+32\quad17\quad53^{\prime\prime})\\
&+0.0000397\cos(4\Ceres-3\Jupiter+29\quad3\quad25^{\prime\prime})\\
&+0.0000135\cos(5\Ceres-4\Jupiter+26\quad58\quad26^{\prime\prime})\\
&+0.0000057\cos(6\Ceres-5\Jupiter+25\quad46\quad37^{\prime\prime})\\
&+0.0000026\cos(7\Ceres-6\Jupiter+25\quad2\quad49^{\prime\prime})
\end{aligned}
\]
\end{minipage}\par
\begin{center}\textbf{In latitude.}\end{center}
\par\noindent\begin{minipage}[t]{.48\linewidth}\small
\[
\begin{aligned}
&-11^{\prime\prime}60\sin(\Jupiter-78^{\circ}\ 31^{\prime}\ 50^{\prime\prime})\\
&+14.29\sin(\Ceres-2\Jupiter+78^{\circ}\ 31^{\prime}\ 50^{\prime\prime})\\
&+28.73\sin(2\Ceres-3\Jupiter+78\quad31\quad50^{\prime\prime})\\
&-4.81\sin(3\Ceres-4\Jupiter+78\quad31\quad50^{\prime\prime})\\
&-0.96\sin(4\Ceres-5\Jupiter+78\quad31\quad50^{\prime\prime})
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[t]{.515\linewidth}\small
\[
\begin{aligned}
&-0^{\prime\prime}29\sin(5\Ceres-6\Jupiter+78^{\circ}\ 31^{\prime}\ 50^{\prime\prime})\\
&+5.43\sin(2\Ceres-\Jupiter-78\quad31\quad50^{\prime\prime})\\
&+1.34\sin(3\Ceres-2\Jupiter-78\quad31\quad50^{\prime\prime})\\
&+0.44\sin(4\Ceres-3\Jupiter-78\quad31\quad50^{\prime\prime})
\end{aligned}
\]
\end{minipage}\par
Finally, Dr.\ \textsc{Gauss} used these formulas to recalculate the numerical values of the perturbations for the underlying observations. He thus found the following orbital elements, which we will henceforth denote by (VIII).
\begin{center}
\begin{tabular}{r|r|r|r}
\multicolumn{2}{c|}{Epoch for Seeberg}&Aphelion&Node\\\hline
1801&$77^{\circ}\ 19^{\prime}\ 34^{\prime\prime}9$&$326^{\circ}\ 33^{\prime}\ 37^{\prime\prime}$&$80^{\circ}\ 54^{\prime}\ 59^{\prime\prime}$\\
1802&$155\ 28\ 35.1$&$326\ 35\ 39$&$80\ 55\ 0$\\
1803&$233\ 37\ 35.3$&$326\ 37\ 40$&$80\ 55\ 1$
\end{tabular}
\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Daily tropical motion $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$770^{\prime\prime}7951$\\
Tropical period of revolution $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&1681 days 9 hours\\
Eccentricity (1801) $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0788352$\\
Inclination (1801) $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10^{\circ}\ 37^{\prime}\ 56^{\prime\prime}0$\\
Logarithm of the semiaxis $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.4420971$
\end{tabular}\endgroup
\end{center}
These new elements differ so little from the preceding ones that a fresh calculation of the perturbations from them can be regarded as superfluous, since the results cannot differ appreciably from those given above. Out of curiosity, Dr.\ \textsc{Gauss} tried to see how much the new elements VIII would differ from VII around the time of the encounter next year. Leaving aberration out of account, he finds the following for 28 June 1803 at 12 o’clock mean Seeberg time.
\begin{center}
\begin{tabular}{c|r|r}
\shortstack{According to\\elements}&Longitude of $\Ceres$&\shortstack{Latitude of $\Ceres$\\south}\\\hline
VII&$280^{\circ}\ 7^{\prime}\ 43^{\prime\prime}$&$5^{\circ}\ 1^{\prime}\ 21^{\prime\prime}$\\
VIII&$280\ 17\ 58$&$5\ 4\ 53$\\\hline
Difference&$10\ 15$&$3\ 32$
\end{tabular}
\end{center}
\SourceLeaf{235}%

Dr.\ \textsc{Gauss} closes his calculation with this remark. “Given the great trouble it takes to calculate a position of the planet even from the perturbation equations above, it seems hardly advisable as yet to add the equations for Saturn and those for Jupiter that depend on the squares and products of the eccentricities. Their inclusion would otherwise pose no difficulty beyond the \textit{Taedium} of mechanical calculation, especially since, after nearly half a year, we will now be able to give the elements a much higher degree of accuracy with the help of new observations. Since it is so laborious to calculate the value of the equations in each case, I think it will be important to consider how to shorten and simplify the tables for them. I will present my ideas on this to you in due course, along with a \textit{Specimen}.”
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS.]}
\expandafter\def\csname HistoricalNoteText22\endcsname{Observations on the two lately discovered celestial Bodies, by \textsc{William Herschel}. Read before the Royal Society. May 6. 1802. From the Philos.\ Transact.\ MDCCCII.}
\expandafter\def\csname HistoricalNoteText23\endcsname{[Cf.\ Astronomisches Jahrbuch für 1790. \textsc{Wurm} to \textsc{Bode}, Leonberg, 27 February 1787. Von möglichen Planeten und Cometen unsers Sonnensystems. p.\ 168.]}
%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. November 1802}{en-pallas180211}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 499—505. November 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Herschel} was kind enough to send us an offprint of his paper from the \textit{Philosophical Transactions}\HistoricalNote{22}. We already gave our readers its essential contents in an extract from one of his letters in the July issue, p.\ 90. Having read the paper through carefully again, we see no reason to change the opinion we have already expressed on it. We also see from our correspondence that other astronomers, including \textsc{La Lande}, \textsc{Oriani}, \textsc{Piazzi} and \textsc{Gauss}, do not agree with the new classification he proposes. Dr.\ \textsc{Gauss}’s arguments and a particularly apt observation of his against the supposed so-called harmonic law with which the planets’ distances are said to agree deserve special consideration. This perceptive mathematician expresses himself on the matter in a remarkable way in a letter dated 16 October.

“Dr.\ \textsc{Herschel}, as Prof.\ \textsc{Huth}, who visited him in England, told me, still will not tolerate the new planets, although, as far as I know, not a single astronomer has yet approved his proposal. As you so rightly observed, whether we choose to regard \textit{Ceres} and \textit{Pallas} as planets is at bottom a matter of convention. The issue is in no way whether they \textit{are} planets, but whether it is \textit{proper} and \textit{fitting} to \textit{call} these celestial bodies planets. They agree with the \textit{previously known} planets in some respects and differ from them in others. In this year’s July issue you have shown clearly enough that the latter points are quite immaterial. (They cannot even include the inclination of the orbit in the case of \textit{Ceres}, as you observed in last year’s December issue.) What seems to show that astronomers have always regarded a nearly circular orbit and the resulting \textit{enduring presence} as essential is that
\SourceLeaf{236}%
they recognized them as planets at once without further question, as soon as they were satisfied that the orbit had that character. I even think that if the future should confirm the conjecture of our excellent \textsc{Olbers} that \textit{Ceres} and \textit{Pallas} are only fragments of a shattered planet, through the discovery of other fragments, we would still not necessarily have to give up calling them planets. For it seems to me that in examining their claim to the title of planet, what matters more is \textit{whether} these celestial bodies are planets by virtue of their essential property than \textit{how} they \textit{became} planets.

“It is strange that anyone should have wanted to use the so-called law given by Prof.\ \textsc{Titius} as an argument against the two planets. Contrary to the nature of all truths that deserve to be called laws, this relation holds only incidentally for the other planets. For Mercury it does not hold at all, a point that seems to have gone entirely unnoticed so far\hyperlink{native-236-note}{\textsuperscript{*)}}. It seems quite evident to me that the sequence
\[
4,\ 4+3,\ 4+6,\ 4+12,\ 4+24,\ 4+48,\ 4+96,\ 4+192
\]
with which the distances were supposed to agree is not even a continuous sequence. The term preceding $4+3$ cannot be $4$, that is, $4+0$. It has to be $4+1\frac12$. Thus there should be infinitely many terms between $4$ and $4+3$. Or, as \textsc{Wurm} puts it (M.\ C., June 1801 issue, p.\ 594), for Mercury, or for $n=1$, the expression $4+2^{n-2}\,3$ does not give $4$, but $5\frac12$.

“There is nothing to criticize in looking for such approximate correspondences in nature. The greatest men have indulged in such \textit{lusus ingenii}. For all the pride \textsc{Kepler} took in his regular solids, which he had brought into agreement with the planetary distances (he said he would not give up the honor of this discovery for the Electorate of Saxony), he would certainly not have used them to dispute Uranus’s status as a planet if its discovery had been made in his day, merely because Uranus did not fit his ideas. Without any doubt he would instead have abandoned those ideas at once. You did just that. You too considered that law of \textsc{Titius}, but you called your reflections mere dreams and dropped them as soon as they began to contradict the facts.”
\par\nobreak\smallskip
\noindent\rule{.24\linewidth}{.3pt}\par\nobreak\smallskip
{\footnotesize\indent\hypertarget{native-236-note}{}*)\enspace\csname HistoricalNoteText23\endcsname\par}
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [MERCURY TRANSIT.]}
\GaussNewcommand{\MercurySymbol}{\Mercury}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Transit of Mercury Across the Sun, 3 November 1802}{en-mercur18021103}
\begin{center}
TRANSIT OF MERCURY ACROSS THE SUN, 3 NOVEMBER 1802.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 567—575. December 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

In \textit{Braunschweig}, Dr.\ \textsc{Gauss} observed the \textit{internal} contact of egress at $0^{\mathrm u}\ 39^{\mathrm m}\ 16^{\mathrm s}$ and \textit{external} contact at $0^{\mathrm u}\ 40^{\mathrm m}\ 48^{\mathrm s}$ true time. [Manuscript. Egress of $\Mercury$ observed in Braunschweig on 9 Nov.\ $0^{\mathrm u}\ 23^{\mathrm m}\ 17^{\mathrm s}$ internal contact, $0^{\mathrm u}\ 24^{\mathrm m}\ 49^{\mathrm s}$ external contact, mean time.] He used a two-foot achromat made by \textsc{Baumann}, in which Mercury and the beautiful group of sunspots it passed by could be seen very clearly. Unfortunately, he was unable to determine the time as accurately as he would have liked. Dr.\ \textsc{Gauss} shares this difficulty
\SourceLeaf{237}%
at this time of year with several astronomers who have no transit instrument. As it was, he had to make do with a few individual altitudes of the Sun, taken after 1 o’clock on an uncovered oil horizon, to determine the time. For this reason, and because this is the first observation of its kind he has made, he asks for indulgence if his observation should fail to agree exactly with others. Besides observing the egress, he also tried using the telescope as a ring micrometer and measured several differences in right ascension between Mercury and the center of the Sun. He himself has little confidence in their accuracy. They can in any case be checked by calculation.
\begin{center}
\begin{tabular}{r|r}
True time&\shortstack{Difference in RA\\$\odot-\Mercury$}\\\hline
$23^{\mathrm u}\ 26^{\mathrm m}\ 6^{\mathrm s}$&$7^{\prime}\ 51^{\prime\prime}$\\
$23\ 42\ 30$&$9\ 29$\\
$23\ 50\ 28$&$10\ 3$\\
$0\ 3\ 25$&$11\ 37$\\
$0\ 25\ 14$&$13\ 41$
\end{tabular}
\end{center}
—\quad —\quad —
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTS V.]}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. December 1802}{en-pallas180212}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VI. pp.\ 579—583. December 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Gauss} has now compared all these observations by \textsc{Oriani} in Milan with his elements III for the orbit of this planet [p.\ 218 of this volume] and found the following agreement.
\Needspace{22\baselineskip}
\begin{center}\textit{Comparison of \textsc{Oriani}’s observations made with the Milan equatorial sector and Dr.\ \textsc{Gauss}’s elements III for the orbit.}\end{center}
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}
\endgroup
\end{center}

Dr.\ \textsc{Gauss} did later give a fourth set of improved elements (October issue, p.\ 394) [p.\ 223 of this volume], but did not himself compare the Milan observations above with them. He did, however, make the following comparison, from which one can judge roughly how much better elements IV agree with the observations than elements III do.
\begin{center}
Elements IV give\par\medskip
%
\par\medskip
than elements III.
\end{center}

Thus, around the end of the observations, elements III give a right ascension about 1 minute too small, while elements IV give one about $20^{\prime\prime}$ too large. The declinations agree fairly well in both cases, as far as the accuracy of the observations permits.

Using these latest observations by \textsc{Oriani}, Dr.\ \textsc{Gauss} has now also improved the elements of this orbit for the fifth time and obtained the following quantities.
\Needspace{14\baselineskip}
\begin{center}\textit{Elements V of Pallas Olbersiana.}\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
\shortstack[l]{Epoch of 31 March 1802\\at noon in Seeberg}&$162^{\circ}\ 46^{\prime}\ 58^{\prime\prime}2$\\
Aphelion $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$301\ 28\ 24.0$\\
Ascending node $\ .\ .\ .\ .\ .\ .$&$172\ 27\ 3.0$\\
Mean daily tropical motion $\ .$&$769^{\prime\prime}583$\\[3pt]
Logarithm of the semimajor axis&$0.4425529$\\
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.244976$\\
Orbital inclination $\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 37^{\prime}\ 40^{\prime\prime}$
\end{tabular}\endgroup
\end{center}

Dr.\ \textsc{Gauss} then compared the latest of all \textsc{Messier}’s observations with these elements (November issue, p.\ 502). He obtained the values below.
\Needspace{12\baselineskip}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1802&\shortstack{Mean time\\in Paris}&\shortstack{Calculated RA\\of Pallas}&\shortstack{Difference\\R—B}\\\hline
21 Sept.\ &$7^{\mathrm u}\ 28^{\mathrm m}$&$215^{\circ}\ 49^{\prime}\ 14^{\prime\prime}$&$+28^{\prime\prime}$
\end{tabular}\par\medskip
\begin{tabular}{r|r|r|r}
\shortstack{Calculated declination\\of Pallas}&\shortstack{Difference\\R—B}&\shortstack{Distance\\from the $\Earth$}&Brightness\\\hline
$9^{\circ}\ 0^{\prime}\ 16^{\prime\prime}\ \mathrm N.$&$+48^{\prime\prime}$&$3.518$&$0.485$
\end{tabular}\endgroup
\end{center}

The difference between calculation and observation is therefore still moderate. Dr.\ \textsc{Gauss} writes as follows.
“Since this observation by \textsc{Messier} was made in such an unfavorable position (by a rough calculation, Pallas was only 13 degrees above the horizon), I fully agree with you that one can draw little that is reliable from this \textit{single} observation for improving the elements. In any case, the improvement would probably have no very considerable effect on the position of \textit{Pallas} next year. I have recalculated several positions using elements V
\SourceLeaf{239}%
and found that for 4 Feb., 24 March, 11 May and 28 June 1803, the right ascensions were smaller by $3\frac12$ min., $5\frac12$ min., $7\frac12$ min. and 9 min., respectively, and the declinations were all about 1 min. greater than in the ephemeris calculated from elements IV.” (October issue, p.\ 395.) [p.\ 224 of this volume.]

To leave nothing more to be desired here either, Dr.\ \textsc{Gauss} has recalculated the whole ephemeris for the motion of Pallas in 1803 from elements V and extended it by another month. On 3 April 1803, \textit{Pallas} will begin to exceed the brightness it had on 21 September of this year, and it can then be observed at a much greater altitude above the horizon. There can now be little doubt that it will be visible in our more powerful telescopes. The ephemeris follows. [The ephemeris from 4 Feb.\ to 9 Aug.\ 1803, giving right ascension, declination and brightness in the form used so far.]

In the third column, the unit is the brightness the planet would have at a distance of 1 from the Sun and the Earth. On this scale its brightness in 1802 was as follows.
\begin{center}
\begingroup\small
\begin{tabular}{llr r l}
1802&April&4 $\ .\ .$&$0.08997$&[Manuscript.] More precisely $0.09019$\\
&May&16 $\ .\ .$&$0.04740$&\\
&Aug.&10 $\ .\ .$&$0.01455$&\\
&Sept.&21 $\ .\ .$&$0.01030$&
\end{tabular}\par\medskip
\begin{tabular}{llr r}
1801&Jan.&1 $\ .\ .$&$0.03637$\\
&Feb.&11 $\ .\ .$&$0.02409$\\
&Dec.&7 $\ .\ .$&$0.02494$\\
1802&Feb.&26 $\ .\ .$&$0.05633$
\end{tabular}\endgroup
\end{center}
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [GAUSS TO BODE.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\bigskip\Needspace{12\baselineskip}
\pdfbookmark[1]{Gauss to Bode. 3 March 1803}{en-bode18030303}
\begin{center}
GAUSS TO BODE.\par
\medskip\hrule\medskip
Astronomisches Jahrbuch für 1806. pp.\ 179—180. Berlin 1803.\par
\medskip\hrule
\end{center}\medskip
\begin{flushright}Braunschweig, 3 March 1803.\end{flushright}

Your — will probably already have received the important news from Mr.\ \textsc{Harding} himself that \textsc{Olbers}’s planet was found again so early at Lilienthal. You probably already have Dr.\ \textsc{Olbers}’s observations as well. I hope you will welcome a fuller account of the results as well. The weather here has been very bad since 23 Feb., and now there is the moonlight as well. Observations will therefore probably remain interrupted a little longer.

Here is the comparison of \textsc{Olbers}’s observation with my elements V, from which the ephemeris in the December issue of the M.\ C. was calculated.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r|r|r}
& &\multicolumn{2}{c|}{Calculated}&\multicolumn{2}{c}{Difference R—B}\\
1803&\shortstack{Mean time\\in Bremen}&R.A.&Decl.&R.A.&Decl.\\\hline
Feb.\ 21&$17^{\mathrm u}\ 6^{\mathrm m}\ 10^{\mathrm s}$&$272^{\circ}\ 58^{\prime}\ 47^{\prime\prime}$&$7^{\circ}\ 30^{\prime}\ 40^{\prime\prime}$&$+2^{\prime}\ 2^{\prime\prime}$&$-34^{\prime\prime}$\\
23&$15\ 24\ 36$&$273\ 31\ 14$&$7\ 45\ 4$&$+2\ 35$&$-57$
\end{tabular}\endgroup
\end{center}

I could not resist making a preliminary correction to the elements on this basis. I shall wait to give better ones until more numerous and more precise observations are available. Your — will see from the comparison with elements V [p.\ 233 of this volume] that the difference is very small:
\SourceLeaf{240}%
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Epoch 1803 on the Seeberg meridian $\ .\ .$&$221^{\circ}\ 28^{\prime}\ 54^{\prime\prime}0$\\
Annual trop. motion (365 d.) $\ .\ .$&$78\ 0\ 36.9$\\
Daily $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}416$\\
Aphelion 1803, fixed relative to the stars $\ .$&$301^{\circ}\ 24^{\prime}\ 13^{\prime\prime}$\\[3pt]
Node $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$172^{\circ}\ 28^{\prime}\ 8^{\prime\prime}$\\
Eccentricity $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.245619$\\
Logarithm of the semimajor axis&$0.4426160$\\
Inclination of the orbit $\ .\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 38^{\prime}\ 20^{\prime\prime}$
\end{tabular}\endgroup
\end{center}

These elements represent the observation as follows:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r|r}
&\multicolumn{2}{c|}{Calculated}&\multicolumn{2}{c}{Difference R—B}\\
1803&R.A.&Decl.&R.A.&Decl.\\\hline
Feb.\ 21&$272^{\circ}\ 56^{\prime}\ 25^{\prime\prime}0$&$7^{\circ}\ 31^{\prime}\ 29^{\prime\prime}8$&$-20^{\prime\prime}0$&$+15^{\prime\prime}8$\\
23&$273\ 28\ 46.8$&$7\ 45\ 52.3$&$+7.8$&$-7.7$
\end{tabular}\endgroup
\end{center}
It will therefore be possible to find the planet throughout this year as easily as one could wish.

It is to be hoped that $\Ceres$ too will soon be found again. Since it lies low in the southern sky this time, it will probably be found sooner in Italy and France than here.

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. PERTURBATIONS.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\bigskip\Needspace{13\baselineskip}
\pdfbookmark[1]{Tables for the Perturbations of Ceres. March 1803}{en-ceresstoerungen180303}
\begin{center}
TABLES FOR THE PERTURBATIONS OF CERES.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Vol. VII, pp.\ 259—262. March 1803.\par
\medskip\hrule\bigskip
GAUSS TO VON ZACH.
\end{center}\medskip
\begin{flushright}Braunschweig, 26 December 1802.\end{flushright}

Some time ago I wrote to you that I had been thinking about shortening the tables for the perturbations of \textit{Ceres} and intended to send you a sample later. (Mon. Corr. vol. VI, p.\ 498) [p.\ 230 of this volume] I now have the honor of explaining the matter more fully and sending you a table \textit{in extenso} in place of a sample.

Even at this point, with my calculations still limited to the perturbations due to Jupiter and to the first powers of the eccentricities, there are so many equations that it would be extremely laborious to calculate their numerical values for a large number of positions from the formulas themselves without tables. Even with tables arranged in the usual way, however, the work really is laborious. For \textit{all} the equations printed in the November 1802 issue of the M.\ C. [p.\ 228 of this volume], \textit{forty} tables would be needed, and nearly \textit{thirty} even if the smaller equations that amount individually to less than $2^{\prime\prime}$ were omitted. Forming so many arguments, looking them up in so many tables and making so many additions still takes a great deal of patience if it has to be done often.
I have therefore tried to shorten these tables in a more convenient way. The first \textit{eight} equations \textit{for longitude} (the first coefficient on p.\ 495 [228], incidentally, has to change from $230^{\prime\prime}00$ to $231^{\prime\prime}00$) naturally go into \textit{one} table, whose argument is $\Ceres-\Jupiter$. The other fourteen, however, would require as many tables. They could be put into a double-entry table, but it would be so large, tedious to calculate and cumbersome to use as to be out of the question. I have therefore chosen the following procedure:
\SourceLeaf{241}%

If I write $\Ceres-\Jupiter$ as $D$ for brevity, with a little attention one can see that each of these fourteen equations can be put into the form
\[
a\sin(iD-\Ceres-A)=a\sin(iD-A)\cos\Ceres-a\cos(iD-A)\sin\Ceres
\]
where $i$ represents positive and negative integers. The sum of all the equations will therefore be expressed by $P\cos\Ceres-Q\sin\Ceres$, where $P$ and $Q$ are functions of $D$. If one sets
\[
\frac PQ=\operatorname{tang}\varphi,\quad
\frac P{\sin\varphi}=\frac Q{\cos\varphi}=R,
\]
then $R$ and $\varphi$ also depend only on $D$, and the sum of all fourteen equations
\[
=R\sin(\varphi-\Ceres)
\]
Thus in a table with argument $D$, for every value of $D$ one can enter the corresponding values of $R$ and $\varphi$ and immediately obtain the combined value of all those equations by a very easy calculation. I have, however, decided against tabulating $\varphi$ and entered $\varphi-2D$ instead, because this angle varies less than $\varphi$ and only oscillates periodically within certain limits as $D$ takes all values from $0$ to $360^{\circ}$, whereas $\varphi$ would make two revolutions in that time. This $\varphi-2D$ is denoted by $B$ in the third table, just as the $R$ above is denoted by $A$. In this way, the combined value of all the equations for longitude that depend on the first power of the eccentricity is
\[
A\sin(B+2D-\Ceres)=A\sin(B+\Ceres-2\Jupiter)
\]

Similarly, the equations for the radius vector that are independent of the eccentricity are included in Table II. Those that depend on the first powers of the eccentricities are put into the form $A\sin(B+2\Ceres-3\Jupiter)$ in Table IV. Finally, Table V puts into that same form all the equations for latitude listed in the November issue [p.\ 229 of this volume].

In this way we have only five tables. This does call for some trigonometric calculation, but I at least find it far more convenient than having to look up each of the equations combined here in a separate table. Some further changes could also be made to advantage, for example by replacing $A$ directly with $\log A$, \textit{or by some other means}. But I shall leave this for the future, since these tables are only meant to serve until future observations have led to further corrections of the elements and the perturbations have accordingly been calculated more accurately and more completely. For now I think these tables should serve me well, especially when I calculate next year’s observations.

\Needspace{7\baselineskip}
\begin{center}\textit{Remarks.}\end{center}
1.\quad $\Ceres$ and $\Jupiter$ denote the mean heliocentric longitudes of Ceres and Jupiter.

2.\quad The perturbations of the radius vector are expressed in millionths of the radius of the Earth’s orbit.

3.\quad In the perturbations of latitude, and in the second parts of the perturbations of longitude and of the radius vector, $A$ is to be treated as positive, and due attention must be paid to the sign of the sine of $B+\Ceres-2\Jupiter$ and of $B+2\Ceres-3\Jupiter$.

4.\quad For latitude, take $B$ from the first column for the first six signs of the argument, or when descending. Take it from the third column in the last six signs, or when ascending. Both use the same $A$. The arrangement of the table makes this clear.
%
\clearpage
\fancyhead[L]{\small PERTURBATIONS OF CERES DUE TO JUPITER.}

\SourceLeaf{242}%

\begin{center}PERTURBATIONS OF CERES DUE TO JUPITER.\end{center}

\begin{center}
Table I. Perturbation of \textit{longitude}.\par First part. Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.08}
\endgroup
\end{center}

\clearpage

\begin{center}
Table III. Perturbation of the \textit{radius vector}.\par First part. Arg. $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\clearpage

\SourceLeaf{243}%

\begin{center}PERTURBATIONS OF CERES DUE TO JUPITER.\end{center}

\begin{center}
Table II. For the second part of the perturbation of \textit{longitude}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}To obtain this second part, multiply $A$ by $\sin(B+\Ceres-2\Jupiter)$.\end{center}

\clearpage

\SourceLeaf{244}%

\begin{center}PERTURBATIONS OF CERES DUE TO JUPITER.\end{center}

\begin{center}
Table II. For the second part of the perturbation of \textit{longitude}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}To obtain this second part, multiply $A$ by $\sin(B+\Ceres-2\Jupiter)$.\end{center}

\clearpage

\SourceLeaf{245}%

\begin{center}PERTURBATIONS OF CERES DUE TO JUPITER.\end{center}

\begin{center}
Table IV. For the second part of the perturbation of the \textit{radius vector}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}Multiplying $A$ by $\sin(B+2\Ceres-3\Jupiter)$ gives this second part.\end{center}

\clearpage

\SourceLeaf{246}%

\begin{center}PERTURBATIONS OF CERES DUE TO JUPITER.\end{center}

\begin{center}
Table IV. For the second part of the perturbation of the \textit{radius vector}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}To obtain this second part, multiply $A$ by $\sin(B+2\Ceres-3\Jupiter)$.\end{center}

\clearpage

\SourceLeaf{247}%

\begin{center}PERTURBATIONS OF CERES DUE TO JUPITER.\end{center}

\begin{center}
Table V. For the perturbation of \textit{latitude}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}This perturbation is $A\sin(B+2\Ceres-3\Jupiter)$.\end{center}

\clearpage

\SourceLeaf{248}%

\begin{center}PERTURBATIONS OF CERES DUE TO JUPITER.\end{center}

\begin{center}
Table V. For the perturbation of \textit{latitude}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}This perturbation is $A\sin(B+2\Ceres-3\Jupiter)$.\end{center}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTS VI.]}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\SourceLeaf{249}%
\pdfbookmark[1]{Pallas. April and May 1803}{en-pallas18030405}
\Needspace{10\baselineskip}
\begin{center}
PALLAS.
\end{center}

Monatliche Correspondenz. Vol. VII, pp.\ 369—375 and 466—469. April and May 1803.

[The April issue gives the substance of the letter to \textsc{Bode} of 3 March. See above, p.\ 233. The May issue also contains the following passage:]

— — — These observations [by Dr.\ \textsc{Olbers}] still agree remarkably well with Dr.\ \textsc{Gauss}’s elements VI for the orbit. Here is the comparison:

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{lrl}
\multicolumn{3}{l}{1803 March 4. $17^u\,11^m\,41^s$ Bremen mean time} \\
Calculated R.A. $\Pallas$ & $275^{\circ}\,52^{\prime}\,35^{\prime\prime}9$ & Difference. R—B, $-2^{\prime\prime}1$ \\
Calculated decl. $\Pallas$ & $8\ 58\ 18.1$ & Difference. R—B, $-4.9$ \\
\end{tabular}\endgroup
\end{center}

Since the error in the earlier elements V is so small and is also always known with sufficient accuracy, the ephemeris given in our December issue will be quite sufficient for finding the planet throughout the period it covers. The right ascension in it is now $2\tfrac{1}{2}$ min.\ too large, and on 9 August it will be $4^{\prime}\,6^{\prime\prime}$ too large, insofar as one can rely on the continued agreement of the new elements. — — — Dr.\ \textsc{Gauss} has meanwhile extended the ephemeris of \emph{Pallas} [in the form he has used so far], using the new elements VI [from 9 Aug.] to 23 Oct.\ 1803. One will probably be unable to follow it for longer, since as early as 18 Sept.\ it will begin to be fainter than it was when it was rediscovered.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\clearpage
\pdfbookmark[1]{Pallas. June 1803}{en-pallas180306}
\Needspace{28\baselineskip}
\begin{center}
PALLAS.
\end{center}

Monatliche Correspondenz. Vol. VII, pp.\ 556—560. June 1803.

— — —

Dr.\ \textsc{Gauss} continues tirelessly to compare \textsc{Olbers}’s observations of \emph{Pallas} with his elements VI. Here is the result for the observations from 16 March to 13 April. One will be pleased to see that those elements still agree well and that the differences are scarcely greater than the uncertainties to be expected in the observations themselves, especially in the declinations, which Dr.\ \textsc{Olbers} himself describes as very uncertain:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
1803 & \shortstack{Mean time\\in\\Bremen} & \shortstack{Calculated\\right ascension\\of Pallas} & \shortstack{Calculated\\north declination\\of Pallas} & \shortstack{Difference\\in R.A.\\R—B} & \shortstack{in decl.\\R—B} \\ \hline
March 16 & $14^u\,10^m\,28^s$ & $278^{\circ}\,37^{\prime}\,10^{\prime\prime}1$ & $10^{\circ}\,43^{\prime}\,18^{\prime\prime}7$ & $-5^{\prime\prime}9$ & $+57^{\prime\prime}7$ \\
21 & $13\,40\,47$ & $279\,37\,19.0$ & $11\,30\,22.1$ & $+14.0$ & $+19.1$ \\
22 & $13\,14\,22$ & $279\,48\,30.2$ & $11\,39\,49.6$ & $+20.2$ & $+64.6$ \\
24 & $13\,2\,12$ & $280\,10\,29.9$ & $11\,59\,11.0$ & $+4.9$ & $+28.0$ \\
31 & $13\,24\,25$ & $281\,20\,15.1$ & $13\,8\,54.8$ & $-2.9$ & $+4.8$ \\
April 11 & $12\,10\,9$ & $282\,43\,33.5$ & $15\,0\,59.4$ & $-16.5$ & $+9.4$ \\
12 & $12\,12\,18$ & $282\,49\,32.1$ & $15\,11\,21.3$ & $-11.9$ & $+4.3$ \\
13 & $12\,13\,41$ & $282\,55\,13.0$ & $15\,21\,42.8$ & $-2.0$ & $+24.8$ \\
\end{tabular}\endgroup
\end{center}

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTS VI.]}
\pdfbookmark[1]{Pallas. July 1803}{en-pallas180307}
\Needspace{28\baselineskip}
\SourceLeaf{250}%
\begin{center}\textsc{Pallas.}\end{center}

\medskip
Monatliche Correspondenz. Vol. VIII, pp.\ 90—93. July 1803.

\medskip
— — —

\medskip
{\rightskip=0pt plus 1em
Dr.\ \textsc{Gauss} has continued to compare his elements VI with \textsc{Olbers}’s observations and has found the following agreement:\par}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
1803 & \shortstack{Mean time\\in\\Bremen} & \shortstack{Calculated\\right ascension\\of Pallas} & \shortstack{Calculated\\declination\\of Pallas} & \shortstack{Difference\\in R.A.\\R—B} & \shortstack{in decl.\\R—B} \\ \hline
April 15 & $12^u\,3^m\,34^s$ & $283^{\circ}\,5^{\prime}\,39^{\prime\prime}9$ & $15^{\circ}\,42^{\prime}\,20^{\prime\prime}3$ & $-\,1^{\prime\prime}1$ & $+\,9^{\prime\prime}3$ \\
20 & $12\,55\,28$ & $283\,26\,47.3$ & $16\,34\,18.4$ & $-\,8.7$ & $-\,32.6$ \\
24 & $11\,50\,56$ & $283\,38\,3.9$ & $17\,14\,30.4$ & $+\,20.9$ & $-\,16.6$ \\
25 & $12\,16\,41$ & $283\,40\,0.6$ & $17\,25\,0.7$ & $+\,15.6$ & $-\,30.3$ \\
May 11 & $11\,22\,17$ & $283\,29\,40.1$ & $19\,57\,28.6$ & $-\,12.9$ & $+\,26.6$ \\
12 & $11\,50\,10$ & $283\,26\,14.9$ & $20\,6\,23.9$ & $-\,15.1$ & $+\,19.9$ \\
20 & $11\,38\,40$ & $282\,48\,3.6$ & $21\,11\,25.3$ & $+\,4.6$ & $+\,4.3$ \\
31 & $10\,57\,47$ & $281\,24\,52.3$ & $22\,22\,35.8$ & $+\,2.3$ & $-\,10.2$ \\
June 1 & $10\,52\,5$ & $281\,15\,44.6$ & $22\,27\,49.1$ & $-\,8.4$ & $-\,8.9$ \\
1 & $11\,9\,33$ & $281\,15\,37.9$ & $22\,27\,52.9$ & $-\,1.3$ & $-\,13.1$ \\
\end{tabular}\endgroup
\end{center}

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTS IX.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\pdfbookmark[1]{Ceres. September and October 1803}{en-ceres18030910}
\Needspace{10\baselineskip}
\centerline{\textsc{Ceres.}}

\medskip
Monatliche Correspondenz. Vol. VIII, pp.\ 288—291 and pp.\ 369—371. September and October 1803.

\medskip
— — —

\medskip
Meanwhile, Dr.\ \textsc{Gauss} investigated what correction to his latest elements (VIII) followed from the Bremen observations and the three Palermo observations given on p.\ 94 of the July issue. A slight change was enough to bring these new observations into agreement with the old ones. Only the node had to be moved 3 minutes farther than for the observations made at Palermo in 1801. One may hope that a fuller calculation of the perturbations will eventually justify this. For now, here are these new elements (IX).

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoch for Seeberg 1803 . . . . . . . . . . . . & $233^{\circ}\ 36^{\prime}\ 3^{\prime\prime}1$ \\
Tropical motion in 365 days . . . . . . . . . & $78\ 8\ 7.2$ \\
Tropical motion in one day . . . . . . . . & $770^{\prime\prime}650$ \\
Logarithm of the semimajor axis . . . . . . . . & $0.4421516$ \\
Aphelion 1803 . . . . . . . . . . . . . . . & $326^{\circ}\ 33^{\prime}\ 18^{\prime\prime}$ \\
Node 1803 . . . . . . . . . . . . . . . . . & $80\ 58\ 22$ \\
Eccentricity . . . . . . . . . . . . . . . . & $0.0788941$ \\
Inclination . . . . . . . . . . . . . . . . . . & $10^{\circ}\ 37^{\prime}\ 54^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{251}%

Here is how these elements agree with the three observations by \textsc{Piazzi} mentioned above:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
 & & \multicolumn{2}{c|}{Calculated} & \multicolumn{2}{c}{Difference R—B} \\ \cline{3-6}
1803 & \shortstack{Mean time\\in Palermo} & \shortstack{Right ascension\\of $\Ceres$} & \shortstack{Declination\\of $\Ceres$} & in R.A. & in decl. \\ \hline
May 12 & $15^u\,53^m\,37^s7$ & $288^{\circ}\,19^{\prime}\,17^{\prime\prime}9$ & $24^{\circ}\,36^{\prime}\,22^{\prime\prime}0$ & $+\,2^{\prime\prime}9$ & $+\,9^{\prime\prime}0$ \\
--- 13 & $15\,49\,41.3$ & $288\,18\,57.3$ & $24\,39\,57.2$ & $-\,10.2$ & $-\,4.2$ \\
--- 14 & $15\,45\,41.9$ & $288\,18\,13.1$ & $24\,43\,36.7$ & $-\,1.9$ & $+\,5.6$ \\
\end{tabular}\endgroup
\end{center}

[The October issue contains the ephemeris calculated from \textsc{Gauss}’s elements IX. It runs from 30 April 1804 to 19 January 1805 at three-day intervals, for midnight at Seeberg. It gives the right ascension and declination to the nearest minute, the brightness to five decimal places, and also the mean time of transit across the meridian.]

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES AND PALLAS.]}
\pdfbookmark[1]{Ceres and Pallas. March 1804}{en-cerespallas180403}
\Needspace{10\baselineskip}
\centerline{\textsc{Ceres and Pallas.}}

\medskip
Monatliche Correspondenz. Vol. IX, pp.\ 246—250. March 1804.

\medskip
On p.\ 370 of last October’s issue, we already published an ephemeris of the geocentric path of \emph{Ceres} for 1804, calculated by Dr.\ \textsc{Gauss} from his elements for its orbit, refined for the ninth time. On p.\ 535 of the December issue, we promised a chart of this course by Inspector \textsc{Harding} in Lilienthal. The chart now accompanies this issue.

{\rightskip=0pt plus 1em
Dr.\ \textsc{Gauss} has since corrected the elements of the orbit of \emph{Pallas} once more using the latest observations. From these orbital elements, now refined for the seventh time, he calculated the ephemeris below. We will likewise follow it with a chart of the planet’s geocentric path drawn up by Inspector \textsc{Harding}. [The ephemeris runs from 30 April 1804 to 19 January 1805 and gives the right ascension, declination, distance from Earth, and brightness in the form used up to now.]\par}

At some points the difference from the ephemeris given by Prof.\ \textsc{Bode} on p.\ 91 of the Berlin Astronomical Yearbook for 1806 is considerable. Observing \emph{Pallas} will be somewhat easier again this year than it was last year. On 23 July this year it reaches the peak brightness of 20 June last year, and on 7 September it becomes more than $\frac{1}{4}$ brighter still. In addition, the nights are completely dark, and \emph{Pegasus} and \emph{Aquarius} are less crowded with stars than the region the planet occupied last year. This time it reached as early as 5 June the brightness at which it was first found last year, and on 18 May it reached the brightness of 10 October 1803, when Dr.\ \textsc{Olbers} last observed it.

The latest elements (VII), from which Dr.\ \textsc{Gauss} calculated the above ephemeris for the orbit of \emph{Pallas}, are as follows:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoch (Seeberg) 1803 . . . . . . & $221^{\circ}\ 29^{\prime}\ 32^{\prime\prime}0$ \\
Daily tropical motion . . . & $770^{\prime\prime}0446$ \\
Annual tropical motion . . . & $78^{\circ}\ 4^{\prime}\ 26^{\prime\prime}3$ \\
Aphelion 1803 . . . . . . . & $301\ 17\ 34.4$ \\
Eccentricity . . . . . . . . . & $0.2457396$ \\
Logarithm of the semimajor axis  & $0.4423790$ \\
Ascending node 1803 . . . . . . & $172^{\circ}\ 28^{\prime}\ 13^{\prime\prime}7$ \\
Inclination of the orbit . . . . . . . & $34\ 38\ 1.1$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{252}%

In last December’s issue, on p.\ 536, we published a short list, drawn from \textsc{Piazzi}’s large star catalogue, of stars that will lie on or near the path of \emph{Ceres}. Here we likewise give a short selection from that catalogue of stars that will come very close to \emph{Pallas} and can be compared with it.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [NEW COMET.]}
\pdfbookmark[1]{New Comet. May 1804}{en-comet180405}
\Needspace{10\baselineskip}
\centerline{\textsc{New Comet.}}

\medskip
Monatliche Correspondenz. Vol. IX. Pp. 432---435. May 1804.

\medskip
The new comet discovered by Dr. \textsc{Olbers} on 12 March was also discovered in Marseille, at the naval observatory, by \textsc{Pons} on 7 March. On 10 March the astronomer \textsc{Bouvard} of the Paris National Observatory also discovered it. At $15^u\ 57^m$ mean time he found its right ascension to be $220^{\circ}\ 4^{\prime}$ and its southern declination $1^{\circ}\ 41^{\prime}$. On 11 March at $15^u\ 39^m$ mean time he found a right ascension of $220^{\circ}\ 10^{\prime}$ and a northern declination of $2^{\circ}\ 44^{\prime}$. On 29 March at $9^u$ mean time he found a right ascension of $218^{\circ}\ 40^{\prime}$ and a northern declination of $46^{\circ}\ 37^{\prime}$.

\textsc{Messier} also followed this comet in Paris. On 17 March at $11^u\ 34^m\ 18^s$ true time he observed right ascension $220^{\circ}\ 29^{\prime}\ 45^{\prime\prime}$ and northern declination $26^{\circ}\ 18^{\prime}\ 24^{\prime\prime}$.

\Needspace{18\baselineskip}
Dr. \textsc{Olbers} observed this comet on ten days through 1 April. From these observations Dr. \textsc{Gauss} obtained the following parabolic elements of its orbit:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Time of perihelion, 13 February 1804 . . . . . & $14^u\ 49^m\ 51^s$ mean Seeberg time \\
Logarithm of the distance . . . . . . . . & $0.0298575$ \\
\end{tabular}\endgroup
\end{center}
{\fontsize{8}{10}\selectfont
\[\left.\begin{array}{ll}\text{Longitude of perihelion . . . . . . . . . .}&148^{\circ}\ 44^{\prime}\ 51^{\prime\prime}\\\text{Longitude of the ascending node . . . . . .}&176\ 47\ 58\end{array}\right\}\begin{array}{l}\text{both measured from}\\\text{the mean equinox}\end{array}\]}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Inclination of the orbit . . . . . . . . . . . & $56\ 28\ 40$ \\
Motion . . . . . . . . . . . . . . & prograde. \\
\end{tabular}\endgroup
\end{center}

Using these elements, the comparison with all of \textsc{Olbers}’s observations is as follows:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mean time\\Bremen} & \multicolumn{2}{c}{\shortstack{Difference between calculation\\and observation}} \\ \cline{3-4}
 & & in R.A. & in decl. \\ \hline
12 March & $12^u\,56^m\,13^s$ & $+9^{\prime\prime}$ & $0^{\prime\prime}$ \\
13 & $11\,40\,43$ & $-19$ & $-7$ \\
14 & $12\,22\,26$ & $+22$ & $+92$ \\
15 & $8\,54\,41$ & $-31$ & $-79$ \\
20 & $9\,22\,52$ & $-247 ::$ & $+121 ::$ \\
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r}
1802 & \shortstack{Mean time\\Bremen} & \multicolumn{2}{c}{\shortstack{Difference between calculation\\and observation}} \\ \cline{3-4}
 & & in R.A. & in decl. \\ \hline
22 March & $8^u\,59^m\,13^s$ & $-143^{\prime\prime}$ & $+85^{\prime\prime}$ \\
27 & $8\,59\,43$ & $-55$ & $-152$ \\
28 & $8\,28\,2$ & $-27$ & $+32$ \\
29 & $8\,45\,41$ & $-26$ & $+33$ \\
1 April & $9\,1\,52$ & $+28$ & $-1$ \\
\end{tabular}\endgroup
\end{center}

\noindent Here the errors vary so irregularly, especially in declination, that they may reasonably be attributed in large part to the observations. Dr. \textsc{Olbers} himself describes the observation of 20 March as quite doubtful.

In this comparison Dr. \textsc{Gauss} took account of. both nutation and aberration, as well as parallax. The latter is not entirely negligible, particularly for the first observations, when the distance of the com%
\SourceLeaf{253}%
et from Earth was only a quarter of the Sun’s distance. He was therefore all the more willing to take it into account, since it adds almost no work.
For these calculations he used the method explained in the excellent paper printed on p. 385 [p. 94 of this volume] of the present issue. For the constants $A$, $B$, $C$, $a$, $b$, $c$ he found the following values for the direct calculation of right ascension and declination:
\[
A = 268^{\circ}\ 14^{\prime}\ 21^{\prime\prime}, \quad B = 176^{\circ}\ 29^{\prime}\ 48^{\prime\prime}, \quad C = 2^{\circ}\ 19^{\prime}\ 58^{\prime\prime}
\]
\[
a = 87\ \ 19\ \ 38, \quad b = 56\ \ 56\ \ 7, \quad c = 33\ \ 12\ \ 3
\]

\Needspace{22\baselineskip}
\indent The \emph{constants} already refer to the true equator and thus include the nutation, which is to be regarded as constant over so short a time. If $v$ is the true anomaly of the comet, the coordinates $x$, $y$, $z$ are therefore found at once by the following very simple formulas:

\[
\begin{aligned}
x &= \frac{\alpha \sin(v + 240^{\circ}\ 11^{\prime}\ 14^{\prime\prime})}{\cos\frac{1}{2}v^2}, \\[5pt]
y &= \frac{\varbeta \sin(v + 148^{\circ}\ 26^{\prime}\ 41^{\prime\prime})}{\cos\frac{1}{2}v^2}, \\[5pt]
z &= \frac{\gamma \sin(v + 334^{\circ}\ 16^{\prime}\ 51^{\prime\prime})}{\cos\frac{1}{2}v^2}
\end{aligned}
\]

\noindent and where

\[
\log\alpha = 0.029384, \quad \log \varbeta = 9.953130, \quad \log \gamma = 9.768302
\]

\indent The quantities $\alpha$, $\varbeta$, $\gamma$ are here the products of the distance at perihelion and the sine of $a$, $b$, $c$, respectively. The angles $240^{\circ}\ 11^{\prime}\ 14^{\prime\prime}$ and so on are equal to the angles $A$, $B$, $C$ less the distance of the node from perihelion $=\,28^{\circ}\ 3^{\prime}\ 7^{\prime\prime}$. — — —

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [JUNO. ELEMENTS.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Gauss to Bode on Juno. September and November 1804}{en-bodejuno1804}
\Needspace{10\baselineskip}
\centerline{\textsc{Gauss to Bode.}}

\medskip
Astronomisches Jahrbuch für 1808. Pp. 187---190. Berlin 1808.

\medskip
\begin{flushright}
Braunschweig, 30 September 1804.
\end{flushright}

I take the liberty of presenting here to Your --- all my observations of Juno to date. I used only a ring micrometer, and took as much care as possible in making the observations. They are all the result of very numerous comparisons, some with stars from \textsc{Piazzi}’s catalogue and some with stars from the Hist. Céleste, which I carefully reduced according to that catalogue. With the exception of the first 3, which were made with an inferior instrument, all were made with a very good \textsc{Short} reflecting telescope.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|rrr|rrr|rrr}
1804 & \multicolumn{3}{c|}{Mean time} & \multicolumn{6}{c}{Apparent} \\ \cline{5-10}
 & \multicolumn{3}{c|}{} & \multicolumn{3}{c|}{Right ascension} & \multicolumn{3}{c}{Southern declination} \\ \hline
12 Sept. & $10^u$ & $35^m$ & $2^s$ & $0^{\circ}$ & $54^{\prime}$ & $31^{\prime\prime}$ & $1^{\circ}$ & $38^{\prime}$ & $15^{\prime\prime}$ \\
13 & $9$ & $41$ & $32$ &  & $45$ & $24$ &  & $50$ & $59$ \\
14 & $11$ & $38$ & $49$ &  & $35$ & $37$ & $2$ & $5$ & $1$ \\
15 & $10$ & $16$ & $17$ &  & $26$ & $53$ &  & $17$ & $35$ \\
16 & $10$ & $37$ & $4$ &  & $17$ & $17$ &  & $31$ & $20$ \\
17 & $11$ & $28$ & $59$ &  & $7$ & $23$ &  & $44$ & $29$ \\
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|rrr|rrr|rrr}
1804 & \multicolumn{3}{c|}{Mean time} & \multicolumn{6}{c}{Apparent} \\ \cline{5-10}
 & \multicolumn{3}{c|}{} & \multicolumn{3}{c|}{Right ascension} & \multicolumn{3}{c}{Southern declination} \\ \hline
18 Sept. & $11^u$ & $22^m$ & $16^s$ & $359^{\circ}$ & $57^{\prime}$ & $26^{\prime\prime}$ &  & $58^{\prime}$ & $3^{\prime\prime}$ \\
21 & $10$ & $24$ & $52$ &  & $28$ & $6$ & $3$ & $38$ & $0$ \\
24 & $10$ & $1$ & $2$ & $358$ & $57$ & $53$ & $4$ & $18$ & $6$ \\
25 & $8$ & $44$ & $25$ &  & $48$ & $12$ &  & $30$ & $44$ \\
27 & $10$ & $20$ & $29$ &  & $27$ & $20$ &  & $57$ & $47$ \\
28 & $8$ & $29$ & $4$ &  & $18$ & $20$ & $5$ & $10$ & $22$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{254}%

Drawing in part on these observations and in part on those of our mutual friend Dr. \textsc{Olbers} and on some from Baron \textsc{von Zach}, I have already attempted a first approximation to the elements, which I have the honour to communicate to you here. I consider Juno’s planetary nature to have been established by now \emph{from the observations}, and I venture to think that the elements already suffice to give some idea of the approximate dimensions of the orbit,

\begin{center}
I\textsuperscript{st} elements of Juno’s orbit.
\end{center}

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoch, 5 September 1804, $0^u$ mean time on the Seeberg meridian . & $20^{\circ}\ 38^{\prime}\ 56^{\prime\prime}$ \\
Mean daily motion . . . . . . . . . . & $779^{\prime\prime}80$ \\
Aphelion . . . . . . . . . . . . . . . . & $239^{\circ}\ 14^{\prime}\ 2^{\prime\prime}$ \\
Log. of the semiaxis . . . . . . . . . . . . . & $0.438682$ \\
Eccentricity . . . . . . . . . . . . . . . & $0.287359$ \\
Ascending node . . . . . . . . . . . . . . & $171^{\circ}\ 15^{\prime}\ 35^{\prime\prime}$ \\
Inclination . . . . . . . . . . . . . . . . . . & $13\ 34\ 59$ \\
\end{tabular}\endgroup
\end{center}

Naturally, since the period covered by the observations is still so short, these elements will still need considerable improvement. In particular, the uncertainty in the mean motion is still much greater than the small difference from the mean motion of $\Ceres$ and $\Pallas$, so all 3 may well come much closer to equality.

To do what I can to help astronomers farther away who may still have been unable to find the planet, I have used the elements above to calculate a short ephemeris that will, I hope, show its course with enough accuracy for them to find it over the next several weeks.

\Needspace{26\baselineskip}
\begin{flushright}
Braunschweig, 12 November 1804.
\end{flushright}

In offering Your--- my most sincere thanks for the observations you sent me, I also continue my account of the latest results of my investigations of Juno’s orbit, although they were already calculated 14 days ago and will therefore soon admit of further improvement. Here are the

\begin{center}
III\textsuperscript{rd} elements of Juno.
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoch 1805 on the Seeberg meridian . . . . . . . . & $43^{\circ}\ 21^{\prime}\ 2^{\prime\prime}$ \\
Aphelion . . . . . . . . . . . . . . . . . & $233\ 56\ 6$ \\
Inclination . . . . . . . . . . . . . . . . . . & $12\ 52\ 48$ \\
Logarithm of the semiaxis . . . . . . . . . . . . & $0.426699$ \\
Daily motion . . . . . . . . . . . . . . & $812^{\prime\prime}754$ \\
Node . . . . . . . . . . . . . . . . . . & $171^{\circ}\ 0^{\prime}\ 0^{\prime\prime}$ \\
Eccentricity . . . . . . . . . . . . . . . . & $0.263182$ \\
\end{tabular}\endgroup
\end{center}

I already regard it as settled that Juno’s mean motion differs from that of $\Ceres$ and $\Pallas$ in being greater.

When I calculated the III\textsuperscript{rd} elements, I had Mr. \textsc{von Zach}’s observations through 21 October before me, and the elements agree with them within a few seconds.
So far I have Dr. \textsc{Maskelyne}’s observations through the 17\textsuperscript{th}. The later observations, however, establish that these elements now give too large a right ascension. As for the declination, I cannot decide anything yet. Here is the comparison with the latest observations.
\SourceLeaf{255}%

\begin{center}\begin{tabular}{r|cc|c|cc}
 & \multicolumn{2}{c|}{Prof. \textsc{Bode}} & & \multicolumn{2}{c}{Dr. \textsc{Olbers}} \\
 & R.A. & Decl. & & R.A. & Decl. \\
\hline
20 Oct. & $+33^{\prime\prime}$ & $+7^{\prime\prime}$ & 27 Oct. & $+21^{\prime\prime}$ & $+15^{\prime\prime}$ \\
2 Nov. & $+48$ & $+5$ & 30 & $+34$ & $+12$ \\
5 & $+46$ & $-15$ & 2 Nov.  & $+33$ & $-1$ \\
 & & & 5 & $+39$ & $+25$ \\
 & & & 6 & $+37$ & $+32$ \\
\end{tabular}\end{center}

On 20 December $\Ceres$ and $\Juno$ will come so close together that it will be possible to observe them simultaneously through the telescope.

\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Harding’s Discovery of Juno. October 1804}{en-harding1804}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-255-lower}{}
\begin{center}
\textbf{ON A NEW AND MOST REMARKABLE WANDERING STAR DISCOVERED BY INSPECTOR HARDING IN LILIENTHAL.}
\end{center}

\begin{center}
Monatliche Correspondenz. Vol. X. pp. 371–385 October 1804.
\end{center}

\begin{center}
— — —
\end{center}

I had scarcely sent the tireless and incomparable Dr. \textsc{Gauss} my first three observations of this celestial body, made on 13, 14, and 15 September, when I received the following reply by return post on 23 September. It will astonish all our readers as much as it astonished me. “What will you say,” writes this profound geometer, “when you hear that I dared to take my own observations, together with the three you were kind enough to send me and a couple of earlier ones by Dr. \textsc{Olbers}, which together cover only 14 days and a heliocentric arc of four degrees, that I dared, on so slippery a footing, to base a preliminary attempt and elliptic elements of an orbit on them without any hypothetical assumptions? The result can only be very \textit{precarious}. Still, I am inclined to hope that it can no longer depart \textit{enormously} or \textit{entirely} from the truth, but already gives at least a rough idea of the dimensions of the orbit. I flatter myself with still greater confidence that it will be enough to guide the search for the planet for perhaps a month, or even longer. And I can say with certainty that it represents all the observations made so far well. Here is the result for now. A comparison with the observations will follow shortly, at which point I shall also decide whether I can declare it worthy of the title \textit{Elements I of \textsc{Harding}’s Planet}.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoch, Seeberg meridian, 1804, 5 Sept.  & $24^{\circ}\ 53^{\prime}\ 44^{\prime\prime}$ \\
Aphelion . . . . . . . . . . & $244\ 51\ 36$ \\
Ascending node . . . . . . & $171\ 48\ 24$ \\
Eccentricity . . . . . . . . . & $0.313757$ \\
Semimajor axis . . . . . . . . & $2.88208$ \\
Daily motion . . . . . . . & $725^{\prime\prime}18$ \\
Inclination of the orbit . . . . . . . & $15^{\circ}\ 12^{\prime}\ 39^{\prime\prime}$ \\
Motion . . . . . . . . . . & direct \\
\end{tabular}\endgroup
\end{center}

“What do you say to this unusual orbit, its great eccentricity, and its close agreement with Ceres and Pallas as regards the axis and mean motion, \textit{an agreement that could very easily become exact with a slight change in the observation}? But I intend to remain true to my principle of mixing absolutely nothing hypothetical into the calculations and of not anticipating what future experi%
\SourceLeaf{256}%
ence may show. In a very short time we shall be much further along. There can now scarcely be any doubt that the orbit is worlds apart from a parabola and that \textsc{Harding}’s star deserves to be called a planet. It would therefore be desirable to give it a name soon. Of course, the right to christen it must be reserved for the discoverer alone, etc.

\Needspace{12\baselineskip}
Here are the observations Dr. \textsc{Gauss} made in Brunswick.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mean time in\\Brunswick} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent southern\\declination} \\ \hline
12 Sept. & $10^{u}\,35^{m}\,2^{s}$ & $0^{\circ}\ 54^{\prime}\ 26^{\prime\prime}$ & $1^{\circ}\ 38^{\prime}\ 15^{\prime\prime}$ \\
13 & $9\ 41\ 32$ & $0\ 45\ 24$ & $1\ 50\ 59$ \\
14 & $11\ 38\ 49$ & $0\ 35\ 37$ & $2\ 5\ 1$ \\
15 & $10\ 16\ 17$ & $0\ 26\ 53$ & $2\ 17\ 42$ \\
16 & $10\ 37\ 4$ & $0\ 17\ 17$ & $2\ 31\ 20$ \\
17 & $11\ 28\ 59$ & $0\ 7\ 23$ & $2\ 44\ 7$ \\
\end{tabular}\endgroup
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mean time in\\Brunswick} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent southern\\declination} \\ \hline
18 & $11^{u}\,22^{m}\,16^{s}$ & $359^{\circ}\ 57^{\prime}\ 26^{\prime\prime}$ & $2^{\circ}\ 58^{\prime}\ 3^{\prime\prime}$ \\
21 & $10\ 24\ 52$ & $359\ 28\ 6$ & $3\ 37\ 59$ \\
24 & $10\ 1\ 2$ & $358\ 57\ 53$ & $4\ 18\ 6$ \\
25 & $8\ 44\ 25$ & $358\ 48\ 12$ & $4\ 30\ 44$ \\
27 & $10\ 20\ 29$ & $358\ 27\ 20$ & $4\ 57\ 47$ \\
28 & $8\ 29\ 4$ & $358\ 18\ 20$ & $5\ 10\ 22$ \\
\end{tabular}\endgroup
\end{center}

He writes about them: “The first three observations were made with a poor achromatic telescope, which was particularly poorly mounted, and therefore deserve little confidence. The subsequent ones, however, were made with a very good reflecting telescope. They will therefore be better, at least as good as the ring-micrometer method and the acuity of my eyesight allow.”

Just a few days after this letter, on 30 September, I received further confirmation of the elements of this planet’s orbit. “I am sending you,” writes Dr. \textsc{Gauss}, “new and improved elements. I flatter myself that they can already give an approximate determination of the true elements, and I therefore venture to announce them as the \textit{Elements I}.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\endgroup
\end{center}

Dr. \textsc{Gauss} then compared all the observations from Seeberg, Bremen, and Brunswick with these new elements. The differences are no greater than the errors possible with ring micrometers, and may in part also be due to the comparison stars.

\Needspace{13\baselineskip}
\begin{center}
\textit{Seeberg observations:}
\end{center}

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

Dr. \textsc{Olbers} was also kind enough to send us his further observations of the remarkable stranger:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

Dr. \textsc{Olbers} writes about them: “These observations still need a small correction, since all the comparisons, with a single exception, had to be made with faint stars from the \textit{Hist. cél.} As \textsc{Harding}’s observation and my own are probably the first made of this new planet, it would be very desirable if you would be so kind as to determine these faint stars of \textsc{La Lande} more accurately. The stars are as follows:

\Needspace{11\baselineskip}
\begin{center}\fontsize{9}{11}\selectfont
%
\right.
\]
\end{center}
\par
\SourceLeaf{258}%
\indent I too determined these three stars as accurately as possible. Here are their mean positions for the beginning of 1804:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

It is unprecedented in the history of astronomy in any age or nation, and bears witness to the brilliant era of astronomy in Germany today, that a planet should have been predicted and, in the short space of three weeks, discovered and observed, its orbit calculated, and its future course plotted. Yet all this was done by the combined efforts of four German astronomers, who had accomplished it all before news of the existence of this new celestial body had even reached our jealous neighbours.

Finally, here is an ephemeris of the future geocentric course of this new planet, which Dr. \textsc{Gauss} calculated from his Elements I above. However much improvement these elements may still need, Dr. \textsc{Gauss} confidently hopes that they will accurately represent this course for several weeks. The following ephemeris will therefore be very welcome to distant astronomers who have yet to find this new guest in the heavens. The times are calculated for midnight at Seeberg.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r}
\shortstack{Midnight\\at Seeberg} & \shortstack{Right ascension\\of the new\\planet} & \shortstack{Southern declination\\of the new\\planet.} \\ \hline
5 Sept. & $1^{\circ}\ 52^{\prime}$ & $0^{\circ}\ 12^{\prime}$ \\
12 & $0\ 54$ & $1\ 39$ \\
19 & $359\ 47$ & $3\ 12$ \\
26 & $358\ 36$ & $4\ 55$ \\
30 & $357\ 56$ & $5\ 39$ \\
3 Oct. & $357\ 27$ & $6\ 17$ \\
6 & $357\ 0$ & $6\ 54$ \\
9 & $356\ 35$ & $7\ 29$ \\
12 & $356\ 12$ & $8\ 2$ \\
15 & $355\ 51$ & $8\ 33$ \\
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r}
\shortstack{Midnight\\at Seeberg} & \shortstack{Right ascension\\of the new\\planet} & \shortstack{Southern declination\\of the new\\planet} \\ \hline
18 Oct. & $355^{\circ}\ 35^{\prime}$ & $9^{\circ}\ 1^{\prime}$ \\
21 & $355\ 21$ & $9\ 27$ \\
24 & $355\ 11$ & $9\ 50$ \\
27 & $355\ 4$ & $10\ 11$ \\
30 & $355\ 2$ & $10\ 28$ \\
2 Nov. & $355\ 4$ & $10\ 42$ \\
5 & $355\ 10$ & $10\ 54$ \\
8 & $355\ 20$ & $11\ 3$ \\
11 & $355\ 34$ & $11\ 8$ \\
14 & $355\ 53$ & $11\ 13$ \\
\end{tabular}\endgroup
\end{center}

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Some News about the New Planet. October 1804}{en-nachrichten1804}
\clearpage
\fancyhead[L]{\small JUNO. DISCOVERY.}
\hypertarget{native-258-lower}{}
\begin{center}
SOME NEWS ABOUT THE NEW PLANET.

\rule{0.75\linewidth}{0.4pt}

Braunschweigisches Magazin. No. 40. 1804, 6 October.

\rule{0.75\linewidth}{0.4pt}
\end{center}

The recent discovery of a new moving star at \emph{Lilienthal}, which has already been reported in the newspapers, has aroused so much public curiosity that people who take an interest in the progress of science will probably welcome some more definite news of this remarkable discovery. This is especially true because, now that
\SourceLeaf{259}
the star’s course has been observed for three weeks, fairly reliable conclusions can already be drawn about its true orbit. Most readers of these pages would otherwise see those results only much later.

Mr. \textsc{Harding}, an associate of the renowned Councillor of Justice \textsc{Schröter} in Lilienthal, had already been working for half a year on an astronomical atlas of a special kind. It is intended to cover only those parts of the fixed-star sky in which the two newly discovered planets \emph{Ceres} and \emph{Pallas} can be seen. Finding and observing these small celestial bodies requires very detailed star charts that include every star down to at least the eighth magnitude. All the existing charts of the heavens, without exception, fall far short of what is needed. Mr. \textsc{Harding}’s undertaking is therefore well deserving of recognition. Some excellent detailed charts that he has already contributed to Mr. von \textsc{Zach}’s Monatliche Correspondenz attest to the great care and tireless diligence with which he is carrying it out. Mr. \textsc{Harding} relies chiefly on \textsc{Lalande}’s Histoire céleste française, an invaluable work containing observations made over 10 years at the observatory of the military school in Paris, chiefly by \textsc{Lalande}’s nephew, \textsc{Michel Lefrançais Lalande}, and covering 50000 fixed stars. Mr. \textsc{Harding} records in his charts every one of those stars that falls within the zones he is surveying. But he first looks for each star himself in the sky, to make sure that it really is there and to correct any errors of observation, writing, or printing that are unavoidable in so enormous a work. Nor does Mr. \textsc{Harding} stop there. Wherever he encounters fainter fixed stars, down to at least the eighth magnitude, that are absent from the Histoire céleste, he determines their positions himself and adds them to his charts. A great many such stars remain.

It was during just such a survey of a region of the sky that Mr. \textsc{Harding} came across a star of the eighth magnitude in Pisces on 1 September. It was absent from the Histoire céleste. Since that happens countless times, he suspected nothing unusual and entered it in his charts as a fixed star, provisionally judging its position by eye alone. But when he looked again three days later, there was no longer a star in that spot. A very similar one appeared nearby, about half a degree to the southwest, where he could not remember seeing a star on 1 September. This aroused strong suspicion, though it still warranted no definite conclusion, since it might merely have been due to a change in brightness, quite common among faint fixed stars, or to an error. Finally, on 5 September both former spots were empty, and a spot a proportionate distance to the southwest was occupied. Mr. \textsc{Harding} could now have no further doubt that the stars seen on the three evenings were one and the same. He therefore made a formal observation of the moving star he had discovered and continued his observations on the following evenings. They confirmed a perfectly regular retrograde motion that also carried the star southward. He informed astronomers elsewhere of his important discovery.

I received the news on the 11th, when the sky here was completely overcast in the evening. On the 12th, however, it was very clear. I found \textsc{Harding}’s star at once and determined its position by a good observation. From then until today (30 Sept.), I have been able to observe it on eleven more evenings, most recently on the 28th. Its motion is still retrograde and southward. The arc it has traced so far is so close to a straight line that the curvature is scarcely noticeable, but its speed has increased perceptibly. These phenomena agree very well with the supposition that this celestial body really does describe a planetary orbit. Taken in these general terms, however, they naturally warrant only conjectures at this stage. Only a
\SourceLeaf{260}
calculation carried out with as much precision and caution as so delicate and tricky an investigation demands can give us certainty.

In appearance this star is very much like Ceres and Pallas, though it is slightly brighter than they are. I estimate that it is about as bright as a fixed star of the $7^{\mathrm{th}}$ to $8^{\mathrm{th}}$ magnitude. Even on 18 September, when the nearly full Moon was close by, I was able to see and observe it with a \textsc{Short} reflecting telescope without the slightest effort. This star shows no trace at all of the haze seen around comets, even through the large instruments at Lilienthal.

Of the other astronomers elsewhere who are already observing this star, I know so far only of Dr. \textsc{Olbers}, Mr. von \textsc{Zach}, and Professor \textsc{Bode}. The first began his observations on the 7th, Mr. von \textsc{Zach} on the 13th, and Mr. \textsc{Bode} on the 21st. Since the star will remain visible until at least January 1805, I confidently hope that it will still be possible to observe it at all European observatories. Although this remarkable celestial body has been observed for only a short time, I have already attempted to make a first approximate determination of the principal dimensions of its true orbit, mostly from my own observations. This serves in part to satisfy, for the time being, the very natural curiosity of the public. But such work has a more substantial use in that it enables us to predict the star’s course for some time \emph{ahead}. This lets us give more distant astronomers, who may receive reports of the course already travelled too late to find the star directly from them, a rough indication of where they should look and perhaps spare them a fruitless search.

The remarkable result of this investigation was that \textsc{Harding}’s star, like Ceres and Pallas, describes a planetary orbit between Mars and Jupiter. Its period of revolution and mean distance from the Sun are almost (or exactly) the same as theirs. Its eccentricity is slightly greater even than that of Pallas, whereas its orbital inclination is much smaller than that of Pallas and only slightly greater than that of Ceres. The results were a period of revolution of 1662 days, a mean distance of 2.746, an eccentricity of 0.287, an orbital inclination of 13 degrees 35 minutes, a longitude of aphelion of 239 degrees 14 min., a longitude of the ascending node of 171 degrees 16 min. The mean longitude in the orbit on 5 Sept. at noon on the meridian of the Seeberg Observatory was 20 degrees 39 min.

On the strength of these results, it can already be regarded as settled that \textsc{Harding}’s star, just like the other planets, will have its regular periods of visibility and invisibility and will henceforth be a constant object of our observations. It therefore fully deserves the rank of a planet. To put it on the same footing as the older planets, Mr. \textsc{Harding} has already proposed the name \emph{Juno} for it. There is no doubt that all astronomers will respect the discoverer’s right and accept his choice of name. Juno’s sceptre bearing a star has been proposed as her symbol.

Juno now lies within the easily recognisable quadrilateral formed by the four stars in Pisces numbered 27, 29, 30, 33 in \textsc{Flamsteed}’s catalogue. In a clear sky a person with good eyesight can see these stars without a telescope. Juno will continue moving in its present direction for some time, though its speed is already decreasing again. In the latter half of October the path will curve ever more noticeably to the southeast. Around 30 October the retrograde motion becomes direct, and around 17 November, when Juno will have reached a southern declination of $11\frac{1}{4}$ degrees, that declination begins to decrease again and the path curves back northward.

\SourceLeaf{261}
There may be a reader here and there with instruments and skill enough to try to find this new planet and follow it along its course. I therefore add its exact past and future positions, the former at weekly intervals only, the latter every 3 days. All are for midnight. [This ephemeris is an extract from the one printed above on p. 253.]
\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Juno. Second Elements. November 1804}{en-juno180411}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-261-lower}{}
\begin{center}
JUNO.

\rule{0.75\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. X. pp. 463–471. November 1804.

\rule{0.75\linewidth}{0.4pt}
\end{center}

\noindent—\quad—\quad—\par
Dr. \textsc{Gauss} asked us to determine the position of a star that was very close to \emph{Juno} on 28 Sept. and with which he had compared the planet. By averaging observations made over five days, we found the following position for this star. It may also be useful to other observers.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r}
Magnitude & \shortstack{Mean right\\ascension\\1804} & \shortstack{Annual\\change} & \shortstack{Mean southern\\declination\\1804} & \shortstack{Annual\\change}\\ \hline
8 & $358^{\circ}\ 19^{\prime}\ 34^{\prime\prime}42$ & $+46^{\prime\prime}1$ & $5^{\circ}\ 13^{\prime}\ 57^{\prime\prime}27$ & $-20^{\prime\prime}0$ \\
\end{tabular}\endgroup
\end{center}

Dr. \textsc{Gauss} continues tirelessly with the difficult and laborious work of improving the elements of this new planet’s orbit. “Since my last letter,” (writes this master of calculation) “I have continued to observe our \emph{Juno} diligently, but I no longer use my own observations for the elements, since those you were kind enough to send me are already beginning to cover a considerable arc. Meanwhile I tried to refine Juno’s orbit again by taking the mean motion of Ceres and Pallas as a hypothetical basis for Juno’s motion too. The attempt failed. I then made a second determination of the elements independently of hypotheses. These are the results.”

\begin{center}
\emph{II\textsuperscript{nd} Elements of Juno.}
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoch 1804, 30 Sept., at $0^{\mathrm u}$ mean time  &  \\
\quad in Seeberg . . . . . . . . . & $21^{\circ}\ 17^{\prime}\ 47^{\prime\prime}$ \\
Daily mean motion . . . . & $836^{\prime\prime}89$ \\
Aphelion . . . . . . . . . & $231^{\circ}\ 38^{\prime}\ 1^{\prime\prime}$ \\
Eccentricity . . . . . . . . . & $0.254964$ \\
Logarithm of the semiaxis . . . . . & $0.4182255$ \\
Node . . . . . . . . . . . & $170^{\circ}\ 46^{\prime}\ 41^{\prime\prime}$ \\
Inclination of the orbit . . . . . . . & $12^{\circ}\ 19^{\prime}\ 43^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}

“If no errors have crept into my calculations, it can already be taken as fairly settled that Juno’s mean motion is \emph{not equal} to that of Ceres and Pallas. It is \emph{considerably greater}, so its period of revolution and mean distance from the Sun are smaller. Continued observations will very soon give us certainty on this point.”

At first it seemed as though Dr. \textsc{Gauss} would find the same period of revolution for \emph{Juno} as for Ceres and Pallas. This would have been quite at odds with Dr. \textsc{Olbers}’s hypothesis about the origin of this small plan%
\SourceLeaf{262}%
et. For, on the assumption that all these small planets might be only debris and fragments of a larger planet that was destroyed, it can indeed be shown that the periods of revolution of these small fragments cannot be \emph{very different}. But it was highly unlikely that all the pieces of the shattered planet should have acquired exactly the same speed. Now, as we have seen above, our excellent \textsc{Gauss} finds the mean motion of \emph{Juno} much faster than that of Ceres and Pallas.

Dr. \textsc{Olbers} puts it as follows. “The overall position of Juno’s orbit is consistent with my hypothesis (which, incidentally, I still intend to put forward only as a hypothesis). Its nodes with Ceres’s orbit now lie about 24 degrees from the node of Pallas’s orbit. But with the inclinations of these orbits already so different, Jupiter’s attraction must cause the nodes to shift unevenly. Juno’s orbit now lies well inside Ceres’s orbit at the descending node on Ceres’s orbit, where Pallas’s orbit comes so close to it. The aphelia of all these orbits move quite differently from the nodes, so the positions of the lines of apsides relative to the nodes keep changing. And the orbits have nearly equal axes and very unequal eccentricities. It follows that these orbits will actually intersect at certain times and have actually intersected in the past. If, for example, I adopt the annual shifts of the aphelia determined by \textsc{Oriani}, $106^{\prime\prime}1$ for Pallas and $120^{\prime\prime}9$ for Ceres, and take the nodes to be fixed relative to the stars and the inclinations to be invariable, it follows that the orbits of Ceres and Pallas actually intersected 7463 years ago at the descending node of Pallas on Ceres’s orbit and will intersect again in 282 years. An intersection of this kind will occur at the ascending node in 925 years. Just as Pallas’s orbit now lies inside Ceres’s at both nodes, in 1000 years Ceres’s orbit will lie inside Pallas’s. These considerations, however, can yield nothing decisive until the perturbations of all three orbits have been fully worked out.”

\Needspace{24\baselineskip}
Until that can be done, Dr. \textsc{Gauss} is continuing to improve the elliptic elements of the orbit and compare them with the best meridian observations. Here is such a comparison of all these observations with his second elements of \emph{Juno}.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r|l}
 & \multicolumn{2}{c|}{Calculated} & \multicolumn{2}{c|}{Difference} & \\ 1804 & \shortstack{Right\\ascension} & \shortstack{Southern\\declination} & \shortstack{in R.A.} & \shortstack{in decl.} & Observer \\ \hline
13 Sept. & $0^{\circ}\ 44^{\prime}\ 56^{\prime\prime}0$ & $1^{\circ}\ 52^{\prime}\ 37^{\prime\prime}6$ & $-0^{\prime\prime}4$ & $+0^{\prime\prime}6$ & von Zach \\
14 & $0\ 35\ 42.9$ & $2\ 5\ 40.3$ & $+1.9$ & $+4.8$ & — \\
15 & $0\ 26\ 19.8$ & $2\ 18\ 48.6$ & $-0.2$ & $+10.1$ & — \\
17 & $0\ 7\ 8.0$ & $2\ 45\ 18.8$ & $-0.1$ & $-5.7$ & — \\
18 & $359\ 57\ 20.9$ & $2\ 58\ 38.7$ & $+0.4$ & $+7.8$ & — \\
20 & $359\ 37\ 39.0$ & $3\ 25\ 24.7$ & $.\ .\ .\ .$ & $+21.2$ & — \\
23 & $359\ 7\ 17.4$ & $4\ 5\ 36.5$ & $+2.5$ & $+2.0$ & — \\
23 & $359\ 7\ 3.3$ & $4\ 5\ 55.0$ & $+3.3$ & $+8.0$ & Dr. Burckhardt \\
25 & $358\ 46\ 45.8$ & $4\ 32\ 41.4$ & $-2.2$ & $+13.2$ & Dr. Maskelyne \\
27 & $358\ 26\ 56.9$ & $4\ 58\ 43.7$ & $-3.7$ & $-12.8$ & von Zach \\
28 & $358\ 16\ 58.7$ & $5\ 11\ 49.3$ & $-7.9$ & $+5.5$ & — \\
29 & $358\ 6\ 48.0$ & $5\ 25\ 11.7$ & $-4.3$ & $+15.0$ & Dr. Maskelyne \\
30 & $357\ 57\ 18.2$ & $5\ 37\ 50.4$ & $-8.5$ & $+6.7$ & von Zach \\
2 Oct. & $357\ 38\ 6.4$ & $6\ 2\ 59.7$ & $-9.6$ & $+0.2$ & — \\
4 & $357\ 19\ 34.8$ & $6\ 27\ 40.2$ & $-4.7$ & $+1.5$ & — \\
5 & $357\ 10\ 37.3$ & $6\ 39\ 43.7$ & $-4.2$ & $+3.8$ & — \\
6 & $357\ 1\ 52.8$ & $6\ 51\ 35.6$ & $-3.5$ & $+3.3$ & — \\
\end{tabular}\endgroup
\end{center}

\SourceLeaf{263}
\indent Using the same elements, Dr. \textsc{Gauss} has also calculated the following ephemeris for the future course of \emph{Juno} at midnight in Seeberg. [From Oct. 15 to Dec. 2 it gives right ascension and declination.]

Around 18 December, Juno and Ceres come close together as seen from Earth.

\noindent—\quad—\quad—\par

\hfill[\textsc{von Zach.}]

\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Observed Occultation of a Star. November 1804}{en-occultation1804}
\Needspace{10\baselineskip}
\begin{center}
OBSERVED OCCULTATION OF A STAR.
\end{center}

\begin{center}
\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. X. p. 481. November 1804.

\rule{0.6\linewidth}{0.4pt}
\end{center}

In Brunswick on 16 October 1804, Dr. \textsc{Gauss} observed the occultation of $\lambda$ in Pisces.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{llrll}
immersion & at & $10^{\mathrm u}\ 31^{\mathrm m}\ 16^{\mathrm s}7$ & mean & time \\
emersion & „ & $11\ 40\ 48.0$ & „ & „ \\
\end{tabular}\endgroup
\end{center}
\clearpage
\endgroup
%
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Juno. Third Elements. December 1804}{en-juno180412}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-263-lower}{}
\begin{center}
JUNO.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. X. pp. 552–555. December 1804.

\rule{0.6\linewidth}{0.4pt}
\end{center}

\noindent—\quad—\quad—\par

Unfortunately, the sky here has been constantly overcast since 6 November, so we have been unable to continue observing Juno or to supply Dr. \textsc{Gauss} with new data to refine the elements he had already calculated. We did, however, send him two observations of our own from 20 and 21 Oct. They differed by $1\frac{1}{2}$ minutes from his second set of elements, which was enough to prompt this astronomer, as tireless as he was perceptive, to calculate a new third set of elements for Juno at once. He sent them to us with the following remarks. “Since my last letter I have calculated the following new third set of elements. I used the observations of Juno on 20 and 21 Oct. that you kindly sent me and that already differed by $1\frac{1}{2}$ minutes from the second set of elements.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

“I have compared these elements with all your observations and found the following agreement.
\SourceLeaf{264}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

“Dr. \textsc{Maskelyne} kindly sent me the following three additional observations.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

“The third set of elements agrees with these and the earlier observations as shown below.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

“According to the third set of elements, the future course of \emph{Juno} is as follows. [From 2 Nov. 1804 to 4 Jan. 1805 at three-day intervals, right ascension, declination and brightness.]

“The unit of brightness is the brightness the planet would have at a distance of 1 from the Sun and from Earth. On that same scale its brightness was

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

“It will be interesting to see how long \emph{Juno} will remain visible this time. At the next opposition, in early March 1806, in the constellation Leo, it reaches only a quarter of its greatest brightness this year. For 31 December 1805, I find its position to be
\SourceLeaf{265}
\begin{center}
R.A. $176^{\circ}\ 45^{\prime}$\quad Southern decl. $2^{\circ}\ 44^{\prime}$\quad Brightness $0.0284$.
\end{center}

\Needspace{17\baselineskip}
\indent Here are all the observations we were able to obtain.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mean time\\at\\Seeberg} & \shortstack{Apparent right\\ascension\\of $\Juno$} & \shortstack{Apparent southern\\declination\\of $\Juno$}\\ \hline
23 Oct. & $9^{\mathrm u}\ 33^{\mathrm m}\ 4^{\mathrm s}338$ & $355^{\circ}\ 19^{\prime}\ 23^{\prime\prime}69$ & $9^{\circ}\ 35^{\prime}\ 53^{\prime\prime}6$ \\
24 & $9\ 28\ 57.709$ & $355\ 16\ 42.51$ & $.\ .\ .\ .$ \\
30 & $9\ 4\ 54.644$ & $355\ 9\ 47.25$ & $10\ 18\ 43.8$ \\
5 Nov. & $8\ 41\ 56.099$ & $355\ 19\ 2.57$ & $.\ .\ .\ .$ \\
18 & $7\ 55\ 51.375$ & $356\ 34\ 46.58$ & $10\ 58\ 16.2$ \\
\end{tabular}\endgroup
\end{center}

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Juno. Fourth Elements. February 1805}{en-juno180502}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-265-lower}{}
\begin{center}
JUNO.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XI. pp. 184–193. February 1805.

\rule{0.6\linewidth}{0.4pt}
\end{center}

—\quad—\quad—

As always, the most interesting and important contributions came from Dr. \textsc{Gauss}, who continues his work with steady diligence. So we begin our account of the latest observations and calculations concerning Juno with his contributions once again. In November 1804 this astronomer had waited in vain for good meridian observations of Juno that would enable him to improve its elements further. But he had received none by December, and the positions calculated from the third set of elements differed from the observed ones by a few minutes. He therefore based the following fourth set of elements on several observations of Juno, some made by himself with the ring micrometer and others received from Dr. \textsc{Olbers}.

\begin{center}
\emph{Fourth Set of Elements of Juno’s Orbit.}
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

\indent From these elements Dr. \textsc{Gauss} calculated its geocentric path for December 1804, January and February 1805. We already gave the ephemeris for the middle month in the preceding issue, so here we give only those for December and February [These ephemerides are omitted from this volume.] —\quad—\quad—

Here are the three observations Dr. \textsc{Gauss} made in December and January.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}
\par\Needspace{11\baselineskip}
\SourceLeaf{266}\par
\indent He wrote to us that the last observation seemed sound in itself, but the comparison with a star from the Histoire céleste made it very doubtful. On 5 January Dr. \textsc{Gauss} compared Juno eight times with the eighth-magnitude star whose position is given on p. 135 of the Histoire céleste as follows.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

\noindent Yet even by eye he thought that this star and three others above it formed a rhomboidal figure different from the one implied by the Histoire céleste. As Dr. \textsc{Gauss} wanted a more accurate position for the star, we took the first clear evening to determine it and found that his suspicion was fully justified. Our result for the southern declination differed from $6^{\circ}\,28^{\prime}$. We obtained $6^{\circ}\,23^{\prime}\,9^{\prime\prime}$. On that basis the declination observed for Juno on 5 January would be $6^{\circ}\,25^{\prime}\,47^{\prime\prime}$. The fourth set of elements gives the following values.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{l|r|r}
& R.A. $\Juno$ & Declination\\ \hline
1804, 30 December & $7^{\circ}\ 44^{\prime}\ 14^{\prime\prime}$ & $7^{\circ}\ 20^{\prime}\ 16^{\prime\prime}$ \\
1805, 5 January & $9\ 59\ 44$ & $6\ 25\ 58$ \\
\end{tabular}\endgroup
\end{center}

\noindent After the latter reduction, the observed positions agree very well with these values. In determining the position of that doubtful star, however, we must point out that it was still so light at culmination that these observations can hardly count as fully reliable. —\quad—\quad—

[With this fourth set of elements, \textsc{Gauss} calculated the zodiac of Juno following the rules printed above on \hyperlink{native-111}{p. 106}, Mon. Corr. vol. XI, pp. 225–228. March 1805.]

\hfill [\textsc{von Zach.}]

\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Ceres. Tenth Elements. March 1805}{en-ceres180503}
\clearpage
\fancyhead[L]{\small CERES.}
\begin{center}
CERES.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XI. pp. 283–292. March 1805.

\rule{0.6\linewidth}{0.4pt}
\end{center}

{\rightskip=0pt plus 1em
The period when Ceres was visible is now over as well. Even with larger equatorial instruments, observing it would likely be difficult, since it would have to be observed a considerable distance from the meridian. We must now give up following this wandering star across the sky for six to seven months and aim only to locate it again as soon as it reappears. The elements that Dr. \textsc{Gauss} has improved once more and the ephemeris calculated from them will make this possible without difficulty, since the orbit of Ceres can now be taken as very accurately determined. We give here everything else that may make it easier to observe in future.\par}

The ephemeris of the geocentric path of Ceres for September and October, calculated from the ninth set of elements, gave its right ascension nine minutes too small and its declination four minutes too large. Dr. \textsc{Gauss} therefore made use of the three oppositions of Ceres in 1802, 1803 and 1804 and based the following tenth set of elements on them.
\SourceLeaf{267}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoch 1804, Seeberg meridian . . . . . . . . & $312^{\circ}\ 1^{\prime}\ 33^{\prime\prime}5$ \\
Daily motion . . . . . . . . . . . . . & $771^{\prime\prime}0524$ \\
Aphelion . . . . . . . . . . . . . . . & $326^{\circ}\ 26^{\prime}\ 3^{\prime\prime}1$ \\
Eccentricity . . . . . . . . . . . . . . . & $0.0784757$ \\
Logarithm of the semiaxis . . . . . . . . . & $0.04420004$ \\
$\AscendingNode$ 1804 . . . . . . . . . . . . . . . . . & $80^{\circ}\ 59^{\prime}\ 12^{\prime\prime}$ \\
Inclination . . . . . . . . . . . . . . . . . & $10\ 37\ 45$ \\
\end{tabular}\endgroup
\end{center}

\indent From these elements Dr. \textsc{Gauss} calculated the geocentric path of this planet from 28 July 1805 to 24 May 1806 [and gives the right ascension and declination to the minute, the distance from Earth to three decimal places and the brightness to five decimal places, for 12 o’clock Seeberg time at three-day intervals.]

—\quad—\quad—

He [\textsc{Gauss}] wrote to us that \textsc{Bessel}, whose paper on the orbit of the comet of 1607 (M. C. 1804, vol. X, p. 425 f.) had earned him such distinction, helped him calculate this ephemeris by supplying all the necessary positions of the Sun. Surely anyone who knows what calculations are needed to determine the elements of a planet and then to derive each position from them must marvel that one man could complete so many laborious calculations in so little time. —\quad—\quad—

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Pallas. Eighth Elements. April 1805}{en-pallas180504}
\clearpage
\fancyhead[L]{\small PALLAS.}
\hypertarget{native-267-lower}{}
\begin{center}
PALLAS.

\rule{0.5\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XI. pp. 376–383. April 1805.

\rule{0.5\linewidth}{0.4pt}
\end{center}

It has been impossible to observe \emph{Pallas} for several months now. Thanks to Dr. \textsc{Gauss}’s diligence, however, we can give our readers some further theoretical information about this new planet. It will be especially useful in finding the planet again when it next becomes visible, which is probably still some time away. Only a lack of material to work from can set limits to Dr. \textsc{Gauss}’s tireless industry and sustained efforts to perfect the calculated orbits of the planets. He expressed his dissatisfaction more than once at the scarcity of observations of Pallas, which made it impossible for him to undertake a further correction of the seventh set of elements of this planet. Admittedly, observing this faint celestial body presented various difficulties, and the observations made by \textsc{Olbers}, \textsc{Oriani}, \textsc{David} and at our observatory are the only ones made during the whole of the past year. The opposition of Pallas observed at \emph{Brera} on 30 August 1804 was therefore very welcome to him. At that time the mean error of the seventh set of elements was $-7^{\prime}\,28^{\prime\prime}3$ in longitude and $+2^{\prime}\,14^{\prime\prime}7$ in latitude. He based the following eighth set of elements of Pallas on this and on all available earlier observations.
\SourceLeaf{268}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
\shortstack[l]{Epoch, Seeberg\\meridian}  & $\left\{\begin{array}{lr}1803\ .&221^{\circ}\ 31^{\prime}\ 23^{\prime\prime}2\\1804\ .&299\ 58\ 38.1\end{array}\right.$ \\
\shortstack[l]{Daily tropical\\motion . . .} & $771^{\prime\prime}6802$ \\
\shortstack[l]{Aphelion 1803\\ . . . \raisebox{.3ex}{.} . . .} & $301^{\circ}\ 1^{\prime}\ 44^{\prime\prime}1$ \\
\end{tabular} &
\begin{tabular}[t]{@{}lr@{}}
\shortstack[l]{Ascending node\\1803 . . . .} & $172^{\circ}\ 29^{\prime}\ 6^{\prime\prime}8$ \\
\shortstack[l]{Eccentricity\\ . . . . . . . . .} & $0.246101$ \\
\shortstack[l]{Logarithm of the\\semiaxis . . .} & $0.4417647$ \\
\shortstack[l]{Inclination of\\the orbit . . . . . . .} & $34^{\circ}\ 37^{\prime}\ 43^{\prime\prime}2$ \\
\end{tabular} \\
\end{tabular}\endgroup
\end{center}

\indent From these elements Dr. \textsc{Gauss} also calculated the following ephemeris for the geocentric path of \emph{Pallas} [from 28 July 1805 to 30 April 1806, giving the positions in the same way as for Ceres in the same years, \hyperlink{native-267}{p. 262} of this volume.]

\Needspace{19\baselineskip}
—\quad—\quad—

Dr. \textsc{Gauss} wrote to us that this ephemeris was again based on purely elliptical elements. He thought it was still inadvisable to take perturbations into account for Pallas. For one thing, a pure ellipse still represents all observations to date quite well. For another, the short period during which Pallas was visible had not allowed its orbit to be determined accurately enough to expect that working out all the perturbation equations would yield a degree of accuracy that would repay the labor involved. —\quad—\quad—\quad—\quad—\quad— If the mass of Ceres were somewhat greater, it might cause substantial perturbations in the orbit of Pallas, partly because the two planets are so close to one another and partly because their mean motions are nearly equal.

—\quad—\quad—

Inspector \textsc{Harding}, to whom Dr. \textsc{Gauss} immediately sent the new ephemeris for Pallas given above, was engaged in the very worthwhile work of drawing up a star chart for its path. Unfortunately, he will often lack measured star positions here, since in these southern zones the Histoire céleste gives him less help than this valuable collection ordinarily provides.

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Juno. Fifth Elements. May 1805}{en-juno180505}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-268-lower}{}
\begin{center}
JUNO.
\end{center}

\noindent\rule{\linewidth}{0.4pt}

\begin{center}
Monatliche Correspondenz. Vol. XI. pp. 475–482. May 1805.
\end{center}

\noindent\rule{\linewidth}{0.4pt}

Here we give a few additional observations of \emph{Juno} made at more distant observatories. They came to our attention only later and cover the final part of this period of visibility. Some could no longer be made on the meridian and were possible only away from it, with equatorial instruments. It was chiefly because of the bright moonlight in the first days of February that \emph{Juno} could no longer be seen and could not then be found again. Only Dr. \textsc{Gauss} was fortunate enough to obtain a further observation of Juno on 20 February. It is the last observation of Juno that anyone reported to us.

We also received from \textsc{Piazzi} in Palermo a series of meridian observations made with his whole circle. We give them below.
\SourceLeaf{269}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1805 & \shortstack{Mean time\\in Palermo} & \shortstack{Apparent right\\ascension of $\Juno$} & \shortstack{Apparent southern\\declination of $\Juno$}\\ \hline
22 Nov. & $7^{\mathrm u}\ 42^{\mathrm m}\ 39^{\mathrm s}9$ & $357^{\circ}\ 12^{\prime}\ 28^{\prime\prime}5$ & $.\ .\ .\ .\ .$ \\
24 & $7\ 36\ 12.5$ & $357\ 33\ 36.6$ & $10^{\circ}\ 49^{\prime}\ 34^{\prime\prime}9$ \\
25 & $7\ 33\ 1.5$ & $357\ 44\ 54.9$ & $10\ 47\ 21.5$ \\
26 & $7\ 29\ 52.3$ & $357\ 56\ 36.9$ & $10\ 44\ 49.9$ \\
28 & $7\ 23\ 37.0$ & $358\ 20\ 49.5$ & $10\ 38\ 59.5$ \\
29 & $7\ 20\ 31.4$ & $358\ 33\ 26.1$ & $10\ 35\ 43.2$ \\
4 Dec. & $7\ 5\ 28.2$ & $359\ 42\ 42.3$ & $10\ 15\ 52.4$ \\
10 & $6\ 47\ 21.8$ & $1\ 5\ 11.9$ & $.\ .\ .\ .\ .$ \\
\end{tabular}\endgroup
\end{center}

\par\indent There seems to be an error in the observation of 10 December, since it differs considerably from the position calculated from the elements. Dr. \textsc{Gauss} carefully compared these observations with his fourth set of elements and obtained the following results.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r}
1805 & \shortstack{Calculated right\\ascension\\of $\Juno$} & \shortstack{Calculated southern\\declination\\of $\Juno$} & \multicolumn{2}{c}{\shortstack{Errors in Dr. \textsc{Gauss}’s\\fourth set of elements\\in R.A.\qquad in decl.}}\\ \hline
22 Nov. & $357^{\circ}\ 12^{\prime}\ 11^{\prime\prime}6$ & $.\ .\ .\ .\ .$ & $-16^{\prime\prime}9$ & $.\ .\ .$ \\
24 & $357\ 33\ 28.3$ & $10^{\circ}\ 49^{\prime}\ 47^{\prime\prime}3$ & $-8.3$ & $+12^{\prime\prime}4$ \\
25 & $357\ 44\ 42.4$ & $10\ 47\ 25.9$ & $-12.5$ & $+4.4$ \\
26 & $357\ 56\ 18.3$ & $10\ 44\ 55.0$ & $-18.6$ & $+5.1$ \\
28 & $358\ 20\ 39.6$ & $10\ 39\ 5.0$ & $-9.9$ & $+5.5$ \\
29 & $358\ 33\ 22.3$ & $10\ 35\ 55.8$ & $-3,8$ & $+12.6$ \\
4 Dec. & $359\ 42\ 27.6$ & $10\ 16\ 9.3$ & $-14.7$ & $+16.9$ \\
10 &  &  &  &  \\
\end{tabular}\endgroup
\end{center}

\Needspace{14\baselineskip}
\par\indent These differences are so small that they scarcely seem to call for an improvement of the fourth set of elements for Juno. All our older planetary tables show differences in right ascension that are just as large and perhaps often larger still. Even so, the diligent Dr. \textsc{Gauss} based the following improved fifth set of elements for Juno on these observations and on one he made himself on 20 February.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoch 1805, Seeberg meridian . . . . & $42^{\circ}\ 32^{\prime}\ 36^{\prime\prime}$ \\
\multicolumn{2}{l}{$\left.\begin{array}{lr}\text{\AscendingNode\ 1805 . . . . . . . . . . . . . .}&171\ 4\ 15.6\\\text{Aphelion . . . . . . . . . . . . .}&233\ 11\ 39\end{array}\right\}\begin{array}{l}\text{assumed stationary}\\\text{relative to the stars}\end{array}$} \\
Inclination of the orbit . . . . . . . . . . & $13\ 3\ 38$ \\
Daily tropical motion . . . . . . . & $815^{\prime\prime}9595$ \\
Annual . . . . . . . . . . . . . . & $82^{\circ}\ 43^{\prime}\ 45^{\prime\prime}2$ \\
Eccentricity . . . . . . . . . . . . & $0.254236$ \\
Logarithm of the semiaxis . . . . . . & $0.4256078$ \\
\end{tabular}\endgroup
\end{center}

\par\indent Here is the observation by Dr. \textsc{Gauss} just mentioned.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c}
Mean time & R.A. $\Juno$ & Decl. bor. $\Juno$\\ \hline
1805, 20 Feb. $7^{\mathrm u}\ 11^{\mathrm m}\ 12^{\mathrm s}$ & $30^{\circ}\ 27^{\prime}\ 2^{\prime\prime}$ & $1^{\circ}\ 47^{\prime}\ 48^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}

\par\indent The position of \emph{Juno} calculated for that time from the fourth set of elements was as follows.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c|c}
& & \multicolumn{2}{c}{Difference}\\ R.A. $\Juno$ & Decl. bor. $\Juno$ & in R.A. & in decl.\\ \hline
$30^{\circ}\ 27^{\prime}\ 41^{\prime\prime}6$ & $1^{\circ}\ 47^{\prime}\ 20^{\prime\prime}$ & $+39^{\prime\prime}6$ & $-27^{\prime\prime}7$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{270}
\par\indent From that fifth set of elements Dr. \textsc{Gauss} calculated the following ephemeris for the geocentric path of Juno [from 20 October 1805 to 23 July 1806, as for Ceres and Pallas on pp. \hyperlink{native-267}{262} and \hyperlink{native-268}{263} of this volume].

[In the rest of this article, von \textsc{Zach} also gives observations by \textsc{Oriani} in Milan and by \textsc{Olbers} in Bremen, together with a comparison of these observations with \textsc{Gauss}’s fourth set of elements. He also gives the elements of Juno’s orbit calculated by Dr. \textsc{Burckhardt}, from the \emph{Moniteur} of 28 December 1804.]

[\textsc{Bode} published the elements calculated by \textsc{Gauss} and referred to Berlin time, the X\textsuperscript{th} for Ceres, the VIII\textsuperscript{th} for Pallas and the V\textsuperscript{th} for Juno, in the \emph{Astronomisches Jahrbuch für 1808}, Berlin, 1805, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=280}{p. 270}.]

\clearpage
\endgroup
%
\pdfbookmark[1]{First Comet of 1805}{en-comet1805-1}
\Needspace{12\baselineskip}
\fancyhead[L]{\small FIRST COMET OF 1805.}
\begin{center}
FIRST COMET OF THE YEAR 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XIII. pp. 79–83. January 1806.

\rule{0.6\linewidth}{0.4pt}

—\quad—\quad—
\end{center}

Dr. \textsc{Gauss} writes to us from Brunswick on 5 December that he has tried, without success, to fit these elements of \textsc{Bessel} to the observations from Frankfurt and Marseille. These observations, however, seem to be quite imprecise. “Since these elements,” writes Dr. \textsc{Gauss}, “differ by several degrees from \textsc{Huth}’s latest observations, I tried to improve them using those observations, even though \textsc{Huth}’s figures, given only in multiples of five minutes, seem to be mere estimates by eye. The attempt failed. The observations by \textsc{Thulis} that you were kind enough to send me (November issue, 1805, \href{https://www.digitale-sammlungen.de/en/view/bsb10538604?page=518}{p. 502}) do not seem particularly good either. At least I could obtain no satisfactory result from them. The comparison with \textsc{Olbers}’s observations already shows this. When reduced to the same time, his observations differ from those of \textsc{Thulis} on 29 October by six minutes in right ascension and nine minutes in declination, and on 31 October by one minute in right ascension and twelve minutes in declination. On 9 November, however, \textsc{Bessel}’s elements differ from \textsc{Thulis}’s observations by 71 minutes in longitude, which is more than can reasonably be allowed for observational errors. I therefore tried to correct the error, but I was still unable to avoid an error of almost 29 minutes in latitude. Here are the elements

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Passage through perihelion in November . . . . & $17.746$ in Seeberg. \\
Longitude of the ascending node . . . . . . . . & $340^{\circ}\ 11^{\prime}$ \\
Inclination of the orbit . . . . . . . . . . . . . & $17\ 34$ \\
Longitude of the point nearest the Sun . . . . . . . . . . . . & $157\ 17$ \\
Logarithm of the least distance . . . . . . . & $9.53969$ \\
Motion . . . . . . . . . . . . . . . . & prograde \\
\end{tabular}\endgroup
\end{center}

“These results, however, warrant little confidence either.”
\SourceLeaf{271}
\par\indent We have mentioned all these circumstances solely to spare others working on the calculation fruitless effort should they try to bring the Frankfurt and Marseille observations into any kind of agreement. Since \textsc{Bessel}’s orbit represents \textsc{Olbers}’s observations up to 13 November so satisfactorily, these elements may be regarded as accurately determined. If we obtain better observations covering a longer period in the future, the elements may be expected to require only very slight improvements.

\hfill[\textsc{von Zach.}]

\clearpage
%
\pdfbookmark[1]{Second Comet of 1805}{en-comet1805-2}
\Needspace{14\baselineskip}
\fancyhead[L]{\small SECOND COMET OF 1805.}
\begin{center}
SECOND COMET OF THE YEAR 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XIII. pp. 83–91. January 1806.

\rule{0.6\linewidth}{0.4pt}

—\quad—\quad—
\end{center}

Dr. \textsc{Gauss} observed this comet on 8 December. It was compared with 359 in Aquarius and another star from the \emph{Hist. célest.}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1805 & \shortstack{Mean time in\\Brunswick} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent southern\\declination}\\ \hline
8 December & $6^{\mathrm u}\ 55^{\mathrm m}\ 17^{\mathrm s}$ & $353^{\circ}\ 7^{\prime}\ 40^{\prime\prime}$ & $23^{\circ}\ 36^{\prime}\ 24^{\prime\prime}$ \\
8 & $7\ 58\ 3$ & $352\ 57\ 57$ & $24\ 6\ .\ .$ \\
\end{tabular}\endgroup
\end{center}

\par\indent The second declination is only an estimate. From this observation, from \textsc{Bouvard}’s first observation of 16 November, and from Dr. \textsc{Olbers}’s observation of 2 December given above, Dr. \textsc{Gauss} calculated the following parabolic elements.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Passage through perihelion on 31 December 1805 , & $7^{\mathrm u}\ 20^{\mathrm m}\ 39^{\mathrm s}$ Seeberg time \\
Longitude of perihelion , . . . . . . . . . . . . & $109^{\circ}\ 23^{\prime}\ 40^{\prime\prime}$ \\
Longitude of the ascending node . . . . . . . . . . & $250\ 33\ 14$ \\
Inclination of the orbit . , . . . . . \raisebox{.3ex}{.} . . . . . . . & $16\ 33\ 33$ \\
Logarithm of the least distance . . . . . . . . & $9.9502477$ \\
Motion . . . . . . . . . . . . . . . . . . & prograde. \\
\end{tabular}\endgroup
\end{center}

\Needspace{24\baselineskip}
\par\indent Following the method in the article in the May 1804 issue of the M. C. [pp. \hyperlink{native-99}{94} and \hyperlink{native-125}{120} of this volume], the coordinates are given by the following formulas.

\[
\begin{gathered}
x = \frac{\alpha \sin(v + 198^{\circ}\,37^{\prime}\,20^{\prime\prime})}{\cos\frac{1}{2}v^2},\\[4pt]
y = \frac{\varbeta \sin(v + 103^{\circ}\,41^{\prime}\,12^{\prime\prime})}{\cos\frac{1}{2}v^2},\\[4pt]
z = \frac{\gamma \sin(v + 148^{\circ}\,41^{\prime}\,54^{\prime\prime})}{\cos\frac{1}{2}v^2}
\end{gathered}
\]

\noindent where $v$ denotes the anomaly of the comet, and Log. $\alpha = 9.933968$, Log. $\varbeta = 9.930525$, Log. $\gamma = 9.551021$.

Using his elements and allowing for parallax, Dr. \textsc{Gauss} finds the comet’s distance from Earth to be 0.24990 on 16 Nov., 0.08913 on 2 Dec., 0.04850 at the first observation on 8 Dec., and 0.04841 at the second observation on 8 Dec.

The brightness, on the other hand, is 16.6 on 16 November, 117.8 on 2 December, and 439.2 on 8 December, if the brightness at distance 1 from Earth and from the Sun is taken as the unit.

\begin{center}
—\quad—\quad—
\end{center}

\hfill[\textsc{von Zach.}]
\clearpage
%
\pdfbookmark[1]{Gauss to Bode, 14 March 1806}{en-bode18060314}
\clearpage
\fancyhead[L]{\small CERES. PALLAS. JUNO. COMET.}
\SourceLeaf{272}
\begin{center}
CERES, PALLAS, JUNO AND THE SECOND COMET OF 1805.
\end{center}

\noindent\rule{\linewidth}{0.4pt}
\begin{center}
Astronomisches Jahrbuch für 1809. Pp. 137–140. Berlin 1806.
\end{center}
\noindent\rule{\linewidth}{0.4pt}

\begin{center}
GAUSS TO BODE.
\end{center}
\hfill Brunswick, 14 March 1806.

\par\indent I am pleased to pass on to Your --- a few observations that I made last winter, which I hope you will not find unwelcome. There are few of them, but the bad weather that all my astronomical correspondents complain of has prevailed here too throughout the winter. Besides, with the scant means at my disposal, I can pursue practical work here only as a secondary occupation. First come my observations of the three new planets.

\Needspace{13\baselineskip}
\begin{center}\emph{Ceres.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
\multicolumn{2}{c|}{Mean time} & R.A. & Decl.\\ \hline
\textsuperscript{1}805. 24 October & $11^{\mathrm u}\ 22^{\mathrm m}\ 32^{\mathrm s}$ & $109^{\circ}\ 28^{\prime}\ 29^{\prime\prime}$ & $23^{\circ}\ 27^{\prime}\ 0^{\prime\prime}$ North.\\
28. & $11\ 31\ 22$ & $110\ 7\ 7$ & $23\ 36\ 58$\\
14 November & $9\ 22\ 30$ & $111\ 44\ 56$ & $24\ 32\ 1$\\
18. & $9\ 0\ 37$ & $111\ 50\ 48$ & $24\ 48\ 47$\\
\end{tabular}\endgroup
\end{center}

\Needspace{11\baselineskip}
\begin{center}\emph{Pallas.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
1806. 14 February & $8^{\mathrm u}\ 11^{\mathrm m}\ 16^{\mathrm s}$ & $70^{\circ}\ 16^{\prime}\ 31^{\prime\prime}$ & $19^{\circ}\ 59^{\prime}\ 13^{\prime\prime}$ South.\\
16. & $7\ 32\ 28$ & $70\ 42\ 39$ & $19\ 20\ 44$\\
17. & $8\ 52\ 38$ & $70\ 56\ 44$ & $19\ 1\ 8$\\
20. & $7\ 49\ 35$ & $71\ 39\ 2$ & $18\ 5\ 0$\\
\end{tabular}\endgroup
\end{center}

\Needspace{8\baselineskip}
\begin{center}\emph{Juno.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
1806. 17 February & $9^{\mathrm u}\ 42^{\mathrm m}\ 0^{\mathrm s}$ & $173^{\circ}\ 46^{\prime}\ 45^{\prime\prime}$ & $0^{\circ}\ 28^{\prime}\ 32^{\prime\prime}$ North.\\
20. & $11\ 24\ 15$ & $173\ 15\ 53$ & $0\ 54\ 30$\\
\end{tabular}\endgroup
\end{center}

\par\indent According to these observations, for Ceres my ephemeris gave a right ascension too large by 4$\frac{1}{2}^{\prime}$ in Oct. 1805 and by 5$\frac{1}{2}^{\prime}$ in Nov., and a declination too small by 1$^{\prime}$. For Pallas it gave a right ascension too large by 27$\frac{1}{2}^{\prime}$ and a declination too large by 5$^{\prime}$ (that is, too far north). For Juno it gave a right ascension too large by 1$\frac{1}{2}^{\prime}$ and a declination too small by 1$^{\prime}$ (that is, too far south). [These observations of Ceres are also in Monatl. Corr., vol. XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{p. 189}.]

\par\indent The considerable discrepancy for Pallas is undoubtedly due to the perturbations that are now beginning to show. For Juno, on the other hand, the agreement is remarkably good, beyond all expectation, and proves the accuracy of my latest elements and of my observation on 20 Feb. 1805, on which those elements were based. So far I know of no one else who has observed or seen Pallas or Juno this year. Pallas is very bright, as bright as a star of magnitude 7., or of 7..8\textsuperscript{th} magnitude. It must be easy to observe with a transit instrument and a quadrant even under full illumination. Juno, of course, is faint, about 11\textsuperscript{th} magnitude when I observed it, and so it can hardly be observed with an illuminated telescope. Ceres is as clearly visible as ever. The only reason I have been unable to continue observing it is that it rises too high for my observing site. Prof. \textsc{Harding} has often observed it successfully with the mural quadrant. I will be pleased to send you my results and Ceres’s path for the next apparition.

\SourceLeaf{273}

\par\indent I observed last year’s second comet only on 8 December, when I saw it twice. It was clearly visible even to the naked eye, about as bright as a star of the 3rd or 4th magnitude. Here are my observations.
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
\multicolumn{2}{c|}{Mean time} & Right asc. & Decl.\\ \hline
1805. 8 December & $6^{\mathrm u}\ 55^{\mathrm m}\ 17^{\mathrm s}$ & $353^{\circ}\ 7^{\prime}\ 40^{\prime\prime}$ & $23^{\circ}\ 36^{\prime}\ 24^{\prime\prime}$ South.\\
& $7\ 58\ 3$ & $352\ 57\ 57$ & $24\ 6$\\
\end{tabular}\endgroup
\end{center}

\par\indent The parabolic elements I calculated from this observation, one by \textsc{Olbers} on 2 Dec., and the one by \textsc{Bouvard} on 16 Nov. published in the Moniteur, appear in the January issue of the M. C. [\hyperlink{comet1805-2.1}{p. 266} of this volume]. Since then, through the kindness of Mr. \textsc{von Zach}, I have also received the complete series of \textsc{Thulis}’s original observations, and the newspapers have reported a meridian observation made at Greenwich on 8 Dec. With these additional observations I obtained the following improved elements.

\Needspace{11\baselineskip}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

\par\indent Here is the comparison of all the observations with these elements. I did receive a few more from \textsc{Thulis}, but I could not reduce them because the stars used for comparison do not appear in the star catalogues or in the Hist. Cél. [The times for \textsc{Gauss}, \textsc{Olbers} and \textsc{Thulis} are those at Brunswick, Bremen and Marseille, respectively.]
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

\par\indent The elements of this comet are indeed very close to those of the comet of 1772, but the difference, especially in the least distance, is still too great. My own careful exami%
\SourceLeaf{274}%
nation of the observations of the comet of 1772 also showed me that the two sets of elements cannot be brought substantially closer together without spoiling their agreement with the observations. Nor did the comet of 1772 come close enough to any major planet for that planet’s perturbation to cause a large change in its elements. [According to \textsc{von Zach}, \textsc{Gauss} communicated these remarks on 21 Feb. 1806 (Monatl. Corr., vol. XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=320}{pp. 310–313}, March 1806) and at the same time gave some preliminary indications of work whose results are given more fully in the letter of 20 May 1806 printed below on \hyperlink{native-275-lower}{p. 270}.]

\par\indent I am now working on my method for determining planetary orbits from observations, and I hope before long to be able to think about making it public. The many improvements I have had the opportunity to introduce since 1801 have left its various parts bearing almost no resemblance to their original form. So I do not regret having taken my time over its publication.

\clearpage
%
\pdfbookmark[1]{Pallas and Juno, March 1806}{en-pallasjuno180603}
\clearpage
\fancyhead[L]{\small PALLAS. JUNO.}
\hypertarget{native-274-lower}{}
\begin{center}
PALLAS. JUNO.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XIII. Pp. 313–315. March 1806.

\rule{0.6\linewidth}{0.4pt}
\end{center}

\par\indent So far the only observations of \emph{Pallas} that have come to our attention are the three made at the Seeberg Observatory and reported in the previous issue, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{p. 189}. We have yet to hear of any observations of \emph{Juno}. We therefore hasten to share the following news with our readers.

\par\indent Dr.\ \textsc{Gauss} first saw \emph{Pallas} again on 13 February. He made only this one observation, solely to pick out the planet by its movement on the next clear evening from among the other nearby stars, all of which he had to note as well because of the uncertainty. He therefore did not send it to us at all, considering it very imprecise. On the following evening, 14 February, it was now easy for him to recognize Pallas, which had moved and looked like a star of the 7\textsuperscript{th} to 8\textsuperscript{th} magnitude. That evening he compared it with 54 Eridani, and on the following evenings with stars from the Hist.\ cél. Here are the observations [the same as on \hyperlink{native-272}{p. 267} of this volume].

\par\indent According to these observations, Dr.\ \textsc{Gauss}’s ephemeris in the M.\,C., vol.\ XI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=388}{p. 376} [\hyperlink{pallas180504.1}{p. 263} of this volume] gives this planet’s right ascension 27 minutes too high and its declination 5 minutes too high. “It is strange,” Dr.\ \textsc{Gauss} remarks, “that the first discrepancy is exactly in the opposite direction to that indicated by your observations last November (see the previous issue, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{p. 189}). The size of the error now shows, I think, the effect of the perturbations.”

\par\indent He first saw \emph{Juno} again on 16 February and on 17 February observed it again \emph{as such}. Here are his observations [the same as on \hyperlink{native-272}{p. 267} of this volume].

\par\indent On this evidence, Dr.\ \textsc{Gauss}’s ephemeris (M.\,C., vol.\ XI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=491}{p. 477} [\hyperlink{native-270}{p. 265} of this volume]) would give a right ascension one or one and a half minutes too high and a declination one minute too low. After an interval of exactly one year, this is a quite insignificant discrepancy. We can also conclude from it that Dr.\ \textsc{Gauss}’s last observation, on 20 February 1805, on which his fifth set of ele%
\SourceLeaf{275}%
ments was based, must have been exceptionally good. Dr.~\textsc{Gauss} writes on this occasion, “Juno is very faint. I estimate it to be about as bright as a star of the eleventh magnitude. In clear air it can still be observed well with the ring micrometer, but it will scarcely be possible with a transit instrument and a circle or quadrant if illumination is needed. I usually find these observations very troublesome, since I have only a reflecting telescope made by \textsc{Short} for this work. Its field of view is very small, so most of the time there are no suitable stars of accurately known position close enough to pass through the narrow field along with the planet. There is also the often substantial difficulty of finding such small planets in the first place when there are no known stars nearby to serve as guide stars.”

\par\indent We add one more piece of news that is sure to be most welcome to our readers interested in astronomy. Dr.~\textsc{Gauss} tells us that he is now working chiefly on several particular topics in his method of determining planetary orbits, and that he hopes soon to be able to devote himself in earnest to working out, completing and publishing a separate work on the subject.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}
\clearpage
%
\pdfbookmark[1]{Gauss to von Zach on the second comet (20 May 1806)}{en-cometletter18060520}
\clearpage
\fancyhead[L]{\small SECOND COMET OF 1805.}
\hypertarget{native-275-lower}{}
\begin{center}
SECOND COMET OF 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XIV. Pp. 75–86. July 1806.

\rule{0.6\linewidth}{0.4pt}

\textsc{Gauss to von Zach.}
\end{center}
\begin{flushright}
Brunswick, 20 May 1806.
\end{flushright}

\par\indent --- --- --- It has been quite some time since you were kind enough to send me, in manuscript, the original Marseille observations of the two comets that appeared last year. As soon as I received them, I took up the calculation of the second comet again, so I could have sent you the results two months ago. The delay was not due to neglect. I had meant to extend my investigation, and it was precisely this work that other commitments delayed and interrupted. I will no longer hesitate to share the investigations I have made so far. Though they have fallen short of the goal I originally wished and hoped to reach, they will still give rise to some reflections that may be of interest. With these preliminaries out of the way, I will now report on my calculations in order.

\par\indent Mr.~\textsc{Thulis}’s observations are all very good in themselves, but the stellar positions he observed with his equatorial instrument are mostly very inaccurate, especially the right ascensions. For example, the one on 29 November is too small by 25$^{\mathrm{s}}$ in time, the one on 6 December by 30$^{\mathrm{s}}$, and the one on 8 December by 38$^{\mathrm{s}}$. Some of the declinations also have to be changed by several minutes. It is no wonder, then, that many stars were marked with a note saying they could not be found, although I was able to reduce by far the greater part. I have reduced all the observations afresh except those of 11 and 22 November (for which I
\SourceLeaf{276}%
could not find the stars anywhere) and the one of 5 December, for which the star appears in \textsc{Bode} (64 Piscium) but nowhere in the Hist.\ cél. I therefore have the following additions to make about identifying the stars:

\begin{enumerate}
\item[1)] The stars of 15 and 16 November are the same star. Hist.\ cél., p.\ 477 (I do not have the Conn.\ des tems an XI).
\item[2)] The star of 23 November appears in the Hist.\ cél., p.\ 20.
\item[3)] The star on 3 December is 113 Piscium in \textsc{Bode}, and appears in the Hist.\ cél., pp.\ 37 and 200.
\item[4)] On 7 December it is 374 Aquarii in \textsc{Bode}, 981 in \textsc{Mayer}.
\item[5)] On 8 December it is 359 Aquarii in \textsc{Bode}, the same star with which Dr.\ \textsc{Olbers} and I compared the comet that evening.
\end{enumerate}

{\rightskip=0pt plus 1em
\par\indent Once I had carefully reduced the observations, I used them to improve my parabolic elements. It turned out that the three positions on which the calculation was based could not be represented by the parabola quite as accurately as one might have wished. The differences therefore had to be distributed as well as possible among all three observations. I did this with the greatest care, using a method of my own that I also intend to include in my book. This gave the following new parabolic elements for the second comet. Seeberg time. The motion is direct.\par}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\endgroup\end{center}

\par\indent Here is the comparison of these elements with all the observations:

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup\end{center}

\par\indent The comparison was carried out with full precision, taking due
\SourceLeaf{277}%
account of aberration, nutation and parallax. The fractions of a second recorded in the observations for greater accuracy were dropped only at the end of the calculation. [The times are local to the places of observation.]

\par\indent Although the differences themselves are not much larger than observational errors commonly can be for comets, they follow an unmistakable pattern that seems to attest to the quality of \textsc{Thulis}’s observations. Indeed, in my own observation on 8 December, the nucleus shone through so distinctly that the comet must have been observable with considerable precision. It is much to be regretted that the only known meridian observations are those made at Greenwich on 8 December (reported in the newspapers) and at Marseille on the 9\textsuperscript{th}. From this regular pattern one could foresee that an orbit determined without the parabolic hypothesis, whether it turned out to be an ellipse or a hyperbola, would at least agree considerably better with the observations. I therefore undertook the work all the more gladly because I was then working on some important changes and additions to my method and wanted a practical application for them. This was especially welcome because \emph{this} example has a peculiarity that cannot occur with the asteroids Ceres, Pallas and Juno. This is no place to go into it at greater length.

\par\indent The result of this work is indeed remarkable in more than one respect. I obtained the following \emph{elliptical} orbit:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\endgroup\end{center}

\Needspace{28\baselineskip}
\par\indent These elements agree with the observations as follows:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup\end{center}
\SourceLeaf{278}%
\par\indent Comparing these differences with those found above for the parabola, one sees at once that the ellipse fits \emph{very much} better. Among \textsc{Thulis}’s observations, the right ascension on 4 December is the only one for which the difference exceeds $50^{\prime\prime}$. The star used that day was one I took from the Conn. des tems, An. XIII, but I could find no observations of it in the Hist. cél. It may need a correction. Dr. \textsc{Olbers} himself had described his declination on 3 December as very doubtful. On 8 December, it was impossible to bring the calculation into agreement with Dr. \textsc{Olbers}’s declinations without departing by 3 minutes from the Greenwich meridian observation, with which \textsc{Thulis} and I also agree except for slight differences. The declination on 9 December, when reduced to its apparent value by applying refraction, also agrees better with \textsc{Thulis}’s estimate in the ellipse than in the parabola.

\par\indent The following conclusions can now be drawn:

\par\indent The observations of the comet can be represented by all the ellipses that lead from the one above to the parabola. More explicitly, an ellipse with \emph{any} mean distance greater than 2.82 still represents them better than any parabola, though the fit gradually worsens the farther it is from the ellipse above. On the other side too, down to a certain limit, a mean distance smaller than 2.82 will still represent the observations better than the parabola does, since the differences increase only gradually on either side of the minimum. I have made no calculation on this point, but I believe that even a mean distance of 2.0, or a period of revolution of less than three years, would still agree just as well with all the observations as the parabola does.

\par\indent I have often thought and said that, among the hundred comets calculated so far, for which the parabolic hypothesis is routinely applied without further inquiry and considered satisfactory if it agrees with the observations, probably by far the greater part are such that the observations alone would not even prove with certainty that their orbits must come very close to a parabola. For every comet whose orbit is calculated, it would therefore be desirable to have some idea how far apart the bounds are within which the orbit must lie if the calculation is to stay reasonably close to the observations. In this respect our comet, which in 24 days showed a geocentric motion of nearly 80 degrees, is in my opinion a very striking example of how uncertain we remain about the true dimensions of the orbit. Still, I readily grant that if the comet had continued to be well observed into January (which could quite readily have been done in the southern hemisphere), it should have been possible to say something fairly definite about its true orbit. It would already be welcome in this regard if you could obtain \textsc{Thulis}’s original observations of 10 and 12 November for me, and sooner or later a precise determination of the stars used for comparison on 11 November. Extending the period of observation by five days is already of some value here.

\par\indent Despite all this uncertainty, the much better fit of the ellipse above did seem to make it somewhat probable that this comet really moves in an ellipse with a period of revolution that is not too long. There was also the resemblance to the comet of 1772. \textsc{Bessel} had found by calculation that if each of these comets was represented by an ellipse with a period of 33 years, the other elements showed no greater agreement than with the parabolas. Nevertheless, after the investigation above, it was still possible that one and the same comet might have completed, in those 33 years, two, three
\SourceLeaf{279}%
or more revolutions. This faint comet had been so conspicuous last year only because it came so close. Its faintness would readily explain why it went unnoticed on the other passages through perihelion, which may have occurred under unfavorable circumstances. My calculations on this point show, however, that this will not work either. I find that the same least and greatest distances from the Sun cannot be fitted to the observations of both comets at once without producing too large a difference in the other elements, such as the longitude of perihelion, the inclination of the orbit and the longitude of the node.

\par\indent Here is the table of two sets of elements for the comet of 1772. The first is for a parabola in which I took the least distance to be the same as in my (earlier) parabolic elements of last year’s comet. The second is for an ellipse with the same least and greatest distances as the ellipse above. Comparing the corresponding elements with those of last year’s comet shows that the comet of 1772, if its greatest and least distances are taken to be the same as for the comet of 1805, always has a considerably smaller longitude of perihelion, a considerably greater longitude of the node and an inclination greater by $4^{\circ}$ to $5^{\circ}$ than the later comet.

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l|c|c}
& \multicolumn{2}{c}{Elements of the comet of 1772.} \\
 & Parabolic & Elliptical \\
\hline
Passage through perihelion & 9 Feb. 1772. $5^{\mathrm{u}}$ & 8 Feb. 1772. $1^{\mathrm{u}}$ \\
Longitude of perihelion . . . . & $90^{\circ}\,17^{\prime}$ & $97^{\circ}\,21^{\prime}$ \\
Longitude of the ascending node & $261\ \ 9$ & $263\ \ 24$ \\
Inclination of the orbit . . . . . & $20\ \ 28$ & $17\ \ 39$ \\
Least distance . . . . . . & $0.8918$ & $0.9118$ \\
Greatest distance . . . . . . & $\infty$ & $4.7326$ \\
\end{tabular}\endgroup\end{center}

\par\indent These elements are based only on the first and last of \textsc{Messier}’s observations (two observations always suffice if two of the elements are taken as given). The middle observation then gave a difference in longitude of 6 minutes for the parabola and 3 min. for the ellipse. The latitude agreed well in both cases. By distributing the differences, however, one could reduce them to about half without \emph{greatly} changing the elements themselves.

\par\indent Even so, I am not yet willing to rule out the possibility that the two comets are identical. The investigations so far do show that their motions cannot both be represented satisfactorily by a single orbit. There remains, however, the possibility that an external perturbation changed the elements considerably. If the comet of 1772 is assigned a period of 33 years, so that it had to return to perihelion in 1805, no close approach to a major planet is found. But the ellipse from whose perihelion it departed in 1772 and the one at whose perihelion it arrived in 1805 may still have quite different periods of revolution. In the intervening time, it may have passed so close to a major planet that the planet could have transformed the first ellipse into the second, whether the comet completed one revolution or several during that time. There remains, then, the admittedly rather lengthy investigation of whether, among all the elliptical orbits that can represent the motions of the two comets (and that, as we know for certain, are confined within such wide bounds), there are two such that each orbit gives its comet the very same position on some day between 1772 and 1805, and a major planet was very close to that position on that very day. In such a case the major planet would have had a strong
\SourceLeaf{280}%
influence on the elements, but its effect would have varied considerably with the relative motion. A change in the elements of whatever kind could thus be readily explained. I intend to investigate this further in the future. --- --- ---
\clearpage
%
\pdfbookmark[1]{Gauss to von Zach on the second comet (8 July 1806)}{en-cometletter18060708}
\clearpage
\fancyhead[L]{\small SECOND COMET OF THE YEAR 1805.}
\hypertarget{native-280-lower}{}
\begin{center}
SECOND COMET OF THE YEAR 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Vol. XIV. Pp. 181–186. August 1806.

\rule{0.6\linewidth}{0.4pt}
\end{center}

\begin{center}
\textsc{Gauss to von Zach.}
\end{center}

\begin{flushright}
Brunswick, 8 July 1806.
\end{flushright}

\noindent --- --- --- Since I wrote to you about the comet of 1805, the only further work I have done has been to compare the observations by \textsc{Bouvard} that you were kind enough to send me with both my parabolic elements (M.\,C., July issue, 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=87}{p.~77}) [\hyperlink{native-276}{p.~271} of this volume] and my elliptical elements (ibid., \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=89}{p.~79}) [\hyperlink{native-277}{p.~272} of this volume]. Here is the comparison: [The difference is R---B.]

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l||c|c|c|c||c|c|c|c}
\shortstack{Time of obs.} & \multicolumn{2}{c|}{\shortstack{Calculated in\\the parabola}} & \multicolumn{2}{c||}{\shortstack{Difference in}} & \multicolumn{2}{c|}{\shortstack{Calculated in\\the ellipse}} & \multicolumn{2}{c}{\shortstack{Difference in}} \\
Paris 1805. & Longitude & Latitude & Longitude & Latitude & Longitude & Latitude & Longitude & Latitude \\
\hline
Nov. 16.\,45203 & $29^{\circ}\,21^{\prime}\,30^{\prime\prime}$ & $30^{\circ}\,2^{\prime}\,32^{\prime\prime}$ & $-2^{\prime}\,7^{\prime\prime}$ & $-8^{\prime\prime}$ & $29^{\circ}\,22^{\prime}\,48^{\prime\prime}$ & $30^{\circ}\,1^{\prime}\,18^{\prime\prime}$ & $-0^{\prime}\,49^{\prime\prime}$ & $-1^{\prime}\,22^{\prime\prime}$ \\
17.\,36386 & $28\,51\,5$ & $29\,49\,40$ & $-0\,18$ & $+48$ & $28\,51\,55$ & $29\,48\,47$ & $+0\,32$ & $-0\,4$ \\
18.\,39927 & $28\,14\,28$ & $29\,32\,42$ & $+0\,10$ & $-2$ & $28\,14\,43$ & $29\,32\,8$ & $+0\,25$ & $-0\,36$ \\
23.\,32241 & $24\,41\,33$ & $27\,25\,5$ & $+0\,29$ & $-30$ & $24\,39\,54$ & $27\,25\,31$ & $-1\,10$ & $-0\,4$ \\
30.\,51095 & $15\,43\,40$ & $19\,25\,32$ & $+4\,0$ & $+4$ & $15\,42\,3$ & $19\,26\,26$ & $+2\,23$ & $+0\,58$ \\
Dec. 5.\,29581 & $2\,7\,19$ & $3\,20\,5$ & $+0\,8$ & $-40$ & $2\,7\,20$ & $3\,21\,26$ & $+0\,9$ & $+0\,40$ \\
\end{tabular}\endgroup\end{center}

\par\indent This comparison shows that the ellipse does not agree quite as well with these observations as it does with those from Marseille. At the same time, it seems to show 1) that the Marseille observations are better, and 2) that the parabola gives larger differences than the ellipse for the other observations as well. I must add that the differences given here for the ellipse are not really the true ones and still need considerable changes. The \emph{calculated} longitudes and latitudes here are free of parallax and aberration. I compared them with the observed ones after they had been cleared of parallax and aberration (as you sent them to me). But that reduction, which had already been made, depends on the distances of the comet from the Earth. The reduction due to parallax is inversely proportional to the distance, whereas the reduction due to aberration is directly proportional to it. The distances, however, turn out quite differently in the parabola and the ellipse. For example:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{rlll}
Distance in the parabola: & Nov. 16 $=0.2489$, & Nov. 23 $=0.1761$, & Dec. 5 $=0.0638$ \\
in the ellipse: & $=0.1794$ & $=0.1269$ & $=0.0460$ \\
\end{tabular}\endgroup\end{center}
\SourceLeaf{281}%
\par\indent The reduction for parallax, which is particularly considerable here, is thus greater for the ellipse than for the parabola in about the ratio 7:5, while the reduction for aberration is smaller in the same ratio. The observations do not give these two reductions separately. Only their sum can be inferred from the figures, and even that only for the last four observations. The reductions would therefore have to be calculated afresh for the ellipse, which I did not take the trouble to do. For the parabola, however, the reductions will come out as \textsc{Legendre} assumed, since my parabolic elements differ so little from his. One can nevertheless see even from a rough estimate that the observation of 5 December, the only one that seems to be a meridian observation, would agree much better still with the elliptical elements after a more exact reduction. If I should yet get to see \textsc{Bouvard}’s original right ascensions and declinations, I will compare them with my elements in the same way as I did with \textsc{Thulis}’s. For the present I have set these calculations aside, since nothing more definite can be said about the comet until observations come to light that extend the time span further.

\par\indent I have not yet seen the work by \textsc{Legendre} that you mention in this connection. I deliberately made no effort to obtain it, so that in working on my method I would stay entirely within the chain of my own ideas. A few words that \textsc{de la Lande} drops in the latest \emph{Histoire de l'Astronomie}, 1805, \emph{méthode des moindres quarrés}, lead me to suspect that a principle I have already been using for twelve years in various calculations, and that I will also use in my book, though it is not essential to my method, --- that this principle has also been used by \textsc{Legendre}. In any case there can be few points of contact, since our works have very different objects. Determining a comet’s orbit, where one assumes a parabola, and determining a planet’s orbit, where one is to set aside all hypotheses, require quite different treatment. My book is devoted \emph{primarily} to the latter problem, though it will also contain much of my own work on the former.

\par\indent I am also extremely glad that I did not publish as early as 1802 the method I had used to calculate the orbits of Ceres and Pallas, despite the many requests I received. Since then I have kept working to improve the method itself, especially last winter, and its present form bears hardly any resemblance to its original form. To give an idea of this, I will mention just \emph{one} point. The problem is so involved that by its very nature the very first approximation must make some assumptions that are only approximately correct (for instance, in Dr.~\textsc{Olbers}’s method, the chords for the Earth and the comet are assumed to be divided by the intermediate radius vectors in the ratio of the time intervals). Assumptions of this kind therefore also underlie the first approximation in my method, and they depart less from the truth the shorter the time intervals are. The observations on which the first approximation is based must therefore not be taken too far apart, since otherwise the merely approximate assumption would leave the first calculation too far from the truth and require too many laborious repetitions of the methods of correction. Still, with my method as it was in 1802, I could use observations of Pallas 27 days apart from the outset. I would not have cared to go much further, however. My method is now such that recently, when I wanted to use the observations of \textsc{Oriani} from 1805 that you were kind enough to send me for an
\SourceLeaf{282}%
\emph{example} for my book, and therefore had to treat them as though I knew nothing at all about the orbit of Pallas, I was able at once and with the greatest success to take the outermost observations, 71 days apart, as my starting point. There is no doubt at all that I could have gone considerably further.

\clearpage
%
\pdfbookmark[1]{Gauss to von Zach on Pallas and Juno (8 July 1806)}{en-pallasjuno18060708}
\Needspace{18\baselineskip}
\fancyhead[L]{\small GAUSS TO VON ZACH.}
\begin{center}
GAUSS TO VON ZACH.
\end{center}

\begin{center}
Monatliche Correspondenz. Vol. XIV. Pp. 187–192. August 1806.
\end{center}

\begin{flushright}
Brunswick, 8 July 1806.
\end{flushright}

\par\indent --- --- --- Using the Milan observations of the planet \emph{Pallas} (M.\,C., July issue, 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{p.~90}) that you were kind enough to send me, I calculated new elements (IX.) for its orbit that fit \textsc{Oriani}’s observations as closely as possible. From these elements I derived the opposition, which could not have been done as well with the elements in set VIII, which differ too much. The result is:

\begin{center}
1805. Nov. 29.\ \ $11^{\mathrm{u}}\,18^{\mathrm{m}}\,17^{\mathrm{s}}$ mean time at Seeberg.

Longitude:\quad $67^{\circ}\,20^{\prime}\,42^{\prime\prime}9$

Southern geocentric latitude:\quad $54\;\;30\;\;54.9$
\end{center}

\par\indent To prepare an ephemeris for the next apparition of \emph{Pallas}, I have now based my new elements on the three oppositions of 1803, 1804, 1805 and on the observations of 1802. It turned out that these various positions could no longer be represented quite exactly by a pure ellipse, which is undoubtedly due to the perturbations that have so far been neglected. Even so, the discrepancy is small and can hardly exceed one minute. In particular, the observations of 1803 give an orbital inclination $44^{\prime\prime}$ greater, and those of 1805 an inclination just as much smaller, than the mean used for the elements below. In the observations of 1802 the node appears about $45^{\prime\prime}$ behind the adopted mean, and in those of 1804 it appears only that far ahead of it. Here are the new elements (IX.) from which the following ephemeris was calculated:
\Needspace{19\baselineskip}
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{lr}
\multicolumn{2}{c}{Epoch on the Seeberg meridian} \\
1802. & $143^{\circ}\,24^{\prime}\,1^{\prime\prime}1$ \\
1803. & $221\;32\;56.4$ \\
1804. & $299\;54\;42.5$ \\
1805. & $18\;3\;37.8$ \\
1806. & $96\;12\;33.2$ \\
1807. & $174\;21\;18.5$ \\
\end{tabular}\endgroup\end{center}
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{lr}
daily mean tropical motion .\ .\ . & $770^{\prime\prime}7816$ \\
Longitude of aphelion in 1805 .\ .\ .\ . & $301^{\circ}\,11^{\prime}\,31^{\prime\prime}1$ \\
Longitude of the ascending node in 1805 . & $172\;30\;5.8$ \\
Eccentricity .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.2453840$ \\
Logarithm of the mean distance .\ .\ . & $0.4421021$ \\
Inclination of the orbit .\ .\ .\ .\ .\ .\ .\ . & $34^{\circ}\,37^{\prime}\,8^{\prime\prime}1$ \\
\end{tabular}\endgroup\end{center}

\par\indent According to these elements, the next opposition would occur on 4 May 1807 at 21 hours, at longitude $223^{\circ}\,53^{\prime}$ and north geocentric latitude $42^{\circ}\,18^{\prime}$. Time will tell how accurate this calculation is. I sent my ephemeris to Prof. \textsc{Harding} at once. He will draw a chart from it, and I hope you will soon treat us to it in the M.\,C.
\Needspace{15\baselineskip}
\SourceLeaf{283}%
\par\indent My next work will concern \emph{Juno}. There will be little to improve in my set V of orbital elements. I have already begun this calculation too. For now, here is my comparison of set V with the last three observations Mr.~\textsc{Bessel} made in May:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l|l|l|l|l}
& \multicolumn{2}{c|}{Calculated} & \multicolumn{2}{c}{Difference in} \\
\shortstack{Mean time\\at Lilienthal} & \shortstack{Right\\ascension} & \shortstack{Northern\\declination} & \shortstack{Right\\ascension} & Declination \\
\hline
1806. May 17.\ $11^{\mathrm{u}}\,47^{\mathrm{m}}\,59^{\mathrm{s}}$ & $165^{\circ}\;4^{\prime}\;11^{\prime\prime}$ & $9^{\circ}\;30^{\prime}\;36^{\prime\prime}$ & $+0^{\prime}\,51^{\prime\prime}$ & $+38^{\prime\prime}$ \\
19.\ $11\;\;1\;\;38$ & $165\;\;16\;\;34$ & $9\;\;29\;\;23$ & $+0\;\;33$ & $-4$ \\
23.\ $11\;\;31\;\;\;2$ & $165\;\;44\;\;57$ & $9\;\;25\;\;13$ & $+1\;\;11$ & $0$ \\
\cline{3-5}
& & Mean & $+52^{\prime\prime}$ & $+11^{\prime\prime}$ \\
\end{tabular}\endgroup\end{center}

\par\indent As soon as I have improved the elements of \emph{Juno}, I will at once calculate an ephemeris for it as well and send it to you and to Prof. \textsc{Harding}. Finally, I will do the same work for \emph{Ceres}, as I hope that by then more observations around the time of opposition will have become known than are available now. [The geocentric course of Pallas according to the elements in set IX is given at intervals of three days from 7 December 1806 to 21 September 1807 for 12 hours, midnight at Seeberg, with right ascension and declination in minutes, distance from the Earth to three decimal places and brightness to four.]
\clearpage
%
\pdfbookmark[1]{Gauss to Bode on Pallas and Juno (30 July 1806)}{en-bode18060730}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\thefootnote}{*)}
\expandafter\def\csname HistoricalNoteText24\endcsname{Juno reaches its aphelion at the end of April 1807.}
\expandafter\def\csname HistoricalNoteText25\endcsname{I thereupon sent Dr. \textsc{Gauss} my observations of Ceres at the M.\,Q. on 10 and 12 January, along with some made by Dr. \textsc{Koch} in Danzig, which follow below. \textsc{Bode.}}
%
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-283-lower}{}
\begin{center}
GAUSS TO BODE.
\end{center}

\begin{center}
Astronomisches Jahrbuch für 1809. Pp. 215–219. Berlin 1806.
\end{center}

\begin{flushright}
Brunswick, 30 July 1806.
\end{flushright}

\par\indent In my last letter I promised Your --- that I would send you the results of my latest calculations on the new planets as soon as I had finished them. I now hasten to keep that promise.

\par\indent I have already reported to you my observations of Pallas from February of this year (see \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=147}{p.~137} [\hyperlink{native-272}{p.~267} of this volume]). For the latest improvement to the elements, however, I used only the observations made in Milan, which have now also been printed in the \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{July issue of the M.\,C.} These, then, are my latest elliptic elements for Pallas.

\begin{center}
\emph{Elements of Pallas.} (IX.)

Epochs of longitude, Seeberg meridian.
\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
1802.  & $143^{\circ}\,24^{\prime}\,1^{\prime\prime}1$ \\
1803.  & $221\;32\;56.4$ \\
1804.  & $299\;54\;42.5$ \\
1805.  & $18\;3\;37.8$ \\
1806.  & $96\;12\;33.2$ \\
1807.  & $174\;21\;28.5$ \\
\end{tabular}\endgroup\end{center}
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
daily mean motion .\ .\ .\ .\ . & $770^{\prime\prime}7816$ \\
Aphelion 1806 .\ .\ .\ .\ .\ .\ .\ . & $301^{\circ}\,12^{\prime}\,21^{\prime\prime}$ \\
ascending node 1806 .\ .\ .\ . & $172\;30\;56$ \\
Inclination of the orbit .\ .\ .\ .\ .\ .\ . & $34\;37\;8$ \\
Eccentricity .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.245384$ \\
Logarithm of the semiaxis .\ .\ .\ .\ . & $0.4421021$ \\
\end{tabular}\endgroup\end{center}
\SourceLeaf{284}%
\par\indent Using these elements, I calculated the course of Pallas for its next apparition. I have the honor of enclosing the ephemeris here. Prof. \textsc{Harding} has again made a chart to accompany it, which Mr. \textsc{v. Zach} will have engraved for the M.\,C. A couple of sheets of Prof. \textsc{Harding}’s atlas, which is so necessary for observing the asteroids, will appear shortly.

\par\indent I have already sent you the observations of Juno made here as well (see \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=147}{p.~137} [\hyperlink{native-272}{p.~267} of this volume]). As far as I can see at present, they were the first this year. Here too, to improve the elements, I relied chiefly on \textsc{Oriani}’s observations printed in the \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=98}{July issue of the M.\,C.}

\Needspace{10\baselineskip}
\begin{center}
VI. \emph{Elements of Juno.}

Epochs of mean longitude. Seeberg meridian.
\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
1805.  & $42^{\circ}\,35^{\prime}\,7^{\prime\prime}3.$ \\
1806.  & $125^{\circ}\,11^{\prime}\,20^{\prime\prime}1.$ \\
1807.  & $207^{\circ}\,47^{\prime}\,33^{\prime\prime}0$ \\
\end{tabular}\endgroup\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
Longitude of aphelion in 1806 .\ .\ . & $233^{\circ}\,17^{\prime}\,1^{\prime\prime}$ \\
Longitude of the ascending node in 1806  & $171\;4\;57$ \\
Inclination of the orbit .\ .\ .\ .\ .\ .\ . & $13\;3\;28^{\prime\prime}4$ \\
daily mean tropical motion . & $814^{\prime\prime}720$ \\
Eccentricity .\ .\ .\ .\ .\ .\ .\ .\ . & $0.2549441$ \\
Logarithm of the semiaxis .\ .\ .\ . & $0.4260480$ \\
\end{tabular}\endgroup\end{center}

\par\indent I have already sent the ephemeris calculated from these elements to Prof. \textsc{Harding} as well, so that he can draw the chart from it. I enclose a copy for you. It will be extremely difficult, however, to observe Juno next year. It was already extremely faint this year, and next year it will not appear even half as bright as it did this year\HistoricalNote{24}. [The course of Juno from 7 December 1806 to 21 September 1807 is given at three-day intervals for 12 o’clock at Seeberg, with right ascension and declination given to the minute.] The $\Opposition$ of $\Pallas$ therefore occurs on 4 May 1807 at 21 hours, at longitude $223^{\circ}\,53^{\prime}$ and northern latitude $42^{\circ}\,18^{\prime}$.

\par\indent I have made no further calculations on Ceres this year. I still lack good observations near opposition. Since $\Ceres$ was in such a favorable position, I have no doubt that this $\Opposition$ will have been well observed in several places. If you have any such observations, you would do me a favor by sending them to me \emph{soon}. I will then gladly send you the results as well\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{25}\GaussNewcommand{\thefootnote}{*)}.

\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to von Zach on Juno (25 August 1806)}{en-zach18060825}
\Needspace{15\baselineskip}
\fancyhead[L]{\small GAUSS TO VON ZACH.}
\begin{center}
GAUSS TO VON ZACH.
\end{center}

\begin{center}
Monatliche Correspondenz. Vol. XIV. Pp. 377–382. October 1806.
\end{center}

\begin{flushright}
Brunswick, 25 August 1806.
\end{flushright}

\par\indent --- --- --- I enclose the ephemeris for Juno. It has been ready for some time, but I kept hoping I could also include the one for \emph{Ceres}. I still have no entirely reliable observations of Ceres from around the time of
\SourceLeaf{285}%
opposition. --- If I do not receive good observations of it soon, I will have to improve the elements for the time being with \textsc{Pasquich}’s observations, which in his own judgment are not very reliable. \textsc{Harding}’s observations and a couple that \textsc{Bode} sent me were made somewhat farther from the time of opposition. Might it not also have been observed in Milan?

\par\indent These are the elements from which the ephemeris for \emph{Juno} was calculated:

\begin{center}
VI. \emph{Elements of Juno.}
\end{center}

\Needspace{18\baselineskip}
\begin{center}
Epoch of longitude on the Seeberg meridian
\end{center}
\[
\left\{\begin{array}{ll}
1805. & 42^{\circ}\,35^{\prime}\,7^{\prime\prime}3\\
1806. & 125\;11\;20.1\\
1807. & 207\;47\;33.0
\end{array}\right.
\]
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
daily mean tropical motion  & $814^{\prime\prime}7201$ \\
Longitude of aphelion in 1806 .\ .\ . & $233^{\circ}\,17^{\prime}\,1^{\prime\prime}$ \\
Longitude of the ascending node in 1806  & $171^{\circ}\,4^{\prime}\,57^{\prime\prime}4$ \\
Eccentricity .\ .\ .\ .\ .\ .\ .\ .\ . & $0.254944$ \\
Logarithm of the semiaxis .\ .\ .\ . & $0.4260480$ \\
Inclination of the orbit .\ .\ .\ .\ .\ .\ . & $13^{\circ}\,3^{\prime}\,28^{\prime\prime}4$ \\
\end{tabular}\endgroup\end{center}

\par\indent Prof. \textsc{Harding} writes to me that he has already finished most of both charts, and that feeling unwell is holding up only the comparison with the sky itself. He hopes to be able to send them to you soon.

\Needspace{15\baselineskip}
\par\indent I did not include the brightness of \emph{Juno} next year in my ephemeris because this time I calculated it by a new and particularly convenient method, in which the planet’s distance from the Sun does not enter into the calculation at all. For an overview, I will nevertheless give three calculated brightness values, which show how extraordinarily difficult it will be to observe Juno next year:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
1807 January 12 .\ . & $0.00661,$ \\
May 18 .\ . & $0.01600,$ \\
Sept. 21 .\ . & $0.00709$ \\
\end{tabular}\endgroup\end{center}

\par\indent This year in March the greatest brightness was still $0.03983$ (M.\,C., vol.~XI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=492}{p.~478} [\hyperlink{native-270}{p.~265} of this volume]), so even at its brightest in 1807, Juno will have less than half that brightness. --- The new method just mentioned shortens the calculation so much that I can fit 15 complete calculations on an ordinary octavo page if the positions of the Sun are taken as already given.

\par\indent [The geocentric course of Juno from 12 January to 21 September 1807 is shown at three-day intervals for 12 o’clock, midnight at Seeberg, with right ascension and declination given to the minute and the distance from the Earth to three decimal places.]

\clearpage
%
\pdfbookmark[1]{Gauss to von Zach on Ceres (3 January 1807)}{en-zach18070103}
\begingroup
\GaussNewcommand{\thefootnote}{*)}
%
\Needspace{34\baselineskip}
\begin{center}
GAUSS TO VON ZACH.
\end{center}

\begin{center}
Monatliche Correspondenz. Vol. XV. Pp. 152–157. February 1807.
\end{center}

\begin{flushright}
Brunswick, 3 January 1807.
\end{flushright}

\par\indent --- --- --- I have the honor of sending you herewith the ephemeris for the course of \emph{Ceres}
for want of other observations\HistoricalNote{26}, I could base the elements for calculating it only on Professor
\SourceLeaf{286}%
\textsc{Pasquich}’s observation of the last opposition (M.\,C., vol.~XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=200}{p.~192}; vol.~XIV, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=102}{p.~92}), so I must put off improving them further until I receive more reliable observations.
They were as follows:

\begin{center}
XI. \emph{Elements.}
\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
\multicolumn{2}{l}{Epoch of longitude on the meridian of} \\
\quad Seeberg 1806 .\ .\ .\ .\ .\ .\ .\ . & $108^{\circ}\,19^{\prime}\,34^{\prime\prime}7$ \\
Longitude of aphelion in 1806 .\ .\ . & $326\;37\;59$ \\
Longitude of the ascending node$\cdot$1806  & $80\;53\;23$ \\
Inclination of the orbit .\ .\ .\ .\ .\ .\ . & $10\;37\;33.7$ \\
Mean annual tropical motion  & $78^{\circ}\,9^{\prime}\,23^{\prime\prime}3$ \\
Mean daily tropical motion . & $770^{\prime\prime}8584$ \\
Eccentricity .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0783486$ \\
Log. of the semiaxis .\ .\ .\ .\ .\ . & $0.4420728$ \\
\end{tabular}\endgroup\end{center}

\par\indent My little work on the determination of planetary orbits and so on, to which I have devoted most of my time, is nearing completion. So far I have written 22 sheets of manuscript, and I am now putting in the detailed examples. One is taken from \emph{Juno}, where the interval is 22 days. In the second, from \emph{Pallas}, it is 71 days. I have since struck out the third, from \emph{Ceres}, where it was 118 days, so that another, where it is 260 days, can bring out the great generality of the method even better. In all these examples the method can be applied directly, with nothing at all about the orbit taken as already known. The whole will amount to about 30 sheets in print. In the present circumstances, I fear it may take some effort to find a reliable publisher in Germany. --- --- --- [The geocentric course of Ceres from 19 December 1806 to 21 September 1807 is shown just as I indicated above for Pallas on \hyperlink{native-283}{p.~278} of this volume, with the sole difference that the brightness is given to five decimal places, where it was given to four.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to von Zach on Pallas and Ceres (10 March 1807)}{en-zach18070310}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage
\fancyhead[L]{\small GAUSS TO VON ZACH.}
\hypertarget{native-286-lower}{}
\begin{center}
\textbf{GAUSS TO VON ZACH.}

\hrulefill

Monatliche Correspondenz. Vol. XV. Pp. 377. 378. April 1807.

\hrulefill
\end{center}

\begin{flushright}
Brunswick, 10 March 1807.
\end{flushright}

\par\indent I have the honor of enclosing my first observations of \emph{Pallas} this year. Bad weather has so far kept me from making further observations.

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l|l|l}
1807 & Mean time & \shortstack{Apparent right\\ascension $\Pallas$} & \shortstack{Apparent north\\declination $\Pallas$} \\
\hline
February 28 & $11^{\mathrm u}\,55^{\mathrm m}\,42^{\mathrm s}$ & $236^{\circ}\;48^{\prime}\;6^{\prime\prime}$ & $8^{\circ}\;10^{\prime}\;15^{\prime\prime}$ \\
March \phantom{0}3 & $12\;\;55\;\;25$ & $237\;\;15\;\;5$ & $8\;\;54\;\;19$ \\
--- \phantom{0}5 & $12\;\;22\;\;2$ & $237\;\;30\;\;41$ & $9\;\;24\;\;52$ \\
\end{tabular}\endgroup\end{center}

\par\indent The first two observations are less reliable, especially as regards the declinations. The third, made under more favorable conditions, is as accurate as my equip%
\SourceLeaf{287}%
ment allows. Two ninth-magnitude stars from the \emph{Hist. cél.} served for comparison on the fifth of March. Their apparent positions were taken as follows

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l}
Right ascension & North declination \\
\hline
$237^{\circ}\;19^{\prime}\;12^{\prime\prime}$ & $9^{\circ}\;27^{\prime}\;50^{\prime\prime}$ \\
$237\;\;31\;\;13$ & $9\;\;28\;\;8$ \\
\end{tabular}\endgroup\end{center}

\par\indent According to these observations, my ephemeris gives the declinations accurately, but the right ascensions are 12 to 13 minutes too large. That difference still seems to be growing. I am most grateful for the Milan observations of \emph{Ceres} from 1806. They have now given me the precision I wanted for this opposition as well. I do find, however, that the declination on 4 January is 1 minute too small and should be $29^{\circ}\;21^{\prime}\;29^{\prime\prime}3$ (February 1807 issue, \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n164/mode/1up}{p.~159}). This is no copying error, since the latitude is also too small, and Mr. \textsc{Carlini} must by chance also have been off by 1 minute in the latitude calculated from the elements. Please bring this to the attention of that skilled astronomer when you have a chance. My latest result agrees almost exactly with the one Mr. \textsc{Carlini} calculated. I find the opposition on 3 January 1806, at $12^{\mathrm u}\,20^{\mathrm m}\,12^{\mathrm s}$ mean time in Milan, at $103^{\circ}\;1^{\prime}\;9^{\prime\prime}4$ true longitude and $6^{\circ}\;28^{\prime}\;32^{\prime\prime}4$ geocentric northern latitude. I will now wait to use this result until this year’s opposition has also been observed.

\clearpage
\endgroup
%
\pdfbookmark[1]{The Naming of Vesta (1807)}{en-vesta1807}
\begingroup
\GaussNewcommand{\VestaAltarBody}{\hbox{\vrule width0pt height6.2916667bp depth0pt\pdfliteral{q 0 g 0.0000000 4.2916667 m 0.0000000 4.1666667 l 0.1666667 4.1250000 l 0.1666667 3.2500000 l 0.3750000 3.2083333 l 0.3750000 2.9166667 l 0.6666667 2.9166667 l 0.6666667 3.2083333 l 0.8750000 3.2500000 l 0.8750000 3.3750000 l 1.0416667 3.4166667 l 1.0833333 3.6250000 l 1.4166667 3.6250000 l 1.4583333 3.7916667 l 1.7500000 3.7916667 l 1.7916667 3.9583333 l 1.9583333 3.9583333 l 2.0000000 3.7916667 l 2.1250000 3.7916667 l 2.1666667 3.9583333 l 2.2916667 3.9583333 l 2.3333333 3.7916667 l 2.5000000 3.7916667 l 2.5416667 3.9583333 l 2.8333333 3.9583333 l 2.8750000 3.9166667 l 2.8750000 3.6250000 l 3.0416667 3.6250000 l 3.0416667 3.7500000 l 3.2083333 3.7916667 l 3.2500000 3.9583333 l 3.5833333 3.9583333 l 3.6250000 3.7916667 l 3.7500000 3.7916667 l 3.7916667 3.9583333 l 4.1250000 3.9583333 l 4.1666667 3.7916667 l 4.2916667 3.7916667 l 4.3333333 3.9583333 l 4.4583333 3.9583333 l 4.5000000 3.7916667 l 5.0000000 3.7916667 l 5.0000000 3.9166667 l 5.1666667 3.9583333 l 5.2083333 3.7916667 l 5.5416667 3.7916667 l 5.5833333 3.7500000 l 5.5833333 2.0000000 l 5.7500000 1.9583333 l 5.7500000 0.9166667 l 5.7083333 0.8750000 l 4.8750000 0.8750000 l 4.8333333 0.7083333 l 4.3333333 0.7083333 l 4.2916667 0.8750000 l 3.9583333 0.8750000 l 3.9583333 0.7500000 l 3.7916667 0.7083333 l 3.7500000 0.8750000 l 2.5416667 0.8750000 l 2.5000000 1.0416667 l 1.6250000 1.0416667 l 1.5833333 1.2500000 l 1.4583333 1.2500000 l 1.4166667 1.4166667 l 0.7083333 1.4166667 l 0.6666667 1.4583333 l 0.6666667 1.9583333 l 0.3750000 1.9583333 l 0.3750000 1.6250000 l 0.5416667 1.5833333 l 0.5416667 0.9166667 l 0.3750000 0.8750000 l 0.3750000 0.3750000 l 0.5000000 0.3750000 l 0.5416667 0.2083333 l 1.7500000 0.2083333 l 1.7916667 0.0000000 l 1.9583333 0.0000000 l 2.0000000 0.2083333 l 2.8333333 0.2083333 l 2.8750000 0.0000000 l 3.3750000 0.0000000 l 3.4166667 0.2083333 l 4.8333333 0.2083333 l 4.8750000 0.0000000 l 5.1666667 0.0000000 l 5.2083333 0.2083333 l 6.0833333 0.2083333 l 6.0833333 0.3333333 l 6.2500000 0.3750000 l 6.2916667 0.5416667 l 6.4583333 0.5416667 l 6.4583333 0.7083333 l 6.2500000 0.7500000 l 6.2916667 0.9166667 l 6.4583333 0.9166667 l 6.4583333 1.0416667 l 6.2500000 1.0833333 l 6.2500000 1.5833333 l 6.4583333 1.6250000 l 6.4583333 1.9583333 l 6.2500000 2.0000000 l 6.2916667 2.1666667 l 6.4583333 2.1666667 l 6.4583333 2.3333333 l 6.2500000 2.3750000 l 6.2500000 2.6666667 l 6.4583333 2.7083333 l 6.4583333 2.8750000 l 6.2500000 2.9166667 l 6.2500000 3.2083333 l 6.4583333 3.2500000 l 6.4583333 4.1250000 l 6.2916667 4.1250000 l 6.2500000 4.2916667 l 5.0416667 4.2916667 l 5.0000000 4.4583333 l 4.8750000 4.4583333 l 4.8333333 4.2916667 l 4.1666667 4.2916667 l 4.1250000 4.4583333 l 4.2916667 4.5000000 l 4.3333333 4.7083333 l 4.4583333 4.7083333 l 4.4583333 5.3750000 l 4.2916667 5.4166667 l 4.2916667 5.7500000 l 4.1666667 5.7500000 l 4.1250000 5.9166667 l 3.2500000 5.9166667 l 3.2083333 5.9583333 l 3.2083333 6.2916667 l 2.7083333 6.2916667 l 2.7083333 5.9583333 l 2.6666667 5.9166667 l 2.3333333 5.9166667 l 2.2916667 6.0833333 l 1.7916667 6.0833333 l 1.7916667 5.7916667 l 1.9583333 5.7916667 l 2.0000000 5.5833333 l 2.1666667 5.5416667 l 2.1666667 5.0416667 l 2.0000000 5.0000000 l 2.0000000 4.7083333 l 2.1666667 4.6666667 l 2.1666667 4.5000000 l 2.1250000 4.4583333 l 1.6250000 4.4583333 l 1.5833333 4.2916667 l 0.3750000 4.2916667 l 0.3333333 4.1250000 l 0.1666667 4.1250000 l 0.1250000 4.2916667 l h f* Q}\kern6.4583333bp}}
%
\clearpage\fancyhead[L]{\small VESTA.}
\begin{center}
\textbf{VESTA.}

\hrulefill

Monatliche Correspondenz. Vol. XV. Pp. 502–508. May 1807.

\hrulefill
\end{center}

--- --- ---

\par\indent “As soon as I could be fairly sure,” (Dr. \textsc{Olbers} writes to us on 22 April) “that I really was the first to discover this new planet, I asked our incomparable \textsc{Gauss}, who has done such outstanding work on all these small planets, to choose a name and a sign for it. Dr. \textsc{Gauss} granted my request. ‘You urge me,’ he replied, ‘so earnestly to accept the honor of standing as godfather to your planet that I cannot decline it, however little claim I have to it. So be it. I can think of no lovelier name for the planet than that of the goddess whom the peoples of antiquity made the guardian goddess of pure morals, spotless virtue and domestic happiness. If my choice does not strike you as unsuitable, let your little daughter be called \emph{Vesta!}’ I think the name is very well chosen. For its sign, Dr. \textsc{Gauss} chose a symbolic representation of the sacred fire burning on the goddess’s altar \VestaAltarBody{}. This too seems to me to serve its purpose in every respect.”

\begin{flushright}
[\textsc{von Zach.}]
\end{flushright}
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to Bode on Vesta (8 May 1807)}{en-bode18070508}
\begingroup
\GaussNewcommand{\VestaAltarRA}{\hbox{\vrule width0pt height6.4166667bp depth0pt\pdfliteral{q 0 g 0.0000000 4.4583333 m 0.0000000 2.8750000 l 0.1666667 2.8333333 l 0.1666667 2.5000000 l 0.0000000 2.4583333 l 0.0000000 1.7916667 l 0.1666667 1.7500000 l 0.1666667 1.4166667 l 0.0000000 1.3750000 l 0.0000000 0.5416667 l 0.1666667 0.5000000 l 0.1666667 0.3333333 l 0.2916667 0.3333333 l 0.3333333 0.1666667 l 3.2083333 0.1666667 l 3.2500000 0.0000000 l 3.5416667 0.0000000 l 3.5833333 0.1666667 l 4.2500000 0.1666667 l 4.2916667 0.3333333 l 4.7916667 0.3333333 l 4.8333333 0.1666667 l 5.5416667 0.1666667 l 5.5833333 0.3333333 l 5.8750000 0.3333333 l 5.8750000 0.5000000 l 6.0833333 0.5416667 l 6.0833333 2.8333333 l 5.8750000 2.8750000 l 5.8750000 3.1666667 l 6.0833333 3.2083333 l 6.0833333 4.0833333 l 5.9166667 4.0833333 l 5.8750000 4.2500000 l 5.7083333 4.2916667 l 5.7083333 4.4583333 l 5.0416667 4.4583333 l 5.0000000 4.6250000 l 4.6666667 4.6250000 l 4.6250000 4.4583333 l 4.2916667 4.4583333 l 4.2500000 4.6250000 l 4.0833333 4.6666667 l 4.0833333 5.7083333 l 3.9583333 5.7083333 l 3.9166667 5.8750000 l 3.7500000 5.8750000 l 3.7083333 6.0833333 l 3.0416667 6.0833333 l 3.0000000 6.2500000 l 2.8333333 6.2916667 l 2.8333333 6.4166667 l 2.5000000 6.4166667 l 2.4583333 6.2500000 l 1.9583333 6.2500000 l 1.9583333 6.1250000 l 1.7916667 6.0833333 l 1.7916667 4.8333333 l 1.6250000 4.7916667 l 1.5833333 4.6250000 l 0.1666667 4.6250000 l 0.1666667 4.5000000 l h 0.5000000 3.7083333 m 0.6666667 3.7500000 l 0.7083333 3.9583333 l 2.1250000 3.9583333 l 2.1666667 4.1250000 l 2.4583333 4.1250000 l 2.5000000 3.9583333 l 5.0000000 3.9583333 l 5.0416667 3.7500000 l 5.2083333 3.7083333 l 5.2083333 2.5000000 l 5.0416667 2.4583333 l 5.0416667 2.1666667 l 5.2083333 2.1250000 l 5.2083333 1.2500000 l 5.0416667 1.2083333 l 5.0000000 1.0416667 l 1.4166667 1.0416667 l 1.3750000 1.2083333 l 0.7083333 1.2083333 l 0.6666667 1.3750000 l 0.5000000 1.4166667 l 0.5000000 2.2916667 l 0.6666667 2.3333333 l 0.6666667 3.3750000 l 0.5000000 3.4166667 l h f* Q}\kern6.0833333bp}}
\GaussNewcommand{\VestaAltarDecl}{\hbox{\vrule width0pt height6.4583333bp depth0pt\pdfliteral{q 0 g 1.9583333 6.2916667 m 1.9583333 6.1250000 l 1.7916667 6.0833333 l 1.7500000 5.9166667 l 1.6250000 5.9166667 l 1.6250000 4.8750000 l 1.5833333 4.8333333 l 0.3333333 4.8333333 l 0.3333333 4.7083333 l 0.1666667 4.6666667 l 0.1666667 4.3333333 l 0.0000000 4.2916667 l 0.0000000 3.7916667 l 0.1666667 3.7500000 l 0.1666667 3.2500000 l 0.0000000 3.2083333 l 0.0000000 0.7500000 l 0.1666667 0.7083333 l 0.1666667 0.5416667 l 0.2916667 0.5416667 l 0.3333333 0.3750000 l 0.8333333 0.3750000 l 0.8750000 0.5416667 l 1.3750000 0.5416667 l 1.4166667 0.5000000 l 1.4166667 0.2083333 l 3.2083333 0.2083333 l 3.2500000 0.0000000 l 3.7500000 0.0000000 l 3.7916667 0.2083333 l 5.5416667 0.2083333 l 5.5416667 0.3333333 l 5.7083333 0.3750000 l 5.7500000 0.5416667 l 5.8750000 0.5416667 l 5.8750000 4.2916667 l 5.7500000 4.2916667 l 5.7083333 4.4583333 l 5.2083333 4.4583333 l 5.1666667 4.6666667 l 4.3333333 4.6666667 l 4.2916667 4.8333333 l 4.1250000 4.8333333 l 4.0833333 4.8750000 l 4.0833333 5.7500000 l 3.9583333 5.7500000 l 3.9166667 5.9166667 l 3.7500000 5.9583333 l 3.7500000 6.0833333 l 3.0416667 6.0833333 l 3.0000000 6.2916667 l 2.8750000 6.2916667 l 2.8333333 6.4583333 l 2.5000000 6.4583333 l 2.4583333 6.2916667 l h 0.5000000 3.7500000 m 0.6666667 3.7916667 l 0.7083333 3.9583333 l 0.8333333 3.9583333 l 0.8750000 4.1666667 l 1.3750000 4.1666667 l 1.4166667 3.9583333 l 2.8333333 3.9583333 l 2.8750000 3.7916667 l 3.2083333 3.7916667 l 3.2500000 3.9583333 l 4.6250000 3.9583333 l 4.6666667 3.7916667 l 4.8750000 3.7500000 l 4.8750000 3.2500000 l 5.0416667 3.2083333 l 5.0416667 2.5416667 l 5.2083333 2.5000000 l 5.2083333 1.4583333 l 5.0416667 1.4166667 l 5.0000000 1.2500000 l 4.8750000 1.2500000 l 4.8333333 1.0416667 l 3.7916667 1.0416667 l 3.7500000 1.2500000 l 1.4166667 1.2500000 l 1.3750000 1.4166667 l 0.7083333 1.4166667 l 0.6666667 1.5833333 l 0.5000000 1.6250000 l h f* Q}\kern5.8750000bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\SourceLeaf{288}%
\begin{center}
\textbf{GAUSS TO BODE.}

\hrulefill

Astronomisches Jahrbuch für 1810. Pp. 210–214. Berlin 1807.

\hrulefill
\end{center}

\begin{flushright}
Brunswick, 8 May 1807.
\end{flushright}

\par\indent I thank Your --- very much for kindly sending me the observations of Vesta. I would have sent you the results I had obtained 18 days ago, had I not had reason to distrust them at first and later to expect that I could soon improve them. As you will see below, that improvement is still impracticable.

\par\indent I observed Vesta on only two evenings. The planet’s high position soon made the observations difficult for me, and I could all the more readily give them up afterward because Messrs. \textsc{Olbers} and \textsc{Harding} kindly sent me their observations with each post. Here are my two observations.

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l|l}
& \multicolumn{2}{c}{Apparent} \\
& Right asc. \VestaAltarRA{} & Decl. \VestaAltarDecl{} \\
\hline
1807. April 6. $8^{\mathrm u}\,22^{\mathrm m}\,45^{\rlap{\raisebox{-.32ex}{\hspace{.10em}\rule{.12em}{.28pt}}}\mathrm s}$ M.\,T. & $182^{\circ}\;21^{\prime}\;54^{\prime\prime}6$ & $12^{\circ}\;28^{\prime}\;0^{\prime\prime}9$ \\
\phantom{1807. April} 8. $\;\;8\;\;\;\;28\;\;\;\;49$ & $181\;\;\;56\;\;\;51.0$ & $12\;\;\;35\;\;\;45.8$ \\
\end{tabular}\endgroup\end{center}

\par\indent On 20 April, when I had received Dr. \textsc{Olbers}’s observation of the 17th and thus had an interval of 19 days, I undertook the first determination of the orbit of this new planet. As early as the 21st I sent Dr. \textsc{Olbers} the elements I had found. But the interval was so short, the observations were of limited accuracy, since most had been made only with a ring micrometer, and in this case the small inclination of the orbit made an accurate determination harder. I still did not dare to put these results forward even as reliable approximations. I therefore reserved the option of improving them as soon as later observations made that possible. Yet the observations I received afterward continued to agree so closely with the elements that the difference could not yet be determined at all. Since this is in effect just as good as if the elements had also been based directly on the later observations, I now think they can indeed be accepted with confidence as a first approximation. Only at the end of April and the beginning of this month did the difference start to become noticeable. One can now see at least that the calculated right ascensions are a little too large and the declinations a little too small. But the differences are still too small, and their size is still indicated too inconsistently by the observations, for a second calculation of the orbit to be useful at this point. Once the error has become somewhat larger, this will be done. Here, then, are my \emph{Elements} I. \emph{of Vesta.} (They already appear above on \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=208}{p.~198} of this Yearbook, \textsc{Bode}.) [They are printed on \hyperlink{vesta1807-first-elements}{p. 286} of this volume.]
\par\Needspace{70pt}
\SourceLeaf{289}%
\par\medskip\noindent Comparison with all observations that have come to my attention so far.

\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.10}
\endgroup

\par\indent I am glad that you approve of the name and sign I chose for \emph{Vesta}. [The mean times are those of the places of observation.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to Bode on Vesta (23 August 1807)}{en-bode18070823}
\begingroup
\GaussNewcommand{\VestaBodyTwoNinety}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 2.000000 6.250000 m 2.000000 6.125000 l 1.833333 6.083333 l 1.833333 5.791667 l 2.000000 5.750000 l 2.000000 5.416667 l 1.833333 5.375000 l 1.833333 4.875000 l 1.791667 4.833333 l 1.625000 4.833333 l 1.583333 4.666667 l 0.375000 4.666667 l 0.375000 4.500000 l 0.208333 4.458333 l 0.166667 4.291667 l 0.000000 4.291667 l 0.000000 2.708333 l 0.208333 2.666667 l 0.208333 0.541667 l 0.375000 0.500000 l 0.375000 0.208333 l 0.541667 0.166667 l 0.541667 0.000000 l 1.041667 0.000000 l 1.083333 0.208333 l 4.125000 0.208333 l 4.166667 0.000000 l 4.666667 0.000000 l 4.666667 0.166667 l 4.833333 0.208333 l 4.875000 0.375000 l 5.208333 0.375000 l 5.250000 0.208333 l 5.416667 0.166667 l 5.416667 0.000000 l 5.750000 0.000000 l 5.750000 0.166667 l 5.916667 0.208333 l 5.958333 0.375000 l 6.291667 0.375000 l 6.291667 0.500000 l 6.458333 0.541667 l 6.458333 2.500000 l 6.291667 2.541667 l 6.291667 4.291667 l 6.125000 4.291667 l 6.083333 4.458333 l 5.250000 4.458333 l 5.208333 4.666667 l 4.500000 4.666667 l 4.458333 4.833333 l 4.291667 4.875000 l 4.291667 5.750000 l 4.166667 5.750000 l 4.125000 5.916667 l 3.958333 5.958333 l 3.958333 6.083333 l 3.458333 6.083333 l 3.416667 6.250000 l 3.083333 6.250000 l 3.041667 6.458333 l 2.541667 6.458333 l 2.500000 6.250000 l h 0.708333 3.583333 m 0.875000 3.625000 l 0.875000 3.750000 l 1.041667 3.791667 l 1.083333 3.958333 l 2.666667 3.958333 l 2.708333 4.166667 l 3.041667 4.166667 l 3.083333 3.958333 l 3.416667 3.958333 l 3.458333 4.166667 l 3.750000 4.166667 l 3.791667 3.958333 l 4.833333 3.958333 l 4.875000 3.791667 l 5.041667 3.750000 l 5.041667 3.416667 l 5.208333 3.416667 l 5.250000 3.250000 l 5.416667 3.208333 l 5.416667 2.333333 l 5.583333 2.291667 l 5.583333 1.291667 l 5.416667 1.250000 l 5.375000 1.041667 l 1.625000 1.041667 l 1.583333 1.250000 l 1.083333 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 2.500000 l 0.708333 2.541667 l h f* Q}\kern6.458333bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-289-lower}{}
\begin{flushright}
Brunswick, 23 August 1807.
\end{flushright}

\par\indent Please forgive me for sending you no further news of my later work on this subject since I sent you my first elements of Vesta.
\SourceLeaf{290}%
\par\indent A trip to Bremen this summer and an illness I suffered afterward set me back somewhat in my correspondence as well as in my work generally. I am now all the more eager to make up for the delay, so that you can still make whatever use you wish of the information I send you in your new Yearbook.

\par\indent From the \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0605.tif}{M.\,C.} you will already know my second set of elements for \VestaBodyTwoNinety{} and their agreement with a great many observations.

\par\indent To calculate the \emph{third} set of elements, I used the Paris and Milan meridian observations and the latest observations from Bremen and Lilienthal --- which extend to 11 July --- in addition to the earlier observations. Here is this third set of elements.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
\shortstack[l]{Epoch of longitude, 31 March 1807\\$0^{\text{u}}$ in Bremen} .\ .\ . & $192^{\circ}\,23^{\prime}\,30^{\prime\prime}1$ \\
Aphelion .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $69\;50\;31.9$ \\
Node .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $103\;18\;28.0$
\end{tabular}\endgroup\end{center}

\noindent Both for the above epoch and assumed to be fixed relative to the stars.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
Inclination of the orbit .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $7\;8\;10.7$ \\
Eccentricity .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0855050$ \\
Logarithm of the semiaxis .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.3720160$ \\
Mean daily tropical motion .\ .\ .\ .\ .\ . & $981^{\prime\prime}7087$
\end{tabular}\endgroup\end{center}

\par\indent I also enclose the ephemeris for next year, calculated from these elements.

[Right ascension and declination are given to minute precision for midnight at Seeberg at four-day intervals from 2 May 1808 to 18 March 1809.]

\clearpage
\endgroup
%
\pdfbookmark[1]{Further News on Vesta (June 1807)}{en-vesta1807june}
\begingroup
\expandafter\def\csname HistoricalNoteText27\endcsname{This work on determining planetary orbits will now appear shortly. Dr. \textsc{Gauss} writes to us that the \textsc{Perthes} bookshop in Hamburg has undertaken to publish it. The manuscript is quite finished. At the publisher’s request, however, Dr. \textsc{Gauss} is now publishing it in Latin so that the work can also be read by foreigners who do not know German. This will cause some further delay, but printing will be able to start in a couple of months.}
%
\GaussNewcommand{\VestaRATwoNinety}{\hbox{\vrule width0pt height6.291667bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 5.958333 l 1.625000 5.916667 l 1.625000 5.583333 l 1.791667 5.541667 l 1.791667 5.250000 l 1.625000 5.208333 l 1.625000 4.708333 l 1.458333 4.666667 l 1.416667 4.458333 l 0.208333 4.458333 l 0.166667 4.291667 l 0.000000 4.291667 l 0.000000 3.791667 l 0.166667 3.791667 l 0.208333 3.625000 l 1.750000 3.625000 l 1.791667 3.791667 l 4.125000 3.791667 l 4.166667 3.958333 l 4.666667 3.958333 l 4.708333 3.791667 l 5.000000 3.791667 l 5.041667 3.625000 l 5.250000 3.583333 l 5.250000 3.250000 l 5.416667 3.208333 l 5.416667 2.916667 l 5.250000 2.875000 l 5.250000 1.083333 l 5.041667 1.041667 l 5.000000 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 0.708333 1.041667 l 0.666667 1.250000 l 0.500000 1.291667 l 0.500000 2.500000 l 0.375000 2.500000 l 0.333333 2.666667 l 0.208333 2.666667 l 0.166667 2.500000 l 0.000000 2.500000 l 0.000000 0.375000 l 0.166667 0.375000 l 0.208333 0.208333 l 0.666667 0.208333 l 0.708333 0.000000 l 5.375000 0.000000 l 5.416667 0.208333 l 5.708333 0.208333 l 5.750000 0.375000 l 5.916667 0.375000 l 5.916667 0.500000 l 6.083333 0.541667 l 6.083333 2.666667 l 6.250000 2.708333 l 6.250000 3.208333 l 6.083333 3.250000 l 6.083333 3.916667 l 5.958333 3.916667 l 5.916667 4.125000 l 5.750000 4.125000 l 5.708333 4.291667 l 4.500000 4.291667 l 4.458333 4.458333 l 4.291667 4.500000 l 4.291667 4.666667 l 4.125000 4.708333 l 4.125000 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.583333 5.791667 l 3.583333 5.916667 l 3.250000 5.916667 l 3.208333 6.083333 l 2.875000 6.083333 l 2.833333 6.291667 l 2.541667 6.291667 l 2.500000 6.083333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinety}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 4.708333 l 1.583333 4.666667 l 1.541667 4.458333 l 1.041667 4.458333 l 1.000000 4.291667 l 0.333333 4.291667 l 0.333333 4.166667 l 0.166667 4.125000 l 0.166667 3.625000 l 0.000000 3.583333 l 0.000000 2.708333 l 0.166667 2.666667 l 0.166667 1.833333 l 0.000000 1.791667 l 0.000000 0.541667 l 0.125000 0.541667 l 0.166667 0.375000 l 0.333333 0.333333 l 0.333333 0.208333 l 1.208333 0.208333 l 1.250000 0.000000 l 1.916667 0.000000 l 1.958333 0.208333 l 2.625000 0.208333 l 2.666667 0.000000 l 3.166667 0.000000 l 3.208333 0.208333 l 3.708333 0.208333 l 3.750000 0.000000 l 4.458333 0.000000 l 4.500000 0.208333 l 5.708333 0.208333 l 5.750000 0.375000 l 6.041667 0.375000 l 6.083333 0.541667 l 6.250000 0.541667 l 6.250000 1.958333 l 6.041667 2.000000 l 6.041667 2.333333 l 6.250000 2.375000 l 6.250000 3.583333 l 6.041667 3.625000 l 6.041667 3.916667 l 6.250000 3.958333 l 6.250000 4.291667 l 6.083333 4.291667 l 6.041667 4.458333 l 5.041667 4.458333 l 5.000000 4.666667 l 4.500000 4.666667 l 4.458333 4.833333 l 4.250000 4.875000 l 4.250000 5.541667 l 4.083333 5.583333 l 4.083333 5.750000 l 3.958333 5.750000 l 3.916667 5.916667 l 3.416667 5.916667 l 3.375000 6.083333 l 3.166667 6.125000 l 3.166667 6.291667 l 2.875000 6.291667 l 2.833333 6.458333 l 2.500000 6.458333 l 2.458333 6.291667 l 2.125000 6.291667 l 2.083333 6.083333 l h 0.666667 3.583333 m 0.833333 3.625000 l 0.875000 3.791667 l 2.083333 3.791667 l 2.125000 3.958333 l 3.541667 3.958333 l 3.583333 3.791667 l 4.250000 3.791667 l 4.291667 3.958333 l 4.625000 3.958333 l 4.666667 3.791667 l 5.166667 3.791667 l 5.208333 3.625000 l 5.375000 3.583333 l 5.375000 1.291667 l 5.208333 1.250000 l 5.166667 1.041667 l 2.125000 1.041667 l 2.083333 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 0.875000 1.041667 l 0.833333 1.250000 l 0.666667 1.291667 l 0.666667 1.583333 l 0.458333 1.625000 l 0.458333 2.666667 l 0.666667 2.708333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaRATwoNinetyOne}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 0.000000 4.250000 m 0.000000 4.125000 l 0.166667 4.083333 l 0.166667 3.791667 l 0.000000 3.750000 l 0.000000 3.041667 l 0.166667 3.000000 l 0.166667 2.875000 l 0.000000 2.833333 l 0.000000 0.166667 l 0.125000 0.166667 l 0.166667 0.000000 l 0.291667 0.000000 l 0.333333 0.166667 l 1.000000 0.166667 l 1.041667 0.333333 l 1.208333 0.333333 l 1.250000 0.166667 l 2.083333 0.166667 l 2.125000 0.000000 l 2.458333 0.000000 l 2.500000 0.166667 l 3.708333 0.166667 l 3.750000 0.000000 l 3.916667 0.000000 l 3.958333 0.166667 l 4.458333 0.166667 l 4.500000 0.333333 l 5.333333 0.333333 l 5.375000 0.166667 l 5.708333 0.166667 l 5.750000 0.333333 l 6.041667 0.333333 l 6.041667 3.000000 l 6.250000 3.041667 l 6.250000 3.375000 l 6.041667 3.416667 l 6.041667 4.250000 l 5.875000 4.291667 l 5.875000 4.458333 l 3.958333 4.458333 l 3.916667 4.625000 l 4.083333 4.666667 l 4.125000 4.833333 l 4.250000 4.833333 l 4.250000 5.541667 l 4.125000 5.541667 l 4.083333 5.708333 l 3.916667 5.750000 l 3.916667 5.875000 l 3.208333 5.875000 l 3.166667 6.083333 l 3.041667 6.083333 l 3.000000 6.250000 l 2.500000 6.250000 l 2.458333 6.083333 l 1.791667 6.083333 l 1.791667 5.916667 l 1.958333 5.875000 l 1.958333 5.208333 l 1.791667 5.166667 l 1.791667 4.833333 l 1.916667 4.833333 l 1.958333 4.666667 l 2.125000 4.625000 l 2.125000 4.500000 l 2.083333 4.458333 l 0.166667 4.458333 l 0.166667 4.291667 l h 0.458333 3.750000 m 0.666667 3.791667 l 0.708333 3.958333 l 2.625000 3.958333 l 2.666667 4.125000 l 2.833333 4.125000 l 2.875000 3.958333 l 3.000000 3.958333 l 3.041667 4.125000 l 3.375000 4.125000 l 3.416667 3.958333 l 3.708333 3.958333 l 3.750000 4.125000 l 3.916667 4.125000 l 3.958333 3.958333 l 4.083333 3.958333 l 4.125000 4.125000 l 4.250000 4.125000 l 4.291667 3.958333 l 4.625000 3.958333 l 4.666667 4.125000 l 5.000000 4.125000 l 5.041667 3.958333 l 5.333333 3.958333 l 5.375000 3.916667 l 5.375000 3.583333 l 5.208333 3.541667 l 5.208333 3.416667 l 5.375000 3.375000 l 5.375000 1.083333 l 5.333333 1.041667 l 4.500000 1.041667 l 4.458333 0.833333 l 2.500000 0.833333 l 2.458333 1.041667 l 2.333333 1.041667 l 2.291667 0.833333 l 1.250000 0.833333 l 1.208333 1.041667 l 0.500000 1.041667 l 0.458333 1.083333 l 0.458333 1.750000 l 0.291667 1.791667 l 0.291667 2.125000 l 0.458333 2.166667 l 0.458333 2.291667 l 0.291667 2.333333 l 0.291667 2.666667 l 0.458333 2.708333 l 0.458333 3.375000 l 0.666667 3.416667 l 0.666667 3.541667 l 0.500000 3.541667 l h 2.833333 5.750000 m 2.875000 5.708333 l 2.875000 5.208333 l 2.666667 5.166667 l 2.666667 4.833333 l 2.500000 4.791667 l 2.458333 4.833333 l 2.458333 5.708333 l 2.500000 5.750000 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinetyOne}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 5.750000 l 1.958333 5.750000 l 2.000000 5.583333 l 2.166667 5.541667 l 2.166667 5.416667 l 2.000000 5.375000 l 2.000000 5.041667 l 1.791667 5.000000 l 1.791667 4.708333 l 2.000000 4.666667 l 2.000000 4.333333 l 1.958333 4.291667 l 0.375000 4.291667 l 0.333333 4.125000 l 0.166667 4.125000 l 0.166667 3.416667 l 0.000000 3.375000 l 0.000000 3.250000 l 0.166667 3.208333 l 0.166667 2.333333 l 0.000000 2.291667 l 0.000000 1.791667 l 0.166667 1.750000 l 0.166667 1.625000 l 0.000000 1.583333 l 0.000000 1.250000 l 0.125000 1.250000 l 0.166667 1.083333 l 0.000000 1.041667 l 0.000000 0.375000 l 0.125000 0.375000 l 0.166667 0.208333 l 0.333333 0.208333 l 0.375000 0.000000 l 0.875000 0.000000 l 0.916667 0.208333 l 1.958333 0.208333 l 2.000000 0.000000 l 2.125000 0.000000 l 2.166667 0.208333 l 2.500000 0.208333 l 2.541667 0.000000 l 2.666667 0.000000 l 2.708333 0.208333 l 3.750000 0.208333 l 3.791667 0.000000 l 4.083333 0.000000 l 4.125000 0.208333 l 4.291667 0.208333 l 4.333333 0.000000 l 4.625000 0.000000 l 4.666667 0.208333 l 6.083333 0.208333 l 6.083333 2.833333 l 6.250000 2.875000 l 6.250000 3.041667 l 6.083333 3.083333 l 6.083333 4.291667 l 5.041667 4.291667 l 5.041667 3.958333 l 5.166667 3.958333 l 5.208333 3.791667 l 5.416667 3.750000 l 5.416667 3.083333 l 5.583333 3.041667 l 5.583333 2.541667 l 5.416667 2.500000 l 5.416667 1.458333 l 5.583333 1.416667 l 5.583333 1.250000 l 5.416667 1.208333 l 5.416667 0.916667 l 5.375000 0.875000 l 4.125000 0.875000 l 4.083333 0.666667 l 3.791667 0.666667 l 3.750000 0.875000 l 3.625000 0.875000 l 3.625000 0.708333 l 3.416667 0.666667 l 3.375000 0.875000 l 0.708333 0.875000 l 0.666667 1.041667 l 0.500000 1.083333 l 0.500000 2.125000 l 0.333333 2.166667 l 0.333333 2.291667 l 0.500000 2.333333 l 0.500000 2.500000 l 0.375000 2.500000 l 0.333333 2.666667 l 0.500000 2.708333 l 0.500000 3.750000 l 0.541667 3.791667 l 0.875000 3.791667 l 0.916667 3.958333 l 2.291667 3.958333 l 2.333333 3.791667 l 2.833333 3.791667 l 2.875000 3.958333 l 4.083333 3.958333 l 4.125000 3.791667 l 4.291667 3.791667 l 4.333333 3.958333 l 4.833333 3.958333 l 4.833333 4.291667 l 4.125000 4.291667 l 4.083333 4.333333 l 4.083333 4.833333 l 4.291667 4.875000 l 4.291667 5.375000 l 4.125000 5.375000 l 4.083333 5.541667 l 3.916667 5.583333 l 3.916667 5.708333 l 3.250000 5.708333 l 3.208333 5.916667 l 3.083333 5.916667 l 3.041667 6.083333 l 2.875000 6.083333 l 2.833333 6.250000 l 2.541667 6.250000 l 2.541667 5.958333 l 2.666667 5.958333 l 2.708333 5.750000 l 2.875000 5.708333 l 2.875000 5.208333 l 2.708333 5.166667 l 2.666667 5.208333 l 2.666667 5.541667 l 2.541667 5.541667 l 2.500000 5.708333 l 2.333333 5.708333 l 2.291667 5.916667 l 2.166667 5.916667 l 2.125000 6.083333 l h 3.750000 5.208333 m 3.791667 5.166667 l 3.791667 4.875000 l 3.625000 4.833333 l 3.583333 4.666667 l 3.416667 4.666667 l 3.375000 4.458333 l 3.083333 4.458333 l 3.041667 4.666667 l 3.208333 4.708333 l 3.208333 5.000000 l 3.250000 5.041667 l 3.583333 5.041667 l 3.583333 5.166667 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaRATwoNinetyTwo}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 1.583333 6.083333 m 1.583333 5.750000 l 1.791667 5.708333 l 1.791667 4.500000 l 1.750000 4.458333 l 0.708333 4.458333 l 0.666667 4.291667 l 0.166667 4.291667 l 0.166667 4.125000 l 0.000000 4.083333 l 0.000000 3.250000 l 0.166667 3.208333 l 0.166667 1.250000 l 0.000000 1.208333 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.333333 0.125000 l 0.333333 0.000000 l 1.041667 0.000000 l 1.083333 0.166667 l 1.541667 0.166667 l 1.583333 0.000000 l 5.875000 0.000000 l 5.875000 0.125000 l 6.041667 0.166667 l 6.083333 0.333333 l 6.250000 0.333333 l 6.250000 1.375000 l 6.041667 1.416667 l 6.041667 1.750000 l 6.250000 1.791667 l 6.250000 2.291667 l 6.041667 2.333333 l 6.041667 3.000000 l 6.250000 3.041667 l 6.250000 4.083333 l 6.083333 4.083333 l 6.041667 4.291667 l 5.916667 4.291667 l 5.875000 4.458333 l 5.375000 4.458333 l 5.333333 4.291667 l 4.500000 4.291667 l 4.458333 4.458333 l 4.250000 4.500000 l 4.250000 5.333333 l 4.083333 5.375000 l 4.083333 5.708333 l 3.958333 5.708333 l 3.916667 5.875000 l 3.208333 5.875000 l 3.166667 6.083333 l 3.041667 6.083333 l 3.000000 6.250000 l 2.666667 6.250000 l 2.625000 6.083333 l h 5.208333 3.541667 m 5.208333 3.250000 l 5.375000 3.208333 l 5.375000 2.333333 l 5.208333 2.291667 l 5.208333 1.791667 l 5.375000 1.750000 l 5.375000 1.083333 l 5.208333 1.041667 l 5.166667 0.833333 l 1.083333 0.833333 l 1.041667 1.041667 l 0.875000 1.041667 l 0.833333 1.208333 l 0.666667 1.250000 l 0.666667 3.541667 l 0.833333 3.583333 l 0.875000 3.791667 l 3.708333 3.791667 l 3.750000 3.958333 l 4.625000 3.958333 l 4.666667 3.791667 l 5.000000 3.791667 l 5.041667 3.583333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinetyTwo}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 2.166667 6.083333 m 2.166667 5.958333 l 2.000000 5.916667 l 2.000000 5.250000 l 1.833333 5.208333 l 1.833333 4.875000 l 2.000000 4.833333 l 2.000000 4.708333 l 1.833333 4.666667 l 1.833333 4.500000 l 1.791667 4.458333 l 0.750000 4.458333 l 0.708333 4.291667 l 0.375000 4.291667 l 0.375000 4.166667 l 0.208333 4.125000 l 0.208333 3.083333 l 0.000000 3.041667 l 0.000000 2.000000 l 0.166667 2.000000 l 0.208333 1.791667 l 0.500000 1.791667 l 0.500000 2.833333 l 0.708333 2.875000 l 0.708333 3.750000 l 0.875000 3.791667 l 0.916667 3.958333 l 1.791667 3.958333 l 1.833333 3.791667 l 2.125000 3.791667 l 2.166667 3.958333 l 4.833333 3.958333 l 4.875000 3.791667 l 5.208333 3.791667 l 5.250000 3.625000 l 5.416667 3.583333 l 5.416667 1.625000 l 5.583333 1.583333 l 5.583333 1.250000 l 5.416667 1.208333 l 5.375000 1.041667 l 4.500000 1.041667 l 4.458333 0.875000 l 1.625000 0.875000 l 1.583333 1.041667 l 0.541667 1.041667 l 0.500000 1.208333 l 0.208333 1.208333 l 0.208333 0.916667 l 0.000000 0.875000 l 0.000000 0.375000 l 0.166667 0.375000 l 0.208333 0.208333 l 0.375000 0.166667 l 0.375000 0.000000 l 0.708333 0.000000 l 0.750000 0.208333 l 1.250000 0.208333 l 1.291667 0.000000 l 1.583333 0.000000 l 1.625000 0.208333 l 2.500000 0.208333 l 2.541667 0.000000 l 3.916667 0.000000 l 3.958333 0.208333 l 4.833333 0.208333 l 4.875000 0.000000 l 5.208333 0.000000 l 5.250000 0.208333 l 5.541667 0.208333 l 5.583333 0.000000 l 5.916667 0.000000 l 5.916667 0.166667 l 6.083333 0.208333 l 6.125000 0.375000 l 6.291667 0.375000 l 6.291667 0.708333 l 6.458333 0.750000 l 6.458333 1.041667 l 6.291667 1.083333 l 6.291667 1.416667 l 6.458333 1.458333 l 6.458333 2.666667 l 6.291667 2.708333 l 6.291667 3.375000 l 6.458333 3.416667 l 6.500000 3.625000 l 6.625000 3.625000 l 6.625000 3.916667 l 6.500000 3.916667 l 6.458333 4.125000 l 6.333333 4.125000 l 6.291667 4.291667 l 6.125000 4.291667 l 6.083333 4.458333 l 4.500000 4.458333 l 4.458333 4.666667 l 4.291667 4.708333 l 4.291667 4.833333 l 4.458333 4.875000 l 4.458333 5.541667 l 4.291667 5.583333 l 4.291667 5.750000 l 4.166667 5.750000 l 4.125000 5.916667 l 3.625000 5.916667 l 3.583333 6.083333 l 3.250000 6.083333 l 3.208333 6.250000 l 2.708333 6.250000 l 2.666667 6.083333 l h f* Q}\kern6.625000bp}}
%
\clearpage\fancyhead[L]{\small VESTA.}
\begin{center}
VESTA.
\end{center}

\begin{center}
\rule{0.6\linewidth}{0.4pt}\\
Monatliche Correspondenz. Vol. XV. Pp. 590–600. June 1807.\\
\rule{0.6\linewidth}{0.4pt}
\end{center}

--- --- ---

\par\indent Dr. \textsc{Gauss} in Brunswick made the following two observations, based on numerous comparisons with \textsc{Piazzi}’s star, R.A. $180^{\circ}\,51^{\prime}\,27^{\prime\prime}5$, northern declination $12^{\circ}\,35^{\prime}\,14^{\prime\prime}0$.

\begin{center}\begingroup
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|c|c|c}
1807. & \shortstack{Mean time in\\Brunswick} & \shortstack{Apparent right\\ascension \VestaRATwoNinety{}} & \shortstack{Apparent northern\\declination \VestaDecTwoNinety{}} \\ \hline
April 6 & $8^{\text{u}}\,22^{\text{m}}\,45^{\text{s}}$ & $182^{\circ}\,21^{\prime}\,54^{\prime\prime}6$ & $12^{\circ}\,28^{\prime}\,0^{\prime\prime}9$ \\
8 & $8\ \ 28\ \ 49$ & $181\ \ 56\ \ 51.0$ & $12\ \ 35\ \ 45.8$
\end{tabular}\endgroup\end{center}

\par\indent One would have expected the admirable Dr. \textsc{Gauss}, who has earned such unrivaled distinction for his work on all the newly discovered small planets, to retain that distinction with \emph{Vesta}. This time, however, the great geometer has surpassed himself. “I have often admired our excellent \textsc{Gauss},” (Dr. \textsc{Olbers} writes to us on 20 April) “but this time he has astonished me. He received my observation of \emph{Vesta} from 17 April at $9\tfrac{1}{2}$ in the evening on 20 April, and by 5 in the afternoon on 21 April he could already send me the calculated elliptic elements and the comparison with all the observations. For all this-
\SourceLeaf{291}%
he needed only ten hours. This is also proof of the great flexibility of his new and greatly improved method\HistoricalNote{27} of determining planetary orbits.”

\par\indent Dr. \textsc{Gauss} himself writes to us about this. “I undertook the first determination of the orbit on 20 April, when I had received Dr. \textsc{Olbers}’s observation of 17 April, which brought the interval to 19 days. I sent the results to Dr. \textsc{Olbers} on 21 April. But the interval was still so short, almost all the observations had been made with only the ring micrometer, and the small inclination of this planet’s orbit also makes the results relatively less reliable. I did not yet dare to present them as a genuine approximation to the truth, so I held them back with the intention of improving them once more using later observations. Only yesterday (27 April) did more recent observations reach me, and I thought I would use them at once for a new calculation. To my great pleasure, however, I find that my first results still agree with them so closely that I really would not know what to change with any confidence yet. So I am postponing the new calculation until the error has grown to a distinctly noticeable size. I will wait no longer to send you the I. elements of \emph{Vesta}.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\endgroup\end{center}

\noindent All three are measured from the mean equinox, and the last two are treated as fixed in tropical coordinates.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
%
\endgroup\end{center}

\par\indent “Here is the comparison with all the observations that have become known.

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup\end{center}

\par\indent This agreement is as good as could be expected with these observations. As the interval now amounts to 27 days, Dr. \textsc{Gauss} thinks that these elements give at least some idea of the principal dimensions of the orbit. \emph{Vesta} would therefore complete its orbit much faster than the other small planets. Its orbital inclination would be the smallest of all and its eccentricity moderate. The latter circumstance and the planet’s great brightness give Dr. \textsc{Gauss} very strong hopes that we will find earlier observations of this new planet, perhaps even in \textsc{Flamsteed}. As soon as the elements are known with a little more certainty, Dr. \textsc{Gauss} will look into this.

\par\indent On 18 May this incomparable astronomer writes to us. “The first elements of \emph{Vesta} that I sent you some time ago, based on 19 days of observations, continued to agree very well with the observations until toward the end of April. In May, however, the difference began to become somewhat noticeable, and on 6 May it had grown to $+33^{\prime\prime}$ in right ascension and $-41^{\prime\prime}$ in declination. An improvement of the elements was hardly necessary yet. What chiefly prompted me was that I had begun to suspect certain stars in older catalogues and was impatient to get an idea of how large a change the elements might still require. On 9 May, after receiving Dr. \textsc{Olbers}’s observation of the $6^{\text{th}}$, I undertook a second calculation of the orbit, and I have the honor of reporting its results here.

\Needspace{16\baselineskip}
\begin{center}
II. \emph{Elements of Vesta}
\end{center}

\begin{center}
Based on 38 days of observations.
\end{center}

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
\shortstack[l]{Epoch of longitude, 29 March 1807 $12^{\text{u}}$\\M.\,T. in Bremen} .\ .\ .\ .\ .\ . & $192^{\circ}\,9^{\prime}\,53^{\prime\prime}9$ \\
Aphelion .\ .\ .\ .\ .\ .\ .\ .\ . & $69\;57\;52$ \\
Ascending node .\ .\ .\ .\ .\ . & $103\;18\;34$ \\
Mean daily tropical motion  & $980^{\prime\prime}707$ \\
Eccentricity .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0872230$ \\
Logarithm of the mean distance . & $0.3723521$ \\
Inclination of the orbit .\ .\ .\ .\ .\ .\ . & $7^{\circ}\,8^{\prime}\,6^{\prime\prime}8$
\end{tabular}\endgroup\end{center}

\par\indent “These elements still agree beautifully with the observations through the $11^{\text{th}}$, as far as the observations I have received extend. I have compared 68 observations in all so far. The agreement is so close throughout that nowhere can a definite difference be stated between the calculated position and the true position.”

\par\indent “I still have great hopes that we will find observations of \emph{Vesta} in the \emph{Historia coelestis}. For the missing stars that I marked as suspicious right at the start, however, that hope has mostly vanished. I would still reserve judgment only on 91 \emph{Virginis} as given by
\SourceLeaf{293}%
\textsc{Flamsteed}. The longitude would agree very well with the position of \emph{Vesta} if the mean daily motion were only about $6^{\prime\prime}$ greater than according to the II. elements, but the latitude \emph{seems} a little too large. We will soon be able to judge the matter more definitely.”

--- --- ---
\hfill [\textsc{von Zach}.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Further News on Vesta (July 1807)}{en-vesta1807july}
\begingroup
\clearpage
\fancyhead[L]{\small VESTA.}
\hypertarget{native-293-lower}{}
\begin{center}
VESTA.
\end{center}

\begin{center}
\rule{0.6\linewidth}{0.4pt}\\
Monatliche Correspondenz. Vol. XVI. Pp. 83–92. July 1807.\\
\rule{0.6\linewidth}{0.4pt}
\end{center}

\par\indent Barely three months have passed since the initial discovery of a new planet, \emph{Vesta}, the third such discovery by a German. Yet this small celestial body has already been found and observed at most observatories at home and abroad. These observations have given the geometer the data he needs to investigate the orbit of the new wandering star and narrow its bounds. The rapid accumulation of these difficult observations and the systematic way this new planet was discovered, without relying on chance, mark a remarkable and brilliant new era in the practice of observational astronomy. For his part, a mathematician familiar with earlier efforts to find methods of determining planetary orbits and with the long, tiring calculations required by all the direct and indirect procedures put forward up to then must be delighted and astonished to see how closely the first elements of this planet could be approximated after only ten hours’ work. Soon afterward the second elements were obtained from a short heliocentric arc of less than $11^{\circ}$ with such certainty and precision that the positions of \emph{Vesta} calculated from these II. elements agree with 84 observed positions with a closeness that even older planetary tables scarcely achieve every time.

\par\indent My second elements of \emph{Vesta}, which I sent you some time ago, have held up so well, the geometer writes to us on 7 June (for him the determination of planetary orbits seems to be child’s play), that I have had no reason to improve them so far. The observations since the middle of May do show that the elements give slightly too large right ascensions, but the difference has remained within very narrow limits. The declinations still agree excellently. By the time \emph{Vesta} is no longer visible this year, the elements may well differ from the observations by about $1^{\prime}$. I therefore consider it unnecessary to determine the orbit again before then. This time I am sending you only the careful comparison of all the observations that have come to my attention with the second elements. Up to about 6 May, most of the differences can safely be put down to the respective observations. Most of these observations (34) were made in \emph{Bremen}, 15 in \emph{Göttingen}, 12 in \emph{Lilienthal}, 10 in \emph{Berlin}, 5 in \emph{Greenwich}, 3 in \emph{Paris}, 3 in \emph{Prague}, and 2 in \emph{Brunswick}, 84 in all.
\clearpage
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.10}

\endgroup
\smallskip
\par\indent “\textsc{Harding}’s declination of 6 April and \textsc{Olbers}’s declinations of 1 and 19 May seem to be erroneous. For several observations by \textsc{Olbers}, \textsc{Harding}, and \textsc{Bessel}, the comparison was made using some later corrections, so any figures I may have sent you earlier will differ somewhat.” — [\textsc{Groombridge} and \textsc{Maskeline} made meridian observations.]

\smallskip
\noindent---\ ---\ ---

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}
\clearpage
\endgroup
%
\pdfbookmark[1]{Further News on Vesta (September 1807)}{en-vesta1807september}
\begingroup
\GaussNewcommand{\VestaRATwoNinetySix}{\hbox{\vrule width0pt height5.708333bp depth0pt\pdfliteral{q 0 g 0.000000 4.083333 m 0.000000 3.416667 l 0.166667 3.375000 l 0.166667 3.208333 l 0.333333 3.208333 l 0.333333 3.375000 l 0.500000 3.416667 l 0.500000 3.541667 l 0.666667 3.583333 l 0.708333 3.750000 l 1.208333 3.750000 l 1.250000 3.958333 l 5.166667 3.958333 l 5.208333 3.750000 l 5.416667 3.708333 l 5.416667 3.041667 l 5.583333 3.000000 l 5.583333 2.666667 l 5.416667 2.625000 l 5.416667 0.875000 l 5.208333 0.833333 l 5.166667 0.666667 l 1.625000 0.666667 l 1.583333 0.833333 l 0.541667 0.833333 l 0.500000 1.000000 l 0.166667 1.000000 l 0.166667 0.875000 l 0.000000 0.833333 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.333333 0.166667 l 0.375000 0.000000 l 0.875000 0.000000 l 0.916667 0.166667 l 5.916667 0.166667 l 5.916667 0.291667 l 6.083333 0.333333 l 6.083333 1.541667 l 5.916667 1.583333 l 5.916667 2.458333 l 6.083333 2.500000 l 6.083333 2.833333 l 5.916667 2.875000 l 5.916667 4.083333 l 5.750000 4.083333 l 5.708333 4.250000 l 4.333333 4.250000 l 4.291667 4.458333 l 4.083333 4.500000 l 4.083333 5.333333 l 3.958333 5.333333 l 3.916667 5.500000 l 3.750000 5.541667 l 3.750000 5.708333 l 2.708333 5.708333 l 2.666667 5.500000 l 2.000000 5.500000 l 2.000000 5.208333 l 1.791667 5.166667 l 1.791667 4.500000 l 1.625000 4.458333 l 1.583333 4.250000 l 0.166667 4.250000 l 0.166667 4.125000 l h f* Q}\kern6.083333bp}}
\GaussNewcommand{\VestaDecTwoNinetySix}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 5.875000 4.083333 m 5.750000 4.083333 l 5.708333 4.250000 l 5.541667 4.291667 l 5.541667 4.458333 l 5.375000 4.458333 l 5.375000 4.291667 l 5.208333 4.250000 l 5.208333 3.958333 l 5.375000 3.916667 l 5.375000 1.041667 l 5.208333 1.000000 l 5.166667 0.833333 l 3.208333 0.833333 l 3.166667 1.000000 l 3.041667 1.000000 l 3.000000 0.833333 l 0.708333 0.833333 l 0.666667 1.000000 l 0.500000 1.041667 l 0.500000 2.291667 l 0.291667 2.333333 l 0.291667 2.625000 l 0.500000 2.666667 l 0.500000 3.541667 l 0.666667 3.583333 l 0.708333 3.750000 l 1.916667 3.750000 l 1.958333 3.958333 l 2.666667 3.958333 l 2.708333 3.750000 l 3.000000 3.750000 l 3.000000 4.083333 l 3.041667 4.125000 l 3.916667 4.125000 l 3.916667 4.250000 l 4.083333 4.291667 l 4.083333 5.500000 l 3.916667 5.541667 l 3.916667 5.708333 l 3.583333 5.708333 l 3.541667 5.875000 l 3.208333 5.875000 l 3.166667 6.041667 l 3.000000 6.083333 l 3.000000 6.250000 l 2.875000 6.250000 l 2.833333 6.041667 l 2.500000 6.041667 l 2.458333 5.875000 l 1.958333 5.875000 l 1.958333 5.208333 l 1.791667 5.166667 l 1.791667 4.500000 l 1.625000 4.458333 l 1.625000 4.291667 l 1.583333 4.250000 l 0.333333 4.250000 l 0.333333 4.125000 l 0.166667 4.083333 l 0.125000 3.916667 l 0.000000 3.916667 l 0.000000 3.041667 l 0.166667 3.000000 l 0.166667 2.666667 l 0.000000 2.625000 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.666667 0.166667 l 0.708333 0.000000 l 1.041667 0.000000 l 1.083333 0.166667 l 1.375000 0.166667 l 1.416667 0.000000 l 3.000000 0.000000 l 3.041667 0.166667 l 3.708333 0.166667 l 3.750000 0.333333 l 4.625000 0.333333 l 4.666667 0.166667 l 5.333333 0.166667 l 5.375000 0.333333 l 5.708333 0.333333 l 5.708333 0.458333 l 5.875000 0.500000 l h f* Q}\kern5.875000bp}}
\GaussNewcommand{\ObservedTimeStroke}{\hbox{\vrule width0pt height1.208333bp depth0pt\pdfliteral{q 0 g 0.000000 1.041667 m 0.000000 0.708333 l 0.166667 0.708333 l 0.208333 0.541667 l 0.375000 0.500000 l 0.375000 0.333333 l 0.541667 0.291667 l 0.541667 0.166667 l 0.875000 0.166667 l 0.916667 0.000000 l 1.416667 0.000000 l 1.416667 0.125000 l 1.583333 0.166667 l 1.583333 0.500000 l 1.458333 0.500000 l 1.416667 0.666667 l 1.250000 0.666667 l 1.208333 0.833333 l 0.750000 0.833333 l 0.708333 1.041667 l 0.541667 1.041667 l 0.500000 1.208333 l 0.208333 1.208333 l 0.166667 1.041667 l h f* Q}\kern1.583333bp}}
%
\clearpage
\fancyhead[L]{\small VESTA.}
\hypertarget{native-295-lower}{}
\centerline{VESTA.}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Monatliche Correspondenz. Vol. XVI. Pp. 285–291. September 1807.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}

\smallskip
\noindent---\ ---\ ---

\smallskip
\par\indent “I ended my observations on 8 July, Dr. \textsc{Olbers} writes to us, because the planet’s low altitude, moonlight, and twilight made them too difficult. The last six observations were made in the presence of our excellent friend \textsc{Gauss}, whose visit gave me pleasure. This excellent astronomer will soon give us the III. elements of \emph{Vesta}. The second elements, meanwhile, will need only slight corrections, since they still represent the latest observations so accurately, giving the right ascension only about $1^{\prime}$ too large and the declination less than $30^{\prime\prime}$ too small. From the II. elements I have found that on 25 March 1796 \emph{Vesta} was in the zone observed at that time according to the \emph{Hist. Cél.} But a small and quite possible
\SourceLeaf{296}error in the semimajor axis, and therefore in \emph{Vesta}’s mean motion, could still change its declination for that day considerably. I do not know whether a star observed in that zone is now missing, because the part in which \emph{Vesta} could have been is now hidden in the Sun’s glare.”

\par\indent We received these \emph{third elements} a few days ago and give them below. In addition to all the observations already published in this journal, Dr. \textsc{Gauss} used a series of Paris observations from 13 April to 22 May that Mr. \textsc{Bouvard} had sent him.

\smallskip

\begin{center}
\end{center}
\par\indent The difference between these elements and the second is slight, yet the resulting geocentric position of \emph{Vesta} at the next opposition, in September 1808, will be $22^{\prime}$ greater. Dr. \textsc{Gauss} was also kind enough to send us that series of Paris observations, along with the differences between the observed positions and those calculated from the II. elements.

\smallskip
\clearpage\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{center}%
\end{center}\endgroup

\par\indent The times here are reckoned from midnight, and the declination on 21 April is evidently one arcminute too small. But who could fail to marvel at this excellent agreement of the II. elements with the sky?

\par\indent “I enclose the ephemeris for the path of \emph{Vesta} next year, Dr. \textsc{Gauss} goes on to write to us. Much of \emph{Vesta}’s path on this occasion falls on \textsc{Harding}’s chart for the motion of \emph{Ceres} in 1804, which accompanies the M. Corr. Professor \textsc{Harding} will soon give the sheet of his atlas that covers the rest to the copper engraver. This useful undertaking cannot be recommended and supported enough. I have already seen the first, very neatly engraved sheet in \emph{Bremen}.”

\SourceLeaf{297}\par\indent Unfortunately, according to the accompanying ephemeris, \emph{Vesta} will only be visible again in May or June of the following year. [Path of Vesta from 2 May 1808 to 18 March 1809 at four-day intervals according to the III. elements. R.A. and declination to the arcminute, logarithm of the distance to four decimal places.]

\par\indent Now that the elements of \emph{Vesta}’s orbit are already fairly close, it will be interesting to try to find it in older star catalogues. Our effort to find an observation of \emph{Vesta} among \textsc{Mayer}’s observations has so far been unsuccessful.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\clearpage
\endgroup
%
\pdfbookmark[1]{Further News on the Comet of 1807 (December 1807)}{en-comet1807december}
\begingroup
\Needspace{24\baselineskip}\fancyhead[L]{\small COMET OF 1807.}
\centerline{COMET OF 1807.}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Monatliche Correspondenz. Vol. XVI. Pp. 562–567. December 1807.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}
\par\indent ---\ ---\ --- Dr. \textsc{Gauss}, who pays attention to the orbit of every stranger that appears in the sky, wrote to us on 16 November. “From the Bremen and Lilienthal observations through 5 November, I derived the following parabolic elements of the comet

\smallskip

\begin{center}\begin{tabular}{lr}
Passage through perihelion, 18 Sept. .\ .\ .\ .\ . & $19^{\text{u}}\;6^{\text{m}}$ in Paris \\
Longitude of perihelion .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $271^{\circ}\;0^{\prime}\;13^{\prime\prime}3$ \\
$\AscendingNode$ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $266\;38\;31.2$ \\
\multicolumn{2}{l}{both reckoned from the apparent equinox} \\
Log. of the least distance .\ .\ .\ .\ .\ . & $9.8114927$ \\
{}[Inclination of the orbit .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $63^{\circ}\;12^{\prime}\;35^{\prime\prime}6$] \\
\multicolumn{2}{l}{Prograde motion}
\end{tabular}\end{center}

\par\indent These elements differ very little from those I had previously calculated from a few Berlin observations. They likewise differ only slightly from those Mr. \textsc{Bessel} derived from a shorter series of observations. I will write to you more about this from Göttingen.”

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\clearpage
\endgroup
%
\pdfbookmark[1]{Juno. Elements VII (23 January 1808)}{en-juno1808elementsVII}
\begingroup
\Needspace{15\baselineskip}\fancyhead[L]{\small JUNO. ELEMENTS VII.}
\centerline{JUNO. ELEMENTS VII.}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Göttingische gelehrte Anzeigen. Issue 14. Pp. 129, 130. 23 January 1808.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}

\par\indent The only observations of \emph{Juno} from last year that have become known are those Inspector \textsc{Bessel} made in Lilienthal in March, April, and May with the ring micrometer. The planet was so faint that it probably could not be observed anywhere with fixed instruments. Moreover, while it was visible, most astronomers were so occupied with the newly discovered \emph{Vesta} that Juno may have been somewhat neglected. Our Professor \textsc{Gauss} therefore did not hesitate to use those observations to improve the latest elements of Juno, especially since Mr. \textsc{Bessel} observed with
\SourceLeaf{298}an excellent telescope and is remarkably skilled in using the ring micrometer. The May observations were first used to determine the opposition, with the following result:

\[
\begin{array}{l}
1807.\ \text{May}\ 17.\quad 12^{\text{u}}\,27^{\text{m}}\,41^{\text{s}}\ \text{M.\,T. in Göttingen}\\[2pt]
\text{True longitude}\ .\ .\ .\ .\ .\ 236^{\circ}\ 4^{\prime}\ 57^{\prime\prime}6.\\[2pt]
\text{True geocentric latitude}\quad 16\;56\;0.1\ \text{north}
\end{array}
\]\par\indent This opposition was then combined with those of 1804 and 1806 and with other positions from 1804, 1805, and 1806 to calculate the following new elements (VII.), which represent all the observations used as closely as possible. [They appear on page 294 of this reprint as part of the letter to \textsc{Bode} of 24 January 1808.]\par\indent The ephemeris for the next apparition of Juno, based on these new elements, has already been completed, and astronomers will find it in Baron \textsc{von Zach}’s Monatliche Correspondenz. This calculation was all the more necessary because the ephemeris Professor \textsc{Bode} constructed in the Yearbook for 1810 from the VI. elements gives right ascensions more than $\frac{3}{4}$ of a degree too large around the time of the next opposition, and Juno will still be so faint this time that finding and observing it will be very difficult.
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to Bode (24 January 1808)}{en-bode1808jan}
\begingroup
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-298-lower}{}
\begin{center}
GAUSS TO BODE.
\end{center}

\begin{center}

\end{center}

\begin{flushright}
Göttingen, 24 January 1808.
\end{flushright}

{\rightskip=0pt plus 1em\par\indent The upheavals that first accompanied my change of residence; and the hope I then had of sending you many observations of the comet from here in return for those you shared, a hope that extremely unfavorable weather frustrated, will excuse my long silence. Meanwhile, I send Your --- the few observations of the comet I managed to wrest from the almost constantly overcast sky here.\par}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
%
\end{center}

\par\indent I had already calculated the comet’s parabolic orbit early in November from a few observations made in Bremen and Lilienthal. Since those observations have yet to become known, I pass them on to you here.

\SourceLeaf{299}\noindent Perihelion passage, 18 Sept. $19^{\text{u}}\,16^{\text{m}}\,0^{\text{s}}$ Paris meridian.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Motion prograde.

\par\indent At the end of November and the beginning of December, these elements differed from the observations by about $1^{\prime}$, but the error decreased again afterward. If I manage to obtain a few more observations of the comet, I will use them to improve the orbit given above once more, though the corrections will certainly be very small. The observations will hardly settle anything about the orbit’s deviation from a parabola, which cannot be considerable.

\par\indent Here are my new (X.) elements of \emph{Pallas}:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoch 1808, Göttingen meridian .\;.\;.\;.\;.\;.\;.\; & $252^{\circ}\;32^{\prime}\;28^{\prime\prime}5$ \\
Daily tropical motion .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $770^{\prime\prime}2143$ \\
Logarithm of the semimajor axis .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.4423149$ \\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2450198$ \\
Perihelion 1803 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $121^{\circ}\;3^{\prime}\;11^{\prime\prime}4$ \\
$\AscendingNode\;1803$ .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $172\;28\;56.9$ \\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $34\;37\;41.0$ \\
\end{tabular}\end{center}

\par\indent I recently improved the elements of \emph{Juno} using Mr. \textsc{Bessel}’s observations from last year. Here are the new (VII.) elements:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoch, Göttingen meridian, 1805 .\;.\;.\;.\;.\;.\;.\; & $42^{\circ}\;37^{\prime}\;3^{\prime\prime}7$ \\
1806 .\;.\;.\;.\;.\;.\;.\; & $125\;7\;57.8$ \\
1807 .\;.\;.\;.\;.\;.\;.\; & $207\;38\;51.8$ \\
1808 .\;.\;.\;.\;.\;.\;.\; & $290\;23\;19.8$ \\
Mean daily tropical motion .\;.\;.\;.\;.\;.\;.\;.\;.\; & $813^{\prime\prime}8468$ \\
Tropical period .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $1592\;\text{days}\;10\tfrac12\;\text{hr.}$ \\
Perihelion 1805 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $53^{\circ}\;19^{\prime}\;0^{\prime\prime}2$ \\
Ascending node 1805 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $171\;4\;28.2$ \\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2554996$ \\
Logarithm of the semimajor axis .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.4263781$ \\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $13^{\circ}\;4^{\prime}\;26.2$ \\
\end{tabular}\end{center}

\par\indent The ephemeris for 1808 calculated from these elements is as follows: [It gives right ascension and declination to the nearest minute for midnight in Göttingen at four-day intervals from 16 April to 28 December.]

\par\indent My work on determining the orbits of celestial bodies is now in press. I hope it can appear by Easter.

\clearpage
\pdfbookmark[1]{Gauss to Bode (23 July 1808)}{en-bode1808jul}
\SourceLeaf{300}
\begin{flushright}
Göttingen, 23 July 1808.
\end{flushright}

\par\indent At Your --- request, I am sending you the observations I have been able to make of the new planets since then. All were made with the ring micrometer. Of these planets, only Vesta can be observed with our mural quadrant this year, and it still culminates in daylight.

\Needspace{9\baselineskip}
\begin{center}\emph{Observations of Juno.}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\in Göttingen} & \shortstack{Right\\ascension} & \shortstack{Southern\\declination}\\
June 20 & $11^{\text{u}}\,49^{\text{m}}\,0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
July 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\begin{center}\emph{Observations of Vesta.}\end{center}

\begin{center}\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrl}
June 22 & $13^{\text{u}}\,46^{\text{m}}\,25^{\text{s}}$ & $353^{\circ}\;12^{\prime}\;17^{\prime\prime}$ & $9^{\circ}\;12^{\prime}\;16^{\prime\prime}$ & \\
July 1 & $14\;38\;57$ & $354\;28\;3$ & $9\;9\;39$ & \\
2 & $12\;50\;2$ & $355\;7\;7$ & & (by Prof. \textsc{Harding}).\\
13 & $13\;22\;37$ & $356\;35\;27$ & $9\;27\;40$ & \\
\end{tabular}\end{center}

\Needspace{7\baselineskip}\begin{center}\emph{Observations of Pallas.}\end{center}

\begin{center}\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrl}
July 13 & $12^{\text{u}}\,3^{\text{m}}\,17^{\text{s}}$ & $300^{\circ}\;21^{\prime}\;49^{\prime\prime}$ & $18^{\circ}\;41^{\prime}\;44^{\prime\prime}$ north & \\
15 & $12\;1\;28$ & $299\;57\;3$ & $18\;32\;40$ & (by Prof. \textsc{Harding}).\\
\end{tabular}\end{center}

\par\indent Vesta has already reached the $7^{\text{th}}$ magnitude. Juno and Pallas, however, are very faint and can barely be judged to be of the $10^{\text{th}}$ magnitude. I have yet to see Ceres. The observations of Pallas will be of limited reliability, since they could only be made with a less powerful instrument, the planet now being too high for the Herschel telescope. --- For the elements I refer you to nos. 14, 40, and 107 of our \emph{Gelehrte Anzeigen} [pp. 292, 299, 300 of this volume]. I will prepare ephemerides for the coming year only after improving the elements again. For Vesta I see even less need for one, since once it disappears in March 1809 it will only be visible again in October or November 1809. --- Here are some more immersions of Jupiter’s satellites:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lccl}
$2^{\text{nd}}$ satellite June 22. & $12^{\text{u}}\,45^{\text{m}}\,9^{\text{s}}$ & & \textsc{Harding} $3\tfrac12$f. \textsc{Dollond}.\\
& $12\;45\;32$ & & \textsc{Gauss} $10$f. \textsc{Herschel}.\\
$1^{\text{st}}$ satellite July 13. & $13\;45\;36$ & & \textsc{Harding} $4$f. \textsc{Dollond}.\\
& $13\;45\;38$ & & \textsc{Thiarks} $3\tfrac12$f. \textsc{Dollond}.\\
& $13\;45\;38$ & & \textsc{Gauss} $10$f. \textsc{Herschel}.\\
\end{tabular}

Emersions.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lccl}
$4^{\text{th}}$ satellite July 14. & $13\;35\;16$ & & \textsc{Harding} $10$f. \textsc{Herschel}.\\
& $13\;35\;56$ & & \textsc{Thiarks} $3\tfrac12$f. \textsc{Dollond}.\\
$2^{\text{nd}}$ satellite July 24. & $12\;32\;13$ & & \textsc{Thiarks} $3\tfrac14$f. \textsc{Dollond}.\\
& $12\;32\;27$ & & \textsc{Harding} $4$f. \textsc{Dollond}.\\
\end{tabular}
\end{center}

\Needspace{8\baselineskip}\par\indent Also 2 stellar occultations.

\smallskip
\noindent June 4.\quad $9^{\text{u}}\,3^{\text{m}}\,39^{\text{s}}0$\quad Immersion of $\iota$ Virginis. \textsc{Gauss} and \textsc{Harding} in the same second.

\smallskip
\noindent July 6.\quad $10\;39\;6.2$\quad Immersion of $\mu$ Sagittarii. \textsc{Gauss}.

\smallskip
{\rightskip=0pt plus 3em\par\indent The King has recently added to the instruments of our observatory by giving us a reflecting telescope by \textsc{Chevalier} and a timekeeper by \textsc{Berthoud}. --- The printing of my
\SourceLeaf{301}work on determining planetary orbits is still unfinished. Only 12 sheets are ready so far, and the whole will take about 30. We expect the $4^{\text{th}}$ sheet of Professor \textsc{Harding}’s charts by any post now. If only the public would give this valuable undertaking the support it needs! ---\par}
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to von Lindenau (25 January 1808)}{en-lindenau1808}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\VestaAltarThreeOhOne}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 1.791667 6.291667 m 1.791667 6.125000 l 1.625000 6.083333 l 1.625000 5.958333 l 1.750000 5.958333 l 1.791667 5.791667 l 1.958333 5.750000 l 1.958333 4.708333 l 1.916667 4.666667 l 1.416667 4.666667 l 1.375000 4.458333 l 0.166667 4.458333 l 0.166667 4.333333 l 0.000000 4.291667 l 0.000000 3.958333 l 0.166667 3.916667 l 0.166667 3.416667 l 0.000000 3.375000 l 0.000000 2.708333 l 0.166667 2.666667 l 0.166667 2.333333 l 0.333333 2.291667 l 0.333333 1.791667 l 0.166667 1.750000 l 0.166667 0.750000 l 0.333333 0.708333 l 0.333333 0.208333 l 0.500000 0.208333 l 0.541667 0.000000 l 0.666667 0.000000 l 0.666667 0.166667 l 0.833333 0.208333 l 0.875000 0.375000 l 2.125000 0.375000 l 2.166667 0.208333 l 3.750000 0.208333 l 3.791667 0.375000 l 4.458333 0.375000 l 4.500000 0.208333 l 4.791667 0.208333 l 4.833333 0.375000 l 6.250000 0.375000 l 6.250000 0.500000 l 6.416667 0.541667 l 6.416667 1.041667 l 6.250000 1.083333 l 6.250000 1.416667 l 6.416667 1.458333 l 6.416667 1.750000 l 6.250000 1.791667 l 6.250000 3.208333 l 6.083333 3.250000 l 6.083333 3.916667 l 6.250000 3.958333 l 6.250000 4.125000 l 6.083333 4.166667 l 6.083333 4.458333 l 5.583333 4.458333 l 5.541667 4.666667 l 4.833333 4.666667 l 4.791667 4.458333 l 4.291667 4.458333 l 4.250000 4.666667 l 4.083333 4.708333 l 4.083333 4.833333 l 4.250000 4.875000 l 4.250000 5.750000 l 4.125000 5.750000 l 4.083333 5.916667 l 3.916667 5.958333 l 3.916667 6.083333 l 3.250000 6.083333 l 3.208333 6.291667 l 3.041667 6.291667 l 3.000000 6.458333 l 2.708333 6.458333 l 2.666667 6.291667 l h 0.500000 3.750000 m 0.666667 3.791667 l 0.708333 3.958333 l 0.833333 3.958333 l 0.875000 4.166667 l 2.458333 4.166667 l 2.500000 3.958333 l 2.833333 3.958333 l 2.875000 4.166667 l 5.000000 4.166667 l 5.041667 3.958333 l 5.166667 3.958333 l 5.208333 3.791667 l 5.375000 3.750000 l 5.375000 2.541667 l 5.583333 2.500000 l 5.583333 1.083333 l 5.541667 1.041667 l 2.875000 1.041667 l 2.833333 1.250000 l 2.500000 1.250000 l 2.458333 1.416667 l 2.333333 1.416667 l 2.291667 1.250000 l 1.791667 1.250000 l 1.750000 1.041667 l 1.083333 1.041667 l 1.041667 1.250000 l 0.833333 1.291667 l 0.875000 1.458333 l 1.041667 1.458333 l 1.041667 1.750000 l 0.875000 1.750000 l 0.833333 1.958333 l 0.666667 2.000000 l 0.666667 2.500000 l 0.500000 2.541667 l h f* Q}\kern6.416667bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS TO VON LINDENAU.}
\hypertarget{native-301-lower}{}
\begin{center}GAUSS TO VON LINDENAU.
\end{center}

\begin{center}
\begin{tabular}{c}
\hline
Monatliche Correspondenz. Vol. XVII. Pp. 182--188. February 1808.\\
\hline
\end{tabular}
\end{center}

\begin{flushright}
Göttingen, 25 January 1808.
\end{flushright}

Please excuse me for being unable to send you a series of good observations of the comet from here as I had hoped. The weather has been unprecedentedly bad. In all the time I have been here (since 21 November), there have been only 3 evenings on which I managed to wrest a few scant observations from the unfavorable sky. I give them here with the differences from my elements. [These are the observations of 17 and 29 December and 4 January printed below on page 298 in the reprint of the article of 25 February 1808 from the Göttingische gelehrte Anzeigen.]

\par\indent Less reliance can be placed on the observations of 29 December because the instrument used to make them is poorly mounted. The first two observations of 4 January are only isolated determinations made between clouds, but I consider them good in themselves. The last is by my esteemed colleague, Prof. \textsc{Harding}, and is the mean of several comparisons that agree well. In any case, the recent observations of the comet cannot be very accurate. It is so faint and its nucleus so hard to make out that its entries and exits can no longer be observed so precisely. Incidentally, the inclination of the orbit was omitted from my elements in the December issue of the M.\,C. [p. 292 of this volume]. It is $63^{\circ}\;12^{\prime}\;35^{\prime\prime}6$. I see the omission in the copy belonging to Court Councillor \textsc{Blumenbach} that has just been shown to me.

\par\indent I am much obliged to you for kindly sending me the Milan observations of \VestaAltarThreeOhOne{}. My excellent friend Mr. \textsc{Bessel} was kind enough to reduce the latest ones with the greatest care, taking proper account of refraction. Here are the results of those reductions:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrrr}
& & & & \multicolumn{2}{c}{Differences}\\
1807 & Mean time & R.A. & Declination & R.A. & Decl.\\\hline
Sept. 5 & $7^{\text{u}}\,21^{\text{m}}\,13^{\text{s}}0$ & $211^{\circ}\;29^{\prime}\;4^{\prime\prime}5$ & $8^{\circ}\;2^{\prime}\;49^{\prime\prime}9$ south & $-46^{\prime\prime}6$ & $-53^{\prime\prime}0$\\
8 & $7\;14\;47.5$ & $212\;49\;55.4$ & $8\;38\;18.1$ & $-54.0$ & $-59.3$\\
8 & $7\;29\;44.8$ & $212\;50\;11.5$ & $8\;38\;16.0$ & $-53.2$ & $-49.9$\\
10 & $7\;13\;14.9$ & $213\;44\;31.7$ & $9\;1\;45.8$ & $-65.5$ & $-61.4$\\
21 & $7\;4\;10.8$ & $218\;51\;35.2$ & $11\;7\;42.5$ & $-82.4$ & $-64.5$\\
26 & $6\;53\;51.8$ & $221\;15\;21.1$ & $12\;2\;59.3$ & $-99.5$ & $-66.9$\\
\end{tabular}\end{center}

\par\indent Prof. \textsc{Harding} kindly compared these observations with my III. elements. The comparison gave the following differences. [In this reprint they have been added to the observations above.]

\par\indent I\SourceLeaf{302} see no need to improve the III. elements again at this point on the basis of these observations. The corrections would be very small, and the ephemeris in the September issue of the M.\,C. will suffice to find the planet.

\par\indent Here are the new elements of \emph{Pallas} from which the ephemeris in the December issue of the M.\,C. was calculated:

\begin{center}
X$^{\text{th}}$ Elements
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{cr}
Epoch & \shortstack{Göttingen\\meridian}\\\hline
1802 & $143^{\circ}\;33^{\prime}\;58^{\prime\prime}7$\\
1803 & $221\;39\;26.9$\\
1804 & $299\;57\;45.4$\\
1805 & $18\;3\;13.6$\\
1806 & $96\;8\;41.8$\\
1807 & $174\;14\;10.0$\\
1808 & $252\;32\;28.5$\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Daily tropical motion .\;.\;.\;.\;.\; & $770^{\prime\prime}2143$\\
Logarithm of the semimajor axis .\;.\; & $0.4423149$\\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2450198$\\
Perihelion 1803 .\;.\;.\;.\;.\;.\;.\; & $121^{\circ}\;3^{\prime}\;11^{\prime\prime}4$\\
$\AscendingNode$, 1803 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $172\;28\;56.9$\\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\; & $34\;37\;41.0$\\
\end{tabular}\end{center}

\par\indent These elements are based solely on the four oppositions of 1803, 1804, 1805 and 1807. The observations of 1802 were left entirely out of account because they are unsuitable for determining the opposition precisely. All the longitudes of those oppositions are represented accurately,, and although the latitudes cannot be made to agree exactly, the differences fall short of $\frac12$ minute. Pallas will in any event be harder to observe in 1808 than ever, since it is now at aphelion.

\Needspace{19\baselineskip}
\par\indent Some time ago I also improved the elements of \emph{Juno}. You will find enclosed the results and the ephemeris for 1808 calculated from them. I will only add that Prof. \textsc{Harding} kindly compared the new VII$^{\text{th}}$ elements carefully with Mr. \textsc{Bessel}’s observations, leaving parallax out of account.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrrr}
1807 & \shortstack{Mean time\\Lilienthal} & \shortstack{Calculated\\R.A.} & \shortstack{Diff.\\R--B} & \shortstack{Calc. south\\declination} & \shortstack{Diff.\\R--B}\\\hline
May 5 & $12^{\text{u}}\,46^{\text{m}}\,4^{\text{s}}$ & $240^{\circ}\;5^{\prime}\;11^{\prime\prime}4$ & $+26^{\prime\prime}6$ & $3^{\circ}\;44^{\prime}\;27^{\prime\prime}1$ & $+7^{\prime\prime}8$\\
7 & $12\;25\;33$ & $239\;42\;31.0$ & $+3.6$ & $3\;34\;18.0$ & $+17.6$\\
8 & $11\;30\;29$ & $239\;31\;22.3$ & $+5.6$ & $3\;29\;29.4$ & $+0.1$\\
19 & $12\;8\;26$ & $237\;17\;26.9$ & $-5.6$ & $2\;40\;34.5$ & $-3.8$\\
23 & $11\;51\;8$ & $236\;28\;5.2$ & $-9.5$ & $2\;26\;12.1$ & $+5.9$\\
24 & $11\;14\;57$ & $236\;16\;7.4$ & $-5.2$ & $2\;22\;59.9$ & $-0.2$\\
25 & $11\;54\;26$ & $236\;3\;31.0$ & $-2.6$ & $2\;19\;44.7$ & $-2.3$\\
26 & $11\;50\;58$ & $235\;51\;11.4$ & $-5.7$ & $2\;16\;41.9$ & $-16.0$\\
\end{tabular}\end{center}

\par\indent I have a misprint to correct in the ephemeris for $\Pallas$. The last column gives the logarithms of the distances of Pallas from Earth. The reference to the distances themselves is a misprint.

\par\indent My work on determining the orbits of celestial bodies is now in press and will, I hope, be able to appear soon after Easter.

\par\indent I am also sending you some small tables of aberration and nutation. I calculated them four years ago and shared them with several friends, who found them convenient and have grown used to working with them. Of all the general tables, these seem to me to make calculations quickest and shortest. The need for tables of sines and logarithms hardly matters, since every astronomer already keeps them on their desk. The copy of th\SourceLeaf{303}ese tables I am sending you here was calculated afresh from Mr. \textsc{von Zach}’s latest numerical data. [Pages 123..128 of this volume.]

\par\indent [The geocentric path of Juno is given for midnight in Göttingen at four-day intervals from 16 April to 28 December 1808. Right ascension and declination are given to the nearest minute, and the logarithm of the distance from Earth to four decimal places.]

\clearpage
\endgroup
%
\pdfbookmark[1]{Comet of 1807 (25 February 1808)}{en-comet1807feb1808}
\begingroup
\Needspace{18\baselineskip}
\fancyhead[L]{\small COMET OF 1807.}
\begin{center}
COMET OF 1807.
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\begin{tabular}{c}
\hline
Göttingische gelehrte Anzeigen. Issue 32. Pp. 313..315. 25 February 1808. \\
\hline
\end{tabular}
\end{center}

The unfavorable weather throughout the winter allowed only a few observations of the latest comet at our observatory, most of them under poor conditions. Since these observations will by now have ended everywhere, we present here all those that could be made here since the arrival of Prof. \textsc{Gauss}.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrrr}
& & \multicolumn{2}{c}{Apparent} & \multicolumn{2}{c}{Difference}\\
& Mean time & \shortstack{right\\ascension} & \shortstack{north\\declination} & \shortstack{right\\asc.} & declination\\\hline
1807 Dec. 17. & $11^{\text{u}}\,24^{\text{m}}\,44^{\text{s}}$ & $305^{\circ}\;54^{\prime}\;0^{\prime\prime}$ & $45^{\circ}\;4^{\prime}\;30^{\prime\prime}$ & $+49$ & $-28$\\
29 & $7\;59\;21$ & $318\;57\;41$ & $46\;41\;48$ & $+6$ & $-25$\\
29 & $11\;36\;33$ & $319\;6\;35$ & $46\;43\;11$ & $+49$ & $-55$\\
1808 Jan. 4 & $7\;22\;12$ & $325\;11\;19$ & $47\;12\;46$ & $-18$ & $-21$\\
4 & $9\;13\;57$ & $325\;15\;53$ & & $-6$ & \\
4 & $17\;30\;26$ & $325\;36\;38$ & & $+18$ & \\
31 & $9\;31\;34$ & $349\;46\;43$ & $48\;9\;26$ & $-84$ & $+24$\\
\end{tabular}\end{center}

\par\indent All these observations except the last were made with the ring micrometer by comparison with stars in the \emph{histoire céleste}. For the last observation a seventh-magnitude star whose position had yet to be determined was used for comparison. An observation of its position could only be obtained on 14 February. It gave

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
apparent right ascension of the star .\;.\;.\;.\; & $350^{\circ}\;14^{\prime}\;38^{\prime\prime}$\\
apparent northern declination .\;.\;.\;.\;.\;.\;.\; & $48\;4\;33$\\
\end{tabular}\end{center}

\noindent The observation above was reduced using this position, which still needs to be corrected.

\par\indent The parabolic elements of the comet, which Prof. \textsc{Gauss} had already calculated at the beginning of November and which are known from the Monatliche Correspondenz, agreed with these later observations as follows [the differences have been added to the observations above in this reprint.]

\par\indent It would scarcely be worth improving those elements again from these observations, especially since the comet was so faint that its entries and exits on 31 January could only be observed with difficulty, and the last observations could therefore hardly be very accurate. Unless observers at other observatories had much better luck, it will scarcely be possible to say anything decisive about how far the comet’s orbit departs from a parabola, despite its long visi\SourceLeaf{304}bility. In any event, the departure can certainly only be very small.

\par\indent On 14 February the comet was still just visible in the \textsc{Herschel} telescope, but a proper observation was out of the question.
\clearpage
\endgroup
%
\pdfbookmark[1]{Ceres. Elements XII (10 March 1808)}{en-ceres1808xii}
\begingroup
\clearpage
\fancyhead[L]{\small CERES. ELEMENTS XII.}
\hypertarget{native-304-lower}{}
\begin{center}CERES. ELEMENTS XII.
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\begin{tabular}{c}
\hline
Göttingische gelehrte Anzeigen. Issue 40. Pp. 393..395. 10 March 1808. \\
\hline
\end{tabular}
\end{center}

The results of last year’s observations of the new planets, Vesta, Pallas and Juno, are already in the hands of the astronomical community. Those concerning Juno were published in these pages only recently. Ceres alone remains, and Prof. \textsc{Gauss} has just finished his investigations of it. In addition to the observations made by Prof. \textsc{Harding} at our observatory in April and May 1807 and some observations from Berlin, Prof. \textsc{Gauss} was able to use a fine series of Milan observations communicated in manuscript. All these observations gave the following result for the latest opposition:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Time of opposition 1807, May 3. .\;.\; & $4^{\text{u}}\,12^{\text{m}}\,44^{\text{s}}$\\
\multicolumn{2}{r}{Göttingen meridian}\\
True longitude .\;.\;.\;.\;.\;.\;.\;,\;.\; & $222^{\circ}\;14^{\prime}\;9^{\prime\prime}1$\\
True geocentric latitude .\;.\;.\;.\; & $10\;40\;15.9$ north.\\
\end{tabular}\end{center}

\noindent This is the \emph{fifth} opposition observed since the discovery of \emph{Ceres}.

\par\indent The previous elements, also published in these pages (1806, p. 1946) [by \textsc{Harding}], differ from this result by only 3 minutes in longitude and only 13 seconds in heliocentric latitude. Small though it is, the discrepancy decisively proves that the perturbations to which Prof. \textsc{Gauss} has so far confined himself no longer suffice to represent all the available observations accurately. So far only perturbations due to Jupiter have been considered, and even among these, those depending on higher powers of the eccentricities have been left out. To reconcile past and future observations accurately, these latter perturbations in particular will therefore have to be taken into account, though for more than one reason it will be advisable to wait for one or a couple of new oppositions before doing this work. For the time being, then, Prof. \textsc{Gauss} has been content to improve the previous elements using only the perturbations in longitude and in the radius vector tabulated in the March 1803 issue of the Monatliche Correspondenz, but with more fully calculated perturbations in latitude (which have yet to be printed), so as to distribute the differences as far as possible across all five oppositions. The following new elements (No. XII in the series) are the result of this investigation. As will be seen, they differ very little from the previous ones. The epochs are for the Göttingen meridian.

\Needspace{18\baselineskip}
\SourceLeaf{305}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrr}
& Mean longitude & Perihelion\\\hline
1802 & $155^{\circ}\;28^{\prime}\;15^{\prime\prime}7$ & $146^{\circ}\;30^{\prime}\;22^{\prime\prime}1$\\
1803 & $233\;38\;7.1$ & $32\;23.3$\\
1804 & $312\;0\;49.5$ & $34\;24.9$\\
1805 & $30\;10\;40.9$ & $36\;26.1$\\
1806 & $108\;20\;32.3$ & $38\;27.4$\\
1807 & $186\;30\;23.7$ & $40\;28.6$\\
1808 & $264\;53\;6.1$ & $42\;30.2$\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Daily mean motion .\;.\;.\;.\;.\; & $770^{\prime\prime}9354$\\
Eccentricity 1806 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.0785251$\\
Annual decrease .\;.\;.\;.\;.\;.\;.\;.\; & $0.00000583$\\
Logarithm of the semimajor axis .\;.\;.\; & $0.4420439$\\
Ascending node 1806 .\;.\;.\;.\; & $80^{\circ}\;53^{\prime}\;24^{\prime\prime}6$\\
Annual motion .\;.\;.\;.\;.\;.\;.\;.\; & $+1^{\prime\prime}48$\\
Inclination of the orbit 1806 .\;.\;.\;.\;.\;.\; & $10^{\circ}\;37^{\prime}\;33^{\prime\prime}2$\\
Annual decrease .\;.\;.\;.\;.\;.\;.\;.\; & $-0^{\prime\prime}44$\\
\end{tabular}\end{center}

\par\indent These elements agree with the five oppositions observed so far as follows:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrr}
& \multicolumn{2}{c}{Difference} & \multicolumn{2}{c}{\shortstack{From\\Elements XIII}}\\
& \shortstack{Heliocentric longitude\\in the orbit} & \shortstack{Heliocentric\\latitude} & & \\\hline
1802 & $-24^{\prime\prime}1$ & $+1^{\prime\prime}2$ & $-0^{\prime\prime}5$ & $-1^{\prime\prime}9$\\
1803 & $+40.9$ & $-9.6$ & $+22.1$ & $-5.3$\\
1804 & $-21.0$ & $-3.1$ & $-34.9$ & $-1.2$\\
1806 & $+7.8$ & $0$ & $+26.7$ & $-3.6$\\
1807 & $-9.5$ & $-11.3$ & $-26.9$ & $-11.7$\\
1808 & $+62.7$ & & $+20.8$ & $-6.0$\\
\end{tabular}\end{center}

\noindent [\textsc{Gauss} added by hand the comparison with the opposition of 1808 and the differences for Elements No. XIII. \textsc{Schering}.]

\clearpage
\endgroup
%
\pdfbookmark[1]{Comet of 1807 (2 April 1808)}{en-comet1807apr1808}
\begingroup
\Needspace{20\baselineskip}
\fancyhead[L]{\small COMET OF 1807.}
\begin{center}
COMET OF 1807.
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\begin{tabular}{c}
\hline
Göttingische gelehrte Anzeigen. Issue 53. Pp. 521..523. 2 April 1808. \\
\hline
\end{tabular}
\end{center}

According to a letter to Prof. \textsc{Gauss} dated 18 March, Inspector \textsc{Bessel} in Lilienthal was fortunate to be able to follow the latest comet until nearly the end of February. We hasten to share these valuable observations here.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & Mean time & \shortstack{Apparent\\right ascension} & \shortstack{Apparent\\north declination}\\\hline
Jan. 4 & $9^{\text{u}}\,49^{\text{m}}\,40^{\text{s}}$ & $325^{\circ}\;17^{\prime}\;16^{\prime\prime}1$ & $47^{\circ}\;13^{\prime}\;11^{\prime\prime}1$\\
4 & $11\;34\;32$ & $325\;21\;47.6$ & $47\;13\;40.9$\\
12 & $6\;58\;59$ & $333\;3\;58.2$ & $47\;40\;58.8$\\
21 & $7\;26\;15$ & $341\;19\;13.0$ & $47\;59\;15.3$\\
23 & $6\;49\;6$ & $343\;2\;37.9$ & $48\;2\;5.2$\\
Feb. 19 & $7\;20\;6$ & $3\;43\;35.7$ & $48\;21\;17.1$\\
20 & $7\;23\;15$ & $4\;24\;3.7$ & $48\;21\;33.5$\\
24 & $7\;35\;16$ & $7\;3\;11.1$ & $48\;23\;38.3$\\
\end{tabular}\end{center}

\par\indent Of the declinations observed in February, only the one on the 20th deserves confidence, in Mr. \textsc{Bessel}’s own judgment.

W\SourceLeaf{306}e also add the latest observation by Dr. \textsc{Olbers} in Bremen. This astronomer’s earlier observations are already known from the Monatl. Correspondenz:

\begin{quote}
Feb. 14. $7^{\text{u}}\,30^{\text{m}}\,36^{\text{s}}$ mean time\quad right asc. $0^{\circ}\;15^{\prime}\;53^{\prime\prime}$,\quad north declination $48^{\circ}\;18^{\prime}\;10^{\prime\prime}$
\end{quote}

\par\indent Mr. \textsc{Bessel} used these latest observations to improve his parabolic elements once more and obtained the following results, which differ little from Prof. \textsc{Gauss}’s elements:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\shortstack[l]{Passage through perihelion,\\Paris time 1807 September} .\;.\;.\; & $18{,}82718$\\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63^{\circ}\;14^{\prime}\;28^{\prime\prime}1$\\
Ascending node .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266\;36\;51{,}7$\\
Perihelion .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271\;6\;7{,}5$\\
\multicolumn{2}{l}{(both reckoned from the mean equinox)}\\
Logarithm of the least distance .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9{,}8122168$\\
Logarithm of the mean motion .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2418031$\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}
\par\indent These elements still leave a discrepancy of one minute in the latitudes at the beginning of December. Distributing the error would reduce it considerably. Mr. \textsc{Bessel}, however, preferred to set the parabolic hypothesis aside and fit an elliptical orbit to the observations as closely as possible. Although the nature of the problem precludes a precise determination of the dimensions of this orbit, it nevertheless seems fairly clear from this that the orbit really is elliptical and that the hyperbolic possibility can be excluded. For few comets can even this much be asserted with firm certainty after a single apparition. The elements of the elliptical orbit determined by Mr. \textsc{Bessel} are as follows:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Time of passage through perihelion, September .\;.\;.\;.\;.\;.\; & $18{,}74986$\\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63^{\circ}\;10^{\prime}\;53^{\prime\prime}2$\\
Ascending node .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266\;46\;3{,}1$\\
Perihelion .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271\;56\;0{,}1$\\
\multicolumn{2}{l}{(both reckoned from the mean equinox.)}\\
Logarithm of the least distance .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9{,}8105558$\\
Logarithm of the mean motion .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2442946$\\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}9958626$\\
Semimajor axis .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $156{,}253$\\
Orbital period .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $1953{,}2\text{ years.}$\\
\end{tabular}\end{center}
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to von Lindenau (27 June 1808)}{en-lindenau1808june}
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\GaussNewcommand{\VestaAltarThreeOhSeven}{\hbox{\vrule width0pt height6.083333bp depth0pt\pdfliteral{q 0 g 1.625000 5.916667 m 1.625000 5.791667 l 1.791667 5.750000 l 1.791667 4.500000 l 1.916667 4.500000 l 1.958333 4.333333 l 1.916667 4.291667 l 1.416667 4.291667 l 1.375000 4.125000 l 0.000000 4.125000 l 0.000000 3.625000 l 0.125000 3.625000 l 0.166667 3.791667 l 0.500000 3.791667 l 0.541667 3.958333 l 3.000000 3.958333 l 3.041667 3.791667 l 3.208333 3.791667 l 3.250000 3.958333 l 3.375000 3.958333 l 3.416667 3.791667 l 3.541667 3.791667 l 3.583333 3.958333 l 5.000000 3.958333 l 5.041667 3.791667 l 5.208333 3.750000 l 5.208333 2.166667 l 5.375000 2.125000 l 5.375000 2.000000 l 5.208333 1.958333 l 5.208333 1.458333 l 5.375000 1.416667 l 5.375000 0.916667 l 5.333333 0.875000 l 3.041667 0.875000 l 3.000000 0.708333 l 2.875000 0.708333 l 2.833333 0.875000 l 1.958333 0.875000 l 1.958333 0.750000 l 1.791667 0.708333 l 1.750000 0.875000 l 0.375000 0.875000 l 0.333333 0.916667 l 0.333333 1.250000 l 0.166667 1.250000 l 0.166667 1.083333 l 0.000000 1.041667 l 0.000000 0.916667 l 0.166667 0.875000 l 0.166667 0.750000 l 0.000000 0.708333 l 0.000000 0.375000 l 0.125000 0.375000 l 0.166667 0.208333 l 0.333333 0.208333 l 0.375000 0.000000 l 0.500000 0.000000 l 0.541667 0.208333 l 1.750000 0.208333 l 1.791667 0.000000 l 1.916667 0.000000 l 1.958333 0.208333 l 2.125000 0.208333 l 2.166667 0.000000 l 2.458333 0.000000 l 2.500000 0.208333 l 2.833333 0.208333 l 2.875000 0.000000 l 3.000000 0.000000 l 3.041667 0.208333 l 3.750000 0.208333 l 3.791667 0.000000 l 3.916667 0.000000 l 3.958333 0.208333 l 4.125000 0.166667 l 4.125000 0.000000 l 4.291667 0.000000 l 4.333333 0.208333 l 4.625000 0.208333 l 4.666667 0.000000 l 4.833333 0.000000 l 4.875000 0.208333 l 5.333333 0.208333 l 5.375000 0.000000 l 5.541667 0.000000 l 5.583333 0.208333 l 5.875000 0.208333 l 5.875000 0.500000 l 6.083333 0.541667 l 6.083333 0.875000 l 5.875000 0.916667 l 5.875000 1.416667 l 6.083333 1.458333 l 6.083333 1.583333 l 5.875000 1.625000 l 5.875000 1.958333 l 6.083333 2.000000 l 6.083333 2.333333 l 5.875000 2.375000 l 5.916667 2.541667 l 6.083333 2.541667 l 6.083333 3.041667 l 5.875000 3.083333 l 5.916667 3.250000 l 6.083333 3.250000 l 6.083333 3.416667 l 5.875000 3.458333 l 5.875000 3.583333 l 6.083333 3.625000 l 6.083333 3.750000 l 5.875000 3.791667 l 5.875000 4.125000 l 5.750000 4.125000 l 5.708333 4.291667 l 4.125000 4.291667 l 4.083333 4.458333 l 3.916667 4.500000 l 3.916667 4.666667 l 4.083333 4.708333 l 4.083333 5.000000 l 4.291667 5.041667 l 4.291667 5.208333 l 4.125000 5.208333 l 4.083333 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.041667 5.750000 l 3.000000 5.916667 l 2.833333 5.958333 l 2.833333 6.083333 l 2.333333 6.083333 l 2.333333 5.791667 l 2.666667 5.791667 l 2.708333 5.750000 l 2.708333 5.041667 l 2.500000 5.000000 l 2.458333 5.041667 l 2.458333 5.541667 l 2.166667 5.541667 l 2.125000 5.750000 l 1.958333 5.750000 l 1.916667 5.916667 l h 3.916667 4.291667 m 4.083333 4.333333 l 4.125000 4.166667 l 3.958333 4.125000 l h 3.750000 4.458333 m 3.916667 4.500000 l 3.958333 4.333333 l 3.791667 4.291667 l h 2.333333 5.041667 m 2.500000 5.000000 l 2.500000 4.333333 l 2.458333 4.291667 l 2.291667 4.333333 l 2.291667 5.000000 l h 3.541667 5.416667 m 3.583333 5.375000 l 3.583333 4.708333 l 3.541667 4.666667 l 3.250000 4.666667 l 3.250000 4.500000 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.000000 l 3.375000 5.041667 l 3.375000 5.208333 l 3.250000 5.208333 l 3.208333 5.375000 l 3.250000 5.416667 l h f* Q}\kern6.083333bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS TO VON LINDENAU.}
\hypertarget{native-306-lower}{}
\begin{center}GAUSS TO VON LINDENAU.
\end{center}

\begin{center}
\rule{4cm}{0.4pt}\\
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XVIII. Pp. 83..86. July 1808.\\
\rule{4cm}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, 27 June 1808.
\end{flushright}

\noindent —\;—\;— Although my work was already listed in the book fair catalogue, the printing is unfortunately still less than half finished. It is going very slowly, since I have each sh\SourceLeaf{307}eet sent to me for final revision, In connection with a problem that forms the subject of a section of this work, namely how to determine a planet’s orbit from \emph{four} geocentric positions (two of which may be incomplete), I made another calculation of the orbit of \emph{Vesta} a long time ago to give a specially chosen example, and used one of the latest Milan observations in it. Given the nature of the problem, this orbit could not and was not meant to be the most accurate result possible from the available observations (since all the positions used are \emph{individual} observations that were not first cleared of the most probable observational error). Even so, it was to be expected that these elements would be much more accurate than the III$^{\text{rd}}$, which already differed by $1^{\prime}$ from the observations in September. As these new elements are still unpublished, I am sending them to you here.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoch, Paris meridian 1807 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;10^{\prime}\;47^{\prime\prime}6$\\
Daily mean tropical motion .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $978^{\prime\prime}8588$\\
\shortstack[l]{Aphelion for the epoch\\fixed with respect to the stars} .\;.\;.\;.\;.\;.\;.\;.\; & $69^{\circ}\;57^{\prime}\;6^{\prime\prime}5$\\
Ascending node .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $103\;11\;57^{\prime\prime}3$\\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}0880158$\\
Logarithm of the mean distance .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}3728980$\\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $7^{\circ}\;8^{\prime}\;20^{\prime\prime}8$\\
\end{tabular}\end{center}

\par\indent On 22 June we found Vesta again here. We have had no clear night since, but the star we observed stood almost exactly where Vesta was expected. It was of eighth magnitude (about as bright as the planet must be now), and there was no other discernible star nearby that could have been Vesta. In his earlier survey of this region, Professor \textsc{Harding} had noticed no fixed star here that had escaped observation. Finally, my own observations over about an hour already seem to show the motion in R.A. fairly unmistakably. So there can hardly be any doubt that it really was Vesta. The first clear night will give us complete certainty. We had already found and observed Juno again on 20 June, although that evening we were more inclined to identify it with another star of magnitude 10, which, however, had stayed exactly where it was on the 21$^{\text{st}}$. The observation on the 22$^{\text{nd}}$ gave us complete certainty. Juno is barely of the 10th magnitude, but I hope you will observe it with the transit instrument, since in 1806 it was observed at Milan with the mural quadrant when it was about as faint.

\Needspace{10\baselineskip}
\par\indent Here are my observations of Juno and Vesta:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrr}
& 1808 & \shortstack{Mean time\\at Göttingen} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent south\\declination}\\\hline
$\Juno$ & June 20 & $11^{\text{u}}\,49^{\text{m}}\,0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
$\Juno$ & 22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;20$\\
\VestaAltarThreeOhSeven & 22 & $13\;46\;25$ & $353\;12\;17$ & $9\;11\;55$\\
\end{tabular}\end{center}

\par\indent For Juno, then, the 7$^{\text{th}}$ elements (Gött. gelehrte Anz. 1808, issue 14, Monatl. Corresp. 1808, Feb.) give a right ascension $11^{\prime}$ too small and a declination $2^{\prime}$ too large. For Vesta the third elements give a right ascension $8^{\prime}$ too small and a declination $3^{\prime}$ too large. The elements above, however, give a calculated R.A. of $353^{\circ}\;14^{\prime}\;30^{\prime\prime}$ and a declination of $9^{\circ}\;12^{\prime}\;26^{\prime\prime}$. The former is thus $2^{\prime}\;13^{\prime\prime}$ too large and the latter $31^{\prime\prime}$ too large. The observed declination is, incidentally, rather uncertain because the comparison star was in a very unfavorable position.

I can also give you h\SourceLeaf{308}ere a few observations made this month.

\par\indent Immersion of i Virginis at the Moon’s dark limb on 4 June, $9^{\text{u}}\,3^{\text{m}}\,39^{\text{s}}0$ mean time, observed by Professor \textsc{Harding} and me in one and the same second.

\Needspace{8\baselineskip}
\par\indent Immersion of Jupiter’s II$^{\text{nd}}$ satellite on 22 June:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll}
$12^{\text{u}}\,45^{\text{m}}\,9^{\text{s}}$ mean time & \textsc{Harding} using the $3\frac{1}{4}$-foot \textsc{Dollond}.\\
$12\;45\;32$\quad — & \textsc{Gauss} using the 17-foot \textsc{Herschel}.\\
\end{tabular}\end{center}

\par\indent We expect the fourth sheet of Professor \textsc{Harding}’s star charts soon.

\clearpage
\endgroup
%
\pdfbookmark[1]{Vesta, Juno, Pallas, Ceres (4 July 1808)}{en-planets1808july}
\begingroup
\Needspace{16\baselineskip}
\fancyhead[L]{\small VESTA. JUNO. PALLAS. CERES.}
\begin{center}
VESTA. JUNO. PALLAS. CERES.
\end{center}

\begin{center}
\rule{4cm}{0.4pt}\\
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 107. Pp. 1065..1068. 4 July 1808.\\
\rule{4cm}{0.4pt}
\end{center}

On the night of 22 to 23 June, the new planet \emph{Vesta} was found again at our observatory and observed there again for the first time, after being invisible here for almost a whole year. It already looks exactly like an eighth-magnitude star, and its change of position became quite noticeable during the hour of observation up to daybreak. The mean of all the comparisons with an eighth-magnitude star, whose apparent position was reduced from the Hist. céleste and taken to be

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
$352^{\circ}\;44^{\prime}\;1^{\prime\prime}$ right ascension,\\
$8^{\circ}\;58^{\prime}\;9^{\prime\prime}$ south declination
\end{tabular}\end{center}

\noindent gave the following result:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\at\\Göttingen} & \shortstack{Apparent right\\ascension\\of Vesta} & \shortstack{South\\declination\\of Vesta}\\\hline
June 22 & $13^{\text{u}}\,46^{\text{m}}\,25^{\text{s}}$ & $353^{\circ}\;12^{\prime}\;17^{\prime\prime}$ & $9^{\circ}\;11^{\prime}\;55^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent The ephemeris calculated from Professor \textsc{Gauss}’s third elements and printed in the September 1807 issue of the Monatl. Correspondenz gives a right ascension $8^{\prime}$ too small and a declination $3^{\prime}$ too large. Those elements had already been calculated in July of the previous year using all the observations then available, the last of which was made at Lilienthal on 11 July. The Milan astronomers followed the planet much longer (until 26 Sept.), and their observations would subsequently have made a much more accurate determination of the orbit possible. However, although the later observations already differed from the third elements by more than one minute according to Professor \textsc{Harding}’s calculation, Professor \textsc{Gauss} considered a further correction of the elements unnecessary at the time. He also considered the ephemeris already calculated more than accurate enough to find the planet again, as the result has now confirmed. Professor \textsc{Gauss} later found a reason to recalculate the elements. His aim was to illustrate a section of his work on the orbits of celestial bodies, now in press, with a carefully chosen example. The most accurate final result possible from the previous year’s observations lay outside that aim. The calculation used one of the last Mi\SourceLeaf{309}lan observations, which, in keeping with the purpose of the calculation, had \emph{not} first been cleared of its probable observational error. Even so, the result could be expected to be considerably more accurate than the third elements. We therefore include it here, as it has yet to appear in print elsewhere:

\begin{center}
\emph{Elements of Vesta.}
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoch 1807, Paris meridian .\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;10^{\prime}\;47^{\prime\prime}6$\\
Daily tropical mean motion .\;.\;.\;.\;.\;.\;.\;.\; & $978^{\prime\prime}8588$\\
Perihelion .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $249^{\circ}\;57^{\prime}\;6^{\prime\prime}5$\\
Ascending node .\;.\;.\;.\;.\;.\;.\;.\;.\;,\;.\;.\; & $103\;11\;57$\\
\multicolumn{2}{l}{\quad both for 1807 and fixed with respect to the stars}\\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $7\;8\;21$\\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;,\;.\;.\;.\;.\;.\; & $0{,}0880158$\\
Logarithm of the mean distance .\;.\;.\;\hspace{.5em}.\;.\;.\;.\; & $0{,}3728980$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}
\par\indent The position calculated from \emph{these} elements for the time of the observation above is as follows:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrr}
right ascension & Difference & Declination & Difference\\\hline
$353^{\circ}\;14^{\prime}\;30^{\prime\prime}$ & $+2^{\prime}\;13^{\prime\prime}$ & $9^{\circ}\;12^{\prime}\;26^{\prime\prime}$ & $+31^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent It should also be noted that the comparison star was very unfavorably placed for determining the declination, which is therefore rather unreliable. We believe we can vouch all the more for the right ascension, since the Hist. cél. gives two observations of the comparison star that yielded results in very good agreement. Professor \textsc{Gauss} took refraction into account in the reduction by a method of his own.

\par\indent \emph{Juno}, too, was found again here as early as 20 June. It is still very faint and looks only like a star of magnitude 10..11. The following observations have been possible so far: [They appear above on page 302 in the letter to \textsc{von Lindenau} dated 27 June 1808.]

\par\indent The position of the comparison star was determined from the Histoire céleste:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
right ascension $315^{\circ}\;24^{\prime}\;58^{\prime\prime}$\\
south declination $2^{\circ}\;4^{\prime}\;20^{\prime\prime}$
\end{tabular}\end{center}

\par\indent Accordingly, the seventh elements, published in issue 14 of these Anzeigen, differ from the observation by $11^{\prime}$ in right ascension and $2^{\prime}$ in declination. The ephemeris (Monatl. Corresp., February) gives the former too small and the latter too large. These differences can already be attributed in part to the effect of perturbations.

\par\indent \emph{Pallas} had already been found again on 20 May, but poor weather, moonlight and too great a distance from stars with well-determined positions have so far prevented observations. By a rough estimate, the ephemeris in the December issue of the Monatl. Corresp. seemed to give a good declination and a right ascension $2^{\prime}$ too small.

\par\indent \emph{Ceres} has so far been too low in the morning twilight, but we hope to be able to report observations of it soon as well.
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss to von Lindenau (6 August 1808)}{en-lindenau1808aug06}
\clearpage
\fancyhead[L]{\small GAUSS TO VON LINDENAU.}
\SourceLeaf{310}\begin{center}
GAUSS TO VON LINDENAU.
\end{center}

\hrule
\begin{center}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XVIII. Pp. 173..175. August 1808.
\end{center}
\hrule

\begin{flushright}
Göttingen, 6 August 1808.
\end{flushright}

\par\indent Since my last letter I have continued observing the new planets whenever circumstances allowed, and I am glad to share what I have found so far. Until now, \emph{Juno}, \emph{Vesta}, and \emph{Pallas} could only be observed with the ring micrometer. I have made no further observations of Vesta since 13 July, however, as it can now be observed on the meridian. Professor \textsc{Harding} also succeeded in observing \emph{Ceres} with the quadrant. I will send you that observation later [handwritten remark: July 25. $13^{\text{u}}\,14^{\text{m}}\,29^{\text{s}}$ \quad $322^{\circ}\,8^{\prime}\,57^{\prime\prime}6$ \quad $27^{\circ}\,52^{\prime}\,11^{\prime\prime}5$]

\par\indent Unfortunately, \emph{Pallas} now stands too high for our observing site all night. I was able to obtain only a few observations, and their declinations are uncertain.

\par\indent Mr. \textsc{Harding} made the observation of \emph{Vesta} on 2 July and the one of \emph{Pallas} on 15 July. I made all the others. For \emph{Pallas}, the ephemeris has an error of $-4^{\prime}$ in right ascension and gives the declination to within $1^{\prime}$. For \emph{Juno}, the difference in right ascension has now grown to $13^{\prime}$. I consider all four of the latest observations of \emph{Juno} very good, insofar as the comparison stars were well observed in the Hist. Cél.

\Needspace{13\baselineskip}
\begin{center}
\emph{Observations of Pallas.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\at Göttingen} & \shortstack{Apparent\\R.A.} & \shortstack{Apparent\\declination}\\\hline
July 13 & $12^{\text{u}}\;3^{\text{m}}\;17^{\text{s}}$ & $300^{\circ}\;21^{\prime}\;49^{\prime\prime}$ & $18^{\circ}\;41^{\prime}\;44^{\prime\prime}$ N.\\
15 & $12\;1\;28$ & $299\;57\;3$ & $18\;32\;40$\\
25 & $10\;9\;44$ & $297\;57\;37$ & $17\;40\;10$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}
\begin{center}
\emph{Observations of Juno.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\at Göttingen} & \shortstack{Apparent\\R.A.} & \shortstack{Apparent\\declination}\\\hline
June 20 & $11^{\text{u}}\;49^{\text{m}}\;0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$ S.\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
July 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
30 & $10\;51\;17$ & $309\;38\;9$ & $3\;57\;13$\\
31 & $11\;40\;57$ & $309\;24\;53$ & $4\;3\;48$\\
Aug. 4 & $10\;42\;53$ & $308\;33\;44$ & $4\;30\;32$\\
5 & $10\;53\;46$ & $308\;20\;39$ & $4\;37\;36$\\
\end{tabular}\end{center}

\par\indent [The original also includes observations of \emph{Vesta} from June 22 and July 1, 2, and 13. They also appear in the notice from the Gött. gel. Anz. of 1808 Nov. 10, reprinted below on p. 309.]

\par\indent I have already calculated the opposition of \emph{Juno} levi calamo from my observations and made a preliminary adjustment to the elements. A very small change is enough to represent all four oppositions observed so far very accurately with a pure ellipse. It consists mainly in a slight decrease in the longitude of perihelion and a slight increase in the mean motion. More on this soon.

\par\indent The King has given our observatory several astronomical instruments. A Gregorian telescope by \textsc{Chevalier} and a marine chronometer by \textsc{Louis Berthoud} have already ar\SourceLeaf{311}rived. As far as we can tell from our experience so far, the chronometer runs fairly steadily. Of course, its rate has so far been observed only while the instrument was kept stationary. We will soon try to determine a longitude with it. [This notice about the instruments is also printed in the Gött. gel. Anzeigen, issue 127, page 1265, 1808 August 8, with the addition “We may also expect the other instruments, which have been in Paris until now, to arrive soon.” \textsc{Schering}.]

\clearpage
%
\pdfbookmark[1]{Juno Elements VIII (25 August 1808)}{en-juno1808viii}
\Needspace{15\baselineskip}
\fancyhead[L]{\small JUNO ELEMENTS VIII.}
\begin{center}
JUNO ELEMENTS VIII.
\end{center}

\hrule
\begin{center}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 136. Pp. 1353..1355. 25 August 1808.
\end{center}
\par\vspace{4pt}\hrule\vspace{4pt}

\par\indent The first observations of \emph{Juno} made at our observatory this year have already been reported in issue 107 of this journal [p. 303 of this volume]. Observations have continued whenever conditions were favorable, though only with the ring micrometer, since the small planet remained invisible throughout in our mural quadrant’s telescope, which gathers little light. An effort was made to compensate for this limitation with many comparisons, carried out as carefully as possible. The four observations near opposition in particular may be considered as accurate as the method allows. Since the observation of 22 June has undergone a small correction, we give the first two determinations again here along with all the later ones made so far [they appear above on page 305 in the letter to \textsc{von Lindenau}, 1808 Aug. 6].

\par\indent The latest observations thus show that the error in the ephemeris has grown to 13 minutes in right ascension. The error in declination has hardly changed and is still about $1\frac{1}{2}$ minutes. No observations from elsewhere have become known so far.

\par\indent Professor \textsc{Gauss} used the last four observations, which turned out particularly well, to determine the opposition. He obtained the following result:

\begin{center}
1808. August 2. $9^{\text{u}}\,30^{\text{m}}\,43^{\text{s}}$ mean time at Göttingen\\
true longitude .\;.\;.\;.\;.\;.\;.\;.\;.\; $310^{\circ}\,16^{\prime}\,31^{\prime\prime}5$\\
true geocentric latitude .\;.\;.\;.\; $13\;53\;56,2$ north
\end{center}

\Needspace{25\baselineskip}
\par\indent This opposition, the \emph{fourth} observed so far, was then combined with those of 1804, 1806, and 1807 to determine the following new elements (VIII), which still fit all observations made to date very well.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\multicolumn{2}{c}{Epoch of mean longitude}\\
\multicolumn{2}{c}{for the meridian of Göttingen:}\\\hline
1804 .\;.\;.\;.\;.\;.\;.\;.\; & $320^{\circ}\;1^{\prime}\;20^{\prime\prime}1$\\
1805 .\;.\;.\;.\;.\;.\;.\;.\; & $42\;35\;8.4$\\
1806 .\;.\;.\;.\;.\;.\;.\;.\; & $125\;8\;56.7$\\
1807 .\;.\;.\;.\;.\;.\;.\;.\; & $207\;42\;45.0$\\
1808 .\;.\;.\;.\;.\;.\;.\;.\; & $290\;30\;7.6$\\
1809 .\;.\;.\;.\;.\;.\;.\;.\; & $13\;3\;55.8$\\
1810 .\;.\;.\;.\;.\;.\;.\;.\; & $95\;37\;44.1$\\
\end{tabular}\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Daily mean tropical motion .\;.\; & $814^{\prime\prime}324$\\
Tropical orbital period .\;.\; & 1591 days 12 hours\\
Perihelion 1805 .\;.\;.\;.\;.\;.\;.\; & $53^{\circ}\;10^{\prime}\;53^{\prime\prime}9$\\
Ascending node 1805 .\;.\;.\;.\; & $171\;4\;11{,}3$\\
\multicolumn{2}{l}{\quad Both assumed fixed with respect to the stars.}\\
Inclination of the orbit .\;.\;.\;.\;.\;.\;.\;.\; & $13\;4\;11{,}0$\\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2554521$\\
Logarithm of the semimajor axis .\;.\;.\; & $0{,}4261883$\\
\end{tabular}\end{center}

\SourceLeaf{312}\par\indent According to these elements, the next opposition, when Juno will be considerably brighter again, falls on 30 January 1810, at longitude $130^{\circ}\,2^{\prime}$ and south latitude $14^{\circ}\,51^{\prime}$, at the head of Hydra.

\clearpage
%
\pdfbookmark[1]{Gauss to von Lindenau (30 August 1808)}{en-lindenau1808aug30}
\Needspace{16\baselineskip}
\fancyhead[L]{\small GAUSS TO VON LINDENAU.}
\begin{center}
GAUSS TO VON LINDENAU.
\end{center}

\hrule
\begin{center}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XVIII. Pp. 269..273. September 1808.
\end{center}
\hrule

\begin{flushright}
Göttingen, 30 August 1808.
\end{flushright}

\par\indent Thank you most warmly for kindly sending me the news of the two most recent comets and your observations of the new planets. It is a pity the news did not become known sooner. Of course, it is now too late to think of looking for the comets. Please allow me to share the latest results of our Juno observations in the enclosed sheet of our gel. Anz. The observations were as follows:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\at Göttingen} & \shortstack{Apparent right\\ascension of Juno} & \shortstack{South declination\\of Juno}\\\hline
June 20 & $11^{\text{u}}\;49^{\text{m}}\;0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
July 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
30 & $10\;51\;17$ & $309\;38\;0$ & $3\;57\;13$\\
31 & $11\;40\;57$ & $309\;24\;53$ & $4\;3\;48$\\
Aug. 4 & $10\;42\;53$ & $308\;33\;44$ & $4\;30\;32$\\
5 & $10\;53\;46$ & $308\;20\;39$ & $4\;37\;36$\\
\end{tabular}\end{center}

\Needspace{11\baselineskip}
\par\indent The latest observations thus show that the error in the ephemeris has grown to $13^{\prime}$ in right ascension. The error in declination has hardly changed and is still about $1^{\prime}5$. No observations from elsewhere have become known so far. The last four observations give the following result for the opposition:

\begin{center}
1808 August 2. $9^{\text{u}}\,30^{\text{m}}\,43^{\text{s}}$ mean time at Göttingen\\
True longitude .\;.\;.\;.\;.\;.\;.\;.\;.\; $310^{\circ}\,16^{\prime}\,31^{\prime\prime}5$\\
True geocentric latitude .\;.\;.\;.\; $13\;53\;56,5$ north \end{center}

\par\indent This opposition, the fourth observed so far, was then combined with those of 1804, 1806, and 1807 to determine the following new elements (VIII), which still fit all observations made to date very well, [they are reprinted above on page 306 from the Gött. gel. Anzeigen, 1808 Aug. 25.]

\par\indent We have already observed Vesta on the meridian eight times since 12 August, but some of the observations have yet to be calculated.

\par\indent [I reproduced the rest of the letter, which announces the paper on determining the altitude of the pole, above on page 146 of this volume, after that paper. \textsc{Schering}.]
\clearpage
%
\pdfbookmark[1]{Vesta, Ceres, Comet (10 November 1808)}{en-vestacerescomet1808nov}
\clearpage
\fancyhead[L]{\small VESTA. CERES. COMET.}
\SourceLeaf{313}\begin{center}
VESTA. CERES. COMET.
\end{center}

\par\vspace{4pt}\hrule\vspace{4pt}
\begin{center}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 180. Pp. 1793..1795. 10 November 1808.
\end{center}
\par\vspace{4pt}\hrule\vspace{4pt}

Professor \textsc{Bode} has sent us the following valuable observations of \emph{Vesta}, made at the Berlin Observatory:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\at Berlin} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent south\\declination}\\
\hline
Aug. 24 & $11^{\text{u}}\;16^{\text{m}}\;16^{\text{s}}$ & $354^{\circ}\;34^{\prime}\;59^{\prime\prime}$ & $13^{\circ}\;50^{\prime}\;22^{\prime\prime}$\\
Sept. 1 & $12\;48\;0.7$ & $352\;57\;27$ & $14\;49\;41$\\
5 & $11\;8\;0$ & $352\;5\;20$ & $15\;20\;11$\\
13 & $11\;50\;1.0$ & $350\;15\;10$ & $16\;15\;59$\\
15 & $11\;40\;21.7$ & $349\;48\;2$ & $16\;28\;2$\\
20 & $11\;16\;26.7$ & $348\;42\;5$ & $16\;54\;35$\\
Oct. 6 & $10\;1\;55.2$ & $345\;49\;31$ & $17\;42\;7$\\
9 & $9\;48\;36.0$ & $345\;26\;47$ & $17\;44\;4$\\
14 & $9\;26\;57.3$ & $344\;56\;58$ & $17\;42\;30$\\
\end{tabular}\end{center}

\par\indent All these observations except the first and third were made with the mural quadrant.

\par\indent \emph{Ceres} remained invisible with the mural quadrant throughout. The following three observations were made with the ring micrometer:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\at Berlin} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent south\\declination}\\
\hline
Aug. 29 & $10^{\text{u}}\;52^{\text{m}}\;49^{\text{s}}$ & $314^{\circ}\;45^{\prime}\;57^{\prime\prime}$ & $30^{\circ}\;34^{\prime}\;28^{\prime\prime}$\\
Sept. 16 & $7\;46\;36$ & $312\;26\;31$ & $30\;39\;58$\\
17 & $9\;12\;43$ & $312\;22\;24$ & $30\;40\;4$\\
\end{tabular}\end{center}

\par\indent The following observations of the most recent comet were made in Petersburg by Messrs. \textsc{Schubert} and \textsc{Wisniewsky} and were also kindly sent to us by Professor \textsc{Bode}. They are of particular interest because they are the latest that could be made anywhere. By the time of the final observations, the comet was so faint that only a very sharp eye could make it out in the telescope. The observations were made with the ring micrometer. The reduction took no account of refraction, nutation or aberration. The comparison stars were not specified.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent We also take this opportunity to include the observations of \emph{Vesta} made at our observatory this year. The first, which appears to be the earliest ma\SourceLeaf{314}de anywhere that year, has already been reported in issue 107 of this journal [p. 303 of this volume]. From 10 August onward the observations were made with the mural quadrant. Unforeseen obstacles interrupted the series in October.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}
\par\indent Mr. \textsc{Tiarks}, who has been pursuing the mathematical sciences here with success and already has considerable skill in astronomical calculation, compared some of these observations with the elements we published in issue 107 of these Anzeigen [p. 303 of this volume]. The comparison gave the following differences:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\clearpage
%
\pdfbookmark[1]{Vesta (8 April 1809)}{en-vesta1809apr}
\Needspace{16\baselineskip}
\fancyhead[L]{\small VESTA.}
\begin{center}
VESTA.

\par\vspace{4pt}\hrule\vspace{4pt}

\fontsize{9}{11}\selectfont Göttingische gelehrte Anzeigen. Issue 55. Pp. 537..540. 8 April 1809.

\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

In earlier issues of our Gel. Anz. we reported the first observations of Vesta made at our observatory from June through September of last year, as well as those made in Berlin by Professor \textsc{Bode} (1808, p. 1793) [Nov. 10, p. 308 of this volume]. Professor \textsc{Gauss} recently received from Mr. \SourceLeaf{315}\textsc{Bouvard} the observations of this planet made at the Imperial Observatory in Paris. We believe that making them known early will be of service to astronomers.

\begin{center}
Observations of Vesta at Paris:
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mean time\\at Paris} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent south\\declination}\\
\hline
Aug. 26 & $13^{\text{u}}\;16^{\text{m}}\;23^{\text{s}}5$ & $354^{\circ}\;11^{\prime}\;28^{\prime\prime}80$ & $14^{\circ}\;1^{\prime}\;20^{\prime\prime}3$\\
28 & $13\;6\;56.1$ & $353\;47\;30.30$ & $14\;17\;43.4$\\
Sept. 16 & $11\;35\;23.2$ & $349\;34\;9.45$ & $16\;34\;8.7$\\
19 & $11\;20\;57.3$ & $348\;54\;30.00$ & $16\;50\;16.0$\\
22 & $11\;6\;37.0$ & $348\;16\;15.00$ & $17\;4\;24.0$\\
24 & $10\;57\;7.7$ & $347\;51\;49.80$ & $17\;12\;48.5$\\
25 & $10\;52\;24.5$ & $347\;39\;55.35$ & $17\;16\;36.0$\\
26 & $10\;47\;42.1$ & $347\;28\;18.75$ & $17\;20\;10.0$\\
Oct.  4 & $10\;10\;48.6$ & $346\;6\;32.55$ & $17\;39\;50.5$\\
5 & $10\;6\;18.0$ & $345\;57\;50.25$ & $17\;41\;6.7$\\
6 & $10\;1\;48.7$ & $345\;49\;27.75$ & $17\;42\;20.0$\\
13 & $9\;31\;7.4$ & $345\;1\;51.75$ & $17\;43\;36.3$\\
\end{tabular}\end{center}

{\rightskip=0pt plus 1em \par\indent From these and the other available observations, Professor \textsc{Gauss} determined Vesta’s opposition, the \emph{first} observed so far.\par}

\Needspace{7\baselineskip}
\begin{center}Opposition of Vesta:

1808 September 8. $7^{\text{u}}\;52^{\text{m}}\;57^{\text{s}}$ Mean time at Göttingen.
\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}

True longitude .\;.\;.\;.\;.\;.\;.\;.\;.\; & $345^{\circ}\;53^{\prime}\;38^{\prime\prime}5$\\
True geocentric latitude .\;.\;.\;.\; & $11\;0\;25.8$ south\\
\end{tabular}\end{center}

\par\indent At our observatory, meridian observations of Vesta continued until November and were then discontinued. As the planet grew fainter, the small aperture of the telescope on our mural quadrant no longer allowed a very accurate determination. Less accurate observations from that time would, in any case, have been of little use in improving the elements. For this reason, observations with the ring micrometer resumed only toward the end of this period of visibility. The unsettled weather allowed only two observations, but they turned out particularly well and are all the more worth reporting here because they were probably the last ones made during this period.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1809 & \shortstack{Mean time\\at Göttingen} & \shortstack{Apparent right\\ascension of Vesta} & \shortstack{Apparent south\\declination}\\
\hline
Feb. 8 & $7^{\text{u}}\;8^{\text{m}}\;25^{\text{s}}$ & $9^{\circ}\;26^{\prime}\;51^{\prime\prime}3$ & $2^{\circ}\;9^{\prime}\;28^{\prime\prime}8$\\
16 & $7\;16\;56$ & $12\;25\;20.0$ & $0\;41\;32.4$\\
\end{tabular}\end{center}

\par\indent The elements printed in issue 107 of last year’s Anzeigen [1808. July 4. p. 302 of this volume] differ from these latest observations by 4 minutes in longitude and only a few seconds in latitude. Those elements therefore required only a moderate adjustment to bring them into agreement with the observations of 1807, 1808, and 1809. Here are the new elements recently determined by Professor \textsc{Gauss}.

\Needspace{20\baselineskip}
\SourceLeaf{316}\begin{center}
IV. \emph{Elements of Vesta.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\multicolumn{2}{c}{Epochs of mean longitude.}\\
\multicolumn{2}{c}{Meridian of Göttingen.}\\
1807 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;16^{\prime}\;35^{\prime\prime}5$\\
1808 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $267\;39\;28.6$\\
1809 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $6\;46\;4.2$\\
1810 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $105\;52\;39.7$\\
1811 .\;.\;.\;.\;.\;.\;.\;.\;\textsuperscript{.}\; & $204\;59\;15.3$\\
\end{tabular}\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}

Perihelion 1807, fixed with respect to the stars .\; & $249^{\circ}\;52^{\prime}\;23^{\prime\prime}8$\\
Ascending node 1807, fixed with respect to the stars  & $103\;13\;11{,}2$\\
Inclination of the orbit .\;.\;.\;.\;.\;.\; & $7\;8\;18{,}8$\\
Daily mean tropical motion .\;.\; & $977^{\prime\prime}5221$\\
Tropical orbital period .\;.\; & 1325 days 19 hours\\
Eccentricity .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}0887809$\\
Logarithm of the semimajor axis .\;.\; & $0{,}3732940$\\
\end{tabular}\end{center}

\par\indent According to these elements, we can expect Vesta’s second opposition on the afternoon of 1 January 1810 at longitude $100^{\circ}\;43^{\prime}$ and geocentric latitude $0^{\circ}\;31^{\prime}$ south.

\Needspace{18\baselineskip}
\par\indent Some of our readers may also be interested in the results on the varying relative brightness of this planet that Professor \textsc{Gauss} worked out in passing during these calculations. Taking as the unit the brightness the planet would show at distance 1 from Earth and Sun, its brightness on the day of discovery, 29 March 1807, when it looked like a star of magnitude 5..6, was $= 0,11815$. It was already decreasing then and had fallen to 0.02699 by 26 September 1807, when the Milan astronomers last observed it. On 22 June 1808, when the planet was first found again at our observatory, looking like a star of magnitude 8 or 7..8, its brightness was already back to $= 0.05492$. It grew brighter and brighter, and in September, when its brightness at opposition had risen to 0,09513, it looked like a star of magnitude 6 or 6..7. Its brightness then decreased again, and by 16 February it had fallen to 0,01629, though the planet was still easily as bright as a star of magnitude 9. At the next opposition it will rise only to 0,06435, so we can expect the planet to shine only like a star of magnitude 7.
\clearpage
%
\pdfbookmark[1]{Gauss to von Lindenau (20 May 1809)}{en-lindenau1809may}
\clearpage
\fancyhead[L]{\small GAUSS TO VON LINDENAU.}
\hypertarget{native-316-lower}{}
\begin{center}
\textbf{GAUSS TO VON LINDENAU.}

\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XIX. Pp. 501..503. 1809. May.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

\begin{flushright}Göttingen, 20 May 1809.\end{flushright}

\par\indent I enclose the results of my calculations for improving the elements of the new planets. I completed some of these calculations a while ago. For Ceres, you will notice some differences between my results and \textsc{Santini}’s (Monatl. Corresp. Feb. p. 191). This is probably due in part to \textsc{Santini}’s neglecting the perturbations when he compared the \emph{individual} observations with the XI elements. I cannot approve of that, because these perturbations by no means have a uniform effect on the geocentric positions over the 22 days, so the mean difference must not be taken as the true one. Mr. \textsc{Santini} also seems to have made some errors in his subsequent calculation of the perturbations. From my tables I find a perturbation in longitude of $+6^{\prime}\;6^{\prime\prime}4$ and one in the radius vector of $+0{,}001570$. You will notice that these figures bear almost no resemblance to \textsc{Santini}’s. \SourceLeaf{317}The perturbation in latitude, which of course cannot be compared with \textsc{Santini}’s because I used more complete equations, is $+56^{\prime\prime}8$. — On the enclosed sheet I also send you the ephemerides of Ceres, Juno, and Vesta for their next periods of visibility. Professor \textsc{Harding} calculated the one for Juno from the elements previously printed in the Monatl. Corresp. The ephemeris for Vesta, based on the IV elements, is by Dr. \textsc{Schumacher}, who is now staying with us. I undertook the one for Ceres myself. [\textsc{Von Lindenau} included this ephemeris in the article “Fortgesetzte Nachrichten u.\,s.\,f.” in the May 1809 issue of Mon. Corr., pages 504 to 515. It gives geocentric right ascension and declination to the minute and the logarithm of the distance to four decimal places, at four-day intervals for midnight in Göttingen from 18 July 1809 to 16 March 1810.] Only Pallas is still missing. Unfortunately I have yet to see any usable observations of it from last year, so I have been unable to make any calculations for it.

\Needspace{23\baselineskip}
\par\indent Regarding the notice of my programme in the February issue [in which an unnamed author “briefly presented in this journal the main formulas on which the method rests” and kept the numbering of the formulas and the notation from \textsc{Gauss}’s Methodus peculiaris elevationem poli determinandi, page 39 and the following pages of this volume, unchanged], I should also point out that it wrongly speaks of equal altitudes (p. 136). The problem has no such condition at all. The following addition is also worth making. “When $\lambda$ is determined from the tangent by formula 9, it remains unclear whether $\lambda$ should be taken in the first or second semicircle. Formula 4 removes the ambiguity by showing that $\lambda$ must be taken in the same semicircle as $u$, since $\cos\varphi$ and $\cos h$ are clearly positive by their nature.”

\par\indent Of course, this addition was needed only for analytical completeness, since there could hardly be any doubt about which value of $\lambda$ is correct. The second value would put the clock error 12 hours off and give the altitude of the pole with the wrong sign. Your extract will also make it easy for anyone to fill in the geometrical discussion given in the programme itself and show what the symbols used mean on the sphere. Professor \textsc{Harding} has also arranged for a German translation of it for the astronomical yearbook.
\clearpage
%
\pdfbookmark[1]{Ceres Elements XIII (3 June 1809)}{en-ceres1809xiii}
\clearpage
\fancyhead[L]{\small CERES.}
\hypertarget{native-317-lower}{}
\begin{center}
\textbf{CERES.}
\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 87. Pp. 857..860. 3 June 1809.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

\par\indent In issue 40 of last year’s Anzeigen [p. 299 of this volume] we reported the twelfth set of elements of \emph{Ceres}, which Professor \textsc{Gauss} had based on observations from 1807. We now present the results of the calculations just completed from the observations of 1808. The planet’s low position in Capricorn made it very difficult to observe in our northern regions. At our observatory only a single meridian observation could be made, and even that one cannot be considered particularly good.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr} 1808 mean time July 25. & $13^{\text{u}}\;14^{\text{m}}\;29^{\text{s}}$.\\ Right ascension & $322^{\circ}\;8^{\prime}\;57^{\prime\prime}6$.\\ South declination & $27^{\circ}\;52^{\prime}\;12^{\prime\prime}5$\\
\end{tabular}\end{center}

\SourceLeaf{318}\par\indent The only other observations that have become known so far are those made by Mr. von \textsc{Lindenau} at the Seeberg Observatory and Mr. \textsc{Santini} in Padua. With these observations to work from, Professor \textsc{Gauss} determined the opposition of 1808, the error of the XII elements, and the corrections needed to bring these elements into the closest possible agreement with all six oppositions observed so far. With correspondence now so difficult, we hope astronomers will welcome the publication of these results in our journal.

\par\indent The opposition was determined by examining the observations as carefully as possible, with the following result.

\begin{center} 1808 Aug. 5. \quad $11^{\text{u}}\ 30^{\text{m}}\ 13^{\text{s}}$ mean time in Göttingen

true longitude of Ceres .\;.\;.\;\ $313^{\circ}\ 13^{\prime}\ 40^{\prime\prime}2$

true geocentric latitude .\;.\;\ $12\ 43\ 44{,}8$ south
\end{center}

\par\indent This time the XII elements differ by only one minute in longitude and a couple of seconds in latitude. That difference is quite insignificant, considering that the perturbations used are still incomplete and that perfect agreement among all observations made over nearly eight years must in any case be regarded as impossible. Professor \textsc{Gauss} has already laid out everything needed for the future, more complete calculation of the perturbations, though he cannot yet say when he will be able to carry out this work, which is as delicate as it is extensive. In the meantime he thought it worth investigating how closely all six observed oppositions could still be reconciled using the perturbation tables he calculated in 1802. The result shows that the differences are again so small that they give no reason to include the more complete perturbations for some time yet. It should be borne in mind, however, that when the perturbations have to be taken fully into account, calculating a single planetary position will certainly take four times as much time and work as it does now. The new elements of Ceres, which differ very little from the XII elements, are given below. The epochs refer to the meridian of Göttingen.

\Needspace{23\baselineskip}
\begin{center} XIII. \emph{Elements of Ceres.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{crr}  & Mean longitude. & Perihelion.\\\hline 1801 & $77^{\circ}\;18^{\prime}\;36^{\prime\prime}5$ & $146^{\circ}\;26^{\prime}\;0^{\prime\prime}1$\\ 1802 & $155\;28\;23.4$ & $\phantom{146}\;28\;1.4$\\ 1803 & $233\;38\;10.3$ & $\phantom{146}\;30\;2.6$\\ 1804 & $312\;0\;48.1$ & $\phantom{146}\;32\;4.2$\\ 1805 & $30\;10\;35.0$ & $\phantom{146}\;34\;5.4$\\ 1806 & $108\;20\;21.8$ & $\phantom{146}\;36\;6.6$\\ 1807 & $186\;30\;8.7$ & $\phantom{146}\;38\;7.9$\\ 1808 & $264\;52\;46.5$ & $\phantom{146}\;40\;9.5$\\ 1809 & $343\;2\;33.4$ & $\phantom{146}\;42\;10.7$\\
\end{tabular}\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr} Daily mean tropical motion .\; & $770^{\prime\prime}9230$\\ Eccentricity 1806 .\;.\;.\;.\;.\;.\;.\;.\; & $0.0785028$\\ Annual decrease .\;.\;.\;.\;.\;.\;.\;.\; & $0.00000583$\\ Logarithm of the semimajor axis .\;.\; & $0.4420486$\\ Ascending node 1806 .\;.\;.\;.\; & $80^{\circ}\;53^{\prime}\;41^{\prime\prime}3$\\ Annual motion .\;.\;.\;.\;.\;.\;.\;.\; & $+1{,}48$\\ Orbital inclination 1806 .\;.\;,\;.\;.\; & $10^{\circ}\;37^{\prime}\;31^{\prime\prime}2$\\ Annual decrease .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}44$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent The following differences show how closely these new elements agree with all six oppositions observed so far.

\SourceLeaf{319}\begin{center} Difference:
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{crr}  & \shortstack{Heliocentric longitude\\in the orbit} & \shortstack{Heliocentric\\latitude}\\\hline 1802 & $-0^{\prime\prime}5$ & $-1^{\prime\prime}9$\\ 1803 & $+22.1$ & $-5.3$\\ 1804 & $-34.9$ & $-1.2$\\ 1806 & $+26.7$ & $-3.6$\\ 1807 & $-26.9$ & $-11.7$\\ 1808 & $+20.8$ & $-6.0$\\
\end{tabular}\end{center}

\Needspace{17\baselineskip}\par\noindent It should be noted that the perturbations in longitude and in the radius vector used in this calculation come from the perturbation tables that Professor \textsc{Gauss} published in the March issue of the Monatl. Corresp. [March 1803, p. 235 and following pages of this volume]. The perturbations in latitude, by contrast, are based on a later, more complete expansion whose results are still unpublished. The small differences in latitude may be taken as confirmation that no significant terms were overlooked in that determination. [The contents of this report are reproduced in the Monatliche Correspondenz, vol. XIX, pp. 504\,..\,512, May 1809. It also prints the ephemerides calculated by \textsc{Gauss}, for Ceres from 18 July 1809 to 16 April 1810 and for Juno from 4 September 1809 to 10 May 1810. For midnight in Göttingen at four-day intervals they give geocentric right ascension and geocentric declination to the minute, and the distance from Earth to four decimal places.]

\clearpage
%
\pdfbookmark[1]{Gauss to von Lindenau (14 August 1809)}{en-lindenau1809aug14}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage
\fancyhead[L]{\small GAUSS TO VON LINDENAU.}
\begin{center}
\textbf{GAUSS TO VON LINDENAU.}
\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XX. Pp. 78, 79. July 1809.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}
\begin{flushright} Göttingen, 14 August 1809.
\end{flushright}

\par\indent ---\enspace---\enspace--- What I can send you today are a few observations of the new planets that I have made in the last few days. I was particularly keen to look for Pallas in good time. Last year I could not improve the elements for want of good \emph{complete} observations (I still lack more reliable \emph{declinations}, and I rather fear I will be able to use only my own and the ones made in Milan with the equatorial sector). This time we therefore have to make do with the ephemeris Professor \textsc{Bode} calculated for the 1811 yearbook from the elements determined in 1807. --- Even so, there was no trouble finding the planet that way. On 8 August Professor \textsc{Harding} had searched the area in Pisces where it should be, and on 9 August we immediately recognized it in a star of magnitude 9 that had moved noticeably south. On 10 August the recovery was established with complete certainty. Here are the results of my observations on those days.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr} 1809 & \shortstack{Mean time\\in Göttingen.} & \shortstack{Apparent right\\ascension of $\Pallas$} & \shortstack{Apparent north\\declination.}\\\hline Aug. 9 & $11^{\text{u}}\;42^{\text{m}}\;48^{\text{s}}$ & $7^{\circ}\;51^{\prime}\;44^{\prime\prime}$ & $2^{\circ}\;41^{\prime}\;6^{\prime\prime}$\\ 10 & $11\;9\;58$ & $7\;50\;35$ & $2\;32\;37$\\
\end{tabular}\end{center}

\SourceLeaf{320}\par\indent This shows that the ephemeris in the astronomical yearbook now gives the declinations well but makes the right ascensions $20^{\prime}$ too small.

\par\indent On 10 August I also found Ceres. A few observations, still only partly reduced, show at least that my ephemeris in the May issue of the M. C. gives its position to within a minute. Ceres is of magnitude 8 to 9.

\par\indent On the night of the 12th to the 13th, Professor \textsc{Harding} also thought he had already recognized Vesta as a star of magnitude 9 to 10 very near the position given by the ephemeris calculated by Dr. \textsc{Schumacher}. This still needs to be confirmed, and the first clear night will be used for that purpose.

\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas, Ceres, Vesta (26 August 1809)}{en-planets1809aug}
\clearpage
\fancyhead[L]{\small PALLAS. CERES. VESTA.}
\begin{center}
\textbf{PALLAS. CERES. VESTA.}
\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 136. Pp. 1348..1350. 26 August 1809.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

\par\indent Astronomers will likely welcome a brief report in our journal on the recovery of \emph{Pallas} at our observatory on the night of 9 to 10 August. The lack of usable observations from the previous year had kept Professor \textsc{Gauss} from improving the elements. Anyone looking for the planet must therefore still rely on the older elements, from which Professor \textsc{Bode} calculated a short ephemeris in the astronomical yearbook for 1811. The area where Pallas was expected was searched as early as 8 August, and the following evening one of the stars that had been marked down was found to have moved considerably south. On 10 August it was fully confirmed that this had been Pallas. Professor \textsc{Gauss} has so far made the following two observations [the same as those sent to von \textsc{Lindenau} in the letter of 14 Aug. 1809, p. 314 of this volume]. The first declination is somewhat less reliable than the second. Both right ascensions can be considered good. On this evidence, Professor \textsc{Bode}’s ephemeris represents the declination well but makes the right ascension 20 minutes too small. Pallas is already fully as bright as a star of the ninth magnitude.

\par\indent On 10 August \emph{Ceres} was also found again, and Professor \textsc{Gauss} compared it several times with nearby stars. These observations have yet to be fully reduced. For now it is enough to note that the planet was found within one minute of the position predicted by the XIII elements (see issue 87 of this year’s Gött. gel. Anz.) [3 June 1809, p. 313 of this volume] and by the ephemeris calculated from them (in the May issue of the Monatl. Correspondenz). Ceres also appears as bright as a star of the ninth magnitude.

\par\indent As early as 12 August Professor \textsc{Harding} also thought he recognized \emph{Vesta} in a faint little star of the ninth magnitude, very close to where it should be according to the IV elements (see issue 55 of these Anzeigen) [8 April 1809, p. 311 of this volume] and the ephemeris Dr. \textsc{Schumacher} calculated from them (Monatl. Corresp., at the place cited). Since then the weather has yet to allow any further confirmation.
\clearpage
%
\pdfbookmark[1]{Gauss to von Lindenau (23 February 1810)}{en-lindenau1810feb23}
\begingroup
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\clearpage\fancyhead[L]{\small GAUSS TO VON LINDENAU.}\SourceLeaf{321}

\begin{center}\textbf{GAUSS TO VON LINDENAU.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXI. pp. 276\,..\,280. March 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, 23 Feb. 1810.\end{flushright}

\par\indent ---\enspace---\enspace--- I have just finished some calculations on the last two oppositions of Pallas. I had the results printed in no. 32 of the Göttinger gelehrte Zeitungen [p. 317 of this volume], and I am sending them to you here. ---\enspace---

I have already derived some further results about the elements from these calculations, and I am now working on a few more calculations on the subject. I plan to make this into a paper for our Society, along with an account of several techniques I have used for many years in applying the method (\emph{des moindres carrés}) developed in Section 3 of Book 2 of my \emph{Theoria}. I will send you an excerpt as soon as the work is finished.

I am including our local observations of \emph{Vesta}, all made by Professor \textsc{Harding} with the mural quadrant.

\Needspace{12\baselineskip}\begin{center}\emph{Observations of Vesta.}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1810 & \shortstack{Mean time\\in Göttingen} & \shortstack{Apparent R.A.\\of Vesta} & \shortstack{Apparent northern\\declination}\\
January 13 & $11^{\text{u}}\;1^{\text{m}}\;27^{\text{s}}7$ & $98^{\circ}\;5^{\prime}\;44^{\prime\prime}5$ & $23^{\circ}\;19^{\prime}\;17^{\prime\prime}6$\\
15 & $10\;51\;30.1$ & $97\;34\;57.0$ & $23\;26\;14.3$\\
28 & $9\;49\;13.7$ & $94\;46\;15.2$ & $24\;7\;33.7$\\
February 2 & $9\;26\;32.7$ & $94\;0\;51.3$ & $24\;20\;51.7$\\
3 & $9\;22\;7.4$ & $93\;53\;19.2$ & $24\;23\;37.8$\\
6 & $9\;8\;56.1$ & $93\;32\;33.2$ & $24\;31\;1.9$\\
\end{tabular}\end{center}

\Needspace{21\baselineskip}\par\indent Here are also our observations of the occultation of Jupiter on 8 February. The emersions are quite uncertain because the Moon was very low.

\Needspace{17\baselineskip}\begin{center}\emph{Immersions.}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.0}\begin{tabular}{lrl}
1. satellite & $8^{\text{u}}\;58^{\text{m}}\;2^{\text{s}}9$ & \textsc{Harding}\\
 & $3.3$ & \textsc{Gauss}\\
2. satellite & $8\;58\;26.2$ & G.\\
 & $28.7$ & H.\\
$\Jupiter$ I. R. & $9\;0\;16.4$ & H.\\
 & $17.4$ & G.\\
$\Jupiter$ II. R. & $9\;2\;26.0$ & G.\\
 & $26.7$ & H.\\
3. satellite & $9\;7\;55.5$ & G.\\
 & $56.4$ & H.\\
4. satellite & $9\;14\;35.3$ & H.\\
 & $37.0$ & G.\\
\end{tabular}\end{center}
\Needspace{9\baselineskip}\begin{center}\emph{Emersions.}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.0}\begin{tabular}{lrl}
1. satellite & $9^{\text{u}}\;30^{\text{m}}\;59^{\text{s}}$ & \textsc{Gauss} already emerged\\
$\Jupiter$ I. R. & $9\;33\;37.9$ & H.\\
II. R. & $9\;35\;19.6$ & G.\\
 & $36.1$ & H.\\
3. satellite & $9\;43\;39.3$ & H.\\
\end{tabular}\end{center}

\par\indent I am much obliged to Mr. \textsc{Oriani} for noting the misprints in my Theoria. He is quite right that on p. 129 I forgot to add that $B, B^{\prime}, B^{\prime\prime} = 0$ must be assumed
\SourceLeaf{322} if the condition equation under which equation [7] is unusable is to take the form given there. It is clear, moreover, that even when $B, B^{\prime}, B^{\prime\prime}=0$ does not hold, equation [7] can still be unusable if the twelve-term expression that \textsc{Oriani} developed happens to become $=0$ or very small. It had already occurred to me that \textsc{Euler} had found the theorem from which the fine theorem I attributed to \textsc{La Place} can be derived very easily. By then, however, the passage on p. 212 had already been printed. I chose to leave it out of the errata, because at least \textsc{La Place} was the first to state that theorem in the form used there. I had already noted most of the misprints reported by \textsc{Oriani}. Here are three others he missed:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrlrlllll}
P. & 1 & Line & 4 & from bottom & for & inversa & read & composita\\
--- & 65 & --- & 2 & --- & --- & $\cos\theta$. & read & $\cos\zeta$\\
--- & 195 & --- & 16 &  & --- & $\lambda^{\prime\prime\prime}$ & read & $=\lambda^{\prime\prime\prime}$.\\
\end{tabular}\end{center}

\par\indent I cannot find the misprint $380^{\circ}$ for $180^{\circ}$ on p. 4 in my copy. In place of the two misprints on p. 83, one could give a single correction, namely $\zeta+45$ in place of $\zeta-45^{\circ}$.
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (24 February 1810)}{en-pallas1810feb24}
\clearpage\fancyhead[L]{\small PALLAS.}

\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 32. pp. 305\,..\,308. 24 February 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In 1808 \emph{Pallas} had been observed at only a few observatories, and only imperfectly. No revision of the elements had therefore been possible since 1807. At our observatory the planet’s extreme faintness made any observations with the mural quadrant impossible. The few observations made with the ring micrometer could make no claim to great accuracy, owing to particular circumstances. At the Seeberg observatory, Mr. \textsc{von Lindenau} did observe the planet with the transit instrument with his usual precision, but declinations could not be observed there either. The determinations made with the equatorial sector in Milan begin only on 22 August, so they could hardly be used for that opposition. Only through the Astronomical Yearbook for 1812 did a few complete observations by Mr. \textsc{David} in Prague around the time of opposition become known. Professor \textsc{Gauss} used their declinations together with the right ascensions determined at the Seeberg observatory to derive the opposition. Unfortunately, examination of the Prague observations showed poor agreement. For example, the different declinations yield results that differ by nearly one minute. Since there were no better declinations, the available ones had to be used as well as possible. The following result was thus obtained for the 1808 opposition, the fifth observed so far.

\begin{center}Opposition of Pallas, 26 July 1808.\\$21^{\text{u}}\;17^{\text{m}}\;32^{\text{s}}$ Göttingen meridian\par True longitude .\;.\;.\;.\;.\; $304^{\circ}\;2^{\prime}\;59^{\prime\prime}7$\par True geocentric latitude\quad $37\;33\;54$ north\end{center}

\Needspace{26\baselineskip}\SourceLeaf{323}\par\indent In 1809 the observations of Pallas made at our observatory (see Gel. Anz. 1809, p. 1348) [26 Aug. 1809, p. 314 of this volume] seem to have been the earliest. From other observatories, Professor \textsc{Gauss} received a valuable series of Seeberg and Paris meridian observations through the kindness of Mr. \textsc{von Lindenau} and Mr. \textsc{Bouvard}. We give the Paris observations below, as they would otherwise become known only after a few years. Professor \textsc{Gauss} himself added the mean times, which Mr. \textsc{Bouvard} had not supplied.

\Needspace{18\baselineskip}\begin{center}\emph{Observations of Pallas at Paris.}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.0}\begin{tabular}{lrrr}
1809 & Mean time & \shortstack{Apparent right\\ascension} & \shortstack{Apparent southern\\declination}\\
Sept. 12 & $12^{\text{u}}\;51^{\text{m}}\;39^{\text{s}}6$ & $4^{\circ}\;30^{\prime}\;25^{\prime\prime}80$ & $4^{\circ}\;20^{\prime}\;10^{\prime\prime}4$\\
15 & $12\;37\;41.7$ & $3\;57\;48.75$ & $5\;5\;16.4$\\
28 & $11\;36\;52.6$ & $1\;31\;50.25$ & $8\;20\;23.4$\\
29 & $11\;32\;11.1$ & $1\;20\;24.30$ & $8\;34\;57.3$\\
Oct. 2 & $11\;18\;7.1$ & $0\;46\;15.30$ & $9\;18\;22.5$\\
5 & $11\;4\;5.9$ & $0\;12\;35.25$ & $10\;0\;21.0$\\
6 & $10\;59\;25.5$ & $0\;1\;37.50$ & $10\;14\;6.9$\\
7 & $10\;54\;46.2$ & $359\;50\;44.55$ & $10\;27\;36.8$\\
8 & $10\;50\;7.1$ & $359\;39\;54.90$ & $10\;40\;1.5$\\
9 & $10\;45\;28.7$ & $359\;29\;16.50$ & $10\;54\;5.5$\\
13 & $10\;27\;2.2$ & $358\;48\;26.25$ & $11\;54\;59.5$\\
\end{tabular}\end{center}

\par\indent The numbers printed here agree exactly with those in Mr. \textsc{Bouvard}’s letter. Analysis of this determination has shown, however, that the right ascension for 12 September is about $1^{\prime}\,15^{\prime\prime}$ of arc too large (the right ascensions were given in time only), that the declination for 8 October is 1 minute too small, and that the declination for 13 October is 10 minutes too large. These observations give the following determinations for the sixth opposition of Pallas.

\begin{center}Time of opposition, 22 Sept. 1809.\\$16^{\text{u}}\;10^{\text{m}}\;20^{\text{s}}$ Göttingen meridian\par True longitude of Pallas .\;.\; $359^{\circ}\;40^{\prime}\;4^{\prime\prime}4$\par True geocentric latitude ,\quad $7\;22\;10.1$ south\end{center}

\par\indent The results Professor \textsc{Gauss} derived from these two oppositions in conjunction with the four earlier ones will be published on another occasion.

As we did last year, we also print here a list recently sent to us for publication. It gives some stellar occultations visible in 1810 that the astronomical ephemerides either leave out or give incorrectly. Mr. \textsc{Wisniewsky} calculated them in advance for the meridian and horizon of Berlin. --- ---
\clearpage
%
\pdfbookmark[1]{Excerpt from a Letter (17 August 1810)}{en-gaussexcerpt1810aug}
\clearpage\fancyhead[L]{\small EXCERPT FROM A LETTER.}\hypertarget{native-323-lower}{}\label{native-323-lower}

\begin{center}\textbf{EXCERPT FROM A LETTER BY PROFESSOR GAUSS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XVIII. pp. 289. 290. September 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, 17 August 1810.\end{flushright}

\par\indent ---\enspace---\enspace--- You will already know that our king has now ordered work to continue on our new observatory and with truly royal generosity has granted 200000 francs for it
\SourceLeaf{324}I hope that if you come to see us this autumn, you will find that work has already resumed.

On 8 August I was in Münden, partly to find out how travel affected the rate of our chronometer. The weather, however, was very unfavorable, and between 10 and 11 in the morning I could obtain only a few poor measurements of the Sun's altitude. At noon the Sun was completely hidden, and only after 1 o'clock did I obtain some reliable altitudes. From these, together with some equally good ones taken around 6 o'clock, I found the altitude of the pole to be $51^{\circ}\ 25^{\prime}\ 22^{\prime\prime}$ and the difference in longitude from \emph{Göttingen} to be $1^{\text{m}}9^{\text{s}}3$ west, measured in time. The chronometer performed excellently, and its daily rate from 7\,..\,9 August was $0^{\text{s}}1$, the same as before. Since my solar altitudes were taken so far from noon, I will reserve judgment on the accuracy of my determination until I have a chance to repeat it. I must point out, however, that my nine solar altitudes agree well with one another. My observing site was the so-called \emph{Freitagswerder}, at the confluence of the \emph{Fulda} and the \emph{Werra}, just north of the town. In 1794 Professor \textsc{Seyffer} found the altitude of the pole to be $51^{\circ}\ 26^{\prime}\ 52^{\prime\prime}$ at a spot probably a little farther \emph{south}, though he used only a single altitude.
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (2 September 1810)}{en-bode1810sep}
\clearpage\fancyhead[L]{\small GAUSS TO BODE.}

\begin{center}\textbf{GAUSS TO BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1813. pp. 236\,..\,238. Berlin 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, 2 September 1810.\end{flushright}

\par\indent ---\enspace---\enspace---

\par\indent The elements used to calculate this ephemeris [of Pallas for 16 Sept. 1810 to 1 July 1811 by \textsc{Gauss}] are based only on the last 4 oppositions and will be sufficient to find the planet this time. Some time ago, however, I also calculated the elements that agree as closely as possible with all 6 oppositions observed so far and can now serve as the most suitable basis for calculating the perturbations. The perturbations are now beginning to show up quite clearly. I will shortly submit a memoir on these calculations to our Society of Sciences. You will already know that our government intends to do a great deal for astronomy 200000 francs are to be spent on building the new observatory. Professor \textsc{Harding} has received a grant of 4000 francs for a trip to Paris to fill in the gaps in the Histoire céleste there and complete his star charts.

I greatly value the honor recently shown me by my admission to your Academy of Sciences.
\clearpage
%
\pdfbookmark[1]{New Elements of Pallas (October 1810)}{en-pallaselements1810oct}
\clearpage\fancyhead[L]{\small NEW ELEMENTS OF PALLAS.}\SourceLeaf{325}

\begin{center}\textbf{NEW ELEMENTS OF PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXII. pp. 400\,..\,403. October 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Of the new planets, \emph{Pallas} will be the first to become visible and will be quite bright because it will be so close to Earth. In our northern regions its brightness might be reduced only by its large southern declination. We therefore hasten to share with our readers the ephemeris of its motion recently calculated by Professor \textsc{Gauss}. At the beginning of November it will probably already be possible to observe the planet on the meridian.

The elements on which the following ephemeris is based were derived from the oppositions of 1805, 7, 8 and 9. They are given below.

\Needspace{14\baselineskip}\begin{center}\emph{Göttingen meridian.}\par\medskip\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Mean longitude 1803 & .\;.\;. & $221^{\circ}\;23^{\prime}\;24^{\prime\prime}6$\\
mean daily motion &  & $770^{\prime\prime}9365$\\
1803 perihelion & .\;.\;.\;. & $120^{\circ}\;58^{\prime}\;4^{\prime\prime}8$\\
--- $\AscendingNode$ & .\;.\;.\;.\;.\;. & $172\;27\;52.4$\\
Inclination & .\;.\;,\;.\;.\;.\;. & $34^{\circ}\;36^{\prime}\;49^{\prime\prime}4$\\
Eccentricity & .\;.\;.\;.\;. & $0.2446335$\\
Log. semimajor axis & .\;.\;.\;. & $0.4420473$\\
\end{tabular}\end{center}

\par\indent [The motion of Pallas in 1810 and 1811 is given for midnight in Göttingen at four-day intervals, R.A. and decl. in minutes log. dist. from Earth to four decimal places]
\clearpage
%
\pdfbookmark[1]{Pallas (December 1810)}{en-pallas1810dec}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-325-lower}{}\label{native-325-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXII. pp. 591\,..\,595. December 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent “I hasten to share some important news with you, my dearest friend,” wrote Professor \textsc{Gauss}. “I wrote to you recently that I was calculating the perturbations that Pallas had undergone owing to Jupiter in the years 1803\,..\,1811. In the paper I have mentioned to you several times, I showed how poorly purely elliptic elements can represent all six oppositions observed so far. I finished the work on those perturbations a few days ago. It was therefore immensely satisfying to find that, once those perturbations were taken into account, all six oppositions could be reconciled more closely than I had expected. Here is the table of discrepancies:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}
\noindent (As is well known, the latitude for 1808 was determined very poorly.)

\SourceLeaf{326}\par\indent “Since the elements had changed \emph{very substantially} at the heliocentric conjunction with Jupiter in 1809, I was curious to see how far off my ephemeris in the October issue of the \emph{Monatl. Corresp.} might be. So I used my new results to calculate a position, taking the perturbations into account. For noon in Göttingen on 9 January 1811, I found

{\fontsize{10}{12}\selectfont\[%
\]}

\noindent I have just calculated a second position, for noon in Göttingen on 26 October 1810

{\fontsize{10}{12}\selectfont\[%
\]}

\Needspace{15\baselineskip}\noindent If you would like to calculate individual positions yourself, you can use the following elements:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Before sending this, I can add one more position, for noon in Göttingen on 15 Dec. 1810.

{\fontsize{10}{12}\selectfont\[%
\]}

\par\indent “I now ask you to use the first clear night to look for Pallas. It has been impossible here so far. You can easily imagine how impatiently I await confirmation of this remarkable result, which has never occurred before with the new planets.

\par\indent “The correction to the ephemeris in the October issue, obtained by interpolation, is as follows:
\Needspace{12\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Such remarkable results and the wish of our most esteemed friend were enough to prompt us to search for Pallas as diligently as we could. Unfortunately, the sky had been extremely unfavorable for six weeks, and this frustrated almost all our efforts. On 18 December it cleared a little. At two in the morning we saw three stars in the field of the telescope of the parallactic instrument. One of them was very probably Pallas, but a definite observation became impossible when the sky soon clouded over again. We could find no position for any of those three stars, either in \emph{Piazzi} or in the \emph{Histoire céleste}. On 19 De\SourceLeaf{327}cember we finally made a meridian observation. Exactly where the corrected ephemeris placed Pallas, we observed a star of magnitude 7...8 that was very probably Pallas.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1809 & \shortstack{mean\\Seeberg time} & AR. app. $\Pallas$ & \shortstack{Southern\\declination}\\\hline
19 December & $16^{\text{u}}\;9^{\text{m}}\;7^{\text{s}}3$ & $150^{\circ}\;20^{\prime}\;13^{\prime\prime}5$ & $22^{\circ}\;58^{\prime\prime}7$\\
\end{tabular}\end{center}

\par\indent The declination could of course be observed only with the transit instrument and is uncertain at the level of a minute. The right ascension, however, is accurate and agrees exceedingly well with the corrected determination. Pallas was quite invisible in the telescope of the quadrant. A small star close to Pallas, whose position we found to be
\[\text{AR. }149^{\prime\prime}\;28^{\prime}\;36^{\prime\prime}.\quad\text{Southern decl. }21^{\circ}\;59^{\prime}\]
\noindent had remained in exactly the same position. We hesitated to tell Professor \textsc{Gauss} about this single observation, hoping that a second one would soon let us confirm that it really was Pallas. Unfortunately the sky has denied us that pleasure so far, so we are sending him our presumed position for Pallas. \textsc{Gauss}, who shares our conjecture, wrote back as follows:

\par\indent “I am very pleased that my calculation of the perturbations of Pallas has paid off so well. The weather has so far made it impossible for me to look for the planet, but I no longer doubt that the star you observed was Pallas. \textsc{Harding} has no star at that spot on his chart, but he has marked the other one that you also saw on 18 Dec., although it does not appear in the \emph{Histoire céleste}.”
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (14 January 1811)}{en-pallas1811jan}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-327-lower}{}\label{native-327-lower}
\GaussNewcommand{\ObservedDeclinationMark}{\hbox{\vrule width0pt height6.625000bp depth0pt\pdfliteral{q 0 g 0.333333 6.625000 m 0.333333 3.791667 l 0.166667 3.750000 l 0.125000 3.541667 l 0.000000 3.541667 l 0.000000 3.041667 l 0.125000 3.041667 l 0.166667 2.875000 l 0.333333 2.833333 l 0.333333 0.916667 l 0.166667 0.875000 l 0.166667 0.166667 l 0.291667 0.166667 l 0.333333 0.000000 l 0.833333 0.000000 l 0.875000 0.166667 l 1.041667 0.166667 l 1.041667 0.875000 l 0.833333 0.916667 l 0.833333 2.833333 l 1.041667 2.875000 l 1.083333 3.041667 l 3.000000 3.041667 l 3.041667 2.875000 l 3.541667 2.875000 l 3.583333 3.041667 l 3.916667 3.041667 l 3.916667 3.208333 l 4.083333 3.250000 l 4.083333 3.375000 l 4.250000 3.416667 l 4.250000 3.541667 l 4.083333 3.583333 l 4.083333 3.750000 l 1.416667 3.750000 l 1.375000 3.541667 l 1.083333 3.541667 l 1.041667 3.750000 l 0.833333 3.791667 l 0.833333 6.083333 l 1.041667 6.125000 l 1.041667 6.458333 l 0.875000 6.458333 l 0.833333 6.625000 l h f* Q}\kern4.250000bp}}

\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issues 8 and 9. pp. 73\,..\,77. 14 Jan. 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In issue 198 of our Learned Notices last year [p. 61 of this volume], we reported on an investigation by Professor \textsc{Gauss} into the six oppositions of Pallas observed so far, which can no longer be represented by purely elliptic motion. Convinced that the increasing discrepancies were due to the perturbations of Pallas, especially those caused by Jupiter, Professor \textsc{Gauss} began calculating the perturbations due to Jupiter over the years 1803..1811 as early as last October. He wanted to see how much closer the agreement among the oppositions would be once these perturbations were applied. He also wanted to prepare for the future development of the general theory of these perturbations. This delicate and difficult work yielded a result as satisfactory as one could scarcely have expected. All six oppositions could be brought into agreement to within a few seconds in both longitude and latitude. Since Pallas was due to become visible again toward the end of 1810, it seemed worth determining in advance \SourceLeaf{328}how much the improved theory of the planet, which accounts for Jupiter’s perturbations, would alter the ephemeris for this next appearance calculated from purely elliptic elements. This was all the more interesting because Jupiter’s influence had been particularly strong at the heliocentric conjunction of 1809 and had altered the elements quite considerably. In particular, the eccentricity and mean motion had decreased sharply, the mean distance had increased, and the line of apsides had receded. The calculation showed a change in the ephemeris far greater than in any of the preceding years. Toward the end of October the right ascension was \emph{three quarters of a degree} smaller, and the southern declination \emph{six minutes} greater, than in the ephemeris printed in the October 1810 issue of the Monatl. Corresp. These differences continued to grow, as the following table shows.
\Needspace{15\baselineskip}
\begin{center}Correction to the ephemeris of Pallas for the perturbations:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llrr|r|r}
 &  &  &  & \shortstack{Right\\ascension} & Declination\\\hline
1810. & Oct. & 26 & $0^{\text{u}}$ & $-45^{\prime}$ & $+6^{\prime}$\\
 & Nov. & 7 & 12 & $-52$ & $+7$\\
 & --- & 20 & 0 & $-59$ & $+9$\\
 & Dec. & 2 & 12 & $-67$ & $+11$\\
 & --- & 15 & 0 & $-75$ & $+12$\\
 & --- & 27 & 12 & $-84$ & \SourceUncertain{\ObservedDeclinationMark}{\ensuremath{+}}\,$13$\\
1811 & Jan. & 9 & 0 & $-94$ & $+14$\\
 & --- & 21 & 12 & $-103$ & $+14$\\
 & Feb. & 3 & 0 & $-112$ & $+14$\\
\end{tabular}\end{center}

\par\indent So large a difference was of the utmost importance for finding Pallas, and Professor \textsc{Gauss} immediately communicated these results to several astronomers elsewhere, since the unusually unfavorable weather here prevented a search. To be quite sure in this important matter, however, Professor \textsc{Gauss} thought it best to repeat the entire calculation of the perturbations. Errors could easily have slipped in here and there in so lengthy a calculation, and the second calculation could be expected to yield still more reliable results simply because it could already use the improved theory as its basis. As it turned out, the differences were insignificant, amounting to only a few seconds. The agreement among the six oppositions remained just as good, and the necessary change to the ephemeris, apart from small details, remained just as large. To make it easier to judge the present agreement among the six oppositions and compare it with the large discrepancies obtained from purely elliptic elements (see our Notices, 1810, p. 1971) [p. 63 of this volume], we give the comparison here.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|r|r}
 & \multicolumn{2}{c}{Differences in}\\
 & \shortstack{mean\\longitude} & \shortstack{heliocentr.\\latitude}\\\hline
1803 & $+7^{\prime\prime}3$ & $+1^{\prime\prime}6$\\
1804 & $-6.8$ & $-4.0$\\
1805 & $+1.5$ & $-4.1$\\
1807 & $-3.3$ & $-3.8$\\
1808 & $-3.9$ & $-16.9$\\
1809 & $+5.0$ & $+3.5$\\
\end{tabular}\end{center}

\SourceLeaf{329}\par\indent As is well known, the latitude for 1808 was poorly observed. This warrants the conclusion that the perturbations of the motion of Pallas caused by the other planets, especially Saturn and Mars, are quite insignificant compared with those caused by Jupiter and may still be disregarded altogether for the time being.

The weather was also unfavorable to the astronomers elsewhere who had received these results. Only Mr. von \textsc{Lindenau} observed a small star with the transit instrument at the Seeberg observatory on 19 Dec.
\[\begin{gathered}16^{\text{u}}\;9^{\text{m}}\;7^{\text{s}}1\ \text{mean time}\quad\text{Right asc. }150^{\circ}\;20^{\prime}\;12^{\prime\prime}45\\\text{estimated declination }20^{\circ}\;58^{\prime}\text{ S}\end{gathered}\]
{\rightskip=0pt plus 1em \noindent This agreed to the minute with the position where Pallas had to be according to the corrected ephemeris. This single observation, however, which had yet to be confirmed, still gave no complete certainty that the star really was Pallas.\par}

\par\indent At this observatory, the night of 4 to 5 January was the first in nearly two months on which a search for Pallas was possible. As Professor \textsc{Gauss} could use only movable instruments, the moonlight and severe cold (11 degrees) made the search extremely difficult. Even so, Professor \textsc{Gauss} was rewarded for his efforts. He found Pallas again where he expected it from his corrected ephemeris and also managed to make a couple of comparisons with stars from the Histoire céleste. From these he derived the following position of the planet, subject to a more precise reduction later.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
1811 Mean time & Right ascension & Southern declination\\\hline
Jan. 4 $15^{\text{u}}\;4^{\text{m}}\;42^{\text{s}}$ & $151^{\circ}\;40^{\prime}\;5^{\prime\prime}$ & $22^{\circ}\;22^{\prime}\;36^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent The planet, incidentally, was still only of the 8th to 9th magnitude.

\Needspace{17\baselineskip}{\rightskip=0pt plus 1em \par\indent Astronomers elsewhere will easily find the planet using the correction to the ephemeris just given. Anyone wishing to extend the ephemeris or calculate it more precisely may use the following elements, which represent the planet’s present motion.\par}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoch of mean longitude\\on the Göttingen meridian 1811} & .\;. & $126^{\circ}\;33^{\prime}\;6^{\prime\prime}$\\
Longitude of perihelion & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $120\;55\;8$\\
Longitude of the ascending node & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $172\;32\;40$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $34\;35\;14$\\
Mean daily tropical motion & .\;.\;.\;.\;.\;.\;.\;,\;.\;. & $768^{\prime\prime}980$\\
Eccentricity & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.24160$\\
Logarithm of the semimajor axis & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.44278$\\
\end{tabular}\end{center}

\par\indent Professor \textsc{Gauss} believes that publishing these results without delay will be of service to practical astronomers who wish to observe Pallas. He reserves a full account of his work on the perturbations of Pallas for another occasion.
\clearpage
%
\pdfbookmark[1]{Gauss to von Lindenau (14 January 1811)}{en-lindenau1811jan}
\clearpage\fancyhead[L]{\small GAUSS TO VON LINDENAU.}\SourceLeaf{330}
\begin{center}\textbf{GAUSS TO VON LINDENAU.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXIII. pp. 97. 98. January 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 14 January 1811.\end{flushright}
\par\indent --- --- --- At this observatory, the night of 4 to 5 January was the first in nearly two months on which it was possible to try to find \emph{Pallas}. As I could use only movable instruments, the moonlight and severe cold (11$^{\circ}$ Réaum.) made the search extremely difficult. Even so, my efforts were rewarded. I found \emph{Pallas} where it had to be according to my corrected ephemeris and also managed to make a couple of comparisons with stars from the \emph{Histoire céleste}. From these I derived the following position of the planet, subject to a more precise reduction later.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1811 & Mean time & \shortstack{Right asc.\\of Pallas} & \shortstack{Southern\\declination}\\\hline
4 January & $15^{\text{u}}\;4^{\text{m}}\;42^{\text{s}}$ & $151^{\circ}\;40^{\prime}\;5^{\prime\prime}$ & $22^{\circ}\;22^{\prime}\;36^{\prime\prime}$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\par\indent My newly revised calculations of the perturbations have given me the following elements of \emph{Pallas}. They differ only slightly from those I last communicated to you (Dec. issue 1810, p. 592) [p. 321 of this volume].

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoch of mean longitude\\on the Göttingen meridian} & .\;.\;. & $126^{\circ}\;33^{\prime}\;6^{\prime\prime}$\\
Longitude of perihelion & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $120\;55\;8$\\
Longitude of the ascending node & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $172\;32\;40$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $34\;35\;14$\\
Mean daily tropical motion & .\;.\;.\;.\;.\;.\;.\;.\;. & $768.980$\\
Eccentricity & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.24160$\\
Logarithm of the semimajor axis & .\;.\;.\;.\;.\;.\;.\;.\;. & $0.44278$\\
\end{tabular}\end{center}

\par\indent Here is the calculated continuation of the ephemeris [from 3 Feb. to 12 April 1811].
\clearpage
%
\pdfbookmark[1]{Juno (10 June 1811)}{en-juno1811jun}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-330-lower}{}\label{native-330-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issues 92. 93. pp. 913\,..\,914. 10 June 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent The last news about Juno can be found in issue 136 of our Notices for 1808 [p. 305 of this volume]. It gives Professor \textsc{Gauss}’s observations of this planet at our observatory in 1808, the determination of its fourth opposition, and the eighth set of elements. The fifth opposition, which occurred in January 1810, was observed nowhere. This is the first time that the determination of an opposition of one of the four new planets has been lost through the collective neglect of all astronomers. It was all the more important to ensure that the \SourceLeaf{331}\emph{sixth} opposition, which fell in April of this year, did not also go unobserved. The few observations Professor \textsc{Gauss} made, using only the ring micrometer because the planet was so extremely faint, will therefore be all the more valuable, since by all appearances they will be the only observations made anywhere on this occasion. For comparison, $\varphi$ Librae and several other nearby stars from the Histoire céleste were used. The results below will still need a small correction once the positions of these stars are determined more precisely.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1811 & \shortstack{mean time\\in Göttingen} & \shortstack{Right\\ascension} & \shortstack{Southern\\declination}\\\hline
22 April & $9^{\text{u}}\;51^{\text{m}}\;35^{\text{s}}$ & $216^{\circ}\;41^{\prime}\;50^{\prime\prime}1$ & $0^{\circ}\;58^{\prime}\;16^{\prime\prime}$\\
24 & $10\;32\;55$ & $216\;17\;58.7$ & $0\;46\;50$\\
25 & $10\;19\;22$ & $216\;6\;3.6$ & $0\;40\;4$\\
26 & $10\;17\;30$ & $215\;54\;7.3$ & $0\;33\;51$\\
\end{tabular}\end{center}

\par\indent The declination on 22 April is doubtful, and the declination on 24 April is also less reliable than the next two, when the planet was in a more favorable position.

\Needspace{8\baselineskip}\par\indent From these observations Professor \textsc{Gauss} obtained the following result for the opposition.
\begin{center}1811, 24 April. $19^{\text{u}}\;20^{\text{m}}\;12^{\text{s}}$ mean time in Göttingen\\$214^{\circ}\;8^{\prime}\;48^{\prime\prime}3$ true heliocentric longitude\\$12\;55\;2.0$ true geocentric latitude, north\end{center}
\Needspace{20\baselineskip}\par\indent The large discrepancy between this position and the elements based on the first four oppositions now reveals, for Juno too, the effect of the perturbations caused especially by Jupiter. Calculating them for Juno will be as enormous a task as for Pallas. It is only right that this work should first be finished for Pallas, which was discovered earlier. Professor \textsc{Gauss} has therefore been content for the time being to base new elliptic elements on the oppositions of 1806, 1807, 1808, 1811. We give these elements below.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoch of mean longitude, 1811,\\Göttingen meridian} & .\;. & $177^{\circ}\;48^{\prime}\;1^{\prime\prime}8$\\
Mean daily tropical motion & .\;.\;.\;.\;.\;.\;.\;.\;.\;. & $813^{\prime\prime}2486$\\
Longitude of perihelion 1811 & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $53^{\circ}\;14^{\prime}\;32^{\prime\prime}4$\\
Longitude of the ascending node 1811 & .\;.\;.\;.\;.\;.\;.\;.\;.\;. & $171\;9\;13.5$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $13\;4\;27.0$\\
Eccentricity & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $=\sin14\;44\;9.1$\\
Logarithm of the semimajor axis & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.4265711.$\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Gauss to von Lindenau (3 August 1811)}{en-lindenau1811aug}
\clearpage\fancyhead[L]{\small GAUSS TO VON LINDENAU.}\hypertarget{native-331-lower}{}\label{native-331-lower}
\begin{center}\textbf{GAUSS TO VON LINDENAU.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXIV. pp. 180\,..\,182. August 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 3 August 1811.\end{flushright}
\Needspace{16\baselineskip}\par\indent In the last few days I have provisionally derived the following parabolic elements from Mr. \textsc{von Zach}’s observations of the comet, which you had sent to Professor \textsc{Harding}.
\SourceLeaf{332}
\begin{center}\fontsize{10}{12}\selectfont Perihelion passage 1811 Sept. 10\\$0^{\text{u}}\;51^{\text{m}}\;21^{\text{s}}$ Göttingen meridian.\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{15\baselineskip}\par\indent After the middle of this month one can already start looking for this remarkable celestial body in the northern sky. For that purpose I have calculated the following positions from the elements above.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{20\baselineskip}\par\indent These results can only be regarded as provisional, however, since the slow heliocentric motion so far (only $15^{\circ}$ from 11 April to 2 June) does not yet allow a very precise determination of the elements. The brightness, taking that at distance 1 from Earth and Sun as the unit, was as follows

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent and will be as follows

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Only around February will it become invisible in Aquarius. It may become visible there again in April or May, if its light is not too faint. For 2 July 1812 I made the following rough calculation.
\begin{center}R.A. $336^{\circ}$\quad Decl. $22^{\circ}$ S\quad Brightness $0.005$.\end{center}
\par\indent [Handwritten remark. From improved elements 1812 June $3.22^{\mathrm u}$ $337^{\circ}\,49^{\prime}$ --- $11^{\circ}\,41^{\prime}$ --- $0.5435$ $0.0057$.]

\par\indent I have now continued the calculations of the perturbations of \emph{Pallas} to the end of 1812. In a few days I hope to send you the ephemeris, which Mr. \textsc{Nicolai}, a very experienced young man, is now calculating.
\clearpage
%
\pdfbookmark[1]{Pallas. Comet. (17 August 1811)}{en-pallascomet1811aug}
\clearpage\fancyhead[L]{\small PALLAS. COMET.}\hypertarget{native-332-lower}{}\label{native-332-lower}
\begin{center}\textbf{PALLAS. COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 130. pp. 1289\,..\,1293. 17 August 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Issue 8 of our Notices this year [p. 322 of this volume] reported Professor \textsc{Gauss}’s work on the perturbations of Pallas since its discovery. It also gave the \SourceLeaf{333}first observation, made on 4 January at our observatory, which confirmed the results of that work with a precision we could scarcely have expected. The planet was too faint for meridian observations at our observatory, so observations here went no further. The only step taken was to notify astronomers elsewhere in good time, since they had more powerful instruments at their disposal. For the period of the opposition, which occurred in February, Professor \textsc{Gauss} thus received very valuable observations from five observatories, in Paris, Mannheim, Seeberg, Berlin and Hamburg. These formed the basis of his further investigations. The observations made at the Seeberg and Mannheim observatories by Messrs. \textsc{von Lindenau}, \textsc{Barry} and \textsc{Harding} have already appeared in the Monatliche Correspondenz. We give the rest here.

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Observations of Pallas in Paris, by Mr. \textsc{Bouvard}.


\end{center}

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Observations in Berlin, by Professor \textsc{Bode}.

%
\end{center}

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Observations in Hamburg, by Professor \textsc{Schumacher}.

%
\end{center}

\Needspace{8\baselineskip}\noindent From these observations Professor \textsc{Gauss} derived the following result for the opposition.
\begin{center}1811 Feb. 21. $19^{\mathrm u}\,25^{\mathrm m}\,31^{\mathrm s}$ mean time in Göttingen\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\par\indent The agreement of this opposition with the previous six, once the perturbations caused by Jupiter had been duly applied as Professor \textsc{Gauss} had worked them out, is truly admirable. After only a few extremely small corrections had been made to the elements determined before the planet was found again, the differences between observation and calculation were as follows.
\SourceLeaf{334}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Difference in

\begin{tabular}{c|c|c}
 & mean longitude & heliocentric latitude \\
\hline
1803 & $+8^{\prime\prime}7$ & $-1^{\prime\prime}1$ \\
1804 & $-7.0$ & $-10.2$ \\
1805 & $+1.4$ & $-3.5$ \\
1807 & $-1.2$ & $-2.4$ \\
1808 & $-3.1$ & $-21.4$ \\
1809 & $+4.5$ & $-2.1$ \\
1811 & $-2.2$ & $-12.1$ \\
\end{tabular}
\end{center}

\Needspace{21\baselineskip}\par\indent The calculation of the perturbations was then carried forward another year. Professor \textsc{Gauss} was helped in this laborious work by Mr. \textsc{Nicolai}, who applies himself here with great zeal to the mathematical sciences. Under Professor \textsc{Gauss}’s supervision he carried out the greater part of the numerical calculations with as much diligence as skill. According to the results of these calculations, the motion of Pallas around the time of next year’s opposition can be represented by the following elliptic elements, which already include the perturbations.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoch of mean longitude, 10 June 1812, noon\\at the Göttingen meridian} & . & $239^{\circ}\,4^{\prime}\,46^{\prime\prime}1$\\
Longitude of perihelion for the same time &  & $121\;0\;48.5$\\
Longitude of the ascending node & . & $172\;32\;44.5$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;. & $34^{\circ}\,34^{\prime}\,54^{\prime\prime}7$\\
Mean daily tropical motion &  & $768^{\prime\prime}5746$\\
Eccentricity & .\;.\;.\;.\;.\;. & $=\sin13^{\circ}\,59^{\prime}\,1^{\prime\prime}8$\\
Logarithm of the semimajor axis & . & $0.4429321$\\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\par\indent Mr. \textsc{Nicolai} has also used these same elements to calculate an ephemeris for the apparition of Pallas in 1812. It is too long to include here and will be printed in the Monatl. Correspondenz and the Astronom. Jahrbuch. We give only the next opposition (the eighth), which Mr. \textsc{Nicolai} also calculated \emph{in advance}. In due course it can serve to test the accuracy of our results.
\begin{center}1812 June 10. $3^{\mathrm u}\,32^{\mathrm m}$ mean time in Göttingen.\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Heliocentric longitude of Pallas & .\;.\;.\;.\;.\;.\;.\;. & $259^{\circ}\,28^{\prime}\,53^{\prime\prime}$\\
Heliocentric latitude, north & .\;.\;.\;.\;.\;.\;.\;. & $34\;32\;37$\\
Geocentric latitude & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $48\;16\;36$\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\shortstack[l]{Logarithm of the distance of Pallas\\from the Sun} & $0.504259$\\
\shortstack[l]{Logarithm of the distance of Pallas\\from Earth} & $0.384915$\\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\par\indent We take this opportunity to add the parabolic elements of the comet discovered by \textsc{Flaugergues} in March of this year. Professor \textsc{Gauss} has just calculated them provisionally from some observations Mr. von \textsc{Zach} made in Marseille. They may make it easier to find this remarkable comet again toward the end of August.
\begin{center}Perihelion passage 1811 Sept. 10. $0^{\mathrm u}\,51^{\mathrm m}$\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Longitude of perihelion & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73^{\circ}\,14^{\prime}\,35^{\prime\prime}$\\
Logarithm of the least distance & .\;.\;.\;.\;.\;.\;. & $9.99153$\\
Longitude of the ascending node & .\;.\;.\;.\;.\;.\;.\;. & $141^{\circ}\,4^{\prime}\,59^{\prime\prime}$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;48\;2$\\
\emph{Retrograde} motion &  & \\
\end{tabular}\end{center}

\SourceLeaf{335}\Needspace{12\baselineskip}\par\indent The following positions were calculated from these elements.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|cc|c}
Midnight & Right ascension & Northern declination & Brightness \\
\hline
1811 Aug. 11 & $142^{\circ}\,43^{\prime}$ & $29^{\circ}\,54^{\prime}$ & $0.194$ \\
\phantom{1811 }\phantom{Aug. }26 & $152\;\;19$ & $36\;\;15$ & $0.294$ \\
Sept. 10 & $167\;\;34$ & $43\;\;14$ & $0.434$ \\
\phantom{Sept. }25 & $194\;\;22$ & $48\;\;35$ & $0.576$ \\
Oct. 10 & $232\;\;28$ & $44\;\;52$ & $0.595$ \\
\end{tabular}
\end{center}

\par\indent On the same scale the brightness (assuming that the comet receives its light solely from the Sun) was $0.035$ on 11 April and $0.052$ on 2 June. At the beginning of October it will therefore be 17 times as bright as on 11 April and will appear with exceptional brilliance in the northern sky. It will then pass through the constellations Hercules and Aquila as its light fades, and it will become invisible in Aquarius at the beginning of next year. If its steadily fading light has by then remained strong enough, it may become visible once more in Aquarius in April and may still be followed for quite some time with very powerful telescopes. Even if this proves impossible, its outstanding brilliance this autumn and its long period of visibility, which will surely amount to nearly ten months, will make it one of the most remarkable phenomena in the annals of cometography.
\clearpage
%
\pdfbookmark[1]{Juno (August 1811)}{en-juno1811aug}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-335-lower}{}\label{native-335-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXIV. pp. 186\,..\,188. August 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In the September 1808 issue of this journal [p. 307 of this volume] we gave our readers the elements of \emph{Juno}, which Professor \textsc{Gauss} had revised for the eighth time. Since then another revision had hardly been practicable, as the fifth opposition of \emph{Juno}, which occurred in January 1810, was observed nowhere. It was therefore all the more important not to miss this year’s opposition in April. The planet was so unusually faint that observing it was especially difficult, and Professor \textsc{Gauss} is probably the only one who succeeded in observing this opposition. Here the planet was never visible, even with the high light-gathering power of the Seeberg observatory’s meridian telescope. This makes the few observations that Professor \textsc{Gauss} was able to make with the ring micrometer alone all the more valuable, given the planet’s extreme faintness. For comparison the stars used were $\varphi$ Librae and several other nearby stars from the \emph{Histoire céleste}. Once their positions are determined more precisely, the following results will still need a small correction.
\Needspace{10\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 & \shortstack{Mean time\\in Göttingen} & \shortstack{Right\\ascension} & \shortstack{Southern\\declination} \\
\hline
April 22 & $9^{\mathrm u}\,51^{\mathrm m}\,35^{\mathrm s}$ & $216^{\circ}\,41^{\prime}\,50^{\prime\prime}1$ & $0^{\circ}\,58^{\prime}\,16^{\prime\prime}$ \\
\phantom{April }24 & $10\;\;32\;\;55$ & $216\;\;17\;\;58.7$ & $0\;\;46\;\;50$ \\
\phantom{April }25 & $10\;\;19\;\;22$ & $216\;\;6\;\;3.6$ & $0\;\;40\;\;4$ \\
\phantom{April }26 & $10\;\;17\;\;30$ & $215\;\;54\;\;7.3$ & $0\;\;33\;\;51$ \\
\end{tabular}
\end{center}

\SourceLeaf{336}\Needspace{12\baselineskip}\par\indent The declination on 22 April is doubtful, and the one on 24 April is also less reliable than the two that follow, when the planet was in a more favorable position. From these observations Professor \textsc{Gauss} found the following result for the opposition.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l}
$\Opposition$ 1811. 24 April $19^{\mathrm u}\,20^{\mathrm m}\,12^{\mathrm s}$ Mean time in Göttingen \\
$214^{\circ}\,8^{\prime}\,48^{\prime\prime}3$ true heliocentric longitude \\
$12\;\;55\;\;2.0$ true geocentric latitude, north \\
\end{tabular}
\end{center}

\Needspace{20\baselineskip}\par\indent The large discrepancy between this position and the elements based on the first four oppositions now reveals in Juno too the effect of the perturbations caused particularly by \emph{Jupiter}. Calculating them for Juno will be as enormous a task as for Pallas. It is only fair that the work should first be finished for Pallas, which was discovered earlier. For the time being, therefore, Professor \textsc{Gauss} has been content to base new elliptic elements on the oppositions of 1806, 1807, 1808, 1811. We give them below.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoch of mean longitude 1811\\Göttingen meridian} & .\;.\;.\;.\;. & $177^{\circ}\,48^{\prime}\,1^{\prime\prime}8$\\
Mean daily tropical motion &  & $813^{\prime\prime}2486$\\
Longitude of perihelion 1811 & .\;.\;. & $53^{\circ}\,14^{\prime}\,32^{\prime\prime}4$\\
Longitude of the ascending node 1811 &  & $171^{\circ}\,9^{\prime}\,13^{\prime\prime}5$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;. & $13\;4\;27.0$\\
Eccentricity & .\;.\;.\;.\;.\;. & $=\mathrm{Sin}\;14\;44\;9.1$\\
Logarithm of the semimajor axis &  & $=0.4265711.$\\
\end{tabular}\end{center}

\par\indent Using these elements, Mr. \textsc{Wachter}, a skilled pupil of Professor \textsc{Gauss}, calculated the following ephemeris for the motion of \emph{Juno} in 1812. [from 23 Feb. to 5 Nov.]
\clearpage
%
\pdfbookmark[1]{Pallas (10 February and 29 August 1811)}{en-pallas1811letters}
\begingroup
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-336-lower}{}\label{native-336-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch for 1814. pp. 246\,..\,249. Berlin 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 10 February 1811.\end{flushright}
\par\indent On 14 January of this year I had a short report on the perturbations of Pallas by Jupiter printed in our learned Notices. Of course this is still short of the \emph{general} theory of those perturbations, which will take much more work if it is to do everything one could wish for. I have already made a start on it, though there is no hurry yet, because I can carry on treating the perturbations as I did in my recent work for many more years. As soon as this year’s opposition has been observed, I will carry on with the work, perhaps then treating Juno and Vesta in a similar way as well. I ask you to observe the coming $\Opposition$ of Pallas carefully. To make this easier, here is the improved ephemeris, since the agreement of my new results has been fully confirmed.
\Needspace{14\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lll}
Feb. 11 & R.A. $148^{\circ}\,3^{\prime}$ & Decl. $15^{\circ}\,43^{\prime}$ S.\\
\phantom{Feb. }15 & $147\;\;20$ & $14\;\;16$\\
\phantom{Feb. }19 & $146\;\;37$ & $12\;\;42$\\
\phantom{Feb. }23 & $145\;\;55$ & $11\;\;3$\\
\phantom{Feb. }27 & $145\;\;17$ & $9\;\;19$\\
March \phantom{1}3 & R.A. $144^{\circ}\,43^{\prime}$ & Decl. $7^{\circ}\,32^{\prime}$ S.\\
\phantom{March }7 & $144\;\;13$ & $5\;\;44$\\
11 & $143\;\;49$ & $3\;\;57$\\
15 & $143\;\;31$ & $2\;\;11$\\
19 & $143\;\;20$ & $0\;\;29$\\
\end{tabular}\end{center}

\SourceLeaf{337}\Needspace{12\baselineskip}\par\indent Professor \textsc{Harding} made the following observations of Pallas in Mannheim.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 January 20 & $14^{\mathrm u}\,6^{\mathrm m}\,38^{\mathrm s}6$ & $151^{\circ}\,10^{\prime}\,36^{\prime\prime}2$ & $-21^{\circ}\,7^{\prime}\,39^{\prime\prime}7$ \\
\phantom{1811 January }21 & $14\;\;2\;\;18.1$ & $151\;\;4\;\;53.5$ & $-20\;\;57\;\;27.7$ \\
\phantom{1811 January }22 & $13\;\;57\;\;58.4$ & & $-20\;\;47\;\;51.7$ \\
\phantom{1811 January }23 & $13\;\;53\;\;38.6$ & $150\;\;52\;\;48.2$ & $-20\;\;37\;\;58.8$ \\
\phantom{1811 January }24 & $13\;\;49\;\;16.4$ & $150\;\;46\;\;0.6$ & $-20\;\;27\;\;9.7$ \\
\phantom{1811 January }25 & $13\;\;44\;\;53.0$ & $150\;\;39\;\;9.9$ & $-20\;\;16\;\;9.4$ \\
\end{tabular}
\end{center}

\par\indent The planet is now fairly bright, though Ceres, which is very close to the position given in its ephemeris, seemed to me to be a little brighter still.
\Needspace{18\baselineskip}\begin{flushright}Göttingen, 29 August 1811.\end{flushright}
\par\indent My dear friend, I have the pleasure of sending you the enclosed ephemerides for the next apparition of \emph{Pallas}, \emph{Juno} and \emph{Vesta}. Three skilled pupils of mine shared the calculation. You will find more about Pallas in issues 8 and 130 of the Göttingische Gelehrte Anzeigen [p. 327 of this volume]. Under my supervision Mr. \textsc{Nicolai} has now carried the calculation of Jupiter’s perturbation of Pallas forward another year, and he is now calculating the ephemeris for 1813. Further details about Juno are in issue 92 of our learned Notices [p. 325 of this volume.] The elements of Vesta are still provisional and will need a small improvement. In the meantime, here are the observations I made here with the mural quadrant.
\Needspace{9\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 May 20 & $12^{\mathrm u}\,27^{\mathrm m}\,45^{\prime\prime}1$ M.\,T. & $244^{\circ}\,42^{\prime}\,0^{\prime\prime}9$ & $-12^{\circ}\,28^{\prime}\,10^{\prime\prime}1$ \\
\phantom{1811 May }24 & $12\;\;8\;\;3.4$ & $243\;\;42\;\;26.1$ & $-12\;\;30\;\;1.8$ \\
\phantom{1811 May }25 & $12\;\;3\;\;7.6$ & $243\;\;27\;\;25.3$ & $-12\;\;30\;\;47.8$ \\
\phantom{1811 May }29 & $11\;\;43\;\;22.9$ & $242\;\;27\;\;0.7$ & $-12\;\;35$ \\
\phantom{1811 May }30 & $11\;\;38\;\;27.3$ & $242\;\;12\;\;3.0$ & $-12\;\;35\;\;52.8$ \\
\end{tabular}
\end{center}

\par\indent From these observations, all of which I consider good, I derived the opposition as follows. 1811 May 15. $12^{\mathrm u}\,44^{\mathrm m}\,30^{\mathrm s}$ mean time in Göttingen, $243^{\circ}\,48^{\prime}\,43^{\prime\prime}9$ true longitude, $8^{\circ}\,33^{\prime}\,59^{\prime\prime}5$ geocentric latitude, north. As for the changes that Dr. \textsc{Triesnecker} thought he should make to my results for some oppositions of Ceres, as reported in the Yearbook for 1813, I would make the following remarks.

\par\indent 1) As far as I have checked the calculation of the opposition for 1807 from the Milan observations, I have found no errors and must stand by my result, 3 May $8^{\mathrm u}\,42^{\mathrm m}\,28^{\mathrm s}$ Paris time and $222^{\circ}\,14^{\prime}\,9^{\prime\prime}1$ longitude. I will nevertheless repeat the whole calculation as soon as I have a chance to calculate the elements from the two oppositions of 1809 and 1811 (which have yet to be used).

\par\indent 2) Dr. \textsc{Triesnecker}’s conjecture that the geocentric latitude at the 1808 opposition should be changed from $12^{\circ}\,43^{\prime}\,44^{\prime\prime}8$ to $12^{\circ}\,45^{\prime}\,44^{\prime\prime}8$ is quite inadmissible. The longitude of the line of nodes likewise has to remain $80^{\circ}\,53^{\prime}\,23^{\prime\prime}$ and must on no account be taken to be $5^{\prime}$ greater. The sole reason Mr. Tr. was led to this conjecture was that with my perturbation tables the elements would otherwise agree less well with the latitude. But I am very surprised that he overlooked what I expressly pointed out. In calculating the latitudes I used the complete perturbation equations I later developed in place of my old tables. They have yet to appear in print, so I give them to you here as they were calculated in 1805.
\SourceLeaf{338}\Needspace{24\baselineskip}\begin{center}\emph{Perturbations of the latitude of Ceres by Jupiter.}

($\Jupiter$ mean longitude of $\Jupiter$, $\CeresReversed$ mean longitude of $\CeresReversed$)
\end{center}
\[
\begin{array}{l}
-9^{\prime\prime}65\,\sin(\Jupiter-74^{\circ}\,13^{\prime})\\
-14.17\,\sin(\CeresReversed-2\Jupiter+78^{\circ}\,35^{\prime})\\
+27.47\,\sin(2\CeresReversed-3\Jupiter+78\;35)\\
-4.62\,\sin(3\CeresReversed-4\Jupiter+78\;35)\\
+5.51\,\sin(2\CeresReversed-\Jupiter-78\;35)\\
+0.99\,\sin(3\CeresReversed-2\Jupiter-78\;35)\\
+1.91
\end{array}
\]
\[
\begin{array}{l}
+8.61\,\sin(\CeresReversed-\Jupiter+95\;26)\\
-10.31\,\sin(2\CeresReversed-2\Jupiter+94\;10)\\
-6^{\prime\prime}16\,\sin(3\CeresReversed-3\Jupiter+112^{\circ}\,26^{\prime})\\
-13.69\,\sin(2\Jupiter-57^{\circ}\,21^{\prime})\\
-6.77\,\sin(3\Jupiter-\CeresReversed-61\;25)\\
+4.30\,\sin(2\CeresReversed-4\Jupiter+72\;24)\\
-22.51\,\sin(3\CeresReversed-5\Jupiter+70\;27)\\
+1.65\,\sin(3\Jupiter-56^{\circ}\,9^{\prime})
\end{array}
\]
\par\indent The first six equations are the old ones with improvements, whereas the remaining nine, which can amount to one minute, are altogether new additions. It is therefore hardly surprising that taking them all into account changed the position of the node by $5^{\prime}$. — These 15 latitude equations are still bearable, but for Pallas I have over 40 that exceed $1^{\prime\prime}$.\par
\indent We first saw the comet again on 22 August, but Professor \textsc{Harding} only measured some of its distances from fixed stars this morning. They have yet to be reduced.
\clearpage
\endgroup
%
\pdfbookmark[1]{Comet (10 September 1811)}{en-comet1811sep10}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-338-lower}{}\label{native-338-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch for 1814. pp. 254\,..\,256. Berlin 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\GaussNewcommand{\ObservedNumeratorMark}{\hbox{\vrule width0pt height2.291667bp depth0pt\pdfliteral{q 0 g 1.208333 0.833333 m 1.083333 0.833333 l 1.041667 1.000000 l 0.708333 1.000000 l 0.708333 0.875000 l 0.541667 0.833333 l 0.541667 0.708333 l 0.375000 0.666667 l 0.333333 0.500000 l 0.000000 0.500000 l 0.000000 0.000000 l 0.500000 0.000000 l 0.541667 0.166667 l 0.875000 0.166667 l 0.875000 0.291667 l 1.041667 0.333333 l 1.041667 0.500000 l 1.208333 0.541667 l h 0.000000 2.083333 m 0.000000 1.958333 l 0.125000 1.958333 l 0.166667 1.791667 l 1.041667 1.791667 l 1.083333 1.583333 l 1.375000 1.583333 l 1.375000 2.083333 l 1.208333 2.125000 l 1.208333 2.291667 l 0.166667 2.291667 l 0.166667 2.125000 l h f* Q}\kern1.375000bp}}

\begin{flushright}Göttingen, 10 September 1811.\end{flushright}
\par\indent We first saw the comet here at dusk on 22 August, but the view from our observatory is restricted by the city, so we could only make observations starting in September. I used angular distances from fixed stars, which can be observed very well with the sextant mounted on a stand. It has not yet been possible to reduce all the observations made so far. Today I can give only the following three, which are based on distances from $\alpha$ Lyrae and $\alpha$ Aurigae.
\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent From these observations and new observations by Mr. von \textsc{Zach}, I have improved my provisional parabolic elements, printed in issue 130 of our learned Notices [p. 327 of this volume], as follows.
\Needspace{11\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}
\noindent Retrograde motion.

\Needspace{19\baselineskip}\SourceLeaf{339}\par\indent Using these elements, I have calculated the geocentric motion for the next 4 months, as shown below.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Because of very unfavorable weather, we saw little of the lunar eclipse on 2 September here, but the occultation of $\lambda$ \emph{Aquarii} that took place during the eclipse (given about 1 hour too early in the Yearbook) was observed very well. Both immersion and emersion took place at the eclipsed but still visible limb of the Moon. The latter could be observed all the better because one of my students had calculated the occultation in advance, so we were prepared for it.

\par\indent Immersion of $\lambda$ Aquarii, mean time $10^{\mathrm u}\,16^{\mathrm m}\,17^{\mathrm s}4$. Emersion $10^{\mathrm u}\,51^{\mathrm m}\,40^{\mathrm s}5$.

\par\indent As you requested, I also enclose a short supplement to my Theoria motus corporum coelestium.
\Needspace{16\baselineskip}\begin{center}\emph{Supplement to Articles 90 and 100 of the Theoria motus corporum coelestium, by the author.}\end{center}
\par\indent In solving the important problem of determining the elliptic or hyperbolic elements from two radius vectors and the angle between them, I have found it very helpful to use an auxiliary quantity, $\xi$ for the ellipse and $\zeta$ for the hyperbola. I appended a table for it to that work. The table was calculated from a continued fraction given there. Its full derivation is not given there, and I have yet to find an opportunity to develop the theory behind it, which is connected with other investigations. Some readers may therefore be glad to find here another way in which that auxiliary quantity could have been calculated just as conveniently.

\par\indent We have (Art. 90)
\[
\xi=x-\frac{5}{6}+\frac{10}{9X}=\frac{xX-\dfrac{5}{6}X+\dfrac{10}{9}}{X}
\]
\par\indent Substituting the series given there for $X$ readily transforms the numerator of this fraction into

\[
\begin{aligned}
&\frac{8}{105}xx\bigl(1+\frac{2\mathord{.}8}{9}x+\frac{3\mathord{.}8\mathord{.}10}{9\mathord{.}11}xx\\
&\qquad+\frac{4\mathord{.}8\mathord{.}10\mathord{.}12}{9\mathord{.}11\mathord{.}13}x^3+\frac{5\mathord{.}8\mathord{.}10\mathord{.}12\mathord{.}14}{9\mathord{.}11\mathord{.}13\mathord{.}15}x^4+\text{etc.}\bigr)
\end{aligned}
\]
\par\indent Thus if we write the series as
\[
1+\frac{2\mathord{.}8}{9}x+\frac{3\mathord{.}8\mathord{.}10}{9\mathord{.}11}xx+\text{etc.}=A
\]
\SourceLeaf{340}\noindent we get
\[
xX-\frac{5}{6}X+\frac{10}{9}=\frac{8}{105}Axx
\]
\[
X=\frac{\dfrac{4}{3}\bigl(1-\dfrac{12}{175}Axx\bigr)}{1-\dfrac{6}{5}x}
\]
\[
\xi=\frac{\dfrac{\mathord{\raisebox{7bp}{\SourceUncertain{\ObservedNumeratorMark}{\text{unidentified raised mark}}}\,}2}{35}Axx\bigl(1-\dfrac{6}{5}x\bigr)}{1-\dfrac{12}{175}Axx}
\]
\noindent This formula always allows us to calculate $\xi$ conveniently and reliably. For $\zeta$ we need only substitute $-z$ for $x$.

\Needspace{8\baselineskip}\par\indent I would only add that $A$ can be calculated even more conveniently by the following formula

\[
\begin{aligned}
A={}&(1-x)^{-\frac{3}{2}}\bigl(1+\frac{1\mathord{.}5}{2\mathord{.}9}x+\frac{1\mathord{.}3\mathord{.}5\mathord{.}7}{2\mathord{.}4\mathord{.}9\mathord{.}11}xx\\
&\qquad+\frac{1\mathord{.}3\mathord{.}5\mathord{.}5\mathord{.}7\mathord{.}9}{2\mathord{.}4\mathord{.}6\mathord{.}9\mathord{.}11\mathord{.}13}x^3+\text{etc.}\bigr)
\end{aligned}
\]
\noindent The derivation of this series from the preceding one, however, rests on considerations that cannot be set out here.
\clearpage
%
\pdfbookmark[1]{Comet (letters of 8 and 16 September 1811)}{en-comet1811septletters}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-340-lower}{}\label{native-340-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXIV. pp. 304\,..\,307. September 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent ---\;---\;--- Professor \textsc{Gauss} shared with us some interesting results of observation and calculation. We give the relevant passages from several of his letters. ---\;---\;--- Göttingen, 8 Sept. “I first saw the comet on 22 August, but the city severely limits the view north from the observatory, so I could not observe it until 3 September. I have tried to determine its position from angular distances measured with the sextant. With the fine stand you procured for us through the skilled instrument maker \textsc{Körner} in Weimar, this is a very convenient way to observe and seems comparatively very accurate as well. I have yet to reduce the observations of 3 September. For comparison on each of the following days I used $\alpha$ Aurigae and $\alpha$ Lyrae. I reduced those observations with great care and found the following results.
\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|c|c|c}
1811 & \shortstack{Mean time\\in Göttingen} & Comet R.A. & \shortstack{Northern\\declination}\\\hline
Sept. 4 & $8^{\mathrm u}\,28^{\mathrm m}\,47^{\mathrm s}$ & $158^{\circ}\,25^{\prime}\,24^{\prime\prime}$ & $39^{\circ}\,18^{\prime}\,2^{\prime\prime}$\\
6 & $8\;48\;38$ & $160\;23\;16$ & $40\;14\;16$\\
7 & $8\;57\;6$ & $161\;26\;10$ & $40\;41\;54$\\
\end{tabular}\end{center}

\SourceLeaf{341}\par\indent Using these observations and nine by Mr. von \textsc{Zach}, I improved my parabolic elements\footnote{Monatl. Corresp., August 1811 issue, p. 180. [p. 326 of this volume.]} and obtained the following.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Time of perihelion 1811 Sept. 12\\
\quad $5^{\mathrm u}\,21^{\mathrm m}\,15^{\mathrm s}$ Mean time in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Logarithm of the least distance & .\;.\;.\;.\;.\;.\;.\;. & $0.017060$\\
Longitude of perihelion & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $75^{\circ}\,17^{\prime}\,34^{\prime\prime}$\\
Longitude of the ascending node & .\;.\;.\;.\;.\;.\;.\;.\;. & $140\;24\;13$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;7\;16$\\
\end{tabular}\end{center}

\par\indent There still seems to be no definite sign that the orbit is elliptical. I have only taken the time to look at the comet through a large telescope a few times so far. On 7 September the shape of its tail was very remarkable. It curved away from the comet in two branches. The two branches did not start at the comet itself but joined a short distance from it, separated from it by a dark gap, so that they enclosed the comet as a parabola encloses its focus. In more than one respect this comet is certainly one of the most remarkable ever observed. Professor \textsc{Harding} and I could see no trace of a nucleus as such in the comet.” ---\quad Göttingen, 16 Sept. Since you are now observing the comet on the meridian, I will end my observations this evening. Here is what I have obtained since my last letter.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{24\baselineskip}\par\indent Using my improved elements, I have calculated the following ephemeris for the comet’s motion through the end of December.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent A very cursory comparison of my observations and \textsc{Olbers}’s first observations with my elements gave me the following results.
\SourceLeaf{342}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent If the rapidly growing difference in right ascension seen here is real, I would be inclined to regard it already as a sign that the orbit is elliptical.”
\clearpage
%
\pdfbookmark[1]{Comet (21 September 1811)}{en-comet1811sept21}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-342-lower}{}\label{native-342-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Issue 151. pp. 1497\,..\,1499. 21 September 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Our astronomers first saw this year’s great comet here on 22 August, well into the evening twilight. We had predicted its reappearance in issue 130 of our learned Notices [p. 327 of this volume]. Detailed observations were possible only later, since the city’s buildings obstruct the view north from the observatory too severely. Angular distances of the comet from fixed stars were measured. This method works very well for so bright a comet and gives a high degree of accuracy, especially when the observations are made with the instrument on a stand. As of 10 September, the only observations fully reduced are the following ones by Professor \textsc{Gauss}, made by this method.

\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c}
\multicolumn{2}{c|}{1811} & Mean time & right ascension & Northern declination \\\hline
Sept. & 4 & $8^{\mathrm u}\,28^{\mathrm m}\,47^{\mathrm s}$ & $158^{\circ}\;25^{\prime}\;24^{\prime\prime}$ & $39^{\circ}\;18^{\prime}\;2^{\prime\prime}$ \\
 & 6 & $8\;\;48\;\;38$ & $160\;\;\;23\;\;\;16$ & $40\;\;\;14\;\;\;16$ \\
 & 7 & $8\;\;57\;\;\;6$ & $161\;\;\;26\;\;\;10$ & $40\;\;\;41\;\;\;54$ \\
\end{tabular}
\end{center}

\par\indent Using these observations, Professor \textsc{Gauss} improved the provisional parabolic elements given at the place cited above and found the following results.

\Needspace{13\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Perihelion passage 1811 Sept. 12.\\
\quad $5^{\mathrm u}\,21^{\mathrm m}\,15^{\mathrm s}$ mean time in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Longitude of perihelion & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $75^{\circ}\,17^{\prime}\,34^{\prime\prime}$\\
Least distance from the Sun & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $1.04006$\\
Longitude of the ascending node & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $140^{\circ}\,24^{\prime}\,13^{\prime\prime}$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;7\;16$\\
\end{tabular}\end{center}
\noindent \emph{Retrograde} motion.

\par\indent So far there is no sign that the orbit is elliptical.

\par\indent To make the comet’s motion over the coming months easier to follow, Professor \textsc{Gauss} calculated a short ephemeris from the improved elements above. It shows that the comet comes closest to Earth on 15 October, when it is still nearly a quarter farther from Earth than the Sun is. If it is visible solely by\SourceLeaf{343} reflected light, it reaches its greatest brightness on 7 October. It is then about fifteen times as bright as it was on 11 April. On 3 October the comet passes less than one degree from the star $\eta$ in Ursa Major, and on 3 December less than one degree from the star $\alpha$ in Aquila.

\Needspace{15\baselineskip}\noindent Motion of the comet during the last months of this year

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c|c}
\multicolumn{2}{c|}{1811} & \shortstack{Right\\ascension} & \shortstack{Northern\\declination} & \shortstack{Distance\\from Earth} & \shortstack{Brightness} \\\hline
Sept. & 12\ $5^{\mathrm u}$ & $166^{\circ}\;54^{\prime}$ & $42^{\circ}\;58^{\prime}$ & 1.614 & 0.355 \\
 & 22\ $6$ & $182\;\;\;2$ & $47\;\;\;17$ & 1.443 & 0.432 \\
Oct. & 2\ $7$ & $203\;\;\;24$ & $49\;\;\;34$ & 1.306 & 0.490 \\
 & 12\ $8$ & $228\;\;\;45$ & $47\;\;\;16$ & 1.233 & 0.492 \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}\noindent Motion of the comet during the last months of this year

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c|c}
\multicolumn{2}{c|}{1811} & \shortstack{Right\\ascension} & \shortstack{Northern\\declination} & \shortstack{Distance\\from Earth} & \shortstack{Brightness} \\\hline
Oct. & 22\ $0^{\mathrm u}$ & $251^{\circ}\;23^{\prime}$ & $39^{\circ}\;56^{\prime}$ & 1.248 & 0.421 \\
Nov. & 1\ $10$ & $267\;\;\;58$ & $30\;\;\;32$ & 1.353 & 0.310 \\
 & 11\ $11$ & $279\;\;\;38$ & $22\;\;\;18$ & 1.531 & 0.208 \\
 & 21\ $12$ & $288\;\;\;13$ & $14\;\;\;55$ & 1.744 & 0.138 \\
Dec. & 1\ $13$ & $294\;\;\;54$ & $9\;\;\;42$ & 1.984 & 0.093 \\
 & 11\ $14$ & $300\;\;\;24$ & $5\;\;\;49$ & 2.232 & 0.064 \\
 & 21\ $15$ & $303\;\;\;22$ & $3\;\;\;0$ & 2.426 & 0.048 \\
\end{tabular}
\end{center}

{\rightskip=0pt plus 1em\par\indent The shape of the \emph{tail} is strange. It curves around the comet without being attached to it and ends in two branches inclined toward each other. There is, moreover, no trace at all of a \emph{nucleus} as such in the comet.\par}
\clearpage
%
\pdfbookmark[1]{Comet (October 1811)}{en-comet1811oct}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-343-lower}{}\label{native-343-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXIV, pp. 406\,..\,411, October 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In the previous issue we expressed the hope that in this installment we would be able to tell our readers something definite about the comet’s orbital period. That hope has gone unfulfilled. At first it seemed likely that the large and steadily growing discrepancy between the observations and the parabolic elements arose from an actual departure of the orbit from a parabola. Later, however, it turned out that a small correction to the elements was quite enough to bring the two into satisfactory agreement. Since it is of some interest to see how successive changes bring the elements into ever closer agreement with the sky, we begin today by presenting a table comparing all observations made up to 11 October with \textsc{Gauss}’s first revised elements (Mon. Corresp., September issue, p. 305) [p. 335 of this volume.].

\Needspace{41\baselineskip}\SourceLeaf{344}
Comparison of all observations of the comet with \textsc{Gauss}’s parabolic elements.

\begin{center}

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.05}

\end{center}

\Needspace{17\baselineskip}\par\indent Professor \textsc{Gauss}, who gave us the great pleasure of spending 14 days at our observatory in the last days of September and at the beginning of October, was much inclined to see a trace of an elliptical or hyperbolic orbit in these discrepancies. While still here he began some calculations towards determining the orbit, but reached no definite result on the matter. On the second day after his return to Göttingen, however, he already sent us the interesting results he had obtained. We give them here in his own words. “Dated Göttingen, 14 October. I checked my latest calculations on the comet at once and soon found, as I had suspected, a slip of 10 minutes in writing them down. Once I corrected it the result was quite different, namely,

\begin{center}
\emph{that there is still no certain trace of any ellipticity in the orbit.}
\end{center}

\noindent My revised parabolic elements are as follows.

\Needspace{12\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Passage through perihelion, 1811 Sept. 12\\
\quad $5^{\mathrm u}\,32^{\mathrm m}\,46^{\mathrm s}$ mean time in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Longitude of perihelion & .\;.\;.\;.\;.\;.\;. & $75^{\circ}\,4^{\prime}\,43^{\prime\prime}$\\
Log. of the distance at perihelion & .\;.\;. & $0.015530$\\
Longitude of the ascending node & . & $140^{\circ}\,21^{\prime}\,40^{\prime\prime}$\\
Inclination of the orbit & .\;.\;.\;.\;.\;. & $73\;4\;18$\\
\end{tabular}\end{center}
\noindent Motion retrograde

\Needspace{17\baselineskip}\SourceLeaf{345}
\par\indent I find the following constants for the coordinates referred to the equator.

\[
\begin{array}{ll}
x = \dfrac{\alpha.\sin(v+348^{\circ}\,50^{\prime}\,38^{\prime\prime})}{\cos\frac{1}{2}v} & \log \alpha = 9.91435 \\[2ex]
y = \dfrac{\varbeta.\sin(v+171^{\circ}\,56^{\prime}\,51^{\prime\prime})}{\cos\frac{1}{2}v} & \log \varbeta = 9.80148 \\[2ex]
z = \dfrac{\gamma.\sin(v+80^{\circ}\;0^{\prime}\;3^{\prime\prime})}{\cos\frac{1}{2}v} & \log \gamma = 0.01538 \\
\end{array}
\]

\par\indent These elements, incidentally, were calculated only hastily, and they could easily be made to fit the observations even better. I did not think it worth the trouble to do so just yet, as they suffice for comparison with the observations for some time to come and show that it is still impossible to say anything certain about whether the orbit is elliptical. I do not believe the orbital period can be less than 1000 years if the orbit is elliptical. I have just compared these elements with your observations and mine, which confirms what I said a moment ago.

\Needspace{25\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c|c}
 & \multicolumn{4}{c}{Difference}\\
 & \multicolumn{2}{c|}{in right ascension} & \multicolumn{2}{c}{in declination} \\
1811 & v. L. & G. & v. L. & G. \\\hline
Sept. 4 & --- & $+5^{\prime\prime}$ & --- & $+23^{\prime\prime}$ \\
6 & --- & $-7$ & --- & $+28$ \\
7 & --- & $-58$ & --- & $+61$ \\
9 & --- & $-38$ & --- & $-18$ \\
10 & $-69^{\prime\prime}$ & & $+26^{\prime\prime}$ & \\
11 & $-70$ & & $+39$ & \\
14 & $-12$ & $-9$ & $+26$ & \\
15 & $+5$ & $-17$ & $+7$ & $-18$ \\
16 & $-37$ & $-36$ & $+10$ & $+35$ \\
17 & $-43$ & & $+33$ & \\
18 & $+4$ & & $+16$ & \\
19 & $-27$ & & $+1$ & \\
26 & $-47$ & & $+63$ & \\
30 & --- & $-50$ & $+76$ & \\
October 2 & --- & $-29$ & & $+19$ \\
\end{tabular}
\end{center}

\par\indent The elements thus give right ascensions about half a minute too small --- apparently throughout the entire period of these observations --- and declinations about as much too large. This discrepancy could easily be removed without departing from the parabola or lessening the agreement with von \textsc{Zach}’s observations. In a letter I found here, \textsc{Olbers} has given me a brief account of his ingenious hypothesis about the comet’s tail. He assumes a substance produced by the comet and repelled by both the comet and the Sun. It accumulates where the two repulsive forces maintain a kind of equilibrium and forms a sort of hollow parabolic conoid. \textsc{Olbers} will write to you about it in more detail.
\clearpage
%
\pdfbookmark[1]{Comet (November 1811)}{en-comet1811nov}
\clearpage\fancyhead[L]{\small COMET.}\SourceLeaf{346}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXIV, pp. 507\,..\,517, November 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 15 November.\end{flushright}
\par\indent From what \textsc{Pingré} reports of European and Chinese observations of the comet of 1301, \emph{that comet cannot be the same as the present one.} The present comet could not possibly have appeared at a longitude of 110$^{\circ}$ on 16 September. It is equally impossible that it appeared on 30 September at a longitude of 231$^{\circ}$ and a northern latitude of \emph{only} 26$^{\circ}$.

\par\indent Partly because of unfavorable weather and partly because of other business, I have been able to make only one observation of the comet since my last letter. I give it here.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\par\indent I have compared these observations with my latest parabolic elements, as Mr. \textsc{Nicolai} did with the latest observations by \textsc{Olbers} and those from Seeberg. The results follow.

\Needspace{20\baselineskip}\begin{center}Bremen observations\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{19\baselineskip}\par\indent Dr. \textsc{Olbers} has sent me Mr. \textsc{Flaugergues}’s first observations. I append Mr. \textsc{Nicolai}’s calculation of the differences from the elements

\Needspace{15\baselineskip}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\SourceLeaf{347}\par\indent In earlier reports the right ascension of Mr. \textsc{Flaugergues}’s first observation was given as $10^{\prime}$ larger, in which case the difference would be only $259^{\prime\prime}$. I am withholding judgment on the large discrepancies until I find time to do calculations on the comet again myself, something I still cannot get to just now.

\clearpage
%
\pdfbookmark[1]{Comet (19 December 1811)}{en-comet1811dec19}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-347-lower}{}\label{native-347-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 201, pp. 2001\,..\,2004, 19 December 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In issue 151 of this journal [p. 337 of this volume] we reported the first observations made here of this year’s great comet, together with the first revised parabolic elements. Those elements were presented only as provisional. They soon began to deviate from the observations by a few minutes, and at the beginning of October the discrepancy had already grown to a quarter of a degree. A slight revision of the parabolic elements was enough to remove this error, however. This second set of revised elements was published in the October issue of the Monatl. Correspondenz [p. 338 of this volume]. By the beginning of November the error in these elements, which had been calculated from only a few individual observations, had again grown to a few minutes. Professor \textsc{Gauss} therefore thought it worth investigating to what extent this could already be regarded as proof that the orbit was elliptical. He had Mr. \textsc{Nicolai} carry out the necessary calculations under his supervision. We have already given examples in this journal of Mr. Nicolai’s outstanding skill and care in astronomical computation. The calculations were based on most of the observations Mr. von \textsc{Zach} made during the first period in which the comet was visible, and on a large number of more recent observations extending to 6 November. Four normal places were derived by comparing those observations with Professor \textsc{Gauss}’s latest elements. The result was that a very small correction to these latest elements sufficed to represent the more recent observations accurately, while only small differences remained for the earlier observations, namely $16^{\prime\prime}$ in longitude and $28^{\prime\prime}$ in latitude for the first normal place on 16 April, and $51^{\prime\prime}$ in longitude and $120^{\prime\prime}$ in latitude for the second on 18 May. There is no reason to suppose that the latter normal place, the mean of a large number of observations that were admittedly of limited precision, is actually wrong by the full amount of so large a discrepancy. Yet the discrepancy is still too small, given the uncertainty about how much of it is attributable to the normal place itself, to serve as a basis for a reasonably reliable determination of the ellipse. Professor Gauss therefore thought it better to postpone the work until later observations made it possible to decide the matter. In any case the orbital period is well over 1000 years. The revised parabolic elements according to Mr. \textsc{Nicolai}’s calculation are as follows.

\Needspace{18\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Passage through perihelion, 12 September 1811\\
\quad $6^{\mathrm u}\;30^{\mathrm m}\;55^{\mathrm s}$ mean time in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Logarithm of the minimum distance &  & $0.0151048$\\
Longitude of perihelion & .\;.\;.\;.\;. & $75^{\circ}\;1^{\prime}\;44^{\prime\prime}3$\\
Longitude of the ascending node & .\;.\;. & $140\;21\;57.5$\\
\end{tabular}\end{center}
\noindent Both are fixed relative to the stars and reckoned from the equinox of 12 September.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Inclination of the orbit & .\;.\;.\;.\;.\;.\;. & $73^{\circ}\;4^{\prime}\;30^{\prime\prime}9$\\
\end{tabular}\end{center}
\noindent Motion retrograde.

\SourceLeaf{348}
\par\indent To facilitate observations in January of next year, Mr. \textsc{Nicolai} has also calculated the following ephemeris, which we give here in full, although the comet will cease to be visible sooner. \mbox{--- --- ---}

\par\indent The foregoing had already been written for publication when Professor \textsc{Gauss} received word in a letter from Mr. von \textsc{Lindenau} that Mr. \textsc{Pons} had discovered another new comet in Eridanus at Marseille on 16 November. The letter included the following observations made by Mr. von \textsc{Zach} at Marseille.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1811 & \shortstack{Mean time\\in Marseille} & \shortstack{Right\\ascension} & \shortstack{Southern\\declination} \\ \hline
Nov. 17 & $10^{\mathrm u}\;23^{\mathrm m}$ & $67^{\circ}.25^{\prime}$ & $25^{\circ}\,52^{\prime}$ \\
18 & $11\;\;11\;\;17^{\mathrm s}3$ & $67\;\;14\;\;39^{\prime\prime}8$ & $25\;\;24\;\;\;8^{\prime\prime}6$ \\
19 & $\;9\;\;59\;\;32.8$ & $67\;\;\;4\;\;59.6$ & $24\;\;54\;\;\;8.5$ \\
20 & $10\;\;\;8\;\;37.7$ & $.66\;\;56\;\;\;8.2$ & $24\;\;18\;\;\;9.2$ \\
21 & $10\;\;14\;\;45.5$ & $66\;\;46\;\;53.0$ & $23\;\;41\;\;47.8$ \\
\end{tabular}
\end{center}

\Needspace{22\baselineskip}\par\indent On the very evening of 9 December, when this news arrived, a very clear sky favored the search for the comet at our observatory. Professor \textsc{Harding} immediately sighted it with a comet finder near a star of the seventh magnitude. Professor \textsc{Gauss} compared the comet with that star several times using the ring micrometer. The star’s apparent position was determined from the \emph{Histoire céleste} to be $64^{\circ}\,11^{\prime}\,23^{\prime\prime}1$ in right ascension and $10^{\circ}\,22^{\prime}\,2^{\prime\prime}5$ in southern declination. From this the following position of the comet was obtained.

\Needspace{9\baselineskip}
\begin{quote}\raggedright 1811 Dec. 9. $10^{\mathrm u}\;6^{\mathrm m}\;52^{\mathrm s}$ R.A. $63^{\circ}\;49^{\prime}\;41^{\prime\prime}4$, southern declination $10^{\circ}\;21^{\prime}\;55^{\prime\prime}5$\par\medskip On 11 Dec., at $10^{\mathrm u}\;34^{\mathrm m}\;1^{\mathrm s}$ mean time, the position found was R.A. $63^{\circ}\;33^{\prime}\;20^{\prime\prime}5$, S. decl. $8^{\circ}\;39^{\prime}\;54^{\prime\prime}7$\end{quote}

\par\indent So far this new comet is very small and faint, about as bright as a star of the eighth magnitude. It seems, however, to be approaching the Earth, as its motion is accelerating. It can also be observed better with the ring micrometer than the great comet, since its center is more clearly defined.

\par\indent 12 December.

\clearpage
%
\pdfbookmark[1]{Comet (December 1811, Monatliche Correspondenz)}{en-comet1811decmc}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-348-lower}{}\label{native-348-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXIV, pp. 595\,..\,598, December 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In Göttingen, Messrs. \textsc{Gauss} and \textsc{Harding} found the comet on the very evening my letter arrived there, 9 December. \textsc{Gauss} made the following observations with the ring micrometer.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\SourceLeaf{349}
\par\indent “Here, wrote \textsc{Gauss} to us from Göttingen on 15 Dec. 1811, are also my provisional elements. They can of course be regarded only as an approximation, but they do show that the comet is a \emph{new} one and will grow no brighter.

\Needspace{16\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}
\noindent Direct motion

\par\indent “The comet may remain visible for a \emph{very} long time, if its brightness allows. For 31 January 1812, $10^{\mathrm u}$, I find R.A. $67\frac{1}{2}^{\circ}$, decl. $25\frac{1}{2}^{\circ}$ north, brightness 0.178.

\begin{center}
%
\end{center}

\Needspace{20\baselineskip}\par\indent Mr. \textsc{Gerling} compared all the observations that had become known by then with these elements and found the following results.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent To facilitate future observations of the comet, Mr. \textsc{Nicolai} used the elements above to calculate the following ephemeris.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent According to these figures, the comet’s brightness is already decreasing quite noticeably again. Since moonlight will now hinder its visibility for a while, it still seems doubtful whether another series of good observations of this comet can be obtained. Yet the fine agreement with all the observations shows that the elements above already determine its course to a very close approximation, so our descendants will be able to recognize it without difficulty if it reappears someday.
\clearpage
%
\pdfbookmark[1]{Comet (January 1812, Monatliche Correspondenz)}{en-comet1812janmc}
\clearpage\fancyhead[L]{\small COMET.}\SourceLeaf{350}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXV, pp. 94..97, January 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent [The contents of these letters, apart from the last paragraph, are also given in the article of 25 January 1812 in the Gött. gel. Anz. Here, however, the time of perihelion is given as .\;.\;.\;.\;. 1811 Nov. 11,392108, Göttingen meridian.]

\par\indent Mr. \textsc{Wachter} has also recently calculated the occultation of $\lambda$ Aquarii and found the following improved conjunction times.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc}
Göttingen & $10^{\text{u}}$ & $22^{\text{m}}$ & $29^{\text{s}}69$ \\
Mannheim & 10 & 16 & 38.01 \\
Cronach & 10 & 28 & 3.50 \\
\end{tabular}
\end{center}

\noindent The first two agree well with yours, but the last differs by 10 seconds. Since he did the calculation twice, using two different methods, you may find it worth checking your last calculation once more.
\clearpage
%
\pdfbookmark[1]{Comet (25 January 1812)}{en-comet1812jan25}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-350-lower}{}\label{native-350-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 15, pp. 147..149, 25 January 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent The weather has been unusually unfavorable for more than a month. Since the first observations of the \emph{new} comet reported in these pages (no.~201 of last year [p.~342 of this volume]), it has allowed only three further observations at this observatory. We give them here together with the first observations, whose reduction has been slightly improved.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
 & \shortstack{Mean\\time} & \shortstack{Right\\ascension} & Declination \\
\hline
1811 Dec. 9 & $10^{\text{u}}6^{\text{m}}52^{\text{s}}$ & $63^{\circ}49^{\prime}41^{\prime\prime}4$ & $10^{\circ}21^{\prime}55^{\prime\prime}5$ S. \\
11 & $10\;\;34\;\;1$ & $63\;\;33\;\;18.0$ & $8\;\;39\;\;46.4$ \\
12 & $8\;\;5\;\;52$ & $63\;\;26\;\;25.3$ & $7\;\;54\;\;25.9$ \\
1812 January 3 & $7\;\;1\;\;30$ & $62\;\;37\;\;6.4$ & $9\;\;47\;\;14.7$ N. \\
4 & $6\;\;53\;\;59$ & $62\;\;40\;\;38.6$ & $10\;\;29\;\;57.8$ \\
\end{tabular}
\end{center}

\noindent As early as 13 December, Professor \textsc{Gauss} had calculated provisional parabolic elements from his first observations and from those of Mr. von \textsc{Zach}, which we also reported in the same place. These elements appeared in the Westphälischer Moniteur, no.~301, and in the December issue of the Monatliche Correspondenz. Naturally, elements based on such scant data could only be approximate, but on 3 January they still differed from the observation by only 8 minutes. After making his observation of 4 January, Professor \textsc{Gauss} entrusted the refinement of the parabolic elements to Mr. \textsc{Nicolai}, who carried out the work with the greatest care and with the best results. The\SourceLeaf{351} following are the improved elements this skilled calculator obtained. They will surely admit only minor further improvements.

\Needspace{15\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Time of perihelion 1811 Nov. 11\\
\quad $9^{\mathrm u}\;24^{\mathrm m}\;38^{\mathrm s}$ Göttingen meridian.\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Perihelion distance & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $1.589198$\\
Longitude of perihelion & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $47^{\circ}\;39^{\prime}\;36^{\prime\prime}1$\\
Longitude of the ascending node & .\;.\;.\;.\;.\;.\;.\;.\;. & $92\;53\;44.2$\\
Inclination of the orbit & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $31\;32\;38.7$\\
\end{tabular}\end{center}
\noindent Direct motion.

\par\indent The constants used to calculate the comet’s coordinates with respect to the equator by Professor \textsc{Gauss}’s method are as follows.

\Needspace{13\baselineskip}
\[
\begin{aligned}
x\cos\tfrac{1}{2}\upsilon^2&=\alpha\sin(\upsilon+138^{\circ}\;9^{\prime}\;39^{\prime\prime}6)\\
y\cos\tfrac{1}{2}\upsilon^2&=\varbeta\sin(\upsilon+59\;53\;53.5)\\
z\cos\tfrac{1}{2}\upsilon^2&=\gamma\sin(\upsilon+355\;26\;5.4)\\
\log\alpha&=0.1319477\\
\log\varbeta&=0.1784770\\
\log\gamma&=9.9865984
\end{aligned}
\]

\Needspace{35\baselineskip}\par\indent In addition to the observations listed above, Professor \textsc{Gauss} received some observations made by Mr. von \textsc{Lindenau} at the Seeberg observatory, by Dr. \textsc{Olbers} in Bremen, and by Mr. \textsc{Burckhardt} in Paris. Burckhardt’s were meridian observations. Mr. \textsc{Nicolai} compared his elements with all these observations and obtained the fine agreement shown below, which leaves hardly anything to be desired.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|l}
 & \multicolumn{2}{c|}{Difference} & \\
 & \shortstack{in right\\ascension} & \shortstack{in\\declination} & Observer \\
\hline
1811 Nov. 18 & $-12^{\prime\prime}4$ & $-138^{\prime\prime}4$ & v. Zach \\
19 & $+34.7$ & $+19.5$ & v. Zach \\
20 & $-11.9$ & $-5.5$ & v. Zach \\
21 & $-45.0$ & $+4.9$ & v. Zach \\
Dec. 8 & $+9.7$ & .\;.\;.\;. & v. Lindenau \\
9 & $+1.0$ & $-51.4$ & Olbers \\
9 & $+4.9$ & $+22.6$ & v. Lindenau \\
9 & $-5.0$ & $+3.4$ & Gauss \\
11 & $+2.9$ & $-32.7$ & Gauss \\
12 & $+8.5$ & $-27.6$ & Gauss \\
14 & $+23.5$ & $-34.4$ & Olbers \\
14 & $+18.9$ & $-6.7$ & Burckhardt \\
16 & $+28.7$ & $-18.1$ & Olbers \\
22 & $+20.8$ & $+2.4$ & Burckhardt \\
25 & $+25.1$ & $-3.1$ & Burckhardt \\
1812 Jan. 3 & $+2.7$ & $-21.1$ & Olbers \\
3 & $-5.5$ & $+12.9$ & Gauss \\
4 & $+2.8$ & $-12.7$ & Gauss \\
6 & $-35.6$ & $-1.5$ & Olbers \\
\end{tabular}
\end{center}

\par\indent The comet has grown noticeably dimmer since the first observations here, when its brightness was greatest and about $= 0.7$, but on 3 and 4 January it could still be observed just as well as before. It would remain visible for a very long time if there were no reason to fear\SourceLeaf{352} that its steadily fading light will probably hide it from our eyes as early as February. In the meantime, observations will be made much easier by the following ephemeris, which Mr. \textsc{Nicolai} also calculated. According to it, the comet, having already passed right through the Hyades, will move from Taurus into Auriga and will probably disappear from view there.
\clearpage
%
\pdfbookmark[1]{Comet (letter of 1 March 1812)}{en-comet1812march1}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-352-lower}{}\label{native-352-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXV, pp. 206\;..\;207, February 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 1 March.\end{flushright}
\par\indent The bad weather and moonlight have allowed me to make only one observation of the comet since 4 January, and even in that observation the declination is uncertain. I now have little hope of observing it again in the next few days, since the weather is still quite unfavorable and the comet must already have become very faint.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\begin{tabular}{l|c|c}
 & R.A. & Decl. \\
\hline
1812 Feb. 2 \quad $11^{\mathrm{u}}51^{\mathrm{m}}52^{\mathrm{s}}$ M.\,T. & $68^{\circ}9^{\prime}17^{\prime\prime}9$ & $26^{\circ}1^{\prime}34^{\prime\prime}$ N. \\
\end{tabular}
\end{center}

\Needspace{24\baselineskip}\par\indent I can report the following occultations of stars.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{1.8pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrrllll}
1812 Feb. 1 & $12^{\mathrm u}$ & $21^{\mathrm m}$ & $26^{\mathrm s}7$ & M.\,T. & Disappearance & $\eta$ Virginis & Gauss\\
19 & $7$ & $22$ & $15.0$ &  & Reappearance & $\gamma$ Tauri & Gerling\\
19 & $9$ & $56$ & $3.4$ &  & Disapp. & 71 Tauri & —\\
 &  &  & $3.8$ &  & — & — & Harding\\
 &  &  & $3.9$ &  & — & — & Gauss\\
19 & $10$ & $58$ & $56.9$ &  & Disapp. & $\theta^1$ Tauri & Harding\\
 &  &  & $57.4$ &  & — & — & Gauss\\
 &  &  & $57.9$ &  & — & — & Gerling\\
 & $11$ & $55$ & $34.6$ &  & Reapp. & $\theta^1$ Tauri & Gauss\\
 &  &  & $38.6$ &  & — & — & Harding\\
19 & $10$ & $58$ & $12.0$ &  & Disapp. & $\theta^2$ Tauri & \parbox[t]{92pt}{\raggedright Gauss and Harding\\simultaneously}\\
 & $11$ & $59$ & $6.6$ &  & Reapp. & $\theta^2$ Tauri & Gauss\\
 &  &  & $8.6$ &  & — & — & Harding\\
19 & $12$ & $3$ & $39.5$ &  & Disapp. & 160 Mayer & —\\
19 &  &  & $40.0$ &  & — & — & Gauss\\
19 & $12$ & $26$ & $27.0$ &  & Disapp. & 162 Mayer & Harding\\
 &  &  & $27.5$ &  & — & — & Gauss\\
\end{tabular}\end{center}

\par\indent Professor \textsc{Harding} observed with a less powerful instrument than mine, which is why he recorded the disappearances a little earlier and the reappearances later than I did. Only for 162 \textsc{Mayer} should Professor \textsc{Harding}’s observation be preferred to mine, since I happened to be slightly disturbed just as I made the observation.
\Needspace{10\baselineskip}\SourceLeaf{353}\par\indent A few more \emph{disappearances} on 20 February.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrrlll}
1812 Feb. 20 & $11^{\mathrm u}$ & $7^{\mathrm m}$ & $46^{\mathrm s}8$ & M.\,T. & 111 Tauri & Gerling\\
— & $11$ & $36$ & $54.0$ &  & Anonyma & Harding\\
— & $13$ & $0$ & $25.0$ &  & 117 Tauri & Gerling\\
— &  &  & $25.1$ &  & —\quad — & Harding\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Observation (7 March 1812)}{en-observation1812march7}
\clearpage\fancyhead[L]{\small OBSERVATION.}\hypertarget{native-353-lower}{}\label{native-353-lower}
\begin{center}\textbf{OBSERVATION.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 38, pp. 369\;..\;370, 7 March 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent An observation as rare as \emph{nine} stellar occultations on two evenings well deserves to be recorded in these pages.

\Needspace{27\baselineskip}\par\indent The following six occultations were observed at this observatory on 19 February of this year.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrll}
$\gamma$ Tauri, Reappearance & $7^{\mathrm u}$ & $22^{\mathrm m}$ & $15^{\mathrm s}0$ & m.\,t. & Mr. Gerling\\
71 Tauri, Disappearance & $9$ & $56$ & $3.8$ & — & Prof. Harding\\
 & $9$ & $56$ & $3.9$ & — & Prof. Gauss\\
 & $9$ & $56$ & $3.4$ & — & Mr. Gerling\\
$\theta^1$ Tauri, Disappearance & $10$ & $58$ & $56.9$ & — & Prof. Harding\\
 & $10$ & $58$ & $57.4$ & — & Prof. Gauss\\
 & $10$ & $58$ & $57.9$ & — & Mr. Gerling\\
Reappearance & $11$ & $55$ & $34.6$ & — & Prof. Gauss\\
 & $11$ & $55$ & $38.6$ & — & Prof. Harding\\
$\theta^2$ Tauri, Disappearance & $10$ & $58$ & $12.0$ & — & Prof. Gauss and Harding simultaneously\\
Reappearance & $11$ & $59$ & $6.6$ & — & Prof. Gauss\\
 & $11$ & $59$ & $8.6$ & — & Prof. Harding\\
16c Mayer, Disappearance & $12$ & $3$ & $39.5$ & — & Prof. Harding\\
160 Mayer, Disappearance & $12$ & $3$ & $40.0$ & — & Prof. Gauss\\
162 Mayer, Disappearance & $12$ & $26$ & $27.0$ & — & Prof. Gauss\\
 & $12$ & $26$ & $27.5$ & — & Harding\\
\end{tabular}\end{center}

\par\indent Professor \textsc{Gauss} observed with the 10-foot \textsc{Herschel} telescope, Professor \textsc{Harding} with a 5-foot telescope, and Mr. Gerling with the 5-foot Dollond.

\Needspace{13\baselineskip}\par\indent On 20 February the following 3 occultations were also observed. Professor \textsc{Harding} used the 5-foot telescope and Mr. \textsc{Gerling} the 10-foot telescope.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrll}
111 Tauri, Disappearance & $11^{\mathrm u}$ & $7^{\mathrm m}$ & $46^{\mathrm s}8$ & m.\,t. & Mr. Gerling\\
Anonyma, Disappearance & $11$ & $36$ & $54.0$ & — & Prof. Harding\\
117 Tauri, Disappearance & $13$ & $0$ & $25.0$ & — & Mr. Gerling\\
 & $13$ & $0$ & $25.1$ & — & Prof. Harding\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Pallas (letter of 15 April 1812)}{en-pallas1812apr15}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\clearpage\fancyhead[L]{\small PALLAS.}\SourceLeaf{354}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXV, p. 389, April 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 15 April 1812.\end{flushright}
\par\indent I was very impatient for Pallas to reappear this year, to see whether the perturbation calculations would be borne out as well this time as they were last year. But moonlight and bad weather kept me from seeing it until 4 April. On that evening the sky was clear for only a short time, and I only caught sight of it. It was not until 9 April that I managed to make an observation, and even then the declination was only estimated.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
1812 April 9\quad $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ R.A. $\Pallas\;269^{\circ}\;6^{\prime}\;6^{\prime\prime}7$.\quad Decl. $16^{\circ}\;38^{\prime}$
\end{tabular}\end{center}

\par\indent This observation at least shows that the ephemeris calculated by Mr. \textsc{Nicolai} is entirely accurate. It is much to be hoped that the opposition on 10 June will not be missed. But observing with fixed instruments will not be easy because the planet is so faint. At present it is only of the 11th magnitude.

\par\indent I have now completely finished the first calculation of the periodic and secular perturbations caused by Jupiter. The total number of equations worked out is close to 400, and the largest, which depends on $5\,\Jupiter-2\,\Pallas$, amounts to about 56 minutes. It takes several days’ work to calculate a single position of Pallas. Some results of this work are of great interest.

\par\indent The sky was overcast, so nothing could be seen here of yesterday’s occultation of $\alpha$ Tauri.
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (25 April 1812)}{en-pallas1812apr25}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-354-lower}{}\label{native-354-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 67, pp. 657\;..\;660, 25 April 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent We have already mentioned Professor \textsc{Gauss}’s work on the perturbations of Pallas several times in these pages (see nos.~8 and 130 of last year [pp.~322 and 327 of this volume]). The results of those investigations outlined there have now been well confirmed once again. On 4 April the weather allowed a search for the planet for the first time this year. A little star of the eleventh magnitude was visible at exactly the spot indicated by the ephemeris Mr. \textsc{Nicolai} had calculated from the theory of perturbations. On 9 April it had left that spot and moved on as expected. A couple of comparisons with 93 Herculis yielded the following position, though the declination is only an estimate.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
April 9. $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ M. T.\\
Right ascension of Pallas $269^{\circ}\;6^{\prime}\;6^{\prime\prime}7$\\
Northern declination $16\;38$
\end{tabular}\end{center}
\SourceLeaf{355}\Needspace{13\baselineskip}\par\indent This position of the planet agrees perfectly with that ephemeris. Soon afterward Professor \textsc{Gauss} heard from Dr. \textsc{Olbers}, whom he had asked to look for the planet, that he had already found it on 3 April. The two Bremen observations below likewise agree as closely as possible with Mr. \textsc{Nicolai}’s ephemeris.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
Mean time & \shortstack{Right\\ascension} & \shortstack{Northern\\declination} \\
\hline
April 3 \quad $11^{\mathrm u}\;26^{\mathrm m}\;44^{\mathrm s}$ & $268^{\circ}\;42^{\prime}\;23^{\prime\prime}1$ & $15^{\circ}\;25^{\prime}\;4^{\prime\prime}9$ \\
\phantom{April} 4 \qquad\quad $12\;2\;33$ & $268\;47\;12.5$ & $15\;37\;41.1$ \\
\end{tabular}
\end{center}

\par\indent We hasten to make these positions known. The planet is extremely difficult to observe this year because it is so faint, and we earnestly urge all astronomers to observe it carefully, especially around the time of opposition (10 June).

\par\indent Professor \textsc{Gauss} has also recently completed the \emph{first preliminary} calculation of the \emph{general} theory of the perturbations of Pallas. The total number of periodic equations due to Jupiter’s influence that are still appreciable reaches \emph{Four hundred}. One of the very remarkable results already obtained from this work is of the greatest interest. For certain reasons we record it here in the following cipher, for which we will give the key in due course.

\begin{center}
1111000100101001
\end{center}

\par\indent We take this opportunity to add two other interesting astronomical communications, from a letter dated 26 March from Professor \textsc{Bessel} in Königsberg to Professor \textsc{Gauss}.

\par\indent As is well known, \textsc{Herschel} had already put forward the view that stars appearing to us as double stars do not line up with us by chance. They really are close to each other, and each pair forms a system of its own. Although there are still substantial objections to \emph{the reasons} that led this famous observer to draw that conclusion, other observations speak very strongly in favor of the view itself. On grounds of probability theory, it is extremely unlikely that \emph{chance} should have formed even a single pair of double stars among the stars up to a certain order, let alone as many as actually occur in the sky. This view has now received very convincing confirmation from a very interesting observation by Professor \textsc{Bessel}. His important study of \textsc{Bradley}’s observations, on which he has been working for several years, has enabled him to identify several fixed stars with very large proper motions. Most remarkable among these is the double star 61 Cygni, whose proper motion is the largest known. Both stars share this motion. It is directed toward Hercules, a direction that all large proper motions also follow very closely. For 1755, Mr. \textsc{Bessel} finds the following from \textsc{Bradley}’s observations.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & \shortstack{Right\\ascension} & \shortstack{Northern\\declination} \\
\hline
61 Cygni & $313^{\circ}\;59^{\prime}\;11^{\prime\prime}3$ & $37^{\circ}\;33^{\prime}\;29^{\prime\prime}7$ \\
Sequens & $313\;59\;25.7$ & $47\;33\;45.7$ \\
\end{tabular}
\end{center}

\par\indent \textsc{Piazzi}’s data could not be used because the year of observation is unknown. But two observations in the \emph{Histoire céleste} give the annual motion of the primary star

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
$+5^{\prime\prime}250$ in right ascension;\\$+2^{\prime\prime}321$ in declination.
\end{tabular}\end{center}
\SourceLeaf{356}\noindent If the annual parallax of this double star could be determined by observation, once the motion of the two stars around their common center of mass became known, it would be possible to deduce the ratio of the sum of their masses to the mass of our Sun. This shows how much this remarkable star deserves astronomers’ closest attention.

\Needspace{25\baselineskip}\par\indent A second communication from Professor \textsc{Bessel} concerns last year’s great comet. As early as eight months ago (see last year’s Gelehrte Anzeigen, p.~1293 [p.~329 of this volume]), we noted that there was hope of finding this comet again for a third time in Aquarius in April and the following months. There is still no reason to give up that hope. Provided that physical causes do not alter its brightness, the comet will still have one fifth as much light as it had at the beginning of January, when it could still be made out with the naked eye. The following short ephemeris, calculated by Professor \textsc{Bessel}, will be of real help in the search.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
\shortstack{Mean Paris time\\$1812\;16^{\mathrm u}$} & \shortstack{Right\\asc.} & \shortstack{Southern\\decl.} & Brightness \\
\hline
April 12 & $335^{\circ}\;44^{\prime}$ & $6^{\circ}\;52^{\prime}$ & 0.0068 \\
16 & $336\;14$ & $7\;6$ & 0.0067 \\
20 & $336\;42$ & $7\;21$ & 0.0065 \\
24 & $337\;6$ & $7\;37$ & 0.0064 \\
28 & $337\;28$ & $7\;55$ & 0.0063 \\
May\ \ 2 & $337\;46$ & $8\;14$ & 0.0062 \\
6 & $338\;1$ & $8\;35$ & 0.0061 \\
10 & $338\;12$ & $8\;57$ & 0.0061 \\
14 & $338\;20$ & $9\;21\tfrac{1}{2}$ & 0.0060 \\
18 & $338\;23$ & $9\;48$ & 0.0060 \\
22 & $338\;23$ & $10\;16$ & 0.0059 \\
26 & $338\;18$ & $10\;46$ & 0.0059 \\
30 & $338\;10$ & $11\;19$ & 0.0058 \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (5 May 1812)}{en-bode1812may5}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage\fancyhead[L]{\small GAUSS TO BODE.}\hypertarget{native-356-lower}{}\label{native-356-lower}
\begin{center}\textbf{GAUSS TO BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1815. Page 190\qquad194. Berlin 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 5 May 1812.\end{flushright}
\par\indent I would like to receive some observations of Pallas from you again this year, as I did last year, around the time of opposition (10 June). That is why I am drawing your particular attention to it and telling you what I have observed so far. I saw the planet again for the first time on 4 April, but did not observe it until the 9th. Yesterday’s observation, like that of 9 April, was unsuitable for determining the declination, so I omit it altogether. The planet is scarcely brighter than the 10th magnitude.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mean time & R.A. $\Pallas$ & Northern decl. \\
\hline
April\ \ 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $169^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & \\
May\ \ 2 & $10\;36\;6$ & $268\;42\;5.3$ & $21^{\circ}\;4^{\prime}\;37^{\prime\prime}7$ \\
4 & $10\;24\;16$ & $268\;32\;27.4$ & \\
\end{tabular}
\end{center}
\SourceLeaf{357}\par\indent Mr. \textsc{Nicolai} finds the following differences by comparison with the elements on which he based his ephemeris:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & R.A. & Decl. \\
\hline
April\ \ 9 & $+30^{\prime\prime}6$ & \\
May\ \ 2 & $+57.6$ & $-5^{\prime\prime}4$ \\
4 & $+49.4$ & \\
\end{tabular}
\end{center}

\par\indent I consider my observations good. The comparison was made with 93, 96, 95 in Hercules in \textsc{Piazzi}’s catalogue. I am inclined to attribute the difference in right ascension to the perturbations from Saturn and Mars, which have so far been neglected in my calculations but which I will soon calculate as well. The total number of periodic perturbations due to Jupiter that I have calculated amounts to 400, with all those below $1^{\prime\prime}$ omitted. Several remarkable results emerged on this occasion, but for now I must hold them back. For my entire calculation can only be regarded as preliminary and must be repeated on a still larger scale.

\par\indent I have yet to observe any of the other new planets. Last night I only brought the region where Juno stands into view in the telescope. It was very low in the sky, and the faint stars were still hard to see. The place where Juno should have stood according to the ephemeris seemed empty, whereas at a right ascension about $25^{\prime}$ smaller there was a star of the 9th to 10th magnitude, which may have been Juno. This is merely a preliminary note. It will soon be possible to determine the matter more closely.

\par\indent I take this opportunity to share a few more astronomical observations with you. — I learned from Mr. von \textsc{Lindenau} on 9 December last year that the second comet had appeared, and I found it at once that same day. Here are all my observations of it. I consider them all good except for the last declination, which is a little less reliable.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{15\baselineskip}\par\indent Immediately after my observation of 12 December I calculated the parabolic elements. I omit them here, however, and give instead the improved ones that Mr. \textsc{Nicolai}, a very skilful calculator, obtained immediately after my observation of 4 January.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{10\baselineskip}\par\indent According to Mr. \textsc{Nicolai}’s calculation, comparison of these elements with my observations gave the following results.
\SourceLeaf{358}\begin{center}
Difference
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Mr. \textsc{Nicolai} intends soon to improve his elements once again using the last observations made in February.

\Needspace{30\baselineskip}\par\indent Here are some further observations of stellar occultations:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent The occultation of $\eta\;\Virgo$ on 23 April did not occur at all here in Göttingen.

\par\indent I still have an observation to report from the occultation of $\lambda\;\Aquarius$ on 2 September 1811. Colonel von \textsc{Tischleder} sent it to me with instructions to pass it on to you.

\par\indent Rosenberg Fortress above Cronach: ingress of $\lambda$ Aquarii, 1811 Sept. 2, $10^{\mathrm u}$ $25^{\mathrm m}$ $5^{\mathrm s}4$ mean time.

\par\indent From this and from the observations at Göttingen and Mannheim, Mr. \textsc{Wachter} calculated the following times of conjunction: Mannheim $10^{\mathrm u}$ $16^{\mathrm m}$ $38^{\mathrm s}01$, Göttingen $10^{\mathrm u}$ $22^{\mathrm m}$ $29^{\mathrm s}69$, Cronach $10^{\mathrm u}$ $28^{\mathrm m}$ $3^{\mathrm s}50$.

\par\indent Thus the longitude of Cronach, from comparison with

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll}
Göttingen & $35^{\mathrm m}$ $55^{\mathrm s}81$ \\
Mannheim & 35 \quad $57.49$ \\
mean & 35 \quad $56.65$ or in degrees $28^{\circ}$ $59^{\prime}$ $10^{\prime\prime}$ \\
\end{tabular}
\end{center}
\SourceLeaf{359}\par\indent The colonel puts the elevation of the pole at $=50^{\circ}$ $14^{\prime}$ $42^{\prime\prime}6$.

\par\indent Work on our new observatory is proceeding briskly this summer too. I expect a 12-inch repeating circle from \textsc{Reichenbach} soon. Dr. \textsc{Gerling} is going to the lyceum in Cassel as a teacher of mathematics. He will take up his post in September. His skill and zeal make it desirable that he should be able to pursue astronomical work there as well. His qualifying dissertation on stellar occultations and eclipses, especially on the solar eclipse of 1820 (7 Sept.), which will be annular here (but not in Berlin), is now being printed.
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (letter of 4 August 1812)}{en-pallas1812aug4}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-359-lower}{}\label{native-359-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXVI, pp. 199\;..\;203. August 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 4 August 1812.\end{flushright}
\par\indent Some time ago I told you about the first sighting of \emph{Pallas} this year. I have made only a few observations of my own since then. Around the time of opposition the planet stayed too high above our observing site all night for us to make micrometric comparisons with our best instrument. Since it was only of the tenth magnitude, it was not visible at all with the mural quadrant. I therefore made do with observing it once around that time with a weaker instrument fitted with a ring micrometer. The resulting declination was rather unreliable.

\Needspace{11\baselineskip}\par\indent Here are all my observations:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{9\baselineskip}\par\indent Dr. \textsc{Olbers} had made the following two observations in Bremen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent From Paris he was kind enough to send me the following four meridian observations by Dr. \textsc{Burkhardt}:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{20\baselineskip}\par\indent The second observation was reported to be less accurate. These are all the observations from this year that I have heard of. Mr. \textsc{Nicolai} compared them all with the elements and found the following agreement:
\SourceLeaf{360}\begin{center}
\emph{Difference.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent I attribute it chiefly to the influence of Saturn and Mars that the elements differ by 1 minute at this year’s opposition. In deriving them, the perturbations from Jupiter were taken into account as precisely as possible, and the elements fitted all seven of the first oppositions so closely. Mr. \textsc{Nicolai} has already made a preliminary calculation of the perturbations due to Saturn under my supervision. A second, more precise calculation will soon be made either by this exceptionally skilled and practiced calculator or by me. I will discuss its outcome in more detail in due course.

\par\indent Mr. \textsc{Nicolai} determined the opposition from the June observations as follows.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
1812 June 10. $3^{\mathrm u}\;2^{\mathrm m}\;48^{\mathrm s}$\\Mean time, Göttingen meridian
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $259^{\circ}\;27^{\prime}\;51^{\prime\prime}7$\\
True geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $48\;18\;26.1\;\mathrm{N}.$\\
\end{tabular}\end{center}

\Needspace{18\baselineskip}\par\indent In the meantime I have tried to see how closely all eight oppositions observed so far can still be brought into agreement when only Jupiter’s perturbations are taken into account. The following corrections must be made to the elements for that purpose:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Correction to the epoch 1810 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-13^{\prime\prime}31$\\
to the daily mean motion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-0.01200$\\
to the longitude of perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-17^{\prime\prime}57$\\
to the angle of eccentricity & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-4.09$\\
to the logarithm of the semimajor axis & $.\;.\;.\;.\;.\;.\;,$ & $+0.0000045$\\
to the longitude of the node & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+0^{\prime\prime}80$\\
to the inclination of the orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-1^{\prime\prime}21$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\noindent With these corrections all eight oppositions agree as follows:

\begin{center}
\emph{Difference}
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
Opposition & Mean longitude & Helioc. latitude \\
\hline
1803 & $+5^{\prime\prime}8$ & $-2^{\prime\prime}8$ \\
1804 & $-12.9$ & $-9.7$ \\
1805 & $-15.2$ & $-0.7$ \\
1807 & $+8.3$ & $-5.8$ \\
1808 & $+16.0$ & $+11.7$ \\
1809 & $+13.0$ & $-1.5$ \\
1811 & $+11.7$ & $-9.5$ \\
1812 & $-25.9$ & $+6.1$ \\
\end{tabular}
\end{center}

\par\indent I will add only that where the numbers given here differ somewhat from those already printed elsewhere, this is the result of a later correction to the calculation.

\Needspace{13\baselineskip}\par\indent Mr. \textsc{Nicolai} has calculated next year’s opposition \emph{in advance} as follows:
\SourceLeaf{361}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Time 1813 Aug. 18\quad $8^{\mathrm u}\;50^{\mathrm m}\;5^{\mathrm s}$\\Mean time in Göttingen
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $325^{\circ}\;24^{\prime}\;17^{\prime\prime}9$\\
Geocentr. latitude & $.\;.\;.\;,\;.\;.\;.\;.$ & $24\;37\;23.8\;\mathrm{N}.$\\
\end{tabular}\end{center}

\par\indent I have also observed \emph{Juno} several times. It was extremely faint this year. In my next letter I will give a detailed report on the results inferred from those observations, together with an ephemeris for next year calculated by Mr. \textsc{Wachter}.
\clearpage
%
\pdfbookmark[1]{Pallas (report of 8 August 1812)}{en-pallas1812aug8}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-361-lower}{}\label{native-361-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 127, pp. 1257\;..\;1259, 8 Aug. 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Issue 67 of this journal [p. 349 of this volume] has already reported the first sighting of Pallas this year and the striking agreement of its position with the ephemeris calculated from the theory of perturbations. Few observations have been made at the local observatory since then. Around the time of opposition in particular, poor weather, moonlight and the planet’s inconveniently high position for this site allowed only one observation. The following are all the observations Professor \textsc{Gauss} made at our observatory this year:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mean time & \shortstack{Right\\ascension} & \shortstack{Northern\\declination} \\
\hline
April 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $269^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & $16^{\circ}\;38^{\prime}\;0^{\prime\prime}$ \\
May 2 & 10 \quad 36 \quad 6 & 268 \quad 42 \quad 5.3 & 21 \quad 4 \quad 31.7 \\
— 4 & 10 \quad 44 \quad 44 & 268 \quad 31 \quad 38.0 & 21 \quad 25 \quad 4.3 \\
June 7 & 11 \quad 13 \quad 51 & 262 \quad 50 \quad 51.1 & 25 \quad 2 \quad 56.6 \\
\end{tabular}
\end{center}

\par\indent At the last observation, the planet was of the tenth magnitude.

\par\indent Professor \textsc{Gauss} had invited several of his astronomer friends elsewhere, who have better equipment at their disposal, to observe Pallas around the time of opposition. According to the reports received so far, however, they were unable to do so at the Imperial Observatory in Paris or in Marseille or Berlin. This is hardly surprising, since the planet is so faint this year that it is scarcely visible with fixed instruments when even the slightest illumination is used. Only Mr. \textsc{Burckhardt} was fortunate enough to obtain the following meridian observations at the observatory of the military school in Paris:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mean time & \shortstack{Right\\ascension} & \shortstack{Northern\\declination} \\
\hline
June 5 & $12^{\mathrm u}\;35^{\mathrm m}\;57^{\mathrm s}4$ & $263^{\circ}\;15^{\prime}\;24^{\prime\prime}0$ & $24^{\circ}\;58^{\prime}\;28^{\prime\prime}5$ \\
6 & 12 \quad 33 \quad 10.5 & 263 \quad 2 \quad 35 & 25 \quad 0 \quad 30 \\
8 & 12 \quad 21 \quad 37.0 & 262 \quad 37 \quad 6.5 & 25 \quad 3 \quad 57.7 \\
11 & 12 \quad 7 \quad 15.7 & 261 \quad 58 \quad 37.8 & 25 \quad 6 \quad 29.3 \\
\end{tabular}
\end{center}

\par\indent Professor \textsc{Gauss} gave these observations to Mr. \textsc{Nicolai} to calculate the opposition from them. His result is as follows:
\SourceLeaf{362}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Opposition of Pallas 1812 June 10. $3^{\mathrm u}\;2^{\mathrm m}\;48^{\mathrm s}$\\mean time at the Göttingen meridian
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $259^{\circ}\;37^{\prime}\;51^{\prime\prime}7$\\
True geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $48\;16\;26.1\;\mathrm{N}.$\\
\end{tabular}\end{center}

\par\indent This is now the \emph{eighth} observed opposition of Pallas since its discovery. The result differs from the advance calculation Mr. \textsc{Nicolai} made a year earlier by 29 minutes in time, 1 minute in longitude, and 10 seconds in latitude (see Gött. gel. Anz. 1811, p. 1292 [p. 329 of this volume]). Professor \textsc{Gauss} believes that even in these small differences he can already recognize with certainty the influence of the still unexamined perturbations due to Saturn and Mars. All the preparations for calculating Saturn’s perturbations have already been made, and we will give a fuller account of them in due course. In the meantime Professor \textsc{Gauss} has investigated how closely all eight oppositions observed so far can still be represented if only the perturbations due to Jupiter are taken into account. The result is that the following adjustments are needed to obtain the closest possible agreement.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
\shortstack[l]{the epoch of mean longitude\\on 10 June 1812 by} & $.\;.\;.\;.$ & $-26^{\prime\prime}95$\\
the daily mean motion by & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-0^{\prime\prime}01225$\\
the logarithm of the semiaxis by & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+0.0000046$\\
the longitude of perihelion by & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-18^{\prime\prime}84$\\
the angle of eccentricity by & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-3^{\prime\prime}92$\\
the longitude of the node by & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+0^{\prime\prime}80$\\
the inclination of the orbit by & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-1^{\prime\prime}21$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\noindent The observed and calculated opposition then agree as follows:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & \multicolumn{2}{c}{Difference in} \\
Opposition & mean longitude & heliocentr. latitude \\
\hline
1803 & $+$\ 6$^{\prime\prime}$4  & $-$\ 2$^{\prime\prime}$8 \\
1804 & $-$10.9 & $-$9.7 \\
1805 & $-$13.8 & $-$0.7 \\
1807 & $+$10.2 & $-$5.8 \\
1808 & $+$19.1 & $+$11.7 \\
1809 & $+$16.1 & $-$1.5 \\
1811 & $+$14.2 & $-$9.5 \\
1812 & $-$22.3 & $+$6.1 \\
\end{tabular}
\end{center}

\par\indent According to Mr. \textsc{Nicolai}’s calculation, the \emph{ninth} opposition will occur on 18 August 1813 at $9^{\mathrm u}$, at longitude $325^{\circ}\;24^{\prime}$ and geocentric latitude $24^{\circ}\;37^{\prime}$~N.
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (22 August 1812)}{en-bode1812aug22}
\clearpage\fancyhead[L]{\small GAUSS TO BODE.}\hypertarget{native-362-lower}{}\label{native-362-lower}
\begin{center}\textbf{GAUSS TO BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1815. pp. 245\;..\;249. Berlin 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 22 August 1812.\end{flushright}
\par\indent Unless I am mistaken, I have already told you about the first sighting of Pallas. There have been only a few observations here this time. Around the time of opposition the
\SourceLeaf{363}planet was too high in the sky at our site to observe with the usual instrument and ring micrometer. I therefore had to use another, inferior instrument. Even then, poor weather and moonlight allowed me only one observation. Here are all my observations:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
& Mean time & Apparent R.A. & Northern decl.\\\hline
April 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $269^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & $16^{\circ}\;38^{\prime}$\\
May 2 & $10\;36\;6$ & $268\;42\;5.3$ & $21\;4\;31^{\prime\prime}7$\\
— 4 & $10\;44\;44$ & $268\;31\;38.0$ & $21\;25\;4.3$\\
June 7 & $11\;13\;51$ & $262\;50\;51.1$ & $25\;2\;56.6$\\
\end{tabular}\end{center}

\par\indent Apart from two earlier observations by Dr. \textsc{Olbers}, the only observations from elsewhere that have been sent to me are four meridian observations by Dr. \textsc{Burckhardt} at the observatory of the military school in Paris. I had them printed in no. 127 of our Gelehrte Anzeigen [p. 356 of this volume]. Mr. \textsc{Nicolai}, whose skill as a calculator you already know, calculated the opposition from these data:

\Needspace{10\baselineskip}1812 June 10. $3^{\mathrm u}\;2^{\mathrm m}\;48^{\mathrm s}$ Mean time in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $259^{\circ}\;27^{\prime}\;51^{\prime\prime}7$\\
True geoc. latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $48\;16\;26.1\;\mathrm{N}.$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent With only the following small corrections made to the latest elements,

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rl}
$-13^{\prime\prime}29$ & to the epoch of longitude 1810\\
$-0.01200$ & to the daily motion\\
$-17.57$ & to the longitude of perihelion\\
$-4.09$ & to the angle of eccentricity\\
$+0^{\prime\prime}80$ & to the longitude of the node\\
$-1.21$ & to the inclination of the orbit\\
$+0.0000045$ & to the logarithm of the semimajor axis;\\
\end{tabular}\end{center}

\Needspace{17\baselineskip}\noindent the closest possible agreement was as follows.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
& \multicolumn{2}{c}{Difference}\\
Oppos. & Mean longitude & Helioc. latitude\\\hline
$1803$ & $-5^{\prime\prime}06$ & $-2^{\prime\prime}78$\\
$1804$ & $-12.95$ & $-9.66$\\
$1805$ & $-15.20$ & $-0.67$\\
$1807$ & $+8.28$ & $-5.77$\\
$1808$ & $+16.04$ & $+11.67$\\
$1809$ & $+13.00$ & $-1.48$\\
$1811$ & $+11.73$ & $-9.53$\\
$1812$ & $-25.92$ & $+6.15$\\
\end{tabular}\end{center}

\par\indent I attribute these differences chiefly to the perturbations due to Saturn and Mars, since only the perturbations due to Jupiter have been taken into account so far. The latter, however, are by far the largest. The first calculation of them gave me about 400 equations. In a second, more complete calculation on which I have made a small start, about 1000 will be developed that exceed $0^{\prime\prime}1$. According to Mr. \textsc{Nicolai}’s calculation, the next opposition will occur

\Needspace{10\baselineskip}1813 August 18. $8^{\mathrm u}\;50^{\mathrm m}\;5^{\mathrm s}$ Mean time in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{17\baselineskip}\SourceLeaf{364}\par\indent Observations of \emph{Juno} were extremely difficult this year. Even finding it in the Milky Way, which teems with faint stars, took a great deal of effort because the planet was so faint. It was only about the 11th magnitude, and even later did not reach the 10th. Once I had found it, however, I was fortunate enough to make 4 good observations, which I give you here.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{15\baselineskip}\par\indent Mr. \textsc{Wachter} determined the opposition from these observations by a method of my own, which allows observations farther away in time than the usual procedure does. I must save its explanation for another occasion. Here is his result:

1812 June 29. $19^{\mathrm u}\;51^{\mathrm m}\;43^{\mathrm s}$ Mean time in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{14\baselineskip}\par\indent The differences between my latest elements and the observations were determined in the usual way. Mr. \textsc{Wachter} calculated the following:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent The same skilled calculator also fitted the elements of the 4 most recent oppositions by the method I explained in volume I of the Neuen Comment. of our Royal Society [p. 1 of this volume], and found the following results:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Finally, he also calculated the ephemeris for Juno for next year, and I have the pleasure of enclosing a copy. It does not appear that Juno has been observed anywhere else this year.

\par\indent Professor \textsc{Harding} observed Vesta a few times with the ring micrometer. The ephemeris gave the right ascension about $11^{\prime}$ too small. No doubt its $\Opposition$ can be determined very well from meridian observations. I have chosen to have no new calculations made before then. It will also be enough for a new ephemeris to begin around the end of 1813, so none will yet be needed for the yearbook for 1815.

\SourceLeaf{365}\par\indent Ceres was also observed here a few times on and off the meridian around the time of $\Opposition$. No calculations have yet been made from these observations, however.

\par\indent Professor \textsc{Harding} and I spent an evening looking in vain for the new comet announced in the newspapers.

\clearpage
%
\pdfbookmark[1]{Juno (9 September 1812)}{en-juno1812sept9}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-365-lower}{}\label{native-365-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXVI. pp. 297\;..\;299. September 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 9 Sept. 1812.\end{flushright}
\par\indent Today I want to follow up with my observations of \emph{Juno}. Finding this small planet took an extraordinary amount of effort this year, since it barely reached the 11th magnitude and lay right in the Milky Way. On top of that, moonlight and poor weather interrupted the search. I therefore obtained only four observations, though I consider all of them very good.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1812 & Mean time & R.A. & Declination\\\hline
June 7 & $12^{\mathrm u}\;21^{\mathrm m}\;0^{\mathrm s}$ & $282^{\circ}\;21^{\prime}\;24^{\prime\prime}5$ & $4^{\circ}\;41^{\prime}\;44^{\prime\prime}6$ S.\\
13 & $12\;51\;12$ & $281\;16\;32.9$ & $4\;33\;39.6$\\
July 12 & $11\;35\;28$ & $275\;5\;10.3$ & $5\;6\;11.2$\\
13 & $11\;28\;12$ & $274\;52\;49.9$ & $5\;9\;20.0$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent My X elements give the following differences:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
& R.A. & Decl.\\\hline
June 7 & $+21^{\prime\prime}8$ & $-35^{\prime\prime}9$\\
13 & $+31.0$ & $-34.7$\\
July 12 & $+22\;4$ & $-46.9$\\
13 & $+26.2$ & $-45.0$\\
\end{tabular}\end{center}

\par\indent Mr. \textsc{Wachter} took on the task of calculating the opposition from these observations. I recommended a method I have long used for this purpose. It has the advantage that observations somewhat farther away in time can also be used for the opposition without concern. I will write to you another time about this procedure in a little more detail. Mr. \textsc{Wachter}’s result is as follows:

\Needspace{8\baselineskip}\begin{center}
\emph{Opposition of Juno} 1812.
\end{center}

29 June $19^{\mathrm u}\;51^{\mathrm m}\;43^{\mathrm s}$ Mean time in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $278^{\circ}\;15^{\prime}\;21^{\prime\prime}3$\\
True geocentric latitude & $.\;.\;.\;.\;.\;.$ & $18\;36\;56.9$\\
\end{tabular}\end{center}

\Needspace{19\baselineskip}\par\indent Mr. \textsc{Wachter} also corrected the elements on the basis of the last four observed oppositions (the one in 1810 was missed, as you know). He followed the method presented in volume I of the \emph{Comment. Nov. Soc. Sc. Götting.} [p. 1 of this volume] and found the following:
\SourceLeaf{366}\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoch 1813, Göttingen meridian & $.\;.\;.\;.\;.\;.\;.$ & $342^{\circ}\;56^{\prime}\;32^{\prime\prime}2$\\
Daily mean tropical motion & $.\;.\;.\;.\;.\;.$ & $813^{\prime\prime}25748$\\
Perihelion 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;16^{\prime}\;52^{\prime\prime}3$\\
Node 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;10\;58.9$\\
Inclination of the orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;17.2$\\
Angle of eccentricity & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;58.1$\\
Logarithm of the semimajor axis & $.\;.\;.\;.\;.\;.\;.$ & $0.4265679$\\
\end{tabular}\end{center}

\par\indent Now that the secular changes in the elements of the orbits of Ceres and Pallas are known insofar as they are due to Jupiter (compared with whose effect the other planets are quite insignificant), I asked Mr. \textsc{Enke}, a talented young man and a calculator as skilled as he is careful, to investigate whether the distance between the orbits of Ceres and Pallas, which is known to be fairly small at the ascending node of the orbit of Ceres on that of Pallas — the very circumstance that led Dr. \textsc{Olbers} to his well-known hypothesis — is now decreasing or increasing, that is, whether the orbits are approaching an actual intersection or moving away from one. The latter would obviously favor \textsc{Olbers}’s hypothesis, but the result is just the reverse. The distance was formerly greater than it is now. Mr. \textsc{Enke} finds the following radius vectors

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c||c|c|c}
& \multicolumn{3}{c||}{\shortstack{at the $\AscendingNode$ of the orbit of Ceres\\on that of Pallas}} & \multicolumn{3}{c}{\shortstack{at the $\DescendingNode$ of the orbit of Ceres\\on that of Pallas}}\\
Year & Ceres & Pallas & Difference & Ceres & Pallas & Difference\\\hline
$808$ & $2.82294$ & $2.70322$ & $-0.11972$ & $2.67612$ & $2.37780$ & $-0.29832$\\
$1808$ & $2.92427$ & $2.84945$ & $-0.07482$ & $2.59569$ & $2.40346$ & $-0.19223$\\
$3475$ & $2.95374$ & $2.95743$ & $+0.00369$ & $2.57987$ & $2.49163$ & $-0.08824$\\
\end{tabular}\end{center}

\par\indent On this basis, an actual intersection at the $\AscendingNode$ would occur around the year 3397, which may be regarded as approximately correct. Of course, there will also have been an intersection at some time in the past. From the trend of the numbers in the fourth and sixth columns, however, we can at least conclude that this could only have happened at an epoch many thousands of years away. Thus if one wishes to accept Dr. \textsc{Olbers}’s hypothesis about the origin of the new planets, that origin lies in a past so distant that it cannot yet be calculated, before the times covered by our history.
\clearpage
%
\pdfbookmark[1]{Vesta (24 December 1812)}{en-vesta1812dec24}
\clearpage\fancyhead[L]{\small VESTA.}\hypertarget{native-366-lower}{}\label{native-366-lower}
\begin{center}\textbf{VESTA.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 205. pp. 2041\;..\;2045. 24 December 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In October of this year, Vesta, the most recently discovered of the new planets, came into opposition with the Sun for the fourth time since its discovery. The fourth opposition is always especially important for the theory of a new planet, since it first makes it possible to determine the orbit from oppositions alone. So Vesta was observed on the meridian at our observatory around the time of opposition as often as the poor weather allowed. Professor \textsc{Gauss} paid particular attention to the declinations. The right \SourceLeaf{367}ascensions were therefore measured only in passing, since there was reason to hope that other observatories could provide better measurements than the mural quadrant. It was all the more necessary to limit the observations to what the mural quadrant could measure well because the planet was considerably less than half as bright as at the previous year’s opposition. It was therefore often difficult to observe this time with the instrument, which gathered little light. Vesta was observed five times in all. The observations on 24 and 27 October, however, were closer to estimates because atmospheric conditions were very poor. The three declinations on 25 October, 28 October and 1 November should be regarded as very good. On 1 November the right ascension was measured only incidentally, at a single wire.

\medskip
\Needspace{12\baselineskip}\noindent\emph{Observation of Vesta in Göttingen.}

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{13\baselineskip}\par\indent At the Seeberg Observatory the planet could be observed only twice. Mr. von \textsc{Lindenau} communicated the following observations to Professor \textsc{Gauss}:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\par\indent Finally, Mr. von \textsc{Zach} made the following meridian observations at his observatory near Marseille:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent All these observations were compared with the latest elements, communicated in the Monatl. Corresp., vol. XXIV, p. 502. To obtain better agreement, the epoch was increased by $12^{\prime}\,47^{\prime\prime}3$, giving the following differences.

\medskip
\Needspace{14\baselineskip}\noindent\emph{Observations in Göttingen.} 

\begin{center}
Difference

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\SourceLeaf{368}\noindent\emph{Observations at the Seeberg Observatory.}

\begin{center}
Difference.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\medskip
\Needspace{15\baselineskip}\noindent\emph{Observations at Lacapellete near Marseille.}

\begin{center}
Difference.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent The right ascensions can be seen to agree well, while the declinations agree less closely. Professor \textsc{Gauss} felt he should rely chiefly on the three declinations observed here, which agree very well with one another. There appears to have been an error of 4 minutes in Mr. von \textsc{Zach}’s observation on 23 October. On that assumption, at least the four observations on 23, 24, 26 and 29 October agree fairly well with one another and agree closely with those made here. The following result was finally obtained for the opposition:

\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{22\baselineskip}\par\indent Professor \textsc{Gauss} then entrusted Mr. \textsc{Enke} with correcting the elements on the basis of the four oppositions observed so far. Mr. \textsc{Enke} is studying astronomy here with outstanding success and is already highly skilled in astronomical calculation. His result is as follows:

\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent According to Mr. \textsc{Enke}’s calculation from these elements, the next opposition will occur on 13 February 1814 at $10^{\mathrm u}\;21^{\mathrm m}\;26^{\mathrm s}$, at longitude $144^{\circ}\,37^{\prime}\,51^{\prime\prime}$ and latitude $8^{\circ}\,2^{\prime}\,19^{\prime\prime}$ N., when the planet’s brightness will be $= 0.08698$. At the first four oppositions it was

\medskip
\begin{center}%
\end{center}

\medskip
\noindent A complete ephemeris for 1813 and 1814, calculated by Mr. \textsc{Enke}, will appear elsewhere.

\Needspace{39\baselineskip}\SourceLeaf{369}\par\indent We take this opportunity to give a brief account of an important piece of work that Mr. \textsc{Nicolai} has just completed on the second comet of 1811. This comet has already been discussed twice in these pages (1811, no. 201, and 1812, no. 15 [pp. 342 and 345 of this volume]). The latter issue reported the results of Mr. \textsc{Nicolai}’s calculations. The exceptional precision that observations of this comet allowed, and the appreciable span they covered, seemed to Professor \textsc{Gauss} sufficient to reach some conclusion about the ellipticity of the orbit. He therefore encouraged Mr. \textsc{Nicolai} to undertake this interesting investigation, and the outcome fully confirmed that judgment. Of all comets whose orbital periods have been calculated from a single apparition, this one surely ranks among those whose periods are best determined. Mr. \textsc{Nicolai}’s result is as follows:

\Needspace{22\baselineskip}\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Passage through perihelion 1811 Nov. 11.\\$0^{\mathrm u}\;26^{\mathrm m}\;4^{\mathrm s}$
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Longitude of perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $47^{\circ}\;27^{\prime}\;27^{\prime\prime}1$\\
Longitude of the ascending node & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $93\;1\;52.1$\\
\end{tabular}\end{center}
\noindent both reckoned from the mean equinox of 1 January 1812
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Inclination of the orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;17^{\prime}\;11^{\prime\prime}0$\\
Logarithm of the least distance & $.\;.\;.\;.\;.\;.\;.$ & $0.1992359$\\
Eccentricity & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.98271088$\\
Semimajor axis & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $91.5088$\\
Sidereal orbital period & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $875.4\;\text{years.}$\\
\end{tabular}\end{center}

\par\indent Mr. \textsc{Nicolai} is saving a detailed account of this work for publication elsewhere. It shows the excellent agreement of this ellipse with the observations and the impossibility of reconciling them with a parabolic orbit.
\clearpage
%
\pdfbookmark[1]{Comet (April 1813)}{en-comet1813apr}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-369-lower}{}\label{native-369-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXVII. pp. 388\;..\;389. April 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\GaussNewcommand{\CometThreeSixNineA}{\hbox{\vrule width0pt height8.041667bp depth0pt\pdfliteral{q 0 g 8.583333 7.500000 m 8.083333 7.500000 l 8.083333 7.375000 l 7.916667 7.333333 l 7.916667 7.208333 l 7.750000 7.166667 l 7.750000 7.000000 l 7.541667 6.958333 l 7.541667 6.833333 l 7.375000 6.791667 l 7.333333 6.625000 l 7.000000 6.625000 l 7.000000 6.458333 l 6.833333 6.416667 l 6.833333 6.291667 l 6.666667 6.250000 l 6.625000 6.083333 l 6.458333 6.083333 l 6.458333 5.916667 l 6.291667 5.875000 l 6.250000 5.708333 l 6.125000 5.708333 l 6.125000 5.375000 l 5.958333 5.333333 l 5.916667 5.166667 l 5.750000 5.166667 l 5.750000 5.041667 l 5.583333 5.000000 l 5.541667 4.833333 l 5.208333 4.833333 l 5.208333 4.666667 l 5.041667 4.625000 l 5.041667 4.500000 l 4.875000 4.458333 l 4.833333 4.291667 l 4.500000 4.291667 l 4.500000 4.125000 l 4.333333 4.083333 l 4.291667 3.916667 l 4.125000 3.916667 l 4.125000 3.791667 l 3.958333 3.750000 l 3.916667 3.541667 l 3.791667 3.541667 l 3.750000 3.750000 l 3.541667 3.791667 l 3.541667 4.083333 l 3.750000 4.125000 l 3.791667 4.333333 l 4.083333 4.333333 l 4.083333 4.458333 l 4.291667 4.500000 l 4.291667 4.625000 l 4.458333 4.666667 l 4.458333 4.833333 l 4.625000 4.875000 l 4.666667 5.041667 l 4.833333 5.041667 l 4.875000 5.208333 l 5.166667 5.208333 l 5.208333 5.375000 l 5.375000 5.375000 l 5.375000 5.541667 l 5.541667 5.583333 l 5.541667 5.708333 l 5.708333 5.750000 l 5.750000 5.916667 l 5.916667 5.916667 l 5.916667 6.083333 l 6.083333 6.125000 l 6.083333 6.250000 l 6.250000 6.291667 l 6.291667 6.458333 l 6.625000 6.458333 l 6.625000 6.625000 l 6.791667 6.666667 l 6.791667 6.791667 l 6.958333 6.833333 l 7.000000 7.000000 l 7.166667 7.000000 l 7.208333 7.208333 l 7.500000 7.208333 l 7.541667 7.375000 l 7.708333 7.375000 l 7.708333 7.708333 l 7.541667 7.708333 l 7.500000 7.875000 l 6.666667 7.875000 l 6.666667 7.750000 l 6.458333 7.708333 l 6.458333 7.541667 l 6.291667 7.500000 l 6.291667 7.375000 l 6.125000 7.333333 l 6.083333 7.166667 l 5.958333 7.166667 l 5.958333 7.000000 l 5.750000 6.958333 l 5.750000 6.833333 l 5.583333 6.791667 l 5.541667 6.625000 l 5.416667 6.625000 l 5.416667 6.458333 l 5.208333 6.416667 l 5.208333 6.291667 l 5.041667 6.250000 l 5.000000 6.083333 l 4.875000 6.083333 l 4.875000 5.916667 l 4.666667 5.875000 l 4.666667 5.750000 l 4.500000 5.708333 l 4.458333 5.541667 l 4.333333 5.541667 l 4.291667 5.333333 l 4.125000 5.333333 l 4.125000 5.041667 l 3.958333 5.000000 l 3.916667 4.833333 l 3.583333 4.833333 l 3.583333 4.666667 l 3.416667 4.625000 l 3.375000 4.458333 l 3.041667 4.458333 l 3.041667 4.333333 l 2.875000 4.291667 l 2.833333 4.333333 l 2.833333 4.625000 l 3.000000 4.666667 l 3.000000 4.833333 l 3.208333 4.875000 l 3.250000 5.041667 l 3.541667 5.041667 l 3.583333 5.208333 l 3.750000 5.208333 l 3.750000 5.333333 l 3.916667 5.375000 l 3.916667 5.541667 l 4.083333 5.583333 l 4.125000 5.750000 l 4.291667 5.750000 l 4.291667 5.875000 l 4.458333 5.916667 l 4.458333 6.083333 l 4.625000 6.125000 l 4.666667 6.291667 l 4.833333 6.291667 l 4.833333 6.416667 l 5.000000 6.458333 l 5.000000 6.625000 l 5.166667 6.666667 l 5.208333 6.833333 l 5.375000 6.833333 l 5.375000 6.958333 l 5.541667 7.000000 l 5.541667 7.166667 l 5.708333 7.208333 l 5.708333 7.500000 l 5.916667 7.541667 l 5.916667 7.875000 l 5.750000 7.875000 l 5.708333 8.041667 l 5.041667 8.041667 l 5.000000 7.875000 l 4.666667 7.875000 l 4.666667 7.750000 l 4.500000 7.708333 l 4.500000 7.375000 l 4.333333 7.333333 l 4.291667 7.166667 l 4.125000 7.166667 l 4.125000 7.000000 l 3.958333 6.958333 l 3.958333 6.666667 l 3.791667 6.625000 l 3.750000 6.416667 l 3.583333 6.416667 l 3.583333 6.125000 l 3.416667 6.083333 l 3.416667 5.916667 l 3.250000 5.875000 l 3.208333 5.708333 l 3.041667 5.708333 l 3.041667 5.583333 l 2.875000 5.541667 l 2.833333 5.333333 l 2.708333 5.333333 l 2.708333 5.041667 l 2.500000 5.000000 l 2.500000 4.875000 l 2.333333 4.833333 l 2.333333 4.666667 l 2.166667 4.625000 l 2.125000 4.458333 l 1.791667 4.458333 l 1.750000 4.291667 l 1.250000 4.291667 l 1.208333 4.083333 l 0.916667 4.083333 l 0.916667 3.958333 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.541667 3.583333 l 0.375000 3.541667 l 0.375000 3.041667 l 0.166667 3.000000 l 0.166667 1.958333 l 0.000000 1.916667 l 0.000000 1.416667 l 0.166667 1.375000 l 0.166667 1.083333 l 0.333333 1.083333 l 0.375000 0.875000 l 0.500000 0.875000 l 0.541667 0.708333 l 0.708333 0.666667 l 0.708333 0.541667 l 0.875000 0.541667 l 0.916667 0.375000 l 1.208333 0.375000 l 1.250000 0.166667 l 1.750000 0.166667 l 1.791667 0.000000 l 3.208333 0.000000 l 3.208333 0.125000 l 3.375000 0.166667 l 3.375000 0.333333 l 3.541667 0.375000 l 3.583333 0.541667 l 3.750000 0.541667 l 3.750000 0.666667 l 3.916667 0.708333 l 3.958333 0.875000 l 4.083333 0.875000 l 4.083333 1.375000 l 4.291667 1.416667 l 4.291667 2.666667 l 4.083333 2.708333 l 4.083333 3.208333 l 4.125000 3.250000 l 4.458333 3.250000 l 4.500000 3.416667 l 4.833333 3.416667 l 4.833333 3.541667 l 5.000000 3.583333 l 5.041667 3.791667 l 5.375000 3.791667 l 5.375000 3.916667 l 5.541667 3.958333 l 5.583333 4.125000 l 5.916667 4.125000 l 5.916667 4.291667 l 6.083333 4.333333 l 6.125000 4.500000 l 6.416667 4.500000 l 6.458333 4.666667 l 6.625000 4.666667 l 6.625000 4.833333 l 6.791667 4.875000 l 6.791667 5.000000 l 6.958333 5.041667 l 7.000000 5.208333 l 7.166667 5.208333 l 7.166667 5.333333 l 7.333333 5.375000 l 7.333333 5.541667 l 7.500000 5.583333 l 7.541667 5.750000 l 7.875000 5.750000 l 7.875000 5.875000 l 8.041667 5.916667 l 8.041667 6.083333 l 8.250000 6.125000 l 8.250000 6.250000 l 8.416667 6.291667 l 8.458333 6.458333 l 8.583333 6.458333 l h 1.625000 3.583333 m 2.666667 3.583333 l 2.708333 3.416667 l 3.000000 3.416667 l 3.041667 3.250000 l 3.208333 3.250000 l 3.250000 3.041667 l 3.416667 3.000000 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.625000 l 3.041667 1.583333 l 3.041667 1.416667 l 2.875000 1.375000 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.500000 1.041667 l 2.458333 0.833333 l 1.625000 0.833333 l 1.583333 1.041667 l 1.458333 1.041667 l 1.416667 1.208333 l 1.250000 1.208333 l 1.208333 1.375000 l 1.041667 1.416667 l 1.041667 1.583333 l 0.875000 1.625000 l 0.875000 1.750000 l 0.666667 1.791667 l 0.666667 2.458333 l 0.875000 2.500000 l 0.875000 2.833333 l 1.041667 2.875000 l 1.041667 3.000000 l 1.208333 3.041667 l 1.208333 3.208333 l 1.416667 3.250000 l 1.416667 3.375000 l 1.583333 3.416667 l h f* Q}\kern8.583333bp}}
\GaussNewcommand{\CometThreeSixNineB}{\hbox{\vrule width0pt height8.083333bp depth0pt\pdfliteral{q 0 g 8.416667 7.541667 m 8.083333 7.541667 l 8.083333 7.375000 l 7.916667 7.333333 l 7.916667 7.208333 l 7.750000 7.166667 l 7.708333 7.000000 l 7.583333 7.000000 l 7.541667 6.791667 l 7.375000 6.791667 l 7.333333 6.625000 l 7.041667 6.625000 l 7.000000 6.666667 l 7.000000 7.000000 l 7.166667 7.041667 l 7.208333 7.208333 l 7.541667 7.208333 l 7.541667 7.333333 l 7.708333 7.375000 l 7.708333 7.708333 l 7.583333 7.708333 l 7.541667 7.875000 l 6.666667 7.875000 l 6.625000 7.708333 l 6.291667 7.708333 l 6.250000 7.541667 l 5.958333 7.541667 l 5.916667 7.708333 l 5.750000 7.708333 l 5.708333 7.875000 l 5.541667 7.916667 l 5.541667 8.083333 l 5.208333 8.083333 l 5.166667 7.875000 l 4.875000 7.875000 l 4.833333 7.708333 l 4.666667 7.708333 l 4.666667 7.583333 l 4.500000 7.541667 l 4.500000 7.375000 l 4.333333 7.333333 l 4.291667 7.166667 l 4.125000 7.166667 l 4.125000 7.041667 l 3.958333 7.000000 l 3.958333 6.833333 l 3.791667 6.791667 l 3.750000 6.625000 l 3.583333 6.625000 l 3.583333 6.291667 l 3.416667 6.250000 l 3.416667 6.125000 l 3.250000 6.083333 l 3.208333 5.916667 l 3.041667 5.916667 l 3.041667 5.750000 l 2.875000 5.708333 l 2.875000 5.416667 l 2.708333 5.375000 l 2.708333 5.208333 l 2.541667 5.166667 l 2.500000 5.000000 l 2.333333 5.000000 l 2.333333 4.875000 l 2.166667 4.833333 l 2.125000 4.666667 l 2.000000 4.666667 l 1.958333 4.458333 l 1.791667 4.458333 l 1.750000 4.291667 l 1.250000 4.291667 l 1.208333 4.125000 l 0.916667 4.125000 l 0.916667 3.958333 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.500000 3.583333 l 0.375000 3.583333 l 0.375000 3.250000 l 0.166667 3.208333 l 0.166667 2.708333 l 0.000000 2.666667 l 0.000000 1.625000 l 0.166667 1.583333 l 0.166667 1.250000 l 0.333333 1.250000 l 0.375000 1.083333 l 0.541667 1.041667 l 0.541667 0.708333 l 0.666667 0.708333 l 0.708333 0.541667 l 1.041667 0.541667 l 1.083333 0.375000 l 1.250000 0.333333 l 1.250000 0.208333 l 1.458333 0.166667 l 1.458333 0.000000 l 3.000000 0.000000 l 3.000000 0.166667 l 3.208333 0.208333 l 3.208333 0.333333 l 3.375000 0.375000 l 3.375000 0.500000 l 3.541667 0.541667 l 3.583333 0.708333 l 3.750000 0.708333 l 3.750000 0.875000 l 3.916667 0.916667 l 3.958333 1.083333 l 4.083333 1.083333 l 4.083333 1.416667 l 4.291667 1.458333 l 4.291667 2.500000 l 4.083333 2.541667 l 4.083333 3.041667 l 4.291667 3.083333 l 4.333333 3.250000 l 4.625000 3.250000 l 4.666667 3.416667 l 5.166667 3.416667 l 5.166667 3.583333 l 5.375000 3.625000 l 5.416667 3.791667 l 5.708333 3.791667 l 5.708333 3.916667 l 5.916667 3.958333 l 5.916667 4.125000 l 6.083333 4.166667 l 6.083333 4.291667 l 6.250000 4.333333 l 6.291667 4.500000 l 6.458333 4.500000 l 6.458333 4.666667 l 6.625000 4.708333 l 6.625000 4.833333 l 6.791667 4.875000 l 6.833333 5.041667 l 7.000000 5.041667 l 7.000000 5.166667 l 7.166667 5.208333 l 7.166667 5.375000 l 7.333333 5.416667 l 7.375000 5.583333 l 7.541667 5.583333 l 7.541667 5.708333 l 7.708333 5.750000 l 7.750000 5.958333 l 8.041667 5.958333 l 8.083333 6.125000 l 8.250000 6.125000 l 8.250000 6.250000 l 8.416667 6.291667 l 8.416667 6.458333 l 8.583333 6.500000 l 8.583333 6.791667 l 8.791667 6.833333 l 8.791667 7.166667 l 8.625000 7.166667 l 8.583333 7.333333 l 8.416667 7.375000 l h 1.458333 3.625000 m 2.125000 3.625000 l 2.166667 3.416667 l 2.833333 3.416667 l 2.875000 3.250000 l 3.000000 3.250000 l 3.041667 3.083333 l 3.208333 3.083333 l 3.250000 2.875000 l 3.416667 2.833333 l 3.416667 2.541667 l 3.250000 2.500000 l 3.250000 1.625000 l 3.041667 1.583333 l 3.041667 1.458333 l 2.875000 1.416667 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.166667 1.041667 l 2.125000 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 1.041667 1.083333 l 1.041667 1.416667 l 0.916667 1.416667 l 0.875000 1.583333 l 0.666667 1.625000 l 0.666667 1.958333 l 0.500000 2.000000 l 0.500000 2.500000 l 0.666667 2.541667 l 0.666667 2.833333 l 0.875000 2.875000 l 0.875000 3.041667 l 1.041667 3.083333 l 1.041667 3.208333 l 1.208333 3.250000 l 1.250000 3.416667 l 1.416667 3.416667 l h 3.916667 5.416667 m 3.958333 5.375000 l 3.958333 5.041667 l 3.791667 5.000000 l 3.750000 4.833333 l 3.583333 4.833333 l 3.541667 4.666667 l 3.250000 4.666667 l 3.250000 4.500000 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.000000 l 3.375000 5.041667 l 3.416667 5.208333 l 3.750000 5.208333 l 3.750000 5.375000 l h 6.833333 6.458333 m 6.833333 6.291667 l 6.666667 6.250000 l 6.666667 6.125000 l 6.500000 6.083333 l 6.458333 5.916667 l 6.291667 5.916667 l 6.291667 5.750000 l 6.125000 5.708333 l 6.125000 5.583333 l 5.958333 5.541667 l 5.916667 5.375000 l 5.750000 5.375000 l 5.708333 5.166667 l 5.416667 5.166667 l 5.375000 5.000000 l 5.208333 5.000000 l 5.208333 4.875000 l 5.041667 4.833333 l 5.000000 4.666667 l 4.875000 4.666667 l 4.875000 4.500000 l 4.666667 4.458333 l 4.666667 4.333333 l 4.500000 4.291667 l 4.500000 4.166667 l 4.333333 4.125000 l 4.333333 3.958333 l 4.125000 3.916667 l 4.125000 3.791667 l 3.958333 3.750000 l 3.916667 3.583333 l 3.583333 3.583333 l 3.541667 3.750000 l 3.375000 3.791667 l 3.375000 3.916667 l 3.541667 3.958333 l 3.541667 4.125000 l 3.750000 4.166667 l 3.791667 4.333333 l 4.083333 4.333333 l 4.125000 4.500000 l 4.291667 4.500000 l 4.333333 4.708333 l 4.625000 4.708333 l 4.666667 4.875000 l 4.833333 4.875000 l 4.833333 5.000000 l 5.000000 5.041667 l 5.041667 5.208333 l 5.166667 5.208333 l 5.166667 5.375000 l 5.375000 5.416667 l 5.375000 5.541667 l 5.541667 5.583333 l 5.541667 5.708333 l 5.708333 5.750000 l 5.708333 5.916667 l 5.916667 5.958333 l 5.916667 6.083333 l 6.083333 6.125000 l 6.125000 6.291667 l 6.458333 6.291667 l 6.500000 6.500000 l 6.791667 6.500000 l h 5.541667 7.041667 m 5.583333 7.000000 l 5.583333 6.666667 l 5.416667 6.625000 l 5.375000 6.458333 l 5.208333 6.458333 l 5.208333 6.291667 l 5.041667 6.250000 l 5.041667 6.125000 l 4.875000 6.083333 l 4.833333 5.916667 l 4.666667 5.916667 l 4.666667 5.750000 l 4.500000 5.708333 l 4.500000 5.583333 l 4.333333 5.541667 l 4.291667 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 4.083333 5.583333 l 4.083333 5.916667 l 4.291667 5.958333 l 4.333333 6.125000 l 4.625000 6.125000 l 4.625000 6.250000 l 4.833333 6.291667 l 4.833333 6.458333 l 5.000000 6.500000 l 5.000000 6.625000 l 5.166667 6.666667 l 5.208333 6.833333 l 5.375000 6.833333 l 5.416667 7.041667 l h f* Q}\kern8.791667bp}}
\GaussNewcommand{\CometThreeSixNineC}{\hbox{\vrule width0pt height8.250000bp depth0pt\pdfliteral{q 0 g 8.625000 7.541667 m 8.458333 7.541667 l 8.416667 7.708333 l 8.125000 7.708333 l 8.125000 7.583333 l 7.916667 7.541667 l 7.875000 7.375000 l 7.583333 7.375000 l 7.583333 7.041667 l 7.375000 7.000000 l 7.333333 6.833333 l 7.041667 6.833333 l 7.041667 6.666667 l 6.833333 6.625000 l 6.833333 6.500000 l 6.666667 6.458333 l 6.625000 6.291667 l 6.500000 6.291667 l 6.500000 6.125000 l 6.291667 6.083333 l 6.291667 5.958333 l 6.125000 5.916667 l 6.083333 5.750000 l 5.958333 5.750000 l 5.958333 5.583333 l 5.750000 5.541667 l 5.750000 5.416667 l 5.583333 5.375000 l 5.541667 5.208333 l 5.416667 5.208333 l 5.416667 5.041667 l 5.250000 5.000000 l 5.208333 4.833333 l 5.041667 4.833333 l 5.000000 4.666667 l 4.875000 4.666667 l 4.833333 4.458333 l 4.500000 4.458333 l 4.500000 4.333333 l 4.333333 4.291667 l 4.291667 4.125000 l 4.166667 4.125000 l 4.125000 3.916667 l 3.958333 3.916667 l 3.916667 3.750000 l 3.625000 3.750000 l 3.583333 3.916667 l 3.375000 3.958333 l 3.416667 4.166667 l 3.583333 4.166667 l 3.625000 4.333333 l 3.916667 4.333333 l 3.958333 4.500000 l 4.125000 4.500000 l 4.125000 4.666667 l 4.291667 4.708333 l 4.291667 4.833333 l 4.458333 4.875000 l 4.500000 5.041667 l 4.666667 5.041667 l 4.666667 5.208333 l 4.833333 5.250000 l 4.875000 5.416667 l 5.208333 5.416667 l 5.208333 5.541667 l 5.375000 5.583333 l 5.375000 5.750000 l 5.541667 5.791667 l 5.541667 5.916667 l 5.708333 5.958333 l 5.750000 6.125000 l 5.916667 6.125000 l 5.916667 6.291667 l 6.083333 6.333333 l 6.083333 6.458333 l 6.250000 6.500000 l 6.291667 6.666667 l 6.458333 6.666667 l 6.500000 6.875000 l 6.791667 6.875000 l 6.833333 7.041667 l 7.000000 7.041667 l 7.000000 7.166667 l 7.166667 7.208333 l 7.166667 7.375000 l 7.333333 7.416667 l 7.375000 7.583333 l 7.708333 7.583333 l 7.708333 7.708333 l 7.541667 7.750000 l 7.541667 8.083333 l 6.666667 8.083333 l 6.625000 7.916667 l 6.291667 7.916667 l 6.291667 7.750000 l 6.125000 7.708333 l 6.083333 7.541667 l 5.916667 7.583333 l 5.916667 7.916667 l 5.750000 7.916667 l 5.708333 8.083333 l 5.541667 8.125000 l 5.541667 8.250000 l 5.041667 8.250000 l 5.000000 8.083333 l 4.708333 8.083333 l 4.666667 7.916667 l 4.500000 7.916667 l 4.500000 7.583333 l 4.333333 7.541667 l 4.333333 7.416667 l 4.166667 7.375000 l 4.166667 7.208333 l 3.958333 7.166667 l 3.958333 7.041667 l 3.791667 7.000000 l 3.750000 6.833333 l 3.625000 6.833333 l 3.625000 6.500000 l 3.416667 6.458333 l 3.416667 6.333333 l 3.250000 6.291667 l 3.250000 6.125000 l 3.083333 6.083333 l 3.041667 5.916667 l 2.875000 5.916667 l 2.833333 5.750000 l 2.708333 5.750000 l 2.708333 5.416667 l 2.541667 5.375000 l 2.500000 5.208333 l 2.333333 5.208333 l 2.333333 5.041667 l 2.166667 5.000000 l 2.166667 4.875000 l 2.000000 4.833333 l 1.958333 4.666667 l 1.625000 4.666667 l 1.583333 4.458333 l 1.083333 4.458333 l 1.083333 4.333333 l 0.916667 4.291667 l 0.875000 4.125000 l 0.708333 4.125000 l 0.708333 3.958333 l 0.541667 3.916667 l 0.500000 3.750000 l 0.375000 3.750000 l 0.375000 3.458333 l 0.208333 3.416667 l 0.208333 2.708333 l 0.000000 2.666667 l 0.000000 1.458333 l 0.166667 1.458333 l 0.208333 1.291667 l 0.375000 1.250000 l 0.375000 0.916667 l 0.500000 0.916667 l 0.541667 0.750000 l 0.708333 0.708333 l 0.708333 0.541667 l 0.916667 0.500000 l 0.916667 0.375000 l 1.416667 0.375000 l 1.458333 0.208333 l 1.958333 0.208333 l 2.000000 0.000000 l 2.833333 0.000000 l 2.833333 0.166667 l 3.041667 0.208333 l 3.083333 0.375000 l 3.375000 0.375000 l 3.416667 0.541667 l 3.583333 0.541667 l 3.583333 0.708333 l 3.750000 0.750000 l 3.750000 1.041667 l 3.916667 1.083333 l 3.958333 1.291667 l 4.125000 1.291667 l 4.125000 1.791667 l 4.291667 1.833333 l 4.291667 2.500000 l 4.125000 2.541667 l 4.125000 2.875000 l 3.958333 2.875000 l 3.916667 3.041667 l 4.125000 3.083333 l 4.125000 3.208333 l 4.291667 3.250000 l 4.291667 3.416667 l 4.458333 3.458333 l 4.500000 3.625000 l 4.666667 3.625000 l 4.708333 3.791667 l 5.000000 3.791667 l 5.041667 3.958333 l 5.375000 3.958333 l 5.375000 4.125000 l 5.541667 4.166667 l 5.541667 4.291667 l 5.708333 4.333333 l 5.750000 4.500000 l 5.916667 4.500000 l 5.916667 4.666667 l 6.083333 4.708333 l 6.125000 4.875000 l 6.458333 4.875000 l 6.458333 5.000000 l 6.625000 5.041667 l 6.625000 5.208333 l 6.791667 5.250000 l 6.833333 5.416667 l 7.166667 5.416667 l 7.166667 5.541667 l 7.333333 5.583333 l 7.333333 5.750000 l 7.541667 5.791667 l 7.541667 5.916667 l 7.708333 5.958333 l 7.750000 6.125000 l 7.875000 6.125000 l 7.916667 6.333333 l 8.250000 6.333333 l 8.250000 6.458333 l 8.416667 6.500000 l 8.458333 6.666667 l 8.625000 6.666667 l h 1.458333 3.791667 m 2.500000 3.791667 l 2.541667 3.625000 l 2.833333 3.625000 l 2.875000 3.458333 l 3.208333 3.458333 l 3.250000 3.416667 l 3.250000 3.083333 l 3.416667 3.041667 l 3.416667 2.541667 l 3.250000 2.500000 l 3.250000 1.833333 l 3.083333 1.791667 l 3.041667 1.583333 l 2.875000 1.583333 l 2.875000 1.291667 l 2.708333 1.250000 l 2.666667 1.041667 l 1.250000 1.041667 l 1.208333 1.250000 l 1.083333 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 1.791667 l 0.666667 1.833333 l 0.666667 3.041667 l 0.875000 3.083333 l 0.875000 3.208333 l 1.041667 3.250000 l 1.041667 3.416667 l 1.208333 3.458333 l 1.250000 3.625000 l 1.416667 3.625000 l h 5.750000 7.375000 m 5.750000 7.041667 l 5.583333 7.000000 l 5.541667 6.833333 l 5.416667 6.833333 l 5.416667 6.666667 l 5.250000 6.625000 l 5.208333 6.458333 l 5.041667 6.458333 l 5.041667 6.333333 l 4.875000 6.291667 l 4.875000 6.125000 l 4.708333 6.083333 l 4.666667 5.916667 l 4.500000 5.916667 l 4.500000 5.791667 l 4.333333 5.750000 l 4.333333 5.583333 l 4.166667 5.541667 l 4.125000 5.375000 l 3.958333 5.375000 l 3.958333 5.250000 l 3.791667 5.208333 l 3.791667 5.041667 l 3.625000 5.000000 l 3.583333 4.833333 l 3.416667 4.833333 l 3.375000 4.666667 l 2.875000 4.666667 l 2.833333 4.708333 l 2.833333 4.833333 l 3.041667 4.875000 l 3.041667 5.000000 l 3.208333 5.041667 l 3.208333 5.208333 l 3.375000 5.250000 l 3.416667 5.416667 l 3.583333 5.416667 l 3.583333 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.916667 5.791667 l 3.958333 5.958333 l 4.125000 5.958333 l 4.125000 6.083333 l 4.291667 6.125000 l 4.291667 6.291667 l 4.458333 6.333333 l 4.500000 6.500000 l 4.666667 6.500000 l 4.666667 6.625000 l 4.833333 6.666667 l 4.833333 6.833333 l 5.000000 6.875000 l 5.041667 7.041667 l 5.208333 7.041667 l 5.250000 7.208333 l 5.541667 7.208333 l 5.583333 7.416667 l h f* Q}\kern8.625000bp}}
\GaussNewcommand{\CometThreeSixNineD}{\hbox{\vrule width0pt height8.250000bp depth0pt\pdfliteral{q 0 g 8.416667 7.708333 m 8.083333 7.708333 l 8.083333 7.583333 l 7.916667 7.541667 l 7.916667 7.375000 l 7.750000 7.333333 l 7.708333 7.166667 l 7.541667 7.166667 l 7.541667 7.041667 l 7.375000 7.000000 l 7.375000 6.833333 l 7.208333 6.791667 l 7.166667 6.625000 l 6.833333 6.625000 l 6.833333 6.500000 l 6.666667 6.458333 l 6.666667 6.291667 l 6.458333 6.250000 l 6.458333 6.125000 l 6.291667 6.083333 l 6.250000 5.916667 l 6.125000 5.916667 l 6.125000 5.750000 l 5.958333 5.708333 l 5.916667 5.541667 l 5.750000 5.541667 l 5.750000 5.416667 l 5.583333 5.375000 l 5.583333 5.208333 l 5.416667 5.166667 l 5.375000 5.000000 l 5.208333 5.000000 l 5.208333 4.875000 l 5.041667 4.833333 l 5.041667 4.666667 l 4.875000 4.625000 l 4.833333 4.458333 l 4.500000 4.458333 l 4.500000 4.333333 l 4.333333 4.291667 l 4.333333 4.125000 l 4.125000 4.083333 l 4.125000 3.958333 l 3.958333 3.916667 l 3.916667 3.750000 l 3.583333 3.750000 l 3.541667 3.791667 l 3.541667 4.083333 l 3.750000 4.125000 l 3.791667 4.333333 l 4.083333 4.333333 l 4.125000 4.500000 l 4.291667 4.500000 l 4.291667 4.625000 l 4.458333 4.666667 l 4.458333 4.833333 l 4.625000 4.875000 l 4.666667 5.041667 l 4.833333 5.041667 l 4.833333 5.166667 l 5.000000 5.208333 l 5.000000 5.375000 l 5.166667 5.416667 l 5.208333 5.583333 l 5.375000 5.583333 l 5.375000 5.708333 l 5.541667 5.750000 l 5.541667 5.916667 l 5.708333 5.958333 l 5.750000 6.125000 l 5.916667 6.125000 l 5.958333 6.291667 l 6.250000 6.291667 l 6.250000 6.458333 l 6.416667 6.500000 l 6.458333 6.666667 l 6.625000 6.666667 l 6.625000 6.791667 l 6.791667 6.833333 l 6.791667 7.000000 l 6.958333 7.041667 l 7.000000 7.208333 l 7.166667 7.208333 l 7.166667 7.333333 l 7.333333 7.375000 l 7.375000 7.583333 l 7.500000 7.583333 l 7.500000 8.041667 l 6.833333 8.041667 l 6.833333 7.916667 l 6.666667 7.875000 l 6.625000 7.708333 l 6.291667 7.708333 l 6.291667 7.583333 l 6.125000 7.541667 l 6.125000 7.375000 l 5.958333 7.333333 l 5.958333 7.041667 l 5.750000 7.000000 l 5.750000 6.833333 l 5.583333 6.791667 l 5.583333 6.666667 l 5.416667 6.625000 l 5.375000 6.458333 l 5.041667 6.458333 l 5.041667 6.291667 l 4.875000 6.250000 l 4.833333 6.083333 l 4.666667 6.083333 l 4.666667 5.958333 l 4.500000 5.916667 l 4.500000 5.750000 l 4.333333 5.708333 l 4.291667 5.541667 l 4.125000 5.541667 l 4.125000 5.416667 l 3.958333 5.375000 l 3.958333 5.208333 l 3.791667 5.166667 l 3.750000 5.000000 l 3.583333 5.000000 l 3.583333 4.666667 l 3.541667 4.625000 l 3.250000 4.625000 l 3.208333 4.458333 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.166667 l 3.375000 5.208333 l 3.375000 5.375000 l 3.541667 5.416667 l 3.583333 5.583333 l 3.916667 5.583333 l 3.916667 5.708333 l 4.083333 5.750000 l 4.083333 5.916667 l 4.291667 5.958333 l 4.291667 6.083333 l 4.458333 6.125000 l 4.500000 6.291667 l 4.625000 6.291667 l 4.625000 6.458333 l 4.833333 6.500000 l 4.833333 6.625000 l 5.000000 6.666667 l 5.000000 7.000000 l 5.166667 7.041667 l 5.208333 7.208333 l 5.375000 7.208333 l 5.375000 7.333333 l 5.541667 7.375000 l 5.541667 7.541667 l 5.708333 7.583333 l 5.750000 7.750000 l 5.916667 7.750000 l 5.916667 8.041667 l 5.750000 8.041667 l 5.708333 8.250000 l 5.208333 8.250000 l 5.166667 8.041667 l 4.875000 8.041667 l 4.833333 7.875000 l 4.666667 7.875000 l 4.666667 7.750000 l 4.500000 7.708333 l 4.458333 7.541667 l 4.333333 7.541667 l 4.333333 7.208333 l 4.125000 7.166667 l 4.125000 7.041667 l 3.958333 7.000000 l 3.958333 6.833333 l 3.791667 6.791667 l 3.750000 6.625000 l 3.583333 6.625000 l 3.583333 6.291667 l 3.416667 6.250000 l 3.416667 6.125000 l 3.250000 6.083333 l 3.208333 5.916667 l 3.041667 5.916667 l 3.041667 5.750000 l 2.875000 5.708333 l 2.875000 5.583333 l 2.708333 5.541667 l 2.666667 5.375000 l 2.500000 5.375000 l 2.500000 5.041667 l 2.333333 5.000000 l 2.291667 4.833333 l 2.166667 4.833333 l 2.166667 4.666667 l 1.958333 4.625000 l 1.916667 4.458333 l 1.416667 4.458333 l 1.375000 4.291667 l 1.083333 4.291667 l 1.083333 4.125000 l 0.916667 4.083333 l 0.875000 3.916667 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.500000 3.541667 l 0.375000 3.541667 l 0.375000 3.083333 l 0.166667 3.041667 l 0.166667 2.708333 l 0.000000 2.666667 l 0.000000 1.625000 l 0.166667 1.583333 l 0.166667 1.250000 l 0.375000 1.208333 l 0.375000 0.916667 l 0.541667 0.875000 l 0.541667 0.708333 l 0.666667 0.708333 l 0.708333 0.541667 l 1.041667 0.541667 l 1.083333 0.375000 l 1.375000 0.375000 l 1.416667 0.166667 l 2.125000 0.166667 l 2.166667 0.000000 l 2.666667 0.000000 l 2.708333 0.166667 l 3.000000 0.166667 l 3.041667 0.375000 l 3.375000 0.375000 l 3.375000 0.500000 l 3.541667 0.541667 l 3.583333 0.708333 l 3.750000 0.708333 l 3.750000 0.875000 l 3.916667 0.916667 l 3.958333 1.083333 l 4.083333 1.083333 l 4.083333 1.583333 l 4.291667 1.625000 l 4.291667 2.666667 l 4.083333 2.708333 l 4.083333 3.208333 l 4.291667 3.250000 l 4.291667 3.375000 l 4.458333 3.416667 l 4.500000 3.583333 l 4.833333 3.583333 l 4.833333 3.750000 l 5.000000 3.791667 l 5.000000 3.916667 l 5.166667 3.958333 l 5.208333 4.125000 l 5.541667 4.125000 l 5.541667 4.291667 l 5.708333 4.333333 l 5.750000 4.500000 l 5.916667 4.500000 l 5.958333 4.666667 l 6.250000 4.666667 l 6.250000 4.833333 l 6.416667 4.875000 l 6.458333 5.041667 l 6.625000 5.041667 l 6.625000 5.166667 l 6.791667 5.208333 l 6.833333 5.416667 l 7.166667 5.416667 l 7.166667 5.541667 l 7.333333 5.583333 l 7.375000 5.750000 l 7.500000 5.750000 l 7.500000 5.916667 l 7.708333 5.958333 l 7.708333 6.083333 l 7.875000 6.125000 l 7.916667 6.291667 l 8.041667 6.291667 l 8.083333 6.500000 l 8.416667 6.500000 l 8.416667 6.625000 l 8.583333 6.666667 l 8.583333 7.541667 l 8.458333 7.541667 l h 1.625000 3.791667 m 2.125000 3.791667 l 2.166667 3.583333 l 2.833333 3.583333 l 2.875000 3.416667 l 3.041667 3.375000 l 3.041667 3.250000 l 3.208333 3.250000 l 3.250000 3.083333 l 3.416667 3.041667 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.791667 l 3.041667 1.750000 l 3.041667 1.458333 l 2.875000 1.416667 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.166667 1.041667 l 2.125000 0.875000 l 1.416667 0.875000 l 1.375000 1.041667 l 1.250000 1.041667 l 1.208333 1.208333 l 1.041667 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 1.750000 l 0.666667 1.791667 l 0.666667 2.833333 l 0.875000 2.875000 l 0.875000 3.041667 l 1.041667 3.083333 l 1.041667 3.375000 l 1.083333 3.416667 l 1.375000 3.416667 l 1.416667 3.583333 l 1.583333 3.583333 l h f* Q}\kern8.583333bp}}

\par\indent Using a ring micrometer, Professor \textsc{Gauss} obtained five positions of the comet.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}
\Needspace{8\baselineskip}\par\indent We received a meridian observation of the comet from \textsc{Harding}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\SourceLeaf{370}\par\indent From the observations of 7, 9 and 11 April, Professor \textsc{Gauss} and his skilled pupil Mr. \textsc{Enke} calculated the following elements:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent Shortly afterwards we received from \textsc{Gauss} a second set of elements, calculated from the observations of 7, 11 and 14 April:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Retrograde motion.

\par\indent When \textsc{Gauss} sent these elements, he wrote to us that they, too, already needed another revision, since on 21 April they already differed by $9^{\prime}$. Mr. \textsc{Enke} is now working on that improvement.
\clearpage
%
\pdfbookmark[1]{Instruments (10 May 1813)}{en-instruments1813may}
\clearpage\fancyhead[L]{\small INSTRUMENTS.}\hypertarget{native-370-lower}{}\label{native-370-lower}
\begin{center}\textbf{INSTRUMENTS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 75. pp. 745\;..\;752. 10 May 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent At the meeting of the Royal Society of Sciences on 3 April, at which Professor \textsc{Eichhorn} gave the lecture, Professor \textsc{Gauss} reported on two new astronomical instruments. Our observatory acquired them several months ago from the workshop of the renowned instrument maker Mr. \textsc{Reichenbach}, a councillor of the saltworks in Munich. Professor \textsc{Gauss} also presented the first observations made with them.

\par\indent The \emph{first} is a repeating circle with two telescopes and a diameter of 12 inches. In this work of art one admires the fineness and accuracy of the graduations, the almost incredible sensitivity of the spirit levels and the perfection of the telescopes as much as the precision and beauty with which each individual part is finished, the ease of all its many motions and the various ingenious devices by which the gifted maker has made the observer’s work easier.

\par\indent The main circle is graduated directly on inlaid silver at intervals of 5 minutes. Each of the four verniers in turn divides one such interval into 75 parts, or steps of 4 seconds. The verniers are spaced at right angles and lie in the plane of the graduated arc on a complete second circle. This circle moves so perfectly concentrically inside the first that, although the unaided eye can see no gap at all, \SourceLeaf{371}it nowhere touches the first circle and therefore moves with the greatest ease. The gap is also invisible through the deliberately slightly tilted microscopes. The vernier marks seem to meet those of the graduated arc directly. This greatly improves the accuracy of reading, as do suitable lighting and the extraordinary fineness and uniformity of the graduation marks. One can readily estimate 2 seconds and, if necessary, even single seconds. The four verniers never differ by more than a couple of seconds. This demonstrates both the absence of any perceptible eccentricity and the unsurpassed accuracy of the graduations themselves.

\begingroup\rightskip=0pt plus 1em \par\indent The three spirit levels belonging to the circle are exceptionally sensitive. For a tilt of one second, the main level on the rear telescope gives a deflection of more than one Paris line. The extremely slight yet uniform curvature inside the glass tube implies a radius of more than 1400 feet and could be obtained only by very skilled and delicate workmanship. To preserve this curvature, the glass tubes were sealed completely at both ends with precisely ground glass stoppers covered with a bladder membrane, without melting the ends shut.\par\endgroup

\par\indent Although the two telescopes are only 16 inches long and have an aperture of 15 lines, they are of quite exceptional quality, perfectly achromatic, and their extraordinary precision allows high magnification. Sighting on the fine spider threads drawn across the focus can therefore be done with great precision. The front telescope has a prismatic eyepiece, so that when measuring altitude the eye always looks along horizontal rays. Stars high in the sky are thus as easy to observe as low ones. The loss of light is almost imperceptible.

\par\indent All the screws used for fine adjustment are made with the utmost precision. They respond properly and immediately to the lightest touch, and special brake screws prevent any future backlash. Their threads are so fine that more than 100 turns fit in an inch.

\par\indent We pass over several features peculiar to \textsc{Reichenbach}’s circles, as ingenious as they are practical, since this is not the place for a full description of the instrument. Among them are ways of setting the plane of the circle exactly vertical and of finding objects easily and bringing them into the field of view, among other things.

\par\indent Several circumstances delayed the start of astronomical observations with this circle until the middle of March. Since then Professor \textsc{Gauss} has made observations with the help of Professor \textsc{Harding}, who took care of setting the level. As a sample we give the results for the altitude of the pole obtained by observing the lower culminations of Polaris. Their close agreement is the best evidence of the excellence of the instrument.

\Needspace{13\baselineskip}\begin{center}Pole altitude of the Göttingen Observatory from observations of Polaris at lower culmination\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|r}
& 1813 & \shortstack{Number of\\observations} &\\\hline
March & 20 & 10 & $51^{\circ}\;31^{\prime}\;54^{\prime\prime}86$\\
& 22 & 18 & $55.73$\\
& 26 & 18 & $57.41$\\
& 31 & 18 & $56.25$\\
April & 3 & 18 & $56.55$\\
& 7 & 32 & $55.20$\\
& 8 & 22 & $57.33$\\
\end{tabular}\end{center}

\par\indent\SourceLeaf{372}The mean of all 136 observations is $51^{\circ}\,31^{\prime}\,56^{\prime\prime}20$, from which the most extreme result differs by only $1^{\prime\prime}34$. A reduction of $0^{\prime\prime}16$ to the center of the observatory still has to be subtracted. The observatory’s pole altitude is therefore $51^{\circ}\,31^{\prime}\,56^{\prime\prime}04$, only $2^{\prime\prime}$ greater than the value determined by \textsc{Tob. Meyer}. This result still depends on the declination of Polaris, for which Mr. von \textsc{Zach}’s determination was used. It may therefore change once Polaris can be observed at upper culmination, though the change will certainly be very small. Had one used for the declination the mean of the determinations of von \textsc{Zach}, \textsc{Oriani}, \textsc{Bouvard} and \textsc{Pond} (whose extremes differ by only $\frac{3}{4}$ of a second), or \textsc{Pond}’s determination alone, which agrees exactly with that mean, the pole altitude would have turned out $0^{\prime\prime}44$ smaller still.

\par\indent The \emph{second} instrument, an equally admirable masterpiece of its kind, is a repeating theodolite 8 inches in diameter. The horizontal circle is graduated directly at intervals of 10 minutes. Each of the four verniers reads to $10^{\prime\prime}$, and smaller divisions can still be estimated. Here too the verniers lie on a complete circular disk inside the graduated circle and in the same plane. The inner or vernier circle carries two supports, from which the main telescope, 12 inches long with an aperture of 13 lines, is suspended as in a transit instrument on a horizontal axis ending in two perfectly equal cylindrical steel pivots. Its line of sight, just like that of a meridian telescope, can be brought exactly perpendicular to this axis by reversing the telescope. A level hung on the axis serves to set the plane of the circle horizontal and the axis parallel to it. On this level, 1 second gives a deflection of half a line. Before touching the horizontal circle the telescope can be inclined up to $40^{\circ}$ above and below the horizon. The inclination is measured on a separate vertical circle 5 inches in diameter. Its vernier reads to single minutes, and half or a third of a minute can still be estimated. The second, lower telescope is exactly like the upper one, but serves only as a check that the instrument stays fixed. It is astonishing how precisely angles can be measured. with so small an instrument. Individual measurements always give angles to within a few seconds, and by repetition one can be sure of the true values to within $1^{\prime\prime}$, or at most $2^{\prime\prime}$. Especially important for astronomical use is the ease and accuracy with which observations of the Sun or the fixed stars (first-magnitude stars are easily seen in broad daylight) allow one to determine the azimuths of terrestrial objects. Once these have been determined precisely for a given station, they in turn offer a convenient way to determine the time independently of refraction. This is a great advantage, particularly in the winter months at an observatory without a transit instrument.

\par\indent It is especially gratifying that the fine telescopes on these instruments are entirely of German origin. In quality they match the best English telescopes of the same dimensions and may even surpass them. The flint glass for the objectives is made at Benedictbeuern. --- [\textsc{Gauss} appended to this report a price list of the optical instruments made at the optical institute of \textsc{Reichenbach}, \textsc{Frauenhofer} and von \textsc{Utzschneider}. The list is omitted from this edition of his works.]
\clearpage
%
\pdfbookmark[1]{Comet (5 and 12 July 1813)}{en-comet1813jul}
\clearpage\fancyhead[L]{\small COMET.}\SourceLeaf{373}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXVIII. pp. 97\;..\;99. July 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\GaussNewcommand{\CometThreeSevenThree}{\hbox{\vrule width0pt height7.875000bp depth0pt\pdfliteral{q 0 g 8.625000 7.125000 m 8.458333 7.125000 l 8.416667 7.333333 l 8.125000 7.333333 l 8.125000 7.166667 l 7.916667 7.125000 l 7.916667 7.000000 l 7.750000 6.958333 l 7.708333 6.791667 l 7.583333 6.791667 l 7.541667 6.583333 l 7.208333 6.583333 l 7.208333 6.458333 l 7.041667 6.416667 l 7.000000 6.250000 l 6.875000 6.250000 l 6.875000 6.083333 l 6.666667 6.041667 l 6.666667 5.916667 l 6.500000 5.875000 l 6.458333 5.708333 l 6.333333 5.708333 l 6.333333 5.541667 l 6.125000 5.500000 l 6.125000 5.375000 l 5.958333 5.333333 l 5.916667 5.166667 l 5.791667 5.166667 l 5.750000 4.958333 l 5.416667 4.958333 l 5.416667 4.833333 l 5.250000 4.791667 l 5.208333 4.625000 l 5.041667 4.625000 l 5.041667 4.500000 l 4.875000 4.458333 l 4.875000 4.291667 l 4.708333 4.250000 l 4.666667 4.083333 l 4.500000 4.083333 l 4.458333 3.916667 l 4.166667 3.916667 l 4.166667 3.750000 l 3.958333 3.708333 l 3.916667 3.541667 l 3.416667 3.541667 l 3.375000 3.583333 l 3.375000 3.916667 l 3.583333 3.958333 l 3.583333 4.083333 l 3.750000 4.125000 l 3.791667 4.291667 l 3.916667 4.291667 l 3.958333 4.500000 l 4.291667 4.500000 l 4.291667 4.791667 l 4.333333 4.833333 l 4.666667 4.833333 l 4.666667 4.958333 l 4.833333 5.000000 l 4.833333 5.166667 l 5.000000 5.208333 l 5.041667 5.375000 l 5.375000 5.375000 l 5.375000 5.500000 l 5.541667 5.541667 l 5.541667 6.041667 l 5.750000 6.083333 l 5.750000 6.250000 l 5.916667 6.291667 l 5.958333 6.458333 l 6.291667 6.458333 l 6.333333 6.625000 l 6.833333 6.625000 l 6.833333 6.791667 l 7.000000 6.833333 l 7.000000 6.958333 l 7.166667 7.000000 l 7.208333 7.166667 l 7.541667 7.166667 l 7.541667 7.666667 l 6.500000 7.666667 l 6.500000 7.541667 l 6.333333 7.500000 l 6.291667 7.333333 l 6.125000 7.333333 l 6.125000 7.166667 l 5.958333 7.125000 l 5.916667 6.958333 l 5.791667 6.958333 l 5.791667 6.625000 l 5.583333 6.583333 l 5.583333 6.458333 l 5.416667 6.416667 l 5.375000 6.250000 l 5.250000 6.250000 l 5.208333 6.041667 l 5.041667 6.041667 l 5.000000 5.875000 l 4.708333 5.875000 l 4.666667 5.708333 l 4.500000 5.708333 l 4.500000 5.541667 l 4.333333 5.500000 l 4.333333 5.375000 l 4.166667 5.333333 l 4.125000 5.166667 l 3.958333 5.166667 l 3.958333 5.000000 l 3.791667 4.958333 l 3.791667 4.833333 l 3.625000 4.791667 l 3.583333 4.625000 l 3.416667 4.625000 l 3.416667 4.500000 l 3.250000 4.458333 l 3.208333 4.250000 l 2.916667 4.250000 l 2.875000 4.291667 l 2.875000 4.625000 l 3.041667 4.666667 l 3.041667 4.791667 l 3.208333 4.833333 l 3.208333 4.958333 l 3.375000 5.000000 l 3.375000 5.166667 l 3.583333 5.208333 l 3.583333 5.333333 l 3.750000 5.375000 l 3.791667 5.541667 l 3.916667 5.541667 l 3.958333 5.750000 l 4.125000 5.750000 l 4.125000 5.875000 l 4.291667 5.916667 l 4.333333 6.083333 l 4.458333 6.083333 l 4.500000 6.291667 l 4.833333 6.291667 l 4.833333 6.416667 l 5.000000 6.458333 l 5.000000 6.791667 l 5.208333 6.833333 l 5.208333 6.958333 l 5.375000 7.000000 l 5.416667 7.166667 l 5.541667 7.166667 l 5.583333 7.375000 l 5.750000 7.375000 l 5.750000 7.875000 l 5.041667 7.875000 l 5.041667 7.708333 l 4.875000 7.666667 l 4.875000 7.541667 l 4.708333 7.500000 l 4.666667 7.333333 l 4.500000 7.333333 l 4.500000 7.166667 l 4.333333 7.125000 l 4.333333 7.000000 l 4.166667 6.958333 l 4.125000 6.791667 l 3.958333 6.791667 l 3.958333 6.625000 l 3.791667 6.583333 l 3.750000 6.416667 l 3.625000 6.416667 l 3.625000 6.083333 l 3.416667 6.041667 l 3.416667 5.916667 l 3.250000 5.875000 l 3.208333 5.708333 l 3.083333 5.708333 l 3.083333 5.541667 l 2.916667 5.500000 l 2.875000 5.333333 l 2.708333 5.333333 l 2.666667 5.166667 l 2.541667 5.166667 l 2.541667 5.000000 l 2.375000 4.958333 l 2.375000 4.666667 l 2.166667 4.625000 l 2.166667 4.500000 l 2.000000 4.458333 l 1.958333 4.250000 l 1.458333 4.250000 l 1.416667 4.083333 l 1.083333 4.083333 l 1.083333 3.958333 l 0.916667 3.916667 l 0.916667 3.750000 l 0.750000 3.708333 l 0.708333 3.541667 l 0.541667 3.541667 l 0.500000 3.375000 l 0.375000 3.375000 l 0.375000 3.041667 l 0.208333 3.000000 l 0.208333 2.500000 l 0.000000 2.458333 l 0.000000 1.416667 l 0.208333 1.375000 l 0.208333 1.041667 l 0.333333 1.041667 l 0.375000 0.875000 l 0.541667 0.833333 l 0.541667 0.708333 l 0.708333 0.708333 l 0.750000 0.500000 l 0.875000 0.500000 l 0.916667 0.333333 l 1.250000 0.333333 l 1.291667 0.166667 l 1.583333 0.166667 l 1.625000 0.000000 l 2.875000 0.000000 l 2.916667 0.166667 l 3.208333 0.166667 l 3.208333 0.291667 l 3.375000 0.333333 l 3.416667 0.500000 l 3.583333 0.500000 l 3.583333 0.666667 l 3.750000 0.708333 l 3.750000 0.833333 l 3.916667 0.875000 l 3.958333 1.041667 l 4.125000 1.041667 l 4.125000 1.541667 l 4.291667 1.583333 l 4.291667 2.083333 l 4.125000 2.125000 l 4.125000 2.833333 l 3.958333 2.833333 l 3.916667 3.000000 l 4.125000 3.041667 l 4.125000 3.166667 l 4.291667 3.208333 l 4.333333 3.416667 l 4.666667 3.416667 l 4.708333 3.583333 l 5.000000 3.583333 l 5.000000 3.708333 l 5.208333 3.750000 l 5.208333 3.916667 l 5.375000 3.958333 l 5.416667 4.125000 l 5.750000 4.125000 l 5.791667 4.291667 l 6.083333 4.291667 l 6.083333 4.458333 l 6.291667 4.500000 l 6.291667 4.625000 l 6.458333 4.666667 l 6.458333 4.791667 l 6.625000 4.833333 l 6.666667 5.000000 l 6.833333 5.000000 l 6.833333 5.166667 l 7.000000 5.208333 l 7.041667 5.375000 l 7.375000 5.375000 l 7.416667 5.541667 l 7.708333 5.541667 l 7.708333 5.708333 l 7.875000 5.750000 l 7.916667 5.916667 l 8.083333 5.916667 l 8.083333 6.041667 l 8.250000 6.083333 l 8.250000 6.250000 l 8.416667 6.291667 l 8.458333 6.458333 l 8.625000 6.458333 l h 1.833333 3.750000 m 2.125000 3.750000 l 2.166667 3.583333 l 2.666667 3.583333 l 2.708333 3.416667 l 2.875000 3.416667 l 2.916667 3.208333 l 3.041667 3.208333 l 3.083333 3.041667 l 3.208333 3.041667 l 3.250000 2.875000 l 3.416667 2.833333 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.958333 l 3.083333 1.916667 l 3.083333 1.583333 l 2.916667 1.541667 l 2.916667 1.250000 l 2.708333 1.208333 l 2.708333 1.041667 l 2.541667 1.000000 l 2.500000 0.833333 l 1.291667 0.833333 l 1.250000 1.000000 l 1.083333 1.000000 l 1.041667 1.208333 l 0.875000 1.250000 l 0.875000 1.541667 l 0.708333 1.583333 l 0.708333 1.916667 l 0.500000 1.958333 l 0.500000 2.458333 l 0.708333 2.500000 l 0.708333 3.000000 l 0.875000 3.041667 l 0.916667 3.208333 l 1.041667 3.208333 l 1.083333 3.416667 l 1.416667 3.416667 l 1.458333 3.583333 l 1.791667 3.583333 l h f* Q}\kern8.625000bp}}

\begin{flushright}
Göttingen, 5 and 12 July 1813.
\end{flushright}

\par\indent --- --- --- I am pleased to share with you, my dear friend, \textsc{Pond}’s list of stellar declinations, which I received through Dr. \textsc{Olbers}: --- --- ---

\Needspace{16\baselineskip}\par\indent I am also sending you Dr. \textsc{Olbers}’s observations of the comet:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mean time\\in Bremen} & R.A. \CometThreeSevenThree & \shortstack{Southern\\declination}\\\hline
April 14 & $13^{\mathrm u}\;31^{\mathrm m}\;4^{\mathrm s}$ & $266^{\circ}\;42^{\prime}\;51^{\prime\prime}2$ & $0^{\circ}\;34^{\prime}\;22^{\prime\prime}8$\\
15 & $12\;14\;29$ & $265\;48\;47.9$ & $1\;46\;4.5$\\
19 & $11\;38\;0$ & $260\;40\;39.1$ & $8\;15\;23.7$\\
21 & $12\;0\;35$ & $256\;51\;59.3$ & $12\;42\;54.3$\\
24 & $11\;58\;38$ & $248\;43\;57.7$ & $21\;25\;9.8$\\
25 & $11\;41\;30$ & $245\;8\;18.0$ & $24\;49\;2.4$\\
25 & $12\;5\;38$ & $245\;4\;3.0$ & $24\;54\;16.4$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\par\indent Mr. \textsc{Enke} has derived the following elements from my observations:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Time of perihelion passage 1813 May & $.\;.\;.\;.\;.\;.\;.$ & $19.44658$\\\multicolumn{3}{r}{Mean time in Göttingen.}\\
Log. of perihelion distance & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.084969$\\
Longitude of perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $197^{\circ}\;43^{\prime}\;45^{\prime\prime}6$\\
$\AscendingNode$ & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $42\;40\;39.6$\\
Inclination & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $81\;2\;28.2$\\
\end{tabular}\end{center}

\noindent Retrograde motion.
\clearpage
%
\pdfbookmark[1]{Pallas (31 August 1813)}{en-pallas1813aug}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-373-lower}{}\label{native-373-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXVIII. pp. 197\;..\;198. August 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, 31 August 1813.
\end{flushright}

\par\indent --- --- --- I am sending you the observations of \emph{Pallas} that I made this year:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mean time\\in Göttingen} & R.A. $\Pallas$ & Decl.\\\hline
June 28 & $11^{\mathrm u}\;37^{\mathrm m}\;2^{\mathrm s}$ & $327^{\circ}\;2^{\prime}\;13^{\prime\prime}3$ & $+14^{\circ}\;5^{\prime}\;43^{\prime\prime}4$\\
Aug. 16 & $10\;36\;23$ & $319\;50\;54.7$ & $.\;.\;.\;.\;.$\\
19 & $9\;31\;0$ & $319\;17\;10.6$ & $10\;0\;8.4$\\
26 & $9\;23\;7$ & $317\;59\;52.0$ & $8\;44\;35.3$\\
\end{tabular}\end{center}

\Needspace{12\baselineskip}\par\indent Mr. \textsc{Nicolai}’s comparison with the latest elements gives the following results:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
\SourceLeaf{374} & \multicolumn{2}{c}{Difference}\\
1813 & in R.A. & in decl.\\\hline
June 28 & $+23^{\prime\prime}6$ & $+22^{\prime\prime}4$\\
Aug. 16 & $+35.6$ & $.\;.\;.\;.$\\
19 & $+28.5$ & $+4.5$\\
26 & $+22.4$ & $-4.3$\\
\end{tabular}\end{center}

\par\indent I note that the right ascension for 16 August rests on only a single comparison, while the determinations for the 19th and 26th are based on numerous comparisons that agree extremely well.

\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (4 November 1813)}{en-pallas1813nov}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-374-lower}{}\label{native-374-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 176. pp. 1753\;..\;1755. 4 November 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Last year’s observations gave striking confirmation of the predicted motion of \emph{Pallas}, which was based on the perturbation calculations. We reported on that confirmation at the time in nos. 67 and 127 of this journal [pp. 349 and 356 of this volume]. This confirmation heightened the astronomers’ interest in the planet’s return this year. At our observatory the planet was first seen again on 28 June, exactly at the position given by the ephemeris that Mr. \textsc{Nicolai} had calculated two years earlier. Around the time of opposition. Professor \textsc{Gauss} sought to obtain as many observations as possible, but the exceptionally unfavorable weather last summer yielded very few. Even so, these observations turned out exceptionally well, although the faintness of the planet, again only of the tenth magnitude, meant they were made only with the ring micrometer. Here are all of Professor \textsc{Gauss}’s observations:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{18\baselineskip}\par\indent Mr. \textsc{Burckhardt} and Mr. \textsc{von Lindenau} also sent Professor \textsc{Gauss} the following valuable observations:

\begin{center}Meridian observations of Pallas at the observatory of the Military School in Paris.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{11\baselineskip}\begin{center}\leavevmode\SourceLeaf{375}Observations of Pallas at the Seeberg Observatory:\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{25\baselineskip}\par\indent Professor \textsc{Gauss} passed these observations to Mr. \textsc{Nicolai}. This skilled young astronomer, now employed as Mr. \textsc{von Lindenau}’s assistant at the Seeberg Observatory, first compared them very carefully with the most recently refined elements and found the following close agreement:

\begin{center}Difference from the calculation:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent From the observations of 15, 17 and 19 August Mr. \textsc{Nicolai} derived the following result for the opposition:

\begin{center}\emph{Ninth observed opposition of Pallas.}\end{center}
\begin{center}1813 August 18. $8^{\mathrm u}\;41^{\mathrm m}\;5^{\mathrm s}$ mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Compare this with the prediction in no. 127 of this journal last year [p. 356 of this volume].

\par\indent In these circumstances it did not seem worth the trouble to Professor \textsc{Gauss} to refine the elements again for a still better fit to this opposition.
\clearpage
%
\pdfbookmark[1]{Juno (8, 9 and 16 December 1813)}{en-juno1813dec}
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-375-lower}{}\label{native-375-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Vol. XXVIII. pp. 574\;..\;578. December 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 8, 9 and 16 December 1813.\end{flushright}
\noindent --- --- --- The weather has been very unfavorable for observing, as usual at this time of year. I now determine the time from stellar azimuths, which I observe (in daylight) with the theodolite. Observations at equal solar altitudes never succeed at present, \SourceLeaf{376}since the sky clears a little only for isolated hours now and then. Toward sunset I now compare $\alpha$ Aurigae with a tower 4000 meters away whose azimuth was determined in the summer, and that works quite well.

\Needspace{12\baselineskip}\par\indent I was able to observe Juno only once, but the observation itself is very good and was made on the very day of the opposition. The planet was of the eighth magnitude.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mean time\\in Göttingen} & \shortstack{Right\\ascension $\Juno$} & \shortstack{Southern\\declination $\Juno$}\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\mathrm s}$ & $60^{\circ}\;30^{\prime}\;35^{\prime\prime}0$ & $3^{\circ}\;5^{\prime}\;9^{\prime\prime}3$\\
\end{tabular}\end{center}
\Needspace{7\baselineskip}\par\indent The apparent position of the comparison star was determined from the \emph{Hist. Cél.}
\begin{center}R.A. $=60^{\circ}\;47^{\prime}\;50^{\prime\prime}0$\quad Decl. $=3^{\circ}\;0^{\prime}\;16^{\prime\prime}0$ S.\end{center}

\Needspace{12\baselineskip}\par\indent I derived the opposition from this observation without any hesitation, since observations are hardly likely to come in from elsewhere.
\begin{center}\emph{Eighth opposition of Juno:}\end{center}
\begin{center}1813 November 19. $18^{\mathrm u}\;11^{\mathrm m}\;25^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;33^{\prime}\;58^{\prime\prime}0$\\
Geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.8\ \text{S.}$\\
\end{tabular}\end{center}
\Needspace{6\baselineskip}\begin{center}\emph{Continuation of 9 December $10^{\mathrm u}$.}\end{center}
\par\indent This evening, in thick fog and moonlight, I still did not check again the place where I observed Juno on 19 November, but I did seek out Juno itself again. It seemed \emph{relatively} \emph{brighter} today than on 19 November. At least it was considerably brighter than the eighth-magnitude star it was compared with today, whereas on 19 November it scarcely matched the eighth-magnitude star used for comparison. I ask Mr. \textsc{Nicolai} to reduce the observations and compare them with the elements given below. The observation is based on only three poor comparisons with a star from the \emph{Hist. Cél.}, which was observed at the second wire on 20 January 1798 at $3^{\mathrm u}\;42^{\mathrm m}\;48^{\mathrm s}5$. Even so, it may serve as a check.
\begin{center}
1813 December 9. $0^{\mathrm u}\;22^{\mathrm m}\;2^{\mathrm s}$ sidereal time, $\Juno$ follows the star
$3^{\mathrm m}\;49^{\mathrm s}75$ of time $=57^{\prime}\;26^{\prime\prime}25$ of arc

$0^{\mathrm u}\;32^{\mathrm m}\;4^{\mathrm s}$ --- $\Juno$ is farther south by $5^{\prime}\;0^{\prime\prime}9$.
\end{center}
\noindent This gives approximately
\begin{center}R.A. $=56^{\circ}\;56\tfrac12^{\prime}$\quad Decl. $=3^{\circ}\;56\tfrac12^{\prime}$ S.\end{center}

\Needspace{15\baselineskip}\par\indent The elements based on the oppositions of 1810, 1811, 1812, 1813 are as follows (X):
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoch 1814, Göttingen meridian & $.\;.\;.\;.\;.\;.$ & $65^{\circ}\;19^{\prime}\;23^{\prime\prime}8$\\
Daily tropical motion & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}709$\\
Log. of the semimajor axis & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.4267631$\\
Perihelion (1814) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;10^{\prime}\;0^{\prime\prime}40$\\
Angle of eccentricity & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;7.97$\\
Ascending node (1814) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;10\;33.00$\\
Inclination & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12.03$\\
\end{tabular}\end{center}
\par\indent Comparison of these elements, especially the mean motion, with the elements (VIII) based on the oppositions of 1804, 1806, 1807, 1808 shows how strongly Jupiter’s perturbations make themselves felt.

\Needspace{18\baselineskip}\begin{flushright}\leavevmode\SourceLeaf{377}Göttingen, 16 December 1813.\end{flushright}
\noindent --- --- --- I did take the trouble after all to fit the elements to the latest opposition of Pallas, IX, as well. The corrections are extremely small:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Longitude of the node & $.\;.\;.\;.\;.\;.$ & $-2^{\prime\prime}7$\\
Inclination of the orbit & $.\;.\;.\;.\;.\;.$ & $-1.4$\\
Longitude of perihelion & $.\;.\;.\;.\;.\;.$ & $-9.4$\\
Angle of eccentricity & $.\;.\;.\;.\;.\;.$ & $+1.8$\\
Epoch 1810 & $.\;.\;.\;.\;.\;.\;.$ & $-4.2$\\
Daily motion & $.\;.\;.\;.$ & $-0^{\prime\prime}00569$\\
Log. of the semimajor axis & $.$ & $+0.0000021$\\
\end{tabular}\end{center}
\Needspace{22\baselineskip}\par\indent The agreement of the 9 oppositions with the refined elements is now as follows:
\begin{center}Difference:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
Oppos. & \shortstack{Mean\\longitude} & \shortstack{Heliocentric\\latitude.}\\\hline
I & $-1^{\prime\prime}3$ & $-5^{\prime\prime}3$\\
II & $-12.9$ & $-11.9$\\
III & $-20.4$ & $-0.4$\\
IV & $+2.5$ & $-6.8$\\
V & $+23.5$ & $+9.0$\\
VI & $+21.5$ & $-3.1$\\
VII & $+14.1$ & $-7.2$\\
VIII & $-16.1$ & $+4.0$\\
IX & $-10.9$ & $-0.0$\\
X & $-14.0$ & $+2.4$\\
\end{tabular}\end{center}
\par\indent I am very curious to see how the differences will turn out once Saturn’s perturbations are included. [The entry for opposition X is a handwritten remark. \textsc{Schering}.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Juno (23 December 1813)}{en-juno1813dec23}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-377-lower}{}\label{native-377-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 204. pp. 2033\;..\;2034. 23 December 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent The season in which \emph{Juno} came into opposition with the Sun in \emph{George’s Harp} this year is usually unfavorable for astronomical observations here. Professor \textsc{Gauss} was able to obtain only one observation of this planet around that time:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & Mean time & Right ascension & Declination\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\prime\prime}$ & $60^{\circ}\;30^{\prime}\;35^{\prime\prime}0$ & $3^{\circ}\;5^{\prime}\;9^{\prime\prime}3\ \text{S.}$\\
\end{tabular}\end{center}
\par\indent Although the planet was also very close to its perihelion this time, and so was in the most favorable position for illumination, it barely reached the 8th magnitude.

\Needspace{14\baselineskip}\par\indent There are no observations from elsewhere, and even if the planet was observed somewhere else, none can be expected at present from distant observatories. Professor \textsc{Gauss} therefore had to decide to base the calculation of the opposition on the individual observations above. The result is as follows:
\begin{center}\leavevmode\SourceLeaf{378}\emph{Eighth opposition of Juno.}\end{center}
\begin{center}1813 November 19. $18^{\mathrm u}\;11^{\mathrm m}\;5^{\mathrm s}$ Mean time in Göttingen.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;33^{\prime}\;58^{\prime\prime}0$\\
Geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.8\ \text{S.}$\\
\end{tabular}\end{center}
\Needspace{20\baselineskip}\par\indent For an ephemeris to be calculated for the planet’s next period of visibility and published elsewhere, Professor \textsc{Gauss} derived new elliptic elements from the fifth, sixth, seventh and eighth oppositions.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
\shortstack[l]{Epoch of mean longitude 1810\\at the Göttingen meridian} &  & $95^{\circ}\;29^{\prime}\;56^{\prime\prime}$\\
Daily tropical mean motion & $.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}709$\\
Tropical orbital period & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1594\ \text{days}\ 16\ \text{hours}$\\
Longitude of perihelion (1810) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;6^{\prime}\;40^{\prime\prime}$\\
Longitude of ascending node (1810) & $.\;.\;.\;.\;.\;.\;.$ & $171\;7\;13$\\
Angle of eccentricity & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;8$\\
Inclination of the orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12$\\
Log. of the semimajor axis & $.\;.\;.\;.\;.\;.\;.\;.$ & $0.4267670$\\
\end{tabular}\end{center}
\par\indent Comparison of these elements with those based on the \emph{first} four oppositions (see no. 136 of this journal for 1808 [p. 306 of this volume]) shows very clearly how strongly perturbations from other bodies affect this planet too. The difference in the mean motion is particularly striking. The earlier oppositions gave an orbital period shorter by 3 days and 4 hours. Without the perturbations this difference could not have amounted to half an hour.
\clearpage
%
\pdfbookmark[1]{Comet (31 January 1814)}{en-comet1814jan}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-378-lower}{}\label{native-378-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 19. pp. 185\;..\;189. 31 January 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent From a letter of 30 December last year from Professor \textsc{Bessel} in Königsberg to Professor \textsc{Gauss}, we give a few details that the astronomical readers of our journal will be glad to learn promptly. Various reports have already shown that there was some ground for the prospect, mentioned several times in this journal too (see 1811, no. 130, and 1812, no. 67 [pp. 327 and 349 of this volume]), that the great comet of 1811 might be seen and observed again during the summer with excellent instruments and under favorable conditions. But the astronomers at the European observatories, despite their careful efforts, did not have that good fortune. This was partly because the twilight at night is too bright at that time of year and partly because of the less favorable climate that most of them have to contend with. From the Caucasus, from \emph{Neu-Tscherkask}, astronomers have received unique observations of this remarkable comet. Mr. von \textsc{Wisniwsky}, who has been traveling in those remote regions for several years, made them nearly a year after the comet’s passage through perihelion. Professor \textsc{Bessel}, whose contributions to the theory of this comet in more than one respect are well known and who had calculated an elliptic orbit for it, \SourceLeaf{379}received these important observations from Petersburg. He will use them later to refine the orbit as closely as possible. The following preliminary results, however, deserve to be made known now.

\Needspace{14\baselineskip}\par\indent Mr. von \textsc{Wisniwsky} observed the comet from 8 to 27 August. In that time he obtained 29 transits through the ring micrometer, whose field he determined with great precision using several pairs of stars. He compared the comet with the following stars:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{15\baselineskip}\par\indent Professor \textsc{Bessel}’s reduction gives the following positions of the comet relative to these stars:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent Only three of the stars themselves (II, IV, V) appear in the \emph{Histoire céleste}. Professor \textsc{Bessel} reduced the recorded positions to the year 1812 using his own reduction elements and found:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{7\baselineskip}\par\indent He also determined the right ascensions of II and IV from observations of his own:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Taking these determinations as the preferred basis gave the following observed positions of the comet:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Comparison of these observations with the purely elliptic elements gave Professor \textsc{Bessel} the following differences
\SourceLeaf{380}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent This agreement, after an interval of more than three quarters of a year, proves how well Mr. \textsc{Bessel} knew how to use the observations. In particular, those he made himself with an excellent heliometer were exceptionally accurate. Indeed, Mr. \textsc{Bessel} would have obtained somewhat better agreement had he thought it worth taking the trouble at the time to refine his elements once more using the latest observations then available, since they had already begun to depart somewhat from the elements in the same direction. It is also clear that the perturbations can have had only a very small effect on the comet’s motion. Mr. \textsc{Bessel} is now working on the calculations for this comet.
\clearpage
%
\pdfbookmark[1]{Juno (31 January 1814)}{en-juno1814jan}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-380-lower}{}\label{native-380-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 19. p. 189. 31 January 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent As an addendum to our recent report on Juno (see no. 204 from the previous year), we include three observations of this planet by Professor \textsc{Bessel}:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|c}
1812 & \shortstack{Mean time\\in Königsberg} & \multicolumn{3}{c|}{\shortstack{Right\\ascension}} & \shortstack{Southern\\declination}\\\hline
Nov. 18 & $12^{\mathrm u}\;12^{\mathrm m}\;26^{\mathrm s}5$ & $60^{\circ}$ & $41^{\prime}$ & $21^{\prime\prime}5$ & ---\quad---\\
21 & $11\;58\;20.4$ & 60 & 6 & 42.5 & ---\quad---\\
Dec. 11 & $10\;25\;54.9$ & 56 & 39 & 0.8 & $3^{\circ}\;53^{\prime}\;27^{\prime\prime}2$\\
\end{tabular}\end{center}

\par\indent These are the first fruits of the new Königsberg Observatory. Construction began three years ago, and Mr. \textsc{Bessel} had already moved into it last autumn. Astronomy owes the warmest thanks to the government for founding this institution so important to science, equipping it with excellent instruments, and completing it so quickly even in these years of hardship. Indeed, every month of delay in enabling an astronomer like \textsc{Bessel} to work to full effect would have been a loss to science.
\clearpage
%
\pdfbookmark[1]{Pallas (29 May 1814)}{en-pallas1814may}
\clearpage\fancyhead[L]{\small PALLAS.}\SourceLeaf{381}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1817. pp. 212\;..\;215. Berlin 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, 29 May 1814.
\end{flushright}

\par\indent My most esteemed friend, I still owe you my warmest thanks for your valuable gift of the astronomical yearbook for 1816. I delayed my thanks, hoping to send them along with some contributions to the new yearbook. The work I wanted to send you on the last opposition of Vesta has been held up, but I will send it to you later.

\Needspace{14\baselineskip}\par\indent I have already told you something about the last opposition of Juno. Since I can now add several things and no longer remember exactly how much I have already written to you, I will bring together everything essential here. The weather allowed me to make only one observation around the time of opposition, though I consider it a very good one. It was nearly three weeks before I could make a second observation as a check, and I include this second observation as reduced by Mr. \textsc{Nicolai}:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|rrr}
1813 & Mean time & \multicolumn{3}{c|}{Apparent R.A.} & \multicolumn{3}{c}{Southern decl.}\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\mathrm s}$ & $60^{\circ}$ & $30^{\prime}$ & $35^{\prime\prime}0$ & $3^{\circ}$ & $5^{\prime}$ & $9^{\prime\prime}3$\\
Dec. 9 & $7\;9\;38$ & 56 & 56 & 47.4 & 3 & 56 & 35.3\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}\par\indent I had already based a preliminary calculation of the opposition on my first observation. But since I had only calculated it hastily and \textsc{Bessel} subsequently sent me his meridian observations (which you will no doubt have received from him directly), I asked a skilful and talented student of mine, Mr. \textsc{Möbius}, to revise the results accordingly. He finds the opposition as follows:

\begin{center}19 November 1813. $18^{\mathrm u}\;12^{\mathrm m}\;0^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;34^{\prime}\;2^{\prime\prime}1$\\
Geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.1\;\mathrm{S.}$\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}\par\indent At the same time he fitted the elements to this opposition and the three preceding ones of 1810, 1811 and 1812, and obtained the following result:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoch 1810, Göttingen meridian & $.\;.\;.\;.\;.\;.\;.$ & $95^{\circ}\;29^{\prime}\;53^{\prime\prime}2$\\
Daily mean tropical motion & $.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}7140$\\
Longitude of perihelion (1810 sid. ruh.) & $.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;6^{\prime}\;43^{\prime\prime}0$\\
Longitude of ascending node (1810) & $.\;.\;.\;.\;.\;.$ & $171\;6\;45.0$\\
Eccentricity angle & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;9.5$\\
Inclination of orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12.9$\\
Logarithm of semimajor axis & $.\;.\;.\;.\;.\;.\;.$ & $0.4267616$\\
\end{tabular}\end{center}

\par\indent This skilful calculator has also computed an ephemeris for the next apparition of Juno, and I have the pleasure of enclosing a copy.

\SourceLeaf{382}\par\indent For Pallas, Mr. \textsc{Nicolai} (who has been employed for half a year as an assistant at the Seeberg Observatory) has likewise computed an ephemeris and sent me the enclosed copy for your yearbook. It is certainly more precise than necessary for finding the planet (which will in any case be fairly bright this time), even though it was computed from the earlier elements without taking account of the changes in them caused by Jupiter’s continuing perturbations. It is interesting all the same to state \emph{in advance} what effect these perturbations will have, so I assigned this rather laborious task to Mr. \textsc{Möbius}. The result is that around the time of opposition the right ascension in Mr. \textsc{Nicolai}’s ephemeris must be reduced by 1$\frac{1}{2}$ minutes, while the declination decreases by only a few seconds. For the opposition itself he obtains the following prediction:

\begin{center}25 October 1814. $12^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}$ Göttingen time.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;28^{\prime\prime}4$\\
Heliocentric latitude & $.\;.\;.\;.\;.\;.\;.$ & $23\;38\;32.7\;\mathrm{S.}$\\
\end{tabular}\end{center}

\noindent (He forgot to send me the geocentric latitude. As he is no longer here, I cannot include it for comparison with Mr. \textsc{Nicolai}’s result.)

\par\indent I have now begun to calculate the perturbations of Pallas due to Mars as well. Almost all will be very small, but they will be numerous. The correction terms due to Jupiter, Saturn and Mars that exceed $0^{\prime\prime}1$ will number more than 1000.

\Needspace{10\baselineskip}\par\indent A couple of days ago I received an excellent heliometer from Munich, with a focal length of 43 inches and an aperture of 34 lines. The ingenious instrument maker made several improvements, including the important step of adapting it for repeated measurements by making the two halves of the objective independently movable. This entirely avoids the detrimental effect of small local irregularities in the screw. The telescope’s precision is exceptionally high, as one has come to expect from \textsc{Frauenhofer}’s work.
\clearpage
%
\pdfbookmark[1]{Vesta (13 August 1814)}{en-vesta1814aug}
\clearpage\fancyhead[L]{\small VESTA.}\hypertarget{native-382-lower}{}\label{native-382-lower}
\begin{center}\textbf{VESTA.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 129. pp. 1281\;..\;1284. 13 August 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent We have yet to give a brief report on the last opposition of \emph{Vesta}, in February of this year, and on some calculations prompted by it. At the observatory here, Professor \textsc{Gauss} made the following observations with the mural quadrant:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|rrr}
1814 & \shortstack{Mean time\\in Göttingen} & \multicolumn{3}{c|}{\shortstack{Apparent right\\ascension}} & \multicolumn{3}{c}{\shortstack{Apparent\\declination}}\\\hline
Feb. 12 & $12^{\mathrm u}\;30^{\mathrm m}\;15^{\mathrm s}$ & $149^{\circ}$ & $56^{\prime}$ & $48^{\prime\prime}3$ & $20^{\circ}$ & $47^{\prime}$ & $3^{\prime\prime}3$ N.\\
14 & $12\;20\;26$ & 149 & 27 & 22.8 & 21 & 3 & 3.3\\
15 & $12\;15\;31$ & 149 & 12 & 35.5 & 21 & 10 & 55.7\\
20 & $11\;50\;55$ & 147 & 58 & 14.3 & 21 & 47 & 35.5\\
\end{tabular}\end{center}

{\rightskip=0pt plus 1em \par\indent Given the very slight illumination that the planet could bear in the telescope, which gathered little light, these observations can be credited with only moderate accuracy.\par}

\SourceLeaf{383}\Needspace{20\baselineskip}\par\indent The following observations were sent to Professor \textsc{Gauss} from other observatories:

\Needspace{14\baselineskip}\begin{center}\emph{Observations of Vesta at the Seeberg Observatory by Mr.} \textsc{Nicolai}.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|c}
1814 & \shortstack{Seeberg\\mean time} & \multicolumn{3}{c|}{\shortstack{Apparent right\\ascension}} & \shortstack{Apparent\\declination}\\\hline
Feb. 12 & $12^{\mathrm u}\;30^{\mathrm m}\;16^{\mathrm s}0$ & $149^{\circ}$ & $57^{\prime}$ & $0^{\prime\prime}0$ & $\cdot\quad\cdot\quad\cdot$\\
15 & $12\;15\;31.6$ & 149 & 12 & 42.0 & $\cdot\quad\cdot\quad\cdot$\\
20 & $11\;50\;55.1$ & 147 & 58 & 15.9 & $21^{\circ}\;47^{\prime}\;28^{\prime\prime}$ N.\\
25 & $11\;26\;25.1$ & 146 & 45 & 26.8 & $\cdot\quad\cdot\quad\cdot$\\
26 & $11\;21\;32.7$ & 146 & 31 & 17.7 & $\cdot\quad\cdot\quad\cdot$\\
28 & $11\;11\;50.7$ & 146 & 3 & 39.9 & $\cdot\quad\cdot\quad\cdot$\\
\end{tabular}\end{center}
\Needspace{17\baselineskip}\begin{center}\emph{Observations of Vesta at the Königsberg Observatory by Professor} \textsc{Bessel}.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|rrr|rrr|rrr}
1814 & \multicolumn{3}{c|}{\shortstack{Mean time\\in Königsberg}} & \multicolumn{3}{c|}{\shortstack{Apparent right\\ascension}} & \multicolumn{3}{c}{\shortstack{Apparent\\declination}} \\
\hline
Jan.\ 31  & $13^{\mathrm u}$ & $28^{\mathrm m}$ & $25^{\mathrm s}$ & $152^{\circ}$ & $40^{\prime}$ & $16^{\prime\prime}8$ & $19^{\circ}$ & $6^{\prime}$  & $38^{\prime\prime}4$ N. \\
Feb.\ 9  & 12 & 45 & 5  & 150 & 40 & 49.2 & 20 & 22 & 8.3 \\
13        & 12 & 25 & 30 & 149 & 42 & 44.3 & 20 & 54 & 38.2 \\
14        & 12 & 20 & 35 & 149 & 27 & 56.6 & 21 & 2  & 37.9 \\
19        & 11 & 55 & 58 & 148 & 13 & 33.3 & 21 & 40 & 19.8 \\
21        & 11 & 46 & 8  & 147 & 43 & 51.5 & 21 & 54 & 27.8 \\
22        & 11 & 41 & 13 & 147 & 29 & 9.1  & 22 & 1  & 9.7  \\
25        & 11 & 26 & 33 & 146 & 45 & 47.0 & 22 & 20 & 34.1 \\
26        & 11 & 21 & 40 & 146 & 31 & 36.8 & 22 & 26 & 34.1 \\
\end{tabular}\end{center}

\par\indent Professor \textsc{Bessel} determined the latitude of the new Königsberg Observatory to be $54^{\circ}\,42^{\prime}\,50^{\prime\prime}31$ from 69 culminations of the Pole Star observed with the 2-foot \textsc{Cary} circle.

\Needspace{28\baselineskip}\par\indent Dr. \textsc{Gerling} in Cassel undertook to compare all these observations with the latest elements. To obtain better agreement, the epoch was revised. For 13 February at $12^{\mathrm u}$ mean time in Göttingen it was taken as $154^{\circ}\,54^{\prime}\,8^{\prime\prime}39$. This calculation gave the following differences

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent Dr. \textsc{Gerling} then derived the opposition itself from these results and determined new elements that represent the four oppositions of 1810, 1811, 1812 and 1814.

\Needspace{12\baselineskip}\SourceLeaf{384}\emph{Fifth observed opposition of Vesta.}

\begin{center}13 February 1814. $9^{\mathrm u}\;5^{\mathrm m}\;40^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\emph{New elements of Vesta.}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

{\rightskip=0pt plus 1em \par\indent The same skilful astronomer is now computing an ephemeris for the next apparition of Vesta. The ephemeris will be published elsewhere shortly.\par}
\clearpage
%
\pdfbookmark[1]{Pallas (12 December 1814)}{en-pallas1814dec}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-384-lower}{}\label{native-384-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 199. pp. 1985\;..\;1990. 12 December 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Professor \textsc{Gauss}’s work on the intricate theory of the motions of Pallas, which we have mentioned several times in these pages, has again found fine confirmation in observations of the planet’s opposition in October of this year, the \emph{tenth} since its discovery. We give these observations here and the results \emph{immediately} derived from them, leaving the further implications for the theory to another occasion. In his prediction of the planet’s course for this period of visibility, made more than a year ago, Mr. \textsc{Nicolai}, adjunct at the Seeberg Observatory, used only the osculating elements of the ninth opposition (which was of course bound to be quite sufficient for finding the planet). Professor \textsc{Gauss} thought it of interest to determine, before the planet reappeared, how those elements would be corrected by Jupiter’s continuing influence from the ninth to the tenth opposition. Already at the beginning of the year he had Mr. \textsc{Möbius} carry out this considerable task under his direction. Mr. \textsc{Möbius} was then pursuing mathematical and astronomical studies here with exceptional zeal. The results of this calculation have already been printed in more detail in the astronomical yearbook for 1817, which has just appeared. We give here only the prediction of the opposition itself, for comparison with the actual observational results.

\begin{center}25 October 1814. $12^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}5$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;28^{\prime\prime}4$\\
Heliocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;38\;32.7\;\mathrm{S.}$\\
\end{tabular}\end{center}

\SourceLeaf{385}\Needspace{10\baselineskip}\par\indent The following observation was made with the ring micrometer at the observatory here.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|ccc|ccc|ccc}
1814 & \multicolumn{3}{c|}{\shortstack{Mean time\\in Göttingen}} & \multicolumn{3}{c|}{\shortstack{Apparent right\\ascension}} & \multicolumn{3}{c}{\shortstack{Apparent\\declination}} \\
\hline
Sept.\ 16 & $12^{\mathrm u}$ & $1^{\mathrm m}$ & $1^{\mathrm s}$ & $46^{\circ}$ & $16^{\prime}$ & $23^{\prime\prime}4$ & $11^{\circ}$ & $4^{\prime}$ & $20^{\prime\prime}9$ S. \\
\end{tabular}\end{center}

\par\indent This confirmed the accuracy of the ephemeris. There could be no doubt that the planet could be observed with fixed instruments at other observatories, so there would have been no point in continuing the ring-micrometer observations. The observation above, moreover, was based on numerous comparisons and was marked as very good in the logbook.

\Needspace{19\baselineskip}\par\indent At the \emph{Seeberg} Observatory, the observers rightly confined themselves to observations with the transit telescope, since the planet was too faint to expect reliable declinations from the \textsc{Dollond} quadrant. The right ascensions observed by Mr. von \textsc{Lindenau} and Mr. \textsc{Nicolai} are as follows:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{14\baselineskip}\par\indent The complete original observations made by Mr. \textsc{Schumacher} with the eight-foot mural quadrant at the \emph{Mannheim} Observatory were sent in and reduced here with the greatest care by Mr. \textsc{Encke}. The results were as follows:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent In the last two observations the planet was so faint that it could be made out only with difficulty.

\Needspace{18\baselineskip}\par\indent At the new \emph{Königsberg} Observatory (of whose great activity we have already given several examples in these pages), Professor \textsc{Bessel} made the following observations:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\SourceLeaf{386}\par\indent This excellent observer also complains of the difficulties the planet’s faintness posed for the observations.

\Needspace{31\baselineskip}\par\indent The following table shows the results of comparing all these observations with the most recently determined elements. (We need only note that the epoch of the mean longitude used here differs by a few seconds, owing to a method of Professor \textsc{Gauss}’s own that is to be justified more fully elsewhere.)

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{10\baselineskip}\par\indent Finally, the result obtained from these observations for the \emph{tenth opposition} itself is as follows:

\begin{center}25 October 1814. $12^{\mathrm u}\;33^{\mathrm m}\;22^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{21\baselineskip}\par\indent A precise comparison of this result with the most recently determined elements, duly corrected for Jupiter’s perturbations, gave such small differences that the basic elements require no further correction on this account. We add only the following overview of how closely all the oppositions observed so far agree with Mr. \textsc{Gauss}’s theory.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}
\clearpage
%
\pdfbookmark[1]{Comet (20 March 1815)}{en-comet1815mar}
\clearpage\fancyhead[L]{\small COMET.}\SourceLeaf{387}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 45. p. 441. 20 March 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In a letter of 7 March to Professor \textsc{Gauss}, Dr. \textsc{Olbers} reported that he had discovered a new comet in Perseus on 6 March. On 6 March at $10^{\mathrm u}\,55^{\mathrm m}$ mean time its right ascension was $49^{\circ}\,7^{\prime}$ and its northern declination $32^{\circ}\,7^{\prime}$. On 7 March at $7^{\mathrm u}\,40^{\mathrm m}$ its right ascension was $49^{\circ}\,22^{\prime}$ and its northern declination $32^{\circ}\,32^{\prime}$. On this basis, the comet can be expected to remain visible for quite some time. It is very small, has a poorly defined nucleus and a very faint, transparent nebulosity, and is similar in brightness and shape to the second comet of 1811 as it appeared in February 1812.

\par\indent The search for the new comet at the observatory here began as soon as the letter arrived on 13 March. For only a few minutes the sky cleared enough for the comet to be seen between 159 and 164 in Perseus (according to \textsc{Bode}’s catalogue). But the rain clouds returned so quickly that even an estimate was impossible.
\clearpage
%
\pdfbookmark[1]{Comet (8 April 1815)}{en-comet1815apr}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-387-lower}{}\label{native-387-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 55. pp. 537\;..\;538. 8 April 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent From 13 to 31 March there were only four clear evenings here when the new comet could be observed. Here, then, are all the observations obtained so far at the local observatory:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1815 & \multicolumn{3}{c|}{Mean time} & \multicolumn{3}{c|}{\shortstack{Apparent right\\ascension}} & \multicolumn{3}{c}{\shortstack{Apparent\\declination}} \\

\hline
March 20 & $10^{\mathrm u}$ & $33^{\mathrm m}$ & $6^{\mathrm s}$ & $54^{\circ}$ & $7^{\prime}$ & $1^{\prime\prime}$ & $39^{\circ}$ & $7^{\prime}$ & $47^{\prime\prime}$ N. \\
21 & 10 & 11 & 37 & 54 & 33 & 21 & 39 & 36 & 57 \\
21 & 10 & 57 & 0 & 54 & 34 & 21 & 39 & 38 & 8 \\
25 & 9 & 46 & 38 & 56 & 28 & 50 & 41 & 38 & 5 \\
30 & 9 & 50 & 57 & 59 & 13 & 3 & 44 & 10 & 27 \\
\end{tabular}\end{center}

\par\indent The second observation on 21 March is by Mr. \textsc{Enke}, whose skill in practical astronomy has often been evident in these pages. No further observations from elsewhere have yet arrived.

\Needspace{19\baselineskip}\par\indent Professor \textsc{Gauss} made the following preliminary, approximate determination of the comet’s orbit from these admittedly scant observations:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Passage through perihelion\\
\quad Mean time in Göttingen, 24 April 1815. $16^{\mathrm u}\;37^{\mathrm m}\;34^{\mathrm s}$\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Longitude of perihelion & $.\;.\;.\;.\;.$ & $246^{\circ}\;7^{\prime}\;2^{\prime\prime}$\\
Ascending node & $.\;.\;.\;.\;.\;.$ & $82\;43\;4$\\
Inclination of orbit & $.\;.\;.\;.\;.\;.\;.$ & $45^{\circ}\;8^{\prime}\;55^{\prime\prime}$\\
Least distance from the Sun & $.\;.$ & $1.24738$\\
\end{tabular}\end{center}
\noindent Prograde motion.

\SourceLeaf{388}\par\indent From this determination it can already be predicted that the comet will grow somewhat brighter until near the end of April. The increase is very slight, however. The comet will remain invisible to the naked eye and will therefore be of interest \emph{only to astronomers}. It will pass through Auriga and Lynx into the Great Bear and will disappear from view there in June as its light continues to diminish.
\clearpage
%
\pdfbookmark[1]{Pallas (letters of 1 February and 24 April 1815)}{en-pallascorr1815}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-388-lower}{}\label{native-388-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1818. pp. 167\;..\;173. Berlin 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, 1 February 1815.
\end{flushright}

\par\indent The calculations for \emph{Pallas}, which also appear in the last yearbook, have once again been borne out remarkably well. I myself observed the planet only once with the ring micrometer

\begin{center}
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1814 & \multicolumn{3}{c|}{Mean time} & \multicolumn{3}{c|}{Right ascension} & \multicolumn{3}{c}{Declination} \\
\hline
Sept.\ 16 & $12^{\mathrm u}$ & $1^{\mathrm m}$ & $1^{\mathrm s}$ & $146^{\circ}$ & $16^{\prime}$ & $23^{\prime\prime}4$ & $11^{\circ}$ & $4^{\prime}$ & $20^{\prime\prime}9$ S. \\
\end{tabular}
\end{center}

\noindent but a valuable series of meridian observations by Messrs. von \textsc{Lindenau}, \textsc{Bessel} and \textsc{Schumacher} enabled me to calculate the opposition accurately. For details I refer to the Gött.\ gel.\ Anz., no.\ 199 [p.\ 379 of this volume]. I give only the final result here:

\begin{center}25 October 1814. $12^{\mathrm u}\;33^{\mathrm m}\;22^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;11^{\prime\prime}3$\\
Geocentric latitude, south & $.\;.\;.\;.\;.\;.\;.\;.$ & $37\;20\;53.2$\\
\end{tabular}\end{center}

\par\indent My theory accounts for all 10 oppositions so far to within a few seconds.

\Needspace{12\baselineskip}\par\indent Mr. \textsc{Enke} has undertaken the valuable work of making the calculations for the next apparition in advance. I give his result for opposition XI here:

\begin{center}9 April 1816. $2^{\mathrm u}\;14^{\mathrm m}\;24^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $199^{\circ}\;34^{\prime}\;40^{\prime\prime}5$\\
Geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $28\;6\;16.3\;\text{North}$\\
\end{tabular}\end{center}

\Needspace{8\baselineskip}\par\indent At the next opposition \emph{Pallas} will be brighter than it has been for several years. Here is a comparison of the light intensities

\begin{center}\fontsize{9}{11}\selectfont
1812\ .\ 0.01666,\quad 1813\ .\ 0.01475,\quad 1814\ .\ 0.05476,\quad 1816\ .\ 0.05997
\end{center}

\par\indent I have the pleasure of enclosing a copy of the ephemeris calculated by the same skilled young astronomer.

\par\indent The weather was unusually favorable for observing the winter solstice this year. I spared no effort to make these observations as accurate as possible. One of these measures \SourceLeaf{389}was a separate screen that let light fall only on the objective and kept out all other rays. Since I had yet to fit this device when I observed earlier solstices, I was unwilling to place complete confidence in those observations. Even so, I cannot really say that the observations before the screen was fitted agreed less well. The result for the obliquity of the ecliptic now agrees exactly with Mr. \textsc{von Zach}’s. The winter solstice gives a value $10^{\prime\prime}$ lower than the summer solstice. I would prefer, however, to express this phenomenon as follows. If we take the mean value for the obliquity of the ecliptic, observations of the Sun always give an elevation of the pole that is on average $5^{\prime\prime}$ lower than that given by circumpolar stars. In my experience this holds in \emph{every} season. This strange phenomenon is still an astronomical puzzle. It would be solved if there were something in the instrument that justified assuming that it gives all zenith distances $2^{\prime\prime}5$ too small. But I can find absolutely nothing that would always produce an error in the same direction. I especially want to point out that I aligned the telescope’s line of sight parallel to the plane of the instrument with the utmost accuracy, using a method of my own. I need hardly mention that I also took care to make the plane exactly vertical and to leave nothing out of the calculation. For example, the terms depending on the fourth power were included every time. Neglecting any of these precautions does indeed make the zenith distance too small. My observations of the last solstice were as follows:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l l ccc l}
1814 Dec.\ 17 & T.\ Z.\ D.\ & $74^{\circ}$ & $53^{\prime}$ & $48^{\prime\prime}53$ & 12 obs. \\
19 & & 74 & 57 & 35.13 & 14 \\
21 & & 74 & 59 & 24.02 & 14 \\
22 & & 74 & 59 & 38.63 & 14 \\
23 & & 74 & 59 & 21.10 & 14 \\
24 & & 74 & 58 & 36.74 & 14 \\
25 & & 74 & 57 & 22.29 & 14 \\
29 & & 74 & 57 & 51.39 & 12 \\
\end{tabular}
\end{center}

\par\indent On each day the observations were divided into 2 or 3 series, each of which usually differed from the mean by scarcely one second and never by two.

\par\indent I have yet to find time to calculate these observations with full precision. A preliminary result, however, is a zenith distance of $74^{\circ}\,59^{\prime}\,36^{\prime\prime}6$ at the solstice. With the elevation of the pole $51^{\circ}\,31^{\prime}\,55^{\prime\prime}0$, this gives an obliquity $5^{\prime\prime}$ smaller than the value used in our best tables. The elevation of the pole is based on more than 200 observations of Polaris at its upper and lower culminations. The latter gave $51^{\circ}\,31^{\prime}\,55^{\prime\prime}5$, the former $51^{\circ}\,31^{\prime}\,54^{\prime\prime}5$, when I used Mr. \textsc{Bessel}’s tables.

\Needspace{17\baselineskip}\begin{flushright}
Göttingen, 24 April
\end{flushright}

\par\indent You will doubtless have found and observed \textsc{Olbers}’s comet yourself long before now. I did find it on 13 March, as soon as I received the first news of its discovery. But the extremely unfavorable weather prevented me from making an actual observation until the 20th. My observations in March are as follows:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1815 & \multicolumn{3}{c|}{Mean time} & \multicolumn{3}{c|}{\shortstack{Apparent right\\ascension}} & \multicolumn{3}{c}{\shortstack{Apparent decl.\\North}} \\

\hline
March 20 & $10^{\mathrm u}$ & $33^{\mathrm m}$ & $6^{\mathrm s}$ & $54^{\circ}$ & $7^{\prime}$ & $1^{\prime\prime}$ & $39^{\circ}$ & $7^{\prime}$ & $47^{\prime\prime}$ \\
21 & 10 & 11 & 37 & 54 & 33 & 21 & 39 & 36 & 57 \\
21 & 10 & 57 & 0 & 54 & 34 & 21 & 39 & 38 & 8 \\
25 & 9 & 46 & 38 & 56 & 28 & 50 & 41 & 38 & 5 \\
30 & 9 & 50 & 57 & 59 & 14 & 3 & 44 & 10 & 27 \\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\SourceLeaf{390}\par\indent The second observation on the 21st is by Mr. \textsc{Enke}, who also reduced all the comparison stars from the \emph{Histoire Céleste}. My April observations have yet to be reduced. --- On 31 March I calculated the following preliminary parabolic elements from the observations above. Even now they should differ little.

\begin{center}\fontsize{9}{11}\selectfont $\text{Perihelion}\left\{\begin{array}{lcr}
\text{Time, 24 April 1815} & .\;.\;.\;. & 16^{\mathrm u}\;37^{\mathrm m}\;34^{\mathrm s}\;\text{Göttingen time}\\
\text{Longitude} & .\;.\;.\;.\;.\;.\;.\;.\;. & 146^{\circ}\;7\;2\\
\text{Distance} & .\;.\;.\;.\;.\;.\;.\;. & 1.24738\\
\end{array}\right.$\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Ascending node & $.\;.\;.\;.\;.\;.\;.\;.$ & $82\;43\;4$\\
Inclination of orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $45\;8\;55$\\
\end{tabular}\end{center}
\noindent Prograde motion.

\par\indent I hope this comet can still be observed until July and that its orbit can then be calculated as an ellipse with considerable confidence.

\par\indent Juno was only 9th to 10th magnitude around the time of its opposition. I observed it well twice, but have yet to reduce the observations.

\par\indent Little use has so far been made of our excellent heliometer for want of a fixed mounting. The day before yesterday, the parallactic mount that had been on order for nearly a year finally arrived. It was very finely and ingeniously made by \textsc{Frauenhofer}.
\clearpage
%
\pdfbookmark[1]{Comet (3 July 1815)}{en-comet1815jul}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-390-lower}{}\label{native-390-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 105. pp. 1041..1043. 3 July 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Issue no. 55 of this journal [p. 382 of this volume] reported the first observations made at the local observatory of the comet now visible. We can now add the following two by Prof. \textsc{Gauss}, whose observations had been interrupted for rather a long time by circumstances that happened to intervene.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & Mean time & Right ascension & Declination.\\\hline
April 2 & $9^{\mathrm u}\;11^{\mathrm m}\;55^{\mathrm s}$ & $61^{\circ}\;2^{\prime}\;27^{\prime\prime}$ & $45^{\circ}\;39^{\prime}\;57^{\prime\prime}\;\mathrm{N.}$\\
June 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
\end{tabular}\end{center}

\Needspace{23\baselineskip}\par\indent Of the numerous observations communicated by astronomers elsewhere, we give only those made by Mr. \textsc{Santini} at the Padua observatory. Ritter \textsc{Brera}, secretary of the local section of the Imperial and Royal Institute, sent them to Prof. \textsc{Gauss} in a letter dated 19 May.

\SourceLeaf{391}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mean time\\in Padua} & \shortstack{Right\\ascension} & \shortstack{Northern\\declination}\\\hline
April 24 & $9^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}$ & $80^{\circ}\;49^{\prime}\;33^{\prime\prime}$ & $56^{\circ}\;3^{\prime}\;16^{\prime\prime}$\\
28 & $8\;57\;49$ & $85\;57\;54$ & $57\;37\;53$\\
May 1 & $8\;57\;22$ & $90\;16\;13$ & $58\;41\;7$\\
2 & $9\;8\;51$ & $91\;47\;15$ & $59\;0\;32$\\
2 & $9\;40\;22$ & $91\;48\;48$ & $59\;0\;40$\\
6 & $9\;29\;48$ & $98\;13\;9:$ & $\text{cloudy}$\\
8 & $9\;10\;55$ & $101\;40\;4$ & $60\;35\;36$\\
8 & $9\;45\;26$ & $101\;42\;13$ & $60\;37\;0$\\
10 & $9\;9\;11$ & $105\;14\;41$ & $60\;59\;45:$\\
11 & $8\;37\;5$ & $107\;4\;0$ & $61\;6\;4$\\
11 & $9\;22\;30$ & $107\;7\;18$ & $61\;7\;30$\\
12 & $9\;3\;20$ & $108\;57\;37$ & $61\;16\;32:$\\
12 & $9\;48\;15$ & $109\;2\;11$ & $61\;16\;7$\\
17 & $10\;15\;15$ & $118\;47\;45$ & $61\;30\;45$\\
17 & $10\;31\;5$ & $118\;49\;35$ & $61\;30\;47$\\
\end{tabular}\end{center}

\par\indent These observations were made with a ring micrometer on the \textsc{Adams} quadrant.

\par\indent Several astronomers have since determined new parabolic elements, all of which differ little from Prof. \textsc{Gauss}’s first elements, reported in the issue cited above. However well these elements fit the earlier observations, they all shared the same fate. The later observations diverged from them more quickly and more markedly than usual in calculations of this kind. This already pointed to a noticeable difference between the orbit and a parabola. As the comet is now growing fainter and observations are becoming increasingly difficult, Prof. \textsc{Gauss} thought it would be useful to make another correction to the parabolic elements to facilitate the observations still to be made. From the observations of 6 March and 25 April (both by Dr. \textsc{Olbers}) and that of 12 June, he obtained the following results:

\Needspace{12\baselineskip}\begin{center}\fontsize{10}{12}\selectfont Passage through perihelion, 25 April.\par $11^{\mathrm u}\;41^{\mathrm m}\;19^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Longitude of perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $147^{\circ}\;35^{\prime}\;55^{\prime\prime}$\\
Least distance & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.23024$\\
Ascending node & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $82^{\circ}\;43^{\prime}\;6^{\prime\prime}$\\
Inclination of orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;43\;13$\\
\end{tabular}\end{center}\begin{center}Prograde motion.\end{center}

\par\indent These elements give a very close fit to the three observations in all respects. Even so, they differ very considerably from the intervening observations (by \emph{as much as eleven minutes} in right ascension). This phenomenon can occur often and should come as no surprise. It follows, on the one hand, that the orbit departs considerably from a parabola, and on the other, that the three observations above are unsuitable for determining the conic section, since they leave it to some extent undetermined on their own. (The real reason is that around the time of the middle observation, the direction of the geocentric motion almost coincided with the direction of a great circle drawn from the comet toward the Sun. See the last articles in the first section of the second book of the \emph{Theor. Mot. C. C.}.) The following short ephemeris, calculated from these parabolic elements, can therefore be expected to depart noticeably from the actual motion right from the start. It will give right ascensions that are too small and declinations that are too large, but it will still be accurate enough for the limited purpose of making the comet easier to find:

\SourceLeaf{392}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
\shortstack{$10^{\mathrm u}\;53^{\mathrm m}$\\in Göttingen} & \shortstack{Right\\ascension} & Declination\\\hline
June 20 & $174^{\circ}\;46^{\prime}$ & $46^{\circ}\;47^{\prime}\;\mathrm{N.}$\\
24 & $178\;55$ & $43\;56$\\
28 & $182\;41$ & $41\;3$\\
July 2 & $186\;7$ & $38\;8$\\
6 & $189\;16$ & $35\;16$\\
10 & $192\;11$ & $32\;25$\\
14 & $194\;53$ & $29\;40$\\
\end{tabular}\end{center}

\par\indent On 20 June the brightness is still $\frac{3}{10}$ of what it was on the day the comet was discovered, whereas on 14 July it is only half that brightness.

\par\indent Although it is still too early to determine the comet’s true orbit accurately, Prof. \textsc{Gauss} thought it would be of interest to make a preliminary determination. This would at least give a rough idea of the unexpectedly large departure of the orbit from a parabola and could also help in discussing and preparing the observations for a more precise determination. In keeping with that purpose, the calculation was done only roughly, based on just five isolated observations, with no account taken of precession, aberration, nutation or parallax. It would have been a waste of effort to make a scrupulous allowance for these effects in such a first determination.

\Needspace{13\baselineskip}\begin{center}
Preliminary \emph{elliptical} elements of the comet of 1815.
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Passage through perihelion, 26 April $0^{\mathrm u}\;21^{\mathrm m}\;25^{\mathrm s}$\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Longitude of perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $148^{\circ}\;58^{\prime}\;48^{\prime\prime}$\\
Distance at perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.21349$\\
Ascending node & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $83\;26\;21$\\
Inclination of orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;30\;43$\\
Eccentricity & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.933149$\\
\end{tabular}\end{center}

\par\indent This also gives a distance at aphelion of 35.091 and a period of $77\frac{1}{8}$ years, almost as long as that of \textsc{Halley}’s comet. These elements completely remove all those large discrepancies of the parabolic orbit, so Prof. \textsc{Gauss} believes he can already regard them as an approximation to the truth. Even if a more precise calculation later yields a noticeably longer period, it can hardly exceed 100 years. The comet can therefore already be regarded as one of the most remarkable phenomena in the annals of astronomy.
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (9 August 1815)}{en-bode1815aug}
\clearpage\fancyhead[L]{\small GAUSS TO BODE.}\hypertarget{native-392-lower}{}\label{native-392-lower}
\begin{center}\textbf{GAUSS TO BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1818. pp. 229..232. Berlin 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, 9 August 1815.
\end{flushright}

\par\indent I am pleased to send you all my observations of the comet. I fear the extremely unfavorable weather and the moonlight will probably prevent me from adding any new ones, although otherwise the comet could still be observed quite well for several weeks.

\SourceLeaf{393}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mean time\\in Göttingen} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent northern\\declination}\\\hline
March 20 & $10^{\mathrm u}\;33^{\mathrm m}\;6^{\mathrm s}$ & $54^{\circ}\;7^{\prime}\;1^{\prime\prime}$ & $39^{\circ}\;7^{\prime}\;47^{\prime\prime}$\\
21 & $10\;11\;37$ & $54\;33\;21$ & $39\;36\;57$\\
25 & $9\;46\;38$ & $56\;28\;50$ & $41\;38\;5$\\
30 & $9\;50\;57$ & $59\;13\;2$ & $44\;10\;27$\\
April 2 & $9\;11\;55$ & $61\;2\;27$ & $45\;39\;57$\\
June 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
30 & $10\;49\;12$ & $184\;39\;24$ & $39\;22\;5$\\
July 13 & $10\;57\;20$ & $194\;32\;52$ & $29\;53\;54$\\
27 & $10\;4\;59$ & $203\;0\;56$ & $20\;37\quad:$\\
29 & $10\;13\;58$ & $204\;6\;3$ & $19\;24\;13$\\
Aug. 4 & $10\;14\;7$ & $207\;14\;8$ & $15\;53\;49$\\
\end{tabular}\end{center}

\par\indent On 13 and 27 July and 4 August, the comparison stars came from \textsc{Piazzi}’s catalogue (XII, 268; 1 Boot.; XIII, 264. 265. 284). On all other days, they came from the Histoire Céleste and the Mem. 1790. All the observations were made with the ring micrometer of the 10-foot \textsc{Herschel} telescope except the one on 12 June. On that day, the comet was compared with 219 Ursae majoris \textsc{Bode} (calculated from the Mem. 1790) using the \textsc{Frauenhofer} heliometer set up on an excellent parallactic mount. The comparison used the distance and the position angle, the latter read directly from the instrument. Excellent though the results of this method may be for brighter comets, in the present case I prefer good ring micrometer observations. The faint comet vanished completely against the star, which was more than 5 times as bright, and could only be made out when one half of the objective was mostly covered.

\Needspace{23\baselineskip}\par\indent I believe I previously sent you my parabolic elements, which I had already calculated at the end of March. They differ more from the comet’s motion in the following months than is usual in such cases. As soon as I received the observation of 12 June, I used it and two observations by \textsc{Olbers}, on 6 March and 25 April, to calculate new parabolic elements, which I give here:

\Needspace{12\baselineskip}\begin{center}\fontsize{10}{12}\selectfont Passage through perihelion, 25 April 1815.\par $11^{\mathrm u}\;41^{\mathrm m}\;19^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Longitude of perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $147^{\circ}\;35^{\prime}\;55^{\prime\prime}$\\
Longitude of the ascending node & $.\;.\;.\;.\;.\;.\;.\;.$ & $82\;43\;6$\\
Inclination of orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;43\;13$\\
Least distance from the Sun & $.\;.\;.\;.\;.\;.\;.\;.$ & $1.23024$\\
\end{tabular}\end{center}\begin{center}Prograde motion.\end{center}

\par\indent These elements reproduce the three observations on which they are based in full and almost exactly. Even so, they differ considerably from the intervening observations (by as much as 11 minutes in right ascension). It can often happen that three complete observations are insufficient to determine the conic section. I discussed this at greater length in the last articles of the first section of the second book of the Theoria Motus C. C. But the discrepancy between the parabolic elements and the other observations showed decisively that the orbit must differ greatly from a parabola, so I thought it would be interesting to make a preliminary calculation of the orbit without relying on a hypothesis. I used 5 observations, which the resulting ellipse reproduced apart from small discrepancies. These elements (calculated around the middle of June and printed in no. 105 of the local Gel. Anz. [p. 385 of this volume]) also \SourceLeaf{394}continued to agree well up to my latest observations. Mr. \textsc{Nicolai} has already refined them once by calculating more precisely and using more observations. He obtained only small changes. I am pleased to see that our excellent \textsc{Bessel} has also obtained results that agree very closely. I will leave the further refinement in these skillful hands. The results will be a precious legacy for our grandchildren, who will celebrate the return of this most remarkable comet.

\Needspace{14\baselineskip}\begin{center}
\emph{Elliptical elements of the comet of} 1815.
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Passage through perihelion, 26 April.\par $0^{\mathrm u}\;21^{\mathrm m}\;25^{\mathrm s}$ in Göttingen.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Longitude of perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $148^{\circ}\;58^{\prime}\;48^{\prime\prime}$\\
Distance from perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.21349$\\
Ascending node & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $83^{\circ}\;26^{\prime}\;21^{\prime\prime}$\\
Inclination of orbit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;30\;43$\\
Eccentricity & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.933149$\\
\end{tabular}\end{center}

\par\indent This also gives a distance at aphelion of $35.0911$ and an orbital period of $77\tfrac12$ years. This period can be off by only a few years and is probably still a little too long.

\Needspace{9\baselineskip}\par\indent I made the following three observations of Juno, which was only 10th magnitude at this year’s opposition. They may be the only observations made anywhere on this occasion.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llrccc}
1815 & March & 1. & $10^{\mathrm u}\;22^{\mathrm m}\;0^{\mathrm s}$ & $\mathrm{AR}=197^{\circ}\;7^{\prime}\;56^{\prime\prime}8$ & $\mathrm{Decl.}=2^{\circ}\;19^{\prime}\;3^{\prime\prime}0\;\mathrm{S.}$\\
 & & 29. & $10\;8\;57$ & $192\;31\;51.8$ & $1\;32\;38.1\;\mathrm{N.}$\\
 & April & 8. & $9\;27\;43$ & $190\;34\;51.9$ & $2\;53\;24.2$ ---\\
\end{tabular}\end{center}

\par\indent As for the \textsc{Frauenhofer} heliometer, for which I received the exceedingly fine parallactic mount last spring, a somewhat more detailed description would be hard to understand without an exact drawing. I am convinced that if the instrument could be set up very firmly, the movements of the parallactic mount could always be relied on to within $\tfrac12$ arcminute (the verniers even read to $10^{\prime\prime}$). But my present premises do not permit this. I have to put the instrument in one doorway and then another. In the meantime I have found a way to set it up in the right position anywhere, to within 1 or at most $2^{\prime}$, in very little time. When the air is favorable, for example, I can then easily find Polaris, Mercury and so on in daylight.
\clearpage
%
\pdfbookmark[1]{Comet (18 September 1815)}{en-comet1815sep}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-394-lower}{}\label{native-394-lower}
\begin{center}\textbf{COMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 149. pp. 1473..1476. 18 September 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent The observations of this most remarkable comet, on which we have reported several times in these pages, were continued by Prof. \textsc{Gauss} at the local observatory for longer than could at first be hoped. Now that the observations have ended, we give them all here together.

\SourceLeaf{395}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mean time\\in Göttingen} & \shortstack{Apparent right\\ascension} & \shortstack{Apparent\\declination}\\\hline
March 20 & $10^{\mathrm u}\;33^{\mathrm m}\;6^{\mathrm s}$ & $54^{\circ}\;7^{\prime}\;1^{\prime\prime}$ & $39^{\circ}\;7^{\prime}\;47^{\prime\prime}\;\mathrm{N.}$\\
21 & $10\;11\;37$ & $54\;33\;21$ & $39\;36\;57$\\
25 & $9\;46\;38$ & $56\;28\;50$ & $41\;38\;5$\\
30 & $9\;50\;57$ & $59\;13\;3$ & $44\;10\;27$\\
April 2 & $9\;11\;55$ & $61\;2\;27$ & $45\;39\;57$\\
June 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
30 & $10\;49\;12$ & $184\;39\;24$ & $39\;22\;5$\\
July 13 & $10\;57\;20$ & $194\;32\;52$ & $29\;53\;54$\\
27 & $10\;4\;59$ & $203\;0\;56$ & $20\;37\quad:$\\
29 & $10\;13\;58$ & $204\;6\;3$ & $19\;24\;13$\\
Aug. 4 & $10\;14\;7$ & $207\;14\;8$ & $15\;53\;49$\\
25 & $9\;1\;44$ & $217\;1\;31$ & $5\;33\;36$\\
\end{tabular}\end{center}

\par\indent We should also note that on 13 and 27 July and 4 August, the comparison stars were taken from \textsc{Piazzi}’s catalogue. On all other days, stars were used whose positions were reduced from the \emph{Histoire Céleste} or the \emph{Mémoires de l’Ac. de Paris} 1790. All observations were made with the ring micrometer of the 10-foot \textsc{Herschel} telescope except the one on 12 June, when the distance from no. 219 in the Great Bear in \textsc{Bode}’s numbering and the position angle were measured with an excellent \textsc{Frauenhofer} heliometer.

\par\indent The elliptical orbit that Prof. \textsc{Gauss} determined around the middle of June and that was reported in issue no. 105 of this journal [p. 385 of this volume] has continued to agree well with all the later observations. The later determinations of the orbit by Messrs. \textsc{Bessel} and \textsc{Nicolai}, based on a more careful examination of the observations, also differ little from it. There can now be only a small uncertainty in this comet’s short orbital period. We give these determinations together here.

\Needspace{21\baselineskip}\begin{center}
\emph{Elliptical elements of the comet calculated by Prof.} \textsc{Bessel.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Passage through perihelion, 26 April.\par $0^{\mathrm u}\;5^{\mathrm m}\;14^{\mathrm s}5$ Mean time in Paris\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{21\baselineskip}\begin{center}
\emph{Elliptical elements of the comet calculated by Mr.} \textsc{Nicolai}, \emph{at the Seeberg Observatory.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Passage through perihelion, 26 April.\par $0^{\mathrm u}\;55^{\mathrm m}\;32^{\mathrm s}$ Mean time at the Seeberg Observatory\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\SourceLeaf{396}\begingroup\setlength{\rightskip}{0pt plus 1em}\par\indent Comparing the latter elements with the most recent observations made here gave the following\par\endgroup

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{9pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent We also take this opportunity to report the observations of \emph{Juno} that Prof. \textsc{Gauss} made around the time of opposition. This planet was extremely faint on this occasion, and it does not appear to have been observed at any other observatory.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{14\baselineskip}\par\indent Mr. \textsc{Nicolai} undertook to compare these observations with the latest elements calculated by Mr. \textsc{Möbius} (see Mon. Corresp. 1813, vol. XXVIII, p. 577). After increasing the epoch by $4^{\prime}$ $55^{\prime\prime}$, he found the following

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent and from these the opposition with the Sun

\begin{center}31 March 1815.\quad $12^{\mathrm u}\;56^{\mathrm m}\;43^{\mathrm s}$ Mean time in Göttingen\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{21\baselineskip}\par\indent By combining this opposition with the three preceding ones, this skilled astronomer also obtained the following

\Needspace{18\baselineskip}\begin{center}
\emph{New elements of Juno.}
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent An ephemeris calculated by Mr. \textsc{Nicolai} from these elements will be published in the astronomical yearbook for 1818.
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (10 August 1816)}{en-bode1816aug}
\clearpage\fancyhead[L]{\small JUNO.}\SourceLeaf{397}
\begin{center}\textbf{GAUSS TO BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1819. pp. 219..221. Berlin 1816.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, 10 August 1816.\end{flushright}

\par\indent At your request, my esteemed friend, I am pleased to send you the enclosed ephemerides for the next apparitions of Pallas and Juno, with a few remarks.

\par\indent The ephemeris for Pallas was calculated by Mr. \textsc{Westphal} of Schwerin, who is now devoting himself here to astronomy with great zeal. As has always been done for the past 5 years, the perturbations have been taken into account according to my theory, so the closest agreement may be expected. Mr. \textsc{Westphal} calculated the next opposition in advance as follows:
\begin{center}\fontsize{10}{12}\selectfont
11 July 1817. $8^{\mathrm u}\;45^{\mathrm m}\;5^{\mathrm s}$ Mean time in Göttingen\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $289^{\circ}\;3^{\prime}\;22^{\prime\prime}$\\
Geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $43\;33\;1$\\
\end{tabular}\end{center}

\par\indent Pallas will be very faint next year, at only magnitude 10–11. Here is a survey of its brightness at the last oppositions and the coming one:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{11pt}\begin{tabular}{lr|lr}
1812 & $0.01666$ & 1816 & $0.05997$\\
1813 & $0.01475$ & 1817 & $0.01289$\\
1814 & $0.05476$ & 1818 & $0.02122$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\par\indent I myself observed Juno twice with the ring micrometer:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\begin{tabular}{l|c|c|c}
1816 & Mean time & Right ascension & \shortstack{Southern\\declination}\\\hline
June 12 & $10^{\mathrm u}\;47^{\mathrm m}\;27^{\mathrm s}5$ & $251^{\circ}\;46^{\prime}\;8^{\prime\prime}0$ & $3^{\circ}\;42^{\prime}\;4^{\prime\prime}7$\\
13 & $10\;27\;34.7$ & $251\;33\;47.6$ & $3\;41\;11.7$\\
\end{tabular}\end{center}

\Needspace{11\baselineskip}\par\indent With the unusually bad weather last spring, no further observations could be made. I derived the following results for the opposition from these observations:
\begin{center}\fontsize{10}{12}\selectfont
3 June 1816. $4^{\mathrm u}\;20^{\mathrm m}\;20^{\mathrm s}$ Mean time in Göttingen\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $252^{\circ}\;51^{\prime}\;39^{\prime\prime}2$\\
Geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $18\;34\;3.1$ N.\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\par\indent Mr. \textsc{Enke}, who later repeated this calculation and also used the Vilna observations, found
\begin{center}\fontsize{10}{12}\selectfont
3 June \quad $4^{\mathrm u}\;17^{\mathrm m}\;31^{\mathrm s}$ \quad Mean time in Göttingen\par
$252^{\circ}\;51^{\prime}\;32^{\prime\prime}6$\par
$18\;34\;14.6$
\end{center}

\Needspace{15\baselineskip}\par\indent By combining the last four oppositions, I derived the following elements:
\SourceLeaf{398}\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Mean longitude 6 Sept. 1817. $0^{\mathrm u}$ in Göttingen & $.\;.$ & $8^{\circ}\;51^{\prime}\;41^{\prime\prime}$\\
Perihelion & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53\;16\;46$\\
Node & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;9\;41$\\
Inclination & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;3\;49$\\
Eccentricity angle & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;46\;0$\\
Mean daily tropical motion & $.\;.\;.\;.$ & $812^{\prime\prime}40187$\\
Logarithm of the semimajor axis & $.\;.\;.\;.\;.\;.$ & $0.4269223$\\
\end{tabular}\end{center}

\par\indent (It is probably superfluous to point out that these elements were calculated solely for use in computing the next ephemeris. As long as the perturbations have yet to be worked out, this method is the most convenient and the most accurate.)
\par\indent From these elements Prof. \textsc{Harding} calculated an ephemeris for the next apparition, and I enclose a copy for you. Mr. \textsc{Posselt} also carried out the same calculation. His ephemeris differs from this one throughout only in the seconds and will be printed in Mr. \textsc{von Lindenau}’s journal. The next opposition occurs as follows according to Prof. \textsc{Harding}’s calculation from the above elements.
\begin{center}\fontsize{10}{12}\selectfont
6 Sept. 1817. $4^{\mathrm u}\;10^{\mathrm m}\;30^{\mathrm s}$ mean time in Göttingen.\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
True longitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $343^{\circ}\;37^{\prime}\;36^{\prime\prime}$\\
Geocentric latitude & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $3\;6\;9$ N.\\
Brightness in 1816 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.01747$\\
\hfill1817 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.11398$\\
\end{tabular}\end{center}

\par\indent Allow me to add a few remarks on variable stars. In the yearbook for 1818, Mr. \textsc{Koch} assigns a period of 295 days to the star in Virgo discovered by Prof. \textsc{Harding}, without saying what he bases it on. But this period does not agree with Prof. \textsc{Harding}’s observations. — In 1811 Prof. \textsc{Harding} noticed a second variable star in Aquarius, south of $\omega^2$. It fades gradually from the sixth magnitude until it becomes entirely invisible, in about $2\frac12$ months. Its brightness changes do not seem to follow any regular period at all. Its mean position in 1800 was
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Right ascension & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $353^{\circ}\;21^{\prime}\;48^{\prime\prime}5$\\
Annual. var. & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+46.56$\\
Southern declination & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $16^{\circ}\;23^{\prime}\;13^{\prime\prime}4$\\
Annual decrease & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $19.88$.\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Polaris and the Sun (18 July 1817)}{en-polaris1817jul}
\clearpage\fancyhead[L]{\small POLARIS.}\hypertarget{native-398-part-lower}{}\label{native-398-part-lower}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont
V. \textsc{Lindenau} u. \textsc{Bohnenberger} Zeitschrift für Astronomie u. verwandte Wiss.\par
Vol. IV. pp. 119..131. July and August. 1817.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, 18 July 1817.\end{flushright}
\par\indent If I am not mistaken, my dearest friend, I have yet to send you the full set of my observations of Polaris with the twelve-inch \textsc{Reichenbach} circle. I am glad that I can \SourceLeaf{399} now add a series of solstice observations, which this year had the benefit of finer weather than ever. These observations were made at the new observatory. As you know, the building is still not quite finished, and the observatory will only really begin operating once the new meridian instruments have arrived and been set up. According to my geodetic determination, the center of the new observatory lies $6^{\prime\prime}11$ south and $1^{\mathrm s}90$ east of the center of the old one. The spot where I observed Polaris lies $0^{\prime\prime}12$ north of the center, and the spot for the solar observations lies $0^{\prime\prime}16$ south of it.

\par\indent You will remember that in some of my earlier letters I mentioned a conjecture about the much-discussed difference between the altitude of the pole obtained from observations of circumpolar stars and that obtained from observations of the Sun. With the smaller repeating circles, the cause might be flexure at the objective end of the telescope, since a heavy brass ring is slipped onto the objective as a counterweight for both the prismatic eyepiece and the clamp. If this were to cause harmful flexure, \textsc{Reichenbach} advised reducing the slip-on weight until it just balanced the telescope properly, and balancing the clamp with a weight screwed onto the alidade circle. For my purposes, however, it was better still to remove the slip-on weight altogether and achieve full balance by screwing a weight onto the alidade circle. If the conjecture had been right, the remaining flexure at the eyepiece end of the telescope would clearly have caused an error in the opposite direction. If flexure had previously made all the zenith distances too small, they would now all have to be too large, and the observations of Polaris would give too low an altitude of the pole and those of the Sun too high an altitude. The result gave no support to this. The altitude of the pole determined from Polaris at the new observatory with the screwed-on weight is almost exactly what one obtains by transferring the altitude observed at the old observatory with the slip-on weight. The solar observations differ in the same direction and by the same amount as before. At first, before the weather allowed a continuous series of astronomical observations, I tried a different way of testing the conjecture. I made several series of observations of the zenith distance of a terrestrial object, some with the slip-on weight and the others with the screwed-on weight. The initial sets of observations did give a difference in the direction and roughly of the size that would have been expected if that really had been the cause. In the later series, however, the difference almost entirely disappeared. In general, the observations of the terrestrial object agreed less closely than the test required, since the object could not be sighted as precisely as objects in the sky.

{\rightskip=0pt plus 1em \par\indent If this exceedingly remarkable difference is due to the instrument, there must be something in its construction that makes us observe zenith distances that are too small. The weight was not the cause. After careful examination, I also found that several other circumstances I was inclined to suspect had no effect. I admit that so far I have found nothing to which I could attribute \emph{such} an effect. An effect in the \emph{opposite} direction would be much easier to explain, and it can indeed occur if one is not on one’s guard. As you know, I experienced this myself last winter. I had taken the circle apart completely, cleaned it, and put it back together. My first observations of Polaris repeatedly gave me an altitude of the pole that was too low by $20^{\prime\prime}$. Something, then, was increasing the zenith distances. After several other tests I soon found the source of the error in a bend in the eyepiece tube, which is held firmly \SourceLeaf{400} at its far end inside the telescope by the spring. The spring may have lost some of its strength. Once it had been bent a little to restore the necessary tension, the error disappeared at once. The same error will occur if the thread against which the zenith distances are observed is not properly taut. The thread then sags in the middle under its own weight, and the zenith distances observed are evidently too large. It hardly needs saying that the errors at issue are small. If the slack thread sags by a couple of seconds in the middle while its full length may span more than a degree, the eye still detects no curvature unless an image of a perfectly straight horizontal line is projected onto the thread from a suitable distance.\par}

\par\indent It is certain, however, that to declare the instrument free of error we would have to assign the opposite error to other instruments, which show either no such difference between observations of stars and of the Sun or a smaller one. If the 12-inch circle is right, the three-foot circles with upright columns and \textsc{Bessel}’s circle give zenith distances that are too large. If the three-foot circle is right, the twelve-inch circle gives zenith distances that are too small and \textsc{Bessel}’s gives distances that are too large. If the latter is right, all \textsc{Reichenbach} circles give zenith distances that are too small. But no instrument can be judged right with \emph{certainty} unless the possible source of error in the other instruments has been shown definitely and beyond dispute, or the results found with the other instruments have been shown \emph{decisively} to be wrong on other grounds. As things stand, I think we must still admit that no definite judgment can be given. Each astronomer may weigh the relative \emph{probability} differently on subjective grounds. Indeed, it seems natural to me that, when no specific fault can be found with any of the instruments, one feels this most keenly about the instrument one observes with oneself and therefore knows best.

\par\indent There are two further remarks I cannot help adding here.

\par\indent \emph{First}, it seems to me that the testimony of the twelve-inch circles cannot be rejected outright \emph{on the ground} \emph{that} they are the smallest of these instruments, unless it can be shown that they produce constant errors that always act in the same direction \emph{because of their small size}. Their small size might be more likely to lead one to expect random errors that act now one way, now another. Yet experience shows that their results agree just as closely as those of the larger instruments, or at least not much less closely. I do not know whether, \emph{in general}, the size of larger instruments may require us to be at least as much on our guard against constant errors.

\par\indent \emph{Second}, I admit that, leaving all other circumstances aside, an instrument does not yet seem to me to have a presumption in its favor \emph{on the ground} \emph{that} it shows no difference at all between observations of stars and of the Sun. It is still not quite settled whether refraction is \emph{exactly} the same for the Sun and the fixed stars. There is also another important consideration, which I discussed with you several years ago, as you will remember. I raised it then as a possible explanation of the puzzle, without wishing to attach much weight to it. I return to it here because, as far as I know, it has yet to be discussed publicly. We \emph{observe} the center of the Sun’s figure. Its attraction, however, will act on the planets approximately as if it were concentrated at its center of gravity. The Sun’s center of gravity will lie in the plane of the Earth’s orbit, whereas the center of its figure will lie outside that plane. The two cannot be assumed to coincide with mathematical exactness, since the body of the Sun is undoubtedly not a \emph{completely} homogeneous mass. If the center of gravity lay a little south of the center of the figure, the latter would always have \SourceLeaf{401} a small northern latitude. Insofar as this is ignored, observations of the Sun in the northern hemisphere of the Earth would always yield too low an altitude of the pole. Easy and natural though this explanation may seem, it still has its difficulties. It would first require a deeper investigation to see to what extent the body of the Sun could be constituted so that its center of gravity lay south of the center of its figure by $\frac{1}{100}$ or $\frac{1}{1000}$ of the Sun’s diameter without the surface of the Sun, under the conditions of equilibrium, departing more from a sphere than observations show. The observed transits of Mercury must also be considered here. The latitudes of Mercury derived from these transits rest on the assumption that the center of the Sun’s figure lies in the plane of the ecliptic itself, so all the observed latitudes would be too far south. The longitude of the ascending node derived from them would be too large, that of the descending node too small, and the two would fail to agree. The numbers you gave in your theory of Mercury do point to something of this sort, but they do not seem to be compatible with a difference as large as the twelve-inch circles give. Admittedly, too few transits through the descending node have been observed. And since you have given no details of the observations you selected or of how the latitudes were inferred from them, one cannot judge what degree of accuracy to assign to each latitude. It would, however, surely be worth examining the transits of Mercury again with the utmost care from this point of view.

\par\indent It would be extremely interesting if we had observations of the Sun and of the southern circumpolar stars made with repeating circles in the southern hemisphere of the Earth. The southern latitude would, however, have to be high enough that refraction could introduce no appreciable uncertainty for the circumpolar stars.

\par\indent I also take this opportunity to note that Prof. \textsc{Schumacher} sent me the altitude of the pole observed by his brother, Captain \textsc{Schumacher}, at Friedrichsmark, with a \textsc{Reichenbach} astronomical theodolite very like yours. It came to $=55^{\circ}\,58^{\prime}\,41^{\prime\prime}3$ from observations of Polaris and $=55^{\circ}\,58^{\prime}\,36^{\prime\prime}6$ from observations of the Sun. The difference is almost exactly the same as in my observations.

\Needspace{16\baselineskip}\par\indent\emph{Observations of Polaris at lower culmination at the new Göttingen observatory.}

\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}
\begin{tabular}{l|c|c|c|c|c|c}
1817 & \begin{tabular}{c}No. of\\obs.\end{tabular}
& \begin{tabular}{c}Apparent zenith\\distance\end{tabular}
& Barometer & \begin{tabular}{c}Thermo-\\meter\end{tabular}
& \begin{tabular}{c}Re-\\fraction\end{tabular}
& \begin{tabular}{c}Refr. from\\Bessel\end{tabular} \\
\hline
March 28 & 16 & $40^{\circ}\,7^{\prime}\,22^{\prime\prime}40$ & $27^{\mathrm z}\,8^{\mathrm l}2$ & $-0^{\circ}5$ & $50^{\prime\prime}78$ & $50^{\prime\prime}25$ \\
April\ \ 1 & 22 & $24.98$ & $14.9$ & $+3.0$ & $50.88$ & \\
\ \ \ \ \ \ \ \ 2 & 24 & $23.38$ & $13.3$ & $+3.7$ & $50.49$ & \\
\ \ \ \ \ \ \ \ 8 & 28 & $26.36$ & $7\;2$ & $+4.4$ & $49.40$ & $48.87$ \\
\ \ \ \ \ \ \ 11 & 26 & $25.00$ & $9.3$ & $-1.4$ & $51.16$ & \\
\ \ \ \ \ \ \ 13 & 12 & $29.83$ & $8.5$ & $0$ & $50.68$ & \\
May\ \ \ 7 & 30 & $34.68$ & $10.9$ & $+7.5$ & $49.22$ & $48.67$ \\
\end{tabular}
\end{center}

\Needspace{12\baselineskip}\par\indent This gives

\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & True zenith dist. & Apparent polar dist. & Altitude of the pole \\
\hline
March 28 & $40^{\circ}\,8^{\prime}\,13^{\prime\prime}18$ & $1^{\circ}\,40^{\prime}\,2^{\prime\prime}51$ & $51^{\circ}\,31^{\prime}\,49^{\prime\prime}33$ \\
April\ \ 1 & $15.86$ & $3.70$ & $47.84$ \\
\ \ \ \ \ \ \ \ 2 & $13.87$ & $4.00$ & $50.13$ \\
\ \ \ \ \ \ \ \ 8 & $15.76$ & $5.79$ & $50.03$ \\
\ \ \ \ \ \ \ 11 & $16.12$ & $6.97$ & $50.51$ \\
\ \ \ \ \ \ \ 13 & $20.51$ & $7.26$ & $46.75$ \\
May\ \ \ 7 & $23.90$ & $13.50$ & $49.67$ \\
\end{tabular}
\end{center}

\SourceLeaf{402}
\par\indent Thus the mean from 158 observations is $51^{\circ}\,31^{\prime}\,49^{\prime\prime}42$, or, reduced to the center of the observatory,

\begin{center}\fontsize{10}{12}\selectfont $51^{\circ}\,31^{\prime}\,49^{\prime\prime}30$ [$-0.644\,Q$ Handwritten note.]\end{center}

\par\indent The refraction is taken from \textsc{Carlini}’s tables, and the polar distance from \textsc{Bessel}’s. My observations of Polaris at lower culmination in 1813 at the old observatory, computed from the same tables, give me its altitude of the pole as $51^{\circ}\,31^{\prime}\,55^{\prime\prime}48$. Thus, reduced to the new observatory, 136 observations give

\[ 51^{\circ}\,31^{\prime}\,49^{\prime\prime}37 \]

\par\indent Changing the counterweight therefore had no effect at all on the observations.

\par\indent I have not yet been able to observe Polaris at upper culmination. On 19 February I observed 6 zenith distances 2 hours away from upper culmination. I will add their calculation here as an example, to fulfill the promise I made in the M.\,C., 1813, p. 484. I am pleased to see from the latest issue of your journal that Mr. \textsc{Littrow}, too, has used this method of observation to good effect.

\Needspace{11\baselineskip}\par\indent My observation times by the clock were

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{ccc}
$2^{\mathrm u}$ & $54^{\mathrm m}$ & $19^{\mathrm s}5$\\
 & $59$ & $55.0$\\
$3$ & $4$ & $57.0$\\
 & $8$ & $36.0$\\
 & $13$ & $24.0$\\
 & $15$ & $31.0$\\
\end{tabular}\end{center}

\par\indent (The long intervals were due to the unfavorable weather, which allowed stars to be seen for only a few moments throughout the winter). The arc traversed was $222^{\circ}\,23^{\prime}\,53^{\prime\prime}$, the barometer $27^{\mathrm z}\,10^{\mathrm l}3$, the thermometer $+4^{\circ}5$, and the star’s time of culmination $0^{\mathrm u}\,55^{\mathrm m}\,23^{\mathrm s}59$. I will explain my method of calculation here only by showing how it is used.

\par\indent The mean of all the clock times is $3^{\mathrm u}\,6^{\mathrm m}\,7^{\mathrm s}08$. The differences from it, disregarding the sign, are

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{cc}
$11^{\mathrm m}$ & $47^{\mathrm s}58$\\
$6$ & $12.08$\\
$1$ & $10.08$\\
$2$ & $48.92$\\
$7$ & $16.92$\\
$9$ & $23.92$\\
\end{tabular}\end{center}

\par\indent With these differences I enter the well-known correction table for altitudes near the meridian (I use Mr. von \textsc{Zach}’s table in the Attraction des montagnes) and obtain

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{c}
$273^{\prime\prime}01$\\
$75.50$\\
$2.68$\\
$15.56$\\
$104.11$\\
$173.42$\\
\end{tabular}\end{center}

\noindent Their mean is $107^{\prime\prime}38$, to which the argument $7^{\mathrm m}\,23^{\mathrm s}73$ corresponds in the same table. I infer from this (by a small trick whose rationale one can easily supply oneself or look up in the Götting. gel. Anz., 1815, p. 454 [23 March, see the reports further below in this volume] \fancyhead[L]{\small SOLAR OBSERVATIONS.}\SourceLeaf{403}) that the mean of the \emph{computed} zenith distances for the \emph{six} actual observation times is approximately equal to the mean of those for the \emph{two} clock times

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{ccccccccccc}
$3^{\mathrm u}$ & $6^{\mathrm m}$ & $7^{\mathrm s}08$ & $-$ & $7^{\mathrm m}$ & $23^{\mathrm s}73$ & $=$ & $2^{\mathrm u}$ & $58^{\mathrm m}$ & $43^{\mathrm s}35$\\
$3$ & $6$ & $7{,}08$ & $+$ & $7$ & $23{,}73$ & $=$ & $3$ & $13$ & $30{,}81$\\
\end{tabular}\end{center}

\Needspace{12\baselineskip}\noindent to which the hour angles $30^{\circ}\,49^{\prime}\,56^{\prime\prime}9$ and $34^{\circ}\,31^{\prime}\,48^{\prime\prime}3$ correspond. The zenith distances computed by the familiar formulas for these hour angles, using the declination $88^{\circ}\,20^{\prime}\,7^{\prime\prime}53$ taken from \textsc{Bessel}’s table and the altitude of the pole $51^{\circ}\,31^{\prime}\,47^{\prime\prime}0$, are

\begin{center}\fontsize{10}{12}\selectfont\begin{tabular}{lrrr}
& $37^{\circ}$ & $2^{\prime}$ & $57^{\prime\prime}31$\\
& $37$ & $6$ & $32.75$\\\cline{2-4}
giving the mean & $37$ & $4$ & $45.03$\\
\end{tabular}\end{center}
\noindent or, allowing for the corrections $d\delta$, $d\varphi$ to the adopted declination and altitude of the pole\footnote{The coefficients were taken using the mean hour angle from a table computed by Mr. \textsc{Westphal} for the local altitude of the pole.}

\[ = 37^{\circ}\,4^{\prime}\,45^{\prime\prime}03 - 1.00\,d\varphi + 0.83\,d\delta \]

\par\indent The mean of the observed zenith distances is $37^{\circ}\,3^{\prime}\,58^{\prime\prime}83$, or, with the refraction $44^{\prime\prime}64$ removed,

\[ = 37^{\circ}\,4^{\prime}\,43^{\prime\prime}47 \]

\par\indent It follows that $d\varphi = +1^{\prime\prime}56 + 0.83\,d\delta$, or the altitude of the pole $= 51^{\circ}\,31^{\prime}\,48^{\prime\prime}56 + 0.83\,d\delta$. The observations at lower culmination yielded $51^{\circ}\,31^{\prime}\,49^{\prime\prime}42 - d\delta$, from which $d\delta = +0^{\prime\prime}47$ would follow, and an altitude of the pole of $51^{\circ}\,31^{\prime}\,48^{\prime\prime}95$. (Of course I have added this only by way of example. To make the altitude of the pole independent of the adopted declination, the observations near upper culmination would have to be much more numerous, and the results would then have to be combined by the method of least squares). One could also introduce a correction to the adopted right ascension, but it is better to leave it out, since this element is now known so precisely thanks to your efforts and those of our \textsc{Bessel}.

\Needspace{22\baselineskip}\par\indent I now give my observations of the Sun.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\end{center}

\par\indent Mean of 214 observations

\[ = 28^{\circ}\,3^{\prime}\,52^{\prime\prime}15 \]

\par\indent My theory of probability gives me the probable error of this result $= \pm 0^{\prime\prime}32$. According to the Milan ephemerides (from which Captain \textsc{Schumacher} also took the solar declinations for reducing his observations mentioned above), the apparent obliquity of the ecliptic is $= 23^{\circ}\,27^{\prime}\,52^{\prime\prime}9$, so the altitude of the pole is $51^{\circ}\,31^{\prime}\,45^{\prime\prime}05$, or, reduced to the center,

\begin{center}\fontsize{10}{12}\selectfont $50^{\circ}\,31^{\prime}\,45^{\prime\prime}21$ [$+0.472\,Q$ Handwritten note.]\end{center}

\noindent which is $4^{\prime\prime}09$ less than the value from Polaris. With \textsc{Bessel}’s obliquity of the ecliptic, the difference would be another second and a half larger.

\par\indent I should also mention that the reading of the thermometer at the barometer was not recorded. At such moderate zenith distances, neglecting the reduction to a standard temperature or to the temperature of the air outdoors can make a difference of only a very small fraction of a second. If anyone wishes to compute the observations using other refraction tables and allowing for such a refraction, they will be little in error if, in each case, they assume the mercury to be $2^{\circ}$ colder than the air outdoors for the solar observations and $2^{\circ}$ warmer for the observations of Polaris. I am prompted to make this remark by the very well-founded reminder of Prof. \textsc{Pasquich} in the new issue of the journal that has just been handed to me. [Handwritten: $51^{\circ}\,30^{\prime}\,48^{\prime\prime}26 - 0.966\,Q$ Winter solstice 1817.]
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (17 March and 15 August 1817)}{en-bodemaraug1817}
\clearpage\fancyhead[L]{\small GAUSS TO BODE.}\hypertarget{native-404-part-lower}{}\label{native-404-part-lower}
\begin{center}\large GAUSS TO BODE.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont
Astronomisches Jahrbuch für 1820. pp. 201..205. Berlin 1817.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, 17 March 1817.\end{flushright}
\par\indent Since the theory of the motion of Pallas is sufficiently developed, I asked Dr. \textsc{Tittel} of Erlau, who has spent a year and a half here, to calculate the ephemeris for 1818..1819 \SourceLeaf{405} now. I am pleased to enclose a copy for your next yearbook.

\par\indent Was your sky last winter as unfavorable for observations as it was here? It was very rare to catch sight of the Sun or a star. It snowed all day on 19 November last year, and nothing could be seen of the solar eclipse. Some dimming of daylight could be detected around the middle of the eclipse, but there was nothing extraordinary about it. At any rate, it has often been just as dark since then, even at noon, in snowstorms without any solar eclipse. At the lunar eclipse of 4 December the sky was somewhat less unfavorable. The beginning and the end remained invisible, but I observed the following phases quite well, in some cases between swiftly passing clouds.

\Needspace{15\baselineskip}\par\indent 4 December 1816 at the new observatory.

\par\indent Ingresses.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{llrrrl}
Tycho, first edge & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  $8^{\mathrm u}$ & $17^{\mathrm m}$ & $2^{\mathrm s}$ & \shortstack{True\\time}\\
Tycho, second edge & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $18$ & $44$ & —\\
Kepler, center & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $29$ & $24$ & —\\
Copernicus, first edge & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $40$ & $28$ & —\\
Copernicus, second edge & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $45$ & $11$ & —\\
Aristarch, first edge & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $50$ & $28$ & —\\
Dionysius, center & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  $9$ & $0$ & $46$ & —\\
Censorinus, center & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $5$ & $44$ & —\\
\end{tabular}\end{center}

\Needspace{7\baselineskip}\begin{flushright}Göttingen, 15 August 1817.\end{flushright}

\par\indent The construction of our new observatory is still unfinished, but it has progressed far enough for observations to be made in two rooms. Until the new fixed meridian instruments arrive and are installed, the most important observations will be those made with the 12-inch \textsc{Reichenbach} repeating circle. I am sending you the results obtained with it for Polaris and for the Sun at the last solstice. First I must note that according to my geodetic measurements the center of the new observatory lies $6^{\prime\prime}1$ farther south and $1^{\mathrm s}90$ of time farther east than the center of the old observatory. I must also note that I made a small alteration to the instrument itself. In my earlier observations I always used the brass ring fitted over the objective end of the telescope, which counterbalances both the excess weight of the prismatic eyepiece and the clamp. It had been suspected that this ring might cause the telescope to flex (or, more precisely, cause the objective end to flex more than the eyepiece causes the other end to flex). In that case the instrument would have to give all zenith distances as too \emph{small}, and it was conjectured that this might explain the difference found in determining the altitude of the pole from observations of circumpolar stars or from observations of the Sun. If that supposition were well founded, removing the counterweight would have to eliminate the difference, or rather reverse it, since the eyepiece end of the telescope now decidedly outweighs the other end. But my new observations, made with that weight removed and a weight screwed onto the alidade circle itself instead, run entirely counter to this and seem to me to prove conclusively that the flexure of the telescope is quite imperceptible. For one thing, the new observations of Polaris and the Sun give exactly the same difference in the \SourceLeaf{406}altitude of the pole and in the same direction as the earlier ones. For another, the absolute determination of the altitude of the pole at the new observatory is exactly the same as the value transferred from the old observatory.

\Needspace{15\baselineskip}\par\indent\emph{Observations of Polaris at lower culmination.}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & Count & \shortstack{True zenith distance\\on the meridian} & Altitude of the pole \\
\hline
March 28 & 16 & $40^{\circ}\ 8^{\prime}\ 13^{\prime\prime}18$ & $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}33$ \\
April\ \ 1 & 22 & $15.86$ & $47.84$ \\
\ \ \ \ \ \ \ \ 2 & 24 & $13.87$ & $50.13$ \\
\ \ \ \ \ \ \ \ 8 & 28 & $15.76$ & $50.03$ \\
\ \ \ \ \ \ \ 11 & 26 & $16.16$ & $50.51$ \\
\ \ \ \ \ \ \ 13 & 12 & $20.51$ & $46.75$ \\
May\ \ \ 7 & 30 & $23.90$ & $49.60$ \\
Mean & 158 & $\cdot\ \cdot\ \cdot\ \cdot\ \cdot$ & $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}42$ \\
\end{tabular}
\end{center}

\par\indent In calculating refraction \textsc{Carlini}’s table was used, and for the declination of Polaris, \textsc{Bessel}’s. The observing site is $0^{\prime\prime}12$ north of the center, so the altitude of the pole at the center, from the above observations, is $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}3$.

\par\indent My 1813 observations of Polaris at lower culmination, reduced with the same elements, give $51^{\circ}\ 31^{\prime}\ 55^{\prime\prime}48$ for the altitude of the pole at the old observatory. The transfer thus gives the same result as the direct observations.

\par\indent The weather favored observations of the summer solstice this year more than ever. The observing site is $0^{\prime\prime}16$ south of the center.

\Needspace{23\baselineskip}\par\indent\emph{Observations of the solstice.}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & Count & \shortstack{True zenith distance\\on the meridian} & At the solstice \\
\hline
June\ 13 & 10 & $28^{\circ}\ 18^{\prime}\ 11^{\prime\prime}30$ & $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}26$ \\
\ \ \ \ \ \ 16 & 16 & $9\ \ 51.80$ & $48.63$ \\
\ \ \ \ \ \ 17 & 20 & $7\ \ 57.26$ & $55.30$ \\
\ \ \ \ \ \ 18 & 16 & $6\ \ 19.03$ & $53.46$ \\
\ \ \ \ \ \ 19 & 12 & $5\ \ \ 8.69$ & $54.66$ \\
\ \ \ \ \ \ 20 & 20 & $4\ \ 18.74$ & $51.41$ \\
\ \ \ \ \ \ 21 & 12 & $3\ \ 54.41$ & $48.91$ \\
\ \ \ \ \ \ 22 & 10 & $4\ \ \ 0.64$ & $52.10$ \\
\ \ \ \ \ \ 23 & 12 & $4\ \ 28.17$ & $51.77$ \\
\ \ \ \ \ \ 24 & 16 & $5\ \ 20.62$ & $51.62$ \\
\ \ \ \ \ \ 25 & 10 & $6\ \ 36.39$ & $49.96$ \\
\ \ \ \ \ \ 26 & 14 & $8\ \ 20.16$ & $51.61$ \\
\ \ \ \ \ \ 27 & 22 & $10\ 28.75$ & $53.49$ \\
\ \ \ \ \ \ 29 & 16 & $15\ 54.34$ & $51.86$ \\
\ \ \ \ \ \ 30 & 8 & $19\ 16.59$ & $53.88$ \\
\multicolumn{3}{l}{Mean of 214 observations} & $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}15$ \\
\end{tabular}
\end{center}

\par\indent The zenith distance in the first column is merely reduced to the meridian and corrected for refraction. In the last column the effects of parallax and the Sun’s latitude have been removed and the values reduced to the instant of the solstice. For the center of the observatory I thus obtain $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}31$. With the obliquity of the ecliptic $23^{\circ}\ 27^{\prime}\ 52^{\prime\prime}9$ from the Milan ephemerides, this gives $51^{\circ}\ 31^{\prime}\ 45^{\prime\prime}21$ for the altitude of the pole, $4^{\prime\prime}1$ less than the result from Polaris. Or, conversely, if the altitude of the pole from Polaris is taken as the basis, the obliquity is $4^{\prime\prime}1$ greater than according to \textsc{Carlini}. According to \textsc{Bessel}, the difference would be another second and a half greater. Judging from all that has been said so far about this \SourceLeaf{407}remarkable phenomenon, we do not seem to have come any closer to explaining it. It would certainly be desirable for an experienced observer to make similar observations of the Sun and of southern circumpolar stars with \textsc{Reichenbach} repeating circles at a latitude that is not too low in the \emph{southern} hemisphere. For some considerable time governments have in fact done nothing at all to support \emph{journeys} to distant parts of the world for astronomical purposes, which formerly provided us with so much valuable experience and insight, however much these same governments otherwise support science in Europe.
\clearpage
%
\pdfbookmark[1]{Gauss to Bode: Stellar Occultations (8 March 1818)}{en-occult1818mar}
\clearpage\fancyhead[L]{\small GAUSS TO BODE.}\hypertarget{native-407-part-middle}{}\label{native-407-part-middle}
\begin{center}\large GAUSS TO BODE.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1821 p. 232. Berlin 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent Observed stellar occultations, submitted on 8 March 1818.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{llp{.37\linewidth}}
27 January 1818. & $\begin{array}{rrrl}11^{\mathrm u}&25^{\mathrm m}&27^{\mathrm s}0&\text{True time}\end{array}$ & Emersion $1\;\Virgo$.\\[3pt]
13 February. & $\left.\begin{array}{rrrll}6&47&24.5&\text{—}&\text{\textsc{Gauss}}\\&&24.6&\text{—}&\text{\textsc{Harding}}\end{array}\right\}$ & Immersion $1\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}8&10&26.4&\text{— H.}\end{array}$ & Emersion $1\;A\;\Taurus$.\\[3pt]
\hfill — & $\left.\begin{array}{rrrll}7&10&21.5&\text{—}&\text{G.}\\&&21.6&\text{—}&\text{H.}\end{array}\right\}$ & Immersion $2\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}8&26&2.4&\text{— G.}\end{array}$ & Emersion $2\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}7&11&32.4&\text{— H.}\end{array}$ & Immersion of a star of the 8th magnitude.\\[3pt]
\hfill — & $\begin{array}{rrrl}11&42&27.1&\text{— H.}\end{array}$ & Immersion of 100 \emph{Lacaille}.\\[3pt]
\hfill — & $\begin{array}{rrrl}12&30&59.9&\text{— H.}\end{array}$ & Immersion of a star of the 8th magnitude.\\[3pt]
17 February. & $\begin{array}{rrrl}9&47&28.7&\text{— H.}\end{array}$ & Immersion of a star of the 6th magnitude.\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Comet (March and April 1818)}{en-comet1818zaa}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-407-part-lower}{}\label{native-407-part-lower}
\begin{center}\large COMET.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont V. \textsc{Lindenau} and \textsc{Bohnenberger} Zeitschrift für Astronomie u. verwandte Wiss.\par Vol. V. pp. 276..277. March and April 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent I recently derived the following parabolic elements from Dr. \textsc{Olbers}’s observations of the comet from 3 to 28 March. They differ only slightly from those \textsc{Olbers} himself obtained from his observations of 3 and 13 March and the observation made in Marseille on 18 January, which is still unknown to me.

\begin{center}\fontsize{10}{12}\selectfont
Passage through perihelion, 26,8991 February 1818, Göttingen time.
\par\smallskip\begin{tabular}{lrr}
Logarithm of the perihelion distance & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $0.07937$\\
Inclination of the orbit & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $90^{\circ}\;0^{\prime}\;0^{\prime\prime}$\\
Ascending node & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $70\;5\;12$\\
\end{tabular}
\par\smallskip Longitude of perihelion, taking the motion as prograde $183\;22\;58$
\end{center}
\SourceLeaf{408}\par\indent The orbit’s perpendicular orientation to the ecliptic followed naturally from the observations, but it will probably be modified somewhat as observations continue. Only then will it become clear whether the motion is prograde or retrograde with respect to the ecliptic. To make observations easier, I have calculated the following ephemeris from these elements. The time is $14^{\mathrm u}20^{\mathrm m}$ in Göttingen. The brightness column assumes borrowed light, $=1$ at distance 1 from Earth and Sun.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{ll|ll|lll|l}
\multicolumn{2}{c|}{1818} & \multicolumn{2}{c|}{R.A.} & \multicolumn{3}{c|}{Decl.} & Brightness \\
\hline
April & 6  & $298^{\circ}$ & $58^{\prime}$ & $12^{\circ}$ & $57^{\prime}$ & N. & 0.396 \\
      & 10 & 297 & 50 & 11 & 2  &    & 0.418 \\
      & 14 & 296 & 27 & 8  & 54 &    & 0.443 \\
      & 18 & 294 & 47 & 6  & 30 &    & 0.471 \\
      & 22 & 292 & 44 & 3  & 48 &    & 0.503 \\
      & 26 & 290 & 17 & 0  & 43 &    & 0.535 \\
      & 30 & 287 & 21 & 2  & 46 & S. & 0.568 \\
May   & 4  & 283 & 53 & 6  & 41 &    & 0.596 \\
      & 8  & 279 & 47 & 10 & 58 &    & 0.616 \\
      & 12 & 275 & 4  & 15 & 33 &    & 0.621 \\
\end{tabular}
\end{center}

\par\indent Moonlight will probably prevent any further observations after that. By the time the moonlight is gone, the comet will have moved too far south, for us at least.

\par\indent I myself have so far observed the comet only once and compared it with a star of the 9\textsuperscript{th} magnitude that is absent from the Hist. cél. I leave the determination of its position for later. Its position will be approximately $300^{\circ}\,3^{\prime}$ R.A. and $15^{\circ}\,9^{\prime}$ declination.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lrrrll}
1 April. & $15^{\mathrm u}$ & $45^{\mathrm m}$ & $28^{\mathrm s}$ & Sidereal time, & \shortstack[l]{the comet follows the star by\\$14^{\prime\prime}98$ in time}\\
& $15$ & $44$ & $56$ & — & \shortstack[l]{the comet is $4^{\prime}\,22^{\prime\prime}$\\farther south than the star.}\\
\end{tabular}\end{center}

\par\indent The declination is probably considerably less accurate than the right ascension.

\Needspace{8\baselineskip}\par\indent [Manuscript:] Observations of this star
\begin{center}\fontsize{10}{12}\selectfont\begin{tabular}{lrl}
August 1819 & 27 & $20^{\mathrm u}\;0^{\mathrm m}\;11^{\mathrm s}49$\\
Sept. & 4 & $11.48$\\
& 7 & $11.38$\\
& 24 & $11.30$\\
\end{tabular}\end{center}

\clearpage
%
\pdfbookmark[1]{Comet (13 April 1818)}{en-comet1818gga}
\clearpage\fancyhead[L]{\small COMET.}\hypertarget{native-408-part-lower}{}\label{native-408-part-lower}
\begin{center}\large COMET.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. No. 60. pp. 593..594. 13 April 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent To make it easier to observe the comet discovered by Mr. \textsc{Pons} at the end of last year, Councillor \textsc{Gauss} has calculated its path in advance for the rest of the time it will be visible. We believe that publishing these results will be of service to observers. The parabolic elements from which this ephemeris was calculated are based on Dr. \textsc{Olbers}’s observations from 3 to 28 March and are as follows:

\begin{center}\fontsize{10}{12}\selectfont
Time of passage through perihelion
\par 26 Feb. 1818. $21^{\mathrm u}\;34^{\mathrm m}\;42^{\mathrm s}$ time on the meridian of Göttingen
\par\smallskip\begin{tabular}{lrr}
Least distance from the Sun & $\cdot\;\cdot\;\cdot\;\cdot$ & $1.20053$\\
Ascending node & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $70^{\circ}\;5^{\prime}\;12^{\prime\prime}$\\
Inclination of the orbit & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $90\;0\;0$\\
Longitude of perihelion & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $183\;22\;58$\\
\end{tabular}\end{center}

\SourceLeaf{409}\par\indent Only when these elements are refined using further observations will it become clear whether the inclination departs appreciably from a right angle, and in which direction. It remains undetermined for now whether the motion is prograde or retrograde with respect to the ecliptic. The time for the ephemeris is $14^{\mathrm u}\,20^{\mathrm m}$ on the meridian of Göttingen. [The Dphemeris is printed in the preceding paper.]

\par\indent Although the comet is already far past perihelion, its light will continue to increase because its distance from Earth is still decreasing, so that on 12 May it will be twice as bright as on 13 March. Since its light is in itself so extraordinarily faint, however, the comet will be observable only through good telescopes.

\par\indent The observations of this comet made at our observatory will be published on another occasion.
\clearpage
%
\pdfbookmark[1]{Borda’s Circle}{en-bordacircle1818}
\clearpage\fancyhead[L]{\small BORDA’S CIRCLE.}\hypertarget{native-409-part-lower}{}\label{native-409-part-lower}
\begin{center}\large BORDA’S CIRCLE.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont V. \textsc{Liadenau} and \textsc{Bohnenberger}, Zeitschrift für Astronomie u. verwandte Wiss.\\ Vol. V. pp. 198..211. March and April 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent As you requested, my most esteemed Professor, I am pleased to share with you here the method I have used to set the line of sight parallel to the plane of the circle. Repeated experience has taught me that it can achieve very high precision.

\par\indent To express myself concisely and precisely, I designate the different axes of the instrument as follows. I call the axis that must be set vertically for altitude measurements, and that is kept at least fairly close to this position for every other use, the \emph{first axis}. Motion about this axis is measured on the azimuth circle. This circle, however, has only one index, whose vernier gives only minutes, though fractions of a minute can still be estimated. Moreover, it is uncertain whether there is a slight eccentricity. So an adjustment of the line of sight using the azimuth circle (by determining the azimuth of a terrestrial object at two opposite vertical positions of the main circle, allowing for its parallax if necessary when the object is not very far away) cannot yet yield all the precision that is attainable or desirable. This convenient and simple procedure may still be used for a first preliminary adjustment.

\par\indent Nearly perpendicular to the first axis is the one I call the \emph{second}. It is therefore always nearly horizontal. Rotation about it brings the circle into a vertical, inclined or horizontal position. The \textsc{Reichenbach} circles have no graduated scale for measuring the amount of this rotation. Such a scale is unnecessary for most observations, but there are a few cases in which it would be desirable. In particular, angles between fixed stars and terrestrial objects could easily be measured in daylight, whereas at present this is either impossible or possible only with great difficulty.

\par\indent Again, nearly perpendicular to the second axis is the one about which the whole circle turns. This motion is measured on the drum circle. The latter axis coincides, in the mathematical sense, with the one \SourceLeaf{410} about which the alidade circle moves, so the two axes are treated as one, which I call the \emph{third}. This third axis is exactly perpendicular to the plane of the circle. If $a$ is the angle that the line of sight makes with the plane of the circle (which I take as positive when the objective end is farther from the face of the circle than the eyepiece end), then $90^{\circ}{-}a$ is the angle between the line of sight and the third axis, with the line of sight taken toward the objective end and the third axis taken downward from the graduated face.

\par\indent To use the instrument, the second axis need not be exactly parallel to the plane of the circle or exactly perpendicular to the first axis. The deviations will certainly be small, and repeated experience with the 12-inch \textsc{Reichenbach} circle here has taught me that they remain unchanged for years, even after the instrument has been taken apart. I call $b$ the inclination of the second axis to the plane of the circle, taken as positive when its left arm\footnote{as seen from behind the circle, which is assumed to be vertical.} is nearer to the circle. Finally I call $c$ the inclination of the second axis to a plane perpendicular to the first axis (which may be taken to be the plane of the azimuth circle), taken as positive when the left arm is higher above that plane.

\par\indent Let $M$ and $N$ be the intersections of the third axis with the second axis and with the line of sight, and let $O$ be a clearly visible object. The distance $MN$ has a definite value for each circle, to be found by measurement or otherwise. On our circle it is $\frac{1}{8}$ meter. When the line of sight is directed at the object $O$, I denote the angle $MON$ by $p$. Its exact formula is

\[ \sin p = \frac{MN}{MO}\cdot\cos a \]

\noindent for which one may always take $p = \dfrac{MN}{MO}\cdot 206265^{\prime\prime}$. It will not be difficult to determine $MO$ accurately enough to know $p$ to the nearest second. For objects at a considerable distance, $p$ becomes entirely imperceptible. That is no reason to prefer them to nearer objects in the following adjustment method if the latter offer better sighting points.

\par\indent I assume that in all the operations to be described here the circle itself is never turned about the third axis, so that the clamp on the drum is tightened firmly and its adjustment screw is left untouched. If desired, the clamping nut at the rear of the third axis may also be tightened a little more than usual.

\par\indent For brevity I call $I$ the angle between the plane through the second and third axes and the plane through the first and second axes. This angle thus determines how far the circle has turned about the second axis. The instrument is built to allow values of this angle from $0$ to $90^{\circ}$ and a little beyond both limits. I have already noted that the Reichenbach circles have no graduated scale for measuring this angle.

\par\indent The essential point of my method is that if the line of sight is aimed at an object with the instrument in any given position, the line of sight can be brought back to the object by combining a rotation about the second axis with a rotation of the alidade circle about the third. I assume that $I = i$ when the third axis is brought into one plane with the second axis and the straight line $MO$. The index of the alidade circle, on the other hand, is to read $k$ when the line of sight lies in one plane with the second and third axes, so that the line of sight and the second axis (left arm) have the same projection on the plane of the circle

\SourceLeaf{411}
\par\indent It is easy to see that if the line of sight is directed at the object when the index of the alidade circle reads $k-\varkappa$ and $I=i-\eta$, the line of sight will again be directed at the same object if $I=i+\eta$ is set and the index of the alidade circle is set to $k+\varkappa$. Of course, this second position is physically possible only if the second value of $I$ falls within the limits allowed by the construction of the instrument. It is also easy to show that the following equation holds exactly:

\[ \sin b \cos\varkappa = \cos b\, \mathrm{tang}(a+p) + \mathrm{cotang}\,\eta \sin\varkappa \]

\noindent The cosine of the angle between the second axis and the line $MO$

\[ = \sin b \sin(a+p) + \cos b \cos(a+p) \cos\varkappa \]

\noindent It follows readily that $\varkappa$ will either be very small or be very close to $180^{\circ}$. In the first case the angle in question will be very small, and in the second it will be close to $180^{\circ}$. That is, the object must lie nearly in the direction of the left arm of the second axis in the first case and nearly in the direction of the right arm in the second.

\par\indent We therefore have, to sufficient accuracy

\noindent in the first case \[ b - a - p = \frac{\varkappa}{\mathrm{tang}\,\eta} \]

\noindent in the second case \[ b + a + p = \frac{\varkappa - 180^{\circ}}{\mathrm{tang}\,\eta} \]

\par\indent If $\eta$ can be determined, two such trials give the values of $b-a-p$ and $b+a+p$, hence those of $b$ and $a+p$, or, insofar as $p$ can be regarded as known, that of $a$. At the same time each such trial obviously provides, without needing $\eta$, a determination of $k$. Since $\eta$ may be chosen freely here, it is best to make it as large as possible. Even so, it would be impossible to go much beyond $45^{\circ}$, and since the values of $I$ cannot be read on \textsc{Reichenbach} circles, one must restrict oneself to values for which the position can be obtained in some other way. I shall show below how to obtain with the greatest precision the position for which $I=0$, that is, where the first. second and third axes lie in one plane. The plane of the circle can also be made parallel to the first axis by setting both vertically in the usual way. These two positions can be marked with two lines drawn on the quadrant that carries the clamp for rotation about the second axis, along the edge of one of the supports carrying that axis, so that both positions can always be found again quickly and with sufficient precision. For brevity I shall call the first position \emph{horizontal} and the second \emph{vertical}. For the latter the exact relation is

\[ \cos I = -\,\mathrm{tang}\,b\,.\,\mathrm{tang}\,c \]

\noindent Thus $I$ will not differ appreciably from $90^{\circ}$, and since the difference is set $=2\eta$, the exact result will be

\[ \mathrm{tang}\,\eta = \BareRoot{\dfrac{1+\mathrm{tang}\,b\,.\,\mathrm{tang}\,c}{1-\mathrm{tang}\,b\,.\,\mathrm{tang}\,c}} = \BareRoot{\dfrac{\cos(b-c)}{\cos(b+c)}} \]

\noindent and so it will differ imperceptibly from $\eta$.

\SourceLeaf{412}
\par\indent It follows that if, in the first trial, with the object lying nearly in the direction of the left arm of the second axis, the index of the alidade circle read $h$ in the horizontal position of the circle and $\upsilon$ in the vertical position, while in the second trial, with the object lying nearly in the direction of the right arm of the second axis, the index of the alidade circle read $180^{\circ}+h^{\prime}$, $180^{\circ}+\upsilon^{\prime}$ respectively, we shall have:

\[ \begin{aligned} b-a-p &= \upsilon-k = k-h = \tfrac{1}{2}(\upsilon-h) \\ b+a+p &= \upsilon^{\prime}-k = k-h^{\prime} = \tfrac{1}{2}(\upsilon^{\prime}-h^{\prime}) \end{aligned} \]

\noindent and consequently

\[ \begin{aligned} a &= \tfrac{1}{4}(\upsilon^{\prime}-h^{\prime}-\upsilon+h)-p \\ b &= \tfrac{1}{4}(\upsilon^{\prime}-h^{\prime}+\upsilon-h) \end{aligned} \]

\noindent At the same time we obtain the two values of $k$

\[ \tfrac{1}{2}(\upsilon+h) \quad\text{and}\quad \tfrac{1}{2}(\upsilon^{\prime}+h^{\prime}) \]

\noindent whose close agreement will serve to confirm the correctness of the operations.

\par\indent My procedure thus runs as follows. The object I choose must present a sharply defined sighting point and be no more than a few degrees from the horizon. I set up the instrument so that one of its feet lies nearly in the same plane as the first axis and the object. Then, judging by eye, I bring the second axis into this plane as well by turning in azimuth, with its left arm facing the object at first. Next I set the circle horizontally and bring the line of sight onto the object by using the screw at the foot just mentioned and by moving the alidade. The circle is then set vertically, and the line of sight is brought back onto the object by turning in azimuth and moving the alidade. This completes the first rough setting. The circle is set horizontally again. If moving the alidade is insufficient to bring the line of sight onto the object, the foot screw is used to assist. The circle is then set vertically once more, and the line of sight is brought onto the object by moving the alidade, with the help of the azimuth screw if needed. These two operations are alternated until moving the alidade alone suffices for precise sighting in the horizontal position. The readings on the alidade circle give $h$ and $\upsilon$.

\par\indent Next, after the last vertical setting, the azimuth clamp is released and the circle is turned $180^{\circ}$ about the first axis, so that the right arm of the second axis now points nearly toward the object. The line of sight is brought precisely onto the object by moving the alidade (through nearly $180^{\circ}$) and making a fine adjustment with the azimuth screw. Here too I read the index of the alidade circle, which may read $180^{\circ}+V$. This is the beginning of the second series of operations. The circle is set horizontally, and the object is sighted by adjusting the foot screw and moving the alidade. At the new vertical setting the azimuth and the alidade are adjusted. The operations are again alternated until moving the alidade alone suffices to sight the object in both positions. The readings on the alidade circle here give $180^{\circ}+h^{\prime}$ and $180^{\circ}+\upsilon^{\prime}$. This completes the measurements.

\par\indent The reading $180^{\circ}+V$ mentioned above also serves to determine $c$. Evidently, when the circle is vertical, the line of sight will lie in the same plane as the first and third axes and will point upward when the index of the alidade circle reads $\tfrac{1}{2}(\upsilon+V)-90^{\circ}$. In other words, the projection of the line of sight on the plane of the circle will then be parallel to the first axis. The projection of the second axis (left arm) on that same plane therefore makes the angle $k+90^{\circ}-\tfrac{1}{2}(\upsilon+V)$ with the radius parallel to the first axis. Hence

\SourceLeaf{413}
\[ \sin c = \cos b\,\sin\bigl(\tfrac{1}{2}(\upsilon+V)-k\bigr) \]

\noindent for which

\[ c = \tfrac{1}{2}(\upsilon+V)-k = \tfrac{1}{2}(V-h) \]

\noindent may be taken.

\par\indent This procedure thus gives the error $a$ in seconds. To remove it when $a$ is positive, the crosshairs must be moved downward from the circle, or from the objective toward the eyepiece if a prismatic eyepiece is used. To visualize the amount of the shift, one can either estimate by eye how the shift compares with a suitable object of known diameter, or first aim the line of sight precisely at a fine target and then move the alidade circle by $a$. The crosshairs must then be shifted until the object appears on the diagonal. It goes without saying that this delicate operation must be done carefully and that any displacement of the circle itself must be avoided during it. In any event, repeating the method above provides a way to check whether the adjustment has worked.

\par\indent It remains for me to show how to set the circle in the horizontal position, where $I=0$. Insofar as $c$ and $b$ are small, the setting need not be all that exact and one could make do with judging by eye. The following procedure, however, achieves the setting with the utmost precision.

\par\indent Once $k$ has been determined with the drum fixed, first set the circle horizontally by eye, set the index of the alidade circle to $k+l$, where $l$ is an arbitrary angle, preferably $90^{\circ}$, and bring a clearly visible object onto the line of sight by turning in azimuth and adjusting a foot. Then set the index of the alidade circle to $k-l$. If the horizontal position happens to have been set exactly, a turn in azimuth alone will bring the line of sight precisely back onto the object. Otherwise the line of sight will pass above or below it. Then turn in azimuth to bring the object as close as possible to the line of sight (that is, onto the thread parallel to the third axis, or, with a prismatic eyepiece, onto the thread parallel to the telescope). Bring the object halfway to the line of sight by turning the circle about the second axis, and correct the other half with a foot screw, using the azimuth screw to help if needed, so that the object again lies exactly on the line of sight. To check the accuracy of the halving, set the index of the alidade circle to $k+l$ again and see whether a turn in azimuth alone now brings the object precisely back onto the line of sight. If it does not, again correct half the error, which will certainly now be much smaller, with the worm screw that makes the fine movement about the second axis. Continue until fully satisfied.

\par\indent If the first setting made by eye is too far off, it will be hard to make the first halving reasonably accurate, because the turn in azimuth will fail to bring the object into the field of view at all if $l$ has been taken large. To save much trial and error, it is therefore better to take $l$ small at first, say $=10^{\circ}$, and bring the circle into the desired position by the method just described. The setting can then be refined by repeating the procedure with a large value of $l$.

\par\indent If an instrument happens to have $b=c$, the plane of the circle in the horizontal position will be exactly perpendicular to the first axis. Once an object is on the line of sight, it can be brought back onto it by turning in azimuth alone after any change in the alidade setting. \SourceLeaf{414} But if $b$ and $c$ are unequal, it is easy to see that this is impossible. The plane of the circle cannot then be set exactly horizontal in the \emph{strict} sense unless the first axis is tilted a little. On our \textsc{Reichenbach} circle $c=+5^{\prime}40^{\prime\prime}$, $b=+28^{\prime\prime}$, as the means of several trials.

\par\indent I have already noted that determining $k$ is quite independent of knowing particular values of $I$. One need only bring an object onto the line of sight twice by combining a movement of the alidade with a turn about the second axis, without touching the azimuth or drum screw, and take the mean of the two positions of the index of the alidade circle. It is best to arrange for as large a turn about the second axis as possible. For this purpose I first make the rough setting described above. Then, with the circle approximately horizontal and the object exactly on the line of sight, I turn the circle about the second axis until the arc described by the object in the field of view brings it back onto the thread parallel to the plane of the circle (with a prismatic eyepiece, onto the thread that represents it, that is, the one perpendicular to the telescope). I then move the alidade to bring the object exactly onto the cross. If the object \emph{remained} exactly on the cross while turning about the second axis, that would prove that the object lay on the second axis itself, that consequently $b=a+p$, and that the index position itself was $=k$.

\par\indent I would also like to mention here the procedure I find useful for setting the plane of the circle exactly vertical. The hanging spirit level is meant for this on \textsc{Reichenbach} circles. It can yield great accuracy, but using it is rather cumbersome, because the telescope must be removed, and it requires a very stable setup and a great deal of care. I use the mercury horizon and choose an object as high as possible (it need not be far away, since it does no harm in this operation if the eyepiece tube has to be drawn well out for a clear view). I set the circle vertically by eye, bring it into the vertical plane of the object, and aim exactly at it. The telescope is then lowered until the image of the object can be seen in the mercury horizon. If the line of sight falls exactly on it, the plane of the circle is vertical. Otherwise correct one half with either a foot screw or the worm screw, and the other half with the azimuth screw. If the halving has been exact, the line of sight of the telescope, when raised again, will meet the object itself exactly. Otherwise again correct one half of the deviation with the foot screw or worm screw and the other half with the azimuth screw. If the elevation of the object is not too small and it can be sighted with sufficient precision, this method too can yield very high accuracy, far more than is necessary unless one wants to measure \emph{very} small zenith distances. As is well known, however, it is inadvisable to use the \textsc{Borda} circle for zenith distances that are \emph{too small}.

\clearpage
%
\pdfbookmark[1]{Instruments (8 August 1818)}{en-instruments1818aug}
\clearpage
\fancyhead[L]{\small INSTRUMENTS.}
\SourceLeaf{415}
\begin{center}
\Large INSTRUMENTS.
\end{center}

\begin{center}
Göttingische gelehrte Anzeigen. No. 127. pp. 1257..1267. 8 August 1818.
\end{center}

\par\indent Our \emph{new observatory}, this great and eloquent monument to our government’s love of science, has so far received no special mention in our journal, although for a year and a half the building has been sufficiently complete to house the stock of instruments from the old observatory and to allow intermittent observations in one section of the building. But by their very nature these observations could only be of the kind that could already be made at the old observatory, and it did not seem appropriate to us to report on them separately in this journal. Several have already been published in astronomical journals. The new observatory, intended to be second to none, can take its rightful rank only when it has its \emph{fixed meridian instruments}, and the time when it will be fully equipped is now near. --- We shall say nothing here about the exterior of the building, which befits the dignity of its purpose and does credit to the skillful and tasteful work of our university architect, Mr. \textsc{Müller}. A full account of the interior arrangements will also be reserved for another place. But as the new principal instruments, which alone give the building its true scientific value, arrive and are set up one by one, they will be described in more detail in this journal and introduced to those who are devoted to astronomy. --- The first of the new meridian instruments, the \emph{Repsold meridian circle}, arrived in April of this year and was set up by the maker himself. The instrument, which Mr. \textsc{Repsold} of Hamburg made some time ago originally for his own use and which had stood in his private observatory on the Hamburg ramparts, is not unfamiliar to friends of astronomy, since several extracts from Mr. \textsc{Repsold}’s journals have been printed in the \textit{Monatliche Correspondenz}. We too have reported in this journal (1811, p. 1290 [p. 327 of this volume]) on some observations made with this circle by Professor \textsc{Schumacher}. Since Mr. \textsc{Repsold}’s observatory had been demolished during the period so unfortunate for Hamburg and the owner had consequently had to leave the instrument unused, our government approved Councillor \textsc{Gauss}’s proposal to purchase it for our new observatory. In doing so, the maker undertook several improvements so important and substantial that the instrument has in a sense become entirely new. The work on these new arrangements was often interrupted by unforeseen circumstances. This explains the long delay in delivering the instrument, for whose installation at the observatory everything had been ready for a year and a half. --- The design of this instrument deserves a more detailed description all the more because it is so far unique and came entirely from the ingenious maker’s own ideas. It combines a first-rate transit telescope with a circle very similar to the new Greenwich mural circle. The telescope is $7\frac{1}{2}$ Paris feet long, with a focal length of $6\frac{3}{4}$ feet and an aperture of 46 lines. It is mounted on an axis 4 feet long, which, as with other transit telescopes, is suspended between two stone piers $6\frac{1}{2}$ feet high and 22 inches square. Three separate balancing arrangements cancel out the flexure of the telescope and of the axis and bear so much of the instrument’s weight that the bearing cups are subjected to a load of only a few Loth. The bearing cups \SourceLeaf{416} themselves are made of rock crystal, and the perfectly cylindrical pivots of equal diameter are made of bell metal. If even the slight friction should wear the pivots a little after long use, a special arrangement allows them to rest on a different part of their surface. The eyepiece tube can be moved parallel to the axis to bring any of the threads into the middle of the field of view. The threads are illuminated through the axis. The highest magnification ordinarily used is 96 times. Under favorable atmospheric conditions, stars as faint as third magnitude can easily be observed in daylight. The hanging spirit level used to set the axis horizontally is made with the greatest care and allows fractions of a second to be distinguished with certainty. A single large slab serves as a common base for both piers and is itself founded on large stone blocks 12 feet deep in the ground. The stability of this arrangement has proved entirely satisfactory since the installation. The azimuth, horizontal setting of the axis, and line of collimation have shown almost no variation, at least so far. --- The circle is fixed on the axis near one end and measures $3\frac{1}{2}$ feet in diameter at the graduation. The divisions were marked with admirable accuracy by very neat lines at intervals of 5 minutes while the circle was mounted on the axis itself, so that all eccentricity was avoided. It did, of course, have to be taken off again for shipment. Refitting it on site introduced only an almost imperceptible eccentricity, which Councillor \textsc{Gauss}’s careful examination puts at $0^{\prime\prime}8$. The readings are taken through three excellent micrometer microscopes. Their supports are fixed to the movable parts of the bearings so that their distance from the face of the circle remains perfectly constant, even if that face should deviate slightly from a plane. One microscope is at the bottom, and the other two are at the sides, $90^{\circ}$ from it. The construction of the instrument did not permit the addition of a fourth fixed microscope (formerly there was only one). Since the two side microscopes cancel out the effect of eccentricity completely, only a third of that effect remains when all three are read. It amounts to only $0^{\prime\prime}3$ and can be allowed for wherever that seems necessary. At Councillor \textsc{Gauss}’s request, the maker will also supply a fourth, \emph{movable} microscope to examine the graduation itself. The slides in the microscopes, moved by screws whose motion is extremely uniform and whose backlash has been eliminated by \textsc{Ramsden}’s familiar invention, carry a circular opening in which the bisection of the division marks can be judged so precisely that fractions of a second can be relied on. The circle has nine spokes. Between one pair there is a copper cylinder that can be set horizontally to within half a second by another excellent spirit level. This makes any changes in the position of the microscopes apparent. It also gives absolute zenith distances, since observations with the instrument reversed give the inclination of the line of sight to this cylinder. --- When the instrument arrived, the reticle in the telescope was still the one fitted when it was first made. It consisted of three vertical spider threads and two horizontal ones $21^{\prime\prime}$ apart. When Mr. \textsc{Repsold} returned to Göttingen at the end of May, he replaced this reticle with a new one, which considerably improved the accuracy of pointing. The new reticle consists of five vertical and two horizontal spider threads selected for the purpose. The latter are perfectly parallel and are $12^{\prime\prime}7$ apart. In observing, the star is usually brought midway between these two threads. This can be done with great precision, and its passages across the vertical threads can always be observed easily and distinctly. For stars on the equator the time intervals between successive vertical threads are a little over 16 seconds. --- For familiar reasons, observations of Polaris are among the daily observations at every well-equipped \SourceLeaf{417} observatory. With a new transit telescope they are doubly important, since the principal adjustments have to be based on them. Councillor \textsc{Gauss} therefore carefully observed all the upper and lower culminations of this star whenever the very favorable June weather permitted. As an example of what the instrument can do, we give the right ascensions observed so far, together with a comparison with the auxiliary table that Mr. \textsc{Bessel} gave in the astronomical yearbook for 1817 and improved in the following year’s volume. The fraction of the day is counted from the lower culmination corresponding to the stated date. The last column gives the square of the precision of each individual result according to the number of thread crossings that contribute to it. Some astronomers have quite appropriately called this square the weight of the observation. The unit is the precision of a determination inferred from two successive culminations, each observed at only one thread. The following 19 determinations were based on 41 observed culminations, with two or three immediately successive culminations combined each time into a single result.

\begin{center}
\begin{tabular}{r@{\hspace{4pt}}l|c c c|c|c}
\multicolumn{2}{c}{1818} & \multicolumn{3}{c}{\shortstack{Observed right\\ascension}} & \shortstack{Correction to\\the table} & Weight \\
\hline
June & 3.25  & $0^{\mathrm{u}}$ & $55^{\mathrm{m}}$ & $58^{\mathrm{s}}65$ & $+3^{\mathrm{s}}93$ & 2.67 \\
     & 4.25  & & & 58.19 & $+2.80$ & 5.00 \\
     & 5.25  & & & 58.56 & $+2.45$ & 5.00 \\
     & 6.25  & & & 58.91 & $+2.22$ & 4.00 \\
     & 8.50  & $0$ & $56$ & $1.14$ & $+2.97$ & 6.40 \\
     & 10.25 & & & 2.58 & $+3.20$ & 3.75 \\
     & 11.25 & & & 2.68 & $+2.59$ & 1.67 \\
     & 12.50 & & & 3.31 & $+2.36$ & 4.29 \\
     & 16.75 & & & 6.11 & $+2.13$ & 4.44 \\
     & 18.25 & & & 7.31 & $+2.26$ & 5.00 \\
     & 19.25 & & & 8.29 & $+2.51$ & 2.86 \\
     & 21.25 & & & 10.49 & $+3.26$ & 5.00 \\
     & 22.75 & & & 12.02 & $+3.60$ & 1.33 \\
     & 26.25 & & & 13.49 & $+2\ 60$ & 1.60 \\ 
     & 27.25 & & & 14.77 & $+3.14$ & 4.44 \\
     & 29.50 & & & 16.71 & $+3.42$ & 3.43 \\
July & 7.50  & & & 22.51 & $+3.31$ & 6.00 \\
     & 8.25  & & & 22.97 & $+3.22$ & 1.67 \\
     & 9.25  & & & 23.89 & $+3.40$ & 3.75 \\
\end{tabular}
\end{center}

\par\indent The mean of the corrections to the table found from these 19 observations is $+2^{\mathrm{s}}88$. If one allows oneself to regard the table’s error as constant over this period, applying Councillor \textsc{Gauss}’s theory of probability gives a probable error $=0^{\mathrm{s}}64$ for an observation whose precision is 1, and a probable error $=0^{\mathrm{s}}076$ for the final result. As a second example we add the observations of Uranus that Councillor \textsc{Gauss} made at the time of that planet’s opposition. The declinations are based on comparison with the immediately preceding lower culmination and the immediately following upper culmination of the North Star, except on 7 and 13 June, when only the lower culmination had been observed and the declination of the North Star was taken from \textsc{Bessel}’s table. The refractions were taken from \textsc{Bessel}’s table, which is based on \textsc{Bradley}’s observations. If they were taken from \textsc{Carlini}’s table, the declinations of Uranus would come out $3^{\prime\prime}$ farther south. Once enough suitable observations have been gathered, it will become clear which of the two tables is best suited to the climate here.

\SourceLeaf{418}
\begin{center}
\setlength{\tabcolsep}{3pt}

\end{center}

\Needspace{18\baselineskip}\par\indent Councillor \textsc{Gauss} entrusted the comparison of these observations with \textsc{Delambre}’s tables of Uranus to Mr. \textsc{Dirksen}, who pursues the study of astronomy here with exceptional zeal. The results of this comparison are as follows:

\begin{center}
%
\end{center}

\Needspace{15\baselineskip}\par\indent From this, Mr. \textsc{Dirksen}’s calculation gave:

\begin{center}
Time of opposition, 9 June 1818.\\
$5^{\mathrm u}\,30^{\mathrm m}\,43^{\mathrm s}$ mean time in Göttingen
\end{center}
\begin{center}
%
\end{center}

\noindent and the error in \textsc{Delambre}’s tables

\begin{center}
%
\end{center}

\par\indent We cannot close this report without also mentioning \textsc{Shelton}’s pendulum clock. It had already been in use for 47 years at the old observatory, but its excellence can only now be fully appreciated, since the observatory previously had no means of determining the time with the utmost precision. By way of evidence we give only the record of its rate over one month, and note that the same uniformity held throughout the time when the \textsc{Repsold} instrument was used to determine its rate. The date refers to solar days. To make the table easier to read, the hours shown by the clock continue past 24 in each case, up to the following noon. The last column gives the number of stars from \textsc{Maskelyne}’s fundamental catalogue on which the time determination is based.

\SourceLeaf{419}
\begin{center}
\begin{tabular}{ll|c|c|c}
 & & Clock time & \shortstack{Offset from\\sidereal time} & \shortstack{Stars\\compared} \\
\hline
June & 15 & $15^{\mathrm u}\;22^{\mathrm m}$ & $+0^{\mathrm s}41$ & 4 \\
 & 17 & $20\;\;50$ & $+0.28$ & 2 \\
 & 18 & $11\;\;37$ & $+0.29$ & 2 \\
 & 20 & $12\;\;28$ & $+0.11$ & 2 \\
 & 21 & $11\;\;37$ & $-0.06$ & 2 \\
 & 22 & $7\;\;\;30$ & $-0.59$ & 1 \\
 & 23 & $11\;\;40$ & $-0.90$ & 1 \\
 & 26 & $14\;\;54$ & $-1.78$ & 5 \\
 & 27 & $16\;\;15$ & $-1.86$ & 4 \\
 & 28 & $14\;\;41$ & $-1.99$ & 1 \\
 & 29 & $18\;\;\;\;1$ & $-2.32$ & 6 \\
 & 30 & $16\;\;\;\;9$ & $-2.43$ & 5 \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{ll|c|c|c}
 & & Clock time & \shortstack{Offset from\\sidereal time} & \shortstack{Stars\\compared} \\
\hline
July & 1 & $14^{\mathrm u}\;7^{\mathrm m}$ & $-2^{\mathrm s}92$ & 1 \\
 & 2 & $14\;\;51$ & $-3.11$ & 2 \\
 & 6 & $25\;\;17$ & $-3.87$ & 4 \\
 & 7 & $22\;\;31$ & $-3.90$ & 7 \\
 & 8 & $16\;\;36$ & $-4.03$ & 4 \\
 & 9 & $28\;\;\;7$ & $-4.21$ & 4 \\
 & 10 & $15\;\;\;3$ & $-4.28$ & 3 \\
 & 13 & $29\;\;24$ & $-4.53$ & 2 \\
 & 14 & $29\;\;14$ & $-4.62$ & 4 \\
 & 15 & $15\;\;56$ & $-4.73$ & 5 \\
 & 16 & $14\;\;41$ & $-4.93$ & 1 \\
\end{tabular}
\end{center}

\par\indent It should also be mentioned that the clock’s installation is still provisional. It rests on a separate stone foundation, supported only by its case. It has no direct attachment to the stone pier beside the case. It runs for a month on a single winding. About halfway through that time, the weight comes opposite the pendulum bob. This had sometimes been considered detrimental, and attempts had been made to avoid it by various arrangements. Yet the record for \textsc{Shelton}’s clock shows no perceptible change in rate at that time. Indeed, its rate is much more regular than that of many other clocks at the foremost observatories, including clocks attached directly to a stone pier. Should we not conclude from this that both circumstances are of much less importance than has generally been thought up to now?
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (7 September 1818)}{en-bodesep1818}
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-419-part-lower}{}\label{native-419-part-lower}
\begin{center}
\Large GAUSS TO BODE.
\end{center}

\begin{center}
\rule{6cm}{0.4pt}

\textit{Astronomisches Jahrbuch für 1821}. pp. 212..216. Berlin, 1818.
\end{center}

\begin{flushright}Göttingen, 7 September 1818.\end{flushright}

\par\indent At your request, my much esteemed friend, I enclose another ephemeris for Pallas, from August 1819 to June 1820. It was calculated by Mr. \textsc{Dirksen}, who devotes himself zealously to the mathematical sciences here. He has also repeated the calculation of this year’s opposition using the same elements that Dr. \textsc{Tittel} used, and has found a somewhat different result:

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c}
 & Mr. Dirksen & Dr. Tittel \\
\hline
Time in Göttingen . & \shortstack{Sept. 8\\$15^{\mathrm u}\;17^{\mathrm m}\;5^{\mathrm s}$} & \shortstack{Sept. 8\\$18^{\mathrm u}\;44^{\mathrm m}\;12^{\mathrm s}$} \\
True longitude . . & $345^{\circ}\;47^{\prime}\;18^{\prime\prime}$ & $345^{\circ}\;55^{\prime}\;34^{\prime\prime}$ \\
Geocentric latitude & $6\;47\;25$ & $6\;47\;11$ \\
\end{tabular}
\end{center}

\par\indent I cannot say how this error in calculation arose, but it is confined to the calculation of the opposition, since several positions in the \SourceLeaf{420} ephemeris recalculated by Mr. \textsc{Dirksen} agree perfectly with Dr. \textsc{Tittel}’s figures (whose correctness is already confirmed by the observations I give below).

\par\indent I have been observing since the end of April this year with \textsc{Repsold}’s excellent meridian circle, an instrument you have doubtless seen for yourself before. It has now received so many important improvements, however, that it can be considered an entirely new instrument. It has been given a completely new graduation, three readings in place of the former single reading, and new pivot bearings of rock crystal. The pivots themselves have been turned again and centered, and so on. I am still expecting several other new fittings for it from Mr. \textsc{Repsold}. The following determinations of the right ascension of the North Star may serve as an example of the excellence of the instrument as a transit telescope. The last column, headed Weight, express the square of the precision according to the number of contributing threads, taking as the unit the precision of a determination made from one thread crossing at upper culmination and one at lower culmination. The formula for it is
\[
\frac{2ab}{a+b}
\]
\noindent if the determination is based on two culminations and $a$ and $b$ denote the numbers of crossings observed in each, and
\[
\frac{8abc}{ab+4ac+bc}
\]
\noindent for a determination from three successive culminations, with $c$ thread crossings observed in the third. In the first case one assumes that the piers have remained in place for 12 hours. In the latter one assumes only that any changes in them have been uniform over 24 hours. The times of each determination of right ascension are counted from the lower culmination of each day.

\begin{center}

\end{center}

\par\indent If one assumes that the correction to \textsc{Bessel}’s table is constant throughout this period, its mean would be
\[
= +2^{\mathrm s}86
\]

\Needspace{20\baselineskip}\SourceLeaf{421}
\par\indent I also add my observations of Uranus, Saturn, and Pallas. The oppositions of the last two planets are still a few days away.

\begin{center}
\emph{Observations of Uranus.}

\setlength{\tabcolsep}{2.2pt}%
\end{center}

\begin{center}
\emph{Observations of Saturn.}

\setlength{\tabcolsep}{2.2pt}%
\end{center}

\begin{center}
\emph{Observations of Pallas.}

\setlength{\tabcolsep}{2.2pt}%
\end{center}

\par\indent Observations of celestial bodies as faint as Pallas are made much more difficult by the fact that the extremely fine threads (the natural spider threads have been split several times), which are otherwise of such excellent service, especially for daylight observations, can scarcely be made visible at the level of illumination those bodies can tolerate. In future I shall fit separate, thicker threads for such purposes.

\Needspace{22\baselineskip}\par\indent Mr. \textsc{Dirksen} compared the obsorvations of Uranus with \textsc{de Lambre}’s tables of Uranus and found the following differences: 

\begin{center}
\begin{tabular}{l|c|c}
 & Right asc. & Declination \\
\hline
June 3 & $-54^{\prime\prime}1$ & $+10^{\prime\prime}3$ \\
4 & $-52.1$ & $+10.6$ \\
5 & $-52.9$ & $+12.9$ \\
7 & $-55.8$ & $+12.3$ \\
8 & $-55.9$ & $+12.0$ \\
\end{tabular}
\par\medskip
\begin{tabular}{l|c|c}
 & Right asc. & Declination \\
\hline
June 9 & $-56^{\prime\prime}8$ & $+10^{\prime\prime}5$ \\
10 & $-56.4$ & $+12.9$ \\
11 & $-57.2$ & $+10.1$ \\
12 & $-52.4$ & $+9.4$ \\
13 & $-58.1$ & $+7.4$ \\
Mean & $-55.2$ & $+10.8$ \\
\end{tabular}
\end{center}

\Needspace{16\baselineskip}\par\indent From this, Mr. \textsc{Dirksen} calculated the opposition as follows:

\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{9 June 1818. $5^{\mathrm u}\,30^{\mathrm m}\,43^{\mathrm s}$} \\
\multicolumn{2}{l}{Mean time in Göttingen.} \\
True longitude . . . . . . . . . . . . . & $258^{\circ}\;10^{\prime}\;34^{\prime\prime}5$ \\
\end{tabular}\par\smallskip
\begin{tabular}{ll}
Geocentric latitude . . . . . . . . . . . & $0\;4\;12.1$ \\
Heliocentric . . . . . . . . . . . . . & $0\;3\;58.7$ \\
\end{tabular} $\left.\rule{0pt}{2.2em}\right\}$ South
\end{center}

\noindent and the error in those tables in heliocentric coordinates

\begin{center}
\begin{tabular}{ll}
Longitude . . . . . . . . . . . . . . . . & $-45^{\prime\prime}3$ \\
Latitude . . . . . . . . . . . . . . . . & $+14.6$ \\
\end{tabular}
\end{center}

\par\indent Only some of my numerous observations of fixed stars have been reduced so far, and I will report the results at a later date.
\clearpage
%
\pdfbookmark[1]{Comet (18 February 1819)}{en-cometfeb1819}
\clearpage
\fancyhead[L]{\small COMET.}
\SourceLeaf{422}
\begin{center}
\Large COMET.

\medskip
Göttingische gelehrte Anzeigen. No. 28. pp. 273..278. 18 February 1819.
\end{center}

\par\indent We are particularly glad to report on the two comets that \textsc{Pons} discovered in Marseille in November of last year, for they are among the most remarkable in several respects. One of them appears to have been seen first in Germany at the Mannheim observatory. Professor \textsc{Nicolai} made the following observations there and communicated them to Councillor \textsc{Gauss} in a letter of 8 January:

\begin{center}
\setlength{\tabcolsep}{2.2pt}

\end{center}

\Needspace{10\baselineskip}\par\indent The following parabolic elements were enclosed with the letter. Professor \textsc{Nicolai} had calculated them provisionally from the observations of 22, 25, and 29 December.

\begin{center}
%
\end{center}

\Needspace{14\baselineskip}\par\indent Professor \textsc{Harding} made the following observations at our observatory:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\Needspace{11\baselineskip}\par\indent Professor \textsc{Encke} observed this comet five times at the Seeberg observatory:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\SourceLeaf{423}
\expandafter\def\csname HistoricalNoteText423\endcsname{probably Seeberg time, though Mr. \textsc{Encke} did not state this explicitly.}
\par\indent The results that Professor \textsc{Encke} obtained from his own observations and those made at Mannheim, and reported to Councillor \textsc{Gauss} in a letter of 5 February, deserve the closest attention. Although the observations cover only three weeks, they could not be represented by a parabola without errors of several minutes, which were inadmissible for these observations. After several attempts, Mr. \textsc{Encke} took into account the admittedly very rough data from \textsc{Pons} and found an elliptical orbit with a period of 3 years and 7 months that agreed remarkably well with all the observations.

\Needspace{16\baselineskip}\par\indent The following table shows how the positions observed at Mannheim and Seeberg differ from the calculated positions:

\begin{center}
\begin{tabular}{c|c|c|l}
& Right asc. & Declination & Observer \\
\hline
Dec. 22 & $+\ 7^{\prime\prime}6$  & $-\ 4^{\prime\prime}7$  & Nicolai \\
     23 & $+\ 0.3$   & $+17.3$    & --- \\
     24 & $-\ 1.0$   & $+11.7$    & --- \\
     25 & $+11.2$    & $-\ 5.5$   & --- \\
     29 & $+14.6$    & $-\ 1.8$   & --- \\
Jan.  1 & $+15.6$    & $+14.8$    & Encke \\
      4 & $+26.5$    & $+27.2$    & --- \\
      5 & $+30.6$    & $+12.9$    & --- \\
      6 & $+36.1$    & $+23.8$    & --- \\
     12 & $+\ 7.1$   & $+\ 3.0$   & --- \\
\end{tabular}
\end{center}

\par\indent An appreciably better agreement could have been obtained by leaving out \textsc{Pons}’s data.

\Needspace{14\baselineskip}\par\indent The elliptical elements are as follows:

\begin{center}
\begin{tabular}{ll}
Time of perihelion, January 1819. . . & $27.13417$\footnotemark \\
Longitude of perihelion . . . . . & $156^{\circ}\;14^{\prime}\;8^{\prime\prime}$ \\
Longitude of the node . . . . . . . & $334\;18\;8$ \\
\multicolumn{2}{l}{(both referred to the mean equinox of 1819)} \\
\end{tabular}\par\smallskip
\begin{tabular}{ll}
Inclination of the orbit . . . . . . . & $13^{\circ}\;42^{\prime}\;30^{\prime\prime}$ \\
Logarithm of the semimajor axis . & $0.3697758$ \\
Eccentricity angle . . . . . . & $58^{\circ}\;57^{\prime}\;24^{\prime\prime}$ \\
\end{tabular}
\end{center}
\footnotetext{\csname HistoricalNoteText423\endcsname}

\par\indent We hope that earlier \emph{good} observations from France or Italy will come to light, so that the uncertainty of the orbit determination can be narrowed. It would be more important still if some further good observations could be made in southern regions after the passage through perihelion. There is no hope of that at our latitudes, where the comet will rise only a little above the southern horizon.

\Needspace{15\baselineskip}\par\indent The close agreement between these elements and those of the first comet of 1805 is most remarkable. For comparison, we give the elements as Professor \textsc{Bessel} then calculated them for a parabolic orbit. We add only that even at the time, comparison of the observations with the calculation showed almost unmistakable traces of a departure of that comet’s orbit from a parabola, which no astronomer seems to have investigated further.

\begin{center}
\begin{tabular}{l l}
\multicolumn{2}{l}{Passage through perihelion, 1818 November} \\
\multicolumn{2}{l}{18.13782 Paris time} \\
Longitude of perihelion . . . . . . . . . . . . & $147^{\circ}$ $51^{\prime}$ $28^{\prime\prime}$ \\
Longitude of the ascending comet . . . . . . . . & 344\ \ 37\ \ 19 \\
Inclination of the orbit . . . . . . . . . . . . . . & 15\ \ 36\ \ 36 \\
Logarithm of the least distance . . . . . . . & 9.57820 \\
\end{tabular}
\end{center}

\SourceLeaf{424}\noindent (With \textsc{Encke}’s elements for the comet of 1818. 1819, this logarithm comes to 9.52579). It certainly deserves careful investigation whether the present comet may have undergone perturbations since 1805 sufficient to explain the differences in the elements, and whether the two comets should accordingly be considered identical.

\par\indent Professor \textsc{Bessel} independently found the other comet discovered by \textsc{Pons} at the Königsberg observatory on 22 December.

\Needspace{17\baselineskip}\par\indent In a letter of 14 January, this astronomer reported the following observations to Councillor \textsc{Gauss}:

\begin{center}
\setlength{\tabcolsep}{2.2pt}

\end{center}

\Needspace{12\baselineskip}\par\indent The following provisional parabolic elements, which Professor \textsc{Bessel} based on the observations of 22 and 27 December and 2 January, were enclosed with the letter:

\begin{center}
%
\end{center}

\Needspace{14\baselineskip}\par\indent Guided by these elements, Councillor \textsc{Gauss} immediately found this comet as a very faint nebulous patch. The elements gave a right ascension too large by about 40 and a declination too large by $10^{\prime}$. Professor \textsc{Harding} then made the following further observations at our observatory:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\par\indent This comet, remarkable for its large geocentric motion since its first discovery, is growing ever fainter, so further observations can hardly be expected. A future investigation will show whether the observations available for this comet too are sufficient to determine the departure of its orbit from a parabola, and what the results will be.
\clearpage
%
\pdfbookmark[1]{Comet (24 May 1819)}{en-cometmay1819}
\clearpage
\fancyhead[L]{\small COMET.}
\SourceLeaf{425}
\begin{center}
\Large COMET.

\medskip
Göttingische gelehrte Anzeigen. No. 83. pp. 825..829. 24 May 1819.
\end{center}

\par\indent In issue 28 of this journal [p. 417 of this volume], we reported on the two comets of last year and already pointed out the likelihood that one of this comet was the same as the first of 1805. Professor \textsc{Encke}’s later calculations have increased this likelihood so greatly that there can hardly be any doubt about their identity. We have no hesitation in counting this addition to our knowledge of the solar system among the most remarkable discoveries of the nineteenth century, and we give the main points here from some letters that astronomer wrote to Councillor \textsc{Gauss}. Since no further usable observations of the comet of 1818 have yet become known beyond those printed in the issue cited, Professor \textsc{Encke} thought the best course for the time being was to examine the observations of the comet of 1805 afresh. The surprising result is that an ellipse with an orbital period of 3.42 years fits these observations best. For the comet of 1818, he had found an orbital period of 3.59 years from the elements cited. Both figures naturally still carried some uncertainty. Since 13.19 years have passed between the two observed times of passage through perihelion, the most likely conclusion, assuming the comets were identical, was that the comet had completed four revolutions in the interval (No one familiar with the subject can be surprised that the comet, though not among the very faintest, could only be seen through a telescope and went unnoticed on its three returns to perihelion in 1809, 1812, and 1815). With the orbital period adjusted to accord with this conclusion, Professor \textsc{Encke} calculated new elliptical elements from the observations of 1805. The new elements represented those observations most satisfactorily. It was a pleasant surprise that the individual elements of this new orbit came very much closer to those of the orbit calculated from the observations of 1818. Encouraged by this result, Mr. \textsc{Encke} decided to use Councillor \textsc{Gauss}’s method to calculate the perturbations those elements must have undergone over the whole 13 years under the influence of Jupiter. This laborious work too had its reward, for the agreement improved still further. We give the elements as calculated by Mr. \textsc{Encke} for the beginning of 1819 after allowing for Jupiter’s effects. They are based solely on the observations of 1805, with only the major axis set so that after four revolutions the time of passage through perihelion coincided with the one observed in 1819:

\begin{center}
\begin{tabular}{l l}
\multicolumn{2}{l}{Passage through perihelion, 1819 Jan. 27.27} \\
Longitude of perihelion . . . . . . . . . . . . & $156^{\circ}$ $59^{\prime}$ $30^{\prime\prime}$ \\
Longitude of the ascending node . . . . . . . . . & 334\ \ 31\ \ \ 0 \\
\multicolumn{2}{l}{\quad both reckoned from the mean equinox of 1819} \\
Inclination of the orbit . . . . . . . . . . . . . . & 13\ \ 36\ \ 35 \\
Eccentricity angle . . . . . . . . . . . . . & 58\ \ \ 2\ \ 58 \\
Logarithm of the semimajor axis . . . . . . . . & 0.3451979 \\
\end{tabular}
\end{center}

\Needspace{12\baselineskip}\par\indent Finally, Mr. \textsc{Encke} determined the orbit anew from the observations \SourceLeaf{426}of 1818..1819 alone, assuming the logarithm of the semimajor axis $= 0.345$. He found that the observations could be represented much better this way than by the orbit calculated earlier. The new elements are as follows:

\begin{center}
\begin{tabular}{l l}
Time of perihelion, 1819 January . . . . . . . . & 27.27545 Seeberg time \\
Longitude of perihelion . . . . . . . . . . . . & $157^{\circ}\,5^{\prime}\,53$: \\ 
Longitude of the node . . . . . . . . . . . . . . & $334\;\;43\;\;37$ \\
Inclination of the orbit . . . . . . . . . . . . . . & $13\;\;38\;\;42$ \\
Eccentricity angle . . . . . . . . . . . . . & $58\;\;6\;\;45.52$ \\
\end{tabular}
\end{center}

\par\indent These elements agree so closely with those derived from the observations of 1805 that the probability that the two comets are identical is equal to what is called certainty in matters outside pure mathematics.

\par\indent We might still wish to know precisely how far this splendid agreement depends on the assumed number of \emph{four} revolutions. It seems important to us that the orbits also be determined on the assumption of only three revolutions. One can foresee that the observations of 1805 and those of 1818 can both still be represented quite well by ellipses with an orbital period of 4.4 years. According to a preliminary estimate by Councillor \textsc{Gauss}, however, the agreement between the two orbits will be considerably poorer than between those given above. We hope Mr. \textsc{Encke}, who has already earned such great credit by his calculations so far, will undertake this investigation as well, and we are inclined to believe. that the result will allow us to judge the inadmissibility of assuming any number of revolutions other than four, even without calculating the perturbations in full. This investigation would become unnecessary if the comet could be observed again this year. In our northern regions there is admittedly little or no hope of that. In Italy, however, it does not seem quite impossible if instruments with very high light-gathering power are used. To help with such attempts, we therefore give an ephemeris calculated by Mr. \textsc{Encke} for the coming months. The times are $4^{\mathrm{u}}\,26^{\mathrm{m}}$ minutes Seeberg time.
\nopagebreak[4]
\begin{center}
\begin{tabular}{c|c|c|c}
1819 & Right & Southern & Log. of dist. \\
 & ascension & declination & from Earth \\
\hline
May\quad 31 & $336^{\circ}\,28^{\prime}$ & $19^{\circ}\,43^{\prime}$ & 0.2277 \\
June\quad 10 & $335\;\;27$ & $20\;\;22$ & 0.2168 \\
\phantom{June\quad} 20 & $333\;\;30$ & $21\;\;19$ & 0.2070 \\
\phantom{June\quad} 30 & $330\;\;36$ & $22\;\;28$ & 0.2004 \\
July\quad 10 & $326\;\;49$ & $23\;\;43$ & 0.1991 \\
\phantom{July\quad} 20 & $322\;\;26$ & $24\;\;54$ & 0.2049 \\
\phantom{July\quad} 30 & $317\;\;47$ & $25\;\;51$ & 0.2189 \\
Aug.\quad 9 & $313\;\;17$ & $26\;\;30$ & 0.2408 \\
\phantom{Aug.\quad} 19 & $309\;\;20$ & $26\;\;47$ & 0.2691 \\
\phantom{Aug.\quad} 29 & $306\;\;11$ & $26\;\;48$ & 0.3020 \\
Sept.\quad 8 & $303\;\;54$ & $26\;\;35$ & 0.3374 \\
\phantom{Sept.\quad} 18 & $302\;\;29$ & $26\;\;13$ & 0.3737 \\
\end{tabular}
\end{center}

\Needspace{7\baselineskip}\par\indent It should also be noted that this ephemeris was calculated from the earlier elements. The following two positions calculated from the newer elements give an idea of how far the newer elements differ:

\begin{center}
\begin{tabular}{c|c|c|c}
July\quad 30 & $320^{\circ}\,32$ & $24^{\circ}\,36^{\prime}$ & 0.2097 \\
Aug.\quad\;\;9 & $315\;\;59$ & $25\;\;21$ & 0.2294 \\
\end{tabular}
\end{center}

\SourceLeaf{427}\par\indent We close this report in the hope that this most remarkable discovery will spur friends of astronomy to redouble their zeal in searching for comets, for everything suggests that it is only the beginning of an immense harvest that will ripen little by little.
\clearpage
%
\pdfbookmark[1]{Instruments (18 October 1819)}{en-instrumentsoct1819}
\clearpage
\fancyhead[L]{\small INSTRUMENTS.}
\hypertarget{native-427-part-lower}{}
\begin{center}
\Large INSTRUMENTS.
\end{center}

\begin{center}
Göttingische gelehrte Anzeigen. No. 167. pp. 1665..1669. 18 October 1819.
\end{center}

In issue 127 of this journal last year [p. 410 of this volume], we gave a description of \textsc{Repsold}’s meridian circle and some of the first observations made with it at this observatory. We now give a brief account of \textsc{Reichenbach}’s \emph{transit telescope}, the second principal instrument, whose installation was completed recently. Since the design of transit telescopes in use at the current state of observational practice is always the same in all essential respects, we may confine ourselves here to the features peculiar to ours. The telescope has a focal length of six Paris feet and an aperture of 52 lines. In aperture it is surpassed only by the new transit telescope at Greenwich Observatory, which at a focal length of 10 feet has an aperture of 5 English inches. The axis measures 37 inches, and its steel pivots rest in bell-metal bearings. There are 4 eyepieces which, according to a preliminary determination, magnify 80, 110, 150 and 210 times. Even the highest magnification gives perfectly sharp images. Councillor \textsc{Gauss} usually works at that magnification, although it calls for somewhat more careful adjustment in altitude because the field of view is then only 9 minutes across. The reticle consists of spider threads, seven of them vertical. Stars on the equator traverse the intervening spaces in 10 seconds. Once one has acquired the skill that observing at these short intervals requires, it is extremely agreeable to be able to observe so many thread crossings in a short time. With this greater number of threads, it also matters less if a crossing at one or several threads goes unobserved, whether by design or by chance. From several hundred observations he made of stars that are not too far from the equator, Councillor \textsc{Gauss} finds the so-called probable error of the observed crossing at one thread to be $=0^{\mathrm s}095$. On the level used to bring the axis to the horizontal, a displacement of one Paris inch corresponds to an inclination of 20 seconds. To set the telescope for any specified declination, one uses a small circle fixed to the telescope itself near the eyepiece end, divided directly into quarter degrees and by the vernier into minutes. An alidade carrying a small level rotates on it, and the index on the alidade immediately gives the declination. This arrangement has the great advantage that the instrument can be directed to any altitude with equal ease even in its reversed position. A second, similar circle to be fitted on the other side, which the instrument maker will supply later, will offer the further advantage of allowing two stars that pass through the meridian plane in quick succession to be observed without loss of time. ---
The optical perfection of the telescope is admirable. A few examples we give here from the observations of Councillor \textsc{Gauss} may show what one can make out with good, though hardly exceptionally \SourceLeaf{428}sharp eyesight, in our climate when the air is favorable but by no means exceptionally so, with due attention but without painstaking effort. With \emph{full illumination of the threads}, one of Saturn’s satellites, and often two, can readily be distinguished and observed. The same holds for the companion of the Pole Star. The little star now only 5 minutes from the pole will still bear sufficient illumination to be observed well. It can already be made out and observed at twilight, when the threads still need no illumination at all. In daylight, stars down to the 3rd magnitude can generally be observed with ease if they are neither too low nor too close to the Sun. When the air is favorable and a few precautions are taken, stars of the fourth and even the fifth magnitude can still be made out quite well in daylight. For example, Councillor \textsc{Gauss} observed the fifth-magnitude stars $\gamma^{\prime}$ in Ursa Minor, $e$ in Ursa Major, $1$ in Draco according to Hevel, and $g$ in Ursa Major (Alcor) in broad daylight, the last even at noon. The difficulty of observing such faint stars in daylight really lies only in the fact that the nature of the instrument does not allow it to be set quite precisely. Where \emph{this} difficulty disappears, so that the eye need only fix on a very small part of the field of view, stars of the 5th magnitude and even fainter ones are easily made out. This is the case with double stars. For example, the companion of $\zeta$ in Ursa Major, to which the star catalogs assign only the sixth magnitude, is beautifully visible in full midday light. The still fainter companion of $\alpha$ in Hercules can likewise be made out very well at present, when it culminates at 4 in the afternoon. The many advantages of being able to observe even fainter stars well in daylight will be evident to those familiar with the subject. We mention only one, a very important one. In adjusting the instrument by means of circumpolar stars, an adjustment known to be the only one worthy of such an instrument and to be made as often as possible, one is no longer limited to the Pole Star, one of whose culminations often falls at an inconvenient hour of the night or whose observation is thwarted by unfavorable circumstances.

\par\indent The device for lifting the instrument out and reversing it also deserves special mention. The telescope is lifted out of its bearings by a rope that passes over a pulley above and leads down to a winch fixed low on the wall. The telescope is then turned around while freely suspended in the air, without the slightest jolt, and set back in its bearings. The whole operation takes only a few minutes. The pulley above the telescope the ceiling of the room is slid aside with a pull when the work is done, so that it does not get in the way when stars at the zenith are observed. This entire fine apparatus was made very practical and sturdy by our local inspector, Mr. \textsc{Rumpf}.

\par\indent We also give as examples some of the first observations made with this instrument. We note only that the declinations could not be observed on this occasion because \textsc{Repsold}’s meridian circle had been taken down during this month.

\Needspace{27\baselineskip}
\begin{center}
\emph{Observations of Saturn.}

\small
\setlength{\tabcolsep}{5pt}

\end{center}

\Needspace{22\baselineskip}
\SourceLeaf{429}
\emph{Observations of Vesta.}

\begin{center}
%
\end{center}

\Needspace{27\baselineskip}
\par\indent Since these observations have yet to be compared with tables or elements, we also give the observations of a fixed star, together with their reduction to the mean position for the beginning of the year 1820.

\begin{center}
\emph{Right ascension of 85 Pegasi.}
\end{center}

\begin{center}
%
\end{center}

\par\indent This star is notable for its large proper motion. Comparing its right ascension as derived from these observations with \textsc{Bradley}’s for 1755 gives a proper motion in 64.7 years of $+54^{\prime\prime}65$, and hence in one year of $+0^{\prime\prime}845$.
\clearpage
%
\pdfbookmark[1]{Instruments (Yearbook for 1822)}{en-instruments1822}
\clearpage
\fancyhead[L]{\small INSTRUMENTS.}
\hypertarget{native-429-part-lower}{}
\begin{center}{\Large INSTRUMENTS.}\end{center}
\begin{center}
Astronomisches Jahrbuch für 1822. pp. 235..241. Berlin 1819.
\end{center}

\par\indent I first observed the comet on 2 July in Lauenburg, on the evening when Lieutenant \textsc{Zartmann} found it there. I did not, however, reduce these observations precisely (they were made by measuring distances from stars with reflecting sextants), since I soon learned that around the same time the comet had already been discovered elsewhere and observed on the meridian. After my return, I observed it here on the meridian at its lower culmination, initially through 26 July with \textsc{Repsold}’s circle, where, however, the crossings of the fine threads began to be difficult to observe, while the zenith distances still to allow greater precision. 
In the meantime I had made \textsc{Reichenbach}’s transit telescope ready for observations. Along with its considerably greater optical power, this telescope has somewhat thicker threads. So from 27 July onward I observed the right ascensions with this instrument, while Professor \textsc{Harding} continued to set the zenith distance on \textsc{Repsold}’s circle. Since 4 August I have seen the comet through the transit telescope on several more evenings (for the last time on 21 August). But since the \SourceLeaf{430}thread crossings were guessed at more than actually observed, I prefer to omit them as unworthy of confidence. They do, however, confirm the continued good agreement of \textsc{Dircksen}’s elements.

\Needspace{18\baselineskip}
\begin{center}
\emph{Observations of the comet.}
\end{center}

\begin{center}

\end{center}

\Needspace{13\baselineskip}
\par\indent Mr. \textsc{Dircksen} has calculated the following parabolic elements from these observations and the first observations made by Professor \textsc{Struve} in Dorpat.

\begin{center}
%
\end{center}

\Needspace{17\baselineskip}
\par\indent Comparing the observations above with these elements gives the following differences:

\begin{center}
%
\end{center}

\Needspace{18\baselineskip}
\par\indent Comparing some earlier observations made elsewhere gives the following differences:

\begin{center}
%
\end{center}

\par\indent The six-foot transit telescope made by \textsc{Reichenbach} has now been in daily use since the end of July. I think you will welcome a brief account of this instrument. The objective by \textsc{Frauenhofer} has an aperture of 52 Paris lines. Its 4 eyepieces magnify (according to my still preliminary estimate) 80, 100, 140, 200 times. I usually work at the highest magnification, though careful setting is needed to avoid missing the stars, since the radius of the field of view is only $4\tfrac{1}{2}$ minute. There are 7 vertical threads, with intervals that stars on the equator traverse within $10^{\mathrm s}$. With a little practice one readily gets used to these short intervals. In the time between crossings it is quite possible to write down the observations, slide the eyepiece, \SourceLeaf{431}and finish early enough to wait with complete composure for the two beats of the clock between which the next crossing falls. One only has to be accustomed to keeping an accurate count of the beats throughout these operations, if one cannot have an assistant count them. Once this skill has been acquired, one finds it extremely agreeable to obtain a greater number of determinations in a short time. My own experience already shows that under that condition the greater number and closer spacing of the threads do not detract from the accuracy of the individual observations. From nearly 300 observed crossings of $\gamma$, $\alpha$ and $\beta$ in Aquila I find the probable error of \emph{one} crossing to be $= 0^{\mathrm{s}}090$, a little smaller still than in my observations with \textsc{Repsold}’s circle, where the 5 threads are over $16^{\mathrm{s}}$ apart in time. — The telescope is set by means of a small circle, fixed to the side of the tube near the eyepiece and divided into quarter degrees, on which an alidade with a level moves. The vernier on this alidade indicates single minutes. This arrangement is similar to the one on the new Greenwich transit telescope. Its great advantage is that one can set the instrument just as easily when it is reversed. Once the alidade has been set, one can also return the tube to the correct position more quickly if it has accidentally shifted a little. The setting, however, seems to take a little more time than with the usual arrangement, since it requires \emph{two} operations. At night one also has difficulty managing without an assistant. Mr. \textsc{von Reichenbach} will supply me with a second circle of a somewhat different design, which will remove this last inconvenience and have the further advantage that one can set the two circles in advance for two stars and thus readily observe them even if they follow very quickly one after the other. I also give you my observations of the last opposition of Jupiter, for which I observed the right ascensions with the transit telescope while Professor \textsc{Harding} set the zenith distances on \textsc{Repsold}’s circle. These observations cannot yet serve as a measure of the accuracy attainable with the transit telescope, because the clock used at the time showed some irregularities in its rate.

\begin{center}
\begin{tabular}{r|ccc|cc|cc}
1819 & \multicolumn{3}{c|}{Mean time} & \multicolumn{2}{c|}{} & \multicolumn{2}{c}{} \\
\hline
July 30 & $12^{\mathrm{u}}$ & $31^{\mathrm{m}}$ & $46^{\mathrm{s}}4$ & $315^{\circ}\,42^{\prime}$ & $47^{\prime\prime}3$ & $-17^{\circ}\,47^{\prime}$ & $50^{\prime\prime}8$ \\
Aug.\ 1 & 12 & 22 & 52.5 & $27$ & 13.2 & $52$ & 34.8 \\
3 & 12 & 13 & 58.7 & $11$ & 41.1 & $57$ & 12.1 \\
4 & 12 & 9 & 31.7 & $3$ & 53.5 & $59$ & 35.9 \\
5 & 12 & 5 & 4.5 & $314\,56$ & 3.1 & $18\,1$ & 49.3 \\
13 & 11 & 29 & 29.1 & $313\,53$ & 50.7 & $19$ & 56.1 \\
\end{tabular}
\end{center}

\par\indent Last autumn I received from Mr. \textsc{Repsold} an excellent new level which is placed directly on the telescope. Comparing observations made with the instrument in opposite positions gives the angle between the leveled line and the line of sight. Since then I have made the observation of about 50 circumpolar stars one of my main occupations and have obtained about 1200 observations. I will publish the results for the altitude of the pole and the declinations of these stars on another occasion, but several other tests must come first. For one thing I will first examine the graduations as carefully as possible with the aid of a special apparatus now fitted to the piers. For another I will make a further series of observations which I consider indispensable if the \emph{absolute} zenith distances are to be reliable. Much recent experience with stellar declinations and the obliquity of the ecliptic has shown that we are \SourceLeaf{432}still quite uncertain about the true absolute zenith distances. One instrument gives one result and another gives a different one. Since we cannot eliminate the effect of \emph{gravity} on the parts of the instrument, flexure and the like give rise to \emph{errors}, depending on the construction of the instrument. They vary with zenith distance and may be assumed to have the form $a\sin z+b\cos z$. In instruments that can be reversed and with which every star is observed in both positions, the second term $b\cos z$ is harmless. It merely produces a collimation error that varies with the zenith distance, though even in a well-made instrument such a term will still be noticeable. The first term $a\sin z$ is a different matter. It distorts all zenith distances, the small ones a little and the larger ones more. In this respect each instrument is an individual. Although the instrument maker can greatly reduce this error, I consider it impossible to remove it completely with certainty, and the only course is to determine it by observation. Comparing the declinations of southern stars that Mr. \textsc{Littrow} derived from \textsc{Bessel}’s observations with those of \textsc{Pond} shows me that the difference between the values of $a$ for \textsc{Pond}’s and \textsc{Bessel}’s circles must be set at about $=3^{\prime\prime}$ to bring the results into the best agreement, but the individual values remain undetermined. If one knew \emph{for certain} that the center of the figure of the Sun describes a great circle and that refraction is exactly the same for sunlight and starlight, one would be entitled to attribute that difference wholly or for the most part to \textsc{Pond}’s circle. Since those assumptions are unproved, however, that conclusion would be a petitio principii. I will add only that comparing my observations with \textsc{Pond}’s shows that the value of $a$ for \textsc{Repsold}’s circle differs from that for \textsc{Pond}’s by $1^{\prime\prime}5$, on the opposite side from \textsc{Bessel}’s circle, so that the latter differs from \textsc{Repsold}’s by $4^{\prime\prime}5$. This should cause no surprise. On several occasions a weight of 1 Loth placed near the objective of \textsc{Repsold}’s circle produced flexure that reduced the zenith distances at the horizon by $1^{\prime\prime}$. The counterbalances fitted to the telescope by \textsc{Repsold} and \textsc{Reichenbach} do make this flexure very small, but cannot guarantee that it has been eliminated altogether. The only way to find the value of $a$, it seems to me, is to make a sufficiently large number of observations using a mercury horizon. So far I have made observations of this kind only a few times, and on the Pole Star. They give a mean of $a=0$ almost to a hair’s breadth, but the observations would need to be much more numerous before I could be satisfied with that. Even so, I can already believe that the value of $a$ for \textsc{Repsold}’s circle could be nearly $5^{\prime\prime}$. Observations of this kind present several practical difficulties, especially with a large instrument.

\par\indent From my observations with \textsc{Repsold}’s circle I also give here the right ascensions of the Pole Star that I determined last May. The decimal fraction of the day is reckoned from the lower culmination on the date. The comparison is made with \textsc{Bessel}’s \emph{new} tables\footnote{Omitting the two small equations, however.} (the differences in the observations in last year’s yearbook were referred to \textsc{Bessel}’s older tables). For the column headed Weight, I refer you to last year’s yearbook (p. 214 [p. 415 of this volume]).

\Needspace{22\baselineskip}
\SourceLeaf{433}
\begin{center}
\begin{tabular}{r|l|l|l}
1819  &  \shortstack{Apparent\\R.A.}  &  \shortstack{Corrected diff. from\\Bessel’s tables}  &  Weight  \\
\hline
 &  $0^{\mathrm u}\,55^{\mathrm m}$  &   &   \\
May 1.\,0  &  $51^{\mathrm s}03$  &  $+0^{\mathrm s}07$  &  5.52  \\
2.75  &  51.27  &  $-$0.40  &  3.43  \\
3.25  &  52.39  &  $+$0.51  &  4.44  \\
6.00  &  52.97  &  $-$0.09  &  3.56  \\
7.25  &  54.33  &  $+$0.72  &  3.75  \\
\hline
 1819  &  \shortstack{Apparent\\R.A.}  &  \shortstack{Corrected diff. from\\Bessel’s tables}  &  Weight  \\
\hline
  &  $0^{\mathrm u}\,55^{\mathrm m}$  &   &   \\
 May 8.25  &  $54^{\mathrm s}83$  &  $+0^{\mathrm s}76$  &  3.43  \\
 9.75  &  54.95  &  $+$0.17  &  3.00  \\
 10.75  &  53.29  &  $-$1.98  &  3.40  \\
 16.50  &  57.21  &  $-$1.06  &  3.00  \\
 21.25  &  60.96  &  $+$0.03  &  2.67  \\
\end{tabular}
\end{center}

The mean correction on this basis would be only $= -0^{\mathrm s}03$.

\par\indent The meridian circle made by \textsc{Reichenbach} has also arrived recently and can soon be installed. As for the transit telescope, I would add that its optical power is extraordinarily great. I see the little star $5^{\prime}$ from the pole at twilight, when the threads still need no illumination. The instrument is reversed in the air by means of a device beautifully made by our local inspector, Mr. \textsc{Rumpf}. A rope runs over a pulley above, across to a second pulley at the side, and then down to the shaft of a winch with a ratchet, etc., around which it is wound. With it one raises the instrument only about 1 inch. It is then turned around while freely suspended and lowered back into place in the opposite position. After use the pulley is slid sideways simply by pulling a cord, so that it does not obstruct observations at the zenith. The whole operation takes about 5--6 minutes, so that if I reverse the instrument during the culmination of the Pole Star I miss only one of the 7 threads. Once I have received the second setting circle, it will be easy to carry out the operation so quickly that no thread is missed at all. With \textsc{Repsold}’s circle, reversal always takes over half an hour. With \textsc{Reichenbach}’s circle it will be done in a different way, by means of a special machine, and the instrument maker believes that 8 minutes will suffice each time.
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (21 March 1820)}{en-bodemarch1820}
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-433-part-lower}{}
\begin{center}
{\Large GAUSS TO BODE.}

\rule{0.6\linewidth}{0.4pt}

Astronomisches Jahrbuch für 1823. pp. 160..161. Berlin 1820.
\end{center}

\hfill Göttingen, 21 March 1820.

\begin{center}
\emph{Saturn.}
\end{center}

\begin{center}

\end{center}

\par\indent I have yet to reduce the observations of \textit{Ceres}. I should also mention that the observations from 17 Jan. onward (incl.) have been reduced using \textsc{Bessel}’s new table of the apparent right ascensions of \textsc{Maskelyn}’s stars.

{\rightskip=0pt plus 3em
\par\indent More another time about \textsc{Reichenbach}’s meridian circle, which has been in daily use since 21 February.\par}
\clearpage
%
\pdfbookmark[1]{Meridian Circle (5 June 1820)}{en-meridianjune1820}
\clearpage
\fancyhead[L]{\small MERIDIAN CIRCLE.}
\hypertarget{native-434-part-lower}{}
\begin{center}
{\Large MERIDIAN CIRCLE.}

\rule{0.6\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. No. 91. pp. 905..912. 5 June 1820.

\rule{0.6\linewidth}{0.4pt}
\end{center}

The new \textsc{Reichenbach} meridian circle, which our observatory received last year, has already been set up and in use for some time. Before reporting on it publicly, however, we thought we should wait until we had gained considerable experience, so that we could judge more confidently what an instrument of a design never used before could do.

The instrument serves both as a transit telescope and as an instrument for measuring altitudes. For the former purpose it has all the features of the finest ordinary transit telescopes, so those features need no detailed description. The telescope has a focal length of 5 Paris feet and an aperture of 4 Paris inches. The four eyepieces magnify 68, 86, 120 and 170 times. Councillor \textsc{Gauss} uses the highest power almost exclusively. The reticle had to be replaced here because some of its threads had gone slack. It now consists of seven vertical and two horizontal spider threads. Stars on the equator cross the intervals between the vertical threads in $\cdot 14$ seconds. The horizontal threads are only $7^{\prime\prime}6$ apart.

The axis, 33 Paris inches long, carries two concentric circles at one end. Their faces on the side away from the telescope lie almost in one plane. The outer circle is \textit{fixed} to the axis and therefore turns with the telescope. It carries the scale, which is graduated directly at intervals of 3 \SourceLeaf{435}
minutes. The inner circle (the alidade circle) could turn about the axis were it not for a stop fitted to the pier. The stop allows only a slight, fine movement for adjusting the spirit level fixed to the circle. The four indices on the alidade circle, each $45^{\circ}$ from the vertical, have verniers that subdivide each main division into 90 parts, giving intervals of 2 seconds. Smaller fractions can still be estimated. At the point where they are read, the circles are 35 Paris inches in diameter. A barely perceptible gap separates the circles without their touching. The face of the graduated circle projects ever so slightly above the face of the alidade circle, which is why the reading microscopes are deliberately set at a slight angle. This instrument shares these features with others by \textsc{Reichenbach}. Three balancing arrangements, one for the instrument as a whole, one for the alidade circle and one for the telescope, are intended to cancel the pressure of the pivots on their bearing cups and of the alidade circle on the axis, as well as the flexure of the tube. A deflection of one Paris inch corresponds to $22^{\prime\prime}$ on the hanging spirit level used to level the axis, and to $17^{\prime\prime}6$ on the main spirit level. The latter serves to keep the alidade circle in a fixed position, or to measure and allow for very small shifts. (Councillor \textsc{Gauss} usually touches the adjusting screw only when the shift exceeds $2^{\prime\prime}$, which rarely happens.)

The instrument can be reversed easily and safely with a machine designed very well for the purpose. In measuring altitudes, the reversal serves first of all to determine the collimation error and to convert the measured zenith distances into absolute ones. It may seem questionable, however, to assume that the collimation error stays exactly constant over a long period and through considerable changes in temperature. Unless the instrument is reversed very often, it will therefore be better to refer the observations to the pole than to the zenith. The remarkable optical power of the telescope makes it all the easier to determine the position of the pole on the circle from circumpolar stars. In this respect it is hardly inferior to the telescope on \textsc{Reichenbach}’s transit instrument (this journal, 1819 [p. 422 of this volume]), even though the latter has a longer focal length and a somewhat larger aperture. Any small difference that remains is offset by the fact that the meridian circle can be set beforehand with the utmost precision, so that one always has to give one’s full attention to only a very small part of the field of view. Among the stars Councillor \textsc{Gauss} observed in daylight, many are of the fourth magnitude. 1 Draconis \textsc{Hevelii} and $\omega$ Cephei \textsc{Hevelii}, also observed in daylight close to noon, are only of the fifth magnitude. The design of the reticle makes daytime observations of such tiny points, if they are visible at all, as reliable as observations of the brighter stars.

\Needspace{40\baselineskip}
To show the splendid agreement this instrument can achieve, we give the results of all determinations of the position of the pole on the instrument from the opening of the observing log to the first reversal. They are drawn from all opposite culminations of circumpolar stars observed immediately one after the other. The agreement among results from one and the same star shows the precision with which the observations can be made and shows that the collimation error stayed constant during that time. The equally close agreement among results from different stars shows the excellence of \textsc{Reichenbach}’s graduation, all the more admirable given the moderate size of the circle.

\Needspace{29\baselineskip}
\SourceLeaf{436}
\begin{center}
\begin{tabular}{l|l|c|c}
1820 & Star name & Magnitude & Position of the pole \\
\hline
Feb. 26 & $\alpha$ Cephei & 3 & $321^{\circ}\,29^{\prime}\,32^{\prime\prime}14$ \\
 & $\beta$ Cephei & 3 & $31.89$ \\
 & $\delta$ Draconis & 3 & $32.29$ \\
 & $\eta$ Cephei & 3.4 & $32.24$ \\
 & $\alpha$ Cephei & 3 & $31.16$ \\
 & $\beta$ Cephei & 3 & $31.65$ \\
27 & $\delta$ Draconis & 3 & $31.39$ \\
 & $\eta$ Cephei & 3.4 & $31.90$ \\
 & $\delta$ Draconis & 3 & $31.54$ \\
 & $\eta$ Cephei & 3.4 & $31.63$ \\
28 & $\gamma$ Cephei & 3 & $31.54$ \\
 & $\tau$ Cephei & 4 & $32.74$ \\
 & $\delta$ Cephei & 4 & $31.12$ \\
Mar. 9 & $\delta$ Draconis & 3 & $31.18$ \\
 & $\beta$ Cephei & 3 & $32.18$ \\
 & $\tau$ Cephei & 4 & $31.42$ \\
 & $\iota$ Cephei & 4 & $31.52$ \\
10 & $\beta$ Cephei & 3 & $32.05$ \\
11 & 1 Dracon. Hev. & 5 & $31.97$ \\
18 & 1 Dracon. Hev. & 5 & $32.04$ \\
 & 3 Lacertae & 4 & $32.32$ \\
 & $\alpha$ Ursae maj. & 2 & $31.62$ \\
19 & $\alpha$ Ursae min. & 2 & $32.81$ \\
\end{tabular}
\end{center}

\par\indent The mean is $321^{\circ}\,29^{\prime}\,31^{\prime\prime}84$. Not one of these 23 determinations differs from it by a full second.

\par\indent Insofar as observations with this instrument are referred to the pole instead of to the zenith, the most precise knowledge of the altitude of the pole is really of secondary importance. Where a single second or even fractions of a second matter, the greatest care is needed, and one cannot expect the collimation error to remain \textit{as constant} indefinitely as the table above shows. The most precise determination of the altitude of the pole is therefore best made by combining only observations that immediately preceded and immediately followed a reversal. Councillor \textsc{Gauss} therefore does not venture to use his observations so far for \textit{this} determination. After the first reversal the weather turned unfavorable for quite some time, and at the second, on 13 April, a chance slight disturbance of the reticle made the \textit{complete} equality of the collimation error somewhat doubtful. The results from those observations nevertheless agree very closely with one another and with a result obtained by another method, which we shall give shortly. Combining the position of the pole in the first period with that in the second ($38^{\circ}\,25^{\prime}\,53^{\prime\prime}\!54$) gives an altitude of the pole of $51^{\circ}\,31^{\prime}\,49^{\prime\prime}\!15$. Combining 13 observations of circumpolar stars immediately before the second reversal with the opposite culminations of the same stars observed immediately afterward gives $51^{\circ}\,31^{\prime}\,47^{\prime\prime}\!86$.

It is well known that a circumstance has drawn considerable attention from astronomers in recent years. Although only a couple of seconds are involved, it is of the greatest importance both for the art of observation and for a wide range of astronomical results. We mean the small differences that have appeared in determinations of stellar declinations, the obliquity of the ecliptic and the altitude of the pole when different, though otherwise excellent, instruments are used. There is no doubt that these differences come from the \emph{action of gravity} on the various parts of each instrument, even though up to \SourceLeaf{437}
now it has been possible neither to establish fully and with certainty how it acts nor to judge definitely which instrument gave the correct result and which gave the incorrect one. We still know very little about how much metals bend, and it seems to us too bold to deny, for any instrument however built, the possibility that gravity might have an appreciable effect on its parts and thereby on the observations, without sufficient independent evidence for such a claim. In the meridian circle here, the great instrument maker has indeed done all he could to eliminate the flexure of the telescope by ingenious balancing. It might still be doubted, however, whether this eliminated all flexure or made its effects completely imperceptible. The only direct way to test this seems to be to combine direct observations of a celestial body with observations of its image seen in an artificial horizon. Such observations of course have to be repeated often to clear up this delicate matter. Councillor \textsc{Gauss} has already begun to make such observations by observing the Pole Star in a reflecting surface of water. The most striking evidence of the astonishing optical power of the telescope is probably that the upper culmination, which occurs in daylight, could also be observed quite well in this way. The result of the first \textit{complete} observation of this kind was as follows:

\Needspace{22\baselineskip}
{\rightskip=0pt plus 3em \textit{Zenith distance of the Pole Star} (free from refraction, but including the culmination error)\par}

\begin{center}
1820 May 13.
\end{center}

\begin{center}
\begin{tabular}{l c l}
Lower culmination, direct & . . . . . . . . . . & $319^{\circ}\,50^{\prime}\,20^{\prime\prime}\!73$ \\
Lower culmination, reflected & . . . . . . . . . & $220\ \ 5\ \ 3.94$ \\
Upper culmination, direct & . . . . . . . . . . & $323\ \ 8\ 41.51$ \\
Upper culmination, reflected & . . . . . . . . . & $216\ 46\ 44.31$ \\
\end{tabular}
\end{center}

\begin{center}
This gives the \textit{true} zenith distance
\end{center}

\begin{center}
\begin{tabular}{l c l}
at lower culmination & . . . . . . . . . . & $40\ \ 7\ 21.60$ \\
at upper culmination & . . . . . . . . . . & $36\ 49\ \ 1.40$ \\
\end{tabular}
\end{center}

\noindent and from this, since the change in declination over 12 hours is $-0^{\prime\prime}10$, the altitude of the pole is $51^{\circ}\,31^{\prime}\,48^{\prime\prime}\!45$ at the location of the water vessel, or $51^{\circ}\,31^{\prime}\,48^{\prime\prime}\!40$ at the center of the circle.

\par\indent Since this determination falls almost midway between the two given above, it already becomes very probable that the effect of gravity on observations with this instrument must either be entirely imperceptible or be extremely small. The declination of the Pole Star from the observations above is $0^{\prime\prime}42$ smaller than that from \textsc{Bessel}’s tables (all the observations made so far by Councillor \textsc{Gauss} give this correction $=
-0^{\prime\prime}67$).

\Needspace{17\baselineskip}
To show what the instrument can do as a transit telescope as well, we give a few observations of Mars made by Councillor \textsc{Gauss} around the time of that planet’s quadrature.

\begin{center}
\begin{tabular}{l|c|c|c}
1820 & Mean time & \shortstack{R.A. of\\1st limb} & \shortstack{Decl. of\\center} \\
\hline
Mar. 29 & $7^{\mathrm u}\,10^{\mathrm m}\,16^{\mathrm s}3$ & $114^{\circ}\,37^{\prime}\,49^{\prime\prime}3$ & $24^{\circ}\,16^{\prime}\,47^{\prime\prime}3$ N. \\
30 & $7\,7\,40.7$ & $114\,57\,57.7$ & $24\,12\,7.1$ \\
31 & $7\,5\,6.8$ & $115\,18\,30.1$ & $24\,7\,18.1$ \\
Apr. 5 & $6\,52\,37.3$ & $117\,6\,19.9$ & $23\,42\,5.4$ \\
10 & $6\,40\,40.4$ & $119\,2\,17.5$ & $23\,14\,30.6$ \\
11 & $6\,38\,20\,3$ & $119\,26\,18.3$ & $23\,8\,41.0$ \\
12 & $6\,36\,1.6$ & $119\,50\,41.5$ & $23\,2\,48.0$ \\
13 & $6\,33\,43.7$ & $120\,15\,15.0$ & $22\,56\,44.8$ \\
26 & $6\,5\,16.8$ & $125\,56\,10.0$ & $21\,29\,12.8$ \\
\end{tabular}
\end{center}

\Needspace{18\baselineskip}
\SourceLeaf{438}
Mr. von \textsc{Staudt} compared these observations with Mr. von \textsc{Lindenau}’s tables for Mars. He is now studying mathematics and astronomy here with outstanding zeal and success. The comparison yielded the following

\begin{center}
Differences

\begin{tabular}{ll|r|r}
 & & Right asc. & Decl. \\
\hline
Mar. & 29 & $-0^{\prime\prime}7$ & $+5^{\prime\prime}1$ \\
 & 30 & $-0.5$ & $+3.9$ \\
 & 31 & $-2.1$ & $+6.1$ \\
Apr. & 5 & $-1.3$ & $+3.9$ \\
 & 10 & $-4.9$ & $+2.9$ \\
 & 11 & $-1.9$ & $+3.6$ \\
 & 12 & $-4.8$ & $+1.9$ \\
 & 13 & $-1.8$ & $+4.2$ \\
 & 26 & $-1.5$ & $+1.5$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (3 September 1820)}{en-bodeseptember1820}
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-438-part-lower}{}
\begin{center}
{\large GAUSS TO BODE.}

Astronomisches Jahrbuch für 1823 pp. 228..230. Berlin 1820.
\end{center}

\hfill Göttingen, 3 September 1820.

\par\indent As you requested, I am sending you the ephemeris for the course of \emph{Pallas} during its period of visibility in 1821. This time it was calculated by Mr. \textsc{von Staudt}, a young man of outstanding talent who is studying mathematics and astronomy here. The calculation was only finished today, and you wanted to receive it as soon as possible. I cannot therefore include the precise prediction of the opposition on 19 May 1821. It is still unfinished, and waiting for it would delay dispatch by one postal day.

I have given a detailed description of the \textsc{Reichenbach} meridian circle in our \textit{gelehrte Anzeigen}, so there is no need to repeat any of it here. I have probably made about 1200 observations with it since 21 February, but have so far reduced only some of them completely. This time I give you my observed solar declinations through 15 July (only some of the right ascensions observed at the same time with the transit telescope have been reduced). The position of the pole on the instrument has already been determined as precisely as possible from all the observations suited to the purpose. The observations have been corrected for refraction using \textsc{Bessel}’s table and for parallax, taking the mean horizontal parallax to be $=8^{\prime\prime}60$. No allowance has been made for flexure, however. My tests so far suggest that it is almost entirely imperceptible. If it does amount to perhaps \emph{a few tenths of a second}, only a long series of observations can determine that quantity.

\Needspace{17\baselineskip}
\SourceLeaf{439}
\begin{center}
\emph{Observed declinations of the Sun} 1820.

O upper limb \quad U lower limb
\end{center}

\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{South} \\
Feb. & 22 & $10^{\circ}$ & $12^{\prime}$ & $36^{\prime\prime}5$ & O \\
 & 27 & $8$ & $54$ & $23.0$ & U \\
 & 28 & $7$ & $59$ & $29.9$ & O \\
 & 29 & $8$ & $9$ & $11.3$ & U \\
Mar. & 5 & $6$ & $14$ & $26.5$ & U \\
 & 11 & $3$ & $53$ & $5.3$ & U \\
 & 14 & $2$ & $11$ & $0.0$ & O \\
 & 19 & $0$ & $44$ & $37.2$ & U \\
\multicolumn{6}{c}{North} \\
Apr. & 3 & $5$ & $38$ & $52.1$ & O \\
 & 4 & $6$ & $1$ & $48.2$ & O \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}
\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{North} \\
Apr. & 12 & $9^{\circ}$ & $0^{\prime}$ & $52^{\prime\prime}2$ & O \\
 & 13 & $8$ & $50$ & $43.1$ & U \\
 & 16 & $9$ & $55$ & $14.7$ & U \\
 & 18 & $11$ & $9$ & $15.3$ & O \\
 & 21 & $12$ & $11$ & $13.2$ & O \\
 & 22 & $11$ & $59$ & $26.2$ & U \\
 & 23 & $12$ & $19$ & $29.7$ & O \\
 & 24 & $13$ & $11$ & $9.9$ & O \\
 & 26 & $13$ & $50$ & $10.3$ & O \\
 & 27 & $13$ & $37$ & $30.7$ & U \\
May & 6 & $16$ & $19$ & $13.5$ & U \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}
\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{North} \\
May & 11 & $18^{\circ}$ & $11^{\prime}$ & $25^{\prime\prime}9$ & O \\
 & 19 & $20$ & $4$ & $23.5$ & O \\
 & 27 & $21$ & $4$ & $11.3$ & U \\
 & 31 & $21$ & $41$ & $11.8$ & U \\
June & 6 & $22$ & $25$ & $19.1$ & U \\
 & 20 & $23$ & $43$ & $27.5$ & O \\
 & 25 & $23$ & $50$ & $30.6$ & O \\
 & 27 & $23$ & $4$ & $58.1$ & U \\
July & 11 & $22$ & $23$ & $0.0$ & O \\
 & 12 & $22$ & $14$ & $51.1$ & O \\
 & 15 & $21$ & $16$ & $29.3$ & U \\
\end{tabular}
\end{center}

I also give you the results of my observations of 20 zenith stars, that is, their mean zenith distances reduced to the beginning of 1820. The reduction uses the same elements on which \textsc{Bessel}’s tables for the Pole Star are based. These are the same stars that Professor \textsc{Schumacher} observed with \textsc{Ramsden}’s zenith sector in Lauenburg in 1819 and in Skagen this year. From these observations the curvature of the different sections of the meridian arc from Skagen to Göttingen will be derived. I cannot give the curvatures yet, because I do not yet know the \emph{final results} of \textsc{Schumacher}’s observations. I add only that I observed each star \emph{at least} three times in one position of the circle and three times in the other. The reduction to the beginning of 1820 takes no account of the stars’ proper motion. This motion can, however, be derived with the greatest accuracy by comparing my determinations with \textsc{Brandley}’s, taking the altitude of the pole at our observatory to be $=51^{\circ}\,31^{\prime}\,48^{\prime\prime}7$. The mean date of my observations falls in the first days of August.

\Needspace{27\baselineskip}
\begin{center}
\begin{tabular}{l|l|l}
Stars. & Mean Z. D. 1820. & Coll. error. \\
\hline
$\eta$ Cephei & $9^{\circ}\,36^{\prime}\,44^{\prime\prime}28$ N. & $2^{\prime}\,15^{\prime\prime}50$ \\
\emph{Piazzi XX.} 222. & $8\;\;17\;\;7.34$ & $16.65$ \\
$\iota$ Draconis & $8\;\;4\;\;11.09$ & $16.78$ \\
47 Draconis & $7\;\;38\;\;26.35$ & $17.19$ \\
Cephei 2 Hev. & $6\;\;50\;\;16.06$ & $16.96$ \\
48 Draconis & $6\;\;2\;\;55.95$ & $17.36$ \\
53 Draconis & $5\;\;1\;\;32.34$ & $17.06$ \\
33 Cygni & $4\;\;29\;\;25.71$ & $18.35$ \\
49 Draconis & $3\;\;52\;\;25.79$ & $17.18$ \\
46 Draconis & $3\;\;49\;\;49.51$ & $16.62$ \\
\emph{Piazzi XX.} 391. & $2\;\;17\;\;59.29$ & $17.64$ \\
51 Draconis & $1\;\;35\;\;38.56$ & $16.96$ \\
$\kappa$ Cygni & $1\;\;30\;\;37.18$ & $17.20$ \\
\emph{Piazzi XXI.} 32. & $1\;\;18\;\;6.93$ & $16.27$ \\
20 Cygni & $1\;\;0\;\;18.21$ & $17.54$ \\
$\iota$ Cygni & $0\;\;10\;\;46.28$ S. & $17.06$ \\
$c^{\prime}$ Cygni Praec. & $1\;\;25\;\;6.27$ & $18.03$ \\
$c^{\prime}$ Cygni Sequ. & $1\;\;25\;\;33.33$ & $16.37$ \\
$\theta$ Cygni & $1\;\;43\;\;15.97$ & $17.79$ \\
$\omega^{\prime}$ Cygni & $2\;\;44\;\;22.59$ & $17.71$ \\
\multicolumn{2}{r|}{Mean collimation error . .} & $2^{\prime}\,17^{\prime\prime}22$ \\
\end{tabular}
\end{center}

As you can see, the determinations of the collimation error differ from the mean by more than $1^{\prime\prime}$ for only two stars.
\clearpage
%
\pdfbookmark[1]{Instruments (20 November 1820)}{en-instrumentsnov1820}
\clearpage
\fancyhead[L]{\small INSTRUMENTS.}
\SourceLeaf{440}
\begin{center}
{\large INSTRUMENTS.}
\end{center}

\begin{center}
\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. No. 187. pp. 1865..1866. 20 November 1820.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

His Royal Highness the Duke of \textsc{Clarence} has shown his gracious regard for the university by presenting its library with a valuable collection of nautical charts in 182 sheets. The charts are issued by the Hydrographical Office in London and bear its stamp. They are intended solely for the Royal Navy and are unavailable through booksellers. The collection covers the waters of Europe as well as most of the coasts of Africa, America, and the East and West Indies, many of which the Duke, himself a seaman, knows firsthand. This will suffice to indicate both their value and our gratitude, since a list of the individual charts would be out of place in these pages.

The university has also received a token of the gracious regard of His Royal Highness the Duke of \textsc{Sussex}, who has made two gifts to the observatory. They are a clock for measuring fractions of a second, made by \textsc{Hardy} in London, of a distinctive design and exceptionally fine workmanship, and an apparatus that might be called an inverted pendulum, which demonstrates the practical use of an ingenious idea. An ordinary pendulum is fixed at the top and \emph{hangs} from the spring. This one is fixed at the bottom and \emph{stands} on the comparatively strong spring. The pendulum rod is a cylinder 5 inches long with a small spherical weight screwed onto the top. The rod ends at the top in a fine point that moves along a one-inch graduated arc divided into 20 parts. Each division thus actually amounts to a little over 34 minutes. Tests at the observatory showed, however, that a tilt of only 57 seconds produces a deflection of one division, or that this pendulum is as sensitive as an ordinary one 15 feet long. Since the little sphere can be screwed up or down, it is easy, if desired, to adjust it so that a deflection of one division corresponds to exactly one minute. This shows that, with the necessary adjusting screws and due care in its use, the apparatus can in some cases usefully take the place of a spirit level or a plumb line.

\clearpage
%
\pdfbookmark[1]{Comet (10 February 1821)}{en-cometfeb1821}
\clearpage
\fancyhead[L]{\small COMET.}
\hypertarget{native-440-part-lower}{}
\begin{center}
{\large COMET.}
\end{center}

\begin{center}
\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. No. 23. p. 217. 10 February 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Mr. \textsc{Nicolet} discovered the comet in Paris on 21 January this year. Councillor \textsc{Gauss} found and observed it at our observatory on 30 January. At $7^{\mathrm{u}}\,34^{\mathrm{m}}\,32^{\mathrm{s}}$ mean time, its coordinates were as follows.

\begin{center}
\begin{tabular}{ll}
Right ascension . . . . . . . . & $359^{\circ}\;27^{\prime}\;7^{\prime\prime}$ \\
Northern declination . . . . . . & $16\quad4\quad36$ \\
\end{tabular}
\end{center}

This comet is invisible to the naked eye, but is readily visible even in a comet seeker, in which the tail also appears a few degrees long. There is no trace of a distinct nucleus.
\clearpage
%
\pdfbookmark[1]{[Bright Spot on the Moon] (22 March 1821)}{en-moonmarch1821}
\clearpage
\fancyhead[L]{\small BRIGHT SPOT ON THE MOON.}
\SourceLeaf{441}
\begin{center}
{\large [BRIGHT SPOT ON THE MOON.]}
\end{center}

\begin{center}
\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. No. 46. pp. 449..452. 22 March 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

We are all the more pleased to give here an extract from a letter that Dr. \textsc{Olbers} wrote to Councillor \textsc{Gauss} on 27 February about a phenomenon he observed on the dark part of the Moon’s surface on 5 February this year. The highly ingenious conjectures that this gifted astronomer adds about a phenomenon in itself as rare as it is remarkable deserve the closest attention and lead to an entirely new and fruitful way of looking at it.

On 5 February (writes Dr. \textsc{Olbers}) I saw the phenomenon on the Moon that has been called a lunar volcano. I wrote about it in my diary at once, in these very words. `On the fifth the sky was very clear, but there was already moonlight. On the dark part of the Moon I have never seen the phenomenon that has been taken for a burning volcano on the Moon as distinctly and strikingly as I did this evening. As usual, it appeared to be in Aristarchus. It was small, but quite \emph{strikingly} brighter than the rest of the Moon that was not lit by the Sun. It looked very much like a star and had exactly the appearance of a fixed star of the third magnitude northeast of the Moon.'

As it was cloudy on 6 February, Dr. \textsc{Olbers} did not look for the phenomenon any further. Soon afterward, however, English newspapers reported that Captain \textsc{Kater} had given the Royal Society in London an account on 7 February of a volcano he had seen on the Moon. Further observations had indeed convinced him that it was a volcano in eruption.

It seems, then (Dr. \textsc{Olbers} continues), that Mr. \textsc{Kater} saw the same phenomenon that caught my attention on 5 February, and went on observing it. I do not know what convinced him that it really was a burning volcano. But from all we know about the nature of the Moon and its very doubtful atmosphere, a burning volcano seems almost impossible. `I believe instead that the Earth actually appeared reflected in the flat, noticeably smooth, almost polished face of a large rock cliff belonging to Aristarchus.' The image of part of the Earth reflected in this way must have been far brighter than everything else lit only by the Earth. Everything else scatters earthshine in all directions, whereas the image is formed by light reflected in just \emph{one} direction. Even if that imperfect reflection sent back only one tenth of the earthshine (our actual mirrors reflect about half the light that falls on them) and the cliff face was only $2^{\prime\prime}$ in diameter, it could still appear as bright as a star of the sixth magnitude. --- On this view it is possible to explain, \emph{first}, why we always see the volcano-like phenomena only at certain places on the Moon. \emph{Second}, it is possible to explain why they come into view only rarely instead of in every lunation. The libration must be the same to within about $2^{\circ}$. --- There can hardly be any doubt that lunar cliffs might have faces that reflect light more or less like a mirror. On Earth there may be large glacier surfaces that can also reflect light like imperfect mirrors. I mention this only as an analogy, for glaciers on the Moon are just as
\SourceLeaf{442}%
unlikely as burning volcanoes. But it seems quite conceivable that some of the mountains, probably formed on the Moon too according to laws of crystallization, could have flat, smooth, almost polished faces. There may be many of these on the Moon, but they may rarely be positioned just right to reflect the image of the Earth back to us at a given libration. The Sun, too, sometimes seems to be reflected in similar cliff faces on the Moon. As recently as about 8 weeks ago I saw two sunlit mountain peaks in Mare Imbrium beyond the terminator. They were so unusually bright, scintillating and Sirius-like that I could not suppose the sunlight was merely being reflected according to the ordinary laws of scattering. I cannot say for certain whether one of these mountains was perhaps Lahire (after \textsc{Schröter}), also in Mare Imbrium, where \textsc{Schröter} observed very similar phenomena.

In a later letter Dr. \textsc{Olbers} adds that this hypothesis about the cause of the phenomenon will be easy to test. If it gives the true explanation, the same phenomenon must always recur at the same libration. Cliff faces that can reflect an image of the Earth or the Sun more or less imperfectly are all the more conceivable on the Moon, he says, because the outer surfaces of the mountains and cliffs there probably do not weather through atmospheric action as they do on Earth. The reflecting cliff face need not be entirely flat, provided only that the reflecting parts lie in parallel planes, as could easily happen in mountains formed according to laws of crystallization. Here Dr. \textsc{Olbers} points to our basalt mountains. Their individual large crystals could very well still act together to reflect an imperfect image of the Sun to a distant eye, if their surfaces had not long ago lost their probably original polish and smoothness through air, vapors, rain, and so on.

On 6 March, when the night side of the Moon could be seen exceptionally well, Dr. \textsc{Olbers} could distinguish all the spots very clearly with his \textsc{Dollond} telescope, for example Grimaldi, Copernicus, Kepler, Maeilius, Menelaus, and so on. Aristarchus again stood out from all the others, apparently even \emph{more than usual}. This time, however, Dr. \textsc{Olbers} found it less \emph{bright} and less \emph{like a fixed star} than on 5 February.
\clearpage
%
\pdfbookmark[1]{Comet (17 May 1821)}{en-cometmay1821}
\clearpage
\fancyhead[L]{\small COMET.}
\hypertarget{native-442-part-lower}{}
\begin{center}
{\large COMET.}

\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. No. 78. pp. 769..771. 17 May 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Until now we have put off reporting all the observations of this year’s comet made at our observatory. We hoped that much later observations from elsewhere might further refine the results based on ours. Since that hope has gone unfulfilled, we now give all the observations made here.

\Needspace{14\baselineskip}
\SourceLeaf{443}
\begin{center}

\end{center}

\Needspace{14\baselineskip}
We have often shared examples of Mr. von \textsc{Staudt}’s outstanding skill in astronomical calculation. He bases the following \emph{parabolic elements} on these observations.

\begin{center}
\small
%
\end{center}

\Needspace{17\baselineskip}
These elements represent all the observations that have come to our attention so well that no further improvement can be made, much less any determination of the ellipticity, unless good observations from much later dates at other places become known. For lack of space we can give only a comparison of the elements with the observations made here.

\begin{center}
%
\end{center}

\Needspace{11\baselineskip}
This comet stands out from others for its close approach to the Sun and must therefore have reached a very great brightness around the time of perihelion. On the assumption that the comet’s light is borrowed sunlight, Mr. \textsc{von Staudt}’s calculation gave the following brightness values.

\begin{center}
%
\end{center}

The figures from 18 March onward apply to the time of culmination at Göttingen. In the first days of March the comet was very readily visible to the naked eye and was almost as bright as a star of the third magnitude. There was therefore every reason to hope that, at its greatest brightness, it could be observed in daylight on the meridian with instruments of great light-gathering power, despite its position near the Sun. At our observatory, however, the overcast sky prevented any attempt from 19 to 23 March. On the 18th and 24th, by contrast, when the sky was clear around the time of the comet’s
\SourceLeaf{444}%
culmination, no trace of the comet could be seen, although its position had been calculated accurately in advance. According to reports that Councillor \textsc{Gauss} has received from several other observatories, unfavorable weather likewise frustrated searches there around the time of the comet’s greatest brightness.
\clearpage
%
\pdfbookmark[1]{Gauss to Bode (26 December 1821)}{en-bodedecember1821}
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-444-part-lower}{}
\begin{center}
{\large GAUSS TO BODE.}

\noindent\rule{\linewidth}{0.4pt}

Astronomisches Jahrbuch for 1825. pp. 103..105. Berlin 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, 26 December 1821.
\end{flushright}

You will excuse my long silence when I tell you that I was away from here for most of the year and even made a trip to Altona in late autumn to take delivery of \textsc{Ramsden}’s zenith sector. I returned from there only a short while ago.

In my triangulation, for which I have so far measured the angles at five vertices, I have tried to make the triangles as large as possible. You will have read in no. 126 of our Göttingische gelehrte Anzeigen [vol.\,IV of the Works.] about the new instrument I have been using for this purpose, the \emph{heliotrope}, and the first large-scale trials made with it. Since then I have used it continually, as a target for measuring angles and with no less success for telegraphic signaling. The sunlight reflected from a mirror 2 inches wide and $1\tfrac{1}{4}$ inches high was seen with the \emph{naked eye} at distances of 5, 6, $7\tfrac{1}{2}$, and even once at $9\tfrac{1}{3}$ geographical miles. Its powerful effect usually astonishes those who see it for the first time and have not been prepared for it by theoretical calculation. With even moderately favorable atmospheric conditions, the only limits now on the lengths of the sides of the triangles are those set by the curvature of the Earth. This is especially true if the mirrors are made somewhat larger, as I have done with two new heliotropes of quite different designs.

The activities I have mentioned have so far kept me from attending to the calculation of an ephemeris for the next appearance of Pallas and from putting the earlier observations I made here in order for your yearbook. For now I can enclose only my observations of this year’s comet.

\Needspace{15\baselineskip}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|rrr|rrr|rrr}
1821 & \multicolumn{3}{c|}{\begin{tabular}{c}Mean time\\ at Göttingen\end{tabular}} & \multicolumn{3}{c|}{Right ascension} & \multicolumn{3}{c}{Northern declination} \\
\hline
Jan. 30 & 7\textsuperscript{u} & 34\textsuperscript{m} & 42\textsuperscript{s} & $359^{\circ}$ & $27^{\prime}$ & $7^{\prime\prime}$ & $16^{\circ}$ & $4^{\prime}$ & $36^{\prime\prime}$ \\
Feb. 3 & 7 & 3 & 56 & 359 & 3 & 54 & 15 & 46 & 3 \\
 7 & 6 & 42 & 38 & 358 & 45 & 5 & 15 & 29 & 49 \\
 9 & 6 & 42 & 30 & 358 & 36 & 24 & 15 & 21 & 22 \\
 10 & 6 & 52 & 27 & 358 & 32 & 19 & 16 & 17 & 50 \\
 11 & 7 & 12 & 0 & 358 & 28 & 27 & 15 & 14 & 26 \\
Mar. 1 & 7 & 18 & 7 & 357 & 13 & 34 & 14 & 8 & 37 \\
 5 & 7 & 5 & 28 & 356 & 54 & 11 & 13 & 43 & 5 \\
\end{tabular}
\end{center}

\Needspace{18\baselineskip}
\SourceLeaf{445}
The parabolic elements that Mr. von \textsc{Staudt} calculated from these observations are as follows.

\begin{center}
\small

\end{center}

Mr. von \textsc{Staudt} has compared these elements with my observations and also with all the others that had become known at the time. I enclose the results of this comparison for your yearbook in his own hand, since there is too little time for me to copy them out.

\Needspace{34\baselineskip}
\begin{center}
%
\end{center}
\clearpage
%
\pdfbookmark[1]{Moon observations (February 1822)}{en-moonfebruary1822}
\clearpage
\fancyhead[L]{\small MOON OBSERVATIONS.}
\SourceLeaf{446}
\begin{center}
{\large MOON OBSERVATIONS.}

\noindent\rule{\linewidth}{0.4pt}

Astronomische Nachrichten. Vol. I. No. 7. p. 105. February 1822.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

I list here the stars that Professor \textsc{Encke} sent me for comparison with the Moon during the coming lunations. For the preceding ones, I have received from Councillor and Knight \textsc{Gauss} the following observations from Göttingen.

\begin{center}
\begin{tabular}{l|l|l|l}
1822 January 2 & Piazzi I. 243 & $-12^{\mathrm{m}}\;35^{\mathrm{s}}13$ & 7 wires \\
 & 73 Mayer & $-8\quad32.26$ & 6 \\
 & Piazzi II. 12 & $-3\quad30.69$ & 7 \\
 & Moon & & 7 \\
January 3 & $\varepsilon$ Arietis & $-18\quad4.28$ & 7 \\
 & 52 Arietis & $-12\quad5.90$ & 4 \\
 & $\zeta$ Arietis & $-2\quad26.01$ & 7 \\
 & Moon & & 5 \\
\end{tabular}
\end{center}

\begin{flushright}
\textsc{Schumacher}.
\end{flushright}

\clearpage
%
\pdfbookmark[1]{Moon observations (April 1822)}{en-moonapril1822}
\clearpage
\hypertarget{native-446-part-lower}{}
\begin{center}
{\large MOON OBSERVATIONS.}

\noindent\rule{\linewidth}{0.4pt}

Astronomische Nachrichten. Vol. I. No. 12. p. 189. April 1822.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

I have received from Councillor and Knight \textsc{Gauss} the following differences in right ascension between the Moon and the specified stars, observed at the Göttingen observatory.

\begin{center}
\begin{tabular}{l|l|l|l}
1822 March 1 & Moon 1 R & & 7 wires \\
 & PV, 287 & $+9^{\mathrm{m}}\;54^{\mathrm{s}}73$ & 7 \\
 & V, 303 & $+12\quad55.11$ & 7 \\
 & V, 319 & $+15\quad23.77$ & 7 \\
March 3 & 309 Mayer & $-13\quad3.60$ & 7 \\
 & Moon & & 7 \\
 & $\mu$ Cancri & $+9\quad55.94$ & 6 \\
March 4 & 351 Mayer & $-15\quad25.29$ & 7 \\
 & 44 Cancri & $-9\quad58.83$ & 7 \\
 & $\delta$ Cancri & $-8\quad25.67$ & 7 \\
 & 371 Mayer & $-2\quad24\;57$ & 7 \\
 & Moon & & 7 \\
\end{tabular}
\end{center}

The following should be added to the observations that Captain von \textsc{Caroc} made in Copenhagen at the arc survey’s observatory on Holkens Bastion.

\begin{center}
\begin{tabular}{l|l|l|l}
March 9 & Moon 2 R & & 3 wires \\
 & 56 Virginis & $+20^{\mathrm{m}}\;17^{\mathrm{s}}91$ & 5 \\
 & XIII, 56 & $+25\quad59.83$ & 5 \\
\end{tabular}
\end{center}

\begin{flushright}
\textsc{Schumacher}.
\end{flushright}
\clearpage
%
\pdfbookmark[1]{Comet (15 February 1823)}{en-cometfeb1823}
\clearpage
\fancyhead[L]{\small COMET.}
\SourceLeaf{447}
\begin{center}
{\large COMET.}

\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. No. 26. pp. 249..251. 15 February 1823.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

A letter from Mr. \textsc{Rümker} at Paramatta in New South Wales to Councillor \textsc{Gauss}, dated August 1822, contains the observations of \textsc{Encke}’s comet that Mr. \textsc{Rümker} made in June last year, along with many other astronomical observations made there that are being held for publication elsewhere. As is well known, there was very little hope that the comet could be observed in Europe on its return to the Sun in 1822, and in fact all the efforts of European astronomers to see it proved entirely fruitless. On the other hand, the expectation was that it would not escape observers in the southern hemisphere. But as word had already come that the English astronomers’ searches at the Cape of Good Hope had \emph{not succeeded}, news from New Holland was awaited all the more eagerly. We are therefore all the more pleased to report in our journal the confirmation obtained by our able compatriot. It was in no. 83 of 1819 [p.~420 of this volume.] that we first reported Mr. \textsc{Encke}’s most remarkable discovery. The following are \emph{all} the observations made by Mr. \textsc{Rümker}. After 23 June the moonlight interfered, and after the full Moon the comet was too faint for any further observations.

\Needspace{23\baselineskip}
\begin{center}
Observations of \textsc{Encke}’s comet at \emph{Paramatta}.
\end{center}

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|ccc|ccc|ccc}
\multicolumn{1}{c|}{1822} & \multicolumn{3}{c|}{Sidereal time} & \multicolumn{3}{c|}{Mean R.A.} & \multicolumn{3}{c}{Mean declination} \\
\hline
June 2 & $10^{\mathrm{u}}$ & $39^{\mathrm{m}}$ & $25^{\mathrm{s}}$ & $92^{\circ}$ & $43^{\prime}$ & $51^{\prime\prime}3$ & $17^{\circ}$ & $39^{\prime}$ & $46^{\prime\prime}3$ N. \\
3 & 11 & --- & --- & 93 & 46 & 20.7 & 16 & 53 & 7.5 \\
4 & 11 & 3 & 0 & 94 & 46 & 0.0 & 16 & 4 & 36.7 \\
6 & 11 & 7 & 38 & 96 & 42 & 11.6 & 14 & 22 & 42.0 \\
7 & 11 & 3 & 10 & 97 & 38 & 15 & 13 & 26 & 5 \\
8 & 11 & 17 & 25 & 98 & 33 & 47.7 & 12 & 31 & 18.6 \\
10 & 11 & 20 & 0 & 100 & 24 & 43.8 & 10 & 29 & 49.5 \\
11 & 11 & 24 & 39 & 101 & 19 & 44.5 & 9 & 26 & 4.6 \\
12 & 11 & 40 & 0 & 102 & 17 & 52 & 8 & 18 & 30 \\
13 & 11 & 42 & 4 & 103 & 15 & 2 & 7 & 6 & 30 \\
14 & 11 & 55 & 0 & 104 & 15 & 40 & 5 & 52 & 27 \\
15 & 11 & 40 & 48 & 105 & 17 & 0.5 & 4 & 33 & 40 \\
19 & 12 & 13 & 38 & 109 & 54 & 36.4 & 1 & 29 & 43.7 S. \\
20 & 12 & 16 & 53 & 111 & 14 & 26.9 & 3 & 14 & 29.1 \\
22 & 13 & 18 & 46 & 114 & 12 & 20.5 & 7 & 8 & --- \\
23 & 12 & 53 & 55 & 115 & 47 & 41.7 & 9 & 9 & 48.4 \\
\end{tabular}
\end{center}

The report does not say whether \emph{mean}, as applied to right ascension and declination, refers to an average of several observations or to the removal of nutation. Stars from \textsc{Piazzi}’s catalogue and from the \emph{Histoire Céleste} were used for comparison. Mr. \textsc{Rümker} promises to provide further details at the first opportunity.

From the two solstices of December 1821 and June 1822, Mr. \textsc{Rümker} finds the altitude of the pole at the Paramatta observatory to be

\[
33^{\circ}\,48^{\prime}\,41^{\prime\prime}97
\]

\Needspace{16\baselineskip}
From an occultation of $\alpha$ Scorpii on 10 April 1822, when

\SourceLeaf{448}
\begin{center}
\small
\begin{tabular}{l l}
ingress \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $18^{\mathrm{u}}\;35^{\mathrm{m}}\;47^{\mathrm{s}}4$ Mean time \\
egress \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $19\quad14\quad27.9$
\end{tabular}
\end{center}

\noindent were observed, Mr. \textsc{Rümker}, using the Moon’s positions from the Nautical Almanac, finds the longitude from Paris to be
\begin{center}
\begin{tabular}{l l}
10 St. $3^{\mathrm{m}}\;56^{\mathrm{s}}3$ & from the ingress \\
$10\quad4\quad7.3$ & from the egress.
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Moon Stars (February 1823)}{en-nicolai1823}
\clearpage
\fancyhead[L]{\small MOON STARS.}
\hypertarget{native-448-mondsterne}{}
\begin{center}
{\large MOON STARS.}
\end{center}

\begin{center}
Astronomische Nachrichten. Vol. II. No. 26. Pages 17..20. February 1823.
\end{center}

\begin{center}
Calculating the difference in longitude between two places from corresponding culminations of the Moon.\\
By Professor \textsc{Nicolai}, Director of the Observatory in Mannheim [to \textsc{Schumacher.}].
\end{center}

In these lines I shall try today to answer your kind request that I tell you how I calculate the difference in longitude from corresponding culminations of the Moon.

As is well known, this method rests on observing at two places the true difference in right ascension between one limb of the Moon and some fixed stars agreed on beforehand. Let the difference between the true right ascensions of the Moon's limb and a fixed star (taken as positive when the Moon's right ascension exceeds the star's) be $=t$ at the western observing site and $=\tau$ at the eastern one. Then $t-\tau$ will be the true difference in right ascension of the Moon's limb over the time elapsed between the two observations. If several fixed stars have been compared at both places, one takes the arithmetic mean of the various values of $t-\tau$, provided the observations at the two sites are equally precise. We shall see below how to proceed when this condition fails with respect to the number of wires observed. --- What we evidently need, however, is the true difference in right ascension of the \emph{centre} of the Moon. It will differ somewhat from the one just obtained, because the Moon's semidiameter in R.A. changes between observations, partly through a change in the true semidiameter itself and partly through a change in the Moon's declination. For the time of the Moon's culmination at the western observing site, let $r$ be its \emph{true} semidiameter (as seen from the centre of the Earth) and $d$ its true declination, and for the time of culmination at the eastern site, denote the same quantities by $\rho$ and $\delta$. Then

\[
t-\tau \mp \tfrac{1}{15}\left(\frac{r}{\cos d}-\frac{\rho}{\cos\delta}\right) = \Delta
\]
\noindent gives the true difference in right ascension of the centre of the Moon for the two instants of observation. The lower sign in this expression applies when the western or first limb of the Moon is observed, the upper sign when the eastern or second limb is observed. In all cases where the difference in longitude between the two observing sites is not very large, this correction can be neglected altogether. It is also
\SourceLeaf{449}%
easy to see that the absolute values of $r$ and $d$ need not be known to great precision, since only the \emph{change} in these quantities over the interval between observations matters here.

To obtain the difference in longitude between the two observing sites from $\Delta$, we need only one element, namely the hourly motion of the Moon in R.A. If we denote this by $h$ and the difference in longitude in time by $x$, then

\[
x = \left(\frac{1}{h}\,m\cdot 15\cdot 3600 - 1\right)\Delta = n\Delta
\]
\noindent when we set the factor $\frac{1}{h}m\cdot15\cdot3600-1=n$. In this expression the factor $m$ depends on the kind of time for which $h$ is calculated. If $h$ is the motion in one sidereal hour, then $m=1$. If $h$ is the motion in one mean solar hour, $m$ denotes the ratio of the mean solar day to the sidereal day ($=1.00274$). Finally, if $h$ is the motion in one apparent solar hour, $m$ denotes the corresponding ratio of the apparent solar day to the sidereal day. --- As for calculating the hourly motion $h$, it is worth noting that there would be no advantage in deriving it from the lunar tables by directly calculating two positions of the Moon just one hour apart. For although the lunar tables are calculated to tenths of a second, the large number of equations to be summed means that one can never vouch for a lunar position calculated from them to within one second. It is therefore clear that the hourly motion calculated in this way would often be appreciably in error. It is much more reliable, and indeed highly precise, to calculate several positions of the Moon at \emph{considerable} intervals, for example every 12 hours, and to derive the hourly motion from them by \emph{precise interpolation}. This will distribute evenly the small errors that still affect the individual positions. For this operation one can safely use the positions of the Moon calculated every 12 hours in the ephemerides. --- Given the \emph{variability} of the hourly motion itself, one must also take care to calculate the $h$ used to determine the difference in longitude \emph{for the mean of the two observation times reduced to the same meridian}. Let $A$ be the right ascension of the Moon for the hour $\theta$ at a given meridian, and $A^{\prime}$ the same for the hour $\theta+1$ at the same meridian. Then $A^{\prime}-A$ or $h$ will be the hourly motion of the Moon in right ascension for the time $\theta+30^{\rm m}$. One therefore calculates several successive hourly motions for the meridian of the tables or ephemerides, reduces both observation times to this meridian of the tables or ephemerides by means of the approximately known difference in longitude, and obtains the $h$ to be used for the mean of those times by interpolation from the hourly motions.

Since the comparison stars and the Moon cannot always be observed at every wire of the meridian telescope on every evening and by every observer, it is clear that the results cannot all be assigned the same precision. This too must be taken into account. Court Councillor \textsc{Gauss} was kind enough to send me the expressions for the relative precision of the individual results some time ago. They follow readily from the method of least squares. Suppose the Moon was observed at $l$ wires at one place and at $l^{\prime}$ at the other, and the various stars at $a, b, c$ etc. wires at one place and at $a^{\prime}, b^{\prime}, c^{\prime}$ etc. at the other. Set

\[
\frac{l\,l^{\prime}}{l+l^{\prime}}=\lambda,\qquad \frac{a\,a^{\prime}}{a+a^{\prime}}=\alpha,\qquad \frac{b\,b^{\prime}}{b+b^{\prime}}=\varbeta,\qquad \frac{c\,c^{\prime}}{c+c^{\prime}}=\gamma,
\]
\noindent etc. Now the mean of the results from the individual comparison stars must be taken by assigning them the respective weights (the square of the precision) $\alpha, \varbeta, \gamma$ etc. The result thus obtained
\SourceLeaf{450}%
for $t-\tau$ or for $\Delta$ then has the weight $\dfrac{\sigma\lambda}{\sigma+\lambda}$ if we set $\alpha+\varbeta+\gamma+\text{etc.}=\sigma$. If the coefficient by which $\Delta$ is multiplied to obtain the difference in longitude is denoted by $n$, as above, the weight of the result for that difference is $=\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}$ and the weight of the result from all the determinations is $=\Sigma\cdot\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}$. Or, if the probable error of a wire crossing is set $=\varepsilon$, the probable error of the final result is

\[
=\frac{\varepsilon}{\BareRoot{\Sigma\,\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}}}
\]

As is evident, this calculation of the probable error assumes that all observed crossings are assigned equal reliability, without distinguishing between the Moon and the stars, between the various declinations, or between observers. It would be easy to account for all these circumstances if the corresponding coefficients were known. All this, however, is probably of little consequence. As for the different declinations, one can safely regard all crossings observed within the Moon's zodiac as equally precise, especially since the circumstances of each observation, the state of the air, the lower or higher position of the Moon and stars, and so on, will have far more effect on the precision of the crossings here than greater or lesser declinations. It will, however, be advisable to use for $s$ in the final formula above a \emph{mean} value from all the crossings observed within the Moon's zodiac.

\begin{center}
{\small ---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---}
\end{center}

As you can see, this whole calculation is extremely simple and, since the Conn.\ de Tems has spared us the trouble of calculating the Moon's right ascensions ourselves, also very convenient and brief. --- In closing, I would add that, \emph{in full rigour}, the value of $x+\Delta$ is actually obtained from $\Delta$ by a series in successive odd powers of $\Delta$, whose first term is $\dfrac{1}{h}m\cdot15\cdot3600\Delta$ (with $h$ taken for the mean of the two observation times). The second term, which depends on $\Delta^3$, is already so small, however, that it amounts to about $0^{\mathrm{s}}1$ only for a difference in longitude of two to two and a half hours.
For a \emph{very large} difference in longitude, however, I would prefer an \emph{indirect} procedure. I would calculate the difference in the Moon's right ascensions corresponding to an \emph{assumed} difference in longitude, compare this calculated difference with the one actually observed, and use their discrepancy and the hourly motion to determine the correction still to be applied to the assumed difference in longitude.

\begin{flushright}
\textsc{Nicolai.}
\end{flushright}
\clearpage
%
\pdfbookmark[1]{Wire Spacings (November 1823)}{en-wire1823}
\clearpage
\fancyhead[L]{\small WIRE SPACINGS.}
\hypertarget{native-450-fadenintervalle}{}
\begin{center}
{\large WIRE SPACINGS.}
\end{center}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. II. No. 43. Pages 371\,..\,376. November 1823.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}

\begin{center}
A new method of determining the distances between the wires in meridian telescopes.
\end{center}

The only method that seems to be in use for determining wire spacings in meridian telescopes is to observe the transits of Polaris or of other stars near the pole
\SourceLeaf{451}%
whose declinations are known. It combines convenience with great precision when it can be used under favourable conditions. In seasons when unfavourable weather tends to prevail, one often has to wait a long time and make many unsuccessful attempts before one can observe even a single complete transit. When, as so often happens, the stars quiver markedly as they pass through the field of view instead of moving steadily, the method can yield only much lower precision. These considerations would lose much of their importance if the final determination of the spacings could always be postponed until the conditions for applying that method were exceptionally favourable. But one would like to be able to carry out early the reductions that require the wire spacings, and delay can also be risky, especially since a reticle of delicate spider threads is so easily damaged. I have sometimes had to replace the reticle repeatedly at short intervals because a thread had gone slack or broken by accident, even before a single complete transit of Polaris could be observed in good seeing. One cannot count on the spacings being identical, even if the new threads are laid in the same previously scribed grooves, as experience has often taught me. These reasons prompted me to look for a new way of determining the wire spacings that could be used to advantage alongside the usual method and in its place under unfavourable conditions. The one I recently tried seems to serve the purpose.

Just as all mutually parallel rays striking the objective meet at a single point in the plane where the reticle is to be placed, so conversely all the rays that travel in the opposite direction from a single point in this plane and strike the objective become parallel after passing through it. Rays that start from different points, by contrast, emerge from the objective at angles to one another exactly equal to the separation of those points as expressed in angular terms when the instrument is used. Thus if the eyepiece end of the telescope faces the sky or another bright surface, a farsighted eye looking through the objective would see the reticle clearly and at the proper separation, in the sense just mentioned, if the eye were sensitive enough to see objects so fine. What the unaided eye cannot do becomes possible with a second telescope whose eyepiece is set as the eye requires for very distant objects. In fact the threads set at the focus of a \textsc{Frauenhofer} objective can be seen in this way with the greatest clarity and definition.
The wire spacings can now also be measured this way with great precision. I used the same 12-inch theodolite by \textsc{Ertel} with which I observed the angles in the measurement of a meridian arc. Its own reticle consists of one horizontal wire and two parallel wires half a minute apart. In a new eyepiece that \textsc{Repsold} made for this purpose these wires are astonishingly fine. The measurement comes out very neatly when the wires of the meridian instrument, seen through both objectives, are centred between the parallel wires.

It goes without saying that for this operation the eyepiece of the meridian telescope must be removed entirely, or at least replaced by one of lower magnification through which the wires whose spacings are to be measured can be seen at the same time.

The distance of the theodolite from the objective does not matter, but one will prefer not to make it too large, to avoid receiving some rays too close to the edge of the objective or even with only half illumination.

\Needspace{3\baselineskip}
\SourceLeaf{452}%
A properly levelled theodolite gives the angles projected onto the horizon rather than the actual angles. The values measured directly therefore still have to be reduced to the true angles. For distances as small as those in my meridian instruments, multiplication by the cosine of the inclination is sufficient for this purpose. A meridian circle itself gives that inclination with the greatest precision. With a simple transit telescope that gives the inclination to a minute at best, one can just as well obtain it from the small altitude circle of the theodolite. In that case it is advisable to avoid too great an inclination.

The following measurements should be regarded only as an initial trial. They were by no means made with all the precautions it will be advisable to take. The theodolite and its wooden tripod stood on the false floor of planks between the piers of the meridian instruments and were not independent of the observer’s chair. Its position was somewhat awkward at the considerable inclination, and the light was not especially good for taking the readings. If these difficulties are avoided, there is all the more reason to expect closer agreement. Each figure is the result of 10 repetitions.

\Needspace{23\baselineskip}
\emph{Distances from the middle wire in the telescope of the \textup{\textsc{Reichenbach}} meridian circle to the 6 other wires.}

\begin{center}
1823 Oct.\ 23. \quad Inclination $=23^{\circ}\,58^{\prime}\,52^{\prime\prime}$

\begingroup\GaussNewcommand{\arraystretch}{1.1}

\endgroup
\end{center}

The wire spacings were also calculated from three observed transits of Polaris, only one of which could be observed in full. The seeing was neither especially good nor especially poor. The first two were lower transits in daylight and the third was an upper transit at night.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}

If one applies the principles developed in my Theoria Combinationis Observationum to the determinations made with the theodolite, the mean error of a wire spacing from 10 repetitions is $= 0^{\prime\prime}67$. Applying them to the Polaris transits, on the other hand, gives the mean error from one transit as $= 1^{\prime\prime}38$. The former determination would accordingly have twice the precision or four times the weight. However, the number of measurements
\SourceLeaf{453}%
on each side is too small for the mean error to be inferred from them with great reliability. For Polaris it applies in any case only to similar seeing, since it would turn out considerably smaller in exceptionally good seeing. In general, however, the usefulness of the new procedure is at least sufficiently confirmed by this.

Another no less interesting application of these principles is to determine the magnification of telescopes. I will only touch on it here. If the eyepiece is set for a farsighted eye, objects viewed through the telescope in reverse appear reduced by the same factor as they are magnified in ordinary use. They are seen so clearly that they can readily be magnified again through a second telescope. One can therefore measure by repetition with the theodolite the angle between two objects viewed in this way and compare it with the angle between the directions from the centre of the eyepiece to the objects themselves. The objects need not be very far away. With fairly strong magnification, a few feet may suffice. For greater precision, however, when the angles at the eyepiece are fairly large, due account must be taken of the fact that the quantities proportional to the magnifications are, more precisely, the tangents of the angles the directions make with the optical axis, rather than the angles themselves. It is therefore easiest to choose the objects so that the direction of the optical axis lies very nearly midway between the directions from the centre of the eyepiece to the two objects. One then compares the tangent of half the angle at the eyepiece with the tangent of half the angle obtained from the theodolite observation after proper reduction to the true value. A heliometer can also be used in place of the theodolite and gives the true value directly.
This procedure is capable of far greater precision than the others that have been used for the same purpose.
\clearpage
%
\pdfbookmark[1]{Pleiades Occultation (29 August 1820)}{en-pleiades1824}
\clearpage
\fancyhead[L]{\small STELLAR OCCULTATION.}
\hypertarget{native-453-sternbedeckung}{}
\begin{center}
{\large STELLAR OCCULTATION.}

\rule{0.75\linewidth}{0.4pt}

Astronomische Nachrichten. Vol. III. No. 50. Page 22. February 1824.

\rule{0.75\linewidth}{0.4pt}
\end{center}

\begin{center}
Occultation of the Pleiades on 29 August 1820.
\end{center}

The same occultation was observed in Göttingen, Bremen, Altona, Hamburg, Berlin, Vienna and Modena.

\begin{center}
Göttingen (kindly communicated in a letter from \textsc{Gauss} [to \textsc{Bessel}]).

\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{c l c c c | c c l}
$p$ & Egress & $9^{\mathrm u}$ & $46^{\mathrm m}$ & $42^{\mathrm s}49$ & $10^{\mathrm u}$ & $5^{\mathrm m}$ & $26^{\mathrm s}78 - 1.582x$ \\
$\eta$ & --- & $9$ & $51$ & $37.37$ & $10$ & $8$ & $22.89 - 1.265x$ \\
$f$ & Ingress & $9$ & $40$ & $4.77$ & $10$ & $46$ & $56.01 + 0.219x$ \\
$h$ & --- & $9$ & $44$ & $11.60$ & $10$ & $49$ & $18.09 + 0.795x$ \\
\end{tabular}
\endgroup
\end{center}

[where $x$ denotes the correction to the difference in latitude between the Moon and the star.]

\clearpage
%
\pdfbookmark[1]{Gauss to Bode (21 April 1824)}{en-bode1824april}
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\SourceLeaf{454}

\begin{center}
{\large GAUSS TO BODE.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Astronomisches Jahrbuch für 1827. pp. 128..130. Berlin 1824.\\
\rule{6cm}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, 21 April 1824.
\end{flushright}

In all these observations the comet was so faint that it could not tolerate any illumination of the wires. The comet and the reticle could therefore be made visible only by alternately blocking and admitting the light. In these circumstances the observations, especially those of right ascension, could be made with only limited precision. The times given refer to the mean of the observed, or rather estimated, wire crossings. Thus on days when observations were not made at every wire they differ somewhat from the true time of culmination.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

I have not yet reduced some earlier observations I made away from the meridian with a ring micrometer or heliometer, because I must first determine for myself the comparison stars that are absent from the Histoire Céleste.

Dr. \textsc{Schmidt}, a young man with outstanding mathematical knowledge, calculated the following parabolic elements from these and some other observations.

\begin{center}
\begingroup\small
%
\endgroup
\end{center}

\Needspace{23\baselineskip}
Comparing these elements with the observations reported so far gave the following differences.

\Needspace{12\baselineskip}
\SourceLeaf{455}

\begin{center}
%
\end{center}

There seems to have been an error of one minute of time in the right ascension of the Altona observation of 2 February.
\clearpage
%
\pdfbookmark[1]{Comet Report (June 1824)}{en-cometjun1824}
\clearpage
\fancyhead[L]{\small COMET.}
\hypertarget{native-455-comet}{}
\begin{center}
{\large COMET.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Astronomische Nachrichten. Vol. III. No. 59. pp. 179..182. June 1824.\\
\rule{6cm}{0.4pt}
\end{center}

\begin{center}
Observations of the Comet of 1824 in Göttingen.
\end{center}

All these observations were indeed made with the meridian circle at the upper culminations. But the comet was so faint that it was impossible to see it with even the slightest illumination of the wires. The wires and the comet therefore had to be seen in alternation, the wires with the light admitted and the comet with the light shut off. This is why the observations cannot be nearly as precise as they would have been under more favourable conditions. The weather prevented observations of all the earlier culminations, although I had made myself ready each time. I also note that the crossings were not always observed or estimated at all 7 wires. Hence the assigned times do not always agree with the passages through the meridian itself. The assigned time always corresponds to the mean of the observed crossings. The declinations were reduced to that time if they had not been set then.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|c}
\multicolumn{2}{c|}{} & \shortstack{Göttingen\\mean time} & \shortstack{Right\\ascension} & \shortstack{North\\declination} \\
\hline
January & 31 & $13^{\rm u}\,28^{\rm m}\,20^{\rm s}5$ & $152^{\circ}\,16^{\prime}\,29^{\prime\prime}1$ & $72^{\circ}\,38^{\prime}\,35^{\prime\prime}3$ \\
February & 3 & $11\quad35\quad7.1$ & $131\quad23\quad10$ & $69\quad14\quad8.6$ \\
 & 7 & $10\quad38\quad2.8$ & $116\quad12\quad49.6$ & $63\quad14\quad55.9$ \\
 & 8 & $10\quad24\quad5.3$ & $113\quad50\quad49.2$ & $61\quad46\quad15.0$ \\
 & 19 & $8\quad52\quad23.5$ & $101\quad49\quad31.2$ & $48\quad48\quad51.1$ \\
 & 20 & $8\quad48$ &  & $47\quad55$ \quad :\,: \\
 & 27 & $8\quad11\quad46.1$ & .\,$99\quad26\quad50.5$ & $42\quad48\quad49.0$ \\
 & 28 & $8\quad6\quad47.2$ & $99\quad18\quad7.7$ & $42\quad12\quad46.2$ \\
March & 2 & $7\quad53\quad59.0$ & $99\quad0\quad39.4$ & $40\quad32\quad2.5$ \\
\end{tabular}
\endgroup
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauss to Bode (5 August 1825)}{en-bodeaug1825}
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\SourceLeaf{456}

\begin{center}
{\large GAUSS TO BODE.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Astronomisches Jahrbuch für 1828. pp. 171..172. Berlin 1825.\\
\rule{6cm}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, 5 August 1825.
\end{flushright}

These observations may be of greater interest because in 1825 these planets were for the first time back very close to the same region where they were discovered and recovered, respectively, in 1802. Moreover, Pallas at least may have gone unobserved elsewhere, since the published ephemeris deviates so much. I myself had not had the time on this occasion to compute one according to my theory.

\begin{center}
\emph{Meridian Observations of Pallas at the Göttingen Observatory.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

\begin{center}
\emph{Meridian Observations of Ceres at the Göttingen Observatory.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}
\clearpage
%
\pdfbookmark[1]{Comet Report (10 April 1826)}{en-biela1826}
\clearpage
\fancyhead[L]{\small COMET.}
\hypertarget{native-456-comet}{}
\begin{center}
{\large COMET.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Göttingische gelehrte Anzeigen. No. 57. pp. 561..565. 10 April 1826.\\
\rule{6cm}{0.4pt}
\end{center}

Our journal gave the first public account in 1819, in nos. 28 and 83 [pp. 417 and 420 of this volume], of the important discovery that made known to us a comet with an orbital period of only three years. It was named \SourceLeaf{457}\textsc{Encke}’s comet after the astronomer who contributed so much to its theory. The account ended with the wish that \emph{this most remarkable discovery might spur friends of astronomy to redouble their zeal in searching for comets, since everything suggested that it would be only the beginning of an immense harvest gradually coming to ripeness.} The 14 new comets observed and calculated since then show how far that \emph{wish} has been fulfilled. With a high degree of probability we can now also report the first confirmation of the \emph{conjecture}. On 28 February of this year, Captain \textsc{Biela}, in Josephsstadt in Bohemia, discovered a small comet in the constellation Aries, invisible to the naked eye. Following his announcement it was observed at several other places and has so far been observed twice at our observatory by Professor \textsc{Harding}. A few days later, Mr.\ \textsc{Gambard} in Marseille independently discovered the same comet. Given the large number of new comets found in recent years, we would give this one no special mention in our journal if the very first calculations of its orbit by several different people, based on different observations as well, had not yielded a most remarkable result. Court Councillor \textsc{Gauss} received the parabolic elements from five astronomers, Captain von \textsc{Biela} himself, Mr.\ \textsc{Clausen} in Altona, Professor \textsc{Encke} in Berlin, Dr.\ \textsc{Olbers} in Bremen and Professor \textsc{Schwerdt} in Speyer. We bring them together here:

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rlll}
\multicolumn{4}{l}{Passage through perihelion} \\
1826. March & 15.45653 & v. B. & \\
 & 15.75422 & Cl. & \\
 & 18.2432 & Göttingen T. & E. \\
 & 18.33773 & --- & O. \\
 & 17.620 & Sch. & \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Longitude of perihelion} \\
$96^{\circ}\quad27^{\prime}\quad33$ & v. B. \\
$95\quad48\quad15$ & Cl. \\
$107\quad55\quad31$ & E. \\
$112\quad39\quad24$ & O \\
$100\quad51\quad57$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Ascending node} \\
$245^{\circ}\quad57^{\prime}\quad0^{\prime\prime}$ & v. B. \\
$245\quad16\quad40$ & Cl. \\
$248\quad41\quad59$ & E. \\
$250\quad44\quad21$ & O. \\
$246\quad34\quad52$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Inclination of the orbit} \\
$15^{\circ}\quad28^{\prime}\quad23^{\prime\prime}$ & v. B. \\
$15\quad45\quad19$ & Cl. \\
$13\quad12\quad37$ & E. \\
$12\quad18\quad31$ & O. \\
$15\quad7\quad5$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Logarithm of the least distance} \\
0.00506 & v. B. \\
0.0114369 & Cl. \\
9.96474 & E. \\
9.94460 & O. \\
9.99565 & Sch. \\
\end{tabular}
\endgroup
\end{center}
\noindent Prograde motion.

The differences between these results are small when one considers how scant the underlying data are, and it should soon be possible to reconcile them.

What immediately strikes us is how closely these elements resemble those of the second comet of 1805 in every respect. That resemblance alone makes it exceedingly probable that the two comets are the same. The circumstances of the comet of 1805 make this even more probable. Court Councillor \textsc{Gauss}, who had investigated its appearance at great length, found that the \SourceLeaf{458}observations pointed very strikingly to a short orbital period, although they did not suffice to determine it with any precision from this appearance alone. The observations were best reconciled with an orbital period of $4\frac{3}{4}$ years. According to those investigations, a period one year shorter or several years longer could also have been made to agree very well with the observations, and much better than parabolic motion. Moreover, the elements of the comet of 1805 had shown a close resemblance to those of the comet of 1772, leading to the conjecture that the two might be the same. The difference was still so considerable, however, that some astronomers regarded their identity as improbable or even regarded their being distinct as certain. Court Councillor \textsc{Gauss} showed even then that this judgment was insufficiently founded and that the possibility of fully explaining the difference was by no means excluded. Although he has not yet undertaken the lengthy calculations needed to decide the question, he has continued to think it probable that the two comets were the same. In these circumstances it is most remarkable that the time from the perihelion passage of the comet of 1772 to that of 1805 and the time from the passage of the comet of 1805 to that of 1826 are nearly in the ratio of the numbers 5 and 3.

We may therefore conjecture with high probability that all three comets are the same, that from 1772 to 1826 this comet made eight revolutions in all, each lasting an average of 6 years and 9 months, and that the differences in the elements of 1772 and 1805 that had made some astronomers doubt the conjectured identity were chiefly due to perturbations by Jupiter, to which the comet came very close in the intervening time. Without this last circumstance it would for the time being be just as probable that the comet had made 10 and 6 revolutions in the meantime, thus 16 in all, each of $3\frac{3}{8}$ years.

It is much to be hoped that the comet discovered by Mr.\ von \textsc{Biela}, observations of which were interrupted by moonlight in the middle of March, can be observed well again several times somewhere once the moonlight is gone. Even if this does not succeed, the observations already obtained will suffice, once properly treated, to decide whether these three comets are the same, as we are so irresistibly led to conjecture.
\clearpage
%
\pdfbookmark[1]{Hardy’s Pendulum Clock (26 June 1826)}{en-hardy1826}
\clearpage
\fancyhead[L]{\small HARDY’S PENDULUM CLOCK.}
\hypertarget{native-458-hardy}{}
\begin{center}{\large HARDY’S PENDULUM CLOCK.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Göttingische gelehrte Anzeigen. No. 101. pp. 1001\,..\,1002. 26 June 1826.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

His Royal Highness the Duke of \textsc{Sussex} has again shown his gracious goodwill to the university by giving the observatory a valuable gift. It is an astronomical pendulum clock by \textsc{Hardy}. For some months it has already served as the main clock for meridian observations. In that service it has fully lived up to the expectations raised by the maker’s name and the excellence of his work. We give here an account of its rate so far, whose uniformity leaves nothing to be desired. The compensation is achieved in \SourceLeaf{459}the simplest possible way. At its lower end, the pendulum rod carries, in place of the usual lenticular bob, a frame holding a cylindrical glass vessel $6\frac{1}{2}$ inches high and 2 inches across, nearly full of mercury. If the compensation is found to be too weak, some mercury must be added. In the opposite case, some must be taken out. In this way the compensation can be adjusted very finely once the clock’s rate has been observed at the extremes of temperature. The following table shows that as the temperature rises, the daily rate decreases quite gradually by half a second, and that the compensation is therefore still somewhat too weak.

\begin{center}
\emph{Offset and rate of \textup{\textsc{Hardy}}’s regulator relative to sidereal time, reduced to noon.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{lr|r|r}
 & & Offset & Daily rate \\
\hline
1826 & March 9 & $+0^{\mathrm s}83$ & $+0.42$ \\
 & 11 & $1.67$ & $+0.52$ \\
 & 14 & $3.22$ & $+0.45$ \\
 & 19 & $5.46$ & $+0.35$ \\
 & April 20 & $16.55$ & $+0.14$ \\
 & 21 & $16.69$ & $+0.07$ \\
 & 22 & $16.76$ & $+0.21$ \\
 & May 2 & $19.09$ & $+0.16$ \\
 & 8 & $20.05$ & $+0.18$ \\
 & 9 & $20.23$ & $+0.25$ \\
 & 11 & $20.74$ & $+0.01$ \\
\end{tabular}
\par\medskip
\begin{tabular}{lr|r|r}
 & & Offset & Daily rate \\
\hline
1826 & May 14 & $+20^{\mathrm s}78$ & $+0.08$ \\
 & 16 & $20.94$ & $+0.21$ \\
 & 18 & $21.37$ & $+0.15$ \\
 & 20 & $21.68$ & $+0.02$ \\
 & 23 & $21.73$ & $+0.10$ \\
 & 26 & $22.03$ & $-0.06$ \\
 & 30 & $21.78$ & $-0.18$ \\
 & June 11 & $19.57$ & $-0.22$ \\
 & 16 & $18.45$ & $-0.18$ \\
 & 17 & $18.27$ &  \\
\end{tabular}
\endgroup
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauss to Bode (10 July 1826)}{en-bodejul1826}
\clearpage
\fancyhead[L]{\small GAUSS TO BODE.}
\hypertarget{native-459-bode}{}
\begin{center}{\large GAUSS TO BODE.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomisches Jahrbuch für 1829. pp. 144\,..\,145. Berlin 1826.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, 10 July 1826.
\end{flushright}

\begingroup\rightskip=0pt plus 1em\relax
I am sending you, my highly esteemed friend, my meridian observations of Pallas and Ceres around the time of their oppositions this year, for whatever use you wish to make of them in your Yearbook.
\par\endgroup

\begin{center}
\emph{Observations of Pallas} 1826.
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

The planet’s faint light made the observations more difficult and reduced their precision. On the 27th I was misled by a star of the 10th magnitude only one arcminute from Pallas. As a result, the zenith distance was not set for the considerably fainter planet, and the planet itself was observed unreliably at only two wires.

\Needspace{15\baselineskip}
\SourceLeaf{460}

\begin{center}
\emph{Observations of Ceres} 1826.
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}

Ceres was a good 8th magnitude, and all the observations are good. The first right ascension alone is based on just two wires, and the lowest magnification was used for it.
\clearpage
%
\pdfbookmark[1]{Determining Longitude by Chronometer (November 1826)}{en-chronometric1826}
\clearpage
\fancyhead[L]{\small DETERMINING LONGITUDE BY CHRONOMETER.}
\hypertarget{native-460-chronometric}{}
\expandafter\def\csname HistoricalNoteText462\endcsname{[observed by Dr. \textsc{Tiarks} during the expedition organized by the English Admiralty in 1824 to determine by chronometer the differences in longitude between Altona, Bremen, Helgoland and Greenwich. \textsc{Schering}.]}
\begin{center}{\large DETERMINING LONGITUDE BY CHRONOMETER.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. V. No. 110. cols. 227\,..\,234. November 1826.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Let $\theta, \theta^{\prime}, \theta^{\prime\prime}\ldots$ be the times ($n$ in all) when the chronometer was ahead of the local times at places of longitudes $x, x^{\prime}, x^{\prime\prime}$ etc. by the differences $a, a^{\prime}, a^{\prime\prime}$ etc. I assume that the readings $\theta, \theta^{\prime}, \theta^{\prime\prime}$ etc. have already been reduced to a single place. Thus if the daily rate of the chronometer is $=u$, one would have the $n-1$ equations if the chronometer were perfect.

\[
a-\theta u-x = a^{\prime}-\theta^{\prime} u-x^{\prime} = a^{\prime\prime}-\theta^{\prime\prime} u-x^{\prime\prime} = a^{\prime\prime\prime}-\theta^{\prime\prime\prime} u-x^{\prime\prime\prime} = \text{etc.}
\]

\begingroup\rightskip=0pt plus 1em
For these equations to suffice to determine the unknown quantities $u, x, x^{\prime}, x^{\prime\prime}$ etc., one of the quantities $x, x^{\prime}, x^{\prime\prime}$ etc. is taken as given, and it is assumed that observations were made twice at at least one place, so that two of the quantities $x, x^{\prime}, x^{\prime\prime}$ etc. are identical. If no more than two are identical, the problem is fully determined. Otherwise it is overdetermined, and the unknown quantities must then be chosen so that the $n-1$ equations\par\endgroup

\[
\begin{aligned}
0 &= a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
0 &= a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}\\
0 &= a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u-x^{\prime\prime}+x^{\prime\prime\prime} \quad \text{etc.}
\end{aligned}
\]
\noindent are satisfied as closely as possible, since the imperfections that all chronometers invariably have will make it impossible to satisfy them all exactly. But these equations clearly must not be given equal weights, for the quantities

\[
\begin{aligned}
&a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
&a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}
\end{aligned}
\]
\noindent express only the sums of all deviations from the mean rate of the chronometer during the intervals $\theta^{\prime}-\theta$, $\theta^{\prime\prime}-\theta^{\prime}$, and so on. For a good chronometer, to which one can indeed assign a mean rate free of gradually increasing changes in one direction, the mean value to be expected for such a sum must be taken as proportional to the square root of the interval.

\Needspace{3\baselineskip}
\SourceLeaf{461}
Thus, in treating the equations above by the method of least squares, one must assign them unequal weights inversely proportional to the intervals $\theta^{\prime}-\theta$, $\theta^{\prime\prime}-\theta^{\prime}$, $\theta^{\prime\prime\prime}-\theta^{\prime\prime}$, etc.

Solving the equations then presents no difficulty and yields both the most plausible values of $u, x, x^{\prime}, x^{\prime\prime}$ etc. and their relative reliability. I add a few remarks on this.

1) If the first and last observations were made at the same place, the most plausible value of $u$ is exactly the one that follows from comparing those two observations alone. The calculation then becomes extraordinarily simple, because an easily proved theorem permits direct substitution of this most plausible value of $u$ into the equations or, equivalently, reduction of all the observed chronometer times to those of an imaginary chronometer whose lead would be $=0$.

2) If the equations are simply given the weights $\dfrac{1}{\theta^{\prime}-\theta}$, $\dfrac{1}{\theta^{\prime\prime}-\theta^{\prime}}$, the unit underlying the weights found for the final longitude determinations is the accuracy one would expect with \emph{this} chronometer in determining a difference in longitude after an interval of one day, with its rate known (provided that the times $\theta, \theta^{\prime}, \theta^{\prime\prime}$ are expressed in days). To compare the results of \emph{different} chronometers of unequal quality, however, a further factor must be included that depends on the quality of each chronometer. To find it, set the values of the quantities

\[
\begin{aligned}
&a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
&a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}\\
&a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u-x^{\prime\prime}+x^{\prime\prime\prime} \quad \text{etc.}
\end{aligned}
\]
\noindent after substituting the most plausible values found for $u, x, x^{\prime}, x^{\prime\prime}$ etc., $=\lambda, \lambda^{\prime}, \lambda^{\prime\prime}$ etc. and

\[
\frac{\lambda\lambda}{\theta^{\prime}-\theta} + \frac{\lambda^{\prime}\lambda^{\prime}}{\theta^{\prime\prime}-\theta^{\prime}} + \frac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{\theta^{\prime\prime\prime}-\theta^{\prime\prime}} + \text{etc.} = S
\]

Let $\nu$ also be the total number of quantities that were unknown, and let $m=\BareRoot{\dfrac{S^{\prime}}{n-\nu-1}}$. The factor specific to each chronometer is then proportional to $\dfrac{1}{mm}$ or $\dfrac{n-\nu-1}{S}$. One may regard $m$ as the mean deviation from the mean rate to be expected after an interval of one day.

3) The rules above apply to a chronometer whose rate shows no appreciable progressive change. If the opposite is the case and the series of observations is not excessively long, one may be content to assume a change in the daily rate proportional to time. One more unknown quantity must then be introduced, and the equations take the following form:

\[
\begin{aligned}
0 &= a-a^{\prime}+(\theta^{\prime}-\theta)u+(\theta^{\prime}\theta^{\prime}-\theta\theta)v-x+x^{\prime}\\
0 &= a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u+(\theta^{\prime\prime}\theta^{\prime\prime}-\theta^{\prime}\theta^{\prime})v-x^{\prime}+x^{\prime\prime}\\
0 &= a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u+(\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}-\theta^{\prime\prime}\theta^{\prime\prime})v-x^{\prime\prime}+x^{\prime\prime\prime}\\
&\text{etc.}
\end{aligned}
\]

4) It would hardly be advisable to go further and introduce yet another unknown quantity and terms of the form $(\theta^{\prime3}-\theta^3)w$. I would prefer to exclude altogether, along with others, chronometers that show large, distinct changes in their mean rate that are themselves irregular. Their results are much less accurate, and it is much harder to express their \SourceLeaf{462}accuracy numerically for comparison. I therefore do not dwell here on the much more complicated theory of such cases, since the foregoing will suffice in the present case.

4) As for solving the equations by the method of least squares, it may be worth recalling that in most cases it is best to write each unknown quantity as the sum of a known part (as close an approximation as possible) and an unknown part (thus a very small one). This advice has been given repeatedly elsewhere, and the advantage of this method is evident in itself. Still, it seemed worth recalling because I see it is often forgotten, which makes numerical calculations unnecessarily difficult and mistakes more likely.

Of the 36 chronometers\HistoricalNote{462} I have calculated the results for the following 5.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}

\endgroup
\end{center}

I give the calculation for \emph{Breguet} 3056 as a check. Let the longitude of Helgoland be $=0$, that of Greenwich $=-x$, and that of Altona $=+y$. I leave Bremen out here because only one observation was made there, so it offers no check in any event.

I reckon the times from the first comparison of the English chronometers (Greenwich, 30 June, $3^{\rm u}22^{\rm m}$).

\Needspace{11\baselineskip}
By substituting an imaginary chronometer with rate $=0$, I find its offset as follows.

\begin{center}
%
\end{center}

\SourceLeaf{463}
In this case the equations above do not mix $x$ and $y$ at all, which makes the rest of the calculation even easier. We have four determinations of $x$.

\[
%
\]

In the same way we find

\[
y=+494^{\rm s}12 \quad \text{Weight } =3.83
\]
\noindent Substituting these values gives the offset of the imaginary chronometer relative to Helgoland time

\begin{center}
\begingroup\small\GaussNewcommand{\arraystretch}{1.25}
%
\endgroup
\end{center}

Thus $S=6.00$, $m=\BareRoot{\dfrac{6.00}{13-3}}$. This gives the mean error to be expected for $x$: $0^{\rm s}75$, and for $y$: $0^{\rm s}40$

\Needspace{19\baselineskip}
The full set of 5 chronometers for which I calculated the results gives

\begin{center}
%
\end{center}

In the last column, headed Weight, I have entered $\dfrac{1}{\text{Sq. (E.\,m.)}}$, taking as the unit the accuracy for which the mean error to be expected is $=1^{\rm s}$. For Altona, for example, the mean error to be expected is thus $=\dfrac{1^{\rm s}}{\BareRoot{58.01}}=0^{\rm s}13$. It would be more advisable, however, to regard the numbers in the last column merely as relative values and to infer the absolute accuracy from the differences between the values of $x$ and $y$ obtained from the individual chronometers and the final results. Even then the accuracy of the final result \SourceLeaf{464}will still appear somewhat greater than it really is, since the time determinations at Greenwich, Helgoland and Altona are not \emph{absolutely} accurate. Clearly, however many chronometers there might be, errors arising from that source must still affect the final results.

The longitude of Bremen can be determined as follows. If we take the longitude to be $=z$ east of Helgoland, the comparison of the \textsc{Breguet} chronometer gives

\[
-165^{\rm s}52+z
\]

\begin{center}\small
\begin{tabular}{p{0.42\linewidth} r l r}
Thus from the preceding comparison & $z=225.40$ & Weight & $\dfrac{1}{1.4}=0.7$ \\[5pt]
from the following comparison & $z=224.76$ & & $\dfrac{1}{4.5}=0.2$ \\[8pt]
\cline{2-2}\cline{4-4}
 & $225.24$ & & $0.9$ \\
\end{tabular}
\end{center}

\Needspace{12\baselineskip}
The weight $0.9$ must still be multiplied by $\dfrac{10}{6.00}$. The 5 chronometers thus give

\begin{center}
\begin{tabular}{l|l|l}
 & & Weight \\
\hline
Breguet & $225.24$ & $1.5$ \\
Kessels & $225.84$ & $1.9$ \\
Barraud & $225.39$ & $3.6$ \\
Eng. 1 & $226.04$ & $2.9$ \\
---\quad 4 & $224.86$ & $4.3$ \\
\hline
 & $225.42$ & $14.2$ \\
\end{tabular}
\end{center}

But the longitude of Bremen, which according to this calculation comes out $268^{\rm s}54$ west of Altona, naturally still depends on the time determination in Bremen, and this difference seems several seconds too small. According to my triangles, the Ansgariusthurm is $273^{\rm s}51$ in time west of Göttingen, so \textsc{Olbers}’s observatory is $271^{\rm s}9$.
\clearpage
%
\pdfbookmark[1]{Comet Report (September 1827)}{en-comet1827}
\clearpage
\fancyhead[L]{\small COMET REPORT.}
\hypertarget{native-464-comet}{}
\begin{center}{\large COMET REPORT.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. VI. No. 123. cols. 43\,..\,44. September 1827.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Observations of the comet discovered by \textsc{Pons} in Lynx.\end{center}

Councillor \textsc{Gauss} sent me the following meridian observations of his.

\begin{center}
\begin{tabular}{l|l|l|l}
 & & R.A. Com. & $\delta$ Com. \\
\hline
1827 Aug. 20 & $10^{\rm u}28^{\rm m}11^{\rm s}1$ & $125^{\circ}29^{\prime}41^{\prime\prime}9$ & $+56^{\circ}21^{\prime}56^{\prime\prime}1$ \\
\hfill 21 & $37\;53.0$ & $128\;54\;42.5$ & $54\;58\;38.2$ \\
\hfill 22 & $47\;27.0$ & $132\;17\;54.6$ & $53\;23\;1.1$ \\
\end{tabular}
\end{center}

Mr. \textsc{Peters} calculated the following orbit from these observations:

\Needspace{9\baselineskip}
\SourceLeaf{465}
Time of perihelion, 1827 September $12.2632$, Altona.

\begin{center}
\begin{tabular}{l l l}
$P$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $255^{\circ}25^{\prime}50^{\prime\prime}$ \\
$\AscendingNode$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $150\;11\;40$ \\
$i$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $54\;27\;5\mathrm{c}$ \\
$\log q$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9.21395$ \\
\end{tabular}
\end{center}

Retrograde.

These elements reproduce the middle observation with differences of $+5^{\prime\prime}$ in longitude and $-4^{\prime\prime}$ in latitude.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Observations of Pallas (October 1827)}{en-pallas1827}
\clearpage
\fancyhead[L]{\small PALLAS.}
\hypertarget{native-465-pallas}{}
\begin{center}{\large PALLAS.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. VI. No. 124. cols. 67\,..\,68. October 1827.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Observations of Pallas.\end{center}

Councillor \textsc{Gauss} shared with me the following observations he made of Pallas.

\begin{center}
\begin{tabular}{l|l|l|l}
 & & R.A. & $\delta$ \\
\hline
1827 Aug. 31 & $11^{\rm u}16^{\rm m}2^{\rm s}0$ & $328^{\circ}19^{\prime}54^{\prime\prime}6$ & $+5^{\circ}52^{\prime}27^{\prime\prime}4$ \\
\hfill Sept. 2 & $11\;6\;42.2$ & $327\;57\;51.4$ & $5\;28\;38.2$ \\
\hfill 3 & $11\;2\;2.8$ & $327\;46\;57.4$ & $5\;16\;31.8$ \\
\hfill 4 & $10\;57\;24.2$ & $327\;36\;14.9$ & $5\;4\;21.3$ \\
\end{tabular}
\end{center}

The first observation is less reliable because the large difference between the temperatures outside and inside made the planet extremely difficult to see. For the other 3, the windows had been opened long beforehand, and Councillor \textsc{Gauss} considers these observations very good.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{The Sun’s Greatest Altitude (1827)}{en-sunheight1827}
\clearpage
\fancyhead[L]{\small THE SUN’S GREATEST ALTITUDE.}
\hypertarget{native-465-sunheight}{}
\begin{center}{\large THE SUN’S GREATEST ALTITUDE.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Hülfstafeln for 1827, edited by \textsc{Schumacher}, p.~92.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

As is well known, the Sun’s changing declination means that it reaches its greatest altitude away from the meridian. In the ascending signs this occurs \emph{after} its passage through the meridian and in the descending signs \emph{before} it. The instant of greatest altitude is noteworthy because, as Councillor \textsc{Gauss} ingeniously observed, it saves the calculator the trouble of allowing for the change in declination over the observation period when working with altitudes of
\SourceLeaf{466}the Sun measured near the meridian. The hour angles are the arguments of the corrections used to reduce altitudes measured away from noon to the noon altitude. The calculator need only reckon these angles from the instant when the Sun reaches its greatest altitude instead of from true noon as usual. This simple change in the zero point of the hour angles accounts for the effect of the change in declination over the entire series of observations. --- The following table gives, for every tenth day and for all altitudes of the pole from Gibraltar to Petersburg (from $36^{\circ}$ to $60^{\circ}$), the amount to add to or subtract from the instant of true noon to obtain the instant when the Sun reaches its greatest altitude. \textsc{Schumacher.}
%
\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-466-letter}{}
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten Vol. VII. No. 145. p. 15. September 1828.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}[\textsc{Gauss} to \textsc{Schumacher.}]\quad 1827 Oct. 11.\end{center}

Here are the \emph{solar zenith distances} I have obtained so far, corrected only for refraction. The next column gives the parallax (calculated for the center, or rather taken from the completed column in the Hülfstafeln for 1821; it is more accurate to take it for the limb observed, but the difference is only $\pm0^{\prime\prime}03$ and cancels out), then the declination computed using the altitude of the pole $51^{\circ}31^{\prime}48^{\prime\prime}$ and the solar semidiameter from the Hülfstafeln for 1821, then the difference from the Hülfstafeln, and finally the difference on setting $\mathrm{d}r=-0^{\prime\prime}77$, as all the observations indicate.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|l|l|l|l|l}
1827 Sept. 11 & U & $47^{\circ}0^{\prime}51^{\prime\prime}03$ & $6^{\prime\prime}21$ & $+4^{\circ}46^{\prime}58^{\prime\prime}75$ & $+3^{\prime\prime}65-\mathrm{d}r$ & $+4^{\prime\prime}42$ \\
\hfill 15 & U & $48\;32\;42.39$ & $6.37$ & $+3\;15\;8.57$ & $+1.85-\mathrm{d}r$ & $+2.60$ \\
\hfill 21 & O & $50\;20\;23.69$ & $6.61$ & $+0\;55\;32.74$ & $+5.36+\mathrm{d}r$ & $+4.59$ \\
\hfill 22 & O & $50\;43\;46.00$ & $6.65$ & $+0\;32\;10.20$ & $+4.90+\mathrm{d}r$ & $+4.13$ \\
\hfill 23 & O & $51\;7\;8.48$ & $6.70$ & $+0\;8\;47.50$ & $+3.40+\mathrm{d}r$ & $+2.67$ \\
\hfill Oct. 3 & U & $55\;33\;0.97$ & $7.05$ & $-3\;45\;4.43$ & $+3.63-\mathrm{d}r$ & $+4.40$ \\
\hfill 4 & U & $55\;56\;13.95$ & $7.08$ & $-4\;8\;17.11$ & $+1.91-\mathrm{d}r$ & $+2.68$ \\
\hfill 5 & O & $55\;47\;23.33$ & $7.12$ & $-4\;31\;30.25$ & $+3.55+\mathrm{d}r$ & $+2.78$ \\
\end{tabular}
\endgroup
\end{center}

The $0^{\prime\prime}77$ by which I must reduce the solar semidiameter may perhaps depend in part on an individual element in judging the bisection of the interval between the wires, where one half is bright and the other dark.

I also send you my observations of Ceres here.

\begin{center}
\begin{tabular}{l|l|l|l}
1827 Sept. 27 & $12^{\rm u}11^{\rm m}28^{\rm s}7$ M. T. & $8^{\circ}50^{\prime}36^{\prime\prime}1$ & $-13^{\circ}14^{\prime}56^{\prime\prime}1$ \\
\hfill Oct. 3 & $11\;42\;50.2$ & $7\;34\;37.6$ & $-13\;41\;34.8$ \\
\hfill 4 & $11\;38\;3.7$ & $7\;21\;56.4$ & $-13\;45\;6.0$ \\
\hfill 5 & $11\;33\;17.7$ & $7\;9\;22.8$ & $-13\;48\;24.9$ \\
\hfill 6 & $11\;28\;31.9$ & $9\;56\;52.9$ & $-13\;51\;37.1$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Observations of Ceres in Göttingen (1829)}{en-ceres1829}
\clearpage
\fancyhead[L]{\small CERES PALLAS.}
\SourceLeaf{467}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Vol. VII. No. 161. p. 329. June 1829.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}[Observations of \emph{Ceres} in Göttingen by \textsc{Gauss.}]\end{center}

\begin{center}
\begin{tabular}{l|l|l|l}
1829 & Mean time & Right ascension & Northern declination \\
\hline
January 22 & $10^{\rm u}21^{\rm m}46^{\rm s}2$ & $97^{\circ}24^{\prime}25^{\prime\prime}0$ & $30^{\circ}22^{\prime}0^{\prime\prime}4$ \\
\hfill 25 & $10\;7\;41.4$ & $96\;50\;4.0$ & $30\;30\;8.3$ \\
February 11 & $8\;52\;51.7$ & $94\;49\;55.8$ & $30\;58\;55.4$ \\
\hfill 19 & $8\;20\;52.8$ & $94\;41\;58.8$ & $31\;4\;46.7$ \\
March 5 & $7\;29\;47.9$ & $95\;41\;35.9$ & $31\;6\;19.2$ \\
\hfill 14 & $6\;59\;57.5$ & $97\;5\;4.0$ & $31\;2\;42.0$ \\
\hfill 16 & $6\;53\;37.2$ & $97\;27\;56.7$ & \\
\hfill 18 & $6\;47\;22.3$ & $97\;52\;14.5$ & $30\;59\;55.9$ \\
\end{tabular}
\end{center}

Persistent unfavourable weather prevented observation of the opposition.

\clearpage
%
\pdfbookmark[1]{Gauss to Schumacher (20 July 1830)}{en-cerespallas1830}
\clearpage
\fancyhead[L]{\small CERES PALLAS.}
\hypertarget{native-467-letter}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Vol. VIII. No. 185. p. 321. August 1830.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Excerpt from a letter from Councillor \textsc{Gauss} to the editor.\quad Göttingen, 20 July 1830.\end{center}

I am sending you the observations I made of \emph{Ceres} and Pallas at this year’s oppositions.

\begin{center}
\emph{Ceres.}

\begin{tabular}{l|l|l|l}
1830 & Mean time & Right ascension & Declination \\
\hline
April 24 & $12^{\rm u}39^{\rm m}21^{\rm s}9$ & $222^{\circ}20^{\prime}25^{\prime\prime}8$ & $4^{\circ}18^{\prime}27^{\prime\prime}6$ S. \\
\hfill 25 & $34\;33.0$ & $7\;9.1$ & $16\;45.0$ \\
\hfill 26 & $29\;44.3$ & $221\;53\;54.1$ & $15\;9.0$ \\
\hfill 27 & $24\;54.7$ & $40\;27.3$ & $13\;38.8$ \\
\hfill 28 & $20\;5.0$ & $26\;58.3$ & $12\;14.6$ \\
\hfill 29 & $15\;15.3$ & $13\;28.8$ & $10\;52.4$ \\
\hfill 30 & $10\;25.1$ & $220\;59\;52.5$ & $9\;37.2$ \\
May 2 & $0\;44.7$ & $32\;39.1$ & $7\;29.2$ \\
\hfill 5 & $11\;46\;14.9$ & $219\;52\;0.7$ & $5\;2.0$ \\
\end{tabular}
\end{center}

\begin{center}
Observations of \emph{Pallas} in Göttingen.

\begin{tabular}{l|l|l|l}
1830 & Mean time & Right ascension & Declination \\
\hline
April 24 & $13^{\rm u}0^{\rm m}9^{\rm s}1$ & $227^{\circ}33^{\prime}5^{\prime\prime}2$ & $22^{\circ}38^{\prime}1^{\prime\prime}6$ N. \\
\hfill 25 & $12\;55\;26.1$ & $21\;17.4$ & $49\;48.7$ \\
\hfill 26 & $50\;42.4$ & $9\;17.7$ & $23\;1\;16.3$ \\
\hfill 27 & $45\;58.5$ & $226\;57\;15.4$ & $12\;19.4$ \\
\hfill 28 & $41\;14.1$ & $45\;6.1$ & $22\;58.4$ \\
\hfill 29 & $36\;29.3$ & $32\;51.7$ & $33\;23.1$ \\
\hfill 30 & $81\;44.3$ & $20\;33.1$ & $43\;21.8$ \\
\end{tabular}
\end{center}

During the recent occultation of Aldebaran seen in daylight, I observed the ingress very well:

\begin{center}July 16. Ingress of $\alpha$ Tauri at the bright limb of the Moon $0^{\rm u}44^{\rm m}44^{\rm s}0$ mean time.\end{center}

Immediately afterwards clouds darkened the sky, and the Moon did not come into view again.
\clearpage
%
\pdfbookmark[1]{Gauss to Schumacher (12 May 1832)}{en-mercury1832}
\clearpage
\fancyhead[L]{\small OBSERVATIONS.}
\SourceLeaf{468}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. X. No. 225. p. 143. 3 July 1832.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}[\textsc{Gauss} to \textsc{Schumacher.}]\quad Göttingen, 12 May 1832.\end{center}

{\rightskip=0pt plus 1em At the last transit of Mercury, I missed the first contact at ingress because of a cloud and the second by chance. I did observe the egress\par}

\begin{center}
\begin{tabular}{ll}
inner contact at egress \mbox{.\,.\,.\,.\,.\,.\,.} & $4^{\rm u}25^{\rm m}32^{\rm s}1$ \\
outer contact \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4\;28\;22.5$ \\
\end{tabular}
\end{center}

I also observed its culmination with the meridian circle

\medskip
\noindent May 5. R.A.\quad $2^{\rm u}49^{\rm m}50^{\rm s}36$\par
\noindent $\delta+16^{\circ}28^{\prime}43^{\rm s}6$ zero point determined from the nadir.\par
\noindent\hspace*{1em}---\quad ---\quad $44.4$ zero point from $\alpha$ Can. min. with the decl. of $\alpha$ from \textsc{Encke}’s \mbox{I. B.}

\clearpage
%
\pdfbookmark[1]{Opposition of Pallas (1834)}{en-pallas1834}
\clearpage
\hypertarget{native-468-pallas}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XI. No. 262. p. 403. 9 July 1834.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Opposition of \emph{Pallas} in 1834.\end{center}

I received the following observations of Pallas from Councillor \textsc{Gauss} in Göttingen, who made them with the meridian circle. We obtained none here.

\begin{center}
\begin{tabular}{l|l|l}
1834 Feb. 6 & $8^{\rm u}41^{\rm m}47^{\rm s}02$ & $-20^{\circ}44^{\prime}23^{\prime\prime}7$ \\
\hfill 9 & $8\;39\;39.10$ & $-19\;41\;52.9$ \\
\hfill 10 & $8\;38\;57.80$ & $-19\;20\;0.3$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Stellar Occultation at the Göttingen Observatory (1838)}{en-occultation1838}
\clearpage
\hypertarget{native-468-occultation}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XVI. No. 361. p. 5. 18 October 1838.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}\emph{Stellar occultation} observed at the Göttingen Observatory.\end{center}

\begin{center}
\setlength{\tabcolsep}{1pt}
\begin{tabular}{llll}
Ingress of $\chi$ Leonis on 27 June 1838. & $10^{\rm u}9^{\rm m}17^{\rm s}7$ & Mean time & \textsc{Gauss.} \\
 & $10\;9\;16.9$ & --- & \textsc{Goldschmidt.} \\
\end{tabular}
\end{center}

Communicated through the kindness of Councillor and Knight \textsc{Gauss}.
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage
%
\pdfbookmark[1]{Solar Eclipse Observed at Göttingen (15 March 1838)}{en-eclipse1838}
\clearpage
\fancyhead[L]{\small OBSERVATIONS.}
\SourceLeaf{469}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XVI. No. 378. p. 303. 30 May 1839.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

In Göttingen, Councillor \textsc{Gauss} was able to observe only the beginning of this solar eclipse, at
\begin{center}15 March 1838.\quad $3^{\rm u}59^{\rm m}9^{\rm s}6$ mean time.\end{center}
\noindent From the middle of the eclipse onward, clouds hid the Sun.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Occultation of 42 Omega Prime Geminorum (1841)}{en-occultation1841}
\clearpage
\hypertarget{native-469-occultation}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XVIII. No. 430. p. 367. 5 August 1841.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

On 23 May 1841 at Göttingen, Councillor \textsc{Gauss} observed the egress of $42\omega^{\prime}$ Gemin. at $9^{\rm u}32^{\rm m}10^{\rm s}6$ mean time, as poor weather prevented him from observing the ingress. Dr. \textsc{Goldschmidt} observed this egress $0^{\rm s}3$ earlier.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Notice of Goldschmidt’s Comet Observations}{en-goldschmidtobs1842}
\clearpage
\hypertarget{native-469-notice1842}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XX. No. 465. p. 160. 5 January 1842.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

[Communication of the observations that \textsc{Goldschmidt} made of the \emph{comet.}]

\clearpage
%
\pdfbookmark[1]{Notice of Goldschmidt’s Elliptical Elements (1844)}{en-goldschmidtelements1844}
\bigskip
\hypertarget{native-469-notice1844}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXI. No. 494. pp. 221. 222. 18 January 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

[Communication of the comet’s elliptical elements calculated by Dr. \textsc{Goldschmidt}.]

\clearpage
%
\pdfbookmark[1]{Gauss to Schumacher (17 January 1844)}{en-cometletterjan1844}
\clearpage
\hypertarget{native-469-letter}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomisehe Nachrichten. Vol. XXI. No. 495. pp. 235..238. 8 February 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}[\textsc{Gauss} to \textsc{Schumacher.}]\quad Göttingen, 17 January 1844.\end{center}

I enclose an ephemeris of the \emph{comet}, which Dr. \textsc{Goldschmidt} calculated from his second set of elements. I have no doubt that the ephemeris will always make the comet easy to find, unless it grows too faint to be seen.

\Needspace{3\baselineskip}
\SourceLeaf{470}
Dr. \textsc{Goldschmidt} will promptly finish comparing this second set of elements with all the observations that have come to his attention.

My own observation of 11 January reads as follows:
\begin{center}
\begin{tabular}{l|l|l|l}
1844 January 11 & $9^{\rm u}23^{\rm m}41^{\rm s}.8$ & $77^{\circ}8^{\prime}49^{\prime\prime}4$ & ---\quad ---\quad --- \\
 & $9\;23\;47.5$ & ---\quad ---\quad --- & $+3^{\circ}32^{\prime}26^{\prime\prime}7$ \\
\end{tabular}
\end{center}

The declination remains somewhat uncertain. The small difference between the times to which the right ascension and the declination apply arises because the former is based on three observations and the latter on two, and because the third observation, usable only for right ascension, lies \emph{near}, but \emph{not exactly} at, the midpoint between the other two.

I now have the chronometers of a craftsman from Hanover here for testing, but they have been here only 4 or 5 days. Their rate has been exceptionally uniform in that time, although such a short period can tell us little as yet.

Finally, I should mention that my observation of 13 December changed slightly in the new reduction, solely because of an error in the \emph{reduction of the star}. It now reads as follows:
\begin{center}
\begin{tabular}{l|l|l|l}
1842 December 13 & $9^{\rm u}35^{\rm m}15^{\rm s}.9$ & ---\quad ---\quad --- & $+3^{\circ}39^{\prime}28^{\prime\prime}6$ \\
 & $9\;43\;13.7$ & $78^{\circ}45^{\prime}38^{\prime\prime}0$ & ---\quad ---\quad --- \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Schumacher’s Comet Report (17 February 1844)}{en-cometreportfeb1844}
\clearpage
\hypertarget{native-470-report}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXI. No. 496. p. 247. 17 February 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

In a letter of the 16th, Councillor \textsc{Gauss} sent me the following observations of the comet:
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|l|l|l}
1844 January 15 & $8^{\rm u}18^{\rm m}17^{\rm s}8$ mean time & R.A.: $77^{\circ}20^{\prime}59^{\prime\prime}6$ & $\delta$: ---\quad ---\quad --- \\
 & $8\;10\;44.5$\quad --- & R.A.: ---\quad ---\quad --- & $\delta$: $+3^{\circ}49^{\prime}47^{\prime\prime}3$ \\
\end{tabular}
\end{center}

For that day, Dr. \textsc{Goldschmidt} had calculated a star’s position as $78^{\circ}17^{\prime}2^{\prime\prime}3$ $+3^{\circ}51^{\prime}2^{\prime\prime}9$. At $8^{\rm u}18^{\rm m}17^{\rm s}8$ the comet preceded that star by $3^{\prime}34^{\prime\prime}18$, and at $8^{\rm u}10^{\rm m}44^{\rm s}5$ mean time it was $1^{\prime}15^{\prime\prime}6$ farther south. Councillor \textsc{Gauss} considers this observation as good as he could make with the ring micrometer given how faint the comet was, provided, as goes without saying, that the star’s position is well determined.

In a later letter of the 21st, Councillor \textsc{Gauss} kindly sent me the comparison with \textsc{Goldschmidt}’s second set of elements.
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage
%
\pdfbookmark[1]{Observation of the Lunar Eclipse of 31 May 1844 at Göttingen}{en-lunareclipse1844}
\clearpage
\fancyhead[L]{\small OBSERVATIONS.}
\SourceLeaf{471}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXII. No. 506. p. 31. 20 June 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}
Observation of the Lunar Eclipse of 31 May 1844 at Göttingen.\\
The times are in sidereal time.
\end{center}

\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}
\endgroup\end{center}

During totality, the lunar limb away from the centre of the shadow appeared a beautiful light blue, and the rest of the Moon a dark copper red.
\begin{flushright}\textsc{Gauss.}\end{flushright}
\clearpage
%
\pdfbookmark[1]{Observations and Elements of the Comet (1 August 1844)}{en-cometaug1844observations}
\clearpage
\fancyhead[L]{\small COMET.}
\GaussNewcommand{\CometFourSevenTwoDecl}{\hbox{\vrule width0pt height8bp depth0pt\pdfliteral{q 0 g 4.909091 8.000000 m 4.000000 7.090909 l 4.000000 6.909091 l 3.818182 6.727273 l 3.818182 6.545455 l 1.818182 4.545455 l 1.454545 4.545455 l 1.272727 4.363636 l 1.090909 4.363636 l 0.363636 3.636364 l 0.363636 3.454545 l 0.181818 3.272727 l 0.181818 3.090909 l 0.000000 2.909091 l 0.000000 1.636364 l 0.181818 1.454545 l 0.181818 1.272727 l 1.090909 0.363636 l 1.818182 0.363636 l 2.000000 0.181818 l 2.181818 0.181818 l 2.363636 0.363636 l 3.272727 0.363636 l 3.636364 0.727273 l 3.818182 0.727273 l 4.181818 1.090909 l 4.181818 1.818182 l 4.363636 2.000000 l 4.363636 2.181818 l 4.181818 2.363636 l 4.181818 2.545455 l 4.000000 2.727273 l 4.000000 3.090909 l 4.181818 3.272727 l 4.363636 3.272727 l 4.909091 3.818182 l 5.272727 3.818182 l 5.454545 4.000000 l 5.636364 4.000000 l 6.000000 4.363636 l 6.000000 4.545455 l 6.363636 4.909091 l 6.545455 4.909091 l 6.727273 5.090909 l 6.909091 5.090909 l 7.818182 6.000000 l 8.000000 6.000000 l 8.000000 6.181818 l 8.181818 6.363636 l 8.363636 6.363636 l 8.545455 6.545455 l 8.545455 6.727273 l 8.727273 6.909091 l 8.545455 7.090909 l 8.727273 7.272727 l 8.545455 7.454545 l 8.000000 7.454545 l 7.636364 7.818182 l 6.545455 7.818182 l 6.363636 7.636364 l 6.181818 7.818182 l 6.000000 7.818182 l 5.818182 8.000000 l h 1.454545 3.636364 m 1.636364 3.818182 l 2.363636 3.818182 l 2.545455 3.636364 l 2.909091 3.636364 l 3.272727 3.272727 l 3.272727 2.909091 l 3.454545 2.727273 l 3.454545 2.181818 l 3.272727 2.000000 l 3.272727 1.818182 l 3.090909 1.636364 l 3.090909 1.454545 l 2.545455 0.909091 l 1.636364 0.909091 l 1.454545 1.090909 l 1.272727 1.090909 l 0.727273 1.636364 l 0.727273 3.090909 l 1.272727 3.636364 l h 3.272727 5.090909 m 3.454545 5.272727 l 3.636364 5.272727 l 3.818182 5.090909 l 3.818182 4.909091 l 3.272727 4.363636 l 2.909091 4.363636 l 2.727273 4.545455 l 2.727273 4.727273 l 3.090909 5.090909 l h 7.090909 7.272727 m 7.454545 7.272727 l 7.636364 7.090909 l 4.727273 4.181818 l 4.545455 4.181818 l 3.818182 3.454545 l 3.636364 3.454545 l 3.272727 3.818182 l 3.818182 4.363636 l 4.000000 4.363636 l 4.545455 4.909091 l 4.727273 4.909091 l 4.909091 5.090909 l 4.909091 5.272727 l 5.272727 5.636364 l 5.454545 5.636364 l h 5.454545 7.272727 m 5.818182 7.272727 l 6.000000 7.090909 l 4.727273 5.818182 l 4.545455 5.818182 l 4.363636 5.636364 l 4.181818 5.636364 l 4.000000 5.818182 l h f* Q}\kern8.909091bp}}
\GaussNewcommand{\CometFourSevenTwoAR}{\hbox{\vrule width0pt height8bp depth0pt\pdfliteral{q 0 g 5.454545 8.000000 m 5.272727 7.818182 l 4.909091 7.818182 l 4.363636 7.272727 l 4.363636 7.090909 l 1.636364 4.363636 l 1.272727 4.363636 l 1.090909 4.181818 l 0.909091 4.181818 l 0.181818 3.454545 l 0.181818 2.909091 l 0.000000 2.727273 l 0.000000 1.636364 l 0.181818 1.454545 l 0.181818 1.272727 l 1.090909 0.363636 l 1.454545 0.363636 l 1.636364 0.181818 l 2.545455 0.181818 l 2.727273 0.363636 l 3.090909 0.363636 l 3.272727 0.545455 l 3.454545 0.545455 l 4.000000 1.090909 l 4.000000 1.636364 l 4.181818 1.818182 l 4.181818 2.363636 l 4.000000 2.545455 l 4.000000 2.909091 l 4.545455 3.454545 l 4.727273 3.454545 l 5.090909 3.818182 l 5.454545 3.818182 l 6.000000 4.363636 l 6.181818 4.363636 l 6.363636 4.545455 l 6.363636 4.727273 l 6.909091 5.272727 l 7.090909 5.272727 l 7.272727 5.454545 l 7.454545 5.454545 l 7.454545 5.636364 l 8.363636 6.545455 l 8.545455 6.545455 l 8.727273 6.727273 l 8.727273 7.272727 l 8.363636 7.636364 l 8.181818 7.636364 l 8.000000 7.454545 l 7.818182 7.454545 l 7.454545 7.818182 l 6.727273 7.818182 l 4.909091 6.000000 l 4.909091 5.818182 l 4.363636 5.272727 l 4.181818 5.272727 l 3.454545 4.545455 l 3.272727 4.545455 l 2.909091 4.181818 l 2.727273 4.181818 l 2.545455 4.363636 l 2.545455 4.545455 l 3.272727 5.272727 l 3.454545 5.272727 l 4.545455 6.363636 l 4.545455 6.545455 l 5.272727 7.272727 l 5.454545 7.272727 l 5.636364 7.454545 l 5.818182 7.454545 l 6.000000 7.636364 l 6.000000 7.818182 l 5.818182 8.000000 l h 1.636364 3.636364 m 1.818182 3.818182 l 2.545455 3.818182 l 3.454545 2.909091 l 3.454545 2.181818 l 3.272727 2.000000 l 3.272727 1.636364 l 3.090909 1.454545 l 3.090909 1.272727 l 2.727273 0.909091 l 1.454545 0.909091 l 0.545455 1.818182 l 0.545455 2.545455 l 0.727273 2.727273 l 0.727273 2.909091 l 1.454545 3.636364 l h 7.090909 7.090909 m 7.272727 7.272727 l 7.454545 7.272727 l 7.636364 7.090909 l 7.636364 6.909091 l 6.000000 5.272727 l 5.818182 5.272727 l 4.727273 4.181818 l 4.545455 4.181818 l 4.181818 3.818182 l 4.181818 3.636364 l 3.818182 3.272727 l 3.636364 3.272727 l 3.272727 3.636364 l 5.272727 5.636364 l 5.454545 5.636364 l 6.909091 7.090909 l h f* Q}\kern8.909091bp}}

\hypertarget{native-471-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXII. No. 511. pp. 111. 112. 1 August 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Observations and Elements of the \emph{Comet.}\end{center}

Councillor \textsc{Gauss} obtained the following observation of the comet at the Göttingen Observatory under entirely favourable atmospheric conditions:

\Needspace{5\baselineskip}
\SourceLeaf{472}
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 July 23. & $10^{\rm u}\ 46^{\rm m}\ 32^{\rm s}$ mean time & Decl. \CometFourSevenTwoDecl & $=+36^{\circ}\ 29^{\prime}\ 51^{\prime\prime}2$ \\
 & $10\ 56\ 4$\quad --- & R.A. \CometFourSevenTwoAR & $=226\ 7\ 13.8$ \\
\end{tabular}
\end{center}

The right ascension is based on 4 comparisons, and the declination on only one.

\clearpage
%
\pdfbookmark[1]{Notice of Goldschmidt’s Comet Elements (17 August 1844)}{en-cometaug1844notice}
\bigskip
\hypertarget{native-472-notice}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXII. No. 512. pp. 115. 116. 17 August 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

[Communication of the comet’s elements calculated by Dr. \textsc{Goldschmidt}.]

\clearpage
%
\pdfbookmark[1]{Gauss’s Comet Observations of 8 and 10 August 1844}{en-cometaug1844gauss}
\clearpage
\hypertarget{native-472-august}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXII. No. 513. pp. 141..144. 22 August 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 8 Aug. 1844.\end{flushright}

Since the 23rd of last month I have indeed seen the comet briefly on several evenings, but I was only able to obtain another observation yesterday. Clouds returned as early as the third comparison, making further observations impossible. Here is what I obtained, using two stars from \textsc{Bessel}’s zone no. 364 for comparison.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Aug. 7. & $9^{\rm u}\ 16^{\rm m}\ 29^{\rm s}$ mean time & R.A. & $=213^{\circ}\ 52^{\prime}\ 6^{\prime\prime}8$ \\
 & $9\ 24\ 48\mathord{\cdot}$\quad --- & Decl. & $=+24\ 50\ 21.5$ \\
\end{tabular}
\end{center}

{\rightskip=0pt plus 1em By a rough estimate, Dr. \textsc{Goldschmidt}’s parabolic elements give a right ascension $10^{\prime\prime}$ greater and a declination $16^{\prime\prime}$ smaller.\par}

\begin{flushright}Göttingen, 10 Aug. 1844.\end{flushright}

I am sending you another determination of the comet’s position, which I made yesterday evening. I used 2 stars from \textsc{Bessel}’s zone 364 for comparison, the first of which is also in zone 460.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Aug. 9. & $9^{\rm u}\ 36^{\rm m}\ 54^{\rm s}$ mean time & G. R. & $212^{\circ}\ 40^{\prime}\ 23^{\prime\prime}8$ \\
 & $9\ 35\ 8$\quad --- & Decl. & $23\ 18\ 16.6$ \\
\end{tabular}
\end{center}

\textsc{Goldschmidt}’s elements give a right ascension $5^{\prime\prime}$ greater and a declination $16^{\prime\prime}$ smaller.
\clearpage
%
\pdfbookmark[1]{Gauss to Schumacher (18 August 1844)}{en-cometaug18}
\clearpage
\fancyhead[L]{\small COMET.}
\hypertarget{native-472-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXII. No. 514. pp. 165. 166. 18 Aug. 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 18 August 1844.\end{center}

I am sending you a couple more comet observations. The weather has been consistently unfavourable, and even these scant observations were hard to obtain:

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|c|c|c}
1844 & \shortstack{Mean time\\in Göttingen} & Right ascension & \shortstack{Northern\\declination} \\\hline
Aug. 11 & $9^{\rm u}\ 28^{\rm m}\ 16^{\rm s}$ & $211^{\circ}\ 34^{\prime}\ 13^{\prime\prime}6$ & ---\quad ---\quad --- \\
 & $9\ 31\ 48$ & ---\quad ---\quad --- & $21^{\circ}\ 48^{\prime}\ 12^{\prime\prime}6$ \\
17 & $8\ 34\ 23$ & $208\ 42\ 2.3$ & ---\quad ---\quad --- \\
 & $8\ 36\ 8$ & ---\quad ---\quad --- & $17\ 28\ 22.6$ \\
\end{tabular}
\end{center}

\Needspace{6\baselineskip}
\SourceLeaf{473}
On the 11th, I used three stars following the comet for comparison. The second will be the same star as the one listed in \textsc{Bessel}’s zone 460 as follows
\[
\begin{array}{c|c|c|c}
8.\,9 & 4 & 14^{\rm u}\ 7^{\rm m}\ 50^{\rm s}54 & 21^{\circ}\ 50^{\prime}\ 21^{\prime\prime}9
\end{array}
\]
\noindent assuming that the observation was made at the third wire instead of the fourth and that the clock time was therefore printed with the wire interval mistakenly subtracted. My right ascension above rests on this hypothesis, which I have yet to confirm, and on the assumption that the reduction value \textsc{Bessel} used was $15^{\rm s}46$, or that the directly observed time of entry was $14^{\rm u}\ 8^{\rm m}\ 6^{\rm s}0$. If the second star were excluded altogether, the comet’s right ascension would be $4^{\prime\prime}2$ greater and would therefore have to be given as $211^{\circ}\ 34^{\prime}\ 17^{\prime\prime}8$. Dr. \textsc{Goldschmidt}’s parabola still agrees quite well with the observations.

On 17 August, Piazzi XIII. 280 was used for comparison. The right ascension, however, comes from a single comparison.

\clearpage
%
\pdfbookmark[1]{Extracts from Gauss’s September 1844 Comet Letters}{en-cometsep1844}
\clearpage
\hypertarget{native-473-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXII. No. 516. pp. 189..192. 3 October 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}1 September 1844.\end{flushright}

Last night, after a long interruption, I was able to make a couple more comparisons of the comet with neighbouring fixed stars. They could only be used to determine the right ascension

\begin{center}
1844 August 31.\quad $8^{\rm u}\ 25^{\rm m}\ 57^{\rm s}$ mean time\quad R.A. $203^{\circ}\ 45^{\prime}\ 8^{\rm u}3$
\end{center}

Dr. \textsc{Goldschmidt}’s parabola still agrees with it to within one second.

I should also mention that the radius vector still has to be included as a factor in \textsc{Goldschmidt}’s formulas for calculating the coordinates as printed in no. 512 of A. N.

\begin{flushright}Göttingen, Sept. 3.\end{flushright}

I am sending you another comet observation.

\begin{center}
1844 Sept. 2.\quad $8^{\rm u}\ 27^{\rm m}\ 11^{\rm s}$\quad R.A. $=203^{\circ}\ 11^{\prime}\ 0^{\prime\prime}2$\\[2pt]
Decl. $=+7^{\circ}\ 6^{\prime}\ 32^{\prime\prime}1$
\end{center}

It is based on two comparisons with a star of the 9th magnitude from \textsc{Bessel}’s zones 83 and 160 and with the two \textsc{Piazzi} stars XIII, 194 and 208. --- The right ascension of the second star (XIII, 194) gave me some cause for doubt, and it almost seems that the star has a proper motion. The time difference between the second and third stars is given as follows

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
in the Hist. Céleste & $2^{\rm m}\ 26^{\rm s}00$ & \\
in \textsc{Zach}’s catalogue & $2\ 26.11$ & \\
in \textsc{Piazzi}’s cat., 1st ed. & $2\ 26.04$ & each star 4 times \\
\hphantom{in \textsc{Piazzi}’s cat., }2nd ed. & $2\ 26.31$ & each star observed 10 times \\
in \textsc{Bessel}’s zone 160. & $2\ 27.00$ & \\
my two transits give & $2\ 27.64$ & \\
\end{tabular}
\end{center}

\Needspace{6\baselineskip}
\SourceLeaf{474}
The difference therefore seems to be increasing, even though the annual precession for XIII. 208 is a couple of hundredths of an arcsecond smaller than for XIII, 194. --- To determine the comet’s position above, I used only \textsc{Bessel}’s observations of the three stars and took the mean of all the results. If I excluded the result from XIII, 194 when determining the right ascensions, I would obtain
\[
203^{\circ}\ 10^{\prime}\ 57^{\prime\prime}2
\]
\noindent Refraction, incidentally, was carefully taken into account in the reduction. --- \textsc{Goldschmidt}’s parabola still gives a good right ascension, but the declination it gives is 1 minute too small.

\begin{flushright}Göttingen, Sept. 6.\end{flushright}

Yesterday I observed the comet again, but I was able to observe only one transit, which could be used only for the \emph{declination}. The result observed with the right ascension taken into account was

\begin{center}
1844 Sept. 5.\quad $7^{\rm u}\ 56^{\rm m}\ 56^{\rm s}$ mean time\quad Decl. of comet $+5^{\circ}\ 21^{\prime}\ 20^{\prime\prime}2$
\end{center}

\textsc{Goldschmidt}’s parabola gives $1^{\prime}\ 5^{\prime\prime}$ less.

\begin{flushright}Göttingen, Sept. 8.\end{flushright}

Today I am sending you my comet observation from the day before yesterday:

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
1844 Sept. 6. & $8^{\rm u}\ 1^{\rm m}\ 53^{\rm s}$ & Right ascension $202^{\circ}\ 7^{\prime}\ 6^{\prime\prime}7$ \\
 & $8\ 8\ 7$ & Northern declination $4\ 46\ 25.6$ \\
\end{tabular}
\end{center}

The right ascension is based on four comparisons and the declination on two.

Last night the sky was overcast.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\clearpage
%
\pdfbookmark[1]{Gauss’s Letters on De Vico’s Comet (October and November 1844)}{en-cometdevico}
\clearpage
\fancyhead[L]{\small COMET.}
\hypertarget{native-474-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXII. No. 521. pp. 277. 278. 28 November 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 15 October and 11 November 1844.\end{flushright}

On 6 October I made a couple of comparisons of the \emph{comet} with Ceti 200 \textsc{Bode}. Only the right ascension can be derived with certainty from them.

\begin{center}
1844 October 6.\quad $10^{\rm u}\ 40^{\rm m}\ 32^{\rm s}$ mean time\quad R.A. $18^{\circ}\ 50^{\prime}\ 51^{\prime\prime}1$
\end{center}

For the stars with which I compared the comet on 14 October, I take the following apparent positions on the day of observation, based on the various more recent meridian observations:

\begin{center}
\setlength{\tabcolsep}{3pt}

\end{center}
\noindent On this basis I find the comet’s position to be

\begin{center}
\setlength{\tabcolsep}{3pt}
%
\end{center}

\Needspace{7\baselineskip}
\SourceLeaf{475}
Dr. \textsc{Goldschmidt} has calculated the following elliptic elements for the comet:

\begin{center}
Passage through perihelion 1844 Sept. 2.49152 mean Berlin time.
\end{center}
{\small
\setlength{\arraycolsep}{2.5pt}
\[
\left.%
\end{center}

The sidereal period that follows from these elements is 2400.339 days. The elements reproduce exactly the 3 observations on which they are based (Aug. 23, Sept. 21, Oct. 15). Dr. \textsc{Goldschmidt} will soon compare all the observations that have become known with these elements. For now he has compared the three observations of 14 Oct., 1 Nov. and 2 Nov., obtaining the following differences:

\begin{center}
%
\end{center}

The following ephemeris was calculated from these elements.

\clearpage
%
\pdfbookmark[1]{Schumacher’s Report on d’Arrest’s Comet (January 1845)}{en-cometdarrest}
\clearpage
\hypertarget{native-475-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Vol. XXII. No. 526. pp. 353. 354. 25 January 1845.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

On the 11th, Mr \textsc{Petersen} compared the comet with two stars from the Hist. Cél., pp. 237 and 295, for which he assumed the following apparent positions at the time of observation

\begin{center}
\begin{tabular}{rr}
$19^{\rm u}\ 21^{\rm m}\ 2^{\rm s}85$ & $+42^{\circ}\ 1^{\prime}\ 5^{\prime\prime}1$ \\
$22\ 20.95$ & $41\ 55\ 11.8$ \\
\end{tabular}
\end{center}
\noindent He found:

\begin{center}
Jan. 11.\quad $9^{\rm u}\ 16^{\rm m}\ 7^{\rm s}$ Altona mean time\quad $289^{\circ}\ 37^{\prime}\ 35^{\prime\prime}6$\quad $+41^{\circ}\ 58^{\prime}\ 40^{\prime\prime}7$.
\end{center}

From two comparisons with the same stars, Councillor \textsc{Gauss} found

\begin{center}
\begin{tabular}{lll}
Jan. 11. & $5^{\rm u}\ 35^{\rm m}\ 19^{\rm s}2$ Göttingen mean time & $+41^{\circ}\ 54^{\prime}\ 40^{\prime\prime}2$ \\
 & $5\ 39\ 29.0$ & R.A. $289^{\circ}\ 41^{\prime}\ 47^{\prime\prime}6$ \\
\end{tabular}
\end{center}

The declination is based on the second star alone and the right ascension on the mean of the two. Councillor \textsc{Gauss} would like the positions of the stars now to be determined at lower culmination.

As I finish this article, I receive another Göttingen observation from Councillor \textsc{Gauss}, the following elements from Mr \textsc{Rümker}, and an improvement of his earlier orbit from Mr \textsc{Sievers}. Mr \textsc{Rümker} would have supplied his elements sooner had his duties at the Navigation School, where he could use more help, not taken up almost all his time at present.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
1845 Jan. 12. & $5^{\rm u}\ 51^{\rm m}\ 11^{\rm s}0$ Göttingen mean time & R.A. $289^{\circ}\ 14^{\prime}\ 45^{\prime\prime}5$ \\
 & $5\ 54\ 59.5$ & Decl. $42\ 22\ 15.4$ N. \\
\end{tabular}
\end{center}

\Needspace{7\baselineskip}
\SourceLeaf{476}
For comparison, 3 stars were used. Their positions for the day of observation, derived from the Hist. Cél., are as follows:

\begin{center}
\begin{tabular}{rr}
$288^{\circ}\ 54^{\prime}\ 5^{\prime\prime}4$ & $+42^{\circ}\ 15^{\prime}\ 49^{\prime\prime}7$ \\
$289\ 1\ 5.6$ & $42\ 23\ 59.7$ \\
$290\ 7\ 35.2$ & $42\ 29\ 48.2$ \\
\end{tabular}
\end{center}

The last of these stars is plotted considerably too far north on \textsc{Harding}’s chart.
\begin{flushright}\textsc{Schumacher}.\end{flushright}
\clearpage
%
\pdfbookmark[1]{Meridian Observation of Colla’s Comet}{en-cometcolla}
\clearpage
\fancyhead[L]{\small COMET.}
\hypertarget{native-476-middle}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Vol. XXIII. No. 543. pp. 225. 226. 7 August 1845.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Meridian Observation at Göttingen of the Comet Discovered by Mr \textsc{Colla}.\end{center}

Privy Councillor \textsc{Gauss} kindly sent me the following observation of the comet, made at lower culmination with the Göttingen meridian circle.

\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{l|r|r|r}
 & Mean time & R.A. & Northern decl. \\
\hline
1845 June 12 & $13^{\rm u}\ 12^{\rm m}\ 59^{\rm s}9$ & $99^{\circ}\ 26^{\prime}\ 5^{\prime\prime}4$ & $43^{\circ}\ 56^{\prime}\ 53^{\prime\prime}6$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher}.\end{flushright}

\clearpage
%
\pdfbookmark[1]{First Observations of Le Verrier’s Planet}{en-leverrierfirst}
\clearpage
\fancyhead[L]{\small NEPTUNE.}
\hypertarget{native-476-planet}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Vol. XXV. No. 581. Supplement. p. 82. 22 October 1846.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}First Observations of \textsc{Le Verrier}’s Planet.\end{center}

Privy Councillor \textsc{Gauss} sent me the following meridian observations.

\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{lr|r|r|r}
\multicolumn{2}{l|}{} & Mean time in Göttingen & & \\
\hline
Sept. & 27 & $9^{\rm u}\ 27^{\rm m}\ 57^{\rm s}1$ & $328^{\circ}\ 14^{\prime}\ 35^{\prime\prime}8$ & $-13^{\circ}\ 25^{\prime}\ 54^{\prime\prime}0$ \\
Oct. & 6 & $8\ 51\ 56.5$ & $5\ 12.6$ & $-\phantom{13^{\circ}\ }29\ 6.0$ \\
 & 10 & $8\ 35\ 58.8$ & $1\ 40.7$ & $-\phantom{13^{\circ}\ }30\ 17.8$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher}.\end{flushright}

\clearpage
%
\pdfbookmark[1]{Gauss to Schumacher on Le Verrier’s Planet (22 October 1846)}{en-leverrierletter}
\clearpage
\hypertarget{native-476-letter}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXV. No. 582. p. 95. 5 November 1846.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 22 October 1846.\end{flushright}

Last night I observed \textsc{Le Verrier}’s planet with the meridian circle, and I hasten to send you the result:

\begin{center}
1846 Oct. 21.\quad $7^{\rm u}\ 52^{\rm m}\ 13^{\rm s}7$\par
R.A. $=327^{\circ}\ 54^{\prime}\ 7^{\prime\prime}8$\qquad Decl. $-13^{\circ}\ 32^{\prime}\ 50^{\prime\prime}1$
\end{center}

All the observations still agreed very well with a circular orbit.
\clearpage
%
\pdfbookmark[1]{Gauss to Schumacher on the Nadir Point (31 October 1846)}{en-nadir}
\clearpage
\fancyhead[L]{\small NADIR POINT.}
\SourceLeaf{477}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXV. No. 579. pp. 43. 44. 10 December 1846.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 31 October 1846.\end{flushright}

When determining the nadir point from the image of the wires reflected by the mercury horizon, one particularly wants the field of view to be lit somewhat uniformly. Previously, this had never been the case when using a lamp. All that appeared was a somewhat indistinct image of the flame in an otherwise extremely dim field.

I used to get around this by screwing the eyepiece a little to one side, so that the middle wire appeared off centre, with roughly enough shift to bring the next wire to the centre of the field of view. This had the advantage that the image of the flame no longer interfered much with the observations. It worked better than with the eyepiece centred, but still fell short of what one might wish for. It was therefore only a palliative. The following remedy gets to the root of the problem.

\begin{center}
\begingroup
\setlength{\unitlength}{1bp}

\endgroup

\end{center}

Experiments soon convinced me that the indistinct image of the flame arises solely from the reflection of the flame by lens B. But this image does nothing at all to make the wires or their image reflected by the mercury visible. It only makes them much harder to see. So I remove lens B altogether. The eyepiece then gives somewhat less magnification, to be sure, but still enough, and produces splendidly sharp images. The eyepiece I use on the meridian circle, for example, magnifies 134 times with A and B and 96 times with A alone.

This gives me a small but still adequate, uniformly lit field, whether I use a lamp or daylight (in the latter case, perhaps with nothing more than a piece of mirror held in the hand). The essential point is that there must be no glass between the mirror inclined at $45^{\circ}$ and the system of wires.
\clearpage
%
\pdfbookmark[1]{Gauss’s Meridian Observations of Neptune (August 1847)}{en-neptune1847}
\clearpage
\fancyhead[L]{\small NEPTUNE.}
\hypertarget{native-477-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVI. No. 610. pp. 153. 154. 30 August 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 15 Aug. 1847.\end{flushright}

Meridian-circle observations of Neptune by \textsc{Gauss}.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r}
 & Mean time & Right ascension & Declination \\\hline
1847 Aug. 12 & $12^{\rm u}\ 43^{\rm m}\ 5^{\rm s}9$ & $331^{\circ}\ 34^{\prime}\ 57^{\prime\prime}1$ & $-12^{\circ}\ 18^{\prime}\ 12^{\prime\prime}1$ \\
\hfill 13 & $12\ 39\ 3.8$ & $331\ 33\ 27.0$ & $-12\ 18\ 44.6$ \\
\hfill 14 & $12\ 35\ 1.3$ & $331\ 31\ 50.1$ & $-12\ 19\ 19.5$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauss’s Observations of Iris (September 1847)}{en-iris1847}
\clearpage
\fancyhead[L]{\small IRIS.}
\SourceLeaf{478}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Nachrichten der Königl. Gesellsch. d. Wiss. zu Göttingen. No. 11. 13 September 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

I first learned from a Paris newspaper dated 16 August that Mr \textsc{Hind} had discovered a new planet in London on 13 August. On the strength of that report I observed it on the meridian on 21 August. Since the report had given only two positions an hour apart, there was at first some uncertainty about its identity. This was soon dispelled when further English observations from 14 and 15 August arrived. Since then I have observed the planet, which, as is well known, has been named Iris, with the meridian circle on every evening the weather has allowed. I have obtained the following positions so far.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|r|r|r}
\multicolumn{2}{c|}{1847} & \shortstack{Mean time\\in Göttingen} & \shortstack{Right\\ascension} & \shortstack{Southern\\declination} \\\hline
August & 21 & $9^{\rm u}\ 52^{\rm m}\ 54^{\rm s}1$ & $297^{\circ}\ 47^{\prime}\ 20^{\prime\prime}8$ & $13^{\circ}\ 42^{\prime}\ 19^{\prime\prime}9$ \\
 & 28 & $9\ 21\ 16.6$ & $296\ 45\ 38.2$ & $13\ 54\ 47.9$ \\
 & 29 & $9\ 16\ 53.3$ & $296\ 38\ 46.6$ & $13\ 56\ 34.2$ \\
Sept. & 4 & $8\ 51\ 12.0$ & $296\ 7\ 14.1$ & $14\ 6\ 3.8$ \\
 & 6 & $8\ 42\ 54.5$ & $296\ 0\ 46.5$ & $14\ 8\ 56.1$ \\
\end{tabular}
\end{center}

In these observations (with atmospheric conditions generally less than favourable), the planet appeared only as bright as a star of the 9th magnitude.

As soon as the observation of 28 August had been reduced, Professor \textsc{Goldschmidt} set about calculating the elliptic elements. He based them on my two observations of 21 and 28 August and one made in Cambridge by Mr \textsc{Challis} on 14 August. The following are his results.

\begin{center}
\small
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{llr}
\multicolumn{2}{l}{\shortstack[l]{Mean anomaly 1847 August 14. $0^{\rm u}$,\\Mean Göttingen time}} & $288^{\circ}\ 53^{\prime}\ 21^{\prime\prime}9$ \\
Longitude of perihelion & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $44\ 6\ 49.3$ \\
Longitude of the ascending node & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} & $260\ 27\ 58.8$ \\
\multicolumn{3}{l}{both reckoned from the apparent equinox of 14 August} \\
Mean daily sidereal motion & \mbox{.\ .\ .\ .\ .\ .\ .} & $982^{\prime\prime}5907$ \\
Logarithm of the semimajor axis & \mbox{.\ .\ .\ .\ .\ .\ .\ .} & $0.3717560$ \\
Eccentricity & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $0.2135543$ \\
Inclination of the orbit & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $5^{\circ}\ 29^{\prime}\ 55^{\prime\prime}8$ \\
\end{tabular}
\end{center}

Mr \textsc{Gould} of Boston, who is pursuing his astronomical studies here with great zeal, has likewise calculated an elliptic orbit from the same observations. It differs little from the one given above and also still agrees very well with the later observations made so far.

Two conclusions can already be drawn from this. First, it is now certain that Iris is a planet and that its orbit, like those of Ceres, Pallas, Juno, Vesta, Astraea and Hebe, lies between the orbits of Mars and Jupiter. Second, the planet will probably be considerably brighter at its apparition in 1848 than it is this year.

\noindent Göttingen, 7 September 1847.\hfill\textsc{Gauss}.
\clearpage
%
\pdfbookmark[1]{Gauss’s Meridian Observations of Iris and Neptune}{en-irisneptune611}
\clearpage
\fancyhead[L]{\small IRIS.}
\SourceLeaf{479}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVI. No. 611. pp. 173. 174. 16 Sept. 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[Meridian-circle observations by \textsc{Gauss}.]\end{center}

\begin{center}
\small
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrll@{}}
Iris: 1847 Aug. 21. & $9^{\rm u}\ 52^{\rm m}\ 54^{\rm s}1$ Göttingen mean time & $297^{\circ}\ 47^{\prime}\ 20^{\prime\prime}8$ & $-13^{\circ}\ 42^{\prime}\ 20^{\prime\prime}4$ \\
\end{tabular}
\end{center}

The timings at the individual wires did not agree particularly well because the object was hard to see through passing clouds. Immediately afterward the clouds spread still farther, so that the culmination of $\alpha$ Capricorni could not be observed.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
Neptune 1847 Aug. 17. & $12^{\rm u}\ 22^{\rm m}\ 55^{\rm s}2$ & $331^{\circ}\ 27^{\prime}\ 14^{\prime\prime}1$ & $-12^{\circ}\ 21^{\prime}\ 5^{\prime\prime}0$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauss’s Meridian Observations of Iris (September 1847)}{en-iris613}
\clearpage
\hypertarget{native-479-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVI. No. 613. pp. 193..208. 14 October 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[Meridian-circle observations of \emph{Iris} by \textsc{Gauss}.]\end{center}
\begin{flushright}Göttingen, 5 Sept. 1847.\end{flushright}

Mr \textsc{Gould} has just sent me the elements derived from my observations of Iris on 21 and 28 August, together with the Cambridge observation of the 14th, and I hasten to pass them on to you. --- --- --- ---

Last night I made another observation of Iris with the meridian circle.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
 & Göttingen mean time & R.A. & Declination \\\hline
1847 Sept. 4 & $8^{\rm u}\ 51^{\rm m}\ 12^{\rm s}0$ & $296^{\circ}\ 7^{\prime}\ 14^{\prime\prime}1$ & $-14^{\circ}\ 6^{\prime}\ 3^{\prime\prime}8$ \\
\hfill 6 & $8\ 42\ 54.5$ & $296\ 0\ 46.5$ & $-14\ 8\ 56.1$ \\
\hfill 10 & $8\ 26\ 43.6$ & $295\ 53\ 59.8$ & $-14\ 13\ 59.5$ \\
\end{tabular}
\end{center}

The planet appeared fainter in this observation than in any earlier one. The wires remained quite indistinct if the planet was to be visible. The state of the air may have had much to do with this, for although the sky was completely clear of clouds, all the stars appeared (to the naked eye) in a dim, hazy light.

\begin{center}
\begin{tabular}{l|r|r|r}
Sept. 12 & $8^{\rm u}\ 18^{\rm m}\ 50^{\rm s}5$ & $295^{\circ}\ 53^{\prime}\ 37^{\prime\prime}8$ & $-14^{\circ}\ 16^{\prime}\ 16^{\prime\prime}3$ \\
\end{tabular}
\end{center}

The air was more favourable that evening than on the 10th. On the 13th, however, Iris was just visible only in the completely darkened field, and observation was impossible. The preceding star of magnitude 7. 8., about $1^{\rm m}\ 40^{\rm s}$ ahead and on nearly the same parallel, could still be observed with only scant illumination.

\begin{center}
\begin{tabular}{l|r|r|r}
Sept. 19 & $7^{\rm u}\ 52^{\rm m}\ 19^{\rm s}9$ & $296^{\circ}\ 8^{\prime}\ 51^{\prime\prime}1$ & $-14^{\circ}\ 22^{\prime}\ 30^{\prime\prime}0$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Iris observations in October 1847}{en-irisoctober}
\clearpage
\fancyhead[L]{\small IRIS.}
\SourceLeaf{480}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVI. No. 616. pp. 241 and 255. 8 November 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[\textsc{Gauss} to \textsc{Schumacher}.]\quad Göttingen, 11 October 1847.\end{center}

After a break of three full weeks, I can send you another meridian observation of \emph{Iris} today after all. The planet, however, was very difficult to observe because it was so faint.

\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{1847 Oct. 10.\quad $6^{\rm u}\ 42^{\rm m}\ 2^{\rm s}6$ mean time} \\
R.A. & $299^{\circ}\ 13^{\prime}\ 32^{\prime\prime}7$ \\
Southern decl. & $14^{\circ}\ 19^{\prime}\ 38^{\prime\prime}6$ \\
\end{tabular}
\end{center}

\textsc{Goldschmidt}’s elements still agree very well. I was able to observe only the end of the \emph{solar eclipse}.

\begin{center}
1847 Oct. 8.\quad $21^{\rm u}\ 39^{\rm m}\ 33^{\rm s}7$ Mean time.\\
Professor \textsc{Goldschmidt} $2^{\rm s}4$ later.
\end{center}

I also recorded the ingress of a spot, that is, the beginning of ingress, or first contact, at $19^{\rm u}\ 3^{\rm m}\ 40^{\rm s}8$, but the air was shimmering so strongly that it was much harder to see clearly. Professor \textsc{Goldschmidt} had $3^{\rm s}7$ less.

In a later letter the Privy Councillor added the following meridian observations of \emph{Iris}:

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1847 & Mean time & Right ascension & Southern decl. \\\hline
October 11 & $6^{\rm u}\ 39^{\rm m}\ 0^{\rm s}6$ & $299^{\circ}\ 27^{\prime}\ 3^{\prime\prime}6$ & $14^{\circ}\ 18^{\prime}\ 39^{\prime\prime}3$ \\
\hfill 13 & $6\ 33\ 1.5$ & $299\ 55\ 18.2$ & $14\ 16\ 11.0$ \\
\hfill 14 & $6\ 30\ 4.2$ & $300\ 9\ 59.4$ & $14\ 14\ 44.5$ \\
\end{tabular}
\end{center}

\clearpage
\hypertarget{native-480-october21}{}
\begin{center}[\textsc{Gauss} to \textsc{Schumacher}.]\quad Göttingen, 21 October 1847.\end{center}

I can send you three more meridian observations of \emph{Iris}. I am also giving the observations of the 13th and 14th again here, because the new determinations of the nadir have slightly changed the declinations, and I do not know whether that change had already been applied to the numbers I sent you earlier. The figures for the 10th and 11th are unaffected.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1847 & Mean time & Right ascension & Southern decl. \\\hline
October 13 & $6^{\rm u}\ 33^{\rm m}\ 1^{\rm s}5$ & $299^{\circ}\ 55^{\prime}\ 18^{\prime\prime}1$ & $14^{\circ}\ 16^{\prime}\ 11^{\prime\prime}4$ \\
\hfill 14 & $6\ 30\ 4.2$ & $300\ 9\ 59.4$ & $14\ 14\ 45.1$ \\
\hfill 15 & $6\ 27\ 8.2$ & $300\ 25\ 1.5$ & $14\ 13\ 17.2$ \\
\hfill 16 & $6\ 24\ 13.9$ & $300\ 40\ 27.1$ & $14\ 11\ 50.3$ \\
\hfill 17 & $6\ 21\ 20.8$ & $300\ 56\ 12.1$ & $14\ 10\ 9.1$ \\
\end{tabular}
\end{center}

Since then it has always been overcast around the time of culmination. I regretted this all the more because it has prevented me from seeing the planet in very close conjunction with a star of the 9th magnitude from \textsc{Bessel}’s zones (20, 101 \textsc{Weisse} — on the 18th the planet must have come within almost half a minute of that star). Apart from that, the planet has always been very difficult to observe because it is so faint, but I cannot say that the closeness of the Moon on the 17th made observing any harder than it had been on the earlier evenings.
\clearpage
%
\pdfbookmark[1]{Flora observations of December 1847}{en-flora622}
\clearpage
\fancyhead[L]{\small FLORA.}
\SourceLeaf{481}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVI. No. 622. p. 352. 10 January 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

I have received the following observations of \emph{Flora}, made with the Göttingen meridian circle, from Privy Councillor \textsc{Gauss}.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r r r|r|r}
Dec. 10 & $11^{\rm u}$ & $11^{\rm m}$ & $4^{\rm s}0$ & $66^{\circ}\ 47^{\prime}\ 26^{\prime\prime}2$ & $+14^{\circ}\ 22^{\prime}\ 50^{\prime\prime}1$ \\
\hfill 11 & & $6$ & $7.9$ & $66\ 32\ 5.4$ & $14\ 25\ 42.6$ \\
\hfill 12 & & $1$ & $11.0$ & $66\ 16\ 59.9$ & $14\ 28\ 40.0$ \\
\end{tabular}
\end{center}

Privy Councillor \textsc{Gauss} notes that the R.A. on the 10th is somewhat less reliable than on the 11th, and that Flora appears much brighter than Iris. The observations could be made with full illumination, and the planet is a fine sight above $\rho$ Tauri, which, a few minutes farther north, followed it by $7^{\rm s}$.

\clearpage
%
\pdfbookmark[1]{Flora observation of 3 January 1848}{en-flora623}
\clearpage
\hypertarget{native-481-january4}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVI. No. 623. p. 367. 17 January 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[\textsc{Gauss} to \textsc{Schumacher}.]\quad Göttingen, 4 January 1848.\end{center}

After a long interruption, the sky cleared yesterday, though only briefly. This allowed me to make another meridian observation of \emph{Flora}, which I give you here.

\begin{center}
Observation of Flora.\\[3pt]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 & Göttingen mean time & Right ascension & Declination \\\hline
January 3 & $9^{\rm u}\ 20^{\rm m}\ 4^{\rm s}2$ & $62^{\circ}\ 37^{\prime}\ 13^{\prime\prime}8$ & $+15^{\circ}\ 59^{\prime}\ 24^{\prime\prime}6$ \\
\end{tabular}
\end{center}

Professor \textsc{Goldschmidt}’s elements differ from this (according to his calculation) by

\begin{center}
$+18^{\prime\prime}2$ in right ascension.\qquad $+2^{\prime\prime}4$ in declination.
\end{center}

\clearpage
%
\pdfbookmark[1]{Flora observation of 5 January 1848}{en-flora625}
\clearpage
\hypertarget{native-481-january10}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVII. No. 625. pp. 13..16. 29 January 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[\textsc{Gauss} to \textsc{Schumacher}.]\quad Göttingen, 10 January 1848.\end{center}

I observed Flora on the meridian on the 5th.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 January 5 & $9^{\rm u}\ 11^{\rm m}\ 44^{\rm s}8$ & $62^{\circ}\ 30^{\prime}\ 18^{\prime\prime}1$ & $+16^{\circ}\ 9^{\prime}\ 45^{\prime\prime}2$ \\
\end{tabular}
\end{center}

The discrepancy in \textsc{Goldschmidt}’s elements is $+16^{\prime\prime}4$, $+3^{\prime\prime}5$. On the 3rd I found Flora considerably fainter than in December of last year, but still bright enough that it would probably have stood almost full illumination. On the 5th I had to dim the illumination considerably. In fact, the planet could scarcely stand even low field illumination. I attributed this to the state of the air, since the fixed stars also gave very indistinct and unsteady images. In any case, the observation on the 5th is less accurate than the one on the 3rd.
\clearpage
%
\pdfbookmark[1]{Graham’s planet, 22 May 1848}{en-graham639}
\clearpage
\fancyhead[L]{\small GRAHAM'S PLANET.}
\SourceLeaf{482}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVII. No. 639. pp. 235. 236. 10 June 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen 1848 May\raisebox{.35ex}{,} 22.\end{flushright}

I observed the new planet with the meridian circle on the very day I received your notice, and again two days later. The first time the planet was very faint. The second time, when the air was filled with smoke from the moors, it was so faint that little confidence can be placed in the observation. Even so, I give both observations here.

\begin{center}
\textsc{Graham}’s planet.\\[3pt]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 & Göttingen mean time & R.A. & Decl. \\\hline
May 9 & $11^{\rm u}\ 31^{\rm m}\ 3^{\rm s}95$ & $220^{\circ}\ 38^{\prime}\ 6^{\prime\prime}6$ & $-11^{\circ}\ 57^{\prime}\ 48^{\prime\prime}2$ \\
\hfill 11 & $11\ 21\ 14.7$ & $220\ 8\ 40.5$ & $-11\ 53\ 10.3$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Graham’s planet, 4 June 1848}{en-graham641}
\clearpage
\hypertarget{native-482-june4}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVII. No. 641. pp. 265. 266. 29 June 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 4 June 1848.\end{flushright}

I can add only one more observation of \textsc{Graham}’s planet to the two I sent you on 22 May. This one, too, was made with the meridian circle:

\begin{center}
1848 May 24.\quad $10^{\rm u}\ 18^{\rm m}\ 39^{\rm s}0$ mean time\\
R.A. $217^{\circ}\ 15^{\prime}\ 58^{\prime\prime}8$\qquad Decl. $11^{\circ}\ 29^{\prime}\ 29^{\prime\prime}65$ south.
\end{center}

If anything, the planet was even harder to observe than on the 11th. But the time interval had now nearly doubled, so immediately afterward I asked Professor \textsc{Goldschmidt} to calculate the orbit again. The following elements are the result:

\begin{center}
\textsc{Graham}’s planet.\\[3pt]
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoch, mean longitude 1848 May 1. $0^{\rm u}$ Berlin mean time \mbox{.\ .} & $215^{\circ}\ 23^{\prime}\ 57^{\prime\prime}6$ \\
Perihelion \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $71\ 41\ 23.9$ \\
Ascending node \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $68\ 29\ 31.5$ \\
\multicolumn{2}{l}{\quad All three reckoned from the mean equinox of 1848 May 1.} \\
Inclination of the orbit \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $5\ 35\ 23.2$ \\
Eccentricity angle \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $7\ 6\ 17.7$ \\
Logarithm of the semimajor axis \mbox{.\ .\ .\ .\ .\ .\ .} & $0.3776396$ \\
Mean daily sidereal motion \mbox{.\ .\ .\ .\ .\ .} & $962^{\prime\prime}8247$ \\
\end{tabular}
\end{center}

These elements were based on \textsc{Graham}’s observation of 26 April, the Berlin observation of 11 May and my own of 24 May. Professor \textsc{Goldschmidt} has compared these elements with all the meridian observations that have come to my attention so far. I enclose this comparison on a separate sheet. My observations with the meridian circle have come to a halt because the instrument has now been taken down so it can be altered.
\clearpage
%
\pdfbookmark[1]{Hind’s star, 19 August 1848}{en-hind650}
\clearpage
\fancyhead[L]{\small HIND’S STAR. PARTHENOPE. VICTORIA.}
\SourceLeaf{483}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXVIII. No. 650. p. 23. 2 November 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 19 August 1848.\end{flushright}

It was only at the end of July that I was able to set up the meridian circle again. I took the opportunity to observe \textsc{Hind}’s star on the meridian while it was still possible. My observation gave:

\begin{center}
1848 July 30.\quad R.A. $16^{\rm u}\ 51^{\rm m}\ 1^{\rm s}77$\\
Southern decl. $12^{\circ}\ 39^{\prime}\ 10^{\prime\prime}6$
\end{center}

Professor \textsc{Goldschmidt} had already determined the mean position from earlier observations

\begin{center}
for 1848 Jan. 1.\quad R.A. $16^{\rm u}\ 50^{\rm m}\ 59^{\rm s}06$\\
Decl. $-12^{\circ}\ 39^{\prime}\ 17^{\prime\prime}3$
\end{center}

and has now compared all the observations that have come to our attention with it; \mbox{---\quad---\quad---}

\clearpage
%
\pdfbookmark[1]{Observations of Parthenope}{en-parthenope719}
\clearpage
\hypertarget{native-483-parthenope}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXX. No. 719. p. 374. 20 June 1850.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Observations and elements of Parthenope.\end{center}

Privy Councillor \textsc{Gauss} observed Parthenope with the meridian circle at the Göttingen Observatory,

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
 & Mean time & R.A. & Southern decl. \\\hline
May 31 & $10^{\rm u}\ 27^{\rm m}\ 38^{\rm s}$ & $225^{\circ}\ 52^{\prime}\ 38^{\prime\prime}4$ & $9^{\circ}\ 48^{\prime}\ 3^{\prime\prime}7$ \\
\end{tabular}
\end{center}

The air was somewhat hazy in the layers nearer the horizon, and with the wires at their faintest illumination the crossings were hard to make out.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
June 2 & $10^{\rm u}\ 18^{\rm m}\ 1^{\rm s}6$ & $225^{\circ}\ 30^{\prime}\ 3^{\prime\prime}6$ & $9^{\circ}\ 45^{\prime}\ 59^{\prime\prime}8$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Observations of Victoria, 31 October 1850}{en-victoria740}
\clearpage
\hypertarget{native-483-victoria}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXXI. No. 740. p. 305. 22 Nov. 1850.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 31 October 1850.\end{flushright}

I am sending you, my dearest friend, my three meridian observations of \emph{Victoria}. Apart from the difficulty of observing in even a dimly lit field, their precision is somewhat impaired because in each case the reduction elements could be obtained only from more distant observations.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r}
1850 & Göttingen mean time & Right ascension & Declination \\\hline
Sept. 30 & $10^{\rm u}\ 54^{\rm m}\ 19^{\rm s}7$ & $352^{\circ}\ 52^{\prime}\ 43^{\prime\prime}4$ & $11^{\circ}\ 16^{\prime}\ 48^{\prime\prime}3$ N. \\
Oct. 12 & $10\ 0\ 49.7$ & $351\ 17\ 39.6$ & $9\ 5\ 23.0$ \\
\hfill 20 & $9\ 27\ 25.9$ & $350\ 48\ 27.6$ & $7\ 45\ 38.6$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Solar eclipse of 28 July 1851}{en-eclipse771}
\clearpage
\fancyhead[L]{\small SOLAR ECLIPSE. PSYCHE.}
\SourceLeaf{484}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXXIII. No. 771. p. 47. 28 August 1851.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Observation of the \emph{solar eclipse} of 28 July 1851 at the Göttingen Observatory.\end{center}

\begin{center}
\begin{tabular}{lrl}
Beginning & $2^{\rm u}\ 53^{\rm m}\ 37^{\rm s}4$ & \textsc{Gauss} \\
 & \mbox{---\quad---}\quad $39.4$ & \textsc{Westphal} \\
 & \mbox{---\quad---}\quad $40.4$ & \textsc{Klinkerfues} \\
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{lrl}
End & $5^{\rm u}\ 0^{\rm m}\ 0^{\rm s}6$ & \textsc{Gauss} \\
 & \mbox{---\quad---}\quad $1.6$ & \textsc{Westphal} \\
 & \mbox{---\quad---}\quad $2.6$ & \textsc{Klinkerfues} \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Elements and orbit of Psyche}{en-psyche818}
\clearpage
\hypertarget{native-484-psyche}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Vol. XXXV. No. 818. p. 17. 27 July 1852.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Elements of \emph{Psyche}, with remarks on determining the orbit of this planet.\end{center}

Because the inclination of Psyche’s orbit is so very small, three observations are quite unsuitable for determining its orbit precisely. The elements that several people obtained this way confirm this as well. I therefore arranged for Mr \textsc{Klinkerfues} to base a new determination on four positions, using the method developed in the Th. M. C. C., which seems to have been used little, if at all, so far. I enclose his elements here, together with a comparison with all the observations that have come to our attention.

The close agreement with \textsc{Hind}’s estimate of 29 January is interesting. It leaves no room for further doubt that the star \textsc{Hind} saw then is the same as the planet discovered by \textsc{Gasparis} 7 weeks later. If Mr \textsc{Hind} were willing to give more details about his record at the time, especially about the hour and how accurate he considers his estimate, including this observation in a new calculation could probably make the result appreciably more accurate still.

\Needspace{17\baselineskip}
\begin{center}
Elements of Psyche.\\
Epoch: March 31.0, Berlin mean time.
\end{center}
\[
\text{Mean longitude}=151^{\circ}\ 32^{\prime}\ 5^{\prime\prime}56
\]
\[
\left.\begin{array}{rcl}
\pi &=& 6\ 20\ 2.86 \\
\AscendingNode &=& 150\ 33\ 5.86
\end{array}\right\}\quad\text{Mean equinox 1852.0}
\]
\[
\begin{array}{rcl}
i &=& 3\ 2\ 16.06 \\
\varphi &=& 6\ 38\ 32.80 \\
\log e &=& 9.0632320 \\
\log a &=& 0.4693195 \\
\mu &=& 701^{\prime\prime}4993
\end{array}
\]

The elements above were calculated from 4 normal positions for 19 March, 14 April, 30 April and 14 May.

Among the observations compared below [not reproduced here] with this system is Mr \textsc{Hind}’s estimate of 29 January. Since the time of that estimate is unknown, it was assumed to correspond to about midnight in Berlin. At that time the planet’s hourly motion is $22^{\prime\prime}75$ westward and $10^{\prime\prime}25$ northward.

\clearpage
%
\pdfbookmark[1]{Schering’s notice on Gauss’s later letters}{en-schering485}
\clearpage
\fancyhead[L]{\small PSYCHE. COMETS.}
\SourceLeaf{485}
\noindent[The excerpts from later letters by \textsc{Gauss} printed in the Astronomische Nachrichten

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llrlrlll}
namely & Vol. & 36 & No. & 864 & Göttingen & 1853 & June 12 \\
 & & 37 & & 875 & & 1853 & September 3 \\
 & & 37 & & 885 & & 1853 & December 2 \\
 & & 37 & & 888 & & 1853 & December 16 \\
 & & 38 & & 910 & & 1854 & June 30 \\
\end{tabular}
\end{center}

\noindent contain reports of the observations made at that time by \textsc{Klinkerfues}, \textsc{Westphal} and \textsc{Winnecke} at the Göttingen Observatory, and of the comets discovered by \textsc{Klinkerfues}.

\begin{flushright}\textsc{Schering}.]\end{flushright}
\par\medskip\noindent\makebox[\linewidth][c]{\rule{.25\linewidth}{.4pt}}\par
\clearpage
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Reviews and notices of works by other authors}{en-beurtheilungen}\hypertarget{en-beurtheilungen}{}\zlabel{en-beurtheilungen}
\SourceLeaf{486}
\begin{center}
\vspace*{.22\textheight}
{\Large REVIEWS AND NOTICES\par}
\vspace{14mm}
OF OTHER AUTHORS’\par
\vspace{14mm}
{\Large W O R K S.\par}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{487}\null\par
\clearpage
\clearpage
%
\pdfbookmark[1]{Rohde on the masses of the planets}{en-rohde1805}
\clearpage
\fancyhead[L]{\small ROHDE. ON THE MASSES OF THE PLANETS.}
\SourceLeaf{488}
\begin{center}
{\large ROHDE. ON THE MASSES OF THE PLANETS.\par}
\medskip
\rule{0.55\linewidth}{0.4pt}\\[2pt]
von \textsc{Zach}. Monatliche Correspondenz. Vol. XII. pp. 413 . . 419. October 1805.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Opinion of another reviewer on Captain \textsc{Rohde}’s paper on the masses of the planets, taken from a letter by that reviewer.\end{center}

\noindent --- --- --- The --- --- --- defence by Captain \textsc{Rohde} that you kindly sent me amused me somewhat as an example of an even worse defence of a bad cause. Still, I do regret that I am partly to blame for starting such a thankless dispute. My hope that a rebuke would at least make Captain \textsc{Rohde} more cautious has come to nothing. His ill-considered reply, which he had printed in such haste, is once again full of fresh proofs of his --- --- --- --- --- I take up the matter with you once more with no wish to anticipate your answer (you have probably already finished it, and the thoroughness and deep conviction that shine through your review are a guarantee that no one can defend it better than you yourself). My main reason is that you want to know what I think of this reply to your criticism.

Here is my view of the dispute. In your review you left open the possibility that \textsc{Rohde}’s method of determining the masses of the planets might be correct and reliable in the abstract, or on purely theoretical grounds. You asserted and proved

1) that \textsc{Rohde} applied it quite wrongly to Ceres and Pallas, so that for that reason alone his results for them cannot be worth anything at all.

2) that with practical astronomy in its present state, it is impossible to determine the mean distances of the planets as accurately as this method would require unless they are calculated from the orbital period with their masses taken into account.

I have never come across a defence like Captain \textsc{Rohde}’s against 1). In other words, it amounts to this. \emph{‘Since my method, as the reviewer has proved in 2), is quite useless and of no practical value after all, it would have been ridiculous to take any special care in applying it.’} Unfortunately, in doing so he has made yet another schoolboy error. He reasons that the precession of the equinoxes in one year amounts to 0.01419 in time, and thus to less than 0.07 days in 1684 days. One would not forgive a beginner in astronomy for such a thing. The precession of the equinoxes in a year is 50$^{\prime\prime}$, and the Sun takes 0.014 days to catch up with it. The Sun therefore takes 0.07 days to make up\SourceLeaf{489} for the precession of 1684 days, but Ceres takes more than 0.3 days, and that is how much longer the sidereal revolution is than the tropical one.

Everything \textsc{Rohde} brings up against 2) is utterly empty chatter that has nothing to do with the matter. He thinks that the art of observation has advanced so far nowadays that the sixth decimal place of the mean distances can be regarded as reliable. Yet it is well known that all the values given in astronomical works for the mean distances of the planets and of \textsc{Halley}’s comet have been calculated from the orbital periods, either with or without taking the masses into account. So \textsc{Rohde} had no right to use the figures in \textsc{La Place}’s \emph{Exposition du Système du Monde} etc. It is therefore sheer delusion for him to claim that the agreement of his results for planets that have satellites with the results obtained from those figures confirms the validity of his method.

Besides, \textsc{Rohde} seems to have realized himself how worthless his answer was (the contrary would be incomprehensible unless one were prepared to make the strangest assumptions). For he tries to back down and give the impression that he never intended to provide better determinations of the planetary masses. He claims he merely sought a strictly correct method that would withstand every objection, without concerning himself with whether observations could already give the necessary elements and data with sufficient accuracy. There are three remarks to make on this.

\noindent I) \emph{This claim is untrue}, for Mr \textsc{Rohde} asserts quite clearly at the end of his paper that all perturbation calculations so far performed for Mercury, Mars and Venus are worthless, partly because entirely wrong masses were assumed for them and partly because the incomparably large effects of Ceres, Pallas and Juno had to be neglected. He also says that he wanted to tell astronomers about his important discovery by the speedy route of print instead of the slow circulation of a manuscript, so that everyone who could calculate would immediately join forces to recast the perturbation calculations completely using his new values for the masses, \emph{pour accélérer de tous côtés la récolte, à laquelle les forces d'un seul homme ne suffisent pas, et les miennes point du tout} (surely the truest thing in the whole paper), \emph{vû la grande quantité de combinaisons analytiques nouvelles etc.}

\noindent II) Whether one wants to find the mean distance of a planet without calculating it from the orbital period, or to find any distance from observations at all, the only way is to calculate it trigonometrically in the familiar triangle whose three angles are the commutation, elongation and annual parallax, taking the distance of the Sun from the Earth as the known side. The angles are found from the longitude of the Sun and the geocentric and heliocentric longitudes of the planet. The latter must be calculated from the tables. As is well known, however, one cannot vouch for the accuracy of this calculated longitude to within 5$^{\prime\prime}$ and more for any planet. Nor has the observed geocentric longitude of the Sun and planets been obtained to within a couple of seconds. These figures are only very low estimates. From them one can readily obtain results for the various planets that show that the resulting errors in the distances are enormous compared with the accuracy required, and make \textsc{Rohde}’s method quite useless.

Once \textsc{Rohde} is driven out of this hiding place, he will content himself with saying that his method is correct in theory after all, and that it might perhaps be possible to use it in thousands of years, when observations are ten or a hundred times as accurate as they are now. To this I now reply

\SourceLeaf{490}
III) \textsc{Rohde}’s method is wrong even in theory, leads to unavoidable circular reasoning, and is consequently completely useless.

I have already pointed out that to find a planet’s distance from observations, one needs the distance of the Sun from the Earth at the same time, and that the more accurately the former is to be found, the more accurately the latter must be known. This requires knowing to the greatest accuracy both the elements of the Sun’s motion and all the perturbations that affect the distance of the Sun from the Earth, in particular those caused by the very planet whose distance is to be determined. Thus (and this is the \emph{point} of the matter) its mass must already be known. Otherwise the perturbation equations for the distance of the Sun from the Earth are incomplete, that distance is wrong, the calculated distance of the planet from the Sun is wrong, and the mean distance based on one or more true distances is wrong. An example will make this clear.

Suppose someone wanted to determine the mass of Mars by \textsc{Rohde}’s method. To determine its mean distance from observations, that person would need one or more true distances, which require the distances of the Sun from the Earth. In our older solar tables, however, all the equations that depend on Mars are missing because its mass is unknown (in Baron von \textsc{Zach}’s latest solar tables, Arg. IV. and Arg. XV). This omission alone could therefore introduce an error of $0.0000058 + 0.0000011 = 0.0000069$ in the Earth’s distance from the Sun. The resulting error in the distance of Mars from the Sun would be greater in the same proportion as this distance exceeds the former, and would thus amount to more than $0.00001$. It must be left to Captain \textsc{Rohde} himself to calculate what effect such an error in the distance would have on the mass. I also say nothing of the fact that to find the mass of a planet by \textsc{Rohde}’s method one would already need its own mass and those of all the other planets. Otherwise one could have neither an accurate theory of the Earth (to calculate the distance of the Sun from the Earth) nor an accurate theory of the planet itself. Its heliocentric longitude would have to be taken from the tables, and its actual distances could be used to find the mean distance only if they had first been freed from the effects of all external perturbations and thus made purely elliptical. But enough, and already far too much, about this immature work.
\clearpage
%
\pdfbookmark[1]{Lindenau and Gauss on the method of Rohde}{en-lindenau1806laplace}
\clearpage
\fancyhead[L]{\small LINDENAU. ZACH.}
\hypertarget{native-490-lower}{}
\label{native-490-lower}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Monatliche Correspondenz. Vol. XIV. pp. 56. 57. July 1806.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}
On \textsc{La Place}’s expression for measuring heights with a barometer. From a letter by an \emph{earlier} reviewer [von \textsc{Lindenau}.]
\end{center}

\begin{flushright}
--- --- --- 18 May 1806.
\end{flushright}

--- --- Speaking of inconsistencies, I am reminded of \textsc{Rohde}’s latest paper reviewed in the M.\,C. N.\,N. and I differed in our judgments of it. N.\,N. declared the whole method wrong even in theory, though I did not. He [\textsc{Gauss}] now writes to me about this as follows:

‘I must return once more to a doubt you expressed in your letter before last. You find my reasons for declaring \textsc{Rohde}’s method wrong even in theory convincing, but you say that the agreement of \textsc{Rohde}’s expression with a known one made you hesitate to declare the method wrong without qualification.
\SourceLeaf{491}
It seems to me that this is due to a slight misunderstanding. What I declared wrong was not the formula \textsc{Rohde} used, but his attempt to use a formula that is indeed correct to determine an element. which cannot be determined by that formula.’

On this I now agree with N. N. as well. I would not have mentioned the matter if Captain \textsc{Rohde} had not given me another occasion to do so, etc.

\clearpage
%
\pdfbookmark[1]{Von Lindenau to Gauss, 17 February 1806}{en-lindenau1806letter}
\clearpage
\hypertarget{native-491-lindenau}{}
\label{native-491-lindenau}
\begin{center}
[VON LINDENAU TO GAUSS.]

[Among \textsc{Gauss}’s papers.]
\end{center}

\begin{flushright}Altenburg, 17 Feb. 1806.\end{flushright}

--- --- --- I passed the letter in which Your Honour kindly gave me your opinion of \textsc{Rohde}’s reply to the criticism on to Mr Obh. \textsc{von Zach}. As you will have seen from the M. C., he saw fit to print the whole letter. I hope this will accord with your wishes. --- ---

I must also mention a small doubt that occurred to me on this occasion. Your Honour declares \textsc{Rohde}’s method wrong even in \emph{theory}, and I certainly find your reasons quite convincing. On the other hand, when I consider that \textsc{Rohde}’s expression, as I showed in my reply, is analogous to the known relation between masses, orbital periods and mean distances, this in turn made me hesitate to declare the method wrong without qualification. --- ---

\clearpage
%
\pdfbookmark[1]{Von Zach to Gauss, 6 April 1807}{en-zach1807letter}
\clearpage
\hypertarget{native-491-zach}{}
\label{native-491-zach}
\begin{center}
VON ZACH TO GAUSS.
\end{center}

\begin{flushright}Eisenberg, 6 April 1807.\end{flushright}

My most esteemed friend, I am infinitely obliged to you for kindly sending \textsc{Güssmann}’s pamphlet, and still more for your thorough review. I will publish it in the May issue now in press, omitting your name as you wish, much as I would have liked to print it. Naturally, I must and always will respect your wishes and your peace. I am already content that you have listened to my request and find merit in my view that people as wicked and malicious as the associates of our P. \textsc{Güssmann} must be shown in their true colours, to safeguard the reputation of many a deserving man and protect him from injury and harm at the hands of people who are not properly informed. My esteemed friend, you have undertaken this good and worthy work both for the good cause and for your good friends. They and all right-minded people will be grateful to you for it forever. --- --- ---
\clearpage
%
\pdfbookmark[1]{Gauss on Güssmann’s comet orbits}{en-guessmann1807}
\expandafter\def\csname HistoricalNoteText491\endcsname{\emph{Ueber die Berechnung der Cometenbahnen.} \emph{By} \textsc{Franz Güssmann}. \emph{Wien, bei Joh. Thom. Edlen von Trattnern}, 1803. 4to. 43 pages, with one copperplate. Such a wretched libel, dressed up in the wit of the cowl, would hardly deserve mention at all, were it not worth considering that a man who skulks about solely to discredit deserving men among people who are not properly informed should be shown in his true form and nakedness. This envious and spiteful Jesuit has always written nothing but libels, \emph{à la Valencia}. A small example above shows how conscientiously and perceptively this holy and learned man goes about it. We could give several more if it were worth the trouble.}
\clearpage
\fancyhead[L]{\small GÜSSMANN. COMET ORBITS.}
\hypertarget{native-491-lower}{}\label{native-491-lower}
\begin{center}
\small Monatliche Correspondenz. Vol. XV. pp. 452..460. May 1807.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}
\begin{center}Excerpt from a letter.\end{center}
\begin{flushright}--- --- --- 10 March 1807.\end{flushright}

--- --- --- I have the honour to send you the pamphlet\HistoricalNote{491} by \textsc{Güssmann} that you asked for.%
\SourceLeaf{492}%
\space It hardly deserves a full and detailed reply. Such a reply could be made interesting only by comparing the methods of \textsc{Olbers} and \textsc{Boscovich} and showing the advantages of the former over the latter in ease of use. One can be quite convinced of these advantages without detracting from \textsc{Boscovich}’s fame. Naturally, however, none of that fame benefits his fellow member of the order. The assessment of the latter’s pamphlet, which is in no way suitable for consideration in that investigation, will therefore be better kept separate from it.

To engage with his rude, wretched and altogether irrelevant notions with even a single word would be quite unworthy of you and Dr \textsc{Olbers}. I shall confine myself to picking out the main points on which he might seem to uninformed readers to have said something against Dr \textsc{Olbers}’s method.

\textsc{Güssmann}’s main attack is directed against Dr \textsc{Olbers}’s formula for determining the ratio of the curtate distances in the first and third observations. \textsc{Güssmann} then gives a derivation in \emph{his own manner}, in which he finds a host of absurdities and errors. Dr \textsc{Olbers}, however, will not recognize such a derivation as his own, and anyone who compares the latter’s clear exposition with \textsc{Güssmann}’s peculiar confusion of concepts will find no agreement between them. I do not know whether to regard this pervasive distortion of \textsc{Olbers}’s exposition as \emph{deliberate} or to believe that \textsc{Güssmann} himself failed to understand it. Already in §§ 1 and 2, and later in § 21, the assumption that the motion of the comet is taken to be rectilinear is \emph{falsely attributed} to \textsc{Olbers}. The difference between Dr \textsc{Olbers}’s sole assumption, that the chords of the arcs of the comet’s orbit and the Earth’s orbit traversed between the first and last observations are divided by the middle \emph{radius vectors} in the ratio of the times, and the assumption \textsc{Güssmann} would \emph{foist on him}, that the comet and the Earth move along the chords themselves, is so great that overlooking it, unwittingly or knowingly, takes thoughtlessness or — unparalleled impudence. \textsc{Olbers}’s derivation of the ratio mentioned above ($M$) is as clear as any reader for whom his work is intended could expect. Let $k$ and $i$ be the outer geocentric positions of the comet on the celestial sphere. Let $h$ be the position at which the comet would appear from the Earth if the comet and the Earth were at those points on the chords joining their outer positions where the middle \emph{radius vectors} intersect the chords. Let $h^*$ be the actual geocentric position on the celestial sphere at the middle observation, and let $g$ be the middle position of the Sun. Then $g$, $h$ and $h^*$ lie on a great circle, and so do $k$, $h$ and $i$. The former holds because the hypothetical line of sight evidently lies in the same plane as the Sun and the middle positions of the Earth and the comet. The latter is an easy consequence — one that \textsc{Olbers} rightly left to his readers to work out — of the assumption that the segments into which the chords of the Earth’s orbit and the planet’s orbit are divided by the middle \emph{radius vectors} are proportional to one another. On this basis \textsc{Olbers} devises a simple method for determining the position of $h$ on the celestial sphere. He then uses it to determine the ratio of the curtate distances in the outer observations, $M$. Finally, \textsc{Olbers} shows how one can dispense entirely with the preliminary determination of
\SourceLeaf{493}
$h$ and calculate $M$ directly from the data of the problem. This last step could have been carried out analytically using the formulas already found, but \textsc{Olbers} thought a projection would make the derivation easier to visualize. Now compare this clear exposition with \textsc{Güssmann}’s extraordinary confusion. In § 6 and Fig. II he denotes the outer positions, as I do, by $k$ and $i$, but at first uses $h$ for the \emph{true position}. He claims that \textsc{Olbers} assumes that $h$ lies on the same great circle as $k$ and $i$. This is another shameless falsehood, for \textsc{Olbers} has said no such thing anywhere. Yet immediately afterwards he takes $h$ to be the hypothetical position denoted that way above. This mix-up throws him into complete confusion. He thinks that \textsc{Olbers}’s procedure must always give for $c^{\prime\prime}$, that is, the longitude of the point $h$, the longitude of the point $h^*$, which is denoted by $a^{\prime\prime}$. He arrived at this strange judgment only by \emph{arbitrarily} conflating $h$ and $h^*$ and by making the wholly unfounded assumption that the three geocentric positions lie on one great circle. He cannot see at all how the reduction $c^{\prime\prime}-a^{\prime\prime}$ could be calculated directly from the observations, because it depends on two elements still unknown, namely the distances of the comet and the Earth from the Sun. This is certainly true. But the explanation is simple. The displacement of the middle position from the great circle through the outer positions also depends on these \emph{very same} elements, and it is precisely this displacement that actually serves to determine $c^{\prime\prime}-a^{\prime\prime}$. The fact that the displacement is usually very small makes no difference here, for $c^{\prime\prime}-a^{\prime\prime}$ is of the same order. The account \textsc{Güssmann} gives in § 7 of \textsc{Olbers}’s use of the orthographic projection is again entirely wrong. In his Fig. III, the points $b$, $i$ and $r$ have nothing to do with our subject. Only $z$ and $n$ do. The line drawn from $z$ to $n$ relates to the hypothetical position mentioned above, while the line drawn from $b$ to $r$ does not. \textsc{Olbers} denotes the inclination of the projection of the line of sight $z\,n$ by $b^{\prime\prime}$. It follows that
$\operatorname{tang} b^{\prime\prime} = \dfrac{\operatorname{tang} \gamma^{\prime\prime}}{\sin(A^{\prime\prime}-c^{\prime\prime})}$.
That $\dfrac{\operatorname{tang} \gamma^{\prime\prime}}{\sin(A^{\prime\prime}-c^{\prime\prime})} = \dfrac{\operatorname{tang} \varbeta^{\prime\prime}}{\sin(A^{\prime\prime}-a^{\prime\prime})}$ follows at once from the fact that the projections of $z\,n$ and $\mathfrak{S}\,m$ coincide. When \textsc{Güssmann} later suggests in § 9 that \textsc{Olbers}’s formula should really be $\dfrac{t^{\prime\prime}\sin(a^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-a^{\prime\prime})}$, this is again a consequence of his incomprehensible conflation of the points $h$ and $h^*$. But when he explains the difference between \textsc{Olbers}’s formula and this expression by saying that \textsc{Olbers} includes all three latitudes $\varbeta^{\prime}$, $\varbeta^{\prime\prime}$ and $\varbeta^{\prime\prime\prime}$, which cannot all fit a straight line at specified points on it as seen from specified points on the Earth’s chord, \textsc{Güssmann} judges quite correctly. Without realizing it, he thereby gives the reason why \textsc{Olbers}’s formula is right, whereas the expression $\dfrac{t^{\prime\prime}\sin(a^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-a^{\prime\prime})}$, which rests on the assumption of rectilinear motion, is wrong. Indeed, this last formula can be shown to give a useful approximation only when the distances of the Earth and the comet from the Sun are not very unequal — though this is not the place to show it. This happens to be the case in both of \textsc{Olbers}’s examples. It is solely for this reason that the values of $M$ calculated with the expression in question differ from those calculated with \textsc{Olbers}’s formula by no more than \textsc{Güssmann} finds in § 9. The same circumstance accounts for the fact that \textsc{Güssmann} still obtains tolerably accurate results using that expression in his example in § 24. The trivial remarks \textsc{Güssmann} makes in § 11 surely did not escape Dr \textsc{Olbers} either. It is certainly true that $M$ is determined as reliably for small values of $a^{\prime\prime\prime}-c^{\prime\prime}$ and $c^{\prime\prime}-a^{\prime}$ as for large ones by $\dfrac{t^{\prime\prime}\sin(c^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-c^{\prime\prime})}$, provided $c^{\prime\prime}$ is known with perfect precision. But the limited accuracy of all calculations based on sine tables always leaves some uncertainty in the calculated value of $c^{\prime\prime}$. \textsc{Olbers} only meant
\SourceLeaf{494}
that this uncertainty, even if it were less than $0^{\prime\prime}1$, could, in cases where $a^{\prime\prime\prime}\!-c^{\prime\prime}$ and $c^{\prime\prime}\!-a^{\prime}$ are very small, distort the value of $M^{\prime}$. \textsc{Güssmann} is likewise quite right in his second remark. Neglect of the difference between $c^{\prime\prime}$ and $a^{\prime\prime}$, which \textsc{Güssmann} denotes by $\delta$, is theoretically inadmissible even when the intervals are as small as can be. But he is wrong to think that $\delta$ makes up a greater part of $a^{\prime\prime}\!-a^{\prime}$ as the interval gets smaller. The reverse is true, since $a^{\prime\prime}\!-a^{\prime}$ is a quantity of the first order, whereas $\delta$ is of the second order. \textsc{Olbers} knew very well that, even so, neglecting $\delta$ could substantially affect the results even for very small intervals. If he nevertheless allowed this omission in that case, it was because, apart from its absolute magnitude, this effect becomes smaller as the intervals shrink when compared with the inaccuracies arising from unavoidable errors of observation. In cases where the uncertainty of the observations allows only a rough determination of the orbit anyway, it would be quite wrong to make the work more difficult by scrupulously attending to circumstances whose effect is much smaller than that uncertainty and thus to put on a show of precision the circumstances do not permit. As for how far it may be better in such cases to omit the calculation altogether than to derive uncertain results, that is still for discerning astronomers themselves to judge from the particular circumstances.

Here I conclude my remarks. It is enough for me to have discussed the attacks \textsc{Güssmann} made on theoretical grounds. Anyone who cares to compare the brevity and ease of \textsc{Olbers}’s method with the lengthy calculations that \textsc{Güssmann} carries out afterwards, and which nevertheless yield only rough approximations, will also easily form a judgment on this point. The matter speaks for itself. In § 16 \textsc{Güssmann} excuses Mr \textsc{von Pacassi} for the entirely erroneous orbit of the comet of 1779 calculated by \textsc{Boscovich}’s method, on the grounds that in a very \emph{lengthy} calculation it is very easy to make a mistake that then produces an incorrect result --- this is surely telling proof of the advantage Dr \textsc{Olbers}’s method undeniably has in this respect. It is well known that many people, not just one, have readily mastered \textsc{Olbers}’s method and used it to calculate comet orbits reliably and correctly, even people who are neither professional mathematicians nor claim to be particularly practised calculators.
\clearpage
%
\pdfbookmark[1]{Gauss on von Zach’s tables of aberration and nutation}{en-zach1808tables}
\clearpage
\fancyhead[L]{\small VON ZACH. TABULAE ABERRATIONIS ETC.}
\hypertarget{native-494-lower}{}\label{native-494-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. No. 2. pp. 18..24. 2 January 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

\emph{Tabulae speciales aberrationis et nutationis in ascensionem rectam et in declinationem ad supputandas stellarum fixarum positiones, sive apparentes, sive veras, una cum insigniorum 494 stellarum zodiacalium catalogo novo in specula astronomica Ernestina ad initium anni \textup{1800} constructo, cum aliis tabulis eo spectantibus, auctore} \textsc{Franc. Lib. Bar. de Zach}. Vol. I. 1806. 208 and \textsc{clvi} pp. Vol. II. 1807. 508 pp. Large octavo.

The publication of this important work, which contains the valuable fruits of many years of labour, will be most welcome to all practical astronomers, who have been looking forward to it for several years. Its main subject is the small changes in the positions of the fixed stars due to precession, aberration and nutation.%
\SourceLeaf{495}%
\space As is well known, these positions form the basis of most astronomical observations, so calculating those small changes is among the practical astronomer’s daily tasks. The celebrated author has therefore rendered practical astronomers a great service with a work that gives the most adaptable and useful formulas for those changes, works out the most reliable numerical values for the quantities on which they depend through the most careful discussion of the latest and best-tested investigations and observations, and shortens the work as much as possible with well-designed and convenient auxiliary tables. In a word, it covers everything one could wish for on the subject. Valuable as all this is, the reviewer would rate another substantial part of the work even higher, though the title does not so much as mention it. This is the catalogue of 1830 zodiacal stars, a monument more enduring than bronze to two observatories that were the pride of Germany and now, alas, both stand unused. We must devote a fuller review to a work of this importance.

The introduction takes up more than half of the first volume and begins with precession. A brief account of its original discovery and of the theoretical work of \textsc{Newton}, \textsc{d’Alembert}, \textsc{Euler}, \textsc{Lagrange} and \textsc{Laplace} is followed by a table of the variation in precession in different centuries. Then come formulas and auxiliary tables made easy to use by a device of the author’s own, for the secular change in latitude and for the part of the secular change in longitude that varies from star to star. Next come the formulas for precession in right ascension and declination, together with a table of the values of the constants from 1450 to 1950. The author found the fundamental values by making very careful comparisons of his own. He was right to use only the more recent observations for this purpose. Despite the longer interval, the observations of \textsc{Hipparchus} and \textsc{Tycho} are so much less precise that they cannot yield results anywhere near as reliable as the observations made by \textsc{Mayer} and \textsc{Bradley} with the best mural quadrants. Even \textsc{Flamsteed}’s observations fall too far short of these and would in any case have to be reduced entirely anew if anything useful were to be inferred from them. The reviewer, however, would not have counted among the reasons for excluding \textsc{Flamsteed}’s observations the claim that any slight uncertainty still remaining in the decrease of the obliquity of the ecliptic and in the proper motion of the fixed stars amounts to more for observations farther apart in time than for those closer together. By comparing 175 declinations from \textsc{Bradley} with those of \textsc{Barry}, the author derives a total annual precession of $50^{\prime\prime}1670$. Comparing the declinations of \textsc{Mayer} and \textsc{Barry} gives $49^{\prime\prime}9140$. Next, 350 right ascensions from \textsc{Mayer} compared with the author’s own determination gave $50^{\prime\prime}0718$, and finally 222 right ascensions from \textsc{Bradley} compared with the author’s gave $50^{\prime\prime}0631$. The mean of all the determinations is thus $50^{\prime\prime}0540$, the value used as the basis for all the formulas and tables in the work. We shall only touch on the investigations of the proper motions of the stars that follow. Among other things, readers will be pleased to find a completely new reduction of all \textsc{Flammsteed}’s observations of the declination of the pole star, from which a secular increase of only $3^{\prime\prime}$ follows. To calculate declination from longitude and latitude, the author uses tables with 10 decimal places here. This is certainly necessary when determining the declination from its sine, but this inconvenience is easily avoided, and one can get just as far with ordinary tables. A table giving the mean right ascension and declination of the pole star for each year from 1790 to 1820 concludes this substantial discussion.

\begingroup\rightskip=0pt plus 1em
To determine the constant of \emph{aberration}, the author re-examined all of \textsc{Bradley}’s original
\SourceLeaf{496}
observations with the greatest precision. He finds $20^{\prime\prime}232$, which differs only insignificantly from $20^{\prime\prime}255$, the result \textsc{Delambre} determined from the eclipses of Jupiter’s satellites. The author used the latter value as the basis for a general table of aberration at the end of the second volume. The table takes up only two pages, but using it requires multiplication by a sine and a secant. The author has also dealt with this minor inconvenience by a device of his own, so that using another general table, included in the introduction, requires only additions. Next come formulas and tables for aberration taking account of the Earth’s elliptical motion and for aberration due to its daily motion. Finally, there are formulas and tables for the change in aberration for a change of $1^{\circ}$ in the right ascension and declination of the star, from which one can estimate how long the special tables remain useful.\par\endgroup

For \emph{nutation} too, the author gives two general tables in addition to the formulas. The one at the end of the second volume takes the major and minor semiaxes of the nutation ellipse to be $10^{\prime\prime}056$ and $7^{\prime\prime}486$, following \textsc{Laplace}, and requires multiplication by a tangent. The other table, incorporated in the introduction, avoids this inconvenience. Mr \textsc{von Zach} has, however, taken the semiaxes there to be $9^{\prime\prime}648$ and $7^{\prime\prime}182$ because he thought the mass of the Moon assumed by \textsc{Laplace} had to be reduced somewhat. This section also gives instructions for calculating the part of nutation that depends on the longitude of the Sun, and formulas and tables for the change in nutation when the position of the star changes.

The rest of the introduction gives instructions for setting the transit instrument correctly, explains the catalogues and tables in this volume, and presents investigations and tables relating to the aberration of the planets, their parallax and their diameters. We cannot agree with the claim on p. 203 about the method of calculating planetary aberration that we consider preferable to all others. The claim is that this method (changing the time alone) --- gives only the part of the aberration that depends on the planet’s motion. It is understood that the position of the Earth used in the calculation must also correspond to the changed instant.

\begingroup\rightskip=0pt plus 1em
All the instructions in this substantial introduction are further illustrated by numerous well-chosen examples, so that even the least experienced reader will have no difficulty applying them. Throughout, references are given to works where one can learn more about the subjects discussed.\par\endgroup

We shall give only a brief account of the contents of the tables themselves. They give the right ascensions and declinations of the 36 principal stars according to \textsc{Maskelyne}’s latest determination, together with special aberration and nutation tables for each star. There are similar tables for the pole star for 1790, 1800, 1810 and 1820, and a list of fixed stars with nearly equal right ascensions and declinations nearly equal in magnitude but opposite in sign, for adjusting the position of the transit instrument. Next comes the most valuable part of the entire work, the right ascensions of 1830 zodiacal stars for the year 1800 determined at the Seeberg Observatory, together with the differences from \textsc{Piazzi}’s catalogue. These differences are mostly small and generally become much smaller still if one adds the correction of $3^{\prime\prime}8$ to \textsc{Piazzi}’s right ascensions. Even so, one is always entitled to prefer the determinations made with the magnificent 8-foot meridian telescope at Seeberg. Declinations are given only in minutes here, solely to identify the stars, and are missing altogether for some of them. It would be desirable for someone to take the trouble to fill this gap. The Histoire céleste would generally suffice, unless several stars in the zodiac happen to agree within one second of time in right
\SourceLeaf{497}
ascension. Many of these stars even seem to occur in \textsc{Barry}’s list of declinations immediately following, for example 921 and 963 in Virgo. To provide a sufficient number of precisely determined declinations as well, Mr \textsc{von Zach} has added a second catalogue of about 1200 zodiacal stars, containing only these declinations and the approximate right ascensions. It gives the results of observations made by \textsc{Barry} and \textsc{Henry} at the Mannheim Observatory with an 8-foot mural quadrant by \textsc{Bird}. The differences from \textsc{Piazzi}’s catalogue, also given there, show that this catalogue deserves to stand alongside his. Here too, right ascensions are missing altogether for several stars, but this is less important here, since in most cases the order alone can serve to identify the star.

The remainder of the first volume contains a general table for precession in right ascension and tables of mean refractions and their correction for the barometer and thermometer readings. The refraction tables follow the same principles as those in \textsc{Delambre}’s new solar tables and are merely reduced to the units in general use up to now. There are also tables for solar parallax and for converting sidereal time to mean and true solar time, as well as some other smaller tables.

Almost the entire \emph{second volume} is taken up by special aberration and nutation tables for 494 zodiacal stars, together with their positions for 1800 according to the author and other astronomers. We have already mentioned how valuable this aid is to practical astronomers. It remains only to note that the second volume was printed earlier than the first, and therefore differs from it on several points. All the star positions given by the author must therefore be replaced with those in the large catalogue in the volume, which have been corrected in line with \textsc{Maskelyne}’s revision of his fundamental catalogue. Furthermore, if the precessions, aberrations and nutations are to be brought into full agreement with the latest determinations in the first volume, the first must be reduced by $\frac{1}{124}$, the second increased by $\frac{1}{78}$, and the third increased by $\frac{1}{92}$.

The second volume concludes with the general tables for aberration and nutation already mentioned, and a table for the longitude of the ascending node of the Moon’s orbit based on \textsc{Bürg}’s lunar tables.
\clearpage
%
\pdfbookmark[1]{Gauss on the Connoissance des tems for 1808 and 1809}{en-connoissance1808}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-497-lower}{}\label{native-497-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. Nos. 56. 57. pp. 553..562. 7 April 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

\emph{Connoissance des tems, ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an} 1808, publiée par le bureau des longitudes. Paris. De l'imprimerie impériale. 1806. 502 pages in octavo. --- The same for the year 1809. Ibid. 1807. 502 pages in octavo.

With these volumes of the rightly esteemed astronomical ephemerides, the usual calendar is back in use, after 12 annual volumes (from year IV to XII) appeared in the form of the now forgotten republican calendar. The arrangement of the astronomical calendar itself and of its regular articles, which is retained here unchanged, is too well known for us to dwell on it. We have one observation about the table giving the geographical positions of the principal places on Earth --- which usually receives some additions and improvements from time to time, although even well-known
\SourceLeaf{498}
determinations have yet to be used everywhere, and some gross misprints are carried over from one volume to the next --- with the year 1809 it is now arranged in a single alphabetical sequence for the whole Earth, whereas it was previously arranged by country. The reviewer would prefer the previous arrangement to this innovation, since it is sometimes convenient to have the reliable determinations of positions for a given country together. We therefore turn at once to the \emph{supplements}, which always comprise a great number of valuable papers, observations and interesting notes, and give the ephemerides lasting value for astronomers.

The editing of the supplements, previously done by \textsc{Lalande}, was taken over by \textsc{Delambre} with the year 1808. In that year the editors also began to open them with the observations made by \textsc{Bouvard} at the Imperial Observatory in Paris and will continue to do so. This regular publication of observations as numerous as they are valuable, in the same manner as the Greenwich observations, must be very welcome to astronomers and considerably increases the value of the Connoissance des tems. In the 1808 volume, after a short description of the instruments, the observations from 24 September 1803 to 21 September 1804 take up 83 pages. The excellent transit instrument by \textsc{Berge} has a focal length of $2\frac{1}{2}$ metres (92 Paris inches) and an aperture of 11 centimetres (4 inches). It was installed in September 1803. The clock is by \textsc{Louis Berthoud}. The eight-foot mural quadrant by \textsc{Bird}, fitted with an achromatic telescope, is the one that formerly belonged to \textsc{Lemonnier}. Among the observations we also find numerous observations of Ceres and Pallas that have yet to be used. Observations and parabolic elements of the comet of 1804 and of the two of 1805 are appended, though for the latter only the reduced longitudes and latitudes are given. This astronomical journal by \textsc{Bouvard} is followed by observations by \textsc{Flaugerques} at Viviers and \textsc{Vidal} at Toulouse. The latter consist of culminations of Mercury and Venus, some observed by this sharp-eyed astronomer in the same minute as the Sun. Solar eclipses and occultations of planets and stars, observed by \textsc{Scarpellizi} at Rome and calculated in part by \textsc{Lalande}. From \textsc{Lalande}, observations of the inferior conjunctions of Venus in 1802 and 1804 and of the solar eclipse of 1 February 1804 from several places. From \emph{the very same astronomer}, a new catalogue of the proper motions of 500 stars. The reviewer counts 28 in which the annual proper motion in right ascension exceeds half a second of arc, and 15 in which it does so in declination. But it seems that \textsc{Lalande} has paid insufficient attention to the nonuniformity of precession, although he expressly says that he has taken it into account. At least we find that he did not do so for the pole star. From \textsc{Lacaille}’s position for 1750 and \textsc{von Zach}’s for 1800, the observed annual motion in right ascension is simply inferred to be $173^{\prime\prime}18$, and is compared with the motion calculated for 1800 (instead of 1775, as it should be), $207^{\prime\prime}52$. The annual proper motion is then quite wrongly put at $34^{\prime\prime}34$. --- From \textsc{Prony}, a paper on calculating geographical longitude and latitude from distances from the meridian and its perpendicular on the elliptical spheroid. His formulas apply only to moderate distances, but their simplicity recommends them. From \textsc{Delambre}, a new and ingenious method for finding the configuration of Jupiter’s satellites by calculation alone, using certain auxiliary tables. Mechanical aids had generally been used for this purpose until now. From \emph{the same astronomer}, the history of astronomy for 1804 and 1805. The discovery of \emph{Juno} rightly takes first place here. The judgement that any astronomer would always count himself fortunate to buy so great a discovery at the cost of a whole year --- before the discovery of Ceres, surely no one would have hesitated to say a whole lifetime --- of strenuous labour does credit to the French
\SourceLeaf{499}
astronomer. The fact that astronomy has had the good fortune to gain so priceless an addition four times in six years can hardly diminish its value. On the contrary, these events, so glorious chiefly for Germany, must spur on astronomers’ courage and activity all the more, since they so greatly increase the hope of similar successes in the future. All the more surprising, and wholly at odds with that judgement, is the coldness with which \textsc{Delambre} speaks of the plan drawn up seven years ago in Lilienthal, before Ceres was discovered, chiefly by Mr \textsc{von Zach}, to divide the entire sky among a number of astronomers for continued searches. He too was invited to take part. He considers such a comparison extremely laborious and boring, requiring one to stand mechanically at a stationary telescope every night for hours, counting stars. He believes it would put off altogether anyone who felt a calling for astronomy. One should merely wait for a lucky chance \emph{in passing}, so to speak, whenever one observes the Moon, the other planets and the larger fixed stars. The only person who \emph{deserves} to make such a discovery is someone who happens to make it without setting out to do so, while engaged in some great and \emph{truly useful} undertaking, and so on. Statements of this kind from a man who deserves so much respect for his many distinguished works cannot be passed over in silence. Men. whose names carry authority ought, it seems to us, to be all the more careful about expressing judgements that might seem to reflect the spirit of our narrow-minded and frivolous century, in which people think they honour the Muses by reducing them to mere servants of our needs, or in which, as one of our wittiest writers puts it, the stars in the most sublime astronomy are valued only as step counters and signposts for fleets carrying pepper. To anyone who has too little enthusiasm for science to feel the greatness of discovering a previously unknown celestial body that, like the Earth, regularly circles our Sun and whose appearances will still occupy observers of the heavens thousands of years from now, and whose first thought is what use such a discovery will be, we have only our conviction to offer. These new planets themselves will give a wholly new impetus to theoretical and physical astronomy. But anyone who takes a different view and sees in the splendid success of our \textsc{Olbers} and \textsc{Harding} a reason for the well-founded hope that more successes of the same kind can be expected, must earnestly wish to see that plan put into effect soon. It alone can make us independent of chance in an undertaking whose scope is manageable for individual astronomers. Such a reader will be very glad to hear that an important step has already been taken. It is with real pleasure that we report that the sky charts of our Professor \textsc{Harding}, which have laid such excellent groundwork for the undertaking, are now very close to publication despite the difficulties the sciences face here in our times. In any case, \textsc{Delambre} has no grounds for thinking that searches of this kind are so arduous, time-consuming and tedious. With a suitable method, using good night telescopes with strong light-gathering power instead of fixed instruments, it is possible to survey a considerable area in a short time once complete charts are available. One will surely always find this occupation a pleasant respite from other mechanical tasks of observational and computational astronomy. Nor is it at all necessary to repeat the whole survey every night.

After this digression, which seemed to us a timely word, we return to the remaining articles of that paper. On the comets of 1804 and 1805. \textsc{Schröter}’s and \textsc{Harding}’s
\SourceLeaf{500} observations of Saturn’s ring. \textsc{Schröter}’s and \textsc{Herschel}’s determinations of the diameters of the new planets. \textsc{Piazzi}’s observations of the parallax of some fixed stars. Some formulas by \textsc{Camerer} and \textsc{Olbers} borrowed from the Berlin astronomical yearbooks. On \textsc{Bowditch}’s and \textsc{Mendoza}’s methods for reducing apparent lunar distances to true ones. Reports from the second volume of the \emph{Asiatic Researches} on the Hindus’ methods for calculating sine tables. The remaining shorter articles in this volume contain notices of various new astronomical works, the official proceedings on the abolition of the republican calendar and the reintroduction of the Gregorian calendar, observations of the solar eclipse of 16 June 1806 and the latest transit of Mercury, the announcement concerning the prize offered for calculating the perturbations of Pallas, some improvements to the tables in \textsc{Lalande}’s astronomy, and an extract from the meteorological observations at Paris for year XII.

In the \emph{volume} for 1809, the observations made at the Imperial Observatory from 23 September 1804 to the end of 1805 take up 108 pages. The new planets, Ceres, Pallas and Juno, were diligently observed at the meridian in 1804, the last of them until 24 December. We are sorry, however, to find no observations of Pallas and Ceres from the end of 1805. For the two comets of 1805 we find the original observations here. There follow five years of astronomical observations by \textsc{Messier}, from 1760\mbox{. . . .}1764, continuing the observations already published in earlier volumes of the Connoissance des tems. Here one finds a solar eclipse, two lunar eclipses, several occultations of fixed stars, one of Mars as well, and a great many eclipses of Jupiter’s satellites. For enthusiasts of meteorology we single out the remark that on 19 July 1760 between four and five in the afternoon the mercury thermometer in Paris rose to 32 degrees. --- Astronomical observations at Viviers by \textsc{Flaugerques}. --- From \textsc{Burckhardt}, the arrangement of the gearing for representing the motions of the planets, some remarks on making the use of \textsc{Borda}’s circle more precise, general and convenient on various occasions, and investigations of the proper motion of our solar system by comparing the observed proper motions of the fixed stars. The result is that little can yet be determined about it with any satisfaction. Some older Chinese observations of solstices from a manuscript formerly sent by Father \textsc{Gaubil} to \textsc{Delisle} and kept in the Imperial Library. Also from \textsc{Burckhardt}, a proposal for a new design for reflecting telescopes. At half the focal length he intercepts the rays reflected by the large mirror with a flat mirror perpendicular to the axis, which sends them back to the eyepieces in the pierced concave mirror. The advantage over \textsc{Newton}’s design is that with the same focal length for the mirror, the whole telescope is only half as long. On the other hand, the small mirror (which must be half as large in diameter) takes from the large mirror a quarter of the light entering the tube. The instrument maker \textsc{Caroché} will try to carry out the proposal. --- Remarks on a method proposed by \textsc{Ducum} at Bordeaux for determining latitude at sea from two altitudes measured off the meridian. The writer of the account has added several observations of his own on this problem and on \textsc{Douwes}’s solution. --- From \textsc{Oltmanns}, a valuable investigation of the longitude of Quito using lunar distances and eclipses of Jupiter’s satellites observed by Mr \textsc{v. Humboldt}, and various older observations. The result he finds for this longitude, for which determinations have varied so widely until now, is $5^{\mathrm u}\,24^{\mathrm m}\,20^{\mathrm s}$ west of Paris. --- On a passage in Ptolemy’s Geography concerning the projection used by Marinus of Tyre, in which people had quite wrongly thought they could already detect a trace of Mercator’s projection. --- Observations of Ceres, Pallas and Juno by \textsc{Poczobut} and \textsc{Keschka} at Wilna. --- From \textsc{Henry}, exact formulas for the parallax in longitude and
\SourceLeaf{501} latitude. --- A new kind of micrometer by \textsc{Prony}. The underlying idea is as simple as it is ingenious and can also be put to use on other occasions. To give the movable wire (the slider) a very slow motion without needing a screw with very fine threads, which is difficult to make and soon changes, he drives it with a screw with fairly coarse threads. On both sides of these threads, however, he cuts further threads on the same axis, with the same pitch on both sides and a pitch slightly smaller or larger than that of the middle threads. Their nuts are fixed in the housing. In this way the actual motion of the slider depends only on the difference between the two kinds of thread. --- Extracts from some new astronomical writings. The extracts from a paper by \textsc{Monteiro} on the calculation of eclipses in the fourth volume of the Coimbra ephemerides are of interest. --- The history of astronomy for 1807 concerns mainly the discovery of Vesta. German readers will find nothing new about it here. For the latest comet we also find here the first observations by \textsc{Thulis} on 21 and 22 September, with the declinations given only in whole minutes. --- Some geographical determinations in the Mediterranean Sea and on its coast, by \textsc{Dionisio Alcala Galeano}. --- This volume again concludes with an extract from \textsc{Bouvard}’s meteorological observations for year XIII.
\clearpage
%
\pdfbookmark[1]{Gauss on Cagnoli’s star catalogue}{en-cagnoli1808}
\clearpage
\fancyhead[L]{\small CAGNOLI. STERNVERZEICHNISS.}
\hypertarget{native-501-lower}{}\label{native-501-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. No. 77. pp. 761..763. 14 May 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

\emph{Catalogue de \textup{501} étoiles suivi des tables relatives d'Aberration et de Nutation, par Antoine Cagnoli.} Modena 1807. 280 pages in quarto.

This star catalogue had already appeared in volume X of the \emph{Memorie di Matematica e di Fisica della Societa Italiana} and is published here in an improved and enlarged form. That first printing was also accompanied by historical information about how the catalogue came to be, from which we select a few details here. \textsc{Cagnoli} began compiling a catalogue of stars from his own observations as early as 1783 in Paris, where he was then living, and subsequently completed the work in Verona in the years 1788\mbox{. . .}1792 with the same instruments. His plan was to give at least four reliable determinations of stars in each zone north of the equator spanning half a degree in declination, with the stars about 6 hours apart in right ascension. This explains the selection of stars, which is striking at first sight. The stars chosen are by no means the brightest in every constellation. In their place the catalogue often includes stars down to the sixth magnitude. \textsc{Cagnoli}, however, could not adhere to his plan entirely, partly because suitable stars could not be found everywhere, and partly because his health and other interruptions prevented him. \textsc{Cagnoli} wanted to borrow nothing from others for his catalogue. To obtain absolute right ascensions, he therefore determined that of $\alpha$ in Auriga by comparing it directly with the Sun 24 times, and found a result that agreed with \textsc{Maskelyne}’s latest value to within $1^{\prime\prime}$. For the entire work he used a movable quadrant of three feet in radius, with an achromatic telescope with a two-inch aperture, and a 3$\frac{1}{2}$-foot achromatic meridian telescope with an aperture of 28 lines, both by \textsc{Megnié}, and an excellent pendulum clock made by \textsc{Robins} in Paris.
\SourceLeaf{502}
All these instruments are now at the observatory in Milan. Some stars, incidentally, were determined from observations by \textsc{Cesaris} in Milan and are distinguished in the catalogue by a special mark.

Most of the 501 stars in the catalogue are northern, and only 28 are southern. Their positions are given for 1800. Each right ascension and declination is accompanied by the number of observations and the difference between those that deviate most from one another. For most stars the differences from \textsc{Piazzi}’s determinations amount to only a few seconds. It really is evidence of exceptional skill and care that \textsc{Cagnoli} was able to achieve this degree of precision with equipment that was only moderately good for such a purpose. At the end of the catalogue all the stars are arranged again by their distances from the north pole, which is very convenient for anyone who wants to use them for comparison.

Of particular value are the special aberration and nutation tables for most of these stars, included with the new printing of the catalogue. The aberration tables are already calculated using \textsc{Delambre}’s latest determination of the constant of aberration ($20^{\prime\prime}25$). The nutation tables, on the other hand, still assume $9^{\prime\prime}0$ and $6^{\prime\prime}7$ for the major and minor semiaxes of the nutation ellipse. All the numbers in these tables must therefore be increased by one ninth or one fourteenth if they are to be brought into agreement with the latest values of \textsc{Laplace} or \textsc{von Zach}.
\clearpage
%
\pdfbookmark[1]{Gauss on Pasquich’s observatory proposals}{en-pasquich1808}
\clearpage
\fancyhead[L]{\small PASQUICH. STERNWARTE IN OFEN.}
\hypertarget{native-502-lower}{}\label{native-502-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. No. 85. pp. 841..843. 28 May 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

Under the title \emph{Account of my proposals for advancing astronomy at the Royal University Observatory at Ofen}, the director of the observatory, Mr \textsc{Joh. Pasquich}, has had a short pamphlet printed. It gives very welcome grounds for hoping that astronomy will flourish in Hungary.

{\rightskip=0pt plus 3em The observatory, which has stood at Ofen since 1780, is unsuited to the present state of astronomy both in its construction and in its equipment. This was all the more regrettable because the university statutes require the observatory to maintain two assistants and a caretaker in addition to the director. The Royal Hungarian Lieutenancy, headed by the enlightened Archduke Palatine, recognized how important the establishment could become for science and for the country if men who were active and wholly devoted to their science were given better equipment there. Professor \textsc{Pasquich} therefore received an order from the highest authority, immediately upon his appointment as astronomer at the observatory, to submit proposals for procuring new instruments. He did so on the principle that the real aim was the genuine advancement of science, to which all cultured nations of Europe consider themselves bound to contribute. The Archduke Palatine and the Royal Lieutenancy, as well as the Emperor himself, approved his proposals immediately and without reservation, and ordered that the instruments be commissioned without delay. He therefore approached artillery captain \textsc{Reichenbach} in Munich, who, as is well known, set up a workshop there some years ago for making mathematical instruments and, judging by several trials, seems able to rival the foremost English instrument makers. The order was for a three-foot repeating circle with a thirty-inch azimuth circle and a silver graduated limb, a six-foot meridian telescope, an astronomical seconds-pendulum clock, an astronomical travelling clock with a half-second pendulum, an eighteen-inch
\SourceLeaf{503}
astronomical circle, a twelve-inch circle for terrestrial measurements, an eight-foot telescope, and an equatorial. All this, including some repairs to other instruments, was agreed at the moderate price of 7210 imperial gulden or 8652 gulden in Reich currency. In addition, an astronomical seconds-pendulum clock was ordered from mining councillor \textsc{Seyffert} in Dresden for 360 thalers. The war interrupted the making of those instruments, but the work is now complete except for the eight-foot telescope and the equatorial. Some of the instruments have already arrived at Ofen, and the rest are expected any day.\par}

All that remains to be wished for now is that this fine equipment may soon find a home worthy of it, where it can be used for the benefit of science and to the honour of the Hungarian nation and its distinguished patrons. Mr \textsc{Pasquich} has already proposed a suitable site for the new observatory. Only a few special circumstances leave it uncertain whether that site will be chosen. In any event, one can confidently expect that Hungary will soon be graced with a temple of Urania, an achievement on which one will be able to congratulate the Hungarian nation and science itself.
\clearpage
%
\pdfbookmark[1]{Gauss on Seeberg Observatory}{en-seeberg1808}
\clearpage
\fancyhead[L]{\small VON LINDENAU. STERNWARTE SEEBERG.}
\hypertarget{native-503-lower}{}\label{native-503-lower}
\GaussNewcommand{\SeebergResidualMark}{\hbox{\vrule width0pt height3.272222bp depth0pt\pdfliteral{q 0 g 2.927778 1.377778 m 2.927778 1.205556 l 2.755556 1.033333 l 2.755556 0.172222 l 2.927778 0.000000 l 3.100000 0.172222 l 3.100000 1.377778 l h 0.172222 3.272222 m 0.000000 3.100000 l 0.000000 2.927778 l 0.172222 2.755556 l 1.205556 2.755556 l 1.377778 2.927778 l 2.066667 2.927778 l 2.238889 2.755556 l 2.755556 2.755556 l 2.927778 2.583333 l 2.927778 2.411111 l 3.100000 2.411111 l 3.100000 2.583333 l 3.444444 2.927778 l 6.027778 2.927778 l 6.200000 3.100000 l 6.027778 3.272222 l 3.961111 3.272222 l 3.788889 3.100000 l 3.616667 3.100000 l 3.444444 3.272222 l 2.583333 3.272222 l 2.411111 3.100000 l 0.516667 3.100000 l 0.344444 3.272222 l h f* Q}\kern6.200000bp}}
\GaussNewcommand{\SeebergMoon}{\MoonLeft}

\begin{center}
\small Göttingische gelehrte Anzeigen. No. 106. pp. 1049..1052. 2 July 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

We have recently received a reliable account of the present state of the famous \emph{Seeberg} Observatory from Mr \textsc{von Lindenau}, in a paper devoted to the subject. An excerpt from it will be all the more welcome to lovers of astronomy because for some time a number of unfounded reports about it have reached the public from dubious sources. The disruptions of war, together with some repairs that had become necessary on the roof of the observatory, made it necessary to take down the instruments in 1806. Various circumstances, which we need not list here, prevented the necessary arrangements for setting them up again until the beginning of this year. Mr \textsc{von Lindenau}, who had once before supervised the observatory in the absence of Mr \textsc{von Zach}, was entrusted with the task by His Serene Highness the Duke of Saxe-Gotha and took up residence at the observatory on 9 April. Bad weather delayed the start of the reinstallation until 20 April. Afterwards several clear nights favoured the work so much that by the end of April the transit instrument, the quadrant and the regulator clock were ready for observations. A fine series of numerous observations, made between 29 April and 9 May and communicated to us, shows how successfully Mr \textsc{von Lindenau} adjusted the instruments straight away. The limited space in these pages allows us to reproduce only a few of them.

\begin{center}
\emph{Observations of the Sun.}

\smallskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrr|rrr|r}
1808 & \multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}} & \multicolumn{3}{c|}{\shortstack{Right ascension\\of the Sun}} & \shortstack{Error of the\\tables} \\
\hline
April 30 & $23^{\mathrm{u}}$ & $57^{\mathrm{m}}$ & $4^{\mathrm{s}}16$ & $37^{\circ}$ & $29^{\prime}$ & $4^{\prime\prime}2$ & $+3^{\prime\prime}8$ \\
May 3 & 23 & 56 & 42.06 & 40 & 20 & 57.4 & $+1.0$ \\
5 & 23 & 56 & 29.87 & 42 & 16 & 9.9 & $+2.5$ \\
6 & 23 & 56 & 24.89 & 43 & 14 & 3.3 & $-2.0$ \\
7 & 23 & 56 & 20.06 & 44 & 11 & 59.0 & $-0.5$ \\
9 & 23 & 56 & 11.73 & 46 & 8 & 15.5 & $+\,2.6$ \\
\hline
\multicolumn{7}{r|}{Mean error of the tables} & $+1.8$ \\
\end{tabular}}
\end{center}

\clearpage
\SourceLeaf{504}
\begin{center}
\emph{Observations of the Moon.}

\smallskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrr|rrr|r}
1808 & \multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}} & \multicolumn{3}{c|}{\shortstack{Right ascension of the\\western $\MoonLeft$ limb}} & \shortstack{Error of the\\tables.} \\
\hline
May 2 & $5^{\mathrm{u}}$ & $20^{\mathrm{m}}$ & $37^{\mathrm{s}}63$ & $120^{\circ}$ & $34^{\prime}$ & $0^{\prime\prime}3$ & $+2^{\prime\prime}5$ \\
3 & 6 & 10 & 48.31 & 134 & 7 & 50.4 & $+0.6$ \\
4 & 7 & 0 & 59.58 & 147 & 41 & 52.8 & $+5.7$ \\
5 & 7 & 51 & 44.20 & 161 & 24 & 15.9 & $+6.2$ \\
6 & 8 & 43 & 44.35 & 175 & 25 & 30.6 & $+3.1$ \\
7 & 9 & 37 & 44.89 & 189 & 57 & 4.3 & $+2.3$ \\
8 & 10 & 13 & 19.15 & 205 & 7 & 5.8 & $+6.7$ \\
\hline
\multicolumn{7}{r|}{Mean error of the tables} & $+3^{\prime\prime}9$ \\
\end{tabular}}
\end{center}

The observations were compared with Mr \textsc{von Zach}’s new solar tables and \textsc{Bürg}’s lunar tables.

Mr \textsc{von Lindenau} also sent us 8 observed positions of \emph{Uranus}, 11 of \emph{Saturn}, 6 of \emph{Jupiter}, 9 of Venus and 8 of \emph{Mercury}. We shall give only the final results that Mr \textsc{von Lindenau} drew from them. The mean error of \textsc{de Lambre}’s Uranus tables at this epoch was $-0^{\prime\prime}8$ in longitude and $-16^{\prime\prime}$ in latitude. The mean error of the Saturn tables was $+9^{\prime\prime}1$ in longitude and $-4^{\prime\prime}3$ in latitude. Saturn was at opposition in 1808 on 9 May at $8^{\mathrm{u}}25^{\mathrm{m}}47^{\mathrm{s}}2$ mean time at Seeberg. The mean error of the Jupiter tables was $-1^{\prime\prime}6$ in longitude and $-1^{\prime\prime}9$ in latitude. Mr \textsc{von Lindenau} did not compare the observations of Venus and Mercury, because he found the tables of these planets no longer adequate to the present state of astronomy. For a year he has himself been collecting material for new tables of Venus, for which he has already gathered more than 200 good observations. With these and the equations of perturbation developed by \textsc{la Place}, he hopes soon to be able to produce something better than the existing tables.

Mr \textsc{von Lindenau} has made it the main object of his practical work during his stay at the Seeberg Observatory to determine refractions and the annual parallax of the fixed stars in right ascension. If there are grounds for believing that $\alpha$ Lyrae shows a parallax in declination of $4\ldots5^{\prime\prime}$, the parallax in right ascension must be $7^{\prime\prime}$, so that the difference between the positive and negative maxima rises to nearly one second of time. If such a star is compared with several small stars in its vicinity, one may therefore hope that a difference of this size will be detectable with the excellent 8-foot transit instrument by \textsc{Ramsden}. Admittedly, comparing it with small stars at the positive and negative maxima will present considerable \emph{practical} difficulties.

Mr \textsc{von Lindenau} has already begun observing refraction. Although it is still too early to draw a definite result, all his observations agree in giving, at a barometer reading of 28 inches and a temperature of $10^{\circ}$ Réaumur, a horizontal refraction of $37\ldots40^{\prime}$. (We note on this occasion that Inspector \textsc{Bessel} too has concluded from a very careful examination of \textsc{Bradley}’s observations that the usual value for horizontal refraction must be increased considerably). — More generally, after a year Mr \textsc{von Lindenau} will give astronomers a detailed account of the results of his stay at the Seeberg Observatory.

The entire building that houses the observatory proper has now been fully restored. Work is under way on rebuilding the residence, which will hopefully also be completed in the course of this summer.
\clearpage
%
\pdfbookmark[1]{Gauss on Laplace’s Exposition du système du monde}{en-laplace1808}
\clearpage
\fancyhead[L]{\small LAPLACE. EXPOSITION DU SYSTÈME DU MONDE.}
\SourceLeaf{505}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 119. pp. 1185..1192. 23 July 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Exposition du système du monde, par} M. \textsc{Laplace}, \emph{chancelier du Senat-Conservateur etc. Troisième édition, revue et augmentée par l'auteur. Chez Courcier,} 1808. 405 pages in quarto. With a portrait of the author.

The subject, plan, approach and value of this work, a classic of its kind whose earlier editions are in everyone’s hands, are too well known for us to dwell on them now. A detailed review of its contents, based on the German translation of the first edition, can already be found in issues 97 and 131 of these pages for 1798. The second edition, which appeared in 1799, had undergone no significant changes. We shall therefore confine ourselves here to the principal changes and additions that distinguish this third edition from the earlier ones. The increase in the number of pages already shows that the additions must be substantial, since the second edition had only 351 pages. They consist partly of a few larger additions and partly of a great many smaller ones. These make the treatment of the subjects more complete and their exposition more coherent, clearer, more fruitful and more interesting. A particular merit of this work is that it gives the latest and best-established numerical results of astronomy, insofar as such results belong in a general outline. In this respect it can all the more readily be regarded as an authority, since many of these determinations were established or prompted by the author’s own profound investigations. We believe that we shall do some readers a welcome service by picking out in this review the most important of those determinations that have been further improved since the 2nd edition.

The \emph{first book}, which deals with the \emph{apparent} motions of the celestial bodies, has gained two chapters. \emph{The tenth} is on the telescopic planets, Ceres, Pallas, Juno and Vesta, and \emph{the eleventh} is on the motion of the planets around the Sun. The second chapter of the second book, which had the same heading, has been omitted. The grounds for the true arrangement of the world do indeed stand out more clearly once it has been shown that the planets’ motions appear to us exactly as if they took place in epicycles whose centres always coincided with the Sun and moved with it around the Earth. For Venus and Mercury this can be proved from their phases together with the successive changes in their apparent diameters. For Jupiter and Saturn it can be proved from the eclipses of the satellites and the disappearances of the ring. These conclusions drawn from the facts therefore rightly belong in the first section, since they are independent of the choice of world system. Before the invention of telescopes, of course, these facts were unknown. In his system \textsc{Ptolemy} could therefore give only the ratio of the radii of the circles and epicycles for each planet and had to leave their absolute sizes undetermined.

We note the following improved numerical results from this book, referring to the pages of the second edition. The new decimal divisions are used throughout, as scarcely needs mentioning. On p. 6, the obliquity of the ecliptic for 1801 is $26^{\circ}\,07315$. Its secular decrease for the present century (p. 11) is $160^{\prime\prime}85$. On p. 16, the sidereal day is 0.997269672 of the mean solar day. On p. 17, the tropical year is now 365.242264 days. On p. 20, the sidereal revolution of the Moon takes 27.3216610716 days at the beginning of the 19th century. The sidereal revolution of the perigee takes 3232.58075
\SourceLeaf{506} days and that of the node 6793.42118 days. At the epoch for 1801 (midnight before 1 January in Paris), the mean longitude of the Moon is $124^{\circ}01299$, the perigee $295^{\circ}66824$ and the ascending node $17^{\circ}6933$. The eccentricity of the Moon’s orbit is 0.0548553, its inclination $5^{\circ}7222$, and the synodic revolution of the Moon takes 29.58058817896 days. We shall bring together the new determinations concerning the planets below. On p. 51, the major axis of the nutation ellipse is $59^{\prime\prime}56$ and the minor axis is $111^{\prime\prime}30$ in units of the parallel of latitude. On p. 55, the northern degree at mean latitude $73^{\circ}7$, which measured 100696 metres according to the French astronomers, comes to only 100316.1 metres according to the new Swedish arc measurement. A repeated measurement might also alter considerably the length of the degree measured by \textsc{Lacaille} at the Cape. It seems that perhaps rather too much weight has been placed on it as evidence of the irregularity of the Earth’s figure. To the account of the principal methods for determining longitude, \textsc{Laplace} adds the wish that all nations might agree to reckon longitude from some particularly distinctive natural landmark instead of from their chief national observatory. The peak of Tenerife would be especially well suited to this. On p. 81, the ratio of the specific weight of atmospheric air to that of mercury, at a barometer reading of 0.76 and the temperature of melting ice, is 1 to 10477.9. The whole section on measuring heights with the barometer and on the refraction of light is treated in greater detail.

In the \emph{second book}, on the true motions of the celestial bodies, we find few changes. In chapter VI (now V) the estimate of the probability that two observed comets with nearly identical elements are one and the same has been omitted, and in its place some conjectures about the action of the Sun’s heat on comets have been ventured. The table of the defining quantities for all the planets, on the other hand, has been completely revised. We therefore reproduce it here in full on account of its importance. We have already mentioned that \textsc{Laplace} now reckons the epoch from midnight between 31 December and 1 January.

\begin{center} \Needspace{140pt}
{\small\setlength{\tabcolsep}{6pt}
} \end{center}

Of the elements given here for the four new planets, the sets for Ceres, Pallas and Juno are the 11th, 9th and 6th by \textsc{Gauss}, respectively. For Vesta they are the ones Mr \textsc{Burkhardt} gave in the Connoissance des tems for 1809, for which only a few observations had been used at the time. We therefore leave them out here, since more accurate ones have long been known in Germany (Monatl. Corresp. Febr. 1808; Gött. gel. Anz. 1808 St. 14. 40. 107).

The \emph{third book}, on the laws of motion, has likewise received only a few small additions. They concern the expression of the first principles of dynamics in equations, the principle of least action, the concept of \emph{mass} and the two kinds of equilibrium.

In the \emph{fourth book}, on the theory of universal gravitation, the chapter on the perturbations of the planets’ elliptical motions has become the second chapter. Two new chapters have been added, one on the satellites of Saturn and Uranus and one on the attraction between the smallest parts of bodies that is perceptible only at imperceptible distances (attraction moléculaire). This last chapter gives an overview of the theory that \textsc{Laplace} developed in two supplements to his Mécanique céleste (De l'action capillaire, and Supplément à la théorie de l'action capillaire). He applied it with such surprisingly happy results to the mathematical explanation of the refraction of light, phenomena in capillary tubes, the attraction and repulsion of small bodies floating on a liquid, the adhesion of a disk to a liquid, the flotation of small solid bodies in a liquid of lower specific weight, and so on. These discoveries mark an epoch in physics. They open the way to a science that will be to nature in its smallest parts what the theory of gravitation is to nature on the large scale. We must reserve a fuller account of this for another occasion.

\SourceLeaf{508}
Among the smaller changes and additions in this section we also note the following. The great equation of Saturn reaches $9111^{\prime\prime}41$, and its period is $921\frac{1}{2}$ years. The great equation of Jupiter is $3720^{\prime\prime}36$. The masses of the planets are to the mass of the Sun as 1 to 2025810 for Mercury, 356632 for Venus, 337086 for the Earth, 2546320 for Mars, 1067.09 for Jupiter, 3534.08 for Saturn and 19504 for Uranus. The apparent diameter of Jupiter at distance 1 is $599^{\prime\prime}151$. The weights of a body at the equator of the Earth, at that of Jupiter and at that of the Sun are in the ratio 1000, 2566, 27933. Several additions have been inserted into the theory of the Moon. They concern the inequalities that depend on the flattening of the Earth and on the parallax of the Sun, the secular inequalities in the motion of the node and the apsides, and the equation discovered a few years ago whose period is 184 years. --- The section on Jupiter’s satellites has also been expanded in several respects.

The \emph{fifth book} contains the history of astronomy. Here too there are only outlines, but drawn by such a hand they hold great interest for the expert and the amateur alike. “An account of the advances of the most sublime of the natural sciences,” says \textsc{Laplace}, “advances that continue even amid the revolutions of empires, may console us for the misfortunes whose stories fill the annals of all peoples.” This part of the work, too, has been enriched by several additions and interesting reflections. Among them are the remarks on the traces of astronomical knowledge found among the Indigenous peoples of Mexico and Peru. The former knew the length of the tropical year very precisely. Their method of intercalation assumes a year of $365\frac{25}{104}$ days, or 365 days, 5 hours, 46 minutes and 9 seconds. It is quite remarkable that they did not know the division of time into weeks, which is found among all the peoples of the Old World, and that in its place they had a period of five days.

There are also six historical notes at the end of the work. The first concerns a couple of Chinese observations by \textsc{Tcheou-Kong}, according to which around the year 1100 before our era the obliquity of the ecliptic was $26^{\circ}5563$ and the right ascension of the star $\varepsilon$ in Aquarius was $297^{\circ}8096$. According to \textsc{Laplace}’s formulas, the former should have been $26^{\circ}5161$ and the latter $298^{\circ}7265$ in that year. To bring the latter numbers into full agreement, one would only have to go back another 54 years. The second concerns an account preserved for us by \textsc{Geminus} of what the Chaldeans knew about the Moon’s motion. The third concerns the observation of the solstice at Marseille by \textsc{Pytheas}. The fourth compares the values given by \textsc{Hipparchus} for the Moon’s motion with respect to the Sun, the perigee and the node with the determinations that follow from \textsc{Laplace}’s theory of secular inequalities. The fifth compares the greatest equation of the centre of the Sun, the position of aphelion, the length of the year and the obliquity of the ecliptic as determined by the Arabs with the latest values. Finally the sixth sets the determinations of the obliquity of the ecliptic by \textsc{Tcheou-Kong} in 1100 BC, \textsc{Pytheas} in 350 BC, \textsc{Ibn Junis} in 1000, \textsc{Cocheou-Kong} in 1280 and \textsc{Ulug-Beigh} in 1437, and the latest ones from 1801, alongside the results of the theory.
\clearpage
%
\pdfbookmark[1]{Gauss on Bode’s Astronomical Yearbook for 1810}{en-bode1810review}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\SourceLeaf{509}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 155. pp. 1545..1552. 26 September 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Available from the author and through \textsc{Fr. Braunes} on commission. \emph{Astronomical Yearbook for the Year} 1810, \emph{with a Collection of the Latest Papers and Reports Relating to the Astronomical Sciences. By} \textsc{J. E. Bode}. 1807. 268 pages in octavo and one engraved copperplate. Berlin.

This esteemed yearbook is indispensable to every astronomer. Its first part, which contains the astronomical calendar, is arranged as it was in the preceding volume. The worthy editor, however, has always worked tirelessly to make it more useful and has paid attention to proposals and requests to that end. We therefore take the liberty of presenting some such requests, which we know for certain several other astronomers have long shared. The detailed explanation of the calendar and its use has not been reprinted since the volume for 1800. We find this very commendable. The fairly long article would take up space that could be put to better use, and \emph{most} of its contents can in any case be assumed familiar to anyone who wants to observe the sky. Some parts of the explanation concern arbitrary conventions and matters that are not self-evident. These really should become a regular feature or be incorporated in some other way into the calendar. For example, no one would guess that all the planetary positions are given for midnight in true Berlin time, except those of Venus and Mercury, whose positions are for noon. Anyone unable to consult the volume for 1800 remains in doubt about this. The same applies to the occultations of fixed stars by the Moon, which are given for true time rather than the mean time now used by almost all astronomers. With the apparent obliquity of the ecliptic, the nutation is always given with its sign reversed. This convention hardly explains itself. One would naturally expect to subtract the nutation from the apparent obliquity, which includes it, to obtain the mean obliquity. With the entry in the yearbook the reverse is true. Nor can we approve of Mr \textsc{Bode} still giving the obliquity of the ecliptic from Mr \textsc{von Zach}’s older solar tables. According to the newer observations that English, French and Italian astronomers have been making for many years, it is $8^{\prime\prime}$ too large. Consequently all the Sun’s declinations in the yearbook are also too large and, if relied on, give incorrect altitudes of the pole depending on the season. It would also be desirable for Mr \textsc{Bode} to replace the inconvenient practice of giving times in morning and afternoon hours with the convention astronomers use. We know of several instances in which stellar occultations and eclipses of Jupiter’s satellites were missed solely because the times were given in civil time. Following a request made by a reviewer in issue 41 of the Literaturzeitung for 1797, Mr \textsc{Bode} has included heliocentric longitudes and latitudes in his planetary positions since 1800 and has left out the right ascensions in exchange. We have never been satisfied with this. We believe that geocentric right ascension and declination are the most essential quantities in an astronomical ephemeris. We would sooner do without all the other planetary columns than these two indispensable quantities. Every astronomer would surely welcome the addition of the distances from Earth on several counts, since these distances are indispensable in determining aberration. The reasons that reviewer had for requesting the heliocentric positions do not seem all that signif\SourceLeaf{510}icant to us. We believe that little use can be made of these two columns, especially since Mr \textsc{Bode} gives the oppositions and conjunctions of the planets among the monthly phenomena, and these could if need be be derived just as easily from the geocentric positions. Many years of using astronomical ephemerides have prompted further requests that we could add here. They would, however, be difficult to carry out without more extensive changes to the form and arrangement of the ephemerides. We therefore restrict ourselves to one request. By granting it the distinguished editor would greatly oblige all those who do much work on planetary and cometary computations and for whom calculating the positions of the Sun always takes a great deal of time. In very many cases that expenditure of time could be avoided altogether if the distances of the Sun from the Earth, or their logarithms, were given for every day of the year, even if necessary with one decimal place fewer than Mr \textsc{Bode} supplied in the last four volumes. The editor could make up for the slight increase in work by leaving out the seconds in the Moon’s longitudes and latitudes. They take an enormous amount of work to calculate and, we believe we can say, are little used if at all.

Our remarks on the arrangement of the yearbook have been prompted solely by our sincere wish to see it made still more useful. We now turn to the papers that give the astronomical yearbook lasting value. 1) Investigation of the true elliptical motion of the comet of 1769, by \textsc{Fr. W. Bessel}. This paper was submitted in competition for a prize of 30 Friedrichsd’or that an anonymous person had offered for the best astronomical paper or the most remarkable discovery. Mr \textsc{Bessel} was awarded only one half, and the other went to Mr \textsc{Huth} as co-discoverer of the two comets of 1805. Several astronomers had already worked on the elliptical orbit of that comet, and Father \textsc{Asklepi} had investigated it most carefully. The subject certainly deserved to be taken up again. The extensive reforms of our star catalogues and solar tables especially invited a new investigation, since with their help one could hope for much more reliable results. Mr \textsc{Bessel} has now treated the subject so thoroughly and so well that there is nothing left to wish for. If we may grant that the fundamental positions which Mr \textsc{Bessel} derived from a new and extremely careful analysis of all the good observations are reliable to within $5^{\prime\prime}$ in right ascension and declination, the comet’s orbital period is bounded by $1691\frac{3}{5}$ and 2673 years. Mr \textsc{Bessel}’s procedure for calculating the effect of refraction deserves particular attention. It is a pity that several misprints have completely disfigured the relevant formulas, so they cannot be used at all without consulting a later detailed article on the subject in the Mon. Corresp. 2) On the geographical longitude of Havana, by Mr \textsc{Oltmanns}. From the observations of \textsc{Churrucca}, \textsc{Robredo}, \textsc{v. Humboldt} and \textsc{Galiano}, the mean is $5^{\mathrm u}\,38^{\mathrm m}\,51^{\mathrm s}5$ west of Paris. 3) Tables for reducing the altitudes of Polaris to the meridian altitude, for the latitude of Berlin. 4) Apparent variations in the brightness of Algol for the years 1808, 1809, 1810, by Professor \textsc{Wurm}. 5) Third and fourth lists of the comparative brightness of the fixed stars, by Mr \textsc{Herschel}. 6) On the true geographical longitude of the degree of latitude measured in Peru, by Mr \textsc{Oltmanns}. From observations by \textsc{Humboldt}, \textsc{Ulloa} and the French academicians, the mean longitude of Quito is $5^{\mathrm u}\,24^{\mathrm m}\,20^{\mathrm s}$. The latest volume of the Connoissance des tems for 1809 still gave $5^{\mathrm u}\,21^{\mathrm m}\,0^{\mathrm s}$, following \textsc{Bouguer}. 7) Tables for calculating the annual change in the right ascension and declination of the fixed stars. Several errors have crept into this article. The action of the Sun and the Moon does not produce the annu\SourceLeaf{511}al change of $50^{\prime\prime}15$ in longitude, further increased by $0^{\prime\prime}135$ by the change in the obliquity of the ecliptic, as the author puts it. The action of the Sun and Moon produces the so-called lunisolar precession. The shift of the ecliptic slightly reduces it. That shift has the same cause as the decrease in obliquity, but the two must not be confused. The shift brings the precession down to $50^{\prime\prime}15$ or, according to more precise determinations, to $50^{\prime\prime}10$, the observed value. The coefficients of the variable part of the precession in right ascension and the formula for the change in declination should be exactly alike. The rule for calculating the change in the annual variation is also wrong. 8) A contribution to methods for using a series of lunar distances to calculate geographical longitudes, by Mr \textsc{Jabbo Oltmanns} (the difference between the apparent and true distances is calculated for three instants and determined from them by interpolation for all the observations). 9) Astronomical observations in Prague in 1806, by Messrs \textsc{David} and \textsc{Bittner}. 10) A method of determining the geographical positions of terrestrial objects from observed azimuths, angles of elevation and relative heights, with some auxiliary tables for calculating barometric height measurements, by Mr \textsc{Jabbo Oltmanns}. The procedure admittedly offers little accuracy, but it need not be dismissed in entirely unknown regions where other observations are lacking. 11) On \textsc{Troughton}’s tubular pendulum, by Mr \textsc{Schnitter} of Aachen. The yearbook for 1808 described \textsc{Troughton}’s invention in such a way that even the inventor’s own figures for the expansion of brass and steel did not yield the correct compensation. Mr \textsc{Schnitter} deserves thanks for drawing attention to this and to the fact that perfect compensation requires all the rods that expand downwards to be made of steel. The reviewer, however, has \textsc{Troughton}’s original article (\textsc{Nicholson}’s philosophical journal, vol. IX) before him and believes he must point out that the error lies solely in the yearbook’s incorrect translation. \textsc{Troughton}’s instructions are exactly as they must be according to Mr \textsc{Schnitter}’s account. 12) Astronomical observations and remarks by Mr \textsc{van Beeck Calkoen}. 13) Observation of the occultation of $\alpha$ in Scorpius on 2c.\ March 1805 and of the solar eclipse of 16 June 1806 on the island of Leon near Cadiz, by Mr \textsc{Canelas}. 14) Astronomical observations at Vienna in 1806, by Mr \textsc{Triesnecker}. 15) Discovery and observation of a fourth new planet by Dr \textsc{Olbers}. 16) Observation and calculation of the orbit of the comet of 1806, observations of Vesta and Juno, and stellar occultations, by Mr F. W. \textsc{Bessel}. 17) Measurement of the apparent size of Vesta, by Mr \textsc{Schröter} (on 26 April 1807 the apparent diameter was $0^{\prime\prime}488$, which gives a true diameter of 68 miles). 18) Observation of Vesta and calculation of the elements of its orbit and of its motion for 1808, by Dr \textsc{Gauss}. 19) Observations of Vesta at Berlin, by the editor. 20) Astronomical observations and remarks by Mr \textsc{Fritsch} in Quedlinburg. The observations of the planets, including those of Juno in 1807 when it was very difficult to observe, do Mr \textsc{Fritsch} credit, although they are of no use to the astronomer for lack of adequate time determinations. 21) On a mercury pendulum, by Mr \textsc{Th. Blacker} in London. 22) Astronomical observations by Mr \textsc{Lalande}. 23) Observations on the climates and atmosphere of Saturn, by Dr \textsc{Herschel}. The changes in the colour of Saturn’s polar regions noted by Dr H. appear to be periodic, and Mr H. regards them as proof of the existence of an atmosphere. Astronomical observations at Berlin Observatory in 1806. The upheavals of war in the autumn of that year caused various disruptions and interruptions. 25) Motion of Pallas and Juno in 1808 (calculated in advance). 26) On observed differences in the apparent magnitudes of some stars, by Dr \textsc{Koch} in Danzig. 27) Astronomical observa\SourceLeaf{512}tions in Spain (drawn from several Spanish publications). 28) Some remarks on physical astronomy, by Mr \textsc{Huth} in Frankfurt an der Oder. 29) A contribution to the determination of geographical longitude, by Mr \textsc{Oltmanns}. 30) Count \textsc{von Platen}’s proposed method for solving an astronomical problem rests essentially on converting products of sines into sums, as astronomers used to do before logarithms were invented. It is now more convenient to calculate with logarithms in most cases. The reviewer finds the proposed method inconvenient in precisely the cases the author discusses. 31) A proposed method of determining horizontal refraction from geographical longitude, by Mr \textsc{Oltmanns} (using the Moon’s distances from the Sun low in the sky). 32) Mr \textsc{Fischer}’s supplement to the paper on the best shape for objective mirrors in the yearbook for 1806. Here Mr F. withdraws his mistaken claim that spherical mirrors are preferable to parabolic ones. 33) Various astronomical observations and reports. One report deserves attention. Mr \textsc{Hecker} observed a fifth-magnitude star at Remplin near $\alpha$ in Equuleus on 17 August 1804. It was never seen again. We only wonder why Mr \textsc{Hecker} did not report this immediately, when it might have been useful.
\clearpage
%
\pdfbookmark[1]{Gauss on Picot and Sigorgne}{en-picot1808}
\clearpage
\fancyhead[L]{\small ANZEIGEN.}
\hypertarget{native-512-lower}{}\label{native-512-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 164. pp. 1639..1640. 13 October 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Geneva. In the May 1808 issue of the Bibliothèque Britannique, under the heading \emph{Sur les vingt-une dernières Comètes et les nouvelles planètes; par le Prof.} \textsc{P. Picot}, we find an excerpt from a letter by \textsc{Olbers} giving some information (well enough known here) about the latest comet and the four new planets. The compilation of the parabolic elements for the 21 most recent comets to have appeared since 1790 is valuable. It uses the most reliable determinations, \emph{nine} of which are by \textsc{Olbers} himself. This excellent astronomer also gives us reason to hope for a paper of his own on his well-known hypothesis about the origin of the asteroids. --- Also, \emph{Demonstration de la création immédiate de la terre en état solide, et de l'impossibilité des causes physiques pour la formation de sa figure, par Mr. l'Abbé} \textsc{Sigorgne}. Sigorgne argues that the Earth could have been neither liquid nor soft when it acquired its rotation, since both the degree of latitude measured by \textsc{Lacaille} at the Cape of Good Hope and the various degrees of latitude measured in the Northern Hemisphere had proved that the Earth was irregular in shape. It would already have had to be a solid body at the time and hence would have had to be flattened at the poles beforehand. The reviewer considers the premises unsettled and the inference unsound. \textsc{Lacaille}’s degree of latitude may need a fresh correction just as much as the one in Lapland did. Even the one measured in Peru is still open to doubt. The Earth is undoubtedly irregular to some degree, but one can by no means conclude from this that it could not have formed through physical causes. The Earth could have become a perfectly regular body only if all parts of the mass from which it formed had been perfectly fluid and had remained so until they had arranged themselves according to the laws of hydrostatics.
\clearpage
%
\pdfbookmark[1]{Gauss on Bouvard’s Jupiter and Saturn tables}{en-bouvard1808}
\clearpage
\fancyhead[L]{\small BOUVARD. JUPITER UND SATURN.}
\SourceLeaf{513}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 177. pp. 1761..1764. 5 November 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Available from Courcier. \emph{Tables astronomiques publiées par le bureau des longitudes de France. Nouvelles tables de Jupiter et de Saturne calculées d'après la théorie de M. }\textsc{Laplace}, \emph{et suivant la division decimale de l'angle droit; par M.} \textsc{Bouvard}. 1808. In quarto. Paris.

These tables must be regarded as a continuation of the solar and lunar tables published in 1806 and already reviewed in issue 95 of these pages for 1807. They are the precious fruit of more than 20 years of work in which \textsc{Laplace} continued to refine his investigations of the perturbations that so complicate the motions of the two largest planets in our solar system. It is well known how successfully this great geometer overcame every difficulty here, as in all the other branches of physical astronomy he made the subject of his research, and made these recalcitrant motions yield to calculation. We owe it to him that we can now calculate this motion almost as accurately as we can observe it. The earlier tables of Jupiter and Saturn, based on \textsc{Laplace}’s first investigations and calculated by \textsc{Delambre}, had even then seldom differed from the sky by as much as half a minute. Since then \textsc{Laplace} has carried the calculation of the perturbations much further, and \textsc{Bouvard}, taking those calculations into account, has determined new elliptic elements from a most careful analysis of all the oppositions observed over half a century. This work has led to agreement three times as close. The latest results of this work, namely the motions of Jupiter and Saturn expressed as formulas, have already been published in part 8 of the Mécanique céleste, p. 337. In the present work we now find them put into tables. We have little to add about their arrangement, since in most respects it agrees with the arrangement already familiar from \textsc{Delambre}’s solar tables. Times are reckoned from midnight instead of noon. The anomalies measured from perihelion and the equations were all made positive by adding a constant quantity to each, and subtracting the sum of all these additions again from the equation of the centre (which was made positive where necessary by adding 400 decimal degrees), the elliptic radius vector and the distance from the north pole used in place of latitude. All these conventions have long met with astronomers’ approval, apart from the new way of reckoning time, which was adopted without any apparent benefit. The use of the decimal division of the quadrant in these 'tables is meant as an attempt to accustom astronomers to it gradually. As long as solar and sine tables with the old division still have to be used alongside them, however, this is more of an inconvenience than a help.

The introduction preceding the tables first describes each of them. It then gives the formulas used to calculate them. These differ from those given in the Mécanique céleste at the place cited only in that all epochs and variable coefficients have been reduced from 1750 to 1800. Finally the introduction gives the full calculation of an observation of Jupiter made on 2 April 1806, in which the tables differ by $20^{\prime\prime}0$ in longitude and by $19^{\prime\prime}7$ in latitude ($6^{\prime\prime}8$ and $6^{\prime\prime}4$ in the sexagesimal division). This is the error in the geocentric position. The introduction then shows how to derive the error in the heliocentric position from it. Since the calculated radius vector has to be regarded as perfectly accurate here, the introduction should have pointed out that the procedure can be appl\SourceLeaf{514}ied with some confidence only where a moderate error in the radius vector has very little effect on longitude and latitude. That means only for distant planets or near opposition, and with moderate inclinations or near the nodes.

Since these tables of Jupiter and Saturn are based entirely on the more recent observations, it is interesting to see how accurately they represent earlier observations. Especially noteworthy in this respect is the conjunction of the two planets observed by \textsc{Ibn Junis} in Cairo on 31 October 1007. According to \textsc{Bouvard}’s calculation, the tables differ from the observation by $11^{\prime}\,25^{\prime\prime}$ in longitude and $6^{\prime}\,56^{\prime\prime}$ in latitude (sexagesimal division), which scarcely exceeds the possible error of observation. We should also note that a small error in the great equation for both Jupiter and Saturn was found after the present tables appeared. A term had been taken with the wrong sign. This change in the great equation also requires a small change in the epochs and mean motions. The result is that to $q^{\mathrm{IV}}$ (Mécan. cél., vol. 4, p. 338) one must add
\[
\begin{aligned}
&51^{\prime\prime}98 + t.0^{\prime\prime}4156\\
&{}- (73^{\prime\prime}58 - t.0^{\prime\prime}0103)\sin(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})\\
&{}+ (47^{\prime\prime}63 + t.0^{\prime\prime}0287)\cos(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})
\end{aligned}
\]
and to $q^{\mathrm{V}}$ (ibid.)
\[
\begin{aligned}
&-127^{\prime\prime}13 - t.1^{\prime\prime}0212\\
&{}+ (179^{\prime\prime}952 - t.0^{\prime\prime}025192)\sin(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})\\
&{}- (116^{\prime\prime}541 + t.0^{\prime\prime}070196)\cos(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})
\end{aligned}
\]
This reduces the error in longitude mentioned above to $5^{\prime}\,22^{\prime\prime}$, small enough to attribute to the observation without hesitation.

\clearpage
%
\pdfbookmark[1]{Gauss on Humboldt and Oltmans}{en-humboldt1808}
\clearpage
\fancyhead[L]{\small HUMBOLDT. CONSPECTUS LONGITUDINUM ETC.}
\hypertarget{native-514-lower}{}\label{native-514-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 193. p. 1928. 3 December 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Conspectus longitudinum et latitudinum geographicarum, per decursum annorum} 1799 \emph{ad} 1804 \emph{in plaga aequinoctiali ab} \textsc{Alex. de Humboldt} \emph{astronomice observatarum, calculo subjecit} \textsc{Jabbo Oltmans}. 16 pages in folio. Available from \textsc{F. Schöll} and \textsc{J. G. Cotta} in Paris and Tübingen.

As is well known, a separate part of Mr \textsc{von Humboldt}’s great work is to be devoted to the valuable gains for the geography of tropical America from his travels. There we can expect to find all of his numerous astronomical observations in full, together with a very careful analysis of them by Mr \textsc{Jabbo Oltmans}, who has already earned a good reputation. Printing that work will take considerable time, however, so this summary compilation of the principal geographical positions has been prepared in the meantime. It contains only the final results. Nearly three hundred determinations are given here, based for the most part on Mr \textsc{von Humboldt}’s own observations. One cannot help admiring the energy and versatility of a man who took on so many different aims at once and knew how to achieve each as if he had been able to devote his time and energies to it alone.
\clearpage
%
\pdfbookmark[1]{Gauss on Harding’s star atlas}{en-harding1809}
\clearpage
\fancyhead[L]{\small HARDING. HIMMELSATLAS.}
\SourceLeaf{515}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 61. pp. 601..607. 17 April 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\textsc{K. L. Harding}. \emph{New Star Atlas}. \emph{First Instalment}, containing sheets I. II. V and IX. Available from the author and through \textsc{Friedrich Perthes} on commission in Hamburg, 1809.

We are pleased to announce the first fruits of an undertaking that experts and lovers of astronomy have eagerly awaited for several years. The hardships of the times put serious obstacles in its way, but fortunately they did not hold up its progress. The need for highly detailed charts of the sky that were as accurate as possible had often been felt before, especially when comets appeared. Since the discovery of Ceres and the three other new sister planets, this need has become urgent for anyone wishing to observe, or even just to see, these remarkable celestial bodies. Anyone with an interest in astronomy must therefore be delighted to see this gap filled, and filled as well as these first four sheets show. Our distinguished colleague decided on this undertaking more than five years ago, soon after the discovery of Ceres and Pallas. His plan at first was admittedly somewhat more limited and called for charting only those zones of the sky in which the two planets could appear to us. Marking out these zones gave rise at the time to an interesting analytical problem that Professor \textsc{Gauss} solved in the Monatliche Correspondenz (August 1804 [p. 106 of this volume]). Professor \textsc{Harding} began his work under the happiest auspices. The discovery of a third new planet ({\LatitudeSymbols οὐ τύχης ἀλλ' ἀρετῆς εὐτυχούσης ἔργον}, as \textsc{Delambre} says in Plutarch’s words) was, as it were, an advance reward for the extensive work he undertook. Yet this very discovery and Dr \textsc{Olbers}’s successful discovery of a fourth planet in 1807 already made it necessary to extend the plan. Convinced of the importance of the undertaking, and in response to repeated requests from other astronomers, Professor \textsc{Harding} dropped the original restrictions altogether and extended the project to the whole sky of the fixed stars, as far as it is of interest to European observers and as far as adequate means of charting it are available. The only traces left of that first limited plan are therefore in the numbering and arrangement of the charts. It is of course also most convenient for those interested in this new representation of the starry sky that the sheets covering parts of the zodiac of the new planets appear first, so that the most pressing need is met as soon as possible.

Professor \textsc{Harding} has included \emph{all} stars for which \emph{reliable} determinations or observations exist. He has also entered, from his own observations, a considerable number of stars that do not yet appear in any catalogue, and he will soon add these determinations to the atlas. Given how much has been done, especially recently, to improve our knowledge of the fixed stars, readers can judge for themselves how far this new atlas must surpass all its predecessors in the richness of its contents. The constellation Aquarius, for example, has 108 stars in \textsc{Flamsteed}’s charts and 343 in the large charts by \textsc{Bode}, whereas we count 1444 stars on Professor \textsc{Harding}’s sheets IX and VIII. The latter is intended for the second instalment, though we already have an engraved copy in hand. It is hard to decide which is the great\SourceLeaf{516}er merit of these charts, this wealth of material itself or the unprecedented care with which it has been used. All earlier makers of star charts plotted the stars as given in the sources they considered best. Some, like Professor \textsc{Bode} in his atlas, succeeded by careful comparisons, conjectures and perceptive criticism in removing many errors of all kinds, which were inevitable in catalogues of fixed stars containing such an enormous number of figures. Yet many errors that these methods could not detect were bound to go unnoticed and pass into the charts. That is why earlier star charts contain so many stars that are nowhere in the sky and never have been. For example, Professor \textsc{Harding} has found no fewer than 15 such stars among \textsc{Bode}’s 343 stars in Aquarius and proportionately many more in some other constellations. The only way to avoid these errors was to check \emph{every} star carefully \emph{in the sky itself} before entering it on the charts. For an undertaking on this scale, that almost seemed beyond the powers of one person, yet Professor \textsc{Harding} considered it indispensable in making a new atlas. Accordingly, there is not a single star in these charts whose actual presence in its place Professor \textsc{Harding} had not first verified for himself.

These general remarks on the spirit in which the undertaking is being carried out make it easy to judge its scientific value. We would like to add a few words about the appearance of the charts. Professor \textsc{Harding} thought it best to use a much smaller format than \textsc{Bode}’s, partly for ease of use and partly to avoid raising the price too much --- both considerations that matter greatly to astronomers. The sheets are $16\frac{3}{4}$ Paris inches high and $20\frac{1}{2}$ inches wide, so their area is only about a third of that of \textsc{Bode}’s charts. On the first four sheets, where the declinations do not extend beyond 30 degrees north and south, it seemed unnecessary, rightly, to choose a proper projection. Degrees of right ascension and declination are therefore drawn to the same scale throughout (about $5\frac{6}{7}$ Paris lines). This also makes the charts more convenient to use in several ways, far outweighing the slight distortion, which is barely noticeable even at the highest declinations. Each sheet thus covers 42 degrees of right ascension and $34\frac{1}{2}$ degrees of declination. In right ascension the first sheet extends from $359^{\circ}$ to $41^{\circ}$, the second from $39^{\circ}$ to $81$, and so on, so that the first joins up again with the ninth, which runs from $319^{\circ}$ to $1^{\circ}$. The grid showing each degree of right ascension and declination has been kept for ease of use. Apart from this grid and the boundaries and names of the constellations, the charts contain only what someone buying them for actual use would look for, as opposed to someone collecting pretty pictures. That is, they contain the stars and the designations generally accepted for them, the letters of \textsc{Bayer} or the numbers of \textsc{Flamsteed}. The figures of the constellations themselves are entirely out of use in the present state of the science and would only have disfigured the background of the charts in the eyes of an expert. They have rightly been left out altogether, which is precisely what makes it possible to show so many stars clearly and neatly. On average one will be able to count more than 2000 stars per sheet. If the whole work consists, as the author plans, of 24 sheets, most of which are already fully drawn, the atlas will contain about 50000 stars.

Some readers may wish that the author had added a grid for the degrees of longitude and latitude as well as the one for right ascension and declination, \SourceLeaf{517}especially to make it easier to plot the positions of planets, which astronomical ephemerides usually give only by longitude and latitude. This grid was deliberately left out to keep the framework of black lines from interfering any more than necessary with the visual impression made by the star patterns in the charts. In its place, however, Professor \textsc{Harding} will give a very convenient, carefully calculated table in the text to be added at the end. With it any amateur can easily draw this grid by hand with a pen in their own copy, perhaps in a different colour if they wish, to serve both purposes at once. Perhaps the author would be willing to make this useful table available earlier in a suitable place for those who own the first instalment.

It remains only for us to name the regions of the sky shown on the four sheets of the first instalment. To save as much space as possible and avoid needless repetition, the charts are divided by degrees of right ascension and declination instead of by constellation. Most constellations are therefore split across the charts. The informed amateur hardly needs to be told that this makes no difference at all. Sheet No. I. extends in declination from $13^{\circ}$ north to $21\frac{1}{2}^{\circ}$ south; it thus contains parts of Pisces and Aries, most of Cetus, and a small part of Eridanus. On sheet No. II. from $28\frac{1}{2}^{\circ}$ north to $6^{\circ}$ south, one finds most of the rest of Aries and Cetus, almost all of Taurus and George’s Harp, and parts of Eridanus and Orion. Sheet No. V. from $27^{\circ}$ north to $7\frac{1}{4}^{\circ}$ south shows a large part of Leo, parts of Leo Minor and Crater, and most of Virgo and Berenice’s Hair. Finally sheet No. IV. from $5^{\circ}$ north to $29\frac{1}{4}^{\circ}$ south shows part of Capricorn, the Balloon, the Southern Fish, the Sculptor’s Workshop, Cetus, Pisces, Pegasus and Equuleus, and most of Aquarius. --- We end this notice with the wish that all those who care about the flourishing of the sciences and the encouragement of genuinely German perseverance in truly useful work will now do their part to support and sustain this undertaking, which we cannot recommend highly enough. May it bear abundant fruit for this lofty science in years to come, as the finest reward for its worthy author.
\clearpage
%
\pdfbookmark[1]{Gauss on Humboldt and Bonpland’s Voyage}{en-voyage1809}
\clearpage
\fancyhead[L]{\small VOYAGE DE HUMBOLDT ET BONPLAND.}
\hypertarget{native-517-lower}{}\label{native-517-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 91. pp. 898..904. 10 June 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Voyage} \textsc{de Humboldt} \emph{et} \textsc{Bonpland}. \emph{Quatrième Partie, Astronomie et Magnetisme. Premier Volume, contenant un recueil d'observations astronomiques, d'opérations trigonométriques, et de mesures barométriques, faites pendant le cours d'un voyage aux régions équinoxiales du Nouveau-Continent, depuis} 1799 \emph{jusqu'en} 1803. First instalment 1808, second instalment 1809. Large quarto, 279 pages. Available from \textsc{Schöll} and \textsc{Cotta} in Paris and Tübingen.

The importance and astonishing number of the geographical positions that our celebrated countryman \textsc{von Humboldt} determined on his journey through tropical America would alone be enough to rank it among the foremost scholarly expeditions to the New World. What makes the undertaking unique is that so very much was accomplished \emph{by one man}, and that all of it was only one of the aims that this exceptional man pursued with equal enthusiasm. We could wish for nothing more than for the wealth of observations Mr \textsc{von Humboldt} brought back to Europe to be analysed and used without hur\SourceLeaf{520}ry or superficiality, with as much conscientiousness and care as possible. Fortunately, Mr \textsc{von Humboldt} found in Mr \textsc{Oltmanns} a man who was equal to this lengthy and difficult task and undertook it with exemplary fidelity and unflagging diligence. Mr \textsc{Oltmanns} had already given valuable proof of these admirable qualities. Mr \textsc{von Humboldt} could entrust this young astronomer with deriving the results from his observations without hesitation. Mr \textsc{von Humboldt}, however, went further. So that everyone could judge for themselves the quality of his observations, the accuracy of \textsc{Oltmanns}’s calculations and the relative reliability of the results, he decided to publish all his original observations in full, alongside the main steps of \textsc{Oltmanns}’s calculations. These rare observations, so important to the geography of America and secured amid such unusual hardships and dangers, certainly deserve this honour. Even so, \emph{most} of them are of such a kind that one could hardly hope to derive appreciably more accurate results from them in the future than they already yield.

According to a report by Mr \textsc{Oltmanns}, Mr \textsc{von Humboldt} himself gives the necessary information about the instruments he took on his journey in the introduction to this work. We do not know whether the introduction has already been printed. We gather only from a few incidental notes that the instruments most often used were a chronometer by \textsc{Berthoud} and a sextant by \textsc{Ramsden}. A small two-inch sextant by \textsc{Troughton} was used from time to time, and in a few places we also find mention of a small quadrant by \textsc{Bird}. The determinations of latitude are based most often on altitudes of the Sun, more rarely on altitudes of stars. The longitudes were determined mostly by chronometer, though at the more important places eclipses of Jupiter’s satellites and lunar distances were also observed, and at Cumana a solar eclipse was observed once as well. Understandably, the measured latitudes cannot claim the degree of accuracy obtainable with fixed instruments or repeating circles, and none of the longitude determinations can be fully guaranteed to within one minute of arc. This, of course, cannot lessen the value of the observations in a country where the positions of many of the places Mr \textsc{von Humboldt} located had previously been uncertain by several degrees and where most had never been determined at all.

It would be out of keeping with the purpose of our Göttingische gelehrte Anzeigen to follow our traveller step by step and give a detailed account of all his determinations. We will therefore give a brief account of the three books that make up the two instalments before us. The \emph{first book} covers the stay in Spain and the crossing to South America. Mr \textsc{von Humboldt} determined the positions of the following places: Barcellona, Montserrat, Col de Balaquet, Venta de la Sienita, Valencia, the ruins of Sagunt, Madrid, Aranjuez, Corunna and St. Croix on Teneriffa. For some of these places good determinations by other observers already exist. Their excellent agreement with Mr \textsc{von Humboldt}’s determinations shows how much confidence the latter deserve. Here, and later for every place for which other determinations were available, whether older or newer, Mr \textsc{Oltmanns} set them alongside \textsc{Humboldt}’s in order to confirm or correct them by his. These discussions are especially important and valuable for the places that must be regarded as the key points for all the longitude determinations made in South America, namely Cumana and Caraccas. They therefore make up a considerable part of the \emph{second} and \emph{third books}. After a very careful analysis of \textsc{Humboldt}’s observations for these two important places, \textsc{Oltmanns} arrives at the following results:
\SourceLeaf{521}
\begin{center} \begin{tabular}{@{}lll@{}} \textit{Cumana}, Long. & $4^{\mathrm h}\,26^{\mathrm m}\,0^{\mathrm s}$ & Lat. $10^{\circ}\,27^{\prime}\,52^{\prime\prime}$ N. \\ \textit{Caraccas}, Long. & $4\quad 37\quad 40$ & Lat. $10\quad 30\quad 50$ N. \\ \end{tabular} \end{center}
\noindent The rest of the second book is taken up with the determinations for the islands of Tabago and Trinidad, the the mouths of the Orinoko and various places on the coast of New Andalusia. The rest of the third book concerns the great journey into the interior of South America. On that journey Mr \textsc{von Humboldt} determined the positions of a large number of remarkable places on the Orinoko and Cassiquiare and established beyond doubt that the former is connected to the Amazon River by the latter and the Rio Negro. This part of \textsc{Humboldt}’s journey is all the more important because all earlier maps of these regions were extremely inaccurate. Some even gave latitudes that were wrong by more than 4 degrees.

The value of astronomical observations from these parts of America can only be properly appreciated when one considers the many difficulties observers face there. In Caraccas the weather is so changeable that it must be counted a rare stroke of luck when an expected observation succeeds. Of the twenty-seven nights Mr \textsc{von Humboldt} patiently stayed up to observe eclipses of Jupiter’s satellites, most were lost altogether. Sometimes the sky is still completely clear 5 minutes before an expected event, and in an instant it is overcast. On 16 December 1799, when a satellite was due to be eclipsed, Mr \textsc{von Humboldt} already had the planet in his telescope’s field of view under a perfectly clear sky. His assistant \textsc{Bonpland} was already counting the seconds. Just one more minute and the observation would have been made. But suddenly a fog arises so thick that even the planet can no longer be seen. In the wilds of the Orinoko the observer’s situation is stranger still. During the night, writes Mr \textsc{von Humboldt}, we were frightened by the roaring of tigers all around us, accompanied by the howling of our dogs. The crocodiles, drawn by the fire our Indigenous guides had lit on the bank, reared halfway out of the water, as if they wanted to observe us. But in time one grows indifferent even to such scenes through repeated exposure.

Appended to the second book is a paper by Mr \textsc{von Humboldt}, entitled \emph{Essai sur les refractions dans la zone torride}. Can the same refraction table be used in different climates? He considers this interesting question from several points of view, some of them new. Mr \textsc{von Humboldt} first considers the influence of varying proportions of the constituents of the atmosphere and of the state of its humidity. He shows that they give no reason to expect refraction to differ from one climate to another. More important is how the law governing the decrease in temperature in the higher layers of air affects refraction at low altitudes and at the horizon. It is therefore of the greatest importance to ask whether this law is the same in the different zones of the Earth. Mr \textsc{von Humboldt} carried out several very remarkable experiments that directly address this question. They agree to a surprising degree on the decrease in temperature in the torrid zone. The combined result is a height of 122 toises for a decrease of 1 degree Réaumur. This is almost exactly what \textsc{Gay-Lussac} found in a balloon at a height of 6980 metres above Paris. It therefore seems that in the warm season the law is exactly the same in the temperate and torrid zones. At lower thermometer readings, however, the temperature seems to fall more slowly with height. In the absence of direct observations on this, Mr \textsc{von Humboldt} adds the results Mr \textsc{Mathieu} derived from two well-known observations made \SourceLeaf{522}in Torneå in very severe cold, using \textsc{Laplace}’s hypothesis on the decrease in air density. For a decrease of 1 degree Réaumur they give a height of $156\frac{1}{2}$ toises. This result would lead one to expect that a different table from the one for the temperate zone is needed for refraction in the frigid zone, rather than in the torrid zone. That is just the opposite of what \textsc{Bouguer} on the one hand and \textsc{Maupertuis} and \textsc{Lemonnier} on the other maintained. It is known, however, that \textsc{Bouguer} himself altered his observations to make them agree with the supposedly smaller refractions. There is also evidence to the contrary from \textsc{Legentil}’s observations in Pondichery, likewise in the torrid zone, recalculated by \textsc{Delambre}. They agree quite well with \textsc{Bradley}’s table and disagree with \textsc{Bouguer}’s. Finally, Mr \textsc{von Humboldt} himself made several observations of refraction in Cumana, Caraccas, Acapulco and on the island of Cuba, which give values consistently higher than \textsc{Bouguer}’s table. For all these reasons it seems best to keep using in the torrid zone the refraction table constructed in the temperate zone until a skilled observer, equipped with instruments appropriate to modern observing practice, has made a series of numerous observations covering the most varied states of the atmosphere in the torrid zone. In the temperate and frigid zones, on the other hand, the lower the thermometer reading in the lowest layer of air, the more slowly the temperature falls in the higher layers. This will make it necessary to change the way our refraction tables account for temperature. Alas! \textsc{Delambre}’s remark greatly discourages any hope of ever settling the matter. Even with the barometer and thermometer readings almost unchanged, refraction at the horizon often varies by 4 minutes, and no reason for this is known.

We must also note that the printing of this work by \textsc{Humboldt} has an outward elegance befitting its intrinsic worth. We wish we could say as much for the accuracy of the printed numerical data themselves, but we were sorry to find that in this respect the proofreading was rather careless. Publishing the original observations is valuable only insofar as all the figures can be trusted. It is therefore to be expected that the editor will make another careful comparison with the manuscript and conscientiously list all the misprints at the end.
\clearpage
%
\pdfbookmark[1]{Gauss on the Connoissance des tems for 1810}{en-connoissance1810}
\clearpage
\fancyhead[L]{\small CONNOISSANCE DES TEMS.}
\hypertarget{native-522-lower}{}\label{native-522-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 95. pp. 939..943. 17 June 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1810; \emph{publiée par le bureau des longitudes. De l'imprimerie impériale} 1808. Large octavo. Paris.

We pass over in silence the calendar and the other regular articles, whose arrangement has stayed the same. We mention only that the table of geographical longitudes and latitudes has again received some additions of no small importance, chiefly \SourceLeaf{523}several valuable new determinations from the island of Cyprus, Arabia and the Red Sea. The \emph{Additions}, which are the main reason for this review, open, as in the preceding two annual volumes, with Mr \textsc{Bouvard}’s observations at the Imperial Observatory during 1806. They fill 80 pages. Besides the Sun and Moon, we find all the older planets there, but this time no observations at all of Ceres, Pallas or Juno. \textsc{Bouvard} observed the comet \textsc{Pons} discovered in Marseille in November from 21 November to 19 December. There are fairly numerous eclipses of Jupiter’s satellites, and five stellar occultations in all, with ingresses only ($g$ in Leo on 9 January, $\zeta$ in Cancer on 1 March, $\theta$ in Ophiuchus on 1 June, $\xi$ in Gemini on 8 September, 19 in Pisces on 20 November). — Next come Chinese observations from the year 147 before our era onward, sent in by Father \textsc{Gaubil} in 1749. They are limited to close conjunctions and occultations of the Moon and planets with one another and with fixed stars, with no further details and usually with only the day given, without the hour. Little practical use can therefore be made of them. — A note by \textsc{J. C. Burckhardt} on \textsc{Hevel}’s and \textsc{Dörfel}’s contributions to the theory of cometary motion. — The sixth and final collection of \textsc{Messier}’s observations, from 1752 to the end of 1759. It includes two lunar eclipses, many occultations of stars by the Moon, still more numerous eclipses of Jupiter’s satellites, and two comets. One of these, \textsc{Halley}’s, was first found on 21 January 1759. At his teacher \textsc{Delisle}’s request, \textsc{Messier} had to keep the discovery secret until the beginning of April. — \textsc{Vidal}’s observation at Mirepoix of the superior conjunction of Mercury and the inferior conjunction of Venus in September and October 1807. — Observation of the great comet of 1807 by the same observer, from 27 November to 4 March 1808. — Observations of the same comet by \textsc{Paul Ciera} at the Royal Observatory in Lisbon (from 7 October to 29 November) and by \textsc{Olbers} in Bremen (from 8 October to 14 February 1808). — Measurement of an arc of the Earth’s meridian and of a degree perpendicular to the meridian in the East Indies, by Brigade Major \textsc{William Lambton}. This is an excerpt from the Calcutta Memoirs. The baseline measured 40006 English feet. The endpoints of the measured meridian arc were

\begin{center}\begin{tabular}{@{}lll@{}}\emph{Paudree} & Latitude & $13^{\circ}\,19^{\prime}\,49^{\prime\prime}018$ \\ \emph{Trivandepcrum} & Latitude & $11\quad44\quad52.\,59$ \\ \end{tabular}\end{center}
\noindent From this, a degree of latitude was found to be 60495 fathoms or 56763 toises. A degree of longitude was found to be 61061 fathoms or 57294 toises. The extent of the arc from which the latter was determined is unspecified, so we cannot judge how much accuracy to assign to it. Comparing the two would give the excessively large flattening $\frac{1}{205,67}$. Compared with the French arc measurement, the degree of latitude would give a flattening of $\frac{1}{817}$. — Observations at the Lisbon Observatory by \textsc{Paul Ciera} (apart from three occultations of the star $\alpha^2$ in Cancer by the Moon, in 1807, on 20 February, 16 April and 14 October, these are all eclipses of Jupiter’s satellites). — A method for calculating transit corrections for the transit telescope, by \textsc{Delambre}. It is a very lengthy paper, though it may be useful to less experienced observers. Mr \textsc{Delambre} seems to regard the following observation as new. Comparing several transits with their right ascensions, without using the level, absolute sidereal time, or anything else related to the observer’s zenith, can bring the transit telescope into an hour circle only, and cannot bring it into the meridian. But we cannot believe that anything so obvious could ever have escaped a thoughtful astronomer. — The lunar eclipse of 4 January 1806, observed by \textsc{Vidal} at Mirepoix. — Observations at the Imperial Observatory in Marseille by \textsc{Thulis}, from 1796..\SourceLeaf{524}1806. — Observation of the great comet of 1807 at Montauban by \textsc{Duc-la Chapelle}. — Observations at Viviers by \textsc{Flaugergues} in 1807. — Mr \textsc{von Zach}’s general tables of aberration and nutation, reprinted from his well-known work. Likewise the general tables of aberration and nutation by \textsc{Gauss}, reprinted from the Monatl. Correspondenz, together with a derivation of the formulas on which they are based. — History of astronomy for 1808. This time it consists solely of excerpts from recently published astronomical works. In \textsc{von Zach}’s \emph{Tabulae speciales}, Mr \textsc{Delambre} takes the opportunity to give the formulas underlying his tables of planetary aberration, which are used again in that work. The other works are \textsc{Cagnoli}’s \emph{Star Catalogue}, \textsc{Monteiro-da-Rocha}’s \emph{Mémoires sur l'astronomie pratique}, translated from Portuguese into French, the French translation of \textsc{Cagnoli}’s trigonometry from the second edition, the first instalment of the astronomical part of \textsc{Alexander von Humboldt}’s voyage, \textsc{L. W. Pfaff}’s \emph{de tubo Culminatorio Dorpatensi brevis narratio}, \emph{Dorpati} 1808, and the \emph{Efemeridi astronomiche di Milano per l'anno} 1809. This list shows that although the volume has somewhat fewer original papers than some of its predecessors, the \emph{Connoissance des tems} is still a very valuable reference work for astronomers. In it they can expect to find news of everything in astronomy most worth knowing. — After these excerpts comes a report on the final results of the French arc measurement, extended as far as the island of Formentera. A triangle was used in which one side measured 82555 toises. This brings the whole arc from Dunkirk to Formentera to $13^{\circ}\,12^{\prime}\,22^{\prime\prime}$ and reduces the metre from 443,296 lines to 443,2958 lines, leaving it virtually unchanged. The volume closes with some improvements to the solar and lunar tables published by the Bureau des Longitudes, a newly calculated table for the equation of time for 1800 together with the secular changes, and \textsc{Bouvard}’s meteorological observations made in 1806.
\clearpage
%
\pdfbookmark[1]{Gauss on Lindenau’s solar-diameter investigations}{en-lindenausolar1809}
\clearpage
\fancyhead[L]{\small DIAMETER OF THE SUN.}
\hypertarget{native-524-lower}{}\label{native-524-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 113. pp. 1121..1126. 17 July 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

In a letter of 8 June to our Professor \textsc{Gauss}, Mr \textsc{von Lindenau} reported the \emph{results of investigations into the diameter of the Sun}, which deserve special attention. He was prompted to make these investigations when he tried to determine the Sun’s diameter from the duration of its transits, using a fairly substantial number of culminations of the Sun observed at the Seeberg Observatory. He found differences that he hesitated to ascribe solely to observational errors, since they seemed very clearly to follow a definite \emph{period}. He therefore decided to examine all the Greenwich observations from 1750 to 1786 for this purpose, and the results are indeed very remarkable. Mr \textsc{von Lindenau} first grouped the results by individual year for the diameters of the Sun, all reduced to the mean distance of the Earth from the Sun, as the following table shows:

\SourceLeaf{525}\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c||c|c|c}
\shortstack{Year of\\obser-\\vation}&\shortstack{Mean result for\\the solar\\semidiameter at\\the mean\\distance}&\shortstack{Number of\\obser-\\vations}&\shortstack{Year of\\obser-\\vation}&\shortstack{Mean result for\\the solar\\semidiameter at\\the mean\\distance}&\shortstack{Number of\\obser-\\vations}\\ \hline
1750 & $962^{\prime\prime}63$ & 37 & 1773 & $961^{\prime\prime}42$ & 56 \\
1751 & $961.82$ & 42 & 1774 & $961.22$ & 32 \\
1752 & $961.61$ & 61 & 1775 & $960.86$ & 62 \\
1753 & $961.81$ & 53 & 1776 & $960.75$ & 53 \\
1754 & $962.30$ & 71 & 1777 & $960.45$ & 81 \\
1755 & $961.81$ & 46 & 1778 & $960.36$ & 71 \\
1765 & $962.44$ & 65 & 1779 & $960.92$ & 41 \\
1766 & $962.70$ & 46 & 1780 & $960.80$ & 37 \\
1767 & $961.57$ & 77 & 1781 & $960.09$ & 50 \\
1768 & $961.53$ & 72 & 1782 & $960.26$ & 37 \\
1769 & $961.23$ & 65 & 1783 & $959.84$ & 42 \\
1770 & $961.66$ & 47 & 1785 & $959.93$ & 65 \\
1771 & $961.82$ & 64 & 1786 & $959.65$ & 55 \\
1772 & $961.84$ & 56 & & & \\
\end{tabular}\end{center}

It is very striking that the Sun’s semidiameter decreases steadily here, step by step. Yet so considerable a decrease in the body of the Sun itself in so short a time is quite inconceivable. A decrease of 3 seconds in its semidiameter would amount to nearly a hundredth of its entire volume. The cause of this phenomenon can therefore presumably be sought only in the telescope, in the observer’s eye, or in the way the observations were made. — Grouping the individual determinations by season gave equally striking results. Throughout this whole series of years, with only a few exceptions, there were unmistakable changes that recurred periodically. The mean values for the individual months, all reduced to the 15th, were as follows:

\begin{center}\begin{tabular}{l|c||l|c}
&\shortstack{Semidiameter\\of the Sun}&&\shortstack{Semidiameter\\of the Sun}\\ \hline
January & $960^{\prime\prime}17$ & July & $960^{\prime\prime}14$ \\
February & $961.16$ & August & $961.00$ \\
March & $961.52$ & September & $961.70$ \\
April & $961.22$ & October & $961.80$ \\
May & $961.20$ & November & $961.16$ \\
June & $960.00$ & December & $960.43$ \\
\end{tabular}\end{center}

There are two maxima, which can be placed at the beginning of April and October, and two minima, which can be placed at the beginning of January and July. The difference between the extremes can be estimated at one and a half seconds for the semidiameter and thus three seconds for the diameter. To some it may admittedly seem rather doubtful that such small quantities can be settled by \emph{timing observations} that, taken individually, often show much larger differences. On the other hand, the great accuracy with which \textsc{Bradley} and \textsc{Maskelyne} always observed at Greenwich, the extraordinarily large number of observations, and the regularity of the changes in the results all weigh too heavily against treating these differences as mere chance and as consequences of observational errors. One might first think of attributing them to the influence of the seasons on the atmosphere, and thus to a change in irradiation, or to an effect on the sensitivity of the eye. But in that case the two different extremes would, to all appearances, have to fall in the hottest and coldest periods, whereas the observa\SourceLeaf{518}tions give the same diameter at both times. An \emph{elliptical shape of the solar body}, on the other hand, would account for the phenomenon very naturally. Suppose the Sun is an ellipsoid generated by revolution about its axis of rotation. Denote the radius of the solar equator by $a$ and the semiaxis by $b$. Further, denote the inclination of the solar equator to the Earth’s equator by $i$, the right ascension of the ascending node of the former plane on the latter by $N$, and the right ascension of the Sun by $A$. Finally, denote the apparent semidiameter of a sphere of radius $a$ seen from distance $1$ by $r$. A simple derivation shows that the semidiameter deduced from the observed culmination time and reduced to the mean distance will be

\[ r\left(1-\tfrac{1}{2}\left(1-\frac{bb}{aa}\right)\cos(A-N)^2\sin i^2\right) \]

Earlier astronomers determined the position of the solar equator. Taking its ascending node on the ecliptic to be at longitude $78^{\circ}$ and its inclination to the ecliptic to be $7\tfrac{1}{2}$ degrees gives $i = 26^{\circ} \, 2^{\prime}$, $N = 16^{\circ} \, 55^{\prime}$. The extreme values of the semidiameter will therefore occur when $A-N$ is either $0$, or $90^{\circ}$, or $180^{\circ}$, or $270^{\circ}$. In the first and third cases, on 8 April and 12 October, that semidiameter will be $= r\left(1-\left(1-\dfrac{bb}{aa}\right).\,0{,}09631\right)$. In the second and fourth cases, on 8 July and 6 January, the semidiameter will be found to be $= r$. The former will be smaller or larger according as the Sun is a flattened or elongated spheroid. It is very curious that the observed phenomena require the latter hypothesis under this explanation. In fact, they are represented very well if one sets $\dfrac{bb}{aa}-1 = \tfrac{1}{58}$, or $\dfrac{b}{a} = \tfrac{17}{116}$, or sets the equatorial flattening of the solar body at $\tfrac{1}{117}$. Mr \textsc{von Lindenau} finds somewhat less, namely $\tfrac{1}{140}$. — To see what direct measurements would establish about this shape, Mr \textsc{von Lindenau} also derived the vertical solar diameters from the differences between the zenith distances of the two limbs, using just as many observations. The results are as follows:

\begin{center}\begin{tabular}{c|c||c|c}
Year & \shortstack{Mean solar\\semidiameter} & Year & \shortstack{Mean solar\\semidiameter} \\ \hline
1765 & $963^{\prime\prime}81$ & 1775 & $963^{\prime\prime}15$ \\
1766 & $964.28$ & 1776 & $962.71$ \\
1767 & $963.88$ & 1777 & $961.74$ \\
1768 & $963.40$ & 1778 & $962.47$ \\
1769 & $964.07$ & 1779 & $962.85$ \\
1770 & $963.31$ & 1780 & $962.63$ \\
1771 & $962.89$ & 1781 & $961.94$ \\
1772 & $963.36$ & 1782 & $961.84$ \\
1773 & $963.16$ & 1783 & $961.52$ \\
1774 & $963.46$ & & \\
\end{tabular}\end{center}

Here too, as with the horizontal diameters, there is a progressive decrease. The vertical diameters are consistently greater than the horizontal ones by a few seconds ($3^{\prime\prime}65$ on average). Mr \textsc{von Lindenau} calculated an equatorial flattening of $\tfrac{1}{288}$ from this. Professor \textsc{Gauss} finds somewhat less still, namely $\tfrac{1}{420}$. Thus both the comparison of the horizontal solar diameters measured at different seasons with one another and the comparison of the mean horizontal diameters with the mean vertical ones point to an elongated shape for the Sun, insofar as the precision of the measurements themselves can be trusted, even though the estimates of ellipticity do not agree. The harder it is to understand how the surface of the solar body could be in equilibrium with such a shape, the more eager \SourceLeaf{519}one will be to learn the details of Mr \textsc{von Lindenau}’s interesting investigation soon.

We also take this opportunity to share a list that Mr \textsc{von Wisniewski}, an extraordinary member of the St Petersburg Academy of Sciences, sent from Astracan to Dr \textsc{Olbers}, who passed it on to us. The list gives several occultations of stars by the Moon that are still to occur this year and that are absent from \textsc{Bode}’s Astronomisches Jahrbuch. We wish to draw observers’ attention to them and thereby perhaps obtain some observations corresponding to those Mr \textsc{von Wisniewski} is to make in the Russian Empire. The list is calculated for the horizon of a place at latitude $52^{\circ}\,31^{\prime}$ and longitude $2^{\mathrm u}\,0^{\mathrm m}$ east of Greenwich. — —

Several of these occultations are already listed in the Connoissance des tems.
\clearpage
%
\pdfbookmark[1]{Gauss on Rossel’s account of the d’Entrecasteaux voyage}{en-rossel1809}
\clearpage
\fancyhead[L]{\small VOYAGE DE DENTRECASTEAUX.}
\hypertarget{native-519-lower}{}\label{native-519-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 167. pp. 1657..1663. October 21, 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Voyage de} \textsc{Dentrecasteaux}\emph{, envoyé à la recherche de la Pérouse. Publié par ordre de Sa Majesté l'Empereur et Roi.} \emph{Rédigé par} M. \textsc{de Rossel}\emph{, ancien capitaine de vaisseau.} \emph{Tome second.} \emph{A Paris} 1808. 692 pages in quarto. Paris. The first part of this work, which contains the account of the voyage itself, has already been reviewed in these pages (above, p. 1065). This second volume is devoted entirely to astronomical and nautical observations and is divided into two main parts. The first describes the instruments and examines in general how much accuracy can be achieved with them and under what circumstances observations can best be made. The second presents in the greatest detail, arranged in tables, the astronomical observations made during the voyage on the frigate La Recherche, including some made on the other frigate, L'Esperance. The astronomical observations that matter so much to the safety of navigation, and the work of determining latitude and longitude from them, usually fall to people who have had no mathematical training as such and have generally acquired little more than a mechanical skill in observing and calculating. That is the context of the treatise that forms the first part. It is certainly a very valuable work by an observer as knowledgeable and experienced as Captain \textsc{Rossel}, and aspiring seamen would do well to study it to sharpen their judgment of the value to assign to 'observations. Amateurs who observe on land will also read it with profit. One can only wish that this treatise did not form part of so expensive a work, with which it really has no direct connection, or that it were at least made available to more readers in a separate printing. We would also have liked smaller subdivisions to make the work easier to consult. There are sections, to be sure, but sections 119 pages long. Of the two chapters into which the treatise is divided, the first deals with the instruments carried by the two frigates and also explains the particular merits of each instrument. Besides several \textsc{Bordai} reflecting circles, each frigate carried an astronomical repeating circle for use on land, a marine chronometer, an astronomical clock, a counter, an achromatic telescope, a dip \SourceLeaf{526}compass of a new design, and an azimuth compass. At several places the dip compasses were also used to test the duration of the needle's oscillations in the magnetic meridian, and \textsc{Rossel} includes a table for reducing the oscillations to infinitesimally small ones. The whole apparatus was enclosed in a case with glass panes, but the case had to be opened for these experiments. \textsc{Rossel} therefore thinks that the movement of the air may sometimes have made the experiments somewhat uncertain. Finally, the author describes the construction of an astronomical tent of the kind carried by each ship for use in observations on land. — The second chapter explains the nature and limits of errors arising from the instruments, the observations themselves, or the tables, and how to correct them or at least reduce them as far as possible. The various kinds of observations are discussed here in 9 sections. §. I. Determining the time from individual altitudes. Among other things, the author draws attention to the effect of errors made in determining the dip of the horizon. He therefore recommends always observing from as high above the surface of the sea as practicable. The same remark clearly applies to all angles of altitude observed at sea. §. II. Determining latitude from meridian altitudes. \textsc{Rossel} considers solar altitudes near the zenith accurate to within only 2..3 minutes. His reason for regarding the measurement as less reliable in these circumstances does not quite convince us. He says that when the reflecting circle is rocked, the image of the Sun separates only very slowly from the sea horizon, so that the actual vertical circle of contact cannot be determined accurately. Attempts to take stellar altitudes at sea never succeeded. Even under the most favorable conditions, errors of up to 5 minutes could not be avoided. This may be due in part to the imperfect optics of the French instruments, whose telescopes have much too small an aperture. \textsc{Rossel} puts the accuracy of latitudes determined from lunar altitudes at 3 minutes by day and 4 minutes by night. But this includes 1 minute for error in the Moon's declination taken from the ephemerides. That error could easily be avoided by taking the trouble to calculate the declination from the longitude and latitude, which the ephemerides usually give to the second. §. III. Determining latitude from two solar altitudes off the meridian. The indirect methods of solution are rightly recommended in preference to the direct one, even though the direct solution does not necessarily require calculations as lengthy and laborious, or so complicated a distinction among many cases, as \textsc{Rossel} believes. There is nothing new here about the solution itself. But the effects of errors in the observations, in estimating how far the ship has moved between the observations, and in the rate of the clock are discussed in great detail. The final result is that with this method one can always determine latitude to within 4 to 5 minutes, even in the worst case, when all the errors conspire in the same direction, provided the necessary precautions are taken in selecting the observations. What is said about the relative accuracy of the various indirect methods of calculation may be rather superfluous in the cases that arise in practice. §. IV. Observing the Sun's azimuth to determine the declination of the magnetic needle. \textsc{Rossel} points out that the declination measured aboard ship off the coast sometimes differs considerably from the value found a short distance away on land. The observations near Tenerife that we give below offer a striking example. §. V. Determining longitude from measured distances of the Moon from the Sun and from fixed stars. This section contains several valuable practical remarks that carry all the more weight because they come from long experience. The author is surely right in saying, “Anything that can make so delicate an observation easier is valuable. We know of \SourceLeaf{527}none that calls for greater natural aptitude. We are therefore firmly convinced that when scholars have done everything their genius can suggest to perfect this method, the observer’s skill will still have much to add.” — In calculating lunar parallax to reduce the measured distances, \textsc{Rossel} takes the spheroidal shape of the Earth into account only insofar as the horizontal parallax at the latitude of the place of observation is smaller than the equatorial parallax. He neglects the inclination of the vertical to the radius drawn toward the Earth's center. Admittedly, this makes little difference for observations of the kind that can be made with ordinary French reflecting circles. But in our opinion \textsc{Rossel} has misjudged the effect of this last circumstance. He considers only that the parallax is calculated for an incorrect \emph{altitude}, and forgets that its \emph{direction} is also affected. We therefore think he is mistaken in concluding that this somewhat inaccurate method of calculation distorts the result most when the Moon is near culmination. As a rule, the error is greatest precisely when the Moon is near the prime vertical. §. VI. Determining longitude by marine chronometers. §. VII. How the longitudes determined by lunar distances must be combined with the differences of longitude obtained from marine chronometers. §. VIII. Determining longitude from occultations of stars and eclipses of Jupiter's satellites. §. IX. Determining the azimuths of terrestrial objects (relevemens).

The second part of the work contains the observation journal itself. It is preceded by a table of the errors of \textsc{Mason}'s lunar tables based on simultaneous Greenwich observations, and by the corrections derived from it for the longitudes determined during the voyage. To single out any of the observational results that are so important for the geography of the South Seas would be outside the plan of these \emph{Göttingische gelehrte Anzeigen}. It would be all the less necessary, since a very full extract of the geographical determinations is already available in the \emph{Monatliche Correspondenz}. Still, some readers may be glad to see here the few determinations made with the magnetic needle that were omitted in that journal. At \emph{Brest}, on September 20, 1791, the northward dip of the needle was found to be $71^{\circ}\,30^{\prime}$ and the duration of an infinitesimally small oscillation $2^{\mathrm s}02$. At \emph{Santa Cruz} on Tenerife, on October 21, 1791, the northward dip was $62^{\circ}\,25^{\prime}$ and the mean period of oscillation $2^{\mathrm s}081$. The declination of the needle aboard the Recherche was $18^{\circ}\,7^{\prime}$ N. W., at the observatory $21^{\circ}\,33^{\prime}$, and on the mole $23^{\circ}\,43^{\prime}$. At \emph{Port du Nord} in Van Diemen's Land, on May 11, 1792, the dip was $70^{\circ}\,50^{\prime}$ southward, the mean period of oscillation $1^{\mathrm s}869$, and the declination $8^{\circ}\,1^{\prime}\,12^{\prime\prime}$ N. E. On the island of \emph{Amboina}, on October 9, 1792, the dip was $20^{\circ}\,37^{\prime}$ southward and the period of oscillation $2^{\mathrm s}403$. At \emph{Port au Sud} in Van Diemen's Land, on February 7, 1793, the declination was $2^{\circ}\,33^{\prime}\,47^{\prime\prime}$ N. E. with one needle and $3^{\circ}\,10^{\prime}\,24^{\prime\prime}$ with the other. The dips were $72^{\circ}\,22^{\prime}$ and $70^{\circ}\,48^{\prime}$ southward, and the periods of oscillation $1^{\mathrm s}8498$ and $1^{\mathrm s}817$. At \emph{Sourabaya} on the island of Java, on May 9, 1794, the dip was $25^{\circ}\,40^{\prime}$ southward, and the period of oscillation was $2^{\mathrm s}429$ with one needle and $2^{\mathrm s}485$ with the other. The various observations of the duration of the oscillations thus seem to show that the intensity of the magnetic force at the equator is considerably weaker than at higher latitudes.
\clearpage
%
\pdfbookmark[1]{Gauss on Regner and the solar parallax}{en-regner1810}
\clearpage
\fancyhead[L]{\small SOLAR PARALLAX.}
\SourceLeaf{528}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 17. pp. 161..166. January 29, 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Mr \textsc{Lars Regner}, professor of astronomy at Uppsala and a member of the Royal Society of Sciences there, has sent in an essay entitled \emph{Supplementum ad historiam de Parallaxeos Solaris inventione, illustriss.\ scientiarum Societatis regiae Gottingensis dijudicationi subjectum}. Its substance is as follows. Mr. \textsc{Regner} first recounts that he had already been convinced in 1806 that the solar parallax accepted by astronomers was wrong, and that early the following year he had sent a short paper on the subject to the St Petersburg Academy of Sciences. Mr. \textsc{Fuss}, the Academy's secretary, had replied that the paper had been given to Mr. \textsc{Schubert} for assessment and that Schubert had found it erroneous and false. Mr. \textsc{Fuss} himself had no doubt that merely pointing out the source of the errors would suffice to convince Mr. \textsc{Regner} that his paper was wrong. He also offered to send the entire report itself. But Mr. \textsc{Regner} did not wait for it. Convinced that the criticism outlined to him was unjust, he had his paper printed in Uppsala with some explanations and then sent it to St Petersburg again. Mr. \textsc{Fuss} thereupon sent him Mr. \textsc{Schubert}'s report itself without further ado.

Mr. \textsc{Regner} next gives an extract from his printed paper (which has not otherwise come to our attention). Its main point is the observation that, if the Sun's parallax is assumed to lie between $8^{\prime\prime}5$ and $8^{\prime\prime}9$, the Sun's attraction on the Moon is considerably greater than the Earth's attraction on it. From this observation (which is indeed correct), Mr. \textsc{Regner} thinks he must conclude that this parallax cannot possibly be right. For the Moon, attracted more strongly by the Sun than by the Earth, would (on Mr. \textsc{Regner}'s view) have to leave the Earth and describe its own orbit around the Sun. Indeed, even if one assumed that the Moon was attracted by the Sun only as strongly as by the Earth, the two attractions would cancel each other completely at new moon. The Moon would move along the tangent and would thus immediately enter a region where the Sun's attraction predominates. Mr. \textsc{Regner} seeks to clarify this last claim with a figure in which he labels the Earth, the Moon and the Sun on a straight line by $T$, $b$, $S$ and then shows that the points on the perpendicular straight line erected at $b$ would recede from $T$ faster than from $S$. (How could Professor \textsc{Regner} forget that while the Moon moved along the tangent, the Earth would of course not remain at $T$, but would move along of its own accord by virtue of its tangential velocity, so the Moon's distance from it need not decrease at all? Likewise there is nothing contradictory in a \emph{greater} attraction toward the Sun. It follows \emph{only} that the Moon's orbit in absolute space must become concave toward the Sun at new moon. One can easily see that it really is so even by treating the orbit as an epicycloid and neglecting the inequalities in the motion of the Earth and the Moon.)

Mr. \textsc{Regner} now adds an extract from Mr. \textsc{Schubert}'s report. In \textsc{Schubert}'s judgment Mr. \textsc{Regner} must have written the paper either in great haste or in jest. For if he meant it seriously, it would follow that the author knew neither the method by which the solar parallax had been determined nor the \emph{first principles} of the three-body problem. \textsc{Schubert} supports the first claim by showing that one must assume an error of 27 minutes in the observations of the transit of Venus if the solar parallax were 21 seconds, which Mr. \SourceLeaf{529}\textsc{Regner}, on the view mentioned above, regards as the smallest admissible value. To substantiate the second claim, \textsc{Schubert} shows that Mr. \textsc{Regner} has confused the Moon's absolute motion with its motion relative to the Earth. In considering the latter, the Sun's attraction on the Moon is immaterial in itself. The sole consideration is how much it differs from the Sun's attraction on the Earth. This difference, however, is small compared with the Earth's attraction on the Moon. (Readers who are not altogether unfamiliar with the elements of physical astronomy will gladly excuse us from going further into \textsc{Schubert}'s explanation.)

Mr. \textsc{Regner} finally adds Animadversiones in relationem D\textsuperscript{nı} \textsc{Schubert} ad Scient. Imperial. Petropolitanam de Scripto parallaxin Solis tractante. We pass over his long complaints of the injustice by which he believes Mr. \textsc{Schubert} has hurt and insulted him, and merely give a brief account of how Mr. \textsc{Regner} seeks to rid himself of the charges. He first tries to cast doubt on the accuracy of the observations of the transits of Venus in 1761 and 1769, which \textsc{Lalande} had put at a few seconds of time or a few tenths of a second of arc. He maintains that such accuracy was simply unattainable with the telescopes used at the time and that \emph{for that reason} one must allow that the observational errors could well add up to 27 minutes of time, and declare the observations then made quite unfit for determining the solar parallax! (We cannot bring ourselves to add anything about such a way of defending oneself.)

Mr. \textsc{Regner} now thinks there is nothing left for him to do but refute Mr. \textsc{Schubert}'s second charge. He begins with a few commonplaces about the harm done by blind submission to authority and inherited errors in the sciences, for which he thinks this is just the place. He says it has ever since been believed, on \textsc{Newton}'s word alone, that at equal distances the effect of the Sun's attraction is equally great on the Earth and on the Moon. But he considers that proposition entirely false and puts the following in its place. When equal forces act on two bodies of unequal masses, the bodies acquire unequal velocities inversely proportional to their masses. (Why must we remind Professor \textsc{Regner} here that this proposition can be true only if we mean equal \emph{motive} force, as mechanics distinguishes it from accelerative force, and that the Sun exerts motive force on celestial bodies only insofar as it acts on their individual parts, thus exerting more motive force on the whole the more parts it attracts?) To defend this proposition Mr. \textsc{Regner} flatly denies the evidential force of the experiments with bodies falling under the bell jar of an air pump, partly because the times of fall are too short and partly because the air can never be \emph{entirely} removed. In Mr. \textsc{Regner}'s opinion the feather falls as fast as the ducat under the bell jar solely because the remaining air offers more resistance to the feather than to the gold coin. In a completely empty space the feather would fall faster by as much as its mass is smaller. He likewise thinks that the phenomenon of two spheres of equal volume and unequal masses, suspended by threads of equal length, making pendulum oscillations at the same rate (which, incidentally, is quite untrue insofar as the resistance of the air is still perceptible) is incontrovertible proof of his very proposition. For the smaller mass, he reasons, must be acted on by that much greater a force for it to overcome the same resistance as easily and fall as fast. Finally, Mr. \textsc{Regner} finds another proof of his proposition in the equilibrium of two bodies of unequal masses on unequal lever arms inversely proportional to those masses, because the virtual velocities here are in the inverse ratio of the masses. As Mr. \textsc{Regner} now takes all this to settle that \SourceLeaf{530}the effect of the Sun's attraction is greater on the Moon than on the Earth by as much as the former's mass is smaller than the latter's, he finds it easy to show that Mr. \textsc{Schubert}'s conclusions are inadmissible.

Neither the space nor the purpose of these pages allows us to go beyond this account and anticipate the conclusions that our readers will readily draw for themselves.
\clearpage
%
\pdfbookmark[1]{Gauss on Lindenau’s 1810 solar-diameter report}{en-lindenausolar1810}
\clearpage
\fancyhead[L]{\small DIAMETER OF THE SUN.}
\hypertarget{native-530-lower}{}\label{native-530-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 95. pp. 937..940. June 16, 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

In no. 113 of last year's \emph{Göttingische gelehrte Anzeigen} [p. 517 of this volume], we reported the remarkable results that Mr. \textsc{von Lindenau} had obtained for the Sun's diameter from the Greenwich observations of 1750... 1786. The astronomer has since extended his investigations to the more recent observations of 1787... 1798 and has communicated the results to our Professor \textsc{Gauss} in a letter of 23 May. It is interesting that they agree very well with the earlier results, and they therefore deserve all the more attention, at least from a practical point of view. First of all, the semidiameters reduced to the mean distance again show a kind of periodic inequality at different seasons, as the following table illustrates.

\begin{center} \begin{tabular}{l|c||l|c} & Solar semidiameter & & Solar semidiameter \\ \hline January & $959^{\prime\prime}70$ & July & $959^{\prime\prime}22$ \\ February & $959.99$ & August & $959.98$ \\ March & $960.41$ & September & $960.19$ \\ April & $959.80$ & October & $960.10$ \\ May & $959.81$ & November & $960.07$ \\ June & $959.00$ & December & $958.75$ \\ \end{tabular} \end{center}

These observations can be represented quite well by setting $\frac{bb}{aa} - 1 = \frac{1}{92}$ in the formula on the page cited, p. 1125 [p. 519 of this volume] (where, incidentally, a misprint gives 0.9631 instead of 0.09631). This value is somewhat smaller than the one found there, but is also positive.

Mr. \textsc{von Lindenau} finds the mean solar semidiameters from all the individual observations in the different years as follows:

\begin{center} \begin{tabular}{l|c|c} & \begin{tabular}{c}Solar\\semidiameter\end{tabular} & \begin{tabular}{c}Number of\\observations\end{tabular} \\ \hline 1787 & $959^{\prime\prime}26$ & 62 \\ 1788 & $959.10$ & 75 \\ 1789 & $959.68$ & 95 \\ 1790 & $959.33$ & 80 \\ 1791 & $959.51$ & 91 \\ 1792 & $960.24$ & 65 \\ 1793 & $959.59$ & 75 \\ 1794 & $959.96$ & 62 \\ 1795 & $960.05$ & 64 \\ 1796 & $960.02$ & 48 \\ 1797 & $959.99$ & 70 \\ 1798 & $960.03$ & 72 \\ \end{tabular} \end{center}

\SourceLeaf{531}
As to the apparent progressive decrease in the solar semidiameter, grouping \textsc{Maskelyne}'s observations over thirty-three years into three periods gives the following results:

\begin{center} \begin{tabular}{c|c} & Solar semidiameter \\ \hline 1765... 1775 & $961^{\prime\prime}66$ \\ 1776... 1786 & $960.22$ \\ 1787... 1798 & $959.77$ \\ \end{tabular} \end{center}

From 116 horizontal solar semidiameters observed by \textsc{Piazzi} in 1791... 1793 Mr. \textsc{von Lindenau} obtains $961^{\prime\prime}21$, and from \textsc{Bradley}'s observations of 1755... 1760 he obtains $961^{\prime\prime}86$. The close agreement of measurements from such different times confirms that the size of the Sun remains constant. Mr. \textsc{von Lindenau}, however, attributes the progressive decrease over the long period of \textsc{Maskelyne}'s observations to a change in the observer's eyesight, with irradiation apparently becoming less as he grew older. Mr. \textsc{von Lindenau} himself calls this only a conjecture that is not unworthy of further investigation.

The considerable difference between the horizontal and vertical semidiameters appears again in the more recent observations. Mr. \textsc{von Lindenau}'s calculations on this point give the following results:

\begin{center}\small\setlength{\tabcolsep}{3pt} \begin{tabular}{l|c|c||l|c|c} & \begin{tabular}{c}Vertical\\semidiameter\end{tabular} & \begin{tabular}{c}Number of\\observations\end{tabular} & & \begin{tabular}{c}Vertical\\semidiameter\end{tabular} & \begin{tabular}{c}Number of\\observations\end{tabular} \\ \hline 1787 & $962^{\prime\prime}42$ & 72 & 1793 & $963^{\prime\prime}22$ & 49 \\ 1788 & $962.44$ & 102 & 1794 & $963.13$ & 72 \\ 1789 & $963.10$ & 91 & 1795 & $963.22$ & 60 \\ 1790 & $963.03$ & 66 & 1796 & $962.40$ & 61 \\ 1791 & $963.10$ & 57 & 1797 & $962.25$ & 50 \\ 1792 & $963.30$ & 48 & 1798 & $962.10$ & 53 \\ \end{tabular} \end{center}

The arithmetic mean of them all is $962^{\prime\prime}82$, which is $2^{\prime\prime}96$ greater than the mean of the horizontal semidiameters. The observations of 1765... 1786 gave $2^{\prime\prime}80$ for this difference. From 71 observations by \textsc{Piazzi}, Mr. \textsc{von Lindenau} finds that the mean vertical semidiameter is $963^{\prime\prime}01$ and that the horizontal one is $1^{\prime\prime}80$ smaller. Observations by \textsc{Bouvard} also gave Mr. \textsc{von Lindenau} a similar difference.

This agreement among the results from three different observers is indeed very striking. If, however, other considerations carry enough weight to make it difficult to accept a prolate ellipsoidal shape for the Sun, one might be more inclined to look elsewhere for the reason for this difference. Perhaps the most appropriate place to look is the way the observations are made. In measuring zenith distances one usually brings the limb of the Sun into contact with the horizontal wire \emph{from the outside}. The resulting zenith distance of the upper limb must therefore be too small by half the thickness of the wire, and that of the lower limb too large by the same amount. Solar diameters determined in this way must accordingly be too large by the full thickness of the wire.
\clearpage
%
\pdfbookmark[1]{Gauss on the Connaissance des tems for 1811}{en-connaissance1811}
\SourceLeaf{532}
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 153. pp. 1526..1528. September 24, 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1811, \emph{publiée par le bureau des longitudes.} 1809. Octav. Paris.

We pass over the calendar, whose arrangement has remained unchanged, and report only the contents of the supplements. Three quarters of them consist of the astronomical observations made at the Imperial Observatory in Paris in 1807 and 1808, whose importance we hardly need to point out here. In addition to the Sun, the Moon and the principal fixed stars, all the older planets were observed very diligently. Among the new ones there are also numerous observations from 1807, especially of Vesta and Ceres. Pallas was observed several times, Juno not at all. In 1808 we find observations of only Vesta and Juno among the new planets, and of the latter only once. We are struck by the sometimes very considerable irregularities in the rate of the pendulum clock recorded in this journal. They tried to remedy them by shifting the pendulum bob more frequently. Vesta and the great comet of 1807 were observed with the parallactic instrument. \textsc{Bouvard} gives his elements for the comet. Next comes a paper by \textsc{Laplace} on the decrease in the obliquity of the ecliptic, based on old observations. Particularly interesting here is the discussion of some ancient Chinese observations, the oldest of which was made 1100 years before our era. Like the Greek, Arabic and Persian determinations, they all agree with the decrease that \textsc{Laplace} determined from theory about as well as could be expected. Another paper by \textsc{Laplace} concerns the rotation of Saturn’s ring, on which, as is well known, \textsc{Schröter}’s observations gave a result entirely different from \textsc{Herschel}’s and incompatible with theory. In the former observations there appeared to be irregularities on the ring that did not change position. \textsc{Laplace} explains these observations by the ingenious hypothesis that the ring actually consists of many concentric rings lying in different planes, which could indeed display such irregularities. So long as the planes of the individual rings did not change their positions appreciably, these irregularities would of course appear unchanged even though the rings were rotating. What remains unexplained is why the two ansae did not present the same appearance. We may hope that repeating these delicate observations in the future will clarify this point. — A paper that follows, by \textsc{Delambre}, on determining latitude and time from the observed altitudes of two known stars, is intended chiefly as a commentary on a programme by \textsc{Gauss} that was also announced in our journal (see Gött. gel. Anz. 1808, p. 1945 [p. 37 of this volume]). Yet \textsc{Delambre} seems to have known this short work only from the abstract in the \emph{Monatliche Correspondenz} and therefore does not judge its purpose quite correctly. \textsc{Delambre} also cites the solution to the same problem that \textsc{Mollweide} communicated in the \emph{Monatl. Correspondenz}. Although on other grounds he ranks it below the trigonometric solution, he praises the ease with which it allows one to choose the correct one of the two roots of the equation. We cannot agree with this judgment. The criterion given by \textsc{Mollweide} is indeed simple, but inadmissible and foreign to the problem. — Calculation by \textsc{van Beek Calkoen} of the observations of the solar eclipse of 16 June 1806 at Utrecht, Milan, Munich and Lilienthal. — \textsc{Burckhardt} on the various ways astronomers have observed the Sun. — Three more short papers by the same astronomer on the comets of 1701 and 1772 and on the \SourceLeaf{533}gridiron pendulum. — Among works relating to astronomy, the only one announced this time is \textsc{d’Entrecasteaux}’s voyage. — An extract from the meteorological journal kept at the observatory by \textsc{Bouvard} in 1807 closes the volume.
\clearpage
%
\pdfbookmark[1]{Gauss on Knitlmayer and planetary distances}{en-knitlmayer1810}
\hypertarget{native-533-lower}{}\label{native-533-lower}
\fancyhead[L]{\small KNITLMAYER ON PLANETARY DISTANCES.}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 179. pp. 1777..1782. November 10, 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{An Attempt at an Exact Account of the Progression in the Distances of Planets and Satellites from Their Central Bodies.} By \textsc{Ferdinand Knitlmayer}, captain in the Imperial and Royal Austrian Army. 1808. 48 pages in octavo. Brünn.

Several truths and relations in astronomy have, so to speak, been guessed from experience or by trial. They were later fully confirmed and led to important and far-reaching conclusions. These successes have encouraged many people to try their luck at comparing various numerical relations in our solar system and looking for a connection between them. This applies chiefly to the mean distances of the planets from the Sun. Insofar as the planets are regarded as individual bodies already formed, both their distances from the central body and all the other quantities that determine their orbits must indeed be regarded as entirely independent and arbitrary. There is no reason whatever to suppose that relations exist between them. If, however, we assume that our solar system owes its original formation to mechanical causes, we can certainly conceive of possible relations between the elements of the individual planets and, perhaps, their masses and densities. If such relations really could be discerned clearly, we might have some success in inferring from them how our planetary system first came into being. On this subject we have, in fact, only vague and inadmissible hypotheses. So far, all efforts of this kind, with which some lovers of astronomy have tormented themselves, have come to nothing. Hardly any mathematical astronomer will see in them more than an excusable but fruitless pastime.

For a time, people in Germany attached great weight to a supposed law into which they wanted to force the planetary distances. They treated them as sums of a constant and the terms of a geometric progression that doubles from one planet to the next. This gave only a rough approximation, without real agreement. Mercury had to be left out of the sequence altogether, since its distance was close to the constant itself and not to that sum. And no fewer than four claimants have been found for the place between Mars and Jupiter. Vesta, the last of them to become known, is by far the brightest and probably the largest of them all. Yet it is precisely Vesta that departs most markedly from the progression.

The purpose of this short work is to set out another law that the planetary distances are supposed to follow exactly rather than approximately. Mr. \textsc{Knitlmayer} starts with a geometric progression. He assumes that the actual mean distances of the individual planets depart farther from the terms of this progression as their masses increase and as the difference between their density and that of the Sun grows. The mean distances of the various planets are therefore to be represented by the formula
\SourceLeaf{534}
\[ a \,.\, 2^n + b\,m + c\,(D - \mathrm{1}) \]
where $m$ is the mass of each planet, $D$ its density with that of the Sun taken as the unit, and $a$, $b$, $c$ are constant coefficients. For $n$ the values are 1 for Mercury, 2 for Venus, 3 for the Earth, 4 for Mars, 5 for the new planets, 6 for Jupiter, 7 for Saturn and 8 for Uranus.

To test such a hypothesis, which in itself has no a priori basis and is, to call it by its proper name, pulled out of thin air, one would think that the values of the constants $a$, $b$, $c$ ought to be determined by elimination from the mean distances of the three planets whose masses and densities are best known, namely the Earth, Jupiter and Saturn. The formula could then be tested on planets whose masses and densities are known fairly accurately, namely Venus and Uranus. Since we really know the densities of Venus and Uranus only roughly, one would still have to be careful not to attach too much weight to any agreement that might turn up. The author, however, is far from proceeding in this way. He takes $a = \mathrm{0{,}075}$ straight away, for no apparent reason other than that the same geocentric progression had been used as the basis of the hypothesis mentioned above. He determines the coefficients $b$ and $c$ from the mean distances of the Earth and Jupiter. If we recast his presentation, which is for the most part very confused, in our own form, the results are $b = \mathrm{427{,}435}$, $c = \mathrm{0{,}135143}$ (taking the mass of the Sun $= \mathrm{1}$). For Venus, Mars, Saturn and Uranus he then takes the masses given by \textsc{Wurm} and \textsc{Laplace} and uses his hypothetical formula to calculate the densities from them. From these and the masses he calculates the volume and the apparent semidiameter at distance 1. He takes the fairly close agreement of his calculated values with the observed ones as proof that his hypothesis is correct. He then has little difficulty deducing the otherwise unknown masses and densities of Mercury and the four new planets from the apparent diameters determined by \textsc{Schröter}. At first sight, this supposed agreement might dazzle some readers. We shall therefore simply describe how the author goes about his calculations. For Vesta, Saturn and Uranus the above formula gives $D - \mathrm{1}$ a negative value $= -p$, so the author declares these planets less dense than the Sun. Yet instead of setting the density $= \mathrm{1} - p$, he calculates as if it were $= -\dfrac{1}{1+p}$. After this sample of the author’s mathematical knowledge, we will probably be excused from making any further remarks.

The author now applies his hypothesis to the satellite systems of the primary planets as well. We describe the method as follows, drawing out his real idea from the actual applications he gives, since his own account is in part incomprehensible and contradictory. He assumes that the mean distances of the individual satellites belonging to a single primary planet must likewise be represented by the formula
\[ \mathrm{0{,}075} \,.\, 2^n + \mathrm{427{,}435}\, m + \mathrm{0{,}135143}\,(D - \mathrm{1}) \]
(where $m$ is the mass, $D$ the density and $n$ the ordinal number of each satellite). The mean distance of the Earth from the Sun, used as the unit of length above, is to be replaced by a different unit for each planet. The author’s rule sets this unit at $\dfrac{A\BareRoot[3]{M}}{B}$, where $A$ denotes the mean distance of Mercury from the Sun, $B$ the mean distance from the Sun of the primary planet that the satellite accompanies, and $M$ the mass of that planet (always taking the mass of the Sun $= \mathrm{1}$). The author seems to have chosen this value for the unit of length so as to obtain \SourceLeaf{535}fair agreement for the Earth’s satellite. This value, however, has no other theoretical basis, and the satellites of the other planets cannot be used to test the hypothesis since we have no knowledge at all of their densities. We can therefore see in this whole application of the hypothesis to satellite systems nothing more than an empty game with numbers.
\clearpage
%
\pdfbookmark[1]{Gauss on Bessel and the comet of 1807}{en-bessel1811}
\fancyhead[L]{\small BESSEL ON THE COMET OF 1807.}
\hypertarget{native-535lower}{}\label{native-535lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 26. pp. 250..256. February 16, 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Investigations into the Apparent and True Orbit of the Great Comet That Appeared in \textup{1807}, by} F. W. \textsc{Bessel}, professor of astronomy in Königsberg. Published by \textsc{Friedr. Nicolovius}. Königsberg. 82 pages in quarto.

The comet of 1807, brighter than any that had been visible for many years, was, as is well known, regarded as one of the most remarkable celestial phenomena. It was of still greater interest to astronomers because it remained visible for so long. The observers, as if vying with one another, took advantage of this to determine its apparent motion as fully and precisely as possible. Several astronomers also undertook to calculate its parabolic orbit. No one, however, has devoted as much care to investigating the theory of this comet as the author of the present work, whose distinguished contributions on several earlier comets, especially that of 1769, are already well known. Much of the author's research on the comet of 1807 had already been made known through the Monatliche Crrespondenz and the Astronomische Jahrbuch. The purpose of the present work is to give a connected account of all this together with the later investigations by which he put the finishing touches to the theory of this comet. The work provides fresh evidence both of the present state of the art of observation and of the power of calculation when guided by so skilful a hand.

The \emph{first section} deals with the comet's apparent path across the sky. Mr. \textsc{Bessel} had no intention of collecting all the observations of the comet. He meant to bring together only as many carefully made observations as were needed to give an adequate account of the comet's apparent motion throughout its visibility from September 22, 1807, to March 27, 1808. He therefore begins by presenting his own observations made with the ring micrometer at Lilienthal. They deserve particular confidence given the author's conscientious care and his exceptional skill in this kind of work. Many readers will welcome the various precautions and remarks on this kind of observation that he gives here. \textsc{Bessel} determined the diameter of the field of view using pairs of stars whose declinations are known exactly and differ by nearly that diameter. This method is much to be recommended, and one can then express the diameter of the field by a simple series, as Bessel does. Whenever the diameter exceeds the difference between the declinations of the stars by more than one minute of arc, however, the reviewer prefers to use the formulas \[
\frac{a^{\prime}-a}{2d}=\mathrm{tang}\,\varphi,\qquad \frac{a^{\prime}+a}{2d}=\mathrm{tang}\,\psi,\qquad \frac{d}{\cos\varphi\cos\psi}=D
\] where $a$ and $a^{\prime}$ denote the two chords, $d$ the difference between the declinations of the stars, and $D$ the diameter of the field of view. The observations made by \textsc{Bessel} himself extend from October 4, 1807, to February 24, \SourceLeaf{536}1808. In presenting them he has followed the highly commendable practice of including enough detail to allow them to be reduced again when the comparison stars, taken for the most part from the Histoire céleste, are known more accurately. Next come the observations of Dr. \textsc{Olbers} at Bremen, extending from October 8, 1807, to February 14, 1808, followed by those of \textsc{Thulis} at Marseille from September 22 to October 2 and those of \textsc{Wisniewsky} at Petersburg from March 18 to 27. The author reduced both of these latter sets afresh. Finally, to fill the gap that still remained in February 1808, there are the observations by \textsc{Oriani} at Milan from February 13 to 28.

The \emph{second section} is devoted to determining the comet's true orbit and is itself divided into three subdivisions. The \emph{first subdivision} gives parabolic and purely elliptical elements for the comet. The author calculated the first parabolic elements as early as October 23. Further observations already allowed him to improve them on November 6, and in March 1808 he calculated a third system of parabolic elements that fitted as closely as possible the earliest and latest observations then known to him and the right ascensions of the intervening observations. In the intervening declinations, however, a difference of one minute of arc still remained. It could have been spread to a considerable extent over the other five quantities, but would still have been too large to avoid concluding that there was a perceptible departure from the parabola. \textsc{Bessel} accordingly abandoned the parabolic hypothesis and, independently of that hypothesis, determined a fourth system of elements, which give an ellipse with an orbital period of 1953 years. When compared with all the Lilienthal and Bremen observations, these elements nowhere showed any differences except ones that varied so irregularly that they could only be attributed to errors in the individual observations. Soon afterward, however, the first Marseille observations showed that those elements gave right ascensions that were slightly too large. This led him to calculate a fifth system of elements, which reduced the orbital period to 1483 years. These elements represented all 91 observations so well that nowhere could a definite difference still be stated with confidence. In this way the orbit was determined as accurately as was possible using purely elliptical elements.

It was to be expected, however, that taking into account the perturbations that the comet must have undergone from the planets of our solar system while it was visible would modify these results all the more substantially because the orbital period depends so strongly on the small difference between the eccentricity and unity. A change in that difference, even one small in itself, can alter the orbital period enormously. It was therefore an interesting undertaking to allow properly for these perturbations, since otherwise it was quite impossible to judge within what limits the orbital period could be confined. The next two subdivisions serve this purpose. In the \emph{second subdivision}, the author develops the general method for calculating the comet's perturbations. As is well known, the most convenient way to do this is to treat the comet's orbit as a varying ellipse, to compute numerically the daily changes in each of the quantities that determine it under the action of the perturbing forces, and to determine their accumulated effect by mechanical quadratures. Several geometers have already derived the formulas for the instantaneous change in the elements of an elliptical orbit under perturbing forces. The reader will nevertheless take all the more pleasure in the new derivation that \textsc{Bessel} gives in this subdivision with great analytical elegance, since some modification was necessary for an ellipse of such high eccentricity. Specifically, the time of passage through perihelion was chosen in place of the epoch of the mean longitude or anomaly. The \SourceLeaf{537}expression readily obtained for the instantaneous perturbation of that time was ill suited to computation owing to the circumstance just mentioned and first required a special transformation.

In the \emph{third subdivision}, the author finally applies this method to the comet of 1807, first calculating the sum of the perturbing forces for seven equally spaced times from September 22, 1807, to March 20, 1808. He does not say explicitly whether he took all the planets into account or how many he considered. The reviewer would have liked to find the contribution of each planet stated separately, since a view of their relative contributions would not have been without interest. He next calculates the amount of the daily change in each of the six elements at those seven times. Taking his last system of elements to hold for September 22, 1807, he first mechanically integrates their instantaneous changes and then calculates their values at six different times from September 28, 1807, to March 23, 1808. For each of these times he had also determined the geocentric position with the greatest care from all the nearby observed positions. Comparing these positions with the calculations from those varying elements, and using the numerically derived differential relations between the individual elements and the calculated geocentric longitudes and latitudes, gave him 12 linear equations in the corrections to the elements still to be determined. From these, the values of the corrections were derived by the method of least squares, with due regard for the relative weight of the individual positions. This finally gave the definitive elements for September 22, of which we give here only the semimajor axis $= 143{,}195$ and the orbital period $= 1713\tfrac{1}{2}$ years. This orbital period, however, is continually altered by the ongoing perturbations. Even if this result were otherwise completely reliable, the time of the actual return could still be given only after an endlessly lengthy calculation. From a rough estimate of the perturbations due to Jupiter in the years 1808..1815, beside which the perturbations due to the other planets become imperceptible, \textsc{Bessel} already finds a shortening of the orbital period by 170 years.

In closing, the author also investigates the degree of accuracy that may be assigned to these results. Suppose that the errors in longitude and latitude are $5^{\prime\prime}$ at the first three normal places on September 28, October 22, and November 11, twice as large at the places on December 8 and February 21, and four times as large at the place on March 23. In their most unfavourable combination the orbital period could be increased to 2157 years or decreased to 1404 years. Such a combination is possible, though highly improbable. Given how carefully \textsc{Bessel} used so many observations to determine the normal places, there is also hardly any reason to fear that errors larger than those just assumed should have remained in them. There is therefore good reason to hope that the orbital period determined above is accurate to within a hundred years and that the comet will return around the thirty-fourth century of our era. Our distant descendants will then remember \textsc{Bessel}'s work with gratitude.

These last considerations also readily lead to the complete conviction that the comet \emph{certainly} describes an ellipse, and neither a parabola nor a hyperbola. To regard a non-elliptical orbit as possible, one would have to allow errors in the normal places \emph{at least} seven times as large, which can be declared outright impossible without hesitation. Thus, given the present perfection of \emph{practical astronomy}, the comet of 1807 is one of the few of which we can assert with certainty that they will certainly return one day, if no forces other than those we know act on them.
\clearpage
%
\pdfbookmark[1]{Gauss on Schulze and the system of the world}{en-schulze1811}
\fancyhead[L]{\small SCHULZE ON THE SYSTEM OF THE WORLD.}
\SourceLeaf{538}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 21. pp. 305..306. February 23, 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{An Account of the System of the World. A Guide for Teaching Astronomy in Schools. Written and supplied with the essential bibliographical remarks and references to make it easier to continue studying astronomy on one's own, by} G. L. \textsc{Schulze}, minister at Polenz and Ammelshayn near Leipzig. With 4 copperplates. 1811. 390 pages in octavo. Leipzig, Baumgärtner.

Although the deeper knowledge of astronomy can by its very nature belong only to a few initiates, the science contains such a wealth of highly interesting truths accessible to every educated person that anyone can find in it a lifelong source of varied pleasures and uplifting perspectives. Anyone who had an early opportunity to be shown the way to these truths must always acknowledge it with gratitude. Well-designed instruction in astronomy for young people is therefore very valuable in this respect. There is no doubt that making such instruction more widely available than has been usual among us so far could even awaken many a talent and encourage its further development. In our opinion, the present textbook is very well organized for this purpose. It steers a fortunate middle course between the two reefs on which one otherwise so easily runs aground, the forbidding dryness of excessive abstraction and a shallowness that only fosters half-knowledge and keeps independent thought from taking flight. The references to the finest astronomical writings on every subject treated deserve special praise. Anyone seeking to learn more can satisfy their curiosity there. The purpose of our journal does not allow us to go into more detail about a work of this kind. But we must confess that it was a pleasure for us to find such thorough knowledge of astronomy and such familiarity with the best astronomical writings in a man whose professional duties are of an entirely different kind.
\clearpage
%
\pdfbookmark[1]{Gauss on Seyffer and the longitude of Munich}{en-seyffer1811}
\fancyhead[L]{\small SEYFFER ON GEOGRAPHICAL LONGITUDE.}
\hypertarget{native-538Seyffer}{}\label{native-538Seyffer}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 78. pp. 773..775. May 18, 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{On the Geographical Longitude of the Royal Observatory at Munich, First Determined from Thirty-Seven Solar Eclipses Observed and Worked Out by Calculation, by} \textsc{Carl Felix Seyffer}. 1810. 104 pages in quarto. Munich.

The title would lead one to suppose that the longitude was derived from 37 solar eclipses. In this paper, printed separately from the Memoirs of the Royal Bavarian Academy of Sciences, Mr. \textsc{Seyffer} instead derives the longitude of Munich by comparing a Munich observation of a single solar eclipse (June 16, 1806) with 36 observations made elsewhere. The places compared are \emph{Rome} (two observations), \emph{Padua, Milan, Madrid, Aranjues, Pampelona, Rinderhook, Fort Orange} (both in the United States of North America), \emph{Amsterdam, Utrecht,} \SourceLeaf{539}\emph{Zürich, Ochsenhausen, Leipzig, Breslau, Ofen, Cracau, Erlau} (in Hungary), \emph{Schweidnitz, Hamburg, Luck} (in Poland), \emph{Bourg en Bresse}, the island of \emph{Leon} (near Cadiz), \emph{Montauban, Toulouse, Paris, Prag, Lilienthal, Reikevich} (in Iceland), \emph{Göttingen, Naples, Brünn. Berlin, Regensburg, Cremsmünster.} To determine the longitude of Munich alone, it would of course have been unnecessary to take so many places into account. The work is valuable, however, as a contribution to determining the longitudes of those places themselves, and Mr. \textsc{Seyffer} has had all his calculations printed in full detail.

After using the complete observations to examine the corrections to the Moon's latitude, the horizontal parallax and the sum of the semidiameters, Mr. \textsc{Seyffer} finds the longitude of Munich to be $37^{\mathrm m}5^{\mathrm s}6$ east of Paris, as the mean of 15 comparisons. In the latest volume of the Connoissance des tems, Munich is listed among the places whose longitudes Mr. \textsc{Burckhardt} has examined afresh, and its longitude is given as $37^{\mathrm m}0^{\mathrm s}$.
\clearpage
%
\pdfbookmark[1]{Gauss on Nouet and the astronomical observations in Egypt}{en-nouet1811}
\fancyhead[L]{\small NOUET'S OBSERVATIONS IN EGYPT.}
\hypertarget{native-539Nouet}{}\label{native-539Nouet}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 79. pp. 780..781. May 18, 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Description of Egypt. Volume One, printed in Paris by the Imperial Press} 1809. \raisebox{-0.3ex}{,}\emph{First Memoir. Astronomical Observations Made in Egypt During the Years} VI. VII \emph{and} VIII (1798. 1799. 1800) \emph{by} M. \textsc{Nouet} \emph{astronomer of the Commission of Sciences and Arts of Egypt.}

The instruments used by \textsc{Nouet} were a repeating circle 25 centimetres in diameter with a decimal scale (later on a quadrant with a radius of 35 centimetres is also mentioned), a marine timekeeper by \textsc{Louis Berthoud} and an achromatic telescope by \textsc{Dollond}, with an aperture of 63 millimetres. In Cairo he received a second chronometer from \textsc{Beauchamp}, whom he met there. The observations established the latitudes and longitudes of 36 different points. The space available in our journal and its purpose limit how far we can go into the details, so we content ourselves with selecting only a few particulars. The southernmost points are the island of \emph{Philä}, above the cataracts of the Nile, at latitude $24^{\circ}\,1^{\prime}\,34^{\prime\prime}$, and \emph{Syene}, at latitude $24^{\circ}\,5^{\prime}\,23^{\prime\prime}$. There is a well-known story about the latter place, according to which a well was lit to the bottom at the time of the summer solstice. Using \textsc{Laplace}'s formula, \textsc{Nouet} places the time when the obliquity of the ecliptic equalled that latitude at 3430 years before our era. He therefore believes that he must date the story that far back. This conclusion, however, seems insufficiently justified, since such a phenomenon could still have occurred even if the \emph{centre} of the Sun passed a short distance south of the zenith. Most of the longitudes were determined by chronometer, but \textsc{Nouet} also had the opportunity to observe four occultations. He observed the occultation of Venus at Ssalehhiyeh on December 13, 1798, that of $\delta$ in Scorpius at Cairo on April 21, 1799, that of Venus at the same place on November 23, 1799, and that of $\alpha$ in Scorpius at Alexandria on July 28, 1800. He also observed a considerable number of eclipses of Jupiter's satellites at Cairo. The declination of the magnetic needle at Alexandria, as the mean of 26 observations whose dates are not given. was found to be $13^{\circ}\,6^{\prime}$ N.\,W., and the inclination, as the mean of 12 observations, $47^{\circ}\,30^{\prime}$ north.
\clearpage
%
\pdfbookmark[1]{Gauss on Pasquich’s Epitome}{en-pasquich1811}
\fancyhead[L]{\small PASQUICH ON SPHERICAL ASTRONOMY.}
\SourceLeaf{540}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 144. pp. 1433..1436. September 9, 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\rightskip=0pt plus 1em \emph{Compendium of the Elements of Spherical and Computational Astronomy by} \textsc{Joannes Pasquich}, director of the astronomical observatory of the Royal Hungarian University. \emph{Part One. {\addfontfeatures{LetterSpace=10}Theoretical} Elements of Spherical and Computational Astronomy. Part Two, {\addfontfeatures{LetterSpace=10}Practical} Elements of Spherical and Computational Astronomy.} 1811. 160 and 166 pages in quarto. Vienna, Schaumann and Co.\par}

In the preface the author explains that the book grew out of lectures on astronomy given at the University of Buda. He wrote it for people just starting out, not for experienced astronomers. The book aims less to give beginners a complete guide to all the various procedures of astronomy than to draw them to the study of a science that has so far been too neglected there and encourage them to pursue it, so that they can go on to receive more advanced instruction. This, he says, should excuse the otherwise striking scantiness of the book. It is to the author's credit that he seeks to achieve this aim by starting with a thorough grounding in the fundamentals instead of skimming off entertaining results (which does nothing to further serious study). The first, theoretical part covers the following topics in five sections. The \emph{first} section, entitled “Basic Concept and Fundamental Laws of the Daily Motion of the Heavenly Bodies and the Annual Motion of the Sun,” is divided into four chapters. These introduce the basic concepts of the sphere and the circles drawn on it, along with the trigonometric formulas for determining the positions of the heavenly bodies relative to those circles. The \emph{second} section, also divided into four chapters, deals with the different kinds of time and the related use of right ascensions, as well as differences of meridian. Given the thoroughness of the exposition everywhere else, one might wish that a point or two here had been taken a little further. For example, the notion of mean solar time as a \emph{duration} is quite clear, but the notion of mean solar time as an \emph{instant} is still uncertain. One cannot see from what point the mean and true motions of the Sun are to be assumed to start out together. The \emph{third} section, in three chapters, deals with the relations between the motion of the Sun in the ecliptic and its right ascensions, declinations and position angles. It also deals with the altitudes, hour angles and azimuths of the heavenly bodies. The \emph{fourth} section discusses the shape and size of the Earth, parallax and astronomical refraction in four chapters. In the five chapters of the \emph{fifth} section the author teaches the rudiments of the elliptical motion of the planets and the phenomena that depend on it, and the effects of precession, nutation and aberration. This concludes the theoretical part. This account of the contents shows that the author aimed more at providing a collection of useful formulas for calculation than at arranging the exposition so that readers could gain an instructive and satisfying understanding, without further oral help, of how the truths of astronomy were discovered or could be discovered. Much therefore has to be left to such help.

The \emph{second part} of the work can by no means be regarded as a complete handbook of computational astronomy. It confines itself to the practical rules that an observing astronomer is likely to need most often. It contains three sections. The \emph{first} explains in practical terms how astronomical tables in general, and solar tables in particular, are arranged, how to use the astronomical\SourceLeaf{541} ephemerides and catalogues of fixed stars, and how to calculate nutation and aberration. The \emph{second} section teaches how to compare the different kinds of astronomical time and how to determine time from observed culminations and corresponding altitudes. The \emph{third} section shows chiefly how to use observed circummeridian altitudes to determine latitude and describes how to derive the positions of heavenly bodies from observations.

The work is accompanied by an Appendix to Joannes Pasquich's Compendium of the Practical Elements of Spherical and Computational Astronomy, Containing Auxiliary Tables. Vienna, Schaumburg and Co. 1811. 42 pages in quarto. The tables comprise \textsc{Delambre}'s solar tables in abridged form, the general table for the correction for noon in its usual arrangement, an auxiliary table for reducing zenith distances measured off the meridian, another auxiliary table for reducing the zenith distances of the Pole Star, a table for determining precession in right ascension and declination, tables for refraction, aberration and nutation, and \textsc{Piazzi}'s latest catalogue of 121 fundamental stars. The reviewer would have liked an explanation to accompany some of the tables whose arrangement cannot be understood on its own (such as the tables for reducing zenith distances), since some readers might want to buy the tables without the Compendium.
\clearpage
%
\pdfbookmark[1]{Gauss on Klüber and the Mannheim Observatory}{en-klueber1811}
\fancyhead[L]{\small KLÜBER ON THE MANNHEIM OBSERVATORY.}
\hypertarget{native-541-lower}{}\label{native-541-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Nos. 192 and 193. pp. 1913..1916. December 2, 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{The Mannheim Observatory, Described by Its Curator, the Councillor of State and Cabinet Councillor} \textsc{Klüber}. With a lithographic illustration of the observatory. 1811. 62 pages in small folio. Distributed on commission by \textsc{Gottlieb Braun}. Mannheim and Heidelberg.

{\rightskip=0pt plus 1em
Of all the observatories in Germany, Mannheim is now undoubtedly the best equipped with instruments. Everyone who cares about astronomy takes a lively, warm interest in it, so a detailed account of its origins, development and present state can only be welcome. It is doubly pleasing that the report comes from the pen of the observatory's curator, who has its reputation and welfare so much at heart and has already shown this so clearly in his actions.\par}

The foundations of the building, which is solidly built throughout, were laid in 1772 under \textsc{Carl Theodor}, Elector Palatine, according to the plan of the well-known astronomer P. \textsc{Mayer}. No expense was spared to make the building thoroughly durable and handsome. The cost came to over 70000 guilders. This will come as no surprise when one considers the building's considerable height of 111 feet. It was thought necessary at the time, though given present methods of observation it must be regarded as a serious flaw in the design, since it makes observations harder to carry out and reduces their reliability to the same extent. The observatory was equipped with instruments from the finest English instrument makers. An excellent eight-foot mural quadrant by \textsc{Bird} was installed as early as 1775. In 1778 the observatory received a twelve-foot zenith sector by \textsc{Sisson} and a regulator by \textsc{Arnold}. Later \textsc{Ramsden} supplied the six-foot transit telescope (for $145\tfrac{1}{2}$ guineas). A three-foot repeating circle by \textsc{Reichenbach} in Munich was expected and, according to private reports, has in fact already arrived. The first astronomer, \textsc{Christian Mayer}, died in 1783 (his assistant, \textsc{Joh. Metzger}, who was known\SourceLeaf{542} for his special tables for aberration and nutation, died in 1780). From 1784 to 1786 \textsc{Carl König} headed the observatory, and in 1786 and 1787 \textsc{Joh. Nepomuk Fischer} did so. Fischer's designated successor, \textsc{Peter Ungeschick}, died before taking up the post. Finally, since 1788 \textsc{Roger Barry} has been the observatory's astronomer (for a time jointly with \textsc{Henry}). The war greatly hampered the work, and at the end of 1794 all the instruments had to be taken down and packed in crates, where they stayed for 6 years Several times the observatory was even hit by howitzer fire during the bombardment of Mannheim, though without suffering serious damage. The astronomer was subjected to personal mistreatment and persecution, which he could escape only by fleeing. After the Peace of Lunéville, when Mannheim passed to the House of Baden, several scientific and art collections were taken from Mannheim to Munich. The valuable astronomical instruments, however, stayed in Mannheim and were set up again in 1801. Funds for the most necessary upkeep of the observatory and the astronomer's salary were allocated only later.

In 1808 the observatory was placed under the more direct care of Councillor of State \textsc{Klüber}, who did everything he could to revive it. Funds were approved for the upkeep, beautification and furnishing of the building so that it could also occasionally accommodate visiting astronomers, and for lighting, heating, correspondence, a library and other minor needs. A handsome obelisk for the Mire méridienne was put up on the north side, and a second is now being built on the south side. The government has allocated funds to print the large star catalogue on which \textsc{Barry} has been working for many years. A repeating circle by \textsc{Reichenbach} was acquired only recently, as mentioned above. The astronomer himself received a substantial rise in salary and was also assigned a paid attendant. An assistant for the astronomer is now being considered.

The government of Baden and the worthy curator of the observatory certainly deserve the thanks of all friends of this science for this generous support of a fine institution devoted to practical astronomy. One may rightly hope for rich fruits from its active and discerning use.

The rest of the work gives an overview of the determinations of the observatory's position to date, fixing its longitude from Paris at $24^{\mathrm m}31^{\mathrm s}8$ and its latitude at $49^{\circ}\,29^{\prime}\,16^{\prime\prime}$. It also lists all the instruments on hand, gives biographical information about the astronomers who have served at the observatory and provides a complete list of their writings.
\clearpage
%
\pdfbookmark[1]{Gauss on Connoissance des tems for 1812}{en-connoissance1812}
\clearpage
\fancyhead[L]{\small CONNOISSANCE DES TEMS.}
\hypertarget{native-542-lower}{}\label{native-542-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 199. pp. 1978..1987. December 14, 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour l'an} 1812, \emph{publiée par le bureau des longitudes. Juillet} 181c. Paris, published by \textsc{Courcier}. 415 pages in large octavo.

The table of longitudes and latitudes of the principal places on Earth has been considerably improved in this year's volume. Over a hundred new entries have been added, chiefly from \textsc{Monteiro}'s ephemerides of Coimbra and \textsc{Oltmanns}'s investigations into the geography of the New Continent, so that the total is now close to 1500. Mr. \textsc{Burckhardt} has also carefully reexamined the longitudes of 50 observatories or other \SourceLeaf{543}places in Europe of particular interest for the astronomical observations made there. We leave open whether the words il a comparé et calculé de nouveau \emph{toutes} les observations tant anciennes que modernes are to be taken quite literally. In any case, it would be desirable for Mr. \textsc{Burckhardt} to publish a fuller account of the details of this useful work. This time \textsc{Bouvard}'s observations at the Imperial Observatory in 1809 make up nearly half of the \emph{Additions}. The value of the observations of the Sun, Moon, planets and stars is well known. We were pleased to notice in this year's volume a number of observed transits of the Pole Star across the meridian. It is only a pity that they are all lower culminations, since this of course loses the many benefits that numerous observations of the Pole Star \emph{at both culminations taken together} can offer. There are quite a number of observations of Ceres and Pallas around the time of their opposition. There are likewise numerous eclipses of Jupiter's satellites, but only three incompletely observed stellar occultations, namely the emersion of $\gamma$ Scorpii on May 28 at $12^{\mathrm u}\,3^{\mathrm m}\,53^{\mathrm s}$ mean time, the emersion of $2\delta$ Tauri on Sept. 28 at $9^{\mathrm u}\,43^{\mathrm m}\,0^{\mathrm s}$, and the immersion of $1\delta$ Tauri on Oct. 25 at $18^{\mathrm u}\,17^{\mathrm m}\,15^{\mathrm s}2$. --- An easy way to calculate positions of the Moon approximately, by J. C. \textsc{Burckhardt}. Mr. B. uses the well-known Chaldean period of 18 years or 223 lunations, after which the arguments of the lunar inequalities return to nearly their former values. He calculates the changes in longitude and latitude, the most substantial of which are set out in five tables. From an ephemeris of the Moon's motion for a given year, one can thus calculate a similar ephemeris for the year one period later with very little effort and a fair degree of accuracy. We wish Mr. \textsc{Burckhardt} had also treated the change in horizontal parallaxes in a similar way. --- On a new way to improve pendulum clocks, by the same author. To prevent the pivots of the wheels from rusting, Mr. \textsc{Burckhardt} proposes fire-gilding them and then hardening them again. Putting this proposal into practice will best show whether anything is gained by it. --- Tables for the aberration, nutation and precession of \textsc{Maskelyne}'s 36 fundamental stars, by the same author. Solar nutation is combined with aberration. --- On the depression of mercury in barometer tubes due to capillarity, by \textsc{Laplace}. According to \textsc{Laplace}'s theory, the convex surface of the mercury, and hence its depression in the tube, is caused by the capillary action of an extremely fine film of moisture that remains on the glass surface even when the mercury is carefully boiled, rather than by the capillary action of the glass. The relation between the bore of the tube and the depression of the mercury depends on the shape of the surface. \textsc{Laplace} determined that shape by a laborious integration, based on mechanical quadrature, of the fundamental equation established in the supplement to Mécanique céleste (in our opinion, carrying the series expansion a little further might have made this somewhat easier). He thus calculated a table for practical use, which is given here. We wish that the height of the convex part of the mercury resulting from this calculation had also been included. --- On the solution given by \textsc{Gauss} (in the September 1808 issue of the Monatl. Correspondenz) to a problem in spherical astronomy, by \textsc{Delambre}. The problem is to determine at once the elevation of the pole at the place of observation, the clock offset and the instrument error from three equal altitudes of known stars. Mr. \textsc{Delambre}'s treatment of the problem here is \emph{essentially} the same as \textsc{Gauss}'s, but in our opinion it has lost in simplicity and elegance. Mr. \textsc{Delambre} has worked through the whole example of an observation with which \textsc{Gauss} illustrated the calculation at the time, going into great detail again. To \textsc{Gauss}'s result for the effect of observational errors on the accuracy of the latitude determination \SourceLeaf{544} \[ \mathrm{d}\varphi = 3{,}8077\Delta - 0{,}2884\Delta^{\prime} + 3{,}5193\Delta^{\prime\prime} \] he adds the remark Cette dernière formule prouve que dans la pratique la méthode n'aurait qu'une exactitude assez bornée. The only explanation for this misplaced judgment is that he has, rather incomprehensibly, overlooked that $\Delta$, $\Delta^{\prime}$, $\Delta^{\prime\prime}$ are expressed in seconds of time and $\mathrm{d}\varphi$ in seconds of arc. Similarly, his further remark, dans une nuit, où l'on pourroit observer trois étoiles à la même hauteur, on verroit très probablement passer au méridien quelque étoile connue qui donneroit la latitude avec moins de peine et plus de précision, et l'heure de la pendule par une simple hauteur, shows that Mr. \textsc{Delambre} has again forgotten that this method is intended for all cases in which one cannot rely on the instrument for absolute altitudes. As for \emph{accuracy}, the remark is entirely unfounded. --- There follows some discussion of the familiar problem, almost completely useless in practice, of determining a single star's declinations and hour angle and the elevation of the pole all at once from three altitudes of that star. Mr. \textsc{Delambre} then returns once more to the short paper by \textsc{Gauss} that proposed observing two altitudes of two known stars to determine time and latitude, and that he discussed in the preceding volume of the Connaissance des tems. In what he says about this paper and the superiority of synthesis over analysis, we find further proof of the judgment we expressed in reviewing that volume of the Connoissance des tems, that Mr. \textsc{Delambre} had entirely misunderstood the purpose of the paper. The purpose, stated quite clearly in the paper itself, was to recommend a \emph{combination} of observations for determining the elevation of the pole. It is very useful for this under certain circumstances and, as far as the author knew then and knows to this day, had never been proposed for this purpose in such generality. That is why he called it a \emph{new} method. The \emph{calculation} from such observations, as \textsc{Gauss} also showed at the time, rests on a problem whose geometric solution has been known since \textsc{Tycho}'s day. After fully outlining that solution in a few words, the author went on to spend two pages showing that the same solution could also be found briefly and elegantly by purely analytical means. He did so only because he thought that those who enjoy analysis might welcome a derivation that is far from obvious and takes some skill. He never dreamed that anyone could take this to mean that all geometric treatment, whose value is well known and firmly established, was to be displaced. Mr. \textsc{Delambre}'s remarks about the relative merits of the analytical and geometric procedures are therefore quite out of place, even though they are for the most part fully justified. --- On the various methods astronomers have used to observe solar eclipses, by \textsc{Delambre}. A remarkable passage is quoted from \textsc{Appian}'s Astronomicum Caesareum, printed in 1540, in which colored glass is first proposed for observations of the Sun. Mr. \textsc{Delambre} has good grounds, however, for thinking it likely that \textsc{Appian} himself never tried to put his proposal into practice. --- Next comes a lengthy, 50-page excerpt from Gauss's \emph{Theoria motus corporum coelestium}. Mr. \textsc{Delambre} has excerpted most of its formulas, usually without the proofs, worked through the illustrative numerical examples again, though with less precision than in the work itself, and had the result printed here with occasional remarks of his own. This way of studying such works is much to be recommended, but such excerpts hardly seem suited to publication. For lack of space we can touch on only a few of the remarks here. Mr. \textsc{Delambre} applied to \emph{one} example the method of referring the calculation of the geocentric positions of the planets directly to the equator by means of rectangular coordinates, and he could not quite see the advantage of that \SourceLeaf{545}procedure over the usual one. Yet this goes entirely against the spirit of the method, which is intended solely for cases where \emph{many} geocentric positions are to be calculated. If Mr. \textsc{Delambre} had calculated a dozen planetary positions by this method instead of one, he would have found what so many other calculators have already found, that it takes less than half as much time and effort as the usual procedure. Mr. \textsc{Delambre} has also found for himself the four formulas of spherical trigonometry used so often in the Theoria motus, but he has failed to recognize their advantage over the usual procedure. Suppose, for example, that all the remaining parts of a spherical triangle are to be determined from two sides and the included angle. With the new formulas one has to look up a total of 12 logarithms at six different places in the sine tables. This also gives a check on the calculation, and the results are always precise and never ambiguous. With the usual procedure, which Mr. \textsc{Delambre} prefers, one must look up a total of 13 logarithms at 11 different places in the table if one wants a check on the calculation as well. One then obtains the third side from its sine, so that if the side is near a right angle, it is determined imprecisely and perhaps even ambiguously, although it is unambiguous in the problem itself. The advantage of the new formulas is therefore quite decisive and considerable enough when many such operations have to be carried out. It is surprising, then, that Mr. \textsc{Delambre} could have overlooked it. The wording Mr. \textsc{Delambre} uses on p.\,357 about \textsc{Gauss}'s second solution of the problem of determining the elements from two distances of a planet from the Sun, the included angle and the intervening time needs correction. He says that it requires \emph{very long} derivations that the author has not given and that it rests in part on theories of his own that he has not yet made public. This would lead one to believe that the solution to one of the most important problems in the whole work is presented in such a way that readers without considerable practice cannot manage it at all, and even experts cannot fully understand it. Both impressions are mistaken. The reviewer knows from many examples that even beginners have nowhere found any difficulty with the small, insignificant derivations that must always be left to the reader if the book is not to become unreadably tedious. The only connection between the solution and the author's own theories is through the computational shortcuts he himself used to construct the auxiliary table, which are by no means essential here. He had to reserve the development of those theories for another occasion, since this was no place for it. For the main equation in the great problem of determining the orbit from three geocentric positions, \textsc{Gauss} recommended the indirect solution as particularly convenient, but gave no further instructions on how to carry it out, partly because the techniques to be used are familiar enough in themselves and partly because the solution of \textsc{Kepler}'s problem given in the Theoria can serve to some extent as a model. Mr. \textsc{Delambre} nevertheless takes more than three times as long as necessary to solve the main equation numerically by the indirect method in the example he worked through again in the greatest detail. Though he himself still thinks his approach convenient enough, one can get further in two trials than Mr. \textsc{Delambre} does in seven. This shows that it might be worth the author's while to draw attention again, on a suitable occasion and in an appropriate place, to the little techniques to be used in the indirect solution. --- After the long review of the Theoria, in which Mr. \textsc{Delambre} confined himself to the first book and the first section of the second, there are also new remarks on the calculation of parallaxes and on the formulas of Messrs. \textsc{Olbers} and \textsc{Littrow}, by \textsc{Delambre}. He declares once again that he always regards solutions of problems based on \SourceLeaf{546}referring the positions of points in space to three rectangular coordinates and carrying out the derivations purely analytically as less simple than solutions that use spherical trigonometry alone. This is a very one-sided judgment with which few mathematicians will agree. \textsc{Olbers} had attributed to Mr. \textsc{Rohde} a formula expressing the parallax in longitude as a series in the sines of multiples of the Moon's distance from the nonagesimal. Mr. \textsc{Delambre} claims it here as his own invention, saying that he had already published it in the Connoissance des tems for 1793. It really belongs, however, to \textsc{Lagrange}, who had already published it in a somewhat more general form in the Nouveaux Mémoires de l'académie de Berlin, 1776, p. 231. --- A way of making a clock show sidereal time and mean time, by \textsc{Burckhardt}, is based on the approximate ratio of the two times, 51.79 to 49.82, which is off by only 4 seconds in a whole year. By the \emph{same author}, on the second comet of 1737, from observations in China that were published in the Monatl. Corresp. --- The meteorological observations at the Imperial Observatory in Paris in 1808 and the list of members of the Bureau of Longitudes close the volume, as usual.
\clearpage
%
\pdfbookmark[1]{Gauss on d’Aguila}{en-aguila1812}
\clearpage
\fancyhead[L]{\small D'AGUILA.}
\hypertarget{native-546-middle}{}\label{native-546-middle}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 102. pp. 1009..1010. June 27, 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Decouverte de l'orbite de la terre du point central de l'orbite du soleil, leur situation et leur forme; de la section du zodiaque, par le plan de l'équateur, et du mouvement concordant des deux globes. Avec figures. Par Mr.} \textsc{C. J. E. H. d'Aguila}, \emph{ancien élève du génie.} 1806. 432 pages in octavo. Paris. \emph{De l'imprimerie de Délance.}

As requested, we now give a brief review of this book. It appeared 6 years ago but only recently came to our attention. Here we have a new anti-Copernican who has the Sun describe a circle around the Earth every year and the planets move around the Sun (although he mentions the planets only briefly and in passing). In addition to the Earth's rotation, however, he assigns it a uniform annual motion in an eccentric circle in the plane of the equator. He sets the radius of this circle at $\frac{1}{59}$ of the radius of the Sun's annual orbit. This important discovery, which the author himself calls incomprehensible and attributes to direct inspiration (which is also why he dedicates it to God himself), is to glorify the nineteenth century and destroy the sects of \textsc{Copernicus}, \textsc{Kepler} and \textsc{Newton}, on which the author looks down with deep contempt. That may be enough to recommend the book to inquisitive readers, if only as a psychological curiosity.
\clearpage
%
\pdfbookmark[1]{Gauss on the third and fourth instalments of Harding’s star atlas}{en-harding1812}
\clearpage
\fancyhead[L]{\small HARDING'S STAR ATLAS.}
\hypertarget{native-546-lower}{}\label{native-546-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 158. pp. 1569..1571. October 3, 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

The first two instalments of our Professor \textsc{Harding}'s great star atlas appeared in 1809 and 1810. Both were reviewed in our journal at the time. We now give the review of the third instalment, issued in 1811, together with the \SourceLeaf{547}review of the fourth, which has just appeared. We already described the plan and distinctive features of this work in detail when the first instalment appeared, so here we need only assure readers that the later instalments have been prepared in exactly the same spirit and with the same care, and in some respects even surpass the first in richness of content and fineness of engraving.

The \emph{third} instalment consists of sheets VII, XVI, XVII and XVIII. Sheet No. VII extends in right ascension from $239^{\circ}$ to $281^{\circ}$ and in declination from $2^{\circ}$ north to $32^{\circ}$ south. It thus contains parts of the constellations Scorpius Sagittarius, Ophiuchus, Serpens and Sobieski's Shield. Sheet No. XVI covers the same range of right ascension as No. VII and extends in declination from $1^{\circ}$ south to $33^{\circ}$ north. Besides most of Hercules, it contains parts of Serpens, Ophiuchus, Poniatovsky's Bull and Lyra. The exceptionally rich sheet No. XVII, for which Mr. \textsc{von Lindenau} supplied the author with a considerable number of stellar position determinations, adjoins the preceding sheet, has the same range of declination and extends to $321^{\circ}$ in right ascension. Besides all of Delphinus, Sagitta and the Fox with the Goose, it contains most of Equuleus and of the Eagle and Antinous, as well as parts of Poniatovsky's Bull, Serpens, Hercules, Lyra, Cygnus, Pegasus and Aquarius. Sheet No. XVIII in turn adjoins the preceding sheet in the same way and extends to a right ascension of $1^{\circ}$. On it we find nearly all of Pegasus, together with parts of Cygnus, Equuleus, Aquarius, Pisces and Andromeda.

The \emph{fourth instalment} gives us only southern zones, for which the author himself observed many additional stars during his stay at the Mannheim Observatory. It consists of sheets XI, XII, XIII and XIV. All these sheets extend from $1^{\circ}$ north to $33^{\circ}$ south and adjoin one another so as to cover the zone from $39^{\circ}$ to $201^{\circ}$ in right ascension. Thus they show, in part or in full, Cetus, George's Harp, the Laboratory, Eridanus, the Brandenburg Scepter, the Sculptor's Workshop, Orion, Lepus, Columba, Canis Major, the ship Argo, Monoceros, the Printer's Workshop, the Compass, the Air Pump, Hydra, Sextans, Leo, Virgo, Crater, Corvus and Centaurus. We need only add that the \textsc{Vandenhoeck} bookshop has now taken over the sale of the charts.
\clearpage
%
\pdfbookmark[1]{Gauss on Gerling’s orthographic projection}{en-gerling1812}
\clearpage
\fancyhead[L]{\small GERLING.}
\hypertarget{native-547-lower}{}\label{native-547-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 190. pp. 1889..1891. November 28, 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Methodi proiectionis orthographicae usum ad calculos parallacticos facilitandos explicavit, simulque eclipsin solarem die VII. Sept. \textup{1820} apparituram hoc modo tractatam mappaque geographica illustratam tamquam exemplum proposuit} \textsc{Chr. Lud. Gerling}. 46 pages in quarto. Göttingen. Printed by \textsc{I. C. Baier}.

To determine the circumstances of a stellar occultation or a solar eclipse for all points on Earth where it is visible, astronomers, as is well known, use orthographic projection onto a plane to which the straight line from the center of the occulted or eclipsed body is perpendicular. This procedure gives a clear, readily grasped picture of the different points in space involved and thus provides a convenient way to solve the problems that arise, whether one chooses drawing or calculation, the sharpest of all instruments. This short paper, which \SourceLeaf{548}its author --- formerly our learned fellow citizen and now a teacher of mathematics at the Royal Lyceum in Cassel --- submitted to the local Faculty of Philosophy as a qualifying dissertation for his doctorate, gives an accessible guide to the method and shows a thorough knowledge of the subject. The derivations are analytic almost throughout, so that the author found it unnecessary to include even a single figure. The fact that he could leave figures out without sacrificing clarity, and that anyone with even a little practice can readily follow his reasoning, demonstrates the clarity inherent in the analytical method when it is applied appropriately to geometrical problems.

The solar eclipse of September 7, 1820, to which the author applies the method as an example, will for a long time be one of the most remarkable in our part of Europe. The places where the eclipse is central lie on a line that begins in the northernmost part of America, passes to the north of Greenland and Iceland and through the North Sea, then crosses Germany in the direction from Emden to Trieste. It continues along the length of the Adriatic Sea and across Morea and the northernmost tip of the Red Sea, and ends at sunset in Arabia. Along this entire line and in a fairly broad zone above and below it, the eclipse is annular. This includes us here in Göttingen, where, according to the author's calculation, the ring will last from 2 hours 40 minutes 41 seconds to 2 hours 46 minutes 0 seconds, true time. The author also gives the main circumstances of the eclipse here for Bremen, Seeberg, Berlin, Vienna and Mannheim, and promises to give them elsewhere for a still larger number of locations.
\clearpage
%
\pdfbookmark[1]{Gauss on Carlini’s solar tables}{en-carlini1812}
\clearpage
\fancyhead[L]{\small CARLINI. TAVOLE ASTRONOMICHE.}
\hypertarget{native-548-lower}{}\label{native-548-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 193. pp. 1921..1928. December 3, 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Esposizione di un nuovo metodo di costruire le tavole astronomiche applicuto alle tavole del sole di} \textsc{Francesco Carlini}. 1810. \emph{Dalla reale stamperia.} LXI and 92 pages in small quarto. Milan.

Thanks to the work of \textsc{Laplace}, \textsc{Delambre} and \textsc{von Zach}, our latest solar tables have reached a degree of accuracy that leaves little to be desired in that respect. Greater \emph{ease of use} was still desirable in calculating positions of the Sun, a task that astronomers have to do so often and that takes up so much of their time. The chief aim of \textsc{von Zach}'s tables was to fit them into a small space, with less attention to ease of use. \textsc{Delambre} took somewhat more care to make his tables easy to use. He supplied the mean motions for every day of the year, a very detailed table for the equation of the center, and double-entry tables for the perturbations due to the other planets. Even so, these tables leave much to be desired. Without any major changes, they would have been easier to use if their author had chosen to recast the perturbations due to the Moon beforehand, to leave several small tables in their proper places instead of moving them out of a very ill-timed economy, which forces one to leaf back and forth every time, and to turn the perturbations of the radius vector into perturbations of its logarithm. On top of this, the perturbations of the radius vector due to Jupiter are calculated incorrectly and from an incomplete formula, so one must first add a correction table to one's own copy.

\SourceLeaf{549}We are pleased to announce to astronomers that this work by \textsc{Carlini} offers new solar tables whose ease of use surpasses everything we have had so far, and indeed everything we have even wished for. One might say that with consummate skill their author has done everything possible to make them easier to use. He has anticipated almost every wish. Calculating a position of the Sun has become a simple game in which one hardly has to write a single digit beyond what is absolutely necessary. We cannot help giving a somewhat fuller account of a work for which astronomers who carry out these calculations owe its author the greatest thanks.

The main idea that \textsc{Carlini} has used so successfully is to let the angular arguments on which a table depends advance in \emph{days}, in place of the degrees or thousandths of a revolution used previously. Thus the equation of the center of the Sun for a given eccentricity (\textsc{Carlini} chose the value for 1810) can be given in a table whose argument is the number of days elapsed since the last passage through perigee. Since we will have to refer to the time of such a passage several more times, we will denote it by $T$ for brevity. The argument is very easy to obtain if one knows how many days had elapsed since the last $T$ or still had to elapse before the next $T$ at the start of each year (\textsc{Carlini} always takes this to be noon on the preceding December 31 at the Milan meridian, including in leap years). For each year this time interval, which may be taken as positive in the first case and negative in the second, can be entered in a separate table as a kind of epact. It is represented by a small number because $T$ happens always to fall close to the start of the year. To make the number always positive, \textsc{Carlini} increased it by two units and entered it in that form in Table II under the heading A. So a date $g$ days after the start of a year falls $g+A-2$ days after the next $T$. The corresponding equation of the center, already combined with the mean motion over those $g+A-2$ days, is found next to the argument $g+A$ in Table III under the heading Prima equazione della longitudine del Sole. To obtain the elliptic longitude of the Sun at once, one need only add the longitude of perigee at time $T$, with that longitude referred to the start of the given year. This longitude is also included in Table II as the Termine constante della longitudine del Sole. The foregoing would fully explain the two headings just mentioned in Tables III and II if the Sun's motion had no other inequalities and the eccentricity were invariable. Since this is not so, the two entries undergo some further modifications, which we will now explain. The secular change of the eccentricity requires a correction to the equation of the center that can be expressed by the formula $(t+f-1810)c$, where $t$ is the year number, $f$ is the fraction of the year, and $c$ is a quantity depending on the mean anomaly that lies between the limits $+0^{\prime\prime}173$ and $-0^{\prime\prime}173$. Thus, on setting $c = c^1 - 0^{\prime\prime}173$, $c^1$ is always positive. The entire correction is then \[ = (t-1810)c^1 - (t-1810)0^{\prime\prime}173 + fc \] The part $-(t-1810)0^{\prime\prime}173$ is already combined with the longitude of perigee and included in the Termine constante of Table II. The part $fc$ is combined with the Prima equazione of Table III. Thus the only remaining term to add is $(t-1810)c^1$. For this purpose the always positive $c^1$ is found in Table IV under the heading Variazione annua della prima equazione, with the argument $g+A$ of the third table. The Prima equazione in Table III also includes the part of the nutation that depends on the longitude of the Sun. The table itself goes \SourceLeaf{550}in steps of one tenth of a day up to 370, so interpolation is very easy, since the first difference does not exceed $367^{\prime\prime}$ and the second vanishes entirely.

We have yet to finish explaining the two headings of Table II. \textsc{Carlini} has a very ingenious way of calculating aberration while taking its variable part into account. In the existing tables the calculated longitude of the Sun includes the constant part of this aberration, $-20^{\prime\prime}25$. Thus \emph{both} the epoch of the mean longitude and the longitude of perigee are in effect already reduced by $20^{\prime\prime}25$. To find the apparent longitude of the Sun, one then still has to add the variable part of the aberration from a separate table. As \textsc{Carlini} points out, one could have saved that last operation by reducing the longitude of perigee by only half as much, namely $10^{\prime\prime}12$, while retaining the longitude of the mean longitude as reduced by $20^{\prime\prime}25$. For this reason \textsc{Carlini} had to increase the numbers in the column of Table II headed Termine constante by $10^{\prime\prime}1$ and decrease the numbers $A$ in the same table by 0,00286 day. One then obtains the Sun's longitude with aberration directly. If the true longitude of the Sun is wanted, one need only add $10^{\prime\prime}1$ to the Termine constante and 0,00286 day to $A$. Finally, the Termine constante also includes the quantity $-56^{\prime\prime}6$ to offset the sum of all the constants by which \textsc{Carlini} makes positive the perturbation equations we are about to examine more closely. That sum is $+56^{\prime\prime}6$.

The tables for the small inequalities in the Sun's longitude are based on principles like those of the table for the equation of the center. A suitable transformation reduces the inequalities due to the Moon to equations with single arguments. Of these, \textsc{Carlini} has retained the two largest, whose maxima are $7^{\prime\prime}5$ and $0^{\prime\prime}5$. In these tables as well as in the table for nutation, the argument is expressed in days, which actually represent the interval between the day for which one is calculating and the day on which the argument of each table was 0. Table II also gives the value of each argument expressed in this way at the beginning of every year from 1750 to 1900.

Finally, the tables of planetary perturbations are exceptionally easy to use. \textsc{Carlini} calculated them with two arguments, which, as is well known, represent the mean longitude of the Earth and the planet's mean heliocentric elongation from the Earth. Both can again be expressed in days. But \textsc{Carlini} has arranged the table so that, for the first argument, one need only enter the number of days elapsed since the start of the year and, for the second, the value that it had at the start of the year. This value is also given in Table II for the perturbations due to each of the planets Venus, Jupiter, Mars and Saturn. The second argument thus stays the same throughout the year. The best course is to take from the tables the equations for the immediately preceding and following days, which are given directly, in place of those for the day for which one is calculating (so the tables become single-entry tables), and then interpolate between the sums of all four perturbations. Let us make a few minor points about these excellently arranged perturbation tables. \textsc{Carlini} calculated them on the assumption that the mean longitude of the Earth at the start of the year was $= 100^{\circ}$. What this actually means is that, \emph{if one wants to be completely strict,} one must enter them 1) with the number of days elapsed since the moment at which the mean longitude of the Sun was $= 100^{\circ}$, in place of the days elapsed since the start of the year, and 2) with the value that the mean elongation of the perturbing planet had at that very moment, in place of its value at the start of the year. The difference is admittedly never appreciable, \SourceLeaf{551}but one might still wish to be able to choose the exact arguments whenever one pleased. For the first argument this could have been done with a separate correction table, like the one we have added to our copy for our own use. The second argument could have been entered in Table II just as easily for the exact moment as for the start of the year. In 1804, for example, the correction to the first argument is 1.09, and the exact values of $E$, $F$, $G$, $H$ are \[ \begin{array}{r|l@{\;}l} E = 36.66 & \text{in the table} & E = 36.55\\ F = 28.45 & & F = 28.34\\ G = 13.13 & & G = 13.09\\ H = 10.1 & & H = 10.1 \end{array} \]

Second, we would have liked the table itself to extend another 10 days, to 370 days instead of 360. When one wants to calculate a position of the Sun for the last days of December, this would save the (admittedly small) trouble of writing out the arguments $E$, $F$, $G$, $H$ for the following year as well.

To give our readers an idea of how easy these tables are to use, we have described in some detail how the ones for calculating longitude are arranged. Our limited space does not allow us to go into the same detail for the other tables. We will therefore remark only that the tables for directly calculating the logarithm of the \emph{distance} of the Sun from the Earth, and the tables for calculating the Sun's \emph{latitude}, are arranged just as deftly as those for longitude. A few tables are also appended for reduction from the ecliptic to the equator, for the mean right ascension of the Sun expressed in time, and for reducing the positions of the Sun from mean noon to true noon.

The introduction that precedes the tables explains how they are arranged with clarity and elegance. It is especially valuable for the many ingenious devices it presents to make calculating an ephemeris of the Sun's positions for an entire year as easy as possible. We do not have room to go into their details here, but we consider it our duty to urge all astronomers who have many solar positions to calculate to study and use these advantages.
\clearpage
%
\pdfbookmark[1]{Gauss on von Zach’s aberration and nutation tables}{en-zach1812}
\clearpage
\fancyhead[L]{\small ZACH. TABLES D'ABERRATION.}
\hypertarget{native-551-lower}{}\label{native-551-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 196. pp. 1956..1960. December 7, 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Nouvelles tables d'aberration et de nutation pour quatorze cent quatre étoiles, avec une table générale d'aberration pour les planètes et les comètes, précédées d'une instruction qui renferme l'explication de l'usage de ces tables, suivies de plusieurs nouvelles tables destinées à faciliter les calculs astronomiques, par le Baron} \textsc{de Zach}. De l'imprimerie de Madame Mine et Comp. Marseille. 52 and 136 pages in octavo.

Since the discovery of aberration and nutation, astronomers have sought in many ways to ease the tiresome calculation of these small inequalities that confronts the observing astronomer daily. Various general tables have been arranged for this purpose, with varying degrees of success. There are also special tables for individual stars that give the aberration and nutation directly from the positions of the Sun and the lunar node at the time. The tables \SourceLeaf{552}of the latter kind by \textsc{Mezger}, \textsc{von Zach} and \textsc{Cagnoli} are in the hands of all practicing astronomers. They still cover so few stars, however, that one usually has to fall back on the general tables. In the present work Mr. \textsc{von Zach} has sought to make the calculations for a considerably larger number of stars somewhat easier than even the best-arranged general tables allow. Special tables in the strict sense for so many stars would be far too bulky and expensive, and he has done without them. The idea is very simple and has already been used by other astronomers in connection with aberration. The aberration in right ascension of any star can easily be put in the form $m\sin(\odot+A)$, where $m$ denotes the star's greatest positive aberration, $\odot$ the Sun's longitude at the time, and $A$ the complement to $360^{\circ}$ of the particular solar longitude at which the aberration vanishes and passes from a negative to a positive value. The quantities $m$ and $A$ depend on the mean position of the star. Since very great accuracy is unnecessary for them, once their values have been determined they can be used unchanged for quite a number of years. The same holds for aberration in declination, nutation in right ascension, and nutation in declination, except that $m$ and $A$ naturally have different values for each of these elements. Mr. \textsc{von Zach} gives these four values of $A$ and the logarithms of the corresponding $m$, the former to minutes and the latter to four decimal places, for 1404 of the most prominent stars from all the constellations visible in Europe, using their mean positions for 1800. This takes 94 pages and reduces the whole task to looking up four logarithms of sines and four numbers obtained from logarithms. One thus has to consult the logarithmic tables in four places, one more than when using the \emph{general} tables of \textsc{Gauss}, but has less to write altogether. For every star included in the new tables of \textsc{von Zach}, one will therefore gladly prefer them to the general ones. In Mr. \textsc{von Zach}'s otherwise very instructive introduction, a slight error has crept into the theoretical derivation, where the auxiliary quantity $A$ is assigned a wrong meaning. --- After the tables for 1404 stars, the 36 so-called \textsc{Maskelyne} stars are listed again. First come their right ascensions according to \textsc{Maskelyne}, together with $A$ and $\log m$ in time for aberration and nutation. Then come the declinations of the same stars according to \textsc{Piazzi}, together with the two corresponding values of $A$ and $\log m$, all for 1802. We note here some differences from the first table, admittedly insignificant in themselves, that cannot be explained by the change of epoch alone and seem to be calculation errors. For example, for the declination of $\alpha$ Tauri we have \[ \begin{array}{r@{}l|c|c} \multicolumn{2}{c|}{} & \text{first table} & \text{second table}\\ \text{Aberration}\; & \left\{\begin{array}{l}\log m\\ A\end{array}\right. & \begin{array}{c}0\,5806\\7^{\mathrm s}\;23^{\circ}\;26^{\prime}\end{array} & \begin{array}{c}0.5772\\7^{\mathrm s}\;23^{\circ}\;15^{\prime}\end{array}\\ \text{Nutation}\; & \left\{\begin{array}{l}\log m\\ A\end{array}\right. & \begin{array}{c}0.9673\\3^{\mathrm s}\;18^{\circ}\;18^{\prime}\end{array} & \begin{array}{c}0.9682\\3^{\mathrm s}\;18^{\circ}\;6^{\prime}\end{array} \end{array} \]

A similar table follows for the stars $\alpha$ and $\beta$ in Ursa Minor, based on their positions in 1790, 1800, 1810 and 1820.

Although the quantities $m$ and $A$ strictly apply only to the year for which they were calculated, they can still be kept for quite a long stretch of years before and after that epoch without introducing a significant error. The author gives a couple of special tables for estimating how much right ascension and declination can change before the resulting error reaches 1 second. This table also helps one judge how far \SourceLeaf{553}one may use the constants of a neighboring star from the large table for a star outside the 1404 that it lists. We pass over without comment a few following tables for aberration, nutation, precession and correction of noon from corresponding solar altitudes, since the author has already given them elsewhere and they are familiar. --- Table XX makes it easy to find the Sun's longitude as an argument for aberration for a day in a year for which one has no astronomical almanac at hand. It shows by how much the epoch of the mean solar longitude in each year from 1700 to 1827 is greater than in 1803. With sufficient accuracy for the stated purpose, one can also regard these numbers as the differences of the true longitudes on days with the same calendar date. One can thus readily derive the solar longitudes for any of those years from those of any other year for which one happens to have an astronomical almanac at hand. Likewise, Mr. \textsc{von Zach} gives a table of the longitude of the lunar node at the beginning of every year from 1700 to 1827 so that the ephemerides for any one of those years can be transferred to another. Last comes a table for converting sidereal time to mean solar time, arranged somewhat more conveniently than the author's familiar small tables calculated for the same purpose, which are in the hands of all astronomers. There is also a small table for the part of nutation that depends on the Sun's longitude. That part could indeed have been combined with Table XXII at once, which would have shortened the calculation a little further. The author presumably left it out deliberately so that this table would give the uncorrected mean right ascensions of the Sun. For the same reason, it seems, he omitted the addition of a negative constant, which is otherwise used to make the lunar nutation always positive.

This brief account of the contents shows that with this collection of tables the distinguished author has once again earned the thanks of all practicing astronomers, who must greatly welcome anything that makes their laborious daily calculations easier.
\clearpage
%
\pdfbookmark[1]{Gauss on Bode’s Astronomical Yearbooks for 1814 and 1815}{en-bode1813}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMICAL YEARBOOK.}
\hypertarget{native-553-lower}{}\label{native-553-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Issue 22. Pages 209..220. 6 February 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year} 1814, together with a collection of the latest papers, observations, and reports in the astronomical sciences, calculated and edited by J. E. \textsc{Bode}, royal astronomer and member of the Academy of Sciences. 1811. From the author and on commission through J. E. \textsc{Hitzig}. Berlin. 275 pages in octavo and a copperplate.

Astronomical Yearbook for the Year 1815, etc. Same place, 1812. Also 275 pages in octavo and a copperplate.

Without repeating our remarks on the arrangement of the astronomical calendar from our reviews of earlier volumes of this yearbook, we confine ourselves here to reporting on the appended papers. The volume for 1814 contains the following 34 articles. 1) Mean astronomical refraction, according to \textsc{Laplace}. 2) Astronomical observations made by \textsc{Bugge} in 1809 and 1810 at the Royal Observatory in Copenhagen concern Ceres, Vesta, Uranus, Saturn, Jupiter, eclipses of Jupiter's satellites, and stellar occultations. 3) On a method of determining the time by measuring the distance of the Sun from a fixed and known point on the horizon, by Mr. J. F. \textsc{von Beek Calkoen}. This \SourceLeaf{554}method can yield usable results if due care is taken. Its use must extend beyond objects on the horizon, and due account must be taken of refraction and parallax. Both can be allowed for without making the procedure very lengthy. 4) Astronomical observations made at the Imperial Observatory in Vienna by Dr. \textsc{Triesnecker} and Professor \textsc{Bürg} include eclipses of satellites, stellar occultations, and observations of planets and the Sun. 5) The ideas on the calculation of perturbations according to \textsc{Kepler}, together with remarks, by Mr. J. W. \textsc{Pfaff}, deserve attention in part, although some of them strike us as immature or hasty. 6) Astronomical observations made in 1810 at the Royal Observatory in Prague by Professor \textsc{David} and Adjunct \textsc{Bittner}. We cannot approve of the way observed stellar altitudes are used here and in the preceding volumes of this yearbook for a supposed correction of the refraction tables. Anyone who wishes to work on this delicate point must first establish the altitude of the pole at the observing site more firmly, make far more observations overall than Mr. \textsc{David} has made, and must do more than borrow the stellar declinations from other astronomers. 7) From a letter from Professor \textsc{Littrow} in Kazan. It is gratifying to see from it how astronomy is flourishing on the border of Asia. 8) A more accurate determination of the period of variation in the brightness of the star $\eta$ Antinoi, by Professor \textsc{Wurm}. From his own observations, which span 24 years, Mr. \textsc{Wurm} finds a period of $7{,}1761$ days. One might have wished for a less arbitrary way of combining the observations, perhaps by the method of least squares, followed by a comparison with the individual observations. 9) Observations of the comet of 1807 and of the total solar eclipse of 16 June 1806 at Salem in the United States of North America, by Mr. \textsc{Bowditch}. From the latest volume of the \emph{Memoirs of the American Academy of Arts and Sciences}. The account of the circumstances accompanying the total solar eclipse is especially interesting. 10) A report on the Mannheim Observatory by State Councillor \textsc{Klüber}, curator of the observatory. What is said here is already known in greater detail from Mr. \textsc{Klüber}'s separate publication that has since appeared. 11) Astronomical observations made at the Royal Observatory in Berlin in 1810. We single out the determination of the altitude of the pole at the Berlin Observatory with the two-foot Troughton circle, for which Mr. \textsc{Bode} finds a mean of $52^{\circ}\,31^{\prime}\,15^{\prime\prime}$. 12) On the comet of 1795, by Dr. \textsc{Olbers}. Observations of this comet are very scanty, and the elements obtained by different astronomers differ considerably. Dr. \textsc{Olbers} based a new determination of the elements partly on a previously unused observation by \textsc{Herschel} and partly on a newly reduced observation by Mr. \textsc{Bode}. 13) Results of an investigation into the orientation of the plane of Saturn's ring, the theory of its fourth satellite, the masses of the planet and the ring, and observed stellar occultations, by Professor \textsc{Bessel}. The detailed investigation of Saturn's fourth satellite has already appeared in the third issue of the Königsberg Archive. Its important results deserve the attention of every astronomer. 14) Calculation of the orbit of the comet of 1810, by the same author. 15) Astronomical observations made at Kremsmünster in 1809 and 1810 by Mr. \textsc{Derfflinger}. At the immersion of Aldebaran on 18 September 1810, the star seemed to Mr. \textsc{Derfflinger} to linger for a few seconds on the bright limb of the Moon with its light altered. \textsc{Bugge}, \textsc{Bode}, and \textsc{David} noticed the same thing, and some astronomers have regarded it as extraordinary. At our observatory, where the same occultation was also observed, nothing of the kind was noticed. We therefore leave open whether it was anything more than irradiation of the lunar limb seen by an eye that was perhaps already somewhat tired. 16) Observation and calculation of the occultation of Aldebaran by the Moon on 18 September 1810, \SourceLeaf{555}carried out in Dorpat by Professor \textsc{Knorre}. There is no mention here of the phenomenon just described. 17) On measuring heights with the barometer, by Professor \textsc{Benzenberg}. This attempt to present the subject for a general audience is commendable in itself, though it is perhaps a little out of place here. 18) Observations of Juno and Vesta in 1811 at the Imperial Observatory in Wilna, by Professor \textsc{Sniadecki}. 19) From a letter from Dr. \textsc{Pansner} in Petersburg. This article reports on a trigonometrical survey of the coast of the Gulf of Finland, whose completion is much to be desired. 20) On the accuracy of \textsc{Baumann}'s vertical circle, by Dr. \textsc{Pottgiesser} in Eberfeld. The paper shows considerable practical insight. Besides estimating the errors from the construction of the instrument itself, the author tested its accuracy with some actual observations, which speak very much in its favour. We would only have wished for a larger number and greater variety of observations, since recent experience has raised some doubts about circles with upright pillars. 21) Determinations of the longitude and latitude of several places in Austrian territory, together with observed stellar occultations, by Imperial Baroness von \textsc{Matt}. 22) Observations on the annual parallax of $\alpha$ of the Lyre, by Mr. \textsc{Calandrelli} in Rome. An annual parallax of $5^{\prime\prime}8$ is inferred here, though several objections could still be raised about its reliability. The sector used for the observations was left unreversed. Its collimation error was assumed to have remained unchanged throughout the year. 23) Design for a sundial that shows twelve noon in mean time. The figure-of-8 curve traced by the tip of the gnomon's shadow on a vertical sundial at mean noon in the various months of the year is drawn through 36 points. The use of mean time for public clocks certainly has much in its favour. However, the people responsible for setting clocks in the countryside or in smaller places are seldom properly instructed in the matter. The great advantage of \emph{agreement} among the public clocks is thus easily lost. This agreement matters particularly along postal routes and is more readily maintained when true time is used. 24) Astronomical determinations of position, by Chief Pastor \textsc{Fritsch} in Quedlinburg. On a trip to Silesia in the summer of 1810, Mr. \textsc{Fritsch} determined the altitude of the pole at Ballenstedt, Werningerode, Oschatz, Bischofswerda, and several places in Silesia. 25) On the comet of 1811 and its return in August, by Dr. \textsc{Olbers}. 26) Astronomical observations and remarks, by Professor \textsc{Gauss}, containing observations of Pallas and Vesta and corrections to some remarks by Dr. \textsc{Treisnecker} in the yearbook for 1813. The next three articles give the ephemerides for Pallas, Juno, and Vesta by Messrs. \textsc{Nicolai}, \textsc{Wachter}, and \textsc{Gerling}. 30) Observations and orbital elements of the comet of 1811, and a supplement to the Theoria motus corporum coelestium by Professor \textsc{Gauss}. We notice a misprint in the \emph{supplement}. On p. 257, line 5, $z$ should read $-z$. 31) Observations of the comet of 1811, the elements of its orbit, and stellar occultations, by Professor \textsc{Bessel}. 32) From a letter from Dr. \textsc{Koch} in Danzig. Remarks on some fixed stars and a determination of the declination of the magnetic needle in Danzig ($13^{\circ}\,48^{\prime}$). 33) Observations of the comet of 1811 at the Royal Observatory in Berlin. It should be noted that the accompanying drawing of the comet's true orbit is not a projection. --- Among the brief astronomical notes that make up the last article, we single out only the report from a letter from Dr. B\dots\ (\textsc{Brinkley}?), who found with an eight-foot circle an annual parallax for $\alpha$ of the Lyre of $2^{\prime\prime}52$, which is less than half of \textsc{Calandrelli}'s result cited above.

The volume for 1815 contains 31 articles. It opens with remarks by Professor \textsc{Littrow} on Professor \SourceLeaf{556}\textsc{Gauss}'s Theoria motus corporum coelestium. They concern the problem of determining the orbit of a planet from three geocentric positions. For the admittedly very rare case in which three hypotheses do not suffice, Mr. \textsc{Littrow} makes a slight change in the course of the calculation for the fourth hypothesis. He uses the same device by which \textsc{Gauss} determines the new values of $P$ and $Q$ to calculate $r, r^{\prime}, f, f^{\prime}, f^{\prime\prime}$ at once. Although this procedure may sometimes offer some advantage, we would hesitate to recommend it without reservation. In general there is no reason to expect more accurate results from it than from the procedure used in the Theoria. Part of the saving is lost because it does not also give the orientation of the orbital plane, and applying the same device straightaway to that orientation as well can sometimes be rather problematic. We consider the next method, proposed by the same astronomer for determining a circular orbit from two geocentric positions, very well suited to its purpose, though we doubt that it is advantageous for a preliminary determination of the distances in \emph{cometary orbits}. We also find a straightforward derivation of aberration in longitude and latitude by the same author, as well as a pair of series expressions for refraction, one of which is insufficiently explained to allow a judgment. 2) Astronomical observations made in Pisa, Milan, and Padua (taken from volume XV of the Memorie di Matematica e di Fisica della Società Italiana). 3) Astronomical reports and remarks, physical observation of the great comet of 2811, geographical determinations, etc., by Professor \textsc{Huth} in Dorpat. 4) Observation of the great comet of 1811, calculation of its orbit, stellar occultations, etc., by Professor \textsc{Bessel}. 5) On the discovery of a new comet in November 1811, observations of it and of the great comet of 1811, and observation of Pallas, by Dr. \textsc{Olbers}. 6) Observations of the comet of 1807 and the elements of its orbit, by Mr. \textsc{Niccolo Cacciatore}, assistant at the Royal Observatory in Palermo. A very valuable supplement on the apparent orbit of that comet, as yet. unknown on the mainland. 7) Observed and calculated oppositions of Mars, Vesta, Jupiter, and Saturn, eclipses of Jupiter's satellites and stellar occultations in 1811, elements of the comet of 1810, observation of the great comet of 1811, and calculation of its orbit, by Dr. \textsc{Triesnecker}. 8) Observations of Uranus, Saturn, Mars, and Ceres, eclipses of Jupiter's satellites, stellar occultations, and observations of the great comet of 1811, made at the Imperial Observatory in Wilna by Professor \textsc{Sniadecki}. 9) Astronomical reports and observations, geographical determinations of position, etc., by Professor \textsc{Jabbo Oltmanns}. Stellar occultations observed in Amsterdam and Greenwich, observations in South America, and determinations of position in Spain and Portugal. 10) In remembrance of \textsc{Halley}'s comet, by Professor J. W. \textsc{Pfaff} in Nuremberg. Here the author gives himself over to the prospect of all that repeated observations of the return of comets will one day reveal. Admittedly, centuries must pass before even part of these hopes can be realised. 11) Astronomical observations made at the Royal Observatory in Berlin in 1811. 12) Observations concerning eclipses of Jupiter's satellites, lunar eclipses, stellar occultations, refraction, planetary oppositions, and the great comet of 1811, made at the Prague Observatory by Professor \textsc{David}. 13) Observations of Pallas and of the second comet of 1811, elements of the latter's orbit, stellar occultations, etc., by Professor \textsc{Gauss}. 14) On the Earth and the Moon coming to one and the same place. A calculation in advance, for the years 1812--1815, of the instances when the Earth arrives a few hours later at the place previously occupied by the Moon, and vice versa. As is well known, Lichtenberg once raised the question of whether striking changes in the weather might occur in the first of these cases. We admit that \SourceLeaf{557}we (like Mr. \textsc{Bode} himself) expect nothing of the kind, and would only add that the calculation itself rests on the inadmissible assumption that the solar system is absolutely at rest. 15) Observations of Ceres and of the oppositions of Uranus and Mars in 1811, made at the Kremsmünster Observatory by Mr. \textsc{Derfflinger}. 16) Astronomical remarks by Dr. \textsc{Lamberti} in Dorpat. 17) On the apparent orbit of the great comet of 1811, with a drawing. 18) On the motion of the double star 61 in Cygnus, by Professor \textsc{Bessel}. This remarkable subject has already been reported on in several other places, and first in our journal (25 April 1812, issue 67 [p. 349 of this volume]). 19) An improved determination of the altitude of the pole at Riga, by Professor \textsc{Sandt}. 20) Astronomical observations made in Paris and Greenwich in the years 1805--1809, communicated to Professor \textsc{Oltmanns}. 21) A report by Professor \textsc{Fischer} in Berlin on very fine parallel mirrors made by Mr. \textsc{Duve}, an instrument maker in Berlin. The importance of having perfectly flat and parallel surfaces on the glass mirrors in reflecting instruments makes Mr. \textsc{Duve}'s efforts, which according to Mr. \textsc{Fischer} have succeeded well, especially valuable. It is noteworthy that, as reported here, one of these parallel mirrors lost its former perfection after a small piece was accidentally broken off. 22) Astronomical observations and remarks, by Mr. Joseph \textsc{Bayr} at Kloster Hradisch near Ollmütz. Geographical determination of the position of Hradisch and altitude of the pole at Troppau. 23) On the influence of \textsc{Dalton}'s theory on the measurement of heights and on refraction, by Dr. \textsc{Benzenberg}. Judgment on \textsc{Dalton}'s ingenious but still too uncertain hypothesis belongs before the physicist’s tribunal and lies outside the astronomer’s province. We think chemistry should easily be able to decide whether Mr. \textsc{Benzenberg}'s reply to Mr. \textsc{Tralles}'s objections to that theory is admissible. For now it would be premature to take the hypothesis as an established truth on which to base barometric measurements of height. 24) Occasional thoughts on the surface of the Moon, by Lieutenant \textsc{von Boguslawski}. Although we see no water on the Moon's surface, in Mr. \textsc{von Boguslawski}'s opinion it could still be there, with the Sun's heat turning it on the dayside into invisible gaseous vapours. After sunset these would gradually turn into mist, dew, and ice as they lose their heat. The instantaneous disappearance of fixed stars when they are occulted by the dark lunar limb seems to us an important objection to this hypothesis. 25) Observation of Pallas and Juno, calculation of their oppositions, the elements of the latter's orbit, etc., by Professor \textsc{Gauss}. The two following articles give the ephemerides of Pallas and Juno for 1813 by Messrs. \textsc{Nicolai} and \textsc{Wachter}. 28) Further remarks on the variable double star 61 Cygnus, observation of the great comet of 1811, stellar occultations, and astronomical reports, by Professor \textsc{Bessel}. 29) Astronomical observations and remarks, by Dr. \textsc{Koch} in Danzig. 30) On the new comet of 1812. Under the heading “Miscellaneous Astronomical Reports”, the last article also gives Mr. \textsc{Schubert}'s observations of the great comet of 1811 in Petersburg, the prices of the astronomical instruments made by Mr. \textsc{Baumann} in Stuttgart, and various other astronomical notes. --- We close this review of a yearbook that remains as rich and interesting as ever by expressing our wish that its worthy editor will continue to receive strong support for his laborious undertaking and will for many years to come give us the pleasure of a new volume each year.
\clearpage
%
\pdfbookmark[1]{Gauss on Burckhardt’s Lunar Tables}{en-burckhardt1813}
\clearpage
\fancyhead[L]{\small BURCKHARDT. TABLES DE LA LUNE.}
\SourceLeaf{558}
\begin{center}\small Göttingische gelehrte Anzeigen. Issue 39. Pages 388..392. 8 March 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tables astronomiques publiées par le bureau des longitudes de France. Tables de la lune, par} M. \textsc{Burckhardt}, \emph{membre de l'institut impérial, du bureau des longitudes de France et de plusieurs autres sociétés savantes. Décembre} 1812. Paris. From Madame Courcier. 88 pages in quarto.

\textsc{Bürg}'s tables have made it possible to calculate the Moon's positions with such accuracy that it seems a daring undertaking to try to surpass these famous tables. Yet bringing the lunar tables as close to perfection as possible is so important in many respects that we owe the greatest thanks to an astronomer as skilful as the author of the present tables for his efforts to improve them still further. Work of this kind deserves all the more credit because it takes \emph{years} of sacrifice instead of a few months and, by the nature of the subject, can no longer be rewarded with \emph{brilliant} successes.

The author had two aims in undertaking this work. His first aim was to give the tables a somewhat different, more convenient, and simpler \emph{form}. To achieve it, he went beyond recasting the elements of \textsc{Bürg}'s lunar tables. He carried out a fresh analysis of more than four thousand observations and based his own tables on it, so these tables can be regarded as truly the sole property of Mr. \textsc{Burckhardt}. He could rightly hope that in this way the new tables would also have some advantage in \emph{accuracy}. This is indeed confirmed by the comparison of three hundred observations that the French Bureau of Longitudes had made with both \textsc{Burckhardt}'s and \textsc{Bürg}'s tables. For 167 longitudes observed at Greenwich and at the Imperial Observatory in Paris, the sum of the squares of the errors was $= 4602^{\prime\prime}$ with \textsc{Burckhardt}'s tables and $= 7083^{\prime\prime}$ with \textsc{Bürg}'s. For 137 other longitudes observed in Paris at the Imperial Observatory and at the Military School, the sum of the squares of the errors was $4182^{\prime\prime}$ with \textsc{Burckhardt}'s tables and $6439^{\prime\prime}$ with \textsc{Bürg}'s. The latitudes, too, according to the author's assurance, agreed better with his own tables than with \textsc{Bürg}'s. The magnitude of the deviation is not given here, however. We would have liked to see the results of all these comparisons printed individually. This would have brought home more vividly the high standard now attained by the lunar tables and made it much easier in future to see whether adding one or another new equation improves them further. In general we would have liked a little more detail in the introduction to these tables. We are by no means in favour of the lengthy instructions in which some table makers repeat familiar things until the reader is tired of them. Even so, it seems to us a reasonable wish to have the distinctive features of new tables stated briefly, fully, and explicitly, though it is easy enough to discover them by analysing the tables themselves.

The chief difference in form between these tables and the form that \textsc{Mason}, \textsc{Triesnecker}, and \textsc{Bürg} had retained since \textsc{Tobias Meyer} is the use of mean solar longitudes in place of true solar longitudes as their basis. Here the longitude of the node and the perigee are also no longer first corrected by an equation that depends on the Sun's anomaly. The evection is treated separately from the other small equations. The number of small equations whose arguments \SourceLeaf{559}can all be taken readily and independently of one another directly from the table is now 32, including the nutation and two perturbation equations due to Venus and Jupiter. These are used to correct the mean argument of the evection. The sum of those 32 equations and the evection corrects the anomaly. The sum of the 32 equations, the evection, and the equation of the centre corrects the argument of the variation. The variation, the preceding 34 equations, and the mean longitude together give the true longitude in the orbit, which is then reduced to the ecliptic. The secular equation must also be taken into account in the arguments of the evection, the equation of the centre, and the variation, and in the mean longitude. With the latter, the small long-period inequality, known to have been determined empirically, is combined in the epochs for the 19th century. For other centuries the two must be calculated separately from a special table added at the end. As for this small equation, \textsc{Laplace} now considers it most likely that it is proportional to the cosine of the sum of twice the longitude of the Moon's node and the longitude of the perigee. The period is accordingly 175 years, the coefficient is set $= 12^{\prime\prime}5$, and the equation originates in an assumed inequality between the Earth's northern and southern hemispheres. It is to be hoped that the theory will be improved still further on this important point. In \textsc{Bürg}'s lunar tables this equation was taken to be proportional to the sine of that argument diminished by three times the longitude of the Sun's perigee, with its coefficient assumed $= 14^{\prime\prime}$. For the horizontal parallax Mr. \textsc{Burckhardt} followed \textsc{Laplace}'s theory throughout. The ratio of that parallax to the Moon's horizontal semidiameter is based on the observed duration of meridian transits at full moon. --- A pair of new formulas developed by Mr. \textsc{Burckhardt} is appended at the end of the work. They can be used to advantage in calculating new and full moons.
\clearpage
%
\pdfbookmark[1]{Gauss on the Connaissance des tems for 1813 and 1814}{en-connaissance1813}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-559-lower}{}\label{native-559-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 8. Pages 873..876. 3 June 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1813, publiée par le bureau des longitudes. Juillet 1811. Paris. 228 pages in octavo.

\emph{Connaissance des tems etc.} pour l'an 1814. Avril 1812. 240 pages.

The table of geographical positions of the principal places on Earth has again grown considerably, especially through drawing on positions determined during the voyages of \textsc{Dentrecasteaux}, \textsc{Humboldt}, and \textsc{Krusenstern}. In the volume for 1814 the table thus contains over 1600 entries, and consequently over 100 more than the volume for 1812. The \emph{supplements} to these two volumes are few this time. The 1813 volume contains only two short papers by \textsc{Laplace}. In the first, he makes an important addition to the theory of the so-called method of least squares. By an ingenious analysis he shows that, with the combination of the basic equations prescribed by this method, the mean error to be expected in the results is minimized as soon as the number of basic equations is very large, whatever the probability law of the errors may be. This investigation is carried out in greater detail in the author's larger work on the calculus of probabilities, which appeared recently. The other supplement concerns the long-period equation of the Moon. Its necessity has been inferred from the discrepancy among the epochs of the Moon's mean longitude obtained for 1692, 1756, 1779, and 1801, \SourceLeaf{560}although it has yet to be established entirely satisfactorily in the theory. In \textsc{Bürg}'s lunar tables it was taken to be proportional to the product of the sine of the quantity obtained by taking twice the longitude of the lunar node plus the longitude of the lunar perigee less three times the longitude of the solar perigee, and its coefficient was taken as $= -14^{\prime\prime}$. \textsc{Laplace} now announces that he has stronger reasons (which he does not explain further) for taking it to be proportional to the cosine of the sum of twice the longitude of the lunar node and the longitude of the lunar perigee, and sets its coefficient $= -13^{\prime\prime}96$. (In his new lunar tables, \textsc{Burckhardt}, as we already remarked in our review of them. took the same form as his basis and assumed the coefficient $= -12^{\prime\prime}5$.) We eagerly await the author's fuller account of his theoretical investigations of this delicate question.

The supplements to the 1814 volume are as follows. 1) On the origin of comets, by \textsc{Lagrange}. The great geometer (since taken from the sciences by death, at an advanced age yet still too soon) extends \textsc{Olbers}'s well-known hypothesis on the origin of the new planets to comets. With the elegance we had always come to expect from him, he works out the conditions under which a fragment thrown from a planet moving in a circular orbit describes a parabolic orbit. As one can easily see (\textsc{Lagrange}, however, did not state this explicitly), the limits of the relative speed at which the nascent comet is propelled are $\BareRoot{2}-1$ and $\BareRoot{2}+1$, taking the speed of the planet as the unit. What is remarkable, however, is the proposition put forward here by \textsc{Lagrange} (likewise easy to prove) that the speed $\BareRoot{3}$ marks the dividing line between prograde and retrograde comets, so that a prograde comet (relative to the planet's orbit) requires a lower speed and a retrograde one a higher speed. Suppose a planet at a distance a hundred times as great as that of our Earth were shattered into several pieces by the action of an elastic fluid suddenly released inside it, from whatever cause. The explosion would only need to be strong enough to impart a speed twelve or fifteen times as great as that of a 24-pound cannonball for elliptical or parabolic comets of all possible dimensions to be \emph{produced in all possible directions}. We must, however, disagree with this latter claim. Only comets whose line of nodes in the former planetary orbit very nearly coincides with the line of apsides could arise in this way if they are to come down as far as the region of Earth's orbit at their closest approach to the Sun. Yet only a small proportion of all the cometary orbits computed so far are of a kind for which one could grant the possibility of such an origin. Practical astronomers will in any case hardly be inclined to see fragments of solid planetary bodies in comets, whose whole appearance points to an entirely different physical constitution. 2) Some notes from \textsc{Krusenstern}'s voyage around the world. 3) A table arranged to make it very easy to convert sidereal time to mean solar time, by \textsc{Burckhardt}. 4) An extract from the meteorological observations made in Paris in 1809. As usual, both volumes end with the list of members of the Bureau of Longitudes.
\clearpage
%
\pdfbookmark[1]{Gauss on the Milan Ephemerides for 1812 and 1813}{en-effemeridi1813}
\clearpage
\fancyhead[L]{\small EFFEMERIDI ASTRONOMICHE.}
\SourceLeaf{561}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 95. Pages 945..952. 14 June 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Effemeridi astronomiche di Milano per l'anno bisestile} 1812 \emph{calcolate da} \textsc{Francesco Carlini e Carlo Brioschi}. \emph{Con appendice.} 1811. Della reale stamperia. Milano. The calendar has 124 pages, and the supplements just as many, in small quarto.

\emph{Effemeridi astronomiche di Milano per l'anno} 1813, and so forth. 1812. The calendar has 95 pages and the supplements 136 pages, in small quarto.

The Milan astronomical ephemerides are little known here, though their exemplary arrangement and substantial supplements rival those of every similar work currently appearing. It is a pity that they always appear only a short time before the beginning of the year for which they are intended and therefore usually reach us only after that year has begun. If only the editors would follow Mr. \textsc{Bode}'s example in this respect! He always brings out his yearbooks more than two years ahead of time.

The calendar is arranged as follows. Besides a key to the abbreviations and some notes on chronology and church festivals, the preliminary material gives a general notice of eclipses, the apparent obliquity of the ecliptic, and the nutation in longitude of the equinoctial points, both of the latter including solar nutation. The months follow, with 6 pages devoted to each. The first gives the phases of the Moon, conjunctions of the Moon with fixed stars, actual occultations of those stars by the Moon, close conjunctions of planets with fixed stars, and other noteworthy moments in the motions of the planets and the Sun. It also gives the eclipses of Jupiter's satellites in mean time. The second page shows how far each day is from the beginning of the year, the days of the week, mean time and sidereal time at apparent noon, sidereal time at mean noon, and sunrise and sunset. The third contains the Sun's longitude, calculated with the greatest care to tenths of a second, its right ascension in arc, its declination, and the logarithms of its distance from Earth to six decimal places. The logarithms are given for every single day, a very considerable advantage peculiar to these ephemerides. The fourth and fifth pages are devoted to the Moon and give its longitude, latitude, horizontal parallax, and diameter for both noon and midnight, the times of its culmination, rising, and setting (only in minutes of time), and its declination at meridian transit in arcminutes. Finally, the sixth page shows the configurations of Jupiter's satellites for each day of the month. The Sun's semidiameter, the time it takes to cross the meridian, and the longitude of the Moon's node are then given at 6-day intervals throughout the year. Next come the motions of each of the ten planets. We find it very convenient to have these together in a single overview for the whole year instead of divided up by month. Mercury, Venus, and Mars each take up two pages, as their entries are given every 6 days throughout the year. Ceres, Pallas, Juno, Vesta, Jupiter, Saturn, and Uranus take up only half as much space, since the positions of the first four are given only for the periods when they are visible, and those of the others only every 12 days. For each planet the longitude, latitude, right ascension (in minutes of time), declination, rising, culmination, and setting are given to the minute. If we may make one further request, it would be that the right ascensions be given to the nearest arcminute (especially important for the new planets) and that a separate column be devoted to the planets' distances from Earth. These would be useful especially for calculating aberration, and also for \SourceLeaf{562}parallax, apparent diameters, and other purposes. To make room, the rising or setting of the planets could be omitted according as they culminate in the evening or early morning. The longitude column could also be made somewhat narrower by printing longitudes in degrees and minutes alone instead of in signs, degrees, and minutes. We also note that a calculation error makes all the right ascensions of Pallas in 1813 wrong, as well as the culmination times that depend on them, and that for the former the complements to 42 hours must be taken. --- Finally, occultations of fixed stars are given from the calculations of the Florentine astronomers, just as they are also printed every year in the Monatl. Correspondenz. Besides these regular items, the calendar for 1812 contains a list of all stars above the fifth magnitude visible from Milan, reduced to 181c according to \textsc{Piazzi} (596 in all), and \textsc{Gauss}'s tables for aberration and nutation, along with a small table for solar nutation.

Among the \emph{supplements} to the volume for 1812, the first place goes to \textsc{Barnabas Oriani}'s observations of zenith distances of the Sun and fixed stars on the meridian, made with a new repeating circle. They are preceded by an instructive description of the incomparable instrument, a three-foot \textsc{Reichenbach} circle with an upright column (price 3000 guilders). The observations were made with this instrument over two years and printed in the volumes for 1812 and 1813. They offer a wealth of experience for stellar declinations, the theory of the Sun's motion, and the theory of astronomical refraction. We hope that it will soon be put to the full use it deserves. --- Observations for determining the solstices and the obliquity of the ecliptic in 1810 and 1811, by \textsc{Angelo Cesaris}. While \textsc{Oriani} observed the winter solstice of 1810 and the summer solstice of 1811 with the three-foot \textsc{Reichenbach} circle, \textsc{Cesaris} used the eight-foot mural quadrant for the same purpose. As reported here, their results agree within a few tenths of a second. We would only have wished for an explanation of how the quadrant's collimation error was determined, which \textsc{Cesaris} assumes to be $= -1^{\prime\prime}5$ at both solstices. Nor do these observations indicate any difference in obliquity between the winter and summer solstices, as some astronomers claim to have found. Under the assumption of the same obliquity, \textsc{Cesaris} derives a pole elevation of $45^{\circ} 28^{\prime} 0^{\prime\prime}20$, which agrees very closely with the value found by another method. --- On the degree of convergence of the different series that represent the inequalities in the Moon's longitude, by \textsc{Franz Carlini}. An exceptionally valuable paper! Three expressions for the lunar inequalities are brought together here. The first follows \textsc{Tobias Mayer}'s form, in which \textsc{Bürg}'s tables were calculated. The second, derived from the first by \textsc{Laplace}, is in the form in which \textsc{Laplace}'s theory gave these inequalities, that is, as functions of the Moon's true longitude. The third, calculated by \textsc{Carlini} from the first, is in the form to which \textsc{Lambert} and \textsc{Schulze} had already reduced the equations of \textsc{Mayer} and \textsc{Mason}, that is, as functions of the mean motions alone. We would prefer this last form to all the others, even though the expression converges somewhat more slowly than the first two. It would be desirable for \emph{all} its coefficients to be derived directly from a few thousand observations. Of course, only astronomers who had the preliminary work of \textsc{Bürg} or \textsc{Burckhardt} at their disposal could do this to advantage. \textsc{Carlini} himself tested the expression on 100 positions of the Moon derived from stellar occultations and found good agreement throughout. A noteworthy result is \textsc{Carlini}'s confirmation here of a new equation that \textsc{Burckhardt} had proposed earlier but has left out of his new tables. It first makes its appearance as a long-period inequality in the eccen\SourceLeaf{563}tricity. --- On the effect of changes in temperature on the motion of the pendulum, by \textsc{Carl Brioschi}. The author used a more elaborate method than the investigation required. In essence the result is simply that, in a certain interval of time, a pendulum whose length varies with the temperature makes exactly as many oscillations as it would have made at a constant length corresponding to the mean thermometer reading. --- Finally, some stellar occultations observed in Milan and Rome by \textsc{Carlini} and \textsc{Oriani} in 1808 and 1810.

The supplements to the volume for 1813 begin with the continuation mentioned above of the zenith distances observed with the three-foot \textsc{Reichenbach} circle. --- On the periodic swaying of buildings, by \textsc{Angelo Cesaris}. It has long been known how little one can rely on the position of astronomical instruments that need a fixed mounting to remain unchanged when they are connected to the outer walls of a building, especially at a considerable height above the ground. Temperature and humidity act directly on those walls. It is therefore important, when building a new observatory, to give such instruments a perfectly stable foundation at ground level, entirely independent of the outer walls. The Brera observatory in Milan, otherwise equipped with such excellent instruments, lacks this advantage. The building's movements are very clear and pronounced in the mural quadrant and the transit instrument. If the vertical wire of the transit instrument touches the meridian mark set up at a distance of 3000 toises in the morning before sunrise, the wire subsequently moves farther and farther east of the mark until after noon, when the separation reaches 5 to 6 seconds on clear winter days and 30 seconds on clear sunny days. Other things being equal, the change is smallest or wholly imperceptible when the sky is overcast and the temperature stays nearly constant, and greatest in sunshine with a large change in temperature. --- On the formulas for the parallax and latitude of the Moon, by \textsc{Franz Carlini}, a continuation of the paper in the preceding volume. The parallax formula is transformed, in much the same way as the formula for the inequalities in longitude, into another that depends only on mean motions. \textsc{Carlini} has developed a similar expression for the logarithm of the parallax. He did not likewise transform the expression for latitude, since it would have become far too unwieldy and slow to converge. \textsc{Carlini} confines himself to giving a very simple way of conveniently arranging tables for \textsc{Laplace}'s form (as functions of the true longitude). For several reasons we would still have liked Carlini, for this element too and \emph{with only the first two terms excluded}
\[
18540^{\prime\prime}25\sin\delta + 12^{\prime\prime}56\sin 3\delta\text{,}
\]
to have made that transformation. That would have removed the difficulty, and the analogy between the formulas for the inequalities of the Moon and those for the inequalities of the planets would thereby have been complete. The transformation can still easily be carried out. --- Opposition of Saturn in 1811, observed by \textsc{Carl Brioschi}. --- Extract from the meteorological observations at the Milan observatory in 1809, by \textsc{Angelo Cesaris}.

\clearpage
%
\pdfbookmark[1]{Gauss on Lindenau’s Mercury tables}{en-lindenaumercury1813}
\clearpage
\fancyhead[L]{\small MERCURY TABLES.}
\SourceLeaf{564}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 107. Pages 1065..1069. 5 July 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Mr. \textsc{von Lindenau}, a corresponding member of the Royal Society of Sciences, has already made a valuable contribution to planetary theory with his tables of Venus and Mars. In a letter to Professor \textsc{Gauss} dated 20 June of this year, he gave a preliminary account of a similar and no less important third work, on \emph{Mercury}, which he recently completed. The worthy efforts of \textsc{Lalande}, \textsc{Oriani}, and \textsc{Triesnecker} had already brought the theory of Mercury's orbit to a high degree of perfection. Even so, practical and theoretical aids were available, some not yet used and some newly available. It was therefore not unlikely that a fresh investigation, carefully taking account of everything useful that astronomy now offers for this purpose, would yield further changes and improvements to the existing determinations. This prospect, together with the hope that a precise comparison of the perturbations of Mercury's elliptical orbit given by theory with those inferred from observations would yield a new and reliable determination of the mass of Venus, was what chiefly prompted Mr. \textsc{von Lindenau} to take up the subject afresh. We give only a few of the final results here. The details of these investigations will be presented to astronomers in a work due to appear in print in a few weeks under the title \emph{Investigatio nova orbitae a Mercurio circa Solem descriptae: accedunt tabulae Planetae ex elementis recens correctis et ex theoria gravitatis ill. de la Place constructae, auctore} \textsc{Bernhardo de Lindenau}.

In keeping with the purpose indicated above, the investigation falls into four sections. The first two discuss the transits of Mercury observed since 1631 and use them to determine the orbit. The latter sections do the same with more recent geocentric observations. Two procedures were applied to the transits of Mercury. First, the node, the motion of the node, and the inclination could be determined from them. Second, a distinctive feature of Mercury's orbit is that all transits at the same node take place at nearly the same points of the orbit. This made it possible to reduce the heliocentric longitudes in the ecliptic given by the transits to mean longitudes in the orbit without any elements other than the mean annual motion and the annual change of the aphelion being able to affect the difference between two such longitudes and make it substantially inaccurate. Applying this procedure does, however, require prior approximate knowledge of Mercury's orbit, which was indeed available in this case. Only twelve transits could be used for the first determination, which chiefly required accurate knowledge of the geocentric latitude. From the seventeen transits discussed and calculated by the author in all, fifteen combinations were formed that seemed to him best suited to the numerical development and application of the second procedure. The annual changes in the node and aphelion obtained in this way were compared with those given by theory, whose values depend chiefly on the mass of Venus. This supplied the first two equations for determining that mass.

The heliocentric longitudes of Mercury derived from the seventeen transits just mentioned, together with a hundred geocentric longitudes observed by \textsc{Maskelyne} and \textsc{Piazzi}, were used to determine the strictly elliptical elements of Mercury's orbit. Since approximate values for the inclination and the node had already been obtained, these elements, which had only a small \SourceLeaf{565}effect on the reduction, could safely be left out at first. The differences between the observed and computed longitudes were expressed as a function of the corrections to the epoch, the mean motion, the eccentricity, the aphelion, and the mass of Venus. This gave 117 equations of condition, from which the corrections to the elements taken as the starting point were derived by the method of least squares. This also yielded the third equation for the value of the mass of Venus. Forming the equations of condition from the geocentric longitudes required care and precision. At the greatest elongations, where Mercury has chiefly and almost exclusively been observed, reduction to the geocentric position greatly diminishes the heliocentric error. Small errors in the observed geocentric longitudes therefore greatly alter the corrections to the elements that are being sought. The author believes that the number of observations eliminated this effect of observational errors and that correcting the solar tables each time from contemporaneous observations avoided the effect of the Sun's positions on the computed longitudes.

With these improved elements the observed geocentric latitudes were reduced to heliocentric latitudes. Comparing them with the computed latitudes gave a hundred equations of condition, which yielded the inclination and the node. The hope of determining the inclination for an earlier epoch and thus obtaining a fourth equation for the mass of Venus from the observed secular change in the inclination was frustrated by the lack of suitable observations.

The final results of these investigations were as follows.
If the mass of Venus as adopted by \textsc{Laplace} (Mécan. Céleste T.\,3. p.\,61) is set $= 1$, the improved mass, as it follows from the three equations mentioned, is $= 1{,}0974 = \frac{1}{849132}$ of the Sun's mass. All periodic and secular perturbations were calculated with this mass.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l c r@{\;}r@{\;}r@{}}
Epoch 1750, Seeberg meridian & $.\;.\;.\;.\;.\;.$ & $253^{\circ}$ & $5^{\prime}$ & $17^{\prime\prime}1$\\
Mean annual motion & $.\;.\;.\;.\;.\;.\;.\;.$ & $53$ & $43$ & $3.613$\\
Aphelion 1750 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $253$ & $33$ & $24.3$\\
Eccentricity 1800 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$0.2056163$}\\
Semimajor axis & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$0.3870988$}\\
Node 1750 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $75^{\circ}$ & $22^{\prime}$ & $0^{\prime\prime}96$\\
Inclination of the orbit 1800 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $7$ & $0$ & $5.9$\\
Secular change in the aphelion & $.\;.\;.\;.\;.\;.\;.$ & $+1$ & $33$ & $22.9$\\
\quad —\quad —\quad in the node & $.\;.\;.\;.\;.\;.\;.\;.$ & $+1$ & $10$ & $15.1$\\
\quad —\quad —\quad in the eccentricity & $.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$+0^{\prime\prime}791$}\\
\quad —\quad —\quad in the inclination & $.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$+18.380$}\\
\end{tabular}\end{center}

{\rightskip=0pt plus 3em These elements represent all one hundred observed geocentric positions included in the equations of condition extremely satisfactorily. The same is true of fifty more recent observations of Mercury made by \textsc{Bouvard} in Paris and by the author himself at the Seeberg observatory, which were not used to establish the elements. There is thus every reason to hope that these determinations will continue to represent Mercury's motions in agreement with the sky in the coming decades.\par}
\clearpage
%
\pdfbookmark[1]{Gauss on Bessel’s work on precession}{en-besselprecession1814}
\clearpage
\fancyhead[L]{\small PRECESSION.}
\SourceLeaf{566}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 19. Pages 188..189. 31 January 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

The Royal Academy of Sciences in Berlin had offered a prize for the most accurate determination of the magnitude of precession. It awarded the prize to Mr. \textsc{Bessel} for his work on the question. Indeed, no one could have undertaken this determination with greater success than Mr. \textsc{Bessel}, who has been working for six years on a broad analysis of \textsc{Bradley}'s observations. For this purpose he drew on 4585 determinations for stars, and we believe we are doing astronomers an important service by giving here his final result for a quantity they need every day.

\begin{center}\fontsize{8}{11}\selectfont\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l@{\hspace{4pt}}l@{}}
Lunisolar precession $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $= 50^{\prime\prime}35330 - 0^{\prime\prime}0002435890\,(t-1800)$ \\
Observed general precession $.\;.\;.\;.\;.\;.$ & $50.18924 + \mathrm{c}.0002442966\,(t-1800)$ \\
Constant for precession in right ascension & $46.01058 + 0.0003590677\,(t-1800)$ \\
Constant for precession in declination $.\;.$ & $20.04966 - 0.0002135621\,(t-1800)$ \\
\end{tabular}\end{center}

Mr. \textsc{Bessel} found no clear trace of the phenomenon noted by \textsc{Triesnecker}, in which the motions at some points in the sky were said to indicate unequal precession.
\clearpage
%
\pdfbookmark[1]{Gauss on the Philosophical Transactions for 1813}{en-philosophical1813}
\clearpage
\fancyhead[L]{\small PHILOSOPHICAL TRANSACTIONS.}
\GaussNewcommand{\ObservedWollastonDenominator}{\hbox{\vrule width0pt height4.600000bp depth0pt\pdfliteral{q 0 g 2.453333 4.600000 m 2.146667 4.293333 l 2.453333 3.986667 l 2.453333 3.373333 l 1.840000 2.760000 l 1.226667 2.760000 l 1.226667 2.453333 l 0.613333 1.840000 l 0.306667 1.840000 l 0.000000 1.533333 l 0.000000 0.613333 l 0.613333 0.000000 l 3.373333 0.000000 l 3.986667 0.613333 l 3.986667 0.920000 l 4.293333 1.226667 l 4.293333 1.533333 l 3.986667 1.840000 l 3.986667 2.146667 l 3.680000 2.146667 l 3.373333 2.453333 l 3.373333 3.066667 l 3.680000 3.373333 l 3.680000 3.986667 l 3.066667 4.600000 l h 1.226667 2.146667 m 1.533333 2.453333 l 1.840000 2.453333 l 2.453333 1.840000 l 2.453333 1.226667 l 1.840000 0.613333 l 1.226667 1.226667 l h f* Q}\kern4.293333bp}}

\hypertarget{native-566-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 27. Pages 269..272. 14 February 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Philosophical Transactions of the Royal Society of London} for the Jear 1813. IV and 304 pages. Meteorological Journal and 8 pages of index, in quarto.

\emph{Observations of the summer solstices of} 1812 \emph{and} 1813, \emph{and of the winter solstice of} 1812, \emph{at the Royal Observatory at Greenwich}, by J. \textsc{Pond} (three papers). The instrument used for these observations is a six-foot mural circle made by \textsc{Troughton}, of which Mr. \textsc{Pond} promises to give a detailed description later. The few details given here show that its distinctive feature is that it measures arcs of the celestial meridian without reference to the zenith. It therefore has neither a plumb line nor a level. The determination of the position of the zenith in the meridian is left solely to the zenith sector. The accuracy claimed here for measurements with this instrument, which is said to cost 1600 guineas according to a private report received via Paris, seems to promise a new era for this part of practical astronomy. The table gives the results of these determinations for the mean obliquity of the ecliptic.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l c r@{\;}r@{\;}r@{}}
Summer solstice of 1812 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23^{\circ}$ & $27^{\prime}$ & $50^{\prime\prime}5$\\
Winter solstice of 1812 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23$ & $27$ & $47.35$\\
Summer solstice of 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23$ & $27$ & $49.5$\\
\end{tabular}\end{center}

{\rightskip=0pt plus 3em In calculating the observations, Mr. \textsc{Pond} used \textsc{Bradley}'s refraction tables.\par}

\emph{Catalogue of the north polar distances of} 44 \emph{of the principal fixed stars}, for the beginning of 1813, and in a later paper \emph{a similar catalogue for} 84 \emph{fixed stars}, by J. \textsc{Pond}. The first of these \SourceLeaf{567}catalogues had already become known in Germany too. The second is to be regarded as an enlarged and improved edition. The number of observations on which these determinations are based reaches 100 for some stars and even 200 for Polaris. For some of the principal stars Mr. \textsc{Pond} also gives the results of the individual series of observations (ten observations in each). Their agreement attests to the excellence of the instrument and surpasses anything of the kind known so far. For many stars Mr. \textsc{Pond} considered his determination reliable to $\frac{1}{4}$ of a second, so far as it depends solely on the instrument. Mr. \textsc{Pond} has also compiled a selection of 30 of the principal stars north of the equator in a separate list that he calls the standard catalogue (Standard catalogue). He intends to keep improving it as a counterpart to \textsc{Maskelyne}'s catalogue for right ascensions.

Two papers by \textsc{William Hyde Wollaston} also relate to practical astronomy. The first gives a method of drawing extremely fine metal wires. It consists in placing a gold or platinum wire inside an initially thick silver wire (either by boring out the silver wire or by casting molten silver around the platinum wire in a mould), drawing out this double wire in the usual way, and finally dissolving away the silver with warm nitric acid. These experiments succeeded best with platinum. In this way he obtained threads $\frac{1}{1000}$ and $\frac{1}{8000}$ of an inch thick that were very well suited to being stretched at the focus of astronomical telescopes. These threads are already far thinner than the finest spider threads. (The reviewer found by measurement that the thickness of a spider thread stretched at the focus of a 16-inch telescope covered an arc of $7^{\prime\prime}8$. The thickness of that thread would accordingly be $\frac{1}{1630}$ of an inch.) Mr. \textsc{Wollaston}, however, went much further and produced threads of almost incredible fineness (though only in short pieces). They were still quite strong in proportion to their size. A platinum thread $\frac{1}{18000}$ of an inch thick could still bear $1\frac{1}{3}$ grains. To measure the thickness of such exceedingly delicate objects with a certain degree of accuracy, he used a special device that he describes in the other paper under the name Single-lens micrometer. Its essential part is a lens of very short focal length ($\frac{1}{12}$ of an inch), with the object placed at its focus. The aperture of this lens is so small that a small hole can be made beside the lens in the brass plate in which it is mounted, at a distance of $\frac{1}{23}$ of an inch from the centre. The pupil receives light simultaneously from the object through the lens and from a movable scale through the hole. The scale is moved away until the object exactly covers one or a few of its divisions. The distance of the scale and the number of divisions then determine the size of the object.

\Needspace{26\baselineskip}
Also relevant here is \emph{On the light of the Cassegrain telescope compared with that of the Gregorian}, by H. \textsc{Kater}. Two pairs of such telescopes, made by a single instrument maker (Mr. \textsc{Crickmore} in Ipswich), were compared. The comparison took into account the difference in the areas of the large mirrors and the loss caused by the smaller mirrors and the arms that supported them. In one pair the ratio of the amounts of light was 7 to 3, in the other 3 to 2, both times in favour of the \textsc{Cassegrain} telescope. In the first pair the mirror of the \textsc{Cassegrain} had the advantage of a somewhat better polish, and in the other pair the mirror of the \textsc{Gregory} had that advantage. The author therefore believes that under exactly equal conditions the \textsc{Cassegrain} telescope has about twice as much light as the \textsc{Gregory}. If we may assume that the opening at which the eye was placed directly was of the proper size in all four telescopes to let all the light from the large mirrors pass through — the author does not touch on this point, but the reviewer \SourceLeaf{568}has handled several \textsc{Gregory} telescopes in which this opening was too small — then these findings are of the greatest interest to both the astronomer and the physicist. One might be inclined to accept the author's explanation. He seeks the reason for the curious phenomenon in the fact that two real images are formed in the \textsc{Gregory} telescope, whereas only one is formed in the \textsc{Cassegrain}, and infers from this that the crossing of the rays at a point, or the formation of a real image, causes a certain loss of light. He thinks this may be connected with the experience that \textsc{Galilei}’s telescopes are more effective than astronomical telescopes under the same conditions.
\clearpage
%
\pdfbookmark[1]{Gauss on Bode’s astronomical yearbook for 1816}{en-bode1816}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMICAL YEARBOOK.}
\hypertarget{native-568-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 40. Pages 393..400. 10 March 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year} 1816, \emph{together with a collection of the latest papers, observations and notices relating to the astronomical sciences. Calculated and edited by} J.\,E. \textsc{Bode}, Royal Astronomer and member of the Academy. 1813. 268 pages in octavo.

The year 1816 is marked by a great solar eclipse (19 November), which will have a period of totality in part of Europe, for example in Danzig and Warsaw. The calendar is arranged in exactly the same way this year as in the preceding one. The latest determinations now serve as the basis for the Sun's diameter and the obliquity of the ecliptic. For the eclipses of Jupiter's satellites, which are still calculated from \textsc{Wargentin}'s tables, a general account of how the differences between those tables and \textsc{Delambre}'s vary has been added. We were all the more pleasantly surprised by the number and richness of the \emph{supplements} that accompany this volume too, since in the circumstances of the time we had scarcely hoped to see the Yearbook appear at the usual time at all. It opens with a chronological list of the most celebrated (deceased) astronomers since the thirteenth century, with their achievements, writings and discoveries. One would be hard pressed to find a name of any note in the history of astronomy missing from it. — Astronomical observations made at the Royal Observatory in Copenhagen in 1811 and 1812 by Mr. \textsc{Bugge}, Councillor of State and Knight. Oppositions of Uranus in 1811 and 1812, of Saturn in 1811 and 1812, of Ceres in 1811, of Vesta in 1812 and of Mars in 1811, observations of the great comet of 1811, stellar occultations and eclipses of Jupiter's satellites. — Eclipses of Jupiter's satellites and stellar occultations observed at Greenwich Observatory in 1809 and 1810 (taken from the printed collection of \textsc{Maskelyne}'s observations). — Observations of the variable star $\eta$ in Antinous and tables for calculating its maximum brightness, by Prof. \textsc{Wurm}, a continuation of the paper in the Yearbook for 1814. We wish this distinguished astronomer would soon give us a similar work on the variable star in Cetus. — Astronomical observations made at the Royal Observatory in Berlin in 1812. — Observations of Jupiter's satellites. — Eclipses, stellar occultations, oppositions of Ceres, Pallas, Juno, Vesta and the comet of 1812, observed at Vienna Observatory by Mr. \textsc{Triesnecker}. Meridian observations of Ceres and Vesta, of Mars, Saturn and Jupiter, made in 1811 by Mr. \textsc{Groombridge}. — On determining the graduation errors of a reflecting sextant, by Dr. \textsc{Benzenberg}. There is good reason for saying that the absolute magnitudes of angles measured with these instruments cannot be relied on without qualification, even if in \SourceLeaf{569}individual cases it may remain undecided how much of this uncertainty is due to actual graduation errors, to a slight eccentricity, or to a slight departure from parallelism of the two faces of the large mirror. The method Mr. B. proposes for tabulating the errors of the instrument can, however, be used only in very level country unless one also has an instrument for measuring small altitudes. It may also be worth urging special care to ensure that all the angles are measured from exactly the same point or at least reduced to that point. — Various astronomical observations communicated by Mr. \textsc{Lee} from London. Observations of the great comet of 1811 in the East Indian Ocean aboard a ship from 17 May to 15 June, and various astronomical observations from Port Jackson in New Holland and from Calcutta. — Astronomical observations made in 1812 at Prague Observatory by Messrs. \textsc{David} and \textsc{Bittner}. — Observed zenith distances of the Sun and stellar occultations at St. Gallen in Switzerland, by Mr. \textsc{von Scherer}. Mr. \textsc{Triesnecker} also derives the geographical position of the place from these observations. — Visible changes in the brightness of Algol in 1814, 1815 and 1816, predicted by Mr. \textsc{Wurm}. — Observations of the great comet of 1811 from 6 September to 19 October, oppositions of Saturn in 1811 and stellar occultations by Mr. \textsc{Derflinger} at Kremsmünster. — New table of refraction derived from \textsc{Bradley}'s observations of circumpolar stars, by Prof. \textsc{Bessel}. The table is taken from a paper by the author in the fourth issue of the Königsberg Archive. Instructions for its use are missing, and are all the more needed because the worked example does not quite follow the author's approach. — Observations of the great comet in 1811, with remarks on the structure of its various parts, by Dr. \textsc{Herschel}. Later come observations of the second comet of 1811, with remarks on its structure, by the same author. These are extracts from two papers in the latest volumes of the \emph{Philosophical Transactions}. We can all the more readily dispense with a detailed account of them here because the original papers have already been reviewed in these pages by another reviewer. We therefore remark only that, valuable as \textsc{Herschel}'s observations of these comets are, it still seems to us much too early to try to establish conclusions about the natural history of these remarkable celestial bodies. There are still far too few observations, and even these are far less reliable than astronomical observations of other kinds. We are convinced that only future centuries, which will see the comets now observed return, will be able to decide what can now be only a vague hypothesis. Among other things, Mr. \textsc{Herschel} conjectures that the comet of 1807, before reaching perihelion on this occasion, had once approached another fixed star and so had, as it were, matured earlier than the comet of 1811. He believes that the possibility of comets orbiting suns other than our own is made very probable by the fact that, of the large number observed so far, we know with certainty of the return of only one. In this, however, he evidently overlooks the fact that, according to all results to date, the orbital periods of comets generally have to be reckoned in millennia rather than in centuries, that comets have been properly observed for only a couple of centuries, and that their orbits have been calculated for little more than one century. As for the comet of 1807 in particular, we know that its greatest distance from the Sun, like the greatest distance of every other comet whose orbit could be calculated as an ellipse, is next to nothing compared with the distance of the nearest fixed stars. — Stellar occultations, eclipses of Jupiter's satellites, a lunar eclipse, Vesta, Uranus and Mars, observed at the observatory in Wilna in 1811, 1812 and 1813 by Mr. \textsc{Joh. Sniadecky}. — Observations of the great comet of 1811 at the observatory in Palermo and calcu\SourceLeaf{570}lation of the elements of its orbit by Mr. \textsc{Piazzi}, from his printed paper. — From a letter by Prof. \textsc{David} in Prague. It concerns the differing results that Messrs. \textsc{Vent}, \textsc{Bode} and \textsc{David} found at different times for the altitude of the pole at the Bohemian Riesenkuppe, on which we are of course in no position to pass judgment here. — Supplement by Mr. \textsc{von Wisniewsky} to the list in the Yearbook for 1813 of stellar occultations visible in 1813. — List of the longitudes and latitudes of nine of the principal fixed stars according to the latest observations, taken from the \emph{Nautical Almanac} for 1815. — Geographical position of various places in Central America, determined by Mr. \textsc{von Humboldt} (from his \emph{Recueil d'observations astronomiques etc.}). — Method of projection for a general map of the sky. It makes distances from the north pole in the projection proportional to the tangents of $\frac{2}{5}$ of the distances on the sphere, whereas in stereographic projection, as is well known, they are proportional to the tangents of half the distances on the sphere. The author used this new method to draw the sky map for the latest edition of his esteemed guide to the starry sky, earlier editions of which included a similar map made by stereographic projection. He chose this modification so that the degree intervals toward the south pole would not grow so disproportionately large compared with those in the north. Of course, this gives up several advantages of stereographic projection. The image is no longer similar to the original \emph{in its smallest parts}. All circles lying obliquely to the equator are represented by curves of higher order rather than by circles, and the curves can be constructed only with difficulty, point by point. The angles at which they intersect are no longer equal to the angles on the sphere. — Geocentric path of Pallas from 1 August 1814 to 1 February 1815, and of Vesta from 18 October 1813 to 9 July 1814. — Observations of planets at Greenwich Observatory in 1809 and 1810 by Dr. \textsc{Maskelyne}. — Observations of the two comets that appeared in 1813. Only four observations of the first comet from Paris are listed here. For the other, discovered by Prof. \textsc{Harding} at our observatory and at the same time by Mr. \textsc{Pons} in Marseille, only some general information is given. — Elliptical elements of the planetary orbits, those for the older planets from the third edition of \textsc{Laplace}'s \emph{exposition du système du monde} (a fourth edition appeared in 1812), and those for the newer planets from the latest determinations by \textsc{Gauss} known to the editor at the time. This article could already do with an almost complete revision, since the theories of most of the planets have been reworked in the meantime. — Further observations of the great comet of 1811, with astronomical remarks by Prof. \textsc{Bessel}, a new reduction of \textsc{von Zach}'s important observations of this comet on the first branch of its orbit. — Observations of the comet of 1812, with the elements of its orbit, by \textsc{Bouvard}. — Method for determining the deviation of a transit instrument from the meridian from observations of the upper and lower culminations of two northern stars nearly opposite in right ascension, with a list of such stars. We consider this the most suitable method of all, especially when one of the stars is Polaris itself, and remark only that in this case the other star may just as well have nearly the \emph{same} right ascension without any disadvantage. — Observations of planets at Paris Observatory in 1809 by Mr. \textsc{Bouvard} (from the \emph{Connoissance des tems} for 1812). — Of the various short astronomical notices added at the end, we single out here only those concerning the excellent astronomical instruments made in \textsc{Reichenbach}'s workshop in Munich, including a 24-foot achromatic telescope with an 8-inch aperture. — Two supplements to this volume are also worth noting. The first contains the original observations of the great comet of 1811 made by \textsc{Wisniewsky} in August 1812, the other \textsc{Pond}'s catalogue of fixed stars (though not \SourceLeaf{571}the very latest one). — We cannot help thanking the distinguished editor for the tireless zeal with which he has brought together so much material of importance to the astronomer. Even the material taken from other publications, most of which are now in any case inaccessible to the vast majority of readers, cannot but be welcome.
\clearpage
%
\pdfbookmark[1]{Gauss on the Milan ephemerides for 1814}{en-carlini1814}
\clearpage
\fancyhead[L]{\small CARLINI. EFFEMERIDI ASTRONOMICHE.}
\hypertarget{native-571-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 48. Pages 475..478. 24 March 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\rightskip=0pt plus 3em \emph{Effemeridi astronomiche di Milano per l'anno} 1814, \emph{calcolate da} \textsc{Francesco Carlini}. \emph{Dalla stamperia reale. Con appendice} 120 and 140 pages in small quarto.\par}

Since we have already described the practical arrangement of these excellent astronomical ephemerides and the \emph{regular} articles included with them in our reviews of the preceding volumes (see no. 95 from last year [p. 556 of this volume]), we now confine our review to the appendix, which is especially rich in material in this volume too. First we find \textsc{Barnabas Oriani}'s observations of the first comet of 1811. They extend from 29 August 1811 to 21 January 1812. Both the original comparisons made with the equatorial sector and the positions derived from them are given, along with parabolic elements that fit these observations very well and the earlier observations of \textsc{von Zach} less closely. What \textsc{Oriani} says about the outward appearance of this remarkable comet agrees with the observations of other astronomers. He also compares it with the comet of 1744, which in this respect was much like the one of 1811. But this discerning astronomer rightly remarks that the number of larger comets observed with telescopes is still far too small, so it would be too risky to try to base theories on some similarities noticed in the appearance of three or four comets, in the hope of plausibly explaining the origin of the various strange phenomena of their atmospheres and tails. On 24 December \textsc{Oriani} thought he saw for the first time a bright nucleus \emph{in the middle} of the nebulosity in the comet's head. When it could not be made out again in the following days, he had doubts again and thought it likely that the supposed nucleus had been a fixed star of the 9th or 10th magnitude. It seems to us well worth taking another look, for that reason, at the place where the comet stood on 24 December (right ascension $306^{\circ}\,16^{\prime}\,21^{\prime\prime}$, declination $1^{\circ}\,54^{\prime}\,6^{\prime\prime}$ north) (that part of the sky is not visible at this time of year). Next come equally detailed observations of the second comet of 1811 by the same astronomer, along with parabolic elements that do not, however, give very good agreement. As is well known, Mr. \textsc{Nicolai} calculated this comet's orbit as an ellipse, which also fits \textsc{Oriani}'s observations quite well even though they were not used in the calculation. --- Observations of the comet of 1812 by \emph{the same author} (from 1 to 25 September), with parabolic elements. --- Next, a series of papers gives several observed planetary positions by \textsc{Oriani} and \textsc{Santini}, which we can touch on only briefly here. From \textsc{Oriani} come the oppositions of Uranus in 1811, Mars in 1811, Vesta in 1811 and Vesta in 1812, the first three with \textsc{Ramsden}'s mural quadrant and the fourth with the equatorial sector. From \textsc{Santini} in Padua come the oppositions of Juno in 1810 and Uranus in 1810, both with \textsc{Ramsden}'s mural quadrant. --- \SourceLeaf{572}Stellar occultations in 1812 and 1813 and the solar eclipse of 31 January 1813, observed by \textsc{Oriani}, with a detailed calculation of the occultation of $\alpha$ in Taurus on 22 October 1812 to determine the errors of \textsc{Burckhardt}'s new lunar tables. Some readers will be glad to see the necessary rules neatly brought together and explained in practice. For some readers, though, it might have been worth pointing out that in this particular case the result for the error in latitude in the tables could not be very precise. --- A letter from Mr. \textsc{Joseph Piazzi} to \textsc{Oriani}, dated 4 July 1812, contains a few more corrections to his large star catalogue and the smaller one in the Libro Sesto della specola astronomica. It also brings the welcome news that this celebrated observer has already brought a completely new revision of the large catalogue close to completion, which astronomers can hardly wait to see. --- Reflections on astronomical clocks by \textsc{Angelo Cesaris} contain, alongside what is already known, some remarks of no little interest on various modifications of the escapement and other parts tried by Italian craftsmen. One could only wish the remarks were a little more detailed. --- Some further observed and calculated oppositions of the new planets by \textsc{Francesco Carlini}, namely observations of Ceres in 1811 and 1812 and of Pallas in 1811, and calculations of the oppositions of Ceres in 1809, 1811 and 1812, Vesta in 1810, Juno in 1810 and Pallas in 1811. All these results, as well as those mentioned above, are of very great value for planetary theory, since they come from very experienced observers and are based on observations made with excellent instruments. --- The volume closes with the three years of meteorological observations made by \textsc{Cesaris} at the Milan Observatory (1810---1812). We allow ourselves only one remark here. The summer of 1811, so unusually hot in the northern parts of Europe, was far less so in Milan. During the latter half of July the highest thermometer reading was only $25^{\circ}\,4$, and there were no sudden changes at all. By contrast, in Göttingen, for example, the thermometer in the shade rose to $27^{\circ}$ on 19 July and even to $29^{\circ}$ on the 20th, then suddenly fell very low. A discouraging observation for enthusiasts of general theories of the weather!
\clearpage
%
\pdfbookmark[1]{Gauss on Mollweide’s reading of Virgil}{en-mollweide1814-vi}
\clearpage
\fancyhead[L]{\small MOLLWEIDE. COMMENTATIONES.}
\hypertarget{native-572-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 71. Pages 705..710. 2 May 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius Virgilii, alterius Platonis itemque examinationem duorum mensurarum praeceptorum Columellae. Adjecta est epistola ad v. cl.} J. G. \textsc{Schneider} \emph{de excerptis geometricis Epaphroditi et Vitruvii Rufi scripta ab auctore harum commentationum} \textsc{Carolo Brandano Mollweide}, astron. in acad. Lipsiensi professore. 1813. Leipzig. Published by Cnobloch. 122 pages in octavo, with one copperplate.

The rarer it is to find thorough mathematical knowledge and a deep familiarity with the writers and languages of antiquity in one person, the more welcome must be the light that the learned author of these essays sheds, with the help of mathematics, on several obscure passages in ancient writers. The first essay concerns the well-known passage in Virgil’s poem on agriculture about the times of the two honey harvests.

\SourceLeaf{573}\begin{quote}\small Bis gravidos cogunt fetus: duo tempora messis \\ Taygete simul os terris ostendit honestum \\ Pleias, et oceani spretos pede repulit amnes, \\ Aut eadem sidus fugiens ubi piscis aquosi \\ Tristior hibernas coelo descendit in undas.

\hfill Georg. IV. 231---235. \end{quote}

Most commentators agree that the season indicated in the last two lines is autumn, when the Pleiades set in the morning, and that descendit in undas must therefore refer to the \emph{cosmical} setting. But many different explanations of the words sidus fugiens piscis aquosi have been tried without any gaining general approval, and some commentators have admitted outright that the words as they stand are inexplicable. Mr.\ \textsc{Mollweide} set out his view of this passage some time ago in the Monatl.\ Corresp. (May 1802). Later, on his appointment as professor of astronomy in Leipzig, he published a revised version of that essay in a short work issued separately. It now appears in this collection with further additions. By piscis aquosus most commentators mean the fishes of the zodiac, whereas he means the Southern Fish. In his later revisions, however, he dropped one of the main arguments he had used to support this view in the first essay (namely, that the epithet aquosus, which seemed somewhat superfluous for the fishes of the zodiac, referred to the position of the first-magnitude star in the Southern Fish at the stream of water from Aquarius). Presumably he did so because there are other passages where piscis with the same epithet clearly means the fish of the zodiac. He now takes the epithet only as an allusion to the wet season. He explains the \emph{flight} of the Pleiades from the Southern Fish by the fairly close coincidence of the cosmical setting of the Pleiades and the acronychal rising of the Southern Fish. To prove that an image of flight can be used in this sense, he refers to another passage in the same poem.

\begin{quote}\small Vere fabis satio; tum te quoque, Medica, putres \\ Accipiunt sulci, et milio venit annua cura, \\ Candidus auratis aperit quum cornibus annum \\ Taurus, et adverso \emph{cedens} canis occidit astro.

\hfill Georg. I. 215---218. \end{quote}

\noindent Here cedens has the same meaning as fugiens in the passage above and, according to Mr.\ \textsc{Mollweide}, points to the close coincidence of the Dog’s evening setting and the Bull’s morning rising. For all the erudition with which Mr.\ \textsc{Mollweide} supports his explanation, the reviewer cannot deny that it still feels somewhat forced to him. He is quite willing to accept this explanation of the second passage. When the evening setting of one star coincides with the morning rising of another, and this is called the flight of the first from the second, he sees in it a beautiful and true poetic image \emph{despite the different} times of day. Yet it seems awkward to him to apply the same image to the reverse case (the one at issue here), where the fleeing star sets in the morning and the one driving it away rises in the evening. In spring the constellation of the Great Dog, which until then had shone in the western sky every evening, begins to disappear from view altogether at about the time when the Bull, which in turn had been quite invisible for a while, begins to reappear and increasingly adorn the eastern sky in the early morning hours. What objection can there be if a \SourceLeaf{574}poet calls this the flight of the Dog from the Bull? But what becomes of the truth and vividness of the poetic image when the poet has the Pleiades flee from Fomahand at a time of year when the events actually occur in the following order? In the evening after sunset, as soon as any stars are visible at all, both have already risen, Fohamond admittedly almost half an hour earlier than the Pleiades. But Fomahand rises only a little above the horizon and has already set again long before midnight, while the Pleiades shine high in the sky all night and go below the horizon only at the moment the sun rises. So it seems that if the passage above can be used as a parallel, it would more naturally support Bishop \textsc{Horsley}’s interpretation, which sees in the last two lines the evening setting of the Pleiades coinciding with the morning rising of the Fishes (in spring), were it not for other objections of some weight to that interpretation. [The reviews of the second and third essays and the letters are in Volume IV of these works, among the reviews of writings on subjects in geometry].
\clearpage
%
\pdfbookmark[1]{Gauss on Zach’s observations of mountain attraction}{en-zachmontagnes}
\clearpage
\fancyhead[L]{\small ZACH. L'ATTRACTION DES MONTAGNES.}
\hypertarget{native-574-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 210. Pages 2089..2100. 31 December 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{L'attraction des montagnes, et ses effets sur les fils à plomb ou sur les niveaux des
instrumens d'astronomie, constatés et determinés par des observations astronomiques et
géodésiques faites en} 1810, \emph{à l'ermitage de notre dame des anges, sur le mont de Mimet, et
au fanal de l'isle de Planier près de Marseille; suivis de la description géométrique de la
ville de Marseille et de son territoire. Par le baron} \textsc{de Zach}. 1814.
Avignon. Published by \textsc{Seguin} the elder. XX and 716 pages in large octavo.

The observations made by \textsc{Bouguer} and \textsc{Condamine} in 1738 on Chimborasso and by \textsc{Maskelyne} in 1774 on Shehallien in Scotland, on the effect of large mountain masses on the direction of gravity, had so far been the only direct experiments on this interesting subject. The former gave $7^{\prime\prime}5$ for the deflection of the plumb line from its natural direction, the latter $5^{\prime\prime}8$. Strictly speaking, however, only the observations in Scotland can be considered decidedly reliable. The observations in Peru certainly cannot, since the conditions were too unfavourable and the instruments comparatively too imperfect. Given the importance of the subject and the greatly improved state of practical astronomy, it is highly desirable that more such interesting experiments be made. The present work by one of the foremost observers must therefore be regarded as a genuine gain for science. The work under review contains every observation belonging to this undertaking down to the smallest detail, sets out the methods of observation and calculation at length, and also gives numerous carefully calculated auxiliary tables that can be used to great advantage elsewhere. In addition it offers a wealth of practical remarks and judgments of many kinds, as well as scholarly notices and subsidiary investigations, a merit that readers have come to expect in the author’s writings.

\SourceLeaf{575}In the introduction the author first leads the reader to the point of view from which the phenomenon of mountain attraction and the observations that reveal it must be considered. He then describes the relevant experiments made so far and finally gives a general account of his own operations. It may suffice here to recall that gravity is simply the combined effect that all the constituent particles of the Earth exert, under the general law of attraction, on bodies at its surface, as modified by the centrifugal force arising from the Earth’s rotation. Astronomical latitude, as the angle that the direction of gravity makes with the plane of the equator, must therefore increase regularly from the equator toward the pole, following laws derived by comparing the various measurements of meridian arcs, insofar as the Earth is regarded as a regular body. This regular progression is disturbed, however, where large departures of the Earth’s surface from its normal shape cause perceptible deflections of gravity from its natural direction. Consider two places. At one of them a nearby mountain mass affects the direction of gravity from north to south or from south to north, while at the other the influence of that mass either is no longer perceptible or acts in the opposite direction. The difference of their latitudes as found by astronomical observations will differ from the result calculated from the relative position and distance of the two places. This discrepancy gives us the magnitude of the deflection in the first case or the sum of the two deflections in the other. Clearly, then, the second case, which arose in \textsc{Maskelyne}’s observations, is the more favourable. In the first the task is twice as difficult, since the whole deflection always amounts to only a very few seconds of arc and the observations must therefore be of the utmost precision. The terrain where Mr.\ \textsc{von Zach} carried out his operations probably did not permit him to use that more favourable method. One of his observing stations was on the southern slope of Mount Mimet, the highest point (400 toises above sea level) in a range of limestone mountains running from east to west, about two Meilen north of Marseille. The other was the lighthouse on the very small island of Planier, a couple of Meilen southwest of Marseille. At the first site, at an elevation of 250 toises near the ruined monastery of Notre-Dame des Anges, the mountain had to deflect the direction of gravity northward and thus reduce the latitude. At the other site, because of the great distance, the effect of the mountain’s attraction could be regarded as imperceptible. The observed astronomical latitudes therefore had to give a smaller difference than the calculation from the positions of the two places as determined by geodetic measurements, on the assumption of a regular progression. In determining the latitudes it is customary to use the same stars at both places. In this way the difference in latitude, which alone matters here, becomes independent of the absolute accuracy of the stars’ declinations. One can even leave the absolute latitudes out of account and use, in place of their difference, the difference between the observed zenith distances of the stars after removing the small periodic inequalities and reducing the distances to the same instant.

Of the eight sections into which Mr.\ \textsc{von Zach} has divided the work, the first two contain all the astronomical observations made at Notre-Dame des Anges and on the island of Planier. The observations were of three kinds. There were observations of the zenith distances of the three stars $\alpha$ Ophiuchus, $\zeta$ Aquila and $\alpha$ Aquila, of gunpowder signals to determine the differences in longitude relative to the Marseille observatory, and of azimuths to orient the network of triangles linking the two observing sites. The times \SourceLeaf{576}were determined with three \textsc{Emery} chronometers using corresponding altitudes of the Sun. The zenith distances were observed with a twelve-inch repeating circle by \textsc{Reichenbach}, and the azimuths with an eight-inch theodolite by the same instrument maker. The general reduction table given here for zenith distances observed away from culmination is valuable to observers using repeating circles, since it has been calculated more precisely and more completely than those available elsewhere. The third section contains the terrestrial measurements. A baseline of 1182,4 toises was measured along the road from Marseille to Aix with wooden measuring rods, whose small variability the author illustrates here with noteworthy observations. The horizontal angles of the seven triangles in the network connecting the two main points to the baseline were also observed with the theodolite. Most were repeated ten times and some more often. The largest deviation in the sum of the three angles of a triangle was $4^{\prime\prime}9$. In the fourth section the author derives the differences in latitude and longitude between the two observing sites from these geodetic measurements. He takes as his basis the spheroidal shape of the Earth, the flattening $\frac{1}{310}$ and an equatorial radius of 3271604 toises, and uses the formulas given by \textsc{Delambre} in Méthodes analytiques pour la détermination d'un arc du méridien. He finds $12^{\prime}\,3^{\prime\prime}11$ for the former difference and $15^{\prime}\,46^{\prime\prime}46$ for the latter. The author also provides several auxiliary tables for these calculations. In the fifth section these calculated results are compared with those of the astronomical observations. The observations gave the following differences in latitude.

\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
598 observations of $\alpha$ Ophiuchus $.\;.\;.\;.$ & $12^{\prime}\,0^{\prime\prime}84$ \\
518 observations of $\zeta$ Aquila $.\;.\;.\;.\;.$ & $12\phantom{^{\prime}}\,1.26$ \\
654 observations of $\alpha$ Aquila $.\;.\;.\;.\;.$ & $12\phantom{^{\prime}}\,1.30$ \\
\end{tabular}\end{center}
\noindent Thus the mean of 1770 observations gave $12^{\prime}\,1^{\prime\prime}13$, so that $1^{\prime\prime}98$ is to be regarded as the final result for the effect of the attraction of Mimet at the observing site of Notre-Dame des Anges. Observations of the gunpowder signals had yielded the following differences in longitude between the Marseille observatory and the two sites.

\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Notre-Dame des Anges $.\;.\;.\;.\;.\;.\;.\;.$ & $7^{\prime}\,29^{\prime\prime}25$ \\
Lighthouse on the island of Planier $.\;.\;.\;.$ & $8\phantom{^{\prime}}\,5.70$ \\
\end{tabular}\end{center}
\noindent The former came from 63 observations on 11 different days, the latter from 53 observations on 12 days (with five observations from one day excluded solely because they gave a result, $7^{\prime}\,38^{\prime\prime}1$, that differed too much from the others). The total difference in longitude between Notre-Dame des Anges and the island of Planier is therefore $15^{\prime}\,34^{\prime\prime}95$ from these observations, or $15^{\prime}\,35^{\prime\prime}79$ when reduced to the points to which the geodetic measurements refer. It is thus $10^{\prime\prime}67$ smaller than the result of the geodetic measurements, or $13^{\prime\prime}05$ smaller if no observations at all are excluded. There is no justification for attributing this difference to the mountain’s attraction as well. It must instead be attributed, at least for the most part, to the unavoidable observational errors in the astronomical determination of the difference in longitude. That determination depended on time and could come nowhere near the accuracy of the observations of zenith distances. In any case, the entire longitude determination was a secondary operation, quite inessential to the main undertaking. It is enough that it shows us what errors even the most experienced observer is still liable to encounter with the method used. Comparisons of the different observed azimuths offer a similar lesson. When the azimuths determined on the island of Planier are transferred to Notre-Dame des Anges, the differences between \SourceLeaf{577}the azimuths thus derived and those observed directly there are 7 and 21 seconds of arc. These discrepancies can readily be explained by apportioning them fairly between the azimuth determinations and the terrestrial angle observations. We cannot refrain, however, from mentioning a small detail that matters precisely in comparisons of \emph{this} kind. We noticed that in centring the angles, the distances of the observing sites from the triangulation points, which the author gives in ten-thousandths of a toise, come out, when converted to metric measure, almost all to exact tenths of a metre, that is, whole decimetres. This hardly seems a coincidence. The author appears to have measured those distances with a metric rule and disregarded smaller divisions. Yet for several angles an error of one decimetre (about 4 inches) changes the reduction by $3^{\prime\prime}$. Admittedly, this is of very little consequence for the author’s main purpose. But if the transfer of an azimuth to another, distant place and its comparison with an azimuth observed directly there are to yield new information about the shape of the Earth, the greater the number of intermediate triangles, the more care one must take in this process of centring. The author himself warmly recommends carrying out such an operation with \textsc{Reichenbach} instruments and proposes the Lipari Islands for it. We wish for nothing more than to see the author carry out this undertaking himself, which we have all the more reason to hope for now that he has changed his place of residence.

The sixth section is the most substantial in the whole work. The author first examines how errors that might occur in each operation could affect the final result. It is easy to see that observing the zenith distances is by far the most delicate part of the whole undertaking. Given how exceptionally small the final result is, and that its reliability requires those observations to be accurate even to fractions of a second of arc, some might have all the more reason for reservations because the author himself said on an earlier occasion that every absolute latitude determined by a repeating circle remains subject to an uncertainty of several seconds. That statement was admittedly based on experience showing such discrepancies between determinations made with \emph{different} circles, whereas the results obtained with any one circle agreed admirably among themselves. In the present undertaking, by contrast, all observations were made with one and the same instrument, they agree with each other extremely well, and only small differences matter here, independently of the absolute determinations themselves. To corroborate his results further, Mr.\ \textsc{von Zach} uses the numerous astronomical observations he made partly at the Royal Observatory in Marseille and partly at his own observatories, La Capellette and St.\ Peyre. The differences between the latitudes thus determined for those three points (which are no longer appreciably affected by the attraction of the mountains) and the latitude of the island of Planier agree extremely closely with the results of the geodetic measurements by which he connected them to his network of triangles. A similar comparison with Notre-Dame des Anges, however, again gives that difference of two seconds with fairly consistent results. One might perhaps question whether this is admissible as corroboration, since the five latitudes are based on different stars (Notre-Dame des Anges and the island of Planier on $\alpha$ Aquila, and the other three on $\alpha$ and $\beta$ in the Little Bear). But if one gives due weight to the fact that the declinations used are precisely those that Mr.\ \textsc{von Zach} himself determined with this very instrument at Milan, a place not very much farther north, one readily sees that the doubt is groundless, provided one accepts the assumption that \SourceLeaf{578}any errors there may be in the absolute zenith distances determined with the circle are constant for any given zenith distance and nearly equal for zenith distances that differ little. Whatever one may think of the causes of the remarkable discrepancies that Mr.\ \textsc{von Zach} found with \emph{different} circles, the persistent agreement of the results obtained with the same circle cannot, it must be admitted, be explained without that assumption. For all these reasons one may take the difference of 2 seconds that was found to represent the attraction of Mount Mimet very closely indeed. Yet no practical astronomer will deny that the result still has an uncertainty of half a second (if not more), so that it cannot be confined within narrower limits than $1^{\prime\prime}5$ to $2^{\prime\prime}5$. One must therefore regret that so fine and so carefully executed an undertaking yielded so small a quantity, with an unavoidable uncertainty so large in proportion to it. It is all the more regrettable that the second site was chosen on the island of Planier instead of on the north side, right next to Mount Mimet. Mr.\ \textsc{von Zach} does not say what kept him from doing so. But so discerning an astronomer would surely not have forgone an advantage that might have doubled the effect, had the terrain not presented insuperable obstacles. If the effect of Mimet had turned out to be larger, we would also have very much wished for a fuller account of the physical dimensions of the mountain. Under the circumstances, however, any conclusions drawn from them about the relative densities of Minet and the whole Earth would be of too limited an accuracy. Even so, Mr.\ \textsc{von Zach}’s measurements have the important benefit of proving at least how extraordinarily small the influence of so substantial a mountain mass is, making us a little more wary of invoking the possible influence of local attractions too hastily when measurements refuse to agree.

Besides the investigations mentioned, the sixth section examines some determinations by \textsc{Cassini de Thury} in Méridienne vérifiée which differ appreciably from those of the author. Far greater errors, amounting in fact to distortions, are found in \textsc{Cassini}’s description géometrique de la France and in his large map of France. --- Finally, the author also surveys the results for the positions of several stars, drawn partly from his present work, partly from his own earlier observations and partly from a critical discussion of observations by other astronomers. Here we mention only the right ascension of the pole star, which is so important in many respects and for which \textsc{Mathieu}’s observations in 1812 gave an increase of 5 seconds of time. To bring \textsc{von Zach}’s determination of 1790 into agreement with this, one must assume a proper motion. Mr.\ \textsc{von Zach} finds it fully confirmed by comparison with \textsc{Lacaille}’s observations of 1750 and puts it at $+3^{\prime\prime}177$ of arc annually. (The most precise determination of the current right ascension of the pole star will come from the numerous observations Mr.\ \textsc{von Lindenau} has made at the Seeberg observatory over the past five years. We can already say, provisionally, that they confirm the increase found by \textsc{Mathieu}.)

The limited space in our journal allows us only to touch briefly on the remaining sections of \textsc{von Zach}’s work. The seventh section determines the heights of the triangulation points and of some other places above the Mediterranean Sea. The eighth section gives the positions of a great many points in the city of Marseille and its surroundings by their distances from the meridian and perpendicular of the Royal Observatory there and by their longitude \SourceLeaf{579}and latitude. It also contains several other interesting critical investigations of various sites in Marseille that have become noteworthy in the history of astronomy. Finally, in an appendix, Mr.\ \textsc{von Zach} gives a new calculation of all the astronomical observations that \textsc{Maskelyne} made at Shehallien, which leaves the final result found by \textsc{Maskelyne} himself unchanged.
\clearpage
%
\pdfbookmark[1]{Gauss on the Milan ephemerides for 1815}{en-carlini1815}
\clearpage
\fancyhead[L]{\small CARLINI. EFFEMERIDI ASTRONOMICHE.}
\hypertarget{native-579-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 10. Pages 89..93. 19 January 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\setlength{\rightskip}{0pt plus 3em}\emph{Effemeridi astronomiche di Milano per l'anno} 1815 \emph{calcolate da} \textsc{Francesco Carlini}.
\emph{Con appendice. Dalla r.\,c. stamperia di governo.} Milan, 1814. The calendar has 128 pages and the appendix 118, in octavo.\par}

The regular articles that accompany the astronomical calendar, which retains its exemplary arrangement, and that we reviewed in earlier volumes, are supplemented this time by a very valuable addition. The addition is a list of the 34 \textsc{Maskelyne} stars taken from \textsc{Piazzi}’s new catalogue, together with the precession calculated for 1800 and 1850, the proper motion, and the constants needed to calculate aberration and nutation by Mr.\ \textsc{von Zach}’s method. It thus brings together everything needed to determine the apparent position throughout the present century and even the preceding one. The appendix contains the following important papers. Latitude of the Brera Observatory from observations of circumpolar stars, by \textsc{Barnabas Oriani}. After a well-written survey of the observational methods gradually brought into use in modern practical astronomy to determine latitudes as precisely as possible, this excellent astronomer turns to the Milan Observatory in particular. He recounts the various attempts to refine its latitude. Even the most recent observations by \textsc{Carlini}, made with a 16-inch repeating circle by \textsc{Lenoir} — the same one \textsc{Mechain} had used in Barcellona and Montjoui — left an uncertainty of several seconds of arc. Since the end of 1810 the observatory has had a 3-foot circle with an upright column by \textsc{Reichenbach}. An uninterrupted series of observations was made with it over the course of one year and printed in full in the 1812 and 1813 volumes of the Milan ephemerides. We now have the first fruits of this rich store of observations, namely the complete results for Polaris, $\delta$ Cassiopeiae and $\varepsilon$ Ursae Majoris. A survey of the individual results still shows small differences from one day to the next, amounting to several seconds of arc. These may be due partly to unavoidable observational errors and partly to changes in the atmosphere that the barometer and thermometer do not register, unless one is inclined to attribute part of the differences to the design of the instrument itself. The way the circle is attached to its column has, as is well known, raised some concerns. Because of these concerns, \textsc{Oriani} will have a movable spirit level fitted to the circle itself, and it will be most interesting to see the effect of this modification.\vadjust{\penalty-10000} Polaris was observed below the pole on 159 days and above it on 143 days. It is remarkable that the daytime observations agree less well with one another and yet give a smaller zenith distance than the nighttime observations. \textsc{Oriani} therefore excluded the daytime observations entirely and derived the following from the rest
\SourceLeaf{580}
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Latitude of the Brera Observatory $.\;.\;.\;.$ & $49^{\circ}\,28^{\prime}\,0^{\prime\prime}713$ \\
Declination of Polaris for 1811 $.\;.$ & $88\phantom{\circ}\,17\phantom{^{\prime}}\,59.494$ \\
\end{tabular}\end{center}
\noindent If we took the mean of \emph{all} the observations, our calculation would give
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Latitude of the observatory $.\;.\;.\;.\;.\;.\;.$ & $49^{\circ}\,28^{\prime}\,1^{\prime\prime}242$ \\
Declination for 1811 $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $88\phantom{\circ}\,17\phantom{^{\prime}}\,59.583$ \\
\end{tabular}\end{center}
\noindent \textsc{Oriani} chose that approach because he attributes the differences in the daytime observations to particular changes in the atmosphere. Yet some part of them may well be due to annual parallax in any case. If we could disregard extraneous influences that act in the same direction during the day, always or at least predominantly, we would be inclined to give some weight to the result of our calculation, a maximum parallax in declination of $0^{\prime\prime}7$. This would correspond to a parallax in right ascension of $1^{\mathrm{s}}5$ in time, a value we might be all the readier to accept because \textsc{Piazzi} found even twice as much from the Palermo observations. --- The star $\delta$ Cassiopeiae was observed at 95 upper and 54 lower culminations, and $\varepsilon$ Ursae Majoris at 26 upper and 55 lower culminations. All these observations were made at night or in twilight, so \textsc{Oriani} found it unnecessary to exclude any of them. The resulting latitude was
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
from $\delta$ Cassiopeiae $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $45^{\circ}\,28^{\prime}\,0^{\prime\prime}975$ \\
from $\varepsilon$ Ursae Majoris $.\;.\;.\;.\;.\;.\;.$ & $45\phantom{\circ}\,28\phantom{^{\prime}}\,0.\,28$ \\
\end{tabular}\end{center}
\noindent and the declinations for 1811 were
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
of $\delta$ Cassiopeiae $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $59^{\circ}\,14^{\prime}\,53^{\prime\prime}415$ \\
of $\varepsilon$ Ursae Majoris $.\;.\;.\;.\;.\;.\;.$ & $56\phantom{\circ}\,59\phantom{^{\prime}}\,15.\,19$ \\
\end{tabular}\end{center}
\noindent Strictly speaking, however, this close agreement does more to establish the quality of \textsc{Carlini}’s refraction table used in the calculations than to confirm the latitude. We would like to see this table become a regular feature of the ephemerides as well. At the end \textsc{Oriani} adds a list of the declinations of 3c circumpolar stars (including the three above), without giving the results of the individual observations for them. As for the latitude, all the other stars, \textsc{Oriani} assures us, also agree to within a few tenths of a second with the result from Polaris given above.

The \emph{second} paper, also by \textsc{Oriani}, determines the opposition of Mars in 1813. At that opposition \textsc{Carlini} had observed the right ascensions with the transit telescope, and \textsc{Oriani} the declinations with the circle. The mean error of \textsc{von Lindenau}’s tables of Mars was found to be $-4^{\prime\prime}8$ in longitude and $+18^{\prime\prime}8$ in latitude, geocentrically. --- Next comes a valuable series of meridian observations of the Sun made by \textsc{Angelo Cesaris} with the mural quadrant from the beginning of 1808 to the end of 1811, continuing the observations given in the 1809 and 1810 volumes. --- The next paper, by \textsc{Carlini}, gives tables for the equation of the centre of Ceres and for the reduction of that planet to the ecliptic. The former is calculated for the eccentricity $0.0784$ and the latter for the inclination $10^{\circ}\,37^{\prime}\,40^{\prime\prime}$. The corresponding changes are also given for a change of $0.0001$ in eccentricity and of $10^{\prime\prime}$ in inclination. Similar tables for Pallas, Juno and Vesta are promised for the next volume. We must admit that we cannot find such tables altogether suitable for Pallas and Juno, since the theory of these planets will still have to take the form of \emph{variable} elements in future, and the variations are much too large for such tables to make the calculations easier. To give an idea of the size of this variation, we note \SourceLeaf{581}that the eccentricity of the orbit of Pallas at the opposition of 1803 was $=0.24554$, whereas at the opposition of 1814 it was $=0.24135$. Given the present way of calculating planetary motions, one can quite easily do without these tables as well. The meteorological observations at the Milan Observatory in 1813 close the volume. What a fortunate climate for practical astronomy, where 188 clear days are counted in a single year!
\clearpage
%
\pdfbookmark[1]{Gauss on Bode’s Astronomical Yearbook for 1817}{en-bode1817}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMICAL YEARBOOK.}
\hypertarget{native-581-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 28. Pages 265..277. 18 February 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year} 1817 \emph{together with a collection of the latest papers, observations and notices relating to the astronomical sciences. Calculated and edited by} J. E. \textsc{Bode}, \emph{Royal Astronomer and member of the Academy.} Available from the author and distributed on commission by J. E. \textsc{Hitzig}. Berlin 1814. 260 pages in octavo, with a copperplate.

The year 1817 has only two solar eclipses, neither visible in Europe. Among the phenomena that deserve astronomers’ particular attention, we single out a very close conjunction of Venus with Regulus. According to Mr.\ \textsc{Bode}’s calculation, it will take place on 28 September at $14^{\mathrm{u}}$ Berlin time and will therefore be very well placed for observation in eastern Europe. By Mr.\ \textsc{Bode}’s calculation, Venus passes only one minute of arc south of the star and will thus come very close to an actual occultation. Such phenomena deserve to be calculated in advance with the greatest precision. In our view, \emph{actual} occultations of the brighter stars by Venus, particularly when it is nearer inferior conjunction with the Sun, would justify long journeys just as much as transits of Venus across the Sun do. There is also a noteworthy conjunction of Mars with Saturn on 18 April at $7^{\mathrm{u}}$, equally close but invisible in Europe, which would be worth recommending to the observatory at Botanybay for observation.

The \emph{supplements} to this volume of the Yearbook begin with ephemerides for Pallas by Mr.\ \textsc{Nicolai}, for Juno by Mr.\ \textsc{Möbius} and for Vesta by Mr.\ \textsc{Gerling}. These are followed by observations and parabolic elements of the second comet of 1813 by Dr.\ \textsc{Olbers}. --- Astronomical observations made at the Prague Observatory in 1813 by Messrs.\ \textsc{David} and \textsc{Bittner}. The method recommended here for determining azimuths from corresponding horizontal distances from a star at equal altitudes, without using the time, is very good in itself. With an instrument whose horizontal and vertical circles are both sufficiently large and finely graduated, it would also be suitable for very precise determinations. With a theodolite whose altitude circle is graduated only in minutes of arc, or with a circle whose azimuth circle is so graduated, the attainable precision is naturally more limited. With the former instrument one could avoid that drawback by leaving the telescope fixed at the observed altitude, but one would then lose the advantage of repetition. With the circle, small errors in adjusting the transverse level and making the line of sight parallel to the plane of the instrument would also have their full effect on the result. These errors can hardly be avoided altogether, although they do no harm when the instrument is used for its intended purpose. They can be cancelled by repeating the same observations on the following day with the circle in the opposite position, since they must then \SourceLeaf{582}act in the opposite direction as well. --- Some further remarks and additions to the observations on $\eta$ Antinous in the Astronomical Yearbook for 1816, by Prof.\ \textsc{Wurm}. By including ten earlier observations by \textsc{Pigott} that had previously escaped Prof.\ \textsc{Wurm}’s notice, along with a few more of his own, and by applying the method of least squares, this skilled astronomer has now determined the period as 7,17604 days and the epoch as 1800 January 4,504. New tables based on this determination are also given. --- Several valuable astronomical contributions by Prof.\ \textsc{Littrow} in Kazan concern the expansion of the equation of the centre into a series and the theory of epicycles, by which, as the author shows very well, elliptical motions cannot be represented simultaneously in longitude and in radius vector. They also concern a method of determining the circular orbit of a planet from two observations. It is more general and simpler in form than the method developed by the same author in the Yearbook for 1816, but for moderate motions it would give less accuracy in practice because it introduces their cosine, though admittedly the whole problem is at present of theoretical interest only. The same remark applies to determining a straight-line orbit from four observed longitudes (this paper is utterly disfigured by printing errors alone). For the same problem with three complete observations, the author applies the solution borrowed from the \emph{Theoria motus corporum coelestium} to three observations of Vesta (the assumption itself is inadmissible even as an approximation, as shown in the cited work, Art. 131. Mr.\ \textsc{Littrow} proposes it only to make it easier to find a newly discovered celestial body again after a brief interruption, but the usual interpolation methods will already suffice for that purpose). Mr.\ \textsc{Littrow} also gives an indirect solution to the problem of finding the time and latitude from the altitudes of two stars. It is suitable in itself and becomes more convenient when logarithmic differences are used. We must also point out that whenever the hour angles $\alpha$, $\alpha^{\prime}$ are smaller than $90^{\circ}$, it is better to determine $\frac{1}{2}\alpha$ and $\frac{1}{2}\alpha^{\prime}$ from their sines by the familiar formulas. We would rank the new method of calculating circum-meridian altitudes below the usual one. The gain in accuracy is too slight, since the error remains of the same order as in the usual method if one keeps only the first term. Likewise, for the last problem, concerning the Earth's spheroid, we prefer the equivalent finite expressions to the series given here. --- Next come astronomical observations at the Vienna Observatory by Messrs.\ \textsc{Triesnecker} and \textsc{Bürg} and at the Cremsmünster Observatory by Mr.\ \textsc{Derfflinger}. --- Observations to determine the geographical position of Port Jackson, calculated from \textsc{Malaspina}’s papers by Mr.\ J. \textsc{Oltmanns}. We are given reason to hope for a complete treatment of all the observations. --- Prof.\ J. W. \textsc{Pfaff} of Nuremberg offers ideas on calculating perturbations after \textsc{Keppler}. They seem to us too superficial to give any result. The form given here for the perturbation equations of the node and inclination (or more precisely for their differential changes) seems to us entirely unproductive. In particular it does not yield the relationships that Mr.\ \textsc{Pfaff} supposes, since, for instance, equations of the same period arise from the terms $Fxx^{\prime}$ and $Gyy^{\prime}$. --- Observations at the Wilna Observatory by Prof.\ \textsc{Sniadecky}. --- Prof.\ \textsc{Bürg}’s remarks on determinations of geographical positions in Hungary, Austria and Bavaria contain a defence against a paper in the monatliche Correspondenz, which sought in particular to cast doubt on the azimuth determination made in Vienna. --- On the comet of 1558, by Dr.\ \textsc{Olbers}. Previously only three observations of this comet by Landgrave \textsc{Wilhelm}, on 20, 21 and 23 September, and one by \textsc{Cornelius Gemma} on 20 September were known. Gemma's observation differed greatly from \SourceLeaf{583}the Landgrave’s observation of the same date. By a very fortunate correction of \textsc{Gemma}’s text, reading distabat eo die in place of distabat 20 die, Dr.\ \textsc{Olbers} resolves this contradiction most satisfactorily. \textsc{Gemma}’s observation now applies to 17 August. It makes possible the determination of the comet’s orbit given here, at least to some approximation. --- Some observations in physical astronomy of Saturn, Mars, the Moon, Venus and the Sun, by Dr.\ \textsc{Gruithusen} of Munich, give striking evidence of the excellence of \textsc{Fraunhofer}’s telescopes. --- Also from Prof.\ \textsc{Oltmanns}, a contribution to the determination of the longitude of \textsc{Quito} from several observations by the French academicians, and the calculation of the recently discussed total solar eclipse at Mirabeau in Provence on 3 June 1239. Mr.\ \textsc{Oltmanns} makes a successful application of it to the motion of the Moon’s node. On this evidence the motion used in Mr.\ \textsc{Oltmanns}’s tables needs to be reduced by $1^{\prime}40^{\prime\prime}$ over 100 years. By taking two other similar observations into account Mr.\ \textsc{Oltmanns} finds a mean reduction of $1^{\prime}14^{\prime\prime}$ in the motion over a century. --- Prof.\ \textsc{Bessel}’s tables for the apparent positions of Polaris are an extraordinarily valuable gift to observing astronomers. It is a pity that the author could not yet use the more recent observations of this star’s right ascension by various astronomers. They agree in showing the need for an increase (at present about 4 seconds of time). We would have liked the pure mean positions for each year to be included as well, to make it easier to compare the determinations of other astronomers. Remarks by Prof.\ \textsc{Bürg} on the revision of his earlier lunar calculations. To improve his lunar tables again Mr.\ \textsc{Bürg} has begun comparing them with the Greenwich observations since 1765. Whatever the results of this laborious work may be, they will certainly be interesting and instructive. --- Observations of Juno and new elements of its orbit, calculation of the next opposition of Pallas and other astronomical notices, by Prof.\ \textsc{Gauss}. --- Some remarks on the prospect of new discoveries in the heavens by means of telescopes. The paper sets out the difficulties that limit further improvements in optical instruments. We must admit, however, that it does not convince us that these obstacles are entirely insurmountable. We must leave open how far the defects highlighted here diminish or even cancel the usefulness of the proposals to make a telescope follow the motion of the stars by clockwork. Nor do we quite understand how it can be claimed on p.\,218 that the continual darting back and forth of the image makes steady observation impossible \emph{during the few seconds of its passage}, when the very effect of the device is to keep the image in the field for a long time. If experience should confirm the force of this objection, it seems to us that mechanics could surely find means, even without teeth and gearing. to give the telescope an extremely gentle and uniform motion. The chief obstacle to extending the power of optical instruments still further probably lies in atmospheric oscillations, which become more noticeable the more the instruments magnify. --- On two variable stars in Hercules, by Dr.\ \textsc{Koch} of Danzig. Unfortunately the Danzig Observatory, which yielded so many useful observations, has also fallen victim to the last siege. The star designated $m$ in Mr.\ \textsc{Bode}’s note, which is still in no catalogue, has already been determined by our Prof.\ \textsc{Harding} and is on sheet XVI of his celestial charts. --- The mean positions of 28 of the most prominent stars in the Pleiades from \textsc{Piazzi}’s new star catalogue, the mean positions of the 36 \textsc{Maskelyne} fundamental stars from the same catalogue, and finally those of Polaris. What is particularly remark\SourceLeaf{584}able about the latter is the parallax in right ascension of $2^{\mathrm{s}}885$ in time that follows from Mr.\ \textsc{Cacciatore}’s observations. It seems too large to us and cannot be reconciled with the numerous observations made by Mr.\ \textsc{von Lindenau} at the Seeberg Observatory. From \textsc{Oriani}’s observed zenith distances we had derived a parallax only half as large (see no. 10 of this journal [p. 574 of this volume]), which admittedly cannot be relied on absolutely either. \textsc{Piazzi} finds the annual proper motion of Polaris in right ascension by comparison

\begin{center}
\small\begin{tabular}{@{}l@{\hspace{8pt}}c@{\hspace{8pt}}r@{}}
with Hevel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+6^{\mathrm{s}}82$\\
Flamstead & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+9.03$\\
La Caille & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+3.96$\\
Bradley & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+1.62$\\
\end{tabular}
\end{center}
\noindent in time. Mr.\ \textsc{von Zach} had found $+3^{\mathrm{s}}177$ by comparing the determinations of \textsc{La Caille} and \textsc{Mathieu}. It would be highly desirable to have this important subject carefully investigated, though all the original observations would first have to be reduced in a uniform way. --- Astronomical observations at the Royal Observatory in Berlin in 1813. --- Observations at the Dorpat Observatory by Prof.\ \textsc{Struve} in 1812, 1813 and 1814. --- Several further observations at Cremsmünster. --- Further notices on the double star 61 Cygni from \textsc{Piazzi}’s Libro sesto del reale osservatorio (where the remarkable proper motion of this double star was first reported) and from the same astronomer’s new large star catalogue. --- A demonstration that none of eight fixed stars missing from the sky was Ceres, Pallas, Juno or Vesta. We note here that all these stars except the one in the Northern Crown had already been discussed in volume nine of the monatliche Correspondenz (pp. 153. 151. 241. 155. 243. 241. 246), and that in particular all the stars of \textsc{Mayer} mentioned here had already been satisfactorily accounted for from the original papers. ---

Among the miscellaneous remarks and notices appended as usual at the end of the Yearbook, we single out just one. It is a passage from a letter of 6 May 1814 from Dr.\ \textsc{Reche} in Mühlheim on the Rhine. According to it, during the blockade of Strasbourg Prof.\ \textsc{Kramp} found a new solution to the problem of determining a comet’s orbit from three observations. He found that all the cometary orbits he calculated that had previously been regarded as parabolas are \emph{quite certainly and definitely} hyperbolas. Such an announcement must be very striking, and Mr.\ \textsc{Kramp}’s work has since appeared in the July issue of the mathematical journal that has been published for some years in Nimes under the title Annales de mathématiques pures et appliquées. This is therefore the place to add an assessment of that paper to the foregoing review.

Two points matter here. One is the value of the method itself. The other is how it is applied to comets actually observed and how reliable the resulting findings are. We will first make a few remarks on the latter. This paper discusses the application to only one comet, namely that of 1781. From the observations of 14, 19. and 25. November, Mr.\ \textsc{Kramp} derives a hyperbola with eccentricity $= 4,580652$ and perihelion distance $1,048364$. Anyone with even a little experience in calculating cometary orbits would find the short interval enough to judge the reliability of this result. We must add, however, that the resulting elements are far from being tested against other observations. They are not even compared with the three observations on which they are based. Such a check is at least made very difficult for anyone who might wish to carry it out independently, since Mr.\ \textsc{Kramp} has not even carried the calculation of the elements through to the \SourceLeaf{585}end, so that the longitude of perihelion and time of passage are missing. If one finally notes that the Earth’s orbit is treated as a circle throughout the calculation, one will probably think it needless to investigate separately whether there might also be errors in the numerical calculation itself. The \emph{considerable} difference between the value of the quantity
\[
P\!\cdot\!Q^{\prime\prime} - P^{\prime\prime}Q = 0.4614411
\]
and the sum of the two quantities
\[
\begin{aligned}
PQ^{\prime} - P^{\prime}Q &= 0.2133547\\
P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime} &= 0.2495918
\end{aligned}
\]
which, as a consequence of the method, should actually be \emph{exactly} equal to the first quantity, seems to point to such errors. (Mr.\ \textsc{Kramp} takes a different view and calls this considerable discrepancy an egalité presque rigoureuse, but what is the point of calculating to seven decimal places if one cannot even vouch for the third?) We say \emph{seems}, because this difference might possibly be due to the omissions on p. 13.

We now turn to the method itself. It has already been pointed out that Mr.\ \textsc{Kramp} (quite needlessly, in fact) entirely neglects the eccentricity of the Earth’s orbit. The essential point of the method can be stated in a few words. Mr.\ \textsc{Kramp} denotes the semi-major axis of the celestial body’s orbit by $b$. He denotes the coordinates of its three positions in the orbit, referred to the line of nodes as the axis of abscissas, by $bP$, $bP^{\prime}$, $bP^{\prime\prime}$, and $bQ$, $bQ^{\prime}$, $bQ^{\prime\prime}$. As is well known, these six quantities are easily determined from the observational data, the inclination of the orbit $\beta$ and the longitude of the ascending node $\delta$. On the other hand, by combining the formulas relating to \textsc{Kepler}’s laws and setting the differences of the eccentric anomalies equal to their sines, Mr.\ \textsc{Kramp} finds the three quantities
\[
\begin{gathered}
PQ^{\prime} - P^{\prime}Q\\
P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime}\\
PQ^{\prime\prime} - P^{\prime\prime}Q
\end{gathered}
\]
to be proportional respectively to the intervals $t$, $t^{\prime}$, $t+t^{\prime}$, giving the equation
\[
0 = PQ^{\prime} - P^{\prime}Q + P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime} + P^{\prime\prime}Q - PQ^{\prime\prime}
\]
which Mr.\ \textsc{Kramp} calls an équation essentielle et très remarquable par sa simplicité. --- In the two equations
\[
\begin{aligned}
(t+t^{\prime})(PQ^{\prime}-P^{\prime}Q) &= t(PQ^{\prime\prime}-P^{\prime\prime}Q)\\
(t+t^{\prime})(P^{\prime}Q^{\prime\prime}-P^{\prime\prime}Q^{\prime}) &= t^{\prime}(PQ^{\prime\prime}-P^{\prime\prime}Q)
\end{aligned}
\]
Mr.\ \textsc{Kramp} substitutes for $P$, $P^{\prime}$, $P^{\prime\prime}$, $Q$, $Q^{\prime}$, $Q^{\prime\prime}$ their values in terms of $\beta$ and $\delta$ (where $b$ evidently drops out). He obtains two equations in $\beta$ and $\delta$, from which, by omitting a couple of terms and eliminating $\beta$, he finally derives a cubic equation for $\operatorname{tang}\delta$. This determines $\delta$. Then one of the two equations just mentioned (or both) determines $\beta$. The next quantities to be determined are $bP$, $bP^{\prime}$, $bP^{\prime\prime}$, $bQ$, $bQ^{\prime}$, $bQ^{\prime\prime}$. From four of these quantities one obtains the remaining elements of the conic section by methods we omit here for brevity.

It will be very easy to prove that this method is wholly inadmissible. Here we see the laws of motion replaced by the proportionality to the time intervals of the three quantities mentioned several times. The whole solution rests solely on that proportionality, or the two equations \SourceLeaf{586}equivalent to it, and on the proposition that the three positions lie in one plane. The three quantities
\[
bb(PQ^{\prime}-P^{\prime}Q), \quad bb(P^{\prime}Q^{\prime\prime}-P^{\prime\prime}Q^{\prime}), \quad bb(PQ^{\prime\prime}-P^{\prime\prime}Q)
\]
are, as one will immediately notice, precisely the three quantities denoted by $n^{\prime\prime}$, $n$, $n^{\prime}$ in the Theoria motus Corporum Coelestium, Art. 112. But it is proved there in Art. 114 that the distances from the Earth are determined \emph{linearly} as soon as the ratio of these three quantities is taken as known. It is therefore an error for Mr.\ \textsc{Kramp} to reduce to a cubic equation a problem whose \emph{rigorous} solution requires only an equation of the first degree, even after neglecting some terms that, if included in Mr.\ \textsc{Kramp}’s treatment, would have led to a biquadratic equation. This, however, is even less important than the second point. Art. 131 of the cited work already proves in detail that it is inadmissible to set those three quantities $n^{\prime\prime}$, $n$, $n^{\prime}$ proportional to the intervals $t$, $t^{\prime}$, $t+t^{\prime}$ \emph{simultaneously}, since the result cannot be accepted even as an approximation.

If, as it almost seems, Mr.\ \textsc{Kramp} was unfamiliar with the Theoria motus corporum coelestium, which appeared five years before the blockade of Strasbourg, he could still easily have satisfied himself that the true spirit of his method rests on a principle whose unsoundness has long been known. For, as a little attention immediately shows, the three quantities mentioned above are simply twice the areas of the triangles between the first and second, second and third, and first and third radius vectors. To set these three quantities proportional to the three time intervals \emph{simultaneously} is thus simply to assume the three positions of the comet to lie on one straight line, the two segments of which are proportional to the time intervals. And so Mr.\ \textsc{Kramp}’s so-called équation essentielle is simply the condition equation for the three positions to lie on one straight line. It has long been known that in the comet problem this assumption must lead to a solution requiring only equations of the first degree and that the assumption itself is inadmissible even as an approximation. A proof as thorough as it is lucid can be found in particular in \textsc{Olbers}’s excellent work, which Mr.\ \textsc{Kramp} himself cites in the present paper.
\clearpage
%
\pdfbookmark[1]{Gauss on Connaissance des tems for 1816}{en-connaissance1816}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\GaussNewcommand{\ObservedVenusFraction}{\hbox{\vrule width0pt height7.600000bp depth0pt\pdfliteral{q 0 g 0.205405 4.313514 m 0.000000 4.108108 l 0.000000 3.902703 l 0.205405 3.697297 l 0.821622 3.697297 l 1.027027 3.902703 l 1.232432 3.902703 l 1.437838 3.697297 l 1.437838 3.286486 l 1.232432 3.081081 l 1.027027 3.081081 l 0.821622 2.875676 l 0.821622 2.054054 l 1.232432 1.643243 l 1.232432 1.232432 l 1.027027 1.027027 l 1.027027 0.205405 l 1.232432 0.000000 l 1.437838 0.000000 l 1.643243 0.205405 l 1.848649 0.205405 l 2.054054 0.000000 l 2.464865 0.000000 l 2.670270 0.205405 l 2.875676 0.205405 l 3.697297 1.027027 l 3.697297 2.670270 l 3.081081 3.286486 l 3.081081 3.697297 l 3.286486 3.902703 l 3.697297 3.902703 l 3.902703 3.697297 l 4.724324 3.697297 l 4.929730 3.902703 l 4.929730 4.108108 l 4.724324 4.313514 l 3.286486 4.313514 l 3.081081 4.108108 l 1.027027 4.108108 l 0.821622 4.313514 l h 2.259459 7.600000 m 1.027027 6.367568 l 1.027027 6.162162 l 1.232432 5.956757 l 1.437838 5.956757 l 1.848649 5.545946 l 1.848649 5.135135 l 2.259459 4.724324 l 2.875676 4.724324 l 3.081081 4.929730 l 3.081081 5.135135 l 2.875676 5.340541 l 2.875676 7.394595 l 2.670270 7.600000 l h f* Q}\kern4.929730bp}}

\hypertarget{native-586-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Issue 40. Pages 385..396. 11 March 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour
l'an} 1816; \emph{ publiée par le bureau des longitudes.} Paris. Published by the widow Courcier. November 1813. 360 pages in large octavo.

We pass over the astronomical calendar and the regular articles in silence and review only the \emph{supplements}, which had been almost entirely absent for several years and are again numerous and interesting in this volume. First comes a remarkable paper on comets by Count \textsc{Laplace}. Here this great geometer takes the side of the hypothesis that these wonderful celestial bodies arise from the condensation of the same matter that forms the nebulous stars and appears to be so generally distributed throughout space. On this view, comets would stand in the same merely accidental relation to our solar system as, in the opinion of some naturalists, \SourceLeaf{587}meteorites do to the Earth. If they come far enough within reach of our Sun for its attraction to predominate, they are compelled to describe elliptical or hyperbolic orbits around it. This readily explains the great variety, or rather the complete lack of any pattern, in the \emph{orientation} of the observed cometary orbits. One possible objection to this hypothesis seems to arise from the fact that among all the orbits calculated so far, already well over a hundred, we have yet to identify a single clearly hyperbolic one. For the kind of conic section depends on the comet's initial speed at the point where it enters the sphere in which the Sun's attraction predominates, and it seems just as capable of being a hyperbola as an ellipse. The aim of the paper is to prove by rigorous probability calculations that, among the orbits of all comets that come close enough for us to observe them, only an exceedingly small fraction are hyperbolas with an axis small enough for the observations to identify them as hyperbolas. For the ratio of the probability of such a hyperbola, whose semimajor axis does not exceed 100 radii of the Earth's orbit, to the probability of the remaining cases, namely a hyperbola with a larger axis, a parabola or an ellipse, \textsc{Laplace} finds the expression (I)
\[1 : \frac{\pi-2}{10}\BareRoot{\frac{r(r+200)}{2D}} - 1\]
where $\pi$ denotes half the circumference of a circle of radius 1, $D$ the maximum perihelion distance for comets that can still be observed, and $r$ the radius of the sphere in which the Sun's attraction predominates. Setting $r = 100000$, $D = 2$, assumptions that can reasonably be allowed, he finds that one could bet 56 to 1 that no recognizable hyperbola will occur among a hundred observed cometary orbits. This assumes that all perihelion distances from 0 to 2 are equally possible. If we assume that the probability falls more and more as perihelion distances increase, the above ratio becomes still larger. Under a very plausible hypothesis for the decreasing probability of increasing perihelion distances, \textsc{Laplace} calculates that one could bet 82 to one that no recognizable hyperbola will occur among a hundred observed orbits.

The importance of the subject and the name of the author justify dwelling a little longer on a paper of only a few pages. We meant the foregoing merely as a historical account of its contents and purpose. What we have yet to add is intended only for those of our mathematical readers who study the paper itself and have it before them. Much as we are inclined to give the hypothesis itself preference over all the others proposed for these enigmatic celestial bodies, especially \textsc{Lagrange}'s in the Connaissance des tems for 1814, we cannot help making two remarks about the mathematical part of the paper. First, it seems to us that \textsc{Laplace} is too hasty when he says on p. 216 `la plus petite valeur de $V$ est celle qui rend nulle la quantité renfermée sous le radical précédent.' The smallest value of $V$ is in fact 0, though the expression (II)
\[1{}^{\displaystyle -}\frac{\BareRoot{(1-\frac{D}{r})}}{rV}\cdot\BareRoot{(rrVV(1+\frac{D}{r})-2D)}\]
for the probability that the perihelion distance falls between 0 and $2D$ does not hold from $V=0$. It holds only from the value of $V$ that \textsc{Laplace} calls the smallest. For smaller values of $V$, that probability is not imaginary as expression (II) would make it. It is \SourceLeaf{588}$= 1$, that is, \emph{certainty}. In our view, \textsc{Laplace} was wrong to disregard these smaller values of $V$. We must therefore add $1\times\int dV$, taken from $V = 0$ to $V = \BareRoot{\dfrac{2D}{1+\dfrac{D}{r}}}$, that is, the quantity $\BareRoot{\dfrac{2D}{1+\dfrac{D}{r}}}$ itself, to the integral that \textsc{Laplace} expanded. If we otherwise kept \textsc{Laplace}'s expansions unchanged, this would give the following ratio in place of expression (I) above.
\[1 : \frac{\pi}{10}\BareRoot{\frac{r(r+200)}{2D}} - 1\]
Thus one could actually bet 157 to 1 in place of 56, which would be still more favorable to the hypothesis. But we have a second remark to make, which produces a very different result. On p.\,217 \textsc{Laplace} expands the integral expression (b) that he found on p.\,216 into a series and obtains (III)
\[\frac{(\pi-2)\BareRoot{2D}}{2r} - \frac{D}{ir\BareRoot{r}}\]
which, according to our first remark, would have to be replaced by
\[
\frac{\pi\BareRoot{2D}}{2r} - \frac{D}{ir\BareRoot{r}}
\]
These expressions therefore approach finite limits as $i$ grows to infinity. This cannot be, as one can readily see from the exact integral or even from the differential before integration. Indeed, on carrying the expansion further, one finds that (IV) must also be added.
\[+\,\frac{iDD}{2rr\BareRoot{r}}\]
By disregarding this part, \textsc{Laplace} was able to make his final result independent of $U$ by treating that quantity as infinite (an assumption \textsc{Laplace} in fact makes tacitly when he takes $i$ to be infinitely large on p.\,217). But suppose one still allowed the same assumption that every value of the initial speeds is equally possible without restriction --- and took term (IV) into account. The final result would then be entirely different. It would be infinitely unlikely for any ellipse, parabola, or hyperbola approaching a parabola to occur among a finite number of observed cometary orbits. In all probability they would all be hyperbolas indistinguishable from straight lines. But the assumption itself is clearly inadmissible, since it would leave every finite speed with infinitely little probability. One \emph{must} assume a finite bound for $U$. Since the final result then depends entirely on $U$ and we have no grounds for settling its value, the problem is in fact insoluble. Yet even though probability theory cannot provide a decisive proof \emph{for} the hypothesis, for the very reason that we do not know the bound $U$, it also decides absolutely nothing against the hypothesis. The calculation itself shows that as long as one does not assume \emph{very} large values for $U$, recognizably hyperbolic orbits must always remain very rare. From a rough estimate we find that one must assume at least $U = 1083$ (the unit is the mean speed of the Earth in its orbit) to be justified in expecting to find one orbit that is at least clearly hyperbolic among a hundred cometary orbits.

\SourceLeaf{589}We may be briefer in reviewing the other papers. In the next one the learned editor of the C. d. T. asks whether \textsc{Hipparchus} made observations in Alexandria and makes it seem likely that this greatest astronomer of antiquity either was never in Alexandria or at most stayed there briefly. --- By the same author, on the azimuth observations made by \textsc{Tycho} at Uranienburg (which are admittedly rather inaccurate but date only from the early part of his stay on the island of Hveen and give us no grounds for doubting that his meridian instruments were properly set up). --- Remarkable extracts from the manuscript of \textsc{Ptolemy}'s Optics held in the Paris library. --- An extract from \textsc{Don Joseph Rodriguez}'s paper on the English measurement of a degree, with some remarks. Mr. \textsc{Rodriguez} sought to show that the partial discrepancies found in the various measurements of degrees do not yet entitle us to regard an irregular shape of the Earth as established. Mr. \textsc{Delambre} rightly observes in reply that the contrary has not been proved either. But what this astronomer adds about \textsc{Mechain}'s observations in Barcellona and Montjouy seems to us in no way to undermine the conclusion from those observations, namely that the elevations of the pole determined with \textsc{Lenoir}'s circles leave uncertainties of several seconds. To assess properly these remarkable observations, which have given rise to much debate back and forth, one should really compare the results as follows. The meridian arc between Montjouy and Barcellona, which the geodetic measurements gave $=59^{\prime\prime}53$, is obtained from the astronomical observations
\begin{center}
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}l c r@{}}
from $\beta$ Geminorum & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\prime\prime}20$\\
$\zeta$ Ursae Majoris upper culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $61.59$\\
$\zeta$ Ursae Majoris lower culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $64.66$\\
$\beta$ Ursae Minoris upper culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $62.75$\\
$\beta$ Ursae Minoris lower culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $63.39$\\
$\alpha$ Ursae Minoris upper culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $62.42$\\
$\alpha$ Ursae Minoris lower culmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $63.12$\\
\end{tabular}
\end{center}
Thus, independently of all local attractions, we find differences of up to $7^{\prime\prime}46$ between the results from different stars. These differences can be attributed only to the observation and the instrument. --- Some further remarks on Mr. \textsc{Olbers}'s familiar parallax formulas, by Mr. \textsc{Delambre}, and by the same author a notice of his Abrégé de l'astronomie and of Halma's translation of the Almagest. --- Improved elements of Jupiter's motions by Mr. \textsc{Bouvard}, from which we may expect new tables soon. --- Various remarks on measuring heights with the barometer, by Mr. \textsc{Prony}. A new method described here for increasing the accuracy of the readings is worth adopting. In several series of observations cited here, the extreme results for the difference in height differ by only 2 to 3 metres on average. --- On the pendulum experiments conducted by Spanish navigators at many points on the Earth, by Mr. \textsc{Mathieu}. --- On Mr. \textsc{Burckhardt}'s new lunar tables. We find here what we had wished for in our review of these excellent tables, namely the complete set of individual results of the comparison with the observations. It seems remarkable to us that negative errors in latitude noticeably predominate. We take this to mean (though it is not explicitly stated) that on average the tables put the latitude $2^{\prime\prime}29$ farther south than the observations do. This suggests the need for a small correction to the elements used in the calculation. But it will be hard to decide how much of that may be due to the parallax constant, the \SourceLeaf{590}collimation error, the refraction, or the elevation of the pole. --- On the masses of the planets, by the same author. In preparation for constructing new tables for Mars, Venus and Mercury, which we now see we may expect from this excellent astronomer, he has reexamined the elements of the Earth's motion using nearly 4000 observations. We have here the principal results of that work. It is remarkable that this implies a reduction of about $\frac{1}{9}$ in the mass of Venus, whereas Mr. \textsc{von Lindenau} found from the motions of Mercury an increase of about the same size. --- Remarks on multiplying circles, by Mr. \textsc{Arago}. All astronomers know the objections that Mr. \textsc{von Zach} has raised against circles with a fixed spirit level on the axis. Mr. \textsc{Arago} seeks to dispel them in this paper. He says that theory does seem to support the possibility that the operations involved in the even-numbered observations might slightly alter the connection between the circle and the column in a way the level cannot show. But the instrument makers themselves must be consulted as arbiters, and they do not believe any appreciable displacement can occur provided the clamp is the right size and the alidade moves smoothly along the limb. (The concern is less about the clamp than about the adjusting screw, which after all is the sole connection between the circle and the column. It seems to us that \emph{this} doubt could be cleared up if, in some series of observations of one and the same star, the telescope were always brought back to the star through the zenith as usual for the even-numbered observations, while in other series it were brought back to the star through the nadir by a movement in the opposite direction. If moving the telescope really caused an appreciable displacement of the circle itself, one would have to expect the results of the first series to differ from those of the others consistently in the same direction.) In his view, the experiences Mr. \textsc{von Zach} cites against circles with a fixed level are inconclusive here, because they come from other observers, whereas the observations with circles fitted with a movable level, which agree with one another so admirably, were made by Mr. \textsc{von Zach} himself. Mr. \textsc{Arago} also defends the method of observation that Mr. \textsc{von Zach} disapproves of. In the even-numbered observations the column itself is left as it is, and one merely records each time the position of the bubble against the scale divisions and corrects the final result accordingly. Mr. \textsc{Arago} examined the value of the divisions of the level's scale on the three-foot \textsc{Reichenbach} circle, which the Paris Observatory received as a gift from Count \textsc{Laplace}, on two occasions at very different temperatures and obtained results that agreed almost exactly. Still, this leaves \emph{the} doubt whether one is justified. in treating the inside of the level tube as curved so uniformly throughout that one may assign exactly equal values to \emph{each individual} division of the scale. If one considers how extraordinarily small a departure from regular curvature is enough here to produce differences of several seconds, one will find some grounds for doubting that even the most skilful instrument maker can avoid such departures altogether. In any case, until one is completely certain about this, we would think it safer to adjust the column each time for the even-numbered observation so as to bring the air bubble back to exactly the position it occupied in the preceding odd-numbered observation.

Mr. \textsc{Arago} also turns to Mr. \textsc{von Zach}'s remarkable claim that, however well observations with repeating circles agree with one another, they all still leave an uncertainty of several seconds in the absolute accuracy of the results, since \emph{different} circles give different results. Since this famous observer himself has declared the source of these differences to be still a riddle, \SourceLeaf{591}another astronomer, who is unaware even of some of the circumstances, would be still less able to settle the matter. Mr. \textsc{Arago} does, however, give some similar experiences of his own. He believes he finds their source in a circumstance on which we have a few more things to say. From 422 observations of the Pole Star with a \textsc{Fortin} circle with a fixed spirit level, comprising four series that agreed admirably with one another, the latitude of Formentera came out as $38^{\circ}\ 39^{\prime}\ 56^{\prime\prime}05$. The objective was then shifted slightly to obtain a clearer view. Seven further series, again in excellent agreement with one another, gave $38^{\circ}\ 39^{\prime}\ 53^{\prime\prime}91$ from 570 observations. Similar differences later appeared with the same instrument in Paris, where the elevation of the pole varied between $48^{\circ}\ 50^{\prime}\ 11^{\prime\prime}$ and $48^{\circ}\ 50^{\prime}\ 15^{\prime\prime}$ depending on the setting of the objective, although any particular setting always gave results that agreed extremely closely. The result was always closely tied to the setting of the objective, though in different ways for different observers. Mr. \textsc{Arago} concludes that these anomalies arise solely from the way the center of the star is estimated. Telescopes always show the image of the star much too large, and Mr. \textsc{Arago} doubts whether the center of the apparent image is also the center of the true one. Each observer, he says, has an individual way of judging the center, and that would account for the phenomenon very naturally. We must confess that we cannot accept this explanation. Even if we were to grant that the two centers really differ as described, it is clear that if the telescope were turned halfway about its axis, the center previously above the other would now be below it. That is exactly what must happen with the method of observing with repeating circles. The telescope takes opposite positions in the even- and odd-numbered observations, so the pointing errors must cancel. Even if the telescope produced an image of quite irregular shape, the particular point at which one aimed would make no difference at all, provided one always chose one and the same point in odd- and even-numbered observations. If we may take the reported fact as fully established, one might almost be inclined to suspect that shifting the objective moved the crosshairs outside its focus, so that they had parallax. In that case it would of course matter how the observer was accustomed to holding his eye in front of the eyepiece. It is striking in any case that the telescope was designed so that the objective had to be moved to obtain a clear view. The paper also gives interesting results for the elevation of the pole obtained from zenith distances with the three-foot \textsc{Reichenbach} circle mentioned above. One might only have wished to see the elements of the calculation given, so that these observations could also help determine both the declination and the right ascension of the Pole Star. Perhaps, however, we shall receive these observations in more detail in the next volume of the Connoissance des tems, for which an illustration of this excellent instrument is also promised.

\clearpage
%
\pdfbookmark[1]{Gauss on Soldner and Stefenelli}{en-soldner1815}
\clearpage
\fancyhead[L]{\small SOLDNER. AZIMUTHE ZU REDUCIREN.}
\SourceLeaf{592}
\begin{center}\small Göttingische gelehrte Anzeigen. Issue 46. Pages 449..456. 23 March 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

I. \emph{A New Method for Reducing Observed Azimuths. By} J. \textsc{Soldner}. Munich. 14 pages in quarto. (Printed separately from the memoirs of the Munich Academy for 1813.)

II. \emph{Contributions to the Calculation of Observed Azimuths by} \textsc{Anton von Stefenelli}. Same place. Printed with Storno's type. 30 pages in quarto.

Because azimuths change at an uneven rate, we cannot equate the mean of a series of azimuth differences between a terrestrial object and a celestial body with the azimuth difference corresponding to the mean of all the observation times. Of course, if a reading is taken after each individual observation, one will not shrink from calculating each one separately to obtain as many separate results. As a rule, though, one takes a reading only at the end of a series so that one can make more observations instead. Calculating a large number of observations one by one would be a forbiddingly lengthy task. Confusing the mean of all the observed azimuth differences with the azimuth difference at the mean of all the observation times would produce errors that cannot be overlooked given the precision of observations made with theodolites such as those now supplied by \textsc{Reichenbach}. Partly for this reason, a famous practical astronomer proposed making these observations only around the time of culmination. The change in azimuth can indeed be treated as uniform then, and one has the further advantage that errors in the elevation of the pole or in the declination of the celestial body have an altogether imperceptible effect on the result. But this method has other drawbacks in turn. The greater the altitude of the body observed, the greater the effect of small errors in adjusting the instrument. The adjustment itself is already very delicate and easily disturbed again to some degree if the instrument cannot be set up very firmly. An error in determining the time affects the azimuth more adversely here than at low altitudes. In observing the Sun, one is limited to the winter months at our latitudes or farther south, insofar as the telescope can be tilted only up to $40^{\circ}$. It is true that fixed stars of the first magnitude can be observed even in daylight with those instruments. But if the time must be determined from corresponding solar altitudes, any error in the solar tables must also be taken into account. If, on the other hand, one has a good transit instrument, azimuth observations will in most cases be entirely unnecessary, since that instrument makes it easy to place an artificial object in the meridian plane with great precision. For these reasons, we would give preference to azimuth determinations away from culmination and at moderate altitudes. If there is still a slight uncertainty in the elevation of the pole or in the declination of the celestial body, one can readily make it harmless simply by combining observations made on both sides of the meridian and at nearly equal distances from it. Nor need the uneven change in azimuth mentioned earlier matter here, since it can easily be taken into account with the greatest precision. Indeed, it is clear from \textsc{Taylor}'s theorem that the azimuth corresponding to hour angle $t+\theta$ can be expanded in a series $A+B\theta+C\theta\theta+D\theta^3+\text{etc.}$, of which a few terms will suffice as long as $\theta$ stays within narrow bounds. If a total of $n$ observations have been made at the hour angles $t+\theta$, $t+\theta^{\prime}$, $t+\theta^{\prime\prime}$, $t+\theta^{\prime\prime\prime}$, and so on, then the mean of all the azimuths is \SourceLeaf{593}clearly
\[
\begin{aligned}&= A + \frac{\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}}{n}\cdot B\\[3pt]
&+ \frac{\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}+\text{etc.}}{n}\cdot C\\[3pt]
&+ \text{etc.}\end{aligned}
\]
Since the choice of a base value of $t$ is arbitrary here, it is simplest to choose the value corresponding to the mean of all the observation times. This gives $\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}=0$, so the mean of all the azimuths contains the following form.
\[
A + \frac{1}{n}\,C\,\Sigma\theta\theta + \frac{1}{n}\,D\,\Sigma\theta^3
\]
In practice there is never any need to go beyond the third-order terms. Indeed, in the great majority of cases the second-order correction $\frac{1}{n}\,C\,\Sigma\theta\theta$ will suffice, and one can clearly use
\[
2\,C \times \frac{\Sigma\,2\sin\frac{1}{2}\theta^2}{n}
\]
in its place, since the error is only of the fourth order. The advantage is that one can use the familiar auxiliary table for reducing circummeridian altitudes, which gives $2\sin\frac{1}{2}\theta^2$ directly in seconds. It is clear that in the third term, with $D$ as it comes from the expansion by \textsc{Taylor}'s theorem, one must also include the factor $\frac{15^3}{206265^2}$ or $\frac{900^3}{206265^2}$ or $\frac{9000^3}{206265^2}$ when $\theta$ is expressed in seconds of time, minutes of time, or tens of minutes of time, respectively.

This briefly described procedure is the one Mr. \textsc{Soldner} presents in the paper under review. It is so simple and suggests itself so readily that one must wonder how several practical astronomers missed it in the same or quite similar circumstances. That is precisely why Mr. \textsc{Soldner} deserves the thanks of practical astronomers for making it known. All the more so because the expansions are carried out skillfully and elegantly, and the final results, that is, the expressions for the coefficients $B$, $C$, $D$ (for Mr. \textsc{Soldner} took the expansion this far), are put into a very convenient form.

\begingroup\rightskip=0pt plus 3em
The reviewer has used this very procedure for frequent azimuth observations made over the past couple of years with a \textsc{Reichenbach} theodolite, though without taking into account the third-order term, which is usually superfluous in practice. He hopes that astronomical readers will be glad to find a few more remarks on the subject here. He used the formula
\[
2\,C = -\,\frac{\cos\varphi\cdot \operatorname{tang}\,\delta\cdot \sin A^2}{\sin t}
\left(1 + \frac{2\cos\varphi\cdot \sin 2A}{\sin t\cdot \sin 2\delta}\right)
\]
where $\varphi$, $\delta$, $t$, $A$ denote the elevation of the pole, declination, hour angle and azimuth. The formula can also be written as follows.
\[
a = \frac{\cos\varphi\cdot \operatorname{tang}\,\delta\cdot \sin A^2}{\sin t}, \qquad
2\,C = -\,a\left(1 + \frac{2a}{\operatorname{tang}\,A\cdot \sin\delta^2}\right)
\]
This formula is in fact identical to one also given by Mr. \textsc{Soldner} on p. 12, which he likewise recommends only when one intends to leave the third-order term out of the calculation. The paper leaves unmentioned that \emph{under this assumption} it is more convenient to calculate the azimuth itself by the following formulas, which are familiar in their own right, in place of \textsc{Neper}'s.
\SourceLeaf{594}
\[
\begin{gathered}
\frac{\operatorname{tang}\delta}{\cos t}=\operatorname{tang}\psi\\[5pt]
\frac{\cos\psi\cdot\operatorname{tang}t}{\sin(\varphi-\psi)}=\operatorname{tang}A
\end{gathered}
\]
If the third-order term is to be taken into account, however, for $C$ and $D$ one will use Mr. \textsc{Soldner}'s formulas on p. 9, and a small modification to their form can also be made, to be mentioned below.\par\endgroup

Whenever the second-order correction suffices, even the calculation of the coefficient $C$ can be avoided altogether by a small trick. It can be used to advantage on various other occasions as well, and we will describe it here. As before, let $t$ be the hour angle at the mean of all the observation times, or $\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}=0$, and let
\[
\tau=\BareRoot{\frac{\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}+\text{etc.}}{n}}
\]
The mean of all $n$ azimuths is then to be set equal to the mean of the two azimuths corresponding to the hour angles $t-\tau$ and $t+\tau$. The two azimuths can be calculated directly about as easily as the single azimuth $A$ and the coefficient $C$. To find $\tau$ more easily, one may use the reduction table already mentioned without hesitation. The entry in that table for $\tau$ expressed in time will be the mean of the individual $n$ quantities corresponding in the table to the arguments $\theta$, $\theta^{\prime}$, $\theta^{\prime\prime}$, $\theta^{\prime\prime\prime}$, and so on, expressed in time. The procedure also has the advantage that it lets one take various incidental circumstances into account without any further work, such as the change in the Sun's declination in the present problem when the Sun is the object in question. The trick, however, applies directly only if the hour angles are known and the azimuths are sought. When observed azimuth differences are used to determine the time, additional aids would have to be brought in. This is not the place to explain them.

Viewed from a purely mathematical standpoint, the investigation Mr. \textsc{Soldner} undertakes in fact solves the following problem. If two sides of a spherical triangle are fixed, express the finite changes of an adjacent angle as a series in successive powers of the finite changes of the included angle. The counterpart would be to represent the finite changes of the third side in a similar way under the same conditions. Its solution is likewise necessary on several occasions for the precise reduction of observations with multiplying instruments. Paper No. II deals with these two problems and various applications. Its author was already familiar with Mr. \textsc{Soldner}'s paper, as one can see from various remarks about it, some of them quite inappropriate. One is the strange assertion on p. 29 that \textsc{Soldner}'s procedure is nothing more than the method used by \textsc{Svanberg}. Anyone who compares the two methods will see so clearly how groundless that judgment is that we need spend no longer on it. As for the execution, we cannot give \textsc{Stefenelli}'s paper the same praise as \textsc{Soldner}'s. Both series by which Mr. \textsc{Stefenelli} thinks he solves the two problems are \emph{incorrect} already in the third-order terms. If we remember rightly, the two series were announced some time ago in a scholarly journal under the inappropriate heading of new discoveries. The fact that these terms are usually insignificant in practice does not excuse the author. He was free to stop at the second-order terms, but once he undertook to go \SourceLeaf{595}further, one expects correct results. All the more so because Mr. \textsc{Soldner} had already fully solved one problem through the third order, and because the entire merit of these expansions, which are in themselves quite easy, lies solely in their correctness and ease of use. The only thing we can say in praise of \textsc{Stefenelli}'s paper is that the still-correct second-order term (in the first problem, which is Mr. \textsc{Stefenelli}'s second) has a somewhat more convenient form than in Mr. \textsc{Soldner}'s paper. But Mr. \textsc{Stefenelli} must have failed to notice that \textsc{Soldner}'s series can at once be put into the same form by the following simple substitutions based on familiar equations.
\[
\begin{gathered}
\sin\varphi+\sin\delta=\frac{2\cos\frac{1}{2}z^2\cdot\sin2\gamma}{\sin t}\\[5pt]
\sin\varphi-\sin\delta=\frac{2\sin\frac{1}{2}z^2\cdot\sin2\beta}{\sin t}
\end{gathered}
\]
Had he noticed this, comparing the third-order term could have shown him that his own was wrong. It is hard to see how he could have overlooked that confusing arcs with their sines and tangents on p.\,3 was bound to introduce errors already at the third order.

\begingroup\rightskip=0pt plus 3em
According to a closing remark, Mr. \textsc{Stefenelli} submitted part of his paper to the Mathematical and Physical Class of the Munich Academy, apparently even expecting to see it included in the Academy's memoirs. Of course, this did not happen. We are not told whether the Academy gave a judgment on it. We would have been less severe in our review, or preferred to pass it over altogether, since as far as we know it seems to be the author's first attempt, were it not that his ill-considered attack on \textsc{Soldner}'s paper deserved a serious rebuke. For the author's own sake, it is regrettable that he was not led to give his attempt more time to mature before presenting it in public.\par\endgroup
\clearpage
%
\pdfbookmark[1]{Gauss on Piazzi’s star catalogue}{en-piazzi1815}
\clearpage
\fancyhead[L]{\small PIAZZI. STAR CATALOGUE.}
\hypertarget{native-595-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Issue 91. Pages 903..904. 10 June 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana ab anno} 1792 \emph{ad annum} 1813. \emph{Ex regia typographia militari.} Palermo 1814. 187 pages in folio. (Price in Florence at Molini, Landi and Co., 30 lire.)

In the years since the appearance of \textsc{Piazzi}’s famous star catalogue of 1803, the fruit of ten years of uninterrupted hard work, observations of the fixed stars at the Palermo Observatory had continued steadily, with \textsc{Piazzi} himself making some and his skilled assistant \textsc{Nicolao Cacciatore} making others. They broadened the observations and even put them on a new footing by establishing the fundamental right ascensions of $\alpha$ in Aquila and $\alpha$ in Canis Minor by direct comparison with the Sun. The new catalogue now presents the full results of all twenty years of work, with the positions of 7646 fixed stars determined to the full precision that observational astronomy can attain today.

In this classic work, \textsc{Piazzi} also devoted particular care to the proper motion of the stars. He relied chiefly on the observations of \textsc{Mayer} and \textsc{Bradley}, and very often also drew on comparisons of his own obser\SourceLeaf{596}vations with one another. The positions of 1041 stars for 1756 are appended at the end of the work, as another of \textsc{Piazzi}’s assistants, \textsc{Joseph Pilati}, reduced them for this purpose from \textsc{Bradley}’s observations.

The annual precession of the stars was calculated using the following formulas.
\begin{center}\small\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l@{\hspace{8pt}}l@{}}
in right ascension $.\;.\;.\;.\;.\;.$ & $46^{\prime\prime}0395+20^{\prime\prime}0642\sin\alpha\operatorname{tang}\delta$ \\
in declination $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $20^{\prime\prime}0642\cos\alpha$ \\
\end{tabular}\end{center}
\noindent These numbers are based on the annual lunisolar precession in longitude $50^{\prime\prime}388$, the annual motion of the equinoctial points on the equator due to planetary effects $0^{\prime\prime}1814$, and the mean obliquity of the ecliptic for 1800, $23^{\circ}\;27^{\prime}\;55^{\prime\prime}5$. These determinations agree very closely with those of \textsc{Bessel}. (See issue 19 of this journal for 1814 [p. 561 of this volume]).

The outward appearance of the work is certainly worthy of its contents, although it has been printed somewhat more economically than the catalogue of 1803. The right ascensions are given precisely only in arc. In time they are given only to the minute. The stars are all ordered by right ascension and divided into 24 hours, with consecutive numbers in each hour. For every star that has a name of its own, the name is given, chiefly from \textsc{Ulugh Beigh}’s catalogue, while all other designations are omitted for those stars. We do not like this last choice, and we believe all astronomers will find it inconvenient to encounter only the Arabic names, almost all unfamiliar to them, in place of the familiar \textsc{Bayer} letters and \textsc{Flamstead} numbers.

At the end of each hour there are always extensive notes on many of the stars listed in it.

After the catalogue had been fully completed and even printed, \textsc{Piazzi} went on to compare it with the catalogues of zodiacal stars by \textsc{Zach} and \textsc{Barry}. Agreement with the former was very close almost throughout. The Mannheim declinations, by contrast, showed more frequent and larger differences. Only the largest of these, amounting to whole minutes of arc, are given here.

%

%
\pdfbookmark[1]{Gauss on Müller’s guide to solar eclipses}{en-mueller1816}
\clearpage
\fancyhead[L]{\small MÜLLER. CALCULATION OF SOLAR ECLIPSES.}
\hypertarget{native-596-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Issue 20. Page 200. 3 February 1816.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Detailed Guide to the Trigonometric Calculation of Solar Eclipses Visible at a Given Place on the Earth’s Surface}, by two different, very accurate methods, illustrated by determining the phenomena of the great solar eclipse of 19 November 1816 for the Nuremberg meridian, by \textsc{Johann Wolfgang Müller}, Professor of Mathematics at the Royal Gymnasium in Nuremberg. Sulzbach. At the art and book dealership of Commercial Councillor J. E. \textsc{Seidel}. 128 pages in octavo, with a copperplate.

The author has taken great care to calculate in advance the principal phases of this year’s remarkable solar eclipse for the Nuremberg horizon, where its magnitude will be 10 digits and 38 minutes. He used the trigonometric method of the nonagesimal, first following \textsc{Tob. Mayer}’s arrangement exactly and then following a slightly modified course of calculation, with no real change of substance. He has had all the operations printed in this little work, down to the smallest detail. It can be recommended as a practical, clear guide for beginners and inexperienced amateurs who would like to carry out a similar calculation for the place where they live.
%

%
\pdfbookmark[1]{Gauss on the Milan ephemerides for 1816}{en-carlini1816}
\clearpage
\fancyhead[L]{\small CARLINI. MILAN EPHEMERIDES FOR 1816.}
\SourceLeaf{597}
\GaussNewcommand{\ObservedLibelleDenominator}{\hbox{\vrule width0pt height4.600000bp depth0pt\pdfliteral{q 0 g 2.146667 4.600000 m 2.146667 4.293333 l 2.453333 3.986667 l 2.453333 3.680000 l 1.840000 3.066667 l 1.533333 3.066667 l 0.613333 2.146667 l 0.000000 2.146667 l 0.000000 0.613333 l 0.306667 0.613333 l 0.613333 0.306667 l 1.226667 0.306667 l 1.533333 0.000000 l 3.066667 0.000000 l 3.986667 0.920000 l 3.986667 1.840000 l 3.066667 2.760000 l 3.066667 3.066667 l 3.680000 3.680000 l 3.680000 3.986667 l 3.066667 4.600000 l h 1.533333 2.146667 m 1.840000 2.453333 l 2.453333 1.840000 l 2.453333 1.533333 l 1.840000 0.920000 l 1.533333 1.226667 l h f* Q}\kern3.986667bp}}

\begin{center}\small Göttingische gelehrte Anzeigen. No. 47. Pages 457..46c. 23 March 1816.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Effemeridi astronomiche di Milano per l’anno bisestile} 1816, \emph{calcolate da} \textsc{Francesco Carlini}. \emph{Con appendice. Dalla cesarea regia stamperia.} Milan, 1815. Octavo. The ephemerides comprise 108 pages, the appendix 100.

The supplements accompanying the astronomical calendar this time are 1) the list of the 34 fundamental stars, together with their annual precessions and the constants for calculating their aberration and nutation, as in the 1815 volume (see our Anzeigen for last year, p. 89 [p. 574 of this volume]). 2) \textsc{Carlini}’s refraction table. This table, based on \textsc{Laplace}’s hypothesis about the state of the atmosphere and on the theory of refraction derived from it, but with the constants involved newly determined from his own observations, had already been printed in the 1808 volume of the ephemerides. As the reviewer does not have that volume to hand, he cannot say whether the present table is simply an unchanged reprint. 3) A list of occultations of fixed stars in 1816, calculated by the Florentine astronomers for the meridian and latitude of Florence.

The appendix contains the following papers. 1) Observed refraction at low altitudes above the horizon, by \textsc{Barnabas Oriani}. The observations with \textsc{Reichenbach}’s three-foot repeating circle published in earlier volumes include 19 lower culminations of Capella observed in 1811. In Milan this star transits at an altitude of $1^{\circ}\;36^{\prime}$, only a few minutes of arc above the mountains that bound the horizon. In addition, in 1811 a further 14 upper culminations had been observed, from which, using the latitude $45^{\circ}\;28^{\prime}\;0^{\prime\prime}7$, the mean declination $45^{\circ}\;47^{\prime}\;28^{\prime\prime}5$ for the beginning of 1811 was derived. Mr.\ \textsc{Oriani} calculated the lower culminations using the principal refraction tables, namely those of \textsc{Bradley}, \textsc{Tob. Mayer}, \textsc{Piazzi}, \textsc{Delambre}, \textsc{Carlini} and \textsc{Bessel}. Of these, \textsc{Carlini}’s gave the best agreement, to within a few seconds of arc, provided, that is, that the supposed correction for the northern half of the meridian, which \textsc{Carlini} had earlier thought necessary, was omitted. 2) Continuation of the observations on the periodic swaying of buildings, by \textsc{Angelo Cesaris}. The findings on this subject already reported in the 1813 volume of the ephemerides (see our Anzeigen for 1813, p. 951 [p. 556 of this volume]) are supplemented here by others that are no less remarkable. That account dealt with a movement that could be regarded as something like the rotation, about a vertical axis, of the walls from which the mural quadrant and the transit telescope are suspended. The new findings concern a rotation about a horizontal axis running from east to west. This movement was made visible with an excellent \textsc{Reichenbach} spirit level mounted on the mural quadrant, so sensitive that a change of one second of arc produced a deflection of $1\frac{2}{3}$ lines. The same changes that appeared in this spirit level could also be detected in the zenith distance observed with the mural quadrant and in a second spirit level mounted on the opposite side of the wall. The findings reported here point very clearly to a connection with the weather and with how strongly sunlight warms the building. The changes from morning to afternoon are the most regular. In clear weather the bubble in the spirit level moves southward. The movement averages about $2^{\prime\prime}$ and disappears entirely when the sky is overcast. 3) Table for the equation of the centre of Vesta (eccentricity $=0.0889$) and \SourceLeaf{598}for the reduction to the ecliptic (inclination of the orbit $=7^{\circ}\;8^{\prime}\;20^{\prime\prime}$, by \textsc{Carlini}. 4) Occultations of stars, observed in Milan in the years 1811--1815 by him, and in Florence in the years 1810--1813 by the astronomers there. --- 5) Obliquity of the ecliptic from solstice observations made with \textsc{Reichenbach}’s three-foot circle, by \textsc{Barnabas Oriani}. The observations at the winter solstice of 1810 and at the two solstices of 1811 had already been reported in earlier volumes. Here we have the detailed observations from the next five solstices and the results drawn from them all. It is very interesting now to have the verdict of \textsc{Reichenbach}’s larger repeating circles as well on this much-discussed subject. The four winter solstices give the mean obliquity of the ecliptic, reduced to the beginning of 1812, $=23^{\circ}\;27^{\prime}\;48^{\prime\prime}20$, and the four summer solstices give $23^{\circ}\;27^{\prime}\;50^{\prime\prime}77$. There is thus still a difference, although much smaller than that found with \textsc{Reichenbach}’s 12-inch circles and other instruments. \textsc{Carlini}’s refraction tables were used to reduce the observations. With \textsc{Delambre}’s refraction tables the difference would be somewhat larger and would amount to $3^{\prime\prime}71$. --- 6) Meteorological observations in 1814, by \textsc{Angelo Cesaris}, together with a survey of the rainfall in the years 1764--1814. The mean amount of rain over all 51 years comes to 35 inches 3.92 lines. The amounts in individual years naturally vary very irregularly. If they are taken together over a longer series of years, however, there is a steady increase overall. \textsc{Cesaris} attributes this to the increasingly widespread irrigation of fields. In his view, spreading a large quantity of water over a much larger surface exposes it to greater evaporation, so that the water must return as more frequent rain. The number of years is probably still too small, however, and the outcome too dependent on chance fluctuations to draw firm general conclusions. The last year, 1814, was exceptionally wet, with 58 inches 11.58 lines of rain. The smallest amount, in 1771, was 25 inches 11.6 lines.
%

%
\pdfbookmark[1]{Gauss on Harding’s celestial charts}{en-harding1817}
\clearpage
\fancyhead[L]{\small HARDING. CELESTIAL CHARTS.}
\hypertarget{native-598-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 5. Pages 41..45. 9 January 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

A new instalment of our Professor \textsc{Harding}’s celestial charts, the latest instalments of which we announced in No. 158 of this journal for 1812 [p. 541 of this volume], has now appeared, again on commission through the Vandenhoeck-Ruprecht bookshop. This \emph{fifth} instalment comprises four sheets, namely Nos. VI, X, XIX and XXV. To make it easier to see how much of this useful work has now been completed and how much still remains, we confine ourselves here to a brief reminder of its origins and plan. The discovery of the planets Ceres and Pallas, which never appear larger than fixed stars of the eighth magnitude and often appear much smaller still, first made far more detailed star charts than we had possessed up to that time indispensable for the parts of the sky in which those interesting celestial bodies can appear. To avoid needing separate charts for them every year, it was desirable to have an atlas devoted to the zodiac of these planets, and the author decided to prepare one. A moderate number of sheets (10 or 11) would have sufficed for this. But while the author was already pursuing this work, and partly as a result of this very work, two other new planets were also discovered, making it necessary to extend the plan. The many benefits that detailed star \SourceLeaf{599}charts also afford in other respects prompted the author to extend his atlas, some sheets of which had already been completed in the meantime, to the whole northern sky and to the part of the southern sky that can still be observed well from our parts of Europe and for which the materials are still available, thus to a little more than $30^{\circ}$ south declination. Nine sheets, each spanning $40^{\circ}$ in right ascension, were therefore to cover this southern part of the sky, and nine sheets, each with a similar span, were likewise to cover the part of the northern sky from the equator to $32^{\circ}$ north declination. These 18 sheets are now all complete, with the addition in the present instalment of sheets VI and X, which had hitherto been missing. However, sheet No. I was drawn up at the outset, when the limited plan was still in force. It extends from nearly $22^{\circ}$ south declination to almost $13^{\circ}$ north declination, and its northern part is also included on the new sheet No. X. Sheet No. I will in future be withdrawn and replaced by another extending to $32^{\circ}$ south declination. The author will shortly supply this replacement to the owners of the atlas free of charge.

The region of the sky covered by these 18 sheets is of greatest interest to astronomers because the planets and the Moon never go beyond it. The author therefore rightly believed that he should complete it first. Yet an equally detailed survey of the northern sky from $32^{\circ}$ declination to the pole would have to be regarded as essential if only because comets so often pass through it. Many comets are visible \emph{only} through a telescope, and even the larger ones can still be followed for a time with telescopes once their increasing distance has already taken them beyond the reach of the naked eye. On such occasions, for lack of engraved star charts, the observer always has to undertake the time-consuming work of drawing a chart of the region through which the comet passes. Sheets XIX and XXV of the present atlas are a first step towards meeting this need. The plan followed in dividing up the northern sky is as follows. Since the degrees along the parallels become smaller towards the pole, a sheet of the same size as the first 18 could cover more in right ascension. Eight sheets will follow first, each extending a little over $45^{\circ}$ in right ascension at its lower edge and from $30^{\circ}$ to nearly $65^{\circ}$ in declination in the middle. The remaining part of the sky, from $64^{\circ}$ declination to the pole, can then be covered on two sheets at a scale only slightly reduced. The corners, which would otherwise repeat regions of the sky already shown on the sheets, are to be used to depict interesting groups of stars such as the Pleiades, the Manger and others. The entire Athas will thus be complete in 28 sheets, and it will hopefully be possible to supply shortly the eight sheets still missing, most of which have already been drawn.

For the first 18 sheets a more elaborate projection was unnecessary. The grid of plain squares made the charts easier to draw and also offers several advantages when they are used. Near the boundary the slight and scarcely perceptible departure from the true ratio of degrees of right ascension to degrees of declination was of no consequence at all. At larger declinations, however, this was no longer applicable. For the eight sheets XIX to XXVI the author therefore chose a projection proposed to him for this purpose by Councillor \textsc{Gauss}, in which the circles of declination are straight lines and the parallels are concentric circles. Their decreasing radii are determined with full precision so that degrees of right ascension and degrees of declination are everywhere in the correct proportion. In this representation the image is therefore perfectly similar to the sky in its smallest parts, which is the most essential condition, \SourceLeaf{600}Strictly speaking, the degrees of declination are admittedly not all the same size. But this circumstance, which is unavoidable by the nature of the problem, is of no consequence here, especially since the difference is so small that it is scarcely noticeable. At the 64th and 3oth degrees of declination, one degree of declination measures 13.07 millimetres, whereas in the middle, at the 47th degree, it measures 12.38 millimetres.

Since the division of the sky among the charts is determined solely by right ascensions and declinations, some constellations naturally appear in pieces. Sheet No.\ VI contains parts of the Virgin, the Balance, the Scorpion, the Serpent, the Wolf, the Centaur and the tail of Hydra, and all of the Hermit Bird. Sheet No.\ X contains parts of the Fishes, Andromeda, the Triangles, the Ram, the Whale and Pegasus. Sheet No.\ XIX contains parts of Cepheus, Cassiopeia, the Harvest Keeper, the Camelopard, Perseus, Andromeda, the Fishes, the Triangles and the Ram. Sheet No.\ XXV contains parts of the Dragon, Hercules, the Lyre, the Swan and Cepheus. The paper and engraving are as fine as those of the earlier instalments.
%

%
\pdfbookmark[1]{Gauss on Connaissance des tems for 1818}{en-connaissance1818}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS FOR 1818.}
\hypertarget{native-600-lower}{}
\GaussNewcommand{\ObservedJupiterErrorMark}{\hbox{\vrule width0pt height4.000000bp depth0pt\pdfliteral{q 0 g 0.500000 4.000000 m 0.000000 3.500000 l 0.000000 3.250000 l 0.750000 2.500000 l 0.750000 2.250000 l 1.000000 2.000000 l 1.000000 1.750000 l 0.750000 1.500000 l 0.250000 1.500000 l 0.000000 1.250000 l 0.000000 0.500000 l 0.250000 0.250000 l 1.250000 0.250000 l 1.500000 0.000000 l 2.000000 0.000000 l 2.250000 0.250000 l 2.500000 0.250000 l 3.250000 1.000000 l 3.250000 1.250000 l 2.500000 2.000000 l 2.500000 2.500000 l 3.000000 3.000000 l 3.000000 3.250000 l 2.250000 4.000000 l 1.750000 4.000000 l 1.500000 3.750000 l 1.250000 3.750000 l 1.000000 4.000000 l h f* Q}\kern3.500000bp}}

\begin{center}\small Göttingische gelehrte Anzeigen. No. 54. Pages 531..536. 5 April 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an \textup{1818}; publiée par le bureau des longitudes.} Paris 1815. Published by the widow Courcier. 412 pages in octavo.

The arrangement of the astronomical calendar has undergone a few small changes in this volume. The Moon's right ascension, formerly given only in arcminutes, is now calculated to seconds for noon and midnight. The declinations, by contrast, were formerly given every six hours and are now given in minutes for noon and midnight only. This change must be welcome to those astronomers who wish to determine the difference in their geographical longitudes through corresponding observations of lunar culminations. Furthermore, the individual phenomena, formerly listed separately for each month, are now more conveniently collected at the end of the calendar. The space thus gained has been used to give the heliocentric longitudes and latitudes of the planets and their right ascensions in units of time. It is only to be regretted that the right ascensions have been tabulated only to the minute (that is, to quarter degrees of arc). In order to judge in advance the positions of the planets relative to neighbouring fixed stars, it is very often desirable to know the positions of the planets in advance to the arcminute. It would be far more important to give the planets' distance from the Earth than to give the heliocentric positions, which are of little or no use in the ephemeris. It is much to be regretted that not a single one of our astronomical ephemerides gives this element, even though the distance from the Earth is equally important for aberration, parallax, and the reduction of measured diameters.

The accompanying papers begin with a number of extracts that Mr.\ \textsc{Delambre} has made from various English writings. Since these still reach few readers on the Continent, many will welcome the extracts. The accompanying remarks of so experienced a practitioner are also a pleasure to read, even if he often repeats himself. The following paper, by contrast, is written at tiresome and needless length. It concerns a problem of \textsc{Regiomontanus}, to state the circumstances under which two points on the ecliptic differ by as much in longitude as in right ascension. This slight and \SourceLeaf{601}easy problem did not deserve 10 pages in the Connoissance des tems. --- New tables for the aberration of the planets in longitude and latitude, by \textsc{Puissant}. The arrangement of these tables is as convenient as the nature of the subject allows, and they may be useful when the planet’s distance from the Earth is entirely unknown. The author remarks on the formulas used to compute the tables, Ces formules sont \emph{complètes}; il est remarquable en outre, qu'elles sont exactes, \emph{aux quantités près du troisième ordre}; car les termes en $\mathrm{e}^2$ se detruisent mutuellement, comme je m'en suis assuré. This rather obscure passage presumably means that the author has expanded the aberration in powers of the eccentricity, and that both the terms independent of the eccentricity and the first-order terms in the eccentricity are complete. If this interpretation is correct (without it the underlined expressions appear contradictory), the author seems to have overlooked that his formulas are in fact accurate beyond terms of third order in the eccentricity and possess \emph{absolute} completeness. --- By the same author, a note on a paper by \textsc{Lagrange} concerning the calculation of parallax in eclipses. Mr.\ \textsc{Puissant} uses auxiliary means in an attempt to put the formulas given by \textsc{Lagrange} for the apparent distance between the centres of the Sun and the Moon into a form better suited to numerical calculation. It is more convenient here, however, to use the table that gives at once the logarithms of sums and differences of quantities given directly by their logarithms. --- The new general table for the parabolic motion of comets by \textsc{Burckhardt} deserves preference over the ordinary table and even over \textsc{Barker}’s. It differs from the ordinary table in taking as its argument the logarithm of the time elapsed since passage through perihelion in place of the time itself. Compared with the ordinary table it saves a logarithm lookup. It has the same advantage over \textsc{Barker}’s table up to $45^{\circ}$ of true anomaly, and interpolation in \textsc{Burckhardt}’s table is also usually somewhat more convenient. --- New determination of Vesta’s orbit by \textsc{Daussy}. Mr.\ \textsc{Daussy} has rendered a great service by calculating the perturbations of Vesta’s motion due to Jupiter, Saturn and Mars using \textsc{Laplace}’s method, which may be considered adequate for that planet’s moderate eccentricity and inclination. The first seven oppositions do indeed show very satisfactory agreement. --- On a new apparatus for comparing linear measures, by \textsc{Prony}. The chief component of this apparatus is a millimetre divided on glass into 100 parts. Several French instrument makers produce this graduation with truly admirable fineness and precision. The measures to be compared must be combined in such a way that they differ by no more than a couple of millimetres. The apparatus determines only this difference. A fuller description would take us too far here. --- On the ebb and flow of the sea, by \textsc{Laplace}. This short paper is the introduction to new and interesting investigations by this great geometer into the observations of the tides made at Brest. It must make us very eager for the details of his investigations. The determinations derived from them for the mass of the Moon $(= \frac{1}{68.7})$ and the constant of nutation $(= 9^{\prime\prime}65)$ are particularly remarkable, all the more so because the observations of the pole star discussed so carefully by Mr.\ \textsc{von Lindenau} yielded a considerably smaller value of the latter. --- The next two papers by the same author, on the application of probability theory to the natural sciences, are concerned with the theory of the accuracy of results obtained by the method of least squares and with determining the accuracy of the observations themselves. The results of this investigation agree in substance entirely with what \textsc{Gauss} developed in Theoria Motus \SourceLeaf{602}Corporum Coelestium and in a paper in the Zeitschrift für Astronomie, although \textsc{Laplace} considered the subject from a somewhat different point of view. Several interesting applications of this theory are also given here. One is the determination of the mass of Jupiter from the perturbations that Saturn undergoes under Jupiter’s influence. The result \textsc{Bouvard} derived from this source is $\frac{1}{1070.5}$, and the probable error of this determination is found to be $= \pm \frac{1}{723}$ of that value. In other words, the true value is just as likely to lie between $\frac{1}{1069}$ and $\frac{1}{1072}$ as it is to fall outside those limits. \textsc{Laplace} preferred to give the extraordinarily small probability of exceeding somewhat wider limits. One can bet 1 against nearly a million that the error amounts to no more than $\frac{1}{100}$ of the whole. The most remarkable circumstance now arises. The mass of Jupiter derived by \textsc{Gauss} from his theory of the perturbations of Pallas by Jupiter differs considerably from that determination and falls well outside those limits. The main point is that probability theory, when applied to this determination, assigns it very nearly as small an uncertainty. This last point should come as no surprise, because the much stronger influence of Jupiter already makes up for the still smaller number of observations of the motions of Pallas. How are we to reconcile this contradiction, and what is the true mass of Jupiter? Continued observations of Pallas and an investigation of the perturbations of Juno will provide further information in the future. It seems reasonable, however, to doubt whether \textsc{Laplace}’s method of calculating perturbations, applied to Saturn, yields results quite as accurate as such a delicate investigation requires. --- On \textsc{Nonius}’s formulas for twilight, by \textsc{Delambre}. \textsc{Nonius}’s contribution to the problems concerning the duration of twilight has so far received too little recognition. In this very detailed paper Mr.\ \textsc{Delambre} shows that \textsc{Nonius} did in fact solve all the relevant problems very well, some of them better than his successors. We should regard this paper as a sample of a large work that Mr.\ \textsc{Delambre} intends to publish as a history of astronomy. It is to offer extracts from and commentary on all known books, at least all those that contain anything useful or noteworthy. Some are to be reprinted and all are to be presented at least in a new form. --- The last paper in this volume contains the elements and perturbation equations used to calculate \textsc{Bouvard}’s new tables for Saturn. It also compares the tables with all observed oppositions and quadratures of the planet since 1747, 130 in all. We should very much have liked all the observed positions underlying the tables to have been printed with them. However well the tables represent the observations, sooner or later further improvements will have to be sought, and for that purpose it will be necessary to go back to all those oppositions.
%

%
\pdfbookmark[1]{Gauss on Schumacher’s determination of the latitude of Mannheim}{en-schumacher1817}
\clearpage
\fancyhead[L]{\small DE LATITUDINE SPECULAE MANHEMIENSIS.}
\hypertarget{native-602-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 76. Pages 753..756. 12 May 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{De latitudine speculae Manhemiensis autore} H.\,C.\ \textsc{Schumacher},
\emph{astronomiae professore et regiae societatis scientiarum Havniensis
socio.} Copenhagen, 1816. Printed by J. F. Schulz. 56 pages in large quarto.

\begingroup\brokenpenalty=10000\relax
For measuring zenith distances, the Mannheim Observatory has an eight-foot mural \SourceLeaf{603}quadrant by \textsc{Bird}, a nine-foot zenith sector by \textsc{Sisson}, and since 1811 a three-foot repeating circle by \textsc{Reichenbach} as well. No arrangements have yet been made to mount the last instrument. The author, who was director of the observatory from 1813 to 1815, was therefore restricted to the first two instruments in determining the observatory’s latitude as accurately as the available means permitted. The zenith sector was used to determine the collimation error of the mural quadrant. Since the mural quadrant faces south and cannot be remounted in the opposite orientation, an independent determination of the latitude from fixed stars was impossible. The only course left was to take as a basis the declinations of the fixed stars observed, according to the most reliable and recent determinations by other astronomers. One hundred and fifty-two observations made with the zenith sector from 27 January 1814 to 4 March 1815 served to determine the mean zenith distances for eighteen stars, with the distances reduced to the beginning of 1815. These, however, required a correction, since an examination showed that the degree divisions on the zenith sector were too small and that the measured zenith distances were consequently too large.
To determine the law governing these corrections, the author used a beam compass to measure the chords of several arcs on the limb of the sector and at the same time the distance from the centre of motion.
The formula for the correction that Mr. \textsc{Bessel} in Königsberg derived from these data is
\[
1^{\prime\prime}3892\,z
\]
where $z$ denotes the zenith distance in degrees. It represents those measurements fairly well, and the small differences may reasonably be regarded as measurement errors.
The author has meanwhile preferred the formula
\[
0^{\prime\prime}4225\left(z+\tfrac{1}{10}zz+\tfrac{1}{20}z^{3}\right)
\]
which shows still better agreement.
This assumes, then, that the degree divisions on the zenith sector are too small and vary in size.
Strictly speaking, however, the second term is inadmissible here because the zero point bisects all the arcs whose chords were measured.
The formula
\[
0^{\prime\prime}585\left(z+\tfrac{1}{28}z^{3}\right)
\]
would also have given just as good agreement.
As for the final result, it makes almost no difference which of these correction formulas one uses. The zenith distances found in this way were then used to determine the collimation error of the mural quadrant, with which the same stars had been observed. Using this error, the zenith distances of 36 other stars observed with the mural quadrant were calculated. Comparison with the declinations determined by \textsc{Piazzi}, \textsc{Pond} and \textsc{Oriani} gave $49^{\circ}\,29^{\prime}\,13^{\prime\prime}5$ for the latitude of the Mannheim Observatory as the result of 284 observations. Of the 18 stars observed with the zenith sector itself, the author could use only nine in the same way, since he lacked equally reliable determinations of the declinations of the others. From 87 observations, these nine gave him a latitude of $49^{\circ}\,29^{\prime}\,14^{\prime\prime}2$. The reviewer reduced the observations of the other nine using the declinations in \textsc{Piazzi}'s new catalogue, which the author had not yet been able to use, and found the following results:
\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c||l|c|c}
 & Latitude & \begin{tabular}{c}Number of\\observations\end{tabular} & & Latitude & \begin{tabular}{c}Number of\\observations\end{tabular} \\
\hline
$\sigma$ Perseus & $49^{\circ}\,29^{\prime}\,10^{\prime\prime}4$ & 8 & 725 Perseus & $49^{\circ}\,29^{\prime}\,11^{\prime\prime}5$ & 9 \\
$\psi$ Perseus & 8.3 & 9 & 7 Perseus & 8.2 & 8 \\
$\chi$ Ursa Major & 8 3 & 5 & $F$ Ursa Major & 9.8 & 5 \\
$\theta$ Perseus & 15.2 & 5 & $\gamma$ Perseus & 8.2 & 13 \\
$\iota$ Ursa Major & 8.0 & 5 & \multicolumn{3}{|l}{} \\
\end{tabular}
\end{center}
\noindent\SourceLeaf{604}For the star the author designated as 725 Perseus, whose designation could not be found, entry II, 253 in \textsc{Piazzi}'s catalogue was adopted. These 65 observations thus give a mean of $49^{\circ}\,29^{\prime}\,9^{\prime\prime}8$. It follows that all 152 observations with the zenith sector give a mean of $49^{\circ}\,29^{\prime}\,12^{\prime\prime}3$, and all 436 observations of fixed stars give a mean of $49^{\circ}\,29^{\prime}\,13^{\prime\prime}1$. The 66 observations of the Sun made by the author in 1814 give a mean only a few tenths of a second greater, but for certain local reasons they cannot lay claim to the same reliability. This result from the author's observations will now have to be regarded as the most certain until \textsc{Reichenbach}'s circle has been mounted and used to make the new latitude determination from circumpolar stars, the only one really worthy of such an observatory\enspace Furthermore, the above result does agree exactly with \textsc{Barry}'s last reported value, but since that astronomer had not made known how he obtained it, so that its degree of accuracy could not be judged, Mr. \textsc{Schumacher} deserves the thanks of all astronomers for publishing his observations in full.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on the Roman parallax tables}{en-tavole1817}
\clearpage
\fancyhead[L]{\small TAVOLE DELLE PARALLASSI.}
\hypertarget{native-604-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 108. Pages 1073..1077. 7 July 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tavole delle parallassi di altezza, di longitudine e di latitudine calcolate dagli astronomi dell' osservatorio dell' università Gregoriana nel collegio romano.} Rome, 1816. Nella stamperia de Romanis. XXXIV and 122 pages in folio.

\begingroup\brokenpenalty=10000\relax
Occultations of fixed stars by the Moon and solar eclipses are of such great importance to astronomy and geography that any contribution toward easing the calculations relating to them deserves to be gratefully received. The so-called method of the nonagesimal is still the one most used by astronomers to calculate those phenomena, and calculating the Moon's parallax in longitude and latitude forms a principal part of that method. The present tables are intended to shorten this calculation of the parallaxes. The plan originated with \textsc{Andreas Conti}, one of the astronomers at the Roman Observatory. In carrying out this extensive work he was assisted by his colleagues \textsc{Joseph Calandrelli} and \textsc{Jacob Reichenbach}.

To enable our readers to form an idea of how these tables are arranged and used and of the gain to be achieved thereby, we must examine each of them more closely. There are actually \emph{three} tables. The first contains 93 pages, and the second and third 12 pages each. A separate sheet also contains a few small auxiliary tables. The first table contains only the products of half the horizontal parallax and the cosines of all angles. It thus has two arguments. One argument is the horizontal parallax, whose 50 values run from $53^{\prime}\,20^{\prime\prime}$ to $61^{\prime}\,30^{\prime\prime}$ in steps of 10 seconds. The second argument consists of all angles of the quadrant in steps of 10 minutes. Each page is divided in two. The larger half contains the products just mentioned, while the smaller half gives, under the title Supplement to the First Table, the products of the same cosines and half the horizontal parallaxes of the planets (from $1^{\prime\prime}$ to $40^{\prime\prime}$). It further gives the products of these cosines and each individual minute from $1^{\prime}$ to $9^{\prime}$, and each multiple of ten minutes from $10^{\prime}$ to $90^{\prime}$. As one can see, then, space has not been spared.

\SourceLeaf{605}The second table likewise has two arguments. It gives us the value of the product $\alpha(\sec L - 1)$ for the arguments $L$ and $\alpha$, the former taken from 0 to $6^{\circ}$ at every multiple of ten minutes, the latter from 0 to $60^{\prime}\,30^{\prime\prime}$ in half-minute steps and then also from $1^{\prime\prime}$ to $35^{\prime\prime}$ at every odd second.

The third table contains 12 fixed stars that are frequently occulted by the Moon, the value of an auxiliary angle $\varphi$ that depends partly on the latitude of the fixed star and partly on an angle $D - \tfrac{1}{2}\Pi$ to be explained below. The values of this angle run through the whole quadrant from 20 to 2c minutes.

The three small auxiliary tables also contain the difference between the tangent and the arc, the conversion of seconds into decimal parts of a minute, and the value of the product, $\operatorname{tang} \tfrac{1}{2}(D+\tfrac{1}{2}\Pi)\cdot\sin L^{\prime}$, where the first argument $D+\tfrac{1}{2}\Pi$ comprises all angles of the quadrant and the second, $L^{\prime}$, the angles from 0 to $6^{\circ}$ in one-degree steps.

This is the content of the tables. It remains for us to explain how they are to be used.

The parallax in altitude is obtained at once by doubling the result from the first table when one enters it with the horizontal parallax and the apparent altitude. If the true altitude is given instead, one will obtain the desired quantity by successive approximation. The same remark also applies to what follows insofar as the arguments to be used are not given directly.

The parallax in longitude $\Pi$ is determined, always with sufficient accuracy, by the formula
\[
\Pi = \dfrac{P \sin h \sin(D+\Pi)}{\cos L}
\]
where $P$ denotes the horizontal parallax, $h$ the altitude of the nonagesimal, $D$ the true longitude less the longitude of the nonagesimal, and $L$ the true latitude. If $\alpha$ is the difference between the results from the first table when one enters it first with $P$ and $D-h+\Pi$, and then with $P$ and $D+h+\Pi$, then $\Pi$ will equal the sum of $\alpha$ and the result from the second table when one enters it with the arguments $\alpha$ and $L$.

The parallax in latitude $\pi$ follows with sufficient accuracy from the formula
\[
\pi = -P[\cos h \cos(L+\pi) - \sin h \sin(L+\pi)\cos(D+\tfrac{1}{2}\Pi)]
\]
or from this one
\[
\pi = -\dfrac{P\cos(h+\varphi)\cos(L+\pi)}{\cos\varphi}
\]
where $\varphi$ denotes an auxiliary angle determined by the formula
\[
\operatorname{tang} \varphi = \operatorname{tang}(L+\pi)\cdot\cos(D+\tfrac{1}{2}\Pi)
\]
Since the last formula for $\pi$ has the same form as the formula for $\Pi$, it is easy to see how the first and second tables can be used to calculate it.

The third table gives the aids $\varphi$ when the occultation of one of its twelve stars is to be calculated by \textsc{Carlini}’s method. In general, however, one finds it by combining the supplement to the first table with the first auxiliary table. Since the auxiliary angle $\varphi$ depends on the apparent latitude, the following procedure is prescribed when the true latitude is given instead. If we set, as above,
\[
P \sin h \sin(D+\Pi) = \alpha
\]
and at the same time
\SourceLeaf{606}\[
\sin(L+\pi)\,\operatorname{tang}\tfrac{1}{2}(D+\tfrac{1}{2}\Pi) = M
\]
then, with sufficient accuracy,
\[
\pi = -P\cos(h+\lambda+\pi) - \alpha M
\]
where $M$ is found from the last auxiliary table, and $\alpha$ and $P\cos(h+\lambda+\pi)$ with the help of the first table. Successive approximation is unavoidable here too.

If we are now to state our opinion of these tables frankly, we must admit that we can find no simplification of the parallax calculations in them. We consider calculation with the ordinary trigonometric tables at least as convenient as the use of these special tables. The printing and paper, incidentally, are fine, just as one would wish them to be in every numerical work.

The dedication of this work to the Pope is also noteworthy. One is glad of the support he gives the Roman Observatory. But what are we to make of the passionate zeal of the Roman astronomers against ‘the godless, who make the most shameful and dreadful misuse of astronomy, corrupt the heart, revile the true believers and mock them as senseless worshippers of the Sun’? Who understands these strange accusations, and who, without an unmistakable hint in this dedication, would have guessed that they were meant for a great geometer who had dared to put forward a hypothesis for the physical explanation of the formation of the solar system?
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on the 1817 Milan ephemerides}{en-carlini1817}
\clearpage
\fancyhead[L]{\small EFFEMERIDI ASTRONOMICHE DI MILANO PER L'ANNO 1817.}
\hypertarget{native-606-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 144. Pages 1433..1438. 8 September 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\setlength{\rightskip}{0pt plus 3em}\emph{Effemeridi astronomiche di Milano per l'anno \textup{1817} calcolate da} \textsc{Francesco Carlini} \emph{ed} \textsc{Enrico Brambilla}. \emph{Con Appendice.} From the Imperial-Royal Printing House. Milan, 1816. 108 and 116 pages in octavo.\par}

\begingroup\brokenpenalty=10000\relax
Since the arrangement of the calendar in this volume and the accompanying supplements are exactly the same as in the preceding volume, this time we have only the papers in the appendix to report on. In the first, Mr.\ \textsc{Oriani} gives us the list of declinations of 40 stars drawn from the observations made with \textsc{Reichenbach}’s three-foot repeating circle and printed in earlier volumes of the ephemerides. The accompanying comparison with the values reported by \textsc{Maskelyne}, \textsc{Piazzi}, and \textsc{Pond} is noteworthy because of the instruments used by those astronomers. As regards the attainable accuracy, Mr.\ \textsc{Oriani} considers \textsc{Reichenbach}’s three-foot repeating circle roughly equal to \textsc{Troughton}’s five-foot mural circle at Greenwich. As for ease of observing, he likewise grants the latter instrument no advantage, on the grounds that the extra time required for a fourfold repetition is made up for by the greater ease of reading the repeating circle. Of course, this leaves out of account the time required to reduce the observations made off the meridian. --- The second paper, by \textsc{Ottaviano Fabrizio Mossotti}, a new analysis of the problem of determining the orbits of celestial bodies, deserves a somewhat detailed account because of the importance of the subject. The entire treatment is purely analytical and is carried out with skill. Yet the great number of symbols makes it somewhat harder to follow the thread, see the treatment as a whole, and grasp clearly what really matters. The essential point is as follows. If half the parameter of the orbit to be determined and half that of the Earth’s orbit are denoted by $p$ and $P$, the products of $\BareRoot{p}$ \SourceLeaf{607}with the cosines of the inclination of the plane of the unknown orbit to three fixed arbitrary planes by $c$, $c^{\prime}$, $c^{\prime\prime}$, and likewise the products of $\BareRoot{P}$ with the cosines of the inclinations of the Earth’s orbit to those same fundamental planes by $C$, $C^{\prime}$, $C^{\prime\prime}$, then Mr.\ \textsc{Mossotti} finds three linear equations of the form
\[
A(c-C)+A^{\prime}(c^{\prime}-C^{\prime})+A^{\prime\prime}(c^{\prime\prime}-C^{\prime\prime}) = 0
\]
where the coefficients are known quantities. These equations, however, are only approximately correct insofar as the time intervals are not infinitely small, and are really based solely on the fact that the three segments formed when the three positions are joined pairwise by chords are very nearly proportional to the cubes of the time intervals, both in the unknown orbit and in the Earth’s orbit. Precisely because those equations are only approximately true, it is impermissible to combine them in such a way that one of the quantities $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$ would be eliminated. Rather, it can be shown that all three equations may properly count as only one, and Mr.\ \textsc{Massotti} accordingly retains only one of them. Since this equation alone can take us no further, Mr.\ \textsc{Massotti} enlists a fourth observation, which, when combined with two of the previous observations, yields a quite similar equation. Combining it with the equation deduced from the first three observations is indeed legitimate, and this combination is used to determine the ratio of the three quantities $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$ to one another, so that the results appear in this form
\[
c^{\prime}-C^{\prime} = M(c-C), \quad c^{\prime\prime}-C^{\prime\prime} = N(c-C)
\]
By using the principle stated above, Mr.\ \textsc{Massotti} then also finds the ratio of the three distances of the celestial body from the Earth to one of the three quantities $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$, and finally the absolute values of these three quantities themselves. Since $C$, $C^{\prime}$, $C^{\prime\prime}$ are known independently, the values of $c$, $c^{\prime}$, $c^{\prime\prime}$ follow, and with them $p = cc+c^{\prime}c^{\prime}+c^{\prime\prime}c^{\prime\prime}$. From the expressions
\[
\frac{c}{\BareRoot{p}}, \quad \frac{c^{\prime}}{\BareRoot{p}}, \quad \frac{c^{\prime\prime}}{\BareRoot{p}}
\]
we also obtain the quantities on which the orientation of the celestial body’s orbit depends. The further determination of the remaining elements rests on known theorems and presents nothing unusual.

If we are now to give our judgment of this new method here, we first acknowledge with pleasure that the aforementioned linear equation between $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$ is noteworthy and that it is interesting to see the possibility of an entirely linear determination of an unknown orbit worked out. A different question, however, is whether such a method is to be recommended for actual practical use. It is clear that not everything contained in the theory of motion in conic sections has been used here and that not everything was meant to be used. In particular, to put it in the spirit of a method of approximation, the condition is entirely ignored that the quotients obtained by dividing those segments by the cubes of the time intervals must be very nearly equal to the quantity $\dfrac{k^3}{12r^3}$, where $k$ is to be taken in the sense of the Theoria Motus Corporum Coelestium and $r$ denotes the distance of the celestial body from the Sun. Hence the necessity of resorting to a fourth observation in a problem where three observations already contain the complete solution. Even apart from the fact that this is theoretically inappropriate, the procedure becomes very precarious in practice because here the determination of the orbit actually rests on quantities of the \emph{third} order. The inevitable observational errors must therefore exert a disproportionate influence on the results, an influence that will be all the greater because the method, as a mere method of approximation, can allow only short \SourceLeaf{608}time intervals to be used. This method will therefore generally be able to give only results of little reliability, where making full use of three observations can already lead to a very close approximation.

Finally, we must also note that, if one chooses to start solely from that principle of the proportionality of the segments to the cubes of the time intervals, one can achieve in a simpler way the same result of a purely linear determination of the orbit from four observations. For that principle readily gives, from three observations, an equation, likewise linear, between two distances from the Earth, and in the same way one finds a second, similar equation between the same distances by combining the two corresponding observations with a fourth observation. Elimination then gives those distances themselves, just as accurately as the values they take when \textsc{Mossotti}’s method is applied, or rather, in fact, the very same values. As soon as these distances are known, determining the entire orbit presents no difficulty, as is well known. We must reserve the further development of this subject for another occasion, as this is naturally not the place for it. We must note only one more thing. The 80-page paper printed in the present annual volume of the ephemerides contains only the theoretical part of \textsc{Mossotti}’s method, and so a promised application to \textsc{Halley}’s comet will probably follow in the next volume. --- The present volume closes with a short article by \textsc{Carlini}, in which some errors in \textsc{Delambre}’s tables for the satellites of Jupiter are corrected.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Delambre’s tables of Jupiter’s satellites}{en-delambre1818}
\clearpage
\fancyhead[L]{\small DELAMBRE. TABLES ÉCLIPTIQUES.}
\hypertarget{native-608-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 45. Pages 441..443. 19 March 1818.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tables écliptiques des satellites de jupiter, d'après la théorie de M. le marquis de \textup{\textsc{Laplace}}, et la totalité des observations faites depuis \textup{1662} jusqu'à l'an \textup{1802}; par M. \textup{\textsc{Delambre}}, chevalier de St. Michel etc.} Paris, 1817. Published by the widow Courcier. The introduction, 58 pages. The tables, 32 half-sheets. 4to.

\begingroup\brokenpenalty=10000\relax
The tables for the eclipses of Jupiter's satellites, calculated nearly 30 years ago by Mr. \textsc{Delambre} in accordance with \textsc{Laplace}'s theory and printed in the third edition of \textsc{Lalande}'s Astronomie, were, as is well known, received by astronomers with deserved approval and came into general use. That industrious and indefatigable calculator has since made use of the increased number of observations and the still greater advances in the theory to improve the foundations of his tables afresh. These new tables were the result. They were printed several years ago but have only now been issued. The great geometer under whose direction this laborious work was carried out has already borne honorable testimony to it: `\textsc{Delambre} a exécuté ce travail important avec le plus grand succès; et ses tables qui réprésentent les observations avec l'exactitude des observations mêmes offrent au navigateur un moyen sûr et facile pour avoir sur le champ, par les eclipses des satellites, et surtout par celles du premier, la longitude des lieux où il atterre.' The arrangement of the tables differs little from that of the earlier ones, and the introduction gives very detailed directions for their use. We would only have wished the author to have given a fuller account of the results of his work of improvement, so that one would have been in a position to see clearly and readily what changes the individual underlying constants to be determined from the observations (these constants number, as is well \SourceLeaf{609}known, thirty-two, counting the speed of light) had undergone, and to judge the degree of accuracy to be ascribed to them. From a passage in the introduction one may infer that all these changes were very slight. He declares that, although the errors in the new tables are generally smaller than those in the earlier ones, `ce que nous avons gagné ne vaut peut-être
pas le travail qu'il a couté', quite in the spirit of the view that the value of such a work should be judged solely by its practical utility for the determination of geographical longitude. Only with regard to the coefficient of the equation of light, which Mr. \textsc{Delambre} takes to be $493^{\prime\prime}2$, does he remark that this determination rests on more than 1000 observations of the first satellite, and that the earlier determination, which is not perceptibly different from it, was based on 500 observations. It is indeed very remarkable that this coefficient gives the aberration constant $20^{\prime\prime}25$, whereas that constant, when determined from the right ascensions of the Pole Star, comes out somewhat larger. It might, however, be too hasty to go so far as to infer from this a difference between the speed of light from the fixed stars and that from the satellites, or between the speed of light at the circumference of the Earth's orbit and that nearer the Sun. Even so, the matter certainly deserves continued attention.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Nova Acta Upsaliensis}{en-upsala1818}
\clearpage
\fancyhead[L]{\small NOVA ACTA UPSALIENSIS.}
\hypertarget{native-609-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 70. Pages 692..694. 2 May 1818.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Nova Acta regiae societatis scientiarum Upsaliensis.} Vol. VII. Upsala. 394 pages in quarto.

\begingroup\brokenpenalty=10000\relax
This collection opens with a paper left by the late Prof. \textsc{Erich Prosperin} on the orbits that satellites would describe around the Sun if their primary planets were suddenly destroyed or ceased to act on them.
Depending on the circumstances, these orbits can become ellipses, parabolas, or hyperbolas, either direct or retrograde.
The type of conic section is determined partly by the satellite's distance from its primary planet and partly by where the satellite is in its orbit at the moment of the primary planet's assumed destruction.
If, with the author, we neglect the ellipticity of the primary planet's orbit around the Sun and that of the satellite's original orbit around its primary planet, and set the product of the primary planet's distance from the Sun and its mass (taking the Sun's mass as unity) $= d$ and the distance of the satellite from its primary planet $= D$, then after the destruction of the primary planet the satellite's new orbit around the Sun will always be an ellipse if $D$ is greater than $(3+\BareRoot{8})d$.
It will always become a hyperbola if $D$ is less than $(3-\BareRoot{8})d$.
Between the two limits it can become an ellipse, a parabola, or a hyperbola.
If $D$ is greater than $d$, the new orbit cannot become retrograde.
If $D$ is greater than $d\BareRoot{\tfrac{1}{2}}$, it cannot, at any rate, become a retrograde hyperbola.
Finally, if $D$ is less than $d\BareRoot{\tfrac{1}{8}}$, it cannot remain a direct ellipse.
These propositions assume that the mass of the primary planet is very small compared with that of the Sun and that the original motion of the satellite takes place in the plane of the primary planet. Without these assumptions, the propositions require some modifications.
Mr. \textsc{Prosperin} has considered each individual satellite of our solar system separately and has taken the trouble to calculate very extensive tables for them.
The orbit of our Moon would remain a direct ellipse if it were suddenly to lose the Earth, wherever it happened to be. The satellites of Jupiter, Saturn, and Uranus, on the other hand, could also acquire parabolic or hyperbolic orbits, depending on the circumstances.
Clearly, these propositions can now also be reversed. \SourceLeaf{610}A celestial body that came into the vicinity of Jupiter, Saturn, or Uranus on a parabolic or hyperbolic orbit would enter upon a circular orbit around the planet if the planet's action began \emph{all at once}, only after the body had already drawn near.
Since that is not what happens in nature, the whole investigation amounts to nothing more than a mathematical plaything.
The author did not altogether overlook that circumstance, but he did not give it enough consideration, for it is just as \emph{impossible} for a comet that happens to come into the vicinity of a primary planet to become its satellite through the forces of attraction alone as it is for an existing satellite to leave its primary planet and depart on a parabolic or hyperbolic orbit.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Bode’s astronomical yearbook for 1820}{en-bode1820}
\clearpage
\fancyhead[L]{\small ASTRONOMICAL YEARBOOK.}
\hypertarget{native-610-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Nos. 81 and 82. Pages 801..810. 21 May 1818.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year {\upshape 1820}, together with a collection of the latest papers, observations, and reports pertaining to the astronomical sciences. Calculated and published with the approval of the Royal Academy of Sciences by} Dr. I. E. \textsc{Bode}, Royal Astronomer, etc. Berlin. Available from the author and on commission through F. Dümmler. 256 pages in octavo, with one copperplate.

\begingroup\brokenpenalty=10000\relax
The year 1820 is distinguished by several noteworthy astronomical phenomena. Besides the great solar eclipse of 7 September, which will also be annular in our region, there will be several occultations of planets by the Moon. One of Mars on 28 January and two of Jupiter on 4 June and 18 October will be visible in Berlin. --- The supplements open with the astronomical observations made at the Berlin Observatory in 1816. Among these we single out the observation of the solar eclipse of 19 November and that of the lunar eclipse of 4 December. --- Observations in Halberstadt by Captain von \textsc{Wahl}. The latitude of Halberstadt (Moritzplan) was found from solar observations with an 18-inch \textsc{Troughton} reflecting circle to be $51^{\circ}\,54^{\prime}\,5^{\prime\prime}9$. From a solar eclipse and an occultation of Aldebaran, Mr. \textsc{von Wahl} calculates the longitude as $1^{\prime}\,17^{\prime\prime}6$ of time east of the Seeberg Observatory. The conjunction times determined here for several places included in the comparison, using Mr. \textsc{von Wahl}'s calculation, differ by a few seconds from the results obtained by others in their calculations. --- Visible variations in the brightness of Algol in the years 1817---1819, calculated by Prof. \textsc{Wurm}. --- Astronomical notices and observations of the opposition of Jupiter in 1816 by the astronomer \textsc{Derflinger} at Kremsmünster. --- Astronomical remarks and calculation of the opposition of Vesta in 1815 and of the solar eclipse of 1820, by Dr. \textsc{Gerling} in Cassel. This article also contains a correction of a hasty judgment about atmospheric refraction in the yearbook for 1819. --- On \textsc{Kepler}'s problem, by State Councillor and Knight \textsc{von Schubert}. In a sense, this paper is a detailed expansion of \textsc{Laplace}'s solution of the problem by means of an infinite series in the sines of multiples of the mean anomaly. Its coefficients in turn take the form of infinite series in successive powers of the eccentricity. In a later supplement the author carried the admittedly very laborious expansion to the 13th power of the eccentricity. Insofar as the expansion is of mathematical interest, one must be grateful to the author for it, even if one judges the astronomical value of a solution by such an infinite series, compared with so-called indirect solutions, quite differently from him and finds that precisely what he seeks to \SourceLeaf{611}advance in favor of the former at the expense of the latter can be applied only in the reverse sense. For it is precisely when using the series that one cannot carry the accuracy beyond the point to which one has worked out the values of the numerical coefficients, whereas the accuracy of the so-called indirect method is determined solely by the accuracy of the sine tables used. In any case, it is well known that the latter, when suitably arranged, are incomparably more convenient for fairly large eccentricities. --- Astronomical observations at the Vienna Observatory in 1816 by \textsc{Triesnecker} and \textsc{Bürg}. Observations of eclipses of Jupiter's satellites, occultations of stars, several planetary oppositions, the lunar eclipse of 9 June, and the solar eclipse of 18 November. --- On adjusting the meridian telescope, by Prof. \textsc{Littrow}. This paper addresses the problem of determining the position of the meridian telescope from observed transits when the errors are of finite magnitude. Strictly speaking, this problem is of more mathematical than astronomical interest, since in practice the only errors that occur are those to be regarded as infinitesimal. Moreover, applying this method depends on knowing the true times of culmination, which can be obtained only with the aid of another instrument. For an independent adjustment of the meridian telescope, one could take only the differences between the true times of culmination as known and must then assume either that the instrument's axis is correctly adjusted or that the inclination is given. Of course, this procedure too is suitable only for meridian telescopes of lesser rank, and an adjustment that depends on knowing the right ascensions is inadmissible for an instrument of the first rank. --- From a letter by the same astronomer, an excerpt is given from an investigation aimed at determining the planetary masses that perturb the Earth's motion. Since the investigation is printed at length in the Zeitschrift für Astronomie, we take the liberty of making a few remarks about it. Comparison with the journal shows that a misprint in the present excerpt made the uncertainty (more accurately, the probable error) of the mass of Venus ten times as large as it should be. The author compared 189 Greenwich solar observations with \textsc{von Zach}'s solar tables and, by combining the observations in groups, derived 43 equations of condition that contain 11 unknown quantities He confines himself, however, to determining by the method of least squares the values of only one of them, namely the corrections to the epoch, the mass of Venus, the mass of Mars, and the mass of the Moon. We do not quite see, however, why the epoch alone among the elliptic elements is considered in preference to the longitude of perigee and the eccentricity. The assertion that it is difficult to specify the epoch with some precision would probably also need correcting. Furthermore, the judgment (Zeitschrift, p. 285) that nutation can be determined from solar observations with greater certainty than the mass of Venus is untenable, at least when the solar longitudes in question are determined from observed right ascensions. For what is observed directly consists of differences in right ascension between the Sun and the fundamental fixed stars, and these differences are only weakly affected by nutation. The solar longitudes themselves already already involve the nutation computed for the fixed stars, and one must therefore always end up merely recovering almost exactly the same nutation that was taken as the basis of the calculation. Finally, as for the results themselves that Mr. \textsc{Littrow} himself obtained for the four quantities mentioned, it would be highly desirable to repeat the calculation, because it contains several visible errors, and it is difficult to decide whether they are misprints, slips of the pen, or errors in calculation. The nature of the method of least squares requires the coefficients of $\mu^{\prime\prime\prime}$ in the first equation and of $\mu$ in the third equation on p. 292 to be equal, whereas here they are entirely different. The coefficients of $\mu^{\prime\prime\prime}$ in the second equation and of $\mu^{\prime}$ in the third equation should likewise be exactly the same. As the sum of the squares of the errors before applying \SourceLeaf{612}the correction obtained, Mr. \textsc{Littrow} found 973, and after applying it, 727. It seems to us, however, that this reduction should have been considerably greater. We cannot accept the view that it is more appropriate to add the signed errors themselves than their squares. For the vanishing of that sum attests \emph{only} to the effectiveness of the correction to the epoch and says nothing at all about the other corrections. We hope that the author will take these remarks as a sign of the attention with which we have followed his valuable investigation and, in keeping with his promise, will soon carry it out on a larger scale. --- Astronomical observations in 1816 at the Prague and Vilna observatories. The former include the complete observation of the solar eclipse of 18 November and the opposition of Ceres, and the latter include the opposition of Pallas. --- Professor \textsc{Bessel}'s observations at the Königsberg Observatory are especially valuable. They cover six planetary oppositions, five occultations of stars, the lunar eclipse of 4 December 1816, the zenith distances of the Sun at both solstices, and the right ascension of the Pole Star. --- Remarks on the occasion of the great solar eclipse of 19 November 1816. Since a great solar eclipse is one of the rare occasions when the weather conditions at a large number of places become publicly known, the editor had the happy idea of compiling all the places where a clear sky allowed the eclipse to be observed in full, then those where changeable weather allowed only intermittent glimpses of it, and finally those where a completely overcast sky prevented any part of it from being seen. The result shows that all these places lie scattered in a jumble, without connection or regular pattern, and is therefore well suited to weakening belief in specific weather prophecies to some degree. The author adds a few remarks on the observation that during total eclipses the darkness is usually less pronounced than one expects. What he puts forward as an attempt to explain the ring sometimes seen around the Moon during total eclipses, however, has not become quite clear to us. --- Observations of eclipses of Jupiter's satellites and of occultations of stars at the Greenwich Observatory in 1811---1814, and observations of the great comet of 1811 made there as well. --- New elements of Vesta's orbit by Professor \textsc{Gerling}. --- Astronomical observations at the Göttingen Observatory by Prof. \textsc{Gauss}. The lunar eclipse of 4 December 1816, the altitude of the celestial pole at the new observatory determined from 158 observations of the North Star, and observations of the summer solstice of 1817. These observations yielded the same result that has puzzled astronomers for several years. The altitude of the pole derived from circumpolar stars comes out several arcseconds greater than that derived from observations of the Sun, even though the observations mentioned were made without the counterweight normally fitted to the objective and suspected by some of being a possible cause of the difference. Since these observations, which prove that this conjecture is untenable, were made known through the Zeitschrift für Astronomie, Prof. \textsc{Bohnenberger} has proposed a new hypothesis to explain the puzzling phenomenon. This hypothesis prompted a modification to the \textsc{Reichenbach} circle with which the above observations were made, and the effect of that modification in the observations of the most recent winter solstice seems to support the correctness of \textsc{Bohnenberger}'s hypothesis. Whether this hypothesis suffices to explain the phenomenon \emph{entirely}, however, or whether one must instead assume that \emph{several} causes act together, will be investigated elsewhere. --- Observation of the solar eclipse of 19 November 1816 at Glatz by General \textsc{von Lindener}. --- Notes on the circumstances of the late \textsc{Triesnecker}'s life by Prof. \textsc{Bürg}. --- Determinations for the Pole Star by Baron \textsc{von Lindenau}. The very valuable analysis of eight hundred observations of the Pole Star yielded several interesting results. It gave new determinations of the \SourceLeaf{613}aberration constant as $20^{\prime\prime}44861$ (probable error according to the \textsc{Gauss-Laplace} probability theory $\pm0^{\prime\prime}032$), of the nutation constant as $8^{\prime\prime}97707$ (probable error $\pm0^{\prime\prime}04421$), and of the parallax of the Pole Star as $0^{\prime\prime}14444$ (probable error $\pm0^{\prime\prime}05568$). Using the nutation constant together with the precession constant, Mr. \textsc{von Lindenau} also tried to derive the Earth's flattening and the Moon's mass by means of some formulas from the Mécanique Céleste and an equation of condition communicated to him by \textsc{Gauss}. For the former he found a value close to $\tfrac{1}{316}$. Several errors, however, crept into the formulas used and into the calculation, and Mr. \textsc{von Lindenau} himself can be expected to correct them in a suitable place. It is mere chance that the above result comes so close to the truth. If all the errors are properly corrected, the flattening comes out at about $\tfrac{1}{203}$. It must be noted, however, that the equation of condition given by \textsc{Gauss} (from which the coefficient $\tfrac{3}{5}$ must be omitted in the form printed here) is hypothetical insofar as it assumes that the layers of equal density in the Earth's spheroid are similar. --- Oppositions of Jupiter and Uranus observed in 1817 at the Seeberg Observatory by Assistant \textsc{Enke}. The latter opposition is especially important because Uranus has never before been observed so close to its node. --- On refining an already approximately known cometary orbit, by Dr. \textsc{Olbers}. An inappropriate judgment that an astronomer had made about the method proposed by \textsc{Olbers} for the stated purpose is corrected here. It is also shown how this method can be adapted to determine the elliptical orbit by adding a fourth hypothesis. This useful procedure deserves to be recommended alongside others. The author also rightly observes that it would be an unjustifiable waste of effort and time to undertake to compute the orbit as an ellipse for \emph{all} comets. This judgment, however, should deter no one with the ability to do so from determining with all due care the orbit of a comet whose observed motion clearly departs from a parabola. The highly distinguished author will surely have no objection, either, if aspiring astronomers, to hone their abilities for a task that is, after all, not within everyone's reach, perhaps even try their hand at a comet for which the result ultimately shows only a departure from the parabola confined within rather uncertain limits. --- New calculation of the secular variations in the elements of the Earth's orbit, by Prof. \textsc{Nicolai}. This very valuable work was prompted by the conjecture that the difference between the determination of the mass of Venus that Mr. \textsc{von Lindenau} obtained from the theory of Mercury and that inferred from the decrease in the obliquity of the ecliptic according to \textsc{Laplace}'s theory might arise because Laplace gives only an approximate determination of the secular variations. The author therefore recalculated the secular variations in all the elements of the Earth's orbit with the greatest care, using \textsc{Gauss}'s new method (not yet made public), which is completely rigorous. The outcome, however, did not confirm that conjecture, since the new results did not turn out to differ substantially from the older ones. --- Observation of the oppositions of Vesta, Pallas, Jupiter and Uranus in 1817 at the Mannheim Observatory by the same astronomer. --- Geometrical course of Vesta in 1817---1818 calculated by Prof. \textsc{Gerling} in Marburg, and that of Pallas by Dr. \textsc{Tittel} in Göttingen. --- An extract from a letter by Dr. \textsc{Struve} in Dorpat reports, among other things, on a trigonometric survey of Livonia that is to be undertaken. --- Price list of astronomical instruments at the institute of Mr. \textsc{von Utzschneider} in Benediktbeuern. --- The miscellaneous astronomical observations, remarks and reports that close this year's volume also contain several astronomical and geographical determinations that we cannot list individually here for lack of space.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Connaissance des tems for 1820}{en-connaissance1820}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\SourceLeaf{614}
\begin{center}\small Göttingische gelehrte Anzeigen. Nos. 40 and 41. Pages 402..408. 11 March 1819.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\noindent\emph{Connaissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an {\upshape 1820}, publiée par le bureau des longitudes.} Paris 1818. Published by the widow Courcier. 446 pages in large octavo.

\begingroup\brokenpenalty=10000\relax
In the arrangement of the calendar, we find only one change in this volume. The saints’ names, which oddly enough had been inserted among the astronomical columns for a couple of years, have again been left out. The space thus gained has been used to add a column of differences to the entries for the distance of the First Point of Aries from the Sun and for the Sun’s declination. Something more useful could probably have been chosen in its place. As for the table giving the geographical location of the principal places on Earth, we are assured that it has been checked afresh and that this latest edition is to be regarded as the most accurate and reliable. This assurance, however, is a standing item, and in this volume, as in its predecessors, it takes no long search to see for oneself that the list is edited very carelessly. Thus, for example, we find the latitude of Ofen $32^{\prime\prime}$ and that of Göttingen $24^{\prime} 26^{\prime\prime}$ too high, that of Königsberg $38^{\prime\prime}$ too low, and that of Mannheim $5^{\prime\prime}$ too high. For the first and third of these places, points other than the present observatories may have been taken as the basis. This, at least, ought not to have been the case. Among the additions, we touch here only on the original papers, passing over in silence the lengthy extracts from other books and papers, which are very numerous in this volume too. First come the valuable tables for Vesta by \textsc{Daussy}, which are based on the elements and perturbation formulas printed in the volume for 1818. Next comes an instructive paper by \textsc{Laplace} on the apparatus for determining the length of the seconds pendulum. He examines in particular the effect of the knife edge on which the pendulum swings being a portion of a small cylindrical surface instead of a mathematical line in the strict sense. The excellent experiments of \textsc{Borda} on this subject deserved such subtle consideration. --- On determining the perpendicular to the terrestrial meridian and on various other problems relating to it, by \textsc{Puissant}. In our view, the entire approach taken to these subjects so far is still not the right one. Only once they have been considered from new points of view (which has not happened here) can we hope to combine completeness and precision with simplicity and flexibility in the computations. It seems all the more desirable for geometers to turn their attention to this since several governments are currently arranging large-scale surveys which, carried out with the best means available, give reason to hope for new and important insights into the shape of the Earth. According to a report given here by Mr.\ \textsc{Puissant}, the French government has also decided on a new triangulation, which is to be tied to the meridian line of Dunkirk and to the perpendicular from Brest to Strasbourg and extended over the whole kingdom. --- On the elliptical orbit of the comet of 1783 and its resemblance to the orbit of the comet of 1793, by \textsc{Burckhardt}. The poor agreement of the observations of the comet of 1783 with the parabolic elements tried by various astronomers prompted Mr.\ \textsc{Burckhardt} to compute this orbit on the assumption that it was elliptical. Mr.\ \textsc{Burckhardt} obtained an ellipse with a period of $5\tfrac{1}{2}$ years, which represents the observations far better. Even an ellipse with a period of 10 years still gave quite good agreement. Since these elements bear some resemblance to those of the second comet of 1793, it seemed conceivable that the two comets were identical, which is why \SourceLeaf{615}Mr.\ \textsc{Burckhardt} also subjected the observations of the comet of 1793, which had not yet been printed, to a new calculation. Unfortunately, these observations are rather inaccurate. It is scarcely possible to form a definite judgement from the results given here, especially as misprints have probably crept in and their corrections cannot be guessed (the longitude of the node, which \textsc{Saron} had found to be $83^{\circ}\,55^{\prime}$ for a parabolic orbit, is given by Mr.\ \textsc{Burckhardt} as $359^{\prime}\,4^{\prime}\,48^{\prime\prime}$ (sic) for one of the elliptical orbits and omitted altogether for a second elliptical orbit). Even so, Mr.\ \textsc{Burckhardt} deserves thanks for drawing astronomers’ attention to this comet and for making the observations of it by \textsc{Messier} known here for the first time. --- Extract from a letter from Mr. \textsc{Schumacher} to Mr. \textsc{Delambre}. The differences between \textsc{Tycho}'s and \textsc{Picard}'s determinations of azimuth on the island of Hueen are satisfactorily explained here on the basis of a paper by \textsc{Augustin}. The Helsingborg tower that \textsc{Picard} had observed was the wrong one, built only after \textsc{Tycho}'s time. Moreover, with imperfect instruments, \textsc{Tycho} had at first laid out his meridian lines with an error of a quarter of a degree, an error which, according to the Historia Coelestis, he himself had already noticed and corrected a few years later. --- On a paper by Mr. \textsc{Littrow} on the thermometric correction of refraction. Mr. \textsc{Delambre} defends at great length here his own table, which Mr. \textsc{Littrow} had criticized as inaccurate. Yet although this defence takes up 10 pages, one still does not find it clearly stated just what Mr. \textsc{Littrow}'s mistake was. Mr. \textsc{Littrow} had hastily assumed that if the density of air, taken as unity at the freezing point, is expressed for a temperature of $\alpha$ degrees above that point by the formula
\[
\frac{1}{1+0.0046875\,\alpha}
\]
 then the \emph{same} formula remains valid when the density at $8^{\circ}$ is taken as unity and $\alpha$ then denotes the thermometer reading above $8^{\circ}$. That assumption is plainly incorrect. --- On a new means of regulating the duration of pendulum oscillations, by Mr. \textsc{Prony}. The pendulum rod is extended slightly upward. A very thin, short crossbar is fastened to it by friction so that it can turn in a plane perpendicular to the pendulum rod. The crossbar carries a small platinum sphere at each end. Clearly, the moment of inertia of this pendulum about the axis of oscillation is smallest when the crossbar is parallel to that axis and greatest when the two are at right angles to each other. The oscillations will therefore be fastest in the first case and slowest in the other. With suitably chosen dimensions for the apparatus, this allows very fine adjustment, with the appreciable advantage that the rate can be corrected without stopping the clock. --- On several observations of the planet Uranus found among \textsc{Flamstead}'s stars, by Mr. \textsc{Burckhardt}. Quite by chance, in the course of other searches, Mr. \textsc{Burckhardt} found another \emph{five} observations of Uranus in \textsc{Flamstead}'s Historia Coelestis (1712 March 22; 1715 Feb. 21. 22. 25 and April 18, all Old Style). This discovery is all the more unexpected because all astronomers thought Mr. \textsc{Bode}'s investigation had exhausted the subject, and all the more valuable because the observations from 1715 provide a very good determination of the opposition, whereas the isolated observation from 1690 may still be subject to uncertainty. \textsc{Flamstead} thus observed the planet unknowingly no fewer than six times, and he himself could not possibly have missed the discovery if he had been in the habit of always reviewing his observations immediately on the spot, even if only cursorily, and comparing them with one another. --- On the small equations in Jupiter's motion, by \emph{the very same author}. Mr. \textsc{Burckhardt} gives the numerical values of several equations that \textsc{Laplace} omitted, ranging from the \SourceLeaf{616}second to the sixth order. Some are nevertheless of some significance. Since the corresponding equations omitted in the theory of Saturn's motion must be considerably larger still, it might well be that this circumstance contributed to the striking difference that, as is well known, arose in determining Jupiter's mass from the motion of Saturn and from that of Pallas. --- By \emph{the same author}, remarks on various fixed stars. --- Observations of comets at the Royal Observatory in Paris from 1811---1815 (most already printed elsewhere), together with elements derived from them by Mr. \textsc{Nicollet}. --- Application of the calculus of probabilities to geodetic operations, by \textsc{Laplace}. The calculus of probabilities applies wherever more has been observed than is strictly necessary, provided the observations lack absolute precision. It shows how best to combine the observations and how to determine the relative reliability of the results. Mr. \textsc{Laplace} considers here the case in which two points on the surface of a sphere are joined by a network of triangles, all the angles in the triangles have been observed, and \emph{two} baselines have been measured, one at the beginning and the other at the end of the network. The angle measurements are treated as subject to errors and the baseline as error-free. The quantities sought are the length of the arc joining the two points and the angles it makes with the first and last sides in the network of triangles. It is clear that this is only a very particular problem and that it by no means exhausts the application of probability theory to higher geodesy.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Bode’s astronomical yearbook for 1821}{en-bode1821}
\clearpage
\fancyhead[L]{\small ASTRONOMICAL YEARBOOK.}
\hypertarget{native-616-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 80. Pages $793\;\therefore\;800$. 20 May 1819.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year {\upshape 1821}, together with a collection of the latest papers, observations, and reports pertaining to the astronomical sciences. Calculated and published by} Dr. J. E. \textsc{Bode}, \emph{Royal Astronomer, etc.} Berlin 1818. Available from the author and on commission through Ferd. Dümmler. 250 pages in octavo, with one copperplate.

\begingroup\brokenpenalty=10000\relax
Since the arrangement of the astronomical calendar has remained unchanged, we need only review the accompanying papers. The first, by Prof. \textsc{Degen} in Copenhagen, deals with \textsc{Kepler}'s problem and develops the coefficients in the series for the equation of the center two orders further than the paper on the same problem by \textsc{Schubert} in the preceding volume. We refer here to the remarks we made in our notice of the latter. --- Observed eclipses of satellites, occultations of stars, and planetary oppositions by Prof. \textsc{Bürg} at the Vienna Observatory. --- Observed solstices in the years 1812---1817 at the Turin Observatory by \textsc{Plana}. These observations, too, made with a \textsc{Reichenbach} repeating circle with an upright column, 18 inches in diameter, give an obliquity of the ecliptic from the winter solstices that is 4 seconds of arc smaller than that from the summer solstices. When the editor says in a note that this highly remarkable phenomenon has already been investigated and explained by astronomers and physicists, and asserts still more definitely on p. 197 that \textsc{Bessel} eliminated it \emph{by means of an improved refraction table}, he is mistaken, for applying \textsc{Bessel}'s refraction table by no means removes the difference. If anything, the difference turns out to be a little greater than when other refraction tables are used. --- Observed planetary oppositions at Kremsmünster by \textsc{Derflinger}. --- On various astronomical \SourceLeaf{617}subjects by \textsc{Littrow}. For brevity we confine ourselves here to a few remarks on the results that Mr. \textsc{Littrow} drew from the Königsberg observations. Reprinted here is the list, previously published in the Zeitschrift für Astronomie, of the polar distances of 23 fixed stars that Mr. \textsc{Littrow} derived from the Königsberg observations. As is well known, these polar distances are all several seconds of arc greater than those that \textsc{Piazzi}, \textsc{Oriani}, and \textsc{Pond} derived in close agreement from their observations. It is to be hoped that the source of this striking difference will in time be discovered and made to yield lessons for practical astronomy. Yet however much we recognize the exceptional care with which the excellent Königsberg astronomer determined the division errors of his circle, Mr. \textsc{Littrow}'s judgment that the Königsberg observations, above all others, are to be declared entirely free of all constant errors seems to us too hasty and venturesome. Mr. \textsc{Littrow} further presents here the differences in right ascension that he derived from the first two annual volumes of the Königsberg observations for the 36 fundamental stars of \textsc{Maskelyne}, together with the weights and probable errors to be assigned to these determinations. If these determinations really had the reliability attributed to them here, there is no doubt that they would far surpass anything we have hitherto had of this kind. Yet it is precisely this unprecedented accuracy, which with the means hitherto available one could otherwise achieve only through observations spanning a generation and which is claimed to have been attained from two years of observations, that makes a more rigorous examination all the more necessary, since this subject is of the utmost importance for practical astronomy. The latest issue of the Zeitschrift für Astronomie, in which Mr. \textsc{Littrow} gives a fuller account of his procedure, provides the means for this examination. We see from it that Mr. \textsc{Littrow}'s treatment of the observations is itself at variance with the spirit of the method of least squares and, what is much more important, that his determination of the weight of the results runs entirely counter to that spirit in several essential respects and is therefore illusory. Mr. \textsc{Littrow} sets (Zeitschrift für Astronomie, vol. 6, p. 23) the weight of the determination of the difference in right ascension between two stars, from their differences in right ascension with a third, when the latter determinations have weights $p$ and $q$, $=\dfrac{4pq}{p+q}$, which is incorrect. The correct formula is only $\dfrac{pq}{p+q}$. This alone would already reduce the weights of his final results to nearly a quarter of their purported value. Yet still more consequential is the circumstance that Mr. \textsc{Littrow} overlooked, that the combination of the partial results into a final result and the determination of the weight of the latter are valid only on the assumption that the former must all be entirely independent of one another, which is by no means the case here. This reduces Mr. \textsc{Littrow}'s large numbers so much that, e.\,g., the determination of the difference in right ascension between $\gamma$ in Pegasus and $\alpha$ in Cygnus, which is claimed to have the weight of 1507 individual comparisons, would scarcely retain much more than the weight of 40 individual comparisons. Some other aspects of Mr. \textsc{Littrow}'s calculation might also give rise to objections, which we must pass over here for brevity. --- Opposition of Pallas in 1816, and other astronomical observations in 1817 by \textsc{David} and \textsc{Bittner} at the Prague Observatory. We give here only a few remarks on the zenith distances of the Sun and of fixed stars observed with a 12-inch \textsc{Reichenbach} repeating circle. Observations of this kind also appeared in several earlier volumes of the Yearbook. It would have been desirable to present these observations in a more tabular form, which would make it easier to see what conclusions might be drawn from them. Mr. \textsc{David} is in the habit of comparing the observed zenith distance with the one he calculates from the altitude of the pole, assumed known, and the celestial body's declination \SourceLeaf{618}taken from star catalogues or the solar tables. He regards the difference as the observed refraction and the departure of that observed refraction from the tabulated refraction as a correction to the latter. We cannot approve of this procedure. As far as we know, Mr. \textsc{David} determined the altitude of the pole at Prague by \textsc{Hell}'s method, using stars that culminate at nearly the same altitude to the north and south and whose declinations he takes from the star catalogues. The method is good, but only for observatories and instruments of lesser rank. Anyone undertaking so extremely delicate a task as improving the refraction tables must first establish the altitude of the pole on their own and independently of determinations by others. What Mr. \textsc{David} regards as errors in the refraction tables arose from the combined effect of the error in the altitude of the pole, errors in the declinations, errors in the instrument, errors in the observations, errors in the reductions for aberration and in the other reductions, and perhaps, to a very small extent, errors in the refraction tables. A few isolated observations are insufficient to separate these errors from one another. What is required is a series of observations carried out systematically with the best instruments over a period of years and put to systematic use. Mr. \textsc{David} believes that even if one were to doubt the absolute accuracy of the distances themselves, the influence of refractions that vary with changes in temperature would still be apparent in the observed zenith distances in relation to one another. Yet these changes are already taken into account when the tables themselves are applied. It has been proved theoretically that, however the density of the layers of air may change, at such moderate zenith distances refraction depends solely on the density of the lowest layer of air, provided that all the layers are horizontal. There is no doubt that this assumption is not always strictly true. Instead of a refraction that follows changes in temperature, what results \emph{from that} is an irregular refraction that defies calculation. Its adverse effects can be overcome only by making frequent observations and by excluding those in which the celestial bodies gave particularly unsteady images. We therefore see in the differences mentioned only the workings of the unavoidable irregularities in the observations. It also struck us that Mr. \textsc{David} always reduces the zenith distances observed with the crystal cube (prism) by $1^{\prime\prime}$. We cannot approve of this purported correction, since we find nothing in the nature of the instrument to justify assuming a constant error for all zenith distances. --- Also from the same observatory, observations of Jupiter, Uranus, Saturn, and Ceres. --- Comet of 1 November 1817, discovered by Dr. \textsc{Olbers} but observed only once. --- Observations of the (first) comet of 1818 by Dr. \textsc{Olbers}. --- On some remarkable regions of the Milky Way, by Dr. \textsc{Herschel} (excerpt from the Philosoph. Transact.). --- Observations of planetary oppositions, etc., in Vilna by \textsc{Sniadecki}. --- Observations and determinations of the orbit of the first comet of 1818, by \textsc{Enke}. What is remarkable about this comet is its faintness, which increased when, according to the calculation, its light (whether regarded as its own or as borrowed) should still have been increasing. The comet probably underwent considerable internal changes during the period when it was visible. --- Observed eclipses of satellites, occultations of stars, and sunspots in 1817, by \textsc{Hallashka} in Prague. --- Formulas by \textsc{Bessel} for calculating the position of a celestial body from observed alignments with four stars. The formulas are based essentially on first determining where the two great circles containing the two known pairs of stars intersect the equator (or the ecliptic), although the solution is given an elegant, purely analytical form. --- Observations by the same astronomer of planetary oppositions, stellar occultations, solstices, and the Pole Star in 1817. --- Extract from the astronomical observations at the Berlin Observatory in the same year. --- Determination of the altitude of the celestial pole at Kraków. With \SourceLeaf{619}a repeating theodolite by \textsc{Reichenbach}, Mr. \textsc{Lorenz}, a district commissioner, found $50^{\circ}\,3^{\prime}\,57^{\prime\prime}7$ from observations of the North Star and $50^{\circ}\,3^{\prime}\,50^{\prime\prime}$ from observations of the Sun. Mr. \textsc{Sniadecky}'s earlier determination agrees very closely with the mean. Later, \textsc{Littrow} reduced that determination by $17^{\prime\prime}$, apparently without justification, judging by the new observations. --- On the accuracy of astronomical observations and calculations. This essay aims to show how very much harder it is nowadays to make new advances in astronomy than it was formerly, when so much less was demanded of the astronomer in observing and calculating. One might envy the position of the earlier astronomers, says the author. They could observe and calculate the motions of the heavens with far less effort, since no great accuracy, let alone the greatest accuracy, could yet be expected, and they nevertheless won fame among their contemporaries and with posterity, and so on. True as this is when we consider the achievements of earlier astronomers from \emph{our} point of view, we must also bear in mind how unwieldy and imperfect their instruments were, how laborious their methods of observation were, and how little their methods of calculation had developed. Giving this due consideration, one may well doubt that \textsc{Tycho}, for example, attained his well-deserved renown as a practical astronomer any more easily than \textsc{Piazzi}. One could still raise a number of objections to particular remarks in this essay about present-day practical astronomy. After calculating, for example, that on a circle with a radius of 12 inches a mark one hundredth of a line thick already covers more than 14 arcseconds, the author asks, “Could a human hand still manage to divide a duodecimal line into 100 distinguishable marks or dots?” But there is no requirement actually to divide the decimal line with 100 marks. The foremost instrument makers can make the divisions in whatever number is suitable, with such accuracy that the errors amount to \emph{much} less than one hundredth of a line, as the masterpieces of \textsc{Reichenbach}, \textsc{Repsold}, and \textsc{Troughton} demonstrate \emph{in practice}. --- New elements of Juno's orbit, observations of this planet and of the Sun, and other astronomical reports by \textsc{Nicolai}. The reports mention the \textsc{Repsold} circle at the observatory here, but the diameter of this instrument, given as 5 feet perhaps through a printing error, should be corrected to $3\tfrac{1}{2}$ Paris feet. --- Observation of the lunar eclipse of 20 April 1818 in Dresden. --- Right ascensions of 35 of the principal stars for 1818, according to \textsc{Maskelyne}'s last observations, from the Nautical Almanac for 1820. (We note here that the Nautical Almanac for 1821 contains a still more extensive catalogue based on \textsc{Pond}'s observations with the new transit telescope.) Observations of the apparent magnitude of various stars from the years 1704---1709 (from the papers left by the Berlin astronomer \textsc{Gottfr. Kirch}). --- On the \textsc{Repsold} meridian circle, together with various astronomical observations by \textsc{Gauss}. --- Observations of the solar eclipse of 5 May 1818 by \textsc{Struve}. --- Observation of the opposition of Vesta in 1818 by \textsc{Enke}. --- Further, ephemerides for Vesta, Juno, and Pallas by \textsc{Enke}, \textsc{Posselt}, \textsc{Nicolai}, and \textsc{Dirksen}. --- Space does not permit us to list the remaining shorter articles and notes individually here.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Connaissance des tems for 1821}{en-connaissance1821}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\SourceLeaf{620}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 191. Pages 1905..1910. 29 November 1819.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\noindent\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an {\upshape 1821}. Publiée par le bureau des longitudes.} Paris 1818. Published by the widow Courcier. 336 pages in large octavo.

\begingroup\brokenpenalty=10000\relax
The appendix to the present volume of the Connaissance des tems stands out in particular for several substantial papers by France’s foremost geometers. First come the results of a theoretical investigation of the libration of the Moon by \textsc{Poisson}. More recent observations of the lunar spot Manilius by \textsc{Bouvard} are also mentioned here, and are said to give the inclination of the lunar equator as $1^{\circ}\,27^{\prime}\,40^{\prime\prime}$ (\textsc{Tobias Mayer} had found $1^{\circ}\,29^{\prime}$ in 1749 from observations of the same spot). It would undoubtedly be highly desirable to make more observations of this kind. --- New method for determining cometary orbits, by \textsc{Lagrange}. This paper had already appeared in German in the Berliner astronomisches Jahrbuch for 1783. The method requires six complete observations, which must be close together in pairs. If the orientation of the orbital plane is known, the heliocentric position can be derived from the geocentric position, and two heliocentric positions close to each other are known to give a very simple determination of half the parameter. It is therefore clear that each pair of nearby geocentric positions gives an equation of condition relating the inclination of the orbit, the longitude of the ascending node, and half the parameter. Thus the six complete observations give three such equations of condition, and eliminating two of the unknown quantities finally leads to an equation of the seventh degree. Given the present state of this branch of astronomical computation, there will be no occasion to use this method. --- On the rotation of the Earth, by \textsc{Laplace}. This paper contains several interesting developments concerning the free axis of rotation of the body of the Earth, insofar as the body is covered by a liquid that is in equilibrium at its own surface, and concerning the change in the position of that axis caused by the attraction of the Moon and the Sun. --- The paper that follows, by \textsc{Poisson}, on the precession of the equinoxes likewise treats this last subject in a similar way, with the elegance of exposition one has come to expect from this excellent geometer. --- On the influence of the great equation of Jupiter and Saturn on the motion of the bodies of the solar system, by \textsc{Laplace}. This influence is found to be appreciable only in the satellites of those planets themselves. There it appears as an inequality of much the same form as the great equations themselves. For Jupiter’s fourth satellite, \textsc{Laplace} finds a maximum value of 14 seconds. --- Geographical position of a large number of points in the Mediterranean, determined in the years 1816 and 1817 by frigate captain \textsc{Gauttier}. --- On the law of gravity when the terrestrial spheroid is assumed to be homogeneous and of the same density as the sea, by \textsc{Laplace}. It is remarkable that under this assumption, which admittedly does not hold in nature, gravity at the surface of the Earth, whether at sea, on an island, or on the mainland, becomes independent of the shape of the land rising above the sea. --- According to a later remark by the author, this result is independent of the assumption that the terrestrial spheroid has the \emph{same} density as the sea, and presupposes \emph{only} that the density of the spheroid is uniform. And since the formula obtained for gravity gives an appreciably smaller increase from the equator to the pole than the observed behavior of pendulum oscillations indicates, this proves that the density of the Earth, \SourceLeaf{621}from the surface toward the center, increases. Indeed, this increase in density must extend to a considerable depth. --- On the positions of the fixed stars for which lunar distances are given in the ephemerides, by \textsc{Bouvard}. From the \textsc{Bessel}-\textsc{Bradley} catalogue for 1755 and the \textsc{Piazzi} catalogue for 1800 (with the right ascensions in the latter, however, slightly altered, as stated, on the basis of observations made in Paris), the positions are carried forward to the year 1830. This reduction, however, does not seem to have been calculated accurately throughout. --- Investigations on four earlier comets, by \textsc{Burckhardt}. For the second comet of 1766, Mr. \textsc{Burckhardt} takes into account the observations made by \textsc{Lanux} on the island of Bourbon and finds an elliptical orbit with a period of 5 years. The motions of the comets of 1774, 1723, 1729 are better represented by hyperbolic orbits than by parabolic ones. --- By the same astronomer, a table for determining the time in parabolic motion from two distances from the Sun and the angle between them. Also, critical remarks on various stars observed only once by \textsc{Bradley}. --- On the English expedition to the North Pole. --- Extract from the account of Captain \textsc{Tuckey}'s expedition to explore the river Zaire. --- On the shape of the Earth and the law of gravity at its surface, by \textsc{Laplace}. The text printed here gives an overview of the main results of a paper that the author read before the Royal Academy. We have a complete printed copy of the paper before us. It treats the problem more fully and more naturally than it has ever been treated before. The novelty and fruitfulness of the methods it uses, together with the importance of the results for geology, make it one of this great geometer's finest works. --- Extract from a letter from Mr. W. \textsc{Lambton} to Mr. \textsc{Delambre} concerning the East Indian arc measurement, which at the time (in September 1817) already covered a meridian arc of nearly 10 degrees and was still being extended. Mr. \textsc{Lambton} gives the latitude of the southern endpoint Runnä as $8^{\circ}\,9^{\prime}\,38^{\prime\prime}4$, that of the northern endpoint Darumgedda as $18^{\circ}\,3^{\prime}\,23^{\prime\prime}26$, and the length of the arc as 598610 fathoms at $62^{\circ}$ Fahrenheit. By comparison with the French arc measurement, he finds a flattening of $\frac{1}{309.5}$, from the English one $\frac{1}{313.54}$, from the Swedish one $\frac{1}{307.15}$; by contrast, when he compares the whole arc with the whole arc from Dünkirchen to Montjouy, he finds, using a formula by \textsc{Playfair}, $\frac{1}{355}$ (this marked discrepancy arises from an incorrect conversion of the French arc from toises to fathoms). --- Extract giving some determinations of positions in Sweden, from the papers of the Stockholm Academy. --- On the comet of 1818, by \textsc{Nicollet}. --- Extract from \textsc{Lemonnier}'s observing journal, which contains no fewer than 12 observations of Uranus, the first from 14 October 1750, the last from 18 December 1771. In 1769, over 8 days, from 15 to 23 January, this astronomer had unknowingly observed the planet 6 times, and one can hardly understand how he himself could have missed the discovery. Mr. \textsc{Bouvard}, who brings these observations to our attention, is working on new tables for Uranus. Still, given the condition of the instrument and the clock and the observer's lack of care, the observations themselves are of little value. --- On refraction at low altitudes, by \textsc{Groombridge}. This is a supplement to an earlier paper by this astronomer, in which he had given only the mean deviation from his tables for each individual star. Here the extreme differences are reported as well. This can help to some extent in judging how closely the observations agree with one another. Yet on the important question on which astronomers have so far been divided, whether it is appropriate to use the external thermometer or the internal thermometer or a mean of the two in the reduction, it would be desirable to publish all the individual observations. The observations of four solstices from 1816---\SourceLeaf{622}1818 are also included. Here the mean of the two determinations of the obliquity of the ecliptic at the two solar solstices does not differ appreciably from the mean for the two winter solstices, and the mean of them all gives, for the time of the autumnal equinox of 1817, a mean obliquity of $23^{\circ}\,27^{\prime}\,48^{\prime\prime}29$.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Piazzi’s Lezioni elementari di astronomia}{en-piazzi1820}
\clearpage
\fancyhead[L]{\small PIAZZI. LEZIONI DI ASTRONOMIA.}
\hypertarget{native-622-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 4. Pages 33..37. 6 January 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\noindent\emph{Lezioni elementari di astronomia ad uso del real osservatorio di Palermo. Palermo {\upshape 1817}. Dalla stamperia reale.} Volume I, 240 pages. Volume II, 446 pages. Small quarto.

\begingroup\brokenpenalty=10000\relax
In the preface, the author of this textbook, the renowned and distinguished \textsc{Piazzi}, explains that the book grew out of the lectures he had given at the Palermo Observatory and had not originally been intended for the public. He adds that the authorities responsible for public instruction ordered its publication at the students’ urgent request. One expects no substantive advance in the science itself from writings of this kind. The main thing is a clear, thorough organization of the exposition in keeping with its purpose. What the exposition requires in turn varies greatly with the students’ prior knowledge and aims. The requirements for mere amateurs differ from those for students trained in mathematics. They differ again for someone with the sensibility to revere science as one of the most perfect and noblest products of the human \emph{mind}, who takes nothing on trust but demands strict logical coherence throughout, and who prefers the finest exposition even if it requires more than the usual effort and ancillary knowledge. Finally, they differ again for someone who pursues only the lower aim of becoming proficient in observing and calculating celestial phenomena, to the extent that more limited mathematical training permits. The author does not explicitly say which class of students he actually intends the book for, but he does seem to have had chiefly the last class in mind. From an astronomer like \textsc{Piazzi}, who has rendered such great service to several branches of astronomy, one could moreover expect that even an elementary work of this kind was bound to contain many distinctive views, noteworthy remarks, and judgments. In this respect it is not without interest even for astronomers.

The author has divided his work into seven books. The first gives a general survey of celestial phenomena as far as rough observation alone can take us, without instruments or special mathematical knowledge. It therefore deals with the general diurnal motion, the points and circles adopted on the celestial sphere, the shape of the Earth, the distinction between fixed stars and planets, the Sun, the Moon, the planets and comets, the ecliptic and the other circles of the celestial sphere determined by it, the zodiac and constellations, the precession of the equinoxes, eclipses, and the first inequalities of the planets and their explanation by the Copernican system. The second book deals with the knowledge needed for the new astronomy. Here we find some material on solving spherical triangles and an overview of the principal astronomical instruments now in common use, such as telescopes, a plumb line, a spirit level, verniers, micrometers, a transit telescope, a clock, a full circle, a quadrant, a zenith sector, an equatorial, and repeating circles (\textsc{Piazzi} judges the last of these unfavorably, though he does seem to have somewhat exaggerated what can be said \SourceLeaf{623}against them and has indeed been said by others. Had he himself been required to observe with an instrument of this kind, says \textsc{Piazzi}, he would have accomplished \emph{not even a hundredth} of what he did). The book then deals with refraction, parallax, aberration and nutation insofar as the observations need to be corrected for them. It goes on to discuss time and the methods of determining it, and finally the observations used to determine the altitude of the pole, the obliquity of the ecliptic and the positions of celestial bodies relative to the equator and the ecliptic. The third book then deals exclusively with the fixed stars. It treats the calculation of precession, nutation and aberration in great detail, then considers the annual parallax of the fixed stars, their proper motion, the star catalogues and the peculiar features of the fixed stars. We cannot pass over a peculiar blunder in the determination of the magnitude of the annual precession. \textsc{Piazzi} subtracts from the observed annual change in the longitude of 15 fixed stars, which follows from comparing \textsc{Bradley}'s determination for 1755 with \textsc{Piazzi}'s own for 1805, both the effect of the displacement of the ecliptic and that of \emph{proper motion}. He then takes the mean of all the results (which, incidentally, vary greatly). This is plainly circular reasoning, since the proper motion of each star can be ascertained only by comparing the observed motion with the precession already assumed to be known. In a consistent calculation all the stars should have yielded one and the same result, namely the very result taken as the starting point for finding the proper motions.

The subject of the fourth book is the elliptical motion of the planets, drawn for the most part from the Theoria motus corporum coelestium, with all the proofs omitted, however.

The fifth book considers the celestial bodies of our solar system individually. It is remarkable how \textsc{Piazzi} discusses, on p. 182, the late \textsc{Schröter}'s determination of the rotation period of Venus. `Niente di meno non manca, chi non poco dubiti di tali scoperte, e le consideri come non molto dissimili dall' altra del satellite, che \textsc{Short} e qualche altro credeva di aver veduto intorno a quaesta pianeta. Una illusione ottica, un fenomeno non bene osservato, accompagnati da un poco di immaginazione, hanno talora fatto avanzare delle congetture, e sognare delle esseri, che ben presto son poi caduti in piena dimenticanza (Yet \textsc{Piazzi} seems to have forgotten here that on p. 46 of the first volume he himself had declared the existence of a satellite of Venus highly probable, a satellite in which hardly any other astronomer still believes). Likewise, on p. 230 he takes issue with the burning lunar volcanoes that some astronomers claimed to have seen.

The sixth book deals with eclipses, occultations of stars and transits of the inferior planets across the solar disc, and the seventh finally deals with comets. For determining their orbits, only the indirect method is given here, in the same extremely imperfect and, one might say, haphazard form that astronomers found to their astonishment in a well-known astronomy textbook published a few years ago.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Hallaschka’s Elementa eclipsium}{en-hallaschka1820}
\clearpage
\fancyhead[L]{\small HALLASCHKA. ELEMENTA ECLIPSIUM.}
\SourceLeaf{624}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 17. Pages 167..168. 29 January 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Elementa eclipsium quas patitur tellus, luna eam inter et solem versante, ab a. {\upshape 1816} usque ad a. {\upshape 1860}, ex tabulis astronomicis recentissime conditis et calculo parallactico deducta, typo ecliptico et tabulis projectionis geographicis collustraia, a} \textsc{Cassiano Hallaschka} Prague 1816. Typis Theophili Haase. 107 pages in quarto, with 20 copperplates.

\begingroup\brokenpenalty=10000\relax
By far the largest part of this work is taken up by a guide to the parallactic calculation and orthographic plotting of solar eclipses. The guide uses the solar eclipses of 1816 and 1818 as practical examples and gives the calculations for the former in full detail. For complete beginners, these instructions, based solely on the usual simple methods, may be of some use. With these readers in mind, however, the author should have taken somewhat greater care to present the preliminary directions clearly and accurately. On the last 18 pages the author also gives the principal circumstances of the eclipses visible in Brünn from 1818 to 1860, while the accompanying copperplates give a general representation of those eclipses for the whole Earth. Among them are three partial, five annular and four total eclipses. For the horizon of Brünn, the eclipse of 8 July 1842 is the greatest, and the magnitude of the eclipse there is 11 digits $13^{\prime}$. The drawing itself does not seem to have been made with the greatest care throughout. In the eclipse just mentioned, we find that the points at which it begins or ends at sunrise or sunset are drawn as a single continuous line, though they necessarily had to form two separate lines joined by the line of contact between the Sun’s southern limb and the Moon’s northern limb. The calculations were carried out using \textsc{Triesnecker}'s lunar tables in the Vienna Ephemerides for 1803 and manuscript solar tables by the same astronomer. The prime meridian is set, instead of the usual $20^{\circ}$, at $19^{\circ}\,53^{\prime}\,45^{\prime\prime}$ west of Paris.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Bode’s Yearbook for 1822}{en-bode1822}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMICAL YEARBOOK.}
\hypertarget{native-624-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 23. Pages 225..232. 7 February 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year {\upshape 1822}, together with a collection of the latest papers, observations, and reports pertaining to the astronomical sciences. Calculated and published by} Dr. J. E. \textsc{Bode}, \emph{Royal Astronomer, etc.} Berlin. Available from the author and on commission through F. Dümmler. 260 pages in octavo, with one copperplate.

\begingroup\rightskip=0pt plus 1em
Of the two solar and two lunar eclipses that occur in 1822, only one of the lunar eclipses is visible in Europe. The transit of Mercury on 5 November likewise cannot be observed in Europe. The arrangement of the yearbook has remained the same as in the preceding volumes. The only change is that, to make the work easier, the eclipses of Jupiter's satellites have been calculated using \textsc{Wargentin}'s tables, with \textsc{Delambre}'s tables occasionally used as a supplement for the first satellites alone.\par\endgroup

\begingroup\brokenpenalty=10000\relax
The first paper in the appendix is an attempt by Prof. \textsc{Buttmann} to establish the nomenclature of individual stars. This learned philologist \SourceLeaf{625}presents here a list of 80 star names, mostly borrowed from Arabic. Some were already in use or at least were not unknown, others had been corrected or reassigned, and still others had been newly coined (e.g., Clavus for $\beta$ in Taurus, Meion for $\varkappa$ in Orion, 
Sectatrix for $\beta$ in Auriga). Among astronomers, only a very small number of proper names for the fixed stars are \emph{actually in use} (about a dozen), and attempts by some to reintroduce older Arabic names have found no favor. Should one nevertheless wish to bring a greater number into use, the most practical course would probably be simply to retain \emph{without any alteration} the names that \textsc{Piazzi} included in his new star catalogue. Any arbitrary change could lead only to confusion in the nomenclature instead of improving it. --- Eclipses of Jupiter's satellites, occultations of stars, lunar eclipses, and oppositions of Vesta, Uranus, Jupiter, Saturn, and Pallas, observed in 1818 by Prof. \textsc{Bürg}. --- Algol's period of light variation determined from more recent observations, and calculation of its minimum light for 1820 to 1822, by Prof. \textsc{Wurm}. This study shows that the length of the period has undergone no perceptible change at all since the discovery of the star's variability. --- Astronomical observations at the Prague Observatory by Messrs. \textsc{David} and \textsc{Bittner}. --- Also by Prof. \textsc{Bürg}, observations of Juno and occultations of stars in 1819, together with astronomical reports. The defense presented here against an attack on or a misinterpretation of a newspaper article concerning one of the comets of 1818 (the attack or misinterpretation appeared in the Correspondance astronomique published in Genoa) prompts the wish that personal remarks may always be kept out of astronomical discussions. --- Occultations of stars and eclipses of Jupiter's satellites observed in Prague by Prof. \textsc{Hallaschka}. --- Earlier observations of Uranus by \textsc{Lemonnier} (see the 1819 volume, p. 1909). --- On the solar eclipse of 7 September 1820 for Germany and the adjoining countries, by Prof. \textsc{Littrow}. The beginning and end of the eclipse are given for 230 places in Germany and neighboring countries, as are the northern and southern boundary lines, defined by a number of points, of the zone within which the eclipse will appear annular. The greater part of Germany lies within this zone. The southern boundary passes near Aachen, Strasbourg, Freiburg, and Zurich, and the northern boundary near Schwerin, Wittenberg, and Tabor in Bohemia. It will be very desirable for the duration of the annular eclipse to be observed at a good many places, especially those near the boundaries, .for which all that is needed is a good telescope and a seconds clock. --- Observations of Vesta, Pallas, Uranus, Saturn, and Jupiter, and of the solar eclipse in 1818, at Wilna by Prof. \textsc{Sniadecky}. --- On the geographical longitude of the Berlin Observatory. This longitude was formerly always counted among those whose determinations varied widely. Since the observatory was equipped with better means of determining the time, however, the observations too have shown more satisfactory agreement. From 23 stellar occultations and 4 solar eclipses observed from 1802 to 1815, there follows a mean longitude of $44^{\mathrm{m}}10^{\mathrm{s}}5$ from Paris. --- Observed oppositions of Mars, Uranus, and Jupiter in 1817, 1818, and observations of the solar eclipse of 1818 and of \textsc{Enke}'s comet, by Mr. \textsc{Derflinger} in Kremsmünster. --- Observation of an occultation of Mars by the Moon, made in Vienna by Prof. \textsc{Bürg}. --- Astronomical observations at the Berlin Observatory in 1818. The hasty assertion made here needs correcting. It claims that determining the heliocentric position from a geocentric position observed near opposition becomes uncertain because of the smallness of the angles of the triangle, and that it is even preferable to base the determination on observations farther from opposition. --- Observations of a comet in 1818 and 1819 by Prof. \textsc{Bessel}, as well as planetary oppositions, a solar eclipse, and solstices. --- By Dr. \textsc{Olbers}, on the highly remarkable discovery \SourceLeaf{626} made by Prof. \textsc{Enke} and first announced in our pages (St. 28 u. 83 v. v. J. [S. 417 u.f. d. B.]), that one of the comets of 1805 was identical with one of the comets of 1818. Dr. \textsc{Olbers} added to this great discovery the equally important observation that the comet of 1795 was also very likely the same comet, and that the two comet observations published in the Connaissance des tems 1819 and dating from 1786 likewise pertain to that very comet. This distinguished astronomer also reports here his first observations of the comet that appeared in July of this year. --- The fine article that follows, by Prof. \textsc{Enke}, gives a detailed account of his work on that comet with a short orbital period and raises the probable conjecture by Dr. \textsc{Olbers} mentioned above to moral certainty. In mid-May 1822 this comet will again reach perihelion. Unfortunately, because of its position relative to the Earth, it will be extremely faint beforehand, so it will be difficult to observe it until then. After its passage through perihelion, on the other hand, it will be bright enough, but it will be too far south to become visible in Europe. It will then be easy to observe from the southern half of the globe, if only there are observers there. On occasions like this one, as on so many others, the need for a \emph{southern} observatory is keenly felt. On this occasion we feel compelled to express our deep conviction that, after the great support astronomy has received in Europe in recent times, no greater service could now be rendered to this science than by establishing a well-equipped observatory in the southern hemisphere, perhaps at the Cape of Good Hope, to be staffed by a perceptive, experienced, and active astronomer. --- By the same astronomer, observations of the comet of 1819 and elements of its orbit, as well as observations of Uranus, Saturn, Jupiter, Ceres, and Juno in 1818 and 1819. --- Solution by Prof. \textsc{Fischer} to the problem of finding the declination of a celestial body with a telescope alone, without an instrument for measuring angles (from the duration of a transit through the field of view in which entry and exit occur at the endpoints of a diameter). --- Geometrical motion of Ceres in 1819 and 1820, calculated by Dr. \textsc{Westphal}, and geocentric motion of Juno in 1820, calculated by Prof. \textsc{Nicolai}. --- Observations of the comet of July 1819 at the Berlin Observatory (running from 2 to 27 July). --- By Prof. \textsc{Nicolai}, observations of Juno at the Mannheim Observatory, and new orbital elements derived from these and from observations at Göttingen. Also, the first observations of the Pole Star with the restored three-footed \textsc{Reichenbach} repeating circle. These are in very close agreement and give the altitude of the pole at the Mannheim Observatory as $49^{\circ}\,29^{\prime}\,12^{\prime\prime}95$. Finally, observations and elements of the comet of 1819. --- The ensuing remarks by an unnamed author on using the spirit level and the plumb line to adjust astronomical instruments contain nothing new and show only that the way spirit levels are mounted on an instrument matters, that their sensitivity must suit their purpose, and that they require a careful observer. The proposal made here to use a plumb line suspended in a well to test whether the direction of gravity varies or remains constant would scarcely do more than demonstrate the \emph{impossibility of attaining absolute stability} in any setup of measuring apparatus. --- Extract from a letter from General von \textsc{Lindener} of Glatz. By a fortunate coincidence, the inferior conjunction of the comet that appeared in July of this year coincided with its passage through the ascending node on the morning of 26 June. It was therefore most welcome that this keen enthusiast for astronomy had indeed observed the Sun at that very time and could thus, by actual experience, \SourceLeaf{627} confirm what we could only have expected, given everything else we presently know, namely that, although the comet's diffuse body was certainly and exactly between the Earth and the Sun, not even the slightest trace of it was discerned on the solar disc. We recall reading in the newspapers that another observer in Vienna, who was also observing the Sun during the same hour, noticed nothing whatsoever out of the ordinary. --- Observations of this comet in the latter half of August by Dr. \textsc{Olbers}, as well as elements of its orbit by Mr. \textsc{Bouvard} and Mr. \textsc{Dirksen}. --- On the problem of finding the position of a celestial body from observed alignments, by Dr. \textsc{Olbers}. The Yearbook for 1821 contains a solution to this problem by \textsc{Bessel}. The form chosen by \textsc{Olbers} requires two fewer logarithms. It should be remembered, however, that the 20 logarithms required for this form are found at as many different locations, whereas the 22 needed for \textsc{Bessel}'s form need to be looked up at only 17 different locations. We also note that if the familiar auxiliary table for logarithms of sums and differences is used as well, one can manage with 18 logarithms at 16 locations, or with 20 logarithms at 14 locations. --- Observations of the comet of July 1819, a description of \textsc{Reichenbach}'s six-foot meridian telescope, and an observation of Jupiter's opposition and of the Pole Star, by Court Councillor \textsc{Gauss}. In connection with what is said here about the absolute reliability of the zenith distances, we draw attention to two misprints that completely distort the meaning. At the top of p. 239 [p. 427], for merklich read \emph{unmerklich}, and in the 5th line from the bottom, for doch kann ich schon glauben read \emph{doch kann ich schwer glauben}. --- Observations of the comet of July 1819 at the Kraków Observatory by Prof. \textsc{Leski}. --- List of the precise longitude and latitude of nine of the principal fixed stars for which lunar distances appear in the Nautical Almanac and in the Connoissance des tems, taken from the latter's volume for 1821 (see last year's Anz., p. 1907 [p. 615 of this volume]). --- Observations of a new comet made in Marseille, and elements of its orbit calculated by Prof. \textsc{Enke}. So far as is known, this comet was observed only in Marseille in June 1819, and it is quite remarkable that the observations can be represented much better by an ellipse with an orbital period of $2\frac{1}{2}$
years than by a parabola. --- Observations of the (other) comet of 1819 at the Greenwich Observatory, and parabolic elements derived from them by Mr. \textsc{Rumker}. --- The brief reports that follow at the end contain several more astronomical observations and notes, which cannot be listed individually here. The accompanying copperplate depicts the geocentric course of the comet of July 1819 and a projection of its true orbit, as well as projections of the orbits of \textsc{Enke}'s comet and of the other comet observed from November 1818 to January 1819.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Gerling’s eclipse calculations}{en-gerling1820}
\clearpage
\fancyhead[L]{\small GERLING. SOLAR ECLIPSE.}
\hypertarget{native-627-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 103. Pages 1025..1030. 26 June 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Göttingen. Concerning the great solar eclipse that will occur on 7 September of this year, Professor \textsc{Gerling} in Marburg, who had already discussed it eight years ago in his inaugural dissertation (see our Anzeigen, 1812, p. 1889 [p. 542 of this volume]), has, in a letter to Court Councillor \textsc{Gauss} dated 23 May, communicated the results of his repeated and extended investigations. Since this eclipse will appear annular in most of Germany and will long be the most remarkable phenomenon of its kind in these regions, we believe we can do many readers of these pages \SourceLeaf{628} a welcome service by publishing an excerpt from those communications.

The following positions of the Sun and Moon, taken from \textsc{Carlini}'s solar tables and \textsc{Bürg}'s lunar tables, served as the basis for the calculation:

7 September 1820. Paris mean time.

\begin{center}
\small\setlength{\tabcolsep}{2pt}

\end{center}

For the following individual locations, Professor \textsc{Gerling} has calculated the principal times of the phenomenon in advance to facilitate observations:

\begin{center}\small\setlength{\tabcolsep}{3pt}
%
\end{center}

The times here and in the following table are given in \emph{apparent solar time}.

\begin{center}\small\setlength{\tabcolsep}{3pt}
%
\end{center}

Here $P$ denotes the point on the solar limb where the Moon first encroaches at the beginning of the eclipse, counting degrees from the northernmost point (with respect to the vertical circle) \SourceLeaf{629} westward. $D$, by contrast, gives in seconds of arc the apparent distance between the centers of the Sun and the Moon at mid-eclipse. In all calculations the flattening is taken to be $\tfrac{1}{300}$.

The principal times of the eclipse for other places in Germany can be derived approximately from those given in the first table above for a nearby place by means of the following formulas. In these formulas, d$L$ denotes the difference in longitude between the two places in seconds of time, d$B$ the difference in latitude in seconds of arc, and d$Z$ the adjustment to be added to the values in the table. Take d$L$ to be positive if the place for which the times are sought lies east of the place chosen from the table, and d$B$ likewise to be positive if the former lies north of the latter.

For the beginning
\[
\mathrm{d}Z = +1.313\,\mathrm{d}L - 0.0296\,\mathrm{d}B
\]
For mid-eclipse
\[
\mathrm{d}Z = +1.242\,\mathrm{d}L - 0.0343\,\mathrm{d}B
\]
For the end
\[
\mathrm{d}Z = +1.118\,\mathrm{d}L - 0.0363\,\mathrm{d}B
\]

It is especially important to know the boundary lines of the zone within which the eclipse appears annular. Prof. \textsc{Gerling} has determined by calculation the following points on these boundary lines, with longitudes reckoned from Ferro.

\begin{center}
\begin{tabular}{c|c|c|c|c}
\shortstack{Apparent\\time in\\Paris.} & \multicolumn{2}{c|}{\shortstack{Contact of the\\southern limbs}} & \multicolumn{2}{c}{\shortstack{Contact of the\\northern limbs.}} \\
 & Latitude. & Longitude. & Latitude. & Longitude. \\
\hline
$2^{\mathrm u}\ 4^{\mathrm m}$ & & & $52^{\circ}\ 59^{\prime}$ & $22^{\circ}\ 43^{\prime}$ \\
6 & & & $52\ \ 15$ & $23\ \ 15$ \\
8 & $54^{\circ}\ 12^{\prime}$ & $28^{\circ}\ 50^{\prime}$ & $51\ \ 31$ & $23\ \ 46$ \\
10 & $53\ \ 26$ & $29\ \ 18$ & $50\ \ 47$ & $24\ \ 17$ \\
12 & $52\ \ 40$ & $29\ \ 47$ & $50\ \ \ 4$ & $24\ \ 48$ \\
14 & $51\ \ 55$ & $30\ \ 16$ & $49\ \ 21$ & $25\ \ 19$ \\
16 & $51\ \ 10$ & $30\ \ 46$ & $48\ \ 39$ & $25\ \ 49$ \\
18 & $50\ \ 26$ & $31\ \ 15$ & $47\ \ 57$ & $26\ \ 19$ \\
20 & $49\ \ 42$ & $31\ \ 45$ & $47\ \ 15$ & $26\ \ 49$ \\
22 & $48\ \ 58$ & $32\ \ 15$ & $46\ \ 34$ & $27\ \ 20$ \\
24 & $48\ \ 15$ & $32\ \ 46$ & $45\ \ 53$ & $27\ \ 50$ \\
26 & $47\ \ 32$ & $33\ \ 17$ & & \\
28 & $46\ \ 50$ & $33\ \ 49$ & & \\
\end{tabular}
\end{center}

If these points are joined by straight lines on a map, one encounters the following places, none of which is more than about $2\tfrac{1}{2}$ Meilen from the boundary lines. The places marked by a change of type lie closest to the boundary.

For contact of the \emph{southern} limbs: Heiligenhafen, Neustadt, Grevesmühlen, Wismar, Schwerin, Parchim, Grabow, \emph{Perleberg}, Werben, Havelberg, \emph{Arneburg}, Tangermünde, Rathenow, Genthin, Ziesar, Coswig, Wittenberg, \emph{Kemberg}, Düben, Torgau, Wurzen, Oschatz, Döbeln, \emph{Freiberg}, Seyda, Kommotau, \emph{Rakonitz}, Przibram, \emph{Teyn}, Budweis, \emph{Grazen}, \emph{Ips}, \emph{Oberndorf}, Tirnitz, Fürstenfeld etc.

For contact of the \emph{northern} limbs: Staveren, Medenblick, Harderwyk, Amersfort, \emph{Barneveld}, Arnheim, \emph{Nimwegen}, Cleve, Grave, \emph{Genep}, Geldern, \emph{Venloo}, Crefeld, Roermunde, \emph{Erkelens}, Jülich, \emph{Nidegen}, Münster-Eiffel, Aldenau, Mondheim, \emph{Zell}, Trarbach, Kirchberg, \emph{Oberstein}, Münchweiler, \SourceLeaf{630} Kaiserslautern, Bergzabern, Hagenau, \emph{Stollhofen}, Achern, Freydenstadt, Hornberg, Rottweil, Villingen, \emph{Geisingen}, Schaffhausen, \emph{Stein}, \emph{Frauenfeld}, Winterthur, Chur etc.

It is much to be desired that a great many observations be made near the boundary lines. They will be of value even if one simply records the observation site, whether or not a ring formed, and, if it did, how long it was visible. Since the task here is only to measure a very short interval, the lack of a seconds clock can, if necessary, be made good by counting the beats of an ordinary pocket watch or the oscillations of a heavy ball suspended from a thread, provided that in the first case the number of beats per minute is also reported and in the second case the length of the thread and the size of the ball are reported in some known unit of measure. Yet any such observation would have to be made with a good telescope if it is to be of value.

Since even at the places where the eclipse appears annular a full eighth of the solar disk remains uneclipsed, no great diminution in daylight is to be expected, much less that stars should become visible to the naked eye. For the benefit of those who might wish, during the greatest obscuration, to try to find with telescopes some of the fixed stars both nearest the Sun and brightest or to measure their distances from the lunar limb with good reflecting instruments, Prof. \textsc{Gerling} has added the following information, which may make it easier to find these stars.

\begin{center}
\begin{tabular}{lcc}
For Regulus & $P = 65\tfrac{3}{4}^{\circ}$ W., & $D = 17\tfrac{1}{2}^{\circ}$ \\
For $\varbeta$ in Leo & $P = 41\tfrac{3}{4}^{\circ}$ E., & $D = 13^{\circ}$ \\
For Spica & $P = 116^{\circ}$ E., & $D = 36\tfrac{1}{2}^{\circ}$. \\
\end{tabular}
\end{center}

Here $D$ denotes the distance of the star from the center of the Sun, and $P$ the angle that the great circle from the center of the Sun to the star makes with the great circle from the center of the Sun to the north pole. The figures are calculated for $2^{\mathrm u}\ 15^{\mathrm m}$ apparent time in Paris, but they can be used throughout Germany for the time of greatest obscuration.
\par\clearpage
%

%
\pdfbookmark[1]{Gauss on Bode’s Yearbook for 1823}{en-bode1823}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMICAL YEARBOOK.}
\hypertarget{native-630-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 5. Pages 41..48. 8 January 1821.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year \textup{1823}, with a collection of the latest papers, observations, and reports in the astronomical sciences. Calculated and published by} Dr. J. E. \textsc{Bode}, Royal Astronomer, etc. Berlin 1820. Available from the author and on commission through F. Dümmler. 252 pages in octavo, with one copperplate.

\begingroup\brokenpenalty=10000\baselineskip=13.2pt\relax
Each issue of the Astronomical Yearbook is now doubly welcome to astronomy enthusiasts. Since the astronomical journal edited by Messrs. \textsc{von Lindenau} and \textsc{Bohnenberger} ceased publication, the yearbook has provided the only forum for this science in Germany. The papers included in this volume are as follows. An essay on the physical nature of comets, especially on the comet tail, by Prof. \textsc{Fischer}. It is a pleasure to see here a compilation of what the most reliable observations and more refined views have taught us about this subject. There are, \SourceLeaf{631}however, still several objections to be made to a few individual claims. As is well known, astronomers are still divided over whether comets shine by their own light or by reflected sunlight. In an earlier paper, an astronomer who has made many distinguished contributions to the theory of comets covered virtually everything that can be said on the subject given the present state of our knowledge. The author takes the former view because the light of the smallest fixed stars penetrates even the denser parts of comet tails and, according to some observations, fixed stars are said to have been seen even through the nucleus. Yet he seems to be mistaken in inferring from this that the material of a comet cannot reflect sunlight to any appreciable degree and that the light by which we see comets must necessarily be entirely their own. That observation proves only that the material of a comet transmits far more light than it reflects. But given how very much fainter even the brightest comets appear than planetary disks, there is still no need to invoke light of the comets' own, even if only an extremely small fraction of the sunlight is reflected. In assuming that cometary masses contain substances that gravitate negatively toward the Sun, the author seems to have overlooked that the motions of such comets would then fail to follow \textsc{Kepler}'s laws exactly. Now, while we do not deny that one of \textsc{Kepler}'s laws might indeed be modified somewhat for cometary motion and that this point has never actually been investigated systematically for any comet, one can nevertheless infer from all the calculations made so far that any such modification is likely to be extremely small. --- Observations of the comet of 1819 at the Bogenhausen Observatory near Munich by Tax Councillor \textsc{Soldner}. --- Determinations of geographical positions in East Frisia by Prof. \textsc{Oltmanns}. --- On the longitude of Pisa from astronomical observations, by Prof. \textsc{Wurm}. This valuable investigation shows that the \emph{difference} between the longitude that \textsc{Inghirami} inferred from geodetic measurements and that inferred from astronomical observations cannot really prove anything, given the poor quality of the latter observations. --- By the same astronomer, contributions to geographical determinations of longitude from observations of the solar eclipses of 18 November 1816 and 4 May 1818. --- Astronomical observations at Wilna by Prof. \textsc{Sniadecky}, at Palermo by Mr. \textsc{Cacciatore} (concerning the comets of 1819), and at Prague by Professors \textsc{David} and \textsc{Bittner}. --- A little more about the great comet and its transit across the Sun, by Dr. \textsc{Olbers}. The observation already cited in the astronomical yearbook for 1822 was made by General \textsc{von Lindener}, who on 26 June 1819, in the hour when the comet was certain to be in front of the solar disk, saw the Sun entirely free of spots. It seemed to prove conclusively what was already highly probable, namely that the comet's tenuous mass could intercept far too little sunlight to cause the slightest dimming. Yet this incident shows in a remarkable way how easily errors can arise in such cases when no particularly close attention is paid. Several other observers did in fact see real sunspots on that same day, including Prof. \textsc{Schumacher}, then in Altona, and Prof. \textsc{Brandes} in Breslau. Mr. \textsc{von Lindener}'s observations therefore lose their force as evidence. For if he missed the actual sunspots, he was even less likely to notice the comet, even if it would have been discernible with more powerful instruments or closer attention. Indeed, two other observations might almost lead one to accept that latter possibility, were it not for certain circumstances that make the matter quite uncertain again. On that very day, during the hour when the comet stood in front of the Sun, Dr. \textsc{Gruithuisen} in Munich saw, besides two other ordinary sunspots, a very small one without a distinct boundary that he had not noticed on \SourceLeaf{632} earlier days. Dr. \textsc{Gruithuisen}, however, describes it as a \emph{black} point, and this comet could not, after all, have appeared \emph{like that}. We would therefore be more inclined to regard the phenomenon as an ordinary sunspot that had formed only shortly before and remained invisible in the weaker telescopes of Messrs. \textsc{Schumacher} and \textsc{Brandes}. Prof. \textsc{Wildt} in Hanover also noticed a very diffuse spot on the Sun at the same hour in the morning, but he himself is uncertain of the date, since he reported it only much later, relying solely on his memory. Under these circumstances the main question remains unsettled and may remain so for a long time, since conjunctions of this kind are extremely rare. --- The ephemeris of the Pole Star for all its upper culminations in 1821 will be very welcome to all practical astronomers who do not themselves own the short pamphlet by Messrs. \textsc{Struve} and \textsc{Walbeck} from which it is taken. It might well have deserved an extra page, however, so that the last decimal place would not have had to be omitted. --- Astronomical observations in Vienna by Prof. \textsc{Bürg}, in Prague by Prof. \textsc{Hallaschka}, and in Berlin by the editor. --- On the observed existence of a photosphere of Venus in 1820, by Privy Councillor \textsc{Pastorf}. In April of this year Mr. P. saw Venus (and later Jupiter as well) surrounded by a circular glow with a very sharply defined edge, which he regards as a sphere of light belonging to the planet itself. This phenomenon deserves closer investigation, since an optical illusion can so easily play a part in cases of this kind. In April Mr. \textsc{Pastorf} found that this glow, which resembles the night side of the Moon in earthshine, was 16 arcminutes across. In the phenomenon observed by Mr. \textsc{Pastorf} on 27 April, a small telescopic star entered at the upper part of the \emph{eastern} edge of Venus's sphere of light, remained invisible for \emph{a few minutes}, and then reappeared on the \emph{western side}. The fact that Venus advanced by only 3 arcseconds per minute on that day gives some reason for doubt. We leave it to our readers to judge Mr. \textsc{Pastorf}'s hypothesis that Venus might have a satellite that does not pass beyond the sphere of light and that, as Mr. \textsc{Pastorf} believes, would, if its diameter were only 3 arcseconds, always remain invisible to us in reflected sunlight, except when it appeared from time to time as a dark spot in front of Venus. --- Right ascensions of Saturn and Vesta in 1819 and of Pallas and Mars in 1820, observed with the meridian telescope of the Göttingen Observatory by Court Councillor \textsc{Gauss}. --- Description of the \textsc{Reichenbach} meridian circle installed at the Königsberg Observatory, by Prof. \textsc{Bessel}. --- Observations of the comet of 1819, together with stellar occultations, by Prof. \textsc{Struve}. --- Determination of the obliquity of the ecliptic with a \textsc{Reichenbach} meridian circle at Bogenhausen Observatory near Munich, by Mr. \textsc{Soldner}. The observations used for this purpose also determine the solar semidiameter, giving $16^{\prime}\,0^{\prime\prime}93$ at the mean distance. We note on this occasion that 271 wire crossings observed with the \textsc{Reichenbach} meridian telescope at the observatory here from January to July 1820 gave almost exactly the same semidiameter, namely $16^{\prime}\,1^{\prime\prime}01$. --- Astronomical observations at Kremsmünster by Mr. \textsc{Derflinger}. --- Observations of Juno, Pallas, Ceres, Mars and Uranus, and of the obliquity of the ecliptic, by Prof. \textsc{Nicolai} in Mannheim. The obliquity, determined with the three-footed \textsc{Reichenbach} repeating circle, comes out $6^{\prime\prime}$ smaller from the winter solstice than from the summer solstice. This result, together with the stellar declinations determined with the same instrument, confirms once again that each astronomical instrument must be treated as an individual when considering the effect of gravity on its parts. --- On the accuracy of observations with the meridian telescope, by Dr. \textsc{Walbeck}. Here the correct way to treat this \SourceLeaf{633} important subject is taught for the first time and applied to the excellent Dorpat observations. On p.\,186, line\,3 from the bottom, a misprint gives tang $\delta$ instead of sec $\delta$. --- Astronomical observations at Hamburg by Mr. \textsc{Rümker}. --- On the geographical position of Dresden, by Dr. \textsc{Raschig}. --- Astronomical remarks by the Rev. \textsc{Luthmer} in Hanover. --- On the true date of the night battle on the Halys, by Prof. \textsc{Oltmanns}. In this excellent paper, from which we regret to see all citations and notes omitted to save space, it is shown quite convincingly that the much-discussed solar eclipse that occurred during the famous battle can only have been the one on 30 September 609 BC. --- On the orbit of Pons's (\textsc{Enke}'s) comet, together with a calculation of its course on its next return in 1822, by Prof. \textsc{Enke}. The repeated and complete calculation of the perturbations this comet underwent from 1786--1819 gives a most satisfactory fit to the observations from the four apparitions to date. There is, however, a remarkable acceleration of its motion that the calculation cannot yet explain. The three revolutions from 1786--1795 yield an orbital period half a day longer, and the four revolutions from 1805--1819 one half a day shorter, than the three from 1795--1805. If the comet's next appearance yields a similar result, it will be possible to offer plausible conjectures about the cause of this phenomenon. To make it easier to find the comet again in 1822, when it will pass through perihelion on 24 or 25 May, Prof. \textsc{Enke} has very helpfully supplied a convenient ephemeris. Observing it in June and July will present no difficulties in the southern hemisphere. In Europe, however, it will be entirely invisible at that time because of its southerly position, and earlier its extreme faintness will make it very difficult, if not impossible, to detect. To leave nothing untried, we hope that the astronomer who has done so much for the study of this comet will extend the ephemeris, which begins on 25 February, a couple of months further back. Earlier, even though the comet will be fainter still, its high position in the sky on a dark night may offer a little more hope than when the comet is already so near the horizon by the end of twilight. --- For the smaller comet of 1819, Prof. \textsc{Enke} has also found an elliptical orbit with a period of only $5\tfrac{1}{2}$ years, which fits both the Marseille observations and the Milan observations that became known only later extremely well. --- By the same astronomer, the opposition of Vesta in 1819 and an ephemeris for the next apparition of this planet. --- Ephemerides for Juno and Pallas in 1821, by Prof. \textsc{Nicolai} and Mr. \textsc{von Staudt} in Göttingen. --- Astronomical observations in 1820 by Court Councillor \textsc{Gauss}. --- On determining geographical latitude by means of the Pole Star, by Prof. \textsc{Dirksen} in Berlin (analysis of a convenient table provided for this purpose by Prof. \textsc{Schumacher}). --- Further observations of stellar occultations, eclipses of Jupiter's satellites and the great solar eclipse of 7 September 1820 by Prof. \textsc{Rümker} in Hamburg, and of the last of these also by Prof. \textsc{Nicolai} and Mr. \textsc{von Heiligenstein} in Mannheim. --- Of the brief reports at the end of this volume, we also single out those on the new observatory built in Abo and on the arc measurement to be carried out in the Russian Baltic provinces. --- Besides the stellar occultations and the two lunar eclipses of 1823, the copperplate shows the calculated transit of the great comet of 1819 in front of the Sun, the observed geocentric motion of \textsc{Enke}'s comet in 1818 and 1819, and Venus with a spot observed by Mr. \textsc{Pastorff}.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Brambilla’s Milan Ephemerides for 1823}{en-brambilla1823}
\clearpage
\fancyhead[L]{\small BRAMBILLA. EFFEMERIDI ASTRONOMICHE.}
\SourceLeaf{634}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 64. pp. 633..637. 21 April 1823.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Effemeridi Astronomiche di Milano per l'anno \textup{1823} calcolate da} \textsc{Enrico Brambilla}. \emph{Con Appendice.} Milan, 1822. The ephemerides themselves comprise 112 pages, and the appendix 88 pages, in octavo.

\begingroup\baselineskip=12.5pt\relax
It has long been customary for the Milan ephemerides to include several essays whose value extends beyond the year of publication and which make the ephemerides interesting even to people who have no occasion to use the astronomical calendar.
All we need say about the calendar is that its commendable arrangement has remained unchanged. The appendix contains the following essays.

Geographical position of some mountains visible from Milan, by \textsc{Barnabas Oriani}.
Here this distinguished astronomer gives us a list of 49 points in northern Italy and Switzerland, with their latitudes and longitudes, their positions relative to Milan Cathedral, and their elevations above sea level.
These determinations are based for the most part on measurements that the Milan astronomers carried out in 1788---1791 by order of the Austrian government and in 1803---1806 by order of the Italian government.
The measurements did not extend as far as the sea, so the elevations were only relative. The barometric determination of Milan's elevation served as the basis for reducing them to sea level.
Some determinations in the list are based on recent surveys, which are described here in somewhat greater detail and are of particular interest.
The position of Monte Viso in Piedmont was determined by measurements taken from Turin and Milan. It lies 96380 toises (25 geographical miles) from Milan.
The elevation measurements taken from the two places agree best when terrestrial refraction is taken as 0.08 times the curvature of the terrestrial arc, and \textsc{Oriani} accordingly puts the elevation above sea level at 1968 toises.
The determination of the elevation of Monte Cimone in the Apennines near Lucca at 1112 toises is particularly noteworthy because it is based on direct measurement of the dip of the sea horizon for both the Mediterranean and the Adriatic. \textsc{Brioschi} carried out these measurements in 1817.
The elevation of Monte Rosa is put at 2385, that of Finsterarhorn at 2203, and that of the Simplon at 1805 toises. --- Report on the operations carried out in 1822 to determine the differences in longitude between several places in Italy by means of gunpowder signals on Monte Cimone, by \textsc{Francesco Carlini}.
Once the triangulations in France and the Austrian states have been completed and linked, they will furnish the measurement of a very large arc of the middle parallel, extending for about 24 degrees from the Atlantic Ocean to Orsova.
It is obvious how important these measurements, when combined with suitable astronomical operations, may become for a more complete knowledge of the figure of the Earth.
The terrain itself through which this arc runs is particularly favorable for the operations by which the difference in longitude between the endpoints must be determined. Along this stretch there are so many high mountains commanding an immensely wide view that a comparatively very small number of intermediate points will suffice.
An initial trial of this kind was already made in Sept. 1821, when the difference in longitude between the Milan observatory and the hospice on Mont Cenis was determined by means of gunpowder signals on Rocca Melone, which is 1792 toises high and 86000 toises from Milan.
Encouraged by the successful outcome of this trial, they wished to proceed to a
\SourceLeaf{635} more extensive connection.
To that end the French geographers put forward a bold plan. They thought that by using three intermediate points, namely the aforementioned Monte Viso, Monte Cero near Padua, and Monte Maggiore in Friuli, they could establish the connection between the east coast of the Adriatic Sea and Mont d'Or near Clermont in the middle of France in a single night.
They backed away from it, however, because they considered the difficulties too great.
It is still uncertain whether Monte Viso can be climbed at all, and still more uncertain whether one can stay on its highest, steep summit during the night.
And even supposing these difficulties could be overcome, they fear that at the enormous distance from Monte Cero (50 geogr. miles) the light of the gunpowder flashes would remain invisible even through the most powerful telescopes
(These remarks suggest that this immense plan has not yet been abandoned outright. From the stated heights of these two points and their distance apart, however, the reviewer finds that neither can possibly rise above the other's physical horizon. Were it not for this circumstance, the last two difficulties could be addressed by using large heliotropes).
They therefore decided for the time being on a more limited operation, having gunpowder signals given on Monte Cimone over several nights at the beginning of May 1822, to be observed from Monte Cero, in Milan, and at various other Italian observatories.
But unfavorable weather prevented these operations from succeeding in their main objective. The gunpowder signals were seen neither in Milan nor on Monte Cero.
They were observed, however, in Parma, Modena, Bologna and Florence. Yet the differences, in some cases considerable, between the results and the differences in longitude yielded by the geodetic operations seem to prove that the necessary precision in determining the time was lacking at some of these places.
What is particularly noteworthy, moreover, is that Mr.~\textsc{Carlini}, from his observations with an 18-inch \textsc{Reichenbach} repeating circle, found the altitude of the pole at Parma to be $22^{\prime\prime}6$ greater than that yielded by the geodetic connection with Milan.
Since similar anomalies had already appeared at several other places in northern Italy, it is difficult to doubt their reality, and it is much to be wished that all the principal triangles of the Austrian triangulations should soon be made known in full. --- The remaining articles in the appendix also contain the oppositions of Uranus observed by \textsc{Angelo Cesaris} in 1817 and 1818 and the oppositions of Jupiter and Saturn observed by the same astronomer in 1821. They also contain occultations of stars and eclipses of Jupiter's satellites observed by \textsc{Hallaschka} in Prague and his observations of the first comet of 1822. Finally, they contain the meteorological observations in Milan in 1820 by A. \textsc{Cesaris}.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauss on Bode’s Yearbook for 1826}{en-bode1826}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMICAL YEARBOOK.}
\hypertarget{native-635-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 2. pp. 17..24. 3 January 1824.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical Yearbook for the Year \textup{1826} together with a collection of the latest papers, observations and reports pertaining to the astronomical sciences. Calculated and published by} Dr. J. E. \textsc{Bode}, \emph{Royal Astronomer, etc.} Berlin 1823. Available from the author and on commission through Ferd. Dümmler. 256 pages in octavo, with one copperplate.

This volume opens the second set of fifty volumes in a series that has contributed greatly to the spread of astronomical knowledge in Germany and that we hope will long continue \SourceLeaf{636} under the guidance of its worthy editor. Among the celestial events of more general interest in 1826, we single out a total lunar eclipse (on 14 November), a partial solar eclipse (on 29 November) and an occultation of Saturn by the Moon (on 16 February).

The papers and reports in the appendix take up 168 pages. First, some results from the triangulation in the Kingdom of Hanover, by Court Councillor \textsc{Gauss}. This account first gives the geographical positions of 22 selected points as derived in the autumn of 1822 from the preliminary tie to \textsc{von Zach}'s baseline. We may add here that the tie since made to the baseline measured in Holstein by Mr. \textsc{Schumacher} does not alter these results appreciably. It merely reduces the more northerly latitudes by one tenth of an arcsecond. The three towers in Hildesheim that appear unnamed in this list can now be identified. The first is the Andreas tower, the second the Michaelis tower and the third the Jacobi tower. Next comes a summary of the terrestrial refractions inferred from reciprocal zenith distances along 28 lines of the triangulation network. The mean ratio of the curvature of the terrestrial arc to the total observed refraction is 1 to 0.1306. The measurements added in 1823 make the result a little smaller still, namely 1 to 0.1278. This result is considerably smaller than the ratio customarily assumed up to now, when half the refraction (usually, though not quite correctly, called simply refraction) was taken to be 0.08 times the curvature of the terrestrial arc. Yet this determination, in which light from a heliotrope served as the target in almost every observation and which includes so many long distances (the longest is $11\tfrac{1}{2}$ Meilen), seems to deserve more confidence than others in which sighting terrestrial targets in itself did not permit such accuracy in the observed zenith distances and in which, moreover, the distances were usually much shorter. These observations likewise show that the anomalies are always greatest at short distances, especially in the morning, around noon and in the early afternoon. According to the same observations, on sunny summer days in flat country and over shorter distances, light passing close above the ground usually undergoes negative refraction at these times. --- Contributions to the determination of geographical longitudes from observed solar eclipses and stellar occultations, by Prof. \textsc{Wurm}. --- Observations of planetary oppositions, eclipses of Jupiter's satellites and stellar occultations, made at the observatory in Wilna by Mr. \textsc{Sniadecky}. --- Various observations by Mr. \textsc{Rümker} in Paramatta. The most important of them, namely his observations of \textsc{Enke}'s comet in June 1822, have already been reported in no. 26 of this journal for 1823 [p. 442 of this volume]. --- The interesting article that follows, by Dr. \textsc{Olbers}, touches on the most sublime aspect of astronomy, namely the question of whether the universe has bounds or not. Aware of our inability to lift the veil that conceals this mystery, we are nevertheless glad to clear up doubts of the kind that might seem to put the assumption that the universe is infinite in conflict with the rest of our knowledge. One such doubt, at least about the infinite number of suns, is raised by the consideration that, if this number is assumed to be infinite, \emph{every} direction extending from the eye would meet a solar body somewhere, nearer or farther away, and the whole vault of the heavens would therefore appear in an unbroken blaze of sunlight. This inference is in itself perfectly correct. Yet a uniform brilliance would be possible only if space were absolutely transparent, so that light would lose none of its intensity in passing through it. But this assumption is wholly unproved and indeed highly improbable in itself. Dr. \textsc{Olbers} now shows that only a \SourceLeaf{637} comparatively slight degree of opacity need be assumed to remove the apparent contradiction between experience and an infinite number of suns. If the light is weakened by only $\frac{1}{800}$ on its way from Sirius to us, then a hollow sphere with a radius of 30000 times the distance to Sirius, with us at its centre and its entire inner surface radiating the brilliance of the sun, would appear to us only $\frac{1}{700000}$ as bright as the background sky on a clear night with a full moon and would therefore surely make no perceptible impression on our eyes. --- Catalogue of fixed stars by Mr. \textsc{Pond}, communicated by Prof. \textsc{Tralles}. The meaning of this catalogue and of the conclusion drawn from it is not entirely clear to us. --- Further reports on \textsc{Pons}'s (\textsc{Enke}'s) comet by Prof. \textsc{Enke}. The new observations of this celestial body in 1822 confirm the remarkable phenomenon already evident from the earlier observations, that alongside the changes in the orbital period that can be explained by planetary perturbations there is also a progressive decrease in that period, now amounting to a little over three hours from one revolution to the next. In this we probably have the first certain evidence of the actual existence of a resistance that comets experience as they move through space. It is to be hoped that this celestial body can be observed again in Europe as soon as its next approach to the sun in August 1825. At least the work of the calculator, who is as skilful as he is indefatigable, will leave no uncertainty at all as to where to look for it. --- Astronomical observations at the Prag observatory by Messrs. \textsc{David} and \textsc{Bittner}. Similar observations in Kremsmünster by Mr. \textsc{Derflinger} and in Prag by Mr. \textsc{Hallaschka}. --- Original observations of the third comet of 1822 by Dr. \textsc{Olbers}. --- Some mechanical investigations into the origins of comet tails by Dr. \textsc{Lehmann}. It should not surprise us that all attempts so far to explain this puzzling subject satisfactorily have met with no substantial success. We entirely lack observations precise enough to yield exact results on which to base rigorous calculations. We know little for certain about the nature of the forces at work, and treating the effects of forces assumed hypothetically with mathematical rigour presents very great difficulties. Mr. \textsc{Lehmann}'s attempt to explain comet tails solely by known forces, without invoking repulsive forces, still stays far too close to the surface of the problem (as do all the other attempted explanations) and adheres far too closely to inadequate notions in general for it to be possible, on this basis, even to judge whether an explanation along these lines is possible. Nevertheless, it is not without ingenious ideas, and it cannot be denied that the former criticism also applies to the attempts made so far using repulsive forces, whose necessity cannot yet be regarded as settled. --- Astronomical observations at the royal observatory in Berlin in 1822. --- A higher-magnification eyepiece attachment for achromatic telescopes, invented by Mr. W. \textsc{Kitchiner} in London. As far as one can gather from the very incomplete and unclear description, the invention consists merely in mounting the eyepiece lenses so that they can move relative to each other, thereby obtaining variable magnification. --- Observations and elements of the comet of September 1822 by Mr. \textsc{Rümker} in Paramatta. These observations extend to around the middle of November, considerably later than the European observations, and therefore deserve to be combined with them. Also, an observation by the same observer of the transit of Mercury on 5 November 1822. --- Determinations of geographical position in the Altmark and other borderlands by Mr. \textsc{Stöpel}, music director in Tangermünde. This valuable catalogue contains 134 determinations of position based on trigonometric measurements linked to the triangle side from Magdeburg to Hagelsberg in the great triangulation of \textsc{von Müffling}. We should have liked Mr. \textsc{Stöpel} also to have told us something about the means he used and his \SourceLeaf{638} method of observation, instead of merely referring us on that point to a provincial paper unknown elsewhere. --- Observation of the occultation of a star by Mars, by Prof. \textsc{Tralles}, all the more remarkable given the rarity of such phenomena. After emersion, the star did not become visible again until it was more than one planetary diameter away. It was very faint at first but then brightened rapidly. The telescope had an aperture of $3\tfrac{1}{2}$ inches. Mr. \textsc{Tralles} infers from this the existence of a substantial Martian atmosphere. --- On the photosphere of the planets discovered by Mr. G. R. \textsc{Pastorf}, by Mr. \textsc{Ritz}. Mr. \textsc{Ritz} explains this phenomenon by a double reflection between the objective lenses. The reviewer has always held the same view and has satisfied himself, by calculation using the actual dimensions of \textsc{Frauenhofer}'s telescopes, that the reflection in question must cause those telescopes to produce a phenomenon like the one observed. An essential condition for its occurrence is that the curvatures of the two surfaces facing one another must be \emph{nearly} equal, as is indeed the case in the design of \textsc{Frauenhofer}'s objectives. --- Remarks on the preceding subject by Judicial Commission Councillor \textsc{Kunovsky}. Mr. \textsc{Kunovsky} approves of the explanation offered by Mr. \textsc{Ritz}, whose paper appears to have been shared with him for inspection before printing. The reviewer admits, however, that Mr. \textsc{Kunovsky} seems to him to have misunderstood the spirit of the explanation, since almost everything he cites as confirmation, if one were entitled to regard it as established fact, would contradict that explanation or at least require a quite different explanation of its own. Mr. \textsc{Kunovsky} claims to have noticed the phenomenon with \emph{all} the telescopes he tested, although the English objectives are known to be constructed quite differently from \textsc{Frauenhofer}'s. He finds that with different telescopes the sphere of light is nearly proportional to the aperture of the objective. In the spirit of the explanation above, this holds only for \emph{one and the same} telescope insofar as the objective is allowed a larger aperture in one instance and a smaller one in another. If different telescopes had unequal dimensions that were proportional to one another in \emph{all} respects, the sphere of light would have to appear exactly the same size. Finally, when using much higher magnifications, Mr. \textsc{Kunovsky} saw Jupiter's sphere of light become much fainter, as it must, whereas the sphere of light of $\alpha$ in the Lyre is said to have lost scarcely any of its brightness at higher magnification, which again would be incompatible with the explanation above. The test of the purity of the glass in the objectives suggested by Mr. \textsc{Kunovsky} is, incidentally, very useful. --- A letter from Prof. \textsc{Bürg} supplies some results of his more recent investigations into lunar theory. --- Fragments toward the interpretation of Aratus, by Prof. \textsc{Schaubach}. --- Observation of the total lunar eclipse on 26 January 1823 and of the occultation of a star, by Mr. \textsc{Rümker} in Paramatta. --- Some observations at the Dorpat Observatory. --- Similar observations at the observatory in Krakau, by Prof. \textsc{Leski}. --- On astronomical refraction, by Prof. \textsc{Bessel}. --- Astronomical news from the Rev. \textsc{Luthmer} in Hannover. \textsc{Herschel}'s epitaph. --- New elements of Juno's orbit, by Prof. \textsc{Nicolai}. These are the very valuable results of a laborious calculation, based on quadratures, of the perturbations Jupiter has exerted on Juno's motion since 1804, and of a discussion of 15 oppositions observed since the discovery. The calculation represents those oppositions with great accuracy. Mr. \textsc{Nicolai} is inclined to attribute the small remaining discrepancies to a suspected inadequacy of \textsc{Newton}'s law of gravitation. Specifically, he considers it possible that at the same distance Jupiter exerts a different attraction on the Sun than on Juno. Such a hypothesis, which others too have already put forward, cannot of course be declared absolutely impossible. Yet it is highly improbable if only because it has been established as a fact that the Sun's attraction on all primary and secondary planets \SourceLeaf{639} is equally great, just as the most diverse bodies on the Earth's surface gravitate toward the Earth equally. In the reviewer's opinion, therefore, one should resort to an assumption so contrary to analogy only once decisive evidence exists for it, which is by no means the case so far. --- Stellar occultations observed at the Vienna Observatory by Prof. \textsc{Littrow}. --- List of 795 double stars from Mr. \textsc{Struve}'s Astr. Observations, volume 3. --- There are also a number of interesting things among the shorter astronomical notices and remarks, although there is still room for objections to several articles. For example, the reviewer does not quite see how the fact that the observed orbital periods of \textsc{Halley}'s comet differ much more \emph{from one another} than those of \textsc{Enke}'s comet is supposed to demonstrate the great advances in the art of observation and in calculation, undeniable though those advances in themselves are. Even the fact that the difference between the \emph{calculated} orbital period and the observed one was much greater for \textsc{Halley}'s comet than for \textsc{Enke}'s does little in itself to demonstrate advances in calculation, since the circumstances were so very different for the two comets.
%

%
\pdfbookmark[1]{Gauss’s vindication of Pasquich}{en-ehrenrettung}
\clearpage
\fancyhead[L]{\small PASQUICH. VINDICATION.}
\hypertarget{native-639-lower}{}
\expandafter\def\csname HistoricalNoteText35\endcsname{The collimation error of the Königsberg meridian circle amounts to nearly 2 degrees. Instrument makers usually fit their instruments with devices for eliminating collimation errors. The astronomer does not thank them for it. The fact that the reticle of some meridian circles can also be moved vertically should not be regarded as a virtue.\hfill G.}
\expandafter\def\csname HistoricalNoteText36\endcsname{For the first observation I relied on the hour angle, since the right ascension is evidently marred by a printing or writing error, and where it reads $357^{\circ}\,49^{\prime}\,14^{\prime\prime}5$ it should read $357^{\circ}\,49^{\prime}\,4^{\prime\prime}5$.}
\begin{center}\small Astronomische Nachrichten. Vol. III. No. 53. Pp. 77..84. 3 March 1824.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}
\begin{center}\emph{Vindication.}\end{center}

In one of the latest issues of the Correspondance Astronomique, which appears in Genoa, Professor \textsc{Pasquich} is accused of having fabricated the positions of the comet of 1821 printed in No. 2 of the Astr. Nachr., that is, of having calculated them from elements instead of deriving them from observations with the equatorial instrument, as \textsc{Pasquich} himself has stated he did. In support of this charge, the accuser does not claim that on the days for which the comet's positions were published, observations at the Ofen Observatory were either not made at all or made incorrectly. On the contrary, the accuser himself took part in the observations and himself produces some of the original observations from \textsc{Pasquich}'s own manuscript, authenticated by a notary. Nor does the accuser prove, or, strictly speaking, even claim, that the original observations, if correctly and fully reduced, would yield positions different from those published by \textsc{Pasquich}. On what grounds, then, one may ask, is an accusation founded in which a subordinate portrays his superior as guilty of the most dishonourable crime that can be laid to an astronomer's charge? Solely on the claim that the instrument had not been adjusted at all, that correct positions cannot be derived from observations with an unadjusted instrument, and that the positions published by \textsc{Pasquich}, whose accuracy Dr. \textsc{Ursin}'s calculation had immediately confirmed, must therefore have been dishonestly fabricated.

Astronomers need only this simple account, or a moderately attentive reading of the charge itself, to see that it is entirely without foundation. Every astronomer knows that positions derived from observations with an unadjusted instrument can be just as reliable as those derived from observations with a perfectly adjusted one. One determines by suitable observations the extent to which the instrument deviates from perfect adjustment and applies the resulting corrections to all other observations. Calculation is always the most precise method of correction. Whether the \SourceLeaf{640} corrections amount to a few seconds or a few minutes makes no difference to the accuracy of the results. It is for convenience, rather than for accuracy, that one generally prefers to deal only with small corrections, and for deviations that always have the same effect, even this scarcely matters at all\HistoricalNote{35}.

The accuser's assertion that correct positions cannot be derived from observations with an unadjusted instrument thus amounts only to an admission that needs no comment. His superior, who has long enjoyed a good reputation as a mathematician, could naturally have had no difficulty calculating corrections that are within the ability of even a beginner with a little practice.

On a cursory reading of the charge, one might perhaps think that the instrument had been very far from perfectly adjusted. Yet

\emph{First}, this does not follow from the alleged evidence. It is reported that once at twilight \textsc{Pasquich} was unable to find the comet with the equatorial instrument when the accuser could already see it in the comet seeker. This proves nothing at all. The comet could indeed have been in the field and yet, precisely because of the twilight, could still have been indiscernible at the high magnification when a comet seeker with good light-gathering power and lower magnification was already showing it. Likewise, the accuser's calculations on the observations do nothing in themselves to establish that the adjustment was deficient. In fact, with \emph{such} calculations he would have had to find a deviation even if none existed at all. For he neglects refraction altogether and, in his own fashion, makes fun of \textsc{Pasquich}'s assurance that he took it into account in reducing the observations. The accuser claims that refraction cannot, at its maximum, amount to as much as two seconds either in the difference of the right ascensions or in that of the declinations. Did the accuser not know how to perform even this easy calculation? On 27 February, the difference amounts to more than a minute in both cases.

\emph{Secondly}, however, the observations presented do in fact show clearly enough that the deviation of the instrument was by no means so enormously large.

The few observations of $\gamma$ Pegasi that the accuser has brought to our attention are indeed insufficient for a precise and complete determination of the correction elements of the instrument; they do suffice, however, to prove that the deviations are not so large as to make it difficult to locate stars; they suffice, moreover, to reduce the comet observations themselves to a very close approximation. I give the results of my calculation on this matter with all the greater pleasure, since they show with all the clarity one could wish that the accusation is more than groundless, that it is false.

The analysis of all 5 observations of $\gamma$ Pegasi gave me
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\end{center}

Whether and by how much the optical axis departs from parallelism with the declination circle, and the latter from perpendicularity to the equatorial circle, cannot be \SourceLeaf{641} determined from observations of a single star; but given the small difference between the declinations, this can have no perceptible effect on the reduction of the comet's positions.

The 5 observations of $\gamma$ Pegasi are represented by these elements
as follows:

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

Applying the same elements to the reduction of the comet observations
gives

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\emph{For the hour angle}
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\emph{For the declination}
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

For anyone who is no stranger to astronomical calculation, these deviations
must be the clearest proof that \textsc{Pasquich}'s positions really were derived
from the observations by proper reduction calculations. To be sure, as shown above, the
whole accusation gives no grounds for doubting this. To be sure, even quite
apart from this accusation, there is no ground for such a doubt, which would
be absurd in itself if only because it takes much less work to reduce the
actual observations than to calculate the positions of the comet from
elements. Yet in this case the observation itself really does provide the
most evident proof of the genuine origin of the comet positions published
by \textsc{Pasquich}. For most readers the smallness of the deviations found
above will itself be such proof, but much \SourceLeaf{642}\enlargethispage{1pt} stronger proof lies in their \emph{regular pattern}.
Our reduction elements may differ considerably from the true ones. This
must have some effect on the comet positions, though always only a small one.
Comparing the results of calculations made with two different systems of
reduction elements applied to one and the same series of observations will
therefore show small differences, but differences that necessarily follow
a regular pattern. Comparing positions that had been calculated from
elements with positions derived from actual observations, on the other
hand, would yield differences that would inevitably bear the unmistakable
trace, in absolute terms, of the errors in the elements and, in relative
terms, of the irregular errors of observation (together with any small
changes deliberately and arbitrarily made, if one were to suppose there
were any). It would be more than a miracle if someone so unreasonable as
to fabricate positions from elements when he has good observations before him that
are easy to reduce were, in the course of such a foolish fraud, to draw
such a winning five-number combination from the lottery urn that he hit
on exactly what reducing his observations would have given him. As for
the above differences, the extent of the regularity in their pattern is
best seen by deriving the reduction elements from the observations of the comet
itself, compared with the published positions, instead of from the observations
of $\gamma$ Pegasi, and by using only two observations of the comet and then
seeing how well the third agrees with them. In this way one finds\HistoricalNote{36}:

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l r@{}}
Distance of the instrument's pole from the true celestial pole & $2^{\prime}\;32^{\prime\prime}41$\\
Hour angle of the former . . . . . . . . . . & $170^{\circ}\;25\;17^{\prime\prime}$\\
Index correction for the hour angle . . . & $-3\;23.47$\\
Index correction for the declination . . . . . & $-1\;34.38$
\end{tabular}\end{center}

The reduction of the observations of the comet, carried out in a manner
similar to that above, then gives

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{r | r r | r | r r | r}
 & \multicolumn{2}{c|}{Hour angle} & \shortstack{according to\\\textsc{Pasquich}} & \multicolumn{2}{c|}{Declination} & \shortstack{according to\\\textsc{Pasquich}} \\
\hline
Feb. 22 & $74^{\circ}\,44^{\prime}$ & $8^{\prime\prime}99$ & $74^{\circ}\,44^{\prime}\,9^{\prime\prime}$ & $14^{\circ}\,38^{\prime}$ & $9^{\prime\prime}82$ & $14^{\circ}\,38^{\prime}\,10^{\prime\prime}$ \\
26 & $81$ & $6\ \ 32.98$ & $81\ \ 6\ \ 33$ & $14$ & $23\ \ 13.36$ & $14\ \ 23\ \ 13$ \\
27 & $85$ & $10\ \ 10.03$ & $85\ \ 10\ \ 10$ & $14$ & $18\ \ 44.81$ & $14\ \ 18\ \ 45$ \\
\end{tabular}\end{center}

thus giving truly \emph{perfect} agreement, since \textsc{Pasquich} did not
specify fractions of seconds.

This system of reduction elements represents the observations of $\gamma$ Pegasi
closely enough, even if not quite as closely as the one above. The differences are

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{r | r | r}
 & \shortstack{in the\\hour angle} & \shortstack{in the\\declination} \\
\hline
Feb. 20 & $+3^{\prime\prime}51$ & $-0^{\prime\prime}39$ \\
22 & $+12.47$ & $-10.32$ \\
22 & $+4.08$ & $-9.82$ \\
27 & $+10.81$ & $-11.42$ \\
27 & $-6.80$ & $-5.10$ \\
\end{tabular}\end{center}

We do not know the reduction elements that \textsc{Pasquich} actually used.
They may differ considerably from those just given, for it is too uncertain
a matter to infer from the corrections \SourceLeaf{643} the elements on which
they are based, especially since the published data do not allow us to obtain
the corrections for the instrument separately from the refraction, and
\textsc{Pasquich} presumably calculated the refractions from other tables
and perhaps by other methods. Nor is the question whether the reduction elements
that \textsc{Pasquich} used were the most accurate possible at all relevant to
the matter. Or rather, merely to raise this question is already to acquit
\textsc{Pasquich} of the charge brought against him. Still, I am glad to declare
that I see no reason at all to doubt that \textsc{Pasquich} derived his reduction
elements with due deliberation from observations that were probably far more
numerous and perhaps entirely different, since the above calculation itself
makes it perfectly clear that \textsc{Pasquich} really did reduce his observations
as absolute and not as differential observations.

So far I have considered the matter only from the scientific point of view,
but how could one fail to consider it also from the standpoint of honour and
integrity and to share fully the just indignation that the noble \textsc{Olbers}
expressed so aptly!

\noindent Göttingen 1824 March 3. \hfill C.\,F.\ \textsc{Gauss}.

[Handwritten remark: \textsc{Daniel Kmeth}, b. in Bries (Brezno Bamja) in Hungary 1783 Jan. 15, died in Kaschau 1825 June 20.]
%

%
\pdfbookmark[1]{Gauss on Connaissance des tems for 1826}{en-connaissance1826}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-643-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 80. pp. 793..796. 17 May 1824.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an \textup{1826}. Publiée par le bureau des longitudes.} Paris 1823. Published by Bachelier. The standing sections, 216 pages, and the supplements, 110 pages. Large octavo.

The supplements to this volume consist of the following articles. An overview of the astronomical observations made at the Marseille Observatory in the years 1820..1822 by \textsc{Gambart} the younger. The Marseille Observatory has so far been equipped with few instruments of middling quality, so Mr.\ \textsc{Gambart} has rightly limited himself to observations suited to these circumstances. The almost invariably clear sky of Marseille is particularly inviting for the search for new comets. The good fortune that once so favoured \textsc{Pons}, who became famous through these searches, seems to remain with \textsc{Gambart} as well. Of the three comets of 1822, he was the very first to discover one and discovered another himself, at least without knowing of its earlier discovery at Marlia. \textsc{Gambart}'s valuable observations of these two comets are printed here in as much detail as one could wish. \textsc{Gambart} also made two observations of the second comet of 1822. They are all the more valuable because the only other person to observe this comet was \textsc{Caturegli} in Bologna. The remaining observations are of eclipses of Jupiter's satellites, occultations of stars, and the lunar eclipse of 2 August 1822. --- On the distribution of heat in a homogeneous ring of uniform thickness situated in a region whose temperature differs from point to point [by \textsc{Poisson}]. The subtle mathematical treatment of this fine paper makes it of interest chiefly to the geometer. It also has a bearing on practical astronomy, since, during observations, circle instruments are often subject to conditions such as those on which the paper \SourceLeaf{644} is based, and it is desirable to gain a precise idea of the resulting deformation of the instruments. --- On the speed of sound [by \textsc{Poisson}]. This is an exposition as thorough as it is lucid of the theory of this subject, first brought to completion by \textsc{Laplace}. Using the ratio of the specific heat of air at constant pressure to its specific heat at constant volume, as obtained from the interesting experiment by \textsc{Clement} and \textsc{Delorme}, brings the theory of the speed of sound into almost perfect agreement with empirical results. --- Observations of the first and third comets of 1822 at the Paris Observatory. The latter had been discovered by Mr.\ \textsc{Bouvard} himself, though a few days later than by \textsc{Pons} and \textsc{Gambart}. --- Results from observations with invariable pendulums, calculated by Mr.\ \textsc{Mathieu}. The naval lieutenant \textsc{Duperrey}, who made a voyage around the world aboard the corvette Lacoquille in 1822 and 1823, took two invariable pendulums with him. Their oscillations were observed in Paris before his departure and by Mr.\ \textsc{Duperrey} during a landing in the Malouines. Since the southerly latitude of the latter is only $2^{\circ}\,41^{\prime}$ greater than the northerly latitude of Paris, all that can really be concluded from these experiments, which in other respects are discussed with great care, is that they are consistent with a flattening of $\frac{1}{308}$. Of greater importance are the experiments with an invariable pendulum, also calculated here, that \textsc{Brisbane} and \textsc{Rümker} carried out first in London and then in Paramatta in New Holland. A flattening of $\frac{1}{206}$ is calculated here from these experiments. --- On the effect of the Moon on the atmosphere, by Mr.\ \textsc{de Laplace}. Since 1815 the height of the barometer at the Paris Observatory has been observed four times daily, at 9 a.m., noon, 3 p.m. and 9 p.m. The daily variation in the barometer reading stands out so clearly from the random fluctuations that the difference between the readings at 9 a.m. and 3 p.m., when averaged for each individual month over six years of observations, never once changed sign (the difference averages 0.801 millimetres, with the morning reading being the higher). This prompted an attempt to determine the influence of the Moon on the barometer reading from a suitable selection of these observations. For this purpose, the observations near syzygies were compared with those near quadratures. The comparison yielded a small periodic inequality with a period of half a lunar day. Its maximum is only 0.0272 millimetres and occurs on the day of syzygy at $3^{\rm u}18^{\rm m}36^{\rm s}$. Some inaccuracies appear to have crept into the numerical part of this investigation. This and the interest of the subject prompted the reviewer to repeat the calculations, in part more precisely and in part by other methods. The result, however, is almost the same as that obtained by \textsc{Laplace}. The reviewer finds a maximum of 0.0269 millimetres, a time of $3^{\rm u}11^{\rm m}49^{\rm s}$ for that maximum, and a mean error of 0.0264 millimetres to be expected in the first determination. --- This volume concludes with a short paper by Mr.\ \textsc{Puissant} on calculating the azimuths measured with a repeating theodolite. The procedure proposed here is already known and is essentially identical to the one that Mr.\ \textsc{Soldner} discussed in the Denkschriften der Münchner Akademie for 1813. Our journal for 1815, pp.\ 449 ff.\ [p.\ 587 of this volume], may also be consulted on this point.
%

%
\pdfbookmark[1]{Gauss on Damoiseau’s lunar tables}{en-damoiseau1824}
\clearpage
\fancyhead[L]{\small TABLES DE LA LUNE.}
\SourceLeaf{645}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 23. pp. 225..227. 7 February 1825.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tables de la lune, formées par la seule théorie de l'attraction, et suivant la division de la circonférence en \textup{400} degrés. Par le Baron \textup{\textsc{de Damoiseau}}, Lieutenant Colonel etc.} Paris, 1824. From Bachelier, 90 pages in 4to.

For all the perfection the lunar tables have attained through the work of \textsc{Tobias Mayer}, \textsc{Bürg} and \textsc{Burckhardt}, their empirical origin remained in some measure a reproach to theoretical astronomy. The accuracy with which the inequalities of the Moon's motion could hitherto be derived from the principle of universal gravitation still fell considerably short of that attained by empirical means. A wreath of honor was still to be won here by tackling very intricate analytical calculations skillfully and carrying them through carefully and tirelessly. The Paris Academy encouraged the effort by setting these calculations as a prize problem, thereby prompting the successful work of \textsc{Damoiseau}, \textsc{Carlini} and \textsc{Plana}. We hope soon to receive the theoretical investigations of these distinguished astronomers. Here we have, to begin with, the tables based on \textsc{Damoiseau}'s derivations. They already attest to the success of those derivations.

The arrangement of these tables differs from that used hitherto in that, for the Moon's longitude in the ecliptic and for the horizontal parallax, all the arguments vary in proportion to time, whereas the latitude is based on the longitude already corrected for the inequalities. This arrangement does considerably reduce convergence and require a greater number of equations (for longitude they are arranged in 46 tables, with contributions from two tables for the perturbations due to Venus and Jupiter). Yet the completely uniform procedure now followed in all the calculations probably offsets this to a considerable extent, although grouping many small equations into double-entry tables still makes them somewhat awkward to use. If double-entry tables had been avoided altogether, the total number of tables for longitude would have risen to 67. Adopting the arrangements chosen by \textsc{Carlini} in his solar tables, where the daily change in each uniformly increasing argument is taken as its unit, would probably make the tables much easier to use.

To make it possible to assess the accuracy attained by \textsc{Damoiseau}'s lunar theory and compare it with that of the earlier tables, a comparison of 50 observations made at Greenwich Observatory over a year and a half in 1802 and 1803 with the tables of \textsc{Bürg}, \textsc{Burckhardt} and \textsc{Damoiseau} is appended at the end of the work. A glance already shows that the last set of tables represents the observations no worse than the earlier ones. To arrive at a more definite judgment, however, the reviewer took the trouble to derive the so-called mean error from the comparison. It worked out as follows.
\begin{center}
\begin{tabular}{l|c|c}
for the tables of & in longitude & in latitude \\
\hline
Bürg & $5^{\prime\prime}80$ & $9^{\prime\prime}18$ \\
Burckhardt & $5.37$ & $7.82$ \\
Damoiseau & $5.23$ & $7.12$ \\
\end{tabular}
\end{center}
\noindent So far, then, as this still relatively small number of comparisons permits us to judge, theory has now indeed overtaken empiricism.
Moreover, a not altogether \SourceLeaf{646} inconsiderable part of the discrepancies may well be attributable to the observations themselves.
But now that the way has been opened this far, the hope seems warranted that by proceeding tirelessly along the same path, the tables will be improved ever further and the Moon's motion will be represented with almost the same precision that the refined art of observation can attain.
%

%
\pdfbookmark[1]{Gauss on the Paris Observatory observations}{en-parisobservations1825}
\clearpage
\fancyhead[L]{\small OBSERVATIONS ASTRONOMIQUES.}
\hypertarget{native-646-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 129. pp. 1281..1284. 14 August 1826.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Observations astronomiques faites à l'observatoire royal de Paris, publiées par le bureau des longitudes.} Paris, 1825. From Bachelier. 402 pages in folio.

The observations made at the Paris Observatory in the years 1800..1809 were published in the volumes of the Connaissance des tems for 1808..1812 and 1823..1825. By a decision of the Bureau des longitudes, the later observations are to be printed separately, and this first volume contains, with the exception of the observations made with \textsc{Reichenbach}'s repeating circle of three feet in diameter, those made in the years 1810..1819 by four observers, Messrs. \textsc{Bouvard}, \textsc{Arago}, \textsc{Mathieu} and \textsc{Nicollet}. The instruments used for the observations are described in the introduction. The transit telescope, begun by \textsc{Ramsden} and completed by \textsc{Berge}, was set up in August 1803. It has a focal length of $7\frac{1}{2}$ feet and an aperture of 4 inches. The axis is 4 feet long, and the magnification is not quite a hundredfold. Lateral movement of the eyepiece and illumination through the axis, as is now generally customary. To adjust the transit telescope, two meridian marks have been set up, the northern one on the Palais du Luxembourg at a distance of 1364 metres and the southern one on a pyramid in the plain of Montrouge, 1840 metres away. The targets are circular holes $2\frac{1}{4}$ inches in diameter in metal plates that can be shifted horizontally. The northern hole appears against a white-painted sheet of iron placed behind it, the southern one against the sky. The apparent diameters are $9^{\prime\prime}07$ and $7^{\prime\prime}1$. There are five vertical threads. Their intervals are taken to be exactly equal, and stars on the equator cross them in $17^{\rm s}36$. The material of the threads is not mentioned. The observations with this instrument take up more than half the volume. They concern the Sun, the Moon, most of the planets and \textsc{Maskelyne}'s fixed stars, with other objects rarely observed. Some lower culminations of the comets of 1811 and 1819 are recorded. As for the observations themselves, they fall somewhat short of what modern astronomy requires of independent observations with instruments of such remarkable dimensions. They afford no adequate means of determining how accurately the meridian marks lie in the meridian plane. Given the short distance of these marks and the long focal length of the telescope, the marks must show considerable parallax relative to the threads and appear poorly defined. Moreover, they were generally used for checks only infrequently. In 1810, for example, the first such use was on 11 May, after it had often been noted in the earlier months that fog had kept them from being seen. If the unfavourable site allowed the meridian marks to be used so rarely, frequent observations of circumpolar stars would have been doubly necessary. Yet even the pole star was seldom observed, and successive culminations \SourceLeaf{647}above and below the pole still less often. The axis was indeed often checked to see whether it was horizontal. But there was no means at all of checking whether its two pivots had the same diameter, which one must not assume even in instruments made by the foremost instrument makers. The perpendicularity of the optical axis to the axis of rotation was also checked only rarely. A great many observations of stellar occultations are interspersed in this log of observations with the transit telescope. It is all the more regrettable that the circumstances described always leave some slight uncertainty in the determination of absolute time, since astronomers are accustomed always to refer their statements of geographical longitude to the Paris Observatory.

\begingroup\rightskip=0pt plus 1em The second section of the work consists of observations made with \textsc{Bird}'s $7\frac{1}{2}$-foot mural quadrant. The telescope is likewise $7\frac{1}{2}$ feet long, has an aperture of $2\frac{1}{4}$ inches and magnifies 70..80 times. The objects observed are the same as with the transit telescope. An attempt was made to determine the collimation error at a number of points from numerous observations of fixed stars, taking as the basis for their declinations a mean of the values given by several astronomers. There is no need to say what standing the observations made with this instrument have in the present state of practical astronomy. This quadrant serves for the southern half of the meridian. On the north side hangs a second, five-foot quadrant by \textsc{Sisson}, the very one that \textsc{Lalande} once used in Berlin. This volume, however, contains no observations made with that instrument. --- A mural circle by \textsc{Fortin} has been in use since 1823. We may expect its description in the next volume.\par\endgroup

The third section contains observations made with \textsc{Bellet}'s parallactic instrument, which is set up in a separate part of the observatory. Each of its two circles is 13 inches in diameter. The telescope is three feet long, has a focal length of nearly $2\frac{1}{2}$ inches and magnifies 40..50 times. The observations concern in part the comets that appeared in the period 1810..1819 and in part the lunar spot Manilius, observed to investigate the Moon's libration. As is well known, the very valuable results of this investigation were published several years ago in the Connaissance des tems. This instrument was transferred to the observatory in Marseille in 1823 and replaced by a large equatorial by \textsc{Gambey}, a description of which is to follow in the next volume.
%

%
\pdfbookmark[1]{Gauss on Herschel and South’s double-star observations}{en-herschelsouth1826}
\clearpage
\fancyhead[L]{\small HERSCHEL AND SOUTH. OBSERVATIONS OF DOUBLE STARS.}
\hypertarget{native-647-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 201. pp. 2001..2004. 18 December 1826.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Observations of the apparent distances and positions of \textup{380} double and triple stars made in the years \textup{1821}, \textup{1822} and \textup{1823}, and compared with those of other astronomers.} London 1825. By \textsc{J. F. W. Herschel} and \textsc{James South}. 412 pages in quarto, with 4 copperplates.

\emph{Observations of the apparent distances and positions of \textup{458} double and triple stars made in the years \textup{1823}, \textup{1824} and \textup{1825}.} Ibid. 1826. By \textsc{James South}. 391 and XVIII pages in quarto.

The history of astronomy often shows us that important and unexpected insights were gained from observations that had been made and recorded with painstaking care long before, without any inkling of such an outcome. Double stars are a striking example. A number of double stars, albeit a comparatively small one, were already known before \textsc{Herschel}, but they received no special attention. The \SourceLeaf{648}view was that the phenomenon of a double star was merely a play of chance, which had placed two fixed stars in nearly the same direction from our solar system, while their actual distances might in general differ greatly. \textsc{Herschel} was the first to call attention to the advantages that continued observation of a double star might offer for determining the annual parallax, a method whose usefulness plainly depends entirely on that assumption. In his survey of the starry sky, \textsc{Herschel} recorded every double star he encountered, observed the relative positions with great accuracy, and thus compiled a catalogue of more than 700 double and multiple stars. Many of these, to be sure, can be called double stars only loosely, owing to the considerable separation of their component stars, though the nature of the matter precludes drawing any sharp limits with respect to that separation.

Twenty years later, \textsc{Herschel} re-examined the double stars. In many of them he noticed changes in the relative positions of the individual stars that led to the conviction that the earlier view of the chance formation of double stars could not hold generally, and that at least many of them might be pairs of stars \emph{really} close together, moving around one another according to definite laws grounded in the forces of nature.

This highly important conclusion was made much more probable by the very large number of double stars observed in the sky. Yet one may boldly assert that all this was hardly needed to expose the weakness of the earlier assumption. Indeed, consider for example just the one double star Castor. It consists of two stars that differ little in brightness, are both about third magnitude, and stand about five seconds of arc apart. If we assume an entirely random distribution on the celestial sphere of all fixed stars down to the third magnitude, we find the probability of such a double star forming to be so extraordinarily small that, in ordinary life, in analogous circumstances, we would consider it absurd to doubt that its origin was \emph{not} due to chance. It is of course possible that among the great number of double stars there may be some that owe their origin to chance. But we must suppose that in most of the closer pairs the stars really belong to the same system, and that their relative motions have opened a new field for interesting observations. These motions are so slow, however, that for most double stars the displacement is slight even over a generation. Yet some double stars have been found for which it becomes visible in comparatively very short intervals. In any event, it is clear that re-examining the double stars from time to time is of great importance if we are to prepare material for future centuries to gain a vastly greater knowledge of the structure of the universe.

Messrs. \textsc{Herschel} the younger, son of the famous observer, and \textsc{South} have done this in an exemplary manner in the works under review. The first work contains the observations these two astronomers made jointly with a five-foot and a seven-foot equatorial telescope. The second contains those the latter astronomer made alone, partly with both instruments in England and partly with the seven-foot equatorial telescope in France, at an observatory temporarily set up in Passy. We thus have a wealth of observations of 838 double stars from the years 1821..1825, together with their comparison with the earlier observations of the elder \textsc{Herschel}, partly corrected and supplemented from the manuscripts he left behind, and with the no less valuable observations of \textsc{Struve}. For most double stars the changes in position observed so far are small, though \SourceLeaf{649}unmistakable. The period of one sun's orbit around the other is generally measured in centuries. Yet in some cases the changes are already large enough to give us an approximate idea of the length of the period. For the remarkable star 61 in the Swan, for example, the change in position angle from 1753 to 1825 already amounted to 53 degrees. For Castor, from 1759 to the same year, the change was 63 degrees. For $\sigma$ in the Crown since 1781 it was 90 degrees, for $\xi$ in the Great Bear over that same interval it was 259 degrees, and for 70 Ophiuchus since 1779 it was as much as 302 degrees. Our limited space prevents us from pointing out many other noteworthy cases. There are stars that once appeared double and now coincide completely, triple stars that form One system and move relative to one another, stars that stand twelve minutes of arc apart but very probably form only One system, and the like. [See Neue Aussicht zur Erweiterung etc. \hyperlink{native-186}{above, p. 181.} \textsc{Schering}.]
%

%
\pdfbookmark[1]{Gauss on Tobias Mayer’s observations}{en-mayer1826}
\clearpage
\fancyhead[L]{\small TOBIAS MAYER. ASTRONOMICAL OBSERVATIONS.}
\hypertarget{native-649-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 160. pp. 1585..1588. 6 October 1827.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical observations made at Göttingen from \textup{1756} to \textup{1761} by \textup{\textsc{Tobias Mayer}}. In two parts. Published by order of the commissioners of latitude.} London 1826. The first part has 92 pages and the second 62 pages, both in folio.

After seventy years, the observations of the great Göttingen astronomer \textsc{Tobias Mayer} have at last been accorded the distinction of being printed at the expense of a foreign authority that gladly uses the considerable resources at its disposal for the benefit of astronomy. The manuscript of the observations from the years 1757..1761 had long since come into the possession of Mr.~von \textsc{Zach}, who had shared it with the English commission for longitude at sea. The manuscript of the observations from the first year was still in the archives of the local Royal Society and was lent for the intended printing.

By far the greater part of the observations was made with \textsc{Bird}'s mural quadrant. \textsc{Mayer} had directed his chief attention to compiling the catalogue of zodiacal stars, and observations of these stars therefore constitute the main content of the journal. They begin on 8 February 1756. At first, up to 23 May, there are only the transit times, already reduced to the middle wire. From 23 May onward, by contrast, the observations appear in full in their original form. The observations of 1756 fill the whole first part. Those for 1757 occupy 35 pages in the second part, followed by 6 pages up to the middle of 1758. At this point \textsc{Mayer}'s observations with the mural quadrant practically cease altogether. On 5 April 1759 he presented his catalogue of zodiacal stars to the local Royal Society. From the first days of May 1759, observations of \textsc{Halley}'s comet with an equatorially mounted telescope. From June and July 1760, observations with the mural quadrant by \textsc{Mayer}'s worthy pupil \textsc{Niebuhr}. Finally, from 6 June 1761, the observation of the transit of Venus across the Sun. Besides the observations of zodiacal stars, in the early years we find very many observations of the Sun, several of Venus and the Moon, and a few of Mars, Jupiter and Saturn, as well as various stellar occultations.

From these contents one can see that a fresh analysis of these observations from the ground up could not yield results as extensive as those obtained from the contemporary observations of \textsc{Bradley} through \textsc{Bessel}'s excellent analysis. \textsc{Mayer} had set himself a limited \SourceLeaf{650}main objective, the compilation of a catalogue of zodiacal stars, and he himself based that catalogue on his observations. It must also be borne in mind that the scantiness of \textsc{Mayer}'s resources poses major obstacles to reducing the observations as absolute observations and that we now lack knowledge of some of the ancillary aids he also used. \textsc{Mayer} had no transit telescope. Reducing the right ascensions observed with the mural quadrant requires knowledge of the instrument's irregular departures from the meridian. For this purpose \textsc{Mayer} also used corresponding altitudes of the Sun taken with a small movable quadrant. We find such readings preserved, however, from only two days. Similar difficulties arise with the zenith distances. \textsc{Mayer} had no zenith sector. Reliable knowledge of the collimation error could therefore be obtained only by rehanging the instrument, and this was done only once. All the zenith distances observed before the rehanging are made still less reliable by \textsc{Mayer}'s own remark that the central pivot was found to be loose. Several other remarks could be added, but there is no place for them here.

On the other hand, individual cases may still often arise in which astronomers will be very glad to be able to use the original observations, even if only as differential observations. As is well known, the manuscript has already on one occasion rendered the great service of supplying an early observation of Uranus, which \textsc{Mayer} unknowingly observed as a fixed star on 25 Sept.~1756.

The introduction also reprints two papers from the Opera inedita, namely \textsc{Mayer}'s lecture Observationes astronomicae quadrante murali habitae and \textsc{Lichtenberg}'s remarks on the thermometer used by \textsc{Mayer}. At the end there is a list, submitted by Prof.~\textsc{Bessel}, of misprints in \textsc{Bradley}'s observations.
%

%
\pdfbookmark[1]{Gauss on Connaissance des tems for 1829}{en-connaissance1829}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-650-lower}{}
\expandafter\def\csname HistoricalNoteText37\endcsname{The present review was written in August of last year.}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 6. pp. 49..56. 10 January 1828.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an \textup{1829}. Publiée par le bureau des longitudes.} Paris 1826. Published by Bachelier. 382 pages. Large octavo.

The arrangement of the astronomical almanac remains the same as in earlier annual issues. The list of geographical longitudes and latitudes, which contains about 2000 places, may need a thorough revision or reworking. According to a remark that has become a regular feature of recent issues, the Bureau of Longitudes has commissioned a special committee to do this, and we can expect its results shortly. --- The \emph{supplements} fill 163 pages and contain the following articles. A table by \textsc{Puissant} to shorten the calculation of the altitudes of the pole and azimuths observed with the aid of the Pole Star. The astronomical observations made at many points of the trigonometric network for the new map of France prompted the calculation of these reasonably convenient auxiliary tables. They are independent of any particular declination and could therefore also be applied to off-meridian observations of other stars not too far from the pole. --- Report to the Royal Academy of Sciences by \textsc{Legendre} and \textsc{Mathieu} on a paper by Mr.\ \textsc{Puissant} concerning the determination of the figure of the Earth from geodetic and astronomical measurements. The paper deals in the first instance with the sections of two parallels measured in France and contains, according to the report, \SourceLeaf{651} methods of calculation for the problems that arise in this connection. As the paper is still to be printed in the Mémorial du dépôt de la guerre and the report does not go into detail, we cannot yet judge the value of the rules proposed by Mr.\ \textsc{Puissant}. Mr.\ \textsc{Puissant}'s method is reported only in connection with the adjustment of the angles in a system of triangles connecting two measured baselines, where the calculated value of the second baseline differs somewhat from the measured value. The method amounts to making the corrections to the angles of each triangle proportional to the error in the sum of its three angles. The authors of the report remark that this principle is convenient to apply, but that its validity has yet to be proved. We add that the \emph{correct} solution of this problem is readily found from the principles of the calculus of probabilities, which shows that the proposed principle is inadmissible. --- On the two great inequalities in the motion of Jupiter and Saturn, by \textsc{Laplace}. This paper concerns the parts of these inequalities that depend on the square of the disturbing forces. According to a remark by Mr.\ \textsc{Plana}, it is incorrect to assume the same ratio between this second part of the great equation in Saturn's motion and the second part of the great equation in the motion of Saturn as holds between the principal parts (which depend on the first power of the disturbing mass). \textsc{Laplace} works out the relation between these parts more precisely here, but the result is incompatible with the numerical values found by \textsc{Plana}. The subject thus seems to require further investigation, and it would be desirable to treat the entire theory of the mutual perturbations of Jupiter and Saturn from first principles in a way entirely different from that used so far. --- Remarks on various subjects of the Mécanique Céleste, by the same author, concern (in part as replies to some objections raised by Mr.\ \textsc{Plana}) the motion of the orbit of Saturn's outermost satellite, a periodic equation of Mercury, and the effect of the fixed stars on the solar system. --- On the measurement of an arc of the parallel at latitude $45^{\circ}$, by \textsc{Brousseaud} and \textsc{Nicollet}. This very interesting paper describes the operation by which the astronomical difference in longitude between Mont-Cenis and the tower of Marennes, at the mouth of the Garonne, was determined by means of gunpowder signals in 1822 and 1823. The whole arc covers 8 degrees of longitude, and the gunpowder signals were given at five intermediate points. In 1822 the difference in longitude between Mont-Cenis and Puy d'Isson in the department of Puy de Dome was determined in this way through the joint efforts of the French observers just mentioned and the Italian astronomers \textsc{Carlini} and \textsc{Plana}. In 1823 the French observers alone determined the western section, which lies wholly on French territory. The paper contains all the astronomical observations made by the French as well as the resulting values for the differences in longitude. The latter results have been extended as far as the observatory at Padua by means of similar operations carried out by the Italian astronomers in 1821 and 1824 and already made public in part. This great undertaking thus already covers an arc of 13 degrees of longitude. The arc was later extended as far as Fiume, and there is hope of extending it still farther. The geodetic determination of the arc from Marennes to Fiume rests on 106 first-order triangles, 90 of which were measured by French engineers and the rest by Austrian and Sardinian engineers. It is much to be desired that details of these triangles, too, be published soon. We have good grounds for this hope, since a notice at the end of the paper states that \emph{everything} relating to the measurement of this arc of the parallel is to be printed in the ninth volume of the Mémorial du dépôt de la guerre. The observations \SourceLeaf{652} contained in the present paper suggest a few further remarks. The determination of time was based on absolute zenith distances of stars observed with \textsc{Borda}'s repeating circles. The apparent positions of the stars were taken from \textsc{Schumacher}'s auxiliary tables. Since the utmost accuracy in determining the time is of the greatest importance in the operation under discussion, it is regrettable that portable transit telescopes were not set up at the observation stations in place of that procedure. In operations of such importance and extent, the resulting increase in cost could not have been a consideration. The times determined from stars on different sides of the meridian show differences exceeding three seconds of time, which makes simply taking the mean questionable. Moreover, at some stations the number of evenings on which the gunpowder signals were observed seems too small to inspire complete confidence in the absolute reliability of the results. Thus the difference in longitude between Solignat and La Jonchere was determined on three evenings, each time by means of 10 gunpowder signals, namely

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
August & 12 & . . . . . . . . . . . . . . . . . & $6^{\mathrm m}\ 47^{\mathrm s}86$ \\
 & 19 & . . . . . . . . . . . . . . . . . & $6\quad49.81$ \\
 & $22^{\prime}$ & . . . . . . . . . . . . . . . . . & $6\quad50.17$ \\
\end{tabular}\end{center}
\noindent No cause whatever could be found to explain the considerable discrepancy between the first result and the other two. The first was excluded altogether, and only the mean of the other two was used. The measurement of the arc between La Jonchere and Saint Preuil is even based solely on observations of the gunpowder signals on a single night, since the mountain Puy Cogneux, from which the signals were given, was apparently visible from St. Preuil only under stronger terrestrial refraction. Insufficient care had been taken in choosing the sites here. Since the great variability of terrestrial refraction is a well-known phenomenon that is conspicuous every day in large geodetic operations, before St. Preuil was chosen as the observing site, due consideration should have been given to the risk that the intervening high ground might obscure the signal site under weaker or moderate refraction. The small size of the staff for such extensive operations and the limited time serve as an excuse, however. Still, it remains striking that the observer stationed at St. Preuil at first lacked even \emph{precise} knowledge of the direction of the signal site, when the means of obtaining that knowledge must have been easy to find, since Puy Cogneux had been a principal triangulation point. Finally, from the entire arc from Marennes to Padua, the length of a degree of longitude along the parallel at latitude $45^{\circ}\,43^{\prime}\,12^{\prime\prime}$ is calculated to be 77865,75 metres. By comparing the six individual parts, the reviewer finds that a mean error of 25 metres is to be expected in this result. In view of the circumstances mentioned above, however, the remaining uncertainty is likely to be greater still, so that the results for the flattening of the Earth's spheroid obtained by comparing this degree of longitude with various measured degrees of latitude still carry no great weight. — On the longitude of Port-Praslin in New Ireland, by Frigate Captain Duperrey. A new calculation of the solar eclipse observed by Veron in 1768 using \textsc{Burckhardt}'s and \textsc{Damoiseau}'s tables, and a chronometric determination made by the author aboard the Coquille, gave results in very close agreement. — On a means of eliminating the effect of capillarity in barometers, by \textsc{Laplace}. Since the mercury in the vessel is convex towards the rim, the pin that touches the surface of this mercury and whose lower end corresponds to the zero of the scale can be positioned so that the effect of capillarity is eliminated. Mr.\ \textsc{Brunard} has provided an auxiliary table for this purpose. — On the change that the constant of \SourceLeaf{653} precession undergoes as a result of the Königsberg catalogue of fundamental stars, by \textsc{Bessel}. The contents of this paper are already known from the Astronomische Nachrichten. --- Observations and elements of the comet discovered on 19 May 1825, by \textsc{Gambart}. --- On the attraction of spheroids, by \textsc{Poisson}. This substantial paper consists of two parts. The former deals with the expansion of spherical functions (as we would like to call the functions of two variable quantities which in general determine any point on the surface of a sphere) in series that proceed according to a familiar law much studied by analysts, and it is carried out with the elegance characteristic of this great geometer. An addition has been made here to the proof previously given for the fundamental theorem of this transformation, to address some proposals advanced against it. Properly understood, the addition does indeed remove all difficulties, although a fuller distinction among the infinitely small quantities involved would make the proof still more evident. At least, what a celebrated English geometer recently\HistoricalNote{37} put forward against \textsc{Poisson}'s new exposition in the May issue of the Philosophical Magazine, even if it does not touch the substance of that exposition at all, shows that the exposition could still be misunderstood. The second part contains general investigations into the attraction of arbitrary bodies, conducted with considerable analytical skill and in greater depth than before. Yet everything rests on expansion in series, and results are obtained only insofar as the body's departure from a spherical shape is assumed to be small. In the case where this condition no longer holds, in the author's words, ‘the shape of equilibrium has not yet been determined by geometers, and if this ellipsoid were the only figure in which equilibrium is possible, the strange consequence would necessarily follow that equilibrium becomes impossible at a speed of rotation which is still not the one at which the fluid begins to disperse.’ We would prefer to say that we do not yet have a mathematically rigorous proof that the ellipsoid is the only possible figure for equilibrium. For that consequence in fact contains no contradiction at all.
%

%
\pdfbookmark[1]{Gauss on Moll’s observations of the transit of Mercury}{en-moll1833}
\clearpage
\fancyhead[L]{\small MERCURIUS IN SOLE VISUS.}
\hypertarget{native-653-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 169. p. 1688. 21 October 1833.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Mercurius in Sole visus, of Overgang van Mercurius over de Zon; den 5 Mei \textup{1832} te Utrecht waargenomen door} G. \textsc{Moll}. Amsterdam 1833. Published by C. G. Sulpke. 43 pages. 4to.

In this short work we find the observations of the most recent transit of Mercury in Utrecht at the observatory, and at the home of Mr. \textsc{Van Beek}, as well as in Leiden, Amsterdam and Nimwegen; further, a compilation of all observations of earlier transits made in Holland or by Dutch astronomers; finally, the observations made in Utrecht and Leyden of the occultation of Saturn by the Moon on 8 May 1832. A more detailed review would be superfluous here, since the substance of its contents has already been reported in issue 229 of Astronomische Nachrichten, on the basis of letters from Prof. \textsc{Moll} to State Councillor \textsc{Schumacher}.
%

%
\pdfbookmark[1]{Gauss on Steinheil’s prism photometer}{en-steinheil1835}
\begingroup\linespread{0.97}\selectfont
\clearpage
\fancyhead[L]{\small STEINHEIL. PRISM PHOTOMETER.}
\SourceLeaf{654}
\begin{center}\small Göttingische gelehrte Anzeigen. Nos. 34. 35. pp. 329..337. 5 March 1835.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Göttingen. Three entries were received in answer to the principal prize question set for November 1834 by the Mathematical Class of the Royal Society, although the deadline had been extended until the end of December according to No.~149 of these Notices for the preceding year. One was in Latin, with the motto: Opinionum commenta delet dies, naturae iudicia confirmat. The second was in German, with the inscription: Suum cuique. The third was likewise in German, with the words: Only impressions of the same kind are comparable.

Paper No.~2, with the inscription Suum cuique, contains only its author's opinions on the formation and natural constitution of the celestial bodies, and nothing at all bearing on the solution of the problem set by the Society. A separate assessment of those opinions is therefore unnecessary, since they have no connection whatever with the prize question.

The author of paper No.~1, Opinionum commenta, etc., on the other hand, understood the question correctly, proposed an apparatus for comparing the light intensities of two stars and had it made, and also reported some trials of its application to actual measurements of light. The instrument is a telescope fitted with devices that allow both stars to be seen side by side in the field at the same time, one directly and the other by reflection. The reflection is produced by a mirror mounted in front of the objective. By rotating the mirror about an axis that intersects the line of sight at right angles, it can be set at the inclination to the line of sight corresponding to the angular separation of the two stars. The outer edge of the mirror coincides with this axis of rotation, so in every position the mirror shades half the mirror from direct light. There is also a semicircular diaphragm mounted immediately in front of the objective. It leaves only half the objective open and can be turned all the way around. The amount of this rotation is measured on a graduated ring (just as the amount of the mirror's rotation is measured on an arc graduated in degrees). When the ring's index is at zero, no direct light enters the telescope, whereas after half a turn no reflected light enters it. At every intermediate position the reflected and direct light share the open half of the objective in proportion to the deviations from those two positions. It is easy to see, then, that once the objective diaphragm has been turned so that both stars appear equally bright, the ratio of the two stars' light intensities can be calculated up to a still unknown factor that depends on the attenuation of the light by reflection. This unknown factor is found or eliminated by using a second observation in which only the stars are interchanged. For certain cases the author has added a second mirror so that one star is seen by double reflection, which otherwise makes no difference to the method. An equatorial mount makes the instrument much easier to use.

It is regrettable that the author received this instrument from its maker too late to carry out a thorough test by making numerous measurements. He determined the light ratios of seven pairs of stars from a total of only 44 observations, which are reported only in summary. The results, taking the star listed first in each case as unity, are as follows.
\SourceLeaf{655}
\begin{center}
\begin{tabular}{lc}
Stars & Light ratio\\[3pt]
Rigel, Procyon & $0.8501$\\
Rigel, $\beta$ Canis Minor & $0.1258$\\
Sirius. Rigel & $0.2875$\\
Sirius, Procyon & $0.2756$\\
Procyon, Regulus & $0.3781$\\
Procyon, North Star & $0.4369$\\
Regulus, North Star & $0.5720$
\end{tabular}
\end{center}

The altitudes of the stars, or the quantities on which they depend, are missing. According to the author's account, the probable errors of these determinations, insofar as they can be established by comparing the individual observations with one another, would vary between $\frac{1}{16}$ and $\frac{1}{64}$ of the whole. Yet comparing the first, third, and fourth determinations with one another shows that much larger corrections are necessary, and the last three determinations cannot be reconciled at all. The author himself admits that he does not know how to explain this contradiction. Although one must hope that, after much more extensive trials, he will in future succeed in finding the source of such errors, the suitability of the apparatus for measuring the brightness of luminous points remains unestablished for the present.

The author of the third paper, with the motto \emph{Only impressions of the same kind are comparable}, proposed and built two quite different instruments. He calls one the eyepiece apparatus and the other the prism photometer. Although both can be used for the stated purpose, the former is really intended less for comparing the light intensities of luminous points than for comparing the specific brightness of more extended surfaces, such as the sky background. It will therefore suffice to indicate here only the main features of the second apparatus. The basic idea of this instrument is the familiar observation that a star which appears as an indivisible luminous point to the unaided eye, or through a telescope set for clear vision, spreads into a circular image when the eyepiece is given a position other than that required for clear vision. The farther the eyepiece is from its normal position, the larger the image becomes and, for that very reason, the fainter it is in its parts. For stars of unequal brightness, the eyepiece must therefore be moved to unequal distances from its normal position to make the images appear to have the same surface brightness. In this way the light intensities of two stars can already be compared to some extent by observing blurred images of them \emph{in succession}, making their surface brightness equal as far as the remembered impression permits, and measuring the corresponding eyepiece positions. Naturally one expects little accuracy from so crude a procedure, and is therefore surprised that the trials reported by the author show much closer agreement than one might have expected. This already inclines one to favor the apparatus ingeniously arranged by the author, with which such images of two stars can be seen \emph{simultaneously} and brought to the same surface brightness.

The objective is cut into two equal halves. Unlike those of a heliometer, the halves can be moved independently along their common axis instead of side by side. The midpoint of their travel, which is measured precisely by scales on the outside of the telescope tube, corresponds, when the eyepiece tube is fully inserted, approximately to the position relative to the telescope tube required for a sharp image. The two objective halves receive their light through mirrors whose reflecting surfaces are inclined at $45^{\circ}$ to the axis of the tube. One of the mirrors (the one farther from the objective) can be turned about this axis by a measurable amount. In observing two stars, this axis must therefore always be directed toward one pole of the great circle joining them. The \SourceLeaf{656}mirrors themselves are glass prisms. The light enters and leaves them perpendicular to their surfaces. Between the objective halves and their respective prism mirrors are diaphragms formed by two pairs of slides. Each pair of slides is moved by a single screw with oppositely cut threads, so that, as the diaphragm forms a larger or smaller right triangle, the midpoint of its hypotenuse remains fixed.

With this arrangement, when the telescope tube and mirrors are suitably positioned and the objective halves depart from their normal position relative to the eyepiece, one sees both stars at once, each as a right-triangular area. Both the apparent size of the triangle and its surface brightness depend on this displacement. The former also depends on the diaphragm aperture, and the latter on the brightness of the star itself. One can therefore equalize the surface brightness of the two images by altering one of the displacements and, if desired, also equalize their size by altering one diaphragm aperture. It needs no further explanation how the ratio of the light intensities of two stars can thus be found and any differences between the objective halves and prism mirrors eliminated by reversing the combination.

The author subjected his apparatus to a rigorous test, deliberately using artificially produced star-like luminous points in place of stars. He obtained these artificial stars by the reflection of daylight from two nearly equal, well-polished steel spheres about $\frac{1}{2}$ inch in diameter. The daylight came from the same part of the sky background for both spheres and reached them through circular stops of different apertures. Care was taken to prevent stray light from reaching either the spheres or the observer's eye. Four stops were used in all, the smallest 7 and the largest 20 lines in diameter. The six different combinations could thus yield artificial stars with six different ratios of light intensity. According to the author's own investigations, the greatest disparity, 1 to 8, is close to the mean ratio for two stars two magnitude classes apart. These artificial stars do indeed appear very similar, but without the fluctuations and wavering that often make observations of actual stars so uncertain. They also had the very important advantage that their brightness ratio was known a priori from the openings in the stops. The author reports in full detail the large number of measurements of their light intensity made with the prism photometer, without suppressing those that at first showed some irregularities, whose causes were, however, discovered and removed. The measurements as a whole give the probable error of a single comparison as $\frac{1}{32}$ of the whole brightness, whether it is great or small, and the ratios for the different artificial stars agree entirely satisfactorily with the openings in the stops.

The apparatus has thus been shown to be suitable for precise comparison of the brightness of luminous points. Though one may regret the lack of applications to actual stars, there is good reason to expect satisfactory results for them as well, provided that, as the author rightly requires, observations are restricted to especially favorable atmospheric conditions. Given the ease of handling the instrument, one will accomplish more in a few hours under such conditions than in many days under unfavorable ones. The paper also contains a number of other photometric investigations and views of considerable interest. As they are inessential to the main subject, they may be passed over in silence here. Some applications of the calculus of probabilities in the final section would require correction, but this is quite immaterial to the main subject itself.

Finally, it may be noted that the prism photometer, although based on a wholly different
\SourceLeaf{657}principle from that underlying paper No.~1, at the same time permits the comparison of stars by the other principle, namely by means of \emph{sharp} images appearing simultaneously with a measurably reduced objective aperture. Even in this mode of observation, which the author, incidentally, considers unacceptable in light of his experience, the design of the prism photometer would have advantages over that described in connection with paper No.~1.

As paper No.~3 solved the problem most completely and did so in a way that lays the foundation for a valuable advance in this branch of practical astronomy, the Royal Society awarded it the prize and granted the accessit to paper No.~1, which is also highly meritorious.

According to the note unsealed at the Society's public session on 14 February, the author of the prize-winning paper is

\begin{center}
Dr.\ \textsc{Steinheil} in Munich.
\end{center}

The note accompanying paper No.~2 was burned unopened at the same session.
\par\clearpage\endgroup

%
\pdfbookmark[1]{Gauss on Beer and Mädler}{en-beermaedler1841}
\begingroup\linespread{0.98}\selectfont
\clearpage
\fancyhead[L]{\small BEER AND MÄDLER.}
\hypertarget{native-657-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 137. pp. 1361..1365. 30 August 1841.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Contributions to Knowledge of the Physical Nature of the Celestial Bodies in the Solar System by} \textsc{Wilhelm Beer}, \emph{Royal Prussian Privy Councillor of Commerce, and Dr.} J. H. \textsc{Mädler}, \emph{Imperial Russian Court Councillor.} Weimar 1841. From B. F. Voigt. 152 pages in quarto, with 7 copperplates.

\emph{Fragments sur les corps célestes du système solaire par} \textsc{Guillaume Beer} \emph{et} \textsc{Jean Henri Mädler.} Paris 1840. Chez Bachelier. 216 pages in quarto, with 7 plates.

From the same hands to which we owe the classic selenography that appeared four years ago, we now receive a collection of short essays in German and French, parts of some of which had already been made known. They deal chiefly with the physical nature of the Moon and the planets. Bearing the marks of careful observation, rigorous examination and sound judgment, they extend our knowledge in several valuable ways. The subjects of the individual essays are as follows.
I. \emph{On the far hemisphere of the Moon.} The half of the Moon's surface turned away from us falls into two parts, one that becomes visible to us under favourable conditions of libration, and another that can never be seen from the Earth. This second part is described here as bounded by an ellipse with double lateral flattening, and its area is given as 0.4243 of the entire lunar surface. The reviewer finds that its shape is a \emph{quadrilateral} and its area 0.4118. Of course, we can never obtain any positive knowledge of the physical nature of this part. The authors rightly observe, however, that there is no reason at all to suspect any substantial difference in that respect between the two halves of the Moon, especially since the part of the far half that becomes visible through libration shows formations very similar to those on the near half. The only difference between the two halves that we know with certainty is the difference in their illumination. The authors set out these conditions in great detail, going so far as to describe the advantages for observational astronomy that the far hemisphere of the Moon would have over other sites if the astronomer were to imagine himself there.
II. \emph{On rilles in the lunar surface.} After \textsc{Schröter}, who 50 \SourceLeaf{658}years ago first discovered the two rilles near Hyginus and Ariadäus, a number of others were observed by \textsc{Pastorf}, \textsc{Gruithuysen} and especially \textsc{Lohrmann}. Their total number, however, is insignificant compared with the great many similar formations the authors found while preparing their map of the Moon. The list given here contains 92 of them.
III. \emph{On lunar eclipses.} Formulas for calculating them, particularly with regard to the enlargement that must be applied to the radius of the shadow cone to bring the observations into agreement with the calculation. Applying the formulas to three eclipses, on 26 December 1833, 10 June 1835 and 13 October 1837, gives very unequal results, the first $\frac{1}{65.4}$, the second $\frac{1}{28.3}$, the third $\frac{1}{54.0}$. The phenomenon is usually attributed to the Earth's atmosphere, which allows only a small proportion of the Sun's rays to pass through and thus increases the diameter of the opaque body of the Earth and hence also of the shadow cone. But this explanation is in any event very unsatisfactory when one looks more closely at the quantitative aspects of the phenomenon. Strong absorption of light can be conceded only for the lower, denser layers of air, while the light passing through the higher layers is attenuated less and less and at the same time, by refraction, actually reduces the diameter of the shadow cone. To explain the phenomenon observed in the lunar eclipse of 10 June 1835 by this cause, one would have to assume an opaque atmosphere 23 miles high. Thus, while allowing that this cause may contribute, we must admit that observers of a lunar eclipse believe they already see a point on the lunar disk enter the full shadow while it is in fact still receiving light from a small part of the solar disk. In the case in question, the calculation shows that, if attenuation by the Earth's atmosphere is disregarded, $\frac{1}{43}$ of the solar disk was still uncovered as seen from points on the apparent boundary of the umbra. Under the same restriction, the figure is $\frac{1}{178}$ for the eclipse of 1833 and $\frac{1}{126}$ for that of 1837.
Essays IV and V contain valuable monographs on interesting lunar landscapes, the region of the crater \textsc{Schröter} and the vicinity of the Moon's north pole. Essay V concerns Saturn and contains a very worthwhile attempt to determine the orbits of its two inner satellites from a new reduction of \textsc{Herschel}'s observations of 1789, an account of the appearances of Saturn's ring as seen from the planet, and a remark on the grey equatorial band on Saturn. The authors suggest that it may be a water-like liquid connected with the attraction exerted by the ring. But we cannot agree with the claim that, in the regions where the ring is at the zenith, it must \emph{necessarily} produce a constant tide many thousands of times greater than the tide that occurs on Earth. In fact, whether such a constant tide exists depends essentially on the shape of the solid part of the planet itself. If, as we must consider likely by analogy, that shape formed under the influence of all the forces belonging to Saturn's system, including those attributable to the attraction of the ring, then strictly speaking there can be no question of a constant tide at all.
VII. Jupiter. New determination of its rotation period, relative brightness of its satellites, and measurements of its equatorial and polar diameters.
VIII. Mars, especially its white polar spots.
IX. Venus. Eighteen drawings of the shape of the terminator really show only how difficult it is to ascertain anything precise about the rotation period, for which the values given by \textsc{Cassini} and \textsc{Bianchini} differ so enormously. The authors nevertheless see in those observations, however little they can settle the question, some indication in favour of the shorter rotation period. In the case of a peculiar radiant phenomenon that Mr. \textsc{Mädler} noticed on Venus on 7 April 1833, the \SourceLeaf{659}information reported affords no basis for a judgment.
X. Mercury. Measurement of its diameter during its transit in front of the Sun on 4 May 1832.
XI. Heliometric measurements of some double stars.
\par\clearpage\endgroup

%
\pdfbookmark[1]{Gauss on Beima’s Saturn ring}{en-beima1842}
\clearpage
\fancyhead[L]{\small BEIMA. DE ANNULO SATURNI.}
\hypertarget{native-659-middle}{}
\begin{center}\small Göttingische gelehrte Anzeigen. No. 194. pp. 1937..1938. 5 December 1842.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{De annulo Saturni commentatus est} \textsc{Elto Martini Beima}, \emph{mus. hist. nat. publ. conservator.} Leyden 1842. Published by S. and J. Luchtmans. 252 pages in quarto, with 4 copperplates.

In this monograph on one of the most interesting objects in our solar system, there has been gathered with great diligence everything concerning the history of the discovery of Saturn's ring, and everything that astronomers have so far observed, calculated or conjectured about its position, shape, dimensions, mass, physical constitution, rotation and origin, as well as about the forces that sustain it and the phenomena it presents to its primary planet. The work can lay no claim to any rank higher than that of a compilation prepared with diligence and drawn from the sources, but one can grant it this praise if one makes allowances for its very faulty and careless language, which in places is scarcely intelligible without consulting the sources from which it was translated.
%

%
\pdfbookmark[1]{Ernst Schering’s remarks}{en-schering1874}
\clearpage
\fancyhead[L]{\small REMARKS BY SCHERING.}
\hypertarget{native-659-lower}{}
\begin{center}\textsc{Remarks.}\end{center}

This sixth volume of the works of \textsc{Gauss} contains the treatises, articles, observations and reviews that \textsc{Gauss} made public, insofar as they belong to the astronomical sciences.
As a result, the volume is already thicker than any of the other volumes of this work.
The manuscripts among his posthumous papers that concern this field, in particular a theory of planetary perturbations and the Pallas tables, could therefore hardly be included as well and must be printed separately from this volume.

Since the letters to \textsc{Zach} and \textsc{Lindenau} are no longer extant, I have had reprinted here, from the compilations of reports on the minor planets published by the editors of the Monatliche Correspondenz für Erd- und Himmelskunde, those passages that concern \textsc{Gauss} and were drawn largely from his letters, together with only such further passages as seemed necessary to understand the former.
I have reproduced the ephemerides in only a few individual examples.
In the comparisons of elements with observations, I have added the latter when they are found elsewhere in the Monatliche Correspondenz.
For reviews of writings by other authors, the name of the reviewer is confirmed by letters from \textsc{Lindenau} to \textsc{Gauss} for those taken from this journal, and by the account books of the Royal Society of Sciences for those taken from the Göttinger gelehrten Anzeigen.

Göttingen 1874 November. \hfill \textsc{Ernst Schering}.

\begingroup
\clearpage
\fancyhead[L]{\small CONTENTS.}
\pdfbookmark[0]{Contents of the 1874 edition}{en-contents1874}\hypertarget{en-contents1874}{}\zlabel{en-contents1874}
\SourceLeaf{660}
\GaussNewcommand{\GaussContentsEntry}[1]{%
  \par\nointerlineskip
  \vbox{%
    \hsize=\linewidth\relax
    \raggedright\parskip=0pt
    \noindent\strut#1\strut\par
  }%
  \smallskip
}
\GaussNewcommand{\GaussContentsLeaders}[1]{%
  \unskip\nobreak\hskip .33em\relax#1%
}
\GaussNewcommand{\GaussContentsReference}[1]{%
  \unskip\nobreak\hskip .7em plus 1fill\relax\mbox{#1}%
}
\begingroup
\raggedright
\begin{center}\textbf{CONTENTS.}\par\medskip
\textbf{GAUSS’S WORKS, VOLUME VI. ASTRONOMICAL PAPERS.}\end{center}
\begin{center}\small Page numbers refer to the 1874 edition.\end{center}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Papers.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum 1803, 1804, 1805, 1807, 1808, 1809\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Nov. 25}\quad\mbox{Page 1}}}
\GaussContentsEntry{\noindent\hangindent=1em Observationes cometae secundi a. 1813 in observatorio Gottingensi factae, adjectis nonnullis adnotationibus circa calculum orbitarum parabolicarum\GaussContentsReference{\mbox{1813 Sept. 10}\quad\mbox{--- 25}}}
\GaussContentsEntry{\noindent\hangindent=1em Methodus peculiaris elevationem poli determinandi\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808}\quad\mbox{--- 37}}}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Reviews of his own works.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Theoria motus corporum coelestium in sectionibus conicis Solem ambientium\GaussContentsReference{\mbox{1809 June 17}\quad\mbox{--- 53}}}
\GaussContentsEntry{\noindent\hangindent=1em Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum 1803, 1804, 1805, 1807, 1808, 1809\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Dec. 10}\quad\mbox{--- 61}}}
\GaussContentsEntry{\noindent\hangindent=1em Observationes cometae secundi a. 1813 in observatorio Gottingensi factae, adjectis nonnullis adnotationibus circa calculum orbitarum parabolicarum\GaussContentsReference{\mbox{1814 Jan. 3}\quad\mbox{--- 65}}}
\GaussContentsEntry{\noindent\hangindent=1em Methodus peculiaris elevationem poli determinandi\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Dec. 5}\quad\mbox{--- 68}}}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Miscellaneous papers on astronomy.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Calculation of Easter\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1800 Aug.}\quad\mbox{--- 73}}}
\GaussContentsEntry{\noindent\hangindent=1em Calculation of Passover\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 May}\quad\mbox{--- 80}}}
\GaussContentsEntry{\noindent\hangindent=1em Further remarks on determining the date of Easter\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Sept. 12}\quad\mbox{--- 82}}}
\GaussContentsEntry{\noindent\hangindent=1em Rules for deriving, from a celestial body’s geocentric longitude and latitude, the position of its node, the inclination of its orbit, the longitude of the Sun, and the Sun’s distance from the Earth, the body’s heliocentric longitude in its orbit, its true distance from the Sun, and its true distance from the Earth\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 June}\quad\mbox{--- 87}}}
\GaussContentsEntry{\noindent\hangindent=1em Some remarks on simplifying the calculation of the geocentric positions of the planets\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 May}\quad\mbox{--- 94}}}
\GaussContentsEntry{\noindent\hangindent=1em On the limits of the geocentric positions of the planets\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Aug.}\quad\mbox{--- 106}}}
\GaussContentsEntry{\noindent\hangindent=1em The zodiac of Juno\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 March}\quad\mbox{--- 119}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{661}\noindent\hangindent=1em General tables for aberration and nutation\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 April}\quad\mbox{Page 123}}}
\GaussContentsEntry{\noindent\hangindent=1em On a problem of spherical astronomy\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Oct.}\quad\mbox{--- 129}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau} [Supplement to the preceding paper]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Nov. 30}\quad\mbox{--- 141}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau} [Determination of the elevation of the pole]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 30}\quad\mbox{--- 146}}}
\GaussContentsEntry{\noindent\hangindent=1em An outline of the methods used to determine the orbits of the two new primary planets\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Sept.}\quad\mbox{--- 148}}}
\GaussContentsEntry{\noindent\hangindent=1em Tables for the correction to noon\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 March}\quad\mbox{--- 166}}}
\GaussContentsEntry{\noindent\hangindent=1em Table for the Sun’s coordinates\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Jan.}\quad\mbox{--- 172}}}
\GaussContentsEntry{\noindent\hangindent=1em A new prospect for extending the scope of astronomy\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813}\quad\mbox{--- 181}}}
\GaussContentsEntry{\noindent\hangindent=1em Refraction tables\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1822}\quad\mbox{--- 185}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Schumacher} [Calculation of the true anomaly of a comet]\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1843 April 1}\quad\mbox{--- 191}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Schumacher} [Limits of a zodiac]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Nov. 23}\quad\mbox{--- 194}}}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Observations and calculations.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Further report on the long-suspected new major planet of our solar system [Ceres elements I. II. III. IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1801 Dec.}\quad\mbox{--- 199}}}
\GaussContentsEntry{\noindent\hangindent=1em Further report on the new major planet [Ceres. Rediscovery]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Feb.}\quad\mbox{--- 204}}}
\GaussContentsEntry{\noindent\hangindent=1em Further report on the new major planet. Ceres Ferdinandea [Ceres elements V. VI. VII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 March}\quad\mbox{--- 205}}}
\GaussContentsEntry{\noindent\hangindent=1em Further report. [Ceres. Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 April}\quad\mbox{--- 209}}}
\GaussContentsEntry{\noindent\hangindent=1em Further report. [Ceres. Observations compared]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1802 May}\quad\mbox{--- 211}}}
\GaussContentsEntry{\noindent\hangindent=1em Further report. [Pallas. Elements I. II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 June}\quad\mbox{--- 212}}}
\GaussContentsEntry{\noindent\hangindent=1em Further report. [Pallas. Elements III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 July}\quad\mbox{--- 217}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana [Comparison with elements III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Aug.}\quad\mbox{--- 221}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Pallas. Elements IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Sept. 10}\quad\mbox{--- 223}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres Ferdinandea. [Observations and comparisons]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 June}\quad\mbox{--- 224}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres Ferdinandea. [Perturbations due to Jupiter. Longitude and radius vector. Elements VIII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Oct.}\quad\mbox{--- 224}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana. [Ephemeris]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Oct.}\quad\mbox{--- 226}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres Ferdinandea. [Perturbation due to Jupiter. Longitude, radius vector and latitude]\GaussContentsReference{\mbox{1802 Nov.}\quad\mbox{--- 227}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana. [Distances of the planets from the Sun]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Nov.}\quad\mbox{--- 230}}}
\GaussContentsEntry{\noindent\hangindent=1em Transit of Mercury across the Sun, 3 November 1802\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Dec.}\quad\mbox{--- 231}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana. [Elements V. and comparisons]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Dec.}\quad\mbox{--- 232}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Pallas. Elements VI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 March 3}\quad\mbox{--- 234}}}
\GaussContentsEntry{\noindent\hangindent=1em Tables for the perturbations of Ceres due to Jupiter\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Dec. 26}\quad\mbox{--- 235}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 April and May}\quad\mbox{--- 244}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 June}\quad\mbox{--- 244}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations compared with elements VI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 July}\quad\mbox{--- 245}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres. [Elements IX.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 Sept. and Oct.}\quad\mbox{--- 245}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres and Pallas. [Pallas elements VII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 March}\quad\mbox{--- 246}}}
\GaussContentsEntry{\noindent\hangindent=1em New comet [of 1804. Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 May}\quad\mbox{--- 247}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Juno. Elements I. III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Sept. 30 and Nov. 12}\quad\mbox{--- 248}}}
\GaussContentsEntry{\noindent\hangindent=1em On a wandering star. [Juno. Elements I.)\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Oct.}\quad\mbox{--- 250}}}
\GaussContentsEntry{\noindent\hangindent=1em Some news about the new planet. [Juno]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Oct. 6}\quad\mbox{--- 253}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{662}\noindent\hangindent=1em Juno. [Elements II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Nov.}\quad\mbox{Page 256}}}
\GaussContentsEntry{\noindent\hangindent=1em Observed occultation of a star\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Nov.}\quad\mbox{--- 258}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Elements III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Dec.}\quad\mbox{--- 258}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Elements IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 Feb.}\quad\mbox{--- 260}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres. [Elements X.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 March}\quad\mbox{--- 261}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Elements VIII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 April}\quad\mbox{--- 262}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Elements V.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 May}\quad\mbox{--- 263}}}
\GaussContentsEntry{\noindent\hangindent=1em First comet of the year 1805\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Jan.}\quad\mbox{---\textperiodcentered{} 265}}}
\GaussContentsEntry{\noindent\hangindent=1em Second comet of the year 1805\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Jan.}\quad\mbox{--- 266}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres, Pallas, Juno and the second comet of 1805\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 March 14}\quad\mbox{--- 267}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas, Juno\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 March}\quad\mbox{--- 269}}}
\GaussContentsEntry{\noindent\hangindent=1em Second comet of 1805. [Elliptic elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 May 20}\quad\mbox{--- 270}}}
\GaussContentsEntry{\noindent\hangindent=1em Second comet of the year 1805. [Comparison of observations]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1806 July 8}\quad\mbox{--- 275}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Zach}. [Pallas elements IX]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 July 8}\quad\mbox{--- 277}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Pallas elements IX. Juno elements VI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 July 30}\quad\mbox{--- 278}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Zach}. [Juno elements VI]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Aug. 25}\quad\mbox{--- 279}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Zach}. [Ceres elements XI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Jan. 3}\quad\mbox{--- 280}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Zach}. [Pallas observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 March 10}\quad\mbox{--- 281}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Name given by \textsc{Gauss}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 May}\quad\mbox{--- 282}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Vesta elements I.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 May 8}\quad\mbox{--- 283}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Elements I. II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 June}\quad\mbox{--- 285}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Comparisons with elements II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 July}\quad\mbox{--- 288}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Elements III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Sept.}\quad\mbox{--- 290}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet 1807. [Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Dec.}\quad\mbox{--- 292}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. Elements VII.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 23}\quad\mbox{--- 292}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Comet. Pallas elements X. Juno elements VII.]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 24}\quad\mbox{--- 293}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}[Observations of Juno, Vesta, Pallas, Jupiter’s satellites]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1808 July 23}\quad\mbox{--- 295}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Comet, Vesta: Observations. Pallas: Elements X. Juno: Comparison with elements VII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 25}\quad\mbox{--- 296}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet [of 1807. Observations.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Feb. 25}\quad\mbox{--- 298}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres elements XII.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 March 10}\quad\mbox{--- 299}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet of 1807. [\textsc{Bessel}: Elliptic elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 April 2}\quad\mbox{--- 300}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Vesta: Elements IV. Juno. Misc. observations]\GaussContentsReference{\mbox{1808 June 27}\quad\mbox{--- 301}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta, Juno. Pallas. Ceres\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 July 4}\quad\mbox{--- 303}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Pallas, Juno, Vesta: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 6}\quad\mbox{--- 305}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno: Elements VIII.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 25}\quad\mbox{--- 306}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Juno: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 30}\quad\mbox{--- 307}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta, Ceres, comet. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Nov. 10}\quad\mbox{--- 308}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Elements IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 April 8}\quad\mbox{--- 309}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 May 20}\quad\mbox{--- 311}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres. [Elements XII. XIII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 June 3}\quad\mbox{--- 312}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Pallas, Ceres: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Aug. 14}\quad\mbox{--- 314}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas, Ceres, Vesta\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Aug. 26}\quad\mbox{--- 315}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Vesta: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Feb. 23}\quad\mbox{--- 316}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{663}\noindent\hangindent=1em Pallas. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Feb. 24}\quad\mbox{Page 317}}}
\GaussContentsEntry{\noindent\hangindent=1em Extract from a letter by Professor \textsc{Gauss}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Aug. 17}\quad\mbox{--- 318}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Pallas]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Sept. 2}\quad\mbox{--- 319}}}
\GaussContentsEntry{\noindent\hangindent=1em New elements of Pallas\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Oct.}\quad\mbox{--- 320}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Further reports]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Dec.}\quad\mbox{--- 320}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Further reports]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Jan. 14}\quad\mbox{--- 322}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Pallas: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Jan. 14}\quad\mbox{--- 325}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Observations. Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 June 10}\quad\mbox{--- 325}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{von Lindenau}. [Comet: Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Aug. 3}\quad\mbox{--- 326}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. Comet\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Aug. 17}\quad\mbox{--- 327}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Aug.}\quad\mbox{--- 330}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Juno. Vesta]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{$\left\{\begin{array}{l@{\quad}l}\text{1811 Feb. 10}&\text{— 331}\\\text{1811 Aug. 29}&\text{— 332}\end{array}\right.$}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations. Parabolic elements\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 10}\quad\mbox{--- 333}}}
\GaussContentsEntry{\noindent\hangindent=1em Supplement to Articles 90 and 100 of the Theoria motus corporum coelestium\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 10}\quad\mbox{--- 334}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations. Elements. Ephemeris]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept.}\quad\mbox{--- 335}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations. Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 21}\quad\mbox{--- 337}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Comparison of observations. Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Oct.}\quad\mbox{--- 338}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observation. Comparisons]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Nov. 15}\quad\mbox{--- 341}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Improved parabolic elements. New comet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Dec. 19}\quad\mbox{--- 342}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Finding the new comet. Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Dec.}\quad\mbox{--- 343}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Stellar occultation]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Jan.}\quad\mbox{--- 345}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations of the new comet. \textsc{Nicolai}’s elements]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1812 Jan. 25}\quad\mbox{--- 345}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations of the comet and of a stellar occultation]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1812 March 1}\quad\mbox{--- 347}}}
\GaussContentsEntry{\noindent\hangindent=1em Observation [of stellar occultations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 March 7}\quad\mbox{--- 348}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observation]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 April 15}\quad\mbox{--- 349}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observation]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 April 25}\quad\mbox{--- 349}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Observations of Pallas and of the second comet of 1811. \textsc{Nicolai}’s elements, stellar occultations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 May 5}\quad\mbox{--- 351}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations. \textsc{Nicolai}’s elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Aug. 4}\quad\mbox{--- 354}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations. \textsc{Nicolai}’s elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Aug. 8}\quad\mbox{--- 356}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Pallas, Juno: Observations. Juno: Elements calculated by \textsc{Wachter}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Aug. 22}\quad\mbox{--- 357}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Observations. Elements calculated by \textsc{Wachter}, elements of Pallas and Ceres calculated by \textsc{Enke}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Sept. 9}\quad\mbox{--- 360}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Observations. Elements by \textsc{Enke}. Second comet of 1811: Elements by \textsc{Nicolai}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Dec. 24}\quad\mbox{--- 361}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet [of 1813: Observations and elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 April}\quad\mbox{--- 364}}}
\GaussContentsEntry{\noindent\hangindent=1em Instruments. [Repeating circles by \textsc{Reichenbach}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 May 10}\quad\mbox{--- 365}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations by \textsc{Olbers}. elements by \textsc{Enke}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 July 5.12}\quad\mbox{--- 368}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Aug. 31}\quad\mbox{--- 368}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Nov. 4}\quad\mbox{--- 369}}}
\vbox{%
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Observations and elements X.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Dec. 9}\quad\mbox{--- 370}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}Elements of Pallas\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Dec. 16}\quad\mbox{--- 372}}}
}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{664}\noindent\hangindent=1em Juno. [Observations and elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Dec. 23}\quad\mbox{Page 372}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Jan. ,31}\quad\mbox{--- 373}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Jan. 31}\quad\mbox{--- 375}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations and elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 May 29}\quad\mbox{--- 376}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Observations. Elements by \textsc{Gerling}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Aug. 13}\quad\mbox{--- 377}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Dec. 12}\quad\mbox{--- 379}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet [discovered by \textsc{Olbers}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 March 20}\quad\mbox{--- 382}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations and elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 April 8}\quad\mbox{--- 382}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations. Opposition 1814 Oct.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Feb. 1}\quad\mbox{--- 383}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}[\textsc{Olbers}’s comet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 April 24}\quad\mbox{--- 384}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Parabolic and elliptical elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 July 3}\quad\mbox{--- 385}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Comet: Observations. Parabolic and elliptical elements. Juno: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Aug. 9}\quad\mbox{--- 387}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations. Elements by \textsc{Bessel} and \textsc{Nicolai}. Juno: Elements]\GaussContentsReference{\mbox{1815 Sept. 18}\quad\mbox{--- 389}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Pallas: Opposition for 1817. Juno: Observations, opposition and elements. Variable stars]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1816 Aug. 10}\quad\mbox{--- 392}}}
\GaussContentsEntry{\noindent\hangindent=1em [Solstice and Polaris observed with repeating circles]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 July 18}\quad\mbox{--- 393}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Lunar eclipse observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 March 17}\quad\mbox{--- 399}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}North Star and solstice observed\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 Aug. 15}\quad\mbox{--- 400}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Stellar occultations observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 March 8}\quad\mbox{--- 402}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Elements. Ephemeris]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 March}\quad\mbox{--- 402}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Parabolic elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 April 13}\quad\mbox{--- 403}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Borda}’s circle\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 March,April}\quad\mbox{--- 404}}}
\GaussContentsEntry{\noindent\hangindent=1em Instruments. [\textsc{Repsold}’s meridian circle. Uranus, Saturn, Pallas observed]\GaussContentsReference{\mbox{1818 Aug. 8}\quad\mbox{--- 410}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Pallas, ephemeris. Instruments]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 Sept. 7}\quad\mbox{--- 414}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations and elements by \textsc{Nicolai}. Observations by \textsc{Enke}. Observations and elements by \textsc{Bessel}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 Feb. 18}\quad\mbox{--- 417}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations and elements by \textsc{Encke}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 May 24}\quad\mbox{--- 420}}}
\GaussContentsEntry{\noindent\hangindent=1em Instruments. [\textsc{Reichenbach}’s transit telescope. Saturn, Vesta, stars observed]\GaussContentsReference{\mbox{1819 Oct. 18}\quad\mbox{--- 422}}}
\GaussContentsEntry{\noindent\hangindent=1em Instruments. [Comet observed. \textsc{Reichenbach}’s transit telescope and \textsc{Repsold}’s meridian circle. North Star observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819}\quad\mbox{--- 424}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Saturn, Vesta, Pallas, Mars observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 March 21}\quad\mbox{--- 428}}}
\GaussContentsEntry{\noindent\hangindent=1em Meridian circle [\textsc{Reichenbach}’s]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 June 5}\quad\mbox{--- 429}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Sun, stars observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Sept. 3}\quad\mbox{--- 433}}}
\GaussContentsEntry{\noindent\hangindent=1em Instrument. [\textsc{Hardy}’s clock for measuring sixtieths of a second. Inverted pendulum]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Nov. 20}\quad\mbox{--- 435}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 Feb. 10}\quad\mbox{--- 435}}}
\GaussContentsEntry{\noindent\hangindent=1em [Bright spot on the Moon]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 March 22}\quad\mbox{--- 436}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations. Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 May 17}\quad\mbox{--- 437}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode}. [Comet observed. Elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 Dec. 26}\quad\mbox{--- 439}}}
\GaussContentsEntry{\noindent\hangindent=1em Moon observations. [Moon stars]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1822 Feb.}\quad\mbox{--- 441}}}
\GaussContentsEntry{\noindent\hangindent=1em Moon observations. [Moon stars]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1822 April}\quad\mbox{--- 441}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [\textsc{Encke}’s: observed by \textsc{Rümker}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 Feb. 15}\quad\mbox{--- 442}}}
\GaussContentsEntry{\noindent\hangindent=1em Moon stars\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 Feb.}\quad\mbox{--- 443}}}
\GaussContentsEntry{\noindent\hangindent=1em Wire spacings\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 Nov.}\quad\mbox{--- 445}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{665}\noindent\hangindent=1em Stellar occultation\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 Feb.}\quad\mbox{Page 448}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode} [Comet of 1824: Observations and elements]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1824 April 21}\quad\mbox{--- 449}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 June}\quad\mbox{--- 450}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode} [Pallas, Ceres: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1825 Aug. 5}\quad\mbox{--- 451}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet [\textsc{Biela}’s of 1826: Comparison of observations]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1826 April 10}\quad\mbox{--- 451}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Hardy}’s pendulum clock\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 June 26}\quad\mbox{--- 453}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} to \textsc{Bode} [Pallas, Ceres observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 July 10}\quad\mbox{--- 454}}}
\GaussContentsEntry{\noindent\hangindent=1em Determining longitude by chronometer\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 Nov.}\quad\mbox{--- 455}}}
\GaussContentsEntry{\noindent\hangindent=1em Comet. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827 Sept.}\quad\mbox{--- 459}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827 Oct.}\quad\mbox{--- 460}}}
\GaussContentsEntry{\noindent\hangindent=1em The Sun’s greatest altitude\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827}\quad\mbox{--- 460}}}
\GaussContentsEntry{\noindent\hangindent=1em [Solar observations. Ceres observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827 Oct. 11}\quad\mbox{--- 461}}}
\GaussContentsEntry{\noindent\hangindent=1em [Ceres observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1829 June}\quad\mbox{--- 462}}}
\GaussContentsEntry{\noindent\hangindent=1em [Ceres, Pallas observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1830 July 20}\quad\mbox{--- 462}}}
\GaussContentsEntry{\noindent\hangindent=1em [Transit of Mercury observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1832 July 3}\quad\mbox{--- 463}}}
\GaussContentsEntry{\noindent\hangindent=1em [Pallas observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1834 July 9}\quad\mbox{--- 463}}}
\GaussContentsEntry{\noindent\hangindent=1em [Stellar occultation observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1838 Oct. 18}\quad\mbox{--- 463}}}
\GaussContentsEntry{\noindent\hangindent=1em [Solar eclipse observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1839 May 30}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Stellar occultation observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1841 Aug. 5}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet observed by \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1842 Jan. 5}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet: Elements by \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Jan. 18}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet: Observation]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Feb. 8}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet: Observations]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Feb. 17}\quad\mbox{--- 465}}}
\GaussContentsEntry{\noindent\hangindent=1em [Lunar eclipse observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 June 20}\quad\mbox{--- 466}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 1}\quad\mbox{--- 466}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Goldschmidt}’s elements for the comet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 17}\quad\mbox{--- 467}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 8}\quad\mbox{--- 467}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 18}\quad\mbox{--- 467}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Sept. 1}\quad\mbox{--- 468}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet observed. Elements by \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Oct. 15}\quad\mbox{--- 469}}}
\GaussContentsEntry{\noindent\hangindent=1em [Comet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1845 Jan. 25}\quad\mbox{--- 470}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Colla}’s comet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1845 Aug. 7}\quad\mbox{--- 471}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Le Verrier}’s planet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1846 Oct. 22}\quad\mbox{--- 471}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Le Verrier}’s planet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1846 Oct. 22}\quad\mbox{--- 471}}}
\GaussContentsEntry{\noindent\hangindent=1em [Determination of the nadir point]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1846 Oct. 31}\quad\mbox{--- 472}}}
\GaussContentsEntry{\noindent\hangindent=1em [Neptune observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Aug. 15}\quad\mbox{--- 472}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris observed. Elements by \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Sept. 13}\quad\mbox{--- 473}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Sept. 16}\quad\mbox{--- 474}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Oct. 14}\quad\mbox{--- 474}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Nov. 8}\quad\mbox{--- 475}}}
\GaussContentsEntry{\noindent\hangindent=1em [Flora observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Jan. 10}\quad\mbox{--- 476}}}
\GaussContentsEntry{\noindent\hangindent=1em [Flora observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Jan. 17}\quad\mbox{--- 476}}}
\GaussContentsEntry{\noindent\hangindent=1em [Flora observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Jan. 29}\quad\mbox{--- 476}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Graham}’s planet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 June 10}\quad\mbox{--- 477}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{666}\noindent\hangindent=1em [\textsc{Grahm}'s planet observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 June 10}\quad\mbox{Page 477}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Graham}'s planet observed. Elements by \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 June 29}\quad\mbox{--- 477}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Hind}'s star observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Nov. 2}\quad\mbox{--- 478}}}
\GaussContentsEntry{\noindent\hangindent=1em [Parthenope observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1850 June 20}\quad\mbox{--- 478}}}
\GaussContentsEntry{\noindent\hangindent=1em [Victoria observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1850 Nov. 22}\quad\mbox{--- 478}}}
\GaussContentsEntry{\noindent\hangindent=1em [Solar eclipse observed]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1851 Aug. 28}\quad\mbox{--- 479}}}
\GaussContentsEntry{\noindent\hangindent=1em [Psyche]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1852 July 27}\quad\mbox{--- 479}}}
\bigskip\Needspace{5\baselineskip}\noindent\textit{Reviews and notices of works by other authors.}\par\medskip
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Rohde}: On the Masses of the Planets\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 October}\quad\mbox{--- 483}}}
\GaussContentsEntry{\noindent\hangindent=1em On \textsc{La Place}'s expression for measuring heights with a barometer\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1806 May 18}\quad\mbox{--- 485}}}
\GaussContentsEntry{\noindent\hangindent=1em Posthumous papers: von \textsc{Lindenau} to \textsc{Gauss}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Feb. 17}\quad\mbox{--- 486}}}
\GaussContentsEntry{\noindent\hangindent=1em Posthumous papers: von \textsc{Zach} to \textsc{Gauss}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hspace{.6em}\ .\ .\ .}}\GaussContentsReference{\mbox{1807 April 6}\quad\mbox{--- 486}}}
\GaussContentsEntry{\noindent\hangindent=1em Extract from a letter [On \textsc{Güssmann}: Comet Orbits]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1807 March 10}\quad\mbox{--- 486}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Zach}: Tabulae speciales aberrationis et nutationis in ascensionem rectam et in declinationem ad supputandas stellarum fixarum positiones, sive apparentes, sive veras, una cum insigniorum 494 stellarum zodiacalium catalogo novo in specula astronomica Ernestina ad initium anni 1800 constructo, cum aliis tabulis eo spectantibus\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 2}\quad\mbox{--- 489}}}
\GaussContentsEntry{\noindent\hangindent=1em Connoissance des tems, ou des mouvements célestes à l'usage des astronomes et des navigateurs pour l'an 1808 publiée par le bureau des longitudes. Paris 1806. Pour l'an 1809. Paris 1807\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 April 7}\quad\mbox{--- 492}}}
\GaussContentsEntry{\noindent\hangindent=1em Antoine Cagnoli: Catalogue de 501 étoiles suivi des tables relatives d'Aberration et de Nutation. Modena 1807\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 May 14}\quad\mbox{--- 496}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pasquich}: Account of my proposals for advancing astronomy at the Royal University Observatory at Ofen\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 May 28}\quad\mbox{--- 497}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{von} \textsc{Lindenau}: On the Present State of the Seeberg Observatory\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1808 July 2}\quad\mbox{--- 498}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Laplace}: Exposition du système du monde. Troisième édition. 1808\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1808 July 23}\quad\mbox{--- 500}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1810. Berlin 1807\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Sept. 26}\quad\mbox{--- 504}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Picot}: Sur les vingt-une dernières comètes et les nouvelles planètes. Bibliothèque britannique 1808 May. Geneva\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Oct. 13}\quad\mbox{--- 507}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bouvard}: Tables astronomiques publiées par le bureau des longitudes de France. Nouvelles tables de Jupiter et de Saturne calculées d'après la théorie de M. \textsc{Laplace}, et suivant la division decimale de l'angle droit. Paris 1808\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Nov. 5}\quad\mbox{--- 508}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Jabbo Oltmans}: Conspectus longitudinum et latitudinum geographicarum, per decursum annorum 1799 ad 1804 in plaga aequinoctiali ab \textsc{Alex. de Humboldt} astronomice observatarum, calculo subjecit. Paris and Tübingen \GaussContentsReference{\mbox{1808 Dec. 3}\quad\mbox{--- 509}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Harding}: New Star Atlas. First Instalment. 1809. Hamburg, from Perthes \GaussContentsReference{\mbox{1809 April 17}\quad\mbox{--- 510}}}
\GaussContentsEntry{\noindent\hangindent=1em Voyage \textsc{de Humboldt} et \textsc{Bonpland}. Quatrième Partie, Astronomie et Magnetisme. Premier volume, contenant un recueil d'observations astronomiques, d'opérations trigonométriques, et de mésures barométriques, faites pendant le cours d'un voyage aux régions équinoxiales du Nouveau-Continent, depuis 1799 jusqu'en 1803. Instalment I, 1808. Instalment II, 1809. Paris and Tübingen\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 June 10}\quad\mbox{--- 512}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{667}\noindent\hangindent=1em Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an 1810; publiée par le bureau des longitudes. De l'imprimerie impériale 1808. Paris\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 June 17}\quad\mbox{Page 515}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{von Lindenau}: Results of Investigations into the Diameter of the Sun\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 July 17}\quad\mbox{--- 517}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Rossel}: Voyage de \textsc{Dentrecasteaux}, envoyé à la recherche de la Pérouse. Publié par ordre de Sa Majesté l'Empereur et Roi. Tome second. Paris 1808\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Oct. 21}\quad\mbox{--- 520}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Regner}: Supplementum ad historiam de Parallaxeos Solaris inventione\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1810 Jan. 29}\quad\mbox{--- 523}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{von Lindenau}: [Greenwich Observations of the Sun, 1787---1798]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1810 June 16}\quad\mbox{--- 525}}}
\GaussContentsEntry{\noindent\hangindent=1em Connoissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs, pour l'an 1811, publiée par le bureau des longitudes. Paris 1809\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Sept. 24}\quad\mbox{--- 327}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Knitlmayer}: An Attempt at an Exact Account of the Progression in the Distances of Planets and Satellites from Their Central Bodies. Brünn 1808\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Nov. 10}\quad\mbox{--- 528}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bessel}: Investigations into the Apparent and True Orbit of the Great Comet That Appeared in 1807. Königsberg\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Feb. 16}\quad\mbox{--- 530}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Schulze}: Minister at Polenz: An Account of the System of the World. A Guide for Teaching Astronomy in Schools. Leipzig 1811\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1811 Feb. 23}\quad\mbox{--- 533}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Seyffer}: Super longitudine geographica speculae astronomicae regiae, quae Monachii est, ex triginta septem defectionibus Solis observatis et ad calculos revocatis nunc primum definita. Munich 1810\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 May 18}\quad\mbox{--- 533}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Nouet}: Description de l'Egypte. Tome premier à Paris de l'imprimerie impériale 1809. Mémoire premier. Observations astronomiques, faites en Egypte pendant les années VI, VII et VIII\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 May 18}\quad\mbox{--- 534}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pasquich}: Epitome elementorum astronomiae sphaerico-calculatoriae.\par\noindent\hangindent=1em\hspace{1em}Pars prima: Elementa theoretica astronomiae sphaerico-calculatoriae.\par\noindent\hangindent=1em\hspace{1em}Pars secunda: Elementa practica astronomiae sphaerico-calculatoriae. Vienna 1811\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 9}\quad\mbox{--- 535}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Klüber}: The Mannheim Observatory. Mannheim, Heidelberg 1811\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1811 Dec. 2}\quad\mbox{--- 536}}}
\GaussContentsEntry{\noindent\hangindent=1em Connoissance des tems, etc.\ .\ .\ . pour l'an 1812. Paris 1810\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Dec. 14}\quad\mbox{--- 537}}}
\GaussContentsEntry{\noindent\hangindent=1em D'Aquila: Decouverte de l'orbite de la terre du point central de l'orbite du soleil, leur situation et leur forme; de la section du zodiaque, par le plan de l'équateur, et du mouvement concordant des deux globes. Paris 1806\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 June 27}\quad\mbox{--- 541}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Harding}: Star Atlas. Instalments III and IV.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Oct. 3}\quad\mbox{--- 541}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gerling}: Methodi projectionis orthographicae usum ad calculos parallacticos facilitandos explicavit, simulque eclipsin solarem die VII. Sept. 1820 apparituram hoc modo tractatam mappaque geographica illustratam tamquam exemplum proposuit. Göttingen\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Nov. 28}\quad\mbox{--- 542}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Esposizione di un nuovo methodo di costruire le tavole astronomiche applicato alle tavole del sole. Milan 1810.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Dec. 3}\quad\mbox{--- 543}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Zach}: Nouvelles tables d'aberration et de nutation pour quatorze cent \SourceLeaf{668}quatre étoiles, avec une table générale d'aberration pour les planètes et les comètes, précédées d'une instruction qui renferme l'explication de l'usage de ces tables, suivies de plusieurs nouvelles tables destinées à faciliter les calculs astronomiques. Marseille\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Dec. 7}\quad\mbox{Page 546}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1814. Berlin 1811\par\noindent\hangindent=1em\hspace{1em}Astronomical Yearbook for the Year 1815. Berlin 1812\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Feb. 6}\quad\mbox{--- 548}}}
\GaussContentsEntry{\noindent\hangindent=1em Tables astronomiques publiées par le bureau des longitudes de France.\par\noindent\hangindent=1em \textsc{Burckhardt}: Tables de la lune. Paris 1812.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 March 8}\quad\mbox{--- 553}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1813. Paris 1811.\par\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1814. Paris 1812\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 June 3}\quad\mbox{--- 554}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini} e \textsc{Brioschi}: Effemeridi astronomische di Milano per l'anno bisestile 1812. Milano 1811.\par\noindent\hangindent=1em\hspace{1em}Effemeridi astronomiche di Milano per l'anno 1813\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 June 14}\quad\mbox{--- 556}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Lindenau}: Investigatio nova orbitae a Mercurio circa Solem descriptae: accedunt tabulae Planetae ex elementis recens correctis et ex theoria gravitatis ill. de la Place constructae\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 July 5}\quad\mbox{--- 559}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bessel}: Determination of Precession [Berlin Prize Essay]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Jan. 31}\quad\mbox{--- 561}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pond}: Observation of the Summer Solstices of 1812 and 1813 and the Winter Solstice of 1812 at the Royal Observatory at Greenwich. Philosophical Transactions of the Royal Society of London for the Jear 1813\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Feb. 14}\quad\mbox{--- 561}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1816\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 March 10}\quad\mbox{--- 563}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1814\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 March 24}\quad\mbox{--- 566}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Mollweide}: Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius Virgilii, alterius Platonis itemque examinationem duorum mensurarum praeceptorum Columellae. Leipzig 1813'\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 May 2}\quad\mbox{--- 567}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Zach}: L'attraction des montagnes, et ses effets sur les fils à plomb ou sur les niveaux des instrumens d'astronomie,\ .\ .\ .\ . Avignon 1814\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1814 Dec. 31}\quad\mbox{--- 569}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1815\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Jan. 19}\quad\mbox{--- 574}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1817\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Feb. 18}\quad\mbox{--- 576}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1816\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 March 11}\quad\mbox{--- 581}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Soldner}: A New Method for Reducing Observed Azimuths\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 March 23}\quad\mbox{--- 587}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Stefenelli}: Contributions to the Calculation of Observed Azimuths\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 March 23}\quad\mbox{--- 587}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Piazzi}: Praecipuarum stellarum inerrantium positiones etc. Palermo 1814\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1815 June 10}\quad\mbox{--- 590}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Müller}: Calculation of Solar Eclipses\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1816 Feb. 3}\quad\mbox{--- 591}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno bisestile 1816\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1816 March 23}\quad\mbox{--- 592}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Harding}: Star Atlas. Instalment V.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 Jan. 9}\quad\mbox{--- 593}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1818\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 April 5}\quad\mbox{--- 595}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Schumacher}: De latitudine speculae Manhemiensis. Copenhagen 1816\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1817 May 12}\quad\mbox{--- 597}}}
\GaussContentsEntry{\noindent\hangindent=1em Tavole delle parallassi, di altezza e di latitudine calcolate dagli astronomi dell' osservatorio\ .\ .\ . nel collegio Romano. Rome 1816\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 July 7}\quad\mbox{--- 599}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1817. Milan 1816\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1817 Sept. 8}\quad\mbox{---\textperiodcentered{} 601}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{669}\noindent\hangindent=1em \textsc{Delambre}: Tables écliptiques des satellites de Jupiter, d'après la théorie de M. le marquis de \textsc{Laplace}, etc. Paris 1817\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 March 19}\quad\mbox{Page 603}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Prosperin}: Orbits of Satellites around the Sun etc.\ .\ .\ . Nova acta regiae societatis scientiarum Upsaliensis\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 May 2}\quad\mbox{--- 604}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1820\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 May 21}\quad\mbox{--- 605}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1820.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 March 11}\quad\mbox{--- 609}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1821\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 May 20}\quad\mbox{--- 611}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1821\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 Nov. 29}\quad\mbox{--- 615}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Piazzi}: Lezioni elementari di astronomia\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Jan. 6}\quad\mbox{--- 617}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Hallaschka}: Elementa eclipsium, quae potitur tellus etc.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Jan. 29}\quad\mbox{--- 619}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1822\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Feb. 7}\quad\mbox{--- 619}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gerling}: Solar Eclipse 1820 Sept. 7\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 June 26}\quad\mbox{--- 622}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1823\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 Jan. 8}\quad\mbox{--- 625}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Brambilla}: Effemeridi astronomiche di Milano per l'anno 1823\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 April 21}\quad\mbox{--- 629}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomical Yearbook for the Year 1826\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 Jan. 3}\quad\mbox{--- 630}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pasquich}'s Vindication\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hspace{.6em}\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 March 3}\quad\mbox{--- 634}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1826\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 May 17}\quad\mbox{--- 638}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Damoiseau}: Tables de la lune etc.\ .\ .\ . Paris 1824\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1825 Feb. 7}\quad\mbox{--- 640}}}
\GaussContentsEntry{\noindent\hangindent=1em Observations astronomiques faites à l'observatoire royal de Paris. Paris 1825\GaussContentsReference{\mbox{1826 Aug. 14}\quad\mbox{--- 641}}}
\GaussContentsEntry{\noindent\hangindent=1em J. F. W. \textsc{Herschel} and \textsc{James} \textsc{South}: Observations of 380 double and triple stars, made in the years 1821, 1822 and 1823. London\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 Dec. 18}\quad\mbox{--- 642}}}
\GaussContentsEntry{\noindent\hangindent=1em Astronomical observations made at Göttingen from 1756 to 1761 by \textsc{Tobias Mayer}. Published by order of the commissioners of latitude. London 1826\GaussContentsReference{\mbox{1827 Oct. 6}\quad\mbox{--- 644}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1829\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1828 Jan. 10}\quad\mbox{--- 645}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Moll}: Mercurius in Sole visus. 1832 May 5. Utrecht. Amsterdam 1833\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1833 Oct. 21}\quad\mbox{--- 648}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Steinheil}: Prize Essay on Two New Photometers\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1835 March 5}\quad\mbox{--- 649}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Beer} and \textsc{Mädler}: Contributions to Knowledge of the Physical Nature of the Celestial Bodies in the Solar System. Weimar 1841.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}}
\GaussContentsEntry{\noindent\hangindent=1em Fragments sur les corps célestes du système solaire. Paris 1840\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1841 Aug. 30}\quad\mbox{--- 652}}}
\par\nointerlineskip
\vbox\bgroup
\hsize=\linewidth\relax
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Beima}: De annulo Saturni. Leyden 1842\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1842 Dec. 5}\quad\mbox{--- 654}}}
\GaussContentsEntry{\noindent\hangindent=1em \emph{Remarks by Schering}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{}\quad\mbox{--- 654}}}
\begin{center}
\rule{.23\linewidth}{.4pt}\par\bigskip
GÖTTINGEN,\par\medskip
{\small PRINTED AT THE DIETERICH UNIVERSITY PRINTING HOUSE}\par\smallskip
{\footnotesize W. FR. KAESTNER.}
\end{center}
\egroup
\endgroup
\clearpage
\endgroup

%% file: gauss_werke_06_german.tex
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small ELLIPTISCHE ELEMENTE DER PALLAS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\SourceGathering}[1]{\marginpar{\raggedright\scriptsize\bfseries #1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{palladis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\ensuremath{\mathord{\text{\GaussWasy{19}}}}}
\GaussNewcommand{\MeanMotionGlyph}{\mathord{7}}
\providecommand{\LatitudeSymbols}{}
\GaussNewcommand{\ApproxBeta}{\beta}
\GaussNewcommand{\ObservedBeta}{\varbeta}
\GaussNewcommand{\DescendingNode}{\mathord{\text{\GaussWasy{20}}}}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\GaussNewcommand{\Opposition}{\mathord{\text{\GaussWasy{87}}}}
\GaussNewcommand{\MoonLeft}{\mathord{\text{\GaussWasy{37}}}}
\GaussNewcommand{\Mercury}{\mathord{\text{\GaussWasy{39}}}}
\GaussNewcommand{\Earth}{\mathord{\text{\GaussWasy{38}}}}
\GaussNewcommand{\Jupiter}{\mathord{\text{\GaussWasy{88}}}}
\GaussNewcommand{\Taurus}{\mathord{\text{\GaussWasy{93}}}}
\GaussNewcommand{\Virgo}{\mathord{\text{\GaussWasy{96}}}}
\GaussNewcommand{\Aquarius}{\mathord{\text{\GaussWasy{101}}}}
\GaussNewcommand{\Ceres}{\mathord{\text{\GaussGlyph{26B3}{GaussCeres.pdf}}}}
\GaussNewcommand{\Pallas}{\mathord{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}}
\GaussNewcommand{\Juno}{\mathord{\text{\GaussGlyph{26B5}{GaussJuno.pdf}}}}
\GaussNewcommand{\CeresReversed}{\mathord{\text{\reflectbox{\GaussGlyph{26B3}{GaussCeres.pdf}}}}}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\clearpage
\thispagestyle{empty}
\SourceLeaf{2}
\pdfbookmark[0]{Carl Friedrich Gauss, Werke. Band VI}{de-half-title}\hypertarget{de-half-title}{}\zlabel{de-half-title}
\vspace*{.357\textheight}
{\centering
{\fontsize{16.2}{20}\selectfont\bfseries CARL FRIEDRICH GAUSS WERKE\par}
\vspace{35pt}
{\fontsize{11}{14}\selectfont\bfseries BAND VI.\par}
}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{3}\null\par
\clearpage
%
\thispagestyle{empty}
\SourceLeaf{4}
\pdfbookmark[0]{Carl Friedrich Gauss, Werke. Sechster Band. 1874}{de-full-title}\hypertarget{de-full-title}{}\zlabel{de-full-title}
\vspace*{28pt}
{\centering
{\fontsize{21.2}{25}\selectfont\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{33pt}
{\fontsize{24}{29}\selectfont\bfseries WERKE\par}
\vspace{48pt}
{\fontsize{10}{13}\selectfont\leavevmode
\pdfliteral direct{/Span << /ActualText (SECHSTER BAND.) >> BDC}%
\textls[550]{SECHSTER BAND}.%
\pdfliteral direct{EMC}\par}
\vspace{51pt}
\includegraphics[height=2.05in]{de_native004_portrait.png}\par
\vfill
{\fontsize{8.4}{11}\selectfont\leavevmode
\pdfliteral direct{/Span << /ActualText (HERAUSGEGEBEN) >> BDC}%
\textls[355]{HERAUSGEGEBEN}%
\pdfliteral direct{EMC}\par}
\vspace{11pt}
{\fontsize{5.8}{8}\selectfont\bfseries VON DER\par}
\vspace{9pt}
{\fontsize{9.35}{12}\selectfont\bfseries KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\vspace{10pt}
{\fontsize{5.8}{8}\selectfont\bfseries ZU\par}
\vspace{9pt}
{\fontsize{10.4}{13}\selectfont\bfseries\textls[120]{GÖTTINGEN}\par}
\vspace{10pt}
{\fontsize{9}{11}\selectfont\bfseries 1874.\par}
}
\vspace*{21pt}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{5}\null\par
\clearpage
%
\thispagestyle{empty}
\pdfbookmark[0]{Ausgabe und Quellen}{de-translation-sources}\hypertarget{de-translation-sources}{}\zlabel{de-translation-sources}
\begin{center}\textbf{Ausgabe und Quellen}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch bietet die astronomischen Schriften aus Carl Friedrich Gauß’ \textit{Werken}, Band~VI (Göttingen, 1874): Abhandlungen, Beobachtungen, Briefauszüge und Besprechungen. Die historischen Titelblätter und das Porträt begleiten den Text, ebenso Ernst Scherings eigene Bemerkungen. Die Übersetzung folgt dem Text der Werkausgabe mit ihren historischen Auszügen und Anmerkungen. Bei deutschsprachigen Originalen handelt es sich um eine Wiedergabe im heutigen Deutsch. Die bandinternen Verweise behalten die Seitenzahlen der Ausgabe von 1874. Quellen und Parallelübersetzungen sind in den begleitenden Anmerkungen angegeben. Die Titelvignette stammt aus dem Digitalisat der \href{https://archive.org/details/werkecarlf06gausrich/page/n8/mode/1up}{University of California Libraries}.
\par\medskip\noindent\textbf{Elliptische Elemente der Pallas}
\par\smallskip
\noindent Diese KI-Übersetzung umfasst alle fünfzehn Artikel und die Tabellen von Gauß’ \textit{Disquisitio de elementis ellipticis Palladis}. Sie folgt dem lateinischen Text in den \textit{Werken}, Band~VI (Göttingen, 1874), einschließlich des historischen Titels der Abhandlung. Auch die in modernem Deutsch wiedergegebenen Bandtitel und das Porträt stammen aus dieser Ausgabe. Die Abhandlung wurde am 25.~November 1810 vorgelegt und 1811 in Band~I der \textit{Commentationes societatis regiae scientiarum Gottingensis recentiores} gedruckt. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Göttinger Digitalisat}.
\par\smallskip\noindent Historische Paralleltexte sind der deutsche \href{https://www.digitale-sammlungen.de/de/view/bsb10538613?page=463}{Zeitschriftenauszug vom November 1811}, die von Anton Börsch und Paul Simon herausgegebene deutsche Teilübersetzung der Artikel~10--15 (Berlin, 1887, S.~118--128) und Hale F. Trotters \href{https://www.york.ac.uk/depts/maths/histstat/gausspallas.htm}{englischer Auszug} nach der französischen Übersetzung von Joseph Bertrand im Princeton Technical Report Nr.~5 (1957). Die Ausgabe von Börsch und Simon enthält ein Vorwort von Helmert. Die deutsche Terminologie zur Bahnbestimmung wurde auch mit E. F. M. Jochims \textit{Satellitenbewegung}, Band~III, Stand 9.~Februar 2022, S.~60 und 63, abgeglichen.
\par\smallskip\noindent Übersetzung und Satz wurden mit KI erstellt.
\clearpage
%
\thispagestyle{empty}
\SourceLeaf{6}
\pdfbookmark[0]{Untersuchung über die elliptischen Elemente der Pallas. Titel}{de-palladis-title}\hypertarget{de-palladis-title}{}\zlabel{de-palladis-title}
\vspace*{.122\textheight}
{\centering
{\fontsize{13.4}{17}\selectfont\bfseries\leavevmode
\pdfliteral direct{/Span << /ActualText (UNTERSUCHUNG) >> BDC}%
\textls[190]{UNTERSUCHUNG}%
\pdfliteral direct{EMC}\par}
\vspace{16pt}
{\fontsize{6.8}{9}\selectfont\bfseries ÜBER DIE\par}
\vspace{8pt}
{\fontsize{14.9}{18}\selectfont\bfseries ELLIPTISCHEN ELEMENTE DER PALLAS\par}
\vspace{20pt}
{\fontsize{6.8}{9}\selectfont\bfseries AUS DEN\par}
\vspace{9pt}
{\fontsize{10.2}{13}\selectfont\bfseries
OPPOSITIONEN DER JAHRE 1803, 1804, 1805, 1807, 1808, 1809\par}
\vspace{60pt}
{\fontsize{6.7}{9}\selectfont\bfseries\leavevmode
\pdfliteral direct{/Span << /ActualText (VON) >> BDC}%
\textls[260]{VON}%
\pdfliteral direct{EMC}\par}
\vspace{40pt}
{\fontsize{9.55}{12}\selectfont\bfseries\textls[70]{CARL FRIEDRICH GAUSS}\par}
\vspace{45pt}
{\fontsize{6.8}{9}\selectfont\bfseries DER KÖNIGLICHEN GESELLSCHAFT VORGELEGT AM XXV. NOV. MDCCCX.\par}
}
\vfill
{\centering
\rule{.63\linewidth}{.3pt}\par
\vspace{4pt}
{\fontsize{9.1}{12}\selectfont
Commentationes societatis regiae scientiarum Gottingensis recentiores.\enspace Vol.~\textsc{i}.\par
\vspace{5pt}
Göttingen \textsc{mdcccxi}.\par}
\vspace{5pt}
\rule{.63\linewidth}{.3pt}\par
}
\nobreak\vspace{30pt}
\noindent{\footnotesize\bfseries VI.\hfill 1}\hspace*{.183\linewidth}\par
\vspace*{.108\textheight}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{7}\null\par
\clearpage
%
\SourceLeaf{8}
\pdfbookmark[0]{Untersuchung über die elliptischen Elemente der Pallas}{de-palladis}\hypertarget{de-palladis}{}\zlabel{de-palladis}
\begin{center}
{\large UNTERSUCHUNG}\par\medskip
{\large ÜBER DIE ELLIPTISCHEN ELEMENTE DER PALLAS}\par\medskip
{\small AUS DEN OPPOSITIONEN DER JAHRE 1803, 1804, 1805, 1807, 1808, 1809.}
\par\medskip
\rule{.09\linewidth}{.3pt}
\end{center}
\Article{1}
Der im März 1802 entdeckte Hauptplanet Pallas ist bisher siebenmal in periodischer Folge erschienen. Da der Planet aber am Tag seiner Entdeckung die Opposition zur Sonne schon überschritten hatte, zählt man bis jetzt nur sechs Oppositionen; die meisten davon wurden an mehreren Sternwarten recht gut beobachtet und konnten daher mit ausreichender Genauigkeit bestimmt werden. Ausnehmen muss man allein die Opposition von 1808. In diesem Jahr befand sich der Planet im Aphel seiner Bahn und bereitete den Beobachtern wegen seines schwachen Lichts erhebliche Schwierigkeiten. Um die Wahrheit zu sagen, haben ihn die Astronomen ein wenig vernachlässigt. Der angesehene \textsc{von Lindenau} lieferte zwar eine recht große Zahl von Rektaszensionen, die er um die Zeit der Opposition mit gewohnter Sorgfalt am ausgezeichneten Meridianfernrohr der Seeberger Sternwarte beobachtet hatte. Von anderer Seite konnte ich jedoch nur wenige und weit weniger sichere Deklinationen erhalten. Deshalb ließ sich diese Opposition nicht mit derselben Genauigkeit wie die übrigen bestimmen, und besonders die Breite blieb zu unsicher.
\Article{2}
Sobald die Beobachtungen einer Erscheinung abgeschlossen waren, pflegte ich sie jedes Jahr vollständig zu sammeln, sorgfältig zu prüfen und mit den Beobachtungen der Vorjahre zu verbinden, um daraus die elliptischen Elemente umso \SourceLeaf{9}\SourceGathering{1\textsuperscript{*}}genauer bestimmen zu können. Aus der letzten Rechnung dieser Art, die ich gegen Ende des Jahres 1807 ausführte, gingen die Elemente hervor, die im Januarheft 1808 des XVII. Bandes des Commercium literarium astronomicum des angesehenen \textsc{von Zach} veröffentlicht wurden. Sie stimmten mit allen vier bis dahin beobachteten Oppositionen sehr gut überein. Im folgenden Jahr hielt mich nach der fünften Opposition der Mangel an zuverlässigen Beobachtungen von neuen Rechnungen ab. Ich nahm sie erst wieder auf, als mir die 1809 um die sechste Opposition angestellten Beobachtungen erlaubten, die Rechnung für beide Oppositionen gemeinsam in Angriff zu nehmen. Ich habe sie in unseren Gelehrten Anzeigen vom 24. Februar 1810 angekündigt.

\Needspace{11\baselineskip}
Hier folgt eine Übersicht über alle sechs bisher beobachteten Oppositionen:
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r r|r|r|r}
\multicolumn{3}{c|}{\shortstack{Oppositionszeit am\\Göttinger Meridian}}&\shortstack{Tage seit Beginn\\des Jahres 1803}&\shortstack{Heliozentrische\\Länge}&\shortstack{Geozentrische\\Breite}\\\hline
1803 Juni&30.&$0^{\mathrm h}\;27^{\mathrm m}\;32^{\mathrm s}$&181.019120&$277^{0}\;39^{\prime}\;24^{\prime\prime}0$&$+46^{0}\;26^{\prime}\;36^{\prime\prime}0$\\
1804 Aug.&30.&$4\;58\;27$&608.207257&$337\;0\;36.1$&$+15\;1\;49.8$\\
1805 Nov.&29.&$11\;15\;4$&1064.468796&$67\;20\;42.9$&$-54\;30\;54.9$\\
1807 Mai&4.&$14\;37\;41$&1585.609502&$223\;37\;27.7$&$+42\;11\;25.6$\\
1808 Juli&26.&$21\;17\;32$&2034.887176&$304\;2\;59.7$&$+37\;43\;53.7$\\
1809 Sept.&22.&$16\;10\;20$&2457.673843&$359\;40\;4.4$&$-7\;22\;10.1$
\end{tabular}\end{center}
\Article{3}
Wenn Pallas sich genau auf einer Ellipse und nach den Gesetzen \textsc{Kepler}s bewegte, könnten die neuesten Elemente, die mit den vier Oppositionen der Jahre 1803, 1804, 1805, 1807 sehr gut übereinstimmen, nur noch sehr kleine Fehler enthalten. Sie müssten gewiss auch mit den nächsten Oppositionen bis auf eine oder zwei Bogenminuten übereinstimmen. Tatsächlich war die Übereinstimmung so weit davon entfernt, dass diese Elemente schon bei der fünften Opposition eine Abweichung von bis zu vier Bogenminuten zeigten und bei der sechsten um zwölf Bogenminuten abwichen. Unser Planet erfährt nämlich durch die übrigen Planeten, besonders durch Jupiter, so große Störungen, dass sich zwischen den Erscheinungen und einer rein elliptischen Bewegung keine genaue und dauerhafte Übereinstimmung erzielen lässt. Zugleich ist daraus ersichtlich, dass sich je nach den vier zugrunde gelegten Oppositionen jeweils andere Elemente ergeben. Das hat die Berechnung zweier weiterer Elementensysteme bestätigt, von denen ich das eine kürzlich aus den Oppositionen \SourceLeaf{10}der Jahre 1804, 1805, 1807, 1808 und das andere aus denen der Jahre 1805, 1807, 1808, 1809 abgeleitet habe. Damit sich diese verschiedenen Elementensysteme besser vergleichen lassen, gebe ich sie hier einzeln an.

\Needspace{14\baselineskip}
\begin{center}I.\quad\textit{Elliptische Elemente der Pallas aus den Oppositionen der Jahre}\par
1803, 1804, 1805, 1807.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent
\par\endgroup

\Needspace{13\baselineskip}
\begin{center}II.\quad\textit{Elliptische Elemente der Pallas aus den Oppositionen der Jahre}\par
1804, 1805, 1807, 1808.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent%
\par\endgroup

\Needspace{13\baselineskip}
\begin{center}III.\quad\textit{Elliptische Elemente der Pallas aus den Oppositionen der Jahre}\par
1805, 1807, 1808, 1809.\end{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\noindent%
\par\endgroup
\SourceLeaf{11}
\Article{4}
Wie sich die elliptische Bahn eines Planeten aus vier Beobachtungen bestimmen lässt, von denen nur zwei vollständig sind, habe ich in Abschnitt II von Buch II der Theoria motus corporum coelestium gezeigt. Die dort angegebene Lösung behandelt die Aufgabe in größter Allgemeinheit. Im Sonderfall, dass die vier Beobachtungen Oppositionen sind, empfiehlt sich jedoch ein anderes Verfahren. Ich hoffe, dass seine Darstellung den Astronomen willkommen sein wird. Dieses Verfahren setzt zwar voraus, dass man jedes der Elemente näherungsweise kennt, oder wenigstens die vier Elemente Bahnneigung, Länge des Knotens, Länge des Perihels und Exzentrizität. Es spricht aber nichts dagegen, diese Kenntnis aus einer früheren Rechnung als bereits vorhanden vorauszusetzen. Das Wesentliche hängt von der Lösung der folgenden Aufgabe ab.
\begin{quote}\itshape
„Zu vier gegebenen Längen des Planeten in seiner Bahn, die gegebenen Zeitpunkten entsprechen, die Länge des Perihels, die Exzentrizität, die mittlere tägliche Bewegung und die Epoche der mittleren Länge finden“
\end{quote}
Die Lösung gebe ich im folgenden Artikel an.
\Article{5}
Da die Länge des Perihels als bereits näherungsweise bekannt vorausgesetzt wird, erhält man durch Abziehen dieser Länge von den Längen in der Bahn die näherungsweisen wahren Anomalien $v$, $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$. Dabei kann man jene Länge entweder als konstant ansehen oder, wenn ihre jährliche Änderung bekannt ist, auf die einzelnen Zeitpunkte entsprechend übertragen. Sei $e=\sin\varphi$ die näherungsweise Exzentrizität. Mit ihr berechne man nach den bekannten Verfahren die mittleren Anomalien $M$, $M^{\prime}$, $M^{\prime\prime}$, $M^{\prime\prime\prime}$, die den wahren Anomalien $v$, $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$ entsprechen. Bezeichnen wir nun die Zeiten mit $t$, $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$, dann müssten ihre Differenzen $t^{\prime}-t$, $t^{\prime\prime}-t^{\prime}$, $t^{\prime\prime\prime}-t^{\prime\prime}$ den Differenzen $M^{\prime}-M$, $M^{\prime\prime}-M^{\prime}$, $M^{\prime\prime\prime}-M^{\prime\prime}$ proportional sein, wenn wir von den wahren Werten der Länge des Perihels und des Winkels $\varphi$ ausgegangen wären. Andernfalls erhält man die an diesen Größen anzubringenden Korrekturen auf folgende Weise. Setzt man
\[
\begin{aligned}
m&=-\frac{\cos\varphi^3}{(1+e\cos v)^2},&n&=\frac{m(2+e\cos v)\sin v}{\cos\varphi^{\prime}}\\[6pt]
m^{\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime})^2},&n^{\prime}&=\frac{m^{\prime}(2+e\cos v^{\prime})\sin v^{\prime}}{\cos\varphi}\\[6pt]
m^{\prime\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime\prime})^2},&n^{\prime\prime}&=\frac{m^{\prime\prime}(2+e\cos v^{\prime\prime})\sin v^{\prime\prime}}{\cos\varphi}\\[6pt]
m^{\prime\prime\prime}&=-\frac{\cos\varphi^3}{(1+e\cos v^{\prime\prime\prime})^2},&n^{\prime\prime\prime}&=\frac{m^{\prime\prime\prime}(2+e\cos v^{\prime\prime\prime})\sin v^{\prime\prime\prime}}{\cos\varphi}
\end{aligned}
\]
\noindent\SourceLeaf{12}
so folgt aus Artikel 15 der Theoria Motus Corporum Coelestium, dass sich bei einer Korrektur des Perihels um den kleinen Zuwachs $\mathrm d\Pi$ und des Winkels $\varphi$ um den Zuwachs $\mathrm d\varphi$ für die mittleren Anomalien die korrigierten Werte ergeben
\[
\begin{gathered}
M+m\mathrm d\Pi+n\mathrm d\varphi\\
M^{\prime}+m^{\prime}\mathrm d\Pi+n^{\prime}\mathrm d\varphi\\
M^{\prime\prime}+m^{\prime\prime}\mathrm d\Pi+n^{\prime\prime}\mathrm d\varphi\\
M^{\prime\prime\prime}+m^{\prime\prime\prime}\mathrm d\Pi+n^{\prime\prime\prime}\mathrm d\varphi
\end{gathered}
\]
sofern man Potenzen und Produkte der Korrekturen $\mathrm d\Pi$, $\mathrm d\varphi$ vernachlässigen darf. Man erhält also drei Ausdrücke für die mittlere tägliche Bewegung in Bezug auf das Perihel, nämlich
\[
\begin{gathered}
\frac{M^{\prime}-M}{t^{\prime}-t}+\frac{m^{\prime}-m}{t^{\prime}-t}\mathrm d\Pi+\frac{n^{\prime}-n}{t^{\prime}-t}\mathrm d\varphi\\[5pt]
\frac{M^{\prime\prime}-M^{\prime}}{t^{\prime\prime}-t^{\prime}}+\frac{m^{\prime\prime}-m^{\prime}}{t^{\prime\prime}-t^{\prime}}\mathrm d\Pi+\frac{n^{\prime\prime}-n^{\prime}}{t^{\prime\prime}-t^{\prime}}\mathrm d\varphi\\[5pt]
\frac{M^{\prime\prime\prime}-M^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}+\frac{m^{\prime\prime\prime}-m^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}\mathrm d\Pi+\frac{n^{\prime\prime\prime}-n^{\prime\prime}}{t^{\prime\prime\prime}-t^{\prime\prime}}\mathrm d\varphi
\end{gathered}
\]
Aus ihrer Gleichheit ergeben sich die Unbekannten $\mathrm d\Pi$, $\mathrm d\varphi$. Setzt man diese in einen der Ausdrücke ein, so ergibt sich die korrigierte mittlere Bewegung, aus der nach dem bekannten Verfahren auch die große Halbachse bestimmt wird. Setzt man schließlich die Werte der Korrekturen $\mathrm d\Pi$, $\mathrm d\varphi$ in den Ausdruck für eine beliebige mittlere Anomalie ein, so ergibt sich daraus ihr korrigierter Wert und damit die auf einen beliebigen Zeitpunkt zu übertragende Epoche der mittleren Länge.

Übrigens ist leicht einzusehen, wie sich bei Bedarf sowohl die periodischen als auch die säkularen Störungen berücksichtigen lassen. Man muss die gegebenen Längen in der Bahn lediglich von den periodischen Störungen befreien, bevor man sie in die Rechnung einführt. Mithilfe der säkularen Störungen sind dagegen die für eine beliebige Epoche angenommenen Werte für die Länge des Perihels und die Exzentrizität auf die einzelnen Zeitpunkte $t$, $t^{\prime}$, $t^{\prime\prime}$, $t^{\prime\prime\prime}$ zu übertragen.
\Article{6}
Sehen wir nun, wie sich dies zur Bestimmung der Bahn aus vier beobachteten Oppositionen verwenden lässt. Bei der ersten Opposition sei die Länge des Planeten in der Ekliptik $\alpha$, die geozentrische Breite $\varbeta$, der Abstand der Erde von der Sonne $R$, die näherungsweise Länge des aufsteigenden Knotens $\AscendingNode$ und die näherungsweise Neigung der Bahnebene gegen die Ekliptik $i$. Für die Größen der übrigen Oppositionen verwende ich die entsprechenden Zeichen mit einem, zwei oder drei Strichen. Aus $\alpha$, $\AscendingNode$, $i$ ergibt sich die Länge in der Bahn nach der bekannten
\SourceLeaf{13}Formel. Den drei übrigen Längen in der Ekliptik legt man eine entsprechende Rechnung zugrunde. Aus diesen vier Längen in der Bahn leitet man nach den Vorschriften des vorhergehenden Artikels die elliptischen Elemente ab und daraus nach den bekannten Formeln die vier Radiusvektoren $r$, $r^{\prime}$, $r^{\prime\prime}$, $r^{\prime\prime\prime}$. Setzt man nun
\[
\frac{R\sin\varbeta}{r}=\sin(\varbeta-\gamma),\qquad \frac{R^{\prime}\sin\varbeta^{\prime}}{r^{\prime}}=\sin(\varbeta^{\prime}-\gamma^{\prime})\quad\text{etc.}
\]
so sind $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ offenbar die vier heliozentrischen Längen, die aus den geozentrischen Breiten abgeleitet wurden. Leiten wir dieselben Größen aus den Längen ab, indem wir setzen
\[
\operatorname{tang}i\sin(\alpha-\AscendingNode)=\operatorname{tang}\delta,\qquad \operatorname{tang}i\sin(\alpha^{\prime}-\AscendingNode)=\operatorname{tang}\delta^{\prime}\ \text{etc.}
\]
Offenbar müsste dann $\gamma=\delta$, $\gamma^{\prime}=\delta^{\prime}$, $\gamma^{\prime\prime}=\delta^{\prime\prime}$, $\gamma^{\prime\prime\prime}=\delta^{\prime\prime\prime}$ gelten, wenn für $\AscendingNode$ und $i$ die wahren Werte eingesetzt worden wären und sich alle vier Oppositionen, durch die die Aufgabe überbestimmt ist, mit derselben Ellipse darstellen ließen. Ergibt sich etwas anderes, so erhält man die Korrekturen $\mathrm d\AscendingNode$, $\mathrm di$ für die Größen $\AscendingNode$, $i$ auf folgende Weise. Soweit diese Korrekturen als kleine Größen erster Ordnung gelten, deren Potenzen und Produkte man vernachlässigen darf, ergeben sich bei Verwendung der Werte $\AscendingNode+\mathrm d\AscendingNode$, $i+\mathrm di$ anstelle der Breiten $\gamma$, $\delta$, $\gamma^{\prime}$, $\delta^{\prime}$ usw. offenbar andere Breiten von folgender Form
\[
\begin{array}{ll}
\gamma+a\mathrm d\AscendingNode+b\mathrm di,&\delta+c\mathrm d\AscendingNode+f\mathrm di\\
\gamma^{\prime}+a^{\prime}\mathrm d\AscendingNode+b^{\prime}\mathrm di,&\delta^{\prime}+c^{\prime}\mathrm d\AscendingNode+f^{\prime}\mathrm di\quad\text{etc.}
\end{array}
\]
wobei man die Koeffizienten $c$, $f$, $c^{\prime}$, $f^{\prime}$ usw. nach den folgenden Formeln findet
\[
\begin{array}{ll}
c=-\frac12\sin2\delta\operatorname{cotang}(\alpha-\AscendingNode),&f=\dfrac{\sin2\delta}{\sin2i}\\[5pt]
c^{\prime}=-\frac12\sin2\delta^{\prime}\operatorname{cotang}(\alpha^{\prime}-\AscendingNode),&f^{\prime}=\dfrac{\sin2\delta^{\prime}}{\sin2i}\quad\text{etc.}
\end{array}
\]
Die Koeffizienten $a$, $b$ usw. könnten wir ebenfalls auf analytischem Weg bestimmen, doch ziehe ich das folgende Verfahren vor. Ich wiederhole die eben beschriebene Rechnung und setze anstelle der Knotenlänge $\AscendingNode$ einen anderen Wert ein, der sich von ihr um einen kleinen, beliebig gewählten Betrag unterscheidet. Daraus lassen sich die Zahlenwerte der Koeffizienten $a$, $a^{\prime}$ usw. leicht gewinnen. Wiederholt man dieselbe Rechnung mit einer geringfügig geänderten Bahnneigung, erhält man entsprechend die Werte der Koeffizienten $b$, $b^{\prime}$ usw. Zugleich zeigt sich so, wie groß die Korrekturen der elliptischen Elemente ausfallen, wenn die Größen $\AscendingNode$, $i$ kleine Korrekturen erfahren.

\SourceLeaf{14}
Damit liegen zur Bestimmung der Korrekturen $\mathrm d\AscendingNode$, $\mathrm di$ \textit{vier} Gleichungen vor
\[
\begin{gathered}
\gamma-\delta+(a-c)\mathrm d\AscendingNode+(b-f)\mathrm di=0\\
\gamma^{\prime}-\delta^{\prime}+(a^{\prime}-c^{\prime})\mathrm d\AscendingNode+(b^{\prime}-f^{\prime})\mathrm di=0\\
\gamma^{\prime\prime}-\delta^{\prime\prime}+(a^{\prime\prime}-c^{\prime\prime})\mathrm d\AscendingNode+(b^{\prime\prime}-f^{\prime\prime})\mathrm di=0\\
\gamma^{\prime\prime\prime}-\delta^{\prime\prime\prime}+(a^{\prime\prime\prime}-c^{\prime\prime\prime})\mathrm d\AscendingNode+(b^{\prime\prime\prime}-f^{\prime\prime\prime})\mathrm di=0
\end{gathered}
\]
Wegen der unvermeidlichen Beobachtungsfehler lassen sich diese Gleichungen kaum genau erfüllen. Die am besten geeigneten Werte der Unbekannten $\mathrm d\AscendingNode$, $\mathrm di$ werden daher nach den in Abschnitt III von Buch II der Theoria Motus Corporum Coelestium erläuterten Grundsätzen bestimmt. Daraus lassen sich nach dem eben Gesagten zugleich die Korrekturen der übrigen Elemente leicht ableiten,
\Article{7}
Diesen Vorschriften möchte ich noch einige Bemerkungen hinzufügen.

I. Es bedarf kaum des Hinweises, dass unsere Formeln auch dann anwendbar sind, wenn die Knoten nicht als ruhend betrachtet werden. Man braucht den angenommenen Wert der Knotenlänge nur von seiner Epoche auf die vier Zeitpunkte umzurechnen und diese vier verschiedenen Werte in den Formeln für die jeweiligen vier Örter zu verwenden. Dasselbe gilt für die Bahnneigung, sofern ihre säkulare Änderung bekannt geworden ist und ihre Berücksichtigung lohnend erscheint. Will man außerdem die Störungen der heliozentrischen Breite in die Rechnung aufnehmen, so muss man sie in den vorhergehenden Gleichungen offenbar entweder von $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$ abziehen oder zu $\delta$, $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ addieren.

III. Wenn die Bahnneigung und die Exzentrizität mäßig sind, werden die Koeffizienten $a$, $b$, $a^{\prime}$, $b^{\prime}$ usw. so klein, dass man sie vernachlässigen und damit auf die oben vorgeschriebene zweite und dritte Rechnung verzichten kann. Hat man dann die Korrekturen $\mathrm d\AscendingNode$, $\mathrm di$ gefunden, so muss man, sofern sie nicht zufällig sehr klein ausfallen, die Längen in der Bahn aus den korrigierten Werten der Knotenlänge und der Bahnneigung, also $\AscendingNode+\mathrm d\AscendingNode$, $i+\mathrm di$, neu berechnen. Weichen die korrigierten Längen in der Bahn um mehrere Bogensekunden von den früheren unkorrigierten ab, so muss man die elliptischen Elemente nach Artikel 5 erneut berechnen. Übrigens wird man die Koeffizienten $m$, $n$, $m^{\prime}$ usw. kaum je neu berechnen müssen, da sich ihre Werte schon aus der ersten Annahme hinreichend genau ergeben.
\SourceLeaf{15}\SourceGathering{VI.~2}
\Article{8}
Zur besseren Erläuterung der vorhergehenden Vorschriften gebe ich hier die vollständige Rechnung an, mit der das dritte Elementensystem aus den Oppositionen der Jahre 1805, 1807, 1808, 1809 bestimmt wurde. Ich setzte die Länge des aufsteigenden Knotens für den Beginn des Jahres 1803 zu $172^{0}\,28^{\prime}\,46^{\prime\prime}8=\AscendingNode$ und die Bahnneigung zu $34^{0}\,37^{\prime}\,31^{\prime\prime}5$ an. Jene Länge rechnete ich auf die Zeitpunkte der einzelnen Oppositionen um, indem ich die Präzession $2^{\prime}\,26^{\prime\prime}01$, $3^{\prime}\,37^{\prime\prime}50$, $4^{\prime}\,39^{\prime\prime}12$, $5^{\prime}\,37^{\prime\prime}11$ addierte. Anschließend leitete ich aus den Längen die heliozentrischen Breiten ab
\[
\begin{array}{rrr}
\delta=-33^{0}&40^{\prime}&50^{\prime\prime}63\\
\delta^{\prime}=+28&14&51.24\\
\delta^{\prime\prime}=+27&20&55.86\\
\delta^{\prime\prime\prime}=-4&52&28.44
\end{array}
\]
\[
\begin{array}{ll}
c=+0.1252,&f=-0.9870\\
c^{\prime}=-0.3366.&f^{\prime}=+0.8917\\
c^{\prime\prime}=+0.3609.&f^{\prime\prime}=+0.8727\\
c^{\prime\prime\prime}=+0.6803,&f^{\prime\prime\prime}=-0{,}1811
\end{array}
\]
Ferner ergeben sich die Breitenargumente
\[
\begin{array}{rrr}
257^{0}&25^{\prime}&6^{\prime\prime}73\\
56&24&5.96\\
126&2&55.07\\
188&36&2.69
\end{array}
\]
aus denen die elliptischen Elemente zu ermitteln sind. Dazu setze ich den Winkel $\varphi=14^{0}\,10^{\prime}\,4^{\prime\prime}08$, wie er im zweiten Elementensystem gefunden wurde, und die Länge des Perihels für den Beginn des Jahres 1803 $=121^{0}\,5^{\prime}\,22^{\prime\prime}1$. Das Perihel wird ebenso wie der Knoten gegenüber den Fixsternen als unbeweglich vorausgesetzt. Sein Abstand vom aufsteigenden Knoten ist daher konstant $=308^{0}\,36^{\prime}\,35^{\prime\prime}3$. Nach den bekannten Formeln erhalten wir damit die folgenden Werte.
\[
\begin{array}{rrr@{\quad}rrr}
v=308^{0}&48^{\prime}&31^{\prime\prime}43,&M=328^{0}&15^{\prime}&45^{\prime\prime}08\\
v^{\prime}=107&47&30.66,&M^{\prime}=79&46&27.05\\
v^{\prime\prime}=177&26&19.77,&M^{\prime\prime}=175&54&28.87\\
v^{\prime\prime\prime}=239&59&27.39,&M^{\prime\prime\prime}=266&29&57.59
\end{array}
\]
\SourceLeaf{16}
\[
\begin{array}{ll}
m=-0.68517,&n=+1.18569\\
m^{\prime}=-1.06482,&n=-2.01318\\
m^{\prime\prime}=-1.59701,&n=-0.12921\\
m^{\prime\prime\prime}=-1.18352,&n=+1.93947
\end{array}
\]
Bezeichnen wir also die Korrektur der Länge des Perihels mit $\mathrm d\Pi$ und die Korrektur des Winkels $\varphi$ mit $\mathrm d\varphi$, so ergibt sich die mittlere siderische Bewegung

von der ersten bis zur zweiten Opposition innerhalb von $521.140706$ Tagen
\[
111^{0}\,30^{\prime}\,41^{\prime\prime}97-0.37965\mathrm d\Pi-3.19887\mathrm d\varphi
\]
von der zweiten bis zur dritten Opposition innerhalb von $449.277674$ Tagen
\[
96^{0}\,8^{\prime}\,1^{\prime\prime}82-0.53219\mathrm d\Pi+1.88397\mathrm d\varphi
\]
von der dritten bis zur vierten Opposition innerhalb von $422.786667$ Tagen
\[
90^{0}\,35^{\prime}\,28^{\prime\prime}72+0.41349\mathrm d\Pi+2.06868\mathrm d\varphi
\]
Daraus ergeben sich drei Ausdrücke für die mittlere tägliche siderische Bewegung
\[
\begin{gathered}
770^{\prime\prime}31398-0.0007285\mathrm d\Pi-0.0061382\mathrm d\varphi\\
770.30718-0.0011845\mathrm d\Pi+0.0041933\mathrm d\varphi\\
771.37892+0.0009780\mathrm d\Pi+0.0048930\mathrm d\varphi
\end{gathered}
\]
aus deren Vergleich sich die folgenden Gleichungen ergeben:
\[
\begin{gathered}
0=0^{\prime\prime}00680+0.0004560\mathrm d\Pi-0.0103315\mathrm d\varphi\\
0=-1.07174-0.0021625\mathrm d\Pi-0.0006997\mathrm d\varphi
\end{gathered}
\]
daraus $\mathrm d\Pi=-488^{\prime\prime}82$, $\mathrm d\varphi=-20^{\prime\prime}92$, und folglich
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont
}\par\nobreak\smallskip
Schließlich ergibt sich aus der mittleren siderischen Bewegung der Logarithmus der großen Halbachse $0.4420439$ und damit der Logarithmus des Halbparameters $0.4152361$. Da wir nun die korrigierten Werte der wahren Anomalien haben
\SourceLeaf{17}\SourceGathering{2\textsuperscript{*}}
\[
%
\]
berechnet man die Logarithmen der Radiusvektoren
\[
\begin{aligned}
\log r&=0.3531088\\
\log r^{\prime}&=0.4492406\\
\log r^{\prime\prime}&=0.5369700\\
\log r^{\prime\prime\prime}&=0.4716739
\end{aligned}
\]
Aus den Sonnentafeln haben wir ferner
\[
\begin{aligned}
\log R&=9.9937332\\
\log R^{\prime}&=0.0039862\\
\log R^{\prime\prime}&=0.0065917\\
\log R^{\prime\prime\prime}&=0.0011160
\end{aligned}
\]
woraus wir schließlich ableiten
\[
%
\]

Um die Koeffizienten $a$, $b$ usw. zu erhalten, bilde ich eine \textit{zweite Annahme}. Ich behalte die Bahnneigung bei, vergrößere aber die Knotenlänge um eine Bogenminute, sodass sie für den Beginn des Jahres 1803 $172^{0}\,29^{\prime}\,46^{\prime\prime}8$ beträgt. Setzt man dann wie in der ersten Annahme die Länge des Perihels für dieselbe Epoche $=121^{0}\,5^{\prime}\,22^{\prime\prime}1$, so findet man die wahren Anomalien
\[
%
\]
und daraus, wenn man wieder $\varphi=14^{0}\,10^{\prime}\,4^{\prime\prime}08$ setzt, die mittleren Anomalien
\SourceLeaf{18}
\[
%
\]
(Für diese Rechnung ist das übliche Verfahren übrigens entbehrlich. Es genügt, zu den in der ersten Annahme gefundenen Werten der mittleren Anomalien die Produkte aus den positiv genommenen Koeffizienten $m$, $m^{\prime}$, $m^{\prime\prime}$, $m^{\prime\prime\prime}$ und den Differenzen zwischen den entsprechenden Werten der wahren Anomalien in beiden Annahmen zu addieren, nämlich
\[
\begin{aligned}
+9^{\prime\prime}50\times0.68517&=+6^{\prime\prime}51\\
+3.40\times1.06482&=+3.62\\
+2.48\times1.59701&=+3.96\\
-12.39\times1.18352&=-14.66)
\end{aligned}
\]
Behält man die Werte der Koeffizienten $m$, $n$ usw. bei, so erhält man daraus
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont

\]

Schließlich bilde ich eine \textit{dritte Annahme}, indem ich $\AscendingNode=172^{0}\,28^{\prime}\,46^{\prime\prime}6$, $i=34^{0}\,38^{\prime}\,31^{\prime\prime}5$ setze. Daraus ergibt sich wie zuvor
\par\nobreak\smallskip
\noindent\hspace*{.06\linewidth}%
{\fontsize{9}{11}\selectfont%
\]

Der Vergleich der Werte der heliozentrischen Breiten $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, $\gamma^{\prime\prime\prime}$, die in den drei Annahmen gefunden wurden, liefert
\[
%
\]
Man erhält somit vier Gleichungen
\[
\begin{gathered}
+62^{\prime\prime}48-0.1744\mathrm d\AscendingNode+1.1957\mathrm di=0\\
+9.49+0.3578\mathrm d\AscendingNode-0.8172\mathrm di=0\\
-46.79-0.3292\mathrm d\AscendingNode-0.8685\mathrm di=0\\
-25.55-0.6915\mathrm d\AscendingNode+0.2034\mathrm di=0
\end{gathered}
\]
aus denen sich nach dem Prinzip der kleinsten Quadrate ergibt
\[
\begin{aligned}
\mathrm d\AscendingNode&=-54^{\prime\prime}41\\
\mathrm di&=-42.06
\end{aligned}
\]
sodass man erhält
\begin{center}\fontsize{9}{11}\selectfont
%
\end{center}

Die übrigen Elemente lassen sich entweder durch Vergleich der Ergebnisse der drei Annahmen gewinnen oder, genauer, durch eine neue Berechnung der Längen in der Bahn und durch Wiederholung der in Artikel 5 erläuterten Rechenschritte. Das erste Verfahren liefert
\begin{center}\fontsize{9}{11}\selectfont
%
\end{center}
\SourceLeaf{20}
Mit dem anderen Verfahren erhält man
\begin{center}\fontsize{9}{11}\selectfont
%
\end{center}
Mit diesen Elementen stimmen die oben in Artikel 3 angegebenen überein.
\Article{9}
So groß die Störungen auch sein mögen, die Pallas durch die übrigen Planeten erfährt, so zeigt doch die Erfahrung, dass an vier Oppositionen angepasste elliptische Elemente der Bewegung des Planeten während dieses ganzen Zeitraums recht gut genügen. Sie weichen sogar von seiner vorhergehenden und nachfolgenden Bewegung nur wenig ab, sofern man den Zeitraum nicht zu groß wählt. So wich etwa das zweite der in Artikel 3 angegebenen Elementensysteme bei der Opposition von 1803 um drei und bei der Opposition von 1809 um fünf Bogenminuten von der beobachteten heliozentrischen Länge ab. Unter diesen Umständen scheint es mir zur Aufstellung einer Ephemeride für die künftige Bewegung des Planeten stets am zweckmäßigsten, rein elliptische Elemente zu verwenden, die aus den vier unmittelbar vorhergehenden Oppositionen abgeleitet wurden. Die Zahl der aus den Störungen entstehenden Gleichungen wird gewiss so groß werden, dass selbst die Berechnung eines einzigen heliozentrischen Orts des Planeten beinahe so aufwendig sein muss wie die Berechnung der elliptischen Elemente nach den oben angegebenen Vorschriften. So lässt sich der geozentrische Ort des Planeten stets mit einem Fehler von wenigen Bogenminuten sicher vorhersagen. Diese Genauigkeit genügt, um den Planeten aufzufinden.
\Article{10}
Doch die Würde der Wissenschaft verlangt, dass man auf eine dauerhaftere Übereinstimmung hinwirkt, die sich offensichtlich erst erzielen lässt, wenn die Störungen in die Rechnung aufgenommen werden. Nach meinem Urteil wäre eine so langwierige und mühsame Rechnung verfrüht gewesen, solange die verfügbaren Beobachtungen einen zu kurzen Zeitraum umfassten und sich die Störungen durch die übrigen Planeten kaum bemerkbar machten. Jetzt aber, da die elliptische Bewegung nicht mehr ausreicht, um alle beobachteten Örter miteinander in Einklang zu bringen, scheint die Zeit gekommen, in der man an eine genauere Theorie denken kann. Wie ich die Berechnung der Störungen, die Pallas vor allem durch Jupiter erfährt,
\SourceLeaf{21}
am zweckmäßigsten und genauesten ausführen zu können glaube, werde ich bald an anderer Stelle ausführlicher erläutern, da sich die bei anderen Planeten verwendeten Methoden wegen der übergroßen Exzentrizität und Bahnneigung kaum oder gar nicht anwenden lassen. Im Folgenden gehe ich noch auf die elliptischen Elemente ein, die sich als Grundlage der Störungsrechnung am besten zu eignen scheinen. Ich nehme mir vor, elliptische Elemente zu gewinnen, die nicht dieser oder jener Opposition genau genügen, sondern allen bisher beobachteten so gut wie möglich. Ein Verfahren zur Ausführung dieser Aufgabe habe ich bereits in Artikel 187 der Theoria Motus Corporum Coelestium kurz beschrieben. Was ich dort allgemein behandelt habe, lässt einige Abkürzungen zu, wenn die beobachteten Örter Oppositionen sind. Außerdem fehlen in jenem Werk einige praktische Kunstgriffe, mit denen ich seit Langem die Anwendung der Methode der kleinsten Quadrate zu erleichtern pflege. Ich hoffe daher, dass die Astronomen eine etwas ausführlichere Darstellung dieser Rechnungen hier begrüßen werden. Die ganze Aufgabe besteht darin, die \textit{Korrekturen} zu bestimmen, die zu den Näherungswerten der Elemente hinzuzufügen sind, von denen vorausgesetzt wird, dass sie von allen beobachteten Örtern nur wenig abweichen. Die ganze Arbeit hängt somit von zwei Schritten ab. Zunächst sind die linearen Gleichungen aufzustellen, die die einzelnen beobachteten Örter liefern. Dann sind aus diesen Gleichungen die am besten geeigneten Werte der Unbekannten zu gewinnen.
\Article{11}
Für die näherungsweisen Elemente bezeichnen die Symbole die folgenden Größen.
\begin{description}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[$L$] die mittlere Länge des Planeten für eine beliebige Epoche
\item[$t$] die Zahl der Tage, die seit der Epoche bis zum Zeitpunkt der Beobachtung vergangen sind
\item[$\MeanMotionGlyph$] die mittlere tägliche siderische Bewegung in Bogensekunden
\item[$\Pi$] die Länge des Perihels
\item[$e=\sin\varphi$] die Exzentrizität
\item[$a$] die große Halbachse
\item[$r$] der Radiusvektor
\item[$v$] die wahre Anomalie
\item[$E$] die exzentrische Anomalie
\item[$\AscendingNode$] die Länge des aufsteigenden Knotens
\item[$i$] die Bahnneigung
\item[$u$] das Breitenargument
\item[$\lambda$] die heliozentrische Länge
\SourceLeaf{22}
\item[$\gamma$] die heliozentrische Breite
\item[$\beta$] die geozentrische Breite
\item[$R$] der Abstand der Erde von der Sonne.
\end{description}
Aufgrund der Beobachtung setze ich dagegen die folgenden Werte an.
\begin{description}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[$\alpha$] die heliozentrische Länge
\item[$\varbeta$] die geozentrische Breite.
\end{description}
Schließlich bezeichne ich mit $\mathrm dL$, $\mathrm d\MeanMotionGlyph$, $\mathrm d\Pi$ usw. die Korrekturen der Größen $L$, $\MeanMotionGlyph$, $\Pi$ usw. Damit ist $\mathrm dL+t\mathrm d\MeanMotionGlyph$ die Korrektur der mittleren Länge,
$\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi$ ist die Korrektur der mittleren Anomalie,
und somit gilt nach Artikel 15 und 16 der Theoria Motus Corp. Coel.
\[
\begin{aligned}
\mathrm dv&=\frac{aa\cos\varphi}{rr}(\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi)+\frac{aa}{rr}(2-e\cos E-ee)\sin E\mathrm d\varphi\\
\mathrm dr&=\frac ra\mathrm da+a\operatorname{tang}\varphi\sin v(\mathrm dL+t\mathrm d\MeanMotionGlyph-\mathrm d\Pi)-a\cos\varphi\cos v\mathrm d\varphi
\end{aligned}
\]
Ferner ergibt sich als Korrektur des Breitenarguments $\mathrm du=\mathrm dv+\mathrm d\Pi-\mathrm d\AscendingNode$,
und nach Artikel 52 der Theoria Motus C. C. ergibt sich die Korrektur der heliozentrischen Länge aus
\[
\mathrm d\lambda=\mathrm d\AscendingNode-\operatorname{tang}\gamma\cos(\lambda-\AscendingNode)\mathrm di+\frac{\cos i}{\cos\gamma^2}\mathrm du
\]
Daraus folgt
\[
\begin{aligned}
\mathrm d\lambda={}&\frac{aa\cos\varphi\cos i}{rr\cos\gamma^2}\mathrm dL\\
&+\frac{taa\cos\varphi\cos i}{rr\cos\gamma^2}\mathrm d\MeanMotionGlyph\\
&+\left(\frac{\cos i}{\cos\gamma^2}-\frac{aa\cos\varphi\cos i}{rr\cos\gamma^2}\right)\mathrm d\Pi\\
&+\frac{aa\cos i}{rr\cos\gamma^2}(2-e\cos E-ee)\sin E\mathrm d\varphi\\
&+\left(1-\frac{\cos i}{\cos\gamma^2}\right)\mathrm d\AscendingNode\\
&-\operatorname{tang}\gamma\cos(\lambda-\AscendingNode)\mathrm di
\end{aligned}
\]
Da ferner gilt
\[
\begin{aligned}
a^{\frac32}\MeanMotionGlyph&=\mathrm{Const.}\\
r\sin(\beta-\gamma)&=R\sin\beta\\
\operatorname{tang}\gamma&=\operatorname{tang}i\sin(\alpha-\AscendingNode)
\end{aligned}
\]
ergibt sich durch Differentiation
\SourceLeaf{23}\SourceGathering{VI.~3}
\[
\begin{gathered}
\frac{\mathrm da}{a}=-\frac{2\mathrm d\MeanMotionGlyph}{3\MeanMotionGlyph}\\[1.5pt]
\frac{\mathrm dr}{r}+\operatorname{cotang}(\varbeta-\gamma).(\mathrm d\beta-\mathrm d\gamma)=\operatorname{cotg}\beta\mathrm d\beta,\quad\text{oder}\\[1.5pt]
\mathrm d\beta=\frac{\sin\beta\cos(\beta-\gamma)}{\sin\gamma}\mathrm d\gamma-\frac{\sin\beta\sin(\beta-\gamma)}{r\sin\gamma}\mathrm dr\\[1.5pt]
\mathrm d\gamma=\frac{\sin2\gamma}{\sin2i}\mathrm di-\tfrac12\sin2\gamma\operatorname{cotang}(\alpha-\AscendingNode)\mathrm d\AscendingNode
\end{gathered}
\]
woraus sich mit dem oben entwickelten Ausdruck für $\mathrm dr$ ergibt
\[
\begin{aligned}
\mathrm d\beta={}&-\frac{a\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\mathrm dL\\
&+\left\{\frac{2\sin\beta\sin(\beta-\gamma)}{3\MeanMotionGlyph\sin\gamma}-\frac{at\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\right\}\mathrm d\MeanMotionGlyph\\
&+\frac{a\sin\beta\sin(\beta-\gamma)\operatorname{tang}\varphi\sin v}{r\sin\gamma}\mathrm d\Pi\\
&+\frac{a\sin\beta\sin(\beta-\gamma)\cos\varphi\cos v}{r\sin\gamma}\mathrm d\varphi\\
&+\frac{2\sin\beta\cos(\beta-\gamma)\cos\gamma}{\sin2i}\mathrm di\\
&-\sin\beta\cos(\beta-\gamma)\cos\gamma\operatorname{cotang}(\alpha-\AscendingNode)\mathrm d\AscendingNode
\end{aligned}
\]
Als Werte der heliozentrischen Länge und der geozentrischen Breite ergeben sich aus den korrigierten Werten der Elemente also $\lambda+\mathrm d\lambda$, $\beta+\mathrm d\beta$. Damit liefert jede Opposition zwei Gleichungen
\[
\begin{aligned}
\alpha&=\lambda+\mathrm d\lambda\\
\varbeta&=\beta+\mathrm d\beta
\end{aligned}
\]
\Article{12}
Wenden wir diese Vorschriften auf die sechs in Artikel 2 angegebenen Oppositionen der Pallas an
und legen wir der Rechnung das in Artikel 3 dargestellte zweite Elementensystem zugrunde, so erhalten wir die folgenden zwölf Gleichungen.

\GaussNewcommand{\PallasOpposition}[3]{%
  \noindent\begin{tabular}{@{}p{.69\linewidth}@{\enspace}l@{}}%
    \raggedright #1 & ${}=#2$,\\
    \raggedleft geozentrische Breite & ${}=#3$:
  \end{tabular}\par\nobreak
}
\par\Needspace{9\baselineskip}
\PallasOpposition{Aus der \textit{ersten} Opposition, mit der durch Rechnung gefundenen Länge}{277^{0}\,36^{\prime}\,20^{\prime\prime}07}{+46^{0}\,26^{\prime}\,29^{\prime\prime}19}
\[
\begin{aligned}
0={}&-183^{\prime\prime}93+0.79363\mathrm dL+143.66\mathrm d\MeanMotionGlyph+0.39493\mathrm d\Pi+0.95920\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.18856\mathrm d\AscendingNode+0.17387\mathrm di\\[1.5pt]
0={}&-6^{\prime\prime}81-0.02658\mathrm dL+46.71\mathrm d\MeanMotionGlyph+0.02658\mathrm d\Pi-0.20858\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.15946\mathrm d\AscendingNode+1.25782\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\SourceLeaf{24}
\PallasOpposition{Aus der \textit{zweiten} Opposition, mit der berechneten Länge}{337^{0}\,0^{\prime}\,36^{\prime\prime}04}{+15^{0}\,1^{\prime}\,46^{\prime\prime}71}
\[
\begin{aligned}
0={}&-0^{\prime\prime}06+0.58880\mathrm dL+358.12\mathrm d\MeanMotionGlyph+0.26208\mathrm d\Pi-0.85234\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.14912\mathrm d\AscendingNode+0.17775\mathrm di\\[1.4pt]
0={}&-3^{\prime\prime}09+0.01318\mathrm dL+28.39\mathrm d\MeanMotionGlyph-0.01318\mathrm d\Pi-0.07861\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.91704\mathrm d\AscendingNode+0.54365\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{Aus der \textit{dritten} Opposition, mit der berechneten Länge}{67^{0}\,20^{\prime}\,42^{\prime\prime}88}{-54^{0}\,31^{\prime}\,3^{\prime\prime}88}
\[
\begin{aligned}
0={}&-0^{\prime\prime}02+1.73436\mathrm dL+1846.17\mathrm d\MeanMotionGlyph-0.54603\mathrm d\Pi-2.05662\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.18833\mathrm d\AscendingNode-0.17445\mathrm di\\[1.4pt]
0={}&-8^{\prime\prime}98-0.12606\mathrm dL-227.42\mathrm d\MeanMotionGlyph+0.12606\mathrm d\Pi-0.38939\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.17176\mathrm d\AscendingNode-1.35441\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{Aus der \textit{vierten} Opposition, mit der berechneten Länge}{223^{0}\,37^{\prime}\,25^{\prime\prime}39}{+42^{0}\,11^{\prime}\,28^{\prime\prime}07}
\[
\begin{aligned}
0={}&-2^{\prime\prime}31+0.99584\mathrm dL+1579.03\mathrm d\MeanMotionGlyph+0.06456\mathrm d\Pi+1.99545\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.06040\mathrm d\AscendingNode-0.33750\mathrm di\\[1.4pt]
0={}&+2^{\prime\prime}47-0.08089\mathrm dL-67.22\mathrm d\MeanMotionGlyph+0.08089\mathrm d\Pi-0.09970\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.46359\mathrm d\AscendingNode+1.22803\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{Aus der \textit{fünften} Opposition, mit der berechneten Länge}{304^{0}\,2^{\prime}\,59^{\prime\prime}71}{+37^{0}\,44^{\prime}\,31^{\prime\prime}82}
\[
\begin{aligned}
0={}&+0^{\prime\prime}01+0.65311\mathrm dL+1329.09\mathrm d\MeanMotionGlyph+0.38994\mathrm d\Pi-0.08439\mathrm d\varphi\\
&\hspace{.11\linewidth}-0.04305\mathrm d\AscendingNode+0.34268\mathrm di\\[1.4pt]
0={}&+38^{\prime\prime}12-0.00218\mathrm dL+38.47\mathrm d\MeanMotionGlyph+0.00218\mathrm d\Pi-0.18710\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.47301\mathrm d\AscendingNode-1.14371\mathrm di
\end{aligned}
\]
\par\Needspace{9\baselineskip}
\PallasOpposition{Aus der \textit{sechsten} Opposition, mit der berechneten Länge}{359^{0}\,34^{\prime}\,46^{\prime\prime}67}{-7^{0}\,20^{\prime}\,12^{\prime\prime}13}
\[
\begin{aligned}
0={}&-317^{\prime\prime}73+0.69957\mathrm dL+1719.32\mathrm d\MeanMotionGlyph+0.12913\mathrm d\Pi-1.38787\mathrm d\varphi\\
&\hspace{.11\linewidth}+0.17130\mathrm d\AscendingNode-0.08360\mathrm di\\[1.4pt]
0={}&+117^{\prime\prime}97-0.01315\mathrm dL-43.84\mathrm d\MeanMotionGlyph+0.01315\mathrm d\Pi+0.02929\mathrm d\varphi\\
&\hspace{.11\linewidth}+1.02138\mathrm d\AscendingNode-0.27187\mathrm di
\end{aligned}
\]
Von diesen zwölf Gleichungen werden wir jedoch die zehnte ganz verwerfen, da die beobachtete geozentrische Breite zu unsicher ist.
\SourceLeaf{25}\SourceGathering{3\textsuperscript{*}}
\Article{13}
Da sich die sechs Unbekannten $\mathrm dL$, $\mathrm d\MeanMotionGlyph$ usw. nicht so bestimmen lassen, dass alle elf Gleichungen genau erfüllt sind, das heißt, dass die einzelnen Funktionen der Unbekannten auf der rechten Seite gleichzeitig $=0$ werden, werden wir diejenigen Werte ermitteln, für die die Summe der Quadrate dieser Funktionen möglichst klein ist. Sind allgemein die folgenden linearen Funktionen der Unbekannten $p$, $q$, $r$, $s$ usw. gegeben
\[
\begin{aligned}
n+ap+bq+cr+ds+\text{etc.}&=w\\
n^{\prime}+a^{\prime}p+b^{\prime}q+c^{\prime}r+d^{\prime}s+\text{etc.}&=w^{\prime}\\
n^{\prime\prime}+a^{\prime\prime}p+b^{\prime\prime}q+c^{\prime\prime}r+d^{\prime\prime}s+\text{etc.}&=w^{\prime\prime}\\
n^{\prime\prime\prime}+a^{\prime\prime\prime}p+b^{\prime\prime\prime}q+c^{\prime\prime\prime}r+d^{\prime\prime\prime}s+\text{etc.}&=w^{\prime\prime\prime}
\end{aligned}
\]
usw., so sind offenbar die Bedingungsgleichungen dafür, dass $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+w^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}=\Omega$ ein Minimum wird, die folgenden
\[
\begin{aligned}
aw+a^{\prime}w^{\prime}+a^{\prime\prime}w^{\prime\prime}+a^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
bw+b^{\prime}w^{\prime}+b^{\prime\prime}w^{\prime\prime}+b^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
cw+c^{\prime}w^{\prime}+c^{\prime\prime}w^{\prime\prime}+c^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
dw+d^{\prime}w^{\prime}+d^{\prime\prime}w^{\prime\prime}+d^{\prime\prime\prime}w^{\prime\prime\prime}+\text{etc.}&=0\\
\text{etc.\quad oder}&
\end{aligned}
\]
wenn wir der Kürze halber bezeichnen
\[
\begin{array}{ll}
an+a^{\prime}n^{\prime}+a^{\prime\prime}n^{\prime\prime}+a^{\prime\prime\prime}n^{\prime\prime\prime}+\text{etc.}&\text{mit }[an]\\
aa+a^{\prime}a^{\prime}+a^{\prime\prime}a^{\prime\prime}+a^{\prime\prime\prime}a^{\prime\prime\prime}+\text{etc.}&\text{mit }[aa]\\
ab+a^{\prime}b^{\prime}+a^{\prime\prime}b^{\prime\prime}+a^{\prime\prime\prime}b^{\prime\prime\prime}+\text{etc.}&\text{mit }[ab]\\
\text{etc.}&\\
bb+b^{\prime}b^{\prime}+b^{\prime\prime}b^{\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}+\text{etc.}&\text{mit }[bb]\\
bc+b^{\prime}c^{\prime}+b^{\prime\prime}c^{\prime\prime}+b^{\prime\prime\prime}c^{\prime\prime\prime}+\text{etc.}&\text{mit }[bc]\\
\text{etc. etc.}&
\end{array}
\]
sind $p$, $q$, $r$, $s$ usw. durch Elimination aus den folgenden Gleichungen zu bestimmen
\[
\begin{aligned}{}
{[an]}+[aa]p+[ab]q+[ac]r+[ad]s+\text{etc.}&=0\\
{[bn]}+[ab]p+[bb]q+[bc]r+[bd]s+\text{etc.}&=0\\
{[cn]}+[ac]p+[bc]q+[cc]r+[cd]s+\text{etc.}&=0\\
{[dn]}+[ad]p+[bd]q+[cd]r+[dd]s+\text{etc.}&=0\\
\text{etc.}&
\end{aligned}
\]
\SourceLeaf{26}
Sobald die Zahl der Unbekannten $p$, $q$, $r$, $s$ usw. etwas größer ist, erfordert die Elimination jedoch eine sehr langwierige und mühsame Rechnung, die sich auf folgende Weise erheblich verkürzen lässt. Außer den Koeffizienten $[an]$, $[aa]$, $[ab]$ usw., deren Zahl $=\tfrac12(ii+3i)$ ist, wenn die Zahl der Unbekannten $=i$ ist, setze ich auch voraus, dass $nn+n^{\prime}n^{\prime}+n^{\prime\prime}n^{\prime\prime}+n^{\prime\prime\prime}n^{\prime\prime\prime}+\text{etc.}=[nn]$ berechnet worden ist. Dann ist leicht einzusehen, dass gilt
\[
\begin{aligned}
\Omega={}&[nn]+2[an]p+2[bn]q+2[cn]r+2[dn]s+\text{etc.}\\
&+[aa]pp+2[ab]pq+2[ac]pr+2[ad]ps+\text{etc.}\\
&\qquad+[bb]qq+2[bc]qr+2[bd]qs+\text{etc.}\\
&\qquad\qquad+[cc]rr+2[cd]rs+\text{etc.}\\
&\qquad\qquad\qquad+[dd]ss+\text{etc.}\\
&\qquad\qquad\qquad\qquad\text{etc.}
\end{aligned}
\]
Bezeichnen wir also
\[
{[an]}+[aa]p+[ab]q+[ac]r+[ad]s+\text{etc.}\quad\text{mit}\quad A
\]
so ist klar, dass alle Teile von $\dfrac{A^2}{[aa]}$, die den Faktor $p$ enthalten, in $\Omega$ vorkommen und somit $\Omega-\dfrac{A^2}{[aa]}$ eine von $p$ unabhängige Funktion ist. Setzen wir daher
\[
\begin{aligned}{}
{[nn]}-\frac{[an]^2}{[aa]}&=[nn,1]\\
{[bn]}-\frac{[an].[ab]}{[aa]}&=[bn,1]\\
{[cn]}-\frac{[an].[ac]}{[aa]}&=[cn,1]\\
{[dn]}-\frac{[an].[ad]}{[aa]}&=[dn,1]\quad\text{etc.}\\
{[bb]}-\frac{[ab]^2}{[aa]}&=[bb,1]\\
{[bc]}-\frac{[ab].[ac]}{[aa]}&=[bc,1]\\
{[bd]}-\frac{[ab].[ad]}{[aa]}&=[bd,1]\quad\text{etc. etc.: ergibt sich}
\end{aligned}
\]
\[
\begin{aligned}
\Omega-\frac{A^2}{[aa]}={}&[nn,1]+2[bn,1]q+2[cn,1]r+2[dn,1]s+\text{etc.}\\
&+[bb,1]qq+2[bc,1]qr+2[bd,1]qs+\text{etc.}\\
&\qquad+[cc,1]rr+2[cd,1]rs+\text{etc.}\\
&\qquad\qquad+[dd,1]ss+\text{etc.}\\
&\qquad\qquad\qquad\text{etc.}
\end{aligned}
\]
Diese Funktion bezeichnen wir mit $\Omega^{\prime}$.

\SourceLeaf{27}
Setzen wir ebenso
\[
{[bn,1]}+[bb,1]q+[bc,1]r+[bd,1]s+\text{etc.}=B
\]
so ist $\Omega^{\prime}-\dfrac{B^2}{[bb,1]}$ eine von $q$ unabhängige Funktion, die wir $=\Omega^{\prime\prime}$ setzen. Auf dieselbe Weise setzen wir
\[
\begin{aligned}{}
{[nn,1]}-\frac{[bn,1]^2}{[bb,1]}&=[nn,2]\\
{[cn,1]}-\frac{[bn,1].[bc,1]}{[bb,1]}&=[cn,2]\\
{[cc,1]}-\frac{[bc,1]^2}{[bb,1]}&=[cc,2]\\
\text{etc. etc.\quad und}&
\end{aligned}
\]
\[
{[cn,2]}+[cc,2]r+[cd,2]s+\text{etc.}=C
\]
sodass $\Omega^{\prime\prime}-\dfrac{C^2}{[cc,2]}$ auch von $r$ unabhängig ist. Wir fahren ebenso fort, bis wir in der Folge $\Omega$, $\Omega^{\prime}$, $\Omega^{\prime\prime}$ usw. zu einem von allen Unbekannten unabhängigen Glied gelangen. Es lautet $[nn,\mu]$, wenn die Zahl der Unbekannten $p$, $q$, $r$, $s$ usw. mit $\mu$ bezeichnet wird. Wir haben also
\[
\Omega=\frac{A^2}{[aa]}+\frac{B^2}{[bb,1]}+\frac{C^2}{[cc,2]}+\frac{D^2}{[dd,3]}+\text{etc.}+[nn,\mu]
\]
Da nun $\Omega=ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}\text{ etc.}$ seiner Natur nach keinen negativen Wert annehmen kann, lässt sich leicht zeigen, dass die Divisoren $[aa]$, $[bb,1]$, $[cc,2]$, $[dd,3]$ usw. notwendig \textit{positiv} sein müssen (der Kürze halber führe ich diesen Beweis hier jedoch nicht näher aus). Daraus folgt unmittelbar, dass sich der kleinste Wert von $\Omega$ ergibt, wenn man $A=0$, $B=0$, $C=0$, $D=0$ usw. setzt. Aus diesen $(\mu)$ Gleichungen sind also die Unbekannten $p$, $q$, $r$, $s$ usw. zu bestimmen. Das gelingt sehr leicht in umgekehrter Reihenfolge, da die letzte Gleichung offenbar nur eine Unbekannte enthält, die vorletzte zwei und so weiter. Zugleich hat dieses Verfahren den Vorzug, dass sich daraus der kleinste Wert der Summe $\Omega$ unmittelbar ergibt, da er offenbar $=[nn,\mu]$ ist.
\Article{14}
Wenden wir diese Vorschriften nun auf unser Beispiel an. Hier sind $p$, $q$, $r$, $s$ usw. die Größen $\mathrm dL$, $\mathrm d\MeanMotionGlyph$, $\mathrm d\Pi$, $\mathrm d\varphi$, $\mathrm d\AscendingNode$, $\mathrm di$. Nach sorgfältiger Durchführung der Rechnung fand ich die folgenden Zahlenwerte.
\SourceLeaf{28}
{\fontsize{9}{11}\selectfont
\[

\end{array}
\]
}
Zur Bestimmung der Unbekannten haben wir also die folgenden sechs Gleichungen.
\[
\begin{aligned}
0={}&+17^{\prime\prime}11+5.42383\mathrm di\\
0={}&+75^{\prime\prime}23+2.22346\mathrm d\AscendingNode-0.37766\mathrm di\\
0={}&+25^{\prime\prime}66+9.29213\mathrm d\varphi-0.36175\mathrm d\AscendingNode-0.57384\mathrm di\\
0={}&-115^{\prime\prime}81+0.71612\mathrm d\Pi+1.11063\mathrm d\varphi-0.06392\mathrm d\AscendingNode+0.25868\mathrm di\\
0={}&-13854^{\prime\prime}+2458225\mathrm d\MeanMotionGlyph+62.13\mathrm d\Pi-510.58\mathrm d\varphi+213{,}84\mathrm d\AscendingNode\\
&\phantom{-13854^{\prime\prime}+2458225\mathrm d\MeanMotionGlyph+62.13\mathrm d\Pi-510.58\mathrm d\varphi}+73.45\mathrm di\\[4pt]
0={}&-371^{\prime\prime}09+5.91569\mathrm dL+7203.91\mathrm d\MeanMotionGlyph-0.09344\mathrm d\Pi-2.28516\mathrm d\varphi\\
&\phantom{-371^{\prime\prime}09+5.91569\mathrm dL+7203.91\mathrm d\MeanMotionGlyph}-0.34664\mathrm d\AscendingNode-0.18194\mathrm di
\end{aligned}
\]
\SourceLeaf{29}
aus denen sich ergibt
\[
\begin{aligned}
\mathrm di&=-3^{\prime\prime}15\\
\mathrm d\AscendingNode&=-34^{\prime\prime}37\\
\mathrm d\varphi&=-4^{\prime\prime}29\\
\mathrm d\Pi&=+166^{\prime\prime}44\\
\mathrm d\MeanMotionGlyph&=+0^{\prime\prime}054335\\
\mathrm dL&=-3^{\prime\prime}06
\end{aligned}
\]

Die korrigierten elliptischen Elemente, die allen sechs Oppositionen möglichst genau genügen, sind somit die folgenden.
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{@{}p{.74\linewidth}@{\hspace{5pt}}r@{}}
Epoche der mittleren Länge 1803, am Göttinger Meridian&$221^{0}\,34^{\prime}\,53^{\prime\prime}64$\\
Mittlere tropische tägliche Bewegung\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$770^{\prime\prime}5010$\\
Länge des Perihels 1803\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$121^{0}\,8^{\prime}\,8^{\prime\prime}54$\\
Länge des aufsteigenden Knotens 1803\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$172\quad28\quad12.43$\\
Bahnneigung\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34\quad37\quad28.35$\\
Exzentrizität $=\sin14^{0}\,9^{\prime}\,59^{\prime\prime}79$\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.2447424$\\
Logarithmus der großen Halbachse\hfill $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.4422071$
\end{tabular}\end{center}
\Article{15}
Setzen wir die eben gefundenen Werte der Korrekturen $\mathrm dL$, $\mathrm d\MeanMotionGlyph$ usw. in die zwölf Gleichungen aus Artikel 12 ein, so erhalten wir die folgenden Differenzen zwischen den beobachteten und berechneten Werten der heliozentrischen Längen und der geozentrischen Breiten.
\GaussNewcommand{\PallasDifference}[2]{%
  \makebox[11pt][c]{$#1$}\makebox[39pt][r]{$#2$}%
}
\begin{center}\begin{tabular}{c|c|c}
Bei der Opposition&\multicolumn{2}{c}{Differenz}\\
des Jahres&\multicolumn{1}{c|}{der Länge}&\multicolumn{1}{c}{der Breite}\\\hline
1803&\PallasDifference{-}{111^{\prime\prime}00}&\PallasDifference{-}{8^{\prime\prime}31}\\
1804&\PallasDifference{+}{59.18}&\PallasDifference{-}{36.67}\\
1805&\PallasDifference{+}{19.92}&\PallasDifference{+}{0.07}\\
1807&\PallasDifference{+}{85.77}&\PallasDifference{+}{25.01}\\
1808&\PallasDifference{+}{135.88}&\PallasDifference{+}{28.72}\\
1809&\PallasDifference{-}{216.54}&\PallasDifference{+}{83.01}
\end{tabular}\end{center}
%
%
\begingroup
\pagestyle{empty}
\fancypagestyle{gaussVICometTitleGathering}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][l]{%
    \hspace*{.025\textwidth}{\footnotesize\bfseries VI.}\hfill
    {\normalsize\bfseries 4}\hspace*{.18\textwidth}}}%
}
\SourceLeaf{30}
\pdfbookmark[0]{Beobachtungen des zweiten Kometen von 1813. Titel}{de-cometa1813-title}\hypertarget{de-cometa1813-title}{}\zlabel{de-cometa1813-title}
\vspace*{.185\textheight}
{\centering
{\Large BEOBACHTUNGEN\par}
\vspace{9pt}
{\fontsize{16}{19}\selectfont DES ZWEITEN KOMETEN VON 1813\par}
\vspace{9pt}
{\large ANGESTELLT AN DER GÖTTINGER STERNWARTE\par}
\vspace{10pt}
{\small MIT\par}
\vspace{8pt}
{\small EINIGEN BEMERKUNGEN ZUR BERECHNUNG\par
PARABOLISCHER BAHNEN\par}
\vspace{37pt}
{\small\leavevmode
\pdfliteral direct{/Span << /ActualText (VON) >> BDC}%
\textls[260]{VON}%
\pdfliteral direct{EMC}\par}
\vspace{29pt}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{27pt}
{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par AM 10. SEPTEMBER 1813 VORGELEGT.\par}
}
\vfill
\centerline{\rule{.62\linewidth}{.3pt}}\smallskip
{\centering\fontsize{8.9}{11}\selectfont
Commentationes societatis regiae scientiarum Gottingensis recentiores.\enspace Bd.~\textsc{ii}.\par
Göttingen \textsc{mdcccxiii}.\par}
\smallskip\centerline{\rule{.62\linewidth}{.3pt}}\medskip
\thispagestyle{gaussVICometTitleGathering}
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{31}\null\par
\clearpage
%
\SourceLeaf{32}
\fancyhead[L]{\small BEOBACHTUNGEN DES ZWEITEN KOMETEN VON 1813}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-cometae-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Beobachtungen des zweiten Kometen von 1813}{de-cometae}\hypertarget{de-cometae}{}\zlabel{de-cometae}
\begin{center}
{\large BEOBACHTUNGEN}\par\medskip
{\Large DES ZWEITEN KOMETEN VON 1813}\par\medskip
ANGESTELLT AN DER GÖTTINGER STERNWARTE\par\medskip
MIT\par\medskip
EINIGEN BEMERKUNGEN ZUR BERECHNUNG PARABOLISCHER BAHNEN.\par\smallskip
\rule{.09\linewidth}{.3pt}
\end{center}

Am 7. April begann ich selbst, den Kometen an unserer Sternwarte zu beobachten, nachdem ihn mein lieber Kollege, der angesehene \textsc{Harding}, am 3. April dieses Jahres im Sternbild des Poniatowskischen Stiers entdeckt hatte. Mit einem Kreismikrometer, das an einem zehnfüßigen Fernrohr angebracht war, erhielt ich folgende Bestimmungen:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&Mittl. Gött. Zeit&Scheinb. Rektasz.&\multicolumn{2}{c}{Scheinb. Dekl.}\\\hline
Apr. 7&$13^{\mathrm h}\;12^{\mathrm m}\;2^{\mathrm s}$&$271^{0}\;7^{\prime}\;19^{\prime\prime}3$&$5^{0}\;34^{\prime}\;36^{\prime\prime}7$&Nördl.\\
9&$13\;35\;40$&$270\;10\;33.5$&$4\;11\;3.4$&—\\
11&$13\;17\;43$&$269\;1\;19.9$&$2\;33\;0.7$&—\\
14&$13\;7\;36$&$266\;44\;5.5$&$0\;33\;0.8$&Südl.\\
21&$14\;23\;0$&$256\;39\;19.3$&$12\;57\;56.0$&—
\end{tabular}\end{center}

Der angesehene \textsc{Harding} stellte später mit dem Mauerquadranten folgende Beobachtungen an:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
Apr. 21&$15^{\mathrm h}\;7^{\mathrm m}\;21^{\mathrm s}$&$256^{0}\;34^{\prime}\;19^{\prime\prime}6$&$13^{0}\;2^{\prime}\;26^{\prime\prime}5$&Südl.\\
24&$14\;22\;50$&$248\;23\;21$&$21\;45\;2$&\\
25&$14\;4\;21$&$244\;44\;42$&$25\;10\;42$&
\end{tabular}\end{center}

Am 24. und 25. April war der Komet auch mit bloßem Auge sehr deutlich zu sehen. In den folgenden Nächten war der Himmel von Wolken bedeckt, und bald setzte der rasche Abstieg des Kometen nach Süden den Beobachtungen ein Ende.

\SourceLeaf{33}\SourceGathering{4\textsuperscript{*}}
Es scheint überflüssig, hier die parabolischen Elemente zu wiederholen, die ich gleich zu Beginn selbst aus den ersten drei Beobachtungen abgeleitet hatte. Mit ihrer genaueren Ausarbeitung betraute ich einen sehr geübten und erfahrenen Rechner, Dr. \textsc{Gerling}. Ihm verdanken wir die folgenden korrigierten Elemente, die so gut wie möglich an alle Beobachtungen angepasst sind, sowohl an unsere eigenen als auch an die, die der angesehene \textsc{Olbers} übersandt hatte.
\par\medskip
\noindent\begin{minipage}{.975\linewidth}\small
\noindent\makebox[\linewidth][s]{Logarithmus der Periheldistanz\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$0.0849212$}\par
\noindent Zeit des Periheldurchgangs für den Göttinger Meridian\par
\noindent\makebox[\linewidth][r]{1813 Mai $19.44507$}\par
\noindent\makebox[\linewidth][s]{Länge des Perihels\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$197^{0}\;43^{\prime}\;7^{\prime\prime}7$}\par
\noindent\makebox[\linewidth][s]{Länge des aufsteigenden Knotens\hfill.\hfill.\hfill.\hfill.\hfill,\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$42\;40\;15.2$}\par
\noindent\makebox[\linewidth][s]{Bahnneigung\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill$81\;2\;11.8$}\par
\noindent \textit{Rückläufige} Bewegung.\par
\end{minipage}\par\medskip

\Needspace{11\baselineskip}
Der angesehene \textsc{Olbers} stellte folgende Beobachtungen an:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&Mittl. Bremer Zeit&Scheinb. Rektasz.&\multicolumn{2}{c}{Scheinb. Dekl.}\\\hline
Apr. 14&$13^{\mathrm h}\;31^{\mathrm m}\;4^{\mathrm s}$&$266^{0}\;42^{\prime}\;51^{\prime\prime}2$&$0^{0}\;34^{\prime}\;22^{\prime\prime}8$&Südl.\\
15&$12\;14\;29$&$265\;48\;47.9$&$1\;46\;4.5$&\\
19&$11\;38\;0$&$260\;40\;39.1$&$8\;15\;23.7$&\\
21&$12\;0\;35$&$256\;51\;59.3$&$12\;42\;54.3$&\\
24&$11\;58\;38$&$248\;43\;57.7$&$21\;25\;9.8$&\\
25&$11\;41\;30$&$245\;8\;18.0$&$24\;49\;2.4$&\\
&$12\;5\;38$&$245\;4\;3.0$&$24\;54\;16.4$&
\end{tabular}\end{center}

Hinzu kam eine Beobachtung des angesehenen \textsc{Bouvard} an der Kaiserlichen Sternwarte in Paris:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r l}
1813&Mittl. Pariser Zeit&Scheinb. Rektasz.&\multicolumn{2}{c}{Scheinb. Dekl.}\\\hline
Apr. 13&$16^{\mathrm h}\;22^{\mathrm m}\;2^{\mathrm s}$&$267^{0}\;27^{\prime}\;18^{\prime\prime}$&$0^{0}\;24^{\prime}\;46^{\prime\prime}$&Nördl.
\end{tabular}\end{center}

Die Rechnungen des angesehenen \textsc{Gerling} zeigen, wie gut die oben angegebenen Elemente mit den einzelnen Beobachtungen übereinstimmen:
\SourceLeaf{34}
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r|r|r|l}
&\multicolumn{2}{c|}{Differenz}&\\
&Rektasz.&Dekl.&Beobachter\\\hline
Apr. 7&$+3^{\prime\prime}8$&$+8^{\prime\prime}5$&Gauss\\
9&$+2.0$&$+34.3$&Gauss\\
11&$-5.3$&$-17.7$&Gauss\\
13&$-1.6$&$-0.4$&Bouvard\\
14&$-7.4$&$-28.6$&Gauss\\
&$+2.7$&$-8.4$&Olbers\\
15&$-0.9$&$+28.7$&Olbers\\
19&$-25.1$&$+103.9$&Olbers\\
21&$-56.6$&$-59.2$&Olbers\\
&$-30.1$&$-5.2$&Gauss\\
&$-22.8$&$-24.1$&Harding\\
24&$-45.2$&$-41.4$&Olbers\\
&$+0.4$&$-11.6$&Harding\\
25&$-23.3$&$-67.8$&Olbers\\
&$-9.4$&$-27.4$&Olbers\\
&$+9.7$&$+1.4$&Harding
\end{tabular}\end{center}

Bei diesem Vergleich wurden sowohl die Aberration als auch die Parallaxe gebührend berücksichtigt.
\par\nobreak\smallskip
\noindent\makebox[\linewidth][c]{\rule{.225\linewidth}{.3pt}}\par\medskip

Ich möchte einige Rechenabkürzungen hinzufügen, die ich bei der ersten Bestimmung einer parabolischen Bahn nach der Methode des angesehenen \textsc{Olbers} oft mit Vorteil benutzt habe. Mit ihnen lässt sich diese ohnehin schon rasche Methode, wie es scheint, weiter abkürzen oder besser an die numerische Rechnung anpassen. Sie betreffen die Berechnung der Radiusvektoren und vor allem die Sehne zwischen dem ersten und dem letzten Ort. Der angesehene \textsc{Olbers} verwendet dazu Ausdrücke der Form $\BareRoot{(f+g\rho+h\rho\rho)}$. Die Koeffizienten $f$, $g$, $h$ bestimmt er durch recht einfache Rechenschritte. In den meisten Fällen erreicht man damit jedoch nur dann ausreichende Genauigkeit, wenn man sie mit den größeren Logarithmentafeln ausführt, die auf sieben oder wenigstens sechs Dezimalstellen berechnet sind. Ich habe dafür andere Ausdrücke eingesetzt, die sich an sich etwas leichter berechnen lassen und außerdem den Vorteil haben, dass für alle Rechenschritte fünf Dezimalstellen und damit die kleineren Logarithmentafeln genügen. Das Wesentliche ist Folgendes. Es seien
\SourceLeaf{35}
\par\noindent\hspace*{.06\linewidth}%
\begin{tabular}[t]{@{}l@{\enspace}p{.70\linewidth}@{}}
  $\odot$, $\odot^{\prime}$, $\odot^{\prime\prime}$ & die Längen der Sonne bei der ersten, zweiten und dritten Beobachtung\\
  $R$, $R^{\prime}$, $R^{\prime\prime}$ & die Entfernungen der Sonne von der Erde\\
  $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ & die geozentrischen Längen und\\
  $\varbeta$, $\varbeta^{\prime}$, $\varbeta^{\prime\prime}$ & die geozentrischen Breiten des Kometen\\
  $r$, $r^{\prime}$, $r^{\prime\prime}$ & seine Entfernungen von der Sonne\\
  $\rho$, $\rho^{\prime}$, $\rho^{\prime\prime}$ & seine verkürzten Entfernungen von der Erde\\
  $t$, $t^{\prime}$, $t^{\prime\prime}$ & die Beobachtungszeiten\\
  \multicolumn{2}{@{}l@{}}{$k$\quad die Sehne zwischen dem ersten und dem dritten Ort des Kometen}\\
  \multicolumn{2}{@{}l@{}}{$M=\frac{\rho^{\prime\prime}}{\rho}$}
\end{tabular}\par\medskip

Damit sieht man leicht, dass gilt
\[
\begin{aligned}{}
{[1]}\quad r&=\BareRoot{[(\rho\cos\alpha-R\cos\odot)^2}\\
&\qquad +(\rho\sin\alpha-R\sin\odot)^2+\rho\rho\operatorname{tang}\varbeta^2]\\
{[2]}\quad r^{\prime\prime}&=\BareRoot{[(M\rho\cos\alpha^{\prime\prime}-R^{\prime\prime}\cos\odot^{\prime\prime})^2}\\
&\qquad +(M\rho\sin\alpha^{\prime\prime}-R^{\prime\prime}\sin\odot^{\prime\prime})^2\\
&\qquad +MM\rho\rho\operatorname{tang}{\varbeta^{\prime\prime}}^2]\\
{[3]}\quad k&=\BareRoot{[(M\rho\cos\alpha^{\prime\prime}-\rho\cos\alpha-R^{\prime\prime}\cos\odot^{\prime\prime}+R\cos\odot)^2}\\
&\qquad +(M\rho\sin\alpha^{\prime\prime}-\rho\sin\alpha-R^{\prime\prime}\sin\odot^{\prime\prime}+R\sin\odot)^2\\
&\qquad +(M\rho\operatorname{tang}\varbeta^{\prime\prime}-\rho\operatorname{tang}\varbeta)^2]
\end{aligned}
\]
Die Gleichungen 1 und 2 nehmen folgende Form an
\[
\begin{aligned}
r&=\BareRoot{\left(\frac{\rho\rho}{\cos\varbeta^2}-2\rho R\cos(\alpha-\odot^{\prime\prime})+RR\right)}\\
r^{\prime\prime}&=\BareRoot{\left(\frac{MM\rho\rho}{\cos{\varbeta^{\prime\prime}}^2}-2M\rho R^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})+R^{\prime\prime}R^{\prime\prime}\right)}
\end{aligned}
\]
Setzen wir also
\[
\begin{aligned}
\cos\varbeta\cos(\alpha-\odot)&=\cos\psi, & R\sin\psi&=B\\
\cos\varbeta^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})&=\cos\psi^{\prime\prime}, & R^{\prime\prime}\sin\psi^{\prime\prime}&=B^{\prime\prime}
\end{aligned}
\]
so erhalten wir
\[
\begin{aligned}
r&=\BareRoot{\left[\left(\frac{\rho}{\cos\varbeta}-R\cos\psi\right)^2+BB\right]}\\
r^{\prime\prime}&=\BareRoot{\left[\left(\frac{M\rho}{\cos\varbeta^{\prime\prime}}-R^{\prime\prime}\cos\psi^{\prime\prime}\right)^2+B^{\prime\prime}B^{\prime\prime}\right]}
\end{aligned}
\]

Bestimmen wir ferner die fünf Hilfsgrößen $g$, $G$, $h$, $H$, $\zeta$ so, dass gilt
\SourceLeaf{36}
\[
\begin{aligned}
R^{\prime\prime}\cos\odot^{\prime\prime}-R\cos\odot&=g\cos G\\
R^{\prime\prime}\sin\odot^{\prime\prime}-R\sin\odot&=g\sin G\\
M\cos\alpha^{\prime\prime}-\cos\alpha&=h\cos\zeta\cos H\\
M\sin\alpha^{\prime\prime}-\sin\alpha&=h\cos\zeta\sin H\\
M\operatorname{tang}\varbeta^{\prime\prime}-\operatorname{tang}\varbeta&=h\sin\zeta
\end{aligned}
\]
so geht Formel 3 in die folgende über
\[
\begin{aligned}
k&=\BareRoot{[(\rho h\cos\zeta\cos H-g\cos G)^2}\\
&\qquad +(\rho h\cos\zeta\sin H-g\sin G)^2+\rho\rho hh\sin\zeta^2]\\
&=\BareRoot{(\rho\rho hh-2\rho hg\cos\zeta\cos(G-H)+gg)}
\end{aligned}
\]
Setzen wir also
\[
\cos\zeta\cos(G-H)=\cos\varphi,\quad g\sin\varphi=A
\]
so gilt
\[
k=\BareRoot{[(\rho h-g\cos\varphi)^2+AA]}
\]
oder, wenn wir zusätzlich $\rho h-g\cos\varphi=u$ setzen,
\[
k=\BareRoot{(uu+AA)}
\]

Wir glauben, dass es vielen Lesern willkommen sein wird, wenn wir hier sämtliche zu diesen Umformungen gehörenden Rechenschritte nochmals in der richtigen Reihenfolge darstellen und auch alle übrigen Schritte hinzufügen. So findet sich hier alles beisammen, was zur ersten Berechnung einer parabolischen Bahn erforderlich ist. Zugleich erläutern wir diese Vorschriften mit Zahlen zu unserem Kometen. Wir wählen dazu unsere Beobachtungen vom 7., 14. und 21. April, deren Reduktion die folgenden \textit{Daten} liefert:
\[
\begin{array}{rcrrr@{\qquad}rcrrr}
t&=&\multicolumn{3}{l}{7.55002}&&&&&\\
t^{\prime}&=&\multicolumn{3}{l}{14.54694}&&&&&\\
t^{\prime\prime}&=&\multicolumn{3}{l}{21.59931}&&&&&\\
\alpha&=&271^{0}&16^{\prime}&38^{\prime\prime}&\varbeta&=&+29^{0}&2^{\prime}&0^{\prime\prime}\\
\alpha^{\prime}&=&266&27&22&\varbeta^{\prime}&=&+22&52&18\\
\alpha^{\prime\prime}&=&256&48&8&\varbeta^{\prime\prime}&=&+9&53&12\\
\odot&=&17&47&41&\log R&=&\multicolumn{3}{l}{0.00091}\\
\odot^{\prime}&=&24&38&45&\log R^{\prime}&=&\multicolumn{3}{l}{0.00175}\\
\odot^{\prime\prime}&=&31&31&25&\log R^{\prime\prime}&=&\multicolumn{3}{l}{0.00260}
\end{array}
\]

\SourceLeaf{37}
I. Der \textit{erste} Rechenschritt besteht darin, einen Näherungswert für $M$ zu bestimmen. Ihn liefert die Formel
\[
M=\frac{t^{\prime\prime}-t^{\prime}}{t^{\prime}-t}.\frac{\operatorname{tang}\varbeta^{\prime}\sin(\alpha-\odot^{\prime})-\operatorname{tang}\varbeta\sin(\alpha^{\prime}-\odot^{\prime})}{\operatorname{tang}\varbeta^{\prime\prime}\sin(\alpha^{\prime}-\odot^{\prime})-\operatorname{tang}\varbeta^{\prime}\sin(\alpha^{\prime\prime}-\odot^{\prime})}
\]
In unserem Beispiel ergibt sich $\log M=9.75799$.

II. Nun sind die Größen $g$, $G$, $h$, $H$, $\zeta$ nach den folgenden Formeln zu bestimmen. Sie sind offensichtlich den oben angegebenen gleichwertig und für die Rechnung bequemer.
\[
\begin{aligned}
R^{\prime\prime}\cos(\odot^{\prime\prime}-\odot)-R&=g\cos(G-\odot)\\
R^{\prime\prime}\sin(\odot^{\prime\prime}-\odot)&=g\sin(G-\odot)\\
M-\cos(\alpha^{\prime\prime}-\alpha)&=h\cos\zeta\cos(H-\alpha^{\prime\prime})\\
\sin(\alpha^{\prime\prime}-\alpha)&=h\cos\zeta\sin(H-\alpha^{\prime\prime})\\
M\operatorname{tang}\varbeta^{\prime\prime}-\operatorname{tang}\varbeta&=h\sin\zeta
\end{aligned}
\]

In unserem Beispiel ergibt sich
\[
\begin{array}{rcrrr}
G&=&113^{0}&43^{\prime}&57^{\prime\prime}\\
\log g&=&\multicolumn{3}{l}{9.38029}\\
H&=&109^{0}&5^{\prime}&49^{\prime\prime}\\
\zeta&=&44&13&9\\
\log h&=&\multicolumn{3}{l}{9.81477}
\end{array}
\]

III. Danach setzen wir
\[
\begin{aligned}
\cos\zeta\cos(G-H)&=\cos\varphi\\
\cos\varbeta\cos(\alpha-\odot)&=\cos\psi\\
\cos\varbeta^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})&=\cos\psi^{\prime\prime}\\[5pt]
g\sin\varphi&=A\\
R\sin\psi&=B\\
R^{\prime\prime}\sin\psi^{\prime\prime}&=B^{\prime\prime}
\end{aligned}
\]
Wenn sich bei dieser Rechnung die Kosinuswerte der Winkel $\varphi$, $\psi$, $\psi^{\prime\prime}$ nur wenig von eins unterscheiden, empfiehlt es sich, sechs oder sogar sieben Stellen zu verwenden. Die Winkel $\varphi$, $\psi$, $\psi^{\prime\prime}$ selbst braucht man nicht in Grad, Minuten und Sekunden anzugeben, da es genügt, von den Logarithmen der Kosinuswerte unmittelbar zu denen der Sinuswerte überzugehen.

\SourceLeaf{38}
In unserem Beispiel ergibt sich
\[
\begin{aligned}
\log A&=9.22527\\
\log B&=9.98706\\
\log B^{\prime\prime}&=9.86038
\end{aligned}
\]

IV. Schließlich setze man
\[
\begin{aligned}
h\cos\varbeta&=b\\
\frac{h\cos\varbeta^{\prime\prime}}{M}&=b^{\prime\prime}\\
g\cos\varphi-bR\cos\psi&=c\\
g\cos\varphi-b^{\prime\prime}R^{\prime\prime}\cos\psi^{\prime\prime}&=c^{\prime\prime}
\end{aligned}
\]
In unserem Beispiel
\[
\begin{aligned}
\log b&=9.75645\\
\log b^{\prime\prime}&=0.05028\\
c&=+0.31365\\
c^{\prime\prime}&=+0.95443
\end{aligned}
\]

V. Nach diesen Vorbereitungen hängen die Radiusvektoren $r$, $r^{\prime\prime}$ und die Sehne $k$ wie folgt von der Unbekannten $u$ ab
\[
\begin{aligned}
r&=\BareRoot{\left[\left(\frac{u+c}{b}\right)^2+BB\right]}\\
r^{\prime\prime}&=\BareRoot{\left[\left(\frac{u+c^{\prime\prime}}{b^{\prime\prime}}\right)^2+B^{\prime\prime}B^{\prime\prime}\right]}\\
k&=\BareRoot{(uu+AA)}
\end{aligned}
\]
Die Unbekannte ist durch Probieren so zu bestimmen, dass die folgende Gleichung erfüllt ist
\[
(r+r^{\prime\prime}+k)^{\frac32}-(r+r^{\prime\prime}-k)^{\frac32}=\frac{t^{\prime\prime}-t}{m}
\]
Dabei bezeichnet $m$ eine Zeit von $9.6887401$ Tagen, und es gilt
\[
\log m=0.9862673
\]
Der Größe $(r+r^{\prime\prime}-k)^{\frac32}$ müsste das Zeichen $+$ vorangestellt werden, wenn die heliozentrische Bewegung des Kometen in der Zeit $t^{\prime\prime}-t$ einen Winkel von $180^{0}$ überschritte. Dieser Fall kann unter den Voraussetzungen, auf denen diese erste Bahnbestimmung beruht, nicht eintreten. Es braucht wohl kaum erwähnt zu werden, dass man zur numerischen Berechnung von $r$ einen Hilfswinkel $\theta$ einführen sollte, für den gilt
\SourceLeaf{39}\SourceGathering{VI.~5}
\[
\frac{bB}{u+c}=\operatorname{tang}\theta
\]
Daraus folgt $r=\frac{B}{\sin\theta}$, und ebenso verfährt man bei $r^{\prime\prime}$ und $k$. Jeder wird außerdem leicht erkennen, dass sich bei all diesen Rechenschritten unsere Tafel zur unmittelbaren Bestimmung der Logarithmen von Summen und Differenzen sehr bequem verwenden lässt.

In unserem Beispiel gilt $\log\frac{t^{\prime\prime}-t}{m}=0.16139$, und nach wenigen Versuchen ergibt sich
\[
u=0.24388
\]

VI. Hat man $u$ gefunden, so gilt
\[
\rho=\frac{u+g\cos\varphi}{h},\quad\rho^{\prime\prime}=M\rho
\]
\begin{center}(in unserem Beispiel $\log\rho=9.80364$, $\log\rho^{\prime\prime}=9.56163$).\end{center}

Die übrigen Rechenschritte sind hinreichend bekannt. Damit aber hier alles beisammen ist, schien es zweckmäßig, auch die übrigen Formeln anzufügen, die wir gewöhnlich verwenden. Es seien
\begin{description}
\setlength{\itemsep}{1.2pt}
\setlength{\parsep}{0pt}
\item[$\lambda$, $\lambda^{\prime\prime}$] die heliozentrischen Längen des Kometen bei der ersten und dritten Beobachtung
\item[$\beta$, $\beta^{\prime\prime}$] die heliozentrischen Breiten
\item[$\upsilon$, $\upsilon^{\prime\prime}$] die Längen in der Bahn
\item[$\AscendingNode$] die Länge des aufsteigenden Knotens
\item[$i$] die Bahnneigung, die zwischen $0$ und $90^{0}$ anzusetzen ist, wenn wir wie üblich rechtläufige und rückläufige Bewegung unterscheiden
\item[$\Pi$] die Länge des Perihels
\item[$T$] die Zeit des Periheldurchgangs
\item[$q$] die Periheldistanz.
\end{description}

VII. Die heliozentrischen Orte findet man mit den Formeln
\[
\begin{aligned}
\rho\cos(\alpha-\odot)-R&=r\cos\beta\cos(\lambda-\odot)\\
\rho\sin(\alpha-\odot)&=r\cos\beta\sin(\lambda-\odot)\\
\rho\operatorname{tang}\varbeta&=r\sin\beta\\
\rho^{\prime\prime}\cos(\alpha^{\prime\prime}-\odot^{\prime\prime})-R^{\prime\prime}&=r^{\prime\prime}\cos\beta^{\prime\prime}\cos(\lambda^{\prime\prime}-\odot^{\prime\prime})\\
\rho^{\prime\prime}\sin(\alpha^{\prime\prime}-\odot^{\prime\prime})&=r^{\prime\prime}\cos\beta^{\prime\prime}\sin(\lambda^{\prime\prime}-\odot^{\prime\prime})\\
\rho^{\prime\prime}\operatorname{tang}\varbeta^{\prime\prime}&=r^{\prime\prime}\sin\beta^{\prime\prime}
\end{aligned}
\]

\SourceLeaf{40}
Die Übereinstimmung der hier erhaltenen Werte für die Radiusvektoren $r$, $r^{\prime\prime}$ mit den zuvor aus $u$ abgeleiteten Werten dient zur Kontrolle der Rechnung. Die Bewegung ist rechtläufig oder rückläufig, je nachdem, ob $\lambda^{\prime\prime}$ größer oder kleiner als $\lambda$ ist.

In unserem Beispiel finden wir
\[
\begin{aligned}
\lambda&=225^{0}\;4^{\prime}\;22^{\prime\prime},&\beta&=+14^{0}\;51^{\prime}\;39^{\prime\prime},&\log r&=0.13896\\
\lambda^{\prime\prime}&=223\;6\;55,&\beta^{\prime\prime}&=+2\;49\;28,&\log r^{\prime\prime}&=0.11068
\end{aligned}
\]

Die Bewegung des Kometen ist also rückläufig.

VIII. Zur Bestimmung der Knotenlänge und der Bahnneigung verwendet man die Formeln:
\[
\begin{aligned}
\pm\operatorname{tang}\beta&=\operatorname{tang}i.\sin(\lambda-\AscendingNode)\\
\pm\frac{\operatorname{tang}\beta^{\prime\prime}-\operatorname{tang}\beta.\cos(\lambda^{\prime\prime}-\lambda)}{\sin(\lambda^{\prime\prime}-\lambda)}&=\operatorname{tang}i.\cos(\lambda-\AscendingNode)
\end{aligned}
\]
wobei die oberen Zeichen für rechtläufige, die unteren für rückläufige Bewegung gelten. Die Längen in der Bahn ergeben sich dann aus den Formeln
\[
\begin{aligned}
\frac{\operatorname{tang}(\lambda-\AscendingNode)}{\cos i\cdot}&=\operatorname{tang}(\upsilon-\AscendingNode)\\
\frac{\operatorname{tang}(\lambda^{\prime\prime}-\AscendingNode)}{\cos i}&=\operatorname{tang}(\upsilon^{\prime\prime}-\AscendingNode)
\end{aligned}
\]
wobei $\upsilon-\AscendingNode$, $\upsilon^{\prime\prime}-\AscendingNode$ jeweils in denselben Quadranten zu nehmen sind wie $\lambda-\AscendingNode$, $\lambda^{\prime\prime}-\AscendingNode$.

Für unseren Kometen finden wir
\[
\begin{array}{rcrrr}
\AscendingNode&=&42^{0}&40^{\prime}&8^{\prime\prime}\\
i&=&81&1&3\\
\upsilon&=&237&43&7\\
\upsilon^{\prime\prime}&=&225&31&32
\end{array}
\]

IX. Die Länge des Perihels und die Periheldistanz ergeben sich aus den Formeln
\[
\begin{gathered}
\frac{1}{\BareRoot r}=\frac{1}{\BareRoot q}.\cos\tfrac12(\upsilon-\Pi)\\
\frac{\operatorname{cotg}\tfrac12(\upsilon^{\prime\prime}-\upsilon)}{\BareRoot r}-\frac{1}{\sin\tfrac12(\upsilon^{\prime\prime}-\upsilon).\BareRoot{r^{\prime\prime}}}=\frac{1}{\BareRoot q}.\sin\tfrac12(\upsilon-\Pi)
\end{gathered}
\]
Für unseren Kometen gilt $\Pi=197^{0}\;37^{\prime}\;51^{\prime\prime}$, $\log q=0.08469$.

\SourceLeaf{41}\SourceGathering{5\textsuperscript{*}}
X. Schließlich entnehme man der Tafel von \textsc{Barker} die mittleren Bewegungen, die den wahren Anomalien $\upsilon-\Pi$, $\upsilon^{\prime\prime}-\Pi$ oder $\Pi-\upsilon$, $\Pi-\upsilon^{\prime\prime}$ entsprechen, und bezeichne sie mit $M$, $M^{\prime\prime}$. Dann gilt
\[
T=t\mp Mnq^{\frac32}=t^{\prime\prime}\mp M^{\prime\prime}nq^{\frac32}
\]
Die oberen Zeichen gelten bei rechtläufiger Bewegung, wenn $\upsilon>\Pi$, $\upsilon^{\prime\prime}>\Pi$, oder bei rückläufiger Bewegung, wenn $\upsilon<\Pi$, $\upsilon^{\prime\prime}<\Pi$. In den entgegengesetzten Fällen gelten die unteren Zeichen. Die Größe $n$ ist konstant, mit dem Logarithmus $=0.0398723$. Die Übereinstimmung der beiden Werte von $T$ liefert eine zweite Kontrolle der Rechnung.

In unserem Beispiel finden wir
\[
\begin{aligned}
T&=49.518\\
T&=49.517
\end{aligned}
\]
sodass der $19.5175$. Mai als Zeitpunkt des Periheldurchgangs angesetzt werden kann.

Berechnet man aus diesen Elementen den geozentrischen Ort zur Zeit der mittleren Beobachtung, so erhält man die Länge $266^{0}\;27^{\prime}\;15^{\prime\prime}$ und die nördliche Breite $22^{0}\;52^{\prime}\;18^{\prime\prime}$. Die Länge weicht um $7^{\prime\prime}$ von der beobachteten ab, die Breite stimmt genau überein.
\par\nobreak\medskip
\centerline{\rule{.25\linewidth}{.3pt}}
%
%
\clearpage
\thispagestyle{empty}
\SourceLeaf{42}
\pdfbookmark[0]{Eine besondere Methode zur Bestimmung der Polhöhe. Titel}{de-poli1808-title}\hypertarget{de-poli1808-title}{}\zlabel{de-poli1808-title}
\vspace*{.13\textheight}
{\centering
{\fontsize{13}{16}\selectfont\bfseries EINE BESONDERE METHODE\par}
\vspace{16pt}
{\fontsize{15.3}{19}\selectfont\bfseries ZUR BESTIMMUNG DER POLHÖHE\par}
\vspace{46pt}
{\fontsize{9.2}{11}\selectfont WIRD ERLÄUTERT\par}
\vspace{43pt}
{\fontsize{10.5}{13}\selectfont UND ZUGLEICH WERDEN SEINE VORLESUNGEN\par
\vspace{7pt}
FÜR DAS KOMMENDE SEMESTER\par}
\vspace{53pt}
{\fontsize{8.8}{11}\selectfont ANGEKÜNDIGT\par}
\vspace{46pt}
{\large VON DR. CARL FRIEDRICH GAUSS.\par}
}
\vfill
\centerline{\rule{.60\linewidth}{.3pt}}
\medskip
{\centering\fontsize{9.5}{12}\selectfont GÖTTINGEN, MDCCCVIII.\par}
\vspace*{.105\textheight}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{43}\null\par
\clearpage
%
\SourceLeaf{44}
\fancyhead[L]{\small EINE BESONDERE METHODE ZUR BESTIMMUNG DER POLHÖHE}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{de-poli1808-art-#1}\begin{center}\textbf{#1.}\end{center}\nobreak}
\pdfbookmark[0]{Eine besondere Methode zur Bestimmung der Polhöhe}{de-poli1808-body}\hypertarget{de-poli1808-body}{}\zlabel{de-poli1808-body}
\begin{center}\large EINE BESONDERE METHODE\par\medskip
ZUR BESTIMMUNG DER POLHÖHE.\par\medskip\rule{.09\linewidth}{.3pt}\end{center}
\Article{1}
Bekanntlich beruhen die gebräuchlichsten Methoden, mit denen Beobachter auf Reisen geografische Ortsbestimmungen vornehmen, auf Sonnenbeobachtungen. Korrespondierende Höhen dienen zur Zeitbestimmung, Höhen am oder nahe dem Meridian zur Bestimmung der Polhöhe. Diese Art der Beobachtung hat mehrere Vorzüge, besonders für diejenigen, die zur Höhenmessung den Hadley-Sextanten verwenden. Mit diesem Instrument lassen sich die Höhen der Sonne viel leichter genau beobachten als die der Sterne. Auch sind die Teilstriche am Gradbogen bei Nacht schlechter zu erkennen als am Tag. Überdies ist die Rechnung mit korrespondierenden und zirkummeridianen Höhen so einfach, dass auch jemand, der in der Mathematik wenig geübt ist, sie leicht erlernen kann. --- Lassen sich wegen Wolken oder anderer Hindernisse keine korrespondierenden Höhen gewinnen, so verbindet man gewöhnlich Beobachtungen nahe der Kulmination mit anderen, die weiter von ihr entfernt liegen. Die Abweichung der Uhr von der wahren Zeit und die Polhöhe leitet man daraus meist mit indirekten Methoden ab, etwa mit der nach \textsc{Cornelis Douwes} benannten.

Zweifellos sind Sonnenbeobachtungen den nächtlichen vorzuziehen, wann immer sie möglich sind. Wir meinen jedoch, dass auch die nächtlichen Beobachtungen Beachtung verdienen. Oft klart der Himmel bei Einbruch der Nacht auf, nachdem er tagsüber bedeckt war, oder lässt wenigstens gelegentlich
\SourceLeaf{45}die Sterne erkennen. Oft könnte auch ein Reisender, der tagsüber keine Zeit für Beobachtungen hatte, weil er seine Reise fortsetzen wollte, mit einer geografischen Ortsbestimmung an seinem Übernachtungsort einen nützlichen Beitrag leisten, sofern er sich genügend Geschick in der Beobachtung der Sterne erworben hat. Hinzu kommen die Unsicherheit der Sonnenbeobachtungen in den Wintermonaten, wenn die Sonne in unseren Gegenden kaum über den Dunst am Horizont steigt, die häufigeren Störungen durch aufdringliche Zuschauer und die Erschütterungen des künstlichen Horizonts, besonders eines Quecksilberhorizonts, durch vorbeifahrende Wagen. In der Ruhe der Nacht ist man davor besser geschützt. Man muss also zugeben, dass Sternbeobachtungen es verdienen, sorgfältiger gepflegt und praktisch genutzt zu werden.

Welchen Nutzen diese Art der Beobachtung \textit{auf Seereisen} haben kann, erkennt man leicht, wenn man bedenkt, wie wichtig es ist, die Position des Schiffes nach Möglichkeit täglich festzustellen. Davon hängen nicht selten das Wohlergehen und das Leben von Menschen ab. Gewiss haben nächtliche Beobachtungen auch auf See ihre besonderen Schwierigkeiten, denn der Meereshorizont, von dem aus die Höhen zu messen sind, ist nachts schlechter zu erkennen. Doch lässt sich diese Schwierigkeit beheben, indem man den Sextanten mit einem Fernrohr größerer Öffnung versieht.
\Article{2}
Die im vorigen Artikel angeführten Gründe für Sternbeobachtungen gewinnen noch mehr Gewicht, wenn man bedenkt, dass sich auf diese Weise in einem sehr kurzen Zeitraum, etwa durch Beobachtungen innerhalb der ersten wenigen Minuten, sowohl die Polhöhe als auch die Zeit mit erstaunlicher Genauigkeit bestimmen lassen. Dazu braucht man nur die Höhen zweier beliebiger, voneinander verschiedener Sterne zu beobachten, deren Positionen als bekannt vorausgesetzt werden, und die zugehörigen Uhrzeiten zu notieren. Der tägliche Gang der Uhr muss nur so genau bekannt sein, dass sich das Zeitintervall hinreichend genau in Sternzeit umrechnen lässt. Wenn wir uns nicht irren, zählt diese Aufgabe gewiss zu den nützlichsten der nautischen Astronomie. Daher ist es recht erstaunlich, dass diejenigen, die über diesen Gegenstand geschrieben haben, sie offenbar völlig übergangen haben. Der angesehene \textsc{Kraft} zeigte in den \textit{Actis novis Acad. Petropol.}, Bd.~XIII, wie man aus den Höhen zweier Sterne die Polhöhe bestimmt. Aus einem mir unbekannten Grund schränkte er die allgemeine Aufgabe durch eine besondere Bedingung ein. Er setzte nämlich voraus, dass beide Beobachtungen im selben Augenblick
\SourceLeaf{46}angestellt wurden. Dazu braucht man also zwei Beobachter, zwei Instrumente und genaue Gleichzeitigkeit der Beobachtungen, die sich gewiss nur schwer erreichen lässt. Dabei ist diese Bedingung völlig unnütz und überflüssig. Ein gut ausgerüstetes Schiff hat gewiss eine Uhr, die ein Zeitintervall von wenigen Minuten genau messen kann. Auch kann die Bewegung des Schiffs in so kurzer Zeit keine merkliche Änderung seiner geografischen Position bewirken. Schließlich wird die Rechnung zur Lösung der Aufgabe durch diese Bedingung um nichts einfacher, wie wir gleich zeigen werden.
\Article{3}
Leicht sieht man, dass sich die Aufgabe in der vom angesehenen \textsc{Kraft} behandelten Form auch so stellen lässt. \glqq{}Gegeben sind die Lagen zweier Punkte auf einer Kugelfläche in Bezug auf einen Großkreis, hier den Äquator. Gesucht ist die Lage eines dritten Punkts, dessen Abstände von diesen beiden Punkten gegeben sind.\grqq{} Die beiden ersten Punkte sind durch die Positionen der beiden beobachteten Sterne auf der Himmelskugel gegeben, etwa durch ihre Rektaszensionen und Deklinationen. Der dritte Punkt entspricht dem Zenit des Beobachtungsorts. Seine Deklination bestimmt die Polhöhe, seine Rektaszension den kulminierenden Punkt des Äquators und damit die Sternzeit. Die unmittelbar naheliegende Lösung verwendet drei sphärische Dreiecke. Im ersten, das aus den beiden gegebenen Punkten und dem Pol des Äquators gebildet wird, sind zwei Seiten und der eingeschlossene Winkel gegeben. Daraus ergeben sich die dritte Seite und einer der beiden übrigen Winkel, etwa der am ersten Punkt. Im zweiten Dreieck, das aus den beiden gegebenen Punkten und dem gesuchten dritten Punkt gebildet wird, sind bereits alle Seiten gegeben. Daraus ergibt sich einer der Winkel, und zwar wieder der am ersten Punkt, wenn wir im ersten Dreieck den Winkel an diesem Punkt gewählt haben. Die Summe oder Differenz dieser beiden Winkel bildet den bekannten Winkel im dritten Dreieck aus dem ersten und dem dritten Punkt und dem Pol des Äquators. In diesem Dreieck sind außerdem die beiden anliegenden Seiten bekannt. Daraus ergeben sich schließlich der Winkel am Pol und der Abstand des dritten Punkts vom Pol, also das Komplement der Polhöhe. Schon die Astronomen des 16. Jahrhunderts verwendeten diese Methode. Siehe etwa \textit{Tychonis Astronomiae instauratae progymnasmata}, S.~211 ff., wo die Positionen sehr vieler Sterne, darunter auch die des neuen Sterns in der Kassiopeia, aus ihren Abständen von je zwei Sternen bekannter Position bestimmt werden.

\SourceLeaf{47}\SourceGathering{VI.~6}Zugleich ist daraus ersichtlich, dass die Aufgabe streng genommen stets zwei Lösungen zulässt. Beschreibt man nämlich auf der Kugelfläche zwei Kreise um die gegebenen Punkte als Mittelpunkte, mit Radien gleich den jeweiligen gegebenen Abständen, so schneiden sich die Kreise im Allgemeinen in zwei Punkten. Jeder der beiden Schnittpunkte kommt als gesuchter dritter Punkt infrage. In der Praxis kann daraus jedoch keine Mehrdeutigkeit entstehen. Man denke sich den Großkreis durch den ersten und zweiten Punkt, der die Kugelfläche in zwei Halbkugeln teilt. Es kann kein Zweifel bestehen, ob der dritte Punkt, der Zenit selbst, und der Nordpol in derselben oder in entgegengesetzten Halbkugeln liegen müssen. Der erste Fall muss eintreten, wenn die Rektaszension des Sterns, der bei der Beobachtung links vom anderen stand, die Rektaszension des rechts von ihm stehenden Sterns um einen Betrag übersteigt, der, falls nötig um $360$ Grad vermehrt, zwischen $0$ und $180^{0}$ liegt. Der zweite Fall gilt dagegen, wenn dieser Überschuss zwischen $180^{0}$ und $360^{0}$ liegt.

Gerade dieser von vornherein in der Aufgabe liegenden Mehrdeutigkeit ist die umständliche Rechnung zuzuschreiben, die die direkte Lösung erschwert. Im Folgenden werden wir jedoch zeigen, wie man sie beträchtlich abkürzt. Lässt man auch eine indirekte Lösung zu, so kann man eine recht rasche angeben. Ihre Erläuterung behalten wir uns für eine andere Gelegenheit vor.

Bisher haben wir den Sonderfall betrachtet, in dem beide Beobachtungen gleichzeitig sind. Die allgemeine Aufgabe lässt sich auf folgende Weise auf diesen Fall zurückführen. Anstelle des an zweiter Stelle beobachteten Sterns denke man sich einen fiktiven Stern mit derselben Deklination und einer Rektaszension, die um die zwischen den beiden Beobachtungen verstrichene Sternzeit vermindert ist. Dieser fiktive Stern hätte zur Zeit der ersten Beobachtung offenkundig dieselbe Höhe erreicht, die der tatsächlich beobachtete Stern zur Zeit der zweiten Beobachtung hatte. Ersetzt man diesen durch den fiktiven Stern, so kann die Rechnung auf gleichzeitige Beobachtungen gegründet werden.

Dies alles wurde aus naheliegenden, aber geometrischen Überlegungen gewonnen. Wir hoffen daher, dass eine direkte Lösung, die allein auf analytischen Rechenschritten beruht, vielen willkommen sein wird. Sie wird gewiss erneut bestätigen, dass sich aus geometrischen Überlegungen kaum etwas gewinnen lässt, das man bei geschickter Handhabung der Analysis nicht ebenso elegant herleiten kann.
\SourceLeaf{48}
\begingroup
\GaussNewcommand{\GaussVIPoliLabel}[3]{%
  \makebox[0pt][l]{[#2]}%
  \makebox[#1\linewidth][r]{$\displaystyle #3$}%
}
\GaussNewcommand{\GaussVIPoliAligned}[1]{%
  \[\makebox[\linewidth][l]{$\displaystyle\begin{aligned}#1\end{aligned}$}\]%
}
\GaussNewcommand{\GaussVIPoliSingle}[2]{%
  \[\makebox[\linewidth][l]{%
    \makebox[0pt][l]{[#1]}%
    \makebox[\linewidth][c]{$\displaystyle #2$}}\]%
}
\Article{4}
Es sei $\varphi$ die Polhöhe, $\alpha$ und $\alpha^{\prime}$ seien die Rektaszensionen, $\delta$ und $\delta^{\prime}$ die Deklinationen der beiden Sterne. Ferner seien $\gamma$ und $\gamma^{\prime}$ die Rektaszensionen der kulminierenden Äquatorpunkte zur Zeit der ersten beziehungsweise der zweiten Beobachtung, also die Sternzeiten selbst, in Grad umgerechnet. Schließlich sei $h$ die beobachtete Höhe des ersten Sterns und $h^{\prime}$ die Höhe des zweiten. Offenbar sind $\gamma-\alpha$ und $\gamma^{\prime}-\alpha^{\prime}$ die zu den beiden Beobachtungen gehörenden Stundenwinkel. Wir setzen $\gamma-\alpha=\lambda$ und $\gamma^{\prime}-\alpha^{\prime}=\lambda-\theta$. Damit ist $\theta=\alpha^{\prime}-\alpha-(\gamma^{\prime}-\gamma)$ bekannt, denn $\gamma^{\prime}-\gamma$ ist gleich dem Zeitintervall zwischen den beiden Beobachtungen, erst in Sternzeit und dann in Grad umgerechnet. Der Lösung der Aufgabe liegen somit diese beiden Gleichungen zugrunde:
\GaussVIPoliAligned{
\GaussVIPoliLabel{.30}{1}{\sin h}&=\sin\delta\sin\varphi+\cos\delta\cos\varphi\cos\lambda\\
\GaussVIPoliLabel{.30}{2}{\sin h^{\prime}}&=\sin\delta^{\prime}\sin\varphi+\cos\delta^{\prime}\cos\varphi\cos(\lambda-\theta)
}
Wollten wir aus diesen Gleichungen die Unbekannte $\lambda$ oder die Unbekannte $\varphi$ eliminieren, so kämen wir zu einer zu komplizierten Gleichung. Den ersten Weg nahm der angesehene \textsc{Kraft} in der oben angeführten Abhandlung. Die so gewonnene Lösung ist jedoch nach unserem Urteil noch länger und mühsamer als die, die sich unmittelbar aus den drei Dreiecken ergibt, obwohl seine Lösung nur $\varphi$ bestimmt und die Zeit außer Betracht lässt. Es ist daher besser, eine neue Unbekannte einzuführen und damit beide Größen $\varphi,\lambda$ zu eliminieren. Bei ihrer Wahl leitet uns die folgende Beobachtung. Es gilt
\[
\begin{aligned}
&(\sin\delta\sin\varphi+\cos\delta\cos\varphi\cos\lambda)^2+(\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda)^2\\
&\qquad=\sin\varphi^2+\cos\varphi^2\cos\lambda^2=1-\cos\varphi^2\sin\lambda^2
\end{aligned}
\]
und somit nach Gleichung $1$
\[
(\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda)^2+\cos\varphi^2\sin\lambda^2=\cos h^2,
\]
oder
\[
\left(\frac{\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda}{\cos h}\right)^2+\left(\frac{\cos\varphi\sin\lambda}{\cos h}\right)^2=1
\]

Wir können daher setzen
\GaussVIPoliAligned{
\GaussVIPoliLabel{.56}{3}{\dfrac{\cos\delta\sin\varphi-\sin\delta\cos\varphi\cos\lambda}{\cos h}}&=\cos u\\[4pt]
\GaussVIPoliLabel{.56}{4}{\dfrac{\cos\varphi\sin\lambda}{\cos h}}&=\sin u
}

\SourceLeaf{49}\SourceGathering{6\textsuperscript{*}}Kombinieren wir nun Gleichung $3$ mit $1$, so erhalten wir
\GaussVIPoliAligned{
\GaussVIPoliLabel{.34}{5}{\sin\varphi}&=\sin\delta\sin h+\cos\delta\cos h\cos u\\
\GaussVIPoliLabel{.34}{6}{\cos\varphi\cos\lambda}&=\cos\delta\sin h-\sin\delta\cos h\cos u
}

Wir bringen Gleichung $2$ in die Form
\[
\sin h^{\prime}=\sin\delta^{\prime}\sin\varphi+\cos\theta\cos\delta^{\prime}\cos\varphi\cos\lambda+\sin\theta\cos\delta^{\prime}\cos\varphi\sin\lambda
\]
und setzen für $\sin\varphi$, $\cos\varphi\cos\lambda$, $\cos\varphi\sin\lambda$ ihre Werte aus den Gleichungen $5,\ 6,\ 4$ ein. Das ergibt
\[
\begin{aligned}
&\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime}-\cos u\cos h\cos\delta\sin\delta^{\prime}\\
&\quad+\cos u\cos h\cos\theta\sin\delta\cos\delta^{\prime}-\sin u\cos h\sin\theta\cos\delta^{\prime}=0
\end{aligned}
\]

Setzen wir
\GaussVIPoliSingle{7}{\frac{\cos\delta\sin\delta^{\prime}-\cos\theta\sin\delta\cos\delta^{\prime}}{\sin\theta\cos\delta^{\prime}}=\operatorname{cotang}v}
so geht diese Gleichung in die folgende über
\[
\begin{aligned}
&\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime}\\
&\qquad-\cos h\sin\theta\cos\delta^{\prime}(\cos u\operatorname{cotang}v+\sin u)=0
\end{aligned}
\]

Setzen wir also $v-u=w$, so erhalten wir
\GaussVIPoliSingle{8}{\cos w=\frac{\sin v(\sin h^{\prime}-\sin h\sin\delta\sin\delta^{\prime}-\sin h\cos\theta\cos\delta\cos\delta^{\prime})}{\cos h\sin\theta\cos\delta^{\prime}}}
woraus sich $w$ und damit $u=v-w$ bestimmen lässt.

Sobald der Winkel $u$ gefunden ist, ergibt sich $\lambda$ durch Kombination der Gleichungen $4$ und $6$, also
\GaussVIPoliSingle{9}{\operatorname{tang}\lambda=\frac{\cos h\sin u}{\cos\delta\sin h-\sin\delta\cos h\cos u}}

Aus $\lambda$ erhalten wir $\gamma=\alpha+\lambda$. Rechnen wir diesen Winkel in Zeit um, so ergibt sich der Stand der Uhr. Schließlich liefert die Kombination der Gleichungen $4$ und $5$
\GaussVIPoliSingle{10}{\operatorname{tang}\varphi=\frac{\sin\lambda\,(\sin\delta\sin h+\cos\delta\cos h\cos u)}{\cos h\sin u}}
Zur Kontrolle der Rechnung kann man bei Bedarf neben dieser Formel auch Gleichung $4$ selbst verwenden.
\SourceLeaf{50}\Article{5}
Zur Lösung aus dem vorigen Artikel fügen wir noch einige Bemerkungen hinzu.

Aus Formel $8$ ergeben sich für den durch seinen Kosinus bestimmten Winkel $w$ zwei Werte, ein positiver und ein negativer. Daraus gehen offenbar zwei verschiedene Lösungen hervor, wie wir oben bereits bemerkt haben. Welche davon die wahre ist, lässt sich jedoch leicht auf folgende Weise erkennen. Man kann zeigen, dass der Sinus der Differenz zwischen dem Azimut des Vertikalkreises, in dem der erste Stern beobachtet wurde, und dem Azimut des Vertikalkreises, in dem der zweite Stern beobachtet wurde, oder genauer der Sinus des von links nach rechts gemessenen Überschusses des ersten Azimuts über das zweite gleich dem folgenden Ausdruck ist
\[
=\frac{\sin\theta\cos\delta^{\prime}\sin w}{\cos h^{\prime}\sin v}
\]
Da nun $\cos\delta^{\prime},\ \cos h^{\prime}$ ihrer Natur nach positive Größen sind, muss $\sin w$ offenbar dasselbe oder das entgegengesetzte Vorzeichen wie $\frac{\sin\theta}{\sin v}$ haben, je nachdem, ob der erste Vertikalkreis rechts oder links vom zweiten lag. Darüber kann keine Ungewissheit bestehen, denn Beobachtungen in nahezu zusammenfallenden oder nahezu entgegengesetzten Vertikalkreisen sind für die Praxis ganz ungeeignet und daher sorgfältig zu vermeiden, wie wir unten ausführlicher darlegen werden.

Durch Einführung zweier Hilfswinkel lässt sich die Lösung noch etwas abkürzen und für die numerische Rechnung geeigneter machen. Bestimmt man nämlich den Winkel $F$ durch die Gleichung
\GaussVIPoliSingle{11}{\operatorname{tang}F=\frac{\operatorname{tang}\delta^{\prime}}{\cos\theta}}
so gehen die Gleichungen $7$ und $8$ in die folgenden über
\GaussVIPoliAligned{
\GaussVIPoliLabel{.34}{12}{\operatorname{tang}v}&=\dfrac{\cos F\operatorname{tang}\theta}{\sin(F-\delta)}\\[5pt]
\GaussVIPoliLabel{.34}{13}{\cos w}&=\dfrac{\cos v\operatorname{tang}h}{\operatorname{tang}(F-\delta)}\left(\dfrac{\sin h'\sin F}{\sin h\sin\delta'\cos(F-\delta)}-1\right)
}

Führen wir ebenso einen Hilfswinkel $G$ ein, für den gilt
\GaussVIPoliSingle{14}{\operatorname{tang}G=\frac{\operatorname{tang}h}{\cos u}}
so gehen die Gleichungen $9$ und $10$ in die folgenden über
\GaussVIPoliAligned{
\GaussVIPoliLabel{.34}{15}{\operatorname{tang}\lambda}&=\dfrac{\cos G\operatorname{tang}u}{\sin(G-\delta)}\\[5pt]
\GaussVIPoliLabel{.34}{16}{\operatorname{tang}\varphi}&=\cos\lambda\operatorname{cotang}(G-\delta)
}
\SourceLeaf{51}\Article{6}
Praktische Astronomen beklagen sich öfter darüber, dass die von Theoretikern vorgeschlagenen Methoden mitunter für den praktischen Gebrauch ungeeignet sind oder zumindest hinter den Erwartungen zurückbleiben. Um einen solchen Verdacht von unserer Methode möglichst gut abzuwenden und zugleich die Anwendung der vorangegangenen Anweisungen zu zeigen, empfiehlt es sich, ein Beispiel anhand tatsächlicher Beobachtungen ausführlicher durchzurechnen. Am $21$. August dieses Jahres beobachtete ich auf unserer Sternwarte mit einem Troughton-Sextanten mit einem Radius von zehn Zoll die unkorrigierte doppelte Höhe des Sterns $\alpha$ Aquilae. Sie betrug $91^{0}\ 34^{\prime}\ 10^{\prime\prime}$, als die Shelton-Uhr $20^{\mathrm h}\ 40^{\mathrm m}\ 8^{\mathrm s}$ anzeigte. Der Stern $\alpha$ Andromedae erreichte dieselbe Höhe bei der Uhrzeit $20^{\mathrm h}\ 46^{\mathrm m}\ 59^{\mathrm s}$. Der erste Stern wurde im rechten Vertikalkreis beobachtet, der zweite im linken. Der tägliche Gang der Uhr stimmte genau mit der wahren Sternzeit überein. Befreit man den beobachteten Winkel vom Indexfehler, so ergibt sich der wahre Winkel $91^{0}\ 31^{\prime}\ 36^{\prime\prime}$ und damit die scheinbare Höhe $45^{0}\ 45^{\prime}\ 48^{\prime\prime}$, aus der sich die wahre Höhe $45^{0}\ 44^{\prime}\ 52^{\prime\prime}6=h=h^{\prime}$ ergibt. Unter gehöriger Berücksichtigung von Aberration und Nutation ergaben sich folgende Sternpositionen:
\[

\]
Die in einen Bogen umgerechnete Zeitdifferenz $6^{\prime}\ 51^{\prime\prime}$ ergibt $\gamma^{\prime}-\gamma=1^{0}\ 42^{\prime}\ 45^{\prime\prime}$, woraus $\theta=62^{0}\ 33^{\prime}\ 26^{\prime\prime}9$ folgt. Die Rechnung selbst verläuft nun folgendermaßen (der Faktor $\frac{\sin h^{\prime}}{\sin h}$ in Formel $13$ fällt hier wegen der gleichen Höhen offenbar weg).
\[
%
\]

Diese Polhöhe weicht nur um wenige Bogensekunden von der wahren ab. Aus $\lambda$ ergibt sich ferner $\gamma=307^{0}\ 17^{\prime}\ 24^{\prime\prime}91$, oder in Zeit $20^{\mathrm h}\ 29^{\mathrm m}\ 9^{\mathrm s}66$. Der Vorsprung der Uhr gegenüber der wahren Sternzeit beträgt also $=+10^{\mathrm m}\ 58^{\mathrm s}34$ und stimmt bis auf eine halbe Sekunde mit der aus anderen Beobachtungen am selben Tag gewonnenen Bestimmung überein.
\Article{7}
Unsere Untersuchung wäre gewiss unvollständig, wenn wir nicht auch zeigten, wie groß der Fehler bei der Bestimmung der unbekannten Größen werden kann, der aus den kleinen unvermeidlichen Fehlern bei der Höhenmessung entsteht. Zugleich wird daraus ersichtlich, welche Sterne man vorzugsweise wählen sollte, damit die Bestimmungen möglichst genau ausfallen. Dazu betrachten wir die Höhen $h,h^{\prime}$ sowie die Größen $\varphi$ und $\lambda$ als veränderlich. Durch Differentiation von Gleichung $1$ ergibt sich dann
\SourceLeaf{53}
\expandafter\def\csname HistoricalNoteText1\endcsname{Wir setzen stets voraus, dass die Azimute vom Süden aus nach rechts über Westen, Norden usw. von $0$ bis $360^{0}$ gezählt werden.}
\begingroup
\GaussNewcommand{\GaussVIPoliDifferential}[3]{%
  \[\makebox[\linewidth][l]{%
    \makebox[0pt][l]{[#1]}%
    \makebox[.325\linewidth][r]{$\displaystyle #2$}\enspace
    $\displaystyle {}=#3$}\]%
}
\[
\cos h\,\mathrm dh=(\sin\delta\cos\varphi-\cos\delta\sin\varphi\cos\lambda)\mathrm d\varphi-\cos\delta\cos\varphi\sin\lambda\,\mathrm d\lambda
\]
Setzt man nun das Azimut des Vertikalkreises, in dem der erste Stern beobachtet wurde, $=A$, so gilt bekanntlich\HistoricalNote{1}
\[
\begin{aligned}
\sin\delta\cos\varphi-\cos\delta\sin\varphi\cos\lambda&=-\cos h\cos A\\
\cos\delta\sin\lambda&=\cos h\sin A
\end{aligned}
\]
womit die vorangegangene Gleichung in die folgende übergeht
\GaussVIPoliDifferential{17}{\mathrm dh}{-\cos A\,\mathrm d\varphi-\cos\varphi\sin A\,\mathrm d\lambda}
Ganz ebenso ergibt sich, wenn man das Azimut des zweiten Sterns bei der zweiten Beobachtung $=A^{\prime}$ setzt, durch Differentiation von Gleichung $2$
\GaussVIPoliDifferential{18}{\mathrm dh^{\prime}}{-\cos A^{\prime}\,\mathrm d\varphi-\cos\varphi\sin A^{\prime}\,\mathrm d\lambda}
Aus der Kombination dieser Gleichungen erhält man
\GaussVIPoliDifferential{19}{\mathrm d\varphi}{-\frac{\sin A^{\prime}}{\sin(A^{\prime}-A)}\mathrm dh+\frac{\SourceUncertain{\sin A\;{}^{\prime}}{\sin A}}{\sin(A^{\prime}-A)}\mathrm dh^{\prime}}
\GaussVIPoliDifferential{20}{\cos\varphi\,\mathrm d\lambda}{\frac{\cos A^{\prime}}{\sin(A^{\prime}-A)}\mathrm dh-\frac{\cos A}{\sin(A^{\prime}-A)}\mathrm dh^{\prime}}
\endgroup

Daraus ergibt sich unmittelbar, dass selbst die geringsten Fehler der beobachteten Höhen bei der Bestimmung sowohl der Polhöhe als auch der Zeit zu sehr beträchtlichen Fehlern führen können, wenn $\sin(A^{\prime}-A)$ sehr klein ist, das heißt, wenn der zweite Vertikalkreis dem ersten oder dem ihm entgegengesetzten sehr nahe liegt. Man muss daher sorgfältig vermeiden, zwei so zueinander stehende Sterne zu kombinieren. Zugleich ist klar, dass sich die Beobachtungsfehler bei der Bestimmung der Polhöhe gewiss nur wenig verstärken können, sooft $\sin(A^{\prime}-A)$ einen beträchtlichen positiven oder negativen Wert hat. Dasselbe gilt für die Zeitbestimmung, deren Genauigkeit außerdem von der Polhöhe selbst abhängt. Das liegt unabhängig von der Methode in der Natur der Sache selbst, denn in höheren Breiten lässt sich die Zeit immer mit geringerer Genauigkeit bestimmen als an Orten näher am Äquator. — Am besten wäre es stets, %
\SourceLeaf{54}die Sterne so zu wählen, dass $A^{\prime}-A$ oder $A-A^{\prime}$ annähernd $=90^{0}$ wird, dass sich also die beiden Vertikalkreise annähernd unter rechten Winkeln schneiden. In diesem Fall lässt sich leicht zeigen, dass der größte Wert von $\mathrm d\varphi$ $=\BareRoot{(\mathrm dh^2+\mathrm dh^{\prime2})}$ ist und dass für den größten Wert der anderen Größe gilt $\mathrm d\lambda=\frac{\BareRoot{(\mathrm dh^2+\mathrm dh^{\prime2})}}{\cos\varphi}$. Könnten wir also jede einzelne Höhe bis auf $10^{\prime\prime}$ sicher angeben, so wäre der größte Fehler bei der Bestimmung der Breite $=14^{\prime\prime}$ und der größte Fehler bei der Bestimmung des Winkels $\lambda$ wäre $\frac{14^{\prime\prime}}{\cos\varphi}$. Damit wäre in unseren Gegenden der größte Fehler bei der Zeitbestimmung $=1^{\prime\prime}5$ Zeitsekunden. Es ist kaum nötig, darauf hinzuweisen, dass bei dieser Fehlerabschätzung nur die Wirkung der Beobachtungsfehler berücksichtigt wird. Das genügt durchaus, da sich die Positionen der helleren Sterne selbst heutzutage so genau angeben lassen, dass man ihre Fehler vernachlässigen kann.

\medskip\centerline{\rule{.22\textwidth}{.3pt}}\medskip
In den Vorlesungen, die ich im kommenden Wintersemester halten werde,

\noindent\textit{öffentlich} um IX Uhr werde ich die Theorie der parabolischen Bewegung der Kometen erläutern.

\noindent\hangindent=.12\linewidth\hangafter=1\relax\textit{privat} um X Uhr werde ich \textit{Astronomie} lehren und den Hörern zugleich Gelegenheit zu praktischen Übungen sowohl im Beobachten als auch im astronomischen Rechnen geben.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
%
%
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{55}\null\par
\clearpage
\begingroup
\fancypagestyle{gaussVIPoliReviewsTitle}{%
  \fancyhf{}%
  \GaussNewcommand{\headrulewidth}{0pt}%
  \GaussNewcommand{\footrulewidth}{0pt}%
  \fancyfoot[C]{\makebox[\textwidth][r]{%
    {\normalsize\bfseries 7\textsuperscript{*}}\hspace*{.18\textwidth}}}%
}
\thispagestyle{gaussVIPoliReviewsTitle}
\SourceLeaf{56}
\pdfbookmark[0]{Anzeigen eigener Schriften}{de-anzeigen-title}\hypertarget{de-anzeigen-title}{}\zlabel{de-anzeigen-title}
\begin{center}
\vspace*{1.4in}
{\Large ANZEIGEN\par}
\vspace{.6in}
{\large EIGNER\par}
\vspace{.6in}
{\LARGE SCHRIFTEN.\par}
\end{center}
\clearpage
\endgroup
\thispagestyle{empty}
\noindent\SourceLeaf{57}\null\par
\clearpage
%
\SourceLeaf{58}
\fancyhead[L]{\small ANZEIGEN EIGENER SCHRIFTEN}
\pdfbookmark[1]{Theoria motus corporum coelestium. Anzeige von 1809}{de-anzeige-theoria1809}
\begin{center}\rule{.75\textwidth}{.3pt}\\
Göttingische gelehrte Anzeigen. 17. Juni 1809.\\
\rule{.75\textwidth}{.3pt}\end{center}
\textit{Theoria motus corporum coelestium in sectionibus conicis Solem ambientium.} Von \textsc{Carl Frid. Gauß.} Hamburg, 1809. Im Verlag von \textit{Frid. Perthes} und \textit{J. H. Besser.} XII Seiten Vorrede, 228 Seiten Text und 20 Seiten Tabellen, dazu eine Kupfertafel. Großquart.

Mit dem Teil der theoretischen Astronomie, der die parabolische und elliptische Bewegung der Himmelskörper zum Gegenstand hat, haben sich bekanntlich viele Autoren beschäftigt, darunter sogar Mathematiker ersten Ranges in eigenen Werken. Nach solchen Vorgängern konnte nur ein gewichtiger Anlass eine neue Bearbeitung dieses Gebiets rechtfertigen. Den eigentlichen Astronomen ist dieser Anlass hinreichend bekannt. Nur jenen Freunden der Himmelskunde, die daraus keine Hauptbeschäftigung machen und vielleicht in den letzten verhängnisvollen Jahren über den Angelegenheiten der Erde die Angelegenheiten des Himmels aus den Augen verloren haben, wollen wir kurz die Umstände in Erinnerung rufen, die unmittelbar zu diesem Werk geführt haben. Die Aufgabe besteht darin, aus den nur mäßig lange von der Erde aus beobachteten Bewegungen eines Himmelskörpers seine Bahn mit hinreichender Genauigkeit zu bestimmen, wenn man von ihm nur weiß, dass er sich nach den Gesetzen \textsc{Kepler}s in einem Kegelschnitt um die Sonne bewegt. Bisher war diese Aufgabe eigentlich noch nie
\SourceLeaf{59}ernsthaft bearbeitet worden. Zwar gibt es einige Untersuchungen zu diesem Problem. Ohne den Scharfsinn und die analytische Kunst zu verkennen, von denen einige dieser Untersuchungen Spuren zeigen, muss man den vorgeschlagenen Methoden doch alles absprechen, was zur praktischen Brauchbarkeit nötig ist. Sie liefern statt der größtmöglichen Genauigkeit bestenfalls eine grobe Annäherung oder bieten statt eines flexiblen, auf die praktische Anwendung zugeschnittenen Rechenverfahrens nur einen verworrenen Haufen unausgearbeiteter Formeln, die selbst den unermüdlichsten Rechner abschrecken. Oder sie werden schließlich schon durch weit kleinere Fehler als die bei Beobachtungen unvermeidlichen völlig unbrauchbar, obwohl sie auf Beobachtungen anwendbar sein müssten, wie sie der heutige Stand der praktischen Astronomie erlaubt. Dass ein schon an sich zweifellos so interessantes Problem vernachlässigt wurde, scheint zum Teil daran zu liegen, dass die Mathematiker, die sich damit beschäftigten, mit den Möglichkeiten und Bedürfnissen der Praxis nicht genügend vertraut waren. Vor allem lag es aber wohl daran, dass die Geschichte der Astronomie noch keinen Fall kannte, in dem eine angemessene Lösung der Aufgabe dringend nötig und ihr Nutzen deutlich spürbar gewesen wäre. Als nämlich \textsc{Kepler} nach der Entdeckung seiner Gesetze daran ging, die Abmessungen der Bahnen der damals bekannten Planeten zu bestimmen, standen ihm neben den bereits sehr genau bekannten mittleren Bewegungen ein reicher Schatz guter Beobachtungen \textsc{Tycho}s aus vielen Jahren zur Verfügung. Daraus brauchte er jeweils nur auszuwählen, was er für seine schönen, aber auf Sonderfälle zugeschnittenen und vergleichsweise einfachen Methoden benötigte. Dieselben Hilfsmittel, ja noch bessere, hatten \textsc{Kepler}s Nachfolger. Mit den Fortschritten der Beobachtungskunst machten sie sich daran, die schon recht gut bekannten Elemente der Planetenbahnen noch genauer zu bestimmen.

Anders lagen die Dinge bei den Kometen, in deren Bewegung man nach \textsc{Newton}s Entdeckungen nur einen Sonderfall der allgemeinen Gesetze \textsc{Kepler}s erkannte. Diese Himmelskörper sind gewöhnlich nur kurze Zeit sichtbar. Wie ihre Bewegungen erscheinen, hängt davon ab, welche Stellungen die Erde während dieser Zeit gerade einnimmt. Der Mathematiker, der aus den Erscheinungen die Bahnen bestimmen will,
\SourceLeaf{60}hat unter den Beobachtungen wenig Auswahl. Er muss sie nehmen, wie er sie vorfindet, wie der Zufall sie ihm gegeben hat. Nur äußerst selten stehen ihm Beobachtungen zur Verfügung, die unter den Umständen angestellt wurden, die er sich für die Anwendung spezieller Methoden wünschen würde. Die Aufgabe, aus einigen Beobachtungen eines Kometen seine parabolische Bahn zu bestimmen, war daher ebenso wichtig wie schwierig. \textsc{Newton} selbst erkannte die Schwierigkeiten an und wusste sie zu überwinden. Mit welchem Eifer und mit welchem Erfolg man sich seit \textsc{Newton} bis in unsere Zeit mit dieser Aufgabe beschäftigt hat, ist hinreichend bekannt. Zwischen dieser Aufgabe und der oben von uns erwähnten besteht aber ein wesentlicher Unterschied. Bei jener wird die Art des Kegelschnitts \textit{vorgeschrieben}. Bei dieser soll sie aus der unendlichen Vielfalt möglicher Kegelschnitte, von denen die Parabel nur eine Art ist, allein mithilfe der Beobachtungen selbst und ohne hypothetische Voraussetzungen ermittelt werden. Verständlicherweise vereinfacht diese Einschränkung jene Aufgabe erheblich. Bei den meisten Kometen durfte und musste man sich diese Vereinfachung gestatten, weil die gewöhnlich recht geringe Genauigkeit der Beobachtungen und ihre kurze Dauer kaum je ausreichen, um eine Abweichung von der Parabel nachzuweisen und ihre Größe zu bestimmen. Bei einigen Kometen hat man diese Bestimmung zwar tatsächlich versucht, aber, und das ist wesentlich, stets erst, nachdem man bereits eine parabolische Bahn berechnet hatte, die als Annäherung an die zu bestimmende Ellipse oder Hyperbel diente. So blieb unser allgemeineres Problem auch hier gewissermaßen entbehrlich.

Auch die Entdeckung eines neuen dauerhaft vorhandenen Himmelskörpers im Jahr 1781 ließ den Bedarf an einer Lösung dieses Problems noch nicht spürbar werden. Nachdem sich eine parabolische Bahn als unzureichend erwiesen hatte, versuchte man es mit einem Kreis. Weil die Exzentrizität der Planetenbahn zufällig recht klein war, stellte er die Bewegung des Planeten einige Jahre lang leidlich genau dar. Angesichts seiner sehr langsamen Bewegung, seines geringen Abstands von der Ekliptik und seiner noch recht großen Helligkeit bestand keine \textit{Gefahr im Verzug}. Man fand ihn von einem Jahr zum anderen mühelos wieder und konnte mit der Bestimmung der Abweichung vom Kreis oder der wahren Ellipse warten, bis man die Beobachtungen nach Belieben auswählen konnte.

\SourceLeaf{61}Ganz anders verhielt es sich mit der im Jahr 1801 entdeckten Ceres. Dieser Himmelskörper erscheint nur als Sternchen achter Größe. Aus der zahllosen Schar ganz ähnlicher Fixsterne lässt er sich nur mühsam und bei genauer Kenntnis seiner jeweiligen Position herausfinden. Der Entdecker hatte ihn nur 41 Tage lang beobachtet. Als die Entdeckung im übrigen Europa bekannt wurde, war er bereits in den Sonnenstrahlen verschwunden und sollte erst nach einem Jahr in einer ganz anderen Himmelsgegend wieder sichtbar werden. Nun kam es darauf an, den Ort, an dem man ihn wieder suchen musste, möglichst genau vorherzusagen. Die Vorhersage musste allein auf den wenigen vorhandenen Beobachtungen und einer strengen Rechnung beruhen, ohne unsichere Hypothesen. Mehrere Astronomen versuchten es mit der einfachsten Hypothese, einer Kreisbahn. Die Beobachtungen ließen sich damit freilich nur unvollkommen in Einklang bringen. Ob die Hypothese zur Wiederauffindung ausreichen würde, blieb also zumindest höchst fraglich. Tatsächlich bestätigte sich später, dass die Kreishypothese schon am Ende des Jahres 1801 um elf Grad vom wahren Ort des Planeten abwich. Die Astronomen, die das Glück hatten, ihn wiederzufinden, erklärten selbst, dass die Wiederauffindung nach einer so fehlerhaften Hypothese unmöglich gewesen wäre.

Dem Verfasser des vorliegenden Werks waren im Sommer 1801 bei einer ganz anderen Beschäftigung einige Ideen gekommen, die ihn zu einer Lösung des erwähnten allgemeinen Problems führen zu können schienen. Zu einer anderen Zeit hätte er diese Ideen, die für ihn zunächst nur einen theoretischen Reiz hatten, vielleicht nicht gleich weiterverfolgt und ausgearbeitet. Doch gerade zu diesem Zeitpunkt hatte \textsc{Piazzis} Entdeckung die allgemeine Aufmerksamkeit gefesselt und waren seine Beobachtungen soeben veröffentlicht worden. Der Verfasser konnte es sich daher nicht versagen, daran die praktische Anwendbarkeit seiner Ideen zu prüfen. Der Erfolg dieser Arbeit ist bekannt. Die bis dahin ungeahnte Möglichkeit war damit aufs Schönste erwiesen, aus einer kurzen Reihe von Beobachtungen eines Planeten seine Bahn schon sehr nahe an der wahren Bahn und weit genauer zu bestimmen, als für seine Wiederauffindung nach längerer Zeit nötig war. Die angewandte Methode hatte sich bewährt. Hätten an ihrer allgemeinen Brauchbarkeit noch Zweifel bestehen können, so wurden diese durch ebenso
%
\SourceLeaf{62}glückliche Erfolge bei drei weiteren, seither neu entdeckten Planeten vollständig ausgeräumt.

Jene Methoden bilden die ursprüngliche Grundlage des Werks, dem diese Anzeige gewidmet ist. Bei der fortgesetzten Beschäftigung mit dem Gegenstand hatte der Verfasser jedoch Gelegenheit, sie immer wieder so vielfach zu ergänzen, zu ändern und zu verbessern, dass von ihrer ursprünglichen Gestalt fast keine Spuren übrig geblieben sind. Er hofft daher, dass die Astronomen, die von Anfang an lebhaftes Interesse an diesen Untersuchungen und den Wunsch nach einer baldigen Veröffentlichung geäußert hatten, keinen Grund haben werden, mit dem späten Erscheinen unzufrieden zu sein. Wir überlassen den sachkundigen Lesern des Werks selbst das Urteil, inwieweit diese Hoffnung begründet ist, und beschränken uns hier darauf, seinen Aufbau und Inhalt in aller Kürze darzustellen.

Das mehrfach erwähnte Problem war zwar der Anlass und der Hauptzweck des vorliegenden Werks, konnte aber in der Ausführung nur einen Teil, ja nur den kleineren Teil davon ausmachen. Man kann sich leicht denken, dass sich eine angemessene Lösung nicht geben ließ, ohne eine Fülle bisher noch nicht entwickelter Wahrheiten über die Bewegung der Himmelskörper in Kegelschnitten vorauszusetzen. Diese neuen, schon an sich sehr interessanten Beziehungen waren so zahlreich und so eng miteinander verbunden, dass sie im Zusammenhang dargestellt werden mussten. Ihnen ist daher der gesamte erste Teil des Werks gewidmet. Der Aufbau ist sehr einfach. Dieser erste Teil gliedert sich in vier Abschnitte. Der erste und der zweite enthalten die Beziehungen, die sich auf einen einzigen Ort des Himmelskörpers auf seiner Bahn oder im Raum beziehen. Der dritte und der vierte entwickeln die Beziehungen zwischen zwei oder mehreren Orten. Neben den neuen Beziehungen mussten durchweg auch die wichtigsten bereits bekannten aufgeführt werden. Diese sind jedoch meist in einer dem Verfasser eigenen Form entwickelt. Der begrenzte Raum dieser Blätter erlaubt es nicht, auch nur einen Überblick über alle hier behandelten Gegenstände zu geben. Wir beschränken uns darauf, einige der umfangreicheren Untersuchungen zu berühren. Dazu gehört im ersten Abschnitt ein Exkurs
\SourceLeaf{63}\SourceGathering{VI.~8}über die Genauigkeit, die sich bei numerischen Rechnungen mit Tabellen aller Art erreichen lässt. Im selben Abschnitt findet sich ferner eine neue Methode, um die Bewegung auf Ellipsen und Hyperbeln, die sich der Parabel nähern, auf die Bewegung auf der Parabel zurückzuführen. Der zweite Abschnitt enthält ein Verfahren, um die geozentrischen Orte der Himmelskörper mithilfe dreier Koordinaten zu bestimmen. Der Verfasser hatte darüber bekanntlich schon früher eine Abhandlung vorgelegt. Hier wird das Verfahren noch wesentlich verbessert. Im selben Abschnitt werden auch die Differenzialänderungen des geozentrischen Orts aus den Differenzialänderungen der einzelnen Elemente bestimmt. Der dritte Abschnitt behandelt besonders ausführlich die äußerst wichtige Aufgabe, aus zwei Orten eines Himmelskörpers auf seiner Bahn die Elemente zu bestimmen. Vor allem die zweite Lösung gab Gelegenheit, sehr viele neue Beziehungen zu entwickeln. Um die praktische Brauchbarkeit der dargestellten Methoden deutlicher zu machen und auch weniger Geübten das Studium zu erleichtern, sind die wichtigeren Ergebnisse durchweg mit Beispielen erläutert, die aus wirklichen Fällen gewählt wurden und größtenteils miteinander zusammenhängen. Die Bewegung auf einer Hyperbel, die ja auch bei Kometen tatsächlich vorkommen kann, wird schon wegen ihres analytischen Interesses beinahe ebenso ausführlich behandelt wie die Bewegung auf einer Ellipse oder Parabel.

Die im ersten Teil dargestellten Untersuchungen sind gleichsam der Stoff, aus dem im zweiten Teil die Lösung der großen Aufgabe aufgebaut wird, durch die Analyse der geozentrischen Erscheinungen die Bahn des Himmelskörpers selbst zu bestimmen. Diese Arbeit stellt eigentlich mehrere sehr unterschiedliche Anforderungen. Eine Arbeit ist nötig, um die noch ganz unbekannte Bahn eines Himmelskörpers zum ersten Mal näherungsweise zu bestimmen. Eine andere ist nötig, um die schon näherungsweise bekannten Elemente anhand einer längeren, vielleicht viele Jahre umfassenden Beobachtungsreihe genauer auszuarbeiten. Die erste Aufgabe verlangt mehr Geschick, die andere mehr Arbeit. Für die erste wird man nur so viele Beobachtungen verwenden wie nötig, im Allgemeinen also drei. Die Aufgabe, aus drei vollständigen Beobachtungen die Bahn eines Himmelskörpers zu bestimmen, ist gewissermaßen die wichtigste Aufgabe
\SourceLeaf{64}des ganzen Werks und bildet den Inhalt des ersten Abschnitts des zweiten Teils. Die Lösung selbst lässt sich hier nicht in einem Auszug wiedergeben. Als Beleg für ihre breite Anwendbarkeit führen wir nur an, dass sie in den drei erläuternden Beispielen mit gleichem Erfolg auf Beobachtungen angewandt wird, die 22 Tage, 71 Tage beziehungsweise 260 Tage auseinanderliegen. Eine Besonderheit ist, dass man die kleinen Änderungen durch Parallaxe und Aberration nach Belieben \textit{sofort} berücksichtigen kann, ohne die Arbeit wesentlich zu erschweren. Ihretwegen braucht man die Rechnung also nicht doppelt auszuführen.

Unter gewissen Umständen, besonders wenn die Bahnebene nur wenig gegen die Ekliptik geneigt ist, wäre es nicht zweckmäßig, die Bestimmung der Elemente auf drei vollständige Beobachtungen zu stützen. Man muss vier Beobachtungen zugrunde legen, von denen aber nur zwei vollständig sein müssen. So ergibt sich eine neue Aufgabe, der der zweite Abschnitt gewidmet ist. Ein Beispiel zu Vesta, bei dem die erste und die letzte Beobachtung 162 Tage auseinanderliegen, erläutert diese Methode. Auch hier kann man, wenn man will, Parallaxe und Aberration \textit{sofort} berücksichtigen.

Zur genaueren Ausarbeitung der Elemente eines Himmelskörpers geht man gerade umgekehrt vor. Man verwendet alle verfügbaren Beobachtungen anstelle der kleinstmöglichen Zahl. Wie man dabei vorgeht, zeigt der dritte Abschnitt. Hier war der Ort, die Hauptpunkte einer für jede Anwendung der Mathematik auf die physische Welt höchst wichtigen Frage zu entwickeln. Wie verbindet man Beobachtungen und Messungen am zweckmäßigsten, um Ergebnisse zu gewinnen, wenn sie wegen der Unvollkommenheit unserer Sinne und Instrumente unvermeidlich mit Fehlern behaftet sind, mögen diese auch noch so klein sein? Die hier ausgeführten Grundsätze, die der Verfasser schon seit 14 Jahren angewandt und vor geraumer Zeit mehreren seiner astronomischen Freunde mitgeteilt hatte, führen zu der Methode, die auch \textsc{Legendre} vor einigen Jahren in seinem Werk \textit{Nouvelles méthodes pour la détermination des orbites des comètes} unter dem Namen \textit{Méthode des moindres carrés} aufgestellt hat. Die Begründung der Methode, die der Verfasser gibt, ist
\SourceLeaf{65}\SourceGathering{8\textsuperscript{*}}ganz seine eigene. Eine ausführlichere Behandlung ist von ihm in Zukunft zu erwarten.

Um eine \textit{bleibende} Übereinstimmung der Elemente mit den Bewegungen eines Planeten zu erreichen, darf man sich nicht auf eine rein elliptische Bewegung beschränken. Man muss auch die von den anderen Planeten verursachten Störungen berücksichtigen. Die Berechnung der Störungen selbst lag natürlich außerhalb des Plans eines Werks, das allein der Bewegung nach den Gesetzen \textsc{Kepler}s gewidmet ist. Der vierte und letzte Abschnitt deutet aber wenigstens die wichtigsten Schritte an, die nötig sind, um eine Planetenbahn unter Berücksichtigung der schon berechneten Störungen zu verbessern und ihr gleichsam den letzten Schliff zu geben.

Wir schließen diese Anzeige mit dem Wunsch, dass dieses Werk, die Frucht einer siebenjährigen Beschäftigung mit diesen Untersuchungen, dazu beitragen möge, diesem wichtigsten und schönsten Teil der theoretischen Astronomie mehr Freunde zu gewinnen und den Astronomen selbst ihre mit dem stetigen Wachstum der Wissenschaft immer umfangreicheren Arbeiten zu erleichtern.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage
\SourceLeaf{66}
\pdfbookmark[1]{Disquisitio de elementis ellipticis Palladis — Anzeige 1810}{de-anzeige-palladis1810}
\begin{center}\rule{.75\textwidth}{.3pt}\\
Göttingische gelehrte Anzeigen. 13. Dezember 1810.\\
\rule{.75\textwidth}{.3pt}\end{center}
Am 25. November legte Professor \textsc{Gauß} der Königlichen Gesellschaft der Wissenschaften eine Abhandlung vor:
\begin{center}
\textit{Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum}\\
1803, 1804, 1805, 1807, 1808, 1809.
\end{center}
Seit drei Jahren hatte der Verfasser keine neuen Rechnungen zur Bahn der Pallas angestellt. Wegen der großen Lichtschwäche des Planeten waren die Beobachtungen von 1808 sehr spärlich und mangelhaft gewesen, und zum Teil wurden sie erst später bekannt. Deshalb schien es nicht der Mühe wert, die Elemente schon damals danach zu verbessern. Erst nachdem Professor \textsc{Gauß} die Beobachtungen der Pallas von 1809 erhalten hatte, die \textsc{Bouvard} an der Kaiserlichen Sternwarte in Paris angestellt hatte, berechnete er zusammen mit der Opposition von 1809 auch die von 1808 (siehe diese Gelehrten Anzeigen vom 24. Februar 1810). Die weitere Untersuchung aller sechs bisher beobachteten Oppositionen ergab, dass eine elliptische Bahn nicht mehr ausreicht, um sie alle genau darzustellen. Das ist eine Folge der großen Störungen, die dieser Planet durch die anderen, besonders durch Jupiter, erfährt. Professor \textsc{Gauß} hat dies auf zweierlei Weise gezeigt. Zunächst berechnete er drei Systeme elliptischer Elemente, jedes aus vier Oppositionen, das erste aus denen von 1803, 1804, 1805 und 1807,
\SourceLeaf{67}%
das zweite aus denen von 1804, 1805, 1807 und 1808 und das dritte aus den Oppositionen von 1805, 1807, 1808 und 1809. Wäre die Bewegung rein elliptisch, so hätten sich zwischen diesen Systemen nur kleine Unterschiede zeigen müssen. Wir stellen die drei Systeme hier nebeneinander:
\par\nobreak
\begingroup
\GaussNewcommand{\GaussVIAngle}[6]{%
  \makebox[17pt][r]{$#1$}\makebox[4pt][l]{${}#2$}\hspace{2pt}%
  \makebox[12pt][r]{$#3$}\makebox[4pt][l]{${}#4$}\hspace{2pt}%
  \makebox[12pt][r]{$#5$}\makebox[18pt][l]{${}#6$}%
}
{\centering\small
\setlength{\tabcolsep}{8pt}
\begin{tabular}{c|l|l|l}
& \multicolumn{1}{c|}{I.} & \multicolumn{1}{c|}{II.} & \multicolumn{1}{c}{III.}\\\hline
$A$ & \GaussVIAngle{221}{^{0}}{39}{^{\prime}}{30}{^{\prime\prime}4} & \GaussVIAngle{221}{^{0}}{34}{^{\prime}}{56}{^{\prime\prime}7} & \GaussVIAngle{221}{^{0}}{23}{^{\prime}}{24}{^{\prime\prime}6}\\
$B$ & \multicolumn{1}{r|}{$770.2143$} & \multicolumn{1}{r|}{$770.4467$} & \multicolumn{1}{r}{$770.9265$}\\
$C$ & \GaussVIAngle{121}{}{3}{}{11}{.4} & \GaussVIAngle{121}{}{5}{}{22}{.1} & \GaussVIAngle{120}{}{58}{}{4}{.8}\\
$D$ & \GaussVIAngle{172}{}{28}{}{56}{.9} & \GaussVIAngle{172}{}{28}{}{46}{.8} & \GaussVIAngle{172}{}{27}{}{52}{.4}\\
$E$ & \GaussVIAngle{34}{}{37}{}{41}{.0} & \GaussVIAngle{34}{}{37}{}{31}{.5} & \GaussVIAngle{34}{}{36}{}{49}{.4}\\
$F$ & $0.2450198$ & $0.2447624$ & $0.2446335$\\
$G$ & $0.4423149$ & $0.4422276$ & $0.4420473$
\end{tabular}\par}
\begin{samepage}\small
Dabei stehen die Zeichen für die folgenden Größen
\par\noindent\hspace*{.06\linewidth}%
\begin{tabular}{@{}l@{\enspace}p{.74\linewidth}@{}}
  $A$ & Epoche der mittleren Länge 1803 für den Göttinger Meridian\\
  $B$ & mittlere tägliche tropische Bewegung\\
  $C$ & Länge des Perihels 1803\\
  $D$ & Länge des aufsteigenden Knotens 1803\\
  $E$ & Neigung der Bahn\\
  $F$ & Exzentrizität\\
  $G$ & Logarithmus der großen Halbachse\\
\end{tabular}\par\smallskip
\end{samepage}
Will man eine bleibende Übereinstimmung der Erscheinungen mit der Rechnung erreichen, so wird man die Störungen der Pallas durch die anderen Planeten einrechnen müssen. Für manche Zwecke wird man aber auch künftig eine rein elliptische Bahn vorziehen, wenn sich damit die unerträglich langwierigen Rechnungen vermeiden lassen, die die große Zahl der Störungsgleichungen sonst nötig machen würde. Geht es insbesondere nur darum, den Planeten wiederzufinden, so ist es gewiss bequemer, rein elliptische Elemente auf die vier unmittelbar vorausgegangenen Oppositionen zu stützen und danach die Ephemeride zu berechnen. Nach einem Jahr kann diese noch nicht sehr weit von dem abweichen, was man am Himmel sieht. Deshalb hat Professor \textsc{Gauß} die im Oktoberheft der \textit{Monatlichen Correspondenz} abgedruckte Ephemeride für die Bewegung der Pallas bei ihrer nächsten Erscheinung nach dem obigen System III von Elementen berechnet.

\SourceLeaf{68}%
Auf eine zweite Weise hat Professor \textsc{Gauß} den Einfluss der Störungen nachgewiesen, indem er rein elliptische Elemente berechnete, die sich \textit{allen} sechs Oppositionen \textit{möglichst} genau anschließen und dennoch von den einzelnen beobachteten Orten erheblich abweichen. Wir geben hier auch dieses \textit{vierte} System von Elementen an:
\begin{center}\small
\GaussNewcommand{\GaussVIElementLeaders}{%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}%
  .\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.\hspace{.95em}.%
}
\begin{tabular}{cll}
$A$ & \GaussVIElementLeaders & \GaussVIAngle{221}{^{0}}{34}{^{\prime}}{53}{^{\prime\prime}64}\\
$B$ & \GaussVIElementLeaders & \multicolumn{1}{r}{$770.5010$}\\
$C$ & \GaussVIElementLeaders & \GaussVIAngle{121}{}{8}{}{8}{.54}\\
$D$ & \GaussVIElementLeaders & \GaussVIAngle{172}{}{28}{}{12}{.43}\\
$E$ & \GaussVIElementLeaders & \GaussVIAngle{34}{}{37}{}{28}{.35}\\
$F$ & \GaussVIElementLeaders & $0.2447424$\\
$G$ & \GaussVIElementLeaders & $0.4422071$
\end{tabular}
\end{center}
\endgroup
Die folgende Übersicht zeigt die Fehler dieser Elemente:
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\GaussVIError}[2]{\makebox[11pt][c]{$#1$}\makebox[39pt][r]{$#2$}}
\begin{tabular}{c|c|c}
Opposition & \multicolumn{2}{c}{Unterschied}\\
von & der heliozentr. Länge & der geozentr. Breite\\\hline
1803 & \GaussVIError{-}{111^{\prime\prime}00} & \GaussVIError{-}{8^{\prime\prime}31}\\
1804 & \GaussVIError{+}{59.18} & \GaussVIError{-}{36.67}\\
1805 & \GaussVIError{+}{19.92} & \GaussVIError{+}{0.07}\\
1807 & \GaussVIError{+}{85.77} & \GaussVIError{+}{25.01}\\
1808 & \GaussVIError{+}{135.88} & \GaussVIError{+}{28.72}\\
1809 & \GaussVIError{-}{216.54} & \GaussVIError{+}{83.01}
\end{tabular}\end{center}
Den Hauptinhalt der vorliegenden Abhandlung bildet die Entwicklung der Methoden, mit denen diese verschiedenen Systeme von Elementen gefunden wurden. In dieser Hinsicht lässt sie sich als eine Art Ergänzung zu einigen Abschnitten der \textit{Theoria motus corporum coelestium} ansehen. Die Aufgabe, aus vier beobachteten Orten eines Himmelskörpers seine Bahn zu bestimmen, war in jenem Werk zwar schon ausführlich behandelt worden. Dort wurden zwei Lösungen angegeben, eine für den Fall, dass die Bahn noch ganz unbekannt ist, und eine für den Fall, dass die schon näherungsweise bekannte Bahn verbessert werden soll. Die zweite Lösung hätte also auch zur Bestimmung der drei obigen Systeme von Elementen verwendet werden können. Doch gerade im vorliegenden Fall, in dem die vier Beobachtungen Oppositionen sind, hielt es Professor \textsc{Gauß} für vorteilhafter, eine ganz andere Methode zu verwenden. Sie wird in der
\SourceLeaf{69}%
Abhandlung ausführlich erklärt und am Beispiel der tatsächlichen Berechnung des dritten Systems von Elementen weiter erläutert. Für eine nähere Beschreibung dieser Methode fehlt hier der Raum.

Das vierte System von Elementen wurde nach den Grundsätzen berechnet, die im 3. Abschnitt des 2. Buchs der \textit{Theoria motus corporum coelestium} entwickelt sind. Auch hierzu gibt die vorliegende Abhandlung mehrere Ergänzungen, die den Astronomen hoffentlich willkommen sein werden. Zunächst eine bequeme Berechnung der Differenzialänderungen der heliozentrischen Länge und der geozentrischen Breite aus den Differenzialänderungen der einzelnen Elemente. Sodann ein eigenes Verfahren, um die unbekannten Größen nach dem oben erwähnten Grundsatz zu bestimmen. Sind nämlich $w,w^{\prime},w^{\prime\prime}$ usw. die vorgegebenen linearen Funktionen der unbekannten Größen $p,q,r$ usw., und soll die Summe $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+$ usw. ein Minimum annehmen, so erhält man leicht ebenso viele lineare Gleichungen, wie es unbekannte Größen gibt. Aus ihnen sind die Unbekannten durch Elimination zu bestimmen. Bei einer einigermaßen großen Zahl von Unbekannten ist diese Elimination jedoch äußerst mühsam, da jede Gleichung alle Unbekannten enthält. Professor \textsc{Gauß} hat diese Arbeit erheblich abgekürzt. Zwar führt auch er die Lösung auf ebenso viele lineare Gleichungen zurück, wie es unbekannte Größen gibt. Seine Gleichungen sind jedoch so beschaffen, dass nur die erste alle Unbekannten enthält. Die zweite ist frei von $p$, die dritte von $p$ und $q$, die vierte von $p,q$ und $r$ usw. Daher macht es nur wenig Mühe, die Unbekannten in umgekehrter Reihenfolge zu bestimmen. Das Verfahren hat außerdem den Vorteil, dass man den kleinsten Wert von $ww+w^{\prime}w^{\prime}+w^{\prime\prime}w^{\prime\prime}+$ usw. im Voraus angeben und ihn zur Kontrolle der Rechnung mit dem Wert vergleichen kann, den man anschließend erhält, indem man die gefundenen Werte der Unbekannten in $w,w^{\prime},w^{\prime\prime}$ usw. einsetzt.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage
\SourceLeaf{70}
\pdfbookmark[1]{Observationes cometae secundi a. 1813. Anzeige von 1814}{de-anzeige-cometae1814}
\begin{center}\rule{.75\textwidth}{.3pt}\\
Göttingische gelehrte Anzeigen. 3. Januar 1814.\\
\rule{.75\textwidth}{.3pt}\end{center}
Wir haben noch die Anzeige einer kurzen Abhandlung nachzuholen, die Professor \textsc{Gauß} am 10. September des vergangenen Jahres der Königlichen Gesellschaft vorlegte. Sie trägt den Titel
\begin{center}
\textit{Observationes cometae secundi a.} 1813 \textit{in observatorio Gottingensi factae, adiectis
nonnullis adnotationibus circa calculum orbitarum parabolicarum.}
\end{center}
Bekanntlich entdeckte unser Professor \textsc{Harding} diesen Kometen am 3. April des vergangenen Jahres im Poniatowskischen Stier. Die an der hiesigen Sternwarte angestellten Beobachtungen reichen vom 9. bis zum 25. April. In der Abhandlung findet man sie \textit{vollständig}. Da der größte Teil schon andernorts bekannt gemacht worden ist, übergehen wir sie hier mit Stillschweigen und geben aus der Abhandlung nur die parabolische Bahn an, die Professor \textsc{Gauß} von Dr. \textsc{Gerling} in Cassel aus den hiesigen und einigen Bremer und Pariser Beobachtungen berechnen ließ.
\begin{center}\small
Zeit des Durchgangs durch das Perihel, 19. Mai 1813, $10^{\mathrm h}\;24^{\mathrm m}\;5^{\mathrm s}$\\
Mittlere Göttinger Zeit
\end{center}
\begin{center}\small
\begin{tabular}{@{}l@{\qquad}r@{}}
Länge des Perihels $\quad.\;.\;.\;.$ & $197^{0}\;43^{\prime}\;7^{\prime\prime}7$\\
Länge des aufsteigenden Knotens $\quad,$ & $42\;40\;15.2$\\
Bahnneigung $\quad.\;.\;.\;.\;.\;.$ & $81\quad2\;11.8$\\
Logarithmus des kleinsten Abstands & $0.0849212$\\
\multicolumn{2}{l}{Bewegung \textit{rückläufig.}}
\end{tabular}\end{center}

\SourceLeaf{71}\SourceGathering{VI.~9}%
Noch vor wenigen Jahrzehnten konnten in ganz Europa nur wenige Menschen eine Kometenbahn berechnen. Heute haben verbesserte Methoden diese Arbeit so sehr erleichtert und vereinfacht, dass sich ein sonst fähiger Kopf ohne Schwierigkeiten mit ihr vertraut machen und eine Kometenbahn in weniger Stunden bestimmen kann, als früher Tage nötig waren. Für die \textit{erste} Berechnung einer Bahn aus drei Beobachtungen lässt die bequeme Methode von Dr. \textsc{Olbers} fast nichts zu wünschen übrig, sofern man Beobachtungen wählen kann, bei denen die Richtung der geozentrischen Bewegung der Richtung des Großkreises nicht zu nahe kommt, der auf der Himmelskugel durch den mittleren geozentrischen Ort des Kometen und den entsprechenden Sonnenort gezogen wird. Der zweite Teil der vorliegenden Abhandlung soll einige Punkte dieser schönen Methode noch etwas vereinfachen und für die numerische Rechnung noch bequemer machen. Der Versuch betrifft das indirekte Verfahren zur näherungsweisen Bestimmung der Abstände des Kometen von der Sonne und der Sehne zwischen den beiden äußersten Orten. Nur wer in der astronomischen Rechnung unerfahren ist, könnte es der Methode zum Vorwurf machen, dass dieses Verfahren indirekt ist. Die Form, die ihm \textsc{Olbers} gegeben hat, hat jedoch einen Nachteil. In den meisten Fällen würden die kleineren Tafeln mit fünf Dezimalstellen zu große Fehler verursachen, auch wenn man, wie bei einer ersten Näherung angemessen, in der Rechnung keine äußerste Genauigkeit anstrebt. Das liegt daran, dass mehrere ihrer Natur nach sehr kleine Größen als Differenzen anderer, fast gleicher Größen erscheinen. Professor \textsc{Gauß} suchte diesem Nachteil zu begegnen, indem er mehrere Hilfsgrößen einführte, die sich mit den kleinen Tafeln immer hinreichend genau bestimmen lassen. Dadurch gab er den Formeln für die Abstände von der Sonne und für die Sehne eine andere Form, bei der auch die anschließenden Versuche der indirekten Lösung etwas bequemer zu werden scheinen. Diese Umformungen lassen sich hier nicht im Auszug wiedergeben, ohne dass wir diesen Teil der Abhandlung ganz abschreiben. Wir verweisen daher auf den demnächst erscheinenden zweiten Band der \textit{Commentationes} der Gesellschaft, in dem die ganze Abhandlung bereits abgedruckt ist.

Der Verfasser glaubte manchen Lesern einen Dienst zu erweisen, wenn er die ihm eigenen Änderungen mit
%
\SourceLeaf{72}%
einer gedrängten Übersicht über alle übrigen Schritte verbände, die zur ersten Bestimmung einer Kometenbahn nötig sind. Wir bemerken dazu, dass auch einige der anderen Formeln hier in einer Form erscheinen, die von der sonst üblichen abweicht. Diese Form bringt aber nur dann eine gewisse Abkürzung, wenn man die Tafel benutzt, die der Verfasser vor einem Jahr zur unmittelbaren Berechnung der Logarithmen von Summen und Differenzen veröffentlicht hat. So steht hier auf zwei oder drei Seiten alles beisammen, was man außer den Tafeln zur Berechnung einer Kometenbahn braucht. Zugleich wird alles an einem Beispiel zum letzten Kometen erläutert. Der Verfasser leitet aus seinen Beobachtungen vom 7., 14. und 21. April Elemente ab, die von den oben mitgeteilten und auf sämtliche Beobachtungen gestützten Elementen nur wenig abweichen.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage
\SourceLeaf{73}%
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 5. Dezember 1808.}{de-review1808}
\begin{center}\small Göttingische gelehrte Anzeigen. 5. Dezember 1808.\end{center}
\medskip
\enlargethispage{-9\baselineskip}
Das kürzlich erschienene Programm, in dem Professor \textsc{Gauß} seine Vorlesungen für das laufende Winterhalbjahr ankündigt, soll die Astronomen vor allem auf die Vorteile aufmerksam machen, die sich aus den heute zu Unrecht stark vernachlässigten \textit{Sternhöhen} für die Bestimmung von Zeit und Breite ergeben. Es lässt sich zwar nicht bestreiten, dass solche Beobachtungen besonders mit Reflexionsinstrumenten schwieriger sind und mehr Übung erfordern als Sonnenbeobachtungen. Ebenso gewiss ist aber, dass sich diese Schwierigkeiten überwinden lassen und sich die aufgewandte Mühe in sehr vielen Fällen vielfach auszahlt. Reisenden Beobachtern und Seeleuten ist die Verwendung von Sternhöhen besonders zu empfehlen. Sternhöhen können die oft vereitelten Sonnenhöhenmessungen vielfach ersetzen und bieten einen wichtigen Vorteil, der einem entgeht, wenn man sich auf Sonnenhöhen beschränkt. Aus einer einzelnen Sonnenhöhe kann man die Zeit nur bestimmen, wenn man die Breite bereits kennt. Umgekehrt muss die Zeit bekannt sein, wenn man die Breite aus einer Sonnenhöhe außerhalb des Meridians bestimmen will. Aus zwei Sonnenhöhen lassen sich Zeit und Breite nach bekannten Methoden durchaus gemeinsam bestimmen. Soll das Ergebnis aber einigermaßen genau sein, müssen diese Beobachtungen
\SourceLeaf{74}%
recht weit auseinanderliegen. Eine gute Uhr ist dabei unerlässlich, und auf See muss außerdem die Bewegung des Schiffes berücksichtigt werden. Verbindet man dagegen die beobachtete Höhe eines Sterns mit der Höhe eines zweiten Sterns, die man auf Wunsch unmittelbar danach messen kann, so lassen sich Zeit und Breite stets gemeinsam mit großer Genauigkeit bestimmen, sofern die Sterne selbst passend gewählt sind. Der Gang der Uhr muss dabei nur so zuverlässig bekannt sein, dass sich die Zeit zwischen den beiden Beobachtungen in Sternzeit umrechnen lässt. Die Aufgabe lässt sich ohne Weiteres auf die Lösung dreier sphärischer Dreiecke zurückführen. Dabei wird die numerische Rechnung allerdings etwas umfangreich. Professor \textsc{Gauß} hat jedoch auf rein analytischem Weg eine merklich kürzere Lösung entwickelt. Sie kann zugleich als Bestätigung dafür gelten, dass sich alles, was aus geometrischen Überlegungen folgt, mit analytischen Mitteln immer mindestens ebenso einfach und elegant finden lässt, wenn man sie \mbox{passend einsetzt.} Auch für den praktischen Gebrauch wird man die vorliegende Lösung weit bequemer finden als diejenige, die Herr \textsc{Kraft} im 13.~Band der \textit{Nova Acta Petropol.} für dasselbe Problem angegeben hat, nur mit der unwesentlichen Einschränkung, dass die beiden Höhenmessungen gleichzeitig erfolgen sollen. Der Verfasser verspricht, bei einer anderen Gelegenheit eine noch bequemere indirekte Lösung mitzuteilen. Die vorliegende Abhandlung erläutert außerdem, worauf man bei der Wahl der Sterne achten muss, damit die Ergebnisse möglichst genau ausfallen. Sie veranschaulicht das Verfahren durch seine tatsächliche Anwendung auf zwei an der hiesigen Sternwarte gemessene Sternhöhen. Die daraus abgeleitete Polhöhe stimmt bis auf $7^{\prime\prime}$ mit der von \textsc{Tob. Mayer} festgesetzten überein. Die daraus abgeleitete Zeit weicht nur um eine halbe Zeitsekunde von der Zeit ab, die am selben Tag auf andere Weise bestimmt wurde.
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage\thispagestyle{empty}
\noindent\SourceLeaf{75}\null\par
\clearpage\thispagestyle{empty}\SourceLeaf{76}
\pdfbookmark[0]{Verschiedene Aufsätze über Astronomie}{de-astronomie-title}\hypertarget{de-astronomie-title}{}\zlabel{de-astronomie-title}
\begin{center}
\vspace*{1.4in}
{\Large VERSCHIEDENE AUFSÄTZE\par}
\vspace{.6in}
{\large ÜBER\par}
\vspace{.6in}
{\LARGE ASTRONOMIE.\par}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{77}\null\par
\clearpage
%
\clearpage
\fancyhead[L]{\small VERSCHIEDENE AUFSÄTZE ÜBER ASTRONOMIE}
\SourceLeaf{78}%
\pdfbookmark[1]{Berechnung des Osterfestes}{de-osterfest1800}
\begin{center}
{\large BERECHNUNG DES OSTERFESTES.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. August 1800.\par}
\medskip\hrule
\end{center}
\medskip
Dieser Aufsatz lässt das übliche Verfahren zur Bestimmung des Osterfestes beiseite. Man findet es in jeder Anleitung zur mathematischen Chronologie, und es ist an sich leicht genug, wenn man die Bedeutung und den Gebrauch der üblichen Fachwörter \textit{Goldene Zahl}, \textit{Epakte}, \textit{Ostergrenze}, \textit{Sonnenzirkel} und \textit{Sonntagsbuchstabe} kennt und die nötigen Hilfstafeln vor sich hat. Hier geht es um eine rein analytische Lösung der Aufgabe, die von diesen Hilfsbegriffen unabhängig ist und allein auf den einfachsten Rechenoperationen beruht. Hoffentlich ist die Lösung dem Liebhaber willkommen, der mit jenem Verfahren nicht vertraut ist oder das Osterdatum auf der Stelle bestimmen möchte, wenn ihm die nötigen Hilfsmittel fehlen oder er für das betreffende Jahr keinen Kalender nachschlagen kann, und empfiehlt sich zugleich dem Kenner durch ihre Einfachheit und Geschmeidigkeit. Die folgenden Regeln, die sich jeder, der sie der Mühe wert hält, leicht einprägen kann, gelten für zwei Jahrhunderte, von 1700 bis 1899. Durch geeignete Änderung der darin vorkommenden Konstanten und durch Hinzufügen einer geringfügigen Ausnahme lassen sie sich leicht an jedes andere gegebene Jahrhundert anpassen. Die Ausnahme folgt aus der Einrichtung unseres Kalenders und tritt in diesem Zeitraum zufällig nicht ein.

\SourceLeaf{79}%
\expandafter\def\csname HistoricalNoteText2\endcsname{Der Grund ist, dass $a$ nur 19 verschiedene Werte $(0,\ 1,\ 2\ldots18)$ annehmen kann und folglich auch $d$ nur ebenso viele. Der Wert 29 gehört nicht dazu.}
I. Man teilt die Jahreszahl, für die man Ostern berechnen will, durch 19, durch 4 und durch 7 und nennt die Reste dieser Divisionen der Reihe nach $a$, $b$ und $c$. Geht eine Division auf, setzt man den zugehörigen Rest $=0$. Die Quotienten bleiben ganz unberücksichtigt. Dasselbe gilt für die folgenden Divisionen.

II. Dann teilt man $19a+23$ durch 30 und nennt den Rest $d$.

III. Schließlich teilt man $2b+4c+6d+3$ oder $2b+4c+6d+4$ durch 7, je nachdem, ob das gegebene Jahr zwischen 1700 und 1799 oder zwischen 1800 und 1899 einschließlich liegt, und nennt den Rest $e$.

Dann fällt Ostern auf den $22+d+e^{\mathrm{ten}}$ März oder, wenn $d+e$ größer als 9 ist, auf den $d+e-9^{\mathrm{ten}}$ April.

\textit{Beispiele.} Für das Jahr 1744 erhält man bei der Division von 1744 durch 19 den Rest $15=a$. Die Division durch 4 geht auf, also $b=0$. Bei der Division durch 7 erhält man den Rest $1=c$. Daraus ergibt sich $19a+23=308$, was bei der Division durch 30 den Rest $8=d$ ergibt. Schließlich ergibt $2b+4c+6d+3=55$ bei der Division durch 7 den Rest $6=e$. Ostern fällt also auf den $22+8+6^{\mathrm{ten}}$ März oder den $14-9$, das heißt auf den 5. April.

Für 1800 ergibt sich $a=14$, $b=0$, $c=1$. Dann ist $19a+23=289$, also $d=19$. Weiter ist $2b+4c+6d+4=122$, also $e=3$. Somit fällt Ostern auf den $19+3-9$, das heißt auf den 13. April.

Für 1818 ist $a=13$, $b=2$, $c=5$. Dann ist $19a+23=270$, also $d=0$. Weiter ist $2b+4c+6d+4=28$, also $e=0$. Somit fällt Ostern auf den 22. März.

Im letzten Beispiel fällt Ostern auf den frühestmöglichen Tag, denn $d$ und $e$ haben hier offensichtlich ihre kleinstmöglichen Werte. Andererseits ist ersichtlich, dass Ostern nie später als am $22+29+6^{\mathrm{ten}}$ März, das heißt am 26. April, eintreten kann, da $d$ höchstens 29 und $e$ höchstens 6 werden kann. Im achtzehnten und neunzehnten Jahrhundert kann aber niemals $d=29$ werden\HistoricalNote{2}. Der späteste Ostertermin in diesem Zeitraum ist daher der 25. April. Auf ihn fällt Ostern, wenn zugleich $d=28$ und $e=6$ gilt. Diese beiden Bedingungen treffen in den Jahren 1734 und 1886 zusammen. In anderen Jahrhunderten könnte zwar $d=29$ werden. %
\SourceLeaf{80}%
Doch gerade dann greift die oben erwähnte Ausnahme, durch die der Wert von $d$ wieder auf 28 herabgesetzt wird, sodass der 25. April der spätestmögliche Ostertermin überhaupt ist. Dies weiter auszuführen würde hier zu weit führen.

Die Analyse, mit der man die obige Formel findet, beruht eigentlich auf Prinzipien der \textit{höheren Arithmetik}, für die ich gegenwärtig noch keine Schrift anführen kann. Daher lässt sie sich hier freilich nicht in ihrer ganzen Einfachheit darstellen. Das Folgende wird jedoch ausreichen, um sich eine Vorstellung von der Grundlage der Regeln zu machen und sich von ihrer Richtigkeit zu überzeugen.

I. Die Goldene Zahl eines Jahres unserer Zeitrechnung ist bekanntlich der Rest, den man erhält, wenn man zur Jahreszahl 1 addiert und die Summe durch 19 teilt. Geht die Division auf, muss der Rest jedoch $=19$ gesetzt werden. Daraus folgt leicht, dass $a+1$ die Goldene Zahl des gegebenen Jahres ist.

II. Die Ostergrenze, das heißt der Tag des Ostervollmonds, fällt im 18. und 19. Jahrhundert für ein Jahr mit der Goldenen Zahl 1 auf den 13. April. Dann fällt sie im ganzen Zyklus von 19 Jahren, also bis einschließlich des Jahres mit der Goldenen Zahl 19, in jedem Jahr \textit{entweder} 11 Tage früher \textit{oder} 19 Tage später als im unmittelbar vorangehenden Jahr, je nachdem, ob sie in diesem \textit{entweder} in den April \textit{oder} in den März gefallen war, wovon man sich leicht anhand einer Tafel der Ostergrenzen überzeugen kann. Im Jahr mit der Goldenen Zahl 2 fällt sie also auf den 2. April, im darauffolgenden auf den 22. März, im Jahr mit der Goldenen Zahl 4 auf den 10. April und so weiter. Daraus folgt, dass die Ostergrenze nie \textit{vor} dem 21. März und nie \textit{nach} dem 19. April fällt. Nimmt man also an, sie falle in dem Jahr mit der Goldenen Zahl $a+1$ auf den $21+D^{\mathrm{ten}}$ März (wobei man die Tage des Aprils als Fortsetzung des März zählt), so liegt $D$ stets zwischen 0 und 29 einschließlich. Für $a=0$ ist also $D=23$, für $a=1$ ergibt sich $D=23-11$, für $a=2$ ergibt sich $D=23-2\times11$, für $a=3$ ergibt sich $D=23-2\times11+19$ und so weiter. Allgemein gilt $D=23-11p+19q$, wobei $p$ und $q$ durch die Bedingungen bestimmt werden, dass $p+q=a$ gilt und $D$ zwischen 0 und 29 einschließlich liegt. Folglich ergibt sich $D=23+19a-30p$, woraus man leicht schließt, dass $D$ der Rest ist, den man erhält, wenn man $23+19a$ durch 30 teilt. Also gilt $D=d$, oder die Ostergrenze fällt auf den $21+d^{\mathrm{ten}}$ März.

\SourceLeaf{81}%
III. Ostern selbst fällt nur auf den \textit{ersten} Sonntag \textit{nach} der Ostergrenze, also mindestens einen und höchstens sieben Tage später, mithin gewiss nicht vor dem $22+d^{\mathrm{ten}}$ März. Nimmt man also an, Ostern falle auf den $22+d+E^{\mathrm{ten}}$ März, so liegt $E$ zwischen 0 und 6 einschließlich und muss durch die Bedingung bestimmt werden, dass dieser Tag ein Sonntag ist. Diese Bedingung lässt sich rein arithmetisch ausdrücken. Der Zeitraum zwischen dem $22+d+E^{\mathrm{ten}}$ März des gegebenen Jahres und irgendeinem festgelegten Sonntag muss eine durch 7 teilbare Anzahl von Tagen (eine ganze Anzahl von Wochen) umfassen. Man muss also einen bestimmten Sonntag festlegen. Ich wähle dazu den 21. März 1700. Nennt man nun die Zahl des gegebenen Jahres $A$ und bezeichnet mit $i$ die Anzahl der Schaltjahre zwischen 1700 und dem Jahr $A$, dieses eingeschlossen, wenn es ein Schaltjahr ist, so ist $i$ zugleich die Anzahl der Schalttage, die zwischen dem 21. März 1700 und Ostern des Jahres $A$ liegen, und die Anzahl \textit{aller} Tage vom 21. März 1700 bis zum $22+d+E^{\mathrm{ten}}$ März des Jahres $A$
\[
=1+d+E+i+365(A-1700)
\]
Ebenso leicht ist zu sehen, dass zwischen 1700 und 1799 gilt
\[
i=\tfrac14(A-b-1700)
\]
zwischen 1800 und 1899 dagegen
\[
i=\tfrac14(A-b-1700)-1
\]
Zur Bestimmung von $E$ hat man also die Bedingung, dass
\[
1+d+E+365(A-1700)+\tfrac14(A-b-1700)
\]
oder
\[
d+E+365(A-1700)+\tfrac14(A-b-1700)
\]
durch 7 teilbar sein muss, je nachdem, ob das Jahr zwischen 1700 und 1799 oder zwischen 1800 und 1899 liegt. Auch wenn man ein Vielfaches von 7 zu dieser Zahl addiert oder davon abzieht oder wenn man die Zahl von einem Vielfachen von 7 abzieht, muss also eine durch 7 teilbare Zahl herauskommen. Um den Bruch zu beseitigen, addiere ich zunächst $\frac74(A-b-1700)$, was, wie man leicht sieht, durch 7 teilbar ist. Daraus erhalte ich
%
\SourceLeaf{82}%
\begingroup\postdisplaypenalty=10000
\[
1+d+E+367(A-1700)-2b
\]
\endgroup
oder
\[
d+E+367(A-1700)-2b
\]
Dann ziehe ich $364(A-1700)$ ab. Das ergibt
\[
d+E+3A-5099-2b
\]
oder
\[
d+E+3A-5100-2b
\]
Addiert man anschließend 5096, so erhält man
\[
d+E+3A-3-2b
\]
oder
\[
d+E+3A-4-2b
\]
Zieht man schließlich $3A-3c$ ab, was offensichtlich durch 7 teilbar ist, so erhält man
\[
d+E+3c-3-2b
\]
oder
\[
d+E+3c-4-2b
\]
Zieht man dies von $7c+7d$ ab, so erhält man
\[
3+2b+4c+6d-E
\]
oder
\[
4+2b+4c+6d-E
\]
was also durch 7 teilbar sein muss. Daraus ist klar, dass $E$ der Rest ist, den man erhält, wenn man
\[
3+2b+4c+6d
\]
oder
\[
4+2b+4c+6d
\]
durch 7 teilt. Folglich ist $E=e$.

Ostern fällt also auf den $22+d+e^{\mathrm{ten}}$ März oder, was dasselbe ist, auf den $d+e-9^{\mathrm{ten}}$ April. W. Z. B. W.

\Needspace{13\baselineskip}
\SourceLeaf{83}%
\begin{center}\textit{Ganz allgemeine Regeln zur Berechnung des Osterfestes\\
nach dem julianischen und nach dem gregorianischen Kalender.}\end{center}
\begin{center}
\par
Dann fällt Ostern auf den $22+d+e^{\mathrm{ten}}$ März\par
oder den $d+e-9^{\mathrm{ten}}$ April
\end{center}

$M$ und $N$ sind Zahlen, deren Werte im julianischen Kalender für immer, im gregorianischen dagegen jeweils für mindestens 100 Jahre unverändert bleiben. Im julianischen Kalender gilt $M=15$, $N=6$. Im gregorianischen gilt von seiner Einführung bis 1699 $M=22$, $N=2$.

\begin{center}\small
\setlength{\tabcolsep}{5pt}%
\end{center}

Im Allgemeinen findet man im gregorianischen Kalender die Werte von $M$ und $N$ für jedes gegebene Jahrhundert von $100k$ bis $100k+99$ nach der folgenden Regel.

Es ergebe
\[
k\text{ durch }\left\{%
\right\}
\]
wobei die Reste unberücksichtigt bleiben.
Dann ist
\[
\left\{%
\right\}
\text{ der \textit{Rest}, den man erhält, wenn man }
\left\{%
\right\}\text{ teilt.}
\]
\textit{Beispiel.} Für die 100 Jahre von 4700 bis 4799 ist $k=47$, $p=15$, $q=11$. Daraus ergibt sich $15+k-p-q=36$ und $4+k-q=40$, also $M=6$, $N=5$. So erhält man zum Beispiel für das Jahr 4763
\SourceLeaf{84}%
\begin{center}\small
%
\end{center}

Von den obigen Regeln gibt es im \textit{gregorianischen Kalender} nur die folgenden zwei Ausnahmen.

I. Ergibt die Rechnung den 26. April als Ostertermin, so nimmt man stattdessen \textit{immer} den 19. April. (Z.\,B. 1609. 1989).

Man sieht leicht, dass dieser Fall nur dann vorkommen kann, wenn die Rechnung $d=29$ und $e=6$ ergibt. Den Wert 29 kann $d$ nur dann annehmen, wenn bei der Division von $11M+11$ durch 30 ein Rest herauskommt, der \textit{kleiner} als 19 ist. Dazu muss $M$ einen der folgenden 19 Werte haben.
\[
\begin{gathered}
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29
\end{gathered}
\]
II. Ergibt die Rechnung $d=28$, $e=6$, und ergibt die Division von $11M+11$ durch 30 zudem einen Rest, der kleiner als 19 ist, so ergibt die Rechnung den 25. April, Ostern fällt jedoch auf den 18. April. --- Man überzeugt sich leicht, dass dieser Fall nur in denjenigen Jahrhunderten eintreten kann, in denen $M$ einen der folgenden acht Werte hat.
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29
\]
\textit{Von diesen beiden Ausnahmen abgesehen, gelten die obigen Regeln ganz allgemein.}
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}\medskip
[Handschriftliche Bemerkung:]

$p$ wird als Quotient bei der Division von $8k+13$ durch 25 bestimmt.
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrl}
Von Ostern bis Michaelis sind es im Durchschnitt $\ .\ .$ & $173\frac{52}{95}$ & Tage\\
und (Ostern eingeschlossen, Michaelis ausgeschlossen) $\ .\ .\ .$ & $25\frac{21}{95}$ & Sonntage\\
& $148\frac{31}{95}$ & Wochentage\\
Von Michaelis bis Ostern dagegen $\ .\ .\ .\ .\ .\ .$ & $164\frac{773}{950}$ & Wochentage
\end{tabular}
\end{center}
\par\bigskip\centerline{\rule{.24\textwidth}{.3pt}}
%
%
\clearpage\SourceLeaf{85}%
\pdfbookmark[1]{Berechnung des Pessachfestes}{de-osterfest1802}
\begin{center}
{\large BERECHNUNG DES PESSACHFESTES.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. Mai 1802.\par}
\medskip\hrule
\end{center}\medskip
Der 15. Nisan des jüdischen Jahres $A$, an dem die Juden ihr Pessachfest feiern, fällt in das Jahr $A-3760=B$ der christlichen Zeitrechnung. Zur Bestimmung des entsprechenden Monatstages dient die folgende rein arithmetische Regel.

Man teilt $12A+17$ oder, was hier dasselbe ergibt, $12B+12$ durch 19 und nennt den Rest $a$. Dann teilt man $A$ oder $B$ durch 4 und setzt den Rest $=b$. Man berechnet den Wert
\begin{center}\small
\begin{tabular}{lll}
\multicolumn{1}{c}{von} & \multicolumn{1}{c}{oder von} & \shortstack{Wert der Dezimalbrüche\\in gewöhnlichen Brüchen}\\[5pt]
$32.0440932$ & $20.0955877$ & $32\frac{4343}{98496}\quad20\frac{9415}{98496}$\\[5pt]
$+1.5542418a$ & $+1.5542418a$ & $1\frac{272953}{492480}$\\[5pt]
$+0.25\quad b$ & $+0.25\quad b$ & $\frac14$\\[5pt]
$-0.003177794A$ & $-0.003177794B$ & $\frac{313}{98496}$
\end{tabular}
\end{center}
und setzt ihn $=M+m$, sodass $M$ den ganzzahligen Anteil und $m$ den (dezimalen) Bruchteil bezeichnet. Schließlich teilt man $M+3A+5b+5$ oder $M+3B+5b+1$ durch 7 und setzt den Rest $=c$. Nun sind die folgenden vier Fälle zu unterscheiden.

I. Ist $c=2$ oder beträgt der Wert 4 oder 6, so fällt Pessach auf den $M+1^{\mathrm{ten}}$ März \textit{alten Stils}. Dafür schreibt man den $M-30^{\mathrm{ten}}$ April, wenn wegen \textit{Adu} die Bedingung $M>30$ erfüllt ist.
\SourceLeaf{86}%

II. Ist $c=1$, zugleich $a>6$ und außerdem $m\geqq0.63287037$
$(\frac{311676}{492480}=\frac{1367}{2160})$, so fällt Pessach wegen \textit{Getred} auf den $M+2^{\mathrm{ten}}$ März \textit{a. St.}

III. Ist $c=0$, zugleich $a>11$ und außerdem $m\geqq0.89772376$\hfill\break
\mbox{$(\frac{442111}{492480}=\frac{23269}{25920})$}, so fällt Pessach wegen \textit{Batu Thakpad} auf den $M+1^{\mathrm{ten}}$ März \textit{a. St.}

IV. In allen übrigen Fällen fällt Pessach auf den $M^{\mathrm{ten}}$ März alten Stils.

\begin{center}\rule{.25\linewidth}{.3pt}\end{center}

\textit{Erste Anmerkung.} Diese Regeln dienen zugleich zur Bestimmung des 1. \textit{Tisri}, also des Neujahrstags, der immer 163 Tage nach Pessach des vorhergehenden Jahres liegt.

\textit{Zweite Anmerkung.} Das Jahr $A$ ist ein gewöhnliches Jahr (mit 12 Monaten), wenn $a<12$, und ein Schaltjahr (mit 13 Monaten), wenn $a>11$.

\begin{center}\small
\begin{tabular}{@{}l@{\hspace{8pt}}l@{}p{14pt}@{}l@{}}
\textit{Beispiel zu diesen Regeln:} & $A=5562$ & & $B=1802$\\
& $12A+17=66761$ & & $12B+12=21636$\\
\multicolumn{4}{c}{Die Division durch 19 ergibt $a=14$}\\
\multicolumn{4}{c}{Die Division von 5562 oder 1802 durch 4 ergibt $b=2$.}\\
Damit liefert die obige Formel & $32.0440932$ & & $20.0955877$\\
& $+21.7593852$ & & $21.7593852$\\
& $+\phantom{0}0.5$ & & $0.5$\\
& $-17.6748903$ & & $-\phantom{0}5.7263848$\\\cline{2-2}\cline{4-4}
& $36.6285881$ & & $36.6285881$
\end{tabular}
\end{center}
also $M=36,\quad m=0.6285881$,
\[
\begin{aligned}
M+3A+5b+5&=36+16686+10+5=16737\\
M+3B+5b+1&=36+\phantom{0}5406+10+1=\phantom{0}5453
\end{aligned}
\]
und die Division durch 7 ergibt $c=0$.

Da $m$ hier kleiner als $0.89772376$ ist, greift Regel III hier nicht. Nach Regel IV fällt Pessach daher auf den 36. März alten Stils oder den 48. März neuen Stils, das heißt auf den 17. April.

In den \textit{meisten} Fällen genügt es, mit der obigen Formel nur etwa 2 Dezimalstellen zu berechnen.

\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
%
%
\clearpage\SourceLeaf{87}%
\pdfbookmark[1]{Noch etwas über die Bestimmung des Osterfestes}{de-osterfest1807}
\begin{center}
{\large NOCH ETWAS ÜBER DIE BESTIMMUNG DES OSTERFESTES.\par}
\medskip\hrule\medskip
{\small Braunschweigisches Magazin. 1807. September 12.\par}
\medskip\hrule
\end{center}\medskip
Die zyklische Berechnung des Osterfestes, von der in diesen Blättern schon mehrmals die Rede war, ist zwar an sich leicht, beruht aber auf Grundlagen, die nicht jedem bekannt sind. Sie setzt außerdem Hilfstafeln voraus, die nicht jeder zur Hand hat und die, wie das Beispiel des Herrn Superintendenten \textsc{Helmuth} gezeigt hat, selbst in gedruckten Schriften fehlerhaft sein können. Trotzdem möchte man nicht selten das Osterdatum für ein künftiges Jahr oder für ein vergangenes Jahr wissen, für das man keinen Kalender zur Hand hat. Manchem mag daher ein besonderes Verfahren zur Bestimmung des Osterfestes willkommen sein, bei dem man die Grundlagen und Fachwörter der zyklischen Berechnungsart überhaupt nicht kennen muss, keine Hilfstafeln braucht und nur ein paar ganz einfache Rechenoperationen auszuführen hat. Ich habe diese Methode bereits vor sieben Jahren in der von Herrn \textsc{von Zach} herausgegebenen \textit{Monatlichen Correspondenz} (Augustheft 1800) mitgeteilt. Da sie aber wohl nur wenigen Lesern dieses Magazins bekannt geworden ist, mag es dem einen oder anderen helfen, hier das Wesentliche dieses Verfahrens noch einmal erklärt zu finden. Ich beschränke mich hier jedoch darauf, die Regeln zur Bestimmung des Osterfestes im gregorianischen Kalender für das gegenwärtige Jahrhundert, die unmittelbar %
\SourceLeaf{88}%
folgenden und die vergangenen so darzustellen, dass selbst Ungeübte sie verstehen können. Dazu werde ich noch die Regeln für dieselbe Rechnung im julianischen Kalender angeben. Die Erweiterung der Regeln auf die späteren Jahrhunderte und ihren Zusammenhang mit der ursprünglichen Einrichtung unseres Kalenders muss man an der angegebenen Stelle nachlesen. [S.~75 d.~B.]

Zur Bestimmung des Osterfestes für jedes beliebige Jahr des gegenwärtigen Jahrhunderts von 1800 bis einschließlich 1899 sind die folgenden Regeln zu beachten.

$1^{0}$. Man teilt die Jahreszahl durch 19. Der Quotient bleibt ganz unberücksichtigt. Man merkt sich nur den Rest. Um ihn von den Resten zu unterscheiden, die bei den folgenden Operationen entstehen, wollen wir ihn den \textit{ersten} Rest nennen. Geht die Division auf, nimmt man 0 als Rest. Das gilt auch bei den übrigen Divisionen.

$2^{0}$. Man multipliziert diesen ersten Rest mit 19, addiert 23 zum Produkt und teilt die Summe durch 30. Auch hier merkt man sich nur den Rest, den wir den \textit{zweiten} Rest nennen.

$3^{0}$. Man teilt die Jahreszahl durch 4. Der Rest heißt der \textit{dritte} Rest.

$4^{0}$. Man bildet die Summe aus der vierfachen Jahreszahl, dem sechsfachen zweiten Rest, dem doppelten dritten und der Zahl 4. Bei der Division dieser Summe durch 7 erhalten wir den \textit{vierten} Rest.

$5^{0}$. Die Summe des zweiten und vierten Restes gibt nun an, wie viele Tage nach dem 22. März Ostern eintritt. Ist diese Summe höchstens 9, so fällt Ostern noch in den März. Das Datum erhält man, indem man zu dieser Summe 22 addiert. Ist die Summe größer als 9, so fällt Ostern in den April. Das Datum erhält man, indem man von der Summe 9 abzieht.

Ich will diese Regeln an ein paar Beispielen erläutern. Zuerst sei Ostern für das Jahr 1801 zu berechnen. Hier ergibt

\textit{nach der ersten Regel} die Division durch 19 den Quotienten 94, um den wir uns nicht kümmern, und den Rest 15, der also der erste Rest ist.

\textit{Nach der zweiten Regel} ist das Neunzehnfache des ersten Restes 285. Addiert man 23, ergibt sich 308. Bei der Division durch 30 bleibt 8 als zweiter Rest.

\textit{Nach der dritten Regel} ist der dritte Rest 1.
\SourceLeaf{89}%

\begin{center}\small
\begin{tabular}{llr}
\textit{Nach der vierten Regel} & addieren wir die vierfache Jahreszahl &7204\\
& den sechsfachen zweiten Rest &48\\
& den doppelten dritten Rest\quad . &2\\
& und die Zahl\quad .\ .\ .\ .\ .\ . &4\\\cline{3-3}
&\hfill ergibt die Summe &7258
\end{tabular}
\end{center}
Teilt man die Summe durch 7, bleibt 6 als vierter Rest.

\textit{Nach der fünften Regel} erhalten wir schließlich 14 als Summe des zweiten und vierten Restes. Da sie um 5 größer ist als 9, fällt Ostern auf den 5. April. — Der Gründonnerstag dieses Jahres, an den die Ereignisse des Tages jetzt wieder erinnern, fiel also auf den 2. April.

Für das Jahr 1808, das Herrn Superintendenten \textsc{Helmuth} den Anlass zu seinem Aufsatz gab, ergibt sich auf dieselbe Weise Folgendes.

Nach der ersten Regel ist der Rest 3.

Nach der zweiten Regel ist das Neunzehnfache des ersten Restes 57. Addiert man 23, erhält man 80, also ist der zweite Rest 20.

Nach der dritten Regel ist der dritte Rest 0.

Nach der vierten Regel haben wir 7232, 120, 0 und 4 zu addieren. Das ergibt die Summe 7356, also den vierten Rest 6.

Nach der fünften Regel erhalten wir die Summe 26. Zieht man davon 9 ab, ergibt sich der 17. April als Osterdatum.

Nach diesen Erläuterungen kann jeder, der die vier Grundrechenarten kennt, die Rechnung für andere Jahre ohne Weiteres ausführen.

In der oben angegebenen Form gelten diese Regeln für die hundert Jahre von 1800 bis 1899. Für andere Jahrhunderte ändern sie sich etwas. Im vergangenen Jahrhundert von 1700 bis 1799 besteht der einzige Unterschied darin, dass man in der Summe nach der vierten Regel die Zahl 4 durch 3 ersetzt. Im siebzehnten Jahrhundert dagegen, oder genauer von 1583 (als Ostern erstmals nach der neuen Einrichtung bestimmt wurde) bis 1699, ist in der eben genannten vierten Regel die Zahl 4 durch 2 zu ersetzen. Außerdem wird in der zweiten Regel die Zahl, die zum 19-fachen ersten Rest addiert wird, von 23 auf 22 geändert. Alles Übrige bleibt gleich. Nur diese beiden Punkte betreffen auch die Änderungen für die unmittelbar folgenden Jahrhunderte. Anstelle der Zahl 23, die in der %
\SourceLeaf{90}%
ersten Regel für das achtzehnte und neunzehnte Jahrhundert gilt, setzt man im zwanzigsten, einundzwanzigsten und zweiundzwanzigsten die Zahl 24, im dreiundzwanzigsten 25, im vierundzwanzigsten 26 und im fünfundzwanzigsten wieder 25. Anstelle der Zahl 4, die in der vierten Regel im neunzehnten Jahrhundert gebraucht wird, oder der 3, die im achtzehnten gebraucht wird, nimmt man
\begin{center}\small
\begin{tabular}{lr}
im zwanzigsten und einundzwanzigsten\quad .\ .\ .\ . &5\\
im zweiundzwanzigsten\quad .\ .\ .\ .\ .\ .\ .\ .\ . &6\\
im dreiundzwanzigsten\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ . &0\\
im vierundzwanzigsten und fünfundzwanzigsten &1
\end{tabular}
\end{center}
Die allgemeinen Regeln für diese Änderungen findet man an der angegebenen Stelle der Mon. Corresp. [S.~78 d.~B.]

Ich habe nur noch zu bemerken, dass die Epaktentafel im gregorianischen Kalender so eingerichtet ist, dass es in einzelnen Jahren zwei Arten von Ausnahmen von den obigen Regeln geben kann. Die erste besteht darin, dass jedes Mal, wenn der zweite Rest 29 und der vierte Rest 6 ist und Ostern nach der fünften Regel also auf den 26. April fallen müsste, das Fest eine Woche früher gefeiert wird, also am 19. April. Dieser Fall ist bisher nur einmal eingetreten, nämlich im Jahr 1609, und wird erst im Jahr 1981 wieder eintreten. Die zweite Ausnahme kann eintreten, wenn der zweite Rest 28 und der vierte 6 ist. Nach der fünften Regel müsste Ostern dann am $25^{\mathrm{sten}}$ April sein, wird aber tatsächlich auf den 18. April verlegt, und zwar nur, wenn der erste Rest nicht unter 11 lag. In diesem Fall tritt die Ausnahme nicht ein, und Ostern bleibt am 25. April. Diese zweite Ausnahme ist bisher noch nie eingetreten und wird zum ersten Mal erst im Jahr 1954 vorkommen.

Alles Vorangehende betrifft die Berechnung des Osterfestes im gregorianischen Kalender. Für den julianischen Kalender brauchen die obigen fünf Regeln nur in zwei Punkten geändert zu werden. In der zweiten Regel ersetzt man die Zahl 23 durch 15 und in der vierten Regel 4 durch 6. Mit diesen Änderungen gelten die Regeln allgemein für alle Jahrhunderte. Auch diese Rechnung will ich an einem Beispiel erläutern. Für das Jahr 1808 erhielten wir nach der ersten Regel, die unverändert bleibt, den ersten Rest 3. Multipliziert man ihn mit 19 und addiert 15, ergibt sich 72. Bei der Division durch 30 bleibt %
\SourceLeaf{91}%
12 als zweiter Rest. Der dritte Rest ist wie oben 0. Nach der vierten Regel haben wir nun 7232, 72, 0 und 6 zu addieren. Das ergibt 7310, also den vierten Rest 2. Seine Summe mit dem zweiten Rest ist 14. Zieht man nach der fünften Regel 9 davon ab, bleibt 5. Ostern fällt also auf den 5. April nach dem julianischen Stil, der dem 17. April nach dem gregorianischen entspricht. In diesem Jahr fällt Ostern also zufällig in beiden Kalendern auf denselben Tag, obwohl das julianische Datum um 12 Tage niedriger ist.

Übrigens lässt sich zeigen, dass im 143. Jahrhundert, das heißt von 14200 bis 14299, Ostern in beiden Kalendern immer auf dasselbe Datum fallen würde, wenn beide Kalender so lange unverändert in Gebrauch blieben, was freilich kaum zu erwarten ist. Dasselbe Datum läge dann aber in den beiden Kalendern immer 15 volle Wochen auseinander, und das julianische Osterfest würde also 15 Wochen später eintreten als das gregorianische. Mit dem Jahr 14300 endet diese Übereinstimmung wieder. Sie beginnt 43200 von Neuem. Dann würde der Unterschied aber 46 Wochen betragen.

Schließlich bemerke ich, dass im Maiheft der Mon. Corresp. von 1802 [S.~80 d.~B.] auch eine rein arithmetische Regel zur Berechnung des Pessachfestes angegeben ist, für deren Anwendung keine weitere Kenntnis der Einrichtung des jüdischen Kalenders nötig ist.

\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
%
%
\expandafter\def\csname HistoricalNoteText3\endcsname{Der analytischen Vollständigkeit halber merke ich an, dass sich der Himmelskörper in diesem Fall am
$\left\{\begin{array}{c}\AscendingNode\\\DescendingNode\end{array}\right\}$ befindet, je nachdem, ob $\sin(\odot-\alpha)$ und $\sin(\alpha-\AscendingNode)$
$\left\{\begin{array}{l}\text{gleiche}\\\text{entgegengesetzte}\end{array}\right\}$ Vorzeichen haben.}
\clearpage\SourceLeaf{92}%
\pdfbookmark[1]{Vorschriften zur Bestimmung heliozentrischer Positionen}{de-vorschriften1802}
\begin{center}
{\small VORSCHRIFTEN, WIE MAN AUS DER GEOZENTRISCHEN LÄNGE UND BREITE EINES HIMMELSKÖRPERS,
DER POSITION SEINES KNOTENS, DER NEIGUNG SEINER BAHN, DER LÄNGE DER SONNE UND IHREM
ABSTAND VON DER ERDE DIE HELIOZENTRISCHE LÄNGE DES HIMMELSKÖRPERS IN SEINER BAHN,
SEINEN WAHREN ABSTAND VON DER SONNE UND SEINEN WAHREN ABSTAND VON DER ERDE
ABLEITET.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. Juni 1802.\par}
\medskip\hrule
\end{center}\medskip
\begin{center}\textit{Bedeutung der Zeichen:}\end{center}
\noindent\begin{minipage}[t]{.48\textwidth}\small
\begin{center}\textit{Gegeben;}\end{center}
\begin{tabular}{@{}lp{.78\linewidth}@{}}
$\AscendingNode$ & \raggedright Länge des aufsteigenden Knotens.\tabularnewline
$\odot$ & \raggedright Länge der Sonne.\tabularnewline
$\alpha$ & \raggedright Geozentrische Länge des Himmelskörpers.\tabularnewline
$\varbeta$ & \raggedright Geozentrische Breite.\tabularnewline
$i$ & \raggedright Neigung der Bahn.\tabularnewline
$R$ & \raggedright Abstand der Sonne von der Erde.
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}\small
\begin{center}\textit{Gesucht:}\end{center}
\begin{tabular}{@{}lp{.78\linewidth}@{}}
$\upsilon$ & \raggedright Heliozentr. Länge des Himmelskörpers in seiner Bahn.\tabularnewline
$r$ & \raggedright Wahrer Abstand von der Sonne.\tabularnewline
$\Delta$ & \raggedright Wahrer Abstand von der Erde.
\end{tabular}
\[
\left.\begin{array}{l}A\\B\\C\ \text{etc.}\end{array}\right\}\text{ Hilfswinkel.}
\]
\end{minipage}

\begin{center}I.\end{center}
\[
\begin{aligned}
1^{0}\quad\frac{\cos(\odot-\AscendingNode)\operatorname{tang}\varbeta}{\sin(\odot-\alpha)}&=\operatorname{tang}A\\[5pt]
\frac{\sin A\operatorname{tang}(\odot-\AscendingNode)}{\sin(A+i)}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
2^{0}\quad\frac{\sin(\odot-\alpha)\operatorname{tang}i}{\cos(\odot-\AscendingNode)}&=\operatorname{tang}B\\[5pt]
\frac{\cos B\sin\varbeta\operatorname{tang}(\odot-\AscendingNode)}{\sin(B+\varbeta)\cos i}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
3^{0}\quad\frac{\sin(\odot-\AscendingNode)\operatorname{tang}\varbeta}{\sin(\odot-\alpha)\operatorname{tang}i}&=\operatorname{tang}C\\[5pt]
\frac{\sin C\sin(\odot-\AscendingNode)}{\sin(C+\odot-\AscendingNode)\cos i}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
4^{0}\quad\frac{\cos(\odot-\AscendingNode)\operatorname{tang}\varbeta}{\cos(\odot-\alpha)\operatorname{tang}i}&=\operatorname{tang}D\\[5pt]
\frac{\sin D\operatorname{tang}(\odot-\AscendingNode)\cos(\odot-\alpha)}{\sin(D+\odot-\alpha)\cos i}&=\operatorname{tang}(\upsilon-\AscendingNode)
\end{aligned}
\]
\textit{Anmerkung:} Da Winkel, die sich um $180^{0}$ unterscheiden, denselben Tangens
haben, ist noch eine Vorschrift dafür nötig, wie die Winkel $A$, $B$, $C$ usw.
und $\upsilon-\AscendingNode$ anhand ihrer Tangenswerte anzusetzen sind. Der Winkel
$\upsilon-\AscendingNode$ ist stets zwischen 0 und $180^{0}$ anzusetzen, wenn $\varbeta$
\SourceLeaf{93}%
positiv (nördlich) ist. Ist die Breite dagegen südlich, so muss $\upsilon-\AscendingNode$
zwischen $180^{0}$ und $360^{0}$ oder, was dasselbe ist, zwischen $-180^{0}$ und 0 liegen.
Ist $\varbeta=0$, so befindet sich der Himmelskörper an einem Knoten, und es
besteht nie Zweifel, ob es $\AscendingNode$ oder $\DescendingNode$ ist\HistoricalNote{3}.
Die Hilfswinkel $A$, $B$, $C$, $D$ und ebenso die folgenden $E$, $F$ usw. kann man
in dieser Hinsicht ganz nach Belieben ansetzen. Dabei sind die Vorzeichen $\pm$
selbstverständlich angemessen zu berücksichtigen. Im folgenden Beispiel habe ich
sie stets zwischen $-90^{0}$ und $+90^{0}$ gewählt. — Logarithmen, deren zugehörige
Größen negativ sind, habe ich durch ein dazugeschriebenes n gekennzeichnet.

\begin{center}II.\end{center}
\[
\begin{aligned}
5^{0}\quad\frac{\operatorname{tang}\varbeta}{\sin(\alpha-\AscendingNode)}&=\operatorname{tang}E\\[5pt]
\frac{\sin E\sin(\odot-\AscendingNode)}{\sin(i-E)\sin(\upsilon-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
6^{0}\quad\operatorname{tang}i\sin(\alpha-\AscendingNode)&=\operatorname{tang}F\\[5pt]
\frac{\cos F\sin(\odot-\AscendingNode)\sin\varbeta}{\sin(F-\varbeta)\sin(\upsilon-\AscendingNode)\cos i}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
7^{0}\quad\cos i\operatorname{tang}(\upsilon-\AscendingNode)&=\operatorname{tang}G\\[5pt]
\frac{\cos G\sin(\odot-\alpha)}{\sin(\alpha-\AscendingNode-G)\cos(\upsilon-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
8^{0}\quad\frac{\operatorname{tang}(\alpha-\AscendingNode)}{\cos i}&=\operatorname{tang}H\\[5pt]
\frac{\sin H\sin(\odot-\alpha)}{\sin(H-(\upsilon-\AscendingNode))\sin(\alpha-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
9^{0}\quad\frac{\operatorname{tang}\varbeta}{\sin i\cos(\alpha-\AscendingNode)}&=\operatorname{tang}I\\[5pt]
\frac{\sin I\cos(\odot-\AscendingNode)}{\sin(\upsilon-\AscendingNode-I)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
10^{0}\quad\sin i\cos(\alpha-\AscendingNode)\operatorname{tang}(\upsilon-\AscendingNode)&=\operatorname{tang}K\\[5pt]
\frac{\cos K\sin\varbeta\cos(\odot-\AscendingNode)}{\sin(K-\varbeta)\cos(\upsilon-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
11^{0}\quad\frac{\sin C\sin(\odot-\alpha)}{\cos(C+\odot-\alpha)\operatorname{tang}(\odot-\AscendingNode)\cos i}&=\operatorname{tang}L\\[5pt]
\frac{\sin L}{\sin(\upsilon-\AscendingNode-L)\cos(\odot-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\[
\begin{aligned}
12^{0}\quad\frac{\sin D\cos(\odot-\AscendingNode)}{\cos(D+\odot-\AscendingNode)\cos i}&=\operatorname{tang}M\\[5pt]
\frac{\sin M}{\sin(\upsilon-\AscendingNode-M)\cos(\odot-\AscendingNode)}&=\frac{r}{R}
\end{aligned}
\]
\begin{center}III.\end{center}
\[
13^{0}\quad\frac{r\sin(\upsilon-\AscendingNode)\sin i}{\sin\varbeta}=\Delta
\]
\[
\begin{aligned}
14^{0}\quad\frac{R\sin E\sin(\odot-\AscendingNode)\sin i}{\sin(i-E)\sin\varbeta}&\\[5pt]
&=\frac{R\cos E\sin(\odot-\AscendingNode)\sin i}{\sin(i-E)\sin(\alpha-\AscendingNode)\cos\varbeta}\\[5pt]
&=\Delta
\end{aligned}
\]
\[
\begin{aligned}
15^{0}\quad\frac{R\cos F\sin(\odot-\AscendingNode)\operatorname{tang}i}{\sin(F-\varbeta)}&\\[5pt]
&=\frac{R\sin F\sin(\odot-\AscendingNode)\sin(\alpha-\AscendingNode)}{\sin(F-\varbeta)}\\[5pt]
&=\Delta
\end{aligned}
\]
Und so lassen sich noch weitere Ausdrücke für $\Delta$ ableiten, indem man
$13^{0}$ mit allen Formeln in II verbindet.

\par\Needspace{14\baselineskip}
\SourceLeaf{94}%
\begin{center}\textit{Beispiel.}\end{center}
\[
\par}
\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
\begin{center}$10^{0}$.\end{center}
\begin{center}In der Nähe des Knotens weniger genau.\end{center}
{\smallskip\fontsize{8.7}{10.5}\selectfont
\noindent%
\par}

Der übrige Teil der Rechnung verläuft genauso wie dort.

\end{minipage}\par
\par\medskip\noindent\begin{minipage}[t]{\textwidth}
\begin{center}$13^{0}$.\end{center}
\begin{center}\small
%
\end{center}
\par\medskip\noindent\rule{.3\textwidth}{.3pt}

\end{minipage}\par
%
%
\expandafter\def\csname HistoricalNoteText4\endcsname{In einem Brief an \textsc{Leibnitz}. Horrebowii Opera T. II p. 142.}
\expandafter\def\csname HistoricalNoteText5\endcsname{Dieser ist also gleich dem Sinus der mittleren Horizontalparallaxe der Sonne, wenn die mittlere
Entfernung der Erde von der Sonne als Einheit gewählt wird.}
\clearpage\SourceLeaf{99}%
\pdfbookmark[1]{Einige Bemerkungen zur Vereinfachung der Berechnung geozentrischer Planetenpositionen}{de-bemerkungen1804}
\begin{center}
{\small EINIGE BEMERKUNGEN ZUR VEREINFACHUNG DER BERECHNUNG
DER GEOZENTRISCHEN POSITIONEN DER PLANETEN.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. Mai 1804.\par}
\medskip\hrule
\end{center}\medskip
Seit der Erfindung der Pendeluhren beziehen sich alle unsere Beobachtungen
der Fixsterne, Planeten und Kometen unmittelbar auf ihre Lage zum Äquator
statt zur Ekliptik. Auch unseren neuesten und besten Sternverzeichnissen und
Sternkarten liegen Rektaszension und Deklination statt Länge und Breite zugrunde.
Daher gibt es sehr häufig Anlass, aus den heliozentrischen Positionen der Planeten
und Kometen in ihren Bahnen ihre geozentrischen Positionen in Bezug auf den
Äquator zu berechnen. Noch häufiger ergäbe sich dieser Anlass, wenn man sich
entschlösse, in den astronomischen Ephemeriden durchgängig statt der wenig
nützlichen Längen und Breiten der Planeten die in jeder praktischen Hinsicht
viel brauchbareren Rektaszensionen und Deklinationen anzusetzen. Das hat der
vortreffliche \textsc{Römer} schon vor hundert Jahren empfohlen\HistoricalNote{4},
und es wird besonders für die beiden zuletzt entdeckten Planeten ganz
unentbehrlich, die so schwer zu beobachten und nur mithilfe sehr detaillierter
Sternkarten unter den kleinen Fixsternen in ihrer Umgebung auszumachen sind.
Ebenso oft würde die allgemeinere Befolgung eines anderen Vorschlags Anlass zu
jener Rechnung geben. Beim Vergleich der beobachteten Position
\SourceLeaf{100}%
eines Planeten oder Kometen mit seiner berechneten Position soll man die
beobachtete Rektaszension und Deklination unmittelbar zugrunde legen, statt
daraus, wie es gewöhnlich geschieht, erst eine sogenannte beobachtete Länge
und Breite abzuleiten. Die Vorteile dieses Verfahrens hat ein sachkundiger
Beurteiler bereits in Band V der Mon. Corr., S. 594, erwähnt.

Unter diesem Gesichtspunkt sind die geozentrische Länge und Breite des
Planeten lediglich Zwischengrößen zur Bestimmung seiner Lage zum Äquator.
Für die obigen Vorschläge spricht daher vielleicht zusätzlich, dass man sich
diese Zwischenrechnung und sogar die Reduktion der heliozentrischen Position
in der Bahn auf die heliozentrische Position in Bezug auf die Ekliptik ganz
ersparen kann. Aus der Position in der Bahn lassen sich die geozentrische
Rektaszension und Deklination unmittelbar mit sehr einfachen und flexiblen
Formeln ableiten, die in diesem Aufsatz entwickelt werden sollen. Zu diesen
Vorteilen kommt die große Leichtigkeit, mit der sich bei diesem Verfahren die
\textit{Parallaxe} auch dann berücksichtigen lässt, wenn sich der Planet außerhalb
des Meridians des Beobachtungsorts befindet. Das ist zwar seltener nötig, bei
anderen Methoden dann aber wesentlich umständlicher.

Man lege durch den Mittelpunkt der Sonne drei zueinander senkrechte Ebenen,
die erste parallel zum Erdäquator, die zweite durch die Äquinoktialpunkte
und die dritte somit durch die Sonnenwendepunkte. Die senkrechten Abstände
des Erdmittelpunkts von diesen Ebenen seien der Reihe nach $Z$, $Y$, $X$,
die Abstände eines Planeten von denselben Ebenen $z$, $y$, $x$. Diese Abstände
seien auf der Seite der ersten Ebene positiv, auf der der Nordpol liegt, bei
der zweiten auf der Seite der Sommersonnenwende und bei der dritten auf der
Seite der Frühlingstagundnachtgleiche. Demnach sind $z-Z$, $y-Y$, $x-X$ die auf
dieselbe Weise bestimmten senkrechten Abstände des Planeten von drei zu den
obigen Ebenen parallelen Ebenen durch den Erdmittelpunkt. Bezeichnet man also
die geozentrische Rektaszension des Planeten mit $\alpha$, seine Deklination mit
$\delta$ und seinen Abstand von der Erde mit $\Delta$, so ergibt sich
\[
\begin{aligned}
x-X&=\Delta\cos\delta\cos\alpha\\
y-Y&=\Delta\cos\delta\sin\alpha\\
z-Z&=\Delta\sin\delta
\end{aligned}
\]
\SourceLeaf{101}%
Man findet also $\alpha$ mit der Formel $\operatorname{tang}\alpha=\frac{y-Y}{x-X}$.
Das positive oder negative Vorzeichen des Zählers muss darüber entscheiden,
ob $\alpha$ in den ersten beiden oder den letzten beiden Quadranten anzusetzen ist.
Dann erhält man
\[
\Delta\cos\delta=\frac{x-X}{\cos\alpha}=\frac{y-Y}{\sin\alpha},\quad
\text{und}\quad\operatorname{tang}\delta=\frac{z-Z}{\Delta\cos\delta}
\]

So erhält man die Rektaszension und Deklination des Planeten vom Erdmittelpunkt
aus gesehen. Sucht man sie so, wie sie von einem Punkt auf der Erdoberfläche aus
erscheinen, muss man in den obigen Formeln nur statt der Koordinaten $X$, $Y$, $Z$
des Erdmittelpunkts die Abstände des Beobachtungsorts von den drei Grundebenen
verwenden. Der Erdradius sei $=\rho$\HistoricalNote{5}, die Polhöhe des Beobachtungsorts
$=\varphi$ und die dortige Sternzeit im Augenblick der Beobachtung, im Bogenmaß
angegeben, oder die Rektaszension des kulminierenden Äquatorpunkts $=\vartheta$.
Dann ergeben sich, wie man leicht sieht, die Abstände
\[
\begin{gathered}
X+\rho\cos\varphi\cos\vartheta\\
Y+\rho\cos\varphi\sin\vartheta\\
Z+\rho\sin\varphi
\end{gathered}
\]
Dabei wird die Erde als Kugel angenommen. Sollte es nötig sein, auch ihre
sphäroidische Form zu berücksichtigen, wie es bei Kometen der Fall sein könnte,
die der Erde sehr nahe kommen, müsste man für $\rho$ nur den Abstand des
Beobachtungsorts vom Erdmittelpunkt und für $\varphi$ seine sogenannte
verbesserte Polhöhe einsetzen. Beide werden nach bekannten Regeln bestimmt.

Nun sieht man, dass nur noch eine bequeme Methode zur Bestimmung der Koordinaten
$X$, $Y$, $Z$, $x$, $y$, $z$ zu finden ist. Dazu beschreibe man eine Kugelfläche
mit unbestimmtem Radius um die Sonne. Auf ihr bezeichne $P$ den Nordpol der
Ekliptik, $p$ den Nordpol der Ebene der Planetenbahn, $K$ die Position der Erde,
$k$ die heliozentrische Position des Planeten und schließlich $\mathfrak{x}$,
$\mathfrak{y}$, $\mathfrak{z}$ die Pole der drei Grundebenen auf den Seiten, auf
denen die Abstände $x$, $y$, $z$ positiv angesetzt werden.
\SourceLeaf{102}%
Damit bezeichnet $\mathfrak{z}$ den Nordpol des Äquators, $\mathfrak{x}$ den
Frühlingspunkt und $\mathfrak{y}$ den Punkt des Äquators mit der Rektaszension
$90^{0}$. Wer eine Figur benötigt, kann sie danach leicht selbst zeichnen. Setzen
wir nun den Abstand der Erde von der Sonne $=R$, so ergibt sich offensichtlich
\[
\begin{aligned}
X&=R\cos\mathfrak{x}K\\
Y&=R\cos\mathfrak{y}K\\
Z&=R\cos\mathfrak{z}K
\end{aligned}
\]
Da im sphärischen Dreieck $\mathfrak{x}PK$ die Seite $PK=90^{0}$ ist und somit
$\cos\mathfrak{x}K=\sin\mathfrak{x}P\cos\mathfrak{x}PK$ gilt, folgt
\[
\begin{aligned}
X&=R\sin\mathfrak{x}P\cos\mathfrak{x}PK,\quad\text{und ebenso}\\
Y&=R\sin\mathfrak{y}P\cos\mathfrak{y}PK\quad\text{und}\\
Z&=R\sin\mathfrak{z}P\cos\mathfrak{z}PK
\end{aligned}
\]

Ganz entsprechend erhält man für die Koordinaten des Planeten, wenn wir
seinen Abstand von der Sonne mit $r$ bezeichnen,
\[
\begin{aligned}
x&=r\sin\mathfrak{x}p\cos\mathfrak{x}pk\\
y&=r\sin\mathfrak{y}p\cos\mathfrak{y}pk\\
z&=r\sin\mathfrak{z}p\cos\mathfrak{z}pk
\end{aligned}
\]

Wir legen hier ein für alle Mal fest, dass der sphärische Winkel
$\mathfrak{x}PK$ in dem Sinn zu verstehen ist, in dem der Schenkel $PK$ dem
Schenkel $P\mathfrak{x}$ \textit{in der Reihenfolge der Zeichen folgt}.
Er ist also von $KP\mathfrak{x}$ zu unterscheiden, und beide Winkel ergänzen
sich zu $360^{0}$. Ebenso ist jeder andere sphärische Winkel zu verstehen.
Mit dieser genaueren Festlegung können wir die Grundformeln der sphärischen
Trigonometrie ohne Weiteres auf Dreiecke mit Winkeln über $180^{0}$ ausdehnen.
Dadurch vermeiden wir die sonst nötige Unterscheidung mehrerer Einzelfälle.
Winkel, deren Differenz $360^{0}$ oder ein Vielfaches davon beträgt, gelten
durchweg als gleichbedeutend.

Wir betrachten nun zunächst die Koordinaten $X$, $Y$, $Z$ und setzen die
Schiefe der Ekliptik $=\varepsilon$ und die heliozentrische Länge der Erde
$=\lambda$ ($=$ geozentrische Länge der Sonne $+180^{0}$). In den obigen Formeln
gilt also $\mathfrak{x}P=90^{0}$, $\mathfrak{y}P=90^{0}+\varepsilon$,
$\mathfrak{z}P=\varepsilon$, $\mathfrak{x}PK=\lambda$,
$\mathfrak{y}PK=\mathfrak{z}PK=\lambda-90^{0}$, und folglich
\SourceLeaf{103}%
\[
\begin{aligned}
X&=R\cos\lambda\\
Y&=R\sin\lambda\cos\varepsilon\\
Z&=R\sin\lambda\sin\varepsilon
\end{aligned}
\]

Für den Planeten setzen wir der Kürze halber $\mathfrak{x}p=a$,
$\mathfrak{y}p=b$, $\mathfrak{z}p=c$, seinen Abstand längs der Bahn vom
aufsteigenden Knoten auf der Ekliptik $=t$ und die Winkel $\mathfrak{x}pP$,
$\mathfrak{y}pP$, $\mathfrak{z}pP$ der Reihe nach $=A$, $B$, $C$. Man sieht
leicht, dass $Ppk=t-90^{0}$ (oder nach der obigen Bemerkung $=t+270^{0}$) gilt,
also $\mathfrak{x}pk=A+t-90^{0}$, $\mathfrak{y}pk=B+t-90^{0}$,
$\mathfrak{z}pk=C+t-90^{0}$. Damit erhält man
\[
\begin{aligned}
x&=r\sin a\sin(A+t)\\
y&=r\sin b\sin(B+t)\\
z&=r\sin c\sin(C+t)
\end{aligned}
\]

Nun bleibt noch, die Größen $a$, $A$ usw., die allein von der Lage der
Planetenbahn und nicht von der jeweiligen Position des Planeten in ihr
abhängen, aus der Neigung der Bahnebene und der Länge des aufsteigenden Knotens
abzuleiten. Wir bezeichnen die Neigung mit $i$ und die Länge des Knotens mit
$\AscendingNode$. Aus dem Dreieck $\mathfrak{x}pP$ ergeben sich die folgenden
drei Gleichungen
\[
\begin{aligned}
\operatorname{cotang}\mathfrak{x}pP&=\frac{\sin pP\operatorname{cotang}\mathfrak{x}P-\cos pP\cos pP\mathfrak{x}}{\sin pP\mathfrak{x}}\\
\cos\mathfrak{x}p&=\cos pP\cos\mathfrak{x}P+\sin pP\sin\mathfrak{x}P\cos pP\mathfrak{x}\\
\sin\mathfrak{x}p&=\frac{\sin\mathfrak{x}P\sin pP\mathfrak{x}}{\sin\mathfrak{x}pP}
\end{aligned}
\]

Ebenso liefern die Dreiecke $\mathfrak{y}pP$, $\mathfrak{z}pP$ jeweils drei
ähnliche Gleichungen. Sie brauchen hier nicht ausgeschrieben zu werden, da
man in den drei obigen lediglich $\mathfrak{x}$ durch $\mathfrak{y}$ bzw.
$\mathfrak{z}$ ersetzen muss. Nun gilt
\[
pP=i,\quad pP\mathfrak{x}=90^{0}-\AscendingNode,\quad pP\mathfrak{y}=pP\mathfrak{z}=180^{0}-\AscendingNode
\]
Mit diesen und den übrigen Einsetzungen erhalten wir für unsere neun Gleichungen
\[
\begin{aligned}
\operatorname{cotang}A&=-\cos i\operatorname{tang}\AscendingNode\\
\cos a&=\sin i\sin\AscendingNode\\
\sin a&=\frac{\cos\AscendingNode}{\sin A}
\end{aligned}
\]
\SourceLeaf{104}%
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{-\sin i\operatorname{tang}\varepsilon+\cos i\cos\AscendingNode}{\sin\AscendingNode}\\
\cos b&=-\cos i\sin\varepsilon-\sin i\cos\varepsilon\cos\AscendingNode\\
\sin b&=\frac{\cos\varepsilon\sin\AscendingNode}{\sin B}\\
\operatorname{cotang}C&=\frac{\sin i\operatorname{cotang}\varepsilon+\cos i\cos\AscendingNode}{\sin\AscendingNode}\\
\cos c&=\cos i\cos\varepsilon-\sin i\sin\varepsilon\cos\AscendingNode\\
\sin c&=\frac{\sin\varepsilon\sin\AscendingNode}{\sin C}
\end{aligned}
\]

Ob $A$, $B$ und $C$ in den ersten beiden oder den letzten beiden
Quadranten anzusetzen sind, entscheidet man so, dass die Sinuswerte von
$a$, $b$ und $c$ positiv sind. Man setzt also $A$ in den ersten beiden
Quadranten an, wenn $\cos\AscendingNode$ positiv ist, und $B$ und $C$ in
denselben, wenn $\sin\AscendingNode$ positiv ist. In den entgegengesetzten
Fällen setzt man sie in den letzten beiden Quadranten an. $B$ und $C$
liegen also in den ersten oder letzten beiden Quadranten, je nachdem,
ob $\AscendingNode$ in den ersten oder den letzten beiden liegt.

Die vierte, fünfte, siebte und achte dieser Gleichungen lassen sich durch
die Einführung von Hilfswinkeln noch bequemer gestalten. Das ist auf zwei
Arten möglich.

\textit{Erstens}. Setzt man $\frac{\operatorname{tang}i}{\cos\AscendingNode}=\operatorname{tang}E$
und $\operatorname{tang}i\cos\AscendingNode=\operatorname{tang}F$, so ergibt sich
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{\sin i\cos(E+\varepsilon)}{\sin\AscendingNode\cos\varepsilon\sin E}=\frac{\cos i\cos(E+\varepsilon)}{\operatorname{tang}\AscendingNode\cos\varepsilon\cos E}\\
\cos b&=-\frac{\cos i\sin(F+\varepsilon)}{\cos F}=-\frac{\sin i\cos\AscendingNode\sin(F+\varepsilon)}{\sin F}\\
\operatorname{cotang}C&=\frac{\sin i\sin(E+\varepsilon)}{\sin\AscendingNode\sin\varepsilon\sin E}=\frac{\cos i\sin(E+\varepsilon)}{\operatorname{tang}\AscendingNode\sin\varepsilon\cos E}\\
\cos c&=\frac{\cos i\cos(F+\varepsilon)}{\cos F}=\frac{\sin i\cos\AscendingNode\cos(F+\varepsilon)}{\sin F}
\end{aligned}
\]

\textit{Zweitens}. Setzt man $\frac{\operatorname{tang}\varepsilon}{\cos\AscendingNode}=\operatorname{tang}G$
und $\operatorname{tang}\varepsilon\cos\AscendingNode=\operatorname{tang}H$, so ergibt sich
\[
\begin{aligned}
\operatorname{cotang}B&=\frac{\cos(G+i)}{\operatorname{tang}\AscendingNode\cos G}=\frac{\operatorname{tang}\varepsilon\cos(G+i)}{\sin\AscendingNode\sin G}\\
\cos b&=-\frac{\sin\varepsilon\sin(G+i)}{\sin G}=-\frac{\cos\AscendingNode\cos\varepsilon\sin(G+i)}{\cos G}\\
\operatorname{cotang}C&=\frac{\sin(H+i)}{\sin\AscendingNode\operatorname{tang}\varepsilon\cos H}=\frac{\sin(H+i)}{\operatorname{tang}\AscendingNode\sin H}\\
\cos c&=\frac{\cos\varepsilon\cos(H+i)}{\cos H}=\frac{\sin\varepsilon\cos\AscendingNode\cos(H+i)}{\sin H}
\end{aligned}
\]

\SourceLeaf{105}%
Es dürfte sich lohnen, noch einige Beziehungen zwischen den Größen
$A$, $a$ usw. herzuleiten. Aus dem sphärischen Dreieck $\mathfrak{x}p\mathfrak{y}$
ergibt sich $\cos\mathfrak{x}\mathfrak{y}=\cos\mathfrak{x}p\cos\mathfrak{y}p+\sin\mathfrak{x}p\sin\mathfrak{y}p\cos\mathfrak{x}p\mathfrak{y}$.
Nun ist $\mathfrak{x}\mathfrak{y}=90^{0}$ und
$\mathfrak{x}p\mathfrak{y}=\mathfrak{x}pP-\mathfrak{y}pP=A-B$. Also gilt
\[
\cos(A-B)=-\operatorname{cotang}a\operatorname{cotang}b
\]
Ebenso ergeben die Dreiecke $\mathfrak{y}p\mathfrak{z}$, $\mathfrak{z}p\mathfrak{x}$
\[
\begin{aligned}
\cos(B-C)&=-\operatorname{cotang}b\operatorname{cotang}c\\
\cos(C-A)&=-\operatorname{cotang}c\operatorname{cotang}a
\end{aligned}
\]

Ferner gilt im Dreieck $\mathfrak{x}p\mathfrak{y}$ die Gleichung
$\cos a=\cos p\mathfrak{y}\mathfrak{x}\sin b$ und im Dreieck
$\mathfrak{y}p\mathfrak{z}$ die Gleichung $\sin\mathfrak{z}\mathfrak{y}p=\sin\mathfrak{y}p\mathfrak{z}\sin c$.
Da nun $\mathfrak{z}\mathfrak{y}p+p\mathfrak{y}\mathfrak{x}=\mathfrak{z}\mathfrak{y}\mathfrak{x}=90^{0}$ ist,
gilt $\cos a=\sin b\sin c\sin\mathfrak{y}p\mathfrak{z}$ oder, da
$\mathfrak{y}p\mathfrak{z}=B-C$ ist,
\[
\sin(B-C)=\frac{\cos a}{\sin b\sin c}
\]
Ganz ähnlich erhält man
\[
\begin{aligned}
\sin(C-A)&=\frac{\cos b}{\sin c\sin a}\\
\sin(A-B)&=\frac{\cos c}{\sin a\sin b}
\end{aligned}
\]

Verbindet man diese Gleichungen mit den vorherigen, so ergibt sich noch
\[
\begin{aligned}
\operatorname{cotang}(A-B)&=-\frac{\cos a\cos b}{\cos c}=\operatorname{tang}(F+\varepsilon)\cos a\\
\operatorname{cotang}(B-C)&=-\frac{\cos b\cos c}{\cos a}\\
\operatorname{cotang}(C-A)&=-\frac{\cos c\cos a}{\cos b}=\operatorname{cotang}(F+\varepsilon)\cos a
\end{aligned}
\]
\[
\begin{aligned}
\cos a^2&=\operatorname{cotang}(A-B)\operatorname{cotang}(C-A)\\
\cos b^2&=\operatorname{cotang}(B-C)\operatorname{cotang}(A-B)\\
\cos c^2&=\operatorname{cotang}(C-A)\operatorname{cotang}(B-C)
\end{aligned}
\]
und auf ähnliche Weise lassen sich die Quadrate der Sinus- und Tangenswerte
der Seiten $a$, $b$, $c$ durch die Winkel $A-B$, $B-C$, $C-A$ ausdrücken.

\SourceLeaf{106}%
Um den Gebrauch dieser Formeln zu erläutern, wenden wir einige davon auf
Pallas an und legen dabei die neuesten [VII.] Elemente dieses Planeten für
1803 zugrunde. Wir setzen also
\[
\begin{aligned}
i&=34^{0}\;38^{\prime}\;1^{\prime\prime}1\\
\AscendingNode&=172\;28\;13.7\\
\varepsilon&=23\;27\;55.8\quad\text{(mittlere Schiefe nach \textsc{Maskelyne} für 1803).}
\end{aligned}
\]

Mit diesen Elementen ergibt sich die folgende Rechnung. Das n neben
einem Logarithmus zeigt an, dass die zugehörige Größe negativ ist.

\begin{center}
\begingroup
\fontsize{9.2}{12.4}\selectfont

\endgroup
\end{center}

Braucht man nur die Sinuswerte von $a$, $b$, $c$, so ist die Berechnung
ihrer Kosinuswerte entbehrlich und damit auch der Hilfswinkel $F$. Will man
aber auch $a$, $b$, $c$ selbst kennen, so helfen die Kosinuswerte, die
später noch einmal gebraucht werden, die durch die Sinuswerte allein
verbleibenden Mehrdeutigkeiten aufzulösen. Liegen die Sinuswerte näher
bei 1, so ermöglichen die Kosinuswerte eine genauere Bestimmung und zugleich
eine Kontrolle der Rechnung. Dafür ist auch die Gleichung
$\frac{\cos i}{\cos F}=\pm\sin a$ nützlich. Das obere Vorzeichen gilt, wenn
$F$ und $A$ beide in den ersten oder beide in den letzten zwei Quadranten
liegen. Das untere gilt, wenn $F$ in der anderen Hälfte des Kreisumfangs
als $A$ angesetzt wird.
\SourceLeaf{108}%
(Der Grund dafür ergibt sich aus der Bemerkung, dass $F$ im ersten Fall
mit dem Winkel $P\mathfrak{x}p$ übereinstimmt und im zweiten um $180^{0}$ davon
abweicht.)

Die Größen $\varepsilon$, $\AscendingNode$, $i$ unterliegen säkularen
Änderungen. Dasselbe gilt daher für die davon abhängigen Größen $A$, $a$,
$B$, $b$, $C$, $c$. Sind die jährlichen Änderungen der erstgenannten Größen
bekannt, so lassen sich die Änderungen von $A$, $a$ usw. mit leicht
herzuleitenden Differentialformeln berechnen, bei denen wir uns hier nicht
aufhalten wollen. Man kann auch die Werte von $A$, $a$ usw. für eine weiter
entfernte Epoche neu berechnen und daraus ihre jährlichen Änderungen ableiten.

Außerdem erfahren diese Größen durch die Nutation periodische Änderungen,
die mit jedem Umlauf der Mondknoten wiederkehren. Da die geozentrische Position
des Planeten in Bezug auf den wahren Äquator gesucht ist, muss man eigentlich
für $\varepsilon$ die wahre Schiefe der Ekliptik statt der mittleren und für
$\AscendingNode$ den Abstand des aufsteigenden Knotens vom wahren statt vom
mittleren Äquinoktialpunkt nehmen. Die daraus entstehenden periodischen
Änderungen lassen sich mit denselben Differentialformeln wie die säkularen
Änderungen berechnen und in eine Tabelle eintragen, deren Argument die Länge
des Mondknotens ist. Sind zahlreiche geozentrische Positionen für einen nicht
zu langen Zeitraum zu berechnen und fehlt eine solche Tabelle, so berechnet
man am bequemsten die wahren Werte von $A$, $a$ usw. für zwei Epochen zu Anfang
und Ende des Zeitraums unmittelbar aus den wahren Werten von $\varepsilon$,
$i$, $\AscendingNode$ und gewinnt daraus die Werte für die dazwischenliegenden
Zeiten durch einfache Interpolation. Über ein Jahr kann man diese Änderungen
ohne Bedenken als gleichförmig ansehen.

Man könnte auch die durch die Nutation bedingten periodischen Änderungen
ganz weglassen und die mittleren Werte von $A$, $a$ usw. verwenden. Dann
müsste man aber auch bei der Erde für $\varepsilon$ die mittlere Schiefe der
Ekliptik verwenden und bei der Länge $\lambda$ die Nutation weglassen, um
den Abstand vom mittleren Äquinoktium zu erhalten. So erhält man die
geozentrische Rektaszension und Deklination des Planeten in Bezug auf den
\textit{mittleren} Äquator. Daraus leitet man seine Position zum \textit{wahren}
Äquator ebenso ab, wie man durch Berücksichtigung der Nutation die mittlere
Position eines Fixsterns auf seine scheinbare Position reduziert.

\SourceLeaf{109}%
Wir haben jetzt nur noch einige Bemerkungen über die Störungen hinzuzufügen.
Die Breitenstörungen, um die es hier allein geht, sind bei allen älteren
Planeten so unbedeutend, dass man sie mit Recht ganz vernachlässigen kann.
Nur bei Ceres und Pallas müssen sie wegen der starken Neigung ihrer Bahnen
zur Jupiterbahn berücksichtigt werden. Das kann auf zwei Wegen geschehen.
Man kann die Elemente, die die Lage der Bahn bestimmen, also die Neigung
und die Länge des Knotens, als veränderlich betrachten und ihre mittleren
Werte durch periodische Gleichungen berichtigen. Oder man untersucht
unmittelbar, wie weit der Planet durch fremde Kräfte aus der mittleren
Ebene seiner Bahn herausgedrängt wird. Im ersten Fall überträgt man die
Änderungen auch auf die Größen $A$, $a$ usw. und fügt zu den von der Nutation
abhängigen periodischen Gleichungen weitere hinzu. Deren Argumente stimmen
mit denen der Gleichungen für die Neigung und die Länge des Knotens überein.
Dieses Verfahren war jedoch bisher nicht üblich. Bei der zweiten Methode
dagegen geben die Störungstafeln die Störung der heliozentrischen Breite an,
also die heliozentrische Breite des Planeten über der mittleren Ebene seiner
Bahn. Sie sei $=\beta$ und werde zum Nordpol hin als positiv, zum
Südpol hin als negativ gerechnet. Im sphärischen Dreieck $\mathfrak{x}pk$
ist die Seite $pk$ also $=90^{0}$ im vorigen Fall und $=90^{0}-\beta$ hier.
Daraus folgt
\[
x=r\cos\mathfrak{x}k=r(\sin\beta\cos a+\cos\beta\sin a\sin(t+A))
\]
und ebenso
\[
\begin{aligned}
y&=r(\sin\beta\cos b+\cos\beta\sin b\sin(t+B))\\
z&=r(\sin\beta\cos c+\cos\beta\sin c\sin(t+C))
\end{aligned}
\]

Da $\beta$ hier höchstens einige Minuten betragen kann, darf man
$\cos\beta=1$ und $\sin\beta=\beta$ setzen. Wegen der
Störungen braucht man also zu den ohne sie gefundenen Werten von $x$, $y$,
$z$ nur die Größen $\beta r\cos a$, $\beta r\cos b$,
$\beta r\cos c$ zu addieren. Dabei muss $\beta$ in Teilen
des Radius ausgedrückt werden.

\medskip
[Handschriftliche Bemerkungen zu S.\,100.]
\[
\sin a^2=-\frac{\cos(B-C)}{\sin(A-B)\sin(C-A)}
\]
\SourceLeaf{110}%
\[
\operatorname{tang}a^2=-\frac{\cos(B-C)}{\cos(A-B)\cos(C-A)}
\]
\[
\cos a^2+\cos b^2+\cos c^2=1
\]
\[
\begin{aligned}
-\frac{\cos a}{\cos b}&=\operatorname{tang}(B-C)\cos=\frac{\operatorname{cotang}(C-A)}{\cos c}\\
&=\operatorname{tang}\AscendingNode^{\prime}\ \text{in plano ipsius }Z
\end{aligned}
\]
\[
\begin{aligned}
\sin\AscendingNode^{\prime}&=\sin b\sin(B-C)=\frac{\cos a}{\sin c}\\
\cos\AscendingNode^{\prime}&=-\frac{\cos b}{\sin c}
\end{aligned}
\]

\begin{center}Differentialänderungen:\end{center}
\[
2\mathrm{d}a=-\frac{\mathrm{d}A-\mathrm{d}B}{\sin(A-B)\operatorname{cotang}b}-\frac{\mathrm{d}C-\mathrm{d}A}{\sin(C-A)\operatorname{cotang}c}
\]

Umgekehrt lassen sich aus $a$, $b$, $c$ die Größen $\AscendingNode$
und $i$ mit den folgenden Formeln bestimmen
\[
\begin{aligned}
\cos a&=\sin i\sin\AscendingNode\\
-\cos b\cos\varepsilon-\cos c\sin\varepsilon&=\sin i\cos\AscendingNode\\
-\cos b\sin\varepsilon+\cos c\cos\varepsilon&=\cos i
\end{aligned}
\]
\[
\begin{aligned}
\sin a&=k\\
\cos b&=k\cos\theta\\
\cos c&=k\sin\theta
\end{aligned}
\]
\[
\begin{aligned}
\cos a&=\sin i\sin\AscendingNode\\
-k\cos(\theta-\varepsilon)&=\sin i\cos\AscendingNode\\
k\sin(\theta-\varepsilon)&=\cos i
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
%
%
\clearpage\SourceLeaf{111}%
\pdfbookmark[1]{Über die Grenzen der geozentrischen Positionen der Planeten}{de-grenzen1804}
\begin{center}
{\small ÜBER DIE GRENZEN DER GEOZENTRISCHEN POSITIONEN DER PLANETEN.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. August 1804.\par}
\medskip\hrule
\end{center}\medskip
Von der Sonne aus gesehen scheint die Bewegung jedes Planeten immer
auf ein und demselben Großkreis am Fixsternhimmel zu verlaufen, wenn man
von den kleinen Störungen durch andere Himmelskörper absieht. Von der
Erde aus würde sie ebenso erscheinen, wenn die Ebene seiner Bahn mit
der Ekliptik zusammenfiele. Sind diese beiden Ebenen jedoch gegeneinander
geneigt, so liegen alle möglichen geozentrischen Positionen des Planeten
auf der Himmelskugel nicht mehr wie im ersten Fall auf einer nur in
einer Dimension ausgedehnten Linie. Sie füllen vielmehr einen
Flächenbereich, eine \textit{Zone}, die den ganzen übrigen Himmel, an
dem der Planet von der Erde aus nie erscheinen kann, in zwei Teile
trennt und daher der \textit{Zodiakus} des Planeten heißen kann. Somit
hat jeder Planet im Grunde seinen eigenen Zodiakus, dessen Grenzen
(\textit{Limiten}) sich vollkommen genau bestimmen lassen, wenn man
seine Bahn und die Erdbahn als Kegelschnitte mit unveränderlichen
Elementen auffasst. Schon für sich genommen ist die genaue Bestimmung
dieser Grenzen ein interessantes analytisches Problem. Auch ihre
Anwendung hat einige praktische Bedeutung, besonders bei den beiden neuen
Planeten, deren Zodiaken eine beträchtliche Ausdehnung haben. Bekanntlich
braucht man sehr genaue und detaillierte Sternkarten, um diese
bemerkenswerten Himmelskörper aufzusuchen und zu beobachten. Selbst die
besten Karten, die wir bisher
\SourceLeaf{112}%
besitzen, reichen dafür noch bei Weitem nicht aus. Will man also nicht
jedes Jahr Spezialkarten der Gegenden entwerfen, die diese Planeten
durchlaufen, so muss man einen eigenen Atlas in Betracht ziehen, der
den ganzen Bereich umfasst, in dem sie erscheinen können. Die genaue
Bestimmung seiner Grenzen ist umso wünschenswerter, als man sich bei
einem Vorhaben von ohnehin beträchtlichem Umfang gerne jede dafür
unnötige Mühe erspart. Gewiss wird allen Freunden der Astronomie die
Nachricht sehr willkommen sein, dass der geschickte Lilienthaler
Astronom \textsc{Harding}, dem wir bereits mehrere vortreffliche
Spezialkarten verdanken, mit dieser größeren Arbeit begonnen hat. Sie
wird sich sowohl durch ihren großen Detailreichtum als auch durch die
besonders sorgfältige, durchweg auf eigener Anschauung beruhende
kritische Prüfung auszeichnen.

Wir legen durch den Mittelpunkt der Sonne drei zueinander senkrechte,
im Übrigen beliebige Ebenen. Die senkrechten Abstände des beobachteten
Planeten von ihnen nennen wir $x$, $y$, $z$, die Abstände der Erde dagegen
$x^{\prime}$, $y^{\prime}$, $z^{\prime}$. Ferner setzen wir
\[
\begin{aligned}
x^{\prime}-x&=\Delta\cos\alpha\cos\varbeta\\
y^{\prime}-y&=\Delta\sin\alpha\cos\varbeta\\
z^{\prime}-z&=\Delta\sin\varbeta
\end{aligned}
\]
Dabei ist $\Delta$ der Abstand des Planeten von der Erde,
$\varbeta$ die Neigung der vom Planeten zur Erde gezogenen Geraden
gegen eine durch die Erde gelegte Ebene parallel zur Ebene der
$z$-Koordinaten und $\alpha$ der Winkel zwischen der Projektion dieser
Geraden auf diese Ebene und einer durch die Erde gelegten Ebene parallel
zur Ebene der $y$-Koordinaten. Auf der Himmelskugel bestimmen also $\alpha$
und $\varbeta$ die geozentrische Position des Planeten in Bezug auf die
Großkreise, die von den Ebenen der $z$-, $y$-, $x$-Koordinaten (genauer:
von den dazu parallelen Ebenen durch die Erde) gebildet werden. Ebenso
bestimmen Länge und Breite die Position in Bezug auf die Ekliptik und
die Äquinoktial- und Solstitialkoluren.

Aus der Beschaffenheit der Planetenbahn ergeben sich zwei Gleichungen
zwischen $x$, $y$, $z$. Daher kann man diese drei veränderlichen Größen
als Funktionen \textit{einer} veränderlichen Größe betrachten, die wir
mit $t$ bezeichnen und im Übrigen noch offenlassen. Ebenso sollen $x^{\prime}$,
$y^{\prime}$, $z^{\prime}$ Funktionen der veränderlichen Größe
\SourceLeaf{113}%
$t^{\prime}$ sein. Damit sind $\alpha$ und $\varbeta$ Funktionen beider
Größen $t$, $t^{\prime}$. Sie mögen durch die folgenden Differentialgleichungen
bestimmt sein.
\[
\mathrm{d}\alpha=p\mathrm{d}t+p^{\prime}\mathrm{d}t^{\prime},\qquad \mathrm{d}\varbeta=q\mathrm{d}t+q^{\prime}\mathrm{d}t^{\prime}
\]

Unter dieser Voraussetzung ist klar, dass bei gleichzeitiger Änderung
von $t$, $t^{\prime}$ im Verhältnis $\mathrm{d}t:\mathrm{d}t^{\prime}=-p^{\prime}:p$ die Größe
$\alpha$ unverändert bleibt, während $\varbeta$ so lange zu- oder
abnimmt, bis es einen größten oder kleinsten Wert erreicht hat. Das
geschieht offenbar, wenn $pq^{\prime}-qp^{\prime}=0$ wird. Die Verbindung \textit{aller}
Werte von $t$ und $t^{\prime}$ ergibt nun alle möglichen geozentrischen
Positionen des Planeten. Unter allen Verbindungen, die dasselbe
$\alpha$ ergeben, muss diejenige eintreten, bei der $\varbeta$
einen größten oder kleinsten Wert annimmt, wenn die geozentrische
Position auf den Grenzen des Zodiakus des Planeten liegen soll.
Daraus folgt, dass die Bedingungsgleichung $pq^{\prime}-qp^{\prime}=0$ diese Grenzen
bestimmt.

Durch Differenzieren der obigen Gleichungen erhält man
\[
\begin{aligned}
\mathrm{d}x^{\prime}-\mathrm{d}x&=\cos\alpha\cos\varbeta\,\mathrm{d}\Delta-\Delta\sin\alpha\cos\varbeta\,\mathrm{d}\alpha-\Delta\cos\alpha\sin\varbeta\,\mathrm{d}\varbeta\\
\mathrm{d}y^{\prime}-\mathrm{d}y&=\sin\alpha\cos\varbeta\,\mathrm{d}\Delta+\Delta\cos\alpha\cos\varbeta\,\mathrm{d}\alpha-\Delta\sin\alpha\sin\varbeta\,\mathrm{d}\varbeta\\
\mathrm{d}z^{\prime}-\mathrm{d}z&=\sin\varbeta\,\mathrm{d}\Delta+\Delta\cos\varbeta\,\mathrm{d}\varbeta
\end{aligned}
\]

Zusammen mit jenen Gleichungen folgt daraus leicht
\[
\begin{gathered}
-\sin\alpha(\mathrm{d}x^{\prime}-\mathrm{d}x)+\cos\alpha(\mathrm{d}y^{\prime}-\mathrm{d}y)=\Delta\cos\varbeta\,\mathrm{d}\alpha\\
\begin{aligned}
-\cos\alpha\sin\varbeta(\mathrm{d}x^{\prime}-\mathrm{d}x)-\sin\alpha\sin\varbeta(\mathrm{d}y^{\prime}-\mathrm{d}y)&\\
{}+\cos\varbeta(\mathrm{d}z^{\prime}-\mathrm{d}z)&=\Delta\mathrm{d}\varbeta
\end{aligned}
\end{gathered}
\]

Aus den partiellen Differentialen ergibt sich also
\[
\begin{aligned}
\Delta\cos\varbeta\,p\mathrm{d}t&=\sin\alpha\,\mathrm{d}x-\cos\alpha\,\mathrm{d}y\\
\Delta\cos\varbeta\,p^{\prime}\mathrm{d}t^{\prime}&=-\sin\alpha\,\mathrm{d}x^{\prime}+\cos\alpha\,\mathrm{d}y^{\prime}\\
\Delta q\mathrm{d}t&=\cos\alpha\sin\varbeta\,\mathrm{d}x+\sin\alpha\sin\varbeta\,\mathrm{d}y-\cos\varbeta\,\mathrm{d}z\\
\Delta q^{\prime}\mathrm{d}t^{\prime}&=-\cos\alpha\sin\varbeta\,\mathrm{d}x^{\prime}-\sin\alpha\sin\varbeta\,\mathrm{d}y^{\prime}+\cos\varbeta\,\mathrm{d}z^{\prime}
\end{aligned}
\]

Setzt man diese Werte von $p$, $p^{\prime}$, $q$, $q^{\prime}$ in die Bedingungsgleichung
$pq^{\prime}=p^{\prime}q$ ein, so erhält man nach den nötigen Umformungen
\[
\begin{aligned}
\cos\alpha\cos\varbeta(\mathrm{d}y^{\prime}\mathrm{d}z-\mathrm{d}y\,\mathrm{d}z^{\prime})&+\sin\alpha\cos\varbeta(\mathrm{d}z^{\prime}\mathrm{d}x-\mathrm{d}z\,\mathrm{d}x^{\prime})\\
&+\sin\varbeta(\mathrm{d}x^{\prime}\mathrm{d}y-\mathrm{d}x\,\mathrm{d}y^{\prime})=0
\end{aligned}
\]
\SourceLeaf{114}%
oder nach Multiplikation mit $\Delta$
\[
\begin{aligned}
(x^{\prime}-x)(\mathrm{d}y^{\prime}\mathrm{d}z-\mathrm{d}y\,\mathrm{d}z^{\prime})&+(y^{\prime}-y)(\mathrm{d}z^{\prime}\mathrm{d}x-\mathrm{d}z\,\mathrm{d}x^{\prime})\\
&+(z^{\prime}-z)(\mathrm{d}x^{\prime}\mathrm{d}y-\mathrm{d}x\,\mathrm{d}y^{\prime})=0
\end{aligned}
\]
Diese Gleichung lässt sich noch besser in folgender Form schreiben.
\[
\left.\begin{aligned}
\mathrm{d}x(y^{\prime}\mathrm{d}z^{\prime}-z^{\prime}\mathrm{d}y^{\prime})&+\mathrm{d}x^{\prime}(y\,\mathrm{d}z-z\,\mathrm{d}y)\\
{}+\mathrm{d}y(z^{\prime}\mathrm{d}x^{\prime}-x^{\prime}\mathrm{d}z^{\prime})&+\mathrm{d}y^{\prime}(z\,\mathrm{d}x-x\,\mathrm{d}z)\\
{}+\mathrm{d}z(x^{\prime}\mathrm{d}y^{\prime}-y^{\prime}\mathrm{d}x^{\prime})&+\mathrm{d}z^{\prime}(x\,\mathrm{d}y-y\,\mathrm{d}x)
\end{aligned}\right\}=0
\]

Diese Gleichung gibt allgemein den Zusammenhang zwischen den
Positionen der Erde und des Planeten an, bei denen die geozentrische
Position des Planeten auf den Grenzen liegt. Man muss darin nur für
$x$, $y$, $z$ ihre Werte in Abhängigkeit von $t$ und für $x^{\prime}$, $y^{\prime}$, $z^{\prime}$
ihre Werte in Abhängigkeit von $t^{\prime}$ einsetzen, wie sie sich jeweils
aus der Bahn ergeben, um eine endliche Gleichung zwischen $t$ und $t^{\prime}$
zu erhalten. Es schien die Mühe wert, diese Gleichung durch eine
allgemeine Analyse herzuleiten. Es ist aber leicht zu zeigen, dass sie
zugleich die Bedingung dafür ist, \textit{dass die Tangenten an den
Positionen der Erde und des Planeten in einer Ebene liegen}, und gerade
diese Bedingung aus den Anforderungen unserer Aufgabe abzuleiten.
Der Kürze halber gehen wir hier jedoch nicht weiter darauf ein.

Für die Größen $t$, $t^{\prime}$, die wir bisher offengelassen haben, wählen wir
am bequemsten die heliozentrischen Winkelabstände des Planeten und der
Erde auf ihren Bahnen von der gemeinsamen Knotenlinie, und zwar vom
aufsteigenden Knoten der Planetenbahn auf der Erdbahn. Bezeichnen wir
nun die Abstände des Planeten und der Erde von der Sonne mit $r$, $r^{\prime}$,
so lassen sich die Koordinaten wie folgt ausdrücken.
\[
\begin{aligned}
x&=r\sin a\sin(t+A)\\
y&=r\sin b\sin(t+B)\\
z&=r\sin c\sin(t+C)\\
x^{\prime}&=r^{\prime}\sin a^{\prime}\sin(t^{\prime}+A^{\prime})\\
y^{\prime}&=r^{\prime}\sin b^{\prime}\sin(t^{\prime}+B^{\prime})\\
z^{\prime}&=r^{\prime}\sin c^{\prime}\sin(t^{\prime}+C^{\prime})
\end{aligned}
\]

Dies und die Bedeutung der Konstanten $a$, $A$ usw. lassen sich leicht
durch Verallgemeinerung der in der \textit{Mon. Corr.} vom Mai 1804
[S.\,98 d.\,B.] vorgetragenen Untersuchung verstehen. Sind ferner $k$, $k^{\prime}$
\SourceLeaf{115}%
die Halbparameter der Kegelschnitte, die der Planet und die Erde
beschreiben, $e$, $e^{\prime}$ die Exzentrizitäten und $g$, $g^{\prime}$ die
Winkelabstände der Aphele von der Knotenlinie, so ergibt sich
\[
r=\frac{k}{1-e\cos(t-g)},\qquad r^{\prime}=\frac{k^{\prime}}{1-e^{\prime}\cos(t^{\prime}-g^{\prime})}
\]

Die Rechnung ergibt daraus
\[
\mathrm{d}x=\frac{k\sin a\,\mathrm{d}t}{(1-e\cos(t-g))^2}\times(\cos(t+A)-e\cos(g+A))
\]

Die Werte von $\mathrm{d}y$, $\mathrm{d}z$ haben eine ähnliche Form.
Um sie zu erhalten, braucht man nur $a$, $A$ durch $b$, $B$ oder durch
$c$, $C$ zu ersetzen. Die Werte von $\mathrm{d}x^{\prime}$, $\mathrm{d}y^{\prime}$,
$\mathrm{d}z^{\prime}$ erhält man aus denen von $\mathrm{d}x$, $\mathrm{d}y$,
$\mathrm{d}z$, indem man die auf den Planeten bezogenen Größen durch
die entsprechenden Größen für die Erde ersetzt.

Bequemer entwickelt man $y\,\mathrm{d}z-z\,\mathrm{d}y$ aus den
Werten von $y$, $z$, bevor man darin den Wert von $r$ einsetzt. So
erhält man
\[
y\,\mathrm{d}z-z\,\mathrm{d}y=rr\sin b\sin c\sin(B-C)\mathrm{d}t=rr\cos a\,\mathrm{d}t
\]
(siehe den genannten Aufsatz [S.\,100 d.\,B.]), und ebenso
\[
\begin{aligned}
z\,\mathrm{d}x-x\,\mathrm{d}z&=rr\cos b\,\mathrm{d}t\\
x\,\mathrm{d}y-y\,\mathrm{d}x&=rr\cos c\,\mathrm{d}t
\end{aligned}
\]

Für die drei entsprechenden Ausdrücke für die Erde erhält man
ganz ähnliche Werte.

Setzt man alle diese Werte ein und formt entsprechend um, so
erhält die obige Bedingungsgleichung die folgende Gestalt.
\[
\begin{aligned}
&k^{\prime}\cos a^{\prime}\sin a\,(\cos(t+A)-e\cos(g+A))\\
&{}+k^{\prime}\cos b^{\prime}\sin b\,(\cos(t+B)-e\cos(g+B))\\
&{}+k^{\prime}\cos c^{\prime}\sin c\,(\cos(t+C)-e\cos(g+C))\\
&{}+k\cos a\sin a^{\prime}\,(\cos(t^{\prime}+A^{\prime})-e^{\prime}\cos(g^{\prime}+A^{\prime}))\\
&{}+k\cos b\sin b^{\prime}\,(\cos(t^{\prime}+B^{\prime})-e^{\prime}\cos(g^{\prime}+B^{\prime}))\\
&{}+k\cos c\sin c^{\prime}\,(\cos(t^{\prime}+C^{\prime})-e^{\prime}\cos(g^{\prime}+C^{\prime}))=0
\end{aligned}
\]

Bezeichnet man die Neigung der Planetenbahn gegen die Erdbahn mit
$i$, so lassen sich die ersten drei Terme dieser Gleichung durch
geeignete Umformungen in $k^{\prime}\sin i\,(\cos t-e\cos g)$ und die letzten
drei in $-k\sin i\,(\cos t^{\prime}-e^{\prime}\cos g^{\prime})$ verwandeln.
\SourceLeaf{116}%
Die Umformungen sind an sich leicht, wenn auch etwas umständlich.
Wir können uns hier ihre Ausführung umso eher ersparen, als wir zum
selben Ergebnis viel bequemer gelangen, wenn wir die drei bisher
offengelassenen Grundebenen, auf die sich die Koordinaten beziehen,
geeignet wählen. Wir nehmen nämlich für die Ebene der $z$-Koordinaten
die Ekliptik und wählen die Ebenen der $x$-, $y$-Koordinaten so, dass
der Pol der ersten in den aufsteigenden Knoten der Planetenbahn fällt,
der Pol der zweiten dagegen $90^{0}$ weiter vorwärts auf der Ekliptik
liegt. Auf der Seite \textit{dieser} Pole und auf der Nordseite der
Ekliptik sollen die Koordinaten $x$, $y$, $z$ positiv angesetzt werden.
Man sieht leicht, dass unter diesen Voraussetzungen gilt
\[
\begin{array}{llll}
a=90^{0},&b=90^{0}+i,&c=i,&C=0\\
a^{\prime}=90^{0},&b^{\prime}=90^{0}.&c^{\prime}=0,&B^{\prime}=0
\end{array}
\]
und somit die obige Gleichung übergeht in
\[
k^{\prime}\sin i\,(\cos t-e\cos g)-k\sin i\,(\cos t^{\prime}-e^{\prime}\cos g^{\prime})=0
\]
oder
\[
k^{\prime}(\cos t-e\cos g)=k(\cos t^{\prime}-e^{\prime}\cos g^{\prime})
\]

Aus der Theorie der Kegelschnitte lässt sich leicht zeigen, dass
$\frac{k}{\cos t-e\cos g}$ und $\frac{k^{\prime}}{\cos t^{\prime}-e^{\prime}\cos g^{\prime}}$ die
Abstände der Sonne von den Schnittpunkten der Knotenlinie der beiden
Bahnen mit den Tangenten an den Positionen des Planeten und der Erde
angeben. Die soeben gefundene Gleichung zeigt also, dass diese beiden
Tangenten die Knotenlinie in ein und demselben Punkt schneiden. Das
stimmt mit der oben erwähnten Bedingung überein, nach der sie in ein
und derselben Ebene liegen sollen.

Bei der Lage der Planetenbahn zur Erdbahn sind drei Fälle zu
unterscheiden. Entweder schließt die Planetenbahn die Erdbahn ein,
oder die Erdbahn die Planetenbahn, oder beide umschließen sich wie
Glieder einer Kette. Der erste Fall tritt ein, wenn der Planet auf
der Knotenlinie auf beiden Seiten weiter von der Sonne entfernt ist
als die Erde. Der zweite tritt ein, wenn die Erde auf beiden Seiten
weiter von der Sonne entfernt ist als der Planet. Der dritte tritt
ein, wenn auf der einen Seite der Planet und auf der anderen die
Erde weiter von der Sonne entfernt ist. Keiner der bisher bekannten
Planeten hat gegenüber der Erde oder einem anderen Planeten die Lage,
die der dritte Fall erfordert.
\SourceLeaf{117}%
Kometen dieser Art gibt es dagegen in großer Zahl. Die analytische
Bedingung für den ersten Fall ist, dass $k-k^{\prime}$ positiv und ohne
Rücksicht auf das Vorzeichen größer ist als $k^{\prime}e\cos g-ke^{\prime}\cos g^{\prime}$.
Im zweiten Fall muss $k^{\prime}-k$ diese Eigenschaften haben. Im dritten
Fall muss $k-k^{\prime}$ oder $k^{\prime}-k$ ohne Rücksicht auf das Vorzeichen kleiner
sein als $k^{\prime}e\cos g-ke^{\prime}\cos g^{\prime}$.

Im ersten dieser drei Fälle erhält man aus der obigen Gleichung zu
jedem beliebigen Wert von $t$ zwischen $0^{0}$ und $360^{0}$ zwei Werte
von $t^{\prime}$. Im zweiten Fall liefert jeder Wert von $t^{\prime}$ zwei Werte
von $t$. Der eine Wert von $t^{\prime}$ (im ersten Fall, bzw. von $t$ im
zweiten) liegt stets zwischen $0$ und $180$, der andere zwischen $180$
und $360^{0}$, oder vielmehr innerhalb noch engerer Grenzen, die sich
leicht genauer bestimmen lassen. Im ersten Fall entsprechen also
jeder heliozentrischen Position des Planeten zwei heliozentrische
Positionen der Erde. Umgekehrt gilt das nicht, denn die Erde kann den
Planeten nur in zwei getrennten Abschnitten ihrer Bahn auf seinen
Grenzen sehen. Der eine liegt unterhalb oder südlich der Ebene der
Planetenbahn, der andere oberhalb oder nördlich davon. Auf der
nördlichen Grenze ist der Planet nur zu sehen, wenn $t^{\prime}$ einen seiner
möglichen Werte zwischen $0$ und $180$ annimmt, auf der südlichen bei
einem Wert zwischen $180$ und $360^{0}$. Ebenso entsprechen im zweiten
Fall jeder heliozentrischen Position der Erde zwei heliozentrische
Positionen des Planeten. Umgekehrt gilt das auch hier nicht, denn der
Planet kann der Erde nur in zwei getrennten Abschnitten seiner Bahn
auf seinen Grenzen erscheinen, von denen der eine nördlich, der
andere südlich der Ekliptik liegt. Auf der nördlichen Grenze erscheint
er bei den Werten zwischen $0$ und $180$, auf der südlichen bei den
Werten zwischen $180$ und $360^{0}$.

Im dritten Fall dagegen können $t$ und $t^{\prime}$ jeweils nur Werte
innerhalb bestimmter Grenzen annehmen. Anders gesagt, Erde und
Planet müssen sich jeweils in einem bestimmten Abschnitt ihrer
Bahn befinden, wenn die obige Bedingungsgleichung erfüllt sein soll.

Daraus ergibt sich, dass die geozentrischen Positionen des Planeten,
die aus allen der obigen Gleichung genügenden Verbindungen seiner
heliozentrischen Positionen mit denen der Erde hervorgehen, im ersten
und zweiten Fall zwei getrennte, jeweils in sich zurücklaufende Linien
auf der Himmelskugel bilden. Zwischen ihnen liegt im ersten Fall der
Großkreis, der die Ebene der Planetenbahn darstellt, im zweiten die
Ekliptik.
\SourceLeaf{118}%
Im dritten Fall hingegen bilden jene geozentrischen Positionen nur
\textit{eine} in sich zurücklaufende Linie, wie eine nähere Betrachtung
des Falls leicht zeigt.

Nach den vorhergehenden Untersuchungen kann der Zodiakus des Planeten
keine anderen Grenzen haben als eben diese Linien. Es scheint daher
naheliegend, dass der Zodiakus des Planeten in den ersten beiden
Fällen die zwischen den beiden Linien liegende Zone ist, im dritten
Fall einer der beiden Bereiche, in die jene Linie die ganze
Kugeloberfläche teilt. Dieser Schluss träfe jedoch in den ersten
beiden Fällen nicht immer und im dritten nie zu. Man darf hier,
wie in vielen anderen Anwendungen der Analysis, bei denen eine
ähnliche Vorsicht mitunter zu wenig beachtet wird, nicht vergessen,
dass unsere Schlussfolgerung ganz auf der Voraussetzung beruht, der
Zodiakus des Planeten sei tatsächlich begrenzt und der Planet könne
von der Erde aus nicht an jedem Punkt des Himmels erscheinen. Diese
Voraussetzung ist jedoch im dritten Fall nicht erfüllt, wie sich
schon aus Gründen der \textit{Geometrie der Lage} zeigen lässt. Die gefundene
Linie kann hier also keine Grenze des Zodiakus des Planeten sein,
da dieser den \textit{ganzen} Himmel einnimmt. Im ersten und zweiten
Fall gibt es zwar immer wenigstens auf einer Seite der gefundenen
Zone Stellen am Himmel, an denen der Planet nie erscheinen kann.
Damit ist die eine Linie gewiss eine Grenze. Trotzdem kann es
vorkommen, dass es \textit{nur} auf einer Seite solche ausgeschlossenen
Stellen gibt. Dann bildet die andere Linie keine Grenze, und der
von ihr von der Zone abgetrennte Bereich des Himmels gehört ebenso
ganz zum Zodiakus wie die Zone selbst. Hier ist jedoch nicht der Ort,
diese Untersuchung vollständig durchzuführen und darzulegen, was
jene Linien in solchen Fällen eigentlich bedeuten, wenn sie keine
Grenzen sind. Wir können uns hier umso eher damit begnügen, die
Freunde der Analysis auf diese scheinbar paradoxen Erscheinungen
aufmerksam zu machen, als sich leicht zeigen lässt, dass keiner der
bisher bekannten Planeten, auf die es uns hier zunächst ankommt,
von der Erde aus je an einem der beiden Pole der Ekliptik erscheint.
Die genannten Ausnahmen können bei diesen Planeten also nicht
eintreten. Ihre Zodiaken müssen somit wirkliche \textit{Zonen} sein
und die beiden gefundenen Linien ihre Grenzen.

Wir wollen unsere Ergebnisse nun auf \textit{Pallas} und \textit{Ceres}
anwenden, teils zur weiteren Erläuterung, teils für den praktischen
Gebrauch.
\SourceLeaf{119}%
Wir wollen die Grenzen ihrer Zodiaken so abstecken, dass man sie in
die Sternkarten eintragen kann. Wegen der Störungen müssen diese
Grenzen noch etwas erweitert werden, und weil sich die Elemente in
Zukunft ändern werden, sind einige Änderungen nötig. Für die Praxis
werden sie jedoch unerheblich sein. Wenn die Beobachtungen sie nach
Jahren bemerkbar machen, werden sie gerade deshalb sogar interessant
sein, weil sie dann deutlich zeigen, wie die hier zugrunde gelegten
elliptischen Elemente allmählich nicht mehr ausreichen.

Für \textit{Pallas} setzen wir nach den neuesten Elementen für den
Anfang des Jahres 1803 (\textit{Mon. Corr.}, März 1804)
\[
\begin{array}{rl@{\qquad}rl}
e&=0.2457396&\varphi&=14^{0}\;13^{\prime}\;31^{\prime\prime}966\\
k&=2.602122&&\\
g&=128^{0}\;49^{\prime}\;20^{\prime\prime}7&&\\
\AscendingNode&=172\;28\;13.7&i&=34\;38\;1.1
\end{array}
\]

Für die Erde dagegen
\[
\begin{array}{rl@{\qquad}rl}
e^{\prime}&=0.016792&\varphi&=0^{0}\;57^{\prime}\;43^{\prime\prime}802\\
k^{\prime}&=0.999718&&\\
g^{\prime}&=107^{0}\;5^{\prime}\;39^{\prime\prime}&&\\
\mathrm{Aph.}&=279\;33\;52.7&&
\end{array}
\]

Setzt man diese Werte ein, so erhält unsere obige Gleichung die Form
\[
\cos t^{\prime}=0.384193\cos t+0.0542514
\]

Daraus folgt, dass die beiden äußersten Werte von $\cos t^{\prime}$
$+0.438444$ und $-0.329942$ sind. Alle möglichen Werte von $t^{\prime}$
liegen also entweder zwischen $63^{0}\;59^{\prime}\;43^{\prime\prime}$ und $109^{0}\;15^{\prime}\;55^{\prime\prime}$
oder zwischen $250^{0}\;44^{\prime}\;5^{\prime\prime}$ und $296^{0}\;0^{\prime}\;17^{\prime\prime}$. Daher kann
\textit{Pallas} der Erde nur dann auf ihren Grenzen erscheinen,
wenn die heliozentrische Länge der Erde zwischen $236^{0}\;28^{\prime}$
und $281^{0}\;44^{\prime}$ oder zwischen $63^{0}\;12^{\prime}$ und $180^{0}\;29^{\prime}$ liegt,
also etwa vom 18.\,Mai bis 4.\,Juli und vom 26.\,November bis
9.\,Januar. Im ersten Abschnitt ihrer Bahn liegt die Erde südlich,
im anderen nördlich der Ebene der Pallasbahn. Daher wird ihr
\textit{Pallas} im ersten Abschnitt auf der nördlichen, im anderen
auf der südlichen Grenze ihres Zodiakus erscheinen. Es lässt sich
auch leicht zeigen, dass \textit{Pallas}
\SourceLeaf{120}%
jedes Jahr zu den angegebenen Zeiten je einmal die nördliche und
die südliche Grenze berühren muss. --- Um genügend Punkte auf beiden
Grenzen zu erhalten, nehmen wir für $t$ der Reihe nach alle Werte
von $0$ bis $360^{0}$ von $10$ zu $10$ Grad. Kombinieren wir
jeden davon mit den beiden zugehörigen, aus der obigen Formel
zu bestimmenden Werten von $t^{\prime}$, so leiten wir unmittelbar die
entsprechenden geozentrischen Positionen in Rektaszension und
Deklination ab. Dazu können wir das im genannten Aufsatz erklärte
Verfahren und die dort bereits berechneten Konstanten verwenden.
Die folgende Tabelle enthält die Ergebnisse dieser Rechnungen.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}

\endgroup
\end{center}
\SourceLeaf{121}%
Der Bequemlichkeit halber wurden mit geeigneten Interpolationsverfahren
zwischen diesen $72$ Punkten die folgenden $144$ Punkte eingefügt. Ihre
Rektaszensionen steigen von $5$ zu $5$ Grad.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}

Für \textit{Ceres} haben wir nach den neuesten Elementen für 1803
\[
\begin{aligned}
e&=0.0788941.\\
k&=2.750681\\
g&=245^{0}\;34^{\prime}\;56^{\prime\prime}
\end{aligned}
\]
\SourceLeaf{122}
Für die Erde gelten $e^{\prime}$ und $k^{\prime}$ wie oben sowie $g^{\prime}=198^{0}\;35^{\prime}\;31^{\prime\prime}$.
Daraus ergibt sich die Bedingungsgleichung
\[
\cos t^{\prime}=.\,0.363444\cos t-0.004063
\]

Die Werte von $t^{\prime}$ liegen also zwischen $68^{0}\;56^{\prime}\;16^{\prime\prime}$ und
$111^{0}\;33^{\prime}\;43^{\prime\prime}$ sowie zwischen $248^{0}\;26^{\prime}\;17^{\prime\prime}$ und
$291^{0}\;3^{\prime}\;44^{\prime\prime}$. Die heliozentrische Länge der Erde liegt folglich
zwischen $149^{0}\;55^{\prime}$ und $192^{0}\;32^{\prime}$ sowie zwischen $329^{0}\;25^{\prime}$
und $12^{0}\;2^{\prime}$. Die Erde kann \textit{Ceres} daher ungefähr nur
vom 19.\,Februar bis 3.\,April auf ihren nördlichen und vom
23.\,August bis 6.\,Oktober auf ihren südlichen Grenzen sehen.
Mit dieser Formel wurden wie zuvor bei \textit{Pallas} auf jeder
Grenze des Zodiakus von \textit{Ceres} 36 Punkte in Rektaszension
und Deklination berechnet. In Bezug auf den mehrfach erwähnten
Aufsatz wurden dabei für die Konstanten $a$, $A$ usw. die folgenden
Werte verwendet.
\[
\begin{array}{rcrrr}
a&=&79^{0}&30^{\prime}&5^{\prime\prime}\\
b&=&114&42&11\\
c&=&27&7&24\\
A&=&170&49&4\\
B&=&85&42&29\\
C&=&59&36&33
\end{array}
\]
Bezeichnet $v$ die wahre Anomalie von \textit{Ceres}, so ergeben
sich die drei Koordinaten aus den folgenden Formeln.
\[
\begin{aligned}
x&=\frac{\alpha\sin(v+56^{0}\;24^{\prime}\;0^{\prime\prime})}{1-e\cos v}\\[8pt]
y&=\frac{\varbeta\sin(v+331^{0}\;17^{\prime}\;25^{\prime\prime})}{1-e\cos v}\\[8pt]
z&=\frac{\gamma\sin(v+305^{0}\;11^{\prime}\;29^{\prime\prime})}{1-e\cos v}
\end{aligned}
\]
wobei
\[
\begin{aligned}
\log\alpha&=\log k\sin a=0.432108\\
\log\varbeta&=\log k\sin b=0.397758\\
\log\gamma&=\log k\sin c=0.098319
\end{aligned}
\]
\SourceLeaf{123}

Statt dieser $72$ Punkte geben wir hier in der folgenden Tabelle
nur die $144$ Punkte an, die auf ähnliche Weise wie bei
\textit{Pallas} zwischen ihnen eingefügt wurden.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}

\endgroup
\end{center}
%
%
\clearpage\SourceLeaf{124}%
\pdfbookmark[1]{Der Zodiakus der Juno}{de-zodiacus1805}
\begin{center}
{\small DER ZODIAKUS DER JUNO.\par}
\medskip
{\small (Ein Nachtrag zum Aufsatz im Augustheft der \textit{M. C.} von 1804 [S.\,106 d.\,B.])\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. März 1805.\par}
\medskip\hrule
\end{center}\medskip
Obwohl Juno bisher erst kurze Zeit beobachtet worden ist, scheinen
die Elemente ihrer Bahn schon genau genug zu sein, um die Grenzen
der Zone abzustecken, in der uns der Planet erscheinen kann. Das
dient dem Atlas, den man von seinem verdienstvollen Entdecker
erhoffen darf. Auf Bitten meines Freundes \textsc{Harding} habe ich
diese Arbeit umso lieber übernommen, als gerade die kleine,
lichtschwache Juno in weniger günstigen Lagen als in diesem Jahr von
allen drei neuen Planeten am schwersten zu beobachten sein wird und
daher detaillierte Sternkarten am nötigsten haben wird.

Nach meinen letzten Beobachtungen scheint mein vierter Satz von
Elementen für Juno noch so gut mit ihrer Bewegung übereinzustimmen,
dass ich die Bahn vorerst nicht zuverlässig weiter verbessern
könnte. Daher habe ich diese Elemente meinen Rechnungen zugrunde
gelegt und in der Schreibweise des erwähnten Aufsatzes die folgenden
Werte angesetzt.
\[
\begin{aligned}
e&=0.25684\\
k&=2.49630\\
g&=62^{0}\;19^{\prime}\;35^{\prime\prime}\\
e^{\prime}&=0.01679\\
k^{\prime}&=0.999718\\
g^{\prime}&=108^{0}\;30^{\prime}\;1^{\prime\prime}
\end{aligned}
\]
\SourceLeaf{125}%
Daraus fand ich die folgende Bedingungsgleichung.
\[
\cos t^{\prime}=0.400477\cos t-0.053103
\]

Die Werte von $\cos t^{\prime}$ liegen also zwischen $+0.347374$ und
$-0.453580$. Die Werte von $t^{\prime}$ liegen folglich einerseits zwischen
$69^{0}\;40^{\prime}\;23^{\prime\prime}$ und $116^{0}\;58^{\prime}\;25^{\prime\prime}$, andererseits zwischen
$234^{0}\;5^{\prime}\;47^{\prime\prime}$ und $281^{0}\;23^{\prime}\;49^{\prime\prime}$. Damit liegen die
heliozentrischen Positionen der Erde, von denen aus Juno auf ihren
Grenzen erscheinen kann, zwischen den Längen $240^{0}\;45^{\prime}$ und
$288^{0}\;3^{\prime}$ sowie zwischen $54^{0}\;6^{\prime}$ und $101^{0}\;24^{\prime}$. Die ersten
fallen etwa in die Zeit vom 22.\,Mai bis 10.\,Juli, in der Juno
einmal auf der nördlichen Grenze erscheinen muss. Die anderen fallen
in die Zeit vom 16.\,November bis 2.\,Januar, in der sie einmal die
südliche Grenze erreicht.

Auf dieser Grundlage wurden genau wie bei Ceres und Pallas $36$
Punkte auf der nördlichen und ebenso viele auf der südlichen Grenze
bestimmt. Zur unmittelbaren Berechnung der Rektaszensionen und
Deklinationen werden die folgenden Formeln und Konstanten verwendet.
\[
\begin{array}{rcrrr}
a&=&87^{0}&59^{\prime}&22^{\prime\prime}\\
b&=&100&32&38\\
c&=&10&44&17\\
A&=&261&18&7\\
B&=&171&40&35\\
C&=&160&38&2
\end{array}
\]
\[
v=\text{wahre Anomalie der Juno}
\]
\[
\begin{aligned}
x&=\frac{\alpha\sin(v+323^{0}\;37^{\prime}\;41^{\prime\prime})}{1-e\cos v}\\[8pt]
y&=\frac{\varbeta\sin(v+234^{0}\;0^{\prime}\;9^{\prime\prime})}{1-e\cos v}\\[8pt]
z&=\frac{\gamma\sin(v+222^{0}\;57^{\prime}\;37^{\prime\prime})}{1-e\cos v}
\end{aligned}
\]
\[
\begin{aligned}
\alpha&=k\sin a; &\log\alpha&=0.397030\\
\varbeta&=k\sin b; &\log\varbeta&=0.389902\\
\gamma&=k\sin c; &\log\gamma&=9.667556
\end{aligned}
\]

Zwischen diese $72$ Punkte wurden $144$ weitere eingefügt. Ihre
Rektaszensionen steigen von $5$ zu $5$ Grad. Die folgende Tabelle
enthält diese Punkte.
\SourceLeaf{126}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}

\endgroup
\end{center}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{127}\null\par
\clearpage
%
%
\begingroup
\clearpage\SourceLeaf{128}%
\pdfbookmark[0]{Allgemeine Tafeln für Aberration und Nutation}{de-aberration1808}\hypertarget{de-aberration1808}{}\zlabel{de-aberration1808}
\thispagestyle{empty}
\begin{center}
\vspace*{1.4in}
{\Large ALLGEMEINE TAFELN\par}
\vspace{.5in}
{\large FÜR\par}
\vspace{.5in}
{\Large ABERRATION UND NUTATION.\par}
\vfill
\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. April 1808.\par}
\medskip\hrule
\end{center}
\clearpage
\SourceLeaf{129}%
\fancyhead[L]{\small ALLGEMEINE TAFELN FÜR ABERRATION UND NUTATION}
\begin{center}
\textit{Erste Tafel für die Aberration.}\par\medskip
Argument, Länge der Sonne $=\odot$\par\medskip
\begingroup\small\setlength{\tabcolsep}{5pt}

\endgroup
\end{center}
\clearpage\SourceLeaf{130}
\begin{center}
\textit{Zweite Tafel für die Aberration.}\par\medskip
Argumente, Summe und Differenz der Sonnenlänge\par
und der Deklination des Sterns.\par\medskip
\begingroup\small\setlength{\tabcolsep}{8pt}
%
\endgroup
\end{center}
\clearpage\SourceLeaf{131}
\begin{center}
\textit{Allgemeine Tafel für die Nutation.}\par\medskip
Argument, Länge des aufsteigenden Knotens der Mondbahn $=\AscendingNode$.\par\medskip
\begingroup\small\setlength{\tabcolsep}{2.4pt}
%
\endgroup
\end{center}
\clearpage\SourceLeaf{132}
\begin{center}\textit{Gebrauch der Tafeln.}\end{center}
Die \textit{Aberration in Rektaszension} ergibt sich aus der Formel
\[
-a\sec\delta\cos(\odot+A-\alpha)
\]
wobei $\alpha$ die Rektaszension des Sterns und $\delta$ seine Deklination bezeichnet.
Die Werte von $a$ und $A$ werden mit dem Argument $\odot$ der ersten Tafel entnommen.

Die \textit{Aberration in Deklination} besteht aus drei Teilen. Den ersten liefert
die Formel
\[
-a\sin\delta\sin(\odot+A-\alpha)
\]
Der zweite und dritte Teil werden mit den Argumenten $\odot+\delta$ und $\odot-\delta$
der zweiten Tafel entnommen. Eine südliche Deklination gilt als negativ. Eine positive
Aberration vermindert daher ihren Betrag.

Die \textit{Nutation in Rektaszension} wird mit der Formel bestimmt
\[
-b\operatorname{tang}\delta\cos(\AscendingNode+B-\alpha)+c
\]
wobei $b$, $B$, $c$ mit dem Argument $\AscendingNode$ der Tafel entnommen werden.

Die \textit{Nutation in Deklination ist} $=-b\sin(\AscendingNode+B-\alpha)$

\textit{Beispiel.} Berechnung der scheinbaren Position von $\alpha$ Cygni für den 17.\,Dezember
1807. Mittlere Position $\alpha=308^{0}\;43^{\prime}\;15^{\prime\prime}75$, $\delta=+44^{0}\;35^{\prime}\;58^{\prime\prime}5$

\begin{center}
\textit{Aberration.}\par\medskip
$\odot=8^{\mathrm z}\;25^{0}\;9^{\prime},\qquad A=+24^{\prime},\qquad \odot+A-\alpha=316^{0}\;50^{\prime}$
\par\medskip
\begin{minipage}[t]{.48\textwidth}\centering\footnotesize

\end{minipage}
\end{center}

\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{134}%
\pdfbookmark[1]{Über eine Aufgabe der sphärischen Astronomie}{de-sphaerisch1808}
\fancyhead[L]{\small ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE}
\begin{center}
{\small ÜBER EINE AUFGABE DER SPHÄRISCHEN ASTRONOMIE.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. Oktober 1808.\par}
\medskip\hrule
\end{center}\medskip
Die tägliche Bewegung der Himmelskörper wirft eine große Vielfalt von Problemen auf, bei denen es um die Beziehungen zwischen Stundenwinkeln, Höhen, Azimuten, den Positionen der Himmelskörper und der Polhöhe geht. \textsc{Maupertuis} und andere Astronomen haben sich mit mehreren dieser Probleme beschäftigt. Sie sind allerdings von sehr unterschiedlichem und zum Teil sehr geringem praktischem Nutzen. Solche Aufgaben hat man vor allem Seeleuten und Reisenden sowie Beobachtern empfohlen, die nur über wenige und weniger vollkommene Instrumente verfügen. Sie sollen bei den beiden wichtigsten Beobachtungen helfen, der Zeit- und der Ortsbestimmung. Für Astronomen, denen die besten Uhren, Meridianteleskope, Mauerquadranten, Vollkreise und Zenitsektoren zur Verfügung stehen, sind solche Hilfsmethoden entbehrlich. Sie können die Zeit zu jeder Stunde mit größter Genauigkeit und Bequemlichkeit bestimmen. Welche Methoden sich am besten eignen, die geografische Lage ihres Beobachtungsorts festzulegen, ist für sie keine offene Frage mehr. Natürlich bleibt auch die Bestimmung der Sternpositionen und der Positionen der Sonne allein diesen Astronomen vorbehalten. Ein Beobachter mit schlechteren Instrumenten wird diese Positionen immer von ihnen übernehmen, wenn er sie braucht, und sie nicht aus seinen eigenen, weniger genauen Beobachtungen ableiten wollen. Daher ist es zum Beispiel praktisch völlig wertlos, aus drei beobachteten Sternhöhen
\SourceLeaf{135}%
zugleich die Polhöhe, die Deklination und die Kulminationszeit des Sterns zu bestimmen. Die einzige, kaum vorstellbare Ausnahme wäre, dass man nur einen einzigen Stern beobachten könnte, dessen Position noch nicht gut bestimmt ist. Jenes Verfahren könnte nur dann brauchbare Ergebnisse liefern, wenn die Beobachtungen zeitlich sehr weit auseinanderlägen und zugleich sowohl der Gang der Uhr währenddessen als auch die gemessenen Höhen selbst sehr genau wären. Selbst dann lassen sich Polhöhe und Zeit immer \textit{viel} genauer aus zwei dieser Beobachtungen ableiten, wenn man die Deklination des Sterns als gegeben ansieht.

Eine der nützlichsten Aufgaben überhaupt für Seeleute und reisende Beobachter ist es, aus zwei beobachteten Höhen zweier Sterne und den zugehörigen Uhrzeiten den Uhrstand und die Polhöhe zu bestimmen. Dabei gelten die Rektaszensionen und Deklinationen der Sterne als gegeben, und die Uhr geht entweder nach Sternzeit oder ihr Gang während der Beobachtungen wird als bekannt vorausgesetzt. Die Sterne und Höhen sind frei wählbar. Die einzige Bedingung ist, dass die Vertikalkreise, in denen die Höhen gemessen werden, im Zenit einen Winkel bilden, der weder zu spitz ist noch zu nahe bei $180^{0}$ liegt. So kann man die beiden Höhen leicht innerhalb weniger Minuten messen. Das ist zweifellos von größter Bedeutung für den Seefahrer, dessen Standort sich auf dem Meer ständig rasch ändert, ebenso wie für den reisenden Beobachter an Land, dessen Zeit begrenzt ist, der nur wenige Minuten lang günstiges Wetter hat oder der sich auf den Gang seiner Uhr nicht lange verlassen kann. Die naheliegende direkte Lösung dieser Aufgabe beruht auf der Berechnung von drei sphärischen Dreiecken und ist freilich etwas umständlich. Die indirekte Methode lässt sich sehr bequem und flexibel gestalten. Ich behalte mir vor, ein andermal darauf zurückzukommen.

Wenn man Sternhöhen mit einem Reflexionsinstrument und einem künstlichen Horizont beobachtet, ist es anfangs etwas schwierig, die beiden Bilder ins Gesichtsfeld zu bringen. Man erwirbt darin aber bald Übung, zumal wenn man sich auf die helleren Sterne beschränkt. Eine ganz grobe Vorausberechnung der Höhe erleichtert die Arbeit, sofern man Polhöhe und Uhrstand schon ungefähr kennt. Kann man von einem Stativ aus beobachten,
\SourceLeaf{136}%
so ist das nicht nur wesentlich bequemer. Man kann auch die Berührung der Bilder viel genauer und besser in der Mitte des Gesichtsfelds erkennen als bei einer Beobachtung aus freier Hand. Mit fleißiger Übung lässt sich aber auch darin viel erreichen.

Ein Nachteil des zuvor beschriebenen Verfahrens ist, dass man nachts bei künstlichem Licht die feinen Teilstriche des Sextanten weniger gut ablesen kann als am Tag. Wichtiger ist jedoch ein Umstand, der erst seit einiger Zeit zur Sprache gekommen ist. Bei vielen Spiegelsextanten, selbst bei solchen von den besten Meistern, ist die Teilung jedenfalls etwas weniger vollkommen, als man ihnen bei uns bisher ohne Weiteres zugetraut hat. Ich selbst besitze einen 10-Zoll-Spiegelsextanten von \textsc{Troughton}, Nr.\,420. Er ist sonst ausgezeichnet, gibt die Winkel von $100$ bis $120^{0}$ aber ganz entschieden um $50$ bis $60$ oder $70^{\prime\prime}$ zu klein an. Da alle übrigen Prüfungen und Berichtigungen an ihm mit größter Sorgfalt vorgenommen worden sind, kann ich das nur einem Teilungsfehler zuschreiben. Auf dem Meer sind solche Fehler bei der Breiten- und Zeitbestimmung ohne jede Bedeutung, und an Land fallen sie bei Orten, deren Lage bisher völlig unbekannt war, wenig ins Gewicht. Wo man jedoch größere Genauigkeit erreichen will, darf man die Vollkommenheit der Teilung nicht einfach voraussetzen. Man muss entweder zuerst versuchen, die Teilungsfehler möglichst genau zu ermitteln, oder darauf verzichten, mit Verfahren, die genau gemessene Höhen voraussetzen, völlig zuverlässige Bestimmungen vorzunehmen.

Aus diesen Gründen dürfte vielen Beobachtern ein Verfahren willkommen sein, mit dem man Polhöhe und Uhrstand in kurzer Zeit sehr genau bestimmen kann, selbst wenn das Instrument noch so ungenau oder unter Umständen gar nicht geteilt ist. Auf diese Weise kann man auch etwaige Teilungsfehler des Instruments selbst bestimmen. Die Genauigkeit der Ergebnisse hängt also allein davon ab, wie sorgfältig man die Berührung der Bilder beobachtet. Beim heutigen Stand unserer Sternverzeichnisse dürfen die verwendeten Sternpositionen als vollkommen fehlerfrei gelten. Bei diesem Verfahren wartet man die Zeitpunkte ab, zu denen drei beliebige Sterne in Vertikalkreisen, die am Zenit keine zu spitzen Winkel bilden, dieselbe Höhe erreichen. Diese Höhe ist im Übrigen frei wählbar und braucht
\SourceLeaf{137}%
selbst nicht bekannt zu sein. Polhöhe und Uhrstand lassen sich daraus wohl am bequemsten auf die folgende Weise ableiten. Ich verwende die folgenden Bezeichnungen.
\begin{description}
\item[$\alpha,\alpha^{\prime},\alpha^{\prime\prime}$] die Rektaszensionen der drei Sterne,
\item[$\delta,\delta^{\prime},\delta^{\prime\prime}$] ihre Deklinationen, wobei südliche Deklinationen als negativ gelten,
\item[$\theta,\theta^{\prime},\theta^{\prime\prime}$] die drei Uhrzeiten, zu denen diese Sterne die Höhe $h$ erreichen,
\item[$k$] die Voreilung der Uhr gegenüber der Sternzeit, die ich für alle drei Beobachtungen als gleich annehme. Ginge die Uhr nicht nach Sternzeit, könnte man unter $k$ ihre Voreilung zu einem beliebigen Zeitpunkt verstehen. Mit $\theta,\theta^{\prime},\theta^{\prime\prime}$ wären dann die Zeiten gemeint, die die Uhr angezeigt hätte, wenn sie zwischen diesem Zeitpunkt und den Beobachtungen genau nach Sternzeit gegangen wäre. Man könnte etwa $k$ als die Voreilung bei der ersten Beobachtung ansetzen und die beiden anderen Zeiten entsprechend vergrößern oder verkleinern, wenn die Uhr langsamer oder schneller als nach Sternzeit liefe.
\item[$\varphi$] die Polhöhe des Ortes.
\end{description}
Die drei Stundenwinkel sind also offenbar $\theta-k-\alpha$, $\theta^{\prime}-k-\alpha^{\prime}$, $\theta^{\prime\prime}-k-\alpha^{\prime\prime}$, in Winkel umgerechnet. Setzt man
\[
\begin{aligned}
\theta-\alpha&=t\\
\theta^{\prime}-\alpha^{\prime}&=t^{\prime}\\
\theta^{\prime\prime}-\alpha^{\prime\prime}&=t^{\prime\prime}
\end{aligned}
\]
so erhält man die folgenden drei Gleichungen.
\[
\begin{aligned}
\mathrm{I.}\qquad&\sin h=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos(t-k)\\
\mathrm{II.}\qquad&\sin h=\sin\varphi\sin\delta^{\prime}+\cos\varphi\cos\delta^{\prime}\cos(t^{\prime}-k)\\
\mathrm{III.}\qquad&\sin h=\sin\varphi\sin\delta^{\prime\prime}+\cos\varphi\cos\delta^{\prime\prime}\cos(t^{\prime\prime}-k)
\end{aligned}
\]

Zieht man I von II ab, ergibt sich nach einer einfachen Umformung
\[
\begin{aligned}
&2\sin\varphi\sin\tfrac12(\delta^{\prime}-\delta)\cos\tfrac12(\delta^{\prime}+\delta)\\
&\quad=2\cos\varphi\cos[\tfrac12(t+t^{\prime})-k]\cos\tfrac12(t^{\prime}-t)\sin\tfrac12(\delta^{\prime}-\delta)\sin\tfrac12(\delta^{\prime}+\delta)\\
&\qquad+2\cos\varphi\sin[\tfrac12(t+t^{\prime})-k]\sin\tfrac12(t^{\prime}-t)\cos\tfrac12(\delta^{\prime}-\delta)\cos\tfrac12(\delta^{\prime}+\delta)
\end{aligned}
\]
oder
\[
\begin{aligned}
\operatorname{tang}\varphi&=\cos[\tfrac12(t+t^{\prime})-k]\cos\tfrac12(t^{\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime}+\delta)\\
&\quad+\sin[\tfrac12(t+t^{\prime})-k]\sin\tfrac12(t^{\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime}-\delta)
\end{aligned}
\]
\SourceLeaf{138}%
Man bestimme $A^{\prime}$ und $B^{\prime}$ so, dass
\[
\begin{aligned}
A^{\prime}\sin B^{\prime}&=\sin\tfrac12(t^{\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime}-\delta)\\
A^{\prime}\cos B^{\prime}&=\cos\tfrac12(t^{\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime}+\delta)
\end{aligned}
\]
gilt. Setzt man zugleich
\[
\tfrac12(t+t^{\prime})-B^{\prime}=C^{\prime}
\]
so nimmt die vorige Gleichung die folgende Form an
\[
\mathrm{IV.}\qquad\operatorname{tang}\varphi=A^{\prime}\cos(C^{\prime}-k)
\]

Auf genau dieselbe Weise oder einfach, indem man die Größen der zweiten Beobachtung mit denen der dritten vertauscht, erkennt man den entsprechenden Zusammenhang. Bestimmt man $A^{\prime\prime}$ und $B^{\prime\prime}$ so, dass
\[
\begin{aligned}
A^{\prime\prime}\sin B^{\prime\prime}&=\sin\tfrac12(t^{\prime\prime}-t)\operatorname{cotg}\tfrac12(\delta^{\prime\prime}-\delta)\\
A^{\prime\prime}\cos B^{\prime\prime}&=\cos\tfrac12(t^{\prime\prime}-t)\operatorname{tang}\tfrac12(\delta^{\prime\prime}+\delta)
\end{aligned}
\]
gilt, und setzt man zugleich
\[
\tfrac12(t+t^{\prime\prime})-B^{\prime\prime}=C^{\prime\prime}
\]
so ergibt sich die folgende Gleichung
\[
\mathrm{V.}\qquad\operatorname{tang}\varphi=A^{\prime\prime}\cos(C^{\prime\prime}-k)
\]

Aus IV und V zusammen lassen sich nun leicht $k$ und $\varphi$ ableiten. Es gilt nämlich
\[
A^{\prime}\cos(C^{\prime}-k)=A^{\prime\prime}\cos(C^{\prime\prime}-k)
\]
also
\[
\begin{aligned}
&(A^{\prime\prime}-A^{\prime})\cos[\tfrac12(C^{\prime}+C^{\prime\prime})-k]\cos\tfrac12(C^{\prime\prime}-C^{\prime})\\
&=(A^{\prime}+A^{\prime\prime})\sin[\tfrac12(C^{\prime}+C^{\prime\prime})-k]\sin\tfrac12(C^{\prime\prime}-C^{\prime})
\end{aligned}
\]
Setzt man also
\[
\frac{A^{\prime}}{A^{\prime\prime}}=\operatorname{tang}\zeta
\]
woraus
\[
\frac{A^{\prime\prime}-A^{\prime}}{A^{\prime\prime}+A^{\prime}}=\operatorname{tang}(45^{0}-\zeta)
\]
\SourceLeaf{139}%
folgt, und bestimmt $\psi$ aus der Gleichung
\[
\operatorname{tang}(45^{0}-\zeta)\operatorname{cotang}\tfrac12(C^{\prime\prime}-C^{\prime})=\operatorname{tang}\psi
\]
so erhält man
\[
k=\tfrac12(C^{\prime}+C^{\prime\prime})-\psi
\]
und anschließend $\varphi$ aus einer der beiden Gleichungen IV oder V. Aus der so gefundenen Polhöhe und den Stundenwinkeln $t-k$, $t^{\prime}-k$, $t^{\prime\prime}-k$ kann man anschließend, wenn man möchte, mit den Formeln I, II, III oder mit anderen bekannten Verfahren die Höhe $h$ ableiten. Alle drei Beobachtungen müssen denselben Wert für sie ergeben.

Zu dieser Lösung sind noch die folgenden Bemerkungen zu machen.

1) Aus den beiden Gleichungen $A\sin B=M$, $A\cos B=N$ bestimmt man die Größen $A$ und $B$ mit den Formeln
\[
\begin{gathered}
\operatorname{tang}B=\frac{M}{N}\\
A=\frac{M}{\sin B}\quad\text{oder}\quad A=\frac{N}{\cos B}
\end{gathered}
\]
Für $A$ nimmt man vorzugsweise den ersten Ausdruck, wenn $M$ größer als $N$ ist, und im entgegengesetzten Fall den anderen. Bestimmt man den Winkel $B$ aus seiner Tangente, so bleibt bei positiver Tangente die Wahl zwischen dem ersten und dritten Quadranten offen, bei negativer zwischen dem zweiten und vierten. Man wählt den Quadranten, in dem der Sinus das Vorzeichen von $M$ und der Kosinus das Vorzeichen von $N$ hat. Dadurch wird $A$ positiv.

2) Die ähnliche Zweideutigkeit bei der Bestimmung von $\psi$ aus der Tangente muss man so auflösen, dass $\operatorname{tang}\varphi$ positiv wird. Man nimmt also $\psi$ zwischen $-90^{0}$ und $+90^{0}$, vorausgesetzt, die Beobachtungen wurden auf der Nordhalbkugel gemacht. Auf der Südhalbkugel wäre es umgekehrt.

Bei jedem Verfahren, das man dem praktischen Astronomen zur Anwendung empfiehlt, ist es eine unerlässliche Pflicht, den Einfluss der unvermeidlichen Beobachtungsfehler auf die Ergebnisse abzuschätzen. So kann man sich davon überzeugen, ob und unter welchen Umständen das Verfahren überhaupt zuverlässig anwendbar ist. Auf die Vernachlässigung dieser Pflicht gehen die vielen unausgereiften Einfälle zurück, über deren Nutzlosigkeit die praktischen Astronomen klagen. Eine einfache Untersuchung, die hier der Kürze wegen entfällt,
\SourceLeaf{140}%
zeigt Folgendes. Es seien $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ die Azimute zu den drei Beobachtungen, vom Südpunkt aus in Richtung der täglichen Bewegung gezählt. Ein Fehler von $\Delta$ Zeitsekunden bei der ersten Berührung zieht dann einen Fehler von
\[
\frac{\Delta\sin\lambda\sin\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}\quad\text{Zeitsekunden}
\]
bei der Zeitbestimmung und von
\[
\frac{15\Delta\sin\lambda\cos\varphi\cos\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}\quad\text{Bogensekunden}
\]
bei der Polhöhe nach sich. Hat man die Berührung zu früh beobachtet, muss man nämlich $k$ um die eine Größe vermindern und $\varphi$ um die andere erhöhen. Die Ausdrücke für den Einfluss der Fehler bei der zweiten und dritten Beobachtung sind ganz ähnlich und ergeben sich allein durch Vertauschen von $\lambda$ mit $\lambda^{\prime}$ oder $\lambda^{\prime\prime}$. Da die Höhe des ersten Sterns in $\Delta$ Zeitsekunden um $15\Delta\sin\lambda\cos\varphi$ Bogensekunden abnimmt, lässt sich der Einfluss der Beobachtungsfehler noch einfacher ausdrücken. Angenommen, die Höhe des ersten Sterns war in dem Augenblick, in dem man sie mit der Einstellung des Instruments übereinstimmend fand, tatsächlich noch oder schon um $D$ Bogensekunden größer. Dann erhält man für $k$ in Bogensekunden einen um
\[
\frac{D\sin\tfrac12(\lambda^{\prime\prime}+\lambda^{\prime})}{2\cos\varphi\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}
\]
zu großen und für $\varphi$ einen um
\[
\frac{D\cos\tfrac12(\lambda^{\prime\prime}+\lambda)}{2\sin\tfrac12(\lambda^{\prime}-\lambda)\sin\tfrac12(\lambda^{\prime\prime}-\lambda)}
\]
zu kleinen Wert.

Daraus folgt, dass man nur darauf achten muss, dass keiner der Sinuswerte von $\tfrac12(\lambda^{\prime}-\lambda)$, $\tfrac12(\lambda^{\prime\prime}-\lambda)$, $\tfrac12(\lambda^{\prime\prime}-\lambda^{\prime})$ zu klein wird. Dazu wählt man nur Sterne, die die Höhe $h$ bei recht unterschiedlichen Azimuten erreichen. Zweitens ist klar, dass Sterne, deren Höhe sich langsam ändert, ebenso brauchbar sind wie solche, die rasch steigen oder fallen. Bei den ersteren kommt es keineswegs darauf an, den Augenblick haargenau zu treffen, in dem sie die verlangte Höhe erreichen. Entscheidend ist nur, dass sie im dafür angesetzten Augenblick tatsächlich nicht merklich davon abweichen. Man kann daher ohne Bedenken auch Sterne nahe der Kulmination oder den Polarstern wählen. Gerade sie sind sehr geeignet,
\SourceLeaf{141}%
weil man die eben genannte Anforderung in Ruhe erfüllen kann. Wenigstens einer der drei Sterne wird seine Höhe ohnehin immer schneller ändern, wenn die Bedingung der unterschiedlichen Azimute erfüllt ist.

Bevor man diese Beobachtung vornimmt, sollte man sich darauf vorbereiten. Zu jeder Stunde lassen sich leicht einige gut erkennbare Sterne finden, die kurz nacheinander dieselbe Höhe erreichen. Mit einem Globus oder einer stereografischen Projektion der Himmelskugel lässt sich das ohne Weiteres bewerkstelligen. Kennt man die Zeitabstände zwischen den drei Beobachtungen im Voraus auf ein paar Minuten genau, so gelingt die Beobachtung umso besser. Man müsste schlecht beobachtet haben, wenn man damit den Uhrstand nicht wenigstens auf ein paar Sekunden genau erhielte. Durch die Kombination mehrerer Sterne und die Wiederholung an mehreren Abenden, an denen man auch dieselben Höhen erneut messen kann, lässt sich mit diesem Verfahren ein sehr hoher Grad an Genauigkeit erreichen. Außerdem lassen sich mehrere Abkürzungen der Rechnung angeben, besonders wenn man dieselben Sterne öfter in derselben oder nahezu derselben Höhe beobachtet hat. Darauf gehe ich hier nicht näher ein.

Um dieses Verfahren weiter zu erläutern, füge ich hier die vollständige Rechnung für eine tatsächliche Anwendung bei. Am 27. August dieses Jahres stellte ich meinen Sextanten auf die doppelte Höhe $105^{0}\ 18^{\prime}\ 55^{\prime\prime}$ ein und beobachtete mit dem Quecksilberhorizont aus freier Hand die Sterne $\alpha$ Andromeda, $\alpha$ Kleiner Bär und $\alpha$ Leier. An der genau nach Sternzeit gehenden Pendeluhr von \textsc{Shelton} las ich die folgenden Zeiten ab.
\begin{center}

\end{center}
Die scheinbaren Positionen der Sterne an diesen Tagen sind unten angegeben.
\begin{center}
\small
%
\end{center}
Daraus ergibt sich Folgendes.
\SourceLeaf{142}%
\begin{center}\small
%
\end{minipage}
\end{center}
Damit haben wir
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
%
\end{minipage}
\end{center}
Daraus erhalten wir
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
%
\end{center}
Die Uhr ging der Sternzeit also um $10^{\mathrm m}\,56^{\mathrm s}08$ voraus.
\SourceLeaf{143}%
Das stimmt auf ein paar Zehntel mit dem Wert überein, der aus den Sterndurchgängen am Mauerquadranten abgeleitet worden war.

Zur Bestimmung der Polhöhe haben wir
\begin{center}\small
%
\end{center}

Berechnet man mit diesen Ergebnissen die wahre Höhe der Sterne, so erhält man aus allen drei Sternen bis auf eine Hundertstelsekunde denselben Wert.
\[
h=52^{0}\ 37^{\prime}\ 21^{\prime\prime}3
\]
Die Refraktion beträgt nach der Korrektur anhand des Barometer- und Thermometerstands $42^{\prime\prime}7$. Die scheinbare Höhe ist also $52^{0}\ 38^{\prime}\ 4^{\prime\prime}$. Der Kollimationsfehler des Sextanten beträgt $-3^{\prime}\ 30^{\prime\prime}$, der gemessene Winkel also $105^{0}\ 15^{\prime}\ 25^{\prime\prime}$. Da der wahre Winkel $105^{0}\ 16^{\prime}\ 8^{\prime\prime}$ beträgt, ist der gemessene um $43^{\prime\prime}$ zu klein.

Am 25. August war der Sextant auf einen um $5^{\prime\prime}$ größeren Winkel eingestellt, nämlich $105^{0}\ 19^{\prime}\ 0^{\prime\prime}$. Dieselben drei Sterne wurden zu den unten angegebenen Uhrzeiten beobachtet.
\begin{center}
\begin{tabular}{lrrr}
$\alpha$ Andromeda $\ .\ .\ .\ .$&$21^{\mathrm u}$&$33^{\mathrm m}$&$29^{\mathrm s}$\\
$\alpha$ Kleiner Bär $\ .\ .\ .\ .$&$21$&$47$&$38$\\
$\alpha$ Leier $\ .\ .\ .\ .\ .\ .$&$22$&$5$&$22$
\end{tabular}
\end{center}
Daraus ergeben sich die folgenden Werte.
\begin{center}
\begin{tabular}{lr}
Voreilung der Uhr gegenüber der Sternzeit&$10^{\mathrm m}\,57^{\mathrm s}9$\\
$\varphi=$&$51^{0}\ 31^{\prime}\ 56^{\prime\prime}7$\\
$h=$&$52\quad37\quad29.15$
\end{tabular}
\end{center}
Die doppelte scheinbare Höhe beträgt $105^{0}\ 16^{\prime}\ 25^{\prime\prime}5$. Der Sextant zeigt $105^{0}\ 15^{\prime}\ 30^{\prime\prime}$ an, sein Fehler beträgt also $-54^{\prime\prime}5$.

Im Mittel beträgt der Fehler des Sextanten beim Winkel $105^{0}$ also $-48^{\prime\prime}7$, die Polhöhe $51^{0}\ 31^{\prime}\ 54^{\prime\prime}1$. Einige Beobachtungen von Professor \textsc{Harding}
\SourceLeaf{144}%
an denselben Sternen, aber in etwas größerer Höhe, sowie eine frühere Beobachtung von mir mit $\alpha$ Andromeda, $\alpha$ Adler und $\alpha$ Leier ergeben für die Polhöhe bis auf ein paar Sekunden denselben Wert.

Um den Einfluss der Beobachtungsfehler besser überblicken zu können, habe ich aus den Zahlen des hier ausgeführten Beispiels die Azimute zu den drei Sternen berechnet. Ich erhielt die unten angegebenen Werte.
\begin{center}
\begin{tabular}{lcl}
$\alpha$ Andromeda & $.\ .\ .\ .$ & $293^{0}\ 45^{\prime}\ 15^{\prime\prime}$\\
$\alpha$ Kleiner Bär & $.\ .\ .\ .$ & $182\quad9\quad9$\\
$\alpha$ Leier & $.\ .\ .\ .\ .\ .$ & $90\quad17\quad52$
\end{tabular}
\end{center}
Daraus finde ich mit den obigen Formeln, dass bei um $\Delta,\Delta^{\prime},\Delta^{\prime\prime}$ Zeitsekunden zu früh beobachteten Berührungen die Voreilung der Uhr um
\[
+0.391\Delta+0.0066\Delta^{\prime}+0.603\Delta^{\prime\prime}
\]
Zeitsekunden zu klein und die Polhöhe um
\[
+3.808\Delta-0.2884\Delta^{\prime}-3.519\Delta^{\prime\prime}
\]
Bogensekunden zu klein ausfällt.

Irrt man sich also bei $\alpha$ Kleiner Bär um $20^{\prime\prime}$ und bei jedem der beiden anderen Sterne um $1^{\prime\prime}$, so kann der Fehler der Zeitbestimmung höchstens $1^{\mathrm{s}}1$ und der Fehler der Polhöhe höchstens $13^{\prime\prime}$ betragen, sofern die Sternpositionen selbst genau und zuverlässig sind. Will man die möglichen Fehler der Endergebnisse aus den Fehlern der Höhen statt aus denen der Zeiten bestimmen, dienen dazu die anderen oben angegebenen Formeln. Nehmen wir an, dass die Sternhöhen in den drei Beobachtungszeitpunkten um $D,D^{\prime},D^{\prime\prime}$ Bogensekunden größer waren, als es die Einstellung des Sextanten erforderte. Daraus ergibt sich ein Fehler von
\[
+0.0430D+0.0177D^{\prime}-0.0607D^{\prime\prime}
\]
Zeitsekunden bei der Voreilung der Uhr und von
\[
+0.446D-0{,}823D^{\prime}+0.377D^{\prime\prime}
\]
Bogensekunden bei der Polhöhe. Beide Werte fallen um den jeweiligen Betrag zu groß aus. Die letzten Formeln dienen zugleich dazu, den Einfluss etwaiger Unsicherheiten der Sternpositionen abzuschätzen.
\SourceLeaf{145}%
Man braucht unter $D,D^{\prime},D^{\prime\prime}$ nur die Fehler dieser Positionen in Richtung der drei Vertikalkreise und in Sekunden eines Großkreises zu verstehen, um die gefundenen Formeln unmittelbar auf ihren Einfluss anzuwenden. Denn $D,D^{\prime},D^{\prime\prime}$ sind die Unterschiede zwischen den Höhen, die der Einstellung des Sextanten entsprechen, und den Höhen derjenigen Punkte der Himmelskugel, deren Rektaszensionen und Deklinationen der Rechnung zugrunde liegen. Es ist einleuchtend, dass es gleichgültig ist, ob sie bei völliger Übereinstimmung der Sterne mit diesen Punkten aus Beobachtungsfehlern stammen oder bei völlig genauen Beobachtungen aus kleinen Unterschieden zwischen den Sternen und jenen Punkten. Schließlich bemerke ich noch, dass die Summe der Koeffizienten in jeder der beiden Formeln für den Fehler der Polhöhe ebenso wie in der zweiten Formel für den Fehler der Zeitbestimmung stets $=0$ ist. In der ersten Formel für den Fehler der Zeitbestimmung ist sie dagegen $=1$. Den Grund dafür wird man bei einigem Nachdenken leicht finden.

\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{146}%
\pdfbookmark[1]{Gauss an von Lindenau}{de-lindenau1808nov}
\fancyhead[L]{\small GAUSS AN VON LINDENAU}
\begin{center}
{\small GAUSS AN VON LINDENAU.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben von Freiherrn \textsc{von Zach}. Januar 1809.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, den 30. November 1808.\end{flushright}
Für die Beobachtungen von Ceres und Juno, die Sie mir so freundlich mitgeteilt haben, danke ich Ihnen herzlich. Auch für die Kometenbeobachtungen aus Marseille bin ich Ihnen dankbar, obwohl dabei \emph{sehr} große Fehler unterlaufen zu sein scheinen und sich deshalb schwerlich etwas daraus schließen lassen wird. Heute möchte ich Ihnen noch einige Bemerkungen zu der Aufgabe mitteilen, über die Sie meinen Aufsatz in das Oktoberheft der \emph{Monatl. Corresp.} aufgenommen haben. \emph{Reisenden} Beobachtern würde ich vor allem eine andere Aufgabe als \emph{diese} empfehlen. Ich habe sie am Anfang jenes Aufsatzes erwähnt und in einem vor Kurzem hier gedruckten Programm behandelt, von dem ich Ihnen gerne ein Exemplar beilege. Die in der \emph{Monatl. Corresp.} behandelte Aufgabe wird besonders für Beobachter brauchbar sein, die mit einem weniger vollkommenen Instrument ihren Beobachtungsort möglichst genau bestimmen und zugleich die Fehler des Instruments ermitteln wollen. In diesem Fall findet man ohne jede Schwierigkeit für jede Stunde viele geeignete Sterne, wenn man für die am leichtesten erkennbaren Sterne vorab eine Höhentabelle berechnet. Sie kann auch sonst nützlich sein und lässt sich sehr bequem als Karte gestalten. Man braucht sich keineswegs auf Sterne erster Größe zu beschränken.
\SourceLeaf{147}%
An meinem Beispiel sehen Sie, dass sich auch Sterne zweiter Größe verwenden lassen. Mit etwas Übung lassen sich bei fehlendem Mondschein sogar noch Sterne dritter und vierter Größe gut beobachten, obwohl man dann natürlich sorgfältiger sein muss, um \emph{Verwechslungen} zu vermeiden. Was meine Lösung selbst angeht, so bin ich sofort selbst darauf gekommen, als ich nach einem Verfahren suchte, das sich möglichst bequem in der Praxis anwenden lässt. Es fiel mir nicht ein, anderswo nach Lösungen einer Aufgabe zu suchen, mit der sich meines Wissens noch niemand beschäftigt hatte. Erst nachdem ich meinen Aufsatz abgeschickt hatte, bemerkte ich, dass eine andere Aufgabe zwar einen ganz anderen Zweck hat, sich aber im Wesentlichen genau gleich lösen lässt. Dabei sind aus drei \emph{heliozentrischen} Positionen eines Sonnenflecks die Lage des Sonnenäquators und zugleich die Deklination des Flecks zu bestimmen. Letztere entspricht in unserer Aufgabe der Höhe $h$. Bekanntlich haben sich viele Geometer mit dieser Aufgabe beschäftigt, doch hat niemand eine so elegante Lösung gegeben wie \textsc{Cagnoli}. \textsc{La Lande} führt sie in seiner \textit{Astronomie} an. Was die Eleganz betrifft, ziehe ich diese Lösung meiner eigenen vor. Ich glaube allerdings, dass sich die Lösung selbst eleganter aus den drei Grundgleichungen ableiten lässt, als \textsc{Cagnoli} es getan hat. Auch in der praktischen Handhabung stehen alle anderen von \textsc{La Lande} angeführten Lösungen weit hinter der von \textsc{Cagnoli} zurück. Meine Lösung wäre noch etwas bequemer, wenn man nur $\varphi$ und $k$ sucht, die von \textsc{Cagnoli} dagegen etwas kürzer, wenn man auch $h$ wissen will. Im ersten Fall brauche ich 18 Logarithmen und \textsc{Cagnoli} 21, im zweiten brauche ich 24 und \textsc{Cagnoli} wieder nur 21. Dabei ist allerdings zu beachten, dass bei \textsc{Cagnoli} alle 21 zu fast ebenso vielen, nämlich 19 \emph{verschiedenen} Winkeln gehören. Bei meiner Lösung schlägt man dagegen für viele Winkel Sinus und Kosinus oder andere trigonometrische Funktionen zugleich nach. (Man schlägt also an 14 verschiedenen Stellen der Tafeln nach, wenn man nur $\varphi$ und $k$ sucht, und an 18, wenn man auch $h$ wissen will.) Das macht durchaus einen Unterschied, besonders wenn man die ausgezeichneten Tafeln von \textsc{Taylor} verwendet, bei denen sich fast die ganze Arbeit auf das Nachschlagen beschränkt. Für unsere Aufgabe lauteten die Formeln nach \textsc{Cagnoli}s Lösung wie folgt.

Man berechne die drei Hilfswinkel $A,A^{\prime},A^{\prime\prime}$ aus den Gleichungen
\SourceLeaf{148}%
\[
\begin{aligned}
\operatorname{tang}A&=\frac{\sin\frac12(\delta^{\prime\prime}-\delta^{\prime})}{\cos\frac12(\delta^{\prime\prime}+\delta^{\prime})}\operatorname{cotang}\tfrac12(t^{\prime\prime}-t^{\prime})\\
\operatorname{tang}A^{\prime}&=\frac{\sin\frac12(\delta-\delta^{\prime\prime})}{\cos\frac12(\delta+\delta^{\prime\prime})}\operatorname{cotang}\tfrac12(t-t^{\prime\prime})\\
\operatorname{tang}A^{\prime\prime}&=\frac{\sin\frac12(\delta^{\prime}-\delta)}{\cos\frac12(\delta^{\prime}+\delta)}\operatorname{cotang}\tfrac12(t^{\prime}-t)
\end{aligned}
\]
bestimme dann
\[
\operatorname{tang}B=\frac{\sin\frac12(\delta^{\prime}-\delta)}{\cos\frac12(\delta^{\prime}+\delta)}\operatorname{cotang}(A-A^{\prime})
\]
dann gilt
\[
k=\tfrac12(t^{\prime}+t)-B
\]
Setzt man ferner $A^{\prime}+A^{\prime\prime}-A=C$ und nimmt
\[
\begin{aligned}
\operatorname{tang}D&=\frac{\cos\frac12(t-k+C)}{\cos\frac12(t-k-C)}\operatorname{tang}(45^{0}+\tfrac12\delta)\\
\operatorname{tang}E&=\frac{\sin\frac12(t-k-C)}{\sin\frac12(t-k+C)}\operatorname{cotg}(45^{0}+\tfrac12\delta)
\end{aligned}
\]
\expandafter\def\csname HistoricalNoteText6\endcsname{[Handschriftliche Bemerkung:]
\[
\begin{aligned}
\frac{\cos\varphi}{\cos h}\sin(t-k)&=\sin(A^{\prime}+A^{\prime\prime}-A)\\
\frac{\cos\varphi}{\cos h}\sin(t^{\prime}-k)&=\sin(A^{\prime\prime}+A-A^{\prime})\\
\frac{\cos\varphi}{\cos h}\sin(t^{\prime\prime}-k)&=\sin(A+A^{\prime}-A^{\prime\prime})
\end{aligned}
\]}
so gilt\HistoricalNote{6}
\[
\varphi=D+E,\qquad h=D-E
\]

Ein Nachteil dieser Methode ist, dass sich schwer im Voraus eine bestimmte Regel dafür angeben lässt, in welchem Halbkreis man die Winkel $A,A^{\prime},A^{\prime\prime},B,D,E$ nehmen muss, wenn man allein nach den analytischen Formeln ohne Zeichnung rechnet und den Beobachtungen nur die Uhrzeiten entnimmt, also vorher nicht weiß, auf welchen Seiten des Meridians die drei Sterne beobachtet wurden. Bekanntlich lassen die Tangenten allein diese Wahl offen. Es lässt sich jedoch zeigen, dass man zunächst beliebig wählen darf. In einigen Fällen muss man dann noch die folgenden Änderungen vornehmen.

1) Man ersetze $k$ durch $k+180^{0}$ oder, was hier auf dasselbe hinausläuft, durch $k-180^{0}$, wenn die für $\varphi$ und $h$ gefundenen Werte dazu führen, dass $\cos\varphi$ und $\sin h$ entgegengesetzte Vorzeichen haben.
\SourceLeaf{149}%

2) Liegen die für $h$ und $\varphi$ gefundenen Werte außerhalb der Grenzen $0$ und $90^{0}$, so nimmt man ihre Differenz zum nächstgelegenen Vielfachen von $180^{0}$.

3) Die Polhöhe ist als nördlich oder südlich anzusehen, je nachdem, ob $\sin\varphi$ und $\sin h$ gleiche oder entgegengesetzte Vorzeichen haben.

Ergäben also zum Beispiel die obigen Formeln $\varphi=231^{0}$, $h=-127^{0}$, so wäre die tatsächliche Polhöhe $51^{0}$ und die tatsächliche Höhe $53^{0}$. Der Wert von $k$ bliebe dabei gleich. Hätte man dagegen $\varphi=231^{0}$, $h=+127^{0}$ gefunden, so müsste man $k$ um $180^{0}$ vergrößern oder verkleinern. Das sei natürlich nur der analytischen Vollständigkeit halber bemerkt. Wenn $k$ um $180^{0}$ geändert werden muss, ist das ohnehin klar, da man beim Uhrstand nicht um ganze 12 Stunden im Zweifel ist.

Zum Vergleich lege ich noch die Rechnung mit den obigen Formeln für dasselbe Zahlenbeispiel bei.

\clearpage\begin{center}\emph{Berechnung des Beispiels nach Cagnolis Methode.}\end{center}
\begin{center}\small
\begin{minipage}[t]{.49\textwidth}\centering
}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox{0}}\else\usebox{0}\fi
\endgroup\end{center}
\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{151}%
\pdfbookmark[1]{Gauß an von Lindenau}{de-lindenau1808aug}
\fancyhead[L]{\small GAUSS AN VON LINDENAU}
\begin{center}
{\small GAUSS AN VON LINDENAU.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. September 1808.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, 30. August 1808.\end{flushright}
\begin{center}\small
—\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —\ —
\end{center}
Ich habe die Ehre, Ihnen hier für die \emph{Mon. Corresp.} [S.\ 141 dieses Bandes] einen Aufsatz über eine Aufgabe zu schicken, deren praktische Anwendung sehr zu empfehlen ist. Mir scheint, dass dieses Verfahren zur Bestimmung der Polhöhe in der Praxis eine sehr hohe Genauigkeit zulässt und die zuverlässigsten Ergebnisse liefert, wenn man keine Gelegenheit hat, mit Repetitionskreisen zu beobachten. Zumindest entfallen alle Umstände, die beim üblichen Verfahren mit Sonnenhöhen die Ergebnisse bisweilen fraglich machen können. Das sind das Ablesen, Fehler des Sextanten, Blendgläser, das Glasdach und die Refraktion. Zwar liefert jede Kombination von drei Sternen immer nur ein Ergebnis. Doch wie sehr man die Beobachtungen der Meridianhöhen der Sonne auch vervielfacht, bleiben die aus den erwähnten Umständen herrührenden Fehler mit Ausnahme des ersten immer in voller Stärke bestehen. Außerdem hindert einen nichts daran, dieselben Beobachtungen in mehreren Nächten zu wiederholen und selbst in einer Nacht mehrere Kombinationen zu bilden, wenn man sie so auswählt, dass die drei Beobachtungen in nicht zu großen Abständen aufeinanderfolgen. Letzte Nacht habe ich die drei Sterne, die im Reispiel der Abhandlung angeführt sind, noch einmal in
\SourceLeaf{152}%
\expandafter\def\csname HistoricalNoteText7\endcsname{Fehler des Sextanten bei $105^{0}\,52^{\prime}= -49^{\prime\prime}4$.}%
einer etwas anderen Höhe beobachtet und für die Polhöhe $51^{0}\,31^{\prime}\,54^{\prime\prime}4$\HistoricalNote{7} gefunden. Die drei Ergebnisse lauten:
\begin{center}
\begin{tabular}{@{}r@{\ }r@{\quad}c@{\quad}l@{}}
August & 25 & $.$ & $51^{0}\quad31^{\prime}\quad56^{\prime\prime}7$\\
       & 27 & $.$ & $51\quad31\quad51.5$\\
       & 30 & $.$ & $51\quad31\quad54.4$\\\cline{2-4}
\multicolumn{2}{@{}r@{\quad}}{im Mittel} & $.$ & $51\quad31\quad54.2$
\end{tabular}
\end{center}
genau der Wert, den \textsc{Mayer} für unsere Polhöhe ermittelt hat. Auch wenn man diesen Grad der Übereinstimmung hier zum Teil für zufällig halten muss, glaube ich doch, dass man durch häufigeres Wiederholen und Vervielfachen der Beobachtungen mit gut bestimmten Sternen der wahren Polhöhe immer bis auf wenige Sekunden nahekommen kann. Alles hängt allein von der Vergrößerung und Klarheit des Fernrohrs und der Aufmerksamkeit des Beobachters ab. Aus Meridianhöhen der Sonne, die stets ausgezeichnet miteinander übereinstimmten, hatte ich zur Zeit der Sonnenwende mit einem Sextanten mehrmals $51^{0}\,32^{\prime}\,32^{\prime\prime}$ erhalten, also ein um mehr als eine halbe Minute fehlerhaftes Ergebnis. Ob der Fehler meines Sextanten allein daher rührt, dass der ganze Bogen zu groß ist, habe ich noch nicht hinreichend geprüft. Gerade mit der von mir empfohlenen Methode wird sich das künftig aber sehr leicht prüfen lassen.

\par\bigskip\centerline{\rule{.27\linewidth}{.4pt}}
\clearpage
\endgroup
%
\begingroup
\expandafter\def\csname HistoricalNoteText8\endcsname{Als ich vor einiger Zeit das Glück hatte, Professor \textsc{Gauss} persönlich kennenzulernen, sah ich unter seinen Papieren den folgenden Aufsatz. Er war bereits vor mehreren Jahren entworfen worden und noch nirgends veröffentlicht. Er enthält die frühere Methode des Verfassers zur Bestimmung von Planetenbahnen. Bei der flüchtigen Durchsicht dieser Übersicht war ich bald überzeugt, dass sich die hier entwickelte Methode zur ersten näherungsweisen Bestimmung zweier Abstände des Planeten von der Erde wesentlich von der Methode unterscheidet, die der Verfasser jetzt in seinem größeren Werk öffentlich dargelegt hat. Deshalb bat ich ihn um Erlaubnis, den Aufsatz zu veröffentlichen. Ich ging davon aus, dass alle Kenner daran interessiert sein müssen, die verschiedenen Wege zu erfahren, auf denen der Verfasser zu der vollständigen Lösung gelangt ist, von der wir unseren Lesern im vorigen Heft einen Überblick gegeben haben. Zunächst wollte ich den Aufsatz mit einigen Bemerkungen zum Vergleich der früheren und der späteren Methode des Verfassers begleiten. Um die Sache wirklich zu erläutern, hätten sie aber etwas ausführlich werden müssen und wären ohne Verweis auf das Werk selbst doch unklar geblieben. Deshalb schien es mir zweckmäßiger, den astronomischen Lesern dieser Zeitschrift den ganzen Aufsatz, der vor allem für Kenner bestimmt ist, die das Werk selbst zur Hand haben, ohne weiteren Zusatz so mitzuteilen, wie ihn der Verfasser vor sechs Jahren niedergeschrieben hat.\hfill\textsc{von Lindenau.}}
\clearpage\SourceLeaf{153}%
\pdfbookmark[1]{Kurzer Überblick über die Methoden zur Bestimmung der Bahnen der beiden neuen Hauptplaneten}{de-summarische1809}
\fancyhead[L]{\small METHODEN ZUR BAHNBESTIMMUNG}
\begin{center}
{\small KURZER ÜBERBLICK ÜBER DIE METHODEN ZUR BESTIMMUNG DER BAHNEN DER BEIDEN NEUEN HAUPTPLANETEN\HistoricalNote{8}.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben vom Freiherrn \textsc{von Zach}. September 1809.\par}
\medskip\hrule
\end{center}\medskip
\begin{center}1.\end{center}
Die Bestimmung der Bahn eines Himmelskörpers aus einer kurzen Reihe von Beobachtungen, ohne eine Kreis- oder Parabelbahn vorauszusetzen, beruht auf zwei Forderungen. I. Man muss die Bahn finden können, die drei gegebenen vollständigen Beobachtungen genügt. II. Man muss die so gefundene Bahn so verbessern können, dass die Abweichungen der berechneten Positionen von sämtlichen Beobachtungen möglichst gering werden.

\SourceLeaf{154}%
Die einfachste Art, der II\textsuperscript{ten} Forderung zu genügen, scheint darin zu bestehen, sie auf die I\textsuperscript{ste} zurückzuführen. Zu den Zeiten $t$, $t^{\prime}$, $t^{\prime\prime}$ usw. seien $m$, $m^{\prime}$, $m^{\prime\prime}$ die beobachteten Positionen (mit je zwei Komponenten). Die nach den bekannten Elementen $e$ (die man als aus sechs Größen bestehend auffasst) berechneten Positionen seien $p$, $p^{\prime}$, $p^{\prime\prime}$ usw. Schließlich seien die nach den (noch als unbestimmt anzusehenden) Elementen $f$ berechneten Positionen $q$, $q^{\prime}$, $q^{\prime\prime}$ usw. Die Differenzen für die Elemente $e$ sind also
\[
p-m,\quad p^{\prime}-m^{\prime},\quad p^{\prime\prime}-m^{\prime\prime}\ \text{usw.}
\]
Die Differenzen für die Elemente $f$ lauten dagegen
\[
(p-m)+(q-p),\quad(p^{\prime}-m^{\prime})+(q^{\prime}-p^{\prime}),\quad(p^{\prime\prime}-m^{\prime\prime})+(q^{\prime\prime}-p^{\prime\prime})\ \text{usw.}
\]
Diese sollen nun möglichst klein werden und keine Regelmäßigkeit behalten.

Die Differenzen $q-p$, $q^{\prime}-p^{\prime}$ usw. sind Funktionen der Zeit, sofern man die Elemente $f$ als konstant ansieht. Da sie von der Natur der Sache her klein sein werden, darf man bei der kurzen Dauer der Beobachtungen annehmen, dass sie sich für die dazwischenliegenden Zeiten durch Interpolation hinreichend genau bestimmen lassen, wenn man sie für zwei äußere und eine mittlere Zeit als gegeben annimmt. Man bezeichne sie für diese drei Zeiten mit $x$, $y$, $z$ (mit je zwei Komponenten). Nach bekannten Grundsätzen der Interpolationstheorie haben sie dann die lineare Form $\alpha x+\varbeta y+\gamma z$, wobei die Koeffizienten $\alpha$, $\varbeta$, $\gamma$ von der Zeit abhängen. Diese Differenzen für die Elemente $f$ haben für die Zeiten $t$, $t^{\prime}$, $t^{\prime\prime}$ usw. also die folgende Gestalt.
\[
\begin{gathered}
p-m+\alpha x+\varbeta y+\gamma z\\
p^{\prime}-m^{\prime}+\alpha^{\prime}x+\varbeta^{\prime}y+\gamma^{\prime}z\\
p^{\prime\prime}-m^{\prime\prime}+\alpha^{\prime\prime}x+\varbeta^{\prime\prime}y+\gamma^{\prime\prime}z\ \text{usw.}
\end{gathered}
\]
Hier ist alles außer $x$, $y$, $z$ bekannt. Man kann dann leicht beurteilen, welche Werte für $x$, $y$, $z$ am zweckmäßigsten sind. \emph{Es lässt sich zwar ein ganz systematisches Rechenverfahren zur Bestimmung dieser Werte angeben.} Ein gewisses Gespür führt aber immer ebenso sicher.

Da also offenbar die II\textsuperscript{te} Forderung auf die erste zurückgeführt ist, sobald $x$, $y$, $z$ bestimmt sind, können wir uns auf die erste beschränken.

\SourceLeaf{155}%
\begin{center}\emph{Bestimmung der Bahn aus drei vollständigen Beobachtungen.}\end{center}
\begin{center}2.\end{center}
Es wäre zwar leicht, den Zusammenhang zwischen den sechs unbekannten und den gegebenen Größen in sechs Gleichungen darzustellen. Diese wären jedoch viel zu unhandlich, um überhaupt brauchbar zu sein. Daher muss man sich damit begnügen, schrittweise zu der Bahn zu gelangen, die die drei Beobachtungen genau wiedergibt. Offensichtlich müssen alle Verfahren, die dafür überhaupt geeignet sind, am Ende dasselbe Ergebnis liefern. Die Güte des Endergebnisses misst daher die Genauigkeit der zugrunde gelegten Beobachtungen. Über den Wert des Verfahrens sagt sie nichts aus. Der Wert des Verfahrens lässt sich nur danach beurteilen, wie viele Schritte nötig sind und wie leicht sie sich ausführen lassen. Ließen sich die drei Beobachtungen mit einem Verfahren nicht jederzeit nach Belieben genau wiedergeben, so wäre es schon zu viel gesagt, es als schlechteres Verfahren zu bezeichnen. Es wäre überhaupt kein Verfahren.

Die Untersuchung zerfällt also in zwei Teile, eine \emph{erste Näherung} und die \emph{Korrekturverfahren}. Die erste Näherung stützt sich auf gewisse nahezu zutreffende Beziehungen, die sich aus der Natur der Aufgabe ergeben. Sie weichen umso weniger ab, je näher die Beobachtungen beieinanderliegen, und sind, mathematisch gesprochen, für unendlich nahe Beobachtungen streng exakt. Je näher also die zugrunde gelegten Beobachtungen beieinanderliegen, desto geringer ist der Einfluss der Abweichung dieser Beziehungen von der Wahrheit. Das erleichtert die Korrekturverfahren oder macht sie ganz entbehrlich. Man muss jedoch bedenken, dass bei nahe beieinanderliegenden Beobachtungen kleine Beobachtungsfehler sehr stark, bisweilen gewaltig auf die Elemente wirken. Dadurch wird die spätere Verbesserung anhand der ganzen Beobachtungsreihe, die oben als zweite Forderung bezeichnet wurde, umso schwieriger. Allgemeine Regeln für die zweckmäßigste Auswahl der Beobachtungen lassen sich kaum angeben. Ihre Güte, ihre mehr oder weniger günstige Lage und die Art der Bahn selbst sind zu berücksichtigen. Bei Ceres ließen sich die äußersten, 41 Tage auseinanderliegenden Beobachtungen mit gutem Erfolg sofort für die erste Näherung verwenden, und die Korrekturrechnungen waren gar nicht mühsam. Auch bei der Berechnung der II\textsuperscript{ten} Pallasbahn ließ man die vorherigen Näherungen beiseite und wandte das Verfahren der ersten
\SourceLeaf{156}%
Näherung sofort erneut auf die Beobachtungen über 27 Tage an. Bei Bahnen, die einer Parabel näher kämen und bei denen die geozentrische Bewegung sehr schnell ist, würde man wohl lieber mit etwas kürzeren Zeitabständen beginnen. Ein durch Erfahrung geschultes Urteil ist hier der beste Wegweiser.

\begin{center}
\emph{Hauptschritte der ersten Näherung.}\par\medskip
Erster Schritt.\par\smallskip
\emph{Näherungsweise Bestimmung der Abstände von der Erde zu den beiden äußeren Beobachtungszeiten.}
\end{center}
\begin{center}3.\end{center}
Damit man bei den vielen Zeichen, die in der folgenden Untersuchung nötig sind, leichter den Überblick behält, werden entsprechende Größen für die Erde $P$ und den beobachteten Planeten $p$ durchweg mit denselben Buchstaben bezeichnet, für die Erde jedoch mit großen und für den Planeten mit kleinen. Kommt derselbe Buchstabe ohne Strich sowie mit einem und mit zwei Strichen vor, so ist anzunehmen, dass sich die zweite und dritte Form zur zweiten und dritten Beobachtung zu den Zeiten $\tau^{\prime}$, $\tau^{\prime\prime}$ ebenso verhalten wie die erste Form zur Beobachtung zur Zeit $\tau$. Die Zeit $\tau^{\prime}$ muss an sich nicht zwischen $\tau$ und $\tau^{\prime\prime}$ liegen. Die folgenden Vorschriften lassen sich aber am günstigsten anwenden, wenn $\tau^{\prime}$ etwa in der Mitte zwischen $\tau$ und $\tau^{\prime\prime}$ liegt.

$S$ bezeichnet die als unbeweglich betrachtete Position der Sonne (im Raum). $p$ ist die Position des Planeten $p$ zur Zeit $\tau$. Daraus erklären sich $p^{\prime}$, $p^{\prime\prime}$, $P$, $P^{\prime}$, $P^{\prime\prime}$.

$\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ sind drei beliebige feste Ebenen, die einander im Mittelpunkt der Sonne senkrecht schneiden.

$x$, $y$, $z$ sind die senkrechten Abstände des Planeten $p$ von diesen drei Ebenen zur Zeit $\tau$. Daraus ergeben sich $x^{\prime}$, $y^{\prime}$, $z^{\prime}$; $x^{\prime\prime}$, $y^{\prime\prime}$, $z^{\prime\prime}$; $X$, $Y$, $Z$; $X^{\prime}$, $Y^{\prime}$, $Z^{\prime}$; $X^{\prime\prime}$, $Y^{\prime\prime}$, $Z^{\prime\prime}$.
\[
\left.\begin{aligned}
\xi&=x-X\\
\eta&=y-Y\\
\zeta&=z-Z
\end{aligned}\right|\quad\text{Hieraus }\xi^{\prime},\ \eta^{\prime},\ \zeta^{\prime};\ \xi^{\prime\prime},\ \eta^{\prime\prime},\ \zeta^{\prime\prime}
\]

$\xi$, $\eta$, $\zeta$ sind also die senkrechten Abstände des Planeten $p$ von drei beweglichen Ebenen, die parallel zu $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ durch $P$ gelegt werden.

\SourceLeaf{157}%
\[
\begin{array}{c|c|c|c|c|l}
r&&\text{des }p&&S&\text{alle positiv.}\\
R&\text{Abstände}&\text{des }P&\text{von}&S&\text{Hieraus }r^{\prime}\ \text{usw.}\\
\rho&&\text{des }p&&P&
\end{array}
\]
\[
\begin{array}{c|c|c|c|l}
b&&Sp&&\mathfrak{Z}\\
B&\text{Winkel der Linie}&SP&\text{mit der Ebene}&\mathfrak{Z}\\
\varbeta&&Pp&&\text{die }\mathfrak{Z}\text{ parallel ist}
\end{array}
\]
\[
\left.\begin{aligned}
d&=r\cos b\\D&=R\cos B\\\delta&=\rho\cos\varbeta
\end{aligned}\right|\quad
\begin{gathered}\text{d.\ h. die auf die Ebene }\mathfrak{Z}\\\text{und die zu ihr parallele Ebene projizierten Abstände}\end{gathered}
\]
\[
\begin{array}{c|c|l}
l&&\mathfrak{Y}\\
L&\text{Winkel dieser Projektion mit der Ebene}&\mathfrak{Y}\\
\lambda&&\text{die zu }\mathfrak{Y}\text{ parallel ist.}
\end{array}
\]
Die Winkel $b$ und $l$ sind auf denselben Seiten von $\mathfrak{Z}$ und $\mathfrak{Y}$ als positiv anzusetzen, auf denen man $z$ und $y$ als positiv ansieht. Die Winkel $b$ kann man stets zwischen den Grenzen $-90^{0}$, $+90^{0}$ lassen (damit die $d$ usw. stets positiv bleiben). Die Winkel $l$ dagegen kann man von $0$ bis $360^{0}$ anwachsen lassen, und zwar so, dass man sie dort $\left\{\begin{smallmatrix}0\\180^{0}\end{smallmatrix}\right\}$ setzt, wo die $x$ $\left\{\begin{smallmatrix}\text{positiv}\\\text{negativ}\end{smallmatrix}\right\}$ sind. So erhält man
\[
\left.\begin{aligned}
x&=r\cos b\cos l=d\cos l\\
y&=r\cos b\sin l=d\sin l\\
z&=r\sin b\phantom{\cos l}=d\operatorname{tang}b
\end{aligned}\right|\quad
\begin{gathered}\text{und ähnliche Gleichungen für}\\x^{\prime}\ \text{usw.}\quad X\ \text{usw.}\quad\xi\ \text{usw.}\end{gathered}
\]

Wir nehmen an, dass die Bahnen von $p$ und $P$ in Ebenen liegen, und sehen dabei von den äußeren Einwirkungen ab, die sie beeinflussen. Wir setzen die Länge von $p$ in seiner Bahn zur Zeit $\tau$ $=v$ (also $v^{\prime}$, $v^{\prime\prime}$; $V$, $V^{\prime}$, $V^{\prime\prime}$) und setzen $\frac12r^{\prime}r^{\prime\prime}\sin(v^{\prime\prime}-v^{\prime})=f$, $\frac12r^{\prime\prime}r\sin(v-v^{\prime\prime})=f^{\prime}$, $\frac12rr^{\prime}\sin(v^{\prime}-v)=f^{\prime\prime}$. Damit sind $f$, $-f^{\prime}$, $f^{\prime\prime}$ die positiven Flächeninhalte der Dreiecke $p^{\prime}Sp^{\prime\prime}$, $pSp^{\prime\prime}$, $pSp^{\prime}$ (vorausgesetzt, dass $p$ rechtläufig ist und $\tau^{\prime}$ zwischen $\tau$ und $\tau^{\prime\prime}$ liegt. Die Vorzeichen lassen sich in anderen Fällen ohne Schwierigkeit zuordnen). Entsprechend $F$, $F^{\prime}$, $F^{\prime\prime}$. Mit $g$, $-g^{\prime}$, $g^{\prime\prime}$, $G$, $-G^{\prime}$, $G^{\prime\prime}$ bezeichnen wir die Flächeninhalte der Ausschnitte aus der ganzen Bahn, die diesen Dreiecken entsprechen. Wir setzen voraus, dass ihre Vorzeichen mit denen von $f$, $-f^{\prime}$, $f^{\prime\prime}$, $F$, $-F^{\prime}$, $F^{\prime\prime}$ übereinstimmen. Daher sind $g$, $g^{\prime}$, $g^{\prime\prime}$ und $G$, $G^{\prime}$, $G^{\prime\prime}$ zu den Zeitabständen $\tau^{\prime\prime}-\tau^{\prime}$, $\tau-\tau^{\prime\prime}$, $\tau^{\prime}-\tau$ proportional.

\SourceLeaf{158}%
Die Bahnen von $p$ und $P$ sind Kegelschnitte, deren große Halbachsen wir mit $a$, $A$ bezeichnen. Die Exzentrizität der Bahn von $p$ setzen wir $=e=\sin\varphi$ (für eine Ellipse). Daher ist $a\cos\varphi^2=k$ der halbe Parameter. Länge des Aphels von $p$ in seiner Bahn $=\pi$. Mittlere Länge $=m$ (also $m^{\prime}$, $m^{\prime\prime}$, $M$, $M^{\prime}$, $M^{\prime\prime}$). Die übrigen Zeichen werden im Verlauf der Untersuchung eingeführt.

\begin{center}4.\end{center}
Da $p$, $p^{\prime}$, $p^{\prime\prime}$ und $S$ in einer Ebene liegen, folgt nach einem bekannten Lehrsatz
\[
0=xy^{\prime}z^{\prime\prime}+x^{\prime}y^{\prime\prime}z+x^{\prime\prime}yz^{\prime}-xy^{\prime\prime}z^{\prime}-x^{\prime}yz^{\prime\prime}-x^{\prime\prime}y^{\prime}z
\]
und daraus folgt, dass von den folgenden neun Größen
\[
\begin{array}{ccc}
y^{\prime}z^{\prime\prime}-y^{\prime\prime}z^{\prime}&y^{\prime\prime}z-yz^{\prime\prime}&yz^{\prime}-y^{\prime}z\\
z^{\prime}x^{\prime\prime}-z^{\prime\prime}x^{\prime}&z^{\prime\prime}x-zx^{\prime\prime}&zx^{\prime}-z^{\prime}x\\
x^{\prime}y^{\prime\prime}-x^{\prime\prime}y^{\prime}&x^{\prime\prime}y-xy^{\prime\prime}&xy^{\prime}-x^{\prime}y
\end{array}
\]
die drei oberen jeweils zu den drei mittleren und zu den drei unteren proportional sind. Man kann sich leicht von Folgendem überzeugen.

I. Auch $f$, $f^{\prime}$, $f^{\prime\prime}$ sind zu eben diesen Größen proportional. Die drei oberen, mittleren und unteren Größen stellen nämlich jeweils nur die doppelten Flächeninhalte der Projektionen der Dreiecke mit den Flächeninhalten $f$, $f^{\prime}$, $f^{\prime\prime}$ auf die Fundamentalebenen $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ dar. Das Verhältnis dieser Größen zu den Flächeninhalten der Dreiecke ist also jeweils das des doppelten Kosinus der Neigung der Bahn von $p$ zur jeweiligen Ebene zur Einheit. (In einer vollständigen Abhandlung wären hier noch Bemerkungen zu den Vorzeichen nötig, die sich aber durch bloßes Rechnen leicht umgehen lassen.)

II. Multipliziert man die drei oberen, die drei mittleren oder die drei unteren Größen jeweils mit $x$, $x^{\prime}$, $x^{\prime\prime}$, mit $y$, $y^{\prime}$, $y^{\prime\prime}$ beziehungsweise mit $z$, $z^{\prime}$, $z^{\prime\prime}$, so wird die Summe der Produkte $=0$. Daraus lässt sich leicht schließen
\[
\begin{array}{r|c|l}
0=fx+f^{\prime}x^{\prime}+f^{\prime\prime}x^{\prime\prime}&\text{Durch genau}&0=FX+F^{\prime}X^{\prime}+F^{\prime\prime}X^{\prime\prime}\\
0=fy+f^{\prime}y^{\prime}+f^{\prime\prime}y^{\prime\prime}&\text{entsprechende Schlüsse}&0=FY+F^{\prime}Y^{\prime}+F^{\prime\prime}Y^{\prime\prime}\\
0=fz+f^{\prime}z^{\prime}+f^{\prime\prime}z^{\prime\prime}&\text{erhält man}&0=FZ+F^{\prime}Z^{\prime}+F^{\prime\prime}Z^{\prime\prime}
\end{array}
\]
\SourceLeaf{159}%
Daraus lassen sich leicht die folgenden drei Gleichungen ableiten
\[
\begin{aligned}
&(F+F^{\prime\prime})(f\xi+f^{\prime}\xi^{\prime}+f^{\prime\prime}\xi^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(X-X^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]X^{\prime}\\
&(F+F^{\prime\prime})(f\eta+f^{\prime}\eta^{\prime}+f^{\prime\prime}\eta^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(Y-Y^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]Y^{\prime}\\
&(F+F^{\prime\prime})(f\zeta+f^{\prime}\zeta^{\prime}+f^{\prime\prime}\zeta^{\prime\prime})\\
&\qquad=(Ff^{\prime\prime}-F^{\prime\prime}f)(Z-Z^{\prime\prime})+[F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}]Z^{\prime}
\end{aligned}
\]

Aus diesen drei Gleichungen leiten wir vier weitere wie folgt ab
\[

\]

Der Übersicht halber bezeichnen wir die Produktsummen, die entstehen
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{.8pt}
%
\endgroup\end{center}
Offenbar muss an den hier mit $*$ bezeichneten Stellen $0$ stehen, und alle durch eingeklammerte Zeichen bezeichneten Größen sind \emph{gegeben}. Es gilt nämlich
\[
\begin{aligned}\relax
[\pi\pi^{\prime}\pi^{\prime\prime}]&=\operatorname{tang}\varbeta\sin(\lambda^{\prime}-\lambda^{\prime\prime})+\operatorname{tang}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-\lambda)+\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda-\lambda^{\prime})\\
[\pi P\pi^{\prime\prime}]&=\operatorname{tang}\varbeta\sin(L-\lambda^{\prime\prime})+\operatorname{tang}B\sin(\lambda^{\prime\prime}-\lambda)+\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda-L)\\
&\text{usw.}
\end{aligned}
\]

Man braucht nicht alle 16 Gleichungen hinzuschreiben, da man sie auf entsprechende Weise aus der ersten ableiten kann, indem man nur $\varbeta$ durch
\expandafter\def\csname HistoricalNoteText9\endcsname{Der Kürze halber erlaube ich mir diesen leicht verständlichen Ausdruck. Der positive Pol von $\mathfrak{X}$ liegt auf der Seite dieser Ebene, auf der die $x$ positiv gezählt werden, und so fort.}%
\SourceLeaf{160}%
$\varbeta^{\prime}$, $\varbeta^{\prime\prime}$, $B$, $B^{\prime}$, $B^{\prime\prime}$ und $\lambda$ durch $\lambda^{\prime}$, $\lambda^{\prime\prime}$, $L$, $L^{\prime}$, $L^{\prime\prime}$ ersetzt, wenn an der Stelle von $\pi$ jeweils $\pi^{\prime}$, $\pi^{\prime\prime}$, $P$, $P^{\prime}$, $P^{\prime\prime}$ steht, und so fort. Zugleich sieht man, dass sich die 16 Größen auf 12 reduzieren, denn es gilt
\[
\begin{aligned}
+[\pi P^{\prime}\pi^{\prime\prime}]&=-[\pi\pi^{\prime\prime}P^{\prime}]=+[\pi^{\prime\prime}\pi P^{\prime}]\\
[\pi\pi^{\prime}P^{\prime}]&=-[\pi^{\prime}\pi P^{\prime}]\\
[\pi^{\prime\prime}\pi^{\prime}P^{\prime}]&=-[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]
\end{aligned}
\]

Ferner erkennt man leicht, dass der Ausdruck $[\pi\pi^{\prime}\pi^{\prime\prime}]$, multipliziert mit dem Produkt der drei Kosinus der darin vorkommenden Breiten, das Sechsfache des Volumens einer Pyramide ist. Ihre Spitze liegt im Mittelpunkt einer Kugel mit dem Radius $1$, und die drei Eckpunkte ihrer Grundfläche liegen so auf der Kugeloberfläche, dass sie den drei geozentrischen Positionen von $p$ entsprechen. Jenes Zeichen gibt das Sechsfache des Volumens mit positivem oder negativem Vorzeichen an, je nachdem, ob die drei geozentrischen Positionen auf der Sphäre in entgegengesetzter oder in gleicher Reihenfolge (sens) liegen wie die positiven\HistoricalNote{9} Pole der Ebenen $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ in dieser Reihenfolge. Die übrigen Zeichen drücken ganz entsprechende Größen aus.

So ergeben sich die folgenden vier Gleichungen:
\[
\begin{aligned}
1)\quad &(F+F^{\prime\prime})f^{\prime}\delta^{\prime}[\pi\pi^{\prime}\pi^{\prime\prime}]\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi P\pi^{\prime\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}\pi^{\prime\prime}])\\
&\qquad+(F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime})D^{\prime}[\pi P^{\prime}\pi^{\prime\prime}]\\
2)\quad &(F+F^{\prime\prime})(f^{\prime}\delta^{\prime}[\pi\pi^{\prime}P^{\prime}]+f^{\prime\prime}\delta^{\prime\prime}[\pi\pi^{\prime\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi PP^{\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}P^{\prime}])\\
3)\quad &(F+F^{\prime\prime})(f\delta[\pi^{\prime}\pi P^{\prime}]+f^{\prime\prime}\delta^{\prime\prime}[\pi^{\prime}\pi^{\prime\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi^{\prime}PP^{\prime}]-D^{\prime\prime}[\pi^{\prime}P^{\prime\prime}P^{\prime}])\\
4)\quad &(F+F^{\prime\prime})(f\delta[\pi^{\prime\prime}\pi P^{\prime}]+f^{\prime}\delta^{\prime}[\pi^{\prime\prime}\pi^{\prime}P^{\prime}])\\
&=(Ff^{\prime\prime}-F^{\prime\prime}f)(D[\pi^{\prime\prime}PP^{\prime}]-D^{\prime\prime}[\pi^{\prime\prime}P^{\prime\prime}P^{\prime}])
\end{aligned}
\]

\begin{center}5.\end{center}
Wir wollen nun diese vier Gleichungen, die streng richtig sind, näher betrachten, um darauf die erste Näherung zu gründen. Betrachten wir die Zeitabstände zwischen den Beobachtungen als unendlich kleine Größen erster Ordnung, so sind $f$, $f^{\prime}$, $f^{\prime\prime}$, $G$, $G^{\prime}$, $G^{\prime\prime}$ und alle eingeklammerten Größen ebenfalls von erster Ordnung, mit Ausnahme von $[\pi\pi^{\prime}\pi^{\prime\prime}]$, das von dritter Ordnung ist. Ich übergehe die Beweise und die naheliegenden Bemerkungen zu besonderen Ausnah%
\SourceLeaf{161}%
men. Müsste man die gegenseitige Neigung der Bahnen von $p$ und $P$ als eine Größe erster Ordnung betrachten, so wären alle eingeklammerten Größen von einer Ordnung höher. Ferner ist
\[
Ff^{\prime\prime}-F^{\prime\prime}f=\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}Gg^{\prime\prime}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg G^{\prime\prime}g
\]
oder (weil $Gg^{\prime\prime}=G^{\prime\prime}g$)
\[
=\left(\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg\right)Gg^{\prime\prime}
\]
Nun ist $G-F$ eine Größe dritter Ordnung, also $1-\frac FG$ eine Größe zweiter Ordnung usw. Folglich ist auch $\frac FG.\frac{f^{\prime\prime}}{g^{\prime\prime}}-\frac{F^{\prime\prime}}{G^{\prime\prime}}.\frac fg$ von zweiter Ordnung und damit $Ff^{\prime\prime}-F^{\prime\prime}f$ von vierter Ordnung (sogar von fünfter Ordnung, wenn $\tau^{\prime}$ in die Mitte zwischen $\tau$ und $\tau^{\prime\prime}$ fiele). Die rechten Seiten der zweiten, dritten und vierten Gleichung oben sind also von fünfter Ordnung, während auf der linken Seite jeweils sowohl der erste als auch der zweite Teil von dritter Ordnung ist. Für die erste Näherung kann man daher setzen
\[
\begin{array}{ll}
\text{aus 2)}&f^{\prime}\delta^{\prime}[\pi\pi^{\prime}P^{\prime}]=-f^{\prime\prime}\delta^{\prime\prime}[\pi\pi^{\prime\prime}P^{\prime}]\\
\text{aus 4)}&f\delta[\pi\pi^{\prime\prime}P^{\prime}]=-f^{\prime}\delta^{\prime}[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]
\end{array}
\]
Was aus 3) folgt, ist mit diesen Ergebnissen identisch. Zur weiteren Abkürzung können wir hier auch $\frac fg=\frac{f^{\prime\prime}}{g^{\prime\prime}}$ setzen. Beide Größen unterscheiden sich von der Einheit nur um einen Betrag zweiter Ordnung und voneinander um einen Betrag derselben Ordnung (liegt $\tau^{\prime}$ in der Mitte zwischen $\tau$ und $\tau^{\prime\prime}$, so ist die Differenz nur von dritter Ordnung). Da nun $g:-g^{\prime}:g^{\prime\prime}=\tau^{\prime\prime}-\tau^{\prime}:\tau^{\prime\prime}-\tau:\tau^{\prime}-\tau$ gilt, erhält man
\[
\begin{aligned}
5)\qquad\delta&=\frac gf.\frac{f^{\prime}}{g^{\prime}}.\frac{\tau^{\prime\prime}-\tau}{\tau^{\prime\prime}-\tau^{\prime}}.\frac{[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]}{[\pi\pi^{\prime\prime}P^{\prime}]}.\delta^{\prime}\\
6)\qquad\delta^{\prime\prime}&=\frac{g^{\prime\prime}}{f^{\prime\prime}}.\frac{f^{\prime}}{g^{\prime}}.\frac{\tau^{\prime\prime}-\tau}{\tau^{\prime}-\tau}.\frac{[\pi\pi^{\prime}P^{\prime}]}{[\pi\pi^{\prime\prime}P^{\prime}]}.\delta^{\prime}
\end{aligned}
\]

Diese Formeln ergeben $\delta$ und $\delta^{\prime\prime}$ aus $\delta^{\prime}$ bis zur zweiten Ordnung einschließlich richtig, wenn $\tau^{\prime}$ in der Mitte zwischen $\tau$ und $\tau^{\prime\prime}$ liegt, sonst ausschließlich der zweiten Ordnung. Im letzten Fall kann man $\frac{f^{\prime}}{g^{\prime}}=1$ setzen, da der Unterschied nur von zweiter Ordnung ist. Im ersten Fall hingegen lohnt es sich
\[
f^{\prime}=g^{\prime}+\tfrac43(f+f^{\prime}+f^{\prime\prime})\quad\text{oder}\quad\frac{f^{\prime}}{g^{\prime}}=1+\tfrac43\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}
\]
zu setzen, was bald genauer bestimmt wird und um 1 Ordnung genauer ist. (Man sieht leicht, dass $f+f^{\prime}+f^{\prime\prime}$ gleich dem Flächeninhalt des Dreiecks zwischen den drei Positionen
\SourceLeaf{162}%
\expandafter\def\csname HistoricalNoteText10\endcsname{Abhandlung über die leichteste Methode u.\ s.\ w.\ S.\ 45.}%
$p$, $p^{\prime}$, $p^{\prime\prime}$ ist, nach einer bekannten Näherung also $=\frac34\times$ Flächeninhalt des Abschnitts zwischen der Sehne $pp^{\prime\prime}$ und dem Bogen.) Aus den obigen Formeln folgt ferner
\[
\frac{\delta^{\prime\prime}}{\delta}=\frac{[\pi\pi^{\prime}P^{\prime}]}{[\pi^{\prime}\pi^{\prime\prime}P^{\prime}]}.\frac{\tau^{\prime\prime}-\tau^{\prime}}{\tau^{\prime}-\tau}
\]
und wenn man für $\mathfrak{Z}$ die Ekliptik annimmt oder $B$, $B^{\prime}$, $B^{\prime\prime}=0$ setzt, geht dies über in
\[
\frac{\delta^{\prime\prime}}{\delta}=\frac{\operatorname{tang}\varbeta\sin(\lambda^{\prime}-L^{\prime})-\operatorname{tang}\varbeta^{\prime}\sin(\lambda-L^{\prime})}{\operatorname{tang}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-L^{\prime})-\operatorname{tang}\varbeta^{\prime\prime}\sin(\lambda^{\prime}-L^{\prime})}.\frac{\tau^{\prime\prime}-\tau^{\prime}}{\tau^{\prime}-\tau}
\]
also in die bekannte \textsc{Olbers}sche Formel\HistoricalNote{10}.

\begin{center}6.\end{center}
Nachdem wir aus den Formeln 2.\ 3.\ 4.\ bequeme Näherungen abgeleitet haben, gehen wir bei der ersten ähnlich vor. Bekanntlich gilt
\[
\begin{aligned}
\frac1r&=\frac1k(1-e\cos(v-\pi))\\
\frac1{r^{\prime}}&=\frac1k(1-e\cos(v^{\prime}-\pi))\\
\frac1{r^{\prime\prime}}&=\frac1k(1-e\cos(v^{\prime\prime}-\pi))
\end{aligned}
\]

Daraus folgt durch Multiplikation mit $\sin(v^{\prime\prime}-v^{\prime})$, $\sin(v-v^{\prime\prime})$, $\sin(v^{\prime}-v)$ und anschließende Addition
\[
\begin{aligned}
\frac{f+f^{\prime}+f^{\prime\prime}}{rr^{\prime}r^{\prime\prime}}&=\frac1k(\sin(v^{\prime\prime}-v^{\prime})+\sin(v-v^{\prime\prime})+\sin(v^{\prime}-v))\\
&=-\frac4k\sin\tfrac12(v^{\prime\prime}-v^{\prime})\sin\tfrac12(v-v^{\prime\prime})\sin\tfrac12(v^{\prime}-v)
\end{aligned}
\]
oder
\[
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}=-\frac{2r^{\prime}}k.\frac{\sin\tfrac12(v^{\prime\prime}-v^{\prime})\sin\tfrac12(v^{\prime}-v)}{\cos\tfrac12(v^{\prime\prime}-v)}
\]
Nach einem bekannten Lehrsatz der theoretischen Astronomie gilt
\[
\frac{\text{Überstrichene Fläche}}{\text{Mittlere Bewegung}}=\frac{a^{\frac32}.\BareRoot{k}}2
\]
Daraus folgt
\[
k=\frac{4gg^{\prime\prime}}{a^3(m^{\prime}-m)(m^{\prime\prime}-m^{\prime})}=\frac{4gg^{\prime\prime}}{A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}
\]
\SourceLeaf{163}%
\expandafter\def\csname HistoricalNoteText11\endcsname{Hier wird tatsächlich subtrahiert, da $[\pi P\pi^{\prime\prime}]$, $[\pi P^{\prime\prime}\pi^{\prime\prime}]$ dasselbe Vorzeichen haben. Bei den Koeffizienten von $Ff^{\prime\prime}-F^{\prime\prime}f$ in den Gleichungen 2.\ 3.\ 4.\ werden die Teile hingegen tatsächlich addiert. Eine eingehendere Untersuchung würde hier zu weit führen.}%
Also gilt
\[
\begin{aligned}
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}&=-\frac{A^3(M^{\prime}-M)(M^{\prime\prime}-M)}{2\cos^2\tfrac12(v^{\prime\prime}-v)}.\frac1{r^{\prime3}}.\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}\\&\quad.\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g}.\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime\prime}}\\
\frac{f+f^{\prime}+f^{\prime\prime}}{g^{\prime}}&=-\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g}.\frac{rr^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v)}{g^{\prime}}.\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime\prime}}\\&\quad.\frac{A^3(M^{\prime}-M)(M^{\prime\prime}-M)}{2r^{\prime3}}.\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}
\end{aligned}
\]
Man schließt daraus leicht, dass die Größen
\[
\frac1{\cos\tfrac12(v^{\prime\prime}-v)},\qquad\frac{r^{\prime}r^{\prime\prime}\sin\tfrac12(v^{\prime\prime}-v^{\prime})}{g},\qquad\frac{rr^{\prime}\sin\tfrac12(v^{\prime}-v)}{g^{\prime}}
\]
und, falls entweder $\tau^{\prime}$ in die Mitte zwischen $\tau$ und $\tau^{\prime\prime}$ fällt oder man die Abweichung der Bahn von $p$ von einem Kreis als Größe erster Ordnung betrachten kann, auch $\frac{r^{\prime}r^{\prime}}{rr^{\prime\prime}}$ von der Einheit nur um Größen zweiter Ordnung abweichen und man daher näherungsweise setzen darf
\[
\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}=-\frac{A^3}{2r^{\prime3}}(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})
\]
Entsprechend gilt näherungsweise
\[
\frac{F+F^{\prime}+F^{\prime\prime}}{F^{\prime}}=-\frac{A^3}{2R^{\prime3}}(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})
\]

Die letzte Größe lässt sich auf Wunsch auch genau berechnen, da alle dafür nötigen Größen gegeben sind. Beide Größen sind von zweiter Ordnung und bis zur vierten ausschließlich bestimmt. — Wir haben also
\[
\begin{aligned}
F^{\prime}(f+f^{\prime\prime})-(F+F^{\prime\prime})f^{\prime}&=F^{\prime}(f+f^{\prime}+f^{\prime\prime})-(F+F^{\prime}+F^{\prime\prime})f^{\prime}\\
&=F^{\prime}f^{\prime}\tfrac12A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})\left(\frac1{R^{\prime3}}-\frac1{r^{\prime3}}\right)
\end{aligned}
\]
Diese Größe ist von vierter Ordnung und bis zur sechsten ausschließlich bestimmt. In Gleichung 1 oben ist die linke Seite von fünfter Ordnung. Auf der rechten Seite ist das erste Glied von sechster oder siebter Ordnung, denn $Ff^{\prime\prime}-F^{\prime\prime}f$ ist von vierter oder fünfter Ordnung und $D[\pi P\pi^{\prime\prime}]-D^{\prime\prime}[\pi P^{\prime\prime}\pi^{\prime\prime}]$ ist von zweiter\HistoricalNote{11} Ordnung. Das zweite Glied ist von fünfter Ordnung. Wir lassen daher das erste weg und erhalten
\[
7)\qquad\frac{[\pi\pi^{\prime}\pi^{\prime\prime}]}{[\pi P^{\prime}\pi^{\prime\prime}]}.\frac2{A^3(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}=\left(\frac1{R^{\prime3}}-\frac1{r^{\prime3}}\right)\frac R{\delta^{\prime}}
\]
\SourceLeaf{164}%
mit einer Genauigkeit bis ausschließlich zur zweiten Ordnung, wenn $\tau^{\prime}$ in die Mitte zwischen $\tau$ und $\tau^{\prime\prime}$ fällt. Sonst ist der Fehler nur von erster Ordnung. Diese Formel erhält die folgende Gestalt, wenn wir für $\mathfrak{Z}$ die Ekliptik nehmen. Sie ist der wichtigste Teil der ganzen Methode und ihre erste Grundlage.
\[
\begin{aligned}
\left\{1-\left(\frac{R^{\prime}}{r^{\prime}}\right)^3\right\}.\frac{R^{\prime}}{\delta^{\prime}}&=\frac2{A^3.(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})}\\
&\quad.\frac{\operatorname{tg}\varbeta^{\prime}\sin(\lambda^{\prime\prime}-\lambda)-\operatorname{tg}\varbeta\sin(\lambda^{\prime\prime}-\lambda^{\prime})-\operatorname{tg}\varbeta^{\prime\prime}\sin(\lambda^{\prime}-\lambda)}{\operatorname{tg}\varbeta\sin(L^{\prime}-\lambda^{\prime\prime})-\operatorname{tg}\varbeta^{\prime\prime}\sin(L^{\prime}-\lambda)}
\end{aligned}
\]
$L^{\prime}$ ist die Länge der Sonne $+180^{0}$.

Da die rechte Seite gegeben ist, sieht man, dass sich durch die Verbindung dieser Gleichung mit der folgenden
\[
\frac{\frac{R^{\prime}}{\delta^{\prime}}}{\frac{R^{\prime}}{r^{\prime}}}=\BareRoot{(1+\operatorname{tang}\varbeta^{\prime2}+\frac{R^{\prime}R^{\prime}}{\delta^{\prime}\delta^{\prime}}+2\frac{R^{\prime}}{\delta^{\prime}}\cos(\lambda^{\prime}-L^{\prime}))}
\]
$r^{\prime}$ leicht finden lässt. Die indirekte Methode ist hier bei Weitem die bequemste. Mit wenigen Versuchen, für die sich leicht zweckmäßige Regeln angeben lassen, kommt man sehr schnell zum Ziel. Dabei erkennt man auch stets, ob es mehr als einen Wert für $r^{\prime}$ und somit mehr als eine Bahn gibt, die die Beobachtungen darstellt. Das kann allerdings gelegentlich vorkommen. —

Weiter ist zu beachten, dass man die Längen hierbei eigentlich von einem festen Punkt statt von den beweglichen Äquinoktialpunkten aus zählen muss. Bei der Anwendung ist der Unterschied jedoch ohne Bedeutung. Drückt man die Zeit in Tagen aus, so gilt
\[
\log(M^{\prime}-M)(M^{\prime\prime}-M^{\prime})=\log(\tau^{\prime}-\tau)+\log(\tau^{\prime\prime}-\tau^{\prime})+6.4711352(-10)
\]
($M$ usw. müssen nämlich in Teilen des Radius statt in Grad ausgedrückt werden.)

Hat man $\delta^{\prime}$ und $r^{\prime}$, so lässt sich auch $\frac{f+f^{\prime}+f^{\prime\prime}}{f^{\prime}}$ bestimmen und damit auch $\delta$ und $\delta^{\prime\prime}$. Aus der Betrachtung der Formel 7) lassen sich noch weitere interessante Folgerungen ableiten, die hier übergangen werden müssen.

\begin{center}Zweiter Schritt.\\\emph{Näherungsweise Bestimmung der Bahnelemente.}\end{center}
\begin{center}7.\end{center}
Die mittlere Beobachtung zur Zeit $\tau^{\prime}$ lassen wir nun ganz weg. An ihrer Stelle verwenden wir die Abstände $\delta$, $\delta^{\prime\prime}$, die im vorigen Schritt näherungsweise be%
\SourceLeaf{165}%
stimmt wurden. Daraus lassen sich nun offensichtlich die heliozentrischen Längen, Breiten und Abstände ableiten und daraus wiederum die Länge des $\AscendingNode$, die Neigung der Bahn und die Längen in der Bahn. Es bleibt also noch die Aufgabe,
\begin{center}\begin{tabular}{ll}
Aus zwei Längen in der Bahn $\quad.\quad.$&$v,\ v^{\prime\prime}$\\
\quad den Abständen von der Sonne $\quad.$&$r,\ r^{\prime\prime}$\\
\quad den zugehörigen Zeiten $\quad.\quad.\quad.$&$\tau,\ \tau^{\prime\prime}$
\end{tabular}\end{center}
die übrigen Elemente zu bestimmen, nämlich $a$, $e$, $\pi$ und die Epoche. Da die Beziehungen dieser Größen zu den gegebenen Größen transzendent sind, muss man wieder auf indirekte Methoden zurückgreifen. Wir betrachten hier drei davon.

\par\medskip\emph{Erste Methode.}\par
Wenn $\pi$ als gegeben vorausgesetzt wird.

Man setze
\[
\frac{r^{\prime\prime}+r}{r^{\prime\prime}-r}\operatorname{tang}\tfrac12(v^{\prime\prime}-v)=\operatorname{tang}\zeta
\]
so ist
\[
e=\frac{\cos\zeta}{\cos\tfrac12(v^{\prime\prime}-v)\cos[\pi-\tfrac12(v+v^{\prime\prime})-\zeta]}
\]
Am besten berechnet man $k$ anschließend auf zwei Arten
\[
k=r[1-e\cos(v-\pi)]=r^{\prime\prime}[1-e\cos(v^{\prime\prime}-\pi)]
\]
Das dient zugleich zur Kontrolle der Rechnung. Setzt man $e=\sin\varphi$, so ist $a=\frac{k}{\cos\varphi^2}$. Aus den wahren Anomalien lassen sich dann die exzentrischen und mittleren Anomalien und Längen mit den üblichen Methoden oder bequemer mit indirekten Methoden berechnen. Daraus und aus der durch $a$ gegebenen mittleren Bewegung erhält man zwei Bestimmungen der mittleren Länge für eine beliebige Epoche. Stimmen beide überein, so hat man den richtigen Wert von $\pi$ gefunden. Andernfalls muss man die Rechnung mit einem etwas veränderten Wert von $\pi$ wiederholen und den wahren Wert durch Interpolation bestimmen. ‘Dabei empfiehlt es sich, die übrigen Elemente \emph{nicht} durch Interpolation zu bestimmen, sondern sie aus den korrigierten Werten von $\pi$ neu zu berechnen und erst aufzuhören, wenn die beiden Werte für die Epoche vollkommen übereinstimmen.’
\SourceLeaf{166}%
\par\medskip\emph{Zweite Methode.}\par
Wenn $e$ vorausgesetzt wird.

Die Rechnung ist genau dieselbe. Da man hier jedoch $\pi$ aus der Gleichung
\[
\cos[\pi-\tfrac12(v+v^{\prime\prime})-\zeta]=\frac{\cos\zeta}{e\cos\tfrac12(v^{\prime\prime}-v)}
\]
bestimmen muss, braucht man bereits eine ungefähre Kenntnis des wahren Werts, weil dem Kosinus zwei verschiedene Werte entsprechen.

Methode I ist II vorzuziehen. Beide Methoden sind überhaupt nur dann zweckmäßig, wenn der durchlaufene Bogen schon sehr groß ist und man die Elemente schon beinahe kennt. Für die ersten Näherungen aus einer kurzen Beobachtungsreihe verwendet man stets die folgende Methode.

\Needspace{6\baselineskip}\par\medskip\emph{Dritte Methode.}\par
Wenn $k$ vorausgesetzt wird.

Man hat hier
\[
\begin{aligned}
\frac{\frac1{r^{\prime\prime}}-\frac1r}{2\sin\tfrac12(v^{\prime\prime}-v)}&=\frac ek\sin(\tfrac12(v+v^{\prime\prime})-\pi)\\
\frac{\frac2k-\frac1{r^{\prime\prime}}-\frac1r}{2\cos\tfrac12(v^{\prime\prime}-v)}&=\frac ek\cos(\tfrac12(v+v^{\prime\prime})-\pi)
\end{aligned}
\]
Durch Division erhält man also $\operatorname{tang}[\tfrac12(v+v^{\prime\prime})-\pi]$, daraus $\pi$ und dann aus einer der beiden Gleichungen $e$. Alles Weitere geschieht genau wie bei den vorhergehenden Methoden.

Der Vorteil der dritten Methode liegt darin, dass man für $k$ sofort einen sehr guten Näherungswert finden kann, wenn der Bogen $v^{\prime\prime}-v$ nicht zu groß ist. Für den Ausschnitt zwischen den beiden Radiusvektoren gilt nämlich
\[
g^{\prime}=\frac{a^{\frac32}\BareRoot{k}}2(m^{\prime\prime}-m)=\tfrac12A^{\frac32}(M^{\prime\prime}-M)\BareRoot{k}
\]
Nun ist $2g^{\prime}=\int rr\,\mathrm{d}w$ von $w=v$ bis $w=v^{\prime\prime}$.

Nach der bekannten Formel von \textsc{Cotes} zur näherungsweisen Integration ist nun $\int\varphi w.\mathrm{d}w$ von $w=v$ bis $w=v^{\prime\prime}$
\[
=(\tfrac12\varphi v+\tfrac12\varphi v^{\prime\prime})(v^{\prime\prime}-v)
\]
\SourceLeaf{167}%
und noch genauer
\[
=(\tfrac16\varphi v+\tfrac23\varphi\tfrac12(v+v^{\prime\prime})+\tfrac16\varphi v^{\prime\prime})(v^{\prime\prime}-v)
\]
noch genauer
\[
=(\tfrac18\varphi v+\tfrac38\varphi(\tfrac23v+\tfrac13v^{\prime\prime})+\tfrac38\varphi(\tfrac13v+\tfrac23v^{\prime\prime})+\tfrac18\varphi v^{\prime\prime})(v^{\prime\prime}-v)\quad\text{usw.}
\]
Es reicht jedoch immer aus, bei den ersten beiden Formeln zu bleiben.

Nach der ersten hat man also
\[
2g^{\prime}=\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})(v^{\prime\prime}-v)\quad\text{und}\quad\BareRoot{k}=\frac{\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})}{A^{\frac32}}.\frac{v^{\prime\prime}-v}{M^{\prime\prime}-M}
\]
Gewöhnlich setzt man $A$ $=1$. Drückt man $v^{\prime\prime}-v$ und $M^{\prime\prime}-M$ in Bogensekunden aus, so ist $\log(M^{\prime\prime}-M)=\log(\tau^{\prime\prime}-\tau)+3.5500073$. Zur Abkürzung der Rechnung setzt man $\frac{r^{\prime}}r=\operatorname{tang}(45^{0}\pm\psi)$, woraus $\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})=\frac1{\cos2\psi}$ folgt.

Für die zweite Integrationsformel setzt man den Radiusvektor, der zur Länge $\tfrac12(v^{\prime\prime}+v)$ gehört, $=r^*$. Dann ist
\[
\frac1{r^*}=\tfrac12\left(\frac1r+\frac1{r^{\prime\prime}}\right)+\left[\tfrac12\left(\frac1r+\frac1{r^{\prime\prime}}\right)-\frac1k\right]\frac{2\sin\tfrac14(v^{\prime\prime}-v)^2}{\cos\tfrac12(v^{\prime\prime}-v)}
\]
Daraus kann man $r^*$ mithilfe des ersten Werts von $k$ bestimmen. Dann gilt
\[
2g^{\prime}=\tfrac16(rr+r^{\prime\prime}r^{\prime\prime})+\tfrac23r^*r^*
\]
und der neue Wert von $k$ ist damit
\[
=k\left\{1+\frac{\tfrac23(r^*r^*-\tfrac12(rr+r^{\prime\prime}r^{\prime\prime}))}{rr+r^{\prime\prime}r^{\prime\prime}}\right\}^2
\]

In der Praxis ist es gewöhnlich genau genug und bequemer, den Logarithmus des neuen Werts von $k$ zu bestimmen, indem man den Logarithmus des ersten Werts um $\tfrac43\log\frac{r^*r^*}{\tfrac12(rr+r^{\prime\prime}r^{\prime\prime})}$ erhöht. Bestimmt man mit diesem neuen Wert von $k$ den Wert von $\frac1{r^*}$ nach der obigen Formel nochmals genauer und korrigiert dann den Wert von $k$ erneut, so stimmen die beiden zuletzt erhaltenen Bestimmungen der Epoche fast immer so gut überein, dass überhaupt keine neue Annahme nötig ist. Bei $\Ceres$ und $\Pallas$ stimmten sie, obwohl $\tau^{\prime\prime}-\tau$ 41 und 42 Tage betrug, immer bis auf ein paar Hundertstelsekunden überein.
\SourceLeaf{168}%
\begin{center}\emph{Verbesserungsverfahren.}\end{center}
\begin{center}8.\end{center}
Berechnet man aus den mit den vorhergehenden Methoden gefundenen Näherungswerten der Elemente die Position zur Zeit $\tau^{\prime}$ und stimmt diese mit der Beobachtung überein, so ist die Arbeit abgeschlossen. Die Übereinstimmung wird gewöhnlich sehr gut sein (bei meinen Rechnungen betrug der Unterschied oft nur wenige Bogensekunden), aber selten vollkommen. Das liegt zum einen daran, dass die zugrunde gelegten Annahmen zum Teil nur näherungsweise gelten, zum anderen \emph{daran, dass selbst die dabei verwendeten Positionen der Sonne keiner Ellipse folgen, sondern die kleinen Störungen mit einschließen}. Man könnte zwar die Werte der oben weggelassenen kleinen Größen höherer Ordnung aus den genäherten Elementen sehr genau bestimmen und damit die obigen Formeln und die Werte von $\delta$, $\delta^{\prime\prime}$ verbessern. Ich meine jedoch, dass diese Rechnung viel mühsamer wäre als eine der folgenden Methoden.

Das einfachste Verfahren für eine erste Verbesserung ist das folgende. Darauf kam ich erst bei der Arbeit an $\Pallas$ und wandte es dabei mit größtem Erfolg an, da die Zeitabstände noch kurz waren.

Angenommen, für die genäherten Elemente, \emph{die auf die oben beschriebene Weise gefunden wurden}, sei die berechnete Position zur Zeit $\tau$ in der Länge $=\lambda^{\prime}+\mathfrak{L}$ und in der Breite $=\varbeta^{\prime}+\mathfrak{B}$, während die beobachteten Werte $\lambda^{\prime}$ und $\varbeta^{\prime}$ sind. Alle kleinen Ungenauigkeiten in den Annahmen verschwören sich also, sodass die Länge um $\mathfrak{L}$ und die Breite um $\mathfrak{B}$ zu groß ausfällt. Dann berechnet man die Bahn ganz von neuem und \emph{auf genau dieselbe Weise}, indem man die Beobachtungen
\[
\begin{array}{ccc}
\lambda,&\lambda^{\prime}-\mathfrak{L},&\lambda^{\prime\prime}\\
\varbeta,&\varbeta^{\prime}-\mathfrak{B},&\varbeta^{\prime\prime}
\end{array}
\]
zugrunde legt. Die aus den neuen Elementen berechnete Position wird sich dann von $\lambda^{\prime}$, $\varbeta^{\prime}$ so wenig unterscheiden (nach meiner Erfahrung nur um Bruchteile einer Bogensekunde), dass keine weitere Verbesserung nötig ist.

\begin{center}9.\end{center}
Das eben beschriebene Verfahren gilt nur, wenn man die Bahnbestimmung auf \emph{dieselben} Beobachtungen stützen will, die man für die erste An%
\SourceLeaf{169}%
\expandafter\def\csname HistoricalNoteText12\endcsname{Siehe \textit{Theoria motus corporum coelest.}, Art.\ 83.}%
näherung verwendet hat. Will man aber danach die Elemente anhand ganz oder teilweise anderer Beobachtungen verbessern, so habe ich nach verschiedenen anderen Versuchen die folgenden beiden Methoden am brauchbarsten gefunden.

I. Man berechnet aus den zwei äußeren geozentrischen Positionen die heliozentrischen Positionen nach 3 Hypothesen. Zuerst setzt man die genäherten Abstände für diese Beobachtungen voraus. Dann ändert man zunächst den einen und danach den anderen Abstand ein wenig. Mit den unter den 3 Hypothesen gefundenen Elementen berechnet man jeweils die Position für die mittlere Beobachtung und vergleicht sie mit der beobachteten Position. Durch Interpolation erhält man dann die korrigierten Abstände und auf Wunsch auch die korrigierten Elemente. Es ist jedoch besser, die Mühe auf sich zu nehmen, die Elemente gesondert aus den neuen Abständen zu berechnen, besonders wenn sich die Elemente noch sehr stark ändern.

II\textsuperscript{a}. Man geht genau so vor, verwendet aber anstelle der genäherten Abstände für die äußeren Beobachtungen die genäherten Bestimmungen der Neigung und des $\AscendingNode$ und ändert jede von beiden ein wenig.

II\textsuperscript{b}. Man berechnet aus allen drei geozentrischen Positionen die heliozentrischen, teils mit den genäherten, teils mit etwas veränderten Bestimmungen der Neigung und des $\AscendingNode$. Aus den zwei äußeren heliozentrischen Positionen berechnet man die Elemente und aus diesen die mittlere heliozentrische Position. Diese vergleicht man mit der Position, die man aus der beobachteten geozentrischen Position abgeleitet hat. Dann bestimmt man durch Interpolation die verbesserte Neigung und den verbesserten $\AscendingNode$ usw.

In II\textsuperscript{b} könnte man auch mit bekannten Formeln aus den \emph{drei heliozentrischen} Positionen die Ellipse bestimmen, ohne die Zeiten heranzuziehen. Aus den Abmessungen der Ellipse ließen sich dann die 2 Zeitabstände berechnen und mit den wahren vergleichen. Anschließend könnte man wie zuvor die korrigierte Neigung und den korrigierten $\AscendingNode$ durch Interpolation bestimmen. Nach meiner Erfahrung musste ich dieses Verfahren jedoch verwerfen. Auf diesem Weg würde man erst nach wiederholten Rechenschritten mit weit größerer Mühe zu einer genauen Darstellung der Beobachtungen gelangen. Die Gründe dafür hier im Einzelnen zu untersuchen, würde zu weit führen\HistoricalNote{12}. Ich bemerke daher nur, dass man auf diese Weise die zweiten Dif%
\SourceLeaf{170}%
ferenziale wieder einführt, die man gerade durch die in den Artikeln 5.\ und 6.\ verwendeten Kunstgriffe beseitigt hat. Diese empfindlichen zweiten Differenziale können durch eine geringe Änderung der Neigung und des $\AscendingNode$ \emph{ganz enorm} entstellt werden, besonders wenn die Exzentrizität gering ist. Schon eine Änderung um ein paar Bogenminuten beim $\AscendingNode$ oder bei der Neigung kann leicht eine Ellipse hervorbringen, die mit der vorherigen fast keine Ähnlichkeit mehr hat. Der Interpolation kann man dann verständlicherweise nicht mehr trauen. Bei unseren Methoden tritt das nicht ein, da sie stets auf nur zwei Beobachtungen beruhen. \emph{Sapienti sat.} — Nach meinen wiederholten Erfahrungen halte ich Methode I für die zweckmäßigste und allgemeinste.

Alle diese Methoden gelten nur, solange der Bogen noch mäßig groß ist. Liegen bereits Beobachtungen aus 1 oder mehreren Jahren vor, so braucht man wieder andere Methoden, auf die ich hier nicht ausführlich eingehen kann. In diesem Fall ist es im Allgemeinen nicht ratsam, die Elemente aus drei vollständigen Beobachtungen zu bestimmen. Weit angemessener ist es, vier Längen und zwei Breiten zu verwenden. — Umfassen die Beobachtungen schon \emph{mehrere} Jahre und sind die Elemente bereits \emph{bis auf Kleinigkeiten} bestimmt, so halte ich Differentialkorrekturen für das beste Mittel. Dabei kann man eine beliebige Zahl von Beobachtungen zugrunde legen.
\begin{center}\rule{2.65cm}{0.4pt}\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{171}%
\pdfbookmark[1]{Tafel zur Mittagskorrektur}{de-mittags1811}
\fancyhead[L]{\small TAFEL ZUR MITTAGSKORREKTUR}
\begin{center}
{\small TAFEL ZUR MITTAGSKORREKTUR.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben von Freiherrn \textsc{von Zach}. April 1811.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, im März 1811,\end{flushright}
Die schönen Tafeln zur Mittagskorrektur, die Herr \textsc{von Zach} im \emph{Januarheft der Monatl.\ Corresp.} mitgeteilt hat, veranlassen mich, Ihnen hier ähnliche Tafeln mitzuteilen, die ich schon vor einiger Zeit für meinen eigenen Gebrauch berechnet hatte. Ich selbst hatte meine Tafeln nur in Abständen von 5 Minuten und für halbe Zeitabstände von 0 bis 3 Stunden berechnet, da ich sehr selten korrespondierende Höhen in größeren Zeitabständen beobachte. Doch ein geschickter Hörer von mir, Herr \textsc{Gerling}, der sich mit gutem Erfolg mit Astronomie beschäftigt, hat sie mit großer Sorgfalt auf das Zehnfache erweitert. Herr v.\ \textsc{Zach} scheint seinen Hilfswinkel eingeführt zu haben, weil sich die Logarithmen ihrer Tangenten, die man eigentlich allein braucht, oder vielmehr der Logarithmus der Tangente des einen Winkels bei einem halben Zeitabstand von 6 Stunden zu stark ändert. Betrachtet man jedoch nur die häufigsten Fälle, lassen sich die Tafeln noch leichter handhaben, wenn man die Hilfswinkel weglässt und statt der Länge der Sonne lieber ihre Deklination und deren Änderung beibehält, da diese ebenso leicht den Ephemeriden zu entnehmen sind wie jene. Ich gehe daher folgendermaßen vor.
\SourceLeaf{172}%

Es sei
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[$\delta$] die Deklination der Sonne am Mittag,
\item[$\mu$] ihre doppelte tägliche Änderung, also die Änderung vom vorhergehenden bis zum folgenden Tag, positiv oder negativ gerechnet, je nachdem, ob sich die Sonne von Süden nach Norden oder von Norden nach Süden bewegt,
\item[$\varphi$] die Polhöhe,
\item[$h$] der halbe Zeitabstand (gemessen in wahrer Sonnenzeit).
\end{list}
Dann ist bekanntlich die Mittagskorrektur in wahrer Sonnenzeit
\[
-\mu\operatorname{tang}\varphi\frac h{15.48^{\mathrm{st.}}\sin15h}+\mu\operatorname{tang}\delta\frac h{15.48^{\mathrm{st.}}\operatorname{tang}15h}
\]
Ich setze nun
\[
\frac h{720^{\mathrm{st.}}\sin15h}=A,\qquad\frac h{720^{\mathrm{st.}}\operatorname{tang}15h}=B
\]
und nehme in meine Tafeln nur $\log A$ und $\log B$ für das Argument $h$ auf. Damit ergibt sich für die Mittagskorrektur
\[
-A\mu\operatorname{tang}\varphi+B\mu\operatorname{tang}\delta
\]

Drei Dinge sind dabei noch zu beachten.

1) Man könnte sich wundern, dass ich die Änderung über 48 Stunden einführe. Eigentlich muss man die Änderung über 24 Stunden als Mittelwert aus der Änderung seit dem vorigen Mittag und der Änderung bis zum folgenden Mittag bestimmen. Meine Methode erspart also die Division durch 2.

2) Die Mittagskorrektur ergibt sich in wahrer Sonnenzeit. Läuft die Uhr nach mittlerer Zeit, kann man diese Korrektur bedenkenlos übernehmen. Läuft sie aber nach Sternzeit, muss man die Mittagskorrektur zuerst in Sternzeit umrechnen. Es genügt, sie mit $\frac{366}{365}$ zu multiplizieren oder die Konstante 0.0012 zu $\log A$ und zu $\log B$ zu addieren.

3) Für eine bestimmte Polhöhe könnte man auch gleich $\log A+\log\operatorname{tang}\varphi$ in die Tafel eintragen und sich so eine Addition sparen.

Hier noch ein Beispiel.

Am 20. März beobachtete ich einige korrespondierende Sonnenhöhen, bei denen der halbe Zeitabstand im Mittel $1^{\mathrm{st.}}\ 43^{\prime}$ war.
\SourceLeaf{173}%

Hier gilt
\[
\mu=+2739^{\prime\prime};\qquad\delta=-7^{0}\ 26^{\prime}\ 4^{\prime\prime};\qquad\varphi=51^{0}\ 31^{\prime}\ 54^{\prime\prime}
\]
Daraus folgt
\begin{center}
\begin{tabular}{lr@{\qquad\qquad}lr}
$\log\mathrm{const.}$ & $0.0012$ & $\log\mathrm{const.}$ & $0.0012$\\
$\log A$ & $7.7394\,\mathrm n$ & $\log B$ & $7.6940$\\
$\log\mu$ & $3.4376$ & $\log\mu$ & $3.4376$\\
$\log\operatorname{tang}\varphi$ & $0.0999$ & $\log\operatorname{tang}\delta$ & $9.1156\,\mathrm n$\\\cline{2-2}\cline{4-4}
& $1.2781\,\mathrm n$ & & $0.2484\,\mathrm n$\\
Zahl & $-18^{\prime\prime}97$ & & $-1^{\prime\prime}77$\\
\end{tabular}
\end{center}
Die Mittagskorrektur beträgt also $-20^{\prime\prime}74$.

Bei den Tafeln von Herrn \textsc{von Zach} muss man 11-mal nachschlagen, bei meinen nur 7-mal. Sieht man $\log\operatorname{tang}\varphi$ als gegeben an, sind es bei seinen Tafeln 10 Nachschläge, bei meinen 6.
\clearpage\SourceLeaf{174}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{6pt}\fbox{\begin{minipage}{.83\linewidth}\centering
\emph{Tafel zur Mittagskorrektur.}\par\medskip
Argument: Halber Zeitabstand.\par\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}

\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{175}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{6pt}\fbox{\begin{minipage}{.83\linewidth}\centering
\emph{Tafel zur Mittagskorrektur.}\par\medskip
Argument: Halber Zeitabstand.\par\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
%

\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{176}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{6pt}\fbox{\begin{minipage}{.83\linewidth}\centering
\emph{Tafel zur Mittagskorrektur.}\par\medskip
Argument: Halber Zeitabstand.\par\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
%

\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{177}%
\pdfbookmark[1]{Tafel für die Sonnenkoordinaten}{de-sonnen1812}
\fancyhead[L]{\small TAFEL FÜR DIE SONNENKOORDINATEN}
\begin{center}
{\small TAFEL FÜR DIE SONNENKOORDINATEN.\par}
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde,\par
herausgegeben von Freiherr \textsc{von Zach}. Januar 1812.\par}
\medskip\hrule
\end{center}\medskip
Die Methode, die geozentrischen Positionen der Himmelskörper durch \emph{unmittelbaren} Bezug auf den Äquator mithilfe dreier rechtwinkliger Koordinaten zu berechnen, habe ich erstmals 1804 vorgeschlagen und später in der \emph{Theoria motus corporum coelestium} vervollkommnet. Sie erleichtert die Arbeit in allen Fällen, in denen \emph{viele} Positionen zu berechnen sind, so sehr, dass sie bei sachkundigen Astronomen Anklang gefunden hat und bereits vielfach angewandt wird. \emph{Viele} geozentrische Positionen sind in zweierlei Fällen zu berechnen. Entweder will man viele Beobachtungen eines Himmelskörpers aus einem mäßig langen Zeitraum mit den Elementen vergleichen, um deren mittleren Fehler so genau wie möglich zu bestimmen, oder man will die geozentrische Bewegung eines Himmelskörpers im Voraus berechnen, um die Beobachtungen zu erleichtern oder um andere Zwecke zu verfolgen. Im zweiten Fall ist keine sehr hohe Genauigkeit nötig. Man will keine Bogensekunden verbürgen, kann es vielleicht auch gar nicht und begnügt sich mit ganzen Bogenminuten. Gerade hier kann eine Hilfstafel die Arbeit mit der Methode noch erheblich erleichtern. Vernachlässigt man, wie es \emph{hier} zulässig ist, die Störungen der Sonnenlänge und des Abstands der Sonne von der Erde und legt zunächst für die Exzentrizität der Erdbahn, die Länge des Perigäums und die Schiefe der Ekliptik
\SourceLeaf{178}%
bestimmte Werte zugrunde, so hängen die drei Koordinaten der Sonne nur von der mittleren Sonnenlänge ab und lassen sich daher leicht in einer Tafel zusammenstellen. Eine solche Tafel habe ich bereits vor mehreren Jahren für meinen eigenen Gebrauch berechnet. Dabei legte ich die Elemente der Sonnenbahn für 1800 zugrunde und ließ die mittlere Sonnenlänge der Einfachheit halber um jeweils einen Dezimalgrad zunehmen. Es musste dann nur noch eine Tafel für die Epochen des Arguments zu Beginn jedes Jahres und für seine Änderung an einzelnen Tagen usw. hinzukommen. Damit war die Tafel für eine Reihe von Jahren hinreichend genau, solange die Argumente der Sonnenbahn von denen des Jahres 1800 noch nicht allzu stark abwichen. Um die Tafel auch für weiter entfernte Zeiten verwenden zu können, berechnete ich zusätzlich eine Tafel der säkularen Änderungen der Koordinaten, die durch die säkularen Änderungen der Elemente der Sonnenbahn hervorgerufen werden. Auf diese Weise konnte meine Tafel über mehrere Jahrhunderte hinweg verwendet werden.

Die einfachsten Methoden bieten sich nicht immer zuerst an, und so war es auch hier. Hätte ich die Argumente der Tafel jeweils um die mittlere tägliche Bewegung der Sonne statt um einen Dezimalgrad zunehmen lassen, so wäre die Tafel dadurch noch wesentlich leichter zu benutzen gewesen. Die \emph{unmittelbar} in der Tafel angegebenen Koordinaten hätten dann (von den säkularen Änderungen abgesehen) in jedem gegebenen Jahr jeweils für ein bestimmtes Datum und \emph{alle für dieselbe Stunde} gegolten. Damit wären die Vorrechnungen zur Bestimmung der Argumente fast ganz entfallen. Ich veranlasste daher den geschickten Herrn \textsc{Wachter}, die Tafel nach diesem Prinzip ganz neu zu berechnen. Da das Jahr 1800 nun immer weiter zurückliegt, riet ich außerdem, lieber die Elemente für 1820 zugrunde zu legen, damit man die Tafel der säkularen Änderungen vorerst für eine Reihe von Jahren (etwa von 1810 bis 1830) überhaupt nicht berücksichtigen müsste. Die Argumente der Tafel schreiten also in Schritten von $59^{\prime}\ 8^{\prime\prime}33$ fort. Sie sind aber (der leichteren Berechnung wegen) so gewählt, dass sie nicht bei 0 beginnen, sondern dass die Länge des Perihels selbst eines ihrer Glieder ist. Diese von Herrn \textsc{Wachter} mit großer Sorgfalt berechnete Tafel mache ich hier bekannt und glaube, damit den Astronomen bei ihren Berechnungen einen Dienst zu erweisen. Mir bleibt nur noch, einige Worte zu ihrem Gebrauch hinzuzufügen.
\SourceLeaf{179}%

Tafel I gibt die Epoche an, also die Stunden usw. nach dem Pariser Meridian, für die Tafel II bei dem als Argument angegebenen Datum gilt. Man muss also die Epochen der ersten Tafel zu $0^{\mathrm h}$ des jeweiligen Datums addieren (nur in den Jahren 1792, 1793, 1796 und 1797 wird aus der Addition eine Subtraktion), um die Zeitpunkte zu erhalten, für die Tafel II unmittelbar gilt. Bei der Berechnung von Ephemeriden für Planeten und Kometen ist es ziemlich gleichgültig, welche Stunden man wählt. Man kann es daher stets so einrichten, dass man Tafel II unmittelbar ohne Interpolation verwenden kann. Oder man wählt, um wenigstens \emph{bequem} interpolieren zu können, Zeiten, die um $\frac12$, $\frac13$ oder $\frac14$ Tag von denen abweichen, für die die Tafel unmittelbar gilt.

Will man dagegen die Sonnenkoordinaten für eine vorgegebene Stunde bestimmen, zieht man zunächst den in der Epochentafel angegebenen Betrag ab (in den Jahren 1792, 1793, 1796 und 1797 wird daraus also eine Addition) und geht mit dem Rest in Tafel II ein.

\emph{Beispiel.} Gesucht sind die Sonnenkoordinaten für 1811 April 11 um $7^{\mathrm h}47^{\mathrm m}18^{\mathrm s}$ mittlerer Pariser Zeit (die um die Aberration korrigierte Zeit der ersten Beobachtung des Kometen durch Herrn \textsc{von Zach}). Man erhält also
\begin{center}
\begin{tabular}{lr}
& April $11.\ 7^{\mathrm h}\ 47^{\mathrm m}18^{\mathrm s}=$ April $11.3245$\\
Epoche für 1811 & $.\quad.\quad.\quad1\quad5\quad7\quad26\quad.\quad.\quad.\quad.\quad.\quad.\quad1.2135$\\\cline{2-2}
& April $10\quad2\quad39\quad52=$ April $10.1110$
\end{tabular}
\end{center}
Damit ergibt die Tafel von Herrn \textsc{Wachter}
\[
x=+9362.5,\qquad y=+3299.4,\qquad z=+1432.1
\]

Die Vorzeichen in Tafel III für die säkularen Änderungen der Koordinaten sind algebraisch zu verstehen. Sie beziehen sich auf die Werte mit ihrem Vorzeichen, nicht auf deren Beträge. Für ein Jahr \emph{nach} 1820 vergrößert die säkulare Änderung also den Betrag eines negativen $x$. Will man dies in unserem Beispiel berücksichtigen, so muss man noch die mit $-\frac9{100}$ multiplizierte säkulare Änderung addieren. Das ergibt
\[
\mathrm dx=+0.5,\qquad\mathrm dy=-0.1,\qquad\mathrm dz=-0.1
\]
folglich
\[
x=+9363.0,\qquad y=+3299.3,\qquad z=+1432.0
\]
\SourceLeaf{180}%

Die Tafel gibt übrigens alle Werte für die mittlere Entfernung der Erde von der Sonne $=10000$ an, in der üblichen Schreibweise also
\[
x=+0.93630,\qquad y=+0.32993,\qquad z=+0.14320
\]
Herr \textsc{von Lindenau} hat berechnet
\[
x=+0.936308,\qquad y=+0.329822,\qquad z=+0.143148
\]

Offenbar kann man für mehr als vier Dezimalstellen nicht einstehen. Es wäre überflüssig gewesen, Tafel II mit mehr Dezimalstellen anzugeben, da die periodischen Störungen sogar die vierte Dezimalstelle um eine oder zwei Einheiten verändern können. Für den \emph{Zweck}, für den die Tafel bestimmt ist, reicht diese Genauigkeit jedoch vollkommen aus. Für Fälle, in denen es auf Bogensekunden ankommt, kann und soll die Tafel nicht gelten.
\clearpage
\SourceLeaf{181}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}{.96\linewidth}\centering
\emph{Tafel für die Koordinaten der Sonne.}

\medskip
Tafel I. Die Epochen.

\medskip
\begingroup\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{3pt}
\endgroup
\end{minipage}}}\endgroup
\end{center}
\clearpage
\SourceLeaf{185}%
\begin{center}
Tafel III.

\medskip\emph{Die säkularen Änderungen der Sonnenkoordinaten.}\medskip

%
\end{center}
\begin{center}\rule{0.18\linewidth}{0.4pt}\end{center}
\clearpage
\endgroup
%
\begingroup
\interfootnotelinepenalty=10000\relax
\linespread{0.94}\selectfont
\clearpage\SourceLeaf{186}%
\pdfbookmark[1]{Neue Aussicht auf eine Erweiterung des Gebiets der Astronomie}{de-aussicht1813}
\fancyhead[L]{\small NEUE AUSSICHT FÜR DIE ASTRONOMIE}
\begin{center}
{\small NEUE AUSSICHT AUF EINE ERWEITERUNG\par
DES GEBIETS DER ASTRONOMIE.\par}
\medskip\hrule\medskip
{\small Neues Göttingisches Taschenbuch zum Nutzen und Vergnügen für das Jahr 1813.\par
Göttingen, bei Heinrich Dieterich.\par}
\medskip\hrule
\end{center}\medskip
So weit die Geschichte zurückreicht, war die Erde stets ein unruhiger Schauplatz feindseliger Leidenschaften. Ein Volk verdrängt das andere, um früher oder später selbst wieder einem anderen Platz zu machen. Ein Reich erhebt sich auf den Trümmern eines anderen. Vergänglichkeit ist das Los aller menschlichen Schöpfungen, an deren Segen oder Fluch die Generationen teilhaben, die der Strom der Zeit gerade an ihnen vorüberführt. Dieser ewige Wechsel aller Dinge auf der Erde ist demütigend und bedrückend. Erhebend und aufheiternd ist dagegen der Anblick, wie der menschliche Geist auf dem Gebiet der Wahrheit unablässig voranschreitet, und nirgends mehr als in der erhabensten der Naturwissenschaften, der Astronomie.

Seit zwei Jahrtausenden sehen wir, wie sich die schöne Frucht der Beobachtung und des tiefen Nachdenkens mitten in den Stürmen der Zeiten entwickelt und wächst, gepflegt von den liebevollen Händen derer, die sich der Astronomie verschrieben haben. Ein Jahrhundert gibt das kostbare Vermächtnis an das nächste weiter, damit es dieses weiter vermehrt. Immer mehr von ihren wunderbaren Geheimnissen enthüllt die Himmlische. Die Sterne sind gezählt. Gemessen ist die scheinbar unermessliche Entfernung der Sonne und der Himmelskörper, die sie umkreisen. Ihre Bahnen sind genau bestimmt. Eine einzige, erhaben einfache Grundkraft erklärt ihre verwickelten Bewegungen und alle vielfältigen Erscheinungen, die sich daraus ergeben, vollständig. Gemessen,
\expandafter\def\csname HistoricalNoteText13\endcsname{Die Beobachtungen von \textsc{Piazzi}, \textsc{Calandrelli} und \textsc{Brinkley} ergeben zwar eine kleine jährliche Parallaxe für den hellen Stern in der Leier. Doch die Beobachtungen sind noch mit Zweifeln behaftet, und die Ergebnisse stimmen nicht überein. Aus \textsc{Bradleys} Beobachtungen ergibt sich für denselben Stern zudem überhaupt keine merkliche Parallaxe.}%
\expandafter\def\csname HistoricalNoteText14\endcsname{Mithilfe der Durchgänge von 1761 und 1769.}%
\expandafter\def\csname HistoricalNoteText15\endcsname{Mithilfe der einen kleinen Ungleichheit in der Bewegung des Mondes, die von der Sonnenparallaxe abhängt.}%
\SourceLeaf{187}%
ja gewogen, sind die Erde, die Sonne, die Planeten und die Monde. Gemessen ist die Geschwindigkeit des Lichtstrahls. Verschwunden sind die Wahnvorstellungen, die einst die Völker ängstigten. Auch dem Irdischen zu dienen verschmäht die Himmlische nicht. Sie teilt und zählt dem Menschen seine Zeiträume, vermisst und kartiert ihm Länder und Kontinente und leitet seine Schiffe sicher über den Ozean.

Unser Sonnensystem ist der eigentliche Schauplatz unserer bisherigen Astronomie. Noch viele Jahrhunderte lang wird es unerschöpflichen Stoff für neue Forschungen bieten. Doch im Weltall nimmt unser Sonnensystem einen noch viel kleineren Platz ein als die Erde in unserem Sonnensystem. Es ist ein Tropfen im Ozean. Das Heer der Fixsterne ist für uns bisher kaum mehr als eine Anzahl fester Punkte, auf die wir unsere Beobachtungen beziehen. Von ihren unermesslichen Entfernungen haben wir nur eine Ahnung. Verglichen damit verschwindet fast die längste Grundlinie, mit der wir sie zu messen versuchen, der Durchmesser der jährlichen Erdbahn\HistoricalNote{13}. Geben wir deshalb die Hoffnung nicht auf, etwas über diese Entfernungen zu erfahren. Auch die Entfernung der Sonne hat man mit dem kleinen Erddurchmesser nicht unmittelbar gemessen. Unter günstigen Umständen wählte man dafür die nähere Venus{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{14}}, und später wusste man mit Scharfsinn die schon länger bekannte Entfernung des Mondes als Maßstab für die Entfernung der Sonne zu nutzen{\GaussNewcommand{\thefootnote}{***)}\HistoricalNote{15}}. Vielleicht sind uns gerade die hellsten Fixsterne nicht am nächsten. Was bei ihnen bisher noch nicht ganz gelungen ist, gelingt vielleicht eher bei einem unscheinbaren Stern von viel geringerer Helligkeit.

Tatsächlich gibt es gewichtige Gründe für diese Vermutung. Die sogenannten Fixsterne, zu denen auch unsere Sonne gehört, sind im strengen Sinn des Wortes nicht fest. Selbst wenn sie einmal alle zugleich in Ruhe gewesen wären, hätten sie wegen ihrer gegenseitigen Einwirkungen nicht in Ruhe bleiben können. Auch in diesem zahllosen Heer von Fixsternen ist überall Bewegung. Hier muss man räumliche Entfernungen ebenso wie Zeiträume in großen Maßstäben messen.
\SourceLeaf{188}%
Ein Jahrhundert verändert ihre gegenseitigen Stellungen weniger, als ein Tag die gegenseitigen Stellungen der Planeten verändert. Doch mit der Genauigkeit unserer heutigen Beobachtungen lassen sich diese Stellungsänderungen über fünfzig oder hundert Jahre bei einer beträchtlichen Zahl von Sternen bereits erkennen. Unter gleichen Umständen fallen diese Änderungen bei den \emph{nächsten} Sternen am meisten auf. Merkwürdigerweise sind sie bei einigen schwächeren Sternen beträchtlicher als bei den Sternen erster Größe. \emph{Solche} Sterne, von denen man vielleicht noch mehrere entdecken wird, sollte man besonders sorgfältig auf ihre jährliche Parallaxe hin beobachten, also darauf, wie sich ihre Stellung je nach dem Standort der Erde auf ihrer Bahn ändert.

Ein Stern verdient in dieser Hinsicht ganz besondere Aufmerksamkeit. Es ist der Stern sechster Größe im Sternbild Schwan, den \textsc{Flamstead} mit der Zahl 61 bezeichnet hat. Von allen Sternen, bei denen man bisher eine Verschiebung wahrgenommen hat, zeigt dieser die größte, nämlich 8 Bogenminuten und 52 Bogensekunden in hundert Jahren. Eine so beträchtliche Änderung seiner Stellung zu uns setzt entweder eine sehr schnelle tatsächliche Bewegung im Weltraum oder eine verhältnismäßig geringere Entfernung voraus. Diese wichtige Beobachtung verdanken wir Herrn \textsc{Bessel} in Königsberg. Er kam darauf, als er \textsc{Bradleys} Beobachtungen dieses Sterns mit Beobachtungen aus den letzten Jahren des vorigen Jahrhunderts verglich.

Ein anderer Umstand macht die beobachtete schnelle Bewegung dieses Sterns noch viel interessanter. Der Stern ist eigentlich ein sogenannter \emph{Doppelstern}. Durch ein gutes Fernrohr sieht man, dass er aus zwei Sternen besteht, die sehr nahe beieinander erscheinen (ihr Abstand beträgt 20 Bogensekunden, und ihre Helligkeit unterscheidet sich kaum). Solche Doppelsterne gibt es am Himmel in großer Zahl. Die Astronomen waren bisher stets der Meinung, dass zwei Sterne uns nur zufällig als Doppelstern erscheinen, weil sie mit uns beinahe auf einer einzigen Geraden liegen. Ihre Entfernungen von uns können dabei sehr verschieden sein. Vor wenigen Jahren hat Herr \textsc{Herschel} als Erster diese Ansicht bestritten und behauptet, die Sterne solcher Paare stünden tatsächlich nahe beieinander im Raum und bildeten ein eigenes System. Die Gründe, die \textsc{Herschel} für diese Ansicht anführt, sind freilich nicht entscheidend. Doch schon an sich ist es äußerst unwahrscheinlich,
\SourceLeaf{189}%
dass der Zufall so viele Doppelsterne mit so geringem Abstand gebildet haben sollte. Viel eher kann man darauf wetten, dass zwischen ihnen eine wirkliche Verbindung besteht. Unser Stern im Schwan fällt nun stark zugunsten von \textsc{Herschels} Ansicht ins Gewicht. Besteht zwischen den beiden Sternen keine weitere Verbindung, und ändern sie ihren Platz im Weltraum oder wir den unseren, so ist mit größter Wahrscheinlichkeit zu erwarten, dass sie uns bald nicht mehr als Doppelstern erscheinen. Am Himmel erscheinen zum Beispiel oft kleine Sterne nahe bei Jupiter. Wenn der Planet weiterzieht, scheint er die Sterne zurückzulassen. Nur die Trabanten, die ihm wirklich nahe sind, bleiben ihm stets treu. Unser Doppelstern ist aber in 50 Jahren am Firmament dreizehnmal so weit vorgerückt, wie der Abstand zwischen den beiden Sternen beträgt, und der Abstand selbst ist fast unverändert geblieben. Nur stehen die Sterne jetzt weniger schräg zueinander (1755 stand der eine nordöstlich vom anderen, jetzt fast genau östlich). Es bleibt also kaum ein Zweifel, dass wir in ihnen eine neue Besonderheit im Aufbau der Welt kennengelernt haben, ein Sonnensystem, in dem zwei Sonnen anstelle einer einzigen herrschen.

Eine reine, einseitige Herrschaft gibt es in der Welt der Körper nicht. Was herrscht, erfährt immer mehr oder weniger die Rückwirkung dessen, worüber es herrscht. Jene beiden Sonnen werden wechselseitig übereinander herrschen. Die zweite wird nicht um die erste laufen, die erste nicht um die zweite. Beide werden ihren gemeinsamen Schwerpunkt umlaufen. Je näher sie einander sind und je stärker sie aufeinander einwirken, desto schneller werden sie einen solchen wechselseitigen Umlauf vollenden. Wie weit sie voneinander entfernt sind, werden wir beurteilen können, wenn sich die Hoffnung als begründet erweist, dass wir ihre Entfernung von uns noch messen können. Und wie lange dieser Umlauf dauert, der vielleicht nur wenige Jahrhunderte währt, wird die Zeit lehren. Dann wird man in der Kenntnis des Sternenhimmels einen großen Schritt weiter sein. Man wird jene Sterne \emph{wiegen} können, zumindest ihre Gesamtmasse, auch wenn das bei den einzelnen Sternen nicht gelingt. Dem ersten Schritt werden weitere folgen. Aber wer zählt die Jahrtausende, die erst vergehen müssen, bis unsere Kenntnisse vom Sternenhimmel auch nur ein Schatten dessen werden können, was wir längst über \emph{unser} so großes und so kleines Sonnensystem wissen? Und wie viel Neues bleibt auch darin immer noch zu lernen.
\begin{center}\rule{0.24\linewidth}{0.4pt}\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{190}%
\pdfbookmark[1]{Refraktionstafeln}{de-refraction1822}
\fancyhead[L]{\small REFRAKTIONSTAFELN}
\begin{center}
{\small REFRAKTIONSTAFELN.\par}
\medskip\hrule\medskip
{\small Sammlung von Hülfstafeln, herausgegeben von H.\ C.\ \textsc{Schumacher}.\par
Erstes Heft.\quad Kopenhagen 1822.\par}
\medskip\hrule
\end{center}\medskip
Auf S.\ 32 \textsc{a} [186 dieses Bandes] folgt eine für den Gebrauch äußerst bequeme Umformung des Teils der \textsc{Bessel}schen Tafel, der in der Praxis bei weitem am häufigsten gebraucht wird, nämlich bis zu einer Zenitdistanz von $79^{0}$ hinab. die ich der freundlichen Mitteilung von Herrn Hofrat \textsc{Gauss} verdanke. Sie setzt Logarithmentafeln mit 5 Dezimalstellen voraus, aus denen man den Logarithmus des Tangens der Zenitdistanz entnimmt. `Wenn man die Zenitdistanz mit $\zeta$ bezeichnet, so ist der Logarithmus der Refraktion
\[
=a+\log.\operatorname{tang}\zeta+\lambda b-c-10t
\]

Dabei wird $a$ der ersten Tafel entnommen, $b$ der zweiten, $c$ und $\lambda$ der dritten. $t$ bezeichnet die Temperatur am Innenthermometer in Grad \textsc{Réaumur} über dem Gefrierpunkt. $b$, $c$ und $10t$ werden in Einheiten der $5^{\mathrm{ten}}$ Dezimalstelle angegeben. Bei Zenitdistanzen unter $45^{0}$ ist der Faktor $\lambda$ weggelassen, und man kann statt $\lambda b$ einfach $b$ nehmen.'
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage\SourceLeaf{191}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRAKTIONSTAFELN.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Tafel I.\quad Argument: Barometerstand in Pariser Maß.
\medskip

{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{192}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRAKTIONSTAFELN.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Tafel I.\quad Argument: Barometerstand in Pariser Maß.
\medskip
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{3pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{193}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRAKTIONSTAFELN.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Tafel II.\quad Argument: Außenthermometer nach Réaumur.
\medskip
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{4pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{194}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRAKTIONSTAFELN.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Tafel II.\quad Argument: Außenthermometer nach Réaumur.
\medskip
{\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{6pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage\SourceLeaf{195}%
\begin{center}
\begingroup\setlength{\fboxsep}{1.2pt}\setlength{\fboxrule}{0.45pt}
\fbox{\setlength{\fboxsep}{5pt}\fbox{\begin{minipage}[t][500pt][t]{.96\linewidth}\centering
{\small REFRAKTIONSTAFELN.\par}
\medskip
\par\noindent\rule{.98\linewidth}{0.3pt}\par\smallskip
Tafel III.\quad Argument: Scheinbare Zenitdistanz $=\zeta$.
\medskip
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
%
}
\end{minipage}}}\endgroup
\end{center}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{196}%
\pdfbookmark[1]{Gauss an Schumacher, 1. April 1843}{de-schumacher18430401}
\fancyhead[L]{\small GAUSS AN SCHUMACHER}
\begin{center}
{\small GAUSS AN SCHUMACHER.\par}
\medskip\hrule\medskip
{\small Astronomische Nachrichten herausgegeben von H.\ C.\ \textsc{Schumacher}.\par
Band 20.\ Nr.\ 474.\ S.\ 299.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, 1. April 1843.\end{flushright}
Um aus den Bahnelementen für eine gegebene Zeit einen Ort zu bestimmen, verwende ich zur Berechnung der Anomalie gern die Tafel von \textsc{Burckhardt}. Sie reicht aber nur bis $163^{0}\ 45^{\prime}$ und genügt daher nach den Elementen von Herrn \textsc{Galle} für den gegenwärtigen Stand des Kometen nicht mehr. Die Tafel von \textsc{Barker} reicht zwar für alle Werte aus, ist aber bei großen Anomalien wegen der mühsamen Interpolation sehr unhandlich. In solchen Fällen verwende ich gewöhnlich ein besonderes Verfahren, das ich Ihnen mitteilen möchte und das Sie vielleicht interessiert. Ist $M$ die Zahl, mit der man (oder bei größeren Werten mit deren Logarithmen) in die Tafel von \textsc{Barker} eingehen müsste, also $M=\frac{\text{Zwischenzeit}}{nq^{\frac32}}$, wobei $\log n=0{,}0398723$, so setze ich $\log\frac{MM}{16875}=3P$ und versuche mithilfe meiner kleinen Logarithmentafel, wobei $A$ und $B$ die dort verwendete Bedeutung haben, die Gleichung $3A+2B=3P$ zu erfüllen. Das gelingt immer sehr schnell, wenn $P$ groß ist. Ist dann $a$ die zum Logarithmus $A$ gehörige Zahl und setzt man die Anomalie $=v$, so ergibt sich
\[
\operatorname{tang}\tfrac12v=\BareRoot{(3a)}\quad\text{oder}\quad
\log\operatorname{tang}\tfrac12v=\tfrac12(A+\log3)
\]

Auch der Logarithmus des Radiusvektors lässt sich dann. äußerst bequem berechnen. Man geht mit $A+\log3$ wieder in die erste Spalte ein, oder $A+\log3=A^*$, und die entsprechende Größe in der zweiten Spalte $=B^*$ folgt, womit sich sogleich der Logarithmus des Radiusvektors $=A^*+B^*+\log q$ ergibt.

\SourceLeaf{197}%
Zumindest für die ersten Versuche lässt sich jene Gleichung in der Form $C=P+\frac13B$ etwas bequemer und fast auf einen Blick indirekt lösen. Man kann zuerst $P$ in der dritten Spalte aufsuchen, oder $P=C^{\prime}$ und die entsprechende Größe in der zweiten Spalte $=B^{\prime}$ setzen, dann $P+\frac13B^{\prime}=C^{\prime\prime}$ und dazu aus der Tafel die Größe der zweiten Spalte $=B^{\prime\prime}$ nehmen, dann (wo nötig) $P+\frac13B^{\prime\prime}=C^{\prime\prime\prime}$ und das dazugehörige $B^{\prime\prime\prime}$ nehmen und so weiter. Die Rechnung kommt sehr schnell zum Stillstand. Will man sich mit der Genauigkeit fünfstelliger Logarithmen nicht begnügen, so kann man hier mit Vorteil die Tafel von \textsc{Matthiessen} heranziehen (die ich sonst wegen der unangebrachten Sparsamkeit, mit der sie ganz unnötigerweise gedruckt ist, nicht gern verwende). Ich ziehe es aber vor, sie erst zu verwenden, wenn ich mithilfe der kleineren Tafel die beiden Stellen bestimmt habe, zwischen denen der endgültige Wert von $A$ liegt. Dann verwende ich lieber die Gleichung in ihrer ursprünglichen Form $3A+2B=3P$.

\Needspace{9\baselineskip}
Soll zum Beispiel die Anomalie für Februar $48.33333$ oder für die Zeit seit dem Periheldurchgang $20^{\mathrm T}87663$ bestimmt werden, so ergibt sich nach den Elementen von \textsc{Galle} [Astr.\ Nachrichten Band 20.\ N.\ 474 Berlin~1843~März~25]
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r@{\ }r@{\qquad}r@{\ }r}
$q^{\frac32}\ .\ .\ .\ .\ .\ .$&$7.0809490$&$20.87663\ .\ .\ .\ .$&$1.3196604$\\
$n\BareRoot{16875}\ .\ .$&$2.1534942$&&$9.2344432$\\\cline{1-2}\cline{4-4}
Konst.\ Logarithmus $=$&$9.2344432$&&$2.0852172$\\[3pt]
&&Also $3P=$&$4.1704344$\\
&&$P=$&$1.3901448$
\end{tabular}}
\end{center}
Die kleinen Tafeln ergeben daraus
\[
\begin{array}{ll}
B^{\prime}=0.01806&\quad C^{\prime\prime}=1.39616\\
B^{\prime\prime}=0.01781&\quad C^{\prime\prime\prime}=1.39608
\end{array}
\]
womit die Rechnung bereits feststeht und sich $A=1.37827$ ergibt. Die Tafel von \textsc{Matthiessen} gibt genauer $A=1.3782739$. Die weitere Rechnung verläuft dann so
\begin{center}
\begin{tabular}{r@{\ }l}
$A=$&$1.3782739$\\
$3\ .\ .\ .\ .\ .$&$0.4771213$\\\cline{2-2}
&$1.8553952$\\[3pt]
&$0.9276976=\log\operatorname{tang}\ 83^{0}\ 15^{\prime}\ 49^{\prime\prime}53$\\
\multicolumn{2}{r}{und die wahre Anomalie $=\qquad166\ 31\ 39{,}06$}
\end{tabular}
\end{center}

\SourceLeaf{198}%
Ferner gehört zu
\begin{center}
\begin{tabular}{r@{\ }r}
$A^*=$&$1.8553952$\\
$B^*=$&$0.0060170$\\
$q\ .\ .\ .\ .$&$8.0539660$\\\cline{1-2}
Logarithmus des Radiusvektors $=$&$9.9153782$
\end{tabular}
\end{center}

Man sieht außerdem, dass diese Methode lediglich eine indirekte Lösung der bekannten kubischen Gleichung zwischen der Tangente der halben Anomalie und der Sektorfläche ist. Zugleich sieht man, dass sich meine Logarithmentafel oder, für eine genauere Rechnung, die von \textsc{Matthiessen} auf ganz ähnliche Weise dazu verwenden lässt, alle reellen Wurzeln \textit{jeder algebraischen Gleichung mit höchstens drei effektiven Gliedern} sehr bequem zu finden, wie ich kürzlich für die quadratische Gleichung in der jüngsten Ausgabe der Logarithmentafel von \textsc{Vega} gezeigt habe.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup
%
\begingroup
\clearpage\SourceLeaf{199}%
\pdfbookmark[1]{Gauss an Schumacher, 23. November 1847}{de-schumacher18471123}
\fancyhead[L]{\small GAUSS AN SCHUMACHER}
\begin{center}
{\small GAUSS AN SCHUMACHER.\par}
\medskip\hrule\medskip
{\small Astronomische Nachrichten herausgegeben von H.\ C.\ \textsc{Schumacher}.\par
Band 27.\ Nr.\ 625.\ S.\ 1.\par}
\medskip\hrule
\end{center}\medskip
\begin{flushright}Göttingen, 23. November 1847.\end{flushright}
Die in Nr.\ 615 der A.\ N.\ abgedruckten zweiten Bahnelemente der Iris hatte Herr Prof.\ \textsc{Goldschmidt} gleich nach dem 19.\ September berechnet. Sie haben auch noch in den folgenden Monaten gut mit den Beobachtungen übereingestimmt (am 17.\ und 18.\ November betrug die Abweichung von Herrn \textsc{Rümcker}s Meridianbeobachtung $16^{\prime\prime}$ in Rektaszension und $2^{\prime\prime}$ in Deklination). Man darf sie daher bereits als sehr gute Näherung betrachten. Ich habe deshalb Herrn Prof.\ \textsc{Goldschmidt} veranlasst, damit den Zodiakus der Iris zu berechnen. Das Ergebnis dieser Arbeit lasse ich hier folgen. Es kann dazu dienen, leichter zu prüfen, ob frühere Beobachtungen denselben Himmelskörper betrafen.

Bei dieser Gelegenheit nehme ich den Aufsatz wieder zur Hand, in dem ich vor 44 Jahren die allgemeine Methode zur Bestimmung der Grenzen eines solchen Zodiakus angegeben habe. Ich sehe, dass ich darin auch schon die Ausnahmefälle angedeutet habe, in denen der Bereich auf der Himmelskugel, in dem ein nach \textsc{Kepler}s Gesetzen um die Sonne kreisender Himmelskörper geozentrisch erscheinen kann, entweder gar keine oder nur \textit{eine} Grenze hat. Dabei ergibt die Methode im ersten Fall eine in sich zurücklaufende Linie und im anderen zwei solche Linien. Dort ist auch die Frage aufgeworfen, was in solchen Ausnahmefällen diese durch Rechnung gefundenen Linien eigentlich
\SourceLeaf{200}%
bedeuten. Ich habe mich damals auf diese Andeutungen beschränkt, weil eine weitere Ausführung dort ein Horsd’œuvre gewesen wäre und ich anderen gern das Vergnügen lassen wollte, sich mit einer meiner Meinung nach nicht uninteressanten mathematischen Aufgabe zu beschäftigen. Da ich aber von niemandem erfahren habe, der in der langen Zwischenzeit die mir inzwischen ganz entfallene Frage aufgegriffen hätte, nutze ich diese Gelegenheit, um hier wenigstens den Hauptnerv dessen mitzuteilen, was zur Beantwortung nötig ist.

Eine geozentrische Position des betreffenden Planeten (oder Kometen) ergibt sich, indem man einen Punkt seiner Bahn mit einem Punkt der Erdbahn kombiniert. Doch kann sich dieselbe geozentrische Position auch aus zwei, drei oder vier verschiedenen Kombinationen ergeben. Um sich das anschaulich zu machen, lege man durch die Sonne eine Ebene, auf der die Gerade senkrecht steht, die eine vorgegebene geozentrische Position auf der Himmelskugel darstellt. Auf diese Ebene projiziere man sowohl die Erdbahn als auch die Planetenbahn orthografisch. Beide Projektionen sind Ellipsen oder allgemeiner Kegelschnitte, die sich entweder gar nicht, zweimal oder viermal schneiden. Eine Berührung ist dabei als Verschmelzen zweier Schnittpunkte anzusehen. Jeder Schnittpunkt stellt eine geozentrische Position dar, die entweder mit der vorgegebenen Position übereinstimmt oder ihr auf der Himmelskugel gegenüberliegt. Das hängt davon ab, ob von den beiden Punkten auf der Planetenbahn und der Erdbahn, deren Projektionen zusammenfallen, der erste oder der zweite höher liegt. Als obere Seite der Projektionsebene gilt die Seite, auf der die vorgegebene geozentrische Position liegt.

Daraus ist klar, dass, wenn man irgendeinen Punkt der Himmelskugel. versuchsweise als geozentrische Position vorgibt, dieser es entweder auf gar keine, auf \textit{eine} oder auf zwei, drei oder vier Arten sein kann. Für einen gegebenen Planeten teilt sich so die ganze Oberfläche der Himmelskugel in verschiedene Bereiche. Die nach der von mir angegebenen Methode bestimmten Linien sind, allgemein gesprochen, lediglich Trennlinien zwischen zwei Bereichen der Kugeloberfläche, bei denen die Punkte auf der einen Seite auf zwei Arten mehr geozentrische Positionen sein können als auf der anderen. Die Punkte auf den Trennlinien bilden den Übergang. Das heißt, sie können auf \textit{eine} Art mehr als die Punkte auf der einen Seite und auf \textit{eine} Art weniger als die
\SourceLeaf{201}%
Punkte auf der anderen Seite geozentrische Positionen sein. Übrigens lässt sich auch das Kriterium angeben, nach dem man a priori entscheidet, auf welcher Seite der Trennlinie es zwei Lösungen mehr gibt als auf der anderen. Dabei möchte ich mich aber jetzt nicht aufhalten.

Alle bisher bekannten Planeten haben solche Bahnen, dass die durch die Theorie gefundenen Trennlinien immer wirkliche Grenzen sind. Es sind nämlich zwei Trennlinien, die die Himmelskugel in drei Bereiche teilen. Zwei davon sind getrennt liegende Flächen, in die gar keine geozentrischen Positionen fallen. Die dritte liegt gürtelförmig dazwischen und enthält alle geozentrischen Positionen. Jeder Punkt innerhalb des Gürtels kann auf zwei Arten geozentrische Position sein, jeder Punkt auf der Grenze auf \textit{eine} Art.

Man kann sich aber Bahnen vorstellen (mehrere Kometenbahnen fallen vielleicht darunter, doch habe ich das bisher nicht untersucht), bei denen zwei Grenzen die Himmelskugel ebenfalls in drei Bereiche teilen. Der eine Bereich enthält gar keine geozentrischen Positionen, der andere die geozentrischen Positionen auf zwei Arten und der dritte die Punkte, die auf vier verschiedene Arten geozentrische Positionen sein können.

Weitere Vielfalt ergibt sich, wenn \textit{eine} Trennlinie sich einmal oder zweimal selbst schneidet und so eine einfache oder doppelte Schleife bildet. Im ersten Fall trennt sie zwei, im zweiten drei Bereiche vom gürtelförmigen Teil ab, in denen es entsprechend 4 und 0 oder 4, 0, 4 Lösungsarten gibt.

\Needspace{8\baselineskip}
Wieder anders verhält es sich mit einer Bahn, die wie ein Kettenglied in die Erdbahn eingreift. In einem solchen Fall gibt es nur \textit{eine} zusammenhängende Grenzlinie und daher zwei getrennte Flächenbereiche. Die Punkte des einen können auf \textit{eine} Art, die des anderen auf drei Arten geozentrische Positionen sein.
\par\medskip\centerline{\rule{.25\textwidth}{.3pt}}
\clearpage
\endgroup
\GaussNewcommand{\EarthSymbol}{\Earth}
\clearpage\thispagestyle{empty}\SourceLeaf{202}%
\pdfbookmark[0]{Beobachtungen und Rechnungen}{de-observations-calculations}\hypertarget{de-observations-calculations}{}\zlabel{de-observations-calculations}
\begin{center}
\vspace*{.22\textheight}
{\Large BEOBACHTUNGEN\par}
\vspace{14mm}
UND\par
\vspace{14mm}
{\Large RECHNUNGEN.\par}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{203}\null\par
\clearpage
%
%
\begingroup
\expandafter\def\csname HistoricalNoteText16\endcsname{[Handschriftliche Bemerkung.] Am 31. Dez. schon fast 11 Grad. Vgl. S. 581 und 647. [S. 203 dieses Bandes.]}
\clearpage\SourceLeaf{204}%
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres. Dezember 1801}{de-ceres180112}
\fancyhead[L]{\small [CERES.]}
\begin{center}
{\small FORTGESETZTE NACHRICHTEN ÜBER DEN LÄNGST VERMUTETEN NEUEN HAUPTPLANETEN UNSERES SONNENSYSTEMS.\par}
[CERES.]\par
\medskip\hrule\medskip
{\small Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde, herausgegeben von Freiherrn \textsc{von Zach}. Band III. Dezember 1801.\par}
\medskip\hrule
\end{center}\medskip
\noindent —\quad —\quad —\par
Die Untersuchungen und Berechnungen, die uns Dr.\ \textsc{Gauss} in Braunschweig vor Kurzem mitgeteilt hat, lassen uns sehr auf Hilfe und Erleichterung hoffen. Zugleich machen sie erneut sehr wahrscheinlich, dass das von \textsc{Piazzi} entdeckte neue Gestirn tatsächlich ein planetarischer Himmelskörper ist, der sich nach den \textsc{Kepler}'schen Gesetzen zwischen der Mars- und der Jupiterbahn bewegt.

Wir beeilen uns umso mehr, seine Berechnungen mitzuteilen, als sich seine neue elliptische Bahn beträchtlich von der elliptischen Bahn des Dr.\ \textsc{Burckhardt} und den beiden Kreisbahnen des Dr.\ \textsc{Olbers} und des Paters \textsc{Piazzi} unterscheidet. Diese Bahnen haben wir in unseren vorigen Heften zusammen mit den daraus vorausberechneten Orten des Planeten mitgeteilt. Ihre Abweichung von den \textsc{Gauss}'schen Positionen kann in diesem Monat 6 bis 7 Grad in geozentrischer Länge erreichen. Es ist daher wichtig, den beobachtenden Astronomen diese Bemerkungen so bald wie möglich mitzuteilen. Sie erfahren dadurch, dass sie das Gebiet am Himmel, in dem sie dieses neue und so schwer zu findende Gestirn suchen müssen, \textit{unbedingt} um weitere 6 bis 7 Grad nach Osten ausdehnen müssen. Denn 1) nach der Rechnung von Dr.\ \textsc{Gauss} liegen die Beobachtungen \textsc{Piazzi}s fast genau in der Mitte zwischen Perihel und Aphel. Die Doktoren \textsc{Burckhardt} und \textsc{Olbers} hatten dagegen angenommen, dass sie in der Nähe des einen oder des anderen liegen.

2) Die Exzentrizität der Bahn ist nach seiner Rechnung nicht ganz so gering, wie Pater \textsc{Piazzi} glaubt. Daher können sich die nach seinen elliptischen Elementen vorausberechneten Längen in diesem Monat leicht um 7 Grad\HistoricalNote{16} von den unter den Kreishypothesen berechneten unterscheiden.

3) Die \textsc{Gauss}'schen Elemente bestätigen die Beobachtungen \textsc{Piazzi}s vollkommen und räumen den Verdacht mangelnder Genauigkeit vollständig aus, den die Doktoren \textsc{Burckhardt} und \textsc{Olbers} bei der Prüfung anhand der Differenzen gehegt hatten.

All dies beweist die \textsc{Gauss}'sche Ellipse. Wie viel Vertrauen sie daher erwecken muss, werden Astronomen an der Genauigkeit erkennen, mit der sie sämtliche Beobachtungen \textsc{Piazzi}s darstellt. Dr.\ \textsc{Gauss} kam zu diesen Berechnungen durch einige Untersuchungen zur physischen Astronomie,
\SourceLeaf{205}%
die ihn zu einigen durchaus bedeutenden Ergänzungen der Theorie der Bestimmung der Bewegung von Himmelskörpern in Kegelschnitten jeder Art geführt haben. Er war so freundlich, uns einiges davon mitzuteilen. Wir hoffen, unsere astronomischen Leser ein andermal damit zu unterhalten, da uns eine Darstellung hier zu weit von unserem Gegenstand abbringen würde. Wir beschränken uns daher auf das, was sich unmittelbar auf die Untersuchung der Bahn der \textit{Ceres Ferdinandea} bezieht.

Zur Bestimmung der Bahn wählte Dr.\ \textsc{Gauss} zuerst die drei Beobachtungen vom 2. und 22. Januar und vom 11. Februar. Dabei übernahm er die Daten genau so, wie sie im Septemberheft der M.\ C. auf S.\ 280 angegeben sind. Mit einem eigenen Verfahren fand er schon beim vierten Versuch die folgenden Elemente:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphel $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$330^{\circ}\ 14^{\prime}\ 33^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad8\ 50$\\
Bahnneigung $\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 32\ 19$\\
Logarithmus der großen Halbachse $\ .\ .$&$0.4381058$\\
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0832836$\\
\multicolumn{2}{l}{Epoche: 31. Dez. 1800 am mittleren Mittag in Palermo}\\
mittlere heliozentrische Länge: $\ .\ .\ .$&$77^{\circ}\ 54^{\prime}\ 29^{\prime\prime}$\\[4pt]
\multicolumn{2}{c}{Hieraus folgt:}\\[3pt]
größte Mittelpunktsgleichung $\ .\ .\ .$&$9^{\circ}\ 32^{\prime}\ 57^{\prime\prime}$\\
große Halbachse $\ .\ .\ .\ .\ .\ .\ .\ .$&$2.74226$\\
siderische Umlaufzeit $\ .\ .\ .\ .\ .\ .$&$1658\frac23$ Tage\\
mittlere tägliche siderische Bewegung&$781^{\prime\prime}.355$
\end{tabular}}
\end{center}
Diese Elemente stellen die beiden äußeren Beobachtungen genau dar, die mittlere mit einem Fehler von $2^{\prime\prime}$ in Länge und Breite. Aberration und Präzession wurden angemessen berücksichtigt.

Nach diesem ersten gelungenen Versuch nahm Dr.\ \textsc{Gauss} eine zweite Berechnung dieser Bahn vor. Er ließ die Beobachtungen vom 2. und 22. Januar weg und wählte stattdessen die vom 1. und 21. Januar zusammen mit der vom 11. Februar, die er beibehalten wollte, damit der Zeitraum möglichst groß blieb. Diese Rechnung ergab für ihn bei der vierten Hypothese die folgenden Elemente:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
}
\end{center}
Mit diesen Elementen stimmen sämtliche im Septemberheft auf S.\ 280 angeführten Beobachtungen \textsc{Piazzi}s wie folgt überein:
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}
\SourceLeaf{206}%
So ausgezeichnet diese Übereinstimmung ist, hält es Dr.\ \textsc{Gauss} selbst doch für gut möglich, dass seine Elemente von den wahren beträchtlich stärker abweichen als voneinander, da der durchlaufene Teil der Bahn so klein ist und von der ersten bis zur letzten Beobachtung nur $9^{\circ}\ 15^{\prime}\ 35^{\prime\prime}$ beträgt. Da diese Bahn aber immerhin \textit{möglich}, wenn nicht \textit{höchst wahrscheinlich} ist, haben beobachtende Astronomen doppelten Grund, sie bei der Suche nach diesem Gestirn zu berücksichtigen und sich vor allem an ihr zu orientieren. Von allen bisher erprobten und berechneten Bahnen bringt keine sämtliche Beobachtungen so eng und genau zur Übereinstimmung wie gerade diese \textsc{Gauss}'sche Ellipse.

Wir bemerken außerdem, dass Dr.\ \textsc{Gauss} bei all diesen Berechnungen sowohl den im Oktoberheft auf S.\ 365 angezeigten Druckfehler von einer Minute im Ort der Sonne als auch einen zweiten am 13. Jan. berücksichtigt hat, der ebenfalls die Länge der Sonne betraf. Für diese letzte Länge hat er $9^{\mathrm z}\ 23^{\circ}\ 13^{\prime}\ 13.^{\prime\prime}8$ angenommen.

So weit war Dr.\ \textsc{Gauss} mit seinen Berechnungen der Bahn der \textit{Ceres Ferdinandea} gekommen, als er sie uns freundlicherweise mitteilte. Inzwischen hatten wir die Abhandlung \textsc{Piazzi}s samt seinen berichtigten Beobachtungen erhalten und im Novemberheft einen getreuen Auszug daraus mitgeteilt. Diese Änderungen waren gering, am beträchtlichsten war die um $15^{\prime\prime}$ verminderte Rektaszension vom 11. Febr., und sie änderten die vorigen Elemente nur wenig. Doch hatten sich hier und da einige bedeutendere Druck- und Rechenfehler in die Reduktion dieser Beobachtungen eingeschlichen. Da sich die Fehler leicht beseitigen und die Elemente daraufhin bald verbessern ließen, teilten wir Dr.\ \textsc{Gauss} zu diesem Zweck sämtliche Beobachtungen \textsc{Piazzi}s in der italienischen Originalschrift mit. Noch bevor er unsere Zuschrift erhielt, hatte er jedoch bereits mit der Berechnung einer neuen Bahn begonnen. So gering die Abweichungen seiner zweiten Elemente von den Beobachtungen schon waren, wiesen sie doch noch eine auffallende Regelmäßigkeit auf. Daraus ließ sich mit Gewissheit voraussehen, dass sich die Fehler noch beträchtlich weiter verringern ließen. Er machte den Versuch und war mit der Arbeit bereits weitgehend fertig, als er die ihm zugesandten berichtigten Beobachtungen erhielt, so wie \textsc{Piazzi} selbst sie reduziert und berechnet hatte. Daher hielt er es für richtig, die Arbeit zunächst ganz abzuschließen, zumal er im Voraus wusste, dass die Länge für den 11. Febr. nach den neuen Elementen um $6^{\prime\prime}$ kleiner ausfallen und sich damit von selbst schon fast um die Hälfte dem berichtigten Beobachtungswert nähern würde, der ihm bis dahin natürlich unbekannt war. Auf diese Weise fand er die folgenden \textit{dritten} Elemente:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphel $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$326^{\circ}\ 53^{\prime}\ 50^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad1\ 44$\\
Bahnneigung $\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 36\ 21$\\
Logarithmus der großen Halbachse $\ .$&$0.4414902$\\
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0819603$\\
Epoche $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$77^{\circ}\ 34^{\prime}\ 28^{\prime\prime}$\\[4pt]
\multicolumn{2}{c}{Hieraus ferner:}\\[3pt]
Größte Mittelpunktsgleichung $\ .\ .\ .$&$9^{\circ}\ 23^{\prime}\ 57^{\prime\prime}$\\
Mittlere tägliche siderische heliozentrische Bewegung&$772^{\prime\prime}275$\\
Tägliche tropische heliozentrische Bewegung $\ .$&$772.413$\\
Tropische Umlaufzeit $\ .\ .\ .\ .\ .\ .$&$1677.8$ Tage
\end{tabular}}
\end{center}
Diese Elemente stellen die von uns reduzierten und im Septemberheft auf S.\ 280 angeführten Beobachtungen \textsc{Piazzi}s folgendermaßen dar:
\expandafter\def\csname HistoricalNoteText17\endcsname{In den Originalbeobachtungen \textsc{Piazzi}s auf S.\ 565 des Novemberhefts sind die Längen der Sonne am 13. Januar und 8. Februar um eine Minute zu groß. Alle geozentrischen Breiten sind um etwa $10^{\prime\prime}$ zu klein. Das kommt zweifellos daher, dass \textsc{Piazzi} bei der Reduktion seiner Beobachtungen eine andere Schiefe der Ekliptik verwendet hat, wahrscheinlich die von $23^{\circ}\ 28^{\prime}\ 1^{\prime\prime}$ aus der \textit{Conn.\ d.\ tems Année} IX.}
\SourceLeaf{207}%
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r|r|r}
1801&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{Fehler der}\\
&Länge&Breite&Länge&Breite\\\hline
Jan.\ 1&$53^{\circ}\ 23^{\prime}\ 2^{\prime\prime}34$&$3^{\circ}\ 6^{\prime}\ 43^{\prime\prime}63$&$+4^{\prime\prime}04$&$+1^{\prime\prime}53$\\
2&$53\ 19\ 41.24$&$3\ 2\ 25.68$&$-3.06$&$+0.78$\\
3&$53\ 16\ 48.05$&$2\ 58\ 8.97$&$-10.35$&$-0.93$\\
4&$53\ 14\ 18.47$&$2\ 53\ 53.79$&$+2.97$&$-1.81$\\
10&$53\ 7\ 58.37$&$2\ 28\ 57.12$&$-0.73$&$-3.48$\\
13&$53\ 10\ 21.60$&$2\ 16\ 52.89$&$-16.00$&$-6.81$\\
14&$53\ 11\ 57.70$&$2\ 12\ 55.36$&$-3.50$&$-1.34$\\
19&$53\ 26\ 0.59$&$1\ 53\ 38.01$&$+1.39$&$-0.19$\\
21&$53\ 34\ 21.99$&$1\ 46\ 9.53$&$+0.69$&$+3.53$\\
22&$53\ 39\ 6.69$&$1\ 42\ 28.45$&$+4.89$&$+0.35$
\end{tabular}
\par\medskip
\begin{tabular}{r|r|r|r|r}
1801&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{Fehler der}\\
&Länge&Breite&Länge&Breite\\\hline
Jan.\ 23&$53^{\circ}\ 44^{\prime}\ 14^{\prime\prime}08$&$1^{\circ}\ 38^{\prime}\ 49^{\prime\prime}44$&$-1^{\prime\prime}62$&$-2^{\prime\prime}66$\\
28&$54\ 15\ 17.11$&$1\ 21\ 5.91$&$+1.41$&$-0.99$\\
30&$54\ 30\ 9.76$&$1\ 14\ 15.12$&$+0.76$&$-0.88$\\
31&$54\ 38\ 6.44$&$1\ 10\ 52.81$&$-0.86$&$-1.79$\\
Febr.\ 1&$54\ 46\ 23.22$&$1\ 7\ 32.54$&$+3.92$&$+1.64$\\
2&$54\ 54\ 59.71$&$1\ 4\ 14.30$&$+1.81$&$+3.80$\\
5&$55\ 22\ 44.30$&$0\ 54\ 31.72$&$+0.90$&$+2.82$\\
8&$55\ 53\ 17.01$&$0\ 45\ 6.65$&$-12.49$&$+1.63$\\
11&$56\ 26\ 34.10$&$0\ 35\ 58.96$&$-5.90$&$-3.94$
\end{tabular}}
\end{center}
Die von \textsc{Piazzi} angezeigten Fehler und Berichtigungen ergeben nun folgende Änderungen. Wegen der um $15^{\prime\prime}$ verminderten Rektaszension vom 11. Febr. erhält man bei einer Schiefe der Ekliptik von $23^{\circ}\ 28^{\prime}\ 12^{\prime\prime}$ die Länge $56^{\circ}\ 26^{\prime}\ 26^{\prime\prime}1$ und die Breite $35^{\prime}\ 59^{\prime\prime}7$. Damit beträgt der Längenfehler $+8^{\prime\prime}0$ und der Breitenfehler $-0^{\prime\prime}74$. Beim Nachrechnen der Reduktion von Rektaszension und Deklination für diejenigen Beobachtungen, bei denen \textsc{Piazzi}s Angaben beträchtlich von unseren abweichen, erhielt Dr.\ \textsc{Gauss} für den 8. Febr. die Länge $55^{\circ}\ 53^{\prime}\ 17^{\prime\prime}7$. Der Fehler beträgt folglich $-0^{\prime\prime}7$\HistoricalNote{17}. Im Übrigen kommt Dr.\ \textsc{Gauss} zu denselben Ergebnissen wie wir, selbst bei der Länge am 13. Januar, die bei \textsc{Piazzi} so stark abweicht. Gerade diese Beobachtung weicht sowohl von den letzten als auch von den vorigen Elementen am stärksten ab und lässt sich nur auf Kosten der übrigen Beobachtungen genau darstellen. Daher vermutet Dr.\ \textsc{Gauss}, dass dabei irgendwo ein kleines Versehen unterlaufen ist. Im Übrigen sieht man leicht, dass die übrigen von \textsc{Piazzi} angegebenen kleinen Berichtigungen (Novemberheft, S.\ 573) die Genauigkeit, mit der die Beobachtungen durch diese letzten Elemente dargestellt werden, wenig verändern.

So gering jedoch alle Fehler sind, hat Dr.\ \textsc{Gauss} noch einen vierten Versuch unternommen, die Genauigkeit etwas weiter zu steigern. Bei diesen letzten Elementen sind die Längenfehler im Februar sämtlich positiv, wenn man auch die kleinen Berichtigungen \textsc{Piazzi}s berücksichtigt. Auch die Breitenfehler liegen gegen Ende überwiegend auf einer Seite. Dr.\ \textsc{Gauss} hat daher neue Elemente gesucht, nach denen die berechneten Längen und Breiten im Februar etwas kleiner werden, während die übrigen ungefähr gleich bleiben. Obwohl er diese Elemente nicht mit sämtlichen Beobachtungen verglichen hat und dies zum Teil auch ganz überflüssig ist, glaubt er doch im Voraus versichern zu können, dass sie zwischen den Beobachtungen so weit wie möglich die Mitte halten und dass die Fehler bei jeder Beobachtung (außer denen vom 3. und 13. Januar) in Länge und Breite innerhalb von $5^{\prime\prime}$ bleiben, keinerlei Regelmäßigkeit mehr zeigen und ihre Vorzeichen ganz unregelmäßig wechseln. Dr.\ \textsc{Gauss} bezweifelt mit gutem Grund, dass man \textit{bei genau denselben Daten} mit anderen Elementen eine \textit{merklich größere} Übereinstimmung erzielen könnte. Damit will er jedoch durchaus nicht sagen oder so verstanden werden, dass andere, erheblich verschiedene Elemente keine ähnliche Übereinstimmung ergeben könnten, zumal wenn man bei dieser empfindlichen Rechnung, bei der schon wenige Sekunden einen merklichen Unterschied machen, etwas andere Bestimmungen für die Sonne verwendete. So unterscheidet sich die Länge der Sonne bei \textsc{Piazzi} im Februar um eine halbe Minute von unserer, obwohl gerade hier in der Nähe der Quadratur der Einfluss der Sonnenlänge geringer ist als in anderen Lagen. Dr.\ \textsc{Gauss} hält es daher für möglicherweise nützlich, die Fehler der
\SourceLeaf{208}%
Sonnentafeln für diese Zeiten anhand sehr genauer Beobachtungen zu bestimmen und die Orte der Sonne danach zu verbessern. Diese \textit{vierten} Elemente lauten nun wie folgt:
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphel $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$326^{\circ}\ 27^{\prime}\ 38^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$81\quad0\ 44$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 36\ 57$\\
Logarithmus der großen Halbachse $\ .$&$0.4420527$\\
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0825017$\\
Epoche 1800 31. Dez.\ $\ .\ .\ .\ .\ .\ .\ .$&$77^{\circ}\ 36^{\prime}\ 34^{\prime\prime}$\\[4pt]
\multicolumn{2}{c}{Hieraus:}\\[3pt]
größte Mittelpunktsgleichung $\ .\ .\ .\ .$&$9^{\circ}\ 27^{\prime}\ 41^{\prime\prime}$\\
\multicolumn{2}{l}{tägliche mittlere heliozentrische tropische Bewegung}\\
$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$770^{\prime\prime}914$
\end{tabular}}
\end{center}
Aus diesen Elementen hat Dr.\ \textsc{Gauss} die folgenden Orte der \textit{Ceres Ferdinandea} vorausberechnet. Die Zeit ist mittlere Zeit für Mitternacht in \textit{Palermo}.
\begin{center}
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|r|r|r|r|r}
1801&\shortstack{Geozentrische\\Länge}&\shortstack{Geozentrische\\Breite\\nördlich}&\shortstack{Logarithmus\\des Abstands\\von der $\Earth$}&\shortstack{Logarithmus\\des Abstands\\von der $\odot$}&\shortstack{Verhältnis\\der sichtbaren\\Helligkeit}\\\hline
November 25&$5^{\mathrm z}\ 20^{\circ}\ 16^{\prime}$&$9^{\circ}\ 25^{\prime}$&$0.42181$&$0.40468$&$0.6102$\\
Dezember 1&$5\ 22\ 15$&$9\ 48$&$0.40940$&$0.40472$&$0.6459$\\
7&$5\ 24\ 7$&$10\ 12$&$0.39643$&$0.40479$&$0.6855$\\
13&$5\ 25\ 51$&$10\ 37$&$0.38296$&$0.40488$&$0.7290$\\
19&$5\ 27\ 27$&$11\ 4$&$0.36902$&$0.40499$&$0.7770$\\
25&$5\ 28\ 53$&$11\ 32$&$0.35468$&$0.40512$&$0.8295$\\
31&$6\ 0\ 10$&$12\ 1$&$0.34000$&$0.40528$&$0.8869$
\end{tabular}}
\end{center}
\Needspace{12\baselineskip}
Falls man den Ort des Planeten nach diesen Elementen genauer oder für eine längere Zeit berechnen möchte, geben wir dafür hier noch folgende Formeln:

\begin{center}1) Zur Berechnung der Mittelpunktsgleichung $=M$\end{center}
\[
\begin{aligned}
M={}&-34005^{\prime\prime}494\ \mathrm{Sin.\ Anom.\ med.}\\
&+1750^{\prime\prime}951\ \mathrm{Sin.}\ 2\ \mathrm{A.\ m.}-124^{\prime\prime}951\ \mathrm{Sin.}\ 3\ \mathrm{A.\ m}\\
&+10^{\prime\prime}192\ \mathrm{Sin.}\ 4\ \mathrm{A.\ m.}-0^{\prime\prime}901\ \mathrm{Sin.}\ 5\ \mathrm{A.\ m.}\\
&+0^{\prime\prime}083\ \mathrm{Sin.}\ 6\ \mathrm{A.\ m.}
\end{aligned}
\]
\begin{center}2) Für den Radiusvektor $=r$\end{center}
\[
\begin{aligned}
r={}&2.776695+0.2373586\ \mathrm{Cosin.\ Anom.\ med.}\\
&-0.0093752\ \mathrm{Cosin.}\ 2\ \mathrm{A.\ m.}\\
&+0.0005789\ \mathrm{Cosin.}\ 3\ \mathrm{A.\ m.}\\
&-0.0000423\ \mathrm{Cosin.}\ 4\ \mathrm{A.\ m.}\\
&+0.0000034\ \mathrm{Cosin.}\ 5\ \mathrm{A.\ m.}\\
&-0.0000003\ \mathrm{Cosin.}\ 6\ \mathrm{A.\ m.}
\end{aligned}
\]
\[
\text{Oder:}\quad r=\frac{7.60570}{2.767278\pm0.2283053\ \mathrm{Cosin.\ Anom.\ ver.}}
\]
\begin{center}3) Für die heliozentrische Breite $=\lambda$.\end{center}
\[
\mathrm{Log.\ Sin.}\ \lambda=9.2653438+\mathrm{Log.\ Sin.\ Arg.\ Latit.}
\]
\begin{center}4) Für die Reduktion der heliozentrischen Länge auf die Erdbahn $=\varepsilon$.\end{center}
\[
\begin{aligned}
\alpha)&\quad\mathrm{Log.\ Tang.}\ \varphi=9.9925025+\mathrm{Log.\ Tang.\ Arg.\ Latit.}\\
\beta)&\quad\varepsilon=\mathrm{Arg.\ Latit.}-\varphi.
\end{aligned}
\]
\begin{center}5) Für die Reduktion des Radiusvektors oder die verkürzte Distanz $=\rho$.\end{center}
\[
\rho=\mathrm{Cosin.\ Latit.\ helioc.}\times\mathrm{Distant.\ vera.}
\]
\begin{center}Oder für den Logarithmus der Verkürzung selbst $=\mathrm{Log.}\ \mu$.\end{center}
\[
\mathrm{Log.}\ \mu=10.000000-\mathrm{Log.\ Cosin.\ Latit.\ helioc.}
\]
\begin{center}6) Für die Aberration des Lichts in Länge, Breite, Rektaszension und Deklination $=a$.\end{center}
\[
\begin{aligned}
\mathrm{Log.}\ a={}&\pm\mathrm{Log.\ Dist.}\ \text{à}\ \Earth+\mathrm{Log.\ mot.\ horar.\ geoc.}\\
&+\mathrm{Log.}\ 7.751007.
\end{aligned}
\]

\SourceLeaf{209}%
Wir schließen diese Nachricht mit einer Bemerkung von Dr.\ \textsc{Gauss} zur Neigung der Bahn der \textit{Ceres}, deren Größe vielen Astronomen so aufgefallen ist. Er stimmt dem Urteil einiger Astronomen völlig zu, dass uns kein physikalischer Grund dazu berechtigt, bei allen Himmelskörpern unseres Sonnensystems mit annähernd kreisförmiger Bahn auch eine geringe Neigung gegen die Ekliptik zu erwarten. Dennoch scheint ihm, dass sich das Paradoxe daran beträchtlich abschwächen und die Analogie einigermaßen retten lässt, wenn man diese Planetenbahn auf die Ebene bezieht, die ihr als Bezugsebene zukommt, nämlich auf den Sonnenäquator, wie \textsc{La Place} es bei den Bahnen der Uranusmonde getan hat (\textit{A.\ G.\ E.}\ Bd.\ II, S.\ 259). Vergleichen wir die Bahnebenen sämtlicher Planeten miteinander, zeigt sich dann, dass die Bahn der \textit{Ceres} gegen die Bahn keines anderen Planeten so stark geneigt ist wie gegen die Erdbahn. Wenn wir also die Bahn der \textit{Ceres} mit der Erdbahn vergleichen, vergleichen wir gerade die beiden Extreme unseres Sonnensystems. Denkt man sich aber eine Ebene, die ungefähr in der Mitte zwischen den Bahnebenen sämtlicher \textit{acht} Planeten liegt, so sind die Neigungen gegen diese Ebene alle klein genug. Es scheint sehr bemerkenswert, dass gerade der Sonnenäquator ungefähr so liegt, mit der einzigen Einschränkung, dass die Bahn der \textit{Ceres} ebenso wie die der Venus und des Merkur am wenigsten gegen ihn geneigt ist, etwa 3 bis 4 Grad, während die Erdbahn gerade am stärksten gegen ihn geneigt ist.
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES.]}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachricht. Ceres. Februar 1802}{de-ceres180202}
\begin{center}
{\small FORTGESETZTE NACHRICHT ÜBER DEN NEUEN HAUPTPLANETEN.\par}
[CERES.]\par
\medskip\hrule\medskip
Monatliche Correspondenz. Februar 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad „Die Übereinstimmung der Deklinationen in den Beobachtungen \textsc{Piazzi}s sowohl untereinander als auch mit der Rechnung ist tatsächlich bewundernswert. Gerade das bestärkt meine Hoffnung, dass meine Elemente für die Auffindung genau genug sein werden. Denn gerade die Breitenbeobachtungen, die am stärksten von den Deklinationen abhängen, haben den größten Einfluss auf die Übereinstimmung der Elemente. Eine Änderung um $20^{\prime\prime}$ in der Breite würde die Ellipse völlig verändern, wenn man sie bei den äußeren Beobachtungen positiv und bei den mittleren negativ anbrächte oder umgekehrt. Damit hängt eine weitere Bemerkung zusammen, die aber erst dann ihren vollen Wert erhält, wenn die Wiederauffindung gelungen ist und die aus den Beobachtungen abgeleiteten Elemente bestätigt hat. In diesem Fall werden wir die Wiederauffindung hauptsächlich der starken Neigung der Bahn verdanken. Fiele die Bahn mit der Ekliptik zusammen, so müsste man wohl auf die Wiederauffindung verzichten. Zumindest wäre die Ungewissheit in der Länge nach einem Jahr außerordentlich groß und betrüge vielleicht ein paar Zeichen, obwohl diese Zone dann fast gar keine Breite hätte. Der Grund ist leicht einzusehen. Dann wären zur Bestimmung der Ellipse zwingend vier Längen erforderlich. Zwei äußere und eine mittlere Beobachtung ließen sich folglich durch unendlich viele Ellipsen und vielleicht auch durch Parabeln und Hyperbeln vollkommen darstellen. Bei der Kürze der Beobachtungsreihe ist leicht abzusehen,
\SourceLeaf{210}%
dass Elemente, die zwei äußere und eine mittlere Beobachtung darstellen, auch von der ganzen Reihe nur wenig abweichen können. Der Kegelschnitt wäre folglich fast ganz unbestimmt...“

Wie richtig Dr.\ \textsc{Gauss} dies beurteilt hat, liegt nun bei der Wiederauffindung der \textit{Ceres} zutage. Die enge Übereinstimmung seiner Elemente mit den jetzigen Beobachtungen bestätigt es. Ja, ohne die scharfsinnigen Bemühungen und Berechnungen von Dr.\ \textsc{Gauss} hätten wir die \textit{Ceres} vielleicht nicht wiedergefunden. Der größere und schönere Teil des Verdienstes gebührt daher ihm. Dieser Meinung ist auch der verehrte Dr.\ \textsc{Olbers}. Er schreibt an den Herausgeber: „Mit Vergnügen werden Sie bemerkt haben, wie genau die Ellipse von Dr.\ \textsc{Gauss} mit den Beobachtungen der \textit{Ceres} übereinstimmt. Teilen Sie dies doch diesem verehrten Gelehrten mit und übermitteln Sie ihm dabei meine ganz besondere Hochachtung. Ohne seine mühsamen Untersuchungen über die elliptischen Elemente dieses Planeten hätten wir ihn vielleicht überhaupt nicht wiedergefunden. Ich jedenfalls hätte ihn nicht so weit östlich gesucht.“
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTE V--VII.]}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres Ferdinandea. März 1802}{de-ceres180203}
\begin{center}
{\small FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPTPLANETEN.\par}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band V. S.\ 263—282. März 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad „Ich kann nicht umhin, schreibt dieser verdienstvolle Gelehrte [\textsc{Gauss}], hier noch zu erwähnen, was für eine Wohltat es bei dieser Gelegenheit für die Astronomie war, dass es eine Zeitschrift wie die M.\ C.\ gab. Wie lau und gleichgültig hätte man die Entdeckung \textsc{Piazzi}s aufgenommen, wenn Sie nicht durch Ihre Zeitschrift alle Nachrichten darüber gesammelt, so schnell wie möglich verbreitet, das allgemeine Interesse geweckt, die Gründe dafür und dagegen abgewogen und es höchst wahrscheinlich gemacht hätten, dass dieses Gestirn ein Planet ist. Wahrscheinlich hätten sich nur wenige Astronomen die Mühe gemacht, es wieder zu suchen, da selbst der Lehrer und Meister aller heutigen Astronomen noch vor Kurzem so stark am neuen Planeten zweifelte?“ —\quad —\quad —

—\quad —\quad Im Dezemberheft des vorigen Jahres, S.\ 646 [S.\ 203 dieses Bandes], haben wir unseren Lesern alle Bahnelemente mitgeteilt, die Dr.\ \textsc{Gauss} nacheinander berechnet und anhand der Beobachtungen \textsc{Piazzi}s bis zum \textit{vierten Mal} verbessert hatte. An diesen \textit{vierten} Elementen hatte Dr.\ \textsc{Gauss} später noch die folgenden kleinen Änderungen vorgenommen:
\begin{quote}
$\AscendingNode\ 81^{\circ}\ 0^{\prime}\ 13^{\prime\prime}39$, Aphel $326^{\circ}\ 27^{\prime}\ 41^{\prime\prime}93$, Epoche $77^{\circ}\ 36^{\prime}\ 38^{\prime\prime}35$, Neigung $10^{\circ}\ 37^{\prime}\ 1^{\prime\prime}98$.
\end{quote}
Das Übrige blieb unverändert. —\quad —

—\quad —\quad —\quad Im vorangegangenen Februarheft, S.\ 178, haben wir bereits erwähnt, dass uns Dr.\ \textsc{Gauss} noch vor der Auffindung der \textit{Ceres} eine zum \textit{fünften Mal} verbesserte Bahn dieses Planeten zugeschickt hatte. Wir wollen daher auch diese Bahn vorerst zur historischen Kenntnis unserer astronomischen Leser gelangen lassen. Dr.\ \textsc{Gauss} berechnete die elliptische Bahn anhand der Beobachtungen \textsc{Piazzi}s wiederholt und mit großer Sorgfalt, wobei er Nutation, Aberration und Parallaxe aufs Genaueste berücksichtigte. Daraus ergaben sich die folgenden fünften Elemente:
\SourceLeaf{211}%
\begin{center}
(V)\par\smallskip
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Aphel $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$324^{\circ}\ 37^{\prime}\ 11^{\prime\prime}$\\
$\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$80\ 59\ 12$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 37\ 9^{\prime\prime}55$\\
Logarithmus der großen Halbachse&$0.4446804$\\
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0879111$\\
tägliche mittlere heliozentrische mittlere Bewegung&$763^{\prime\prime}950$\\
Epoche 1800 31. Dezember $\ .\ .\ .\ .$&$78^{\circ}\ 5^{\prime}\ 16^{\prime\prime}6$
\end{tabular}}
\end{center}
Es wäre überflüssig, hier die schöne Übereinstimmung dieser Elemente mit den Beobachtungen \textsc{Piazzi}s zu zeigen, die Dr.\ \textsc{Gauss} aufs Sorgfältigste berechnet und bis auf ein paar Sekunden genau dargestellt hatte.

Als ich Dr.\ \textsc{Gauss} die Nachricht von der glücklichen Auffindung der so sehnlich erwarteten \textit{Ceres} und meine drei ersten Beobachtungen von ihr mitgeteilt hatte, berechnete er sie nach Erhalt als Erstes gleich nach seinen oben angegebenen V\textsuperscript{ten} Elementen. Er fand für die erste Beobachtung vom 7. Dezember in der Rektaszension einen Fehler von $+24^{\prime}\ 8^{\prime\prime}$; für die zweite vom 11. Januar von $+30^{\prime}\ 53^{\prime\prime}$; für die dritte vom 16. Januar von $+31^{\prime}\ 53^{\prime\prime}$. Nach seinen IV\textsuperscript{ten} (verbesserten) Elementen weichen sie bei einer Überschlagsrechnung in derselben Reihenfolge so ab: $+14\frac12$ Minuten $+19\frac34$ Minuten $+20\frac12$ Minuten. Dass diese IV Elemente der Wahrheit etwas näher kommen als die V\textsuperscript{ten}, hält Dr.\ \textsc{Gauss} für Zufall; vielleicht liegt es aber auch zum Teil daran, wie sich die Störungen durch die Planeten auf die Beobachtungen \textsc{Piazzi}s auswirken, besonders auf die Breiten. Soweit Dr.\ \textsc{Gauss} aus den beiden ersten Beobachtungen von \textsc{Olbers} schließen konnte, die er inzwischen erhalten hatte, stimmten die Breiten mit beiden Sätzen von Elementen bis auf ein paar Minuten überein, und der Unterschied in den Deklinationen war hauptsächlich nur eine Folge der Unterschiede in der Länge. Bevor Dr.\ \textsc{Gauss} weitere Beobachtungen von mir erhielt, konnte er jedoch der Versuchung nicht widerstehen, seine Elemente vorläufig zu berichtigen. Dabei hielt er sich an meine beiden Rektaszensionen vom 7. Dezember und 16. Januar und fand so die folgenden VI\textsuperscript{ten} Elemente nach einer mit aller möglichen Sorgfalt ausgeführten Rechnung. Diese Sorgfalt war umso nötiger, als der geringste Fehler die ganze Arbeit nutzlos gemacht hätte.
\begin{center}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l l}
Epoche 1801 Palermer Meridian $\ .\ .$&$77^{\circ}\ 24^{\prime}\ 55^{\prime\prime}9$\\
—\quad1802\quad—\quad— $\ .\ .$&$155\ 33\ 35.1$\\
Tägliche mittlere tropische Bewegung&$770^{\prime\prime}7376$\\
Tropische Umlaufzeit $\ .\ .\ .\ .\ .\ .$&1681 Tage 12 St.\ 9 Min.\\
Logarithmus der großen Halbachse&$0.4421189$
\end{tabular}
\par\smallskip
$\left.\begin{array}{lr}
\text{Aphel}\ .\ .\ .\ .\ .\ .\ .\ .\ .&326^{\circ}\ 14^{\prime}\ 45^{\prime\prime}\\
\AscendingNode\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&80\ 58\ 55
\end{array}\right\}\quad\begin{gathered}
\text{31. Dezember 1800,}\\
\text{siderisch ruhend angenommen}
\end{gathered}$
\par\smallskip
\begin{tabular}{l r}
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.08086253$\\
größte Mittelpunktsgleichung $\ .\ .\ .$&$9^{\circ}\ 16^{\prime}\ 23^{\prime\prime}$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10\ 37\ 51$
\end{tabular}}
\end{center}
Es lag in der Natur der bei dieser Rechnung verwendeten Methode, dass diese Elemente die Beobachtungen \textsc{Piazzi}s fast ebenso genau darstellen wie die V\textsuperscript{ten} Elemente. Es war jedoch nicht zu erwarten, dass gleich durch diese erste Verbesserung die Fehler bei den beiden neuen Beobachtungen sogleich von einem halben Grad auf null gebracht würden. Als Dr.\ \textsc{Gauss} inzwischen die beiden zugrunde gelegten Rektaszensionen nach diesen neuen Elementen berechnet hatte, fand er die Übereinstimmung doch größer, als er gehofft hatte. Der Fehler bei der ersten Beobachtung betrug nur $+3^{\prime\prime}0$, bei der letzten $+9^{\prime\prime}9$. Dr.\ \textsc{Gauss} hatte ferner drei neue Beobachtungen von mir, die ich ihm unterdessen geschickt hatte, nach diesen Elementen berechnet und fand die folgende Übereinstimmung in den Rektaszensionen.

\GaussNewcommand{\CeresSymbol}{\Ceres}
\SourceLeaf{212}%
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r}
\multicolumn{2}{c|}{Seeberg}&\shortstack{Berechnete\\Rektaszension $\Ceres$}&Unterschied&\shortstack{Berechnete\\Deklination}\\\hline
1801 Dezember&7&$178^{\circ}\ 33^{\prime}\ 33^{\prime\prime}6$&$+3^{\prime\prime}0$&$11^{\circ}\ 47^{\prime}\ 33^{\prime\prime}$ N\\
1802 Januar&11&$186\ 46\ 9.3$&$+19.3$&$11\ 15\ 41$\\
—&; 16&$187\ 28\ 3.1$&$+9.9$&$11\ 26\ 40$\\
—&22&$188\ 6\ 45.9$&$+20.1$&$11\ 45\ 18$\\
—&25&$188\ 21\ 6.5$&$+27.3$&$11\ 56\ 49$
\end{tabular}}
\end{center}
Da bei der Bestimmung dieser Elemente nur die Breiten \textsc{Piazzi}s verwendet wurden und diese alle sehr nahe beim Knoten liegen, kann man für die Neigung noch keine große Genauigkeit erwarten. Nach einer Überschlagsrechnung mit den Deklinationen von \textsc{Olbers} glaubt Dr.\ \textsc{Gauss} jedoch, dass die Neigung kaum um mehr als eine Minute fehlerhaft sein dürfte. Das ist auch ein neuer Beleg für die ausgezeichnete Güte der Deklinationen \textsc{Piazzi}s.

Diese VI\textsuperscript{ten} Elemente werden später noch erhebliche Verbesserungen brauchen. Je weiter die Beobachtungen auseinanderliegen, desto sicherer fallen die Verbesserungen aus, verglichen mit einer möglichst genauen Anpassung der Elemente an die schon vorhandenen Beobachtungen durch Dr.\ \textsc{Gauss}. Dr.\ \textsc{Gauss} ist jedoch ein so geübter und unermüdlicher Rechner, dass ihm die Bestimmung neuer Elemente gar keine Mühe zu machen scheint. Ehe ich mich versah und ehe ich ihm meine Beobachtung vom 26. Januar zugeschickt hatte, überraschte er mich schon mit einer VII\textsuperscript{ten} Bahn der \textit{Ceres}. Dazu verwendete er anstelle meiner Beobachtung vom 16. die vom 25. Januar und erhielt damit die folgenden (VII) Elemente.
\begin{center}
(VII)
\par\smallskip
{\small
$\text{Epoche 1801}\ \left\{
}
\end{center}
Hier wurden wiederum nur die Breiten \textsc{Piazzi}s verwendet. Diese Elemente stellen auch sämtliche Beobachtungen aus Palermo so genau wie möglich dar und stimmen jetzt auch besser mit meinen Beobachtungen überein, wie die folgende Übersicht zeigt:
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}
\expandafter\def\csname HistoricalNoteText18\endcsname{Damit wir auch hier nichts versäumen, was dazu beitragen kann, diesen Planeten möglichst lange und mit größtmöglicher Genauigkeit zu beobachten, werden wir jetzt, solange noch Zeit ist, alle Sterne vorab sehr genau zu bestimmen suchen, die in dem Teil der scheinbaren Bahn der \textit{Ceres} liegen werden, in dem man den Planeten nicht mehr im Meridian, sondern in seiner westlichen Quadratur nur mit Äquatorialinstrumenten oder parallaktischen Fernrohren beobachten kann. Diesen Beobachtungen ist auch deshalb größere Aufmerksamkeit zu widmen, weil sie für die Bestimmung des \textit{Radiusvektors} am günstigsten sein werden.}
\SourceLeaf{213}%
Es wäre für Dr.\ \textsc{Gauss} ein Leichtes, die oben gezeigte geringe Abweichung der Rechnung von allen bisher von mir beobachteten Rektaszensionen ganz verschwinden zu lassen. Da wir aber jetzt fast jede Woche von der Verbesserung dieser Elemente eine größere Genauigkeit erwarten können und sie auf jeden Fall hinreichend genau sind, um \textit{Ceres} noch lange aufzufinden, hält es Dr.\ \textsc{Gauss} selbst vorerst für das Beste, die Beobachtungen noch eine Zeit lang mit \textit{denselben Elementen} zu vergleichen und vor allem noch eine etwas größere Zahl genauer Deklinationen abzuwarten. Schon die geringe Abweichung, die die obige Tabelle zeigt, und die zu geringe Zahl zuverlässiger Deklinationen machen deutlich, dass es zur weiweitern Berichtigung der VII Elemente noch zu früh ist. Die Bahn der \textit{Ceres} ist ja wegen der Störungen durch die Einwirkung der übrigen Planeten keine vollkommene Ellipse. Diese Störungen müssen erst berechnet werden, ehe man die \textit{wahre} elliptische Bahn erhalten kann. —\quad —\quad —\quad Bei der jetzigen Lage, in der \textit{Ceres} bereits fast ein Viertel ihrer Bahn beschrieben hat, darf sich Dr.\ \textsc{Gauss} immerhin der Hoffnung hingeben, dass sich diese VII Elemente von den wahren Elementen der Bahn wohl nicht sehr stark unterscheiden. Mit allen Beobachtungen, auf die in diesem Jahr noch zu hoffen ist, bevor \textit{Ceres} unsichtbar wird\HistoricalNote{18}, hofft er diese Elemente so genau machen zu können, dass man sich damit bei einer Rückrechnung um 44 Jahre bis zu \textsc{Mayer}s Beobachtungen in der Länge um weniger als einen Grad und in der Breite nur um wenige Minuten irren kann. Sollte sich \textit{Ceres} anders als \textit{Uranus} in keinem älteren Sternverzeichnis finden, wird man ihre mittlere Bewegung freilich nur schrittweise genauer kennenlernen. Dann wird man noch lange jedes Jahr etwas hinzusetzen und verbessern müssen. —\quad —\quad —

Um unseren astronomischen Lesern auch künftig die Suche nach \textit{Ceres} zu erleichtern, teilen wir ihnen hier wieder eine kurze \textit{Ephemeride} ihres Laufs für die nächsten zwei Monate mit. Dr.\ \textsc{Gauss} hat sie nach seinen letzten und VII Elementen berechnet. Im April werden diese Stellungen hoffentlich um höchstens eine Minute vom Himmel abweichen.
\begin{center}
Stellungen der \textit{Ceres} im März und April 1802 für Mitternacht, mittlere Seeberger Zeit.
\par\smallskip
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Rektasz. $\Ceres$\\in Grad}&Dekl.&Rektasz. in Zeit\\\hline
März&1&$186^{\circ}\ 41^{\prime}$&$15^{\circ}\ 30^{\prime}$ N&$12^{\mathrm u}\ 26^{\mathrm m}\ 45^{\mathrm s}$\\
&4&$186\ 11$&$15\ 50$&$12\ 24\ 45$\\
&7&$185\ 39$&$16\ 10$&$12\ 22\ 36$\\
&10&$185\quad5$&$16\ 29$&$12\ 20\ 18$\\
&13&$184\ 28$&$16\ 47$&$12\ 17\ 53$\\
&16&$183\ 51$&$17\quad4$&$12\ 15\ 24$\\
&19&$183\ 13$&$17\ 19$&$12\ 12\ 50$\\
&22&$182\ 34$&$17\ 33$&$12\ 10\ 15$\\
&25&$181\ 55$&$17\ 44$&$12\quad7\ 40$
\end{tabular}
\par\smallskip
\begin{tabular}{r r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Rektasz. $\Ceres$\\in Grad}&Dekl.&Rektasz. in Zeit\\\hline
März&28&$181^{\circ}\ 17^{\prime}$&$17^{\circ}\ 54^{\prime}$ N&$12^{\mathrm u}\quad5^{\mathrm m}\quad7^{\mathrm s}$\\
&31&$180\ 39$&$18\quad1$&$12\quad2\ 37$\\
April&3&$180\quad3$&$18\quad6$&$12\quad0\ 12$\\
&6&$179\ 29$&$18\quad9$&$11\ 57\ 54$\\
&9&$178\ 56$&$18\ 10$&$11\ 55\ 45$\\
&12&$178\ 26$&$18\quad9$&$11\ 53\ 46$\\
&15&$177\ 59$&$18\quad5$&$11\ 51\ 57$\\
&18&$177\ 35$&$17\ 59\frac12$&$11\ 50\ 20$
\end{tabular}}
\end{center}
Diesen Ephemeriden fügt Dr.\ \textsc{Gauss} noch die folgenden wichtigen Bemerkungen hinzu, die er daraus abgeleitet hat:

„Der Gegenschein des Planeten fällt auf den Nachmittag des 17. März. Um diese Zeit lässt er sich am günstigsten beobachten. Kurz vor der Opposition hat er den kleinsten Abstand von der Erde
\SourceLeaf{214}%
erreicht $=1.6025$. Ungefähr zur selben Zeit (etwas früher) erreicht er seine größte nördliche geozentrische Breite $=17^{\circ}\ 9^{\prime}$, und etwas später seine schnellste rückläufige Bewegung mit täglich etwa 13 Min. in Rektaszension. Die nördliche Deklination nimmt noch bis Anfang April zu; ungefähr am 9. April wird der Lauf wieder südlich.“ —\quad —\quad —
\begin{flushright}[\textsc{von Zach}.]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTE VII.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres Ferdinandea. April 1802}{de-ceres180204}
\begin{center}
{\small FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPTPLANETEN.\par}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz Band V. S.\ 379—404. April 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad Die VII. elliptische Bahn des \textit{neuen Planeten}, die \textsc{Gauß} bestimmt hat, [S.\ 207 dieses Bandes] stimmt weiterhin genau mit unseren fortgesetzten Beobachtungen dieses planetarischen Himmelskörpers überein, wie die folgende Berechnung und der Vergleich von Dr.\ \textsc{Gauß} hinreichend zeigen.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{\shortstack{Seeberg\\1802}}&\shortstack{Berechnete\\Rektaszension\\$\Ceres$}&\shortstack{Unter-\\schied}&\shortstack{Berechnete\\nördliche\\Deklination}&\shortstack{Unter-\\schied}\\\hline
Februar&19&$187^{\circ}\ 58^{\prime}\ 23^{\prime\prime}8$&$-4^{\prime\prime}1$&$14^{\circ}\ 20^{\prime}\ 24^{\prime\prime}0$&$+21^{\prime\prime}1$\\
—&26&$187\quad7\ 34.4$&$+1.0$&$15\quad9\ 20.1$&$+25.8$\\
—&27&$186\ 58\ 53.2$&$+5.8$&$15\ 16\ 20.2$&$+26.3$\\
—&28&$186\ 49\ 51.9$&$+3.7$&$15\ 23\ 19.1$&$+18.1$\\
März&1&$186\ 40\ 31.4$&$+3.5$&$15\ 30\ 16.0$&$+34.9$\\
—&2&$186\ 30\ 52.2$&$+3.3$&$15\ 37\ 10.6$&$\ .\ .\ .$\\
—&3&$186\ 20\ 55.1$&$+2.6$&$15\ 44\quad2.0$&$+19.7$
\end{tabular}}
\end{center}
Die Rektaszensionen stimmen also weiterhin ausgezeichnet überein, und der Fehler in der Deklination scheint sich wenig oder gar nicht geändert zu haben. Lässt man die Beobachtung vom 1. März weg, so läge er im Mittel aus fünf Beobachtungen bei $+22^{\prime\prime}$. —\quad —\quad —

Oberamtmann Dr.\ \textsc{Schröter} beobachtet den Durchmesser der \textit{Ceres} weiterhin regelmäßig. Hier folgen einige seiner Beobachtungen, die Dr.\ \textsc{Gauß} berechnet und uns freundlicherweise mitgeteilt hat.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r l r l r}
\multicolumn{3}{c}{Scheinbarer Durchmesser}&\multicolumn{2}{c}{\shortstack{Berechneter Durchmesser\\im Abstand 1.}}\\[5pt]
1802 Januar 10&$\ .\ .\ .\ .$&$2^{\prime\prime}500$&$\ .\ .\ .\ .\ .\ .$&$5^{\prime\prime}16$\\
25&$\ .\ .\ .\ .$&$2.514$&$\ .\ .\ .\ .\ \raisebox{.5ex}{.}\ .$&$4.77$\\
26&$\ .\ .\ .\ .$&$2.687$&$\ .\ .\ .\ .\ .\ .$&$5.07$\\
28&$\ .\ .\ .\ .$&$2.774$&$\ .\ .\ .\ .\ .\ .$&$5.18$\\
31&$\ .\ .\ .\ .$&$2.930$&$\ .\ .\ .\ .\ .\ .$&$5.38$\\
Februar 5&$\ .\ .\ .\ .$&$3.120$&$\ .\ .\ .\ .\ .\ .$&$5.59$\\
10&$\ .\ .\ .\ .$&$3.342$&$\ .\ .\ .\ .\ .\ .$&$5.90$
\end{tabular}}
\end{center}
\SourceLeaf{215}%

Das Mittel wäre $5^{\prime\prime}29=0.308$ der Erde oder 529 geografische Meilen, einschließlich des. atmosphärischen Nebels. Nach \textsc{Schröter}s Messung der scharf begrenzten Scheibe betrüge deren Durchmesser nur $3^{\prime\prime}44$ in der Entfernung $=1$, also fast genau $\tfrac15$ des Erddurchmessers. Damit wäre sie beträchtlich kleiner als unser Mond. Kein Wunder also, dass uns ein solches Planetchen so lange verborgen geblieben ist!

Da die VII. Ellipse für die \textit{Ceres}-Bahn von \textsc{Gauß} die Beobachtungen dieses Planeten weiterhin recht genau wiedergibt, teilen wir unseren astronomischen Lesern noch rechtzeitig eine Fortsetzung der \textit{Ephemeride} ihres Laufs für die nächsten drei Monate mit. Dr.\ \textsc{Gauß} hat die Berechnung freundlicherweise übernommen. Freilich ist kaum zu glauben, dass \textit{Ceres} bis dahin sichtbar bleibt. Schon jetzt, am 27. und 28. März, beobachten wir bei diesem Planeten eine so rasche Veränderung des Lichts, dass wir geneigt sind, sie ganz anderen Ursachen zuzuschreiben als dem Zustand unserer Atmosphäre oder der Entfernung des Planeten von der Erde. Astronomen, die mit Äquatorial- und parallaktischen Instrumenten ausgestattet sind und nichts unversucht lassen wollen, können sich damit die immer schwieriger werdende Suche nach Ceres erheblich erleichtern.
\begin{center}
Stellungen der \textit{Ceres} im April, Mai und Juni 1802 für Mitternacht, mittlere Seeberger Zeit.\par\medskip
{\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
}
\end{center}

\textit{Ceres} kommt zum Stillstand und wird am 2. Mai in der Länge bei $5^{\mathrm z}\ 19^{\circ}\ 45^{\prime}$ und am 9. Mai in der R.A. bei $176^{\circ}\ 15^{\prime}$ wieder rechtläufig. Die rückläufige Bewegung beträgt diesmal in der Länge $13^{\circ}\ 10^{\prime}$ und dauert 92 Tage. In der R.A. beträgt sie $12^{\circ}\ 27^{\prime}$ und dauert 93 Tage. Das Verhältnis der Lichtstärke des Planeten hat Dr.\ \textsc{Gauß} unter Vernachlässigung der Größe der Phase wie folgt berechnet.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
%
}
\end{center}
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTE VII.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\SourceLeaf{216}%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Ceres Ferdinandea. Mai 1802}{de-ceres180205}
\begin{center}
{\small FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPT-PLANETEN.\par}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band V. S.\ 462—481. Mai 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad Für die Zeit bis zum 3. März haben wir im vorigen Heft auf S.\ 389 [S.\ 209 dieses Bandes] die Übereinstimmung unserer Beobachtungen mit den Elementen von \textsc{Gauß} angegeben. Seitdem hat Dr.\ \textsc{Gauß} den Vergleich fortgesetzt, wie hier zu sehen ist.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{0.92}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{\shortstack{Seeberg\\1802}}&\shortstack{Berechnete\\R.A. der $\Ceres$}&\shortstack{Unter-\\schied}&\shortstack{Berechnete\\Dekl. der $\Ceres$}&\shortstack{Unter-\\schied}\\\hline
März&6&$185^{\circ}\ 49^{\prime}\ 23^{\prime\prime}3$&$+4^{\prime\prime}6$&$16^{\circ}\quad4^{\prime}\ 12^{\prime\prime}2$&$+23^{\prime\prime}0$\\
—&7&$185\ 38\ 22.0$&$+6.1$&$16\ 10\ 45.6$&$+29.7$\\
—&10&$185\quad3\ 57.2$&$+8.3$&$16\ 29\ 48.4$&$+29.5$\\
—&11&$184\ 52\quad5.2$&$+9.4$&$16\ 35\ 55.2$&$\ .\ .\ .\ .\ .$\\
—&15&$184\quad3\quad2.9$&$+10.9$&$16\ 58\ 58.2$&$+27.5$\\
—&16&$183\ 50\ 28.4$&$+9.4$&$17\quad4\ 20.6$&$+21.7$\\
—&17&$183\ 37\ 48.5$&$+13.7$&$17\quad9\ 32.6$&$+26.2$\\
—&18&$183\ 25\quad3.2$&$+12.5$&$17\ 14\ 34.4$&$+29.1$\\
—&19&$183\ 12\ 14.4$&$+15.8$&$17\ 19\ 25.1$&$+34.3$
\end{tabular}}
\end{center}

Dr.\ \textsc{Gauß} verglich auch zwei \textit{Greenwicher} Beobachtungen mit seinen Elementen, und die Rektaszensionen stimmen aufs Genaueste mit unseren überein, wenn man, wie oben, als unzweifelhaft voraussetzt, dass bei der Beobachtung vom 19. Februar die Minute versehentlich falsch notiert wurde.
\begin{center}
{\small\setlength{\tabcolsep}{2.8pt}\GaussNewcommand{\arraystretch}{0.92}
\begin{tabular}{l r|r|r|r|r|r|r}
\multicolumn{2}{c|}{}&&\multicolumn{2}{c|}{Unterschied bei}&&\multicolumn{2}{c}{Unterschied bei}\\
\multicolumn{2}{c|}{\shortstack{Greenwich\\1802}}&\shortstack{Berechnete\\R.A. der $\Ceres$}&\shortstack{Dr.\ \textsc{Mas-}\\\textsc{kelyne}}&\textsc{v. Zach}&\shortstack{Berechnete\\Deklination\\der $\Ceres$}&\shortstack{Dr.\ \textsc{Mas-}\\\textsc{kelyne}}&\textsc{v. Zach}\\\hline
Februar&19&$187^{\circ}\ 58^{\prime}\ 13^{\prime\prime}3$&$-4^{\prime\prime}3$&$-4^{\prime\prime}1$&$14^{\circ}\ 20^{\prime}\ 36^{\prime\prime}2$&$+35^{\prime\prime}3$&$+21^{\prime\prime}1$\\
März&6&$185\ 49\quad3.8$&$+5.0$&$+4.6$&$16\quad4\ 24.0$&$+34.5$&$+23.0$
\end{tabular}}
\end{center}

Dieser Vergleich zeigt nun deutlich, dass die Beobachtungen des Planeten gegen Ende März immer stärker von der Ellipse von \textsc{Gauß} abweichen werden. Selbst wenn sie im Juni um 5 Minuten abweichen sollten, was doch unwahrscheinlich ist, wäre das \textit{völlig belanglos}. Der Fehler kann sich nämlich nur allmählich anhäufen. Wenn man also jeweils die vorausgegangenen Beobachtungen mit den Elementen oder der Ephemeride vergleicht, wird man ihn stets mit. hinreichender Genauigkeit im Voraus kennen. Dr.\ \textsc{Gauß} schreibt uns auch, er habe bereits Vorbereitungen getroffen, um die Elemente sofort wieder so ändern zu können, dass sie sich den neuesten Beobachtungen aufs Genaueste anschließen, sobald sich der Fehler auf eine Minute anhäufen sollte. Dann kann man wieder für geraume Zeit eine sehr genaue Übereinstimmung erwarten. Sobald aber die Beobachtungen für dieses Jahr abgeschlossen sind und vollständig vorliegen, will er die wahre Ellipse mit allen ihren Störungsgleichungen so genau wie möglich bestimmen.
\par\nobreak\noindent\hfill[\textsc{von Zach}.]\par
\clearpage
\endgroup
%
\begingroup
\SourceLeaf{217}%
\bigskip\Needspace{12\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten über einen neuen von Dr. Olbers entdeckten Planeten. Juni 1802}{de-pallas180206}
\fancyhead[L]{\small PALLAS}
\begin{center}
{\small FORTGESETZTE NACHRICHTEN ÜBER EINEN NEUEN, HÖCHST BEMERKENSWERTEN PLANETEN UNSERES SONNENSYSTEMS, DEN DR. OLBERS IN BREMEN ENTDECKT HAT UND DER SICH ZWISCHEN MARS UND JUPITER BEWEGT.\par}
\medskip\hrule\medskip
Monatliche Correspondenz. Band V. S.\ 591—606. Juni 1802.\par
\medskip\hrule
\end{center}\medskip
Als wir im vorigen Heft zum ersten Mal von der bemerkenswerten Entdeckung des neuen Gestirns durch \textsc{Olbers} berichteten, berechtigten uns die damals vorliegenden Beobachtungen, Berechnungen und gesammelten Erfahrungen noch nicht dazu, diesen sonderbaren Wandelstern als einen Planeten unseres Sonnensystems bekannt zu geben. Wir hatten allerdings schon die Vermutung geäußert, dass dieses durch seine Bewegung und sein Aussehen so auffällige Gestirn nicht zur Klasse der gewöhnlichen sogenannten Kometen zu rechnen sei. Doch schon beim ersten Anblick dieses Himmelskörpers war die Vermutung seiner \textit{planetarischen Natur} so stark, dass sein Entdecker es sogleich wagte, für seine Bahn einen zur Sonne konzentrischen Kreis anzusetzen, ohne es wie sonst üblich zuerst mit einer Parabel zu versuchen. Aber wie wir bereits auf S.\ 486 des vorigen Heftes mitgeteilt haben, ließen sich die vorhandenen Beobachtungen durch keinerlei Kreisbahn darstellen. So wenige es auch waren, so machte es die starke Bewegung dieses Gestirns in der Breite doch schon möglich, den Kreis bei künftigen Untersuchungen dieser Bahn für immer auszuschließen.

Dasselbe versuchte Dr.\ \textsc{Gauß}. Auch er bestätigte die Erfahrung von Dr.\ \textsc{Olbers}, dass die Bewegung der \textit{Pallas} stets schneller war, als es nach den Gesetzen von \textsc{Kepler} auf einem Kreis möglich wäre. Sobald Dr.\ \textsc{Gauß} aber die Beobachtung dieses Gestirns vom 17. April von Dr.\ \textsc{Olbers} erhalten hatte, machte er sich daran, den Kegelschnitt unabhängig von jeder Hypothese nach seiner eigenen Methode zu bestimmen, deren Vorzüge \textit{Ceres} schon so glänzend bestätigt hatte. Es war zwar abzusehen, dass die Beobachtungen mit dem Ringmikrometer für diese heikle Rechnung zu ungenau und von zu kurzer Dauer waren, zumal sich \textit{Pallas} Anfang April in einer ungünstigen Lage befand, da die Tangente an ihre geozentrische Bewegung durch den Ort der Sonne ging. Dennoch fand Dr.\ \textsc{Gauß} eine Ellipse, die sich in ihren Hauptabmessungen von der später bestimmten kaum unterschied. Das Ergebnis stimmte mit dem späteren im Großen und Ganzen darin überein, dass Pallas ein Planet zwischen Mars und Jupiter sei, dessen Bahn der Ceresbahn an einer Stelle sehr nahe kommt und bei einer sehr großen Neigung eine beträchtliche Exzentrizität aufweist.

Die Exzentrizität betrug dabei $0.3$. Sie war also größer als bei allen anderen Planeten, aber doch nicht groß genug, um \textit{Pallas} den Namen eines Planeten abzusprechen. Denn das Verhältnis der großen zur kleinen Achse beträgt $1:\BareRoot{(1-(0.3)^2)}$, also ungefähr $1:0.95$. Die Ellipse ist folglich weniger abgeflacht als die Jupiterscheibe.

Da die hierfür verwendeten Beobachtungen naturgemäß bei Weitem nicht so genau sind wie Meridianbeobachtungen, misstraute Dr.\ \textsc{Gauß} diesen Elementen aus guten Gründen und hielt ihre Veröffentlichung bis zu einer späteren Prüfung zurück. Erst als er unsere \textit{Seeberger} Meridianbeobachtungen dieses Gestirns vom 15., 18. und 19. April und danach drei Pariser Beobachtungen vom 10., 12. und 13. April erhielt, entschloss er sich mangels einer längeren Reihe genauer Beobachtungen, diese vor%
\SourceLeaf{218}%
läufigen Elemente so zu verbessern, dass sie zu sechs \textit{Seeberger} Beobachtungen vom 4., 5., 7., 15., 18. und 19. April und zu den drei \textit{Pariser} Beobachtungen passten. Dabei fand er gleich beim ersten Versuch die folgenden
\expandafter\def\csname HistoricalNoteText19\endcsname{Genau diese Voraussetzung hatte Dr.\ \textsc{Gauß} auch bei \textit{Ceres} zugrunde gelegt. Er betrachtete das Aphel und den $\AscendingNode$ als ruhend gegenüber den Fixsternen und nicht gegenüber unserem Äquinoktium.}
\Needspace{20\baselineskip}
\begin{center}
\textit{Elemente der Pallas} (I).\par\medskip
[Handschrift:] Heliozentrischer Bogen $4^{\circ}\ 11^{\prime}$\par\medskip
Bahn einer rechtläufigen Ellipse.\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\right\}\quad
\text{\shortstack{zur Zeit der Epoche\\gegenüber den Fixsternen ruhend\footnotemark}}\left\{%
}
\end{center}
\Needspace{25\baselineskip}
Mit diesen Elementen verglich Dr.\ \textsc{Gauß} nun sehr genau die \textit{Seeberger} Beobachtungen, die ihm damals vorlagen, und die übrigen, die er von uns erhielt, ebenso wie die \textit{Pariser} Beobachtungen und eine von \textsc{Olbers}. Der Vergleich ergab die folgende Übereinstimmung.
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
%
}
\end{center}
Addiert man die Unterschiede mit umgekehrten Vorzeichen zu den berechneten Werten, erhält man die Beobachtungen.

Auch hier hält Dr.\ \textsc{Gauß} wie bei \textit{Ceres} an seiner bisherigen, nachahmenswerten Gewohnheit fest, die Rektaszensionen und Deklinationen aus den Elementen selbst abzuleiten und mit den beobachteten zu vergleichen, ohne aus den beobachteten Rektaszensionen und Deklinationen \textit{beobachtete Längen und Breiten abzuleiten}. Der Grund dafür leuchtet so unmittelbar ein, dass man sich wundern muss, warum
\SourceLeaf{219}%
dieses Verfahren nicht schon längst allgemein eingeführt und angewandt worden ist. Der Aufwand ist gleich, ob man mit der Beobachtung der Rechnung einen Schritt entgegengeht oder die Rechnung ganz bis zur Beobachtung führt. Nach einem eigenen Verfahren von Dr.\ \textsc{Gauß} wird diese Parallaxenrechnung vielmehr noch etwas einfachen. Der größte Vorteil liegt aber darin, dass man die guten Beobachtungen von den möglicherweise weniger zuverlässigen trennen kann. Andernfalls kann eine falsche Deklination leicht eine gute Rektaszension verderben, sodass sich sowohl eine fehlerhafte Breite als auch eine schlechte Länge ergibt. Da im obigen Vergleich der Beobachtungen mit den Bahnelementen die Unterschiede gegen Ende immer größer werden, war abzusehen, dass ein Unterschied von $25^{\prime\prime}$ bei der kurzen Dauer der Beobachtungen noch einen sehr starken Einfluss auf die Bestimmung dieser Elemente haben musste. Die weitere Untersuchung, die Dr.\ \textsc{Gauß} unmittelbar nach diesem Vergleich vornahm, hatte ihm auch gezeigt, dass die Beobachtungen über 15 Tage, auf denen seine früheren Elemente beruhten, noch keine genaue Bahnbestimmung erlaubten, die Natur des Gestirns aber schon recht deutlich erkennen ließen. Er hat nun sofort aus der ganzen Reihe unserer \textit{Seeberger} Beobachtungen neue Elemente bestimmt, die möglichst gut zu diesen Beobachtungen vom 4. April bis zum 1. Mai passen. Da der auf der Bahn durchlaufene Bogen bereits $7^{\circ}\ 26^{\prime}$ beträgt, dürfte man zumindest an der planetarischen Natur des von \textsc{Olbers} entdeckten Gestirns wohl nicht mehr zweifeln. Die neue Ellipse dieses planetarischen Himmelskörpers ist somit die folgende.
\begin{center}
\textit{Elemente der Pallas aus 27 Tagen Seeberger Beobachtungen.}\par\medskip
(II.)\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\right\}\ \text{gegenüber den Fixsternen ruhend}\left\{%
}
\end{center}

Dr.\ \textsc{Gauß} verglich nun die ganze Reihe unserer \textit{Seeberger} Beobachtungen mit diesen Elementen und fand die folgende Übereinstimmung.
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
%
}
\end{center}
\SourceLeaf{220}%

Dr.\ \textsc{Gauß} hätte sich sehr leicht noch etwas genauer an die letzten Rektaszensionen anschließen können. Wegen der bei herannahender Dämmerung weniger zuverlässigen Deklinationen hätte er aber nicht sicher sein können, ob sich dadurch wirklich eine \textit{Verbesserung} der Bahn ergäbe. Er will daher spätere Beobachtungen abwarten, bevor er diese Elemente erneut korrigiert.

Wie dem auch sei, alle bisherigen Beobachtungen, Rechnungen und Vergleiche scheinen doch die planetarische Natur der \textit{Pallas} zu begründen und uns vor allen Zweifeln, Bedenken und unbestimmten Hypothesen zu bewahren. Dr.\ \textsc{Gauß} bemerkt nämlich in einem Schreiben ganz treffend: „Einer genauen Rechnung kann man nur eine ebenso genaue Rechnung entgegensetzen. Leere Vermutungen und vage Überlegungen genügen dazu nicht. Um Pallas im Jahr 1803 leicht wiederzufinden, werden meine Elemente II allerdings noch beträchtliche Verbesserungen brauchen und sie hoffentlich auch erhalten, wenn nur noch genügend Beobachtungen dafür gelingen. Doch \textit{beträchtlich} werden diese Verbesserungen nur für die Bestimmung des Ortes im Jahr 1803 sein. Für die \textit{planetarische} oder \textit{nichtplanetarische Natur} der \textit{Pallas} sind sie es nicht.“

Schon nach den früher gefundenen Elementen kam die Bahn der \textit{Pallas} der Ceresbahn sehr nahe, dort, wo ihr aufsteigender Knoten auf der Ceresbahn liegt. Das brachte Dr.\ \textsc{Olbers} auf die Vermutung, dass sich die Bahnen der \textit{Pallas} und der \textit{Ceres} tatsächlich schneiden und vielleicht wie zwei Glieder einer Kette ineinandergreifen. Dr.\ \textsc{Gauß} hat die Abstände der \textit{Pallas} und der \textit{Ceres} auf der Knotenlinie ihrer Bahnen überschlagen. Er fand bei $\DescendingNode$ für den Abstand der \textit{Pallas} von der Sonne $2.86$ und für den der \textit{Ceres} $2.93$. Bei $\AscendingNode$ sind die Abstände weniger ähnlich. Die Reihe der Beobachtungen ist aber noch zu kurz, um die Möglichkeit ausschließen zu können, dass die Abstände an dieser Stelle vielleicht genau gleich sind. Dr.\ \textsc{Gauß} will der Rechnung ganz ihren Lauf lassen und schlechterdings nichts Hypothetisches einmischen. Es ist freilich noch zu früh, sich in Hypothesen zu vertiefen. Wenn es gelingt, \textit{Pallas} im nächsten Jahr wiederzufinden, werden wir stattdessen bald Gewissheit haben.

Zu welchen Spekulationen über die Entstehung und Geschichte unseres Planetensystems wird dieser sonderbare Himmelskörper unterdessen Anlass geben? Welch unerwartet große Neigung für einen Planeten! Und wie auffällig ist die Lage seiner Bahn gegenüber der Ceresbahn! Diese brachte Dr.\ \textsc{Olbers} auf den Gedanken, dass beide Planeten wohl nur \textit{Überreste} eines einzigen sein könnten, den der Stoß eines Kometen zertrümmert hat. Wer hätte so etwas jemals in unserem Planetensystem erwartet? Und zu welchen neuen, wichtigen und großen Erkenntnissen kann und wird uns dieser Himmelskörper führen, der in mehr als einer Hinsicht zu den allerwichtigsten astronomischen Entdeckungen gehört, die je gemacht wurden!

Ebenso bemerkenswert findet Dr.\ \textsc{Gauß} die große Übereinstimmung der mittleren Bewegung dieser beiden Planeten. Bisher lässt sich nicht mit Gewissheit entscheiden, ob sie vielleicht \textit{genau} gleich sind. Wir kennen ja die eigentliche tägliche. Bewegung der \textit{Ceres} noch nicht auf eine Sekunde genau. So klein die Massen von \textit{Ceres} und \textit{Pallas} auch sind, muss es doch für den Unterschied ihrer mittleren Bewegungen eine Grenze geben, unter die er nicht fallen kann, ohne durch die wechselseitige Einwirkung ganz auf null gebracht zu werden. Nun unterscheiden sich diese mittleren Bewegungen nach den Elementen II nur wenig und kommen einander bei genauerer Kenntnis der Bahnen vielleicht noch viel näher. So könnte es doch sein, dass \textit{Ceres} und \textit{Pallas} dieselbe Umlaufzeit haben und nie sehr weit voneinander entfernt sind, ohne einander seit Anbeginn je zu nahe gewesen zu sein oder sich in Zukunft zu nahe kommen zu können. Bei $\AscendingNode$ wäre nämlich stets \textit{Pallas} voraus und bei $\DescendingNode$ \textit{Ceres}, weil ihre Mittelpunktsgleichung so verschieden ist. Dann wird man auch nach einer langen Reihe von Jahren aus Beobachtungen der \textit{Ceres} die
\SourceLeaf{221}%
Masse der \textit{Pallas} und aus Beobachtungen der \textit{Pallas} die Masse der \textit{Ceres} sehr gut bestimmen können. Nach einem Überschlag von Dr.\ \textsc{Gauß} ergibt ein Unterschied von 12 Sekunden in der mittleren täglichen Bewegung einen synodischen Umlauf von beinahe dreihundert Jahren.

\begingroup\rightskip=0pt plus1em\relax
Zu welchen Untersuchungen wird ein so einzigartiges Phänomen Anlass geben? Welche neuen Bedürfnisse der Wissenschaft wird es wecken? Nach allem, was wir bisher wussten, hätten wir solche außerordentlichen Erscheinungen im Weltsystem nicht erwartet! Wie sehr werden uns unsere bisherigen üblichen Rechenmethoden im Stich lassen und sich als unzureichend erweisen! Man denke etwa nur daran, dass wir die Störungen dieses neuen Himmelskörpers berechnen sollen. Nach den bisher allein üblichen Methoden hat man die Exzentrizität und die Neigung der Bahnen gleichsam als unendlich kleine Größen betrachtet und nach ihren Potenzen entwickelt, wobei man die höheren vernachlässigte. Bei zwei so großen Elementen der Pallasbahn wird das aber nicht mehr möglich sein. Ihre höheren Potenzen dürfen gewiss nicht vernachlässigt werden. Daher begründet vielleicht auch \textit{Pallas} zwangsläufig eine neue Epoche in der physischen Astronomie. Was wir durch strenge Rechnung wissen, ist ja das Einzige, was wir über den Bau der Welt \textit{wirklich wissen}. Wer rechnet, braucht aber Erfahrungen und Beobachtungen. Nur durch sie kann man Hypothesen den Stempel der Wahrheit aufdrücken. Deshalb haben alle Astronomen \textit{Pallas} mit ebenso großem Fleiß wie großer Sorgfalt beobachtet. Wir teilen unseren Lesern die ganze gesammelte Reihe dieser kostbaren Beobachtungen mit. Unsere Zeitschrift war bisher das Archiv aller Beobachtungen der \textit{Ceres}. Das soll sie auch für \textit{Pallas} sein, und wir werden keine Mühe scheuen, diese Sammlung möglichst vollständig zu machen. So finden die Astronomen hier alles beisammen, was sie sich sonst mühsam aus verstreuten Blättern zusammensuchen müssten und erst zu spät, vielleicht auch nie, finden würden.\par\endgroup

—\quad —\quad —

Um den Astronomen mit großen Äquatorialinstrumenten das Auffinden der \textit{Pallas} zu erleichtern, hat Dr.\ \textsc{Gauß} nach seinen Bahnelementen II die folgende Ephemeride ihres Laufs berechnet. Es mag etwas gewagt erscheinen, aus Elementen, die nur auf Beobachtungen aus 27 Tagen beruhen, den Ort des Planeten 2 Monate im Voraus bestimmen zu wollen. Es kann zwar nicht ausbleiben, dass diese Ephemeride gegen Ende schon sehr merklich vom Himmel abweicht. Da diese Abweichung aber wahrscheinlich nur einige Minuten betragen kann, wird sie das bequeme Auffinden des Planeten mithilfe der Ephemeride nicht erschweren, zumal man schon voraussehen kann, dass der Fehler in der Rektaszension (und vermutlich auch in der Deklination) negativ sein wird.
\Needspace{12\baselineskip}
\begin{center}
\textit{Ephemeride für Pallas Olbersiana, für Mitternacht auf dem Seeberg.}\par\medskip
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{r r|r|r@{\qquad}r r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\der Pallas}&\shortstack{Deklination\\der Pallas}&\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\der Pallas}&\shortstack{Deklination\\der Pallas}\\\hline
Mai&24&$181^{\circ}\ 57^{\prime}$&$21^{\circ}\quad1^{\prime}$ N.&Juni&14&$185^{\circ}\ 12^{\prime}$&$20^{\circ}\ 17^{\prime}$ N.\\
&27&$182\ 18$&$21\quad0$&&17&$185\ 48$&$20\quad5$\\
&30&$182\ 41$&$20\ 57$&&20&$186\ 27$&$19\ 52$\\
Juni&2&$183\quad6$&$20\ 52$&&23&$187\quad7$&$19\ 37$\\
&5&$183\ 34$&$20\ 46$&&26&$187\ 49$&$19\ 22$\\
&8&$184\quad5$&$20\ 38$&&29&$188\ 32$&$19\quad6$\\
&11&$184\ 37$&$20\ 28$&&&&
\end{tabular}}
\end{center}
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\SourceLeaf{222}%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Fortgesetzte Nachrichten. Pallas Olbersiana. Juli 1802}{de-pallas180207}
\begin{center}
{\small FORTGESETZTE NACHRICHTEN ÜBER DEN NEUEN HAUPT-PLANETEN\par}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 71—96. Juli 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

„Der sehr lehrreiche Aufsatz von Prof.\ \textsc{Wurm} in Ihrem Juniheft (schreibt Dr.\ \textsc{Gauß} am 26. Juni) zeigt leider, dass wir wegen der noch immer unsicheren Masse des Jupiter die Störungsgleichungen der \textit{Ceres} und der \textit{Pallas} noch nicht mit der Zuverlässigkeit werden bestimmen können, die man sich wohl wünschen würde. Dagegen werden die Beobachtungen der \textit{Ceres}, und noch mehr die der \textit{Pallas}, auch den großen Nutzen haben, dass sich jene Masse aus ihnen nach einem oder ein paar Umläufen sehr gut bestimmen lassen wird. Das kann sich dann auf viele andere wichtige Punkte der Astronomie nur günstig auswirken. So reicht in dieser erhabenen Wissenschaft, die der Himmel den Menschen geradezu geschenkt zu haben scheint, damit sie ihre Kräfte entfalten und sich über das Irdische erheben, eine Entdeckung der anderen immer die Hand. Die großen Entdeckungen stehen nie allein, sondern sind oft in ihren Folgen ebenso wichtig wie an sich. Eben jene Unbestimmtheit wird mir einen weiteren Anlass geben, meinem früheren, schon erwähnten Vorsatz treu zu bleiben. Außer der neuen Ellipse für \textit{Ceres}, die wenigstens unter genauester Berücksichtigung der Jupiterstörungen zu berechnen ist, will ich noch eine andere, \textit{reine} Ellipse ohne jede Störung berechnen, die auf genau denselben Beobachtungen beruht. Ich glaube, es müsste doch interessant sein zu sehen, inwieweit sich nächstes Jahr schon eine \textit{sichere} Spur der Einwirkung Jupiters in der Bewegung der \textit{Ceres} zeigen wird. Bis jetzt zeigt sich nämlich noch nicht die geringste Spur, und die Beobachtungen von anderthalb Jahren werden sich ohne Zweifel recht gut und ohne Zwang durch eine \textit{reine Ellipse} darstellen lassen. Dass die Elemente VII im Mai um $40^{\prime\prime}$ abweichen, braucht einen gar nicht zu wundern, wenn man bedenkt, auf wie dürftigen Beobachtungen sie beruhten. Ich hatte ja nur die Beobachtungen aus Palermo und ein paar von Ihnen, zu denen die Deklinationen fehlten. Aus diesem Grund kann ich meine bisherige Meinung noch nicht aufgeben, dass es die Arbeit ganz unnötig vermehrt hätte, wenn ich schon damals die Störungen hätte berücksichtigen wollen. Ich sehe tatsächlich nicht, dass man dadurch bisher etwas hätte besser machen können. Wohl aber glaube ich, dass vieles schlechter geworden wäre. Ich jedenfalls hätte wohl kaum die Geduld gehabt, eine so große Zahl von Beobachtungen haarscharf mit den Elementen zu vergleichen und eine Ephemeride für eine geraume Zeit zu berechnen, wenn ich jedes Mal noch so viele Gleichungen hätte berechnen müssen. Eine ohne Rücksicht auf die Störungen berechnete Ellipse, die sich genau an die Beobachtungen hält, muss diese Störungen selbst eine geraume Zeit lang mit einschließen. Solange es nur darum geht, die Beobachtungen zu erleichtern, die schon angestellten zu erörtern und ihren jeweiligen Wert zu würdigen, muss uns diese Ellipse weit wichtiger sein als eine \textit{mittlere Ellipse}. Diese kann erst dann interessant werden, wenn die Beobachtungen lange genug gedauert haben, um sie mit solcher Sicherheit bestimmen zu können, dass man mit ihr einige Jahre zurückgehen und in den älteren Sternverzeichnissen nachsuchen kann. Jetzt kann man sich schon nach anderthalb Jahren etwas recht Zuverlässiges davon versprechen. Deshalb werde ich, sobald ich den Schluss der Beobachtungen aus Palermo
\SourceLeaf{223}%
habe, diese Rechnungen mit aller mir möglichen Sorgfalt anstellen. Aus diesen Gründen glaube ich auch, dass es wenig nützen würde, bei \textit{Pallas} schon in diesem Jahr die Störungen zu berücksichtigen, zumal die bisher bei anderen Planeten üblichen Methoden meiner Meinung nach bei diesem Planeten keineswegs die nötige Genauigkeit ergeben würden. Nur wenn die Lichtschwäche des Planeten, \textit{quod Deus avortat}, seine Wiederauffindung im nächsten Jahr vereiteln sollte und man deshalb mit den diesjährigen Beobachtungen zwei Jahre vorausrechnen müsste, wäre es gut, die Einwirkung des Jupiter zu berücksichtigen, wenn auch meines Erachtens auf einem anderen als dem üblichen Weg.“\quad —\quad —\quad —

\Needspace{14\baselineskip}
\begin{center}
\textit{Elemente der Pallas Olbersiana aus 42 Tagen Meridianbeobachtungen auf dem Seeberg und in Greenwich.}\par\medskip
(III.)\par\medskip
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{l r}
Epoche 1802, 31. März, Mittag auf dem Seeberg $\ .\ .\ .\ .\ .\ .\ .$&$162^{\circ}\ 25^{\prime}\ 45^{\prime\prime}9$\\
tägliche mittlere tropische Bewegung $\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}547$\\
Logarithmus der großen Halbachse $\ .\ .\ .\ .\ .\ .\ .\ .$&$0.4425664$
\end{tabular}
\par\smallskip
\resizebox{0.98\linewidth}{!}{%
$\left.\begin{array}{l}\text{Sonnenferne}\\\text{Knoten}\quad .\end{array}\right\}\ \text{für die Epoche und gegenüber den Fixsternen ruhend}\left\{\begin{array}{lr}
.\ .&300^{\circ}\ 58^{\prime}\ 47^{\prime\prime}7\\
.\ .&172^{\circ}\ 28^{\prime}\ 17^{\prime\prime}9
\end{array}\right.$%
}
\par\smallskip
\begin{tabular}{l r}
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.2476402$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 39^{\prime}\ 10^{\prime\prime}7$
\end{tabular}}
\end{center}

Es ist doch höchst bemerkenswert, dass die mittlere tropische Bewegung der \textit{Pallas} derjenigen der \textit{Ceres} unbeabsichtigt und ganz von selbst immer näher kommt. Nach den Elementen IV der Ceresbahn (Dezemberheft 1801, S.\ 647 [203 dieses Bandes]) bestimmte Dr.\ \textsc{Gauß} diese mittlere Bewegung zu $770^{\prime\prime}914$. Sie unterscheidet sich von der oben angegebenen Bewegung der \textit{Pallas} nur um anderthalb Sekunden. Da aber beide Bewegungen noch mit einer gewissen Unsicherheit behaftet sind, kann man jetzt eigentlich noch gar keinen Unterschied angeben.

\Needspace{27\baselineskip}
Dr.\ \textsc{Gauß} verglich nun die folgende Reihe von Beobachtungen mit den obigen Elementen III und fand die ausgezeichnete Übereinstimmung, die die folgende Tabelle zeigt.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
}
\end{center}
\expandafter\def\csname HistoricalNoteText20\endcsname{Bei der \textit{Greenwicher} Beobachtung der R.A. vom 7. Mai scheint irgendein Versehen vorgekommen zu sein, weil sie um etwa $39^{\prime\prime}$ zu klein zu sein scheint.}
\SourceLeaf{224}%
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
%
}
\end{center}

Dieser Vergleich zeigt, dass man nach dieser ganzen Beobachtungsreihe nur noch wenig an den Elementen ändern könnte, zumal die letzten Greenwicher Deklinationen im Mai (die einen größeren Einfluss auf die Elemente haben als die Rektaszensionen) noch sehr gut miteinander übereinstimmen. Nur die berechneten Rektaszensionen\HistoricalNote{20} müssten gegen Ende noch um etwa $4^{\prime\prime}$ kleiner gemacht werden. Die Elemente wären davon aber nur ganz unerheblich betroffen. In einem Schreiben vom 26. Juni teilt uns Dr.\ \textsc{Gauß} mit, er habe auch die Beobachtungen dieses Planeten durch \textsc{Olbers} vom 19., 20. und 21. Juni noch mit seinen Elementen III verglichen. Sie stimmten noch so schön überein, dass er danach mit Gewissheit gar nichts ändern könne. Man wird es demnach bei diesen Bahnelementen III belassen können, bis die Beobachtungen ganz abgeschlossen sind. Damit berechnete Dr.\ \textsc{Gauß} also die folgende
\Needspace{15\baselineskip}
\begin{center}
\textit{Ephemeride für die Pallas Olbersiana für Mitternacht auf dem Seeberg.}\par\medskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\der Pallas}&\shortstack{Dekl.\\der Pallas}&\shortstack{Abstand\\von d.\ $\Earth$}&\shortstack{Abstand\\von d.\ $\odot$}\\\hline
Mai&18&$181^{\circ}\ 25^{\prime}$&$20^{\circ}\ 55^{\prime}$&$1.888$&$2.477$\\
&21&$181\ 40$&$20\ 59$&$1.930$&$2.484$\\
&24&$181\ 58$&$21\quad0$&$1.973$&$2.492$\\
&27&$182\ 19$&$20\ 59$&$2.016$&$2.500$\\
&30&$182\ 42$&$20\ 56$&$2.060$&$2.508$\\
Juni&2&$183\quad8$&$20\ 51$&$2.104$&$2.516$\\
&5&$183\ 36$&$20\ 44$&$2.148$&$2.524$\\
&8&$184\quad6\frac{1}{2}$&$20\ 36$&$2.192$&$2.532$
\end{tabular}
\par\medskip
\begin{tabular}{r r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{R.A.\\der Pallas}&\shortstack{Dekl.\\der Pallas}&\shortstack{Abstand\\von d.\ $\Earth$}&\shortstack{Abstand\\von d.\ $\odot$}\\\hline
Juni&11&$184^{\circ}\ 39^{\prime}$&$20^{\circ}\ 26\frac{1}{2}^{\prime}$&$2.237$&$2{,}539$\\
&14&$185\ 14$&$20\ 15$&$2.281$&$2.547$\\
&17&$185\ 51$&$20\quad3$&$2.326$&$2.555$\\
&20&$186\ 30$&$19\ 50$&$2.370$&$2.563$\\
&23&$187\ 10$&$19\ 35$&$2.415$&$2.571$\\
&26&$187\ 52\frac{1}{2}$&$19\ 19\frac{1}{2}$&$2.459$&$2.579$\\
&29&$188\ 36$&$19\quad3$&$2.504$&$2.587$
\end{tabular}}
\end{center}

Für den Anfang des kommenden Jahres berechnete Dr.\ \textsc{Gauß} den ungefähren Ort der \textit{Pallas} wie folgt. Am 31. Dez.\ um $12^{\mathrm{u}}$ Mitternacht auf dem Seeberg, Länge $253^{\circ}\ 33^{\prime}$, Breite $26^{\circ}\ 10^{\prime}$, nördl.\ Abstand von der Erde $3.779$, von der Sonne $3.043$. Es bleibt aber sehr ungewiss, ob wir diesen Planeten wegen seiner Lichtschwäche
\SourceLeaf{225}%
in den nächsten beiden Jahren wiedersehen werden. Dr.\ \textsc{Olbers} hat die beiden folgenden Oppositionen der \textit{Pallas} nach den Elementen II von \textsc{Gauß} berechnet. Als er sie am 28. März entdeckte, war ihr Abstand von der Erde nur $=1.38$. Ende Mai war er $=2.00$ und am 15. Juni $=2.31$. Im kommenden Jahr 1803 gerät \textit{Pallas} gegen Ende Juni wieder in Opposition zur Sonne. Sie wird über dem Cerberus bei $9^{\mathrm{z}}\ 8^{\circ}$ Länge und $48^{\circ}$ nördlicher Breite stehen, aber ihr Abstand von der Erde wird $2.61$ betragen. Dr.\ \textsc{Olbers} glaubt, dass man sie bei diesem Abstand in der hellen nördlichen Dämmerung kaum finden dürfte. Etwas günstiger ist die Opposition von 1804, die gegen Ende August bei $11^{\mathrm{z}}\ 3^{\circ}$ und $19^{\circ}$ nördlicher Breite eintritt, also im Kopf des Pegasus. Zwar findet Dr.\ \textsc{Olbers} für den Abstand von der Erde noch $2.40$, doch die Nächte sind dann schon vollkommen dunkel. Aber \textit{ganz gewiss}, glaubt Dr.\ \textsc{Olbers}, werden wir \textit{Pallas} im Jahr 1805 wiedersehen, da sie bei der Opposition schon in den sonnennäheren Teil ihrer Bahn herabgekommen ist und damit auch der Erde viel näher sein wird. Hoffentlich halten diese Überlegungen unterdessen keinen Astronomen davon ab, \textit{Pallas} nach Kräften aufzuspüren, sobald eine Suche möglich ist. Denn große, lichtstarke Fernrohre könnten doch ausreichen, diesen Planeten noch zu entdecken, selbst wenn er nur als Stern zwölfter Größe erscheint. Freilich wird es etwas schwieriger sein, ihn zu finden. Doch selbst wenn 1803 und 1804 alle Versuche fehlschlagen sollten, hofft Dr.\ \textsc{Gauß}, dass seine Bahnelemente für 1805 immer noch als Leitfaden ausreichen werden, um \textit{Pallas} dennoch wiederzufinden (freilich mit etwas mehr Mühe als bei \textit{Ceres}).\quad —\quad —\quad —

\Needspace{30\baselineskip}
Was die geringe Größe dieser beiden neuen planetarischen Himmelskörper angeht, so ist es tatsächlich schwer zu begreifen, wie man einen so kleinen scheinbaren Durchmesser genau messen kann. \textsc{Herschel} und \textsc{Schröter}, beide geübte Beobachter und mit den größten und besten optischen Instrumenten ausgestattet, haben solche Messungen versucht. Schröter fand \textit{Ceres} 18-mal und \textit{Pallas} 40-mal so groß wie Herschel. Um die Schwierigkeit solcher Messungen zu zeigen, hat Dr.\ \textsc{Gauß} nach seinen neuesten Bahnelementen die folgenden Berechnungen der scheinbaren Durchmesser dieser Himmelskörper angestellt.
\begin{center}
\textit{Durchmesser der Ceres.}\par\medskip
{\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r r|r|c}
\multicolumn{2}{c|}{1802}&\shortstack{Abstand\\von der\\$\Earth$}&\shortstack{Scheinbarer Durchmesser, wenn man\\den wahren nach Dr.\ \textsc{Herschel}\\mit $=35$ deutschen Meilen ansetzt.}\\\hline
März&28&$1.621$&$0^{\prime\prime}22$
\end{tabular}}
\par\bigskip
\textit{Durchmesser der Pallas.}\par\medskip
{\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{r r|r|c}
\multicolumn{2}{c|}{1802}&\shortstack{Abstand\\von der\\$\Earth$}&\shortstack{Scheinbarer Durchmesser, wenn man\\Dr.\ \textsc{Herschel}s Ergebnis $=15$ deutsche\\Meilen für richtig hält.}\\\hline
April&4&$1.407$&$0^{\prime\prime}11$\\
—&15&$1.386$&$0.10$\\
Juni&23&$2.415$&$0.06$
\end{tabular}}
\end{center}

Ob man so kleine Durchmesser wirklich noch messen oder überhaupt das reflektierte Licht von so kleinen Oberflächen noch sehen kann, überlassen wir anderen zur Beurteilung.\quad —\quad —\quad $=$
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTE III.]}
\SourceLeaf{226}%
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. 1802 August}{de-pallas180208}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 187—196. 1802 August.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —\quad Auch aus \textit{Vilna}, \textit{Prag}, \textit{Kremsmünster} und \textit{Padua} haben wir die Bestätigung erhalten, dass \textit{Pallas} dort nicht beobachtet wurde. Nach einer Nachricht von Dr.\ \textsc{Gauß} hatte Dr.\ \textsc{Maskelyne} die Beobachtung dieses Planeten am 20. Juli noch nicht aufgegeben. Er glaubt, \textit{Pallas} am 18. Juli noch als Stern 11. Größenklasse beobachtet zu haben, war sich aber nicht ganz sicher, ob es der Planet oder ein Fixstern war. Das wird die Rechnung oder die nächste Beobachtung zeigen.

Dr.\ \textsc{Gauß}’ dritte Bahnelemente für \textit{Pallas} stimmen weiterhin gut mit den beobachteten Deklinationen überein. Nur die Rektaszensionen weichen jetzt um einige Sekunden mehr ab. Dr.\ \textsc{Gauß} verglich die Beobachtungen, die \textsc{Cesaris} in Mailand an einem ausgezeichneten achtfüßigen Mauerquadranten von \textsc{Ramsden} angestellt hatte und die wir im vorigen Heft auf S.\ 73 mitgeteilt haben. Er erhielt die folgende Übereinstimmung.
\begin{center}
\textit{Vergleich der Mailänder Meridianbeobachtungen der Pallas}\par
\textit{mit den dritten Elementen von }\textsc{Gauß}.\par\medskip
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mittlere Zeit\\in Mailand}&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{\shortstack{Unterschied\\R—B}}\\
\multicolumn{2}{c|}{}&&\shortstack{Rektaszension}&\shortstack{Nördliche\\Deklination}&in R.A.&in Dekl.\\\hline
Mai&4&$9^{\mathrm{u}}\ 15^{\mathrm{m}}\ 43^{\mathrm{s}}1$&$180^{\circ}\ 56^{\prime}\ 15^{\prime\prime}7$&$20^{\circ}\quad2^{\prime}\ 44^{\prime\prime}1$&$+15^{\prime\prime}7$&$-5^{\prime\prime}9$\\
&5&$9\ 11\ 45.3$&$180\ 55\ 56.8$&$20\quad8\ 38.1$&$+19.8$&$+5.1$\\
&6&$9\quad7\ 49.3$&$180\ 56\quad0.3$&$20\ 14\ 10.4$&$+16.3$&$+6.4$\\
&7&$9\quad3\ 55.6$&$180\ 56\ 24.8$&$20\ 19\ 22.1$&$+10.8$&$+2.1$\\
&8&$9\quad0\quad3.2$&$180\ 57\ 13.3$&$20\ 24\ 12.4$&$+8.3$&$+0.4$\\
&9&$8\ 56\ 12.1$&$180\ 58\ 21.9$&$20\ 28\ 43.1$&$+6.9$&$+0.1$\\
&10&$8\ 52\ 22.4$&$180\ 59\ 52.8$&$20\ 32\ 53.0$&$+7.8$&$-2.0$\\
&11&$8\ 48\ 34.3$&$181\quad1\ 45.2$&$20\ 36\ 43.4$&$+9.2$&$-3.6$\\
&12&$8\ 44\ 47.0$&$181\quad3\ 58.8$&$20\ 40\ 14{,}6$&$+7.8$&$-1.4$\\
&17&$8\ 26\ 12.9$&$181\ 20\ 17.1$&$20\ 53\ 18.0$&$+11.1$&$-4.0$\\
&18&$8\ 22\ 33.1$&$181\ 24\ 33.5$&$20\ 55\quad3.6$&$+15.5$&$+0.6$\\
&19&$8\ 18\ 55.8$&$181\ 29\quad9.4$&$20\ 56\ 30.8$&$+16.4$&$-0.2$\\
&20&$8\ 15\ 19.6$&$181\ 34\quad4.8$&$20\ 57\ 43.0$&$+14.8$&$-2.0$\\
&21&$8\ 11\ 44.6$&$181\ 39\ 18.6$&$20\ 58\ 39.5$&$+10.6$&$-1.5$\\
&22&$8\quad8\ 11.1$&$181\ 44\ 52.9$&$20\ 59\ 20.6$&$+6.9$&$-1.4$
\end{tabular}}
\end{center}

\Needspace{22\baselineskip}
Auch die Beobachtungen von Dr.\ \textsc{Olbers} zeigen dieselbe Übereinstimmung. Dass sie auch untereinander so gut übereinstimmen, zeigt zugleich den besonderen Wert dieser Beobachtungen, obwohl sie nur am \textit{Kreismikrometer} angestellt wurden. Wer sich die Mühe macht, sie ebenso genau zu untersuchen wie wir, wird feststellen, dass sie denen an Äquatorialsektoren in nichts nachstehen, ihnen ebenbürtig und mitunter sogar vorzuziehen sind. Das spricht freilich mehr für die Geschicklichkeit des ausgezeichneten Beobachters als für die Güte des Instruments, wie unsere Leser aus dem folgenden Vergleich erkennen werden.
\GaussNewcommand{\PallasSymbol}{\Pallas}
\SourceLeaf{227}%
\Needspace{15\baselineskip}
\begin{center}
\textit{Vergleich der Pallasbeobachtungen von Dr.\ }\textsc{Olbers}\par
\textit{mit den dritten Elementen von }\textsc{Gauß}.\par\medskip
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mittlere Zeit\\in Bremen}&\multicolumn{2}{c|}{Berechnete}&\multicolumn{2}{c}{\shortstack{Unterschied\\R—B}}\\
\multicolumn{2}{c|}{}&&\shortstack{Rektaszension\\der $\Pallas$}&\shortstack{Rektaszension\\der $\Pallas$}&in R.A.&in Dekl.\\\hline
Juni&19&$11^{\mathrm{u}}\ 13^{\mathrm{m}}\ 55^{\mathrm{s}}$&$186^{\circ}\ 16^{\prime}\ 19^{\prime\prime}$&$19^{\circ}\ 54^{\prime}\ 17^{\prime\prime}$&$-6^{\prime\prime}$&$+17^{\prime\prime}$\\
&20&$11\quad7\ 51$&$186\ 29\ 12$&$19\ 49\ 39$&$-22$&$-1$\\
&21&$11\quad8\ 54$&$186\ 42\ 39$&$19\ 44\ 55$&$-20$&$-3$\\
&26&$11\ 18\ 34$&$187\ 52\quad3$&$19\ 19\ 31$&$-16$&$+8$\\
Juli&4&$11\ 28\ 14$&$189\ 52\ 12$&$18\ 33\ 39$&$-26$&$-5$\\
&8&$11\quad5\ 16$&$190\ 55\ 44$&$18\quad8\ 50$&$-25$&$-8$\\
&8&$11\ 13\ 20$&$190\ 55\ 50$&$18\quad8\ 48$&$-23$&$-10$\\
&9&$11\ 53\ 47$&$191\ 12\ 36$&$18\quad2\ 35$&$-28$&$+1$
\end{tabular}}
\end{center}

Aus all diesen Vergleichen und der ausgezeichneten Übereinstimmung der Beobachtungen mit der Ellipse von \textsc{Gauß} (die dieser geschickte Rechner der Wahrheit noch näher bringen wird) dürfen wir zuversichtlich hoffen, dass uns dieser neue Planet selbst dann erhalten bleibt, wenn er wegen seiner Lichtschwäche 1803 und 1804 unmöglich zu finden sein sollte. Doch schon jetzt haben wir begründete Hoffnung, dass sich \textit{Pallas} im kommenden Jahr unseren geschärften Blicken nicht entziehen wird. Dr.\ \textsc{Olbers}, der diesen Planeten zuletzt am 9. Juli gesehen hatte, ist selbst dieser Meinung und schreibt dazu. „So schwer der Planet auch jetzt zu sehen ist, bin ich doch überzeugt, dass Sie ihn im nächsten Jahr an Ihrem Durchgangsinstrument sehen werden. Bei seiner Opposition ist er der Erde dann etwas näher, als er ihr am 9. Juli war. Zwar steht er weiter von der Sonne entfernt und wird von ihr schwächer beleuchtet, doch seine größere Höhe über dem Horizont und der größere Abstand von der Dämmerung gleichen das mehr als aus.“

\Needspace{24\baselineskip}
Auch Dr.\ \textsc{Gauß} ist sehr zuversichtlich, dass sich \textit{Pallas} im nächsten Jahr wiederfinden lässt. Für den 28. Jan.\ 1803 (etwa einen Tag vor der Opposition) ermittelt er ihren Abstand von der Erde zu $2.56$. Aus Dr.\ \textsc{Herschel}s eigener Messung ermittelt er für diesen Planeten einen etwas größeren Durchmesser. Am 22. April gibt Dr.\ \textsc{Herschel} nach einer recht guten Messung den scheinbaren Durchmesser mit $=0^{\prime\prime}17$ an. Daraus berechnet Dr.\ \textsc{Gauß} den wahren Durchmesser zu $26\frac{1}{2}$ deutschen Meilen (bei einem Abstand von der Erde $=1.562$). In seinem letzten Brief wundert er sich darüber, wie außerordentlich verschieden die Ergebnisse der Messungen dieser Durchmesser durch Dr.\ \textsc{Herschel} und Dr.\ \textsc{Schröter} sind, obwohl sie nach derselben Methode vorgenommen wurden. „Ich bin sehr neugierig“, schreibt er, „wie stark Dr.\ \textsc{Herschel} vergrößert hat. Bei 500-facher Vergrößerung würde ein scheinbarer Durchmesser von $0^{\prime\prime}17$ wohl noch keine Scheibe ergeben?“ Ich jedenfalls habe bei 300-facher Vergrößerung weder an diesem Planeten von \textsc{Olbers} noch an jenem von \textsc{Piazzi} eine Spur einer Scheibe wahrnehmen können. Auf meine Anfrage dazu antwortete Dr.\ \textsc{Olbers} wie folgt. „Auch ich habe selbst bei den stärksten Vergrößerungen meines \textsc{Dollond}-Achromaten nie einen Unterschied zwischen diesen Planeten und Fixsternen von gleicher scheinbarer Größe wahrnehmen können.“

Wir haben im vorigen Heft auf S.\ 85 [S.\ 219 dieses Bandes] eine Ephemeride für \textit{Pallas} von \textsc{Gauß} mitgeteilt. Hier folgt ihre Fortsetzung. Sie erscheint zwar zu spät, um die Beobachtungen noch zu erleichtern, wird aber doch dazu beitragen, dass Sterne, die man etwa mit dem Planeten verwechselt hat, nicht als \textit{Pallas} ausgegeben werden. [Die Ephemeride ist ebenso eingerichtet wie die auf S.\ 219 abgedruckte, enthält nur den Abstand der Pallas von der Sonne nicht und reicht bis zum 28. August 1802. Die bisher in dieser Ausgabe von \textsc{Gauß}’ Werken mitgeteilten Ephemeriden werden als Beispiele für die von ihm berechneten genügen. Die übrigen können aus Platzgründen unberücksichtigt bleiben.]
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTE IV.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\expandafter\def\csname HistoricalNoteText21\endcsname{Die Elemente III ergeben für die Rektaszension am 4. Febr.\ einen um $13^{\prime}$ und am 28. Juni einen um $32^{\prime}$ kleineren Wert, für die Deklination einen um $2^{\prime}$ größeren.}
\SourceLeaf{228}%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Gauß an Bode. 1802 Sept. 10}{de-bode18020910}
\begin{center}GAUSS AN BODE.\end{center}
\begin{flushright}Braunschweig 1802 Sept.\ 10.\end{flushright}
\begin{center}
\medskip\hrule\medskip
Astronomisches Jahrbuch für 1805. Berlin 1802. Seite 227.\par
\medskip\hrule
\end{center}\medskip

Die Elemente, nach denen die folgende Ephemeride für den 9. Hauptplaneten \textit{Pallas Olbersiana} berechnet wurde, beruhen auf den ersten Meridianbeobachtungen vom Seeberg, den letzten aus Greenwich und den Beobachtungen von Dr.\ \textsc{Olbers} vom 8. Juli. Sie lauten wie folgt.
\begin{center}
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Epoche 1802, 31. März, Seeberger Meridian $\ .\ .\ .\ .\ .$&$162^{\circ}\ 55^{\prime}\quad6^{\prime\prime}8$\\
Tägliche tropische Bewegung $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$769^{\prime\prime}7263$\\
Logarithmus der großen Halbachse $\ .\ .\ .\ .\ .\ .$&$0.4424992$\\
Sonnenferne $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$301^{\circ}\ 38^{\prime}\ 42^{\prime\prime}$\\
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.243888$\\
Knoten \(\AscendingNode\) $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$172^{\circ}\ 26^{\prime}\ 31^{\prime\prime}$\\
Neigung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$34\ 36\ 59$
\end{tabular}}
\end{center}
Wenn wir die Lichtstärke des Planeten am 8. Juli dieses Jahres $=1$ setzen, ergeben sich folgende Werte.
\begin{center}
\begin{tabular}{r l r}
am 4. April&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=4.23$\\
4. Mai&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=2.75$\\
26. Juli&$\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=0.80$\\
24. August&$\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$=0.60$\\
\multicolumn{2}{l}{größte Lichtstärke im nächsten Jahr}&$=0.653$
\end{tabular}
\end{center}

Das zeigt, dass man sich noch nicht ganz darauf verlassen kann, den Planeten 1803 wiederzufinden. Die große Höhe über dem Horizont und der größere Abstand von der Dämmerung müssen den Verlust ausgleichen. Doch ich schmeichle mir mit der Hoffnung, dass man den Planeten in südlichen Klimazonen leichter finden wird, etwa in Palermo, wo die Juninächte um Mitternacht ganz dunkel sind.

Wenn ich künftig auch eine Ephemeride der $\CeresReversed$ nach verbesserten Elementen berechne, werde ich sie Ew.\ — ebenfalls zusenden\HistoricalNote{21}. [Die Ephemeride reicht vom 4. Febr.\ bis zum 28. Juni, jeweils um Mitternacht im Seeberger Meridian, 1803. Sie gibt Rektaszension und Deklination in Abständen von drei Tagen minutengenau an.]
\begin{center}
\begin{tabular}{l}
\(\Opposition\) 30. Juni. Nachmittag.\\
nach den Elementen III 30. Juni. Vormittag, bürgerliche Zeit.
\end{tabular}
\end{center}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTE VII.]}
\SourceLeaf{229}%
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. 1802 Juni}{de-ceres180206}
\begin{center}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band V. S.\ 576—590. 1802 Juni.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Auch Dr.\ \textsc{Gauß} hat wie bisher alle unsere Beobachtungen dieses Planeten weiter mit den Elementen VII seiner Bahn verglichen. Dieser Vergleich bestätigt, dass sich die Fehler dieser Elemente nur sehr wenig und langsam ändern und die Elemente somit den Ort des Planeten während seiner gesamten diesjährigen Sichtbarkeit mit mehr als ausreichender Genauigkeit angeben. Der Vergleich wird ihm auch künftig sehr zugutekommen, wenn er diese Elemente weiter verfeinert und die Störungsgleichungen einbezieht. Bis zum 19. März hatte Dr.\ \textsc{Gauß} diesen Vergleich im Maiheft auf S.\ 470 [S.\ 211 dieses Bandes] fortgeführt. Hier folgen die Ergebnisse der nächsten zwölf Beobachtungen.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r r|r|r|r|r|r}
\multicolumn{2}{c|}{1802}&\shortstack{Mittlere Zeit\\auf dem Seeberg}&\shortstack{Berechnete RA\\der Ceres}&\shortstack{Berechnete\\Deklination\\der Ceres}&\multicolumn{2}{c}{\shortstack{Unterschied\\R—B}}\\
\multicolumn{2}{c|}{}&&&&in RA&in Dekl.\\\hline
März&23&$12^{\mathrm{u}}\quad6^{\mathrm{m}}\ 28^{\mathrm{s}}9$&$182^{\circ}\ 20^{\prime}\ 39^{\prime\prime}9$&$17^{\circ}\ 36^{\prime}\ 51^{\prime\prime}4$&$+16^{\prime\prime}1$&$+23^{\prime\prime}5$\\
&27&$11\ 47\ 20.3$&$181\ 29\ 21.2$&$17\ 50\ 55.5$&$+20.1$&$+25.9$\\
&28&$11\ 42\ 33.7$&$181\ 16\ 41.4$&$17\ 53\ 52.9$&$+23.7$&$+29.8$\\
&29&$11\ 37\ 48.0$&$181\quad4\quad7.5$&$17\ 56\ 36.3$&$+18.3$&$+32.3$\\
&30&$11\ 33\quad2.5$&$180\ 51\ 40.3$&$17\ 59\quad5.5$&$+16.4$&$+36.5$\\
&31&$11\ 28\ 17.0$&$180\ 39\ 21.1$&$18\quad1\ 20.3$&$+24.1$&$+31.9$\\
April&1&$11\ 23\ 32.4$&$180\ 27\ 10.7$&$18\quad3\ 20.6$&$+25.2$&$+30.8$\\
&2&$11\ 18\ 48.7$&$180\ 15\ 10.1$&$18\quad5\quad6.2$&$+23.6$&$+31.4$\\
&3&$11\ 14\quad6.0$&$180\quad3\ 20.1$&$18\quad6\ 37.4$&$+17.7$&$+27.0$\\
&4&$11\quad9\ 24.1$&$179\ 51\ 41.7$&$18\quad7\ 53.5$&$+10.8$&$+24.1$\\
&5&$11\quad4\ 41.9$&$179\ 40\ 15.6$&$18\quad8\ 54.9$&$+21.5$&$+27.6$\\
&7&$10\ 55\ 21.3$&$179\ 18\quad3.9$&$18\ 10\ 12.5$&$+24.2$&$+25.4$
\end{tabular}}
\end{center}

Die Opposition des Planeten zur Sonne berechnete Dr.\ \textsc{Gauß} aus unseren Beobachtungen vom 15., 16., 17., 18. und 19. März. Er fand, dass sie am 17. März um $4^{\mathrm{u}}\ 21^{\mathrm{m}}\ 10^{\mathrm{s}}$ mittlerer Seeberger Zeit bei einer Länge von $5^{\mathrm{s}}\ 26^{\circ}\ 21^{\prime}\ 27^{\prime\prime}3$ und einer geozentrischen Breite von $17^{\circ}\quad7^{\prime}\ 59^{\prime\prime}6$ eintrat.
\par\noindent —\quad —\quad —\hfill [\textsc{von Zach}.]\par

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. STÖRUNGEN.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. 1802 Oktober}{de-ceres180210}
\begin{center}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 382—389. 1802 Oktober.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Mehrere Astronomen haben die Störungen der Länge und des Abstands der \textit{Ceres} durch Jupiter bereits berechnet. Solche verwickelten und schwierigen Rechnungen kann man jedoch gar nicht oft genug wiederholen. Erst kürzlich schrieb uns Prof.\ \textsc{Wurm} darüber, als er uns einige Verbesserungen und erläuternde Ergänzungen zu den Formeln für die
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\SourceLeaf{230}%
Störung durch Mars schickte, die wir demnächst in unseren Heften mitteilen werden: Ich glaube überhaupt, wer auf diesem Weg der Störungsrechnungen noch nie auf Dornen gestoßen ist, hat ihn bestimmt nie betreten. Denn bei solchen Untersuchungen lässt sich wohl kaum vermeiden, dass man hin und wieder in die Dornen gerät und vielleicht sogar, bis man sich besser zurechtfindet, ein kleines \textit{quid pro quo} begeht.

Dr.\ \textsc{Gauß} hat diese Störungsrechnungen daher mit seinen Elementen VII der Ceresbahn wiederholt und hier und da kleine Unterschiede gefunden. Die analytischen Formeln, die er bei dieser Rechnung verwendet, hat er zunächst alle selbst entwickelt. Einige davon haben eine etwas andere Form als die von \textsc{La Place}.
\begin{center}
\textit{Störungen der Ceres Ferdinandea durch Jupiter, berechnet von Dr.\ }\textsc{Gauß}\textit{.}\par\medskip
{\small\setlength{\tabcolsep}{3pt}
}
\par\Needspace{14\baselineskip}\bigskip
\textit{Periodische Gleichungen.}\par\medskip
1)\quad \textbf{Für die Länge in der Bahn.}
\end{center}
\noindent\begin{minipage}[t]{.46\linewidth}\vspace{0pt}\small\setlength{\arraycolsep}{2pt}
\[
%
\]
\end{minipage}\par
\Needspace{15\baselineskip}
\begin{center}2)\quad \textbf{Für den Radiusvektor.}\end{center}
\noindent\begin{minipage}[t]{.46\linewidth}\vspace{0pt}\small\setlength{\arraycolsep}{2pt}
\[
%
\]
\end{minipage}\par
\begin{flushright}[\textsc{von Zach}.]\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS.]}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\SourceLeaf{231}%
\bigskip\Needspace{9\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. 1802 Oktober}{de-pallas180210}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 390—396. 1802 Oktober.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Gauß}, der die Elemente der Pallasbahn zum dritten Mal verbessert hatte, hat nun eine \textit{vierte} Korrektur gewagt. Diese neuen Elemente sind aus unseren ersten Beobachtungen auf dem \textit{Seeberg}, aus Dr.\ \textsc{Maskelynes} letzten Meridianbeobachtungen in \textit{Greenwich} und aus Dr.\ \textsc{Olbers}’ Beobachtung vom 8. Juli abgeleitet. Dr.\ \textsc{Gauß} möchte sie aber noch nicht als zuverlässiger ausgeben als die Elemente III, da er von den späteren Mailänder Beobachtungen eine viel genauere Verbesserung erwartet. Die Elemente lauten indessen wie folgt. [Dieselben wie oben im Brief an \textsc{Bode} vom 10. September, S.\ 223, ebenfalls für die Epoche 31. März 1802, mittags auf dem Seeberg, mit dem Zusatz „für die Epoche, siderisch ruhend“ beim Aphel und beim Knoten.]

Mit diesen Elementen hat Dr.\ \textsc{Gauß} die folgende Ephemeride für die Bewegung des Planeten im kommenden Jahr vorausberechnet. Es ist sinnvoll, sie frühzeitig bekannt zu machen. So kann man in der Zwischenzeit in dem Gebiet, das \textit{Pallas} im Jahr 1803 durchwandern wird, zweifelhafte Sterne genauer bestimmen, sich in diesem Himmelsgebiet vorab orientieren und sich damit vertraut machen. Das wird uns das Auffinden erleichtern. In der letzten Spalte der Ephemeride steht die Lichtstärke des Planeten. Als Einheit dient die Lichtstärke, die er am 8. Juli dieses Jahres hatte. Nach demselben Maßstab betrug sie:
\begin{center}
\begin{tabular}{r l l r}
am 4. April&1802&$=$&$4.23$\\
4. Mai&—&&$2.75$\\
16. Juli&—&&$0.90$\\
26. Juli&—&&$0.80$\\
7. Aug.&—&&$0.70$\\
24. Aug.&—&&$0.60$
\end{tabular}
\end{center}
Die Größe der Phase, die Höhe über dem Horizont und der zeitliche Abstand von der Dämmerung sind hierbei unberücksichtigt geblieben. Der erste Umstand ist ganz unerheblich, die beiden anderen hängen von den Beobachtungsorten und den leistungsstärkeren Fernrohren ab. Die größte Lichtstärke, die \textit{Pallas} im kommenden Jahr erreicht, wird $=0.656$ sein. Dieselbe Lichtstärke hatte sie in diesem Jahr 1802 am 14. August. \textsc{Oriani} \textit{beobachtete} den Planeten noch am 8. August und \textit{sah} ihn mit Mühe am 17. und 18. desselben Monats, wozu die Dämmerung und der niedrige Stand des Planeten wahrscheinlich viel beitrugen. So bleibt uns noch immer die angenehme Hoffnung, dass wir \textit{Pallas} im kommenden Jahr zu Gesicht bekommen und ihre Opposition zur Sonne beobachten können. Wahrscheinlich wird der Planet schon vor diesem Zeitpunkt (30. Juni 1803) gefunden, denn mit dem Zusammentreffen nimmt seine Sichtbarkeit oder Lichtstärke schon wieder ab. Im Meridian werden wir wohl, zumindest in unseren Breiten, vor der zweiten Maihälfte oder vor Anfang Juni wenig Hoffnung haben, diesen Planeten zu beobachten. [Die Ephemeride reicht vom 4. Februar bis zum 28. Juni, Mitternacht auf dem Seeberg 1803. Sie gibt für jeden dritten Tag RA und Deklination auf Minuten genau, den Abstand von der Erde auf zwei und die Lichtstärke auf drei Dezimalstellen an.]

Selbst wenn es Dr.\ \textsc{Gauß} gelingt, die obigen Elemente anhand der italienischen Beobachtung weiter zu verbessern, wie es höchst wahrscheinlich ist, wird es nicht nötig sein, die mühsame
\SourceLeaf{232}%
Berechnung einer neuen Ephemeride ganz auf dieser Grundlage zu wiederholen. Es wird dann genügen, \textit{einige} Positionen des Planeten nachzurechnen, denn der Unterschied kann nicht sehr beträchtlich sein und nur in langsamen Stufen gleichmäßig anwachsen. Dr.\ \textsc{Gauß} hat bereits versucht, einige Positionen der \textit{Pallas} nach seinen Elementen III zu berechnen. Der Unterschied ist kaum so beträchtlich, dass er das Auffinden des Planeten behindern dürfte, wie aus dem folgenden Vergleich zu sehen ist. [Diesem sind hier die Ergebnisse für die Elemente V aus der Handschrift beigefügt.]
\begin{center}
\begingroup\small\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{l|r|r|r|r|r|r|r|r}
&\multicolumn{2}{c|}{RA der $\Pallas$}&&\multicolumn{2}{c|}{Dekl. der $\Pallas$}&&RA&Dekl.\\
1803&III. Elem.&IV. Elem.&Diff.&III. Elem.&IV. Elem.&Diff.&V. Elem.&V. Elem.\\\hline
Febr.\ 4&$267^{\circ}\ 35^{\prime}$&$267^{\circ}\ 48^{\prime}$&$13^{\prime}$&$5^{\circ}\ 41^{\prime}$&$5^{\circ}\ 38^{\prime}$&$3^{\prime}$&$267^{\circ}\ 45^{\prime}$&$5^{\circ}\ 39^{\prime}$\\
Juni 28&$275\ 45$&$276\ 17$&$32$&$23\ 12$&$23\ 10$&$2$&$276\ 9$&$23\ 11$
\end{tabular}\endgroup
\end{center}
Die Opposition dieses Planeten fällt nach den Elementen III auf den Vormittag des 30. Juni bürgerlicher Zeit, nach den Elementen IV auf den Nachmittag desselben Tages. Der Unterschied in der Deklination ist ganz unbedeutend. Nach V. Juni 30. $2^{\mathrm h}\ 53^{\mathrm m}$ In $277^{\circ}\ 45^{\prime}$ L.
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. STÖRUNGEN.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Ceres Ferdinandea. 1802 November}{de-ceres180211}
\begin{center}
CERES FERDINANDEA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 492—498. 1802 November.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Gauß} hat inzwischen weiter an der Bahn dieses Planeten gearbeitet. Unter Berücksichtigung der Störungen, wie er sie (Oktoberheft, S.\ 387) [S.\ 224 dieses Bandes] nach seinen Elementen VII berechnet hatte, zusammen mit den Breitengleichungen, bei denen seine Rechnung mit der von \textsc{Oriani} (Juniheft, S.\ 586. Juliheft, S.\ 68) [1802. Juli S.\ 67—70. —\quad —\quad —\quad \textsc{Oriani}, ein geschickter und in den verwickelten Störungsrechnungen so versierter Rechner, scheute keine Mühe, die gesamte Störungsrechnung für \textit{Ceres} unter einer anderen Annahme über die mittlere Entfernung zu wiederholen und damit zugleich seine zuerst erhaltenen Ergebnisse erneut zu prüfen. Hier ist das Ergebnis dieser ganzen Rechnung, die uns dieser große Astronom freundlicherweise mitgeteilt hat.
\[
\begin{aligned}
\text{Es sei }D&=\text{mittlere Länge der }\Ceres-\text{mittlere Länge des }\Jupiter;\\
A^{\prime}&=\text{mittlere Anomalie }\Jupiter;\\
A&=\text{mittlere Anomalie der }\Ceres.\\
H^{\prime}&=\text{mittlere Länge }\Jupiter-\text{mittlere Länge }\AscendingNode\Jupiter.\\
H&=\text{mittlere Länge }\Ceres-\text{mittlere Länge }\AscendingNode\Ceres.
\end{aligned}
\]
Ferner ist zu beachten, dass man die Störungsgleichungen für jede andere Exzentrizität $e$ der Bahn erhält, indem man die Glieder mit $A$ mit $\dfrac{e}{0.081406}$ multipliziert, die Glieder mit $2A$ mit $\left(\dfrac{e}{0.081406}\right)^2$ und die Glieder mit $3A$. mit $\left(\dfrac{e}{0.081406}\right)^3$.

\Needspace{24\baselineskip}
Es folgen die Gleichungen für die Störungen der \textit{Ceres} durch Jupiter und ihre Änderungen.
\SourceLeaf{233}%
Die folgende Tabelle gibt die Störungen der heliozentrischen Breite an.
\begin{center}
\begingroup\small
\endgroup
\end{center}
fast vollständig übereinstimmt], bestimmte er sogleich die folgenden Elemente.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}

Mit diesen Elementen berechnete Dr.\ \textsc{Gauß} nun die Störungen der $\Ceres$ durch $\Jupiter$ erneut. Die Ergebnisse folgen.
\begin{center}\textit{Säkulare Gleichungen.}\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}
\Needspace{19\baselineskip}
\begin{center}\textit{Periodische Gleichungen.}\par\medskip
\textbf{In der Länge.}\end{center}
\par\noindent\begin{minipage}[t]{.48\linewidth}\small
\[
\begin{aligned}
&-231^{\prime\prime}00\sin(\Ceres-\Jupiter)\\
&+492.37\sin2(\Ceres-\Jupiter)\\
&+43.85\sin3(\Ceres-\Jupiter)\\
&+10.00\sin4(\Ceres-\Jupiter)\\
&+3.03\sin5(\Ceres-\Jupiter)\\
&+1.04\sin6(\Ceres-\Jupiter)\\
&+0.40\sin7(\Ceres-\Jupiter)\\
&+0.16\sin8(\Ceres-\Jupiter)\\
&-58.90\sin(\Jupiter+16^{\circ}\ 56^{\prime}\ 37^{\prime\prime})\\
&-598.69\sin(\Ceres-2\Jupiter-26^{\circ}\ 6^{\prime}\ 58^{\prime\prime})\\
&-437.75\sin(2\Ceres-3\Jupiter-10^{\circ}\ 54^{\prime}\ 25^{\prime\prime})
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[t]{.515\linewidth}\small
\[
\begin{aligned}
&+54^{\prime\prime}90\sin(3\Ceres-4\Jupiter-10^{\circ}\ 32^{\prime}\ 23^{\prime\prime})\\
&+10.28\sin(4\Ceres-5\Jupiter-10\quad21\quad35^{\prime\prime})\\
&+3.19\sin(5\Ceres-6\Jupiter-10\quad15\quad2^{\prime\prime})\\
&+1.20\sin(6\Ceres-7\Jupiter-10\quad10\quad20^{\prime\prime})\\
&+0.50\sin(7\Ceres-8\Jupiter-10\quad6\quad24^{\prime\prime})\\
&+22.72\sin(2\Ceres-\Jupiter+36\quad0\quad12^{\prime\prime})\\
&-51.80\sin(3\Ceres-2\Jupiter+32\quad47\quad57^{\prime\prime})\\
&-5.74\sin(4\Ceres-3\Jupiter+30\quad41\quad32^{\prime\prime})\\
&-1.65\sin(5\Ceres-4\Jupiter+28\quad53\quad58^{\prime\prime})\\
&-0.69\sin(6\Ceres-5\Jupiter+28\quad13\quad52^{\prime\prime})\\
&-0.26\sin(7\Ceres-6\Jupiter+26\quad41\quad16^{\prime\prime})
\end{aligned}
\]
\end{minipage}\par
\SourceLeaf{234}%
\Needspace{19\baselineskip}
\begin{center}\textbf{Im Radiusvektor.}\end{center}
\par\noindent\begin{minipage}[t]{.48\linewidth}\small
\[
\begin{aligned}
&-0.0000943\\
&+0.0010261\cos(\Ceres-\Jupiter)\\
&-0.0037679\cos2(\Ceres-\Jupiter)\\
&-0.0004176\cos3(\Ceres-\Jupiter)\\
&-0.0001069\cos4(\Ceres-\Jupiter)\\
&-0.0000347\cos5(\Ceres-\Jupiter)\\
&-0.0000127\cos6(\Ceres-\Jupiter)\\
&-0.0000050\cos7(\Ceres-\Jupiter)\\
&-0.0000021\cos8(\Ceres-\Jupiter)\\
&-0.0000614\cos(\Ceres+24^{\circ}\ 13^{\prime}\ 37^{\prime\prime})\\
&+0.0002398\cos(\Jupiter+22\quad58\quad33^{\prime\prime})\\
&+0.0008325\cos(\Ceres-2\Jupiter-23^{\circ}\ 54^{\prime}\ 51^{\prime\prime})
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[t]{.515\linewidth}\small
\[
\begin{aligned}
&+0.0025560\cos(2\Ceres-3\Jupiter-10^{\circ}\ 39^{\prime}\ 20^{\prime\prime})\\
&-0.0004698\cos(3\Ceres-4\Jupiter-10\quad51\quad24^{\prime\prime})\\
&-0.0001048\cos(4\Ceres-5\Jupiter-10\quad46\quad51^{\prime\prime})\\
&-0.0000358\cos(5\Ceres-6\Jupiter-10\quad40\quad14^{\prime\prime})\\
&-0.0000142\cos(6\Ceres-7\Jupiter-10\quad34\quad4^{\prime\prime})\\
&-0.0000061\cos(7\Ceres-8\Jupiter-10\quad28\quad56^{\prime\prime})\\
&-0.0001313\cos(2\Ceres-\Jupiter+37\quad11\quad18^{\prime\prime})\\
&+0.0002928\cos(3\Ceres-2\Jupiter+32\quad17\quad53^{\prime\prime})\\
&+0.0000397\cos(4\Ceres-3\Jupiter+29\quad3\quad25^{\prime\prime})\\
&+0.0000135\cos(5\Ceres-4\Jupiter+26\quad58\quad26^{\prime\prime})\\
&+0.0000057\cos(6\Ceres-5\Jupiter+25\quad46\quad37^{\prime\prime})\\
&+0.0000026\cos(7\Ceres-6\Jupiter+25\quad2\quad49^{\prime\prime})
\end{aligned}
\]
\end{minipage}\par
\begin{center}\textbf{In der Breite.}\end{center}
\par\noindent\begin{minipage}[t]{.48\linewidth}\small
\[
\begin{aligned}
&-11^{\prime\prime}60\sin(\Jupiter-78^{\circ}\ 31^{\prime}\ 50^{\prime\prime})\\
&+14.29\sin(\Ceres-2\Jupiter+78^{\circ}\ 31^{\prime}\ 50^{\prime\prime})\\
&+28.73\sin(2\Ceres-3\Jupiter+78\quad31\quad50^{\prime\prime})\\
&-4.81\sin(3\Ceres-4\Jupiter+78\quad31\quad50^{\prime\prime})\\
&-0.96\sin(4\Ceres-5\Jupiter+78\quad31\quad50^{\prime\prime})
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[t]{.515\linewidth}\small
\[
\begin{aligned}
&-0^{\prime\prime}29\sin(5\Ceres-6\Jupiter+78^{\circ}\ 31^{\prime}\ 50^{\prime\prime})\\
&+5.43\sin(2\Ceres-\Jupiter-78\quad31\quad50^{\prime\prime})\\
&+1.34\sin(3\Ceres-2\Jupiter-78\quad31\quad50^{\prime\prime})\\
&+0.44\sin(4\Ceres-3\Jupiter-78\quad31\quad50^{\prime\prime})
\end{aligned}
\]
\end{minipage}\par
Schließlich berechnete Dr.\ \textsc{Gauß} mit diesen Formeln die Zahlenwerte der Störungen für die zugrunde gelegten Beobachtungen erneut. So fand er die folgenden Bahnelemente, die wir künftig mit (VIII) bezeichnen werden.
\begin{center}
\begin{tabular}{r|r|r|r}
\multicolumn{2}{c|}{Epoche für Seeberg}&Aphel&Knoten\\\hline
1801&$77^{\circ}\ 19^{\prime}\ 34^{\prime\prime}9$&$326^{\circ}\ 33^{\prime}\ 37^{\prime\prime}$&$80^{\circ}\ 54^{\prime}\ 59^{\prime\prime}$\\
1802&$155\ 28\ 35.1$&$326\ 35\ 39$&$80\ 55\ 0$\\
1803&$233\ 37\ 35.3$&$326\ 37\ 40$&$80\ 55\ 1$
\end{tabular}
\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
Tägliche tropische Bewegung $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$770^{\prime\prime}7951$\\
Tropische Umlaufszeit $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&1681 Tage 9 Stunden\\
Exzentrizität (1801) $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.0788352$\\
Neigung (1801) $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$10^{\circ}\ 37^{\prime}\ 56^{\prime\prime}0$\\
Logarithmus der Halbachse $\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.4420971$
\end{tabular}\endgroup
\end{center}
Diese neuen Elemente unterscheiden sich so wenig von den vorhergehenden, dass man eine erneute Berechnung der Störungen nach ihnen als überflüssig ansehen kann, da die Ergebnisse von den oben angegebenen kaum merklich abweichen können. Aus Neugier prüfte Dr.\ \textsc{Gauß}, wie stark die neuen Elemente VIII um die Zeit des Zusammentreffens im kommenden Jahr von den Elementen VII abweichen werden. Ohne die Aberration zu berücksichtigen, findet er für den 28. Juni 1803 um 12 Uhr mittlerer Seeberger Zeit die folgenden Werte.
\begin{center}
\begin{tabular}{c|r|r}
\shortstack{Nach den\\Elementen}&Länge der $\Ceres$&\shortstack{Breite der $\Ceres$\\südl.}\\\hline
VII&$280^{\circ}\ 7^{\prime}\ 43^{\prime\prime}$&$5^{\circ}\ 1^{\prime}\ 21^{\prime\prime}$\\
VIII&$280\ 17\ 58$&$5\ 4\ 53$\\\hline
Unterschied&$10\ 15$&$3\ 32$
\end{tabular}
\end{center}
\SourceLeaf{235}%

Dr.\ \textsc{Gauß} schließt seine Rechnung mit dieser Bemerkung. „Da es schon nach den obigen Störungsgleichungen so viel Mühe macht, eine Position des Planeten zu berechnen, scheint es wohl noch kaum ratsam, ihre Zahl bereits jetzt durch die Gleichungen für Saturn und diejenigen für Jupiter zu erhöhen, die von den Quadraten und Produkten der Exzentrizitäten abhängen. Ihre Aufnahme böte im Übrigen keine weitere Schwierigkeit als das \textit{Taedium} des mechanischen Rechnens, zumal wir den Elementen jetzt nach fast einem halben Jahr mithilfe neuer Beobachtungen eine viel größere Genauigkeit werden geben können. Da es so mühsam ist, den jeweiligen Betrag der Gleichungen zu berechnen, wird es meines Erachtens wichtig sein, über eine Kürzung und Vereinfachung ihrer Tafeln nachzudenken. Ich werde Ihnen meine Gedanken dazu später zusammen mit einem \textit{Specimen} vorlegen.“
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS.]}
\expandafter\def\csname HistoricalNoteText22\endcsname{Observations on the two lately discovered celestial Bodies, by \textsc{William Herschel}. Read before the Royal Society. May 6. 1802. Aus den Philos.\ Transact.\ MDCCCII.}
\expandafter\def\csname HistoricalNoteText23\endcsname{[Vgl.\ Astronomisches Jahrbuch für 1790. \textsc{Wurm} an \textsc{Bode}, Leonberg, 27. Februar 1787. Von möglichen Planeten und Cometen unsers Sonnensystems. S.\ 168.]}
%
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. 1802 November}{de-pallas180211}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 499—505. 1802 November.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Herschel} war so freundlich, uns einen Sonderdruck seiner Abhandlung aus den \textit{Philosophical Transactions}\HistoricalNote{22} zu schicken. Ihren wesentlichen Inhalt haben wir unseren Lesern bereits im Juliheft auf S.\ 90 in einem Auszug aus einem seiner Briefe mitgeteilt. Nachdem wir die Abhandlung noch einmal aufmerksam gelesen haben, sehen wir keinen Anlass, unsere bereits geäußerte Meinung darüber zu ändern. Aus unserem Briefwechsel geht auch hervor, dass andere Astronomen, darunter \textsc{La Lande}, \textsc{Oriani}, \textsc{Piazzi} und \textsc{Gauß}, seiner neu vorgeschlagenen Klassifikation nicht zustimmen. Besondere Beachtung verdienen die Gründe und eine sehr treffende Bemerkung von Dr.\ \textsc{Gauß} gegen das angebliche sogenannte harmonische Gesetz, mit dem die Abstände der Planeten übereinstimmen sollen. Dieser scharfsinnige Mathematiker äußert sich dazu in einem Schreiben vom 16. Oktober auf bemerkenswerte Weise.

„Dr.\ \textsc{Herschel} will die neuen Planeten, wie mir Prof.\ \textsc{Huth} sagte, der ihn in England besucht hat, noch immer nicht dulden, obwohl meines Wissens noch kein einziger Astronom seinen Vorschlag gebilligt hat. Im Grunde hängt es, wie Sie so richtig bemerkt haben, nur von der Übereinkunft ab, ob wir \textit{Ceres} und \textit{Pallas} als Planeten ansehen wollen. Es geht dabei gar nicht darum, ob sie Planeten \textit{sind}, sondern darum, ob es \textit{angemessen} und \textit{passend} ist, diese Himmelskörper Planeten zu \textit{nennen}. Sie stimmen in einigen Punkten mit den \textit{bisher bekannten} Planeten überein und weichen in anderen von ihnen ab. Dass die letzteren Punkte ganz unwesentlich sind, haben Sie im Juliheft dieses Jahres zur Genüge gezeigt. (Bei \textit{Ceres} lässt sich die Bahnneigung, wie Sie im Dezemberheft des vergangenen Jahres bemerkt haben, nicht einmal zu diesen Punkten zählen.) Dass den Astronomen eine kreisähnliche Bahn und die davon abhängige \textit{dauernde Gegenwart} stets als das Wesentliche galten, scheint daraus hervorzugehen, dass
\SourceLeaf{236}%
die Astronomen sie sofort ohne Weiteres als Planeten anerkannten, sobald sie sich von dieser Beschaffenheit der Bahn überzeugt hielten. Ich glaube sogar, dass wir auch dann nicht unbedingt von der Bezeichnung als Planeten abgehen müssten, wenn die Zukunft die Vermutung unseres vortrefflichen \textsc{Olbers}, \textit{Ceres} und \textit{Pallas} seien nur Bruchstücke eines zerstörten Planeten, durch die Entdeckung weiterer Bruchstücke bestätigen sollte. Bei der Prüfung ihres Anspruchs auf die Bezeichnung als Planet scheint es mir nämlich stärker darauf anzukommen, \textit{ob} diese Himmelskörper ihrer wesentlichen Eigenschaft nach Planeten sind, als darauf, \textit{wie} sie es \textit{geworden} sind.

„Es ist sonderbar, dass man das von Prof.\ \textsc{Titius} angegebene sogenannte Gesetz als Argument gegen die beiden Planeten verwenden wollte. Anders als bei allen Wahrheiten, die den Namen Gesetz verdienen, trifft dieses Verhältnis bei den übrigen Planeten nur ganz zufällig zu. Beim Merkur trifft es überhaupt nicht zu, was man noch nicht einmal bemerkt zu haben scheint\hyperlink{native-236-note}{\textsuperscript{*)}}. Mir scheint sehr einleuchtend, dass die Folge
\[
4,\ 4+3,\ 4+6,\ 4+12,\ 4+24,\ 4+48,\ 4+96,\ 4+192
\]
mit der die Abstände übereinstimmen sollten, nicht einmal eine kontinuierliche Folge ist. Das Glied vor $4+3$ kann ja nicht $4$ sein, also $4+0$. Es muss $4+1\frac12$ sein. Demnach müssten zwischen $4$ und $4+3$ noch unendlich viele Glieder liegen. Oder, wie \textsc{Wurm} es ausdrückt (M.\ C., Juniheft 1801, S.\ 594), für Merkur oder für $n=1$ ergibt $4+2^{n-2}\,3$ nicht $4$, sondern $5\frac12$.

„Es ist gar nichts daran auszusetzen, wenn man solche ungefähren Übereinstimmungen in der Natur sucht. Die größten Männer haben sich solchem \textit{lusus ingenii} hingegeben. So viel sich \textsc{Kepler} auch auf seine regelmäßigen Körper zugutehielt, die er mit den Planetenabständen in Übereinstimmung gebracht hatte (er wollte, wie er sagte, die Ehre dieses Fundes nicht für das Kurfürstentum Sachsen hergeben), so hätte er doch, wenn Uranus zu seiner Zeit entdeckt worden wäre, diesem gewiss nicht deshalb abgesprochen, ein Planet zu sein, weil er nicht zu seinen Vorstellungen passte. Vielmehr hätte er diese ohne jeden Zweifel sofort aufgegeben. Ebenso hatten Sie es gemacht. Auch Sie haben über jenes Gesetz von \textsc{Titius} nachgedacht. Doch Sie haben Ihre Überlegungen bloße Träume genannt und sie sogleich aufgegeben, als sie anfingen, den Tatsachen zu widersprechen.“
\par\nobreak\smallskip
\noindent\rule{.24\linewidth}{.3pt}\par\nobreak\smallskip
{\footnotesize\indent\hypertarget{native-236-note}{}*)\enspace\csname HistoricalNoteText23\endcsname\par}
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [MERKURDURCHGANG.]}
\GaussNewcommand{\MercurySymbol}{\Mercury}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Merkurdurchgang vor der Sonne am 3. November 1802}{de-mercur18021103}
\begin{center}
MERKURDURCHGANG VOR DER SONNE AM 3. NOVEMBER 1802.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 567—575. Dezember 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

In \textit{Braunschweig} beobachtete Dr.\ \textsc{Gauß} beim Austritt die \textit{innere} Berührung um $0^{\mathrm u}\ 39^{\mathrm m}\ 16^{\mathrm s}$ und die \textit{äußere} um $0^{\mathrm u}\ 40^{\mathrm m}\ 48^{\mathrm s}$ wahrer Zeit. [Handschrift. Austritt des $\Mercury$ in Braunschweig am 9. Nov.\ beobachtet. $0^{\mathrm u}\ 23^{\mathrm m}\ 17^{\mathrm s}$ innere Berührung, $0^{\mathrm u}\ 24^{\mathrm m}\ 49^{\mathrm s}$ äußere Berührung, mittlere Zeit.] Er verwendete dazu einen von \textsc{Baumann} gefertigten zweifüßigen Achromaten, in dem Merkur und die schöne Gruppe von Sonnenflecken, an der er vorbeizog, sehr gut zu sehen waren. Leider konnte er die Zeit nicht so genau bestimmen, wie er es sich gewünscht hätte. Diese Schwierigkeit teilt Dr.\ \textsc{Gauß}
\SourceLeaf{237}%
zu dieser Jahreszeit mit mehreren Astronomen, die kein Passageninstrument haben. So musste er sich zur Zeitbestimmung mit einigen einzelnen Sonnenhöhen begnügen, die er nach 1 Uhr mit einem unbedeckten Ölhorizont gemessen hatte. Aus diesem Grund und weil dies seine erste Beobachtung dieser Art ist, bittet er um Nachsicht, falls seine Beobachtung mit anderen nicht genau übereinstimmen sollte. Außer der Beobachtung des Austritts versuchte er auch, das Fernrohr als Kreismikrometer zu verwenden, und bestimmte mehrere Unterschiede der Rektaszension zwischen Merkur und dem Mittelpunkt der Sonne. Er selbst hält diese Werte allerdings für wenig genau. Immerhin lassen sie sich durch Rechnung überprüfen.
\begin{center}
\begin{tabular}{r|r}
Wahre Zeit&\shortstack{RA-Differenz\\$\odot-\Mercury$}\\\hline
$23^{\mathrm u}\ 26^{\mathrm m}\ 6^{\mathrm s}$&$7^{\prime}\ 51^{\prime\prime}$\\
$23\ 42\ 30$&$9\ 29$\\
$23\ 50\ 28$&$10\ 3$\\
$0\ 3\ 25$&$11\ 37$\\
$0\ 25\ 14$&$13\ 41$
\end{tabular}
\end{center}
—\quad —\quad —
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTE V.]}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\bigskip\Needspace{10\baselineskip}
\pdfbookmark[1]{Pallas Olbersiana. Dezember 1802}{de-pallas180212}
\begin{center}
PALLAS OLBERSIANA.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VI. S.\ 579—583. Dezember 1802.\par
\medskip\hrule
\end{center}\medskip
—\quad —\quad —

Dr.\ \textsc{Gauß} hat nun alle diese Mailänder Beobachtungen \textsc{Oriani}s mit seinen Elementen III für die Bahn dieses Planeten [S.\ 218 dieses Bandes] verglichen und die folgende Übereinstimmung gefunden.
\Needspace{22\baselineskip}
\begin{center}\textit{Vergleich der Beobachtungen \textsc{Oriani}s am Mailänder Äquatorialsektor mit den Bahnelementen III von Dr.\ \textsc{Gauß}.}\end{center}
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}
\endgroup
\end{center}

Dr.\ \textsc{Gauß} hat zwar später zum vierten Mal verbesserte Elemente angegeben (Oktoberheft, S.\ 394) [S.\ 223 dieses Bandes], sie aber nicht selbst mit den obigen Mailänder Beobachtungen verglichen. Er hat jedoch den folgenden Vergleich angestellt, anhand dessen man ungefähr beurteilen kann, inwieweit diese Elemente IV besser mit den Beobachtungen übereinstimmen als die Elemente III.
\begin{center}
Die Elemente IV ergeben\par\medskip
%
\par\medskip
als die Elemente III.
\end{center}

Gegen Ende der Beobachtungen liefern die Elemente III also eine um etwa 1 Minute zu kleine Rektaszension und die Elemente IV eine um etwa $20^{\prime\prime}$ zu große. Die Deklinationen stimmen bei beiden ziemlich gut überein, soweit es die Genauigkeit der Beobachtungen zulässt.

Anhand dieser jüngsten Beobachtungen \textsc{Oriani}s hat Dr.\ \textsc{Gauß} die Elemente dieser Bahn nun auch zum fünften Mal verbessert und die folgenden Werte erhalten.
\Needspace{14\baselineskip}
\begin{center}\textit{Elemente V der Pallas Olbersiana.}\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l r}
\shortstack[l]{Epoche 31. März 1802\\mittags in Seeberg}&$162^{\circ}\ 46^{\prime}\ 58^{\prime\prime}2$\\
Aphel $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$301\ 28\ 24.0$\\
Aufsteigender Knoten $\ .\ .\ .\ .\ .\ .$&$172\ 27\ 3.0$\\
Mittlere tägliche tropische Bewegung $\ .$&$769^{\prime\prime}583$\\[3pt]
Logarithmus der großen Halbachse&$0.4425529$\\
Exzentrizität $\ .\ .\ .\ .\ .\ .\ .\ .\ .$&$0.244976$\\
Neigung der Bahn $\ .\ .\ .\ .\ .\ .\ .$&$34^{\circ}\ 37^{\prime}\ 40^{\prime\prime}$
\end{tabular}\endgroup
\end{center}

Dr.\ \textsc{Gauß} verglich nun die späteste aller Beobachtungen \textsc{Messier}s mit diesen Elementen (Novemberheft, S.\ 502). Er fand die folgenden Werte.
\Needspace{12\baselineskip}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1802&\shortstack{Mittlere Zeit\\in Paris}&\shortstack{Berechnete RA\\der Pallas}&\shortstack{Unterschied\\R—B}\\\hline
Sept.\ 21&$7^{\mathrm u}\ 28^{\mathrm m}$&$215^{\circ}\ 49^{\prime}\ 14^{\prime\prime}$&$+28^{\prime\prime}$
\end{tabular}\par\medskip
\begin{tabular}{r|r|r|r}
\shortstack{Berechnete Deklination\\der Pallas}&\shortstack{Unterschied\\R—B}&\shortstack{Abstand\\von der $\Earth$}&Lichtstärke\\\hline
$9^{\circ}\ 0^{\prime}\ 16^{\prime\prime}\ \mathrm N.$&$+48^{\prime\prime}$&$3.518$&$0.485$
\end{tabular}\endgroup
\end{center}

Der Unterschied zwischen Rechnung und Beobachtung ist also noch mäßig. Dr.\ \textsc{Gauß} schreibt daher Folgendes.
„Da diese Beobachtung \textsc{Messier}s bei so ungünstiger Lage gemacht wurde (nach einer überschlägigen Rechnung stand Pallas nur 13 Grad über dem Horizont), bin ich ganz Ihrer Meinung, dass man aus dieser \textit{einzelnen} Beobachtung wenig Verlässliches zur Verbesserung der Elemente gewinnen kann. Die Verbesserung dürfte jedoch auf die Position der \textit{Pallas} im kommenden Jahr keinen sehr großen Einfluss haben. Ich habe mehrere Positionen nach den Elementen V neu
\SourceLeaf{239}%
berechnet. Für den 4. Febr., 24. März, 11. Mai und 28. Juni 1803 fand ich die Rektaszensionen um $3\frac12$ Min., $5\frac12$ Min., $7\frac12$ Min. bzw. 9 Min. kleiner und die Deklinationen alle um ungefähr 1 Min. größer als in der nach den Elementen IV berechneten Ephemeride.“ (Oktoberheft, S.\ 395.) [S.\ 224 dieses Bandes.]

Um auch hier keinen Wunsch offenzulassen, hat Dr.\ \textsc{Gauß} die ganze Ephemeride für den Lauf der Pallas im Jahr 1803 nach diesen Elementen V neu berechnet und um einen weiteren Monat verlängert. Am 3. April 1803 wird \textit{Pallas} heller sein, als sie am 21. September dieses Jahres war. Da sie dann auch in viel größerer Höhe über dem Horizont beobachtet werden kann, ist jetzt wohl kaum noch daran zu zweifeln, dass wir sie mit unseren stärkeren Fernrohren sehen werden. Es folgt die Ephemeride. [Die Ephemeride vom 4. Febr.\ bis 9. Aug.\ 1803 mit Rektaszension, Deklination und Lichtstärke in der bisher verwendeten Form.]

In der dritten Spalte dient die Lichtstärke, die der Planet in der Entfernung 1 von Sonne und Erde hätte, als Einheit. Nach diesem Maßstab hatte die Lichtstärke im Jahr 1802 die folgenden Werte.
\begin{center}
\begingroup\small
\begin{tabular}{llr r l}
1802&April&4 $\ .\ .$&$0.08997$&[Handschrift.] Genauer $0.09019$\\
&Mai&16 $\ .\ .$&$0.04740$&\\
&Aug.&10 $\ .\ .$&$0.01455$&\\
&Sept.&21 $\ .\ .$&$0.01030$&
\end{tabular}\par\medskip
\begin{tabular}{llr r}
1801&Jan.&1 $\ .\ .$&$0.03637$\\
&Febr.&11 $\ .\ .$&$0.02409$\\
&Dec.&7 $\ .\ .$&$0.02494$\\
1802&Febr.&26 $\ .\ .$&$0.05633$
\end{tabular}\endgroup
\end{center}
\begin{flushright}[\textsc{von Zach.}]\end{flushright}

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [GAUSS AN BODE.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\bigskip\Needspace{12\baselineskip}
\pdfbookmark[1]{Gauß an Bode. 3. März 1803}{de-bode18030303}
\begin{center}
GAUSS AN BODE.\par
\medskip\hrule\medskip
Astronomisches Jahrbuch für 1806. S.\ 179—180. Berlin 1803.\par
\medskip\hrule
\end{center}\medskip
\begin{flushright}Braunschweig, 3. März 1803.\end{flushright}

Die wichtige Nachricht, dass der \textsc{Olbers}'sche Planet so früh in Lilienthal wiedergefunden wurde, werden Ew. — vermutlich schon von Herrn \textsc{Harding} selbst erhalten haben. Wahrscheinlich liegen Ihnen also auch die Beobachtungen von Dr.\ \textsc{Olbers} bereits vor. Ich hoffe, dass es Ihnen willkommen ist, auch Näheres über die Ergebnisse zu erfahren. Das Wetter ist hier seit dem 23. Febr. sehr schlecht. Jetzt kommt noch der Mondschein hinzu. Die Beobachtungen werden also wohl noch eine Weile unterbrochen bleiben.

Hier ist der Vergleich der Beobachtung von \textsc{Olbers} mit meinen Elementen V, nach denen die Ephemeride im Dezemberheft der M.\ C. berechnet wurde.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\endgroup
\end{center}

Ich konnte dem Wunsch nicht widerstehen, auf dieser Grundlage eine vorläufige Verbesserung der Elemente vorzunehmen. Ich behalte mir vor, bessere Elemente anzugeben, sobald mehr und genauere Beobachtungen vorliegen. Ew. — werden aus dem Vergleich mit den Elementen V [S.\ 233 dieses Bandes] sehen, dass der Unterschied nur sehr gering ist:
\SourceLeaf{240}%
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}

Diese Elemente geben die Beobachtung folgendermaßen wieder:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}
Man wird den Planeten also in diesem Jahr jederzeit so leicht finden können, wie man es sich nur wünschen kann.

Hoffentlich wird nun auch $\Ceres$ bald wiedergefunden. Da sie diesmal tief am südlichen Himmel steht, wird die Wiederauffindung in Italien und Frankreich wohl früher gelingen als bei uns.

\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. STÖRUNGEN.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\begingroup\linespread{0.94}\selectfont
\bigskip\Needspace{13\baselineskip}
\pdfbookmark[1]{Tafeln für die Störungen der Ceres. März 1803}{de-ceresstoerungen180303}
\begin{center}
TAFELN FÜR DIE STÖRUNGEN DER CERES.\par
\medskip\hrule\medskip
Monatliche Correspondenz. Band VII, S.\ 259—262. März 1803.\par
\medskip\hrule\bigskip
GAUSS AN VON ZACH.
\end{center}\medskip
\begin{flushright}Braunschweig, 26. Dezember 1802.\end{flushright}

Vor einiger Zeit schrieb ich Ihnen, dass ich darüber nachgedacht habe, die Tafeln für die Störungen der \textit{Ceres} zu kürzen, und Ihnen später eine Probe davon vorlegen wolle. (Mon. Corr. Band VI, S.\ 498) [S.\ 230 dieses Bandes] Ich habe jetzt die Ehre, dies näher zu erläutern und Ihnen statt einer Probe eine Tafel \textit{in extenso} zu übersenden.

Schon jetzt, da ich mich noch auf die Störungen durch Jupiter und auf die ersten Potenzen der Exzentrizitäten beschränkt habe, gibt es so viele Gleichungen, dass es äußerst mühsam wäre, ihre Zahlenwerte für eine große Zahl von Positionen ohne Tafeln aus den Formeln selbst zu berechnen. Aber auch mit Tafeln herkömmlicher Anordnung ist die Arbeit wirklich mühsam. Für \textit{alle} Gleichungen, die im Novemberheft 1802 der M.\ C. [S.\ 228 dieses Bandes] abgedruckt sind, wären \textit{vierzig} Tafeln nötig, und noch immer fast \textit{dreißig}, wenn man die kleineren Gleichungen weglässt, die einzeln weniger als $2^{\prime\prime}$ betragen. So viele Argumente zu bilden, in so vielen Tafeln nachzuschlagen und so viele Additionen auszuführen, verlangt immer noch viel Geduld, wenn man es oft tun muss.
Ich habe daher versucht, diese Tafeln auf eine handlichere Weise zu kürzen. Die \textit{acht} ersten Gleichungen \textit{für die Länge} (wobei nebenbei gesagt der erste Koeffizient auf S.\ 495 [228] statt $230^{\prime\prime}00$ vielmehr $231^{\prime\prime}00$ lauten muss) ergeben von selbst \textit{eine} Tafel mit dem Argument $\Ceres-\Jupiter$. Die übrigen vierzehn würden aber ebenso viele Tafeln erfordern. Man könnte sie in einer Tafel mit zwei Eingängen unterbringen. Sie wäre jedoch so umfangreich, so mühsam zu berechnen und so umständlich zu benutzen, dass daran nicht zu denken ist. Ich habe daher folgendes Verfahren gewählt:
\SourceLeaf{241}%

Bezeichne ich der Kürze halber $\Ceres-\Jupiter$ mit $D$, so sieht man bei einiger Aufmerksamkeit, dass sich jede dieser vierzehn Gleichungen in die Form
\[
a\sin(iD-\Ceres-A)=a\sin(iD-A)\cos\Ceres-a\cos(iD-A)\sin\Ceres
\]
bringen lässt, wobei $i$ positive und negative ganze Zahlen bezeichnet. Die Summe aller Gleichungen wird also durch $P\cos\Ceres-Q\sin\Ceres$ ausgedrückt, wobei $P$ und $Q$ Funktionen von $D$ sind. Setzt man
\[
\frac PQ=\operatorname{tang}\varphi,\quad
\frac P{\sin\varphi}=\frac Q{\cos\varphi}=R,
\]
so hängen auch $R$ und $\varphi$ nur von $D$ ab, und die Summe aller vierzehn Gleichungen
\[
=R\sin(\varphi-\Ceres)
\]
Man kann also in einer Tafel mit dem Argument $D$ für alle Werte von $D$ die entsprechenden Werte von $R$ und $\varphi$ eintragen und erhält durch eine sehr leichte Rechnung sofort die Summe all dieser Gleichungen. Ich habe es jedoch vorgezogen, auf die Angabe von $\varphi$ zu verzichten und dafür $\varphi-2D$ einzutragen, weil sich dieser Winkel weniger stark ändert als $\varphi$ und nur periodisch innerhalb gewisser Grenzen schwankt, während $D$ alle Werte von $0$ bis $360^{\circ}$ durchläuft. Dagegen würde $\varphi$ in dieser Zeit zwei Umläufe vollziehen. Dieses $\varphi-2D$ wird in der dritten Tafel mit $B$ bezeichnet, ebenso wie das obige $R$ mit $A$. Auf diese Weise ist also die Summe aller von der einfachen Exzentrizität abhängigen Gleichungen für die Länge
\[
A\sin(B+2D-\Ceres)=A\sin(B+\Ceres-2\Jupiter)
\]

Entsprechend stehen die von der Exzentrizität unabhängigen Gleichungen des Radiusvektors in Tafel II, und die von den einfachen Exzentrizitäten abhängigen sind in Tafel IV in die Form $A\sin(B+2\Ceres-3\Jupiter)$ gebracht. In derselben Form stehen schließlich in Tafel V alle im Novemberheft [S.\ 229 dieses Bandes] aufgeführten Gleichungen für die Breite.

Auf diese Weise haben wir also nur fünf Tafeln. Dabei ist zwar etwas trigonometrische Rechnung nötig, die mir aber jedenfalls viel leichter fällt, als wenn ich jede der hier zusammengefassten Gleichungen einer eigenen Tafel entnehmen müsste. Auch ließen sich noch einige vorteilhafte Änderungen vornehmen, wenn man z.\ B. statt $A$ gleich $\log A$ eintrüge, \textit{oder auch auf andere Weise}. Das will ich mir aber für später aufheben, denn diese Tafeln sollen überhaupt nur so lange dienen, bis die Elemente anhand künftiger Beobachtungen weiter berichtigt und die Störungen danach genauer und vollständiger berechnet sind. Vorerst denke ich, dass mir diese Tafeln besonders bei der Berechnung der Beobachtungen des nächsten Jahres gute Dienste leisten sollen.

\Needspace{7\baselineskip}
\begin{center}\textit{Anmerkungen.}\end{center}
1.\quad $\Ceres$ und $\Jupiter$ bezeichnen die mittleren heliozentrischen Längen der Ceres und des Jupiter.

2.\quad Die Störungen des Radiusvektors sind in Millionsteln des Radius der Erdbahn ausgedrückt.

3.\quad Bei den Störungen der Breite und den zweiten Teilen der Störungen der Länge und des Radiusvektors ist $A$ als positiv anzusehen. Beim Sinus von $B+\Ceres-2\Jupiter$ und von $B+2\Ceres-3\Jupiter$ ist das Vorzeichen entsprechend zu beachten.

4.\quad Für die Breite nimmt man $B$ bei den ersten sechs Zeichen des Arguments oder beim Absteigen aus der ersten Spalte, bei den letzten sechs Zeichen oder beim Aufsteigen dagegen aus der dritten Spalte. $A$ ist beiden gemeinsam. Das geht schon aus der Anordnung der Tafel hervor.
\par\endgroup%
\clearpage
\fancyhead[L]{\small STÖRUNGEN DER CERES DURCH JUPITER.}

\SourceLeaf{242}%

\begin{center}STÖRUNGEN DER CERES DURCH JUPITER.\end{center}

\begin{center}
Tafel I. Störung der \textit{Länge}.\par Erster Teil. Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.08}
\endgroup
\end{center}

\clearpage

\begin{center}
Tafel III. Störung des \textit{Radiusvektors}.\par Erster Teil. Arg. $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\clearpage

\SourceLeaf{243}%

\begin{center}STÖRUNGEN DER CERES DURCH JUPITER.\end{center}

\begin{center}
Tafel II. Für den zweiten Teil der Störung der \textit{Länge}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}Diesen zweiten Teil erhält man, wenn man $A$ durch $\sin(B+\Ceres-2\Jupiter)$ multipliziert.\end{center}

\clearpage

\SourceLeaf{244}%

\begin{center}STÖRUNGEN DER CERES DURCH JUPITER.\end{center}

\begin{center}
Tafel II. Für den zweiten Teil der Störung der \textit{Länge}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}Diesen zweiten Teil erhält man, wenn man $A$ durch $\sin(B+\Ceres-2\Jupiter)$ multipliziert.\end{center}

\clearpage

\SourceLeaf{245}%

\begin{center}STÖRUNGEN DER CERES DURCH JUPITER.\end{center}

\begin{center}
Tafel IV. Für den zweiten Teil der Störung des \textit{Radiusvektors}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}Diesen zweiten Teil erhält man, wenn man $A$ mit $\sin(B+2\Ceres-3\Jupiter)$ multipliziert.\end{center}

\clearpage

\SourceLeaf{246}%

\begin{center}STÖRUNGEN DER CERES DURCH JUPITER.\end{center}

\begin{center}
Tafel IV. Für den zweiten Teil der Störung des \textit{Radiusvektors}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}Diesen zweiten Teil erhält man, wenn man $A$ durch $\sin(B+2\Ceres-3\Jupiter)$ multipliziert.\end{center}

\clearpage

\SourceLeaf{247}%

\begin{center}STÖRUNGEN DER CERES DURCH JUPITER.\end{center}

\begin{center}
Tafel V. Für die Störung der \textit{Breite}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}Diese Störung ist $A\sin(B+2\Ceres-3\Jupiter)$.\end{center}

\clearpage

\SourceLeaf{248}%

\begin{center}STÖRUNGEN DER CERES DURCH JUPITER.\end{center}

\begin{center}
Tafel V. Für die Störung der \textit{Breite}.\par Argument $\Ceres-\Jupiter$.
\par\medskip
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.08}
%
\endgroup
\end{center}

\begin{center}Diese Störung ist $A\sin(B+2\Ceres-3\Jupiter)$.\end{center}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTE VI.]}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\SourceLeaf{249}%
\pdfbookmark[1]{Pallas. April und Mai 1803}{de-pallas18030405}
\Needspace{10\baselineskip}
\begin{center}
PALLAS.
\end{center}

Monatliche Correspondenz. Band VII, S.\ 369—375 und 466—469. April und Mai 1803.

[Das Aprilheft gibt den Inhalt des Briefs an \textsc{Bode} vom 3.\ März wieder. Siehe oben S.\ 233. Das Maiheft enthält noch folgende Stelle:]

— — — Diese Beobachtungen [von Dr.\ \textsc{Olbers}] stimmen weiterhin ausgezeichnet mit den Elementen VI der Bahn von Dr.\ \textsc{Gauß} überein. Hier ist der Vergleich:

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{lrl}
\multicolumn{3}{l}{1803 März 4. $17^u\,11^m\,41^s$ m. Z. Br.} \\
Berechn. AR. $\Pallas$ & $275^{\circ}\,52^{\prime}\,35^{\prime\prime}9$ & Unterschied. R—B, $-2^{\prime\prime}1$ \\
Berechn. Decl. $\Pallas$ & $8\ 58\ 18.1$ & Unterschied. R—B, $-4.9$ \\
\end{tabular}\endgroup
\end{center}

Da der Fehler der vorhergehenden Elemente V so klein und außerdem immer hinreichend genau bekannt ist, wird die in unserem Dezemberheft angegebene Ephemeride während ihres gesamten Zeitraums zum Auffinden des Planeten vollkommen ausreichen. Die Rektaszension darin ist jetzt $2\tfrac{1}{2}$ Min.\ zu groß und wird am 9.\ August $4^{\prime}\,6^{\prime\prime}$ zu groß sein, sofern man sich auf die fortdauernde Übereinstimmung der neuen Element verlassen kann. — — — Dr.\ \textsc{Gauß} hat inzwischen die Ephemeride der \emph{Pallas} [in der von ihm bisher verwendeten Form] nach den neuen Elementen VI [vom 9.\ Aug.] bis zum 23.\ Okt.\ 1803 fortgesetzt. Länger wird man sie wohl nicht verfolgen können, da sie schon am 18.\ Sept.\ lichtschwächer zu werden beginnt, als sie bei ihrer Wiederentdeckung war.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\clearpage
\pdfbookmark[1]{Pallas. Juni 1803}{de-pallas180306}
\Needspace{28\baselineskip}
\begin{center}
PALLAS.
\end{center}

Monatliche Correspondenz. Band VII, S.\ 556—560. Juni 1803.

— — —

Dr.\ \textsc{Gauß} vergleicht unermüdlich weiter die Beobachtungen der \emph{Pallas} von \textsc{Olbers} mit seinen Elementen VI. Hier ist das Ergebnis der Beobachtungen vom 16.\ März bis zum 13.\ April. Man wird mit Vergnügen sehen, dass diese Elemente weiterhin gut übereinstimmen und die Unterschiede kaum größer sind als die bei den Beobachtungen selbst zu erwartenden Unsicherheiten, besonders bei den Deklinationen, die Dr.\ \textsc{Olbers} selbst als sehr unsicher angibt:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
1803 & \shortstack{Mittlere Zeit\\in\\Bremen} & \shortstack{Berechnete\\Rektaszension\\der Pallas} & \shortstack{Berechnete\\Norddeklination\\der Pallas} & \shortstack{Unterschied\\in Rektasz.\\R—B} & \shortstack{in Dekl.\\R—B} \\ \hline
März 16 & $14^u\,10^m\,28^s$ & $278^{\circ}\,37^{\prime}\,10^{\prime\prime}1$ & $10^{\circ}\,43^{\prime}\,18^{\prime\prime}7$ & $-5^{\prime\prime}9$ & $+57^{\prime\prime}7$ \\
21 & $13\,40\,47$ & $279\,37\,19.0$ & $11\,30\,22.1$ & $+14.0$ & $+19.1$ \\
22 & $13\,14\,22$ & $279\,48\,30.2$ & $11\,39\,49.6$ & $+20.2$ & $+64.6$ \\
24 & $13\,2\,12$ & $280\,10\,29.9$ & $11\,59\,11.0$ & $+4.9$ & $+28.0$ \\
31 & $13\,24\,25$ & $281\,20\,15.1$ & $13\,8\,54.8$ & $-2.9$ & $+4.8$ \\
April 11 & $12\,10\,9$ & $282\,43\,33.5$ & $15\,0\,59.4$ & $-16.5$ & $+9.4$ \\
12 & $12\,12\,18$ & $282\,49\,32.1$ & $15\,11\,21.3$ & $-11.9$ & $+4.3$ \\
13 & $12\,13\,41$ & $282\,55\,13.0$ & $15\,21\,42.8$ & $-2.0$ & $+24.8$ \\
\end{tabular}\endgroup
\end{center}

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [PALLAS. ELEMENTE VI.]}
\pdfbookmark[1]{Pallas. Juli 1803}{de-pallas180307}
\Needspace{28\baselineskip}
\SourceLeaf{250}%
\begin{center}\textsc{Pallas.}\end{center}

\medskip
Monatliche Correspondenz. Band VIII, S.\ 90—93. Juli 1803.

\medskip
— — —

\medskip
{\rightskip=0pt plus 1em
Dr.\ \textsc{Gauß} hat seine Elemente VI weiter mit den Beobachtungen von \textsc{Olbers} verglichen und dabei folgende Übereinstimmung erhalten:\par}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
1803 & \shortstack{Mittlere Zeit\\in\\Bremen} & \shortstack{Berechnete\\Rektaszension\\der Pallas} & \shortstack{Berechnete\\Deklination\\der Pallas} & \shortstack{Unterschied\\in Rekt.\\R—B} & \shortstack{in Dekl.\\R—B} \\ \hline
April 15 & $12^u\,3^m\,34^s$ & $283^{\circ}\,5^{\prime}\,39^{\prime\prime}9$ & $15^{\circ}\,42^{\prime}\,20^{\prime\prime}3$ & $-\,1^{\prime\prime}1$ & $+\,9^{\prime\prime}3$ \\
20 & $12\,55\,28$ & $283\,26\,47.3$ & $16\,34\,18.4$ & $-\,8.7$ & $-\,32.6$ \\
24 & $11\,50\,56$ & $283\,38\,3.9$ & $17\,14\,30.4$ & $+\,20.9$ & $-\,16.6$ \\
25 & $12\,16\,41$ & $283\,40\,0.6$ & $17\,25\,0.7$ & $+\,15.6$ & $-\,30.3$ \\
Mai 11 & $11\,22\,17$ & $283\,29\,40.1$ & $19\,57\,28.6$ & $-\,12.9$ & $+\,26.6$ \\
12 & $11\,50\,10$ & $283\,26\,14.9$ & $20\,6\,23.9$ & $-\,15.1$ & $+\,19.9$ \\
20 & $11\,38\,40$ & $282\,48\,3.6$ & $21\,11\,25.3$ & $+\,4.6$ & $+\,4.3$ \\
31 & $10\,57\,47$ & $281\,24\,52.3$ & $22\,22\,35.8$ & $+\,2.3$ & $-\,10.2$ \\
Juni 1 & $10\,52\,5$ & $281\,15\,44.6$ & $22\,27\,49.1$ & $-\,8.4$ & $-\,8.9$ \\
1 & $11\,9\,33$ & $281\,15\,37.9$ & $22\,27\,52.9$ & $-\,1.3$ & $-\,13.1$ \\
\end{tabular}\endgroup
\end{center}

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES. ELEMENTE IX.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\pdfbookmark[1]{Ceres. September und Oktober 1803}{de-ceres18030910}
\Needspace{10\baselineskip}
\centerline{\textsc{Ceres.}}

\medskip
Monatliche Correspondenz. Band VIII, S.\ 288—291 und S.\ 369—371. September und Oktober 1803.

\medskip
— — —

\medskip
Dr.\ \textsc{Gauß} untersuchte unterdessen, welche Korrektur seiner letzten Elemente (VIII) sich aus den Bremer Beobachtungen und den drei auf S.\ 94 des Julihefts angegebenen Beobachtungen aus Palermo ergab. Eine kleine Änderung genügte, um diese neuen Beobachtungen mit den alten in Einklang zu bringen. Nur den Knoten musste er um 3 Minuten weiter verschieben als für die Beobachtungen von 1801 in Palermo. Hoffentlich lässt sich dies später durch eine vollständigere Berechnung der Störungen rechtfertigen. Hier sind nun diese neuen Elemente (IX).

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche für Seeberg 1803 . . . . . . . . . . . . & $233^{\circ}\ 36^{\prime}\ 3^{\prime\prime}1$ \\
Tropische Bewegung in 365 Tagen . . . . . . . . . & $78\ 8\ 7.2$ \\
Tropische Bewegung an einem Tag . . . . . . . . & $770^{\prime\prime}650$ \\
Logarithmus der großen Halbachse . . . . . . . . & $0.4421516$ \\
Aphel 1803 . . . . . . . . . . . . . . . & $326^{\circ}\ 33^{\prime}\ 18^{\prime\prime}$ \\
Knoten 1803 . . . . . . . . . . . . . . . . . & $80\ 58\ 22$ \\
Exzentrizität . . . . . . . . . . . . . . . . & $0.0788941$ \\
Neigung . . . . . . . . . . . . . . . . . . & $10^{\circ}\ 37^{\prime}\ 54^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{251}%

Diese Elemente stimmen mit den drei erwähnten Beobachtungen von \textsc{Piazzi} wie folgt überein:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r|r}
 & & \multicolumn{2}{c|}{Berechnet} & \multicolumn{2}{c}{Unterschied R—B} \\ \cline{3-6}
1803 & \shortstack{Mittlere Zeit\\in Palermo} & \shortstack{Rektaszension\\der $\Ceres$} & \shortstack{Deklination\\der $\Ceres$} & in Rekt. & in Dekl. \\ \hline
Mai 12 & $15^u\,53^m\,37^s7$ & $288^{\circ}\,19^{\prime}\,17^{\prime\prime}9$ & $24^{\circ}\,36^{\prime}\,22^{\prime\prime}0$ & $+\,2^{\prime\prime}9$ & $+\,9^{\prime\prime}0$ \\
--- 13 & $15\,49\,41.3$ & $288\,18\,57.3$ & $24\,39\,57.2$ & $-\,10.2$ & $-\,4.2$ \\
--- 14 & $15\,45\,41.9$ & $288\,18\,13.1$ & $24\,43\,36.7$ & $-\,1.9$ & $+\,5.6$ \\
\end{tabular}\endgroup
\end{center}

[Das Oktoberheft enthält die nach den Elementen IX von \textsc{Gauß} berechnete Ephemeride. Sie reicht vom 30. April 1804 bis zum 19. Januar 1805 und gilt in Abständen von drei Tagen jeweils für Mitternacht in Seeberg. Sie gibt die Rektaszension und die Deklination auf Minuten genau, die Lichtstärke auf fünf Dezimalstellen und auch die mittlere Zeit des Meridiandurchgangs an.]

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [CERES UND PALLAS.]}
\pdfbookmark[1]{Ceres und Pallas. März 1804}{de-cerespallas180403}
\linespread{0.94}\selectfont
\Needspace{10\baselineskip}
\centerline{\textsc{Ceres und Pallas.}}

\medskip
Monatliche Correspondenz. Band IX, S.\ 246—250. März 1804.

\medskip
Im Oktoberheft des vergangenen Jahres haben wir auf S.\ 370 bereits eine Ephemeride des geozentrischen Laufs der \emph{Ceres} für das Jahr 1804 veröffentlicht, die Dr.\ \textsc{Gauß} aus seinen zum neunten Mal verbesserten Bahnelementen berechnet hatte. Im Dezemberheft haben wir auf S.\ 535 eine Karte dieses Laufs von Inspektor \textsc{Harding} in Lilienthal angekündigt. Sie liegt nun diesem Heft bei.

{\rightskip=0pt plus 1em
Dr.\ \textsc{Gauß} hat seither die Elemente der \emph{Pallas}-Bahn anhand der neuesten Beobachtungen noch einmal korrigiert und aus diesen zum siebten Mal verbesserten Bahnelementen die folgende Ephemeride berechnet. Auch auf diese werden wir eine von Inspektor \textsc{Harding} entworfene Karte des geozentrischen Laufs dieses Planeten folgen lassen. [Die Ephemeride reicht vom 30. April 1804 bis zum 19. Januar 1805 und gibt in der bisher verwendeten Form die Rektaszension, die Deklination, die Entfernung von der Erde und die Lichtstärke an.]\par}

An einigen Stellen ist der Unterschied zur Ephemeride beträchtlich, die Prof.\ \textsc{Bode} im Berliner Astronomischen Jahrbuch für 1806 auf S.\ 91 angegeben hat. \emph{Pallas} wird sich in diesem Jahr wieder etwas leichter beobachten lassen als im vergangenen. Ihre größte Lichtstärke vom 20. Juni des vergangenen Jahres erreicht sie dieses Jahr am 23. Juli, und am 7. September wird sie noch um mehr als $\frac{1}{4}$ heller. Dazu kommen die völlige Dunkelheit der Nächte und der Umstand, dass \emph{Pegasus} und \emph{Wassermann} weniger sternreich sind als die Gegend, in der sich der Planet im vergangenen Jahr aufhielt. Die Lichtstärke, bei der er im vergangenen Jahr zum ersten Mal gefunden wurde, erreichte er diesmal schon am 5. Juni, und am 18. Mai erreichte er die Lichtstärke vom 10. Oktober 1803, als Dr.\ \textsc{Olbers} ihn zum letzten Mal beobachtete.

Es folgen die neuesten Elemente (VII) der \emph{Pallas}-Bahn, aus denen Dr.\ \textsc{Gauß} die obige Ephemeride berechnet hat.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche (Seeberg) 1803 . . . . . . & $221^{\circ}\ 29^{\prime}\ 32^{\prime\prime}0$ \\
tägliche tropische Bewegung . . . & $770^{\prime\prime}0446$ \\
jährliche tropische Bewegung . . . & $78^{\circ}\ 4^{\prime}\ 26^{\prime\prime}3$ \\
Aphel 1803 . . . . . . . & $301\ 17\ 34.4$ \\
Exzentrizität . . . . . . . . . & $0.2457396$ \\
Logarithmus der großen Halbachse  & $0.4423790$ \\
Aufsteigender Knoten 1803 . . . . . . & $172^{\circ}\ 28^{\prime}\ 13^{\prime\prime}7$ \\
Neigung der Bahn . . . . . . . & $34\ 38\ 1.1$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{252}%

Im letzten Dezemberheft haben wir auf S.\ 536 aus dem großen Sternkatalog von \textsc{Piazzi} ein kleines Verzeichnis der Sterne veröffentlicht, die auf dem Weg der \emph{Ceres} oder in seiner Nähe liegen werden. Ebenso geben wir hier eine kleine Auswahl der Sterne aus diesem Katalog an, die der \emph{Pallas} sehr nahe kommen und mit ihr verglichen werden können.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [NEUER KOMET.]}
\pdfbookmark[1]{Neuer Komet. Mai 1804}{de-comet180405}
\Needspace{10\baselineskip}
\centerline{\textsc{Neuer Komet.}}

\medskip
Monatliche Correspondenz. Band IX. S. 432---435. Mai 1804.

\medskip
Der von Dr. \textsc{Olbers} am 12. März entdeckte neue Komet wurde auch in Marseille auf der Sternwarte der Marine am 7. März von \textsc{Pons} entdeckt. Am 10. März entdeckte ihn auch der Astronom \textsc{Bouvard} von der Pariser Nationalsternwarte. Um $15^u\ 57^m$ mittlerer Zeit ermittelte er eine Rektaszension von $220^{\circ}\ 4^{\prime}$ und eine südliche Deklination von $1^{\circ}\ 41^{\prime}$. Am 11. März um $15^u\ 39^m$ mittlerer Zeit fand er Rektaszension $220^{\circ}\ 10^{\prime}$ und nördliche Deklination $2^{\circ}\ 44^{\prime}$. Am 29. März um $9^u$ mittlerer Zeit fand er Rektaszension $218^{\circ}\ 40^{\prime}$ und nördliche Deklination $46^{\circ}\ 37^{\prime}$.

Auch \textsc{Messier} verfolgte diesen Kometen in Paris. Am 17. März um $11^u\ 34^m\ 18^s$ wahrer Zeit beobachtete er Rektaszension $220^{\circ}\ 29^{\prime}\ 45^{\prime\prime}$ und nördliche Deklination $26^{\circ}\ 18^{\prime}\ 24^{\prime\prime}$.

\Needspace{18\baselineskip}
Dr. \textsc{Olbers} beobachtete diesen Kometen an zehn Tagen bis zum 1. April. Aus diesen Beobachtungen bestimmte Dr. \textsc{Gauss} die folgenden parabolischen Elemente seiner Bahn:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\endgroup
\end{center}

Mit diesen Elementen ergibt der Vergleich mit sämtlichen Beobachtungen von \textsc{Olbers} Folgendes:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

\noindent Dabei verlaufen die Fehler besonders in der Deklination so unregelmäßig, dass man sie mit gutem Grund größtenteils den Beobachtungen zuschreiben kann. Dr. \textsc{Olbers} selbst bezeichnet die Beobachtung vom 20. März als sehr zweifelhaft.

Bei diesem Vergleich berücksichtigte Dr. \textsc{Gauss} sowohl. Nutation und Aberration als auch die Parallaxe. Letztere ist besonders bei den ersten Beobachtungen, als der Abstand des Kome%
\SourceLeaf{253}%
ten von der Erde nur ein Viertel der Entfernung der Sonne betrug, nicht ganz unerheblich. Er bezog sie daher umso lieber ein, da sich der Rechenaufwand dadurch kaum erhöht.
Bei diesen Rechnungen verwendete er das Verfahren aus dem vortrefflichen Aufsatz, der im vorliegenden Heft auf S. 385 [S. 94 dieses Bandes] abgedruckt ist. Für die Konstanten $A$, $B$, $C$, $a$, $b$, $c$ fand er zur unmittelbaren Berechnung von Rektaszension und Deklination die folgenden Werte:
\[
A = 268^{\circ}\ 14^{\prime}\ 21^{\prime\prime}, \quad B = 176^{\circ}\ 29^{\prime}\ 48^{\prime\prime}, \quad C = 2^{\circ}\ 19^{\prime}\ 58^{\prime\prime}
\]
\[
a = 87\ \ 19\ \ 38, \quad b = 56\ \ 56\ \ 7, \quad c = 33\ \ 12\ \ 3
\]

\Needspace{22\baselineskip}
\indent Die \emph{Konstanten} beziehen sich bereits auf den wahren Äquator und schließen somit die Nutation ein, die während einer so kurzen Zeit als unveränderlich anzusehen ist. Ist also $v$ die wahre Anomalie des Kometen, so erhält man die Koordinaten $x$, $y$, $z$ unmittelbar durch die folgenden äußerst einfachen Formeln:

\[
\begin{aligned}
x &= \frac{\alpha \sin(v + 240^{\circ}\ 11^{\prime}\ 14^{\prime\prime})}{\cos\frac{1}{2}v^2}, \\[5pt]
y &= \frac{\varbeta \sin(v + 148^{\circ}\ 26^{\prime}\ 41^{\prime\prime})}{\cos\frac{1}{2}v^2}, \\[5pt]
z &= \frac{\gamma \sin(v + 334^{\circ}\ 16^{\prime}\ 51^{\prime\prime})}{\cos\frac{1}{2}v^2}
\end{aligned}
\]

\noindent und wobei

\[
\log\alpha = 0.029384, \quad \log \varbeta = 9.953130, \quad \log \gamma = 9.768302
\]

\indent Die Größen $\alpha$, $\varbeta$, $\gamma$ sind hier nämlich die Produkte aus dem Abstand im Perihel und dem Sinus von $a$, $b$, $c$. Die Winkel $240^{\circ}\ 11^{\prime}\ 14^{\prime\prime}$ usw. sind gleich den Winkeln $A$, $B$, $C$ abzüglich der Entfernung des Knotens vom Perihel $=\,28^{\circ}\ 3^{\prime}\ 7^{\prime\prime}$. — — —

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\bigskip
\clearpage
\endgroup
%
\begingroup
\fancyhead[L]{\small [JUNO. ELEMENTE.]}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Gauß an Bode über Juno. September und November 1804}{de-bodejuno1804}
\linespread{0.94}\selectfont
\Needspace{10\baselineskip}
\centerline{\textsc{Gauß an Bode.}}

\medskip
Astronomisches Jahrbuch für 1808. S. 187---190. Berlin 1808.

\medskip
\begin{flushright}
Braunschweig, 30. September 1804.
\end{flushright}

Ew. --- erlaube ich mir, hier alle meine bisherigen Beobachtungen der Juno vorzulegen. Ich habe sie zwar nur mit dem Kreismikrometer, aber mit größtmöglicher Sorgfalt angestellt. Sie gehen sämtlich aus sehr zahlreichen Vergleichen hervor, teils mit Sternen aus \textsc{Piazzi}s Katalog, teils mit Sternen aus der Hist. Céleste, die ich nach diesem Katalog sorgfältig reduziert habe. Bis auf die ersten 3, die mit einem schlechteren Instrument gemacht wurden, habe ich alle mit einem sehr guten Spiegelteleskop von \textsc{Short} angestellt.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|rrr|rrr|rrr}
1804 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{6}{c}{Scheinbare} \\ \cline{5-10}
 & \multicolumn{3}{c|}{} & \multicolumn{3}{c|}{Rektaszension} & \multicolumn{3}{c}{Südliche Deklination} \\ \hline
12. Sept. & $10^u$ & $35^m$ & $2^s$ & $0^{\circ}$ & $54^{\prime}$ & $31^{\prime\prime}$ & $1^{\circ}$ & $38^{\prime}$ & $15^{\prime\prime}$ \\
13 & $9$ & $41$ & $32$ &  & $45$ & $24$ &  & $50$ & $59$ \\
14 & $11$ & $38$ & $49$ &  & $35$ & $37$ & $2$ & $5$ & $1$ \\
15 & $10$ & $16$ & $17$ &  & $26$ & $53$ &  & $17$ & $35$ \\
16 & $10$ & $37$ & $4$ &  & $17$ & $17$ &  & $31$ & $20$ \\
17 & $11$ & $28$ & $59$ &  & $7$ & $23$ &  & $44$ & $29$ \\
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|rrr|rrr|rrr}
1804 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{6}{c}{Scheinbare} \\ \cline{5-10}
 & \multicolumn{3}{c|}{} & \multicolumn{3}{c|}{Rektaszension} & \multicolumn{3}{c}{Südliche Deklination} \\ \hline
18. Sept. & $11^u$ & $22^m$ & $16^s$ & $359^{\circ}$ & $57^{\prime}$ & $26^{\prime\prime}$ &  & $58^{\prime}$ & $3^{\prime\prime}$ \\
21 & $10$ & $24$ & $52$ &  & $28$ & $6$ & $3$ & $38$ & $0$ \\
24 & $10$ & $1$ & $2$ & $358$ & $57$ & $53$ & $4$ & $18$ & $6$ \\
25 & $8$ & $44$ & $25$ &  & $48$ & $12$ &  & $30$ & $44$ \\
27 & $10$ & $20$ & $29$ &  & $27$ & $20$ &  & $57$ & $47$ \\
28 & $8$ & $29$ & $4$ &  & $18$ & $20$ & $5$ & $10$ & $22$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{254}%

Teils anhand dieser Beobachtungen, teils anhand der Beobachtungen unseres gemeinsamen Freundes, Herrn Dr. \textsc{Olbers}, und einiger Beobachtungen des Freiherrn \textsc{von Zach} habe ich bereits eine erste Annäherung an die Elemente versucht, die ich die Ehre habe, Ihnen hier mitzuteilen. Ich halte die Planetennatur der Juno nun bereits \emph{aus den Beobachtungen} für erwiesen und glaube hoffen zu dürfen, dass auch die Elemente schon ausreichen, um eine Vorstellung von den ungefähren Dimensionen der Bahn zu geben,

\begin{center}
I\textsuperscript{te} Elemente der Junobahn.
\end{center}

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche 5. September 1804, $0^u$ mittlere Zeit im Seeberger Meridian . & $20^{\circ}\ 38^{\prime}\ 56^{\prime\prime}$ \\
Tägliche mittlere Bewegung . . . . . . . . . . & $779^{\prime\prime}80$ \\
Aphel . . . . . . . . . . . . . . . . & $239^{\circ}\ 14^{\prime}\ 2^{\prime\prime}$ \\
Log. der Halbachse . . . . . . . . . . . . . & $0.438682$ \\
Exzentrizität . . . . . . . . . . . . . . . & $0.287359$ \\
Aufsteigender Knoten . . . . . . . . . . . . . . & $171^{\circ}\ 15^{\prime}\ 35^{\prime\prime}$ \\
Neigung . . . . . . . . . . . . . . . . . . & $13\ 34\ 59$ \\
\end{tabular}\endgroup
\end{center}

Da die Beobachtungen bisher nur einen so kurzen Zeitraum umfassen, werden diese Elemente natürlich noch beträchtlicher Verbesserungen bedürfen. Insbesondere ist die Unsicherheit der mittleren Bewegung noch viel größer als der kleine Unterschied zur mittleren Bewegung von $\Ceres$ und $\Pallas$. Daher kann es durchaus sein, dass alle 3 der Gleichheit noch viel näher kommen.

Um weiter entfernten Astronomen, denen es vielleicht noch nicht gelungen ist, den Planeten aufzufinden, die Suche nach Kräften zu erleichtern, habe ich aus den obigen Elementen eine kleine Ephemeride berechnet. Sie wird seinen Lauf hoffentlich mehrere Wochen lang genau genug angeben, um ihn aufzufinden.

\Needspace{26\baselineskip}
\begin{flushright}
Braunschweig, 12. November 1804.
\end{flushright}

Indem ich Ew.--- für die Beobachtungen, die Sie mir mitgeteilt haben, meinen verbindlichsten Dank ausspreche, berichte ich Ihnen zugleich weiter über die neuesten Ergebnisse meiner Untersuchungen zur Bahn der Juno, obwohl sie bereits vor 14 Tagen berechnet wurden und sich daher bald weiter verbessern lassen werden. Hier die

\begin{center}
III\textsuperscript{ten} Elemente der Juno.
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche 1805 im Seeberger Meridian . . . . . . . . & $43^{\circ}\ 21^{\prime}\ 2^{\prime\prime}$ \\
Aphel . . . . . . . . . . . . . . . . . & $233\ 56\ 6$ \\
Neigung . . . . . . . . . . . . . . . . . . & $12\ 52\ 48$ \\
Logarithmus der Halbachse . . . . . . . . . . . . & $0.426699$ \\
Tägliche Bewegung . . . . . . . . . . . . . . & $812^{\prime\prime}754$ \\
Knoten . . . . . . . . . . . . . . . . . . & $171^{\circ}\ 0^{\prime}\ 0^{\prime\prime}$ \\
Exzentrizität . . . . . . . . . . . . . . . . & $0.263182$ \\
\end{tabular}\endgroup
\end{center}

Dass die mittlere Bewegung der Juno der von $\Ceres$ und $\Pallas$ nicht gleich, sondern größer ist, sehe ich bereits als erwiesen an.

Bei der Berechnung der III\textsuperscript{ten} Elemente lagen mir die Beobachtungen von Herrn \textsc{von Zach} bis zum 21. Oktober vor, mit denen sie bis auf ein paar Sekunden übereinstimmen.
Die Beobachtungen von Dr. \textsc{Maskelyne} liegen mir bisher bis zum 17\textsuperscript{ten} vor. Nach den späteren Beobachtungen steht jedoch fest, dass diese Elemente die Rektaszension jetzt zu groß angeben. Über die Deklination kann ich aber noch nichts entscheiden. Hier der Vergleich mit den neuesten Beobachtungen.
\SourceLeaf{255}%

\begin{center}\begin{tabular}{r|cc|c|cc}
 & \multicolumn{2}{c|}{Hr. Prof. \textsc{Bode}} & & \multicolumn{2}{c}{Hr. Dr. \textsc{Olbers}} \\
 & Rekt. & Dekl. & & Rekt. & Dekl. \\
\hline
20. Okt. & $+33^{\prime\prime}$ & $+7^{\prime\prime}$ & 27. Okt. & $+21^{\prime\prime}$ & $+15^{\prime\prime}$ \\
2. Nov. & $+48$ & $+5$ & 30 & $+34$ & $+12$ \\
5 & $+46$ & $-15$ & 2. Nov. & $+33$ & $-1$ \\
 & & & 5 & $+39$ & $+25$ \\
 & & & 6 & $+37$ & $+32$ \\
\end{tabular}\end{center}

Am 20. Dezember kommen $\Ceres$ und $\Juno$ einander so nahe, dass man sie gleichzeitig im Fernrohr beobachten kann.

\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Hardings Entdeckung der Juno. Oktober 1804}{de-harding1804}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-255-lower}{}
\begin{center}
\textbf{ÜBER EINEN NEUEN, VON INSPEKTOR HARDING IN LILIENTHAL ENTDECKTEN HÖCHST MERKWÜRDIGEN WANDELSTERN.}
\end{center}

\begin{center}
Monatliche Correspondenz. Band X. S. 371–385 Oktober 1804.
\end{center}

\begin{center}
— — —
\end{center}

Kaum hatte ich dem unermüdlichen und unvergleichlichen Dr. \textsc{Gauss} meine ersten drei Beobachtungen dieses Gestirns vom 13., 14. und 15. September mitgeteilt, da erhielt ich am 23. September schon mit umgehender Post die folgende Antwort, die alle unsere Leser ebenso in Erstaunen versetzen wird wie mich. „Was werden Sie sagen“, schreibt dieser tiefsinnige Geometer, „dass ich es gewagt habe, meine eigenen Beobachtungen mit den drei Beobachtungen, die Sie mir freundlicherweise mitgeteilt haben, und ein paar früheren von Dr. \textsc{Olbers} zusammenzunehmen, die alle zusammen nur 14 Tage und einen heliozentrischen Bogen von vier Grad umfassen, dass ich es gewagt habe, auf diese wacklige Grundlage schon einen vorläufigen Versuch und elliptische Elemente einer Bahn ohne jede hypothetische Voraussetzung zu stützen? Das Ergebnis kann nur sehr \textit{prekär} sein. Doch ich bin geneigt zu hoffen, dass es nicht mehr \textit{enorm} oder \textit{völlig} von der Wahrheit abweichen kann, sondern wenigstens schon eine grobe Vorstellung von den Dimensionen der Bahn gibt. Mit noch größerer Zuversicht hoffe ich, dass es ausreichen wird, um danach den Planeten vielleicht einen Monat lang, vielleicht noch länger, aufzufinden. Und mit Gewissheit kann ich behaupten, dass dadurch alle bisherigen Beobachtungen gut dargestellt werden. Hier einstweilen das Ergebnis. Demnächst folgt der Vergleich mit den Beobachtungen, bei dem ich zugleich entscheiden werde, ob ich es des Titels \textit{Elemente I des Planeten von \textsc{Harding}} für würdig erklären kann.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche, Seeberger Meridian, 1804, 5. Sept.  & $24^{\circ}\ 53^{\prime}\ 44^{\prime\prime}$ \\
Sonnenferne . . . . . . . . . . & $244\ 51\ 36$ \\
aufsteigender Knoten . . . . . . & $171\ 48\ 24$ \\
Exzentrizität . . . . . . . . . & $0.313757$ \\
große Halbachse . . . . . . . . & $2.88208$ \\
tägliche Bewegung . . . . . . . & $725^{\prime\prime}18$ \\
Neigung der Bahn . . . . . . . & $15^{\circ}\ 12^{\prime}\ 39^{\prime\prime}$ \\
Bewegung . . . . . . . . . . & rechtläufig \\
\end{tabular}\endgroup
\end{center}

„Was sagen Sie zu dieser sonderbaren Bahn, der großen Exzentrizität, der großen Annäherung an Ceres und Pallas hinsichtlich der Achse und der mittleren Bewegung, \textit{die durch eine kleine Änderung der Beobachtung sehr leicht zu völliger Gleichheit werden kann}? Ich will aber meinem Grundsatz treu bleiben, den Rechnungen schlechterdings nichts Hypothetisches beizumischen und künftigen Erfahrun%
\SourceLeaf{256}%
gen nicht vorzugreifen. In sehr kurzer Zeit werden wir schon viel weiter sein. Dass die Bahn himmelweit von einer Parabel verschieden ist und \textsc{Harding}s Stern die Bezeichnung Planet verdient, daran lässt sich jetzt schon kaum mehr zweifeln. Es wäre daher zu wünschen, dass er bald einen Namen erhält. Natürlich muss das Recht, ihn zu taufen, dem Entdecker allein vorbehalten bleiben usw.

Hier sind die Beobachtungen, die Dr. \textsc{Gauss} in Braunschweig angestellt hat.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mittlere Zeit in\\Braunschweig} & \shortstack{Scheinbare gerade\\Aufsteigung} & \shortstack{Scheinbare südliche\\Deklination} \\ \hline
12. Sept. & $10^{u}\,35^{m}\,2^{s}$ & $0^{\circ}\ 54^{\prime}\ 26^{\prime\prime}$ & $1^{\circ}\ 38^{\prime}\ 15^{\prime\prime}$ \\
13 & $9\ 41\ 32$ & $0\ 45\ 24$ & $1\ 50\ 59$ \\
14 & $11\ 38\ 49$ & $0\ 35\ 37$ & $2\ 5\ 1$ \\
15 & $10\ 16\ 17$ & $0\ 26\ 53$ & $2\ 17\ 42$ \\
16 & $10\ 37\ 4$ & $0\ 17\ 17$ & $2\ 31\ 20$ \\
17 & $11\ 28\ 59$ & $0\ 7\ 23$ & $2\ 44\ 7$ \\
\end{tabular}\endgroup
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mittlere Zeit in\\Braunschweig} & \shortstack{Scheinbare gerade\\Aufsteigung} & \shortstack{Scheinbare südliche\\Deklination} \\ \hline
18 & $11^{u}\,22^{m}\,16^{s}$ & $359^{\circ}\ 57^{\prime}\ 26^{\prime\prime}$ & $2^{\circ}\ 58^{\prime}\ 3^{\prime\prime}$ \\
21 & $10\ 24\ 52$ & $359\ 28\ 6$ & $3\ 37\ 59$ \\
24 & $10\ 1\ 2$ & $358\ 57\ 53$ & $4\ 18\ 6$ \\
25 & $8\ 44\ 25$ & $358\ 48\ 12$ & $4\ 30\ 44$ \\
27 & $10\ 20\ 29$ & $358\ 27\ 20$ & $4\ 57\ 47$ \\
28 & $8\ 29\ 4$ & $358\ 18\ 20$ & $5\ 10\ 22$ \\
\end{tabular}\endgroup
\end{center}

Er schreibt dazu: „Die ersten drei Beobachtungen wurden mit einem schlechten und besonders schlecht montierten Achromaten gemacht und verdienen daher wenig Vertrauen. Die folgenden dagegen wurden mit einem sehr guten Spiegelteleskop gemacht. Sie werden daher besser sein, wenigstens so gut, wie es die Ringmikrometermethode und meine Sehschärfe zulassen.“

Wenige Tage nach diesem Schreiben, schon am 30. September, erhielt ich die nähere Bestätigung der Elemente dieser Planetenbahn. „Ich schicke Ihnen hier“, schreibt Dr. \textsc{Gauss}, „neue und verbesserte Elemente. Ich gebe mich der Hoffnung hin, dass sie schon eine annähernde Bestimmung der wahren Elemente liefern können, und wage es daher, sie als die \textit{I. Elemente} anzukündigen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\endgroup
\end{center}

Mit diesen neuen Elementen verglich Dr. \textsc{Gauss} nun sämtliche Beobachtungen aus Seeberg, Bremen und Braunschweig. Die Differenzen sind nicht größer als die bei Ringmikrometern möglichen Fehler, die zum Teil auch auf die Vergleichssterne zurückgehen könnten.

\begin{center}
\textit{Seeberger Beobachtungen:}
\end{center}

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

Auch Dr. \textsc{Olbers} war so freundlich, uns seine weiteren Beobachtungen des merkwürdigen Fremdlings mitzuteilen:

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup
\end{center}

Dr. \textsc{Olbers} schreibt dazu: „Diese Beobachtungen bedürfen noch einer kleinen Korrektur, da alle Vergleiche bis auf einen mit lichtschwachen Sternen aus der \textit{Hist. cél.} vorgenommen werden mussten. Da die Beobachtung von \textsc{Harding} und meine wahrscheinlich die ersten sind, die man an diesem neuen Planeten angestellt hat, wäre es sehr zu wünschen, dass Sie so freundlich wären, diese lichtschwachen Sterne von \textsc{La Lande} genauer zu bestimmen. Es sind folgende Sterne:

\Needspace{11\baselineskip}
\begin{center}\fontsize{9}{11}\selectfont
\begin{tabular}{l}
S. 119 Hist. cél.\\
Größe $8$\quad dritter Faden $0^u\ 8^m\ 53^s5$\\
\quad (soll sein $0^u\ 7^m\ 53^s5$)\quad Zenitdistanz $49^{\circ}\ 20^{\prime}\ 6^{\prime\prime}$
\end{tabular}
\[
\text{S. 131 Hist. cél.}\left\{\begin{array}{lll}
8\ \text{—}&\text{mittlerer Faden}\ 0\ 3\ 40.5&\text{— —}\ 49\ 59\ 0\\
8\ \text{—}&\text{— —}\ 0\ 4\ 26.0&\text{— —}\ 50\ 15\ 12
\end{array}\right.
\]
\end{center}
\par
\SourceLeaf{258}%
\indent Auch ich habe diese drei Sterne so genau wie möglich bestimmt. Hier folgen ihre mittleren Positionen für den Anfang des Jahres 1804:

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r|r|r}
Größe & \shortstack{Mittlere gerade\\Aufsteigung\\1804} & \shortstack{Jährliche\\Änderung} & \shortstack{Mittlere südliche\\Deklination\\1804} & \shortstack{Jährliche\\Änderung} \\ \hline
$8$ & $1^{\circ}\ 0^{\prime}\ 24^{\prime\prime}0$ & $+46^{\prime\prime}0$ & $1^{\circ}\ 7^{\prime}\ 19^{\prime\prime}6$ & $-20^{\prime\prime}0$ \\
$8$ & $1\ 11\ 52.7$ & $+46.0$ & $1\ 23\ 30.9$ & $-20.0$ \\
$8$ & $2\ 0\ 20.9$ & $+46.0$ & $0\ 28\ 15.7$ & $-20.0$ \\
\end{tabular}\endgroup
\end{center}

In der Geschichte der Astronomie aller Zeiten und Nationen ist es beispiellos und zeugt von der glänzenden Epoche der heutigen Sternkunde in Deutschland, dass ein Planet vorhergesagt wurde und innerhalb von nur drei Wochen entdeckt und beobachtet, seine Bahn berechnet und sein künftiger Lauf vorgezeichnet wurde. All dies geschah jedoch durch die vereinten Kräfte von vier deutschen Astronomen, die das alles schon geleistet hatten, ehe die Nachricht von der Existenz dieses neuen Weltkörpers unsere eifersüchtigen Nachbarn erreicht hatte.

Zum Schluss folgt also eine Ephemeride des künftigen geozentrischen Laufs dieses neuen Planeten, die Dr. \textsc{Gauss} nach seinen obigen I. Elementen berechnet hat. So großer Verbesserungen diese Elemente auch noch bedürfen mögen, hofft Dr. \textsc{Gauss} doch zuversichtlich, dass sie diesen Lauf mehrere Wochen lang genau darstellen werden. Daher wird die folgende Ephemeride den weiter entfernten Astronomen sehr willkommen sein, die diesen neuen Himmelsgast noch nicht gefunden haben. Die Zeitpunkte sind für Mitternacht in Seeberg berechnet.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r}
\shortstack{Mitternacht\\auf dem Seeberg} & \shortstack{Gerade Aufsteigung\\des neuen\\Planeten} & \shortstack{Südliche Deklination\\des neuen\\Planeten.} \\ \hline
5. Sept. & $1^{\circ}\ 52^{\prime}$ & $0^{\circ}\ 12^{\prime}$ \\
12 & $0\ 54$ & $1\ 39$ \\
19 & $359\ 47$ & $3\ 12$ \\
26 & $358\ 36$ & $4\ 55$ \\
30 & $357\ 56$ & $5\ 39$ \\
3. Okt. & $357\ 27$ & $6\ 17$ \\
6 & $357\ 0$ & $6\ 54$ \\
9 & $356\ 35$ & $7\ 29$ \\
12 & $356\ 12$ & $8\ 2$ \\
15 & $355\ 51$ & $8\ 33$ \\
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{r|r|r}
\shortstack{Mitternacht\\auf dem Seeberg} & \shortstack{Gerade Aufsteigung\\des neuen\\Planeten} & \shortstack{Südliche Deklination\\des neuen\\Planeten} \\ \hline
18. Okt. & $355^{\circ}\ 35^{\prime}$ & $9^{\circ}\ 1^{\prime}$ \\
21 & $355\ 21$ & $9\ 27$ \\
24 & $355\ 11$ & $9\ 50$ \\
27 & $355\ 4$ & $10\ 11$ \\
30 & $355\ 2$ & $10\ 28$ \\
2. Nov. & $355\ 4$ & $10\ 42$ \\
5 & $355\ 10$ & $10\ 54$ \\
8 & $355\ 20$ & $11\ 3$ \\
11 & $355\ 34$ & $11\ 8$ \\
14 & $355\ 53$ & $11\ 13$ \\
\end{tabular}\endgroup
\end{center}

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Einige Nachrichten über den neuen Planeten. Oktober 1804}{de-nachrichten1804}
\linespread{0.94}\selectfont
\clearpage
\fancyhead[L]{\small JUNO. ENTDECKUNG.}
\hypertarget{native-258-lower}{}
\begin{center}
EINIGE NACHRICHTEN ÜBER DEN NEUEN PLANETEN.

\rule{0.75\linewidth}{0.4pt}

Braunschweigisches Magazin. Stück 40. 1804, 6. Oktober.

\rule{0.75\linewidth}{0.4pt}
\end{center}

Die kürzlich in \emph{Lilienthal} gemachte Entdeckung eines neuen beweglichen Sterns, über die bereits einige Zeitungsberichte erschienen sind, hat die öffentliche Neugier so sehr geweckt, dass Menschen, denen der Fortschritt der Wissenschaften am Herzen liegt, einige genauere Nachrichten über diese bemerkenswerte Entdeckung wahrscheinlich begrüßen werden. Das gilt umso mehr, als sich
\SourceLeaf{259}
jetzt, nachdem der Lauf des Sterns seit drei Wochen beobachtet wird, schon recht zuverlässige Schlüsse über seine wahre Bahn ziehen lassen. Die meisten Leser dieser Blätter würden diese Ergebnisse sonst erst viel später zu Gesicht bekommen.

Herr \textsc{Harding}, Mitarbeiter des berühmten Justizrats \textsc{Schröter} in Lilienthal, arbeitete bereits seit einem halben Jahr an einem astronomischen Atlas eigener Art. Er soll nur die Teile des Fixsternhimmels umfassen, in denen die beiden neu entdeckten Planeten \emph{Ceres} und \emph{Pallas} sichtbar sein können. Zum Auffinden und Beobachten dieser kleinen Himmelskörper sind sehr detaillierte Sternkarten unbedingt nötig, die wenigstens bis zur achten Größe hinab alle Sterne vollständig enthalten. Sämtliche bisher vorhandenen Himmelskarten reichen dazu bei Weitem nicht aus. Das Vorhaben von Herrn \textsc{Harding} verdient daher große Anerkennung. Von der großen Sorgfalt und dem unermüdlichen Fleiß, mit denen er es ausführt, zeugen einige ausgezeichnete Detailkarten, die er bereits für Herrn von \textsc{Zach}s Monatliche Correspondenz geliefert hat. Herr \textsc{Harding} stützt sich dabei hauptsächlich auf die Histoire céleste française von \textsc{Lalande}, ein unschätzbares Werk. Es enthält die innerhalb von 10 Jahren an der Sternwarte der Militärschule in Paris hauptsächlich von \textsc{Lalande}s Neffen \textsc{Michel Lefrançais Lalande} gemachten Beobachtungen von 50000 Fixsternen. Alle Sterne daraus, die in die von Herrn \textsc{Harding} bearbeiteten Zonen fallen, trägt er in seine Karten ein. Jeden einzelnen sucht er aber vorher selbst am Himmel auf, um sich zu vergewissern, dass er wirklich vorhanden ist, und um etwaige Beobachtungs-, Schreib- und Druckfehler zu berichtigen, die bei einer so gewaltigen Arbeit unvermeidlich sind. Damit begnügt sich Herr \textsc{Harding} noch nicht. Wo er weitere lichtschwächere Fixsterne bis wenigstens zur achten Größe findet, die in der Histoire céleste fehlen, bestimmt er sie selbst und trägt sie in seinen Karten nach. Solche Sterne gibt es noch in großer Zahl.

Gerade bei einer solchen Durchmusterung einer Himmelsgegend stieß Herr \textsc{Harding} am 1. September im Sternbild der Fische auf einen Stern achter Größe, der in der Histoire céleste fehlt. Weil das unzählige Male vorkommt, schöpfte er keinen Verdacht und trug ihn vorläufig allein nach Augenmaß als Fixstern in seine Karten ein. Als er jedoch drei Tage später wieder nachsah, stand an jener Stelle kein Stern mehr. In der Nähe, etwa einen halben Grad südwestlich davon, zeigte sich dagegen ein ganz ähnlicher Stern an einer Stelle, an der er sich nicht erinnerte, am 1. September einen Stern gesehen zu haben. Das erregte starken Verdacht, ließ aber noch keinen sicheren Schluss zu, weil es vielleicht nur an einer bei lichtschwachen Fixsternen sehr gewöhnlichen Helligkeitsänderung oder an einem Irrtum lag. Am 5. September schließlich waren beide bisherigen Stellen leer, während an einer Stelle in entsprechendem Abstand nach Südwesten ein Stern stand. Herr \textsc{Harding} konnte nun nicht mehr daran zweifeln, dass die an den drei Abenden wahrgenommenen Sterne ein und derselbe waren. Er nahm daher eine regelrechte Beobachtung des entdeckten beweglichen Sterns vor und setzte seine Beobachtungen an den folgenden Abenden fort. Sie bestätigten eine ganz regelmäßige rückläufige Bewegung, die den Stern zugleich nach Süden führte. Er unterrichtete auswärtige Astronomen von seiner wichtigen Entdeckung.

Ich erhielt die Nachricht am 11., als der Himmel hier am Abend ganz bedeckt war. Am 12. dagegen war es sehr klar. Ich fand \textsc{Harding}s Stern sofort und bestimmte seinen Ort durch eine gute Beobachtung. Seitdem konnte ich ihn bis heute (30. Sept.) noch an elf verschiedenen Abenden beobachten, zuletzt am 28. Seine Bewegung ist noch immer rückläufig und nach Süden gerichtet. Der bisherige Bogen kommt einer geraden Linie so nahe, dass die Krümmung kaum zu bemerken ist, doch die Geschwindigkeit hat merklich zugenommen. Diese Erscheinungen vertragen sich sehr gut mit der Annahme, dass dieser Himmelskörper wirklich eine Planetenbahn beschreibt. So allgemein betrachtet, lassen sie natürlich zunächst nur Vermutungen zu. Gewissheit kann uns nur eine
\SourceLeaf{260}
Rechnung geben, die mit so viel Genauigkeit und Vorsicht durchgeführt wird, wie eine so heikle und schwierige Untersuchung erfordert.

Im Aussehen ähnelt dieser Stern Ceres und Pallas sehr, ist aber noch etwas heller als sie. Nach meiner Schätzung entspricht seine Helligkeit ungefähr der eines Fixsterns $7^{ter}$ bis $8^{ter}$ Größe. Selbst am 18. September, als der fast volle Mond nicht weit von ihm entfernt stand, konnte ich ihn mit einem Spiegelteleskop von \textsc{Short} ohne die geringste Anstrengung sehen und beobachten. Bei diesem Stern zeigt sich nicht die geringste Spur eines Nebels, wie er bei Kometen vorkommt, auch mit den großen Lilienthaler Instrumenten nicht.

Von den anderen auswärtigen Astronomen, die diesen Stern bereits beobachten, kenne ich bisher nur Herrn Dr. \textsc{Olbers}, Herrn von \textsc{Zach} und Herrn Prof. \textsc{Bode}. Der erste begann mit den Beobachtungen am 7., Herr von \textsc{Zach} am 13. und Herr \textsc{Bode} am 21. Da der Stern aber noch mindestens bis Januar 1805 sichtbar bleiben wird, hoffe ich zuversichtlich, dass er noch an allen europäischen Sternwarten beobachtet werden kann. So kurze Zeit dieser bemerkenswerte Himmelskörper auch bisher beobachtet worden ist, habe ich doch schon versucht, vorwiegend anhand meiner eigenen Beobachtungen eine erste annähernde Bestimmung der Hauptdimensionen seiner wahren Bahn vorzunehmen. Das befriedigt zum Teil und fürs Erste die ganz natürliche allgemeine Wissbegier. Einen wesentlicheren Nutzen hat eine solche Arbeit aber dadurch, dass sie uns in die Lage versetzt, den Lauf des Sterns schon für einige Zeit \emph{voraus}zusagen. So können wir weiter entfernten Astronomen, die die Nachrichten über den bereits zurückgelegten Weg womöglich erst so spät erhalten, dass sie den Stern damit nicht mehr unmittelbar auffinden können, ungefähr zeigen, wo sie ihn suchen müssen, und ihnen vielleicht eine vergebliche Suche ersparen.

Das bemerkenswerte Ergebnis dieser Untersuchung war, dass \textsc{Harding}s Stern ebenso wie Ceres und Pallas eine Planetenbahn zwischen Mars und Jupiter beschreibt. Die Umlaufzeit und die mittlere Entfernung von der Sonne sind fast (oder ganz) genau dieselben wie bei diesen beiden. Die Exzentrizität ist noch etwas größer als bei Pallas, die Bahnneigung dagegen viel kleiner als bei Pallas und nur wenig größer als bei Ceres. Es ergaben sich eine Umlaufzeit von 1662 Tagen, eine mittlere Entfernung von 2.746, eine Exzentrizität von 0.287, eine Bahnneigung von 13 Grad 35 Minuten, eine Länge des Aphels von 239 Grad 14 Min., eine Länge des aufsteigenden Knotens von 171 Grad 16 Min. Die mittlere Länge in der Bahn betrug am 5. Sept. zu Mittag im Meridian der Sternwarte Seeberg 20 Grad 39 Min.

Nach diesen Ergebnissen kann es jetzt schon als ausgemacht gelten, dass \textsc{Harding}s Stern ebenso wie die anderen Planeten seine regelmäßigen Zeiten der Sichtbarkeit und Unsichtbarkeit haben und von nun an ein ständiger Gegenstand unserer Beobachtungen sein wird. Ihm gebührt daher mit vollem Recht der Rang eines Planeten. Herr \textsc{Harding} hat deshalb bereits den Namen \emph{Juno} für ihn vorgeschlagen, um ihn den älteren Planeten gleichzustellen. Zweifellos werden alle Astronomen das Recht des Entdeckers achten und seiner Namenswahl zustimmen. Als Zeichen der Juno ist ihr Zepter mit einem Stern vorgeschlagen worden.

Juno steht jetzt innerhalb des gut erkennbaren Vierecks, das die vier Sterne in den Fischen bilden, die in \textsc{Flamsteeds} Verzeichnis mit 27, 29, 30, 33 bezeichnet sind. Wer gute Augen hat, sieht diese Sterne bei klarem Himmel ohne Fernrohr. Juno wird ihre Bewegung noch einige Zeit in der bisherigen Richtung fortsetzen, aber mit schon jetzt wieder abnehmender Geschwindigkeit. In der zweiten Oktoberhälfte wird die Krümmung des Wegs nach Südosten immer deutlicher. Etwa am 30. Oktober geht die rückläufige Bewegung in eine rechtläufige über, und etwa am 17. November, wenn Juno eine südliche Deklination von $11\frac{1}{4}$ Grad erreicht haben wird, beginnt diese wieder abzunehmen, und der Weg biegt wieder nach Norden ab.

\SourceLeaf{261}
Vielleicht gibt es unter den Lesern dieser Blätter den einen oder anderen, der über geeignete Instrumente und genügend Geschick verfügt, um zu versuchen, diesen neuen Planeten aufzuspüren und ihn auf seinem Lauf zu verfolgen. Deshalb füge ich noch die genauen Angaben sowohl zu seinen bisherigen als auch zu seinen künftigen Positionen hinzu, jene nur von Woche zu Woche, diese von 3 zu 3 Tagen. Alle Angaben gelten für Mitternacht. [Diese Ephemeride ist ein Auszug aus der oben auf S. 253 abgedruckten.]
\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Juno. Zweite Elemente. November 1804}{de-juno180411}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-261-lower}{}
\begin{center}
JUNO.

\rule{0.75\linewidth}{0.4pt}

Monatliche Correspondenz. Band X. S. 463–471. November 1804.

\rule{0.75\linewidth}{0.4pt}
\end{center}

\noindent—\quad—\quad—\par
Dr. \textsc{Gauss} bat uns, die Position eines Sterns zu bestimmen, der am 28. Sept. sehr nahe bei \emph{Juno} stand und mit dem er sie verglichen hatte. Aus dem Mittelwert der Beobachtungen an fünf Tagen erhielten wir die folgende Position dieses Sterns, die auch anderen Beobachtern nützlich sein kann.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r}
Größe & \shortstack{Mittlere Rektaszension\\1804} & \shortstack{Jährliche\\Änderung} & \shortstack{Mittlere südliche\\Deklination\\1804} & \shortstack{Jährliche\\Änderung}\\ \hline
8 & $358^{\circ}\ 19^{\prime}\ 34^{\prime\prime}42$ & $+46^{\prime\prime}1$ & $5^{\circ}\ 13^{\prime}\ 57^{\prime\prime}27$ & $-20^{\prime\prime}0$ \\
\end{tabular}\endgroup
\end{center}

Unermüdlich setzt Dr. \textsc{Gauss} die beschwerliche und mühevolle Arbeit fort, die Elemente der Bahn dieses neuen Planeten zu verbessern. „Seit meinem letzten Brief“, (schreibt dieser große Rechner) „habe ich unsere \emph{Juno} weiterhin fleißig beobachtet. Für die Elemente verwende ich meine eigenen Beobachtungen aber nicht mehr, da Ihre Beobachtungen, die Sie mir freundlicherweise mitgeteilt haben, schon einen beträchtlichen Bogen zu umfassen beginnen. Inzwischen habe ich bei einer erneuten Verbesserung der Juno-Bahn vergeblich versucht, die mittlere Bewegung von Ceres und Pallas auch für Juno hypothetisch zugrunde zu legen. Darauf habe ich die Elemente ein zweites Mal und unabhängig von Hypothesen bestimmt. Dabei ergaben sich folgende Werte.“

\begin{center}
\emph{II\textsuperscript{te} Elemente der Juno.}
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoche 1804, 30. Sept., um $0^{\mathrm u}$ mittlerer Zeit  &  \\
\quad in Seeberg . . . . . . . . . & $21^{\circ}\ 17^{\prime}\ 47^{\prime\prime}$ \\
Tägliche mittlere Bewegung . . . . & $836^{\prime\prime}89$ \\
Aphel . . . . . . . . . & $231^{\circ}\ 38^{\prime}\ 1^{\prime\prime}$ \\
Exzentrizität . . . . . . . . . & $0.254964$ \\
Logarithmus der Halbachse . . . . . & $0.4182255$ \\
Knoten . . . . . . . . . . . & $170^{\circ}\ 46^{\prime}\ 41^{\prime\prime}$ \\
Neigung der Bahn . . . . . . . & $12^{\circ}\ 19^{\prime}\ 43^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}

„Wenn sich in meine Rechnungen keine Fehler eingeschlichen haben, kann es schon als ziemlich sicher gelten, dass Junos mittlere Bewegung der von Ceres und Pallas \emph{nicht gleich} ist. Sie ist \emph{beträchtlich größer}, und folglich sind die Umlaufzeit und die mittlere Entfernung von der Sonne kleiner. Die weiteren Beobachtungen werden uns sehr bald Gewissheit darüber geben.“

Anfangs schien es, als würde Dr. \textsc{Gauss} auch für \emph{Juno} dieselbe Umlaufzeit wie für Ceres und Pallas finden. Das hätte der Hypothese von Dr. \textsc{Olbers} über die Entstehung dieses kleinen Plane%
\SourceLeaf{262}%
ten sehr widersprochen. Setzt man nämlich voraus, dass all diese kleinen Planeten vielleicht nur Trümmer und Bruchstücke eines zerstörten größeren Planeten sind, so lässt sich zwar zeigen, dass die Umlaufzeiten dieser kleinen Trümmer nicht \emph{sehr verschieden} sein können. Dennoch war es sehr unwahrscheinlich, dass alle Stücke des zersprengten Planeten genau dieselbe Geschwindigkeit erhalten haben sollten. Nun findet unser vortrefflicher \textsc{Gauss}, wie wir oben gesehen haben, dass die mittlere Bewegung von \emph{Juno} viel rascher ist als die von Ceres und Pallas.

Dr. \textsc{Olbers} äußert sich dazu folgendermaßen. „Die gesamte Lage der Juno-Bahn ist mit meiner Hypothese vereinbar (die ich übrigens weiterhin nur als Hypothese vorbringen will). Ihre Knoten mit der Ceres-Bahn liegen jetzt etwa 24 Grad vom Knoten der Pallas-Bahn entfernt. Bei den schon so unterschiedlichen Neigungen dieser Bahnen müssen sich die Knoten durch die Anziehungskraft des Jupiter aber ungleichförmig verschieben. Jetzt liegt die Juno-Bahn beim absteigenden Knoten auf der Ceres-Bahn, wo die Pallas-Bahn dieser so nahe kommt, weit innerhalb der Ceres-Bahn. Die Aphelien aller dieser Bahnen bewegen sich ganz anders als die Knoten. Die Lagen der Apsidenlinien gegenüber den Knoten verändern sich also ständig. Da diese Bahnen fast gleich große Achsen, aber sehr unterschiedliche Exzentrizitäten haben, folgt daraus, dass sie sich zu bestimmten Zeiten tatsächlich schneiden werden und sich auch in der Vergangenheit tatsächlich geschnitten haben. Nehme ich zum Beispiel die von \textsc{Oriani} bestimmte jährliche Verschiebung der Aphelien an, für Pallas $106^{\prime\prime}1$ und für Ceres $120^{\prime\prime}9$, und setze ich voraus, dass die Knoten gegenüber den Fixsternen ruhen und die Neigungen unveränderlich sind, so folgt, dass sich die Bahnen von Ceres und Pallas beim absteigenden Knoten von Pallas auf der Ceres-Bahn vor 7463 Jahren tatsächlich geschnitten haben und nach 282 Jahren wieder schneiden werden. Beim aufsteigenden Knoten wird ein solcher Schnitt in 925 Jahren eintreten. Wie jetzt die Pallas-Bahn an beiden Knoten innerhalb der Ceres-Bahn liegt, wird nach 1000 Jahren die Ceres-Bahn innerhalb der Pallas-Bahn liegen. Diese Überlegungen können jedoch erst dann zu einem entscheidenden Ergebnis führen, wenn die Störungen aller drei Bahnen vollständig ausgearbeitet sind.“

\Needspace{24\baselineskip}
Bis das geschehen kann, verbessert Dr. \textsc{Gauss} weiterhin die elliptischen Elemente der Bahn und vergleicht sie mit den besten Meridianbeobachtungen. Es folgt ein solcher Vergleich aller dieser Beobachtungen mit seinen zweiten Elementen der \emph{Juno}.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r|r|l}
 & \multicolumn{2}{c|}{Berechnete} & \multicolumn{2}{c|}{Differenz} & \\ 1804 & \shortstack{Rektaszension} & \shortstack{Südliche\\Deklination} & \shortstack{in der\\Rektaszension} & \shortstack{in der\\Deklination} & Beobachter \\ \hline
13. Sept. & $0^{\circ}\ 44^{\prime}\ 56^{\prime\prime}0$ & $1^{\circ}\ 52^{\prime}\ 37^{\prime\prime}6$ & $-0^{\prime\prime}4$ & $+0^{\prime\prime}6$ & von Zach \\
14 & $0\ 35\ 42.9$ & $2\ 5\ 40.3$ & $+1.9$ & $+4.8$ & — \\
15 & $0\ 26\ 19.8$ & $2\ 18\ 48.6$ & $-0.2$ & $+10.1$ & — \\
17 & $0\ 7\ 8.0$ & $2\ 45\ 18.8$ & $-0.1$ & $-5.7$ & — \\
18 & $359\ 57\ 20.9$ & $2\ 58\ 38.7$ & $+0.4$ & $+7.8$ & — \\
20 & $359\ 37\ 39.0$ & $3\ 25\ 24.7$ & $.\ .\ .\ .$ & $+21.2$ & — \\
23 & $359\ 7\ 17.4$ & $4\ 5\ 36.5$ & $+2.5$ & $+2.0$ & — \\
23 & $359\ 7\ 3.3$ & $4\ 5\ 55.0$ & $+3.3$ & $+8.0$ & Dr. Burckhardt \\
25 & $358\ 46\ 45.8$ & $4\ 32\ 41.4$ & $-2.2$ & $+13.2$ & Dr. Maskelyne \\
27 & $358\ 26\ 56.9$ & $4\ 58\ 43.7$ & $-3.7$ & $-12.8$ & von Zach \\
28 & $358\ 16\ 58.7$ & $5\ 11\ 49.3$ & $-7.9$ & $+5.5$ & — \\
29 & $358\ 6\ 48.0$ & $5\ 25\ 11.7$ & $-4.3$ & $+15.0$ & Dr. Maskelyne \\
30 & $357\ 57\ 18.2$ & $5\ 37\ 50.4$ & $-8.5$ & $+6.7$ & von Zach \\
2. Okt. & $357\ 38\ 6.4$ & $6\ 2\ 59.7$ & $-9.6$ & $+0.2$ & — \\
4 & $357\ 19\ 34.8$ & $6\ 27\ 40.2$ & $-4.7$ & $+1.5$ & — \\
5 & $357\ 10\ 37.3$ & $6\ 39\ 43.7$ & $-4.2$ & $+3.8$ & — \\
6 & $357\ 1\ 52.8$ & $6\ 51\ 35.6$ & $-3.5$ & $+3.3$ & — \\
\end{tabular}\endgroup
\end{center}

\SourceLeaf{263}
\indent Nach denselben Elementen hat Dr. \textsc{Gauss} ferner für Mitternacht in Seeberg die folgende Ephemeride des künftigen Laufs der \emph{Juno} berechnet. [Vom 15. Okt. bis zum 2. Dez. enthält sie Rektaszension und Deklination.]

Etwa am 18. Dezember kommen sich Juno und Ceres geozentrisch nahe.

\noindent—\quad—\quad—\par

\hfill[\textsc{von Zach.}]

\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Beobachtete Sternbedeckung. November 1804}{de-occultation1804}
\Needspace{10\baselineskip}
\begin{center}
BEOBACHTETE STERNBEDECKUNG.
\end{center}

\begin{center}
\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band X. S. 481. November 1804.

\rule{0.6\linewidth}{0.4pt}
\end{center}

In Braunschweig beobachtete Dr. \textsc{Gauss} am 16. Oktober 1804 die Bedeckung von $\lambda$ in den Fischen.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{llrll}
Eintritt & um & $10^{\mathrm u}\ 31^{\mathrm m}\ 16^{\mathrm s}7$ & mittlere & Zeit \\
Austritt & „ & $11\ 40\ 48.0$ & „ & „ \\
\end{tabular}\endgroup
\end{center}
\clearpage
\endgroup
%
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Juno. Dritte Elemente. Dezember 1804}{de-juno180412}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-263-lower}{}
\begin{center}
JUNO.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band X. S. 552–555. Dezember 1804.

\rule{0.6\linewidth}{0.4pt}
\end{center}

\noindent—\quad—\quad—\par

Leider war der Himmel hier seit dem 6. November ständig bedeckt. Deshalb konnten wir Juno nicht weiter beobachten und Dr. \textsc{Gauss} keine neuen Daten liefern, mit denen er seine bereits berechneten Elemente hätte verbessern können. Doch die beiden Beobachtungen vom 20. und 21. Okt., die wir ihm mitteilten und die um $1\frac{1}{2}$ Minuten von seinen II. Elementen abwichen, reichten aus, um diesen ebenso unermüdlichen wie scharfsinnigen Astronomen zu veranlassen, sofort neue III. Elemente für Juno zu berechnen. Er schickte sie uns mit folgenden Bemerkungen. „Seit meinem letzten Brief habe ich die folgenden neuen III. Elemente berechnet. Dabei halfen mir Ihre Beobachtungen der Juno vom 20. und 21. Okt., die Sie mir freundlicherweise mitgeteilt hatten und die bereits um $1\frac{1}{2}$ Minuten von den zweiten Elementen abwichen.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

„Ich habe diese Elemente mit sämtlichen Ihrer Beobachtungen verglichen und folgende Übereinstimmung gefunden.
\SourceLeaf{264}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Dr. \textsc{Maskelyne} war so freundlich, mir noch die folgenden drei Beobachtungen mitzuteilen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Die III. Elemente stimmen mit diesen und den früheren Beobachtungen wie folgt überein.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Nach den III. Elementen ergibt sich für den künftigen Lauf der \emph{Juno} Folgendes. [Vom 2. Nov. 1804 bis zum 4. Jan. 1805 in Abständen von drei Tagen, Rektaszension, Deklination und Helligkeit.]

„Als Einheit wurde die Helligkeit gewählt, die der Planet in der Entfernung 1 von der Sonne und von der Erde hätte. Auf derselben Skala betrug sie

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

„Es wird interessant sein zu sehen, wie lange \emph{Juno} diesmal sichtbar bleibt. Bei der nächsten Opposition Anfang März 1806 im Sternbild Löwe erreicht sie nur ein Viertel ihrer größten Helligkeit in diesem Jahr. Für den 31. Dezember 1805 ergibt sich für mich folgende Position
\SourceLeaf{265}
\begin{center}
Rekt. $176^{\circ}\ 45^{\prime}$\quad Südl. Dekl. $2^{\circ}\ 44^{\prime}$\quad Helligkeit $0.0284$.
\end{center}

\Needspace{17\baselineskip}
\indent Hier sind sämtliche Beobachtungen, die wir erhalten konnten.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1804 & \shortstack{Mittlere Zeit\\auf dem\\Seeberg} & \shortstack{Scheinbare\\Rektaszension\\der $\Juno$} & \shortstack{Scheinbare südliche\\Deklination\\der $\Juno$}\\ \hline
23. Okt. & $9^{\mathrm u}\ 33^{\mathrm m}\ 4^{\mathrm s}338$ & $355^{\circ}\ 19^{\prime}\ 23^{\prime\prime}69$ & $9^{\circ}\ 35^{\prime}\ 53^{\prime\prime}6$ \\
24 & $9\ 28\ 57.709$ & $355\ 16\ 42.51$ & $.\ .\ .\ .$ \\
30 & $9\ 4\ 54.644$ & $355\ 9\ 47.25$ & $10\ 18\ 43.8$ \\
5. Nov. & $8\ 41\ 56.099$ & $355\ 19\ 2.57$ & $.\ .\ .\ .$ \\
18 & $7\ 55\ 51.375$ & $356\ 34\ 46.58$ & $10\ 58\ 16.2$ \\
\end{tabular}\endgroup
\end{center}

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Juno. Vierte Elemente. Februar 1805}{de-juno180502}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-265-lower}{}
\begin{center}
JUNO.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band XI. S. 184–193. Februar 1805.

\rule{0.6\linewidth}{0.4pt}
\end{center}

—\quad—\quad—

Wie immer lieferte auch diesmal Dr. \textsc{Gauss}, der mit ausdauerndem Fleiß weiterarbeitet, die interessantesten und wichtigsten Beiträge. Deshalb beginnen wir auch hier unseren Bericht über die neuesten Beobachtungen und Berechnungen zur Juno mit seinen Beiträgen. Im November 1804 hatte dieser Astronom vergeblich darauf gewartet, dass man ihm gute Meridianbeobachtungen der Juno mitteilt, mit deren Hilfe er ihre Elemente weiter verbessern könnte. Da er jedoch bis zum Dezember keine erhielt und die nach den dritten Elementen berechneten Positionen um einige Minuten von den beobachteten abwichen, stützte er die folgenden IV. Elemente auf mehrere Beobachtungen der Juno, die er teils selbst am Kreismikrometer vorgenommen, teils von Dr. \textsc{Olbers} erhalten hatte.

\begin{center}
\emph{IV. Elemente der Junobahn.}
\end{center}

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoche 1805 . . . . . . . . . & $42^{\circ}\ 41^{\prime}\ 34^{\prime\prime}$ \\
Aphel . . . . . . . . . & $233\ 23\ 47$ \\
Aufsteigender Knoten . . . . . . & $171\ 4\ 12$ \\
Neigung . . . . . . . . . . . & $13\ 4\ 9$ \\
Tägliche Bewegung . . . . . . . . & $812^{\prime\prime}091$ \\
Logarithmus der Halbachse . . . . & $0.426935$ \\
Exzentrizität . . . . . . . . . . & $0.256841$ \\
\end{tabular}\endgroup
\end{center}

\indent Aus diesen Elementen berechnete Dr. \textsc{Gauss} ihren geozentrischen Lauf für Dezember 1804 sowie Januar und Februar 1805. Die Ephemeride für den mittleren Monat haben wir schon im vorigen Heft mitgeteilt. Daher folgen hier nur die Ephemeriden für Dezember und Februar [Diese Ephemeriden sind in diesem Werk nicht abgedruckt.] —\quad—\quad—

Dr. \textsc{Gauss} machte im Dezember und Januar die folgenden drei Beobachtungen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{l|r|r|r}
& Mittlere Zeit & Rekt. $\Juno$ & \shortstack{Declinatio\\australis}\\ \hline
1804, 29. Dezember & $6^{\mathrm u}\ 53^{\mathrm m}\ 43^{\mathrm s}$ & $7^{\circ}\ 23^{\prime}\ 11^{\prime\prime}$ & $7^{\circ}\ 28^{\prime}\ 2^{\prime\prime}$ \\
30 & $6\ 19\ 50$ & $7\ 44\ 5$ & $7\ 19\ 57$ \\
1805, 5. Januar & $5\ 6\ 57.5$ & $9\ 59\ 42$ & $6\ 30\ 56$ \\
\end{tabular}\endgroup
\end{center}
\par\Needspace{11\baselineskip}
\SourceLeaf{266}\par
\indent Er schrieb uns dazu, dass ihm die letzte Beobachtung für sich genommen zwar gut erscheine. Der Vergleich mit einem Stern aus der Histoire céleste mache sie jedoch sehr zweifelhaft. Am 5. Januar verglich Dr. \textsc{Gauss} Juno achtmal mit dem Stern achter Größe. Seine Position ist in der Histoire céleste auf S. 135 wie folgt angegeben.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|r|r}
& Rekt. & Zenitdistanz\\ \hline
8 & $0^{\mathrm u}\ 40^{\mathrm m}\ 14^{\mathrm s}$ & $55^{\circ}\ 19^{\prime}\ 15^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}

\noindent Doch schon nach bloßem Augenmaß schien ihm dieser Stern mit drei anderen, die über ihm standen, eine andere rhomboidale Figur zu bilden, als sich aus den Angaben in der Histoire céleste ergab. Da Dr. \textsc{Gauss} die Position dieses Sterns genauer bestimmt haben wollte, nutzten wir dazu den ersten klaren Abend. Seine Vermutung bestätigte sich vollständig. Wir erhielten als südliche Deklination nicht $6^{\circ}\,28^{\prime}$, sondern $6^{\circ}\,23^{\prime}\,9^{\prime\prime}$. Danach würde die am 5. Januar beobachtete Deklination der Juno $6^{\circ}\,25^{\prime}\,47^{\prime\prime}$ betragen. Aus den IV. Elementen ergeben sich diese Werte.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{l|r|r}
& Rekt. $\Juno$ & Deklination\\ \hline
1804, 30. Dezember & $7^{\circ}\ 44^{\prime}\ 14^{\prime\prime}$ & $7^{\circ}\ 20^{\prime}\ 16^{\prime\prime}$ \\
1805, 5. Januar & $9\ 59\ 44$ & $6\ 25\ 58$ \\
\end{tabular}\endgroup
\end{center}

\noindent Nach der letzten Reduktion stimmen die beobachteten Positionen mit diesen Werten sehr gut überein. Zu unserer Bestimmung der Position dieses zweifelhaften Sterns müssen wir jedoch anmerken, dass es bei seiner Kulmination noch so hell war, dass diese Beobachtungen kaum als völlig zuverlässig gelten können. —\quad—\quad—

[Mit diesen IV. Elementen berechnete \textsc{Gauss} den Zodiakus der Juno nach den oben auf \hyperlink{native-111}{S. 106} abgedruckten Vorschriften, Mon. Corr. Bd. XI, S. 225–228. März 1805.]

\hfill [\textsc{von Zach.}]

\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Ceres. Zehnte Elemente. März 1805}{de-ceres180503}
\clearpage
\fancyhead[L]{\small CERES.}
\begin{center}
CERES.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band XI. S. 283–292. März 1805.

\rule{0.6\linewidth}{0.4pt}
\end{center}

{\rightskip=0pt plus 1em
Auch die Zeit, in der Ceres sichtbar war, ist nun vorbei. Selbst mit größeren Äquatorialinstrumenten dürfte ihre Beobachtung schwierig sein, weil sie in beträchtlicher Entfernung vom Meridian stattfinden müsste. Wir müssen nun sechs bis sieben Monate darauf verzichten, diesen Wandelstern am Himmel zu verfolgen, und können nur darauf hinarbeiten, ihn bei seinem nächsten Erscheinen sofort wiederzufinden. Mit den von Dr. \textsc{Gauss} erneut verbesserten Elementen und der daraus berechneten Ephemeride wird das keine Schwierigkeiten bereiten, da man die Bahn der Ceres jetzt als sehr genau bestimmt ansehen kann. Wir geben hier noch alles an, was ihre künftige Beobachtung erleichtern kann.\par}

Die nach den IX. Elementen berechnete Ephemeride des geozentrischen Laufs der Ceres gab ihre Rektaszension im September und Oktober um neun Minuten zu klein und ihre Deklination um vier Minuten zu groß an. Deshalb zog Dr. \textsc{Gauss} die drei Oppositionen der Ceres in den Jahren 1802, 1803 und 1804 heran und stützte darauf die folgenden X. Elemente.
\SourceLeaf{267}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoche 1804, Seeberger Meridian . . . . . . . . & $312^{\circ}\ 1^{\prime}\ 33^{\prime\prime}5$ \\
Tägliche Bewegung . . . . . . . . . . . . . & $771^{\prime\prime}0524$ \\
Aphel . . . . . . . . . . . . . . . & $326^{\circ}\ 26^{\prime}\ 3^{\prime\prime}1$ \\
Exzentrizität . . . . . . . . . . . . . . . & $0.0784757$ \\
Logarithmus der Halbachse . . . . . . . . . & $0.04420004$ \\
$\AscendingNode$ 1804 . . . . . . . . . . . . . . . . . & $80^{\circ}\ 59^{\prime}\ 12^{\prime\prime}$ \\
Neigung . . . . . . . . . . . . . . . . . & $10\ 37\ 45$ \\
\end{tabular}\endgroup
\end{center}

\indent Aus diesen Elementen berechnete Dr. \textsc{Gauss} den geozentrischen Lauf dieses Planeten vom 28. Juli 1805 bis zum 24. Mai 1806 [und gibt die Rektaszension und die Deklination minutengenau an, den Abstand von der Erde auf drei Dezimalstellen und die Helligkeit auf fünf Dezimalstellen, jeweils um 12 Uhr Seeberger Zeit in Abständen von drei Tagen.]

—\quad—\quad—

Er [\textsc{Gauss}] schrieb uns dazu, dass \textsc{Bessel}, der durch seine Abhandlung über die Bahn des Kometen von 1607 (M. C. 1804, Bd. X, S. 425 f.) zu großem Ansehen gelangt war, ihm bei der Berechnung dieser Ephemeride half, indem er alle dafür nötigen Sonnenpositionen lieferte. Wer die Rechnungen kennt, die zur Bestimmung der Elemente eines Planeten und dann zur Ableitung jeder einzelnen Position daraus nötig sind, muss gewiss bewundern, wie ein einzelner Mann in so kurzer Zeit so viele mühsame Rechnungen vollenden konnte. —\quad—\quad—

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\pdfbookmark[1]{Pallas. Achte Elemente. April 1805}{de-pallas180504}
\clearpage
\fancyhead[L]{\small PALLAS.}
\hypertarget{native-267-lower}{}
\begin{center}
PALLAS.

\rule{0.5\linewidth}{0.4pt}

Monatliche Correspondenz. Band XI. S. 376–383. April 1805.

\rule{0.5\linewidth}{0.4pt}
\end{center}

\emph{Pallas} ließ sich zwar schon seit mehreren Monaten nicht mehr beobachten. Dank des Fleißes von Dr. \textsc{Gauss} können wir unseren Lesern hier aber noch einiges zur Theorie dieses neuen Planeten mitteilen. Das wird vor allem helfen, ihn in der nächsten, wahrscheinlich noch etwas entfernten Sichtbarkeitsperiode wiederzufinden. Nur ein Mangel an Beobachtungsmaterial kann dem unermüdlichen Fleiß von Dr. \textsc{Gauss} und seinem anhaltenden Bemühen um immer genauere berechnete Planetenbahnen Grenzen setzen. Mehrmals äußerte er seine Unzufriedenheit darüber, dass so wenige Beobachtungen der Pallas vorlagen, denn dadurch konnte er die VII. Elemente dieses Planeten nicht weiter berichtigen. Freilich brachte die Beobachtung dieses lichtschwachen Himmelskörpers mancherlei Schwierigkeiten mit sich. Die Beobachtungen von \textsc{Olbers}, \textsc{Oriani}, \textsc{David} und an der hiesigen Sternwarte sind die einzigen, die im ganzen vergangenen Jahr gemacht wurden. Sehr willkommen war ihm daher die am 30. August 1804 in \emph{Brera} beobachtete Opposition der Pallas. Zu diesem Zeitpunkt betrug der mittlere Fehler der VII. Elemente in der Länge $-7^{\prime}\,28^{\prime\prime}3$ und in der Breite $+2^{\prime}\,14^{\prime\prime}7$. Auf diese Beobachtung und alle verfügbaren früheren Beobachtungen stützte er die folgenden VIII. Elemente der Pallas.
\SourceLeaf{268}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}l|l@{}}
\begin{tabular}[t]{@{}lr@{}}
\shortstack[l]{Epoche, Seeberger\\Meridian}  & $\left\{\begin{array}{lr}1803\ .&221^{\circ}\ 31^{\prime}\ 23^{\prime\prime}2\\1804\ .&299\ 58\ 38.1\end{array}\right.$ \\
\shortstack[l]{Tägliche tropische\\Bewegung . . .} & $771^{\prime\prime}6802$ \\
\shortstack[l]{Aphel 1803\\ . . . \raisebox{.3ex}{.} . . .} & $301^{\circ}\ 1^{\prime}\ 44^{\prime\prime}1$ \\
\end{tabular} &
\begin{tabular}[t]{@{}lr@{}}
\shortstack[l]{Aufsteigender\\Knoten 1803 . . . .} & $172^{\circ}\ 29^{\prime}\ 6^{\prime\prime}8$ \\
\shortstack[l]{Exzentrizität\\ . . . . . . . . .} & $0.246101$ \\
\shortstack[l]{Logarithmus der\\Halbachse . . .} & $0.4417647$ \\
\shortstack[l]{Neigung der\\Bahn . . . . . . .} & $34^{\circ}\ 37^{\prime}\ 43^{\prime\prime}2$ \\
\end{tabular} \\
\end{tabular}\endgroup
\end{center}

\indent Aus diesen Elementen berechnete Dr. \textsc{Gauss} außerdem die folgende Ephemeride für den geozentrischen Lauf der \emph{Pallas} [vom 28. Juli 1805 bis zum 30. April 1806 und gibt die Positionen in derselben Weise an wie die der Ceres für dieselben Jahre, \hyperlink{native-267}{S. 262} dieses Bandes.]

\Needspace{19\baselineskip}
—\quad—\quad—

Dr. \textsc{Gauss} schrieb uns, dass diese Ephemeride noch einmal auf rein elliptischen Elementen beruhe. Er halte es bei Pallas noch nicht für zweckmäßig, die Störungen zu berücksichtigen. Zum einen lassen sich alle bisherigen Beobachtungen noch recht gut durch eine reine Ellipse darstellen. Zum anderen ließ sich die Bahn der Pallas in der kurzen Zeit ihres Erscheinens noch nicht so genau bestimmen, dass man sich von der Entwicklung sämtlicher Störungsgleichungen eine Genauigkeit versprechen dürfte, die diese mühsame Arbeit lohnen könnte. —\quad—\quad—\quad—\quad—\quad— Wäre die Masse der Ceres etwas größer, so könnte sie erhebliche Störungen in der Bahn der Pallas hervorrufen, teils wegen des geringen Abstands zwischen beiden Planeten, teils wegen ihrer fast gleichen mittleren Bewegung.

—\quad—\quad—

Inspektor \textsc{Harding}, dem Dr. \textsc{Gauss} die oben angegebene neue Ephemeride für Pallas sofort mitteilte, arbeitete an der sehr verdienstvollen Aufgabe, eine Sternkarte für ihren Lauf zu entwerfen. Leider werden ihm hier oft Sternpositionen fehlen, da ihm die Histoire céleste in diesen südlichen Zonen weniger hilft, als es diese wertvolle Sammlung sonst tut.

\hfill[\textsc{von Zach.}]
\clearpage
\endgroup
%
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\pdfbookmark[1]{Juno. Fünfte Elemente. Mai 1805}{de-juno180505}
\clearpage
\fancyhead[L]{\small JUNO.}
\hypertarget{native-268-lower}{}
\begin{center}
JUNO.
\end{center}

\noindent\rule{\linewidth}{0.4pt}

\begin{center}
Monatliche Correspondenz. Band XI. S. 475–482. Mai 1805.
\end{center}

\noindent\rule{\linewidth}{0.4pt}

Wir geben hier einen kleinen Nachtrag mit Beobachtungen der \emph{Juno}, die an weiter entfernten Sternwarten gemacht wurden und von denen wir erst später erfuhren. Sie umfassen den letzten Abschnitt ihrer diesmaligen Sichtbarkeit. Einige konnten bereits nicht mehr im Meridian gemacht werden und waren nur außerhalb des Meridians mit Äquatorialinstrumenten möglich. Vor allem wegen des hellen Mondscheins in den ersten Februartagen war \emph{Juno} nicht mehr zu sehen und ließ sich anschließend nicht wiederfinden. Nur Dr. \textsc{Gauss} hatte am 20. Februar noch das Glück, Juno zu beobachten. Es ist die letzte Beobachtung der Juno, die uns überhaupt mitgeteilt wurde.

Von \textsc{Piazzi} in Palermo erhielten wir noch eine Reihe von Meridianbeobachtungen, die er mit seinem Vollkreis gemacht hatte. Sie folgen hier.
\SourceLeaf{269}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

\par\indent Die Beobachtung vom 10. Dezember scheint einen Fehler zu enthalten, da sie erheblich von der aus den Elementen berechneten Position abweicht. Dr. \textsc{Gauss} verglich diese Beobachtungen sorgfältig mit seinen IV. Elementen und erhielt die folgenden Ergebnisse.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
%
\endgroup
\end{center}

\Needspace{14\baselineskip}
\par\indent Diese Abweichungen sind so gering, dass sie kaum eine Verbesserung der IV. Elemente der Juno zu erfordern scheinen. Denn alle unsere älteren Planetentafeln zeigen in der Rektaszension ebenso große, vielleicht oft noch größere Abweichungen. Dennoch stützte der fleißige Dr. \textsc{Gauss} die folgenden verbesserten V. Elemente der Juno auf diese Beobachtungen und auf eine eigene vom 20. Februar.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Epoche 1805, Seeberger Meridian . . . . & $42^{\circ}\ 32^{\prime}\ 36^{\prime\prime}$ \\
\multicolumn{2}{l}{$\left.\begin{array}{lr}\text{\AscendingNode\ 1805 . . . . . . . . . . . . . .}&171\ 4\ 15.6\\\text{Aphel . . . . . . . . . . . . .}&233\ 11\ 39\end{array}\right\}\begin{array}{l}\text{als siderisch ruhend}\\\text{vorausgesetzt}\end{array}$} \\
Neigung der Bahn . . . . . . . . . . & $13\ 3\ 38$ \\
Tägliche tropische Bewegung . . . . . . . & $815^{\prime\prime}9595$ \\
Jährliche . . . . . . . . . . . . . . & $82^{\circ}\ 43^{\prime}\ 45^{\prime\prime}2$ \\
Exzentrizität . . . . . . . . . . . . & $0.254236$ \\
Logarithmus der Halbachse . . . . . . & $0.4256078$ \\
\end{tabular}\endgroup
\end{center}

\par\indent Die erwähnte Beobachtung von Dr. \textsc{Gauss} lautet wie folgt.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c}
Mittlere Zeit & Rekt. $\Juno$ & Decl. bor. $\Juno$\\ \hline
1805, 20. Feb. $7^{\mathrm u}\ 11^{\mathrm m}\ 12^{\mathrm s}$ & $30^{\circ}\ 27^{\prime}\ 2^{\prime\prime}$ & $1^{\circ}\ 47^{\prime}\ 48^{\prime\prime}$ \\
\end{tabular}\endgroup
\end{center}

\par\indent Die aus den IV. Elementen für diese Zeit berechnete Position der \emph{Juno} lautet wie folgt.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c|c}
& & \multicolumn{2}{c}{Unterschied}\\ Rekt. $\Juno$ & Decl. bor. $\Juno$ & in Rekt. & in Dekl.\\ \hline
$30^{\circ}\ 27^{\prime}\ 41^{\prime\prime}6$ & $1^{\circ}\ 47^{\prime}\ 20^{\prime\prime}$ & $+39^{\prime\prime}6$ & $-27^{\prime\prime}7$ \\
\end{tabular}\endgroup
\end{center}
\SourceLeaf{270}
\par\indent Aus diesen fünften Elementen berechnete Dr. \textsc{Gauss} die folgende Ephemeride für den geozentrischen Lauf der Juno [vom 20. Oktober 1805 bis zum 23. Juli 1806, wie für Ceres und Pallas auf S. \hyperlink{native-267}{262} und \hyperlink{native-268}{263} dieses Bandes].

[Im übrigen Teil dieses Aufsatzes gibt von \textsc{Zach} noch Beobachtungen von \textsc{Oriani} in Mailand und von \textsc{Olbers} in Bremen an und vergleicht sie mit den IV. Elementen von \textsc{Gauss}. Außerdem gibt er die von Dr. \textsc{Burckhardt} berechneten Elemente der Junobahn nach dem \emph{Moniteur} vom 28. Dezember 1804 wieder.]

[\textsc{Bode} veröffentlichte die auf Berliner Zeit bezogenen, von \textsc{Gauss} berechneten Elemente, die X\textsuperscript{ten} der Ceres, die VIII\textsuperscript{ten} der Pallas und die V\textsuperscript{ten} der Juno, im \emph{Astronomischen Jahrbuch für 1808}, Berlin 1805, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=280}{S. 270}.]

\clearpage
\endgroup
%
\pdfbookmark[1]{Erster Komet von 1805}{de-comet1805-1}
\Needspace{12\baselineskip}
\fancyhead[L]{\small ERSTER KOMET VON 1805.}
\begin{center}
ERSTER KOMET DES JAHRES 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band XIII. S. 79–83. Januar 1806.

\rule{0.6\linewidth}{0.4pt}

—\quad—\quad—
\end{center}

Dr. \textsc{Gauss} berichtet uns am 5. Dezember aus Braunschweig, er habe vergeblich versucht, diese Elemente von \textsc{Bessel} an die Beobachtungen aus Frankfurt und Marseille anzupassen. Diese Beobachtungen scheinen allerdings sehr ungenau zu sein. „Da diese Elemente“, schreibt Dr. \textsc{Gauss}, „um mehrere Grad von \textsc{Huth}s letzten Beobachtungen abweichen, versuchte ich, sie anhand dieser Beobachtungen zu verbessern, obwohl \textsc{Huth}s Angaben, die nur in Schritten von fünf Minuten angegeben sind, bloße Schätzungen nach Augenmaß zu sein scheinen. Der Versuch gelang jedoch nicht. Auch die Beobachtungen von \textsc{Thulis}, die Sie mir freundlicherweise mitgeteilt haben (Novemberheft 1805, \href{https://www.digitale-sammlungen.de/en/view/bsb10538604?page=518}{S. 502}), scheinen nicht besonders gut zu sein. Jedenfalls konnte ich auch mit ihnen kein zufriedenstellendes Ergebnis erzielen. Das zeigt schon der Vergleich mit \textsc{Olbers}’ Beobachtungen. Rechnet man sie auf dieselbe Zeit um, so weichen \textsc{Olbers}’ Beobachtungen am 29. Oktober um sechs Minuten in der Rektaszension und neun Minuten in der Deklination, am 31. Oktober um eine Minute in der Rektaszension und zwölf Minuten in der Deklination von denen von \textsc{Thulis} ab. Am 9. November weichen \textsc{Bessel}s Elemente jedoch um 71 Minuten in der Länge von \textsc{Thulis}’ Beobachtungen ab. Das ist doch mehr, als man an Beobachtungsfehlern voraussetzen darf. Ich versuchte daher, den Fehler zu korrigieren, konnte aber dennoch einen Fehler von fast 29 Minuten in der Breite nicht vermeiden. Hier sind die Elemente

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Durchgang durch das Perihel im November . . . . & $17.746$ in Seeberg. \\
Länge des aufsteigenden Knotens . . . . . . . . & $340^{\circ}\ 11^{\prime}$ \\
Neigung der Bahn . . . . . . . . . . . . . & $17\ 34$ \\
Länge der Sonnennähe . . . . . . . . . . . . & $157\ 17$ \\
Logarithmus des kleinsten Abstands . . . . . . . & $9.53969$ \\
Bewegung . . . . . . . . . . . . . . . . & rechtläufig \\
\end{tabular}\endgroup
\end{center}

„Diese Ergebnisse verdienen allerdings ebenfalls wenig Vertrauen.“
\SourceLeaf{271}
\par\indent Wir haben alle diese Umstände nur angeführt, um anderen, die sich an der Berechnung versuchen, vergebliche Mühe zu ersparen, falls sie die Beobachtungen aus Frankfurt und Marseille irgendwie in Übereinstimmung bringen wollen. Da \textsc{Bessel}s Bahn die Beobachtungen von \textsc{Olbers} bis zum 13. November so zufriedenstellend darstellt, dürfen diese Elemente als genau bestimmt gelten. Sollten wir künftig bessere Beobachtungen über einen längeren Zeitraum erhalten, dürften nur sehr geringe Verbesserungen nötig sein.

\hfill[\textsc{von Zach.}]

\clearpage
%
\pdfbookmark[1]{Zweiter Komet von 1805}{de-comet1805-2}
\Needspace{14\baselineskip}
\fancyhead[L]{\small ZWEITER KOMET VON 1805.}
\begin{center}
ZWEITER KOMET DES JAHRES 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band XIII. S. 83–91. Januar 1806.

\rule{0.6\linewidth}{0.4pt}

—\quad—\quad—
\end{center}

Dr. \textsc{Gauss} beobachtete diesen Kometen am 8. Dezember. Er wurde mit 359 im Wassermann und einem anderen Stern aus der \emph{Hist. célest.} verglichen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{r|r|r|r}
1805 & \shortstack{Mittlere Zeit in\\Braunschweig} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare südliche\\Deklination}\\ \hline
8. Dezember & $6^{\mathrm u}\ 55^{\mathrm m}\ 17^{\mathrm s}$ & $353^{\circ}\ 7^{\prime}\ 40^{\prime\prime}$ & $23^{\circ}\ 36^{\prime}\ 24^{\prime\prime}$ \\
8 & $7\ 58\ 3$ & $352\ 57\ 57$ & $24\ 6\ .\ .$ \\
\end{tabular}\endgroup
\end{center}

\par\indent Die zweite Deklination ist nur eine Schätzung. Aus dieser Beobachtung, der ersten Beobachtung von \textsc{Bouvard} vom 16. November und der oben angeführten Beobachtung von Dr. \textsc{Olbers} vom 2. Dezember berechnete Dr. \textsc{Gauss} die folgenden parabolischen Elemente.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Durchgang durch das Perihel am 31. Dezember 1805 , & $7^{\mathrm u}\ 20^{\mathrm m}\ 39^{\mathrm s}$ Seeberger Zeit \\
Länge des Perihels , . . . . . . . . . . . . & $109^{\circ}\ 23^{\prime}\ 40^{\prime\prime}$ \\
Länge des aufsteigenden Knotens . . . . . . . . . . & $250\ 33\ 14$ \\
Neigung der Bahn . , . . . . . \raisebox{.3ex}{.} . . . . . . . & $16\ 33\ 33$ \\
Logarithmus des kleinsten Abstands . . . . . . . . & $9.9502477$ \\
Bewegung . . . . . . . . . . . . . . . . . . & rechtläufig. \\
\end{tabular}\endgroup
\end{center}

\Needspace{24\baselineskip}
\par\indent Nach der Methode aus dem Aufsatz im Maiheft der M. C. von 1804 [S. \hyperlink{native-99}{94} und \hyperlink{native-125}{120} dieses Bandes] werden die Koordinaten durch die folgenden Formeln dargestellt.

\[
\begin{gathered}
x = \frac{\alpha \sin(v + 198^{\circ}\,37^{\prime}\,20^{\prime\prime})}{\cos\frac{1}{2}v^2},\\[4pt]
y = \frac{\varbeta \sin(v + 103^{\circ}\,41^{\prime}\,12^{\prime\prime})}{\cos\frac{1}{2}v^2},\\[4pt]
z = \frac{\gamma \sin(v + 148^{\circ}\,41^{\prime}\,54^{\prime\prime})}{\cos\frac{1}{2}v^2}
\end{gathered}
\]

\noindent wobei $v$ die Anomalie des Kometen bezeichnet und Log. $\alpha = 9.933968$, Log. $\varbeta = 9.930525$, Log. $\gamma = 9.551021$.

Aus seinen Elementen bestimmt Dr. \textsc{Gauss} unter Berücksichtigung der Parallaxe für den Abstand des Kometen von der Erde am 16. Nov. 0.24990, am 2. Dez. 0.08913, am 8. Dez. bei der I. Beob. 0.04850, am 8. Dez. bei der II. Beob. 0.04841.

Für die Lichtstärke ergibt sich dagegen am 16. November 16.6, am 2. Dezember 117.8 und am 8. Dezember 439.2, wenn man die Lichtstärke im Abstand 1 von der Erde und von der Sonne als Einheit annimmt.

\begin{center}
—\quad—\quad—
\end{center}

\hfill[\textsc{von Zach.}]
\clearpage
%
\pdfbookmark[1]{Gauß an Bode, 14. März 1806}{de-bode18060314}
\clearpage
\fancyhead[L]{\small CERES. PALLAS. JUNO. KOMET.}
\SourceLeaf{272}
\begin{center}
CERES, PALLAS, JUNO UND DER ZWEITE KOMET VON 1805.
\end{center}

\noindent\rule{\linewidth}{0.4pt}
\begin{center}
Astronomisches Jahrbuch für 1809. S. 137–140. Berlin 1806.
\end{center}
\noindent\rule{\linewidth}{0.4pt}

\begin{center}
GAUSS AN BODE.
\end{center}
\hfill Braunschweig, 14. März 1806.

\par\indent Gern teile ich Ew. --- einige Beobachtungen mit, die ich im vergangenen Winter angestellt habe und die Ihnen hoffentlich nicht unwillkommen sind. Es sind zwar nur wenige, doch das schlechte Wetter, über das alle meine astronomischen Korrespondenten klagen, hat auch hier den ganzen Winter über angehalten. Außerdem kann ich bei meinen dürftigen Hilfsmitteln die praktische Arbeit hier nur nebenbei betreiben. Zuerst folgen meine Beobachtungen der drei neuen Planeten.

\Needspace{13\baselineskip}
\begin{center}\emph{Ceres.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
\multicolumn{2}{c|}{Mittlere Zeit} & Rekt. & Dekl.\\ \hline
\textsuperscript{1}805. 24. Oktober & $11^{\mathrm u}\ 22^{\mathrm m}\ 32^{\mathrm s}$ & $109^{\circ}\ 28^{\prime}\ 29^{\prime\prime}$ & $23^{\circ}\ 27^{\prime}\ 0^{\prime\prime}$ Nord.\\
28. & $11\ 31\ 22$ & $110\ 7\ 7$ & $23\ 36\ 58$\\
14. November & $9\ 22\ 30$ & $111\ 44\ 56$ & $24\ 32\ 1$\\
18. & $9\ 0\ 37$ & $111\ 50\ 48$ & $24\ 48\ 47$\\
\end{tabular}\endgroup
\end{center}

\Needspace{11\baselineskip}
\begin{center}\emph{Pallas.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
1806. 14. Februar & $8^{\mathrm u}\ 11^{\mathrm m}\ 16^{\mathrm s}$ & $70^{\circ}\ 16^{\prime}\ 31^{\prime\prime}$ & $19^{\circ}\ 59^{\prime}\ 13^{\prime\prime}$ Süd.\\
16. & $7\ 32\ 28$ & $70\ 42\ 39$ & $19\ 20\ 44$\\
17. & $8\ 52\ 38$ & $70\ 56\ 44$ & $19\ 1\ 8$\\
20. & $7\ 49\ 35$ & $71\ 39\ 2$ & $18\ 5\ 0$\\
\end{tabular}\endgroup
\end{center}

\Needspace{8\baselineskip}
\begin{center}\emph{Juno.}\end{center}
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
1806. 17. Februar & $9^{\mathrm u}\ 42^{\mathrm m}\ 0^{\mathrm s}$ & $173^{\circ}\ 46^{\prime}\ 45^{\prime\prime}$ & $0^{\circ}\ 28^{\prime}\ 32^{\prime\prime}$ Nord.\\
20. & $11\ 24\ 15$ & $173\ 15\ 53$ & $0\ 54\ 30$\\
\end{tabular}\endgroup
\end{center}

\par\indent Diesen Beobachtungen zufolge ergab meine Ephemeride für Ceres eine im Okt. 1805 um 4$\frac{1}{2}^{\prime}$ und im Nov. um 5$\frac{1}{2}^{\prime}$ zu große Rektaszension und eine um 1$^{\prime}$ zu kleine Deklination. Für Pallas ergab sie eine um 27$\frac{1}{2}^{\prime}$ zu große Rektaszension und eine um 5$^{\prime}$ zu große Deklination (das heißt zu weit nördlich). Für Juno ergab sie eine um 1$\frac{1}{2}^{\prime}$ zu große Rektaszension und eine um 1$^{\prime}$ zu kleine Deklination (das heißt zu weit südlich). [Diese Beobachtungen der Ceres stehen auch in der Monatl. Corr., Band XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{S. 189}.]

\par\indent Der beträchtliche Unterschied bei Pallas ist zweifellos eine Folge der Störungen, die sich jetzt bemerkbar machen. Die über alle Erwartungen gute Übereinstimmung bei Juno beweist dagegen die Genauigkeit meiner letzten Elemente und meiner Beobachtung vom 20. Feb. 1805, nach der diese Elemente bestimmt wurden. Bisher kenne ich sonst niemanden, der Pallas oder Juno in diesem Jahr beobachtet oder gesehen hätte. Pallas ist sehr hell, so hell wie ein Stern 7. oder 7..8\textsuperscript{ter} Größe. Pallas muss sich auch bei voller Beleuchtung mit dem Passageninstrument und dem Quadranten gut beobachten lassen. Juno ist freilich lichtschwach. Bei meinen Beobachtungen hatte sie etwa 11\textsuperscript{ter} Größe und ist daher mit einem beleuchteten Fernrohr wohl kaum zu beobachten. Ceres ist wie immer gut sichtbar. Ich konnte meine Beobachtungen nur deshalb nicht fortsetzen, weil sie für meinen Beobachtungsplatz zu hoch kommt. Prof. \textsc{Harding} hat sie öfter gut am Mauerquadranten beobachtet. Gern werde ich Ihnen meine Ergebnisse und ihren Lauf für die nächste Erscheinung zusenden.

\SourceLeaf{273}

\par\indent Den zweiten Kometen des vergangenen Jahres habe ich nur am 8. Dezember beobachtet, und zwar zweimal. Er war auch mit bloßem Auge gut sichtbar, etwa so hell wie ein Stern 3. oder 4. Größe. Hier sind meine Beobachtungen.
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr|r|r}
\multicolumn{2}{c|}{Mittlere Zeit} & Rektasz. & Dekl.\\ \hline
1805. 8. Dezember & $6^{\mathrm u}\ 55^{\mathrm m}\ 17^{\mathrm s}$ & $353^{\circ}\ 7^{\prime}\ 40^{\prime\prime}$ & $23^{\circ}\ 36^{\prime}\ 24^{\prime\prime}$ Südl.\\
& $7\ 58\ 3$ & $352\ 57\ 57$ & $24\ 6$\\
\end{tabular}\endgroup
\end{center}

\par\indent Die parabolischen Elemente, die ich aus dieser Beobachtung, einer Beobachtung von \textsc{Olbers} vom 2. Dez. und der im Moniteur veröffentlichten Beobachtung von \textsc{Bouvard} vom 16. Nov. berechnet habe, stehen im Januarheft der M. C. [\hyperlink{comet1805-2.1}{S. 266} dieses Bandes]. Inzwischen habe ich durch die Güte von Herrn \textsc{von Zach} noch die ganze Reihe der Originalbeobachtungen von \textsc{Thulis} erhalten. Außerdem ist durch die Zeitungen eine Meridianbeobachtung bekannt geworden, die am 8. Dez. in Greenwich gemacht wurde. Mit diesen zusätzlichen Beobachtungen habe ich die folgenden verbesserten Elemente gewonnen.

\Needspace{11\baselineskip}
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{lr}
Zeit der Sonnennähe 1805. 31. Dez. . . . . . & $6^{\mathrm u}\ 54^{\mathrm m}\ 35^{\mathrm s}$ mittlere Seeberger Zeit\\
Länge der Sonnennähe . . . . . . . . . & $109^{\circ}\ 21^{\prime}\ 50^{\prime\prime}5$\\
Länge des aufsteigenden Knotens . . . . . . & $250\ 33\ 34.9$\\
Neigung der Bahn . . . . . . . . . . . & $16\ 30\ 31.9$\\
Logarithmus des kleinsten Abstands . . . . & $9.9503300$\\
Bewegung . . . . . . . . . . . . . . & rechtläufig.\\
\end{tabular}\endgroup
\end{center}

\par\indent Hier folgt der Vergleich aller Beobachtungen mit diesen Elementen. Ich habe zwar noch ein paar weitere von \textsc{Thulis} erhalten, konnte sie aber nicht reduzieren, weil die zum Vergleich benutzten Sterne weder in den Sternverzeichnissen noch in der Hist. Cél. vorkommen. [Für \textsc{Gauss}, \textsc{Olbers} und \textsc{Thulis} ist jeweils die Zeit in Braunschweig, Bremen beziehungsweise Marseille angegeben.]
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.1}
\endgroup
\end{center}

\par\indent Die Elemente dieses Kometen liegen zwar sehr nahe bei denen des Kometen von 1772, doch ist der Unterschied, besonders beim kleinsten Abstand, immer noch zu groß. Eine eigene genaue Un%
\SourceLeaf{274}%
tersuchung der Beobachtungen des Kometen von 1772 hat mir außerdem gezeigt, dass man die beiden Sätze von Elementen einander nicht wesentlich näherbringen kann, ohne die Übereinstimmung mit den Beobachtungen zu beeinträchtigen. Der Komet von 1772 ist auch keinem Hauptplaneten so nahe gekommen, dass dessen Störung eine große Änderung seiner Elemente hätte verursachen können. [Diese Bemerkungen teilt \textsc{Gauss} nach \textsc{von Zach} am 21. Feb. 1806 mit (Monatl. Corr., Band XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=320}{S. 310–313}, März 1806). Zugleich gibt er einige vorläufige Hinweise auf Arbeiten, deren Ergebnisse ausführlicher in dem weiter unten auf \hyperlink{native-275-lower}{S. 270} abgedruckten Brief vom 20. Mai 1806 stehen.]

\par\indent Ich arbeite jetzt an meiner Methode, die Planetenbahnen aus den Beobachtungen zu bestimmen, und werde hoffentlich bald daran denken können, sie öffentlich bekannt zu machen. Durch die vielen Verbesserungen, die ich seit 1801 einführen konnte, haben ihre verschiedenen Teile kaum noch Ähnlichkeit mit ihrer ursprünglichen Gestalt. Daher bereue ich es nicht, dass ich mich mit der Veröffentlichung nicht allzu sehr beeilt habe.

\clearpage
%
\pdfbookmark[1]{Pallas und Juno, März 1806}{de-pallasjuno180603}
\clearpage
\fancyhead[L]{\small PALLAS. JUNO.}
\hypertarget{native-274-lower}{}
\begin{center}
PALLAS. JUNO.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band XIII. S. 313–315. März 1806.

\rule{0.6\linewidth}{0.4pt}
\end{center}

\par\indent Von \emph{Pallas} sind uns bisher nur die drei Beobachtungen bekannt geworden, die an der Seeberger Sternwarte gemacht und im vorigen Heft auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{S. 189} mitgeteilt wurden. Von \emph{Juno} ist uns hingegen noch keine einzige bekannt. Deshalb beeilen wir uns, unseren Lesern die folgende Nachricht mitzuteilen.

\par\indent Dr.\ \textsc{Gauss} sah \emph{Pallas} am 13. Februar zum ersten Mal wieder. Er machte diese Beobachtung nur einmal und allein zu dem Zweck, den Planeten am nächsten klaren Abend anhand seiner Bewegung unter den anderen benachbarten Sternen herauszufinden. Wegen der Unsicherheit musste er sie alle ebenfalls festhalten. Weil er die Beobachtung für sehr ungenau hielt, schickte er sie uns gar nicht. Am folgenden Abend, dem 14. Februar, fiel es ihm dann leicht, die weitergezogene Pallas zu erkennen, die wie ein Stern 7\textsuperscript{ter} bis 8\textsuperscript{ter} Größe erschien. An diesem Abend verglich er sie mit 54 Eridani, an den folgenden Abenden mit Sternen der Hist.\ cél. Hier sind die Beobachtungen [dieselben wie auf \hyperlink{native-272}{S. 267} dieses Bandes].

\par\indent Diesen Beobachtungen zufolge gibt Dr.\ \textsc{Gauss}’ Ephemeride in der M.\,C., Band XI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=388}{S. 376} [\hyperlink{pallas180504.1}{S. 263} dieses Bandes] die Rektaszension dieses Planeten um 27 Minuten und die Deklination um 5 Minuten zu groß an. „Es ist sonderbar“, bemerkt Dr.\ \textsc{Gauss}, „dass die erste Abweichung genau in die entgegengesetzte Richtung weist wie die, die sich aus Ihren Beobachtungen vom November des vorigen Jahres ergibt (siehe das vorige Heft, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{S. 189}). In der Größe des Fehlers zeigt sich jetzt, wie ich glaube, der Einfluss der Störungen.“

\par\indent \emph{Juno} sah er am 16. Februar zum ersten Mal wieder, und am 17. Februar beobachtete er sie wieder als \emph{solche}. Hier sind seine Beobachtungen [dieselben wie auf \hyperlink{native-272}{S. 267} dieses Bandes].

\par\indent Danach würde Dr.\ \textsc{Gauss}’ Ephemeride (M.\,C., Band XI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=491}{S. 477} [\hyperlink{native-270}{S. 265} dieses Bandes]) die Rektaszension um eine oder anderthalb Minuten zu groß und die Deklination um eine Minute zu klein angeben. Nach genau einem Jahr ist das eine ganz unbedeutende Abweichung. Daraus lässt sich zugleich schließen, dass Dr.\ \textsc{Gauss}’ letzte Beobachtung vom 20. Februar 1805, auf der seine V.\ Ele%
\SourceLeaf{275}%
mente beruhten, besonders gut gewesen sein muss. Dr.~\textsc{Gauss} schreibt bei dieser Gelegenheit: „Juno ist sehr lichtschwach. Ich schätze sie etwa so hell wie einen Stern elfter Größe. Bei klarem Himmel lässt sie sich mit dem Kreismikrometer noch gut beobachten. Mit dem Passageninstrument und dem Kreis oder Quadranten wird das aber kaum möglich sein, wenn Beleuchtung nötig ist. Diese Beobachtungen sind für mich gewöhnlich sehr mühsam, weil ich dazu nur ein Spiegelteleskop von \textsc{Short} verwenden kann. Sein Gesichtsfeld ist sehr klein. Daher fehlen meistens geeignete Sterne mit gut bestimmter Position, die nahe genug liegen und zusammen mit dem Planeten durch das enge Feld ziehen. Hinzu kommt die oft erhebliche Schwierigkeit, solche kleinen Planeten überhaupt erst zu finden, wenn keine bekannten Sterne nahe genug sind, um als Leitsterne zu dienen.“

\par\indent Diesen Nachrichten fügen wir eine weitere hinzu, die unseren astronomisch interessierten Lesern gewiss höchst willkommen sein wird. Dr.~\textsc{Gauss} berichtet uns, dass er sich jetzt hauptsächlich mit verschiedenen Einzelfragen seiner Methode zur Bestimmung der Planetenbahnen beschäftigt. Er hofft, bald ernsthaft mit der Ausarbeitung, Fertigstellung und Herausgabe eines eigenen Werks darüber beginnen zu können.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}
\clearpage
%
\pdfbookmark[1]{Gauß an von Zach über den zweiten Kometen (20. Mai 1806)}{de-cometletter18060520}
\clearpage
\fancyhead[L]{\small ZWEITER KOMET VON 1805.}
\hypertarget{native-275-lower}{}
\begin{center}
ZWEITER KOMET VON 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band XIV. S. 75–86. Juli 1806.

\rule{0.6\linewidth}{0.4pt}

\textsc{Gauss an von Zach.}
\end{center}
\begin{flushright}
Braunschweig, 20. Mai 1806.
\end{flushright}

\par\indent --- --- --- Es ist schon eine ganze Weile her, dass Sie mir freundlicherweise die Originalbeobachtungen aus Marseille zu den beiden im vergangenen Jahr erschienenen Kometen handschriftlich mitgeteilt haben. Gleich nachdem ich sie erhalten hatte, nahm ich die Berechnung des zweiten Kometen wieder auf und hätte Ihnen die Ergebnisse daher schon vor zwei Monaten schicken können. Dass ich es bisher noch nicht getan habe, lag keineswegs an Nachlässigkeit. Ich hatte mir vorgenommen, meine Untersuchung auszuweiten, und gerade diese Arbeit wurde durch verschiedene andere Verpflichtungen verzögert und unterbrochen. Jetzt zögere ich jedoch nicht länger, Ihnen meine bisherigen Untersuchungen vorzulegen. Sie haben zwar nicht zu dem Ziel geführt, das ich anfangs erreichen wollte und zu erreichen hoffte, werden aber auch so schon Anlass zu mancher durchaus interessanten Überlegung geben. Nach diesen Vorbemerkungen will ich nun der Reihe nach über meine Rechnungen berichten.

\par\indent Die Beobachtungen von Herrn~\textsc{Thulis} sind an sich alle sehr gut. Die Sternpositionen, die er mit dem parallaktischen Instrument beobachtet hat, sind jedoch größtenteils sehr fehlerhaft, besonders die Rektaszensionen. So ist etwa die vom 29. November um 25$^{\mathrm{s}}$ in Zeit zu klein, die vom 6. Dezember um 30$^{\mathrm{s}}$ und die vom 8. Dezember um 38$^{\mathrm{s}}$. Auch die Deklinationen müssen zum Teil um mehrere Minuten geändert werden. Es ist daher kein Wunder, dass bei vielen Sternen vermerkt wurde, sie seien nicht aufzufinden, obwohl ich den weitaus größten Teil reduzieren konnte. Ich habe alle Beobachtungen neu reduziert, außer denen vom 11. und 22. November (für die ich
\SourceLeaf{276}%
die Sterne nirgends gefunden habe) und der vom 5. Dezember, deren Stern zwar bei \textsc{Bode} (64 Piscium), aber nirgends in der Hist.\ cél. vorkommt. Zur Identifizierung der Sterne habe ich daher noch Folgendes hinzuzufügen:

\begin{enumerate}
\item[1)] Die Sterne vom 15. und 16. November sind ein und derselbe Stern. Hist.\ cél., S.\ 477 (die Conn.\ des tems an XI besitze ich nicht).
\item[2)] Der Stern vom 23. November steht in der Hist.\ cél., S.\ 20.
\item[3)] Der Stern am 3. Dezember ist 113 Piscium bei \textsc{Bode} und steht in der Hist.\ cél., S.\ 37 und 200.
\item[4)] Am 7. Dezember ist es 374 Aquarii bei \textsc{Bode}, 981 bei \textsc{Mayer}.
\item[5)] Am 8. Dezember ist es 359 Aquarii bei \textsc{Bode}, derselbe Stern, mit dem Dr.\ \textsc{Olbers} und ich den Kometen an diesem Abend verglichen haben.
\end{enumerate}

{\rightskip=0pt plus 1em
\par\indent Nachdem ich die Beobachtungen nun sorgfältig reduziert hatte, verbesserte ich damit meine parabolischen Elemente. Dabei zeigte sich, dass sich die drei zugrunde gelegten Positionen in der Parabel nicht ganz so genau darstellen ließen, wie man es sich hätte wünschen können. Deshalb mussten die Differenzen so gut wie möglich auf alle drei Beobachtungen verteilt werden. Das habe ich mit größter Sorgfalt nach einer eigenen Methode getan, die ich auch in mein Werk aufnehmen möchte. So ergaben sich die folgenden neuen parabolischen Elemente des zweiten Kometen. Seeberger Zeit. Die Bewegung ist rechtläufig.\par}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\endgroup\end{center}

\par\indent Hier folgt der Vergleich dieser Elemente mit sämtlichen Beobachtungen:

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup\end{center}

\par\indent Der Vergleich wurde mit voller Genauigkeit durchgeführt. Aberration, Nutation und Parallaxe wurden angemessen
\SourceLeaf{277}%
berücksichtigt, und die zur größeren Genauigkeit mitbeobachteten Sekundenbruchteile wurden erst am Ende der Rechnung weggelassen. [Die Zeit ist die Ortszeit der jeweiligen Beobachtungsorte.]

\par\indent Die Differenzen sind an sich zwar nicht viel größer, als Beobachtungsfehler bei Kometen gewöhnlich sein können. In ihrem Verlauf zeigt sich aber eine unverkennbare Regelmäßigkeit, die für die Güte der Beobachtungen von \textsc{Thulis} zu sprechen scheint. Bei meiner eigenen Beobachtung am 8. Dezember schimmerte der Kern tatsächlich so deutlich durch, dass sich der Komet mit ziemlicher Genauigkeit beobachten lassen musste. Es ist sehr zu bedauern, dass nur die Meridianbeobachtungen vom 8. Dezember aus Greenwich (aus den Zeitungen) und vom 9\textsuperscript{ten} aus Marseille bekannt sind. Aus dieser Regelmäßigkeit ließ sich voraussehen, dass man mit einer ohne die parabolische Hypothese bestimmten Bahn, ob sich nun eine Ellipse oder eine Hyperbel ergeben würde, zumindest eine erheblich bessere Übereinstimmung mit den Beobachtungen erreichen könnte. Ich habe diese Arbeit daher umso lieber übernommen, als ich gerade an einigen wichtigen Änderungen und Ergänzungen meiner Methode arbeitete und eine praktische Anwendung dafür wünschte. Das kam mir umso mehr entgegen, als gerade \emph{dieses} Beispiel eine Besonderheit hat, die bei den Asteroiden Ceres, Pallas und Juno nicht vorkommen kann. Hier ist nicht der Ort, näher darauf einzugehen.

\par\indent Das Ergebnis dieser Arbeit ist in der Tat in mehr als einer Hinsicht bemerkenswert. Ich erhielt die folgende \emph{elliptische} Bahn:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\endgroup\end{center}

\Needspace{28\baselineskip}
\par\indent Diese Elemente stimmen folgendermaßen mit den Beobachtungen überein:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
%
\endgroup\end{center}
\SourceLeaf{278}%
\par\indent Vergleicht man diese Differenzen mit den oben für die Parabel gefundenen, sieht man auf den ersten Blick, dass die Ellipse \emph{sehr viel} besser passt. Unter den Beobachtungen von \textsc{Thulis} beträgt die Differenz nur bei der Rektaszension vom 4. Dezember mehr als $50^{\prime\prime}$. An diesem Tag wurde ein Stern verwendet, den ich aus der Conn. des tems, An. XIII, entnommen habe, für den ich aber in der Hist. cél. keine Beobachtungen finden konnte. Vielleicht ist hier eine Berichtigung nötig. Dr. \textsc{Olbers} hatte seine Deklination vom 3. Dezember selbst als sehr zweifelhaft bezeichnet. Am 8. Dezember ließ sich die Rechnung mit den Deklinationen von Dr. \textsc{Olbers} nur dann in Übereinstimmung bringen, wenn man um 3 Minuten von der Meridianbeobachtung aus Greenwich abwich, mit der auch \textsc{Thulis} und ich bis auf Kleinigkeiten übereinstimmen. Auch die Deklination vom 9. Dezember stimmt nach der Umrechnung auf den scheinbaren Wert durch Berücksichtigung der Refraktion bei der Ellipse besser mit der Schätzung von \textsc{Thulis} überein als bei der Parabel.

\par\indent Daraus lassen sich nun die folgenden Schlüsse ziehen:

\par\indent Die Beobachtungen des Kometen lassen sich durch alle Ellipsen darstellen, die von der obigen Ellipse zur Parabel überleiten. Genauer gesagt lassen sich die Beobachtungen in einer Ellipse mit \emph{jeder} mittleren Entfernung über 2.82 noch immer besser darstellen als in irgendeiner Parabel. Je weiter sich die Ellipse von der obigen entfernt, desto schlechter stellt sie die Beobachtungen dar. Auch auf der anderen Seite wird man bis zu einer gewissen Grenze mit einer mittleren Entfernung unter 2.82 die Beobachtungen noch besser darstellen können als mit der Parabel, da die Differenzen zu beiden Seiten des Minimums nur allmählich zunehmen. Ich habe dazu zwar keine Rechnung angestellt, glaube aber doch, dass selbst die mittlere Entfernung 2.0 oder eine Umlaufzeit von weniger als drei Jahren noch ebenso gut mit allen Beobachtungen vereinbar ist wie die Parabel.

\par\indent Ich habe schon öfter gedacht und gesagt, dass bei den hundert bisher berechneten Kometen, bei denen man stets ohne Weiteres die parabolische Hypothese anwendet und schon zufrieden ist, wenn sie sich mit den Beobachtungen verträgt, wohl für den weitaus größten Teil gilt, dass sich aus den Beobachtungen allein nicht einmal sicher beweisen ließe, dass ihre Bahn einer Parabel sehr nahe kommen muss. Bei jedem Kometen, dessen Bahn berechnet wird, wäre es daher wünschenswert, eine Vorstellung davon zu haben, wie weit die Grenzen auseinanderliegen, innerhalb deren die Bahn liegen muss, damit die Rechnung nicht zu stark von der Beobachtung abweicht. Unser Komet, der in 24 Tagen eine geozentrische Bewegung von beinahe 80 Grad gezeigt hat, ist in dieser Hinsicht meiner Meinung nach ein sehr bemerkenswertes Beispiel dafür, wie sehr wir über die wahren Abmessungen der Bahn im Ungewissen bleiben. Allerdings räume ich gern ein, dasss sich über seine wahre Bahn schon etwas ziemlich Bestimmtes sagen lassen müsste, wenn der Komet noch bis in den Januar hinein gut beobachtet worden wäre (was in der südlichen Hemisphäre sehr gut möglich gewesen wäre). In dieser Hinsicht wäre mir schon sehr willkommen, wenn Sie mir die Originalbeobachtungen von \textsc{Thulis} vom 10. und 12. November und früher oder später eine genaue Bestimmung der am 11. November zum Vergleich verwendeten Sterne verschaffen könnten. Eine um fünf Tage verlängerte Beobachtungsdauer ist hier schon von einigem Wert.

\par\indent Bei aller Ungewissheit schien die so viel bessere Übereinstimmung der obigen Ellipse es doch einigermaßen wahrscheinlich zu machen, dass sich der Komet tatsächlich in einer Ellipse mit einer nicht allzu langen Umlaufzeit bewegt. Dazu kam die Ähnlichkeit mit dem Kometen von 1772. \textsc{Bessel} hatte zwar durch seine Rechnungen gefunden, dass die übrigen Elemente nicht besser übereinstimmen als bei den Parabeln, wenn man jeden dieser Kometen durch eine Ellipse mit 33 Jahren Umlaufzeit darstellt. Nach der obigen Untersuchung blieb es aber immer noch möglich, dass ein und derselbe Komet in diesen 33 Jahren vielleicht zwei, drei
\SourceLeaf{279}%
oder mehr Umläufe vollendet hatte. Der lichtschwache Komet war im vergangenen Jahr nur wegen seiner großen Nähe so auffällig geworden. Seine Lichtschwäche würde leicht erklären, warum er bei den übrigen Durchgängen durch das Perihel unbemerkt blieb, die vielleicht unter ungünstigen Umständen stattfanden. Meine Rechnungen dazu ergeben jedoch, dass auch dies nicht möglich sein wird. Ich finde nämlich, dass man die Beobachtungen beider Kometen nicht zugleich mit derselben kleinsten und größten Entfernung von der Sonne in Einklang bringen kann, ohne bei den übrigen Elementen (etwa der Länge des Perihels, der Bahnneigung und der Länge des Knotens) eine zu große Differenz zu erhalten.

\par\indent Hier ist die Tabelle mit zwei Sätzen von Elementen des Kometen von 1772. Der erste gilt für eine Parabel, bei der ich den kleinsten Abstand genauso groß angesetzt hatte wie in meinen (früheren) parabolischen Elementen des vorjährigen Kometen. Der zweite gilt für eine Ellipse mit demselben kleinsten und größten Abstand wie die obige Ellipse. Der Vergleich der jeweiligen Elemente mit denen des vorjährigen Kometen zeigt, dass man beim Kometen von 1772 unter der Voraussetzung, dass der größte und der kleinste Abstand dieselben sind wie beim Kometen von 1805, stets eine erheblich kleinere Länge des Perihels, eine erheblich größere Länge des Knotens und eine um $4^{\circ}$ bis $5^{\circ}$ größere Neigung findet als beim letzteren.

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l|c|c}
& \multicolumn{2}{c}{Elemente des Kometen von 1772.} \\
 & parabolische & elliptische \\
\hline
Durchgang durch das Perihel & 9. Febr. 1772. $5^{\mathrm{u}}$ & 8. Febr. 1772. $1^{\mathrm{u}}$ \\
Länge des Perihels . . . . & $90^{\circ}\,17^{\prime}$ & $97^{\circ}\,21^{\prime}$ \\
Länge des aufsteigenden Knotens & $261\ \ 9$ & $263\ \ 24$ \\
Neigung der Bahn . . . . . & $20\ \ 28$ & $17\ \ 39$ \\
kleinster Abstand . . . . . . & $0.8918$ & $0.9118$ \\
größter Abstand . . . . . . & $\infty$ & $4.7326$ \\
\end{tabular}\endgroup\end{center}

\par\indent Diese Elemente beruhen nur auf der ersten und der letzten Beobachtung von \textsc{Messier} (zwei Beobachtungen reichen immer aus, wenn zwei der Elemente als gegeben angesehen werden). Für die mittlere Beobachtung ergab sich dann in der Länge eine Differenz von 6 Minuten bei der Parabel und von 3 Min. bei der Ellipse. Die Breite stimmte in beiden Fällen gut. Durch Verteilung ließen sich diese Differenzen jedoch etwa auf die Hälfte reduzieren, ohne dass sich die Elemente selbst dadurch \emph{stark} ändern könnten.

\par\indent Trotzdem will ich die Möglichkeit, dass beide Kometen identisch sind, noch nicht ausschließen. Die bisherigen Untersuchungen zeigen allerdings, dass sich ihre Bewegungen nicht zufriedenstellend durch ein und dieselbe Bahn darstellen lassen. Es bleibt aber die Möglichkeit, dass eine äußere Störung die Elemente erheblich verändert hat. Gibt man dem Kometen von 1772 eine Umlaufzeit von 33 Jahren, sodass er 1805 wieder ins Perihel kommen musste, findet sich zwar keine Annäherung an einen Hauptplaneten. Es ist aber weiterhin möglich, dass die Ellipse, aus deren Perihel er 1772 kam, und diejenige, in deren Perihel er 1805 ankam, ganz verschiedene Umlaufzeiten haben. Dazwischen könnte er einem Hauptplaneten einmal so nahe gekommen sein, dass dieser die erste Ellipse in die zweite verwandeln konnte, gleichviel ob der Komet in dieser Zeit einen oder mehrere Umläufe vollendet hat. Es bleibt also noch die freilich etwas langwierige Untersuchung, ob sich unter allen elliptischen Bahnen, die die Bewegungen der beiden Kometen darstellen können (und die, wie wir sicher wissen, innerhalb so weiter Grenzen liegen), zwei finden lassen, die ihren jeweiligen Kometen an irgendeinem Tag zwischen 1772 und 1805 an ein und dieselbe Position führen, in deren unmittelbarer Nähe sich am selben Tag ein Hauptplanet befand. In einem solchen Fall musste dieser Hauptplanet einen starken
\SourceLeaf{280}%
Einfluss auf die Elemente haben, der aber je nach der relativen Bewegung sehr unterschiedlich ausfallen musste. Daraus ließe sich eine Änderung der Elemente, wie auch immer sie beschaffen sein mag, leicht erklären. Dazu möchte ich künftig noch weitere Untersuchungen anstellen. --- --- ---
\clearpage
%
\pdfbookmark[1]{Gauß an von Zach über den zweiten Kometen (8. Juli 1806)}{de-cometletter18060708}
\clearpage
\fancyhead[L]{\small ZWEITER KOMET DES JAHRES 1805.}
\hypertarget{native-280-lower}{}
\begin{center}
ZWEITER KOMET DES JAHRES 1805.

\rule{0.6\linewidth}{0.4pt}

Monatliche Correspondenz. Band XIV. S. 181–186. August 1806.

\rule{0.6\linewidth}{0.4pt}
\end{center}

\begin{center}
\textsc{Gauss an von Zach.}
\end{center}

\begin{flushright}
Braunschweig, 8. Juli 1806.
\end{flushright}

\noindent --- --- --- Zum Kometen von 1805 habe ich seit meinem früheren Bericht an Sie nur noch die Beobachtungen von \textsc{Bouvard}, die Sie mir freundlicherweise mitgeteilt haben, mit meinen Elementen verglichen, sowohl mit den parabolischen (M.\,C., Juliheft 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=87}{S.~77}) [\hyperlink{native-276}{S.~271} dieses Bandes] als auch mit den elliptischen (ebd., \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=89}{S.~79}) [\hyperlink{native-277}{S.~272} dieses Bandes]. Der Vergleich sieht so aus: [Die Differenz ist R---B.]

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l||c|c|c|c||c|c|c|c}
\shortstack{Zeit der Beob.} & \multicolumn{2}{c|}{\shortstack{In der Parabel\\berechnete}} & \multicolumn{2}{c||}{\shortstack{Differenz in}} & \multicolumn{2}{c|}{\shortstack{In der Ellipse\\berechnete}} & \multicolumn{2}{c}{\shortstack{Differenz in}} \\
Paris 1805. & Länge & Breite & Länge & Breite & Länge & Breite & Länge & Breite \\
\hline
Nov. 16.\,45203 & $29^{\circ}\,21^{\prime}\,30^{\prime\prime}$ & $30^{\circ}\,2^{\prime}\,32^{\prime\prime}$ & $-2^{\prime}\,7^{\prime\prime}$ & $-8^{\prime\prime}$ & $29^{\circ}\,22^{\prime}\,48^{\prime\prime}$ & $30^{\circ}\,1^{\prime}\,18^{\prime\prime}$ & $-0^{\prime}\,49^{\prime\prime}$ & $-1^{\prime}\,22^{\prime\prime}$ \\
17.\,36386 & $28\,51\,5$ & $29\,49\,40$ & $-0\,18$ & $+48$ & $28\,51\,55$ & $29\,48\,47$ & $+0\,32$ & $-0\,4$ \\
18.\,39927 & $28\,14\,28$ & $29\,32\,42$ & $+0\,10$ & $-2$ & $28\,14\,43$ & $29\,32\,8$ & $+0\,25$ & $-0\,36$ \\
23.\,32241 & $24\,41\,33$ & $27\,25\,5$ & $+0\,29$ & $-30$ & $24\,39\,54$ & $27\,25\,31$ & $-1\,10$ & $-0\,4$ \\
30.\,51095 & $15\,43\,40$ & $19\,25\,32$ & $+4\,0$ & $+4$ & $15\,42\,3$ & $19\,26\,26$ & $+2\,23$ & $+0\,58$ \\
Dec. 5.\,29581 & $2\,7\,19$ & $3\,20\,5$ & $+0\,8$ & $-40$ & $2\,7\,20$ & $3\,21\,26$ & $+0\,9$ & $+0\,40$ \\
\end{tabular}\endgroup\end{center}

\par\indent Dieser Vergleich zeigt, dass die Ellipse mit diesen Beobachtungen nicht ganz so gut übereinstimmt wie mit den Beobachtungen aus Marseille. Zugleich scheint sich daraus zu ergeben, 1) dass die Beobachtungen aus Marseille besser sind und 2) dass auch bei den anderen die Parabel größere Differenzen ergibt als die Ellipse. Dabei muss ich noch bemerken, dass die hier für die Ellipse angesetzten Differenzen eigentlich nicht die wahren sind und noch erheblich geändert werden müssen. Die \emph{berechneten} Längen und Breiten sind hier nämlich frei von Parallaxe und Aberration. Ich habe sie mit den beobachteten verglichen, nachdem diese von Parallaxe und Aberration befreit worden waren (so wie Sie sie mir mitgeteilt haben). Diese bereits vorgenommene Reduktion hängt aber von den Abständen des Kometen von der Erde ab. Die Reduktion wegen der Parallaxe ist umgekehrt proportional zum Abstand, die wegen der Aberration dagegen direkt proportional. Die Abstände fallen in der Parabel und der Ellipse jedoch sehr verschieden aus. Zum Beispiel:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{rlll}
Abstand in der Parabel: & Nov. 16 $=0.2489$, & Nov. 23 $=0.1761$, & Dec. 5 $=0.0638$ \\
in der Ellipse: & $=0.1794$ & $=0.1269$ & $=0.0460$ \\
\end{tabular}\endgroup\end{center}
\SourceLeaf{281}%
\par\indent Die Reduktion wegen der Parallaxe, die hier besonders beträchtlich ist, fällt für die Ellipse also ungefähr im Verhältnis 7:5 größer aus als für die Parabel, die Reduktion wegen der Aberration dagegen im selben Verhältnis kleiner. Da die beiden Reduktionen bei den Beobachtungen nicht einzeln angegeben sind und man aus den Angaben nur ihre Summe erschließen kann, und auch das nur bei den letzten vier Beobachtungen, müsste man die Reduktionen für die Ellipse neu berechnen. Diese Mühe habe ich mir nicht gemacht. Für die Parabel werden die Reduktionen dagegen so ausfallen, wie \textsc{Legendre} sie angenommen hat, da meine parabolischen Elemente so wenig von seinen abweichen. Schon durch bloßes Abschätzen erkennt man aber, dass die Beobachtung vom 5. Dezember, die einzige, die eine Meridianbeobachtung zu sein scheint, nach genauerer Reduktion noch viel besser mit den elliptischen Elementen übereinstimmen würde. Sollte ich \textsc{Bouvard}s ursprüngliche Rektaszensionen und Deklinationen noch zu Gesicht bekommen, werde ich sie auf dieselbe Weise mit meinen Elementen vergleichen wie die von \textsc{Thulis}. Vorerst habe ich diese Rechnungen beiseitegelegt, da sich über den Kometen nichts Bestimmteres sagen lassen wird, solange keine Beobachtungen bekannt werden, die den Zeitraum noch erweitern.

\par\indent \textsc{Legendre}s Werk, das Sie bei dieser Gelegenheit erwähnen, habe ich noch nicht gesehen. Ich habe mich absichtlich nicht darum bemüht, um bei der Arbeit an meiner Methode ganz in der Kette meiner eigenen Gedanken zu bleiben. Ein paar Worte, die \textsc{de la Lande} in der jüngsten \emph{Histoire de l'Astronomie}, 1805, fallen lässt, \emph{méthode des moindres quarrés}, bringen mich auf die Vermutung, dass ein Grundsatz, den ich schon seit zwölf Jahren bei mancherlei Rechnungen verwende und den ich auch in meinem Werk verwenden werde, obwohl er für meine Methode nicht wesentlich ist, --- dass dieser Grundsatz auch von \textsc{Legendre} verwendet worden ist. Im Übrigen dürfte es nur wenige Berührungspunkte geben, da unsere Arbeiten sehr verschiedene Gegenstände haben. Die Bestimmung einer Kometenbahn, bei der man eine Parabel voraussetzt, und die Bestimmung einer Planetenbahn, bei der man von jeder Hypothese absehen soll, erfordern eine ganz unterschiedliche Behandlung. Dem letzteren Problem ist mein Werk \emph{eigentlich} gewidmet, obwohl es auch zum ersteren vieles enthalten wird, was von mir selbst stammt.

\par\indent Ich bin übrigens überaus froh, dass ich die Methode, mit der ich die Bahnen von Ceres und Pallas berechnet hatte, nicht schon 1802 veröffentlicht habe, obwohl mich so viele dazu aufgefordert hatten. Denn seitdem habe ich weiter daran gearbeitet, die Methode selbst zu verbessern, besonders im vergangenen Winter, und in ihrer jetzigen Gestalt ähnelt sie ihrer ersten fast gar nicht mehr. Um davon einen Eindruck zu geben, will ich nur \emph{einen} Umstand erwähnen. Da das Problem so verwickelt ist, liegt es in der Natur der Sache, dass man bei der allerersten Annäherung einige Voraussetzungen machen muss, die nur näherungsweise richtig sind (wie zum Beispiel bei der Methode von Dr.~\textsc{Olbers} die Voraussetzung, dass die Sehnen bei der Erde und dem Kometen durch die mittleren Radiusvektoren im Verhältnis der Zeitabstände geschnitten werden). Voraussetzungen dieser Art liegen also auch bei meiner Methode der ersten Annäherung zugrunde. Sie weichen umso weniger von der Wahrheit ab, je kürzer die Zeitabstände sind. Man darf also die Beobachtungen, auf die man die erste Annäherung stützt, zeitlich nicht allzu weit auseinander wählen, weil man sonst wegen der nur näherungsweise richtigen Voraussetzung bei der ersten Rechnung zu weit von der Wahrheit entfernt bliebe und die Korrekturverfahren zu oft und mit zu großer Mühe wiederholen müsste. Doch konnte ich mit meiner Methode in ihrer Gestalt von 1802 bei Pallas gleich Beobachtungen verwenden, die 27 Tage auseinanderlagen. Viel weiter hätte ich allerdings nicht gehen wollen. Jetzt ist meine Methode dagegen so beschaffen, dass ich neulich, als ich die Beobachtungen von \textsc{Oriani} aus dem Jahr 1805, die Sie mir freundlicherweise mitgeteilt haben, für ein
\SourceLeaf{282}%
\emph{Beispiel} in meinem Werk verwenden wollte und sie also so behandeln musste, als wüsste ich von der Pallasbahn noch gar nichts, sogleich und mit dem besten Erfolg die äußersten, 71 Tage auseinanderliegenden Beobachtungen zugrunde legen konnte. Es besteht gar kein Zweifel, dass ich dabei noch beträchtlich weiter hätte gehen können.

\clearpage
%
\pdfbookmark[1]{Gauß an von Zach über Pallas und Juno (8. Juli 1806)}{de-pallasjuno18060708}
\Needspace{18\baselineskip}
\fancyhead[L]{\small GAUSS AN VON ZACH.}
\begin{center}
GAUSS AN VON ZACH.
\end{center}

\begin{center}
Monatliche Correspondenz. Band XIV. S. 187–192. August 1806.
\end{center}

\begin{flushright}
Braunschweig, 8. Juli 1806.
\end{flushright}

\par\indent --- --- --- Mithilfe der Mailänder Beobachtungen des Planeten \emph{Pallas} (M.\,C., Juliheft 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{S.~90}), die Sie mir freundlicherweise geschickt haben, habe ich neue Elemente (IX.) dieser Planetenbahn berechnet, die mit den Beobachtungen von \textsc{Oriani} möglichst genau übereinstimmen. Daraus habe ich die Opposition hergeleitet, was mit den zu stark abweichenden Elementen VIII nicht so gut möglich gewesen wäre. Das Ergebnis lautet:

\begin{center}
1805. Nov. 29.\ \ $11^{\mathrm{u}}\,18^{\mathrm{m}}\,17^{\mathrm{s}}$ mittlere Zeit in Seeberg.

Länge:\quad $67^{\circ}\,20^{\prime}\,42^{\prime\prime}9$

Südliche geozentrische Breite:\quad $54\;\;30\;\;54.9$
\end{center}

\par\indent Für eine Ephemeride zur nächsten Erscheinung der \emph{Pallas} habe ich meine neuen Elemente nun auf die drei Oppositionen von 1803, 1804, 1805 und die Beobachtungen von 1802 gestützt. Dabei zeigte sich, dass sich diese verschiedenen Positionen nicht mehr ganz genau durch eine reine Ellipse darstellen ließen. Das ist zweifellos eine Folge der bisher vernachlässigten Störungen. Die Abweichung bleibt aber gering und dürfte kaum eine Minute überschreiten. Insbesondere ergibt sich aus den Beobachtungen von 1803 eine um $44^{\prime\prime}$ größere, aus denen von 1805 eine um ebenso viel kleinere Bahnneigung als der für die folgenden Elemente angesetzte Mittelwert. Der Knoten scheint nach den Beobachtungen von 1802 etwa $45^{\prime\prime}$ hinter dem angesetzten Mittel zu liegen, nach denen von 1804 nur ebenso weit davor. Hier sind die neuen Elemente (IX.), nach denen die folgende Ephemeride berechnet worden ist:
\Needspace{19\baselineskip}
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{lr}
\multicolumn{2}{c}{Epoche im Meridian von Seeberg} \\
1802. & $143^{\circ}\,24^{\prime}\,1^{\prime\prime}1$ \\
1803. & $221\;32\;56.4$ \\
1804. & $299\;54\;42.5$ \\
1805. & $18\;3\;37.8$ \\
1806. & $96\;12\;33.2$ \\
1807. & $174\;21\;18.5$ \\
\end{tabular}\endgroup\end{center}
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{lr}
tägliche mittlere tropische Bewegung .\ .\ . & $770^{\prime\prime}7816$ \\
Länge des Aphels 1805 .\ .\ .\ . & $301^{\circ}\,11^{\prime}\,31^{\prime\prime}1$ \\
Länge des aufsteigenden Knotens 1805 . & $172\;30\;5.8$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.2453840$ \\
Logarithmus der mittleren Entfernung .\ .\ . & $0.4421021$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ .\ . & $34^{\circ}\,37^{\prime}\,8^{\prime\prime}1$ \\
\end{tabular}\endgroup\end{center}

\par\indent Nach diesen Elementen würde die nächste Opposition am 4. Mai 1807 um 21 Uhr bei $223^{\circ}\,53^{\prime}$ Länge und $42^{\circ}\,18^{\prime}$ nördlicher geozentrischer Breite eintreten. Die Zeit wird zeigen, inwieweit diese Rechnung zutrifft. Meine Ephemeride habe ich gleich an Herrn Prof. \textsc{Harding} geschickt. Er wird danach eine Karte zeichnen, und ich hoffe, Sie werden uns bald in der M.\,C. damit beschenken.
\Needspace{15\baselineskip}
\SourceLeaf{283}%
\par\indent Meine nächste Arbeit wird nun \emph{Juno} betreffen. An meinen Elementen V wird wenig zu verbessern sein. Ich habe auch diese Rechnung bereits begonnen. Hier ist vorläufig mein Vergleich der Elemente V mit den letzten drei Beobachtungen, die Herr \textsc{Bessel} im Mai angestellt hat:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{l|l|l|l|l}
& \multicolumn{2}{c|}{Berechnete} & \multicolumn{2}{c}{Unterschied in} \\
\shortstack{Mittlere Zeit\\in Lilienthal} & Rektaszension & \shortstack{Nördliche\\Deklination} & Rektaszension & Deklination \\
\hline
1806. Mai 17.\ $11^{\mathrm{u}}\,47^{\mathrm{m}}\,59^{\mathrm{s}}$ & $165^{\circ}\;4^{\prime}\;11^{\prime\prime}$ & $9^{\circ}\;30^{\prime}\;36^{\prime\prime}$ & $+0^{\prime}\,51^{\prime\prime}$ & $+38^{\prime\prime}$ \\
19.\ $11\;\;1\;\;38$ & $165\;\;16\;\;34$ & $9\;\;29\;\;23$ & $+0\;\;33$ & $-4$ \\
23.\ $11\;\;31\;\;\;2$ & $165\;\;44\;\;57$ & $9\;\;25\;\;13$ & $+1\;\;11$ & $0$ \\
\cline{3-5}
& & Mittel & $+52^{\prime\prime}$ & $+11^{\prime\prime}$ \\
\end{tabular}\endgroup\end{center}

\par\indent Sobald ich die Elemente der \emph{Juno} verbessert habe, werde ich auch für sie gleich eine Ephemeride berechnen und sie Ihnen und Herrn Prof. \textsc{Harding} mitteilen. Zuletzt werde ich dieselbe Arbeit noch für \emph{Ceres} vornehmen, da ich hoffe, dass bis dahin mehr Beobachtungen aus der Zeit um die Opposition bekannt sein werden als bisher. [Der geozentrische Lauf der Pallas nach den Elementen IX ist vom 7. Dezember 1806 bis zum 21. September 1807 in Abständen von drei Tagen jeweils für 12 Uhr, Mitternacht in Seeberg, angegeben. Rektaszension und Deklination sind in Minuten angegeben, der Abstand von der Erde auf drei und die Lichtstärke auf vier Dezimalstellen.]
\clearpage
%
\pdfbookmark[1]{Gauß an Bode über Pallas und Juno (30. Juli 1806)}{de-bode18060730}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\GaussNewcommand{\thefootnote}{*)}
\expandafter\def\csname HistoricalNoteText24\endcsname{Juno erreicht Ende April 1807 ihr Aphel.}
\expandafter\def\csname HistoricalNoteText25\endcsname{Daraufhin teilte ich Herrn Dr. \textsc{Gauss} meine Beobachtungen der Ceres am M.\,Q. vom 10. und 12. Januar mit, ebenso einige weitere, die Herr Dr. \textsc{Koch} in Danzig angestellt hat und die weiter unten folgen. \textsc{Bode.}}
%
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-283-lower}{}
\begin{center}
GAUSS AN BODE.
\end{center}

\begin{center}
Astronomisches Jahrbuch für 1809. S. 215–219. Berlin 1806.
\end{center}

\begin{flushright}
Braunschweig, 30. Juli 1806.
\end{flushright}

\par\indent In meinem letzten Brief habe ich Ew. --- versprochen, Ihnen die Ergebnisse meiner neuesten Rechnungen über die neuen Planeten mitzuteilen, sobald ich damit fertig sei. Ich beeile mich nun, dieses Versprechen einzulösen.

\par\indent Meine Beobachtungen der Pallas vom Februar dieses Jahres habe ich Ihnen bereits mitgeteilt (siehe \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=147}{S.~137} [\hyperlink{native-272}{S.~267} dieses Bandes]). Für die letzte Verbesserung der Elemente habe ich jedoch nur die in Mailand gemachten Beobachtungen verwendet, die inzwischen auch im \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{Juliheft der M.\,C.} abgedruckt sind. Dies sind demnach meine neuesten elliptischen Elemente der Pallas.

\begin{center}
\emph{Elemente der Pallas.} (IX.)

Epochen der Länge, Meridian von Seeberg.
\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
1802.  & $143^{\circ}\,24^{\prime}\,1^{\prime\prime}1$ \\
1803.  & $221\;32\;56.4$ \\
1804.  & $299\;54\;42.5$ \\
1805.  & $18\;3\;37.8$ \\
1806.  & $96\;12\;33.2$ \\
1807.  & $174\;21\;28.5$ \\
\end{tabular}\endgroup\end{center}
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
tägliche mittlere Bewegung .\ .\ .\ .\ . & $770^{\prime\prime}7816$ \\
Aphel 1806 .\ .\ .\ .\ .\ .\ .\ . & $301^{\circ}\,12^{\prime}\,21^{\prime\prime}$ \\
aufsteigender Knoten 1806 .\ .\ .\ . & $172\;30\;56$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $34\;37\;8$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.245384$ \\
Logarithmus der Halbachse .\ .\ .\ .\ . & $0.4421021$ \\
\end{tabular}\endgroup\end{center}
\SourceLeaf{284}%
\par\indent Nach diesen Elementen habe ich den Lauf der Pallas für ihre nächste Erscheinung berechnet. Ich habe die Ehre, die Ephemeride hier beizufügen. Prof. \textsc{Harding} hat wieder eine Karte dazu angefertigt, die Herr \textsc{v. Zach} für die M.\,C. stechen lassen wird. Von Prof. \textsc{Harding}s Atlas, der für die Beobachtung der Asteroiden so notwendig ist, werden schon demnächst ein paar Blätter erscheinen.

\par\indent Auch die hier gemachten Beobachtungen der Juno habe ich Ihnen bereits mitgeteilt (siehe \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=147}{S.~137} [\hyperlink{native-272}{S.~267} dieses Bandes]). Soweit ich bisher sehe, waren es die ersten in diesem Jahr. Auch hier habe ich zur Verbesserung der Elemente hauptsächlich die Beobachtungen von \textsc{Oriani} verwendet, die im \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=98}{Juliheft der M.\,C.} abgedruckt sind.

\begin{center}
VI. \emph{Elemente der Juno.}

Epochen der mittleren Länge. Meridian von Seeberg.
\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
1805.  & $42^{\circ}\,35^{\prime}\,7^{\prime\prime}3.$ \\
1806.  & $125^{\circ}\,11^{\prime}\,20^{\prime\prime}1.$ \\
1807.  & $207^{\circ}\,47^{\prime}\,33^{\prime\prime}0$ \\
\end{tabular}\endgroup\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
Länge des Aphels 1806 .\ .\ . & $233^{\circ}\,17^{\prime}\,1^{\prime\prime}$ \\
Länge des aufsteigenden Knotens 1806  & $171\;4\;57$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $13\;3\;28^{\prime\prime}4$ \\
tägliche mittlere tropische Bewegung . & $814^{\prime\prime}720$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ . & $0.2549441$ \\
Logarithmus der Halbachse .\ .\ .\ . & $0.4260480$ \\
\end{tabular}\endgroup\end{center}

\par\indent Die nach diesen Elementen berechnete Ephemeride habe ich auch schon Herrn Prof. \textsc{Harding} mitgeteilt, damit er danach die Karte zeichnen kann. Sie erhalten hier eine Abschrift davon. Im nächsten Jahr wird es jedoch äußerst schwierig sein, Juno zu beobachten. Schon in diesem Jahr war sie äußerst lichtschwach, und im nächsten wird sie nicht einmal halb so hell erscheinen wie in diesem\HistoricalNote{24}. [Der Lauf der Juno vom 7. Dezember 1806 bis zum 21. September 1807 ist in Abständen von drei Tagen für 12 Uhr in Seeberg angegeben, mit Rektaszension und Deklination auf die Minute genau.] Die $\Opposition$ der $\Pallas$ tritt demnach am 4. Mai 1807 um 21 Uhr bei $223^{\circ}\,53^{\prime}$ Länge und $42^{\circ}\,18^{\prime}$ nördlicher Breite ein.

\par\indent Über Ceres habe ich dieses Jahr noch keine weiteren Rechnungen angestellt. Mir fehlen noch gute Beobachtungen in der Nähe der Opposition. Da die $\Ceres$ eine so günstige Lage hatte, zweifle ich nicht daran, dass diese $\Opposition$ an mehreren Orten gut beobachtet worden sein wird. Sollten Sie solche Beobachtungen haben, wäre es mir eine Gefälligkeit, wenn Sie sie mir \emph{bald} mitteilen. Gern werde ich Ihnen dann auch die Ergebnisse daraus zuschicken\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{25}\GaussNewcommand{\thefootnote}{*)}.

\clearpage
\endgroup
%
\pdfbookmark[1]{Gauß an von Zach über Juno (25. August 1806)}{de-zach18060825}
\Needspace{15\baselineskip}
\fancyhead[L]{\small GAUSS AN VON ZACH.}
\begin{center}
GAUSS AN VON ZACH.
\end{center}

\begin{center}
Monatliche Correspondenz. Band XIV. S. 377–382. Oktober 1806.
\end{center}

\begin{flushright}
Braunschweig, 25. August 1806.
\end{flushright}

\par\indent --- --- --- Anbei erhalten Sie die Ephemeride für Juno. Sie ist zwar schon seit einiger Zeit fertig, doch ich hatte immer gehofft, die für \emph{Ceres} zugleich beifügen zu können. Von Ceres habe ich aber noch immer keine ganz zuverlässigen Beobachtungen aus der Zeit um die
\SourceLeaf{285}%
Opposition. --- Sollte ich nicht bald gute Beobachtungen von ihr erhalten, werde ich die Elemente vorerst mit den Beobachtungen von \textsc{Pasquich} verbessern müssen, die nach seinem eigenen Urteil nicht sehr zuverlässig sind. Die Beobachtungen von \textsc{Harding} und ein paar, die mir \textsc{Bode} mitgeteilt hat, liegen zeitlich schon etwas weiter von der Opposition entfernt. Sollte man sie nicht auch in Mailand beobachtet haben?

\par\indent Die Elemente, nach denen die Ephemeride der \emph{Juno} berechnet wurde, sind folgende:

\begin{center}
VI. \emph{Elemente der Juno.}
\end{center}

\Needspace{18\baselineskip}
\begin{center}
Epoche der Länge im Meridian von Seeberg
\end{center}
\[
\left\{\begin{array}{ll}
1805. & 42^{\circ}\,35^{\prime}\,7^{\prime\prime}3\\
1806. & 125\;11\;20.1\\
1807. & 207\;47\;33.0
\end{array}\right.
\]
\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
tägliche mittlere tropische Bewegung  & $814^{\prime\prime}7201$ \\
Länge des Aphels 1806 .\ .\ . & $233^{\circ}\,17^{\prime}\,1^{\prime\prime}$ \\
Länge des aufsteigenden Knotens 1806  & $171^{\circ}\,4^{\prime}\,57^{\prime\prime}4$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ . & $0.254944$ \\
Logarithmus der Halbachse .\ .\ .\ . & $0.4260480$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $13^{\circ}\,3^{\prime}\,28^{\prime\prime}4$ \\
\end{tabular}\endgroup\end{center}

\par\indent Prof. \textsc{Harding} schreibt mir, er habe beide Karten schon größtenteils fertiggestellt. Eine Unpässlichkeit verzögere nur noch den Vergleich mit dem Himmel selbst. Er hofft, sie Ihnen bald zuschicken zu können.

\Needspace{15\baselineskip}
\par\indent Die Lichtstärke der \emph{Juno} im nächsten Jahr habe ich in meiner Ephemeride nicht angegeben, weil ich sie diesmal nach einer neuen, besonders bequemen Methode berechnet habe, bei der der Abstand des Planeten von der Sonne überhaupt nicht in die Rechnung eingeht. Zur Übersicht gebe ich aber doch drei berechnete Werte für die Lichtstärke an, aus denen hervorgeht, wie außerordentlich schwierig die Beobachtung der Juno im nächsten Jahr sein wird:

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
1807 Januar 12 .\ . & $0.00661,$ \\
Mai 18 .\ . & $0.01600,$ \\
Sept. 21 .\ . & $0.00709$ \\
\end{tabular}\endgroup\end{center}

\par\indent In diesem Jahr betrug die größte Lichtstärke im März immerhin noch $0.03983$ (M.\,C., Band~XI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=492}{S.~478} [\hyperlink{native-270}{S.~265} dieses Bandes]). 1807 wird sie also, wenn sie am größten ist, nicht einmal halb so groß sein. --- Die eben erwähnte neue Methode verkürzt die Rechnung so sehr, dass ich auf einer gewöhnlichen Oktavseite 15 vollständige Rechnungen unterbringe, wenn die Positionen der Sonne als bereits gegeben gelten.

\par\indent [Der geozentrische Lauf der Juno vom 12. Januar bis zum 21. September 1807 ist in Abständen von drei Tagen für 12 Uhr, Mitternacht in Seeberg, dargestellt. Rektaszension und Deklination sind auf die Minute, der Abstand von der Erde auf drei Dezimalstellen genau angegeben.]

\clearpage
%
\pdfbookmark[1]{Gauß an von Zach über Ceres (3. Januar 1807)}{de-zach18070103}
\begingroup
\GaussNewcommand{\thefootnote}{*)}
%
\Needspace{34\baselineskip}
\begin{center}
GAUSS AN VON ZACH.
\end{center}

\begin{center}
Monatliche Correspondenz. Band XV. S. 152–157. Februar 1807.
\end{center}

\begin{flushright}
Braunschweig, 3. Januar 1807.
\end{flushright}

\par\indent --- --- --- Ich habe die Ehre, Ihnen hier die Ephemeride für den Lauf der \emph{Ceres} zu übersenden
die Elemente für ihre Berechnung konnte ich mangels anderer\HistoricalNote{26} nur auf die Beobachtung der letzten Opposition durch Herrn Professor
\SourceLeaf{286}%
\textsc{Pasquich} (M.\,C., Band~XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=200}{S.~192}; Band~XIV, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=102}{S.~92}) stützen. Ihre weitere Verbesserung muss ich mir daher vorbehalten, bis ich zuverlässigere Beobachtungen erhalte.
Es waren die folgenden:

\begin{center}
XI. \emph{Elemente.}
\end{center}

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{ll}
\multicolumn{2}{l}{Epoche der Länge im Meridian von} \\
\quad Seeberg 1806 .\ .\ .\ .\ .\ .\ .\ . & $108^{\circ}\,19^{\prime}\,34^{\prime\prime}7$ \\
Länge des Aphels 1806 .\ .\ . & $326\;37\;59$ \\
Länge des aufsteigenden Knotens$\cdot$1806  & $80\;53\;23$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $10\;37\;33.7$ \\
Mittlere jährliche tropische Bewegung  & $78^{\circ}\,9^{\prime}\,23^{\prime\prime}3$ \\
Mittlere tägliche tropische Bewegung . & $770^{\prime\prime}8584$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0783486$ \\
Log. der Halbachse .\ .\ .\ .\ .\ . & $0.4420728$ \\
\end{tabular}\endgroup\end{center}

\par\indent Mein Werkchen über die Bestimmung der Planetenbahnen usw., dem ich den größten Teil meiner Zeit gewidmet habe, nähert sich der Vollendung. Bisher habe ich 22 Bogen Manuskript ausgearbeitet und bin gerade dabei, die ausführlichen Beispiele einzutragen. Eines stammt von der \emph{Juno}, bei der die Zwischenzeit 22 Tage beträgt. Beim zweiten, von der \emph{Pallas}, sind es 71 Tage. Das dritte, von der \emph{Ceres}, bei dem es 118 Tage waren, habe ich wieder gestrichen, um mit einem anderen, bei dem es 260 Tage sind, die große Allgemeinheit der Methode noch besser zu zeigen. In all diesen Beispielen lässt sie sich unmittelbar anwenden, ohne dass man irgendetwas über die Bahn als bereits bekannt voraussetzt. Das Ganze wird im Druck etwa 30 Bogen umfassen. Bei den gegenwärtigen Verhältnissen, fürchte ich, wird es in Deutschland vielleicht einige Mühe kosten, einen zuverlässigen Verleger zu finden. --- --- --- [Der geozentrische Lauf der Ceres vom 19. Dezember 1806 bis zum 21. September 1807 ist ebenso dargestellt, wie ich oben auf \hyperlink{native-283}{S.~278} dieses Bandes für die Pallas angedeutet habe. Nur ist die Lichtstärke auf fünf Delimalen genau bestimmt, dort waren es vier.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauß an von Zach über Pallas und Ceres (10. März 1807)}{de-zach18070310}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage
\fancyhead[L]{\small GAUSS AN VON ZACH.}
\hypertarget{native-286-lower}{}
\begin{center}
\textbf{GAUSS AN VON ZACH.}

\hrulefill

Monatliche Correspondenz. Band XV. S. 377. 378. April 1807.

\hrulefill
\end{center}

\begin{flushright}
Braunschweig, 10. März 1807.
\end{flushright}

\par\indent Hiermit habe ich die Ehre, Ihnen meine ersten Beobachtungen der \emph{Pallas} in diesem Jahr zu übersenden. Das schlechte Wetter hat mich bisher daran gehindert, die Beobachtungen fortzusetzen.

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l|l|l}
1807 & Mittlere Zeit & \shortstack{Scheinbare\\Rektaszension $\Pallas$} & \shortstack{Scheinbare nördliche\\Deklination $\Pallas$} \\
\hline
Februar 28 & $11^{\mathrm u}\,55^{\mathrm m}\,42^{\mathrm s}$ & $236^{\circ}\;48^{\prime}\;6^{\prime\prime}$ & $8^{\circ}\;10^{\prime}\;15^{\prime\prime}$ \\
März \phantom{0}3 & $12\;\;55\;\;25$ & $237\;\;15\;\;5$ & $8\;\;54\;\;19$ \\
--- \phantom{0}5 & $12\;\;22\;\;2$ & $237\;\;30\;\;41$ & $9\;\;24\;\;52$ \\
\end{tabular}\endgroup\end{center}

\par\indent Die ersten beiden Beobachtungen sind weniger zuverlässig, besonders was die Deklinationen angeht. Die dritte dagegen, die unter günstigeren Umständen gemacht wurde, ist so genau, wie es meine Hilfs%
\SourceLeaf{287}%
mittel erlauben. Zum Vergleich dienten am fünften März zwei Sterne neunter Größe aus der \emph{Hist. cél.}, deren scheinbare Positionen wie folgt angenommen wurden

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l}
Rektaszension & Nördliche Deklination \\
\hline
$237^{\circ}\;19^{\prime}\;12^{\prime\prime}$ & $9^{\circ}\;27^{\prime}\;50^{\prime\prime}$ \\
$237\;\;31\;\;13$ & $9\;\;28\;\;8$ \\
\end{tabular}\endgroup\end{center}

\par\indent Nach diesen Beobachtungen gibt meine Ephemeride die Deklinationen genau an. Die Rektaszensionen sind darin um 12 bis 13 Minuten zu groß. Diese Abweichung scheint noch zuzunehmen. Für die Mailänder Beobachtungen der \emph{Ceres} von 1806 danke ich Ihnen sehr. Dadurch habe ich nun auch diese Opposition mit der gewünschten Genauigkeit bestimmt. Allerdings finde ich, dass die Deklination am 4. Januar um 1 Minute zu klein ist und $29^{\circ}\;21^{\prime}\;29^{\prime\prime}3$ betragen sollte (Februarheft 1807, \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n164/mode/1up}{S.~159}). Das ist kein Schreibfehler, denn auch die Breite ist zu klein, und Herr \textsc{Carlini} muss sich zufällig auch bei der aus den Elementen berechneten Breite um 1 Minute geirrt haben. Machen Sie diesen geschickten Astronomen doch bei Gelegenheit darauf aufmerksam. Mein letztes Ergebnis stimmt fast genau mit dem von Herrn \textsc{Carlini} berechneten überein. Ich finde die Opposition am 3. Januar 1806 um $12^{\mathrm u}\,20^{\mathrm m}\,12^{\mathrm s}$ mittlerer Zeit in Mailand bei $103^{\circ}\;1^{\prime}\;9^{\prime\prime}4$ wahrer Länge und $6^{\circ}\;28^{\prime}\;32^{\prime\prime}4$ geozentrischer nördlicher Breite. Mit der Verwendung dieses Ergebnisses werde ich nun warten, bis auch die diesjährige Opposition beobachtet worden ist.

\clearpage
\endgroup
%
\pdfbookmark[1]{Die Benennung der Vesta (1807)}{de-vesta1807}
\begingroup
\GaussNewcommand{\VestaAltarBody}{\hbox{\vrule width0pt height6.2916667bp depth0pt\pdfliteral{q 0 g 0.0000000 4.2916667 m 0.0000000 4.1666667 l 0.1666667 4.1250000 l 0.1666667 3.2500000 l 0.3750000 3.2083333 l 0.3750000 2.9166667 l 0.6666667 2.9166667 l 0.6666667 3.2083333 l 0.8750000 3.2500000 l 0.8750000 3.3750000 l 1.0416667 3.4166667 l 1.0833333 3.6250000 l 1.4166667 3.6250000 l 1.4583333 3.7916667 l 1.7500000 3.7916667 l 1.7916667 3.9583333 l 1.9583333 3.9583333 l 2.0000000 3.7916667 l 2.1250000 3.7916667 l 2.1666667 3.9583333 l 2.2916667 3.9583333 l 2.3333333 3.7916667 l 2.5000000 3.7916667 l 2.5416667 3.9583333 l 2.8333333 3.9583333 l 2.8750000 3.9166667 l 2.8750000 3.6250000 l 3.0416667 3.6250000 l 3.0416667 3.7500000 l 3.2083333 3.7916667 l 3.2500000 3.9583333 l 3.5833333 3.9583333 l 3.6250000 3.7916667 l 3.7500000 3.7916667 l 3.7916667 3.9583333 l 4.1250000 3.9583333 l 4.1666667 3.7916667 l 4.2916667 3.7916667 l 4.3333333 3.9583333 l 4.4583333 3.9583333 l 4.5000000 3.7916667 l 5.0000000 3.7916667 l 5.0000000 3.9166667 l 5.1666667 3.9583333 l 5.2083333 3.7916667 l 5.5416667 3.7916667 l 5.5833333 3.7500000 l 5.5833333 2.0000000 l 5.7500000 1.9583333 l 5.7500000 0.9166667 l 5.7083333 0.8750000 l 4.8750000 0.8750000 l 4.8333333 0.7083333 l 4.3333333 0.7083333 l 4.2916667 0.8750000 l 3.9583333 0.8750000 l 3.9583333 0.7500000 l 3.7916667 0.7083333 l 3.7500000 0.8750000 l 2.5416667 0.8750000 l 2.5000000 1.0416667 l 1.6250000 1.0416667 l 1.5833333 1.2500000 l 1.4583333 1.2500000 l 1.4166667 1.4166667 l 0.7083333 1.4166667 l 0.6666667 1.4583333 l 0.6666667 1.9583333 l 0.3750000 1.9583333 l 0.3750000 1.6250000 l 0.5416667 1.5833333 l 0.5416667 0.9166667 l 0.3750000 0.8750000 l 0.3750000 0.3750000 l 0.5000000 0.3750000 l 0.5416667 0.2083333 l 1.7500000 0.2083333 l 1.7916667 0.0000000 l 1.9583333 0.0000000 l 2.0000000 0.2083333 l 2.8333333 0.2083333 l 2.8750000 0.0000000 l 3.3750000 0.0000000 l 3.4166667 0.2083333 l 4.8333333 0.2083333 l 4.8750000 0.0000000 l 5.1666667 0.0000000 l 5.2083333 0.2083333 l 6.0833333 0.2083333 l 6.0833333 0.3333333 l 6.2500000 0.3750000 l 6.2916667 0.5416667 l 6.4583333 0.5416667 l 6.4583333 0.7083333 l 6.2500000 0.7500000 l 6.2916667 0.9166667 l 6.4583333 0.9166667 l 6.4583333 1.0416667 l 6.2500000 1.0833333 l 6.2500000 1.5833333 l 6.4583333 1.6250000 l 6.4583333 1.9583333 l 6.2500000 2.0000000 l 6.2916667 2.1666667 l 6.4583333 2.1666667 l 6.4583333 2.3333333 l 6.2500000 2.3750000 l 6.2500000 2.6666667 l 6.4583333 2.7083333 l 6.4583333 2.8750000 l 6.2500000 2.9166667 l 6.2500000 3.2083333 l 6.4583333 3.2500000 l 6.4583333 4.1250000 l 6.2916667 4.1250000 l 6.2500000 4.2916667 l 5.0416667 4.2916667 l 5.0000000 4.4583333 l 4.8750000 4.4583333 l 4.8333333 4.2916667 l 4.1666667 4.2916667 l 4.1250000 4.4583333 l 4.2916667 4.5000000 l 4.3333333 4.7083333 l 4.4583333 4.7083333 l 4.4583333 5.3750000 l 4.2916667 5.4166667 l 4.2916667 5.7500000 l 4.1666667 5.7500000 l 4.1250000 5.9166667 l 3.2500000 5.9166667 l 3.2083333 5.9583333 l 3.2083333 6.2916667 l 2.7083333 6.2916667 l 2.7083333 5.9583333 l 2.6666667 5.9166667 l 2.3333333 5.9166667 l 2.2916667 6.0833333 l 1.7916667 6.0833333 l 1.7916667 5.7916667 l 1.9583333 5.7916667 l 2.0000000 5.5833333 l 2.1666667 5.5416667 l 2.1666667 5.0416667 l 2.0000000 5.0000000 l 2.0000000 4.7083333 l 2.1666667 4.6666667 l 2.1666667 4.5000000 l 2.1250000 4.4583333 l 1.6250000 4.4583333 l 1.5833333 4.2916667 l 0.3750000 4.2916667 l 0.3333333 4.1250000 l 0.1666667 4.1250000 l 0.1250000 4.2916667 l h f* Q}\kern6.4583333bp}}
%
\clearpage\fancyhead[L]{\small VESTA.}
\begin{center}
\textbf{VESTA.}

\hrulefill

Monatliche Correspondenz. Band XV. S. 502–508. Mai 1807.

\hrulefill
\end{center}

--- --- ---

\par\indent „Sobald ich mit einiger Gewissheit annehmen konnte“, (schreibt uns Dr. \textsc{Olbers} am 22. April) „dass ich tatsächlich der erste Entdecker dieses neuen Planeten war, bat ich unseren unvergleichlichen \textsc{Gauss}, der sich um all diese kleinen Planeten so außerordentliche Verdienste erworben hat, einen Namen und ein Zeichen für ihn zu bestimmen. Dr. \textsc{Gauss} hat meine Bitte erfüllt. ‚Sie bitten mich‘, antwortete er, ‚so eindringlich, die Ehre anzunehmen und Pate Ihres Planeten zu sein, dass ich sie nicht ablehnen kann, so wenig Anspruch ich auch darauf habe. So sei es also. Ich weiß dem Planeten keinen schöneren Namen zu geben als den der Göttin, die die Völker der Antike zur Schutzgöttin der reinen Sitten, der makellosen Tugend und des häuslichen Glücks machten. Wenn Sie meine Wahl also nicht unpassend finden, dann heiße Ihr Töchterchen \emph{Vesta!}‘ Ich finde den Namen sehr glücklich gewählt. Als Zeichen hat Herr Dr. \textsc{Gauss} die symbolische Darstellung des heiligen Feuers gewählt, das auf dem Altar der Göttin brennt \VestaAltarBody{}. Auch dieses Zeichen scheint mir in jeder Hinsicht seinem Zweck zu entsprechen.“

\begin{flushright}
[\textsc{von Zach.}]
\end{flushright}
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauß an Bode über Vesta (8. Mai 1807)}{de-bode18070508}
\begingroup
\GaussNewcommand{\VestaAltarRA}{\hbox{\vrule width0pt height6.4166667bp depth0pt\pdfliteral{q 0 g 0.0000000 4.4583333 m 0.0000000 2.8750000 l 0.1666667 2.8333333 l 0.1666667 2.5000000 l 0.0000000 2.4583333 l 0.0000000 1.7916667 l 0.1666667 1.7500000 l 0.1666667 1.4166667 l 0.0000000 1.3750000 l 0.0000000 0.5416667 l 0.1666667 0.5000000 l 0.1666667 0.3333333 l 0.2916667 0.3333333 l 0.3333333 0.1666667 l 3.2083333 0.1666667 l 3.2500000 0.0000000 l 3.5416667 0.0000000 l 3.5833333 0.1666667 l 4.2500000 0.1666667 l 4.2916667 0.3333333 l 4.7916667 0.3333333 l 4.8333333 0.1666667 l 5.5416667 0.1666667 l 5.5833333 0.3333333 l 5.8750000 0.3333333 l 5.8750000 0.5000000 l 6.0833333 0.5416667 l 6.0833333 2.8333333 l 5.8750000 2.8750000 l 5.8750000 3.1666667 l 6.0833333 3.2083333 l 6.0833333 4.0833333 l 5.9166667 4.0833333 l 5.8750000 4.2500000 l 5.7083333 4.2916667 l 5.7083333 4.4583333 l 5.0416667 4.4583333 l 5.0000000 4.6250000 l 4.6666667 4.6250000 l 4.6250000 4.4583333 l 4.2916667 4.4583333 l 4.2500000 4.6250000 l 4.0833333 4.6666667 l 4.0833333 5.7083333 l 3.9583333 5.7083333 l 3.9166667 5.8750000 l 3.7500000 5.8750000 l 3.7083333 6.0833333 l 3.0416667 6.0833333 l 3.0000000 6.2500000 l 2.8333333 6.2916667 l 2.8333333 6.4166667 l 2.5000000 6.4166667 l 2.4583333 6.2500000 l 1.9583333 6.2500000 l 1.9583333 6.1250000 l 1.7916667 6.0833333 l 1.7916667 4.8333333 l 1.6250000 4.7916667 l 1.5833333 4.6250000 l 0.1666667 4.6250000 l 0.1666667 4.5000000 l h 0.5000000 3.7083333 m 0.6666667 3.7500000 l 0.7083333 3.9583333 l 2.1250000 3.9583333 l 2.1666667 4.1250000 l 2.4583333 4.1250000 l 2.5000000 3.9583333 l 5.0000000 3.9583333 l 5.0416667 3.7500000 l 5.2083333 3.7083333 l 5.2083333 2.5000000 l 5.0416667 2.4583333 l 5.0416667 2.1666667 l 5.2083333 2.1250000 l 5.2083333 1.2500000 l 5.0416667 1.2083333 l 5.0000000 1.0416667 l 1.4166667 1.0416667 l 1.3750000 1.2083333 l 0.7083333 1.2083333 l 0.6666667 1.3750000 l 0.5000000 1.4166667 l 0.5000000 2.2916667 l 0.6666667 2.3333333 l 0.6666667 3.3750000 l 0.5000000 3.4166667 l h f* Q}\kern6.0833333bp}}
\GaussNewcommand{\VestaAltarDecl}{\hbox{\vrule width0pt height6.4583333bp depth0pt\pdfliteral{q 0 g 1.9583333 6.2916667 m 1.9583333 6.1250000 l 1.7916667 6.0833333 l 1.7500000 5.9166667 l 1.6250000 5.9166667 l 1.6250000 4.8750000 l 1.5833333 4.8333333 l 0.3333333 4.8333333 l 0.3333333 4.7083333 l 0.1666667 4.6666667 l 0.1666667 4.3333333 l 0.0000000 4.2916667 l 0.0000000 3.7916667 l 0.1666667 3.7500000 l 0.1666667 3.2500000 l 0.0000000 3.2083333 l 0.0000000 0.7500000 l 0.1666667 0.7083333 l 0.1666667 0.5416667 l 0.2916667 0.5416667 l 0.3333333 0.3750000 l 0.8333333 0.3750000 l 0.8750000 0.5416667 l 1.3750000 0.5416667 l 1.4166667 0.5000000 l 1.4166667 0.2083333 l 3.2083333 0.2083333 l 3.2500000 0.0000000 l 3.7500000 0.0000000 l 3.7916667 0.2083333 l 5.5416667 0.2083333 l 5.5416667 0.3333333 l 5.7083333 0.3750000 l 5.7500000 0.5416667 l 5.8750000 0.5416667 l 5.8750000 4.2916667 l 5.7500000 4.2916667 l 5.7083333 4.4583333 l 5.2083333 4.4583333 l 5.1666667 4.6666667 l 4.3333333 4.6666667 l 4.2916667 4.8333333 l 4.1250000 4.8333333 l 4.0833333 4.8750000 l 4.0833333 5.7500000 l 3.9583333 5.7500000 l 3.9166667 5.9166667 l 3.7500000 5.9583333 l 3.7500000 6.0833333 l 3.0416667 6.0833333 l 3.0000000 6.2916667 l 2.8750000 6.2916667 l 2.8333333 6.4583333 l 2.5000000 6.4583333 l 2.4583333 6.2916667 l h 0.5000000 3.7500000 m 0.6666667 3.7916667 l 0.7083333 3.9583333 l 0.8333333 3.9583333 l 0.8750000 4.1666667 l 1.3750000 4.1666667 l 1.4166667 3.9583333 l 2.8333333 3.9583333 l 2.8750000 3.7916667 l 3.2083333 3.7916667 l 3.2500000 3.9583333 l 4.6250000 3.9583333 l 4.6666667 3.7916667 l 4.8750000 3.7500000 l 4.8750000 3.2500000 l 5.0416667 3.2083333 l 5.0416667 2.5416667 l 5.2083333 2.5000000 l 5.2083333 1.4583333 l 5.0416667 1.4166667 l 5.0000000 1.2500000 l 4.8750000 1.2500000 l 4.8333333 1.0416667 l 3.7916667 1.0416667 l 3.7500000 1.2500000 l 1.4166667 1.2500000 l 1.3750000 1.4166667 l 0.7083333 1.4166667 l 0.6666667 1.5833333 l 0.5000000 1.6250000 l h f* Q}\kern5.8750000bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\SourceLeaf{288}%
\begin{center}
\textbf{GAUSS AN BODE.}

\hrulefill

Astronomisches Jahrbuch für 1810. S. 210–214. Berlin 1807.

\hrulefill
\end{center}

\begin{flushright}
Braunschweig, den 8. Mai 1807.
\end{flushright}

\par\indent Ew. --- danke ich sehr für die Beobachtungen der Vesta, die Sie mir freundlicherweise mitgeteilt haben. Ich hätte Ihnen die Ergebnisse, die ich schon vor 18 Tagen gefunden hatte, geschickt, wenn ich nicht zunächst Anlass gehabt hätte, ihnen zu misstrauen, und später Grund zu der Erwartung gehabt hätte, sie bald verbessern zu können. Das ist auch jetzt noch nicht möglich, wie Sie im Folgenden sehen werden.

\par\indent Ich habe Vesta nur an zwei Abenden beobachtet. Der hohe Stand des Planeten erschwerte mir bald die Beobachtungen, und ich konnte sie danach umso eher aufgeben, als die Herren \textsc{Olbers} und \textsc{Harding} so freundlich waren, mir ihre Beobachtungen an jedem Posttag zuzuschicken. Hier sind meine beiden Beobachtungen.

\begin{center}\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l|l}
& \multicolumn{2}{c}{Scheinbare} \\
& Rektasz. \VestaAltarRA{} & Dekl. \VestaAltarDecl{} \\
\hline
1807. April 6. $8^{\mathrm u}\,22^{\mathrm m}\,45^{\rlap{\raisebox{-.32ex}{\hspace{.10em}\rule{.12em}{.28pt}}}\mathrm s}$ M.\,Z. & $182^{\circ}\;21^{\prime}\;54^{\prime\prime}6$ & $12^{\circ}\;28^{\prime}\;0^{\prime\prime}9$ \\
\phantom{1807. April} 8. $\;\;8\;\;\;\;28\;\;\;\;49$ & $181\;\;\;56\;\;\;51.0$ & $12\;\;\;35\;\;\;45.8$ \\
\end{tabular}\endgroup\end{center}

\par\indent Am 20. April, als ich die Beobachtung von Dr. \textsc{Olbers} vom 17. erhalten hatte und mir damit ein Zeitraum von 19 Tagen zur Verfügung stand, nahm ich die erste Bestimmung der Bahn dieses neuen Planeten vor. Schon am 21. teilte ich Herrn Dr. \textsc{Olbers} die gefundenen Elemente mit. Die Zwischenzeit war jedoch so kurz, die Genauigkeit der Beobachtungen, die größtenteils nur mit dem Kreismikrometer angestellt worden waren, so begrenzt, und außerdem erschwerte in diesem Fall die geringe Neigung der Bahn eine genaue Bestimmung. Daher wagte ich es noch nicht, diese Ergebnisse auch nur als zuverlässige Näherungen auszugeben. Ich behielt mir deshalb vor, sie zu verbessern, sobald spätere Beobachtungen mich dazu in die Lage versetzten. Doch die danach erhaltenen Beobachtungen stimmten weiterhin so genau mit den Elementen überein, dass sich der Unterschied noch gar nicht bestimmen ließ. Da es damit im Grunde ebenso gut ist, als wären die Elemente auch unmittelbar auf die späteren Beobachtungen gestützt, glaube ich jetzt, dass man sie doch mit Zuversicht als erste Näherung gelten lassen darf. Erst Ende April und Anfang dieses Monats begann der Unterschied merklich zu werden. Jetzt sieht man wenigstens, dass die berechneten Rektaszensionen etwas zu groß und die Deklinationen etwas zu klein sind. Die tatsächlichen Unterschiede sind aber noch zu klein, und die Beobachtungen geben ihre Größe noch zu uneinheitlich an, als dass eine zweite Berechnung der Bahn jetzt schon von Nutzen wäre. Sobald der Fehler etwas größer geworden ist, soll dies geschehen. Hier also meine \emph{Elemente} I. \emph{der Vesta.} (Sie stehen bereits weiter oben auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=208}{S.~198} dieses Jahrbuchs, \textsc{Bode}.) [Sie sind in diesem Band auf \hyperlink{vesta1807-first-elements}{S. 286} abgedruckt.]
\par\Needspace{70pt}
\SourceLeaf{289}%
\par\medskip\noindent Vergleich mit sämtlichen Beobachtungen, die mir bis jetzt bekannt geworden sind.

\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.10}
\endgroup

\par\indent Ich freue mich, dass der Name und das Zeichen, die ich für \emph{Vesta} gewählt habe, Ihren Beifall gefunden haben. [Die mittleren Zeiten beziehen sich jeweils auf den Beobachtungsort.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauß an Bode über Vesta (23. August 1807)}{de-bode18070823}
\begingroup
\GaussNewcommand{\VestaBodyTwoNinety}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 2.000000 6.250000 m 2.000000 6.125000 l 1.833333 6.083333 l 1.833333 5.791667 l 2.000000 5.750000 l 2.000000 5.416667 l 1.833333 5.375000 l 1.833333 4.875000 l 1.791667 4.833333 l 1.625000 4.833333 l 1.583333 4.666667 l 0.375000 4.666667 l 0.375000 4.500000 l 0.208333 4.458333 l 0.166667 4.291667 l 0.000000 4.291667 l 0.000000 2.708333 l 0.208333 2.666667 l 0.208333 0.541667 l 0.375000 0.500000 l 0.375000 0.208333 l 0.541667 0.166667 l 0.541667 0.000000 l 1.041667 0.000000 l 1.083333 0.208333 l 4.125000 0.208333 l 4.166667 0.000000 l 4.666667 0.000000 l 4.666667 0.166667 l 4.833333 0.208333 l 4.875000 0.375000 l 5.208333 0.375000 l 5.250000 0.208333 l 5.416667 0.166667 l 5.416667 0.000000 l 5.750000 0.000000 l 5.750000 0.166667 l 5.916667 0.208333 l 5.958333 0.375000 l 6.291667 0.375000 l 6.291667 0.500000 l 6.458333 0.541667 l 6.458333 2.500000 l 6.291667 2.541667 l 6.291667 4.291667 l 6.125000 4.291667 l 6.083333 4.458333 l 5.250000 4.458333 l 5.208333 4.666667 l 4.500000 4.666667 l 4.458333 4.833333 l 4.291667 4.875000 l 4.291667 5.750000 l 4.166667 5.750000 l 4.125000 5.916667 l 3.958333 5.958333 l 3.958333 6.083333 l 3.458333 6.083333 l 3.416667 6.250000 l 3.083333 6.250000 l 3.041667 6.458333 l 2.541667 6.458333 l 2.500000 6.250000 l h 0.708333 3.583333 m 0.875000 3.625000 l 0.875000 3.750000 l 1.041667 3.791667 l 1.083333 3.958333 l 2.666667 3.958333 l 2.708333 4.166667 l 3.041667 4.166667 l 3.083333 3.958333 l 3.416667 3.958333 l 3.458333 4.166667 l 3.750000 4.166667 l 3.791667 3.958333 l 4.833333 3.958333 l 4.875000 3.791667 l 5.041667 3.750000 l 5.041667 3.416667 l 5.208333 3.416667 l 5.250000 3.250000 l 5.416667 3.208333 l 5.416667 2.333333 l 5.583333 2.291667 l 5.583333 1.291667 l 5.416667 1.250000 l 5.375000 1.041667 l 1.625000 1.041667 l 1.583333 1.250000 l 1.083333 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 2.500000 l 0.708333 2.541667 l h f* Q}\kern6.458333bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-289-lower}{}
\begin{flushright}
Braunschweig, den 23. August 1807.
\end{flushright}

\par\indent Verzeihen Sie bitte, dass ich Ihnen seit der Mitteilung meiner ersten Elemente der Vesta keine weiteren Nachrichten über meine späteren Untersuchungen zu diesem Gegenstand geschickt habe.
\SourceLeaf{290}%
\par\indent Eine Reise nach Bremen in diesem Sommer und eine Krankheit, die mich danach traf, haben mich sowohl in meinen Arbeiten insgesamt als auch in meiner Korrespondenz etwas zurückgeworfen. Jetzt beeile ich mich umso mehr, das Versäumte nachzuholen, damit Sie meine Mitteilungen noch nach Belieben in Ihrem neuen Jahrbuch verwenden können.

\par\indent Meine zweiten Elemente der \VestaBodyTwoNinety{} und ihre Übereinstimmung mit sehr vielen Beobachtungen werden Ihnen bereits aus der \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0605.tif}{M.\,C.} bekannt sein.

\par\indent Für die Berechnung der \emph{dritten} Elemente habe ich außer den früheren Beobachtungen auch die Pariser und Mailänder Meridianbeobachtungen und die letzten Bremer und Lilienthaler Beobachtungen --- sie reichen bis zum 11. Juli --- verwendet. Hier sind diese dritten Elemente.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
\shortstack[l]{Epoche der Länge, 31. März 1807\\$0^{\text{u}}$ in Bremen} .\ .\ . & $192^{\circ}\,23^{\prime}\,30^{\prime\prime}1$ \\
Aphel .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $69\;50\;31.9$ \\
Knoten .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $103\;18\;28.0$
\end{tabular}\endgroup\end{center}

\noindent Beide gelten für die oben genannte Epoche und werden als relativ zu den Fixsternen unbeweglich vorausgesetzt.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
Neigung der Bahn .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $7\;8\;10.7$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0855050$ \\
Logarithmus der Halbachse .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.3720160$ \\
Mittlere tägliche tropische Bewegung .\ .\ .\ .\ .\ . & $981^{\prime\prime}7087$
\end{tabular}\endgroup\end{center}

\par\indent Ich füge hier auch die nach diesen Elementen berechnete Ephemeride für das nächste Jahr bei.

[Rektaszension und Deklination sind auf Minuten genau für Mitternacht in Seeberg in Abständen von vier Tagen vom 2. Mai 1808 bis zum 18. März 1809 angegeben.]

\clearpage
\endgroup
%
\pdfbookmark[1]{Weitere Nachrichten über Vesta (Juni 1807)}{de-vesta1807june}
\begingroup
\expandafter\def\csname HistoricalNoteText27\endcsname{Dieses Werk über die Bestimmung der Planetenbahnen wird nun bald erscheinen. Dr. \textsc{Gauss} schreibt uns, dass die \textsc{Perthes}sche Buchhandlung in Hamburg den Verlag übernommen habe. Das Manuskript ist zwar ganz fertig. Da Dr. \textsc{Gauss} es aber auf Wunsch des Verlegers nun auf Latein herausgibt, damit es auch Ausländer lesen können, die kein Deutsch können, verzögert sich das Erscheinen noch etwas. In ein paar Monaten wird der Druck aber beginnen können.}
%
\GaussNewcommand{\VestaRATwoNinety}{\hbox{\vrule width0pt height6.291667bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 5.958333 l 1.625000 5.916667 l 1.625000 5.583333 l 1.791667 5.541667 l 1.791667 5.250000 l 1.625000 5.208333 l 1.625000 4.708333 l 1.458333 4.666667 l 1.416667 4.458333 l 0.208333 4.458333 l 0.166667 4.291667 l 0.000000 4.291667 l 0.000000 3.791667 l 0.166667 3.791667 l 0.208333 3.625000 l 1.750000 3.625000 l 1.791667 3.791667 l 4.125000 3.791667 l 4.166667 3.958333 l 4.666667 3.958333 l 4.708333 3.791667 l 5.000000 3.791667 l 5.041667 3.625000 l 5.250000 3.583333 l 5.250000 3.250000 l 5.416667 3.208333 l 5.416667 2.916667 l 5.250000 2.875000 l 5.250000 1.083333 l 5.041667 1.041667 l 5.000000 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 0.708333 1.041667 l 0.666667 1.250000 l 0.500000 1.291667 l 0.500000 2.500000 l 0.375000 2.500000 l 0.333333 2.666667 l 0.208333 2.666667 l 0.166667 2.500000 l 0.000000 2.500000 l 0.000000 0.375000 l 0.166667 0.375000 l 0.208333 0.208333 l 0.666667 0.208333 l 0.708333 0.000000 l 5.375000 0.000000 l 5.416667 0.208333 l 5.708333 0.208333 l 5.750000 0.375000 l 5.916667 0.375000 l 5.916667 0.500000 l 6.083333 0.541667 l 6.083333 2.666667 l 6.250000 2.708333 l 6.250000 3.208333 l 6.083333 3.250000 l 6.083333 3.916667 l 5.958333 3.916667 l 5.916667 4.125000 l 5.750000 4.125000 l 5.708333 4.291667 l 4.500000 4.291667 l 4.458333 4.458333 l 4.291667 4.500000 l 4.291667 4.666667 l 4.125000 4.708333 l 4.125000 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.583333 5.791667 l 3.583333 5.916667 l 3.250000 5.916667 l 3.208333 6.083333 l 2.875000 6.083333 l 2.833333 6.291667 l 2.541667 6.291667 l 2.500000 6.083333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinety}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 4.708333 l 1.583333 4.666667 l 1.541667 4.458333 l 1.041667 4.458333 l 1.000000 4.291667 l 0.333333 4.291667 l 0.333333 4.166667 l 0.166667 4.125000 l 0.166667 3.625000 l 0.000000 3.583333 l 0.000000 2.708333 l 0.166667 2.666667 l 0.166667 1.833333 l 0.000000 1.791667 l 0.000000 0.541667 l 0.125000 0.541667 l 0.166667 0.375000 l 0.333333 0.333333 l 0.333333 0.208333 l 1.208333 0.208333 l 1.250000 0.000000 l 1.916667 0.000000 l 1.958333 0.208333 l 2.625000 0.208333 l 2.666667 0.000000 l 3.166667 0.000000 l 3.208333 0.208333 l 3.708333 0.208333 l 3.750000 0.000000 l 4.458333 0.000000 l 4.500000 0.208333 l 5.708333 0.208333 l 5.750000 0.375000 l 6.041667 0.375000 l 6.083333 0.541667 l 6.250000 0.541667 l 6.250000 1.958333 l 6.041667 2.000000 l 6.041667 2.333333 l 6.250000 2.375000 l 6.250000 3.583333 l 6.041667 3.625000 l 6.041667 3.916667 l 6.250000 3.958333 l 6.250000 4.291667 l 6.083333 4.291667 l 6.041667 4.458333 l 5.041667 4.458333 l 5.000000 4.666667 l 4.500000 4.666667 l 4.458333 4.833333 l 4.250000 4.875000 l 4.250000 5.541667 l 4.083333 5.583333 l 4.083333 5.750000 l 3.958333 5.750000 l 3.916667 5.916667 l 3.416667 5.916667 l 3.375000 6.083333 l 3.166667 6.125000 l 3.166667 6.291667 l 2.875000 6.291667 l 2.833333 6.458333 l 2.500000 6.458333 l 2.458333 6.291667 l 2.125000 6.291667 l 2.083333 6.083333 l h 0.666667 3.583333 m 0.833333 3.625000 l 0.875000 3.791667 l 2.083333 3.791667 l 2.125000 3.958333 l 3.541667 3.958333 l 3.583333 3.791667 l 4.250000 3.791667 l 4.291667 3.958333 l 4.625000 3.958333 l 4.666667 3.791667 l 5.166667 3.791667 l 5.208333 3.625000 l 5.375000 3.583333 l 5.375000 1.291667 l 5.208333 1.250000 l 5.166667 1.041667 l 2.125000 1.041667 l 2.083333 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 0.875000 1.041667 l 0.833333 1.250000 l 0.666667 1.291667 l 0.666667 1.583333 l 0.458333 1.625000 l 0.458333 2.666667 l 0.666667 2.708333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaRATwoNinetyOne}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 0.000000 4.250000 m 0.000000 4.125000 l 0.166667 4.083333 l 0.166667 3.791667 l 0.000000 3.750000 l 0.000000 3.041667 l 0.166667 3.000000 l 0.166667 2.875000 l 0.000000 2.833333 l 0.000000 0.166667 l 0.125000 0.166667 l 0.166667 0.000000 l 0.291667 0.000000 l 0.333333 0.166667 l 1.000000 0.166667 l 1.041667 0.333333 l 1.208333 0.333333 l 1.250000 0.166667 l 2.083333 0.166667 l 2.125000 0.000000 l 2.458333 0.000000 l 2.500000 0.166667 l 3.708333 0.166667 l 3.750000 0.000000 l 3.916667 0.000000 l 3.958333 0.166667 l 4.458333 0.166667 l 4.500000 0.333333 l 5.333333 0.333333 l 5.375000 0.166667 l 5.708333 0.166667 l 5.750000 0.333333 l 6.041667 0.333333 l 6.041667 3.000000 l 6.250000 3.041667 l 6.250000 3.375000 l 6.041667 3.416667 l 6.041667 4.250000 l 5.875000 4.291667 l 5.875000 4.458333 l 3.958333 4.458333 l 3.916667 4.625000 l 4.083333 4.666667 l 4.125000 4.833333 l 4.250000 4.833333 l 4.250000 5.541667 l 4.125000 5.541667 l 4.083333 5.708333 l 3.916667 5.750000 l 3.916667 5.875000 l 3.208333 5.875000 l 3.166667 6.083333 l 3.041667 6.083333 l 3.000000 6.250000 l 2.500000 6.250000 l 2.458333 6.083333 l 1.791667 6.083333 l 1.791667 5.916667 l 1.958333 5.875000 l 1.958333 5.208333 l 1.791667 5.166667 l 1.791667 4.833333 l 1.916667 4.833333 l 1.958333 4.666667 l 2.125000 4.625000 l 2.125000 4.500000 l 2.083333 4.458333 l 0.166667 4.458333 l 0.166667 4.291667 l h 0.458333 3.750000 m 0.666667 3.791667 l 0.708333 3.958333 l 2.625000 3.958333 l 2.666667 4.125000 l 2.833333 4.125000 l 2.875000 3.958333 l 3.000000 3.958333 l 3.041667 4.125000 l 3.375000 4.125000 l 3.416667 3.958333 l 3.708333 3.958333 l 3.750000 4.125000 l 3.916667 4.125000 l 3.958333 3.958333 l 4.083333 3.958333 l 4.125000 4.125000 l 4.250000 4.125000 l 4.291667 3.958333 l 4.625000 3.958333 l 4.666667 4.125000 l 5.000000 4.125000 l 5.041667 3.958333 l 5.333333 3.958333 l 5.375000 3.916667 l 5.375000 3.583333 l 5.208333 3.541667 l 5.208333 3.416667 l 5.375000 3.375000 l 5.375000 1.083333 l 5.333333 1.041667 l 4.500000 1.041667 l 4.458333 0.833333 l 2.500000 0.833333 l 2.458333 1.041667 l 2.333333 1.041667 l 2.291667 0.833333 l 1.250000 0.833333 l 1.208333 1.041667 l 0.500000 1.041667 l 0.458333 1.083333 l 0.458333 1.750000 l 0.291667 1.791667 l 0.291667 2.125000 l 0.458333 2.166667 l 0.458333 2.291667 l 0.291667 2.333333 l 0.291667 2.666667 l 0.458333 2.708333 l 0.458333 3.375000 l 0.666667 3.416667 l 0.666667 3.541667 l 0.500000 3.541667 l h 2.833333 5.750000 m 2.875000 5.708333 l 2.875000 5.208333 l 2.666667 5.166667 l 2.666667 4.833333 l 2.500000 4.791667 l 2.458333 4.833333 l 2.458333 5.708333 l 2.500000 5.750000 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinetyOne}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 1.791667 6.083333 m 1.791667 5.750000 l 1.958333 5.750000 l 2.000000 5.583333 l 2.166667 5.541667 l 2.166667 5.416667 l 2.000000 5.375000 l 2.000000 5.041667 l 1.791667 5.000000 l 1.791667 4.708333 l 2.000000 4.666667 l 2.000000 4.333333 l 1.958333 4.291667 l 0.375000 4.291667 l 0.333333 4.125000 l 0.166667 4.125000 l 0.166667 3.416667 l 0.000000 3.375000 l 0.000000 3.250000 l 0.166667 3.208333 l 0.166667 2.333333 l 0.000000 2.291667 l 0.000000 1.791667 l 0.166667 1.750000 l 0.166667 1.625000 l 0.000000 1.583333 l 0.000000 1.250000 l 0.125000 1.250000 l 0.166667 1.083333 l 0.000000 1.041667 l 0.000000 0.375000 l 0.125000 0.375000 l 0.166667 0.208333 l 0.333333 0.208333 l 0.375000 0.000000 l 0.875000 0.000000 l 0.916667 0.208333 l 1.958333 0.208333 l 2.000000 0.000000 l 2.125000 0.000000 l 2.166667 0.208333 l 2.500000 0.208333 l 2.541667 0.000000 l 2.666667 0.000000 l 2.708333 0.208333 l 3.750000 0.208333 l 3.791667 0.000000 l 4.083333 0.000000 l 4.125000 0.208333 l 4.291667 0.208333 l 4.333333 0.000000 l 4.625000 0.000000 l 4.666667 0.208333 l 6.083333 0.208333 l 6.083333 2.833333 l 6.250000 2.875000 l 6.250000 3.041667 l 6.083333 3.083333 l 6.083333 4.291667 l 5.041667 4.291667 l 5.041667 3.958333 l 5.166667 3.958333 l 5.208333 3.791667 l 5.416667 3.750000 l 5.416667 3.083333 l 5.583333 3.041667 l 5.583333 2.541667 l 5.416667 2.500000 l 5.416667 1.458333 l 5.583333 1.416667 l 5.583333 1.250000 l 5.416667 1.208333 l 5.416667 0.916667 l 5.375000 0.875000 l 4.125000 0.875000 l 4.083333 0.666667 l 3.791667 0.666667 l 3.750000 0.875000 l 3.625000 0.875000 l 3.625000 0.708333 l 3.416667 0.666667 l 3.375000 0.875000 l 0.708333 0.875000 l 0.666667 1.041667 l 0.500000 1.083333 l 0.500000 2.125000 l 0.333333 2.166667 l 0.333333 2.291667 l 0.500000 2.333333 l 0.500000 2.500000 l 0.375000 2.500000 l 0.333333 2.666667 l 0.500000 2.708333 l 0.500000 3.750000 l 0.541667 3.791667 l 0.875000 3.791667 l 0.916667 3.958333 l 2.291667 3.958333 l 2.333333 3.791667 l 2.833333 3.791667 l 2.875000 3.958333 l 4.083333 3.958333 l 4.125000 3.791667 l 4.291667 3.791667 l 4.333333 3.958333 l 4.833333 3.958333 l 4.833333 4.291667 l 4.125000 4.291667 l 4.083333 4.333333 l 4.083333 4.833333 l 4.291667 4.875000 l 4.291667 5.375000 l 4.125000 5.375000 l 4.083333 5.541667 l 3.916667 5.583333 l 3.916667 5.708333 l 3.250000 5.708333 l 3.208333 5.916667 l 3.083333 5.916667 l 3.041667 6.083333 l 2.875000 6.083333 l 2.833333 6.250000 l 2.541667 6.250000 l 2.541667 5.958333 l 2.666667 5.958333 l 2.708333 5.750000 l 2.875000 5.708333 l 2.875000 5.208333 l 2.708333 5.166667 l 2.666667 5.208333 l 2.666667 5.541667 l 2.541667 5.541667 l 2.500000 5.708333 l 2.333333 5.708333 l 2.291667 5.916667 l 2.166667 5.916667 l 2.125000 6.083333 l h 3.750000 5.208333 m 3.791667 5.166667 l 3.791667 4.875000 l 3.625000 4.833333 l 3.583333 4.666667 l 3.416667 4.666667 l 3.375000 4.458333 l 3.083333 4.458333 l 3.041667 4.666667 l 3.208333 4.708333 l 3.208333 5.000000 l 3.250000 5.041667 l 3.583333 5.041667 l 3.583333 5.166667 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaRATwoNinetyTwo}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 1.583333 6.083333 m 1.583333 5.750000 l 1.791667 5.708333 l 1.791667 4.500000 l 1.750000 4.458333 l 0.708333 4.458333 l 0.666667 4.291667 l 0.166667 4.291667 l 0.166667 4.125000 l 0.000000 4.083333 l 0.000000 3.250000 l 0.166667 3.208333 l 0.166667 1.250000 l 0.000000 1.208333 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.333333 0.125000 l 0.333333 0.000000 l 1.041667 0.000000 l 1.083333 0.166667 l 1.541667 0.166667 l 1.583333 0.000000 l 5.875000 0.000000 l 5.875000 0.125000 l 6.041667 0.166667 l 6.083333 0.333333 l 6.250000 0.333333 l 6.250000 1.375000 l 6.041667 1.416667 l 6.041667 1.750000 l 6.250000 1.791667 l 6.250000 2.291667 l 6.041667 2.333333 l 6.041667 3.000000 l 6.250000 3.041667 l 6.250000 4.083333 l 6.083333 4.083333 l 6.041667 4.291667 l 5.916667 4.291667 l 5.875000 4.458333 l 5.375000 4.458333 l 5.333333 4.291667 l 4.500000 4.291667 l 4.458333 4.458333 l 4.250000 4.500000 l 4.250000 5.333333 l 4.083333 5.375000 l 4.083333 5.708333 l 3.958333 5.708333 l 3.916667 5.875000 l 3.208333 5.875000 l 3.166667 6.083333 l 3.041667 6.083333 l 3.000000 6.250000 l 2.666667 6.250000 l 2.625000 6.083333 l h 5.208333 3.541667 m 5.208333 3.250000 l 5.375000 3.208333 l 5.375000 2.333333 l 5.208333 2.291667 l 5.208333 1.791667 l 5.375000 1.750000 l 5.375000 1.083333 l 5.208333 1.041667 l 5.166667 0.833333 l 1.083333 0.833333 l 1.041667 1.041667 l 0.875000 1.041667 l 0.833333 1.208333 l 0.666667 1.250000 l 0.666667 3.541667 l 0.833333 3.583333 l 0.875000 3.791667 l 3.708333 3.791667 l 3.750000 3.958333 l 4.625000 3.958333 l 4.666667 3.791667 l 5.000000 3.791667 l 5.041667 3.583333 l h f* Q}\kern6.250000bp}}
\GaussNewcommand{\VestaDecTwoNinetyTwo}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 2.166667 6.083333 m 2.166667 5.958333 l 2.000000 5.916667 l 2.000000 5.250000 l 1.833333 5.208333 l 1.833333 4.875000 l 2.000000 4.833333 l 2.000000 4.708333 l 1.833333 4.666667 l 1.833333 4.500000 l 1.791667 4.458333 l 0.750000 4.458333 l 0.708333 4.291667 l 0.375000 4.291667 l 0.375000 4.166667 l 0.208333 4.125000 l 0.208333 3.083333 l 0.000000 3.041667 l 0.000000 2.000000 l 0.166667 2.000000 l 0.208333 1.791667 l 0.500000 1.791667 l 0.500000 2.833333 l 0.708333 2.875000 l 0.708333 3.750000 l 0.875000 3.791667 l 0.916667 3.958333 l 1.791667 3.958333 l 1.833333 3.791667 l 2.125000 3.791667 l 2.166667 3.958333 l 4.833333 3.958333 l 4.875000 3.791667 l 5.208333 3.791667 l 5.250000 3.625000 l 5.416667 3.583333 l 5.416667 1.625000 l 5.583333 1.583333 l 5.583333 1.250000 l 5.416667 1.208333 l 5.375000 1.041667 l 4.500000 1.041667 l 4.458333 0.875000 l 1.625000 0.875000 l 1.583333 1.041667 l 0.541667 1.041667 l 0.500000 1.208333 l 0.208333 1.208333 l 0.208333 0.916667 l 0.000000 0.875000 l 0.000000 0.375000 l 0.166667 0.375000 l 0.208333 0.208333 l 0.375000 0.166667 l 0.375000 0.000000 l 0.708333 0.000000 l 0.750000 0.208333 l 1.250000 0.208333 l 1.291667 0.000000 l 1.583333 0.000000 l 1.625000 0.208333 l 2.500000 0.208333 l 2.541667 0.000000 l 3.916667 0.000000 l 3.958333 0.208333 l 4.833333 0.208333 l 4.875000 0.000000 l 5.208333 0.000000 l 5.250000 0.208333 l 5.541667 0.208333 l 5.583333 0.000000 l 5.916667 0.000000 l 5.916667 0.166667 l 6.083333 0.208333 l 6.125000 0.375000 l 6.291667 0.375000 l 6.291667 0.708333 l 6.458333 0.750000 l 6.458333 1.041667 l 6.291667 1.083333 l 6.291667 1.416667 l 6.458333 1.458333 l 6.458333 2.666667 l 6.291667 2.708333 l 6.291667 3.375000 l 6.458333 3.416667 l 6.500000 3.625000 l 6.625000 3.625000 l 6.625000 3.916667 l 6.500000 3.916667 l 6.458333 4.125000 l 6.333333 4.125000 l 6.291667 4.291667 l 6.125000 4.291667 l 6.083333 4.458333 l 4.500000 4.458333 l 4.458333 4.666667 l 4.291667 4.708333 l 4.291667 4.833333 l 4.458333 4.875000 l 4.458333 5.541667 l 4.291667 5.583333 l 4.291667 5.750000 l 4.166667 5.750000 l 4.125000 5.916667 l 3.625000 5.916667 l 3.583333 6.083333 l 3.250000 6.083333 l 3.208333 6.250000 l 2.708333 6.250000 l 2.666667 6.083333 l h f* Q}\kern6.625000bp}}
%
\clearpage\fancyhead[L]{\small VESTA.}
\begin{center}
VESTA.
\end{center}

\begin{center}
\rule{0.6\linewidth}{0.4pt}\\
Monatliche Correspondenz. Band XV. S. 590–600. Juni 1807.\\
\rule{0.6\linewidth}{0.4pt}
\end{center}

--- --- ---

\par\indent Herr Dr. \textsc{Gauss} in Braunschweig machte die folgenden zwei Beobachtungen, die auf zahlreichen Vergleichen mit dem Stern von \textsc{Piazzi} beruhen, Rektaszension $180^{\circ}\,51^{\prime}\,27^{\prime\prime}5$, nördliche Deklination $12^{\circ}\,35^{\prime}\,14^{\prime\prime}0$.

\begin{center}\begingroup
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|c|c|c}
1807. & \shortstack{Mittl. Zeit in\\Braunschweig} & \shortstack{Scheinbare\\Rektaszension \VestaRATwoNinety{}} & \shortstack{Scheinb. nördliche\\Deklination \VestaDecTwoNinety{}} \\ \hline
April 6 & $8^{\text{u}}\,22^{\text{m}}\,45^{\text{s}}$ & $182^{\circ}\,21^{\prime}\,54^{\prime\prime}6$ & $12^{\circ}\,28^{\prime}\,0^{\prime\prime}9$ \\
8 & $8\ \ 28\ \ 49$ & $181\ \ 56\ \ 51.0$ & $12\ \ 35\ \ 45.8$
\end{tabular}\endgroup\end{center}

\par\indent Es war zu erwarten, dass der bewundernswerte Dr. \textsc{Gauss}, der sich um alle neu entdeckten kleinen Planeten so einzigartige Verdienste erworben hat, auch bei \emph{Vesta} unübertroffen bleiben würde. Doch diesmal hat sich dieser große Geometer selbst übertroffen. „Unseren vortrefflichen \textsc{Gauss} habe ich schon oft bewundert“, (schreibt uns Dr. \textsc{Olbers} am 20. April) „aber diesmal hat er mich doch in Erstaunen versetzt. Er erhielt meine Beobachtung der \emph{Vesta} vom 17. April am Abend des 20. April um $9\tfrac{1}{2}$ Uhr. Schon am 21. April um 5 Uhr nachmittags konnte er mir die berechneten elliptischen Elemente und den Vergleich mit allen Beobachtungen schicken. Für all dies-
\SourceLeaf{291}%
brauchte er nur zehn Stunden. Das belegt zugleich die große Flexibilität seiner neuen, so sehr verbesserten Methode\HistoricalNote{27} zur Bestimmung von Planetenbahnen.“

\par\indent Dr. \textsc{Gauss} selbst schreibt uns darüber Folgendes. „Die erste Bestimmung der Bahn nahm ich am 20. April vor, als ich die Beobachtung von Dr. \textsc{Olbers} vom 17. April erhalten hatte. Dadurch war der Zeitraum auf 19 Tage angewachsen. Die Ergebnisse übersandte ich Dr. \textsc{Olbers} am 21. April. Doch der Zeitraum war noch so kurz, fast alle Beobachtungen waren nur mit dem Kreismikrometer gemacht worden, und die geringe Neigung der Bahn dieses Planeten trägt außerdem dazu bei, die Ergebnisse vergleichsweise weniger zuverlässig zu machen. Deshalb wagte ich es noch nicht, sie schon als wirkliche Annäherung an die Wahrheit auszugeben, und hielt sie in der Absicht zurück, sie zunächst noch einmal anhand späterer Beobachtungen zu verbessern. Erst gestern (27. April) habe ich neuere Beobachtungen erhalten, mit denen ich gleich eine neue Berechnung anstellen wollte. Zu meiner großen Freude finde ich jedoch, dass meine ersten Ergebnisse noch so genau mit ihnen übereinstimmen, dass ich eigentlich noch gar nichts daran mit Sicherheit zu ändern wüsste. Ich schiebe diese neue Berechnung also auf, bis der Fehler eine deutlich merkliche Größe erreicht hat, und warte nun nicht länger damit, Ihnen die I. Elemente der \emph{Vesta} mitzuteilen.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\endgroup\end{center}

\noindent Alle drei werden vom mittleren Äquinoktium aus gezählt, die beiden letzten gelten als tropisch ruhend.

\begin{center}\begingroup\fontsize{9}{11}\selectfont
%
\endgroup\end{center}

\par\indent „Hier nun der Vergleich mit sämtlichen bekannt gewordenen Beobachtungen.

\begin{center}\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup\end{center}

\par\indent Diese Übereinstimmung ist so gut, wie man es bei diesen Beobachtungen nur erwarten kann. Da der Zeitraum nun 27 Tage beträgt, meint Dr. \textsc{Gauss}, dass diese Elemente wenigstens eine Vorstellung von den wichtigsten Abmessungen der Bahn geben. \emph{Vesta} würde demnach ihre Bahn viel schneller durchlaufen als die anderen kleinen Planeten. Ihre Bahnneigung wäre von allen die kleinste, ihre Exzentrizität mäßig. Letzteres und die große Helligkeit des Planeten geben Dr. \textsc{Gauss} sehr große Hoffnung, dass wir ältere Beobachtungen dieses neuen Planeten finden werden, vielleicht sogar bei \textsc{Flamsteed}. Sobald die Elemente etwas zuverlässiger bekannt sind, wird Dr. \textsc{Gauss} danach suchen.

\par\indent Am 18. Mai schreibt uns dieser unvergleichliche Astronom. „Meine ersten Elemente der \emph{Vesta}, die ich Ihnen vor einiger Zeit geschickt hatte und die auf Beobachtungen über 19 Tage beruhten, stimmten bis gegen Ende April durchweg sehr gut mit den Beobachtungen überein. Im Mai begann der Unterschied aber einigermaßen merklich zu werden und war am 6. Mai auf $+33^{\prime\prime}$ in der Rektaszension und $-41^{\prime\prime}$ in der Deklination angewachsen. Eine Verbesserung der Elemente wäre noch kaum nötig gewesen. Der Hauptgrund war, dass mir einige Sterne aus älteren Katalogen verdächtig geworden waren und ich ungeduldig wissen wollte, wie groß die noch nötigen Änderungen an den Elementen etwa sein könnten. Am 9. Mai, als ich die Beobachtung von Dr. \textsc{Olbers} vom $6^{\text{ten}}$ erhalten hatte, nahm ich eine zweite Berechnung der Bahn vor, deren Ergebnisse ich Ihnen hier mitzuteilen die Ehre habe.

\Needspace{16\baselineskip}
\begin{center}
II. \emph{Elemente der Vesta}
\end{center}

\begin{center}
Auf Beobachtungen über 38 Tage gegründet.
\end{center}

\begin{center}\begingroup\fontsize{9}{11}\selectfont
\begin{tabular}{ll}
\shortstack[l]{Epoche der Länge, 29. März 1807 $12^{\text{u}}$\\M.\,Z. in Bremen} .\ .\ .\ .\ .\ . & $192^{\circ}\,9^{\prime}\,53^{\prime\prime}9$ \\
Aphel .\ .\ .\ .\ .\ .\ .\ .\ . & $69\;57\;52$ \\
Aufsteigender Knoten .\ .\ .\ .\ .\ . & $103\;18\;34$ \\
Mittlere tägliche tropische Bewegung  & $980^{\prime\prime}707$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0872230$ \\
Logarithmus der mittleren Entfernung . & $0.3723521$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $7^{\circ}\,8^{\prime}\,6^{\prime\prime}8$
\end{tabular}\endgroup\end{center}

\par\indent „Diese Elemente stimmen noch bis zum $11^{\text{ten}}$, also so weit, wie die mir vorliegenden Beobachtungen reichen, aufs Schönste mit ihnen überein. Ich habe bisher insgesamt 68 Beobachtungen verglichen. Die Übereinstimmung ist durchweg so gut, dass sich nirgends ein deutlicher Unterschied zwischen dem berechneten und dem wahren Ort angeben lässt.“

\par\indent „Meine Hoffnung, dass wir Beobachtungen der \emph{Vesta} in der \emph{Historia coelestis} finden werden, ist immer noch sehr groß. Bei den vermissten Sternen, die ich gleich am Anfang als verdächtig vermerkt hatte, ist diese Hoffnung aber größtenteils geschwunden. Nur über 91 \emph{Virginis} nach
\SourceLeaf{293}%
\textsc{Flamsteed} will ich noch kein abschließendes Urteil fällen. Die Länge würde sehr gut zum Ort der \emph{Vesta} passen, wenn die mittlere tägliche Bewegung nur etwa $6^{\prime\prime}$ größer wäre als nach den II. Elementen. Die Breite \emph{scheint} allerdings etwas zu groß. Bald werden wir darüber bestimmter urteilen können.“

--- --- ---
\hfill [\textsc{von Zach}.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Weitere Nachrichten über Vesta (Juli 1807)}{de-vesta1807july}
\begingroup
\clearpage
\fancyhead[L]{\small VESTA.}
\hypertarget{native-293-lower}{}
\begin{center}
VESTA.
\end{center}

\begin{center}
\rule{0.6\linewidth}{0.4pt}\\
Monatliche Correspondenz. Band XVI. S. 83–92. Juli 1807.\\
\rule{0.6\linewidth}{0.4pt}
\end{center}

\par\indent Seit der ersten Entdeckung des neuen Planeten \emph{Vesta}, der dritten Entdeckung eines neuen Planeten durch einen Deutschen, sind kaum drei Monate vergangen. Schon wurde dieses kleine Gestirn an den meisten in- und ausländischen Sternwarten aufgefunden und beobachtet. So erhielt der Geometer die Daten, um die Bahn des neuen Irrsterns zu untersuchen und enger einzugrenzen. Die rasche Zunahme dieser schwierigen Beobachtungen und die systematische, vom Zufall unabhängige Entdeckung dieses neuen Planeten kennzeichnen eine bemerkenswerte, glänzende neue Epoche in der Praxis der beobachtenden Astronomie. Den Mathematiker andererseits, der die früheren Bemühungen um Methoden zur Bestimmung von Planetenbahnen und die langen, ermüdenden Rechnungen kennt, die alle bisher angegebenen direkten und indirekten Verfahren erforderten, muss es freudig erstaunen, wie gut schon nach nur zehn Stunden Arbeit die ersten Elemente dieses Planeten angenähert waren. Bald darauf wurden die zweiten aus einem kurzen durchlaufenen heliozentrischen Bahnbogen von noch nicht $11^{\circ}$ mit solcher Sicherheit und Genauigkeit bestimmt, dass die nach diesen II. Elementen berechneten Positionen der \emph{Vesta} mit 84 beobachteten so gut übereinstimmen, wie man es bei älteren Planetentafeln kaum durchweg findet.

\par\indent Meine zweiten Elemente der \emph{Vesta}, die ich Ihnen vor einiger Zeit geschickt habe, haben sich so gut gehalten, schreibt uns am 7. Juni der Geometer, für den die Bestimmung von Planetenbahnen ein leichtes Spiel zu sein scheint, dass ich bisher keinen Anlass hatte, etwas daran zu verbessern. Die Beobachtungen seit Mitte Mai zeigen zwar, dass die Elemente etwas zu große Rektaszensionen ergeben, doch ist dieser Unterschied in sehr engen Grenzen geblieben. Die Deklinationen stimmen weiterhin ausgezeichnet überein. Bis \emph{Vesta} für dieses Jahr unsichtbar wird, können die Elemente wahrscheinlich um etwa $1^{\prime}$ von den Beobachtungen abweichen. Deshalb halte ich es für überflüssig, die Bahn vorher neu zu bestimmen. Diesmal schicke ich Ihnen also nur den sorgfältigen Vergleich aller mir bekannt gewordenen Beobachtungen mit den zweiten Elementen. Die Unterschiede bis etwa zum 6. Mai kann man wohl getrost größtenteils den jeweiligen Beobachtungen zuschreiben. Die meisten dieser Beobachtungen (34) wurden in \emph{Bremen} gemacht, 15 in \emph{Göttingen}, 12 in \emph{Lilienthal}, 10 in \emph{Berlin}, 5 in \emph{Greenwich}, 3 in \emph{Paris}, 3 in \emph{Prag} und 2 in \emph{Braunschweig}, zusammen 84.
\clearpage
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.10}

\endgroup
\smallskip
\par\indent „Die Deklination von \textsc{Harding} vom 6. April und die Deklinationen von \textsc{Olbers} vom 1. und 19. Mai scheinen fehlerhaft zu sein. Bei mehreren Beobachtungen von \textsc{Olbers}, \textsc{Harding} und \textsc{Bessel} beruht der Vergleich auf einigen späteren Berichtigungen. Die Angaben, die ich Ihnen vielleicht früher mitgeteilt habe, werden daher etwas abweichen.“ — [\textsc{Groombridge} und \textsc{Maskeline} machten Meridianbeobachtungen.]

\smallskip
\noindent---\ ---\ ---

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}
\clearpage
\endgroup
%
\pdfbookmark[1]{Weitere Nachrichten über Vesta (September 1807)}{de-vesta1807september}
\begingroup
\GaussNewcommand{\VestaRATwoNinetySix}{\hbox{\vrule width0pt height5.708333bp depth0pt\pdfliteral{q 0 g 0.000000 4.083333 m 0.000000 3.416667 l 0.166667 3.375000 l 0.166667 3.208333 l 0.333333 3.208333 l 0.333333 3.375000 l 0.500000 3.416667 l 0.500000 3.541667 l 0.666667 3.583333 l 0.708333 3.750000 l 1.208333 3.750000 l 1.250000 3.958333 l 5.166667 3.958333 l 5.208333 3.750000 l 5.416667 3.708333 l 5.416667 3.041667 l 5.583333 3.000000 l 5.583333 2.666667 l 5.416667 2.625000 l 5.416667 0.875000 l 5.208333 0.833333 l 5.166667 0.666667 l 1.625000 0.666667 l 1.583333 0.833333 l 0.541667 0.833333 l 0.500000 1.000000 l 0.166667 1.000000 l 0.166667 0.875000 l 0.000000 0.833333 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.333333 0.166667 l 0.375000 0.000000 l 0.875000 0.000000 l 0.916667 0.166667 l 5.916667 0.166667 l 5.916667 0.291667 l 6.083333 0.333333 l 6.083333 1.541667 l 5.916667 1.583333 l 5.916667 2.458333 l 6.083333 2.500000 l 6.083333 2.833333 l 5.916667 2.875000 l 5.916667 4.083333 l 5.750000 4.083333 l 5.708333 4.250000 l 4.333333 4.250000 l 4.291667 4.458333 l 4.083333 4.500000 l 4.083333 5.333333 l 3.958333 5.333333 l 3.916667 5.500000 l 3.750000 5.541667 l 3.750000 5.708333 l 2.708333 5.708333 l 2.666667 5.500000 l 2.000000 5.500000 l 2.000000 5.208333 l 1.791667 5.166667 l 1.791667 4.500000 l 1.625000 4.458333 l 1.583333 4.250000 l 0.166667 4.250000 l 0.166667 4.125000 l h f* Q}\kern6.083333bp}}
\GaussNewcommand{\VestaDecTwoNinetySix}{\hbox{\vrule width0pt height6.250000bp depth0pt\pdfliteral{q 0 g 5.875000 4.083333 m 5.750000 4.083333 l 5.708333 4.250000 l 5.541667 4.291667 l 5.541667 4.458333 l 5.375000 4.458333 l 5.375000 4.291667 l 5.208333 4.250000 l 5.208333 3.958333 l 5.375000 3.916667 l 5.375000 1.041667 l 5.208333 1.000000 l 5.166667 0.833333 l 3.208333 0.833333 l 3.166667 1.000000 l 3.041667 1.000000 l 3.000000 0.833333 l 0.708333 0.833333 l 0.666667 1.000000 l 0.500000 1.041667 l 0.500000 2.291667 l 0.291667 2.333333 l 0.291667 2.625000 l 0.500000 2.666667 l 0.500000 3.541667 l 0.666667 3.583333 l 0.708333 3.750000 l 1.916667 3.750000 l 1.958333 3.958333 l 2.666667 3.958333 l 2.708333 3.750000 l 3.000000 3.750000 l 3.000000 4.083333 l 3.041667 4.125000 l 3.916667 4.125000 l 3.916667 4.250000 l 4.083333 4.291667 l 4.083333 5.500000 l 3.916667 5.541667 l 3.916667 5.708333 l 3.583333 5.708333 l 3.541667 5.875000 l 3.208333 5.875000 l 3.166667 6.041667 l 3.000000 6.083333 l 3.000000 6.250000 l 2.875000 6.250000 l 2.833333 6.041667 l 2.500000 6.041667 l 2.458333 5.875000 l 1.958333 5.875000 l 1.958333 5.208333 l 1.791667 5.166667 l 1.791667 4.500000 l 1.625000 4.458333 l 1.625000 4.291667 l 1.583333 4.250000 l 0.333333 4.250000 l 0.333333 4.125000 l 0.166667 4.083333 l 0.125000 3.916667 l 0.000000 3.916667 l 0.000000 3.041667 l 0.166667 3.000000 l 0.166667 2.666667 l 0.000000 2.625000 l 0.000000 0.333333 l 0.125000 0.333333 l 0.166667 0.166667 l 0.666667 0.166667 l 0.708333 0.000000 l 1.041667 0.000000 l 1.083333 0.166667 l 1.375000 0.166667 l 1.416667 0.000000 l 3.000000 0.000000 l 3.041667 0.166667 l 3.708333 0.166667 l 3.750000 0.333333 l 4.625000 0.333333 l 4.666667 0.166667 l 5.333333 0.166667 l 5.375000 0.333333 l 5.708333 0.333333 l 5.708333 0.458333 l 5.875000 0.500000 l h f* Q}\kern5.875000bp}}
\GaussNewcommand{\ObservedTimeStroke}{\hbox{\vrule width0pt height1.208333bp depth0pt\pdfliteral{q 0 g 0.000000 1.041667 m 0.000000 0.708333 l 0.166667 0.708333 l 0.208333 0.541667 l 0.375000 0.500000 l 0.375000 0.333333 l 0.541667 0.291667 l 0.541667 0.166667 l 0.875000 0.166667 l 0.916667 0.000000 l 1.416667 0.000000 l 1.416667 0.125000 l 1.583333 0.166667 l 1.583333 0.500000 l 1.458333 0.500000 l 1.416667 0.666667 l 1.250000 0.666667 l 1.208333 0.833333 l 0.750000 0.833333 l 0.708333 1.041667 l 0.541667 1.041667 l 0.500000 1.208333 l 0.208333 1.208333 l 0.166667 1.041667 l h f* Q}\kern1.583333bp}}
%
\clearpage
\fancyhead[L]{\small VESTA.}
\hypertarget{native-295-lower}{}
\centerline{VESTA.}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Monatliche Correspondenz. Band XVI. S. 285–291. September 1807.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}

\smallskip
\noindent---\ ---\ ---

\smallskip
\par\indent „Am 8. Juli, schreibt uns Dr. \textsc{Olbers}, habe ich meine Beobachtungen abgeschlossen, weil der tiefe Stand des Planeten, der Mondschein und die Dämmerung sie zu sehr erschwerten. Die letzten sechs Beobachtungen wurden in Gegenwart unseres vortrefflichen Freundes \textsc{Gauss} gemacht, der mich mit einem Besuch erfreut hat. Dieser ausgezeichnete Astronom wird uns nun sehr bald die III. Elemente der \emph{Vesta} geben. Die zweiten Elemente werden unterdessen nur geringfügige Korrekturen erfahren, da sie auch die letzten Beobachtungen noch so genau wiedergeben. Die Rektaszension ist nach ihnen nur etwa $1^{\prime}$ zu groß und die Deklination um weniger als $30^{\prime\prime}$ zu klein. Aus den II. Elementen habe ich ermittelt, dass \emph{Vesta} am 25. März 1796 in der Zone stand, die laut der \emph{Hist. Cél.} damals beobachtet wurde. Doch kann ein kleiner, durchaus
\SourceLeaf{296}möglicher Fehler in der großen Halbachse und damit in der mittleren Bewegung der \emph{Vesta} ihre Deklination für diesen Tag noch stark verändern. Ob jetzt ein beobachteter Stern in dieser Zone fehlt, weiß ich nicht, denn der Teil, in dem die \emph{Vesta} gestanden haben könnte, ist jetzt im Licht der Sonne verborgen.“

\par\indent Wir haben diese \emph{dritten Elemente} vor wenigen Tagen erhalten und geben sie hier wieder. Dr. \textsc{Gauss} hatte dafür außer allen in dieser Zeitschrift schon veröffentlichten Beobachtungen auch eine Reihe Pariser Beobachtungen vom 13. April bis zum 22. Mai verwendet, die ihm Herr \textsc{Bouvard} mitgeteilt hatte.

\smallskip

\begin{center}\begin{tabular}{lr}
Epoche 31. März 1807, Mittag in Bremen  & $192^{\circ}\;23^{\prime}\;30^{\prime\prime}1$ \\
Tägliche tropische Bewegung .\ .\ . & $981^{\prime\prime}8459$ \\
\shortstack[l]{Aphel, für die Epoche siderisch\\fest} .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $69^{\circ}\;50^{\prime}\;31^{\prime\prime}9$ \\
Aufsteigender Knoten .\ .\ .\ .\ . & $103^{\circ}\;18^{\prime}\;28^{\prime\prime}$ \\
Neigung der Bahn .\ .\ .\ .\ .\ .\ . & $7\;8\;10.7$ \\
Exzentrizität .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $0.0855050$ \\
Logarithmus des mittleren Abstands .\ . & $0.3720160$ \\
\end{tabular}\end{center}
\par\indent Diese Elemente unterscheiden sich nur geringfügig von den zweiten. Dadurch wird jedoch die geozentrische Position der \emph{Vesta} zur Zeit der nächsten Opposition im September 1808 um $22^{\prime}$ größer. Zugleich hatte Dr. \textsc{Gauss} die Güte, uns jene Reihe Pariser Beobachtungen samt den Differenzen zwischen den beobachteten und den nach den II. Elementen berechneten Positionen zu schicken.

\smallskip
\clearpage\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{center}
\end{center}\endgroup

\par\indent Die Zeiten werden hier von Mitternacht an gezählt, und die Deklination vom 21. April ist offenbar um eine Bogenminute zu klein. Doch wer staunt nicht über diese ganz ausgezeichnete Übereinstimmung der II. Elemente mit dem Himmel?

\par\indent „Die Ephemeride für den Lauf der \emph{Vesta} im nächsten Jahr, schreibt uns Dr. \textsc{Gauss} weiter, lege ich bei. Ein großer Teil des diesmaligen Laufs der \emph{Vesta} fällt auf die Karte von \textsc{Harding} für die Bewegung der \emph{Ceres} im Jahr 1804, die der M. Corr. beigefügt ist. Professor \textsc{Harding} wird das Blatt seines Atlas, das den übrigen Teil enthält, demnächst dem Kupferstecher übergeben. Dieses nützliche Vorhaben kann man gar nicht genug empfehlen und unterstützen. Das erste, sehr sauber gestochene Blatt habe ich bereits in \emph{Bremen} gesehen.“

\SourceLeaf{297}\par\indent Leider wird die \emph{Vesta} nach der beiliegenden Ephemeride erst im Mai oder Juni des folgenden Jahres wieder sichtbar. [Lauf der Vesta vom 2. Mai 1808 bis zum 18. März 1809 in Abständen von vier Tagen nach den III. Elementen. Rektaszension und Deklination auf Bogenminuten, Logarithmus des Abstands auf vier Dezimalstellen.]

\par\indent Da die Elemente der \emph{Vesta}-Bahn jetzt schon recht gut angenähert sind, wird es interessant sein, in älteren Sternverzeichnissen nach \emph{Vesta} zu suchen. Unser Versuch, eine Beobachtung der \emph{Vesta} unter den Beobachtungen von \textsc{Mayer} zu finden, war bisher vergeblich.

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\clearpage
\endgroup
%
\pdfbookmark[1]{Weitere Nachrichten über den Kometen von 1807 (Dezember 1807)}{de-comet1807december}
\begingroup
\Needspace{24\baselineskip}\fancyhead[L]{\small KOMET VON 1807.}
\centerline{KOMET VON 1807.}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Monatliche Correspondenz. Band XVI. S. 562–567. Dezember 1807.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}
\par\indent ---\ ---\ --- Dr. \textsc{Gauss}, der die Bahn keines am Himmel erscheinenden Fremdlings unbeachtet lässt, schrieb uns am 16. November. „Aus den Bremer und Lilienthaler Beobachtungen bis zum 5. November habe ich folgende parabolische Elemente des Kometen abgeleitet

\smallskip

\begin{center}\begin{tabular}{lr}
Durchgang duchs Perihel, 18. Sept. .\ .\ .\ .\ . & $19^{\text{u}}\;6^{\text{m}}$ in Paris \\
Länge des Perihels .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $271^{\circ}\;0^{\prime}\;13^{\prime\prime}3$ \\
$\AscendingNode$ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $266\;38\;31.2$ \\
\multicolumn{2}{l}{beide vom scheinbaren Äquinoktium aus gezählt} \\
Log. des kleinsten Abstandes .\ .\ .\ .\ .\ . & $9.8114927$ \\
{}[Neigung der Bahn .\ .\ .\ .\ .\ .\ .\ .\ .\ . & $63^{\circ}\;12^{\prime}\;35^{\prime\prime}6$] \\
\multicolumn{2}{l}{Rechtläufige Bewegung}
\end{tabular}\end{center}

\par\indent Diese Elemente unterscheiden sich nur geringfügig von denen, die ich schon früher aus einigen Berliner Beobachtungen berechnet hatte. Ebenso weichen sie nur wenig von denen ab, die Herr \textsc{Bessel} aus einer kürzeren Reihe von Beobachtungen abgeleitet hat. Von Göttingen aus werde ich Ihnen mehr darüber schreiben.“

\begin{flushright}
[\textsc{von Zach}.]
\end{flushright}

\clearpage
\endgroup
%
\pdfbookmark[1]{Juno. Elemente VII (23. Januar 1808)}{de-juno1808elementsVII}
\begingroup
\Needspace{15\baselineskip}\fancyhead[L]{\small JUNO. ELEMENTE VII.}
\centerline{JUNO. ELEMENTE VII.}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Göttingische gelehrte Anzeigen. Stück 14. S. 129, 130. 23. Januar 1808.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}

\par\indent Von der \emph{Juno} sind aus dem vergangenen Jahr nur die Beobachtungen bekannt geworden, die Inspektor \textsc{Bessel} in Lilienthal im März, April und Mai mit dem Kreismikrometer gemacht hat. Wahrscheinlich war dieser Planet so lichtschwach, dass er sich nirgends mit feststehenden Instrumenten beobachten ließ. Überdies waren die meisten Astronomen, solange er sichtbar war, so sehr mit der neu entdeckten \emph{Vesta} beschäftigt, dass Juno darüber etwas vernachlässigt worden sein mag. Unser Professor \textsc{Gauss} hat daher nicht gezögert, jene Beobachtungen zur Verbesserung der bisherigen Elemente der Juno zu verwenden, zumal Herr \textsc{Bessel} mit
\SourceLeaf{298}einem ausgezeichneten Teleskop beobachtet hat und im Umgang mit dem Kreismikrometer besonders geschickt ist. Zunächst wurde mithilfe der Beobachtungen vom Mai die Opposition bestimmt. Dabei ergab sich folgendes Ergebnis:

\[
\begin{array}{l}
1807.\ \text{Mai}\ 17.\quad 12^{\text{u}}\,27^{\text{m}}\,41^{\text{s}}\ \text{m.\,Z. in Göttingen}\\[2pt]
\text{wahre Länge}\ .\ .\ .\ .\ .\ 236^{\circ}\ 4^{\prime}\ 57^{\prime\prime}6.\\[2pt]
\text{wahre geozentrische Breite}\quad 16\;56\;0.1\ \text{nördl.}
\end{array}
\]\par\indent Aus der Verbindung dieser Opposition mit denen von 1804 und 1806 und mit anderen Positionen von 1804, 1805 und 1806 wurden dann die folgenden neuen Elemente (VII.) berechnet. Sie geben sämtliche zugrunde gelegten Beobachtungen möglichst genau wieder. [Sie stehen in diesem Abdruck auf Seite 294 als Teil des Briefes an \textsc{Bode} vom 24. Januar 1808.]\par\indent Die Ephemeride für die nächste Erscheinung der Juno nach diesen neuen Elementen ist bereits fertig, und die Astronomen werden sie in der Monatlichen Correspondenz des Freiherrn \textsc{von Zach} finden. Diese Rechnung war umso notwendiger, als die von Professor \textsc{Bode} im Jahrbuch für 1810 nach den VI. Elementen berechnete Ephemeride die Rektaszensionen um die Zeit der nächsten Opposition um mehr als $\frac{3}{4}$ Grad zu groß angibt. Die auch diesmal noch sehr geringe Lichtstärke der Juno wird das Auffinden und Beobachten sehr erschweren.
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss an Bode (24. Januar 1808)}{de-bode1808jan}
\begingroup
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-298-lower}{}
\begin{center}
GAUSS AN BODE.
\end{center}

\begin{center}
\begin{tabular}{c}
\hline
Astronomisches Jahrbuch für 1811. S. 135--139. Berlin 1808.\\
\hline
\end{tabular}
\end{center}

\begin{flushright}
Göttingen, 24. Januar 1808.
\end{flushright}

{\rightskip=0pt plus 1em\par\indent Zunächst werden die mit meinem Ortswechsel; verbundenen Unruhen und danach meine durch äußerst ungünstiges Wetter vereitelte Hoffnung, Ihre Kometenbeobachtungen mit zahlreichen hiesigen Beobachtungen zu erwidern, mein langes Schweigen entschuldigen. Hier erhalten Ew. --- unterdessen die wenigen Beobachtungen des Kometen, die ich dem hier fast ununterbrochen bedeckten Himmel habe abgewinnen können.\par}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{lrrrl}
& M. Z. in Göttingen. & Rektasz. & Dekl. & \\
1807. Dez. 17. & $11^{\text{u}}\,24^{\text{m}}\,44^{\text{s}}$ & $305^{\circ}\;54^{\prime}\;0^{\prime\prime}$ & $45^{\circ}\;4^{\prime}\;30^{\prime\prime}$ & \\
29. & $7\;59\;21$ & $318\;57\;41$ & $46\;41\;48$ & \\
& $11\;36\;33$ & $319\;6\;35$ & $46\;43\;11$ & \\
1808. Jan. 4. & $7\;22\;12$ & $325\;11\;19$ & $47\;12\;46$ & \smash{\raisebox{16.5pt}{$\left.\vphantom{\begin{array}{c}0\\0\\0\\0\end{array}}\right\}$ von mir.}}\\
& $9\;13\;57$ & $325\;15\;53$ & & \\
& $17\;30\;26$ & $325\;36\;38$ & & von Prof. \textsc{Harding}.\\
\end{tabular}
\end{center}

\par\indent Die parabolische Bahn des Kometen hatte ich bereits Anfang November aus einigen Bremer und Lilienthaler Beobachtungen berechnet. Da diese bisher noch nicht bekannt geworden sind, teile ich sie Ihnen hier mit.

\SourceLeaf{299}\noindent Durchgang durch das Perihelium 18. Sept. $19^{\text{u}}\,16^{\text{m}}\,0^{\text{s}}$ Merid. von Paris.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Länge des Perihels .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271^{\circ}\;0^{\prime}\;13^{\prime\prime}3.$ \\
Logarithmus des kleinsten Abstands , .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9.8114927$ \\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266^{\circ}\;38^{\prime}\;31^{\prime\prime}2.$ \\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63\;12\;35.6.$ \\
\end{tabular}\end{center}

\noindent Bewegung rechtläufig.

\par\indent Ende November und Anfang Dezember wichen diese Elemente um etwa $1^{\prime}$ von den Beobachtungen ab, danach nahm der Fehler aber wieder ab. Sollte es mir gelingen, noch einige Beobachtungen des Kometen zu erhalten, werde ich die oben angegebene Bahn danach noch einmal verbessern. Die Korrekturen werden aber gewiss sehr klein sein. Über die Abweichung der Bahn von der Parabel, die nicht beträchtlich sein kann, wird sich anhand der Beobachtungen schwerlich etwas entscheiden lassen.

\par\indent Meine neuen (X.) Elemente der \emph{Pallas} sind folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche 1808 Meridian von Göttingen .\;.\;.\;.\;.\;.\;.\; & $252^{\circ}\;32^{\prime}\;28^{\prime\prime}5$ \\
Tägliche tropische Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $770^{\prime\prime}2143$ \\
Logarithmus der großen Halbachse .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.4423149$ \\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2450198$ \\
Perihel 1803 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $121^{\circ}\;3^{\prime}\;11^{\prime\prime}4$ \\
$\AscendingNode\;1803$ .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $172\;28\;56.9$ \\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $34\;37\;41.0$ \\
\end{tabular}\end{center}

\par\indent Die Elemente der \emph{Juno} habe ich vor Kurzem anhand der Beobachtungen verbessert, die Herr \textsc{Bessel} im vergangenen Jahr angestellt hat. Hier sind die neuen (VII.) Elemente:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche, Meridian von Göttingen 1805 .\;.\;.\;.\;.\;.\;.\; & $42^{\circ}\;37^{\prime}\;3^{\prime\prime}7$ \\
1806 .\;.\;.\;.\;.\;.\;.\; & $125\;7\;57.8$ \\
1807 .\;.\;.\;.\;.\;.\;.\; & $207\;38\;51.8$ \\
1808 .\;.\;.\;.\;.\;.\;.\; & $290\;23\;19.8$ \\
Mittlere tägliche tropische Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\; & $813^{\prime\prime}8468$ \\
Tropische Umlaufszeit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $1592\;\text{Tage}\;10\tfrac12\;\text{St.}$ \\
Sonnennähe 1805 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $53^{\circ}\;19^{\prime}\;0^{\prime\prime}2$ \\
Aufsteigender Knoten 1805 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $171\;4\;28.2$ \\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2554996$ \\
Logarithmus der großen Halbachse .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.4263781$ \\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $13^{\circ}\;4^{\prime}\;26.2$ \\
\end{tabular}\end{center}

\par\indent Die daraus berechnete Ephemeride für 1808 lautet: [Sie gibt für Mitternacht in Göttingen vom 16. April bis zum 28. Dezember in Abständen von vier Tagen Rektaszension und Deklination auf Minuten genau an.]

\par\indent Mein Werk über die Bestimmung der Bahnen der Himmelskörper ist jetzt im Druck. Ich hoffe, dass es zu Ostern erscheinen kann.

\clearpage
\pdfbookmark[1]{Gauss an Bode (23. Juli 1808)}{de-bode1808jul}
\SourceLeaf{300}
\begin{flushright}
Göttingen, 23. Juli 1808.
\end{flushright}

\par\indent Auf Ew. --- Wunsch teile ich Ihnen hier die Beobachtungen mit, die ich seither an den neuen Planeten machen konnte. Sie wurden alle mit dem Kreismikrometer gemacht. Mit unserem Mauerquadranten wird dieses Jahr nur Vesta beobachtet werden können, und sie kulminiert noch bei Tage.

\Needspace{9\baselineskip}
\begin{center}\emph{Beobachtungen der Juno.}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittl. Zeit\\in Göttingen} & \shortstack{Rektaszension} & \shortstack{südliche\\Deklination}\\
Juni 20 & $11^{\text{u}}\,49^{\text{m}}\,0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
Juli 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\begin{center}\emph{Beobachtungen der Vesta.}\end{center}

\begin{center}\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrl}
Juni 22 & $13^{\text{u}}\,46^{\text{m}}\,25^{\text{s}}$ & $353^{\circ}\;12^{\prime}\;17^{\prime\prime}$ & $9^{\circ}\;12^{\prime}\;16^{\prime\prime}$ & \\
Juli 1 & $14\;38\;57$ & $354\;28\;3$ & $9\;9\;39$ & \\
2 & $12\;50\;2$ & $355\;7\;7$ & & (von Prof. \textsc{Harding}).\\
13 & $13\;22\;37$ & $356\;35\;27$ & $9\;27\;40$ & \\
\end{tabular}\end{center}

\Needspace{7\baselineskip}\begin{center}\emph{Beobachtungen der Pallas.}\end{center}

\begin{center}\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrl}
Juli 13 & $12^{\text{u}}\,3^{\text{m}}\,17^{\text{s}}$ & $300^{\circ}\;21^{\prime}\;49^{\prime\prime}$ & $18^{\circ}\;41^{\prime}\;44^{\prime\prime}$ nördl. & \\
15 & $12\;1\;28$ & $299\;57\;3$ & $18\;32\;40$ & (von Prof. \textsc{Harding}).\\
\end{tabular}\end{center}

\par\indent Vesta hat jetzt schon die $7^{\text{te}}$ Größe. Juno und Pallas sind dagegen sehr lichtschwach und schätzungsweise kaum von $10^{\text{ter}}$ Größe. Ceres habe ich noch nicht gesehen. Die Beobachtungen der Pallas werden wenig zuverlässig sein, da sie nur mit einem schwächeren Instrument gemacht werden konnten, weil der Planet für das Herschel-Teleskop jetzt zu hoch steht. --- Wegen der Elemente verweise ich auf Nr. 14, 40 und 107 unserer gelehrten Anzeigen [Seite 292, 299, 300 dieses Bandes]. Ephemeriden für das nächste Jahr werde ich erst nach einer erneuten Verbesserung der Elemente erstellen. Bei Vesta halte ich eine Ephemeride umso weniger für nötig, da sie, wenn sie im März 1809 unsichtbar geworden ist, erst im Oktober oder November 1809 wieder sichtbar wird. --- Hier noch einige Eintritte der Jupitermonde:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lccl}
$2^{\text{ter}}$ Mond Juni 22. & $12^{\text{u}}\,45^{\text{m}}\,9^{\text{s}}$ & & \textsc{Harding} $3\tfrac12$f. \textsc{Dollond}.\\
& $12\;45\;32$ & & \textsc{Gauss} $10$f. \textsc{Herschel}.\\
$1^{\text{ster}}$ Mond Juli 13. & $13\;45\;36$ & & \textsc{Harding} $4$f. \textsc{Dollond}.\\
& $13\;45\;38$ & & \textsc{Thiarks} $3\tfrac12$f. \textsc{Dollond}.\\
& $13\;45\;38$ & & \textsc{Gauss} $10$f. \textsc{Herschel}.\\
\end{tabular}

Austritte.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lccl}
$4^{\text{ter}}$ Mond Juli 14. & $13\;35\;16$ & & \textsc{Harding} $10$f. \textsc{Herschel}.\\
& $13\;35\;56$ & & \textsc{Thiarks} $3\tfrac12$f. \textsc{Dollond}.\\
$2^{\text{ter}}$ Mond Juli 24. & $12\;32\;13$ & & \textsc{Thiarks} $3\tfrac14$f. \textsc{Dollond}.\\
& $12\;32\;27$ & & \textsc{Harding} $4$f. \textsc{Dollond}.\\
\end{tabular}
\end{center}

\Needspace{8\baselineskip}\par\indent Außerdem 2 Sternbedeckungen.

\smallskip
\noindent Juni 4.\quad $9^{\text{u}}\,3^{\text{m}}\,39^{\text{s}}0$\quad Eintritt von $\iota$ Virginis. \textsc{Gauss} und \textsc{Harding} in derselben Sekunde.

\smallskip
\noindent Juli 6.\quad $10\;39\;6.2$\quad Eintritt von $\mu$ Sagittarii. \textsc{Gauss}.

\smallskip
{\rightskip=0pt plus 3em\par\indent Der König hat den Instrumentenbestand unserer Sternwarte vor Kurzem durch ein Geschenk erweitert, ein Spiegelteleskop von \textsc{Chevalier} und einen Zeitmesser von \textsc{Berthoud}. --- Der Druck meines
\SourceLeaf{301}Werks über die Bestimmung der Planetenbahnen ist noch nicht abgeschlossen. Bisher sind erst 12 Bogen fertig, und das Ganze wird etwa 30 umfassen. Wir erwarten das $4^{\text{te}}$ Blatt der Karten von Professor \textsc{Harding} mit jeder Post. Wenn dieses wertvolle Unternehmen doch beim Publikum genügend Unterstützung fände!~---\par}
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss an von Lindenau (25. Januar 1808)}{de-lindenau1808}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\VestaAltarThreeOhOne}{\hbox{\vrule width0pt height6.458333bp depth0pt\pdfliteral{q 0 g 1.791667 6.291667 m 1.791667 6.125000 l 1.625000 6.083333 l 1.625000 5.958333 l 1.750000 5.958333 l 1.791667 5.791667 l 1.958333 5.750000 l 1.958333 4.708333 l 1.916667 4.666667 l 1.416667 4.666667 l 1.375000 4.458333 l 0.166667 4.458333 l 0.166667 4.333333 l 0.000000 4.291667 l 0.000000 3.958333 l 0.166667 3.916667 l 0.166667 3.416667 l 0.000000 3.375000 l 0.000000 2.708333 l 0.166667 2.666667 l 0.166667 2.333333 l 0.333333 2.291667 l 0.333333 1.791667 l 0.166667 1.750000 l 0.166667 0.750000 l 0.333333 0.708333 l 0.333333 0.208333 l 0.500000 0.208333 l 0.541667 0.000000 l 0.666667 0.000000 l 0.666667 0.166667 l 0.833333 0.208333 l 0.875000 0.375000 l 2.125000 0.375000 l 2.166667 0.208333 l 3.750000 0.208333 l 3.791667 0.375000 l 4.458333 0.375000 l 4.500000 0.208333 l 4.791667 0.208333 l 4.833333 0.375000 l 6.250000 0.375000 l 6.250000 0.500000 l 6.416667 0.541667 l 6.416667 1.041667 l 6.250000 1.083333 l 6.250000 1.416667 l 6.416667 1.458333 l 6.416667 1.750000 l 6.250000 1.791667 l 6.250000 3.208333 l 6.083333 3.250000 l 6.083333 3.916667 l 6.250000 3.958333 l 6.250000 4.125000 l 6.083333 4.166667 l 6.083333 4.458333 l 5.583333 4.458333 l 5.541667 4.666667 l 4.833333 4.666667 l 4.791667 4.458333 l 4.291667 4.458333 l 4.250000 4.666667 l 4.083333 4.708333 l 4.083333 4.833333 l 4.250000 4.875000 l 4.250000 5.750000 l 4.125000 5.750000 l 4.083333 5.916667 l 3.916667 5.958333 l 3.916667 6.083333 l 3.250000 6.083333 l 3.208333 6.291667 l 3.041667 6.291667 l 3.000000 6.458333 l 2.708333 6.458333 l 2.666667 6.291667 l h 0.500000 3.750000 m 0.666667 3.791667 l 0.708333 3.958333 l 0.833333 3.958333 l 0.875000 4.166667 l 2.458333 4.166667 l 2.500000 3.958333 l 2.833333 3.958333 l 2.875000 4.166667 l 5.000000 4.166667 l 5.041667 3.958333 l 5.166667 3.958333 l 5.208333 3.791667 l 5.375000 3.750000 l 5.375000 2.541667 l 5.583333 2.500000 l 5.583333 1.083333 l 5.541667 1.041667 l 2.875000 1.041667 l 2.833333 1.250000 l 2.500000 1.250000 l 2.458333 1.416667 l 2.333333 1.416667 l 2.291667 1.250000 l 1.791667 1.250000 l 1.750000 1.041667 l 1.083333 1.041667 l 1.041667 1.250000 l 0.833333 1.291667 l 0.875000 1.458333 l 1.041667 1.458333 l 1.041667 1.750000 l 0.875000 1.750000 l 0.833333 1.958333 l 0.666667 2.000000 l 0.666667 2.500000 l 0.500000 2.541667 l h f* Q}\kern6.416667bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS AN VON LINDENAU.}
\hypertarget{native-301-lower}{}
\begin{center}GAUSS AN VON LINDENAU.
\end{center}

\begin{center}
\begin{tabular}{c}
\hline
Monatliche Correspondenz. Band XVII. S. 182--188. 1808 Februar.\\
\hline
\end{tabular}
\end{center}

\begin{flushright}
Göttingen, am 25. Januar 1808.
\end{flushright}

Bitte entschuldigen Sie, dass ich Ihnen die erhoffte Reihe guter hiesiger Kometenbeobachtungen wegen des beispiellos schlechten Wetters nicht mitschicken kann. In der ganzen Zeit, die ich hier bin (seit dem 21. November), gab es nur 3 Abende, an denen ich dem ungünstigen Himmel einige spärliche Beobachtungen abgewinnen konnte. Ich gebe sie hier zusammen mit den Abweichungen von meinen Elementen wieder. [Es sind die Beobachtungen vom 17. und 29. Dezember und vom 4. Januar, die weiter unten auf Seite 298 im Abdruck des Aufsatzes vom 25. Februar 1808 aus den Göttingischen gelehrten Anzeigen stehen.]

\par\indent Auf die Beobachtungen vom 29. Dezember kann man sich weniger verlassen, weil das dafür verwendete Instrument schlecht montiert ist. Die beiden ersten Beobachtungen vom 4. Januar sind nur einzelne Bestimmungen zwischen den Wolken. Für sich genommen halte ich sie aber für gut. Die letzte stammt von meinem geschätzten Kollegen, Prof. \textsc{Harding}, und ist der Mittelwert aus einigen gut übereinstimmenden Vergleichen. Im Übrigen können die jüngsten Beobachtungen des Kometen keine große Genauigkeit erreichen, da seine geringe Lichtstärke und sein kaum erkennbarer Kern keine so genaue Beobachtung der Ein- und Austritte mehr zulassen. Im Dezemberheft der M.\,C. [S. 292 dieses Bandes] ist bei meinen Elementen übrigens die Bahnneigung vergessen worden. Sie beträgt $63^{\circ}\;12^{\prime}\;35^{\prime\prime}6$. Das sehe ich in dem Exemplar von Hofrat \textsc{Blumenbach}, das mir soeben gezeigt wurde.

\par\indent Für die Mailänder Beobachtungen der \VestaAltarThreeOhOne{}, die Sie mir freundlicherweise mitgeteilt haben, bin ich Ihnen sehr verbunden. Mein vortrefflicher Freund Herr \textsc{Bessel} war so freundlich, die letzten Beobachtungen unter gebührender Berücksichtigung der Refraktion so genau wie möglich zu reduzieren. Hier sind die Ergebnisse dieser Reduktionen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrrr}
& & & & \multicolumn{2}{c}{Differenzen}\\
1807 & Mittl. Zeit & Rektasz. & Deklination & Rektasz. & Dekl.\\\hline
Sept. 5 & $7^{\text{u}}\,21^{\text{m}}\,13^{\text{s}}0$ & $211^{\circ}\;29^{\prime}\;4^{\prime\prime}5$ & $8^{\circ}\;2^{\prime}\;49^{\prime\prime}9$ südl. & $-46^{\prime\prime}6$ & $-53^{\prime\prime}0$\\
8 & $7\;14\;47.5$ & $212\;49\;55.4$ & $8\;38\;18.1$ & $-54.0$ & $-59.3$\\
8 & $7\;29\;44.8$ & $212\;50\;11.5$ & $8\;38\;16.0$ & $-53.2$ & $-49.9$\\
10 & $7\;13\;14.9$ & $213\;44\;31.7$ & $9\;1\;45.8$ & $-65.5$ & $-61.4$\\
21 & $7\;4\;10.8$ & $218\;51\;35.2$ & $11\;7\;42.5$ & $-82.4$ & $-64.5$\\
26 & $6\;53\;51.8$ & $221\;15\;21.1$ & $12\;2\;59.3$ & $-99.5$ & $-66.9$\\
\end{tabular}\end{center}

\par\indent Prof. \textsc{Harding} war so freundlich, diese Beobachtungen mit meinen III. Elementen zu vergleichen. Daraus ergaben sich die folgenden Differenzen. [In diesem Abdruck stehen sie oben neben den Beobachtungen.]

\par\indent I\SourceLeaf{302}ch halte es für überflüssig, die III. Elemente auf dieser Grundlage jetzt noch einmal zu verbessern. Die Korrekturen wären nur sehr klein, und die Ephemeride im Septemberheft der M.\,C. wird zum Auffinden genügen.

\par\indent Hier sind die neuen Elemente der \emph{Pallas}, nach denen die Ephemeride im Dezemberheft der M.\,C. berechnet wurde:

\begin{center}
X$^{\text{te}}$ Elemente
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{cr}
Epoche & \shortstack{Meridian von\\Göttingen}\\\hline
1802 & $143^{\circ}\;33^{\prime}\;58^{\prime\prime}7$\\
1803 & $221\;39\;26.9$\\
1804 & $299\;57\;45.4$\\
1805 & $18\;3\;13.6$\\
1806 & $96\;8\;41.8$\\
1807 & $174\;14\;10.0$\\
1808 & $252\;32\;28.5$\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Tägliche tropische Bewegung .\;.\;.\;.\;.\; & $770^{\prime\prime}2143$\\
Logarithmus der großen Halbachse .\;.\; & $0.4423149$\\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.2450198$\\
Perihel 1803 .\;.\;.\;.\;.\;.\;.\; & $121^{\circ}\;3^{\prime}\;11^{\prime\prime}4$\\
$\AscendingNode$, 1803 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $172\;28\;56.9$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\; & $34\;37\;41.0$\\
\end{tabular}\end{center}

\par\indent Diese Elemente stützen sich ausschließlich auf die vier Oppositionen von 1803, 1804, 1805 und 1807. Die Beobachtungen von 1802 wurden überhaupt nicht berücksichtigt, da sie sich für eine genaue Bestimmung der Opposition nicht eignen. Alle Längen jener Oppositionen werden genau wiedergegeben,, die Breiten lassen sich zwar nicht genau in Einklang bringen, doch erreichen die Differenzen keine $\frac12$ Minute. Im Übrigen wird Pallas 1808 schwieriger zu beobachten sein als je zuvor, da sie gerade im Aphel steht.

\Needspace{19\baselineskip}
\par\indent Vor einiger Zeit habe ich auch die Elemente der \emph{Juno} verbessert. Die Ergebnisse und die daraus berechnete Ephemeride für 1808 finden Sie in der Beilage. Ich möchte nur noch erwähnen, dass Prof. \textsc{Harding} so freundlich war, die neuen VII$^{\text{ten}}$ Elemente sorgfältig mit den Beobachtungen von Herrn \textsc{Bessel} zu vergleichen, wobei er die Parallaxe außer Acht ließ.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrrr}
1807 & \shortstack{Mittlere Zeit\\Lilienthal} & \shortstack{Berechnete\\Rektasz.} & \shortstack{Untersch.\\R--B} & \shortstack{Berechn. südl.\\Deklination} & \shortstack{Untersch.\\R--B}\\\hline
Mai 5 & $12^{\text{u}}\,46^{\text{m}}\,4^{\text{s}}$ & $240^{\circ}\;5^{\prime}\;11^{\prime\prime}4$ & $+26^{\prime\prime}6$ & $3^{\circ}\;44^{\prime}\;27^{\prime\prime}1$ & $+7^{\prime\prime}8$\\
7 & $12\;25\;33$ & $239\;42\;31.0$ & $+3.6$ & $3\;34\;18.0$ & $+17.6$\\
8 & $11\;30\;29$ & $239\;31\;22.3$ & $+5.6$ & $3\;29\;29.4$ & $+0.1$\\
19 & $12\;8\;26$ & $237\;17\;26.9$ & $-5.6$ & $2\;40\;34.5$ & $-3.8$\\
23 & $11\;51\;8$ & $236\;28\;5.2$ & $-9.5$ & $2\;26\;12.1$ & $+5.9$\\
24 & $11\;14\;57$ & $236\;16\;7.4$ & $-5.2$ & $2\;22\;59.9$ & $-0.2$\\
25 & $11\;54\;26$ & $236\;3\;31.0$ & $-2.6$ & $2\;19\;44.7$ & $-2.3$\\
26 & $11\;50\;58$ & $235\;51\;11.4$ & $-5.7$ & $2\;16\;41.9$ & $-16.0$\\
\end{tabular}\end{center}

\par\indent In der Ephemeride für die $\Pallas$ habe ich einen Druckfehler zu berichtigen. Die letzte Spalte gibt nicht die Abstände der Pallas von der Erde an, sondern deren Logarithmen.

\par\indent Mein Werk über die Bestimmung der Bahnen der Himmelskörper ist jetzt im Druck und wird hoffentlich bald nach Ostern erscheinen können.

\par\indent Ich schicke Ihnen auch kleine Aberrations- und Nutationstafeln mit. Ich hatte sie schon vor vier Jahren berechnet und mehreren Freunden mitgeteilt, die sie praktisch fanden und sich an ihren Gebrauch gewöhnt haben. Mir scheint, dass man mit ihnen von allen allgemeinen Tafeln am schnellsten und kürzesten rechnet. Dass man dafür Sinus- und Logarithmentafeln braucht, fällt nicht ins Gewicht, denn diese hat ohnehin jeder Astronom stets auf dem Schreibtisch. Das Exemplar die\SourceLeaf{303}ser Tafeln, das ich Ihnen hier schicke, ist nach den neuesten Zahlenangaben von Herrn \textsc{von Zach} ganz neu berechnet worden. [Seite 123..128 dieses Bandes.]

\par\indent [Der geozentrische Lauf der Juno ist für Mitternacht in Göttingen vom 16. April bis zum 28. Dezember 1808 in Abständen von vier Tagen angegeben, die Rektaszension und Deklination auf Minuten genau und der Logarithmus des Abstands von der Erde auf vier Dezimalstellen.]

\clearpage
\endgroup
%
\pdfbookmark[1]{Komet von 1807 (25. Februar 1808)}{de-comet1807feb1808}
\begingroup
\Needspace{18\baselineskip}
\fancyhead[L]{\small KOMET VON 1807.}
\begin{center}
KOMET VON 1807.
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont

\end{center}

Das ungünstige Wetter, das den ganzen Winter über anhielt, erlaubte an der hiesigen Sternwarte nur wenige Beobachtungen des letzten Kometen, und diese meist unter ungünstigen Bedingungen. Da die Beobachtungen inzwischen überall zu Ende sein dürften, stellen wir hier alle zusammen, die seit der Ankunft von Prof. \textsc{Gauss} hier möglich waren.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Bis auf die letzte wurden alle diese Beobachtungen mit dem Kreismikrometer durch Vergleich mit Sternen aus der \emph{histoire céleste} angestellt. Bei der letzten diente ein Stern siebter Größe zum Vergleich, dessen Position bis dahin nicht bestimmt war. Erst am 14. Februar ließ sich seine Position beobachten. Die Beobachtung ergab

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Die obige Beobachtung wurde anhand dieser Position reduziert, die noch zu berichtigen ist.

\par\indent Die aus der Monatlichen Correspondenz bereits bekannten parabolischen Elemente des Kometen, die Prof. \textsc{Gauss} schon Anfang November berechnet hatte, stimmten mit diesen späteren Beobachtungen folgendermaßen überein [die Unterschiede sind in diesem Abdruck oben neben den Beobachtungen angegeben.]

\Needspace{12\baselineskip}
\par\indent Es wäre kaum der Mühe wert, diese Elemente anhand der Beobachtungen nochmals zu verbessern, zumal schon wegen des schwachen Lichts des Kometen seine Ein- und Austritte am 31. Januar nur mit Mühe beobachtet werden konnten und die letzten Beobachtungen daher keine besonders hohe Genauigkeit erreichen konnten. Wenn man an anderen Sternwarten nicht viel mehr Glück hatte, wird sich trotz der langen Sichtbar\SourceLeaf{304}keit dieses Kometen schwerlich eine entscheidende Aussage über die Abweichung seiner Bahn von einer Parabel treffen lassen. Gewiss kann die Abweichung aber in jedem Fall nur sehr klein sein.

\par\indent Am 14. Februar war der Komet im \textsc{Herschel}-Teleskop gerade noch zu sehen, doch an eine eigentliche Beobachtung war nicht mehr zu denken.
\clearpage
\endgroup
%
\pdfbookmark[1]{Ceres. Elemente XII (10. März 1808)}{de-ceres1808xii}
\begingroup
\clearpage
\fancyhead[L]{\small CERES ELEMENTE XII.}
\hypertarget{native-304-lower}{}
\begin{center}CERES ELEMENTE XII.
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\begin{tabular}{c}
\hline
Göttingische gelehrte Anzeigen. Stück 40. Seite 393..395. 10. März 1808. \\
\hline
\end{tabular}
\end{center}

Die Ergebnisse der vorjährigen Beobachtungen der neuen Planeten Vesta, Pallas und Juno liegen der astronomischen Öffentlichkeit bereits vor. Die Ergebnisse zu Juno wurden erst vor Kurzem in diesen Blättern mitgeteilt. Es bleibt also nur noch Ceres, zu der Prof. \textsc{Gauss} seine Untersuchungen gerade abgeschlossen hat. Außer den Beobachtungen, die Prof. \textsc{Harding} im April und Mai 1807 an der hiesigen Sternwarte angestellt hat, und einigen Berliner Beobachtungen konnte Prof. \textsc{Gauss} noch eine schöne Reihe handschriftlich mitgeteilter Mailänder Beobachtungen heranziehen. Aus allen diesen Beobachtungen ergab sich für die letzte Opposition folgendes Resultat:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Zeit der Opposition 1807, Mai 3. .\;.\; & $4^{\text{u}}\,12^{\text{m}}\,44^{\text{s}}$\\
\multicolumn{2}{r}{Meridian von Göttingen}\\
Wahre Länge .\;.\;.\;.\;.\;.\;.\;,\;.\; & $222^{\circ}\;14^{\prime}\;9^{\prime\prime}1$\\
Wahre geozentrische Breite .\;.\;.\;.\; & $10\;40\;15.9$ nordlich.\\
\end{tabular}\end{center}

\noindent Dies ist die \emph{fünfte} Opposition, die seit der Entdeckung der \emph{Ceres} beobachtet wurde.

\par\indent Die letzten Elemente, die auch in diesen Blättern (1806, S. 1946) [von \textsc{Harding}] mitgeteilt wurden, weichen von diesem Ergebnis nur um 3 Minuten in der Länge und nur um 13 Sekunden in der heliozentrischen Breite ab. So klein dieser Unterschied auch ist, so eindeutig beweist er doch, dass die Störungen, auf die sich Prof. \textsc{Gauss} bisher beschränkt hat, nicht mehr ausreichen, um alle vorliegenden Beobachtungen genau wiederzugeben. Bisher wurden nämlich nur die von Jupiter verursachten Störungen berücksichtigt, und auch dabei blieben jene ausgeschlossen, die von höheren Potenzen der Exzentrizitäten abhängen. Um die bisherigen und die künftigen Beobachtungen genau miteinander in Einklang zu bringen, wird man daher vor allem diese zuletzt genannten Störungen nachträglich berücksichtigen müssen. Aus mehr als einem Grund wird es allerdings ratsam sein, für diese Arbeit noch eine oder ein paar neue Oppositionen abzuwarten. Diesmal hat sich Prof. \textsc{Gauss} also noch damit begnügt, die letzten Elemente unter Berücksichtigung allein derjenigen Störungen der Länge und des Radiusvektors zu verbessern, die im Märzheft der Monatlichen Correspondenz von 1803 in Tafeln zusammengestellt sind, wobei er die Störungen der Breite vollständiger berechnet hat (diese sind bisher noch nicht gedruckt worden). So werden die Differenzen möglichst auf alle fünf Oppositionen verteilt. Das Ergebnis dieser Untersuchung sind die folgenden neuen Elemente (in der Reihe Nr. XII), die sich, wie man sehen wird, nur sehr wenig von den letzten unterscheiden. Die Epochen gelten für den Meridian von Göttingen.

\Needspace{18\baselineskip}
\SourceLeaf{305}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrr}
& Mittlere Länge & Perihel\\\hline
1802 & $155^{\circ}\;28^{\prime}\;15^{\prime\prime}7$ & $146^{\circ}\;30^{\prime}\;22^{\prime\prime}1$\\
1803 & $233\;38\;7.1$ & $32\;23.3$\\
1804 & $312\;0\;49.5$ & $34\;24.9$\\
1805 & $30\;10\;40.9$ & $36\;26.1$\\
1806 & $108\;20\;32.3$ & $38\;27.4$\\
1807 & $186\;30\;23.7$ & $40\;28.6$\\
1808 & $264\;53\;6.1$ & $42\;30.2$\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Tägliche mittlere Bewegung .\;.\;.\;.\;.\; & $770^{\prime\prime}9354$\\
Exzentrizität 1806 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $0.0785251$\\
Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\; & $0.00000583$\\
Logarithmus der großen Halbachse .\;.\;.\; & $0.4420439$\\
Aufsteigender Knoten 1806 .\;.\;.\;.\; & $80^{\circ}\;53^{\prime}\;24^{\prime\prime}6$\\
Jährliche Bewegung .\;.\;.\;.\;.\;.\;.\;.\; & $+1^{\prime\prime}48$\\
Neigung der Bahn 1806 .\;.\;.\;.\;.\;.\; & $10^{\circ}\;37^{\prime}\;33^{\prime\prime}2$\\
Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\; & $-0^{\prime\prime}44$\\
\end{tabular}\end{center}

\par\indent Mit den fünf bisherigen Oppositionen stimmen diese Elemente folgendermaßen überein:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrr}
& \multicolumn{2}{c}{Unterschied} & \multicolumn{2}{c}{\shortstack{Nach den\\XIII. Elementen}}\\
& \shortstack{heliozentr. Länge\\in der Bahn} & \shortstack{heliozentrische\\Breite} & & \\\hline
1802 & $-24^{\prime\prime}1$ & $+1^{\prime\prime}2$ & $-0^{\prime\prime}5$ & $-1^{\prime\prime}9$\\
1803 & $+40.9$ & $-9.6$ & $+22.1$ & $-5.3$\\
1804 & $-21.0$ & $-3.1$ & $-34.9$ & $-1.2$\\
1806 & $+7.8$ & $0$ & $+26.7$ & $-3.6$\\
1807 & $-9.5$ & $-11.3$ & $-26.9$ & $-11.7$\\
1808 & $+62.7$ & & $+20.8$ & $-6.0$\\
\end{tabular}\end{center}

\noindent [Den Vergleich mit der Opposition von 1808 und die Unterschiede für die Elemente Nr. XIII hat \textsc{Gauss} handschriftlich hinzugefügt. \textsc{Schering}.]

\clearpage
\endgroup
%
\pdfbookmark[1]{Komet von 1807 (2. April 1808)}{de-comet1807apr1808}
\begingroup
\Needspace{20\baselineskip}
\fancyhead[L]{\small KOMET VON 1807.}
\begin{center}
KOMET VON 1807.
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\begin{tabular}{c}
\hline
Göttingische gelehrte Anzeigen. Stück 53. Seite 521..523. 2. April 1808. \\
\hline
\end{tabular}
\end{center}

Einem Brief an Prof. \textsc{Gauss} vom 18. März zufolge hatte Inspektor \textsc{Bessel} in Lilienthal das Glück, den letzten Kometen noch bis gegen Ende Februar verfolgen zu können. Wir beeilen uns, diese wertvollen Beobachtungen hier mitzuteilen.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & Mittlere Zeit & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare\\nördl. Deklination}\\\hline
Jan. 4 & $9^{\text{u}}\,49^{\text{m}}\,40^{\text{s}}$ & $325^{\circ}\;17^{\prime}\;16^{\prime\prime}1$ & $47^{\circ}\;13^{\prime}\;11^{\prime\prime}1$\\
4 & $11\;34\;32$ & $325\;21\;47.6$ & $47\;13\;40.9$\\
12 & $6\;58\;59$ & $333\;3\;58.2$ & $47\;40\;58.8$\\
21 & $7\;26\;15$ & $341\;19\;13.0$ & $47\;59\;15.3$\\
23 & $6\;49\;6$ & $343\;2\;37.9$ & $48\;2\;5.2$\\
Febr. 19 & $7\;20\;6$ & $3\;43\;35.7$ & $48\;21\;17.1$\\
20 & $7\;23\;15$ & $4\;24\;3.7$ & $48\;21\;33.5$\\
24 & $7\;35\;16$ & $7\;3\;11.1$ & $48\;23\;38.3$\\
\end{tabular}\end{center}

\par\indent Nach Herrn \textsc{Bessel}s eigenem Urteil verdient unter den im Februar beobachteten Deklinationen allein die vom 20. Vertrauen.

W\SourceLeaf{306}ir fügen diesen Beobachtungen auch die späteste von Dr. \textsc{Olbers} in Bremen hinzu. Die früheren Beobachtungen dieses Astronomen sind bereits aus der Monatl. Correspondenz bekannt:

\begin{quote}
Febr. 14. $7^{\text{u}}\,30^{\text{m}}\,36^{\text{s}}$ mittl. Z.\quad Rektasz. $0^{\circ}\;15^{\prime}\;53^{\prime\prime}$,\quad nördl. Deklination $48^{\circ}\;18^{\prime}\;10^{\prime\prime}$
\end{quote}

\par\indent Herr \textsc{Bessel} hat diese letzten Beobachtungen benutzt, um seine parabolischen Elemente noch einmal zu verbessern. Dabei erhielt er die folgenden Ergebnisse, die sich nur wenig von den Elementen des Herrn Prof. \textsc{Gauss} unterscheiden:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\shortstack[l]{Durchgang durch das Perihel,\\Pariser Zeit 1807 September} .\;.\;.\; & $18{,}82718$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63^{\circ}\;14^{\prime}\;28^{\prime\prime}1$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266\;36\;51{,}7$\\
Perihel .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271\;6\;7{,}5$\\
\multicolumn{2}{l}{(beide vom mittleren Äquinoktium aus gezählt)}\\
Logarithmus des kleinsten Abstands .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9{,}8122168$\\
Logarithmus der mittleren Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2418031$\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}
\par\indent Diese Elemente lassen für die Breiten zu Anfang Dezember noch eine Abweichung von einer Minute übrig. Durch Verteilung ließe sich dieser Fehler noch beträchtlich vermindern. Herr \textsc{Bessel} zog es jedoch vor, die parabolische Hypothese beiseitezulassen und die Beobachtungen möglichst genau mit einer elliptischen Bahn in Einklang zu bringen. Auch wenn es in der Natur der Sache liegt, dass sich die Abmessungen dieser Bahn nicht genau bestimmen lassen, scheint daraus doch mit ziemlicher Sicherheit hervorzugehen, dass die Bahn tatsächlich elliptisch ist und eine hyperbolische Bahn ausscheidet. Nur bei wenigen Kometen lässt sich nach einer einzigen Erscheinung auch nur so viel mit voller Gewissheit behaupten. Die Elemente der von Herrn \textsc{Bessel} bestimmten elliptischen Bahn lauten:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Zeit des Durchgangs durch das Perihel September .\;.\;.\;.\;.\;.\; & $18{,}74986$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $63^{\circ}\;10^{\prime}\;53^{\prime\prime}2$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $266\;46\;3{,}1$\\
Perihel .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $271\;56\;0{,}1$\\
\multicolumn{2}{l}{(beide vom mittleren Äquinoktium aus gezählt.)}\\
Logarithmus des kleinsten Abstands .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $9{,}8105558$\\
Logarithmus der mittleren Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2442946$\\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}9958626$\\
Große Halbachse .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $156{,}253$\\
Umlaufszeit .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $1953{,}2\text{ Jahre.}$\\
\end{tabular}\end{center}
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss an von Lindenau (27. Juni 1808)}{de-lindenau1808june}
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\GaussNewcommand{\VestaAltarThreeOhSeven}{\hbox{\vrule width0pt height6.083333bp depth0pt\pdfliteral{q 0 g 1.625000 5.916667 m 1.625000 5.791667 l 1.791667 5.750000 l 1.791667 4.500000 l 1.916667 4.500000 l 1.958333 4.333333 l 1.916667 4.291667 l 1.416667 4.291667 l 1.375000 4.125000 l 0.000000 4.125000 l 0.000000 3.625000 l 0.125000 3.625000 l 0.166667 3.791667 l 0.500000 3.791667 l 0.541667 3.958333 l 3.000000 3.958333 l 3.041667 3.791667 l 3.208333 3.791667 l 3.250000 3.958333 l 3.375000 3.958333 l 3.416667 3.791667 l 3.541667 3.791667 l 3.583333 3.958333 l 5.000000 3.958333 l 5.041667 3.791667 l 5.208333 3.750000 l 5.208333 2.166667 l 5.375000 2.125000 l 5.375000 2.000000 l 5.208333 1.958333 l 5.208333 1.458333 l 5.375000 1.416667 l 5.375000 0.916667 l 5.333333 0.875000 l 3.041667 0.875000 l 3.000000 0.708333 l 2.875000 0.708333 l 2.833333 0.875000 l 1.958333 0.875000 l 1.958333 0.750000 l 1.791667 0.708333 l 1.750000 0.875000 l 0.375000 0.875000 l 0.333333 0.916667 l 0.333333 1.250000 l 0.166667 1.250000 l 0.166667 1.083333 l 0.000000 1.041667 l 0.000000 0.916667 l 0.166667 0.875000 l 0.166667 0.750000 l 0.000000 0.708333 l 0.000000 0.375000 l 0.125000 0.375000 l 0.166667 0.208333 l 0.333333 0.208333 l 0.375000 0.000000 l 0.500000 0.000000 l 0.541667 0.208333 l 1.750000 0.208333 l 1.791667 0.000000 l 1.916667 0.000000 l 1.958333 0.208333 l 2.125000 0.208333 l 2.166667 0.000000 l 2.458333 0.000000 l 2.500000 0.208333 l 2.833333 0.208333 l 2.875000 0.000000 l 3.000000 0.000000 l 3.041667 0.208333 l 3.750000 0.208333 l 3.791667 0.000000 l 3.916667 0.000000 l 3.958333 0.208333 l 4.125000 0.166667 l 4.125000 0.000000 l 4.291667 0.000000 l 4.333333 0.208333 l 4.625000 0.208333 l 4.666667 0.000000 l 4.833333 0.000000 l 4.875000 0.208333 l 5.333333 0.208333 l 5.375000 0.000000 l 5.541667 0.000000 l 5.583333 0.208333 l 5.875000 0.208333 l 5.875000 0.500000 l 6.083333 0.541667 l 6.083333 0.875000 l 5.875000 0.916667 l 5.875000 1.416667 l 6.083333 1.458333 l 6.083333 1.583333 l 5.875000 1.625000 l 5.875000 1.958333 l 6.083333 2.000000 l 6.083333 2.333333 l 5.875000 2.375000 l 5.916667 2.541667 l 6.083333 2.541667 l 6.083333 3.041667 l 5.875000 3.083333 l 5.916667 3.250000 l 6.083333 3.250000 l 6.083333 3.416667 l 5.875000 3.458333 l 5.875000 3.583333 l 6.083333 3.625000 l 6.083333 3.750000 l 5.875000 3.791667 l 5.875000 4.125000 l 5.750000 4.125000 l 5.708333 4.291667 l 4.125000 4.291667 l 4.083333 4.458333 l 3.916667 4.500000 l 3.916667 4.666667 l 4.083333 4.708333 l 4.083333 5.000000 l 4.291667 5.041667 l 4.291667 5.208333 l 4.125000 5.208333 l 4.083333 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.041667 5.750000 l 3.000000 5.916667 l 2.833333 5.958333 l 2.833333 6.083333 l 2.333333 6.083333 l 2.333333 5.791667 l 2.666667 5.791667 l 2.708333 5.750000 l 2.708333 5.041667 l 2.500000 5.000000 l 2.458333 5.041667 l 2.458333 5.541667 l 2.166667 5.541667 l 2.125000 5.750000 l 1.958333 5.750000 l 1.916667 5.916667 l h 3.916667 4.291667 m 4.083333 4.333333 l 4.125000 4.166667 l 3.958333 4.125000 l h 3.750000 4.458333 m 3.916667 4.500000 l 3.958333 4.333333 l 3.791667 4.291667 l h 2.333333 5.041667 m 2.500000 5.000000 l 2.500000 4.333333 l 2.458333 4.291667 l 2.291667 4.333333 l 2.291667 5.000000 l h 3.541667 5.416667 m 3.583333 5.375000 l 3.583333 4.708333 l 3.541667 4.666667 l 3.250000 4.666667 l 3.250000 4.500000 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.000000 l 3.375000 5.041667 l 3.375000 5.208333 l 3.250000 5.208333 l 3.208333 5.375000 l 3.250000 5.416667 l h f* Q}\kern6.083333bp}}
%
\clearpage
\fancyhead[L]{\small GAUSS AN VON LINDENAU.}
\hypertarget{native-306-lower}{}
\begin{center}GAUSS AN VON LINDENAU.
\end{center}

\begin{center}
\rule{4cm}{0.4pt}\\
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XVIII. S. 83..86. Juli 1808.\\
\rule{4cm}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, am 27. Juni 1808.
\end{flushright}

\noindent —\;—\;— Obwohl mein Werk schon im Messekatalog stand, ist der Druck leider bis jetzt noch nicht einmal zur Hälfte abgeschlossen. Es geht sehr langsam voran, da ich mir die einzelnen B\SourceLeaf{307}ögen zur letzten Durchsicht zuschicken lasse, Bei einer Aufgabe, die den Gegenstand eines Abschnitts dieses Werks bildet, nämlich die Bahn eines Planeten aus \emph{vier} geozentrischen Positionen zu bestimmen (von denen zwei unvollständig sein können), habe ich schon vor langer Zeit eine weitere Berechnung der Bahn der \emph{Vesta} angestellt, um ein eigens ausgewähltes Beispiel zu geben. Dabei habe ich eine der letzten Mailänder Beobachtungen mitverwendet. Der Natur der Sache nach konnte und sollte diese Bahn zwar nicht das genauestmögliche Ergebnis aus den vorhandenen Beobachtungen sein (denn alle verwendeten Positionen sind \emph{einzelne} Beobachtungen, die zuvor nicht vom wahrscheinlichsten Beobachtungsfehler befreit wurden). Dennoch war abzusehen, dass diese Elemente viel genauer sein mussten als die III$^{\text{ten}}$, die im September bereits um $1^{\prime}$ von den Beobachtungen abwichen. Da diese neuen Elemente bisher noch nicht bekannt geworden sind, teile ich sie Ihnen hier mit.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche, Meridian von Paris 1807 .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;10^{\prime}\;47^{\prime\prime}6$\\
Tägl. mittl. tropische Bewegung .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $978^{\prime\prime}8588$\\
\shortstack[l]{Aphel für die Epoche\\gegenüber den Fixsternen unverändert} .\;.\;.\;.\;.\;.\;.\;.\; & $69^{\circ}\;57^{\prime}\;6^{\prime\prime}5$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $103\;11\;57^{\prime\prime}3$\\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}0880158$\\
Logarithmus des mittleren Abstands .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}3728980$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $7^{\circ}\;8^{\prime}\;20^{\prime\prime}8$\\
\end{tabular}\end{center}

\par\indent Am 22. Juni haben wir Vesta hier wiedergefunden. Seither hatten wir zwar keine klare Nacht mehr, aber der beobachtete Stern stand fast genau dort, wo Vesta zu erwarten war. Er hatte die achte Größe (wie sie der Planet jetzt ungefähr haben muss), und es gab in der Nähe keinen anderen erkennbaren Stern, der Vesta hätte sein können. Professor \textsc{Harding} hatte bei seiner früheren Durchsicht dieser Gegend hier keinen unbeobachteten Fixstern bemerkt. Schließlich scheinen meine eigenen Beobachtungen über ungefähr eine Stunde das Vorrücken in Rektaszension schon ziemlich unverkennbar zu zeigen. So bleibt wohl kein Zeifel, dass es wirklich Vesta war. Die erste klare Nacht wird uns darüber volle Gewissheit geben. Juno haben wir schon am 20. Juni wiedergefunden und beobachtet, obwohl wir sie an diesem Abend eher in einem anderen Stern 10. Größe zu erkennen glaubten, der aber am 21$^{\text{sten}}$ unverändert an seiner Stelle stand. Am 22$^{\text{sten}}$ gab die Beobachtung volle Gewissheit. Juno erreicht kaum die 10. Größe. Doch hoffe ich, dass Sie sie mit dem Passageinstrument beobachten werden, da sie 1806 bei ungefähr gleicher Lichtschwäche in Mailand mit dem Mauerquadranten beobachtet wurde.

\Needspace{10\baselineskip}
\par\indent Hier sind meine Beobachtungen von Juno und Vesta:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrr}
& 1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinb. südl.\\Deklination}\\\hline
$\Juno$ & Juni 20 & $11^{\text{u}}\,49^{\text{m}}\,0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
$\Juno$ & 22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;20$\\
\VestaAltarThreeOhSeven & 22 & $13\;46\;25$ & $353\;12\;17$ & $9\;11\;55$\\
\end{tabular}\end{center}

\par\indent Bei Juno geben die 7$^{\text{ten}}$ Elemente (Gött. gelehrte Anz. 1808, St. 14, Monatl. Corresp. 1808, Febr.) also die Rektaszension um $11^{\prime}$ zu klein und die Deklination um $2^{\prime}$ zu groß an. Bei Vesta geben die dritten Elemente die Rektaszension um $8^{\prime}$ zu klein und die Deklination um $3^{\prime}$ zu groß an. Die obigen Elemente ergeben dagegen eine berechnete Rektaszension von $353^{\circ}\;14^{\prime}\;30^{\prime\prime}$ und eine Deklination von $9^{\circ}\;12^{\prime}\;26^{\prime\prime}$. Jene ist also um $2^{\prime}\;13^{\prime\prime}$, diese um $31^{\prime\prime}$ zu groß. Übrigens ist die beobachtete Deklination ziemlich unsicher, weil der Vergleichsstern sehr ungünstig stand.

N\SourceLeaf{308}och ein paar Beobachtungen aus diesem Monat kann ich Ihnen hier mitteilen.

\par\indent Eintritt von i Virginis am dunklen Mondrand am 4. Juni, $9^{\text{u}}\,3^{\text{m}}\,39^{\text{s}}0$ M. Z., von mir und Professor \textsc{Harding} in derselben Sekunde beobachtet.

\Needspace{8\baselineskip}
\par\indent Eintritt des II$^{\text{ten}}$ Jupitermonds am 22. Juni:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll}
$12^{\text{u}}\,45^{\text{m}}\,9^{\text{s}}$ M. Z. & \textsc{Harding} am $3\frac{1}{4}$-Fuß-\textsc{Dollond}.\\
$12\;45\;32$\quad — & \textsc{Gauss} am 17-Fuß-\textsc{Herschel}.\\
\end{tabular}\end{center}

\par\indent Von Professor \textsc{Hardings} Himmelskarten erwarten wir demnächst das vierte Blatt.

\clearpage
\endgroup
%
\pdfbookmark[1]{Vesta, Juno, Pallas, Ceres (4. Juli 1808)}{de-planets1808july}
\begingroup
\Needspace{16\baselineskip}
\fancyhead[L]{\small VESTA. JUNO. PALLAS. CERES.}
\begin{center}
VESTA. JUNO. PALLAS. CERES.
\end{center}

\begin{center}
\rule{4cm}{0.4pt}\\
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 107. Seite 1065..1068. 4. Juli 1808.\\
\rule{4cm}{0.4pt}
\end{center}

In der Nacht vom 22. auf den 23. Juni wurde der neue Planet \emph{Vesta}, nachdem er bei uns fast ein ganzes Jahr unsichtbar gewesen war, an der hiesigen Sternwarte wiedergefunden und zum ersten Mal wieder beobachtet. Er gleicht bereits ganz einem Stern achter Größe, und während der Beobachtungen, die eine Stunde bis zum Tagesanbruch fortgesetzt wurden, war die Änderung seiner Position schon deutlich zu erkennen. Das Mittel aus allen Vergleichen mit einem Stern achter Größe, dessen scheinbare Position aus der Hist. céleste reduziert und mit

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
$352^{\circ}\;44^{\prime}\;1^{\prime\prime}$ Rektaszension,\\
$8^{\circ}\;58^{\prime}\;9^{\prime\prime}$ südliche Deklination
\end{tabular}\end{center}

\noindent angesetzt wurde, ergab folgendes Resultat:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in\\Göttingen} & \shortstack{Scheinbare\\Rektaszension\\der Vesta} & \shortstack{Südliche\\Deklination\\der Vesta}\\\hline
Juni 22 & $13^{\text{u}}\,46^{\text{m}}\,25^{\text{s}}$ & $353^{\circ}\;12^{\prime}\;17^{\prime\prime}$ & $9^{\circ}\;11^{\prime}\;55^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent Die nach den dritten Elementen von Professor \textsc{Gauss} berechnete und im Septemberheft der Monatl. Correspondenz 1807 abgedruckte Ephemeride gibt die Rektaszension um $8^{\prime}$ zu klein und die Deklination um $3^{\prime}$ zu groß an. Diese Elemente waren schon im Juli des Vorjahrs aus allen damals verfügbaren Beobachtungen berechnet worden. Die letzte war am 11. Juli in Lilienthal gemacht worden. Die Mailänder Astronomen verfolgten den Planeten noch viel länger (bis zum 26. Sept.). Ihre Beobachtungen hätten im Nachhinein eine noch viel genauere Bestimmung der Bahn ermöglicht. Obwohl diese letzten Beobachtungen nach der Berechnung von Professor \textsc{Harding} bereits um mehr als eine Minute von den dritten Elementen abwichen, hielt Professor \textsc{Gauss} damals eine erneute Korrektur der Elemente für unnötig. Die schon berechnete Ephemeride hielt er für mehr als genau genug, um den Planeten wiederzufinden, wie der Erfolg nun auch bestätigt hat. Später fand Professor \textsc{Gauss} doch noch einen Anlass für eine neue Berechnung der Elemente. Er wollte einen Abschnitt seines im Druck befindlichen Werks über die Bahnen der Himmelskörper durch ein ausgewähltes Beispiel erläutern. Das genauestmögliche Endergebnis der Beobachtungen des Vorjahrs lag außerhalb dieses Ziels. Dabei wurde eine der letzten Mailändi\SourceLeaf{309}schen Beobachtungen mitverwendet, dem Zweck der Rechnung entsprechend jedoch \emph{ohne} sie vorher vom wahrscheinlichen Beobachtungsfehler zu befreien. Trotzdem war abzusehen, dass das Ergebnis beträchtlich genauer sein würde als die dritten Elemente. Da es bisher noch nirgends gedruckt ist, fügen wir es hier bei:

\begin{center}
\emph{Elemente der Vesta.}
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Epoche 1807 Meridian von Paris .\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;10^{\prime}\;47^{\prime\prime}6$\\
Tägliche tropische mittlere Bewegung .\;.\;.\;.\;.\;.\;.\;.\; & $978^{\prime\prime}8588$\\
Perihel .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $249^{\circ}\;57^{\prime}\;6^{\prime\prime}5$\\
Aufsteigender Knoten .\;.\;.\;.\;.\;.\;.\;.\;.\;,\;.\;.\; & $103\;11\;57$\\
\multicolumn{2}{l}{\quad beide für 1807 und gegenüber den Fixsternen unverändert}\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $7\;8\;21$\\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;,\;.\;.\;.\;.\;.\; & $0{,}0880158$\\
Logarithmus des mittleren Abstands .\;.\;.\;\hspace{.5em}.\;.\;.\;.\; & $0{,}3728980$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}
\par\indent Die mit \emph{diesen} Elementen für den Zeitpunkt der obigen Beobachtung berechnete Position lautet:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrr}
Rektaszension & Unterschied & Deklination & Unterschied\\\hline
$353^{\circ}\;14^{\prime}\;30^{\prime\prime}$ & $+2^{\prime}\;13^{\prime\prime}$ & $9^{\circ}\;12^{\prime}\;26^{\prime\prime}$ & $+31^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent Es ist noch zu bemerken, dass der Vergleichsstern für die Bestimmung der Deklination sehr ungünstig stand und diese daher nicht sehr zuverlässig ist. Für die Rektaszension glauben wir umso mehr einstehen zu können, da die Hist. cél. zwei Beobachtungen des Vergleichssterns enthält, die sehr gut übereinstimmende Ergebnisse lieferten. Professor \textsc{Gauss} hat die Refraktion bei der Reduktion nach einem eigenen Verfahren berücksichtigt.

\par\indent Schon am 20. Juni wurde hier auch \emph{Juno} wiedergefunden. Sie ist noch sehr lichtschwach und gleicht nur einem Stern 10..11. Größe. Folgende Beobachtungen waren bisher möglich: [Sie stehen oben auf Seite 302 im Brief an \textsc{von Lindenau} vom 27. Juni 1808.]

\par\indent Die Position des Vergleichssterns wurde aus der Histoire céleste bestimmt:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Rektaszension $315^{\circ}\;24^{\prime}\;58^{\prime\prime}$\\
südliche Deklination $2^{\circ}\;4^{\prime}\;20^{\prime\prime}$
\end{tabular}\end{center}

\par\indent Demnach weichen die siebten, im 14. Stück dieser Anzeigen mitgeteilten Elemente um $11^{\prime}$ in der Rektaszension und um $2^{\prime}$ in der Deklination von der Beobachtung ab. Die Ephemeride (Monatl. Corresp., Februar) gibt jene zu klein und diese zu groß an. Diese Differenzen lassen sich schon zum Teil der Wirkung der Störungen zuschreiben.

\par\indent \emph{Pallas} war schon am 20. Mai wiedergefunden worden. Schlechtes Wetter, Mondschein und ein zu großer Abstand von Sternen mit gut bestimmter Position haben aber bisher keine Beobachtungen zugelassen. Nach einer ungefähren Schätzung schien die Ephemeride im Dezemberheft der Monatl. Corresp. die Deklination gut und die Rektaszension um $2^{\prime}$ zu klein anzugeben.

\par\indent \emph{Ceres} stand bisher noch zu tief in der Morgendämmerung. Wir hoffen aber, auch von ihr bald Beobachtungen mitteilen zu können.
\clearpage
\endgroup
%
\pdfbookmark[1]{Gauss an von Lindenau (6. August 1808)}{de-lindenau1808aug06}
\clearpage
\fancyhead[L]{\small GAUSS AN VON LINDENAU.}
\SourceLeaf{310}\begin{center}
GAUSS AN VON LINDENAU.
\end{center}

\hrule
\begin{center}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XVIII. S. 173..175. August 1808.
\end{center}
\hrule

\begin{flushright}
Göttingen, den 6. August 1808.
\end{flushright}

\par\indent Seit meinem letzten Brief habe ich die Beobachtungen der neuen Planeten fortgesetzt, sooft es die Umstände erlaubten. Ich freue mich, Ihnen hier mitzuteilen, was ich bisher ermittelt habe. \emph{Juno}, \emph{Vesta} und \emph{Pallas} ließen sich bisher nur mit dem Kreismikrometer beobachten. Die Beobachtungen der Vesta habe ich aber seit dem 13. Juli nicht fortgesetzt, da sie sich von jetzt an schon im Meridian beobachten lässt. Professor \textsc{Harding} ist auch eine Beobachtung der \emph{Ceres} am Quadranten gelungen. Ich werde sie Ihnen später mitteilen [handschriftliche Bemerkung: Juli 25. $13^{\text{u}}\,14^{\text{m}}\,29^{\text{s}}$ \quad $322^{\circ}\,8^{\prime}\,57^{\prime\prime}6$ \quad $27^{\circ}\,52^{\prime}\,11^{\prime\prime}5$]

\par\indent \emph{Pallas} steht jetzt leider die ganze Nacht für unseren Beobachtungsort zu hoch. Ich konnte nur einige Beobachtungen machen, deren Deklinationen aber unsicher sind.

\par\indent Die Beobachtung der \emph{Vesta} vom 2. Juli und die der \emph{Pallas} vom 15. Juli stammen von Herrn \textsc{Harding}, alle übrigen von mir. Der Fehler der Ephemeride beträgt bei \emph{Pallas} $-4^{\prime}$ in der Rektaszension. Die Deklination stimmt auf $1^{\prime}$ genau. Bei \emph{Juno} ist die Differenz in der Rektaszension inzwischen auf $13^{\prime}$ angewachsen. Die vier letzten Beobachtungen der \emph{Juno} halte ich alle für sehr gut, sofern die Vergleichssterne in der Hist. Cél. gut beobachtet worden sind.

\Needspace{13\baselineskip}
\begin{center}
\emph{Beobachtungen der Pallas.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare\\Deklination}\\\hline
Juli 13 & $12^{\text{u}}\;3^{\text{m}}\;17^{\text{s}}$ & $300^{\circ}\;21^{\prime}\;49^{\prime\prime}$ & $18^{\circ}\;41^{\prime}\;44^{\prime\prime}$ N.\\
15 & $12\;1\;28$ & $299\;57\;3$ & $18\;32\;40$\\
25 & $10\;9\;44$ & $297\;57\;37$ & $17\;40\;10$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}
\begin{center}
\emph{Beobachtungen der Juno.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare\\Deklination}\\\hline
Juni 20 & $11^{\text{u}}\;49^{\text{m}}\;0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$ S.\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
Juli 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
30 & $10\;51\;17$ & $309\;38\;9$ & $3\;57\;13$\\
31 & $11\;40\;57$ & $309\;24\;53$ & $4\;3\;48$\\
Aug. 4 & $10\;42\;53$ & $308\;33\;44$ & $4\;30\;32$\\
5 & $10\;53\;46$ & $308\;20\;39$ & $4\;37\;36$\\
\end{tabular}\end{center}

\par\indent [Im Original sind auch Beobachtungen der \emph{Vesta} vom 22. Juni sowie vom 1., 2. und 13. Juli beigefügt. Sie finden sich auch in der weiter unten auf Seite 309 abgedruckten Mitteilung der Gött. gel. Anz. vom 10. Nov. 1808.]

\par\indent Ich habe bereits levi calamo aus meinen Beobachtungen die Opposition der \emph{Juno} berechnet und die Elemente vorläufig verbessert. Eine kleine Änderung genügt, um alle vier bisher beobachteten Oppositionen mit einer reinen Ellipse sehr genau darzustellen. Sie besteht hauptsächlich in einer leichten Verringerung der Länge des Perihels und einer leichten Erhöhung der mittleren Bewegung. Bald mehr darüber.

\par\indent Unsere Sternwarte hat vom König mehrere astronomische Instrumente geschenkt bekommen. Ein gregorianisches Teleskop von \textsc{Chevalier} und ein Marinechronometer von \textsc{Louis Berthoud} sind schon an\SourceLeaf{311}gekommen. Soweit sich aus den bisherigen Erfahrungen schließen lässt, hat das Chronometer einen ziemlich gleichmäßigen Gang. Freilich wurde sein Gang bisher nur bei beständiger Ruhe beobachtet. Bald werden wir versuchen, damit eine geografische Länge zu bestimmen. [Diese Mitteilung über die Instrumente ist auch in den Gött. gel. Anzeigen, Stück 127, Seite 1265, vom 8. August 1808 mit dem Zusatz abgedruckt „Die übrigen Instrumente, die bisher in Paris waren, dürfen wir ebenfalls bald erwarten.“ \textsc{Schering}.]

\clearpage
%
\pdfbookmark[1]{Juno Elemente VIII (25. August 1808)}{de-juno1808viii}
\Needspace{15\baselineskip}
\fancyhead[L]{\small JUNO ELEMENTE VIII.}
\begin{center}
JUNO ELEMENTE VIII.
\end{center}

\hrule
\begin{center}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 136. Seite 1353..1355. 25. August 1808.
\end{center}
\par\vspace{4pt}\hrule\vspace{4pt}

\par\indent Die ersten Beobachtungen der \emph{Juno}, die in diesem Jahr an der hiesigen Sternwarte gemacht wurden, sind bereits im 107. Stück dieser Zeitschrift [S. 303 dieses Bandes] mitgeteilt worden. Seitdem wurden die Beobachtungen fortgesetzt, sooft die Umstände günstig waren, freilich nur mit dem Kreismikrometer, da der kleine Planet im lichtschwachen Fernrohr unseres Mauerquadranten durchweg unsichtbar blieb. Man hat versucht, diesen Mangel durch zahlreiche und möglichst sorgfältige Vergleiche auszugleichen. Besonders die vier Beobachtungen in der Nähe der Opposition dürfen für so genau gehalten werden, wie es das angewandte Verfahren überhaupt zulässt. Da die Beobachtung vom 22. Juni noch eine kleine Korrektur erfahren hat, stellen wir hier die ersten beiden Bestimmungen noch einmal mit allen späteren zusammen, die bisher gemacht wurden [sie stehen oben auf Seite 305 im Brief an \textsc{von Lindenau} vom 6. Aug. 1808].

\par\indent Demnach ist der Fehler der Ephemeride bei den letzten Beobachtungen in der Rektaszension auf 13 Minuten angewachsen. Der Fehler in der Deklination liegt ziemlich unverändert bei $1\frac{1}{2}$ Minuten. Beobachtungen von anderen Orten sind bisher noch nicht bekannt geworden.

\par\indent Professor \textsc{Gauss} hat die letzten vier Beobachtungen, die besonders gut ausgefallen sind, zur Bestimmung der Opposition benutzt und dabei folgendes Ergebnis erhalten:

\begin{center}
1808. August 2. $9^{\text{u}}\,30^{\text{m}}\,43^{\text{s}}$ mittlere Zeit in Göttingen\\
wahre Länge .\;.\;.\;.\;.\;.\;.\;.\;.\; $310^{\circ}\,16^{\prime}\,31^{\prime\prime}5$\\
wahre geozentrische Breite .\;.\;.\;.\; $13\;53\;56,2$ nordl.
\end{center}

\Needspace{25\baselineskip}
\par\indent Diese Opposition, die \emph{vierte} bisher beobachtete, wurde anschließend mit denen von 1804, 1806 und 1807 verbunden, um die folgenden neuen Elemente (VIII) zu bestimmen. Sie geben sämtliche bisherigen Beobachtungen weiterhin sehr gut wieder.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\multicolumn{2}{c}{Epoche der mittleren Länge}\\
\multicolumn{2}{c}{für den Meridian von Göttingen:}\\\hline
1804 .\;.\;.\;.\;.\;.\;.\;.\; & $320^{\circ}\;1^{\prime}\;20^{\prime\prime}1$\\
1805 .\;.\;.\;.\;.\;.\;.\;.\; & $42\;35\;8.4$\\
1806 .\;.\;.\;.\;.\;.\;.\;.\; & $125\;8\;56.7$\\
1807 .\;.\;.\;.\;.\;.\;.\;.\; & $207\;42\;45.0$\\
1808 .\;.\;.\;.\;.\;.\;.\;.\; & $290\;30\;7.6$\\
1809 .\;.\;.\;.\;.\;.\;.\;.\; & $13\;3\;55.8$\\
1810 .\;.\;.\;.\;.\;.\;.\;.\; & $95\;37\;44.1$\\
\end{tabular}\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
Tägliche mittlere tropische Bewegung .\;.\; & $814^{\prime\prime}324$\\
Tropische Umlaufszeit .\;.\; & 1591 Tage 12 Stunden\\
Perihel 1805 .\;.\;.\;.\;.\;.\;.\; & $53^{\circ}\;10^{\prime}\;53^{\prime\prime}9$\\
Aufsteigender Knoten 1805 .\;.\;.\;.\; & $171\;4\;11{,}3$\\
\multicolumn{2}{l}{\quad Beide als fest gegenüber den Fixsternen vorausgesetzt.}\\
Neigung der Bahn .\;.\;.\;.\;.\;.\;.\;.\; & $13\;4\;11{,}0$\\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}2554521$\\
Logarithmus der großen Halbachse .\;.\;.\; & $0{,}4261883$\\
\end{tabular}\end{center}

\SourceLeaf{312}\par\indent Nach diesen Elementen fällt die nächste Opposition, bei der Juno wieder beträchtlich heller sein wird, auf den 30. Januar 1810, bei $130^{\circ}\,2^{\prime}$ Länge und $14^{\circ}\,51^{\prime}$ südlicher Breite am Kopf der Wasserschlange.

\clearpage
%
\pdfbookmark[1]{Gauss an von Lindenau (30. August 1808)}{de-lindenau1808aug30}
\Needspace{16\baselineskip}
\fancyhead[L]{\small GAUSS AN VON LINDENAU.}
\begin{center}
GAUSS AN VON LINDENAU.
\end{center}

\hrule
\begin{center}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XVIII. S. 269..273. September 1808.
\end{center}
\hrule

\begin{flushright}
Göttingen, am 30. August 1808.
\end{flushright}

\par\indent Ich danke Ihnen sehr herzlich dafür, dass Sie mir die Nachrichten über die beiden letzten Kometen und Ihre Beobachtungen der neuen Planeten so freundlich mitgeteilt haben. Schade, dass die Nachrichten nicht früher bekannt geworden sind. Jetzt ist natürlich an eine Suche nach den Kometen nicht mehr zu denken. Gestatten Sie mir, Ihnen die neuesten Ergebnisse unserer Juno-Beobachtungen im beiliegenden Blatt unserer gel. Anz. vorzulegen. Die Beobachtungen waren folgende:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\Rektaszension der Juno} & \shortstack{Südliche Deklination\\der Juno}\\\hline
Juni 20 & $11^{\text{u}}\;49^{\text{m}}\;0^{\text{s}}$ & $315^{\circ}\;29^{\prime}\;34^{\prime\prime}$ & $2^{\circ}\;16^{\prime}\;23^{\prime\prime}$\\
22 & $12\;0\;45$ & $315\;23\;1$ & $2\;14\;29$\\
Juli 6 & $12\;42\;23$ & $314\;1\;0$ & $2\;19\;7$\\
30 & $10\;51\;17$ & $309\;38\;0$ & $3\;57\;13$\\
31 & $11\;40\;57$ & $309\;24\;53$ & $4\;3\;48$\\
Aug. 4 & $10\;42\;53$ & $308\;33\;44$ & $4\;30\;32$\\
5 & $10\;53\;46$ & $308\;20\;39$ & $4\;37\;36$\\
\end{tabular}\end{center}

\Needspace{11\baselineskip}
\par\indent Demnach ist der Fehler der Ephemeride bei den letzten Beobachtungen in der Rektaszension auf $13^{\prime}$ angewachsen. Der Fehler in der Deklination liegt ziemlich unverändert bei $1^{\prime}5$. Beobachtungen von anderen Orten sind bisher noch nicht bekannt geworden. Die letzten vier Beobachtungen ergeben für die Opposition folgendes Resultat:

\begin{center}
1808 August 2. $9^{\text{u}}\,30^{\text{m}}\,43^{\text{s}}$ mittlere Zeit in Göttingen\\
Wahre Länge .\;.\;.\;.\;.\;.\;.\;.\;.\; $310^{\circ}\,16^{\prime}\,31^{\prime\prime}5$\\
Wahre geozentrische Breite .\;.\;.\;.\; $13\;53\;56,5$ nordl. \end{center}

\par\indent Diese Opposition, die vierte bisher beobachtete, wurde anschließend mit denen von 1804, 1806 und 1807 verbunden, um die folgenden neuen Elemente (VIII) zu bestimmen. Sie geben sämtliche bisherigen Beobachtungen weiterhin sehr gut wieder, [sie sind oben auf Seite 306 aus den Gött. gel. Anzeigen vom 25. Aug. 1808 abgedruckt.]

\par\indent Vesta haben wir seit dem 12. August schon achtmal im Meridian beobachtet, aber die Beobachtungen sind noch nicht alle berechnet.

\par\indent [Den weiteren Teil des Briefes, der den Aufsatz über die Bestimmung der Polhöhe ankündigt, habe ich oben auf Seite 146 dieses Bandes nach jenem Aufsatz wiedergegeben. \textsc{Schering}.]
\clearpage
%
\pdfbookmark[1]{Vesta, Ceres, Komet (10. November 1808)}{de-vestacerescomet1808nov}
\clearpage
\fancyhead[L]{\small VESTA. CERES. KOMET.}
\SourceLeaf{313}\begin{center}
VESTA. CERES. KOMET.
\end{center}

\par\vspace{4pt}\hrule\vspace{4pt}
\begin{center}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 180. Seite 1793..1795. 10. November 1808.
\end{center}
\par\vspace{4pt}\hrule\vspace{4pt}

Professor \textsc{Bode} hat uns die folgenden wertvollen Beobachtungen der \emph{Vesta} mitgeteilt, die an der Berliner Sternwarte gemacht wurden:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Berlin} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare südliche\\Deklination}\\
\hline
Aug. 24 & $11^{\text{u}}\;16^{\text{m}}\;16^{\text{s}}$ & $354^{\circ}\;34^{\prime}\;59^{\prime\prime}$ & $13^{\circ}\;50^{\prime}\;22^{\prime\prime}$\\
Sept. 1 & $12\;48\;0.7$ & $352\;57\;27$ & $14\;49\;41$\\
5 & $11\;8\;0$ & $352\;5\;20$ & $15\;20\;11$\\
13 & $11\;50\;1.0$ & $350\;15\;10$ & $16\;15\;59$\\
15 & $11\;40\;21.7$ & $349\;48\;2$ & $16\;28\;2$\\
20 & $11\;16\;26.7$ & $348\;42\;5$ & $16\;54\;35$\\
Oct. 6 & $10\;1\;55.2$ & $345\;49\;31$ & $17\;42\;7$\\
9 & $9\;48\;36.0$ & $345\;26\;47$ & $17\;44\;4$\\
14 & $9\;26\;57.3$ & $344\;56\;58$ & $17\;42\;30$\\
\end{tabular}\end{center}

\par\indent Alle diese Beobachtungen bis auf die erste und die dritte wurden am Mauerquadranten gemacht.

\par\indent \emph{Ceres} blieb am Mauerquadranten stets unsichtbar. Die folgenden drei Beobachtungen wurden mit dem Kreismikrometer gemacht:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Berlin} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare südliche\\Deklination}\\
\hline
Aug. 29 & $10^{\text{u}}\;52^{\text{m}}\;49^{\text{s}}$ & $314^{\circ}\;45^{\prime}\;57^{\prime\prime}$ & $30^{\circ}\;34^{\prime}\;28^{\prime\prime}$\\
Sept. 16 & $7\;46\;36$ & $312\;26\;31$ & $30\;39\;58$\\
17 & $9\;12\;43$ & $312\;22\;24$ & $30\;40\;4$\\
\end{tabular}\end{center}

\par\indent Die folgenden Beobachtungen des letzten Kometen wurden von den Herren \textsc{Schubert} und \textsc{Wisniewsky} in Petersburg angestellt und uns ebenfalls von Professor \textsc{Bode} freundlicherweise mitgeteilt. Sie sind von besonderem Interesse, weil es die spätesten Beobachtungen sind, die irgendwo gemacht werden konnten. Bei den letzten war der Komet so lichtschwach, dass ihn nur ein sehr scharfes Auge im Fernrohr erkennen konnte. Die Beobachtungen wurden mit dem Kreismikrometer gemacht. Bei der Reduktion berücksichtigte man Refraktion, Nutation und Aberration nicht. Die Vergleichssterne wurden nicht angegeben.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Petersburg} & \shortstack{Rektaszension} & \shortstack{Nordliche\\Deklination}\\
\hline
Jan. 15 & $6^{\text{u}}\;49^{\text{m}}\;30^{\text{s}}$ & $335^{\circ}\;50^{\prime}\;2^{\prime\prime}$ & $47^{\circ}\;47^{\prime}\;27^{\prime\prime}$\\
26 & $7\;2\;25$ & $345\;33\;24$ & $48\;4\;6$\\
Febr. 15 & $8\;45\;44$ & $2\;36\;58$ & $48\;44\;20$\\
25 & $9\;17\;3$ & $9\;21\;23$ & $48\;50\;48$\\
März 1 & $9\;53\;5$ & $12\;33\;34$ & $48\;51\;59$\\
22 & $9\;24\;29$ & $23\;6\;39$ & $48\;48\;25$\\
27 & $10\;54\;20$ & $25\;48\;51$ & $48\;53\;49$\\
\end{tabular}\end{center}

\par\indent Bei dieser Gelegenheit fügen wir auch die Beobachtungen der \emph{Vesta} bei, die in diesem Jahr an der hiesigen Sternwarte gemacht wurden. Die erste, die überhaupt die früheste in diesem Jahr ge\SourceLeaf{314}machte zu sein scheint, wurde bereits im 107. Stück dieser Zeitschrift [S. 303 dieses Bandes] mitgeteilt. Seit dem 10. August wurden die Beobachtungen am Mauerquadranten gemacht. Zufällige Hindernisse haben die Fortsetzung im Oktober unterbrochen.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{17\baselineskip}
\par\indent Herr \textsc{Tiarks} widmet sich bei uns mit Erfolg den mathematischen Wissenschaften und ist bereits sehr geübt im astronomischen Rechnen. Er hat einige dieser Beobachtungen mit den Elementen verglichen, die wir im 107. Stück dieser Anzeigen [S. 303 dieses Bandes] mitgeteilt haben. Daraus ergaben sich folgende Differenzen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\clearpage
%
\pdfbookmark[1]{Vesta (8. April 1809)}{de-vesta1809apr}
\Needspace{16\baselineskip}
\fancyhead[L]{\small VESTA.}
\begin{center}
VESTA.

\par\vspace{4pt}\hrule\vspace{4pt}

\fontsize{9}{11}\selectfont Göttingische gelehrte Anzeigen. Stück 55. Seite 537..540. 8. April 1809.

\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

In einigen früheren Ausgaben unserer Gel. Anz. haben wir die ersten Beobachtungen der Vesta mitgeteilt, die von Juni bis September des vergangenen Jahres an der hiesigen Sternwarte gemacht wurden, ebenso wie die Beobachtungen von Professor \textsc{Bode} in Berlin (1808, S. 1793) [Nov. 10. S. 308 dieses Bandes]. Vor kurzem hat Professor \textsc{Gauss} von Herrn \SourceLeaf{315}\textsc{Bouvard} auch die Beobachtungen dieses Planeten erhalten, die an der kaiserlichen Sternwarte in Paris gemacht wurden. Wir glauben, den Astronomen einen Dienst zu erweisen, wenn wir sie frühzeitig bekannt machen.

\begin{center}
Beobachtungen der Vesta in Paris:
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1808 & \shortstack{Mittlere Zeit\\in Paris} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare südliche\\Deklination}\\
\hline
Aug. 26 & $13^{\text{u}}\;16^{\text{m}}\;23^{\text{s}}5$ & $354^{\circ}\;11^{\prime}\;28^{\prime\prime}80$ & $14^{\circ}\;1^{\prime}\;20^{\prime\prime}3$\\
28 & $13\;6\;56.1$ & $353\;47\;30.30$ & $14\;17\;43.4$\\
Sept. 16 & $11\;35\;23.2$ & $349\;34\;9.45$ & $16\;34\;8.7$\\
19 & $11\;20\;57.3$ & $348\;54\;30.00$ & $16\;50\;16.0$\\
22 & $11\;6\;37.0$ & $348\;16\;15.00$ & $17\;4\;24.0$\\
24 & $10\;57\;7.7$ & $347\;51\;49.80$ & $17\;12\;48.5$\\
25 & $10\;52\;24.5$ & $347\;39\;55.35$ & $17\;16\;36.0$\\
26 & $10\;47\;42.1$ & $347\;28\;18.75$ & $17\;20\;10.0$\\
Oct.  4 & $10\;10\;48.6$ & $346\;6\;32.55$ & $17\;39\;50.5$\\
5 & $10\;6\;18.0$ & $345\;57\;50.25$ & $17\;41\;6.7$\\
6 & $10\;1\;48.7$ & $345\;49\;27.75$ & $17\;42\;20.0$\\
13 & $9\;31\;7.4$ & $345\;1\;51.75$ & $17\;43\;36.3$\\
\end{tabular}\end{center}

{\rightskip=0pt plus 1em \par\indent Aus diesen und den übrigen vorhandenen Beobachtungen hat Professor \textsc{Gauss} die Opposition der Vesta bestimmt, die \emph{erste}, die bisher beobachtet wurde.\par}

\Needspace{7\baselineskip}
\begin{center}Opposition der Vesta:

1808 September 8. $7^{\text{u}}\;52^{\text{m}}\;57^{\text{s}}$ Mittl. Zeit in Göttingen.
\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}

Wahre Länge .\;.\;.\;.\;.\;.\;.\;.\;.\; & $345^{\circ}\;53^{\prime}\;38^{\prime\prime}5$\\
Wahre geozentrische Breite .\;.\;.\;.\; & $11\;0\;25.8$ südl.\\
\end{tabular}\end{center}

\par\indent An der hiesigen Sternwarte wurden die Meridianbeobachtungen der Vesta bis zum November fortgesetzt und dann aufgegeben. Bei abnehmender Helligkeit des Planeten erlaubte die kleine Öffnung des Fernrohrs an unserem Mauerquadranten keine sehr genaue Bestimmung mehr. Weniger genaue Beobachtungen aus dieser Zeit wären für die Verbesserung der Elemente ohnehin von geringem Nutzen gewesen. Erst gegen Ende dieser Sichtbarkeitsperiode wurden die Beobachtungen deshalb mit dem Kreismikrometer wieder aufgenommen. Das unbeständige Wetter ließ zwar nur zwei Beobachtungen zu, doch sie fielen besonders gut aus. Sie verdienen hier umso eher mitgeteilt zu werden, als es wahrscheinlich die spätesten Beobachtungen dieser Periode waren.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1809 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\Rektaszension der Vesta} & \shortstack{Scheinbare südliche\\Deklination}\\
\hline
Febr. 8 & $7^{\text{u}}\;8^{\text{m}}\;25^{\text{s}}$ & $9^{\circ}\;26^{\prime}\;51^{\prime\prime}3$ & $2^{\circ}\;9^{\prime}\;28^{\prime\prime}8$\\
16 & $7\;16\;56$ & $12\;25\;20.0$ & $0\;41\;32.4$\\
\end{tabular}\end{center}

\par\indent Die im 107. Stück unserer vorjährigen Anzeigen [1808. Juli 4. S. 302 dieses Bandes] abgedruckten Elemente weichen von diesen letzten Beobachtungen um 4 Minuten in der Länge und um nur wenige Sekunden in der Breite ab. Sie brauchten daher nur mäßig verbessert zu werden, um sie mit den Beobachtungen von 1807, 1808 und 1809 in Übereinstimmung zu bringen. Hier folgen die neuen Elemente, die Professor \textsc{Gauss} kürzlich bestimmt hat.

\Needspace{20\baselineskip}
\SourceLeaf{316}\begin{center}
IV. \emph{Elemente der Vesta.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\multicolumn{2}{c}{Epochen der mittleren Länge.}\\
\multicolumn{2}{c}{Meridian von Göttingen.}\\
1807 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $168^{\circ}\;16^{\prime}\;35^{\prime\prime}5$\\
1808 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $267\;39\;28.6$\\
1809 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $6\;46\;4.2$\\
1810 .\;.\;.\;.\;.\;.\;.\;.\;.\; & $105\;52\;39.7$\\
1811 .\;.\;.\;.\;.\;.\;.\;.\;\textsuperscript{.}\; & $204\;59\;15.3$\\
\end{tabular}\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}

Perihel 1807, fest gegenüber den Fixsternen .\; & $249^{\circ}\;52^{\prime}\;23^{\prime\prime}8$\\
Aufsteigender Knoten 1807, fest gegenüber den Fixsternen  & $103\;13\;11{,}2$\\
Neigung der Bahn .\;.\;.\;.\;.\;.\; & $7\;8\;18{,}8$\\
Tägliche mittlere tropische Bewegung .\;.\; & $977^{\prime\prime}5221$\\
Tropische Umlaufszeit .\;.\; & 1325 Tage 19 Stunden\\
Exzentrizität .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}0887809$\\
Logarithmus der großen Halbachse .\;.\; & $0{,}3732940$\\
\end{tabular}\end{center}

\par\indent Nach diesen Elementen erwarten wir die zweite Opposition der Vesta am Nachmittag des 1. Januar 1810 bei $100^{\circ}\;43^{\prime}$ Länge und $0^{\circ}\;31^{\prime}$ südlicher geozentrischer Breite.

\Needspace{18\baselineskip}
\par\indent Vielleicht finden einige unserer Leser auch die Ergebnisse über die wechselnde relative Helligkeit dieses Planeten interessant, die Professor \textsc{Gauss} bei diesen Rechnungen nebenbei ermittelt hat. Als Einheit dient die Helligkeit, die der Planet im Abstand 1 von Erde und Sonne zeigen würde. Am Tag seiner Entdeckung, dem 29. März 1807, als der Planet wie ein Stern 5..6. Größe erschien, war die Helligkeit $= 0,11815$. Sie nahm damals schon ab und war am 26. September 1807, als die Mailänder Astronomen den Planeten zum letzten Mal beobachteten, auf 0.02699 gesunken. Am 22. Juni 1808, als der Planet an unserer Sternwarte erstmals wiedergefunden wurde und wie ein Stern 8. oder 7..8. Größe aussah, war die Helligkeit schon wieder $= 0.05492$. Der Planet wurde immer heller. Im September, als seine Helligkeit bei der Opposition auf 0,09513 gestiegen war, glich er einem Stern 6. oder 6..7. Größe. Danach nahm die Helligkeit wieder ab. Am 16. Februar war sie auf 0,01629 gesunken, obwohl der Planet immer noch gut die Helligkeit eines Sterns 9. Größe hatte. Bei der nächsten Opposition wird sie nur auf 0,06435 steigen. Daher ist der Planet nur mit der Helligkeit eines Sterns 7. Größe zu erwarten.
\clearpage
%
\pdfbookmark[1]{Gauss an von Lindenau (20. Mai 1809)}{de-lindenau1809may}
\clearpage
\fancyhead[L]{\small GAUSS AN VON LINDENAU.}
\hypertarget{native-316-lower}{}
\begin{center}
\textbf{GAUSS AN VON LINDENAU.}

\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XIX. Seite 501..503. 1809. Mai.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

\begin{flushright}Göttingen, am 20. Mai 1809.\end{flushright}

\par\indent Ich schicke Ihnen beiliegend die Ergebnisse meiner Rechnungen zur Verbesserung der Elemente der neuen Planeten. Einen Teil dieser Rechnungen habe ich schon vor einiger Zeit abgeschlossen. Bei Ceres werden Sie einige Unterschiede zwischen meinen und \textsc{Santini}s Ergebnissen (Monatl. Corresp. Febr. S. 191) bemerken. Wahrscheinlich liegt das zum Teil daran, dass \textsc{Santini} beim Vergleich der \emph{einzelnen} Beobachtungen mit den XI. Elementen die Störungen nicht berücksichtigt hat. Das kann ich nicht billigen, denn diese Störungen haben im Lauf der 22 Tage keineswegs gleichbleibenden Einfluss auf die geozentrischen Positionen. Die mittlere Differenz darf daher nicht als die wahre gelten. Auch bei der anschließenden Berechnung der Störungen scheint Herr \textsc{Santini} einige Fehler gemacht zu haben. Nach meinen Tafeln finde ich für die Störung der Länge $+6^{\prime}\;6^{\prime\prime}4$ und für die Störung des Radiusvektors $+0{,}001570$. Sie werden bemerken, dass diese Zahlen mit denen \textsc{Santini}s fast keine Ähnlichkeit haben. \SourceLeaf{317}Die Störung der Breite, die sich freilich nicht mit der von \textsc{Santini} vergleichen lässt, weil ich mit vollständigeren Gleichungen gerechnet habe, beträgt $+56^{\prime\prime}8$. — Auf dem beiliegenden Blatt schicke ich Ihnen zugleich die Ephemeriden für die nächste Sichtbarkeit von Ceres, Juno und Vesta. Die Ephemeride für Juno hat Herr Professor \textsc{Harding} nach den bereits früher in der Monatl. Corresp. abgedruckten Elementen berechnet. Die Ephemeride für Vesta nach den IV Elementen stammt von Herrn Dr. \textsc{Schumacher}, der sich jetzt bei uns aufhält. Die für Ceres habe ich selbst übernommen. [\textsc{Von Lindenau} hat diese Ephemeride in den Aufsatz „Fortgesetzte Nachrichten u.\,s.\,f.“ im Maiheft 1809 der Mon. Corr., Seite 504 bis 515, aufgenommen. Sie gibt für Mitternacht in Göttingen vom 18. Juli 1809 bis zum 16. März 1810 in Abständen von vier Tagen die geozentrische Rektaszension und Deklination auf die Minute genau und den Logarithmus des Abstands mit vier Dezimalstellen an.] Es fehlt also nur noch Pallas. Leider habe ich von ihr bisher keine brauchbaren Beobachtungen aus dem vergangenen Jahr zu Gesicht bekommen und konnte daher noch keine Rechnungen für sie anstellen.

\Needspace{23\baselineskip}
\par\indent Zur Anzeige meines Programms im Februarheft [in der ein nicht genannter Verfasser „in dieser Zeitschrift die wichtigsten Formeln, auf denen die Methode beruht, kurz dargestellt“ und die Nummerierung der Formeln und die Bezeichnungsweise aus der Schrift von \textsc{Gauss}, Methodus peculiaris elevationem poli determinandi, Seite 39 und die folgenden Seiten dieses Bandes, unverändert übernommen hat] muss ich noch bemerken, dass dort irrtümlich von gleichen Höhen die Rede ist (S. 136). Eine solche Bedingung gehört überhaupt nicht zur Aufgabe. Auch die folgende Ergänzung ist angebracht. „Bestimmt man $\lambda$ nach Formel 9 aus der Tangente, so bleibt offen, ob $\lambda$ im ersten oder zweiten Halbkreis zu wählen ist. Formel 4 beseitigt diese Mehrdeutigkeit. Sie zeigt, dass $\lambda$ in demselben Halbkreis zu wählen ist, in dem $u$ liegt, weil $\cos\varphi$ und $\cos h$ ihrer Natur nach offensichtlich positive Größen sind.“

\par\indent Natürlich war dieser Zusatz nur der analytischen Vollständigkeit halber nötig. Welcher Wert von $\lambda$ der richtige ist, kann kaum zweifelhaft sein, denn beim zweiten Wert läge der Stand der Uhr um 12 Stunden daneben, und die Polhöhe hätte das falsche Vorzeichen. Auch aus Ihrem Auszug kann sich jeder leicht die geometrischen Erörterungen ergänzen, die das Programm selbst enthält, und zeigen, was die verwendeten Zeichen auf der Sphäre bedeuten. Herr Professor \textsc{Harding} hat übrigens für das astronomische Jahrbuch eine deutsche Übersetzung davon veranlasst.
\clearpage
%
\pdfbookmark[1]{Ceres. Elemente XIII (3. Juni 1809)}{de-ceres1809xiii}
\clearpage
\fancyhead[L]{\small CERES.}
\hypertarget{native-317-lower}{}
\begin{center}
\textbf{CERES.}
\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 87. S. 857..860. 1809. Juni 3.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

\par\indent Im 40. Stück unserer vorjährigen Anzeigen [S. 299 dieses Bandes] haben wir die zwölften Elemente der \emph{Ceres} mitgeteilt, die Herr Professor \textsc{Gauss} auf die Beobachtungen von 1807 gestützt hatte. Nun teilen wir die Ergebnisse der soeben abgeschlossenen Rechnungen aus den Beobachtungen von 1808 mit. Weil der Planet tief im Steinbock stand, war er in unseren nördlichen Gegenden nur sehr schwer zu beobachten. An der hiesigen Sternwarte war nur eine einzige Meridianbeobachtung möglich, die zudem nicht als besonders gut gelten kann.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr} 1808 mittlere Zeit Juli 25. & $13^{\text{u}}\;14^{\text{m}}\;29^{\text{s}}$.\\ Rektaszension & $322^{\circ}\;8^{\prime}\;57^{\prime\prime}6$.\\ Südliche Deklination & $27^{\circ}\;52^{\prime}\;12^{\prime\prime}5$\\
\end{tabular}\end{center}

\SourceLeaf{318}\par\indent Weitere Beobachtungen sind bisher nur von Herrn von \textsc{Lindenau} an der Seeberger Sternwarte und von Herrn \textsc{Santini} in Padua bekannt geworden. Mithilfe dieser Beobachtungen hat Herr Professor \textsc{Gauss} die Opposition von 1808, den Fehler der XII. Elemente und die Korrekturen bestimmt, die an diesen Elementen anzubringen sind, um sie mit allen sechs bisher beobachteten Oppositionen möglichst genau in Übereinstimmung zu bringen. Da der Briefwechsel zurzeit so sehr erschwert ist, hoffen wir, dass es den Astronomen willkommen sein wird, diese Ergebnisse in unseren Blättern zu finden.

\par\indent Die Opposition wurde nach möglichst sorgfältiger Auswertung der Beobachtungen bestimmt. Das Ergebnis lautet wie folgt.

\begin{center} 1808 Aug. 5. \quad $11^{\text{u}}\ 30^{\text{m}}\ 13^{\text{s}}$ mittlere Zeit in Göttingen

wahre Länge der Ceres .\;.\;.\;\ $313^{\circ}\ 13^{\prime}\ 40^{\prime\prime}2$

wahre geozentrische Breite .\;.\;\ $12\ 43\ 44{,}8$ südlich
\end{center}

\par\indent Die XII. Elemente weichen diesmal nur um eine Minute in der Länge und um ein paar Sekunden in der Breite ab. Das ist ein ganz unbedeutender Unterschied, wenn man bedenkt, dass die berücksichtigten Störungen noch nicht vollständig sind und daher eine vollkommene Übereinstimmung aller Beobachtungen aus fast acht Jahren ohnehin als unmöglich gelten muss. Herr Professor \textsc{Gauss} hat für die künftige vollständigere Berechnung der Störungen bereits alles Nötige entworfen, kann aber freilich noch nicht sagen, wann er diese ebenso heikle wie umfangreiche Arbeit tatsächlich ausführen kann. Inzwischen hielt er es für interessant zu untersuchen, wie genau sich alle sechs beobachteten Oppositionen noch mit seinen 1802 berechneten Störungstafeln in Einklang bringen lassen. Das Ergebnis zeigt, dass die Unterschiede auch diesmal noch so gering sind, dass man ihretwegen noch eine Zeit lang auf die vollständigeren Störungen verzichten kann. Man darf dabei aber nicht vergessen, dass die Berechnung einer einzigen Planetenposition gewiss viermal so viel Zeit und Arbeit kosten wird wie jetzt, sobald diese Störungen vollständig berücksichtigt werden müssen. Es folgen die neuen Elemente der Ceres, die nur äußerst wenig von den XII. abweichen. Die Epochen gelten für den Meridian von Göttingen.

\Needspace{23\baselineskip}
\begin{center} XIII. \emph{Elemente der Ceres.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{crr}  & Mittlere Länge. & Perihel.\\\hline 1801 & $77^{\circ}\;18^{\prime}\;36^{\prime\prime}5$ & $146^{\circ}\;26^{\prime}\;0^{\prime\prime}1$\\ 1802 & $155\;28\;23.4$ & $\phantom{146}\;28\;1.4$\\ 1803 & $233\;38\;10.3$ & $\phantom{146}\;30\;2.6$\\ 1804 & $312\;0\;48.1$ & $\phantom{146}\;32\;4.2$\\ 1805 & $30\;10\;35.0$ & $\phantom{146}\;34\;5.4$\\ 1806 & $108\;20\;21.8$ & $\phantom{146}\;36\;6.6$\\ 1807 & $186\;30\;8.7$ & $\phantom{146}\;38\;7.9$\\ 1808 & $264\;52\;46.5$ & $\phantom{146}\;40\;9.5$\\ 1809 & $343\;2\;33.4$ & $\phantom{146}\;42\;10.7$\\
\end{tabular}\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr} Tägliche mittlere tropische Bewegung .\; & $770^{\prime\prime}9230$\\ Exzentrizität 1806 .\;.\;.\;.\;.\;.\;.\;.\; & $0.0785028$\\ Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\; & $0.00000583$\\ Logarithmus der großen Halbachse .\;.\; & $0.4420486$\\ Aufsteigender Knoten 1806 .\;.\;.\;.\; & $80^{\circ}\;53^{\prime}\;41^{\prime\prime}3$\\ Jährliche Bewegung .\;.\;.\;.\;.\;.\;.\;.\; & $+1{,}48$\\ Neigung der Bahn 1806 .\;.\;,\;.\;.\; & $10^{\circ}\;37^{\prime}\;31^{\prime\prime}2$\\ Jährliche Abnahme .\;.\;.\;.\;.\;.\;.\;.\;.\;.\; & $0{,}44$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent Wie gut diese neuen Elemente mit allen sechs bisher beobachteten Oppositionen übereinstimmen, zeigen die folgenden Unterschiede.

\SourceLeaf{319}\begin{center} Unterschied:
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{crr}  & \shortstack{heliozentrische Länge\\in der Bahn} & \shortstack{heliozentrische\\Breite}\\\hline 1802 & $-0^{\prime\prime}5$ & $-1^{\prime\prime}9$\\ 1803 & $+22.1$ & $-5.3$\\ 1804 & $-34.9$ & $-1.2$\\ 1806 & $+26.7$ & $-3.6$\\ 1807 & $-26.9$ & $-11.7$\\ 1808 & $+20.8$ & $-6.0$\\
\end{tabular}\end{center}

\Needspace{17\baselineskip}\par\noindent Dabei ist zu bemerken, dass die Störungen der Länge und des Radiusvektors für diese Rechnung den Störungstafeln entnommen sind, die Herr Professor \textsc{Gauss} im Märzheft der Monatl. Corresp. [März 1803, Seite 235 und folgende Seiten dieses Bandes] veröffentlicht hat. Die Breitenstörungen beruhen dagegen auf einer späteren, vollständigeren Entwicklung, deren Ergebnisse bisher noch nicht gedruckt sind. Die geringen Unterschiede in der Breite darf man als Bestätigung dafür ansehen, dass bei jener Bestimmung keine erheblichen Glieder übersehen wurden. [Der Inhalt dieser Mitteilung ist in der Monatlichen Correspondenz, Band XIX, Seite 504\,..\,512, Mai 1809, wiedergegeben. Dort sind auch die von \textsc{Gauss} berechneten Ephemeriden abgedruckt, für Ceres vom 18. Juli 1809 bis zum 16. April 1810 und für Juno vom 4. September 1809 bis zum 10. Mai 1810. Sie geben für Mitternacht in Göttingen in Abständen von vier Tagen die geozentrische Rektaszension und die geozentrische Deklination auf die Minute genau und den Abstand von der Erde auf vier Dezimalstellen genau an.]

\clearpage
%
\pdfbookmark[1]{Gauss an von Lindenau (14. August 1809)}{de-lindenau1809aug14}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage
\fancyhead[L]{\small GAUSS AN VON LINDENAU.}
\begin{center}
\textbf{GAUSS AN VON LINDENAU.}
\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XX. S. 78, 79. 1809 Juli.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}
\begin{flushright} Göttingen, den 14. August 1809.
\end{flushright}

\par\indent ---\enspace---\enspace--- Was ich Ihnen heute mitteilen kann, sind ein paar Beobachtungen der neuen Planeten, die ich in diesen Tagen gemacht habe. Mir kam es vor allem darauf an, Pallas rechtzeitig aufzusuchen. Letztes Jahr konnte ich die Elemente aus Mangel an guten \emph{vollständigen} Beobachtungen nicht verbessern (noch immer fehlen mir zuverlässigere \emph{Deklinationen}, und ich fürchte beinahe, dass ich außer meinen eigenen nur die mit dem Äquatorialsektor in Mailand gewonnenen werde verwenden können). Deshalb müssen wir uns diesmal mit der Ephemeride behelfen, die Herr Professor \textsc{Bode} im Jahrbuch für 1811 nach den 1807 bestimmten Elementen berechnet hat. --- Trotzdem hat es keine Mühe gekostet, den Planeten danach zu finden. Am 8. August hatte Herr Professor \textsc{Harding} die Gegend in den Fischen abgesucht, in der er stehen musste. Am 9. August erkannten wir ihn sofort in einem Stern 9. Größe, der sich merklich nach Süden bewegt hatte. Am 10. August war die Wiederauffindung völlig gewiss. Hier sind die Ergebnisse meiner Beobachtungen von diesen Tagen.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr} 1809 & \shortstack{Mittlere Zeit\\in Göttingen.} & \shortstack{Scheinbare\\Rektaszension der $\Pallas$} & \shortstack{Scheinbare nördliche\\Deklination.}\\\hline Aug. 9 & $11^{\text{u}}\;42^{\text{m}}\;48^{\text{s}}$ & $7^{\circ}\;51^{\prime}\;44^{\prime\prime}$ & $2^{\circ}\;41^{\prime}\;6^{\prime\prime}$\\ 10 & $11\;9\;58$ & $7\;50\;35$ & $2\;32\;37$\\
\end{tabular}\end{center}

\SourceLeaf{320}\par\indent Daraus geht hervor, dass die Ephemeride im astronomischen Jahrbuch die Deklinationen jetzt gut angibt, die Rektaszensionen aber um $20^{\prime}$ zu klein.

\par\indent Am 10. August habe ich auch Ceres gefunden. Ein paar noch nicht vollständig reduzierte Beobachtungen zeigen zumindest, dass meine Ephemeride im Maiheft der M. C. die Position auf die Minute genau angibt. Ceres ist 8. bis 9. Größe.

\par\indent In der Nacht vom 12. auf den 13. glaubte Herr Professor \textsc{Harding}, auch Vesta bereits als Stern 9. bis 10. Größe erkannt zu haben, sehr nahe bei der Position, die die von Herrn Dr. \textsc{Schumacher} berechnete Ephemeride angibt. Das muss allerdings noch bestätigt werden. Dazu wird die erste klare Nacht genutzt werden.

\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas, Ceres, Vesta (26. August 1809)}{de-planets1809aug}
\clearpage
\fancyhead[L]{\small PALLAS. CERES. VESTA.}
\begin{center}
\textbf{PALLAS. CERES. VESTA.}
\par\vspace{4pt}\hrule\vspace{4pt}
\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 136. Seite 1348..1350. 1809 August 26.
\par\vspace{4pt}\hrule\vspace{4pt}
\end{center}

\par\indent Eine kurze Nachricht in unseren Blättern über die Wiederauffindung der \emph{Pallas} an der hiesigen Sternwarte in der Nacht vom 9. auf den 10. August dürfte den Astronomen willkommen sein. Der Mangel an brauchbaren Beobachtungen aus dem vergangenen Jahr hatte Herrn Professor \textsc{Gauss} davon abgehalten, die Elemente zu verbessern. Bei der Suche nach dem Planeten muss man sich daher noch an die älteren Elemente halten, nach denen Herr Professor \textsc{Bode} im astronomischen Jahrbuch für 1811 eine kleine Ephemeride berechnet hat. Schon am 8. August wurde die Gegend abgesucht, in der Pallas zu erwarten war. Am folgenden Abend hatte sich einer der aufgezeichneten Sterne beträchtlich nach Süden bewegt. Am 10. August bestätigte es sich vollständig, dass dies Pallas gewesen war. Herr Professor \textsc{Gauss} hat bisher die folgenden zwei Beobachtungen gemacht [dieselben wie die an von \textsc{Lindenau} im Brief vom 14. Aug. 1809 mitgeteilten, S. 314 dieses Bandes]. Die erste Deklination ist nicht ganz so zuverlässig wie die zweite. Beide Rektaszensionen können als gut gelten. Demnach gibt die erwähnte Ephemeride von Herrn Professor \textsc{Bode} die Deklination gut an, die Rektaszension aber um 20 Minuten zu klein. Pallas erreicht übrigens schon die volle Helligkeit eines Sterns neunter Größe.

\par\indent Am 10. August wurde auch \emph{Ceres} wiedergefunden. Herr Professor \textsc{Gauss} hat sie einige Male mit benachbarten Sternen verglichen. Diese Beobachtungen sind aber noch nicht vollständig reduziert. Vorerst genügt es festzustellen, dass der Planet auf die Minute genau an der Position gefunden wurde, an der man ihn nach den XIII. Elementen (siehe das 87. Stück der Gött. gel. Anz. dieses Jahres) [3. Juni 1809, S. 313 dieses Bandes] und der danach berechneten Ephemeride (im Maiheft der Monatl. Correspondenz) erwartet hatte. Ceres erscheint ebenfalls so hell wie ein Stern neunter Größe.

\par\indent Auch \emph{Vesta} glaubte Herr Professor \textsc{Harding} bereits am 12. August in einem schwachen Sternchen neunter Größe zu erkennen. Es stand sehr nahe bei der Position, an der sie nach den IV. Elementen (siehe das 55. Stück dieser Anz.) [8. April 1809, S. 311 dieses Bandes] und der danach von Herrn Dr. \textsc{Schumacher} berechneten Ephemeride (Monatl. Corresp. am angegebenen Ort) stehen sollte. Die Witterung hat seither allerdings noch keine genauere Bestätigung zugelassen.
\clearpage
%
\pdfbookmark[1]{Gauss an von Lindenau (23. Februar 1810)}{de-lindenau1810feb23}
\begingroup
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\clearpage\fancyhead[L]{\small GAUSS AN VON LINDENAU.}\SourceLeaf{321}

\begin{center}\textbf{GAUSS AN VON LINDENAU.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Bd. XXI. S. 276\,..\,280. März 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, 23. Februar 1810.\end{flushright}

\par\indent ---\enspace---\enspace--- Ich habe gerade einige Rechnungen zu den beiden letzten Oppositionen der Pallas abgeschlossen. Die Ergebnisse habe ich in Nr. 32 der Göttinger gelehrten Zeitungen [S. 317 dieses Bandes] abdrucken lassen und teile sie Ihnen hier mit. ---\enspace---

Ich habe daraus bereits einige weitere Ergebnisse zu den Elementen gewonnen und arbeite jetzt noch an einigen Rechnungen dazu. All dies soll in einen Aufsatz für unsere Sozietät eingehen. Darin werde ich auch verschiedene Kunstgriffe erläutern, die ich seit vielen Jahren bei der Anwendung der im 3. Abschnitt des 2. Buches meiner \emph{Theoria} entwickelten Methode (\emph{des moindres carrés}) verwende. Sobald die Arbeit fertig ist, schicke ich Ihnen einen Auszug.

Ich füge die hiesigen Beobachtungen der \emph{Vesta} bei, die alle Professor \textsc{Harding} am Mauerquadranten gemacht hat.

\Needspace{12\baselineskip}\begin{center}\emph{Beobachtungen der Vesta.}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrr}
1810 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare Rektaszension\\der Vesta} & \shortstack{Scheinbare nördliche\\Deklination}\\
Januar 13 & $11^{\text{u}}\;1^{\text{m}}\;27^{\text{s}}7$ & $98^{\circ}\;5^{\prime}\;44^{\prime\prime}5$ & $23^{\circ}\;19^{\prime}\;17^{\prime\prime}6$\\
15 & $10\;51\;30.1$ & $97\;34\;57.0$ & $23\;26\;14.3$\\
28 & $9\;49\;13.7$ & $94\;46\;15.2$ & $24\;7\;33.7$\\
Februar 2 & $9\;26\;32.7$ & $94\;0\;51.3$ & $24\;20\;51.7$\\
3 & $9\;22\;7.4$ & $93\;53\;19.2$ & $24\;23\;37.8$\\
6 & $9\;8\;56.1$ & $93\;32\;33.2$ & $24\;31\;1.9$\\
\end{tabular}\end{center}

\Needspace{21\baselineskip}\par\indent Hier sind auch unsere Beobachtungen der Bedeckung des Jupiter vom 8. Februar. Die Austritte sind ganz unsicher, weil der Mond sehr tief stand.

\Needspace{17\baselineskip}\begin{center}\emph{Eintritte.}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.0}\begin{tabular}{lrl}
1. Trabant & $8^{\text{u}}\;58^{\text{m}}\;2^{\text{s}}9$ & \textsc{Harding}\\
 & $3.3$ & \textsc{Gauss}\\
2. Trabant & $8\;58\;26.2$ & G.\\
 & $28.7$ & H.\\
$\Jupiter$ I. R. & $9\;0\;16.4$ & H.\\
 & $17.4$ & G.\\
$\Jupiter$ II. R. & $9\;2\;26.0$ & G.\\
 & $26.7$ & H.\\
3. Trabant & $9\;7\;55.5$ & G.\\
 & $56.4$ & H.\\
4. Trabant & $9\;14\;35.3$ & H.\\
 & $37.0$ & G.\\
\end{tabular}\end{center}
\Needspace{9\baselineskip}\begin{center}\emph{Austritte.}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.0}\begin{tabular}{lrl}
1. Trabant & $9^{\text{u}}\;30^{\text{m}}\;59^{\text{s}}$ & \textsc{Gauss} schon ausgetreten\\
$\Jupiter$ I. R. & $9\;33\;37.9$ & H.\\
II. R. & $9\;35\;19.6$ & G.\\
 & $36.1$ & H.\\
3. Trabant & $9\;43\;39.3$ & H.\\
\end{tabular}\end{center}

\par\indent Für den Hinweis auf die Druckfehler in meiner Theoria bin ich Herrn \textsc{Oriani} sehr verbunden. Er hat ganz recht, dass ich auf S. 129 vergessen habe hinzuzufügen, dass $B, B^{\prime}, B^{\prime\prime} = 0$ vorausgesetzt
\SourceLeaf{322}werden muss, wenn die Bedingungsgleichung, bei der die Gleichung [7] unbrauchbar ist, die dort angegebene Form haben soll. Es ist übrigens klar, dass die Gleichung [7] auch dann unbrauchbar sein kann, wenn $B, B^{\prime}, B^{\prime\prime}=0$ nicht gilt, nämlich wenn der Ausdruck mit zwölf Gliedern, den \textsc{Oriani} entwickelt hat, zufällig $=0$ oder sehr klein wird. Mir war schon früher eingefallen, dass \textsc{Euler} bereits das Theorem gefunden hatte, aus dem sich der schöne, von mir \textsc{La Place} zugeschriebene Lehrsatz sehr leicht ableiten lässt. Die Stelle auf S. 212 war aber schon gedruckt. Ich wollte es jedoch nicht in die Errata aufnehmen, weil \textsc{La Place} das genannte Theorem wenigstens als Erster in der dort verwendeten Form aufgestellt hat. Die meisten der von \textsc{Oriani} gemeldeten Druckfehler hatte ich mir auch schon notiert. Hier sind noch drei weitere, die er übersehen hat:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrlrlllll}
S. & 1 & Zeile & 4 & v. u. & statt & inversa & lies & composita\\
--- & 65 & --- & 2 & --- & --- & $\cos\theta$. & lies & $\cos\zeta$\\
--- & 195 & --- & 16 &  & --- & $\lambda^{\prime\prime\prime}$ & lies & $=\lambda^{\prime\prime\prime}$.\\
\end{tabular}\end{center}

\par\indent Den Druckfehler $380^{\circ}$ statt $180^{\circ}$ auf S. 4 finde ich in meinem Exemplar nicht. Anstelle der zwei Druckfehler auf S. 83 könnte man einen einzigen angeben, nämlich $\zeta+45$ statt $\zeta-45^{\circ}$.
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (24. Februar 1810)}{de-pallas1810feb24}
\clearpage\fancyhead[L]{\small PALLAS.}

\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 32. S. 305\,..\,308. 24. Februar 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent \emph{Pallas} war im Jahr 1808 nur an wenigen Sternwarten und nur unvollkommen beobachtet worden. Deshalb hatte man die Elemente seit 1807 auch nicht berichtigen können. An der hiesigen Sternwarte machte die große Lichtschwäche des Planeten jede Beobachtung am Mauerquadranten unmöglich. Die wenigen Beobachtungen mit dem Kreismikrometer konnten wegen besonderer Umstände keine große Genauigkeit beanspruchen. An der Seeberger Sternwarte beobachtete Herr \textsc{von Lindenau} den Planeten zwar mit gewohnter Genauigkeit am Passageninstrument, doch konnten auch dort keine Deklinationen beobachtet werden. Die Bestimmungen mit dem Äquatorialsektor in Mailand setzen erst am 22. August ein und waren daher für die Opposition kaum noch zu gebrauchen. Erst durch das Astronomische Jahrbuch für 1812 sind nun noch einige vollständige Beobachtungen bekannt geworden, die Herr \textsc{David} um die Zeit der Opposition in Prag gemacht hat. Professor \textsc{Gauss} hat deren Deklinationen zusammen mit den an der Seeberger Sternwarte bestimmten Rektaszensionen verwendet, um die Opposition abzuleiten. Leider hat die Untersuchung der Prager Beobachtungen gezeigt, dass sie schlecht zusammenpassen. So ergeben die verschiedenen Deklinationen zum Beispiel Resultate, die fast eine Minute voneinander abweichen. Da jedoch keine besseren Deklinationen vorliegen, blieb nur, die vorhandenen so gut wie möglich zu nutzen. So ergab sich für die Opposition von 1808, die fünfte bisher beobachtete, folgendes Ergebnis.

\begin{center}Opposition der Pallas am 26. Juli 1808.\\$21^{\text{u}}\;17^{\text{m}}\;32^{\text{s}}$ Meridian von Göttingen\par Wahre Länge .\;.\;.\;.\;.\; $304^{\circ}\;2^{\prime}\;59^{\prime\prime}7$\par Wahre geozentrische Breite\quad $37\;33\;54$ nördlich\end{center}

\Needspace{26\baselineskip}\SourceLeaf{323}\par\indent Im Jahr 1809 scheinen die Beobachtungen der Pallas an der hiesigen Sternwarte (siehe Gel. Anz. 1809, S. 1348) [26. Aug. 1809, S. 314 dieses Bandes] die frühesten gewesen zu sein. Von anderen Sternwarten hat Professor \textsc{Gauss} durch die freundliche Mitteilung der Herren \textsc{von Lindenau} und \textsc{Bouvard} eine wertvolle Reihe von Seeberger und Pariser Meridianbeobachtungen erhalten. Die Pariser Beobachtungen, die sonst erst nach einigen Jahren bekannt würden, geben wir im Folgenden wieder. Die mittleren Zeiten, die Herr \textsc{Bouvard} nicht mitgeteilt hatte, hat Professor \textsc{Gauss} selbst ergänzt.

\Needspace{18\baselineskip}\begin{center}\emph{Beobachtungen der Pallas in Paris.}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.0}\begin{tabular}{lrrr}
1809 & Mittlere Zeit & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare südliche\\Deklination}\\
Sept. 12 & $12^{\text{u}}\;51^{\text{m}}\;39^{\text{s}}6$ & $4^{\circ}\;30^{\prime}\;25^{\prime\prime}80$ & $4^{\circ}\;20^{\prime}\;10^{\prime\prime}4$\\
15 & $12\;37\;41.7$ & $3\;57\;48.75$ & $5\;5\;16.4$\\
28 & $11\;36\;52.6$ & $1\;31\;50.25$ & $8\;20\;23.4$\\
29 & $11\;32\;11.1$ & $1\;20\;24.30$ & $8\;34\;57.3$\\
Okt. 2 & $11\;18\;7.1$ & $0\;46\;15.30$ & $9\;18\;22.5$\\
5 & $11\;4\;5.9$ & $0\;12\;35.25$ & $10\;0\;21.0$\\
6 & $10\;59\;25.5$ & $0\;1\;37.50$ & $10\;14\;6.9$\\
7 & $10\;54\;46.2$ & $359\;50\;44.55$ & $10\;27\;36.8$\\
8 & $10\;50\;7.1$ & $359\;39\;54.90$ & $10\;40\;1.5$\\
9 & $10\;45\;28.7$ & $359\;29\;16.50$ & $10\;54\;5.5$\\
13 & $10\;27\;2.2$ & $358\;48\;26.25$ & $11\;54\;59.5$\\
\end{tabular}\end{center}

\par\indent Die hier abgedruckten Zahlen stimmen genau mit den Angaben im Brief von Herrn \textsc{Bouvard} überein. Die Auswertung dieser Bestimmung hat jedoch gezeigt, dass die Rektaszension vom 12. September um etwa $1^{\prime}\,15^{\prime\prime}$ im Bogen zu groß ist (die Rektaszensionen waren nur in Zeit angegeben), die Deklination vom 8. Oktober um 1 Minute zu klein und die Deklination vom 13. Oktober um 10 Minuten zu groß. Aus diesen Beobachtungen ergeben sich die folgenden Bestimmungen für die sechste Opposition der Pallas.

\begin{center}Zeit der Opposition am 22. Sept. 1809.\\$16^{\text{u}}\;10^{\text{m}}\;20^{\text{s}}$ Meridian von Göttingen\par Wahre Länge der Pallas .\;.\; $359^{\circ}\;40^{\prime}\;4^{\prime\prime}4$\par Wahre geozentrische Breite ,\quad $7\;22\;10.1$ südlich\end{center}

\par\indent Die Ergebnisse, die Professor \textsc{Gauss} aus diesen beiden Oppositionen in Verbindung mit den vier früheren abgeleitet hat, werden bei anderer Gelegenheit bekannt gemacht.

Wie im vorigen Jahr drucken wir hier noch ein Verzeichnis ab, das uns kürzlich zur Veröffentlichung zugesandt wurde. Es enthält einige im Jahr 1810 sichtbare Sternbedeckungen, die in den astronomischen Ephemeriden entweder gar nicht oder nicht richtig angegeben sind. Herr \textsc{Wisniewsky} hat sie für den Meridian und Horizont von Berlin vorausberechnet. --- ---
\clearpage
%
\pdfbookmark[1]{Auszug aus einem Brief (17. August 1810)}{de-gaussexcerpt1810aug}
\clearpage\fancyhead[L]{\small AUSZUG AUS EINEM BRIEF.}\hypertarget{native-323-lower}{}\label{native-323-lower}

\begin{center}\textbf{AUSZUG AUS EINEM BRIEF VON PROFESSOR GAUSS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XVIII. S. 289. 290. 1810 September.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, den 17. August 1810.\end{flushright}

\par\indent ---\enspace---\enspace--- Sie werden bereits wissen, dass unser König jetzt den Weiterbau unserer neuen Sternwarte angeordnet und dafür mit wahrhaft königlicher Freigebigkeit 200000 Franken bewilligt hat
\SourceLeaf{324}Wenn Sie diesen Herbst noch zu uns kommen, werden Sie hoffentlich sehen, dass der Bau bereits wieder aufgenommen wurde.

Am 8. August war ich in Münden, unter anderem um herauszufinden, wie sich die Fahrt auf den Gang unseres Chronometers auswirkt. Das Wetter war jedoch sehr ungünstig, und vormittags zwischen 10 und 11 Uhr konnte ich nur einige ungenaue Sonnenhöhen messen. Mittags war die Sonne völlig unsichtbar, und erst nach 1 Uhr erhielt ich einige zuverlässige Höhen. Aus diesen und einigen ebenso guten Messungen gegen 6 Uhr bestimmte ich die Polhöhe mit $51^{\circ}\ 25^{\prime}\ 22^{\prime\prime}$ und den Längenunterschied gegenüber \emph{Göttingen} zu $1^{\text{m}}9^{\text{s}}3$ westlich, in Zeit gemessen. Der Chronometer hat sich ausgezeichnet bewährt. Sein täglicher Gang vom 7\,..\,9. August betrug $0^{\text{s}}1$ und war damit derselbe wie zuvor. Da meine Sonnenhöhen so weit vom Mittag entfernt gemessen wurden, möchte ich die Genauigkeit meiner Bestimmung erst beurteilen, wenn ich Gelegenheit habe, sie zu wiederholen. Ich muss jedoch bemerken, dass meine neun Sonnenhöhen gut miteinander übereinstimmen. Mein Beobachtungsplatz war der sogenannte \emph{Freitagswerder} am Zusammenfluss von \emph{Fulda} und \emph{Werra} unmittelbar nördlich vor der Stadt. Professor \textsc{Seyffer} bestimmte 1794 an einem vermutlich etwas \emph{südlicher} gelegenen Ort die Polhöhe mit $51^{\circ}\ 26^{\prime}\ 52^{\prime\prime}$, allerdings nur aus einer einzigen Höhe.
\clearpage
%
\pdfbookmark[1]{Gauss an Bode (2. September 1810)}{de-bode1810sep}
\clearpage\fancyhead[L]{\small GAUSS AN BODE.}

\begin{center}\textbf{GAUSS AN BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1813. Seite 236\,..\,238. Berlin 1810.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, den 2. September 1810.\end{flushright}

\par\indent ---\enspace---\enspace---

\par\indent Die Elemente, nach denen diese Ephemeride [der Pallas für 1810 Sept. 16 bis 1811 Juli 1 von \textsc{Gauss}] berechnet wurde, beruhen nur auf den letzten 4 Oppositionen und werden ausreichen, um den Planeten diesmal aufzufinden. Ich habe aber auch schon vor einiger Zeit die Elemente berechnet, die möglichst genau mit allen 6 bisher beobachteten Oppositionen übereinstimmen und sich jetzt am besten als Grundlage für die Berechnung der Störungen eignen. Die Störungen beginnen inzwischen, sehr deutlich hervorzutreten. Ich werde unserer Gesellschaft der Wissenschaften demnächst eine Abhandlung über diese Rechnungen vorlegen. Sie werden bereits wissen, dass unsere Regierung sehr viel für die Astronomie tun will 200000 Franken sollen für den Bau der neuen Sternwarte verwendet werden. Professor \textsc{Harding} hat für eine Reise nach Paris eine Zuwendung von 4000 Franken erhalten, um dort die Lücken der Histoire céleste zu füllen und seine Sternkarten zu vervollständigen.

Die Ehre meiner kürzlichen Aufnahme in Ihre Akademie der Wissenschaften weiß ich sehr zu schätzen.
\clearpage
%
\pdfbookmark[1]{Neue Pallas-Elemente (Oktober 1810)}{de-pallaselements1810oct}
\clearpage\fancyhead[L]{\small NEUE PALLAS-ELEMENTE.}\SourceLeaf{325}

\begin{center}\textbf{NEUE PALLAS-ELEMENTE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXII. S. 400\,..\,403. 1810 Oktober.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Von den neuen Planeten wird \emph{Pallas} zuerst sichtbar sein und wegen ihrer großen Erdnähe eine beträchtliche Helligkeit erreichen. In unseren nördlichen Breiten könnte diese allenfalls durch die starke südliche Deklination gemindert werden. Deshalb beeilen wir uns, unseren Lesern die Ephemeride ihrer Bewegung mitzuteilen, die Professor \textsc{Gauss} kürzlich berechnet hat. Anfang November wird sich der Planet wahrscheinlich bereits im Meridian beobachten lassen.

Die Elemente, auf denen die folgende Ephemeride beruht, wurden aus den Oppositionen von 1805, 7, 8 und 9 hergeleitet und sind nachstehend aufgeführt.

\Needspace{14\baselineskip}\begin{center}\emph{Göttinger Meridian.}\par\medskip\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Mittlere Länge 1803 & .\;.\;. & $221^{\circ}\;23^{\prime}\;24^{\prime\prime}6$\\
mittlere tägliche Bewegung &  & $770^{\prime\prime}9365$\\
1803 Perihelium & .\;.\;.\;. & $120^{\circ}\;58^{\prime}\;4^{\prime\prime}8$\\
--- $\AscendingNode$ & .\;.\;.\;.\;.\;. & $172\;27\;52.4$\\
Neigung & .\;.\;,\;.\;.\;.\;. & $34^{\circ}\;36^{\prime}\;49^{\prime\prime}4$\\
Exzentrizität & .\;.\;.\;.\;. & $0.2446335$\\
Log. halbe Achse & .\;.\;.\;. & $0.4420473$\\
\end{tabular}\end{center}

\par\indent [Der Lauf der Pallas 1810 und 1811 ist für Mitternacht in Göttingen in Abständen von vier Tagen angegeben, Rektasz. und Dekl. in Minuten Log. der Entf. von der Erde mit vier Dezimalstellen]
\clearpage
%
\pdfbookmark[1]{Pallas (Dezember 1810)}{de-pallas1810dec}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-325-lower}{}\label{native-325-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXII. S. 591\,..\,595. 1810 Dezember.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent „Ich beeile mich, Ihnen, mein teuerster Freund, eine wichtige Nachricht mitzuteilen“, schrieb Professor \textsc{Gauss}. „Ich habe Ihnen neulich schon geschrieben, dass ich die Störungen berechne, die Pallas in den Jahren 1803\,..\,1811 durch Jupiter erfahren hatte. Wie schlecht sich alle sechs bisher beobachteten Oppositionen durch rein elliptische Elemente darstellen lassen, habe ich in der Abhandlung gezeigt, die ich Ihnen gegenüber schon einige Male erwähnt habe. Als ich die Arbeit über diese Störungen vor einigen Tagen abgeschlossen hatte, war es für mich deshalb außerordentlich befriedigend festzustellen, dass sich unter Berücksichtigung der Störungen alle sechs Oppositionen genauer in Einklang bringen ließen, als ich erwartet hatte. Hier ist die Tabelle der Abweichungen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}
\noindent (Die Breite für 1808 war bekanntlich sehr schlecht bestimmt.)

\SourceLeaf{326}\par\indent „Da sich die Elemente 1809 bei der heliozentrischen Konjunktion mit Jupiter \emph{sehr stark} geändert hatten, wollte ich wissen, wie weit meine Ephemeride im Oktoberheft der \emph{Monatl. Corresp.} wohl abweichen könnte. Ich berechnete daher aus meinen neuen Ergebnissen unter Berücksichtigung der Störungen eine Position. Dabei fand ich für den 9. Januar 1811 mittags in Göttingen

{\fontsize{10}{12}\selectfont\[%
\]}

\noindent Ich habe gerade noch eine zweite Position berechnet, für den 26. Oktober 1810 mittags in Göttingen

{\fontsize{10}{12}\selectfont\[%
\]}

\Needspace{15\baselineskip}\noindent Wenn Sie selbst einzelne Positionen berechnen möchten, können Sie dazu die folgenden Elemente verwenden:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Vor dem Abschicken kann ich noch eine Position hinzufügen, für den 15. Dez. 1810 mittags in Göttingen.

{\fontsize{10}{12}\selectfont\[%
\]}

\par\indent „Ich bitte Sie nun, in der ersten klaren Nacht nach Pallas zu suchen. Hier war es bisher immer unmöglich. Sie können sich leicht vorstellen, wie ungeduldig ich die Bestätigung dieses bemerkenswerten Ergebnisses erwarte, das bei den neuen Planeten bisher noch nicht vorgekommen ist.

\par\indent „Durch Interpolation ergibt sich für die Ephemeride im Oktoberheft die folgende Korrektur:
\Needspace{12\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent So bemerkenswerte Ergebnisse und der Wunsch unseres hochverehrten Freundes waren Ansporn genug, mit größtmöglicher Sorgfalt nach Pallas zu suchen. Leider machte der seit sechs Wochen äußerst ungünstige Himmel fast alle unsere Bemühungen zunichte. Am 18. Dezember klarte es etwas auf, und um zwei Uhr morgens sahen wir im Gesichtsfeld des Fernrohrs am parallaktischen Instrument drei Sterne. Einer davon war höchstwahrscheinlich Pallas, doch eine eindeutige Beobachtung war unmöglich, da sich der Himmel bald wieder zuzog. Auch konnten wir weder bei \emph{Piazzi} noch in der \emph{Histoire céleste} eine Positionsbestimmung für einen dieser drei Sterne finden. Am 19. De\SourceLeaf{327}zember gelang uns endlich eine Meridianbeobachtung. Genau an der Stelle, an der die korrigierte Ephemeride Pallas angab, beobachteten wir einen Stern 7...8. Größe, der höchstwahrscheinlich Pallas war.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1809 & \shortstack{mittlere\\Seeberger Zeit} & AR. app. $\Pallas$ & \shortstack{Deklination\\austr.}\\\hline
Dezember 19 & $16^{\text{u}}\;9^{\text{m}}\;7^{\text{s}}3$ & $150^{\circ}\;20^{\prime}\;13^{\prime\prime}5$ & $22^{\circ}\;58^{\prime\prime}7$\\
\end{tabular}\end{center}

\par\indent Die Deklination ließ sich freilich nur am Passageinstrument beobachten und ist auf die Minute unsicher. Die Rektaszension dagegen ist genau und stimmt mit der korrigierten Bestimmung ausgezeichnet überein. Im Fernrohr des Quadranten war Pallas überhaupt nicht sichtbar. Ein kleiner Stern in der Nähe von Pallas, für den wir die Position
\[\text{AR. }149^{\prime\prime}\;28^{\prime}\;36^{\prime\prime}.\quad\text{Decl. austr. }21^{\circ}\;59^{\prime}\]
\noindent fanden, war unverändert an seiner Stelle geblieben. Wir zögerten, Professor \textsc{Gauss} diese einzelne Beobachtung mitzuteilen, weil wir hofften, bald durch eine zweite bestätigen zu können, dass es wirklich Pallas war. Leider hat der Himmel uns diese Freude bisher nicht gestattet. Deshalb teilen wir ihm nun unsere vermutete Position von Pallas mit. \textsc{Gauss} teilt unsere Vermutung und schrieb uns darauf Folgendes:

\par\indent „Ich freue mich sehr, dass sich meine Rechnung über die Störungen von Pallas so schön ausgezahlt hat. Das Wetter hat es mir zwar bisher unmöglich gemacht, den Planeten aufzusuchen. Ich zweifle aber nicht mehr daran, dass der von Ihnen beobachtete Stern Pallas war. \textsc{Harding} hat an dieser Stelle keinen Stern auf seiner Karte, aber den anderen, den Sie am 18. Dez. ebenfalls gesehen haben, hat er eingetragen, obwohl er in der \emph{Histoire céleste} nicht vorkommt.“
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (14. Januar 1811)}{de-pallas1811jan}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-327-lower}{}\label{native-327-lower}
\GaussNewcommand{\ObservedDeclinationMark}{\hbox{\vrule width0pt height6.625000bp depth0pt\pdfliteral{q 0 g 0.333333 6.625000 m 0.333333 3.791667 l 0.166667 3.750000 l 0.125000 3.541667 l 0.000000 3.541667 l 0.000000 3.041667 l 0.125000 3.041667 l 0.166667 2.875000 l 0.333333 2.833333 l 0.333333 0.916667 l 0.166667 0.875000 l 0.166667 0.166667 l 0.291667 0.166667 l 0.333333 0.000000 l 0.833333 0.000000 l 0.875000 0.166667 l 1.041667 0.166667 l 1.041667 0.875000 l 0.833333 0.916667 l 0.833333 2.833333 l 1.041667 2.875000 l 1.083333 3.041667 l 3.000000 3.041667 l 3.041667 2.875000 l 3.541667 2.875000 l 3.583333 3.041667 l 3.916667 3.041667 l 3.916667 3.208333 l 4.083333 3.250000 l 4.083333 3.375000 l 4.250000 3.416667 l 4.250000 3.541667 l 4.083333 3.583333 l 4.083333 3.750000 l 1.416667 3.750000 l 1.375000 3.541667 l 1.083333 3.541667 l 1.041667 3.750000 l 0.833333 3.791667 l 0.833333 6.083333 l 1.041667 6.125000 l 1.041667 6.458333 l 0.875000 6.458333 l 0.833333 6.625000 l h f* Q}\kern4.250000bp}}

\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 8 u. 9. Seite 73\,..\,77. 1811 Jan. 14.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Im 198. Stück unserer Gelehrten Anzeigen vom vergangenen Jahr [S. 61 d. B.] haben wir über eine Untersuchung von Professor \textsc{Gauss} zu den sechs bisher beobachteten Oppositionen der Pallas berichtet, die sich nicht mehr durch eine rein elliptische Bewegung darstellen lassen. Professor \textsc{Gauss} war überzeugt, dass die immer größeren Abweichungen eine Folge der Störungen sind, die Pallas besonders durch Jupiter erfährt. Er begann deshalb schon im Oktober des vergangenen Jahres, die von Jupiter verursachten Störungen für die Jahre 1803..1811 zu berechnen. Zum einen wollte er sehen, um wie viel besser sich die Oppositionen unter Berücksichtigung dieser Störungen in Einklang bringen ließen. Zum anderen wollte er damit die spätere Entwicklung der allgemeinen Theorie dieser Störungen vorbereiten. Die heikle und schwierige Arbeit führte zu einem Ergebnis, das so befriedigend war, wie man es kaum hätte erwarten dürfen. Alle sechs Oppositionen ließen sich sowohl in der Länge als auch in der Breite bis auf wenige Sekunden in Einklang bringen. Da Pallas gegen Ende des Jahres 1810 wieder sichtbar werden musste, schien es interessant, vorab zu bestimmen, \SourceLeaf{328}wie stark sich die aus rein elliptischen Elementen berechnete Ephemeride für diese nächste Erscheinung durch die verbesserte Theorie des Planeten ändern würde, die die Jupiterstörungen berücksichtigt. Das lag umso näher, als Jupiters Einfluss bei der heliozentrischen Konjunktion von 1809 besonders stark gewesen war und die Elemente erheblich verändert hatte. Vor allem hatten Exzentrizität und mittlere Bewegung stark abgenommen, die mittlere Entfernung hatte zugenommen und die Apsidenlinie hatte sich zurückverlagert. Die Rechnung ergab eine Änderung der Ephemeride, die weit größer war als in irgendeinem der vorhergehenden Jahre. Gegen Ende Oktober war die Rektaszension um \emph{drei Viertel Grad} kleiner und die südliche Deklination um \emph{sechs Minuten} größer als in der Ephemeride, die in der Monatl. Corresp. vom Oktober 1810 abgedruckt ist. Diese Unterschiede nahmen immer weiter zu, wie die folgende Übersicht zeigt.
\Needspace{15\baselineskip}
\begin{center}Korrektur der Pallas-Ephemeride wegen der Störungen:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llrr|r|r}
 &  &  &  & Rektaszension & Deklination\\\hline
1810. & Okt. & 26 & $0^{\text{u}}$ & $-45^{\prime}$ & $+6^{\prime}$\\
 & Nov. & 7 & 12 & $-52$ & $+7$\\
 & --- & 20 & 0 & $-59$ & $+9$\\
 & Dez. & 2 & 12 & $-67$ & $+11$\\
 & --- & 15 & 0 & $-75$ & $+12$\\
 & --- & 27 & 12 & $-84$ & \SourceUncertain{\ObservedDeclinationMark}{\ensuremath{+}}\,$13$\\
1811 & Jan. & 9 & 0 & $-94$ & $+14$\\
 & --- & 21 & 12 & $-103$ & $+14$\\
 & Feb. & 3 & 0 & $-112$ & $+14$\\
\end{tabular}\end{center}

\par\indent Ein so großer Unterschied war für die Suche nach Pallas von größter Bedeutung. Professor \textsc{Gauss} teilte daher mehreren auswärtigen Astronomen sofort diese Ergebnisse mit, da das ungewöhnlich ungünstige Wetter die Suche hier verhinderte. Um in dieser wichtigen Angelegenheit ganz sicherzugehen, hielt es Professor \textsc{Gauss} jedoch für angebracht, die gesamte Störungsrechnung zu wiederholen. Bei dieser umfangreichen Arbeit konnten sich hier und da leicht Fehler eingeschlichen haben. Außerdem waren von der zweiten Rechnung schon deshalb zuverlässigere Ergebnisse zu erwarten, weil ihr bereits die verbesserte Theorie zugrunde gelegt werden konnte. Es zeigten sich aber nur unbedeutende Unterschiede von wenigen Sekunden. Die sechs Oppositionen stimmten weiterhin ebenso gut überein, und die erforderliche Änderung der Ephemeride blieb bis auf Kleinigkeiten ebenso groß. Damit man die jetzige Übereinstimmung der sechs Oppositionen besser einschätzen und mit den großen Abweichungen bei rein elliptischen Elementen (siehe unsere Anz. 1810, S. 1971) [S. 63 d. B.] vergleichen kann, geben wir sie hier an.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|r|r}
 & \multicolumn{2}{c}{Unterschied der}\\
 & \shortstack{mittlere\\Länge} & \shortstack{heliozentr.\\Breite}\\\hline
1803 & $+7^{\prime\prime}3$ & $+1^{\prime\prime}6$\\
1804 & $-6.8$ & $-4.0$\\
1805 & $+1.5$ & $-4.1$\\
1807 & $-3.3$ & $-3.8$\\
1808 & $-3.9$ & $-16.9$\\
1809 & $+5.0$ & $+3.5$\\
\end{tabular}\end{center}

\SourceLeaf{329}\par\indent Die Breite für 1808 war bekanntlich schlecht beobachtet worden. Daraus darf man schließen, dass die Störungen, die die anderen Planeten, besonders Saturn und Mars, in der Bewegung der Pallas verursachen, gegenüber denen durch Jupiter ganz unbedeutend sind und vorerst noch ganz vernachlässigt werden dürfen.

Auch die auswärtigen Astronomen, denen diese Ergebnisse mitgeteilt worden waren, hatten ungünstiges Wetter. Nur Herr von \textsc{Lindenau} beobachtete am 19. Dez. an der Seeberger Sternwarte einen kleinen Stern am Passageinstrument.
\[\begin{gathered}16^{\text{u}}\;9^{\text{m}}\;7^{\text{s}}1\ \text{M. Z.}\quad\text{Rektasz. }150^{\circ}\;20^{\prime}\;12^{\prime\prime}45\\\text{geschätzte Deklination }20^{\circ}\;58^{\prime}\text{ südl.}\end{gathered}\]
{\rightskip=0pt plus 1em \noindent Das stimmte auf die Minute mit der Stelle überein, an der Pallas nach der korrigierten Ephemeride stehen musste. Diese einzelne Beobachtung, die sich seither noch nicht hatte bestätigen lassen, gab aber noch keine volle Gewissheit, ob es wirklich Pallas gewesen war.\par}

\par\indent An der hiesigen Sternwarte ließ sich in der Nacht vom 4. auf den 5. Januar erstmals seit beinahe zwei Monaten wieder versuchen, Pallas zu finden. Da Professor \textsc{Gauss} dazu nur bewegliche Instrumente verwenden konnte, erschwerten der Mondschein und die strenge Kälte (11 Grad) die Suche ungemein. Seine Anstrengungen waren dennoch von Erfolg gekrönt. Professor \textsc{Gauss} fand Pallas an der Stelle wieder, an der er sie nach seiner korrigierten Ephemeride erwartet hatte. Außerdem gelangen ihm ein paar Vergleiche mit Sternen der Histoire céleste. Daraus leitete er unter dem Vorbehalt einer späteren genaueren Reduktion die folgende Position des Planeten ab.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
1811 Mittl. Zeit & Rektaszension & südl. Deklination\\\hline
Jan. 4 $15^{\text{u}}\;4^{\text{m}}\;42^{\text{s}}$ & $151^{\circ}\;40^{\prime}\;5^{\prime\prime}$ & $22^{\circ}\;22^{\prime}\;36^{\prime\prime}$\\
\end{tabular}\end{center}

\par\indent Der Planet hatte übrigens erst die 8. bis 9. Größe.

\Needspace{17\baselineskip}{\rightskip=0pt plus 1em \par\indent Auswärtige Astronomen werden den Planeten mit der eben angegebenen Korrektur der Ephemeride leicht finden. Wer die Ephemeride weiterführen oder genauer berechnen möchte, kann dazu die folgenden Elemente verwenden, die die gegenwärtige Bewegung des Planeten darstellen.\par}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittleren Länge\\im Meridian von Göttingen 1811} & .\;. & $126^{\circ}\;33^{\prime}\;6^{\prime\prime}$\\
Länge des Perihels & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $120\;55\;8$\\
Länge des aufsteigenden Knotens & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $172\;32\;40$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $34\;35\;14$\\
Tägliche mittlere tropische Bewegung & .\;.\;.\;.\;.\;.\;.\;,\;.\;. & $768^{\prime\prime}980$\\
Exzentrizität & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.24160$\\
Logarithmus der großen Halbachse & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.44278$\\
\end{tabular}\end{center}

\par\indent Professor \textsc{Gauss} glaubt, den praktischen Astronomen, die Pallas beobachten wollen, mit der unverzüglichen Bekanntgabe dieser Ergebnisse einen Dienst zu erweisen. Eine vollständige Darstellung seiner Arbeit über die Störungen der Pallas behält er sich für eine andere Gelegenheit vor.
\clearpage
%
\pdfbookmark[1]{Gauss an von Lindenau (14. Januar 1811)}{de-lindenau1811jan}
\clearpage\fancyhead[L]{\small GAUSS AN VON LINDENAU.}\SourceLeaf{330}
\begin{center}\textbf{GAUSS AN VON LINDENAU.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXIII. Seite 97. 98. 1811. Januar.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, den 14. Januar 1811.\end{flushright}
\par\indent --- --- --- An der hiesigen Sternwarte ließ sich in der Nacht vom 4. auf den 5. Januar erstmals seit beinahe zwei Monaten wieder versuchen, \emph{Pallas} zu finden. Da ich dazu nur bewegliche Instrumente verwenden konnte, erschwerten der Mondschein und die strenge Kälte (11$^{\circ}$ Réaum.) die Suche ungemein. Meine Bemühungen waren dennoch von Erfolg gekrönt. Ich fand \emph{Pallas} an der Stelle, an der sie nach meiner korrigierten Ephemeride stehen musste. Außerdem gelangen mir ein paar Vergleiche mit Sternen der \emph{Histoire céleste}. Daraus leitete ich unter dem Vorbehalt einer späteren genaueren Reduktion die folgende Position des Planeten ab.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1811 & Mittlere Zeit & \shortstack{Rektaszension\\der Pallas} & \shortstack{Südliche\\Deklination}\\\hline
4. Januar & $15^{\text{u}}\;4^{\text{m}}\;42^{\text{s}}$ & $151^{\circ}\;40^{\prime}\;5^{\prime\prime}$ & $22^{\circ}\;22^{\prime}\;36^{\prime\prime}$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\par\indent Meine erneut durchgesehenen Störungsrechnungen haben nun die folgenden Elemente der \emph{Pallas} ergeben. Sie weichen nur geringfügig von denen ab, die ich Ihnen zuletzt mitgeteilt habe (Dez. Heft 1810, S. 592) [S. 321 d. B.].

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittl. Länge\\im Meridian von Göttingen} & .\;.\;. & $126^{\circ}\;33^{\prime}\;6^{\prime\prime}$\\
Länge des Perihels & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $120\;55\;8$\\
Länge des aufsteigenden Knotens & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $172\;32\;40$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $34\;35\;14$\\
Tägliche mittlere tropische Bewegung & .\;.\;.\;.\;.\;.\;.\;.\;. & $768.980$\\
Exzentrizität & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.24160$\\
Logarithmus der großen Halbachse & .\;.\;.\;.\;.\;.\;.\;.\;. & $0.44278$\\
\end{tabular}\end{center}

\par\indent Hier folgt noch die berechnete Fortsetzung der Ephemeride [vom 3. Febr. bis 12. April 1811].
\clearpage
%
\pdfbookmark[1]{Juno (10. Juni 1811)}{de-juno1811jun}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-330-lower}{}\label{native-330-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 92. 93. S. 913\,..\,914. 1811. Juni 10.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Die letzten Nachrichten über Juno stehen im 136. Stück unserer Anzeigen von 1808 [S. 305 d. B.]. Dort sind die Beobachtungen mitgeteilt, die Professor \textsc{Gauss} 1808 an unserer Sternwarte an diesem Planeten angestellt hat, außerdem die Bestimmung der vierten Opposition und der achte Satz von Elementen. Die fünfte Opposition, die im Januar 1810 eintrat, wurde nirgends beobachtet. Zum ersten Mal ging die Bestimmung einer Opposition eines der vier neuen Planeten durch ein gemeinsames Versäumnis aller Astronomen verloren. Umso wichtiger war es, zu verhindern, dass auch die \SourceLeaf{331}\emph{sechste} Opposition im April dieses Jahres unbeobachtet blieb. Die wenigen Beobachtungen, die Professor \textsc{Gauss} wegen der äußerst geringen Helligkeit des Planeten nur mit dem Kreismikrometer anstellen konnte, werden daher umso wertvoller sein, da sie allem Anschein nach die einzigen sein werden, die diesmal irgendwo gemacht wurden. Zum Vergleich dienten $\varphi$ Librae und einige andere nahe gelegene Sterne der Histoire céleste. Wenn ihre Positionen künftig genauer bestimmt sind, werden die folgenden Ergebnisse noch eine kleine Korrektur brauchen.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1811 & \shortstack{mittlere Zeit\\in Göttingen} & \shortstack{Rektaszension} & \shortstack{Südliche\\Deklination}\\\hline
April 22 & $9^{\text{u}}\;51^{\text{m}}\;35^{\text{s}}$ & $216^{\circ}\;41^{\prime}\;50^{\prime\prime}1$ & $0^{\circ}\;58^{\prime}\;16^{\prime\prime}$\\
24 & $10\;32\;55$ & $216\;17\;58.7$ & $0\;46\;50$\\
25 & $10\;19\;22$ & $216\;6\;3.6$ & $0\;40\;4$\\
26 & $10\;17\;30$ & $215\;54\;7.3$ & $0\;33\;51$\\
\end{tabular}\end{center}

\par\indent Die Deklination vom 22. April ist zweifelhaft, und auch die vom 24. April ist weniger zuverlässig als die beiden folgenden, bei denen der Planet günstiger stand.

\Needspace{8\baselineskip}\par\indent Aus diesen Beobachtungen hat Professor \textsc{Gauss} für die Opposition das folgende Ergebnis gewonnen.
\begin{center}1811 April 24. $19^{\text{u}}\;20^{\text{m}}\;12^{\text{s}}$ mittl. Zeit in Göttingen\\$214^{\circ}\;8^{\prime}\;48^{\prime\prime}3$ wahre heliozentrische Länge\\$12\;55\;2.0$ wahre geozentrische Breite, nördlich\end{center}
\Needspace{20\baselineskip}\par\indent Die starke Abweichung dieser Position von den Elementen, die auf den ersten vier Oppositionen beruhen, zeigt nun auch bei Juno den Einfluss der Störungen, die besonders Jupiter verursacht. Für Juno wird ihre Berechnung einen ebenso ungeheuren Aufwand erfordern wie für Pallas. Es ist nur angemessen, dass diese Arbeit zuerst für die früher entdeckte Pallas erledigt wird. Professor \textsc{Gauss} hat sich daher vorerst damit begnügt, neue elliptische Elemente auf die Oppositionen von 1806, 1807, 1808, 1811 zu stützen. Wir geben sie hier wieder.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittleren Länge, 1811,\\Meridian von Göttingen} & .\;. & $177^{\circ}\;48^{\prime}\;1^{\prime\prime}8$\\
Tägliche mittlere tropische Bewegung & .\;.\;.\;.\;.\;.\;.\;.\;.\;. & $813^{\prime\prime}2486$\\
Länge des Perihels 1811 & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $53^{\circ}\;14^{\prime}\;32^{\prime\prime}4$\\
Länge des aufsteigenden Knotens 1811 & .\;.\;.\;.\;.\;.\;.\;.\;.\;. & $171\;9\;13.5$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $13\;4\;27.0$\\
Exzentrizität & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $=\sin14\;44\;9.1$\\
Logarithmus der großen Halbachse & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $0.4265711.$\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Gauss an von Lindenau (3. August 1811)}{de-lindenau1811aug}
\clearpage\fancyhead[L]{\small GAUSS AN VON LINDENAU.}\hypertarget{native-331-lower}{}\label{native-331-lower}
\begin{center}\textbf{GAUSS AN VON LINDENAU.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXIV. Seite 180\,..\,182. 1811. August.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, den 3. August 1811.\end{flushright}
\Needspace{16\baselineskip}\par\indent Ich habe in den letzten Tagen aus den Beobachtungen des Kometen, die Herr \textsc{von Zach} angestellt hat und die Sie an Professor \textsc{Harding} geschickt hatten, vorläufig die folgenden parabolischen Elemente abgeleitet.
\SourceLeaf{332}
\begin{center}\fontsize{10}{12}\selectfont Durchgang durch das Perihel 1811 Sept. 10\\$0^{\text{u}}\;51^{\text{m}}\;21^{\text{s}}$ Merid. von Göttingen.\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{15\baselineskip}\par\indent Nach der Mitte dieses Monats kann man bereits damit beginnen, diesen bemerkenswerten Himmelskörper am nördlichen Himmel zu suchen. Dafür habe ich aus den obigen Elementen die folgenden Positionen berechnet.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{20\baselineskip}\par\indent Diese Ergebnisse können jedoch nur als vorläufig gelten, weil die bisher langsame heliozentrische Bewegung (vom 11. April bis zum 2. Juni nur $15^{\circ}$) noch keine sehr genaue Bestimmung der Elemente erlaubt. Die Helligkeit, bezogen auf die Helligkeit im Abstand 1 von Erde und Sonne als Einheit, hatte folgende Werte

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent und wird folgende Werte haben

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Erst gegen Februar wird der Komet im Wassermann unsichtbar. Vielleicht wird er dort im April oder Mai wieder sichtbar, falls sein Licht nicht zu schwach ist. Für den 2. Juli 1812 habe ich die folgenden Werte überschlägig berechnet.
\begin{center}AR. $336^{\circ}$\quad Dekl. $22^{\circ}$ südl.\quad Helligkeit $0.005$.\end{center}
\par\indent [Handschriftliche Bemerkung. Nach verbesserten Elementen 1812 Juni $3.22^{\mathrm u}$ $337^{\circ}\,49^{\prime}$ --- $11^{\circ}\,41^{\prime}$ --- $0.5435$ $0.0057$.]

\par\indent Ich habe die Berechnungen der Störungen von \emph{Pallas} nun bis Ende 1812 fortgesetzt. In einigen Tagen hoffe ich Ihnen die Ephemeride schicken zu können, die Herr \textsc{Nicolai}, ein sehr geübter junger Mann, gerade berechnet.
\clearpage
%
\pdfbookmark[1]{Pallas. Komet. (17. August 1811)}{de-pallascomet1811aug}
\clearpage\fancyhead[L]{\small PALLAS. KOMET.}\hypertarget{native-332-lower}{}\label{native-332-lower}
\begin{center}\textbf{PALLAS. KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 130. Seite 1289\,..\,1293. 1811. August 17.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Im 8. Stück unserer Anzeigen dieses Jahres [S. 322 d. B.] wurde über die Arbeit von Professor \textsc{Gauss} zu den Störungen der Pallas seit ihrer Entdeckung berichtet. Dort steht auch die \SourceLeaf{333}erste Beobachtung vom 4. Januar an unserer Sternwarte, die die Ergebnisse dieser Arbeit mit einer kaum erwarteten Genauigkeit bestätigte. Der Planet war zu lichtschwach, um an unserer Sternwarte im Meridian beobachtet werden zu können. Die Beobachtungen wurden daher hier nicht fortgesetzt. Lediglich auswärtige Astronomen, denen leistungsfähigere Instrumente zur Verfügung standen, wurden rechtzeitig benachrichtigt. So erhielt Professor \textsc{Gauss} für die Zeit der Opposition, die im Februar eintrat, sehr wertvolle Beobachtungen von fünf Sternwarten, nämlich aus Paris, Mannheim, Seeberg, Berlin und Hamburg. Sie dienten ihm als Grundlage für seine weiteren Untersuchungen. Die Beobachtungen der Herren \textsc{von Lindenau}, \textsc{Barry} und \textsc{Harding} an den Sternwarten auf dem Seeberg und in Mannheim sind bereits in der Monatlichen Correspondenz abgedruckt. Die übrigen teilen wir hier mit.

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Beobachtungen der Pallas in Paris, von Herrn \textsc{Bouvard}.


\end{center}

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Beobachtungen in Berlin, von Professor \textsc{Bode}.

%
\end{center}

\Needspace{14\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Beobachtungen in Hamburg, von Professor \textsc{Schumacher}.

%
\end{center}

\Needspace{8\baselineskip}\noindent Daraus leitete Professor \textsc{Gauss} das folgende Ergebnis für die Opposition ab.
\begin{center}1811 Febr. 21. $19^{\mathrm u}\,25^{\mathrm m}\,31^{\mathrm s}$ mittlere Zeit in Göttingen\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\par\indent Wenn man die von Professor \textsc{Gauss} berechneten Störungen durch Jupiter ordnungsgemäß berücksichtigt, ist die Übereinstimmung dieser Opposition mit den sechs vorhergehenden in der Tat bewundernswert. Nachdem an den schon vor der Wiederauffindung bestimmten Elementen nur einige äußerst geringfügige Korrekturen vorgenommen worden waren, ergaben sich die folgenden Unterschiede zwischen Beobachtung und Rechnung.
\SourceLeaf{334}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
Unterschied der

\begin{tabular}{c|c|c}
 & mittleren Länge & heliozentrischen Breite \\
\hline
1803 & $+8^{\prime\prime}7$ & $-1^{\prime\prime}1$ \\
1804 & $-7.0$ & $-10.2$ \\
1805 & $+1.4$ & $-3.5$ \\
1807 & $-1.2$ & $-2.4$ \\
1808 & $-3.1$ & $-21.4$ \\
1809 & $+4.5$ & $-2.1$ \\
1811 & $-2.2$ & $-12.1$ \\
\end{tabular}
\end{center}

\Needspace{21\baselineskip}\par\indent Anschließend wurde die Berechnung der Störungen um ein weiteres Jahr fortgeführt. Professor \textsc{Gauss} wurde bei dieser mühsamen Arbeit von Herrn \textsc{Nicolai} unterstützt, der sich hier mit großem Eifer den mathematischen Wissenschaften widmet. Unter der Aufsicht von Professor \textsc{Gauss} führte er den größeren Teil der numerischen Rechnungen mit ebenso viel Fleiß wie Geschick aus. Nach den Ergebnissen dieser Rechnung wird sich die Bewegung der Pallas um die Zeit der Opposition im nächsten Jahr durch die folgenden elliptischen Elemente darstellen lassen, in denen die Störungen bereits enthalten sind.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittleren Länge 1812 Juni 10 Mittag\\im Meridian von Göttingen} & . & $239^{\circ}\,4^{\prime}\,46^{\prime\prime}1$\\
Länge des Perihels für dieselbe Zeit &  & $121\;0\;48.5$\\
Länge des aufsteigenden Knotens & . & $172\;32\;44.5$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;. & $34^{\circ}\,34^{\prime}\,54^{\prime\prime}7$\\
Tägliche mittlere tropische Bewegung &  & $768^{\prime\prime}5746$\\
Exzentrizität & .\;.\;.\;.\;.\;. & $=\sin13^{\circ}\,59^{\prime}\,1^{\prime\prime}8$\\
Logarithmus der großen Halbachse & . & $0.4429321$\\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\par\indent Aus eben diesen Elementen hat Herr \textsc{Nicolai} auch eine Ephemeride für die Erscheinung der Pallas im Jahr 1812 berechnet. Sie ist zu umfangreich, um hier Platz zu finden, und wird in der Monatl. Correspondenz und im Astronom. Jahrbuch abgedruckt werden. Wir geben nur noch die ebenfalls von Herrn \textsc{Nicolai} \emph{im Voraus} berechnete nächste Opposition (die achte) an. Sie kann zu gegebener Zeit dazu dienen, die Genauigkeit unserer Ergebnisse zu prüfen.
\begin{center}1812 Juni 10. $3^{\mathrm u}\,32^{\mathrm m}$ mittlere Zeit in Göttingen.\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Heliozentrische Länge der Pallas & .\;.\;.\;.\;.\;.\;.\;. & $259^{\circ}\,28^{\prime}\,53^{\prime\prime}$\\
Heliozentrische Breite, nördlich & .\;.\;.\;.\;.\;.\;.\;. & $34\;32\;37$\\
Geozentrische Breite & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $48\;16\;36$\\
\end{tabular}\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lr}
\shortstack[l]{Logarithmus der Entfernung der Pallas\\von der Sonne} & $0.504259$\\
\shortstack[l]{Logarithmus der Entfernung der Pallas\\von der Erde} & $0.384915$\\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\par\indent Bei dieser Gelegenheit fügen wir noch die parobolischen Elemente des Kometen hinzu, den \textsc{Flaugergues} im März dieses Jahres entdeckt hat. Professor \textsc{Gauss} hat sie soeben aus einigen Beobachtungen berechnet, die Herr von \textsc{Zach} in Marseille angestellt hat. Die Elemente sind vorläufig und können die Wiederauffindung dieses bemerkenswerten Kometen gegen Ende August erleichtern.
\begin{center}Durchgang durch das Perihel 1811 Sept. 10. $0^{\mathrm u}\,51^{\mathrm m}$\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Länge des Perihels & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73^{\circ}\,14^{\prime}\,35^{\prime\prime}$\\
Logarithmus des kleinsten Abstands & .\;.\;.\;.\;.\;.\;. & $9.99153$\\
Länge des aufsteigenden Knotens & .\;.\;.\;.\;.\;.\;.\;. & $141^{\circ}\,4^{\prime}\,59^{\prime\prime}$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;48\;2$\\
Bewegung \emph{rückläufig} &  & \\
\end{tabular}\end{center}

\SourceLeaf{335}\Needspace{12\baselineskip}\par\indent Aus diesen Elementen wurden die folgenden Positionen berechnet.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|cc|c}
Mitternacht & Rektaszension & Nördliche Deklination & Lichtstärke \\
\hline
1811 Aug. 11 & $142^{\circ}\,43^{\prime}$ & $29^{\circ}\,54^{\prime}$ & $0.194$ \\
\phantom{1811 }\phantom{Aug. }26 & $152\;\;19$ & $36\;\;15$ & $0.294$ \\
Sept. 10 & $167\;\;34$ & $43\;\;14$ & $0.434$ \\
\phantom{Sept. }25 & $194\;\;22$ & $48\;\;35$ & $0.576$ \\
Okt. 10 & $232\;\;28$ & $44\;\;52$ & $0.595$ \\
\end{tabular}
\end{center}

\par\indent Nach demselben Maßstab betrug die Helligkeit (unter der Voraussetzung, dass der Komet sein Licht allein von der Sonne erhält) am 11. April $0.035$ und am 2. Juni $0.052$. Anfang Oktober wird er also 17-mal so hell sein wie am 11. April und mit ganz besonderem Glanz am nördlichen Himmel erscheinen. Danach wird er bei abnehmender Helligkeit noch durch die Sternbilder Herkules und Adler ziehen und zu Beginn des nächsten Jahres im Wassermann unsichtbar werden. Wenn sein Licht bis dahin allmählich schwächer geworden ist, aber die Beobachtung noch zulässt, kann er im April vielleicht im Wassermann noch einmal sichtbar werden und mit sehr leistungsstarken Teleskopen noch eine geraume Zeit verfolgt werden. Aber auch wenn das nicht gelingen sollte, wird er wegen seines außerordentlichen Glanzes im Herbst dieses Jahres und wegen seiner langen Sichtbarkeit, die gewiss an die zehn Monate betragen wird, in den Annalen der Kometenkunde eine der allerbemerkenswertesten Erscheinungen bleiben.
\clearpage
%
\pdfbookmark[1]{Juno (August 1811)}{de-juno1811aug}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-335-lower}{}\label{native-335-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXIV. Seite 186\,..\,188. 1811. August.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Im Septemberheft 1808 dieser Zeitschrift [S. 307 d. B.] haben wir unseren Lesern die Elemente der \emph{Juno} mitgeteilt, die Professor \textsc{Gauss} zum achten Mal verbessert hatte. Seither ließ sich eine weitere Verbesserung kaum vornehmen, da die fünfte Opposition der \emph{Juno}, die im Januar 1810 eintrat, nirgends beobachtet wurde. Umso wichtiger war es daher, die Opposition im April dieses Jahres nicht zu versäumen. Der Planet war ungewöhnlich lichtschwach, was die Beobachtung besonders schwierig machte. Wahrscheinlich ist Professor \textsc{Gauss} der Einzige, dem die Beobachtung dieser Opposition gelungen ist. Hier war der Planet selbst im so lichtstarken Meridianfernrohr der Seeberger Sternwarte nie sichtbar. Umso wertvoller sind die wenigen Beobachtungen, die Professor \textsc{Gauss} bei der äußerst geringen Helligkeit des Planeten nur mit dem Kreismikrometer anstellen konnte. Zum Vergleich dienten $\varphi$ Librae und einige andere nahe gelegene Sterne der \emph{Histoire céleste}. Wenn ihre Positionen künftig genauer bestimmt sind, werden die folgenden Ergebnisse noch eine kleine Korrektur brauchen.
\Needspace{10\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Rektaszension} & \shortstack{Südliche\\Deklination} \\
\hline
April 22 & $9^{\mathrm u}\,51^{\mathrm m}\,35^{\mathrm s}$ & $216^{\circ}\,41^{\prime}\,50^{\prime\prime}1$ & $0^{\circ}\,58^{\prime}\,16^{\prime\prime}$ \\
\phantom{April }24 & $10\;\;32\;\;55$ & $216\;\;17\;\;58.7$ & $0\;\;46\;\;50$ \\
\phantom{April }25 & $10\;\;19\;\;22$ & $216\;\;6\;\;3.6$ & $0\;\;40\;\;4$ \\
\phantom{April }26 & $10\;\;17\;\;30$ & $215\;\;54\;\;7.3$ & $0\;\;33\;\;51$ \\
\end{tabular}
\end{center}

\SourceLeaf{336}\Needspace{12\baselineskip}\par\indent Die Deklination vom 22. April ist zweifelhaft, und auch die vom 24. ist weniger zuverlässig als die beiden folgenden, bei denen der Planet günstiger stand. Aus diesen Beobachtungen hat Professor \textsc{Gauss} das folgende Ergebnis für die Opposition gewonnen.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l}
$\Opposition$ 1811. 24. April $19^{\mathrm u}\,20^{\mathrm m}\,12^{\mathrm s}$ Mittlere Zeit in Göttingen \\
$214^{\circ}\,8^{\prime}\,48^{\prime\prime}3$ wahre heliozentrische Länge \\
$12\;\;55\;\;2.0$ wahre geozentrische Breite, nördlich \\
\end{tabular}
\end{center}

\Needspace{20\baselineskip}\par\indent Die starke Abweichung dieser Position von den Elementen, die auf den ersten vier Oppositionen beruhen, zeigt nun auch bei Juno den Einfluss der Störungen, die besonders \emph{Jupiter} verursacht. Für Juno wird ihre Berechnung einen ebenso ungeheuren Aufwand erfordern wie für Pallas. Es ist nur angemessen, dass diese Arbeit zuerst für die früher entdeckte Pallas abgeschlossen wird. Deshalb hat sich Professor \textsc{Gauss} vorerst damit begnügt, neue elliptische Elemente auf die Oppositionen von 1806, 1807, 1808, 1811 zu stützen. Wir geben sie hier wieder.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
\shortstack[l]{Epoche der mittleren Länge 1811\\Meridian von Göttingen} & .\;.\;.\;.\;. & $177^{\circ}\,48^{\prime}\,1^{\prime\prime}8$\\
tägliche mittlere tropische Bewegung &  & $813^{\prime\prime}2486$\\
Länge des Perihels 1811 & .\;.\;. & $53^{\circ}\,14^{\prime}\,32^{\prime\prime}4$\\
Länge des aufsteigenden Knotens 1811 &  & $171^{\circ}\,9^{\prime}\,13^{\prime\prime}5$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;. & $13\;4\;27.0$\\
Exzentrizität & .\;.\;.\;.\;.\;. & $=\mathrm{Sin}\;14\;44\;9.1$\\
Logarithmus der großen Halbachse &  & $=0.4265711.$\\
\end{tabular}\end{center}

\par\indent Nach diesen Elementen hat Herr \textsc{Wachter}, ein geschickter Schüler von Professor \textsc{Gauss}, die folgende Ephemeride für den Lauf der \emph{Juno} im Jahr 1812 berechnet. [vom 23. Februar bis 5. November]
\clearpage
%
\pdfbookmark[1]{Pallas (10. Februar und 29. August 1811)}{de-pallas1811letters}
\begingroup
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\GaussNewcommand{\CeresSymbol}{\Ceres}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-336-lower}{}\label{native-336-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1814. Seite 246\,..\,249. Berlin 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, den 10. Februar 1811.\end{flushright}
\par\indent Am 14. Januar dieses Jahres habe ich in unseren gelehrten Anzeigen einen kurzen Bericht über die Störungen der Pallas durch Jupiter veröffentlichen lassen. Die \emph{allgemeine} Theorie dieser Störungen steht freilich noch aus. Sie wird noch viel mehr Arbeit erfordern, wenn sie alles leisten soll, was man sich wünschen kann. Ich habe damit schon angefangen. Es eilt aber noch nicht, da sich die Art, wie ich die Störungen in meiner jüngsten Arbeit behandelt habe, noch viele Jahre in gleicher Weise fortführen lässt. Sobald die Opposition dieses Jahres beobachtet worden ist, werde ich diese Fortsetzung in Angriff nehmen und dann vielleicht auch Juno und Vesta ähnlich behandeln. Ich bitte Sie, die bevorstehende $\Opposition$ der Pallas sorgfältig zu beobachten. Zur Erleichterung gebe ich hier die verbesserte Ephemeride an, denn die Übereinstimmung meiner neuen Ergebnisse hat sich vollständig bestätigt.
\Needspace{14\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lll}
Febr. 11 & AR. $148^{\circ}\,3^{\prime}$ & Dekl. $15^{\circ}\,43^{\prime}$ S.\\
\phantom{Febr. }15 & $147\;\;20$ & $14\;\;16$\\
\phantom{Febr. }19 & $146\;\;37$ & $12\;\;42$\\
\phantom{Febr. }23 & $145\;\;55$ & $11\;\;3$\\
\phantom{Febr. }27 & $145\;\;17$ & $9\;\;19$\\
März \phantom{1}3 & AR. $144^{\circ}\,43^{\prime}$ & Dekl. $7^{\circ}\,32^{\prime}$ S.\\
\phantom{März }7 & $144\;\;13$ & $5\;\;44$\\
11 & $143\;\;49$ & $3\;\;57$\\
15 & $143\;\;31$ & $2\;\;11$\\
19 & $143\;\;20$ & $0\;\;29$\\
\end{tabular}\end{center}

\SourceLeaf{337}\Needspace{12\baselineskip}\par\indent Professor \textsc{Harding} hat in Mannheim die folgenden Beobachtungen der Pallas gemacht.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 Januar 20 & $14^{\mathrm u}\,6^{\mathrm m}\,38^{\mathrm s}6$ & $151^{\circ}\,10^{\prime}\,36^{\prime\prime}2$ & $-21^{\circ}\,7^{\prime}\,39^{\prime\prime}7$ \\
\phantom{1811 Januar }21 & $14\;\;2\;\;18.1$ & $151\;\;4\;\;53.5$ & $-20\;\;57\;\;27.7$ \\
\phantom{1811 Januar }22 & $13\;\;57\;\;58.4$ & & $-20\;\;47\;\;51.7$ \\
\phantom{1811 Januar }23 & $13\;\;53\;\;38.6$ & $150\;\;52\;\;48.2$ & $-20\;\;37\;\;58.8$ \\
\phantom{1811 Januar }24 & $13\;\;49\;\;16.4$ & $150\;\;46\;\;0.6$ & $-20\;\;27\;\;9.7$ \\
\phantom{1811 Januar }25 & $13\;\;44\;\;53.0$ & $150\;\;39\;\;9.9$ & $-20\;\;16\;\;9.4$ \\
\end{tabular}
\end{center}

\par\indent Der Planet ist jetzt ziemlich hell. Ceres, die sehr nahe an der in ihrer Ephemeride angegebenen Position steht, schien mir aber noch etwas heller zu sein.
\Needspace{18\baselineskip}\begin{flushright}Göttingen, den 29. August 1811.\end{flushright}
\par\indent Verehrtester Freund, ich freue mich, Ihnen anbei die Ephemeriden für die nächste Erscheinung von \emph{Pallas}, \emph{Juno} und \emph{Vesta} zu übersenden. Drei geschickte Schüler von mir haben sich die Rechnung geteilt. Näheres zu Pallas finden Sie in Nr. 8 und 130 der Göttingischen Gelehrten Anzeigen [S. 327 d. B]. Herr \textsc{Nicolai} hat unter meiner Aufsicht die Berechnung der Störung der Pallas durch Jupiter jetzt um ein weiteres Jahr fortgeführt und berechnet nun die Ephemeride für 1813. Näheres zu Juno steht in Nr. 92 unserer gelehrten Anzeigen [Seite 325 d. B.] Die Elemente der Vesta sind noch vorläufig und werden eine kleine Verbesserung brauchen. Inzwischen teile ich Ihnen hier die Beobachtungen mit, die ich an unserer Sternwarte mit dem Mauerquadranten gemacht habe.
\Needspace{9\baselineskip}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{l|c|c|c}
1811 Mai 20 & $12^{\mathrm u}\,27^{\mathrm m}\,45^{\prime\prime}1$ M.\,Z. & $244^{\circ}\,42^{\prime}\,0^{\prime\prime}9$ & $-12^{\circ}\,28^{\prime}\,10^{\prime\prime}1$ \\
\phantom{1811 Mai }24 & $12\;\;8\;\;3.4$ & $243\;\;42\;\;26.1$ & $-12\;\;30\;\;1.8$ \\
\phantom{1811 Mai }25 & $12\;\;3\;\;7.6$ & $243\;\;27\;\;25.3$ & $-12\;\;30\;\;47.8$ \\
\phantom{1811 Mai }29 & $11\;\;43\;\;22.9$ & $242\;\;27\;\;0.7$ & $-12\;\;35$ \\
\phantom{1811 Mai }30 & $11\;\;38\;\;27.3$ & $242\;\;12\;\;3.0$ & $-12\;\;35\;\;52.8$ \\
\end{tabular}
\end{center}

\par\indent Aus diesen Beobachtungen, die ich alle für gut halte, habe ich die Opposition wie folgt abgeleitet. 1811 Mai 15. $12^{\mathrm u}\,44^{\mathrm m}\,30^{\mathrm s}$ mittlere Zeit in Göttingen, $243^{\circ}\,48^{\prime}\,43^{\prime\prime}9$ wahre Länge, $8^{\circ}\,33^{\prime}\,59^{\prime\prime}5$ nördliche geozentrische Breite. Zu den Änderungen, die Herr Dr. \textsc{Triesnecker} dem Jahrbuch von 1813 zufolge an meinen Ergebnissen für einige Ceresoppositionen vornehmen zu müssen glaubte, bemerke ich Folgendes.

\par\indent 1) In der Berechnung der Opposition für 1807 aus den Mailänder Beobachtungen habe ich, soweit ich sie bisher überprüft habe, keine Fehler gefunden. Ich muss daher bei meinem Ergebnis vom 3. Mai bleiben, $8^{\mathrm u}\,42^{\mathrm m}\,28^{\mathrm s}$ Pariser Zeit und $222^{\circ}\,14^{\prime}\,9^{\prime\prime}1$ Länge. Ich will aber die ganze Rechnung wiederholen, sobald ich dazu komme, die Elemente nach den beiden Oppositionen von 1809 und 1811 (die noch nicht benutzt worden sind) zu berechnen.

\par\indent 2) Die Vermutung von Herrn Dr. \textsc{Triesnecker}, bei der Opposition von 1808 die geozentrische Breite von $12^{\circ}\,43^{\prime}\,44^{\prime\prime}8$ in $12^{\circ}\,45^{\prime}\,44^{\prime\prime}8$ zu ändern, ist völlig unzulässig. Ebenso muss die Länge der Knotenlinie unbedingt $80^{\circ}\,53^{\prime}\,23^{\prime\prime}$ bleiben und darf keineswegs um $5^{\prime}$ größer angesetzt werden. Herr Tr. kam nur deshalb zu seiner Vermutung, weil die Elemente mit meinen Störungstafeln sonst weniger gut mit der Breite übereinstimmen. Ich wundere mich aber sehr, dass er meinen ausdrücklichen Hinweis übersehen hat. Bei der Berechnung der Breiten habe ich anstelle meiner alten Tafeln die vollständigen Störungsgleichungen verwendet, die ich später entwickelt habe. Sie sind bisher noch nicht gedruckt worden. Deshalb teile ich sie Ihnen hier so mit, wie sie 1805 berechnet worden sind.
\SourceLeaf{338}\Needspace{24\baselineskip}\begin{center}\emph{Störungen der Breite der Ceres durch Jupiter.}

($\Jupiter$ mittlere Länge des $\Jupiter$, $\CeresReversed$ mittlere Länge der $\CeresReversed$)
\end{center}
\[
\begin{array}{l}
-9^{\prime\prime}65\,\sin(\Jupiter-74^{\circ}\,13^{\prime})\\
-14.17\,\sin(\CeresReversed-2\Jupiter+78^{\circ}\,35^{\prime})\\
+27.47\,\sin(2\CeresReversed-3\Jupiter+78\;35)\\
-4.62\,\sin(3\CeresReversed-4\Jupiter+78\;35)\\
+5.51\,\sin(2\CeresReversed-\Jupiter-78\;35)\\
+0.99\,\sin(3\CeresReversed-2\Jupiter-78\;35)\\
+1.91
\end{array}
\]
\[
\begin{array}{l}
+8.61\,\sin(\CeresReversed-\Jupiter+95\;26)\\
-10.31\,\sin(2\CeresReversed-2\Jupiter+94\;10)\\
-6^{\prime\prime}16\,\sin(3\CeresReversed-3\Jupiter+112^{\circ}\,26^{\prime})\\
-13.69\,\sin(2\Jupiter-57^{\circ}\,21^{\prime})\\
-6.77\,\sin(3\Jupiter-\CeresReversed-61\;25)\\
+4.30\,\sin(2\CeresReversed-4\Jupiter+72\;24)\\
-22.51\,\sin(3\CeresReversed-5\Jupiter+70\;27)\\
+1.65\,\sin(3\Jupiter-56^{\circ}\,9^{\prime})
\end{array}
\]
\par\indent Die ersten sechs Gleichungen sind die alten in verbesserter Form. Die übrigen neun, die eine Minute betragen können, sind ganz neu hinzugekommen. Daher überrascht es nicht, dass sich die Lage des Knotens bei Berücksichtigung aller Gleichungen um $5^{\prime}$ änderte. — Diese 15 Breitengleichungen sind noch zu ertragen, aber bei Pallas habe ich über 40, die über $1^{\prime\prime}$ hinausgehen.\par
\indent Den Kometen haben wir am 22. August zum ersten Mal wieder gesehen. Erst heute früh hat Professor \textsc{Harding} aber einige seiner Abstände von Fixsternen gemessen. Sie sind noch nicht reduziert worden.
\clearpage
\endgroup
%
\pdfbookmark[1]{Komet (10. September 1811)}{de-comet1811sep10}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-338-lower}{}\label{native-338-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1814. Seite 254\,..\,256. Berlin 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\GaussNewcommand{\ObservedNumeratorMark}{\hbox{\vrule width0pt height2.291667bp depth0pt\pdfliteral{q 0 g 1.208333 0.833333 m 1.083333 0.833333 l 1.041667 1.000000 l 0.708333 1.000000 l 0.708333 0.875000 l 0.541667 0.833333 l 0.541667 0.708333 l 0.375000 0.666667 l 0.333333 0.500000 l 0.000000 0.500000 l 0.000000 0.000000 l 0.500000 0.000000 l 0.541667 0.166667 l 0.875000 0.166667 l 0.875000 0.291667 l 1.041667 0.333333 l 1.041667 0.500000 l 1.208333 0.541667 l h 0.000000 2.083333 m 0.000000 1.958333 l 0.125000 1.958333 l 0.166667 1.791667 l 1.041667 1.791667 l 1.083333 1.583333 l 1.375000 1.583333 l 1.375000 2.083333 l 1.208333 2.125000 l 1.208333 2.291667 l 0.166667 2.291667 l 0.166667 2.125000 l h f* Q}\kern1.375000bp}}

\begin{flushright}Göttingen, den 10. September 1811.\end{flushright}
\par\indent Den Kometen haben wir hier zuerst am 22. August in der Abenddämmerung gesehen. Die Stadt schränkt jedoch die Sicht von unserer Sternwarte ein, sodass wir erst im September Beobachtungen anstellen konnten. Dazu habe ich die Abstände von Fixsternen verwendet, die sich mit dem Sextanten auf dem Stativ sehr gut beobachten lassen. Bisher konnten noch nicht alle Beobachtungen reduziert werden. Heute kann ich erst die folgenden drei mitteilen, die auf Abständen von $\alpha$ Lyrae und $\alpha$ Aurigae beruhen.
\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent Anhand dieser und neuer Beobachtungen von Herrn von \textsc{Zach} habe ich meine vorläufigen parabolischen Elemente, die im 130. Stück unserer gelehrten Anzeigen [S. 327 d. B.] abgedruckt sind, wie folgt verbessert.
\Needspace{11\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}
\noindent Bewegung rückläufig.

\Needspace{19\baselineskip}\SourceLeaf{339}\par\indent Daraus habe ich den geozentrischen Lauf für die nächsten 4 Monate wie unten angegeben berechnet.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Von der Mondfinsternis am 2. September war hier wegen sehr ungünstigen Wetters wenig zu sehen. Die Bedeckung von $\lambda$ \emph{Aquarii} während der Finsternis (im Jahrbuch etwa 1 Stunde zu früh angegeben) ließ sich aber sehr gut beobachten. Eintritt und Austritt erfolgten am verfinsterten, aber noch sichtbaren Mondrand. Der Austritt ließ sich umso besser beobachten, weil einer meiner Zuhörer die Bedeckung im Voraus berechnet hatte und wir deshalb darauf vorbereitet waren.

\par\indent Eintritt von $\lambda$ Aquarii, mittlere Zeit $10^{\mathrm u}\,16^{\mathrm m}\,17^{\mathrm s}4$. Austritt $10^{\mathrm u}\,51^{\mathrm m}\,40^{\mathrm s}5$.

\par\indent Auf Ihren Wunsch füge ich noch einen kurzen Zusatz zu meiner Theoria motus corporum coelestium bei.
\Needspace{16\baselineskip}\begin{center}\emph{Zusatz zu Artikel 90 und 100 der Theoria motus corporum coelestium, vom Verfasser.}\end{center}
\par\indent Bei der wichtigen Aufgabe, aus zwei Radiusvektoren und dem eingeschlossenen Winkel die elliptischen oder hyperbolischen Elemente zu bestimmen, habe ich mit großem Vorteil eine Hilfsgröße verwendet, $\xi$ für die Ellipse und $\zeta$ für die Hyperbel. Dafür habe ich dem Werk eine Tafel beigefügt. Die Tafel wurde nach einem dort angegebenen Kettenbruch berechnet, dessen vollständige Herleitung dort aber fehlt. Zu seiner theoretischen Entwicklung, die mit anderen Untersuchungen zusammenhängt, habe ich bisher noch keine Gelegenheit gefunden. Mancher wird daher hier gern einen anderen Weg finden, auf dem sich diese Hilfsgröße ebenso bequem hätte berechnen lassen.

\par\indent Wir haben (Art. 90)
\[
\xi=x-\frac{5}{6}+\frac{10}{9X}=\frac{xX-\dfrac{5}{6}X+\dfrac{10}{9}}{X}
\]
\par\indent Setzt man für $X$ die dort angegebene Reihe ein, so geht der Zähler dieses Bruchs leicht über in

\[
\begin{aligned}
&\frac{8}{105}xx\bigl(1+\frac{2\mathord{.}8}{9}x+\frac{3\mathord{.}8\mathord{.}10}{9\mathord{.}11}xx\\
&\qquad+\frac{4\mathord{.}8\mathord{.}10\mathord{.}12}{9\mathord{.}11\mathord{.}13}x^3+\frac{5\mathord{.}8\mathord{.}10\mathord{.}12\mathord{.}14}{9\mathord{.}11\mathord{.}13\mathord{.}15}x^4+\text{etc.}\bigr)
\end{aligned}
\]
\par\indent Setzt man also die Reihe
\[
1+\frac{2\mathord{.}8}{9}x+\frac{3\mathord{.}8\mathord{.}10}{9\mathord{.}11}xx+\text{etc.}=A
\]
\SourceLeaf{340}\noindent so ergibt sich
\[
xX-\frac{5}{6}X+\frac{10}{9}=\frac{8}{105}Axx
\]
\[
X=\frac{\dfrac{4}{3}\bigl(1-\dfrac{12}{175}Axx\bigr)}{1-\dfrac{6}{5}x}
\]
\[
\xi=\frac{\dfrac{\mathord{\raisebox{7bp}{\SourceUncertain{\ObservedNumeratorMark}{\text{unidentified raised mark}}}\,}2}{35}Axx\bigl(1-\dfrac{6}{5}x\bigr)}{1-\dfrac{12}{175}Axx}
\]
\noindent Nach dieser Formel kann man $\xi$ stets bequem und sicher berechnen. Für $\zeta$ braucht man nur $-z$ anstelle von $x$ einzusetzen.

\Needspace{8\baselineskip}\par\indent Ich bemerke nur noch, dass sich $A$ nach folgender Formel noch bequemer berechnen lässt

\[
\begin{aligned}
A={}&(1-x)^{-\frac{3}{2}}\bigl(1+\frac{1\mathord{.}5}{2\mathord{.}9}x+\frac{1\mathord{.}3\mathord{.}5\mathord{.}7}{2\mathord{.}4\mathord{.}9\mathord{.}11}xx\\
&\qquad+\frac{1\mathord{.}3\mathord{.}5\mathord{.}5\mathord{.}7\mathord{.}9}{2\mathord{.}4\mathord{.}6\mathord{.}9\mathord{.}11\mathord{.}13}x^3+\text{etc.}\bigr)
\end{aligned}
\]
\noindent Die Herleitung dieser Reihe aus der vorigen beruht jedoch auf Überlegungen, die hier nicht ausgeführt werden können.
\clearpage
%
\pdfbookmark[1]{Komet (Briefe vom 8. und 16. September 1811)}{de-comet1811septletters}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-340-lower}{}\label{native-340-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXIV. S. 304\,..\,307. 1811 September.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent ---\;---\;--- Professor \textsc{Gauss} hat uns interessante Ergebnisse seiner Beobachtungen und Rechnungen mitgeteilt. Aus einigen seiner Briefe geben wir die einschlägigen Stellen wieder. ---\;---\;--- Göttingen, am 8. September. „Den Kometen habe ich zuerst am 22. August gesehen. Da die Stadt den Blick von der Sternwarte nach Norden stark einschränkt, konnte ich ihn erst am 3. September zum ersten Mal beobachten. Ich habe versucht, seine Position aus Abständen zu bestimmen, die ich mit dem Sextanten gemessen habe. Mit dem schönen Stativ, das Sie uns über den geschickten Instrumentenbauer \textsc{Körner} in Weimar besorgt haben, ist das eine sehr bequeme und, wie es scheint, auch verhältnismäßig sehr genaue Beobachtungsmethode. Die Beobachtungen vom 3. September habe ich noch nicht reduziert. Die Beobachtungen der folgenden Tage, bei denen zum Vergleich immer $\alpha$ Aurigae und $\alpha$ Lyrae herangezogen wurden, habe ich mit aller Sorgfalt berechnet und folgende Ergebnisse gefunden.
\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{r|c|c|c}
1811 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Rektaszension\\des Kometen} & \shortstack{Nördliche\\Deklination}\\\hline
Sept. 4 & $8^{\mathrm u}\,28^{\mathrm m}\,47^{\mathrm s}$ & $158^{\circ}\,25^{\prime}\,24^{\prime\prime}$ & $39^{\circ}\,18^{\prime}\,2^{\prime\prime}$\\
6 & $8\;48\;38$ & $160\;23\;16$ & $40\;14\;16$\\
7 & $8\;57\;6$ & $161\;26\;10$ & $40\;41\;54$\\
\end{tabular}\end{center}

\SourceLeaf{341}\par\indent Nach diesen und neun Beobachtungen von Herrn von \textsc{Zach} habe ich meine parabolischen Elemente\footnote{Monatl. Corresp., Augustheft 1811, S. 180. [S. 326 d. B.]} verbessert und dabei die folgenden Werte erhalten.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Zeit des Periheldurchgangs 1811 Sept. 12\\
\quad $5^{\mathrm u}\,21^{\mathrm m}\,15^{\mathrm s}$ Mittlere Zeit in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Logarithmus des kleinsten Abstands & .\;.\;.\;.\;.\;.\;.\;. & $0.017060$\\
Länge des Perihels & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $75^{\circ}\,17^{\prime}\,34^{\prime\prime}$\\
Länge des aufsteigenden Knotens & .\;.\;.\;.\;.\;.\;.\;.\;. & $140\;24\;13$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;7\;16$\\
\end{tabular}\end{center}

\par\indent Es scheint bisher noch keinen sicheren Hinweis darauf zu geben, dass die Bahn elliptisch ist. Ich habe mir bisher nur ein paar Mal die Zeit genommen, den Kometen mit einem großen Teleskop zu betrachten. Am 7. September war die Form des Schweifs sehr bemerkenswert. Er bog sich in zwei Ästen vom Kometen weg. Diese gingen aber nicht vom Kometen selbst aus, sondern hingen in geringer Entfernung von ihm zusammen. Ein dunkler Zwischenraum trennte sie vom Kometen, sodass sie ihn wie eine Parabel ihren Brennpunkt umschlossen. Gewiss ist dieser Komet in mehr als einer Hinsicht einer der bemerkenswertesten, die je beobachtet wurden. Ich konnte ebenso wenig wie Professor \textsc{Harding} eine Spur eines eigentlichen Kerns im Kometen wahrnehmen.“ ---\quad Göttingen, am 16. September. Da Sie den Kometen jetzt im Meridian beobachten, werde ich meine Beobachtungen heute Abend abschließen. Hier ist, was ich seit meinem letzten Brief erhalten habe.
\Needspace{10\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{24\baselineskip}\par\indent Für den Lauf des Kometen bis Ende Dezember habe ich aus meinen verbesserten Elementen die folgende Ephemeride berechnet.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent Ein ganz flüchtiger Vergleich meiner Beobachtungen und der ersten Beobachtungen von \textsc{Olbers} mit meinen Elementen hat mir folgende Ergebnisse geliefert;
\SourceLeaf{342}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Ist der hier erkennbare, schnell wachsende Unterschied in der Rektaszension begründet, so wäre ich geneigt, darin bereits ein Anzeichen für die Elliptizität der Bahn zu sehen.“
\clearpage
%
\pdfbookmark[1]{Komet (21. September 1811)}{de-comet1811sept21}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-342-lower}{}\label{native-342-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 151. Seite 1497\,..\,1499. 1811 Sept. 21.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Den großen Kometen dieses Jahres, dessen Wiedererscheinen wir im 130. Stück unserer gelehrten Anzeigen [S. 327 d. B.] im Voraus angekündigt hatten, haben unsere Astronomen hier zum ersten Mal am 22. August in der späten Abenddämmerung gesehen. Eigentliche Beobachtungen waren erst später möglich, da die Gebäude der Stadt die Sicht von der Sternwarte nach Norden zu stark einschränken. Gemessen wurden die Abstände des Kometen von Fixsternen. Diese Methode eignet sich sehr gut für diesen hellen Kometen und liefert eine hohe Genauigkeit, besonders wenn die Beobachtungen vom Stativ aus gemacht werden. Von den auf diese Weise angestellten Beobachtungen sind bisher (10. September) allerdings erst die folgenden von Professor \textsc{Gauss} vollständig reduziert.

\Needspace{9\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c}
\multicolumn{2}{c|}{1811} & Mittlere Zeit & Rektaszension & Nördliche Deklination \\\hline
Sept. & 4 & $8^{\mathrm u}\,28^{\mathrm m}\,47^{\mathrm s}$ & $158^{\circ}\;25^{\prime}\;24^{\prime\prime}$ & $39^{\circ}\;18^{\prime}\;2^{\prime\prime}$ \\
 & 6 & $8\;\;48\;\;38$ & $160\;\;\;23\;\;\;16$ & $40\;\;\;14\;\;\;16$ \\
 & 7 & $8\;\;57\;\;\;6$ & $161\;\;\;26\;\;\;10$ & $40\;\;\;41\;\;\;54$ \\
\end{tabular}
\end{center}

\par\indent Professor \textsc{Gauss} hat anhand dieser Beobachtungen die vorläufigen parabolischen Elemente verbessert, die er an der genannten Stelle mitgeteilt hatte, und folgende Ergebnisse gefunden.

\Needspace{13\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch das Perihel 1811 Sept. 12.\\
\quad $5^{\mathrm u}\,21^{\mathrm m}\,15^{\mathrm s}$ mittlere Zeit in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Länge des Perihels & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $75^{\circ}\,17^{\prime}\,34^{\prime\prime}$\\
Kleinster Abstand von der Sonne & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $1.04006$\\
Länge des aufsteigenden Knotens & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $140^{\circ}\,24^{\prime}\,13^{\prime\prime}$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $73\;7\;16$\\
\end{tabular}\end{center}
\noindent Bewegung \emph{rückläufig}.

\par\indent Bisher gibt es keinen Hinweis darauf, dass die Bahn elliptisch ist.

\par\indent Um den Lauf des Kometen in den nächsten Monaten besser überblicken zu können, hat Professor \textsc{Gauss} aus den obigen verbesserten Elementen eine kurze Ephemeride berechnet. Daraus geht hervor, dass der Komet der Erde am 15. Oktober am nächsten kommt, dann aber noch fast ein Viertel weiter von ihr entfernt ist als die Sonne. Falls er überhaupt nur durch\SourceLeaf{343} reflektiertes Licht sichtbar ist, erreicht er seine größte Helligkeit am 7. Oktober. Er ist dann etwa fünfzehnmal so hell wie am 11. April. Am 3. Oktober nähert sich der Komet dem Stern $\eta$ im Großen Bären und am 3. Dezember dem Stern $\alpha$ im Adler bis auf weniger als einen Grad.

\Needspace{15\baselineskip}\noindent Lauf des Kometen während der letzten Monate dieses Jahres

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c|c}
\multicolumn{2}{c|}{1811} & \shortstack{Rektaszension} & \shortstack{Nördliche\\Deklination} & \shortstack{Abstand\\von der Erde} & \shortstack{Helligkeit} \\\hline
Sept. & 12\ $5^{\mathrm u}$ & $166^{\circ}\;54^{\prime}$ & $42^{\circ}\;58^{\prime}$ & 1.614 & 0.355 \\
 & 22\ $6$ & $182\;\;\;2$ & $47\;\;\;17$ & 1.443 & 0.432 \\
Okt. & 2\ $7$ & $203\;\;\;24$ & $49\;\;\;34$ & 1.306 & 0.490 \\
 & 12\ $8$ & $228\;\;\;45$ & $47\;\;\;16$ & 1.233 & 0.492 \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}\noindent Lauf des Kometen während der letzten Monate dieses Jahres

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|c|c|c}
\multicolumn{2}{c|}{1811} & \shortstack{Rektaszension} & \shortstack{Nördliche\\Deklination} & \shortstack{Abstand\\von der Erde} & \shortstack{Helligkeit} \\\hline
Okt. & 22\ $0^{\mathrm u}$ & $251^{\circ}\;23^{\prime}$ & $39^{\circ}\;56^{\prime}$ & 1.248 & 0.421 \\
Nov. & 1\ $10$ & $267\;\;\;58$ & $30\;\;\;32$ & 1.353 & 0.310 \\
 & 11\ $11$ & $279\;\;\;38$ & $22\;\;\;18$ & 1.531 & 0.208 \\
 & 21\ $12$ & $288\;\;\;13$ & $14\;\;\;55$ & 1.744 & 0.138 \\
Dez. & 1\ $13$ & $294\;\;\;54$ & $9\;\;\;42$ & 1.984 & 0.093 \\
 & 11\ $14$ & $300\;\;\;24$ & $5\;\;\;49$ & 2.232 & 0.064 \\
 & 21\ $15$ & $303\;\;\;22$ & $3\;\;\;0$ & 2.426 & 0.048 \\
\end{tabular}
\end{center}

{\rightskip=0pt plus 1em\par\indent Sonderbar ist die Form des \emph{Schweifs}. Er biegt sich um den Kometen herum, ohne mit ihm verbunden zu sein, und läuft in zwei gegeneinander geneigte Äste aus. Von einem eigentlichen \emph{Kern} ist übrigens im Kometen keine Spur zu sehen.\par}
\clearpage
%
\pdfbookmark[1]{Komet (Oktober 1811)}{de-comet1811oct}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-343-lower}{}\label{native-343-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXIV, S. 406\,..\,411, Oktober 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Die im vorigen Heft geäußerte Hoffnung, dass wir unseren Lesern in diesem Heft etwas Bestimmtes über die Umlaufzeit des Kometen mitteilen könnten, hat sich nicht erfüllt. Anfangs schien es wahrscheinlich, dass die starke, immer weiter zunehmende Abweichung der Beobachtungen von den parabolischen Elementen auf einer tatsächlichen Abweichung der Bahn von der Parabel beruhte. Später zeigte sich jedoch, dass eine kleine Korrektur der Elemente völlig ausreichte, um beides in befriedigende Übereinstimmung zu bringen. Da es von Interesse ist zu sehen, wie man die Elemente durch aufeinanderfolgende Änderungen immer besser mit dem Himmel in Übereinstimmung bringen kann, legen wir heute zunächst eine Tabelle vor, in der sämtliche bis zum 11. Oktober gemachten Beobachtungen mit den erstmals verbesserten Elementen von \textsc{Gauß} verglichen werden (Mon. Corresp., Septemberheft, S. 305) [S. 335 d. B.].

\Needspace{41\baselineskip}\SourceLeaf{344}
Vergleich sämtlicher Kometenbeobachtungen mit den parabolischen Elementen von \textsc{Gauß}.

\begin{center}

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.05}

\end{center}

\Needspace{17\baselineskip}\par\indent Herr Professor \textsc{Gauß}, der uns in den letzten Tagen des Septembers und Anfang Oktober das große Vergnügen eines 14-tägigen Aufenthalts auf der hiesigen Sternwarte bereitete, war sehr geneigt, in diesen Abweichungen die Spur einer elliptischen oder hyperbolischen Bahn zu sehen. Er begann schon hier mit einigen Rechnungen zu ihrer Bestimmung, ohne jedoch zu einem bestimmten Ergebnis zu gelangen. Aber schon am zweiten Tag nach seiner Rückkehr nach Göttingen teilte er uns seine interessanten Ergebnisse mit. Wir geben sie hier mit seinen eigenen Worten wieder. „Datiert Göttingen, 14. Oktober. Ich habe meine letzten Rechnungen zum Kometen sofort überprüft und, wie ich zuvor vermutet hatte, darin bald einen Schreibfehler von 10 Minuten entdeckt. Nach dessen Korrektur fiel das Ergebnis ganz anders aus, und zwar zeigte sich,

\begin{center}
\emph{dass noch gar keine sichere Spur einer Elliptizität der Bahn zu bemerken ist.}
\end{center}

\noindent Meine verbesserten parabolischen Elemente lauten wie folgt.

\Needspace{12\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch das Perihel 1811 Sept. 12\\
\quad $5^{\mathrm u}\,32^{\mathrm m}\,46^{\mathrm s}$ M. Z. in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Länge des Perihels & .\;.\;.\;.\;.\;.\;. & $75^{\circ}\,4^{\prime}\,43^{\prime\prime}$\\
Log. des Abstands im Perihel & .\;.\;. & $0.015530$\\
Länge des aufsteigenden Knotens & . & $140^{\circ}\,21^{\prime}\,40^{\prime\prime}$\\
Neigung der Bahn & .\;.\;.\;.\;.\;. & $73\;4\;18$\\
\end{tabular}\end{center}
\noindent Bewegung rückläufig

\Needspace{17\baselineskip}\SourceLeaf{345}
\par\indent Für die auf den Äquator bezogenen Koordinaten finde ich die folgenden Konstanten.

\[
\begin{array}{ll}
x = \dfrac{\alpha.\sin(v+348^{\circ}\,50^{\prime}\,38^{\prime\prime})}{\cos\frac{1}{2}v} & \log \alpha = 9.91435 \\[2ex]
y = \dfrac{\varbeta.\sin(v+171^{\circ}\,56^{\prime}\,51^{\prime\prime})}{\cos\frac{1}{2}v} & \log \varbeta = 9.80148 \\[2ex]
z = \dfrac{\gamma.\sin(v+80^{\circ}\;0^{\prime}\;3^{\prime\prime})}{\cos\frac{1}{2}v} & \log \gamma = 0.01538 \\
\end{array}
\]

\par\indent Diese Elemente sind übrigens nur flüchtig berechnet und ließen sich leicht noch besser an die Beobachtungen anpassen. Ich hielt es aber nicht für der Mühe wert, das schon jetzt zu tun. Sie reichen aus, um die Beobachtungen noch einige Zeit mit ihnen zu vergleichen, und zeigen, dass sich über die Elliptizität der Bahn bisher nichts Sicheres sagen lässt. Ich glaube nicht, dass die Umlaufzeit, wenn die Bahn elliptisch ist, unter 1000 Jahren liegen kann. Ich habe diese Elemente soeben mit Ihren und meinen Beobachtungen verglichen. Das bestätigt, was ich eben gesagt habe.

\Needspace{25\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c|c}
 & \multicolumn{4}{c}{Unterschied}\\
 & \multicolumn{2}{c|}{in Rektaszension} & \multicolumn{2}{c}{in Deklination} \\
1811 & v. L. & G. & v. L. & G. \\\hline
Sept. 4 & --- & $+5^{\prime\prime}$ & --- & $+23^{\prime\prime}$ \\
6 & --- & $-7$ & --- & $+28$ \\
7 & --- & $-58$ & --- & $+61$ \\
9 & --- & $-38$ & --- & $-18$ \\
10 & $-69^{\prime\prime}$ & & $+26^{\prime\prime}$ & \\
11 & $-70$ & & $+39$ & \\
14 & $-12$ & $-9$ & $+26$ & \\
15 & $+5$ & $-17$ & $+7$ & $-18$ \\
16 & $-37$ & $-36$ & $+10$ & $+35$ \\
17 & $-43$ & & $+33$ & \\
18 & $+4$ & & $+16$ & \\
19 & $-27$ & & $+1$ & \\
26 & $-47$ & & $+63$ & \\
30 & --- & $-50$ & $+76$ & \\
Oktober 2 & --- & $-29$ & & $+19$ \\
\end{tabular}
\end{center}

\par\indent Die Elemente ergeben also --- anscheinend während des gesamten Zeitraums dieser Beobachtungen --- um etwa eine halbe Minute zu kleine Rektaszensionen und ungefähr ebenso viel zu große Deklinationen. Dieser Unterschied ließe sich leicht beseitigen, ohne die Parabel zu verlassen und ohne die Übereinstimmung mit den Beobachtungen von \textsc{Zach} zu verschlechtern. \textsc{Olbers} hat mir in einem Brief, den ich hier vorfand, kurz von seiner einfallsreichen Hypothese über den Kometenschweif berichtet. Er nimmt einen Stoff an, der vom Kometen erzeugt und sowohl vom Kometen als auch von der Sonne abgestoßen wird. Der Stoff häuft sich dort an, wo die beiden Abstoßungskräfte eine Art Gleichgewicht halten, und bildet eine Art hohlen parabolischen Konoid. \textsc{Olbers} wird Ihnen darüber ausführlicher schreiben.
\clearpage
%
\pdfbookmark[1]{Komet (November 1811)}{de-comet1811nov}
\clearpage\fancyhead[L]{\small KOMET.}\SourceLeaf{346}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXIV, S. 507\,..\,517, November 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 15. November.\end{flushright}
\par\indent Nach dem, was \textsc{Pingré} aus europäischen und chinesischen Beobachtungen des Kometen von 1301 anführt, \emph{kann dieser Komet mit dem gegenwärtigen nicht identisch sein.} Denn der gegenwärtige Komet kann unmöglich am 16. September bei einer Länge von 110$^{\circ}$ erschienen sein. Ebenso unmöglich ist es, dass er am 30. September bei einer Länge von 231$^{\circ}$ und \emph{nur} 26$^{\circ}$ nördlicher Breite erschienen ist.

\par\indent Teils wegen ungünstigen Wetters, teils wegen anderer Verpflichtungen konnte ich seit meinem letzten Brief nur eine Beobachtung des Kometen machen. Ich teile sie Ihnen hier mit.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\par\indent Ich habe diese Beobachtungen mit meinen letzten parabolischen Elementen verglichen, ebenso wie Herr \textsc{Nicolai} die letzten Beobachtungen von \textsc{Olbers} und die letzten Seeberger Beobachtungen. Es folgen die Ergebnisse.

\Needspace{20\baselineskip}\begin{center}Bremer Beobachtungen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{19\baselineskip}\par\indent Dr. \textsc{Olbers} hat mir die ersten Beobachtungen von Herrn \textsc{Flaugergues} mitgeteilt. Ich füge Herrn \textsc{Nicolai}s Berechnung der Abweichungen von den Elementen bei

\Needspace{15\baselineskip}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\SourceLeaf{347}\par\indent Für die erste Beobachtung von Herrn \textsc{Flaugergues} war in früheren Berichten eine um $10^{\prime}$ größere Rektaszension angegeben. Dann wäre der Unterschied nur $259^{\prime\prime}$. Ich enthalte mich noch eines Urteils über die großen Abweichungen, bis ich einmal Zeit finde, selbst wieder Berechnungen zum Kometen anzustellen. Dazu komme ich derzeit noch nicht.

\clearpage
%
\pdfbookmark[1]{Komet (19. Dezember 1811)}{de-comet1811dec19}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-347-lower}{}\label{native-347-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Heft 201, S. 2001\,..\,2004, 19. Dezember 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In Heft 151 dieser Blätten [S. 337 d. B.] haben wir die ersten hiesigen Beobachtungen des großen diesjährigen Kometen zusammen mit den ersten verbesserten parabolischen Elementen bekannt gegeben. Diese Elemente waren lediglich als vorläufig bezeichnet worden. Sie wichen bald um einige Minuten von den Beobachtungen ab, und Anfang Oktober war der Unterschied bereits auf einen Viertelgrad angewachsen. Eine leichte Verbesserung der parabolischen Elemente genügte jedoch, um diesen Fehler zu beseitigen. Diese zweiten verbesserten Elemente wurden im Oktoberheft der Monatl. Correspondenz [S. 338 d. B.] bekannt gemacht. Anfang November war der Fehler dieser Elemente, deren Berechnung nur einige einzelne Beobachtungen zugrunde gelegen hatten, wieder auf einige Minuten angewachsen. Herr Professor \textsc{Gauß} hielt es daher für interessant, zu untersuchen, inwieweit sich dies schon als Beweis für die Elliptizität der Bahn ansehen ließe. Er ließ die dafür nötigen Rechnungen unter seiner Aufsicht von Herrn \textsc{Nicolai} ausführen. Von dessen hervorragender Geschicklichkeit und Sorgfalt beim astronomischen Rechnen haben wir schon früher in diesen Blättern Beispiele mitgeteilt. Man legte den größten Teil der Beobachtungen zugrunde, die Herr von \textsc{Zach} in der ersten Sichtbarkeitsperiode des Kometen gemacht hatte, sowie eine große Zahl neuerer Beobachtungen, die bis zum 6. November reichten. Aus dem Vergleich dieser Beobachtungen mit den letzten Elementen von Herrn Professor \textsc{Gauß} leitete man vier Normalorte ab. Es zeigte sich, dass sich die neueren Beobachtungen mit einer nur sehr kleinen Korrektur dieser letzten Elemente genau darstellen ließen, während bei den älteren Beobachtungen nur kleine Unterschiede blieben, nämlich $16^{\prime\prime}$ in der Länge und $28^{\prime\prime}$ in der Breite beim ersten Normalort vom 16. April sowie $51^{\prime\prime}$ in der Länge und $120^{\prime\prime}$ in der Breite beim zweiten vom 18. Mai. Zwar ist kaum anzunehmen, dass der letztere Normalort, der Mittelwert aus einer großen Zahl freilich nicht sehr genauer Beobachtungen, tatsächlich um den ganzen Betrag dieses großen Unterschieds fehlerhaft ist. Doch solange ungewiss ist, wie viel davon auf den Normalort selbst entfällt, ist der Unterschied noch zu klein, um darauf eine einigermaßen zuverlässige Bestimmung der Ellipse zu gründen. Herr Professor Gauss hielt es daher für besser, diese Arbeit zu verschieben, bis sich anhand späterer Beobachtungen etwas entscheiden lässt. Auf jeden Fall liegt die Umlaufzeit weit über 1000 Jahren. Die verbesserten parabolischen Elemente nach der Berechnung von Herrn \textsc{Nicolai} lauten wie folgt.

\Needspace{18\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch das Perihel am 12. September 1811\\
\quad $6^{\mathrm u}\;30^{\mathrm m}\;55^{\mathrm s}$ Mittl. Z. in Göttingen\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Logarithmus des kleinsten Abstands &  & $0.0151048$\\
Länge des Perihels & .\;.\;.\;.\;. & $75^{\circ}\;1^{\prime}\;44^{\prime\prime}3$\\
Länge des aufsteigenden Knotens & .\;.\;. & $140\;21\;57.5$\\
\end{tabular}\end{center}
\noindent Beide sind gegenüber den Fixsternen fest und werden vom Äquinoktium des 12. September aus gezählt.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Neigung der Bahn & .\;.\;.\;.\;.\;.\;. & $73^{\circ}\;4^{\prime}\;30^{\prime\prime}9$\\
\end{tabular}\end{center}
\noindent Bewegung rückläufig.

\SourceLeaf{348}
\par\indent Um die Beobachtungen im Januar des nächsten Jahres zu erleichtern, hat Herr \textsc{Nicolai} noch die folgende Ephemeride berechnet. Wir geben sie hier vollständig wieder, auch wenn der Komet schon vorher nicht mehr sichtbar sein wird. \mbox{--- --- ---}

\par\indent Das Vorstehende war bereits für den Druck niedergeschrieben, als Herr Professor \textsc{Gauß} in einem Brief von Herrn von \textsc{Lindenau} erfuhr, dass Herr \textsc{Pons} am 16. November in Marseille einen weiteren neuen Kometen im Eridanus entdeckt hatte. Dem Brief lagen die folgenden Beobachtungen von Herrn von \textsc{Zach} in Marseille bei.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1811 & \shortstack{Mittlere Zeit\\in Marseille} & \shortstack{Rektaszension} & \shortstack{Südliche\\Deklination} \\ \hline
Nov. 17 & $10^{\mathrm u}\;23^{\mathrm m}$ & $67^{\circ}.25^{\prime}$ & $25^{\circ}\,52^{\prime}$ \\
18 & $11\;\;11\;\;17^{\mathrm s}3$ & $67\;\;14\;\;39^{\prime\prime}8$ & $25\;\;24\;\;\;8^{\prime\prime}6$ \\
19 & $\;9\;\;59\;\;32.8$ & $67\;\;\;4\;\;59.6$ & $24\;\;54\;\;\;8.5$ \\
20 & $10\;\;\;8\;\;37.7$ & $.66\;\;56\;\;\;8.2$ & $24\;\;18\;\;\;9.2$ \\
21 & $10\;\;14\;\;45.5$ & $66\;\;46\;\;53.0$ & $23\;\;41\;\;47.8$ \\
\end{tabular}
\end{center}

\Needspace{22\baselineskip}\par\indent Gleich am Abend des 9. Dezember, an dem diese Nachricht eingegangen war, begünstigte ein sehr klarer Himmel die Suche nach dem Kometen an der hiesigen Sternwarte. Herr Professor \textsc{Harding} sichtete ihn sofort mit einem Kometensucher in der Nähe eines Sterns siebter Größe. Herr Professor \textsc{Gauß} verglich den Kometen mehrmals mit diesem Stern am Kreismikrometer. Die scheinbare Position des Sterns wurde aus der \emph{Histoire céleste} zu $64^{\circ}\,11^{\prime}\,23^{\prime\prime}1$ Rektaszension und $10^{\circ}\,22^{\prime}\,2^{\prime\prime}5$ südlicher Deklination bestimmt. Daraus ergab sich die folgende Position des Kometen.

\Needspace{9\baselineskip}
\begin{quote}\raggedright 1811, 9. Dez. $10^{\mathrm u}\;6^{\mathrm m}\;52^{\mathrm s}$ Rektasz. $63^{\circ}\;49^{\prime}\;41^{\prime\prime}4$, südliche Deklination $10^{\circ}\;21^{\prime}\;55^{\prime\prime}5$\par\medskip Am 11. Dez. um $10^{\mathrm u}\;34^{\mathrm m}\;1^{\mathrm s}$ M. Z. ergab sich eine Rektasz. von $63^{\circ}\;33^{\prime}\;20^{\prime\prime}5$ und eine südl. Dekl. von $8^{\circ}\;39^{\prime}\;54^{\prime\prime}7$\end{quote}

\par\indent Dieser neue Komet ist bisher übrigens sehr klein und lichtschwach, etwa so hell wie ein Stern achter Größe. Er scheint sich jedoch der Erde zu nähern, da sich seine Bewegung beschleunigt. Weil er einen deutlicheren Mittelpunkt als der große Komet zeigt, lässt er sich am Kreismikrometer auch besser beobachten.

\par\indent Am 12. Dezember.

\clearpage
%
\pdfbookmark[1]{Komet (Dezember 1811, Monatliche Correspondenz)}{de-comet1811decmc}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-348-lower}{}\label{native-348-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXIV, S. 595\,..\,598, Dezember 1811.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In Göttingen fanden die Herren \textsc{Gauß} und \textsc{Harding} den Kometen gleich am Abend des 9. Dezember, an dem mein Brief dort eingegangen war. Am Kreismikrometer machte \textsc{Gauß} die folgenden Beobachtungen.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\SourceLeaf{349}
\par\indent „Hier, schrieb uns \textsc{Gauß} aus Göttingen am 15. Dez. 1811, sind auch meine vorläufigen Elemente. Sie sind freilich nur als Annäherung anzusehen, zeigen aber doch, dass der Komet ein \emph{neuer} ist und an Helligkeit nicht mehr zunehmen wird.

\Needspace{16\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}
\noindent Bewegung rechtläufig

\par\indent „Der Komet kann noch \emph{sehr} lange sichtbar sein, wenn seine Helligkeit es zulässt. Für den 31. Januar 1812, $10^{\mathrm u}$, finde ich Rektasz. $67\frac{1}{2}^{\circ}$, Dekl. $25\frac{1}{2}^{\circ}$ nördlich, Helligkeit 0.178.

\begin{center}
%
\end{center}

\Needspace{20\baselineskip}\par\indent Herr \textsc{Gerling} verglich alle seither bekannt gewordenen Beobachtungen mit diesen Elementen und erhielt die folgenden Ergebnisse.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Um die künftigen Beobachtungen des Kometen zu erleichtern, berechnete Herr \textsc{Nicolai} aus den obigen Elementen die folgende Ephemeride.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Danach nimmt die Helligkeit des Kometen schon wieder sehr merklich ab. Da das Mondlicht seine Sichtbarkeit nun eine Zeit lang beeinträchtigen wird, bleibt es wohl noch zweifelhaft, ob sich eine weitere Reihe guter Beobachtungen dieses Kometen gewinnen lässt. Doch die schöne Übereinstimmung mit allen Beobachtungen zeigt, dass die obigen Elemente seinen Lauf schon jetzt mit sehr guter Annäherung bestimmen, sodass unsere Nachkommen ihn bei einem späteren Wiedererscheinen ohne Mühe wiedererkennen können.
\clearpage
%
\pdfbookmark[1]{Komet (Januar 1812, Monatliche Correspondenz)}{de-comet1812janmc}
\clearpage\fancyhead[L]{\small KOMET.}\SourceLeaf{350}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXV, S. 94..97, Januar 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent [Der Inhalt dieser Briefe ist bis auf den letzten Absatz auch im Artikel vom 25. Januar 1812 der Gött. gel. Anz. wiedergegeben. Hier steht jedoch als Zeitpunkt des Periheldurchgangs .\;.\;.\;.\;. 1811 Nov. 11,392108, Meridian von Göttingen.]

\par\indent Herr \textsc{Wachter} hat vor Kurzem ebenfalls die Bedeckung von $\lambda$ Aquarii berechnet und die folgenden verbesserten Konjunktionszeiten gefunden.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc}
Göttingen & $10^{\text{u}}$ & $22^{\text{m}}$ & $29^{\text{s}}69$ \\
Mannheim & 10 & 16 & 38.01 \\
Cronach & 10 & 28 & 3.50 \\
\end{tabular}
\end{center}

\noindent Die ersten beiden stimmen gut mit Ihren Ergebnissen überein, bei der letzten gibt es aber einen Unterschied von 10 Sekunden. Da er die Rechnung zweimal mit zwei verschiedenen Methoden durchgeführt hat, finden Sie es vielleicht der Mühe wert, Ihre letzte Rechnung noch einmal zu prüfen.
\clearpage
%
\pdfbookmark[1]{Komet (25. Januar 1812)}{de-comet1812jan25}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-350-lower}{}\label{native-350-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Heft 15, S. 147..149, 25. Januar 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Seit den ersten in diesen Blättern (Heft~201 des Vorjahres [S.~342 dieses Bandes]) angekündigten Beobachtungen des \emph{neuen} Kometen hat das seit mehr als einem Monat ungewöhnlich ungünstige Wetter nur drei weitere Beobachtungen an der hiesigen Sternwarte zugelassen. Wir teilen sie zusammen mit den ersten Beobachtungen mit, deren Reduktion etwas verbessert wurde.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
 & \shortstack{Mittlere\\Zeit} & \shortstack{Rektaszension} & Deklination \\
\hline
1811 Dez. 9 & $10^{\text{u}}6^{\text{m}}52^{\text{s}}$ & $63^{\circ}49^{\prime}41^{\prime\prime}4$ & $10^{\circ}21^{\prime}55^{\prime\prime}5$ S. \\
11 & $10\;\;34\;\;1$ & $63\;\;33\;\;18.0$ & $8\;\;39\;\;46.4$ \\
12 & $8\;\;5\;\;52$ & $63\;\;26\;\;25.3$ & $7\;\;54\;\;25.9$ \\
1812 Januar 3 & $7\;\;1\;\;30$ & $62\;\;37\;\;6.4$ & $9\;\;47\;\;14.7$ N. \\
4 & $6\;\;53\;\;59$ & $62\;\;40\;\;38.6$ & $10\;\;29\;\;57.8$ \\
\end{tabular}
\end{center}

\noindent Schon am 13. Dezember hatte Herr Professor \textsc{Gauß} aus seinen ersten Beobachtungen und denen des Herrn von \textsc{Zach}, die wir ebenfalls dort mitgeteilt haben, vorläufige parabolische Elemente berechnet. Sie sind im Westphälischen Moniteur, Nr.~301, und im Dezemberheft der Monatlichen Correspondenz abgedruckt. Natürlich konnten diese auf so dürftige Daten gestützten Elemente nur Näherungen sein, doch betrug ihre Abweichung von der Beobachtung am 3. Januar noch immer nur 8 Minuten. Nachdem Herr Professor \textsc{Gauß} seine Beobachtung vom 4. Januar gemacht hatte, übertrug er Herrn \textsc{Nicolai} die Verbesserung der parabolischen Elemente. Dieser führte die Arbeit mit größter Sorgfalt und mit bestem Erfolg aus. Die\SourceLeaf{351} folgenden verbesserten Elemente hat dieser geschickte Rechner ermittelt. Sie werden sich gewiss nur noch geringfügig verbessern lassen.

\Needspace{15\baselineskip}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Zeit des Periheldurchgangs 1811 Nov. 11\\
\quad $9^{\mathrm u}\;24^{\mathrm m}\;38^{\mathrm s}$ Meridian von Göttingen.\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llr}
Abstand im Perihel & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $1.589198$\\
Länge des Perihels & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $47^{\circ}\;39^{\prime}\;36^{\prime\prime}1$\\
Länge des aufsteigenden Knotens & .\;.\;.\;.\;.\;.\;.\;.\;. & $92\;53\;44.2$\\
Neigung der Bahn & .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;. & $31\;32\;38.7$\\
\end{tabular}\end{center}
\noindent Rechtläufige Bewegung.

\par\indent Die Konstanten, mit denen nach der Methode von Herrn Professor \textsc{Gauß} die Koordinaten des Kometen in Bezug auf den Äquator berechnet werden, sind die folgenden.

\Needspace{13\baselineskip}
\[
\begin{aligned}
x\cos\tfrac{1}{2}\upsilon^2&=\alpha\sin(\upsilon+138^{\circ}\;9^{\prime}\;39^{\prime\prime}6)\\
y\cos\tfrac{1}{2}\upsilon^2&=\varbeta\sin(\upsilon+59\;53\;53.5)\\
z\cos\tfrac{1}{2}\upsilon^2&=\gamma\sin(\upsilon+355\;26\;5.4)\\
\log\alpha&=0.1319477\\
\log\varbeta&=0.1784770\\
\log\gamma&=9.9865984
\end{aligned}
\]

\Needspace{35\baselineskip}\par\indent Außer den oben angeführten Beobachtungen erhielt Herr Professor \textsc{Gauß} noch einige Beobachtungen von Herrn von \textsc{Lindenau} an der Seeberger Sternwarte, von Herrn Dr. \textsc{Olbers} in Bremen und von Herrn \textsc{Burckhardt} in Paris. Burckhardts Beobachtungen sind Meridianbeobachtungen. Mit all diesen Beobachtungen verglich Herr \textsc{Nicolai} seine Elemente und erhielt die folgende schöne Übereinstimmung, die kaum noch etwas zu wünschen übrig lässt.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|l}
 & \multicolumn{2}{c|}{Unterschied} & \\
 & \shortstack{in Rektaszension} & \shortstack{in Deklination} & Beobachter \\
\hline
1811 Nov. 18 & $-12^{\prime\prime}4$ & $-138^{\prime\prime}4$ & v. Zach \\
19 & $+34.7$ & $+19.5$ & v. Zach \\
20 & $-11.9$ & $-5.5$ & v. Zach \\
21 & $-45.0$ & $+4.9$ & v. Zach \\
Dez. 8 & $+9.7$ & .\;.\;.\;. & v. Lindenau \\
9 & $+1.0$ & $-51.4$ & Olbers \\
9 & $+4.9$ & $+22.6$ & v. Lindenau \\
9 & $-5.0$ & $+3.4$ & Gauss \\
11 & $+2.9$ & $-32.7$ & Gauss \\
12 & $+8.5$ & $-27.6$ & Gauss \\
14 & $+23.5$ & $-34.4$ & Olbers \\
14 & $+18.9$ & $-6.7$ & Burckhardt \\
16 & $+28.7$ & $-18.1$ & Olbers \\
22 & $+20.8$ & $+2.4$ & Burckhardt \\
25 & $+25.1$ & $-3.1$ & Burckhardt \\
1812 Jan. 3 & $+2.7$ & $-21.1$ & Olbers \\
3 & $-5.5$ & $+12.9$ & Gauss \\
4 & $+2.8$ & $-12.7$ & Gauss \\
6 & $-35.6$ & $-1.5$ & Olbers \\
\end{tabular}
\end{center}

\par\indent Seit den ersten hiesigen Beobachtungen, bei denen seine Helligkeit am größten und ungefähr $= 0.7$ war, ist der Komet merklich lichtschwächer geworden. Doch ließ er sich am 3. und 4. Januar noch ebenso gut wie zuvor beobachten. Er würde noch sehr lange sichtbar bleiben, wenn nicht zu befürchten\SourceLeaf{352} wäre, dass ihn sein immer schwächer werdendes Licht wohl schon im Februar unseren Blicken entziehen wird. Inzwischen werden die Beobachtungen durch die folgende Ephemeride sehr erleichtert, die ebenfalls Herr \textsc{Nicolai} berechnet hat. Ihr zufolge wird der Komet, nachdem er bereits mitten durch die Hyaden gezogen ist, aus dem Stier in den Fuhrmann treten und dort wahrscheinlich unsichtbar werden.
\clearpage
%
\pdfbookmark[1]{Komet (Brief vom 1. März 1812)}{de-comet1812march1}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-352-lower}{}\label{native-352-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXV, S. 206\;..\;207, Februar 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, den 1. März.\end{flushright}
\par\indent Das schlechte Wetter und das Mondlicht haben mir seit dem 4. Januar nur eine Beobachtung des Kometen ermöglicht. Dabei ist auch noch die Deklination unsicher. Ich habe jetzt nur noch wenig Hoffnung, ihn in den nächsten Tagen noch einmal zu beobachten, da das Wetter weiterhin ganz ungünstig ist und der Komet schon sehr lichtschwach geworden sein muss.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\begin{tabular}{l|c|c}
 & Rektasz. & Dekl. \\
\hline
1812 Febr. 2 \quad $11^{\mathrm{u}}51^{\mathrm{m}}52^{\mathrm{s}}$ M.\,Z. & $68^{\circ}9^{\prime}17^{\prime\prime}9$ & $26^{\circ}1^{\prime}34^{\prime\prime}$ N. \\
\end{tabular}
\end{center}

\Needspace{24\baselineskip}\par\indent Ich kann die folgenden Sternbedeckungen mitteilen.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{1.8pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrrllll}
1812 Febr. 1 & $12^{\mathrm u}$ & $21^{\mathrm m}$ & $26^{\mathrm s}7$ & M.\,Z. & Eintritt & $\eta$ Virginis & Gauss\\
19 & $7$ & $22$ & $15.0$ &  & Austritt & $\gamma$ Tauri & Gerling\\
19 & $9$ & $56$ & $3.4$ &  & Eintr. & 71 Tauri & —\\
 &  &  & $3.8$ &  & — & — & Harding\\
 &  &  & $3.9$ &  & — & — & Gauss\\
19 & $10$ & $58$ & $56.9$ &  & Eintr. & $\theta^1$ Tauri & Harding\\
 &  &  & $57.4$ &  & — & — & Gauss\\
 &  &  & $57.9$ &  & — & — & Gerling\\
 & $11$ & $55$ & $34.6$ &  & Austr. & $\theta^1$ Tauri & Gauss\\
 &  &  & $38.6$ &  & — & — & Harding\\
19 & $10$ & $58$ & $12.0$ &  & Eintr. & $\theta^2$ Tauri & Gauss und Harding zugleich\\
 & $11$ & $59$ & $6.6$ &  & Austr. & $\theta^2$ Tauri & Gauss\\
 &  &  & $8.6$ &  & — & — & Harding\\
19 & $12$ & $3$ & $39.5$ &  & Eintr. & 160 Mayer & —\\
19 &  &  & $40.0$ &  & — & — & Gauss\\
19 & $12$ & $26$ & $27.0$ &  & Eintr. & 162 Mayer & Harding\\
 &  &  & $27.5$ &  & — & — & Gauss\\
\end{tabular}\end{center}

\par\indent Professor \textsc{Harding} beobachtete mit einem schwächeren Instrument als ich. Daher beobachtete er die Eintritte etwas früher und die Austritte später als ich. Nur bei 162 \textsc{Mayer} ist die Beobachtung von Professor \textsc{Harding} meiner vorzuziehen, da ich zufällig im Augenblick der Beobachtung etwas gestört wurde.
\Needspace{10\baselineskip}\SourceLeaf{353}\par\indent Noch einige \emph{Eintritte} am 20. Februar.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rrrrlll}
1812 Febr. 20 & $11^{\mathrm u}$ & $7^{\mathrm m}$ & $46^{\mathrm s}8$ & M.\,Z. & 111 Tauri & Gerling\\
— & $11$ & $36$ & $54.0$ &  & Anonyma & Harding\\
— & $13$ & $0$ & $25.0$ &  & 117 Tauri & Gerling\\
— &  &  & $25.1$ &  & —\quad — & Harding\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Beobachtung (7. März 1812)}{de-observation1812march7}
\clearpage\fancyhead[L]{\small BEOBACHTUNG.}\hypertarget{native-353-lower}{}\label{native-353-lower}
\begin{center}\textbf{BEOBACHTUNG.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Heft 38, S. 369\;..\;370, 7. März 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Eine so seltene Beobachtung wie die von \emph{neun} Sternbedeckungen an zwei Abenden verdient es wohl, in diesen Blättern festgehalten zu werden.

\Needspace{27\baselineskip}\par\indent Am 19. Februar dieses Jahres wurden an der hiesigen Sternwarte die folgenden sechs Sternbedeckungen beobachtet.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrll}
$\gamma$ Tauri, Austritt & $7^{\mathrm u}$ & $22^{\mathrm m}$ & $15^{\mathrm s}0$ & m.\,Z. & Hr. Gerling\\
71 Tauri, Eintritt & $9$ & $56$ & $3.8$ & — & Prof. Harding\\
 & $9$ & $56$ & $3.9$ & — & Prof. Gauss\\
 & $9$ & $56$ & $3.4$ & — & Hr. Gerling\\
$\theta^1$ Tauri, Eintritt & $10$ & $58$ & $56.9$ & — & Prof. Harding\\
 & $10$ & $58$ & $57.4$ & — & Prof. Gauss\\
 & $10$ & $58$ & $57.9$ & — & Hr. Gerling\\
Austritt & $11$ & $55$ & $34.6$ & — & Prof. Gauss\\
 & $11$ & $55$ & $38.6$ & — & Prof. Harding\\
$\theta^2$ Tauri, Eintritt & $10$ & $58$ & $12.0$ & — & Prof. Gauss und Harding zugleich\\
Austritt & $11$ & $59$ & $6.6$ & — & Prof. Gauss\\
 & $11$ & $59$ & $8.6$ & — & Prof. Harding\\
16c Mayer, Eintritt & $12$ & $3$ & $39.5$ & — & Prof. Harding\\
160 Mayer, Eintritt & $12$ & $3$ & $40.0$ & — & Prof. Gauss\\
162 Mayer, Eintritt & $12$ & $26$ & $27.0$ & — & Prof. Gauss\\
 & $12$ & $26$ & $27.5$ & — & Harding\\
\end{tabular}\end{center}

\par\indent Professor \textsc{Gauß} beobachtete mit dem 10-füßigen \textsc{Herschel}-Teleskop, Professor \textsc{Harding} mit einem 5-füßigen Teleskop und Herr Gerling mit dem 5-füßigen Dollond.

\Needspace{13\baselineskip}\par\indent Am 20. Februar wurden noch die folgenden 3 Bedeckungen beobachtet. Dabei benutzte Herr Professor \textsc{Harding} das 5-füßige und Herr \textsc{Gerling} das 10-füßige Teleskop.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lrrrll}
111 Tauri, Eintritt & $11^{\mathrm u}$ & $7^{\mathrm m}$ & $46^{\mathrm s}8$ & m.\,Z. & Hr. Gerling\\
Anonyma, Eintritt & $11$ & $36$ & $54.0$ & — & Prof. Harding\\
117 Tauri, Eintritt & $13$ & $0$ & $25.0$ & — & Hr. Gerling\\
 & $13$ & $0$ & $25.1$ & — & Prof. Harding\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Pallas (Brief vom 15. April 1812)}{de-pallas1812apr15}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\GaussNewcommand{\JupiterSymbol}{\Jupiter}
\clearpage\fancyhead[L]{\small PALLAS.}\SourceLeaf{354}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXV, S. 389, April 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, den 15. April 1812.\end{flushright}
\par\indent Mit großer Ungeduld erwartete ich dieses Jahr die Wiederkehr der Pallas. Ich wollte sehen, ob sich die Störungsrechnungen diesmal ebenso schön bestätigen würden wie im vorigen Jahr. Mondlicht und schlechtes Wetter ließen mich Pallas aber erst am 4. April sehen. An diesem Abend war es nur kurze Zeit klar, und ich bekam Pallas nur zu Gesicht. Erst am 9. April gelang mir eine Beobachtung, bei der die Deklination allerdings nur geschätzt wurde.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
1812 April 9\quad $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ Rektasz. $\Pallas\;269^{\circ}\;6^{\prime}\;6^{\prime\prime}7$.\quad Dekl. $16^{\circ}\;38^{\prime}$
\end{tabular}\end{center}

\par\indent Diese Beobachtung zeigt wenigstens, dass die von Herrn \textsc{Nicolai} berechnete Ephemeride vollkommen zutrifft. Es ist sehr zu wünschen, dass man die Opposition am 10. Juni nicht versäumt. Wegen der Lichtschwäche des Planeten wird die Beobachtung mit festen Instrumenten jedoch schwierig sein. Jetzt hat er nur die 11. Größe.

\par\indent Die erste Berechnung der periodischen und säkularen Störungen durch Jupiter habe ich jetzt ganz abgeschlossen. Die Zahl aller entwickelten Gleichungen liegt bei knapp 400. Die größte, die von $5\,\Jupiter-2\,\Pallas$ abhängt, beträgt ungefähr 56 Minuten. Einen einzigen Ort der Pallas zu berechnen, kostet mehrere Tage Arbeit. Einige Ergebnisse dieser Arbeit sind von großem Interesse.

\par\indent Von der gestrigen Bedeckung von $\alpha$ Tauri war hier wegen des bedeckten Himmels nichts zu sehen.
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (25. April 1812)}{de-pallas1812apr25}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-354-lower}{}\label{native-354-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Heft 67, S. 657\;..\;660, 25. April 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In diesen Blättern haben wir schon einige Male von der Arbeit des Professors \textsc{Gauß} über die Störungen der Pallas berichtet (siehe die Hefte~8 und 130 des Vorjahres [S.~322 und 327 dieses Bandes]). Die dort angedeuteten Ergebnisse dieser Untersuchungen haben nun erneut eine schöne Bestätigung gefunden. Am 4. April erlaubte das Wetter zum ersten Mal in diesem Jahr, den Planeten aufzusuchen. Genau an der Stelle, die die von Herrn \textsc{Nicolai} nach der Störungstheorie berechnete Ephemeride angab, war ein Sternchen elfter Größe sichtbar. Am 9. April hatte es diese Stelle verlassen und sich wie erwartet weiterbewegt. Ein paar Vergleiche mit 93 Herculis ergaben die folgende Stellung, wobei die Deklination allerdings nur geschätzt ist.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
April 9. $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ M. Z.\\
Rektaszension der Pallas $269^{\circ}\;6^{\prime}\;6^{\prime\prime}7$\\
Nördliche Deklination $16\;38$
\end{tabular}\end{center}
\SourceLeaf{355}\Needspace{13\baselineskip}\par\indent Demnach stimmt die Stellung des Planeten vollkommen mit jener Ephemeride überein. Gleich darauf erfuhr Professor \textsc{Gauß} von Herrn Dr. \textsc{Olbers}, den er gebeten hatte, den Planeten aufzusuchen, dass ihm das schon am 3. April gelungen war. Die beiden folgenden Bremer Beobachtungen stimmen ebenfalls aufs Genaueste mit der Ephemeride von Herrn \textsc{Nicolai} überein.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
Mittlere Zeit & \shortstack{Rektaszension} & \shortstack{Nördliche\\Deklination} \\
\hline
April 3 \quad $11^{\mathrm u}\;26^{\mathrm m}\;44^{\mathrm s}$ & $268^{\circ}\;42^{\prime}\;23^{\prime\prime}1$ & $15^{\circ}\;25^{\prime}\;4^{\prime\prime}9$ \\
\phantom{April} 4 \qquad\quad $12\;2\;33$ & $268\;47\;12.5$ & $15\;37\;41.1$ \\
\end{tabular}
\end{center}

\par\indent Wir beeilen uns, diese Stellungen bekannt zu machen. Der Planet ist wegen seiner Lichtschwäche in diesem Jahr äußerst schwer zu beobachten. Wir bitten alle Astronomen dringend, ihn besonders um die Zeit der Opposition (10. Juni) sorgfältig zu beobachten.

\par\indent Auch die \emph{erste vorläufige} Berechnung der \emph{allgemeinen} Theorie der Pallasstörungen hat Professor \textsc{Gauß} vor Kurzem vollendet. Die Zahl aller periodischen Gleichungen, die aus der Einwirkung Jupiters folgen und noch merklich sind, erreicht \emph{Vier hundert}. Unter den sehr bemerkenswerten Ergebnissen, die sich schon daraus ableiten lassen, ist eines von ganz besonderem Interesse. Aus bestimmten Gründen halten wir es hier in der folgenden Chiffre fest. Den Schlüssel dazu werden wir zu gegebener Zeit mitteilen.

\begin{center}
1111000100101001
\end{center}

\par\indent Bei dieser Gelegenheit fügen wir noch zwei weitere interessante astronomische Mitteilungen aus einem Brief von Herrn Professor \textsc{Bessel} in Königsberg an Professor \textsc{Gauß} vom 26. März bei.

\par\indent Bekanntlich hat schon \textsc{Herschel} die Auffassung vertreten, dass die Sterne, die uns als Doppelsterne erscheinen, nicht zufällig mit uns auf einer geraden Linie liegen, sondern sich tatsächlich nahe beieinander befinden und jedes Paar ein eigenes System bildet. Gegen \emph{die Gründe}, aus denen dieser berühmte Beobachter den Schluss zog, bestehen zwar noch erhebliche Einwände, doch andere Beobachtungen sprechen sehr stark für die Auffassung selbst. Aus Gründen der Wahrscheinlichkeitsrechnung ist es nämlich höchst unwahrscheinlich, dass \emph{der Zufall} unter den Sternen bis zu einer gewissen Ordnung auch nur ein einziges Doppelsternpaar gebildet haben sollte, geschweige denn so viele, wie sich tatsächlich am Himmel finden. Nun hat diese Auffassung durch eine sehr interessante Bemerkung von Herrn Professor \textsc{Bessel} eine sehr einleuchtende Bestätigung erhalten. Bei seiner wichtigen Bearbeitung der Beobachtungen \textsc{Bradley}s, mit der er sich schon seit mehreren Jahren beschäftigt, hat er mehrere Fixsterne mit sehr starker Eigenbewegung erkannt. Am bemerkenswertesten darunter ist der Doppelstern 61 Cygni, dessen Eigenbewegung die stärkste aller bekannten Eigenbewegungen ist. Beide Sterne haben diese Bewegung gemeinsam. Sie ist auf den Herkules gerichtet. Auch alle starken Eigenbewegungen folgen dieser Richtung sehr genau. Für 1755 findet Herr \textsc{Bessel} aus \textsc{Bradley}s Beobachtungen die folgenden Werte.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & \shortstack{Rektaszension} & \shortstack{Nördliche\\Deklination} \\
\hline
61 Cygni & $313^{\circ}\;59^{\prime}\;11^{\prime\prime}3$ & $37^{\circ}\;33^{\prime}\;29^{\prime\prime}7$ \\
Sequens & $313\;59\;25.7$ & $47\;33\;45.7$ \\
\end{tabular}
\end{center}

\par\indent Die Angabe \textsc{Piazzi}s konnte nicht verwendet werden, weil das Beobachtungsjahr unbekannt ist. Zwei Beobachtungen in der \emph{Histoire céleste} liefern jedoch die jährliche Bewegung des Hauptsterns

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
$+5^{\prime\prime}250$ in Rektaszension;\\$+2^{\prime\prime}321$ in Deklination.
\end{tabular}\end{center}
\SourceLeaf{356}\noindent Könnte man die jährliche Parallaxe dieses Doppelsterns durch Beobachtungen bestimmen, so ließe sich künftig, sobald die Bewegung der beiden Sterne um ihren gemeinsamen Schwerpunkt bekannt ist, daraus das Verhältnis der Summe ihrer Massen zur Masse unserer Sonne ableiten. Daran sieht man, wie sehr dieser bemerkenswerte Stern die größte Aufmerksamkeit der Astronomen verdient.

\Needspace{25\baselineskip}\par\indent Eine zweite Mitteilung von Herrn Professor \textsc{Bessel} betrifft den großen Kometen des Vorjahres. Schon vor acht Monaten (siehe unsere Gelehrten Anzeigen vom Vorjahr, S.~1293 [S.~329 dieses Bandes]) bemerkten wir, dass Hoffnung bestehe, diesen Kometen im April und in den folgenden Monaten im Wassermann ein drittes Mal wiederzufinden. Es gibt noch keinen Grund, diese Hoffnung aufzugeben. Sofern seine Helligkeit sich nicht durch physische Ursachen ändert, wird der Komet noch ein Fünftel des Lichts haben, das er Anfang Januar hatte, als man ihn noch mit bloßem Auge erkannte. Die folgende kleine Ephemeride, die Herr Professor \textsc{Bessel} berechnet hat, wird bei der Suche gute Dienste leisten.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
\shortstack{Mittlere Pariser Zeit\\$1812\;16^{\mathrm u}$} & \shortstack{Rektasz.} & \shortstack{Südliche\\Dekl.} & Helligkeit \\
\hline
April 12 & $335^{\circ}\;44^{\prime}$ & $6^{\circ}\;52^{\prime}$ & 0.0068 \\
16 & $336\;14$ & $7\;6$ & 0.0067 \\
20 & $336\;42$ & $7\;21$ & 0.0065 \\
24 & $337\;6$ & $7\;37$ & 0.0064 \\
28 & $337\;28$ & $7\;55$ & 0.0063 \\
Mai\ \ 2 & $337\;46$ & $8\;14$ & 0.0062 \\
6 & $338\;1$ & $8\;35$ & 0.0061 \\
10 & $338\;12$ & $8\;57$ & 0.0061 \\
14 & $338\;20$ & $9\;21\tfrac{1}{2}$ & 0.0060 \\
18 & $338\;23$ & $9\;48$ & 0.0060 \\
22 & $338\;23$ & $10\;16$ & 0.0059 \\
26 & $338\;18$ & $10\;46$ & 0.0059 \\
30 & $338\;10$ & $11\;19$ & 0.0058 \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Gauss an Bode (5. Mai 1812)}{de-bode1812may5}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage\fancyhead[L]{\small GAUSS AN BODE.}\hypertarget{native-356-lower}{}\label{native-356-lower}
\begin{center}\textbf{GAUSS AN BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1815. Seite 190\qquad194. Berlin 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 5. Mai 1812.\end{flushright}
\par\indent Ich möchte von Ihnen, wie im vergangenen Jahr, auch in diesem Jahr einige Beobachtungen der Pallas um die Zeit der Opposition (10. Juni) erhalten. Deshalb mache ich Sie besonders darauf aufmerksam und teile Ihnen mit, was ich bisher dazu beobachtet habe. Am 4. April habe ich diesen Planeten zum ersten Mal wieder gesehen, aber erst am 9. beobachtet. Die gestrige Beobachtung war ebenso wie die vom 9. April für die Bestimmung der Deklination ungünstig, daher lasse ich diese ganz weg. Der Planet ist kaum heller als ein Stern 10. Größe.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & Rektasz. $\Pallas$ & Nördl. Dekl. \\
\hline
April\ \ 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $169^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & \\
Mai\ \ 2 & $10\;36\;6$ & $268\;42\;5.3$ & $21^{\circ}\;4^{\prime}\;37^{\prime\prime}7$ \\
4 & $10\;24\;16$ & $268\;32\;27.4$ & \\
\end{tabular}
\end{center}
\SourceLeaf{357}\par\indent Herr \textsc{Nicolai} findet beim Vergleich mit den Elementen, nach denen er seine Ephemeride berechnet hat, folgende Unterschiede:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & Rektasz. & Dekl. \\
\hline
April\ \ 9 & $+30^{\prime\prime}6$ & \\
Mai\ \ 2 & $+57.6$ & $-5^{\prime\prime}4$ \\
4 & $+49.4$ & \\
\end{tabular}
\end{center}

\par\indent Ich halte meine Beobachtungen für gut. Verglichen wurde mit 93, 96, 95 im Herkules nach \textsc{Piazzi}s Katalog. Ich neige dazu, den Unterschied in der Rektaszension den Störungen durch Saturn und Mars zuzuschreiben. Sie sind in meinen Rechnungen bisher unberücksichtigt geblieben, doch ich werde sie bald ebenfalls berechnen. Die Zahl aller von mir berechneten periodischen Störungen durch Jupiter beläuft sich auf 400, wobei alle unter $1^{\prime\prime}$ weggelassen sind. Dabei haben sich mehrere bemerkenswerte Ergebnisse gezeigt, die ich aber vorerst noch zurückhalten muss. Denn meine ganze Rechnung kann nur als vorläufig gelten und muss noch einmal in größerem Umfang wiederholt werden.

\par\indent Von den anderen neuen Planeten habe ich noch keinen beobachtet. Ich habe gestern Abend nur die Gegend, in der Juno steht, ins Fernrohr genommen. Sie stand sehr tief, und die kleinen Sterne waren noch schlecht zu sehen. Es schien mir, als sei die Stelle, an der Juno nach der Ephemeride stehen sollte, leer. Bei einer um etwa $25^{\prime}$ kleineren Rektaszension stand dagegen ein Stern 9. bis 10. Größe, der vielleicht Juno war. Das sei nur als vorläufige Notiz mitgeteilt. Bald wird sich das genauer bestimmen lassen.

\par\indent Bei dieser Gelegenheit teile ich Ihnen noch einige andere astronomische Beobachtungen mit. — Vom Erscheinen des zweiten Kometen erfuhr ich am 9. Dezember des vergangenen Jahres durch Herrn von \textsc{Lindenau}, und ich fand ihn gleich am selben Tag. Hier sind meine sämtlichen Beobachtungen dieses Kometen. Ich halte sie alle für gut, mit Ausnahme der letzten Deklination, die etwas weniger zuverlässig ist.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{15\baselineskip}\par\indent Gleich nach meiner Beobachtung vom 12. Dezember berechnete ich die parabolischen Elemente. Ich lasse sie hier jedoch weg und gebe stattdessen die von Herrn \textsc{Nicolai} verbesserten Elemente an, die dieser sehr geschickte Rechner gleich nach meiner Beobachtung vom 4. Januar ermittelt hat.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{10\baselineskip}\par\indent Der Vergleich dieser Elemente mit meinen Beobachtungen ergab nach Herrn \textsc{Nicolai}s Rechnung folgende Ergebnisse.
\SourceLeaf{358}\begin{center}
Differenz
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Herr \textsc{Nicolai} will seine Elemente demnächst anhand der letzten im Februar gemachten Beobachtungen noch einmal verbessern.

\Needspace{30\baselineskip}\par\indent Hier noch einige Beobachtungen von Sternbedeckungen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Die Bedeckung von $\eta\;\Virgo$ am 23. April fand hier in Göttingen gar nicht statt.

\par\indent Ich habe noch eine Beobachtung der Bedeckung von $\lambda\;\Aquarius$ vom 2. September 1811 nachzutragen. Herr Oberst von \textsc{Tischleder} hat sie mir mit dem Auftrag zugesandt, sie Ihnen mitzuteilen.

\par\indent Festung Rosenberg oberhalb von Cronach: Eintritt von $\lambda$ Aquarii, 1811 Sept. 2, $10^{\mathrm u}$ $25^{\mathrm m}$ $5^{\mathrm s}4$ mittlere Zeit.

\par\indent Herr \textsc{Wachter} hat daraus und aus den Beobachtungen in Göttingen und Mannheim folgende Konjunktionszeiten berechnet: Mannheim $10^{\mathrm u}$ $16^{\mathrm m}$ $38^{\mathrm s}01$, Göttingen $10^{\mathrm u}$ $22^{\mathrm m}$ $29^{\mathrm s}69$, Cronach $10^{\mathrm u}$ $28^{\mathrm m}$ $3^{\mathrm s}50$.

\par\indent Die Länge von Cronach ergibt sich also aus dem Vergleich mit

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll}
Göttingen & $35^{\mathrm m}$ $55^{\mathrm s}81$ \\
Mannheim & 35 \quad $57.49$ \\
im Mittel & 35 \quad $56.65$ oder in Graden $28^{\circ}$ $59^{\prime}$ $10^{\prime\prime}$ \\
\end{tabular}
\end{center}
\SourceLeaf{359}\par\indent Der Oberst gibt die Polhöhe an mit $=50^{\circ}$ $14^{\prime}$ $42^{\prime\prime}6$.

\par\indent An unserer neuen Sternwarte wird auch diesen Sommer eifrig gearbeitet. Demnächst erwarte ich einen 12-zölligen Multiplikationskreis von \textsc{Reichenbach}. Herr Dr. \textsc{Gerling} geht als Mathematiklehrer an das Lyzeum in Cassel. Er wird seine Stelle im September antreten. Wegen seines Geschicks und seines Eifers wäre es wünschenswert, dass er auch dort noch astronomisch tätig sein kann. Seine Probeschrift über Sternbedeckungen und Finsternisse und besonders über die bei uns (aber nicht in Berlin) ringförmige Sonnenfinsternis von 1820 (7. Sept.) wird gerade gedruckt.
\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (Brief vom 4. August 1812)}{de-pallas1812aug4}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-359-lower}{}\label{native-359-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXVI. S. 199\;..\;203. 1812. August.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 4. August 1812.\end{flushright}
\par\indent Ich habe Ihnen schon vor einiger Zeit gemeldet, dass \emph{Pallas} in diesem Jahr zum ersten Mal wieder aufgefunden wurde. Seither habe ich selbst nur wenige Beobachtungen gemacht. Um die Zeit der Opposition stand der Planet für unseren Standort die ganze Nacht zu hoch, um mit unserem besten Instrument mikrometrische Vergleiche anzustellen. Am Mauerquadranten war er überhaupt nicht zu sehen, weil er nur die zehnte Größe hatte. Deshalb begnügte ich mich damit, ihn um diese Zeit ein einziges Mal mit einem schwächeren Instrument am Kreismikrometer zu beobachten. Die dabei bestimmte Deklination war wenig zuverlässig.

\Needspace{11\baselineskip}\par\indent Hier sind alle meine Beobachtungen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{9\baselineskip}\par\indent Dr. \textsc{Olbers} hatte in Bremen die folgenden beiden Beobachtungen gemacht:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent Aus Paris war er so freundlich, mir die folgenden vier Meridianbeobachtungen von Dr. \textsc{Burkhardt} mitzuteilen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{20\baselineskip}\par\indent Die zweite Beobachtung wurde als weniger genau bezeichnet. Das sind alle Beobachtungen aus diesem Jahr, von denen ich erfahren habe. Herr \textsc{Nicolai} hat sie alle mit den Elementen verglichen und folgende Übereinstimmung gefunden:
\SourceLeaf{360}\begin{center}
\emph{Unterschied.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Dass die Elemente bei der diesjährigen Opposition um 1 Minute abweichen, schreibe ich hauptsächlich dem Einfluss von Saturn und Mars zu. Bei ihnen wurden die Störungen durch Jupiter so genau wie möglich berücksichtigt, und sie stimmten mit allen sieben ersten Oppositionen sehr genau überein. Herr \textsc{Nicolai} hat die von Saturn verursachten Störungen unter meiner Aufsicht bereits einmal vorläufig berechnet. Eine zweite, genauere Rechnung wird bald entweder dieser außerordentlich geschickte und gewandte Rechner oder ich selbst vornehmen. Über ihr Ergebnis werde ich zu gegebener Zeit ausführlicher berichten.

\par\indent Herr \textsc{Nicolai} hat die Opposition aus den Beobachtungen im Juni wie folgt bestimmt.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{18\baselineskip}\par\indent Ich habe inzwischen untersucht, wie genau sich alle acht bisher beobachteten Oppositionen noch in Einklang bringen lassen, wenn man nur die Störungen durch Jupiter berücksichtigt. Dazu müssen an den Elementen die folgenden Korrekturen vorgenommen werden:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\noindent Mit diesen Korrekturen stimmen alle acht Oppositionen wie folgt überein:

\begin{center}
\emph{Unterschied}
\end{center}

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Ich füge nur noch hinzu, dass leichte Abweichungen der hier mitgeteilten Zahlen von den bereits anderswo gedruckten auf eine spätere Berichtigung der Rechnung zurückgehen.

\Needspace{13\baselineskip}\par\indent Herr \textsc{Nicolai} hat die Opposition für das nächste Jahr wie folgt \emph{im Voraus} berechnet:
\SourceLeaf{361}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Ich habe auch \emph{Juno} mehrmals beobachtet. Sie war dieses Jahr außerordentlich lichtschwach. In meinem nächsten Brief werde ich ausführlich über die daraus abgeleiteten Ergebnisse berichten und eine von Herrn \textsc{Wachter} berechnete Ephemeride für das nächste Jahr mitteilen.
\clearpage
%
\pdfbookmark[1]{Pallas (Bericht vom 8. August 1812)}{de-pallas1812aug8}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-361-lower}{}\label{native-361-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Heft 127. S. 1257\;..\;1259. 1812 Aug. 8.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In Heft 67 dieser Zeitschrift [S. 349 dieses Bandes] wurde bereits darüber berichtet, dass Pallas in diesem Jahr zum ersten Mal wiedergefunden wurde und ihre Stellung sehr gut mit der nach der Störungstheorie berechneten Ephemeride übereinstimmte. Seither wurden an der hiesigen Sternwarte nur wenige Beobachtungen gemacht. Vor allem um die Zeit der Opposition ließen ungünstiges Wetter, Mondschein und der hohe, für unseren Standort ungünstige Stand des Planeten nur eine einzige Beobachtung zu. Hier folgen sämtliche Beobachtungen, die Professor \textsc{Gauss} in diesem Jahr an unserer Sternwarte gemacht hat:

\smallskip{\centering
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & \shortstack{Rektaszension} & \shortstack{Nördliche\\Abweichung} \\
\hline
April 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $269^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & $16^{\circ}\;38^{\prime}\;0^{\prime\prime}$ \\
Mai 2 & 10 \quad 36 \quad 6 & 268 \quad 42 \quad 5.3 & 21 \quad 4 \quad 31.7 \\
— 4 & 10 \quad 44 \quad 44 & 268 \quad 31 \quad 38.0 & 21 \quad 25 \quad 4.3 \\
Juni 7 & 11 \quad 13 \quad 51 & 262 \quad 50 \quad 51.1 & 25 \quad 2 \quad 56.6 \\
\end{tabular}\par}
\smallskip

\par\indent Bei der letzten Beobachtung hatte der Planet die zehnte Größe.

\par\indent Professor \textsc{Gauss} hatte mehrere seiner auswärtigen Astronomenfreunde, denen bessere Hilfsmittel zur Verfügung stehen, eingeladen, Pallas um die Zeit der Opposition zu beobachten. Nach den bisher eingegangenen Nachrichten ist dies jedoch weder an der kaiserlichen Sternwarte in Paris noch in Marseille oder Berlin gelungen. Das ist kaum verwunderlich, denn der Planet ist dieses Jahr so lichtschwach, dass er an den fest montierten Instrumenten kaum die geringste Beleuchtung verträgt. Nur Herr \textsc{Burckhardt} hatte das Glück, an der Sternwarte der Militärschule in Paris die folgenden Meridianbeobachtungen zu erhalten:

\smallskip{\centering
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c}
1812 & Mittlere Zeit & \shortstack{Rektaszension} & \shortstack{Nördliche\\Abweichung} \\
\hline
Juni 5 & $12^{\mathrm u}\;35^{\mathrm m}\;57^{\mathrm s}4$ & $263^{\circ}\;15^{\prime}\;24^{\prime\prime}0$ & $24^{\circ}\;58^{\prime}\;28^{\prime\prime}5$ \\
6 & 12 \quad 33 \quad 10.5 & 263 \quad 2 \quad 35 & 25 \quad 0 \quad 30 \\
8 & 12 \quad 21 \quad 37.0 & 262 \quad 37 \quad 6.5 & 25 \quad 3 \quad 57.7 \\
11 & 12 \quad 7 \quad 15.7 & 261 \quad 58 \quad 37.8 & 25 \quad 6 \quad 29.3 \\
\end{tabular}\par}
\smallskip

\par\indent Professor \textsc{Gauss} übergab diese Beobachtungen Herrn \textsc{Nicolai}, damit er daraus die Opposition berechne. Sein Ergebnis lautet:
\par\smallskip\noindent\SourceLeaf{362}\begin{minipage}{\linewidth}\centering
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Opposition der Pallas 1812 Juni 10. $3^{\mathrm u}\;2^{\mathrm m}\;48^{\mathrm s}$\\mittl. Zeit am Göttinger Meridian
\end{tabular}\par\smallskip
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $259^{\circ}\;37^{\prime}\;51^{\prime\prime}7$\\
Wahre geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $48\;16\;26.1\;\mathrm{N}.$\\
\end{tabular}\par\end{minipage}\par

\par\indent Dies ist nun die \emph{achte} beobachtete Opposition der Pallas seit ihrer Entdeckung. Das Ergebnis weicht von der Rechnung, die Herr \textsc{Nicolai} ein Jahr zuvor im Voraus durchgeführt hat, um 29 Minuten in der Zeit, 1 Minute in der Länge und 10 Sekunden in der Breite ab (siehe Gött. gel. Anz. 1811, S. 1292 [S. 329 dieses Bandes]). Professor \textsc{Gauss} glaubt, in diesen zwar geringen Unterschieden schon ganz sicher den Einfluss der bisher noch nicht untersuchten Störungen durch Saturn und Mars zu erkennen. Für die Berechnung der Störungen durch Saturn sind bereits alle Vorbereitungen getroffen, und wir werden darüber zu gegebener Zeit ausführlich berichten. Inzwischen hat Professor \textsc{Gauss} untersucht, wie genau sich alle acht bisher beobachteten Oppositionen noch darstellen lassen, wenn nur die Störungen durch Jupiter berücksichtigt werden. Das Ergebnis ist, dass man für die größtmögliche Übereinstimmung

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
\shortstack[l]{die Epoche der mittleren Länge\\am 10. Juni 1812 um} & $.\;.\;.\;.$ & $-26^{\prime\prime}95$\\
die tägliche mittlere Bewegung um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-0^{\prime\prime}01225$\\
den Logarithmus der Halbachse um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+0.0000046$\\
die Länge des Perihels um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-18^{\prime\prime}84$\\
den Exzentrizitätswinkel um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-3^{\prime\prime}92$\\
die Länge des Knotens um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+0^{\prime\prime}80$\\
die Neigung der Bahn um & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $-1^{\prime\prime}21$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\noindent ändern muss. Die beobachtete und die berechnete Opposition stimmen dann wie folgt überein:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
 & \multicolumn{2}{c}{Unterschied im} \\
Opposition & mittlere Länge & heliozentr. Breite \\
\hline
1803 & $+$\ 6$^{\prime\prime}$4  & $-$\ 2$^{\prime\prime}$8 \\
1804 & $-$10.9 & $-$9.7 \\
1805 & $-$13.8 & $-$0.7 \\
1807 & $+$10.2 & $-$5.8 \\
1808 & $+$19.1 & $+$11.7 \\
1809 & $+$16.1 & $-$1.5 \\
1811 & $+$14.2 & $-$9.5 \\
1812 & $-$22.3 & $+$6.1 \\
\end{tabular}
\end{center}

\par\indent Die \emph{neunte} Opposition wird nach der Rechnung von Herrn \textsc{Nicolai} am 18. August 1813 um $9^{\mathrm u}$ eintreten, bei $325^{\circ}\;24^{\prime}$ Länge und $24^{\circ}\;37^{\prime}$ nördlicher geozentrischer Breite.
\clearpage
%
\pdfbookmark[1]{Gauss an Bode (22. August 1812)}{de-bode1812aug22}
\clearpage\fancyhead[L]{\small GAUSS AN BODE.}\hypertarget{native-362-lower}{}\label{native-362-lower}
\begin{center}\textbf{GAUSS AN BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1815. Seite 245\;..\;249. Berlin 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 22. August 1812.\end{flushright}
\par\indent Wenn ich mich nicht irre, habe ich Ihnen bereits von der ersten Wiederauffindung der Pallas berichtet. Diesmal sind hier nur wenige Beobachtungen gemacht worden. Um die Zeit der Opposition war der Stand des
\SourceLeaf{363}Planeten für unseren Standort zu hoch, um ihn mit dem gewöhnlichen Instrument am Kreismikrometer zu beobachten. Ich musste deshalb ein anderes, schlechteres Instrument verwenden. Auch damit ließen schlechtes Wetter und Mondschein nur eine einzige Beobachtung zu. Hier folgen alle meine Beobachtungen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
& Mittlere Zeit & Scheinb. Rektasz. & Nördl. Dekl.\\\hline
April 9 & $11^{\mathrm u}\;32^{\mathrm m}\;27^{\mathrm s}$ & $269^{\circ}\;5^{\prime}\;58^{\prime\prime}4$ & $16^{\circ}\;38^{\prime}$\\
Mai 2 & $10\;36\;6$ & $268\;42\;5.3$ & $21\;4\;31^{\prime\prime}7$\\
— 4 & $10\;44\;44$ & $268\;31\;38.0$ & $21\;25\;4.3$\\
Juni 7 & $11\;13\;51$ & $262\;50\;51.1$ & $25\;2\;56.6$\\
\end{tabular}\end{center}

\par\indent Außer zwei früheren Beobachtungen von Herrn Dr. \textsc{Olbers} wurden mir von auswärts nur vier Meridianbeobachtungen von Herrn Dr. \textsc{Burckhardt} an der Sternwarte der Militärschule in Paris mitgeteilt. Ich habe sie in Nr. 127 unserer Gelehrten Anzeigen [S. 356 dieses Bandes] abdrucken lassen. Aus diesen Daten hat Herr \textsc{Nicolai}, dessen Geschick im Rechnen Sie bereits kennen, die Opposition berechnet:

\Needspace{10\baselineskip}1812 Juni 10. $3^{\mathrm u}\;2^{\mathrm m}\;48^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $259^{\circ}\;27^{\prime}\;51^{\prime\prime}7$\\
Wahre geoz. Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $48\;16\;26.1\;\mathrm{N}.$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent Nachdem an den letzten Elementen nur die folgenden kleinen Korrekturen vorgenommen worden waren,

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rl}
$-13^{\prime\prime}29$ & bei der Epoche der Länge 1810\\
$-0.01200$ & bei der täglichen Bewegung\\
$-17.57$ & bei der Länge des Perihels\\
$-4.09$ & beim Exzentrizitätswinkel\\
$+0^{\prime\prime}80$ & bei der Länge des Knotens\\
$-1.21$ & bei der Neigung der Bahn\\
$+0.0000045$ & beim Log. der großen Halbachse;\\
\end{tabular}\end{center}

\Needspace{17\baselineskip}\noindent ergab sich folgende größtmögliche Übereinstimmung.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c}
& \multicolumn{2}{c}{Differenz}\\
Oppos. & Mittl. Länge & helioz. Breite\\\hline
$1803$ & $-5^{\prime\prime}06$ & $-2^{\prime\prime}78$\\
$1804$ & $-12.95$ & $-9.66$\\
$1805$ & $-15.20$ & $-0.67$\\
$1807$ & $+8.28$ & $-5.77$\\
$1808$ & $+16.04$ & $+11.67$\\
$1809$ & $+13.00$ & $-1.48$\\
$1811$ & $+11.73$ & $-9.53$\\
$1812$ & $-25.92$ & $+6.15$\\
\end{tabular}\end{center}

\par\indent Ich schreibe diese Unterschiede hauptsächlich den Störungen durch Saturn und Mars zu, da bisher nur die Störungen durch Jupiter berücksichtigt wurden. Letztere sind jedoch bei Weitem die stärksten. Ihre erste Berechnung hat mir ungefähr 400 Gleichungen ergeben. Bei einer zweiten, vollständigeren Rechnung, mit der ich bereits einen kleinen Anfang gemacht habe, werden ungefähr 1000 entwickelt, die über $0^{\prime\prime}1$ betragen. Die nächste Opposition wird nach der Rechnung von Herrn \textsc{Nicolai} eintreten

\Needspace{10\baselineskip}1813 August 18. $8^{\mathrm u}\;50^{\mathrm m}\;5^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $325^{\circ}\;24^{\prime}\;18^{\prime\prime}$\\
Wahre geozentrische Breite & $.\;.\;.\;.\;.\;.\;.$ & $24\;37\;24\;\mathrm{N}..$\\
\end{tabular}\end{center}

\Needspace{17\baselineskip}\SourceLeaf{364}\par\indent Die Beobachtungen der \emph{Juno} waren dieses Jahr außerordentlich schwierig. Schon das bloße Auffinden in der von kleinen Sternen wimmelnden Milchstraße war sehr mühsam, weil der Planet so lichtschwach war. Er erreichte nur ungefähr die 11. und auch später noch nicht die 10. Größe. Als ich ihn aber erst einmal gefunden hatte, hatte ich das Glück, 4 gute Beobachtungen zu machen, die ich Ihnen hier mitteile.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent Aus diesen Beobachtungen hat Herr \textsc{Wachter} die Opposition nach einer eigenen Methode von mir wie folgt bestimmt. Sie erlaubt es, zeitlich weiter entfernte Beobachtungen einzubeziehen als das gewöhnliche Verfahren. Ihre Erklärung muss ich mir für eine andere Gelegenheit aufsparen:

\Needspace{10\baselineskip}1812 Juni 29. $19^{\mathrm u}\;51^{\mathrm m}\;43^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{14\baselineskip}\par\indent Die Unterschiede zwischen meinen letzten Elementen und den Beobachtungen wurden auf die übliche Weise bestimmt. Nach Herrn \textsc{Wachter}s Rechnung sind es die folgenden:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent Derselbe geschickte Rechner hat außerdem die Elemente der 4 letzten Oppositionen nach meiner im I. Band der Neuen Comment. der hiesigen Königlichen Sozietät [S. 1 dieses Bandes] erklärten Methode angepasst und folgende Ergebnisse gefunden:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Schließlich hat er auch die Ephemeride für Juno für das nächste Jahr berechnet. Ich habe das Vergnügen, Ihnen eine Kopie beizulegen. Im Übrigen scheint Juno in diesem Jahr nirgendwo sonst beobachtet worden zu sein.

\par\indent Herr Professor \textsc{Harding} hat Vesta ein paarmal am Kreismikrometer beobachtet. Die Ephemeride gab die Rektaszension um etwa $11^{\prime}$ zu klein an. Ohne Zweifel wird ihre $\Opposition$ sehr gut durch Meridianbeobachtungen zu bestimmen sein. Vorher wollte ich dazu keine neuen Rechnungen vornehmen lassen. Es wird auch ausreichen, wenn eine neue Ephemeride etwa mit dem Ende des Jahres 1813 beginnt. Für das Jahrbuch 1815 wird also noch keine nötig sein.

\SourceLeaf{365}\par\indent Auch Ceres wurde zur Zeit der $\Opposition$ hier einigemal im und außerhalb des Meridians beobachtet. Dazu wurden jedoch noch keine Rechnungen angestellt.

\par\indent Professor \textsc{Harding} und ich haben einen Abend lang vergeblich nach dem in den Zeitungen angekündigten neuen Kometen gesucht.

\clearpage
%
\pdfbookmark[1]{Juno (9. September 1812)}{de-juno1812sept9}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-365-lower}{}\label{native-365-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXVI. Seite 297\;..\;299. September 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 9. Sept. 1812.\end{flushright}
\par\indent Heute möchte ich meine \emph{Juno}-Beobachtungen nachreichen. Diesen kleinen Planeten zu finden, machte dieses Jahr außerordentlich viel Mühe, da er kaum die 11. Größe erreichte und gerade in der Milchstraße stand. Hinzu kam, dass Mondschein und schlechtes Wetter die Suche unterbrachen. So habe ich nur vier Beobachtungen erhalten, die ich aber alle für sehr gut halte.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1812 & Mittlere Zeit & Rektasz. & Deklination\\\hline
Juni 7 & $12^{\mathrm u}\;21^{\mathrm m}\;0^{\mathrm s}$ & $282^{\circ}\;21^{\prime}\;24^{\prime\prime}5$ & $4^{\circ}\;41^{\prime}\;44^{\prime\prime}6$ südl.\\
13 & $12\;51\;12$ & $281\;16\;32.9$ & $4\;33\;39.6$\\
Juli 12 & $11\;35\;28$ & $275\;5\;10.3$ & $5\;6\;11.2$\\
13 & $11\;28\;12$ & $274\;52\;49.9$ & $5\;9\;20.0$\\
\end{tabular}\end{center}

\Needspace{13\baselineskip}\par\indent Meine X Elemente ergeben folgende Unterschiede:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
& Rektasz. & Dekl.\\\hline
Juni 7 & $+21^{\prime\prime}8$ & $-35^{\prime\prime}9$\\
13 & $+31.0$ & $-34.7$\\
Juli 12 & $+22\;4$ & $-46.9$\\
13 & $+26.2$ & $-45.0$\\
\end{tabular}\end{center}

\par\indent Herr \textsc{Wachter} übernahm es, aus diesen Beobachtungen die Opposition zu berechnen. Ich empfahl ihm dafür eine Methode, die ich seit Langem zu diesem Zweck verwende. Sie hat den Vorteil, dass sich auch zeitlich etwas weiter entfernte Beobachtungen ohne Bedenken für die Opposition verwenden lassen. Ich werde Ihnen ein anderes Mal etwas ausführlicher über dieses Verfahren schreiben. Das Ergebnis von Herrn \textsc{Wachter} lautet:

\Needspace{8\baselineskip}\begin{center}
\emph{Opposition der Juno} 1812.
\end{center}

den 29. Juni $19^{\mathrm u}\;51^{\mathrm m}\;43^{\mathrm s}$ Mittlere Zeit in Göttingen

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $278^{\circ}\;15^{\prime}\;21^{\prime\prime}3$\\
Wahre geozentrische Breite & $.\;.\;.\;.\;.\;.$ & $18\;36\;56.9$\\
\end{tabular}\end{center}

\Needspace{19\baselineskip}\par\indent Herr \textsc{Wachter} hat außerdem aus den vier letzten beobachteten Oppositionen (die von 1810 wurde bekanntlich versäumt) die Elemente nach der im I. Band der \emph{Comment. Nov. Soc. Sc. Götting.} [S. 1 dieses Bandes] dargestellten Methode korrigiert und Folgendes gefunden:
\SourceLeaf{366}\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoche 1813, Göttinger Meridian & $.\;.\;.\;.\;.\;.\;.$ & $342^{\circ}\;56^{\prime}\;32^{\prime\prime}2$\\
Tägliche mittlere tropische Bewegung & $.\;.\;.\;.\;.\;.$ & $813^{\prime\prime}25748$\\
Perihel 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;16^{\prime}\;52^{\prime\prime}3$\\
Knoten 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;10\;58.9$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;17.2$\\
Exzentrizitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;58.1$\\
Logarithmus der großen Halbachse & $.\;.\;.\;.\;.\;.\;.$ & $0.4265679$\\
\end{tabular}\end{center}

\par\indent Da jetzt die säkularen Änderungen der Elemente der Ceres- und Pallasbahn bekannt sind, soweit sie von Jupiter herrühren (gegen dessen Wirkung die übrigen Planeten ganz unbedeutend sind), veranlasste ich Herrn \textsc{Enke}, einen talentvollen jungen Mann und ebenso geschickten wie sorgfältigen Rechner, zu untersuchen, ob der Abstand der Ceres- und Pallasbahn, der bekanntlich am aufsteigenden Knoten der Ceresbahn auf der Pallasbahn ziemlich klein ist — eben das brachte Herrn Dr. \textsc{Olbers} auf seine bekannte Hypothese —, jetzt ab- oder zunimmt, das heißt, ob die Bahnen sich auf einen wirklichen Schnitt zubewegen oder sich von ihm entfernen. Letzteres würde offenkundig \textsc{Olbers}’ Hypothese stützen, aber das Ergebnis ist genau umgekehrt. Der Abstand war früher größer als heute. Herr \textsc{Enke} findet folgende Radiusvektoren

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|c|c|c||c|c|c}
& \multicolumn{3}{c||}{\shortstack{im $\AscendingNode$ der Ceresbahn auf der\\Pallasbahn}} & \multicolumn{3}{c}{\shortstack{im $\DescendingNode$ der Ceresbahn auf der\\Pallasbahn}}\\
Jahr & Ceres & Pallas & Unterschied & Ceres & Pallas & Unterschied\\\hline
$808$ & $2.82294$ & $2.70322$ & $-0.11972$ & $2.67612$ & $2.37780$ & $-0.29832$\\
$1808$ & $2.92427$ & $2.84945$ & $-0.07482$ & $2.59569$ & $2.40346$ & $-0.19223$\\
$3475$ & $2.95374$ & $2.95743$ & $+0.00369$ & $2.57987$ & $2.49163$ & $-0.08824$\\
\end{tabular}\end{center}

\par\indent Danach würde etwa um das Jahr 3397 ein wirklicher Schnitt im $\AscendingNode$ eintreten, was man immerhin als näherungsweise richtig ansehen darf. Freilich wird es auch schon einmal einen Schnitt gegeben haben. Aus dem Verlauf der Zahlen in der vierten und sechsten Spalte lässt sich jedoch wenigstens schließen, dass dies nur zu einer viele Jahrtausende entfernten Epoche möglich gewesen sein kann. Wenn man also die Hypothese von Dr. \textsc{Olbers} über den Ursprung der neuen Planeten annehmen will, liegt dieser Ursprung in einer noch gar nicht berechenbaren Ferne vor der Zeit, bis zu der unsere Geschichte zurückreicht.
\clearpage
%
\pdfbookmark[1]{Vesta (24. Dezember 1812)}{de-vesta1812dec24}
\clearpage\fancyhead[L]{\small VESTA.}\hypertarget{native-366-lower}{}\label{native-366-lower}
\begin{center}\textbf{VESTA.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 205. Seite 2041\;..\;2045. 24. Dezember 1812.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Im Oktober dieses Jahres kam Vesta, der jüngste der neuen Planeten, zum vierten Mal seit ihrer Entdeckung in Opposition zur Sonne. Für die Theorie eines neuen Planeten ist gerade die vierte Opposition stets besonders wichtig, weil man mit ihr die Bahn erstmals allein aus Oppositionen bestimmen kann. Deshalb wurde Vesta an der hiesigen Sternwarte um die Zeit der Opposition so oft im Meridian beobachtet, wie es das ungünstige Wetter zuließ. Professor \textsc{Gauss} achtete dabei besonders auf die Deklinationen. Die \SourceLeaf{367}Rektaszensionen wurden daher nur nebenbei mitgemessen, weil man hoffen konnte, von anderen Sternwarten bessere Werte zu erhalten, als sie sich am Mauerquadranten messen lassen. Diese Beschränkung auf das, was sich mit dem Mauerquadranten gut messen lässt, war umso notwendiger, als der Planet bei Weitem weniger als halb so hell war wie bei der Opposition des Vorjahres und sich diesmal mit dem lichtschwachen Instrument oft nur mühsam beobachten ließ. Vesta wurde insgesamt fünfmal beobachtet. Die Beobachtungen vom 24. und 27. Oktober waren jedoch bei sehr ungünstigen Luftverhältnissen eher Schätzungen. Die drei Deklinationen vom 25. Oktober, 28. Oktober und 1. November sind dagegen als sehr gut anzusehen. Am 1. November wurde die Rektaszension nur nebenbei an einem einzigen Faden gemessen.

\medskip
\Needspace{12\baselineskip}\noindent\emph{Beobachtung der Vesta in Göttingen.}

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{13\baselineskip}\par\indent An der Seeberger Sternwarte konnte der Planet nur zweimal beobachtet werden. Herr von \textsc{Lindenau} teilte Professor \textsc{Gauss} folgende Beobachtungen mit:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\par\indent Schließlich machte Herr von \textsc{Zach} an seiner Sternwarte bei Marseille folgende Meridianbeobachtungen:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Beim Vergleich all dieser Beobachtungen mit den neuesten Elementen, die in der Monatl. Corresp., Band XXIV, S. 502, mitgeteilt wurden, erhöhte man die Epoche um $12^{\prime}\,47^{\prime\prime}3$, um eine bessere Übereinstimmung zu erhalten. Dadurch ergaben sich folgende Unterschiede.

\medskip
\Needspace{14\baselineskip}\noindent\emph{Beobachtungen in Göttingen.} 

\begin{center}
Unterschied

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\SourceLeaf{368}\noindent\emph{Beobachtungen auf der Seeberger Sternwarte.}

\begin{center}
Unterschied.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\medskip
\Needspace{15\baselineskip}\noindent\emph{Beobachtungen zu Lacapellete bei Marseille.}

\begin{center}
Unterschied.

\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Man sieht, dass die Rektaszensionen gut übereinstimmen. Bei den Deklinationen ist die Übereinstimmung weniger gut. Professor \textsc{Gauss} meinte, sich hier vor allem an die drei hiesigen Deklinationsmessungen halten zu müssen, die untereinander sehr gut übereinstimmen. Bei der Beobachtung von Herrn von \textsc{Zach} am 23. Oktober scheint ein Fehler von 4 Minuten unterlaufen zu sein. Unter dieser Annahme stimmen wenigstens die vier Beobachtungen vom 23., 24., 26. und 29. Oktober auch untereinander recht gut und mit den hiesigen annähernd überein. So ergab sich schließlich für die Opposition folgendes Ergebnis:

\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{22\baselineskip}\par\indent Die Berichtigung der Elemente anhand der vier bisher beobachteten Oppositionen übertrug Professor \textsc{Gauss} daraufhin Herrn \textsc{Enke}, der sich bei uns mit ausgezeichnetem Erfolg dem Studium der Astronomie widmet und in astronomischen Rechnungen bereits sehr geschickt ist. Sein Ergebnis lautet:

\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent Die nächste Opposition fällt nach der auf diesen Elementen beruhenden Rechnung von Herrn \textsc{Enke} auf den 13. Februar 1814, $10^{\mathrm u}\;21^{\mathrm m}\;26^{\mathrm s}$, bei $144^{\circ}\,37^{\prime}\,51^{\prime\prime}$ Länge und $8^{\circ}\,2^{\prime}\,19^{\prime\prime}$ nördlicher Breite. Die Helligkeit des Planeten wird dann $= 0.08698$ sein. Bei den ersten vier Oppositionen betrug sie

\medskip
\begin{center}%
\end{center}

\medskip
\noindent Eine vollständige Ephemeride für 1813 und 1814, berechnet von Herrn \textsc{Enke}, wird an anderer Stelle erscheinen.

\Needspace{39\baselineskip}\SourceLeaf{369}\par\indent Wir nutzen diese Gelegenheit, um kurz über eine wichtige Arbeit zu berichten, die Herr \textsc{Nicolai} soeben über den zweiten Kometen des Jahres 1811 abgeschlossen hat. Von diesem Kometen war in diesen Blättern schon zweimal die Rede (1811, Stück 201, und 1812, Stück 15 [S. 342 und 345 dieses Bandes]). Im letzteren Heft wurden die Ergebnisse der Rechnungen von Herrn \textsc{Nicolai} mitgeteilt. Die ausgezeichnete Genauigkeit, die die Beobachtungen dieses Kometen zuließen, und der keineswegs kurze Zeitraum, den sie abdeckten, schienen Professor \textsc{Gauss} auszureichen, um etwas über die Elliptizität der Bahn entscheiden zu können. Er ermunterte Herrn \textsc{Nicolai} daher zu dieser interessanten Untersuchung, und das Ergebnis hat dieses Urteil vollständig bestätigt. Unter allen Kometen, deren Umlaufzeit aus einer einzigen Erscheinung berechnet wurde, gehört dieser gewiss zu denen mit der am besten bestimmten Umlaufzeit. Das Ergebnis von Herrn \textsc{Nicolai} lautet:

\Needspace{22\baselineskip}\medskip
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch das Perihel 1811 Nov. 11.\\$0^{\mathrm u}\;26^{\mathrm m}\;4^{\mathrm s}$
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge des Perihels & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $47^{\circ}\;27^{\prime}\;27^{\prime\prime}1$\\
Länge des aufsteigenden Knotens & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $93\;1\;52.1$\\
\end{tabular}\end{center}
\noindent beide vom mittleren Äquinoktium des 1. Januar 1812 aus gezählt
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;17^{\prime}\;11^{\prime\prime}0$\\
Logarithmus des kleinsten Abstands & $.\;.\;.\;.\;.\;.\;.$ & $0.1992359$\\
Exzentrizität & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.98271088$\\
Große Halbachse & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $91.5088$\\
Siderische Umlaufzeit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $875.4\;\text{Jahre.}$\\
\end{tabular}\end{center}

\par\indent Eine ausführliche Darstellung dieser Arbeit behält sich Herr \textsc{Nicolai} für eine andere Veröffentlichung vor. Sie zeigt die ausgezeichnete Übereinstimmung dieser Ellipse mit den Beobachtungen und die Unmöglichkeit, diese mit einer parabolischen Bahn zu vereinbaren.
\clearpage
%
\pdfbookmark[1]{Komet (April 1813)}{de-comet1813apr}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-369-lower}{}\label{native-369-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXVII. Seite 388\;..\;389. April 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\GaussNewcommand{\CometThreeSixNineA}{\hbox{\vrule width0pt height8.041667bp depth0pt\pdfliteral{q 0 g 8.583333 7.500000 m 8.083333 7.500000 l 8.083333 7.375000 l 7.916667 7.333333 l 7.916667 7.208333 l 7.750000 7.166667 l 7.750000 7.000000 l 7.541667 6.958333 l 7.541667 6.833333 l 7.375000 6.791667 l 7.333333 6.625000 l 7.000000 6.625000 l 7.000000 6.458333 l 6.833333 6.416667 l 6.833333 6.291667 l 6.666667 6.250000 l 6.625000 6.083333 l 6.458333 6.083333 l 6.458333 5.916667 l 6.291667 5.875000 l 6.250000 5.708333 l 6.125000 5.708333 l 6.125000 5.375000 l 5.958333 5.333333 l 5.916667 5.166667 l 5.750000 5.166667 l 5.750000 5.041667 l 5.583333 5.000000 l 5.541667 4.833333 l 5.208333 4.833333 l 5.208333 4.666667 l 5.041667 4.625000 l 5.041667 4.500000 l 4.875000 4.458333 l 4.833333 4.291667 l 4.500000 4.291667 l 4.500000 4.125000 l 4.333333 4.083333 l 4.291667 3.916667 l 4.125000 3.916667 l 4.125000 3.791667 l 3.958333 3.750000 l 3.916667 3.541667 l 3.791667 3.541667 l 3.750000 3.750000 l 3.541667 3.791667 l 3.541667 4.083333 l 3.750000 4.125000 l 3.791667 4.333333 l 4.083333 4.333333 l 4.083333 4.458333 l 4.291667 4.500000 l 4.291667 4.625000 l 4.458333 4.666667 l 4.458333 4.833333 l 4.625000 4.875000 l 4.666667 5.041667 l 4.833333 5.041667 l 4.875000 5.208333 l 5.166667 5.208333 l 5.208333 5.375000 l 5.375000 5.375000 l 5.375000 5.541667 l 5.541667 5.583333 l 5.541667 5.708333 l 5.708333 5.750000 l 5.750000 5.916667 l 5.916667 5.916667 l 5.916667 6.083333 l 6.083333 6.125000 l 6.083333 6.250000 l 6.250000 6.291667 l 6.291667 6.458333 l 6.625000 6.458333 l 6.625000 6.625000 l 6.791667 6.666667 l 6.791667 6.791667 l 6.958333 6.833333 l 7.000000 7.000000 l 7.166667 7.000000 l 7.208333 7.208333 l 7.500000 7.208333 l 7.541667 7.375000 l 7.708333 7.375000 l 7.708333 7.708333 l 7.541667 7.708333 l 7.500000 7.875000 l 6.666667 7.875000 l 6.666667 7.750000 l 6.458333 7.708333 l 6.458333 7.541667 l 6.291667 7.500000 l 6.291667 7.375000 l 6.125000 7.333333 l 6.083333 7.166667 l 5.958333 7.166667 l 5.958333 7.000000 l 5.750000 6.958333 l 5.750000 6.833333 l 5.583333 6.791667 l 5.541667 6.625000 l 5.416667 6.625000 l 5.416667 6.458333 l 5.208333 6.416667 l 5.208333 6.291667 l 5.041667 6.250000 l 5.000000 6.083333 l 4.875000 6.083333 l 4.875000 5.916667 l 4.666667 5.875000 l 4.666667 5.750000 l 4.500000 5.708333 l 4.458333 5.541667 l 4.333333 5.541667 l 4.291667 5.333333 l 4.125000 5.333333 l 4.125000 5.041667 l 3.958333 5.000000 l 3.916667 4.833333 l 3.583333 4.833333 l 3.583333 4.666667 l 3.416667 4.625000 l 3.375000 4.458333 l 3.041667 4.458333 l 3.041667 4.333333 l 2.875000 4.291667 l 2.833333 4.333333 l 2.833333 4.625000 l 3.000000 4.666667 l 3.000000 4.833333 l 3.208333 4.875000 l 3.250000 5.041667 l 3.541667 5.041667 l 3.583333 5.208333 l 3.750000 5.208333 l 3.750000 5.333333 l 3.916667 5.375000 l 3.916667 5.541667 l 4.083333 5.583333 l 4.125000 5.750000 l 4.291667 5.750000 l 4.291667 5.875000 l 4.458333 5.916667 l 4.458333 6.083333 l 4.625000 6.125000 l 4.666667 6.291667 l 4.833333 6.291667 l 4.833333 6.416667 l 5.000000 6.458333 l 5.000000 6.625000 l 5.166667 6.666667 l 5.208333 6.833333 l 5.375000 6.833333 l 5.375000 6.958333 l 5.541667 7.000000 l 5.541667 7.166667 l 5.708333 7.208333 l 5.708333 7.500000 l 5.916667 7.541667 l 5.916667 7.875000 l 5.750000 7.875000 l 5.708333 8.041667 l 5.041667 8.041667 l 5.000000 7.875000 l 4.666667 7.875000 l 4.666667 7.750000 l 4.500000 7.708333 l 4.500000 7.375000 l 4.333333 7.333333 l 4.291667 7.166667 l 4.125000 7.166667 l 4.125000 7.000000 l 3.958333 6.958333 l 3.958333 6.666667 l 3.791667 6.625000 l 3.750000 6.416667 l 3.583333 6.416667 l 3.583333 6.125000 l 3.416667 6.083333 l 3.416667 5.916667 l 3.250000 5.875000 l 3.208333 5.708333 l 3.041667 5.708333 l 3.041667 5.583333 l 2.875000 5.541667 l 2.833333 5.333333 l 2.708333 5.333333 l 2.708333 5.041667 l 2.500000 5.000000 l 2.500000 4.875000 l 2.333333 4.833333 l 2.333333 4.666667 l 2.166667 4.625000 l 2.125000 4.458333 l 1.791667 4.458333 l 1.750000 4.291667 l 1.250000 4.291667 l 1.208333 4.083333 l 0.916667 4.083333 l 0.916667 3.958333 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.541667 3.583333 l 0.375000 3.541667 l 0.375000 3.041667 l 0.166667 3.000000 l 0.166667 1.958333 l 0.000000 1.916667 l 0.000000 1.416667 l 0.166667 1.375000 l 0.166667 1.083333 l 0.333333 1.083333 l 0.375000 0.875000 l 0.500000 0.875000 l 0.541667 0.708333 l 0.708333 0.666667 l 0.708333 0.541667 l 0.875000 0.541667 l 0.916667 0.375000 l 1.208333 0.375000 l 1.250000 0.166667 l 1.750000 0.166667 l 1.791667 0.000000 l 3.208333 0.000000 l 3.208333 0.125000 l 3.375000 0.166667 l 3.375000 0.333333 l 3.541667 0.375000 l 3.583333 0.541667 l 3.750000 0.541667 l 3.750000 0.666667 l 3.916667 0.708333 l 3.958333 0.875000 l 4.083333 0.875000 l 4.083333 1.375000 l 4.291667 1.416667 l 4.291667 2.666667 l 4.083333 2.708333 l 4.083333 3.208333 l 4.125000 3.250000 l 4.458333 3.250000 l 4.500000 3.416667 l 4.833333 3.416667 l 4.833333 3.541667 l 5.000000 3.583333 l 5.041667 3.791667 l 5.375000 3.791667 l 5.375000 3.916667 l 5.541667 3.958333 l 5.583333 4.125000 l 5.916667 4.125000 l 5.916667 4.291667 l 6.083333 4.333333 l 6.125000 4.500000 l 6.416667 4.500000 l 6.458333 4.666667 l 6.625000 4.666667 l 6.625000 4.833333 l 6.791667 4.875000 l 6.791667 5.000000 l 6.958333 5.041667 l 7.000000 5.208333 l 7.166667 5.208333 l 7.166667 5.333333 l 7.333333 5.375000 l 7.333333 5.541667 l 7.500000 5.583333 l 7.541667 5.750000 l 7.875000 5.750000 l 7.875000 5.875000 l 8.041667 5.916667 l 8.041667 6.083333 l 8.250000 6.125000 l 8.250000 6.250000 l 8.416667 6.291667 l 8.458333 6.458333 l 8.583333 6.458333 l h 1.625000 3.583333 m 2.666667 3.583333 l 2.708333 3.416667 l 3.000000 3.416667 l 3.041667 3.250000 l 3.208333 3.250000 l 3.250000 3.041667 l 3.416667 3.000000 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.625000 l 3.041667 1.583333 l 3.041667 1.416667 l 2.875000 1.375000 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.500000 1.041667 l 2.458333 0.833333 l 1.625000 0.833333 l 1.583333 1.041667 l 1.458333 1.041667 l 1.416667 1.208333 l 1.250000 1.208333 l 1.208333 1.375000 l 1.041667 1.416667 l 1.041667 1.583333 l 0.875000 1.625000 l 0.875000 1.750000 l 0.666667 1.791667 l 0.666667 2.458333 l 0.875000 2.500000 l 0.875000 2.833333 l 1.041667 2.875000 l 1.041667 3.000000 l 1.208333 3.041667 l 1.208333 3.208333 l 1.416667 3.250000 l 1.416667 3.375000 l 1.583333 3.416667 l h f* Q}\kern8.583333bp}}
\GaussNewcommand{\CometThreeSixNineB}{\hbox{\vrule width0pt height8.083333bp depth0pt\pdfliteral{q 0 g 8.416667 7.541667 m 8.083333 7.541667 l 8.083333 7.375000 l 7.916667 7.333333 l 7.916667 7.208333 l 7.750000 7.166667 l 7.708333 7.000000 l 7.583333 7.000000 l 7.541667 6.791667 l 7.375000 6.791667 l 7.333333 6.625000 l 7.041667 6.625000 l 7.000000 6.666667 l 7.000000 7.000000 l 7.166667 7.041667 l 7.208333 7.208333 l 7.541667 7.208333 l 7.541667 7.333333 l 7.708333 7.375000 l 7.708333 7.708333 l 7.583333 7.708333 l 7.541667 7.875000 l 6.666667 7.875000 l 6.625000 7.708333 l 6.291667 7.708333 l 6.250000 7.541667 l 5.958333 7.541667 l 5.916667 7.708333 l 5.750000 7.708333 l 5.708333 7.875000 l 5.541667 7.916667 l 5.541667 8.083333 l 5.208333 8.083333 l 5.166667 7.875000 l 4.875000 7.875000 l 4.833333 7.708333 l 4.666667 7.708333 l 4.666667 7.583333 l 4.500000 7.541667 l 4.500000 7.375000 l 4.333333 7.333333 l 4.291667 7.166667 l 4.125000 7.166667 l 4.125000 7.041667 l 3.958333 7.000000 l 3.958333 6.833333 l 3.791667 6.791667 l 3.750000 6.625000 l 3.583333 6.625000 l 3.583333 6.291667 l 3.416667 6.250000 l 3.416667 6.125000 l 3.250000 6.083333 l 3.208333 5.916667 l 3.041667 5.916667 l 3.041667 5.750000 l 2.875000 5.708333 l 2.875000 5.416667 l 2.708333 5.375000 l 2.708333 5.208333 l 2.541667 5.166667 l 2.500000 5.000000 l 2.333333 5.000000 l 2.333333 4.875000 l 2.166667 4.833333 l 2.125000 4.666667 l 2.000000 4.666667 l 1.958333 4.458333 l 1.791667 4.458333 l 1.750000 4.291667 l 1.250000 4.291667 l 1.208333 4.125000 l 0.916667 4.125000 l 0.916667 3.958333 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.500000 3.583333 l 0.375000 3.583333 l 0.375000 3.250000 l 0.166667 3.208333 l 0.166667 2.708333 l 0.000000 2.666667 l 0.000000 1.625000 l 0.166667 1.583333 l 0.166667 1.250000 l 0.333333 1.250000 l 0.375000 1.083333 l 0.541667 1.041667 l 0.541667 0.708333 l 0.666667 0.708333 l 0.708333 0.541667 l 1.041667 0.541667 l 1.083333 0.375000 l 1.250000 0.333333 l 1.250000 0.208333 l 1.458333 0.166667 l 1.458333 0.000000 l 3.000000 0.000000 l 3.000000 0.166667 l 3.208333 0.208333 l 3.208333 0.333333 l 3.375000 0.375000 l 3.375000 0.500000 l 3.541667 0.541667 l 3.583333 0.708333 l 3.750000 0.708333 l 3.750000 0.875000 l 3.916667 0.916667 l 3.958333 1.083333 l 4.083333 1.083333 l 4.083333 1.416667 l 4.291667 1.458333 l 4.291667 2.500000 l 4.083333 2.541667 l 4.083333 3.041667 l 4.291667 3.083333 l 4.333333 3.250000 l 4.625000 3.250000 l 4.666667 3.416667 l 5.166667 3.416667 l 5.166667 3.583333 l 5.375000 3.625000 l 5.416667 3.791667 l 5.708333 3.791667 l 5.708333 3.916667 l 5.916667 3.958333 l 5.916667 4.125000 l 6.083333 4.166667 l 6.083333 4.291667 l 6.250000 4.333333 l 6.291667 4.500000 l 6.458333 4.500000 l 6.458333 4.666667 l 6.625000 4.708333 l 6.625000 4.833333 l 6.791667 4.875000 l 6.833333 5.041667 l 7.000000 5.041667 l 7.000000 5.166667 l 7.166667 5.208333 l 7.166667 5.375000 l 7.333333 5.416667 l 7.375000 5.583333 l 7.541667 5.583333 l 7.541667 5.708333 l 7.708333 5.750000 l 7.750000 5.958333 l 8.041667 5.958333 l 8.083333 6.125000 l 8.250000 6.125000 l 8.250000 6.250000 l 8.416667 6.291667 l 8.416667 6.458333 l 8.583333 6.500000 l 8.583333 6.791667 l 8.791667 6.833333 l 8.791667 7.166667 l 8.625000 7.166667 l 8.583333 7.333333 l 8.416667 7.375000 l h 1.458333 3.625000 m 2.125000 3.625000 l 2.166667 3.416667 l 2.833333 3.416667 l 2.875000 3.250000 l 3.000000 3.250000 l 3.041667 3.083333 l 3.208333 3.083333 l 3.250000 2.875000 l 3.416667 2.833333 l 3.416667 2.541667 l 3.250000 2.500000 l 3.250000 1.625000 l 3.041667 1.583333 l 3.041667 1.458333 l 2.875000 1.416667 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.166667 1.041667 l 2.125000 0.875000 l 1.250000 0.875000 l 1.208333 1.041667 l 1.041667 1.083333 l 1.041667 1.416667 l 0.916667 1.416667 l 0.875000 1.583333 l 0.666667 1.625000 l 0.666667 1.958333 l 0.500000 2.000000 l 0.500000 2.500000 l 0.666667 2.541667 l 0.666667 2.833333 l 0.875000 2.875000 l 0.875000 3.041667 l 1.041667 3.083333 l 1.041667 3.208333 l 1.208333 3.250000 l 1.250000 3.416667 l 1.416667 3.416667 l h 3.916667 5.416667 m 3.958333 5.375000 l 3.958333 5.041667 l 3.791667 5.000000 l 3.750000 4.833333 l 3.583333 4.833333 l 3.541667 4.666667 l 3.250000 4.666667 l 3.250000 4.500000 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.000000 l 3.375000 5.041667 l 3.416667 5.208333 l 3.750000 5.208333 l 3.750000 5.375000 l h 6.833333 6.458333 m 6.833333 6.291667 l 6.666667 6.250000 l 6.666667 6.125000 l 6.500000 6.083333 l 6.458333 5.916667 l 6.291667 5.916667 l 6.291667 5.750000 l 6.125000 5.708333 l 6.125000 5.583333 l 5.958333 5.541667 l 5.916667 5.375000 l 5.750000 5.375000 l 5.708333 5.166667 l 5.416667 5.166667 l 5.375000 5.000000 l 5.208333 5.000000 l 5.208333 4.875000 l 5.041667 4.833333 l 5.000000 4.666667 l 4.875000 4.666667 l 4.875000 4.500000 l 4.666667 4.458333 l 4.666667 4.333333 l 4.500000 4.291667 l 4.500000 4.166667 l 4.333333 4.125000 l 4.333333 3.958333 l 4.125000 3.916667 l 4.125000 3.791667 l 3.958333 3.750000 l 3.916667 3.583333 l 3.583333 3.583333 l 3.541667 3.750000 l 3.375000 3.791667 l 3.375000 3.916667 l 3.541667 3.958333 l 3.541667 4.125000 l 3.750000 4.166667 l 3.791667 4.333333 l 4.083333 4.333333 l 4.125000 4.500000 l 4.291667 4.500000 l 4.333333 4.708333 l 4.625000 4.708333 l 4.666667 4.875000 l 4.833333 4.875000 l 4.833333 5.000000 l 5.000000 5.041667 l 5.041667 5.208333 l 5.166667 5.208333 l 5.166667 5.375000 l 5.375000 5.416667 l 5.375000 5.541667 l 5.541667 5.583333 l 5.541667 5.708333 l 5.708333 5.750000 l 5.708333 5.916667 l 5.916667 5.958333 l 5.916667 6.083333 l 6.083333 6.125000 l 6.125000 6.291667 l 6.458333 6.291667 l 6.500000 6.500000 l 6.791667 6.500000 l h 5.541667 7.041667 m 5.583333 7.000000 l 5.583333 6.666667 l 5.416667 6.625000 l 5.375000 6.458333 l 5.208333 6.458333 l 5.208333 6.291667 l 5.041667 6.250000 l 5.041667 6.125000 l 4.875000 6.083333 l 4.833333 5.916667 l 4.666667 5.916667 l 4.666667 5.750000 l 4.500000 5.708333 l 4.500000 5.583333 l 4.333333 5.541667 l 4.291667 5.375000 l 3.958333 5.375000 l 3.916667 5.541667 l 4.083333 5.583333 l 4.083333 5.916667 l 4.291667 5.958333 l 4.333333 6.125000 l 4.625000 6.125000 l 4.625000 6.250000 l 4.833333 6.291667 l 4.833333 6.458333 l 5.000000 6.500000 l 5.000000 6.625000 l 5.166667 6.666667 l 5.208333 6.833333 l 5.375000 6.833333 l 5.416667 7.041667 l h f* Q}\kern8.791667bp}}
\GaussNewcommand{\CometThreeSixNineC}{\hbox{\vrule width0pt height8.250000bp depth0pt\pdfliteral{q 0 g 8.625000 7.541667 m 8.458333 7.541667 l 8.416667 7.708333 l 8.125000 7.708333 l 8.125000 7.583333 l 7.916667 7.541667 l 7.875000 7.375000 l 7.583333 7.375000 l 7.583333 7.041667 l 7.375000 7.000000 l 7.333333 6.833333 l 7.041667 6.833333 l 7.041667 6.666667 l 6.833333 6.625000 l 6.833333 6.500000 l 6.666667 6.458333 l 6.625000 6.291667 l 6.500000 6.291667 l 6.500000 6.125000 l 6.291667 6.083333 l 6.291667 5.958333 l 6.125000 5.916667 l 6.083333 5.750000 l 5.958333 5.750000 l 5.958333 5.583333 l 5.750000 5.541667 l 5.750000 5.416667 l 5.583333 5.375000 l 5.541667 5.208333 l 5.416667 5.208333 l 5.416667 5.041667 l 5.250000 5.000000 l 5.208333 4.833333 l 5.041667 4.833333 l 5.000000 4.666667 l 4.875000 4.666667 l 4.833333 4.458333 l 4.500000 4.458333 l 4.500000 4.333333 l 4.333333 4.291667 l 4.291667 4.125000 l 4.166667 4.125000 l 4.125000 3.916667 l 3.958333 3.916667 l 3.916667 3.750000 l 3.625000 3.750000 l 3.583333 3.916667 l 3.375000 3.958333 l 3.416667 4.166667 l 3.583333 4.166667 l 3.625000 4.333333 l 3.916667 4.333333 l 3.958333 4.500000 l 4.125000 4.500000 l 4.125000 4.666667 l 4.291667 4.708333 l 4.291667 4.833333 l 4.458333 4.875000 l 4.500000 5.041667 l 4.666667 5.041667 l 4.666667 5.208333 l 4.833333 5.250000 l 4.875000 5.416667 l 5.208333 5.416667 l 5.208333 5.541667 l 5.375000 5.583333 l 5.375000 5.750000 l 5.541667 5.791667 l 5.541667 5.916667 l 5.708333 5.958333 l 5.750000 6.125000 l 5.916667 6.125000 l 5.916667 6.291667 l 6.083333 6.333333 l 6.083333 6.458333 l 6.250000 6.500000 l 6.291667 6.666667 l 6.458333 6.666667 l 6.500000 6.875000 l 6.791667 6.875000 l 6.833333 7.041667 l 7.000000 7.041667 l 7.000000 7.166667 l 7.166667 7.208333 l 7.166667 7.375000 l 7.333333 7.416667 l 7.375000 7.583333 l 7.708333 7.583333 l 7.708333 7.708333 l 7.541667 7.750000 l 7.541667 8.083333 l 6.666667 8.083333 l 6.625000 7.916667 l 6.291667 7.916667 l 6.291667 7.750000 l 6.125000 7.708333 l 6.083333 7.541667 l 5.916667 7.583333 l 5.916667 7.916667 l 5.750000 7.916667 l 5.708333 8.083333 l 5.541667 8.125000 l 5.541667 8.250000 l 5.041667 8.250000 l 5.000000 8.083333 l 4.708333 8.083333 l 4.666667 7.916667 l 4.500000 7.916667 l 4.500000 7.583333 l 4.333333 7.541667 l 4.333333 7.416667 l 4.166667 7.375000 l 4.166667 7.208333 l 3.958333 7.166667 l 3.958333 7.041667 l 3.791667 7.000000 l 3.750000 6.833333 l 3.625000 6.833333 l 3.625000 6.500000 l 3.416667 6.458333 l 3.416667 6.333333 l 3.250000 6.291667 l 3.250000 6.125000 l 3.083333 6.083333 l 3.041667 5.916667 l 2.875000 5.916667 l 2.833333 5.750000 l 2.708333 5.750000 l 2.708333 5.416667 l 2.541667 5.375000 l 2.500000 5.208333 l 2.333333 5.208333 l 2.333333 5.041667 l 2.166667 5.000000 l 2.166667 4.875000 l 2.000000 4.833333 l 1.958333 4.666667 l 1.625000 4.666667 l 1.583333 4.458333 l 1.083333 4.458333 l 1.083333 4.333333 l 0.916667 4.291667 l 0.875000 4.125000 l 0.708333 4.125000 l 0.708333 3.958333 l 0.541667 3.916667 l 0.500000 3.750000 l 0.375000 3.750000 l 0.375000 3.458333 l 0.208333 3.416667 l 0.208333 2.708333 l 0.000000 2.666667 l 0.000000 1.458333 l 0.166667 1.458333 l 0.208333 1.291667 l 0.375000 1.250000 l 0.375000 0.916667 l 0.500000 0.916667 l 0.541667 0.750000 l 0.708333 0.708333 l 0.708333 0.541667 l 0.916667 0.500000 l 0.916667 0.375000 l 1.416667 0.375000 l 1.458333 0.208333 l 1.958333 0.208333 l 2.000000 0.000000 l 2.833333 0.000000 l 2.833333 0.166667 l 3.041667 0.208333 l 3.083333 0.375000 l 3.375000 0.375000 l 3.416667 0.541667 l 3.583333 0.541667 l 3.583333 0.708333 l 3.750000 0.750000 l 3.750000 1.041667 l 3.916667 1.083333 l 3.958333 1.291667 l 4.125000 1.291667 l 4.125000 1.791667 l 4.291667 1.833333 l 4.291667 2.500000 l 4.125000 2.541667 l 4.125000 2.875000 l 3.958333 2.875000 l 3.916667 3.041667 l 4.125000 3.083333 l 4.125000 3.208333 l 4.291667 3.250000 l 4.291667 3.416667 l 4.458333 3.458333 l 4.500000 3.625000 l 4.666667 3.625000 l 4.708333 3.791667 l 5.000000 3.791667 l 5.041667 3.958333 l 5.375000 3.958333 l 5.375000 4.125000 l 5.541667 4.166667 l 5.541667 4.291667 l 5.708333 4.333333 l 5.750000 4.500000 l 5.916667 4.500000 l 5.916667 4.666667 l 6.083333 4.708333 l 6.125000 4.875000 l 6.458333 4.875000 l 6.458333 5.000000 l 6.625000 5.041667 l 6.625000 5.208333 l 6.791667 5.250000 l 6.833333 5.416667 l 7.166667 5.416667 l 7.166667 5.541667 l 7.333333 5.583333 l 7.333333 5.750000 l 7.541667 5.791667 l 7.541667 5.916667 l 7.708333 5.958333 l 7.750000 6.125000 l 7.875000 6.125000 l 7.916667 6.333333 l 8.250000 6.333333 l 8.250000 6.458333 l 8.416667 6.500000 l 8.458333 6.666667 l 8.625000 6.666667 l h 1.458333 3.791667 m 2.500000 3.791667 l 2.541667 3.625000 l 2.833333 3.625000 l 2.875000 3.458333 l 3.208333 3.458333 l 3.250000 3.416667 l 3.250000 3.083333 l 3.416667 3.041667 l 3.416667 2.541667 l 3.250000 2.500000 l 3.250000 1.833333 l 3.083333 1.791667 l 3.041667 1.583333 l 2.875000 1.583333 l 2.875000 1.291667 l 2.708333 1.250000 l 2.666667 1.041667 l 1.250000 1.041667 l 1.208333 1.250000 l 1.083333 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 1.791667 l 0.666667 1.833333 l 0.666667 3.041667 l 0.875000 3.083333 l 0.875000 3.208333 l 1.041667 3.250000 l 1.041667 3.416667 l 1.208333 3.458333 l 1.250000 3.625000 l 1.416667 3.625000 l h 5.750000 7.375000 m 5.750000 7.041667 l 5.583333 7.000000 l 5.541667 6.833333 l 5.416667 6.833333 l 5.416667 6.666667 l 5.250000 6.625000 l 5.208333 6.458333 l 5.041667 6.458333 l 5.041667 6.333333 l 4.875000 6.291667 l 4.875000 6.125000 l 4.708333 6.083333 l 4.666667 5.916667 l 4.500000 5.916667 l 4.500000 5.791667 l 4.333333 5.750000 l 4.333333 5.583333 l 4.166667 5.541667 l 4.125000 5.375000 l 3.958333 5.375000 l 3.958333 5.250000 l 3.791667 5.208333 l 3.791667 5.041667 l 3.625000 5.000000 l 3.583333 4.833333 l 3.416667 4.833333 l 3.375000 4.666667 l 2.875000 4.666667 l 2.833333 4.708333 l 2.833333 4.833333 l 3.041667 4.875000 l 3.041667 5.000000 l 3.208333 5.041667 l 3.208333 5.208333 l 3.375000 5.250000 l 3.416667 5.416667 l 3.583333 5.416667 l 3.583333 5.541667 l 3.750000 5.583333 l 3.750000 5.750000 l 3.916667 5.791667 l 3.958333 5.958333 l 4.125000 5.958333 l 4.125000 6.083333 l 4.291667 6.125000 l 4.291667 6.291667 l 4.458333 6.333333 l 4.500000 6.500000 l 4.666667 6.500000 l 4.666667 6.625000 l 4.833333 6.666667 l 4.833333 6.833333 l 5.000000 6.875000 l 5.041667 7.041667 l 5.208333 7.041667 l 5.250000 7.208333 l 5.541667 7.208333 l 5.583333 7.416667 l h f* Q}\kern8.625000bp}}
\GaussNewcommand{\CometThreeSixNineD}{\hbox{\vrule width0pt height8.250000bp depth0pt\pdfliteral{q 0 g 8.416667 7.708333 m 8.083333 7.708333 l 8.083333 7.583333 l 7.916667 7.541667 l 7.916667 7.375000 l 7.750000 7.333333 l 7.708333 7.166667 l 7.541667 7.166667 l 7.541667 7.041667 l 7.375000 7.000000 l 7.375000 6.833333 l 7.208333 6.791667 l 7.166667 6.625000 l 6.833333 6.625000 l 6.833333 6.500000 l 6.666667 6.458333 l 6.666667 6.291667 l 6.458333 6.250000 l 6.458333 6.125000 l 6.291667 6.083333 l 6.250000 5.916667 l 6.125000 5.916667 l 6.125000 5.750000 l 5.958333 5.708333 l 5.916667 5.541667 l 5.750000 5.541667 l 5.750000 5.416667 l 5.583333 5.375000 l 5.583333 5.208333 l 5.416667 5.166667 l 5.375000 5.000000 l 5.208333 5.000000 l 5.208333 4.875000 l 5.041667 4.833333 l 5.041667 4.666667 l 4.875000 4.625000 l 4.833333 4.458333 l 4.500000 4.458333 l 4.500000 4.333333 l 4.333333 4.291667 l 4.333333 4.125000 l 4.125000 4.083333 l 4.125000 3.958333 l 3.958333 3.916667 l 3.916667 3.750000 l 3.583333 3.750000 l 3.541667 3.791667 l 3.541667 4.083333 l 3.750000 4.125000 l 3.791667 4.333333 l 4.083333 4.333333 l 4.125000 4.500000 l 4.291667 4.500000 l 4.291667 4.625000 l 4.458333 4.666667 l 4.458333 4.833333 l 4.625000 4.875000 l 4.666667 5.041667 l 4.833333 5.041667 l 4.833333 5.166667 l 5.000000 5.208333 l 5.000000 5.375000 l 5.166667 5.416667 l 5.208333 5.583333 l 5.375000 5.583333 l 5.375000 5.708333 l 5.541667 5.750000 l 5.541667 5.916667 l 5.708333 5.958333 l 5.750000 6.125000 l 5.916667 6.125000 l 5.958333 6.291667 l 6.250000 6.291667 l 6.250000 6.458333 l 6.416667 6.500000 l 6.458333 6.666667 l 6.625000 6.666667 l 6.625000 6.791667 l 6.791667 6.833333 l 6.791667 7.000000 l 6.958333 7.041667 l 7.000000 7.208333 l 7.166667 7.208333 l 7.166667 7.333333 l 7.333333 7.375000 l 7.375000 7.583333 l 7.500000 7.583333 l 7.500000 8.041667 l 6.833333 8.041667 l 6.833333 7.916667 l 6.666667 7.875000 l 6.625000 7.708333 l 6.291667 7.708333 l 6.291667 7.583333 l 6.125000 7.541667 l 6.125000 7.375000 l 5.958333 7.333333 l 5.958333 7.041667 l 5.750000 7.000000 l 5.750000 6.833333 l 5.583333 6.791667 l 5.583333 6.666667 l 5.416667 6.625000 l 5.375000 6.458333 l 5.041667 6.458333 l 5.041667 6.291667 l 4.875000 6.250000 l 4.833333 6.083333 l 4.666667 6.083333 l 4.666667 5.958333 l 4.500000 5.916667 l 4.500000 5.750000 l 4.333333 5.708333 l 4.291667 5.541667 l 4.125000 5.541667 l 4.125000 5.416667 l 3.958333 5.375000 l 3.958333 5.208333 l 3.791667 5.166667 l 3.750000 5.000000 l 3.583333 5.000000 l 3.583333 4.666667 l 3.541667 4.625000 l 3.250000 4.625000 l 3.208333 4.458333 l 3.041667 4.458333 l 3.000000 4.500000 l 3.000000 4.833333 l 3.208333 4.875000 l 3.208333 5.166667 l 3.375000 5.208333 l 3.375000 5.375000 l 3.541667 5.416667 l 3.583333 5.583333 l 3.916667 5.583333 l 3.916667 5.708333 l 4.083333 5.750000 l 4.083333 5.916667 l 4.291667 5.958333 l 4.291667 6.083333 l 4.458333 6.125000 l 4.500000 6.291667 l 4.625000 6.291667 l 4.625000 6.458333 l 4.833333 6.500000 l 4.833333 6.625000 l 5.000000 6.666667 l 5.000000 7.000000 l 5.166667 7.041667 l 5.208333 7.208333 l 5.375000 7.208333 l 5.375000 7.333333 l 5.541667 7.375000 l 5.541667 7.541667 l 5.708333 7.583333 l 5.750000 7.750000 l 5.916667 7.750000 l 5.916667 8.041667 l 5.750000 8.041667 l 5.708333 8.250000 l 5.208333 8.250000 l 5.166667 8.041667 l 4.875000 8.041667 l 4.833333 7.875000 l 4.666667 7.875000 l 4.666667 7.750000 l 4.500000 7.708333 l 4.458333 7.541667 l 4.333333 7.541667 l 4.333333 7.208333 l 4.125000 7.166667 l 4.125000 7.041667 l 3.958333 7.000000 l 3.958333 6.833333 l 3.791667 6.791667 l 3.750000 6.625000 l 3.583333 6.625000 l 3.583333 6.291667 l 3.416667 6.250000 l 3.416667 6.125000 l 3.250000 6.083333 l 3.208333 5.916667 l 3.041667 5.916667 l 3.041667 5.750000 l 2.875000 5.708333 l 2.875000 5.583333 l 2.708333 5.541667 l 2.666667 5.375000 l 2.500000 5.375000 l 2.500000 5.041667 l 2.333333 5.000000 l 2.291667 4.833333 l 2.166667 4.833333 l 2.166667 4.666667 l 1.958333 4.625000 l 1.916667 4.458333 l 1.416667 4.458333 l 1.375000 4.291667 l 1.083333 4.291667 l 1.083333 4.125000 l 0.916667 4.083333 l 0.875000 3.916667 l 0.708333 3.916667 l 0.708333 3.791667 l 0.541667 3.750000 l 0.500000 3.541667 l 0.375000 3.541667 l 0.375000 3.083333 l 0.166667 3.041667 l 0.166667 2.708333 l 0.000000 2.666667 l 0.000000 1.625000 l 0.166667 1.583333 l 0.166667 1.250000 l 0.375000 1.208333 l 0.375000 0.916667 l 0.541667 0.875000 l 0.541667 0.708333 l 0.666667 0.708333 l 0.708333 0.541667 l 1.041667 0.541667 l 1.083333 0.375000 l 1.375000 0.375000 l 1.416667 0.166667 l 2.125000 0.166667 l 2.166667 0.000000 l 2.666667 0.000000 l 2.708333 0.166667 l 3.000000 0.166667 l 3.041667 0.375000 l 3.375000 0.375000 l 3.375000 0.500000 l 3.541667 0.541667 l 3.583333 0.708333 l 3.750000 0.708333 l 3.750000 0.875000 l 3.916667 0.916667 l 3.958333 1.083333 l 4.083333 1.083333 l 4.083333 1.583333 l 4.291667 1.625000 l 4.291667 2.666667 l 4.083333 2.708333 l 4.083333 3.208333 l 4.291667 3.250000 l 4.291667 3.375000 l 4.458333 3.416667 l 4.500000 3.583333 l 4.833333 3.583333 l 4.833333 3.750000 l 5.000000 3.791667 l 5.000000 3.916667 l 5.166667 3.958333 l 5.208333 4.125000 l 5.541667 4.125000 l 5.541667 4.291667 l 5.708333 4.333333 l 5.750000 4.500000 l 5.916667 4.500000 l 5.958333 4.666667 l 6.250000 4.666667 l 6.250000 4.833333 l 6.416667 4.875000 l 6.458333 5.041667 l 6.625000 5.041667 l 6.625000 5.166667 l 6.791667 5.208333 l 6.833333 5.416667 l 7.166667 5.416667 l 7.166667 5.541667 l 7.333333 5.583333 l 7.375000 5.750000 l 7.500000 5.750000 l 7.500000 5.916667 l 7.708333 5.958333 l 7.708333 6.083333 l 7.875000 6.125000 l 7.916667 6.291667 l 8.041667 6.291667 l 8.083333 6.500000 l 8.416667 6.500000 l 8.416667 6.625000 l 8.583333 6.666667 l 8.583333 7.541667 l 8.458333 7.541667 l h 1.625000 3.791667 m 2.125000 3.791667 l 2.166667 3.583333 l 2.833333 3.583333 l 2.875000 3.416667 l 3.041667 3.375000 l 3.041667 3.250000 l 3.208333 3.250000 l 3.250000 3.083333 l 3.416667 3.041667 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.791667 l 3.041667 1.750000 l 3.041667 1.458333 l 2.875000 1.416667 l 2.875000 1.250000 l 2.708333 1.208333 l 2.666667 1.041667 l 2.166667 1.041667 l 2.125000 0.875000 l 1.416667 0.875000 l 1.375000 1.041667 l 1.250000 1.041667 l 1.208333 1.208333 l 1.041667 1.250000 l 1.041667 1.416667 l 0.875000 1.458333 l 0.875000 1.750000 l 0.666667 1.791667 l 0.666667 2.833333 l 0.875000 2.875000 l 0.875000 3.041667 l 1.041667 3.083333 l 1.041667 3.375000 l 1.083333 3.416667 l 1.375000 3.416667 l 1.416667 3.583333 l 1.583333 3.583333 l h f* Q}\kern8.583333bp}}

\par\indent Mit einem Kreismikrometer erhielt Herr Professor \textsc{Gauss} fünf Positionen des Kometen.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}
\Needspace{8\baselineskip}\par\indent Von \textsc{Harding} erhielten wir eine Meridianbeobachtung des Kometen
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{17\baselineskip}\SourceLeaf{370}\par\indent Aus den Beobachtungen vom 7., 9. und 11. April berechneten Professor \textsc{Gauss} und sein geschickter Schüler, Herr \textsc{Enke}, folgende Elemente:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\par\indent Kurz darauf erhielten wir von \textsc{Gauss} einen zweiten Satz von Elementen, berechnet aus den Beobachtungen vom 7., 11. und 14. April:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Rückläufige Bewegung.

\par\indent Bei der Übersendung schrieb uns \textsc{Gauss}, dass auch diese Elemente schon wieder verbessert werden müssten, da sie am 21. April bereits um $9^{\prime}$ abwichen. Herr \textsc{Enke} arbeitet jetzt an dieser Verbesserung.
\clearpage
%
\pdfbookmark[1]{Instrumente (10. Mai 1813)}{de-instruments1813may}
\clearpage\fancyhead[L]{\small INSTRUMENTE.}\hypertarget{native-370-lower}{}\label{native-370-lower}
\begin{center}\textbf{INSTRUMENTE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 75. Seite 745\;..\;752. 10. Mai 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In der Sitzung der Königlichen Sozietät der Wissenschaften am 3. April, in der Professor \textsc{Eichhorn} den Vortrag hielt, berichtete Professor \textsc{Gauss} über zwei neue astronomische Instrumente. Die hiesige Sternwarte erhielt sie vor einigen Monaten aus der Werkstatt des berühmten Instrumentenbauers, Herrn Salinenrat \textsc{Reichenbach} in München. Professor \textsc{Gauss} legte zugleich die ersten damit angestellten Beobachtungen vor.

\par\indent Das \emph{erste} ist ein Repetitionskreis mit zwei Fernrohren und einem Durchmesser von 12 Zoll. An diesem Kunstwerk bewundert man die Feinheit und Genauigkeit der Teilung, die fast unglaubliche Empfindlichkeit der Libellen und die Vollkommenheit der Fernrohre ebenso wie die Präzision und Schönheit der Ausarbeitung aller einzelnen Teile des Instruments, die Leichtigkeit seiner vielen Bewegungen und die verschiedenen sinnreich angeordneten Vorrichtungen, mit denen der geniale Instrumentenbauer dem Beobachter die Arbeit erleichtert hat.

\par\indent Der Hauptkreis ist auf eingelegtem Silber unmittelbar von 5 zu 5 Minuten geteilt. Jeder der vier Nonien unterteilt einen solchen Abschnitt wiederum in 75 Teile, also von 4 zu 4 Sekunden. Die Nonien stehen im rechten Winkel zueinander und befinden sich in derselben Ebene wie der Gradbogen auf einem vollständigen zweiten Kreis. Dieser bewegt sich innerhalb des ersten so vollkommen konzentrisch, dass er ihn, obwohl mit bloßem Auge gar kein Zwischenraum wahrnehmbar ist, \SourceLeaf{371}nirgends berührt und sich daher mit größter Leichtigkeit bewegen lässt. Auch durch die absichtlich etwas schräg gestellten Mikroskope erkennt man den Zwischenraum nicht. Die Striche der Nonien scheinen unmittelbar an die Striche des Gradbogens anzustoßen. Das erhöht die Ablesegenauigkeit beträchtlich, ebenso wie die zweckmäßige Beleuchtung und die außerordentliche Feinheit und Gleichmäßigkeit der Teilstriche. Man kann ohne Weiteres 2, nötigenfalls sogar einzelne Sekunden schätzen. Die vier Nonien weichen nie um mehr als ein paar Sekunden voneinander ab. Das beweist sowohl das Fehlen jeder merklichen Exzentrizität als auch die unübertreffliche Genauigkeit der Teilung selbst.

\begingroup\rightskip=0pt plus 1em \par\indent Die drei zum Kreis gehörigen Libellen sind außerordentlich empfindlich. Die Hauptlibelle am hinteren Fernrohr gibt bei einer Neigung um eine Sekunde einen Ausschlag von mehr als einer Pariser Linie. Die äußerst geringe und doch gleichmäßige Krümmung im Innern der Glasröhre setzt einen Radius von mehr als 1400 Fuß voraus und ließ sich nur durch sehr kunstvolle und sorgfältige Bearbeitung erreichen. Um diese Krümmung zu erhalten, wurden die Glasröhren an beiden Enden mit genau eingeschliffenen Glasstöpseln, über die noch eine Blasenhaut gezogen ist, vollkommen verschlossen, ohne die Enden zuzuschmelzen.\par\endgroup

\par\indent Die beiden Fernrohre sind nur 16 Zoll lang und haben eine Öffnung von 15 Linien. Dennoch sind sie von ganz ausgezeichneter Güte, vollkommen achromatisch und vertragen dank ihrer außerordentlichen Präzision starke Vergrößerungen. Daher lässt sich mit großer Schärfe auf die feinen, im Brennpunkt eingezogenen Spinnfäden zielen. Das vordere Fernrohr hat ein prismatisches Okular, sodass das Auge bei der Höhenmessung immer durch horizontale Strahlen blickt. Hoch stehende Sterne lassen sich daher ebenso bequem beobachten wie tief stehende. Der Lichtverlust ist dabei fast unmerklich.

\par\indent Alle Schrauben für die Feineinstellung sind mit größter Präzision gearbeitet. Sie sprechen auf die leiseste Berührung sofort richtig an, und besondere Bremsschrauben verhindern auch künftig jedes Spiel. Ihre Gewinde sind so fein, dass auf einen Zoll mehr als 100 Gänge kommen.

\par\indent Da hier nicht der Ort für eine vollständige Beschreibung des Instruments ist, übergehen wir mehrere ebenso sinnreiche wie zweckmäßige Vorrichtungen, die den \textsc{Reichenbach}schen Kreisen eigen sind. Dazu gehören die Mittel, die Kreisebene ganz genau senkrecht zu stellen, Gegenstände leicht aufzufinden und ins Gesichtsfeld zu bringen und dergleichen.

\par\indent Mehrere Umstände verzögerten den Beginn der astronomischen Beobachtungen mit diesem Kreis bis Mitte März. Professor \textsc{Gauss} hat seither mit Unterstützung von Professor \textsc{Harding} beobachtet, der die Libelle einstellte. Als Beispiel teilen wir hier die Ergebnisse für die Polhöhe mit, die sich aus den beobachteten unteren Kulminationen des Polarsterns ergeben haben. Ihre gute Übereinstimmung bezeugt am besten die Vorzüglichkeit des Instruments.

\Needspace{13\baselineskip}\begin{center}Polhöhe der Göttinger Sternwarte aus Beobachtungen des Polarsterns bei der unteren Kulmination\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{ll|c|r}
& 1813 & \shortstack{Anzahl der\\Beobachtungen} &\\\hline
März & 20 & 10 & $51^{\circ}\;31^{\prime}\;54^{\prime\prime}86$\\
& 22 & 18 & $55.73$\\
& 26 & 18 & $57.41$\\
& 31 & 18 & $56.25$\\
April & 3 & 18 & $56.55$\\
& 7 & 32 & $55.20$\\
& 8 & 22 & $57.33$\\
\end{tabular}\end{center}

\par\indent\SourceLeaf{372}Das Mittel aus allen 136 Beobachtungen beträgt $51^{\circ}\,31^{\prime}\,56^{\prime\prime}20$. Das äußerste Ergebnis weicht davon nur um $1^{\prime\prime}34$ ab. Für die Reduktion auf den Mittelpunkt der Sternwarte sind davon noch $0^{\prime\prime}16$ abzuziehen. Damit beträgt ihre Polhöhe $51^{\circ}\,31^{\prime}\,56^{\prime\prime}04$, nur $2^{\prime\prime}$ mehr als von \textsc{Tob. Meyer} bestimmt. Dieses Ergebnis hängt noch von der Deklination des Polarsterns ab, für die die Bestimmung von Herrn von \textsc{Zach} zugrunde gelegt wurde. Sobald sich der Polarstern bei der oberen Kulmination beobachten lässt, wird es sich daher vielleicht noch ändern, aber gewiss nur sehr wenig. Hätte man für die Deklination das Mittel aus den Bestimmungen der Herren von \textsc{Zach}, \textsc{Oriani}, \textsc{Bouvard} und \textsc{Pond} zugrunde gelegt (deren Extremwerte nur um $\frac{3}{4}$ Sekunden voneinander abweichen), oder die Bestimmung von \textsc{Pond} allein, die mit diesem Mittel genau übereinstimmt, so wäre die Polhöhe um weitere $0^{\prime\prime}44$ kleiner ausgefallen.

\par\indent Das \emph{zweite} Instrument, in seiner Art ein ebenso bewundernswertes Meisterwerk, ist ein Repetitionstheodolit von 8 Zoll Durchmesser. Der Horizontalkreis ist unmittelbar von 10 zu 10 Minuten geteilt. Jeder der vier Nonien gibt $10^{\prime\prime}$ an, kleinere Teile lassen sich noch schätzen. Auch hier liegen die Nonien auf einer vollständigen Kreisscheibe innerhalb des geteilten Kreises und in derselben Ebene. Der innere Kreis oder Noniuskreis trägt zwei Stützen, auf denen das Hauptfernrohr von 12 Zoll Länge und 13 Linien Öffnung wie bei einem Passageninstrument an einer horizontalen Achse aufgehängt ist, die in zwei vollkommen gleiche zylindrische Stahlzapfen ausläuft. Wie bei einem Meridianfernrohr lässt sich seine Visierlinie durch Umlegen ganz genau senkrecht zu dieser Achse ausrichten. Eine an die Achse anzuhängende Libelle dient dazu, die Kreisebene waagerecht und die Achse parallel zu ihr zu stellen. Bei dieser Libelle ergibt 1 Sekunde einen Ausschlag von einer halben Linie. Ehe das Fernrohr den Horizontalkreis berührt, lässt es sich bis zu $40^{\circ}$ über und unter den Horizont neigen. Diese Neigung wird an einem eigenen Vertikalkreis von 5 Zoll Durchmesser gemessen, dessen Nonius einzelne Minuten angibt und an dem sich noch halbe oder Drittelminuten schätzen lassen. Das zweite, untere Fernrohr ist dem oberen ganz gleich, dient aber nur als Kontrollfernrohr, um den unveränderten Stand des Instruments zu prüfen. Es ist erstaunlich, wie genau sich mit einem so kleinen Instrument Winkel messen. lassen. Einzelmessungen geben die Winkel stets bis auf wenige Sekunden genau, und durch Repetition lassen sich ihre wahren Werte bis auf $1^{\prime\prime}$, höchstens $2^{\prime\prime}$, sicher bestimmen. Für den astronomischen Gebrauch ist besonders wichtig, wie leicht und genau man durch Beobachtung der Sonne oder der Fixsterne (von denen man diejenigen erster Größe leicht am hellen Tag sieht) die Azimute irdischer Gegenstände bestimmen kann. Sind diese für einen bestimmten Standort einmal genau ermittelt, können sie ihrerseits zur bequemen, von der Refraktion unabhängigen Zeitbestimmung dienen. Dieser Vorteil ist besonders in den Wintermonaten an einer Sternwarte ohne Passageninstrument hoch einzuschätzen.

\par\Needspace{10\baselineskip}\indent Besonders erfreulich ist, dass die schönen Fernrohre an diesen Instrumenten ganz deutschen Ursprungs sind. In ihrer Vollkommenheit stehen sie den besten englischen Fernrohren gleicher Abmessungen in nichts nach und übertreffen sie womöglich sogar. Das Flintglas für die Objektive wird in Benedictbeuern hergestellt. --- [Diesem Bericht hat \textsc{Gauss} eine Preisliste der im optischen Institut von \textsc{Reichenbach}, \textsc{Frauenhofer} und von \textsc{Utzschneider} gefertigten optischen Instrumente beigefügt, die in diese Ausgabe seiner Werke nicht aufgenommen wurde.]
\clearpage
%
\pdfbookmark[1]{Komet (5. und 12. Juli 1813)}{de-comet1813jul}
\clearpage\fancyhead[L]{\small KOMET.}\SourceLeaf{373}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXVIII. Seite 97\;..\;99. Juli 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\GaussNewcommand{\CometThreeSevenThree}{\hbox{\vrule width0pt height7.875000bp depth0pt\pdfliteral{q 0 g 8.625000 7.125000 m 8.458333 7.125000 l 8.416667 7.333333 l 8.125000 7.333333 l 8.125000 7.166667 l 7.916667 7.125000 l 7.916667 7.000000 l 7.750000 6.958333 l 7.708333 6.791667 l 7.583333 6.791667 l 7.541667 6.583333 l 7.208333 6.583333 l 7.208333 6.458333 l 7.041667 6.416667 l 7.000000 6.250000 l 6.875000 6.250000 l 6.875000 6.083333 l 6.666667 6.041667 l 6.666667 5.916667 l 6.500000 5.875000 l 6.458333 5.708333 l 6.333333 5.708333 l 6.333333 5.541667 l 6.125000 5.500000 l 6.125000 5.375000 l 5.958333 5.333333 l 5.916667 5.166667 l 5.791667 5.166667 l 5.750000 4.958333 l 5.416667 4.958333 l 5.416667 4.833333 l 5.250000 4.791667 l 5.208333 4.625000 l 5.041667 4.625000 l 5.041667 4.500000 l 4.875000 4.458333 l 4.875000 4.291667 l 4.708333 4.250000 l 4.666667 4.083333 l 4.500000 4.083333 l 4.458333 3.916667 l 4.166667 3.916667 l 4.166667 3.750000 l 3.958333 3.708333 l 3.916667 3.541667 l 3.416667 3.541667 l 3.375000 3.583333 l 3.375000 3.916667 l 3.583333 3.958333 l 3.583333 4.083333 l 3.750000 4.125000 l 3.791667 4.291667 l 3.916667 4.291667 l 3.958333 4.500000 l 4.291667 4.500000 l 4.291667 4.791667 l 4.333333 4.833333 l 4.666667 4.833333 l 4.666667 4.958333 l 4.833333 5.000000 l 4.833333 5.166667 l 5.000000 5.208333 l 5.041667 5.375000 l 5.375000 5.375000 l 5.375000 5.500000 l 5.541667 5.541667 l 5.541667 6.041667 l 5.750000 6.083333 l 5.750000 6.250000 l 5.916667 6.291667 l 5.958333 6.458333 l 6.291667 6.458333 l 6.333333 6.625000 l 6.833333 6.625000 l 6.833333 6.791667 l 7.000000 6.833333 l 7.000000 6.958333 l 7.166667 7.000000 l 7.208333 7.166667 l 7.541667 7.166667 l 7.541667 7.666667 l 6.500000 7.666667 l 6.500000 7.541667 l 6.333333 7.500000 l 6.291667 7.333333 l 6.125000 7.333333 l 6.125000 7.166667 l 5.958333 7.125000 l 5.916667 6.958333 l 5.791667 6.958333 l 5.791667 6.625000 l 5.583333 6.583333 l 5.583333 6.458333 l 5.416667 6.416667 l 5.375000 6.250000 l 5.250000 6.250000 l 5.208333 6.041667 l 5.041667 6.041667 l 5.000000 5.875000 l 4.708333 5.875000 l 4.666667 5.708333 l 4.500000 5.708333 l 4.500000 5.541667 l 4.333333 5.500000 l 4.333333 5.375000 l 4.166667 5.333333 l 4.125000 5.166667 l 3.958333 5.166667 l 3.958333 5.000000 l 3.791667 4.958333 l 3.791667 4.833333 l 3.625000 4.791667 l 3.583333 4.625000 l 3.416667 4.625000 l 3.416667 4.500000 l 3.250000 4.458333 l 3.208333 4.250000 l 2.916667 4.250000 l 2.875000 4.291667 l 2.875000 4.625000 l 3.041667 4.666667 l 3.041667 4.791667 l 3.208333 4.833333 l 3.208333 4.958333 l 3.375000 5.000000 l 3.375000 5.166667 l 3.583333 5.208333 l 3.583333 5.333333 l 3.750000 5.375000 l 3.791667 5.541667 l 3.916667 5.541667 l 3.958333 5.750000 l 4.125000 5.750000 l 4.125000 5.875000 l 4.291667 5.916667 l 4.333333 6.083333 l 4.458333 6.083333 l 4.500000 6.291667 l 4.833333 6.291667 l 4.833333 6.416667 l 5.000000 6.458333 l 5.000000 6.791667 l 5.208333 6.833333 l 5.208333 6.958333 l 5.375000 7.000000 l 5.416667 7.166667 l 5.541667 7.166667 l 5.583333 7.375000 l 5.750000 7.375000 l 5.750000 7.875000 l 5.041667 7.875000 l 5.041667 7.708333 l 4.875000 7.666667 l 4.875000 7.541667 l 4.708333 7.500000 l 4.666667 7.333333 l 4.500000 7.333333 l 4.500000 7.166667 l 4.333333 7.125000 l 4.333333 7.000000 l 4.166667 6.958333 l 4.125000 6.791667 l 3.958333 6.791667 l 3.958333 6.625000 l 3.791667 6.583333 l 3.750000 6.416667 l 3.625000 6.416667 l 3.625000 6.083333 l 3.416667 6.041667 l 3.416667 5.916667 l 3.250000 5.875000 l 3.208333 5.708333 l 3.083333 5.708333 l 3.083333 5.541667 l 2.916667 5.500000 l 2.875000 5.333333 l 2.708333 5.333333 l 2.666667 5.166667 l 2.541667 5.166667 l 2.541667 5.000000 l 2.375000 4.958333 l 2.375000 4.666667 l 2.166667 4.625000 l 2.166667 4.500000 l 2.000000 4.458333 l 1.958333 4.250000 l 1.458333 4.250000 l 1.416667 4.083333 l 1.083333 4.083333 l 1.083333 3.958333 l 0.916667 3.916667 l 0.916667 3.750000 l 0.750000 3.708333 l 0.708333 3.541667 l 0.541667 3.541667 l 0.500000 3.375000 l 0.375000 3.375000 l 0.375000 3.041667 l 0.208333 3.000000 l 0.208333 2.500000 l 0.000000 2.458333 l 0.000000 1.416667 l 0.208333 1.375000 l 0.208333 1.041667 l 0.333333 1.041667 l 0.375000 0.875000 l 0.541667 0.833333 l 0.541667 0.708333 l 0.708333 0.708333 l 0.750000 0.500000 l 0.875000 0.500000 l 0.916667 0.333333 l 1.250000 0.333333 l 1.291667 0.166667 l 1.583333 0.166667 l 1.625000 0.000000 l 2.875000 0.000000 l 2.916667 0.166667 l 3.208333 0.166667 l 3.208333 0.291667 l 3.375000 0.333333 l 3.416667 0.500000 l 3.583333 0.500000 l 3.583333 0.666667 l 3.750000 0.708333 l 3.750000 0.833333 l 3.916667 0.875000 l 3.958333 1.041667 l 4.125000 1.041667 l 4.125000 1.541667 l 4.291667 1.583333 l 4.291667 2.083333 l 4.125000 2.125000 l 4.125000 2.833333 l 3.958333 2.833333 l 3.916667 3.000000 l 4.125000 3.041667 l 4.125000 3.166667 l 4.291667 3.208333 l 4.333333 3.416667 l 4.666667 3.416667 l 4.708333 3.583333 l 5.000000 3.583333 l 5.000000 3.708333 l 5.208333 3.750000 l 5.208333 3.916667 l 5.375000 3.958333 l 5.416667 4.125000 l 5.750000 4.125000 l 5.791667 4.291667 l 6.083333 4.291667 l 6.083333 4.458333 l 6.291667 4.500000 l 6.291667 4.625000 l 6.458333 4.666667 l 6.458333 4.791667 l 6.625000 4.833333 l 6.666667 5.000000 l 6.833333 5.000000 l 6.833333 5.166667 l 7.000000 5.208333 l 7.041667 5.375000 l 7.375000 5.375000 l 7.416667 5.541667 l 7.708333 5.541667 l 7.708333 5.708333 l 7.875000 5.750000 l 7.916667 5.916667 l 8.083333 5.916667 l 8.083333 6.041667 l 8.250000 6.083333 l 8.250000 6.250000 l 8.416667 6.291667 l 8.458333 6.458333 l 8.625000 6.458333 l h 1.833333 3.750000 m 2.125000 3.750000 l 2.166667 3.583333 l 2.666667 3.583333 l 2.708333 3.416667 l 2.875000 3.416667 l 2.916667 3.208333 l 3.041667 3.208333 l 3.083333 3.041667 l 3.208333 3.041667 l 3.250000 2.875000 l 3.416667 2.833333 l 3.416667 2.333333 l 3.250000 2.291667 l 3.250000 1.958333 l 3.083333 1.916667 l 3.083333 1.583333 l 2.916667 1.541667 l 2.916667 1.250000 l 2.708333 1.208333 l 2.708333 1.041667 l 2.541667 1.000000 l 2.500000 0.833333 l 1.291667 0.833333 l 1.250000 1.000000 l 1.083333 1.000000 l 1.041667 1.208333 l 0.875000 1.250000 l 0.875000 1.541667 l 0.708333 1.583333 l 0.708333 1.916667 l 0.500000 1.958333 l 0.500000 2.458333 l 0.708333 2.500000 l 0.708333 3.000000 l 0.875000 3.041667 l 0.916667 3.208333 l 1.041667 3.208333 l 1.083333 3.416667 l 1.416667 3.416667 l 1.458333 3.583333 l 1.791667 3.583333 l h f* Q}\kern8.625000bp}}

\begin{flushright}
Göttingen, 5. und 12. Juli 1813.
\end{flushright}

\par\indent --- --- --- Mit Vergnügen teile ich Ihnen, mein bester Freund, das Verzeichnis der Sterndeklinationen von \textsc{Pond} mit, das ich durch Herrn Dr. \textsc{Olbers} erhalten habe: --- --- ---

\Needspace{16\baselineskip}\par\indent Hier schicke ich Ihnen außerdem die Beobachtungen des Kometen von Dr. \textsc{Olbers}:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mittlere Zeit\\in Bremen} & Rektasz. \CometThreeSevenThree & \shortstack{Südliche\\Deklination}\\\hline
April 14 & $13^{\mathrm u}\;31^{\mathrm m}\;4^{\mathrm s}$ & $266^{\circ}\;42^{\prime}\;51^{\prime\prime}2$ & $0^{\circ}\;34^{\prime}\;22^{\prime\prime}8$\\
15 & $12\;14\;29$ & $265\;48\;47.9$ & $1\;46\;4.5$\\
19 & $11\;38\;0$ & $260\;40\;39.1$ & $8\;15\;23.7$\\
21 & $12\;0\;35$ & $256\;51\;59.3$ & $12\;42\;54.3$\\
24 & $11\;58\;38$ & $248\;43\;57.7$ & $21\;25\;9.8$\\
25 & $11\;41\;30$ & $245\;8\;18.0$ & $24\;49\;2.4$\\
25 & $12\;5\;38$ & $245\;4\;3.0$ & $24\;54\;16.4$\\
\end{tabular}\end{center}

\Needspace{16\baselineskip}\par\indent Herr \textsc{Enke} hat aus meinen Beobachtungen folgende Elemente abgeleitet:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Zeit des Periheldurchgangs 1813 Mai & $.\;.\;.\;.\;.\;.\;.$ & $19.44658$\\\multicolumn{3}{r}{Mittl. Zeit in Göttingen.}\\
Log. des Perihelabstands & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.084969$\\
Länge des Perihels & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $197^{\circ}\;43^{\prime}\;45^{\prime\prime}6$\\
$\AscendingNode$ & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $42\;40\;39.6$\\
Neigung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $81\;2\;28.2$\\
\end{tabular}\end{center}

\noindent Rückläufige Bewegung.
\clearpage
%
\pdfbookmark[1]{Pallas (31. August 1813)}{de-pallas1813aug}
\begingroup
\GaussNewcommand{\PallasSymbol}{\Pallas}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-373-lower}{}\label{native-373-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXVIII. Seite 197\;..\;198. August 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, 31. August 1813.
\end{flushright}

\par\indent --- --- --- Ich sende Ihnen hier meine diesjährigen Beobachtungen der \emph{Pallas}:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mittlere Zeit\\in Göttingen} & Rektasz. $\Pallas$ & Dekl.\\\hline
Juni 28 & $11^{\mathrm u}\;37^{\mathrm m}\;2^{\mathrm s}$ & $327^{\circ}\;2^{\prime}\;13^{\prime\prime}3$ & $+14^{\circ}\;5^{\prime}\;43^{\prime\prime}4$\\
Aug. 16 & $10\;36\;23$ & $319\;50\;54.7$ & $.\;.\;.\;.\;.$\\
19 & $9\;31\;0$ & $319\;17\;10.6$ & $10\;0\;8.4$\\
26 & $9\;23\;7$ & $317\;59\;52.0$ & $8\;44\;35.3$\\
\end{tabular}\end{center}

\Needspace{12\baselineskip}\par\indent Der Vergleich von Herrn \textsc{Nicolai} mit den neuesten Elementen ergibt folgende Ergebnisse:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
\SourceLeaf{374} & \multicolumn{2}{c}{Unterschied}\\
1813 & in Rektasz. & in Dekl.\\\hline
Juni 28 & $+23^{\prime\prime}6$ & $+22^{\prime\prime}4$\\
Aug. 16 & $+35.6$ & $.\;.\;.\;.$\\
19 & $+28.5$ & $+4.5$\\
26 & $+22.4$ & $-4.3$\\
\end{tabular}\end{center}

\par\indent Ich bemerke dazu, dass die Rektaszension vom 16. August nur auf einem einzigen Vergleich beruht. Die Bestimmungen vom 19. und 26. August stützen sich dagegen auf zahlreiche Vergleiche, die ausgezeichnet übereinstimmen.

\clearpage
\endgroup
%
\pdfbookmark[1]{Pallas (4. November 1813)}{de-pallas1813nov}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-374-lower}{}\label{native-374-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 176. Seite 1753\;..\;1755. 4. November 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Die Beobachtungen des vergangenen Jahres bestätigten sehr gut die aus den Störungsrechnungen vorausberechnete Bewegung der \emph{Pallas}. Wir haben damals im 67. und 127. Stück dieser Blätter [S. 349 und 356 dieses Bandes] darüber berichtet. Diese Bestätigung erhöhte das Interesse, mit dem die Astronomen die Wiederkehr dieses Planeten im laufenden Jahr erwarteten. An der hiesigen Sternwarte wurde der Planet am 28. Juni zum ersten Mal wieder beobachtet, genau an der Stelle, die Herr \textsc{Nicolai} schon zwei Jahre zuvor in seiner Ephemeride berechnet hatte. Um die Zeit der Opposition. suchte Professor \textsc{Gauss} so viele Beobachtungen wie möglich zu erhalten. Das außergewöhnlich ungünstige Wetter des vergangenen Sommers erlaubte jedoch nur eine geringe Ausbeute. Trotzdem sind diese Beobachtungen vorzüglich ausgefallen, obwohl sie bei dem schwachen Licht des Planeten, der auch diesmal nur von der 10. Größe war, nur mit dem Kreismikrometer angestellt wurden. Hier folgen alle Beobachtungen von Professor \textsc{Gauss}:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{18\baselineskip}\par\indent Herr \textsc{Burckhardt} und Herr \textsc{von Lindenau} teilten Professor \textsc{Gauss} außerdem folgende wertvolle Beobachtungen mit:

\begin{center}Meridianbeobachtungen der Pallas auf der Sternwarte der Militärschule in Paris.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{11\baselineskip}\begin{center}\leavevmode\SourceLeaf{375}Beobachtungen der Pallas auf der Seeberger Sternwarte:\end{center}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{25\baselineskip}\par\indent Professor \textsc{Gauss} übergab diese Beobachtungen Herrn \textsc{Nicolai}. Dieser geschickte junge Astronom, der nun als Gehilfe von Herrn \textsc{von Lindenau} an der Seeberger Sternwarte angestellt ist, verglich sie zunächst sehr sorgfältig mit den zuletzt verbesserten Elementen und fand die folgende schöne Übereinstimmung:

\begin{center}Abweichung von der Rechnung:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Aus den Beobachtungen vom 15., 17. und 19. August leitete Herr \textsc{Nicolai} folgendes Ergebnis für die Opposition ab:

\begin{center}\emph{Neunte beobachtete Opposition der Pallas.}\end{center}
\begin{center}1813 August 18. $8^{\mathrm u}\;41^{\mathrm m}\;5^{\mathrm s}$ mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent Man vergleiche damit die Vorausberechnung im 127. Stück dieser Anzeigen vom vergangenen Jahr [S. 356 dieses Bandes].

\par\indent Eine erneute Verbesserung der Elemente, um sie auch dieser Opposition noch besser anzupassen, schien Professor \textsc{Gauss} unter diesen Umständen die Mühe nicht wert zu sein.
\clearpage
%
\pdfbookmark[1]{Juno (8., 9. und 16. Dezember 1813)}{de-juno1813dec}
\begingroup
\GaussNewcommand{\JunoSymbol}{\Juno}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-375-lower}{}\label{native-375-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Monatliche Correspondenz. Band XXVIII. Seite 574\;..\;578. Dezember 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}Göttingen, 8., 9. und 16. Dezember 1813.\end{flushright}
\noindent --- --- --- Das Wetter war wie gewöhnlich zu dieser Jahreszeit sehr ungünstig für Beobachtungen. Ich bestimme die Zeit jetzt anhand von Sternazimuten, die ich (am Tag) mit dem Theodolit beobachte. Beobachtungen bei gleichen Sonnenhöhen gelingen jetzt nie, \SourceLeaf{376}da es sich nur gelegentlich für einzelne Stunden etwas aufklart. Gegen Sonnenuntergang vergleiche ich jetzt $\alpha$ Aurigae mit einem 4000 Meter entfernten Turm, dessen Azimut im Sommer bestimmt wurde. Das geht recht gut.

\Needspace{12\baselineskip}\par\indent Ich habe Juno nur ein einziges Mal beobachten können, doch die Beobachtung selbst ist sehr gut und wurde am Tag der Opposition gemacht. Der Planet hatte die achte Größe.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Rektaszension $\Juno$} & \shortstack{Südliche\\Deklination $\Juno$}\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\mathrm s}$ & $60^{\circ}\;30^{\prime}\;35^{\prime\prime}0$ & $3^{\circ}\;5^{\prime}\;9^{\prime\prime}3$\\
\end{tabular}\end{center}
\Needspace{7\baselineskip}\par\indent Die scheinbare Position des Vergleichssterns wurde aus der \emph{Hist. Cél.} bestimmt
\begin{center}Rektasz. $=60^{\circ}\;47^{\prime}\;50^{\prime\prime}0$\quad Dekl. $=3^{\circ}\;0^{\prime}\;16^{\prime\prime}0$ südl.\end{center}

\Needspace{12\baselineskip}\par\indent Ich habe ohne jedes Bedenken aus dieser Beobachtung die Opposition abgeleitet, da von anderswo wohl kaum Beobachtungen eintreffen werden.
\begin{center}\emph{Achte Opposition der Juno:}\end{center}
\begin{center}1813 November 19. $18^{\mathrm u}\;11^{\mathrm m}\;25^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;33^{\prime}\;58^{\prime\prime}0$\\
Geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.8\ \text{südl.}$\\
\end{tabular}\end{center}
\Needspace{6\baselineskip}\begin{center}\emph{Fortsetzung vom 9. Dezember $10^{\mathrm u}$.}\end{center}
\par\indent Heute Abend habe ich bei dichtem Nebel und Mondschein zwar noch nicht wieder an der Stelle nachgesehen, an der ich Juno am 19. November beobachtet habe, aber ich habe Juno selbst wieder aufgesucht. \emph{Verhältnismäßig} schien sie heute \emph{heller} als am 19. November. Wenigstens war sie deutlich heller als der Stern achter Größe, mit dem sie heute verglichen wurde, während sie am 19. November den damals zum Vergleich herangezogenen Stern achter Größe kaum erreichte. Ich bitte Herrn \textsc{Nicolai}, die Beobachtungen zu reduzieren und mit den unten folgenden Elementen zu vergleichen. Die Beobachtung beruht zwar nur auf drei kümmerlichen Vergleichen mit einem Stern aus der \emph{Hist. Cél.}, der am 20. Januar 1798 am zweiten Faden um $3^{\mathrm u}\;42^{\mathrm m}\;48^{\mathrm s}5$ beobachtet wurde. Sie kann aber dennoch zur Kontrolle dienen.
\begin{center}
1813 Dezember 9. $0^{\mathrm u}\;22^{\mathrm m}\;2^{\mathrm s}$ Sternzeit, $\Juno$ folgt auf den Stern
$3^{\mathrm m}\;49^{\mathrm s}75$ Zeit $=57^{\prime}\;26^{\prime\prime}25$ Bogen

$0^{\mathrm u}\;32^{\mathrm m}\;4^{\mathrm s}$ --- $\Juno$ steht weiter südlich um $5^{\prime}\;0^{\prime\prime}9$.
\end{center}
\noindent Ungefähr folgt daraus
\begin{center}Rektasz. $=56^{\circ}\;56\tfrac12^{\prime}$\quad Dekl. $=3^{\circ}\;56\tfrac12^{\prime}$ südl.\end{center}

\Needspace{15\baselineskip}\par\indent Die Elemente, die auf den Oppositionen von 1810, 1811, 1812, 1813 beruhen, lauten (X):
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoche 1814, Meridian von Göttingen & $.\;.\;.\;.\;.\;.$ & $65^{\circ}\;19^{\prime}\;23^{\prime\prime}8$\\
Tägliche tropische Bewegung & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}709$\\
Log. der großen Halbachse & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.4267631$\\
Perihel (1814) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;10^{\prime}\;0^{\prime\prime}40$\\
Exzentrizitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;7.97$\\
Aufsteigender Knoten (1814) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;10\;33.00$\\
Neigung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12.03$\\
\end{tabular}\end{center}
\par\indent Der Vergleich dieser Elemente, besonders der mittleren Bewegung, mit den Elementen (VIII), die auf den Oppositionen von 1804, 1806, 1807, 1808 beruhten, zeigt, wie stark sich die Jupiterstörungen auswirken.

\Needspace{18\baselineskip}\begin{flushright}\leavevmode\SourceLeaf{377}Göttingen, 16. Dezember 1813.\end{flushright}
\noindent --- --- --- Ich habe mir doch die Mühe gemacht, die Elemente auch an die letzte Opposition der Pallas, die IX., anzupassen. Die Korrekturen sind äußerst gering:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge des Knotens & $.\;.\;.\;.\;.\;.$ & $-2^{\prime\prime}7$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.$ & $-1.4$\\
Länge des Perihels & $.\;.\;.\;.\;.\;.$ & $-9.4$\\
Exzentrizitätswinkel & $.\;.\;.\;.\;.\;.$ & $+1.8$\\
Epoche 1810 & $.\;.\;.\;.\;.\;.\;.$ & $-4.2$\\
Tägliche Bewegung & $.\;.\;.\;.$ & $-0^{\prime\prime}00569$\\
Log. der großen Halbachse & $.$ & $+0.0000021$\\
\end{tabular}\end{center}
\Needspace{22\baselineskip}\par\indent Die 9 Oppositionen stimmen nun folgendermaßen mit den verbesserten Elementen überein:
\begin{center}Unterschied:\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
Oppos. & \shortstack{Mittlere\\Länge} & \shortstack{Heliozentr.\\Breite.}\\\hline
I & $-1^{\prime\prime}3$ & $-5^{\prime\prime}3$\\
II & $-12.9$ & $-11.9$\\
III & $-20.4$ & $-0.4$\\
IV & $+2.5$ & $-6.8$\\
V & $+23.5$ & $+9.0$\\
VI & $+21.5$ & $-3.1$\\
VII & $+14.1$ & $-7.2$\\
VIII & $-16.1$ & $+4.0$\\
IX & $-10.9$ & $-0.0$\\
X & $-14.0$ & $+2.4$\\
\end{tabular}\end{center}
\par\indent Ich bin sehr neugierig, wie die Unterschiede ausfallen werden, sobald die Saturnstörungen hinzukommen. [Die Angabe für Oppos. X ist eine handschriftliche Bemerkung. \textsc{Schering}.]
\clearpage
\endgroup
%
\pdfbookmark[1]{Juno (23. Dezember 1813)}{de-juno1813dec23}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-377-lower}{}\label{native-377-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 204. Seite 2033\;..\;2034. 23. Dezember 1813.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Die Jahreszeit, in der \emph{Juno} dieses Jahr in der \emph{Georgsharfe} in Opposition zur Sonne kam, ist hier gewöhnlich ungünstig für astronomische Beobachtungen. Professor \textsc{Gauss} konnte um diese Zeit nur eine einzige Beobachtung dieses Planeten erhalten:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1813 & Mittlere Zeit & Rektaszension & Deklination\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\prime\prime}$ & $60^{\circ}\;30^{\prime}\;35^{\prime\prime}0$ & $3^{\circ}\;5^{\prime}\;9^{\prime\prime}3\ \text{Südl.}$\\
\end{tabular}\end{center}
\par\indent Obwohl der Planet diesmal zugleich sehr nahe an seinem Perihel und damit hinsichtlich seiner Beleuchtung in der günstigsten Lage war, erreichte er doch kaum die 8. Größe.

\Needspace{14\baselineskip}\par\indent Da auswärtige Beobachtungen ganz fehlen und derzeit von entfernten Sternwarten keine zu erwarten sind, selbst wenn der Planet noch irgendwo anders beobachtet worden sein sollte, musste sich Professor \textsc{Gauss} entschließen, die Berechnung der Opposition auf die obigen einzelnen Beobachtungen zu stützen. Das Ergebnis lautet:
\begin{center}\leavevmode\SourceLeaf{378}\emph{Achte Opposition der Juno.}\end{center}
\begin{center}1813 November 19. $18^{\mathrm u}\;11^{\mathrm m}\;5^{\mathrm s}$ Mittlere Zeit in Göttingen.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;33^{\prime}\;58^{\prime\prime}0$\\
Geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.8\ \text{Südl.}$\\
\end{tabular}\end{center}
\Needspace{20\baselineskip}\par\indent Für die nächste Sichtbarkeitsperiode des Planeten soll eine Ephemeride berechnet und an anderer Stelle mitgeteilt werden. Dafür leitete Professor \textsc{Gauss} aus der fünften, sechsten, siebten und achten Opposition neue elliptische Elemente ab.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
\shortstack[l]{Epoche der mittleren Länge 1810\\im Meridian von Göttingen} &  & $95^{\circ}\;29^{\prime}\;56^{\prime\prime}$\\
Tägliche tropische mittlere Bewegung & $.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}709$\\
Tropische Umlaufszeit & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1594\ \text{Tage}\ 16\ \text{Stunden}$\\
Länge des Perihels (1810) & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;6^{\prime}\;40^{\prime\prime}$\\
Länge des aufsteigenden Knotens (1810) & $.\;.\;.\;.\;.\;.\;.$ & $171\;7\;13$\\
Exzentrizitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;8$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12$\\
Log. der großen Halbachse & $.\;.\;.\;.\;.\;.\;.\;.$ & $0.4267670$\\
\end{tabular}\end{center}
\par\indent Der Vergleich dieser Elemente mit denen, die auf den vier \emph{ersten} Oppositionen beruhten (siehe Stück 136 dieser Anzeigen von 1808 [S. 306 dieses Bandes]), zeigt sehr deutlich, wie stark auch bei diesem Planeten die äußeren Störungen wirken. Besonders auffällig ist der Unterschied in der mittleren Bewegung. Aus den früheren Oppositionen ergab sich eine um 3 Tage und 4 Stunden kürzere Umlaufszeit. Ohne die Störungen hätte dieser Unterschied keine halbe Stunde betragen können.
\clearpage
%
\pdfbookmark[1]{Komet (31. Januar 1814)}{de-comet1814jan}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-378-lower}{}\label{native-378-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 19. S. 185\;..\;189. 31. Januar 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Aus einem Brief vom 30. Dezember des vergangenen Jahres von Professor \textsc{Bessel} in Königsberg an Professor \textsc{Gauss} teilen wir hier einiges mit, das die astronomischen Leser unserer Zeitschrift gern früh erfahren werden. Aus verschiedenen Nachrichten ist bereits bekannt, dass die auch in unseren Anzeigen mehrmals angedeutete Aussicht (siehe 1811, Stück 130, und 1812, Stück 67 [S. 327 und 349 dieses Bandes]), der große Komet von 1811 könne im Sommer des Jahres mit vorzüglichen Instrumenten und unter günstigen Umständen noch einmal gesehen und beobachtet werden, nicht unbegründet war. Dieses Glück war den Astronomen an den europäischen Sternwarten trotz ihrer sorgfältigen Bemühungen nicht beschieden. Das lag teils an der zu hellen nächtlichen Dämmerung in dieser Jahreszeit, teils am weniger günstigen Klima, mit dem die meisten von ihnen zu kämpfen haben. Aus dem Kaukasus, aus \emph{Neu-Tscherkask}, erhalten die Astronomen die in ihrer Art einzigartigen Beobachtungen dieses bemerkenswerten Kometen. Herr von \textsc{Wisniwsky}, der seit mehreren Jahren in jenen abgelegenen Gegenden unterwegs ist, stellte sie fast ein Jahr nach dem Durchgang des Kometen durch die Sonnennähe an. Professor \textsc{Bessel}, der sich bekanntlich schon in mehr als einer Hinsicht um die Theorie dieses Kometen verdient gemacht und für ihn eine elliptische Bahn berechnet hatte, \SourceLeaf{379}erhielt diese wichtigen Beobachtungen aus Petersburg. Er wird sie später zur möglichst genauen Verfeinerung der Bahn verwenden. Die folgenden vorläufigen Ergebnisse verdienen es jedoch, schon jetzt bekannt gemacht zu werden.

\Needspace{14\baselineskip}\par\indent Herr von \textsc{Wisniwsky} beobachtete den Kometen vom 8. bis zum 27. August. In dieser Zeit erhielt er 29 Durchgänge durch das Kreismikrometer, dessen Feld er anhand mehrerer Sternpaare äußerst genau bestimmte. Er verglich den Kometen mit folgenden Sternen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{15\baselineskip}\par\indent Nach der Reduktion von Professor \textsc{Bessel} ergeben sich folgende Positionen des Kometen relativ zu diesen Sternen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{12\baselineskip}\par\indent Von den Sternen selbst stehen nur drei (II, IV, V) in der \emph{Histoire céleste}. Professor \textsc{Bessel} reduzierte ihre dort angegebenen Positionen mit seinen eigenen Reduktionselementen auf das Jahr 1812 und fand:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{7\baselineskip}\par\indent Die Rektaszensionen von II und IV bestimmte er außerdem aus eigenen Beobachtungen:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Legt man bevorzugt diese Werte zugrunde, ergeben sich folgende beobachtete Positionen des Kometen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Der Vergleich dieser Beobachtungen mit den rein elliptischen Elementen ergab für Professor \textsc{Bessel} folgende Differenzen
\SourceLeaf{380}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Diese Übereinstimmung nach einem Abstand von mehr als drei Vierteljahren beweist, wie gut Herr \textsc{Bessel} die Beobachtungen zu nutzen wusste. Besonders diejenigen, die er selbst mit einem vorzüglichen Heliometer angestellt hatte, waren von ausgezeichneter Genauigkeit. Man sieht sogar, dass Herr \textsc{Bessel} selbst eine noch etwas bessere Übereinstimmung erzielt hätte, wenn er es schon damals der Mühe wert gefunden hätte, seine Elemente anhand der spätesten damaligen Beobachtungen noch einmal zu verfeinern, da diese bereits etwas in derselben Richtung von den Elementen abzuweichen begannen. Zugleich sieht man, dass die Störungen nur einen sehr kleinen Einfluss auf die Bewegung des Kometen gehabt haben können, mit dessen Berechnung Herr \textsc{Bessel} derzeit beschäftigt ist.
\clearpage
%
\pdfbookmark[1]{Juno (31. Januar 1814)}{de-juno1814jan}
\clearpage\fancyhead[L]{\small JUNO.}\hypertarget{native-380-lower}{}\label{native-380-lower}
\begin{center}\textbf{JUNO.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 19. Seite 189. 31. Januar 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Als Nachtrag zu unserer kürzlich erschienenen Mitteilung über Juno (siehe Stück 204 vom vergangenen Jahr) fügen wir noch drei Beobachtungen dieses Planeten von Professor \textsc{Bessel} hinzu:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|c}
1812 & \shortstack{Mittlere Zeit\\in Königsberg} & \multicolumn{3}{c|}{\shortstack{Rektaszension}} & \shortstack{Südliche\\Deklination}\\\hline
Nov. 18 & $12^{\mathrm u}\;12^{\mathrm m}\;26^{\mathrm s}5$ & $60^{\circ}$ & $41^{\prime}$ & $21^{\prime\prime}5$ & ---\quad---\\
21 & $11\;58\;20.4$ & 60 & 6 & 42.5 & ---\quad---\\
Dez. 11 & $10\;25\;54.9$ & 56 & 39 & 0.8 & $3^{\circ}\;53^{\prime}\;27^{\prime\prime}2$\\
\end{tabular}\end{center}

\par\indent Dies sind die ersten Früchte der neuen Königsberger Sternwarte, deren Bau vor drei Jahren begann und die Herr \textsc{Bessel} schon im vergangenen Herbst bezogen hat. Die Astronomie schuldet der Regierung den wärmsten Dank dafür, dass sie dieses für die Wissenschaft so wichtige Institut gegründet, mit vorzüglichen Instrumenten ausgestattet und selbst in diesen bedrängten Jahren so rasch vollendet hat. Jeder Monat, den ein Astronom wie \textsc{Bessel} länger auf die Möglichkeit hätte warten müssen, seine Arbeit voll zu entfalten, wäre in der Tat ein Verlust für die Wissenschaft gewesen.
\clearpage
%
\pdfbookmark[1]{Pallas (29. Mai 1814)}{de-pallas1814may}
\clearpage\fancyhead[L]{\small PALLAS.}\SourceLeaf{381}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1817. Seite 212\;..\;215. Berlin 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, den 29. Mai 1814.
\end{flushright}

\par\indent Mein verehrtester Freund, ich schulde Ihnen noch meinen herzlichsten Dank für das wertvolle Geschenk Ihres astronomischen Jahrbuchs für 1816. Ich habe meinen Dank aufgeschoben, weil ich ihn mit einigen Beiträgen für das neue Jahrbuch verbinden wollte. Die Arbeit an dem, was ich Ihnen über die letzte Vestaopposition schicken wollte, hat sich bisher jedoch verzögert. Ich werde Ihnen das aber noch nachreichen.

\Needspace{14\baselineskip}\par\indent Über die letzte Junoopposition habe ich Ihnen zwar schon einiges mitgeteilt. Da ich jetzt noch Verschiedenes hinzufügen kann und nicht mehr genau weiß, wie viel ich Ihnen bereits geschrieben habe, will ich hier alles Wesentliche zusammenstellen. Das Wetter erlaubte mir um die Zeit der Opposition nur eine Beobachtung, die ich allerdings für sehr gut halte. Erst fast drei Wochen später konnte ich zur Kontrolle eine zweite machen, die ich nach der Reduktion von Herrn \textsc{Nicolai} beifüge:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|rrr}
1813 & Mittlere Zeit & \multicolumn{3}{c|}{Scheinbare Rektasz.} & \multicolumn{3}{c}{Südl. Dekl.}\\\hline
Nov. 19 & $9^{\mathrm u}\;46^{\mathrm m}\;46^{\mathrm s}$ & $60^{\circ}$ & $30^{\prime}$ & $35^{\prime\prime}0$ & $3^{\circ}$ & $5^{\prime}$ & $9^{\prime\prime}3$\\
Dez. 9 & $7\;9\;38$ & 56 & 56 & 47.4 & 3 & 56 & 35.3\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}\par\indent Ich hatte die vorläufige Berechnung der Opposition zwar bereits auf meine erste Beobachtung gestützt. Da ich aber zum einen nur flüchtig gerechnet hatte und zum anderen \textsc{Bessel} mir danach noch seine Meridianbeobachtungen mitteilte (die Sie zweifellos von ihm selbst erhalten haben werden), bat ich einen geschickten und talentierten Hörer meiner Vorlesungen, Herrn \textsc{Möbius}, die Ergebnisse entsprechend zu berichtigen. Er findet für die Opposition:

\begin{center}19. November 1813. $18^{\mathrm u}\;12^{\mathrm m}\;0^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\circ}\;34^{\prime}\;2^{\prime\prime}1$\\
Geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;18\;46.1\;\mathrm{S.}$\\
\end{tabular}\end{center}

\Needspace{14\baselineskip}\par\indent Zugleich hat er die Elemente an diese und die drei vorhergehenden Oppositionen von 1810, 1811 und 1812 angepasst und folgendes Ergebnis erhalten:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Epoche 1810, Meridian von Göttingen & $.\;.\;.\;.\;.\;.\;.$ & $95^{\circ}\;29^{\prime}\;53^{\prime\prime}2$\\
Tägliche mittlere tropische Bewegung & $.\;.\;.\;.\;.\;.\;.$ & $812^{\prime\prime}7140$\\
Länge des Perihels (1810 sid. ruh.) & $.\;.\;.\;.\;.\;.\;.$ & $53^{\circ}\;6^{\prime}\;43^{\prime\prime}0$\\
Länge des aufsteigenden Knotens (1810) & $.\;.\;.\;.\;.\;.$ & $171\;6\;45.0$\\
Exzentrizitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;43\;9.5$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;4\;12.9$\\
Logarithmus der großen Halbachse & $.\;.\;.\;.\;.\;.\;.$ & $0.4267616$\\
\end{tabular}\end{center}

\par\indent Außerdem hat dieser geschickte Rechner für die nächste Erscheinung der Juno eine Ephemeride berechnet, von der ich Ihnen gern eine Abschrift beilege.

\SourceLeaf{382}\par\indent Für Pallas hat Herr \textsc{Nicolai} (der seit einem halben Jahr als Gehilfe an der Seeberger Sternwarte angestellt ist) ebenfalls eine Ephemeride berechnet und mir die beiliegende Kopie für Ihr Jahrbuch geschickt. Zum Auffinden des Planeten (der diesmal ohnehin ziemlich hell sein wird) ist sie gewiss genauer als nötig, obwohl sie nach den früheren Elementen berechnet wurde und deren Veränderung durch die fortwirkenden Störungen des Jupiters unberücksichtigt blieb. Es ist aber doch interessant, den Einfluss dieser Störungen \emph{im Voraus} anzugeben. Deshalb habe ich Herrn \textsc{Möbius} diese ziemlich mühsame Arbeit übertragen. Das Ergebnis ist, dass die Rektaszension in der Ephemeride von Herrn \textsc{Nicolai} um die Zeit der Opposition um 1$\frac{1}{2}$ Minuten vermindert werden muss, während sich die Deklination nur um wenige Sekunden vermindert. Für die Opposition selbst erhält er im Voraus Folgendes:

\begin{center}25. Oktober 1814. $12^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}$ Göttinger Zeit.\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;28^{\prime\prime}4$\\
Heliozentrische Breite & $.\;.\;.\;.\;.\;.\;.$ & $23\;38\;32.7\;\mathrm{S.}$\\
\end{tabular}\end{center}

\noindent (Die geozentrische Breite hat er mir mitzuteilen vergessen. Da er sich jetzt nicht mehr hier aufhält, kann ich sie zum Vergleich mit dem Ergebnis von Herrn \textsc{Nicolai} nicht beifügen.)

\par\indent Ich habe jetzt angefangen, auch die Störungen der Pallas durch Mars zu berechnen. Sie werden zwar fast alle sehr klein, aber doch zahlreich sein. Die Gleichungen für Jupiter, Saturn und Mars, die über $0^{\prime\prime}1$ liegen, werden insgesamt mehr als 1000 an der Zahl sein.

\Needspace{10\baselineskip}\par\indent Vor ein paar Tagen habe ich aus München ein ausgezeichnetes Heliometer mit 43 Zoll Brennweite und 34 Linien Öffnung erhalten. Der geniale Instrumentenbauer hat unter anderem die wichtige Verbesserung vorgenommen, dass er es für wiederholte Messungen eingerichtet hat, indem er beide Objektivhälften unabhängig voneinander beweglich gemacht hat. Dadurch vermeidet man den nachteiligen Einfluss kleiner örtlicher Unebenheiten der Schraube vollständig. Die Präzision des Fernrohrs ist, wie man es von \textsc{Frauenhofer}s Arbeiten gewohnt ist, außerordentlich hoch.
\clearpage
%
\pdfbookmark[1]{Vesta (13. August 1814)}{de-vesta1814aug}
\clearpage\fancyhead[L]{\small VESTA.}\hypertarget{native-382-lower}{}\label{native-382-lower}
\begin{center}\textbf{VESTA.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 129. Seite 1281\;..\;1284. 13. August 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Wir haben noch kurz über die letzte Opposition der \emph{Vesta} im Februar dieses Jahres und über einige dadurch veranlasste Berechnungen zu berichten. An der hiesigen Sternwarte hat Professor \textsc{Gauss} mit dem Mauerquadranten die folgenden Beobachtungen gemacht:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|rrr}
1814 & \shortstack{Mittlere Zeit\\in Göttingen} & \multicolumn{3}{c|}{\shortstack{Scheinbare\\Rektaszension}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Deklination}}\\\hline
Febr. 12 & $12^{\mathrm u}\;30^{\mathrm m}\;15^{\mathrm s}$ & $149^{\circ}$ & $56^{\prime}$ & $48^{\prime\prime}3$ & $20^{\circ}$ & $47^{\prime}$ & $3^{\prime\prime}3$ N.\\
14 & $12\;20\;26$ & 149 & 27 & 22.8 & 21 & 3 & 3.3\\
15 & $12\;15\;31$ & 149 & 12 & 35.5 & 21 & 10 & 55.7\\
20 & $11\;50\;55$ & 147 & 58 & 14.3 & 21 & 47 & 35.5\\
\end{tabular}\end{center}

{\rightskip=0pt plus 1em \par\indent Bei der sehr geringen Beleuchtung, die der Planet in dem lichtschwachen Fernrohr vertrug, kann man diesen Beobachtungen nur eine mäßige Genauigkeit zuschreiben.\par}

\SourceLeaf{383}\Needspace{20\baselineskip}\par\indent Professor \textsc{Gauss} erhielt von anderen Sternwarten die folgenden Beobachtungen:

\Needspace{14\baselineskip}\begin{center}\emph{Beobachtungen der Vesta an der Seeberger Sternwarte von Herrn} \textsc{Nicolai}.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|rrr|c}
1814 & \shortstack{Mittlere Seeberger\\Zeit} & \multicolumn{3}{c|}{\shortstack{Scheinbare\\Rektaszension}} & \shortstack{Scheinbare\\Deklination}\\\hline
Febr. 12 & $12^{\mathrm u}\;30^{\mathrm m}\;16^{\mathrm s}0$ & $149^{\circ}$ & $57^{\prime}$ & $0^{\prime\prime}0$ & $\cdot\quad\cdot\quad\cdot$\\
15 & $12\;15\;31.6$ & 149 & 12 & 42.0 & $\cdot\quad\cdot\quad\cdot$\\
20 & $11\;50\;55.1$ & 147 & 58 & 15.9 & $21^{\circ}\;47^{\prime}\;28^{\prime\prime}$ N.\\
25 & $11\;26\;25.1$ & 146 & 45 & 26.8 & $\cdot\quad\cdot\quad\cdot$\\
26 & $11\;21\;32.7$ & 146 & 31 & 17.7 & $\cdot\quad\cdot\quad\cdot$\\
28 & $11\;11\;50.7$ & 146 & 3 & 39.9 & $\cdot\quad\cdot\quad\cdot$\\
\end{tabular}\end{center}
\Needspace{17\baselineskip}\begin{center}\emph{Beobachtungen der Vesta an der Königsberger Sternwarte von Prof.} \textsc{Bessel}.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|rrr|rrr|rrr}
1814 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Königsberg}} & \multicolumn{3}{c|}{\shortstack{Scheinbare\\Rektaszension}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Deklination}} \\
\hline
Jan.\ 31  & $13^{\mathrm u}$ & $28^{\mathrm m}$ & $25^{\mathrm s}$ & $152^{\circ}$ & $40^{\prime}$ & $16^{\prime\prime}8$ & $19^{\circ}$ & $6^{\prime}$  & $38^{\prime\prime}4$ N. \\
Febr.\ 9  & 12 & 45 & 5  & 150 & 40 & 49.2 & 20 & 22 & 8.3 \\
13        & 12 & 25 & 30 & 149 & 42 & 44.3 & 20 & 54 & 38.2 \\
14        & 12 & 20 & 35 & 149 & 27 & 56.6 & 21 & 2  & 37.9 \\
19        & 11 & 55 & 58 & 148 & 13 & 33.3 & 21 & 40 & 19.8 \\
21        & 11 & 46 & 8  & 147 & 43 & 51.5 & 21 & 54 & 27.8 \\
22        & 11 & 41 & 13 & 147 & 29 & 9.1  & 22 & 1  & 9.7  \\
25        & 11 & 26 & 33 & 146 & 45 & 47.0 & 22 & 20 & 34.1 \\
26        & 11 & 21 & 40 & 146 & 31 & 36.8 & 22 & 26 & 34.1 \\
\end{tabular}\end{center}

\par\indent Professor \textsc{Bessel} hat die Polhöhe der neuen Königsberger Sternwarte aus 69 mit dem 2 Fuß messenden \textsc{Cary}-Kreis beobachteten Kulminationen des Polarsterns zu $54^{\circ}\,42^{\prime}\,50^{\prime\prime}31$ bestimmt.

\Needspace{28\baselineskip}\par\indent Dr. \textsc{Gerling} in Cassel übernahm den Vergleich all dieser Beobachtungen mit den letzten Elementen. Um eine bessere Übereinstimmung zu erzielen, wurde die Epoche geändert und für den 13. Februar um $12^{\mathrm u}$ mittlerer Göttinger Zeit zu $154^{\circ}\,54^{\prime}\,8^{\prime\prime}39$ angenommen. Diese Rechnung ergab folgende Unterschiede

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\par\indent Anschließend leitete Dr. \textsc{Gerling} aus diesen Ergebnissen die Opposition selbst ab und bestimmte dann neue Elemente, die die vier Oppositionen von 1810, 1811, 1812 und 1814 darstellen.

\Needspace{12\baselineskip}\SourceLeaf{384}\emph{Fünfte beobachtete Opposition der Vesta.}

\begin{center}13. Februar 1814. $9^{\mathrm u}\;5^{\mathrm m}\;40^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{16\baselineskip}\emph{Neue Elemente der Vesta.}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

{\rightskip=0pt plus 1em \par\indent Derselbe geschickte Astronom berechnet jetzt eine Ephemeride für die nächste Erscheinung der Vesta. Die Ephemeride wird demnächst an anderer Stelle veröffentlicht.\par}
\clearpage
%
\pdfbookmark[1]{Pallas (12. Dezember 1814)}{de-pallas1814dec}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-384-lower}{}\label{native-384-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 199. Seite 1985\;..\;1990. 12. Dezember 1814.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Die in unseren Blättern schon öfter erwähnte Arbeit von Professor \textsc{Gauss} über die verwickelte Theorie der Bewegungen der Pallas hat durch die Beobachtungen der Opposition dieses Planeten im Oktober dieses Jahres, der \emph{zehnten} seit seiner Entdeckung, erneut eine schöne Bestätigung erhalten. Wir teilen hier diese Beobachtungen und die \emph{zunächst} daraus abgeleiteten Ergebnisse mit und behalten die weiteren Folgerungen für die Theorie einer anderen Gelegenheit vor. Herr \textsc{Nicolai}, Adjunkt an der Seeberger Sternwarte, hatte bei seiner vor mehr als einem Jahr angestellten Vorausberechnung der Bewegung für die diesmalige Sichtbarkeit nur die oskulierenden Elemente der neunten Opposition zugrunde gelegt (was zum Auffinden des Planeten natürlich vollkommen ausreichen musste). Professor \textsc{Gauss} hielt es daher für interessant, noch vor der Wiederkehr des Planeten zu bestimmen, wie diese Elemente durch die fortwährende Einwirkung des Jupiters von der neunten bis zur zehnten Opposition zu berichtigen waren. Er ließ diese nicht unbedeutende Arbeit schon zu Beginn dieses Jahres unter seiner Leitung von Herrn \textsc{Möbius} ausführen, der sich damals bei uns mit ausgezeichnetem Eifer mathematischen und astronomischen Studien widmete. Die Ergebnisse dieser Berechnung sind ausführlicher bereits im soeben erschienenen astronomischen Jahrbuch für 1817 abgedruckt. Zum Vergleich mit den tatsächlichen Beobachtungen geben wir hier nur die Vorausbestimmung der Opposition selbst wieder.

\begin{center}25. Oktober 1814. $12^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}5$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;28^{\prime\prime}4$\\
Heliozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23\;38\;32.7\;\mathrm{S.}$\\
\end{tabular}\end{center}

\SourceLeaf{385}\Needspace{10\baselineskip}\par\indent An der hiesigen Sternwarte wurde mit dem Kreismikrometer die folgende Beobachtung gemacht.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{c|ccc|ccc|ccc}
1814 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Göttingen}} & \multicolumn{3}{c|}{\shortstack{Scheinbare\\Rektaszension}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Deklination}} \\
\hline
Sept.\ 16 & $12^{\mathrm u}$ & $1^{\mathrm m}$ & $1^{\mathrm s}$ & $46^{\circ}$ & $16^{\prime}$ & $23^{\prime\prime}4$ & $11^{\circ}$ & $4^{\prime}$ & $20^{\prime\prime}9$ S. \\
\end{tabular}\end{center}

\par\indent Dadurch bestätigte sich die Richtigkeit der Ephemeride. Da kein Zweifel bestand, dass der Planet an anderen Sternwarten mit fest aufgestellten Instrumenten beobachtet werden konnte, wäre es zwecklos gewesen, die Beobachtungen mit dem Kreismikrometer fortzusetzen. Die obige Beobachtung stützte sich übrigens auf zahlreiche Vergleiche und war im Tagebuch als sehr gut bezeichnet.

\Needspace{19\baselineskip}\par\indent An der \emph{Seeberger} Sternwarte beschränkte man sich mit Recht auf Beobachtungen mit dem Meridianfernrohr, da der Planet zu lichtschwach war, um vom \textsc{Dollond}schen Quadranten zuverlässige Deklinationen erwarten zu können. Herr von \textsc{Lindenau} und Herr \textsc{Nicolai} beobachteten die folgenden Rektaszensionen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{14\baselineskip}\par\indent Die Beobachtungen, die Herr \textsc{Schumacher} an der \emph{Mannheimer} Sternwarte mit dem acht Fuß messenden Mauerquadranten angestellt hatte, wurden vollständig im Original eingesandt und hier von Herrn \textsc{Encke} mit größter Sorgfalt reduziert. Daraus ergab sich Folgendes:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Bei den beiden letzten Beobachtungen war der Planet so lichtschwach, dass er sich nur mit Mühe erkennen ließ.

\Needspace{18\baselineskip}\par\indent An der neuen \emph{Königsberger} Sternwarte (von deren großer Tätigkeit unsere Blätter schon mehrere Beispiele gegeben haben) machte Professor \textsc{Bessel} die folgenden Beobachtungen:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\SourceLeaf{386}\par\indent Auch dieser ausgezeichnete Beobachter beklagt sich über die Schwierigkeiten, die sich bei den Beobachtungen aus der Lichtschwäche des Planeten ergaben.

\Needspace{31\baselineskip}\par\indent Die folgende Übersicht zeigt die Ergebnisse des Vergleichs all dieser Beobachtungen mit den zuletzt gefundenen Elementen. (Dabei ist nur zu bemerken, dass die verwendete Epoche der mittleren Länge um einige Sekunden abweicht. Das liegt an einem Verfahren von Professor \textsc{Gauss}, das ihm eigen ist und an anderer Stelle ausführlicher begründet werden soll.)

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}

\Needspace{10\baselineskip}\par\indent Für die \emph{zehnte Opposition} selbst ergibt sich schließlich aus diesen Beobachtungen Folgendes:

\begin{center}25. Oktober 1814. $12^{\mathrm u}\;33^{\mathrm m}\;22^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{21\baselineskip}\par\indent Der genaue Vergleich dieses Ergebnisses mit den zuletzt gefundenen und um die Jupiterstörungen gehörig berichtigten Elementen ergab so geringe Unterschiede, dass die Grundelemente danach keiner weiteren Berichtigung bedürfen. Wir geben daher nur noch die folgende Übersicht darüber, wie gut alle bisher beobachteten Oppositionen mit der Theorie von Herrn \textsc{Gauss} übereinstimmen.

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}
\clearpage
%
\pdfbookmark[1]{Komet (20. März 1815)}{de-comet1815mar}
\clearpage\fancyhead[L]{\small KOMET.}\SourceLeaf{387}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 45. Seite 441. 20. März 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent In einem Schreiben vom 7. März an Professor \textsc{Gauss} berichtete Dr. \textsc{Olbers}, dass er am 6. März im Perseus einen neuen Kometen entdeckt hatte. Am 6. März um $10^{\mathrm u}\,55^{\mathrm m}$ mittlerer Zeit betrug seine Rektaszension $49^{\circ}\,7^{\prime}$ und seine nördliche Deklination $32^{\circ}\,7^{\prime}$. Am 7. März um $7^{\mathrm u}\,40^{\mathrm m}$ betrug seine Rektaszension $49^{\circ}\,22^{\prime}$ und seine nördliche Deklination $32^{\circ}\,32^{\prime}$. Danach ist zu erwarten, dass dieser Komet noch ziemlich lange sichtbar bleiben wird. Im Übrigen ist er sehr klein, hat einen schlecht abgegrenzten Kern und einen sehr blassen, durchsichtigen Nebel. In Helligkeit und Form ähnelt er dem zweiten Kometen von 1811, wie dieser im Februar 1812 erschien.

\par\indent Gleich nach Eingang dieses Briefs am 13. März suchte man an der hiesigen Sternwarte nach dem neuen Kometen. Nur für wenige Minuten klarte der Himmel so weit auf, dass der Komet zwischen 159 und 164 im Perseus zu sehen war (nach \textsc{Bodes} Katalog). Doch die Regenwolken kamen zu schnell zurück, sodass nicht einmal eine Schätzung möglich war.
\clearpage
%
\pdfbookmark[1]{Komet (8. April 1815)}{de-comet1815apr}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-387-lower}{}\label{native-387-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 55. Seite 537\;..\;538. 8. April 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Vom 13. bis zum 31. März gab es hier nur vier klare Abende, an denen der neue Komet beobachtet werden konnte. Hier folgen daher alle Beobachtungen, die an der hiesigen Sternwarte bisher gewonnen wurden:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1815 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{3}{c|}{\shortstack{Scheinbare\\Rektaszension}} & \multicolumn{3}{c}{\shortstack{Scheinbare\\Deklination}} \\

\hline
März 20 & $10^{\mathrm u}$ & $33^{\mathrm m}$ & $6^{\mathrm s}$ & $54^{\circ}$ & $7^{\prime}$ & $1^{\prime\prime}$ & $39^{\circ}$ & $7^{\prime}$ & $47^{\prime\prime}$ N. \\
21 & 10 & 11 & 37 & 54 & 33 & 21 & 39 & 36 & 57 \\
21 & 10 & 57 & 0 & 54 & 34 & 21 & 39 & 38 & 8 \\
25 & 9 & 46 & 38 & 56 & 28 & 50 & 41 & 38 & 5 \\
30 & 9 & 50 & 57 & 59 & 13 & 3 & 44 & 10 & 27 \\
\end{tabular}\end{center}

\par\indent Die zweite Beobachtung vom 21. März stammt von Herrn \textsc{Enke}, dessen Geschick in der praktischen Astronomie diese Blätter schon öfter belegt haben. Weitere Beobachtungen von anderen Orten sind noch nicht eingegangen.

\Needspace{19\baselineskip}\par\indent Professor \textsc{Gauss} hat aus diesen allerdings spärlichen Beobachtungen die Bahn dieses Kometen vorläufig näherungsweise bestimmt:

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l}
Durchgang durch das Perihel\\
\quad Mittlere Zeit in Göttingen, 24. April 1815. $16^{\mathrm u}\;37^{\mathrm m}\;34^{\mathrm s}$\\
\end{tabular}\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge des Perihels & $.\;.\;.\;.\;.$ & $246^{\circ}\;7^{\prime}\;2^{\prime\prime}$\\
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.$ & $82\;43\;4$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.$ & $45^{\circ}\;8^{\prime}\;55^{\prime\prime}$\\
Kleinster Abstand von der Sonne & $.\;.$ & $1.24738$\\
\end{tabular}\end{center}
\noindent Bewegung rechtläufig.

\SourceLeaf{388}\par\indent Aus dieser Bestimmung lässt sich schon voraussehen, dass der Komet bis gegen Ende April noch etwas heller werden wird. Diese Zunahme ist aber sehr gering. Er wird für das bloße Auge unsichtbar bleiben und daher \emph{nur für die Astronomen} interessant sein. Er wird durch den Fahrmann und den Luchs in den Großen Bären ziehen und sich dort, weil sein Licht immer weiter abnimmt, im Juni dem Auge entziehen.
\clearpage
%
\pdfbookmark[1]{Pallas (Briefe vom 1. Februar und 24. April 1815)}{de-pallascorr1815}
\clearpage\fancyhead[L]{\small PALLAS.}\hypertarget{native-388-lower}{}\label{native-388-lower}
\begin{center}\textbf{PALLAS.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1818. Seite 167\;..\;173. Berlin 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, den 1.\ Februar 1815.
\end{flushright}

\par\indent Die Berechnungen für \emph{Pallas}, die auch im letzten Jahrbuch stehen, haben sich erneut bestens bestätigt. Ich selbst habe den Planeten zwar nur einmal mit dem Kreismikrometer beobachtet

\begin{center}
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1814 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{3}{c|}{Rektaszension} & \multicolumn{3}{c}{Deklination} \\
\hline
Sept.\ 16 & $12^{\mathrm u}$ & $1^{\mathrm m}$ & $1^{\mathrm s}$ & $146^{\circ}$ & $16^{\prime}$ & $23^{\prime\prime}4$ & $11^{\circ}$ & $4^{\prime}$ & $20^{\prime\prime}9$ S. \\
\end{tabular}
\end{center}

\noindent doch eine wertvolle Reihe von Meridianbeobachtungen der Herren von \textsc{Lindenau}, \textsc{Bessel} und \textsc{Schumacher} ermöglichte es mir, die Opposition gut zu berechnen. Für die Einzelheiten verweise ich auf die Gött.\ gel.\ Anz., St.\ 199 [S.\ 379 d.\ B.]. Hier führe ich nur das Endergebnis an:

\begin{center}25. Oktober 1814. $12^{\mathrm u}\;33^{\mathrm m}\;22^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $31^{\circ}\;58^{\prime}\;11^{\prime\prime}3$\\
Geozentrische Breite, südl. & $.\;.\;.\;.\;.\;.\;.\;.$ & $37\;20\;53.2$\\
\end{tabular}\end{center}

\par\indent Meine Theorie gibt alle 10 bisherigen Oppositionen bis auf wenige Sekunden wieder.

\Needspace{12\baselineskip}\par\indent Herr \textsc{Enke} hat die verdienstvolle Arbeit übernommen, die Berechnungen für die nächste Erscheinung im Voraus anzustellen. Hier gebe ich sein Ergebnis für die XI.\ Opposition an:

\begin{center}9. April 1816. $2^{\mathrm u}\;14^{\mathrm m}\;24^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $199^{\circ}\;34^{\prime}\;40^{\prime\prime}5$\\
Geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $28\;6\;16.3\;\text{Nordl.}$\\
\end{tabular}\end{center}

\Needspace{8\baselineskip}\par\indent Bei der nächsten Opposition wird \emph{Pallas} heller sein, als sie seit mehreren Jahren gewesen ist. Hier die Lichtstärken zum Vergleich

\begin{center}\fontsize{9}{11}\selectfont
1812\ .\ 0.01666,\quad 1813\ .\ 0.01475,\quad 1814\ .\ 0.05476,\quad 1816\ .\ 0.05997
\end{center}

\par\indent Ich freue mich, Ihnen hier eine Abschrift der Ephemeride beilegen zu können, die derselbe geschickte junge Astronom berechnet hat.

\par\indent Für die Beobachtung der Wintersonnenwende war das Wetter in diesem Jahr ungewöhnlich günstig. Ich habe alles getan, um diese Beobachtungen so genau wie möglich zu machen. Dazu \SourceLeaf{389}gehörte ein eigener Schirm, der Licht nur auf das Objektiv fallen ließ und alle anderen Strahlen abhielt. Da ich diese Vorrichtung bei meinen Beobachtungen früherer Sonnenwenden noch nicht angebracht hatte, wollte ich diesen Beobachtungen kein volles Vertrauen schenken. Allerdings kann ich eigentlich nicht sagen, dass die Beobachtungen vor dem Anbringen des Schirms schlechter übereinstimmten. Das Ergebnis für die Schiefe der Ekliptik stimmt nun vollständig mit dem von Herrn \textsc{von Zach} überein. Die Wintersonnenwende ergibt einen um $10^{\prime\prime}$ kleineren Wert als die Sommersonnenwende. Ich möchte dieses Phänomen jedoch lieber so ausdrücken. Legt man für die Schiefe der Ekliptik den Mittelwert zugrunde, so ergeben Sonnenbeobachtungen stets eine im Durchschnitt um $5^{\prime\prime}$ geringere Polhöhe als Beobachtungen von Zirkumpolarsternen. Nach meiner Erfahrung gilt das zu \emph{jeder} Jahreszeit. Dieses sonderbare Phänomen ist noch immer ein astronomisches Rätsel. Es wäre gelöst, wenn sich am Instrument etwas fände, das die Annahme rechtfertigte, es gebe alle Zenitdistanzen um $2^{\prime\prime}5$ zu klein an. Ich kann aber überhaupt nichts finden, was stets einen Fehler in derselben Richtung hervorriefe. Besonders möchte ich ausdrücklich darauf hinweisen, dass ich die Visierlinie des Fernrohrs mit einem eigenen Verfahren so genau wie möglich parallel zur Ebene des Instruments ausgerichtet habe. Dass ich zugleich darauf geachtet habe, die Ebene genau senkrecht zu stellen und bei der Berechnung nichts auszulassen, brauche ich nicht eigens zu erwähnen. So wurden beispielsweise die von der vierten Potenz abhängigen Glieder jedes Mal berücksichtigt. Wenn man auch nur eine dieser Vorsichtsregeln außer Acht lässt, wird die Zenitdistanz tatsächlich zu klein. Meine Beobachtungen der letzten Sonnenwende waren folgende:

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l l ccc l}
1814 Dez.\ 17 & W.\ Z.\ D.\ & $74^{\circ}$ & $53^{\prime}$ & $48^{\prime\prime}53$ & 12 Beob. \\
19 & & 74 & 57 & 35.13 & 14 \\
21 & & 74 & 59 & 24.02 & 14 \\
22 & & 74 & 59 & 38.63 & 14 \\
23 & & 74 & 59 & 21.10 & 14 \\
24 & & 74 & 58 & 36.74 & 14 \\
25 & & 74 & 57 & 22.29 & 14 \\
29 & & 74 & 57 & 51.39 & 12 \\
\end{tabular}
\end{center}

\par\indent An jedem Tag waren die Beobachtungen in 2 oder 3 Reihen aufgeteilt. Die einzelnen Reihen wichen meist kaum eine und nie zwei Sekunden vom Mittel ab.

\par\indent Für eine ganz genaue Berechnung dieser Beobachtungen hat mir bisher die Zeit gefehlt. Vorläufig ergibt sich daraus aber für die Zenitdistanz bei der Sonnenwende $74^{\circ}\,59^{\prime}\,36^{\prime\prime}6$. Mit der Polhöhe $51^{\circ}\,31^{\prime}\,55^{\prime\prime}0$ ergibt das eine Schiefe, die um $5^{\prime\prime}$ kleiner ist als in unseren besten Tafeln. Die Polhöhe beruht auf mehr als 200 Beobachtungen des Polarsterns bei seiner oberen und unteren Kulmination. Die untere ergab $51^{\circ}\,31^{\prime}\,55^{\prime\prime}5$, die obere $51^{\circ}\,31^{\prime}\,54^{\prime\prime}5$, wenn ich die Tafeln von Herrn \textsc{Bessel} zugrunde legte.

\Needspace{17\baselineskip}\begin{flushright}
Göttingen, den 24.\ April
\end{flushright}

\par\indent Den Kometen von \textsc{Olbers} werden Sie inzwischen zweifellos längst selbst gefunden und beobachtet haben. Ich fand ihn zwar gleich am 13. März, als ich die erste Nachricht von seiner Entdeckung erhielt. Das äußerst ungünstige Wetter ließ aber erst am 20. eine wirkliche Beobachtung zu. Meine Beobachtungen aus dem März sind folgende:

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|ccc|ccc|ccc}
1815 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{3}{c|}{\shortstack{Scheinbare\\Rektaszension}} & \multicolumn{3}{c}{\shortstack{Scheinbare Dekl.\\Nördlich}} \\

\hline
März 20 & $10^{\mathrm u}$ & $33^{\mathrm m}$ & $6^{\mathrm s}$ & $54^{\circ}$ & $7^{\prime}$ & $1^{\prime\prime}$ & $39^{\circ}$ & $7^{\prime}$ & $47^{\prime\prime}$ \\
21 & 10 & 11 & 37 & 54 & 33 & 21 & 39 & 36 & 57 \\
21 & 10 & 57 & 0 & 54 & 34 & 21 & 39 & 38 & 8 \\
25 & 9 & 46 & 38 & 56 & 28 & 50 & 41 & 38 & 5 \\
30 & 9 & 50 & 57 & 59 & 14 & 3 & 44 & 10 & 27 \\
\end{tabular}\end{center}

\Needspace{20\baselineskip}\SourceLeaf{390}\par\indent Die zweite Beobachtung vom 21. stammt von Herrn \textsc{Enke}, der auch sämtliche Vergleichssterne aus der \emph{Histoire Céleste} reduziert hat. Meine Beobachtungen vom April sind noch nicht reduziert. --- Am 31. März berechnete ich aus den obigen Beobachtungen die folgenden vorläufigen parabolischen Elemente, die auch jetzt noch nicht stark abweichen dürften.

\begin{center}\fontsize{9}{11}\selectfont $\text{Perihel}\left\{\begin{array}{lcr}
\text{Zeit, 24. April 1815} & .\;.\;.\;. & 16^{\mathrm u}\;37^{\mathrm m}\;34^{\mathrm s}\;\text{Göttinger Zeit}\\
\text{Länge} & .\;.\;.\;.\;.\;.\;.\;.\;. & 146^{\circ}\;7\;2\\
\text{Abstand} & .\;.\;.\;.\;.\;.\;.\;. & 1.24738\\
\end{array}\right.$\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.$ & $82\;43\;4$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $45\;8\;55$\\
\end{tabular}\end{center}
\noindent Bewegung rechtläufig.

\par\indent Ich hoffe, dass sich dieser Komet noch bis Juli beobachten lässt und seine Bahn anschließend mit großer Zuverlässigkeit als Ellipse berechnet werden kann.

\par\indent Juno war um die Zeit ihrer Opposition nur von 9. bis 10. Größe. Ich habe sie zweimal gut beobachtet, die Beobachtungen aber noch nicht reduziert.

\par\indent Unser ausgezeichnetes Heliometer konnte bisher mangels einer festen Aufstellung nur wenig genutzt werden. Vorgestern ist endlich das parallaktische Stativ angekommen, das seit fast einem Jahr bestellt war und von \textsc{Frauenhofer} äußerst schön und einfallsreich ausgeführt wurde.
\clearpage
%
\pdfbookmark[1]{Komet (3. Juli 1815)}{de-comet1815jul}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-390-lower}{}\label{native-390-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 105. Seite 1041..1043. 3. Juli 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Im 55. Stück dieser Zeitschrift [S. 382 d. B.] wurden die ersten Beobachtungen des jetzt sichtbaren Kometen von der hiesigen Sternwarte mitgeteilt. Wir können nun die folgenden zwei von Herrn Prof. \textsc{Gauss} hinzufügen, den zufällige Umstände zu einer recht langen Unterbrechung gezwungen hatten.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & Mittlere Zeit & Rektaszension & Deklination.\\\hline
April 2 & $9^{\mathrm u}\;11^{\mathrm m}\;55^{\mathrm s}$ & $61^{\circ}\;2^{\prime}\;27^{\prime\prime}$ & $45^{\circ}\;39^{\prime}\;57^{\prime\prime}\;\mathrm{N.}$\\
Juni 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
\end{tabular}\end{center}

\Needspace{23\baselineskip}\par\indent Von den zahlreichen Beobachtungen, die auswärtige Astronomen mitgeteilt haben, führen wir hier nur die an, die Herr \textsc{Santini} an der Sternwarte in Padua angestellt hat. Der Sekretär der dortigen Sektion des K. K. Instituts, Herr Ritter \textsc{Brera}, hat sie Herrn Prof. \textsc{Gauss} in einem Schreiben vom 19. Mai zugesandt.

\SourceLeaf{391}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mittlere Zeit\\in Padua} & \shortstack{Rektaszension} & \shortstack{Nördliche\\Deklination}\\\hline
April 24 & $9^{\mathrm u}\;39^{\mathrm m}\;50^{\mathrm s}$ & $80^{\circ}\;49^{\prime}\;33^{\prime\prime}$ & $56^{\circ}\;3^{\prime}\;16^{\prime\prime}$\\
28 & $8\;57\;49$ & $85\;57\;54$ & $57\;37\;53$\\
Mai 1 & $8\;57\;22$ & $90\;16\;13$ & $58\;41\;7$\\
2 & $9\;8\;51$ & $91\;47\;15$ & $59\;0\;32$\\
2 & $9\;40\;22$ & $91\;48\;48$ & $59\;0\;40$\\
6 & $9\;29\;48$ & $98\;13\;9:$ & $\text{wolkig}$\\
8 & $9\;10\;55$ & $101\;40\;4$ & $60\;35\;36$\\
8 & $9\;45\;26$ & $101\;42\;13$ & $60\;37\;0$\\
10 & $9\;9\;11$ & $105\;14\;41$ & $60\;59\;45:$\\
11 & $8\;37\;5$ & $107\;4\;0$ & $61\;6\;4$\\
11 & $9\;22\;30$ & $107\;7\;18$ & $61\;7\;30$\\
12 & $9\;3\;20$ & $108\;57\;37$ & $61\;16\;32:$\\
12 & $9\;48\;15$ & $109\;2\;11$ & $61\;16\;7$\\
17 & $10\;15\;15$ & $118\;47\;45$ & $61\;30\;45$\\
17 & $10\;31\;5$ & $118\;49\;35$ & $61\;30\;47$\\
\end{tabular}\end{center}

\par\indent Diese Beobachtungen wurden mit einem Kreismikrometer am \textsc{Adams}schen Quadranten angestellt.

\par\indent Mehrere Astronomen haben inzwischen neue parabolische Elemente bestimmt, die alle nur wenig von den ersten Elementen abweichen, die Herr Prof. \textsc{Gauss} bestimmt hat und die an der genannten Stelle mitgeteilt wurden. So gut alle diese Elemente die früheren Beobachtungen auch wiedergaben, sie teilten doch das gleiche Schicksal. Die späteren Beobachtungen wichen schneller und stärker davon ab, als man es sonst bei solchen Berechnungen gewohnt ist. Das deutete bereits auf eine merkliche Abweichung der Bahn von einer Parabel hin. Da der Komet nun immer lichtschwächer und seine Beobachtung immer schwieriger wird, hielt Herr Prof. \textsc{Gauss} es für nützlich, die parabolischen Elemente noch einmal zu korrigieren, um die weiteren Beobachtungen zu erleichtern. Aus den Beobachtungen vom 6. März und 25. April (beide von Herrn Dr. \textsc{Olbers}) und vom 12. Juni erhielt er folgende Ergebnisse:

\Needspace{12\baselineskip}\begin{center}\fontsize{10}{12}\selectfont Durchgang durch das Perihel am 25. April.\par $11^{\mathrm u}\;41^{\mathrm m}\;19^{\mathrm s}$ M. Z. in Göttingen\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge des Perihels & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $147^{\circ}\;35^{\prime}\;55^{\prime\prime}$\\
Kleinster Abstand & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.23024$\\
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $82^{\circ}\;43^{\prime}\;6^{\prime\prime}$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;43\;13$\\
\end{tabular}\end{center}\begin{center}Bewegung rechtläufig.\end{center}

\par\indent Diese Elemente kommen den drei Beobachtungen in jeder Hinsicht sehr nahe. Dennoch weichen sie sehr stark von den dazwischenliegenden Beobachtungen ab (bei der Rektaszension um \emph{bis zu elf Minuten}). Diese Erscheinung kann oft vorkommen und sollte nicht überraschen. Daraus folgt einerseits, dass die Bahn beträchtlich von einer Parabel abweicht, und andererseits, dass sich die drei genannten Beobachtungen zur Bestimmung des Kegelschnitts nicht eignen, da sie ihn für sich genommen bis zu einem gewissen Grad unbestimmt lassen. (Der eigentliche Grund für dieses Phänomen liegt darin, dass die Richtung der geozentrischen Bewegung um die Zeit der mittleren Beobachtung fast mit der Richtung eines vom Kometen zur Sonne gezogenen Großkreises zusammenfiel. Siehe die letzten Artikel im ersten Abschnitt des zweiten Buchs der \emph{Theor. Mot. C. C.}.) Es ist daher zu erwarten, dass auch die folgende kurze, aus diesen parabolischen Elementen berechnete Ephemeride von Anfang an merklich von der tatsächlichen Bewegung abweicht. Sie wird zu kleine Rektaszensionen und zu große Deklinationen liefern, dürfte aber doch genau genug sein, um den Kometen leichter zu finden:

\SourceLeaf{392}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c}
\shortstack{$10^{\mathrm u}\;53^{\mathrm m}$\\in Göttingen} & \shortstack{Rektaszension} & Deklination\\\hline
Juni 20 & $174^{\circ}\;46^{\prime}$ & $46^{\circ}\;47^{\prime}\;\mathrm{N.}$\\
24 & $178\;55$ & $43\;56$\\
28 & $182\;41$ & $41\;3$\\
Juli 2 & $186\;7$ & $38\;8$\\
6 & $189\;16$ & $35\;16$\\
10 & $192\;11$ & $32\;25$\\
14 & $194\;53$ & $29\;40$\\
\end{tabular}\end{center}

\par\indent Am 20. Juni beträgt die Lichtstärke noch $\frac{3}{10}$ der Lichtstärke am Tag der Entdeckung des Kometen, am 14. Juli hingegen nur die Hälfte davon.

\par\indent Obwohl es für eine genaue Bestimmung der wahren Bahn des Kometen noch zu früh ist, hielt Herr Prof. \textsc{Gauss} eine vorläufige Bestimmung für interessant. Sie gibt wenigstens eine ungefähre Vorstellung davon, wie unerwartet stark die Bahn von der Parabel abweicht, und kann außerdem dazu dienen, die Beobachtungen im Hinblick auf eine genauere Bestimmung zu erörtern und vorzubereiten. Dem Zweck entsprechend wurde die Rechnung nur überschlägig ausgeführt, allein auf fünf vereinzelte Beobachtungen gestützt und ohne jede Berücksichtigung von Präzession, Aberration, Nutation und Parallaxe. Diese Umstände peinlich genau zu berücksichtigen, wäre bei einer solchen ersten Bestimmung verlorene Mühe gewesen.

\Needspace{13\baselineskip}\begin{center}
Vorläufige \emph{elliptische} Elemente des Kometen von 1815.
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch das Perihel am 26. April $0^{\mathrm u}\;21^{\mathrm m}\;25^{\mathrm s}$\end{center}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge des Perihels & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $148^{\circ}\;58^{\prime}\;48^{\prime\prime}$\\
Abstand im Perihel & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.21349$\\
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $83\;26\;21$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;30\;43$\\
Exzentrizität & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.933149$\\
\end{tabular}\end{center}

\par\indent Daraus ergeben sich ferner ein Abstand im Aphel von 35.091 und eine Umlaufzeit von $77\frac{1}{8}$ Jahren, fast so lang wie die des \textsc{Halley}schen Kometen. Mit diesen Elementen entfallen alle jene groben Abweichungen der parabolischen Bahn vollständig. Herr Prof. \textsc{Gauss} glaubt sie daher schon jetzt als eine Annäherung an die Wahrheit ansehen zu dürfen. Selbst wenn eine spätere genauere Rechnung eine merklich längere Umlaufzeit ergibt, wird sie doch kaum mehr als 100 Jahre betragen können. Man kann diesen Kometen daher schon jetzt als eine der bemerkenswertesten Erscheinungen in den Annalen der Astronomie ansehen.
\clearpage
%
\pdfbookmark[1]{Gauß an Bode (9. August 1815)}{de-bode1815aug}
\clearpage\fancyhead[L]{\small GAUSS AN BODE.}\hypertarget{native-392-lower}{}\label{native-392-lower}
\begin{center}\textbf{GAUSS AN BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1818. Seite 229..232. Berlin 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\begin{flushright}
Göttingen, den 9. August 1815.
\end{flushright}

\par\indent Gerne teile ich Ihnen hier alle meine Kometenbeobachtungen mit. Das äußerst ungünstige Wetter und der Mondschein werden mich, fürchte ich, wohl daran hindern, weitere Beobachtungen hinzuzufügen, obwohl der Komet sonst noch einige Wochen gut zu beobachten wäre.

\SourceLeaf{393}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare nördliche\\Deklination}\\\hline
März 20 & $10^{\mathrm u}\;33^{\mathrm m}\;6^{\mathrm s}$ & $54^{\circ}\;7^{\prime}\;1^{\prime\prime}$ & $39^{\circ}\;7^{\prime}\;47^{\prime\prime}$\\
21 & $10\;11\;37$ & $54\;33\;21$ & $39\;36\;57$\\
25 & $9\;46\;38$ & $56\;28\;50$ & $41\;38\;5$\\
30 & $9\;50\;57$ & $59\;13\;2$ & $44\;10\;27$\\
April 2 & $9\;11\;55$ & $61\;2\;27$ & $45\;39\;57$\\
Juni 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
30 & $10\;49\;12$ & $184\;39\;24$ & $39\;22\;5$\\
Juli 13 & $10\;57\;20$ & $194\;32\;52$ & $29\;53\;54$\\
27 & $10\;4\;59$ & $203\;0\;56$ & $20\;37\quad:$\\
29 & $10\;13\;58$ & $204\;6\;3$ & $19\;24\;13$\\
Aug. 4 & $10\;14\;7$ & $207\;14\;8$ & $15\;53\;49$\\
\end{tabular}\end{center}

\par\indent Am 13. und 27. Juli sowie am 4. August wurden Sterne aus \textsc{Piazzis} Katalog (XII, 268; 1 Boot.; XIII, 264. 265. 284) zum Vergleich herangezogen, an allen anderen Tagen Sterne aus der Histoire Céleste und den Mem. 1790. Alle Beobachtungen wurden mit dem Kreismikrometer des 10 Fuß langen \textsc{Herschel}schen Teleskops angestellt, ausgenommen die vom 12. Juni. An diesem Tag wurde der Komet mit dem \textsc{Frauenhofer}schen Heliometer, das auf einer ausgezeichneten parallaktischen Montierung stand, mit 219 Ursae majoris \textsc{Bode} (berechnet aus den Mem. 1790) verglichen. Dazu dienten der Abstand und der unmittelbar am Instrument abgelesene Positionswinkel. So ausgezeichnet die Ergebnisse dieser Methode bei helleren Kometen auch sein mögen, in diesem Fall ziehe ich gute Beobachtungen mit dem Kreismikrometer vor. Der lichtschwache Komet verschwand neben dem mehr als 5-mal so hellen Stern völlig und war nur zu erkennen, wenn die eine Hälfte des Objektivs größtenteils abgedeckt war.

\Needspace{23\baselineskip}\par\indent Meine schon Ende März berechneten parabolischen Elemente habe ich Ihnen, glaube ich, bereits mitgeteilt. Sie weichen in den folgenden Monaten stärker von der Bewegung des Kometen ab, als man es sonst in solchen Fällen gewohnt ist. Sobald ich die Beobachtung vom 12. Juni erhalten hatte, berechnete ich aus ihr und zwei Beobachtungen von \textsc{Olbers} vom 6. März und 25. April neue parabolische Elemente, die ich hier angebe:

\Needspace{12\baselineskip}\begin{center}\fontsize{10}{12}\selectfont Durchgang durch das Perihel am 25. April 1815.\par $11^{\mathrm u}\;41^{\mathrm m}\;19^{\mathrm s}$ M. Z. in Göttingen\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge des Perihels & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $147^{\circ}\;35^{\prime}\;55^{\prime\prime}$\\
Länge des aufsteigenden Knotens & $.\;.\;.\;.\;.\;.\;.\;.$ & $82\;43\;6$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;43\;13$\\
Kleinster Abstand von der Sonne & $.\;.\;.\;.\;.\;.\;.\;.$ & $1.23024$\\
\end{tabular}\end{center}\begin{center}Bewegung rechtläufig.\end{center}

\par\indent Diese Elemnnte geben die drei zugrunde gelegten Beobachtungen vollständig und fast genau wieder. Trotzdem weichen sie von den dazwischenliegenden Beobachtungen beträchtlich ab (in der Rektaszension um bis zu 11 Minuten). Es kann oft vorkommen, dass drei vollständige Beobachtungen nicht ausreichen, um den Kegelschnitt zu bestimmen. Darüber habe ich in den letzten Artikeln des ersten Abschnitts des zweiten Buchs der Theoria Motus C. C. ausführlicher gesprochen. Da aber die Abweichung der parabolischen Elemente von den anderen Beobachtungen eindeutig zeigte, dass sich die Bahn stark von einer Parabel unterscheiden musste, schien es mir interessant, eine vorläufige hypothesenfreie Berechnung der Bahn vorzunehmen. Ich legte 5 Beobachtungen zugrunde, die durch die daraus ermittelte Ellipse bis auf Kleinigkeiten wiedergegeben wurden. Auch haben diese Elemente (um die Mitte Juni berechnet und im 105. Stück der hiesigen Gel. Anz. [S. 385 d. B.] abgedruckt) bis auf meine letzten Beobachtungen durchgehend gut mit den Beobachtungen \SourceLeaf{394}übereingestimmt. Herr \textsc{Nicolai} hat sie inzwischen schon einmal durch eine genauere Rechnung und die Verwendung weiterer Beobachtungen verbessert. Er erhielt nur kleine Änderungen. Mit Freude sehe ich auch, dass unser ausgezeichneter \textsc{Bessel} Ergebnisse erhalten hat, die sehr gut damit übereinstimmen. Den weiteren Feinschliff werde ich diesen geschickten Händen überlassen. Die Ergebnisse werden ein kostbares Vermächtnis für unsere Enkel sein, die die Wiederkehr dieses höchst bemerkenswerten Kometen feiern werden.

\Needspace{14\baselineskip}\begin{center}
\emph{Elliptische Elemente des Kometen von} 1815.
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch das Perihel am 26. April.\par $0^{\mathrm u}\;21^{\mathrm m}\;25^{\mathrm s}$ in Göttingen.\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Länge des Perihels & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $148^{\circ}\;58^{\prime}\;48^{\prime\prime}$\\
Abstand vom Perihel & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $1.21349$\\
Aufsteigender Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $83^{\circ}\;26^{\prime}\;21^{\prime\prime}$\\
Neigung der Bahn & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $44\;30\;43$\\
Exzentrizität & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.933149$\\
\end{tabular}\end{center}

\par\indent Daraus ergeben sich ferner ein Abstand im Aphel von $35.0911$ und eine Umlaufzeit von $77\tfrac12$ Jahren. Diese Umlaufzeit kann nur um wenige Jahre unsicher sein und ist wahrscheinlich noch etwas zu groß.

\Needspace{9\baselineskip}\par\indent Von Juno, die bei der diesjährigen Opposition nur die 10. Größe hatte, habe ich die folgenden drei Beobachtungen gemacht. Vielleicht sind es überhaupt die einzigen, die diesmal angestellt wurden.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{llrccc}
1815 & März & 1. & $10^{\mathrm u}\;22^{\mathrm m}\;0^{\mathrm s}$ & $\mathrm{AR}=197^{\circ}\;7^{\prime}\;56^{\prime\prime}8$ & $\mathrm{Decl.}=2^{\circ}\;19^{\prime}\;3^{\prime\prime}0\;\mathrm{S.}$\\
 & & 29. & $10\;8\;57$ & $192\;31\;51.8$ & $1\;32\;38.1\;\mathrm{N.}$\\
 & April & 8. & $9\;27\;43$ & $190\;34\;51.9$ & $2\;53\;24.2$ ---\\
\end{tabular}\end{center}

\par\indent Was das \textsc{Frauenhofer}sche Heliometer betrifft, für das ich im vergangenen Frühjahr das überaus schöne parallaktische Stativ erhalten habe, so wäre eine etwas ausführlichere Beschreibung ohne genaue Zeichnung wohl kaum verständlich. Ich bin überzeugt, dass man sich bei einer sehr festen Aufstellung des Instruments auf die Bewegungen der parallaktischen Montierung bis auf $\tfrac12$ Bogenminute verlassen könnte (die Nonien zeigen sogar $10^{\prime\prime}$ an). Das erlauben meine jetzigen Räumlichkeiten aber nicht. Ich muss das Instrument bald in diese, bald in jene Türöffnung stellen. Inzwischen habe ich jedoch einen Weg gefunden, es überall in sehr kurzer Zeit bis auf 1 oder höchstens $2^{\prime}$ richtig auszurichten. Bei günstiger Luft finde ich dann zum Beispiel den Polarstern, den Merkur und dergleichen auch am Tag ohne große Mühe.
\clearpage
%
\pdfbookmark[1]{Komet (18. September 1815)}{de-comet1815sep}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-394-lower}{}\label{native-394-lower}
\begin{center}\textbf{KOMET.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 149. Seite 1473..1476. 18. September 1815.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}

\par\indent Prof. \textsc{Gauss} hat den höchst bemerkenswerten Kometen, über den wir in dieser Zeitschrift mehrmals berichtet haben, an der hiesigen Sternwarte länger beobachtet, als anfangs zu hoffen war. Da die Beobachtungen jetzt abgeschlossen sind, stellen wir sie hier vollständig zusammen.

\SourceLeaf{395}\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{l|c|c|c}
1815 & \shortstack{Mittlere Zeit\\in Göttingen} & \shortstack{Scheinbare\\Rektaszension} & \shortstack{Scheinbare\\Deklination}\\\hline
März 20 & $10^{\mathrm u}\;33^{\mathrm m}\;6^{\mathrm s}$ & $54^{\circ}\;7^{\prime}\;1^{\prime\prime}$ & $39^{\circ}\;7^{\prime}\;47^{\prime\prime}\;\mathrm{N.}$\\
21 & $10\;11\;37$ & $54\;33\;21$ & $39\;36\;57$\\
25 & $9\;46\;38$ & $56\;28\;50$ & $41\;38\;5$\\
30 & $9\;50\;57$ & $59\;13\;3$ & $44\;10\;27$\\
April 2 & $9\;11\;55$ & $61\;2\;27$ & $45\;39\;57$\\
Juni 12 & $10\;53\;31$ & $165\;3\;3$ & $52\;8\;25$\\
30 & $10\;49\;12$ & $184\;39\;24$ & $39\;22\;5$\\
Juli 13 & $10\;57\;20$ & $194\;32\;52$ & $29\;53\;54$\\
27 & $10\;4\;59$ & $203\;0\;56$ & $20\;37\quad:$\\
29 & $10\;13\;58$ & $204\;6\;3$ & $19\;24\;13$\\
Aug. 4 & $10\;14\;7$ & $207\;14\;8$ & $15\;53\;49$\\
25 & $9\;1\;44$ & $217\;1\;31$ & $5\;33\;36$\\
\end{tabular}\end{center}

\par\indent Wir bemerken dazu noch, dass am 13. und 27. Juli und am 4. August Sterne aus \textsc{Piazzis} Katalog zum Vergleich herangezogen wurden. An allen übrigen Tagen wurden dagegen Sterne verwendet, deren Positionen aus der \emph{Histoire Céleste} oder den \emph{Mémoires de l’Ac. de Paris} 1790 reduziert worden waren. Alle Beobachtungen wurden mit dem Kreismikrometer des 10 Fuß langen \textsc{Herschel}schen Teleskops angestellt, ausgenommen die vom 12. Juni. An diesem Tag wurden der Abstand vom Stern Nr. 219 im Großen Bären nach \textsc{Bode} und der Positionswinkel mit einem ausgezeichneten \textsc{Frauenhofer}schen Heliometer gemessen.

\par\indent Die elliptische Bahn, die Herr Prof. \textsc{Gauss} um die Mitte des Juni bestimmt hatte und die im 105. Stück dieser Zeitschrift [S. 385 d. B.] mitgeteilt wurde, stimmte auch mit allen späteren Beobachtungen weiterhin gut überein. Die späteren Bestimmungen dieser Bahn durch die Herren \textsc{Bessel} und \textsc{Nicolai}, die auf einer sorgfältigeren Untersuchung der Beobachtungen beruhen, weichen ebenfalls nur wenig davon ab. Bei der kurzen Umlaufzeit dieses Kometen kann jetzt nur noch eine geringe Unsicherheit bestehen. Wir stellen diese Bestimmungen hier zusammen.

\Needspace{21\baselineskip}\begin{center}
\emph{Elliptische Elemente des Kometen berechnet vom Hrn. Prof.} \textsc{Bessel.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch das Perihel am 26. April.\par $0^{\mathrm u}\;5^{\mathrm m}\;14^{\mathrm s}5$ Mittlere Zeit in Paris\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\end{center}

\Needspace{21\baselineskip}\begin{center}
\emph{Elliptische Elemente des Kometen, berechnet von Hrn.} \textsc{Nicolai}, \emph{auf der Seeberger Sternwarte.}
\end{center}

\begin{center}\fontsize{10}{12}\selectfont Durchgang durch das Perihel am 26. April.\par $0^{\mathrm u}\;55^{\mathrm m}\;32^{\mathrm s}$ M. Z. der Seeberger Sternwarte\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\SourceLeaf{396}\begingroup\setlength{\rightskip}{0pt plus 1em}\par\indent Der Vergleich der letzteren Elemente mit den jüngsten hiesigen Beobachtungen ergab folgende\par\endgroup

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{9pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{13\baselineskip}\par\indent Bei dieser Gelegenheit holen wir auch den Bericht über die Beobachtungen der \emph{Juno} nach, die Herr Prof. \textsc{Gauss} um die Zeit der Opposition gemacht hat. Dieser diesmal ungewöhnlich lichtschwache Planet scheint an keiner anderen Sternwarte beobachtet worden zu sein.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{14\baselineskip}\par\indent Herr \textsc{Nicolai} übernahm es, diese Beobachtungen mit den letzten von Herrn \textsc{Möbius} berechneten Elementen zu vergleichen (siehe Mon. Corresp. 1813, Bd. XXVIII, S. 577). Nachdem er die Epoche um $4^{\prime}$ $55^{\prime\prime}$ vergrößert hatte, fand er folgende

\begin{center}
\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\noindent und daraus die Opposition mit der Sonne

\begin{center}31. März 1815.\quad $12^{\mathrm u}\;56^{\mathrm m}\;43^{\mathrm s}$ Mittlere Zeit in Göttingen\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\Needspace{21\baselineskip}\par\indent Durch die Verbindung dieser Opposition mit den drei vorhergehenden erhielt dieser geschickte Astronom außerdem folgende

\Needspace{18\baselineskip}\begin{center}
\emph{Neue Elemente der Juno.}
\end{center}

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}%
\end{center}

\par\indent Eine von Herrn \textsc{Nicolai} aus diesen Elementen berechnete Ephemeride wird im Astronomischen Jahrbuch für 1818 veröffentlicht werden.
\clearpage
%
\pdfbookmark[1]{Gauß an Bode (10. August 1816)}{de-bode1816aug}
\clearpage\fancyhead[L]{\small JUNO.}\SourceLeaf{397}
\begin{center}\textbf{GAUSS AN BODE.}\par\vspace{4pt}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1819. Seite 219..221. Berlin 1816.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, den 10. August 1816.\end{flushright}

\par\indent Wie gewünscht, verehrtester Freund, sende ich Ihnen hiermit gerne die Ephemeriden für die nächste Erscheinung von Pallas und Juno und füge einige Anmerkungen hinzu.

\par\indent Die Ephemeride für Pallas hat Herr \textsc{Westphal} aus Schwerin berechnet, der sich hier zurzeit mit Eifer der Astronomie widmet. Dabei wurden die Störungen, wie seit 5 Jahren stets, nach meiner Theorie berücksichtigt. Daher ist die genaueste Übereinstimmung zu erwarten. Die nächste Opposition hat Herr \textsc{Westphal} wie folgt vorausberechnet:
\begin{center}\fontsize{10}{12}\selectfont
11. Juli 1817. $8^{\mathrm u}\;45^{\mathrm m}\;5^{\mathrm s}$ Mittlere Zeit in Göttingen\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $289^{\circ}\;3^{\prime}\;22^{\prime\prime}$\\
Geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $43\;33\;1$\\
\end{tabular}\end{center}

\par\indent Pallas wird im nächsten Jahr sehr lichtschwach sein und nur die 10. bis 11. Größenklasse haben. Hier ist eine Übersicht über ihre Lichtstärke bei den letzten Oppositionen und der kommenden:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{11pt}\begin{tabular}{lr|lr}
1812 & $0.01666$ & 1816 & $0.05997$\\
1813 & $0.01475$ & 1817 & $0.01289$\\
1814 & $0.05476$ & 1818 & $0.02122$\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\par\indent Juno habe ich selbst zweimal mit dem Kreismikrometer beobachtet:
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}\begin{tabular}{l|c|c|c}
1816 & Mittlere Zeit & Rektaszension & \shortstack{Südliche\\Deklination}\\\hline
Juni 12 & $10^{\mathrm u}\;47^{\mathrm m}\;27^{\mathrm s}5$ & $251^{\circ}\;46^{\prime}\;8^{\prime\prime}0$ & $3^{\circ}\;42^{\prime}\;4^{\prime\prime}7$\\
13 & $10\;27\;34.7$ & $251\;33\;47.6$ & $3\;41\;11.7$\\
\end{tabular}\end{center}

\Needspace{11\baselineskip}\par\indent Bei dem ungewöhnlich schlechten Wetter im vergangenen Frühjahr konnten keine weiteren Beobachtungen gemacht werden. Daraus habe ich folgende Ergebnisse für die Opposition abgeleitet:
\begin{center}\fontsize{10}{12}\selectfont
3. Juni 1816. $4^{\mathrm u}\;20^{\mathrm m}\;20^{\mathrm s}$ Mittlere Zeit in Göttingen\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $252^{\circ}\;51^{\prime}\;39^{\prime\prime}2$\\
Geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $18\;34\;3.1$ Nördl.\\
\end{tabular}\end{center}

\Needspace{9\baselineskip}\par\indent Herr \textsc{Enke}, der diese Rechnung später wiederholte und dabei auch die Beobachtungen aus Wilna heranzog, fand
\begin{center}\fontsize{10}{12}\selectfont
3. Juni \quad $4^{\mathrm u}\;17^{\mathrm m}\;31^{\mathrm s}$ \quad Mittlere Zeit in Göttingen\par
$252^{\circ}\;51^{\prime}\;32^{\prime\prime}6$\par
$18\;34\;14.6$
\end{center}

\Needspace{15\baselineskip}\par\indent Aus der Kombination der letzten vier Oppositionen leitete ich folgende Elemente ab:
\SourceLeaf{398}\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{lcr}
Mittlere Länge 6. Sept. 1817. $0^{\mathrm u}$ in Göttingen & $.\;.$ & $8^{\circ}\;51^{\prime}\;41^{\prime\prime}$\\
Perihel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $53\;16\;46$\\
Knoten & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $171\;9\;41$\\
Neigung & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $13\;3\;49$\\
Exzentrizitätswinkel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $14\;46\;0$\\
Tägliche mittlere tropische Bewegung & $.\;.\;.\;.$ & $812^{\prime\prime}40187$\\
Logarithmus der großen Halbachse & $.\;.\;.\;.\;.\;.$ & $0.4269223$\\
\end{tabular}\end{center}

\par\indent (Es ist wohl überflüssig zu erwähnen, dass diese Elemente allein für die Berechnung der nächsten Ephemeride berechnet wurden. Solange die Störungen noch nicht entwickelt sind, ist dieses Verfahren das bequemste und genaueste.)
\par\indent Aus diesen Elementen hat Herr Prof. \textsc{Harding} eine Ephemeride für die nächste Erscheinung berechnet, von der ich Ihnen hier eine Abschrift beilege. Dieselbe Rechnung hat auch Herr \textsc{Posselt} ausgeführt. Seine Ephemeride weicht von der hier vorliegenden überall nur in den Sekunden ab und wird in der Zeitschrift von Herrn \textsc{von Lindenau} abgedruckt. Nach der Rechnung von Herrn Professor \textsc{Harding} aus den oben angegebenen Elementen fällt die nächste Opposition auf den folgenden Zeitpunkt.
\begin{center}\fontsize{10}{12}\selectfont
6. Sept. 1817. $4^{\mathrm u}\;10^{\mathrm m}\;30^{\mathrm s}$ mittlere Zeit in Göttingen.\par
\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Wahre Länge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $343^{\circ}\;37^{\prime}\;36^{\prime\prime}$\\
Geozentrische Breite & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $3\;6\;9$ Nördl.\\
Die Lichtstärke 1816 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.01747$\\
\hfill1817 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $0.11398$\\
\end{tabular}\end{center}

\Needspace{18\baselineskip}\par\indent Erlauben Sie mir noch ein paar Bemerkungen über veränderliche Sterne. Dem von Herrn Prof. \textsc{Harding} entdeckten Stern in der Jungfrau schreibt Herr \textsc{Koch} im Jahrbuch für 1818 eine Periode von 295 Tagen zu, ohne anzugeben, worauf sie beruht. Diese Periode ist aber mit den Beobachtungen von Herrn Prof. \textsc{Harding} nicht vereinbar. — Einen zweiten veränderlichen Stern bemerkte Herr Prof. \textsc{Harding} im Jahr 1811 im Wassermann südlich unterhalb von $\omega^2$. Ausgehend von der sechsten Größenklasse verblasst der Stern allmählich, bis er nach ungefähr $2\frac12$ Monaten völlig unsichtbar ist. Seine Helligkeitsschwankungen scheinen überhaupt keiner regelmäßigen Periode zu folgen. Seine mittlere Position im Jahr 1800 war
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lcr}
Rektaszension & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $353^{\circ}\;21^{\prime}\;48^{\prime\prime}5$\\
Jährliche. Ver. & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+46.56$\\
Südliche Deklination & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $16^{\circ}\;23^{\prime}\;13^{\prime\prime}4$\\
Jährliche Abnahme & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $19.88$.\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Polarstern und Sonne (18. Juli 1817)}{de-polaris1817jul}
\clearpage\fancyhead[L]{\small POLARSTERN.}\hypertarget{native-398-part-lower}{}\label{native-398-part-lower}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont
V. \textsc{Lindenau} u. \textsc{Bohnenberger} Zeitschrift für Astronomie u. verwandte Wiss.\par
Band IV. Seite 119..131. Juli u. August. 1817.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, den 18. Juli 1817.\end{flushright}
\par\indent Wenn ich mich nicht irre, mein teuerster Freund, habe ich Ihnen meine Beobachtungen des Polarsterns mit dem zwölfzolligen \textsc{Reichenbach}schen Kreis noch nicht vollständig mitgeteilt. Ich freue mich, dass ich \SourceLeaf{399} sie jetzt mit einer Reihe von Beobachtungen zur Sonnenwende verbinden kann, die in diesem Jahr durch das schönste Wetter mehr als je begünstigt wurden. Diese Beobachtungen wurden an der neuen Sternwarte gemacht. Deren Bau ist, wie Sie wissen, noch nicht ganz vollendet, und der eigentliche Betrieb wird erst beginnen, wenn die neuen Meridianinstrumente eingetroffen und aufgestellt sind. Nach meiner geodätischen Bestimmung liegt die Mitte der neuen Sternwarte $6^{\prime\prime}11$ südlich und $1^{\mathrm s}90$ östlich von der Mitte der alten. Der Platz, an dem ich den Polarstern beobachtet habe, liegt $0^{\prime\prime}12$ nördlich, der Platz der Sonnenbeobachtungen $0^{\prime\prime}16$ südlich von der Mitte.

\par\indent Sie erinnern sich, dass ich in einigen meiner früheren Briefe eine Vermutung über den viel besprochenen Unterschied zwischen der aus Beobachtungen der Zirkumpolarsterne und der aus Sonnenbeobachtungen bestimmten Polhöhe erwähnt habe. Bei den kleineren Repetitionskreisen könnte dieser Unterschied auf eine Durchbiegung des Fernrohrs auf der Objektivseite zurückgehen, da man am Objektiv einen kräftigen Messingring als Gegengewicht für das Prismenokular und die Klammer aufsteckt. Falls dies eine nachteilige Durchbiegung verursacht, müsste man nach \textsc{Reichenbachs} Rat das aufgesteckte Gewicht so weit verringern, dass es gerade das Fernrohr richtig ausbalanciert. Die Klammer wäre durch ein am Alhidadenkreis angeschraubtes Gewicht auszubalancieren. Für meinen Zweck war es jedoch noch günstiger, das aufgesteckte Gewicht ganz abzunehmen und das vollständige Gleichgewicht durch ein am Alhidadenkreis angeschraubtes Gewicht herzustellen. Wäre jene Vermutung begründet gewesen, so hätte die verbleibende Durchbiegung auf der Okularseite des Fernrohrs nun offensichtlich einen Fehler in der entgegengesetzten Richtung verursachen müssen. Wären zuvor alle Zenitdistanzen infolge einer Durchbiegung zu klein gemessen worden, so müssten sie nun alle zu groß werden, und die Beobachtungen des Polarsterns müssten eine zu kleine, die Sonnenbeobachtungen eine zu große Polhöhe ergeben. Das Ergebnis hat dies jedoch keineswegs bestätigt. Die an der neuen Sternwarte aus dem Polarstern mit angeschraubtem Gewicht bestimmte Polhöhe ist fast haarscharf dieselbe wie diejenige, die sich aus der Übertragung der mit aufgestecktem Gewicht an der alten Sternwarte beobachteten Polhöhe ergibt. Die Sonnenbeobachtungen weichen in derselben Richtung und um denselben Betrag ab wie zuvor. Anfangs, bevor das Wetter zusammenhängende astronomische Beobachtungen zuließ, hatte ich einen anderen Weg gewählt, um die Vermutung zu prüfen. Ich hatte mehrere Reihen von Zenitdistanzen eines Gegenstands auf der Erde beobachtet, einige mit aufgestecktem, die anderen mit angeschraubtem Gewicht. Die ersten Reihen ergaben tatsächlich einen Unterschied in der Richtung und ungefähr in der Größe, die zu erwarten gewesen wären, wenn dies wirklich die Ursache gewesen wäre. In den folgenden Reihen verschwand dieser Unterschied jedoch fast ganz. Überhaupt stimmten die Beobachtungen des irdischen Gegenstands, den man nicht so genau anvisieren konnte wie Gegenstände am Himmel, weniger gut überein, als für diese Prüfung nötig gewesen wäre.

{\rightskip=0pt plus 1em \par\indent Wenn dieser äußerst bemerkenswerte Unterschied auf das Instrument zurückgeht, muss es in seiner Bauweise etwas geben, das dazu führt, dass wir die Zenitdistanzen damit zu klein beobachten. Jenes Gewicht war nicht die Ursache. Nach sorgfältiger Prüfung habe ich auch festgestellt, dass mehrere andere Umstände, die ich in Verdacht zu ziehen geneigt war, keinen Einfluss hatten. Ich gestehe, dass ich bisher keinen Umstand gefunden habe, dem ich eine \emph{solche} Wirkung zuschreiben könnte. Eine Wirkung in \emph{entgegengesetzter} Richtung wäre viel leichter zu erklären und kann tatsächlich eintreten, wenn man nicht auf der Hut ist. Wie Sie wissen, habe ich selbst im vergangenen Winter eine solche Erfahrung gemacht. Ich hatte den Kreis ganz zerlegt, gereinigt und wieder zusammengesetzt. Meine ersten Beobachtungen des Polarsterns ergaben wiederholt eine um $20^{\prime\prime}$ zu kleine Polhöhe. Es gab also etwas, das die Zenitdistanzen vergrößerte. Nach mehreren anderen Prüfungen fand ich die Fehlerquelle bald in einer Durchbiegung des Okularrohrs, das an seinem äußersten Ende im Fernrohr von der Feder \SourceLeaf{400} festgehalten wird. Die Feder hatte vielleicht etwas an Spannkraft verloren. Nachdem sie durch leichtes Biegen die nötige Spannkraft zurückerhalten hatte, verschwand der Fehler sofort. Derselbe Fehler tritt auch auf, wenn der Faden, an dem die Zenitdistanzen beobachtet werden, nicht richtig gespannt ist. Der Faden hängt dann in der Mitte unter seinem eigenen Gewicht durch, und man beobachtet offensichtlich zu große Zenitdistanzen. Es braucht wohl kaum daran erinnert zu werden, dass es hier um geringe Fehler geht. Wenn der schlaffe Faden aber in der Mitte um ein paar Sekunden durchhängt und seine gesamte Länge vielleicht mehr als ein Grad beträgt, erkennt das Auge noch keine Krümmung, es sei denn, dass man das Bild einer vollkommen geraden waagerechten Linie aus geeigneter Entfernung auf den Faden projizieren lässt.\par}

\par\indent Gewiss ist jedoch, dass man das Instrument nur für fehlerfrei erklären kann, wenn man den entgegengesetzten Fehler anderen Instrumenten zuschreibt, die zwischen den Stern- und Sonnenbeobachtungen entweder keinen solchen Unterschied oder einen kleineren ergeben. Hat der 12-zollige Kreis recht, so geben die dreifüßigen Kreise mit aufrechter Säule und \textsc{Bessels} Kreis zu große Zenitdistanzen. Hat der dreifüßige Kreis recht, so gibt der zwölfzollige zu kleine und der \textsc{Bessel}sche zu große Zenitdistanzen. Hat der letztere recht, so geben alle \textsc{Reichenbach}schen Kreise zu kleine Zenitdistanzen. Mit \emph{Gewissheit} kann man aber keinem Instrument recht geben, solange man nicht entweder die mögliche Fehlerquelle an den anderen Instrumenten eindeutig und unwiderlegbar nachgewiesen oder die Unrichtigkeit der mit den anderen Instrumenten gefundenen Ergebnisse auf anderem Wege \emph{entschieden} dargelegt hat. So wie die Dinge jetzt liegen, müssen wir, scheint mir, noch eingestehen, dass kein bestimmtes Urteil möglich ist. Die relative \emph{Wahrscheinlichkeit} wird jeder Astronom aus subjektiven Gründen vielleicht anders abwägen. Denn ich finde es durchaus natürlich, dass man, wenn sich gegen keines der Instrumente ein bestimmter Einwand erheben lässt, dies am stärksten bei dem Instrument empfindet, mit dem man selbst beobachtet und daher am besten vertraut ist.

\par\indent Zwei weitere Bemerkungen kann ich mir hier jedoch nicht versagen.

\par\indent \emph{Erstens} scheint mir, dass man das Zeugnis der zwölfzolligen Kreise nicht allein \emph{deswegen} verwerfen kann, \emph{weil} sie die kleinsten dieser Instrumente sind, sofern man nicht nachweisen kann, dass sie \emph{wegen ihrer geringen Größe} konstante Fehler verursachen, die immer in dieselbe Richtung wirken. Zufällige Fehler, die bald so, bald anders wirken, könnte man wegen der geringen Größe eher erwarten. Die Erfahrung zeigt aber, dass ihre Ergebnisse ebenso gut oder wenigstens nicht viel schlechter übereinstimmen als die der größeren Instrumente. Ich weiß nicht, ob man \emph{im Allgemeinen} bei größeren Instrumenten wegen ihrer Größe nicht mindestens ebenso sehr vor konstanten Fehlern auf der Hut sein muss.

\par\indent \emph{Zweitens} gestehe ich, dass, wenn man von allen anderen Umständen absieht, bei einem Instrument noch kein Grund für die Annahme seiner Richtigkeit zu bestehen scheint, nur \emph{deswegen}, \emph{weil} es überhaupt keinen Unterschied zwischen Stern- und Sonnenbeobachtungen ergibt. Abgesehen davon, dass noch nicht ganz geklärt ist, ob die Refraktion für die Sonne und für die Fixsterne \emph{genau} dieselbe ist, kommt hier noch ein anderer wichtiger Umstand in Betracht. Wie Sie sich erinnern, habe ich mich darüber schon vor mehreren Jahren mit Ihnen unterhalten und ihn damals als eine mögliche Erklärung des Rätsels angeführt, ohne ihm besonders viel Gewicht beimessen zu wollen. Ich greife den Gegenstand hier wieder auf, da meines Wissens bisher noch nicht öffentlich davon die Rede war. Wir \emph{beobachten} den Mittelpunkt der Gestalt der Sonne. Die Anziehungskraft der Sonne wird dagegen auf die Planeten annähernd so wirken, als wäre sie in ihrem Schwerpunkt vereinigt. Der Schwerpunkt der Sonne wird in der Ebene der Erdbahn liegen, während der Mittelpunkt ihrer Gestalt außerhalb dieser Ebene liegen wird. Man darf nicht annehmen, dass beide mathematisch genau zusammenfallen, da der Sonnenkörper zweifellos keine \emph{ganz} gleichartige Masse ist. Läge der Schwerpunkt etwas südlich vom Mittelpunkt der Gestalt, so hätte dieser immer \SourceLeaf{401} eine kleine nördliche Breite. Soweit man sie außer Acht lässt, müsste sich aus Sonnenbeobachtungen auf der nördlichen Erdhalbkugel immer eine zu kleine Polhöhe ergeben. So einfach und natürlich diese Erklärung auch scheint, sie ist doch mit Schwierigkeiten verbunden. Man müsste erst genauer untersuchen, inwieweit eine solche Zusammensetzung des Sonnenkörpers möglich ist, bei der der Schwerpunkt um $\frac{1}{100}$ oder um $\frac{1}{1000}$ des Sonnendurchmessers südlich vom Mittelpunkt der Gestalt läge, ohne dass die Oberfläche des Sonnenkörpers unter den Bedingungen des Gleichgewichts stärker von der Kugelgestalt abwiche, als es nach den Beobachtungen der Fall ist. Auch die beobachteten Merkurdurchgänge kommen hier in Betracht. Die daraus abgeleiteten Breiten des Merkur beruhen auf der Annahme, dass der Mittelpunkt der Sonnengestalt in der Ebene der Ekliptik selbst liegt. Daher würden alle beobachteten Breiten zu weit südlich liegen. Die daraus abgeleitete Länge des aufsteigenden Knotens würde zu groß, die des absteigenden zu klein ausfallen, und beide würden nicht übereinstimmen. Die Zahlen, die Sie in Ihrer Merkurtheorie mitgeteilt haben, deuten tatsächlich auf etwas Derartiges hin, scheinen sich aber mit einem so großen Unterschied, wie ihn die zwölfzolligen Kreise ergeben, nicht zu vertragen. Freilich gibt es zu wenige beobachtete Durchgänge durch den absteigenden Knoten. Da Sie keine Einzelheiten zu den ausgewählten Beobachtungen und zur Art der Ableitung der Breiten mitgeteilt haben, lässt sich nicht beurteilen, welche Genauigkeit man den einzelnen Breiten zuschreiben soll. Es wäre aber wohl der Mühe wert, die Merkurdurchgänge unter diesem Gesichtspunkt noch einmal aufs Sorgfältigste zu untersuchen.

\par\indent Es wäre außerordentlich interessant, wenn wir Beobachtungen der Sonne und der südlichen Zirkumpolarsterne mit Repetitionskreisen von der südlichen Erdhalbkugel hätten. Die südliche Breite müsste aber so groß sein, dass die Refraktion bei den Zirkumpolarsternen keine erhebliche Unsicherheit verursachen könnte.

\par\indent Bei dieser Gelegenheit bemerke ich noch, dass mir Herr Prof. \textsc{Schumacher} die Polhöhe mitgeteilt hat, die sein Bruder, Herr Kapitän \textsc{Schumacher}, in Friedrichsmark mit einem \textsc{Reichenbach}schen astronomischen Theodoliten beobachtet hat, der dem Ihren sehr ähnlich ist. Aus Beobachtungen des Polarsterns ergab sich $=55^{\circ}\,58^{\prime}\,41^{\prime\prime}3$, aus Sonnenbeobachtungen $=55^{\circ}\,58^{\prime}\,36^{\prime\prime}6$. Der Unterschied ist fast genau derselbe wie bei meinen Beobachtungen.

\Needspace{16\baselineskip}\par\indent\emph{Beobachtungen des Polarsterns in der unteren Kulmination an der neuen Göttinger Sternwarte.}

\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{2pt}
\begin{tabular}{l|c|c|c|c|c|c}
1817 & \begin{tabular}{c}Anz. der\\Beob.\end{tabular}
& \begin{tabular}{c}Scheinbare\\Zenitdistanz\end{tabular}
& Barometer & \begin{tabular}{c}Thermo-\\meter\end{tabular}
& \begin{tabular}{c}Re-\\fraktion\end{tabular}
& \begin{tabular}{c}Refr. nach\\Bessel\end{tabular} \\
\hline
März 28 & 16 & $40^{\circ}\,7^{\prime}\,22^{\prime\prime}40$ & $27^{\mathrm z}\,8^{\mathrm l}2$ & $-0^{\circ}5$ & $50^{\prime\prime}78$ & $50^{\prime\prime}25$ \\
April\ \ 1 & 22 & $24.98$ & $14.9$ & $+3.0$ & $50.88$ & \\
\ \ \ \ \ \ \ \ 2 & 24 & $23.38$ & $13.3$ & $+3.7$ & $50.49$ & \\
\ \ \ \ \ \ \ \ 8 & 28 & $26.36$ & $7\;2$ & $+4.4$ & $49.40$ & $48.87$ \\
\ \ \ \ \ \ \ 11 & 26 & $25.00$ & $9.3$ & $-1.4$ & $51.16$ & \\
\ \ \ \ \ \ \ 13 & 12 & $29.83$ & $8.5$ & $0$ & $50.68$ & \\
Mai\ \ \ 7 & 30 & $34.68$ & $10.9$ & $+7.5$ & $49.22$ & $48.67$ \\
\end{tabular}
\end{center}

\Needspace{12\baselineskip}\par\indent Daraus folgt

\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & Wahre Zenitdistanz & Scheinbare Polardistanz & Polhöhe \\
\hline
März 28 & $40^{\circ}\,8^{\prime}\,13^{\prime\prime}18$ & $1^{\circ}\,40^{\prime}\,2^{\prime\prime}51$ & $51^{\circ}\,31^{\prime}\,49^{\prime\prime}33$ \\
April\ \ 1 & $15.86$ & $3.70$ & $47.84$ \\
\ \ \ \ \ \ \ \ 2 & $13.87$ & $4.00$ & $50.13$ \\
\ \ \ \ \ \ \ \ 8 & $15.76$ & $5.79$ & $50.03$ \\
\ \ \ \ \ \ \ 11 & $16.12$ & $6.97$ & $50.51$ \\
\ \ \ \ \ \ \ 13 & $20.51$ & $7.26$ & $46.75$ \\
Mai\ \ \ 7 & $23.90$ & $13.50$ & $49.67$ \\
\end{tabular}
\end{center}

\SourceLeaf{402}
\par\indent Also im Mittel aus 158 Beobachtungen $51^{\circ}\,31^{\prime}\,49^{\prime\prime}42$, oder auf die Mitte der Sternwarte reduziert

\begin{center}\fontsize{10}{12}\selectfont $51^{\circ}\,31^{\prime}\,49^{\prime\prime}30$ [$-0.644\,Q$ Handschriftliche Aufzeichnung.]\end{center}

\par\indent Die Refraktion ist den Tafeln von \textsc{Carlini} entnommen, die Polardistanz denen von \textsc{Bessel}. Meine Beobachtungen des Polarsterns in der unteren Kulmination von 1813 an der alten Sternwarte ergeben nach denselben Tafeln für deren Polhöhe $51^{\circ}\,31^{\prime}\,55^{\prime\prime}48$. Auf die neue Sternwarte reduziert, ergeben die 136 Beobachtungen also

\[ 51^{\circ}\,31^{\prime}\,49^{\prime\prime}37 \]

\par\indent Die Änderung des Gegengewichts hatte demnach überhaupt keinen Einfluss auf die Beobachtungen.

\par\indent Die obere Kulmination des Polarsterns konnte ich noch nicht beobachten. Am 19. Februar beobachtete ich 6 Zenitdistanzen in einem Abstand von 2 Stunden von der oberen Kulmination. Ihre Berechnung will ich hier noch als Beispiel beifügen, um mein Versprechen in der M.\,C. 1813, S. 484 zu erfüllen. Mit Vergnügen sehe ich aus dem letzten Heft Ihrer Zeitschrift, dass auch Herr \textsc{Littrow} diese Beobachtungsart mit Erfolg angewandt hat.

\Needspace{11\baselineskip}\par\indent Meine Beobachtungszeiten nach der Uhr waren

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{ccc}
$2^{\mathrm u}$ & $54^{\mathrm m}$ & $19^{\mathrm s}5$\\
 & $59$ & $55.0$\\
$3$ & $4$ & $57.0$\\
 & $8$ & $36.0$\\
 & $13$ & $24.0$\\
 & $15$ & $31.0$\\
\end{tabular}\end{center}

\par\indent (Die großen Zeitabstände waren eine Folge des ungünstigen Wetters, das den ganzen Winter über nur für einzelne Augenblicke Sterne sichtbar werden ließ). Der durchlaufene Bogen betrug $222^{\circ}\,23^{\prime}\,53^{\prime\prime}$, der Barometerstand $27^{\mathrm z}\,10^{\mathrm l}3$, der Thermometerstand $+4^{\circ}5$ und die Kulminationszeit des Sterns $0^{\mathrm u}\,55^{\mathrm m}\,23^{\mathrm s}59$. Mein Berechnungsverfahren will ich hier nur an seiner Anwendung erläutern.

\par\indent Das Mittel aller Uhrzeiten ist $3^{\mathrm u}\,6^{\mathrm m}\,7^{\mathrm s}08$. Die Unterschiede davon ohne Rücksicht auf das Vorzeichen sind

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{cc}
$11^{\mathrm m}$ & $47^{\mathrm s}58$\\
$6$ & $12.08$\\
$1$ & $10.08$\\
$2$ & $48.92$\\
$7$ & $16.92$\\
$9$ & $23.92$\\
\end{tabular}\end{center}

\par\indent Mit diesen Unterschieden gehe ich in die bekannte Korrekturtafel der Höhen in Meridiannähe ein (ich benutze die von Herrn von \textsc{Zach} in der Attraction des montagnes) und erhalte

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{c}
$273^{\prime\prime}01$\\
$75.50$\\
$2.68$\\
$15.56$\\
$104.11$\\
$173.42$\\
\end{tabular}\end{center}

\noindent Das Mittel daraus ist $107^{\prime\prime}38$. Ihm entspricht in derselben Tafel das Argument $7^{\mathrm m}\,23^{\mathrm s}73$. Daraus schließe ich (mithilfe eines kleinen Kunstgriffs, dessen Grund man sich leicht selbst klarmachen oder in den Götting. gel. Anz. 1815, S. 454 [23. März, siehe die weiter unten folgenden Anzeigen in diesem Band] \fancyhead[L]{\small SONNENBEOBACHTUNGEN.}\SourceLeaf{403} nachsehen kann), dass das Mittel der \emph{berechneten} Zenitdistanzen für die \emph{sechs} wirklichen Beobachtungszeiten annähernd gleich dem Mittel derjenigen für die \emph{zwei} Uhrzeiten ist

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{ccccccccccc}
$3^{\mathrm u}$ & $6^{\mathrm m}$ & $7^{\mathrm s}08$ & $-$ & $7^{\mathrm m}$ & $23^{\mathrm s}73$ & $=$ & $2^{\mathrm u}$ & $58^{\mathrm m}$ & $43^{\mathrm s}35$\\
$3$ & $6$ & $7{,}08$ & $+$ & $7$ & $23{,}73$ & $=$ & $3$ & $13$ & $30{,}81$\\
\end{tabular}\end{center}

\Needspace{12\baselineskip}\noindent denen die Stundenwinkel $30^{\circ}\,49^{\prime}\,56^{\prime\prime}9$ und $34^{\circ}\,31^{\prime}\,48^{\prime\prime}3$ entsprechen. Die für diese Stundenwinkel nach bekannten Formeln berechneten Zenitdistanzen, mit der aus \textsc{Bessels} Tafel entnommenen Deklination $88^{\circ}\,20^{\prime}\,7^{\prime\prime}53$ und der Polhöhe $51^{\circ}\,31^{\prime}\,47^{\prime\prime}0$, sind

\begin{center}\fontsize{10}{12}\selectfont\begin{tabular}{lrrr}
& $37^{\circ}$ & $2^{\prime}$ & $57^{\prime\prime}31$\\
& $37$ & $6$ & $32.75$\\\cline{2-4}
also das Mittel & $37$ & $4$ & $45.03$\\
\end{tabular}\end{center}
\noindent oder unter Berücksichtigung der mit $d\delta$, $d\varphi$ bezeichneten Korrekturen der zugrunde gelegten Deklination und Polhöhe\footnote{Die Koeffizienten sind mit dem mittleren Stundenwinkel einer von Herrn \textsc{Westphal} für die hiesige Polhöhe berechneten Tafel entnommen.}

\[ = 37^{\circ}\,4^{\prime}\,45^{\prime\prime}03 - 1.00\,d\varphi + 0.83\,d\delta \]

\par\indent Das Mittel der beobachteten Zenitdistanzen ist $37^{\circ}\,3^{\prime}\,58^{\prime\prime}83$ oder um die Refraktion $44^{\prime\prime}64$ bereinigt

\[ = 37^{\circ}\,4^{\prime}\,43^{\prime\prime}47 \]

\par\indent Daraus folgt also $d\varphi = +1^{\prime\prime}56 + 0.83\,d\delta$ oder für die Polhöhe\newline \mbox{$= 51^{\circ}\,31^{\prime}\,48^{\prime\prime}56 + 0.83\,d\delta$}. Die Beobachtungen in der unteren Kulmination haben $51^{\circ}\,31^{\prime}\,49^{\prime\prime}42 - d\delta$ ergeben. Daraus würden $d\delta = +0^{\prime\prime}47$ und die Polhöhe $51^{\circ}\,31^{\prime}\,48^{\prime\prime}95$ folgen. (Natürlich ist dies nur als Beispiel hinzugefügt. Um die Polhöhe von der zugrunde gelegten Deklination unabhängig zu machen, müssten die Beobachtungen in der Nähe der oberen Kulmination viel zahlreicher sein, und die Ergebnisse müssten dann nach der Methode der kleinsten Quadrate zusammengeführt werden). Man könnte auch eine Korrektur der zugrunde gelegten Rektaszension einführen. Man lässt dies aber besser weg, da dieses Element dank Ihrer Bemühungen und der unseres \textsc{Bessel} jetzt so genau bestimmt ist.

\Needspace{22\baselineskip}\par\indent Ich lasse nunmehr meine Sonnenbeobachtungen folgen.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\end{center}

\SourceLeaf{404}
\Needspace{23\baselineskip}\par\indent Hieraus finde ich ferner

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}%
\end{center}

\par\indent Im Mittel aus 214 Beobachtungen

\[ = 28^{\circ}\,3^{\prime}\,52^{\prime\prime}15 \]

\par\indent Meine Wahrscheinlichkeitstheorie ergibt für dieses Resultat den wahrscheinlichen Fehler $= \pm 0^{\prime\prime}32$. Nach den Mailänder Ephemeriden (denen auch Herr Kapitän \textsc{Schumacher} bei der Reduktion seiner oben erwähnten Beobachtungen die Deklinationen der Sonne entnahm) beträgt die scheinbare Schiefe der Ekliptik $= 23^{\circ}\,27^{\prime}\,52^{\prime\prime}9$, also die Polhöhe $51^{\circ}\,31^{\prime}\,45^{\prime\prime}05$ oder auf den Mittelpunkt reduziert

\begin{center}\fontsize{10}{12}\selectfont $50^{\circ}\,31^{\prime}\,45^{\prime\prime}21$ [$+0.472\,Q$ Handschriftliche Aufzeichnung.]\end{center}

\noindent um $4^{\prime\prime}09$ kleiner als die aus dem Polarstern bestimmte Polhöhe. Mit \textsc{Bessels} Schiefe der Ekliptik wäre der Unterschied noch um anderthalb Sekunden größer.

\par\indent Ich muss noch bemerken, dass der Thermometerstand am Barometer nicht mit aufgezeichnet wurde. Bei so mäßigen Zenitdistanzen kann es nur einen sehr kleinen Bruchteil einer Sekunde ausmachen, wenn man die Reduktion auf eine Normaltemperatur oder auf die Temperatur der Luft im Freien vernachlässigt. Sollte jemand die Beobachtungen nach anderen Refraktionstafeln und unter Berücksichtigung einer solchen Refraktion berechnen wollen, so wird er wenig fehlgehen, wenn er die Temperatur des Quecksilbers bei den Sonnenbeobachtungen jeweils um $2^{\circ}$ niedriger, bei den Polarsternbeobachtungen um $2^{\circ}$ höher als die Temperatur im Freien ansetzt. Zu dieser Bemerkung veranlasst mich der an sich sehr berechtigte Hinweis von Herrn Prof. \textsc{Pasquich} im neuen Heft der Zeitschrift, das mir gerade ausgehändigt wurde. [Handschriftlich: $51^{\circ}\,30^{\prime}\,48^{\prime\prime}26 - 0.966\,Q$ Wintersonnenwende 1817.]
\clearpage
%
\pdfbookmark[1]{Gauß an Bode (17. März und 15. August 1817)}{de-bodemaraug1817}
\clearpage\fancyhead[L]{\small GAUSS AN BODE.}\hypertarget{native-404-part-lower}{}\label{native-404-part-lower}
\begin{center}\large GAUSS AN BODE.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont
Astronomisches Jahrbuch für 1820. Seite 201..205. Berlin 1817.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\begin{flushright}Göttingen, den 17. März 1817.\end{flushright}
\par\indent Da die Theorie der Bewegung von Pallas hinreichend ausgearbeitet ist, habe ich Herrn Dr. \textsc{Tittel} aus Erlau, der sich anderthalb Jahre hier aufgehalten hat, veranlasst, die Ephemeride für 1818..1819 schon \SourceLeaf{405} jetzt zu berechnen. Ich freue mich, Ihnen eine Abschrift für Ihr nächstes Jahrbuch beizulegen.

\par\indent War der Himmel im vergangenen Winter bei Ihnen für Beobachtungen ebenso ungünstig wie hier? Nur höchst selten war die Sonne oder ein Stern zu sehen. Am ganzen 19. November des vergangenen Jahres schneite es, und von der Sonnenfinsternis war nichts zu sehen. Um die Mitte der Finsternis war eine gewisse Abnahme der Tageshelligkeit zu bemerken, doch war daran nichts Außergewöhnliches. Jedenfalls ist es seither auch ohne Sonnenfinsternis bei Schneegestöber öfter ebenso dunkel gewesen, selbst um Mittag. Bei der Mondfinsternis vom 4. Dezember war der Himmel etwas weniger ungünstig. Anfang und Ende blieben zwar unsichtbar, aber die folgenden Phasen habe ich, zum Teil zwischen rasch vorüberziehenden Wolken, ganz gut beobachtet.

\Needspace{15\baselineskip}\par\indent 4. Dezember 1816 auf der neuen Sternwarte.

\par\indent Eintritte.
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{llrrrl}
Tycho 1. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  $8^{\mathrm u}$ & $17^{\mathrm m}$ & $2^{\mathrm s}$ & W. Z.\\
Tycho 2. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $18$ & $44$ & —\\
Kepler Mitte & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $29$ & $24$ & —\\
Copernicus 1. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $40$ & $28$ & —\\
Copernicus 2. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $45$ & $11$ & —\\
Aristarch 1. Rand & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $50$ & $28$ & —\\
Dionysius Mitte & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  $9$ & $0$ & $46$ & —\\
Censorinus Mitte & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ &  & $5$ & $44$ & —\\
\end{tabular}\end{center}

\Needspace{7\baselineskip}\begin{flushright}Göttingen, den 15. August 1817.\end{flushright}

\par\indent Der Bau der hiesigen neuen Sternwarte ist zwar noch nicht ganz abgeschlossen, aber doch so weit fortgeschritten, dass in zwei Zimmern beobachtet werden kann. Bis die neuen festen Meridianinstrumente eintreffen und aufgestellt sind, werden die Beobachtungen mit dem 12-zölligen \textsc{Reichenbach}schen Repetitionskreis die wichtigsten sein. Ich teile Ihnen die damit gewonnenen Ergebnisse der Beobachtungen des Polarsterns und der Sonne beim letzten Solstitium mit. Zunächst muss ich bemerken, dass nach meinen geodätischen Messungen die Mitte der neuen Sternwarte $6^{\prime\prime}1$ weiter südlich und um $1^{\mathrm s}90$ in Zeit weiter östlich liegt als die Mitte der alten Sternwarte. Ferner habe ich am Instrument selbst eine kleine Änderung vorgenommen. Bei meinen früheren Beobachtungen benutzte ich stets den Messingring, der auf der Objektivseite des Fernrohrs aufgesteckt wird und sowohl das Übergewicht des prismatischen Okulars als auch die Klammer ausgleicht. Man hatte vermutet, dass dieser Ring das Fernrohr durchbiegen könnte (oder genauer gesagt, dass er die Objektivseite stärker durchbiegen könnte als das Okular die andere Seite). Die Folge wäre, dass das Instrument alle Zenitdistanzen zu \emph{klein} angeben müsste. Man mutmaßte, dass dies vielleicht die Ursache des Unterschieds sei, den man bei der Bestimmung der Polhöhe je nach Beobachtung von Zirkumpolarsternen oder der Sonne findet. Wäre diese Vermutung begründet, so müsste der Unterschied verschwinden, wenn man das Gegengewicht wegnimmt. Vielmehr müsste sich der Unterschied dadurch umkehren, da jetzt eindeutig die Okularseite des Fernrohrs das Übergewicht hat. Aber meine neuen Beobachtungen, bei denen jenes Gewicht entfernt und stattdessen ein Gewicht am Alhidadenkreis selbst angeschraubt ist, sprechen ganz dagegen und scheinen mir eindeutig zu beweisen, dass die Durchbiegung des Fernrohrs überhaupt nicht wahrnehmbar ist. Zum einen ergeben die neuen Beobachtungen des Polarsterns und der Sonne wieder genau denselben Unterschied der \SourceLeaf{406}Polhöhe und in derselben Richtung wie die früheren. Zum anderen stimmt die absolute Bestimmung der Polhöhe der neuen Sternwarte genau mit der von der alten Sternwarte übertragenen überein.

\Needspace{15\baselineskip}\par\indent\emph{Beobachtungen des Polarsterns bei der unteren Kulmination.}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & Anzahl & \shortstack{Wahre Zenitdistanz\\im Meridian} & Polhöhe \\
\hline
März 28 & 16 & $40^{\circ}\ 8^{\prime}\ 13^{\prime\prime}18$ & $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}33$ \\
April\ \ 1 & 22 & $15.86$ & $47.84$ \\
\ \ \ \ \ \ \ \ 2 & 24 & $13.87$ & $50.13$ \\
\ \ \ \ \ \ \ \ 8 & 28 & $15.76$ & $50.03$ \\
\ \ \ \ \ \ \ 11 & 26 & $16.16$ & $50.51$ \\
\ \ \ \ \ \ \ 13 & 12 & $20.51$ & $46.75$ \\
Mai\ \ \ 7 & 30 & $23.90$ & $49.60$ \\
Mittel & 158 & $\cdot\ \cdot\ \cdot\ \cdot\ \cdot$ & $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}42$ \\
\end{tabular}
\end{center}

\par\indent Für die Berechnung der Refraktion wurde \textsc{Carlini}s Tafel zugrunde gelegt, für die Deklination des Polarsterns die von \textsc{Bessel}. Der Beobachtungsort liegt $0^{\prime\prime}12$ nördlich der Mitte. Die Polhöhe in der Mitte beträgt also nach den obigen Beobachtungen $51^{\circ}\ 31^{\prime}\ 49^{\prime\prime}3$.

\par\indent Meine Beobachtungen des Polarsterns bei der unteren Kulmination von 1813 ergeben, mit denselben Elementen reduziert, für die alte Sternwarte die Polhöhe $51^{\circ}\ 31^{\prime}\ 55^{\prime\prime}48$. Die Übertragung liefert also dasselbe Ergebnis wie die unmittelbaren Beobachtungen.

\par\indent Die Witterung war in diesem Jahr für die Beobachtungen der Sommersonnenwende günstiger als je zuvor. Der Beobachtungsort liegt $0^{\prime\prime}16$ südlich der Mitte.

\Needspace{23\baselineskip}\par\indent\emph{Beobachtungen der Sonnenwende.}

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c|c}
1817 & Anzahl & \shortstack{Wahre Zenitdistanz\\im Meridian} & Im Solstitium \\
\hline
Juni\ 13 & 10 & $28^{\circ}\ 18^{\prime}\ 11^{\prime\prime}30$ & $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}26$ \\
\ \ \ \ \ \ 16 & 16 & $9\ \ 51.80$ & $48.63$ \\
\ \ \ \ \ \ 17 & 20 & $7\ \ 57.26$ & $55.30$ \\
\ \ \ \ \ \ 18 & 16 & $6\ \ 19.03$ & $53.46$ \\
\ \ \ \ \ \ 19 & 12 & $5\ \ \ 8.69$ & $54.66$ \\
\ \ \ \ \ \ 20 & 20 & $4\ \ 18.74$ & $51.41$ \\
\ \ \ \ \ \ 21 & 12 & $3\ \ 54.41$ & $48.91$ \\
\ \ \ \ \ \ 22 & 10 & $4\ \ \ 0.64$ & $52.10$ \\
\ \ \ \ \ \ 23 & 12 & $4\ \ 28.17$ & $51.77$ \\
\ \ \ \ \ \ 24 & 16 & $5\ \ 20.62$ & $51.62$ \\
\ \ \ \ \ \ 25 & 10 & $6\ \ 36.39$ & $49.96$ \\
\ \ \ \ \ \ 26 & 14 & $8\ \ 20.16$ & $51.61$ \\
\ \ \ \ \ \ 27 & 22 & $10\ 28.75$ & $53.49$ \\
\ \ \ \ \ \ 29 & 16 & $15\ 54.34$ & $51.86$ \\
\ \ \ \ \ \ 30 & 8 & $19\ 16.59$ & $53.88$ \\
\multicolumn{3}{l}{Mittel aus 214 Beobachtungen} & $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}15$ \\
\end{tabular}
\end{center}

\par\indent Die Zenitdistanz in der ersten Spalte ist lediglich auf den Meridian reduziert und um die Refraktion bereinigt. In der letzten Spalte sind Parallaxe und Einfluss der Sonnenbreite herausgerechnet und die Werte auf den Augenblick der Sonnenwende reduziert. Für die Mitte der Sternwarte erhalte ich also $28^{\circ}\ 3^{\prime}\ 52^{\prime\prime}31$. Mit der Schiefe der Ekliptik $23^{\circ}\ 27^{\prime}\ 52^{\prime\prime}9$ aus den Mailänder Ephemeriden ergibt sich daraus die Polhöhe $51^{\circ}\ 31^{\prime}\ 45^{\prime\prime}21$, um $4^{\prime\prime}1$ kleiner als aus dem Polarstern. Legt man umgekehrt die Polhöhe aus dem Polarstern zugrunde, so ergibt sich die Schiefe um $4^{\prime\prime}1$ größer als nach \textsc{Carlini}. Nach \textsc{Bessel} wäre der Unterschied noch anderthalb Sekunden größer. Nach allem, was bisher über dieses \SourceLeaf{407}bemerkenswerte Phänomen gesagt worden ist, scheint es, als wären wir seiner Erklärung nicht näher gekommen. Es wäre gewiss wünschenswert, dass ein geübter Beobachter einmal in einer nicht zu geringen Breite auf der \emph{südlichen} Hemisphäre ähnliche Beobachtungen der Sonne und südlicher Zirkumpolarsterne mit \textsc{Reichenbach}schen Repetitionskreisen anstellt. Für \emph{Reisen} in ferne Weltgegenden zu astronomischen Zwecken, die uns früher so viele wichtige Erfahrungen und Aufschlüsse gebracht haben, haben die Regierungen tatsächlich seit geraumer Zeit gar nichts getan, so sehr sie sonst auch in Europa die Wissenschaft unterstützen.
\clearpage
%
\pdfbookmark[1]{Gauß an Bode: Sternbedeckungen (8. März 1818)}{de-occult1818mar}
\clearpage\fancyhead[L]{\small GAUSS AN BODE.}\hypertarget{native-407-part-middle}{}\label{native-407-part-middle}
\begin{center}\large GAUSS AN BODE.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Astronomisches Jahrbuch für 1821 Seite 232. Berlin 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent Beobachtete Sternbedeckungen, eingesandt am 8. März 1818.
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
27. Januar 1818. & $\begin{array}{rrrl}11^{\mathrm u}&25^{\mathrm m}&27^{\mathrm s}0&\text{W. Z.}\end{array}$ & Austritt $1\;\Virgo$.\\[3pt]
13. Februar. & $\left.\begin{array}{rrrll}6&47&24.5&\text{—}&\text{\textsc{Gauss}}\\&&24.6&\text{—}&\text{\textsc{Harding}}\end{array}\right\}$ & Eintritt $1\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}8&10&26.4&\text{— H.}\end{array}$ & Austritt $1\;A\;\Taurus$.\\[3pt]
\hfill — & $\left.\begin{array}{rrrll}7&10&21.5&\text{—}&\text{G.}\\&&21.6&\text{—}&\text{H.}\end{array}\right\}$ & Eintritt $2\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}8&26&2.4&\text{— G.}\end{array}$ & Austritt $2\;A\;\Taurus$.\\[3pt]
\hfill — & $\begin{array}{rrrl}7&11&32.4&\text{— H.}\end{array}$ & Eintritt Stern 8. Größe.\\[3pt]
\hfill — & $\begin{array}{rrrl}11&42&27.1&\text{— H.}\end{array}$ & Eintritt 100 \emph{Lacaille}.\\[3pt]
\hfill — & $\begin{array}{rrrl}12&30&59.9&\text{— H.}\end{array}$ & Eintritt Stern 8. Größe.\\[3pt]
17. Februar. & $\begin{array}{rrrl}9&47&28.7&\text{— H.}\end{array}$ & Eintritt Stern 6. Größe.\\
\end{tabular}\end{center}
\clearpage
%
\pdfbookmark[1]{Komet (März und April 1818)}{de-comet1818zaa}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-407-part-lower}{}\label{native-407-part-lower}
\begin{center}\large KOMET.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont V. \textsc{Lindenau} u. \textsc{Bohnenberger} Zeitschrift für Astronomie u. verwandte Wiss.\par Band V. Seite 276..277. März und April 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent Aus den Beobachtungen des Kometen von Dr. \textsc{Olbers} vom 3. bis 28. März habe ich in diesen Tagen die folgenden parabolischen Elemente abgeleitet. Sie weichen nur wenig von denen ab, die \textsc{Olbers} selbst aus seinen Beobachtungen vom 3. und 13. März und der mir noch unbekannten Beobachtung aus Marseille vom 18. Januar erhalten hat.

\begin{center}\fontsize{10}{12}\selectfont
Durchgang durch das Perihel am 26,8991. Februar 1818, Göttinger Zeit.
\par\smallskip\begin{tabular}{lrr}
Logarithmus des Abstands im Perihel & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $0.07937$\\
Neigung der Bahn & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $90^{\circ}\;0^{\prime}\;0^{\prime\prime}$\\
Aufsteigender Knoten & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $70\;5\;12$\\
\end{tabular}
\par\smallskip Länge des Perihels, die Bewegung als rechtläufig betrachtet $183\;22\;58$
\end{center}
\SourceLeaf{408}\par\indent Die zur Ekliptik senkrechte Lage der Bahn ergab sich zwanglos aus den Beobachtungen, wird aber wohl durch weitere Beobachtungen noch etwas geändert werden. Erst dann wird man sehen, ob die Bewegung in Bezug auf die Ekliptik rechtläufig oder rückläufig ist. Um die Beobachtungen zu erleichtern, habe ich aus diesen Elementen die folgende Ephemeride berechnet. Die Zeit ist $14^{\mathrm u}20^{\mathrm m}$ in Göttingen. Die Spalte für die Helligkeit setzt geborgtes Licht voraus, $=1$ im Abstand 1 von Erde und Sonne.

\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{ll|ll|lll|l}
\multicolumn{2}{c|}{1818} & \multicolumn{2}{c|}{Rekt.} & \multicolumn{3}{c|}{Dekl.} & Helligkeit \\
\hline
April & 6  & $298^{\circ}$ & $58^{\prime}$ & $12^{\circ}$ & $57^{\prime}$ & N. & 0.396 \\
      & 10 & 297 & 50 & 11 & 2  &    & 0.418 \\
      & 14 & 296 & 27 & 8  & 54 &    & 0.443 \\
      & 18 & 294 & 47 & 6  & 30 &    & 0.471 \\
      & 22 & 292 & 44 & 3  & 48 &    & 0.503 \\
      & 26 & 290 & 17 & 0  & 43 &    & 0.535 \\
      & 30 & 287 & 21 & 2  & 46 & S. & 0.568 \\
Mai   & 4  & 283 & 53 & 6  & 41 &    & 0.596 \\
      & 8  & 279 & 47 & 10 & 58 &    & 0.616 \\
      & 12 & 275 & 4  & 15 & 33 &    & 0.621 \\
\end{tabular}
\end{center}

\par\indent Wegen des Mondscheins wird man die Beobachtungen wohl nicht länger fortsetzen können. Wenn er aufhört, wird der Komet zumindest für uns zu weit nach Süden vorgerückt sein.

\par\indent Ich selbst habe den Kometen bisher erst einmal beobachtet und mit einem Stern 9\textsuperscript{ter} Größe verglichen, der in der Hist. cél. nicht vorkommt. Die Bestimmung seines Orts behalte ich mir für später vor. Er dürfte ungefähr bei $300^{\circ}\,3^{\prime}$ Rektaszension und $15^{\circ}\,9^{\prime}$ Deklination liegen.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{lrrrll}
1. April. & $15^{\mathrm u}$ & $45^{\mathrm m}$ & $28^{\mathrm s}$ & Sternzeit, & \shortstack[l]{der Komet folgt dem Stern um\\$14^{\prime\prime}98$ in Zeit}\\
& $15$ & $44$ & $56$ & — & \shortstack[l]{der Komet steht $4^{\prime}\,22^{\prime\prime}$\\weiter südlich als der Stern.}\\
\end{tabular}\end{center}

\par\indent Die Deklination dürfte erheblich weniger genau sein als die Rektaszension.

\Needspace{8\baselineskip}\par\indent [Handschrift:] Beobachtungen dieses Sterns
\begin{center}\fontsize{10}{12}\selectfont\begin{tabular}{lrl}
1819 August & 27 & $20^{\mathrm u}\;0^{\mathrm m}\;11^{\mathrm s}49$\\
Sept. & 4 & $11.48$\\
& 7 & $11.38$\\
& 24 & $11.30$\\
\end{tabular}\end{center}

\clearpage
%
\pdfbookmark[1]{Komet (13. April 1818)}{de-comet1818gga}
\clearpage\fancyhead[L]{\small KOMET.}\hypertarget{native-408-part-lower}{}\label{native-408-part-lower}
\begin{center}\large KOMET.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont Göttingische gelehrte Anzeigen. Stück 60. Seite 593..594. 13. April 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent Um die Beobachtung des Kometen zu erleichtern, den Herr \textsc{Pons} Ende vergangenen Jahres entdeckt hat, hat Herr Hofrat \textsc{Gauss} seine Bahn für die restliche Zeit seiner Sichtbarkeit vorausberechnet. Wir glauben, den Beobachtern mit der Veröffentlichung dieser Ergebnisse einen Dienst zu erweisen. Die parabolischen Elemente, nach denen diese Ephemeride berechnet wurde, beruhen auf den Beobachtungen von Herrn Dr. \textsc{Olbers} vom 3. bis 28. März und lauten wie folgt:

\begin{center}\fontsize{10}{12}\selectfont
Zeit des Durchgangs durch die Sonnennähe
\par 26. Febr. 1818. $21^{\mathrm u}\;34^{\mathrm m}\;42^{\mathrm s}$ Zeit am Meridian von Göttingen
\par\smallskip\begin{tabular}{lrr}
Kleinster Abstand von der Sonne & $\cdot\;\cdot\;\cdot\;\cdot$ & $1.20053$\\
Aufsteigender Knoten & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $70^{\circ}\;5^{\prime}\;12^{\prime\prime}$\\
Neigung der Bahn & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $90\;0\;0$\\
Länge der Sonnennähe & $\cdot\;\cdot\;\cdot\;\cdot\;\cdot\;\cdot$ & $183\;22\;58$\\
\end{tabular}\end{center}

\SourceLeaf{409}\par\indent Erst die künftige Verbesserung dieser Elemente anhand weiterer Beobachtungen wird zeigen, ob die Neigung merklich vom rechten Winkel abweicht und in welcher Richtung. Bisher bleibt unbestimmt, ob die Bewegung in Bezug auf die Ekliptik rechtläufig oder rückläufig ist. Die Zeit der Ephemeride ist $14^{\mathrm u}\,20^{\mathrm m}$ am Meridian von Göttingen. [Die Dphemeride ist im vorhergehenden Aufsatz abgedruckt.]

\par\indent Obwohl der Komet seine Sonnennähe schon weit hinter sich hat, wird sein Licht wegen der weiterhin abnehmenden Entfernung von der Erde noch zunehmen, sodass es am 12. Mai doppelt so stark sein wird wie am 13. März. Da es aber an sich so außerordentlich schwach ist, wird der Komet nur mit guten Fernrohren zu beobachten sein.

\par\indent Die Beobachtungen dieses Kometen an der hiesigen Sternwarte werden bei einer anderen Gelegenheit veröffentlicht.
\clearpage
%
\pdfbookmark[1]{Borda’s Kreis}{de-bordacircle1818}
\clearpage\fancyhead[L]{\small BORDA’S KREIS.}\hypertarget{native-409-part-lower}{}\label{native-409-part-lower}
\begin{center}\large BORDA’S KREIS.\end{center}
\begin{center}\hrule\vspace{4pt}\fontsize{10}{12}\selectfont V. \textsc{Liadenau} u. \textsc{Bohnenberger}, Zeitschrift für Astronomie u. verwandte Wiss.\\ Band V. Seite 198..211. März und April 1818.\par\vspace{4pt}\hrule\vspace{4pt}\end{center}
\par\indent Wie von Ihnen gewünscht, hochverehrter Herr Professor, freue ich mich, Ihnen hier die Methode mitzuteilen, mit der ich die Visierlinie parallel zur Kreisebene eingestellt habe. Wie mich die wiederholte Erfahrung gelehrt hat, lässt sich damit eine sehr hohe Genauigkeit erzielen.

\par\indent Um mich kurz und genau ausdrücken zu können, bezeichne ich die verschiedenen Achsen des Instruments wie folgt. Die Achse, die bei Höhenmessungen vertikal gestellt werden muss und die man auch bei jeder anderen Verwendung zumindest annähernd in dieser Lage belässt, nenne ich die \emph{erste Achse}. Die Bewegung um diese Achse wird am Azimutkreis gemessen. Dieser hat jedoch nur einen Index, dessen Nonius nur Minuten angibt, obwohl sich noch Bruchteile einer Minute schätzen lassen. Außerdem ist ungewiss, ob eine kleine Exzentrizität vorliegt. Eine Berichtigung der Visierlinie mithilfe dieses Azimutkreises (indem man in zwei entgegengesetzten vertikalen Lagen des Hauptkreises das Azimut eines irdischen Gegenstands bestimmt, nötigenfalls unter Berücksichtigung seiner Parallaxe, wenn er nicht sehr weit entfernt ist) liefert daher noch nicht die ganze erreichbare oder wünschenswerte Genauigkeit. Für eine erste vorläufige Berichtigung kann man sich jedoch dieses bequemen und einfachen Verfahrens bedienen.

\par\indent Fast senkrecht zur ersten Achse liegt diejenige, die ich die \emph{zweite} nenne. Sie liegt also stets nahezu horizontal. Durch Drehung um sie wird der Kreis in eine vertikale, geneigte oder horizontale Lage gebracht. An den \textsc{Reichenbach}schen Kreisen gibt es keine Teilung, mit der sich das Ausmaß dieser Drehung messen lässt. Für die meisten Beobachtungen ist sie auch überflüssig, aber es gibt doch einige Fälle, in denen sie wünschenswert wäre. Insbesondere könnte man bei Tage mühelos Winkel zwischen Fixsternen und irdischen Objekten messen, was gegenwärtig entweder gar nicht oder nur mit großer Schwierigkeit möglich ist.

\par\indent Wiederum fast senkrecht zur zweiten Achse liegt die Achse, um die sich der ganze Kreis dreht. Diese Bewegung wird am Trommelkreis gemessen. Da diese Achse im mathematischen Sinn mit derjenigen zusammenfällt, \SourceLeaf{410} um die sich der Alhidadenkreis bewegt, werden beide Achsen als eine betrachtet, die ich die \emph{dritte} nenne. Diese dritte Achse steht genau senkrecht auf der Kreisebene. Bezeichnet $a$ den Winkel der Visierlinie mit der Kreisebene (den ich positiv ansetze, wenn die Objektivseite weiter von der Kreisfläche entfernt ist als die Okularseite), so ist $90^{\circ}{-}a$ der Winkel der Visierlinie mit der dritten Achse, wobei jene zur Objektivseite hin und diese von der graduierten Fläche aus abwärts genommen wird.

\par\indent Für die Benutzung des Instruments braucht die zweite Achse weder genau parallel zur Kreisebene noch genau senkrecht zur ersten Achse zu stehen. Die Abweichungen werden jedoch gewiss klein sein. Wiederholte Erfahrungen mit dem hiesigen 12-zölligen \textsc{Reichenbach}schen Kreis haben mich gelehrt, dass sie jahrelang unverändert bleiben, selbst nachdem das Instrument auseinandergenommen worden ist. Mit $b$ bezeichne ich die Neigung der zweiten Achse gegen die Kreisebene, positiv genommen, wenn ihr linker Arm\footnote{wenn man hinter dem als vertikal vorausgesetzten Kreis steht.} näher am Kreis liegt. Schließlich bezeichne ich mit $c$ die Neigung der zweiten Achse gegen eine Ebene senkrecht zur ersten Achse (als solche kann man die Ebene des Azimutkreises ansehen), positiv genommen, wenn der linke Arm höher über ihr liegt.

\par\indent Ferner seien $M$ und $N$ die Schnittpunkte der dritten Achse mit der zweiten Achse und mit der Visierlinie und $O$ ein gut sichtbares Objekt. Der Abstand $MN$ hat bei jedem Kreis einen bestimmten, durch Messung oder auf andere Weise zu ermittelnden Wert. Beim hiesigen Kreis beträgt er $\frac{1}{8}$ Meter. Ist die Visierlinie auf das Objekt $O$ gerichtet, bezeichne ich den Winkel $MON$ mit $p$. Die genaue Formel dafür ist

\[ \sin p = \frac{MN}{MO}\cdot\cos a \]

\noindent wofür man jederzeit $p = \dfrac{MN}{MO}\cdot 206265^{\prime\prime}$ ansetzen darf. Es wird nicht schwer sein, $MO$ so genau zu bestimmen, dass $p$ auf die Sekunde genau bekannt ist. Bei weit entfernten Objekten wird $p$ ganz unmerklich. Das ist aber kein Grund, sie bei der folgenden Berichtigungsmethode näheren Objekten vorzuziehen, wenn letztere bessere Zielpunkte bieten.

\par\indent Ich setze voraus, dass bei allen hier zu beschreibenden Arbeitsschritten der Kreis selbst überhaupt nicht um die dritte Achse bewegt wird, dass also die Klemmung an der Trommel fest angezogen ist und ihre Stellschraube unberührt bleibt. Man kann, wenn man will, auch die Pressmutter am hinteren Teil der dritten Achse etwas fester anziehen als gewöhnlich.

\par\indent Der Kürze halber bezeichne ich den Winkel zwischen der Ebene durch die zweite und dritte Achse und der Ebene durch die erste und zweite Achse mit $I$. Er bestimmt somit das Ausmaß der Drehung des Kreises um die zweite Achse. Die Bauart des Instruments erlaubt nur Werte dieses Winkels von $0$ bis $90^{\circ}$ und etwas über beide Grenzen hinaus. Dass die Reichenbachschen Kreise keine Teilung zur Messung dieses Winkels haben, habe ich schon oben bemerkt.

\par\indent Das Wesentliche meiner Methode liegt darin, dass sich die Visierlinie, wenn sie bei irgendeiner Lage des Instruments auf ein Objekt gerichtet ist, durch die Verbindung einer Drehung um die zweite Achse mit einer Drehung des Alhidadenkreises um die dritte ein zweites Mal auf das Objekt richten lässt. Ich nehme an, dass $I = i$ ist, wenn die dritte Achse mit der zweiten Achse und der Geraden $MO$ in eine Ebene gebracht ist. Dagegen soll der Index des Alhidadenkreises $k$ anzeigen, wenn die Visierlinie mit der zweiten und dritten Achse in einer Ebene liegt, sodass die Visierlinie und die zweite Achse (linker Arm) auf der Kreisebene dieselbe Projektion haben

\SourceLeaf{411}
\par\indent Man sieht leicht, dass, wenn bei auf das Objekt gerichteter Visierlinie der Index des Alhidadenkreises auf $k-\varkappa$ steht und $I=i-\eta$ ist, die Visierlinie wieder auf dasselbe Objekt gerichtet ist, wenn man $I=i+\eta$ einstellt und den Index des Alhidadenkreises auf $k+\varkappa$ stellt. Diese zweite Stellung ist natürlich nur dann physisch möglich, wenn der zweite Wert von $I$ innerhalb der Grenzen liegt, die die Bauart des Instruments zulässt. Ferner lässt sich leicht zeigen, dass die folgende Gleichung exakt gilt:

\[ \sin b \cos\varkappa = \cos b\, \mathrm{tang}(a+p) + \mathrm{cotang}\,\eta \sin\varkappa \]

\noindent und dass der Kosinus des Winkels zwischen der zweiten Achse und der Geraden $MO$

\[ = \sin b \sin(a+p) + \cos b \cos(a+p) \cos\varkappa \]

\noindent wird. Daraus folgt leicht, dass $\varkappa$ entweder sehr klein ist oder sehr nahe bei $180^{\circ}$ liegt. Im ersten Fall ist der genannte Winkel sehr klein, im zweiten liegt er nahe bei $180^{\circ}$. Das heißt, das Objekt muss im ersten Fall annähernd in Richtung des linken Arms der zweiten Achse liegen, im zweiten annähernd in Richtung des rechten.

\par\indent Damit erhält man hinreichend genau

\noindent im ersten Fall \[ b - a - p = \frac{\varkappa}{\mathrm{tang}\,\eta} \]

\noindent im zweiten Fall \[ b + a + p = \frac{\varkappa - 180^{\circ}}{\mathrm{tang}\,\eta} \]

\par\indent Aus zwei solchen Versuchen erhält man also, sofern man $\eta$ ermitteln kann, die Werte von $b-a-p$ und von $b+a+p$ und folglich von $b$ und $a+p$ oder, sofern $p$ als bekannt gelten kann, von $a$. Zugleich erhält man offenbar aus jedem solchen Versuch, ohne $\eta$ zu benötigen, eine Bestimmung von $k$. Da $\eta$ hierbei frei gewählt werden kann, macht man es am besten so groß wie möglich. Allerdings wird man kaum weit über $45^{\circ}$ hinausgehen können. Da man an \textsc{Reichenbach}schen Kreisen die Werte von $I$ nicht ablesen kann, muss man sich auf solche Werte beschränken, für die man die Stellung auf anderem Wege erreichen kann. Ich werde weiter unten zeigen, wie man die Stellung, für die $I=0$ ist, in der also die erste. zweite und dritte Achse in einer Ebene liegen, mit größter Genauigkeit einstellen kann. Ferner kann man die Kreisebene zur ersten Achse parallel machen, indem man beide auf bekannte Weise vertikal stellt. Diese beiden Stellungen kann man durch zwei Striche auf dem Quadranten markieren, der die Klemmung für die Drehung um die zweite Achse trägt. Die Striche zieht man an der Kante einer der Stützen der zweiten Achse, damit man die Stellungen jederzeit schnell und hinreichend genau wiederfindet. Der Kürze halber nenne ich die erste Stellung die \emph{horizontale}, die zweite die \emph{vertikale}. Für die letztere gilt exakt

\[ \cos I = -\,\mathrm{tang}\,b\,.\,\mathrm{tang}\,c \]

\noindent $I$ wird also nicht merklich von $90^{\circ}$ abweichen, und da der Unterschied $=2\eta$ gesetzt ist, ergibt sich exakt

\[ \mathrm{tang}\,\eta = \BareRoot{\dfrac{1+\mathrm{tang}\,b\,.\,\mathrm{tang}\,c}{1-\mathrm{tang}\,b\,.\,\mathrm{tang}\,c}} = \BareRoot{\dfrac{\cos(b-c)}{\cos(b+c)}} \]

\noindent und damit wird der Wert nur unmerklich von $\eta$ abweichen.

\SourceLeaf{412}
\par\indent Daraus folgt: Wenn beim ersten Versuch, bei dem das Objekt annähernd in Richtung des linken Arms der zweiten Achse lag, der Index des Alhidadenkreises in der horizontalen Stellung des Kreises $h$ und in der vertikalen $\upsilon$ angezeigt hat, und wenn er dagegen beim zweiten Versuch, bei dem das Objekt annähernd in Richtung des rechten Arms der zweiten Achse lag, entsprechend $180^{\circ}+h^{\prime}$, $180^{\circ}+\upsilon^{\prime}$ angezeigt hat, erhält man:

\[ \begin{aligned} b-a-p &= \upsilon-k = k-h = \tfrac{1}{2}(\upsilon-h) \\ b+a+p &= \upsilon^{\prime}-k = k-h^{\prime} = \tfrac{1}{2}(\upsilon^{\prime}-h^{\prime}) \end{aligned} \]

\noindent also

\[ \begin{aligned} a &= \tfrac{1}{4}(\upsilon^{\prime}-h^{\prime}-\upsilon+h)-p \\ b &= \tfrac{1}{4}(\upsilon^{\prime}-h^{\prime}+\upsilon-h) \end{aligned} \]

\noindent Zugleich erhält man für $k$ die beiden Werte

\[ \tfrac{1}{2}(\upsilon+h) \quad\text{und}\quad \tfrac{1}{2}(\upsilon^{\prime}+h^{\prime}) \]

\noindent deren enge Übereinstimmung die Richtigkeit der Arbeitsschritte bestätigen wird.

\par\indent Mein Verfahren läuft demnach wie folgt ab. Das gewählte Objekt muss einen scharf erkennbaren Zielpunkt bieten und darf höchstens einige Grade vom Horizont entfernt sein. Ich stelle das Instrument so auf, dass einer seiner Füße annähernd in einer Ebene mit der ersten Achse und dem Objekt liegt. In diese Ebene bringe ich dann auch die zweite Achse durch eine Drehung im Azimut nach Augenmaß, sodass ihr linker Arm zunächst dem Objekt zugewandt ist. Danach stelle ich den Kreis horizontal und richte die Visierlinie mit der Schraube an dem genannten Fuß und durch Verstellen der Alhidade auf das Objekt. Dann wird der Kreis vertikal gestellt und die Visierlinie durch Verstellen im Azimut und an der Alhidade wieder auf das Objekt gerichtet. Damit ist die erste grobe Einstellung abgeschlossen. Der Kreis wird erneut horizontal gestellt. Wenn das Verstellen der Alhidade allein nicht genügt, um die Visierlinie auf das Objekt zu richten, hilft man an der Fußschraube nach. Dann wird der Kreis wieder vertikal gestellt und die Visierlinie durch Verstellen der Alhidade auf das Objekt gerichtet, nötigenfalls mit Hilfe der Azimutschraube. Man fährt mit diesen beiden Arbeitsschritten abwechselnd fort, bis das Verstellen der Alhidade allein in horizontaler Lage zum genauen Anvisieren genügt. Die Ablesungen am Alhidadenkreis ergeben $h$ und $\upsilon$.

\par\indent Danach löst man nach der letzten vertikalen Einstellung die Azimutklemmung und dreht den Kreis um die erste Achse um $180^{\circ}$, sodass nun der rechte Arm der zweiten Achse annähernd auf das Objekt gerichtet ist. Durch Verstellen der Alhidade (um nahezu $180^{\circ}$) und eine Feineinstellung an der Azimutschraube richtet man die Visierlinie genau auf das Objekt. Auch hier lese ich den Index des Alhidadenkreises ab, der etwa $180^{\circ}+V$ anzeigen möge. Damit beginnt die zweite Reihe von Arbeitsschritten. Man legt den Kreis horizontal und visiert das Objekt durch Verstellen der Fußschraube und der Alhidade an. In der neuen vertikalen Stellung verstellt man im Azimut und an der Alhidade. So fährt man wieder abwechselnd fort, bis das Verstellen der Alhidade allein ausreicht, um das Objekt in beiden Lagen zu treffen. Die Ablesungen am Alhidadenkreis ergeben hier $180^{\circ}+h^{\prime}$ und $180^{\circ}+\upsilon^{\prime}$. Damit sind die Messungen abgeschlossen.

\par\indent Die zuvor genannte Ablesung $180^{\circ}+V$ dient auch dazu, die Größe $c$ zu bestimmen. Bei vertikaler Stellung des Kreises liegt die Visierlinie offenbar in einer Ebene mit der ersten und dritten Achse und ist nach oben gerichtet, wenn der Index des Alhidadenkreises auf $\tfrac{1}{2}(\upsilon+V)-90^{\circ}$ steht. Anders gesagt ist dann die Projektion der Visierlinie auf die Kreisebene parallel zur ersten Achse. Die Projektion der zweiten Achse (linker Arm) auf dieselbe Ebene bildet also mit dem zur ersten Achse parallelen Radius den Winkel $k+90^{\circ}-\tfrac{1}{2}(\upsilon+V)$. Daher gilt

\SourceLeaf{413}
\[ \sin c = \cos b\,\sin\bigl(\tfrac{1}{2}(\upsilon+V)-k\bigr) \]

\noindent wofür man

\[ c = \tfrac{1}{2}(\upsilon+V)-k = \tfrac{1}{2}(V-h) \]

\noindent setzen darf.

\par\indent Mit diesem Verfahren erhält man also den Fehler $a$ in Sekunden. Will man ihn bei positivem $a$ beseitigen, so muss das Fadenkreuz vom Kreis aus abwärts verschoben werden oder, wenn man das prismatische Okular verwendet, in Richtung vom Objektiv zum Okular. Um die Größe der Verschiebung unmittelbar vor Augen zu haben, kann man entweder das Verhältnis zu einem geeigneten Objekt von bekanntem Durchmesser nach Augenmaß schätzen oder zuerst die Visierlinie genau auf ein feines Ziel richten und dann den Alhidadenkreis um $a$ verschieben. Darauf verschiebt man das Fadenkreuz so weit, bis das Objekt in der Diagonale erscheint. Bei diesem heiklen Arbeitsschritt muss man selbstverständlich vorsichtig vorgehen und jede Verschiebung des Kreises selbst vermeiden. Durch Wiederholung des vorstehenden Verfahrens kann man sich stets vergewissern, ob man sein Ziel erreicht hat.

\par\indent Mir bleibt nun noch zu zeigen, wie man den Kreis horizontal einstellt, sodass $I=0$ ist. Solange $c$ und $b$ nicht beträchtlich sind, kommt es freilich nicht so genau darauf an, und man könnte sich mit dem Augenmaß begnügen. Mit dem folgenden Verfahren lässt sich die Stellung jedoch mit äußerster Genauigkeit erreichen.

\par\indent Nachdem bei feststehender Trommel $k$ bestimmt worden ist, legt man den Kreis zuerst nach Augenmaß horizontal, stellt den Index des Alhidadenkreises auf $k+l$, wobei $l$ einen beliebigen Winkel bezeichnet, am besten $90^{\circ}$, und bringt durch Verstellen im Azimut und am Fuß ein gut sichtbares Objekt auf die Visierlinie. Darauf stellt man den Index des Alhidadenkreises auf $k-l$. Hat man die horizontale Stellung zufällig genau getroffen, so lässt sich die Visierlinie durch Verstellen im Azimut allein wieder genau auf das Objekt richten. Andernfalls geht sie darüber oder darunter hinweg. Nachdem man das Objekt durch Verstellen im Azimut so nahe wie möglich an die Visierlinie gebracht hat (das heißt auf den zur dritten Achse parallelen Faden oder beim prismatischen Okular auf den zum Fernrohr parallelen Faden), bringt man es durch Drehen des Kreises um die zweite Achse um die Hälfte näher an die Visierlinie. Die andere Hälfte korrigiert man mit einer Fußschraube, nötigenfalls mit Hilfe der Azimutschraube, sodass das Objekt wieder genau auf der Visierlinie liegt. Um zu prüfen, wie genau halbiert wurde, stellt man den Index des Alhidadenkreises wieder auf $k+l$ und prüft, ob das Verstellen im Azimut allein das Objekt jetzt wieder genau auf die Visierlinie bringt. Falls nicht, korrigiert man wieder die Hälfte des jetzt gewiss viel kleineren Fehlers an der Schneckenschraube, die zur Feinbewegung um die zweite Achse dient. Man fährt damit fort, bis man ganz zufrieden ist.

\par\indent Ist die erste Einstellung nach Augenmaß zu schlecht ausgefallen, so ist die erste Halbierung schwer mit hinreichender Genauigkeit auszuführen, weil das Verstellen im Azimut das Objekt bei groß gewähltem $l$ gar nicht erst ins Gesichtsfeld bringt. Um sich also vieles Ausprobieren zu ersparen, wählt man $l$ anfangs lieber klein, etwa $=10^{\circ}$, und bringt den Kreis nach dem beschriebenen Verfahren in die gewünschte Stellung. Diese lässt sich dann durch Wiederholung des Verfahrens mit einem großen Wert von $l$ fein berichtigen.

\par\indent Wenn bei einem Instrument zufällig $b=c$ ist, steht die Kreisebene in der horizontalen Stellung genau senkrecht zur ersten Achse. Ein Objekt, das einmal auf der Visierlinie liegt, lässt sich nach jeder Änderung der Alhidadenstellung durch bloßes Verstellen im Azimut wieder auf sie bringen. \SourceLeaf{414} Sind aber $b$ und $c$ ungleich, so sieht man leicht, dass dies unmöglich ist. Die Kreisebene kann dann im \emph{eigentlichen} Sinne nur dann genau horizontal gestellt werden, wenn die erste Achse etwas geneigt wird. Beim hiesigen \textsc{Reichenbach}schen Kreis ist $c=+5^{\prime}40^{\prime\prime}$, $b=+28^{\prime\prime}$ im Mittel aus mehreren Versuchen.

\par\indent Wie schon oben bemerkt, ist die Bestimmung von $k$ von der Kenntnis bestimmter Werte von $I$ ganz unabhängig. Ohne die Azimut- und Trommelschraube zu berühren, braucht man nur ein Objekt durch Verstellen der Alhidade und Drehen um die zweite Achse zweimal auf die Visierlinie zu bringen und den Mittelwert aus beiden Stellungen des Index des Alhidadenkreises zu nehmen. Am zweckmäßigsten richtet man es so ein, dass die Drehung um die zweite Achse möglichst groß wird. Dazu nehme ich zunächst die oben beschriebene grobe Einstellung vor. Wenn das Objekt dann bei ungefähr horizontaler Stellung des Kreises genau auf der Visierlinie liegt, drehe ich den Kreis um die zweite Achse, bis die Bogenbewegung des Objekts im Gesichtsfeld es wieder auf den zur Kreisebene parallelen Faden führt (beim prismatischen Okular auf den entsprechenden Faden, der also senkrecht zum Fernrohr steht). Dann bringe ich das Objekt durch Verstellen der Alhidade genau auf das Kreuz. \emph{Bliebe} das Objekt bei der Drehung um die zweite Achse genau auf dem Kreuz, so wäre dies ein Beweis dafür, dass es in der zweiten Achse selbst läge, dass folglich $b=a+p$ wäre und die Stellung des Index selbst $=k$.

\par\indent Bei dieser Gelegenheit möchte ich noch das Verfahren erwähnen, das ich mit Vorteil verwende, um die Kreisebene genau vertikal zu stellen. Dafür ist bei \textsc{Reichenbach}s Kreisen eigentlich die Hängelibelle vorgesehen, mit der sich zwar eine große Genauigkeit erzielen lässt. Ihre Verwendung ist aber etwas umständlich, weil das Fernrohr abgenommen werden muss, und erfordert eine sehr stabile Aufstellung und viel Vorsicht. Ich verwende den Quecksilberhorizont und wähle ein möglichst hoch gelegenes Objekt (es braucht übrigens nicht weit entfernt zu sein, denn bei diesem Arbeitsschritt schadet es nicht, wenn man das Okularrohr weit herausziehen muss, um es deutlich zu sehen). Ich stelle den Kreis nach Augenmaß vertikal, bringe ihn in die Vertikalebene des Objekts und visiere es genau an. Darauf wird das Fernrohr abgesenkt, bis das Bild des Objekts im Quecksilberhorizont zu sehen ist. Trifft die Visierlinie genau auf das Bild, so steht die Kreisebene vertikal. Andernfalls korrigiert man die eine Hälfte entweder an einer Fußschraube oder an der Schneckenschraube, die andere an der Azimutschraube. Hat man genau halbiert, trifft die Visierlinie des wieder angehobenen Fernrohrs das Objekt selbst genau. Andernfalls korrigiert man erneut die eine Hälfte der Abweichung an der Fußschraube oder der Schneckenschraube, die andere an der Azimutschraube. Ist die Höhe des Objekts nicht zu gering und lässt es sich genau genug anvisieren, so kann man auch auf diese Weise eine sehr große Genauigkeit erreichen, weit mehr als nötig ist, wenn man keine \emph{sehr} kleinen Zenitdistanzen messen will. Für \emph{allzu kleine} Zenitdistanzen empfiehlt es sich aber bekanntlich nicht, den \textsc{Borda}schen Kreis zu verwenden.

\clearpage
%
\pdfbookmark[1]{Instrumente (8. August 1818)}{de-instruments1818aug}
\clearpage
\fancyhead[L]{\small INSTRUMENTE.}
\SourceLeaf{415}
\begin{center}
\Large INSTRUMENTE.
\end{center}

\begin{center}
Göttingische gelehrte Anzeigen. Stück 127. Seite 1257..1267. 8. August 1818.
\end{center}

\par\indent Unsere \emph{neue Sternwarte}, dieses große und beredte Denkmal der Liebe unserer Regierung zur Wissenschaft, hat bisher in unserer Zeitschrift noch keine besondere Erwähnung gefunden, obwohl das Gebäude schon seit anderthalb Jahren so weit fertiggestellt ist, dass der Instrumentenbestand der alten Sternwarte darin untergebracht werden konnte und in einem Teil des Gebäudes Beobachtungen mit Unterbrechungen stattfinden konnten. Der Sache nach konnten es aber nur Beobachtungen von der Art sein, wie sie schon auf der alten Sternwarte möglich waren, und es schien uns nicht angebracht, darüber in dieser Zeitschrift eigens zu berichten. Mehrere davon sind bereits in astronomischen Zeitschriften veröffentlicht worden. Die neue Sternwarte, die keiner anderen nachstehen soll, kann erst mit ihren \emph{festen Meridianinstrumenten} den ihr gebührenden Rang einnehmen, und die Zeit ist nun nahe, in der sie vollständig ausgerüstet sein wird. --- Über das Äußere des Gebäudes, das der Würde seiner Bestimmung entspricht und der geschickten und geschmackvollen Arbeit unseres Universitätsbaumeisters \textsc{Müller} zur Ehre gereicht, werden wir hier nichts sagen. Auch eine vollständige Beschreibung der inneren Einrichtung bleibt einem anderen Ort vorbehalten. Aber die neuen Hauptinstrumente, die dem Gebäude erst seinen wahren wissenschaftlichen Wert geben, sollen, sobald sie nach und nach eintreffen und aufgestellt werden, in dieser Zeitschrift näher beschrieben und den Freunden der Himmelskunde bekannt gemacht werden. --- Das erste der neuen Meridianinstrumente, der \emph{Repsoldsche Meridiankreis}, kam im April dieses Jahres an und wurde vom Instrumentenbauer selbst aufgestellt. Herr \textsc{Repsold} in Hamburg hatte das Instrument bereits vor längerer Zeit ursprünglich für seinen eigenen Gebrauch angefertigt und in seiner Privatsternwarte auf dem Hamburger Wall aufgestellt. Den Freunden der Astronomie ist es nicht unbekannt, denn in der \textit{Monatlichen Correspondenz} sind mehrere Auszüge aus den Tagebüchern von Herrn \textsc{Repsold} abgedruckt. Auch in unserer Zeitschrift (1811, S. 1290 [S. 327 dieses Bandes]) haben wir über einige Beobachtungen berichtet, die Herr Professor \textsc{Schumacher} an diesem Kreis gemacht hatte. Da die Sternwarte von Herrn \textsc{Repsold} in der für Hamburg so unglücklichen Zeit abgerissen worden war und der Eigentümer das Instrument daher ungenutzt lassen musste, genehmigte unsere Regierung den Vorschlag von Herrn Hofrat \textsc{Gauss}, es für unsere neue Sternwarte anzukaufen. Der Instrumentenbauer übernahm dabei mehrere so wichtige und bedeutende Verbesserungen am Instrument, dass daraus gewissermaßen ein ganz neues geworden ist. Die Arbeit an diesen neuen Einrichtungen wurde durch manche unvorhergesehenen Umstände oft unterbrochen. Deshalb hat sich die Lieferung des Instruments so lange verzögert, obwohl auf der Sternwarte seit anderthalb Jahren alles für seine Aufstellung vorbereitet war. --- Die Bauart dieses Instruments verdient umso mehr eine ausführlichere Beschreibung, da sie ganz aus den eigenen Ideen des genialen Instrumentenbauers hervorgegangen und bis jetzt einzigartig ist. Das Instrument verbindet ein erstklassiges Durchgangsfernrohr mit einem Kreis, der dem neuen Greenwicher Mauerkreis sehr ähnlich ist. Das Fernrohr ist $7\frac{1}{2}$ Pariser Fuß lang, hat $6\frac{3}{4}$ Fuß Brennweite und 46 Linien Öffnung. Es sitzt auf einer 4 Fuß langen Achse, die wie bei anderen Durchgangsfernrohren zwischen zwei steinernen Pfeilern von $6\frac{1}{2}$ Fuß Höhe und 22 Zoll im Quadrat aufgehängt ist. Drei gesonderte Ausgleichsvorrichtungen heben sowohl die Durchbiegung des Fernrohrs als auch die der Achse auf und tragen so viel vom Gewicht des Ganzen, dass die Lagerpfannen nur mit einigen Lot belastet werden. Die Lagerpfannen \SourceLeaf{416} selbst bestehen aus Bergkristall, die vollkommen zylindrischen und gleich dicken Zapfen aus Glockenmetall. Sollten die Zapfen nach langem Gebrauch trotz der geringen Reibung etwas abgenutzt sein, lässt sich durch eine besondere Vorrichtung eine andere Stelle ihrer Oberfläche zur Auflage bringen. Das Okularrohr lässt sich parallel zur Achse verschieben, sodass jeder Faden in die Mitte des Gesichtsfeldes gebracht werden kann. Die Fäden werden durch die Achse beleuchtet. Die stärkste üblicherweise verwendete Vergrößerung ist die 96-fache. Bei günstiger Luft lassen sich Sterne bis zur dritten Größe tagsüber mühelos beobachten. Die Hängelibelle, mit der die Achse waagerecht eingestellt wird, ist äußerst sorgfältig gearbeitet und lässt Bruchteile von Sekunden sicher erkennen. Eine einzige große Platte dient beiden Pfeilern als gemeinsame Unterlage und ist ihrerseits mit großen Quadern 12 Fuß tief im Boden gegründet. Die Stabilität dieser Anordnung hat sich seit der Aufstellung aufs Beste bewährt. Azimut, waagerechte Lage der Achse und Kollimationslinie haben sich zumindest bis jetzt fast gar nicht verändert. --- Der Kreis sitzt nahe dem einen Ende fest auf der Achse und misst an der Teilung im Durchmesser $3\frac{1}{2}$ Fuß. Die Teilung wurde mit bewundernswerter Genauigkeit durch sehr saubere Striche im Abstand von jeweils 5 Minuten angebracht, während der Kreis auf der Achse selbst saß. Dadurch wurde jede Exzentrizität vermieden. Für den Versand musste der Kreis freilich wieder abgenommen werden. Beim erneuten Aufsetzen vor Ort ist nur eine fast unmerkliche Exzentrizität entstanden, die nach der sorgfältigen Prüfung von Herrn Hofrat \textsc{Gauss} $0^{\prime\prime}8$ beträgt. Abgelesen wird mit drei vortrefflichen Mikrometermikroskopen. Ihre Träger sind so an den verschiebbaren Teilen der Lager befestigt, dass ihr Abstand von der Kreisfläche vollkommen gleich bleibt, selbst wenn diese etwas von einer Ebene abweichen sollte. Ein Mikroskop sitzt unten, die beiden anderen sitzen seitlich, jeweils $90^{\circ}$ von ihm entfernt. Die Bauart des Instruments ließ es nicht zu, ein viertes festes Mikroskop anzubringen (früher war nur eines vorhanden). Da die beiden seitlichen Mikroskope die Wirkung einer Exzentrizität vollständig aufheben, bleibt beim Ablesen aller drei nur ein Drittel davon übrig. Es beträgt nur $0^{\prime\prime}3$ und kann berücksichtigt werden, wo es nötig erscheint. Ein viertes, \emph{bewegliches} Mikroskop zur Prüfung der Teilung selbst wird der Instrumentenbauer auf Wunsch von Herrn Hofrat \textsc{Gauss} noch nachliefern. Die Schlitten in den Mikroskopen werden durch äußerst gleichmäßig laufende Schrauben bewegt, deren Spiel durch die bekannte Erfindung von \textsc{Ramsden} beseitigt ist. Sie tragen eine kreisrunde Öffnung, in der sich die Halbierung der Teilstriche so genau erkennen lässt, dass Bruchteile von Sekunden sicher abzulesen sind. Der Kreis hat neun Speichen. Zwischen einem Paar sitzt ein Kupferzylinder, der mit einer ebenfalls ganz vortrefflichen Libelle bis auf eine halbe Sekunde genau waagerecht eingestellt werden kann. Dadurch werden etwaige Veränderungen in der Stellung der Mikroskope erkennbar. Außerdem erhält man absolute Zenitdistanzen, da sich die Neigung der Visierlinie gegen diesen Zylinder aus Beobachtungen bei umgelegtem Instrument ergibt. --- Als das Instrument ankam, war im Fernrohr noch das Fadennetz aus der ersten Herstellung eingesetzt. Es bestand aus drei senkrechten und zwei waagerechten Spinnenfäden, wobei die waagerechten $21^{\prime\prime}$ voneinander entfernt waren. Als Herr \textsc{Repsold} Ende Mai nach Göttingen zurückkehrte, ersetzte er das Fadennetz durch ein neues. Dadurch hat das Einstellen erheblich an Genauigkeit gewonnen. Das neue Fadennetz besteht aus fünf senkrechten und zwei waagerechten ausgewählten Spinnenfäden. Die waagerechten sind vollkommen parallel und stehen $12^{\prime\prime}7$ voneinander ab. Beim Beobachten bringt man den Stern in der Regel in die Mitte zwischen diese beiden Fäden. Das ist sehr genau möglich, und man kann dabei die Durchgänge an den senkrechten Fäden stets leicht und deutlich beobachten. Bei Sternen am Äquator betragen die Zeitabstände zwischen den einzelnen senkrechten Fäden etwas mehr als 16 Sekunden. --- Aus bekannten Gründen gehören die Beobachtungen des Polarsterns an jeder gut ausgestatteten \SourceLeaf{417} Sternwarte zu den täglichen Beobachtungen. Bei einem neuen Durchgangsfernrohr sind sie doppelt wichtig, weil die wichtigsten Berichtigungen auf ihnen beruhen müssen. Herr Hofrat \textsc{Gauss} hat daher alle oberen und unteren Kulminationen dieses Sterns sorgfältig beobachtet, sooft es das sehr günstige Juniwetter erlaubte. Als Beispiel dafür, was das Instrument leistet, geben wir die bisher beobachteten Rektaszensionen samt dem Vergleich mit der Hilfstafel, die Herr \textsc{Bessel} im astronomischen Jahrbuch für 1817 mitgeteilt und im folgenden Jahrgang verbessert hat. Der Bruchteil des Tages wird von der unteren Kulmination an gezählt, die zum angegebenen Datum gehört. Die letzte Spalte gibt das Quadrat der Genauigkeit jedes einzelnen Ergebnisses nach der Zahl der dazu beitragenden Fadendurchgänge an. Einige Astronomen haben dieses Quadrat sehr treffend das Gewicht der Beobachtung genannt. Als Einheit dient die Genauigkeit einer Bestimmung aus zwei aufeinanderfolgenden Kulminationen, die jeweils nur an einem Faden beobachtet wurden. Die folgenden 19 Bestimmungen beruhen auf 41 beobachteten Kulminationen, von denen jeweils zwei oder drei unmittelbar aufeinanderfolgende zu einem Ergebnis zusammengefasst wurden.

\begin{center}
\begin{tabular}{r@{\hspace{4pt}}l|c c c|c|c}
\multicolumn{2}{c}{1818} & \multicolumn{3}{c}{\shortstack{Beobachtete\\Rektaszension}} & \shortstack{Korrektur\\der Tafel} & Gewicht \\
\hline
Juni & 3.25  & $0^{\mathrm{u}}$ & $55^{\mathrm{m}}$ & $58^{\mathrm{s}}65$ & $+3^{\mathrm{s}}93$ & 2.67 \\
     & 4.25  & & & 58.19 & $+2.80$ & 5.00 \\
     & 5.25  & & & 58.56 & $+2.45$ & 5.00 \\
     & 6.25  & & & 58.91 & $+2.22$ & 4.00 \\
     & 8.50  & $0$ & $56$ & $1.14$ & $+2.97$ & 6.40 \\
     & 10.25 & & & 2.58 & $+3.20$ & 3.75 \\
     & 11.25 & & & 2.68 & $+2.59$ & 1.67 \\
     & 12.50 & & & 3.31 & $+2.36$ & 4.29 \\
     & 16.75 & & & 6.11 & $+2.13$ & 4.44 \\
     & 18.25 & & & 7.31 & $+2.26$ & 5.00 \\
     & 19.25 & & & 8.29 & $+2.51$ & 2.86 \\
     & 21.25 & & & 10.49 & $+3.26$ & 5.00 \\
     & 22.75 & & & 12.02 & $+3.60$ & 1.33 \\
     & 26.25 & & & 13.49 & $+2\ 60$ & 1.60 \\ 
     & 27.25 & & & 14.77 & $+3.14$ & 4.44 \\
     & 29.50 & & & 16.71 & $+3.42$ & 3.43 \\
Juli & 7.50  & & & 22.51 & $+3.31$ & 6.00 \\
     & 8.25  & & & 22.97 & $+3.22$ & 1.67 \\
     & 9.25  & & & 23.89 & $+3.40$ & 3.75 \\
\end{tabular}
\end{center}

\par\indent Der Mittelwert der aus diesen 19 Beobachtungen ermittelten Korrekturen der Tafel ist $+2^{\mathrm{s}}88$. Wenn man sich gestattet, den Tafelfehler während dieser Zeit als konstant anzusehen, ergibt die Anwendung der Wahrscheinlichkeitstheorie von Herrn Hofrat \textsc{Gauss} für den wahrscheinlichen Fehler einer Beobachtung, deren Genauigkeit 1 ist, den Wert $=0^{\mathrm{s}}64$ und für den wahrscheinlichen Fehler des Endergebnisses den Wert $=0^{\mathrm{s}}076$. Als zweites Beispiel fügen wir die Beobachtungen des Uranus bei, die Herr Hofrat \textsc{Gauss} zur Zeit der Opposition dieses Planeten angestellt hat. Die Deklinationen beruhen auf dem Vergleich mit der unmittelbar vorausgegangenen unteren und der unmittelbar folgenden oberen Kulmination des Polarsterns. Ausgenommen sind nur die Beobachtungen vom 7. und 13. Juni, an denen nur die untere Kulmination beobachtet worden war und die Deklination des Polarsterns aus \textsc{Bessels} Tafel zugrunde gelegt wurde. Die Refraktionen sind \textsc{Bessels} Tafel entnommen, die auf den Beobachtungen von \textsc{Bradley} beruht. Würde man sie \textsc{Carlinis} Tafel entnehmen, so würden die Deklinationen des Uranus $3^{\prime\prime}$ weiter südlich ausfallen. Sobald in Zukunft genügend geeignete Beobachtungen vorliegen, wird sich zeigen, welche der beiden Tafeln dem hiesigen Klima am besten entspricht.

\SourceLeaf{418}
\begin{center}
\setlength{\tabcolsep}{3pt}

\end{center}

\Needspace{18\baselineskip}\par\indent Herr Hofrat \textsc{Gauss} übertrug den Vergleich dieser Beobachtungen mit den Uranustafeln von \textsc{Delambre} Herrn \textsc{Dirksen}, der sich bei uns mit besonderem Eifer dem Studium der Astronomie widmet. Die Ergebnisse dieses Vergleichs sind folgende:

\begin{center}
%
\end{center}

\Needspace{15\baselineskip}\par\indent Daraus ergab sich nach der Rechnung von Herrn \textsc{Dirksen}:

\begin{center}
Zeit der Opposition am 9. Juni 1818.\\
$5^{\mathrm u}\,30^{\mathrm m}\,43^{\mathrm s}$ Mittlere Zeit in Göttingen
\end{center}
\begin{center}
%
\end{center}

\noindent und der Fehler der Tafeln von \textsc{Delambre}

\begin{center}
%
\end{center}

\par\indent Wir können diesen Bericht nicht schließen, ohne auch die Pendeluhr von \textsc{Shelton} zu erwähnen. Sie war auf der alten Sternwarte bereits 47 Jahre in Gebrauch gewesen, aber erst jetzt lässt sich ihre Güte voll würdigen, da die Sternwarte früher über kein Mittel zur genauesten Zeitbestimmung verfügte. Zum Beleg fügen wir nur die Aufzeichnungen über ihren Gang während eines Monats bei. Wir bemerken dazu, dass der Gang während der gesamten Zeit, in der das \textsc{Repsold}sche Instrument zu seiner Bestimmung diente, ebenso gleichmäßig war. Das Datum bezieht sich auf Sonnentage. Zur besseren Übersicht sind die Stunden der Uhrzeit jeweils über 24 hinaus bis zum nächsten Mittag weitergezählt. Die letzte Spalte enthält die Anzahl der Sterne aus \textsc{Maskelynes} Fundamentalkatalog, auf denen die Zeitbestimmung beruht.

\SourceLeaf{419}
\begin{center}
\begin{tabular}{ll|c|c|c}
 & & Uhrzeit & \shortstack{Abweichung von\\der Sternzeit} & \shortstack{Verglichene\\Sterne} \\
\hline
Juni & 15 & $15^{\mathrm u}\;22^{\mathrm m}$ & $+0^{\mathrm s}41$ & 4 \\
 & 17 & $20\;\;50$ & $+0.28$ & 2 \\
 & 18 & $11\;\;37$ & $+0.29$ & 2 \\
 & 20 & $12\;\;28$ & $+0.11$ & 2 \\
 & 21 & $11\;\;37$ & $-0.06$ & 2 \\
 & 22 & $7\;\;\;30$ & $-0.59$ & 1 \\
 & 23 & $11\;\;40$ & $-0.90$ & 1 \\
 & 26 & $14\;\;54$ & $-1.78$ & 5 \\
 & 27 & $16\;\;15$ & $-1.86$ & 4 \\
 & 28 & $14\;\;41$ & $-1.99$ & 1 \\
 & 29 & $18\;\;\;\;1$ & $-2.32$ & 6 \\
 & 30 & $16\;\;\;\;9$ & $-2.43$ & 5 \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{ll|c|c|c}
 & & Uhrzeit & \shortstack{Abweichung von\\der Sternzeit} & \shortstack{Verglichene\\Sterne} \\
\hline
Juli & 1 & $14^{\mathrm u}\;7^{\mathrm m}$ & $-2^{\mathrm s}92$ & 1 \\
 & 2 & $14\;\;51$ & $-3.11$ & 2 \\
 & 6 & $25\;\;17$ & $-3.87$ & 4 \\
 & 7 & $22\;\;31$ & $-3.90$ & 7 \\
 & 8 & $16\;\;36$ & $-4.03$ & 4 \\
 & 9 & $28\;\;\;7$ & $-4.21$ & 4 \\
 & 10 & $15\;\;\;3$ & $-4.28$ & 3 \\
 & 13 & $29\;\;24$ & $-4.53$ & 2 \\
 & 14 & $29\;\;14$ & $-4.62$ & 4 \\
 & 15 & $15\;\;56$ & $-4.73$ & 5 \\
 & 16 & $14\;\;41$ & $-4.93$ & 1 \\
\end{tabular}
\end{center}

\par\indent Dabei muss auch erwähnt werden, dass die Uhr vorläufig aufgestellt ist. Sie ruht zwar auf einem eigenen steinernen Fundament, aber nur über ihr Gehäuse, und ist nicht unmittelbar an dem steinernen Pfeiler befestigt, neben dem das Gehäuse steht. Sie läuft mit einem einzigen Aufziehen einen Monat lang. Etwa in der Mitte dieser Zeit steht das Gewicht der Pendellinse gegenüber. Das hat man früher wohl für nachteilig gehalten und durch mancherlei Vorrichtungen zu vermeiden gesucht. Die Aufzeichnungen über die \textsc{Shelton}sche Uhr zeigen aber um diese Zeit keinerlei spürbare Veränderung des Gangs. Überhaupt ist ihr Gang viel regelmäßiger als der mancher anderen Uhren auf den bedeutendsten Sternwarten, auch solcher, die unmittelbar an einem steinernen Pfeiler befestigt sind. Sollte man daraus nicht schließen, dass beide Umstände von viel geringerer Bedeutung sind, als man bisher gewöhnlich geglaubt hat?
\clearpage
%
\pdfbookmark[1]{Gauß an Bode (7. September 1818)}{de-bodesep1818}
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-419-part-lower}{}\label{native-419-part-lower}
\begin{center}
\Large GAUSS AN BODE.
\end{center}

\begin{center}
\rule{6cm}{0.4pt}

Astronomisches Jahrbuch für 1821. Seite 212..216. Berlin 1818.
\end{center}

\begin{flushright}Göttingen, 7. September 1818.\end{flushright}

\par\indent Wie gewünscht, hochverehrter Freund, übersende ich Ihnen anbei wieder eine Ephemeride für Pallas von August 1819 bis Juni 1820. Herr \textsc{Dirksen}, der sich hier mit Eifer den mathematischen Wissenschaften widmet, hat sie berechnet. Er hat auch die Berechnung der diesjährigen Opposition mit denselben Elementen wiederholt, die Herr Dr. \textsc{Tittel} verwendet hatte, und ein etwas abweichendes Ergebnis gefunden, nämlich:

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c}
 & Hr. Dirksen & Hr. Dr. Tittel \\
\hline
Zeit in Göttingen . & \shortstack{Sept. 8\\$15^{\mathrm u}\;17^{\mathrm m}\;5^{\mathrm s}$} & \shortstack{Sept. 8\\$18^{\mathrm u}\;44^{\mathrm m}\;12^{\mathrm s}$} \\
Wahre Länge . . & $345^{\circ}\;47^{\prime}\;18^{\prime\prime}$ & $345^{\circ}\;55^{\prime}\;34^{\prime\prime}$ \\
Geozentrische Breite & $6\;47\;25$ & $6\;47\;11$ \\
\end{tabular}
\end{center}

\par\indent Wie dieser Rechenfehler entstanden ist, kann ich nicht sagen. Er beschränkt sich aber auf die Berechnung der Opposition, denn mehrere von Herrn \textsc{Dirksen} nachgerechnete Positionen der \SourceLeaf{420} Ephemeride stimmen vollkommen mit den Angaben von Herrn Dr. \textsc{Tittel} überein (deren Richtigkeit auch durch die Beobachtungen, die ich weiter unten anführe, bereits bestätigt wird).

\par\indent Seit Ende April dieses Jahres beobachte ich mit dem vortrefflichen Meridiankreis von \textsc{Repsold}. Sie haben dieses Instrument zweifellos früher selbst gesehen. Inzwischen sind daran aber so viele wichtige Verbesserungen vorgenommen worden, dass es als ganz neues Instrument gelten kann. Es hat eine ganz neue Teilung erhalten, drei Ablesungen statt der früheren einzigen und neue Zapfenlager aus Bergkristall. Die Zapfen selbst sind neu abgedreht und zentriert worden und so weiter. Einige weitere neue Vorrichtungen dafür erwarte ich noch von Herrn \textsc{Repsold}. Als Beispiel dafür, wie vortrefflich das Instrument als Durchgangsfernrohr ist, mögen die folgenden Bestimmungen der Rektaszension des Polarsterns dienen. Die letzte Spalte unter der Überschrift Gewicht drücken das Quadrat der Genauigkeit nach der Zahl der beitragenden Fäden aus, wenn man die Genauigkeit einer Bestimmung aus einem Fadendurchgang bei der oberen und einem Fadendurchgang bei der unteren Kulmination als Einheit nimmt. Die Formel dafür lautet
\[
\frac{2ab}{a+b}
\]
\noindent wenn die Bestimmung auf zwei Kulminationen beruht und $a$ und $b$ die Anzahl der jeweils beobachteten Durchgänge bezeichnen, und
\[
\frac{8abc}{ab+4ac+bc}
\]
\noindent bei einer Bestimmung aus drei aufeinanderfolgenden Kulminationen, bei der in der dritten $c$ Fadendurchgänge beobachtet werden. Im ersten Fall setzt man voraus, dass die Pfeiler 12 Stunden unverrückt standen. Im zweiten setzt man nur voraus, dass ihre etwaigen Veränderungen während 24 Stunden gleichförmig waren. Die Zeiten jeder Rektaszensionsbestimmung werden von der unteren Kulmination des jeweiligen Tages an gezählt.

\begin{center}

\end{center}

\par\indent Wenn man annimmt, dass die Korrektur von \textsc{Bessels} Tafel während dieser Zeit konstant ist, wäre sie im Mittel
\[
= +2^{\mathrm s}86
\]

\Needspace{20\baselineskip}\SourceLeaf{421}
\par\indent Außerdem füge ich meine Beobachtungen von Uranus, Saturn und Pallas bei. Die Oppositionen der beiden letzten Planeten treten erst in den nächsten Tagen ein.

\begin{center}
\emph{Beobachtungen des Uranus.}

\setlength{\tabcolsep}{2.2pt}%
\end{center}

\begin{center}
\emph{Beobachtungen des Saturn.}

\setlength{\tabcolsep}{2.2pt}%
\end{center}

\begin{center}
\emph{Beobachtungen der Pallas.}

\setlength{\tabcolsep}{2.2pt}%
\end{center}

\par\indent Bei so lichtschwachen Gestirnen wie Pallas werden die Beobachtungen sehr dadurch erschwert, dass sich die äußerst feinen Fäden (die natürlichen Spinnenfäden sind mehrmals gespalten) bei der Beleuchtung, die diese Gestirne vertragen, kaum sichtbar machen lassen. Ansonsten leisten diese Fäden besonders bei Beobachtungen am Tage vortreffliche Dienste. Für solche Zwecke werde ich künftig zusätzlich eigene, dickere Fäden einziehen.

\Needspace{22\baselineskip}\par\indent Herr \textsc{Dirksen} hat die Boobachtungen des Uranus mit den Uranustafeln von \textsc{de Lambre} verglichen und folgende Unterschiede gefunden: 

\begin{center}
\begin{tabular}{l|c|c}
 & Rektaszension & Deklination \\
\hline
Juni 3 & $-54^{\prime\prime}1$ & $+10^{\prime\prime}3$ \\
4 & $-52.1$ & $+10.6$ \\
5 & $-52.9$ & $+12.9$ \\
7 & $-55.8$ & $+12.3$ \\
8 & $-55.9$ & $+12.0$ \\
\end{tabular}
\par\medskip
\begin{tabular}{l|c|c}
 & Rektaszension & Deklination \\
\hline
Juni 9 & $-56^{\prime\prime}8$ & $+10^{\prime\prime}5$ \\
10 & $-56.4$ & $+12.9$ \\
11 & $-57.2$ & $+10.1$ \\
12 & $-52.4$ & $+9.4$ \\
13 & $-58.1$ & $+7.4$ \\
Mittel & $-55.2$ & $+10.8$ \\
\end{tabular}
\end{center}

\Needspace{16\baselineskip}\par\indent Daraus berechnete Herr \textsc{Dirksen} die Opposition folgendermaßen:

\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{9. Juni 1818. $5^{\mathrm u}\,30^{\mathrm m}\,43^{\mathrm s}$} \\
\multicolumn{2}{l}{Mittlere Zeit in Göttingen.} \\
Wahre Länge . . . . . . . . . . . . . & $258^{\circ}\;10^{\prime}\;34^{\prime\prime}5$ \\
\end{tabular}\par\smallskip
\begin{tabular}{ll}
Geozentrische Breite . . . . . . . . . . . & $0\;4\;12.1$ \\
Heliozentrische . . . . . . . . . . . . . & $0\;3\;58.7$ \\
\end{tabular} $\left.\rule{0pt}{2.2em}\right\}$ Südl.
\end{center}

\noindent und den Fehler jener Tafeln heliozentrisch

\begin{center}
\begin{tabular}{ll}
Länge . . . . . . . . . . . . . . . . & $-45^{\prime\prime}3$ \\
Breite . . . . . . . . . . . . . . . . & $+14.6$ \\
\end{tabular}
\end{center}

\par\indent Von meinen zahlreichen Fixsternbeobachtungen ist bisher nur ein Teil reduziert. Die Ergebnisse werde ich zu einem späteren Zeitpunkt mitteilen.
\clearpage
%
\pdfbookmark[1]{Komet (18. Februar 1819)}{de-cometfeb1819}
\clearpage
\fancyhead[L]{\small KOMET.}
\SourceLeaf{422}
\begin{center}
\Large KOMET.

\medskip
Göttingische gelehrte Anzeigen. Stück 28. Seite 273..278. 18. Februar 1819.
\end{center}

\par\indent Über die beiden Kometen, die \textsc{Pons} im November des vergangenen Jahres in Marseille entdeckt hat, berichten wir hier umso lieber, als sie in mehrfacher Hinsicht zu den bemerkenswertesten gehören. Der eine scheint in Deutschland zuerst an der Mannheimer Sternwarte beobachtet worden zu sein. Herr Professor \textsc{Nicolai} stellte dort die folgenden Beobachtungen an und teilte sie Herrn Hofrat \textsc{Gauss} in einem Brief vom 8. Januar mit:

\begin{center}
\setlength{\tabcolsep}{2.2pt}

\end{center}

\Needspace{10\baselineskip}\par\indent Dem Schreiben waren zugleich die folgenden parabolischen Elemente beigefügt, die Herr Professor \textsc{Nicolai} vorläufig aus den Beobachtungen vom 22., 25. und 29. Dezember berechnet hatte.

\begin{center}
%
\end{center}

\Needspace{14\baselineskip}\par\indent An der hiesigen Sternwarte machte Herr Professor \textsc{Harding} die folgenden Beobachtungen:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\Needspace{11\baselineskip}\par\indent An der Seeberger Sternwarte beobachtete Herr Professor \textsc{Encke} diesen Kometen fünfmal:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\SourceLeaf{423}
\expandafter\def\csname HistoricalNoteText423\endcsname{wahrscheinlich Seeberger Zeit, was Herr \textsc{Encke} nicht ausdrücklich angegeben hatte.}
\par\indent Die Ergebnisse, die Herr Professor \textsc{Encke} aus seinen eigenen und den Mannheimer Beobachtungen gewonnen und Herrn Hofrat \textsc{Gauss} in einem Brief vom 5. Februar mitgeteilt hat, verdienen größte Aufmerksamkeit. Obwohl diese Beobachtungen nur drei Wochen umfassen, ließen sie sich durch eine Parabel nur mit Fehlern von mehreren Minuten darstellen, die bei diesen Beobachtungen unzulässig waren. Nach mehreren Versuchen fand Herr \textsc{Encke} unter Einbeziehung der freilich nur sehr groben Angaben von \textsc{Pons} eine elliptische Bahn mit einer Umlaufzeit von 3 Jahren und 7 Monaten, die mit allen Beobachtungen ausgezeichnet übereinstimmte.

\Needspace{16\baselineskip}\par\indent Die folgende Übersicht zeigt die Unterschiede zwischen den in Mannheim und Seeberg beobachteten und den berechneten Positionen:

\begin{center}
\begin{tabular}{c|c|c|l}
& Rektaszension & Deklination & Beobachter \\
\hline
Dez. 22 & $+\ 7^{\prime\prime}6$  & $-\ 4^{\prime\prime}7$  & Nicolai \\
     23 & $+\ 0.3$   & $+17.3$    & --- \\
     24 & $-\ 1.0$   & $+11.7$    & --- \\
     25 & $+11.2$    & $-\ 5.5$   & --- \\
     29 & $+14.6$    & $-\ 1.8$   & --- \\
Jan.  1 & $+15.6$    & $+14.8$    & Encke \\
      4 & $+26.5$    & $+27.2$    & --- \\
      5 & $+30.6$    & $+12.9$    & --- \\
      6 & $+36.1$    & $+23.8$    & --- \\
     12 & $+\ 7.1$   & $+\ 3.0$   & --- \\
\end{tabular}
\end{center}

\par\indent Ohne die Angaben von \textsc{Pons} hätte sich eine noch merklich bessere Übereinstimmung erzielen lassen.

\Needspace{14\baselineskip}\par\indent Die elliptischen Elemente sind folgende:

\begin{center}
\begin{tabular}{ll}
Zeit der Sonnennähe 1819. Januar . . & $27.13417$\footnotemark \\
Länge der Sonnennähe . . . . . & $156^{\circ}\;14^{\prime}\;8^{\prime\prime}$ \\
Länge des Knotens . . . . . . . & $334\;18\;8$ \\
\multicolumn{2}{l}{(beide auf das mittlere Äquinoktium von 1819 bezogen)} \\
\end{tabular}\par\smallskip
\begin{tabular}{ll}
Neigung der Bahn . . . . . . . & $13^{\circ}\;42^{\prime}\;30^{\prime\prime}$ \\
Logarithmus der großen Halbachse . & $0.3697758$ \\
Exzentrizitätswinkel . . . . . . & $58^{\circ}\;57^{\prime}\;24^{\prime\prime}$ \\
\end{tabular}
\end{center}
\footnotetext{\csname HistoricalNoteText423\endcsname}

\par\indent Hoffentlich werden in Zukunft noch frühere \emph{gute} Beobachtungen aus Frankreich oder Italien bekannt, sodass sich die Unsicherheit der Bahnbestimmung enger eingrenzen lässt. Noch wichtiger wäre es, wenn in südlichen Gegenden nach dem Durchgang durch die Sonnennähe noch einige gute Beobachtungen gemacht werden könnten. In unseren Breiten, wo sich der Komet nur noch wenig über den südlichen Horizont erheben wird, besteht dazu keine Hoffnung.

\Needspace{15\baselineskip}\par\indent Höchst bemerkenswert ist die große Übereinstimmung dieser Elemente mit denen des ersten Kometen von 1805. Zum Vergleich geben wir sie hier so an, wie sie Herr Professor \textsc{Bessel} damals für eine Parabel berechnet hat. Wir bemerken nur noch, dass schon damals der Vergleich der Beobachtungen mit der Rechnung fast unverkennbare Spuren einer Abweichung der Bahn jenes Kometen von der Parabel zeigte. Diesen Spuren scheint jedoch kein Astronom weiter nachgegangen zu sein.

\begin{center}
\begin{tabular}{l l}
\multicolumn{2}{l}{Durchgang durch die Sonnennähe 1818 November} \\
\multicolumn{2}{l}{18.13782 Pariser Zeit} \\
Länge der Sonnennähe . . . . . . . . . . . . & $147^{\circ}$ $51^{\prime}$ $28^{\prime\prime}$ \\
Länge des aufsteigenden Kometen . . . . . . . . & 344\ \ 37\ \ 19 \\
Neigung der Bahn . . . . . . . . . . . . . . & 15\ \ 36\ \ 36 \\
Logarithmus des kleinsten Abstands . . . . . . . & 9.57820 \\
\end{tabular}
\end{center}

\SourceLeaf{424}\noindent (Mit den Elementen von \textsc{Encke} für den Kometen von 1818. 1819 ergibt sich für diesen Logarithmus 9.52579). Die Frage verdient gewiss eine sorgfältige Untersuchung, ob der jetzige Komet seit 1805 solche Störungen erfahren haben kann, dass sich dadurch die Unterschiede in den Elementen erklären lassen, und ob die beiden Kometen demnach als identisch anzusehen sind.

\par\indent Den anderen von \textsc{Pons} entdeckten Kometen fand seinerseits auch Herr Professor \textsc{Bessel} am 22. Dezember an der Königsberger Sternwarte auf.

\Needspace{17\baselineskip}\par\indent Die folgenden Beobachtungen teilte dieser Astronom Herrn Hofrat \textsc{Gauss} in einem Brief vom 14. Januar mit:

\begin{center}
\setlength{\tabcolsep}{2.2pt}

\end{center}

\Needspace{12\baselineskip}\par\indent Dem Brief waren die folgenden vorläufigen parabolischen Elemente beigefügt, die Herr Professor \textsc{Bessel} auf die Beobachtungen vom 22. und 27. Dezember und vom 2. Januar gestützt hatte:

\begin{center}
%
\end{center}

\Needspace{14\baselineskip}\par\indent Mithilfe dieser Elemente fand Herr Hofrat \textsc{Gauss} den Kometen sofort als sehr blassen Nebelfleck auf. Die Elemente ergaben eine um etwa 40 zu große Rektaszension und eine um $10^{\prime}$ zu große Deklination. Daraufhin stellte Herr Professor \textsc{Harding} an der hiesigen Sternwarte noch die folgenden Beobachtungen an:

\begin{center}
\setlength{\tabcolsep}{2.2pt}%
\end{center}

\par\indent Da dieser Komet, der seit seiner Entdeckung durch seine starke geozentrische Bewegung auffällt, immer lichtschwächer wird, sind kaum noch spätere Beobachtungen zu erwarten. Ob auch bei diesem Kometen die vorhandenen Beobachtungen ausreichen, um die Abweichung der Bahn von der Parabel zu bestimmen, und zu welchen Ergebnissen das führt, wird eine künftige Untersuchung zeigen.
\clearpage
%
\pdfbookmark[1]{Komet (24. Mai 1819)}{de-cometmay1819}
\clearpage
\fancyhead[L]{\small KOMET.}
\SourceLeaf{425}
\begin{center}
\Large KOMET.

\medskip
Göttingische gelehrte Anzeigen. Stück 83. Seite 825..829. 24. Mai 1819.
\end{center}

\par\indent Im 28. Stück dieser Anzeigen [S. 417 dieses Bandes] haben wir über die beiden Kometen vom vergangenen Jahr berichtet und dabei bereits auf die Wahrscheinlichkeit der Identität des einen dieses Kometen mit dem ersten von 1805 hingewiesen. Die späteren Rechnungen von Herrn Professor \textsc{Encke} haben diese Wahrscheinlichkeit so sehr erhöht, dass an der Identität kaum noch ein Zweifel bestehen kann. Wir zählen diese Erweiterung unserer Kenntnis des Sonnensystems ohne Bedenken zu den bemerkenswertesten Entdeckungen des neunzehnten Jahrhunderts und teilen hier das Wesentliche darüber aus einigen Briefen dieses Astronomen an Herrn Hofrat \textsc{Gauss} mit. Da außer den in der genannten Ausgabe abgedruckten Beobachtungen des Kometen von 1818 noch immer keine weiteren brauchbaren bekannt geworden sind, hielt es Herr Professor \textsc{Encke} vorerst für das Ratsamste, die Beobachtungen des Kometen von 1805 erneut zu untersuchen. Dabei zeigt sich das überraschende Ergebnis, dass eine Ellipse mit einer Umlaufzeit von 3.42 Jahren die Beobachtungen am besten darstellt. Für den Kometen von 1818 hatte er aus den angeführten Elementen eine Umlaufzeit von 3.59 Jahren gefunden. Beide Angaben waren natürlich noch mit einer gewissen Unsicherheit behaftet. Da zwischen den beiden beobachteten Zeiten des Durchgangs durch die Sonnennähe 13.19 Jahre vergangen sind, war es unter der Voraussetzung der Identität am wahrscheinlichsten, dass der Komet in der Zwischenzeit vier Umläufe vollzogen hatte (Dass der Komet, der zwar nicht zu den lichtschwächsten gehört, aber nur mit einem Fernrohr sichtbar ist, bei seiner dreimaligen Rückkehr zur Sonnennähe in den Jahren 1809, 1812 und 1815 unbemerkt blieb, kann niemanden befremden, der mit der Sache vertraut ist). Mit einer entsprechend abgeänderten Umlaufzeit berechnete Herr Professor \textsc{Encke} neue elliptische Elemente aus den Beobachtungen von 1805, die sich damit sehr befriedigend darstellen ließen. Es war eine angenehme Überraschung, dass die einzelnen Elemente dieser neuen Bahn denen der aus den Beobachtungen von 1818 berechneten Bahn außerordentlich viel näher kamen. Nach diesem ermutigenden Erfolg entschloss sich Herr \textsc{Encke}, nach der Methode von Herrn Hofrat \textsc{Gauss} die Störungen zu berechnen, die jene Elemente während der ganzen 13 Jahre durch die Einwirkung des Jupiter erfahren haben mussten. Auch diese mühsame Arbeit blieb nicht unbelohnt, denn sie führte zu einer noch besseren Übereinstimmung. Wir geben hier die Elemente so an, wie sie Herr \textsc{Encke} nach Berücksichtigung der Einwirkungen des Jupiter für den Anfang des Jahres 1819 berechnet hat. Sie beruhen allein auf den Beobachtungen von 1805 und wurden nur in Bezug auf die große Achse so bestimmt, dass die Zeit des Durchgangs durch die Sonnennähe nach vier Umläufen mit der 1819 beobachteten zusammenfiel:

\begin{center}
\begin{tabular}{l l}
\multicolumn{2}{l}{Durchgang durch die Sonnennähe 1819 Jan. 27.27} \\
Länge der Sonnennähe . . . . . . . . . . . . & $156^{\circ}$ $59^{\prime}$ $30^{\prime\prime}$ \\
Länge des aufsteigenden Knoten . . . . . . . . . & 334\ \ 31\ \ \ 0 \\
\multicolumn{2}{l}{\quad beide vom mittleren Äquinoktium von 1819 an gezählt} \\
Neigung der Bahn . . . . . . . . . . . . . . & 13\ \ 36\ \ 35 \\
Exzentrizitätswinkel . . . . . . . . . . . . . & 58\ \ \ 2\ \ 58 \\
Logarithmus der großen Halbachse . . . . . . . . & 0.3451979 \\
\end{tabular}
\end{center}

\Needspace{12\baselineskip}\par\indent Schließlich bestimmte Herr \textsc{Encke} die Bahn noch einmal allein aus den Beobachtungen \SourceLeaf{426}von 1818..1819. Dabei setzte er den Logarithmus der großen Halbachse $= 0.345$ voraus und fand, dass sich die Beobachtungen damit noch viel besser darstellen ließen als mit der früher berechneten Bahn. Die neuen Elemente sind folgende:

\begin{center}
\begin{tabular}{l l}
Zeit der Sonnennähe 1819 Januar . . . . . . . . & 27.27545 Seeberger Zeit \\
Länge der Sonnennähe . . . . . . . . . . . . & $157^{\circ}\,5^{\prime}\,53$: \\ 
Länge des Knoten . . . . . . . . . . . . . . & $334\;\;43\;\;37$ \\
Neigung der Bahn . . . . . . . . . . . . . . & $13\;\;38\;\;42$ \\
Exzentrizitätswinkel . . . . . . . . . . . . . & $58\;\;6\;\;45.52$ \\
\end{tabular}
\end{center}

\par\indent Diese Elemente stimmen mit den aus den Beobachtungen von 1805 abgeleiteten so gut überein, dass die Wahrscheinlichkeit der Identität beider Kometen dem gleichkommt, was man bei Gegenständen außerhalb der reinen Mathematik Gewissheit nennt.

\par\indent Man könnte nun noch genauer wissen wollen, inwieweit diese herrliche Übereinstimmung von der vorausgesetzten Zahl von \emph{vier} Umläufen abhängt. Es scheint uns wichtig, auch die Bahnen unter der Annahme von nur drei Umläufen zu bestimmen. Es lässt sich voraussehen, dass sich sowohl die Beobachtungen von 1805 als auch die von 1818 durch Ellipsen mit einer Umlaufzeit von 4.4 Jahren noch recht gut darstellen lassen. Nach einer vorläufigen Abschätzung von Herrn Hofrat \textsc{Gauss} wird die Übereinstimmung beider Bahnen aber erheblich geringer sein als bei den oben angeführten. Wir hoffen, dass sich Herr \textsc{Encke}, der sich durch seine bisherigen Rechnungen schon ein so großes Verdienst erworben hat, auch dieser Untersuchung annehmen wird, und wir neigen zu der Annahme. dass das Ergebnis so ausfallen wird, dass sich auch ohne vollständige Berechnung der Störungen über die Unhaltbarkeit der Annahme einer anderen Zahl von Umläufen als vier urteilen lässt. Diese Untersuchung würde sich übrigens erübrigen, wenn man den Kometen in diesem Jahr noch einmal beobachten könnte. In unseren nördlichen Gegenden besteht dazu freilich wenig oder gar keine Hoffnung. In Italien scheint es jedoch bei Verwendung sehr lichtstarker Instrumente nicht ganz unmöglich zu sein. Um solche Versuche zu erleichtern, teilen wir daher hier noch eine von Herrn \textsc{Encke} berechnete Ephemeride für die kommenden Monate mit. Die Zeiten sind $4^{\mathrm{u}}\,26^{\mathrm{m}}$ Minuten Seeberger Zeit.
\nopagebreak[4]
\begin{center}
\begin{tabular}{c|c|c|c}
1819 & Rektaszension & Südliche & Log. der Entf. \\
 & & Deklination & von der Erde \\
\hline
Mai\quad 31 & $336^{\circ}\,28^{\prime}$ & $19^{\circ}\,43^{\prime}$ & 0.2277 \\
Juni\quad 10 & $335\;\;27$ & $20\;\;22$ & 0.2168 \\
\phantom{Juni\quad} 20 & $333\;\;30$ & $21\;\;19$ & 0.2070 \\
\phantom{Juni\quad} 30 & $330\;\;36$ & $22\;\;28$ & 0.2004 \\
Juli\quad 10 & $326\;\;49$ & $23\;\;43$ & 0.1991 \\
\phantom{Juli\quad} 20 & $322\;\;26$ & $24\;\;54$ & 0.2049 \\
\phantom{Juli\quad} 30 & $317\;\;47$ & $25\;\;51$ & 0.2189 \\
Aug.\quad 9 & $313\;\;17$ & $26\;\;30$ & 0.2408 \\
\phantom{Aug.\quad} 19 & $309\;\;20$ & $26\;\;47$ & 0.2691 \\
\phantom{Aug.\quad} 29 & $306\;\;11$ & $26\;\;48$ & 0.3020 \\
Sept.\quad 8 & $303\;\;54$ & $26\;\;35$ & 0.3374 \\
\phantom{Sept.\quad} 18 & $302\;\;29$ & $26\;\;13$ & 0.3737 \\
\end{tabular}
\end{center}

\Needspace{7\baselineskip}\par\indent Dabei ist noch zu bemerken, dass diese Ephemeride aus den früheren Elementen berechnet wurde. Die folgenden zwei aus den neueren Elementen berechneten Positionen geben eine Vorstellung davon, wie weit diese Elemente von den früheren abweichen:

\begin{center}
\begin{tabular}{c|c|c|c}
Juli\quad 30 & $320^{\circ}\,32$ & $24^{\circ}\,36^{\prime}$ & 0.2097 \\
Aug.\quad\;\;9 & $315\;\;59$ & $25\;\;21$ & 0.2294 \\
\end{tabular}
\end{center}

\SourceLeaf{427}\par\indent Wir schließen diesen Bericht mit dem Wunsch, dass die höchst bemerkenswerte Entdeckung die Freunde der Astronomie anspornen möge, mit doppeltem Eifer nach Kometen zu suchen, denn alles lässt vermuten, dass sie nur der Anfang einer unermesslichen und nach und nach reifenden Erndte sein wird.
\clearpage
%
\pdfbookmark[1]{Instrumente (18. Oktober 1819)}{de-instrumentsoct1819}
\clearpage
\fancyhead[L]{\small INSTRUMENTE.}
\hypertarget{native-427-part-lower}{}
\begin{center}
\Large INSTRUMENTE.
\end{center}

\begin{center}
Göttingische gelehrte Anzeigen. Stück 167. Seite 1665..1669. 18. Oktober 1819.
\end{center}

Im 127. Stück dieser Anzeigen vom vorigen Jahr [S. 410 dieses Bandes] haben wir den Meridiankreis von \textsc{Repsold} beschrieben und einige der ersten Beobachtungen mitgeteilt, die damit an der hiesigen Sternwarte angestellt wurden. Jetzt berichten wir kurz über das \emph{Mittagsfernrohr} von \textsc{Reichenbach}, das zweite Hauptinstrument, dessen Aufstellung vor Kurzem abgeschlossen wurde. Da die Einrichtung der Mittagsfernrohre, wie sie beim gegenwärtigen Stand der Beobachtungskunst verwendet werden, in allen wesentlichen Punkten stets dieselbe ist, können wir uns hier auf die Besonderheiten unseres Instruments beschränken. Das Fernrohr hat eine Brennweite von sechs Pariser Fuß und eine Öffnung von 52 Linien. In dieser Hinsicht wird es also nur vom neuen Mittagsfernrohr der Sternwarte in Greenwich übertroffen, das bei 10 Fuß Brennweite eine Öffnung von 5 englischen Zoll hat. Die Achse misst 37 Zoll, und die Stahlzapfen ruhen in Pfannen aus Glockenmetall. Es gibt 4 Okulare, die nach einer vorläufigen Bestimmung 80-, 110-, 150- und 210-fach vergrößern. Auch die stärkste Vergrößerung liefert vollkommen scharfe Bilder. Herr Hofrat \textsc{Gauss} verwendet sie gewöhnlich, obwohl sie eine etwas sorgfältigere Einstellung der Höhe verlangt, weil das Gesichtsfeld dabei nur 9 Minuten im Durchmesser hat. Das Fadennetz besteht aus Spinnenfäden, von denen sieben senkrecht stehen. Sterne am Äquator durchlaufen die Zwischenräume in 10 Sekunden. Hat man die Fertigkeit, die das Beobachten bei diesen kurzen Intervallen verlangt, einmal erworben, so ist es überaus angenehm, in kurzer Zeit so viele Fadendurchgänge beobachten zu können. Bei der größeren Zahl von Fäden fällt es außerdem weniger ins Gewicht, wenn ein Durchgang an einem oder einigen Fäden absichtlich oder zufällig unbeobachtet bleibt. Aus mehreren hundert eigenen Beobachtungen von Sternen, die nicht zu weit vom Äquator entfernt sind, findet Herr Hofrat \textsc{Gauss} für den sogenannten wahrscheinlichen Fehler des beobachteten Durchgangs an einem Faden $=0^{\mathrm s}095$. An der Libelle, mit der die Achse waagerecht gestellt wird, entspricht ein Ausschlag von einem Pariser Zoll einer Neigung von 20 Sekunden. Das Fernrohr wird auf jede vorgegebene Deklination mit einem kleinen Kreis eingestellt, der am Fernrohr selbst nahe dem Okularende befestigt und unmittelbar in Viertelgrade sowie durch den Nonius in Minuten unterteilt ist. Auf ihm dreht sich eine Alhidade mit einer kleinen Libelle, und der Index an der Alhidade zeigt sofort die Deklination an. Diese Einrichtung hat den großen Vorteil, dass man das Instrument auch in umgekehrter Lage mit gleicher Leichtigkeit auf jede Höhe richten kann. Ein zweiter ähnlicher Kreis, den der Instrumentenbauer noch nachliefern wird und der auf der anderen Seite anzubringen ist, bietet dann den weiteren Vorteil, zwei Sterne, die schnell nacheinander durch die Meridianebene gehen, ohne Zeitverlust beobachten zu können. ---
Die optische Vollkommenheit des Fernrohrs ist bewundernswert. Einige Beispiele, die wir hier aus den Beobachtungen von Herrn Hofrat \textsc{Gauss} anführen, mögen zeigen, was man mit guten, aber nicht gerade ungewöhn%
\SourceLeaf{428}%
lich scharfen Augen in unserem Klima bei günstigem, aber keineswegs außergewöhnlichem Zustand der Luft mit gebührender Aufmerksamkeit, doch ohne übermäßige Anstrengung erkennen kann. Bei \emph{voller Fadenbeleuchtung} ist ein Saturnstrabant, häufig sind auch zwei, gut zu erkennen und zu beobachten. Dasselbe gilt für den Begleitstern des Polarsterns. Der kleine Stern, der jetzt nur 5 Minuten vom Pol entfernt ist, verträgt noch genügend Beleuchtung, um sich gut beobachten zu lassen. Schon in der Dämmerung, wenn die Fäden noch gar keine Beleuchtung brauchen, lässt er sich erkennen und beobachten. Bei Tage lassen sich Sterne bis zur 3. Größe meist leicht beobachten, wenn sie weder zu tief noch zu nahe bei der Sonne stehen. Bei günstiger Luft und unter Beachtung einiger Vorsichtsregeln sind auch Sterne vierter, ja selbst fünfter Größe noch bei Tage recht gut zu erkennen. So hat Herr Hofrat \textsc{Gauss} zum Beispiel die Sterne fünfter Größe $\gamma^{\prime}$ im Kleinen Bären, $e$ im Großen Bären, $1$ im Drachen nach Hevel und $g$ im Großen Bären (Alcor) bei hellem Tage beobachtet, den letzten sogar zur Mittagszeit. Die Schwierigkeit, derart lichtschwache Sterne bei Tage zu beobachten, besteht eigentlich nur darin, dass die Bauart des Instruments kein ganz genaues Einstellen zulässt. Wo \emph{diese} Schwierigkeit wegfällt und das Auge also nur einen sehr kleinen Teil des Gesichtsfelds fixieren muss, erkennt man Sterne 5ter Größe, ja selbst noch lichtschwächere, leicht. Das ist bei Doppelsternen der Fall. So ist etwa der Begleiter von $\zeta$ im Großen Bären, dem die Sternverzeichnisse nur die sechste Größe zuweisen, am hellen Mittag sehr schön zu sehen. Ebenso ist der noch lichtschwächere Begleiter von $\alpha$ im Herkules gegenwärtig, da er nachmittags um 4 Uhr kulminiert, sehr gut zu erkennen. Im Übrigen liegen die vielen Vorteile der Möglichkeit, auch lichtschwächere Sterne bei Tage gut zu beobachten, für Kenner auf der Hand. Wir erwähnen hier nur einen sehr wichtigen. Bei der Berichtigung des Instruments anhand von Zirkumpolarsternen, die bekanntlich als einzige einem solchen Instrument angemessen ist und so oft wie möglich vorgenommen werden muss, bleibt man nicht auf den Polarstern beschränkt, dessen eine Kulmination oft in eine unbequeme Nachtstunde fällt oder dessen Beobachtung durch ungünstige Umstände vereitelt wird.

\par\indent Die Vorrichtung zum Ausheben und Umlegen des Instruments verdient noch besondere Erwähnung. Das Fernrohr wird mit einem Seil aus den Lagern gehoben, das oben über eine Rolle läuft und bis zu einer unten an der Mauer befestigten Winde geführt ist. Dann wird das Fernrohr frei in der Luft schwebend ohne jede Erschütterung umgewandt und wieder eingelegt. Der ganze Vorgang dauert nur wenige Minuten. Die über dem Fernrohr der Decke des Zimmers befindliche Rolle wird nach getaner Arbeit durch einen Zug zur Seite geschoben, damit sie beim Beobachten von Zenitalsternen nicht im Weg ist. Diesen ganzen schönen Apparat hat der hiesige Herr Inspektor \textsc{Rumpf} sehr zweckmäßig und solide ausgeführt.

\par\indent Als Beispiele fügen wir noch einige der ersten mit diesem Instrument angestellten Beobachtungen bei. Wir bemerken nur, dass die Deklinationen diesmal nicht beobachtet werden konnten, weil der Meridiankreis von \textsc{Repsold} in diesem Monat abgenommen war.

\Needspace{27\baselineskip}
\begin{center}
\emph{Beobachtungen des Saturn.}

\small
\setlength{\tabcolsep}{5pt}

\end{center}

\Needspace{22\baselineskip}
\SourceLeaf{429}
\emph{Beobachtungen der Vesta.}

\begin{center}
%
\end{center}

\Needspace{27\baselineskip}
\par\indent Da diese Beobachtungen noch nicht mit Tafeln oder Elementen verglichen sind, geben wir auch noch die Beobachtungen eines Fixsterns samt der Reduktion auf den mittleren Ort für den Anfang des Jahres 1820 an.

\begin{center}
\emph{Rektaszension von 85 Pegasi.}
\end{center}

\begin{center}
%
\end{center}

\par\indent Dieser Stern zeichnet sich durch eine starke Eigenbewegung aus. Der Vergleich der aus diesen Beobachtungen hervorgehenden Rektaszension mit der von \textsc{Bradley} für 1755 ergibt für 64.7 Jahre eine Eigenbewegung von $+54^{\prime\prime}65$, also für ein Jahr $+0^{\prime\prime}845$.
\clearpage
%
\pdfbookmark[1]{Instrumente (Jahrbuch für 1822)}{de-instruments1822}
\clearpage
\fancyhead[L]{\small INSTRUMENTE.}
\hypertarget{native-429-part-lower}{}
\begin{center}{\Large INSTRUMENTE.}\end{center}
\begin{center}
Astronomisches Jahrbuch für 1822. Seite 235..241. Berlin 1819.
\end{center}

\par\indent Den Kometen habe ich zuerst am 2. Juli in Lauenburg beobachtet, an dem Abend, an dem ihn dort Leutnant \textsc{Zartmann} entdeckte. Ich habe diese Beobachtungen (durch Messung von Abständen zu Sternen mit Spiegelsextanten) jedoch nicht genau reduziert, da ich bald darauf erfuhr, dass der Komet etwa zur gleichen Zeit auch schon andernorts entdeckt und im Meridian beobachtet worden war. Nach meiner Rückkehr habe ich ihn hier bei seiner unteren Kulmination im Meridian beobachtet, zunächst bis zum 26. Juli am Kreis von \textsc{Repsold}. Dort wurden die Durchgänge an den feinen Fäden allerdings allmählich schwer zu beobachten, während die Zenitdistanzen noch mehr Genauigkeit zu erlauben. 
Inzwischen hatte ich das Mittagsfernrohr von \textsc{Reichenbach} (das bei beträchtlich größerer optischer Kraft etwas stärkere Fäden hat) zur Beobachtung bereit gemacht. Daher beobachtete ich die Rektaszensionen vom 27. Juli an mit diesem Instrument, während Herr Professor \textsc{Harding} die Zenitdistanz weiterhin am Kreis von \textsc{Repsold} einstellte. Seit dem 4. August habe ich den Kometen noch an mehreren Abenden (zuletzt am 21. August) im Mittagsfernrohr gesehen. Da die \SourceLeaf{430}Fadendurchgänge aber eher zu erahnen als wirklich zu beobachten waren, lasse ich sie lieber weg, weil sie kein Vertrauen verdienen. Sie bestätigen dennoch die anhaltend gute Übereinstimmung der Elemente von \textsc{Dircksen}.

\Needspace{18\baselineskip}
\begin{center}
\emph{Beobachtungen des Kometen.}
\end{center}

\begin{center}

\end{center}

\Needspace{13\baselineskip}
\par\indent Herr \textsc{Dircksen} hat aus diesen Beobachtungen und den ersten Beobachtungen von Herrn Professor \textsc{Struve} in Dorpat die folgenden parabolischen Elemente berechnet.

\begin{center}
%
\end{center}

\Needspace{17\baselineskip}
\par\indent Der Vergleich der obigen Beobachtungen mit diesen Elementen ergibt folgende Unterschiede:

\begin{center}
%
\end{center}

\Needspace{18\baselineskip}
\par\indent Der Vergleich einiger früherer auswärtiger Beobachtungen ergibt folgende Unterschiede:

\begin{center}
%
\end{center}

\par\indent Das sechsfüßige Mittagsfernrohr von \textsc{Reichenbach} ist nun seit Ende Juli täglich in Gebrauch. Eine kurze Nachricht über dieses Instrument wird Ihnen wohl willkommen sein. Das Objektiv von \textsc{Frauenhofer} hat 52 Pariser Linien Öffnungen. Die 4 Okulare vergrößern (nach meiner noch vorläufigen Schätzung) 80-, 100-, 140-, 200-fach. Ich verwende gewöhnlich das stärkste. Dabei ist freilich eine sorgfältige Einstellung nötig, damit man die Sterne nicht verfehlt, denn der Radius des Gesichtsfeldes beträgt nur $4\tfrac{1}{2}$ Minute. Es sind 7 senkrechte Fäden eingezogen, deren Zwischenräume Äquatorsterne innerhalb von $10^{\mathrm s}$ durchlaufen. An diese kurzen Intervalle gewöhnt man sich nach etwas Übung leicht. Man kann in der Zwischenzeit ohne Weiteres die Beobachtungen aufschreiben, das Okular verschieben \SourceLeaf{431}und früh genug fertig sein, um in aller Ruhe die beiden Schläge der Uhr abzuwarten, zwischen die der nächste Fadendurchgang fällt. Man muss nur daran gewöhnt sein, während dieser Handgriffe die Schläge der Uhr sicher weiterzuzählen, wenn man sie nicht von einem Gehilfen zählen lassen kann. Sobald man diese Fertigkeit erworben hat, ist es überaus angenehm, in kurzer Zeit eine größere Zahl von Bestimmungen zu erhalten. Meine eigene Erfahrung zeigt bereits, dass unter dieser Voraussetzung die größere Zahl und der kleinere Abstand der Fäden die Genauigkeit der einzelnen Beobachtungen nicht beeinträchtigen. Aus fast 300 beobachteten Fadendurchgängen von $\gamma$, $\alpha$ und $\beta$ im Adler finde ich für den wahrscheinlichen Fehler \emph{eines} Durchgangs $= 0^{\mathrm{s}}090$, noch etwas weniger als bei meinen Beobachtungen am Kreis von \textsc{Repsold}, wo die 5 Fäden zeitlich über $16^{\mathrm{s}}$ auseinanderliegen. — Das Fernrohr wird mit einem kleinen Kreis eingestellt, der seitlich am Rohr nahe dem Okular befestigt und in Viertelgrade eingeteilt ist. Auf ihm bewegt sich eine Alhidade mit einer Libelle. Der Nonius an dieser Alhidade zeigt einzelne Minuten an. Die Einrichtung ähnelt der am neuen Mittagsfernrohr in Greenwich. Sie bietet den großen Vorteil, dass die Einstellung bei umgelegtem Instrument ebenso leicht ist. Ist die Alhidade einmal eingestellt, kann man auch das Rohr schneller wieder in die richtige Lage bringen, falls es versehentlich ein wenig verrückt wird. Dagegen scheint die Einstellung, da sie \emph{zwei} Handgriffe erfordert, etwas mehr Zeit zu brauchen als bei der gewöhnlichen Einrichtung. Nachts kommt man auch nur schwer ohne einen Gehilfen aus. Herr \textsc{von Reichenbach} wird mir jedoch noch einen zweiten Kreis mit etwas veränderter Einrichtung liefern. Damit entfällt die letzte Unbequemlichkeit, und man gewinnt noch den Vorteil, dass man die beiden Kreise im Voraus auf zwei Sterne einstellen und sie so auch dann bequem beobachten kann, wenn sie sehr schnell aufeinanderfolgen. Ich teile Ihnen noch meine Beobachtungen der letzten Jupiteropposition mit. Dabei habe ich die Rektaszensionen am Mittagsfernrohr beobachtet, während Herr Professor \textsc{Harding} die Zenitdistanzen am Kreis von \textsc{Repsold} einstellte. Diese Beobachtungen können jedoch noch nicht als Maßstab für die mit dem Mittagsfernrohr erreichbare Genauigkeit dienen, weil die damals verwendete Uhr einige Unregelmäßigkeiten im Gang zeigte.

\begin{center}
\begin{tabular}{r|ccc|cc|cc}
1819 & \multicolumn{3}{c|}{Mittlere Zeit} & \multicolumn{2}{c|}{} & \multicolumn{2}{c}{} \\
\hline
Juli 30 & $12^{\mathrm{u}}$ & $31^{\mathrm{m}}$ & $46^{\mathrm{s}}4$ & $315^{\circ}\,42^{\prime}$ & $47^{\prime\prime}3$ & $-17^{\circ}\,47^{\prime}$ & $50^{\prime\prime}8$ \\
Aug.\ 1 & 12 & 22 & 52.5 & $27$ & 13.2 & $52$ & 34.8 \\
3 & 12 & 13 & 58.7 & $11$ & 41.1 & $57$ & 12.1 \\
4 & 12 & 9 & 31.7 & $3$ & 53.5 & $59$ & 35.9 \\
5 & 12 & 5 & 4.5 & $314\,56$ & 3.1 & $18\,1$ & 49.3 \\
13 & 11 & 29 & 29.1 & $313\,53$ & 50.7 & $19$ & 56.1 \\
\end{tabular}
\end{center}

\par\indent Im vorigen Herbst erhielt ich von Herrn \textsc{Repsold} eine neue, ganz ausgezeichnete Libelle, die unmittelbar auf das Fernrohr gesetzt wird. Der Vergleich der Beobachtungen in entgegengesetzten Lagen des Instruments ergibt den Winkel zwischen der nivellierten Linie und der Sichtlinie. Seitdem habe ich die Beobachtung von etwa 50 Zirkumpolarsternen zu einer meiner Hauptaufgaben gemacht und etwa 1200 Beobachtungen erhalten. Die Ergebnisse für die Polhöhe und die Deklinationen dieser Sterne werde ich bei anderer Gelegenheit bekannt geben. Zuvor müssen aber noch mehrere andere Prüfungen stattfinden. Zum einen werde ich die Teilung mithilfe eines besonderen Apparats, der jetzt an den Pfeilern angebracht ist, aufs Sorgfältigste prüfen. Zum anderen werde ich eine weitere Reihe von Beobachtungen vornehmen, die ich für unerlässlich halte, wenn die \emph{absoluten} Zenitdistanzen zuverlässig sein sollen. Vielfache Erfahrungen aus neuerer Zeit mit Sterndeklinationen und mit der Schiefe der Ekliptik haben gezeigt, dass wir \SourceLeaf{432}über die wahren absoluten Zenitdistanzen noch ganz im Ungewissen sind. Das eine Instrument gibt sie so an, das andere anders. Da wir die Wirkung der \emph{Schwerkraft} auf die Teile des Instruments nicht aufheben können, entstehen je nach Bauart des Instruments durch Biegung und dergleichen \emph{Fehler}, die mit der Zenitdistanz verschieden ausfallen und für die man die Form $a\sin z+b\cos z$ annehmen darf. Bei Instrumenten, die sich umwenden lassen und an denen jeder Stern in beiden Lagen beobachtet wird, ist der zweite Term $b\cos z$ unschädlich. Er verursacht lediglich einen Kollimationsfehler, der je nach Zenitdistanz unterschiedlich ausfällt. Auch bei einem gut ausgeführten Instrument wird ein solcher Term aber immer noch merklich sein. Anders verhält es sich mit dem ersten Term $a\sin z$. Er verfälscht alle Zenitdistanzen, die kleinen wenig, die größeren mehr. In dieser Hinsicht ist jedes Instrument ein Individuum. Zwar kann der Instrumentenbauer den Fehler stark vermindern, doch halte ich es für unmöglich, ihn mit Sicherheit ganz zu beseitigen. Es bleibt nur, ihn durch Beobachtungen zu bestimmen. Der Vergleich der Deklinationen südlicher Sterne, die Herr \textsc{Littrow} aus \textsc{Bessel}s Beobachtungen abgeleitet hat, mit denen von \textsc{Pond} zeigt mir, dass man die Differenz der Werte von $a$ bei den Kreisen von \textsc{Pond} und \textsc{Bessel} ungefähr $=3^{\prime\prime}$ setzen muss, um die Ergebnisse möglichst gut zur Übereinstimmung zu bringen. Wie groß die einzelnen Werte sind, bleibt unentschieden. Wüsste man \emph{gewiss}, dass der Mittelpunkt der Figur der Sonne einen Großkreis beschreibt und dass die Refraktion für Sonnen- und Sternlicht genau dieselbe ist, so dürfte man den Unterschied ganz oder größtenteils dem Kreis von \textsc{Pond} zuschreiben. Da diese Voraussetzungen jedoch unbewiesen sind, wäre der Schluss eine petitio principii. Ich bemerke nur noch, dass nach dem Vergleich meiner Beobachtungen mit denen von \textsc{Pond} der Wert von $a$ am Kreis von \textsc{Repsold} von dem am Kreis von \textsc{Pond} um $1^{\prime\prime}5$ abweicht, und zwar auf der dem Kreis von \textsc{Bessel} entgegengesetzten Seite. Dieser Kreis unterscheidet sich daher von dem von \textsc{Repsold} um $4^{\prime\prime}5$. Darüber braucht man sich keineswegs zu wundern. Nach mehreren Erfahrungen bewirkt am Kreis von \textsc{Repsold} ein Gewicht von 1 Lot, das man beim Objektiv auflegt, eine Biegung, die die Zenitdistanzen am Horizont um $1^{\prime\prime}$ vermindert. Die Gegengewichte, die \textsc{Repsold} und \textsc{Reichenbach} am Fernrohr angebracht haben, machen diese Biegung zwar sehr klein, bieten aber keine Gewähr, dass sie ganz aufgehoben ist. Das einzige Mittel, den Wert von $a$ zu erfahren, scheint mir eine hinreichend große Zahl von Beobachtungen mithilfe eines Quecksilberhorizonts zu sein. Ich habe bislang erst einige Male Beobachtungen dieser Art am Polarstern angestellt. Sie ergeben zwar im Mittel fast haarscharf $a=0$, doch müssten die Beobachtungen viel zahlreicher sein, damit ich mich dabei beruhigen könnte. Ich kann aber schon glauben, dass der Wert von $a$ am Kreis von \textsc{Repsold} fast $5^{\prime\prime}$ betragen könnte. Solche Beobachtungen haben übrigens, besonders bei einem großen Instrument, manche praktische Schwierigkeit.

\par\indent Von meinen Beobachtungen am Kreis von \textsc{Repsold} gebe ich hier noch die Rektaszensionen des Polarsterns an, die ich im vorigen Mai bestimmt habe. Der Dezimalbruch des Tages wird von der unteren Kulmination des Datum an gezählt. Der Vergleich ist mit \textsc{Bessel}s \emph{neuen} Tafeln vorgenommen\footnote{Die beiden kleinen Gleichungen bleiben jedoch unberücksichtigt.} (die Unterschiede der Beobachtungen im vorjährigen Jahrbuch bezogen sich auf \textsc{Bessel}s ältere Tafeln). Wegen der Spalte mit der Überschrift Gewicht verweise ich auf das vorjährige Jahrbuch (S. 214 [S. 415 dieses Bandes]).

\Needspace{22\baselineskip}
\SourceLeaf{433}
\begin{center}
\begin{tabular}{r|l|l|l}
1819  &  \shortstack{Scheinb.\\Rektasz.}  &  \shortstack{Verb. Diff. zu\\Bessels Tafeln}  &  Gewicht  \\
\hline
 &  $0^{\mathrm u}\,55^{\mathrm m}$  &   &   \\
Mai 1.\,0  &  $51^{\mathrm s}03$  &  $+0^{\mathrm s}07$  &  5.52  \\
2.75  &  51.27  &  $-$0.40  &  3.43  \\
3.25  &  52.39  &  $+$0.51  &  4.44  \\
6.00  &  52.97  &  $-$0.09  &  3.56  \\
7.25  &  54.33  &  $+$0.72  &  3.75  \\
\hline
 1819  &  \shortstack{Scheinb.\\Rektasz.}  &  \shortstack{Verb. Diff. zu\\Bessels Tafeln}  &  Gewicht  \\
\hline
  &  $0^{\mathrm u}\,55^{\mathrm m}$  &   &   \\
 Mai 8.25  &  $54^{\mathrm s}83$  &  $+0^{\mathrm s}76$  &  3.43  \\
 9.75  &  54.95  &  $+$0.17  &  3.00  \\
 10.75  &  53.29  &  $-$1.98  &  3.40  \\
 16.50  &  57.21  &  $-$1.06  &  3.00  \\
 21.25  &  60.96  &  $+$0.03  &  2.67  \\
\end{tabular}
\end{center}

Im Mittel wäre demnach die Korrektur nur $= -0^{\mathrm s}03$.

\par\indent Seit Kurzem ist nun auch der Meridiankreis von \textsc{Reichenbach} angekommen und kann bald aufgestellt werden. Zum Mittagsfernrohr bemerke ich noch, dass seine optische Kraft außerordentlich groß ist. Den kleinen Stern, der $5^{\prime}$ vom Pol entfernt ist, sehe ich in der Dämmerung, wenn noch keine Fadenbeleuchtung nötig ist. Das Umlegen geschieht in der Luft mit einem Apparat, den der hiesige Herr Inspektor \textsc{Rumpf} sehr schön ausgeführt hat. Ein Seil läuft oben über eine Rolle, von dort seitwärts zu einer zweiten Rolle und dann nach unten auf die Welle einer Winde mit Sperre und dergleichen, auf die es aufgewickelt ist. Damit hebt man das Instrument nur etwa 1 Zoll an. Darauf dreht man es frei schwebend um und lässt es in der entgegengesetzten Lage wieder ein. Nach Gebrauch wird die Rolle durch bloßes Ziehen an einer Schnur zur Seite geschoben, damit sie bei Zenitbeobachtungen nicht stört. Der ganze Vorgang dauert etwa 5--6 Minuten, sodass ich beim Umlegen während der Kulmination des Polarsterns von 7 Fäden nur einen verliere. Sobald ich den zweiten Einstellkreis erhalten habe, lässt sich der Vorgang leicht so schnell ausführen, dass gar kein Faden verloren geht. Beim Kreis von \textsc{Repsold} dauert das Umlegen immer über eine halbe Stunde. Beim Kreis von \textsc{Reichenbach} wird es auf andere Weise mit einer besonderen Maschine geschehen, und der Instrumentenbauer glaubt, dass jedes Mal 8 Minuten genügen werden.
\clearpage
%
\pdfbookmark[1]{Gauss an Bode (21. März 1820)}{de-bodemarch1820}
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-433-part-lower}{}
\begin{center}
{\Large GAUSS AN BODE.}

\rule{0.6\linewidth}{0.4pt}

Astronomisches Jahrbuch für 1823. Seite 160..161. Berlin 1820.
\end{center}

\hfill Göttingen, den 21. März 1820.

\begin{center}
\emph{Saturn.}
\end{center}

\begin{center}

\end{center}

\par\indent Die Beobachtungen der \textit{Ceres} habe ich noch nicht reduziert. Dazu ist noch zu bemerken, dass die Beobachtungen vom 17. Jan. an (einschließlich) mit \textsc{Bessels} neuer Tafel für die scheinbaren Rektaszensionen der \textsc{Maskelyn}schen Sterne reduziert sind.

{\rightskip=0pt plus 3em
\par\indent Über den Meridiankreis von \textsc{Reichenbach}, der seit dem 21. Februar täglich in Gebrauch ist, ein anderes Mal.\par}
\clearpage
%
\pdfbookmark[1]{Meridiankreis (5. Juni 1820)}{de-meridianjune1820}
\clearpage
\fancyhead[L]{\small MERIDIANKREIS.}
\hypertarget{native-434-part-lower}{}
\begin{center}
{\Large MERIDIANKREIS.}

\rule{0.6\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. Nr. 91. S. 905..912. 5. Juni 1820.

\rule{0.6\linewidth}{0.4pt}
\end{center}

Der neue Meridiankreis von \textsc{Reichenbach}, den unsere Sternwarte im vergangenen Jahr erhalten hat, ist zwar schon seit geraumer Zeit aufgestellt und in Gebrauch. Ehe wir öffentlich darüber berichten, meinten wir jedoch, erst eine beträchtliche Reihe von Erfahrungen abwarten zu müssen, um danach umso sicherer beurteilen zu können, was dieses Instrument von einer bisher noch nicht verwendeten Bauart leistet.

Das Instrument dient zugleich als Mittagsfernrohr und als Höhenmesser. Für den ersten Zweck hat es mit den besten einfachen Mittagsfernrohren alle Einrichtungen gemeinsam. Sie bedürfen daher keiner ausführlichen Beschreibung. Das Fernrohr hat eine Brennweite von 5 Pariser Fuß und eine Öffnung von 4 Pariser Zoll. Die vier Okulare vergrößern 68-, 86-, 120- und 170-fach. Hofrat \textsc{Gauss} benutzt fast ausschließlich das stärkste. Das Fadennetz musste hier erneuert werden, weil einige Fäden schlaff geworden waren. Es besteht jetzt aus sieben senkrechten und zwei waagerechten Spinnenfäden. Sterne am Äquator durchlaufen die Zwischenräume zwischen den senkrechten Fäden in $\cdot 14$ Sekunden. Die waagerechten Fäden sind nur $7^{\prime\prime}6$ voneinander entfernt.

Die Achse ist 33 Pariser Zoll lang und trägt auf der einen Seite zwei konzentrische Kreise, deren vom Fernrohr abgewandte Flächen fast in derselben Ebene liegen. Der äußere Kreis sitzt \textit{fest} auf der Achse und dreht sich daher mit dem Fernrohr. Er trägt die Teilung, die unmittelbar in Schritten von 3 \SourceLeaf{435}
Minuten ausgeführt ist. Der innere Kreis (Alhidadenkreis) könnte sich ohne eine am Pfeiler angebrachte Hemmung um die Achse drehen. Die Hemmung erlaubt nur eine kleine, feine Bewegung zum Einstellen der am Kreis befestigten Wasserwaage. Auf diesem Alhidadenkreis liegen die vier Indizes jeweils $45^{\circ}$ von der Senkrechten entfernt. Ihre Nonien unterteilen jeden Hauptabschnitt in 90 Teile, also in Schritte von 2 Sekunden. Kleinere Teile lassen sich noch abschätzen. Der Durchmesser der Kreise an der Ablesestelle beträgt 35 Pariser Zoll. Die beiden Kreise berühren sich nicht und sind doch nur durch einen kaum merklichen Zwischenraum getrennt. Die Fläche des geteilten Kreises ragt äußerst wenig über die des Alhidadenkreises hinaus, weshalb die Ablesemikroskope absichtlich etwas schräg stehen. Diese Einrichtungen hat das Instrument mit anderen von \textsc{Reichenbach} gemeinsam. Drei Ausgleichsvorrichtungen für das ganze Instrument, den Alhidadenkreis und das Fernrohr sollen den Druck der Zapfen auf die Lagerschalen und des Alhidadenkreises auf die Achse sowie die Biegung des Rohrs aufheben. Ein Ausschlag von einem Pariser Zoll entspricht an der Hängelibelle, mit der die Achse waagerecht eingestellt wird, $22^{\prime\prime}$, an der Hauptlibelle $17^{\prime\prime}6$. Letztere dient dazu, den Alhidadenkreis stets in unveränderter Lage zu halten oder sehr kleine Verschiebungen zu messen und in Rechnung zu stellen. (Hofrat \textsc{Gauss} berührt die Korrekturschraube gewöhnlich nur, wenn die Verstellung mehr als $2^{\prime\prime}$ beträgt, was selten vorkommt.)

Das Instrument lässt sich mithilfe einer sehr zweckmäßig eingerichteten Maschine leicht und sicher umlegen. Bei der Höhenmessung dient das Umlegen zunächst dazu, den Kollimationsfehler zu ermitteln und die gemessenen Zenitdistanzen in absolute umzuwandeln. Es kann jedoch bedenklich erscheinen, den Kollimationsfehler über längere Zeit und bei beträchtlichen Temperaturänderungen als völlig unveränderlich anzusehen. Wenn man das Instrument nicht sehr häufig umlegt, ist es daher vorteilhafter, die Beobachtungen auf den Pol statt auf den Zenit zu beziehen. Der Ort des Pols auf dem Kreis lässt sich anhand von Zirkumpolarsternen umso leichter bestimmen, als die optische Leistung des Fernrohrs bewundernswert groß ist. Es steht darin dem Fernrohr am Passageinstrument von \textsc{Reichenbach} (d. Anz. 1819 [S. 422 d. B.]) kaum nach, obwohl dieses bei größerer Brennweite auch eine etwas größere Öffnung hat. Ein etwa noch vorhandener kleiner Unterschied wird dadurch ausgeglichen, dass man den Meridiankreis vorher aufs Genaueste einstellen kann und so jedes Mal seine ganze Aufmerksamkeit nur auf einen sehr kleinen Teil des Gesichtsfelds richten muss. Unter den von Hofrat \textsc{Gauss} am Tag beobachteten Sternen sind viele von der vierten Größe. 1 Draconis \textsc{Hevelii} und $\omega$ Cephei \textsc{Hevelii}, die ebenfalls am Tag und um die Mittagszeit beobachtet wurden, sind sogar nur von der fünften Größe. Dank der Einrichtung des Fadennetzes sind die Tagesbeobachtungen so feiner Pünktchen, sobald diese überhaupt sichtbar sind, ebenso zuverlässig wie die Beobachtungen der helleren Sterne.

\Needspace{40\baselineskip}
Als Beispiel für die ausgezeichnete Übereinstimmung, die sich mit diesem Instrument erreichen lässt, geben wir hier die Ergebnisse aller Bestimmungen des Orts des Pols auf dem Instrument von der Eröffnung des Beobachtungsbuchs bis zum ersten Umlegen. Sie stammen aus sämtlichen unmittelbar nacheinander beobachteten entgegengesetzten Kulminationen von Zirkumpolarsternen. Die Übereinstimmung der Ergebnisse für ein und denselben Stern beweist, wie genau sich die Beobachtungen anstellen lassen und dass der Kollimationsfehler in dieser Zeit unverändert blieb. Die ebenso große Übereinstimmung der Ergebnisse für verschiedene Sterne beweist dagegen die ausgezeichnete Qualität der Teilung von \textsc{Reichenbach}, die angesichts der mäßigen Größe des Kreises umso mehr Bewunderung verdient.

\Needspace{29\baselineskip}
\SourceLeaf{436}
\begin{center}
\begin{tabular}{l|l|c|c}
1820 & Name der Sterne & Größe & Ort des Pols \\
\hline
Febr. 26 & $\alpha$ Cephei & 3 & $321^{\circ}\,29^{\prime}\,32^{\prime\prime}14$ \\
 & $\beta$ Cephei & 3 & $31.89$ \\
 & $\delta$ Draconis & 3 & $32.29$ \\
 & $\eta$ Cephei & 3.4 & $32.24$ \\
 & $\alpha$ Cephei & 3 & $31.16$ \\
 & $\beta$ Cephei & 3 & $31.65$ \\
27 & $\delta$ Draconis & 3 & $31.39$ \\
 & $\eta$ Cephei & 3.4 & $31.90$ \\
 & $\delta$ Draconis & 3 & $31.54$ \\
 & $\eta$ Cephei & 3.4 & $31.63$ \\
28 & $\gamma$ Cephei & 3 & $31.54$ \\
 & $\tau$ Cephei & 4 & $32.74$ \\
 & $\delta$ Cephei & 4 & $31.12$ \\
März 9 & $\delta$ Draconis & 3 & $31.18$ \\
 & $\beta$ Cephei & 3 & $32.18$ \\
 & $\tau$ Cephei & 4 & $31.42$ \\
 & $\iota$ Cephei & 4 & $31.52$ \\
10 & $\beta$ Cephei & 3 & $32.05$ \\
11 & 1 Dracon. Hev. & 5 & $31.97$ \\
18 & 1 Dracon. Hev. & 5 & $32.04$ \\
 & 3 Lacertae & 4 & $32.32$ \\
 & $\alpha$ Ursae maj. & 2 & $31.62$ \\
19 & $\alpha$ Ursae min. & 2 & $32.81$ \\
\end{tabular}
\end{center}

\par\indent Der Mittelwert beträgt $321^{\circ}\,29^{\prime}\,31^{\prime\prime}84$. Keine einzige dieser 23 Bestimmungen weicht um eine volle Sekunde von ihm ab.

\par\indent Soweit man die Beobachtungen an diesem Instrument auf den Pol statt auf den Zenit bezieht, ist die genaueste Kenntnis der Polhöhe im Grunde von untergeordneter Bedeutung. Wo es auf eine einzelne Sekunde oder gar auf Teile von Sekunden ankommt, ist größte Vorsicht geboten. Da man auf Dauer keine \textit{so große} Konstanz des Kollimationsfehlers erwarten kann, wie sie die obige Übersicht zeigt, empfiehlt es sich für die genaueste Bestimmung der Polhöhe, nur Beobachtungen zu verbinden, die unmittelbar vor und unmittelbar nach dem Umlegen gemacht wurden. Hofrat \textsc{Gauss} wagt es daher nicht, seine bisherigen Beobachtungen für \textit{diese} Bestimmung zu verwenden. Nach dem ersten Umlegen herrschte ziemlich lange ungünstiges Wetter, und beim zweiten am 13. April ließ eine zufällige kleine Störung des Fadennetzes die \textit{vollständige} Gleichheit des Kollimationsfehlers etwas zweifelhaft erscheinen. Die Ergebnisse dieser Beobachtungen liegen im Übrigen sehr nahe beieinander und ebenso nahe an einem Ergebnis, das auf einem anderen Weg gewonnen wurde und das wir gleich anführen wollen. Verbindet man nämlich den Ort des Pols im ersten Zeitraum mit dem im zweiten ($38^{\circ}\,25^{\prime}\,53^{\prime\prime}\!54$), so erhält man die Polhöhe $51^{\circ}\,31^{\prime}\,49^{\prime\prime}\!15$. Verbindet man die 13 Zirkumpolarsternbeobachtungen unmittelbar vor dem zweiten Umlegen mit den unmittelbar danach beobachteten entgegengesetzten Kulminationen derselben Sterne, so erhält man $51^{\circ}\,31^{\prime}\,47^{\prime\prime}\!86$.

Seit einigen Jahren hat bekanntlich ein Umstand die Aufmerksamkeit der Astronomen in hohem Maße auf sich gezogen. Obwohl es dabei nur um ein paar Sekunden geht, ist er sowohl für die Beobachtungskunst als auch für die vielfältigen astronomischen Ergebnisse von größter Bedeutung. Wir meinen die kleinen Unterschiede, die bei der Bestimmung von Sterndeklinationen, der Schiefe der Ekliptik und von Polhöhen mit verschiedenen, im Übrigen aber ganz ausgezeichneten Instrumenten aufgetreten sind. Ohne Zweifel gehen diese Unterschiede auf die \emph{Einwirkung der Schwerkraft} auf die verschiedenen Teile jedes Instruments zurück, auch wenn sich bis \SourceLeaf{437}
jetzt weder die Art der Einwirkung vollständig und mit Sicherheit nachweisen noch mit Bestimmtheit beurteilen lässt, welches Instrument das richtige und welches das unrichtige Ergebnis geliefert hat. Wie stark sich Metalle biegen, wissen wir im Grunde noch sehr wenig. Es scheint uns zu gewagt, bei irgendeinem Instrument, wie es auch gebaut sein mag, einen merklichen Einfluss der Schwerkraft auf seine Teile und damit auf die Beobachtungen für ausgeschlossen zu halten, ohne eine solche Behauptung durch hinreichende andere Belege zu begründen. Beim hiesigen Meridiankreis hat der große Instrumentenbauer zwar alles getan, um die Biegung des Fernrohrs durch eine ausgeklügelte Ausgleichsvorrichtung aufzuheben. Man könnte aber immer noch zweifeln, ob dadurch jede Flexion beseitigt oder in ihren Wirkungen völlig unmerklich geworden ist. Das einzige direkte Mittel zur Prüfung scheint darin zu bestehen, unmittelbare Beobachtungen eines Himmelskörpers mit Beobachtungen seines in einem künstlichen Horizont gesehenen Bildes zu verbinden. Solche Beobachtungen müssen selbstverständlich oft wiederholt werden, um diese heikle Frage zu klären. Hofrat \textsc{Gauss} hat mit solchen Beobachtungen bereits begonnen, indem er den Polarstern im Spiegel einer Wasseroberfläche beobachtete. Den glänzendsten Beweis für die erstaunliche optische Leistung des Fernrohrs liefert wohl der Umstand, dass sich auch die obere, am Tag eintretende Kulmination auf diese Weise recht gut beobachten ließ. Das Ergebnis der ersten \textit{vollständigen} Beobachtung dieser Art war folgendes:

\Needspace{22\baselineskip}
{\rightskip=0pt plus 3em \textit{Zenitdistanz des Polarsterns} (frei von Strahlenbrechung, aber einschließlich des Kulminationsfehlers)\par}

\begin{center}
1820 Mai 13.
\end{center}

\begin{center}
\begin{tabular}{l c l}
Untere Kulmination, direkt & . . . . . . . . . . & $319^{\circ}\,50^{\prime}\,20^{\prime\prime}\!73$ \\
Untere Kulmination, reflektiert & . . . . . . . . . & $220\ \ 5\ \ 3.94$ \\
Obere Kulmination, direkt & . . . . . . . . . . & $323\ \ 8\ 41.51$ \\
Obere Kulmination, reflektiert & . . . . . . . . . & $216\ 46\ 44.31$ \\
\end{tabular}
\end{center}

\begin{center}
Hieraus folgt die \textit{wahre} Zenitdistanz
\end{center}

\begin{center}
\begin{tabular}{l c l}
in der unteren Kulmination & . . . . . . . . . . & $40\ \ 7\ 21.60$ \\
in der oberen Kulmination & . . . . . . . . . . & $36\ 49\ \ 1.40$ \\
\end{tabular}
\end{center}

\noindent und daraus ergibt sich bei einer Änderung der Deklination in 12 Stunden von $-0^{\prime\prime}10$ die Polhöhe $51^{\circ}\,31^{\prime}\,48^{\prime\prime}\!45$ am Standort des Wassergefäßes oder $51^{\circ}\,31^{\prime}\,48^{\prime\prime}\!40$ für den Mittelpunkt des Kreises.

\par\indent Da diese Bestimmung fast genau zwischen den beiden oben angeführten liegt, ist es bereits sehr wahrscheinlich, dass die Wirkung der Schwerkraft auf die Beobachtungen mit diesem Instrument entweder völlig unmerklich oder doch äußerst gering sein muss. Die Deklination des Polarsterns aus den obigen Beobachtungen ist um $0^{\prime\prime}42$ kleiner als nach \textsc{Bessels} Tafeln (sämtliche bisherigen Beobachtungen von Hofrat \textsc{Gauss} ergeben für diese Korrektur $=
-0^{\prime\prime}67$).

\Needspace{17\baselineskip}
Um auch ein Beispiel dafür zu geben, was das Instrument als Mittagsfernrohr leistet, führen wir hier einige Beobachtungen des Mars an, die Hofrat \textsc{Gauss} um die Zeit der Quadratur dieses Planeten gemacht hat.

\begin{center}
\begin{tabular}{l|c|c|c}
1820 & Mittlere Zeit & \shortstack{Rektasz. des\\1. Randes} & \shortstack{Dekl. des\\Mittelpunkts} \\
\hline
März 29 & $7^{\mathrm u}\,10^{\mathrm m}\,16^{\mathrm s}3$ & $114^{\circ}\,37^{\prime}\,49^{\prime\prime}3$ & $24^{\circ}\,16^{\prime}\,47^{\prime\prime}3$ N. \\
30 & $7\,7\,40.7$ & $114\,57\,57.7$ & $24\,12\,7.1$ \\
31 & $7\,5\,6.8$ & $115\,18\,30.1$ & $24\,7\,18.1$ \\
April 5 & $6\,52\,37.3$ & $117\,6\,19.9$ & $23\,42\,5.4$ \\
10 & $6\,40\,40.4$ & $119\,2\,17.5$ & $23\,14\,30.6$ \\
11 & $6\,38\,20\,3$ & $119\,26\,18.3$ & $23\,8\,41.0$ \\
12 & $6\,36\,1.6$ & $119\,50\,41.5$ & $23\,2\,48.0$ \\
13 & $6\,33\,43.7$ & $120\,15\,15.0$ & $22\,56\,44.8$ \\
26 & $6\,5\,16.8$ & $125\,56\,10.0$ & $21\,29\,12.8$ \\
\end{tabular}
\end{center}

\Needspace{18\baselineskip}
\SourceLeaf{438}
Herr von \textsc{Staudt} verglich diese Beobachtungen mit den Marstafeln von Herrn von \textsc{Lindenau}. Er widmet sich derzeit bei uns mit ausgezeichnetem Eifer und Erfolg dem Studium der mathematischen und astronomischen Wissenschaften. Es ergaben sich folgende

\begin{center}
Unterschiede

\begin{tabular}{ll|r|r}
 & & Rektasz. & Dekl. \\
\hline
März & 29 & $-0^{\prime\prime}7$ & $+5^{\prime\prime}1$ \\
 & 30 & $-0.5$ & $+3.9$ \\
 & 31 & $-2.1$ & $+6.1$ \\
April & 5 & $-1.3$ & $+3.9$ \\
 & 10 & $-4.9$ & $+2.9$ \\
 & 11 & $-1.9$ & $+3.6$ \\
 & 12 & $-4.8$ & $+1.9$ \\
 & 13 & $-1.8$ & $+4.2$ \\
 & 26 & $-1.5$ & $+1.5$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Gauss an Bode (3. September 1820)}{de-bodeseptember1820}
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-438-part-lower}{}
\begin{center}
{\large GAUSS AN BODE.}

Astronomisches Jahrbuch für 1823, S. 228..230. Berlin 1820.
\end{center}

\hfill Göttingen, den 3. September 1820.

\par\indent Wie gewünscht übersende ich Ihnen hier die Ephemeride für den Lauf der \emph{Pallas} während ihrer Sichtbarkeit im Jahr 1821. Sie wurde diesmal von Herrn \textsc{von Staudt} berechnet, einem jungen Mann von ausgezeichnetem Talent, der sich hier dem Studium der Mathematik und Astronomie widmet. Die Berechnung ist erst heute fertig geworden, und Sie wollten sie so bald wie möglich erhalten. Deshalb kann ich die noch nicht abgeschlossene genaue Vorausberechnung der Opposition vom 19. Mai 1821 nicht beifügen. Sonst könnte ich die Sendung erst einen Posttag später abschicken.

Den Meridiankreis von \textsc{Reichenbach} habe ich in unseren gelehrten Anzeigen ausführlich beschrieben. Es wird daher nicht nötig sein, hier etwas davon zu wiederholen. Ich habe seit dem 21. Februar wohl etwa 1200 Beobachtungen damit gemacht, von denen bisher allerdings erst ein Teil vollständig reduziert ist. Diesmal teile ich Ihnen die bis zum 15. Juli beobachteten Sonnendeklinationen mit (von den gleichzeitig am Mittagsfernrohr beobachteten Rektaszensionen ist erst ein Teil reduziert). Der Ort des Pols auf dem Instrument ist dabei bereits anhand sämtlicher dafür geeigneter Beobachtungen so genau wie möglich bestimmt. Die Beobachtungen sind um die Refraktion nach \textsc{Bessels} Tafel und auch um die Parallaxe bereinigt. Für die mittlere Horizontalparallaxe wurde $=8^{\prime\prime}60$ angesetzt. Die Flexion blieb jedoch unberücksichtigt. Nach meinen bisherigen Versuchen scheint sie fast ganz unmerklich zu sein. Sollte sie aber doch vielleicht \emph{einige Zehntel einer Sekunde} betragen, so lässt sich diese Größe erst durch eine lange Reihe von Beobachtungen ermitteln.

\Needspace{17\baselineskip}
\SourceLeaf{439}
\begin{center}
\emph{Beobachtete Deklinationen der Sonne} 1820.

O oberer Rand \quad U unterer Rand
\end{center}

\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{Südlich} \\
Febr. & 22 & $10^{\circ}$ & $12^{\prime}$ & $36^{\prime\prime}5$ & O \\
 & 27 & $8$ & $54$ & $23.0$ & U \\
 & 28 & $7$ & $59$ & $29.9$ & O \\
 & 29 & $8$ & $9$ & $11.3$ & U \\
März & 5 & $6$ & $14$ & $26.5$ & U \\
 & 11 & $3$ & $53$ & $5.3$ & U \\
 & 14 & $2$ & $11$ & $0.0$ & O \\
 & 19 & $0$ & $44$ & $37.2$ & U \\
\multicolumn{6}{c}{Nördlich} \\
April & 3 & $5$ & $38$ & $52.1$ & O \\
 & 4 & $6$ & $1$ & $48.2$ & O \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}
\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{Nördlich} \\
April & 12 & $9^{\circ}$ & $0^{\prime}$ & $52^{\prime\prime}2$ & O \\
 & 13 & $8$ & $50$ & $43.1$ & U \\
 & 16 & $9$ & $55$ & $14.7$ & U \\
 & 18 & $11$ & $9$ & $15.3$ & O \\
 & 21 & $12$ & $11$ & $13.2$ & O \\
 & 22 & $11$ & $59$ & $26.2$ & U \\
 & 23 & $12$ & $19$ & $29.7$ & O \\
 & 24 & $13$ & $11$ & $9.9$ & O \\
 & 26 & $13$ & $50$ & $10.3$ & O \\
 & 27 & $13$ & $37$ & $30.7$ & U \\
Mai & 6 & $16$ & $19$ & $13.5$ & U \\
\end{tabular}
\end{center}

\Needspace{15\baselineskip}
\begin{center}
\begin{tabular}{ll|r r r l}
\multicolumn{6}{c}{Nördlich} \\
Mai & 11 & $18^{\circ}$ & $11^{\prime}$ & $25^{\prime\prime}9$ & O \\
 & 19 & $20$ & $4$ & $23.5$ & O \\
 & 27 & $21$ & $4$ & $11.3$ & U \\
 & 31 & $21$ & $41$ & $11.8$ & U \\
Juni & 6 & $22$ & $25$ & $19.1$ & U \\
 & 20 & $23$ & $43$ & $27.5$ & O \\
 & 25 & $23$ & $50$ & $30.6$ & O \\
 & 27 & $23$ & $4$ & $58.1$ & U \\
Juli & 11 & $22$ & $23$ & $0.0$ & O \\
 & 12 & $22$ & $14$ & $51.1$ & O \\
 & 15 & $21$ & $16$ & $29.3$ & U \\
\end{tabular}
\end{center}

Ich teile Ihnen noch die Ergebnisse meiner Beobachtungen von 20 Zenitsternen mit, das heißt die auf den Anfang von 1820 reduzierten mittleren Zenitdistanzen. Für die Reduktion wurden dieselben Elemente verwendet, die \textsc{Bessels} Tafeln für den Polarstern zugrunde liegen. Es sind dieselben Sterne, die Professor \textsc{Schumacher} mit dem Zenitsektor von \textsc{Ramsden} 1819 in Lauenburg und in diesem Jahr in Skagen beobachtet hat. Aus diesen Beobachtungen wird die Krümmung der verschiedenen Abschnitte des Meridianbogens von Skagen bis Göttingen abgeleitet werden. Ich kann diese Krümmungen noch nicht angeben, da mir die \emph{Endergebnisse} der Beobachtungen von \textsc{Schumacher} noch nicht bekannt sind. Ich bemerke nur noch, dass ich jeden Stern \emph{mindestens} dreimal in der einen und dreimal in der anderen Lage des Kreises beobachtet habe. Bei der Reduktion auf den Anfang von 1820 wurde die Eigenbewegung der Sterne nicht berücksichtigt. Sie lässt sich aber mit größter Genauigkeit aus dem Vergleich meiner Bestimmungen mit denen von \textsc{Brandley} ableiten. Dabei ist die Polhöhe der hiesigen Sternwarte mit $=51^{\circ}\,31^{\prime}\,48^{\prime\prime}7$ anzusetzen. Das Mittel meiner Beobachtungszeiten fällt in die ersten Augusttage.

\Needspace{27\baselineskip}
\begin{center}
\begin{tabular}{l|l|l}
Sterne. & M. Z. D. 1820. & Kollimationsfehler \\
\hline
$\eta$ Cephei & $9^{\circ}\,36^{\prime}\,44^{\prime\prime}28$ N. & $2^{\prime}\,15^{\prime\prime}50$ \\
\emph{Piazzi XX.} 222. & $8\;\;17\;\;7.34$ & $16.65$ \\
$\iota$ Draconis & $8\;\;4\;\;11.09$ & $16.78$ \\
47 Draconis & $7\;\;38\;\;26.35$ & $17.19$ \\
Cephei 2 Hev. & $6\;\;50\;\;16.06$ & $16.96$ \\
48 Draconis & $6\;\;2\;\;55.95$ & $17.36$ \\
53 Draconis & $5\;\;1\;\;32.34$ & $17.06$ \\
33 Cygni & $4\;\;29\;\;25.71$ & $18.35$ \\
49 Draconis & $3\;\;52\;\;25.79$ & $17.18$ \\
46 Draconis & $3\;\;49\;\;49.51$ & $16.62$ \\
\emph{Piazzi XX.} 391. & $2\;\;17\;\;59.29$ & $17.64$ \\
51 Draconis & $1\;\;35\;\;38.56$ & $16.96$ \\
$\kappa$ Cygni & $1\;\;30\;\;37.18$ & $17.20$ \\
\emph{Piazzi XXI.} 32. & $1\;\;18\;\;6.93$ & $16.27$ \\
20 Cygni & $1\;\;0\;\;18.21$ & $17.54$ \\
$\iota$ Cygni & $0\;\;10\;\;46.28$ S. & $17.06$ \\
$c^{\prime}$ Cygni Praec. & $1\;\;25\;\;6.27$ & $18.03$ \\
$c^{\prime}$ Cygni Sequ. & $1\;\;25\;\;33.33$ & $16.37$ \\
$\theta$ Cygni & $1\;\;43\;\;15.97$ & $17.79$ \\
$\omega^{\prime}$ Cygni & $2\;\;44\;\;22.59$ & $17.71$ \\
\multicolumn{2}{r|}{Mittlerer Kollimationsfehler . .} & $2^{\prime}\,17^{\prime\prime}22$ \\
\end{tabular}
\end{center}

Sie sehen, dass die Bestimmung des Kollimationsfehlers nur bei zwei Sternen um mehr als $1^{\prime\prime}$ vom Mittelwert abweicht.
\clearpage
%
\pdfbookmark[1]{Instrumente (20. November 1820)}{de-instrumentsnov1820}
\clearpage
\fancyhead[L]{\small INSTRUMENTE.}
\SourceLeaf{440}
\begin{center}
{\large INSTRUMENTE.}
\end{center}

\begin{center}
\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. Nr. 187. S. 1865..1866. 20. November 1820.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Seine Königliche Hoheit, der Herzog von \textsc{Clarence}, hat der Universität ein Zeichen seines gnädigen Gedenkens gegeben, indem er der Bibliothek eine kostbare Sammlung von Seekarten auf 182 Blättern schenkte. Es sind die Karten, die das Hydrographical Office in London herausgibt und mit seinem Stempel versieht. Sie kommen nicht in den Buchhandel und sind ausschließlich für die Königliche Marine bestimmt. Die Sammlung umfasst die europäischen Gewässer ebenso wie den größten Teil der Küsten Afrikas, Amerikas, Ost- und Westindiens. Viele davon kennt der Herzog, selbst Seemann, aus eigener Anschauung. Damit dürften ihr Wert und unser Dank hinreichend zum Ausdruck kommen, denn ein Verzeichnis der einzelnen Karten würde dem Zweck dieser Blätter nicht entsprechen.

Auch Seine Königliche Hoheit, der Herzog von \textsc{Sussex}, hat der Universität mit zwei Geschenken an die Sternwarte ein Zeichen seines huldvollen Gedenkens gegeben. Es handelt sich um eine von \textsc{Hardy} in London gefertigte Tertienuhr von besonderer Bauart und besonders schöner Ausführung und um einen Apparat, den man ein umgekehrtes Pendel nennen könnte und der zeigt, wie sich eine einfallsreiche Idee praktisch nutzen lässt. Das gewöhnliche Pendel ist oben befestigt und \emph{hängt} an der Feder. Dieses ist unten befestigt und \emph{steht} auf der verhältnismäßig kräftigen Feder. Die Pendelstange ist ein 5 Zoll langer Zylinder, auf dessen oberes Ende ein kleines kugelförmiges Gewicht aufgeschraubt ist. Oben läuft die Stange in eine feine Spitze aus, die sich über einem einen Zoll großen, in 20 Teile unterteilten Gradbogen bewegt. Jeder Teil entspricht demnach eigentlich etwas mehr als 34 Minuten. Die Versuche an der Sternwarte haben jedoch ergeben, dass schon eine Neigung des Apparats um 57 Sekunden einen Ausschlag um einen Teil bewirkt. Das Pendel ist also ebenso empfindlich wie ein gewöhnliches von 15 Fuß Länge. Da man das Kügelchen höher oder tiefer schrauben kann, lässt es sich bei Bedarf leicht so abgleichen, dass ein Ausschlag um einen Teil genau einer Minute entspricht. Daraus sieht man, dass der Apparat, mit den nötigen Korrekturschrauben versehen und mit der gebotenen Vorsicht angewandt, in manchen Fällen mit Vorteil an die Stelle einer Libelle oder eines Lots treten kann.

\clearpage
%
\pdfbookmark[1]{Komet (10. Februar 1821)}{de-cometfeb1821}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-440-part-lower}{}
\begin{center}
{\large KOMET.}
\end{center}

\begin{center}
\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. Nr. 23. S. 217. 10. Februar 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Der Komet, den Herr \textsc{Nicolet} am 21. Januar dieses Jahres in Paris entdeckt hatte, wurde am 30. Januar von Hofrat \textsc{Gauss} an unserer Sternwarte aufgefunden und beobachtet. Um $7^{\mathrm{u}}\,34^{\mathrm{m}}\,32^{\mathrm{s}}$ mittlerer Zeit hatte er folgende Koordinaten.

\begin{center}
\begin{tabular}{ll}
Rektaszension . . . . . . . . & $359^{\circ}\;27^{\prime}\;7^{\prime\prime}$ \\
Nördliche Deklination . . . . . . & $16\quad4\quad36$ \\
\end{tabular}
\end{center}

Dieser Komet ist mit bloßem Auge unsichtbar, aber schon im Kometensucher gut zu erkennen. Dort zeigt sich auch der einige Grad lange Schweif. Von einem abgegrenzten Kern ist keine Spur zu sehen.
\clearpage
%
\pdfbookmark[1]{[Heller Fleck im Mond] (22. März 1821)}{de-moonmarch1821}
\clearpage
\fancyhead[L]{\small HELLER FLECK IM MOND.}
\SourceLeaf{441}
\begin{center}
{\large [HELLER FLECK IM MOND.]}
\end{center}

\begin{center}
\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. Nr. 46. S. 449..452. 22. März 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Über eine Erscheinung, die Dr. \textsc{Olbers} am 5. Februar dieses Jahres auf dem dunklen Teil der Mondoberfläche beobachtet hat, teilen wir hier einen Auszug aus seinem Brief vom 27. Februar an Hofrat \textsc{Gauss} mit. Das tun wir umso lieber, als die überaus einfallsreichen Vermutungen, die dieser geniale Astronom über das an sich schon ebenso seltene wie bemerkenswerte Phänomen anfügt, die größte Aufmerksamkeit verdienen und zu einer ganz neuen und fruchtbaren Sichtweise führen.

Am 5. Februar (schreibt Dr. \textsc{Olbers}) habe ich die Erscheinung auf dem Mond gesehen, die man einen Mondvulkan genannt hat. Was ich darüber sogleich in mein Tagebuch geschrieben habe, lautet wörtlich wie folgt. `Am Fünften war es sehr klar, aber es gab schon Mondschein. Auf dem dunklen Teil des Mondes habe ich das Phänomen, das man für einen brennenden Vulkan auf dem Mond gehalten hat, noch nie so deutlich und auffällig gesehen wie an diesem Abend. Wie gewöhnlich schien es sich im Aristarch zu befinden. Es war klein, aber ganz \emph{auffallend} heller als der übrige, von der Sonne nicht beleuchtete Teil des Mondes. Es sah ganz wie ein Stern aus, und zwar genau wie ein Fixstern dritter Größe nordöstlich vom Mond.'

Da es am 6. Februar bedeckt war, hat Dr. \textsc{Olbers} nicht weiter nach dieser Erscheinung Ausschau gehalten. Bald darauf meldeten jedoch englische Zeitungen, Kapitän \textsc{Kater} habe der Royal Society in London am 7. Februar von einem Vulkan berichtet, den er auf dem Mond gesehen habe. Durch fortgesetzte Beobachtungen habe er sich tatsächlich davon überzeugt, dass der Vulkan gerade ausbreche.

Es scheint also (fährt Dr. \textsc{Olbers} fort), dass Herr \textsc{Kater} dieselbe Erscheinung gesehen hat, die auch mir am 5. Februar auffiel, sie aber weiter verfolgt hat. Ich weiß zwar nicht, was ihn davon überzeugt hat, dass es wirklich ein brennender Vulkan war. Doch nach allem, was wir über die Beschaffenheit des Mondes und seine so zweifelhafte Atmosphäre wissen, scheint ein brennender Vulkan fast unmöglich. `Vielmehr glaube ich, dass sich die Erde tatsächlich in der ebenen, merklich glatten, beinahe wie poliert wirkenden Seitenwand einer großen, zum Aristarch gehörenden Felsklippe gespiegelt hat.' Das so gespiegelte Bild eines Teils der Erde musste sehr viel heller sein als alles Übrige, was allein von der Erde beleuchtet wurde. Denn dieses streut das Erdlicht in alle Richtungen, während jenes es nur in \emph{eine} Richtung zurückwirft. Selbst wenn jene unvollkommene Spiegelung nur ein Zehntel des Erdlichts zurückwarf (da unsere wirklichen Spiegel etwa die Hälfte des auf sie fallenden Lichts zurückwerfen) und die Seitenwand nur $2^{\prime\prime}$ im Durchmesser hatte, konnte sie doch so hell wie ein Stern sechster Größe erscheinen. --- Mit dieser Vorstellung lässt sich \emph{erstens} erklären, warum wir die vulkanartigen Erscheinungen immer nur an bestimmten Stellen des Mondes sehen. \emph{Zweitens} lässt sich erklären, warum wir sie nur selten und nicht in jeder Lunation zu Gesicht bekommen. Die Libration muss nämlich bis auf etwa $2^{\circ}$ dieselbe sein. --- Dass es solche Seitenwände von Mondklippen geben kann, die das Licht mehr oder weniger wie ein Spiegel zurückwerfen, lässt sich wohl kaum bezweifeln. Auf der Erde mag es große Gletscherflächen geben, die ebenfalls als unvollkommene Spiegel Licht zurückwerfen können. Ich führe das nur als Analogie an, denn Gletscher auf dem Mond sind ebenso
\SourceLeaf{442}%
unwahrscheinlich wie brennende Vulkane. Doch es scheint durchaus vorstellbar, dass unter den Gebirgen, die sich wahrscheinlich auch auf dem Mond nach Kristallisationsgesetzen gebildet haben, einzelne ebene, glatte, beinahe wie poliert wirkende Seitenflächen haben. Vielleicht gibt es davon viele auf dem Mond, aber sie dürften selten gerade so liegen, dass sie uns bei einer bestimmten Libration genau das Bild der Erde zurückspiegeln können. Auch die Sonne scheint sich zuweilen in ähnlichen Klippenwänden auf dem Mond zu spiegeln. Noch vor etwa 8 Wochen sah ich im Mare Imbrium jenseits der Lichtgrenze zwei von der Sonne beschienene Berggipfel. Sie waren so ungewöhnlich hell, funkelnd und dem Sirius ähnlich, dass ich es für unmöglich hielt, hier bloß nach den gewöhnlichen Streuungsgesetzen zurückgeworfenes Sonnenlicht anzunehmen. Ich kann nicht mit Sicherheit sagen, ob einer dieser Berge vielleicht der ebenfalls im Mare Imbrium gelegene Lahire (nach \textsc{Schröter}) war, an dem \textsc{Schröter} ganz ähnliche Erscheinungen beobachtet hat.

In einem späteren Brief bemerkt Dr. \textsc{Olbers} noch, dass sich diese Hypothese über die Ursache des Phänomens leicht prüfen lassen werde. Falls sie die wahre Erklärung liefere, müsse bei derselben Libration immer wieder dieselbe Erscheinung auftreten. Felswände, die ein Bild der Erde oder der Sonne mehr oder weniger unvollkommen zurückspiegeln können, seien auf dem Mond umso eher vorstellbar, da dort die äußere Oberfläche der Gebirge und Klippen wahrscheinlich nicht wie auf der Erde durch atmosphärische Einwirkung verwittere. Die spiegelnde Klippenwand brauche auch nicht ganz eben zu sein, sofern nur die spiegelnden Teile in parallelen Ebenen liegen, wie es bei Bergen, die sich nach Kristallisationsgesetzen gebildet haben, leicht der Fall sein könne. Dr. \textsc{Olbers} erinnert hier an unsere Basaltberge. Deren einzelne große Kristalle könnten zusammen für ein entferntes Auge noch sehr wohl ein unvollkommenes Sonnenbild zurückspiegeln, wenn ihre Oberflächen nicht längst durch Luft, Dünste, Regen usw. ihre wahrscheinlich ursprünglich vorhandene Politur und Glätte verloren hätten.

\Needspace{7\baselineskip}Am 6. März, als die Nachtseite des Mondes ausgezeichnet zu sehen war, konnte Dr. \textsc{Olbers} mit seinem Fernrohr von \textsc{Dollond} alle Flecken sehr deutlich erkennen, etwa Grimaldi, Copernicus, Kepler, Maeilius, Menelaus usw. Aristarch hob sich wieder von allen anderen ab, anscheinend sogar \emph{mehr als gewöhnlich}. Doch so \emph{hell} und so \emph{fixsternähnlich} wie am 5. Februar fand ihn Dr. \textsc{Olbers} diesmal nicht.
\clearpage
%
\pdfbookmark[1]{Komet (17. Mai 1821)}{de-cometmay1821}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-442-part-lower}{}
\begin{center}
{\large KOMET.}

\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. Nr. 78. S. 769..771. 17. Mai 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Wir haben bisher damit gezögert, sämtliche Beobachtungen des diesjährigen Kometen mitzuteilen, die an unserer Sternwarte gemacht wurden. Wir hofften nämlich, dass sich die darauf beruhenden Ergebnisse durch viel spätere Beobachtungen von anderen Orten noch verbessern ließen. Da sich diese Hoffnung nicht erfüllt hat, teilen wir nun hier sämtliche hiesigen Beobachtungen mit.

\Needspace{14\baselineskip}
\SourceLeaf{443}
\begin{center}

\end{center}

\Needspace{14\baselineskip}
Herr von \textsc{Staudt}, von dessen hervorragendem Geschick im astronomischen Rechnen wir schon öfter Beispiele mitgeteilt haben, stützt auf diese Beobachtungen die folgenden \emph{parabolischen Elemente}.

\begin{center}
\small
%
\end{center}

\Needspace{17\baselineskip}
Diese Elemente geben sämtliche uns bekannt gewordenen Beobachtungen so gut wieder, dass keine weitere Verbesserung und noch weniger eine Bestimmung der Elliptizität möglich ist, solange keine viel späteren guten Beobachtungen von anderen Orten bekannt werden. Aus Platzgründen können wir hier nur den Vergleich der Elemente mit den hiesigen Beobachtungen beifügen.

\begin{center}
%
\end{center}

\Needspace{11\baselineskip}
Dieser Komet unterscheidet sich von anderen durch seine starke Annäherung an die Sonne und musste daher um die Zeit des Perihels eine sehr große Helligkeit erreichen. Unter der Annahme, dass das Licht des Kometen geborgtes Sonnenlicht ist, ergab die Rechnung von Herrn \textsc{von Staudt} die folgenden Helligkeitswerte.

\begin{center}
%
\end{center}

Die Zahlen ab dem 18. März gelten für die Kulminationszeit in Göttingen. In den ersten Märztagen war der Komet sehr leicht mit bloßem Auge zu sehen und war fast so hell wie ein Stern dritter Größe. Deshalb bestand große Hoffnung, dass sich der Komet zur Zeit seiner größten Helligkeit trotz seiner Stellung nahe der Sonne tagsüber mit lichtstarken Instrumenten im Meridian beobachten ließe. An unserer Sternwarte ließ der bedeckte Himmel jedoch vom 19. bis zum 23. März keinen Versuch zu. Am 18. und am 24. dagegen, als der Himmel um die
\SourceLeaf{444}%
Kulminationszeit des Kometen klar war, ließ sich keine Spur des Kometen erkennen, obwohl seine Position genau vorausberechnet worden war. Nach den Nachrichten, die Hofrat \textsc{Gauss} von verschiedenen anderen Sternwarten erhalten hat, sind die Suchversuche dort um die Zeit der größten Helligkeit des Kometen ebenfalls durch ungünstiges Wetter vereitelt worden.
\clearpage
%
\pdfbookmark[1]{Gauß an Bode (26. Dezember 1821)}{de-bodedecember1821}
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-444-part-lower}{}
\begin{center}
{\large GAUSS AN BODE.}

\noindent\rule{\linewidth}{0.4pt}

Astronomisches Jahrbuch für 1825. S. 103..105. Berlin 1821.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, den 26. Dezember 1821.
\end{flushright}

Sie werden mir mein langes Schweigen nachsehen, wenn ich Ihnen sage, dass ich den größten Teil des Jahres von hier fort war und selbst noch im Spätherbst nach Altona gereist bin, um den Zenitsektor von \textsc{Ramsden} in Empfang zu nehmen. Von dort bin ich erst vor Kurzem zurückgekehrt.

Bei meiner Triangulation, für die ich bisher an fünf Eckpunkten die Winkel gemessen habe, habe ich versucht, die Dreiecke so groß wie möglich zu machen. Sie werden in Nr. 126 der hiesigen Göttingischen gelehrten Anzeigen [Bd.\,IV der Werke.] die Mitteilung über das neue Hilfsmittel gelesen haben, das ich dafür einsetze, den \emph{Heliotrop}, und über die ersten Versuche im großen Maßstab, die damit gemacht wurden. Seitdem habe ich es ständig benutzt, als Zielpunkt beim Winkelmessen und mit ebenso gutem Erfolg für telegrafische Signale. Das Sonnenlicht, das ein Spiegel von 2 Zoll Breite und $1\tfrac{1}{4}$ Zoll Höhe zurückwarf, war aus Entfernungen von 5, 6, $7\tfrac{1}{2}$, ja einmal von $9\tfrac{1}{3}$ geografischen Meilen mit \emph{bloßem Auge} zu sehen. Seine gewaltige Wirkung versetzt gewöhnlich diejenigen in Staunen, die sie zum ersten Mal erleben und durch keine theoretische Berechnung darauf vorbereitet sind. Bei einigermaßen günstigen Luftverhältnissen sind der Länge der Dreiecksseiten jetzt nur noch die Grenzen gesetzt, die sich aus der Krümmung der Erde ergeben. Das gilt besonders, wenn man die Spiegel noch etwas größer macht, wie ich es bei zwei neu angefertigten Heliotropen ganz verschiedener Bauart getan habe.

Die genannten Arbeiten haben mich bisher daran gehindert, mich um die Berechnung einer Ephemeride für die nächste Erscheinung der Pallas zu kümmern und die früheren Beobachtungen, die ich hier gemacht habe, für Ihr Jahrbuch zu ordnen. Fürs Erste kann ich Ihnen hier nur meine Beobachtungen des diesjährigen Kometen beifügen.

\Needspace{15\baselineskip}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|rrr|rrr|rrr}
1821 & \multicolumn{3}{c|}{\begin{tabular}{c}Mittlere Zeit\\ in Göttingen\end{tabular}} & \multicolumn{3}{c|}{Rektaszension} & \multicolumn{3}{c}{Nördliche Deklination} \\
\hline
Jan. 30 & 7\textsuperscript{u} & 34\textsuperscript{m} & 42\textsuperscript{s} & $359^{\circ}$ & $27^{\prime}$ & $7^{\prime\prime}$ & $16^{\circ}$ & $4^{\prime}$ & $36^{\prime\prime}$ \\
Febr. 3 & 7 & 3 & 56 & 359 & 3 & 54 & 15 & 46 & 3 \\
 7 & 6 & 42 & 38 & 358 & 45 & 5 & 15 & 29 & 49 \\
 9 & 6 & 42 & 30 & 358 & 36 & 24 & 15 & 21 & 22 \\
 10 & 6 & 52 & 27 & 358 & 32 & 19 & 16 & 17 & 50 \\
 11 & 7 & 12 & 0 & 358 & 28 & 27 & 15 & 14 & 26 \\
März 1 & 7 & 18 & 7 & 357 & 13 & 34 & 14 & 8 & 37 \\
 5 & 7 & 5 & 28 & 356 & 54 & 11 & 13 & 43 & 5 \\
\end{tabular}
\end{center}

\Needspace{18\baselineskip}
\SourceLeaf{445}
Die parabolischen Elemente, die Herr von \textsc{Staudt} daraus berechnet hat, sind folgende.

\begin{center}
\small

\end{center}

Herr von \textsc{Staudt} hat diese Elemente sowohl mit meinen Beobachtungen als auch mit allen anderen verglichen, die damals bekannt geworden waren. Die Ergebnisse dieses Vergleichs lege ich für Ihr Jahrbuch in seiner eigenen Handschrift bei, weil die Zeit zum Abschreiben zu knapp ist.

\Needspace{34\baselineskip}
\begin{center}
%
\end{center}
\clearpage
%
\pdfbookmark[1]{Mondbeobachtungen (Februar 1822)}{de-moonfebruary1822}
\clearpage
\fancyhead[L]{\small MONDSBEOBACHTUNGEN.}
\SourceLeaf{446}
\begin{center}
{\large MONDSBEOBACHTUNGEN.}

\noindent\rule{\linewidth}{0.4pt}

Astronomische Nachrichten. Band I. Nr. 7. S. 105. Februar 1822.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Hier teile ich die Sterne mit, die mir Professor \textsc{Encke} für die nächsten Lunationen zum Vergleich mit dem Mond geschickt hat. Für die vorigen habe ich von Hofrat und Ritter \textsc{Gauss} folgende Beobachtungen aus Göttingen erhalten.

\begin{center}
\begin{tabular}{l|l|l|l}
1822 Januar 2 & Piazzi I. 243 & $-12^{\mathrm{m}}\;35^{\mathrm{s}}13$ & 7 Fäden \\
 & 73 Mayer & $-8\quad32.26$ & 6 \\
 & Piazzi II. 12 & $-3\quad30.69$ & 7 \\
 & Mond & & 7 \\
Januar 3 & $\varepsilon$ Arietis & $-18\quad4.28$ & 7 \\
 & 52 Arietis & $-12\quad5.90$ & 4 \\
 & $\zeta$ Arietis & $-2\quad26.01$ & 7 \\
 & Mond & & 5 \\
\end{tabular}
\end{center}

\begin{flushright}
\textsc{Schumacher}.
\end{flushright}

\clearpage
%
\pdfbookmark[1]{Mondbeobachtungen (April 1822)}{de-moonapril1822}
\clearpage
\hypertarget{native-446-part-lower}{}
\begin{center}
{\large MONDSBEOBACHTUNGEN.}

\noindent\rule{\linewidth}{0.4pt}

Astronomische Nachrichten. Band I. Nr. 12. S. 189. April 1822.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Von Hofrat und Ritter \textsc{Gauss} habe ich die folgenden an der Göttinger Sternwarte beobachteten Unterschiede in der Rektaszension zwischen dem Mond und den bestimmten Sternen erhalten.

\begin{center}
\begin{tabular}{l|l|l|l}
1822 März 1 & Mond 1 R & & 7 Fäden \\
 & PV, 287 & $+9^{\mathrm{m}}\;54^{\mathrm{s}}73$ & 7 \\
 & V, 303 & $+12\quad55.11$ & 7 \\
 & V, 319 & $+15\quad23.77$ & 7 \\
März 3 & 309 Mayer & $-13\quad3.60$ & 7 \\
 & Mond & & 7 \\
 & $\mu$ Cancri & $+9\quad55.94$ & 6 \\
März 4 & 351 Mayer & $-15\quad25.29$ & 7 \\
 & 44 Cancri & $-9\quad58.83$ & 7 \\
 & $\delta$ Cancri & $-8\quad25.67$ & 7 \\
 & 371 Mayer & $-2\quad24\;57$ & 7 \\
 & Mond & & 7 \\
\end{tabular}
\end{center}

Zu den Beobachtungen von Kapitän v. \textsc{Caroc} in Kopenhagen an der Sternwarte der Gradmessung auf Holkens Bastion ist noch Folgendes hinzuzufügen.

\begin{center}
\begin{tabular}{l|l|l|l}
März 9 & Mond 2 R & & 3 Fäden \\
 & 56 Virginis & $+20^{\mathrm{m}}\;17^{\mathrm{s}}91$ & 5 \\
 & XIII, 56 & $+25\quad59.83$ & 5 \\
\end{tabular}
\end{center}

\begin{flushright}
\textsc{Schumacher}.
\end{flushright}
\clearpage
%
\pdfbookmark[1]{Komet (15. Februar 1823)}{de-cometfeb1823}
\clearpage
\fancyhead[L]{\small KOMET.}
\SourceLeaf{447}
\begin{center}
{\large KOMET.}

\noindent\rule{\linewidth}{0.4pt}

Göttingische gelehrte Anzeigen. Nr. 26. S. 249..251. 15. Februar 1823.

\noindent\rule{\linewidth}{0.4pt}
\end{center}

Ein Schreiben von Herrn \textsc{Rümker} aus Paramatta in New South Wales an Hofrat \textsc{Gauss} vom August 1822 enthält neben vielen anderen dort angestellten astronomischen Beobachtungen, die erst an anderer Stelle veröffentlicht werden sollen, auch die Beobachtungen des Kometen von \textsc{Encke}, die Herr \textsc{Rümker} im Juni des vergangenen Jahres angestellt hat. Bekanntlich war die Hoffnung sehr gering, den Kometen bei seiner Wiederkehr zur Sonne im Jahr 1822 in Europa beobachten zu können. Tatsächlich blieben alle Bemühungen europäischer Astronomen, ihn zu sehen, völlig erfolglos. Dagegen rechnete man damit, dass er den Beobachtern auf der südlichen Halbkugel nicht entgehen würde. Da aber bereits bekannt war, dass die Nachforschungen der englischen Astronomen am Kap der Guten Hoffnung \emph{nicht gelungen} waren, wartete man umso sehnlicher auf Nachrichten aus Neuholland. Umso mehr freuen wir uns, in unseren Blättern die Bestätigung mitteilen zu können, die unser geschickter Landsmann gewonnen hat. In Nr. 83 des Jahrgangs 1819 [S.~420 dieses Bandes.] haben wir zuerst über die höchst bemerkenswerte Entdeckung von Herrn \textsc{Encke} berichtet. Es folgen \emph{sämtliche} Beobachtungen von Herrn \textsc{Rümker}. Nach dem 23. Juni störte das Mondlicht, und nach dem Vollmond war der Komet für weitere Beobachtungen zu lichtschwach.

\Needspace{23\baselineskip}
\begin{center}
Beobachtungen des Kometen von \textsc{Encke} in \emph{Paramatta}.
\end{center}

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|ccc|ccc|ccc}
\multicolumn{1}{c|}{1822} & \multicolumn{3}{c|}{Sternzeit} & \multicolumn{3}{c|}{Mittlere Rektasz.} & \multicolumn{3}{c}{Mittlere Deklination} \\
\hline
Juni 2 & $10^{\mathrm{u}}$ & $39^{\mathrm{m}}$ & $25^{\mathrm{s}}$ & $92^{\circ}$ & $43^{\prime}$ & $51^{\prime\prime}3$ & $17^{\circ}$ & $39^{\prime}$ & $46^{\prime\prime}3$ Nordl. \\
3 & 11 & --- & --- & 93 & 46 & 20.7 & 16 & 53 & 7.5 \\
4 & 11 & 3 & 0 & 94 & 46 & 0.0 & 16 & 4 & 36.7 \\
6 & 11 & 7 & 38 & 96 & 42 & 11.6 & 14 & 22 & 42.0 \\
7 & 11 & 3 & 10 & 97 & 38 & 15 & 13 & 26 & 5 \\
8 & 11 & 17 & 25 & 98 & 33 & 47.7 & 12 & 31 & 18.6 \\
10 & 11 & 20 & 0 & 100 & 24 & 43.8 & 10 & 29 & 49.5 \\
11 & 11 & 24 & 39 & 101 & 19 & 44.5 & 9 & 26 & 4.6 \\
12 & 11 & 40 & 0 & 102 & 17 & 52 & 8 & 18 & 30 \\
13 & 11 & 42 & 4 & 103 & 15 & 2 & 7 & 6 & 30 \\
14 & 11 & 55 & 0 & 104 & 15 & 40 & 5 & 52 & 27 \\
15 & 11 & 40 & 48 & 105 & 17 & 0.5 & 4 & 33 & 40 \\
19 & 12 & 13 & 38 & 109 & 54 & 36.4 & 1 & 29 & 43.7 Südl. \\
20 & 12 & 16 & 53 & 111 & 14 & 26.9 & 3 & 14 & 29.1 \\
22 & 13 & 18 & 46 & 114 & 12 & 20.5 & 7 & 8 & --- \\
23 & 12 & 53 & 55 & 115 & 47 & 41.7 & 9 & 9 & 48.4 \\
\end{tabular}
\end{center}

Es wird nicht gesagt, ob der Zusatz \emph{mittlere} bei Rektaszension und Deklination ein Mittel aus mehreren Beobachtungen meint oder eine Bereinigung um die Nutation. Zum Vergleich wurden Sterne aus dem Katalog von \textsc{Piazzi} und aus der \emph{Histoire Céleste} verwendet. Herr \textsc{Rümker} verspricht, Näheres bei nächster Gelegenheit nachzuliefern.

Aus den beiden Sonnenwenden im Dezember 1821 und im Juni 1822 erhält Herr \textsc{Rümker} für die Sternwarte in Paramatta folgende Polhöhe

\[
33^{\circ}\,48^{\prime}\,41^{\prime\prime}97
\]

\Needspace{16\baselineskip}
Aus einer Bedeckung von $\alpha$ Scorpii am 10. April 1822, bei der

\SourceLeaf{448}
\begin{center}
\small
\begin{tabular}{l l}
der Eintritt \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $18^{\mathrm{u}}\;35^{\mathrm{m}}\;47^{\mathrm{s}}4$ Mittlere Zeit \\
der Austritt \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $19\quad14\quad27.9$
\end{tabular}
\end{center}

\noindent beobachtet wurden, bestimmt Herr \textsc{Rümker} mit den dem Nautical Almanac entnommenen Positionen des Mondes die Länge von Paris
\begin{center}
\begin{tabular}{l l}
10 St. $3^{\mathrm{m}}\;56^{\mathrm{s}}3$ & aus dem Eintritt \\
$10\quad4\quad7.3$ & aus dem Austritt.
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Mondsterne (Februar 1823)}{de-nicolai1823}
\clearpage
\fancyhead[L]{\small MONDSTERNE.}
\hypertarget{native-448-mondsterne}{}
\begin{center}
{\large MONDSTERNE.}
\end{center}

\begin{center}
Astronomische Nachrichten. Band II. Nr. 26. Seite 17..20. 1823 Februar.
\end{center}

\begin{center}
Berechnung der Meridiandifferenz zweier Orte aus entsprechenden Mondkulminationen.\\
Von Herrn Professor \textsc{Nicolai}, Direktor der Sternwarte in Mannheim [an \textsc{Schumacher.}].
\end{center}

Mit diesen Zeilen will ich heute versuchen, Ihrer freundlichen Bitte nachzukommen und Ihnen mitzuteilen, wie ich aus den entsprechenden Mondkulminationen die Meridiandifferenz berechne.

Diese Methode beruht bekanntlich darauf, dass man an zwei Orten den wahren Unterschied der Rektaszension zwischen einem der Mondränder und einigen zuvor vereinbarten Fixsternen beobachtet. Der Unterschied zwischen der wahren Rektaszension des Mondrandes und der eines Fixsterns sei (positiv gerechnet, wenn die Rektaszension des Mondes größer ist als die des Sterns) am westlichen Beobachtungsort $=t$ und am östlichen $=\tau$. Dann ist $t-\tau$ der wahre Rektaszensionsunterschied des Mondrandes für die zwischen beiden Beobachtungen verstrichene Zeit. Hat man an beiden Orten mehrere Fixsterne verglichen, so nimmt man das arithmetische Mittel der verschiedenen Werte von $t-\tau$, sofern die Beobachtungen an beiden Orten gleich genau waren. Wie vorzugehen ist, wenn das hinsichtlich der Zahl der beobachteten Fäden nicht der Fall ist, werden wir weiter unten sehen. --- Offenbar kommt es aber darauf an, den wahren Rektaszensionsunterschied des \emph{Mittelpunkts} des Mondes zu erhalten. Dieser wird von dem eben erhaltenen etwas abweichen, weil sich der Halbmesser des Mondes in AR. zwischen den Beobachtungen ändert, teils durch die Änderung des wahren Mondhalbmessers selbst, teils durch die Änderung der Deklination des Mondes. Bezeichnet man für die Kulminationszeit des Mondes am westlichen Beobachtungsort seinen \emph{wahren} (vom Erdmittelpunkt aus gesehenen) Halbmesser mit $r$ und seine wahre Deklination mit $d$, für die Kulminationszeit am östlichen Ort dieselben Größen mit $\rho$ und $\delta$, dann ist

\[
t-\tau \mp \tfrac{1}{15}\left(\frac{r}{\cos d}-\frac{\rho}{\cos\delta}\right) = \Delta
\]
\noindent der wahre Rektaszensionsunterschied des Mondmittelpunkts für die beiden Beobachtungszeitpunkte. Das untere Zeichen in diesem Ausdruck gilt, wenn der westliche oder erste Mondrand beobachtet wird, das obere beim östlichen oder zweiten Mondrand. In allen Fällen, in denen die Meridiandifferenz der beiden Beobachtungsorte nicht sehr groß ist, kann man diese Korrektur ganz vernachlässigen. Auch
\SourceLeaf{449}%
sieht man leicht, dass man die absoluten Werte von $r$ und $d$ nicht sehr genau zu kennen braucht, da es hier nur auf die \emph{Änderung} dieser Größen zwischen den Beobachtungen ankommt.

Um aus $\Delta$ den Meridianunterschied der beiden Beobachtungsorte zu erhalten, benötigen wir nur ein einziges Element, nämlich die stündliche Bewegung des Mondes in AR. Bezeichnet man sie mit $h$ und die Meridiandifferenz in Zeit mit $x$, so gilt

\[
x = \left(\frac{1}{h}\,m\cdot 15\cdot 3600 - 1\right)\Delta = n\Delta
\]
\noindent wenn man den Faktor $\frac{1}{h}m\cdot15\cdot3600-1=n$ setzt. In diesem Ausdruck hängt der Faktor $m$ von der Zeitart ab, für die $h$ berechnet ist. Bedeutet $h$ die Bewegung in einer Sternzeitstunde, so ist $m=1$. Ist $h$ die Bewegung in einer mittleren Sonnenstunde, so bezeichnet $m$ das Verhältnis des mittleren Sonnentags zum Sterntag ($=1.00274$). Ist schließlich $h$ die Bewegung in einer wahren Sonnenstunde, so bezeichnet $m$ das jeweilige Verhältnis des wahren Sonnentags zum Sterntag. --- Zur Berechnung der stündlichen Bewegung $h$ ist zu bemerken, dass es nicht vorteilhaft wäre, sie durch unmittelbare Berechnung zweier nur eine Stunde auseinanderliegender Mondörter aus den Mondtafeln abzuleiten. Denn obwohl die Mondtafeln auf Zehntelsekunden berechnet sind, kann man wegen der großen Zahl der zu summierenden Gleichungen für einen daraus berechneten Mondort nie bis auf eine Sekunde bürgen. Es ist daher klar, dass die so berechnete stündliche Bewegung oft merklich fehlerhaft ausfallen würde. Weit sicherer und tatsächlich sehr genau geht man vor, wenn man mehrere Mondörter in \emph{beträchtlichen} Abständen, zum Beispiel alle 12 Stunden, berechnet und daraus durch \emph{genaue Interpolation} die stündliche Bewegung ableitet. Dadurch verteilen sich die kleinen Fehler gleichmäßig, die bei den einzelnen Örtern noch bestehen. Für dieses Verfahren kann man ohne Bedenken die in den Ephemeriden alle 12 Stunden berechneten Mondörter verwenden. --- Wegen der \emph{Veränderlichkeit} der stündlichen Bewegung selbst muss man außerdem darauf achten, das zur Bestimmung der Meridiandifferenz verwendete $h$ \emph{für das Mittel der beiden auf denselben Meridian reduzierten Beobachtungszeiten} zu berechnen. Es sei $A$ die Rektaszension des Mondes für die Stunde $\theta$ auf einem bestimmten Meridian und $A^{\prime}$ dieselbe für die Stunde $\theta+1$ auf demselben Meridian. Dann ist $A^{\prime}-A$ oder $h$ die stündliche Bewegung des Mondes in Rektaszension für die Zeit $\theta+30^{\rm m}$. Man berechnet also für den Meridian der Tafeln oder Ephemeriden mehrere aufeinanderfolgende stündliche Bewegungen, reduziert die beiden Beobachtungszeiten mithilfe des ungefähr bekannten Meridianunterschieds auf diesen Meridian der Tafeln oder Ephemeriden und erhält das zu verwendende $h$ für das Mittel dieser Zeiten durch Interpolation aus den stündlichen Bewegungen.

Da sich die Vergleichssterne und der Mond nicht an jedem Abend und von jedem Beobachter stets an allen Fäden des Meridianfernrohrs beobachten lassen, kann man offensichtlich nicht allen Ergebnissen dieselbe Genauigkeit beimessen. Das ist ebenfalls zu berücksichtigen. Herr Hofrat \textsc{Gauss} hatte mir die Ausdrücke für die relative Genauigkeit der einzelnen Ergebnisse schon früher freundlicherweise mitgeteilt. Sie ergeben sich leicht aus der Methode der kleinsten Quadrate. Der Mond sei an einem Ort an $l$ Fäden und am anderen an $l^{\prime}$ beobachtet worden, die verschiedenen Sterne ferner an einem Ort an $a, b, c$ usw. Fäden und am anderen an $a^{\prime}, b^{\prime}, c^{\prime}$ usw. Man setzt

\[
\frac{l\,l^{\prime}}{l+l^{\prime}}=\lambda,\qquad \frac{a\,a^{\prime}}{a+a^{\prime}}=\alpha,\qquad \frac{b\,b^{\prime}}{b+b^{\prime}}=\varbeta,\qquad \frac{c\,c^{\prime}}{c+c^{\prime}}=\gamma,
\]
\noindent usw. Nun muss man das Mittel der Ergebnisse aus den einzelnen Vergleichssternen so bilden, dass man ihnen jeweils das Gewicht (Quadrat der Genauigkeit) $\alpha, \varbeta, \gamma$ usw. zuweist. Das so erhaltene Ergebnis
\SourceLeaf{450}%
für $t-\tau$ oder für $\Delta$ hat dann das Gewicht $\dfrac{\sigma\lambda}{\sigma+\lambda}$, wenn man $\alpha+\varbeta+\gamma+\text{etc.}=\sigma$ setzt. Bezeichnet man den Koeffizienten, mit dem $\Delta$ zur Bestimmung der Meridiandifferenz multipliziert wird, wie oben mit $n$, dann ist das Gewicht des Ergebnisses für diese Differenz $=\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}$ und das Gewicht des Ergebnisses aus allen Bestimmungen $=\Sigma\cdot\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}$. Setzt man den wahrscheinlichen Fehler eines Fadenantritts $=\varepsilon$, dann ist der wahrscheinliche Fehler des Endergebnisses

\[
=\frac{\varepsilon}{\BareRoot{\Sigma\,\dfrac{\sigma\lambda}{(\sigma+\lambda)nn}}}
\]

Wie man sieht, setzt diese Berechnung des wahrscheinlichen Fehlers voraus, dass man allen beobachteten Fadenantritten dieselbe Zuverlässigkeit beimisst, ohne zwischen Mond und Sternen, den verschiedenen Deklinationen oder den Beobachtern zu unterscheiden. Es wäre nicht schwierig, all diese Umstände zu berücksichtigen, wenn man die betreffenden Koeffizienten kennte. Doch dürfte das alles unerheblich sein. Was die verschiedenen Deklinationen betrifft, kann man ohne Bedenken alle im Tierkreis des Mondes beobachteten Fadenantritte als gleich genau betrachten, zumal die jeweiligen Begleitumstände der Beobachtung, der Zustand der Luft, der tiefere oder höhere Stand des Mondes und der Sterne usw., die Genauigkeit der Fadenantritte hier viel stärker beeinflussen werden als die größeren oder kleineren Deklinationen. Im Übrigen empfiehlt es sich, in der obigen Endformel für $s$ einen \emph{mittleren} Wert aus allen im Tierkreis des Mondes beobachteten Fadenantritten zugrunde zu legen.

\begin{center}
{\small ---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---\,---}
\end{center}

Diese ganze Rechnung ist, wie Sie sehen, äußerst einfach und, seit uns die Conn.\ de Tems die Mühe erspart, die Rektaszensionen des Mondes selbst zu berechnen, auch sehr bequem und kurz. --- Abschließend bemerke ich noch, dass man den Wert von $x+\Delta$ \emph{in voller Strenge} aus $\Delta$ eigentlich durch eine Reihe erhält, die nach den ungeraden Potenzen von $\Delta$ fortschreitet. Ihr erstes Glied ist $\dfrac{1}{h}m\cdot15\cdot3600\Delta$ (wobei $h$ für das Mittel der beiden Beobachtungszeiten genommen wird). Das zweite, von $\Delta^3$ abhängige Glied ist allerdings bereits so klein, dass es erst bei einer Meridiandifferenz von zwei bis zweieinhalb Stunden etwa $0^{\mathrm{s}}1$ beträgt.
Bei einem \emph{sehr großen} Längenunterschied würde ich aber ein \emph{indirektes} Verfahren vorziehen, nämlich aus einer \emph{angenommenen} Meridiandifferenz den ihr entsprechenden Unterschied der Rektaszensionen des Mondes berechnen, diesen berechneten Unterschied mit dem tatsächlich beobachteten vergleichen und aus ihrer Abweichung mithilfe der stündlichen Bewegung die Korrektur bestimmen, die an der angenommenen Meridiandifferenz noch anzubringen ist.

\begin{flushright}
\textsc{Nicolai.}
\end{flushright}
\clearpage
%
\pdfbookmark[1]{Fadenintervalle (November 1823)}{de-wire1823}
\clearpage
\fancyhead[L]{\small FADENINTERVALLE.}
\hypertarget{native-450-fadenintervalle}{}
\begin{center}
{\large FADENINTERVALLE.}
\end{center}

\begin{center}
\rule{0.5\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band II. Nr. 43. Seite 371\,..\,376. 1823 November.\\[2pt]
\rule{0.5\linewidth}{0.4pt}
\end{center}

\begin{center}
Neue Methode, die gegenseitigen Abstände der Fäden in Meridianfernrohren zu bestimmen.
\end{center}

Die Fadenintervalle in Meridianfernrohren scheint man ausschließlich aus beobachteten Durchgängen des Polarsterns oder anderer polnaher
\SourceLeaf{451}%
Sterne mit bekannter Deklination zu bestimmen. Unter günstigen Bedingungen verbindet dieses Verfahren Bequemlichkeit mit großer Genauigkeit. In Jahreszeiten, in denen ungünstiges Wetter vorherrscht, muss man oft lange warten und manchen vergeblichen Versuch machen, bis man auch nur einen vollständigen Durchgang beobachten kann. Wenn die Gestirne, wie so oft, mit starkem Zittern statt ganz ruhig durch das Gesichtsfeld ziehen, ist die erreichbare Genauigkeit des Verfahrens auch viel geringer. Das alles wäre weniger wichtig, wenn man die endgültige Bestimmung der Intervalle immer auf eine Zeit verschieben könnte, in der die Bedingungen für dieses Verfahren besonders günstig sind. Man möchte aber einerseits die Reduktionen, für die man die Fadenintervalle kennen muss, früh durchführen können. Andererseits kann ein Aufschub bedenklich werden, weil besonders ein Netz aus feinen Spinnenfäden so leicht beschädigt werden kann. Ich selbst musste das Netz mitunter in kurzen Abständen wiederholt erneuern, weil ein Faden erschlafft oder zufällig gerissen war, noch bevor auch nur ein vollständiger Durchgang des Polarsterns bei günstigen Luftverhältnissen beobachtet werden konnte. Auch wenn man die neuen Fäden in dieselben vorgeritzten Kerben legt, kann man keineswegs auf gleiche Abstände zählen, wie mich die Erfahrung oft gelehrt hat. Aus diesen Gründen suchte ich nach einem neuen Verfahren zur Bestimmung der Fadenintervalle, das neben dem üblichen und bei ungünstigen Bedingungen an seiner Stelle mit Vorteil verwendet werden könnte. Das Verfahren, das ich vor Kurzem erprobt habe, scheint seinen Zweck zu erfüllen.

Alle Lichtstrahlen, die parallel zueinander auf das Objektiv treffen, vereinigen sich in einem Punkt der Ebene, in der das Fadennetz liegen soll. Umgekehrt werden alle Strahlen, die in entgegengesetzter Richtung von einem Punkt dieser Ebene ausgehen und auf das Objektiv treffen, nach dem Durchgang durch das Objektiv parallel. Die Strahlen, die von verschiedenen Punkten ausgehen, bilden dagegen nach dem Durchgang durch das Objektiv miteinander genau die Winkel, die dem Abstand dieser Punkte entsprechen, wenn man ihn wie bei der Benutzung des Instruments als Winkel angibt. Ist also die Okularseite des Fernrohrs gegen den Himmel oder eine andere helle Fläche gerichtet, würde ein weitsichtiges Auge das Fadennetz durch das Objektiv deutlich und mit dem richtigen Abstand im eben beschriebenen Sinn sehen, wenn es für so feine Gegenstände empfindlich genug wäre. Was dem bloßen Auge unmöglich ist, gelingt mit einem zweiten Fernrohr, dessen Okular so eingestellt ist, wie es das Auge für sehr weit entfernte Gegenstände braucht. Tatsächlich sieht man so die im Brennpunkt eines \textsc{Frauenhofer}schen Objektivs eingezogenen Fäden mit größter Deutlichkeit und Klarheit.
Auf diese Weise lassen sich auch die Fadenabstände sehr genau messen. Dazu benutzte ich denselben 12-zölligen Theodoliten von \textsc{Ertel}, mit dem ich bei der Gradmessung die Winkel beobachtet habe. Sein eigenes Netz besteht aus einem waagerechten und zwei parallelen Fäden, die eine halbe Minute voneinander entfernt sind. In einem neuen Okular, das \textsc{Repsold} dafür angefertigt hat, sind diese Fäden erstaunlich fein. Man erhält eine sehr saubere Messung, wenn man die durch beide Objektive gesehenen Fäden des Meridianinstruments genau zwischen die beiden parallelen Fäden bringt.

Bei diesem Verfahren muss man das Okular des Meridianfernrohrs selbstverständlich ganz abnehmen oder zumindest eines mit schwächerer Vergrößerung einsetzen, durch das die Fäden, deren Abstände man messen will, gleichzeitig sichtbar sind.

Der Abstand des Theodoliten vom Objektiv spielt zwar keine Rolle, doch wird man ihn lieber nicht zu groß wählen, damit man nicht einige Strahlen zu nah am Rand des Objektivs oder gar nur bei halber Beleuchtung empfängt.

\Needspace{3\baselineskip}
\SourceLeaf{452}%
Der Theodolit gibt, sofern er richtig nivelliert ist, die auf den Horizont projizierten Winkel statt der tatsächlichen Winkel an. Deshalb muss man die unmittelbar gemessenen Werte noch auf die wahren Winkel reduzieren. Bei so kleinen Abständen wie an meinen Meridianinstrumenten genügt dafür die Multiplikation mit dem Kosinus des Neigungswinkels. Bei einem Meridiankreis gibt dieser selbst den Neigungswinkel bereits mit größter Genauigkeit an. Bei einem einfachen Mittagsfernrohr, das die Neigung bestenfalls auf eine Minute genau angibt, kann man sie ebenso gut am kleinen Höhenkreis des Theodoliten ablesen. Dann sollte man eine zu große Neigung vermeiden.

Die folgenden Messungen sind nur als erster Versuch anzusehen. Dabei wurden noch keineswegs alle Vorsichtsmaßnahmen getroffen, die sich empfehlen. Der Theodolit stand mit seinem hölzernen Stativ lediglich auf dem Zwischenboden aus Brettern zwischen den Pfeilern der Meridianinstrumente und war vom Stuhl des Beobachters nicht unabhängig. Die Stellung des Stuhls war bei der beträchtlichen Neigung etwas beengt, und zum Ablesen war das Licht nicht besonders günstig. Wenn man diese Schwierigkeiten vermeidet, hat man umso mehr Grund, eine bessere Übereinstimmung zu erwarten. Jede Zahl ist das Ergebnis von 10 Wiederholungen.

\Needspace{23\baselineskip}
\emph{Abstände des mittleren Fadens im Fernrohr des \textup{\textsc{Reichenbach}}schen Meridiankreises von den 6 übrigen.}

\begin{center}
1823 Okt.\ 23. \quad Neigung $=23^{\circ}\,58^{\prime}\,52^{\prime\prime}$

\begingroup\GaussNewcommand{\arraystretch}{1.1}

\endgroup
\end{center}

Die Fadenintervalle wurden auch aus drei beobachteten Durchgängen des Polarsterns berechnet, von denen sich jedoch nur einer vollständig beobachten ließ. Die Luftverhältnisse waren dabei weder besonders günstig noch besonders ungünstig. Die ersten beiden waren untere Durchgänge bei Tag, der dritte ein oberer Durchgang bei Nacht.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}

Wendet man die in meiner Theoria Combinationis Observationum entwickelten Grundsätze auf die Bestimmungen mit dem Theodoliten an, so ergibt sich für ein Fadenintervall aus 10 Wiederholungen ein mittlerer Fehler $= 0^{\prime\prime}67$. Bei Anwendung auf die Durchgänge des Polarsterns ergibt sich aus einem Durchgang dagegen ein mittlerer Fehler $= 1^{\prime\prime}38$. Die erste Bestimmung hätte demnach eine doppelt so große Genauigkeit oder das vierfache Gewicht. Allerdings ist die Zahl der Messungen
\SourceLeaf{453}%
auf beiden Seiten zu gering, um daraus den mittleren Fehler mit großer Zuverlässigkeit abzuleiten. Beim Polarstern gilt er ohnehin nur für ähnliche Luftverhältnisse, da er bei außergewöhnlich günstigen Luftverhältnissen bedeutend kleiner ausfallen würde. Im Allgemeinen bestätigt sich dadurch aber zumindest die Brauchbarkeit des neuen Verfahrens hinreichend.

Eine andere, nicht weniger interessante Anwendung der obigen Grundsätze ist die Bestimmung der Vergrößerung von Fernrohren, die ich hier aber nur kurz andeute. Ist das Okular für ein weitsichtiges Auge eingestellt, erscheinen die Gegenstände beim Blick von hinten durch das Fernrohr um denselben Faktor verkleinert, um den es sie beim üblichen Gebrauch vergrößert. Sie sind dabei so deutlich zu sehen, dass man sie ohne Weiteres durch ein zweites Fernrohr wieder vergrößern kann. Man kann also den Winkel zwischen zwei auf diese Weise betrachteten Objekten mit dem Theodoliten durch Wiederholung messen und ihn mit dem Winkel zwischen den Richtungen von der Mitte des Okulars zu den Objekten selbst vergleichen. Die Objekte brauchen gar nicht sehr weit entfernt zu sein. Bei etwas stärkerer Vergrößerung genügen unter Umständen wenige Fuß. Für größere Genauigkeit muss man bei einigermaßen großen Winkeln am Okular gebührend berücksichtigen, dass die Vergrößerungen genauer genommen zu den Tangenten der Neigungswinkel gegen die optische Achse proportional sind und nicht zu den Winkeln selbst. Am einfachsten wählt man also die Objekte so, dass die Richtung der optischen Achse sehr nahe in der Mitte zwischen den Richtungen von der Mitte des Okulars zu diesen Objekten liegt. Dann vergleicht man die Tangente des halben Winkels am Okular mit der Tangente des halben Winkels, der sich nach gehöriger Reduktion der Theodolitenbeobachtung auf den wahren Wert ergibt. Statt des Theodoliten kann man auch das Heliometer verwenden, das den wahren Wert unmittelbar angibt.
Dieses Verfahren ermöglicht eine ungleich größere Genauigkeit als die anderen, die man sonst für denselben Zweck angewandt hat.
\clearpage
%
\pdfbookmark[1]{Bedeckung der Plejaden (29. August 1820)}{de-pleiades1824}
\clearpage
\fancyhead[L]{\small STERNBEDECKUNG.}
\hypertarget{native-453-sternbedeckung}{}
\begin{center}
{\large STERNBEDECKUNG.}

\rule{0.75\linewidth}{0.4pt}

Astronomische Nachrichten. Band III. Nr. 50. Seite 22. 1824 Februar.

\rule{0.75\linewidth}{0.4pt}
\end{center}

\begin{center}
Bedeckung der Plejaden am 29. August 1820.
\end{center}

Dieselbe Bedeckung ist in Göttingen, Bremen, Altona, Hamburg, Berlin, Wien und Modena beobachtet.

\begin{center}
Göttingen (in einem Briefe von \textsc{Gauss} [an \textsc{Bessel}] freundlicherweise mitgeteilt).

\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{c l c c c | c c l}
$p$ & Austritt & $9^{\mathrm u}$ & $46^{\mathrm m}$ & $42^{\mathrm s}49$ & $10^{\mathrm u}$ & $5^{\mathrm m}$ & $26^{\mathrm s}78 - 1.582x$ \\
$\eta$ & --- & $9$ & $51$ & $37.37$ & $10$ & $8$ & $22.89 - 1.265x$ \\
$f$ & Eintritt & $9$ & $40$ & $4.77$ & $10$ & $46$ & $56.01 + 0.219x$ \\
$h$ & --- & $9$ & $44$ & $11.60$ & $10$ & $49$ & $18.09 + 0.795x$ \\
\end{tabular}
\endgroup
\end{center}

[wobei $x$ die Korrektur der Breitendifferenz zwischen Mond und Stern bezeichnet.]

\clearpage
%
\pdfbookmark[1]{Gauß an Bode (21. April 1824)}{de-bode1824april}
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\SourceLeaf{454}

\begin{center}
{\large GAUSS AN BODE.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Astronomisches Jahrbuch für 1827. Seite 128..130. Berlin 1824.\\
\rule{6cm}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, den 21. April 1824.
\end{flushright}

Bei all diesen Beobachtungen war der Komet so lichtschwach, dass er gar keine Fadenbeleuchtung vertrug. Komet und Fadennetz ließen sich daher nur sichtbar machen, indem man das Licht abwechselnd abschirmte und wieder freigab. Unter diesen Umständen war bei den Beobachtungen, besonders bei der Bestimmung der Rektaszensionen, nur eine geringe Genauigkeit möglich. Die angegebenen Zeiten beziehen sich auf das Mittel der beobachteten oder vielmehr geschätzten Fadenantritte. An Tagen, an denen nicht an allen Fäden beobachtet wurde, weichen sie daher etwas von der wahren Kulminationszeit ab.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

Einige frühere Beobachtungen, die ich außerhalb des Meridians mit einem Kreismikrometer oder Heliometer gemacht habe, habe ich noch nicht reduziert. Ich muss nämlich die Vergleichssterne, die in der Histoire Céleste fehlen, erst selbst bestimmen.

Herr Dr. \textsc{Schmidt}, ein junger Mann mit ausgezeichneten mathematischen Kenntnissen, hat aus diesen und einigen anderen Beobachtungen die folgenden parabolischen Elemente berechnet:

\begin{center}
\begingroup\small
%
\endgroup
\end{center}

\Needspace{23\baselineskip}
Der Vergleich dieser Elemente mit den bisher bekannt gewordenen Beobachtungen ergab die folgenden Unterschiede:

\Needspace{12\baselineskip}
\SourceLeaf{455}

\begin{center}
%
\end{center}

Bei der Rektaszension der Altonaer Beobachtung vom 2. Februar scheint ein Fehler von einer Zeitminute vorzuliegen.
\clearpage
%
\pdfbookmark[1]{Kometenbericht (Juni 1824)}{de-cometjun1824}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-455-comet}{}
\begin{center}
{\large KOMET.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Astronomische Nachrichten. Band III. Nr. 59. Seite 179..182. 1824 Juni.\\
\rule{6cm}{0.4pt}
\end{center}

\begin{center}
Beobachtungen des Kometen von 1824 in Göttingen.
\end{center}

Zwar wurden alle diese Beobachtungen am Meridiankreis bei den oberen Kulminationen gemacht. Der Komet war aber so lichtschwach, dass er bei der geringsten Fadenbeleuchtung nicht zu sehen war. Man musste daher abwechselnd die Fäden bei freigegebenem Licht und den Kometen bei abgeschirmtem Licht beobachten. Deshalb können die Beobachtungen bei weitem nicht so genau sein, wie sie unter günstigeren Verhältnissen gewesen wären. Das Wetter vereitelte die Beobachtung aller früheren Kulminationen, obwohl ich mich jedes Mal dazu bereitgehalten hatte. Ich bemerke noch, dass die Durchgänge nicht immer an allen 7 Fäden beobachtet oder geschätzt wurden. Daher stimmt die angesetzte Zeit nicht immer mit dem Durchgang durch den Meridian selbst überein. Sie entspricht stets dem Mittel der beobachteten Fadendurchgänge. Die Deklinationen wurden auf diese Zeit reduziert, sofern sie nicht zur selben Zeit eingestellt worden waren.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|c}
\multicolumn{2}{c|}{} & \shortstack{Göttinger\\mittlere Zeit} & Rektaszension & \shortstack{Deklination\\Nordlich.} \\
\hline
Januar & 31 & $13^{\rm u}\,28^{\rm m}\,20^{\rm s}5$ & $152^{\circ}\,16^{\prime}\,29^{\prime\prime}1$ & $72^{\circ}\,38^{\prime}\,35^{\prime\prime}3$ \\
Februar & 3 & $11\quad35\quad7.1$ & $131\quad23\quad10$ & $69\quad14\quad8.6$ \\
 & 7 & $10\quad38\quad2.8$ & $116\quad12\quad49.6$ & $63\quad14\quad55.9$ \\
 & 8 & $10\quad24\quad5.3$ & $113\quad50\quad49.2$ & $61\quad46\quad15.0$ \\
 & 19 & $8\quad52\quad23.5$ & $101\quad49\quad31.2$ & $48\quad48\quad51.1$ \\
 & 20 & $8\quad48$ &  & $47\quad55$ \quad :\,: \\
 & 27 & $8\quad11\quad46.1$ & .\,$99\quad26\quad50.5$ & $42\quad48\quad49.0$ \\
 & 28 & $8\quad6\quad47.2$ & $99\quad18\quad7.7$ & $42\quad12\quad46.2$ \\
März & 2 & $7\quad53\quad59.0$ & $99\quad0\quad39.4$ & $40\quad32\quad2.5$ \\
\end{tabular}
\endgroup
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauß an Bode (5. August 1825)}{de-bodeaug1825}
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\SourceLeaf{456}

\begin{center}
{\large GAUSS AN BODE.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Astronomisches Jahrbuch für 1828. Seite 171..172. Berlin 1825.\\
\rule{6cm}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, den 5. August 1825.
\end{flushright}

Diese Beobachtungen sind vielleicht deshalb von größerem Interesse, weil diese Planeten 1825 zum ersten Mal wieder ganz in der Nähe der Gegend standen, in der sie 1802 entdeckt beziehungsweise wiedergefunden wurden. Zumindest Pallas wurde vielleicht auch sonst nirgends beobachtet, da die veröffentlichte Ephemeride so stark abweicht. Mir selbst hatte diesmal die Zeit gefehlt, eine solche nach meiner Theorie zu berechnen.

\begin{center}
\emph{Meridianbeobachtungen der Pallas an der Sternwarte in Göttingen.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

\begin{center}
\emph{Meridianbeobachtungen der Ceres an der Sternwarte in Göttingen.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}
\clearpage
%
\pdfbookmark[1]{Kometenbericht (10. April 1826)}{de-biela1826}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-456-comet}{}
\begin{center}
{\large KOMET.}
\end{center}

\begin{center}
\rule{6cm}{0.4pt}\\
Göttingische gelehrte Anzeigen. Stück 57. Seite 561..565. 1826. April 10.\\
\rule{6cm}{0.4pt}
\end{center}

Unsere Zeitschrift hatte 1819 in den Nummern 28 und 83 [S. 417 und 420 dieses Bandes] als Erste öffentlich über die wichtige Entdeckung berichtet, durch die wir einen Kometen mit einer Umlaufzeit von nur drei Jahren kennengelernt haben. Er wurde nach dem Astronomen, der sich um seine Theorie so verdient gemacht hat, der \SourceLeaf{457}\textsc{Encke}sche Komet genannt. Der Bericht schloss mit dem Wunsch, dass \emph{diese höchst bemerkenswerte Entdeckung die Freunde der Astronomie anspornen möge, mit doppeltem Eifer nach Kometen zu suchen, da alles darauf hindeute, dass diese Entdeckung nur der Anfang einer unermesslichen, nach und nach reifenden Ernte sein werde.} Wie weit sich dieser \emph{Wunsch} erfüllt hat, zeigen die 14 neuen Kometen, die seitdem beobachtet und berechnet worden sind. Mit hoher Wahrscheinlichkeit können wir nun auch die erste Bestätigung der \emph{Vermutung} melden. Hauptmann \textsc{Biela} entdeckte am 28. Februar dieses Jahres in Josephsstadt in Böhmen im Sternbild Widder einen kleinen Kometen, der mit bloßem Auge unsichtbar war. Nach seiner Mitteilung wurde er auch an mehreren anderen Orten beobachtet. An unserer Sternwarte hat ihn Professor \textsc{Harding} bisher zweimal beobachtet. Einige Tage später entdeckte Herr \textsc{Gambard} in Marseille unabhängig davon denselben Kometen. Bei der großen Zahl neuer Kometen, die in den letzten Jahren gefunden wurden, würden wir diesen in unserer Zeitschrift nicht eigens erwähnen, wenn nicht schon die ersten Bahnberechnungen, die von mehreren verschiedenen Personen angestellt wurden und sich auch auf verschiedene Beobachtungen stützten, ein höchst bemerkenswertes Ergebnis erbracht hätten. Hofrat \textsc{Gauss} hat von fünf Astronomen die parabolischen Elemente erhalten, von Hauptmann von \textsc{Biela} selbst, Herrn \textsc{Clausen} in Altona, Professor \textsc{Encke} in Berlin, Dr.\ \textsc{Olbers} in Bremen und Professor \textsc{Schwerdt} in Speyer. Wir stellen sie hier zusammen:

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rlll}
\multicolumn{4}{l}{Durchgang durch das Perihel} \\
1826. März & 15.45653 & v. B. & \\
 & 15.75422 & Cl. & \\
 & 18.2432 & Göttinger Z. & E. \\
 & 18.33773 & --- & O. \\
 & 17.620 & Sch. & \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Länge des Perihels} \\
$96^{\circ}\quad27^{\prime}\quad33$ & v. B. \\
$95\quad48\quad15$ & Cl. \\
$107\quad55\quad31$ & E. \\
$112\quad39\quad24$ & O \\
$100\quad51\quad57$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Aufsteigender Knoten} \\
$245^{\circ}\quad57^{\prime}\quad0^{\prime\prime}$ & v. B. \\
$245\quad16\quad40$ & Cl. \\
$248\quad41\quad59$ & E. \\
$250\quad44\quad21$ & O. \\
$246\quad34\quad52$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Neigung der Bahn} \\
$15^{\circ}\quad28^{\prime}\quad23^{\prime\prime}$ & v. B. \\
$15\quad45\quad19$ & Cl. \\
$13\quad12\quad37$ & E. \\
$12\quad18\quad31$ & O. \\
$15\quad7\quad5$ & Sch. \\
\end{tabular}
\par\medskip
\begin{tabular}{ll}
\multicolumn{2}{l}{Logarithmus des kleinsten Abstands} \\
0.00506 & v. B. \\
0.0114369 & Cl. \\
9.96474 & E. \\
9.94460 & O. \\
9.99565 & Sch. \\
\end{tabular}
\endgroup
\end{center}
\noindent Rechtläufige Bewegung.

Angesichts der dürftigen Daten, auf denen diese Ergebnisse beruhen, sind die Unterschiede gering und werden sich bald ausgleichen lassen.

Sofort fällt auf, wie stark diese Elemente durchweg denen des zweiten Kometen von 1805 ähneln. Schon diese Ähnlichkeit allein macht es außerordentlich wahrscheinlich, dass beide Kometen identisch sind. Die Umstände beim Kometen von 1805 verstärken diese Wahrscheinlichkeit noch erheblich. Hofrat \textsc{Gauss}, der dessen Erscheinung sehr eingehend untersucht hatte, fand, dass die \SourceLeaf{458}Beobachtungen sehr auffällig auf eine kurze Umlaufzeit hinwiesen, obwohl sie nicht ausreichten, um diese aus der Erscheinung allein einigermaßen genau zu bestimmen. Am besten ließen sich die Beobachtungen mit einer Umlaufzeit von $4\frac{3}{4}$ Jahren vereinbaren. Nach jenen Untersuchungen hätte sich jedoch auch eine um ein Jahr kürzere oder um einige Jahre längere Umlaufzeit noch sehr gut und viel besser als eine parabolische Bewegung mit den Beobachtungen in Einklang bringen lassen. Zudem hatten die Elemente des Kometen von 1805 denen des Kometen von 1772 stark geähnelt. Das hatte zu der Vermutung geführt, dass beide identisch sein könnten. Der Unterschied war allerdings noch so beträchtlich, dass einige Astronomen die Identität für unwahrscheinlich hielten oder sogar sicher waren, dass es verschiedene Kometen waren. Hofrat \textsc{Gauss} zeigte aber schon damals, dass dieses Urteil nicht hinreichend begründet und eine vollständige Erklärung des Unterschieds keineswegs ausgeschlossen war. Obwohl er inzwischen nicht dazu gekommen ist, die umfangreichen Berechnungen anzustellen, die zur Entscheidung nötig wären, hielt er die Identität der beiden Kometen weiterhin für wahrscheinlich. Unter diesen Umständen ist es höchst bemerkenswert, dass die Zeit zwischen den Periheldurchgängen der Kometen von 1772 und 1805 und die Zeit zwischen den Durchgängen der Kometen von 1805 und 1826 annähernd im Verhältnis der Zahlen 5 und 3 stehen.

Wir dürfen daher mit hoher Wahrscheinlichkeit vermuten, dass alle drei Kometen identisch sind, dass dieser Komet von 1772 bis 1826 insgesamt acht Umläufe von durchschnittlich jeweils 6 Jahren und 9 Monaten vollzogen hat und dass die Unterschiede in den Elementen von 1772 und 1805, die einige Astronomen an der vermuteten Identität hatten zweifeln lassen, vor allem auf Störungen durch Jupiter zurückgingen, dem der Komet in der Zwischenzeit sehr nahe gekommen ist. Ohne diesen letzten Umstand wäre es vorerst noch ebenso wahrscheinlich, dass der Komet in der Zwischenzeit 10 und 6, also insgesamt 16 Umläufe von jeweils $3\frac{3}{8}$ Jahren vollzogen hätte.

Es ist sehr zu wünschen, dass der von Herrn von \textsc{Biela} entdeckte Komet, dessen Beobachtungen Mitte März durch den Mondschein unterbrochen wurden, nach dessen Ende irgendwo noch mehrmals gut beobachtet werden kann. Sollte dies nicht gelingen, so werden selbst die bereits gewonnenen Beobachtungen, sobald sie angemessen ausgewertet sind, ausreichen, um über die sich so unwiderstehlich aufdrängende Vermutung zu entscheiden, dass diese drei Kometen identisch sind.
\clearpage
%
\pdfbookmark[1]{Hardys Pendeluhr (26. Juni 1826)}{de-hardy1826}
\clearpage
\fancyhead[L]{\small HARDYS PENDELUHR.}
\hypertarget{native-458-hardy}{}
\begin{center}{\large HARDYS PENDELUHR.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Göttingische gelehrte Anzeigen. Stück 101. Seite 1001\,..\,1002. 1826. Juni 26.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Seine Königliche Hoheit, der Herzog von \textsc{Sussex}, hat der Universität erneut sein gnädiges Wohlwollen gezeigt, indem er der Sternwarte ein kostbares Geschenk machte. Es ist eine astronomische Pendeluhr von \textsc{Hardy}. Seit einigen Monaten dient sie bereits als Hauptuhr bei den Meridianbeobachtungen. Dabei hat sie die Erwartungen, die der Name des Uhrmachers und die Vollkommenheit seiner Arbeit geweckt hatten, voll erfüllt. Wir fügen eine Übersicht über ihren bisherigen Gang bei, dessen Gleichmäßigkeit nichts zu wünschen übrig lässt. Die Kompensation wird auf \SourceLeaf{459}denkbar einfachste Weise erreicht. Die Pendelstange trägt am unteren Ende statt der sonst üblichen Pendellinse einen Rahmen. Darin steht ein zylindrisches Glasgefäß von $6\frac{1}{2}$ Zoll Höhe und 2 Zoll Weite, das fast ganz mit Quecksilber gefüllt ist. Erweist sich die Kompensation als zu schwach, muss etwas Quecksilber hinzugegeben werden. Im umgekehrten Fall muss man etwas herausnehmen. So lässt sich die Kompensation sehr fein einstellen, sobald der Gang der Uhr bei den äußersten Temperaturen beobachtet worden ist. Die folgende Übersicht zeigt, dass der tägliche Gang bei zunehmender Wärme ganz allmählich um eine halbe Sekunde zurückgeht und die Kompensation somit bisher noch etwas zu schwach ist.

\begin{center}
\emph{Stand und Gang des Regulators von \textup{\textsc{Hardy}} gegenüber der Sternzeit, auf den Mittag reduziert.}
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{lr|r|r}
 & & Stand & täglicher Gang \\
\hline
1826 & März 9 & $+0^{\mathrm s}83$ & $+0.42$ \\
 & 11 & $1.67$ & $+0.52$ \\
 & 14 & $3.22$ & $+0.45$ \\
 & 19 & $5.46$ & $+0.35$ \\
 & April 20 & $16.55$ & $+0.14$ \\
 & 21 & $16.69$ & $+0.07$ \\
 & 22 & $16.76$ & $+0.21$ \\
 & Mai 2 & $19.09$ & $+0.16$ \\
 & 8 & $20.05$ & $+0.18$ \\
 & 9 & $20.23$ & $+0.25$ \\
 & 11 & $20.74$ & $+0.01$ \\
\end{tabular}
\par\medskip
\begin{tabular}{lr|r|r}
 & & Stand & täglicher Gang \\
\hline
1826 & Mai 14 & $+20^{\mathrm s}78$ & $+0.08$ \\
 & 16 & $20.94$ & $+0.21$ \\
 & 18 & $21.37$ & $+0.15$ \\
 & 20 & $21.68$ & $+0.02$ \\
 & 23 & $21.73$ & $+0.10$ \\
 & 26 & $22.03$ & $-0.06$ \\
 & 30 & $21.78$ & $-0.18$ \\
 & Juni 11 & $19.57$ & $-0.22$ \\
 & 16 & $18.45$ & $-0.18$ \\
 & 17 & $18.27$ &  \\
\end{tabular}
\endgroup
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauß an Bode (10. Juli 1826)}{de-bodejul1826}
\clearpage
\fancyhead[L]{\small GAUSS AN BODE.}
\hypertarget{native-459-bode}{}
\begin{center}{\large GAUSS AN BODE.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomisches Jahrbuch für 1829. Seite 144\,..\,145. Berlin 1826.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{flushright}
Göttingen, den 10. Juli 1826.
\end{flushright}

\begingroup\rightskip=0pt plus 1em\relax
Hiermit sende ich Ihnen, mein hochverehrter Freund, meine Meridianbeobachtungen der Pallas und der Ceres um die Zeit ihrer diesjährigen Oppositionen zur freien Verwendung in Ihrem Jahrbuch.
\par\endgroup

\begin{center}
\emph{Beobachtungen der Pallas} 1826.
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}

\endgroup
\end{center}

Das schwache Licht des Planeten erschwerte die Beobachtungen und verringerte ihre Genauigkeit. Am 27. ließ ich mich durch einen Stern 10. Größe irreführen, der nur eine Bogenminute von Pallas entfernt stand. Dadurch wurde die Zenitdistanz nicht auf den erheblich schwächeren Planeten eingestellt, und dieser wurde außerdem nur an zwei Fäden unzuverlässig beobachtet.

\Needspace{15\baselineskip}
\SourceLeaf{460}

\begin{center}
\emph{Beobachtungen der Ceres} 1826.
\end{center}

\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}

Ceres hatte gut die 8. Größe, und alle Beobachtungen sind gut. Nur die erste Rektaszension beruht auf zwei Fäden allein, und dabei wurde die schwächste Vergrößerung verwendet.
\clearpage
%
\pdfbookmark[1]{Chronometrische Längenbestimmungen (November 1826)}{de-chronometric1826}
\clearpage
\fancyhead[L]{\small CHRONOMETRISCHE LÄNGENBESTIMMUNGEN.}
\hypertarget{native-460-chronometric}{}
\expandafter\def\csname HistoricalNoteText462\endcsname{[beobachtet von Dr. \textsc{Tiarks} auf der von der englischen Admiralität im Jahre 1824
veranstalteten Expedition zur chronometrischen Bestimmung der Längsunterschiede zwischen Altona,
Bremen, Helgoland und Greenwich. \textsc{Schering}.]}
\begin{center}{\large CHRONOMETRISCHE LÄNGENBESTIMMUNGEN.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band V. Nr. 110. Seite 227\,..\,234. 1826 November.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Es seien $\theta, \theta^{\prime}, \theta^{\prime\prime}\ldots$ die Zeiten (insgesamt $n$), zu denen der Chronometer der jeweiligen Ortszeit an den Orten mit den Längen $x, x^{\prime}, x^{\prime\prime}$ usw. um die Unterschiede $a, a^{\prime}, a^{\prime\prime}$ usw. voraus war. Ich setze voraus, dass die Angaben $\theta, \theta^{\prime}, \theta^{\prime\prime}$ usw. bereits auf einen einzigen Ort reduziert sind. Ist also der tägliche Gang des Chronometers $=u$, so hätte man bei einem vollkommenen Chronometer die $n-1$ Gleichungen.

\[
a-\theta u-x = a^{\prime}-\theta^{\prime} u-x^{\prime} = a^{\prime\prime}-\theta^{\prime\prime} u-x^{\prime\prime} = a^{\prime\prime\prime}-\theta^{\prime\prime\prime} u-x^{\prime\prime\prime} = \text{etc.}
\]

\begingroup\rightskip=0pt plus 1em
Damit diese Gleichungen ausreichen, um die unbekannten Größen $u, x, x^{\prime}, x^{\prime\prime}$ usw. zu bestimmen, betrachtet man eine der Größen $x, x^{\prime}, x^{\prime\prime}$ usw. als gegeben und setzt voraus, dass mindestens an einem Ort zweimal beobachtet wurde, sodass zwei der Größen $x, x^{\prime}, x^{\prime\prime}$ usw. identisch sind. Sind nicht mehr als zwei identisch, ist die Aufgabe vollständig bestimmt. Im anderen Fall ist sie überbestimmt. Dann muss man die unbekannten Größen so bestimmen, dass die $n-1$ Gleichungen\par\endgroup

\[
\begin{aligned}
0 &= a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
0 &= a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}\\
0 &= a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u-x^{\prime\prime}+x^{\prime\prime\prime} \quad \text{etc.}
\end{aligned}
\]
\noindent so genau wie möglich erfüllt sind. Denn wegen der Unvollkommenheiten, die bei allen Chronometern stets vorkommen, wird man nicht jede Gleichung genau erfüllen können. Diesen Gleichungen darf man aber offensichtlich nicht dasselbe Gewicht geben. Die Größen

\[
\begin{aligned}
&a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
&a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}
\end{aligned}
\]
\noindent drücken nämlich nur die Summen aller Abweichungen vom mittleren Gang aus, die der Chronometer in den Zeitintervallen $\theta^{\prime}-\theta$, $\theta^{\prime\prime}-\theta^{\prime}$ usw. hatte. Bei einem guten Chronometer, dem man tatsächlich einen mittleren Gang zuschreiben kann, der keinen allmählich in derselben Richtung zunehmenden Änderungen unterliegt, muss man den zu erwartenden mittleren Wert einer solchen Summe proportional zur Quadratwurzel des Zeitintervalls ansetzen.

\Needspace{3\baselineskip}
\SourceLeaf{461}
Daher muss man bei der Behandlung der obigen Gleichungen nach der Methode der kleinsten Quadrate ungleiche Gewichte ansetzen, die zu den Zeitintervallen $\theta^{\prime}-\theta$, $\theta^{\prime\prime}-\theta^{\prime}$, $\theta^{\prime\prime\prime}-\theta^{\prime\prime}$ usw. umgekehrt proportional sind.

Die Auflösung bereitet dann keine Schwierigkeiten, und man erhält sowohl die plausibelsten Werte von $u, x, x^{\prime}, x^{\prime\prime}$ usw. als auch ihre relative Zuverlässigkeit. Dazu mache ich noch einige Bemerkungen.

1) Sind die erste und die letzte Beobachtung am selben Ort gemacht worden, so stimmt der plausibelste Wert von $u$ genau mit dem Wert überein, der allein aus dem Vergleich der beiden äußersten Beobachtungen folgt. Die Rechnung wird dann außerordentlich einfach. Nach einem leicht zu beweisenden Lehrsatz darf man diesen plausibelsten Wert von $u$ unmittelbar in die Gleichungen einsetzen. Das ist gleichbedeutend damit, sämtliche beobachteten Chronometerzeiten auf die Zeiten eines gedachten Chronometers zu reduzieren, dessen Vorlauf $=0$ wäre.

2) Hat man den Gleichungen einfach die Gewichte $\dfrac{1}{\theta^{\prime}-\theta}$, $\dfrac{1}{\theta^{\prime\prime}-\theta^{\prime}}$ gegeben, so ist die Einheit der Gewichte, die man für die Endergebnisse der Längenbestimmungen findet, die Genauigkeit, die man mit \emph{diesem} Chronometer bei bekanntem Gang für einen nach einem Zeitintervall von einem Tag bestimmten Längenunterschied erwarten würde (sofern die Zeiten $\theta, \theta^{\prime}, \theta^{\prime\prime}$ in Tagen ausgedrückt sind). Um jedoch die Ergebnisse \emph{verschiedener} Chronometer von ungleicher Güte vergleichen zu können, braucht man noch einen Faktor, der von der Güte des jeweiligen Chronometers abhängt. Um ihn zu finden, setzt man die Werte der Größen

\[
\begin{aligned}
&a-a^{\prime}+(\theta^{\prime}-\theta)u-x+x^{\prime}\\
&a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u-x^{\prime}+x^{\prime\prime}\\
&a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u-x^{\prime\prime}+x^{\prime\prime\prime} \quad \text{etc.}
\end{aligned}
\]
\noindent nachdem man für $u, x, x^{\prime}, x^{\prime\prime}$ usw. die gefundenen plausibelsten Werte eingesetzt hat, $=\lambda, \lambda^{\prime}, \lambda^{\prime\prime}$ usw. und

\[
\frac{\lambda\lambda}{\theta^{\prime}-\theta} + \frac{\lambda^{\prime}\lambda^{\prime}}{\theta^{\prime\prime}-\theta^{\prime}} + \frac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{\theta^{\prime\prime\prime}-\theta^{\prime\prime}} + \text{etc.} = S
\]

Ferner sei $\nu$ die Anzahl sämtlicher zuvor unbekannter Größen und $m=\BareRoot{\dfrac{S^{\prime}}{n-\nu-1}}$. Dann ist der für den jeweiligen Chronometer spezifische Faktor der Größe $\dfrac{1}{mm}$ oder $\dfrac{n-\nu-1}{S}$ proportional. Man kann $m$ als die nach einem Zeitintervall von einem Tag zu erwartende mittlere Abweichung vom mittleren Gang ansehen.

3) Die obigen Regeln gelten für einen Chronometer, dessen Gang sich nicht erheblich fortschreitend ändert. Im gegenteiligen Fall kann man sich, sofern die Beobachtungsreihe nicht übermäßig lang ist, damit begnügen, eine zur Zeit proportionale Änderung des täglichen Ganges anzunehmen. Dann ist eine weitere unbekannte Größe einzuführen, und die Gleichungen haben folgende Gestalt:

\[
\begin{aligned}
0 &= a-a^{\prime}+(\theta^{\prime}-\theta)u+(\theta^{\prime}\theta^{\prime}-\theta\theta)v-x+x^{\prime}\\
0 &= a^{\prime}-a^{\prime\prime}+(\theta^{\prime\prime}-\theta^{\prime})u+(\theta^{\prime\prime}\theta^{\prime\prime}-\theta^{\prime}\theta^{\prime})v-x^{\prime}+x^{\prime\prime}\\
0 &= a^{\prime\prime}-a^{\prime\prime\prime}+(\theta^{\prime\prime\prime}-\theta^{\prime\prime})u+(\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}-\theta^{\prime\prime}\theta^{\prime\prime})v-x^{\prime\prime}+x^{\prime\prime\prime}\\
&\text{usw.}
\end{aligned}
\]

4) Noch weiter zu gehen und eine weitere unbekannte Größe sowie Glieder der Form $(\theta^{\prime3}-\theta^3)w$ einzuführen, dürfte kaum ratsam sein. Unter anderem würde ich Chronometer, die starke, deutliche, aber ihrerseits unregelmäßige Änderungen des mittleren Ganges zeigen, lieber ganz ausschließen. Ihre Ergebnisse sind nämlich wesentlich ungenauer, und ihre \SourceLeaf{462}Genauigkeit lässt sich zum Vergleich viel schwerer in Zahlen angeben. Ich gehe daher hier auf die viel verwickeltere Theorie solcher Fälle nicht ein, da im vorliegenden Fall das Obige ausreichen wird.

4) Zur Auflösung der Gleichungen nach der Methode der kleinsten Quadrate ist es vielleicht nicht überflüssig, daran zu erinnern, dass man in den meisten Fällen die unbekannten Größen zweckmäßig aus einem bekannten (möglichst gut angenäherten) und einem unbekannten (also sehr kleinen) Teil zusammensetzt. Dieser Rat wurde zwar schon mehrfach an anderer Stelle gegeben, und der Vorteil dieses Vorgehens liegt auf der Hand. Dennoch schien es mir gut, daran zu erinnern, weil ich sehe, dass dieser Rat häufig vergessen wird. Dadurch werden die numerischen Rechnungen unnötig erschwert, und Fehler können leichter auftreten.

\Needspace{23\baselineskip}
Von den 36 Chronometern\HistoricalNote{462} habe ich die Ergebnisse für die folgenden 5 berechnet.

\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}

\endgroup
\end{center}

Zur Probe gebe ich die Rechnung für \emph{Breguet} 3056 an. Die Länge von Helgoland sei $=0$, die von Greenwich $=-x$ und die von Altona $=+y$. Bremen schließe ich hier aus, weil dort nur einmal beobachtet wurde und es daher ohnehin keine Kontrolle ermöglicht.

Die Zeiten rechne ich vom ersten Vergleich der englischen Chronometer an (Greenwich, 30. Juni, $3^{\rm u}22^{\rm m}$).

Indem ich einen gedachten Chronometer mit dem Gang $=0$ einsetze, finde ich seinen Stand.

\begin{center}
%
\end{center}

\SourceLeaf{463}
\Needspace{12\baselineskip}
Die obigen Gleichungen sind hier so beschaffen, dass $x$ und $y$ überhaupt nicht vermischt sind. Dadurch wird die weitere Rechnung noch einfacher. Für $x$ haben wir nämlich vier Bestimmungen.

\[
%
\]

Ebenso findet man

\[
y=+494^{\rm s}12 \quad \text{Gewicht } =3.83
\]
\noindent Setzt man diese Werte ein, so erhält man den Stand des gedachten Chronometers gegenüber der Helgoländer Zeit

\begin{center}
\begingroup\small\GaussNewcommand{\arraystretch}{1.25}
%
\endgroup
\end{center}

Also $S=6.00$, $m=\BareRoot{\dfrac{6.00}{13-3}}$. Daraus ergibt sich der zu erwartende mittlere Fehler für $x$: $0^{\rm s}75$, für $y$: $0^{\rm s}40$

\Needspace{19\baselineskip}
Die 5 Chronometer, für die ich die Rechnung durchgeführt habe, ergeben insgesamt

\begin{center}
%
\end{center}

\begingroup\emergencystretch=1.5em\relax
In die letzte Spalte mit der Überschrift Gewicht habe ich\newline hier $\dfrac{1}{\text{Quadr. (E.\,m.)}}$ eingetragen und somit als Einheit die Genauigkeit angesetzt, für die der zu erwartende mittlere Fehler $=1^{\rm s}$ ist. So ergibt sich zum Beispiel für Altona als zu erwartender mittlerer Fehler $=\dfrac{1^{\rm s}}{\BareRoot{58.01}}=0^{\rm s}13$. Es ist allerdings ratsamer, die Zahlen der letzten Spalte nur als Verhältniszahlen zu betrachten und die absolute Genauigkeit aus den Abweichungen der mit den einzelnen Chronometern für $x$ und $y$ gefundenen Werte von den Endergebnissen abzuleiten. Doch wird die Genauigkeit des Endergebnisses auch dann \SourceLeaf{464}noch etwas größer erscheinen, als sie wirklich ist, da die Zeitbestimmungen in Greenwich, Helgoland und Altona keine \emph{absolute} Genauigkeit haben. Deshalb müssen sich die aus dieser Quelle stammenden Fehler offenbar selbst bei noch so vielen Chronometern in den Endergebnissen auswirken.
\par\endgroup

Die Länge von Bremen lässt sich auf folgende Weise bestimmen. Setzt man die Länge $=z$ östlich von Helgoland an, so ergibt der Vergleich des Chronometers von \textsc{Breguet}

\[
-165^{\rm s}52+z
\]

\begin{center}\small
\begin{tabular}{p{0.42\linewidth} r l r}
Also aus dem vorhergehenden Vergleich & $z=225.40$ & Gewicht & $\dfrac{1}{1.4}=0.7$ \\[5pt]
aus dem folgenden Vergleich & $z=224.76$ & & $\dfrac{1}{4.5}=0.2$ \\[8pt]
\cline{2-2}\cline{4-4}
 & $225.24$ & & $0.9$ \\
\end{tabular}
\end{center}

\Needspace{17\baselineskip}
Das Gewicht $0.9$ muss noch mit $\dfrac{10}{6.00}$ multipliziert werden. So ergeben die 5 Chronometer

\begin{center}
\begin{tabular}{l|l|l}
 & & Gewicht \\
\hline
Breguet & $225.24$ & $1.5$ \\
Kessels & $225.84$ & $1.9$ \\
Barraud & $225.39$ & $3.6$ \\
Engl. 1 & $226.04$ & $2.9$ \\
---\quad 4 & $224.86$ & $4.3$ \\
\hline
 & $225.42$ & $14.2$ \\
\end{tabular}
\end{center}

Die Länge von Bremen, die hiernach $268^{\rm s}54$ westlich von Altona liegt, hängt aber natürlich weiterhin von der Zeitbestimmung in Bremen ab, und dieser Unterschied scheint mehrere Sekunden zu klein zu sein. Nach meinen Dreiecken liegt der Ansgariusthurm $273^{\rm s}51$ in Zeit westlich von Göttingen, also das Observatorium von \textsc{Olbers} $271^{\rm s}9$.
\clearpage
%
\pdfbookmark[1]{Kometenbericht (September 1827)}{de-comet1827}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-464-comet}{}
\begin{center}{\large KOMET.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Band VI. Nr. 123. Seite 43\,..\,44. 1827 September.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Beobachtungen des von \textsc{Pons} im Luchs entdeckten Kometen.\end{center}

Hofrat \textsc{Gauss} hat mir die folgenden seiner Meridianbeobachtungen geschickt.

\begin{center}
\begin{tabular}{l|l|l|l}
 & & Rektasz. Kom. & $\delta$ Kom. \\
\hline
1827 Aug. 20 & $10^{\rm u}28^{\rm m}11^{\rm s}1$ & $125^{\circ}29^{\prime}41^{\prime\prime}9$ & $+56^{\circ}21^{\prime}56^{\prime\prime}1$ \\
\hfill 21 & $37\;53.0$ & $128\;54\;42.5$ & $54\;58\;38.2$ \\
\hfill 22 & $47\;27.0$ & $132\;17\;54.6$ & $53\;23\;1.1$ \\
\end{tabular}
\end{center}

Aus diesen Beobachtungen hat Herr \textsc{Peters} folgende Bahn berechnet:

\Needspace{9\baselineskip}
\SourceLeaf{465}
Zeit des Perihels 1827 September $12.2632$ Altona.

\begin{center}
\begin{tabular}{l l l}
$P$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $255^{\circ}25^{\prime}50^{\prime\prime}$ \\
$\AscendingNode$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $150\;11\;40$ \\
$i$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $54\;27\;5\mathrm{c}$ \\
$\log q$ & \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9.21395$ \\
\end{tabular}
\end{center}

Rückläufig.

Diese Elemente geben die mittlere Beobachtung mit Abweichungen von $+5^{\prime\prime}$ in der Länge und $-4^{\prime\prime}$ in der Breite wieder.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Pallasbeobachtungen (Oktober 1827)}{de-pallas1827}
\clearpage
\fancyhead[L]{\small PALLAS.}
\hypertarget{native-465-pallas}{}
\begin{center}{\large PALLAS.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Band VI. Nr. 124 Seite 67\,..\,68. 1827 Oktober.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Pallasbeobachtungen.\end{center}

Hofrat \textsc{Gauss} hat mir die folgenden seiner Pallasbeobachtungen mitgeteilt.

\begin{center}
\begin{tabular}{l|l|l|l}
 & & Rektasz. & $\delta$ \\
\hline
1827 Aug. 31 & $11^{\rm u}16^{\rm m}2^{\rm s}0$ & $328^{\circ}19^{\prime}54^{\prime\prime}6$ & $+5^{\circ}52^{\prime}27^{\prime\prime}4$ \\
\hfill Sept. 2 & $11\;6\;42.2$ & $327\;57\;51.4$ & $5\;28\;38.2$ \\
\hfill 3 & $11\;2\;2.8$ & $327\;46\;57.4$ & $5\;16\;31.8$ \\
\hfill 4 & $10\;57\;24.2$ & $327\;36\;14.9$ & $5\;4\;21.3$ \\
\end{tabular}
\end{center}

Die erste Beobachtung ist weniger zuverlässig, weil der Planet aufgrund des großen Temperaturunterschieds zwischen draußen und drinnen äußerst schwer zu sehen war. Bei den 3 anderen Beobachtungen waren die Fenster schon lange vorher geöffnet worden, und Hofrat \textsc{Gauss} hält diese Beobachtungen für sehr gut.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Größte Sonnenhöhe (1827)}{de-sunheight1827}
\clearpage
\fancyhead[L]{\small GRÖSSTE SONNENHÖHE.}
\hypertarget{native-465-sunheight}{}
\begin{center}{\large GRÖSSTE SONNENHÖHE.}\end{center}

\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Hülfstafeln herausg. von \textsc{Schumacher} für 1827 Seite 92.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Bekanntlich erreicht die Sonne wegen der Änderung ihrer Deklination ihre größte Höhe außerhalb des Meridians, und zwar in den aufsteigenden Zeichen \emph{nach}, in den absteigenden Zeichen \emph{vor} ihrem Durchgang durch den Meridian. Der Zeitpunkt dieser größten Höhe ist bemerkenswert, weil er nach einer einfallsreichen Bemerkung von Hofrat \textsc{Gauss} bei Beobachtungen
\SourceLeaf{466}meridiannaher Sonnenhöhen dem Berechner die Mühe erspart, die Änderung der Deklination während der Beobachtungszeit zu berücksichtigen. Die Stundenwinkel dienen als Argumente der Korrekturen, mit denen man die zu anderen Zeiten als am Mittag gemessenen Höhen auf die Mittagshöhe reduziert. Man braucht die Stundenwinkel lediglich vom Zeitpunkt der größten Sonnenhöhe aus zu rechnen statt wie gewöhnlich vom wahren Mittag aus. Mit dieser einfachen Verschiebung des Nullpunkts der Stundenwinkel ist der Einfluss der Deklinationsänderung für die gesamte Beobachtungsreihe berücksichtigt. --- Die folgende Tafel gibt für jeden zehnten Tag und für alle Polhöhen von Gibraltar bis Petersburg (von $36^{\circ}$ bis $60^{\circ}$) an, was man zum Zeitpunkt des wahren Mittags hinzuzählen oder von ihm abziehen muss, um den Zeitpunkt der größten Sonnenhöhe zu erhalten. \textsc{Schumacher.}
%
\par\bigskip
\Needspace{8\baselineskip}
\hypertarget{native-466-letter}{}
\begin{center}
\parbox{.81\linewidth}{%
\centering\small
\hrule height .3pt\relax\vspace{2.5pt}
Astronomische Nachrichten Band VII. Nr. 145. Seite 15. September 1828.\par
\vspace{2.5pt}\hrule height .3pt\relax
}
\end{center}

\begin{center}[\textsc{Gauss} an \textsc{Schumacher.}]\quad 1827 Oct. 11.\end{center}

Hier sind meine bisherigen \emph{Sonnenzenitdistanzen}, die nur um die Refraktion korrigiert sind. In der nächsten Spalte steht die Parallaxe (sie ist für das Zentrum berechnet, genauer gesagt der ausgefüllten Spalte der Hülfstafeln 1821 entnommen; es ist genauer, sie für den beobachteten Rand zu nehmen, doch der Unterschied beträgt nur $\pm0^{\prime\prime}03$ und gleicht sich aus), dann die Deklination, die mit der Polhöhe $51^{\circ}31^{\prime}48^{\prime\prime}$ und dem Sonnenhalbmesser aus den Hülfstafeln von 1821 berechnet ist, dann die Differenz zu den Hülfstafeln und schließlich die Differenz, wenn man, wie sich aus allen Beobachtungen ergibt, $\mathrm{d}r=-0^{\prime\prime}77$ setzt.

\begin{center}
\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|l|l|l|l|l}
1827 Sept. 11 & U & $47^{\circ}0^{\prime}51^{\prime\prime}03$ & $6^{\prime\prime}21$ & $+4^{\circ}46^{\prime}58^{\prime\prime}75$ & $+3^{\prime\prime}65-\mathrm{d}r$ & $+4^{\prime\prime}42$ \\
\hfill 15 & U & $48\;32\;42.39$ & $6.37$ & $+3\;15\;8.57$ & $+1.85-\mathrm{d}r$ & $+2.60$ \\
\hfill 21 & O & $50\;20\;23.69$ & $6.61$ & $+0\;55\;32.74$ & $+5.36+\mathrm{d}r$ & $+4.59$ \\
\hfill 22 & O & $50\;43\;46.00$ & $6.65$ & $+0\;32\;10.20$ & $+4.90+\mathrm{d}r$ & $+4.13$ \\
\hfill 23 & O & $51\;7\;8.48$ & $6.70$ & $+0\;8\;47.50$ & $+3.40+\mathrm{d}r$ & $+2.67$ \\
\hfill Oct. 3 & U & $55\;33\;0.97$ & $7.05$ & $-3\;45\;4.43$ & $+3.63-\mathrm{d}r$ & $+4.40$ \\
\hfill 4 & U & $55\;56\;13.95$ & $7.08$ & $-4\;8\;17.11$ & $+1.91-\mathrm{d}r$ & $+2.68$ \\
\hfill 5 & O & $55\;47\;23.33$ & $7.12$ & $-4\;31\;30.25$ & $+3.55+\mathrm{d}r$ & $+2.78$ \\
\end{tabular}
\endgroup
\end{center}

Die $0^{\prime\prime}77$, um die ich den Sonnenhalbmesser vermindern muss, hängen vielleicht zum Teil davon ab, dass beim Urteil über die Halbierung des Fadenintervalls, bei dem eine Hälfte hell und die andere dunkel ist, etwas Individuelles einfließt.

Ich übersende Ihnen hier außerdem meine Ceresbeobachtungen.

\begin{center}
\begin{tabular}{l|l|l|l}
1827 Sept. 27 & $12^{\rm u}11^{\rm m}28^{\rm s}7$ M. Z. & $8^{\circ}50^{\prime}36^{\prime\prime}1$ & $-13^{\circ}14^{\prime}56^{\prime\prime}1$ \\
\hfill Oct. 3 & $11\;42\;50.2$ & $7\;34\;37.6$ & $-13\;41\;34.8$ \\
\hfill 4 & $11\;38\;3.7$ & $7\;21\;56.4$ & $-13\;45\;6.0$ \\
\hfill 5 & $11\;33\;17.7$ & $7\;9\;22.8$ & $-13\;48\;24.9$ \\
\hfill 6 & $11\;28\;31.9$ & $9\;56\;52.9$ & $-13\;51\;37.1$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Beobachtungen der Ceres in Göttingen (1829)}{de-ceres1829}
\clearpage
\fancyhead[L]{\small CERES PALLAS.}
\SourceLeaf{467}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Band VII. Nr. 161. Seite 329. 1829 Juni.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}[Beobachtungen der \emph{Ceres} in Göttingen von \textsc{Gauss.}]\end{center}

\begin{center}
\begin{tabular}{l|l|l|l}
1829 & Mittlere Zeit & Rektaszension & Nördliche Deklination \\
\hline
Januar 22 & $10^{\rm u}21^{\rm m}46^{\rm s}2$ & $97^{\circ}24^{\prime}25^{\prime\prime}0$ & $30^{\circ}22^{\prime}0^{\prime\prime}4$ \\
\hfill 25 & $10\;7\;41.4$ & $96\;50\;4.0$ & $30\;30\;8.3$ \\
Februar 11 & $8\;52\;51.7$ & $94\;49\;55.8$ & $30\;58\;55.4$ \\
\hfill 19 & $8\;20\;52.8$ & $94\;41\;58.8$ & $31\;4\;46.7$ \\
März 5 & $7\;29\;47.9$ & $95\;41\;35.9$ & $31\;6\;19.2$ \\
\hfill 14 & $6\;59\;57.5$ & $97\;5\;4.0$ & $31\;2\;42.0$ \\
\hfill 16 & $6\;53\;37.2$ & $97\;27\;56.7$ & \\
\hfill 18 & $6\;47\;22.3$ & $97\;52\;14.5$ & $30\;59\;55.9$ \\
\end{tabular}
\end{center}

Anhaltend ungünstiges Wetter verhinderte die Beobachtung der Opposition.

\clearpage
%
\pdfbookmark[1]{Gauss an Schumacher (20. Juli 1830)}{de-cerespallas1830}
\clearpage
\fancyhead[L]{\small CERES PALLAS.}
\hypertarget{native-467-letter}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Band VIII. Nr. 185. Seite 321. 1830 August.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Auszug aus einem Schreiben von Herrn Hofrat \textsc{Gauss} an den Herausgeber.\quad Göttingen, 20. Juli 1830.\end{center}

Ich sende Ihnen hier meine Beobachtungen von \emph{Ceres} und Pallas bei den diesjährigen Oppositionen.

\begin{center}
\emph{Ceres.}

\begin{tabular}{l|l|l|l}
1830 & Mittlere Zeit & Rektaszension & Deklination \\
\hline
April 24 & $12^{\rm u}39^{\rm m}21^{\rm s}9$ & $222^{\circ}20^{\prime}25^{\prime\prime}8$ & $4^{\circ}18^{\prime}27^{\prime\prime}6$ S. \\
\hfill 25 & $34\;33.0$ & $7\;9.1$ & $16\;45.0$ \\
\hfill 26 & $29\;44.3$ & $221\;53\;54.1$ & $15\;9.0$ \\
\hfill 27 & $24\;54.7$ & $40\;27.3$ & $13\;38.8$ \\
\hfill 28 & $20\;5.0$ & $26\;58.3$ & $12\;14.6$ \\
\hfill 29 & $15\;15.3$ & $13\;28.8$ & $10\;52.4$ \\
\hfill 30 & $10\;25.1$ & $220\;59\;52.5$ & $9\;37.2$ \\
Mai 2 & $0\;44.7$ & $32\;39.1$ & $7\;29.2$ \\
\hfill 5 & $11\;46\;14.9$ & $219\;52\;0.7$ & $5\;2.0$ \\
\end{tabular}
\end{center}

\begin{center}
Beobachtungen der \emph{Pallas} in Göttingen.

\begin{tabular}{l|l|l|l}
1830 & Mittlere Zeit & Rektaszension & Deklination \\
\hline
April 24 & $13^{\rm u}0^{\rm m}9^{\rm s}1$ & $227^{\circ}33^{\prime}5^{\prime\prime}2$ & $22^{\circ}38^{\prime}1^{\prime\prime}6$ N. \\
\hfill 25 & $12\;55\;26.1$ & $21\;17.4$ & $49\;48.7$ \\
\hfill 26 & $50\;42.4$ & $9\;17.7$ & $23\;1\;16.3$ \\
\hfill 27 & $45\;58.5$ & $226\;57\;15.4$ & $12\;19.4$ \\
\hfill 28 & $41\;14.1$ & $45\;6.1$ & $22\;58.4$ \\
\hfill 29 & $36\;29.3$ & $32\;51.7$ & $33\;23.1$ \\
\hfill 30 & $81\;44.3$ & $20\;33.1$ & $43\;21.8$ \\
\end{tabular}
\end{center}

Den Eintritt bei der neulich am Tag gesehenen Bedeckung von Aldebaran habe ich sehr gut beobachtet:

\begin{center}16. Juli. Eintritt von $\alpha$ Tauri am hellen Mondrand $0^{\rm u}44^{\rm m}44^{\rm s}0$ mittlerer Zeit.\end{center}

Gleich danach verdunkelten Wolken den Himmel, und der Mond war nicht wieder zu sehen.
\clearpage
%
\pdfbookmark[1]{Gauss an Schumacher (12. Mai 1832)}{de-mercury1832}
\clearpage
\fancyhead[L]{\small BEOBACHTUNGEN.}
\SourceLeaf{468}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band X. Nr. 225. Seite 143. 3. Juli 1832.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}[\textsc{Gauss} an \textsc{Schumacher.}]\quad Göttingen, 12. Mai 1832.\end{center}

{\rightskip=0pt plus 1em Beim letzten Merkurdurchgang habe ich die erste Berührung beim Eintritt wegen einer Wolke verpasst und die zweite durch einen Zufall. Den Austritt habe ich dagegen beobachtet\par}

\begin{center}
\begin{tabular}{ll}
innere Berührung beim Austritt \mbox{.\,.\,.\,.\,.\,.\,.} & $4^{\rm u}25^{\rm m}32^{\rm s}1$ \\
äußere Berührung \mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4\;28\;22.5$ \\
\end{tabular}
\end{center}

Außerdem habe ich seine Kulmination am Meridiankreis beobachtet

\medskip
\noindent 5. Mai. Rektasz.\quad $2^{\rm u}49^{\rm m}50^{\rm s}36$\par
\noindent $\delta+16^{\circ}28^{\prime}43^{\rm s}6$ der Nullpunkt aus dem Nadir bestimmt.\par
\noindent\hspace*{1em}---\quad ---\quad $44.4$ der Nullpunkt aus $\alpha$ Can. min. mit der Dekl. von $\alpha$ aus \textsc{Enckes} \mbox{I. B.}

\clearpage
%
\pdfbookmark[1]{Opposition der Pallas (1834)}{de-pallas1834}
\clearpage
\hypertarget{native-468-pallas}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XI. Nr. 262. Seite 403. 9. Juli 1834.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Opposition der \emph{Pallas} 1834.\end{center}

Von Herrn Hofrat \textsc{Gauss} in Göttingen habe ich die folgenden Beobachtungen der Pallas erhalten, die er mit dem Meridiankreis gemacht hat. Wir haben hier keine erhalten.

\begin{center}
\begin{tabular}{l|l|l}
1834 Febr. 6 & $8^{\rm u}41^{\rm m}47^{\rm s}02$ & $-20^{\circ}44^{\prime}23^{\prime\prime}7$ \\
\hfill 9 & $8\;39\;39.10$ & $-19\;41\;52.9$ \\
\hfill 10 & $8\;38\;57.80$ & $-19\;20\;0.3$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Sternbedeckung an der Göttinger Sternwarte (1838)}{de-occultation1838}
\clearpage
\hypertarget{native-468-occultation}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XVI. Nr. 361. Seite 5. 18. Oktober 1838.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}\emph{Sternbedeckung}, beobachtet an der Göttinger Sternwarte.\end{center}

\begin{center}
\setlength{\tabcolsep}{2pt}
\begin{tabular}{llll}
Eintritt von $\chi$ Leonis am 27. Juni 1838. & $10^{\rm u}9^{\rm m}17^{\rm s}7$ & M. Z. & \textsc{Gauss.} \\
 & $10\;9\;16.9$ & --- & \textsc{Goldschmidt.} \\
\end{tabular}
\end{center}

Durch die Güte von Herrn Hofrat und Ritter \textsc{Gauss} mitgeteilt.
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage
%
\pdfbookmark[1]{Beobachtung der Sonnenfinsternis in Göttingen (15. März 1838)}{de-eclipse1838}
\clearpage
\fancyhead[L]{\small BEOBACHTUNGEN.}
\SourceLeaf{469}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XVI. Nr. 378. Seite 303. 30. Mai 1839.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Herr Hofrat \textsc{Gauss} konnte in Göttingen nur den Beginn dieser Sonnenfinsternis um
\begin{center}15. März 1838.\quad $3^{\rm u}59^{\rm m}9^{\rm s}6$ mittlere Zeit\end{center}
\noindent beobachten. Von der Mitte der Finsternis an verdeckten Wolken die Sonne.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Bedeckung von 42 Omega Strich Geminorum (1841)}{de-occultation1841}
\clearpage
\hypertarget{native-469-occultation}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XVIII. Nr. 430. Seite 367. 5. August 1841.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Herr Hofrat \textsc{Gauss} beobachtete am 23. Mai 1841 in Göttingen den Austritt von $42\omega^{\prime}$ Gemin. um $9^{\rm u}32^{\rm m}10^{\rm s}6$ mittlerer Zeit, da ungünstiges Wetter die Beobachtung des Eintritts verhinderte. Herr Dr. \textsc{Goldschmidt} beobachtete diesen Austritt $0^{\rm s}3$ früher.
\begin{flushright}\textsc{Schumacher.}\end{flushright}

\clearpage
%
\pdfbookmark[1]{Mitteilung über Goldschmidts Kometenbeobachtungen}{de-goldschmidtobs1842}
\clearpage
\hypertarget{native-469-notice1842}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XX. Nr. 465. Seite 160. 5. Januar 1842.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

[Mitteilung der von \textsc{Goldschmidt} ausgeführten Beobachtungen des \emph{Kometen.}]

\clearpage
%
\pdfbookmark[1]{Mitteilung über Goldschmidts elliptische Elemente (1844)}{de-goldschmidtelements1844}
\bigskip
\hypertarget{native-469-notice1844}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXI. Nr. 494. Seite 221. 222. 18. Januar 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

[Mitteilung der von Dr. \textsc{Goldschmidt} berechneten elliptischen Elemente des Kometen.]

\clearpage
%
\pdfbookmark[1]{Gauss an Schumacher (17. Januar 1844)}{de-cometletterjan1844}
\clearpage
\hypertarget{native-469-letter}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomisehe Nachrichten. Band XXI. Nr. 495. S. 235..238. 8. Februar 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}[\textsc{Gauss} an \textsc{Schumacher.}]\quad Göttingen, 17. Januar 1844.\end{center}

Anbei sende ich Ihnen eine Ephemeride des \emph{Kometen}, die Herr Dr. \textsc{Goldschmidt} nach seinen zweiten Elementen berechnet hat. Ich zweifle nicht daran, dass man den Kometen damit immer leicht finden kann, sofern sein Licht nicht so schwach wird, dass er nicht mehr zu sehen ist.

\Needspace{3\baselineskip}
\SourceLeaf{470}
Herr Dr. \textsc{Goldschmidt} wird den Vergleich dieser zweiten Elemente mit sämtlichen ihm bekannt gewordenen Beobachtungen unverzüglich abschließen.

Meine eigene Beobachtung vom 11. Januar lautet:
\begin{center}
\begin{tabular}{l|l|l|l}
1844 Januar 11 & $9^{\rm u}23^{\rm m}41^{\rm s}.8$ & $77^{\circ}8^{\prime}49^{\prime\prime}4$ & ---\quad ---\quad --- \\
 & $9\;23\;47.5$ & ---\quad ---\quad --- & $+3^{\circ}32^{\prime}26^{\prime\prime}7$ \\
\end{tabular}
\end{center}

Die Deklination bleibt etwas ungewiss. Der geringe Unterschied zwischen den Zeiten, für die Rektaszension und Deklination gelten, rührt daher, dass die Rektaszension auf drei Beobachtungen beruht, die Deklination auf zwei, und dass die dritte Beobachtung, die nur für die Rektaszension brauchbar ist, \emph{nahe}, aber \emph{nicht genau}, in der Mitte zwischen den beiden anderen liegt.

Ich habe die Chronometer eines Handwerkers aus Hannover jetzt hier zur Prüfung, allerdings erst seit 4 oder 5 Tagen. In dieser Zeit war ihr Gang ausgezeichnet gleichmäßig, obwohl sich in so kurzer Zeit noch wenig entscheiden lässt.

Schließlich merke ich noch an, dass sich meine Beobachtung vom 13. Dezember bei der neuen Reduktion geringfügig geändert hat, allein wegen eines Fehlers bei der \emph{Reduktion des Sterns}. Sie lautet jetzt:
\begin{center}
\begin{tabular}{l|l|l|l}
1842 Dezember 13 & $9^{\rm u}35^{\rm m}15^{\rm s}.9$ & ---\quad ---\quad --- & $+3^{\circ}39^{\prime}28^{\prime\prime}6$ \\
 & $9\;43\;13.7$ & $78^{\circ}45^{\prime}38^{\prime\prime}0$ & ---\quad ---\quad --- \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Schumachers Kometenbericht (17. Februar 1844)}{de-cometreportfeb1844}
\clearpage
\hypertarget{native-470-report}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXI. Nr. 496. Seite 247. 17. Februar 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Herr Hofrat \textsc{Gauss} hat mir in einem Brief vom 16. die folgenden Beobachtungen des Kometen geschickt:
\begin{center}
\begin{tabular}{l|l|l|l}
1844 Januar 15 & $8^{\rm u}18^{\rm m}17^{\rm s}8$ m. Z. & AR.: $77^{\circ}20^{\prime}59^{\prime\prime}6$ & $\delta$: ---\quad ---\quad --- \\
 & $8\;10\;44.5$\quad --- & AR.: ---\quad ---\quad --- & $\delta$: $+3^{\circ}49^{\prime}47^{\prime\prime}3$ \\
\end{tabular}
\end{center}

Dr. \textsc{Goldschmidt} hatte die Position eines Sterns für diesen Tag zu $78^{\circ}17^{\prime}2^{\prime\prime}3$ $+3^{\circ}51^{\prime}2^{\prime\prime}9$ berechnet. Der Komet ging diesem Stern um $8^{\rm u}18^{\rm m}17^{\rm s}8$ um $3^{\prime}34^{\prime\prime}18$ voraus und stand um $8^{\rm u}10^{\rm m}44^{\rm s}5$ mittlerer Zeit $1^{\prime}15^{\prime\prime}6$ weiter südlich. Herr Hofrat \textsc{Gauss} hält die Beobachtung für so gut, wie er sie bei der großen Lichtschwäche des Kometen mit dem Ringmikrometer machen konnte, vorausgesetzt selbstverständlich, dass die Position des Sterns gut bestimmt ist.

In einem späteren Brief vom 21. hat Herr Hofrat \textsc{Gauss} mir freundlicherweise den Vergleich mit den zweiten Elementen von \textsc{Goldschmidt} mitgeteilt.
\begin{flushright}\textsc{Schumacher.}\end{flushright}
\clearpage
%
\pdfbookmark[1]{Beobachtung der Mondfinsternis vom 31. Mai 1844 in Göttingen}{de-lunareclipse1844}
\clearpage
\fancyhead[L]{\small BEOBACHTUNGEN.}
\SourceLeaf{471}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 506. Seite 31. 20. Juni 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}
Beobachtung der Mondfinsternis vom 31. Mai 1844 in Göttingen.\\
Die Zeiten sind in Sternzeit angegeben.
\end{center}

\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{5pt}
\endgroup\end{center}

Während der totalen Finsternis erschien der vom Mittelpunkt des Schattens entfernte Mondrand in einem schönen hellen Blau, der übrige Mond in dunklem Kupferrot.
\begin{flushright}\textsc{Gauss.}\end{flushright}
\clearpage
%
\pdfbookmark[1]{Beobachtungen und Elemente des Kometen (1. August 1844)}{de-cometaug1844observations}
\clearpage
\fancyhead[L]{\small KOMET.}
\GaussNewcommand{\CometFourSevenTwoDecl}{\hbox{\vrule width0pt height8bp depth0pt\pdfliteral{q 0 g 4.909091 8.000000 m 4.000000 7.090909 l 4.000000 6.909091 l 3.818182 6.727273 l 3.818182 6.545455 l 1.818182 4.545455 l 1.454545 4.545455 l 1.272727 4.363636 l 1.090909 4.363636 l 0.363636 3.636364 l 0.363636 3.454545 l 0.181818 3.272727 l 0.181818 3.090909 l 0.000000 2.909091 l 0.000000 1.636364 l 0.181818 1.454545 l 0.181818 1.272727 l 1.090909 0.363636 l 1.818182 0.363636 l 2.000000 0.181818 l 2.181818 0.181818 l 2.363636 0.363636 l 3.272727 0.363636 l 3.636364 0.727273 l 3.818182 0.727273 l 4.181818 1.090909 l 4.181818 1.818182 l 4.363636 2.000000 l 4.363636 2.181818 l 4.181818 2.363636 l 4.181818 2.545455 l 4.000000 2.727273 l 4.000000 3.090909 l 4.181818 3.272727 l 4.363636 3.272727 l 4.909091 3.818182 l 5.272727 3.818182 l 5.454545 4.000000 l 5.636364 4.000000 l 6.000000 4.363636 l 6.000000 4.545455 l 6.363636 4.909091 l 6.545455 4.909091 l 6.727273 5.090909 l 6.909091 5.090909 l 7.818182 6.000000 l 8.000000 6.000000 l 8.000000 6.181818 l 8.181818 6.363636 l 8.363636 6.363636 l 8.545455 6.545455 l 8.545455 6.727273 l 8.727273 6.909091 l 8.545455 7.090909 l 8.727273 7.272727 l 8.545455 7.454545 l 8.000000 7.454545 l 7.636364 7.818182 l 6.545455 7.818182 l 6.363636 7.636364 l 6.181818 7.818182 l 6.000000 7.818182 l 5.818182 8.000000 l h 1.454545 3.636364 m 1.636364 3.818182 l 2.363636 3.818182 l 2.545455 3.636364 l 2.909091 3.636364 l 3.272727 3.272727 l 3.272727 2.909091 l 3.454545 2.727273 l 3.454545 2.181818 l 3.272727 2.000000 l 3.272727 1.818182 l 3.090909 1.636364 l 3.090909 1.454545 l 2.545455 0.909091 l 1.636364 0.909091 l 1.454545 1.090909 l 1.272727 1.090909 l 0.727273 1.636364 l 0.727273 3.090909 l 1.272727 3.636364 l h 3.272727 5.090909 m 3.454545 5.272727 l 3.636364 5.272727 l 3.818182 5.090909 l 3.818182 4.909091 l 3.272727 4.363636 l 2.909091 4.363636 l 2.727273 4.545455 l 2.727273 4.727273 l 3.090909 5.090909 l h 7.090909 7.272727 m 7.454545 7.272727 l 7.636364 7.090909 l 4.727273 4.181818 l 4.545455 4.181818 l 3.818182 3.454545 l 3.636364 3.454545 l 3.272727 3.818182 l 3.818182 4.363636 l 4.000000 4.363636 l 4.545455 4.909091 l 4.727273 4.909091 l 4.909091 5.090909 l 4.909091 5.272727 l 5.272727 5.636364 l 5.454545 5.636364 l h 5.454545 7.272727 m 5.818182 7.272727 l 6.000000 7.090909 l 4.727273 5.818182 l 4.545455 5.818182 l 4.363636 5.636364 l 4.181818 5.636364 l 4.000000 5.818182 l h f* Q}\kern8.909091bp}}
\GaussNewcommand{\CometFourSevenTwoAR}{\hbox{\vrule width0pt height8bp depth0pt\pdfliteral{q 0 g 5.454545 8.000000 m 5.272727 7.818182 l 4.909091 7.818182 l 4.363636 7.272727 l 4.363636 7.090909 l 1.636364 4.363636 l 1.272727 4.363636 l 1.090909 4.181818 l 0.909091 4.181818 l 0.181818 3.454545 l 0.181818 2.909091 l 0.000000 2.727273 l 0.000000 1.636364 l 0.181818 1.454545 l 0.181818 1.272727 l 1.090909 0.363636 l 1.454545 0.363636 l 1.636364 0.181818 l 2.545455 0.181818 l 2.727273 0.363636 l 3.090909 0.363636 l 3.272727 0.545455 l 3.454545 0.545455 l 4.000000 1.090909 l 4.000000 1.636364 l 4.181818 1.818182 l 4.181818 2.363636 l 4.000000 2.545455 l 4.000000 2.909091 l 4.545455 3.454545 l 4.727273 3.454545 l 5.090909 3.818182 l 5.454545 3.818182 l 6.000000 4.363636 l 6.181818 4.363636 l 6.363636 4.545455 l 6.363636 4.727273 l 6.909091 5.272727 l 7.090909 5.272727 l 7.272727 5.454545 l 7.454545 5.454545 l 7.454545 5.636364 l 8.363636 6.545455 l 8.545455 6.545455 l 8.727273 6.727273 l 8.727273 7.272727 l 8.363636 7.636364 l 8.181818 7.636364 l 8.000000 7.454545 l 7.818182 7.454545 l 7.454545 7.818182 l 6.727273 7.818182 l 4.909091 6.000000 l 4.909091 5.818182 l 4.363636 5.272727 l 4.181818 5.272727 l 3.454545 4.545455 l 3.272727 4.545455 l 2.909091 4.181818 l 2.727273 4.181818 l 2.545455 4.363636 l 2.545455 4.545455 l 3.272727 5.272727 l 3.454545 5.272727 l 4.545455 6.363636 l 4.545455 6.545455 l 5.272727 7.272727 l 5.454545 7.272727 l 5.636364 7.454545 l 5.818182 7.454545 l 6.000000 7.636364 l 6.000000 7.818182 l 5.818182 8.000000 l h 1.636364 3.636364 m 1.818182 3.818182 l 2.545455 3.818182 l 3.454545 2.909091 l 3.454545 2.181818 l 3.272727 2.000000 l 3.272727 1.636364 l 3.090909 1.454545 l 3.090909 1.272727 l 2.727273 0.909091 l 1.454545 0.909091 l 0.545455 1.818182 l 0.545455 2.545455 l 0.727273 2.727273 l 0.727273 2.909091 l 1.454545 3.636364 l h 7.090909 7.090909 m 7.272727 7.272727 l 7.454545 7.272727 l 7.636364 7.090909 l 7.636364 6.909091 l 6.000000 5.272727 l 5.818182 5.272727 l 4.727273 4.181818 l 4.545455 4.181818 l 4.181818 3.818182 l 4.181818 3.636364 l 3.818182 3.272727 l 3.636364 3.272727 l 3.272727 3.636364 l 5.272727 5.636364 l 5.454545 5.636364 l 6.909091 7.090909 l h f* Q}\kern8.909091bp}}

\hypertarget{native-471-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 511. S. 111. 112. 1. August 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Beobachtungen und Elemente des \emph{Kometen.}\end{center}

Herr Hofrat \textsc{Gauss} hat an der Göttinger Sternwarte bei durchweg günstigen atmosphärischen Bedingungen die folgende Beobachtung des Kometen gemacht:

\Needspace{5\baselineskip}
\SourceLeaf{472}
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Juli 23. & $10^{\rm u}\ 46^{\rm m}\ 32^{\rm s}$ m. Z. & Dekl. \CometFourSevenTwoDecl & $=+36^{\circ}\ 29^{\prime}\ 51^{\prime\prime}2$ \\
 & $10\ 56\ 4$\quad --- & AR. \CometFourSevenTwoAR & $=226\ 7\ 13.8$ \\
\end{tabular}
\end{center}

Die Rektaszension beruht auf 4 Vergleichen, die Deklination nur auf einem.

\clearpage
%
\pdfbookmark[1]{Mitteilung über Goldschmidts Kometenelemente (17. August 1844)}{de-cometaug1844notice}
\bigskip
\hypertarget{native-472-notice}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 512. S. 115. 116. 17. August 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

[Mitteilung der von Dr. \textsc{Goldschmidt} berechneten Elemente des Kometen.]

\clearpage
%
\pdfbookmark[1]{Gauß’ Kometenbeobachtungen vom 8. und 10. August 1844}{de-cometaug1844gauss}
\clearpage
\hypertarget{native-472-august}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 513. S. 141..144. 22. August 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 8. Aug. 1844.\end{flushright}

Seit dem 23. des vorigen Monats habe ich den Kometen zwar an mehreren Abenden kurz gesehen, doch erst gestern konnte ich wieder eine Beobachtung machen. Schon beim dritten Vergleich zogen aber erneut Wolken auf, die weitere Beobachtungen unmöglich machten. Ich erhielt die folgenden Werte, wobei ich zwei Sterne aus \textsc{Bessels} Zone Nr. 364 zum Vergleich heranzog.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Aug. 7. & $9^{\rm u}\ 16^{\rm m}\ 29^{\rm s}$ M. Z. & A. R. & $=213^{\circ}\ 52^{\prime}\ 6^{\prime\prime}8$ \\
 & $9\ 24\ 48\mathord{\cdot}$\quad --- & Dekl. & $=+24\ 50\ 21.5$ \\
\end{tabular}
\end{center}

{\rightskip=0pt plus 1em Nach einer groben Überschlagsrechnung ergeben die parabolischen Elemente von Dr. \textsc{Goldschmidt} eine um $10^{\prime\prime}$ größere Rektaszension und eine um $16^{\prime\prime}$ kleinere Deklination.\par}

\begin{flushright}Göttingen, 10. Aug. 1844.\end{flushright}

Ich sende Ihnen erneut eine Positionsbestimmung des Kometen, die ich gestern Abend vorgenommen habe. Zum Vergleich dienten 2 Sterne aus \textsc{Bessels} Zone 364, der erste auch aus Zone 460.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llll}
1844 Aug. 9. & $9^{\rm u}\ 36^{\rm m}\ 54^{\rm s}$ M. Z. & G. R. & $212^{\circ}\ 40^{\prime}\ 23^{\prime\prime}8$ \\
 & $9\ 35\ 8$\quad --- & Abw. & $23\ 18\ 16.6$ \\
\end{tabular}
\end{center}

\textsc{Goldschmidts} Elemente ergeben eine um $5^{\prime\prime}$ größere Rektaszension und eine um $16^{\prime\prime}$ kleinere Deklination.
\clearpage
%
\pdfbookmark[1]{Gauß an Schumacher (18. August 1844)}{de-cometaug18}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-472-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 514. S. 165. 166. 18. Aug. 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 18. August 1844.\end{center}

Ich sende Ihnen noch ein paar Kometenbeobachtungen. Bei dem durchweg ungünstigen Wetter habe ich selbst diese dürftigen Beobachtungen nur mit Mühe machen können:

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|c|c|c}
1844 & \shortstack{Mittlere Zeit\\in Göttingen} & Rektaszension & \shortstack{Nördliche\\Deklination} \\\hline
Aug. 11 & $9^{\rm u}\ 28^{\rm m}\ 16^{\rm s}$ & $211^{\circ}\ 34^{\prime}\ 13^{\prime\prime}6$ & ---\quad ---\quad --- \\
 & $9\ 31\ 48$ & ---\quad ---\quad --- & $21^{\circ}\ 48^{\prime}\ 12^{\prime\prime}6$ \\
17 & $8\ 34\ 23$ & $208\ 42\ 2.3$ & ---\quad ---\quad --- \\
 & $8\ 36\ 8$ & ---\quad ---\quad --- & $17\ 28\ 22.6$ \\
\end{tabular}
\end{center}

\Needspace{6\baselineskip}
\SourceLeaf{473}
Am 11. dienten drei Sterne, die dem Kometen folgten, zum Vergleich. Der zweite wird mit dem Stern identisch sein, der in \textsc{Bessels} Zone 460 wie folgt angegeben ist
\[
\begin{array}{c|c|c|c}
8.\,9 & 4 & 14^{\rm u}\ 7^{\rm m}\ 50^{\rm s}54 & 21^{\circ}\ 50^{\prime}\ 21^{\prime\prime}9
\end{array}
\]
\noindent sofern man annimmt, dass die Beobachtung am dritten statt am vierten Faden gemacht wurde und die Uhrzeit deshalb irrtümlich um das Fadenintervall vermindert abgedruckt ist. Meine oben angegebene Rektaszension beruht auf dieser Hypothese, deren Richtigkeit ich noch nicht bestätigen konnte, und auf der Annahme, dass die von \textsc{Bessel} verwendete Reduktionszahl $15^{\rm s}46$ oder die unmittelbar beobachtete Antrittszeit $14^{\rm u}\ 8^{\rm m}\ 6^{\rm s}0$ war. Würde man den zweiten Stern ganz ausschließen, wäre die Rektaszension des Kometen um $4^{\prime\prime}2$ größer und müsste folglich mit $211^{\circ}\ 34^{\prime}\ 17^{\prime\prime}8$ angesetzt werden. Die Parabel von Dr. \textsc{Goldschmidt} stimmt noch immer recht gut mit den Beobachtungen überein.

Am 17. August wurde Piazzi XIII. 280 zum Vergleich verwendet. Die Rektaszension beruht jedoch nur auf einem einzigen Vergleich.

\clearpage
%
\pdfbookmark[1]{Auszüge aus Gauß’ Kometenbriefen vom September 1844}{de-cometsep1844}
\clearpage
\hypertarget{native-473-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 516. S. 189..192. 3. Oktober 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}1. September 1844.\end{flushright}

Gestern Abend konnte ich nach langer Unterbrechung wieder ein paar Vergleiche des Kometen mit benachbarten Fixsternen machen. Sie eigneten sich aber nur zur Bestimmung der Rektaszension

\begin{center}
1844 August 31.\quad $8^{\rm u}\ 25^{\rm m}\ 57^{\rm s}$ m. Z.\quad Rektasz. $203^{\circ}\ 45^{\prime}\ 8^{\rm u}3$
\end{center}

Die Parabel von Dr. \textsc{Goldschmidt} stimmt damit noch bis auf eine Sekunde überein.

Ich merke noch an, dass bei \textsc{Goldschmidts} Formeln zur Berechnung der Koordinaten, wie sie in Nr. 512 der A. N. abgedruckt sind, noch der Radiusvektor als Faktor hinzukommen muss.

\begin{flushright}Göttingen, Sept. 3.\end{flushright}

Ich schicke Ihnen noch eine Kometenbeobachtung.

\begin{center}
1844 Sept. 2.\quad $8^{\rm u}\ 27^{\rm m}\ 11^{\rm s}$\quad Rektasz. $=203^{\circ}\ 11^{\prime}\ 0^{\prime\prime}2$\\[2pt]
Dekl. $=+7^{\circ}\ 6^{\prime}\ 32^{\prime\prime}1$
\end{center}

Sie beruht auf zwei Vergleichen mit einem Stern 9. Größe aus \textsc{Bessels} Zonen 83 und 160 und mit den beiden \textsc{Piazzi}schen Sternen XIII, 194 und 208. --- Die Rektaszension des zweiten Sterns (XIII, 194) hat bei mir einige Bedenken geweckt, und es scheint fast, als hätte der Stern eine Eigenbewegung. Die Zeitdifferenz zwischen dem zweiten und dritten Stern ist wie folgt angegeben

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
in der Hist. Céleste & $2^{\rm m}\ 26^{\rm s}00$ & \\
in \textsc{Zachs} Katalog & $2\ 26.11$ & \\
in \textsc{Piazzis} Katalog, 1. Aufl. & $2\ 26.04$ & jeder Stern 4-mal \\
\hphantom{in \textsc{Piazzis} Katalog, }2. Aufl. & $2\ 26.31$ & jeder Stern 10-mal beob. \\
in \textsc{Bessels} Zone 160. & $2\ 27.00$ & \\
meine beiden Durchgänge ergeben & $2\ 27.64$ & \\
\end{tabular}
\end{center}

\Needspace{6\baselineskip}
\SourceLeaf{474}
Die Differenz scheint also zuzunehmen, obwohl die jährliche Präzession für XIII. 208 um ein paar Hundertstel einer Bogensekunde kleiner ist als für XIII, 194. --- Für die obige Positionsbestimmung des Kometen habe ich nur die \textsc{Bessel}schen Beobachtungen der drei Sterne verwendet und das Mittel aus allen Ergebnissen angesetzt. Würde ich bei den Rektaszensionen das Ergebnis aus XIII, 194 ausschließen, ergäbe sich
\[
203^{\circ}\ 10^{\prime}\ 57^{\prime\prime}2
\]
\noindent Bei der Reduktion ist die Refraktion übrigens genau berücksichtigt. --- \textsc{Goldschmidts} Parabel gibt die Rektaszension noch gut wieder, ergibt aber eine um 1 Minute zu kleine Deklination.

\begin{flushright}Göttingen, Sept. 6.\end{flushright}

Auch gestern habe ich den Kometen beobachtet. Ich konnte aber nur einen Durchgang erfassen, der auch nur für die \emph{Deklination} brauchbar war. Das unter Berücksichtigung der Rektaszension beobachtete Ergebnis war

\begin{center}
1844 Sept. 5.\quad $7^{\rm u}\ 56^{\rm m}\ 56^{\rm s}$ m. Z.\quad Dekl. des Kometen $+5^{\circ}\ 21^{\prime}\ 20^{\prime\prime}2$
\end{center}

\textsc{Goldschmidts} Parabel ergibt $1^{\prime}\ 5^{\prime\prime}$ weniger.

\begin{flushright}Göttingen, Sept. 8.\end{flushright}

Heute schicke ich Ihnen meine Kometenbeobachtung von vorgestern:

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
1844 Sept. 6. & $8^{\rm u}\ 1^{\rm m}\ 53^{\rm s}$ & Rektaszension $202^{\circ}\ 7^{\prime}\ 6^{\prime\prime}7$ \\
 & $8\ 8\ 7$ & Nördl. Deklination $4\ 46\ 25.6$ \\
\end{tabular}
\end{center}

Die Rektaszension beruht auf vier, die Deklination auf zwei Vergleichen.

Gestern Abend war der Himmel bedeckt.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\clearpage
%
\pdfbookmark[1]{Gauß’ Briefe über De Vicos Kometen (Oktober und November 1844)}{de-cometdevico}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-474-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXII. Nr. 521. S. 277. 278. 28. November 1844.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 15. Oktober und 11. November 1844.\end{flushright}

Am 6. Oktober habe ich den \emph{Kometen} ein paarmal mit Ceti 200 \textsc{Bode} verglichen. Aus diesen Vergleichen lässt sich nur die Rektaszension mit Sicherheit ableiten.

\begin{center}
1844 Oktober 6.\quad $10^{\rm u}\ 40^{\rm m}\ 32^{\rm s}$ m. Z.\quad Rektasz. $18^{\circ}\ 50^{\prime}\ 51^{\prime\prime}1$
\end{center}

Für die Sterne, mit denen ich den Kometen am 14. Oktober verglichen habe, lege ich aufgrund der verschiedenen neueren Meridianbeobachtungen die folgenden scheinbaren Positionen am Beobachtungstag zugrunde:

\begin{center}
\setlength{\tabcolsep}{3pt}

\end{center}
\noindent Damit finde ich als Position des Kometen

\begin{center}
\setlength{\tabcolsep}{3pt}
%
\end{center}

\Needspace{7\baselineskip}
\SourceLeaf{475}
Dr. \textsc{Goldschmidt} hat für den Kometen folgende elliptische Elemente berechnet:

\begin{center}
Periheldurchgang 1844 Sept. 2.49152 mittlere Berliner Zeit.
\end{center}
{\small
\[
\left.%
\end{center}

\Needspace{14\baselineskip}
Die siderische Umlaufzeit, die sich aus diesen Elementen ergibt, beträgt 2400.339 Tage. Die Elemente geben die 3 zugrunde gelegten Beobachtungen (23. Aug., 21. Sept., 15. Okt.) genau wieder. Dr. \textsc{Goldschmidt} wird demnächst sämtliche bekannt gewordenen Beobachtungen mit diesen Elementen vergleichen. Vorläufig hat er die drei Beobachtungen vom 14. Okt., 1. Nov. und 2. Nov. damit verglichen. Dabei haben sich folgende Differenzen ergeben:

\begin{center}
%
\end{center}

Die folgende Ephemeride ist nach diesen Elementen berechnet.

\clearpage
%
\pdfbookmark[1]{Schumachers Bericht über d’Arrests Kometen (Januar 1845)}{de-cometdarrest}
\clearpage
\hypertarget{native-475-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Band XXII. Nr. 526. S. 353. 354. 25. Januar 1845.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Am 11. verglich Herr \textsc{Petersen} den Kometen mit zwei Sternen aus der Hist. Cél., S. 237 und 295, für die er zur Beobachtungszeit die folgenden scheinbaren Positionen annahm

\begin{center}
\begin{tabular}{rr}
$19^{\rm u}\ 21^{\rm m}\ 2^{\rm s}85$ & $+42^{\circ}\ 1^{\prime}\ 5^{\prime\prime}1$ \\
$22\ 20.95$ & $41\ 55\ 11.8$ \\
\end{tabular}
\end{center}
\noindent Er fand:

\begin{center}
Jan. 11.\quad $9^{\rm u}\ 16^{\rm m}\ 7^{\rm s}$ Altonaer m. Z.\quad $289^{\circ}\ 37^{\prime}\ 35^{\prime\prime}6$\quad $+41^{\circ}\ 58^{\prime}\ 40^{\prime\prime}7$.
\end{center}

Aus zwei Vergleichen mit denselben Sternen erhielt Herr Hofrat \textsc{Gauss}

\begin{center}
\begin{tabular}{lll}
Jan. 11. & $5^{\rm u}\ 35^{\rm m}\ 19^{\rm s}2$ Gött. m. Z. & $+41^{\circ}\ 54^{\prime}\ 40^{\prime\prime}2$ \\
 & $5\ 39\ 29.0$ & Rektasz. $289^{\circ}\ 41^{\prime}\ 47^{\prime\prime}6$ \\
\end{tabular}
\end{center}

Die Deklination beruht allein auf dem zweiten Stern, die Rektaszension auf dem Mittel aus beiden. Herr Hofrat \textsc{Gauss} wünscht, dass die Positionen der Sterne jetzt bei der unteren Kulmination bestimmt werden.

Zum Schluss dieses Artikels erhalte ich noch von Herrn Hofrat \textsc{Gauss} eine Göttinger Beobachtung, von Herrn \textsc{Rümker} die folgenden Elemente und von Herrn \textsc{Sievers} die Verbesserung seiner früheren Bahn. Herr \textsc{Rümker} hätte seine Elemente früher geliefert, wenn die Geschäfte der Navigationsschule, bei denen ihm mehr Hilfe zu wünschen wäre, nicht gerade fast seine ganze Zeit in Anspruch nähmen.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lll}
1845 Jan. 12. & $5^{\rm u}\ 51^{\rm m}\ 11^{\rm s}0$ M. Z. Göttingen & Rektasz. $289^{\circ}\ 14^{\prime}\ 45^{\prime\prime}5$ \\
 & $5\ 54\ 59.5$ & Dekl. $42\ 22\ 15.4$ N. \\
\end{tabular}
\end{center}

\Needspace{7\baselineskip}
\SourceLeaf{476}
Zum Vergleich dienten 3 Sterne. Ihre aus der Hist. Cél. abgeleiteten Positionen für den Beobachtungstag sind:

\begin{center}
\begin{tabular}{rr}
$288^{\circ}\ 54^{\prime}\ 5^{\prime\prime}4$ & $+42^{\circ}\ 15^{\prime}\ 49^{\prime\prime}7$ \\
$289\ 1\ 5.6$ & $42\ 23\ 59.7$ \\
$290\ 7\ 35.2$ & $42\ 29\ 48.2$ \\
\end{tabular}
\end{center}

Der letzte dieser Sterne ist auf \textsc{Hardings} Karte deutlich zu weit nördlich eingezeichnet.
\begin{flushright}\textsc{Schumacher}.\end{flushright}
\clearpage
%
\pdfbookmark[1]{Meridianbeobachtung von Collas Kometen}{de-cometcolla}
\clearpage
\fancyhead[L]{\small KOMET.}
\hypertarget{native-476-middle}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Band XXIII. Nr. 543. S. 225. 226. 7. August 1845.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Meridianbeobachtung des von Herrn \textsc{Colla} entdeckten Kometen in Göttingen.\end{center}

Herr Geheimer Hofrat \textsc{Gauss} hat mir freundlicherweise die folgende Beobachtung des Kometen mitgeteilt, die er bei der unteren Kulmination mit dem Göttinger Meridiankreis gemacht hat.

\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{l|r|r|r}
 & Mittlere Zeit & Rektasz. & Nördl. Dekl. \\
\hline
1845 Juni 12 & $13^{\rm u}\ 12^{\rm m}\ 59^{\rm s}9$ & $99^{\circ}\ 26^{\prime}\ 5^{\prime\prime}4$ & $43^{\circ}\ 56^{\prime}\ 53^{\prime\prime}6$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher}.\end{flushright}

\clearpage
%
\pdfbookmark[1]{Erste Beobachtungen von Le Verriers Planeten}{de-leverrierfirst}
\clearpage
\fancyhead[L]{\small NEPTUN.}
\hypertarget{native-476-planet}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten Band XXV. Nr. 581. Beilage. S. 82. 22. Oktober 1846.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}Erste Beobachtungen von \textsc{Le Verriers} Planeten.\end{center}

Herr Geheimer Hofrat \textsc{Gauss} hat mir die folgenden Meridianbeobachtungen geschickt.

\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{lr|r|r|r}
\multicolumn{2}{l|}{} & M. Z. in Göttingen & & \\
\hline
Sept. & 27 & $9^{\rm u}\ 27^{\rm m}\ 57^{\rm s}1$ & $328^{\circ}\ 14^{\prime}\ 35^{\prime\prime}8$ & $-13^{\circ}\ 25^{\prime}\ 54^{\prime\prime}0$ \\
Okt. & 6 & $8\ 51\ 56.5$ & $5\ 12.6$ & $-\phantom{13^{\circ}\ }29\ 6.0$ \\
 & 10 & $8\ 35\ 58.8$ & $1\ 40.7$ & $-\phantom{13^{\circ}\ }30\ 17.8$ \\
\end{tabular}
\end{center}
\begin{flushright}\textsc{Schumacher}.\end{flushright}

\clearpage
%
\pdfbookmark[1]{Gauß an Schumacher über Le Verriers Planeten (22. Oktober 1846)}{de-leverrierletter}
\clearpage
\hypertarget{native-476-letter}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXV. Nr. 582. S. 95. 5. November 1846.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 22. Oktober 1846.\end{flushright}

Gestern Abend habe ich \textsc{Le Verriers} Planeten mit dem Meridiankreis beobachtet. Ich möchte Ihnen das Ergebnis gleich mitteilen:

\begin{center}
1846 Okt. 21.\quad $7^{\rm u}\ 52^{\rm m}\ 13^{\rm s}7$\par
Rektasz. $=327^{\circ}\ 54^{\prime}\ 7^{\prime\prime}8$\qquad Dekl. $-13^{\circ}\ 32^{\prime}\ 50^{\prime\prime}1$
\end{center}

Die Beobachtungen stimmten noch immer alle sehr gut mit einer Kreisbahn überein.
\clearpage
%
\pdfbookmark[1]{Gauß an Schumacher über den Nadirpunkt (31. Oktober 1846)}{de-nadir}
\clearpage
\fancyhead[L]{\small NADIRPUNKT.}
\SourceLeaf{477}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXV. Nr. 579. S. 43. 44. 10. Dezember 1846.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 31. Oktober 1846.\end{flushright}

Wenn man den Nadirpunkt anhand des vom Quecksilberhorizont reflektierten Bildes der Fäden bestimmen will, wünscht man sich vor allem ein einigermaßen gleichmäßig beleuchtetes Gesichtsfeld. Bei Verwendung einer Lampe war das früher jedoch nie der Fall. Im sonst äußerst schwach beleuchteten Gesichtsfeld zeigte sich lediglich ein etwas undeutliches Bild der Flamme.

Ich habe mir früher damit beholfen, dass ich das Okular etwas zur Seite schraubte, sodass der mittlere Faden seitlich versetzt erschien und etwa der benachbarte Faden in der Mitte des Gesichtsfeldes lag. Das hatte den Vorteil, dass das Flammenbild die Beobachtungen nicht mehr wesentlich störte. So ging es besser als bei zentrisch stehendem Okular, aber immer noch nicht so gut, wie man es sich wünschen konnte. Das war also nur ein Behelf. Grundlegend lässt sich das Problem auf folgende Weise beheben.

\begin{center}
\begingroup
\setlength{\unitlength}{1bp}

\endgroup

\end{center}

Durch Versuche überzeugte ich mich bald davon, dass jenes undeutliche Flammenbild allein dadurch entsteht, dass die Flamme an der Linse B reflektiert wird. Dieses Bild trägt jedoch überhaupt nichts dazu bei, die Fäden oder ihr vom Quecksilber reflektiertes Bild sichtbar zu machen. Es erschwert das Sehen nur ganz erheblich. Ich nehme daher die Linse B ganz heraus. Das Okular vergrößert dann zwar etwas weniger, aber immer noch genug und liefert wunderbar scharfe Bilder. Das Okular, das ich beispielsweise am Meridiankreis verwende, vergrößert mit A und B 134-fach, mit A allein 96-fach.

So erhalte ich ein kleines, aber immer noch ausreichendes, gleichmäßig beleuchtetes Gesichtsfeld, ob ich nun eine Lampe oder Tageslicht verwende (Letzteres etwa nur mithilfe eines frei in der Hand gehaltenen Spiegelstücks). Entscheidend ist, dass sich zwischen dem um $45^{\circ}$ geneigten Spiegel und dem Fadensystem kein Glas befinden darf.
\clearpage
%
\pdfbookmark[1]{Gauß’ Meridianbeobachtungen des Neptun (August 1847)}{de-neptune1847}
\clearpage
\fancyhead[L]{\small NEPTUN.}
\hypertarget{native-477-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVI. Nr. 610. S. 153. 154. 30. August 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 15. Aug. 1847.\end{flushright}

Beobachtungen des Neptun am Meridiankreis von \textsc{Gauss}.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r}
 & Mittlere Zeit & Rektasz. & Deklination \\\hline
1847 Aug. 12 & $12^{\rm u}\ 43^{\rm m}\ 5^{\rm s}9$ & $331^{\circ}\ 34^{\prime}\ 57^{\prime\prime}1$ & $-12^{\circ}\ 18^{\prime}\ 12^{\prime\prime}1$ \\
\hfill 13 & $12\ 39\ 3.8$ & $331\ 33\ 27.0$ & $-12\ 18\ 44.6$ \\
\hfill 14 & $12\ 35\ 1.3$ & $331\ 31\ 50.1$ & $-12\ 19\ 19.5$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauß’ Beobachtungen der Iris (September 1847)}{de-iris1847}
\clearpage
\fancyhead[L]{\small IRIS.}
\SourceLeaf{478}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Nachrichten der Königl. Gesellsch. d. Wiss. zu Göttingen. Nr. 11. 13. September 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Von der Entdeckung eines neuen Planeten durch Herrn \textsc{Hind} am 13. August in London erfuhr ich zuerst aus einer Pariser Zeitung vom 16. August. Aufgrund dieser Meldung beobachtete ich ihn am 21. August im Meridian. Da die Meldung nur zwei Positionen im Abstand von einer Stunde enthielt, blieb zunächst eine gewisse Unsicherheit über seine Identität. Bald darauf wurde sie nach Eingang weiterer englischer Beobachtungen vom 14. und 15. August ausgeräumt. Seitdem habe ich den Planeten, der bekanntlich den Namen Iris erhalten hat, an jedem Abend, an dem es das Wetter erlaubte, am Meridiankreis beobachtet. Bisher habe ich folgende Positionen erhalten.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|r|r|r}
\multicolumn{2}{c|}{1847} & \shortstack{Mittlere Zeit\\in Göttingen} & Rektaszension & \shortstack{Südliche\\Deklination} \\\hline
August & 21 & $9^{\rm u}\ 52^{\rm m}\ 54^{\rm s}1$ & $297^{\circ}\ 47^{\prime}\ 20^{\prime\prime}8$ & $13^{\circ}\ 42^{\prime}\ 19^{\prime\prime}9$ \\
 & 28 & $9\ 21\ 16.6$ & $296\ 45\ 38.2$ & $13\ 54\ 47.9$ \\
 & 29 & $9\ 16\ 53.3$ & $296\ 38\ 46.6$ & $13\ 56\ 34.2$ \\
Sept. & 4 & $8\ 51\ 12.0$ & $296\ 7\ 14.1$ & $14\ 6\ 3.8$ \\
 & 6 & $8\ 42\ 54.5$ & $296\ 0\ 46.5$ & $14\ 8\ 56.1$ \\
\end{tabular}
\end{center}

Bei diesen Beobachtungen (unter meist wenig günstigen atmosphärischen Bedingungen) erschien der Planet nur so hell wie ein Stern 9. Größe.

Sobald die Beobachtung vom 28. August reduziert war, begann Herr Professor \textsc{Goldschmidt} mit der Berechnung der elliptischen Elemente. Er legte meine beiden Beobachtungen vom 21. und 28. August sowie eine Beobachtung zugrunde, die Herr \textsc{Challis} am 14. August in Cambridge gemacht hatte. Das sind seine Ergebnisse.

\begin{center}
\small
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{llr}
\multicolumn{2}{l}{\shortstack[l]{Mittlere Anomalie 1847 August 14. $0^{\rm u}$,\\Mittl. Göttinger Zeit}} & $288^{\circ}\ 53^{\prime}\ 21^{\prime\prime}9$ \\
Länge des Perihels & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $44\ 6\ 49.3$ \\
Länge des aufsteigenden Knoten & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .} & $260\ 27\ 58.8$ \\
\multicolumn{3}{l}{beide vom scheinbaren Äquinoktium des 14. August an gerechnet} \\
Mittlere tägliche siderische Bewegung & \mbox{.\ .\ .\ .\ .\ .\ .} & $982^{\prime\prime}5907$ \\
Logarithmus der großen Halbachse & \mbox{.\ .\ .\ .\ .\ .\ .\ .} & $0.3717560$ \\
Exzentrizität & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $0.2135543$ \\
Neigung der Bahn & \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $5^{\circ}\ 29^{\prime}\ 55^{\prime\prime}8$ \\
\end{tabular}
\end{center}

Herr \textsc{Gould} aus Boston, der sich bei uns mit großem Eifer astronomischen Studien widmet, hat aus denselben Beobachtungen ebenfalls eine elliptische Bahn berechnet. Sie unterscheidet sich nur wenig von der oben angegebenen und stimmt auch mit den späteren, bis jetzt gemachten Beobachtungen noch sehr gut überein.

Zwei Schlüsse lassen sich daraus bereits ziehen. Erstens steht nun fest, dass Iris ein Planet ist und dass seine Bahn ebenso wie die Bahnen von Ceres, Pallas, Juno, Vesta, Asträa und Hebe zwischen den Bahnen von Mars und Jupiter liegt. Zweitens wird der Planet bei seiner Erscheinung im Jahr 1848 voraussichtlich deutlich heller sein als in diesem Jahr.

\noindent Göttingen, den 7. September 1847.\hfill\textsc{Gauss}.
\clearpage
%
\pdfbookmark[1]{Gauß’ Meridianbeobachtungen der Iris und des Neptun}{de-irisneptune611}
\clearpage
\fancyhead[L]{\small IRIS.}
\SourceLeaf{479}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVI. Nr. 611. S. 173. 174. 16. Sept. 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[Beobachtungen am Meridiankreis von \textsc{Gauss}.]\end{center}

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
Iris: 1847 Aug. 21. & $9^{\rm u}\ 52^{\rm m}\ 54^{\rm s}1$ Gött. m. Z. & $297^{\circ}\ 47^{\prime}\ 20^{\prime\prime}8$ & $-13^{\circ}\ 42^{\prime}\ 20^{\prime\prime}4$ \\
\end{tabular}
\end{center}

Die Durchgangszeiten an den einzelnen Fäden stimmten nicht besonders gut überein, weil das Gestirn wegen vorüberziehender Wolken schwer zu sehen war. Unmittelbar darauf breiteten sich die Wolken noch weiter aus, sodass die Kulmination von $\alpha$ Steinbock nicht beobachtet werden konnte.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
Neptun 1847 Aug. 17. & $12^{\rm u}\ 22^{\rm m}\ 55^{\rm s}2$ & $331^{\circ}\ 27^{\prime}\ 14^{\prime\prime}1$ & $-12^{\circ}\ 21^{\prime}\ 5^{\prime\prime}0$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Gauß’ Meridianbeobachtungen der Iris (September 1847)}{de-iris613}
\clearpage
\hypertarget{native-479-lower}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVI. Nr. 613. S. 193..208. 14. Oktober 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[Beobachtungen der \emph{Iris} am Meridiankreis von \textsc{Gauss}.]\end{center}
\begin{flushright}Göttingen, 5. Sept. 1847.\end{flushright}

Herr \textsc{Gould} hat mir soeben die Elemente geschickt, die er aus meinen Beobachtungen der Iris vom 21. und 28. August zusammen mit der Beobachtung aus Cambridge vom 14. August abgeleitet hat. Ich beeile mich, sie Ihnen mitzuteilen. --- --- --- ---

Gestern Abend habe ich Iris noch einmal am Meridiankreis beobachtet.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
 & Göttinger M. Z. & AR. & Deklination \\\hline
1847 Sept. 4 & $8^{\rm u}\ 51^{\rm m}\ 12^{\rm s}0$ & $296^{\circ}\ 7^{\prime}\ 14^{\prime\prime}1$ & $-14^{\circ}\ 6^{\prime}\ 3^{\prime\prime}8$ \\
\hfill 6 & $8\ 42\ 54.5$ & $296\ 0\ 46.5$ & $-14\ 8\ 56.1$ \\
\hfill 10 & $8\ 26\ 43.6$ & $295\ 53\ 59.8$ & $-14\ 13\ 59.5$ \\
\end{tabular}
\end{center}

Der Planet erschien bei dieser Beobachtung lichtschwächer als bei jeder früheren. Wenn der Planet zu sehen sein sollte, blieben die Fäden ganz undeutlich. Das mag zu einem großen Teil am Zustand der Luft gelegen haben, denn alle Sterne erschienen (mit bloßem Auge) in mattem, diesigem Licht, obwohl der Himmel ganz wolkenfrei war.

\begin{center}
\begin{tabular}{l|r|r|r}
Sept. 12 & $8^{\rm u}\ 18^{\rm m}\ 50^{\rm s}5$ & $295^{\circ}\ 53^{\prime}\ 37^{\prime\prime}8$ & $-14^{\circ}\ 16^{\prime}\ 16^{\prime\prime}3$ \\
\end{tabular}
\end{center}

Din Luft war an diesem Abend günstiger als am 10. Am 13. dagegen war Iris nur im ganz verdunkelten Gesichtsfeld gerade noch zu sehen. Eine Beobachtung war unmöglich. Der etwa $1^{\rm m}\ 40^{\rm s}$ vorausgehende Stern 7. 8. Größe, der auf fast demselben Parallelkreis stand, hatte sich noch bei dürftiger Beleuchtung beobachten lassen.

\begin{center}
\begin{tabular}{l|r|r|r}
Sept. 19 & $7^{\rm u}\ 52^{\rm m}\ 19^{\rm s}9$ & $296^{\circ}\ 8^{\prime}\ 51^{\prime\prime}1$ & $-14^{\circ}\ 22^{\prime}\ 30^{\prime\prime}0$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Irisbeobachtungen im Oktober 1847}{de-irisoctober}
\clearpage
\fancyhead[L]{\small IRIS.}
\SourceLeaf{480}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVI. Nr. 616. S. 241 u. 255. 8. November 1847.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen, 11. Oktober 1847.\end{center}

Nach einer Unterbrechung von vollen drei Wochen kann ich Ihnen heute doch noch eine Meridianbeobachtung der \emph{Iris} mitteilen. Der Planet war allerdings wegen seiner geringen Helligkeit sehr schwer zu beobachten.

\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{1847 Oct. 10.\quad $6^{\rm u}\ 42^{\rm m}\ 2^{\rm s}6$ M. Z.} \\
Rektasz. & $299^{\circ}\ 13^{\prime}\ 32^{\prime\prime}7$ \\
Südl. Dekl. & $14^{\circ}\ 19^{\prime}\ 38^{\prime\prime}6$ \\
\end{tabular}
\end{center}

\textsc{Goldschmidts} Elemente stimmen noch sehr gut. Von der \emph{Sonnenfinsternis} konnte ich nur das Ende beobachten.

\begin{center}
1847 Oct. 8.\quad $21^{\rm u}\ 39^{\rm m}\ 33^{\rm s}7$ Mittl. Zeit.\\
Professor \textsc{Goldschmidt} $2^{\rm s}4$ später.
\end{center}

Außerdem habe ich den Eintritt eines Flecks aufgezeichnet, also den Beginn des Eintritts oder die erste Berührung, um $19^{\rm u}\ 3^{\rm m}\ 40^{\rm s}8$. Die Luft flimmerte dabei so stark, dass das deutliche Sehen sehr beeinträchtigt wurde. Professor \textsc{Goldschmidt} hatte $3^{\rm s}7$ weniger.

In einem späteren Schreiben fügte der Geheime Hofrat noch folgende Meridianbeobachtungen der \emph{Iris} hinzu:

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1847 & Mittlere Zeit & Rektaszension & Südl. Dekl. \\\hline
Oktober 11 & $6^{\rm u}\ 39^{\rm m}\ 0^{\rm s}6$ & $299^{\circ}\ 27^{\prime}\ 3^{\prime\prime}6$ & $14^{\circ}\ 18^{\prime}\ 39^{\prime\prime}3$ \\
\hfill 13 & $6\ 33\ 1.5$ & $299\ 55\ 18.2$ & $14\ 16\ 11.0$ \\
\hfill 14 & $6\ 30\ 4.2$ & $300\ 9\ 59.4$ & $14\ 14\ 44.5$ \\
\end{tabular}
\end{center}

\clearpage
\hypertarget{native-480-october21}{}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen, 21. Oktober 1847.\end{center}

Ich kann Ihnen noch drei Meridianbeobachtungen der \emph{Iris} schicken. Ich führe hier aber auch die Beobachtungen vom 13. und 14. noch einmal auf, weil sich die Deklinationen infolge der neuen Nadirbestimmungen geringfügig geändert haben und ich nicht weiß, ob die Änderung bei den Zahlen, die ich Ihnen früher mitgeteilt habe, schon berücksichtigt war. Die Angaben vom 10. und 11. sind davon nicht betroffen.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1847 & Mittlere Zeit & Rektaszension & Südl. Dekl. \\\hline
Oktober 13 & $6^{\rm u}\ 33^{\rm m}\ 1^{\rm s}5$ & $299^{\circ}\ 55^{\prime}\ 18^{\prime\prime}1$ & $14^{\circ}\ 16^{\prime}\ 11^{\prime\prime}4$ \\
\hfill 14 & $6\ 30\ 4.2$ & $300\ 9\ 59.4$ & $14\ 14\ 45.1$ \\
\hfill 15 & $6\ 27\ 8.2$ & $300\ 25\ 1.5$ & $14\ 13\ 17.2$ \\
\hfill 16 & $6\ 24\ 13.9$ & $300\ 40\ 27.1$ & $14\ 11\ 50.3$ \\
\hfill 17 & $6\ 21\ 20.8$ & $300\ 56\ 12.1$ & $14\ 10\ 9.1$ \\
\end{tabular}
\end{center}

Seitdem war es um die Kulminationszeit stets trüb. Das habe ich umso mehr bedauert, als es mich daran hinderte, den Planeten in sehr enger Konjunktion mit einem Stern 9. Größe aus \textsc{Bessels} Zonen zu sehen (20, 101 \textsc{Weisse}, dem der Planet am 18. bis auf fast eine halbe Minute nahe gekommen sein muss). Übrigens war der Planet wegen seiner sehr geringen Helligkeit stets sehr schwer zu beobachten. Ich kann aber nicht sagen, dass die große Nähe des Mondes am 17. die Beobachtung schwieriger gemacht hat als an den früheren Abenden.
\clearpage
%
\pdfbookmark[1]{Florabeobachtungen im Dezember 1847}{de-flora622}
\clearpage
\fancyhead[L]{\small FLORA.}
\SourceLeaf{481}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVI. Nr. 622. S. 352. 10. Januar 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

Von Geheimrat \textsc{Gauss} habe ich die folgenden Beobachtungen der \emph{Flora} am Göttinger Meridiankreis erhalten.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r r r|r|r}
Dec. 10 & $11^{\rm u}$ & $11^{\rm m}$ & $4^{\rm s}0$ & $66^{\circ}\ 47^{\prime}\ 26^{\prime\prime}2$ & $+14^{\circ}\ 22^{\prime}\ 50^{\prime\prime}1$ \\
\hfill 11 & & $6$ & $7.9$ & $66\ 32\ 5.4$ & $14\ 25\ 42.6$ \\
\hfill 12 & & $1$ & $11.0$ & $66\ 16\ 59.9$ & $14\ 28\ 40.0$ \\
\end{tabular}
\end{center}

Geheimrat \textsc{Gauss} bemerkt, dass die Rektaszension am 10. etwas weniger zuverlässig sei als die am 11. und dass Flora viel heller als Iris erscheine. Die Beobachtungen konnten bei voller Beleuchtung gemacht werden, und der Planet bietet über $\rho$ Tauri, der ihm einige Minuten weiter nördlich um $7^{\rm s}$ folgte, einen schönen Anblick.

\clearpage
%
\pdfbookmark[1]{Florabeobachtung vom 3. Januar 1848}{de-flora623}
\clearpage
\hypertarget{native-481-january4}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVI. Nr. 623. S. 367. 17. Januar 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen, 4. Januar 1848.\end{center}

Nach langer Unterbrechung klarte der Himmel gestern auf, wenn auch nur kurz. So konnte ich wieder eine Meridianbeobachtung der \emph{Flora} machen, die ich Ihnen hier mitteile.

\begin{center}
Beobachtung der Flora.\\[3pt]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 & Mittl. Zeit in Göttingen & Rektaszension & Deklination \\\hline
Januar 3 & $9^{\rm u}\ 20^{\rm m}\ 4^{\rm s}2$ & $62^{\circ}\ 37^{\prime}\ 13^{\prime\prime}8$ & $+15^{\circ}\ 59^{\prime}\ 24^{\prime\prime}6$ \\
\end{tabular}
\end{center}

Die Elemente von Professor \textsc{Goldschmidt} weichen davon ab (nach seiner Rechnung) um

\begin{center}
$+18^{\prime\prime}2$ in der Rektaszension.\qquad $+2^{\prime\prime}4$ in der Deklination.
\end{center}

\clearpage
%
\pdfbookmark[1]{Florabeobachtung vom 5. Januar 1848}{de-flora625}
\clearpage
\hypertarget{native-481-january10}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVII. Nr. 625. S. 13..16. 29. Januar 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}[\textsc{Gauss} an \textsc{Schumacher}.]\quad Göttingen, 10. Januar 1848.\end{center}

Flora habe ich am 5. im Meridian beobachtet.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 Januar 5 & $9^{\rm u}\ 11^{\rm m}\ 44^{\rm s}8$ & $62^{\circ}\ 30^{\prime}\ 18^{\prime\prime}1$ & $+16^{\circ}\ 9^{\prime}\ 45^{\prime\prime}2$ \\
\end{tabular}
\end{center}

Die Abweichung der \textsc{Goldschmidt}schen Elemente beträgt $+16^{\prime\prime}4$, $+3^{\prime\prime}5$. Am 3. fand ich Flora zwar deutlich lichtschwächer als im Dezember des Vorjahres, aber immer noch hell genug, dass sie wohl fast volle Beleuchtung vertragen hätte. Am 5. musste ich die Beleuchtung stark dämpfen. Tatsächlich vertrug der Planet selbst eine geringe Feldbeleuchtung kaum. Das schrieb ich dem Zustand der Luft zu, da auch die Fixsterne sehr unscharfe und unruhige Bilder lieferten. Jedenfalls ist die Beobachtung vom 5. weniger genau als die vom 3.
\clearpage
%
\pdfbookmark[1]{Grahams Planet, 22. Mai 1848}{de-graham639}
\clearpage
\fancyhead[L]{\small GRAHAMS PLANET.}
\SourceLeaf{482}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVII. Nr. 639. S. 235. 236. 10. Juni 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen 1848 Mai\raisebox{.35ex}{,} 22.\end{flushright}

Den neuen Planeten habe ich noch am Tag, an dem ich Ihre Nachricht erhielt, am Meridiankreis beobachtet, und zwei Tage später noch einmal. Beim ersten Mal war der Planet sehr lichtschwach. Beim zweiten Mal, als die Luft voller Moorrauch war, war er so lichtschwach, dass die Beobachtung nur wenig Vertrauen verdient. Trotzdem gebe ich hier beide an.

\begin{center}
\textsc{Graham}s Planet.\\[3pt]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
1848 & Göttinger m. Z. & Rektasz. & Dekl. \\\hline
Mai 9 & $11^{\rm u}\ 31^{\rm m}\ 3^{\rm s}95$ & $220^{\circ}\ 38^{\prime}\ 6^{\prime\prime}6$ & $-11^{\circ}\ 57^{\prime}\ 48^{\prime\prime}2$ \\
\hfill 11 & $11\ 21\ 14.7$ & $220\ 8\ 40.5$ & $-11\ 53\ 10.3$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Grahams Planet, 4. Juni 1848}{de-graham641}
\clearpage
\hypertarget{native-482-june4}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVII. Nr. 641. S. 265. 266. 29. Juni 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 4. Juni 1848.\end{flushright}

Zu den beiden Beobachtungen von \textsc{Graham}s Planeten, die ich Ihnen am 22. Mai geschickt habe, kann ich nur noch eine weitere hinzufügen. Auch sie wurde am Meridiankreis gemacht:

\begin{center}
1848 Mai 24.\quad $10^{\rm u}\ 18^{\rm m}\ 39^{\rm s}0$ M. Z.\\
Rektasz. $217^{\circ}\ 15^{\prime}\ 58^{\prime\prime}8$\qquad Dekl. $11^{\circ}\ 29^{\prime}\ 29^{\prime\prime}65$ südl.
\end{center}

Der Planet war fast noch schwerer zu beobachten als am 11. Da sich der Zeitraum nun aber fast verdoppelt hatte, veranlasste ich Professor \textsc{Goldschmidt} gleich danach, die Bahn neu zu berechnen. Dabei ergaben sich die folgenden Elemente:

\begin{center}
\textsc{Graham}s Planet.\\[3pt]
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lr}
Epoche, mittl. Länge 1848 Mai 1. $0^{\rm u}$ M. Z. Berl. \mbox{.\ .} & $215^{\circ}\ 23^{\prime}\ 57^{\prime\prime}6$ \\
Perihel \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $71\ 41\ 23.9$ \\
Aufsteigender Knoten \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $68\ 29\ 31.5$ \\
\multicolumn{2}{l}{\quad Alle drei vom mittleren Äquinoktium des 1. Mai 1848 aus gerechnet.} \\
Neigung der Bahn \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $5\ 35\ 23.2$ \\
Exzentrizitätswinkel \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .} & $7\ 6\ 17.7$ \\
Logarithmus der großen Halbachse \mbox{.\ .\ .\ .\ .\ .\ .} & $0.3776396$ \\
Mittlere tägliche siderische Bewegung \mbox{.\ .\ .\ .\ .\ .} & $962^{\prime\prime}8247$ \\
\end{tabular}
\end{center}

Diese Elemente beruhten auf der Beobachtung von \textsc{Graham} vom 26. April, der Berliner Beobachtung vom 11. Mai und meiner eigenen vom 24. Mai. Professor \textsc{Goldschmidt} hat diese Elemente mit allen Meridianbeobachtungen verglichen, die mir bisher bekannt geworden sind. Diesen Vergleich lege ich auf einem gesonderten Blatt bei. Meine Beobachtungen am Meridiankreis sind unterbrochen, weil das Instrument für eine Änderung jetzt abgenommen ist.
\clearpage
%
\pdfbookmark[1]{Hinds Stern, 19. August 1848}{de-hind650}
\clearpage
\fancyhead[L]{\small HINDS STERN. PARTHENOPE. VICTORIA.}
\SourceLeaf{483}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXVIII. Nr. 650. S. 23. 2. November 1848.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 19. August 1848.\end{flushright}

Ich konnte den Meridiankreis erst Ende Juli wieder aufstellen und nutzte die Gelegenheit, \textsc{Hind}s Stern noch im Meridian zu beobachten. Meine Beobachtung ergab:

\begin{center}
1848 Juli 30.\quad Rektasz. $16^{\rm u}\ 51^{\rm m}\ 1^{\rm s}77$\\
Südl. Dekl. $12^{\circ}\ 39^{\prime}\ 10^{\prime\prime}6$
\end{center}

Professor \textsc{Goldschmidt} hatte aus früheren Beobachtungen bereits den mittleren Ort bestimmt

\begin{center}
für 1848 Jan. 1.\quad Rektasz. $16^{\rm u}\ 50^{\rm m}\ 59^{\rm s}06$\\
Dekl. $-12^{\circ}\ 39^{\prime}\ 17^{\prime\prime}3$
\end{center}

und hat jetzt alle Beobachtungen, die uns bekannt geworden sind, damit verglichen; \mbox{---\quad---\quad---}

\clearpage
%
\pdfbookmark[1]{Beobachtungen der Parthenope}{de-parthenope719}
\clearpage
\hypertarget{native-483-parthenope}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXX. Nr. 719. S. 374. 20. Juni 1850.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Beobachtungen und Elemente der Parthenope.\end{center}

Geheimrat \textsc{Gauss} hat Parthenope am Meridiankreis der Göttinger Sternwarte beobachtet,

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
 & Mittlere Zeit & Rektasz. & Südl. Dekl. \\\hline
Mai 31 & $10^{\rm u}\ 27^{\rm m}\ 38^{\rm s}$ & $225^{\circ}\ 52^{\prime}\ 38^{\prime\prime}4$ & $9^{\circ}\ 48^{\prime}\ 3^{\prime\prime}7$ \\
\end{tabular}
\end{center}

Die Luft war in den Schichten näher am Horizont etwas trüb. Bei schwächster Beleuchtung der Fäden waren die Durchgänge nur schwer zu erkennen.

\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|r|r|r}
Juni 2 & $10^{\rm u}\ 18^{\rm m}\ 1^{\rm s}6$ & $225^{\circ}\ 30^{\prime}\ 3^{\prime\prime}6$ & $9^{\circ}\ 45^{\prime}\ 59^{\prime\prime}8$ \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Beobachtungen der Victoria, 31. Oktober 1850}{de-victoria740}
\clearpage
\hypertarget{native-483-victoria}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXXI. Nr. 740. S. 305. 22. Nov. 1850.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{flushright}Göttingen, 31. Oktober 1850.\end{flushright}

Ich schicke Ihnen, mein teuerster Freund, meine drei Meridianbeobachtungen der \emph{Victoria}. Abgesehen davon, dass die Beobachtung in einem auch nur schwach beleuchteten Feld schwierig ist, leidet ihre Genauigkeit etwas darunter, dass die Reduktionselemente jeweils erst aus weiter entfernten Beobachtungen gewonnen werden konnten.

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|r|r|r}
1850 & Göttinger m. Z. & Rektaszension & Deklination \\\hline
Sept. 30 & $10^{\rm u}\ 54^{\rm m}\ 19^{\rm s}7$ & $352^{\circ}\ 52^{\prime}\ 43^{\prime\prime}4$ & $11^{\circ}\ 16^{\prime}\ 48^{\prime\prime}3$ N. \\
Okt. 12 & $10\ 0\ 49.7$ & $351\ 17\ 39.6$ & $9\ 5\ 23.0$ \\
\hfill 20 & $9\ 27\ 25.9$ & $350\ 48\ 27.6$ & $7\ 45\ 38.6$ \\
\end{tabular}
\end{center}
\clearpage
%
\pdfbookmark[1]{Sonnenfinsternis vom 28. Juli 1851}{de-eclipse771}
\clearpage
\fancyhead[L]{\small SONNENFINSTERNIS. PSYCHE.}
\SourceLeaf{484}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXXIII. Nr. 771. S. 47. 28. August 1851.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Beobachtung der \emph{Sonnenfinsternis} vom 28. Juli 1851 an der Göttinger Sternwarte.\end{center}

\begin{center}
\begin{tabular}{lrl}
Anfang & $2^{\rm u}\ 53^{\rm m}\ 37^{\rm s}4$ & \textsc{Gauss} \\
 & \mbox{---\quad---}\quad $39.4$ & \textsc{Westphal} \\
 & \mbox{---\quad---}\quad $40.4$ & \textsc{Klinkerfues} \\
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{lrl}
Ende & $5^{\rm u}\ 0^{\rm m}\ 0^{\rm s}6$ & \textsc{Gauss} \\
 & \mbox{---\quad---}\quad $1.6$ & \textsc{Westphal} \\
 & \mbox{---\quad---}\quad $2.6$ & \textsc{Klinkerfues} \\
\end{tabular}
\end{center}

\clearpage
%
\pdfbookmark[1]{Elemente und Bahn der Psyche}{de-psyche818}
\clearpage
\hypertarget{native-484-psyche}{}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Astronomische Nachrichten. Band XXXV. Nr. 818. S. 17. 27. Juli 1852.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Elemente der \emph{Psyche} mit Bemerkungen zur Bestimmung der Bahn dieses Planeten.\end{center}

Weil die Bahn der Psyche so wenig geneigt ist, eignet sich eine Bestimmung aus drei Beobachtungen überhaupt nicht für genaue Ergebnisse. Das bestätigen auch die Elemente, die verschiedene Rechner auf diese Weise erhalten haben. Ich habe daher Herrn \textsc{Klinkerfues} veranlasst, eine neue Bestimmung auf vier Orte zu stützen und dazu die in der Th. M. C. C. entwickelte Methode anzuwenden, die bisher, wie es scheint, wenig oder gar nicht verwendet wurde. Ich lege seine Elemente hier bei, zusammen mit dem Vergleich mit allen Beobachtungen, die uns bekannt geworden sind.

Interessant ist die enge Übereinstimmung mit \textsc{Hind}s Schätzung vom 29. Januar. Damit ist nicht mehr daran zu zweifeln, dass der damals von \textsc{Hind} gesehene Stern derselbe ist wie der 7 Wochen später von \textsc{Gasparis} entdeckte Planet. Wenn Herr \textsc{Hind} Näheres zu seiner damaligen Aufzeichnung mitteilen wollte, insbesondere zur Stunde und dazu, für wie genau er seine Schätzung hält, könnte die Einbeziehung dieser Beobachtung in eine neue Berechnung die Genauigkeit des Ergebnisses wahrscheinlich noch merklich erhöhen.

\Needspace{17\baselineskip}
\begin{center}
Elemente der Psyche.\\
Epoche: März 31.0, mittlere Berliner Zeit.
\end{center}
\[
\text{Mittlere Länge}=151^{\circ}\ 32^{\prime}\ 5^{\prime\prime}56
\]
\[
\left.\begin{array}{rcl}
\pi &=& 6\ 20\ 2.86 \\
\AscendingNode &=& 150\ 33\ 5.86
\end{array}\right\}\quad\text{Mittl. Aequin. 1852.0}
\]
\[
\begin{array}{rcl}
i &=& 3\ 2\ 16.06 \\
\varphi &=& 6\ 38\ 32.80 \\
\log e &=& 9.0632320 \\
\log a &=& 0.4693195 \\
\mu &=& 701^{\prime\prime}4993
\end{array}
\]

Die vorstehenden Elemente wurden aus 4 Normalorten vom 19. März, 14. April, 30. April und 14. Mai berechnet.

Zu den unten [hier nicht abgedruckten] Beobachtungen, die mit diesem System verglichen wurden, gehört auch die Schätzung von Herrn \textsc{Hind} vom 29. Januar. Da die Uhrzeit zu dieser Schätzung unbekannt ist, wurde dafür ungefähr Berliner Mitternacht angenommen. Zu dieser Zeit beträgt die stündliche Bewegung des Planeten $22^{\prime\prime}75$ nach Westen und $10^{\prime\prime}25$ nach Norden.

\clearpage
%
\pdfbookmark[1]{Schering über spätere Briefe von Gauß}{de-schering485}
\clearpage
\fancyhead[L]{\small PSYCHE. KOMETEN.}
\SourceLeaf{485}
\noindent[Die in den Astronomischen Nachrichten abgedruckten Auszüge aus späteren Briefen von \textsc{Gauss}

\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llrlrlll}
nämlich & Band & 36 & Nr. & 864 & Göttingen & 1853 & Juni 12 \\
 & & 37 & & 875 & & 1853 & September 3 \\
 & & 37 & & 885 & & 1853 & Dezember 2 \\
 & & 37 & & 888 & & 1853 & Dezember 16 \\
 & & 38 & & 910 & & 1854 & Juni 30 \\
\end{tabular}
\end{center}

\noindent enthalten Mitteilungen über die Beobachtungen, die \textsc{Klinkerfues}, \textsc{Westphal} und \textsc{Winnecke} damals an der Göttinger Sternwarte machten, sowie über die Kometenentdeckungen von \textsc{Klinkerfues}.

\begin{flushright}\textsc{Schering}.]\end{flushright}
\par\medskip\noindent\makebox[\linewidth][c]{\rule{.25\linewidth}{.4pt}}\par
\clearpage
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Rezensionen und Anzeigen fremder Schriften}{de-beurtheilungen}\hypertarget{de-beurtheilungen}{}\zlabel{de-beurtheilungen}
\SourceLeaf{486}
\begin{center}
\vspace*{.22\textheight}
{\Large REZENSIONEN UND ANZEIGEN\par}
\vspace{14mm}
FREMDER\par
\vspace{14mm}
{\Large S C H R I F T E N.\par}
\end{center}
\clearpage
\thispagestyle{empty}
\noindent\SourceLeaf{487}\null\par
\clearpage
\clearpage
%
\pdfbookmark[1]{Rohde über die Massen der Planeten}{de-rohde1805}
\clearpage
\fancyhead[L]{\small ROHDE. ÜBER DIE MASSEN DER PLANETEN.}
\SourceLeaf{488}
\begin{center}
{\large ROHDE. ÜBER DIE MASSEN DER PLANETEN.\par}
\medskip
\rule{0.55\linewidth}{0.4pt}\\[2pt]
von \textsc{Zach}. Monatliche Correspondenz. Band XII. S. 413 . . 419. Oktober 1805.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}
\begin{center}Gutachten eines anderen Rezensenten über die Abhandlung des Hauptmanns \textsc{Rohde} über die Massen der Planeten, aus einem Brief dieses Rezensenten.\end{center}

\noindent --- --- --- Die --- --- --- Verteidigung des Hauptmanns \textsc{Rohde}, die Sie mir freundlicherweise mitgeteilt haben, hat mir als Beispiel für die noch viel schlechtere Verteidigung einer schlechten Sache einigen Spaß gemacht. Allerdings bedaure ich doch, dass ich eine gewisse Mitschuld daran trage, einen so undankbaren Streit ausgelöst zu haben. Meine Hoffnung, dass eine Zurechtweisung Hauptmann \textsc{Rohde} wenigstens vorsichtiger machen würde, hat sich nicht erfüllt. Seine unüberlegte Antwort, die er so voreilig hat drucken lassen, ist wieder voll neuer Beweise seiner --- --- --- --- --- Ich möchte mich noch einmal mit Ihnen über diese Sache unterhalten, ohne Ihrer Antwort vorzugreifen (Sie haben sie wahrscheinlich schon abgeschlossen, und die Gründlichkeit und die tiefe Überzeugung, die überall aus jener Rezension sprechen, bürgen dafür, dass niemand sie besser vertreten kann als Sie selbst). Mein Hauptgrund ist, dass Sie wissen möchten, was ich von dieser Erwiderung auf Ihre Kritik halte.

Meine Ansicht über diesen Streit ist folgende. In Ihrer Rezension wollten Sie nicht bestreiten, dass \textsc{Rohde}s Methode zur Bestimmung der Planetenmassen in abstracto oder rein theoretisch betrachtet richtig und zuverlässig sein könnte. Sie haben behauptet und bewiesen,

1) dass \textsc{Rohde} sie bei Ceres und Pallas völlig falsch angewandt hat und dass seine Ergebnisse dafür schon deshalb überhaupt nichts wert sein können.

2) dass es beim heutigen Stand der praktischen Astronomie nicht möglich ist, die mittleren Abstände der Planeten so genau zu bestimmen, wie es für diese Methode nötig wäre, außer wenn man sie aus der Umlaufzeit unter Berücksichtigung ihrer Massen berechnet.

Eine Verteidigung wie die des Hauptmanns \textsc{Rohde} gegen 1) ist mir noch nie begegnet. Mit anderen Worten besagt sie Folgendes. \emph{„Da meine Methode, wie der Rezensent in 2) bewiesen hat, doch ganz unbrauchbar und ohne praktischen Wert ist, wäre es lächerlich gewesen, bei ihrer Anwendung noch besondere Sorgfalt aufzuwenden.“} Leider hat er dabei einen weiteren schülerhaften Fehler begangen. Er schließt, dass das Vorrücken der Tagundnachtgleichen in einem Jahr 0.01419 in Zeit beträgt, also in 1684 Tagen noch nicht 0.07 Tage. So etwas würde man einem Anfänger in der Astronomie nicht verzeihen. Das Vorrücken der Tagundnachtgleichen in einem Jahr beträgt 50$^{\prime\prime}$, und die Sonne braucht 0.014 Tage, um es einzuholen. Sie braucht also 0.07 Tage, um das Vorrücken von 1684 Tagen einzu\SourceLeaf{489}holen. Ceres braucht dafür aber mehr als 0.3 Tage, und um so viel ist der siderische Umlauf länger als der tropische.

Alles, was \textsc{Rohde} gegen 2) vorbringt, ist völlig nichtssagendes Geschwätz, das überhaupt nicht zur Sache gehört. Er meint, die Beobachtungskunst sei heute so weit fortgeschritten, dass die sechste Dezimalstelle der mittleren Abstände als zuverlässig gelten könne. Es ist jedoch allgemein bekannt, dass sämtliche Angaben über die mittleren Abstände der Planeten und des \textsc{Halley}schen Kometen in astronomischen Werken aus den Umlaufzeiten berechnet sind, entweder mit oder ohne Berücksichtigung der Massen. \textsc{Rohde} durfte also die Angaben in \textsc{La Place}s \emph{Exposition du Système du Monde} etc. gar nicht verwenden. Es ist daher reine Einbildung, wenn er behauptet, die Übereinstimmung seiner Ergebnisse für Planeten mit Trabanten mit den aus diesen Angaben gewonnenen Ergebnissen bestätige die Gültigkeit seiner Methode.

\textsc{Rohde} scheint übrigens selbst gemerkt zu haben, wie nichtig seine Antwort ist (das Gegenteil wäre auch unbegreiflich, sofern man nicht die seltsamsten Voraussetzungen annehmen wollte). Denn er versucht einzulenken und den Eindruck zu erwecken, er habe gar nicht vorgehabt, bessere Bestimmungen der Planetenmassen zu liefern. Er habe bloß eine streng richtige Methode gesucht, die jedem Einwand standhält, ohne sich darum zu kümmern, ob sich die nötigen Elemente und Daten heute schon mit hinreichender Genauigkeit aus Beobachtungen gewinnen lassen. Dazu sind nun drei Bemerkungen zu machen.

\noindent I) \emph{Diese Behauptung ist unwahr}, denn Herr \textsc{Rohde} behauptet am Ende seiner Abhandlung ganz deutlich, alle bisher für Merkur, Mars und Venus angestellten Störungsrechnungen seien wertlos. Zum Teil liege das daran, dass man ihre Massen ganz falsch angesetzt habe, und zum Teil daran, dass man die unvergleichlich großen Einwirkungen von Ceres, Pallas und Juno habe vernachlässigen müssen. Ferner habe er die Astronomen auf dem schnellen Weg des Drucks über seine wichtige Entdeckung informieren wollen und nicht auf dem langsamen Weg der Mitteilung im Manuskript. So sollten sich alle, die rechnen konnten, sogleich zusammentun, um die Störungsrechnungen anhand seiner neuen Massenangaben ganz umzugestalten, \emph{pour accélérer de tous côtés la récolte, à laquelle les forces d'un seul homme ne suffisent pas, et les miennes point du tout} (gewiss das Wahrste in der ganzen Abhandlung), \emph{vû la grande quantité de combinaisons analytiques nouvelles etc.}

\noindent II) Es gibt nur einen Weg, um den mittleren Abstand eines Planeten ohne Berechnung aus der Umlaufzeit zu bestimmen, oder um überhaupt irgendeinen Abstand aus Beobachtungen zu gewinnen. Man berechnet ihn trigonometrisch in dem allbekannten Dreieck, dessen drei Winkel die Kommutation, die Elongation und die jährliche Parallaxe sind und in dem man den Abstand der Sonne von der Erde als bekannte Seite annimmt. Die Winkel findet man aus der Länge der Sonne und der geozentrischen und heliozentrischen Länge des Planeten. Letztere muss man aus den Tafeln berechnen. Bekanntlich lässt sich aber für keinen Planeten die Genauigkeit dieser berechneten Länge auf 5$^{\prime\prime}$ und mehr verbürgen. Ebenso wenig hat man die beobachtete geozentrische Länge der Sonne und der Planeten bis auf ein paar Sekunden genau erhalten. Diese Werte sind sehr niedrig angesetzt. Daraus lassen sich für die verschiedenen Planeten leicht Ergebnisse ableiten, die zeigen, dass die dadurch entstehenden Fehler in den Abständen gegenüber der erforderlichen Genauigkeit enorm sind und \textsc{Rohde}s Methode ganz unbrauchbar machen.

Wird \textsc{Rohde} aus diesem Schlupfwinkel vertrieben, wird er sich damit begnügen zu sagen, seine Methode sei doch theoretisch richtig und lasse sich vielleicht nach Jahrtausenden anwenden, wenn die Beobachtungen zehn- oder hundertmal so genau seien wie heute. Dagegen bemerke ich nun

\SourceLeaf{490}
III) \textsc{Rohde}s Methode ist auch theoretisch betrachtet falsch, führt zu unvermeidlichen Zirkelschlüssen und ist deshalb ganz und gar unbrauchbar.

Ich habe bereits bemerkt, dass man den gleichzeitigen Abstand der Sonne von der Erde unbedingt braucht, um den Abstand eines Planeten aus Beobachtungen zu finden. Je genauer man diesen bestimmen will, desto genauer muss man jenen kennen. Daher müssen sowohl die Elemente der Sonnenbewegung als auch alle Störungen, die den Abstand der Sonne von der Erde beeinflussen, aufs Genaueste bekannt sein, also insbesondere auch die Störungen durch den Planeten selbst, dessen Abstand man bestimmen will. Also (und darin liegt die \emph{Pointe} der Sache) muss seine Masse schon bekannt sein. Ist sie es nicht, sind die Störungsgleichungen für den Abstand der Sonne von der Erde unvollständig, dann ist dieser Abstand falsch, dann ist der berechnete Abstand des Planeten von der Sonne falsch, dann ist auch der mittlere Abstand falsch, der auf einem oder mehreren wahren Abständen beruht. Ein Beispiel wird die Sache verdeutlichen.

Angenommen, jemand wollte nach \textsc{Rohde}s Methode die Masse des Mars bestimmen. Um seinen mittleren Abstand aus Beobachtungen zu bestimmen, bräuchte er einen oder mehrere wahre Abstände und dazu die Abstände der Sonne von der Erde. In unseren älteren Sonnentafeln fehlen aber alle von Mars abhängigen Gleichungen, weil seine Masse unbekannt ist (in Freiherrn von \textsc{Zach}s neuesten Sonnentafeln Arg. IV. und Arg. XV). Allein wegen dieses Mangels könnte der Abstand der Erde von der Sonne um $0.0000058 + 0.0000011 = 0.0000069$ fehlerhaft sein. Der daraus entstehende Fehler beim Abstand des Mars von der Sonne wäre in demselben Verhältnis größer, in dem dieser Abstand jenen übertrifft, und betrüge somit mehr als $0.00001$. Welchen Einfluss ein solcher Fehler im Abstand auf die Masse hätte, muss man Hauptmann \textsc{Rohde} selbst berechnen lassen. Auch schweige ich davon, dass man zur Bestimmung der Masse eines Planeten nach \textsc{Rohde}s Methode sowohl diese Masse schon kennen müsste als auch die aller anderen Planeten. Denn sonst könnte man weder eine genaue Theorie der Erde haben (um den Abstand der Sonne von der Erde zu berechnen) noch eine genaue Theorie des Planeten selbst. Seine heliozentrische Länge müsste man aus den Tafeln nehmen. Seine tatsächlichen Abstände könnte man zur Bestimmung des mittleren Abstands nur verwenden, wenn man sie vorher vom Einfluss aller fremden Störungen befreit und so rein elliptisch gemacht hätte. Doch genug und schon viel zu viel über dieses unreife Produkt.
\clearpage
%
\pdfbookmark[1]{Lindenau und Gauß über die Methode Rohdes}{de-lindenau1806laplace}
\clearpage
\fancyhead[L]{\small LINDENAU. ZACH.}
\hypertarget{native-490-lower}{}
\label{native-490-lower}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\\[2pt]
Monatliche Correspondenz. Band XIV. S. 56. 57. Juli 1806.\\[2pt]
\rule{0.55\linewidth}{0.4pt}
\end{center}

\begin{center}
Über \textsc{La Place}s Ausdruck für Höhenmessungen mit dem Barometer. Aus einem Brief eines \emph{früheren} Rezensenten [von \textsc{Lindenau}.]
\end{center}

\begin{flushright}
--- --- --- 18. Mai 1806.
\end{flushright}

--- --- Bei den Ungereimtheiten fällt mir wieder \textsc{Rohde}s letzte in der M.\,C. besprochene Abhandlung ein. N.\,N. und ich waren darüber unterschiedlicher Meinung. N.\,N. erklärte die ganze Methode auch theoretisch für falsch, was ich nicht tat. Dazu schreibt er [\textsc{Gauss}] mir nun Folgendes:

„Auf einen Zweifel, den Sie in Ihrem vorletzten Brief geäußert haben, muss ich noch einmal zurückkommen. Sie finden meine Gründe dafür, dass ich \textsc{Rohde}s Methode auch theoretisch für falsch erklärt habe, zwar einleuchtend. Sie sagen aber, die Übereinstimmung von \textsc{Rohde}s Ausdruck mit einem bekannten Ausdruck habe Sie zögern lassen, die Methode ohne Einschränkung für falsch zu erklären.
\SourceLeaf{491}
Mir scheint, dass dem nur ein kleines Missverständnis zugrunde liegt. Ich habe nicht die von \textsc{Rohde} verwendete Formel für falsch erklärt, sondern seinen Versuch, mit einer zwar richtigen Formel ein Element zu bestimmen. das sich mit dieser Formel nicht bestimmen lässt.“

Darin stimme ich nun auch mit N. N. überein. Ich hätte das nicht erwähnt, wenn Hauptmann \textsc{Rohde} nicht wieder Anlass dazu gegeben hätte usw.

\clearpage
%
\pdfbookmark[1]{Von Lindenau an Gauß, 17. Februar 1806}{de-lindenau1806letter}
\clearpage
\hypertarget{native-491-lindenau}{}
\label{native-491-lindenau}
\begin{center}
[VON LINDENAU AN GAUSS.]

[In \textsc{Gauss}’ Nachlass.]
\end{center}

\begin{flushright}Altenburg, 17. Febr. 1806.\end{flushright}

--- --- --- Den Brief, in dem Euer Wohlgeboren mir freundlicherweise Ihr Gutachten über \textsc{Rohde}s Erwiderung auf die Kritik mitgeteilt hatten, habe ich Herrn Obh. \textsc{von Zach} weitergegeben. Wie Sie aus der M. C. ersehen haben werden, sah er sich veranlasst, den ganzen Brief abzudrucken. Ich hoffe, das läuft Ihren Wünschen nicht zuwider. --- ---

Ich muss noch einen kleinen Zweifel erwähnen, der mir bei dieser Gelegenheit gekommen ist. Euer Wohlgeb. erklären \textsc{Rohde}s Methode auch in \emph{theoretischer} Hinsicht für falsch, und die Gründe, die Sie dafür anführen, leuchten mir durchaus ein. Bedenke ich andererseits, dass \textsc{Rohde}s Ausdruck, wie ich in meiner Erwiderung gezeigt habe, dem bekannten Verhältnis zwischen Massen, Umlaufzeiten und mittleren Entfernungen analog ist, so ließ mich das wiederum zögern, jene Methode ohne Einschränkung für falsch zu erklären. --- ---

\clearpage
%
\pdfbookmark[1]{Von Zach an Gauß, 6. April 1807}{de-zach1807letter}
\clearpage
\hypertarget{native-491-zach}{}
\label{native-491-zach}
\begin{center}
VON ZACH AN GAUSS.
\end{center}

\begin{flushright}Eisenberg, 6. April 1807.\end{flushright}

Mein hochverehrter Freund, ich bin Ihnen für die freundliche Übersendung der Broschüre von \textsc{Güssmann} unendlich verbunden, noch mehr aber für Ihre gründliche Beurteilung. Ich werde sie in das Maiheft aufnehmen, das gerade im Druck ist, und Ihren Namen dabei auf Ihren Wunsch verschweigen, so gern ich ihn genannt hätte. Aber natürlich muss und werde ich Ihren Willen und Ihre Ruhe jederzeit respektieren. Ich bin schon zufrieden, dass Sie meine Bitte angehört haben und meine Ansicht für begründet halten, dass man so böse und boshafte Menschen wie die Gefährten unseres P. \textsc{Güssmann} in ihrem wahren Wesen zeigen muss, um manchen verdienten Mann bei Ehren zu halten und ihn vor Nachteil und Schaden durch nicht hinreichend unterrichtete Personen zu bewahren. Ein so verdienstvolles und gutes Werk haben Sie, mein Verehrtester, sowohl für die gute Sache als auch für Ihre guten Freunde unternommen. Sie und alle rechtgesinnten Menschen werden Ihnen dafür ewig dankbar sein. --- --- ---
\clearpage
%
\pdfbookmark[1]{Gauß über Güssmanns Kometenbahnen}{de-guessmann1807}
\expandafter\def\csname HistoricalNoteText491\endcsname{\emph{Ueber die Berechnung der Cometenbahnen.} \emph{Von} \textsc{Franz Güssmann}. \emph{Wien, bei Joh. Thom. Edlen von Trattnern}, 1803. 4to. 43 Seiten mit einer Kupferplatte. Eigentlich hätte eine so armselige, mit Kuttenwitz ausgeschmückte Schmähschrift wohl überhaupt keine Erwähnung verdient. Es verdient aber Beachtung, dass man einen Menschen in seiner wahren Gestalt und Blöße zeigen sollte, der nur umherschleicht, um verdienten Männern bei nicht hinreichend unterrichteten Personen zu schaden. Dieser neidische und hämische Jesuit hat von jeher nichts als Schmähschriften \emph{à la Valencia} geschrieben. Ein kleines Beispiel oben zeigt, wie gewissenhaft und einsichtsvoll dieser heilige und gelehrte Mann dabei vorgeht. Wir könnten noch mehrere solcher Beispiele anführen, wenn es die Mühe lohnte.}
\clearpage
\fancyhead[L]{\small GÜSSMANN. KOMETENBAHNEN.}
\hypertarget{native-491-lower}{}\label{native-491-lower}
\begin{center}
\small Monatliche Correspondenz. Band XV. S. 452..460. Mai 1807.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}
\begin{center}Auszug aus einem Brief.\end{center}
\begin{flushright}--- --- --- 10. März 1807.\end{flushright}

--- --- --- Ich habe die Ehre, Ihnen die gewünschte Broschüre\HistoricalNote{491} von \textsc{Güssmann} zu übersen%
\SourceLeaf{492}%
den. Eine ausführliche und detaillierte Antwort ist sie wohl nicht wert. Eine solche Antwort könnte nur interessant werden, wenn man die Methoden von \textsc{Olbers} und \textsc{Boscovich} miteinander vergliche und zeigte, welche Vorteile die erstere gegenüber der letzteren durch ihre größere Bequemlichkeit hat. Man kann von diesen Vorteilen durchaus überzeugt sein, ohne \textsc{Boscovich}s Ruhm zu schmälern. Von diesem Ruhm kommt seinem Ordensbruder natürlich nichts zugute. Die Würdigung der Broschüre des Letzteren, die sich keineswegs dafür eignet, in diese Untersuchung einbezogen zu werden, bleibt daher wohl besser davon getrennt.

Auch nur mit einem Wort auf die ungezogenen, armseligen und völlig sachfremden Einfälle einzugehen, wäre sowohl Ihnen als auch Dr. \textsc{Olbers} gegenüber höchst unangebracht. Ich begnüge mich damit, die Hauptpunkte herauszuheben, mit denen er Unkundigen etwas gegen die Methode von Dr. \textsc{Olbers} gesagt zu haben scheinen könnte.

\textsc{Güssmann}s wichtigster Angriff richtet sich gegen die Formel von Dr. \textsc{Olbers}, mit der das Verhältnis der kurtierten Abstände in der ersten und dritten Beobachtung bestimmt wird. \textsc{Güssmann} gibt dann \emph{auf seine Art} eine Herleitung, in der er eine Menge Ungereimtheiten und Fehler findet. Dr. \textsc{Olbers} wird eine solche Herleitung jedoch nicht als seine eigene anerkennen, und wer dessen klare Darstellung mit \textsc{Güssmann}s sonderbarer Begriffsverwirrung vergleicht, wird zwischen beiden keinerlei Übereinstimmung finden. Ich weiß nicht, ob ich diese durchgängige Entstellung von \textsc{Olbers}’ Darstellung für \emph{absichtlich} halten oder glauben soll, dass \textsc{Güssmann} sie selbst nicht verstanden hat. Schon in den §§ 1 und 2 und später in § 21 wird \textsc{Olbers} die Annahme \emph{angedichtet}, die Bewegung des Kometen werde als geradlinig angesehen. Zwischen der einzigen Annahme von Dr. \textsc{Olbers}, dass die Sehnen der zwischen der ersten und der letzten Beobachtung durchlaufenen Bögen der Kometen- und Erdbahn von den mittleren \emph{Radiusvektoren} im Verhältnis der Zeiten geteilt werden, und der Annahme, die \textsc{Güssmann} ihm \emph{aufdrängen} will, dass sich der Komet und die Erde auf den Sehnen selbst bewegen, besteht ein so großer Unterschied, dass Gedankenlosigkeit oder — beispiellose Unverschämtheit dazugehört, ihn unwissentlich oder wissentlich zu übersehen. \textsc{Olbers}’ Herleitung des oben genannten Verhältnisses ($M$) ist so klar, wie es jeder Leser, für den seine Schrift bestimmt ist, erwarten kann. Es seien $k$ und $i$ die äußeren geozentrischen Positionen des Kometen auf der Himmelskugel. $h$ sei die Position, an der der Komet von der Erde aus erscheinen würde, wenn beide auf den Sehnen zwischen ihren äußeren Positionen an den Punkten stünden, an denen die mittleren \emph{Radiusvektoren} diese Sehnen schneiden. $h^*$ sei die wirkliche geozentrische Position bei der mittleren Beobachtung auf der Himmelskugel, $g$ die mittlere Position der Sonne. Dann liegen einerseits $g$, $h$ und $h^*$ auf einem Großkreis und andererseits auch $k$, $h$ und $i$. Ersteres gilt, weil die gedachte Sichtlinie offensichtlich in derselben Ebene wie die Sonne und die mittleren Positionen der Erde und des Kometen liegt. Das Zweite ergibt sich leicht — und \textsc{Olbers} hat es zu Recht seinen Lesern überlassen, dies herzuleiten — aus der Annahme, dass die Abschnitte, in die die Sehnen der Erdbahn und der Planetenbahn von den mittleren \emph{Radiusvektoren} geteilt werden, einander proportional sind. Darauf gründet \textsc{Olbers} nun ein einfaches Verfahren zur Bestimmung der Lage von $h$ auf der Himmelskugel. Damit wird dann das Verhältnis der kurtierten Abstände in den äußeren Beobachtungen, $M$, bestimmt. Schließlich zeigt \textsc{Olbers}, wie man auch auf die vorläufige Bestimmung von
\SourceLeaf{493}
$h$ ganz verzichten und $M$ unmittelbar aus den Daten der Aufgabe berechnen kann. Dieser letzte Schritt hätte analytisch mit den bereits gefundenen Formeln ausgeführt werden können. \textsc{Olbers} hielt es jedoch für anschaulicher, ihn mithilfe einer Projektion herzuleiten. Man vergleiche nun diese klare Darstellung mit \textsc{Güssmann}s abenteuerlicher Verwirrung. In § 6 und in Fig. II bezeichnet er wie ich die äußeren Positionen mit $k$ und $i$, mit $h$ aber zunächst die \emph{wahre Position}. Er behauptet, \textsc{Olbers} setze voraus, $h$ liege mit $k$ und $i$ auf demselben Großkreis. Das ist abermals eine unverschämte Unwahrheit, denn das hat \textsc{Olbers} nirgends gesagt. Gleich danach verwendet er $h$ jedoch für die oben so bezeichnete gedachte Position. Diese Verwechslung bringt ihn nun völlig durcheinander. Er meint, nach \textsc{Olbers}’ Verfahren müsse sich für $c^{\prime\prime}$, das heißt für die Länge des Punktes $h$, immer wieder die Länge des Punktes $h^*$, die mit $a^{\prime\prime}$ bezeichnet ist, ergeben. Zu diesem sonderbaren Urteil haben ihn nur die \emph{willkürliche} Verwechslung der Punkte $h$ und $h^*$ und die völlig unbegründete Annahme gebracht, die drei geozentrischen Positionen lägen auf einem Großkreis. Er kann überhaupt nicht begreifen, wie es möglich sein soll, die Reduktion $c^{\prime\prime}-a^{\prime\prime}$ unmittelbar aus den Beobachtungen zu berechnen, da sie von zwei noch unbekannten Elementen abhängt, nämlich von den Abständen des Kometen und der Erde von der Sonne. Das ist allerdings richtig. Die Sache erklärt sich aber leicht daraus, dass von \emph{eben diesen} Elementen auch die Abweichung der mittleren Position von dem durch die äußeren Positionen gelegten Großkreis abhängt und gerade diese Abweichung dazu dient, $c^{\prime\prime}-a^{\prime\prime}$ zu bestimmen. Dass sie gewöhnlich sehr klein ist, tut hier nichts zur Sache, denn $c^{\prime\prime}-a^{\prime\prime}$ ist von derselben Ordnung. Die Darstellung, die \textsc{Güssmann} in § 7 von \textsc{Olbers}’ Gebrauch der orthografischen Projektion gibt, ist wieder ganz unrichtig. In seiner Fig. III haben die Punkte $b$, $i$ und $r$ mit unserer Sache gar nichts zu tun. Nur $z$ und $n$ haben damit zu tun. Die von $z$ nach $n$ gezogene Linie bezieht sich auf die erwähnte gedachte Position, die von $b$ nach $r$ gezogene dagegen nicht. Die Neigung der Projektion der Sichtlinie $z\,n$ bezeichnet \textsc{Olbers} mit $b^{\prime\prime}$, sodass dafür notwendig
$\operatorname{tang} b^{\prime\prime} = \dfrac{\operatorname{tang} \gamma^{\prime\prime}}{\sin(A^{\prime\prime}-c^{\prime\prime})}$
gilt. Dass nun $\dfrac{\operatorname{tang} \gamma^{\prime\prime}}{\sin(A^{\prime\prime}-c^{\prime\prime})} = \dfrac{\operatorname{tang} \varbeta^{\prime\prime}}{\sin(A^{\prime\prime}-a^{\prime\prime})}$ gilt, folgt unmittelbar daraus, dass die Projektionen von $z\,n$ und $\mathfrak{S}\,m$ zusammenfallen. Wenn \textsc{Güssmann} danach in § 9 meint, \textsc{Olbers}’ Formel müsse eigentlich $\dfrac{t^{\prime\prime}\sin(a^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-a^{\prime\prime})}$ lauten, so ist das wiederum die Folge seiner unbegreiflichen Vermengung der Punkte $h$ und $h^*$. Wenn er aber den Unterschied zwischen \textsc{Olbers}’ Formel und diesem Ausdruck damit erklärt, dass \textsc{Olbers} alle drei Breiten $\varbeta^{\prime}$, $\varbeta^{\prime\prime}$ und $\varbeta^{\prime\prime\prime}$ berücksichtigt, die nicht alle drei zu einer Geraden passen können, und zwar an bestimmten Punkten dieser Geraden, von bestimmten Punkten der Erdsehne aus gesehen, dann urteilt \textsc{Güssmann} hier völlig richtig. Damit gibt er, ohne es zu wissen, den Grund dafür an, warum \textsc{Olbers}’ Formel richtig ist, während der Ausdruck $\dfrac{t^{\prime\prime}\sin(a^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-a^{\prime\prime})}$, der auf der Annahme einer geradlinigen Bewegung beruht, unrichtig ist. Denn tatsächlich lässt sich zeigen, dass diese letzte Formel nur dann eine brauchbare Näherung liefern kann, wenn die Abstände der Erde und des Kometen von der Sonne nicht sehr ungleich sind — doch hier ist nicht der Ort dafür. Dieser Umstand liegt zufällig in beiden Beispielen von \textsc{Olbers} vor. Nur deshalb ist der Unterschied zwischen den nach dem erwähnten Ausdruck berechneten Werten von $M$ und den nach \textsc{Olbers}’ Formel berechneten Werten nicht größer, als \textsc{Güssmann} in § 9 findet. Eben diesem Umstand ist zuzuschreiben, dass \textsc{Güssmann} in seinem Beispiel in § 24 nach jenem Ausdruck noch einigermaßen richtige Ergebnisse erhält. Die trivialen Bemerkungen, die \textsc{Güssmann} in § 11 macht, sind gewiss auch Dr. \textsc{Olbers} nicht entgangen. Dass $M$ bei kleinen Werten von $a^{\prime\prime\prime}-c^{\prime\prime}$ und $c^{\prime\prime}-a^{\prime}$ ebenso sicher wie bei großen durch $\dfrac{t^{\prime\prime}\sin(c^{\prime\prime}-a^{\prime})}{t^{\prime}\sin(a^{\prime\prime\prime}-c^{\prime\prime})}$ bestimmt wird, wenn man $c^{\prime\prime}$ mit vollkommener Genauigkeit kennt, ist allerdings wahr. Bei der begrenzten Genauigkeit aller auf Sinustafeln beruhenden Rechnungen bleibt jedoch beim berechneten Wert von $c^{\prime\prime}$ stets eine Unsicherheit. \textsc{Olbers} wollte
\SourceLeaf{494}
nur sagen, dass diese Unsicherheit, selbst wenn sie unter $0^{\prime\prime}1$ liegen sollte, in Fällen, in denen $a^{\prime\prime\prime}\!-c^{\prime\prime}$ und $c^{\prime\prime}\!-a^{\prime}$ sehr klein sind, den Wert von $M^{\prime}$ verfälschen könnte. Ebenso hat \textsc{Güssmann} mit seiner zweiten Bemerkung ganz recht, dass die Vernachlässigung des Unterschieds zwischen $c^{\prime\prime}$ und $a^{\prime\prime}$, den \textsc{Güssmann} mit $\delta$ bezeichnet, theoretisch selbst bei noch so kleinen Zwischenzeiten nicht zulässig ist. Unrecht hat er aber, wenn er glaubt, dass $\delta$ einen umso beträchtlicheren Teil von $a^{\prime\prime}\!-a^{\prime}$ ausmacht, je kleiner die Zwischenzeit ist. Es verhält sich gerade umgekehrt, denn $a^{\prime\prime}\!-a^{\prime}$ ist eine Größe erster, $\delta$ dagegen eine Größe zweiter Ordnung. Dass dessen ungeachtet auch bei sehr kleinen Zwischenzeiten die Vernachlässigung von $\delta$ einen bedeutenden Einfluss auf die Ergebnisse haben kann, wusste \textsc{Olbers} sehr wohl. Wenn er diese Vernachlässigung in diesem Fall dennoch zuließ, so geschah es, weil dieser Einfluss, abgesehen von seiner absoluten Größe, im Vergleich mit den Ungenauigkeiten aus den unvermeidlichen Beobachtungsfehlern umso kleiner wird, je kleiner die Zwischenzeiten sind. Wo die Unsicherheit der Beobachtungen ohnehin nur eine grobe Bestimmung der Bahn erlaubt, wäre es sehr verkehrt, sich durch ängstliche Rücksicht auf Umstände, deren Einfluss viel geringer ist als jene Unsicherheit, die Arbeit zu erschweren und damit eine Genauigkeit vorzutäuschen, die die Umstände nicht zulassen. Inwieweit es übrigens in solchen Fällen zweckmäßiger sein kann, die Rechnung lieber ganz zu unterlassen, als unsichere Ergebnisse herzuleiten, bleibt immer dem eigenen Urteil verständiger Astronomen anhand der jeweiligen Umstände überlassen.

Hiermit schließe ich meine Bemerkungen. Es genügt mir, die Angriffe besprochen zu haben, die \textsc{Güssmann} in theoretischer Hinsicht erhoben hat. Wer die Kürze und Bequemlichkeit von \textsc{Olbers}’ Methode mit den weitschweifigen Rechnungen vergleichen mag, die \textsc{Güssmann} anschließend anstellt und die doch nur grob angenäherte Ergebnisse liefern, wird sich auch darüber leicht ein Urteil bilden. Die Sache spricht für sich. Dass \textsc{Güssmann} in § 16 Herrn \textsc{von Pacassi} wegen der nach der Methode von \textsc{Boscovich} berechneten, aber ganz fehlerhaften Bahn des Kometen von 1779 damit rechtfertigt, dass es sehr leicht sei, in einer sehr \emph{weitläufigen} Rechnung einen Fehler zu begehen, der dann ein unrichtiges Ergebnis verursacht --- das ist doch ein beredter Beweis für den Vorzug, den die Methode von Dr. \textsc{Olbers} in dieser Hinsicht unbestreitbar hat. Es ist bekannt, dass sich viele, nicht nur einer, die Methode von \textsc{Olbers} mit Leichtigkeit zu eigen gemacht und damit Kometenbahnen sicher und richtig berechnet haben, darunter auch Menschen, die weder von Beruf Mathematiker waren noch beanspruchten, als besonders geübte Rechner zu gelten.
\clearpage
%
\pdfbookmark[1]{Gauß über von Zachs Aberrations- und Nutationstafeln}{de-zach1808tables}
\clearpage
\fancyhead[L]{\small VON ZACH. TABULAE ABERRATIONIS ETC.}
\hypertarget{native-494-lower}{}\label{native-494-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. Stück 2. S. 18..24. 2. Januar 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

\emph{Tabulae speciales aberrationis et nutationis in ascensionem rectam et in declinationem ad supputandas stellarum fixarum positiones, sive apparentes, sive veras, una cum insigniorum 494 stellarum zodiacalium catalogo novo in specula astronomica Ernestina ad initium anni \textup{1800} constructo, cum aliis tabulis eo spectantibus, auctore} \textsc{Franc. Lib. Bar. de Zach}. Vol. I. 1806. 208 und \textsc{clvi} S. Vol. II. 1807. 508 S. Großoktav.

Das Erscheinen dieses wichtigen Werks, das die wertvollen Früchte langjähriger Arbeit enthält, wird allen praktischen Astronomen höchst willkommen sein. Sie haben es schon seit mehreren Jahren erwartet. Es behandelt vor allem die kleinen Veränderungen der Positionen der Fixsterne durch Präzession, Aberration und Nu%
\SourceLeaf{495}%
tation. Diese Positionen bilden bekanntlich die Grundlage der meisten astronomischen Beobachtungen. Die Berechnung jener kleinen Veränderungen gehört daher zu den täglichen Aufgaben des praktischen Astronomen. Um diese Astronomen hat sich der berühmte Verfasser also mit einem Werk sehr verdient gemacht, das die flexibelsten und brauchbarsten Formeln für jene Veränderungen aufstellt, durch äußerst sorgfältige Erörterungen anhand der neuesten und bewährtesten Untersuchungen und Beobachtungen die zuverlässigsten Zahlenwerte der zugrunde liegenden Größen ermittelt und die Arbeit durch zweckmäßige und bequeme Hilfstafeln so weit wie möglich verkürzt. Mit einem Wort, es bietet alles, was man sich zu diesem Gegenstand wünschen kann. So wertvoll dies alles ist, möchte der Rezensent einen anderen beträchtlichen Teil des Werks noch höher einschätzen, obwohl er im Titel nicht einmal erwähnt ist. Es ist das Verzeichnis von 1830 Tierkreissternen, ein Denkmal, dauerhafter als Erz, für zwei Sternwarten, die eine Zierde Deutschlands waren und jetzt leider beide ungenutzt dastehen. Einem Werk von dieser Bedeutung müssen wir eine ausführlichere Besprechung widmen.

Die Einleitung nimmt mehr als die Hälfte des ersten Bandes ein und beginnt mit der Präzession. Auf einen kurzen Bericht über ihre erste Entdeckung und die theoretischen Arbeiten von \textsc{Newton}, \textsc{d’Alembert}, \textsc{Euler}, \textsc{Lagrange} und \textsc{Laplace} folgt eine Tafel zur Veränderlichkeit der Präzession in den verschiedenen Jahrhunderten. Daran schließen sich Formeln und Hilfstafeln für die säkulare Änderung der Breite und für denjenigen Teil der säkularen Änderung der Länge an, der von Stern zu Stern verschieden ist. Ein eigener Kunstgriff des Verfassers macht diese Hilfstafeln leicht benutzbar. Es folgen die Formeln für die Präzession in Rektaszension und Deklination sowie eine Tafel für die Werte der Konstanten von 1450 bis 1950. Die Grundwerte hat der Verfasser durch eigene, sehr sorgfältige Vergleiche ermittelt. Zu Recht hat er dazu nur die neueren Beobachtungen herangezogen. Denn die Beobachtungen von \textsc{Hipparch} und \textsc{Tycho} können trotz des größeren Zeitabstands wegen ihrer weit geringeren Güte bei Weitem keine so zuverlässigen Ergebnisse liefern wie die Beobachtungen, die \textsc{Mayer} und \textsc{Bradley} mit den besten Mauerquadranten angestellt haben. Selbst \textsc{Flamsteed}s Beobachtungen bleiben noch zu weit hinter diesen zurück. Sie müssten in jedem Fall ganz neu reduziert werden, wenn man etwas Brauchbares aus ihnen folgern wollte. Der Rezensent hätte allerdings den Umstand, dass die möglicherweise noch bestehende geringe Unsicherheit bei der Abnahme der Schiefe der Ekliptik und bei der Eigenbewegung der Fixsterne bei zeitlich weiter auseinanderliegenden Beobachtungen größer sei als bei näher beieinanderliegenden, unter den Gründen für den Ausschluss der Beobachtungen von \textsc{Flamsteed} nicht angeführt. Aus dem Vergleich von 175 Deklinationen von \textsc{Bradley} mit denen von \textsc{Barry} leitet der Verfasser die gesamte jährliche Präzession von $50^{\prime\prime}1670$ ab. Der Vergleich der Deklinationen von \textsc{Mayer} und \textsc{Barry} ergibt $49^{\prime\prime}9140$. Ferner ergaben 350 Rektaszensionen von \textsc{Mayer} im Vergleich mit der eigenen Bestimmung des Verfassers $50^{\prime\prime}0718$ und schließlich 222 Rektaszensionen von \textsc{Bradley} im Vergleich mit denen des Verfassers $50^{\prime\prime}0631$. Das Mittel aller Bestimmungen beträgt somit $50^{\prime\prime}0540$, und dieser Wert liegt allen Formeln und Tafeln des Werks zugrunde. Wir erwähnen die folgenden Untersuchungen über die Eigenbewegungen der Sterne nur kurz. Man wird dort unter anderem mit Vergnügen eine ganz neue Reduktion aller Beobachtungen der Deklination des Polarsterns von \textsc{Flammsteed} finden, aus der sich nur eine säkulare Zunahme von $3^{\prime\prime}$ ergibt. Zur Berechnung der Deklination aus Länge und Breite benutzt der Verfasser hier Tafeln mit 10 Dezimalstellen. Das ist freilich nötig, wenn man die Deklination über ihren Sinus bestimmt. Diese Unbequemlichkeit lässt sich aber leicht vermeiden, und mit den gewöhnlichen Tafeln kommt man ebenso weit. Eine Tafel für die mittlere Rektaszension und Deklination des Polarsterns für jedes einzelne Jahr von 1790 bis 1820 schließt diese gehaltvolle Abhandlung ab.

\begingroup\rightskip=0pt plus 1em
Um die Konstante der \emph{Aberration} zu bestimmen, hat der Verfasser sämtliche Original%
\SourceLeaf{496}%
beobachtungen von \textsc{Bradley} erneut mit größter Genauigkeit untersucht. Er erhält $20^{\prime\prime}232$, was nur ganz geringfügig von dem Ergebnis abweicht, das \textsc{Delambre} aus den Verfinsterungen der Jupitermonde bestimmt hat, nämlich $20^{\prime\prime}255$. Den letzteren Wert hat der Verfasser einer allgemeinen Tafel für die Aberration am Ende des zweiten Bandes zugrunde gelegt. Diese Tafel nimmt nur zwei Seiten ein, aber ihre Benutzung erfordert eine Multiplikation mit einem Sinus und einem Sekans. Auch dieser kleinen Unbequemlichkeit hat der Verfasser durch einen eigenen Kunstgriff abgeholfen, sodass man bei einer anderen, in die Einleitung aufgenommenen allgemeinen Tafel nur addieren muss. Darauf folgen noch Formeln und Tafeln für die Aberration unter Berücksichtigung der elliptischen Bewegung der Erde sowie für die Aberration aufgrund der täglichen Bewegung. Schließlich folgen Formeln und Tafeln für die Änderung der Aberration bei einer Änderung der Rektaszension und Deklination des Sterns um $1^{\circ}$. Damit lässt sich abschätzen, wie lange die speziellen Tafeln brauchbar bleiben.\par\endgroup

Auch für die \emph{Nutation} hat der Verfasser außer den Formeln zwei allgemeine Tafeln geliefert. Die eine steht am Ende des zweiten Bandes und setzt die große und die kleine Halbachse der Nutationsellipse nach \textsc{Laplace} mit $10^{\prime\prime}056$ und $7^{\prime\prime}486$ an. Ihre Benutzung erfordert eine Multiplikation mit einem Tangens. Diese Unbequemlichkeit entfällt bei der anderen Tafel, die in die Einleitung aufgenommen wurde. Dort hat Herr \textsc{von Zach} die Halbachsen allerdings mit $9^{\prime\prime}648$ und $7^{\prime\prime}182$ angesetzt, weil er glaubte, die von \textsc{Laplace} zugrunde gelegte Mondmasse etwas verringern zu müssen. Außerdem findet man in diesem Abschnitt Anleitungen zur Berechnung des von der Sonnenlänge abhängigen Teils der Nutation sowie Formeln und Tafeln für die Änderung der Nutation bei veränderter Position des Sterns.

Der übrige Teil der Einleitung enthält Anleitungen zur richtigen Einstellung des Passageninstruments, Erklärungen zu den Verzeichnissen und Tafeln in diesem Band sowie Untersuchungen und Tafeln zur Aberration der Planeten, zu ihrer Parallaxe und zu ihren Durchmessern. Der Behauptung auf S. 203 können wir nicht zustimmen, wonach das Verfahren zur Berechnung der Aberration der Planeten, das wir allen anderen vorziehen und bei dem man nur die Zeit ändert, --- lediglich den von der Bewegung des Planeten abhängigen Teil der Aberration liefert. Dabei versteht sich, dass auch die verwendete Position der Erde dem geänderten Zeitpunkt entsprechen muss.

\begingroup\rightskip=0pt plus 1em
Übrigens sind alle Anleitungen in dieser gehaltreichen Einleitung durch zahlreiche gut gewählte Beispiele so erläutert, dass selbst die Ungeübtesten bei ihrer Anwendung auf keine Schwierigkeiten stoßen werden. Überall sind die Schriften angegeben, in denen man sich über die behandelten Gegenstände weiter unterrichten kann.\par\endgroup

Von den nun folgenden Tafeln selbst geben wir den Inhalt nur im Überblick wieder. Sie enthalten die Rektaszensionen und Deklinationen der 36 wichtigsten Sterne nach der neuesten Bestimmung von \textsc{Maskelyne} sowie spezielle Aberrations- und Nutationstafeln für jeden dieser Sterne. Es folgen ähnliche Tafeln für den Polarstern für 1790, 1800, 1810 und 1820 sowie ein Verzeichnis von Fixsternen, deren Rektaszensionen fast gleich und deren Deklinationen fast gleich groß, aber entgegengesetzt sind. Dieses Verzeichnis dient dazu, die Stellung des Passageninstruments zu berichtigen. Darauf folgt der wertvollste Teil des ganzen Werks, nämlich die an der Seeberger Sternwarte bestimmten Rektaszensionen von 1830 Tierkreissternen für das Jahr 1800 mit den Abweichungen von \textsc{Piazzi}s Katalog. Diese Abweichungen sind meist gering und werden in der Regel noch viel geringer, wenn man zu \textsc{Piazzi}s Rektaszensionen die Korrektur von $3^{\prime\prime}8$ addiert. Dennoch ist es stets gerechtfertigt, den Bestimmungen den Vorzug zu geben, die mit dem prächtigen 8 Fuß langen Seeberger Meridianfernrohr gemacht wurden. Die Deklinationen sind hier nur zur Identifizierung der Sterne angegeben, und zwar lediglich in Minuten. Bei einigen Sternen fehlen sie ganz. Es wäre zu wünschen, dass sich jemand die Mühe machte, diese Lücke zu schließen. Meist würde dafür schon die Histoire céleste genügen, sofern nicht zufällig mehrere Sterne im Tierkreis bis auf eine Zeitsekunde in der Rekta%
\SourceLeaf{497}%
szension übereinstimmen. Viele dieser Sterne scheinen sogar in dem unmittelbar folgenden Deklinationsverzeichnis von \textsc{Barry} vorzukommen, zum Beispiel in der Jungfrau 921 und 963. Um auch eine hinreichende Anzahl genau bestimmter Deklinationen zu geben, hat Herr \textsc{von Zach} ein zweites Verzeichnis von etwa 1200 Tierkreissternen beigefügt. Es enthält nur diese Deklinationen und die ungefähren Rektaszensionen und gibt das Ergebnis der Beobachtungen wieder, die \textsc{Barry} und \textsc{Henry} an der Mannheimer Sternwarte mit einem 8 Fuß langen Mauerquadranten von \textsc{Bird} gemacht haben. Die ebenfalls angegebenen Abweichungen von \textsc{Piazzi}s Katalog zeigen, dass dieses Verzeichnis es durchaus verdient, ihm zur Seite gestellt zu werden. Auch hier fehlen bei mehreren Sternen die Rektaszensionen ganz. Das fällt hier aber weniger ins Gewicht, weil meist schon die Reihenfolge zur Identifizierung des Sterns dienen kann.

Der verbleibende Teil des ersten Bandes enthält eine allgemeine Tafel für die Präzession in Rektaszension und Tafeln für die mittleren Refraktionen und deren Korrektur für den Stand des Barometers und Thermometers. Die Refraktionstafeln folgen denselben Grundsätzen wie die Tafeln in \textsc{Delambre}s neuen Sonnentafeln und sind lediglich auf die bisher allgemein üblichen Maße umgerechnet. Dazu kommen Tafeln für die Sonnenparallaxe und die Umrechnung der Sternzeit in mittlere und wahre Sonnenzeit sowie einige weitere kleinere Tafeln.

Den \emph{zweiten Band} füllen fast ganz die speziellen Aberrations- und Nutationstafeln für 494 Tierkreissterne samt ihren Positionen für 1800 nach dem Verfasser und anderen Astronomen. Wie wertvoll dieses Hilfsmittel für praktische Astronomen ist, haben wir schon erwähnt. Es bleibt also nur anzumerken, dass der zweite Band schon vor dem ersten gedruckt worden ist und daher in verschiedenen Punkten von ihm abweicht. Die vom Verfasser stammenden Sternpositionen müssen daher sämtlich durch die im großen Katalog des Bandes enthaltenen Positionen ersetzt werden, die nach \textsc{Maskelyne}s Verbesserung seines Fundamentalverzeichnisses berichtigt sind. Sollen ferner die Präzessionen, Aberrationen und Nutationen mit den neuesten Bestimmungen im ersten Band vollständig in Übereinstimmung gebracht werden, so sind die ersten um $\frac{1}{124}$ zu vermindern, die zweiten um $\frac{1}{78}$ zu erhöhen und die dritten um $\frac{1}{92}$ zu erhöhen.

Den Abschluss des zweiten Bandes bilden die bereits erwähnten allgemeinen Tafeln für Aberration und Nutation sowie eine Tafel für die Länge des aufsteigenden Knotens der Mondbahn nach den Mondtafeln von \textsc{Bürg}.
\clearpage
%
\pdfbookmark[1]{Gauß über die Connoissance des tems für 1808 und 1809}{de-connoissance1808}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-497-lower}{}\label{native-497-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. Stück 56. 57. S. 553..562. 7. April 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

\emph{Connoissance des tems, ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an} 1808, publiée par le bureau des longitudes. Paris. De l'imprimerie impériale. 1806. 502 Seiten im Oktavformat. --- Dieselbe für das Jahr 1809. Ebenda. 1807. 502 Seiten im Oktavformat.

Mit diesen Jahrgängen der zu Recht so hoch geschätzten astronomischen Ephemeriden ist man zur gewöhnlichen Zeitrechnung zurückgekehrt, nachdem 12 Jahrgänge (vom Jahr IV bis XII) in der Form des nun vergessenen republikanischen Kalenders erschienen waren. Die auch hier unverändert beibehaltene Anordnung des astronomischen Kalenders selbst und der damit verbundenen regelmäßigen Beiträge ist zu bekannt, als dass wir uns dabei aufhalten müssten. Nur bei der Tafel zur geografischen Lage der wichtigsten Orte der Erde --- die gewöhnlich von Zeit zu Zeit einige Ergänzungen und Verbesserungen erhält, obwohl selbst ganz bekannte Bestimmun%
\SourceLeaf{498}%
gen noch nicht überall berücksichtigt sind und manche groben Druckfehler von einem Jahrgang zum nächsten fortgeschleppt werden --- bemerken wir die mit dem Jahr 1809 eingeführte Änderung. Die Tafel ist nicht mehr wie bisher nach Ländern geordnet, sondern läuft für die ganze Erde in einer einzigen alphabetischen Folge durch. Der Rezensent würde der bisherigen Anordnung den Vorzug vor dieser Neuerung geben, da es mitunter bequem ist, die vorliegenden guten Ortsbestimmungen für ein Land beisammen zu haben. Wir wenden uns also sogleich den \emph{Zusätzen} zu, die stets aus einer großen Zahl wertvoller Abhandlungen, Beobachtungen und interessanter Mitteilungen bestehen und den Ephemeriden für Astronomen bleibenden Wert verleihen.

Die Redaktion der Zusätze, die bisher \textsc{Lalande} besorgt hatte, hat vom Jahr 1808 an \textsc{Delambre} übernommen. Zugleich hat man in diesem Jahr damit begonnen, sie mit den Beobachtungen von \textsc{Bouvard} an der Pariser kaiserlichen Sternwarte zu eröffnen, und wird dies künftig beibehalten. Diese regelmäßige Veröffentlichung der ebenso zahlreichen wie wertvollen Beobachtungen, auf dieselbe Weise, wie die Beobachtungen aus Greenwich bekannt gemacht werden, muss den Astronomen sehr willkommen sein und erhöht den Wert der Connoissance des tems beträchtlich. Im Jahrgang 1808 nehmen die Beobachtungen vom 24. September 1803 bis zum 21. September 1804 nach einer kurzen Beschreibung der Instrumente 83 Seiten ein. Das vortreffliche Passageninstrument von \textsc{Berge} hat $2\frac{1}{2}$ Meter (92 Pariser Zoll) Brennweite und 11 Zentimeter (4 Zoll) Öffnung und wurde im September 1803 aufgestellt. Die Uhr ist von \textsc{Louis Berthoud}. Der acht Fuß lange Mauerquadrant von \textsc{Bird}, der mit einem achromatischen Fernrohr ausgestattet ist, ist derselbe, der früher \textsc{Lemonnier} gehörte. Unter den Beobachtungen finden wir auch zahlreiche bisher noch nicht verwendete Beobachtungen der Ceres und Pallas. Angefügt sind Beobachtungen und parabolische Elemente des Kometen von 1804 und der beiden von 1805, von letzteren jedoch nur die reduzierten Längen und Breiten. An dieses astronomische Journal von \textsc{Bouvard} schließen sich Beobachtungen von \textsc{Flaugerques} in Viviers und von \textsc{Vidal} in Toulouse an. Letztere bestehen aus Kulminationen von Merkur und Venus, die dieser scharfsichtige Astronom zum Teil in derselben Minute wie die Sonne beobachtet hat. Sonnenfinsternisse sowie Planeten- und Sternbedeckungen, beobachtet von \textsc{Scarpellizi} in Rom und zum Teil von \textsc{Lalande} berechnet. Von \textsc{Lalande} Beobachtungen der unteren Konjunktionen der Venus von 1802 und 1804 und der Sonnenfinsternis vom 1. Februar 1804 von mehreren Orten aus. Von \emph{ebendemselben} ein neues Verzeichnis der Eigenbewegung von 500 Sternen. Der Rezensent zählt darunter 28, bei denen die jährliche Eigenbewegung in Rektaszension, und 15, bei denen sie in Deklination eine halbe Bogensekunde übersteigt. Es scheint aber, dass \textsc{Lalande} die Ungleichförmigkeit der Präzession nicht gebührend berücksichtigt hat, obwohl er dies ausdrücklich versichert. Wenigstens finden wir, dass dies beim Polarstern nicht geschehen ist. Vielmehr ist aus der Position von \textsc{Lacaille} von 1750 und der von \textsc{von Zach} von 1800 unmittelbar auf die beobachtete jährliche Bewegung in Rektaszension $173^{\prime\prime}18$ geschlossen worden. Diese ist mit der für 1800 (nicht, wie es sein sollte, für 1775) berechneten Bewegung $207^{\prime\prime}52$ verglichen worden. Danach wird die jährliche Eigenbewegung ganz falsch mit $34^{\prime\prime}34$ angesetzt. --- Von \textsc{Prony} eine Abhandlung über die Berechnung der geografischen Längen und Breiten aus den Abständen vom Meridian und von der Senkrechten dazu auf dem elliptischen Sphäroid. Seine Formeln sind zwar nur auf mäßige Abstände anwendbar, empfehlen sich aber durch ihre Einfachheit. Von \textsc{Delambre} eine neue, einfallsreiche Methode, die Anordnung der Jupitermonde allein durch Rechnung mithilfe bestimmter Hilfstafeln zu finden, wozu bisher gewöhnlich mechanische Hilfsmittel verwendet wurden. Von \emph{demselben} die Geschichte der Astronomie für 1804 und 1805. Die Entdeckung der \emph{Juno} nimmt hier zu Recht den ersten Platz ein. Das Urteil, dass sich jeder Astronom stets glücklich schätzen würde, eine so große Entdeckung mit einem ganzen Jahr --- vor der Entdeckung der Ceres hätte sicher niemand gezögert zu sagen, mit einem ganzen Leben --- angestrengter Arbeit zu erkaufen, macht dem französi%
\SourceLeaf{499}%
schen Astronomen Ehre. Dass die Astronomie in sechs Jahren viermal das Glück hatte, eine so unschätzbare Bereicherung zu erfahren, kann deren Wert wahrlich nicht mindern. Vielmehr müssen diese vor allem für Deutschland so ruhmvollen Ereignisse den Mut und die Tatkraft der Astronomen umso mehr anspornen, da sie die Hoffnung auf ähnliche künftige Erfolge so sehr erhöhen. Umso befremdlicher und mit jenem Urteil ganz unvereinbar ist die Kälte, mit der sich \textsc{Delambre} über den Plan äußert, den vor sieben Jahren, noch vor der Entdeckung der Ceres, in Lilienthal vor allem Herr \textsc{von Zach} entworfen hatte. Der ganze Himmel sollte unter einer Anzahl von Astronomen aufgeteilt und fortlaufend abgesucht werden. Auch er war zur Teilnahme eingeladen. Er hält einen solchen Vergleich für höchst beschwerlich und langweilig, weil man jede Nacht stundenlang mechanisch am unbeweglichen Fernrohr stehen und Sterne zählen müsste. Er glaubt, dass dies jeden ganz abschrecken müsse, der sich zur Astronomie berufen fühle. Nur etwa \emph{beiläufig}, sooft man den Mond, die anderen Planeten und die größeren Fixsterne beobachte, solle man einen glücklichen Zufall abwarten. Nur der \emph{verdiene} eine solche Entdeckung zu machen, dem sie gelinge, ohne darauf ausgegangen zu sein, während er mit einem großen und \emph{wirklich nützlichen} Vorhaben beschäftigt sei, und so weiter. Äußerungen dieser Art von einem Mann, der wegen seiner vielen verdienstvollen Arbeiten so große Achtung verdient, darf man nicht mit Stillschweigen übergehen. Männer. deren Name als Autorität gilt, sollten sich, meinen wir, umso mehr vor Urteilen hüten, die im Geist unseres engherzigen, frivolen Jahrhunderts gesprochen zu sein scheinen könnten. Man glaubt in diesem Jahrhundert die Musen zu ehren, indem man sie zu bloßen Mägden unserer Bedürfnisse herabwürdigt. Oder man schätzt, wie einer unserer geistreichsten Schriftsteller sich ausdrückt, in der erhabensten Astronomie die Gestirne nur als Schrittzähler und Wegweiser für Pfefferflotten. Wer nicht genug Begeisterung für die Wissenschaft empfindet, um das Große an der Entdeckung eines bisher unbekannten Himmelskörpers zu fühlen, der wie die Erde regelmäßig unsere Sonne umkreist und mit dessen Erscheinungen sich Himmelsbeobachter noch nach Jahrtausenden beschäftigen werden, und wessen erster Gedanke dabei ist, wozu eine solche Entdeckung nützen werde, dem haben wir nichts weiter zu sagen als unsere Überzeugung, dass gerade die neuen Planeten der theoretischen und physischen Astronomie einen ganz neuen Aufschwung geben werden. Wer aber eine andere Ansicht hat und in den vom glücklichsten Erfolg gekrönten Nachforschungen unserer \textsc{Olbers} und \textsc{Harding} einen Grund zu der keineswegs wirklichkeitsfremden Hoffnung sieht, dass noch manche ähnlichen Erfolge zu erwarten sind, der muss lebhaft wünschen, dass jener Plan bald ausgeführt wird. Er allein kann uns in einem für einzelne Astronomen nicht zu umfangreichen Unternehmen vom Zufall unabhängig machen. Ein solcher Leser wird sehr gern hören, dass ein wichtiger Schritt dazu schon getan ist. Mit wahrer Freude berichten wir, dass die Himmelskarten unseres Herrn Professor \textsc{Harding}, die das Unternehmen so vortrefflich vorbereitet haben, trotz der für die Wissenschaften bei uns so bedrängten Zeitumstände kurz vor dem Erscheinen stehen. Es ist übrigens eine ganz unbegründete Vorstellung von \textsc{Delambre}, dass die Arbeit bei solchen Nachforschungen so beschwerlich, zeitraubend und langweilig sei. Werden sie nur auf zweckmäßige Weise angestellt, nicht mit feststehenden Instrumenten, sondern mit guten lichtstarken Nachtfernrohren, so kann man in kurzer Zeit ein beträchtliches Gebiet absuchen, sobald einmal vollständige Karten vorliegen. In dieser Beschäftigung wird man gewiss immer eine angenehme Erholung von anderen mechanischen Arbeiten der beobachtenden und rechnenden Astronomie finden. Auch ist es keineswegs nötig, diese Durchmusterung jede Nacht vollständig zu wiederholen.

Nach dieser Abschweifung, die uns als ein Wort zur rechten Zeit erschien, kommen wir auf die übrigen Beiträge jenes Aufsatzes zurück. Über die Kometen von 1804 und 1805. \textsc{Schröter}s und \textsc{Harding}s
\SourceLeaf{500} Beobachtungen des Saturnrings. \textsc{Schröter}s und \textsc{Herschel}s Bestimmungen der Durchmesser der neuen Planeten. \textsc{Piazzi}s Beobachtungen der Parallaxe einiger Fixsterne. Einige den Berliner astronomischen Jahrbüchern entnommene Formeln von \textsc{Camerer} und \textsc{Olbers}. Über die Verfahren von \textsc{Bowditch} und \textsc{Mendoza}, scheinbare Mondabstände auf die wahren zu reduzieren. Mitteilungen aus dem zweiten Band der \emph{Asiatic Researches} über die Methoden der Hindus zur Berechnung der Sinustafeln. Die übrigen kürzeren Beiträge dieses Jahrgangs enthalten Anzeigen verschiedener neuer astronomischer Werke, die amtlichen Verhandlungen über die Abschaffung des republikanischen und die Wiedereinführung des gregorianischen Kalenders, Beobachtungen der Sonnenfinsternis vom 16. Juni 1806 und des letzten Merkurdurchgangs, die Ausschreibung des Preises für die Berechnung der Störungen der Pallas, einige Verbesserungen an den Tafeln in \textsc{Lalande}s Astronomie und einen Auszug aus den meteorologischen Beobachtungen in Paris aus dem Jahr XII.

Im \emph{Jahrgang} für 1809 nehmen die an der kaiserlichen Sternwarte vom 23. September 1804 bis zum Ende des Jahres 1805 angestellten Beobachtungen 108 Seiten ein. Die neuen Planeten Ceres, Pallas und Juno wurden 1804 fleißig im Meridian beobachtet, die letzte bis zum 24. Dezember. Doch bedauern wir, dass Beobachtungen von Pallas und Ceres vom Ende des Jahres 1805 fehlen. Von den beiden Kometen des Jahres 1805 finden wir hier die Originalbeobachtungen. Es folgen die astronomischen Beobachtungen \textsc{Messier}s aus fünf Jahren, von 1760\mbox{. . . .}1764, die sich an die bereits in früheren Bänden der Connoissance des tems mitgeteilten anschließen. Man findet hier eine Sonnenfinsternis, zwei Mondfinsternisse, mehrere Bedeckungen von Fixsternen, auch eine des Mars und sehr viele Verfinsterungen der Jupitermonde. Für Freunde der Meteorologie heben wir die Bemerkung hervor, dass am 19. Juli 1760 zwischen vier und fünf Uhr nachmittags das Quecksilberthermometer in Paris auf 32 Grad stieg. --- Astronomische Beobachtungen in Viviers von \textsc{Flaugerques}. --- Von \textsc{Burckhardt} die Anordnung des Räderwerks zur Darstellung der Planetenbewegungen, einige Bemerkungen dazu, wie man den Gebrauch des \textsc{Borda}schen Kreises bei verschiedenen Gelegenheiten genauer, allgemeiner und bequemer machen kann, sowie Untersuchungen zur Eigenbewegung unseres Sonnensystems anhand eines Vergleichs der beobachteten Eigenbewegungen der Fixsterne. Das Ergebnis ist, dass sich darüber noch wenig Befriedigendes feststellen lässt. Einige ältere chinesische Beobachtungen von Sonnenwenden, aus einem Manuskript, das Pater \textsc{Gaubil} einst an \textsc{Delisle} geschickt hat und das in der kaiserlichen Bibliothek aufbewahrt wird. Ebenfalls von \textsc{Burckhardt} der Vorschlag einer neuen Bauweise für Spiegelteleskope. Er fängt die vom großen Spiegel zurückgeworfenen Strahlen auf halber Brennweite mit einem senkrecht zur Achse stehenden Planspiegel auf, der sie zu den Okularen im durchbohrten Hohlspiegel zurückschickt. Diese Bauweise hat gegenüber der von \textsc{Newton} den Vorteil, dass das ganze Teleskop bei gleicher Brennweite des Spiegels nur halb so lang wird. Dafür entzieht der kleine Spiegel, dessen Durchmesser halb so groß sein muss, dem großen ein Viertel des in den Tubus einfallenden Lichts. Der Instrumentenbauer \textsc{Caroché} wird versuchen, den Vorschlag auszuführen. --- Bemerkungen über eine von \textsc{Ducum} in Bordeaux vorgeschlagene Methode, die Breite auf See durch zwei außerhalb des Meridians gemessene Höhen zu bestimmen. Der Berichterstatter hat diesen Bemerkungen noch verschiedene eigene Zusätze zu diesem Problem und der Lösung von \textsc{Douwes} beigefügt. --- Von \textsc{Oltmanns} eine wertvolle Untersuchung über die Länge von Quito anhand der von Herrn \textsc{v. Humboldt} beobachteten Mondabstände und Verfinsterungen der Jupitermonde sowie verschiedener älterer Beobachtungen. Sein Ergebnis für diese bisher so unterschiedlich bestimmte Länge ist $5^{\mathrm u}\,24^{\mathrm m}\,20^{\mathrm s}$ westlich von Paris. --- Über eine Stelle in der Geografie des Ptolemäus zur Projektionsart des Marinus von Tyrus, in der man ganz zu Unrecht schon eine Spur von Mercators Projektion zu erkennen glaubte. --- Beobachtungen von Ceres, Pallas und Juno durch \textsc{Poczobut} und \textsc{Keschka} in Wilna. --- Von \textsc{Henry} strenge Formeln für die Parallaxe der Länge und
\SourceLeaf{501} Breite. --- Eine neue Art Mikrometer von \textsc{Prony}. Die zugrunde liegende Idee ist ebenso einfach wie einfallsreich und lässt sich auch bei anderen Gelegenheiten mit Nutzen anwenden. Um nämlich dem beweglichen Faden (dem Läufer) eine sehr langsame Bewegung zu geben, ohne dazu eine Schraube mit sehr feinem Gewinde zu benötigen, die sich schwer herstellen lässt und sich bald verändert, bewegt er den Faden durch eine Schraube mit ziemlich grobem Gewinde. Auf beiden Seiten dieses Gewindes gibt er der Schraube aber auf derselben Achse weitere Gewindegänge, die ein wenig enger oder weiter als die mittleren und untereinander gleich sind. Die zugehörigen Muttern sitzen fest in der Büchse. Auf diese Weise hängt die tatsächliche Bewegung des Läufers nur vom Unterschied der beiden Arten von Gewindegängen ab. --- Auszüge aus einigen neuen astronomischen Schriften. Interessant sind die Auszüge aus einer Abhandlung von \textsc{Monteiro} über die Berechnung der Finsternisse im vierten Band der Ephemeriden von Coimbra. --- Geschichte der Astronomie für 1807. Sie betrifft hauptsächlich die Entdeckung der Vesta. Deutsche Leser werden darüber hier nichts Neues finden. Vom neuesten Kometen finden wir hier noch die ersten Beobachtungen von \textsc{Thulis} vom 21. und 22. September. Die Deklinationen sind nur in ganzen Minuten angegeben. --- Einige geografische Bestimmungen im Mittelmeer und an dessen Küste von \textsc{Dionisio Alcala Galeano}. --- Diesen Jahrgang beschließt wieder ein Auszug aus \textsc{Bouvard}s meteorologischen Beobachtungen aus dem Jahr XIII.
\clearpage
%
\pdfbookmark[1]{Gauß über Cagnolis Sternverzeichnis}{de-cagnoli1808}
\clearpage
\fancyhead[L]{\small CAGNOLI. STERNVERZEICHNISS.}
\hypertarget{native-501-lower}{}\label{native-501-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. Stück 77. S. 761..763. 14. Mai 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

\emph{Catalogue de \textup{501} étoiles suivi des tables relatives d'Aberration et de Nutation, par Antoine Cagnoli.} Modena 1807. 280 Seiten im Quartformat.

Dieses Sternverzeichnis war bereits im X. Band der \emph{Memorie di Matematica e di Fisica della Societa Italiana} abgedruckt und erscheint hier in verbesserter und erweiterter Form. Jenem ersten Abdruck waren auch historische Mitteilungen über die Entstehung des Katalogs beigegeben, aus denen wir hier einiges herausgreifen. \textsc{Cagnoli} hatte schon im Jahr 1783 an seinem damaligen Wohnort Paris begonnen, ein Sternverzeichnis aus eigenen Beobachtungen zu erstellen. In den Jahren 1788\mbox{. . .}1792 vollendete er die Arbeit dann mit denselben Instrumenten in Verona. Sein Plan war, nördlich vom Äquator in jeder Zone von einem halben Grad Ausdehnung in Deklination wenigstens vier zuverlässige Bestimmungen von Sternen zu geben, die in Rektaszension ungefähr 6 Stunden auseinanderlagen. Das erklärt die zunächst auffallende Auswahl der Sterne. Es sind keineswegs die hellsten in jedem Sternbild ausgewählt, vielmehr finden sich an ihrer Stelle oft Sterne bis zur sechsten Größenklasse im Verzeichnis. \textsc{Cagnoli} konnte sich allerdings nicht ganz an diesen Plan halten, teils weil nicht überall geeignete Sterne zu finden waren, teils weil ihn gesundheitliche Probleme und andere Störungen daran hinderten. \textsc{Cagnoli} wollte für sein Verzeichnis nichts von anderen übernehmen. Um die absoluten Rektaszensionen zu erhalten, bestimmte er daher die von $\alpha$ im Fuhrmann durch 24 direkte Vergleiche mit der Sonne und erhielt so ein Ergebnis, das bis auf $1^{\prime\prime}$ mit der neuesten Angabe von \textsc{Maskelyne} übereinstimmte. Für die gesamte Arbeit verwendete er einen beweglichen Quadranten von drei Fuß Radius, dessen achromatisches Fernrohr zwei Zoll Öffnung hat, und ein achromatisches Meridianfernrohr von 3$\frac{1}{2}$ Fuß mit 28 Linien Öffnung, beide von \textsc{Megnié}, sowie eine vortreffliche Pendeluhr, die \textsc{Robins} in Paris verfer%
\SourceLeaf{502}%
tigt hat. Alle diese Instrumente befinden sich gegenwärtig an der Sternwarte in Mailand. Einige Sterne sind übrigens nach Beobachtungen von \textsc{Cesaris} in Mailand bestimmt und im Katalog durch ein besonderes Zeichen gekennzeichnet.

Von den 501 Sternen im Verzeichnis sind die meisten nördliche, nur 28 sind südliche. Ihre Positionen sind für 1800 angegeben. Zu jeder Rektaszension und Deklination stehen die Anzahl der Beobachtungen und die Differenz der am stärksten voneinander abweichenden Beobachtungen. Bei den meisten Sternen betragen die Unterschiede gegenüber den Bestimmungen von \textsc{Piazzi} nur wenige Sekunden. Es zeugt wirklich von besonderem Geschick und großer Sorgfalt, dass \textsc{Cagnoli} mit seinen für einen solchen Zweck doch nur mittelmäßigen Hilfsmitteln diese Genauigkeit erreichen konnte. Am Ende des Verzeichnisses sind sämtliche Sterne noch einmal nach ihren Abständen vom Nordpol geordnet. Das ist für alle sehr bequem, die diese Sterne zum Vergleich heranziehen wollen.

Besonders wertvoll sind die dem neuen Abdruck des Katalogs beigefügten speziellen Aberrations- und Nutationstafeln für die meisten dieser Sterne. Die Aberrationstafeln sind bereits nach der neuesten Bestimmung der Aberrationskonstanten durch \textsc{Delambre} ($20^{\prime\prime}25$) berechnet. Die Nutationstafeln beruhen dagegen noch auf der Annahme, dass die große und die kleine Halbachse der Nutationsellipse $9^{\prime\prime}0$ und $6^{\prime\prime}7$ betragen. Alle ihre Zahlen müssen daher um ein Neuntel oder ein Vierzehntel erhöht werden, wenn sie mit den neuesten Angaben von \textsc{Laplace} oder \textsc{von Zach} in Übereinstimmung gebracht werden sollen.
\clearpage
%
\pdfbookmark[1]{Gauß über Pasquichs Sternwartenvorschläge}{de-pasquich1808}
\clearpage
\fancyhead[L]{\small PASQUICH. STERNWARTE IN OFEN.}
\hypertarget{native-502-lower}{}\label{native-502-lower}
\begin{center}
\small Göttingische gelehrte Anzeigen. Stück 85. S. 841..843. 28. Mai 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

Unter dem Titel \emph{Rechenschaft über meine Vorschläge zur Förderung der Astronomie an der königlichen Universitätssternwarte in Ofen} hat der Direktor dieser Sternwarte, Herr \textsc{Joh. Pasquich}, eine kleine Schrift drucken lassen. Sie enthält sehr erfreuliche Nachrichten über das künftige Aufblühen der Astronomie in Ungarn, auf das man hoffen darf.

{\rightskip=0pt plus 3em Die seit 1780 in Ofen bestehende Sternwarte entspricht weder in ihrer Bauart noch mit ihren Instrumenten dem heutigen Stand der Astronomie. Das war umso bedauerlicher, als nach den Statuten der Universität an der Sternwarte außer dem Direktor noch zwei Assistenten und ein Wärter unterhalten werden müssen. Die königliche ungarische Statthalterei, an deren Spitze der aufgeklärte Erzherzog Palatin steht, erkannte, wie wichtig diese Einrichtung für die Wissenschaft und das Land werden könnte, wenn dort tatkräftige und ganz ihrer Wissenschaft ergebene Männer mit besseren Hilfsmitteln ausgestattet würden. Herr Professor \textsc{Pasquich} erhielt daher gleich nach seiner Anstellung als Astronom an dieser Sternwarte von höchster Stelle den Auftrag, Vorschläge zur Anschaffung neuer Instrumente zu machen. Er tat dies nach dem Grundsatz, dass es hier tatsächlich um die ernsthafte Förderung der Wissenschaft gehe, zu der beizutragen sich alle kultivierten Nationen Europas verpflichtet fühlen. Seine Vorschläge wurden sowohl vom Erzherzog Palatin und der königlichen Statthalterei als auch vom Kaiser selbst sogleich ohne jede Einschränkung genehmigt. Zugleich wurde angeordnet, die Instrumente unverzüglich zu bestellen. Er wandte sich daher an den Artilleriehauptmann \textsc{Reichenbach} in München, der dort bekanntlich vor einigen Jahren eine Werkstatt zur Herstellung mathematischer Instrumente eingerichtet hat und nach mehreren Proben den besten englischen Instrumentenbauern ebenbürtig zu sein scheint. Bestellt wurden ein drei Fuß großer Repetitionskreis mit einem dreißig Zoll großen Azimutalkreis und einem silbernen Limbus, ein sechs Fuß langes Meridianfernrohr, eine astronomische Pendeluhr mit Sekundenpendel, eine astronomische Reisependeluhr mit Halbsekundenpendel, ein achtzehn Zoll großer
\SourceLeaf{503}
astronomischer Kreis, ein zwölf Zoll großer Kreis für terrestrische Messungen, ein acht Fuß langes Fernrohr und ein Äquatoreal. Dies alles, einschließlich einiger Reparaturen an anderen Instrumenten, wurde zum mäßigen Preis von 7210 kaiserlichen Gulden oder 8652 Gulden in Reichswährung vereinbart. Außerdem wurde bei Bergrat \textsc{Seyffert} in Dresden noch eine astronomische Pendeluhr mit Sekundenpendel für 360 Taler bestellt. Die Herstellung jener Instrumente wurde zwar durch den Krieg unterbrochen, ist aber jetzt bis auf das acht Fuß lange Fernrohr und das Äquatoreal ganz abgeschlossen. Ein Teil der Instrumente ist schon in Ofen angekommen, die übrigen werden täglich erwartet.\par}

So bleibt jetzt nur noch zu wünschen, dass diese schöne Ausstattung bald einen würdigen Ort findet, an dem sie zum Wohl der Wissenschaft und zur Ehre der ungarischen Nation und ihrer hochgestellten Förderer eingesetzt werden kann. Herr \textsc{Pasquich} hat bereits einen geeigneten Platz für die neue Sternwarte vorgeschlagen. Nur einige besondere Umstände lassen noch ungewiss erscheinen, ob man sich für ihn entscheiden wird. Auf jeden Fall darf man mit Sicherheit erwarten, dass Ungarn bald mit einem Tempel der Urania geschmückt sein wird, zu dem man der ungarischen Nation und der Wissenschaft selbst Glück wünschen kann.
\clearpage
%
\pdfbookmark[1]{Gauß über die Sternwarte Seeberg}{de-seeberg1808}
\clearpage
\fancyhead[L]{\small VON LINDENAU. STERNWARTE SEEBERG.}
\hypertarget{native-503-lower}{}\label{native-503-lower}
\GaussNewcommand{\SeebergResidualMark}{\hbox{\vrule width0pt height3.272222bp depth0pt\pdfliteral{q 0 g 2.927778 1.377778 m 2.927778 1.205556 l 2.755556 1.033333 l 2.755556 0.172222 l 2.927778 0.000000 l 3.100000 0.172222 l 3.100000 1.377778 l h 0.172222 3.272222 m 0.000000 3.100000 l 0.000000 2.927778 l 0.172222 2.755556 l 1.205556 2.755556 l 1.377778 2.927778 l 2.066667 2.927778 l 2.238889 2.755556 l 2.755556 2.755556 l 2.927778 2.583333 l 2.927778 2.411111 l 3.100000 2.411111 l 3.100000 2.583333 l 3.444444 2.927778 l 6.027778 2.927778 l 6.200000 3.100000 l 6.027778 3.272222 l 3.961111 3.272222 l 3.788889 3.100000 l 3.616667 3.100000 l 3.444444 3.272222 l 2.583333 3.272222 l 2.411111 3.100000 l 0.516667 3.100000 l 0.344444 3.272222 l h f* Q}\kern6.200000bp}}
\GaussNewcommand{\SeebergMoon}{\MoonLeft}

\begin{center}
\small Göttingische gelehrte Anzeigen. Stück 106. S. 1049..1052. 2. Juli 1808.\\[3pt]
\rule{.72\linewidth}{.3pt}
\end{center}

Herr \textsc{von Lindenau} hat uns kürzlich in einem eigenen Aufsatz einen zuverlässigen Bericht über den gegenwärtigen Zustand der berühmten Sternwarte \emph{Seeberg} zugesandt. Ein Auszug daraus wird den Freunden der Himmelskunde umso willkommener sein, als seit einiger Zeit manche unbegründeten Nachrichten darüber aus trüben Quellen an die Öffentlichkeit gelangt waren. Die Kriegsunruhen und einige notwendig gewordene Reparaturen am Dach der Sternwarte hatten 1806 den Abbau der Instrumente erforderlich gemacht. Verschiedene Umstände, die hier nicht aufzuzählen sind, ließen es erst zu Beginn dieses Jahres zu, die nötigen Vorkehrungen für die Wiederaufstellung zu treffen. Herr \textsc{von Lindenau}, der in Abwesenheit von Herrn \textsc{von Zach} schon einmal die Aufsicht über die Sternwarte geführt hatte, wurde von Seiner Durchlaucht, dem Herzog von Sachsen-Gotha, mit dieser Aufgabe betraut und nahm am 9. April seine Wohnung auf der Sternwarte. Wegen des ungünstigen Wetters konnte man erst am 20. April mit der Wiederaufstellung der Instrumente beginnen. Danach begünstigten jedoch mehrere klare Nächte die Arbeit so sehr, dass Passageninstrument, Quadrant und Regulator Ende April für die Beobachtungen bereit waren. Wie vollkommen Herrn \textsc{von Lindenau} die Justierung der Instrumente sogleich gelang, zeigt eine schöne Reihe zahlreicher Beobachtungen, die er vom 29. April bis 9. Mai anstellte und uns mitteilte. Wegen des beschränkten Platzes in diesen Blättern können wir hier nur einige davon wiedergeben.

\begin{center}
\emph{Beobachtungen der Sonne.}

\smallskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrr|rrr|r}
1808 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Seeberg}} & \multicolumn{3}{c|}{\shortstack{Rektaszension\\der Sonne}} & \shortstack{Fehler der\\Tafeln} \\
\hline
April 30 & $23^{\mathrm{u}}$ & $57^{\mathrm{m}}$ & $4^{\mathrm{s}}16$ & $37^{\circ}$ & $29^{\prime}$ & $4^{\prime\prime}2$ & $+3^{\prime\prime}8$ \\
Mai 3 & 23 & 56 & 42.06 & 40 & 20 & 57.4 & $+1.0$ \\
5 & 23 & 56 & 29.87 & 42 & 16 & 9.9 & $+2.5$ \\
6 & 23 & 56 & 24.89 & 43 & 14 & 3.3 & $-2.0$ \\
7 & 23 & 56 & 20.06 & 44 & 11 & 59.0 & $-0.5$ \\
9 & 23 & 56 & 11.73 & 46 & 8 & 15.5 & $+\,2.6$ \\
\hline
\multicolumn{7}{r|}{Fehler der Tafeln im Mittel} & $+1.8$ \\
\end{tabular}}
\end{center}

\clearpage
\SourceLeaf{504}
\begin{center}
\emph{Beobachtungen des Mondes.}

\smallskip
{\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrr|rrr|r}
1808 & \multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Seeberg}} & \multicolumn{3}{c|}{\shortstack{Rektaszension des\\westl. $\MoonLeft$-Randes}} & \shortstack{Fehler der\\Tafeln.} \\
\hline
Mai 2 & $5^{\mathrm{u}}$ & $20^{\mathrm{m}}$ & $37^{\mathrm{s}}63$ & $120^{\circ}$ & $34^{\prime}$ & $0^{\prime\prime}3$ & $+2^{\prime\prime}5$ \\
3 & 6 & 10 & 48.31 & 134 & 7 & 50.4 & $+0.6$ \\
4 & 7 & 0 & 59.58 & 147 & 41 & 52.8 & $+5.7$ \\
5 & 7 & 51 & 44.20 & 161 & 24 & 15.9 & $+6.2$ \\
6 & 8 & 43 & 44.35 & 175 & 25 & 30.6 & $+3.1$ \\
7 & 9 & 37 & 44.89 & 189 & 57 & 4.3 & $+2.3$ \\
8 & 10 & 13 & 19.15 & 205 & 7 & 5.8 & $+6.7$ \\
\hline
\multicolumn{7}{r|}{Mittlerer Fehler der Tafeln} & $+3^{\prime\prime}9$ \\
\end{tabular}}
\end{center}

Die Tafeln, mit denen die Beobachtungen verglichen wurden, sind die neuen Sonnentafeln von Herrn \textsc{von Zach} und die Mondtafeln von \textsc{Bürg}.

Außerdem teilte uns Herr \textsc{von Lindenau} noch 8 beobachtete Positionen des \emph{Uranus} mit, 11 Positionen des \emph{Saturn}, 6 Positionen des \emph{Jupiter}, 9 Positionen der Venus und 8 Positionen des \emph{Merkur}. Wir begnügen uns damit, hier nur die Endergebnisse anzuführen, die Herr \textsc{von Lindenau} daraus gewonnen hat. Der mittlere Fehler der Uranustafeln von \textsc{de Lambre} betrug für diese Epoche $-0^{\prime\prime}8$ in der Länge und $-16^{\prime\prime}$ in der Breite. Der mittlere Fehler der Saturntafeln betrug in der Länge $+9^{\prime\prime}1$ und in der Breite $-4^{\prime\prime}3$. Die Opposition des Saturn fand 1808 am 9. Mai um $8^{\mathrm{u}}25^{\mathrm{m}}47^{\mathrm{s}}2$ mittlerer Zeit in Seeberg statt. Der mittlere Fehler der Jupitertafeln betrug in der Länge $-1^{\prime\prime}6$ und in der Breite $-1^{\prime\prime}9$. Die Beobachtungen der Venus und des Merkur hat Herr \textsc{von Lindenau} nicht verglichen, weil er die Tafeln dieser Planeten dem heutigen Stand der Astronomie nicht mehr angemessen fand. Seit einem Jahr sammelt er selbst Material für neue Venustafeln. Dafür hat er bereits mehr als 200 gute Beobachtungen zusammengetragen. Damit und mithilfe der von \textsc{la Place} entwickelten Störungsgleichungen hofft er bald etwas Vollkommeneres liefern zu können als die bisherigen Tafeln.

Als Hauptaufgabe seiner praktischen Arbeit während seines Aufenthalts auf der Seeberger Sternwarte hat sich Herr \textsc{von Lindenau} vorgenommen, die Refraktionen und die jährliche Parallaxe der Fixsterne in Rektaszension zu bestimmen. Wenn die Annahme begründet ist, dass $\alpha$ Lyrae eine Parallaxe in Deklination von $4\ldots5^{\prime\prime}$ zeigt, so muss die Parallaxe in Rektaszension $7^{\prime\prime}$ betragen. Der Unterschied zwischen dem positiven und dem negativen Maximum steigt also auf fast eine Zeitsekunde. Vergleicht man einen solchen Stern mit mehreren kleinen Sternen in seiner Nähe, so darf man hoffen, dass eine solche Differenz dem vortrefflichen 8 Fuß langen Passageninstrument von \textsc{Ramsden} nicht entgehen wird. Freilich wird der Vergleich mit kleinen Sternen im positiven und negativen Maximum beträchtlichen \emph{praktischen} Schwierigkeiten unterliegen.

Herr \textsc{von Lindenau} hat mit den Refraktionsbeobachtungen bereits begonnen. Obwohl es noch zu früh ist, daraus ein bestimmtes Ergebnis zu ziehen, ergeben sie doch alle bei einem Barometerstand von 28 Zoll und einer Temperatur von $10^{\circ}$ Réaumur eine Horizontalrefraktion von $37\ldots40^{\prime}$. (Wir bemerken bei dieser Gelegenheit, dass auch Herr Inspektor \textsc{Bessel} aus einer sehr sorgfältigen Untersuchung der Beobachtungen von \textsc{Bradley} geschlossen hat, dass der übliche Wert für die Horizontalrefraktion beträchtlich vergrößert werden muss). — Insgesamt wird Herr \textsc{von Lindenau} den Astronomen nach Ablauf eines Jahres die Ergebnisse seines Aufenthalts auf der Seeberger Sternwarte ausführlich vorlegen.

Das ganze Gebäude der eigentlichen Sternwarte ist jetzt vollständig wiederhergestellt. Am Wiederaufbau des Wohngebäudes wird gearbeitet, sodass es hoffentlich ebenfalls noch im Laufe dieses Sommers fertig wird.
\clearpage
%
\pdfbookmark[1]{Gauß über Laplaces Exposition du système du monde}{de-laplace1808}
\clearpage
\fancyhead[L]{\small LAPLACE. EXPOSITION DU SYSTÈME DU MONDE.}
\SourceLeaf{505}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 119. S. 1185..1192. 23. Juli 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Exposition du système du monde, par} M. \textsc{Laplace}, \emph{chancelier du Senat-Conservateur etc. Troisième édition, revue et augmentée par l'auteur. Chez Courcier,} 1808. 405 Seiten im Quartformat. Mit einem Bildnis des Verfassers.

Gegenstand, Aufbau, Darstellungsweise und Wert dieses in seiner Art klassischen Werks, dessen frühere Ausgaben sich in aller Händen befinden, sind zu bekannt, als dass wir uns jetzt noch damit aufhalten dürften. Eine ausführliche Besprechung seines Inhalts nach der deutschen Übersetzung der ersten Ausgabe findet sich bereits in Stück 97 und 131 dieser Blätter aus dem Jahr 1798. Die zweite Ausgabe, die 1799 erschien, hatte keine bedeutenden Änderungen erfahren. Wir beschränken uns deshalb hier auf die wichtigsten Änderungen und Zusätze, durch die sich die dritte Ausgabe von den früheren unterscheidet. Schon die größere Seitenzahl zeigt, dass die Erweiterungen erheblich sein müssen, denn die zweite Ausgabe hatte nur 351 Seiten. Die Erweiterungen bestehen teils aus einigen größeren Zusätzen, teils aus vielen kleineren. Dadurch werden die behandelten Gegenstände vollständiger erfasst und ihre Darstellung erhält einen noch engeren Zusammenhang, wird einsichtiger, fruchtbarer und interessanter. Ein besonderer Vorzug dieses Werks besteht darin, dass es von den numerischen Ergebnissen der Astronomie, soweit sie in eine allgemeine Übersicht gehören können, die neuesten und bewährtesten Bestimmungen mitteilt. In dieser Hinsicht kann es umso eher als maßgeblich gelten, als sehr viele davon auf den eigenen gründlichen Untersuchungen des Verfassers beruhen oder durch sie angeregt wurden. Wir glauben, manchem Leser einen willkommenen Dienst zu erweisen, wenn wir in dieser Besprechung die wichtigsten dieser Bestimmungen hervorheben, die seit der 2. Ausgabe weiter verbessert worden sind.

Das \emph{erste Buch}, das sich mit den \emph{scheinbaren} Bewegungen der Himmelskörper befasst, hat zwei neue Kapitel erhalten, nämlich \emph{das zehnte} über die teleskopischen Planeten Ceres, Pallas, Juno und Vesta und \emph{das elfte} über die Bewegung der Planeten um die Sonne. Das zweite Kapitel des zweiten Buchs mit derselben Überschrift ist dagegen entfallen. Tatsächlich treten die Gründe für die wahre Weltordnung deutlicher hervor, wenn vorher gezeigt worden ist, dass uns die Bewegungen der Planeten genau so erscheinen, als fänden sie auf Epizykeln statt, deren Mittelpunkt stets mit der Sonne zusammenfiele und sich mit ihr um die Erde bewegte. Das lässt sich bei Venus und Merkur aus ihren Phasen zusammen mit den aufeinanderfolgenden Änderungen ihrer scheinbaren Durchmesser beweisen, bei Jupiter und Saturn aus den Verfinsterungen der Trabanten und dem wiederholten Verschwinden des Rings. Diese Folgerungen aus den Tatsachen gehören also durchaus in den ersten Abschnitt, da sie von der Wahl des Weltsystems unabhängig sind. Vor der Erfindung der Fernrohre waren diese Tatsachen freilich unbekannt. \textsc{Ptolemäus} konnte daher in seinem System bei jedem Planeten nur das Verhältnis der Radien der Kreise und Epizykel angeben und musste ihre absoluten Größen unbestimmt lassen.

Von den verbesserten numerischen Angaben in diesem Buch nennen wir die folgenden und beziehen uns dabei auf die Seitenzahlen der zweiten Ausgabe. Dass überall die neuen Dezimaleinteilungen zugrunde liegen, braucht kaum erwähnt zu werden. Auf S. 6 beträgt die Schiefe der Ekliptik für 1801 $26^{\circ}\,07315$, ihre säkulare Abnahme (S. 11) für das gegenwärtige Jahrhundert $160^{\prime\prime}85$. Auf S. 16 beträgt der siderische Tag 0.997269672 des mittleren Sonnentags. Auf S. 17 dauert das tropische Jahr jetzt 365.242264 Tage. Auf S. 20 dauert der siderische Umlauf des Mondes 27.3216610716 Tage zu Beginn des 19. Jahrhunderts, der siderische Umlauf der Erdnähe 3232.58075
\SourceLeaf{506} Tage, der des Knotens 6793.42118 Tage. Für die Epoche von 1801 (Mitternacht vor dem 1. Januar in Paris) beträgt die mittlere Länge des Mondes $124^{\circ}01299$, die der Erdnähe $295^{\circ}66824$ und die des aufsteigenden Knotens $17^{\circ}6933$. Ferner beträgt die Exzentrizität der Mondbahn 0.0548553, die Neigung $5^{\circ}7222$ und der synodische Umlauf des Mondes 29.58058817896 Tage. Die neuen Bestimmungen zu den Planeten stellen wir weiter unten zusammen. Auf S. 51 beträgt die große Achse der Nutationsellipse $59^{\prime\prime}56$, die kleine in Teilen des Parallelkreises $111^{\prime\prime}30$. Auf S. 55 beträgt der nördliche Grad bei der mittleren Breite $73^{\circ}7$ nach den französischen Astronomen 100696 Meter, nach der neuen schwedischen Gradmessung aber nur 100316.1 Meter. Vielleicht würde sich bei einer erneuten Messung auch der von \textsc{Lacaille} am Kap gemessene Grad nicht unbeträchtlich ändern. Auf ihn scheint man wohl etwas zu viel Gewicht gelegt zu haben, um die Unregelmäßigkeit der Erdgestalt zu beweisen. Der Darstellung der wichtigsten Methoden zur Bestimmung der Länge hat \textsc{Laplace} den Wunsch beigefügt, dass sich alle Nationen darauf einigen möchten, die Länge von einem besonders auffälligen natürlichen Punkt aus zu zählen, statt von der wichtigsten Sternwarte des jeweiligen Landes. Dafür würde sich der Gipfel von Teneriffa besonders gut eignen. Auf S. 81 beträgt das Verhältnis des spezifischen Gewichts der atmosphärischen Luft zu dem des Quecksilbers beim Barometerstand 0.76 und bei der Temperatur schmelzenden Eises 1 zu 10477.9. Der ganze Abschnitt über Höhenmessungen mit dem Barometer und über die Lichtbrechung wird ausführlicher behandelt.

Im \emph{zweiten Buch} über die wahren Bewegungen der Himmelskörper finden wir nur wenige Änderungen. Im VI. (jetzt V.) Kapitel ist die Schätzung der Wahrscheinlichkeit entfallen, dass zwei beobachtete Kometen mit nahezu gleichen Elementen ein und derselbe sind. Stattdessen werden einige Vermutungen über die Wirkung der Sonnenwärme auf die Kometen gewagt. Völlig umgearbeitet ist dagegen die Tafel mit den Bestimmungsgrößen sämtlicher Planeten, die wir wegen ihrer Bedeutung hier vollständig wiedergeben. Dass \textsc{Laplace} die Epoche jetzt von Mitternacht zwischen dem 31. Dezember und dem 1. Januar an zählt, wurde bereits erwähnt.

\begin{center} \Needspace{140pt}
{\small\setlength{\tabcolsep}{6pt}
} \end{center}

Von den hier angegebenen Elementen der vier neuen Planeten sind die der Ceres die 11., die der Pallas die 9. und die der Juno die 6. von \textsc{Gauss}. Für Vesta sind es diejenigen, die Herr \textsc{Burkhardt} in der Connoissance des tems für 1809 angegeben hat und für die erst wenige Beobachtungen benutzt worden waren. Wir lassen sie deshalb hier weg, da in Deutschland längst genauere bekannt sind (Monatl. Corresp. Febr. 1808; Gött. gel. Anz. 1808 St. 14. 40. 107).

Auch das \emph{dritte Buch} über die Bewegungsgesetze hat nur ein paar kleine Zusätze erhalten. Sie betreffen die Darstellung der ersten Grundsätze der Dynamik in Gleichungen, das Prinzip der kleinsten Wirkung, den Begriff \emph{Masse} und die beiden Arten des Gleichgewichts.

Im \emph{vierten Buch} über die Theorie der allgemeinen Schwere ist das Kapitel über die Störungen der elliptischen Bewegungen der Planeten zum zweiten geworden. Hinzugekommen sind zwei Kapitel, eines über die Trabanten des Saturn und Uranus, das andere über die Anziehung zwischen den kleinsten Teilen der Körper, die nur in unmerklichen Entfernungen merklich ist (attraction moléculaire). Dieses letzte Kapitel gibt einen Überblick über die Theorie, die \textsc{Laplace} in zwei Ergänzungen zu seiner Mécanique céleste (De l'action capillaire und Supplément à la théorie de l'action capillaire) entwickelt hat. Er hat sie mit so überraschend glücklichem Erfolg zur mathematischen Erklärung der Lichtbrechung, der Erscheinungen in Kapillarröhren, der Anziehung und Abstoßung kleiner auf einer Flüssigkeit schwimmender Körper, der Haftung einer Scheibe an einer Flüssigkeit, des Schwimmens kleiner fester Körper in einer spezifisch leichteren Flüssigkeit und so weiter angewandt. Diese Entdeckungen eröffnen eine neue Epoche in der Physik. Sie bahnen den Weg zu einer Wissenschaft, die für die Natur in Bezug auf die kleinsten Teile der Körper das sein wird, was die Gravitationstheorie für die Natur im Großen ist. Eine ausführlichere Besprechung davon müssen wir uns aber für eine andere Gelegenheit aufsparen.

\SourceLeaf{508}
Von den kleineren Änderungen und Zusätzen in diesem Abschnitt nennen wir noch die folgenden. Die große Gleichung des Saturn steigt auf $9111^{\prime\prime}41$ und ihre Periode beträgt $921\frac{1}{2}$ Jahre. Die große Gleichung des Jupiter beträgt $3720^{\prime\prime}36$. Die Massen der Planeten verhalten sich zur Masse der Sonne wie 1 zu 2025810 bei Merkur, zu 356632 bei Venus, zu 337086 bei der Erde, zu 2546320 bei Mars, zu 1067.09 bei Jupiter, zu 3534.08 bei Saturn und zu 19504 bei Uranus. Der scheinbare Durchmesser des Jupiter in der Entfernung 1 beträgt $599^{\prime\prime}151$. Die Schwere eines Körpers am Erdäquator, am Jupiteräquator und am Sonnenäquator verhält sich wie die Zahlen 1000, 2566, 27933. In die Theorie des Mondes sind mehrere Zusätze eingefügt. Sie betreffen die Ungleichheiten, die von der Abplattung der Erde und von der Parallaxe der Sonne abhängen, ferner die säkularen Ungleichheiten in der Bewegung des Knotens und der Apsiden und die vor einigen Jahren entdeckte Gleichung mit einer Periode von 184 Jahren. --- Auch der Abschnitt über die Jupitertrabanten ist an mehreren Stellen ausführlicher geworden.

Das \emph{fünfte Buch} enthält die Geschichte der Astronomie. Auch hier sind es nur Umrisse, doch von solcher Hand gezeichnet, sind sie für Kenner wie für Liebhaber von großem Interesse. „Eine Darstellung der Fortschritte der erhabensten Naturwissenschaft“, sagt \textsc{Laplace}, „von Fortschritten, die selbst inmitten der Umwälzungen der Reiche stetig weitergehen, mag über die Unglücksfälle hinwegtrösten, deren Schilderungen die Annalen aller Völker füllen.“ Auch dieser Teil des Werks ist um manche Zusätze und interessante Überlegungen bereichert. Dazu gehören die Bemerkungen über die Spuren astronomischer Kenntnisse, die man bei den indigenen Völkern Mexikos und Perus vorfand. Erstere kannten die Länge des tropischen Jahres sehr genau. Sie verwendeten eine Schaltmethode, die dafür $365\frac{25}{104}$ Tage oder 365 Tage, 5 Stunden, 46 Minuten und 9 Sekunden voraussetzt. Dabei ist sehr bemerkenswert, dass ihnen die Einteilung der Zeit in Wochen, die man bei allen Völkern der Alten Welt findet, unbekannt war und dass sie stattdessen einen Zeitraum von fünf Tagen hatten.

Am Schluss des Werks stehen noch sechs historische Anmerkungen. Die erste bezieht sich auf einige chinesische Beobachtungen von \textsc{Tcheou-Kong}, nach denen ungefähr im Jahr 1100 vor unserer Zeitrechnung die Schiefe der Ekliptik $26^{\circ}5563$ und die Rektaszension des Sterns $\varepsilon$ im Wassermann $297^{\circ}8096$ betrugen. Nach den Formeln von \textsc{Laplace} sollten sie für dieses Jahr $26^{\circ}5161$ beziehungsweise $298^{\circ}7265$ betragen. Um die letzteren Zahlen vollständig in Übereinstimmung zu bringen, müsste man nur noch 54 Jahre weiter zurückgehen. Die zweite betrifft einen Bericht, den uns \textsc{Geminus} über die Kenntnisse der Chaldäer von der Bewegung des Mondes überliefert hat. Die dritte Anmerkung betrifft die Beobachtung der Sonnenwende in Marseille durch \textsc{Pytheas}. Die vierte vergleicht die Angaben von \textsc{Hipparch} zur Bewegung des Mondes in Bezug auf die Sonne, die Erdnähe und den Knoten mit den Bestimmungen, die aus der Theorie der säkularen Ungleichheiten von \textsc{Laplace} folgen. Die fünfte vergleicht die größte Mittelpunktsgleichung der Sonne, die Lage der Sonnenferne, die Länge des Jahres und die Schiefe der Ekliptik nach den Bestimmungen der Araber mit den neuesten Angaben. Die sechste schließlich stellt die Bestimmungen der Schiefe der Ekliptik von \textsc{Tcheou-Kong} aus dem Jahr 1100 vor Christus, von \textsc{Pytheas} aus dem Jahr 350 vor Christus, von \textsc{Ibn Junis} aus dem Jahr 1000, von \textsc{Cocheou-Kong} aus dem Jahr 1280 und von \textsc{Ulug-Beigh} aus dem Jahr 1437 sowie die neuesten von 1801 den Ergebnissen der Theorie gegenüber.
\clearpage
%
\pdfbookmark[1]{Gauß über Bodes Astronomisches Jahrbuch für 1810}{de-bode1810review}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\SourceLeaf{509}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 155. S. 1545..1552. 26. September 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Beim Verfasser und in Kommission bei \textsc{Fr. Braunes}. \emph{Astronomisches Jahrbuch für das Jahr} 1810, \emph{nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen und Nachrichten. Von} \textsc{J. E. Bode}. 1807. 268 Seiten im Oktavformat und eine Kupfertafel. Berlin.

Der erste Teil dieses geschätzten und für jeden Astronomen unentbehrlichen Jahrbuchs, der den astronomischen Kalender enthält, ist ebenso eingerichtet wie im vorangegangenen Jahrgang. Der verehrte Herausgeber hat sich jedoch seit jeher unermüdlich darum bemüht, es brauchbarer zu machen, und Vorschläge und Wünsche in dieser Richtung berücksichtigt. Deshalb erlauben wir uns, hier einige solche Wünsche vorzutragen, die, wie wir sicher wissen, auch mehrere andere Astronomen seit Langem hegen. Die ausführliche Erläuterung des Kalenders und seines Gebrauchs wurde seit dem Jahrgang 1800 nicht wieder abgedruckt. Wir finden das sehr lobenswert, denn dieser ziemlich umfangreiche Aufsatz würde Platz einnehmen, den man besser nutzen könnte. Außerdem darf man \emph{das Meiste}, was er enthält, ohnehin bei jedem als bekannt voraussetzen, der den Himmel beobachten will. Einiges aus dieser Erläuterung betrifft jedoch die willkürlichen und nicht selbstverständlichen Festlegungen des Kalenders. Das sollte man wirklich zu einer ständigen Rubrik machen oder auf andere Weise in den Kalender aufnehmen. Dass zum Beispiel alle Planetenpositionen für Mitternacht wahrer Berliner Zeit angesetzt sind, mit Ausnahme von Venus und Merkur, deren Positionen für Mittag gelten, errät niemand von selbst. Wer den Jahrgang 1800 nicht nachschlagen kann, bleibt darüber im Ungewissen. Ebenso steht es mit der Angabe, dass die Bedeckungen der Fixsterne durch den Mond für die wahre Zeit gelten und nicht für die mittlere, die heute bei fast allen Astronomen üblich ist. Bei der scheinbaren Schiefe der Ekliptik wird die Nutation stets mit umgekehrtem Vorzeichen angegeben. Ohne Erklärung ist das nicht selbstverständlich. Da die scheinbare Schiefe die Nutation enthält, würde man eher annehmen, dass man diese davon abziehen muss, um die mittlere Schiefe zu erhalten. Bei der Angabe im Jahrbuch verhält es sich aber umgekehrt. Auch können wir es nicht gutheißen, dass Herr \textsc{Bode} die Schiefe der Ekliptik noch immer nach den älteren Sonnentafeln von Herrn \textsc{von Zach} angibt. Nach den neueren Beobachtungen, die englische, französische und italienische Astronomen schon seit vielen Jahren anstellen, ist sie um $8^{\prime\prime}$ zu groß. Daher sind auch alle Deklinationen der Sonne im Jahrbuch zu groß und ergeben, wenn man sich auf sie verlässt, je nach Jahreszeit unrichtige Polhöhen. Es wäre auch zu wünschen, dass Herr \textsc{Bode} die unbequeme Zeitangabe nach Vormittags- und Nachmittagsstunden durch die unter Astronomen übliche ersetzt. Wir kennen mehrere Fälle, in denen Sternbedeckungen und Verfinsterungen der Jupitermonde allein wegen der Angabe in bürgerlicher Zeit verpasst wurden. Auf den Wunsch eines Rezensenten im 41. Stück der Literaturzeitung von 1797 hin hat Herr \textsc{Bode} seit 1800 bei den Planetenpositionen auch die heliozentrischen Längen und Breiten aufgenommen, dafür aber die Rektaszensionen weggelassen. Damit waren wir nie zufrieden. Wir glauben, dass die geozentrische Rektaszension und Deklination das Allerwesentlichste in einer astronomischen Ephemeride sind. Lieber würden wir alle anderen Spalten zu den Planeten entbehren als diese beiden notwendigen Größen. Gewiss würde jeder Astronom aus mancherlei Gründen begrüßen, wenn auch die Abstände von der Erde angegeben würden, die zur Bestimmung der Aberration unentbehrlich sind. Die Gründe, aus denen jener Rezensent die heliozentrischen Positionen wünschte, scheinen uns nicht so erheb\SourceLeaf{510}lich. Wir glauben, dass sich von diesen beiden Spalten wenig Gebrauch machen lässt, zumal Herr \textsc{Bode} unter den monatlichen Erscheinungen die Oppositionen und Konjunktionen der Planeten angibt, die sich notfalls ebenso leicht aus den geozentrischen Positionen ableiten lassen. Wir könnten hier noch manche anderen Wünsche anfügen, zu denen uns der langjährige Gebrauch astronomischer Ephemeriden veranlasst hat. Da sie sich jedoch kaum ohne größere Änderungen an deren Form und Einrichtung erfüllen ließen, beschränken wir uns hier auf einen einzigen Wunsch. Wenn der verdienstvolle Herausgeber ihn erfüllte, würde er allen einen großen Gefallen tun, die viel mit Planeten- und Kometenrechnungen zu tun haben und für die das Berechnen der Sonnenpositionen stets sehr viel Zeit beansprucht. Dieser Zeitaufwand ließe sich in sehr vielen Fällen ganz vermeiden, wenn die Abstände der Sonne von der Erde oder ihre Logarithmen für jeden einzelnen Tag des Jahres angegeben würden, notfalls sogar mit einer Dezimalstelle weniger, als Herr \textsc{Bode} in den letzten vier Jahrgängen angegeben hat. Die dadurch etwas vermehrte Arbeit könnte der Herausgeber ausgleichen, indem er bei den Längen und Breiten des Mondes die Sekunden wegließe. Ihre Berechnung kostet ungeheure Arbeit, und wir glauben behaupten zu können, dass sie kaum oder überhaupt nicht gebraucht werden.

Zu diesen Bemerkungen über die Einrichtung des Jahrbuchs hat uns allein der aufrichtige Wunsch bewogen, es noch brauchbarer zu sehen. Nun wenden wir uns den Abhandlungen zu, die dem astronomischen Jahrbuch bleibenden Wert geben. 1) Untersuchung der wahren elliptischen Bewegung des Kometen von 1769, von \textsc{Fr. W. Bessel}. Diese Schrift wurde für einen Wettbewerb um einen Preis von 30 Friedrichsd’or eingereicht, den ein Ungenannter für die beste astronomische Abhandlung oder die bemerkenswerteste Entdeckung ausgesetzt hatte. Man sprach Herrn \textsc{Bessel} jedoch nur die eine Hälfte zu und die andere Herrn \textsc{Huth} als Mitentdecker der beiden Kometen des Jahres 1805. Die elliptische Bahn jenes Kometen hatte schon mehrere Astronomen beschäftigt, unter denen Pater \textsc{Asklepi} sie am sorgfältigsten untersucht hatte. Der Gegenstand verdiente aber durchaus eine neue Bearbeitung. Dazu luden vor allem die großen Verbesserungen unserer Sternverzeichnisse und Sonnentafeln ein, mit deren Hilfe man auf viel zuverlässigere Ergebnisse hoffen durfte. Herr \textsc{Bessel} hat ihn jetzt so vorbildlich und erschöpfend behandelt, dass nichts zu wünschen übrig bleibt. Wenn man zugestehen darf, dass die von Herrn \textsc{Bessel} aus einer neuen, äußerst sorgfältigen Auswertung sämtlicher guter Beobachtungen abgeleiteten Fundamentalpositionen bis auf $5^{\prime\prime}$ in Rektaszension und Deklination zuverlässig sind, so liegt die Umlaufzeit des Kometen zwischen $1691\frac{3}{5}$ und 2673 Jahren. Besondere Aufmerksamkeit verdient das Verfahren von Herrn \textsc{Bessel} zur Berechnung der Wirkung der Refraktion. Nur schade, dass die dazugehörigen Formeln durch mehrere Druckfehler völlig entstellt sind und man sie deshalb ohne einen späteren ausführlichen Aufsatz über diesen Gegenstand in der Mon. Corresp. gar nicht gebrauchen kann. 2) Über die geografische Länge von Havanna, von Herrn \textsc{Oltmanns}. Nach Beobachtungen von \textsc{Churrucca}, \textsc{Robredo}, \textsc{v. Humboldt} und \textsc{Galiano} beträgt sie im Mittel $5^{\mathrm u}\,38^{\mathrm m}\,51^{\mathrm s}5$ westlich von Paris. 3) Tafeln zur Reduktion der Höhen des Polarsterns auf die Meridianhöhe, für die Breite von Berlin. 4) Scheinbare Helligkeitsänderungen von Algol in den Jahren 1808, 1809, 1810, von Herrn Professor \textsc{Wurm}. 5) Drittes und viertes Verzeichnis der verglichenen Helligkeiten der Fixsterne, von Herrn \textsc{Herschel}. 6) Über die wahre geografische Länge des in Peru gemessenen Breitengrads, von Herrn \textsc{Oltmanns}. Aus den Beobachtungen von \textsc{Humboldt}, \textsc{Ulloa} und den französischen Akademikern ergibt sich als mittlere Länge von Quito $5^{\mathrm u}\,24^{\mathrm m}\,20^{\mathrm s}$. Der letzte Band der Connoissance des tems für 1809 gab dafür nach \textsc{Bouguer} noch $5^{\mathrm u}\,21^{\mathrm m}\,0^{\mathrm s}$ an. 7) Tafeln zur Berechnung der jährlichen Änderung der Rektaszension und Deklination der Fixsterne. In diesen Aufsatz haben sich mehrere Unrichtigkeiten eingeschlichen. Die Wirkung von Sonne und Mond bringt nicht die jähr\SourceLeaf{511}liche Änderung von $50^{\prime\prime}15$ in der Länge hervor, die sich durch die Änderung der Schiefe der Ekliptik noch um $0^{\prime\prime}135$ vergrößert, wie der Verfasser des Aufsatzes es ausdrückt. Vielmehr wird die durch die Wirkung von Sonne und Mond erzeugte sogenannte lunisolare Präzession durch die Verschiebung der Ekliptik wieder etwas vermindert. Diese Verschiebung hat zwar dieselbe Ursache wie die Abnahme der Schiefe, darf aber nicht mit ihr verwechselt werden. Dadurch sinkt die Präzession auf $50^{\prime\prime}15$ oder nach genaueren Bestimmungen auf $50^{\prime\prime}10$, den beobachteten Wert. Die Koeffizienten des veränderlichen Teils der Präzession in Rektaszension und die Formel für die Änderung der Deklination sollten ganz gleich sein. Auch die Regel zur Berechnung der Änderung der jährlichen Variation ist falsch. 8) Beitrag zu den Verfahren, eine Reihe von Monddistanzen zur Berechnung geografischer Längen heranzuziehen, von Herrn \textsc{Jabbo Oltmanns} (der Unterschied zwischen scheinbarer und wahrer Distanz wird für drei Zeitpunkte berechnet und daraus durch Interpolation für alle Beobachtungen bestimmt). 9) Astronomische Beobachtungen in Prag 1806, von den Herren \textsc{David} und \textsc{Bittner}. 10) Methode zur Bestimmung der geografischen Position von Gegenständen auf der Erde mithilfe beobachteter Azimute, Höhenwinkel und relativer Höhen, nebst einigen Hilfstafeln zur Berechnung barometrischer Höhenmessungen, von Herrn \textsc{Jabbo Oltmanns}. Viel Genauigkeit kann dieses Verfahren freilich nicht liefern. In ganz unbekannten Gegenden, wo andere Beobachtungen fehlen, ist es aber nicht zu verwerfen. 11) Über das röhrenförmige Pendel von \textsc{Troughton}, von Herrn \textsc{Schnitter} in Aachen. Im Jahrbuch für 1808 war die Erfindung von \textsc{Troughton} so beschrieben, dass sich selbst mit den Angaben des Erfinders für die Ausdehnung von Messing und Stahl nicht die richtige Kompensation ergab. Herrn \textsc{Schnitter} gebührt Dank dafür, dass er darauf aufmerksam gemacht hat und darauf hinwies, dass für eine vollkommene Kompensation alle sich nach unten ausdehnenden Stangen aus Stahl bestehen müssen. Der Rezensent, der den Originalaufsatz von \textsc{Troughton} (\textsc{Nicholson}’s philosophical journal, Bd. IX) vor sich hat, glaubt allerdings darauf hinweisen zu müssen, dass der Irrtum allein in der falschen Übersetzung im Jahrbuch liegt. Die Vorschrift von \textsc{Troughton} ist genau so, wie sie nach den Angaben von Herrn \textsc{Schnitter} sein muss. 12) Astronomische Beobachtungen und Bemerkungen von Herrn \textsc{van Beeck Calkoen}. 13) Beobachtung der Bedeckung von $\alpha$ im Skorpion am 2c.\ März 1805 und der Sonnenfinsternis vom 16. Juni 1806 auf der Insel Leon bei Cadiz, von Herrn \textsc{Canelas}. 14) Astronomische Beobachtungen in Wien 1806, von Herrn \textsc{Triesnecker}. 15) Entdeckung und Beobachtung eines vierten neuen Planeten von Herrn Dr. \textsc{Olbers}. 16) Beobachtung und Berechnung der Bahn des Kometen von 1806, Beobachtungen von Vesta und Juno und von Sternbedeckungen, von Herrn F. W. \textsc{Bessel}. 17) Messung der scheinbaren Größe der Vesta, von Herrn \textsc{Schröter} (am 26. April 1807 betrug der scheinbare Durchmesser $0^{\prime\prime}488$, woraus ein wahrer Durchmesser von 68 Meilen folgt). 18) Beobachtung der Vesta und Berechnung der Elemente ihrer Bahn und ihres Laufs für 1808, von Herrn Dr. \textsc{Gauss}. 19) Beobachtungen der Vesta in Berlin, vom Herausgeber. 20) Astronomische Beobachtungen und Bemerkungen von Herrn \textsc{Fritsch} in Quedlinburg. Die Beobachtungen der Planeten, auch die der Juno im Jahr 1807, als sie sehr schwer zu beobachten war, machen Herrn \textsc{Fritsch} Ehre, auch wenn sie für den Astronomen mangels einer gehörigen Zeitbestimmung nicht brauchbar sind. 21) Über ein Quecksilberpendel, von Herrn \textsc{Th. Blacker} in London. 22) Astronomische Beobachtungen von Herrn \textsc{Lalande}. 23) Beobachtungen zu den klimatischen Verhältnissen und zur Atmosphäre des Saturn, von Herrn Dr. \textsc{Herschel}. Die von Herrn Dr. H. bemerkten Farbänderungen der Polargegenden des Saturn scheinen periodisch zu sein. Herr H. sieht sie als Beweis für das Vorhandensein einer Atmosphäre an. Astronomische Beobachtungen an der Berliner Sternwarte 1806. Die Kriegsunruhen im Herbst dieses Jahres führten dabei zu mancherlei Störungen und Unterbrechungen. 25) Lauf der Pallas und Juno im Jahr 1808 (vorausberechnet). 26) Über beobachtete Unterschiede in den scheinbaren Größen einiger Sterne, von Herrn Dr. \textsc{Koch} in Danzig. 27) Astronomische Beobachtun\SourceLeaf{512}gen in Spanien (einigen spanischen Schriften entnommen). 28) Einige Bemerkungen zur physikalischen Astronomie, von Herrn \textsc{Huth} in Frankfurt an der Oder. 29) Beitrag zu geografischen Längenbestimmungen, von Herrn \textsc{Oltmanns}. 30) Der Vorschlag des Grafen \textsc{von Platen} für ein Verfahren zur Lösung einer astronomischen Aufgabe beruht im Wesentlichen darauf, Produkte von Sinuswerten in Summen umzuwandeln, wie es die Astronomen vor der Erfindung der Logarithmen taten. Heute rechnet man in den meisten Fällen bequemer mit Logarithmen. Gerade in den Fällen, von denen der Verfasser spricht, findet der Rezensent das vorgeschlagene Verfahren nicht bequem. 31) Vorschlag für ein Verfahren zur Bestimmung der Horizontalrefraktion mithilfe der geografischen Länge, von Herrn \textsc{Oltmanns} (mithilfe der Abstände des Mondes von der tief stehenden Sonne). 32) Zusatz von Herrn \textsc{Fischer} zu der Abhandlung über die beste Form der Objektivspiegel im Jahrbuch 1806. Herr F. nimmt hier seine irrige Behauptung zurück, dass sphärische Spiegel den parabolischen vorzuziehen seien. 33) Verschiedene astronomische Beobachtungen und Nachrichten. Aufmerksamkeit verdient die Mitteilung über einen Stern fünfter Größe, den Herr \textsc{Hecker} in Remplin bei $\alpha$ im Füllen am 17. August 1804 beobachtete und der danach nicht wieder gesehen wurde. Wir wundern uns nur, dass Herr \textsc{Hecker} dies nicht sogleich mitgeteilt hat, als die Nachricht vielleicht von Nutzen hätte sein können.
\clearpage
%
\pdfbookmark[1]{Gauß über Picot und Sigorgne}{de-picot1808}
\clearpage
\fancyhead[L]{\small ANZEIGEN.}
\hypertarget{native-512-lower}{}\label{native-512-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 164. S. 1639..1640. 13. Oktober 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Genf. In der Bibliothèque Britannique vom Mai 1808 finden wir unter der Überschrift \emph{Sur les vingt-une dernières Comètes et les nouvelles planètes; par le Prof.} \textsc{P. Picot} einen Auszug aus einem Brief von \textsc{Olbers} mit einigen (bei uns hinlänglich bekannten) Nachrichten über den jüngsten Kometen und die vier neuen Planeten. Wertvoll ist die Zusammenstellung der parabolischen Elemente der 21 jüngsten seit 1790 erschienenen Kometen nach den zuverlässigsten Bestimmungen. \emph{Neun} davon stammen von \textsc{Olbers} selbst. Zugleich lässt uns dieser vortreffliche Astronom auf eine eigene Schrift über seine bekannte Hypothese zur Entstehung der Asteroiden hoffen. --- Ferner \emph{Demonstration de la création immédiate de la terre en état solide, et de l'impossibilité des causes physiques pour la formation de sa figure, par Mr. l'Abbé} \textsc{Sigorgne}. Da sowohl der von \textsc{Lacaille} am Kap der Guten Hoffnung gemessene Breitengrad als auch die verschiedenen auf der Nordhalbkugel gemessenen Breitengrade eine unregelmäßige Gestalt der Erde bewiesen hätten, könne die Erde weder flüssig noch weich gewesen sein, als sie ihre Drehbewegung erhielt. Sie müsse damals schon ein fester Körper und folglich auch schon vorher an den Polen abgeplattet gewesen sein. Der Rezensent hält weder die Prämissen für gesichert noch die Schlussfolgerung für richtig. \textsc{Lacaille}s Breitengrad dürfte ebenso sehr einer neuen Korrektur bedürfen wie der lappländische damals. Selbst der in Peru gemessene ist noch mit Zweifeln behaftet. Zwar lässt sich nicht bezweifeln, dass der Erdkörper bis zu einem gewissen Grad unregelmäßig ist. Daraus kann man aber keineswegs schließen, dass eine Entstehung durch physikalische Ursachen unmöglich sei. Die Erde hätte nur dann ein vollkommen regelmäßiger Körper werden können, wenn alle Teile der Masse, aus der sie sich bildete, vollkommen flüssig gewesen und so lange geblieben wären, bis sie sich nach den Gesetzen der Hydrostatik angeordnet hätten.
\clearpage
%
\pdfbookmark[1]{Gauß über Bouvards Jupiter- und Saturntafeln}{de-bouvard1808}
\clearpage
\fancyhead[L]{\small BOUVARD. JUPITER UND SATURN.}
\SourceLeaf{513}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 177. S. 1761..1764. 5. November 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Bei Courcier. \emph{Tables astronomiques publiées par le bureau des longitudes de France. Nouvelles tables de Jupiter et de Saturne calculées d'après la théorie de M. }\textsc{Laplace}, \emph{et suivant la division decimale de l'angle droit; par M.} \textsc{Bouvard}. 1808. Im Quartformat. Paris.

Diese Tafeln sind als Fortsetzung der Sonnen- und Mondtafeln anzusehen, die 1806 herausgegeben und bereits im 95. Stück dieser Blätter von 1807 besprochen wurden. Sie sind die kostbare Frucht der Untersuchungen, die \textsc{Laplace} mehr als 20 Jahre lang fortgesetzt und immer weiter verfeinert hat. Sie betreffen die Störungen, durch die die Bewegungen der beiden größten Planeten unseres Sonnensystems so verwickelt werden. Es ist bekannt, mit welch glücklichem Erfolg dieser große Geometer hier wie in allen anderen Gebieten der physikalischen Astronomie, die er erforscht hat, alle Schwierigkeiten überwunden und die widerspenstigen Bewegungen der Rechnung unterworfen hat. Ihm verdanken wir es, dass wir diese Bewegung jetzt fast ebenso genau berechnen wie beobachten können. Die auf den ersten Untersuchungen von \textsc{Laplace} beruhenden Jupiter- und Saturntafeln, die \textsc{Delambre} berechnet hatte, wichen schon selten um eine halbe Minute vom Himmel ab. Seitdem hat \textsc{Laplace} die Berechnung der Störungen noch viel weiter geführt. Unter Berücksichtigung dieser Rechnungen hat \textsc{Bouvard} aus einer äußerst sorgfältigen Auswertung aller seit einem halben Jahrhundert beobachteten Oppositionen die elliptischen Elemente neu bestimmt. Das hat eine dreimal so große Übereinstimmung ergeben. Die letzten Ergebnisse dieser Arbeit, nämlich die in Formeln gefassten Bewegungen von Jupiter und Saturn, sind bereits im 8. Teil der Mécanique céleste, S. 337, veröffentlicht worden. Im vorliegenden Werk finden wir sie nun in Tafeln. Über deren Einrichtung haben wir nur noch wenig hinzuzufügen, da sie in den meisten Punkten mit der aus den Sonnentafeln von \textsc{Delambre} bekannten Einrichtung übereinstimmt. Man zählt die Zeiten ab Mitternacht statt ab Mittag. Die von der Sonnennähe aus gemessenen Anomalien und die Gleichungen wurden alle positiv gemacht, indem man zu jeder eine konstante Größe addierte und die Summe aller dieser Zusätze von der Mittelpunktsgleichung (die, wo nötig, durch Hinzufügen von 400 Dezimalgraden positiv gemacht wurde), vom elliptischen Radiusvektor und vom Abstand vom Nordpol, der an die Stelle der Breite tritt, wieder abzog. Alle diese Festlegungen haben seit Langem den Beifall der Astronomen gefunden, abgesehen von der neuen Art der Zeitrechnung, die man ohne irgendeinen erkennbaren Nutzen eingeführt hat. Mit der Dezimaleinteilung des Quadranten in diesen 'Tafeln will man versuchen, die Astronomen nach und nach daran zu gewöhnen. Solange jedoch zugleich Sonnen- und Sinustafeln nach der alten Einteilung gebraucht werden müssen, ist dies eher eine Unbequemlichkeit als eine Erleichterung.

Die den Tafeln vorangestellte Einleitung beschreibt zunächst die einzelnen Tafeln. Darauf folgen die Formeln, nach denen sie berechnet wurden. Sie unterscheiden sich von den an der genannten Stelle der Mécanique céleste angegebenen nur dadurch, dass man alle Epochen und veränderlichen Koeffizienten von 1750 auf 1800 reduziert hat. Schließlich folgt die vollständige Berechnung einer Jupiterbeobachtung vom 2. April 1806, bei der die Tafeln um $20^{\prime\prime}0$ in der Länge und um $19^{\prime\prime}7$ in der Breite abweichen ($6^{\prime\prime}8$ und $6^{\prime\prime}4$ nach der Sexagesimaleinteilung). Das ist der Fehler für die geozentrische Position. Anschließend wird gezeigt, wie man daraus den Fehler der heliozentrischen Position ableiten kann. Da man dabei aber den berechneten Radiusvektor als vollkommen genau ansehen muss, hätte man darauf hinweisen müssen, dass sich dieses Verfahren nur dort mit einiger Sicherheit anwen\SourceLeaf{514}den lässt, wo ein mäßiger Fehler im Radiusvektor nur einen sehr geringen Einfluss auf Länge und Breite hat, also nur bei entfernten Planeten oder in der Nähe der Opposition sowie bei mäßigen Neigungen oder in der Nähe der Knoten.

Da diese Jupiter- und Saturntafeln allein auf den neueren Beobachtungen beruhen, ist es interessant zu sehen, mit welcher Genauigkeit sie ältere Beobachtungen wiedergeben. Besonders bemerkenswert ist in dieser Hinsicht die Begegnung der beiden Planeten, die \textsc{Ibn Junis} am 31. Oktober 1007 in Kairo beobachtete. Nach der Rechnung von \textsc{Bouvard} ergibt sich hier zwischen den Tafeln und der Beobachtung ein Unterschied von $11^{\prime}\,25^{\prime\prime}$ in der Länge und von $6^{\prime}\,56^{\prime\prime}$ in der Breite (Sexagesimaleinteilung), der den möglichen Beobachtungsfehler kaum übersteigt. Wir bemerken hierzu noch, dass sich nach dem Erscheinen der vorliegenden Tafeln ein kleiner Fehler in der großen Gleichung sowohl für Jupiter als auch für Saturn gefunden hat. Ein Glied war mit falschem Vorzeichen angesetzt worden. Diese Änderung in der großen Gleichung macht aber zugleich eine kleine Änderung der Epochen und mittleren Bewegungen nötig. Demnach muss zu $q^{\mathrm{IV}}$ (Mécan. cél., Band 4, S. 338) noch Folgendes hinzugefügt werden
\[
\begin{aligned}
&51^{\prime\prime}98 + t.0^{\prime\prime}4156\\
&{}- (73^{\prime\prime}58 - t.0^{\prime\prime}0103)\sin(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})\\
&{}+ (47^{\prime\prime}63 + t.0^{\prime\prime}0287)\cos(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})
\end{aligned}
\]
und zu $q^{\mathrm{V}}$ (ebenda)
\[
\begin{aligned}
&-127^{\prime\prime}13 - t.1^{\prime\prime}0212\\
&{}+ (179^{\prime\prime}952 - t.0^{\prime\prime}025192)\sin(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})\\
&{}- (116^{\prime\prime}541 + t.0^{\prime\prime}070196)\cos(5n^{\mathrm{V}}t - 2n^{\mathrm{IV}}t + 5\varepsilon^{\mathrm{V}} - 2\varepsilon^{\mathrm{IV}})
\end{aligned}
\]
Dadurch wird der oben genannte Fehler in der Länge auf $5^{\prime}\,22^{\prime\prime}$ verringert und ist damit so klein, dass man ihn ohne Bedenken der Beobachtung zuschreiben kann.

\clearpage
%
\pdfbookmark[1]{Gauß über Humboldt und Oltmans}{de-humboldt1808}
\clearpage
\fancyhead[L]{\small HUMBOLDT. CONSPECTUS LONGITUDINUM ETC.}
\hypertarget{native-514-lower}{}\label{native-514-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 193. S. 1928. 3. Dezember 1808.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Conspectus longitudinum et latitudinum geographicarum, per decursum annorum} 1799 \emph{ad} 1804 \emph{in plaga aequinoctiali ab} \textsc{Alex. de Humboldt} \emph{astronomice observatarum, calculo subjecit} \textsc{Jabbo Oltmans}. 16 Seiten im Folioformat. Bei \textsc{F. Schöll} und \textsc{J. G. Cotta} in Paris und Tübingen.

Den wertvollen Ergebnissen, die die Geografie der amerikanischen Tropenländer der Reise von Herrn \textsc{von Humboldt} verdankt, wird bekanntlich ein eigener Teil seines großen Werks gewidmet. Darin dürfen wir alle seine zahlreichen astronomischen Beobachtungen in voller Länge erwarten, dazu eine sehr sorgfältige Auswertung dieser Beobachtungen durch den bereits angesehenen Herrn \textsc{Jabbo Oltmans}. Da der Druck dieses Werks jedoch beträchtliche Zeit beanspruchen wird, hat man inzwischen diese Übersicht der wichtigsten Ortsbestimmungen zusammengestellt. Sie enthält nur die Endergebnisse. Fast dreihundert Bestimmungen werden hier mitgeteilt, die größtenteils auf den eigenen Beobachtungen von Herrn \textsc{von Humboldt} beruhen. Man kann nicht umhin, die Tatkraft und Vielseitigkeit dieses Mannes zu bewundern. Er verfolgte so viele verschiedenartige Ziele zugleich und wusste doch jedes so zu erreichen, als hätte er ihm seine Zeit und Kräfte ungeteilt widmen können.
\clearpage
%
\pdfbookmark[1]{Gauß über Hardings Himmelsatlas}{de-harding1809}
\clearpage
\fancyhead[L]{\small HARDING. HIMMELSATLAS.}
\SourceLeaf{515}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 61. S. 601..607. 17. April 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\textsc{K. L. Harding}. \emph{Neuer Himmelsatlas}. \emph{Erste Lieferung} mit den Blättern I. II. V und IX. Beim Verfasser und in Kommission bei \textsc{Friedrich Perthes} in Hamburg, 1809.

Mit Vergnügen zeigen wir die ersten Früchte eines Unternehmens an, auf dessen Ausführung Kenner und Liebhaber der Astronomie seit mehreren Jahren mit Verlangen gewartet haben. Die schwierigen Zeitumstände haben ihm zwar schwere Hindernisse in den Weg gelegt, seinen Fortgang aber glücklicherweise nicht aufgehalten. Das Bedürfnis nach möglichst genauen und sehr detaillierten Himmelskarten war schon früher oft zu spüren, besonders wenn Kometen erschienen. Seit der Entdeckung der Ceres und der drei anderen verschwisterten neuen Planeten ist dieses Bedürfnis für alle, die diese so bemerkenswerten Himmelskörper beobachten oder auch nur sehen wollen, so dringend geworden, dass jeder Freund der Sternkunde es nur höchst willkommen heißen kann, wenn diese Lücke geschlossen wird, und zwar so, wie es diese ersten vier Blätter zeigen. Unser verdienter Kollege hatte sich schon vor mehr als fünf Jahren, bald nach der Entdeckung der Ceres und der Pallas, zu diesem Unternehmen entschlossen. Anfangs war der Plan freilich etwas enger gefasst. Es sollten nur diejenigen Zonen des Himmels bearbeitet werden, in denen uns diese beiden Planeten erscheinen können. Die Abgrenzung dieser Zonen gab damals Anlass zu einem interessanten analytischen Problem, das Herr Professor \textsc{Gauss} in der Monatlichen Correspondenz (August 1804 [S. 106 d. B.]) gelöst hat. Herr Professor \textsc{Harding} begann seine Arbeit unter den glücklichsten Vorzeichen. Die Entdeckung eines dritten neuen Planeten ({\LatitudeSymbols οὐ τύχης ἀλλ' ἀρετῆς εὐτυχούσης ἔργον}, wie \textsc{Delambre} mit Plutarchs Worten sagt) belohnte gleichsam im Voraus die umfangreiche Arbeit, die er auf sich genommen hatte. Aber gerade diese Entdeckung und die im Jahr 1807 Herrn Dr. \textsc{Olbers} geglückte Auffindung eines vierten Planeten machten die Erweiterung des Plans schon notwendig. Die Überzeugung von der Wichtigkeit der Sache und die vielfach von anderen Astronomen geäußerten Wünsche bewogen Herrn Professor \textsc{Harding}, die ursprünglichen Beschränkungen ganz fallen zu lassen und das Unternehmen auf den gesamten Fixsternhimmel auszudehnen, soweit er für europäische Beobachter von Interesse ist und soweit angemessene Hilfsmittel zu seiner Bearbeitung vorhanden sind. Vom ersten, enger gefassten Plan sind daher nur in der Nummerierung und Anordnung der Karten Spuren geblieben. Wer sich für diese neue Darstellung des Sternhimmels interessiert, dem muss es natürlich auch am gelegensten sein, dass die Blätter mit Teilen des Zodiakus der neuen Planeten zuerst erscheinen, um dem dringendsten Bedürfnis so früh wie möglich abzuhelfen.

Herr Professor \textsc{Harding} hat \emph{alle} Sterne in seine Karten aufgenommen, für die \emph{zuverlässige} Bestimmungen oder Beobachtungen vorliegen. Außerdem hat er nach eigenen Beobachtungen eine beträchtliche Zahl von Sternen eingetragen, die noch in keinem Verzeichnis vorkommen. Diese Bestimmungen wird er dem Atlas demnächst beifügen. Bedenkt man, wie viel besonders in letzter Zeit für die bessere Kenntnis des Fixsternhimmels getan worden ist, kann man selbst beurteilen, wie sehr der neue Atlas mit der Fülle seines Inhalts alle seine Vorgänger übertreffen muss. So hat etwa das Sternbild des Wassermanns auf den Himmelskarten von \textsc{Flamsteed} 108 Sterne und auf den großen Himmelskarten von \textsc{Bode} 343. Auf den Karten von Herrn Professor \textsc{Harding}, Blatt IX und VIII, zählen wir dagegen 1444 Sterne. Blatt VIII ist zwar erst für die zweite Lieferung bestimmt, liegt uns aber schon als Stich vor. Es ist schwer zu entscheiden, ob diese Fülle selbst oder die beispiellose Gewissenhaftigkeit, mit der sie genutzt wurde, als der größe\SourceLeaf{516}re Vorzug dieser Karten gelten soll. Alle bisherigen Bearbeiter von Himmelskarten haben die Sterne stets so eingetragen, wie die für die besten gehaltenen Quellen sie angeben. Auch wenn sie, wie Herr Professor \textsc{Bode} bei seinem Atlas, durch sorgfältige Vergleiche, Vermutungen und scharfsinnige Kritik viele Fehler aller Art erfolgreich beseitigten, die bei einer so ungeheuren Menge an Zahlen in den Fixsternverzeichnissen unvermeidlich waren, mussten doch sehr viele Fehler unbemerkt bleiben und in die Karten übergehen, weil diese Mittel zu ihrer Entdeckung nicht ausreichten. Daher stehen auf den bisherigen Himmelskarten so viele Sterne, die am Himmel gar nicht stehen und nie gestanden haben. So hat Herr Professor \textsc{Harding} unter den 343 Sternen des Wassermanns bei \textsc{Bode} nicht weniger als 15 solcher Sterne bemerkt, in manchen anderen Sternbildern verhältnismäßig noch weit mehr. Das einzige Mittel, diesen Fehlern zu entgehen, bestand darin, \emph{sämtliche} Sterne vor ihrer Aufnahme in die Karten sorgfältig \emph{am Himmel selbst} zu überprüfen. Bei einem Unternehmen dieses Umfangs schien das freilich die Kräfte eines einzelnen Menschen beinahe zu übersteigen. Dennoch hielt Herr Professor \textsc{Harding} es bei der Bearbeitung eines neuen Atlas für unerlässlich. In die vorliegenden Himmelskarten wurde daher kein einziger Stern aufgenommen, von dessen wirklichem Vorhandensein an seinem Platz sich Herr Professor \textsc{Harding} nicht vorher selbst überzeugt hätte.

Aus diesen allgemeinen Bemerkungen über den Geist, in dem das Unternehmen ausgeführt wird, lässt sich leicht auf seinen wissenschaftlichen Wert schließen. Wir wollen noch einige Worte über das Äußere der Karten hinzufügen. Herr Professor \textsc{Harding} meinte, er solle ein wesentlich kleineres Format wählen als das der Karten von \textsc{Bode}, teils weil es bequemer zu gebrauchen ist, teils um den Preis nicht zu sehr erhöhen zu müssen --- beides Gesichtspunkte, die für Astronomen sehr ins Gewicht fallen. Die Blätter sind $16\frac{3}{4}$ Pariser Zoll hoch und $20\frac{1}{2}$ Zoll breit. Sie haben also nur etwa ein Drittel der Fläche der Karten von \textsc{Bode}. Bei den ersten vier Blättern, auf denen die Deklinationen nicht über 30 Grad nach Norden und Süden hinausgehen, schien es mit Recht überflüssig, eine eigentliche Projektion zu wählen. Die Grade der Rektaszension und der Deklination sind daher durchgehend gleich groß angesetzt (etwa $5\frac{6}{7}$ Pariser Linien). Das bietet bei der Benutzung noch einige Vorteile, die die geringe, selbst bei den größten Deklinationen kaum merkliche Verzerrung bei Weitem aufwiegen. Jedes Blatt umfasst so 42 Grad in Rektaszension und $34\frac{1}{2}$ Grad in Deklination. In Rektaszension reicht das erste Blatt von $359^{\circ}$ bis $41^{\circ}$, das zweite von $39^{\circ}$ bis $81$ usw., sodass sich an das neunte Blatt von $319^{\circ}$ bis $1^{\circ}$ wieder das erste anschließt. Das Gradnetz für Rektaszension und Deklination ist zur bequemeren Benutzung stehen geblieben. Außer diesem Netz und den Grenzen und Namen der Sternbilder enthalten die Karten nur das, was jemand auf ihnen sucht, der sie zum wirklichen Gebrauch und nicht als Sammlung hübscher Bilder anschafft. Das sind die Sterne und ihre allgemein gebräuchlichen Bezeichnungen, also die Buchstaben von \textsc{Bayer} oder die Zahlen von \textsc{Flamsteed}. Die Figuren der Sternbilder selbst sind beim heutigen Stand der Wissenschaft ganz außer Gebrauch. In den Augen eines Kenners hätten sie den Hintergrund der Karten nur verunstaltet. Man hat sie mit Recht ganz weggelassen und dadurch erst die deutliche und saubere Darstellung einer solchen Fülle von Sternen ermöglicht. Im Durchschnitt wird man auf jedem Blatt über 2000 Sterne zählen können. Wenn das Ganze also nach dem Plan des Verfassers aus 24 Blättern bestehen wird, von denen der größere Teil bereits vollständig gezeichnet ist, wird man in diesem Himmelsatlas ungefähr 50000 Sterne besitzen.

Mancher würde sich vielleicht wünschen, dass der Verfasser außer dem Netz für Rektaszension und Deklination noch ein Netz für die Längen- und Breitengrade hinzugefügt hätte, \SourceLeaf{517}vor allem um Planetenpositionen bequemer eintragen zu können, die in den astronomischen Ephemeriden gewöhnlich nur nach Länge und Breite angegeben werden. Dieses Netz wurde jedoch mit Bedacht weggelassen, damit das Gerüst schwarzer Linien den Eindruck, den die Anordnung der Sterne auf den Karten auf das Auge macht, möglichst wenig stört. Als Ersatz wird Herr Professor \textsc{Harding} in dem am Ende beizufügenden Text eine sehr handliche, sorgfältig berechnete Tabelle mitteilen. Mit ihrer Hilfe kann jeder Liebhaber dieses Netz ganz leicht mit der Feder selbst in sein Exemplar eintragen, wenn er möchte etwa in einer anderen Farbe, um beide Zwecke zugleich zu erreichen. Vielleicht wäre der Verfasser bereit, diese nützliche Tafel schon früher an geeigneter Stelle für die Besitzer der ersten Lieferung mitzuteilen.

Uns bleibt nur noch, die Teile des Himmels zu nennen, die auf den vier Blättern der ersten Lieferung dargestellt sind. Die Karten sind nach den Graden der Rektaszension und Deklination statt nach den Sternbildern eingeteilt, um möglichst viel Platz zu sparen und unnötige Wiederholungen zu vermeiden. Die meisten Sternbilder sind daher aufgeteilt. Dem kundigen Liebhaber braucht man nicht erst zu sagen, dass dies ganz gleichgültig ist. Das Blatt Nr. I. erstreckt sich in Deklination von $13^{\circ}$ nördlich bis $21\frac{1}{2}^{\circ}$ südlich; es enthält also Teile der Fische und des Widders, den größten Teil des Walfischs und einen kleinen Teil des Eridanus. Auf Blatt Nr. II. von $28\frac{1}{2}^{\circ}$ nördlich bis $6^{\circ}$ südlich findet man größtenteils den Rest des Widders und des Walfischs, fast den ganzen Stier und die Georgsharfe sowie Teile des Eridanus und des Orion. Blatt Nr. V. von $27^{\circ}$ nördlich bis $7\frac{1}{4}^{\circ}$ südlich zeigt einen großen Teil des Löwen, Teile des Kleinen Löwen und des Bechers sowie den größeren Teil der Jungfrau und des Haars der Berenike. Schließlich zeigt Blatt Nr. IV. von $5^{\circ}$ nördlich bis $29\frac{1}{4}^{\circ}$ südlich einen Teil des Steinbocks, des Luftballons, des Südlichen Fisches, der Bildhauerwerkstatt, des Walfischs, der Fische, des Pegasus und des Füllens sowie den größten Teil des Wassermanns. --- Wir schließen diese Anzeige mit dem Wunsch, dass alle, denen das Gedeihen der Wissenschaften und die Ermunterung echt deutscher Beharrlichkeit bei wahrhaft nützlichen Arbeiten am Herzen liegen, nun auch dieses Unternehmen unterstützen und aufrechterhalten, das man gar nicht genug empfehlen kann. Möge es als beste Belohnung für seinen würdigen Urheber künftig für die erhabene Wissenschaft reiche Früchte tragen.
\clearpage
%
\pdfbookmark[1]{Gauß über die Reise von Humboldt und Bonpland}{de-voyage1809}
\clearpage
\fancyhead[L]{\small VOYAGE DE HUMBOLDT ET BONPLAND.}
\hypertarget{native-517-lower}{}\label{native-517-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 91. S. 898..904. 10. Juni 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Voyage} \textsc{de Humboldt} \emph{et} \textsc{Bonpland}. \emph{Quatrième Partie, Astronomie et Magnetisme. Premier Volume, contenant un recueil d'observations astronomiques, d'opérations trigonométriques, et de mesures barométriques, faites pendant le cours d'un voyage aux régions équinoxiales du Nouveau-Continent, depuis} 1799 \emph{jusqu'en} 1803. I. Lieferung 1808, II. Lieferung 1809. Großquart, 279 Seiten. Bei \textsc{Schöll} und \textsc{Cotta} in Paris und Tübingen.

Die Bedeutung und die erstaunliche Zahl der geografischen Ortsbestimmungen, die unser berühmter Landsmann \textsc{von Humboldt} auf seiner Reise durch die amerikanischen Tropenländer vorgenommen hat, würden für sich allein ausreichen, um dieser Reise einen der ersten Plätze unter den wissenschaftlichen Expeditionen in die Neue Welt zuzuweisen. Dass so ungemein viel \emph{von einem Mann} geleistet wurde und dass dies wiederum nur eines der Ziele war, die dieser außergewöhnliche Mann mit gleicher Begeisterung verfolgte, macht das Unternehmen einzigartig. Nichts war daher mehr zu wünschen, als dass der Schatz an Beobachtungen, den Herr \textsc{von Humboldt} nach Europa zurückgebracht hat, mit aller möglichen Gewissenhaftigkeit und Sorgfalt ausgewertet und genutzt würde, ohne flüch\SourceLeaf{520}tig und oberflächlich vorzugehen. Glücklicherweise fand Herr \textsc{von Humboldt} in Herrn \textsc{Oltmanns} einen Mann, der dieser umfangreichen und beschwerlichen Aufgabe gewachsen war und sie mit vorbildlicher Treue und ausdauerndem Fleiß auf sich nahm. Herr \textsc{Oltmanns} hatte diese rühmlichen Eigenschaften schon früher in anerkennenswerter Weise unter Beweis gestellt. Herr \textsc{von Humboldt} konnte diesem jungen Astronomen die Ableitung der Ergebnisse aus seinen Beobachtungen ohne Bedenken anvertrauen. Herr \textsc{von Humboldt} begnügte sich damit jedoch nicht. Damit alle die Güte seiner Beobachtungen, die Richtigkeit der Rechnungen von \textsc{Oltmanns} und die verhältnismäßige Zuverlässigkeit der Ergebnisse selbst beurteilen können, entschloss er sich, sämtliche Originalbeobachtungen ungekürzt neben den wichtigsten Schritten der Rechnungen von \textsc{Oltmanns} im Druck bekannt zu machen. Diese seltenen, für die Geografie Amerikas so wichtigen und unter so ungewöhnlichen Mühen und Gefahren errungenen Beobachtungen sind dieser Ehre gewiss sehr würdig. Allerdings sind \emph{die meisten} von ihnen nicht von der Art, dass man hoffen dürfte, ihnen künftig noch merklich genauere Ergebnisse zu entnehmen, als sich schon jetzt aus ihnen gewinnen lassen.

Über die Instrumente, die Herr \textsc{von Humboldt} auf seiner Reise mitführte, gibt er nach einer Mitteilung von Herrn \textsc{Oltmanns} in der Einleitung zum vorliegenden Werk selbst die nötige Auskunft. Wir wissen nicht, ob diese Einleitung bereits gedruckt ist. So entnehmen wir nur einigen beiläufigen Angaben, dass ein Chronometer von \textsc{Berthoud} und ein Sextant von \textsc{Ramsden} die am häufigsten gebrauchten Instrumente waren. Mitunter wurde ein kleiner zweizölliger Sextant von \textsc{Troughton} benutzt, und einige Male finden wir auch einen kleinen Quadranten von \textsc{Bird} erwähnt. Die Breitenbestimmungen beruhen am häufigsten auf Sonnenhöhen, seltener auf Sternhöhen. Die Längenbestimmungen wurden größtenteils mit dem Chronometer vorgenommen. An den wichtigeren Orten wurden aber auch Verfinsterungen der Jupitermonde und Monddistanzen beobachtet, in Cumana auch einmal eine Sonnenfinsternis. Die gemessenen Breiten können daher verständlicherweise nicht den Grad an Genauigkeit beanspruchen, den man mit fest aufgestellten Instrumenten oder mit Repetitionskreisen erreicht. Unter den Längenbestimmungen wird sich keine bis auf eine Bogenminute ganz verbürgen lassen. Das kann aber natürlich den Wert dieser Beobachtungen in einem Land nicht schmälern, in dem die Lage vieler der von Herrn \textsc{von Humboldt} bestimmten Orte bisher um mehrere Grad ungewiss war und die der meisten noch nie bestimmt worden war.

Es würde dem Zweck unserer Göttingischen gelehrten Anzeigen nicht entsprechen, unserem Reisenden Schritt für Schritt zu folgen und alle seine Bestimmungen ausführlich wiederzugeben. Deshalb begnügen wir uns damit, den Inhalt der drei Bücher, aus denen die beiden vorliegenden Lieferungen bestehen, kurz anzuzeigen. Das \emph{erste Buch} umfasst den Aufenthalt in Spanien und die Überfahrt nach Südamerika. Herr \textsc{von Humboldt} bestimmte dabei die Lage folgender Orte: Barcellona, Montserrat, Col de Balaquet, Venta de la Sienita, Valencia, die Ruinen von Sagunt, Madrid, Aranjuez, Corunna und St. Croix auf Teneriffa. Für einige dieser Orte liegen bereits gute Bestimmungen anderer Beobachter vor. Ihre ausgezeichnete Übereinstimmung mit den Bestimmungen des Herrn \textsc{von Humboldt} zeigt, wie viel Vertrauen diese verdienen. Herr \textsc{Oltmanns} hat hier und später an allen Orten, für die andere, ältere oder neuere Bestimmungen vorlagen, diese mit denen von \textsc{Humboldt} zusammengestellt, um sie anhand seiner Bestimmungen zu bestätigen oder zu berichtigen. Besonders wichtig und wertvoll sind diese Erörterungen bei den Orten, die als Hauptbezugspunkte aller in Südamerika vorgenommenen Längenbestimmungen gelten müssen, nämlich Cumana und Caraccas. Diese Untersuchungen machen deshalb einen beträchtlichen Teil des \emph{zweiten} und \emph{dritten Buches} aus. Aus einer sehr sorgfältigen Auswertung der Beobachtungen \textsc{Humboldt}s gewinnt \textsc{Oltmanns} für diese beiden wichtigen Orte folgende Ergebnisse:
\SourceLeaf{521}
\begin{center} \begin{tabular}{@{}lll@{}} \textit{Cumana}, Länge & $4^{\mathrm h}\,26^{\mathrm m}\,0^{\mathrm s}$ & Br. $10^{\circ}\,27^{\prime}\,52^{\prime\prime}$ nördlich \\ \textit{Caraccas}, Länge & $4\quad 37\quad 40$ & Br. $10\quad 30\quad 50$ nördlich \\ \end{tabular} \end{center}
\noindent Den übrigen Teil des zweiten Buches füllen die Ortsbestimmungen für die Inseln Tabago und Trinidad, die die Mündungen des Orinoko und verschiedene Orte an der Küste von Neu-Andalusien. Der übrige Teil des dritten Buches behandelt die große Reise ins Innere von Südamerika. Auf ihr bestimmte Herr \textsc{von Humboldt} die Lage einer großen Zahl bemerkenswerter Orte am Orinoko und am Cassiquiare und stellte die Verbindung des ersteren über den letzteren und den Rio Negro mit dem Amazonas außer Zweifel. Dieser Teil der Reise \textsc{Humboldt}s ist umso wichtiger, als alle bisherigen Karten dieser Gegenden höchst fehlerhaft waren und zum Teil sogar die Breiten um mehr als 4 Grad falsch angaben.

Den Wert astronomischer Beobachtungen aus diesen Teilen Amerikas kann man erst richtig würdigen, wenn man die vielfältigen Schwierigkeiten bedenkt, mit denen der Beobachter dort zu kämpfen hat. In Caraccas ist das Wetter so unbeständig, dass es als höchst seltener Glücksfall gelten muss, wenn eine erwartete Beobachtung einmal gelingt. Herr \textsc{von Humboldt} hatte die Geduld, siebenundzwanzig Nächte durchzuwachen, um Verfinsterungen von Jupitermonden zu beobachten. Die meisten dieser Nächte waren ganz verloren. Zuweilen ist der Himmel 5 Minuten vor einer erwarteten Erscheinung noch völlig klar und im nächsten Augenblick bedeckt. Am 16. Dezember 1799, als sich ein Mond verfinstern sollte, hatte Herr \textsc{von Humboldt} den Planeten bei völlig klarem Himmel bereits im Gesichtsfeld des Fernrohrs. Sein Gehilfe \textsc{Bonpland} zählte schon die Sekunden. Nur noch eine Minute, und die Beobachtung wäre gemacht gewesen. Doch plötzlich entsteht ein so dichter Nebel, dass selbst vom Planeten nichts mehr zu sehen ist. In der Wildnis des Orinoko ist die Lage des Beobachters noch außergewöhnlicher. Während der Nacht, schreibt Herr \textsc{von Humboldt}, erschreckte uns ringsum das Gebrüll der Tiger, begleitet vom Geheul unserer Hunde. Die Krokodile, angelockt von dem Feuer, das unsere indigenen Führer am Ufer angezündet hatten, richteten sich zur Hälfte aus dem Wasser auf, als wollten sie uns beobachten. Aber selbst solche Szenen lassen einen mit der Zeit gleichgültig, wenn man sich erst daran gewöhnt hat.

Dem zweiten Buch ist unter dem Titel \emph{Essai sur les refractions dans la zone torride} noch eine Abhandlung von Herrn \textsc{von Humboldt} angehängt. Darin betrachtet er aus verschiedenen, zum Teil neuen Blickwinkeln die interessante Frage, ob in unterschiedlichen Klimaten dieselbe Refraktionstafel angewandt werden darf. Herr \textsc{von Humboldt} betrachtet zuerst den Einfluss der unterschiedlichen Mischungsverhältnisse der Bestandteile der atmosphärischen Luft und ihres Feuchtigkeitszustands. Er zeigt, dass kein Grund besteht, daraus eine unterschiedliche Refraktion für verschiedene Klimate zu vermuten. Wichtiger ist, wie das Gesetz der Temperaturabnahme in den höheren Luftschichten die Refraktion bei kleinen Höhen und am Horizont beeinflusst. Die Frage, ob dieses Gesetz in den verschiedenen Erdzonen dasselbe ist, ist daher von größter Wichtigkeit. Herr \textsc{von Humboldt} hat dazu mehrere sehr bemerkenswerte direkte Versuche angestellt, die hinsichtlich der Temperaturabnahme in der heißen Zone überraschend gut übereinstimmen. Aus allen ergibt sich ein Höhenunterschied von 122 Toisen für eine Temperaturabnahme um 1 Grad Réaumur. Das unterscheidet sich fast gar nicht von dem, was \textsc{Gay-Lussac} in einem Ballon in einer Höhe von 6980 Metern über Paris feststellte. Es scheint also, dass dieses Gesetz in der warmen Jahreszeit in der gemäßigten und der heißen Zone genau dasselbe ist. Bei niedrigerem Thermometerstand dagegen scheint die Temperatur mit der Höhe langsamer abzunehmen. In Ermangelung direkter Beobachtungen hierzu fügt Herr \textsc{von Humboldt} die Ergebnisse bei, die Herr \textsc{Mathieu} aus zwei bekannten, in Torneå bei sehr starker Kälte ange\SourceLeaf{522}stellten Beobachtungen mithilfe der Hypothese von \textsc{Laplace} über die Abnahme der Luftdichte abgeleitet hat. Für eine Temperaturabnahme um 1 Grad Réaumur ergeben sie einen Höhenunterschied von $156\frac{1}{2}$ Toisen. Nach diesem Ergebnis sollte man also meinen, dass die Refraktionen in der kalten Zone eine andere Tafel als in der gemäßigten erfordern, die in der heißen Zone dagegen nicht. Das ist gerade das Gegenteil von dem, was einerseits \textsc{Bouguer} und andererseits \textsc{Maupertuis} und \textsc{Lemonnier} behauptet haben. Man weiß jedoch, dass \textsc{Bouguer} seine Beobachtungen selbst geändert hat, um sie mit den vermeintlich kleineren Refraktionen in Einklang zu bringen. Dagegen sprechen ferner die Beobachtungen von \textsc{Legentil}, die ebenfalls in der heißen Zone, in Pondichery, angestellt und von \textsc{Delambre} neu berechnet wurden. Sie vertragen sich recht gut mit der Tafel von \textsc{Bradley}, aber nicht mit der von \textsc{Bouguer}. Schließlich hat Herr \textsc{von Humboldt} selbst mehrere Beobachtungen zur Refraktion in Cumana, Caraccas, Acapulco und auf der Insel Cuba angestellt, die durchweg größere Zahlen ergeben als die Tafel von \textsc{Bouguer}. Aus all diesen Gründen scheint es am besten, die in der gemäßigten Zone aufgestellte Refraktionstafel auch in der heißen Zone beizubehalten, bis ein geübter Beobachter dort mit Geräten, die der neueren Beobachtungskunst entsprechen, eine Reihe zahlreicher Beobachtungen unter den verschiedensten atmosphärischen Bedingungen angestellt haben wird. In der gemäßigten und kalten Zone dagegen nimmt die Temperatur in den höheren Luftschichten umso langsamer ab, je niedriger der Thermometerstand in der untersten Luftschicht ist. Das wird es nötig machen, die Art zu ändern, wie unsere Refraktionstafeln die Temperatur berücksichtigen. Leider! Die Hoffnung, hier je zu einer Klärung zu kommen, wird durch die Bemerkung \textsc{Delambre}s sehr gedämpft, dass sich die Refraktion am Horizont bei fast unveränderten Barometer- und Thermometerständen häufig um 4 Minuten ändert, ohne dass man einen Grund dafür anzugeben weiß.

Wir müssen noch bemerken, dass der Druck dieses Werks von \textsc{Humboldt} eine äußere Eleganz aufweist, die seinem inneren Wert entspricht. Wir wünschten, auch die Genauigkeit des Drucks selbs bei den Zahlenangaben so loben zu können. Doch haben wir ungern bemerkt, dass die Korrektur in dieser Hinsicht ziemlich nachlässig ausgeführt wurde. Da der Abdruck von Originalbeobachtungen nur so weit von Wert ist, wie man allen Zahlen vertrauen kann, ist zu erwarten, dass der Herausgeber sie noch einmal sorgfältig mit der Handschrift vergleicht und alle Druckfehler am Ende gewissenhaft angibt.
\clearpage
%
\pdfbookmark[1]{Gauß über die Connoissance des tems für 1810}{de-connoissance1810}
\clearpage
\fancyhead[L]{\small CONNOISSANCE DES TEMS.}
\hypertarget{native-522-lower}{}\label{native-522-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 95. S. 939..943. 17. Juni 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1810; \emph{publiée par le bureau des longitudes. De l'imprimerie impériale} 1808. Großoktav. Paris.

Wir übergehen den Kalender und die übrigen ständigen Artikel, deren Einrichtung unverändert geblieben ist, mit Stillschweigen. Wir bemerken nur, dass die Tafel der geopraphischen Längen und Breiten auch diesmal einige nicht unbedeutende Ergänzungen erhalten hat, vor allem \SourceLeaf{523}mehrere wertvolle neue Bestimmungen von der Insel Zypern, aus Arabien und vom Roten Meer. Die \emph{Additions}, die der eigentliche Anlass für diese Anzeige sind, beginnen wie in den beiden vorigen Jahrgängen mit den Beobachtungen, die Herr \textsc{Bouvard} im Jahr 1806 auf der kaiserlichen Sternwarte angestellt hat. Sie füllen 80 Seiten. Außer Sonne und Mond finden wir darunter auch sämtliche älteren Planeten, diesmal aber gar keine Beobachtungen von Ceres, Pallas oder Juno. Den von \textsc{Pons} im November in Marseille entdeckten Kometen beobachtete \textsc{Bouvard} vom 21. November bis zum 19. Dezember. Verfinsterungen von Jupitermonden sind ziemlich zahlreich. Sternbedeckungen gibt es insgesamt fünf, und zwar nur Eintritte ($g$ im Löwen am 9. Januar, $\zeta$ im Krebs am 1. März, $\theta$ im Ophiuchus am 1. Juni, $\xi$ in den Zwillingen am 8. September, 19 in den Fischen am 20. November). — Darauf folgen chinesische Beobachtungen seit dem Jahr 147 vor unserer Zeitrechnung, die Pater \textsc{Gaubil} im Jahr 1749 eingesandt hat. Die Beobachtungen beschränken sich auf enge Konjunktionen und Bedeckungen des Mondes und der Planeten untereinander und mit Fixsternen. Nähere Umstände fehlen, und meistens ist nur der Tag ohne die Stunde angegeben. Viel praktischer Nutzen wird sich daraus also kaum ziehen lassen. — Eine literarische Notiz von \textsc{J. C. Burckhardt} über die Verdienste von \textsc{Hevel} und \textsc{Dörfel} um die Theorie der Kometenbewegung. — Sechste und letzte Sammlung der Beobachtungen von \textsc{Messier}, von 1752 bis Ende 1759. Sie enthält zwei Mondfinsternisse, viele Sternbedeckungen durch den Mond, noch viel zahlreichere Verfinsterungen von Jupitermonden und zwei Kometen. Einer davon, der \textsc{Halley}sche Komet, wurde am 21. Januar 1759 zuerst aufgefunden. Auf Verlangen seines Lehrers \textsc{Delisle} musste \textsc{Messier} die Entdeckung bis Anfang April geheim halten. — Beobachtung der oberen Konjunktion des Merkur und der unteren der Venus im September und Oktober 1807 durch \textsc{Vidal} in Mirepoix. — Beobachtung des großen Kometen von 1807 durch denselben Beobachter vom 27. November bis zum 4. März 1808. — Beobachtungen desselben Kometen an der königlichen Sternwarte in Lissabon durch \textsc{Paul Ciera} (vom 7. Oktober bis zum 29. November) und in Bremen durch \textsc{Olbers} (vom 8. Oktober bis zum 14. Februar 1808). — Messung eines Erdmeridianbogens und eines auf dem Meridian senkrecht stehenden Grades in Ostindien durch Brigademajor \textsc{William Lambton}. Es handelt sich um einen Auszug aus den Memoirs von Calcutta. Die Basis maß 40006 englische Fuß. Die Endpunkte des gemessenen Meridianbogens waren

\begin{center}\begin{tabular}{@{}lll@{}}\emph{Paudree} & Breite & $13^{\circ}\,19^{\prime}\,49^{\prime\prime}018$ \\ \emph{Trivandepcrum} & Breite & $11\quad44\quad52.\,59$ \\ \end{tabular}\end{center}
\noindent Daraus leitete man für den Breitengrad 60495 Fathoms oder 56763 Toisen ab. Für den Längengrad fand man 61061 Fathoms oder 57294 Toisen. Wie groß der Bogen war, aus dem der Längengrad bestimmt wurde, ist nicht angegeben. Daher können wir nicht beurteilen, welchen Grad an Genauigkeit man ihm zuschreiben darf. Der Vergleich der beiden würde die zu starke Abplattung $\frac{1}{205,67}$ ergeben. Mit der französischen Gradmessung verglichen, würde der Breitengrad die Abplattung $\frac{1}{817}$ ergeben. — Beobachtungen an der Lissaboner Sternwarte durch \textsc{Paul Ciera} (außer drei Bedeckungen des Sterns $\alpha^2$ im Krebs durch den Mond, 1807 am 20. Februar, am 16. April und am 14. Oktober, nur Verfinsterungen von Jupitermonden). — Methode von \textsc{Delambre} zur Berechnung der Korrekturen der Durchgänge am Passagenfernrohr. Der Aufsatz ist sehr weitschweifig, mag aber weniger geübten Praktikern nützen. Herr \textsc{Delambre} scheint es für eine neue Bemerkung zu halten, dass man das Passagenfernrohr allein durch den Vergleich mehrerer Durchgänge mit den Rektaszensionen lediglich in einen Stundenkreis bringen kann, ohne es damit in den Meridian zu bringen, wenn man weder die Libelle noch die absolute Sternzeit noch sonst etwas heranzieht, das sich auf den Zenit des Beobachters bezieht. Wir können aber nicht glauben, dass etwas so Offenkundiges je einem nachdenkenden Astronomen entgangen sein kann. — Die Mondfinsternis vom 4. Januar 1806, beobachtet von \textsc{Vidal} in Mirepoix. — Beobachtungen an der kaiserlichen Sternwarte in Marseille von \textsc{Thulis}, von 1796..\SourceLeaf{524}1806. — Beobachtung des großen Kometen von 1807 in Montauban durch \textsc{Duc-la Chapelle}. — Beobachtungen in Viviers durch \textsc{Flaugergues} im Jahr 1807. — Die allgemeinen Aberrations- und Nutationstafeln des Herrn \textsc{von Zach}, aus seinem bekannten Werk abgedruckt. Ebenso die allgemeinen Aberrations- und Nutationstafeln von \textsc{Gauss}, aus der Monatl. Correspondenz abgedruckt, zusammen mit einer Herleitung der Formeln, auf denen sie beruhen. — Geschichte der Astronomie für 1808. Sie besteht diesmal nur aus Auszügen aus neu erschienenen astronomischen Werken. In \textsc{von Zach}s \emph{Tabulae speciales} nimmt Herr \textsc{Delambre} die Gelegenheit wahr, die Formeln mitzuteilen, auf denen seine in diesem Werk erneut benutzten Aberrationstafeln für die Planeten beruhen. Es folgen \textsc{Cagnoli}s \emph{Sternverzeichnis}, \textsc{Monteiro-da-Rocha}s \emph{Mémoires sur l'astronomie pratique}, aus dem Portugiesischen ins Französische übersetzt, die französische Übersetzung von \textsc{Cagnoli}s Trigonometrie nach der zweiten Ausgabe, die erste Lieferung des astronomischen Teils der Reise von \textsc{Alexander von Humboldt}, \textsc{L. W. Pfaff}s \emph{de tubo Culminatorio Dorpatensi brevis narratio}, \emph{Dorpati} 1808, und die \emph{Efemeridi astronomiche di Milano per l'anno} 1809. An dieser Aufzählung sieht man, dass die \emph{Connoissance des tems} für Astronomen weiterhin ein sehr wertvolles Nachschlagewerk ist, auch wenn dieser Band etwas weniger Originalaufsätze enthält als manche seiner Vorgänger. Man wird darin nicht vergeblich nach Nachrichten über alles besonders Wissenswerte suchen, was in der Astronomie geschieht. — Auf diese Auszüge folgt noch ein Bericht über die Endergebnisse der französischen Gradmessung, die bis zur Insel Formentera fortgesetzt wurde. Dabei wurde ein Dreieck benutzt, dessen eine Seite 82555 Toisen maß. Der ganze Bogen von Dünkirchen bis Formentera ist dadurch auf $13^{\circ}\,12^{\prime}\,22^{\prime\prime}$ angewachsen, und der Meter verringert sich dadurch von 443,296 Linien auf 443,2958 Linien, ändert sich also so gut wie gar nicht. Den Abschluss des Bandes bilden einige Verbesserungen zu den vom Bureau des Longitudes herausgegebenen Sonnen- und Mondtafeln, eine neu berechnete Tafel für die Zeitgleichung für 1800 zusammen mit den säkularen Änderungen und die meteorologischen Beobachtungen, die \textsc{Bouvard} im Jahr 1806 angestellt hat.
\clearpage
%
\pdfbookmark[1]{Gauß über Lindenaus Untersuchungen zum Sonnendurchmesser}{de-lindenausolar1809}
\clearpage
\fancyhead[L]{\small DURCHMESSER DER SONNE.}
\hypertarget{native-524-lower}{}\label{native-524-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 113. S. 1121..1126. 17. Juli 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

In einem Schreiben vom 8. Juni an unseren Herrn Professor \textsc{Gauss} hat Herr \textsc{von Lindenau} die \emph{Ergebnisse von Untersuchungen über den Durchmesser der Sonne} mitgeteilt, die besondere Aufmerksamkeit verdienen. Zu diesen Untersuchungen kam er, als er versuchte, mithilfe einer recht beträchtlichen Anzahl von Sonnenkulminationen, die an der Seeberger Sternwarte beobachtet worden waren, den Sonnendurchmesser aus der Dauer der Durchgänge zu bestimmen. Dabei fand er Unterschiede, die er nur mit Bedenken allein Beobachtungsfehlern zugeschrieben hätte, da sie sehr deutlich einer bestimmten \emph{Periode} zu folgen schienen. Er entschloss sich daher, zu diesem Zweck sämtliche Greenwich-Beobachtungen von 1750 bis 1786 auszuwerten. Die Ergebnisse dieser Untersuchung sind in der Tat sehr bemerkenswert. Herr \textsc{von Lindenau} fasste zunächst für die einzelnen Jahre die Ergebnisse für die Sonnendurchmesser zusammen, die durchgehend auf die mittlere Entfernung der Erde von der Sonne reduziert wurden, wie die folgende Tabelle zeigt:

\SourceLeaf{525}\begin{center}\small
\setlength{\tabcolsep}{1.75pt}
\begin{tabular}{c|c|c||c|c|c}
\shortstack{Jahr der\\Beobach-\\tung}&\shortstack{Mittleres Ergebnis\\für den Sonnen-\\halbmesser bei\\mittlerer\\Entfernung}&\shortstack{Anzahl der\\Beobach-\\tungen}&\shortstack{Jahr der\\Beobach-\\tung}&\shortstack{Mittleres Ergebnis\\für den Sonnen-\\halbmesser bei\\mittlerer\\Entfernung}&\shortstack{Anzahl der\\Beobach-\\tungen}\\ \hline
1750 & $962^{\prime\prime}63$ & 37 & 1773 & $961^{\prime\prime}42$ & 56 \\
1751 & $961.82$ & 42 & 1774 & $961.22$ & 32 \\
1752 & $961.61$ & 61 & 1775 & $960.86$ & 62 \\
1753 & $961.81$ & 53 & 1776 & $960.75$ & 53 \\
1754 & $962.30$ & 71 & 1777 & $960.45$ & 81 \\
1755 & $961.81$ & 46 & 1778 & $960.36$ & 71 \\
1765 & $962.44$ & 65 & 1779 & $960.92$ & 41 \\
1766 & $962.70$ & 46 & 1780 & $960.80$ & 37 \\
1767 & $961.57$ & 77 & 1781 & $960.09$ & 50 \\
1768 & $961.53$ & 72 & 1782 & $960.26$ & 37 \\
1769 & $961.23$ & 65 & 1783 & $959.84$ & 42 \\
1770 & $961.66$ & 47 & 1785 & $959.93$ & 65 \\
1771 & $961.82$ & 64 & 1786 & $959.65$ & 55 \\
1772 & $961.84$ & 56 & & & \\
\end{tabular}\end{center}

Es ist sehr auffällig, dass der Sonnenhalbmesser hier stufenweise immer weiter abnimmt. Eine so beträchtliche Abnahme des Sonnenkörpers selbst in so kurzer Zeit ist jedoch völlig undenkbar. Bei einer Abnahme des Sonnenhalbmessers um 3 Sekunden würde sie fast ein Hundertstel des gesamten Volumens ausmachen. Den Grund dieses Phänomen kann man daher wohl nur im Fernrohr, im Auge des Beobachters oder in der Beobachtungsweise suchen. — Ebenso auffällige Ergebnisse lieferte die Zusammenstellung der einzelnen Bestimmungen nach den verschiedenen Jahreszeiten. Während dieser ganzen Reihe von Jahren zeigten sich mit nur wenigen Ausnahmen unverkennbare, periodisch wiederkehrende Änderungen. Die mittleren Werte für die einzelnen Monate, durchweg auf den 15. reduziert, waren folgende:

\begin{center}\begin{tabular}{l|c||l|c}
&\shortstack{Halbmesser\\der Sonne}&&\shortstack{Halbmesser\\der Sonne}\\ \hline
Januar & $960^{\prime\prime}17$ & Juli & $960^{\prime\prime}14$ \\
Februar & $961.16$ & August & $961.00$ \\
März & $961.52$ & September & $961.70$ \\
April & $961.22$ & Oktober & $961.80$ \\
Mai & $961.20$ & November & $961.16$ \\
Juni & $960.00$ & Dezember & $960.43$ \\
\end{tabular}\end{center}

Es zeigten sich hier zwei Maxima, die man auf Anfang April und Anfang Oktober legen kann, und zwei Minima, die man auf Anfang Januar und Anfang Juli legen kann. Der Unterschied zwischen den Extremwerten lässt sich für den Halbmesser auf anderthalb und damit für den Durchmesser auf drei Sekunden veranschlagen. Manchem mag es freilich etwas bedenklich erscheinen, über so kleine Größen anhand von \emph{Zeitbeobachtungen} entscheiden zu wollen, die für sich genommen oft viel größere Unterschiede zeigen. Andererseits sprechen die große Genauigkeit, mit der \textsc{Bradley} und \textsc{Maskelyne} in Greenwich immer beobachtet haben, die außerordentlich große Zahl der Beobachtungen und die Regelmäßigkeit der Änderungen in den Ergebnissen zu sehr dagegen, jene Unterschiede für bloß zufällig und für Folgen von Beobachtungsfehlern zu halten. Man könnte zunächst daran denken, sie dem Einfluss der Jahreszeiten auf die Atmosphäre und damit einer Veränderung der Irradiation oder einem Einfluss auf die Empfindlichkeit des Auges zuzuschreiben. Dann müssten die beiden verschiedenen Extremwerte allem Anschein nach aber in die Zeiten der größten Wärme und Kälte fallen, während die Beobach\SourceLeaf{518}tungen für beide Zeiten denselben Durchmesser ergeben. Durch eine \emph{elliptische Gestalt des Sonnenkörpers} ließe sich das Phänomen dagegen sehr ungezwungen erklären. Man nehme an, die Sonne sei ein durch Drehung um ihre Rotationsachse erzeugtes Ellipsoid, und bezeichne den Halbmesser des Sonnenäquators mit $a$ und die halbe Achse mit $b$. Ferner bezeichne man die Neigung des Sonnenäquators gegen den Erdäquator mit $i$, die Rektaszension des aufsteigenden Knotens der ersten Ebene auf der zweiten mit $N$ und die Rektaszension der Sonne mit $A$. Schließlich sei der scheinbare Halbmesser einer Kugel mit dem Halbmesser $a$, aus der Entfernung $1$ gesehen, mit $r$ bezeichnet. Eine einfache Herleitung zeigt dann, dass der aus der beobachteten Kulminationszeit abgeleitete und auf die mittlere Entfernung reduzierte Halbmesser folgender ist:

\[ r\left(1-\tfrac{1}{2}\left(1-\frac{bb}{aa}\right)\cos(A-N)^2\sin i^2\right) \]

Aus der von früheren Astronomen bestimmten Lage des Sonnenäquators, dessen aufsteigender Knoten auf der Ekliptik bei einer Länge von $78^{\circ}$ und dessen Neigung gegen die Ekliptik mit $7\tfrac{1}{2}$ Grad angenommen wird, folgt $i = 26^{\circ} \, 2^{\prime}$, $N = 16^{\circ} \, 55^{\prime}$. Die äußersten Werte des Halbmessers treten also ein, wenn $A-N$ entweder $0$ oder $90^{\circ}$ oder $180^{\circ}$ oder $270^{\circ}$ ist. Im ersten und dritten Fall, also am 8. April und 12. Oktober, ist jener Halbmesser $= r\left(1-\left(1-\dfrac{bb}{aa}\right).\,0{,}09631\right)$. Im zweiten und vierten Fall dagegen, also am 8. Juli und 6. Januar, findet man den Halbmesser $= r$. Der erste Wert ist der kleinere oder der größere, je nachdem, ob die Sonne ein abgeplattetes oder ein längliches Sphäroid ist. Sehr sonderbar ist, dass die beobachteten Phänomene bei dieser Erklärung die letztere Hypothese erfordern. Tatsächlich lassen sie sich sehr gut darstellen, wenn man $\dfrac{bb}{aa}-1 = \tfrac{1}{58}$ oder $\dfrac{b}{a} = \tfrac{17}{116}$ setzt oder für die Äquatorialabplattung des Sonnenkörpers $\tfrac{1}{117}$ ansetzt. Herr \textsc{von Lindenau} findet etwas weniger, nämlich $\tfrac{1}{140}$. — Um zu sehen, was direkte Messungen über diese Gestalt entscheiden würden, leitete Herr \textsc{von Lindenau} nun auch die vertikalen Sonnendurchmesser aus den Unterschieden der Zenitdistanzen der beiden Ränder ab. Dazu benutzte er ebenso viele Beobachtungen. Die Ergebnisse sind folgende:

\begin{center}\begin{tabular}{c|c||c|c}
Jahr & \shortstack{Mittlerer\\Sonnenhalbmesser} & Jahr & \shortstack{Mittlerer\\Sonnenhalbmesser} \\ \hline
1765 & $963^{\prime\prime}81$ & 1775 & $963^{\prime\prime}15$ \\
1766 & $964.28$ & 1776 & $962.71$ \\
1767 & $963.88$ & 1777 & $961.74$ \\
1768 & $963.40$ & 1778 & $962.47$ \\
1769 & $964.07$ & 1779 & $962.85$ \\
1770 & $963.31$ & 1780 & $962.63$ \\
1771 & $962.89$ & 1781 & $961.94$ \\
1772 & $963.36$ & 1782 & $961.84$ \\
1773 & $963.16$ & 1783 & $961.52$ \\
1774 & $963.46$ & & \\
\end{tabular}\end{center}

Auch hier zeigt sich wie bei den horizontalen Durchmessern eine schrittweise Abnahme. Die vertikalen Durchmesser sind durchweg um einige Sekunden größer als die horizontalen, im Mittel um $3^{\prime\prime}65$. Herr \textsc{von Lindenau} berechnete daraus eine Äquatorialabplattung von $\tfrac{1}{288}$. Herr Professor \textsc{Gauss} findet noch etwas weniger, nämlich $\tfrac{1}{420}$. Sowohl der Vergleich der zu verschiedenen Jahreszeiten gemessenen horizontalen Sonnendurchmesser untereinander als auch der Vergleich der mittleren horizontalen mit den mittleren vertikalen Durchmessern sprechen also übereinstimmend für eine längliche Gestalt der Sonne, sofern man sich auf die Genauigkeit der Messungen selbst verlassen kann, obwohl die Werte für die Elliptizität nicht übereinstimmen. Je weniger man versteht, wie bei einer solchen Gestalt des Sonnenkörpers ein Gleichgewichtszustand an seiner Oberfläche möglich sein soll, umso gespannter wird \SourceLeaf{519}man darauf sein, bald die Einzelheiten dieser interessanten Untersuchung von Herrn \textsc{von Lindenau} kennenzulernen.

Wir nutzen noch die Gelegenheit, ein Verzeichnis mitzuteilen, das Herr \textsc{von Wisniewski}, außerordentliches Mitglied der Petersburger Akademie der Wissenschaften, aus Astracan an Herrn Dr. \textsc{Olbers} gesandt hat und das uns dieser übermittelt hat. Das Verzeichnis nennt einige Sternbedeckungen durch den Mond, die noch in diesem Jahr eintreten und in \textsc{Bode}s Astronomischem Jahrbuch fehlen. Wir wollen die Beobachter darauf aufmerksam machen und so vielleicht einige Beobachtungen gewinnen, die denen entsprechen, die Herr \textsc{von Wisniewski} im Russischen Reich anstellen wird. Das Verzeichnis ist für den Horizont eines Ortes auf der Breite $52^{\circ}\,31^{\prime}$ und der östlichen Länge $2^{\mathrm u}\,0^{\mathrm m}$ von Greenwich berechnet. — —

Mehrere dieser Bedeckungen sind bereits in der Connoissance des tems angezeigt.
\clearpage
%
\pdfbookmark[1]{Gauß über Rossels Bericht zur Reise von d’Entrecasteaux}{de-rossel1809}
\clearpage
\fancyhead[L]{\small VOYAGE DE DENTRECASTEAUX.}
\hypertarget{native-519-lower}{}\label{native-519-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 167. S. 1657..1663. 21. Oktober 1809.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Voyage de} \textsc{Dentrecasteaux}\emph{, envoyé à la recherche de la Pérouse. Publié par ordre de Sa Majesté l'Empereur et Roi.} \emph{Rédigé par} M. \textsc{de Rossel}\emph{, ancien capitaine de vaisseau.} \emph{Tome second.} \emph{A Paris} 1808. 692 Seiten im Quartformat. Paris. Der erste Teil dieses Werks, der die Reise selbst schildert, wurde in diesen Blättern bereits besprochen (oben S. 1065). Dieser zweite Band ist ganz den astronomisch-nautischen Beobachtungen gewidmet und gliedert sich in zwei Hauptteile. Der erste beschreibt die Instrumente und untersucht allgemein, welche Genauigkeit sich mit ihnen erreichen lässt und unter welchen Umständen man die Beobachtungen am besten anstellt. Der zweite stellt die während der Reise auf der Fregatte La Recherche und zum Teil auch auf der anderen Fregatte, L'Esperance, gemachten astronomischen Beobachtungen in größter Ausführlichkeit und in Tabellen geordnet dar. Die für die Sicherheit der Schifffahrt so wichtigen astronomischen Beobachtungen und die Aufgabe, daraus Breite und Länge zu bestimmen, fallen meist Personen zu, die keine eigentlich mathematische Ausbildung erhalten und sich gewöhnlich kaum mehr als eine mechanische Fertigkeit im Beobachten und Rechnen angeeignet haben. Das ist der Hintergrund für die Abhandlung, die den ersten Teil ausmacht. Sie stammt von einem so sachkundigen und erfahrenen Beobachter wie Kapitän \textsc{Rossel} und ist gewiss eine sehr wertvolle Arbeit. Angehenden Seeleuten ist ihr Studium sehr zu empfehlen, damit sie den Wert besser beurteilen lernen, den sie 'den Beobachtungen beimessen können. Auch Liebhaber, die an Land beobachten, werden sie mit Gewinn lesen. Zu wünschen wäre nur, dass diese Abhandlung nicht Teil eines so teuren Werks wäre, mit dem sie eigentlich in keiner unmittelbaren Verbindung steht, oder dass sie wenigstens durch einen Sonderdruck mehr Lesern zugänglich gemacht würde. Wir hätten uns auch kleinere Unterabschnitte gewünscht, die die Übersicht erleichtern. Es gibt zwar Abschnitte, aber Abschnitte von 119 Seiten Länge. Von den beiden Kapiteln der Abhandlung handelt das erste von den Instrumenten, mit denen die beiden Fregatten ausgerüstet waren. Es erläutert zugleich die besonderen Vorzüge jedes Instruments. Jede Fregatte führte außer mehreren \textsc{Bordai}'schen Reflexionskreisen einen astronomischen Repetitionskreis für den Gebrauch an Land, einen Seechronometer, eine astronomische Uhr, einen Zähler, ein achromatisches Fernrohr, einen Inklinations\SourceLeaf{526}kompass neuer Bauart und einen Azimutkompass mit. Mit den Inklinationskompassen wurden an mehreren Orten auch Versuche über die Schwingungsdauer der Nadel im magnetischen Meridian angestellt. \textsc{Rossel} fügt eine Tafel bei, mit der sich die Schwingungen auf unendlich kleine reduzieren lassen. Der ganze Apparat befand sich in einem mit Glasscheiben verschlossenen Gehäuse, das bei diesen Versuchen jedoch geöffnet werden musste. \textsc{Rossel} meint daher, die Bewegung der Luft könne die Versuche bisweilen etwas unsicher gemacht haben. Schließlich wird noch die Einrichtung eines astronomischen Zeltes beschrieben, wie es jedes Schiff für die Beobachtungen an Land mitführte. — Das zweite Kapitel erläutert die Art und die Grenzen der Fehler, die von den Instrumenten, den Beobachtungen selbst oder den Tafeln herrühren, und die Mittel, sie zu korrigieren oder wenigstens möglichst zu verringern. Die verschiedenen Arten von Beobachtungen werden hier in 9 Abschnitten behandelt. §. I. Über die Zeitbestimmung aus einzelnen Höhen. Der Verfasser weist hier unter anderem auf den Einfluss der Fehler bei der Bestimmung der Horizontsenkung hin. Er empfiehlt daher, stets so hoch über der Meeresoberfläche zu beobachten, wie es praktisch möglich ist. Dieselbe Bemerkung gilt offenbar für alle auf See beobachteten Höhenwinkel. §. II. Breitenbestimmungen aus Meridianhöhen. Sonnenhöhen nahe dem Zenit sind nach \textsc{Rossel} nur auf 2..3 Minuten genau. Der Grund, aus dem er die Messung unter solchen Umständen für weniger zuverlässig hält, leuchtet uns nicht recht ein. Beim Wiegen des Reflexionskreises, so sagt er, löse sich das Bild der Sonne nur sehr langsam vom Seehorizont, sodass sich der eigentliche Vertikalkreis der Berührung nicht genau bestimmen lasse. Sternhöhen auf See zu messen gelang nie. Auch unter den günstigsten Umständen ließen sich Fehler von bis zu 5 Minuten nicht vermeiden. Das liegt vielleicht zum Teil an den unvollkommenen optischen Teilen der französischen Instrumente, deren Fernrohre eine viel zu kleine Öffnung haben. Bei Breitenbestimmungen aus Mondhöhen rechnet \textsc{Rossel} tagsüber mit einer Genauigkeit von 3 und nachts von 4 Minuten. Darin ist aber 1 Minute für einen Fehler der den Ephemeriden entnommenen Monddeklination eingerechnet. Dieser Fehler ließe sich leicht vermeiden, wenn man sich die Mühe macht, die Deklination aus der Länge und Breite zu berechnen, die in den Ephemeriden gewöhnlich auf Sekunden genau angegeben werden. §. III. Breitenbestimmung aus zwei Sonnenhöhen außerhalb des Meridians. Mit Recht wird den indirekten Lösungsmethoden der Vorzug gegeben, auch wenn die direkte Lösung nicht unbedingt so langwierige und mühsame Rechnungen und eine so verwickelte Unterscheidung vieler Fälle erfordert, wie \textsc{Rossel} glaubt. Über die Lösung selbst findet man hier zwar nichts Neues. Sehr ausführlich wird aber erörtert, wie sich Fehler in den Beobachtungen, in der Schätzung der Bewegung des Schiffes zwischen den Beobachtungen und im Gang der Uhr auswirken. Das Endergebnis ist, dass man mit diesem Verfahren die Breite stets auf 4 bis 5 Minuten genau bestimmen könne, selbst im schlimmsten Fall, wenn alle Fehler in derselben Richtung zusammenwirken, sofern man bei der Auswahl der Beobachtungen die nötige Vorsicht walten lässt. Was über die größere oder geringere Genauigkeit der verschiedenen indirekten Rechenverfahren gesagt wird, dürfte für die Fälle, die in der Praxis vorkommen, ziemlich überflüssig sein. §. IV. Beobachtung des Azimuts der Sonne zur Bestimmung der Abweichung der Magnetnadel. \textsc{Rossel} weist darauf hin, dass die an Bord vor der Küste gemessene Abweichung bisweilen erheblich von der in geringer Entfernung an Land gefundenen abweicht. Die Beobachtungen bei Teneriffa, die wir weiter unten anführen, sind dafür ein bemerkenswertes Beispiel. §. V. Längenbestimmungen aus gemessenen Abständen des Mondes von der Sonne und von Fixsternen. Hier findet man manche wertvolle praktische Bemerkung, die als Ergebnis langer Erfahrung umso mehr Gewicht hat. Der Verfasser sagt gewiss mit Recht: „Alles, was eine so heikle Beobachtung erleichtern kann, ist wertvoll. Wir kennen \SourceLeaf{527}keine, die mehr natürliche Begabung erfordert. Daher sind wir fest davon überzeugt, dass das Geschick des Beobachters noch viel beitragen wird, wenn die Gelehrten alles getan haben, was ihnen ihr Genie zur Vervollkommnung dieser Methode eingeben kann.“ — Bei der Berechnung der Mondparallaxe zur Reduktion der gemessenen Abstände berücksichtigt \textsc{Rossel} die sphäroidische Gestalt der Erde nur insofern, als die Horizontalparallaxe auf der Breite des Beobachtungsortes kleiner ist als die Äquatorialparallaxe. Die Neigung der Vertikalen gegen den zum Erdmittelpunkt gerichteten Radius vernachlässigt er. Das hat bei Beobachtungen, wie sie sich mit gewöhnlichen französischen Spiegelkreisen anstellen lassen, freilich wenig zu bedeuten. Den Einfluss dieses letzten Umstands hat \textsc{Rossel} jedoch unserer Meinung nach falsch beurteilt. Er berücksichtigt nur, dass die Parallaxe für eine falsche \emph{Höhe} berechnet wird, und vergisst, dass sich dadurch auch die \emph{Richtung} der Parallaxe ändert. Daher halten wir seinen Schluss für irrig, das Ergebnis werde durch dieses nicht ganz richtige Rechenverfahren am stärksten verfälscht, wenn der Mond nahe der Kulmination steht. In der Regel wird der Fehler gerade dann am größten, wenn sich der Mond nahe dem ersten Vertikal befindet. §. VI. Längenbestimmungen durch Seechronometer. §. VII. Wie die durch Mondabstände bestimmten Längen mit den durch Seechronometer erhaltenen Längenunterschieden zu verbinden sind. §. VIII. Längenbestimmungen aus Sternbedeckungen und Finsternissen der Jupitermonde. §. IX. Bestimmung der Azimute irdischer Gegenstände (relevemens).

Der zweite Teil des Werks enthält das Beobachtungsjournal selbst. Ihm gehen eine Tafel der Fehler der \textsc{Mason}'schen Mondtafeln nach gleichzeitigen Beobachtungen in Greenwich und die daraus abgeleiteten Korrekturen der während der Reise bestimmten Längen voraus. Einzelne der für die Geographie der Südsee sehr wichtigen Beobachtungsergebnisse hier herauszugreifen, würde dem Plan dieser \emph{Göttingischen gelehrten Anzeigen} zuwiderlaufen. Es wäre umso weniger nötig, als sich ein sehr vollständiger Auszug der geographischen Bestimmungen bereits in der \emph{Monatlichen Correspondenz} findet. Manchem Leser ist es aber vielleicht willkommen, wenn wir hier die wenigen Bestimmungen mit der Magnetnadel mitteilen, die in jener Zeitschrift übergangen wurden. In \emph{Brest} fand man am 20. September 1791 für die Neigung der Nadel nach Norden $71^{\circ}\,30^{\prime}$ und für die Dauer einer unendlich kleinen Schwingung $2^{\mathrm s}02$. In \emph{Santa Cruz} auf Teneriffa betrug die Neigung nach Norden am 21. Oktober 1791 $62^{\circ}\,25^{\prime}$ und die mittlere Schwingungsdauer $2^{\mathrm s}081$. Die Deklination der Nadel betrug an Bord der Recherche $18^{\circ}\,7^{\prime}$ N. W., beim Observatorium $21^{\circ}\,33^{\prime}$ und auf der Mole $23^{\circ}\,43^{\prime}$. In \emph{Port du Nord} auf Van-Diemens-Land betrug am 11. Mai 1792 die Neigung $70^{\circ}\,50^{\prime}$ nach Süden, die mittlere Schwingungsdauer $1^{\mathrm s}869$ und die Abweichung $8^{\circ}\,1^{\prime}\,12^{\prime\prime}$ N. O. Auf der Insel \emph{Amboina} betrug die Neigung am 9. Oktober 1792 $20^{\circ}\,37^{\prime}$ nach Süden und die Schwingungsdauer $2^{\mathrm s}403$. In \emph{Port au Sud} auf Van-Diemens-Land betrug die Abweichung am 7. Februar 1793 mit der einen Nadel $2^{\circ}\,33^{\prime}\,47^{\prime\prime}$ N. O. und mit der anderen $3^{\circ}\,10^{\prime}\,24^{\prime\prime}$. Die Neigungen betrugen $72^{\circ}\,22^{\prime}$ und $70^{\circ}\,48^{\prime}$ nach Süden, die Schwingungsdauern $1^{\mathrm s}8498$ und $1^{\mathrm s}817$. In \emph{Sourabaya} auf der Insel Java betrug am 9. Mai 1794 die Neigung $25^{\circ}\,40^{\prime}$ nach Süden und die Schwingungsdauer mit der einen Nadel $2^{\mathrm s}429$, mit der anderen $2^{\mathrm s}485$. Aus den verschiedenen Beobachtungen der Schwingungsdauer scheint also hervorzugehen, dass die Stärke der magnetischen Kraft am Äquator beträchtlich geringer ist als in höheren Breiten.
\clearpage
%
\pdfbookmark[1]{Gauß über Regner und die Sonnenparallaxe}{de-regner1810}
\clearpage
\fancyhead[L]{\small SONNENPARALLAXE.}
\SourceLeaf{528}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 17. S. 161..166. 29. Januar 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Herr \textsc{Lars Regner}, Professor der Astronomie in Uppsala und Mitglied der dortigen Königlichen Gesellschaft der Wissenschaften, hat unter dem Titel \emph{Supplementum ad historiam de Parallaxeos Solaris inventione, illustriss.\ scientiarum Societatis regiae Gottingensis dijudicationi subjectum} einen Aufsatz eingesandt, dessen wesentlicher Inhalt im Folgenden wiedergegeben wird. Herr \textsc{Regner} erzählt zunächst, er sei schon 1806 davon überzeugt gewesen, dass die von den Astronomen angenommene Sonnenparallaxe unrichtig sei. Anfang des folgenden Jahres habe er eine kleine Schrift darüber an die Petersburger Akademie der Wissenschaften gesandt. Herr \textsc{Fuss} habe als Sekretär dieser Akademie geantwortet, die Abhandlung sei Herrn \textsc{Schubert} zur Beurteilung übergeben worden, der sie für irrig und falsch befunden habe. Er selbst zweifle auch gar nicht daran, dass es ausreichen werde, Herrn \textsc{Regner} die Ursache der Fehler lediglich anzudeuten, um ihn davon zu überzeugen. Überdies biete er an, ihm den ganzen Bericht selbst mitzuteilen. Herr \textsc{Regner} wartete diesen aber nicht ab. In der Überzeugung, dass der angedeutete Tadel ungerecht sei, ließ er seine Schrift mit einigen Erläuterungen in Uppsala drucken und schickte sie dann erneut nach Petersburg. Daraufhin sandte ihm Herr \textsc{Fuss} ohne Weiteres den Bericht des Herrn \textsc{Schubert} selbst.

Herr \textsc{Regner} lässt nun einen Auszug aus seiner gedruckten Schrift folgen (die uns sonst nicht bekannt geworden ist). Das Wesentliche daran ist die Bemerkung, dass die Anziehung des Mondes durch die Sonne beträchtlich größer als die Anziehung des Mondes durch die Erde ist, wenn man die Sonnenparallaxe zwischen $8^{\prime\prime}5$ und $8^{\prime\prime}9$ annimmt. Aus dieser (allerdings richtigen) Bemerkung glaubt Herr \textsc{Regner} schließen zu müssen, dass jene Parallaxe unmöglich richtig sein könne. Denn der Mond würde, da ihn die Sonne stärker anzieht als die Erde, (nach der Vorstellung des Herrn \textsc{Regner}) die Erde verlassen und seine eigene Bahn um die Sonne beschreiben müssen. Ja, selbst wenn man nur annähme, dass die Sonne den Mond ebenso stark anzieht wie die Erde, würden bei Neumond beide Anziehungen einander vollständig aufheben. Der Mond würde sich entlang der Tangente weiterbewegen und dadurch sofort in einen Bereich geraten, in dem die Anziehung der Sonne überwiegt. Diese letzte Behauptung will Herr \textsc{Regner} durch eine Figur verdeutlichen, in der er die Erde, den Mond und die Sonne auf einer Geraden mit $T$, $b$, $S$ bezeichnet. Dann zeigt er, dass sich die Punkte der in $b$ errichteten senkrechten Geraden von $T$ schneller entfernen würden als von $S$. (Wie konnte Herr Professor \textsc{Regner} vergessen, dass die Erde, während sich der Mond entlang der Tangente weiterbewegte, ja nicht in $T$ bleibt, sondern sich aufgrund ihrer Tangentialgeschwindigkeit von selbst weiterbewegt, sodass der Abstand des Mondes von ihr keineswegs abnehmen muss? Ebenso liegt in einer \emph{größeren} Anziehung zur Sonne hin nichts Widersprüchliches. Es folgt \emph{nur}, dass die Mondbahn im absoluten Raum bei Neumond zur Sonne hin konkav werden muss. Dass sie es wirklich ist, davon kann man sich leicht überzeugen, wenn man sie auch nur unter Vernachlässigung der Ungleichheiten in der Bewegung der Erde und des Mondes als Epizykloide betrachtet.)

Herr \textsc{Regner} fügt nun einen Auszug aus dem Bericht des Herrn \textsc{Schubert} bei. Herr \textsc{Regner} müsse, so urteilt \textsc{Schubert}, die Abhandlung entweder in großer Eile oder im Scherz geschrieben haben. Denn wäre sie ernst gemeint, so würde daraus folgen, dass der Verfasser weder die Methode kenne, mit der die Sonnenparallaxe bestimmt worden ist, noch die \emph{ersten Grundsätze} des Dreikörperproblems. Die erste Behauptung begründet \textsc{Schubert} damit, dass man in den Beobachtungen des Venusdurchgangs einen Fehler von 27 Minuten annehmen müsste, wenn die Sonnenparallaxe 21 Sekunden betrüge, die Herr \SourceLeaf{529}\textsc{Regner} nach seiner vorhin erwähnten Vorstellung für den kleinsten zulässigen Wert hält. Zur Bekräftigung der zweiten Behauptung zeigt \textsc{Schubert}, dass Herr \textsc{Regner} die absolute Bewegung des Mondes mit seiner Bewegung relativ zur Erde verwechselt habe. Bei der Betrachtung der letzteren ist die Anziehung des Mondes durch die Sonne für sich genommen unerheblich. Maßgeblich ist allein, wie stark sie sich von der Anziehung der Erde durch die Sonne unterscheidet. Dieser Unterschied sei aber im Vergleich zur Anziehung des Mondes durch die Erde nur gering. (Leser, denen die Grundbegriffe der physischen Astronomie nicht ganz fremd sind, werden uns eine weitere Erörterung dieser Ausführungen von \textsc{Schubert} gern erlassen.)

Hierauf lässt Herr \textsc{Regner} schließlich Animadversiones in relationem D\textsuperscript{nı} \textsc{Schubert} ad Scient. Imperial. Petropolitanam de Scripto parallaxin Solis tractante folgen. Wir übergehen die langen Klagen über die Ungerechtigkeit, durch die er sich von Herrn \textsc{Schubert} gekränkt und beschimpft glaubt, und geben nur noch kurz an, wie Herr \textsc{Regner} die Beschuldigungen von sich abzuwälzen sucht. Zunächst bemüht er sich, die Genauigkeit der Beobachtungen bei den Venusdurchgängen von 1761 und 1769 in Zweifel zu ziehen, die \textsc{Lalande} auf ein paar Zeitsekunden oder ein paar Zehntel einer Bogensekunde angesetzt hatte. Eine solche Genauigkeit sei mit den damals verwendeten Fernrohren schlechthin unerreichbar gewesen. \emph{Deswegen} müsse man eine Anhäufung von Beobachtungsfehlern bis auf 27 Zeitminuten durchaus für möglich halten und die damaligen Beobachtungen für die Bestimmung der Sonnenparallaxe für völlig untauglich erklären! (Wir können uns unmöglich entschließen, über eine solche Art der Rechtfertigung noch etwas hinzuzufügen.)

Herr \textsc{Regner} glaubt nun, ihm bleibe nichts weiter übrig, als noch die zweite Beschuldigung des Herrn \textsc{Schubert} zu entkräften. Er beginnt mit einigen Gemeinplätzen über die Nachteile blinder Unterwerfung unter Autorität und überlieferte Irrtümer in den Wissenschaften, die seiner Meinung nach gerade hier am Platz seien. Allein auf \textsc{Newton}s Wort hin glaube man seither, dass die Wirkung der Anziehung durch die Sonne auf Erde und Mond in gleichen Abständen gleich groß sei. Dieser Satz sei jedoch völlig falsch, und Herr \textsc{Regner} setzt an seine Stelle folgenden Satz. Wirken gleiche Kräfte auf zwei Körper mit ungleichen Massen, so erhalten diese ungleiche Geschwindigkeiten, die zu den Massen umgekehrt proportional sind. (Warum muss man Herrn Professor \textsc{Regner} hier daran erinnern, dass dieser Satz nur gelten kann, wenn von gleicher \emph{bewegender} Kraft die Rede ist, wie man sie in der Mechanik von der beschleunigenden Kraft unterscheidet, und dass die Sonne auf die Himmelskörper nur insofern bewegende Kraft ausübt, als sie auf ihre einzelnen Teile wirkt, also umso mehr bewegende Kraft auf das Ganze ausübt, je mehr Teile angezogen werden?) Um diesen Satz zu verteidigen, bestreitet Herr \textsc{Regner} geradezu die Beweiskraft der Versuche, die mit fallenden Körpern unter der Glocke der Luftpumpe angestellt worden sind. Teils seien die Fallzeiten zu kurz, teils könne man die Luft nie \emph{ganz} entfernen. Dass unter der Glocke die Feder ebenso schnell fällt wie der Dukaten, liegt nach Ansicht des Herrn \textsc{Regner} allein daran, dass die restliche Luft der Feder mehr Widerstand entgegensetzt als dem Goldstück. Im völlig leeren Raum würde die Feder um so viel schneller fallen, wie sie weniger Masse hat. Ebenso glaubt er, gerade sein Satz werde unwiderleglich bewiesen durch das Phänomen, dass zwei Kugeln mit gleichem Volumen und ungleichen Massen, an gleich langen Fäden aufgehängt, gleich schnelle Pendelschwingungen ausführen (was übrigens, sofern der Luftwiderstand noch merklich ist, gar nicht stimmt). Auf die kleinere Masse müsse nämlich eine um so viel größere Kraft wirken, damit sie denselben Widerstand ebenso leicht überwindet und ebenso schnell fällt. Zuletzt findet Herr \textsc{Regner} noch einen Beweis seines Satzes im Gleichgewicht zweier Körper ungleicher Masse an ungleichen Hebelarmen, deren Längen zu den Massen umgekehrt proportional sind, weil die virtuellen Geschwindigkeiten hier im umgekehrten Verhältnis der Massen stehen. Da Herr \textsc{Regner} aufgrund all dessen für ausgemacht hält, dass \SourceLeaf{530}die Wirkung der Anziehung durch die Sonne auf den Mond um so viel größer ist als auf die Erde, wie die Masse des Mondes kleiner ist als die der Erde, fällt es ihm leicht, die Unzulässigkeit der Schlüsse des Herrn \textsc{Schubert}s zu zeigen.

Weder der Raum noch der Zweck dieser Blätter gestatten uns, über diese Darlegung hinauszugehen und unseren Lesern die Schlüsse vorwegzunehmen, die sie daraus leicht selbst ziehen werden.
\clearpage
%
\pdfbookmark[1]{Gauß über Lindenaus Bericht von 1810 zum Sonnendurchmesser}{de-lindenausolar1810}
\clearpage
\fancyhead[L]{\small SONNENDURCHMESSER.}
\hypertarget{native-530-lower}{}\label{native-530-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 95. S. 937..940. 16. Juni 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Im 113. Stück dieser \emph{Göttingischen gelehrten Anzeigen} vom vorigen Jahr [S. 517 dieses Bandes] haben wir die bemerkenswerten Ergebnisse mitgeteilt, die Herr \textsc{von Lindenau} aus den Beobachtungen in Greenwich von 1750... 1786 über den Sonnendurchmesser gewonnen hatte. Seither hat der Astronom seine Untersuchungen auch auf die neueren Beobachtungen von 1787... 1798 ausgedehnt und die Ergebnisse unserem Herrn Professor \textsc{Gauss} in einem Schreiben vom 23. Mai mitgeteilt. Es ist interessant, dass sie sehr gut mit den früheren übereinstimmen. Deshalb verdienen sie umso mehr volle Aufmerksamkeit, zumindest in praktischer Hinsicht. Zunächst zeigt sich auch hier wieder eine Art periodischer Ungleichheit der auf die mittlere Entfernung reduzierten Halbmesser je nach Jahreszeit, wie die folgende Übersicht zeigt.

\begin{center} \begin{tabular}{l|c||l|c} & Sonnenhalbmesser & & Sonnenhalbmesser \\ \hline Januar & $959^{\prime\prime}70$ & Juli & $959^{\prime\prime}22$ \\ Februar & $959.99$ & August & $959.98$ \\ März & $960.41$ & September & $960.19$ \\ April & $959.80$ & Oktober & $960.10$ \\ Mai & $959.81$ & November & $960.07$ \\ Juni & $959.00$ & Dezember & $958.75$ \\ \end{tabular} \end{center}

Diese Beobachtungen lassen sich recht gut darstellen, wenn man in der Formel an der angeführten Stelle auf S. 1125 [S. 519 dieses Bandes] (wo übrigens durch einen Druckfehler 0.9631 statt 0.09631 steht) $\frac{bb}{aa} - 1 = \frac{1}{92}$ setzt. Der Wert ist also etwas kleiner als der dort bestimmte, aber ebenfalls positiv.

Die mittleren Sonnenhalbmesser aus allen einzelnen Beobachtungen der verschiedenen Jahre gibt Herr \textsc{von Lindenau} wie folgt an:

\begin{center} \begin{tabular}{l|c|c} & \begin{tabular}{c}Sonnenhalb-\\messer\end{tabular} & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} \\ \hline 1787 & $959^{\prime\prime}26$ & 62 \\ 1788 & $959.10$ & 75 \\ 1789 & $959.68$ & 95 \\ 1790 & $959.33$ & 80 \\ 1791 & $959.51$ & 91 \\ 1792 & $960.24$ & 65 \\ 1793 & $959.59$ & 75 \\ 1794 & $959.96$ & 62 \\ 1795 & $960.05$ & 64 \\ 1796 & $960.02$ & 48 \\ 1797 & $959.99$ & 70 \\ 1798 & $960.03$ & 72 \\ \end{tabular} \end{center}

\SourceLeaf{531}
Zur scheinbaren allmählichen Abnahme des Sonnenhalbmessers liefert die Zusammenstellung der Beobachtungen \textsc{Maskelyne}s aus dreiunddreißig Jahren in drei Zeitabschnitten folgende Ergebnisse:

\begin{center} \begin{tabular}{c|c} & Sonnenhalbmesser \\ \hline 1765... 1775 & $961^{\prime\prime}66$ \\ 1776... 1786 & $960.22$ \\ 1787... 1798 & $959.77$ \\ \end{tabular} \end{center}

Aus 116 von \textsc{Piazzi} in den Jahren 1791... 1793 beobachteten horizontalen Sonnenhalbmessern findet Herr \textsc{von Lindenau} $961^{\prime\prime}21$, aus den Beobachtungen \textsc{Bradley}s von 1755... 1760 ebenso $961^{\prime\prime}86$. Die enge Übereinstimmung dieser Messungen aus so verschiedenen Zeiten bestätigt, dass die Größe des Sonnenkörpers unverändert bleibt. Den Grund für die allmähliche Abnahme während des langen Zeitraums der Beobachtungen \textsc{Maskelyne}s sieht Herr \textsc{von Lindenau} dagegen in einer Veränderung der Sehkraft des Beobachters, bei dem die Irradiation mit zunehmendem Alter geringer geworden zu sein scheint. Herr \textsc{von Lindenau} bezeichnet dies selbst nur als eine Vermutung, die einer weiteren Untersuchung nicht unwürdig ist.

Der beträchtliche Unterschied zwischen den horizontalen und vertikalen Halbmessern findet sich auch in den neueren Beobachtungen wieder. Die Berechnungen des Herrn \textsc{von Lindenau} ergeben hierzu Folgendes:

\begin{center}\small\setlength{\tabcolsep}{3pt} \begin{tabular}{l|c|c||l|c|c} & \begin{tabular}{c}Vertikalhalb-\\messer\end{tabular} & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} & & \begin{tabular}{c}Vertikalhalb-\\messer\end{tabular} & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} \\ \hline 1787 & $962^{\prime\prime}42$ & 72 & 1793 & $963^{\prime\prime}22$ & 49 \\ 1788 & $962.44$ & 102 & 1794 & $963.13$ & 72 \\ 1789 & $963.10$ & 91 & 1795 & $963.22$ & 60 \\ 1790 & $963.03$ & 66 & 1796 & $962.40$ & 61 \\ 1791 & $963.10$ & 57 & 1797 & $962.25$ & 50 \\ 1792 & $963.30$ & 48 & 1798 & $962.10$ & 53 \\ \end{tabular} \end{center}

Das arithmetische Mittel aus allen diesen Werten ist $962^{\prime\prime}82$ und damit um $2^{\prime\prime}96$ größer als das Mittel aus den horizontalen Halbmessern. Aus den Beobachtungen von 1765... 1786 ergab sich für diesen Unterschied $2^{\prime\prime}80$. Aus 71 Beobachtungen \textsc{Piazzi}s findet Herr \textsc{von Lindenau} für den mittleren vertikalen Halbmesser $963^{\prime\prime}01$ und für den horizontalen einen um $1^{\prime\prime}80$ kleineren Wert. Auch Beobachtungen von \textsc{Bouvard} ergaben für Herrn \textsc{von Lindenau} einen ähnlichen Unterschied.

Diese Übereinstimmung der Ergebnisse aus den Beobachtungen dreier verschiedener Beobachter ist in der Tat sehr auffällig. Wenn jedoch eine länglich-ellipsoidische Gestalt des Sonnenkörpers aus anderen, überwiegenden Gründen kaum als annehmbar gelten kann, dürfte man eher geneigt sein, den Grund dieses Unterschieds anderswo zu suchen, und vielleicht am ehesten in der Art der Beobachtung. Denn bei der Messung der Zenitdistanzen bringt man gewöhnlich den Sonnenrand \emph{von außen} mit dem Horizontalfaden in Berührung. Daher muss man für den oberen Sonnenrand eine um die halbe Fadendicke zu kleine Zenitdistanz und für den unteren eine um denselben Betrag zu große finden. Die auf diese Art bestimmten Sonnendurchmesser müssen folglich um die ganze Fadendicke zu groß ausfallen.
\clearpage
%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1811}{de-connaissance1811}
\SourceLeaf{532}
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 153. S. 1526..1528. 24. September 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1811, \emph{publiée par le bureau des longitudes.} 1809. Octav. Paris.

Wir übergehen den Kalender, dessen Einrichtung unverändert geblieben ist, und zeigen nur den Inhalt der Zusätze an. Drei Viertel davon bestehen aus den astronomischen Beobachtungen, die 1807 und 1808 an der kaiserlichen Sternwarte in Paris angestellt wurden. Ihre Bedeutung brauchen wir hier nicht eigens zu rühmen. Außer der Sonne, dem Mond und den wichtigsten Fixsternen wurden alle älteren Planeten sehr fleißig beobachtet. Von den neuen finden sich für 1807 ebenfalls zahlreiche Beobachtungen, besonders von Vesta und Ceres. Pallas wurde mehrmals beobachtet, Juno gar nicht. Für 1808 finden wir unter den neuen Planeten nur Vesta und Juno beobachtet, Juno nur einmal. In diesem Beobachtungsjournal fallen uns die mitunter sehr beträchtlichen Unregelmäßigkeiten im Gang der Pendeluhr auf. Man suchte ihnen durch häufigeres Verschieben der Pendellinse abzuhelfen. Mit dem parallaktischen Instrument wurden Vesta und der große Komet von 1807 beobachtet. Für den Kometen teilt \textsc{Bouvard} seine Bahnelemente mit. Darauf folgt ein Aufsatz von \textsc{Laplace} über die Abnahme der Schiefe der Ekliptik nach alten Beobachtungen. Besonders interessant ist hier die Erörterung einiger alter chinesischer Beobachtungen. Die älteste davon wurde 1100 Jahre vor unserer Zeitrechnung gemacht. Alle stimmen, ebenso wie die griechischen, arabischen und persischen Bestimmungen, mit der von \textsc{Laplace} aus der Theorie ermittelten Abnahme so gut überein, wie man es nur erwarten kann. Ein anderer Aufsatz von \textsc{Laplace} behandelt die Rotation des Saturnrings. Dazu haben bekanntlich \textsc{Schröter}s Beobachtungen ein von denen \textsc{Herschel}s völlig verschiedenes und mit der Theorie unvereinbares Ergebnis geliefert. Nach den ersteren schienen auf dem Ring Unregelmäßigkeiten vorhanden zu sein, die ihre Stelle nicht änderten. \textsc{Laplace} erklärt diese Beobachtungen durch die einfallsreiche Hypothese, dass der Ring eigentlich aus vielen konzentrischen Ringen besteht, die in verschiedenen Ebenen liegen und durchaus solche Unregelmäßigkeiten zeigen konnten. Solange sich die Lage der Ebenen der einzelnen Ringe nicht merklich änderte, würden diese Unregelmäßigkeiten natürlich unverändert erscheinen, auch wenn die Ringe rotierten. Unerklärt bleibt dabei nur, warum die beiden Ansen nicht denselben Anblick boten. Man darf hoffen, dass eine künftige Wiederholung dieser heiklen Beobachtungen darüber Aufschluss geben wird. — Eine darauf folgende Abhandlung von \textsc{Delambre} über die Bestimmung der Breite und der Zeit aus den beobachteten Höhen zweier bekannter Sterne ist hauptsächlich als Kommentar zu einem auch in unseren Blättern angezeigten Programm von \textsc{Gauss} gedacht (s. Gött. gel. Anz. 1808, S. 1945 [S. 37 dieses Bandes]). Allerdings scheint \textsc{Delambre} diese kleine Schrift nur aus dem Auszug in der \emph{Monatlichen Correspondenz} gekannt zu haben und beurteilt deshalb ihren Zweck nicht ganz richtig. \textsc{Delambre} führt auch die von \textsc{Mollweide} in der \emph{Monatl. Correspondenz} mitgeteilte Lösung desselben Problems an. Obwohl er sie aus anderen Gründen hinter die trigonometrische Lösung stellt, rühmt er die Leichtigkeit, mit der sich bei ihr aus den beiden Wurzeln der Gleichung die richtige auswählen lasse. Diesem Urteil können wir nicht beipflichten. Das von \textsc{Mollweide} angeführte Kriterium ist zwar einfach, aber unzulässig und der Aufgabe fremd. — Berechnung der Beobachtungen der Sonnenfinsternis vom 16. Juni 1806 in Utrecht, Mailand, München und Lilienthal von \textsc{van Beek Calkoen}. — \textsc{Burckhardt} über die verschiedenen Arten, wie Astronomen die Sonne beobachtet haben. — Von demselben Astronomen noch drei kleine Aufsätze über die Kometen von 1701 und 1772 und über das \SourceLeaf{533}Rostpendel. — Von Werken aus dem Gebiet der Astronomie ist diesmal nur die Reise von \textsc{d’Entrecasteaux} angezeigt. — Ein Auszug aus dem meteorologischen Journal, das \textsc{Bouvard} 1807 auf der Sternwarte führte, bildet den Abschluss.
\clearpage
%
\pdfbookmark[1]{Gauß über Knitlmayer und die Planetenabstände}{de-knitlmayer1810}
\hypertarget{native-533-lower}{}\label{native-533-lower}
\fancyhead[L]{\small KNITLMAYER ÜBER PLANETENABSTÄNDE.}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 179. S. 1777..1782. 10. November 1810.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Versuch einer genauen Darstellung des Progressionsverhältnisses der Planeten- und Trabantenabstände von ihren Zentralkörpern.} Von \textsc{Ferdinand Knitlmayer}, Hauptmann in der kaiserlich-königlichen österreichischen Armee. 1808. 48 Seiten im Oktavformat. Brünn.

Verschiedene Wahrheiten und Verhältnisse in der Astronomie sind auf dem Weg der Erfahrung oder des Probierens gleichsam erraten worden. Sie haben sich später vollständig bestätigt und zu wichtigen und weitreichenden Folgerungen geführt. Dieser glückliche Erfolg hat viele dazu ermuntert, die verschiedensten Zahlenverhältnisse in unserem Sonnensystem auf gut Glück miteinander zu vergleichen und einen Zusammenhang zwischen ihnen zu suchen. Hierher gehören vor allem die mittleren Abstände der Planeten von der Sonne. Soweit man die Planeten als einzelne, bereits gebildete Körper betrachtet, sind sowohl ihre Abstände vom Zentralkörper als auch alle übrigen Bestimmungsgrößen ihrer Bahnen tatsächlich als ganz unabhängig voneinander und willkürlich anzusehen. Es gibt überhaupt keinen Grund, Beziehungen zwischen ihnen vorauszusetzen. Nimmt man jedoch an, dass unser Sonnensystem seine ursprüngliche Bildung mechanischen Ursachen verdankt, so wäre durchaus denkbar, dass es zwischen den Elementen der einzelnen Planeten und etwa ihren Massen und Dichten Verhältnisse gibt. Könnte man solche Verhältnisse wirklich eindeutig erkennen, so ließe sich daraus mit etwas Glück vielleicht zurückschließen, wie unser Planetensystem ursprünglich entstanden ist. Darüber haben wir eigentlich nur vage und unzulässige Hypothesen. Bislang haben alle Bemühungen dieser Art, mit denen sich manche Liebhaber der Astronomie abgequält haben, zu gar nichts geführt. Kaum ein mathematischer Astronom wird darin mehr sehen als eine verzeihliche, aber unfruchtbare Spielerei.

In Deutschland hat man eine Zeit lang viel Gewicht auf ein vermeintliches Gesetz gelegt, in das man die Planetenabstände zwingen wollte. Man betrachtete sie als Summen aus einer Konstanten und den Gliedern einer geometrischen Progression, die sich von Planet zu Planet verdoppelt. So erhielt man keine wirkliche Übereinstimmung, sondern nur eine grobe Näherung. Merkur musste man ganz aus der Reihe herausnehmen, da sein Abstand nicht jener Summe, sondern der Konstanten selbst nahekam. Und für den Platz zwischen Mars und Jupiter haben sich sogar vier Anwärter gefunden. Vesta, die zuletzt bekannt wurde, ist bei Weitem die hellste und wahrscheinlich die größte von allen. Doch gerade sie weicht am stärksten von der Progression ab.

Die vorliegende kleine Schrift will ein anderes Gesetz aufstellen, nach dem sich die Planetenabstände nicht nur näherungsweise, sondern genau richten sollen. Herr \textsc{Knitlmayer} geht von einer geometrischen Progression aus. Er nimmt an, dass die wirklichen mittleren Abstände der einzelnen Planeten umso stärker von den Gliedern dieser Progression abweichen, je größer ihre Massen und je größer der Unterschied zwischen ihrer Dichte und der Dichte der Sonne sind. Die mittleren Abstände der verschiedenen Planeten sollen sich also durch die Formel
\SourceLeaf{534}
\[ a \,.\, 2^n + b\,m + c\,(D - \mathrm{1}) \]
darstellen lassen. Dabei bedeutet $m$ die Masse jedes Planeten, $D$ seine Dichte, wobei die der Sonne als Einheit genommen wird. $a$, $b$ und $c$ sind konstante Koeffizienten. $n$ bedeutet für Merkur 1, für Venus 2, für die Erde 3, für Mars 4, für die neuen Planeten 5, für Jupiter 6, für Saturn 7 und für Uranus 8.

Diese Hypothese hat an sich keinerlei Grundlage a priori. Um sie beim richtigen Namen zu nennen, ist sie aus der Luft gegriffen. Um sie zu prüfen, müsste man, sollte man meinen, die Werte der Konstanten $a$, $b$, $c$ durch Elimination aus den mittleren Entfernungen der drei Planeten bestimmen, deren Masse und Dichte am besten bekannt sind, also der Erde, des Jupiter und des Saturn. Dann müsste man die Formel an Planeten prüfen, deren Masse und Dichte einigermaßen genau bekannt sind, also an Venus und Uranus. Da wir die Dichten von Venus und Uranus eigentlich nur ungefähr kennen, müsste man sich auch dann noch hüten, einer etwaigen Übereinstimmung zu viel Gewicht beizumessen. Der Verfasser geht aber ganz anders vor. Er setzt sofort $a = \mathrm{0{,}075}$ an, ohne dass dafür ein anderer Grund ersichtlich wäre, als dass man dieselbe geozentrische Progression der oben erwähnten Hypothese zugrunde gelegt hatte. Die Koeffizienten $b$ und $c$ bestimmt er aus den mittleren Entfernungen der Erde und des Jupiter. Übertragen wir seine größtenteils sehr verworrene Darstellung in unsere eigene, so ergibt sich $b = \mathrm{427{,}435}$, $c = \mathrm{0{,}135143}$ (die Masse der Sonne $= \mathrm{1}$ gesetzt). Für Venus, Mars, Saturn und Uranus nimmt er dann die Massen an, die \textsc{Wurm} und \textsc{Laplace} angegeben haben. Daraus berechnet er mit seiner hypothetischen Formel die Dichten und daraus in Verbindung mit den Massen das Volumen und den scheinbaren Halbmesser in der Entfernung 1. Dass seine berechneten Werte recht gut mit den beobachteten übereinstimmen, sieht er als Beweis für die Richtigkeit seiner Hypothese an. Dann fällt es ihm nicht schwer, bei Merkur und den vier neuen Planeten die an sich unbekannten Massen und Dichten aus den von \textsc{Schröter} bestimmten scheinbaren Durchmessern abzuleiten. Auf den ersten Blick könnte diese angebliche Übereinstimmung manchen vielleicht blenden. Wir wollen daher nur angeben, wie der Verfasser bei seinen Rechnungen vorgeht. Bei Vesta, Saturn und Uranus ergibt die obige Formel für $D - \mathrm{1}$ einen negativen Wert $= -p$. Daher erklärt der Verfasser diese Planeten für weniger dicht als die Sonne. Doch anstatt nun die Dichte $= \mathrm{1} - p$ zu setzen, rechnet er so, als wäre sie $= -\dfrac{1}{1+p}$. Nach dieser Probe der mathematischen Kenntnisse des Verfassers wird man uns wohl alle weiteren Bemerkungen erlassen.

Der Verfasser wendet seine Hypothese nun auch auf die Trabantensysteme der Hauptplaneten an. Wenn wir seiner eigenen, zum Teil unverständlichen und widersprüchlichen Darstellung nicht folgen, sondern seine eigentliche Idee aus den Anwendungen erschließen, die er tatsächlich gibt, geht er folgendermaßen vor. Er nimmt an, dass sich die mittleren Abstände der einzelnen Trabanten ein und desselben Hauptplaneten ebenfalls durch die Formel
\[ \mathrm{0{,}075} \,.\, 2^n + \mathrm{427{,}435}\, m + \mathrm{0{,}135143}\,(D - \mathrm{1}) \]
darstellen lassen (wobei $m$ die Masse, $D$ die Dichte und $n$ die Ordnungszahl jedes Trabanten bedeutet). Nur soll man dann als Längeneinheit nicht wie oben die mittlere Entfernung der Erde von der Sonne nehmen, sondern für jeden Planeten eine andere. Sie beträgt nach der Vorschrift des Verfassers $\dfrac{A\BareRoot[3]{M}}{B}$, wobei $A$ den mittleren Abstand des Merkur von der Sonne bezeichnet, $B$ den mittleren Abstand des vom Trabanten begleiteten Hauptplaneten von der Sonne und $M$ dessen Masse (die Masse der Sonne stets $= \mathrm{1}$ gesetzt). Der Verfasser scheint diesen Wert der Längeneinheit so gewählt zu haben, dass sich damit eine leidliche \SourceLeaf{535}Übereinstimmung für den Trabanten der Erde ergibt. Dieser Wert hat aber keine weitere theoretische Grundlage. Die Trabanten der anderen Planeten lassen sich auch nicht zur Prüfung der Hypothese heranziehen, da wir ihre Dichten überhaupt nicht kennen. In der ganzen Anwendung der Hypothese auf die Trabantensysteme können wir deshalb nichts weiter erkennen als ein leeres Spiel mit Zahlen.
\clearpage
%
\pdfbookmark[1]{Gauß über Bessel und den Kometen von 1807}{de-bessel1811}
\fancyhead[L]{\small BESSEL ÜBER DEN KOMETEN VON 1807.}
\hypertarget{native-535lower}{}\label{native-535lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 26. S. 250..256. 16. Februar 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Untersuchungen über die scheinbare und wahre Bahn des im Jahr \textup{1807} erschienenen großen Kometen, von} F. W. \textsc{Bessel}, Professor der Astronomie in Königsberg. Bei \textsc{Friedr. Nicolovius}. Königsberg. 82 Seiten im Quartformat.

Der Komet von 1807, heller als jeder seit vielen Jahren sichtbare Komet, galt bekanntlich als eine der bemerkenswertesten Himmelserscheinungen. Für die Astronomen war er wegen seiner langen Sichtbarkeit noch interessanter. Die Beobachter nutzten diese Zeit gleichsam im Wetteifer, um seine scheinbare Bewegung möglichst vollständig und genau zu bestimmen. Auch die Berechnung seiner parabolischen Bahn beschäftigte mehrere Astronomen. Niemand hat jedoch so viel Sorgfalt auf die Untersuchung der Theorie dieses Kometen verwendet wie der Verfasser der vorliegenden Schrift, der sich bekanntlich schon um mehrere ältere Kometen, besonders um den von 1769, sehr verdient gemacht hatte. Ein großer Teil der Untersuchungen des Verfassers über den Kometen von 1807 war bereits durch die Monatliche Crrespondenz und das Astronomische Jahrbuch bekannt geworden. Die vorliegende Schrift soll all dies im Zusammenhang darstellen und zugleich die späteren Arbeiten vorlegen, mit denen er die Theorie dieses Kometen zum Abschluss brachte. Die Schrift liefert einen neuen Beleg sowohl für den heutigen Stand der Beobachtungskunst als auch für die Leistungsfähigkeit der Rechnung, wenn eine so geschickte Hand sie leitet.

Der \emph{erste Abschnitt} behandelt die scheinbare Bahn des Kometen am Himmel. Herr \textsc{Bessel} wollte nicht alle Beobachtungen des Kometen sammeln, sondern nur so viele sorgfältig angestellte Beobachtungen zusammenführen, wie für eine hinreichende Darstellung der scheinbaren Bewegung während seiner gesamten Sichtbarkeit vom 22. September 1807 bis zum 27. März 1808 nötig waren. Er teilt daher zunächst seine eigenen, in Lilienthal mit dem Ringmikrometer angestellten Beobachtungen mit. Angesichts der gewissenhaften Sorgfalt und der darin hervorragenden Geschicklichkeit des Verfassers verdienen sie besonderes Vertrauen. Die verschiedenen Vorsichtsregeln und Bemerkungen zu dieser Art von Beobachtungen, die er bei dieser Gelegenheit mitteilt, werden vielen Lesern sehr willkommen sein. Den Durchmesser des Gesichtsfelds bestimmte \textsc{Bessel} anhand von Sternpaaren, deren Deklinationen genau bekannt sind und sich fast um diesen Durchmesser unterscheiden. Dieses Verfahren ist sehr zu empfehlen, und man kann dann, wie Bessel es tut, den Durchmesser des Felds durch eine einfache Reihe darstellen. Sobald der Durchmesser den Deklinationsunterschied der Sterne jedoch um mehr als eine Bogenminute übertrifft, verwendet der Rezensent lieber die Formeln \[
\frac{a^{\prime}-a}{2d}=\mathrm{tang}\,\varphi,\qquad \frac{a^{\prime}+a}{2d}=\mathrm{tang}\,\psi,\qquad \frac{d}{\cos\varphi\cos\psi}=D
\] wobei $a$ und $a^{\prime}$ die beiden Sehnen, $d$ den Deklinationsunterschied der Sterne und $D$ den Durchmesser des Gesichtsfelds bezeichnen. Die eigenen Beobachtungen von \textsc{Bessel} reichen vom 4. Oktober 1807 bis zum 24. Februar \SourceLeaf{536}1808. Bei ihrer Mitteilung hat er in sehr lobenswerter Weise so viele Einzelheiten beigefügt, dass man die Beobachtungen künftig erneut reduzieren kann, wenn die Vergleichssterne, die größtenteils der Histoire céleste entnommen sind, genauer bekannt sind. Darauf folgen die Beobachtungen von Dr. \textsc{Olbers} in Bremen vom 8. Oktober 1807 bis zum 14. Februar 1808, die Beobachtungen von \textsc{Thulis} in Marseille vom 22. September bis zum 2. Oktober und die von \textsc{Wisniewsky} in Petersburg vom 18. bis zum 27. März. Die beiden letztgenannten Reihen hat der Verfasser neu reduziert. Schließlich folgen, um die im Februar 1808 noch verbliebene Lücke zu füllen, die Beobachtungen von \textsc{Oriani} in Mailand vom 13. bis zum 28. Februar.

Der \emph{zweite Abschnitt} ist der Bestimmung der wahren Bahn des Kometen gewidmet und gliedert sich seinerseits in drei Abteilungen. Die \emph{erste Abteilung} gibt parabolische und rein elliptische Elemente des Kometen an. Die ersten parabolischen Elemente berechnete der Verfasser schon am 23. Oktober. Die weiteren Beobachtungen erlaubten bereits am 6. November eine Verbesserung. Im März 1808 berechnete er ein drittes System parabolischer Elemente, das sich den ersten und letzten ihm damals bekannten Beobachtungen und den Rektaszensionen der dazwischenliegenden Beobachtungen möglichst genau anschloss. Bei den dazwischenliegenden Deklinationen blieb jedoch noch ein Unterschied von einer Bogenminute. Er hätte sich zwar noch zu einem erheblichen Teil auf die fünf übrigen Größen verteilen lassen, wäre aber dennoch zu groß geblieben, als dass man daraus nicht auf eine merkliche Abweichung von der Parabel hätte schließen müssen. \textsc{Bessel} gab daher die parabolische Hypothese auf und bestimmte unabhängig von ihr ein viertes System von Elementen. Diese ergeben eine Ellipse mit einer Umlaufzeit von 1953 Jahren. Im Vergleich mit allen Beobachtungen aus Lilienthal und Bremen zeigten sich überall nur so unregelmäßig verlaufende Unterschiede, dass sie allein den Fehlern der einzelnen Beobachtungen zugeschrieben werden konnten. Bald darauf zeigten jedoch die ersten Beobachtungen aus Marseille, dass jene Elemente die Rektaszensionen etwas zu groß ergaben. Das veranlasste ihn zur Berechnung eines fünften Systems von Elementen, wodurch sich die Umlaufzeit auf 1483 Jahre verringerte. Diese Elemente stellten alle 91 Beobachtungen so gut dar, dass sich nirgends mehr mit Sicherheit ein eindeutiger Unterschied angeben ließ. Damit war die Bahn so genau bestimmt, wie es mit rein elliptischen Elementen möglich war.

Es war jedoch zu erwarten, dass die Berücksichtigung der Störungen, die der Komet während seiner Sichtbarkeit durch die Planeten unseres Sonnensystems erfahren musste, diese Ergebnisse umso stärker verändern würde, weil die Umlaufzeit so stark von der kleinen Differenz zwischen der Exzentrizität und Eins abhängt. Selbst eine an sich kleine Änderung dieser Differenz kann die Umlaufzeit gewaltig verändern. Es war daher eine interessante Aufgabe, diese Störungen angemessen in die Rechnung einzubeziehen, da sich sonst überhaupt nicht beurteilen ließ, innerhalb welcher Grenzen man die Umlaufzeit ansetzen durfte. Diesem Zweck dienen die beiden folgenden Abteilungen. In der \emph{zweiten Abteilung} entwickelt der Verfasser nämlich die allgemeine Methode zur Berechnung der Störungen des Kometen. Bekanntlich behandelt man dabei am zweckmäßigsten die Bahn des Kometen als veränderliche Ellipse, berechnet die täglichen Änderungen ihrer einzelnen Bestimmungsgrößen durch die störenden Kräfte numerisch und bestimmt deren Gesamtwirkung durch mechanische Quadraturen. Die Formeln für die augenblickliche Änderung der Elemente einer elliptischen Bahn durch störende Kräfte sind zwar schon von mehreren Geometern hergeleitet worden. Dennoch wird man die neue Herleitung, die \textsc{Bessel} in dieser Abteilung mit großer analytischer Eleganz gibt, umso lieber lesen, als bei einer Ellipse von so großer Exzentrizität zum Teil eine Abänderung nötig war. Statt der Epoche der mittleren Länge oder Anomalie wurde nämlich die Zeit des Durchgangs durch das Perihel gewählt. Der sich leicht ergebende \SourceLeaf{537}Ausdruck für die augenblickliche Störung dieser Durchgangszeit ließ sich wegen des genannten Umstands nicht gut zur Rechnung verwenden und musste erst eigens umgeformt werden.

In der \emph{dritten Abteilung} wendet der Verfasser diese Methode schließlich auf den Kometen von 1807 an, indem er zunächst die Summe der störenden Kräfte für sieben gleich weit auseinanderliegende Zeitpunkte vom 22. September 1807 bis zum 20. März 1808 berechnet. Er sagt nicht ausdrücklich, ob er alle Planeten oder wie viele von ihnen er dabei berücksichtigt hat. Der Rezensent hätte den Beitrag jedes einzelnen Planeten gern gesondert angegeben gefunden, da ein Überblick über dieses Verhältnis nicht uninteressant gewesen wäre. Darauf berechnet er für jene sieben Zeitpunkte den Betrag der täglichen Änderung jedes der sechs Elemente. Er betrachtete nun das zuletzt gefundene System von Elementen als für den 22. September 1807 gültig und berechnete, nachdem er ihre augenblicklichen Änderungen mechanisch integriert hatte, ihre Werte für sechs verschiedene Zeitpunkte vom 28. September 1807 bis zum 23. März 1808. Für diese Zeitpunkte hatte er zugleich die geozentrischen Orte jeweils aus allen benachbarten beobachteten Orten mit größter Sorgfalt bestimmt. Der Vergleich dieser Orte mit der Rechnung nach jenen veränderlichen Elementen ergab zusammen mit den numerisch hergeleiteten Differentialbeziehungen zwischen den einzelnen Elementen und den berechneten geozentrischen Längen und Breiten 12 lineare Gleichungen für die noch zu bestimmenden Korrekturen der Elemente. Daraus wurden die Werte dieser Korrekturen unter gebührender Berücksichtigung des relativen Gewichts der einzelnen Positionen nach der Methode der kleinsten Quadrate abgeleitet. So ergaben sich schließlich die endgültigen Elemente für den 22. September, von denen wir hier nur die große Halbachse $= 143{,}195$ und die Umlaufzeit $= 1713\tfrac{1}{2}$ Jahre anführen. Diese Umlaufzeit wird jedoch durch die fortwirkenden Störungen ständig verändert. Selbst wenn dieses Ergebnis im Übrigen vollkommen zuverlässig wäre, ließe sich der Zeitpunkt der tatsächlichen Wiederkehr daher erst nach einer endlos umfangreichen Rechnung angeben. Aus einer überschlägigen Berechnung der von Jupiter verursachten Störungen in den Jahren 1808..1815, gegenüber denen die Störungen durch die anderen Planeten unmerklich werden, findet \textsc{Bessel} bereits eine Verkürzung der Umlaufzeit um 170 Jahre.

Zum Schluss untersucht der Verfasser noch, welchen Grad an Genauigkeit man diesen Ergebnissen zuschreiben darf. Nimmt man für Länge und Breite bei den ersten drei Normalorten am 28. September, 22. Oktober und 11. November einen Fehler von $5^{\prime\prime}$ an, bei den Orten vom 8. Dezember und 21. Februar einen doppelt so großen und beim Ort vom 23. März einen viermal so großen, so könnte sich die Umlaufzeit bei der ungünstigsten Kombination dieser Fehler auf 2157 Jahre erhöhen oder auf 1404 Jahre verringern. Eine solche Kombination ist zwar möglich, aber höchst unwahrscheinlich. Da \textsc{Bessel} so zahlreiche Beobachtungen mit solcher Sorgfalt zur Bestimmung der Normalorte verwendet hat, ist auch kaum zu befürchten, dass darin noch größere Fehler als die eben angenommenen zurückgeblieben sind. Man darf also wohl hoffen, dass die vorhin bestimmte Umlaufzeit auf hundert Jahre genau ist und der Komet ungefähr im vierunddreißigsten Jahrhundert unserer Zeitrechnung wiederkehrt. Unsere späten Nachkommen werden sich dann dankbar an die Arbeit von \textsc{Bessel} erinnern.

Diese letzten Überlegungen führen zugleich auf einfache Weise zu der vollkommenen Überzeugung, dass der Komet \emph{gewiss} eine Ellipse und weder eine Parabel noch eine Hyperbel beschreibt. Um eine nichtelliptische Bahn für möglich zu halten, müsste man bei den Normalorten \emph{mindestens} siebenmal so große Fehler zulassen. Das kann man ohne Bedenken für schlechthin unmöglich erklären. So gehört also (bei der heutigen Vollkommenheit der \emph{praktischen Astronomie}) der Komet von 1807 zu den wenigen, von denen wir mit Gewissheit behaupten können, dass sie dereinst gewiss wiederkehren werden, wenn keine anderen als die uns bekannten Kräfte auf sie einwirken.
\clearpage
%
\pdfbookmark[1]{Gauß über Schulze und das Weltsystem}{de-schulze1811}
\fancyhead[L]{\small SCHULZE ÜBER DAS WELTSYSTEM.}
\SourceLeaf{538}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 21. S. 305..306. 23. Februar 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Darstellung des Weltsystems. Ein Leitfaden für den Astronomieunterricht an Schulen. Verfasst und mit den wichtigsten bibliografischen Anmerkungen und Nachweisen versehen, um das weitere selbstständige Studium der Astronomie zu erleichtern, von} G. L. \textsc{Schulze}, Prediger in Polenz und Ammelshayn bei Leipzig. Mit 4 Kupfertafeln. 1811. 390 Seiten im Oktavformat. Leipzig, Baumgärtner.

Auch wenn tiefere Kenntnisse der Astronomie ihrer Natur nach nur wenigen Eingeweihten vorbehalten sein können, enthält diese Wissenschaft doch eine solche Fülle höchst interessanter Wahrheiten, die jedem gebildeten Menschen zugänglich sind, dass jeder darin sein ganzes Leben lang eine Quelle vielfältiger Freuden und erhebender Einsichten finden kann. Wer früh Gelegenheit hatte, sich den Weg dorthin zeigen zu lassen, muss das stets dankbar anerkennen. Ein sinnvoll gestalteter Astronomieunterricht für Jugendliche ist daher in dieser Hinsicht sehr wertvoll. Es besteht kein Zweifel, dass sich bei einer stärkeren Verbreitung dieses Unterrichts, als sie bisher bei uns üblich war, sogar manches Talent wecken und zur späteren Weiterbildung anregen ließe. Das vorliegende Lehrbuch ist unseres Erachtens für diesen Zweck sehr gut aufgebaut. Es findet einen glücklichen Mittelweg zwischen den beiden Klippen, an denen man sonst so leicht scheitert, der abschreckenden Trockenheit übermäßiger Abstraktion und der seichten Oberflächlichkeit, die nur Halbwissen fördert und das eigene Denken daran hindert, sich aufzuschwingen. Besonderes Lob verdienen die Hinweise auf die besten astronomischen Schriften zu jedem behandelten Thema. Dort kann jeder, der mehr erfahren möchte, seine Wissbegier stillen. Der Zweck unserer Zeitschrift erlaubt es nicht, bei einem Werk dieser Art weiter ins Einzelne zu gehen. Aber wir müssen gestehen, dass es für uns eine Freude war, bei einem Mann, dessen berufliche Aufgaben ganz anderer Art sind, so gründliche Kenntnisse der Astronomie und eine so große Vertrautheit mit den besten astronomischen Schriften anzutreffen.
\clearpage
%
\pdfbookmark[1]{Gauß über Seyffer und die Länge von München}{de-seyffer1811}
\fancyhead[L]{\small SEYFFER ÜBER DIE GEOGRAFISCHE LÄNGE.}
\hypertarget{native-538Seyffer}{}\label{native-538Seyffer}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 78. S. 773..775. 18. Mai 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Über die geografische Länge der königlichen Sternwarte in München, erstmals bestimmt aus siebenunddreißig beobachteten und rechnerisch ausgewerteten Sonnenfinsternissen, von} \textsc{Carl Felix Seyffer}. 1810. 104 Seiten im Quartformat. München.

Herr \textsc{Seyffer} leitet in dieser Abhandlung, die aus den Denkschriften der königlichen Bayerischen Akademie der Wissenschaften gesondert abgedruckt wurde, die Länge von München her. Der Titel lässt auf 37 Sonnenfinsternisse schließen. Tatsächlich vergleicht Seyffer die in München gemachte Beobachtung einer einzigen Sonnenfinsternis (vom 16. Juni 1806) mit 36 Beobachtungen an anderen Orten. Verglichen wurden die Orte \emph{Rom} (zwei Beobachtungen), \emph{Padua, Mailand, Madrid, Aranjues, Pampelona, Rinderhook, Fort Orange} (beide in den Vereinigten Staaten von Nordamerika), \emph{Amsterdam, Utrecht,} \SourceLeaf{539}\emph{Zürich, Ochsenhausen, Leipzig, Breslau, Ofen, Cracau, Erlau} (in Ungarn), \emph{Schweidnitz, Hamburg, Luck} (in Polen), \emph{Bourg en Bresse}, die Insel \emph{Leon} (bei Cadiz), \emph{Montauban, Toulouse, Paris, Prag, Lilienthal, Reikevich} (auf Island), \emph{Göttingen, Neapel, Brünn. Berlin, Regensburg, Cremsmünster.} Soweit es allein um die Bestimmung der Länge von München ging, wäre es freilich nicht nötig gewesen, so viele Orte in die Rechnung einzubeziehen. Als Beitrag zur Bestimmung der Längen dieser Orte selbst ist diese Arbeit jedoch wertvoll. Herr \textsc{Seyffer} hat alle Rechnungen in sämtlichen Einzelheiten abdrucken lassen.

Nachdem Herr \textsc{Seyffer} anhand der vollständigen Beobachtungen die Korrekturen der Mondbreite, der Horizontalparallaxe und der Summe der Halbmesser untersucht hat, findet er für die Länge von München als Mittelwert aus 15 Vergleichen $37^{\mathrm m}5^{\mathrm s}6$ östlich von Paris. Im neuesten Band der Connoissance des tems wird München unter den Orten aufgeführt, deren Längen Herr \textsc{Burckhardt} erneut untersucht hat. Dort ist die Länge mit $37^{\mathrm m}0^{\mathrm s}$ angesetzt.
\clearpage
%
\pdfbookmark[1]{Gauß über Nouets astronomische Beobachtungen in Ägypten}{de-nouet1811}
\fancyhead[L]{\small NOUETS BEOBACHTUNGEN IN ÄGYPTEN.}
\hypertarget{native-539Nouet}{}\label{native-539Nouet}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 79. S. 780..781. 18. Mai 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Beschreibung Ägyptens. Erster Band, gedruckt in Paris bei der Kaiserlichen Druckerei} 1809. \raisebox{-0.3ex}{,}\emph{Erste Abhandlung. Astronomische Beobachtungen in Ägypten in den Jahren} VI. VII \emph{und} VIII (1798. 1799. 1800) \emph{von} M. \textsc{Nouet} \emph{Astronom der Kommission für Wissenschaften und Künste Ägyptens.}

\textsc{Nouet} verwendete einen Multiplikationskreis von 25 Zentimetern Durchmesser mit Dezimaleinteilung (weiter unten wird auch ein Quadrant mit 35 Zentimetern Radius erwähnt), eine Seeuhr von \textsc{Louis Berthoud} und ein achromatisches Fernrohr von \textsc{Dollond} mit 63 Millimetern Öffnung. In Kairo erhielt er von \textsc{Beauchamp}, den er dort traf, noch einen zweiten Chronometer. Die Beobachtungen ergaben die Breiten und Längen von 36 verschiedenen Punkten. Der Platz und der Zweck unserer Zeitschrift erlauben es nicht, näher auf die Einzelheiten einzugehen. Wir begnügen uns damit, nur einiges daraus hervorzuheben. Die südlichsten Punkte sind die Insel \emph{Philä} oberhalb der Katarakte des Nils auf $24^{\circ}\,1^{\prime}\,34^{\prime\prime}$ Breite und \emph{Syene} auf $24^{\circ}\,5^{\prime}\,23^{\prime\prime}$ Breite. Von diesem letzten Ort kennt man die Sage, dass zur Zeit der Sommersonnenwende ein Brunnen bis auf den Grund erleuchtet worden sei. \textsc{Nouet} berechnet nach \textsc{Laplace}s Formel, wann die Schiefe der Ekliptik jener Breite gleich war, und setzt diesen Zeitpunkt 3430 Jahre vor unserer Zeitrechnung an. Deshalb glaubt er, die Sage so weit zurückdatieren zu müssen. Dieser Schluss scheint jedoch nicht hinreichend begründet, da ein solches Phänomen auch dann noch eintreten konnte, wenn der \emph{Mittelpunkt} der Sonne in geringem Abstand südlich am Zenit vorbeiging. Die Längen wurden größtenteils chronometrisch bestimmt. \textsc{Nouet} hatte aber auch Gelegenheit, vier Bedeckungen zu beobachten. Er beobachtete die Bedeckung der Venus am 13. Dezember 1798 in Ssalehhiyeh, die Bedeckung von $\delta$ im Skorpion am 21. April 1799 in Kairo, die Bedeckung der Venus am 23. November 1799 am selben Ort und die Bedeckung von $\alpha$ im Skorpion am 28. Juli 1800 in Alexandria. Außerdem beobachtete er in Kairo eine beträchtliche Anzahl von Verfinsterungen der Jupitermonde. Die Abweichung der Magnetnadel in Alexandria im Mittel aus 26 Beobachtungen, deren Datum jedoch nicht angegeben ist. ergab $13^{\circ}\,6^{\prime}$ N.\,W., und die Neigung im Mittel aus 12 Beobachtungen $47^{\circ}\,30^{\prime}$ nördlich.
\clearpage
%
\pdfbookmark[1]{Gauß über Pasquichs Epitome}{de-pasquich1811}
\fancyhead[L]{\small PASQUICH ÜBER SPHÄRISCHE ASTRONOMIE.}
\SourceLeaf{540}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 144. S. 1433..1436. 9. September 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\rightskip=0pt plus 1em \emph{Abriss der Grundlagen der sphärischen und rechnenden Astronomie von} \textsc{Joannes Pasquich}, Direktor der Sternwarte der Königlich Ungarischen Universität. \emph{Erster Teil. {\addfontfeatures{LetterSpace=10}Theoretische} Grundlagen der sphärischen und rechnenden Astronomie. Zweiter Teil, {\addfontfeatures{LetterSpace=10}praktische} Grundlagen der sphärischen und rechnenden Astronomie.} 1811. 160 und 166 Seiten in Quart. Wien, Schaumann u. Comp.\par}

Der Verfasser erklärt in der Vorrede, dass die Schrift aus astronomischen Vorlesungen an der Universität in Ofen entstanden sei. Sie richte sich allein an Anfänger ohne Vorkenntnisse und nicht an geübte Astronomen. Sie solle ihnen weniger eine vollständige Anleitung zu allen vielfältigen astronomischen Verfahren geben, als vielmehr ihr Interesse am Studium dieser dort bisher allzu sehr vernachlässigten Wissenschaft wecken und sie dazu ermuntern, damit sie später weiterführenden Unterricht erhalten können. Damit sei die sonst auffallende Dürftigkeit des Buches zu entschuldigen. Es ehrt den Verfasser, dass er dieses Ziel nicht durch ein oberflächliches Abschöpfen unterhaltsamer Ergebnisse zu erreichen sucht (was das ernsthafte Studium nicht fördert), sondern von einer gründlichen Vorbereitung in den Grundlagen ausgeht. Der erste, theoretische Teil behandelt in fünf Abschnitten die folgenden Themen. Der \emph{erste} Abschnitt trägt den Titel „Grundbegriff und Grundgesetze der täglichen Bewegung der Gestirne und der jährlichen Bewegung der Sonne“. Er gliedert sich in vier Kapitel. Sie erläutern die Grundbegriffe der Sphäre und der auf ihr gezogenen Kreise sowie die trigonometrischen Formeln, mit denen sich die Lage der Gestirne gegenüber diesen Kreisen bestimmen lässt. Der \emph{zweite} Abschnitt gliedert sich ebenfalls in vier Kapitel. Er behandelt die verschiedenen Arten von Zeit und den damit verbundenen Gebrauch der Rektaszensionen sowie die Unterschiede der Meridiane. Angesichts der Gründlichkeit, die sonst überall in der Darstellung herrscht, könnte man sich doch wünschen, dass hier der eine oder andere Punkt etwas vertieft worden wäre. So ist etwa der Begriff der mittleren Sonnenzeit als \emph{Zeitdauer} ganz klar, doch der Begriff der mittleren Sonnenzeit als \emph{Zeitpunkt} bleibt unscharf. Man sieht nicht, von wo aus man die mittlere und die wahre Bewegung der Sonne gleichzeitig beginnen lassen soll. Der \emph{dritte} Abschnitt handelt in drei Kapiteln von den Beziehungen zwischen der Bewegung der Sonne in der Ekliptik und ihren Rektaszensionen, Deklinationen und Positionswinkeln sowie von den Höhen, Stundenwinkeln und Azimuten der Gestirne. Der \emph{vierte} Abschnitt behandelt in vier Kapiteln die Gestalt und Größe der Erde, die Parallaxe und die astronomische Lichtbrechung. Im \emph{fünften} Abschnitt vermittelt der Verfasser in fünf Kapiteln die Grundlagen der elliptischen Bewegung der Planeten und der davon abhängigen Erscheinungen sowie die Wirkungen der Präzession, Nutation und Aberration. Damit endet der theoretische Teil. Aus dieser Inhaltsübersicht sieht man, dass es dem Verfasser mehr darum ging, eine Sammlung brauchbarer Rechenformeln bereitzustellen, als die Darstellung so zu ordnen, dass man ohne mündliche Nachhilfe zu einer lehrreichen und befriedigenden Einsicht darin gelangen könnte, wie die Wahrheiten der Astronomie gefunden wurden oder gefunden werden könnten. Dieser Nachhilfe muss also vieles überlassen bleiben.

Der \emph{zweite Teil} des Werks ist keineswegs als vollständiges Handbuch der rechnenden Astronomie anzusehen. Er beschränkt sich auf die praktischen Anleitungen, die ein beobachtender Astronom wohl am häufigsten braucht. Er enthält drei Abschnitte. Der \emph{erste} erläutert für die Praxis, wie astronomische Tafeln im Allgemeinen und Sonnentafeln im Besonderen aufgebaut sind, wie man astronomische\SourceLeaf{541} Ephemeriden und Fixsternverzeichnisse gebraucht und wie man Nutation und Aberration berechnet. Der \emph{zweite} Abschnitt lehrt den Vergleich der verschiedenen astronomischen Zeiten miteinander und die Zeitbestimmung aus beobachteten Kulminationen und korrespondierenden Höhen. Der \emph{dritte} Abschnitt zeigt vor allem, wie sich beobachtete Zirkummeridianhöhen zur Breitenbestimmung verwenden lassen, und beschreibt, wie die Stellungen der Himmelskörper aus den Beobachtungen abzuleiten sind.

Zum oben genannten Werk gehört noch ein Anhang zu Joannes Pasquichs Abriss der praktischen Grundlagen der sphärischen und rechnenden Astronomie mit Hilfstafeln. Wien bei Schaumburg et Soc. 1811. 42 Seiten in Quart. Es sind dies die abgekürzten Sonnentafeln von \textsc{Delambre}, die allgemeine Tafel für die Mittagskorrektur in der üblichen Anordnung, eine Hilfstafel zur Reduktion der außerhalb des Meridians gemessenen Zenitdistanzen, eine weitere Hilfstafel zur Reduktion der Zenitdistanzen des Polarsterns, eine Tafel zur Bestimmung der Präzession in Rektaszension und Deklination, Tafeln für Refraktion, Aberration und Nutation und der neueste Katalog von \textsc{Piazzi} mit 121 Fundamentalsternen. Der Rezensent hätte sich gewünscht, dass einigen dieser Tafeln, deren Anordnung für sich genommen nicht verständlich ist (etwa den Tafeln zur Reduktion der Zenitdistanzen), eine Erklärung beigefügt wäre, da manche die Tafeln vielleicht ohne den Abriss erwerben möchten.
\clearpage
%
\pdfbookmark[1]{Gauß über Klüber und die Mannheimer Sternwarte}{de-klueber1811}
\fancyhead[L]{\small KLÜBER ÜBER DIE STERNWARTE ZU MANNHEIM.}
\hypertarget{native-541-lower}{}\label{native-541-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 192 und 193. S. 1913..1916. 2. Dezember 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Die Sternwarte zu Mannheim, beschrieben von ihrem Kurator, dem Staats- und Kabinettsrat} \textsc{Klüber}. Mit einer Abbildung der Sternwarte im Steindruck. 1811. 62 Seiten in Kleinfolio. In Kommission bei \textsc{Gottlieb Braun}. Mannheim und Heidelberg.

{\rightskip=0pt plus 1em
Die Mannheimer Sternwarte ist gegenwärtig unstreitig von allen Sternwarten in Deutschland am reichsten mit Instrumenten ausgestattet. Jeder, dem die Astronomie etwas bedeutet, nimmt lebhaften und herzlichen Anteil an ihr. Ein ausführlicher Bericht über ihre Entstehung, ihre Entwicklung und ihren gegenwärtigen Zustand kann daher nur willkommen sein. Doppelt erfreulich ist der Bericht aus der Feder ihres Kurators, dem der Ruf und das Wohl des Instituts so sehr am Herzen liegen und der dies durch sein Handeln bereits so deutlich gezeigt hat.\par}

Das Fundament für das durchweg massive Gebäude wurde 1772 unter dem Kurfürsten von der Pfalz, \textsc{Carl Theodor}, nach dem Plan des bekannten Astonomen P. \textsc{Mayer} gelegt. Um den Bau vollkommen dauerhaft und schön auszuführen, scheute man keine Kosten. Sie beliefen sich auf über 70000 Gulden. Das wird niemanden wundern, wenn man die beträchtliche Höhe von 111 Fuß bedenkt. Sie galt damals als notwendig, muss aber bei der heutigen Art zu beobachten als wesentlicher Fehler der Anlage gelten, da sie das Beobachten ebenso erschwert, wie sie seine Zuverlässigkeit beeinträchtigt. Die Sternwarte wurde mit Instrumenten der besten englischen Instrumentenbauer ausgestattet. Ein hervorragender achtfüßiger Mauerquadrant von \textsc{Bird} wurde schon 1775 aufgestellt. Im Jahr 1778 erhielt die Sternwarte einen zwölffüßigen Zenitsektor von \textsc{Sisson} und einen Regulator von \textsc{Arnold}. Später lieferte \textsc{Ramsden} das sechsfüßige Meridianfernrohr (für $145\tfrac{1}{2}$ Guineen). Ein dreifüßiger Multiplikationskreis von \textsc{Reichenbach} in München wurde erwartet und ist privaten Nachrichten zufolge inzwischen tatsächlich eingetroffen. Der erste Astronom, \textsc{Christian Mayer}, starb 1783 (sein durch Spezialtafeln für Aberration und Nutation bekannter\SourceLeaf{542} Gehilfe, \textsc{Joh. Metzger}, starb 1780). Von 1784 bis 1786 leitete \textsc{Carl König} die Sternwarte, in den Jahren 1786 und 1787 \textsc{Joh. Nepomuk Fischer}. Dessen vorgesehener Nachfolger, \textsc{Peter Ungeschick}, starb vor Antritt der Stelle. Seit 1788 ist schließlich \textsc{Roger Barry} Astronom an der Sternwarte (eine Zeit lang gemeinsam mit \textsc{Henry}). Der Krieg war für die Arbeiten sehr ungünstig. Ende des Jahres 1794 mussten alle Instrumente abgenommen und in Kisten verpackt werden, in denen sie 6 Jahre blieben Mehrmals wurde die Sternwarte beim Bombardement Mannheims sogar von Haubitzen getroffen, ohne jedoch wesentlich beschädigt zu werden. Der Astronom war persönlichen Misshandlungen und Verfolgungen ausgesetzt, denen er sich nur durch Flucht entziehen konnte. Nach dem Frieden von Lunéville, als Mannheim an das Haus Baden fiel, wurden zwar mehrere wissenschaftliche Sammlungen und Kunstsammlungen von Mannheim nach München gebracht, doch blieben die kostbaren astronomischen Instrumente Mannheim erhalten und wurden 1801 wieder aufgestellt. Erst später wurden die nötigsten Mittel für den Unterhalt der Sternwarte und die Besoldung des Astronomen bereitgestellt.

Im Jahr 1808 wurde die Sternwarte der unmittelbaren Fürsorge des Staatsrats \textsc{Klüber} anvertraut, der alles tat, um ihr wieder aufzuhelfen. Die nötigen Mittel für den Unterhalt, die Verschönerung und die Möblierung des Gebäudes wurden bewilligt, damit es auch gelegentlich auswärtige Astronomen beherbergen konnte. Bewilligt wurden ferner Mittel für Beleuchtung, Heizung, Korrespondenz, eine Bibliothek und andere kleinere Bedürfnisse. Auf der Nordseite wurde ein schöner Obelisk für die Mire méridienne aufgestellt, und ein zweiter wird gegenwärtig auf der Südseite errichtet. Die Regierung hat die Mittel für den Druck des großen Sternkatalogs angewiesen, an dem \textsc{Barry} seit vielen Jahren arbeitet. Ein Multiplikationskreis von \textsc{Reichenbach} wurde, wie oben erwähnt, erst kürzlich angeschafft. Der Astronom selbst erhielt eine beträchtliche Gehaltserhöhung und zugleich einen bezahlten Aufwärter. Gegenwärtig wird auch ein Assistent für den Astronomen in Betracht gezogen.

Die badische Regierung und der verdiente Kurator der Sternwarte verdienen gewiss den Dank aller Freunde dieser Wissenschaft für die großzügige Unterstützung einer schönen Einrichtung, die der praktischen Astronomie gewidmet ist. Von ihrer tatkräftigen und kundigen Nutzung darf man zu Recht reiche Früchte erwarten.

Der übrige Teil der vorliegenden Schrift gibt einen Überblick über die bisherigen Ortsbestimmungen der Sternwarte, deren Länge von Paris auf $24^{\mathrm m}31^{\mathrm s}8$ und deren Breite auf $49^{\circ}\,29^{\prime}\,16^{\prime\prime}$ festgesetzt wird. Er enthält außerdem ein Verzeichnis aller vorhandenen Instrumente, biografische Nachrichten über die bisherigen Astronomen der Sternwarte und ein vollständiges Verzeichnis ihrer Schriften.
\clearpage
%
\pdfbookmark[1]{Gauß über die Connoissance des tems für 1812}{de-connoissance1812}
\clearpage
\fancyhead[L]{\small CONNOISSANCE DES TEMS.}
\hypertarget{native-542-lower}{}\label{native-542-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 199. S. 1978..1987. 14. Dezember 1811.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour l'an} 1812, \emph{publiée par le bureau des longitudes. Juillet} 181c. Paris bei \textsc{Courcier}. 415 Seiten in Großoktav.

Die Tafel der Längen und Breiten der wichtigsten Orte der Erde ist in diesem Jahrgang erheblich verbessert worden. Vor allem aus \textsc{Monteiro}s Ephemeriden von Coimbra und aus \textsc{Oltmanns}' Untersuchungen zur Geografie des Neuen Kontinents sind über hundert neue Einträge hinzugekommen, sodass es jetzt insgesamt nahezu 1500 sind. Herr \textsc{Burckhardt} hat auch die Längen von 50 Sternwarten oder anderen durch astronomische Beobachtungen bemerkenswer\SourceLeaf{543}ten Orten in Europa erneut sorgfältig untersucht. Ob die Worte il a comparé et calculé de nouveau \emph{toutes} les observations tant anciennes que modernes ganz wörtlich zu verstehen sind, lassen wir offen. Auf jeden Fall wäre es wünschenswert, dass Herr \textsc{Burckhardt} die Einzelheiten dieser nützlichen Arbeit ausführlicher bekannt gäbe. \textsc{Bouvard}s Beobachtungen an der kaiserlichen Sternwarte im Jahr 1809 machen diesmal beinahe die Hälfte der \emph{Additions} aus. Man weiß, wie wertvoll die Beobachtungen von Sonne, Mond, Planeten und Sternen sind. Wir haben in diesem Jahrgang mit Freude eine Reihe beobachteter Durchgänge des Polarsterns durch den Meridian bemerkt. Schade nur, dass es sich stets um untere Kulminationen handelt. Damit entfällt freilich der vielfältige Nutzen, den zahlreiche Beobachtungen des Polarsterns \emph{in beiden Kulminationen zusammengenommen} bieten können. Für Ceres und Pallas finden sich um die Zeit ihrer Opposition recht viele Beobachtungen. Ebenso finden sich zahlreiche Verfinsterungen von Jupitermonden, aber nur drei unvollständig beobachtete Sternbedeckungen, nämlich der Austritt von $\gamma$ Scorpii am 28. Mai um $12^{\mathrm u}\,3^{\mathrm m}\,53^{\mathrm s}$ mittlerer Zeit, der Austritt von $2\delta$ Tauri am 28. Sept. um $9^{\mathrm u}\,43^{\mathrm m}\,0^{\mathrm s}$ und der Eintritt von $1\delta$ Tauri am 25. Okt. um $18^{\mathrm u}\,17^{\mathrm m}\,15^{\mathrm s}2$. --- Ein einfaches Verfahren, die Positionen des Mondes näherungsweise zu berechnen, von J. C. \textsc{Burckhardt}. Herr B. verwendet dazu die bekannte chaldäische Periode von 18 Jahren oder 223 Lunationen, nach deren Ablauf die Argumente der Mondungleichheiten wieder nahezu ihre früheren Werte annehmen. Er berechnet die Änderungen der Länge und Breite, von denen die beträchtlichsten in fünf Tafeln zusammengestellt sind. Aus einer Ephemeride der Mondbewegung für ein gegebenes Jahr lässt sich so mit sehr wenig Mühe und recht guter Genauigkeit eine ähnliche Ephemeride für ein um eine Periode späteres Jahr berechnen. Wir hätten uns gewünscht, dass Herr \textsc{Burckhardt} auch die Änderung der Horizontalparallaxen auf ähnliche Weise behandelt hätte. --- Über ein neues Verfahren zur Verbesserung der Pendeluhren, von demselben. Um Rost an den Zapfen der Räder zu verhindern, schlägt Herr \textsc{Burckhardt} vor, sie im Feuer zu vergolden und anschließend erneut zu härten. Ob man dabei etwas gewinnt, wird sich am besten zeigen, wenn der Vorschlag tatsächlich ausgeführt wird. --- Tafeln für die Aberration, Nutation und Präzession der 36 Fundamentalsterne von \textsc{Maskelyne}, von demselben. Die Solarnutation ist mit der Aberration zusammengefasst. --- Über die Absenkung des Quecksilbers in Barometerröhren infolge der Kapillarität, von \textsc{Laplace}. Nach \textsc{Laplace}s Theorie bewirkt die Kapillarwirkung des Glases weder die konvexe Oberfläche des Quecksilbers noch die damit verbundene Absenkung in der Röhre. Beides geht auf die Kapillarwirkung einer äußerst dünnen Feuchtigkeitsschicht zurück, die auch bei sorgfältigem Auskochen des Quecksilbers noch an der Glasfläche zurückbleibt. Von der Gestalt der Oberfläche hängt die Beziehung zwischen der Weite der Röhre und der Absenkung des Quecksilbers ab. \textsc{Laplace} hat diese Gestalt durch eine mühsame, auf mechanischer Quadratur beruhende Integration der im Supplement zu Mécanique céleste aufgestellten Grundgleichung bestimmt (unserer Meinung nach hätte es die Rechnung vielleicht noch etwas erleichtert, die Reihenentwicklung etwas weiter zu führen). So hat er für den praktischen Gebrauch eine Tafel berechnet, die hier mitgeteilt wird. Wir hätten uns gewünscht, dass auch die Höhe des konvexen Teils des Quecksilbers, die sich aus dieser Rechnung ergibt, mit angegeben worden wäre. --- Über die (im Septemberheft 1808 der Monatl. Correspondenz) vom \textsc{Gauss} angegebene Lösung einer Aufgabe der sphärischen Astronomie, von \textsc{Delambre}. Aus drei gleichen Höhen bekannter Sterne werden dabei zugleich die Polhöhe des Ortes, der Uhrstand und der Fehler des Instruments bestimmt. Die Behandlung der Aufgabe, die Herr \textsc{Delambre} hier vorlegt, entspricht im \emph{Wesentlichen} der von \textsc{Gauss}, hat aber unserer Meinung nach an Einfachheit und Eleganz verloren. Herr \textsc{Delambre} hat das ganze Beispiel einer Beobachtung, an dem \textsc{Gauss} damals die Rechnung erläuterte, erneut in großer Ausführlichkeit durchgerechnet. Dem von \textsc{Gauss} gefundenen Ergebnis über den Einfluss der Beobachtungsfehler auf die Genauigkeit der Breitenbestimmung \SourceLeaf{544} \[ \mathrm{d}\varphi = 3{,}8077\Delta - 0{,}2884\Delta^{\prime} + 3{,}5193\Delta^{\prime\prime} \] fügt er die Bemerkung bei, Cette dernière formule prouve que dans la pratique la méthode n'aurait qu'une exactitude assez bornée. Dieses unpassende Urteil lässt sich nur dadurch erklären, dass er, kaum begreiflich, übersehen hat, dass $\Delta$, $\Delta^{\prime}$, $\Delta^{\prime\prime}$ in Zeitsekunden und $\mathrm{d}\varphi$ in Bogensekunden ausgedrückt sind. Ebenso zeigt der Zusatz, dans une nuit, où l'on pourroit observer trois étoiles à la même hauteur, on verroit très probablement passer au méridien quelque étoile connue qui donneroit la latitude avec moins de peine et plus de précision, et l'heure de la pendule par une simple hauteur, dass Herr \textsc{Delambre} abermals vergessen hat, dass diese Methode für alle Fälle bestimmt ist, in denen man sich bei den absoluten Höhen auf sein Instrument nicht verlassen kann. Was die \emph{Genauigkeit} angeht, ist die Bemerkung völlig unbegründet. --- Es folgen noch einige Ausführungen zu der bekannten, in der Praxis aber so gut wie völlig unbrauchbaren Aufgabe, aus drei Höhen eines einzigen Sterns zugleich seine Deklinationen, seinen Stundenwinkel und die Polhöhe zu bestimmen. Herr \textsc{Delambre} kommt daraufhin noch einmal auf die kleine Abhandlung von \textsc{Gauss} zurück, in der die Beobachtung zweier Höhen zweier bekannter Sterne zur Bestimmung von Zeit und Breite vorgeschlagen worden war und die er im vorhergehenden Band der Connaissance des tems besprochen hatte. In dem, was er darüber und über den Vorzug der Synthese vor der Analyse sagt, sehen wir einen weiteren Beleg für das Urteil, das wir bei der Besprechung jenes Bandes der Connoissance des tems ausgesprochen haben. Herr \textsc{Delambre} hat den Zweck jener Schrift völlig falsch aufgefasst. Dieser in der Schrift selbst ganz klar ausgesprochene Zweck war, eine \emph{Kombination} von Beobachtungen zur Bestimmung der Polhöhe zu empfehlen. Sie ist dazu unter manchen Umständen sehr brauchbar und war, soweit der Verfasser damals wusste und bis heute weiß, dafür in dieser Allgemeinheit noch nicht vorgeschlagen worden. Deshalb nannte er sie eine \emph{neue} Methode. Die \emph{Berechnung} aus solchen Beobachtungen beruht, wie \textsc{Gauss} damals ebenfalls zeigte, auf einem Problem, dessen geometrische Lösung seit \textsc{Tycho}s Zeiten bekannt ist. Nachdem der Verfasser diese mit wenigen Worten vollständig skizziert hatte, verwendete er noch zwei Seiten darauf zu zeigen, dass dieselbe Lösung auch auf rein analytischem Weg kurz und elegant gefunden werden kann. Das tat er nur, weil er glaubte, dass Freunde der Analysis an einer solchen Entwicklung, die sich gerade nicht von selbst ergibt und einiges Geschick erfordert, Gefallen finden könnten. Er hätte sich nicht träumen lassen, dass jemand dies so auslegen könnte, als solle damit jede geometrische Behandlung verdrängt werden, deren Wert hinreichend bekannt und unbestritten ist. Die Bemerkungen von Herrn \textsc{Delambre} über die jeweiligen Vorzüge des analytischen und des geometrischen Verfahrens sind deshalb, obwohl sie meist völlig begründet sind, hier ganz fehl am Platz. --- Über die verschiedenen Verfahren, mit denen Astronomen Sonnenfinsternisse beobachtet haben, von \textsc{Delambre}. Hier wird eine bemerkenswerte Stelle aus \textsc{Appians} Astronomicum Caesareum, gedruckt 1540, angeführt, in der erstmals farbige Gläser für Sonnenbeobachtungen vorgeschlagen werden. Herr \textsc{Delambre} hält es allerdings aus triftigen Gründen für wahrscheinlich, dass \textsc{Appian} seinen Vorschlag selbst nicht umzusetzen versucht hat. --- Darauf folgt ein weitschweifiger, 50 Seiten füllender Auszug aus Gauss' \emph{Theoria motus corporum coelestium}. Herr \textsc{Delambre} hat den größten Teil der darin enthaltenen Formeln herausgeschrieben, meist ohne die Beweise, und die erläuternden Zahlenbeispiele erneut durchgerechnet, wenn auch mit geringerer Genauigkeit als im Werk selbst. Dies hat er mit gelegentlich eingestreuten Anmerkungen hier abdrucken lassen. So empfehlenswert es ist, solche Werke auf diese Weise zu studieren, so wenig scheinen solche Auszüge zum Abdruck geeignet. Wegen des beschränkten Raums können wir hier nur einige der Anmerkungen ansprechen. Die Methode, die Berechnung der geozentrischen Orte der Planeten mithilfe rechtwinkliger Koordinaten unmittelbar auf den Äquator zu beziehen, hat Herr \textsc{Delambre} auf \emph{ein} Beispiel angewandt. Dabei hat er den Vorzug dieses \SourceLeaf{545}Verfahrens gegenüber dem üblichen nicht recht erkennen können. Das widerspricht aber ganz dem Geist dieser Methode, die nur für Fälle bestimmt ist, in denen \emph{viele} geozentrische Orte berechnet werden sollen. Hätte Herr \textsc{Delambre} nach dieser Methode statt eines einzigen Planetenorts ein Dutzend berechnet, so hätte er dasselbe festgestellt wie schon so viele andere Rechner, dass man damit weniger als halb so viel Zeit und Mühe braucht wie mit dem üblichen Verfahren. Die vier Formeln der sphärischen Trigonometrie, die in der Theoria motus so oft verwendet werden, hat Herr \textsc{Delambre} auch selbst gefunden, ihren Vorzug gegenüber dem üblichen Verfahren aber nicht erkannt. Sollen zum Beispiel aus zwei Seiten und dem eingeschlossenen Winkel eines sphärischen Dreiecks alle übrigen Stücke bestimmt werden, so muss man nach den neuen Formeln an sechs verschiedenen Stellen der Sinustafeln insgesamt 12 Logarithmen nachschlagen. Damit erhält man zugleich eine Kontrolle der Rechnung und stets genaue, niemals mehrdeutige Ergebnisse. Beim üblichen, von Herrn \textsc{Delambre} bevorzugten Verfahren muss man hingegen, wenn man ebenfalls eine Kontrolle der Rechnung haben will, insgesamt 13 Logarithmen an 11 verschiedenen Stellen der Tafel nachschlagen. Man erhält dann die dritte Seite aus ihrem Sinus, und zwar, wenn sie nahe am rechten Winkel liegt, ungenau, ja vielleicht sogar mehrdeutig, obwohl sie im Problem selbst eindeutig bestimmt ist. Der Vorzug der neuen Formeln ist somit ganz entschieden und erheblich genug, wenn viele derartige Rechnungen auszuführen sind. Es ist daher verwunderlich, dass Herr \textsc{Delambre} ihn übersehen konnte. Einer Berichtigung bedarf die Aussage, die Herr \textsc{Delambre} auf S.\,357 über die zweite \textsc{Gauss}sche Lösung des Problems macht, aus zwei Abständen eines Planeten von der Sonne, dem eingeschlossenen Winkel und der dazwischenliegenden Zeit die Elemente zu bestimmen. Sie erfordere \emph{sehr lange} Entwicklungen, die der Verfasser nicht angegeben habe, und beruhe teilweise auf seinen eigenen, bisher nicht bekannt gemachten Theorien. Danach sollte man glauben, dass diese Lösung einer der wichtigsten Aufgaben des ganzen Werks so dargestellt ist, dass Leser ohne besondere Übung gar nicht damit zurechtkommen und selbst Kenner keinen ganz vollständigen Einblick in die Lösung gewinnen können. Beides trifft aber nicht zu. Der Rezensent weiß aus vielen Beispielen, dass selbst Anfänger nirgends Schwierigkeiten mit den kleinen, unbedeutenden Entwicklungen hatten, die man stets dem Leser überlassen muss, sofern man kein durch lästige Weitschweifigkeit ungenießbares Buch schreiben will. Mit den eigenen Theorien des Verfassers, deren Entwicklung er sich für eine andere Gelegenheit vorbehalten musste, weil sie hier nicht am Platz war, hängen bei dieser Lösung nur die Rechenvorteile zusammen, die er selbst zur Konstruktion der Hilfstafel genutzt hat und die hier keineswegs wesentlich sind. Für die Hauptgleichung in der großen Aufgabe, die Bahn aus drei geozentrischen Orten zu bestimmen, hatte \textsc{Gauss} die indirekte Lösung als besonders bequem empfohlen, zur Ausführung aber nichts weiter gesagt. Denn zum einen sind die anzuwendenden Kunstgriffe an sich hinreichend bekannt, zum anderen kann die in der Theoria angegebene Lösung des \textsc{Kepler}schen Problems gewissermaßen als Muster dienen. Die Art jedoch, wie Herr \textsc{Delambre} die numerische indirekte Lösung der Hauptgleichung in dem von ihm aufs Ausführlichste erneut durchgerechneten Beispiel angeht, ist mehr als dreimal so lang wie nötig, obwohl er selbst sie noch bequem genug findet. Mit zwei Versuchen kann man nämlich weiter kommen als Herr \textsc{Delambre} mit sieben. Das zeigt, dass es doch nicht unzweckmäßig wäre, wenn der Verfasser gelegentlich an geeigneter Stelle nochmals auf die kleinen Kunstgriffe aufmerksam machte, die bei der indirekten Lösung anzuwenden sind. --- Nach der langen Besprechung der Theoria, bei der sich Herr \textsc{Delambre} auf das erste Buch und den ersten Abschnitt des zweiten beschränkt hat, folgen noch neue Bemerkungen zur Parallaxenrechnung und zu den Formeln der Herren \textsc{Olbers} und \textsc{Littrow}, von \textsc{Delambre}. Darin erklärt er erneut, dass er Lösungen von Aufgaben, die darauf beruhen, die \SourceLeaf{546}Lage von Punkten im Raum auf drei rechtwinklige Koordinaten zu beziehen und die Entwicklungen rein analytisch durchzuführen, stets für weniger einfach hält als solche, die allein sphärische Trigonometrie verwenden. Das ist ein sehr einseitiges Urteil, dem wenige Mathematiker zustimmen werden. Eine Formel, in der die Längenparallaxe durch eine Reihe nach den Sinus der Vielfachen des Abstands des Mondes vom Nonagesimus dargestellt wird, hatte \textsc{Olbers} Herrn \textsc{Rohde} zugeschrieben. Herr \textsc{Delambre} beansprucht sie hier als seine eigene Erfindung, die er schon in der Connoissance des tems für 1793 bekannt gemacht habe. Eigentlich gebührt sie jedoch \textsc{Lagrange}, der sie bereits in etwas allgemeinerer Form in den Nouveaux Mémoires de l'académie de Berlin, 1776, S. 231, bekannt gemacht hatte. --- Ein Verfahren, mit dem sich eine Uhr zur Anzeige von Sternzeit und mittlerer Zeit verwenden lässt, von \textsc{Burckhardt}, beruht auf dem angenäherten Verhältnis beider Zeiten, 51.79 zu 49.82, das in einem ganzen Jahr nur um 4 Sekunden abweicht. Von \emph{demselben}, über den zweiten Kometen von 1737, nach Beobachtungen in China, die in der Monatl. Corresp. bekannt gemacht worden sind. --- Die meteorologischen Beobachtungen an der Pariser kaiserlichen Sternwarte im Jahr 1808 und das Verzeichnis der Mitglieder des Längenbüros bilden wie gewöhnlich den Schluss des Bandes.
\clearpage
%
\pdfbookmark[1]{Gauß über d’Aguila}{de-aguila1812}
\clearpage
\fancyhead[L]{\small D'AGUILA.}
\hypertarget{native-546-middle}{}\label{native-546-middle}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 102. S. 1009..1010. 27. Juni 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Decouverte de l'orbite de la terre du point central de l'orbite du soleil, leur situation et leur forme; de la section du zodiaque, par le plan de l'équateur, et du mouvement concordant des deux globes. Avec figures. Par Mr.} \textsc{C. J. E. H. d'Aguila}, \emph{ancien élève du génie.} 1806. 432 Seiten in Oktav. Paris. \emph{De l'imprimerie de Délance.}

Auf Wunsch holen wir hier eine kurze Besprechung dieses Buches nach. Es ist zwar schon vor 6 Jahren erschienen, uns aber erst seit kurzem bekannt. Wir haben hier einen neuen Antikopernikaner, der die Sonne jährlich einen Kreis um die Erde beschreiben und die Planeten sich um die Sonne bewegen lässt (obwohl von diesen nur beiläufig und mit wenigen Worten die Rede ist). Der Erde schreibt er dagegen außer ihrer Rotation noch eine jährliche gleichförmige Bewegung in einem exzentrischen Kreis in der Ebene des Äquators zu. Den Radius dieses Kreises setzt er auf $\frac{1}{59}$ des Radius der jährlichen Sonnenbahn an. Diese wichtige Entdeckung, die der Verfasser selbst unbegreiflich nennt und einer unmittelbaren Inspiration zuschreibt, weshalb er sie auch Gott selbst widmet, soll das neunzehnte Jahrhundert verherrlichen und die Sekten von \textsc{Copernicus}, \textsc{Kepler} und \textsc{Newton}, auf die der Verfasser mit tiefer Verachtung herabsieht, vernichten. Das mag genügen, um das Buch neugierigen Lesern zu empfehlen, wenn auch nur als psychologische Merkwürdigkeit.
\clearpage
%
\pdfbookmark[1]{Gauß über die dritte und vierte Lieferung von Hardings Himmelsatlas}{de-harding1812}
\clearpage
\fancyhead[L]{\small HARDINGS HIMMELSATLAS.}
\hypertarget{native-546-lower}{}\label{native-546-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 158. S. 1569..1571. 3. Oktober 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Die beiden ersten Lieferungen des großen Himmelsatlas unseres Herrn Professor \textsc{Harding} erschienen in den Jahren 1809 und 1810 und wurden seinerzeit in unseren Blättern besprochen. Wir holen jetzt die Besprechung der dritten, im Jahr 1811 ausgegebenen Lieferung nach und verbinden damit die \SourceLeaf{547}Besprechung der vierten, die soeben erschienen ist. Da wir bei der ersten Lieferung bereits ausführlich über den Plan und die Eigenart dieses Werks berichtet haben, brauchen wir hier nur zu versichern, dass die folgenden Lieferungen ganz im selben Geist und mit derselben Sorgfalt ausgearbeitet sind. An Reichhaltigkeit und Feinheit des Stichs übertreffen sie die erste Lieferung zum Teil sogar noch.

Die \emph{dritte} Lieferung besteht aus den Blättern VII, XVI, XVII und XVIII. Blatt Nr. VII erstreckt sich in der Rektaszension von $239^{\circ}$ bis $281^{\circ}$, in der Deklination von $2^{\circ}$ nordlich bis $32^{\circ}$ südlich. Es enthält also Teile der Sternbilder Skorpion Schütze, Ophiuchus, Schlange und Sobieskisches Schild. Blatt Nr. XVI hat in der Rektaszension dieselbe Ausdehnung wie Nr. VII und reicht in der Deklination von $1^{\circ}$ südlich bis $33^{\circ}$nordlich. Außer dem größten Teil des Herkules enthält es Teile der Schlange, des Ophiuchus, des Poniatovsky'schen Stiers und der Leier. Das außerordentlich reichhaltige Blatt Nr. XVII, zu dem Herr \textsc{von Lindenau} dem Verfasser eine beträchtliche Zahl von Sternpositionsbestimmungen geliefert hat, schließt an das vorherige Blatt an. Es hat dieselbe Ausdehnung in der Deklination und reicht bis $321^{\circ}$ Rektaszension. Außer dem ganzen Delfin, dem Pfeil und dem Fuchs mit der Gans enthält es den größten Teil des Füllens und des Adlers und Antinous sowie Teile vom Poniatovsky'schen Stier, der Schlange, dem Herkules, der Leier, dem Schwan, Pegasus und Wassermann. Auf gleiche Weise schließt Blatt Nr. XVIII wiederum an das vorherige an und reicht bis zur Rektaszension von $1^{\circ}$. Darauf finden wir beinahe den ganzen Pegasus sowie Teile vom Schwan, Füllen, Wassermann, den Fischen und der Andromeda.

\newpage
Die \emph{vierte Lieferung} zeigt uns ausschließlich südliche Zonen, für die der Verfasser während seines Aufenthalts an der Mannheimer Sternwarte selbst viele ergänzende Sterne beobachtet hat. Sie besteht aus den Blättern XI, XII, XIII und XIV. Diese Blätter reichen alle von $1^{\circ}$ nordlich bis $33^{\circ}$ südlich und schließen so aneinander an, dass sie in der Rektaszension die Zone von $39^{\circ}$ bis $201^{\circ}$ umfassen. Wir finden darauf also teils oder ganz den Walfisch, die Georgsharfe, das Laboratorium, den Eridanus, das Brandenburgische Szepter, die Bildhauerwerkstatt, den Orion, den Hasen, die Taube, den Großen Hund, das Schiff Argo, das Einhorn, die Buchdruckerwerkstatt, den Kompass, die Luftpumpe, Hydra, den Sextanten, den Löwen, die Jungfrau, den Becher, den Raben und den Zentaur. Wir bemerken nur noch, dass die \textsc{Vandenhoeck}'sche Buchhandlung von jetzt an den Verschliess der Karten übernommen hat.
\clearpage
%
\pdfbookmark[1]{Gauß über Gerlings orthografische Projektion}{de-gerling1812}
\clearpage
\fancyhead[L]{\small GERLING.}
\hypertarget{native-547-lower}{}\label{native-547-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 190. S. 1889..1891. 28. November 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Methodi proiectionis orthographicae usum ad calculos parallacticos facilitandos explicavit, simulque eclipsin solarem die VII. Sept. \textup{1820} apparituram hoc modo tractatam mappaque geographica illustratam tamquam exemplum proposuit} \textsc{Chr. Lud. Gerling}. 46 Seiten in Quart. Göttingen. Gedruckt bei \textsc{I. C. Baier}.

Um die Umstände einer Sternbedeckung oder Sonnenfinsternis für alle Punkte der Erde zu bestimmen, an denen sie sichtbar ist, verwenden Astronomen bekanntlich die orthografische Projektion auf eine Ebene, auf der die Gerade vom Mittelpunkt des bedeckten oder verfinsterten Gestirns senkrecht steht. Dieses Verfahren vermittelt eine leicht verständliche und klare Vorstellung von den verschiedenen Punkten im Raum, mit denen man es dabei zu tun hat. Es eröffnet damit einen bequemen Weg zur Lösung der auftretenden Aufgaben, ob man sich nun der Zeichnung oder der Rechnung, des schärfsten aller Instrumente, bedienen will. Die vorliegende kleine Abhandlung, die \SourceLeaf{548}ihr Verfasser --- früher unser gelehrter Mitbürger, heute Mathematiklehrer am königlichen Lyzeum in Cassel --- der hiesigen Philosophischen Fakultät anlässlich seiner Promotion als Probeschrift einreichte, bietet eine verständliche Anleitung zu dieser Methode und zeigt gründliche Kenntnisse. Die Herleitungen sind fast durchweg analytisch ausgeführt, sodass der Verfasser es nicht einmal für nötig hielt, eine Figur beizufügen. Dass er darauf verzichten konnte, ohne die Deutlichkeit zu beeinträchtigen, sodass jeder auch nur einigermaßen Geübte seinen Schlüssen leicht folgen kann, beweist die innere Klarheit, die der analytischen Methode bei geometrischen Aufgaben eigen ist, wenn sie zweckmäßig angewandt wird.

Die Sonnenfinsternis vom 7. September 1820, auf die der Verfasser die Methode beispielhaft anwendet, wird für unsere Gegend Europas auf lange Zeit eine der bemerkenswertesten sein. Die Orte, für die sie zentral ist, liegen auf einer Linie, die im nördlichsten Teil Amerikas beginnt, nördlich über Grönland und Island hinweg durch die Nordsee und in Richtung von Emden bis Triest durch Deutschland verläuft. Sie zieht sich dann der Länge nach durch das Adriatische Meer, über Morea und die nordlichste Spitze des Roten Meeres und endet bei Sonnenuntergang in Arabien. Auf dieser ganzen Linie und in einer ziemlich breiten Zone oberhalb und unterhalb davon ist die Finsternis ringförmig, auch bei uns in Göttingen. Dort wird der Ring nach der Rechnung des Verfassers von 2 Uhr 40 Min. 41 Sek. bis 2 Uhr 46 Min. 0 Sek. wahrer Zeit dauern. Auch für Bremen, Seeberg, Berlin, Wien und Mannheim hat der Verfasser hier die wichtigsten Umstände der Finsternis mitgeteilt. Für eine noch größere Zahl von Orten verspricht er, sie an anderer Stelle nachzutragen.
\clearpage
%
\pdfbookmark[1]{Gauß über Carlinis Sonnentafeln}{de-carlini1812}
\clearpage
\fancyhead[L]{\small CARLINI. TAVOLE ASTRONOMICHE.}
\hypertarget{native-548-lower}{}\label{native-548-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 193. S. 1921..1928. 3. Dezember 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Esposizione di un nuovo metodo di costruire le tavole astronomiche applicuto alle tavole del sole di} \textsc{Francesco Carlini}. 1810. \emph{Dalla reale stamperia.} LXI und 92 Seiten in Kleinquart. Mailand.

Durch die Arbeiten von \textsc{Laplace}, \textsc{Delambre} und \textsc{von Zach} haben unsere neuesten Sonnentafeln einen solchen Grad an Genauigkeit erreicht, dass in dieser Hinsicht kaum noch etwas zu wünschen bleibt. Bei der Berechnung von Sonnenpositionen, die so oft auszuführen ist und rechnende Astronomen so viel Zeit kostet, wäre aber eine noch \emph{einfachere Handhabung} wünschenswert gewesen. Bei \textsc{von Zach}s Tafeln kam es weniger auf die Handhabung an als darauf, die Tafeln auf kleinem Raum unterzubringen. \textsc{Delambre} hat etwas mehr für die einfache Handhabung getan. Er lieferte die mittleren Bewegungen für alle Tage des Jahres, eine sehr detaillierte Tafel für die Mittelpunktsgleichung und Tafeln mit zwei Eingängen für die Störungen durch die anderen Planeten. Trotzdem lassen diese Tafeln noch viel zu wünschen übrig. Sie wären auch ohne grundlegende Änderungen einfacher zu benutzen gewesen, wenn der Verfasser die Störungen durch den Mond zuvor umgeformt, mehrere kleine Tafeln an ihrem richtigen Platz belassen hätte, statt sie aus sehr unangebrachter Sparsamkeit an anderer Stelle unterzubringen, was jedes Mal zu lästigem Hin- und Herblättern zwingt, und wenn er die Störungen des Radiusvektors in Störungen seines Logarithmus umgeformt hätte. Hinzu kommt, dass die Störungen des Radiusvektors durch Jupiter fehlerhaft und nach einer unvollständigen Formel berechnet sind, sodass man im eigenen Exemplar erst noch eine Korrekturtafel nachtragen muss.

\SourceLeaf{549}Wir freuen uns, den Astronomen mit der vorliegenden Arbeit von \textsc{Carlini} neue Sonnentafeln ankündigen zu können, die in ihrer Handhabung alles übertreffen, was bisher zur Verfügung stand, ja sogar alles, was man sich gewünscht hat. Man kann sagen, dass ihr Verfasser mit ausgefeilter Kunst alles getan hat, um die Benutzung zu erleichtern. Fast jeden Wunsch hat er vorweggenommen. Die Berechnung einer Sonnenposition ist dadurch zu einem leichten Spiel geworden, bei dem man kaum eine Ziffer mehr schreiben muss als unbedingt nötig. Die rechnenden Astronomen schulden dem Verfasser für ein solches Werk den größten Dank. Wir können daher nicht umhin, es etwas ausführlicher zu besprechen.

Der Hauptgedanke, den \textsc{Carlini} so erfolgreich nutzt, besteht darin, die Winkelargumente, von denen eine Tafel abhängt, nach \emph{Tagen} fortschreiten zu lassen, anstelle der sonst üblichen Schritte nach Graden oder Tausendsteln des Umfangs. So lässt sich die Mittelpunktsgleichung der Sonne für eine bestimmte Exzentrizität (\textsc{Carlini} hat die für 1810 gewählt) in einer Tafel angeben, deren Argument die Zahl der Tage seit dem letzten Durchgang durch das Perigäum ist. Da wir noch öfter vom Zeitpunkt eines solchen Durchgangs sprechen müssen, bezeichnen wir ihn der Kürze halber mit $T$. Dieses Argument lässt sich mühelos bilden, wenn man weiß, wie viele Tage zu Beginn jedes Jahres seit dem letzten $T$ vergangen waren oder bis zum nächsten $T$ noch vergehen mussten (\textsc{Carlini} setzt dafür immer den Mittag des unmittelbar vorausgehenden 31. Dezember am Mailänder Meridian an, auch in Schaltjahren). Für jedes Jahr lässt sich dieses Zeitintervall, das im ersten Fall als positiv und im zweiten als negativ gelten kann, als eine Art Epakte in einer eigenen Tafel ansetzen. Es wird durch eine kleine Zahl dargestellt, da $T$ zufällig immer in die Nähe des Jahresanfangs fällt. Damit die Zahl stets positiv ist, hat \textsc{Carlini} sie um zwei Einheiten erhöht und so in Tafel II unter der Überschrift A angesetzt. Also liegen $g$ Tage nach Jahresbeginn $g+A-2$ Tage nach dem nächsten $T$. Die zugehörige Mittelpunktsgleichung, bereits mit der mittleren Bewegung während dieser $g+A-2$ Tage verbunden, steht neben dem Argument $g+A$ in Tafel III unter der Überschrift Prima equazione della longitudine del Sole. Dazu braucht man nur die auf den Anfang des vorgegebenen Jahres bezogene Länge des Perigäums zum Zeitpunkt $T$ zu addieren, um sofort die elliptische Länge der Sonne zu erhalten. Diese Länge steht in Tafel II als Termine constante della longitudine del Sole. Damit wären die beiden zuletzt genannten Rubriken in Tafel III und II vollständig erklärt, wenn die Bewegung der Sonne keine weiteren Ungleichheiten hätte und die Exzentrizität unveränderlich wäre. Da dies nicht der Fall ist, ergeben sich noch einige Änderungen, die wir nun erläutern. Die säkulare Änderung der Exzentrizität macht eine Korrektur der Mittelpunktsgleichung nötig, die sich durch die Formel $(t+f-1810)c$ darstellen lässt. Dabei ist $t$ die Jahreszahl, $f$ der Bruchteil des Jahres und $c$ eine von der mittleren Anomalie abhängige Größe zwischen den Grenzen $+0^{\prime\prime}173$ und $-0^{\prime\prime}173$. Setzt man also $c = c^1 - 0^{\prime\prime}173$, so ist $c^1$ stets positiv. Für die gesamte Korrektur ergibt sich dann \[ = (t-1810)c^1 - (t-1810)0^{\prime\prime}173 + fc \] Der Teil $-(t-1810)0^{\prime\prime}173$ ist mit der Länge des Perigäums verbunden und bereits im Termine constante der Tafel II enthalten. Der Teil $fc$ ist mit der Prima equazione der Tafel III verbunden. Daher braucht man nur noch $(t-1810)c^1$ hinzuzufügen. Dazu findet man das stets positive $c^1$ in Tafel IV unter der Überschrift Variazione annua della prima equazione mit dem Argument $g+A$ der dritten Tafel. Mit der Prima equazione in Tafel III ist außerdem der Teil der Nutation verbunden, der von der Länge der Sonne abhängt. Die Tafel selbst geht \SourceLeaf{550}in Schritten von einem Zehnteltag bis 370. Da die erste Differenz $367^{\prime\prime}$ nicht überschreitet und die zweite ganz verschwindet, lässt sich sehr einfach interpolieren.

Mit der Erklärung der beiden Rubriken der Tafel II sind wir noch nicht ganz fertig. Sehr einfallsreich ist die Art, wie \textsc{Carlini} bei der Berechnung der Aberration deren veränderlichen Teil berücksichtigt. In den bisherigen Tafeln enthält die berechnete Sonnenlänge den konstanten Teil dieser Aberration, $-20^{\prime\prime}25$. Darin sind also eigentlich \emph{sowohl} die Epoche der mittleren Länge als auch die Länge des Perigäums bereits um $20^{\prime\prime}25$ vermindert. Sucht man die scheinbare Länge der Sonne, muss man noch den veränderlichen Teil der Aberration aus einer besonderen Tafel hinzufügen. Nach einer Bemerkung von \textsc{Carlini} hätte man sich diesen letzten Schritt erspart, wenn man die Länge des Perigäums nur um die Hälfte, nämlich $10^{\prime\prime}12$, vermindert und die um $20^{\prime\prime}25$ verminderte Länge der mittleren Länge beibehalten hätte. Deshalb musste \textsc{Carlini} die Zahlen in der Spalte der Tafel II mit der Überschrift Termine constante um $10^{\prime\prime}1$ erhöhen und die Zahlen $A$ derselben Tafel um 0,00286 Tag vermindern. So erhält man unmittelbar die Sonnenlänge mit Aberration. Will man dagegen die wahre Sonnenlänge, braucht man nur $10^{\prime\prime}1$ zum Termine constante und 0,00286 Tag zu $A$ zu addieren. Schließlich enthält der Termine constante noch die Größe $-56^{\prime\prime}6$, um die Summe aller Konstanten auszugleichen, durch die \textsc{Carlini} die gleich näher betrachteten Störungsgleichungen positiv macht. Diese Summe beträgt $+56^{\prime\prime}6$.

Die Tafeln für die kleinen Ungleichheiten der Sonnenlänge beruhen auf ähnlichen Überlegungen wie die Tafel für die Mittelpunktsgleichung. Die vom Mond verursachten Ungleichheiten sind durch eine geeignete Umformung auf Gleichungen mit je einem Argument zurückgeführt. Von diesen hat \textsc{Carlini} die beiden größten mit Höchstwerten von $7^{\prime\prime}5$ und $0^{\prime\prime}5$ beibehalten. In diesen Tafeln ebenso wie in der Tafel für die Nutation ist das Argument in Tagen angegeben. Diese bezeichnen die Zeit zwischen dem Tag, für den man rechnet, und dem Tag, an dem das Argument der jeweiligen Tafel 0 war. Wie groß jedes so ausgedrückte Argument zu Beginn jedes Jahres von 1750 bis 1900 ist, steht ebenfalls in Tafel II.

Besonders einfach zu benutzen sind schließlich die Tafeln für die Störungen durch die Planeten. \textsc{Carlini} hat sie für zwei Eingänge berechnet, die bekanntlich die mittlere Länge der Erde und die mittlere heliozentrische Elongation des Planeten von der Erde bezeichnen. Beide lassen sich wiederum in Tagen ausdrücken. \textsc{Carlini} hat die Tafel jedoch so eingerichtet, dass man für das erste Argument nur die Zahl der seit Jahresbeginn verstrichenen Tage einzusetzen braucht und für das zweite den Wert, den es zu Jahresbeginn hatte. Dieser ist ebenfalls in Tafel II für die Störungen durch jeden der Planeten Venus, Jupiter, Mars und Saturn angegeben. Das zweite Argument bleibt also das ganze Jahr über gleich. Man entnimmt den Tafeln am besten die Gleichungen für den unmittelbar vorausgehenden und den unmittelbar folgenden Tag, die direkt darin zu finden sind, anstelle der Gleichungen für den Tag selbst, für den man rechnet (damit werden die Tafeln zu Tafeln mit nur einem Eingang), und interpoliert anschließend zwischen den Summen aller vier Störungen. Zu diesen ausgezeichnet eingerichteten Störungstafeln seien uns ein paar kleine Bemerkungen gestattet. \textsc{Carlini} hat sie unter der Voraussetzung berechnet, dass die mittlere Länge der Erde zu Jahresbeginn $= 100^{\circ}$ sei. Das bedeutet eigentlich, dass man, \emph{wenn man es ganz genau nehmen will,} 1) mit der Zahl der Tage, die seit dem Augenblick vergangen sind, in dem die mittlere Länge der Sonne $= 100^{\circ}$ war, anstelle der seit Jahresbeginn verstrichenen Tage eingehen muss und 2) mit dem Wert der mittleren Elongation des störenden Planeten genau in diesem Augenblick anstelle des Werts zu Jahresbeginn. Der Unterschied ist allerdings nie nennenswert, \SourceLeaf{551}doch hätte man sich wünschen können, die genau richtigen Argumente jederzeit nach Belieben wählen zu können. Beim ersten Argument wäre dies mit einer besonderen Korrekturtafel möglich gewesen, wie wir sie für den eigenen Gebrauch unserem Exemplar beigefügt haben. Das zweite Argument hätte man in Tafel II ebenso leicht für den genau richtigen Augenblick ansetzen können wie für den Jahresanfang. Im Jahr 1804 ist zum Beispiel die Korrektur des ersten Arguments 1.09, und die genauen Werte von $E$, $F$, $G$, $H$ sind \[ \begin{array}{r|l@{\;}l} E = 36.66 & \text{in der Tafel} & E = 36.55\\ F = 28.45 & & F = 28.34\\ G = 13.13 & & G = 13.09\\ H = 10.1 & & H = 10.1 \end{array} \]

Zweitens hätten wir uns gewünscht, dass die Tafel selbst noch um 10 Tage weiter reicht, also bis 370 Tage anstelle von 360. Wer für die letzten Tage des Dezembers eine Sonnenposition berechnen will, hätte sich so die (freilich geringe) Mühe erspart, die Argumente $E$, $F$, $G$, $H$ zugleich für das folgende Jahr herauszuschreiben.

Um unseren Lesern eine Vorstellung davon zu geben, wie einfach diese Tafeln zu handhaben sind, haben wir den Aufbau der Tafeln für die Längenberechnung etwas ausführlicher beschrieben. Der begrenzte Platz erlaubt es uns nicht, bei den übrigen Tafeln ebenso ausführlich vorzugehen. Wir bemerken daher nur, dass die Tafeln zur unmittelbaren Berechnung des Logarithmus des \emph{Abstands} der Sonne von der Erde und die Tafeln zur Berechnung der \emph{Breite} der Sonne ebenso geschickt angeordnet sind wie die für die Länge. Angefügt sind außerdem einige Tafeln zur Reduktion von der Ekliptik auf den Äquator, für die mittlere Rektaszension der Sonne in Zeit und zur Reduktion der Sonnenpositionen vom mittleren auf den wahren Mittag.

Die Einleitung vor den Tafeln erläutert ihren Aufbau mit Klarheit und Eleganz. Besonders wertvoll ist sie durch die vielen einfallsreichen Kunstgriffe, die sie mitteilt, um die Berechnung einer Ephemeride der Sonnenpositionen für ein ganzes Jahr möglichst zu erleichtern. Der Platz erlaubt es uns hier nicht, auf Einzelheiten einzugehen. Wir halten es aber für unsere Pflicht, allen Astronomen, die viele Sonnenpositionen zu berechnen haben, das Studium und die Nutzung dieser Vorteile nachdrücklich zu empfehlen.
\clearpage
%
\pdfbookmark[1]{Gauß über die Aberrations- und Nutationstafeln von Zach}{de-zach1812}
\clearpage
\fancyhead[L]{\small ZACH. TABLES D'ABERRATION.}
\hypertarget{native-551-lower}{}\label{native-551-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 196. S. 1956..1960. 7. Dezember 1812.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Nouvelles tables d'aberration et de nutation pour quatorze cent quatre étoiles, avec une table générale d'aberration pour les planètes et les comètes, précédées d'une instruction qui renferme l'explication de l'usage de ces tables, suivies de plusieurs nouvelles tables destinées à faciliter les calculs astronomiques, par le Baron} \textsc{de Zach}. De l'imprimerie de Madame Mine et Comp. Marseille. 52 und 136 Seiten in Oktav.

Seit der Entdeckung der Aberration und Nutation haben Astronomen auf vielerlei Weise versucht, die lästige Berechnung dieser kleinen Ungleichheiten zu erleichtern, die sich für beobachtende Astronomen täglich wiederholt. Dafür gibt es verschiedene, mehr oder weniger geschickt eingerichtete allgemeine Tafeln. Für einzelne Sterne gibt es auch besondere Tafeln, aus denen man die Aberration und Nutation nach der jeweiligen Stellung der Sonne und des Mondknotens direkt ablesen kann. Die Tafeln \SourceLeaf{552}der letzteren Art von \textsc{Mezger}, \textsc{von Zach} und \textsc{Cagnoli} sind bei allen praktisch tätigen Astronomen im Gebrauch. Sie erfassen aber noch so wenige Sterne, dass man meistens auf die allgemeinen Tafeln zurückgreifen muss. Herr \textsc{von Zach} hat nun in der vorliegenden Schrift versucht, die Rechnung für eine beträchtlich größere Zahl von Sternen noch etwas mehr zu erleichtern, als es selbst mit den zweckmäßigsten allgemeinen Tafeln möglich ist. Eigentliche Spezialtafeln für so viele Sterne wären viel zu umfangreich und kostspielig, weshalb er darauf verzichtet hat. Der Gedanke ist sehr einfach und wurde für die Aberration schon früher von anderen Astronomen genutzt. Die Aberration in der Rektaszension eines jeden Sterns lässt sich leicht in die Form $m\sin(\odot+A)$ bringen. Dabei bezeichnet $m$ die größte positive Aberration des Sterns, $\odot$ die jeweilige Länge der Sonne und $A$ die Ergänzung zu $360^{\circ}$ derjenigen Sonnenlänge, bei der die Aberration verschwindet und vom negativen zum positiven Wert übergeht. Die Größen $m$ und $A$ hängen von der mittleren Stellung des Sterns ab. Da es bei ihnen nicht auf sehr große Genauigkeit ankommt, lassen sich die einmal bestimmten Werte eine ganze Reihe von Jahren unverändert verwenden. Genauso verhält es sich mit der Aberration in Deklination, der Nutation in Rektaszension und der Nutation in Deklination, wobei $m$ und $A$ natürlich für jedes dieser Elemente andere Werte haben. Herr \textsc{von Zach} gibt diese vier Werte von $A$ auf Minuten und die Logarithmen der zugehörigen $m$ auf vier Dezimalstellen genau an. Die Angaben für 1404 der wichtigsten Sterne aus allen in Europa sichtbaren Sternbildern beruhen auf ihren mittleren Positionen für 1800 und nehmen 94 Seiten ein. Damit beschränkt sich die ganze Arbeit darauf, vier Sinuslogarithmen und vier Zahlen anhand ihrer Logarithmen nachzuschlagen. Man schlägt also die logarithmischen Tafeln an vier Stellen nach, einmal mehr als bei den \emph{allgemeinen} Tafeln von \textsc{Gauss}, muss aber insgesamt weniger schreiben. Daher wird man \textsc{von Zach}s neue Tafeln für alle darin verzeichneten Sterne den allgemeinen gerne vorziehen. In der sonst sehr lehrreichen Einleitung von Herrn \textsc{von Zach} hat sich in die theoretische Herleitung eine kleine Unrichtigkeit eingeschlichen. Der Hilfsgröße $A$ wird eine falsche Bedeutung zugeschrieben. --- Nach diesen Tafeln für 1404 Sterne folgen die 36 sogenannten \textsc{Maskelyne}-Sterne noch einmal. Zuerst stehen ihre Rektaszensionen nach \textsc{Maskelyne}, zusammen mit $A$ und $\log m$ in Zeit für Aberration und Nutation. Danach folgen die Deklinationen derselben Sterne nach \textsc{Piazzi}, zusammen mit den beiden darauf bezogenen Werten von $A$ und $\log m$, alles für 1802. Hier bemerken wir einige an sich freilich unbedeutende Abweichungen von der ersten Tafel, die sich durch die Änderung der Epoche allein nicht erklären lassen und Rechenfehler zu sein scheinen. So ergibt sich zum Beispiel bei der Deklination von $\alpha$ Tauri \[ \begin{array}{r@{}l|c|c} \multicolumn{2}{c|}{} & \text{erste Tafel} & \text{zweite Tafel}\\ \text{Aberration}\; & \left\{\begin{array}{l}\log m\\ A\end{array}\right. & \begin{array}{c}0\,5806\\7^{\mathrm s}\;23^{\circ}\;26^{\prime}\end{array} & \begin{array}{c}0.5772\\7^{\mathrm s}\;23^{\circ}\;15^{\prime}\end{array}\\ \text{Nutation}\; & \left\{\begin{array}{l}\log m\\ A\end{array}\right. & \begin{array}{c}0.9673\\3^{\mathrm s}\;18^{\circ}\;18^{\prime}\end{array} & \begin{array}{c}0.9682\\3^{\mathrm s}\;18^{\circ}\;6^{\prime}\end{array} \end{array} \]

Eine ähnliche Tafel folgt für die Sterne $\alpha$ und $\beta$ im Kleinen Bären nach ihren Stellungen in den Jahren 1790, 1800, 1810 und 1820.

Obwohl die Größen $m$ und $A$ eigentlich nur für das Jahr gelten, für das sie berechnet sind, kann man sie ohne erheblichen Fehler für eine ziemlich lange Reihe von Jahren vor und nach jener Epoche beibehalten. Der Verfasser gibt ein paar besondere Tafeln an, um abzuschätzen, um wie viel sich Rektaszension und Deklination ändern dürfen, bevor der dadurch entstehende Fehler auf 1 Sekunde anwächst. Diese Tafel hilft zugleich zu beurteilen, inwieweit \SourceLeaf{553}man für einen Stern, der nicht unter den 1404 der großen Tafel steht, die Konstanten eines benachbarten Sterns aus ihr verwenden darf. Einige darauf folgende Tafeln für Aberration, Nutation, Präzession und die Korrektur des Mittags aus entsprechenden Sonnenhöhen übergehen wir hier stillschweigend als bekannt, da der Verfasser sie schon anderswo mitgeteilt hat. --- Mit Tafel XX lässt sich die Sonnenlänge als Aberrationsargument für den Tag eines Jahres finden, für das man keinen astronomischen Kalender zur Hand hat. Sie gibt an, um wie viel die Epoche der mittleren Sonnenlänge in jedem einzelnen Jahr von 1700 bis 1827 größer ist als im Jahr 1803. Mit ausreichender Genauigkeit für den angegebenen Zweck kann man diese Zahlen zugleich als Unterschiede der wahren Längen an Tagen desselben Datums auffassen. So lassen sich die Sonnenlängen für jedes dieser Jahre leicht aus denen eines beliebigen anderen Jahres ableiten, für das man gerade einen astronomischen Kalender zur Hand hat. Ebenso gibt Herr \textsc{von Zach} noch eine Tafel für die Länge des Mondknotens zu Beginn aller Jahre von 1700 bis 1827, damit man die Ephemeriden eines beliebigen dieser Jahre auf ein anderes übertragen kann. Zum Schluss folgt eine Tafel zur Umrechnung der Sternzeit in mittlere Sonnenzeit. Sie ist noch etwas bequemer eingerichtet als die bekannten kleinen Tafeln des Verfassers, die für denselben Zweck berechnet wurden und bei allen Astronomen im Gebrauch sind. Beigefügt ist auch eine kleine Tafel für den Teil der Nutation, der von der Sonnenlänge abhängt. Diesen Teil hätte man gleich mit Tafel XXII verbinden können, was die Rechnung noch ein wenig verkürzt hätte. Vermutlich hat der Verfasser das absichtlich unterlassen, damit in dieser Tafel die reinen mittleren Rektaszensionen der Sonne stehen. Aus demselben Grund scheint er auf die Hinzufügung einer negativen Konstante verzichtet zu haben, die sonst verwendet wird, um die Mondnutation stets positiv zu machen.

Aus dieser kurzen Inhaltsangabe sieht man, dass sich der verdiente Verfasser mit der Sammlung von Tafeln erneut den Dank aller praktisch tätigen Astronomen erworben hat. Ihnen muss jede Erleichterung ihrer mühsamen, täglich wiederkehrenden Rechnungen sehr willkommen sein.
\clearpage
%
\pdfbookmark[1]{Gauß über Bodes Astronomische Jahrbücher für 1814 und 1815}{de-bode1813}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-553-lower}{}\label{native-553-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. 22. Stück. Seiten 209..220. 6. Februar 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr} 1814, mit einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus den astronomischen Wissenschaften, berechnet und herausgegeben von J. E. \textsc{Bode}, königlichem Astronomen und Miglied der Akademie der Wissenschaften. 1811. Beim Verfasser und in Kommission bei J. E. \textsc{Hitzig}. Berlin. 275 Seiten in Oktav und eine Kupfertafel.

Astronomisches Jahrbuch für das Jahr 1815 usw. Ebenda 1812. Ebenfalls 275 Seiten in Oktav und eine Kupfertafel.

Wir wiederholen die Bemerkungen zur Einrichtung des astronomischen Kalenders nicht, die wir bereits bei der Besprechung früherer Bände dieses Jahrbuchs gemacht haben, und beschränken uns hier auf die Anzeige der beigefügten Abhandlungen. Der Jahrgang 1814 enthält die folgenden 34 Artikel. 1) Die mittlere astronomische Strahlenbrechung nach \textsc{Laplace}. 2) Die astronomischen Beobachtungen, die \textsc{Bugge} in den Jahren 1809 und 1810 an der königlichen Sternwarte in Kopenhagen anstellte, betreffen Ceres, Vesta, Uranus, Saturn, Jupiter, die Verfinsterungen seiner Trabanten und Sternbedeckungen. 3) Über eine Methode zur Zeitbestimmung durch Messung des Abstands der Sonne von einem festen und bekannten Punkt am Horizont, von Herrn J. F. \textsc{von Beek Calkoen}. Dies \SourceLeaf{554}Methode kann bei gebotener Vorsicht brauchbare Ergebnisse liefern. Sie darf aber nicht auf Gegenstände am Horizont beschränkt werden, und Refraktion und Parallaxe dürfen nicht vernachlässigt werden. Beides lässt sich angemessen berücksichtigen, ohne das Verfahren sehr umständlich zu machen. 4) Die astronomischen Beobachtungen, die Herr Doktor \textsc{Triesnecker} und Herr Professor \textsc{Bürg} an der kaiserlichen Sternwarte in Wien anstellten, umfassen Trabantenverfinsterungen, Sternbedeckungen sowie Planeten- und Sonnenbeobachtungen. 5) Die Ideen zur Störungsrechnung nach \textsc{Kepler} samt Anmerkungen von Herrn J. W. \textsc{Pfaff} verdienen zum Teil Beachtung, obwohl uns manches unausgereift oder übereilt erscheint. 6) Astronomische Beobachtungen, 1810 an der königlichen Sternwarte in Prag von Herrn Professor \textsc{David} und Herrn Adjunkt \textsc{Bittner} angestellt. Der Art, wie hier und in den vorangegangenen Bänden dieses Jahrbuchs beobachtete Sternhöhen für eine vermeintliche Korrektur der Refraktionstafeln verwendet werden, können wir nicht zustimmen. Wer über diesen heiklen Punkt arbeiten will, muss zunächst die Polhöhe seines Beobachtungsorts zuverlässiger bestimmen, die Beobachtungen insgesamt weit stärker vermehren, als Herr \textsc{David} es getan hat, und darf sich nicht damit begnügen, die Sterndeklinationen von anderen Astronomen zu übernehmen. 7) Aus einem Schreiben von Herrn Professor \textsc{Littrow} aus Kasan. Es ist erfreulich, daraus zu ersehen, wie die Astronomie an der Grenze Asiens aufblüht. 8) Genauere Bestimmung der Periode der Helligkeitsänderung des Sterns $\eta$ Antinoi, von Herrn Professor \textsc{Wurm}. Aus eigenen Beobachtungen, die einen Zeitraum von 24 Jahren umfassen, findet Herr \textsc{Wurm} die Periode $7{,}1761$ Tage. Man hätte sich hier eine weniger willkürliche Art der Zusammenfassung der Beobachtungen wünschen können, etwa nach der Methode der kleinsten Quadrate, und anschließend einen Vergleich mit den einzelnen Beobachtungen. 9) Beobachtungen des Kometen von 1807 und der totalen Sonnenfinsternis vom 16. Juni 1806 in Salem in den Vereinigten Nordamerikanischen Staaten, von Herrn \textsc{Bowditch}. Aus dem letzten Band der \emph{Memoirs of the American Academy of Arts and Sciences}. Besonders interessant ist die Schilderung der Begleitumstände der totalen Sonnenfinsternis. 10) Nachricht über die Mannheimer Sternwarte von Herrn Staatsrat \textsc{Klüber}, Kurator der Sternwarte. Was hier gesagt wird, ist durch die seither erschienene gesonderte Schrift von Herrn \textsc{Klüber} bereits ausführlicher bekannt. 11) Astronomische Beobachtungen, 1810 an der königlichen Sternwarte in Berlin angestellt. Wir heben daraus die Bestimmung der Polhöhe der Berliner Sternwarte mit dem zweifüßigen Troughton-Kreis hervor, für die Herr \textsc{Bode} im Mittel $52^{\circ}\,31^{\prime}\,15^{\prime\prime}$ findet. 12) Über den Kometen von 1795, von Herrn Dr. \textsc{Olbers}. Die Beobachtungen dieses Kometen sind sehr dürftig, und die von verschiedenen Astronomen ermittelten Elemente weichen beträchtlich voneinander ab. Herr Dr. \textsc{Olbers} stützte eine neue Bestimmung der Elemente teils auf eine zuvor noch nicht verwendete Beobachtung von \textsc{Herschel}, teils auf eine neu reduzierte Beobachtung von Herrn \textsc{Bode}. 13) Ergebnisse einer Untersuchung über die Lage der Ebene des Saturnrings, die Theorie des vierten Satelliten, die Massen des Planeten und des Rings sowie beobachtete Sternbedeckungen, von Herrn Professor \textsc{Bessel}. Die ausführliche Untersuchung zum vierten Saturntrabanten ist bereits im dritten Heft des Königsberger Archivs erschienen. Die wichtigen Ergebnisse verdienen die Aufmerksamkeit aller Astronomen. 14) Berechnung der Bahn des Kometen von 1810, vom selben Verfasser. 15) Astronomische Beobachtungen, die Herr \textsc{Derfflinger} 1809 und 1810 in Kremsmünster anstellte. Beim Eintritt des Aldebaran am 18. September 1810 schien der Stern für Herrn \textsc{Derfflinger} ein paar Sekunden lang mit verändertem Licht am hellen Mondrand zu verweilen. Dasselbe bemerkten auch \textsc{Bugge}, \textsc{Bode} und \textsc{David}, und einige Astronomen haben es für etwas Außerordentliches gehalten. An unserer Sternwarte, wo dieselbe Bedeckung ebenfalls beobachtet wurde, ist nichts dergleichen bemerkt worden. Wir lassen daher offen, ob es sich um etwas anderes als die Irradiation des Mondrands bei vielleicht schon etwas ermüdetem Auge gehandelt hat. 16) Beobachtung und Berechnung der Bedeckung des Aldebaran durch den Mond am 18. September 1810, \SourceLeaf{555}in Dorpat von Herrn Professor \textsc{Knorre} vorgenommen. Von dem eben erwähnten Phänomen ist hier nichts gesagt. 17) Über die Höhenmessung mit dem Barometer, von Herrn Professor \textsc{Benzenberg}. Dieser an sich lobenswerte Versuch, den Gegenstand allgemeinverständlich darzustellen, ist hier wohl nicht ganz am Platz. 18) Beobachtungen von Juno und Vesta im Jahr 1811 an der kaiserlichen Sternwarte in Wilna, von Herrn Professor \textsc{Sniadecki}. 19) Aus einem Schreiben von Herrn Dr. \textsc{Pansner} in Petersburg. Dieser Artikel berichtet über eine trigonometrische Vermessung der Küste des Finnischen Meerbusens, deren Abschluss sehr zu wünschen ist. 20) Über die Genauigkeit des Vertikalkreises von \textsc{Baumann}, von Herrn Dr. \textsc{Pottgiesser} in Eberfeld. Der Aufsatz zeugt von großer praktischer Einsicht. Der Verfasser hat die Fehler anhand der Beschaffenheit des Instruments selbst abgeschätzt und dessen Genauigkeit außerdem anhand einiger tatsächlicher Beobachtungen geprüft, die sehr zu seinen Gunsten sprechen. Wir hätten uns nur gewünscht, dass die Beobachtungen zahlreicher und vielfältiger wären, da neuere Erfahrungen einige Bedenken gegen Kreise mit stehenden Säulen geweckt haben. 21) Bestimmungen der Länge und Breite einiger Orte im österreichischen Gebiet, dazu beobachtete Sternbedeckungen, von Frau Reichsfreiin von \textsc{Matt}. 22) Beobachtungen zur jährlichen Parallaxe von $\alpha$ in der Leier, von Herrn \textsc{Calandrelli} in Rom. Hier wird auf eine jährliche Parallaxe von $5^{\prime\prime}8$ geschlossen, gegen deren Zuverlässigkeit sich allerdings noch einiges einwenden ließe. Der Sektor, mit dem die Beobachtungen angestellt wurden, wurde nicht umgewendet. Man setzte voraus, dass sein Kollimationsfehler das ganze Jahr über unverändert geblieben sei. 23) Entwurf einer Sonnenuhr, die zwölf Uhr mittags nach mittlerer Zeit anzeigt. Die in Form einer 8 geschlungene Kurve, die die Spitze des Zeigerschattens auf einer vertikalen Sonnenuhr in den verschiedenen Monaten des Jahres am mittleren Mittag beschreibt, wird durch 36 Punkte gezeichnet. Die Verwendung der mittleren Zeit für öffentliche Uhren hat allerdings viel für sich. Da aber diejenigen, die auf dem Land oder in kleineren Orten für das Stellen der Uhren zuständig sind, darüber selten hinreichend unterrichtet sind, geht dabei der große Vorteil der \emph{Übereinstimmung} der öffentlichen Uhren leicht verloren. An dieser Übereinstimmung ist besonders auf Poststraßen viel gelegen, und bei Verwendung der wahren Zeit lässt sie sich leichter erhalten. 24) Astronomische Ortsbestimmungen von Herrn Oberprediger \textsc{Fritsch} in Quedlinburg. Herr \textsc{Fritsch} bestimmte auf einer Reise nach Schlesien im Sommer 1810 die Polhöhe von Ballenstedt, Werningerode, Oschatz, Bischofswerda und mehreren Punkten in Schlesien. 25) Über den Kometen des Jahres 1811 und seine Wiederkehr im August, von Herrn Dr. \textsc{Olbers}. 26) Astronomische Beobachtungen und Bemerkungen von Herrn Professor \textsc{Gauss}. Sie enthalten Beobachtungen von Pallas und Vesta und Berichtigungen einiger Bemerkungen von Herrn Dr. \textsc{Treisnecker} im Jahrbuch für 1813. Die drei folgenden Artikel geben die Ephemeriden für Pallas, Juno und Vesta von den Herren \textsc{Nicolai}, \textsc{Wachter} und \textsc{Gerling}. 30) Beobachtungen und Elemente der Bahn des Kometen von 1811 sowie ein Zusatz zur Theoria motus corporum coelestium von Herrn Professor \textsc{Gauss}. Im \emph{Zusatz} bemerken wir einen Druckfehler. Auf S. 257, Z. 5, muss statt $z$ vielmehr $-z$ gelesen werden. 31) Beobachtungen des Kometen von 1811, die Elemente seiner Bahn und Sternbedeckungen, von Herrn Professor \textsc{Bessel}. 32) Aus einem Schreiben von Herrn Dr. \textsc{Koch} in Danzig. Bemerkungen über einige Fixsterne und Bestimmung der Abweichung der Magnetnadel in Danzig ($13^{\circ}\,48^{\prime}$). 33) Beobachtungen des Kometen von 1811 an der königlichen Sternwarte in Berlin. Zu der beigefügten Zeichnung der wahren Kometenbahn ist anzumerken, dass sie keine Projektion ist. --- Unter den kleinen astronomischen Notizen, die den letzten Artikel ausmachen, heben wir nur die Nachricht aus einem Schreiben von Herrn Dr. B\dots\ (\textsc{Brinkley}?) hervor. Er hat mit einem achtfüßigen Kreis die jährliche Parallaxe von $\alpha$ in der Leier zu $2^{\prime\prime}52$ gefunden, weniger als die Hälfte des oben angeführten Ergebnisses von \textsc{Calandrelli}.

Der Jahrgang 1815 bietet 31 Artikel. Den Anfang machen Bemerkungen von Herrn Professor \textsc{Littrow} zu der Theoria motus corporum coelestium von Herrn Professor \SourceLeaf{556}\textsc{Gauss}. Sie betreffen die Aufgabe, die Bahn eines Planeten aus drei geozentrischen Positionen zu bestimmen. Für den freilich sehr seltenen Fall, dass drei Hypothesen nicht ausreichen, ändert Herr \textsc{Littrow} den Ablauf der Rechnung für die vierte Hypothese geringfügig ab. Mit demselben Kunstgriff, mit dem \textsc{Gauss} die neuen Werte von $P$ und $Q$ bestimmt, berechnet er sogleich $r, r^{\prime}, f, f^{\prime}, f^{\prime\prime}$. Obwohl dieses Verfahren gelegentlich einen gewissen Vorteil bieten kann, möchten wir es doch nicht uneingeschränkt empfehlen. Im Allgemeinen darf man davon keine genaueren Ergebnisse erwarten als von dem in der Theoria verwendeten Verfahren. Die Abkürzung geht zum Teil wieder verloren, weil man dabei die Lage der Bahnebene nicht mit erhält und es zuweilen etwas heikel sein kann, denselben Kunstgriff auch auf sie sofort anzuwenden. Die darauf folgende Methode desselben Astronomen zur Bestimmung einer Kreisbahn aus zwei geozentrischen Positionen halten wir für sehr zweckmäßig. Wir glauben nur nicht, dass es vorteilhaft ist, sie zur vorläufigen Bestimmung der Abstände bei \emph{Kometenbahnen} anzuwenden. Außerdem finden wir von diesem Verfasser eine einfache Herleitung der Aberration in Länge und Breite und ein paar Reihenausdrücke für die Refraktion, von denen einer nicht hinreichend erklärt ist, um ein Urteil darüber abgeben zu können. 2) Astronomische Beobachtungen aus Pisa, Mailand und Padua (dem XV. Band der Memorie di Matematica e di Fisica della Società Italiana entnommen). 3) Astronomische Nachrichten und Bemerkungen, physische Beobachtung des großen Kometen von 2811, geografische Bestimmungen usw. von Herrn Professor \textsc{Huth} in Dorpat. 4) Beobachtung des großen Kometen von 1811, Berechnung seiner Bahn, Sternbedeckungen usw. von Herrn Professor \textsc{Bessel}. 5) Über die Entdeckung eines neuen Kometen im November 1811, Beobachtungen dieses Kometen und des großen Kometen von 1811 sowie Beobachtung von Pallas, von Herrn Dr. \textsc{Olbers}. 6) Beobachtungen des Kometen von 1807 und die Elemente seiner Bahn, von Herrn \textsc{Niccolo Cacciatore}, Gehilfen an der königlichen Sternwarte in Palermo. Ein sehr wertvoller, bisher auf dem Festland noch. nicht bekannter Nachtrag zur scheinbaren Bahn dieses Kometen. 7) Beobachtete und berechnete Oppositionen von Mars, Vesta, Jupiter und Saturn, Verfinsterungen der Jupitertrabanten und Sternbedeckungen im Jahr 1811, Elemente des Kometen von 1810, Beobachtung des großen Kometen von 1811 und Berechnung seiner Bahn, von Herrn Dr. \textsc{Triesnecker}. 8) Beobachtungen von Uranus, Saturn, Mars und Ceres, von Verfinsterungen der Jupitertrabanten und von Sternbedeckungen sowie des großen Kometen von 1811, an der kaiserlichen Sternwarte in Wilna von Herrn Professor \textsc{Sniadecki} angestellt. 9) Astronomische Nachrichten und Beobachtungen, geografische Ortsbestimmungen usw. von Herrn Professor \textsc{Jabbo Oltmanns}. Beobachtete Sternbedeckungen in Amsterdam und Greenwich, Beobachtungen in Südamerika, Ortsbestimmungen in Spanien und Portugal. 10) Erinnerung an den Kometen von \textsc{Halley}, von Herrn Professor J. W. \textsc{Pfaff} in Nürnberg. Der Verfasser überlässt sich hier der Aussicht auf die vielfältigen Aufschlüsse, die die wiederholt beobachtete Wiederkehr der Kometen einst geben wird. Freilich müssen noch Jahrhunderte vergehen, bevor sich auch nur ein Teil dieser Hoffnungen erfüllen kann. 11) Astronomische Beobachtungen, die 1811 an der königlichen Sternwarte in Berlin angestellt wurden. 12) Beobachtungen über Verfinsterungen der Jupitertrabanten, Mondfinsternisse, Sternbedeckungen, Refraktion, Planetenoppositionen und den großen Kometen von 1811, angestellt an der Prager Sternwarte von Herrn Professor \textsc{David}. 13) Beobachtungen der Pallas und des zweiten Kometen von 1811, Elemente seiner Bahn, Sternbedeckungen usw. von Herrn Professor \textsc{Gauss}. 14) Über das Zusammentreffen der Erde und des Mondes an ein und demselben Ort. Vorausberechnung der Fälle für die Jahre 1812--1815, in denen die Erde einige Stunden später an den Ort gelangt, an dem zuvor der Mond war, und umgekehrt. Lichtenberg hatte bekanntlich einmal die Frage aufgeworfen, ob sich im ersten Fall vielleicht auffällige Wetterveränderungen zeigten. Wir gestehen, dass \SourceLeaf{557}wir (ebenso wie Herr \textsc{Bode} selbst) nichts dergleichen erwarten, und bemerken nur noch, dass die Rechnung selbst auf der unzulässigen Annahme beruht, das Sonnensystem befinde sich in absoluter Ruhe. 15) Beobachtungen der Ceres und der Oppositionen von Uranus und Mars im Jahr 1811, von Herrn \textsc{Derfflinger} an der Sternwarte in Kremsmünster angestellt. 16) Astronomische Bemerkungen von Herrn Dr. \textsc{Lamberti} in Dorpat. 17) Über die scheinbare Bahn des großen Kometen von 1811, mit einer Zeichnung. 18) Über die Bewegung des Doppelsterns 61 im Schwan, von Herrn Professor \textsc{Bessel}. Über diesen bemerkenswerten Gegenstand wurde bereits an mehreren anderen Stellen berichtet, zuerst in unseren Blättern (25. April 1812, 67. Stück [S. 349 d. B.]). 19) Verbesserung der Bestimmung der Polhöhe von Riga, von Herrn Professor \textsc{Sandt}. 20) Astronomische Beobachtungen, die in Paris und Greenwich in den Jahren 1805--1809 angestellt und Herrn Professor \textsc{Oltmanns} mitgeteilt wurden. 21) Nachricht von Herrn Professor \textsc{Fischer} in Berlin über sehr vollkommene Parallelspiegel, die Herr \textsc{Duve}, Mechaniker in Berlin, anfertigt. Da es wichtig ist, dass die Glasspiegel in Reflexionsinstrumenten vollkommen ebene und parallele Flächen haben, sind die Bemühungen von Herrn \textsc{Duve}, die nach Herrn \textsc{Fischer} von Erfolg gekrönt waren, sehr wertvoll. Bemerkenswert ist die hier geschilderte Erfahrung, dass ein solcher Parallelspiegel seine frühere Vollkommenheit verlor, nachdem durch einen Zufall ein kleines Stück davon abgebrochen war. 22) Astronomische Beobachtungen und Bemerkungen von Herrn Joseph \textsc{Bayr} im Kloster Hradisch bei Ollmütz. Geografische Bestimmung von Hradisch und Polhöhe von Troppau. 23) Über den Einfluss der Theorie von \textsc{Dalton} auf die Höhenmessung und die Strahlenbrechung, von Herrn Dr. \textsc{Benzenberg}. Das Urteil über die zwar geistreiche, bisher aber noch zu problematische Hypothese von \textsc{Dalton} gehört vor das Forum des Physikers und nicht vor das des Astronomen. Ob die Erwiderung von Herrn \textsc{Benzenberg} auf die Einwände von Herrn \textsc{Tralles} gegen diese Theorie zulässig ist, müsste die Chemie, so scheint uns, leicht entscheiden können. Vorerst wäre es jedoch verfrüht, jene Hypothese den barometrischen Höhenmessungen als gesicherte Wahrheit zugrunde zu legen. 24) Beiläufige Gedanken über die Oberfläche des Mondes, von Herrn Leutnant \textsc{von Boguslawski}. Obwohl wir auf der Mondoberfläche kein Wasser wahrnehmen, könnte es nach Ansicht von Herrn \textsc{von Boguslawski} dort doch vorhanden sein. Auf der Tagseite würde es von der Sonnenwärme lediglich in unsichtbare gasförmige Dämpfe verwandelt, die nach Sonnenuntergang allmählich, während sie ihre Wärme verlieren, in Nebel, Tau und Eis übergehen. Das augenblickliche Verschwinden der Fixsterne, wenn sie vom dunklen Mondrand bedeckt werden, scheint uns ein wichtiger Einwand gegen diese Hypothese zu sein. 25) Beobachtung von Pallas und Juno, Berechnung ihrer Oppositionen, Elemente der Bahn des Letzteren usw. von Herrn Professor \textsc{Gauss}. Die beiden folgenden Artikel geben die Ephemeriden von Pallas und Juno für 1813 von den Herren \textsc{Nicolai} und \textsc{Wachter}. 28) Noch etwas über den veränderlichen Doppelstern 61 Schwan, Beobachtung des großen Kometen von 1811, Sternbedeckungen und astronomische Nachrichten, von Herrn Professor \textsc{Bessel}. \newpage
29) Astronomische Beobachtungen und Bemerkungen von Herrn Dr. \textsc{Koch} in Danzig. 30) Über den neuen Kometen des Jahres 1812. Der letzte Artikel bringt unter der Überschrift „Vermischte astronomische Nachrichten“ weitere Beobachtungen des großen Kometen von 1811 in Petersburg durch Herrn \textsc{Schubert}, die Preise der astronomischen Instrumente, die Herr \textsc{Baumann} in Stuttgart anfertigt, und verschiedene andere astronomische Notizen. --- Wir schließen diese Anzeige des an Reichhaltigkeit und Interesse stets gleichbleibenden Jahrbuchs mit dem Wunsch, dass der würdige Herausgeber auch künftig bei seinem mühsamen Unternehmen tatkräftig unterstützt werde und uns noch lange jedes Jahr mit der Fortsetzung dieses Jahrbuchs erfreuen möge.
\clearpage
%
\pdfbookmark[1]{Gauß über Burckhardts Mondtafeln}{de-burckhardt1813}
\clearpage
\fancyhead[L]{\small BURCKHARDT. TABLES DE LA LUNE.}
\SourceLeaf{558}
\begin{center}\small Göttingische gelehrte Anzeigen. 39. Stück. Seiten 388..392. 8. März 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tables astronomiques publiées par le bureau des longitudes de France. Tables de la lune, par} M. \textsc{Burckhardt}, \emph{membre de l'institut impérial, du bureau des longitudes de France et de plusieurs autres sociétés savantes. Décembre} 1812. Paris. Bei Madame Courcier. 88 Seiten in Quart.

Die Berechnung der Mondpositionen hat durch die Tafeln von \textsc{Bürg} einen so hohen Grad an Genauigkeit erreicht, dass es ein gewagtes Unternehmen scheint, diese berühmten Tafeln noch übertreffen zu wollen. Die größtmögliche Vollkommenheit der Mondtafeln ist jedoch in vieler Hinsicht so wichtig, dass man einem so geschickten Astronomen wie dem Verfasser der vorliegenden Tafeln für seine Bemühungen um weitere Verbesserungen den größten Dank schuldet. Arbeiten dieser Art verdienen umso mehr Anerkennung, als ihnen statt einiger Monate ganze \emph{Jahre} geopfert werden müssen und sie der Natur der Sache nach nicht mehr durch \emph{glänzende} Erfolge belohnt werden können.

Der Verfasser verfolgte mit seinem Unternehmen zwei Ziele. Zunächst wollte er den Tafeln eine etwas veränderte, bequemere und einfachere \emph{Form} geben. Dazu begnügte er sich nicht damit, die Elemente der Mondtafeln von \textsc{Bürg} umzugießen, sondern legte seinen eigenen Tafeln eine selbst vorgenommene neue Auswertung von mehr als viertausend Beobachtungen zugrunde. Diese Tafeln sind daher als wirklich alleiniges Eigentum von Herrn \textsc{Burckhardt} anzusehen. Er durfte zu Recht hoffen, dass die neuen Tafeln so auch in der \emph{Genauigkeit} einen gewissen Vorsprung gewinnen würden. Das bestätigt tatsächlich der Vergleich von dreihundert Beobachtungen, den das französische Büro der Längengrade sowohl mit den Tafeln von \textsc{Burckhardt} als auch mit denen von \textsc{Bürg} vornehmen ließ. Für 167 in Greenwich und an der kaiserlichen Sternwarte in Paris beobachtete Längen betrug die Summe der Fehlerquadrate nach den Tafeln von \textsc{Burckhardt} $= 4602^{\prime\prime}$, nach denen von \textsc{Bürg} dagegen $= 7083^{\prime\prime}$. Für 137 andere in Paris an der kaiserlichen Sternwarte und an der Militärschule beobachtete Längen betrug die Summe der Fehlerquadrate nach den Tafeln von \textsc{Burckhardt} $4182^{\prime\prime}$, nach denen von \textsc{Bürg} $6439^{\prime\prime}$. Auch die Breiten stimmten, wie der Verfasser versichert, mit seinen eigenen Tafeln besser überein als mit denen von \textsc{Bürg}. Die Größe der Abweichung ist hier jedoch nicht angegeben. Wir hätten die Ergebnisse all dieser Vergleiche gern einzeln abgedruckt gesehen. Dadurch wäre die hohe Vollkommenheit der Mondtafeln, die inzwischen erreicht ist, noch anschaulicher geworden. Außerdem wäre die künftige Prüfung, ob die eine oder andere zusätzliche Gleichung die Tafeln noch verbessert, ungemein erleichtert worden. Überhaupt hätten wir uns in der Einleitung zu diesen Tafeln etwas mehr Ausführlichkeit gewünscht. Zwar sind wir keineswegs für die weitschweifigen Anleitungen, in denen manche Verfasser von Tafeln allgemein Bekanntes bis zum Überdruss wiederholen. Doch scheint es uns ein berechtigter Wunsch, die Besonderheiten neuer Tafeln knapp, aber vollständig und ausdrücklich angegeben zu finden, auch wenn sie sich durch Analyse der Tafeln selbst leicht ermitteln lassen.

Der wichtigste Unterschied zwischen der Form dieser Tafeln und der seit \textsc{Tobias Meyer} von \textsc{Mason}, \textsc{Triesnecker} und \textsc{Bürg} beibehaltenen Form besteht darin, dass ihnen statt der wahren die mittleren Sonnenlängen zugrunde liegen. Auch die Länge des Knotens und das Perigäum werden hier nicht erst durch eine Gleichung korrigiert, die von der Sonnenanomalie abhängt. Die Evektion ist dagegen von den übrigen kleinen Gleichungen getrennt. Die Zahl der kleinen Gleichungen, deren Argumente \SourceLeaf{559}sich alle unabhängig voneinander leicht und unmittelbar aus der Tafel entnehmen lassen, beträgt jetzt 32, einschließlich der Nutation und zweier Störungsgleichungen von Venus und Jupiter. Damit wird das mittlere Argument der Evektion korrigiert. Die Summe dieser 32 Gleichungen und der Evektion korrigiert die Anomalie. Die Summe der 32 Gleichungen, der Evektion und der Mittelpunktsgleichung korrigiert das Argument der Variation. Die Variation ergibt zusammen mit den vorigen 34 Gleichungen und der mittleren Länge die wahre Länge in der Bahn, die dann noch auf die Ekliptik reduziert wird. Bei den Argumenten der Evektion, der Mittelpunktsgleichung und der Variation sowie bei der mittleren Länge ist zugleich die Säkulargleichung zu berücksichtigen. Mit Letzterer ist die bekanntlich empirisch bestimmte kleine Ungleichheit langer Periode in den Epochen für das 19. Jahrhundert zusammengefasst. Für andere Jahrhunderte sind beide nach einer am Schluss hinzugefügten besonderen Tafel getrennt zu berechnen. Für diese kleine Gleichung hält es \textsc{Laplace} jetzt für am wahrscheinlichsten, dass sie dem Kosinus der Summe aus der doppelten Länge des Mondknotens und der Länge des Perigäums proportional ist. Die Periode beträgt demnach 175 Jahre, der Koeffizient wird $= 12^{\prime\prime}5$ gesetzt, und die Gleichung hat ihren Ursprung in einer angenommenen Ungleichheit zwischen der nördlichen und der südlichen Erdhalbkugel. Es ist zu wünschen, dass die Theorie in diesem wichtigen Punkt noch weiter vervollkommnet wird. In den Mondtafeln von \textsc{Bürg} nahm man an, diese Gleichung sei dem Sinus jenes um die dreifache Länge des Sonnenperigäums verminderten Arguments proportional. Ihr Koeffizient wurde $= 14^{\prime\prime}$ angenommen. Bei der Horizontalparallaxe hat sich Herr \textsc{Burckhardt} ganz an die Theorie von \textsc{Laplace} gehalten. Das Verhältnis dieser Parallaxe zum horizontalen Halbmesser des Mondes beruht auf der bei Vollmond beobachteten Dauer der Meridiandurchgänge. --- Am Ende des Werks sind noch zwei von Herrn \textsc{Burckhardt} neu entwickelte Formeln angefügt, die sich mit Vorteil zur Berechnung der Neu- und Vollmonde verwenden lassen.
\clearpage
%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1813 und 1814}{de-connaissance1813}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-559-lower}{}\label{native-559-lower}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 8. Seite 873..876. 3. Juni 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an} 1813, publiée par le bureau des longitudes. Juillet 1811. Paris. 228 Seiten im Oktavformat.

\emph{Connaissance des tems etc.} pour l'an 1814. Avril 1812. 240 Seiten.

Die Tabelle zur geografischen Lage der wichtigsten Orte der Erde ist erneut erheblich umfangreicher geworden, besonders durch die Verwendung der Bestimmungen, die auf den Reisen von \textsc{Dentrecasteaux}, \textsc{Humboldt} und \textsc{Krusenstern} vorgenommen wurden. So enthält der Jahrgang für 1814 über 1600 Einträge und folglich über 100 mehr als der Jahrgang für 1812. Die \emph{Zusätze} zu diesen beiden Jahrgängen sind diesmal nicht zahlreich. Der Jahrgang 1813 enthält nur zwei kurze Aufsätze von \textsc{Laplace}. Im ersten erweitert er die Theorie der sogenannten Methode der kleinsten Quadrate in einem wichtigen Punkt. Mit einer kunstvollen Analyse zeigt er, dass bei der von dieser Methode vorgeschriebenen Kombination der Grundgleichungen der zu befürchtende mittlere Fehler in den Ergebnissen minimal wird, sobald die Anzahl der Grundgleichungen sehr groß ist, wie auch immer das Wahrscheinlichkeitsgesetz der Fehler lautet. Der Verfasser führt diese Untersuchung in seinem kürzlich erschienenen größeren Werk über die Wahrscheinlichkeitsrechnung ausführlicher aus. Der andere Zusatz betrifft die Mondgleichung mit langer Periode. Auf ihre Notwendigkeit hat man aus der Abweichung zwischen den für 1692, 1756, 1779 und 1801 ermittelten Epochen der mittleren Mondlänge \SourceLeaf{560}geschlossen, ohne sie bisher in der Theorie ganz zufriedenstellend nachweisen zu können. In den Mondtafeln von \textsc{Bürg} hatte man sie proportional zum Produkt des Sinus der Größe aus der doppelten Länge des Mondknotens plus der Länge des Mondperigäums minus der dreifachen Länge des Sonnenperigäums angesetzt und ihren Koeffizienten mit $= -14^{\prime\prime}$ angenommen. \textsc{Laplace} gibt nun bekannt, dass er gewichtigere Gründe dafür habe (über die er sich aber nicht näher äußert), sie proportional zum Kosinus der Summe aus der doppelten Länge des Mondknotens und der Länge des Mondperigäums anzusetzen, und bestimmt ihren Koeffizienten mit $= -13^{\prime\prime}96$. (\textsc{Burckhardt} hat in seinen neuen Mondtafeln, wie wir bereits bei deren Besprechung bemerkten. dieselbe Form zugrunde gelegt und den Koeffizienten mit $= -12^{\prime\prime}5$ angenommen.) Wir sehen der ausführlicheren Darstellung der theoretischen Untersuchungen des Verfassers zu dieser heiklen Frage mit Spannung entgegen.

Die Zusätze zum Jahrgang 1814 sind folgende: 1) Über den Ursprung der Kometen, von \textsc{Lagrange}. Der große Geometer (den der Tod inzwischen, wenn auch in hohem Alter, so doch immer noch zu früh den Wissenschaften entrissen hat) dehnt hier die bekannte Hypothese von \textsc{Olbers} über den Ursprung der neuen Planeten auf die Kometen aus. Mit der Eleganz, die man von ihm stets gewohnt war, entwickelt er die Bedingungen, unter denen ein von einem Planeten auf einer Kreisbahn fortgeschleudertes Bruchstück eine parabolische Bahn beschreibt. Wie man sich leicht überzeugt (\textsc{Lagrange} hat es allerdings nicht ausdrücklich gesagt), sind die Grenzen der relativen Geschwindigkeit, mit der der entstehende Komet fortgestoßen wird, $\BareRoot{2}-1$ und $\BareRoot{2}+1$, wobei die Geschwindigkeit des Planeten als Einheit gilt. Bemerkenswert ist aber der hier von \textsc{Lagrange} aufgestellte (ebenfalls leicht zu beweisende) Satz, dass die Geschwindigkeit $\BareRoot{3}$ die Grenze zwischen rechtläufigen und rückläufigen Kometen bildet, sodass ein (in Bezug auf die Bahn des Planeten) rechtläufiger Komet eine kleinere, ein rückläufiger eine größere Geschwindigkeit erfordert. Man stelle sich einen Planeten in einer hundertmal so großen Entfernung wie unsere Erde vor, der durch die Wirkung eines in seinem Inneren plötzlich, aus welcher Ursache auch immer, frei werdenden elastischen Fluids in mehrere Stücke zersprengt würde. Die Explosion müsste nur so stark sein, dass sie eine zwölf- oder fünfzehnmal so große Geschwindigkeit wie die einer 24-pfündigen Kanonenkugel erteilen könnte, um elliptische oder parabolische Kometen in allen möglichen Dimensionen und in \emph{allen möglichen Richtungen hervorzubringen}. Dieser letzten Behauptung müssen wir jedoch widersprechen. Auf diese Weise könnten nur solche Kometen entstehen, deren Knotenlinie auf der früheren Planetenbahn fast mit der Apsidenlinie zusammenfällt, wenn sie in Sonnennähe bis in den Bereich der Erdbahn herabkommen sollen. Unter sämtlichen bisher berechneten Kometenbahnen ist jedoch nur ein kleiner Teil von der Art, dass man die Möglichkeit einer solchen Entstehung zugestehen könnte. Praktisch arbeitende Astronomen werden überhaupt schwerlich geneigt sein, in Kometen, deren gesamtes Aussehen auf eine völlig andere physische Beschaffenheit hindeutet, Bruchstücke fester Planetenkörper zu erkennen. 2) Einige Notizen aus \textsc{Krusenstern}s Reise um die Welt. 3) Eine sehr praktisch angeordnete Tabelle zur Umrechnung der Sternzeit in mittlere Sonnenzeit, von \textsc{Burckhardt}. 4) Auszug aus den meteorologischen Beobachtungen in Paris im Jahr 1809. Am Ende beider Jahrgänge steht wie gewöhnlich das Verzeichnis der Mitglieder des Längenbüros.
\clearpage
%
\pdfbookmark[1]{Gauß über die Mailänder Ephemeriden für 1812 und 1813}{de-effemeridi1813}
\clearpage
\fancyhead[L]{\small EFFEMERIDI ASTRONOMICHE.}
\SourceLeaf{561}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 95. Seite 945..952. 14. Juni 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Effemeridi astronomiche di Milano per l'anno bisestile} 1812 \emph{calcolate da} \textsc{Francesco Carlini e Carlo Brioschi}. \emph{Con appendice.} 1811. Della reale stamperia. Milano. Der Kalender umfasst 124 Seiten, die Zusätze ebenso viele, im Kleinquartformat.

\emph{Effemeridi astronomiche di Milano per l'anno} 1813 usw. 1812. Der Kalender umfasst 95 Seiten, die Zusätze 136 Seiten, im Kleinquartformat.

Die Mailänder astronomischen Ephemeriden sind bei uns wenig bekannt, obwohl sie sowohl durch ihren vorbildlichen Aufbau als auch durch ihre gehaltvollen Zusätze allen vergleichbaren, derzeit erscheinenden Werken Konkurrenz machen. Schade nur, dass sie stets erst kurz vor Beginn des Jahres erscheinen, für das sie bestimmt sind, und deshalb bei uns gewöhnlich erst im Laufe dieses Jahres eintreffen. Wenn sich die Herausgeber doch in dieser Hinsicht Herrn \textsc{Bode} zum Vorbild nähmen! Er lässt seine Jahrbücher immer mehr als zwei Jahre im Voraus erscheinen.

Der Kalender ist folgendermaßen aufgebaut. Neben einem Schlüssel zu den Abkürzungen und einigen Hinweisen zur Zeitrechnung und zu den Kirchenfesten stehen am Anfang eine allgemeine Übersicht der Finsternisse, die scheinbare Schiefe der Ekliptik und die Nutation der Äquinoktialpunkte in Länge, die letzten beiden jeweils einschließlich der Solarnutation. Dann folgen die einzelnen Monate mit je 6 Seiten. Die erste Seite gibt die Mondphasen, die Konjunktionen des Mondes mit Fixsternen, die tatsächlichen Bedeckungen dieser Sterne durch den Mond, enge Konjunktionen der Planeten mit Fixsternen und weitere bemerkenswerte Zeitpunkte im Lauf der Planeten und der Sonne an. Schließlich stehen dort die Finsternisse der Jupitermonde in mittlerer Zeit. Die zweite Seite zeigt den Abstand der Tage vom Jahresanfang, die Wochentage, die mittlere Zeit und die Sternzeit am wahren Mittag, die Sternzeit am mittleren Mittag sowie Sonnenaufgang und Sonnenuntergang. Die dritte Seite enthält die mit größter Sorgfalt auf Zehntelsekunden berechnete Länge der Sonne, ihre Rektaszension im Winkelmaß, ihre Deklination und die Logarithmen ihres Abstands von der Erde mit sechs Dezimalstellen. Die Logarithmen sind für jeden einzelnen Tag angegeben, was ein sehr großer Vorzug gerade dieser Ephemeriden ist. Die vierte und fünfte Seite sind dem Mond gewidmet. Sie geben seine Länge, Breite, Horizontalparallaxe und seinen Durchmesser sowohl für Mittag als auch für Mitternacht an, die Zeiten der Kulmination, des Aufgangs und des Untergangs (nur in Zeitminuten) sowie die Deklination beim Meridiandurchgang in Bogenminuten. Auf der sechsten Seite schließlich sind für jeden Tag des Monats die Konfigurationen der Jupitermonde abgebildet. Dann folgen der Sonnenhalbmesser, die Dauer des Meridiandurchgangs der Sonne und die Länge des Mondknotens von 6 zu 6 Tagen durch das ganze Jahr und anschließend die Bewegungen der einzelnen zehn Planeten. Dass diese in einer einzigen Übersicht für das ganze Jahr zusammengestellt sind und nicht nach einzelnen Monaten aufgeteilt werden, finden wir sehr zweckmäßig. Merkur, Venus und Mars füllen je zwei Seiten, da die Angaben für sie von 6 zu 6 Tagen durch das ganze Jahr fortlaufen. Ceres, Pallas, Juno, Vesta, Jupiter, Saturn und Uranus nehmen nur halb so viel Platz ein, weil die Positionen der ersten vier nur für die Zeit ihrer Sichtbarkeit, die der übrigen nur von 12 zu 12 Tagen angegeben sind. Für jeden Planeten werden auf Minuten genau Länge, Breite, Rektaszension (in Zeitminuten), Deklination, Aufgang, Kulmination und Untergang angegeben. Wenn wir noch einen Wunsch äußern dürften, wäre es der, die Rektaszensionen auf Bogenminuten genau anzugeben (was besonders bei den neuen Planeten wichtig ist) und den Abständen der Planeten von der Erde außerdem eine eigene Spalte zu widmen. Diese Angaben wären besonders für die Berechnung der Aberration sowie für die \SourceLeaf{562}Parallaxe, die scheinbaren Durchmesser und andere Zwecke nützlich. Um dafür Platz zu gewinnen, könnte man je nachdem, ob die Planeten abends oder frühmorgens kulminieren, ihren Aufgang oder ihren Untergang weglassen. Auch könnte die Spalte für die Länge etwas schmaler ausfallen, wenn man die Länge nur in Grad und Minuten statt in Zeichen, Grad und Minuten abdruckte. Wir bemerken noch, dass die Rektaszensionen der Pallas im Jahr 1813 ebenso wie die davon abhängigen Kulminationszeiten wegen eines Rechenfehlers sämtlich falsch sind und dass man für die Rektaszensionen die Komplemente zu 42 Stunden nehmen muss. --- Zuletzt werden noch die Bedeckungen von Fixsternen nach den Rechnungen der Florentiner Astronomen mitgeteilt, so wie sie auch jedes Jahr in der Monatl. Correspondenz abgedruckt werden. Außer diesen regelmäßigen Beiträgen sind dem Kalender für 1812 ein Verzeichnis aller in Mailand sichtbaren Sterne über der fünften Größe beigefügt, nach \textsc{Piazzi} auf 181c reduziert (insgesamt 596), und die \textsc{Gauß}schen Tafeln für Aberration und Nutation zusammen mit einer kleinen Tafel für die Solarnutation.

Unter den \emph{Zusätzen} zum Jahrgang 1812 stehen die Beobachtungen der Zenitdistanzen der Sonne und der Fixsterne im Meridian an erster Stelle, die \textsc{Barnabas Oriani} mit einem neuen Wiederholungskreis angestellt hat. Vorangestellt ist eine lehrreiche Beschreibung des unvergleichlichen Instruments, eines drei Fuß großen \textsc{Reichenbach}schen Kreises mit aufrechter Säule (Preis 3000 Gulden). Die mit diesem Instrument über zwei Jahre hinweg angestellten und in den beiden Jahrgängen 1812 und 1813 abgedruckten Beobachtungen enthalten einen Schatz an Erfahrungen für die Sterndeklinationen, für die Theorie der Sonnenbewegung und für die Theorie der astronomischen Strahlenbrechung. Wir wünschen, dass dieser Schatz bald so umfassend genutzt wird, wie er es verdient. --- Beobachtungen zur Bestimmung der Sonnenwenden und der Schiefe der Ekliptik in den Jahren 1810 und 1811, von \textsc{Angelo Cesaris}. Während \textsc{Oriani} die Wintersonnenwende von 1810 und die Sommersonnenwende von 1811 mit dem drei Fuß großen \textsc{Reichenbach}schen Kreis beobachtete, benutzte \textsc{Cesaris} zum gleichen Zweck den achtfüßigen Mauerquadranten. Die hier mitgeteilten Ergebnisse beider Beobachter stimmen auf einige Zehntelsekunden überein. Wir hätten uns nur noch eine Erklärung gewünscht, auf welchem Weg der Kollimationsfehler des Quadranten ermittelt wurde, den \textsc{Cesaris} für beide Sonnenwenden mit $= -1^{\prime\prime}5$ ansetzt. Auch deuten diese Beobachtungen auf keinen Unterschied der Schiefe zwischen Winter- und Sommersonnenwende hin, wie ihn einige Astronomen gefunden haben wollen. Denn die von \textsc{Cesaris} unter der Annahme gleicher Schiefe abgeleitete Polhöhe $45^{\circ} 28^{\prime} 0^{\prime\prime}20$ stimmt sehr genau mit der auf anderem Weg gefundenen überein. --- Über den Konvergenzgrad der verschiedenen Reihen, die die Ungleichheiten der Mondlänge darstellen, von \textsc{Franz Carlini}. Ein außerordentlich wertvoller Aufsatz! Hier werden drei Ausdrücke für die Mondungleichheiten zusammengestellt. Der erste folgt der Form von \textsc{Tobias Mayer}, nach der die Tafeln von \textsc{Bürg} berechnet sind. Der zweite, von \textsc{Laplace} aus dem ersten abgeleitet, hat die Form, in der die Theorie von \textsc{Laplace} diese Ungleichheiten ergeben hat, also als Funktionen der wahren Mondlänge. Der dritte, von \textsc{Carlini} aus dem ersten berechnet, hat die Form, in die schon \textsc{Lambert} und \textsc{Schulze} die Gleichungen von \textsc{Mayer} und \textsc{Mason} gebracht hatten, also als Funktionen allein der mittleren Bewegungen. Wir würden diese letzte Form allen anderen vorziehen, wenn der Ausdruck auch etwas langsamer konvergiert als die ersten beiden. Es wäre wünschenswert, \emph{alle} seine Koeffizienten unmittelbar aus einigen Tausend Beobachtungen abzuleiten. Das könnten freilich nur die Astronomen mit Vorteil ausführen, denen dabei die Vorarbeiten von \textsc{Bürg} oder \textsc{Burckhardt} zur Verfügung stünden. \textsc{Carlini} hat die Prüfung selbst an 100 aus Sternbedeckungen abgeleiteten Mondpositionen vorgenommen und durchweg gute Übereinstimmung gefunden. Bemerkenswert ist, dass \textsc{Carlini} hier eine neue Gleichung bestätigt, die \textsc{Burckhardt} schon früher aufgestellt, jetzt aber in seine neuen Tafeln nicht aufgenommen hat. Sie kündigt sich zunächst in Form einer Ungleichheit der Exzen\SourceLeaf{563}trizität mit langer Periode an. --- Über den Einfluss von Temperaturänderungen auf die Bewegungen des Pendels, von \textsc{Carl Brioschi}. Der Verfasser hat diese Untersuchung mit größerem methodischem Aufwand durchgeführt, als nötig gewesen wäre. Im Wesentlichen besteht das Ergebnis doch nur darin, dass ein Pendel, dessen Länge sich bei veränderlicher Temperatur ändert, in einem bestimmten Zeitintervall genau ebenso viele Schwingungen ausführt, wie es mit konstanter Länge beim mittleren Thermometerstand ausgeführt hätte. --- Zuletzt noch einige Sternbedeckungen, die \textsc{Carlini} und \textsc{Oriani} in den Jahren 1808 und 1810 in Mailand und Rom beobachtet haben.

Die Zusätze zum Jahrgang 1813 beginnen mit der bereits erwähnten Fortsetzung der mit dem drei Fuß großen \textsc{Reichenbach}schen Kreis beobachteten Zenitdistanzen. --- Über das periodische Schwanken der Gebäude, von \textsc{Angelo Cesaris}. Seit Langem weiß man, wie wenig man sich darauf verlassen kann, dass astronomische Instrumente, die eine feste Aufstellung erfordern, ihre Lage unverändert beibehalten, wenn sie mit den Außenmauern des Gebäudes verbunden sind, besonders in beträchtlicher Höhe über dem Erdboden. Auf diese Mauern wirken Temperatur und Feuchtigkeit unmittelbar ein. Daher ist es wichtig, solchen Instrumenten beim Bau einer neuen Sternwarte zu ebener Erde eine vollkommen feste und von den Außenmauern ganz unabhängige Grundlage zu geben. Die Sternwarte Brera in Mailand, die sonst mit so ausgezeichneten Instrumenten ausgestattet ist, hat diesen Vorzug nicht. Die Schwankungen des Gebäudes zeigen sich am Mauerquadranten und am Passageninstrument sehr deutlich und stark. Wenn der senkrechte Faden des Passageninstruments morgens vor Sonnenaufgang das in 3000 Toisen Entfernung errichtete Meridianzeichen berührt, entfernt sich der Faden anschließend immer weiter nach Osten von diesem Zeichen bis nach Mittag. Dann beträgt der Abstand an heiteren Wintertagen 5 bis 6 Sekunden, an heiteren Sonnentagen aber 30 Sekunden. Unter sonst gleichen Umständen ist die Veränderung bei bedecktem Himmel und nahezu gleichbleibender Temperatur am geringsten oder ganz unmerklich, bei Sonnenschein und starker Temperaturänderung dagegen am größten. --- Über die Formeln für die Parallaxe und die Breite des Mondes, von \textsc{Franz Carlini}, eine Fortsetzung des Aufsatzes im vorhergehenden Band. Ähnlich wie die Formel für die Ungleichheiten der Länge wird die Formel für die Parallaxe in eine andere umgewandelt, die nur von mittleren Bewegungen abhängt. Einen ähnlichen Ausdruck hat \textsc{Carlini} für den Logarithmus der Parallaxe entwickelt. Den Ausdruck für die Breite hat er hingegen nicht auf dieselbe Weise umgeformt, weil er dann viel zu schwerfällig geworden wäre und zu langsam konvergiert hätte. \textsc{Carlini} beschränkt sich darauf, ein sehr einfaches Verfahren anzugeben, mit dem sich Tafeln für die Form von \textsc{Laplace} (in Funktionen der wahren Länge) bequem einrichten lassen. Aus mehreren Gründen hätten wir dennoch gewünscht, dass Carlini auch bei diesem Element, \emph{nur unter Ausschluss der ersten beiden Glieder}
\[
18540^{\prime\prime}25\sin\delta + 12^{\prime\prime}56\sin 3\delta\text{,}
\]
diese Umformung vorgenommen hätte. Dann wäre die Schwierigkeit entfallen, und die Analogie zwischen den Formeln für die Ungleichheiten des Mondes und denen für die Ungleichheiten der Planeten wäre dadurch vollständig geworden. Die Umformung lässt sich indessen leicht nachholen. --- Opposition des Saturn im Jahr 1811, beobachtet von \textsc{Carl Brioschi}. --- Auszug aus den meteorologischen Beobachtungen an der Mailänder Sternwarte im Jahr 1809, von \textsc{Angelo Cesaris}.

\clearpage
%
\pdfbookmark[1]{Gauß über Lindenaus Merkurtafeln}{de-lindenaumercury1813}
\clearpage
\fancyhead[L]{\small MERKURTAFELN.}
\SourceLeaf{564}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 107. Seite 1065..1069. 5. Juli 1813.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Herr \textsc{von Lindenau}, korrespondierendes Mitglied der Königlichen Sozietät der Wissenschaften, hat sich mit seinen Venus- und Marstafeln bereits um die Planetentheorie verdient gemacht. In einem Schreiben vom 20. Juni dieses Jahres an Professor \textsc{Gauß} gab er eine vorläufige Nachricht über eine ähnliche, nicht weniger wichtige dritte Arbeit über den \emph{Merkur}, die er vor Kurzem abgeschlossen hat. Die verdienstlichen Bemühungen von \textsc{Lalande}, \textsc{Oriani} und \textsc{Triesnecker} hatten die Theorie der Merkurbahn zwar bereits zu einem hohen Grad an Vollkommenheit gebracht. Dennoch gab es praktische und theoretische Hilfsmittel, die teils noch nicht benutzt worden, teils neu hinzugekommen waren. Daher war es nicht unwahrscheinlich, dass eine neue Bearbeitung dieses Gegenstands weitere Änderungen und Verbesserungen der vorhandenen Bestimmungen liefern würde, wenn sie sorgfältig alles berücksichtigte, was die heutige Astronomie zu diesem Zweck bietet. Diese Aussicht war zusammen mit der Hoffnung, durch einen genauen Vergleich der theoretisch bestimmten Störungen der elliptischen Merkurbahn mit den aus den Beobachtungen folgenden eine neue und zuverlässige Bestimmung der Venusmasse ableiten zu können, der Hauptgrund, der Herrn \textsc{von Lindenau} zur neuen Bearbeitung des Gegenstands veranlasste. Wir teilen hier nur einige Endergebnisse mit. Die Einzelheiten dieser Untersuchungen werden den Astronomen in einem Werk dargelegt, das in wenigen Wochen unter dem Titel \emph{Investigatio nova orbitae a Mercurio circa Solem descriptae: accedunt tabulae Planetae ex elementis recens correctis et ex theoria gravitatis ill. de la Place constructae, auctore} \textsc{Bernhardo de Lindenau} im Druck erscheint.

Entsprechend dem zuvor angedeuteten Zweck gliedert sich die Untersuchung in vier Abschnitte. In den beiden ersten werden die seit 1631 beobachteten Merkurdurchgänge erörtert und zur Bahnbestimmung verwendet, in den beiden letzten neuere geozentrische Beobachtungen. Auf die Merkurdurchgänge wurden zwei Verfahren angewandt. Erstens ließen sich daraus der Knoten, die Knotenbewegung und die Neigung bestimmen. Zweitens hat die Merkurbahn die Besonderheit, dass alle Durchgänge im selben Knoten nahezu an denselben Punkten der Bahn stattfinden. Dadurch ließen sich die durch die Durchgänge gegebenen heliozentrischen Längen in der Ekliptik auf mittlere Längen in der Bahn reduzieren, ohne dass die Differenzen zweier Längen durch andere Elemente als die mittlere jährliche Bewegung und die jährliche Änderung des Aphels beeinflusst und wesentlich verfälscht werden konnten. Zur Anwendung dieses Verfahrens muss man allerdings die Merkurbahn bereits näherungsweise kennen, wie es hier tatsächlich der Fall war. Für die erste Bestimmung, die vor allem eine genaue Kenntnis der geozentrischen Breite erforderte, konnten nur zwölf Durchgänge benutzt werden. Aus den insgesamt siebzehn Durchgängen, die der Verfasser erörtert und berechnet hat, wurden fünfzehn Kombinationen gebildet, die ihm für die numerische Entwicklung und Anwendung des zweiten Verfahrens am besten geeignet erschienen. Der Vergleich der so erhaltenen jährlichen Änderungen des Knotens und des Aphels mit den theoretischen Änderungen, deren Werte hauptsächlich von der Venusmasse abhängen, lieferte die beiden ersten Gleichungen zur Bestimmung dieser Masse.

Die aus den eben erwähnten siebzehn Durchgängen abgeleiteten heliozentrischen Längen des Merkur dienten zusammen mit hundert von \textsc{Maskelyne} und \textsc{Piazzi} beobachteten geozentrischen Längen dazu, die eigentlich elliptischen Elemente der Merkurbahn zu bestimmen. Da für die Neigung und den Knoten bereits Näherungswerte vorlagen, konnten diese Elemente, die nur geringen \SourceLeaf{565}Einfluss auf die Reduktion haben, zunächst ohne Bedenken unberücksichtigt bleiben. Die Differenzen zwischen den beobachteten und den berechneten Längen wurden als Funktion der Korrekturen der Epoche, der mittleren Bewegung, der Exzentrizität, des Aphels und der Venusmasse ausgedrückt. So entstanden 117 Bedingungsgleichungen, aus denen die Korrekturen der zugrunde gelegten Elemente nach der Methode der kleinsten Quadrate abgeleitet wurden. Daraus ergab sich auch die dritte Gleichung für den Wert der Venusmasse. Bei der Aufstellung der Bedingungsgleichungen aus den geozentrischen Längen waren Vorsicht und Genauigkeit nötig. Bei den größten Elongationen, bei denen Merkur hauptsächlich und fast ausschließlich beobachtet worden ist, wird der heliozentrische Fehler durch die Reduktion auf den geozentrischen Ort stark vermindert. Kleine Fehler in den beobachteten geozentrischen Längen ändern daher die gesuchten Korrekturen der Elemente stark. Der Verfasser glaubt, diesen Einfluss der Beobachtungsfehler durch die Anzahl der Beobachtungen ausgeschaltet und den Einfluss der Sonnenörter auf die berechneten Längen vermieden zu haben, indem er die Sonnentafeln jedes Mal anhand gleichzeitiger Beobachtungen korrigierte.

Mit diesen verbesserten Elementen wurden die beobachteten geozentrischen Breiten auf heliozentrische Breiten reduziert. Aus ihrem Vergleich mit den berechneten Breiten ergaben sich hundert Bedingungsgleichungen, die die Neigung und den Knoten lieferten. Der Wunsch, die Neigung für eine frühere Epoche zu bestimmen und damit aus ihrer beobachteten säkularen Änderung noch eine vierte Gleichung für die Venusmasse zu erhalten, scheiterte am Mangel geeigneter Beobachtungen.

Die Endergebnisse dieser Untersuchungen waren die folgenden.
Setzt man die Venusmasse, wie sie \textsc{Laplace} (Mécan. Céleste T.\,3. p.\,61) annimmt, $= 1$, so ist die verbesserte Masse, wie sie aus den erwähnten drei Gleichungen folgt, $= 1{,}0974 = \frac{1}{849132}$ der Sonnenmasse. Mit dieser Masse wurden alle periodischen und säkularen Störungen berechnet.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l c r@{\;}r@{\;}r@{}}
Epoche 1750, Meridian von Seeberg & $.\;.\;.\;.\;.\;.$ & $253^{\circ}$ & $5^{\prime}$ & $17^{\prime\prime}1$\\
Mittlere jährliche Bewegung & $.\;.\;.\;.\;.\;.\;.\;.$ & $53$ & $43$ & $3.613$\\
Aphel 1750 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $253$ & $33$ & $24.3$\\
Exzentrizität 1800 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$0.2056163$}\\
Große Halbachse & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$0.3870988$}\\
Knoten 1750 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $75^{\circ}$ & $22^{\prime}$ & $0^{\prime\prime}96$\\
Neigung der Bahn 1800 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $7$ & $0$ & $5.9$\\
Säkulare Änderung des Aphels & $.\;.\;.\;.\;.\;.\;.$ & $+1$ & $33$ & $22.9$\\
\quad —\quad —\quad des Knotens & $.\;.\;.\;.\;.\;.\;.\;.$ & $+1$ & $10$ & $15.1$\\
\quad —\quad —\quad der Exzentrizität & $.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$+0^{\prime\prime}791$}\\
\quad —\quad —\quad der Neigung & $.\;.\;.\;.\;.\;.\;.\;.$ & \multicolumn{3}{l}{$+18.380$}\\
\end{tabular}\end{center}

{\rightskip=0pt plus 3em Diese Elemente stellen alle hundert beobachteten geozentrischen Örter, die in die Bedingungsgleichungen aufgenommen wurden, äußerst zufriedenstellend dar. Dasselbe gilt für fünfzig neuere Beobachtungen des Merkur, die \textsc{Bouvard} in Paris und der Verfasser selbst auf der Seeberger Sternwarte anstellten und die nicht zur Bestimmung der Elemente herangezogen wurden. Man ist daher durchaus zu der Hoffnung berechtigt, dass diese Bestimmungen die Bewegungen des Merkur auch in den nächsten Jahrzehnten in Übereinstimmung mit dem Himmel darstellen werden.\par}
\clearpage
%
\pdfbookmark[1]{Gauß über Bessels Arbeit zur Präzession}{de-besselprecession1814}
\clearpage
\fancyhead[L]{\small PRÄZESSION.}
\SourceLeaf{566}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 19. Seite 188..189. 31. Januar 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Die Königliche Akademie der Wissenschaften in Berlin hatte die möglichst genaue Bestimmung der Größe der Präzession zur Preisaufgabe gemacht. Sie hat Herrn \textsc{Bessel} für seine Arbeit darüber den Preis zuerkannt. Tatsächlich hätte niemand diese Bestimmung mit größerem Erfolg vornehmen können als Herr \textsc{Bessel}, der seit sechs Jahren an einer vielseitigen Auswertung der \textsc{Bradley}-schen Beobachtungen gearbeitet hat. Dazu hat er 4585 Sternbestimmungen verwendet. Wir glauben, den Astronomen einen wichtigen Dienst zu leisten, indem wir hier das von ihm gefundene Endergebnis für eine Größe mitteilen, die sie täglich benötigen.

\begin{center}\fontsize{8}{11}\selectfont\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l@{\hspace{4pt}}l@{}}
Lunisolarpräzession $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $= 50^{\prime\prime}35330 - 0^{\prime\prime}0002435890\,(t-1800)$ \\
Beobachtete allgemeine Präzession $.\;.\;.\;.\;.\;.$ & $50.18924 + \mathrm{c}.0002442966\,(t-1800)$ \\
Konstante bei der Präzession in Rektaszension & $46.01058 + 0.0003590677\,(t-1800)$ \\
Konstante bei der Präzession in Deklination $.\;.$ & $20.04966 - 0.0002135621\,(t-1800)$ \\
\end{tabular}\end{center}

Die Bewegungen an einigen Punkten des Himmels sollen nach einer Beobachtung von \textsc{Triesnecker} auf eine ungleiche Präzession hindeuten. Herr \textsc{Bessel} hat keine deutliche Spur dieser Erscheinung bemerkt.
\clearpage
%
\pdfbookmark[1]{Gauß über die Philosophical Transactions von 1813}{de-philosophical1813}
\clearpage
\fancyhead[L]{\small PHILOSOPHICAL TRANSACTIONS.}
\GaussNewcommand{\ObservedWollastonDenominator}{\hbox{\vrule width0pt height4.600000bp depth0pt\pdfliteral{q 0 g 2.453333 4.600000 m 2.146667 4.293333 l 2.453333 3.986667 l 2.453333 3.373333 l 1.840000 2.760000 l 1.226667 2.760000 l 1.226667 2.453333 l 0.613333 1.840000 l 0.306667 1.840000 l 0.000000 1.533333 l 0.000000 0.613333 l 0.613333 0.000000 l 3.373333 0.000000 l 3.986667 0.613333 l 3.986667 0.920000 l 4.293333 1.226667 l 4.293333 1.533333 l 3.986667 1.840000 l 3.986667 2.146667 l 3.680000 2.146667 l 3.373333 2.453333 l 3.373333 3.066667 l 3.680000 3.373333 l 3.680000 3.986667 l 3.066667 4.600000 l h 1.226667 2.146667 m 1.533333 2.453333 l 1.840000 2.453333 l 2.453333 1.840000 l 2.453333 1.226667 l 1.840000 0.613333 l 1.226667 1.226667 l h f* Q}\kern4.293333bp}}

\hypertarget{native-566-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 27. Seite 269..272. 14. Februar 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Philosophical Transactions of the Royal Society of London} for the Jear 1813. IV und 304 Seiten. Meteorological Journal und 8 Seiten Register im Quartformat.

\emph{Beobachtung der Sommersonnenwenden von} 1812 \emph{und} 1813 \emph{und der Wintersonnenwende von} 1812 \emph{auf der Königlichen Sternwarte in Greenwich}, von J. \textsc{Pond} (drei Aufsätze). Das Instrument für diese Beobachtungen ist ein von \textsc{Troughton} gefertigter Mauerkreis von sechs Fuß, den Herr \textsc{Pond} später ausführlich zu beschreiben verspricht. Aus den wenigen Angaben, die hier über ihn mitgeteilt werden, geht hervor, dass seine Besonderheit darin besteht, die Bögen des Himmelsmeridians ohne Bezug zum Zenit zu messen. Deshalb hat er weder ein Bleilot noch eine Libelle. Die Bestimmung der Lage des Zenitpunkts im Meridian bleibt allein dem Zenitsektor vorbehalten. Die hier gerühmte Genauigkeit der Messungen mit diesem Instrument, das einer über Paris erhaltenen privaten Nachricht zufolge 1600 Guineen kosten soll, scheint für diesen Teil der praktischen Astronomie eine neue Epoche zu versprechen. Die Tabelle gibt die Ergebnisse dieser Bestimmungen für die mittlere Schiefe der Ekliptik an.

\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l c r@{\;}r@{\;}r@{}}
Sommersonnenwende von 1812 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23^{\circ}$ & $27^{\prime}$ & $50^{\prime\prime}5$\\
Wintersonnenwende von 1812 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23$ & $27$ & $47.35$\\
Sommersonnenwende von 1813 & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $23$ & $27$ & $49.5$\\
\end{tabular}\end{center}

{\rightskip=0pt plus 3em Bei der Berechnung der Beobachtungen verwendete Herr \textsc{Pond} die Refraktionstafeln von \textsc{Bradley}.\par}

\emph{Verzeichnis der Nordpolabstände von} 44 \emph{der bedeutendsten Fixsterne} für den Beginn des Jahres 1813 und in einem späteren Aufsatz \emph{ein ähnliches Verzeichnis für} 84 \emph{Fixsterne}, von J. \textsc{Pond}. Das erste dieser \SourceLeaf{567}Verzeichnisse war auch in Deutschland schon früher bekannt geworden. Das zweite ist als erweiterte und verbesserte Ausgabe anzusehen. Die Zahl der Beobachtungen, auf denen diese Bestimmungen beruhen, reicht bei einigen Sternen bis 100, beim Polarstern sogar bis 200. Bei einigen der bedeutendsten Sterne gibt Herr \textsc{Pond} zugleich die Ergebnisse der einzelnen Beobachtungsreihen an (jeweils zehn Beobachtungen). Ihre Übereinstimmung zeugt von der Vortrefflichkeit des Instruments und übertrifft alles bisher in dieser Art Bekannte. Bei vielen Sternen hielt Herr \textsc{Pond} seine Bestimmung bis auf $\frac{1}{4}$ Sekunde für zuverlässig, soweit sie allein vom Instrument abhängt. Eine Auswahl von 30 der bedeutendsten Sterne nördlich des Äquators hat Herr \textsc{Pond} noch in einem eigenen Verzeichnis zusammengestellt, das er Normalkatalog (Standard catalogue) nennt. Als Gegenstück zu \textsc{Maskelyne}s Katalog für die Rektaszensionen will er es immer weiter vervollkommnen.

Mit der praktischen Astronomie hängen auch zwei Aufsätze von \textsc{William Hyde Wollaston} zusammen. Der erste beschreibt ein Verfahren zum Ziehen äußerst feiner Metalldrähte. Dazu bringt man einen Draht aus Gold oder Platin ins Innere eines zunächst dicken Silberdrahts (indem man entweder den Silberdraht hohl bohrt oder den Platindraht in einer Form mit geschmolzenem Silber umgießt), zieht diesen Doppeldraht auf bekannte Weise aus und löst schließlich das Silber mit warmer Salpetersäure wieder ab. Mit Platin gelangen diese Versuche am besten. So erhielt er Fäden von $\frac{1}{1000}$ und $\frac{1}{8000}$ Zoll Dicke, die sich ausgezeichnet zum Einspannen im Brennpunkt astronomischer Fernrohre eigneten. Diese Fäden sind schon viel dünner als die feinsten Spinnenfäden. (Der Rezensent fand durch Messungen, dass die Dicke eines im Brennpunkt eines 16-Zoll-Fernrohrs gespannten Spinnenfadens einen Bogen von $7^{\prime\prime}8$ abdeckte. Demnach wäre dieser Faden $\frac{1}{1630}$ Zoll dick.) Herr \textsc{Wollaston} ging jedoch noch viel weiter und stellte Fäden von fast unglaublicher Feinheit her (wenn auch nur in kurzen Stücken). Für ihre Dicke waren sie immer noch sehr fest. Ein Platinfaden von $\frac{1}{18000}$ Zoll Dicke trug noch $1\frac{1}{3}$ Gran. Um die Dicke so äußerst feiner Gegenstände mit einer gewissen Genauigkeit messen zu können, bediente er sich einer besoneern Vorrichtung, die er im anderen Aufsatz unter dem Namen Single-lens micrometer beschreibt. Ihr wesentlicher Teil ist eine Linse mit sehr kurzer Brennweite ($\frac{1}{12}$ Zoll), in deren Brennpunkt der Gegenstand gebracht wird. Die Öffnung dieser Linse ist so klein, dass neben der Linse in dem Messingplättchen, in das sie gefasst ist, in einem Abstand von $\frac{1}{23}$ Zoll vom Mittelpunkt ein kleines Loch angebracht werden kann. Die Pupille erhält zugleich Licht vom Gegenstand durch die Linse und von einer verschiebbaren Skala durch das Loch. Die Skala wird so weit entfernt, bis der Gegenstand genau einen oder einige ihrer Teilstriche abdeckt. Der Abstand der Skala und die Zahl der Teilstriche bestimmen dann die Größe des Gegenstands.

Hierher gehört auch \emph{Über die Lichtstärke des Cassegrain-Teleskops im Vergleich mit dem Gregory-Teleskop} von H. \textsc{Kater}. Zwei Paare solcher Teleskope, die derselbe Instrumentenbauer (Herr \textsc{Crickmore} in Ipswich) angefertigt hatte, wurden miteinander verglichen. Dabei wurden der Unterschied im Flächeninhalt der großen Spiegel und der Verlust durch die kleineren Spiegel samt ihren Tragarmen berücksichtigt. Bei dem einen Paar verhielt sich die Lichtstärke wie 7 zu 3, beim anderen wie 3 zu 2, beide Male zugunsten des \textsc{Cassegrain}-Teleskops. Beim ersten Paar hatte der Spiegel des \textsc{Cassegrain}-Teleskops den Vorteil einer etwas besseren Politur, beim anderen der des \textsc{Gregory}-Teleskops. Daher glaubt der Verfasser, dass das \textsc{Cassegrain}-Teleskop unter ganz gleichen Umständen etwa doppelt so viel Licht hat wie das \textsc{Gregory}-Teleskop. Wenn wir voraussetzen dürfen, dass die Öffnung, an die das Auge unmittelbar gehalten wurde, in allen vier Teleskopen groß genug war, um das gesamte Licht der großen Spiegel durchzulassen, — der Verfasser geht auf diesen Punkt nicht ein, doch der Rezensent \SourceLeaf{568}hat mehrere \textsc{Gregory}-Teleskope in Händen gehabt, bei denen diese Öffnung zu klein war — dann sind diese Erfahrungen sowohl für den Astronomen als auch für den Physiker höchst bemerkenswert. Man wäre geneigt, der Erklärung des Verfassers zuzustimmen. Er sucht den Grund der sonderbaren Erscheinung darin, dass im \textsc{Gregory}-Teleskop zwei reelle Bilder entstehen, im \textsc{Cassegrain}-Teleskop dagegen nur eines. Daraus schließt er, dass die Kreuzung der Strahlen in einem Punkt oder die Entstehung eines reellen Bildes einen gewissen Lichtverlust bewirkt. Er glaubt, damit hänge vielleicht die Erfahrung zusammen, dass \textsc{Galilei}-Fernrohre unter gleichen Umständen mehr Wirkung erzielen als astronomische Fernrohre.
\clearpage
%
\pdfbookmark[1]{Gauß über Bodes astronomisches Jahrbuch für 1816}{de-bode1816}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-568-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 40. Seiten 393..400. 10. März 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr} 1816, \emph{mit einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus den astronomischen Wissenschaften. Berechnet und herausgegeben von} J.\,E. \textsc{Bode}, königlichem Astronomen und Mitglied der Akademie. 1813. 268 Seiten im Oktavformat.

Das Jahr 1816 zeichnet sich durch eine große Sonnenfinsternis aus (19. November), die in einem Teil Europas für einige Zeit total sein wird, zum Beispiel in Danzig und Warschau. Der Kalender ist in diesem Jahr genauso aufgebaut wie im vorhergehenden. Dem Sonnendurchmesser und der Schiefe der Ekliptik liegen jetzt die neuesten Bestimmungen zugrunde. Bei den Finsternissen der Jupitermonde, die noch nach den Tafeln von \textsc{Wargentin} berechnet sind, ist im Allgemeinen angegeben, wie sich die Unterschiede zwischen diesen Tafeln und denen von \textsc{Delambre} ändern. Die Zahl und der Reichtum der \emph{Zusätze}, die auch diesem Band beigegeben sind, haben uns umso angenehmer überrascht, als wir angesichts der Zeitumstände kaum gehofft hatten, das Jahrbuch überhaupt zur gewohnten Zeit erscheinen zu sehen. Den Anfang macht ein chronologisches Verzeichnis der berühmtesten (verstorbenen) Astronomen seit dem dreizehnten Jahrhundert, ihrer Verdienste, Schriften und Entdeckungen. Darin wird man kaum einen Namen vermissen, der in der Geschichte der Astronomie auch nur irgendwie von Bedeutung ist. — Astronomische Beobachtungen aus den Jahren 1811 und 1812, angestellt an der königlichen Sternwarte in Kopenhagen von Herrn Staatsrat und Ritter \textsc{Bugge}. Oppositionen des Uranus 1811 und 1812, des Saturn 1811 und 1812, der Ceres 1811, der Vesta 1812 und des Mars 1811, Beobachtungen des großen Kometen von 1811, Sternbedeckungen und Finsternisse der Jupitermonde. — Finsternisse der Jupitermonde und Sternbedeckungen, beobachtet an der Sternwarte in Greenwich in den Jahren 1809 und 1810 (aus der gedruckten Sammlung der Beobachtungen \textsc{Maskelyne}s). — Beobachtungen des veränderlichen Sterns $\eta$ im Antinous und Tafeln zur Berechnung seiner größten Helligkeit von Herrn Professor \textsc{Wurm}, eine Fortsetzung des Aufsatzes im Jahrbuch für 1814. Wir wünschen, dass dieser verdiente Astronom uns bald auch mit einer ähnlichen Arbeit über den veränderlichen Stern im Walfisch beschenkt. — Astronomische Beobachtungen aus dem Jahr 1812, angestellt an der königlichen Sternwarte in Berlin. — Beobachtungen der Jupitermonde. — Finsternisse, Sternbedeckungen, Oppositionen der Ceres, Pallas, Juno, Vesta und des Kometen von 1812, beobachtet an der Wiener Sternwarte von Herrn \textsc{Triesnecker}. Meridianbeobachtungen der Ceres und Vesta, des Mars, Saturn und Jupiter aus dem Jahr 1811 von Herrn \textsc{Groombridge}. — Über die Bestimmung der Teilungsfehler eines Spiegelsextanten von Herrn Dr. \textsc{Benzenberg}. Dass man sich auf die absoluten Größen der mit diesen Instrumenten gemessenen Winkel nicht uneingeschränkt verlassen darf, ist wohlbegründet. Dabei kann in ein\SourceLeaf{569}zelnen Fällen offenbleiben, wie viel von dieser Unsicherheit auf wirkliche Teilungsfehler, auf eine geringe Exzentrizität oder darauf zurückgeht, dass die beiden Flächen des großen Spiegels geringfügig von der parallelen Lage abweichen. Das von Herrn B. vorgeschlagene Verfahren, die Fehler des Instruments in einer Tafel zusammenzustellen, lässt sich allerdings nur in sehr ebenen Gegenden anwenden, sofern man nicht zugleich ein Instrument zum Messen kleiner Höhenwinkel hat. Es ist wohl auch nicht überflüssig, dabei zu besonderer Vorsicht zu raten, damit alle Winkel genau von ein und demselben Punkt aus gemessen oder wenigstens auf diesen Punkt reduziert werden. — Verschiedene astronomische Beobachtungen, mitgeteilt von Herrn \textsc{Lee} aus London. Beobachtungen des großen Kometen von 1811 im Ostindischen Ozean an Bord eines Schiffes vom 17. Mai bis zum 15. Juni, ferner verschiedene astronomische Beobachtungen aus Port Jackson in Neuholland und aus Kalkutta. — Astronomische Beobachtungen aus dem Jahr 1812 an der Prager Sternwarte von den Herren \textsc{David} und \textsc{Bittner}. — Beobachtete Zenitabstände der Sonne und Sternbedeckungen in St. Gallen in der Schweiz von Herrn \textsc{von Scherer}. Herr \textsc{Triesnecker} leitet daraus zugleich die geografische Lage dieses Orts ab. — Sichtbare Helligkeitsänderungen des Algol in den Jahren 1814, 1815 und 1816, vorausberechnet von Herrn \textsc{Wurm}. — Beobachtungen des großen Kometen von 1811 vom 6. September bis zum 19. Oktober, Oppositionen des Saturn 1811 und Sternbedeckungen von Herrn \textsc{Derflinger} in Kremsmünster. — Neue Refraktionstafel, aus \textsc{Bradley}s Beobachtungen der Zirkumpolarsterne abgeleitet, von Herrn Professor \textsc{Bessel}. Diese Tafel ist einem Aufsatz des Verfassers im vierten Heft des Königsberger Archivs entnommen. Eine Anleitung zum Gebrauch fehlt, obwohl sie umso nötiger wäre, als das Rechenbeispiel nicht ganz im Sinne des Verfassers ausgeführt ist. — Beobachtungen des großen Kometen im Jahr 1811 mit Bemerkungen über den Aufbau seiner verschiedenen Teile von Herrn Dr. \textsc{Herschel}. Danach folgen Beobachtungen des zweiten Kometen von 1811 mit Bemerkungen über seinen Aufbau vom selben Verfasser. Es handelt sich um Auszüge aus zwei Aufsätzen in den neuesten Bänden der \emph{Philosophical Transactions}. Auf eine ausführliche Besprechung können wir hier umso eher verzichten, als die Originalaufsätze in diesen Blättern bereits früher von einem anderen Rezensenten besprochen worden sind. Wir bemerken daher nur, dass es uns noch viel zu früh scheint, Ergebnisse über die Naturgeschichte dieser bemerkenswerten Himmelskörper festzustellen, so wertvoll \textsc{Herschel}s Beobachtungen dieser Kometen auch sind. Es liegen noch viel zu wenige Beobachtungen vor, und selbst diese sind bei Weitem weniger zuverlässig als astronomische Beobachtungen anderer Art. Nach unserer Überzeugung werden erst die künftigen Jahrhunderte, die die jetzt beobachteten Kometen wiederkehren sehen werden, über das entscheiden können, was jetzt nur eine vage Hypothese sein kann. Herr \textsc{Herschel} stellt unter anderem die Vermutung auf, der Komet von 1807 habe sich, bevor er diesmal sein Perihel erreichte, früher einmal einem anderen Fixstern genähert und sei dadurch gleichsam früher zur Reife gelangt als der von 1811. Er glaubt, die Möglichkeit, dass Kometen andere Sonnen als die unsere umlaufen, werde dadurch sehr wahrscheinlich, dass wir von der großen Zahl der bisher beobachteten erst bei einem einzigen die Wiederkehr mit Gewissheit kennen. Dabei übersieht er aber offenbar, dass nach allen bisherigen Ergebnissen die Umlaufzeiten der Kometen in der Regel eher noch in Jahrtausenden als in Jahrhunderten gemessen werden müssen, dass Kometen erst seit ein paar Jahrhunderten ordentlich beobachtet und ihre Bahnen erst seit wenig mehr als einem Jahrhundert berechnet werden. Was insbesondere den Kometen von 1807 betrifft, so weiß man, dass seine größte Entfernung von der Sonne, ebenso wie die größte Entfernung aller anderen, deren Bahn sich als Ellipse berechnen ließ, gegenüber der Entfernung der nächsten Fixsterne kaum mehr als nichts ist. — Sternbedeckungen, Finsternisse der Jupitermonde, eine Mondfinsternis, Vesta, Uranus und Mars, beobachtet an der Sterwarte in Wilna in den Jahren 1811, 1812 und 1813 von Herrn \textsc{Joh. Sniadecky}. — Beobachtungen des großen Kometen von 1811 an der Sternwarte in Palermo und Berech\SourceLeaf{570}nung seiner Bahnelemente durch Herrn \textsc{Piazzi}, aus dessen gedrucktem Aufsatz. — Aus einem Schreiben von Herrn Professor \textsc{David} in Prag. Es betrifft die abweichenden Ergebnisse, die die Herren \textsc{Vent}, \textsc{Bode} und \textsc{David} zu verschiedenen Zeiten für die Polhöhe der Böhmischen Riesenkuppe gefunden hatten. Darüber steht uns hier natürlich kein Urteil zu. — Nachtrag von Herrn \textsc{von Wisniewsky} zu dem im Jahrbuch für 1813 enthaltenen Verzeichnis der im Jahr 1813 sichtbaren Sternbedeckungen. — Verzeichnis der Länge und Breite von neun der bedeutendsten Fixsterne nach den neuesten Beobachtungen, entnommen aus dem \emph{Nautical Almanac} für 1815. — Geografische Lage verschiedener Orte in Mittelamerika, bestimmt von Herrn \textsc{von Humboldt} (aus seinem \emph{Recueil d'observations astronomiques etc.}). — Projektionsmethode für eine allgemeine Himmelskarte. Sie besteht darin, die Abstände vom Nordpol in der Projektion proportional zu den Tangenten von $\frac{2}{5}$ der Abstände auf der Kugel anzusetzen, während sie bei der stereografischen Projektion bekanntlich proportional zu den Tangenten der halben Abstände auf der Kugel sind. Nach diesem neuen Verfahren hat der Verfasser die Himmelskarte für die neueste Ausgabe seiner geschätzten Anleitung zur Kenntnis des gestirnten Himmels entworfen, deren früheren Ausgaben eine ähnliche Karte in stereografischer Projektion beigegeben war. Er wählte diese Änderung, damit die Grade zum Südpol hin gegenüber den nördlichen weniger unverhältnismäßig anwachsen. Dadurch gehen freilich manche Vorteile der stereografischen Entwurfsart verloren. Das Bild ist dem Original \emph{in den kleinsten Teilen} nicht mehr ähnlich. Alle schief zum Äquator liegenden Kreise werden nicht mehr durch Kreise dargestellt, sondern durch Kurven höherer Ordnung, die sich nur mühsam Punkt für Punkt konstruieren lassen. Die Winkel, unter denen sie sich schneiden, sind nicht mehr gleich denen auf der Kugel. — Geozentrischer Lauf der Pallas vom 1. August 1814 bis zum 1. Februar 1815 und der Vesta vom 18. Oktober 1813 bis zum 9. Juli 1814. — Planetenbeobachtungen an der Sternwarte in Greenwich 1809 und 1810 von Dr. \textsc{Maskelyne}. — Beobachtungen der beiden im Jahr 1813 erschienenen Kometen. Hier sind nur vier Pariser Beobachtungen des ersten Kometen aufgeführt. Über den anderen, den Herr Professor \textsc{Harding} an der hiesigen Sternwarte und zur selben Zeit Herr \textsc{Pons} in Marseille entdeckten, werden nur einige allgemeine Nachrichten gegeben. — Die elliptischen Elemente der Planetenbahnen, für die älteren Planeten aus der dritten Ausgabe der \textsc{Laplace}\emph{'schen exposition du système du monde} (von der 1812 eine vierte Ausgabe erschienen ist), für die neueren nach den neuesten (dem Herausgeber damals bekannten) Bestimmungen von \textsc{Gauss}. Dieser Artikel könnte jetzt schon eine fast vollständige Überarbeitung vertragen, da die Theorien der meisten Planeten seither neu bearbeitet worden sind. — Weitere Beobachtungen des großen Kometen von 1811 mit astronomischen Bemerkungen von Herrn Professor \textsc{Bessel}, eine neue Reduktion der wichtigen Beobachtungen \textsc{von Zach}s zu diesem Kometen im ersten Zweig seiner Bahn. — Beobachtungen des Kometen von 1812 mit den Elementen seiner Bahn von \textsc{Bouvard}. — Methode zur Bestimmung der Abweichung eines Durchgangsinstruments vom Meridian anhand von Beobachtungen der oberen und unteren Kulminationen zweier nördlicher Sterne mit nahezu entgegengesetzter Rektaszension, mit einem Verzeichnis solcher Sterne. Wir halten diese Methode für die zweckmäßigste überhaupt, besonders wenn der eine Stern der Polarstern selbst ist. Wir bemerken nur, dass in diesem Fall der andere Stern ohne Nachteil auch eine nahezu \emph{gleiche} Rektaszension haben darf. — Planetenbeobachtungen an der Pariser Sternwarte im Jahr 1809 von Herrn \textsc{Bouvard} (aus der \emph{Connoissance des tems} für 1812). — Unter den verschiedenen kurzen astronomischen Notizen am Schluss nennen wir hier nur diejenigen, welche die vortrefflichen aus der \textsc{Reichenbach}'sche Werkstatt in München hervorgegangenen astronomischen Instrumenten betreffen, darunter ein 24-füßiger Achromat mit 8 Zoll Öffnung. — Zu diesem Band sind noch zwei Nachträge zu erwähnen. Der erste enthält die Originalbeobachtungen des großen Kometen von 1811, die \textsc{Wisniewsky} im August 1812 angestellt hat, der andere das Fixsternverzeichnis \textsc{Pond}s (wenn auch nicht \SourceLeaf{571}das allerneueste). — Wir können nicht umhin, dem verdienstvollen Herausgeber für den unermüdlichen Eifer zu danken, mit dem er so vielfältiges, für den Astronomen wichtiges Material zusammengetragen hat. Auch dasjenige, was anderen Schriften entnommen ist, die der bei Weitem größten Zahl der Leser jetzt ohnehin meist nicht zugänglich sind, kann nur willkommen sein.
\clearpage
%
\pdfbookmark[1]{Gauß über die Mailänder Ephemeriden für 1814}{de-carlini1814}
\clearpage
\fancyhead[L]{\small CARLINI. EFFEMERIDI ASTRONOMICHE.}
\hypertarget{native-571-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 48. Seiten 475..478. 24. März 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\rightskip=0pt plus 3em \emph{Effemeridi astronomiche di Milano per l'anno} 1814, \emph{calcolate da} \textsc{Francesco Carlini}. \emph{Dalla stamperia reale. Con appendice} 120 und 140 Seiten im Kleinquartformat.\par}

Da wir die zweckmäßige Einrichtung dieser vortrefflichen astronomischen Ephemeriden und die ihnen beigegebenen \emph{ständigen} Artikel bereits bei der Besprechung der früheren Jahrgänge beschrieben haben (siehe Stück 95 vom vorigen Jahr [S. 556 d.\,B.]), beschränken wir uns jetzt auf die Besprechung des Anhangs, der auch in diesem Jahrgang sehr reich ausgestattet ist. Zuerst finden wir die Beobachtungen des ersten Kometen des Jahres 1811 von \textsc{Barnabas Oriani}. Sie reichen vom 29. August 1811 bis zum 21. Januar 1812. Mitgeteilt werden sowohl die ursprünglichen Vergleiche am Äquatorsektor als auch die daraus abgeleiteten Positionen, außerdem parabolische Elemente, die diese Beobachtungen sehr gut, die älteren Beobachtungen \textsc{von Zach}s aber weniger genau darstellen. Was \textsc{Oriani} über das äußere Aussehen dieses bemerkenswerten Kometen sagt, stimmt mit den Beobachtungen anderer Astronomen überein. Er vergleicht ihn auch mit dem Kometen von 1744, der in dieser Hinsicht viel Ähnlichkeit mit dem von 1811 hatte. Doch bemerkt dieser einsichtsvolle Astronom mit Recht, dass die Zahl der mit Fernrohren beobachteten größeren Kometen noch viel zu klein, uns es daher zu heikel sei, auf eine gewisse Ähnlichkeit im äußeren Aussehen von drei oder vier Kometen Theorien gründen zu wollen, die den Ursprung der verschiedenen seltsamen Erscheinungen ihrer Atmosphären und Schweife auf plausible Weise erklären könnten. Am 24. Dezember glaubte \textsc{Oriani}, \emph{mitten} im Nebel des Kometenkopfes zum ersten Mal einen hellen Kern zu bemerken. Da er sich in den folgenden Tagen nicht wieder erkennen ließ, wurde Oriani jedoch wieder unsicher und hielt es für wahrscheinlich, dass der vermeintliche Kern ein Fixstern 9. oder 10. Größe gewesen sei. Es scheint uns deshalb wohl der Mühe wert, an der Stelle, an der der Komet am 24. Dezember stand (Rektaszension $306^{\circ}\,16^{\prime}\,21^{\prime\prime}$, Deklination $1^{\circ}\,54^{\prime}\,6^{\prime\prime}$ nördlich), noch einmal nachzusehen (dieser Teil des Himmels ist zur gegenwärtigen Jahreszeit nicht sichtbar). Darauf folgen ebenso ausführlich die Beobachtungen des zweiten Kometen von 1811 durch denselben Astronomen und parabolische Elemente, die allerdings keine sehr gute Übereinstimmung ergeben. Bekanntlich hat Herr \textsc{Nicolai} die Bahn dieses Kometen als Ellipse berechnet. Sie stellt auch die Beobachtungen von \textsc{Oriani} recht gut dar, obwohl sie bei der Berechnung nicht verwendet worden waren. --- Beobachtungen des Kometen von 1812 von \emph{demselben Verfasser} (vom 1. bis zum 25. September) mit parabolischen Elementen. --- Es folgen in einer Reihe von Aufsätzen mehrere beobachtete Planetenpositionen von \textsc{Oriani} und \textsc{Santini}, auf die wir hier nur kurz eingehen können. Von \textsc{Oriani} stammen die Oppositionen des Uranus 1811, des Mars 1811, der Vesta 1811 und der Vesta 1812, die ersten drei am Mauerquadranten von \textsc{Ramsden}, die vierte am Äquatorsektor. Von \textsc{Santini} in Padua stammen die Opposition der Juno 1810 und die des Uranus 1810, beide am Mauerquadranten von \textsc{Ramsden}. --- \SourceLeaf{572}Sternbedeckungen in den Jahren 1812 und 1813 und die Sonnenfinsternis vom 31. Januar 1813, beobachtet von \textsc{Oriani}, mit einer ausführlichen Berechnung der Bedeckung von $\alpha$ im Stier am 22. Oktober 1812 zur Bestimmung der Fehler der neuen Mondtafeln von \textsc{Burckhardt}. Mancher wird sich freuen, die nötigen Vorschriften hier in eleganter Form zusammengestellt und an einem praktischen Beispiel erläutert zu sehen. Vielleicht wäre allerdings für manche Leser der Hinweis nicht ganz überflüssig gewesen, dass gerade in diesem Fall das Ergebnis für den Breitenfehler der Tafeln nicht sehr genau ausfallen konnte. --- Ein Brief von Herrn \textsc{Joseph Piazzi} an \textsc{Oriani} vom 4. Juli 1812 enthält noch einige Verbesserungen seines großen Sternkatalogs und des kleineren im Libro Sesto della specola astronomica. Er bringt außerdem die erfreuliche Nachricht, dass dieser berühmte Beobachter eine ganz neue Bearbeitung des großen Katalogs bereits fast fertiggestellt hat, die die Astronomen nur mit Ungeduld erwarten können. --- Betrachtungen über die astronomischen Uhren von \textsc{Angelo Cesaris} enthalten neben dem Bekannten einige nicht uninteressante Bemerkungen über verschiedene Änderungen an der Hemmung und an anderen Teilen, die italienische Handwerker erprobt haben. Man würde sich nur wünschen, dass diese Bemerkungen etwas ausführlicher wären. --- Noch einige beobachtete und berechnete Oppositionen der neuen Planeten von \textsc{Francesco Carlini}, nämlich Beobachtungen der Ceres 1811 und 1812 und der Pallas 1811 sowie Berechnungen der Oppositionen der Ceres von 1809, 1811 und 1812, der Vesta 1810, der Juno 1810 und der Pallas 1811. Alle diese Ergebnisse wie auch die oben genannten sind für die Planetentheorie von sehr hohem Wert, da sie von sehr geübten Beobachtern stammen und auf Beobachtungen mit vortrefflichen Instrumenten beruhen. --- Den Schluss bilden die dreijährigen meteorologischen Beobachtungen von \textsc{Cesaris} an der Mailänder Sternwarte (1810---1812). Wir erlauben uns dazu hier nur die eine Bemerkung, dass der in den nördlichen Gegenden Europas so ungewöhnlich heiße Sommer von 1811 in Mailand bei Weitem weniger heiß war. In der zweiten Julihälfte betrug der höchste Thermometerstand nur $25^{\circ}\,4$, und plötzliche Änderungen gab es überhaupt nicht. In Göttingen dagegen stieg das Thermometer im Schatten zum Beispiel am 19. Juli auf $27^{\circ}$ und am 20. sogar auf $29^{\circ}$, um dann auf einmal sehr tief zu sinken. Eine niederschlagende Bemerkung für die Liebhaber allgemeiner Wettertheorien!
\clearpage
%
\pdfbookmark[1]{Gauß über Mollweides Vergil-Deutung}{de-mollweide1814-vi}
\clearpage
\fancyhead[L]{\small MOLLWEIDE. COMMENTATIONES.}
\hypertarget{native-572-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 71. Seiten 705..710. 2. Mai 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius Virgilii, alterius Platonis itemque examinationem duorum mensurarum praeceptorum Columellae. Adjecta est epistola ad v. cl.} J. G. \textsc{Schneider} \emph{de excerptis geometricis Epaphroditi et Vitruvii Rufi scripta ab auctore harum commentationum} \textsc{Carolo Brandano Mollweide}, astron. in acad. Lipsiensi professore. 1813. Leipzig. Bei Cnobloch. 122 Seiten im Oktavformat, dazu eine Kupfertafel.

Je seltener gründliche mathematische Kenntnisse und eine eingehende Vertrautheit mit den Schriftstellern und Sprachen des Altertums in einer Person zusammenkommen, desto willkommener müssen die Aufschlüsse sein, die der gelehrte Verfasser der vorliegenden Aufsätze mithilfe der Mathematik zu verschiedenen dunklen Stellen bei antiken Schriftstellern gibt. Der erste Aufsatz betrifft die bekannte Stelle in Vergils Gedicht über den Landbau zu den Zeiten der beiden Honigernten.

\SourceLeaf{573}\begin{quote}\small Bis gravidos cogunt fetus: duo tempora messis \\ Taygete simul os terris ostendit honestum \\ Pleias, et oceani spretos pede repulit amnes, \\ Aut eadem sidus fugiens ubi piscis aquosi \\ Tristior hibernas coelo descendit in undas.

\hfill Georg. IV. 231---235. \end{quote}

Die meisten Ausleger sind sich einig, dass in den letzten beiden Versen der Herbst gemeint ist, wenn die Plejaden morgens untergehen, und dass daher mit descendit in undas der \emph{kosmische} Untergang gemeint sein muss. Für die Worte sidus fugiens piscis aquosi hat man jedoch eine Fülle verschiedener Erklärungen versucht, ohne dass eine davon allgemeine Zustimmung gefunden hätte. Einige Ausleger haben offen eingeräumt, dass die Worte so, wie sie dastehen, unerklärlich seien. Herr \textsc{Mollweide} hatte seine Auffassung dieser Stelle schon vor geraumer Zeit in der Monatl.\ Corresp. (Mai 1802) vorgetragen. Später legte er anlässlich seiner Ernennung zum Professor der Astronomie in Leipzig in einer eigens gedruckten kleinen Schrift eine Umarbeitung jenes Aufsatzes vor, die jetzt mit weiteren Ergänzungen in der vorliegenden Sammlung erscheint. Unter piscis aquosus versteht er im Unterschied zu den meisten anderen Auslegern, die darin die Fische des Tierkreises sehen, den Südlichen Fisch. Allerdings hat er in den späteren Umarbeitungen einen der Hauptgründe fallen lassen, mit denen er diese Auffassung im ersten Aufsatz gestützt hatte (das Beiwort aquosus, das bei den Fischen des Tierkreises etwas überflüssig zu sein scheine, beziehe sich nämlich auf die Stellung des Sterns erster Größe im Südlichen Fisch am Wasserstrahl des Wassermanns). Vermutlich tat er das, weil es andere Stellen gibt, an denen piscis mit demselben Beiwort eindeutig den Fisch des Tierkreises bezeichnet. Jetzt versteht er dieses Beiwort nur als Anspielung auf die nasse Jahreszeit. Das \emph{Fliehen} der Plejaden vor dem Südlichen Fisch erklärt er damit, dass der kosmische Untergang der Plejaden und der akronychische Aufgang des Südlichen Fisches zeitlich ziemlich nahe beieinanderliegen. Zum Beweis, dass das Bild einer Flucht in diesem Sinne gebraucht werden kann, verweist er auf eine andere Stelle desselben Gedichts.

\enlargethispage{-10\baselineskip}
\begin{quote}\small Vere fabis satio; tum te quoque, Medica, putres \\ Accipiunt sulci, et milio venit annua cura, \\ Candidus auratis aperit quum cornibus annum \\ Taurus, et adverso \emph{cedens} canis occidit astro.

\hfill Georg. I. 215---218. \end{quote}

\noindent Hier hat cedens dieselbe Bedeutung wie fugiens an der obigen Stelle und deutet nach Herrn \textsc{Mollweide} an, wie nahe der Abenduntergang des Hundes und der morgendliche Aufgang des Stiers zeitlich beieinanderliegen. So viel Gelehrsamkeit Herr \textsc{Mollweide} auch zur Stütze seiner Erklärung aufbringt, so kann der Rezensent doch nicht leugnen, dass sie auf ihn immer noch etwas gezwungen wirkt. Er lässt diese Erklärung der zweiten Stelle gern gelten. Wenn der Abenduntergang eines Sterns mit dem morgendlichen Aufgang eines anderen zusammentrifft und dies ein Fliehen des ersten vor dem zweiten genannt wird, erkennt er darin \emph{trotz der verschiedenen} Tageszeiten ein schönes und wahres poetisches Bild. Dasselbe Bild auf den umgekehrten Fall anzuwenden (um den es hier geht), erscheint ihm jedoch hart. Hier geht der fliehende Stern morgens unter, und der Stern, der ihn vertreibt, geht abends auf. Im Frühjahr beginnt das Sternbild des Großen Hundes, das bis dahin jeden Abend am westlichen Himmel geglänzt hatte, ganz unsichtbar zu werden, etwa zu der Zeit, zu der der Stier, der seinerseits eine Weile ganz unsichtbar gewesen war, wieder sichtbar zu werden beginnt und in den frühen Morgenstunden immer mehr den östlichen Himmel schmückt. Was kann man dagegen haben, wenn ein \SourceLeaf{574}Dichter dies ein Fliehen des Hundes vor dem Stier nennt? Aber was bleibt von der Wahrheit und Anschaulichkeit des poetischen Bildes, wenn der Dichter die Plejaden in einer Jahreszeit vor Fomahand fliehen lässt, in der die Erscheinungen tatsächlich in folgender Reihenfolge eintreten? Abends nach Sonnenuntergang, sobald überhaupt Sterne sichtbar werden, sind beide schon aufgegangen, Fohamond freilich fast eine halbe Stunde früher als die Plejaden. Doch Fomahand steigt nur wenig über den Horizont und ist lange vor Mitternacht schon wieder untergegangen, während die Plejaden die ganze Nacht hoch am Himmel glänzen und erst in dem Augenblick unter den Horizont sinken, in dem die Sonne aufgeht. So scheint es, dass die obige Stelle, sofern man sie als Parallelstelle heranziehen darf, eher die Erklärung des Bischofs \textsc{Horsley} stützen würde, der in den letzten beiden Versen den Abenduntergang der Plejaden und den morgendlichen Aufgang der Fische (im Frühjahr) als gleichzeitig ansieht, wenn dieser Auslegung nicht andere, nicht unerhebliche Bedenken im Wege stünden. [Die Besprechungen der zweiten und dritten Abhandlung und die Briefe finden sich in Band IV dieser Werke unter den Anzeigen von Schriften, die Gegenstände aus dem Gebiet der Geometrie behandeln].
\clearpage
%
\pdfbookmark[1]{Gauß über Zachs Beobachtungen zur Anziehung der Berge}{de-zachmontagnes}
\clearpage
\fancyhead[L]{\small ZACH. L'ATTRACTION DES MONTAGNES.}
\hypertarget{native-574-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 210. Seiten 2089..2100. 31. Dezember 1814.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{L'attraction des montagnes, et ses effets sur les fils à plomb ou sur les niveaux des
instrumens d'astronomie, constatés et determinés par des observations astronomiques et
géodésiques faites en} 1810, \emph{à l'ermitage de notre dame des anges, sur le mont de Mimet, et
au fanal de l'isle de Planier près de Marseille; suivis de la description géométrique de la
ville de Marseille et de son territoire. Par le baron} \textsc{de Zach}. 1814.
Avignon. Bei \textsc{Seguin} dem Älteren. XX und 716 Seiten im Großoktavformat.

Die Beobachtungen, die \textsc{Bouguer} und \textsc{Condamine} im Jahr 1738 am Chimborasso und \textsc{Maskelyne} im Jahr 1774 am Shehallien in Schottland zum Einfluss großer Gebirgsmassen auf die Richtung der Schwerkraft angestellt hatten, waren bisher die einzigen direkten Versuche zu diesem interessanten Gegenstand. Die ersteren hatten für die Ablenkung des Lots von seiner natürlichen Richtung $7^{\prime\prime}5$ ergeben, die anderen $5^{\prime\prime}8$. Streng genommen sind aber nur die Beobachtungen in Schottland eindeutig zuverlässig. Die Beobachtungen in Peru sind es keineswegs, da sie unter zu ungünstigen Umständen und mit verhältnismäßig zu unvollkommenen Instrumenten ausgeführt wurden. Angesichts der Bedeutung des Gegenstands und der inzwischen so großen Fortschritte der praktischen Astronomie ist es daher höchst wünschenswert, dass weitere solche interessanten Versuche angestellt werden. Die vorliegende Arbeit eines der führenden Beobachter ist somit als echter Gewinn für die Wissenschaft anzusehen. Das hier besprochene Werk enthält sämtliche zu diesem Unternehmen gehörigen Beobachtungen bis ins kleinste Detail, stellt die angewandten Beobachtungs- und Rechenverfahren ausführlich dar und bietet außerdem zahlreiche sorgfältig berechnete Hilfstafeln, die sich auch anderswo mit großem Vorteil nutzen lassen. Darüber hinaus enthält es eine Fülle verschiedenartiger praktischer Bemerkungen und Urteile sowie gelehrte Notizen und Nebenuntersuchungen. Diesen Vorzug ist man aus den Schriften des Verfassers bereits gewohnt.

\SourceLeaf{575}In der Einleitung führt der Verfasser den Leser zunächst zu dem Standpunkt, von dem aus man das Phänomen der Anziehung der Berge und die Beobachtungen betrachten muss, durch die es sichtbar wird. Dann berichtet er von den einschlägigen bisherigen Erfahrungen und gibt schließlich einen allgemeinen Überblick über seine eigenen Arbeiten. Hier mag es genügen, daran zu erinnern, dass die Schwerkraft nichts anderes ist als die Gesamtwirkung, die alle Bestandteile des Erdkörpers nach dem allgemeinen Anziehungsgesetz auf die Körper an der Erdoberfläche ausüben, verändert durch die Zentrifugalkraft infolge der Erdrotation. Die astronomische Polhöhe, also der Winkel zwischen der Richtung der Schwerkraft und der Äquatorebene, muss daher vom Äquator zum Pol hin regelmäßig und nach Gesetzen zunehmen, die man aus dem Vergleich der verschiedenen Gradmessungen ableitet, sofern man die Erde als regelmäßigen Körper betrachtet. Diese regelmäßige Zunahme wird jedoch dort gestört, wo große Abweichungen der Erdoberfläche von der Normalgestalt merkliche Ablenkungen der Schwerkraft von ihrer natürlichen Richtung hervorrufen. Betrachten wir zwei Orte. An einem von ihnen beeinflusst eine nahe Bergmasse die Richtung der Schwerkraft von Norden nach Süden oder von Süden nach Norden. Am anderen Ort ist der Einfluss derselben Masse entweder nicht mehr merklich oder wirkt in entgegengesetzter Richtung. Die astronomische Beobachtung ergibt dann für den Unterschied der Polhöhen beider Orte einen anderen Wert als die Rechnung aus ihrer gegenseitigen Lage und Entfernung. An dieser Abweichung erkennen wir im ersten Fall die Größe der Ablenkung, im anderen die Summe beider Ablenkungen. Offensichtlich ist also der zweite Fall, der bei \textsc{Maskelyne}s Beobachtungen vorlag, der günstigere. Im ersten Fall ist die Aufgabe doppelt so schwierig, da die ganze Ablenkung immer nur sehr wenige Bogensekunden beträgt und die Beobachtungen daher von größter Genauigkeit sein müssen. Das Gelände, in dem Herr \textsc{von Zach} seine Arbeit ausführte, ließ die Anwendung jenes günstigeren Verfahrens wahrscheinlich nicht zu. Einer seiner beiden Beobachtungspunkte lag am Südhang des Mimet, des höchsten Berges (400 Toisen über der Meeresoberfläche) in einer von Osten nach Westen verlaufenden Reihe von Kalkbergen etwa zwei Meilen nördlich von Marseille. Der andere war der Leuchtturm auf der sehr kleinen Insel Planier, ein paar Meilen südwestlich von Marseille. Am ersten Ort, in 250 Toisen Höhe beim verfallenen Kloster Notre-Dame des Anges, musste der Berg die Richtung der Schwerkraft nach Norden ablenken und dadurch die Polhöhe verringern. Am anderen Ort konnte der Einfluss der Berganziehung wegen der großen Entfernung als unmerklich gelten. Die beobachteten astronomischen Polhöhen mussten also eine kleinere Differenz ergeben als die Rechnung aus der durch geodätische Messungen bestimmten Lage beider Orte, wenn man dabei die regelmäßige Zunahme voraussetzt. Zur Bestimmung der Polhöhen verwendet man gern an beiden Orten dieselben Sterne. Der Unterschied der Polhöhen, auf den es hier allein ankommt, wird dadurch unabhängig von der absoluten Richtigkeit der Sterndeklinationen. Man kann sogar die absoluten Polhöhen außer Betracht lassen und statt ihrer Differenz die Differenz der beobachteten Zenitdistanzen der Sterne verwenden, nachdem man diese von den kleinen periodischen Ungleichheiten befreit und auf denselben Zeitpunkt reduziert hat.

Von den acht Abschnitten, in die Herr \textsc{von Zach} das vorliegende Werk gegliedert hat, enthalten die ersten beiden sämtliche astronomischen Beobachtungen bei Notre-Dame des Anges und auf der Insel Planier. Es waren Beobachtungen dreierlei Art. Man beobachtete die Zenitdistanzen der drei Sterne $\alpha$ Ophiuchus, $\zeta$ Adler und $\alpha$ Adler, ferner Pulversignale zur Bestimmung der Längenunterschiede gegenüber der Sternwarte in Marseille und schließlich Azimute zur Orientierung des Dreiecksnetzes, das die beiden Beobachtungsorte miteinander verband. Die Zeiten \SourceLeaf{576}bestimmte man mit drei Chronometern von \textsc{Emery} mithilfe korrespondierender Sonnenhöhen. Die Zenitdistanzen beobachtete man mit einem zwölfzölligen Vervielfältigungskreis von \textsc{Reichenbach}, die Azimute mit einem achtzölligen Theodoliten desselben Instrumentenbauers. Für Beobachter, die mit Vervielfältigungskreisen arbeiten, ist die hier mitgeteilte allgemeine Reduktionstafel für die außerhalb der Kulmination beobachteten Zenitdistanzen wertvoll. Sie ist genauer und vollständiger berechnet als die Tafeln, die man anderswo findet. Der dritte Abschnitt enthält die terrestrischen Messungen. Eine Basis von 1182,4 Toisen wurde auf der Straße von Marseille nach Aix mit hölzernen Messstangen gemessen, zu deren geringer Veränderlichkeit der Verfasser hier bemerkenswerte Beobachtungen mitteilt. Die horizontalen Winkel der sieben Dreiecke des Netzes, das die beiden Hauptpunkte mit der Basis verband, wurden ebenfalls mit dem Theodoliten beobachtet, meist zehnmal, einige auch öfter. Die größte Abweichung der Summe der drei Winkel in einem Dreieck betrug $4^{\prime\prime}9$. Im vierten Abschnitt leitet der Verfasser aus diesen geodätischen Messungen den Unterschied der Breite und der Länge zwischen den beiden Beobachtungsorten ab. Dabei legt er die sphäroidische Gestalt der Erde, die Abplattung $\frac{1}{310}$ und den Halbmesser des Erdäquators von 3271604 Toisen zugrunde und verwendet die Formeln, die \textsc{Delambre} in den Méthodes analytiques pour la détermination d'un arc du méridien angegeben hat. Der Breitenunterschied ergibt sich zu $12^{\prime}\,3^{\prime\prime}11$, der Längenunterschied zu $15^{\prime}\,46^{\prime\prime}46$. Auch für diese Rechnungen teilt der Verfasser verschiedene Hilfstafeln mit. Im fünften Abschnitt werden die Rechenergebnisse nun mit den Ergebnissen der astronomischen Beobachtungen verglichen. Für den Unterschied der Polhöhen ergaben die Beobachtungen die folgenden Werte.

\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
598 Beobachtungen von $\alpha$ Ophiuchus $.\;.\;.\;.$ & $12^{\prime}\,0^{\prime\prime}84$ \\
518 Beobachtungen von $\zeta$ Adler $.\;.\;.\;.\;.$ & $12\phantom{^{\prime}}\,1.26$ \\
654 Beobachtungen von $\alpha$ Adler $.\;.\;.\;.\;.$ & $12\phantom{^{\prime}}\,1.30$ \\
\end{tabular}\end{center}
\noindent Im Mittel ergaben also 1770 Beobachtungen $12^{\prime}\,1^{\prime\prime}13$, sodass $1^{\prime\prime}98$ als das endgültige Ergebnis für die Wirkung der Anziehung des Mimet am Beobachtungsort Notre-Dame des Anges anzusehen ist. Aus den Beobachtungen der Pulversignale ergaben sich die folgenden Längenunterschiede zwischen der Sternwarte in Marseille und den beiden Orten.

\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Notre-Dame des Anges $.\;.\;.\;.\;.\;.\;.\;.$ & $7^{\prime}\,29^{\prime\prime}25$ \\
Leuchtturm auf der Insel Planier $.\;.\;.\;.$ & $8\phantom{^{\prime}}\,5.70$ \\
\end{tabular}\end{center}
\noindent Der erste Wert beruht auf 63 Beobachtungen an 11 verschiedenen Tagen, der zweite auf 53 Beobachtungen an 12 Tagen (wobei fünf Beobachtungen eines Tages allein deshalb ausgeschlossen wurden, weil ihr Ergebnis, $7^{\prime}\,38^{\prime\prime}1$, von den übrigen zu stark abwich). Der gesamte Längenunterschied zwischen Notre-Dame des Anges und der Insel Planier beträgt nach diesen Beobachtungen also $15^{\prime}\,34^{\prime\prime}95$, oder $15^{\prime}\,35^{\prime\prime}79$, wenn man ihn auf die Punkte reduziert, auf die sich die geodätischen Messungen beziehen. Er ist somit um $10^{\prime\prime}67$ kleiner als nach den geodätischen Messungen oder, wenn man gar keine Beobachtung ausschließt, um $13^{\prime\prime}05$. Man ist jedoch keineswegs berechtigt, auch diesen Unterschied der Anziehung des Berges zuzuschreiben. Vielmehr ist er wenigstens größtenteils auf unvermeidliche Beobachtungsfehler bei der astronomischen Bestimmung des Längenunterschieds zurückzuführen, die von der Zeit abhing und bei weitem nicht den Genauigkeitsgrad der Beobachtungen der Zenitdistanzen erreichen konnte. Im Übrigen war die ganze Längenbestimmung nur eine untergeordnete, für die Hauptaufgabe keineswegs wesentliche Arbeit. Es genügt schon, dass wir daraus lernen, welchen Fehlern bei dem angewandten Verfahren selbst der geübteste Beobachter noch ausgesetzt ist. Ähnliches lehren die Vergleiche der verschiedenen beobachteten Azimute. Überträgt man die auf der Insel Planier bestimmten Azimute auf den Punkt Notre-Dame des Anges, so ergeben sich zwischen \SourceLeaf{577}den so abgeleiteten und den dort unmittelbar beobachteten Azimuten Unterschiede von 7 und 21 Bogensekunden. Diese Abweichungen lassen sich gut erklären, wenn man sie angemessen auf die Azimutbestimmungen und die terrestrischen Winkelbeobachtungen verteilt. Wir kommen jedoch nicht umhin, hier einen kleinen Umstand zu erwähnen, der gerade bei Vergleichen \emph{dieser} Art nicht unwichtig ist. Uns ist aufgefallen, dass beim Zentrieren der Winkel die Abstände der Beobachtungsorte von den Dreieckspunkten, die der Verfasser in Zehntausendsteln einer Toise angibt, ins metrische Maß umgerechnet fast durchweg nur Zehntelmeter, also ganze Dezimeter, ergeben. Das scheint kein Zufall zu sein. Der Verfasser scheint diese Abstände mit einem metrischen Maßstab gemessen und kleinere Teile unbeachtet gelassen zu haben. Bei mehreren Winkeln verändert jedoch ein Fehler von einem Dezimeter (etwa 4 Zoll) die Reduktion um $3^{\prime\prime}$. Für den Hauptzweck des Verfassers ist das freilich sehr unbedeutend. Will man jedoch durch die Übertragung eines Azimuts auf einen anderen, entfernten Ort und den Vergleich mit einem dort unmittelbar beobachteten Azimut neue Aufschlüsse über die Gestalt der Erde gewinnen, so muss man auch bei dieser Zentrierung umso sorgfältiger vorgehen, je größer die Zahl der Zwischendreiecke ist. Der Verfasser selbst empfiehlt mit Nachdruck, eine solche Arbeit mit Instrumenten von \textsc{Reichenbach} auszuführen, und schlägt dafür die Liparischen Inseln vor. Wir wünschen uns nichts mehr, als dass der Verfasser dieses Unternehmen selbst ausführt. Darauf dürfen wir umso mehr hoffen, als er seinen bisherigen Aufenthaltsort gewechselt hat.

Der sechste Abschnitt ist der gehaltvollste des ganzen Werks. Der Verfasser untersucht zunächst, wie sich mögliche Fehler der einzelnen Arbeiten auf das Endergebnis auswirken können. Es ist leicht einzusehen, dass die Beobachtungen der Zenitdistanzen bei weitem der empfindlichste Teil des Ganzen sind. Angesichts des außergewöhnlich kleinen Endergebnisses, dessen Zuverlässigkeit bei diesen Beobachtungen eine Genauigkeit bis auf Bruchteile von Bogensekunden voraussetzt, könnte mancher umso eher Bedenken haben, als der Verfasser selbst früher bei anderer Gelegenheit erklärt hat, dass alle mit Repetitionskreisen bestimmten absoluten Polhöhen stets mit einer Ungewissheit von mehreren Bogensekunden behaftet bleiben. Diese Behauptung beruhte freilich auf der Erfahrung, dass solche mit \emph{verschiedenen} Kreisen ausgeführten Bestimmungen derartige Unterschiede zeigten, während die mit jedem einzelnen Kreis erzielten Ergebnisse untereinander ausgezeichnet übereinstimmten. Bei der vorliegenden Arbeit wurden dagegen alle Beobachtungen mit ein und demselben Instrument angestellt. Sie stimmen untereinander vorzüglich überein, und hier kommt es allein auf kleine Unterschiede an, unabhängig von den absoluten Bestimmungen selbst. Zur weiteren Bestätigung seiner Ergebnisse nutzt Herr \textsc{von Zach} die zahlreichen astronomischen Beobachtungen, die er teils an der Königlichen Sternwarte in Marseille, teils an seinen eigenen Sternwarten La Capellette und St.\ Peyre angestellt hat. Die Unterschiede zwischen den so bestimmten Polhöhen dieser drei Punkte (die durch die Anziehung der Berge nicht mehr merklich beeinflusst werden) und der Polhöhe der Insel Planier stimmen äußerst genau mit den Ergebnissen der geodätischen Messungen überein, durch die er sie mit seinem Dreiecksnetz verbunden hat. Ein ähnlicher Vergleich mit Notre-Dame des Anges führt dagegen wieder mit recht guter Übereinstimmung zu jenem Unterschied von zwei Bogensekunden. Man könnte vielleicht bezweifeln, ob diese Bestätigung zulässig ist, da sich die fünf Polhöhen auf verschiedene Sterne stützen (Notre-Dame des Anges und die Insel Planier auf $\alpha$ Adler, die drei anderen hingegen auf $\alpha$ und $\beta$ im Kleinen Bären). Wenn man aber gebührend berücksichtigt, dass die verwendeten Deklinationen genau diejenigen sind, die Herr \textsc{von Zach} selbst mit eben diesem Instrument an einem nicht sehr viel weiter nördlich gelegenen Ort, in Mailand, bestimmt hat, sieht man leicht, dass dieser Zweifel unbegründet ist, sofern man nur die Voraussetzung gelten lässt, dass \SourceLeaf{578}etwaige Fehler bei den mit dem Kreis bestimmten absoluten Zenitdistanzen für bestimmte Zenitdistanzen unveränderlich und für wenig verschiedene Zenitdistanzen nahezu gleich sind. Wie man auch über die Ursachen der bemerkenswerten Unterschiede urteilen mag, die Herr \textsc{von Zach} mit \emph{verschiedenen} Kreisen gefunden hat, so ist doch nicht zu leugnen, dass sich die beständige Übereinstimmung der mit demselben Kreis gewonnenen Ergebnisse ohne die genannte Voraussetzung nicht erklären lässt. Aus all diesen Gründen darf man annehmen, dass der gefundene Unterschied von 2 Bogensekunden die Anziehung des Mimet tatsächlich sehr genau wiedergibt. Doch wird kein praktischer Astronom bestreiten, dass bei diesem Ergebnis immer noch eine Ungewissheit von einer halben Bogensekunde (wenn nicht mehr) bleibt und sich das Ergebnis also nicht enger eingrenzen lässt als auf $1^{\prime\prime}5$ bis $2^{\prime\prime}5$. Man muss daher bedauern, dass eine so schöne und so sorgfältig ausgeführte Arbeit nur eine so kleine Größe ergeben hat, im Verhältnis zu der die unvermeidliche Ungewissheit so beträchtlich ist. Umso bedauerlicher ist es, dass der zweite Beobachtungsort auf der Insel Planier gewählt wurde und nicht auf der Nordseite unmittelbar am Mimet. Herr \textsc{von Zach} erklärt nicht, was ihn davon abgehalten hat. Ein so einsichtsvoller Astronom hätte jedoch gewiss nicht auf einen Vorteil verzichtet, der die Wirkung vielleicht verdoppelt hätte, wenn das Gelände keine unüberwindlichen Hindernisse geboten hätte. Wäre die Wirkung des Mimet größer ausgefallen, hätten wir uns auch sehr eine vollständigere Kenntnis der räumlichen Abmessungen dieses Berges gewünscht. Unter den gegebenen Umständen wären die Schlüsse, die man daraus auf die relative Dichte des Minet und des ganzen Erdkörpers ziehen könnte, jedoch zu ungenau. Immerhin haben die Messungen von Herrn \textsc{von Zach}, indem sie wenigstens nachweisen, wie außergewöhnlich gering der Einfluss einer so bedeutenden Bergmasse ist, einen wichtigen Nutzen. Sie machen uns etwas misstrauischer gegenüber einer vorschnellen Berufung auf den möglichen Einfluss örtlicher Anziehungen, wenn die Messungen nicht zusammenpassen wollen.

Außer den genannten Untersuchungen enthält der sechste Abschnitt noch die Prüfung einiger Bestimmungen von \textsc{Cassini de Thury} in der Méridienne vérifiée, die von denen des Verfassers merklich abweichen. Viel größere, tatsächlich bis zur Entstellung gehende Fehler finden sich in \textsc{Cassini}s description géometrique de la France und in seiner großen Karte von Frankreich. --- Schließlich gibt der Verfasser noch einen Überblick über die Ergebnisse für die Positionen verschiedener Sterne, die teils aus seiner gegenwärtigen Arbeit, teils aus seinen eigenen früheren Beobachtungen und teils aus einer kritischen Erörterung der Beobachtungen anderer Astronomen folgen. Wir erwähnen hier nur die in vieler Hinsicht so wichtige Rektaszension des Polarsterns, für die \textsc{Mathieu}s Beobachtungen im Jahr 1812 eine Zunahme von 5 Zeitsekunden ergeben haben. Um \textsc{von Zach}s Bestimmung von 1790 damit in Übereinstimmung zu bringen, muss man eine Eigenbewegung voraussetzen. Herr \textsc{von Zach} findet sie durch den Vergleich mit \textsc{Lacaille}s Beobachtungen von 1750 auch vollständig bestätigt und setzt sie auf $+3^{\prime\prime}177$ im Bogen pro Jahr an. (Die genaueste Bestimmung der gegenwärtigen Rektaszension des Polarsterns werden uns die zahlreichen Beobachtungen liefern, die Herr \textsc{von Lindenau} seit fünf Jahren an der Seeberger Sternwarte angestellt hat. Von ihnen können wir schon vorläufig sagen, dass sie die von \textsc{Mathieu} gefundene Zunahme bestätigen.)

\Needspace{13\baselineskip}
Der begrenzte Raum unserer Zeitschrift erlaubt es uns nur, den Inhalt der übrigen Abschnitte von \textsc{von Zach}s Werk kurz zu streifen. Der siebte Abschnitt bestimmt die Höhe der Dreieckspunkte und einiger anderer Orte über dem Mittelmeer. Der achte Abschnitt gibt die Lage vieler Punkte in Marseille und der umliegenden Gegend nach ihrem Abstand vom Meridian und von der Senkrechten dazu an der dortigen Königlichen Sternwarte sowie nach ihrer Länge \SourceLeaf{579}und Breite an. Er enthält darüber hinaus mehrere weitere interessante kritische Untersuchungen über verschiedene Punkte in Marseille, die in der Geschichte der Astronomie bemerkenswert geworden sind. Schließlich gibt Herr \textsc{von Zach} in einem Anhang noch eine neue Berechnung sämtlicher astronomischer Beobachtungen, die \textsc{Maskelyne} am Shehallien angestellt hat. Das von \textsc{Maskelyne} selbst gefundene Endergebnis bleibt dabei unverändert.
\clearpage
%
\pdfbookmark[1]{Gauß über die Mailänder Ephemeriden für 1815}{de-carlini1815}
\clearpage
\fancyhead[L]{\small CARLINI. EFFEMERIDI ASTRONOMICHE.}
\hypertarget{native-579-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 10. Seiten 89..93. 19. Januar 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\setlength{\rightskip}{0pt plus 3em}\emph{Effemeridi astronomiche di Milano per l'anno} 1815 \emph{calcolate da} \textsc{Francesco Carlini}.
\emph{Con appendice. Dalla r.\,c. stamperia di governo.} Mailand 1814. Der Kalender umfasst 128 Seiten, der Anhang 118, im Oktavformat.\par}

Die regelmäßigen Beiträge zu dem astronomischen Kalender, der seine mustergültige Gliederung beibehalten hat, haben wir bei den früheren Jahrgängen besprochen. Diesmal sind sie um einen sehr wertvollen Beitrag ergänzt. Es ist das Verzeichnis der 34 \textsc{Maskelyne}-Sterne aus \textsc{Piazzi}s neuem Katalog, mit der für 1800 und 1850 berechneten Präzession, der Eigenbewegung und den Konstanten, die man zur Berechnung der Aberration und Nutation nach der Methode von Herrn \textsc{von Zach} braucht. So hat man alles beisammen, was zur Bestimmung des scheinbaren Orts für das ganze gegenwärtige und selbst für das vorhergehende Jahrhundert nötig ist. Der Anhang enthält die folgenden wichtigen Abhandlungen. Breite der Sternwarte Brera aus Beobachtungen der Zirkumpolarsterne von \textsc{Barnabas Oriani}. Nach einem gut geschriebenen Überblick über die Beobachtungsverfahren, die in der neueren praktischen Astronomie bis heute nach und nach zur möglichst genauen Bestimmung der Polhöhen eingesetzt wurden, wendet sich der hervorragende Astronom insbesondere der Mailänder Sternwarte zu. Er schildert die verschiedenen Versuche, ihre Polhöhe immer genauer zu bestimmen. Selbst die neuesten Beobachtungen, die \textsc{Carlini} mit einem 16 Zoll großen Repetitionskreis von \textsc{Lenoir} angestellt hatte — demselben, den \textsc{Mechain} in Barcellona und Montjoui verwendet hatte —, ließen noch eine Unsicherheit von einigen Bogensekunden zurück. Seit Ende 1810 besitzt die Sternwarte einen 3 Fuß großen Kreis mit stehender Säule von \textsc{Reichenbach}. Mit ihm wurde im Lauf eines Jahres eine ununterbrochene Reihe von Beobachtungen angestellt, die in den Jahrgängen 1812 und 1813 der Mailänder Ephemeriden vollständig abgedruckt sind. Nun erhalten wir die erste Ausbeute aus diesem reichen Schatz, nämlich die vollständigen Ergebnisse der Beobachtungen des Polarsterns, von $\delta$ in der Kassiopeia und von $\varepsilon$ im Großen Bären. Die Übersicht über die einzelnen Ergebnisse zeigt von Tag zu Tag noch kleine Unterschiede, die mehrere Bogensekunden erreichen. Sie dürften zum Teil auf unvermeidliche Beobachtungsfehler und zum Teil auf Veränderungen in der Atmosphäre zurückgehen, die Barometer und Thermometer nicht anzeigen, sofern man einen Teil der Unterschiede nicht der Bauart des Instruments selbst zuschreiben will. Die Art, wie der Kreis mit der Säule verbunden ist, hat bekanntlich einige Bedenken hervorgerufen. Deshalb wird \textsc{Oriani} noch eine bewegliche Libelle am Kreis selbst anbringen lassen, und es wird höchst interessant sein, die Wirkung dieser Änderung zu sehen. Der Polarstern wurde an 159 Tagen unterhalb des Pols und an 143 Tagen oberhalb des Pols beobachtet. Bemerkenswert ist, dass die Beobachtungen am Tag schlechter miteinander übereinstimmen und zugleich eine kleinere Zenitdistanz ergeben als die Beobachtungen bei Nacht. \textsc{Oriani} hat die Tagbeobachtungen daher ganz ausgeschlossen und aus den übrigen Folgendes abgeleitet
\SourceLeaf{580}
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Polhöhe der Sternwarte Brera $.\;.\;.\;.$ & $49^{\circ}\,28^{\prime}\,0^{\prime\prime}713$ \\
Deklination des Polarsterns für 1811 $.\;.$ & $88\phantom{\circ}\,17\phantom{^{\prime}}\,59.494$ \\
\end{tabular}\end{center}
\noindent Bildete man das Mittel aus \emph{allen} Beobachtungen, so ergäbe sich nach unserer Rechnung
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
Polhöhe der Sternwarte $.\;.\;.\;.\;.\;.\;.$ & $49^{\circ}\,28^{\prime}\,1^{\prime\prime}242$ \\
Deklination für 1811 $.\;.\;.\;.\;.\;.\;.\;.\;.$ & $88\phantom{\circ}\,17\phantom{^{\prime}}\,59.583$ \\
\end{tabular}\end{center}
\noindent \textsc{Oriani} hat dieses Verfahren gewählt, weil er die Unterschiede bei den Tagbeobachtungen besonderen Veränderungen der Atmosphäre zuschreibt. Ein Teil davon mag aber jedenfalls auf die jährliche Parallaxe zurückgehen. Könnten wir äußere Einflüsse außer Acht lassen, die am Tag immer oder wenigstens überwiegend in derselben Richtung wirken, so würden wir dazu neigen, dem Ergebnis unserer Rechnung, einer maximalen Parallaxe in Deklination von $0^{\prime\prime}7$, einiges Gewicht beizumessen. Ihr würde eine Parallaxe in Rektaszension von $1^{\mathrm{s}}5$ in Zeit entsprechen. Diese könnte man umso eher für vertretbar halten, als \textsc{Piazzi} aus den Beobachtungen in Palermo sogar das Doppelte gefunden hat. --- Der Stern $\delta$ in der Kassiopeia wurde bei 95 oberen und 54 unteren Kulminationen beobachtet, $\varepsilon$ im Großen Bären bei 26 oberen und 55 unteren Kulminationen. Die Beobachtungen fanden stets nur nachts oder in der Dämmerung statt. Daher hielt es \textsc{Oriani} hier nicht für nötig, Beobachtungen auszuschließen. Daraus ergab sich die Polhöhe
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
aus $\delta$ in der Kassiopeia $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $45^{\circ}\,28^{\prime}\,0^{\prime\prime}975$ \\
aus $\varepsilon$ im Großen Bären $.\;.\;.\;.\;.\;.\;.$ & $45\phantom{\circ}\,28\phantom{^{\prime}}\,0.\,28$ \\
\end{tabular}\end{center}
\noindent und für 1811 ergaben sich die Deklinationen
\begin{center}\small\begin{tabular}{@{}l@{\hspace{9pt}}r@{}}
von $\delta$ in der Kassiopeia $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $59^{\circ}\,14^{\prime}\,53^{\prime\prime}415$ \\
von $\varepsilon$ im Großen Bären $.\;.\;.\;.\;.\;.\;.$ & $56\phantom{\circ}\,59\phantom{^{\prime}}\,15.\,19$ \\
\end{tabular}\end{center}
\noindent Genau genommen ist diese enge Übereinstimmung allerdings eher ein Beweis für die Güte der bei den Rechnungen verwendeten Refraktionstafel von \textsc{Carlini} als eine Bestätigung der Polhöhe. Wir würden uns wünschen, dass auch diese Tafel regelmäßig in den Ephemeriden erscheint. Zum Schluss fügt \textsc{Oriani} noch ein Verzeichnis der Deklinationen von 3c Zirkumpolarsternen bei (die drei oben genannten mitgerechnet), ohne jedoch die Ergebnisse der einzelnen Beobachtungen für sie anzugeben. Was die Polhöhe betrifft, stimmen, wie uns \textsc{Oriani} versichert, auch alle anderen Sterne bis auf einige Zehntel einer Sekunde mit dem oben angegebenen Ergebnis aus der Beobachtung des Polarsterns überein.

Der \emph{zweite} Aufsatz, ebenfalls von \textsc{Oriani}, bestimmt die Opposition des Mars im Jahr 1813. Dabei hatte \textsc{Carlini} die Rektaszensionen am Mittagsfernrohr, \textsc{Oriani} die Deklinationen am Kreis beobachtet. Als mittlerer Fehler der Marstafeln von \textsc{von Lindenau} ergaben sich geozentrisch $-4^{\prime\prime}8$ in der Länge und $+18^{\prime\prime}8$ in der Breite. --- Darauf folgt eine wertvolle Reihe von Meridianbeobachtungen der Sonne, die \textsc{Angelo Cesaris} von Anfang 1808 bis Ende 1811 am Mauerquadranten angestellt hat. Sie setzt die in den Jahrgängen 1809 und 1810 mitgeteilten Beobachtungen fort. --- Der anschließende Aufsatz von \textsc{Carlini} liefert Tafeln für die Mittelpunktsgleichung der Ceres und für die Reduktion dieses Planeten auf die Ekliptik. Die erste Tafel ist für die Exzentrizität $0.0784$, die zweite für die Neigung $10^{\circ}\,37^{\prime}\,40^{\prime\prime}$ berechnet. Zugleich sind die entsprechenden Änderungen für eine Änderung der Exzentrizität um $0.0001$ und der Neigung um $10^{\prime\prime}$ angegeben. Ähnliche Tafeln für Pallas, Juno und Vesta werden für den nächsten Jahrgang angekündigt. Wir müssen gestehen, dass wir derartige Tafeln für Pallas und Juno nicht ganz zweckmäßig finden können, da die Theorie dieser Planeten doch auch in Zukunft die Form \emph{veränderlicher} Elemente beibehalten muss und die Veränderungen viel zu groß sind, als dass solche Tafeln die Rechnung erleichtern könnten. Um eine Vorstellung von der Größe dieser Veränderlichkeit zu geben, bemerken \SourceLeaf{581}wir, dass die Exzentrizität der Pallasbahn bei der Opposition von 1803 $=0.24554$, bei der Opposition von 1814 hingegen $=0.24135$ war. Bei der gegenwärtigen Art, die Planetenbewegungen zu berechnen, kann man auch auf diese Tafeln sehr gut verzichten. Die meteorologischen Beobachtungen an der Mailänder Sternwarte im Jahr 1813 beschließen den Band. Welch ein glückliches Klima für die praktische Astronomie, in dem man in einem einzigen Jahr 188 heitere Tage zählt!
\clearpage
%
\pdfbookmark[1]{Gauß über Bodes astronomisches Jahrbuch für 1817}{de-bode1817}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-581-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 28. Seiten 265..277. 18. Februar 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr} 1817 \emph{nebst einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus den astronomischen Wissenschaften. Berechnet und herausgegeben von} J. E. \textsc{Bode}, \emph{königlichem Astronomen und Mitglied der Akademie.} Beim Verfasser und in Kommission bei J. E. \textsc{Hitzig}. Berlin 1814. 260 Seiten im Oktavformat, mit einer Kupfertafel.

Im Jahr 1817 gibt es nur zwei Sonnenfinsternisse, die beide in Europa unsichtbar sind. Unter den Erscheinungen, die die besondere Aufmerksamkeit der Astronomen verdienen, heben wir eine sehr enge Begegnung der Venus mit Regulus hervor. Nach der Berechnung von Herrn \textsc{Bode} wird sie am 28. September um $14^{\mathrm{u}}$ Berliner Zeit stattfinden und sich daher im östlichen Teil Europas sehr gut beobachten lassen. Nach Herrn \textsc{Bode}s Rechnung zieht die Venus nur eine Bogenminute südlich am Stern vorbei, sodass es beinahe zu einer wirklichen Bedeckung kommt. Solche Erscheinungen verdienen es, im Voraus so genau wie möglich berechnet zu werden. \emph{Wirkliche} Bedeckungen der helleren Sterne durch die Venus, besonders wenn sie sich näher an der unteren Konjunktion mit der Sonne befindet, würden nach unserer Überzeugung ebenso sehr weite Reisen rechtfertigen wie die Durchgänge der Venus vor der Sonne. Bemerkenswert ist auch eine ebenso enge, aber in Europa unsichtbare Begegnung des Mars mit Saturn am 18. April um $7^{\mathrm{u}}$, die man der Sternwarte in Botanybay zur Beobachtung empfehlen könnte.

Die \emph{Zusätze} zum vorliegenden Band des Jahrbuchs beginnen mit Ephemeriden für Pallas von Herrn \textsc{Nicolai}, für Juno von Herrn \textsc{Möbius} und für Vesta von Herrn \textsc{Gerling}. Es folgen Beobachtungen und parabolische Elemente des zweiten Kometen von 1813 von Herrn Dr.\ \textsc{Olbers}. --- Astronomische Beobachtungen an der Prager Sternwarte im Jahr 1813 von den Herren \textsc{David} und \textsc{Bittner}. Das hier empfohlene Verfahren, die Azimute ohne Heranziehung der Zeit aus einander entsprechenden horizontalen Abständen von einem Stern bei gleichen Höhen zu bestimmen, ist an sich sehr gut. Bei einem Instrument, dessen horizontaler und vertikaler Kreis beide hinreichend groß und fein unterteilt sind, wäre es auch für sehr genaue Bestimmungen geeignet. Verwendet man aber einen Theodoliten, dessen Höhenkreis nur in Bogenminuten unterteilt ist, oder einen Kreis mit einer solchen Teilung des Azimutkreises, so ist natürlich nur eine geringere Genauigkeit zu erwarten. Beim ersten Instrument ließe sich dieser Nachteil zwar vermeiden, wenn man das Fernrohr unverrückt auf der beobachteten Höhe stehen ließe. Dann fiele aber der Vorteil der Vervielfachung weg. Beim Kreis würden sich außerdem kleine Fehler in der Justierung der Querlibelle und in der Ausrichtung der Sichtlinie parallel zur Ebene des Instruments in voller Stärke auf das Ergebnis auswirken. Sie sind kaum ganz zu vermeiden, bleiben aber bei der Verwendung des Instruments für seinen eigentlichen Zweck unschädlich. Diese Fehler lassen sich jedoch aufheben, wenn man am folgenden Tag dieselben Beobachtungen bei entgegengesetzter Lage des Kreises wiederholt, da sie dann \SourceLeaf{582}auch in entgegengesetzter Richtung wirken müssen. --- Weitere Bemerkungen und Zusätze zu den Beobachtungen über $\eta$ Antinous im astronomischen Jahrbuch für 1816 von Herrn Prof.\ \textsc{Wurm}. Dieser geschickte Astronom zog zehn ältere Beobachtungen von \textsc{Pigott} heran, die Herrn \textsc{Wurm} bisher entgangen waren, sowie einige weitere eigene. Mit der Methode der kleinsten Quadrate bestimmte er nun die Periode zu 7,17604 Tagen und die Epoche zu 1800 Januar 4,504. Zugleich werden auf Grundlage dieser Bestimmung neue Tafeln mitgeteilt. --- Mehrere wertvolle astronomische Beiträge von Herrn Prof.\ \textsc{Littrow} in Kasan betreffen die Entwicklung der Mittelpunktsgleichung in eine Reihe und die Theorie der Epizykel. Mit Epizykeln lassen sich, wie der Verfasser sehr gut zeigt, elliptische Bewegungen nicht zugleich in der Länge und im Radiusvektor darstellen. Es geht ferner um ein Verfahren, die Kreisbahn eines Planeten aus zwei Beobachtungen zu bestimmen. Dieses ist allgemeiner und der Form nach einfacher als das vom selben Verfasser im Jahrbuch 1816 entwickelte. Bei mäßigen Bewegungen würde es aber wegen des eingeführten Kosinus dieser Bewegungen in der Anwendung eine geringere Genauigkeit ergeben, obwohl die ganze Aufgabe gegenwärtig freilich nur theoretisches Interesse hat. Dieselbe Bemerkung gilt für die Bestimmung einer geradlinigen Bahn aus vier beobachteten Längen (dieser Aufsatz ist allein durch Druckfehler völlig entstellt). Bei derselben Aufgabe für drei vollständige Beobachtungen wendet der Verfasser die aus der \emph{Theoria motus corporum coelestium} entnommene Lösung auf drei Beobachtungen der Vesta an (die Voraussetzung ist an sich nicht einmal als Näherung zulässig, wie im angeführten Werk, Art. 131, gezeigt wird. Herr \textsc{Littrow} schlägt sie zwar nur vor, um einen neu entdeckten Himmelskörper nach einer kurzen Unterbrechung leichter wiederzufinden. Dafür werden jedoch schon die gewöhnlichen Interpolationsverfahren ausreichen). Herr \textsc{Littrow} gibt ferner eine indirekte Lösung für die Aufgabe, aus den Höhen zweier Sterne die Zeit und die Polhöhe zu finden. Sie ist an sich zweckmäßig und wird noch bequemer, wenn man logarithmische Differenzen verwendet. Außerdem ist anzumerken, dass man, sooft die Stundenwinkel $\alpha$, $\alpha^{\prime}$ kleiner als $90^{\circ}$ sind, $\frac{1}{2}\alpha$ und $\frac{1}{2}\alpha^{\prime}$ besser nach den bekannten Formeln aus ihren Sinuswerten bestimmt. Bei der Berechnung von Zirkummeridianhöhen würden wir das gewöhnliche Verfahren dem neuen vorziehen. Der Gewinn an Genauigkeit ist zu gering, da der Fehler von derselben Ordnung bleibt wie beim gewöhnlichen Verfahren, wenn man sich auf das erste Glied beschränkt. Ebenso ziehen wir bei der letzten Aufgabe zum Erdsphäroid die gleichwertigen endlichen Ausdrücke den hier gegebenen Reihen vor. --- Es folgen astronomische Beobachtungen an der Sternwarte in Wien von den Herren \textsc{Triesnecker} und \textsc{Bürg} und an der Sternwarte in Cremsmünster von Herrn \textsc{Derfflinger}. --- Beobachtungen zur Bestimmung der geografischen Lage von Port Jackson, von Herrn J. \textsc{Oltmanns} aus \textsc{Malaspinas} Papieren berechnet. Hier wird uns Hoffnung auf eine vollständige Bearbeitung sämtlicher Beobachtungen gemacht. --- Die Ideen zur Störungsrechnung nach \textsc{Keppler} von Herrn Prof.\ J. W. \textsc{Pfaff} in Nürnberg scheinen uns doch zu oberflächlich, um irgendein Ergebnis zu liefern. Die hier aufgestellte Form der Störungsgleichungen für Knoten und Neigung (oder vielmehr für ihre differenziellen Änderungen) scheint uns ganz unfruchtbar. Insbesondere folgen daraus keine Beziehungen der Art, die Herr \textsc{Pfaff} annimmt, da zum Beispiel aus den Gliedern $Fxx^{\prime}$ und $Gyy^{\prime}$ Gleichungen mit derselben Periode hervorgehen. --- Beobachtungen an der Wilnaer Sternwarte von Herrn Prof.\ \textsc{Sniadecky}. --- Die Bemerkungen von Herrn Prof.\ \textsc{Bürg} über geografische Ortsbestimmungen in Ungarn, Österreich und Bayern enthalten eine Verteidigung gegen einen Aufsatz in der monatlichen Correspondenz. Dieser hatte insbesondere die in Wien vorgenommene Azimutbestimmung infrage zu stellen versucht. --- Über den Kometen von 1558 von Herrn Dr.\ \textsc{Olbers}. Bisher kannte man von diesem Kometen nur drei Beobachtungen des Landgrafen \textsc{Wilhelm} vom 20., 21. und 23. September und eine von \textsc{Cornelius Gemma} vom 20. September. Diese letzte wich stark von \SourceLeaf{583}der gleichzeitigen Beobachtung des Landgrafen ab. Durch eine sehr glückliche Verbesserung des Textes bei \textsc{Gemma}, indem er distabat eo die statt distabat 20 die liest, löst Herr Dr.\ \textsc{Olbers} diesen Widerspruch auf die befriedigendste Weise. \textsc{Gemma}s Beobachtung gilt nun für den 17. August und ermöglicht wenigstens eine annähernde Bestimmung der Kometenbahn, die hier mitgeteilt wird. --- Einige physikalisch-astronomische Beobachtungen von Saturn, Mars, Mond, Venus und Sonne von Herrn Dr.\ \textsc{Gruithusen} in München geben bemerkenswerte Belege für die Vorzüglichkeit der Fernrohre von \textsc{Fraunhofer}. --- Ebenfalls von Herrn Prof.\ \textsc{Oltmanns} ein Beitrag zur Bestimmung der geografischen Länge von \textsc{Quito} aus verschiedenen Beobachtungen der französischen Akademiemitglieder und die Berechnung der kürzlich zur Sprache gebrachten totalen Sonnenfinsternis in Mirabeau in der Provence am 3. Juni 1239. Herr \textsc{Oltmanns} wendet sie mit Erfolg auf die Bewegung des Mondknotens an. Die in den Tafeln von Herrn \textsc{Oltmanns} angesetzte Bewegung muss demnach um $1^{\prime}40^{\prime\prime}$ auf 100 Jahre verringert werden. Unter Heranziehung zweier anderer ähnlicher Beobachtungen findet Herr \textsc{Oltmanns} für die Verringerung der Bewegung in hundert Jahren im Mittel $1^{\prime}14^{\prime\prime}$. --- Die Tafeln für die scheinbaren Örter des Polarsterns von Herrn Prof.\ \textsc{Bessel} sind für die beobachtenden Astronomen ein außerordentlich wertvolles Geschenk. Es ist schade, dass der Verfasser dabei die neueren Beobachtungen der Rektaszension dieses Sterns durch verschiedene Astronomen noch nicht verwenden konnte. Sie weisen übereinstimmend nach, dass eine Vergrößerung nötig ist (gegenwärtig um etwa 4 Zeitsekunden). Wir hätten uns gewünscht, dass auch die reinen mittleren Positionen für jedes Jahr beigefügt wären, damit man die Bestimmungen anderer Astronomen leichter vergleichen kann. Bemerkungen von Herrn Prof.\ \textsc{Bürg} über die Revision seiner früheren Mondberechnungen. Um seine Mondtafeln nochmals zu verbessern, hat Herr \textsc{Bürg} begonnen, die Beobachtungen in Greenwich seit 1765 mit ihnen zu vergleichen. Wie auch immer die Ergebnisse dieser mühsamen Arbeit ausfallen, sie werden gewiss interessant und lehrreich sein. --- Beobachtungen der Juno und neue Elemente ihrer Bahn, Berechnung der nächsten Opposition der Pallas und andere astronomische Nachrichten von Herrn Prof.\ \textsc{Gauss}. --- Einiges über die Aussicht auf neue Entdeckungen am Himmel durch Fernrohre. Hier werden die Schwierigkeiten dargelegt, die einer weiteren Verbesserung der optischen Instrumente Grenzen setzen. Wir gestehen jedoch, dass wir dadurch noch nicht davon überzeugt sind, dass diese Hindernisse völlig unüberwindlich sind. Inwieweit die hier hervorgehobenen Mängel den Nutzen der Vorschläge mindern oder sogar aufheben, das Fernrohr durch ein Uhrwerk der Bewegung der Sterne folgen zu lassen, müssen wir offenlassen. Auch verstehen wir nicht ganz, wie man auf S.\,218 behaupten kann, dass das ständige Hin- und Herfliegen des Bildes eine ruhige Wahrnehmung \emph{während der wenigen Sekunden seines Durchgangs} unmöglich mache, da die Vorrichtung doch gerade bewirkt, dass das Bild lange im Gesichtsfeld bleibt. Sollte die Erfahrung jedoch das Gewicht dieses Einwands bestätigen, so könnte die Mechanik, wie uns scheint, wohl Mittel finden, auch ohne Zahn und Getriebe. dem Fernrohr eine äußerst sanfte und gleichförmige Bewegung zu geben. Das Haupthindernis für eine weitere Steigerung der Leistung optischer Instrumente dürfte in den atmosphärischen Schwankungen liegen, die umso deutlicher werden, je stärker jene vergrößern. --- Über zwei veränderliche Sterne im Herkules von Herrn Dr.\ \textsc{Koch} in Danzig. Leider ist auch die Danziger Sternwarte, aus der so manche nützliche Beobachtung hervorgegangen ist, ein Opfer der letzten Belagerung geworden. Der in der Anmerkung von Herrn \textsc{Bode} mit $m$ bezeichnete Stern, der noch in keinem Verzeichnis steht, ist übrigens schon von unserem Herrn Prof.\ \textsc{Harding} bestimmt worden und findet sich auf Blatt XVI seiner Himmelskarten. --- Die mittleren Positionen von 28 der bedeutendsten Sterne der Plejaden nach dem neuen Sternkatalog von \textsc{Piazzi}, aus demselben Katalog die mittleren Positionen der 36 \textsc{Maskelyne}-Fundamentalsterne und schließlich die des Polarsterns. Besonders bemerkens\SourceLeaf{584}wert ist bei diesem die aus den Beobachtungen von Herrn \textsc{Cacciatore} folgende Parallaxe in Rektaszension von $2^{\mathrm{s}}885$ in Zeit. Sie scheint uns allerdings zu groß und lässt sich mit den zahlreichen Beobachtungen, die Herr \textsc{von Lindenau} an der Seeberger Sternwarte angestellt hat, nicht vereinbaren. Aus den von \textsc{Oriani} beobachteten Zenitdistanzen hatten wir nur eine halb so große Parallaxe abgeleitet (siehe das 10. Stück dieser Zeitschrift [S. 574 dieses Bandes]), die freilich ebenfalls keine absolute Zuverlässigkeit hat. Die jährliche Eigenbewegung des Polarsterns in Rektaszension findet \textsc{Piazzi} aus dem Vergleich

\begin{center}
\small\begin{tabular}{@{}l@{\hspace{8pt}}c@{\hspace{8pt}}r@{}}
mit Hevel & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+6^{\mathrm{s}}82$\\
Flamstead & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+9.03$\\
La Caille & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+3.96$\\
Bradley & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $+1.62$\\
\end{tabular}
\end{center}
\noindent in Zeit. Herr \textsc{von Zach} hatte aus dem Vergleich der Bestimmungen von \textsc{La Caille} und \textsc{Mathieu} $+3^{\mathrm{s}}177$ gefunden. Es wäre sehr zu wünschen, dass dieser wichtige Gegenstand einmal sorgfältig untersucht würde. Dabei müssten aber vorher alle Originalbeobachtungen auf einheitliche Weise reduziert werden. --- Astronomische Beobachtungen an der Königl Sternwarte in Berlin im Jahr 1813. --- Beobachtungen von Herrn Prof.\ \textsc{Struve} an der Sternwarte in Dorpat in den Jahren 1812, 1813 und 1814. --- Weitere verschiedene Beobachtungen in Cremsmünster. --- Ferner Nachrichten über den Doppelstern 61 Cygni aus \textsc{Piazzi}s Libro sesto del reale osservatorio (wo die bemerkenswerte Eigenbewegung dieses Doppelsterns zuerst mitgeteilt wurde) und aus dem neuen großen Sternkatalog dieses Astronomen. --- Nachweis, dass keiner von acht am Himmel vermissten Fixsternen Ceres, Pallas, Juno oder Vesta war. Wir bemerken hierzu, dass alle diese Sterne bis auf den in der nordlichen Krone bereits im neunten Band der monatlichen Correspondenz (S. 153. 151. 241. 155. 243. 241. 246) erörtert und insbesondere alle hier angeführten Sterne von \textsc{Mayer} aus den Originalpapieren bereits befriedigend erklärt worden sind. ---

Unter den vermischten Bemerkungen und Nachrichten, die wie gewöhnlich am Ende des Jahrbuchs angehängt sind, heben wir hier nur eine hervor. Es ist eine Stelle aus einem Brief von Herrn Dr.\ \textsc{Reche} in Mühlheim am Rhein vom 6. Mai 1814. Dem Brief zufolge hat Herr Prof.\ \textsc{Kramp} während der Blockade von Straßburg das Problem, die Bahn eines Kometen aus drei Beobachtungen zu bestimmen, auf eine neue Weise gelöst. Er hat gefunden, dass alle von ihm berechneten Kometenbahnen, die man bisher für Parabeln gehalten hatte, \emph{ganz gewiss und bestimmt} Hyperbeln sind. Eine solche Ankündigung muss sehr auffallen. Da die Arbeit von Herrn \textsc{Kramp} seitdem in der Juliausgabe der mathematischen Zeitschrift erschienen ist, die seit einigen Jahren in Nimes unter dem Titel Annales de mathématiques pures et appliquées herauskommt, ist dies der Ort, die vorangehende Besprechung mit einer Beurteilung dieser Abhandlung zu verbinden.

Hier kommt es auf zwei Punkte an. Der eine ist der Wert des Verfahrens an sich. Der andere ist die Art seiner Anwendung auf tatsächlich beobachtete Kometen und die Zuverlässigkeit der daraus hervorgehenden Ergebnisse. Wir wollen zuerst einiges über die letzteren Punkte bemerken. In dieser Abhandlung ist nur von der Anwendung auf einen einzigen Kometen die Rede, nämlich auf den von 1781. Aus den Beobachtungen vom 14, 19. und 25. November leitet Herr \textsc{Kramp} eine Hyperbel mit der Exzentrizität $= 4,580652$ und der Periheldistanz $1,048364$ ab. Wer auch nur einige Erfahrung in der Berechnung von Kometenbahnen hat, dem würde schon der kurze Zeitabstand genügen, um die Zuverlässigkeit dieses Ergebnisses zu beurteilen. Wir müssen aber hinzufügen, dass die gefundenen Elemente nicht einmal mit den drei zugrunde liegenden Beobachtungen selbst verglichen werden, geschweige denn an anderen Beobachtungen geprüft werden. Wer eine solche Prüfung selbst vornehmen wollte, dem wird sie zumindest dadurch sehr erschwert, dass Herr \textsc{Kramp} die Berechnung der Elemente nicht einmal zu \SourceLeaf{585}Ende geführt hat, sodass die Länge des Perihels und der Zeitpunkt des Durchgangs fehlen. Wenn man schließlich noch bedenkt, dass die Erdbahn in der ganzen Rechnung als Kreis behandelt wird, wird man es wohl für überflüssig halten, eigens zu untersuchen, ob vielleicht auch in der numerischen Rechnung selbst Fehler gemacht worden sind. Dafür scheint der \emph{bedeutende} Unterschied zwischen dem Wert der Größe
\[
P\!\cdot\!Q^{\prime\prime} - P^{\prime\prime}Q = 0.4614411
\]
und der Summe der beiden Größen
\[
\begin{aligned}
PQ^{\prime} - P^{\prime}Q &= 0.2133547\\
P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime} &= 0.2495918
\end{aligned}
\]
zu sprechen. Diese Summe müsste sich eigentlich, wie aus dem Verfahren folgt, \emph{genau} gleich der ersten Größe ergeben. (Herr \textsc{Kramp} urteilt darüber anders und nennt diesen beträchtlichen Unterschied eine egalité presque rigoureuse, aber wozu mit sieben Dezimalstellen rechnen, wenn man nicht einmal für die dritte einstehen könnte?) Wir sagen \emph{scheint}, weil dieser Unterschied vielleicht eine Folge der Weglassungen auf S. 13 sein könnte.

Wir wenden uns nun dem Verfahren selbst zu. Es wurde schon darauf hingewiesen, dass Herr \textsc{Kramp} (tatsächlich ganz ohne Not) die Exzentrizität der Erdbahn völlig vernachlässigt. Das Wesentliche des Verfahrens lässt sich mit wenigen Worten angeben. Herr \textsc{Kramp} bezeichnet die halbe große Achse der Bahn des Himmelskörpers mit $b$. Die Koordinaten seiner drei Positionen in der Bahn, bezogen auf die Knotenlinie als Abszissenachse, bezeichnet er mit $bP$, $bP^{\prime}$, $bP^{\prime\prime}$ sowie $bQ$, $bQ^{\prime}$, $bQ^{\prime\prime}$. Diese sechs Größen lassen sich bekanntlich leicht aus den Beobachtungsdaten, der Bahnneigung $\beta$ und der Länge des aufsteigenden Knotens $\delta$ bestimmen. Andererseits kombiniert Herr \textsc{Kramp} die Formeln, die sich auf die Gesetze von \textsc{Kepler} beziehen, und setzt die Differenzen der exzentrischen Anomalien ihren Sinuswerten gleich. So findet er, dass die drei Größen
\[
\begin{gathered}
PQ^{\prime} - P^{\prime}Q\\
P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime}\\
PQ^{\prime\prime} - P^{\prime\prime}Q
\end{gathered}
\]
der Reihe nach proportional zu den Zeitabständen $t$, $t^{\prime}$, $t+t^{\prime}$ sind, sodass sich die Gleichung
\[
0 = PQ^{\prime} - P^{\prime}Q + P^{\prime}Q^{\prime\prime} - P^{\prime\prime}Q^{\prime} + P^{\prime\prime}Q - PQ^{\prime\prime}
\]
ergibt, die Herr \textsc{Kramp} eine équation essentielle et très remarquable par sa simplicité nennt. --- Setzt nun Herr \textsc{Kramp} in den beiden Gleichungen
\[
\begin{aligned}
(t+t^{\prime})(PQ^{\prime}-P^{\prime}Q) &= t(PQ^{\prime\prime}-P^{\prime\prime}Q)\\
(t+t^{\prime})(P^{\prime}Q^{\prime\prime}-P^{\prime\prime}Q^{\prime}) &= t^{\prime}(PQ^{\prime\prime}-P^{\prime\prime}Q)
\end{aligned}
\]
für $P$, $P^{\prime}$, $P^{\prime\prime}$, $Q$, $Q^{\prime}$, $Q^{\prime\prime}$ ihre Werte in Abhängigkeit von $\beta$ und $\delta$ ein (wobei $b$ offenbar herausfällt), so erhält er zwei Gleichungen zwischen $\beta$ und $\delta$. Aus diesen leitet er unter Weglassung einiger Glieder durch Elimination von $\beta$ schließlich eine kubische Gleichung für $\operatorname{tang}\delta$ ab. Aus dieser bestimmt man $\delta$, dann aus einer der beiden eben genannten Gleichungen (oder aus beiden) $\beta$, dann die Größen $bP$, $bP^{\prime}$, $bP^{\prime\prime}$, $bQ$, $bQ^{\prime}$, $bQ^{\prime\prime}$. Aus vier dieser Größen bestimmt man schließlich die übrigen Elemente des Kegelschnitts nach Verfahren, die wir der Kürze halber hier übergehen.

Es wird sehr leicht sein, die völlige Unzulässigkeit dieses Verfahrens zu beweisen. An die Stelle der Bewegungsgesetze tritt hier, wie wir sehen, die Proportionalität der mehrmals erwähnten drei Größen zu den Zeitabständen. Die ganze Lösung beruht allein auf dieser Proportionalität oder den beiden ihr gleichwertigen Gleichun\SourceLeaf{586}gen und auf dem Satz, dass die drei Positionen in einer Ebene liegen. Die drei Größen
\[
bb(PQ^{\prime}-P^{\prime}Q), \quad bb(P^{\prime}Q^{\prime\prime}-P^{\prime\prime}Q^{\prime}), \quad bb(PQ^{\prime\prime}-P^{\prime\prime}Q)
\]
sind, wie man sofort bemerken wird, genau die drei in der Theoria motus Corporum Coelestium, Art. 112, mit $n^{\prime\prime}$, $n$, $n^{\prime}$ bezeichneten Größen. Dort wird aber in Art. 114 bewiesen, dass die Abstände von der Erde \emph{linear} bestimmt werden, sobald man das Verhältnis dieser drei Größen als bekannt ansieht. Es ist also ein Fehler, wenn Herr \textsc{Kramp} eine Aufgabe, deren \emph{strenge} Lösung nur eine Gleichung ersten Grades erfordert, auf eine kubische Gleichung zurückführt, und dies selbst unter Vernachlässigung einiger Glieder, bei deren Berücksichtigung das Verfahren von Herrn \textsc{Kramp} sogar eine biquadratische Gleichung ergeben hätte. Noch wichtiger ist aber der zweite Punkt. In Art. 131 des angeführten Werks ist bereits ausführlich bewiesen, dass es unzulässig ist, jene drei Größen $n^{\prime\prime}$, $n$, $n^{\prime}$ \emph{zugleich} proportional zu den Zeitabständen $t$, $t^{\prime}$, $t+t^{\prime}$ zu setzen, da das Ergebnis nicht einmal als Näherung gelten darf.

Falls Herr \textsc{Kramp}, wie es fast scheint, die Theoria motus corporum coelestium nicht kannte, die fünf Jahre vor der Blockade von Straßburg erschienen ist, hätte er sich doch leicht davon überzeugen können, dass sein Verfahren im Kern auf einem Grundsatz beruht, dessen Unhaltbarkeit schon lange bekannt ist. Die drei oben erwähnten Größen sind nämlich, wie man bei einiger Aufmerksamkeit sofort sieht, lediglich die doppelten Flächen der Dreiecke zwischen dem ersten und zweiten, zweiten und dritten, ersten und dritten Radiusvektor. Setzt man also diese drei Größen \emph{zugleich} proportional zu den drei Zeitabständen, so nimmt man lediglich an, dass die drei Positionen des Kometen auf einer Geraden liegen, deren beide Abschnitte zu den Zeitabständen proportional sind. Ebenso ist die sogenannte équation essentielle von Herrn \textsc{Kramp} lediglich die Bedingungsgleichung dafür, dass die drei Positionen auf einer Geraden liegen. Es ist aber seit Langem bekannt, dass diese Voraussetzung beim Kometenproblem einerseits zu einer Lösung führen muss, die nur Gleichungen ersten Grades erfordert, und andererseits selbst als Näherung unzulässig ist. Einen ebenso gründlichen wie klaren Beweis findet man insbesondere in der vortrefflichen Schrift von \textsc{Olbers}, die Herr \textsc{Kramp} selbst in der vorliegenden Abhandlung anführt.
\clearpage
%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1816}{de-connaissance1816}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\GaussNewcommand{\ObservedVenusFraction}{\hbox{\vrule width0pt height7.600000bp depth0pt\pdfliteral{q 0 g 0.205405 4.313514 m 0.000000 4.108108 l 0.000000 3.902703 l 0.205405 3.697297 l 0.821622 3.697297 l 1.027027 3.902703 l 1.232432 3.902703 l 1.437838 3.697297 l 1.437838 3.286486 l 1.232432 3.081081 l 1.027027 3.081081 l 0.821622 2.875676 l 0.821622 2.054054 l 1.232432 1.643243 l 1.232432 1.232432 l 1.027027 1.027027 l 1.027027 0.205405 l 1.232432 0.000000 l 1.437838 0.000000 l 1.643243 0.205405 l 1.848649 0.205405 l 2.054054 0.000000 l 2.464865 0.000000 l 2.670270 0.205405 l 2.875676 0.205405 l 3.697297 1.027027 l 3.697297 2.670270 l 3.081081 3.286486 l 3.081081 3.697297 l 3.286486 3.902703 l 3.697297 3.902703 l 3.902703 3.697297 l 4.724324 3.697297 l 4.929730 3.902703 l 4.929730 4.108108 l 4.724324 4.313514 l 3.286486 4.313514 l 3.081081 4.108108 l 1.027027 4.108108 l 0.821622 4.313514 l h 2.259459 7.600000 m 1.027027 6.367568 l 1.027027 6.162162 l 1.232432 5.956757 l 1.437838 5.956757 l 1.848649 5.545946 l 1.848649 5.135135 l 2.259459 4.724324 l 2.875676 4.724324 l 3.081081 4.929730 l 3.081081 5.135135 l 2.875676 5.340541 l 2.875676 7.394595 l 2.670270 7.600000 l h f* Q}\kern4.929730bp}}

\hypertarget{native-586-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 40. Seiten 385..396. 11. März 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour
l'an} 1816; \emph{ publiée par le bureau des longitudes.} Paris. Bei der Witwe Courcier. November 1813. 360 Seiten im Großoktavformat.

Wir übergehen den astronomischen Kalender und die regelmäßig erscheinenden Artikel mit Stillschweigen und besprechen nur die \emph{Zusätze}, die seit mehreren Jahren fast ganz gefehlt hatten und im vorliegenden Jahrgang wieder zahlreich und interessant sind. Zuerst kommt ein bemerkenswerter Aufsatz über die Kometen von Graf \textsc{Laplace}. Dieser große Geometer spricht sich hier für die Hypothese aus, nach der jene wunderbaren Himmelskörper durch Verdichtung desselben Stoffs entstehen, der die Nebelsterne bildet und im ganzen Weltraum so allgemein verbreitet zu sein scheint. Demnach stünden die Kometen zu unserem Sonnensystem nur in derselben zufälligen Beziehung wie die \SourceLeaf{587}Meteoriten nach Ansicht einiger Naturforscher zur Erde. Gelangen sie so weit in den Bereich unserer Sonne, dass deren Anziehung überwiegt, so werden sie gezwungen, elliptische oder hyperbolische Bahnen um sie zu beschreiben. Daraus erklärt sich von selbst die große Vielfalt oder vielmehr die völlige Regellosigkeit in der \emph{Lage} der beobachteten Kometenbahnen. Nur scheint sich ein Einwand gegen diese Hypothese daraus zu ergeben, dass wir unter allen bisher berechneten Bahnen, deren Zahl schon weit über hundert liegt, noch keine einzige eindeutig hyperbolische erkannt haben. Denn die Art des Kegelschnitts hängt von der ursprünglichen Geschwindigkeit des Kometen an der Stelle ab, an der er in die Sphäre der überwiegenden Sonnenanziehung eintritt, und es scheint sich ebenso gut eine Hyperbel wie eine Ellipse ergeben zu können. Der Aufsatz soll nun mit den Mitteln der strengen Wahrscheinlichkeitsrechnung beweisen, dass unter den Bahnen aller Kometen, die uns nahe genug kommen, um beobachtet werden zu können, nur ein äußerst geringer Teil Hyperbeln mit einer so kleinen Achse sind, dass sie anhand der Beobachtungen als Hyperbeln erkannt werden können. Für das Verhältnis der Wahrscheinlichkeit einer solchen Hyperbel, deren große Halbachse 100 Radien der Erdbahn nicht übersteigt, zur Wahrscheinlichkeit der übrigen Fälle, nämlich einer Hyperbel mit größerer Achse, einer Parabel oder einer Ellipse, findet \textsc{Laplace} den Ausdruck (I)
\[1 : \frac{\pi-2}{10}\BareRoot{\frac{r(r+200)}{2D}} - 1\]
Dabei bezeichnet $\pi$ den halben Kreisumfang bei einem Radius von 1, $D$ den größten Perihelabstand für noch beobachtbare Kometen und $r$ den Radius der Sphäre der überwiegenden Sonnenanziehung. Setzt er hier $r = 100000$, $D = 2$, Voraussetzungen, die man ohne Weiteres gelten lassen kann, so ergibt sich, dass man 56 gegen 1 darauf wetten könnte, dass unter hundert beobachteten Kometenbahnen keine erkennbare Hyperbel vorkommt. Dabei wird vorausgesetzt, dass alle Perihelabstände von 0 bis 2 gleich möglich sind. Nimmt man an, dass die Wahrscheinlichkeit mit zunehmendem Perihelabstand immer weiter abnimmt, so wird das obige Verhältnis noch größer. Unter einer sehr plausiblen Hypothese für die abnehmende Wahrscheinlichkeit bei zunehmendem Perihelabstand berechnet \textsc{Laplace}, dass man 82 gegen eins darauf wetten könnte, dass unter hundert beobachteten Bahnen keine erkennbare Hyperbel vorkommt.

Die Bedeutung des Gegenstands und der Name des Verfassers rechtfertigen es, bei einem Aufsatz von nur wenigen Seiten länger zu verweilen. Das Vorstehende sollte nur historisch über seinen Inhalt und Zweck berichten. Was wir noch hinzufügen, ist nur für diejenigen unserer mathematischen Leser bestimmt, die den Aufsatz selbst studieren und vor sich haben. So gern wir der Hypothese selbst den Vorzug vor allen anderen geben, die über diese rätselhaften Himmelskörper aufgestellt worden sind, namentlich vor der von \textsc{Lagrange} in der Connaissance des tems für 1814, müssen wir doch zum mathematischen Teil des Aufsatzes zwei Anmerkungen machen. Erstens scheint uns \textsc{Laplace} auf S. 216 voreilig zu urteilen, wenn er sagt `la plus petite valeur de $V$ est celle qui rend nulle la quantité renfermée sous le radical précédent.' Der kleinste Wert von $V$ ist vielmehr 0. Der Ausdruck (II)
\[1{}^{\displaystyle -}\frac{\BareRoot{(1-\frac{D}{r})}}{rV}\cdot\BareRoot{(rrVV(1+\frac{D}{r})-2D)}\]
für die Wahrscheinlichkeit, dass der Perihelabstand zwischen 0 und $2D$ liegt, gilt noch nicht ab $V=0$. Er gilt erst ab dem Wert von $V$, den \textsc{Laplace} als kleinsten bezeichnet. Für kleinere Werte von $V$ ist diese Wahrscheinlichkeit nicht imaginär, wie es Ausdruck (II) ergeben würde, sondern \SourceLeaf{588}$= 1$, das heißt \emph{Gewissheit}. Diese kleineren Werte von $V$ hat \textsc{Laplace} nach unserer Auffassung zu Unrecht außer Acht gelassen. Zu dem von \textsc{Laplace} entwickelten Integral muss also noch $1\times\int dV$, genommen von $V = 0$ bis $V = \BareRoot{\dfrac{2D}{1+\dfrac{D}{r}}}$, das heißt eben die Größe $\BareRoot{\dfrac{2D}{1+\dfrac{D}{r}}}$ selbst, hinzugefügt werden. Behielten wir \textsc{Laplace}s Entwicklungen im Übrigen unverändert bei, so erhielten wir statt des oben angegebenen Ausdrucks (I) das folgende Verhältnis.
\[1 : \frac{\pi}{10}\BareRoot{\frac{r(r+200)}{2D}} - 1\]
Damit könnte man statt 56 tatsächlich 157 gegen 1 wetten, was für die Hypothese noch viel günstiger wäre. Wir haben aber noch eine zweite Bemerkung zu machen, die zu einem ganz anderen Ergebnis führt. \textsc{Laplace} entwickelt auf S.\,217 den von ihm auf S.\,216 gefundenen Integralausdruck (b) in eine Reihe und erhält (III)
\[\frac{(\pi-2)\BareRoot{2D}}{2r} - \frac{D}{ir\BareRoot{r}}\]
Dafür wäre also nach unserer ersten Bemerkung
\[
\frac{\pi\BareRoot{2D}}{2r} - \frac{D}{ir\BareRoot{r}}
\]
einzusetzen. Diese Ausdrücke nähern sich also endlichen Grenzen, wenn $i$ ins Unendliche wächst. Das kann nicht sein, wie man sich anhand des exakten Integrals oder sogar schon anhand des Differentials vor der Integration leicht überzeugen kann. Führt man die Entwicklung weiter, so findet man tatsächlich, dass (IV) noch hinzuzufügen ist.
\[+\,\frac{iDD}{2rr\BareRoot{r}}\]
Weil \textsc{Laplace} diesen Teil außer Acht ließ, konnte er sein Endergebnis von $U$ unabhängig machen, indem er diese Größe als unendlich betrachtete (was \textsc{Laplace} eigentlich stillschweigend voraussetzt, indem er auf S.\,217 $i$ unendlich groß nimmt). Wollte man aber dieselbe Voraussetzung, dass für die ursprünglichen Geschwindigkeiten jeder Wert ohne Einschränkung gleich möglich sei --- weiterhin gelten lassen und dabei das Glied (IV) berücksichtigen, so würde das Endergebnis nun ganz anders ausfallen. Es wäre unendlich wenig wahrscheinlich, dass sich unter einer endlichen Anzahl beobachteter Kometenbahnen irgendeine Ellipse, Parabel oder einer Parabel nahekommende Hyperbel befände. Vielmehr wären sie aller Wahrscheinlichkeit nach sämtlich von geraden Linien nicht zu unterscheidende Hyperbeln. Offenbar ist aber die Voraussetzung selbst unzulässig, weil sie jeder endlichen Geschwindigkeit unendlich wenig Wahrscheinlichkeit ließe. Man \emph{muss} für $U$ eine endliche Grenze annehmen. Da das Endergebnis dann ganz von $U$ abhängig bleibt und wir keinen Anhaltspunkt haben, darüber etwas festzulegen, bleibt die Aufgabe eigentlich unlösbar. Kann die Wahrscheinlichkeitsrechnung auch keinen entscheidenden Beweis \emph{für} die Hypothese liefern, so entscheidet sie doch gerade wegen unserer Unkenntnis der Grenze $U$ auch durchaus nichts gegen die Hypothese. Die Rechnung selbst zeigt, dass erkennbar hyperbolische Bahnen immer sehr selten bleiben müssen, solange man keine \emph{sehr} großen Werte für $U$ annimmt. Eine Überschlagsrechnung ergibt, dass wir mindestens $U = 1083$ annehmen müssen (die Einheit ist die mittlere Geschwindigkeit der Erde auf ihrer Bahn), um erwarten zu dürfen, unter hundert Kometenbahnen eine zu finden, die wenigstens eindeutig hyperbolisch ist.

\SourceLeaf{589}Bei der Besprechung der übrigen Aufsätze dürfen wir uns kürzer fassen. Der gelehrte Herausgeber der C. d. T. untersucht im nächsten Aufsatz die Frage, ob \textsc{Hipparch} in Alexandria beobachtet hat, und macht es wahrscheinlich, dass dieser größte Astronom des Altertums entweder nie in Alexandria gewesen ist oder sich dort höchstens vorübergehend aufgehalten hat. --- Vom selben Verfasser über die Azimutbeobachtungen, die \textsc{Tycho} in Uranienburg angestellt hat (sie sind freilich ziemlich fehlerhaft, stammen aber nur aus der ersten Zeit seines Aufenthalts auf der Insel Hveen und berechtigen uns nicht, die richtige Aufstellung seiner Meridianinstrumente anzuzweifeln). --- Bemerkenswerte Auszüge aus der Handschrift von \textsc{Ptolemäus}' Optik, die sich in der Pariser Bibliothek befindet. --- Auszug aus \textsc{Don Joseph Rodriguez}' Abhandlung über die englische Gradmessung mit einigen Anmerkungen. Herr \textsc{Rodriguez} wollte zeigen, dass die teilweisen Abweichungen bei den verschiedenen Gradmessungen uns noch nicht dazu berechtigen, eine unregelmäßige Gestalt des Erdkörpers als erwiesen anzusehen. Herr \textsc{Delambre} bemerkt dagegen zu Recht, dass auch das Gegenteil nicht bewiesen ist. Doch was dieser Astronom zu \textsc{Mechain}s Beobachtungen in Barcellona und Montjouy hinzufügt, scheint uns deren Ergebnis keineswegs zu entkräften. Die mit den Kreisen von \textsc{Lenoir} bestimmten Polhöhen weisen demnach noch Unsicherheiten von mehreren Sekunden auf. Um diese bemerkenswerten Beobachtungen, die Anlass zu manchem Hin und Her gegeben haben, angemessen würdigen zu können, muss man die Ergebnisse eigentlich folgendermaßen vergleichen. Der Meridianbogen zwischen Montjouy und Barcellona, für den die geodätischen Messungen $=59^{\prime\prime}53$ lieferten, ergibt sich nach den astronomischen Beobachtungen
\begin{center}
\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}l c r@{}}
aus $\beta$ der Zwillinge & $.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $57^{\prime\prime}20$\\
$\zeta$ Großer Bär obere Kulmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $61.59$\\
$\zeta$ Großer Bär untere Kulmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $64.66$\\
$\beta$ Kleiner Bär obere Kulmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $62.75$\\
$\beta$ Kleiner Bär untere Kulmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $63.39$\\
$\alpha$ Kleiner Bär obere Kulmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $62.42$\\
$\alpha$ Kleiner Bär untere Kulmination & $.\;.\;.\;.\;.\;.\;.\;.$ & $63.12$\\
\end{tabular}
\end{center}
So finden wir hier unabhängig von allen örtlichen Anziehungen Unterschiede von bis zu $7^{\prime\prime}46$ zwischen den Ergebnissen für verschiedene Sterne, die sich nur der Beobachtung und dem Instrument zuschreiben lassen. --- Noch einiges zu den bekannten Parallaxenformeln von Herrn \textsc{Olbers}, von Herrn \textsc{Delambre}, und vom selben Verfasser eine Besprechung seines Abrégé de l'astronomie und der Übersetzung des Almagests von Halma. --- Verbesserte Elemente der Bewegungen des Jupiter von Herrn \textsc{Bouvard}, nach denen wir bald neue Tafeln erwarten dürfen. --- Verschiedenes zur Höhenmessung mit dem Barometer von Herrn \textsc{Prony}. Eine hier beschriebene neue Methode, die Genauigkeit der Ablesung zu erhöhen, verdient Nachahmung. In mehreren hier angeführten Beobachtungsreihen weichen die äußersten Ergebnisse für den Höhenunterschied im Mittel nur um 2 bis 3 Meter voneinander ab. --- Über die Pendelversuche, die spanische Seefahrer an vielen Punkten der Erde angestellt haben, von Herrn \textsc{Mathieu}. --- Über die neuen Mondtafeln von Herrn \textsc{Burckhardt}. Was wir uns bei der Besprechung dieser vortrefflichen Tafeln gewünscht hatten, nämlich die vollständigen Einzelergebnisse des Vergleichs mit den Beobachtungen, finden wir hier. Bemerkenswert scheint uns, dass die negativen Breitenfehler merklich überwiegen. Wir verstehen das so (ausdrücklich steht es dort allerdings nicht), dass die Tafeln die Breite im Durchschnitt um $2^{\prime\prime}29$ weiter südlich angeben als die Beobachtungen. Das deutet darauf hin, dass die Rechnungselemente geringfügig korrigiert werden müssen. Wie viel davon aber etwa auf die Parallaxenkonstante, den \SourceLeaf{590}Kollimationsfehler, die Refraktion oder die Polhöhe entfällt, wird schwer zu entscheiden sein. --- Über die Massen der Planeten, vom selben Verfasser. Zur Vorbereitung neuer Tafeln für Mars, Venus und Merkur, die wir, wie wir hieraus sehen, von diesem vortrefflichen Astronomen erwarten dürfen, hat er die Elemente der Erdbewegung anhand von beinahe 4000 Beobachtungen erneut untersucht. Hier erhalten wir die wichtigsten Ergebnisse dieser Arbeit. Bemerkenswert ist, dass sich daraus eine Verringerung der Venusmasse um ungefähr $\frac{1}{9}$ ergibt, während Herr \textsc{von Lindenau} aus den Bewegungen des Merkur eine ungefähr ebenso große Zunahme gefunden hat. --- Bemerkungen über die Vervielfältigungskreise von Herrn \textsc{Arago}. Alle Astronomen kennen die Bedenken, die Herr \textsc{von Zach} gegen die Kreise mit fester Libelle an der Achse erhoben hat. Herr \textsc{Arago} sucht sie in diesem Aufsatz auszuräumen. Theoretisch erscheine es zwar begründet, dass die Handgriffe bei den geraden Beobachtungen die Verbindung des Kreises mit der Säule geringfügig verändern könnten, ohne dass die Libelle dies anzeigt. Man müsse darüber aber die Instrumentenmacher selbst als Schiedsrichter befragen. Sie glauben nicht, dass es zu einer merklichen Verschiebung kommen könne, sofern nur die Klammer die richtige Größe habe und sich die Alhidade auf dem Limbus leichtgängig bewege. (Die Bedenken betreffen weniger die Klammer als vielmehr die Stellschraube, die letztlich allein den Kreis mit der Säule verbindet. Uns scheint, dass sich \emph{dieser} Zweifel klären ließe, wenn man bei einigen Beobachtungsreihen ein und desselben Sterns das Fernrohr bei den geraden Beobachtungen stets wie gewöhnlich durch den Zenit auf den Stern zurückführte, bei anderen Reihen dagegen mit einer Bewegung in entgegengesetzter Richtung durch den Nadir. Bewirkte die Bewegung des Fernrohrs tatsächlich eine merkliche Verschiebung des Kreises selbst, so müsste man erwarten, dass die Ergebnisse der ersten Reihen von denen der anderen stets in derselben Richtung abweichen.) Die Erfahrungen, die Herr \textsc{von Zach} gegen Kreise mit fester Libelle anführt, seien hier deshalb nicht entscheidend, weil sie von anderen Beobachtern stammten, die so vortrefflich übereinstimmenden Beobachtungen an Kreisen mit beweglicher Libelle hingegen von Herrn \textsc{von Zach} selbst. Herr \textsc{Arago} verteidigt ferner die von Herrn \textsc{von Zach} missbilligte Beobachtungsmethode. Bei den geraden Beobachtungen lässt man den Stand der Säule selbst unverändert, zeichnet stets nur die Stellung der Blase zu den Teilstrichen der Skala auf und korrigiert entsprechend das Endergebnis. Herr \textsc{Arago} hat den Wert der Teilstriche auf der Libellenskala des dreifüßigen Kreises von \textsc{Reichenbach}, den die Pariser Sternwarte als Geschenk des Grafen \textsc{Laplace} besitzt, zweimal bei sehr unterschiedlichen Temperaturen untersucht und fast genau übereinstimmende Ergebnisse erhalten. Damit ist allerdings \emph{der} Zweifel noch nicht ausgeräumt, ob man berechtigt sei. das Innere der Libellenröhre für so durchweg gleichförmig gekrümmt zu halten, dass \emph{jedem einzelnen} Teilstrich der Skala genau gleiche Werte zukommen. Bedenkt man, dass hier schon ganz außerordentlich kleine Abweichungen von der regelmäßigen Krümmung genügen, um Unterschiede von mehreren Sekunden hervorzurufen, so wird man den Zweifel, ob auch der geschickteste Instrumentenmacher solche Abweichungen ganz vermeiden kann, nicht für unbegründet halten. Solange darüber keine völlige Gewissheit besteht, würden wir es jedenfalls für sicherer halten, bei jeder geraden Beobachtung durch Verstellen der Säule die Luftblase genau an die Stelle zurückzubringen, an der sie bei der vorhergehenden ungeraden Beobachtung stand.

Herr \textsc{Arago} kommt auch noch auf die bemerkenswerte Behauptung von Herrn \textsc{von Zach} zu sprechen, dass bei allen Beobachtungen mit Repetitionskreisen hinsichtlich der absoluten Genauigkeit der Ergebnisse immer noch eine Unsicherheit von mehreren Sekunden bleibt, so gut sie auch untereinander übereinstimmen mögen. Denn \emph{verschiedene} Kreise liefern unterschiedliche Ergebnisse. Da dieser berühmte Beobachter selbst die Ursache dieser Unterschiede noch als Rätsel bezeichnet hat, könnte \SourceLeaf{591}ein anderer Astronom, der nicht einmal alle Begleitumstände kennt, darüber noch weniger entscheiden. Herr \textsc{Arago} führt hier jedoch einige ähnliche eigene Erfahrungen an und glaubt deren Ursache in einem Umstand zu finden, zu dem wir noch einiges hinzufügen müssen. Aus 422 Beobachtungen des Polarsterns mit einem Kreis von \textsc{Fortin} mit fester Libelle, die vier vortrefflich übereinstimmende Reihen bildeten, ergab sich für die Breite von Formentera $38^{\circ}\ 39^{\prime}\ 56^{\prime\prime}05$. Dann wurde das Objektiv etwas verschoben, um eine deutlichere Sicht zu erhalten. Sieben weitere, wiederum vortrefflich übereinstimmende Reihen ergaben aus 570 Beobachtungen $38^{\circ}\ 39^{\prime}\ 53^{\prime\prime}91$. Ähnliche Unterschiede fanden sich später mit demselben Instrument in Paris, wo die Polhöhe je nach Stellung des Objektivs zwischen $48^{\circ}\ 50^{\prime}\ 11^{\prime\prime}$ und $48^{\circ}\ 50^{\prime}\ 15^{\prime\prime}$ schwankte, obwohl sich bei einer bestimmten Stellung stets äußerst genau übereinstimmende Ergebnisse ergaben. Das Ergebnis hing immer eng mit der Stellung des Objektivs zusammen, wenn auch bei verschiedenen Beobachtern auf unterschiedliche Weise. Herr \textsc{Arago} schließt daraus, dass diese Abweichungen allein von der Art herrühren, wie man den Mittelpunkt des Sterns schätzt. Die Fernrohre zeigen das Bild des Sterns immer viel zu groß, und Herr \textsc{Arago} bezweifelt, dass der Mittelpunkt des scheinbaren Bildes zugleich der Mittelpunkt des wahren Bildes ist. Jeder Beobachter habe seine eigene Art, den Mittelpunkt zu schätzen, und so erkläre sich das Phänomen ganz natürlich. Wir müssen gestehen, dass wir diese Erklärung nicht für stichhaltig halten können. Selbst wenn wir einräumen wollten, dass die beiden Mittelpunkte tatsächlich wie beschrieben auseinanderliegen, müsste doch offenbar bei einer halben Drehung des Fernrohrs um seine Achse der zuvor obere Mittelpunkt zum unteren werden. Genau das muss bei der Beobachtung mit Repetitionskreisen geschehen, bei der das Fernrohr in der geraden und der ungeraden Beobachtung entgegengesetzte Lagen einnimmt, sodass sich die Zielfehler aufheben müssen. Und selbst wenn das Fernrohr ein ganz unregelmäßig geformtes Bild erzeugte, wäre es völlig gleichgültig, welchen Punkt darin man anvisierte, solange man bei ungeraden und geraden Beobachtungen stets ein und denselben Punkt wählte. Darf man die Tatsache, wie sie berichtet wird, als ganz gesichert ansehen, so möchte man fast vermuten, dass die Fäden durch das Verschieben des Objektivs außerhalb seines Brennpunkts gerieten, also eine Parallaxe hatten. Dann kam es freilich darauf an, wie der Beobachter sein Auge gewöhnlich vor das Okular hielt. Überhaupt fällt auf, dass das Fernrohr so eingerichtet war, dass man das Objektiv verschieben musste, um deutlich zu sehen. Interessant sind in diesem Aufsatz auch die Ergebnisse, die der oben erwähnte dreifüßige Kreis von \textsc{Reichenbach} für die Polhöhe aus Zenitdistanzen geliefert hat. Man hätte sich nur noch gewünscht, die Rechnungselemente mitgeteilt zu sehen, damit sich diese Beobachtungen zugleich zur Bestimmung sowohl der Deklination als auch der Rektaszension des Polarsterns verwenden ließen. Vielleicht erhalten wir diese Beobachtungen jedoch ausführlicher im nächsten Band der Connoissance des tems, für den auch eine Abbildung des vortrefflichen Instruments versprochen wird.

\clearpage
%
\pdfbookmark[1]{Gauß über Soldner und Stefenelli}{de-soldner1815}
\clearpage
\fancyhead[L]{\small SOLDNER. AZIMUTHE ZU REDUCIREN.}
\SourceLeaf{592}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 46. Seiten 449..456. 23. März 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

I. \emph{Neue Methode zur Reduktion beobachteter Azimute. Von} J. \textsc{Soldner}. München. 14 Seiten in Quart. (Sonderdruck aus den Denkschriften der Münchner Akademie für 1813.)

II. \emph{Beiträge zur Berechnung beobachteter Azimute von} \textsc{Anton von Stefenelli}. Ebenda. Gedruckt mit Stornoschen Lettern. 30 Seiten in Quart.

Weil sich die Azimute ungleichförmig ändern, darf man den Mittelwert einer Reihe von Azimutunterschieden zwischen einem irdischen Gegenstand und einem Himmelskörper nicht mit dem Azimutunterschied gleichsetzen, der dem Mittel aller Beobachtungszeiten entspricht. Hat man freilich nach jeder einzelnen Beobachtung abgelesen, so wird man auch die Mühe nicht scheuen, jede einzeln zu berechnen, um ebenso viele einzelne Ergebnisse zu erhalten. In der Regel liest man aber erst am Ende einer Beobachtungsreihe ab, um dafür mehr Beobachtungen anstellen zu können. Eine große Zahl von Beobachtungen einzeln zu berechnen, wäre eine abschreckend langwierige Arbeit. Würde man das Mittel aller beobachteten Azimutunterschiede mit dem Azimutunterschied zur mittleren Beobachtungszeit verwechseln, so entstünden Fehler, die man bei der Genauigkeit der Beobachtungen mit Theodoliten, wie sie \textsc{Reichenbach} gegenwärtig liefert, nicht übersehen darf. Zum Teil aus diesem Grund schlug ein berühmter praktischer Astronom vor, diese Beobachtungen nur um die Zeit der Kulmination anzustellen. Dann darf man die Änderung des Azimuts tatsächlich als gleichförmig ansehen und hat außerdem den Vorteil, dass Fehler in der Polhöhe oder der Deklination des Gestirns das Ergebnis nur ganz unmerklich beeinflussen. Bei diesem Verfahren ergeben sich aber wiederum andere Nachteile. Je höher das beobachtete Gestirn steht, desto stärker wirken sich kleine Fehler bei der Justierung des Instruments aus. Diese ist an sich schon sehr heikel und wird leicht wieder etwas gestört, wenn sich das Instrument nicht sehr fest aufstellen lässt. Ein Fehler in der Zeitbestimmung wirkt sich hier ungünstiger auf das Azimut aus als bei geringen Höhen. Bei der Beobachtung der Sonne ist man in unseren oder weiter südlich gelegenen Breiten auf die Wintermonate beschränkt, sofern sich das Fernrohr nur bis zu $40^{\circ}$ neigen lässt. Fixsterne erster Größe lassen sich mit diesen Instrumenten zwar auch bei Tage beobachten. Muss man aber die Zeit aus korrespondierenden Sonnenhöhen bestimmen, so fällt auch noch ein möglicher Fehler der Sonnentafeln ins Gewicht. Hat man dagegen ein gutes Passageinstrument, so erübrigen sich in den meisten Fällen die Azimutbeobachtungen ganz, weil man mit diesem Instrument leicht und mit großer Genauigkeit einen künstlichen Gegenstand in die Meridianebene bringen kann. Aus diesen Gründen würden wir Azimutbestimmungen außerhalb der Kulmination und bei mäßigen Höhen vorziehen. Besteht noch eine kleine Unsicherheit in der Polhöhe oder in der Deklination des Gestirns, so kann man sie leicht unschädlich machen, indem man Beobachtungen beiderseits des Meridians in nahezu gleichen Abständen von ihm verbindet. Ebenso wenig fällt hier die zuvor erwähnte Ungleichförmigkeit der Azimutänderungen ins Gewicht, da sie sich leicht und mit größter Genauigkeit in Rechnung stellen lässt. In der Tat ist klar, dass man das Azimut zum Stundenwinkel $t+\theta$ nach dem Lehrsatz von \textsc{Taylor} in eine Reihe $A+B\theta+C\theta\theta+D\theta^3+\text{etc.}$ entwickeln kann, von der wenige Glieder genügen, sofern $\theta$ innerhalb enger Grenzen bleibt. Sind also insgesamt $n$ Beobachtungen gemacht worden, denen die Stundenwinkel $t+\theta$, $t+\theta^{\prime}$, $t+\theta^{\prime\prime}$, $t+\theta^{\prime\prime\prime}$ usw. entsprechen, so ist das Mittel aller Azimute \SourceLeaf{593}offenbar
\[
\begin{aligned}&= A + \frac{\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}}{n}\cdot B\\[3pt]
&+ \frac{\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}+\text{etc.}}{n}\cdot C\\[3pt]
&+ \text{etc.}\end{aligned}
\]
Da man den zugrunde gelegten Wert von $t$ hier frei wählen kann, nimmt man am einfachsten denjenigen, der dem Mittel aller Beobachtungszeiten entspricht. Dadurch ergibt sich $\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}=0$, und folglich enthält das Mittel aller Azimute die Form.
\[
A + \frac{1}{n}\,C\,\Sigma\theta\theta + \frac{1}{n}\,D\,\Sigma\theta^3
\]
Denn in der Praxis wird man nie über die Glieder dritter Ordnung hinausgehen müssen. In weitaus den meisten Fällen genügt sogar die Korrektur zweiter Ordnung $\frac{1}{n}\,C\,\Sigma\theta\theta$, an deren Stelle man offenbar auch
\[
2\,C \times \frac{\Sigma\,2\sin\frac{1}{2}\theta^2}{n}
\]
nehmen darf, da der Fehler nur von vierter Ordnung ist. Dadurch kann man die bekannte Hilfstafel zur Reduktion von Zirkummeridianhöhen verwenden, die $2\sin\frac{1}{2}\theta^2$ unmittelbar in Sekunden angibt. Dass man beim dritten Glied, mit $D$ so, wie es sich aus der Entwicklung nach \textsc{Taylors} Lehrsatz ergibt, noch den Faktor $\frac{15^3}{206265^2}$ oder $\frac{900^3}{206265^2}$ oder $\frac{9000^3}{206265^2}$ hinzufügen muss, wenn man $\theta$ in Zeitsekunden, Zeitminuten oder Zehnern von Zeitminuten ausdrückt, versteht sich von selbst.

Dieses hier kurz beschriebene Verfahren stellt Herr \textsc{Soldner} in der vorliegenden Abhandlung vor. Es ist so einfach und liegt so nahe, dass man sich wundern muss, wie es mehreren praktischen Astronomen bei gleichem oder ganz ähnlichem Anlass entgehen konnte. Gerade deshalb verdient Herr \textsc{Soldner} für die Bekanntmachung des Verfahrens den Dank der praktischen Astronomen. Dies umso mehr, als die Entwicklungen geschickt und elegant durchgeführt und die Endergebnisse, das heißt die Ausdrücke für die Koeffizienten $B$, $C$, $D$ (denn so weit hat Herr \textsc{Soldner} die Entwicklung geführt), in eine sehr handliche Form gebracht sind.

\begingroup\rightskip=0pt plus 3em
Der Rezensent hat seit ein paar Jahren bei häufigen Azimutbeobachtungen mit einem \textsc{Reichenbach}'schn Theodoliten genau dieses Verfahren angewandt, allerdings ohne das in der Praxis meist überflüssige Glied dritter Ordnung zu berücksichtigen. Er hofft, dass es den astronomischen Lesern willkommen ist, hier noch einige Bemerkungen zu diesem Gegenstand zu finden. Er benutzte dabei die Formel
\[
2\,C = -\,\frac{\cos\varphi\cdot \operatorname{tang}\,\delta\cdot \sin A^2}{\sin t}
\left(1 + \frac{2\cos\varphi\cdot \sin 2A}{\sin t\cdot \sin 2\delta}\right)
\]
wobei $\varphi$, $\delta$, $t$, $A$ für Polhöhe, Deklination, Stnndenwinkel und Azimut stehen. Man kann die Formel auch so darstellen.
\[
a = \frac{\cos\varphi\cdot \operatorname{tang}\,\delta\cdot \sin A^2}{\sin t}, \qquad
2\,C = -\,a\left(1 + \frac{2a}{\operatorname{tang}\,A\cdot \sin\delta^2}\right)
\]
Diese Formel ist im Grunde identisch mit einer, die auch Herr \textsc{Soldner} auf S. 12 anführt und dort ebenfalls nur für den Fall empfiehlt, dass man das Glied dritter Ordnung nicht berücksichtigen will. Dort wird nur nicht erwähnt, dass es \emph{unter dieser Voraussetzung} bequemer ist, zur Berechnung des Azimuts selbst anstelle der \textsc{Neper}'schen Formeln die folgenden, an sich bekannten Formeln zu verwenden.
\SourceLeaf{594}
\[
\begin{gathered}
\frac{\operatorname{tang}\delta}{\cos t}=\operatorname{tang}\psi\\[5pt]
\frac{\cos\psi\cdot\operatorname{tang}t}{\sin(\varphi-\psi)}=\operatorname{tang}A
\end{gathered}
\]
Soll dagegen das Glied dritter Ordnung mit berücksichtigt werden, so benutzt man für $C$ und $D$ die Formeln von Herrn \textsc{Soldner} auf S. 9. An ihrer Form kann man auch noch eine kleine Änderung vornehmen, auf die wir weiter unten zu sprechen kommen.\par\endgroup

Wann immer man sich mit der Korrektur zweiter Ordnung begnügen kann, lässt sich sogar die Berechnung des Koeffizienten $C$ durch einen kleinen Kunstgriff ganz umgehen. Man kann ihn auch bei mancherlei anderen Gelegenheiten mit Vorteil anwenden, und wir wollen ihn hier noch anführen. Wie vorhin sei $t$ der Stundenwinkel zum Mittel aller Beobachtungszeiten, oder $\theta+\theta^{\prime}+\theta^{\prime\prime}+\theta^{\prime\prime\prime}+\text{etc.}=0$, und
\[
\tau=\BareRoot{\frac{\theta\theta+\theta^{\prime}\theta^{\prime}+\theta^{\prime\prime}\theta^{\prime\prime}+\theta^{\prime\prime\prime}\theta^{\prime\prime\prime}+\text{etc.}}{n}}
\]
Das Mittel aller $n$ Azimute ist dann dem Mittel aus den beiden Azimuten gleichzusetzen, die den Stundenwinkeln $t-\tau$ und $t+\tau$ entsprechen. Man kann diese beiden Azimute ungefähr ebenso leicht direkt berechnen wie das eine Azimut $A$ und den Koeffizienten $C$. Um $\tau$ leichter zu bestimmen, darf man ohne Bedenken die bereits erwähnte Reduktionstafel benutzen. Zu dem in Zeit ausgedrückten $\tau$ gehört darin das Mittel der einzelnen $n$ Größen, die in derselben Tafel den in Zeit ausgedrückten Argumenten $\theta$, $\theta^{\prime}$, $\theta^{\prime\prime}$, $\theta^{\prime\prime\prime}$ usw. entsprechen. Das Verfahren empfiehlt sich auch deshalb, weil man dabei ohne zusätzlichen Aufwand auf allerlei Begleitumstände Rücksicht nehmen kann, etwa bei der vorliegenden Aufgabe auf die Änderung der Deklination der Sonne, wenn es um die Sonne geht. Unmittelbar ist dieser Kunstgriff allerdings nur anwendbar, wenn die Stundenwinkel bekannt sind und die Azimute gesucht werden. Will man beobachtete Azimutunterschiede zur Zeitbestimmung nutzen, braucht man weitere Hilfsmittel, die hier nicht zu erläutern sind.

Betrachtet man die von Herrn \textsc{Soldner} behandelte Untersuchung aus rein mathematischer Sicht, so liefert sie im Grunde die Lösung der folgenden Aufgabe. Sind in einem sphärischen Dreieck zwei Seiten unveränderlich, so sind die endlichen Änderungen eines anliegenden Winkels als Reihe nach aufeinanderfolgenden Potenzen der endlichen Änderungen des eingeschlossenen Winkels auszudrücken. Das Gegenstück wäre, unter denselben Bedingungen die endlichen Änderungen der dritten Seite auf ähnliche Weise darzustellen. Auch diese Aufgabe muss man bei mehreren Gelegenheiten lösen, um Beobachtungen mit Vervielfältigungsinstrumenten genau zu reduzieren. Mit diesen beiden Aufgaben und verschiedenen Anwendungen befasst sich die Schrift Nr. II. Ihr Verfasser kannte die Abhandlung von Herrn \textsc{Soldner} bereits, wie man aus mehreren zum Teil sehr unpassenden Äußerungen darüber sieht. Dazu gehört auf S. 29 die seltsame Behauptung, das Verfahren von \textsc{Soldner} sei nichts weiter als die von \textsc{Svanberg} angewandte Methode. Wer beide Methoden vergleicht, erkennt ohne Weiteres, dass dieses Urteil jeder Grundlage entbehrt. Wir brauchen daher nicht länger dabei zu verweilen. Was die Ausführung angeht, können wir der Schrift von \textsc{Stefenelli} nicht dasselbe Lob erteilen wie der von \textsc{Soldner}. Die beiden Reihen, mit denen Herr \textsc{Stefenelli} die beiden Aufgaben zu lösen glaubt, sind beide schon in den Gliedern dritter Ordnung \emph{unrichtig}. Wenn wir uns recht erinnern, wurden sie schon vor einiger Zeit in einem gelehrten Blatt unter dem unpassenden Titel neuer Entdeckungen angekündigt. Dass diese Glieder in der Praxis meist unbedeutend sind, entschuldigt den Verfasser nicht. Er hätte sich auf die Glieder zweiter Ordnung beschränken können. Wenn er es aber einmal unternahm, darüber \SourceLeaf{595}hinauszugehen, muss man richtige Ergebnisse verlangen. Dies umso mehr, als Herr \textsc{Soldner} die eine Aufgabe bereits bis zur dritten Ordnung vollständig gelöst hatte und überhaupt das ganze Verdienst dieser an sich gar nicht schwierigen Entwicklungen allein in ihrer Richtigkeit und Handlichkeit besteht. Das Einzige, was wir zum Lob der Schrift von \textsc{Stefenelli} anführen können, ist, dass dort das noch richtige Glied zweiter Ordnung (bei der ersten Aufgabe, die bei Herrn \textsc{Stefenelli} die zweite ist) eine etwas bequemere Form hat als bei Herrn \textsc{Soldner}. Herr \textsc{Stefenelli} muss aber übersehen haben, dass sich der Reihe von \textsc{Soldner} durch die einfachen, auf bekannten Gleichungen beruhenden Substitutionen
\[
\begin{gathered}
\sin\varphi+\sin\delta=\frac{2\cos\frac{1}{2}z^2\cdot\sin2\gamma}{\sin t}\\[5pt]
\sin\varphi-\sin\delta=\frac{2\sin\frac{1}{2}z^2\cdot\sin2\beta}{\sin t}
\end{gathered}
\]
sofort dieselbe Form geben lässt. Hätte er das bemerkt, so hätte er durch den Vergleich des Glieds dritter Ordnung erkennen können, dass sein eigenes unrichtig ist. Man begreift kaum, wie er übersehen konnte, dass die Verwechslung von Bögen mit ihren Sinus und Tangenten auf S.\,3 notwendig schon Fehler dritter Ordnung hervorbringen musste.

\begingroup\rightskip=0pt plus 3em
Einer Schlussbemerkung zufolge hat Herr \textsc{Stefenelli} einen Teil seiner Schrift der mathematisch-physikalischen Klasse der Münchner Akademie vorgelegt, anscheinend sogar in der Erwartung, sie in die Denkschriften der Akademie aufgenommen zu sehen. Das ist freilich nicht geschehen. Ob die Akademie ein Urteil darüber abgegeben hat, wird nicht gesagt. Wir wären bei der Besprechung weniger streng gewesen oder hätten die Schrift lieber ganz übergangen, da sie, soweit wir wissen, der erste Versuch des Verfassers zu sein scheint, wenn sein unüberlegter Angriff auf die Abhandlung von \textsc{Soldner} keine ernstliche Rüge verdient hätte. Um des Verfassers selbst willen ist es zu bedauern, dass er nicht dazu veranlasst wurde, seinen Versuch erst weiter ausreifen zu lassen, ehe er damit an die Öffentlichkeit trat.\par\endgroup
\clearpage
%
\pdfbookmark[1]{Gauß über Piazzis Sternverzeichnis}{de-piazzi1815}
\clearpage
\fancyhead[L]{\small PIAZZI. STERNVERZEICHNIS.}
\hypertarget{native-595-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 91. Seiten 903..904. 10. Juni 1815.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana ab anno} 1792 \emph{ad annum} 1813. \emph{Ex regia typographia militari.} Palermo 1814. 187 Seiten in Folio. (Preis in Florenz bei Molini, Landi und Co. 30 Lire.)

Seit dem Erscheinen des berühmten Sternverzeichnisses von \textsc{Piazzi} aus dem Jahr 1803, der Frucht zehnjähriger ununterbrochener und angestrengter Arbeit, waren die Beobachtungen der Fixsterne an der Sternwarte von Palermo stetig fortgesetzt worden, teils von \textsc{Piazzi} selbst, teils von seinem geschickten Gehilfen \textsc{Nicolao Cacciatore}. Sie erweiterten die Beobachtungen und stellten sie sogar auf eine neue Grundlage, indem sie die Fundamentalrektaszensionen von $\alpha$ im Adler und $\alpha$ im Kleinen Hund durch unmittelbaren Vergleich mit der Sonne bestimmten. Der vorliegende neue Katalog enthält nun den vollständigen Ertrag der gesamten zwanzigjährigen Arbeit. Er gibt die Positionen von 7646 Fixsternen mit der ganzen Genauigkeit an, die die beobachtende Astronomie heute erreichen kann.

In diesem klassischen Werk hat \textsc{Piazzi} auch der Eigenbewegung der Sterne besondere Sorgfalt gewidmet. Er stützte sich dabei vor allem auf die Beobachtungen von \textsc{Mayer} und \textsc{Bradley} und zog sehr häufig auch den Vergleich seiner eigenen Beobach\SourceLeaf{596}tungen untereinander heran. Die Positionen von 1041 Sternen für 1756 sind am Schluss des Werks beigefügt, so wie sie ein anderer Gehilfe von \textsc{Piazzi}, \textsc{Joseph Pilati}, zu diesem Zweck aus den Beobachtungen von \textsc{Bradley} reduziert hat.

Die jährliche Präzession der Sterne wurde nach den folgenden Formeln berechnet.
\begin{center}\small\GaussNewcommand{\arraystretch}{1.18}\begin{tabular}{@{}l@{\hspace{8pt}}l@{}}
in Rektaszension $.\;.\;.\;.\;.\;.$ & $46^{\prime\prime}0395+20^{\prime\prime}0642\sin\alpha\operatorname{tang}\delta$ \\
in Deklination $.\;.\;.\;.\;.\;.\;.\;.\;.\;.$ & $20^{\prime\prime}0642\cos\alpha$ \\
\end{tabular}\end{center}
\noindent Diesen Zahlen liegen die jährliche Lunisolarpräzession in der Länge $50^{\prime\prime}388$, die jährliche Bewegung der Äquinoktialpunkte auf dem Äquator infolge der planetarischen Einwirkungen $0^{\prime\prime}1814$ und die mittlere Schiefe der Ekliptik für 1800, $23^{\circ}\;27^{\prime}\;55^{\prime\prime}5$, zugrunde. Diese Bestimmungen stimmen sehr genau mit denen von \textsc{Bessel} überein. (Siehe das 19. Stück dieser Zeitschrift von 1814 [S. 561 dieses Bandes]).

Die äußere Gestaltung des Werks ist seines Inhalts durchaus würdig, doch ist der Druck etwas sparsamer ausgeführt als beim Verzeichnis von 1803. Die Rektaszensionen sind nur als Winkel genau angegeben, als Zeitangabe dagegen nur auf Minuten. Alle Sterne sind nach ihren Rektaszensionen geordnet, in 24 Stunden eingeteilt und innerhalb jeder einzelnen Stunde fortlaufend nummeriert. Bei allen Sternen mit eigenen Namen sind diese vor allem aus dem Verzeichnis von \textsc{Ulugh Beigh} beigefügt. Alle weiteren Bezeichnungen sind bei diesen Sternen dagegen weggeblieben. Das gefällt uns nicht, und wir glauben, dass alle Astronomen es unpraktisch finden werden, anstelle der ihnen vertrauten Buchstaben von \textsc{Bayer} und Zahlen von \textsc{Flamstead} nur die ihnen fast durchweg fremden arabischen Namen vorzufinden.

Am Schluss jeder einzelnen Stunde finden sich stets ausführliche Anmerkungen zu vielen der darin aufgeführten Sterne.

Nachdem der Katalog schon vollständig fertiggestellt und sogar gedruckt war, verglich ihn \textsc{Piazzi} noch mit den Verzeichnissen der Zodiakalsterne von \textsc{Zach} und \textsc{Barry}. Mit dem ersteren war die Übereinstimmung fast durchweg sehr groß. Bei den Mannheimer Deklinationen fanden sich dagegen häufigere und größere Unterschiede, von denen hier allerdings nur die größten angeführt sind, die ganze Bogenminuten erreichen.

%

%
\pdfbookmark[1]{Gauß über Müllers Anleitung zu Sonnenfinsternissen}{de-mueller1816}
\clearpage
\fancyhead[L]{\small MÜLLER. BERECHNUNG DER SONNENFINSTERNISSE.}
\hypertarget{native-596-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 20. Seite 200. 3. Februar 1816.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Ausführliche Anleitung zur trigonometrischen Berechnung der an einem gegebenen Ort der Erdoberfläche sichtbaren Sonnenfinsternisse}, nach zwei verschiedenen, sehr genauen Methoden, erläutert anhand der Bestimmung der Erscheinungen der großen Sonnenfinsternis vom 19. November 1816 für den Nürnberger Meridian, von \textsc{Johann Wolfgang Müller}, Professor der Mathematik am Königlichen Gymnasium in Nürnberg. Sulzbach. In der Kunst- und Buchhandlung des Kommerzienrats J. E. \textsc{Seidel}. 128 Seiten im Oktavformat, mit einer Kupfertafel.

Der Verfasser hat die Hauptphasen der merkwürdiegen Sonnenfinsternis dieses Jahres für den Nürnberger Horizont, wo ihre Größe 10 Zoll 38 Minuten betragen wird, mit großer Sorgfalt nach der trigonometrischen Methode des Neunzigsten im Voraus berechnet. Einmal ist er dabei ganz der Anordnung von \textsc{Tob. Mayer} gefolgt, das zweite Mal einem etwas, wenn auch nicht wesentlich veränderten Rechengang. Er hat sämtliche Rechenschritte bis ins kleinste Detail in dieser kleinen Schrift abdrucken lassen. Anfängern und ungeübten Liebhabern, die gern eine ähnliche Rechnung für ihren Wohnort ausführen möchten, kann sie als brauchbare und verständliche Anleitung empfohlen werden.
%

%
\pdfbookmark[1]{Gauß über die Mailänder Ephemeriden für 1816}{de-carlini1816}
\clearpage
\fancyhead[L]{\small CARLINI. MAILÄNDER EPHEMERIDEN FÜR 1816.}
\SourceLeaf{597}
\GaussNewcommand{\ObservedLibelleDenominator}{\hbox{\vrule width0pt height4.600000bp depth0pt\pdfliteral{q 0 g 2.146667 4.600000 m 2.146667 4.293333 l 2.453333 3.986667 l 2.453333 3.680000 l 1.840000 3.066667 l 1.533333 3.066667 l 0.613333 2.146667 l 0.000000 2.146667 l 0.000000 0.613333 l 0.306667 0.613333 l 0.613333 0.306667 l 1.226667 0.306667 l 1.533333 0.000000 l 3.066667 0.000000 l 3.986667 0.920000 l 3.986667 1.840000 l 3.066667 2.760000 l 3.066667 3.066667 l 3.680000 3.680000 l 3.680000 3.986667 l 3.066667 4.600000 l h 1.533333 2.146667 m 1.840000 2.453333 l 2.453333 1.840000 l 2.453333 1.533333 l 1.840000 0.920000 l 1.533333 1.226667 l h f* Q}\kern3.986667bp}}

\begin{center}\small Göttingische gelehrte Anzeigen. Stück 47. Seiten 457..46c. 23. März 1816.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Effemeridi astronomiche di Milano per l’anno bisestile} 1816, \emph{calcolate da} \textsc{Francesco Carlini}. \emph{Con appendice. Dalla cesarea regia stamperia.} Mailand 1815. Oktavformat. Die Ephemeriden umfassen 108 Seiten, der Anhang 100.

Die Beigaben zum astronomischen Kalender sind diesmal 1) das Verzeichnis der 34 Fundamentalsterne mit ihren jährlichen Präzessionen und den Konstanten zur Berechnung ihrer Aberration und Nutation, wie im Jahrgang 1815 (siehe unsere Anzeigen vom Vorjahr, S. 89 [S. 574 dieses Bandes]). 2) Die Refraktionstafel von \textsc{Carlini}. Diese Tafel, die auf der Hypothese von \textsc{Laplace} über den Zustand der Atmosphäre und der daraus abgeleiteten Theorie der Refraktion beruht, bei der jedoch die dabei auftretenden Konstanten anhand eigener Beobachtungen neu bestimmt wurden, war bereits im Jahrgang 1808 der Ephemeriden abgedruckt. Da der Rezensent diesen Jahrgang nicht zur Hand hat, kann er nicht angeben, ob die vorliegende Tafel bloß ein unveränderter Abdruck ist. 3) Verzeichnis der Bedeckungen von Fixsternen im Jahr 1816, berechnet von den Florentiner Astronomen für den Meridian und die Polhöhe von Florenz.

Der Anhang enthält folgende Aufsätze. 1) Beobachtete Refraktion bei kleinen Höhen über dem Horizont, von \textsc{Barnabas Oriani}. Unter den in den vorhergehenden Jahrgängen bekannt gemachten Beobachtungen mit dem Repetitionskreis von \textsc{Reichenbach} mit drei Fuß Durchmesser finden sich 19 im Jahr 1811 beobachtete untere Kulminationen des Sterns Capella, der in Mailand in einer Höhe von $1^{\circ}\;36^{\prime}$, nur wenige Bogenminuten über den Bergen, die den Horizont begrenzen, durchgeht. Überdies waren im Jahr 1811 noch 14 obere Kulminationen beobachtet worden, aus denen mit der Polhöhe $45^{\circ}\;28^{\prime}\;0^{\prime\prime}7$ die mittlere Deklination $45^{\circ}\;47^{\prime}\;28^{\prime\prime}5$ für den Anfang des Jahres 1811 abgeleitet wurde. Die unteren Kulminationen wurden von Herrn \textsc{Oriani} nach den wichtigsten Refraktionstafeln berechnet, nämlich den Tafeln von \textsc{Bradley}, \textsc{Tob. Mayer}, \textsc{Piazzi}, \textsc{Delambre}, \textsc{Carlini} und \textsc{Bessel}, unter denen die von \textsc{Carlini} am besten und bis auf wenige Bogensekunden übereinstimmten, sofern nämlich die vermeintliche Verbesserung für die nördliche Hälfte des Meridians, die \textsc{Carlini} früher für nötig gehalten hatte, weggelassen wurde. 2) Fortsetzung der Beobachtungen über das periodische Schwanken der Gebäude, von \textsc{Angelo Cesaris}. Die schon im Jahrgang der Ephemeriden für 1813 mitgeteilten Erfahrungen über diesen Gegenstand (siehe unsere Anzeigen 1813, S. 951 [S. 556 d. B.]) werden hier um andere, nicht weniger bemerkenswerte Erfahrungen ergänzt. Dort war von einer Bewegung die Rede, die sich gleichsam als Rotation der Mauern, an denen Mauerquadrant und Mittagsfernrohr aufgehängt sind, um eine vertikale Achse auffassen lässt. Die neuen Erfahrungen beziehen sich auf eine Rotation um eine horizontale, von Osten nach Westen gerichtete Achse. Diese Bewegung wurde durch eine ausgezeichnete Libelle von \textsc{Reichenbach} sichtbar gemacht, die am Mauerquadranten angebracht und so empfindlich war, dass eine Änderung um eine Bogensekunde einen Ausschlag von $1\frac{2}{3}$ Linien ergab. Dieselben Veränderungen, die sich an dieser Libelle zeigten, ließen sich auch an der mit dem Mauerquadranten beobachteten Zenitdistanz sowie an einer zweiten Libelle erkennen, die an der gegenüberliegenden Seite der Mauer angebracht war. Die hier mitgeteilten Erfahrungen deuten sehr bestimmt auf einen Zusammenhang mit dem Wetter und mit der Stärke der Erwärmung des Gebäudes durch das Sonnenlicht. Am regelmäßigsten sind die Veränderungen vom Vormittag bis zum Nachmittag. Bei heiterem Wetter bewegt sich die Blase in der Libelle nach Süden. Die Bewegung beträgt im Durchschnitt etwa $2^{\prime\prime}$ und bleibt bei bedecktem Himmel ganz aus. 3) Tafel für die Mittelpunktsgleichung der Vesta (Exzentrizität $=0.0889$) und \SourceLeaf{598}für die Reduktion auf die Ekliptik (Neigung der Bahn $=7^{\circ}\;8^{\prime}\;20^{\prime\prime}$, von \textsc{Carlini}. 4) Sternbedeckungen, beobachtet in Mailand in den Jahren 1811--1815 von ihm und in Florenz in den Jahren 1810--1813 von den dortigen Astronomen. --- 5) Schiefe der Ekliptik aus den Beobachtungen der Sonnenwenden mit dem Kreis von \textsc{Reichenbach} mit drei Fuß Durchmesser, von \textsc{Barnabas Oriani}. Die Beobachtungen bei der Wintersonnenwende 1810 und den beiden Sonnenwenden 1811 wurden bereits in früheren Jahrgängen mitgeteilt. Hier erhalten wir die ausführlichen Beobachtungen bei den fünf folgenden Sonnenwenden und die Ergebnisse, die aus allen Beobachtungen gewonnen wurden. Es ist sehr interessant, nun auch zu erfahren, welche Antwort die größeren Repetitionskreise von \textsc{Reichenbach} auf diese viel diskutierte Frage geben. Die vier Wintersonnenwenden ergeben für die auf den Anfang des Jahres 1812 reduzierte mittlere Schiefe der Ekliptik $=23^{\circ}\;27^{\prime}\;48^{\prime\prime}20$, die vier Sommersonnenwenden $23^{\circ}\;27^{\prime}\;50^{\prime\prime}77$. Es bleibt also ein Unterschied, der allerdings viel kleiner ist als derjenige, den die zwölfzölligen Kreise von \textsc{Reichenbach} und andere Instrumente ergeben haben. Zur Reduktion der Beobachtungen wurden die Refraktionstafeln von \textsc{Carlini} verwendet. Mit den Refraktionstafeln von \textsc{Delambre} wäre der Unterschied etwas größer und betrüge $3^{\prime\prime}71$. --- 6) Meteorologische Beobachtungen im Jahr 1814 von \textsc{Angelo Cesaris}, mit einer Übersicht über die Regenmengen in den Jahren 1764--1814. Aus allen 51 Jahren ergibt sich eine mittlere Regenmenge von 35 Zoll 3,92 Linien. Die Mengen der einzelnen Jahre schwanken natürlich sehr unregelmäßig. Fasst man sie aber für eine längere Reihe von Jahren zusammen, zeigt sich insgesamt eine stetige Zunahme. \textsc{Cesaris} schreibt dies der immer weiter verbreiteten Bewässerung der Felder zu. Dadurch werde eine große Menge Wasser über eine viel größere Fläche verteilt und stärkerer Verdunstung ausgesetzt, sodass sie in Form häufigeren Regens zurückkehren müsse. Die Zahl der Jahre ist jedoch wohl noch zu klein, und das Ergebnis hängt zu sehr von zufälligen Schwankungen ab, als dass sich \mbox{sichere} allgemeine Schlüsse ziehen ließen. Besonders feucht war das letzte Jahr 1814, in dem 58 Zoll 11,58 Linien Regen fielen. Die geringste Menge betrug im Jahr 1771 25 Zoll 11,6 Linien.
%

%
\pdfbookmark[1]{Gauß über Hardings Himmelskarten}{de-harding1817}
\clearpage
\fancyhead[L]{\small HARDING. HIMMELSKARTEN.}
\hypertarget{native-598-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 5. Seiten 41..45. 9. Januar 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Von den Himmelskarten unseres Herrn Prof.\ \textsc{Harding}, deren zuletzt erschienene Lieferungen wir in Stück 158 dieser Zeitschrift von 1812 [S. 541 d. B.] angezeigt haben, ist jetzt wieder im Kommissionsvertrieb der Vandenhoeck-Ruprechtschen Buchhandlung eine neue, die \emph{fünfte}, Lieferung mit vier Blättern erschienen, nämlich die Nummern VI, X, XIX und XXV. Damit man leichter überblicken kann, wie viel von dieser nützlichen Arbeit jetzt vollendet ist und wie viel noch fehlt, erinnern wir hier nur kurz an ihren Anlass und ihren Plan. Die Entdeckung der Planeten Ceres und Pallas, die nie größer als Fixsterne achter Größenklasse und oft noch viel kleiner erscheinen, machte erstmals für die Teile des Himmels, in denen jene interessanten Himmelskörper sich zeigen können, weit detailliertere Sternkarten unentbehrlich, als wir bis dahin besaßen. Um nicht jedes Jahr besondere Karten für sie zu benötigen, war ein eigener Atlas für den Tierkreis dieser Planeten wünschenswert, den der Verfasser zu erarbeiten beschloss. Eine mäßige Anzahl von Blättern (10 oder 11) hätte dafür ausgereicht. Doch während der Verfasser diese Arbeit bereits verfolgte, kam, zum Teil gerade durch diese Arbeit veranlasst, die Entdeckung zweier weiterer neuer Planeten hinzu, die eine Erweiterung des Plans notwendig machte. Der vielfältige Nutzen, den detaillierte Stern\SourceLeaf{599}karten auch in anderer Hinsicht bieten, bewog den Verfasser, seinen Atlas, von dem inzwischen schon einige Blätter fertiggestellt waren, auf den gesamten nördlichen Himmel und auf den Teil des südlichen Himmels auszudehnen, der in unseren Gegenden Europas noch gut beobachtet werden kann und für den noch die Materialien vorhanden sind, also bis etwas mehr als $30^{\circ}$ südlicher Deklination. Neun Blätter mit einer Ausdehnung von jeweils $40^{\circ}$ in Rektaszension sollten also diesen südlichen Teil des Himmels abdecken. Ebenso sollten neun Blätter von jeweils ähnlicher Ausdehnung den Teil des nördlichen Himmels vom Äquator bis zu $32^{\circ}$ nördlicher Deklination abdecken. Diese 18 Blätter sind nun alle fertiggestellt, nachdem die bisher noch fehlenden Blätter VI und X in der vorliegenden Lieferung hinzugekommen sind. Allerdings wird künftig Blatt Nr.\ I, das zu Beginn noch nach dem begrenzten Plan ausgearbeitet wurde, sich von beinahe $22^{\circ}$ südlicher bis fast $13^{\circ}$ nördlicher Deklination erstreckt und dessen nördlicher Teil auch auf dem neuen Blatt Nr.\ X enthalten ist, aus dem Atlas genommen und durch ein anderes ersetzt, das bis $32^{\circ}$ südlicher Deklination reicht und den Besitzern des Atlas demnächst vom Verfasser unentgeltlich nachgeliefert werden wird.

Der Himmelsbereich, den diese 18 Blätter umfassen, ist für die Astronomen insofern am interessantesten, als sämtliche Planeten und der Mond nie über ihn hinausgehen. Deshalb hielt der Verfasser es mit Recht für geboten, zuerst diesen Bereich fertigzustellen. Eine ebenso detaillierte Bearbeitung des nördlichen Himmels von $32^{\circ}$ Deklination bis zum Pol wäre allerdings schon wegen der Kometen, die ihn so häufig durchstreifen, als wesentliches Bedürfnis anzusehen. Denn viele Kometen sind \emph{nur} im Fernrohr sichtbar, und selbst die größeren lassen sich noch eine Zeit lang mit Fernrohren verfolgen, wenn ihre zunehmende Entfernung sie dem bloßen Auge bereits entzogen hat. Bei solchen Gelegenheiten muss sich der Beobachter in Ermangelung gestochener Sternkarten stets der zeitraubenden Arbeit unterziehen, selbst eine Karte von der Gegend zu entwerfen, die der Komet durchläuft. Die Blätter XIX und XXV des vorliegenden Atlas machen den Anfang, diesem Bedürfnis abzuhelfen. Der dabei befolgte Plan zur Aufteilung des nördlichen Himmels ist der folgende. Da die Grade auf den Parallelkreisen zum Pol hin immer kleiner werden, konnte ein Blatt von derselben Größe wie die ersten 18 einen größeren Bereich in Rektaszension umfassen. Zuerst werden acht Blätter folgen, die sich jeweils am unteren Rand über etwas mehr als $45^{\circ}$ in Rektaszension und in der Mitte von $30^{\circ}$ bis fast $65^{\circ}$ Deklination erstrecken. Der übrige Teil des Himmels von $64^{\circ}$ Deklination bis zum Pol lässt sich dann bei nur wenig verkleinertem Maßstab auf zwei Blättern unterbringen. Die Ecken, in denen sonst bereits auf den Blättern gezeigte Himmelsbereiche wiederholt werden müssten, sollen zur Darstellung interessanter Sterngruppen wie der Plejaden, der Krippe und anderer dienen. Mit 28 Blättern wird also der ganze Athas vollendet sein, und die jetzt noch fehlenden acht Blätter, die größtenteils schon gezeichnet sind, werden sich hoffentlich bald liefern lassen.

Bei den ersten 18 Blättern war eine aufwendigere Projektionsart überflüssig. Das Netz aus einfachen Quadraten erleichterte die Zeichnung und bietet auch beim Gebrauch einige Annehmlichkeiten. Die geringe, ohnehin kaum merkliche Abweichung vom wahren Verhältnis der Rektaszensions- und Deklinationsgrade zum Rand hin fiel dabei überhaupt nicht ins Gewicht. Bei größeren Deklinationen war dies allerdings nicht mehr anwendbar. Für die acht Blätter XIX bis XXVI wählte der Verfasser daher eine ihm von Herrn Hofrat \textsc{Gauß} dafür vorgeschlagene Projektion, bei der die Deklinationskreise gerade Linien und die Parallelkreise konzentrische Kreise sind. Deren abnehmende Radien sind so genau bestimmt, dass die Rektaszensionsgrade überall im richtigen Verhältnis zu den Deklinationsgraden stehen. Bei dieser Darstellung ist das Bild dem Himmel also in den kleinsten Teilen vollkommen ähnlich, was die wesentlichste Bedingung ist, \SourceLeaf{600}Die Deklinationsgrade sind freilich, genau genommen, nicht alle gleich groß. Dieser in der Natur der Sache liegende unvermeidliche Umstand spielt hier jedoch keine Rolle, zumal der Unterschied so gering ist, dass er kaum bemerkt wird. Auf dem 64sten und 3osten Grad der Deklination misst ein Deklinationsgrad nämlich 13,07 Millimeter, in der Mitte auf dem 47sten Grad dagegen 12,38 Millimeter.

Da die Verteilung des Himmels auf die Karten nur durch die Rektaszensionen und Deklinationen bestimmt wird, erscheinen manche Sternbilder \mbox{naturgemäß} aufgeteilt. Blatt Nr.\ VI enthält Teile der Jungfrau, der Waage, des Skorpions, der Schlange, des Wolfs, des Zentauren und des Schwanzes der Hydra sowie den ganzen Vogel Einsiedler. Blatt Nr.\ X enthält Teile der Fische, der Andromeda, der Dreiecke, des Widders, des Walfischs und des Pegasus. Blatt Nr.\ XIX enthält Teile des Kepheus, der Kassiopeia, des Erntehüters, des Camelopard, des Perseus, der Andromeda, der Fische, der Dreiecke und des Widders. Blatt Nr.\ XXV enthält Teile des Drachen, des Herkules, der Leier, des Schwans und des Kepheus. Papier und Stich stehen an Schönheit den früheren Lieferungen nicht nach.
%

%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1818}{de-connaissance1818}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS FÜR 1818.}
\hypertarget{native-600-lower}{}
\GaussNewcommand{\ObservedJupiterErrorMark}{\hbox{\vrule width0pt height4.000000bp depth0pt\pdfliteral{q 0 g 0.500000 4.000000 m 0.000000 3.500000 l 0.000000 3.250000 l 0.750000 2.500000 l 0.750000 2.250000 l 1.000000 2.000000 l 1.000000 1.750000 l 0.750000 1.500000 l 0.250000 1.500000 l 0.000000 1.250000 l 0.000000 0.500000 l 0.250000 0.250000 l 1.250000 0.250000 l 1.500000 0.000000 l 2.000000 0.000000 l 2.250000 0.250000 l 2.500000 0.250000 l 3.250000 1.000000 l 3.250000 1.250000 l 2.500000 2.000000 l 2.500000 2.500000 l 3.000000 3.000000 l 3.000000 3.250000 l 2.250000 4.000000 l 1.750000 4.000000 l 1.500000 3.750000 l 1.250000 3.750000 l 1.000000 4.000000 l h f* Q}\kern3.500000bp}}

\begin{center}\small Göttingische gelehrte Anzeigen. Stück 54. Seiten 531..536. 5. April 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an \textup{1818}; publiée par le bureau des longitudes.} Paris 1815. Bei der Witwe Courcier. 412 Seiten im Oktavformat.

\begingroup\brokenpenalty=10000\relax
Die Einrichtung des astronomischen Kalenders hat in diesem Jahrgang einige kleine Änderungen erfahren. Die Rektaszension des Mondes, die früher nur in Bogenminuten angegeben wurde, ist jetzt für Mittag und Mitternacht auf Sekunden berechnet. Die Deklinationen dagegen, die früher alle sechs Stunden angegeben wurden, sind jetzt nur für Mittag und Mitternacht in Minuten angegeben. Diese Änderung muss denjenigen Astronomen willkommen sein, die den Unterschied ihrer geografischen Längen durch korrespondierende Beobachtungen von Mondkulminationen bestimmen wollen. Ferner sind die einzelnen Phänomene, die früher für jeden Monat gesondert aufgeführt wurden, jetzt zweckmäßiger am Ende des Kalenders zusammengestellt. Der dadurch gewonnene Platz ist für die Angabe der heliozentrischen Längen und Breiten der Planeten und ihrer Rektaszensionen in Zeitmaß verwendet worden. Es ist nur zu bedauern, dass man die Rektaszensionen bloß auf Minuten (also auf Viertelgrade im Winkelmaß) angegeben hat. Um die Stellung der Planeten gegenüber benachbarten Fixsternen im Voraus beurteilen zu können, ist es sehr oft wünschenswert, die Position der Planeten auf die Bogenminute genau zu kennen. Die Angabe des Abstands der Planeten von der Erde wäre bei weitem wichtiger als die Angabe der heliozentrischen Positionen, die in der Ephemeride wenig oder gar keinen Nutzen haben. Es ist sehr zu bedauern, dass keine einzige unserer astronomischen Ephemeriden dieses Element mitteilt, obwohl der Abstand von der Erde für Aberration, Parallaxe und die Reduktion der gemessenen Durchmesser gleichermaßen wichtig ist.

Die beigefügten Aufsätze beginnen mit einigen Auszügen, die Herr \textsc{Delambre} aus verschiedenen englischen Schriften zusammengestellt hat. Da diese auf dem Festland noch immer nur in wenige Hände gelangen, werden die Auszüge manchen Lesern willkommen sein. Auch die beigefügten Anmerkungen eines so erfahrenen Praktikers liest man gern, wenn er sich auch häufig wiederholt. Mit ermüdender und unnötiger Weitschweifigkeit ist dagegen der folgende Aufsatz über eine Aufgabe von \textsc{Regiomontan} geschrieben. Die Aufgabe besteht darin, die Umstände anzugeben, unter denen sich zwei Punkte der Ekliptik in der Länge um ebenso viel unterscheiden wie in der Rektaszension. Diese unbedeutende und \SourceLeaf{601}leichte Aufgabe hätte in der Connoissance des tems keine 10 Seiten verdient. --- Neue Tafeln für die Aberration der Planeten in Länge und Breite von \textsc{Puissant}. Diese Tafeln sind so zweckmäßig eingerichtet, wie es die Natur des Gegenstands erlaubt, und können mit Nutzen angewandt werden, wenn der Abstand des Planeten von der Erde völlig unbekannt ist. Zu den Formeln, nach denen die Tafeln berechnet sind, bemerkt der Verfasser, Ces formules sont \emph{complètes}; il est remarquable en outre, qu'elles sont exactes, \emph{aux quantités près du troisième ordre}; car les termes en $\mathrm{e}^2$ se detruisent mutuellement, comme je m'en suis assuré. Vermutlich soll diese etwas dunkel formulierte Stelle bedeuten, dass der Verfasser die Aberration nach Potenzen der Exzentrizität entwickelt hat und dass sowohl die von der Exzentrizität unabhängigen Glieder als auch die Glieder erster Ordnung in der Exzentrizität vollständig sind. Wenn diese Auslegung zutrifft (ohne sie scheinen die unterstrichenen Ausdrücke im Widerspruch zu stehen), scheint dem Verfasser entgangen zu sein, dass seine Formeln tatsächlich über die Größen dritter Ordnung in der Exzentrizität hinaus genau und \emph{absolut} vollständig sind. --- Vom selben Verfasser eine Anmerkung zu einem Aufsatz von \textsc{Lagrange} über die Parallaxenrechnung bei Finsternissen. Herr \textsc{Puissant} führt Hilfsmittel ein, um den von \textsc{Lagrange} für den scheinbaren Abstand der Mittelpunkte von Sonne und Mond angegebenen Formeln eine für die numerische Rechnung geeignetere Gestalt zu geben. Bequemer ist hier jedoch die Verwendung der Tafel, aus der man unmittelbar die Logarithmen der Summen und Differenzen von Größen findet, die direkt durch ihre Logarithmen gegeben sind. --- Die neue allgemeine Tafel für die parabolische Bewegung der Kometen von \textsc{Burckhardt} verdient den Vorzug vor der gewöhnlichen Tafel und sogar vor der von \textsc{Barker}. Sie unterscheidet sich von der gewöhnlichen Tafel dadurch, dass der Logarithmus der seit dem Durchgang durch das Perihel verstrichenen Zeit an die Stelle dieser Zeit als Argument tritt. Gegenüber der gewöhnlichen Tafel erspart sie das Nachschlagen eines Logarithmus. Denselben Vorteil hat sie gegenüber der Tafel von \textsc{Barker} bis zu $45^{\circ}$ wahrer Anomalie, und auch das Interpolieren ist in der Tafel von \textsc{Burckhardt} meist etwas bequemer. --- Neue Bestimmung der Bahn der Vesta von \textsc{Daussy}. Herr \textsc{Daussy} hat sich große Verdienste erworben, indem er die Störungen der Bewegung der Vesta durch Jupiter, Saturn und Mars nach der Methode von \textsc{Laplace} berechnet hat. Bei der mäßigen Exzentrizität und Neigung dieses Planeten kann die Methode als ausreichend gelten. Die ersten sieben Oppositionen zeigen tatsächlich eine sehr befriedigende Übereinstimmung. --- Über einen neuen Apparat zum Vergleich von Längenmaßen, von \textsc{Prony}. Das wichtigste Stück dieses Apparats ist ein auf Glas in 100 Teile unterteilter Millimeter. Mehrere französische Instrumentenmacher stellen diese Teilung mit wahrhaft bewundernswerter Feinheit und Genauigkeit her. Die zu vergleichenden Maße müssen so zusammengesetzt werden, dass sich die Zusammensetzungen um höchstens ein paar Millimeter unterscheiden. Nur diese Differenz bestimmt der Apparat, dessen nähere Beschreibung hier zu weit führen würde. --- Über Ebbe und Flut des Meeres, von \textsc{Laplace}. Dieser kurze Aufsatz ist die Einleitung zu neuen, interessanten Untersuchungen, die dieser große Geometer über die in Brest angestellten Beobachtungen von Ebbe und Flut durchgeführt hat. Er muss sehr neugierig auf die Einzelheiten dieser Untersuchungen machen. Besonders bemerkenswert sind die daraus abgeleiteten Bestimmungen der Mondmasse $(= \frac{1}{68.7})$ und der Nutationskonstante $(= 9^{\prime\prime}65)$. Dies gilt umso mehr, als die von Herrn \textsc{von Lindenau} mit großer Sorgfalt untersuchten Beobachtungen des Polarsterns einen beträchtlich kleineren Wert für die Nutationskonstante ergeben haben. --- Die beiden folgenden Aufsätze desselben Verfassers über die Anwendung der Wahrscheinlichkeitsrechnung auf die Naturwissenschaft befassen sich mit der Theorie der Genauigkeit der nach der Methode der kleinsten Quadrate gefundenen Ergebnisse und mit der Bestimmung der Genauigkeit der Beobachtungen selbst. Die Ergebnisse dieser Untersuchung stimmen im Grunde ganz mit dem überein, was \textsc{Gauß} in der Theoria Motus \SourceLeaf{602}Corporum Coelestium und in einem Aufsatz in der Zeitschrift für Astronomie entwickelt hat, obwohl \textsc{Laplace} den Gegenstand aus einem etwas anderen Blickwinkel betrachtet hat. Zugleich werden hier mehrere interessante Anwendungen dieser Theorie angegeben. Eine davon ist die Bestimmung der Jupitermasse aus den Störungen, die Saturn durch Jupiters Einwirkung erfährt. Das aus dieser Quelle von \textsc{Bouvard} abgeleitete Ergebnis ist $\frac{1}{1070.5}$, und der wahrscheinliche Fehler dieser Bestimmung ergibt sich $= \pm \frac{1}{723}$ dieses Wertes. Das heißt, es ist ebenso wahrscheinlich, dass der wahre Wert zwischen $\frac{1}{1069}$ und $\frac{1}{1072}$ liegt, wie dass er außerhalb dieser Grenzen liegt. \textsc{Laplace} hat es vorgezogen, die außerordentlich geringe Wahrscheinlichkeit für eine Überschreitung etwas weiterer Grenzen anzugeben. Man kann 1 gegen fast eine Million wetten, dass der Fehler höchstens $\frac{1}{100}$ des Ganzen beträgt. Nun ergibt sich der höchst bemerkenswerte Umstand, dass die von \textsc{Gauß} aus seiner Theorie der Störungen der Pallas durch Jupiter abgeleitete Jupitermasse beträchtlich von jener Bestimmung abweicht und weit außerhalb jener Grenzen liegt. Die Hauptsache ist, dass die auf diese Bestimmung angewandte Wahrscheinlichkeitstheorie ihr eine beinahe ebenso geringe Unsicherheit zuschreibt. Darüber darf man sich nicht wundern, da bei den Bewegungen der Pallas der viel stärkere Einfluss Jupiters die noch geringere Zahl von Beobachtungen schon jetzt ausgleicht. Wie soll man nun diesen Widerspruch auflösen, und welches ist die wahre Masse Jupiters? Die fortgesetzten Beobachtungen der Pallas und die Untersuchung der Störungen der Juno werden darüber künftig weiteren Aufschluss geben. Es scheint aber berechtigt, daran zu zweifeln, ob die Methode von \textsc{Laplace} zur Berechnung der Störungen bei Anwendung auf Saturn ganz so genaue Ergebnisse liefert, wie sie für eine so heikle Untersuchung erforderlich sind. --- Über die Formeln von \textsc{Nonius} für die Dämmerung, von \textsc{Delambre}. Das Verdienst von \textsc{Nonius} um die Aufgaben, die sich auf die Dauer der Dämmerung beziehen, wurde bisher nicht genügend gewürdigt. Herr \textsc{Delambre} zeigt in dieser sehr ausführlichen Abhandlung, dass \textsc{Nonius} tatsächlich alle einschlägigen Aufgaben sehr gut und zum Teil besser als seine Nachfolger gelöst hat. Wir haben diese Abhandlung als eine Probe eines großen Werks anzusehen, das Herr \textsc{Delambre} als Geschichte der Astronomie herausgeben will. Darin sollen alle bekannten Bücher, wenigstens diejenigen, die etwas Nützliches oder Bemerkenswertes enthalten, in Auszügen und mit Erläuterungen, gelegentlich als Neudruck, in jedem Fall aber wenigstens in neuer Gestalt vorgelegt werden. --- Der letzte Aufsatz dieses Jahrgangs enthält die Elemente und Störungsgleichungen, nach denen die neuen Saturntafeln von \textsc{Bouvard} berechnet sind. Er enthält auch den Vergleich dieser Tafeln mit allen seit 1747 beobachteten Oppositionen und Quadraturen dieses Planeten, insgesamt 130. Wir hätten sehr gewünscht, dass alle diesen Tafeln zugrunde liegenden beobachteten Positionen mit abgedruckt worden wären. So gut die Tafeln auch die Beobachtungen darstellen, früher oder später wird man doch nach weiteren Verbesserungen suchen müssen, wobei man auf alle jene Oppositionen zurückkommen muss.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Schumachers Bestimmung der Mannheimer Polhöhe}{de-schumacher1817}
\clearpage
\fancyhead[L]{\small DE LATITUDINE SPECULAE MANHEMIENSIS.}
\hypertarget{native-602-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 76. Seiten 753..756. 12. Mai 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{De latitudine speculae Manhemiensis autore} H.\,C.\ \textsc{Schumacher},
\emph{astronomiae professore et regiae societatis scientiarum Havniensis
socio.} Kopenhagen 1816. Gedruckt bei J. F. Schulz. 56 Seiten im Großquartformat.

\begingroup\brokenpenalty=10000\relax
Die Sternwarte in Mannheim besitzt zur Messung der Zenitdistanzen einen Mauer\SourceLeaf{603}quadranten von \textsc{Bird} mit acht Fuß Radius, einen Neunfuß-Zenitsektor von \textsc{Sisson} und seit 1811 auch einen Dreifuß-Repetitionskreis von \textsc{Reichenbach}. Für die Aufstellung des letzten Instruments wurden jedoch bisher keine Vorkehrungen getroffen. Der Verfasser, von 1813 bis 1815 Direktor dieser Sternwarte, war daher auf die beiden ersten Instrumente beschränkt, um die Polhöhe der Sternwarte so genau zu bestimmen, wie es die vorhandenen Hilfsmittel erlaubten. Der Zenitsektor diente zur Bestimmung des Kollimationsfehlers des Mauerquadranten. Da der Mauerquadrant nach Süden ausgerichtet ist und nicht umgehängt werden kann, war eine eigenständige Bestimmung der Polhöhe anhand von Fixsternen unmöglich. Es blieb nur, die Deklinationen der beobachteten Fixsterne nach den zuverlässigsten und neuesten Bestimmungen anderer Astronomen zugrunde zu legen. Mit den 152 Beobachtungen, die vom 27. Januar 1814 bis zum 4. März 1815 am Zenitsektor angestellt wurden, bestimmte der Verfasser die mittleren, auf den Anfang des Jahres 1815 reduzierten Zenitdistanzen von achtzehn Sternen. Diese bedurften jedoch einer Korrektur, da die Prüfung ergab, dass die Gradteilungen auf dem Zenitsektor zu klein und die gemessenen Zenitdistanzen folglich zu groß waren.
Um das Gesetz dieser Korrekturen zu bestimmen, maß der Verfasser mit einem Stangenzirkel die Sehnen mehrerer Bögen auf dem Limbus des Sektors und zugleich die Entfernung vom Mittelpunkt der Bewegung.
Die Formel für die Korrektur, die Herr \textsc{Bessel} in Königsberg aus diesen Daten ableitete, lautet
\[
1^{\prime\prime}3892\,z
\]
wobei $z$ die Zenitdistanz in Grad bezeichnet. Sie gibt jene Messungen recht gut wieder, und die kleinen Differenzen lassen sich mit gutem Grund als Messfehler ansehen.
Der Verfasser hat indessen die Formel
\[
0^{\prime\prime}4225\left(z+\tfrac{1}{10}zz+\tfrac{1}{20}z^{3}\right)
\]
vorgezogen, die eine noch bessere Übereinstimmung zeigt.
Hierbei wird also angenommen, dass die Gradteilungen des Zenitsektors zu klein und außerdem unterschiedlich groß sind.
Genau genommen ist das zweite Glied hier jedoch unzulässig, weil der Nullpunkt alle Bögen halbiert, deren Sehnen gemessen wurden.
Auch hätte die Formel
\[
0^{\prime\prime}585\left(z+\tfrac{1}{28}z^{3}\right)
\]
eine ebenso gute Übereinstimmung ergeben.
Im Übrigen ist es für das Endergebnis fast völlig gleichgültig, welche dieser Korrekturformeln man verwendet. Die so gefundenen Zenitdistanzen dienten nun zur Bestimmung des Kollimationsfehlers des Mauerquadranten, mit dem dieselben Sterne beobachtet worden waren. Mit diesem Fehler wurden die Zenitdistanzen von 36 weiteren, am Mauerquadranten beobachteten Sternen berechnet. Der Vergleich mit den von \textsc{Piazzi}, \textsc{Pond} und \textsc{Oriani} bestimmten Deklinationen ergab für die Polhöhe der Mannheimer Sternwarte als Ergebnis aus 284 Beobachtungen $49^{\circ}\,29^{\prime}\,13^{\prime\prime}5$. Von den 18 am Zenitsektor beobachteten Sternen selbst konnte der Verfasser nur neun auf dieselbe Weise verwenden, da ihm für die übrigen ebenso zuverlässige Bestimmungen der Deklination fehlten. Diese neun ergaben für ihn aus 87 Beobachtungen die Polhöhe $49^{\circ}\,29^{\prime}\,14^{\prime\prime}2$. Der Rezensent hat die Beobachtungen der übrigen neun anhand der Deklinationsbestimmungen in \textsc{Piazzi}s neuem Katalog berechnet, den der Verfasser noch nicht benutzen konnte, und folgende Ergebnisse gefunden:
\begin{center}
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|c|c||l|c|c}
 & Polhöhe & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} & & Polhöhe & \begin{tabular}{c}Anzahl der\\Beobachtungen\end{tabular} \\
\hline
$\sigma$ Perseus & $49^{\circ}\,29^{\prime}\,10^{\prime\prime}4$ & 8 & 725 Perseus & $49^{\circ}\,29^{\prime}\,11^{\prime\prime}5$ & 9 \\
$\psi$ Perseus & 8.3 & 9 & 7 Perseus & 8.2 & 8 \\
$\chi$ Gr. Bär & 8 3 & 5 & $F$ Gr. Bär & 9.8 & 5 \\
$\theta$ Perseus & 15.2 & 5 & $\gamma$ Perseus & 8.2 & 13 \\
$\iota$ Gr. Bär & 8.0 & 5 & \multicolumn{3}{|l}{} \\
\end{tabular}
\end{center}
\noindent\SourceLeaf{604}Für den vom Verfasser als 725 Perseus bezeichneten Stern, dessen Bezeichnung sich nicht finden ließ, wurde der Eintrag II, 253 in \textsc{Piazzi}s Katalog angenommen. Diese 65 Beobachtungen ergeben also im Mittel $49^{\circ}\,29^{\prime}\,9^{\prime\prime}8$. Folglich ergeben alle 152 Beobachtungen am Zenitsektor im Mittel $49^{\circ}\,29^{\prime}\,12^{\prime\prime}3$ und damit sämtliche 436 Fixsternbeobachtungen im Mittel $49^{\circ}\,29^{\prime}\,13^{\prime\prime}1$. Die 66 Sonnenbeobachtungen, die der Verfasser im Jahr 1814 anstellte, ergeben im Mittel nur einige Zehntel einer Sekunde mehr, können aber aus einigen örtlichen Gründen nicht dieselbe Zuverlässigkeit beanspruchen. Dieses Ergebnis aus den Beobachtungen des Verfassers wird nun als das sicherste gelten müssen, bis der Kreis von \textsc{Reichenbach} aufgestellt und zu der einer solchen Sternwarte eigentlich allein würdigen neuen Bestimmung der Polhöhe anhand von Zirkumpolarsternen verwendet worden ist\enspace Übrigens stimmt das obige Ergebnis zwar genau mit der letzten Angabe von \textsc{Barry} überein, doch hatte dieser Astronom nicht bekannt gemacht, wie er zu seiner Bestimmung gelangt war. Da sich deshalb der Grad ihrer Genauigkeit nicht beurteilen ließ, verdient Herr \textsc{Schumacher} für die vollständige Veröffentlichung seiner Beobachtungen den Dank aller Astronomen.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über die römischen Parallaxentafeln}{de-tavole1817}
\clearpage
\fancyhead[L]{\small TAVOLE DELLE PARALLASSI.}
\hypertarget{native-604-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 108. Seiten 1073..1077. 7. Juli 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tavole delle parallassi di altezza, di longitudine e di latitudine calcolate dagli astronomi dell' osservatorio dell' università Gregoriana nel collegio romano.} Rom 1816. Nella stamperia de Romanis. XXXIV und 122 Seiten im Folioformat.

\begingroup\brokenpenalty=10000\relax
Die Bedeckungen von Fixsternen durch den Mond und die Sonnenfinsternisse sind für die Astronomie und Geografie von so großer Bedeutung, dass jeder Beitrag zur Erleichterung der darauf bezogenen Berechnungen dankbar aufgenommen zu werden verdient. Die sogenannte Methode des Neunzigsten ist bei den Astronomen zur Berechnung dieser Phänomene noch immer am gebräuchlichsten, und die Berechnung der Längen- und Breitenparallaxe des Mondes macht einen Hauptteil dieser Methode aus. Die vorliegenden Tafeln sollen diese Berechnung der Parallaxen abkürzen. Der Plan dazu stammt von \textsc{Andreas Conti}, einem der Astronomen der römischen Sternwarte. Bei der Ausführung dieser umfangreichen Arbeit unterstützten ihn seine Kollegen \textsc{Joseph Calandrelli} und \textsc{Jacob Reichenbach}.

Damit sich unsere Leser eine Vorstellung vom Aufbau und Gebrauch dieser Tafeln und vom dadurch zu erzielenden Gewinn machen können, müssen wir sie einzeln genauer untersuchen. Es sind eigentlich \emph{drei} Tafeln. Die erste umfasst 93 Seiten, die zweite und die dritte je 12 Seiten. Dazu kommen auf einem eigenen Blatt noch einige kleine Hilfstafeln. Die erste Tafel enthält nur die Produkte aus der halben Horizontalparallaxe und den Kosinuswerten aller Winkel. Sie hat also zwei Argumente. Das eine Argument ist die Horizontalparallaxe, deren 50 Werte von $53^{\prime}\,20^{\prime\prime}$ bis $61^{\prime}\,30^{\prime\prime}$ in Schritten von 10 Sekunden fortlaufen. Das zweite Argument bilden alle Winkel des Quadranten in Schritten von 10 Minuten. Jede Seite ist zweigeteilt. Die größere Hälfte enthält die eben genannten Produkte, die andere, kleinere Hälfte gibt unter dem Titel Supplement der ersten Tafel die Produkte aus denselben Kosinuswerten und den halben Horizontalparallaxen der Planeten (von $1^{\prime\prime}$ bis $40^{\prime\prime}$). Außerdem gibt sie nochmals die Produkte aus diesen Kosinuswerten und jeder einzelnen Minute von $1^{\prime}$ bis $9^{\prime}$ sowie jedem Vielfachen von zehn Minuten von $10^{\prime}$ bis $90^{\prime}$. Wie man sieht, wurde also an Platz nicht gespart.

\SourceLeaf{605}Die zweite Tafel hat ebenfalls zwei Argumente. Sie gibt uns den Wert des Produkts $\alpha(\sec L - 1)$ für die Argumente $L$ und $\alpha$. Das erste durchläuft die Werte von 0 bis $6^{\circ}$ in Schritten von zehn Minuten, das zweite die Werte von 0 bis $60^{\prime}\,30^{\prime\prime}$ in Halbminutenschritten und zusätzlich alle ungeraden Sekunden von $1^{\prime\prime}$ bis $35^{\prime\prime}$.

Die dritte Tafel enthält 12 Fixsterne, die vom Mond häufig bedeckt werden, den Wert eines Hilfswinkel $\varphi$, der teils von der Breite des Fixsterns, teils von einem weiter unten zu erklärenden Winkel $D - \tfrac{1}{2}\Pi$ abhängt. Die Werte dieses Winkels durchlaufen den ganzen Quadranten von 20 zu 2c Minuten.

Die drei kleinen Hilfstafeln enthalten außerdem den Unterschied zwischen der Tangente und dem Bogen, die Umrechnung von Sekunden in Dezimalteile der Minute und den Wert des Produkts, $\operatorname{tang} \tfrac{1}{2}(D+\tfrac{1}{2}\Pi)\cdot\sin L^{\prime}$, wobei das erste Argument $D+\tfrac{1}{2}\Pi$ alle Winkel des Quadranten und das zweite, $L^{\prime}$, die Winkel von 0 bis $6^{\circ}$ in Schritten von einem Grad umfasst.

Das ist der Inhalt der Tafeln. Uns bleibt noch zu erklären, wie sie gebraucht werden sollen.

Die Höhenparallaxe erhält man sofort, indem man das Ergebnis der ersten Tafel verdoppelt, wenn man die Horizontalparallaxe und die scheinbare Höhe als Argumente verwendet. Ist stattdessen die wahre Höhe gegeben, so wird man die gesuchte Größe durch wiederholte Annäherung erhalten. Dieselbe Bemerkung gilt auch für das Folgende, sofern die zu verwendenden Argumente nicht unmittelbar gegeben sind.

Die Längenparallaxe $\Pi$ wird stets hinreichend genau durch die Formel
\[
\Pi = \dfrac{P \sin h \sin(D+\Pi)}{\cos L}
\]
bestimmt, wobei $P$ die Horizontalparallaxe, $h$ die Höhe des Neunzigsten, $D$ die wahre Länge abzüglich der Länge des Neunzigsten und $L$ die wahre Breite bezeichnet. Ist $\alpha$ die Differenz der Ergebnisse der ersten Tafel, wenn man sie zunächst mit $P$ und $D-h+\Pi$ und dann mit $P$ und $D+h+\Pi$ benutzt, so wird $\Pi$ gleich der Summe sein aus $\alpha$ und dem Ergebnis der zweiten Tafel, wenn man diese mit den Argumenten $\alpha$ und $L$ benutzt.

Die Breitenparallaxe $\pi$ ergibt sich hinreichend genau aus der Formel
\[
\pi = -P[\cos h \cos(L+\pi) - \sin h \sin(L+\pi)\cos(D+\tfrac{1}{2}\Pi)]
\]
oder aus dieser
\[
\pi = -\dfrac{P\cos(h+\varphi)\cos(L+\pi)}{\cos\varphi}
\]
wobei $\varphi$ einen durch die Formel
\[
\operatorname{tang} \varphi = \operatorname{tang}(L+\pi)\cdot\cos(D+\tfrac{1}{2}\Pi)
\]
bestimmten Hilfswinkel bezeichnet. Da die letzte Formel für $\pi$ dieselbe Form hat wie die Formel für $\Pi$, sieht man leicht, wie sich die erste und die zweite Tafel zu ihrer Berechnung verwenden lassen.

Die Hilfsmittel $\varphi$ gibt die dritte Tafel, wenn die Bedeckung eines ihrer zwölf Sterne nach der Methode von \textsc{Carlini} berechnet werden soll. Allgemein aber findet man ihn, indem man das Supplement der ersten Tafel mit der ersten Hilfstafel verbindet. Da der Hilfswinkel $\varphi$ von der scheinbaren Breite abhängt, ist das folgende Verfahren vorgeschrieben, wenn stattdessen die wahre Breite gegeben ist. Setzt man wie oben
\[
P \sin h \sin(D+\Pi) = \alpha
\]
und zugleich
\SourceLeaf{606}\[
\sin(L+\pi)\,\operatorname{tang}\tfrac{1}{2}(D+\tfrac{1}{2}\Pi) = M
\]
so gilt hinreichend genau
\[
\pi = -P\cos(h+\lambda+\pi) - \alpha M
\]
wobei man $M$ mithilfe der letzten Hilfstafel und $\alpha$ und $P\cos(h+\lambda+\pi)$ mithilfe der ersten Tafel findet. Auch hier ist wiederholte Annäherung unvermeidlich.

Wenn wir nun unser Urteil über diese Tafeln offen aussprechen sollen, müssen wir gestehen, dass wir darin keine Erleichterung der Parallaxenrechnungen finden können. Wir halten das Rechnen mit den gewöhnlichen trigonometrischen Tafeln für mindestens ebenso bequem wie die Verwendung dieser Spezialtafeln. Druck und Papier sind übrigens schön, wie man es sich bei allen Zahlenwerken wünschen möchte.

Bemerkenswert ist auch die Widmung dieses Werks an den Papst. Man freut sich über die Unterstützung, die er der römischen Sternwarte gewährt. Was soll man aber von dem leidenschaftlichen Eifern der römischen Astronomen gegen „die Gottlosen, die die Astronomie auf die schändlichste und schrecklichste Weise missbrauchen, das Herz verderben, die wahren Gläubigen verhöhnen und sie als unsinnige Anbeter der Sonne verspotten“ halten? Wer versteht diese seltsamen Beschuldigungen, und wer hätte ohne einen unzweideutigen Hinweis in dieser Widmung erraten, dass sie einem großen Geometer gelten sollen, der gewagt hat, eine Hypothese zur physikalischen Erklärung der Bildung des Sonnensystems aufzustellen?
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über die Mailänder Ephemeriden für 1817}{de-carlini1817}
\clearpage
\fancyhead[L]{\small EFFEMERIDI ASTRONOMICHE DI MILANO PER L'ANNO 1817.}
\hypertarget{native-606-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 144. Seiten 1433..1438. 8. September 1817.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

{\setlength{\rightskip}{0pt plus 3em}\emph{Effemeridi astronomiche di Milano per l'anno \textup{1817} calcolate da} \textsc{Francesco Carlini} \emph{ed} \textsc{Enrico Brambilla}. \emph{Con Appendice.} Aus der K. K. Druckerei. Mailand 1816. 108 und 116 Seiten im Oktavformat.\par}

\begingroup\brokenpenalty=10000\relax
Da die Einrichtung des Kalenders in diesem Jahrgang und die beigefügten Zusätze ganz dieselben sind wie beim vorhergehenden, so haben wir diesmal bloß die Aufsätze des Anhangs anzuzeigen. Im ersten liefert uns Herr \textsc{Oriani} das Verzeichnis der Deklinationen von 40 Sternen aus den in früheren Jahrgängen der Ephemeriden abgedruckten Beobachtungen mit dem drei Fuß großen Vervielfältigungskreis von \textsc{Reichenbach}. Der beigefügte Vergleich mit den Angaben von \textsc{Maskelyne}, \textsc{Piazzi} und \textsc{Pond} ist wegen der von diesen Astronomen angewandten Instrumente bemerkenswert. In Hinsicht auf die erreichbare Genauigkeit setzt Hr.\ \textsc{Oriani} den drei Fuß großen Wiederholungskreis von \textsc{Reichenbach} dem fünf Fuß großen Mauerkreis von \textsc{Troughton} in Greenwich ungefähr gleich, und in Hinsicht auf die Bequemlichkeit des Beobachtens räumt er gleichfalls dem letzteren Instrument keinen Vorzug ein, indem das, was ein viermaliges Wiederholen an Zeit mehr kostet, durch das am Wiederholungskreis bequemere Ablesen ausgeglichen werde. Hierbei ist freilich der zur Berechnung der außerhalb des Meridians gemachten Beobachtungen erforderliche Zeitaufwand nicht in Anschlag gebracht. --- Der zweite Aufsatz, von \textsc{Ottaviano Fabrizio Mossotti}, neue Analyse der Aufgabe, die Bahnen der Himmelskörper zu bestimmen, verdient wegen der Wichtigkeit des Gegenstandes eine etwas ausführlichere Darstellung. Die ganze Behandlung ist rein analytisch und mit Geschicklichkeit durchgeführt. Indessen wird durch die große Menge der Zeichen die Festhaltung des Fadens, die Übersicht des Ganzen und die klare Auffassung dessen, worauf es eigentlich ankommt, etwas erschwert. Das Wesentliche beruht auf Folgendem. Wenn die Hälften der Bahnparameter der zu bestimmenden Bahn und der Erdbahn mit $p$ und $P$, die Produkte von $\BareRoot{p}$ \SourceLeaf{607}mit den Kosinus der Neigung der Ebene der unbekannten Bahn gegen drei feste willkürliche Ebenen mit $c$, $c^{\prime}$, $c^{\prime\prime}$, und ebenso die Produkte von $\BareRoot{P}$ mit den Kosinus der Neigungen der Erdbahn gegen dieselben Fundamentalebenen mit $C$, $C^{\prime}$, $C^{\prime\prime}$ bezeichnet werden, so findet Herr \textsc{Mossotti} drei lineare Gleichungen von der Form
\[
A(c-C)+A^{\prime}(c^{\prime}-C^{\prime})+A^{\prime\prime}(c^{\prime\prime}-C^{\prime\prime}) = 0
\]
wo die Koeffizienten bekannte Größen sind. Diese Gleichungen sind jedoch nur näherungsweise richtig, insofern die Zwischenzeiten nicht unendlich klein sind, und gründen sich eigentlich bloß darauf, dass die drei Flächensegmente, die entstehen, wenn die drei Orte paarweise durch Sehnen verbunden werden, sowohl bei der unbekannten Bahn als auch bei der Erdbahn sehr nahe den Kuben der Zwischenzeiten proportional sind. Eben deswegen, weil jene Gleichungen nur näherungsweise wahr sind, ist es nicht gestattet, sie so zu kombinieren, dass eine der Größen $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$ eliminiert würde, sondern es lässt sich zeigen, dass alle drei Gleichungen eigentlich nur für eine gelten dürfen, und Herr \textsc{Massotti} behält daher auch nur eine von ihnen bei. Da nun diese für sich allein nicht weiterführen kann, nimmt Herr \textsc{Massotti} eine vierte Beobachtung zu Hilfe, die, mit zweien der vorigen verbunden, eine ganz ähnliche Gleichung liefert, deren Verbindung mit der aus den drei ersten Beobachtungen gefolgerten allerdings rechtmäßig ist und zur Bestimmung des Verhältnisses der drei Größen $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$ untereinander benutzt wird, sodass die Resultate in dieser Gestalt erscheinen
\[
c^{\prime}-C^{\prime} = M(c-C), \quad c^{\prime\prime}-C^{\prime\prime} = N(c-C)
\]
Durch Benutzung des oben ausgesprochenen Prinzips findet hernach Herr \textsc{Massotti} auch das Verhältnis der drei Abstände des Himmelskörpers von der Erde zu einer der drei Größen $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$, und endlich die absoluten Werte dieser drei Größen selbst. Da nun $C$, $C^{\prime}$, $C^{\prime\prime}$ für sich bekannt sind, ergeben sich die Werte von $c$, $c^{\prime}$, $c^{\prime\prime}$, und damit $p = cc+c^{\prime}c^{\prime}+c^{\prime\prime}c^{\prime\prime}$, sowie aus
\[
\frac{c}{\BareRoot{p}}, \quad \frac{c^{\prime}}{\BareRoot{p}}, \quad \frac{c^{\prime\prime}}{\BareRoot{p}}
\]
die Größen, von denen die Lage der Bahn des Himmelskörpers abhängt. Die weitere Bestimmung der übrigen Elemente beruht auf bekannten Sätzen und hat nichts Eigentümliches.

Sollen wir nun unser Urteil über diese neue Methode hier abgeben, so erkennen wir zunächst mit Vergnügen an, dass die erwähnte lineare Gleichung zwischen $c-C$, $c^{\prime}-C^{\prime}$, $c^{\prime\prime}-C^{\prime\prime}$ bemerkenswert, und dass es interessant ist, die Möglichkeit einer durchgehend bloß linearen Bestimmung einer unbekannten Bahn entwickelt zu sehen. Eine andere Frage ist nun aber, ob eine solche Methode zur wirklichen praktischen Anwendung zu empfehlen sei. Es ist klar, dass hier nicht alles benutzt ist, und nicht benutzt werden sollte, was in der Theorie der Bewegung in Kegelschnitten liegt, und zwar wird namentlich, um es im Geiste einer Näherungsmethode auszusprechen, die Bedingung ganz ignoriert, dass die Quotienten, wenn jene Segmente mit den Würfeln der Zwischenzeiten dividiert werden, sehr nahe gleich sein müssen der Größe $\dfrac{k^3}{12r^3}$, wo $k$ in der Bedeutung der Theoria Motus Corporum Coelestium zu nehmen ist, und $r$ den Abstand des Himmelskörpers von der Sonne bedeutet. Daher also die Notwendigkeit, eine vierte Beobachtung zu Hilfe zu nehmen bei einer Aufgabe, wo drei Beobachtungen schon die vollständige Auflösung einschließen. Auch abgesehen davon, dass dies in theoretischer Rücksicht nicht angemessen ist, wird dieses Verfahren in praktischer Hinsicht deswegen sehr misslich, weil eigentlich hier die Bestimmung der Bahn auf Größen der \emph{dritten} Ordnung beruht, und daher die unvermeidlichen Beobachtungsfehler einen unverhältnismäßigen Einfluss auf die Resultate äußern müssen, der desto größer sein wird, weil die Methode, als bloße Näherungsmethode, nur kurze \SourceLeaf{608}Zwischenzeiten anzuwenden gestatten kann. Diese Methode wird daher im Allgemeinen nur wenig zuverlässige Resultate geben können, wo die vollständige Benutzung dreier Beobachtungen schon zu einer sehr genauen Näherungsbestimmung führen kann.

Endlich müssen wir noch bemerken, dass, wenn man einmal bloß von jenem Prinzip der Proportionalität der Segmente zu den Würfeln der Zwischenzeiten ausgehen will, man denselben Erfolg einer bloß linearen Bestimmung der Bahn aus vier Beobachtungen auf eine einfachere Art haben kann. Jenes Prinzip gibt nämlich aus drei Beobachtungen mit leichter Mühe eine gleichfalls lineare Gleichung zwischen zwei Abständen von der Erde, und zwischen denselben Abständen findet man auf dieselbe Weise eine zweite ähnliche Gleichung, indem man die zugehörigen beiden Beobachtungen mit einer vierten Beobachtung verbindet. Die Elimination gibt dann diese Abstände selbst, ebenso genau wie die Werte, welche dieselben bei der Anwendung von \textsc{Mossotti}s Methode erhalten, oder vielmehr eigentlich dieselben Werte. Sobald diese Abstände bekannt sind, hat die Bestimmung der ganzen Bahn bekanntlich keine Schwierigkeit. Die weitere Entwicklung dieses Gegenstandes, wozu natürlich hier nicht der Ort ist, müssen wir auf eine andere Gelegenheit versparen. Nur das eine müssen wir noch bemerken, dass der im vorliegenden Jahrgang der Ephemeriden abgedruckte 80 Seiten lange Aufsatz nur das Theoretische von \textsc{Mossotti}s Methode enthält, und also eine versprochene Anwendung auf den \textsc{Halley}’schen Kometen wahrscheinlich im nächsten Jahrgang nachfolgen wird. --- Den Schluss des vorliegenden Jahrgangs macht ein kleiner Artikel von \textsc{Carlini}, worin einige Fehler in \textsc{Delambre}s Tafeln für die Jupitersatelliten berichtigt werden.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Delambres Tafeln der Jupitersatelliten}{de-delambre1818}
\clearpage
\fancyhead[L]{\small DELAMBRE. TABLES ÉCLIPTIQUES.}
\hypertarget{native-608-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 45. Seiten 441..443. 19. März 1818.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tables écliptiques des satellites de jupiter, d'après la théorie de M. le marquis de \textup{\textsc{Laplace}}, et la totalité des observations faites depuis \textup{1662} jusqu'à l'an \textup{1802}; par M. \textup{\textsc{Delambre}}, chevalier de St. Michel etc.} Paris 1817. Bei der Witwe Courcier. Die Einleitung 58 Seiten, die Tafeln 32 halbe Bogen. 4.

\begingroup\brokenpenalty=10000\relax
Die vor beinahe 30 Jahren von Herrn \textsc{Delambre} nach \textsc{Laplace}s Theorie berechneten und in der dritten Ausgabe von \textsc{Lalande}s Astronomie abgedruckten Tafeln für die Verfinsterungen der Jupitertrabanten wurden bekanntlich von den Astronomen mit verdientem Beifall aufgenommen und sind in allgemeinen Gebrauch gekommen. Jener arbeitsame und unverdrossene Rechner hat seitdem die zahlreicher gewordenen Beobachtungen und die noch größere Vervollkommnung der Theorie genutzt, um die Grundlagen seiner Tafeln von Neuem zu verbessern. So sind die vorliegenden neuen Tafeln entstanden, die bereits vor mehreren Jahren gedruckt, aber erst jetzt ausgegeben worden sind. Der große Geometer, unter dessen Leitung diese mühsame Arbeit ausgeführt worden ist, hat ihr bereits das ehrenvolle Zeugnis gegeben: `\textsc{Delambre} a exécuté ce travail important avec le plus grand succès; et ses tables qui réprésentent les observations avec l'exactitude des observations mêmes offrent au navigateur un moyen sûr et facile pour avoir sur le champ, par les eclipses des satellites, et surtout par celles du premier, la longitude des lieux où il atterre.' Die Einrichtung der Tafeln unterscheidet sich wenig von derjenigen der früheren, und die Einleitung gibt eine sehr ausführliche Anleitung zu ihrem Gebrauch. Nur hätten wir gewünscht, dass der Verfasser die Ergebnisse seiner Verbesserungsarbeit ausführlicher mitgeteilt hätte, sodass man die Änderungen, welche die einzelnen durch die Beobachtungen zu bestimmenden konstanten Grundlagen (deren Zahl sich, die Lichtgeschwindigkeit mitgerechnet, be\SourceLeaf{609}kanntlich auf zweiunddreißig beläuft) erfahren haben, klar und leicht hätte überblicken und den Grad der ihnen beizulegenden Genauigkeit hätte beurteilen können. Aus einer Stelle der Einleitung lässt sich schließen, dass alle diese Änderungen sehr gering gewesen sind. Er erklärt, dass, obwohl die Fehler der neuen Tafeln im Allgemeinen geringer sind als die der früheren, `ce que nous avons gagné ne vaut peut-être
pas le travail qu'il a couté', ganz im Geiste der Ansicht, den Wert einer solchen Arbeit allein nach ihrem praktischen Nutzen für die Bestimmung der geografischen Länge zu bemessen. Nur zum Koeffizienten der Lichtgleichung, den Herr \textsc{Delambre} mit $493^{\prime\prime}2$ ansetzt, bemerkt er, dass sich diese Bestimmung auf mehr als 1000 Beobachtungen des ersten Trabanten gründe und dass die davon nicht merklich verschiedene frühere Bestimmung auf 500 Beobachtungen beruht habe. Es ist doch sehr bemerkenswert, dass dieser Koeffizient die Aberrationskonstante $20^{\prime\prime}25$ ergibt, während diese, aus den Rektaszensionen des Polarsterns bestimmt, etwas größer ausfällt. Es wäre indessen vielleicht voreilig, hieraus schon auf einen Unterschied zwischen der Geschwindigkeit des Fixsternlichts und der des Trabantenlichts oder zwischen der Lichtgeschwindigkeit am Umfang der Erdbahn und der näher zur Sonne hin schließen zu wollen. Doch verdient dieser Umstand gewiss fortgesetzte Aufmerksamkeit.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über die Nova Acta Upsaliensis}{de-upsala1818}
\clearpage
\fancyhead[L]{\small NOVA ACTA UPSALIENSIS.}
\hypertarget{native-609-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 70. Seiten 692..694. 2. Mai 1818.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Nova Acta regiae societatis scientiarum Upsaliensis.} Vol. VII. Upsala. 394 Seiten im Quartformat.

\begingroup\brokenpenalty=10000\relax
Diese Sammlung beginnt mit einer vom verstorbenen Prof. \textsc{Erich Prosperin} hinterlassenen Abhandlung über die Bahnen, die die Nebenplaneten um die Sonne beschreiben würden, wenn ihre Hauptplaneten plötzlich vernichtet würden oder aufhörten, auf sie einzuwirken.
Je nach den Umständen können diese Bahnen Ellipsen, Parabeln oder Hyperbeln werden, rechtläufig oder rückläufig.
Die Art des Kegelschnitts hängt teils von der Entfernung des Nebenplaneten von seinem Hauptplaneten ab, teils von der Stelle, an der sich der Nebenplanet bei der vorausgesetzten Vernichtung des Hauptplaneten gerade auf seiner Bahn befindet.
Wenn man mit dem Verfasser die Elliptizität der Bahn des Hauptplaneten um die Sonne und die der ursprünglichen Bahn des Nebenplaneten um seinen Hauptplaneten vernachlässigt und das Produkt aus der Entfernung des Hauptplaneten von der Sonne und seiner Masse (wobei die Masse der Sonne als Einheit genommen wird) $= d$ setzt, die Entfernung des Nebenplaneten von seinem Hauptplaneten hingegen $= D$, dann wird die neue Bahn des Nebenplaneten um die Sonne nach der Vernichtung des Hauptplaneten immer eine Ellipse sein, wenn $D$ größer ist als $(3+\BareRoot{8})d$.
Sie wird immer eine Hyperbel werden, wenn $D$ kleiner ist als $(3-\BareRoot{8})d$.
Zwischen beiden Grenzen kann sie eine Ellipse, eine Parabel oder eine Hyperbel werden.
Ist $D$ größer als $d$, so kann die neue Bahn nicht rückläufig werden.
Ist $D$ größer als $d\BareRoot{\tfrac{1}{2}}$, so kann sie zumindest keine rückläufige Hyperbel werden.
Ist schließlich $D$ kleiner als $d\BareRoot{\tfrac{1}{8}}$, so kann sie keine rechtläufige Ellipse bleiben.
Diese Sätze setzen voraus, dass die Masse des Hauptplaneten im Vergleich zu der der Sonne sehr klein ist und dass die ursprüngliche Bewegung des Nebenplaneten in der Ebene des Hauptplaneten stattfindet. Ohne diese Voraussetzungen bedürfen die Sätze einiger Änderungen.
Herr \textsc{Prosperin} hat jeden einzelnen Nebenplaneten unseres Sonnensystems gesondert betrachtet und sich die Mühe gemacht, dafür sehr umfangreiche Tabellen zu berechnen.
Die Bahn unseres Mondes würde, wo auch immer er die Erde plötzlich verlöre, eine rechtläufige Ellipse bleiben. Die Jupiter-, Saturn- und Uranustrabanten hingegen könnten je nach den Umständen auch parabolische oder hyperbolische Bahnen erhalten.
Offenbar lassen sich diese Sätze nun auch umkehren. \SourceLeaf{610}Ein Weltkörper, der auf einer parabolischen oder hyperbolischen Bahn in die Nähe des Jupiter, Saturn oder Uranus gelangte, würde eine kreisförmige Bahn um den Planeten antreten, wenn dessen Einwirkung erst nach bereits erfolgter Annäherung \emph{mit einem Male} anfinge.
Da es sich in der Natur aber anders verhält, bleibt die ganze Untersuchung eigentlich nichts als ein mathematisches Spielwerk.
Diesen Umstand hat der Verfasser zwar nicht ganz übersehen, aber nicht genügend beherzigt, denn es ist genau ebenso \emph{unmöglich}, dass ein Komet, der zufällig in die Nähe eines Hauptplaneten kommt, durch die bloßen Anziehungskräfte zu dessen Trabanten werden kann, wie dass ein bereits vorhandener Nebenplanet seinen Hauptplaneten verlässt, um sich auf einer parabolischen oder hyperbolischen Bahn zu entfernen.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Bodes Astronomisches Jahrbuch für 1820}{de-bode1820}
\clearpage
\fancyhead[L]{\small ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-610-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 81 und 82. Seiten 801..810. 21. Mai 1818.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr {\upshape 1820}, nebst einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus dem Gebiet der astronomischen Wissenschaften. Mit Genehmigung der Königlichen Akademie der Wissenschaften berechnet und herausgegeben von} Dr. I. E. \textsc{Bode}, königlicher Astronom usw. Berlin. Beim Verfasser und in Kommission bei F. Dümmler. 256 Seiten im Oktavformat, nebst einer Kupfertafel.

\begingroup\brokenpenalty=10000\relax
Das Jahr 1820 zeichnet sich durch mehrere bemerkenswerte astronomische Erscheinungen aus. Außer der großen Sonnenfinsternis vom 7. September, die auch in unserer Gegend ringförmig sein wird, kommen mehrere Bedeckungen von Planeten durch den Mond vor. Davon werden eine des Mars am 28. Januar und zwei des Jupiter am 4. Juni und 18. Oktober in Berlin sichtbar sein. --- Die Zusätze beginnen mit den astronomischen Beobachtungen an der Berliner Sternwarte im Jahr 1816. Unter ihnen heben wir die Beobachtung der Sonnenfinsternis vom 19. November und die der Mondfinsternis vom 4. Dezember hervor. --- Beobachtungen in Halberstadt vom Hauptmann von \textsc{Wahl}. Die Breite von Halberstadt (Moritzplan) wurde durch Sonnenbeobachtungen mit einem 18-zölligen \textsc{Troughton}'schen Spiegelkreis zu $51^{\circ}\,54^{\prime}\,5^{\prime\prime}9$ bestimmt. Herr \textsc{von Wahl} berechnet die Länge aus einer Sonnenfinsternis und einer Bedeckung des Aldebaran zu $1^{\prime}\,17^{\prime\prime}6$ in Zeitmaß östlich der Seeberger Sternwarte. Die hier nach Herrn \textsc{von Wahl}s Rechnung für mehrere verglichene Orte bestimmten Konjunktionszeiten weichen um einige Sekunden von den Ergebnissen ab, die andere bei ihren Berechnungen erhielten. --- Sichtbare Helligkeitsänderungen Algols in den Jahren 1817---1819, berechnet von Prof. \textsc{Wurm}. --- Astronomische Anzeigen und Beobachtungen der Opposition des Jupiter 1816 vom Astronomen \textsc{Derflinger} in Kremsmünster. --- Astronomische Bemerkungen und Berechnung der Opposition der Vesta 1815 und der Sonnenfinsternis von 1820 von Dr. \textsc{Gerling} in Cassel. Dieser Artikel enthält auch eine Berichtigung eines übereilten Urteils über die atmosphärische Refraktion im Jahrbuch für 1819. --- Über das \textsc{Kepler}'sche Problem von Staatsrat und Ritter \textsc{von Schubert}. Dieser Aufsatz ist gewissermaßen eine ausführliche Entwicklung der \textsc{Laplace}'schen Lösung der Aufgabe durch eine unendliche Reihe, die nach den Sinuswerten der Vielfachen der mittleren Anomalie fortschreitet. Ihre Koeffizienten erscheinen ihrerseits als unendliche Reihen nach aufeinanderfolgenden Potenzen der Exzentrizität. In einem späteren Nachtrag hat der Verfasser die allerdings sehr mühsame Entwicklung bis zur 13. Potenz der Exzentrizität geführt. Insofern diese Entwicklung mathematisch interessant ist, muss man dem Verfasser dafür dankbar sein, auch wenn man den astronomischen Wert der Lösung durch eine solche unendliche Reihe im Vergleich mit sogenannten indirekten Lösungen ganz anders beurteilt als er und gerade das, was er zur Empfehlung der ersteren auf Kosten der anderen geltend \SourceLeaf{611}machen will, nur im umgekehrten Sinn für anwendbar hält. Denn gerade beim Gebrauch der Reihe kann man die Genauigkeit nur so weit steigern, wie man die Werte der numerischen Koeffizienten entwickelt hat, während die Genauigkeit der sogenannten indirekten Methode allein durch die Genauigkeit der verwendeten Sinustafeln bestimmt wird. Dass letztere, wenn sie zweckmäßig eingerichtet sind, bei einigermaßen beträchtlichen Exzentrizitäten unvergleichlich bequemer sind, ist ohnehin hinlänglich bekannt. --- Astronomische Beobachtungen an der Wiener Sternwarte 1816 von \textsc{Triesnecker} und \textsc{Bürg}. Beobachtungen von Verfinsterungen der Jupitermonde, Sternbedeckungen und einigen Planetenoppositionen sowie der Mondfinsternis vom 9. Juni und der Sonnenfinsternis vom 18. November. --- Über die Justierung des Meridianfernrohrs von Prof. \textsc{Littrow}. Dieser Aufsatz befasst sich mit der Aufgabe, die Lage des Meridianfernrohrs aus beobachteten Durchgängen zu bestimmen, wenn die Fehler eine endliche Größe haben. Eigentlich ist diese Aufgabe eher von mathematischem als von astronomischem Interesse, da in der Praxis nur solche Fehler vorkommen, die als unendlich klein anzusehen sind. Überdies hängt die Anwendung dieser Methode von der Kenntnis der wahren Kulminationszeiten ab, die man nur mithilfe eines anderen Instruments erhalten kann. Für eine eigenständige Justierung des Meridianfernrohrs dürfte man nur die Unterschiede der wahren Kulminationszeiten als bekannt ansehen und muss dann voraussetzen, dass die Achse des Instruments justiert oder die Neigung gegeben ist. Freilich eignet sich auch dieses Verfahren nur für Meridianfernrohre von geringerem Rang, und bei einem Instrument ersten Ranges ist eine Justierung, die von der Kenntnis der Rektaszensionen abhängt, unzulässig. --- Aus einem Brief desselben Astronomen wird ein Auszug aus einer Untersuchung wiedergegeben, die darauf abzielt, die Planetenmassen zu bestimmen, welche die Bewegung der Erde stören. Da die Untersuchung in der Zeitschrift für Astronomie ausführlich abgedruckt ist, erlauben wir uns einige Bemerkungen dazu. Der Vergleich mit der Zeitschrift zeigt, dass ein Druckfehler im vorliegenden Auszug die Unsicherheit (genauer den wahrscheinlichen Fehler) der Venusmasse auf das Zehnfache erhöht hat. Der Verfasser hat 189 Greenwicher Sonnenbeobachtungen mit \textsc{von Zach}s Sonnentafeln verglichen und durch Zusammenfassung in Gruppen 43 Bedingungsgleichungen entwickelt, die 11 unbekannte Größen enthalten Er beschränkt sich jedoch darauf, nach der Methode der kleinsten Quadrate nur für eine von ihnen, nämlich für die Korrekturen der Epoche, der Venusmasse, der Marsmasse und der Mondmasse, die Werte zu bestimmen. Wir sehen jedoch nicht recht ein, warum von den elliptischen Elementen gerade die Epoche allein und mit Vorrang vor der Länge des Perigäums und der Exzentrizität berücksichtigt wird. Auch die Aussage, dass die Epoche nicht leicht mit einiger Genauigkeit anzugeben sei, bedürfte wohl einer Korrektur. Ferner ist das Urteil (Zeitschrift, S. 285), dass sich die Nutation aus Sonnenbeobachtungen mit größerer Sicherheit bestimmen lasse als die Venusmasse, unhaltbar, zumindest wenn von Sonnenlängen die Rede ist, die aus beobachteten Rektaszensionen bestimmt sind. Unmittelbar beobachtet werden nämlich die Unterschiede der Rektaszension zwischen der Sonne und den Fundamentalfixsternen, und diese Unterschiede werden von der Nutation nur schwach beeinflusst. Die Sonnenlängen selbst enthalten schon schon die für die Fixsterne berechnete Nutation, und man muss daher immer nur nahezu genau dieselbe Nutation wiederfinden, die man der Rechnung zugrunde gelegt hatte. Was schließlich die Ergebnisse selbst betrifft, die Herr \textsc{Littrow} für die genannten vier Größen selbst ermittelt hat, so wäre eine Wiederholung der Rechnung sehr zu wünschen. In ihr sind nämlich mehrere Fehler erkennbar, bei denen sich schwer entscheiden lässt, ob es sich um Druckfehler, Schreibfehler oder Rechenfehler handelt. Aus der Natur der Methode der kleinsten Quadrate ergibt sich, dass die Koeffizienten von $\mu^{\prime\prime\prime}$ in der ersten und von $\mu$ in der dritten Gleichung auf S. 292 gleich sein müssen, da sie hier ganz verschieden sind. Auch die Koeffizienten von $\mu^{\prime\prime\prime}$ in der zweiten und von $\mu^{\prime}$ in der dritten Gleichung sollen genau dieselben sein. Als Summe der Fehlerquadrate vor Anwendung \SourceLeaf{612}der gefundenen Korrektur ermittelte Herr \textsc{Littrow} 973, nach ihrer Anwendung 727. Uns scheint jedoch, dass diese Verringerung beträchtlich stärker hätte ausfallen müssen. Der Auffassung, es sei zweckmäßiger, die Fehler selbst mit ihren Vorzeichen zu addieren als ihre Quadrate, ist nicht zuzustimmen. Denn dass jene Summe verschwindet, belegt \emph{nur} die Wirksamkeit der Korrektur der Epoche und sagt gar nichts über die anderen Korrekturen aus. Wir wünschen, dass der Verfasser diese Bemerkungen als Zeichen der Aufmerksamkeit versteht, mit der wir seine wertvolle Untersuchung verfolgt haben, und dass er die Untersuchung seinem Versprechen gemäß bald in größerem Maßstab ausführt. --- Astronomische Beobachtungen aus dem Jahr 1816 an der Prager und an der Wilnaer Sternwarte. Zu den Prager Beobachtungen gehören die vollständige Beobachtung der Sonnenfinsternis vom 18. November und die Opposition der Ceres, zu den Wilnaer Beobachtungen die Opposition der Pallas. --- Besonders wertvoll sind die Beobachtungen von Professor \textsc{Bessel} an der Königsberger Sternwarte. Sie umfassen sechs Planetenoppositionen, fünf Sternbedeckungen, die Mondfinsternis vom 4. Dezember 1816, die Zenitdistanzen der Sonne zu beiden Sonnenwenden und die Rektaszension des Polarsterns. --- Bemerkungen anlässlich der großen Sonnenfinsternis am 19. November 1816. Da eine große Sonnenfinsternis eine der seltenen Gelegenheiten ist, bei denen die Wetterverhältnisse an einer großen Zahl von Orten öffentlich bekannt werden, hatte der Herausgeber den glücklichen Gedanken, alle Orte zusammenzustellen, an denen ein klarer Himmel die vollständige Beobachtung erlaubte, ferner jene, an denen wechselhaftes Wetter nur zeitweise etwas von der Finsternis zu beobachten erlaubte, und schließlich jene, an denen ein ganz bedeckter Himmel gar nichts davon sichtbar werden ließ. Das Ergebnis zeigt, dass alle diese Orte ohne Zusammenhang und Regelmäßigkeit bunt durcheinanderliegen, und eignet sich daher sehr dazu, den Glauben an spezielle Wetterprophezeiungen etwas zu erschüttern. Der Verfasser fügt noch einige Bemerkungen zu der Erfahrung hinzu, dass es bei totalen Finsternissen gewöhnlich nicht so dunkel wird, wie man erwartet. Was er aber als Versuch anführt, den bei totalen Finsternissen zuweilen beobachteten Ring um den Mond zu erklären, ist uns nicht ganz klar geworden. --- Beobachtungen der Verfinsterungen der Jupitersatelliten und der Sternbedeckungen an der Greenwicher Sternwarte von 1811---1814 sowie die ebenfalls dort angestellten Beobachtungen des großen Kometen von 1811. --- Neue Elemente der Vestabahn von Professor \textsc{Gerling}. --- Astronomische Beobachtungen an der Göttinger Sternwarte von Prof. \textsc{Gauss}. Mondfinsternis vom 4. Dezember 1816, Polhöhe der neuen Sternwarte aus 158 Beobachtungen des Nordsterns und Beobachtungen der Sommersonnenwende von 1817. Diese Beobachtungen ergaben dasselbe Resultat, das die Astronomen seit mehreren Jahren in Verlegenheit versetzt. Die Polhöhe aus Zirkumpolarsternen fällt um mehrere Bogensekunden größer aus als die aus Sonnenbeobachtungen, obwohl die genannten Beobachtungen ohne das sonst am Objektiv angebrachte Gegengewicht vorgenommen wurden, das einige als mögliche Ursache dieses Unterschieds verdächtigten. Seitdem diese Beobachtungen, die die Unhaltbarkeit dieser Vermutung beweisen, durch die Zeitschrift für Astronomie bekannt gemacht worden sind, hat Herr Prof. \textsc{Bohnenberger} eine neue Hypothese zur Erklärung des rätselhaften Phänomens aufgestellt. Daraufhin wurde an dem \textsc{Reichenbach}-Kreis, mit dem die obigen Beobachtungen angestellt wurden, eine Änderung vorgenommen, deren Wirkung bei den Beobachtungen der letzten Wintersonnenwende für die Richtigkeit der Hypothese von \textsc{Bohnenberger} zu sprechen scheint. Ob diese Hypothese aber ausreicht, um das Phänomen \emph{ganz} zu erklären, oder ob man nicht vielmehr das Zusammenwirken \emph{mehrerer} Ursachen annehmen muss, wird an anderer Stelle untersucht werden. --- Beobachtung der Sonnenfinsternis vom 19. November 1816 in Glatz durch General \textsc{von Lindener}. --- Nachrichten über die Lebensumstände des verstorbenen \textsc{Triesnecker} von Prof. \textsc{Bürg}. --- Bestimmungen für den Polarstern von Baron \textsc{von Lindenau}. Die sehr verdienstvolle Auswertung von achthundert Beobachtungen des Polarsterns hat mehrere interessante Ergebnisse erbracht. Neu bestimmt wurden die \SourceLeaf{613}Aberrationskonstante zu $20^{\prime\prime}44861$ (wahrscheinlicher Fehler nach der Wahrscheinlichkeitstheorie von \textsc{Gauss-Laplace} $\pm0^{\prime\prime}032$), die Nutationskonstante zu $8^{\prime\prime}97707$ (wahrscheinlicher Fehler $\pm0^{\prime\prime}04421$) und die Parallaxe des Polarsterns zu $0^{\prime\prime}14444$ (wahrscheinlicher Fehler $\pm0^{\prime\prime}05568$). Aus der Nutationskonstante in Verbindung mit der Präzessionskonstante hat Herr \textsc{von Lindenau} außerdem versucht, mithilfe einiger Formeln der Mécanique Céleste und einer ihm von \textsc{Gauss} mitgeteilten Bedingungsgleichung die Abplattung der Erde und die Masse des Mondes abzuleiten. Für Erstere fand er einen Wert nahe $\tfrac{1}{316}$. In die verwendeten Formeln und die Rechnung haben sich jedoch mehrere Fehler eingeschlichen, deren Berichtigung durch Herrn \textsc{von Lindenau} selbst an geeigneter Stelle zu erwarten ist. Es ist bloßer Zufall, dass das obige Ergebnis der Wahrheit so nahekommt. Wenn alle Fehler sachgerecht korrigiert werden, ergibt sich für die Abplattung etwa $\tfrac{1}{203}$. Dabei ist jedoch zu beachten, dass die von \textsc{Gauss} angegebene Bedingungsgleichung (aus der in der hier abgedruckten Form der Koeffizient $\tfrac{3}{5}$ weggelassen werden muss) insofern hypothetisch ist, als sie die Ähnlichkeit der Schichten gleicher Dichte im Erdsphäroid voraussetzt. --- Im Jahr 1817 an der Seeberger Sternwarte vom Adjunkten \textsc{Enke} beobachtete Oppositionen des Jupiter und des Uranus. Die letztere ist besonders deshalb wichtig, weil Uranus noch nie so nahe an seinem Knoten beobachtet worden ist. --- Über die Verbesserung einer bereits ungefähr bekannten Kometenbahn, von Dr. \textsc{Olbers}. Hier wird ein unangemessenes Urteil berichtigt, das ein Astronom über die von \textsc{Olbers} für den genannten Zweck vorgeschlagene Methode gefällt hatte. Zugleich wird gezeigt, wie sich diese Methode durch Hinzufügen einer vierten Hypothese zur Bestimmung der elliptischen Bahn einrichten lässt. Dieses brauchbare Verfahren verdient es, neben anderen empfohlen zu werden. Der Verfasser bemerkt im Übrigen zu Recht, dass es eine nicht zu rechtfertigende Verschwendung von Kraft und Zeit wäre, wenn man bei \emph{allen} Kometen die Bahn als Ellipse zu berechnen unternähme. Dieses Urteil darf jedoch niemanden, der dazu in der Lage ist, davon abschrecken, die Bahn eines Kometen, dessen beobachtete Bewegung eindeutig von der Parabel abweicht, mit aller Sorgfalt zu bestimmen. Auch wird der hochverdiente Verfasser es gewiss nicht missbilligen, wenn angehende Astronomen, um ihre Fähigkeiten für eine Aufgabe zu üben, die doch nicht jedermanns Sache ist, sich vielleicht auch an einem Kometen versuchen, bei dem das Ergebnis am Ende nur eine Abweichung von der Parabel zeigt, die innerhalb recht unsicherer Grenzen liegt. --- Neue Berechnung der Säkularänderungen der Elemente der Erdbahn, von Prof. \textsc{Nicolai}. Diese sehr verdienstvolle Arbeit wurde durch die Vermutung veranlasst, dass der Unterschied zwischen der Bestimmung der Venusmasse, die Herr \textsc{von Lindenau} mithilfe der Theorie des Merkur gefunden hat, und derjenigen, die aus der Abnahme der Schiefe der Ekliptik nach der Theorie von \textsc{Laplace} gefolgert wurde, darauf beruhen könnte, dass Letzterer nur eine angenäherte Bestimmung der Säkularänderungen gibt. Der Verfasser hat daher die Säkularänderungen sämtlicher Elemente der Erdbahn nach der neuen (noch nicht öffentlich bekannt gemachten) Methode von \textsc{Gauss}, die vollkommen streng ist, mit größter Sorgfalt neu berechnet. Das Ergebnis hat jene Vermutung jedoch nicht bestätigt, da die neuen Resultate von den älteren doch nicht wesentlich abweichen. --- Beobachtung der Oppositionen von Vesta, Pallas, Jupiter und Uranus im Jahr 1817 an der Mannheimer Sternwarte durch denselben Astronomen. --- Geometrischer Lauf der Vesta 1817---1818, berechnet von Prof. \textsc{Gerling} in Marburg, und der Pallas, berechnet von Dr. \textsc{Tittel} in Göttingen. --- Ein Auszug aus einem Schreiben von Dr. \textsc{Struve} in Dorpat berichtet unter anderem über eine noch vorzunehmende trigonometrische Vermessung Livlands. --- Preisverzeichnis astronomischer Instrumente im Institut des Herrn \textsc{von Utzschneider} in Benediktbeuern. --- Die vermischten astronomischen Beobachtungen, Bemerkungen und Nachrichten, die diesen Jahrgang abschließen, enthalten auch noch mehrere astronomische und geografische Bestimmungen, die wir aus Platzgründen hier nicht einzeln nennen können.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1820}{de-connaissance1820}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\SourceLeaf{614}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 40 und 41. Seiten 402..408. 11. März 1819.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\noindent\emph{Connaissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an {\upshape 1820}, publiée par le bureau des longitudes.} Paris 1818. Bei der Witwe Courcier. 446 Seiten. Großoktav.

\begingroup\brokenpenalty=10000\relax
In der Einrichtung des Kalenders finden wir in diesem Jahrgang nur eine Änderung. Die Namen der Heiligen, die sonderbarerweise seit ein paar Jahren zwischen die astronomischen Rubriken gesetzt worden waren, sind wieder weggelassen worden. Den dadurch gewonnenen Platz hat man dazu verwendet, beim Abstand des Widderpunkts von der Sonne und bei der Deklination der Sonne eine Differenzspalte hinzuzufügen. Stattdessen hätte man wohl etwas Brauchbareres wählen können. Bei der Tafel zur geografischen Lage der wichtigsten Orte der Erde wird versichert, dass sie erneut durchgesehen worden sei und dass man diese neueste Ausgabe als die genaueste und zuverlässigste anzusehen habe. Diese Versicherung ist jedoch ein stehender Bestandteil, und man braucht in diesem Band ebenso wie in seinen Vorgängern nicht lange zu suchen, um sich davon zu überzeugen, dass dieses Verzeichnis sehr nachlässig redigiert wird. So finden wir z.\,B., die Polhöhe von Ofen um $32^{\prime\prime}$, die von Göttingen um $24^{\prime} 26^{\prime\prime}$ zu groß, die von Königsberg um $38^{\prime\prime}$ zu klein und die von Mannheim um $5^{\prime\prime}$ zu groß. Beim ersten und dritten dieser Orte mögen andere Punkte als die gegenwärtigen Sternwarten zugrunde liegen. Das wenigstens hätte jedoch nicht der Fall sein sollen. Von den Beigaben gehen wir hier nur auf die Originalaufsätze ein und übergehen stillschweigend die auch in diesem Band sehr zahlreichen, weitschweifigen Auszüge aus anderen Büchern und Abhandlungen. Den Anfang machen die wertvollen Tafeln für Vesta von \textsc{Daussy}, die auf den im Jahrgang 1818 abgedruckten Elementen und Störungsformeln beruhen. Darauf folgt eine lehrreiche Abhandlung von \textsc{Laplace} über den Apparat zur Bestimmung der Länge des Sekundenpendels. Darin wird besonders der Einfluss des Umstands untersucht, dass die Schneide, auf der das Pendel schwingt, streng genommen keine mathematische Linie, sondern ein Stück einer kleinen Zylinderfläche ist. Die vortrefflichen Versuche von \textsc{Borda} zu diesem Gegenstand verdienten diese subtile Berücksichtigung. --- Über die Bestimmung der Senkrechten zum Erdmeridian und über verschiedene andere damit zusammenhängende Aufgaben, von \textsc{Puissant}. Unseres Erachtens ist die gesamte bisherige Behandlungsweise dieser Gegenstände noch nicht die richtige. Erst wenn man sie aus neuen Blickwinkeln betrachtet (was hier nicht geschehen ist), darf man hoffen, Vollständigkeit und Genauigkeit mit Einfachheit und Flexibilität bei den Rechenoperationen zu verbinden. Es scheint umso wünschenswerter, dass die Geometer ihre Aufmerksamkeit darauf richten, da gegenwärtig mehrere Regierungen groß angelegte Vermessungen veranlassen, die, mit den besten Hilfsmitteln ausgeführt, auf neue und wichtige Erkenntnisse über die Gestalt der Erde hoffen lassen. Nach einer hier von Herrn \textsc{Puissant} gegebenen Mitteilung hat auch die französische Regierung eine neue Triangulation beschlossen, die an die Meridianlinie von Dünkirchen und an die Senkrechte von Brest nach Straßburg angeschlossen und auf das ganze Königreich ausgedehnt werden soll. --- Über die elliptische Bahn des Kometen von 1783 und ihre Ähnlichkeit mit der Bahn des Kometen von 1793, von \textsc{Burckhardt}. Die geringe Übereinstimmung der Beobachtungen des Kometen von 1783 mit den von verschiedenen Astronomen erprobten parabolischen Elementen veranlasste Herrn \textsc{Burckhardt}, diese Bahn als elliptisch zu berechnen. Herr \textsc{Burckhardt} erhielt eine Ellipse mit einer Umlaufzeit von $5\tfrac{1}{2}$ Jahren, die die Beobachtungen bei weitem besser darstellt. Auch eine Ellipse mit einer Umlaufzeit von 10 Jahren ergab noch eine recht gute Übereinstimmung. Da diese Elemente einige Ähnlichkeit mit denen des zweiten Kometen von 1793 haben, schien es denkbar, dass beide Kometen identisch wären. Deshalb unterzog \SourceLeaf{615}Herr \textsc{Burckhardt} auch die Beobachtungen des Kometen von 1793, die bisher noch nicht gedruckt worden waren, einer neuen Berechnung. Leider sind diese Beobachtungen wenig genau. Es ist kaum möglich, anhand der hier mitgeteilten Ergebnisse ein bestimmtes Urteil zu fällen, zumal sich dabei wahrscheinlich Druckfehler eingeschlichen haben, deren Berichtigung sich nicht erraten lässt (die Länge des Knotens, die \textsc{Saron} für eine parabolische Bahn als $83^{\circ}\,55^{\prime}$ ermittelt hatte, wird von Herrn \textsc{Burckhardt} für die eine elliptische Bahn mit $359^{\prime}\,4^{\prime}\,48^{\prime\prime}$ (sic) angegeben und bei einer zweiten elliptischen Bahn ganz ausgelassen). Gleichwohl verdient Herr \textsc{Burckhardt} Dank dafür, dass er die Aufmerksamkeit der Astronomen auf diesen Kometen gelenkt und die Beobachtungen von \textsc{Messier} zu diesem Kometen hier erstmals bekannt gemacht hat. --- Auszug aus einem Schreiben von Herrn \textsc{Schumacher} an Herrn \textsc{Delambre}. Die Unterschiede zwischen \textsc{Tycho}s und \textsc{Picard}s Azimutbestimmungen auf der Insel Hueen werden hier anhand einer Abhandlung \textsc{Augustin}s befriedigend aufgeklärt. Der Turm von Helsingborg, den \textsc{Picard} beobachtet hatte, war der falsche. Er war erst nach \textsc{Tycho}s Zeit erbaut worden. Außerdem hatte \textsc{Tycho} anfangs mit unvollkommenen Instrumenten seine Mittagslinien um einen Viertelgrad falsch gezogen. Diesen Fehler hatte er aber laut der Historia Coelestis schon einige Jahre später selbst bemerkt und berichtigt. --- Über einen Aufsatz von Herrn \textsc{Littrow} über die thermometrische Korrektur der Strahlenbrechung. Herr \textsc{Delambre} verteidigt hier sehr ausführlich seine eigene Tafel, der Herr \textsc{Littrow} Ungenauigkeit vorgeworfen hatte. Doch obwohl diese Rechtfertigung 10 Seiten einnimmt, wird nicht klar hervorgehoben, worin eigentlich der Fehler von Herrn \textsc{Littrow} bestand. Herr \textsc{Littrow} hatte voreilig angenommen, wenn die Dichte der Luft, die beim Gefrierpunkt als Einheit angesetzt wird, für eine Temperatur von $\alpha$ Grad darüber durch die Formel
\[
\frac{1}{1+0.0046875\,\alpha}
\]
 ausgedrückt wird, bleibe \emph{dieselbe} Formel auch dann gültig, wenn die Dichte bei $8^{\circ}$ als Einheit angesetzt wird und $\alpha$ dann den Thermometerstand über $8^{\circ}$ bezeichnet. Diese Annahme ist offenbar unrichtig. --- Über ein neues Mittel, die Dauer der Pendelschwingungen zu regulieren, von Herrn \textsc{Prony}. Die Pendelstange ist etwas nach oben verlängert. An ihr ist eine sehr dünne, kurze Querstange durch Reibung so befestigt, dass sie sich in einer zur Pendelstange senkrechten Ebene drehen lässt. An jedem Ende trägt die Querstange ein Kügelchen aus Platin. Offensichtlich ist das Trägheitsmoment dieses Pendels in Bezug auf die Schwingungsachse am kleinsten, wenn die Querstange parallel zu dieser Achse steht, am größten hingegen, wenn beide einen rechten Winkel miteinander bilden. Im ersten Fall schwingt das Pendel daher am schnellsten, im anderen am langsamsten. Bei geeignet gewählten Abmessungen des Apparats ist dadurch eine sehr feine Regulierung möglich, mit dem beachtlichen Vorteil, dass man den Gang korrigieren kann, ohne die Uhr anzuhalten. --- Über mehrere unter den Sternen \textsc{Flamstead}s gefundene Beobachtungen des Planeten Uranus, von Herrn \textsc{Burckhardt}. Ganz zufällig fand Herr \textsc{Burckhardt} bei anderen Nachforschungen in \textsc{Flamstead}s Historia Coelestis noch \emph{fünf} Uranusbeobachtungen (1712 März 22; 1715 Feb. 21. 22. 25 und April 18, alles nach altem Stil). Dieser Fund ist umso unerwarteter, als alle Astronomen den Gegenstand durch Herrn \textsc{Bode}s Nachforschung für ausgeschöpft hielten, und umso wertvoller, als die Beobachtungen von 1715 eine sehr gute Bestimmung der Opposition liefern, während die einzelne Beobachtung von 1690 noch mit einer Unsicherheit behaftet sein kann. \textsc{Flamstead} hat also den Planeten unwissentlich nicht weniger als sechsmal beobachtet, und die Entdeckung hätte ihm selbst gar nicht entgehen können, wenn er die Gewohnheit gehabt hätte, seine Beobachtungen immer gleich an Ort und Stelle zu überprüfen, wenn auch nur oberflächlich, und sie miteinander zu vergleichen. --- Über die kleinen Gleichungen in der Jupiterbewegung, von \emph{ebendemselben}. Herr \textsc{Burckhardt} gibt die numerischen Werte mehrerer von \textsc{Laplace} übergangener Gleichungen der \SourceLeaf{616}zweiten bis sechsten Ordnung an, von denen einige immerhin eine gewisse Bedeutung haben. Da die entsprechenden in der Theorie der Saturnbewegung übergangenen Gleichungen noch beträchtlich größer sein müssen, wäre es wohl möglich, dass dieser Umstand zu dem auffallenden Unterschied beigetragen hat, der sich bekanntlich bei der Bestimmung der Jupitermasse aus der Saturnbewegung und aus der Pallasbewegung ergeben hat. --- Von \emph{demselben}, Bemerkungen über verschiedene Fixsterne. --- Kometenbeobachtungen an der Königlichen Sternwarte in Paris von 1811---1815 (größtenteils schon anderswo gedruckt), nebst Elementen, die Herr \textsc{Nicollet} daraus abgeleitet hat. --- Anwendung der Wahrscheinlichkeitsrechnung auf die geodätischen Arbeiten, von \textsc{Laplace}. Die Wahrscheinlichkeitsrechnung findet dort Anwendung, wo mehr als das unbedingt Nötige beobachtet worden ist, sofern die Beobachtungen keine absolute Genauigkeit haben. Sie lehrt, wie man die Beobachtungen am vorteilhaftesten kombiniert und die relative Zuverlässigkeit der Ergebnisse bestimmt. Herr \textsc{Laplace} betrachtet hier den Fall, dass auf der Oberfläche einer Kugel zwei Punkte durch ein Dreiecksnetz verbunden sind, in den Dreiecken alle Winkel beobachtet und \emph{zwei} Grundlinien gemessen worden sind, eine am Anfang, die andere am Ende des Netzes. Die Winkelmessungen werden als fehlerbehaftet, die Grundlinie als fehlerfrei betrachtet. Gesucht werden die Länge des Bogens, der die beiden Punkte verbindet, und die Winkel, die er mit der ersten und der letzten Dreiecksseite bildet. Man sieht, dass dies nur eine sehr spezielle Aufgabe ist und die Anwendung der Wahrscheinlichkeitstheorie auf die höhere Geodäsie dadurch keineswegs ausgeschöpft ist.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Bodes Astronomisches Jahrbuch für 1821}{de-bode1821}
\clearpage
\fancyhead[L]{\small ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-616-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 80. Seiten $793\;\therefore\;800$. 20. Mai 1819.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr {\upshape 1821} nebst einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus dem Gebiet der astronomischen Wissenschaften. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, \emph{königlicher Astronom usw.} Berlin 1818. Beim Verfasser und in Kommission bei Ferd. Dümmler. 250 Seiten im Oktavformat, nebst einer Kupfertafel.

\begingroup\brokenpenalty=10000\relax
Da die Einrichtung des astronomischen Kalenders unverändert geblieben ist, brauchen wir nur über die begleitenden Aufsätze zu berichten. Der erste von Prof. \textsc{Degen} in Kopenhagen behandelt das \textsc{Kepler}'sche Problem und entwickelt die Koeffizienten der Reihe für die Mittelpunktsgleichung um zwei Ordnungen weiter als der im vorhergehenden Jahrgang enthaltene Aufsatz von \textsc{Schubert} über dieselbe Aufgabe. Wir verweisen dabei auf das, was wir bei der Besprechung des letzteren angemerkt haben. --- Beobachtete Trabantenverfinsterungen, Sternbedeckungen und Planetenoppositionen von Prof. \textsc{Bürg} an der Wiener Sternwarte. --- Beobachtete Sonnenwenden in den Jahren 1812---1817 an der Turiner Sternwarte von \textsc{Plana}. Auch diese an einem \textsc{Reichenbach}'schen Multiplikationskreis mit stehender Säule, von 18 Zoll Durchmesser, angestellten Beobachtungen ergeben aus den Wintersonnenwenden eine um 4 Bogensekunden geringere Schiefe der Ekliptik als aus den Sommersonnenwenden. Wenn der Herausgeber in einer Anmerkung sagt, dass diese so bemerkenswerte Erscheinung bereits von Astronomen und Physikern untersucht und erklärt worden sei, und auf S. 197 noch bestimmter behauptet, dass sie von \textsc{Bessel} \emph{durch eine verbesserte Refraktionstafel} beseitigt worden sei, so beruht dies auf einem Irrtum. Denn jener Unterschied verschwindet bei Anwendung der \textsc{Bessel}'schen Refraktionstafel keineswegs, sondern fällt eher noch etwas größer aus als bei Anwendung anderer Refraktionstafeln. --- Beobachtete Planetenoppositionen in Kremsmünster von \textsc{Derflinger}. --- Über verschiedene astronomische \SourceLeaf{617}Gegenstände von \textsc{Littrow}. Der Kürze halber beschränken wir uns hier auf einige Bemerkungen zu den Ergebnissen, die Herr \textsc{Littrow} aus den Königsberger Beobachtungen gewonnen hat. Das bereits früher in der Zeitschrift für Astronomie mitgeteilte Verzeichnis der von Herrn \textsc{Littrow} aus den Königsberger Beobachtungen abgeleiteten Polardistanzen von 23 Fixsternen ist hier erneut abgedruckt. Bekanntlich sind diese Polardistanzen alle um mehrere Bogensekunden größer als diejenigen, die \textsc{Piazzi}, \textsc{Oriani} und \textsc{Pond} in großer Übereinstimmung aus ihren Beobachtungen abgeleitet haben. Es bleibt zu hoffen, dass die Ursache dieses auffallenden Unterschieds in Zukunft gefunden wird und man daraus Lehren für die praktische Astronomie ziehen wird. Doch so sehr wir auch die ausgezeichnete Sorgfalt anerkennen, mit der der vortreffliche Königsberger Astronom die Teilungsfehler seines Kreises bestimmt hat, so erscheint uns das Urteil Herrn \textsc{Littrow}s, dass die Königsberger Beobachtungen vor allen anderen von allen konstanten Fehlern ganz freizusprechen sind, zu voreilig und gewagt. Herr \textsc{Littrow} teilt hier ferner die von ihm aus den beiden ersten Jahrgängen der Königsberger Beobachtungen abgeleiteten Rektaszensionsunterschiede der 36 \textsc{Maskelyne}'schen Fundamentalsterne mit, zusammen mit den Gewichten und wahrscheinlichen Fehlern, die diesen Bestimmungen beizulegen sind. Hätten diese Bestimmungen wirklich die Zuverlässigkeit, die ihnen hier zugeschrieben wird, so besteht kein Zweifel, dass sie alles, was wir bisher in dieser Art besaßen, weit übertreffen würden. Doch gerade diese unerhörte Genauigkeit, die man sonst mit den bisherigen Hilfsmitteln nur durch Beobachtungen über die Dauer eines Menschenalters erreichen könnte und die angeblich aus zweijährigen Beobachtungen erreicht worden sein soll, macht eine schärfere Prüfung umso notwendiger, da dieser Gegenstand für die praktische Astronomie von höchster Wichtigkeit ist. Das neueste Heft der Zeitschrift für Astronomie, in dem Herr \textsc{Littrow} sein Verfahren näher angegeben hat, ermöglicht diese Prüfung. Wir sehen daraus, dass Herrn \textsc{Littrow}s Behandlung der Beobachtungen schon für sich genommen dem Geist der Methode der kleinsten Quadrate nicht entspricht und, was noch viel wichtiger ist, dass seine Bestimmung des Gewichts der Ergebnisse diesem Geist in mehreren wesentlichen Punkten ganz entgegensteht und dadurch illusorisch ist. Herr \textsc{Littrow} setzt (Zeitschrift für Astronomie, 6. Band, S. 23) das Gewicht der Bestimmung des Rektaszensionsunterschieds zweier Sterne aus ihren Rektaszensionsunterschieden zu einem dritten, wenn die letzteren Bestimmungen die Gewichte $p$ und $q$ haben, $=\dfrac{4pq}{p+q}$, was falsch ist. Die richtige Formel lautet nur $\dfrac{pq}{p+q}$. Schon dies allein würde die Gewichte seiner Endergebnisse auf fast ein Viertel ihres angeblichen Werts verringern. Noch stärker fällt jedoch der von Herrn \textsc{Littrow} übersehene Umstand ins Gewicht, dass die Verbindung der Teilergebnisse zu einem Endergebnis und die Bestimmung des Gewichts des letzteren nur unter der Voraussetzung gültig sind, dass jene alle ganz unabhängig voneinander sein müssen, was hier keineswegs der Fall ist. Herrn \textsc{Littrow}s große Zahlen werden dadurch so stark herabgesetzt, dass z.\,B. die Bestimmung des Rektaszensionsunterschieds zwischen $\gamma$ im Pegasus und $\alpha$ im Schwan, die angeblich das Gewicht von 1507 einzelnen Vergleichen haben soll, schwerlich viel mehr als das Gewicht von 40 einzelnen Vergleichen behalten dürfte. Auch gegen einige andere Punkte der Rechnung von Herrn \textsc{Littrow} ließen sich Einwände erheben, die wir hier aber der Kürze halber übergehen müssen. --- Opposition der Pallas 1816, und andere astronomische Beobachtungen 1817 von \textsc{David} und \textsc{Bittner} an der Prager Sternwarte. Wir geben hier nur einige Bemerkungen über die mit einem 12-zölligen Multiplikationskreis von \textsc{Reichenbach} beobachteten Zenitdistanzen der Sonne und von Fixsternen. Beobachtungen dieser Art sind auch in mehreren früheren Bänden des Jahrbuchs mitgeteilt worden. Es wäre zu wünschen gewesen, dass diese Beobachtungen mehr in tabellarischer Form zusammengestellt worden wären. Das hätte den Überblick darüber erleichtert, welche Schlüsse sich daraus etwa ziehen lassen. Herr \textsc{David} pflegt die beobachtete Zenitdistanz mit derjenigen zu vergleichen, die er aus der als bekannt angenommenen Polhöhe und der den Sternverzeichnissen oder den Sonnentafeln \SourceLeaf{618}entnommenen Deklination des Gestirns berechnet. Den Unterschied betrachtet er als die beobachtete Refraktion und die Abweichung dieser Refraktion von der Tafelrefraktion als eine Korrektur der letzteren. Dieses Verfahren können wir nicht billigen. Die Polhöhe von Prag hat Herr \textsc{David}, soweit wir wissen, nach der \textsc{Hell}'schen Methode bestimmt, und zwar anhand von Sternen, die im Norden und Süden in beinahe gleicher Höhe kulminieren und deren Deklinationen er den Sternverzeichnissen entnimmt. Das Verfahren ist gut, aber nur für Sternwarten und Instrumente von geringerem Rang. Wer eine so außerordentlich heikle Aufgabe wie die Verbesserung der Refraktionstafeln unternimmt, muss zuvor seine Polhöhe selbstständig und unabhängig von fremden Bestimmungen festsetzen. Was Herr \textsc{David} als Fehler der Refraktionstafeln betrachtet, ist aus dem Zusammenwirken des Fehlers der Polhöhe, der Fehler der Deklinationen, der Fehler des Instruments, der Fehler der Beobachtungen, der Fehler bei den Aberrationsreduktionen und den übrigen Reduktionen und, vielleicht zu einem sehr kleinen Teil, der Fehler der Refraktionstafeln entstanden. Einige wenige isolierte Beobachtungen reichen nicht aus, um diese Fehler voneinander zu trennen. Erforderlich ist eine Reihe von Beobachtungen, die jahrelang mit den besten Instrumenten planmäßig ausgeführt und genutzt wird. Herr \textsc{David} glaubt, dass sich, selbst wenn man die absolute Richtigkeit der Abstände selbst bezweifeln wollte, in den relativen Verhältnissen der beobachteten Zenitdistanzen doch der Einfluss der Refraktionen zeige, die den Temperaturänderungen entsprechend variieren. Diese Änderungen werden jedoch schon bei der Anwendung der Tafeln selbst berücksichtigt. Es ist theoretisch bewiesen, dass, wie auch immer sich die Dichte der Luftschichten ändert, die Refraktion bei so mäßigen Zenitdistanzen nur von der Dichte der untersten Luftschicht abhängt, vorausgesetzt, dass alle Schichten horizontal sind. Dass diese Voraussetzung nicht immer streng erfüllt ist, steht außer Zweifel. Anstelle einer Refraktion, die den Temperaturänderungen folgt, ergibt sich \emph{daraus} jedoch eine unregelmäßige Refraktion, die keinem Kalkül unterworfen werden kann. Ihre Nachteile lassen sich nur durch häufige Beobachtungen und durch Ausschluss derjenigen beheben, bei denen die Gestirne besonders unruhige Bilder gaben. Wir erkennen daher in den erwähnten Unterschieden nur das Spiel der unvermeidlichen Unregelmäßigkeiten der Beobachtungen. Uns ist außerdem aufgefallen, dass Herr \textsc{David} die mit dem Kristallwürfel (Prisma) beobachteten Zenitdistanzen immer um $1^{\prime\prime}$ vermindert. Wir können diese angebliche Korrektur nicht billigen, da wir in der Natur des Instruments keinen Grund finden, der die Annahme eines für alle Zenitdistanzen konstanten Fehlers rechtfertigt. --- Ferner von derselben Sternwarte Beobachtungen des Jupiter, Uranus, Saturn und der Ceres. --- Komet vom 1. November 1817, der von Dr. \textsc{Olbers} entdeckt, aber nur ein einziges Mal beobachtet wurde. --- Beobachtungen des (ersten) Kometen von 1818 von Dr. \textsc{Olbers}. --- Über einige bemerkenswerte Stellen der Milchstraße von Dr. \textsc{Herschel} (Auszug aus den Philosoph. Transact.). --- Beobachtungen von Planetenoppositionen usw. in Wilna von \textsc{Sniadecki}. --- Beobachtungen und Bestimmungen der Bahn des ersten Kometen von 1818 von \textsc{Enke}. Bemerkenswert an diesem Kometen ist seine Lichtschwäche, die zunahm, als sein Licht (mochte man es als eigenes oder geborgtes betrachten) nach der Rechnung noch hätte zunehmen sollen. Wahrscheinlich erfuhr der Komet während der Dauer seiner Sichtbarkeit bedeutende innere Veränderungen. --- Beobachtete Trabantenverfinsterungen, Sternbedeckungen und Sonnenflecken im Jahr 1817 von \textsc{Hallashka} in Prag. --- Formeln von \textsc{Bessel} zur Berechnung der Position eines Gestirns anhand beobachteter Alignements mit vier Sternen. Sie beruhen im Wesentlichen darauf, zunächst die Schnittpunkte der beiden Großkreise, auf denen die beiden bekannten Sternpaare liegen, mit dem Äquator (oder der Ekliptik) zu bestimmen, obwohl die Lösung eine elegante, rein analytische Form hat. --- Vom selben Astronomen Beobachtungen der Planetenoppositionen, der Sternbedeckungen, der Sonnenwenden und des Polarsterns im Jahr 1817. --- Auszug aus den astronomischen Beobachtungen an der Berliner Sternwarte im selben Jahr. --- Bestimmung der Polhöhe von Krakau. Mit \SourceLeaf{619}einem Repetitionstheodoliten von \textsc{Reichenbach} fand Herr Kreiskommissar \textsc{Lorenz} aus Beobachtungen des Nordsterns $50^{\circ}\,3^{\prime}\,57^{\prime\prime}7$ und aus Sonnenbeobachtungen $50^{\circ}\,3^{\prime}\,50^{\prime\prime}$. Mit dem Mittelwert stimmt die ältere Bestimmung von Herrn \textsc{Sniadecky} sehr genau überein. \textsc{Littrow} hatte sie später um $17^{\prime\prime}$ vermindert, und zwar, wie aus den neuen Beobachtungen hervorzugehen scheint, zu Unrecht. --- Über die Genauigkeit der astronomischen Beobachtungen und Berechnungen. Dieser Aufsatz soll anschaulich machen, wie viel schwerer es heute ist, in der Astronomie neue Fortschritte zu erzielen als zu der Zeit, da die Anforderungen an den beobachtenden und rechnenden Astronomen so viel geringer waren. Man könnte, sagt der Verfasser, die älteren Astronomen um ihre Lage beneiden. Sie konnten den Lauf der Himmelskörper mit weit weniger Anstrengung beobachten und berechnen, da man noch keine große oder gar höchste Genauigkeit erwarten konnte, und wurden dennoch bei ihren Zeitgenossen und bei der Nachwelt berühmt usw. So wahr das ist, wenn wir die Leistungen der älteren Astronomen von \emph{unserem} Standpunkt aus betrachten, so darf man doch nicht außer Acht lassen, wie unhandlich und unvollkommen ihre Instrumente, wie mühsam ihre Beobachtungsmethoden und wie wenig entwickelt die Rechenverfahren waren. Berücksichtigt man das gebührend, so dürfte beispielsweise \textsc{Tycho} seinen verdienten Ruhm als praktischer Astronom kaum leichter erlangt haben als \textsc{Piazzi}. Zu einzelnen Äußerungen dieses Aufsatzes über die heutige praktische Astronomie ließe sich noch manches einwenden. Nachdem der Verfasser etwa berechnet hat, dass bei einem Kreis von 12 Zoll Radius ein Strich von der Dicke eines Hundertstels einer Linie bereits mehr als 14 Bogensekunden überdeckt, stellt er die Frage „Sollte eine Menschenhand eine Duodezimallinie noch in 100 erkennbare Striche oder Punkte einteilen können?“ Doch eine tatsächliche Teilung der Dezimallinie durch 100 Striche wird gar nicht verlangt. Dass aber die besten Instrumentenbauer die Teilung in die zweckmäßige Anzahl von Teilen so genau ausführen können, dass die Fehler \emph{viel} weniger als ein Hundertstel einer Linie betragen, beweisen die Meisterwerke von \textsc{Reichenbach}, \textsc{Repsold} und \textsc{Troughton} \emph{durch die Tat}. --- Neue Elemente der Junobahn, Beobachtungen dieses Planeten und der Sonne sowie andere astronomische Nachrichten von \textsc{Nicolai}. In diesen Nachrichten wird der Kreis von \textsc{Repsold} an der hiesigen Sternwarte erwähnt. Der Durchmesser dieses Instruments, der vielleicht infolge eines Druckfehlers mit 5 Fuß angegeben ist, ist jedoch auf $3\tfrac{1}{2}$ Pariser Fuß zu berichtigen. --- Beobachtung der Mondfinsternis vom 20. April 1818 in Dresden. --- Rektaszensionen von 35 der wichtigsten Sterne für 1818 nach den letzten Beobachtungen von \textsc{Maskelyne}, aus dem Nautical Almanac für 1820. (Wir bemerken hierzu, dass der Nautical Almanac für 1821 ein noch umfangreicheres Verzeichnis enthält, das auf den Beobachtungen von \textsc{Pond} mit dem neuen Mittagsfernrohr beruht.) Beobachtungen der scheinbaren Helligkeit verschiedener Sterne aus den Jahren 1704---1709 (aus den hinterlassenen Papieren des Berliner Astronomen \textsc{Gottfr. Kirch}). --- Über den Meridiankreis von \textsc{Repsold}, nebst verschiedenen astronomischen Beobachtungen von \textsc{Gauss}. --- Beobachtungen der Sonnenfinsternis vom 5. Mai 1818 von \textsc{Struve}. --- Beobachtung der Opposition der Vesta im Jahr 1818 von \textsc{Enke}. --- Ferner Ephemeriden für Vesta, Juno und Pallas von \textsc{Enke}, \textsc{Posselt}, \textsc{Nicolai} und \textsc{Dirksen}. --- Der Raum erlaubt es nicht, die übrigen kleineren Artikel und Notizen hier einzeln anzuführen.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1821}{de-connaissance1821}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\SourceLeaf{620}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 191. Seiten 1905..1910. 29. November 1819.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\noindent\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an {\upshape 1821}. Publiée par le bureau des longitudes.} Paris 1818. Bei der Witwe Courcier. 336 Seiten. Großoktav.

\begingroup\brokenpenalty=10000\relax
Der Anhang des vorliegenden Jahrgangs der Connaissance des tems zeichnet sich besonders durch mehrere gehaltreiche Aufsätze der führenden Geometer Frankreichs aus. Zuerst folgen die Ergebnisse einer theoretischen Untersuchung über die Libration des Mondes von \textsc{Poisson}. Hier werden auch neuere Beobachtungen des Mondflecks Manilius von \textsc{Bouvard} erwähnt, aus denen sich für die Neigung des Mondäquators $1^{\circ}\,27^{\prime}\,40^{\prime\prime}$ ergebe (\textsc{Tobias Mayer} hatte 1749 aus Beobachtungen desselben Flecks $1^{\circ}\,29^{\prime}$ gefunden). Mehr Beobachtungen dieser Art wären zweifellos sehr wünschenswert. --- Neue Methode zur Bestimmung der Kometenbahnen von \textsc{Lagrange}. Diese Abhandlung war bereits im Berliner astronomischen Jahrbuch für 1783 auf Deutsch erschienen. Die Methode setzt sechs vollständige Beobachtungen voraus, die paarweise nahe beieinanderliegen müssen. Ist die Lage der Bahnebene bekannt, so lässt sich aus dem geozentrischen Ort der heliozentrische ableiten, und zwei nahe beieinanderliegende heliozentrische Örter ergeben bekanntlich eine sehr einfache Bestimmung des halben Parameters. Daraus ist ersichtlich, dass jedes Paar nahe beieinanderliegender geozentrischer Örter eine Bedingungsgleichung zwischen der Bahnneigung, der Länge des aufsteigenden Knotens und dem halben Parameter ergibt. Die sechs vollständigen Beobachtungen ergeben daher drei solcher Bedingungsgleichungen, und durch Elimination von zwei der unbekannten Größen gelangt man schließlich zu einer Gleichung siebten Grades. Beim gegenwärtigen Stand dieses Teils der astronomischen Rechnung wird man keinen Anlass haben, diese Methode anzuwenden. --- Über die Rotation der Erde, von \textsc{Laplace}. Dieser Aufsatz enthält mehrere interessante Ausführungen über die freie Drehachse des Erdkörpers, sofern dieser mit einer Flüssigkeit bedeckt ist, die sich an ihrer Oberfläche im Gleichgewicht befindet, und über die Veränderung der Lage dieser Achse durch die Anziehung des Mondes und der Sonne. --- Den letzten Gegenstand behandelt die folgende Abhandlung von \textsc{Poisson} über die Präzession der Tagundnachtgleichen ebenfalls auf ähnliche Weise, mit der formalen Eleganz, die man von diesem ausgezeichneten Geometer gewohnt ist. --- Über den Einfluss der großen Gleichung von Jupiter und Saturn auf die Bewegung der Körper des Sonnensystems, von \textsc{Laplace}. Nur bei den eigenen Trabanten jener Planeten erweist sich dieser Einfluss als merklich. Dort zeigt er sich als eine Ungleichheit von ähnlicher Form wie die großen Gleichungen selbst. Beim vierten Jupiterstrabanten findet \textsc{Laplace} als größten Wert 14 Sekunden. --- Geografische Lage einer großen Zahl von Punkten im Mittelmeer, die der Fregattenkapitän \textsc{Gauttier} in den Jahren 1816 und 1817 bestimmt hat. --- Über das Gesetz der Schwere unter der Annahme, dass das Erdsphäroid homogen ist und dieselbe Dichte hat wie das Meer, von \textsc{Laplace}. Es ist bemerkenswert, dass unter dieser Annahme, die in der Natur freilich nicht zutrifft, die Schwere an der Erdoberfläche, sei es auf dem Meer, auf einer Insel oder auf dem Festland, von der Gestalt des über das Meer hinausragenden Festlands unabhängig wird. --- Nach einer späteren Bemerkung des Verfassers ist dieses Ergebnis unabhängig von der Annahme, dass das Erdsphäroid \emph{dieselbe} Dichte wie das Meer hat, und setzt \emph{nur} die gleichförmige Dichte des Erdsphäroids voraus. Und da die für die Schwere gefundene Formel vom Äquator zum Pol eine merklich geringere Zunahme ergibt als die Erscheinungen bei den Pendelschwingungen, ist damit bewiesen, dass die Dichte der Erde \SourceLeaf{621}von der Oberfläche zum Mittelpunkt hin zunimmt. Diese Zunahme der Dichte muss sich sogar bis in beträchtliche Tiefe erstrecken. --- Über die Positionen der Fixsterne, für die in den Ephemeriden die Monddistanzen angegeben werden, von \textsc{Bouvard}. Aus dem \textsc{Bessel}-\textsc{Bradley}-Katalog für 1755 und dem Katalog von \textsc{Piazzi} für 1800 (dessen Rektaszensionen jedoch, wie angegeben wird, anhand von Pariser Beobachtungen geringfügig geändert sind) werden die Positionen auf das Jahr 1830 übertragen. Diese Reduktion scheint jedoch nicht durchweg genau berechnet worden zu sein. --- Untersuchungen zu vier älteren Kometen, von \textsc{Burckhardt}. Für den zweiten Kometen von 1766 findet Herr \textsc{Burckhardt} unter Einbeziehung der Beobachtungen, die \textsc{Lanux} auf der Insel Bourbon gemacht hat, eine elliptische Bahn mit einer Umlaufzeit von 5 Jahren. Die Bewegungen der Kometen von 1774, 1723, 1729 lassen sich besser durch hyperbolische als durch parabolische Bahnen darstellen. --- Vom selben Astronomen eine Tabelle zur Bestimmung der Zeit bei parabolischer Bewegung aus zwei Abständen von der Sonne und dem eingeschlossenen Winkel. Außerdem kritische Bemerkungen zu verschiedenen Sternen, die \textsc{Bradley} nur einmal beobachtet hat. --- Über die englische Expedition zum Nordpol. --- Auszug aus der Beschreibung der Expedition von Kapitän \textsc{Tuckey} zur Erforschung des Flusses Zaire. --- Über die Gestalt der Erde und das Gesetz der Schwere an ihrer Oberfläche, von \textsc{Laplace}. Der hier abgedruckte Text gibt einen Überblick über die Hauptergebnisse einer Abhandlung, die der Verfasser in der Königlichen Akademie vorgetragen hat und die uns vollständig im Druck vorliegt. Darin wird die Aufgabe vollständiger und auf natürlichere Weise behandelt als je zuvor. Die Neuheit und Fruchtbarkeit der darin verwendeten Methoden und die Bedeutung der Ergebnisse für die Geologie machen sie zu einer der schönsten Arbeiten dieses großen Geometers. --- Auszug aus einem Brief von Herrn W. \textsc{Lambton} an Herrn \textsc{Delambre} über die ostindische Gradmessung, die damals (im September 1817) schon einen Meridianbogen von fast 10 Grad umfasste und noch immer weitergeführt wurde. Herr \textsc{Lambton} gibt die Breite des südlichen Endpunkts Runnä mit $8^{\circ}\,9^{\prime}\,38^{\prime\prime}4$, die des nördlichen Endpunkts Darumgedda mit $18^{\circ}\,3^{\prime}\,23^{\prime\prime}26$ und die Länge des Bogens mit 598610 Fathoms bei $62^{\circ}$ Fahrenheit an. Im Vergleich mit der französischen Gradmessung findet er die Abplattung $\frac{1}{309.5}$, mit der englischen $\frac{1}{313.54}$, mit der schwedischen $\frac{1}{307.15}$; aus dem Vergleich des ganzen Bogens mit dem ganzen Bogen von Dünkirchen bis Montjouy erhält er dagegen nach einer Formel von \textsc{Playfair} $\frac{1}{355}$ (diese starke Abweichung beruht auf einer fehlerhaften Umrechnung des französischen Bogens von Toisen in Fathoms). --- Auszug mit einigen Ortsbestimmungen in Schweden aus den Abhandlungen der Stockholmer Akademie. --- Über den Kometen von 1818, von \textsc{Nicollet}. --- Auszug aus \textsc{Lemonniers} Beobachtungsjournal, in dem sich nicht weniger als 12 Uranusbeobachtungen finden, die erste vom 14. Oktober 1750, die letzte vom 18. Dezember 1771. Im Jahr 1769 hatte dieser Astronom in 8 Tagen, vom 15. bis 23. Januar, den Planeten 6-mal beobachtet, ohne es zu wissen, und man begreift kaum, wie ihm selbst die Entdeckung entgangen sein kann. Herr \textsc{Bouvard}, der uns diese Beobachtungen bekannt macht, arbeitet an neuen Uranustafeln. Angesichts des Zustands des Instruments und der Uhr sowie der geringen Sorgfalt des Beobachters haben die Beobachtungen selbst allerdings keinen großen Wert. --- Über die Refraktion bei geringen Höhen, von \textsc{Groombridge}. Dies ist ein Nachtrag zu einer früheren Abhandlung dieses Astronomen, in der er für jeden einzelnen Stern nur die mittlere Abweichung von seinen Tafeln angegeben hatte. Hier werden auch die äußersten Unterschiede mitgeteilt. Das kann in gewissem Maße helfen, zu beurteilen, wie weit die Beobachtungen untereinander übereinstimmen. Doch für die wichtige Frage, über die die Meinungen der Astronomen bisher geteilt sind, ob man bei der Reduktion das äußere oder das innere Thermometer oder ein Mittel aus beiden verwenden sollte, wäre es wünschenswert, dass alle einzelnen Beobachtungen veröffentlicht würden. Außerdem sind die Beobachtungen von vier Solstitien von 1816---\SourceLeaf{622}1818 beigefügt. Das Mittel der beiden Bestimmungen der Schiefe der Ekliptik an den beiden Sonnensolstitien weicht hier nicht merklich vom Mittel aus den beiden Wintersolstitien ab, und das Mittel aus allen ergibt für den Zeitpunkt der Herbsttagundnachtgleiche von 1817 die mittlere Schiefe $23^{\circ}\,27^{\prime}\,48^{\prime\prime}29$.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Piazzis Lezioni elementari di astronomia}{de-piazzi1820}
\clearpage
\fancyhead[L]{\small PIAZZI. LEZIONI DI ASTRONOMIA.}
\hypertarget{native-622-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 4. Seiten 33..37. 6. Januar 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\noindent\emph{Lezioni elementari di astronomia ad uso del real osservatorio di Palermo. Palermo {\upshape 1817}. Dalla stamperia reale.} Band I, 240 Seiten. Band II, 446 Seiten. Kleinquart.

\begingroup\brokenpenalty=10000\relax
Der Verfasser dieses Lehrbuchs, der berühmte und verdiente \textsc{Piazzi}, erklärt in der Vorrede, das Buch sei zunächst aus den Vorlesungen hervorgegangen, die er an der Sternwarte in Palermo gehalten habe, und sei eigentlich nicht für die Öffentlichkeit bestimmt gewesen. Auf den dringenden Wunsch der Schüler hin hätten die für das öffentliche Unterrichtswesen zuständigen Stellen die Veröffentlichung angeordnet. Von Schriften dieser Art erwartet man keine eigentliche Erweiterung der Wissenschaft selbst. Das Wichtigste ist eine klare, gründliche und ihrem Zweck angemessene Gliederung der Darstellung. Die Anforderungen an die Darstellung unterscheiden sich wiederum stark je nach Vorkenntnissen und Absichten der Schüler. Für bloße Dilettanten gelten andere Anforderungen als für mathematisch Gebildete. Wieder andere gelten für jemanden, der Sinn dafür hat, in der Wissenschaft eines der vollkommensten und edelsten Produkte des menschlichen \emph{Geistes} zu verehren, der nichts auf Treu und Glauben annimmt, sondern überall einen streng logischen Zusammenhang verlangt, und dem die vollendetste Darstellung am liebsten ist, selbst wenn sie mehr als gewöhnliche Anstrengung und Hilfskenntnisse erfordert. Schließlich gelten wieder andere Anforderungen für jemanden, der nur das niedrigere Ziel verfolgt, sich die Fertigkeit anzueignen, Himmelserscheinungen zu beobachten und zu berechnen, soweit es eine beschränktere mathematische Vorbildung erlaubt. Der Verfasser gibt zwar nicht ausdrücklich an, für welche Gruppe von Schülern er dieses Buch eigentlich bestimmt, doch scheint er vor allem an die letzte Gruppe gedacht zu haben. Von einem Astronomen wie \textsc{Piazzi}, der sich um mehrere Teile der Astronomie so große Verdienste erworben hat, war im Übrigen zu erwarten, dass auch ein elementares Werk dieser Art viele eigenständige Ansichten, bemerkenswerte Äußerungen und Urteile enthalten musste. In dieser Hinsicht ist es selbst für Astronomen nicht ohne Interesse.

Der Verfasser hat sein Werk in sieben Bücher eingeteilt. Das erste gibt einen allgemeinen Überblick über die Himmelserscheinungen, soweit man ihn allein durch grobe Beobachtung, ohne Instrumente und ohne besondere mathematische Kenntnisse gewinnen kann. Behandelt werden hier also die allgemeine tägliche Bewegung, die auf der Himmelskugel angenommenen Punkte und Kreise, die Gestalt der Erde, der Unterschied zwischen Fixsternen und Planeten, die Sonne, der Mond, die Planeten und Kometen, die Ekliptik und die übrigen dadurch bestimmten Kreise der Himmelskugel, der Tierkreis und die Sternbilder, das Vorrücken der Tagundnachtgleichen, die Finsternisse sowie die ersten Ungleichheiten der Planeten und ihre Erklärung durch das kopernikanische Weltsystem. Das zweite Buch behandelt die Grundlagen, die für die neue Astronomie vorausgesetzt werden. Hier finden wir einiges über die Lösung sphärischer Dreiecke und einen Überblick über die wichtigsten heute gebräuchlichen astronomischen Instrumente, etwa Fernrohre, Lot, Libelle, Verniers, Mikrometer, Mittagsfernrohr, Uhr, Vollkreis, Quadrant, Zenitsektor, Äquatoreal und Vervielfältigungskreise (über Letztere urteilt \textsc{Piazzi} ungünstig, doch scheint er das, was zu ihrem \SourceLeaf{623}Nachteil gesagt werden kann und auch von anderen gesagt worden ist, etwas übertrieben zu haben. Hätte er selbst, sagt \textsc{Piazzi}, mit einem Instrument dieser Art beobachten sollen, so hätte er \emph{nicht den hundertsten Teil} dessen geleistet, was er getan hat). Anschließend werden Refraktion, Parallaxe, Aberration und Nutation behandelt, soweit die Beobachtungen deswegen einer Korrektur bedürfen. Danach geht es um die Zeit und die Methoden der Zeitbestimmung und schließlich um die Beobachtungen, die zur Bestimmung der Polhöhe, der Schiefe der Ekliptik und der Stellung der Gestirne zum Äquator und zur Ekliptik dienen. Das dritte Buch befasst sich dann ausschließlich mit den Fixsternen. Sehr ausführlich behandelt es die Berechnung der Präzession, Nutation und Aberration, dann die jährliche Parallaxe der Fixsterne, ihre Eigenbewegung, die Sternverzeichnisse und die Besonderheiten der Fixsterne. Einen sonderbaren Fehlgriff bei der Bestimmung der Größe der jährlichen Präzession können wir hier nicht übergehen. \textsc{Piazzi} zieht von der beobachteten jährlichen Änderung der Länge von 15 Fixsternen, die sich aus dem Vergleich von \textsc{Bradleys} Bestimmung für 1755 mit \textsc{Piazzis} eigener für 1805 ergibt, sowohl die Wirkung der Verschiebung der Ekliptik als auch die der \emph{Eigenbewegung} ab und nimmt dann aus allen (übrigens sehr unterschiedlich ausfallenden) Ergebnissen das Mittel. Dies ist ein offenkundiger logischer Zirkelschluss, denn die Eigenbewegung der einzelnen Sterne lässt sich nur erkennen, indem man die beobachtete Bewegung mit der bereits als bekannt vorausgesetzten Präzession vergleicht. Bei einer folgerichtigen Rechnung hätten alle Sterne ein und dasselbe Ergebnis liefern sollen, und zwar genau das, von dem man ausgegangen war, um die Eigenbewegungen zu finden.

Gegenstand des vierten Buches ist die elliptische Bewegung der Planeten, größtenteils aus der Theoria motus corporum coelestium entlehnt, jedoch unter Weglassung aller Beweise.

Im fünften Buch werden die Himmelskörper unseres Sonnensystems einzeln betrachtet. Bemerkenswert ist, wie sich \textsc{Piazzi} auf S. 182 über die Bestimmung der Rotationszeit der Venus durch den verstorbenen \textsc{Schröter} äußert. `Niente di meno non manca, chi non poco dubiti di tali scoperte, e le consideri come non molto dissimili dall' altra del satellite, che \textsc{Short} e qualche altro credeva di aver veduto intorno a quaesta pianeta. Una illusione ottica, un fenomeno non bene osservato, accompagnati da un poco di immaginazione, hanno talora fatto avanzare delle congetture, e sognare delle esseri, che ben presto son poi caduti in piena dimenticanza (\textsc{Piazzi} scheint hier doch vergessen zu haben, dass er selbst auf S. 46 des ersten Bandes die Existenz eines Venustrabanten für sehr wahrscheinlich erklärt hatte, an den jetzt kaum noch ein anderer Astronom glaubt). Ebenso wendet er sich auf S. 230 gegen die brennenden Mondvulkane, die einige Astronomen angeblich gesehen haben.

Im sechsten Buch geht es um Finsternisse, Sternbedeckungen und die Durchgänge der unteren Planeten vor der Sonnenscheibe, im siebten schließlich um die Kometen. Zur Bestimmung ihrer Bahnen wird hier nur die indirekte Methode in derselben höchst unvollkommenen und, so kann man sagen, planlosen Gestalt angegeben, die die Astronomen zu ihrer Verwunderung in einem bekannten, vor einigen Jahren erschienenen Lehrbuch der Astronomie gefunden haben.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Hallaschkas Elementa eclipsium}{de-hallaschka1820}
\clearpage
\fancyhead[L]{\small HALLASCHKA. ELEMENTA ECLIPSIUM.}
\SourceLeaf{624}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 17. Seiten 167..168. 29. Januar 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Elementa eclipsium quas patitur tellus, luna eam inter et solem versante, ab a. {\upshape 1816} usque ad a. {\upshape 1860}, ex tabulis astronomicis recentissime conditis et calculo parallactico deducta, typo ecliptico et tabulis projectionis geographicis collustraia, a} \textsc{Cassiano Hallaschka} Prag 1816. Typis Theophili Haase. 107 Seiten in Quart, dazu 20 Kupfertafeln.

\begingroup\brokenpenalty=10000\relax
Den weitaus größten Teil dieser Schrift nimmt eine Anleitung zur parallaktischen Berechnung und orthografischen Konstruktion von Sonnenfinsternissen ein. Sie erläutert das Verfahren praktisch an den Sonnenfinsternissen von 1816 und 1818 und gibt die Rechnungen für die erste in allen Einzelheiten an. Für völlige Anfänger kann diese Anleitung, die nur auf den gewöhnlichen einfachen Methoden beruht, von Nutzen sein. In dieser Hinsicht hätte der Verfasser bei den vorangestellten Vorschriften allerdings etwas mehr Sorgfalt auf eine klare und richtige Darstellung verwenden sollen. Auf den letzten 18 Seiten gibt der Verfasser noch die Hauptmomente der von 1818 bis 1860 in Brünn sichtbaren Finsternisse an, während die beigefügten Kupfertafeln eine allgemeine Darstellung derselben Finsternisse für die ganze Erde liefern. Darunter sind drei partielle, fünf ringförmige und vier totale Finsternisse. Für den Horizont von Brünn ist die Finsternis vom 8. Juli 1842 die größte, und die Größe der Verfinsterung beträgt dort 11 Zoll $13^{\prime}$. Auf die Zeichnung selbst scheint nicht durchweg die größte Sorgfalt verwendet worden zu sein. So finden wir bei der erwähnten Finsternis die Punkte, an denen Anfang oder Ende der Finsternis mit Sonnenaufgang oder Sonnenuntergang zusammenfällt, als eine einzige zusammenhängende Linie eingezeichnet, obwohl sie doch notwendigerweise zwei getrennte Linien bilden mussten, die durch die Kontaktlinie zwischen dem südlichen Sonnenrand und dem nördlichen Mondrand verbunden sind. Die Rechnungen wurden nach \textsc{Triesnecker}s Mondtafeln in den Wiener Ephemeriden für 1803 und nach handschriftlichen Sonnentafeln desselben Astronomen ausgeführt. Der Nullmeridian ist anstelle der sonst üblichen $20^{\circ}$ auf $19^{\circ}\,53^{\prime}\,45^{\prime\prime}$ westlich von Paris festgelegt.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Bodes Jahrbuch für 1822}{de-bode1822}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-624-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 23. Seiten 225..232. 7. Februar 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr {\upshape 1822}, nebst einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus dem Gebiet der astronomischen Wissenschaften. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, \emph{königlicher Astronom usw.} Berlin. Beim Verfasser und in Kommission bei F. Dümmler. 260 Seiten im Oktavformat, nebst einer Kupfertafel.

\begingroup\rightskip=0pt plus 1em
Von den zwei Sonnen- und zwei Mondfinsternissen, die sich im Jahr 1822 ereignen, ist in Europa nur eine der Mondfinsternisse sichtbar. Auch der Merkurtransit am 5. November kann in Europa nicht beobachtet werden. Die Einrichtung des Jahrbuchs ist gegenüber den früheren Jahrgängen gleich geblieben. Nur die Verfinsterungen der Jupitermonde sind zur Erleichterung der Arbeit nach den Tafeln von \textsc{Wargentin} berechnet worden, und nur bei den ersten Monden wurden gelegentlich die Tafeln von \textsc{Delambre} mit herangezogen.\par\endgroup

\begingroup\brokenpenalty=10000\relax
Den Anfang unter den Abhandlungen im Anhang macht ein Versuch von Prof. \textsc{Buttmann}, die astrognostischen Namen einzelner Sterne festzulegen. Dieser gelehrte Philologe \SourceLeaf{625}stellt hier ein Verzeichnis von 80 Sternnamen auf, die größtenteils der arabischen Sprache entlehnt sind. Einige waren schon gebräuchlich oder doch nicht unbekannt, andere berichtigt oder an eine andere Stelle gesetzt, und wieder andere sind ganz neu gebildet (z. B. Clavus für $\beta$ im Stier, Meion für $\varkappa$ im Orion, 
Sectatrix für $\beta$ im Fuhrmann). Unter den Astronomen ist eigentlich nur eine sehr kleine Zahl von Eigennamen für die Fixsterne \emph{wirklich gebräuchlich} (etwa ein Dutzend), und die Versuche einiger, ältere arabische Namen wieder einzuführen, haben keinen Anklang gefunden. Wollte man dennoch einmal eine größere Zahl in Gebrauch bringen, wäre es wohl am zweckmäßigsten, sich einfach und \emph{ohne jede Änderung} an die Namen zu halten, die \textsc{Piazzi} in seinen neuen Sternkatalog aufgenommen hat. Jede willkürliche Änderung könnte, statt eine Verbesserung zu bringen, nur zu einer Verwirrung in der Benennung führen. --- Verfinsterungen der Jupitermonde, Sternbedeckungen, Mondfinsternisse und Oppositionen von Vesta, Uranus, Jupiter, Saturn und Pallas, im Jahr 1818 beobachtet von Prof. \textsc{Bürg}. --- Bestimmung von Algols Lichtperiode aus neueren Beobachtungen und Berechnung seines Lichtminimums für 1820 bis 1822 durch Prof. \textsc{Wurm}. Diese Untersuchung zeigt, dass sich die Länge der Periode seit der Entdeckung der Veränderlichkeit des Sterns überhaupt nicht merklich geändert hat. --- Astronomische Beobachtungen an der Prager Sternwarte von den Herren \textsc{David} und \textsc{Bittner}. --- Ebenfalls von Prof. \textsc{Bürg} Beobachtungen der Juno und Sternbedeckungen im Jahr 1819, nebst astronomischen Nachrichten. Die hier vorliegende Erwiderung auf einen Angriff auf einen Zeitungsartikel über einen der Kometen von 1818 oder eine falsche Auslegung dieses Artikels (der Angriff oder die falsche Auslegung findet sich in der in Genua erscheinenden Correspondance astronomique) weckt den Wunsch, dass persönliche Bemerkungen aus astronomischen Erörterungen stets ferngehalten werden mögen. --- In Prag beobachtete Sternbedeckungen und Verfinsterungen der Jupitermonde von Prof. \textsc{Hallaschka}. --- Ältere Beobachtungen des Uranus von \textsc{Lemonnier} (siehe Jahrgang 1819, S. 1909). --- Über die Sonnenfinsternis vom 7. September 1820 für Deutschland und die angrenzenden Länder von Prof. \textsc{Littrow}. Hier werden Anfang und Ende für 230 Orte in Deutschland und den benachbarten Ländern angegeben, ebenso die durch eine Anzahl von Punkten bestimmten nördlichen und südlichen Grenzlinien der Zone, innerhalb derer die Finsternis ringförmig erscheinen wird. Der größere Teil Deutschlands liegt innerhalb dieser Zone. Die südliche Grenze verläuft nahe bei Aachen, Straßburg, Freiburg und Zürich, die nördliche nahe bei Schwerin, Wittenberg und Tabor in Böhmen. Es wird sehr wünschenswert sein, dass die Dauer der ringförmigen Finsternis an recht vielen Orten, besonders an solchen in der Nähe der Grenzen, beobachtet wird, .wozu lediglich ein gutes Fernrohr und eine Sekundenuhr erforderlich sind. --- Beobachtungen der Vesta, der Pallas, des Uranus, des Saturn und des Jupiter sowie der Sonnenfinsternis im Jahr 1818, in Wilna von Prof. \textsc{Sniadecky}. --- Über die geografische Länge der Berliner Sternwarte. Diese Länge wurde früher stets zu denen mit stark schwankenden Werten gezählt. Seit die Sternwarte jedoch mit besseren Hilfsmitteln zur Zeitbestimmung ausgestattet ist, zeigen auch die Beobachtungen eine befriedigendere Übereinstimmung. Aus 23 Sternbedeckungen und 4 Sonnenfinsternissen, die von 1802 bis 1815 beobachtet wurden, folgt im Mittel die Länge $44^{\mathrm{m}}10^{\mathrm{s}}5$ bezogen auf Paris. --- Beobachtete Oppositionen des Mars, des Uranus und des Jupiter 1817, 1818, ferner Beobachtungen der Sonnenfinsternis von 1818 und des \textsc{Enke}'schen Kometen, von Herrn \textsc{Derflinger} in Kremsmünster. --- Beobachtung einer Bedeckung des Mars durch den Mond, in Wien von Prof. \textsc{Bürg}. --- Astronomische Beobachtungen an der Berliner Sternwarte im Jahr 1818. Einer Berichtigung bedarf die hier aufgestellte übereilte Behauptung, dass die Bestimmung der heliozentrischen Position aus einer nahe der Opposition beobachteten geozentrischen Position wegen der kleinen Winkel des Dreiecks unsicher werde und dass es sogar vorteilhafter sei, Beobachtungen zugrunde zu legen, die weiter von der Opposition entfernt sind. --- Beobachtungen eines Kometen 1818 und 1819 von Prof. \textsc{Bessel}, ferner Planetenoppositionen, eine Sonnenfinsternis und Sonnenwenden. --- Von Dr. \textsc{Olbers} über die höchst bemerkenswerte \SourceLeaf{626} von Prof. \textsc{Enke} gemachte und in unseren Blättern (St. 28 u. 83 v. v. J. [S. 417 u.f. d. B.]) zuerst bekannt gegebene Entdeckung, dass einer der Kometen von 1805 mit einem der Kometen von 1818 identisch war. Dr. \textsc{Olbers} fügte dieser großen Entdeckung die ebenso wichtige Bemerkung hinzu, dass auch der Komet von 1795 höchstwahrscheinlich derselbe Komet war und dass auch die beiden in der Connaissance des tems 1819 bekannt gegebenen Kometenbeobachtungen von 1786 eben diesen Kometen betreffen. Ferner teilt dieser ausgezeichnete Astronom hier seine ersten Beobachtungen des im Juli dieses Jahres erschienenen Kometen mit. --- Der folgende schöne Aufsatz von Prof. \textsc{Enke} gibt nun einen ausführlichen Bericht über seine Arbeit zu jenem Kometen mit kurzer Umlaufzeit und erhebt die oben genannte wahrscheinliche Vermutung von Dr. \textsc{Olbers} zur moralischen Gewissheit. Mitte Mai 1822 wird dieser Komet nun erneut sein Perihel erreichen. Unglücklicherweise wird er zuvor wegen seiner Stellung zur Erde äußerst lichtschwach sein, sodass es schwierig sein wird, ihn bis dahin zu beobachten. Nach dem Durchgang durch das Perihel hingegen wird er zwar hell genug sein, aber zu weit südlich stehen, um in Europa sichtbar zu werden. Dann wird er sich jedoch auf der südlichen Hälfte der Erdkugel leicht beobachten lassen, sofern es dort nur nicht an Beobachtern fehlt. Bei Gelegenheiten wie dieser wird ebenso wie bei so vielen anderen das Bedürfnis nach einer \emph{südlichen} Sternwarte deutlich spürbar. Wir fühlen uns aus diesem Anlass gedrängt, unsere tiefe Überzeugung auszusprechen, dass man nach der großen Unterstützung, die die Astronomie in jüngster Zeit in Europa erhalten hat, dieser Wissenschaft keinen größeren Dienst mehr leisten könnte als durch die Errichtung einer gut ausgestatteten und mit einem einsichtsvollen, erfahrenen und tatkräftigen Astronomen zu besetzenden Sternwarte in der südlichen Hemisphäre, etwa am Kap der Guten Hoffnung. --- Von demselben Astronomen stammen Beobachtungen des Kometen von 1819 und die Elemente seiner Bahn, ferner Beobachtungen des Uranus, des Saturn, des Jupiter, der Ceres und der Juno 1818 und 1819. --- Lösung der Aufgabe, die Deklination eines Gestirns ohne Winkelmessinstrument allein mit einem Fernrohr zu bestimmen, von Prof. \textsc{Fischer} (aus der Dauer eines Durchgangs durch das Gesichtsfeld, bei dem Eintritt und Austritt an den Endpunkten eines Durchmessers erfolgen). --- Geometrischer Lauf der Ceres 1819 und 1820, berechnet von Dr. \textsc{Westphal}, und geozentrischer Lauf der Juno 1820, berechnet von Prof. \textsc{Nicolai}. --- Beobachtungen des Kometen vom Juli 1819 an der Berliner Sternwarte (sie reichen vom 2. bis 27. Juli). --- Von Prof. \textsc{Nicolai}, Beobachtungen der Juno an der Mannheimer Sternwarte und neue Bahnelemente, die aus diesen und aus Göttinger Beobachtungen abgeleitet sind. Ferner die ersten Beobachtungen des Polarsterns mit dem wiederhergestellten dreifüßigen Multiplikationskreis von \textsc{Reichenbach}, die in sehr guter Übereinstimmung die Polhöhe der Mannheimer Sternwarte mit $49^{\circ}\,29^{\prime}\,12^{\prime\prime}95$ ergeben. Schließlich Beobachtungen und Elemente des Kometen von 1819. --- Die darauf folgenden Bemerkungen eines ungenannten Verfassers über den Gebrauch der Libelle und des Lots zur Justierung astronomischer Instrumente enthalten nichts Neues und beweisen nur, dass es darauf ankommt, wie Libellen an einem Instrument angebracht sind, dass sie eine ihrem Zweck angemessene Empfindlichkeit haben müssen und dass sie einen vorsichtigen Beobachter erfordern. Der hier gemachte Vorschlag, mit einem in einem Brunnen aufgehängten Lot zu prüfen, ob die Richtung der Schwerkraft veränderlich oder unveränderlich ist, dürfte kaum zu etwas anderem führen, als die \emph{Unerreichbarkeit absoluter Festigkeit} bei jeder Aufstellung von Messapparaten zu beweisen. --- Auszug aus einem Schreiben von Herrn General von \textsc{Lindener} aus Glatz. Da bei dem im Juli dieses Jahres erschienenen Kometen durch einen glücklichen Zufall die untere Konjunktion am Vormittag des 26. Juni mit dem Durchgang durch den aufsteigenden Knoten zusammenfiel, war es sehr erwünscht, dass dieser eifrige Liebhaber der Astronomie gerade zu dieser Zeit die Sonne wirklich beobachtet hatte und so durch wirkliche Erfahrung \SourceLeaf{627} bestätigen konnte, was man auch nach unseren sonstigen heutigen Kenntnissen gar nicht anders erwarten konnte, dass nämlich vom lockeren Kometenkörper, obwohl er sich gewiss und genau zwischen Erde und Sonne befand, auf der Sonnenscheibe nicht die allergeringste Spur erkannt wurde. Wir erinnern uns, in öffentlichen Blättern gelesen zu haben, dass noch ein anderer Beobachter in Wien, der in derselben Stunde ebenfalls die Sonne beobachtete, gar nichts Besonderes wahrgenommen hat. --- Beobachtungen dieses Kometen in der zweiten Augusthälfte von Dr. \textsc{Olbers} sowie Elemente seiner Bahn von Herrn \textsc{Bouvard} und von Herrn \textsc{Dirksen}. --- Über die Aufgabe, die Position eines Gestirns anhand beobachteter Alignements zu bestimmen, von Dr. \textsc{Olbers}. Im Jahrbuch für 1821 findet sich eine Lösung dieser Aufgabe von \textsc{Bessel}. In der von \textsc{Olbers} gewählten Form braucht man zwei Logarithmen weniger. Es ist jedoch zu bedenken, dass die dafür erforderlichen 20 Logarithmen an ebenso vielen verschiedenen Stellen stehen, während die für die \textsc{Bessel}'sche Form nötigen 22 nur an 17 verschiedenen Stellen nachzuschlagen sind. Wir bemerken außerdem, dass man bei zusätzlicher Verwendung der bekannten Hilfstafel für Logarithmen von Summen und Differenzen mit 18 Logarithmen an 16 Stellen oder mit 20 Logarithmen an 14 Stellen auskommt. --- Beobachtungen des Kometen vom Juli 1819, Beschreibung des sechs Fuß langen \textsc{Reichenbach}'schen Mittagsfernrohrs sowie Beobachtung der Jupiteropposition und des Polarsterns von Hofrat \textsc{Gauss}. Bei dem, was hier über die absolute Zuverlässigkeit der Zenitdistanzen gesagt wird, weisen wir auf zwei Druckfehler hin, die den Sinn ganz verfälschen. Oben auf S. 239 [S. 427] muss nämlich statt merklich \emph{unmerklich} stehen, und in der 5. Zeile von unten muss statt doch kann ich schon glauben \emph{doch kann ich schwer glauben} gelesen werden. --- Beobachtungen des Kometen vom Juli 1819 an der Krakauer Sternwarte von Prof. \textsc{Leski}. --- Verzeichnis der genauen Länge und Breite von neun der bedeutendsten Fixsterne, für die im Nautical Almanac und in der Connoissance des tems Mondabstände angegeben sind, entnommen aus dem Jahrgang 1821 der letzteren (siehe die Anzeigen des Vorjahres, S. 1907 [S. 615 dieses Bandes]). --- Beobachtungen eines neuen Kometen in Marseille und Elemente seiner Bahn, berechnet von Prof. \textsc{Enke}. Dieser Komet wurde, soweit bisher bekannt ist, nur in Marseille im Juni 1819 beobachtet, und es ist sehr bemerkenswert, dass sich die Beobachtungen durch eine Ellipse mit einer $2\frac{1}{2}$-jährigen
Umlaufzeit viel besser darstellen lassen als durch eine Parabel. --- Beobachtungen des (anderen) Kometen von 1819 an der Greenwicher Sternwarte und daraus von Herrn \textsc{Rumker} abgeleitete parabolische Elemente. --- Die kurzen Nachrichten, die zum Schluss noch folgen, enthalten weitere astronomische Beobachtungen und Notizen, die hier nicht einzeln angeführt werden können. Auf der beigefügten Kupfertafel ist der geozentrische Lauf des Kometen vom Juli 1819 und eine Projektion seiner wahren Bahn sowie die der Bahn des \textsc{Enke}'schen und des anderen von November 1818 bis Januar 1819 beobachteten Kometen dargestellt.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Gerlings Finsternisrechnungen}{de-gerling1820}
\clearpage
\fancyhead[L]{\small GERLING. SONNENFINSTERNIS.}
\hypertarget{native-627-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 103. Seiten 1025..1030. 26. Juni 1820.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Göttingen. Zu der großen Sonnenfinsternis, die am 7. September dieses Jahres eintritt, hat Herr Professor \textsc{Gerling} in Marburg, der sie bereits vor acht Jahren in seiner Inauguraldissertation behandelt hatte (siehe unsere Anzeigen von 1812, S. 1889 [S. 542 dieses Bandes]), in einem Schreiben an Herrn Hofrat \textsc{Gauss} vom 23. Mai die Ergebnisse seiner wiederholten und weiter ausgeführten Untersuchungen mitgeteilt. Da diese Finsternis im größten Teil Deutschlands ringförmig erscheinen und für diese Gegenden auf lange Zeit das bemerkenswerteste Phänomen dieser Art sein wird, glauben wir, vielen Lesern dieser Blätter \SourceLeaf{628} durch die Veröffentlichung eines Auszugs aus jenen Mitteilungen einen willkommenen Dienst zu erweisen.

Die folgenden, den Sonnentafeln von \textsc{Carlini} und den Mondtafeln von \textsc{Bürg} entnommenen Sonnen- und Mondpositionen dienten als Grundlage für die Berechnung:

7. September 1820. Mittlere Pariser Zeit.

\begin{center}
\small\setlength{\tabcolsep}{2pt}

\end{center}

Für die folgenden einzelnen Orte hat Herr Professor \textsc{Gerling} zur Erleichterung der Beobachtungen die wichtigsten Zeitpunkte der Erscheinung im Voraus berechnet:

\begin{center}\small\setlength{\tabcolsep}{3pt}
%
\end{center}

Die Zeiten sind hier und in der folgenden Tabelle in \emph{wahrer Sonnenzeit} angegeben.

\begin{center}\small\setlength{\tabcolsep}{3pt}
%
\end{center}

Hier bezeichnet $P$ den Punkt am Sonnenrand, an dem der Mond zu Beginn der Finsternis zuerst eingreift, wobei man die Grade vom nördlichsten Punkt (bezogen auf den Vertikalkreis) nach \SourceLeaf{629} Westen zählt. $D$ hingegen gibt in Bogensekunden den scheinbaren Abstand zwischen den Mittelpunkten von Sonne und Mond zur Mitte der Finsternis an. Bei allen Rechnungen wird eine Abplattung von $\tfrac{1}{300}$ angenommen.

Die wichtigsten Zeitpunkte der Finsternis für andere Orte in Deutschland lassen sich mit den folgenden Formeln näherungsweise aus den Zeitpunkten ableiten, die in der ersten Tabelle oben für einen nahe gelegenen Ort angegeben sind. Dabei bezeichnet d$L$ den Längenunterschied zwischen beiden Orten in Zeitsekunden, d$B$ den Breitenunterschied in Bogensekunden und d$Z$ die Änderung, die zu den Tabellenwerten addiert werden muss. d$L$ ist positiv anzusetzen, wenn der Ort, für den man die Zeitpunkte bestimmen möchte, östlich des aus der Tabelle gewählten Ortes liegt, und d$B$ ist ebenfalls positiv anzusetzen, wenn jener nördlich von diesem liegt.

Für den Anfang
\[
\mathrm{d}Z = +1.313\,\mathrm{d}L - 0.0296\,\mathrm{d}B
\]
Für die Mitte
\[
\mathrm{d}Z = +1.242\,\mathrm{d}L - 0.0343\,\mathrm{d}B
\]
Für das Ende
\[
\mathrm{d}Z = +1.118\,\mathrm{d}L - 0.0363\,\mathrm{d}B
\]

Besonders wichtig ist es, die Grenzlinien der Zone zu kennen, innerhalb derer die Finsternis ringförmig erscheint. Herr Prof. \textsc{Gerling} hat die folgenden Punkte auf diesen Grenzlinien durch Rechnung bestimmt, wobei die Längengrade von Ferro aus gerechnet sind.

\begin{center}
\begin{tabular}{c|c|c|c|c}
\shortstack{Wahre\\Zeit in\\Paris.} & \multicolumn{2}{c|}{\shortstack{Berührung der\\südl. Ränder}} & \multicolumn{2}{c}{\shortstack{Berührung der\\nördl. Ränder.}} \\
 & Breite. & Länge. & Breite. & Länge. \\
\hline
$2^{\mathrm u}\ 4^{\mathrm m}$ & & & $52^{\circ}\ 59^{\prime}$ & $22^{\circ}\ 43^{\prime}$ \\
6 & & & $52\ \ 15$ & $23\ \ 15$ \\
8 & $54^{\circ}\ 12^{\prime}$ & $28^{\circ}\ 50^{\prime}$ & $51\ \ 31$ & $23\ \ 46$ \\
10 & $53\ \ 26$ & $29\ \ 18$ & $50\ \ 47$ & $24\ \ 17$ \\
12 & $52\ \ 40$ & $29\ \ 47$ & $50\ \ \ 4$ & $24\ \ 48$ \\
14 & $51\ \ 55$ & $30\ \ 16$ & $49\ \ 21$ & $25\ \ 19$ \\
16 & $51\ \ 10$ & $30\ \ 46$ & $48\ \ 39$ & $25\ \ 49$ \\
18 & $50\ \ 26$ & $31\ \ 15$ & $47\ \ 57$ & $26\ \ 19$ \\
20 & $49\ \ 42$ & $31\ \ 45$ & $47\ \ 15$ & $26\ \ 49$ \\
22 & $48\ \ 58$ & $32\ \ 15$ & $46\ \ 34$ & $27\ \ 20$ \\
24 & $48\ \ 15$ & $32\ \ 46$ & $45\ \ 53$ & $27\ \ 50$ \\
26 & $47\ \ 32$ & $33\ \ 17$ & & \\
28 & $46\ \ 50$ & $33\ \ 49$ & & \\
\end{tabular}
\end{center}

Verbindet man diese Punkte auf einer Landkarte durch gerade Linien, so trifft man auf die folgenden Orte, von denen keiner mehr als etwa $2\tfrac{1}{2}$ Meilen von den Grenzlinien entfernt liegt. Die typografisch hervorgehobenen Orte liegen der Grenze am nächsten.

Für die Berührung der \emph{südlichen} Ränder: Heiligenhafen, Neustadt, Grevesmühlen, Wismar, Schwerin, Parchim, Grabow, \emph{Perleberg}, Werben, Havelberg, \emph{Arneburg}, Tangermünde, Rathenow, Genthin, Ziesar, Coswig, Wittenberg, \emph{Kemberg}, Düben, Torgau, Wurzen, Oschatz, Döbeln, \emph{Freiberg}, Seyda, Kommotau, \emph{Rakonitz}, Przibram, \emph{Teyn}, Budweis, \emph{Grazen}, \emph{Ips}, \emph{Oberndorf}, Tirnitz, Fürstenfeld u.\,s.\,w.

Für die Berührung der \emph{nördlichen} Ränder: Staveren, Medenblick, Harderwyk, Amersfort, \emph{Barneveld}, Arnheim, \emph{Nimwegen}, Cleve, Grave, \emph{Genep}, Geldern, \emph{Venloo}, Crefeld, Roermunde, \emph{Erkelens}, Jülich, \emph{Nidegen}, Münster-Eiffel, Aldenau, Mondheim, \emph{Zell}, Trarbach, Kirchberg, \emph{Oberstein}, Münchweiler, \SourceLeaf{630} Kaiserslautern, Bergzabern, Hagenau, \emph{Stollhofen}, Achern, Freydenstadt, Hornberg, Rottweil, Villingen, \emph{Geisingen}, Schaffhausen, \emph{Stein}, \emph{Frauenfeld}, Winterthur, Chur u.\,s.\,w.

Es ist sehr zu wünschen, dass in der Nähe der Grenzlinien zahlreiche Beobachtungen angestellt werden. Sie sind schon dann von Wert, wenn der Beobachtungsort angegeben und vermerkt wird, ob sich ein Ring gebildet hat oder nicht und, falls ja, wie lange er zu sehen war. Da es hier nur um die Messung einer sehr kurzen Zeitspanne geht, kann man sich beim Fehlen einer Sekundenuhr notfalls damit behelfen, die Schläge einer gewöhnlichen Taschenuhr oder die Schwingungen einer schweren, an einem Faden aufgehängten Kugel zu zählen. Voraussetzung ist, dass man im ersten Fall die Zahl der Schläge pro Minute und im zweiten die Länge des Fadens und die Größe der Kugel in einem bekannten Maß mit angibt. Eine solche Beobachtung müsste jedoch mit einem guten Fernrohr angestellt werden, wenn sie von Wert sein soll.

Da selbst an den Orten, an denen die Finsternis ringförmig erscheint, noch ein volles Achtel der Sonnenscheibe unverfinstert bleibt, ist eine starke Abnahme des Tageslichts nicht zu erwarten, noch weniger, dass Sterne mit bloßem Auge sichtbar werden. Für diejenigen, die während der größten Verfinsterung versuchen möchten, einige der hellsten und der Sonne nächsten Fixsterne mit Fernrohren aufzusuchen oder mit guten Reflexionsinstrumenten ihre Abstände vom Mondrand zu messen, hat Herr Prof. \textsc{Gerling} noch die folgenden Angaben beigefügt, die das Auffinden dieser Sterne erleichtern können.

\begin{center}
\begin{tabular}{lcc}
Für Regulus & $P = 65\tfrac{3}{4}^{\circ}$ westl., & $D = 17\tfrac{1}{2}^{\circ}$ \\
Für $\varbeta$ Löwe & $P = 41\tfrac{3}{4}^{\circ}$ östl., & $D = 13^{\circ}$ \\
Für Spica & $P = 116^{\circ}$ östl., & $D = 36\tfrac{1}{2}^{\circ}$. \\
\end{tabular}
\end{center}

Hier bezeichnet $D$ die Entfernung des Sterns vom Mittelpunkt der Sonne und $P$ den Winkel, den der Großkreis vom Sonnenmittelpunkt zum Stern mit dem Großkreis vom Sonnenmittelpunkt zum Nordpol bildet. Die Angaben sind für $2^{\mathrm u}\ 15^{\mathrm m}$ W.\,Z. in Paris berechnet, können aber in ganz Deutschland für die Zeit der größten Verfinsterung verwendet werden.
\par\clearpage
%

%
\pdfbookmark[1]{Gauß über Bodes Jahrbuch für 1823}{de-bode1823}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-630-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 5. Seiten 41..48. 8. Januar 1821.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr \textup{1823}, mit einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus den astronomischen Wissenschaften. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, königlicher Astronom usw. Berlin 1820. Erhältlich beim Verfasser und in Kommission bei F. Dümmler. 252 Seiten im Oktavformat, dazu eine Kupfertafel.

\begingroup\brokenpenalty=10000\relax
Jede Ausgabe des Astronomischen Jahrbuchs ist den Freunden der Astronomie derzeit doppelt willkommen. Seit die von den Herren \textsc{von Lindenau} und \textsc{Bohnenberger} herausgegebene astronomische Zeitschrift ihr Erscheinen eingestellt hat, bietet das Jahrbuch in Deutschland das einzige Forum für diese Wissenschaft. Die diesem Jahrgang beigefügten Aufsätze sind die folgenden. Versuch über die physische Beschaffenheit der Kometen, insbesondere des Kometenschweifs, von Herrn Prof. \textsc{Fischer}. Mit Vergnügen sieht man hier zusammengestellt, was die zuverlässigsten Beobachtungen und geläuterten Auffassungen über diesen Gegenstand gelehrt haben. Gegen einige einzelne Behauptungen lassen sich \SourceLeaf{631}jedoch noch mehrere Einwände erheben. So sind bekanntlich die Meinungen der Astronomen darüber, ob Kometen mit eigenem Licht oder mit reflektiertem Sonnenlicht leuchten, noch geteilt. Ein Astronom, der sich vielfach und in hohem Maße um die Theorie der Kometen verdient gemacht hat, hat in einem früheren Aufsatz so gut wie alles behandelt, was sich nach dem gegenwärtigen Stand unserer Kenntnisse darüber sagen lässt. Der Verfasser vertritt die erste Auffassung, weil das Licht der kleinsten Fixsterne selbst durch die dichteren Teile der Kometenschweife dringt und weil einigen Beobachtungen zufolge Fixsterne sogar durch den Kern hindurch gesehen worden sein sollen. Doch scheint er daraus zu Unrecht zu schließen, dass die Kometenmasse Sonnenlicht überhaupt nicht merklich reflektieren könne und dass das Licht, in dem wir die Kometen sehen, notwendigerweise ganz ihr eigenes sein müsse. Jene Beobachtung beweist nur, dass die Kometenmasse bei Weitem mehr Licht durchlässt als reflektiert. Bedenkt man aber, um wie viel blasser selbst die hellsten Kometen als Planetenscheiben erscheinen, so braucht man selbst dann kein Eigenlicht der Kometen anzunehmen, wenn nur ein äußerst geringer Teil des Sonnenlichts zurückgeworfen wird. Bei seiner Annahme, dass die Kometenmassen Stoffe enthalten, die gegenüber der Sonne negativ gravitieren, scheint dem Verfasser entgangen zu sein, dass die Bewegungen solcher Kometen dann nicht genau den Gesetzen \textsc{Kepler}s folgen würden. Auch wenn wir nicht bestreiten, dass eines der Gesetze \textsc{Kepler}s bei der Bewegung der Kometen tatsächlich eine gewisse Änderung erfahren könnte und dass dieser Umstand eigentlich bei keinem Kometen systematisch untersucht worden ist, lässt sich doch aus allen bisherigen Berechnungen schließen, dass eine solche Änderung nur äußerst klein sein dürfte. --- Beobachtungen des Kometen von 1819 an der Sternwarte Bogenhausen bei München von Herrn Steuerrat \textsc{Soldner}. --- Geografische Ortsbestimmungen in Ostfriesland von Herrn Prof. \textsc{Oltmanns}. --- Über die aus astronomischen Beobachtungen bestimmte Länge von Pisa, von Herrn Prof. \textsc{Wurm}. Das Ergebnis dieser wertvollen Untersuchung ist, dass der \emph{Unterschied} zwischen der von \textsc{Inghirami} aus geodätischen Messungen und der aus den astronomischen Beobachtungen abgeleiteten Länge wegen der schlechten Qualität der letzteren Beobachtungen eigentlich gar nichts beweisen kann. --- Von demselben Astronomen stammen Beiträge zur geografischen Längenbestimmung aus Beobachtungen der Sonnenfinsternisse vom 18. November 1816 und 4. Mai 1818. --- Astronomische Beobachtungen in Wilna von Herrn Prof. \textsc{Sniadecky}, in Palermo von Herrn \textsc{Cacciatore} (die Kometen von 1819 betreffend) und in Prag von den Herren Professoren \textsc{David} und \textsc{Bittner}. --- Noch etwas über den großen Kometen und seinen Vorübergang vor der Sonne von Dr. \textsc{Olbers}. Die schon im astronomischen Jahrbuch für 1822 angeführte Beobachtung des Generals \textsc{von Lindener}, der am 26. Juni 1819 in der Stunde, in der der Komet mit Sicherheit vor der Sonnenscheibe stehen musste, die Sonne ganz ohne Flecken gesehen hatte, schien vollständig zu beweisen, was ohnehin höchst wahrscheinlich war, nämlich dass die lockere Kometenmasse viel zu wenig Sonnenlicht auffangen könnte, um die geringste Trübung zu verursachen. Dennoch zeigt dieser Vorfall auf bemerkenswerte Weise, wie leicht man sich in solchen Fällen irren kann, wenn man nicht besonders aufmerksam beobachtet. Mehrere andere Beobachter haben nämlich am selben Tag tatsächlich Sonnenflecken gesehen, darunter Prof. \textsc{Schumacher}, damals in Altona, und Prof. \textsc{Brandes} in Breslau. Die Beobachtungen des Herrn \textsc{von Lindener} verlieren daher freilich ihre Beweiskraft. Denn wenn ihm die wirklichen Sonnenflecken entgangen sind, konnte er erst recht nicht den Kometen bemerken, selbst wenn dieser mit stärkeren Instrumenten oder bei gesteigerter Aufmerksamkeit erkennbar gewesen wäre. Und tatsächlich könnten zwei andere Beobachtungen beinahe dazu bewegen, Letzteres anzunehmen, wären da nicht einige Begleitumstände, die die Sache wieder ganz ungewiss machten. Dr. \textsc{Gruithuisen} in München sah nämlich an genau diesem Tag und in der Stunde, in der der Komet vor der Sonne stand, außer zwei anderen gewöhnlichen Sonnenflecken noch einen sehr kleinen ohne deutliche Begrenzung, den er an \SourceLeaf{632} früheren Tagen nicht bemerkt hatte. Dr. \textsc{Gruithuisen} beschreibt ihn jedoch als einen \emph{schwarzen} Punkt, und \emph{so} konnte sich dieser Komet doch nicht zeigen. Daher wären wir eher geneigt, die Erscheinung für einen gewöhnlichen Sonnenfleck zu halten, der erst kurz zuvor entstanden war und in den schwächeren Fernrohren der Herren \textsc{Schumacher} und \textsc{Brandes} unsichtbar blieb. Auch Prof. \textsc{Wildt} in Hannover bemerkte um dieselbe Morgenstunde einen sehr verwaschenen Fleck auf der Sonne. Was das Datum betrifft, ist er sich jedoch selbst nicht sicher, da er erst viel später und nur aus dem Gedächtnis davon berichtete. Die Hauptfrage bleibt unter diesen Umständen weiterhin offen und wird es vielleicht noch lange bleiben, da solche Konjunktionen äußerst selten sind. --- Die Ephemeride des Nordsterns für alle oberen Kulminationen des Jahres 1821 wird allen praktischen Astronomen sehr willkommen sein, die die kleine Druckschrift der Herren \textsc{Struve} und \textsc{Walbeck}, aus der sie entnommen ist, nicht selbst besitzen. Eine Seite mehr hätte sie wohl verdient, damit die letzte Dezimalstelle nicht hätte entfallen müssen. --- Astronomische Beobachtungen in Wien von Prof. \textsc{Bürg}, in Prag von Prof. \textsc{Hallaschka} und in Berlin vom Herausgeber. --- Über die beobachtete Existenz einer Photosphäre der Venus im Jahr 1820 von Geheimrat \textsc{Pastorf}. Herr P. sah im April dieses Jahres die Venus (und später auch Jupiter) von einem kreisförmigen, sehr scharf begrenzten Lichtschimmer umgeben, den er als eine zum Planeten selbst gehörende Lichtsphäre ansieht. Diese Erscheinung verdient eine genauere Untersuchung, weil bei solchen Gegenständen eine optische Täuschung so leicht eine Rolle spielen kann. Herr \textsc{Pastorf} stellte im April fest, dass der Durchmesser dieses Lichtschimmers, der ähnlich aussieht wie die Nachtseite des Mondes im Erdlicht, 16 Bogenminuten betrug. Bei der von Herrn \textsc{Pastorf} am 27. April beobachteten Erscheinung trat ein kleiner teleskopischer Stern oben am \emph{östlichen} Rand der Lichtsphäre der Venus ein, blieb \emph{einige Minuten} unsichtbar und erschien dann an der \emph{Westseite} wieder. Etwas bedenklich ist dabei, dass die Venus an diesem Tag in jeder Minute nur um 3 Bogensekunden vorrückte. Herr \textsc{Pastorf} stellt die Hypothese auf, dass die Venus einen Trabanten haben könnte, der nicht über die Lichtsphäre hinauskommt und der, wie Herr \textsc{Pastorf} glaubt, bei einem Durchmesser von nur 3 Bogensekunden für uns im reflektierten Sonnenlicht immer unsichtbar bleiben müsste, außer wenn er zuweilen wie ein dunkler Fleck vor der Venus erschiene. Wir wollen dem Urteil unserer Leser darüber nicht vorgreifen. --- Beobachtete Rektaszensionen von Saturn und Vesta im Jahr 1819 sowie von Pallas und Mars im Jahr 1820 am Meridianfernrohr der Göttinger Sternwarte, von Hofrat \textsc{Gauss}. --- Beschreibung des an der Königsberger Sternwarte aufgestellten \textsc{Reichenbach}'schen Meridiankreises von Prof. \textsc{Bessel}. --- Beobachtungen des Kometen von 1819 nebst Sternbedeckungen von Prof. \textsc{Struve}. --- Bestimmung der Schiefe der Ekliptik mit einem \textsc{Reichenbach}'schen Meridiankreis an der Sternwarte Bogenhausen bei München von Herrn \textsc{Soldner}. Die dafür verwendeten Beobachtungen liefern zugleich den Sonnenhalbmesser, und zwar $16^{\prime}\,0^{\prime\prime}93$ für die mittlere Entfernung. Wir bemerken bei dieser Gelegenheit, dass sich aus 271 von Januar bis Juli 1820 am \textsc{Reichenbach}'schen Mittagsfernrohr der hiesigen Sternwarte beobachteten Fadenantritten ein fast genau ebenso großer Halbmesser ergeben hat, nämlich $16^{\prime}\,1^{\prime\prime}01$. --- Astronomische Beobachtungen in Kremsmünster von Herrn \textsc{Derflinger}. --- Beobachtungen von Juno, Pallas, Ceres, Mars und Uranus sowie der Schiefe der Ekliptik von Herrn Prof. \textsc{Nicolai} in Mannheim. Letztere, mit dem dreifüßigen \textsc{Reichenbach}'schen Repetitionskreis bestimmt, ergibt sich aus der Wintersonnenwende um $6^{\prime\prime}$ kleiner als aus der Sommersonnenwende, wodurch, ebenso wie durch die mit demselben Instrument bestimmten Sterndeklinationen, erneut bestätigt wird, dass man jedes astronomische Instrument bei der Betrachtung der Einwirkung der Schwerkraft auf seine Teile als Individuum behandeln muss. --- Über die Genauigkeit der Beobachtungen am Mittagsfernrohr von Herrn Dr. \textsc{Walbeck}. Hier wird zum ersten Mal die richtige Behandlung dieses \SourceLeaf{633} wichtigen Gegenstands gelehrt und auf die hervorragenden Dorpater Beobachtungen angewandt. Auf S.\,186 Z.\,3 von unten steht durch einen Druckfehler tang $\delta$ statt sec $\delta$. --- Astronomische Beobachtungen in Hamburg von Herrn \textsc{Rümker}. --- Über die geografische Lage von Dresden von Herrn Dr. \textsc{Raschig}. --- Astronomische Bemerkungen von Herrn Prediger \textsc{Luthmer} in Hannover. --- Über das wahre Datum der nächtlichen Schlacht am Halys von Herrn Prof. \textsc{Oltmanns}. In dieser hervorragenden Abhandlung, bei der wir ungern sehen, dass aus Platzgründen alle Zitate und Anmerkungen weggelassen wurden, wird sehr überzeugend gezeigt, dass die viel besprochene Sonnenfinsternis während der berühmten Schlacht nur die vom 30. September 609 v. Chr. gewesen sein kann. --- Über die Bahn des Pons'schen (\textsc{Enke}'schen) Kometen samt Berechnung seines Laufs bei seiner nächsten Wiederkehr im Jahr 1822 von Herrn Prof. \textsc{Enke}. Die wiederholte und vollständige geführte Berechnung der Störungen, die dieser Komet von 1786--1819 erfahren hat, gibt die Beobachtungen bei den vier bisherigen Erscheinungen äußerst gut wieder. Allerdings zeigt sich eine bemerkenswerte Beschleunigung der Bewegung, die sich durch die Rechnung noch nicht erklären lässt. Die drei Umläufe von 1786--1795 ergeben eine um einen halben Tag längere und die vier Umläufe von 1805--1819 eine um einen halben Tag kürzere Umlaufzeit als die drei von 1795--1805. Sollte die nächste Wiedererscheinung des Kometen ein ähnliches Ergebnis liefern, wird man über die Ursache dieses Phänomens plausible Vermutungen äußern können. Herr Prof. \textsc{Enke} hat mit einer praktischen Ephemeride bestens dafür gesorgt, dass der Komet im Jahr 1822, in dem er am 24. oder 25. Mai durch sein Perihel gehen wird, leichter wiedergefunden werden kann. Auf der Südhalbkugel wird die Beobachtung im Juni und Juli keine Schwierigkeiten bereiten. In Europa wird er jedoch um diese Zeit wegen seiner südlichen Lage überhaupt nicht zu sehen sein. Früher wird es wegen seiner großen Lichtschwäche äußerst schwierig, wenn nicht unmöglich sein, ihn zu erkennen. Damit aber nichts unversucht bleibt, wünschen wir, dass der um diesen Kometen so verdiente Astronom die am 25. Februar beginnende Ephemeride noch um ein paar frühere Monate ergänzt. Wegen des hohen Stands des Kometen bei dunkler Nacht besteht früher trotz seiner noch größeren Lichtschwäche vielleicht etwas mehr Hoffnung als zu der Zeit, in der er nach Ende der Dämmerung schon so nahe am Horizont steht. --- Auch für den kleineren Kometen des Jahres 1819 hat Herr Prof. \textsc{Enke} eine elliptische Bahn mit einer Umlaufzeit von nur $5\tfrac{1}{2}$ Jahren gefunden, die sowohl die Marseiller als auch die erst später bekannt gewordenen Mailänder Beobachtungen hervorragend wiedergibt. --- Vom selben Astronomen, die Opposition der Vesta von 1819 und eine Ephemeride für die nächste Erscheinung dieses Planeten. --- Ephemeriden für Juno und Pallas 1821 von Herrn Prof. \textsc{Nicolai} und von Herrn \textsc{von Staudt} in Göttingen. --- Astronomische Beobachtungen im Jahr 1820 von Herrn Hofrat \textsc{Gauss}. --- Über die Bestimmung der geografischen Breite mithilfe des Polarsterns von Herrn Prof. \textsc{Dirksen} in Berlin (Analyse einer praktischen Tafel, die Herr Prof. \textsc{Schumacher} zu diesem Zweck angegeben hat). --- Weitere Beobachtungen von Sternbedeckungen, Verfinsterungen der Jupitermonde und der großen Sonnenfinsternis vom 7. September 1820 durch Herrn Prof. \textsc{Rümker} in Hamburg sowie Beobachtungen der letzteren durch Herrn Prof. \textsc{Nicolai} und Herrn \textsc{von Heiligenstein} in Mannheim. --- Von den kurzen Nachrichten am Ende dieses Bandes heben wir noch die über die in Abo errichtete neue Sternwarte und die über die in den russischen Ostseeprovinzen vorzunehmende Gradmessung hervor. --- Die Kupfertafel zeigt außer den Sternbedeckungen und den beiden Mondfinsternissen des Jahres 1823 den berechneten Vorübergang des großen Kometen von 1819 vor der Sonne, die beobachtete geozentrische Bewegung des \textsc{Enke}'schen Kometen 1818 und 1819 und die Venus mit einem von Herrn \textsc{Pastorff} beobachteten Fleck.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Brambillas Mailänder Ephemeriden für 1823}{de-brambilla1823}
\clearpage
\fancyhead[L]{\small BRAMBILLA. EFFEMERIDI ASTRONOMICHE.}
\SourceLeaf{634}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 64. Seiten 633..637. 21. April 1823.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Effemeridi Astronomiche di Milano per l'anno \textup{1823} calcolate da} \textsc{Enrico Brambilla}. \emph{Con Appendice.} Mailand 1822. Die Ephemeriden selbst umfassen 112 Seiten, der Anhang 88 Seiten im Oktavformat.

Man ist von den Mailänder Ephemeriden seit Langem gewohnt, dass sie einige Aufsätze enthalten. Deren Wert reicht über das Erscheinungsjahr hinaus, und sie machen die Ephemeriden auch für Menschen interessant, die keinen Anlass haben, den astronomischen Kalender zu benutzen.
Über den Kalender brauchen wir nur zu sagen, dass seine gelungene Anlage unverändert geblieben ist. Der Anhang enthält die folgenden Aufsätze.

Geografische Lage einiger von Mailand aus sichtbarer Berge von \textsc{Barnabas Oriani}.
Dieser hochverdiente Astronom teilt uns hier ein Verzeichnis von 49 Punkten in Oberitalien und der Schweiz mit, das ihre Breite und Länge, ihre Lage in Bezug auf die Kathedrale von Mailand und ihre Höhe über dem Meeresspiegel enthält.
Diese Bestimmungen beruhen größtenteils auf den Messungen, die die Mailänder Astronomen in den Jahren 1788---1791 auf Anordnung der österreichischen und in den Jahren 1803---1806 auf Anordnung der italienischen Regierung ausgeführt haben.
Diese Messungen erstreckten sich nicht bis zum Meer, sodass nur relative Höhen bestimmt wurden. Ihrer Reduktion auf den Meeresspiegel wurde die barometrische Höhenbestimmung von Mailand zugrunde gelegt.
Einige Bestimmungen des Verzeichnisses beruhen auf Messungen aus jüngster Zeit, die hier etwas ausführlicher beschrieben werden und von besonderem Interesse sind.
Die Lage des Monte Viso im Piemont wurde durch Messungen von Turin und Mailand aus bestimmt. Von Mailand ist er 96380 Toisen (25 geografische Meilen) entfernt.
Die von beiden Orten aus vorgenommenen Höhenmessungen stimmen am besten überein, wenn man für die terrestrische Refraktion das 0.08-Fache der Krümmung des terrestrischen Bogens ansetzt. \textsc{Oriani} setzt daher die Höhe über dem Meeresspiegel mit 1968 Toisen an.
Die Bestimmung der Höhe des Monte Cimone im Apennin unweit von Lucca auf 1112 Toisen ist besonders bemerkenswert, da sie auf der unmittelbaren Messung der Depression des Meereshorizonts sowohl des Mittelmeers als auch der Adria beruht. \textsc{Brioschi} hat diese Messungen im Jahr 1817 ausgeführt.
Als Höhen werden für den Monte Rosa 2385, für das Finsterarhorn 2203 und für den Simplon 1805 Toisen angesetzt. --- Bericht über die 1822 ausgeführten Operationen zur Bestimmung der Längenunterschiede zwischen mehreren Orten in Italien durch Pulversignale auf dem Monte Cimone, von \textsc{Francesco Carlini}.
Durch die Triangulierungen in Frankreich und den österreichischen Staaten wird man, sobald sie abgeschlossen und miteinander verknüpft sind, die Messung eines überaus großen Bogens des mittleren Parallelkreises erhalten, der vom Atlantischen Meer bis Orsova etwa 24 Grad betragen wird.
Es liegt auf der Hand, wie wichtig diese Messungen in Verbindung mit geeigneten astronomischen Operationen für eine vollständigere Kenntnis der Gestalt der Erde werden können.
Die Beschaffenheit der Landstriche selbst, durch die dieser Bogen verläuft, ist für die Operationen zur Bestimmung des Längenunterschieds der Endpunkte besonders günstig. Auf dieser Strecke liegen so viele hohe Berge mit einer ungeheuer weiten Aussicht, dass man mit einer verhältnismäßig sehr kleinen Zahl von Zwischenpunkten auskommen kann.
Ein erster Versuch dieser Art wurde bereits im Sept. 1821 unternommen, als man den Längenunterschied zwischen der Mailänder Sternwarte und dem Hospiz auf dem Mont Cenis durch Pulversignale auf der 1792 Toisen hohen und 86000 Toisen von Mailand entfernten Rocca Melone bestimmte.
Durch den glücklichen Ausgang dieses Versuchs ermutigt, wollte man zu einer
\SourceLeaf{635} umfassenderen Verbindung übergehen.
Dazu schlugen die französischen Geografen einen kühnen Plan vor. Man meinte, mithilfe dreier Zwischenpunkte, nämlich des oben erwähnten Monte Viso, des Monte Cero bei Padua und des Monte Maggiore im Friaul, in Einer Nacht die Verbindung zwischen der Ostküste des Adriatischen Meeres und dem Mont d'Or bei Clermont mitten in Frankreich herstellen zu können.
Man nahm jedoch wieder davon Abstand, weil man die Schwierigkeiten für zu groß hielt.
Es ist noch ungewiss, ob der Monte Viso überhaupt bestiegen werden kann, und noch ungewisser, ob man sich während der Nacht auf seinem höchsten, steilen Gipfel aufhalten kann.
Und selbst wenn sich diese Schwierigkeiten überwinden ließen, fürchtet man, dass das Licht der Pulverblitze bei der ungeheuren Entfernung vom Monte Cero (50 geogr. Meilen) selbst durch die stärksten Fernrohre nicht zu sehen wäre
(Nach diesen Äußerungen scheint dieser riesenhafte Plan noch nicht endgültig aufgegeben zu sein. Der Rezensent stellt jedoch anhand der Angaben zu den Höhen der beiden Punkte und zu ihrer Entfernung fest, dass keiner der beiden über dem physischen Horizont des anderen liegen kann. Ohne diesen Umstand ließe sich den beiden letzten Schwierigkeiten durch den Einsatz großer Heliotrope begegnen).
Man entschied sich daher vorerst für eine begrenztere Operation und ließ Anfang Mai 1822 mehrere Nächte lang auf dem Monte Cimone Pulversignale geben, die auf dem Monte Cero, in Mailand und an verschiedenen anderen italienischen Sternwarten beobachtet werden sollten.
Doch das ungünstige Wetter verhinderte, dass diese Operationen in der Hauptsache Erfolg hatten. Weder in Mailand noch auf dem Monte Cero wurden die Pulversignale gesehen.
In Parma, Modena, Bologna und Florenz wurden sie hingegen beobachtet. Doch die zum Teil beträchtlichen Abweichungen der Ergebnisse von den Längendifferenzen, die sich aus den geodätischen Operationen ergeben hatten, scheinen zu beweisen, dass die Zeitbestimmung nicht an allen diesen Orten die nötige Genauigkeit hatte.
Ganz besonders bemerkenswert ist noch, dass Herr \textsc{Carlini} aus seinen Beobachtungen mit einem 18-zölligen \textsc{Reichenbach}'schen Repetitionskreis für Parma eine um $22^{\prime\prime}6$ größere Polhöhe ermittelt hat, als sich aus der geodätischen Verbindung mit Mailand ergab.
Da sich ähnliche Anomalien schon früher an mehreren anderen Orten Oberitaliens gezeigt haben, fällt es schwer, an ihrer Realität zu zweifeln, und es ist sehr zu wünschen, dass alle Hauptdreiecke der österreichischen Triangulierungen bald vollständig bekannt gemacht werden. --- Die übrigen Beiträge des Anhangs enthalten außerdem die von \textsc{Angelo Cesaris} in den Jahren 1817 und 1818 beobachteten Oppositionen des Uranus sowie die von demselben Astronomen im Jahr 1821 beobachteten Oppositionen des Jupiter und des Saturn. Hinzu kommen die von \textsc{Hallaschka} in Prag beobachteten Sternbedeckungen und Verfinsterungen der Jupitermonde sowie seine Beobachtungen des ersten Kometen von 1822. Den Schluss bilden die meteorologischen Beobachtungen in Mailand aus dem Jahr 1820 von A. \textsc{Cesaris}.
%

%
\pdfbookmark[1]{Gauß über Bodes Jahrbuch für 1826}{de-bode1826}
\clearpage
\fancyhead[L]{\small BODE. ASTRONOMISCHES JAHRBUCH.}
\hypertarget{native-635-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 2. Seiten 17..24. 3. Januar 1824.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomisches Jahrbuch für das Jahr \textup{1826} mit einer Sammlung der neuesten Abhandlungen, Beobachtungen und Nachrichten aus den astronomischen Wissenschaften. Berechnet und herausgegeben von} Dr. J. E. \textsc{Bode}, \emph{königlicher Astronom usw.} Berlin 1823. Erhältlich beim Verfasser und in Kommission bei Ferd. Dümmler. 256 Seiten im Oktavformat, dazu eine Kupfertafel.

Dieser Jahrgang eröffnet die zweiten fünfzig Bände einer Reihe, die viel zur Verbreitung astronomischer Kenntnisse in Deutschland beigetragen hat und der wir eine noch lange Fortsetzung \SourceLeaf{636} unter der Leitung ihres würdigen Herausgebers wünschen. Unter den Himmelsereignissen des Jahres 1826, die von allgemeinerem Interesse sind, heben wir eine totale Mondfinsternis (am 14. November), eine partielle Sonnenfinsternis (am 29. November) und eine Bedeckung des Saturn durch den Mond (am 16. Februar) hervor.

Die Abhandlungen und Nachrichten im Anhang nehmen 168 Seiten ein. Zuerst einige Ergebnisse aus der Triangulierung im Königreich Hannover von Herrn Hofrat \textsc{Gauss}. Hier werden zunächst die geografischen Positionen von 22 ausgewählten Punkten mitgeteilt, wie sie im Herbst 1822 aus dem vorläufigen Anschluss an die \textsc{von Zach}'sche Basis abgeleitet wurden. Wir können hier hinzufügen, dass der inzwischen ausgeführte Anschluss an die von Herrn \textsc{Schumacher} in Holstein gemessene Grundlinie diese Ergebnisse nicht merklich verändert. Lediglich die weiter nördlich liegenden Breiten verringern sich um eine Zehntelbogensekunde. Die drei Türme in Hildesheim, die in diesem Verzeichnis ohne Namen vorkommen, lassen sich jetzt benennen. Der erste ist der Andreas-, der zweite der Michaelis- und der dritte der Jacobi-Turm. Dann folgt die Übersicht über die terrestrischen Refraktionen, die aus den gegenseitigen Zenitdistanzen entlang von 28 Linien des Dreiecksnetzes abgeleitet wurden. Das mittlere Verhältnis der Krümmung des terrestrischen Bogens zur beobachteten gesamten Refraktion beträgt 1 zu 0.1306. Durch die im Jahr 1823 hinzugekommenen Messungen wird das Ergebnis noch etwas kleiner, nämlich 1 zu 0.1278. Dieses Ergebnis ist erheblich kleiner als das Verhältnis, das man bisher anzunehmen pflegte, als man für die halbe Refraktion (gewöhnlich, wenn auch nicht ganz richtig, einfach Refraktion genannt) das 0.08-Fache der Krümmung des Erdbogens ansetzte. Diese Bestimmung, bei deren Beobachtungen fast durchgängig Heliotroplicht als Zielpunkt diente und bei der so viele große Entfernungen vorkommen (die größte beträgt $11\tfrac{1}{2}$ Meilen), scheint jedoch mehr Vertrauen zu verdienen als andere, bei denen schon das Anvisieren terrestrischer Zielpunkte keine so große Genauigkeit bei den beobachteten Zenitdistanzen erlaubte und die Entfernungen außerdem gewöhnlich viel kleiner waren. Bei kleinen Entfernungen sind die Anomalien auch nach diesen Erfahrungen immer am größten, besonders am Vormittag, um die Mittagszeit und am frühen Nachmittag. Zu diesen Zeiten erfährt nach diesen Beobachtungen das dicht über den Erdboden streichende Licht an sonnigen Sommertagen in flachen Gegenden und bei kleineren Entfernungen gewöhnlich eine negative Refraktion. --- Beiträge zu geografischen Längenbestimmungen aus beobachteten Sonnenfinsternissen und Sternbedeckungen von Herrn Prof. \textsc{Wurm}. --- Beobachtungen von Planetenoppositionen, Verfinsterungen der Jupitermonde und Sternbedeckungen, die Herr \textsc{Sniadecky} an der Sternwarte in Wilna angestellt hat. --- Verschiedene Beobachtungen von Herrn \textsc{Rümker} in Paramatta. Die wichtigsten davon, nämlich die Beobachtungen des \textsc{Enke}'schen Kometen im Juni 1822, wurden bereits in Stück 26 dieser Zeitschrift, Jahrgang 1823 [S. 442 dieses Bandes], mitgeteilt. --- Der hierauf folgende interessante Aufsatz von Dr. \textsc{Olbers} berührt die erhabenste Seite der Astronomie, nämlich die Frage, ob das Weltall Grenzen hat oder nicht. Im Bewusstsein unseres Unvermögens, den Schleier zu heben, der dieses Geheimnis verhüllt, beschäftigen wir uns doch gern mit der Klärung solcher Zweifel, die die Annahme, das Weltall sei unendlich, mit unseren sonstigen Einsichten in Widerspruch zu bringen scheinen könnten. Zu einem solchen Zweifel, wenigstens an der unendlichen Anzahl von Sonnen, führt die Überlegung, dass unter dieser Annahme \emph{jede} vom Auge ausgehende Richtung irgendwo in geringerer oder größerer Entfernung auf einen Sonnenkörper treffen und daher das ganze Himmelsgewölbe in nirgends unterbrochenem Sonnenglanz erscheinen würde. Dieser Schluss ist an sich vollkommen richtig. Ein gleichförmiger Glanz wäre jedoch nur möglich, wenn der Weltraum absolut durchsichtig wäre und das Licht daher, wenn es ihn durchdringt, gar nichts an Intensität verlöre. Diese Voraussetzung ist aber völlig unbewiesen und tatsächlich schon an sich höchst unwahrscheinlich. Dr. \textsc{Olbers} zeigt nun, dass eine \SourceLeaf{637} verhältnismäßig nur sehr geringe Undurchsichtigkeit angenommen zu werden braucht, um den scheinbaren Widerspruch der Erfahrung mit einer unendlichen Zahl von Sonnen aufzuheben. Ist die Schwächung des Lichts auf seinem Weg vom Sirius zu uns nur $\frac{1}{800}$, so würde eine hohle Kugel mit einem Radius von 30000 Siriusweiten, in deren Mitte wir uns befänden und deren ganze innere Fläche Sonnenglanz ausströmte, uns nur $\frac{1}{700000}$ so hell erscheinen wie der Himmelsgrund in einer klaren Vollmondnacht, also gewiss gar keinen merklichen Eindruck auf unsere Augen machen. --- Fixsternverzeichnis von Herrn \textsc{Pond}, mitgeteilt von Prof. \textsc{Tralles}. Der Sinn dieses Verzeichnisses und der daraus gezogenen Folgerung ist uns nicht ganz verständlich. --- Weitere Nachrichten über den \textsc{Pons}'schen (\textsc{Enke}'schen) Kometen von Prof. \textsc{Enke}. Die neuen Beobachtungen dieses Himmelskörpers im Jahr 1822 bestätigen das schon aus den früheren folgende bemerkenswerte Phänomen, dass neben den durch die Planetenstörungen erklärbaren Veränderungen der Umlaufzeit noch eine fortschreitende Abnahme derselben stattfindet, die von einem Umlauf zum anderen jetzt etwas über drei Stunden beträgt. Wahrscheinlich haben wir hierin die erste sichere Erfahrung vom tatsächlichen Vorhandensein eines Widerstands, den die Kometen bei ihrer Bewegung im Weltraum erfahren. Hoffentlich kann dieser Himmelskörper schon bei seiner nächsten Annäherung an die Sonne im August 1825 wieder in Europa beobachtet werden. Zumindest wird nach der Bearbeitung des ebenso geschickten wie unermüdlichen Rechners keinerlei Ungewissheit darüber bestehen, wo er zu suchen sein wird. --- Astronomische Beobachtungen an der Prager Sternwarte von den Herren \textsc{David} und \textsc{Bittner}. Ähnliche Beobachtungen in Kremsmünster von Herrn \textsc{Derflinger} und in Prag von Herrn \textsc{Hallaschka}. --- Originalbeobachtungen des dritten Kometen von 1822 von Dr. \textsc{Olbers}. --- Einige mechanische Untersuchungen über die Entstehungen der Kometenschweife von Dr. \textsc{Lehmann}. Dass alle Versuche, diesen rätselhaften Gegenstand befriedigend zu erklären, bisher ohne erheblichen Erfolg geblieben sind, darf uns nicht wundern. Erfahrungen von solcher Bestimmtheit, dass daraus exakte Ergebnisse als Grundlage strenger Rechnungen gewonnen werden könnten, fehlen uns gänzlich. Über die Beschaffenheit der dabei wirkenden Kräfte wissen wir wenig Gewisses, und die strenge mathematische Behandlung der Wirkung hypothetisch angenommener Kräfte bereitet sehr große Schwierigkeiten. Dieser Versuch von Herrn \textsc{Lehmann}, die Kometenschweife bloß aus den bekannten Kräften und ohne Hinzuziehung von Repulsivkräften zu erklären, bleibt zwar (wie alle anderen Erklärungsversuche) noch viel zu sehr an der Oberfläche des Problems und hält sich noch viel zu sehr an inadäquate Vorstellungen im Allgemeinen, als dass sich so auch nur über die Möglichkeit einer Erklärung auf diesem Weg urteilen ließe. Indessen ist er nicht ohne einfallsreiche Ansichten, und man kann nicht leugnen, dass jenes auch für die bisherigen Versuche mit Repulsivkräften gilt, deren Notwendigkeit noch nicht als entschieden betrachtet werden darf. --- Astronomische Beobachtungen an der königlichen Sternwarte in Berlin im Jahr 1822. --- Ein stärker vergrößernder Okularaufsatz für achromatische Fernrohre, erfunden von Herrn W. \textsc{Kitchiner} in London. So viel man aus der sehr unvollständigen und unklaren Angabe schließen kann, besteht die Erfindung nur darin, die Okularlinsen gegeneinander beweglich anzuordnen, um damit veränderliche Vergrößerungen zu erhalten. --- Beobachtungen und Elemente des Kometen vom September 1822 von Herrn \textsc{Rümker} in Paramatta. Diese Beobachtungen reichen bis etwa Mitte November, also beträchtlich weiter als die europäischen, und verdienen es daher, mit diesen verbunden zu werden. Ferner eine Beobachtung des Merkurdurchgangs am 5. November 1822 von demselben. --- Geografische Ortsbestimmungen in der Altmark und anderen Grenzen von Herrn Musikdirektor \textsc{Stöpel} in Tangermünde. Dieses wertvolle Verzeichnis enthält 134 Ortsbestimmungen nach trigonometrischen Messungen, die sich an die Dreiecksseite von Magdeburg zum Hagelsberg in der großen \textsc{von Müffling}'schen Triangulierung anschließen. Wir hätten gewünscht, dass Herr \textsc{Stöpel} zugleich einiges über seine Hilfsmittel und seine \SourceLeaf{638} Beobachtungsart mitgeteilt und sich nicht bloß deswegen auf ein auswärts unbekanntes Provinzialblatt bezogen hätte. --- Beobachtung einer Sternbedeckung durch Mars, von Prof. \textsc{Tralles}, umso bemerkenswerter, je seltener solche Erscheinungen sind. Der Stern wurde nach seinem Austritt erst in einer Entfernung von mehr als einem Planetendurchmesser wieder sichtbar, anfangs sehr schwach, dann aber schnell an Licht zunehmend. Das Fernrohr hatte $3\tfrac{1}{2}$ Zoll Öffnung. Herr \textsc{Tralles} schließt daraus auf das Dasein einer bedeutenden Marsatmosphäre. --- Über die von Herrn G. R. \textsc{Pastorf} entdeckte Photosphäre der Planeten, von Herrn \textsc{Ritz}. Herr \textsc{Ritz} erklärt diese Erscheinung aus einer doppelten Reflexion zwischen den Objektivlinsen. Der Rezensent hat immer dieselbe Ansicht gehabt und sich durch Rechnung nach den wirklichen Dimensionen von \textsc{Frauenhofer}'schen Fernrohren überzeugt, dass diese durch die gedachte Reflexion ein solches Phänomen wie das beobachtete erzeugen müssen. Eine wesentliche Bedingung der Entstehung ist, dass die Krümmungen der beiden einander zugekehrten Flächen \emph{beinahe} gleich sein müssen, wie es bei der Konstruktion der \textsc{Frauenhofer}'schen Objektive wirklich der Fall ist. --- Bemerkungen über den vorigen Gegenstand von Justizkommissionsrat \textsc{Kunovsky}. Herr \textsc{Kunovsky} gibt der Erklärungsart des Herrn \textsc{Ritz}, dessen Aufsatz ihm vor dem Abdruck zur Einsicht mitgeteilt worden zu sein scheint, seinen Beifall. Der Rezensent gesteht indessen, dass es ihm vorgekommen ist, als habe Herr \textsc{Kunovsky} den Geist der Erklärung nicht richtig aufgefasst, da beinahe alles, was er als eine Bestätigung anführt, wenn man es als faktisch bewiesen ansehen dürfte, in Widerspruch damit stehen oder wenigstens einer ganz anderen besonderen Erklärung bedürfen würde. Herr \textsc{Kunovsky} behauptet, die Erscheinung mit \emph{allen} Fernrohren, die er auf die Probe gestellt hat, bemerkt zu haben, obgleich bekannt ist, dass die englischen Objektive ganz anders konstruiert sind als die \textsc{Frauenhofer}'schen. Er findet die Lichtsphäre bei verschiedenen Fernrohren nahezu proportional zur Öffnung des Objektivs, was im Geist der obigen Erklärung nur von \emph{Einem und demselben} Fernrohr gilt, insofern dem Objektiv bald eine größere, bald eine geringere Öffnung gelassen wird. Bei verschiedenen Fernrohren, deren Dimensionen ungleich, aber in \emph{allen} Stücken einander proportional wären, müsste die Lichtsphäre durchaus gleich groß erscheinen. Endlich hat Herr \textsc{Kunovsky} bei Anwendung von viel stärkeren Vergrößerungen die Lichtsphäre des Jupiter, wie es sein muss, viel blasser werden sehen, während die Lichtsphäre von $\alpha$ in der Leyer durch stärkere Vergrößerung fast gar nichts von ihrer Helligkeit verloren haben soll, was auch wiederum mit obiger Erklärung unverträglich sein würde. Sehr brauchbar ist übrigens die von Herrn \textsc{Kunovsky} angedeutete Prüfung der Reinheit des Glases der Objektive. --- Aus einem Schreiben von Prof. \textsc{Bürg} werden einige Resultate seiner neueren Untersuchungen über die Mondtheorie mitgeteilt. --- Fragmente zur Erklärung des Aratus, von Prof. \textsc{Schaubach}. --- Beobachtung der totalen Mondfinsternis am 26. Januar 1823 und einer Sternbedeckung von Herrn \textsc{Rümker} im Paramatta. --- Einige Beobachtungen auf der Dorpater Sternwarte. --- Ähnliche auf der Sternwarte in Krakau von Prof. \textsc{Leski}. --- Über die astronomische Strahlenbrechung von Prof. \textsc{Bessel}. --- Astronomische Nachrichten von Herrn Prediger \textsc{Luthmer} in Hannover. \textsc{Herschel}s Grabschrift. --- Neue Elemente der Junobahn von Prof. \textsc{Nicolai}. Dies sind die sehr schätzbaren Resultate einer mühsamen, auf Quadraturen gegründeten Berechnung der Störungen, welche Jupiter seit 1804 auf die Bewegung der Juno ausgeübt hat, und der Diskussion von 15 seit der Entdeckung beobachteten Oppositionen. Diese werden durch die Rechnung mit großer Genauigkeit dargestellt. Die noch übrig bleibenden kleinen Unterschiede ist Herr \textsc{Nicolai} geneigt, einer von ihm vermuteten Unzulänglichkeit des \textsc{Newton}'schen Gravitationsgesetzes zuzuschreiben, indem er es nämlich für möglich hält, dass bei gleicher Entfernung Jupiter eine andere Attraktion auf die Sonne als auf die Juno ausübt. Für absolut unmöglich kann man freilich eine solche, auch schon von anderen aufgestellte Hypothese nicht erklären, allein sehr unwahrscheinlich ist sie doch schon deswegen, weil es faktisch bewiesen ist, dass die Attraktion der Sonne auf alle Haupt- und Nebenplaneten \SourceLeaf{639} gleich groß ist, ebenso wie die Gravitation der verschiedensten Körper auf der Erdoberfläche gegen die Erde. Nach Ansicht des Rezensenten darf man daher zu einer der Analogie so sehr widersprechenden Voraussetzung erst dann seine Zuflucht nehmen, wenn dafür entscheidende Beweise vorhanden sind, was bis jetzt keineswegs der Fall ist. --- Beobachtete Sternbedeckungen auf der Wiener Sternwarte von Prof. \textsc{Littrow}. --- Verzeichnis von 795 Doppelsternen aus Herrn \textsc{Struve}s Astr. Beobachtungen, Band 3. --- Unter den kürzeren astronomischen Nachrichten und Bemerkungen findet sich auch noch manches Interessante, obwohl sich zu verschiedenen Artikeln noch Einwände vorbringen ließen. So sieht z. B. der Rezensent nicht recht ein, inwiefern der Umstand, dass bei dem \textsc{Halley}'schen Kometen die Unterschiede der beobachteten Umlaufzeiten \emph{untereinander} viel größer sind als bei dem \textsc{Enke}'schen Kometen, einen Beweis für die großen Fortschritte der Beobachtungskunst und des Kalküls geben soll, so unleugbar letztere an sich sind. Selbst dass der Unterschied zwischen der \emph{berechneten} Umlaufzeit und der beobachteten bei dem \textsc{Halley}'schen Kometen viel größer war als bei dem \textsc{Enke}'schen, beweist an sich noch wenig für die Fortschritte des Kalküls, da die Umstände bei beiden Kometen so sehr verschieden waren.
%

%
\pdfbookmark[1]{Gauß’ Ehrenrettung Pasquichs}{de-ehrenrettung}
\clearpage
\fancyhead[L]{\small PASQUICH. EHRENRETTUNG.}
\hypertarget{native-639-lower}{}
\expandafter\def\csname HistoricalNoteText35\endcsname{Der Kollimationsfehler des Königsberger Meridiankreises beträgt beinahe 2 Grad. Gewöhnlich bringen die Instrumentenbauer Vorrichtungen an den Instrumenten an, um die Kollimationsfehler zu beseitigen. Der Astronom dankt es ihnen nicht. Dass sich das Fadennetz bei einigen Meridiankreisen auch in vertikaler Richtung bewegen lässt, sollte man nicht als Vorzug ansehen.\hfill G.}
\expandafter\def\csname HistoricalNoteText36\endcsname{Bei der ersten Beobachtung habe ich mich an den Stundenwinkel gehalten, da die Rektaszension offenbar durch einen Druck- oder Schreibfehler entstellt ist und statt $357^{\circ}\,49^{\prime}\,14^{\prime\prime}5$ $357^{\circ}\,49^{\prime}\,4^{\prime\prime}5$ lauten sollte.}
\begin{center}\small Astronomische Nachrichten. Band III. Nr. 53. Seite 77..84. 1824 März 3.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}
\begin{center}\emph{Ehrenrettung.}\end{center}

In einer der letzten Ausgaben der in Genua erscheinenden Correspondance Astronomique wird Professor \textsc{Pasquich} beschuldigt, diejenigen Positionen des Kometen von 1821, die in Nr. 2 der Astr. Nachr. abgedruckt sind, nicht aus Beobachtungen am Äquatoreal abgeleitet zu haben, wie \textsc{Pasquich} selbst versichert hat, sondern sie erfunden, das heißt aus Elementen berechnet zu haben. Zur Begründung dieser Anklage wird nicht etwa behauptet, dass an den Tagen, für die die Kometenpositionen bekannt gemacht worden waren, an der Ofener Sternwarte gar nicht oder falsch beobachtet worden sei. Im Gegenteil, der Ankläger hat selbst an den Beobachtungen teilgenommen und legt selbst einen Teil der Originalbeobachtungen aus \textsc{Pasquich}s eigener, vom Notar beglaubigter Handschrift vor. Der Ankläger beweist auch nicht, und genau genommen behauptet er nicht einmal, dass die Originalbeobachtungen bei richtiger und vollständiger Reduktion andere Positionen ergäben als die von \textsc{Pasquich} bekannt gemachten. Worauf gründet sich also, wird man fragen, eine Anklage, mit der ein Untergebener seinen Vorgesetzten des entehrendsten Verbrechens bezichtigt, das man einem Astronomen vorwerfen kann? Lediglich darauf, dass das Instrument gar nicht justiert gewesen sei, dass aus Beobachtungen mit einem nicht justierten Instrument keine richtigen Positionen abgeleitet werden könnten und dass die von \textsc{Pasquich} bekannt gemachten Positionen, deren Richtigkeit durch die Rechnung von Dr. \textsc{Ursin} sofort bestätigt worden war, also auf unredliche Weise erfunden worden sein müssten.

Astronomen brauchen nur diese einfache Darstellung oder die Anklage selbst einigermaßen aufmerksam zu lesen, um zu erkennen, dass sie jeder Grundlage entbehrt. Jeder Astronom weiß, dass aus Beobachtungen mit einem nicht justierten Instrument ebenso zuverlässige Positionen abgeleitet werden können wie aus Beobachtungen mit einem vollkommen justierten. Man bestimmt durch geeignete Beobachtungen, wie stark das Instrument vom vollkommen justierten Zustand abweicht, und berücksichtigt die daraus folgenden Korrekturen bei allen anderen Beobachtungen. Die Rechnung ist stets die genaueste Art der Korrektur. Ob die \SourceLeaf{640} Korrekturen einige Sekunden oder einige Minuten betragen, ist für die Genauigkeit der Ergebnisse gleichgültig. Im Allgemeinen zieht man es aus Bequemlichkeit vor, es nur mit kleinen Korrekturen zu tun, und nicht wegen der Genauigkeit. Bei Abweichungen, die sich immer gleich stark auswirken, ist selbst das so gut wie belanglos\HistoricalNote{35}.

Die Behauptung des Anklägers, man könne aus Beobachtungen mit einem nicht justierten Instrument keine richtigen Positionen ableiten, läuft demnach nur auf ein Eingeständnis hinaus, das keines Kommentars bedarf. Seinem Vorgesetzten, der seit Langem als Mathematiker einen guten Ruf genießt, konnte natürlich eine Korrekturrechnung nicht schwerfallen, die ja schon einem einigermaßen geübten Anfänger möglich ist.

Wenn man die Anklage nur oberflächlich liest, könnte man vielleicht glauben, dass das Instrument sehr weit vom vollkommen justierten Zustand entfernt gewesen sei. Doch

\emph{Erstens} folgt dies nicht aus den angeblichen Beweisen. Es wird berichtet, dass \textsc{Pasquich} einmal in der Dämmerung den Kometen mit dem Äquatoreal nicht finden konnte, als der Ankläger ihn schon im Kometensucher sah. Das beweist gar nichts. Der Komet konnte tatsächlich im Gesichtsfeld sein und doch gerade wegen der Dämmerung bei der starken Vergrößerung noch nicht erkennbar sein, als ein lichtstarker Kometensucher ihn bei schwächerer Vergrößerung schon zeigte. Ebenso beweisen die Rechnungen des Anklägers zu den Beobachtungen für sich genommen noch gar nichts für eine mangelhafte Justierung. Tatsächlich hätte er mit \emph{solchen} Rechnungen eine Abweichung finden müssen, selbst wenn gar keine vorhanden gewesen wäre. Er vernachlässigt nämlich die Refraktion ganz und macht sich auf seine Art über \textsc{Pasquich}s Versicherung lustig, er habe sie bei der Reduktion der Beobachtungen berücksichtigt. Nach Behauptung des Anklägers könne die Refraktion im Maximum weder bei der Differenz der Rektaszensionen noch bei der der Deklinationen zwei Sekunden erreichen. Wusste der Ankläger auch diese leichte Rechnung nicht auszuführen? Die Differenz beträgt am 27. Februar bei beiden über eine Minute.

\emph{Zweitens} aber lässt sich aus den angeführten Beobachtungen tatsächlich hinreichend deutlich erkennen, dass die Abweichung des Instruments keineswegs so enorm groß war.

Die wenigen Beobachtungen von $\gamma$ Pegasi, die der Ankläger uns zur Kenntnis gebracht hat, reichen zwar für eine genaue und vollständige Bestimmung der Korrekturelemente des Instruments nicht aus; sie genügen aber, um zu beweisen, dass die Abweichungen nicht so groß sind, dass sie das Auffinden von Sternen erschweren; sie genügen ferner, um die Kometenbeobachtungen selbst sehr genau zu reduzieren. Umso lieber teile ich die Ergebnisse meiner Berechnung hierzu mit, da daraus mit aller nur wünschenswerten Deutlichkeit hervorgeht, dass die Beschuldigung mehr als grundlos, dass sie falsch ist.

Aus der Auswertung aller 5 Beobachtungen von $\gamma$ Pegasi erhielt ich
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\end{center}

Ob und um wie viel die optische Achse von der Parallelität zum Deklinationskreis und dieser von der Rechtwinkligkeit zum Äquatorkreis abweicht, lässt sich aus den Beobachtungen eines einzigen Sterns nicht \SourceLeaf{641} bestimmen; auf die Reduktion der Kometenpositionen kann dies aber bei dem geringen Unterschied zwischen den Deklinationen keinen merklichen Einfluss haben.

Die 5 Beobachtungen von $\gamma$ Pegasi werden mit diesen Elementen folgendermaßen
dargestellt:

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

Wendet man dieselben Elemente zur Reduktion der Kometenbeobachtungen an, so erhält
man

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\emph{Für den Stundenwinkel}
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\emph{Für die Deklination}
\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
%
\end{center}

Für jeden, dem astronomische Berechnungen nicht fremd sind, müssen diese
Abweichungen der klarste Beweis sein, dass \textsc{Pasquich}s Positionen
wirklich durch ordnungsgemäße Reduktionsrechnung aus den Beobachtungen
abgeleitet waren. Freilich enthält, wie vorhin gezeigt, die ganze Anklage
keinerlei Grund, dies zu bezweifeln. Freilich gibt es auch ganz abgesehen
von dieser Anklage keinerlei Grund zu einem solchen Zweifel, der schon
allein deshalb unsinnig wäre, weil es viel weniger Arbeit kostet, die
wirklichen Beobachtungen zu reduzieren, als die Kometenorte aus Elementen
zu berechnen. Doch diesmal liefert die Beobachtung selbst tatsächlich den
offenkundigsten Beweis für den echten Ursprung der von \textsc{Pasquich}
bekannt gemachten Kometenpositionen. Für die meisten Leser wird schon die
Geringfügigkeit der oben gefundenen Abweichungen ein solcher Beweis sein.
Ein viel \SourceLeaf{642}\enlargethispage{1pt} stärkerer liegt aber noch in ihrem \emph{regelmäßigen Verlauf}.
Unsere Reduktionselemente können sich erheblich von den wahren unterscheiden.
Das muss einen gewissen, wenn auch stets nur geringen Einfluss auf die
Kometenpositionen haben. Vergleicht man die Ergebnisse der Rechnung nach
zwei verschiedenen Systemen von Reduktionselementen, die auf ein und dieselbe
Reihe von Beobachtungen angewandt werden, so zeigen sich kleine Unterschiede,
die aber notwendigerweise einem regelmäßigen Verlauf folgen. Vergliche man
hingegen Positionen, die aus Elementen berechnet wären, mit solchen, die aus
wirklichen Beobachtungen abgeleitet sind, so müssten sich Unterschiede
ergeben, an denen im Absoluten die Fehler der Elemente und im Relativen die
unregelmäßigen Beobachtungsfehler (zusammen mit etwa absichtlich und willkürlich
vorgenommenen kleinen Änderungen, falls man solche annehmen wollte) deutlich
zu erkennen wären. Es wäre mehr als ein Wunder, wenn jemand, der so unvernünftig
wäre, Positionen nach Elementen zu erfinden, obwohl er gute, leicht zu
reduzierende Beobachtungen vor sich hat, bei einem so törichten Betrug eine
solche Fünferkombination aus der Lostrommel zöge, dass er haargenau dasselbe
träfe, was ihm die Reduktion seiner Beobachtungen ergeben hätte. Wie regelmäßig
die oben genannten Unterschiede verlaufen, sieht man übrigens am besten, wenn
man die Reduktionselemente nicht aus den Beobachtungen von $\gamma$ Pegasi,
sondern aus denen des Kometen selbst ableitet, indem man sie mit den bekannt
gemachten Positionen vergleicht, und zwar nur aus zwei Beobachtungen des
Kometen, um dann zu sehen, wie die dritte damit übereinstimmt. Auf diese
Weise findet man\HistoricalNote{36}:

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l r@{}}
Abstand des Pols des Instruments vom wahren Himmelspol & $2^{\prime}\;32^{\prime\prime}41$\\
Stundenwinkel des ersteren . . . . . . . . . . & $170^{\circ}\;25\;17^{\prime\prime}$\\
Korrektur des Index für den Stundenwinkel . . . & $-3\;23.47$\\
Korrektur des Index für die Deklination . . . . . & $-1\;34.38$
\end{tabular}\end{center}

Die auf ähnliche Weise wie oben durchgeführte Reduktion der Beobachtungen
des Kometen ergibt hiernach

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{r | r r | r | r r | r}
 & \multicolumn{2}{c|}{Stundenwinkel} & nach \textsc{Pasquich} & \multicolumn{2}{c|}{Deklination} & nach \textsc{Pasquich} \\
\hline
Febr. 22 & $74^{\circ}\,44^{\prime}$ & $8^{\prime\prime}99$ & $74^{\circ}\,44^{\prime}\,9^{\prime\prime}$ & $14^{\circ}\,38^{\prime}$ & $9^{\prime\prime}82$ & $14^{\circ}\,38^{\prime}\,10^{\prime\prime}$ \\
26 & $81$ & $6\ \ 32.98$ & $81\ \ 6\ \ 33$ & $14$ & $23\ \ 13.36$ & $14\ \ 23\ \ 13$ \\
27 & $85$ & $10\ \ 10.03$ & $85\ \ 10\ \ 10$ & $14$ & $18\ \ 44.81$ & $14\ \ 18\ \ 45$ \\
\end{tabular}\end{center}

also tatsächlich \emph{vollkommene} Übereinstimmung, da \textsc{Pasquich}
keine Bruchteile von Sekunden angesetzt hat.

Dieses System von Reduktionselementen gibt die Beobachtungen von $\gamma$ Pegasi
hinreichend genau wieder, wenn auch nicht ganz so genau wie das obige.
Die Unterschiede betragen

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{r | r | r}
 & \shortstack{im Stunden-\\winkel} & \shortstack{in der\\Deklination} \\
\hline
Febr. 20 & $+3^{\prime\prime}51$ & $-0^{\prime\prime}39$ \\
22 & $+12.47$ & $-10.32$ \\
22 & $+4.08$ & $-9.82$ \\
27 & $+10.81$ & $-11.42$ \\
27 & $-6.80$ & $-5.10$ \\
\end{tabular}\end{center}

Die von \textsc{Pasquich} tatsächlich angewandten Reduktionselemente kennen
wir nicht. Sie können sich erheblich von den eben angeführten unterscheiden,
da es zu unsicher ist, aus den Korrekturen auf \SourceLeaf{643} die ihnen
zugrunde liegenden Elemente zurückzuschließen, zumal wir die Korrekturen
für das Instrument aus den bekannt gemachten Daten nicht getrennt von der
Refraktion ermitteln können und \textsc{Pasquich} die Refraktionen vermutlich
nach anderen Tafeln und vielleicht nach anderen Methoden berechnet hat. Auch
gehört die Frage, ob die von \textsc{Pasquich} angewandten Reduktionselemente
die genauestmöglichen waren, gar nicht zur Sache. Oder vielmehr, schon diese
Frage bloß aufzuwerfen, heißt, \textsc{Pasquich} von dem gegen ihn erhobenen
Vorwurf freizusprechen. Ich erkläre jedoch gern, dass ich keinerlei Grund sehe,
daran zu zweifeln, dass \textsc{Pasquich} seine Reduktionselemente wohlüberlegt
aus wahrscheinlich viel zahlreicheren und vielleicht ganz anderen Beobachtungen
abgeleitet hat, da aus der obigen Berechnung selbst vollkommen klar hervorgeht,
dass \textsc{Pasquich} seine Beobachtungen tatsächlich als absolute und nicht
als Differenzialbeobachtungen reduziert hat.

Ich habe die Sache bisher bloß in wissenschaftlicher Hinsicht betrachtet.
Wie könnte man es aber unterlassen, sie auch unter dem Gesichtspunkt der Ehre
und Redlichkeit zu betrachten und die gerechte Empörung, die der edle
\textsc{Olbers} so treffend ausgesprochen hat, ganz zu teilen!

\noindent Göttingen 1824 März 3. \hfill C.\,F.\ \textsc{Gauss}.

[Handschriftliche Bemerkung: \textsc{Daniel Kmeth}, geb. in Bries (Brezno Bamja) in Ungarn 1783 Jan. 15, starb in Kaschau 1825 Juni 20.]
%

%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1826}{de-connaissance1826}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-643-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 80. Seiten 793..796. 17. Mai 1824.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs pour l'an \textup{1826}. Publiée par le bureau des longitudes.} Paris 1823. Bei Bachelier. Die stehenden Artikel 216 Seiten, die Zusätze 110 Seiten. Großoktav.

Zie Zusätze zu diesem Jahrgang bestehen aus den folgenden Artikeln. Übersicht der astronomischen Beobachtungen, die \textsc{Gambart} d.\,J. in den Jahren 1820..1822 an der Sternwarte von Marseille angestellt hat. Die Sternwarte von Marseille war bisher mit wenigen und mittelmäßigen Instrumenten ausgestattet, und Herr \textsc{Gambart} hat sich daher mit Recht auf Beobachtungen beschränkt, die diesem Umstand angemessen sind. Der fast immer klare Himmel von Marseille lädt besonders zur Suche nach neuen Kometen ein. Das Glück, das früher den dadurch berühmt gewordenen \textsc{Pons} so sehr begünstigt hat, scheint auch \textsc{Gambart} treu zu bleiben. Von den drei Kometen des Jahres 1822 hat er einen als Erster und einen weiteren zumindest ohne Kenntnis der früheren Entdeckung in Marlia selbst entdeckt. \textsc{Gambart}s wertvolle Beobachtungen dieser beiden Kometen sind hier so ausführlich abgedruckt, wie man es sich nur wünschen kann. Auch am zweiten Kometen des Jahres 1822 hat \textsc{Gambart} zwei Beobachtungen gemacht, die umso wertvoller sind, als diesen Kometen außer ihm nur \textsc{Caturegli} in Bologna beobachtet hat. Die übrigen Beobachtungen betreffen Verfinsterungen von Jupiterstrabanten, Sternbedeckungen und die Mondfinsternis vom 2. August 1822. --- Über die Verteilung der Wärme in einem homogenen Ring, der überall gleich dick ist und sich in einem Raum befindet, in dem an verschiedenen Punkten unterschiedliche Temperaturen herrschen [von \textsc{Poisson}]. Wegen seiner feinen mathematischen Behandlung interessiert dieser schöne Aufsatz hauptsächlich den Geometer. Er ist aber auch für die praktische Astronomie von Interesse, da sich Kreisinstrumente bei Beobachtungen nicht selten unter Umständen befinden, wie sie hier zugrunde gelegt \SourceLeaf{644} sind, und es wünschenswert ist, eine genaue Vorstellung von der daraus entstehenden Verformung der Instrumente zu gewinnen. --- Über die Geschwindigkeit des Schalls [von \textsc{Poisson}]. Eine ebenso gründliche wie klare Darstellung der Theorie dieses Gegenstands, die zuerst von \textsc{Laplace} vollendet wurde. Verwendet man das Verhältnis der spezifischen Wärme der Luft bei konstantem Druck zu ihrer spezifischen Wärme bei konstantem Volumen, wie es sich aus dem interessanten Versuch von \textsc{Clement} und \textsc{Delorme} ergibt, so gelangt man zu einer beinahe vollkommenen Übereinstimmung zwischen der Theorie der Schallgeschwindigkeit und den empirischen Ergebnissen. --- Beobachtungen des ersten und dritten Kometen des Jahres 1822 an der Pariser Sternwarte. Den letzteren hatte Herr \textsc{Bouvard} selbst entdeckt, wenn auch einige Tage später als \textsc{Pons} und \textsc{Gambart}. --- Ergebnisse aus Beobachtungen mit unveränderlichen Pendeln, berechnet von Herrn \textsc{Mathieu}. Der Schiffsleutnant \textsc{Duperrey}, der in den Jahren 1822 und 1823 mit der Korvette Lacoquille eine Reise um die Welt machte, führte zwei unveränderliche Pendel mit sich. Ihre Schwingungen wurden vor der Abreise in Paris und von Herrn \textsc{Duperrey} bei einer Landung auf den Malouinen beobachtet. Da deren südliche Breite nur um $2^{\circ}\,41^{\prime}$ größer ist als die nördliche Breite von Paris, lässt sich aus diesen Versuchen, die im Übrigen mit großer Sorgfalt erörtert wurden, eigentlich nur folgern, dass sie mit einer Abplattung von $\frac{1}{308}$ vereinbar sind. Wichtiger sind die hier ebenfalls berechneten Versuche mit einem unveränderlichen Pendel, die \textsc{Brisbane} und \textsc{Rümker} zuerst in London und danach in Paramatta auf Neuholland angestellt haben und aus denen hier eine Abplattung von $\frac{1}{206}$ berechnet wird. --- Über die Wirkung des Mondes auf die Atmosphäre, von Herrn \textsc{de Laplace}. Seit 1815 wird die Barometerhöhe an der Pariser Sternwarte täglich viermal beobachtet, nämlich vormittags um 9 Uhr, mittags, nachmittags um 3 Uhr und abends um 9 Uhr. Die tägliche Schwankung des Barometerstands hebt sich so deutlich von den zufälligen Schwankungen ab, dass die Differenz zwischen dem Stand vormittags um 9 Uhr und dem Stand nachmittags um 3 Uhr im Mittel jedes einzelnen Monats während sechsjähriger Beobachtungen kein einziges Mal ihr Vorzeichen geändert hat (im Mittel beträgt die Differenz 0.801 Millimeter, wobei der Vormittagsstand höher liegt). Das gab Anlass zu dem Versuch, aus einer geeigneten Auswahl dieser Beobachtungen auch den Einfluss des Mondes auf den Barometerstand zu ermitteln. Zu diesem Zweck wurden die Beobachtungen in der Nähe der Syzygien mit denen in der Nähe der Quadraturen verglichen. Der Vergleich ergab eine kleine periodische Ungleichheit mit einer Periode von einem halben Mondtag. Ihr Maximum beträgt nur 0.0272 Millimeter und tritt am Tag der Syzygien um $3^{\rm u}18^{\rm m}36^{\rm s}$ ein. Da sich in den numerischen Teil dieser Untersuchung einige Ungenauigkeiten eingeschlichen zu haben scheinen, sah sich der Rezensent dadurch und durch das Interesse des Gegenstands veranlasst, die Rechnungen teils genauer, teils nach anderen Methoden zu wiederholen. Das Ergebnis ist jedoch fast dasselbe wie das von \textsc{Laplace}. Der Rezensent findet für das Maximum 0.0269 Millimeter, für dessen Zeitpunkt $3^{\rm u}11^{\rm m}49^{\rm s}$ und für den bei der ersten Bestimmung zu befürchtenden mittleren Fehler 0.0264 Millimeter. --- Den Abschluss dieses Jahrgangs bildet ein kurzer Aufsatz von Herrn \textsc{Puissant} über die Berechnung der mit einem Repetitionstheodoliten gemessenen Azimute. Das hier vorgeschlagene Verfahren ist bereits bekannt und stimmt im Wesentlichen völlig mit dem Verfahren überein, das Herr \textsc{Soldner} in den Denkschriften der Münchner Akademie für 1813 abgehandelt hat und zu dem man auch unsere Blätter, Jahrgang 1815, S.\ 449 ff.\ [S.\ 587 d.\,B.], nachschlagen kann.
%

%
\pdfbookmark[1]{Gauß über Damoiseaus Mondtafeln}{de-damoiseau1824}
\clearpage
\fancyhead[L]{\small TABLES DE LA LUNE.}
\SourceLeaf{645}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 23. Seiten 225..227. 7. Februar 1825.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Tables de la lune, formées par la seule théorie de l'attraction, et suivant la division de la circonférence en \textup{400} degrés. Par le Baron \textup{\textsc{de Damoiseau}}, Lieutenant Colonel etc.} Paris 1824. Bei Bachelier 90 Seiten in 4.

So vollkommen die Mondtafeln durch die Arbeiten von \textsc{Tobias Mayer}, \textsc{Bürg} und \textsc{Burckhardt} auch geworden sind, so blieb ihr empirischer Ursprung doch gewissermaßen ein Vorwurf für die theoretische Astronomie. Die Genauigkeit, mit der man die Ungleichheiten der Mondbewegung bisher aus dem Prinzip der allgemeinen Schwere ableiten konnte, blieb noch deutlich hinter der Genauigkeit zurück, die man auf empirischem Weg erreicht hatte. Hier war noch ein ehrenvoller Kranz zu erringen, indem man sehr verwickelte analytische Rechnungen geschickt anging und sie sorgfältig und unermüdlich durchführte. Die Pariser Akademie ermunterte dazu, indem sie diese Rechnungen zum Gegenstand einer Preisaufgabe machte. Dadurch veranlasste sie die erfolgreichen Arbeiten von \textsc{Damoiseau}, \textsc{Carlini} und \textsc{Plana}. Hoffentlich werden wir bald die theoretischen Untersuchungen dieser verdienten Astronomen erhalten. Zunächst liegen uns hier die Tafeln vor, die auf den Entwicklungen von \textsc{Damoiseau} beruhen und deren Erfolg bereits bezeugen.

Die Einrichtung dieser Tafeln weicht von der bisher gebräuchlichen darin ab, dass sich für die Länge des Mondes in der Ekliptik und für die Horizontalparallaxe sämtliche Argumente proportional zur Zeit ändern, während für die Breite die bereits um die Ungleichheiten berichtigte Länge zugrunde liegt. Diese Einrichtung vermindert zwar die Konvergenz beträchtlich und erfordert eine größere Zahl von Gleichungen (für die Länge sind sie in 46 Tafeln untergebracht, mit dem Beitrag zweier Tafeln für die Störungen durch Venus und Jupiter). Der völlig gleichförmige Ablauf aller Rechnungen gleicht dies nun wohl weitgehend aus, obwohl es bei der Benutzung immer noch etwas unbequem ist, dass viele kleine Gleichungen in Tafeln mit doppelten Eingängen zusammengefasst sind. Hätte man Tafeln mit doppelten Eingängen ganz vermeiden wollen, so wäre die Gesamtzahl der Tafeln für die Länge auf 67 gestiegen. Die Übernahme der von \textsc{Carlini} in seinen Sonnentafeln gewählten Einrichtungen, die tägliche Änderung der gleichförmig wachsenden Argumente als deren Einheit anzusetzen, würde den Gebrauch der Tafeln wohl sehr erleichtern.

Um die mit der Mondtheorie von \textsc{Damoiseau} erreichte Genauigkeit beurteilen und mit der Genauigkeit der früheren Tafeln vergleichen zu können, ist am Schluss des Werks ein Vergleich von 50 Beobachtungen, die während eines anderthalbjährigen Zeitraums 1802 und 1803 an der Sternwarte in Greenwich angestellt wurden, mit den Tafeln von \textsc{Bürg}, \textsc{Burckhardt} und \textsc{Damoiseau} beigefügt. Schon ein Blick zeigt, dass die letzten Tafeln die Beobachtungen nicht schlechter darstellen als die früheren. Um jedoch ein bestimmteres Urteil fällen zu können, hat sich der Rezensent die Mühe gemacht, daraus den sogenannten mittleren Fehler abzuleiten, der sich
\begin{center}
\begin{tabular}{l|c|c}
bei den Tafeln von & in der Länge & in der Breite \\
\hline
Bürg & $5^{\prime\prime}80$ & $9^{\prime\prime}18$ \\
Burckhardt & $5.37$ & $7.82$ \\
Damoiseau & $5.23$ & $7.12$ \\
\end{tabular}
\end{center}
\noindent ergeben hat. Soweit sich also aus dieser verhältnismäßig noch kleinen Zahl von Vergleichen schließen lässt, hat die Theorie den Empirismus nun tatsächlich überholt.
Ein nicht ganz \SourceLeaf{646} unbeträchtlicher Teil der Abweichungen mag übrigens wohl den Beobachtungen selbst zuzuschreiben sein.
Nachdem die Bahn aber einmal so weit gebrochen ist, scheint die Hoffnung begründet, dass die Vollkommenheit der Tafeln durch unermüdliches Fortschreiten auf demselben Weg immer weiter zunehmen wird und die Mondbewegung fast mit derselben Schärfe dargestellt werden wird, zu der die verfeinerte Beobachtungskunst fähig ist.
%

%
\pdfbookmark[1]{Gauß über die Pariser Sternwartenbeobachtungen}{de-parisobservations1825}
\clearpage
\fancyhead[L]{\small OBSERVATIONS ASTRONOMIQUES.}
\hypertarget{native-646-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 129. Seiten 1281..1284. 14. August 1826.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Observations astronomiques faites à l'observatoire royal de Paris, publiées par le bureau des longitudes.} Paris 1825. Bei Bachelier. 402 Seiten im Folioformat.

Die Beobachtungen, die an der Pariser Sternwarte in den Jahren 1800..1809 angestellt wurden, sind in den Bänden der Connaissance des tems für 1808..1812 und 1823..1825 veröffentlicht worden. Die späteren sollen nach einem Beschluss des Bureau des longitudes gesondert gedruckt werden. Der vorliegende erste Band enthält, mit Ausnahme der Beobachtungen am Repetitionskreis von \textsc{Reichenbach} mit drei Fuß Durchmesser, diejenigen, die in den Jahren 1810..1819 von vier Beobachtern, den Herren \textsc{Bouvard}, \textsc{Arago}, \textsc{Mathieu} und \textsc{Nicollet}, angestellt wurden. Die für die Beobachtungen verwendeten Instrumente werden in der Einleitung beschrieben. Das von \textsc{Ramsden} begonnene und von \textsc{Berge} vollendete Mittagsfernrohr wurde im August 1803 aufgestellt. Es hat $7\frac{1}{2}$ Fuß Brennweite und 4 Zoll Öffnung. Die Achse ist 4 Fuß lang, die Vergrößerung nicht ganz hundertfach. Seitlich verschiebbares Okular und Beleuchtung durch die Achse, wie es jetzt allgemein üblich ist. Zur Justierung des Mittagsfernrohrs wurden zwei Meridianzeichen errichtet, das nördliche in 1364 Metern Entfernung auf dem Palais du Luxembourg, das südliche in 1840 Metern Entfernung an einer Pyramide in der Ebene von Montrouge. Als Zielpunkte dienen kreisrunde Löcher von $2\frac{1}{4}$ Zoll Durchmesser in waagerecht verschiebbaren Metallplatten. Das nördliche hebt sich gegen eine dahinter aufgestellte weiß gestrichene Eisenblechplatte ab, das südliche gegen den Himmel. Die scheinbaren Durchmesser betragen $9^{\prime\prime}07$ und $7^{\prime\prime}1$. Es gibt fünf senkrechte Fäden. Ihre Abstände gelten als genau gleich und werden von Sternen am Äquator in $17^{\rm s}36$ durchlaufen. Aus welchem Material die Fäden bestehen, wird nicht erwähnt. Die Beobachtungen an diesem Instrument nehmen mehr als die Hälfte des Bandes ein. Sie betreffen die Sonne, den Mond, die meisten Planeten und die Fixsterne von \textsc{Maskelyne}, selten andere Objekte. Von den Kometen von 1811 und 1819 sind einige untere Kulminationen verzeichnet. Was die Beobachtungen selbst betrifft, so genügen sie den Anforderungen, die die neuere Astronomie an selbstständige Beobachtungen mit Instrumenten von so außergewöhnlichen Abmessungen stellt, nicht ganz. Sie bieten keine ausreichenden Mittel, um zu untersuchen, mit welcher Genauigkeit die Meridianzeichen in der Meridianebene liegen. Bei der geringen Entfernung dieser Zeichen und der großen Brennweite des Fernrohrs müssen sie gegenüber den Fäden eine große Parallaxe zeigen und undeutlich erscheinen. Dazu kommt, dass sie insgesamt nicht oft zur Prüfung herangezogen wurden, etwa im Jahr 1810 zum ersten Mal am 11. Mai, nachdem in den früheren Monaten häufig vermerkt worden war, dass sie wegen des Nebels nicht zu sehen waren. Wenn die ungünstige Lage die Verwendung der Meridianzeichen so selten zuließ, wären häufige Beobachtungen von Zirkumpolarsternen doppelt notwendig gewesen. Doch schon der Polarstern wurde nur selten beobachtet und aufeinanderfolgende Kulminationen \SourceLeaf{647}oberhalb und unterhalb des Pols noch seltener. Zwar wurde oft geprüft, ob die Achse waagerecht liegt. Es fehlt jedoch gänzlich an Mitteln, um zu prüfen, ob die beiden Zapfen gleich dick sind, was man selbst bei Instrumenten der besten Instrumentenbauer nicht voraussetzen darf. Auch wurde nur selten geprüft, ob die optische Achse senkrecht zur Drehachse steht. In dieses Beobachtungstagebuch des Mittagsfernrohrs sind zahlreiche Beobachtungen von Sternbedeckungen eingefügt. Umso bedauerlicher ist es, dass die genannten Umstände bei der Bestimmung der absoluten Zeit stets eine geringe Unsicherheit zurücklassen, da die Astronomen gewohnt sind, die Angabe der geografischen Länge immer auf die Pariser Sternwarte zu beziehen.

\begingroup\rightskip=0pt plus 1em Der zweite Abschnitt des Werks besteht aus den Beobachtungen am $7\frac{1}{2}$ Fuß großen Mauerquadranten von \textsc{Bird}. Das Fernrohr ist ebenfalls $7\frac{1}{2}$ Fuß lang, hat $2\frac{1}{4}$ Zoll Öffnung und vergrößert 70..80-fach. Die beobachteten Objekte sind dieselben wie am Mittagsfernrohr. Man hat versucht, den Kollimationsfehler für eine Anzahl von Punkten aus zahlreichen Beobachtungen von Fixsternen zu bestimmen, wobei man für deren Deklinationen den Mittelwert aus den Angaben mehrerer Astronomen zugrunde legte. Es erübrigt sich, den Rang anzudeuten, den die Beobachtungen mit diesem Instrument beim gegenwärtigen Stand der praktischen Astronomie haben. Dieser Quadrant dient für die südliche Hälfte des Meridians. An der Nordseite ist ein zweiter, fünf Fuß großer Quadrant von \textsc{Sisson} aufgehängt, derselbe, den einst \textsc{Lalande} in Berlin benutzte. Der vorliegende Band enthält jedoch keine Beobachtungen mit diesem Instrument. --- Seit 1823 ist ein Mauerkreis von \textsc{Fortin} in Gebrauch, dessen Beschreibung wir im nächsten Band erwarten dürfen.\par\endgroup

Der dritte Abschnitt enthält die Beobachtungen mit der parallaktischen Maschine von \textsc{Bellet}, die in einem abgetrennten Teil der Sternwarte aufgestellt ist. Die Durchmesser ihrer beiden Kreise betragen 13 Zoll. Das Fernrohr ist drei Fuß lang, hat beinahe $2\frac{1}{2}$ Zoll Brennweite und vergrößert 40..50-fach. Die Beobachtungen betreffen teils die im Zeitraum von 1810..1819 erschienenen Kometen, teils den Mondfleck Manilius, der zur Untersuchung der Libration des Mondes beobachtet wurde. Die sehr wertvollen Ergebnisse dieser Untersuchung wurden bekanntlich schon vor mehreren Jahren in der Connaissance des tems veröffentlicht. Dieses Instrument wurde 1823 an die Sternwarte in Marseille abgegeben und durch ein großes Äquatoreal von \textsc{Gambey} ersetzt, dessen Beschreibung im nächsten Band folgen soll.
%

%
\pdfbookmark[1]{Gauß über Herschels und Souths Doppelsternbeobachtungen}{de-herschelsouth1826}
\clearpage
\fancyhead[L]{\small HERSCHEL AND SOUTH. OBSERVATIONS OF DOUBLE STARS.}
\hypertarget{native-647-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 201. Seiten 2001..2004. 18. Dezember 1826.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Observations of the apparent distances and positions of \textup{380} double and triple stars made in the years \textup{1821}, \textup{1822} and \textup{1823}, and compared with those of other astronomers.} London 1825. By \textsc{J. F. W. Herschel} and \textsc{James South}. 412 Seiten in 4., nebst 4 Kupfertafeln.

\emph{Observations of the apparent distances and positions of \textup{458} double and triple stars made in the years \textup{1823}, \textup{1824} and \textup{1825}.} Ebenda 1826. By \textsc{James South}. 391 und XVIII Seiten in 4.

\begingroup\baselineskip=12.5pt\relax
Die Geschichte der Astronomie zeigt uns oft, dass wichtige unerwartete Aufschlüsse aus Beobachtungen gewonnen wurden, die lange zuvor mit mühevollem Fleiß angestellt und aufgezeichnet worden waren, ohne einen solchen Erfolg zu ahnen. Die Doppelsterne sind ein bemerkenswertes Beispiel dafür. Vor \textsc{Herschel} kannte man zwar schon eine, wenn auch vergleichsweise kleine, Anzahl von Doppelsternen, schenkte ihnen jedoch keine besondere Aufmerksamkeit. Man ging von der \SourceLeaf{648}Meinung aus, dass das Phänomen eines Doppelsterns nur das Spiel eines Zufalls sei, der zwei Fixsterne von unserem Sonnensystem aus gesehen beinahe in dieselbe Richtung gestellt habe, wobei ihre wirklichen Entfernungen im Allgemeinen sehr ungleich sein könnten. \textsc{Herschel} machte als Erster auf die Vorteile aufmerksam, die die fortgesetzte Beobachtung eines Doppelsterns für die Bestimmung der jährlichen Parallaxe bieten könnte, eine Methode, deren Brauchbarkeit offenbar ganz von jener Voraussetzung abhängt. \textsc{Herschel} zeichnete bei seiner Durchmusterung des Sternenhimmels alle Doppelsterne auf, die ihm begegneten, beobachtete ihre gegenseitigen Stellungen mit großer Genauigkeit und stellte so ein Verzeichnis von mehr als 700 Doppel- und Mehrfachsternen zusammen. Darunter sind freilich viele, denen man wegen der beträchtlichen Entfernung der einzelnen Sterne voneinander nur im weiteren Sinne den Namen Doppelsterne geben kann, obwohl es in der Natur der Sache liegt, dass sich hinsichtlich dieser Entfernung keine scharfen Grenzen ziehen lassen.

Zwanzig Jahre später unterzog \textsc{Herschel} die Doppelsterne einer erneuten Prüfung. Bei vielen von ihnen bemerkte er in der gegenseitigen Stellung der einzelnen Sterne solche Veränderungen, dass er zu der Überzeugung gelangte, die frühere Auffassung einer zufälligen Bildung der Doppelsterne sei nicht allgemein haltbar und wenigstens viele von ihnen könnten \emph{wirklich} nahe beieinanderstehende Sternpaare sein, die sich nach bestimmten, in den Naturkräften begründeten Gesetzen umeinander bewegen.

Diese höchst wichtige Folgerung gewann durch die sehr große Anzahl von Doppelsternen, die am Himmel beobachtet werden, erheblich an Wahrscheinlichkeit. Man kann aber getrost behaupten, dass es all dessen eigentlich kaum bedurft hätte, um die Schwäche der früheren Voraussetzung offenzulegen. Wenn wir in der Tat etwa nur den einen Doppelstern Castor betrachten, der aus zwei Sternen besteht, die sich in ihrer Helligkeit nicht sehr unterscheiden, beide ungefähr der dritten Größe angehören und etwa fünf Bogensekunden voneinander abstehen, dann finden wir die Wahrscheinlichkeit der Bildung eines solchen Doppelsterns unter der Voraussetzung einer ganz zufälligen Verteilung sämtlicher Fixsterne bis zur dritten Größe auf der Himmelskugel so außerordentlich klein, dass wir es im gewöhnlichen Leben bei ähnlichen Ereignissen für ungereimt halten, an einer \emph{nicht} zufälligen Entstehung zu zweifeln. Unmöglich ist es freilich nicht, dass unter der großen Menge der Doppelsterne einige von zufälliger Entstehung sein mögen. Doch muss man annehmen, dass die meisten Doppelsterne mit geringerem Abstand ihrer Einzelsterne tatsächlich zusammengehörige Systeme bilden, deren gegenseitige Bewegungen ein neues Feld interessanter Beobachtungen eröffnet haben. Diese Bewegungen sind aber so langsam, dass bei den meisten selbst in einem Menschenalter die Verschiebung nur gering ist. Doch haben sich auch einige Doppelsterne gefunden, bei denen sie verhältnismäßig schon in sehr kurzen Zeiträumen sichtbar wird. Auf jeden Fall ist klar, dass es von großer Wichtigkeit ist, die Doppelsterne von Zeit zu Zeit erneut zu untersuchen, um den künftigen Jahrhunderten das Material für eine sehr viel umfassendere Kenntnis des Weltgebäudes bereitzustellen.

Dies haben nun die Herren \textsc{Herschel} d. J., Sohn des berühmten Beobachters, und \textsc{South} in den vorliegenden Werken auf musterhafte Weise getan. Das erste Werk enthält die Beobachtungen, die diese beiden Astronomen gemeinsam mit einem fünffüßigen und einem siebenfüßigen Äquatoreal angestellt haben. Das zweite enthält diejenigen, die der letztere Astronom allein gemacht hat, teils mit beiden Instrumenten in England, teils mit dem siebenfüßigen Äquatoreal in Frankreich an einer vorübergehend in Passy errichteten Sternwarte. Wir haben hier also einen reichen Schatz an Beobachtungen über 838 Doppelsterne aus den Jahren 1821..1825 und zugleich ihre Zusammenstellung mit den früheren Beobachtungen des älteren \textsc{Herschel}, die zum Teil aus dem handschriftlichen Nachlass berichtigt und ergänzt wurden, sowie mit den nicht minder wertvollen Beobachtungen von \textsc{Struve}. Bei den meisten Doppelsternen sind die bisher beobachteten Veränderungen in den Stellungen zwar nur klein, wenn auch \SourceLeaf{649}eindeutig. Die Umlaufzeit einer Sonne um die andere wird im Allgemeinen nach Jahrhunderten gemessen. Indessen finden sich bei manchen schon so bedeutende Änderungen, dass wir dadurch eine ungefähre Vorstellung von der Länge der Periode erhalten. Beim bemerkenswerten Stern 61 Schwan zum Beispiel hat die Veränderung des Richtungswinkels vom Jahr 1753 bis 1825 schon 53 Grad betragen. Bei Castor waren es von 1759 bis zu diesem Jahr 63 Grad, bei $\sigma$ Krone seit 1781 90 Grad, bei $\xi$ im Großen Bären im selben Zeitraum 259 Grad und bei 70 Ophiuchus seit 1779 sogar 302 Grad. Der begrenzte Raum verbietet uns, noch manches andere Bemerkenswerte hervorzuheben. Dazu gehören Sterne, die früher doppelt erschienen und sich gegenwärtig vollkommen decken, dreifache Sterne, die Ein System bilden und sich gegenseitig bewegen, Sterne, die zwölf Bogenminuten voneinander abstehen und doch sehr wahrscheinlich nur Ein System bilden, und dergleichen. [S. Neue Aussicht zur Erweiterung u. s. f. \hyperlink{native-186}{oben S. 181.} \textsc{Schering}.]
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Tobias Mayers Beobachtungen}{de-mayer1826}
\clearpage
\fancyhead[L]{\small TOBIAS MAYER. ASTRONOMISCHE BEOBACHTUNGEN.}
\hypertarget{native-649-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 160. Seiten 1585..1588. 6. Oktober 1827.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Astronomical observations made at Göttingen from \textup{1756} to \textup{1761} by \textup{\textsc{Tobias Mayer}}. In two parts. Published by order of the commissioners of latitude.} London 1826. Die erste Abteilung umfasst 92 Seiten, die zweite 62 Seiten, beide im Folioformat.

Nach siebzig Jahren ist den Beobachtungen des großen Göttinger Astronomen \textsc{Tobias Mayer} noch die Auszeichnung zuteilgeworden, auf Kosten einer ausländischen Behörde gedruckt zu werden, die die großen ihr zur Verfügung stehenden Mittel gern zum Vorteil der Astronomie einsetzt. Die Handschrift der Beobachtungen aus den Jahren 1757..1761 war schon vor langer Zeit in den Besitz des Herrn von \textsc{Zach} gelangt, der sie der englischen Kommission für die Meereslänge mitgeteilt hatte. Die Handschrift der Beobachtungen des ersten Jahres befand sich noch im Archiv der hiesigen königl.\ Sozietät und wurde für den beabsichtigten Abdruck ausgeliehen.

Der bei Weitem größte Teil der Beobachtungen wurde am \textsc{Bird}'schen Mauerquadranten gemacht. \textsc{Mayer} hatte sein Hauptaugenmerk auf die Erstellung des Verzeichnisses der Zodiakalsterne gerichtet, und die Beobachtungen dieser Sterne bilden daher auch den Hauptinhalt des Tagebuchs. Sie beginnen am 8. Februar 1756. Zunächst finden sich bis zum 23. Mai bloß die Durchgangszeiten, und zwar bereits auf den mittleren Faden reduziert. Vom 23. Mai an erscheinen die Beobachtungen dagegen vollständig im Original. Die Beobachtungen des Jahres 1756 füllen die ganze erste Abteilung aus. Der Jahrgang 1757 nimmt in der zweiten Abteilung 35 Seiten ein, darauf folgen 6 Seiten bis in die Mitte des Jahres 1758. Hiermit enden \textsc{Mayers} Beobachtungen am Mauerquadranten eigentlich fast ganz. Am 5. April 1759 übergab er sein Verzeichnis der Zodiakalsterne der Königlichen Sozietät. Aus den ersten Tagen des Mai 1759 Beobachtungen des \textsc{Halley}'schen Kometen an einem parallaktisch aufgestellten Fernrohr. Aus dem Juni und Juli 1760 Beobachtungen am Mauerquadranten von \textsc{Mayers} würdigem Schüler \textsc{Niebuhr}. Schließlich vom 6. Juni 1761 die Beobachtung des Durchgangs der Venus durch die Sonne. Neben den Beobachtungen der Zodiakalsterne finden wir in den ersten Jahren noch sehr viele Beobachtungen der Sonne, mehrere der Venus und des Mondes und einige wenige des Mars, des Jupiters und des Saturns sowie verschiedene Sternbedeckungen.

Aus diesem Inhalt sieht man, dass eine von Grund auf neue Bearbeitung dieser Beobachtungen keine so umfassende Ausbeute liefern könnte, wie sie die gleichzeitigen Beobachtungen von \textsc{Bradley} durch \textsc{Bessels} vortreffliche Bearbeitung ergeben haben. \textsc{Mayer} hatte sich ein begrenztes \SourceLeaf{650}Hauptziel gesetzt, nämlich die Erstellung eines Verzeichnisses der Zodiakalsterne. Dieses hat er selbst auf seine Beobachtungen gegründet. Auch darf man nicht übersehen, dass die Dürftigkeit von \textsc{Mayer}'s Hilfsmitteln große Hindernisse dafür mit sich bringt, die Beobachtungen als absolute Beobachtungen zu reduzieren, und dass uns heute die Kenntnis einiger zusätzlicher Hilfsmittel fehlt, die er noch benutzte. \textsc{Mayer} hatte kein Mittagsfernrohr. Die Reduktion der am Mauerquadranten beobachteten Rektaszensionen setzt die Kenntnis der unregelmäßigen Abweichungen des Instruments vom Meridian voraus. Hierzu benutzte \textsc{Mayer} auch korrespondierende Sonnenhöhen an einem kleinen beweglichen Quadranten, doch sind uns solche Messungen nur von zwei Tagen erhalten. Ähnliche Schwierigkeiten gibt es bei den Zenitdistanzen. \textsc{Mayer} hatte keinen Zenitsektor. Eine zuverlässige Kenntnis des Kollimationsfehlers ließ sich daher nur durch Umhängen erlangen, und dieses Umhängen ist nur einmal geschehen. Alle vor dem Umhängen beobachteten Zenitdistanzen verlieren durch die von \textsc{Mayer} selbst gemachte Bemerkung, dass der Zentralzapfen, wie festgestellt wurde, locker saß, noch an Zuverlässigkeit. Es ließen sich noch mehrere andere Bemerkungen hinzufügen, wofür hier jedoch nicht der Ort ist.

Dagegen können noch oft einzelne Fälle eintreten, in denen es den Astronomen sehr willkommen sein wird, die Originalbeobachtungen nutzen zu können, wenn auch nur als Differenzialbeobachtungen. Bekanntlich hat sich die Handschrift schon einmal als sehr nützlich erwiesen, indem sie eine frühe Beobachtung des Uranus lieferte, den \textsc{Mayer} am 25. Sept. 1756 unwissentlich als Fixstern beobachtete.

In der Einleitung sind außerdem zwei Aufsätze aus den Opera inedita erneut abgedruckt, nämlich \textsc{Mayer}'s Vorlesung Observationes astronomicae quadrante murali habitae und \textsc{Lichtenberg}'s Bemerkungen über das von \textsc{Mayer} benutzte Thermometer. Am Schluss findet sich ein von Hrn.\ Prof.\ \textsc{Bessel} eingereichtes Druckfehlerverzeichnis zu \textsc{Bradley}'s Beobachtungen.
%

%
\pdfbookmark[1]{Gauß über die Connaissance des tems für 1829}{de-connaissance1829}
\clearpage
\fancyhead[L]{\small CONNAISSANCE DES TEMS.}
\hypertarget{native-650-lower}{}
\expandafter\def\csname HistoricalNoteText37\endcsname{Die vorliegende Anzeige wurde im August des vergangenen Jahres geschrieben.}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 6. Seiten 49..56. 10. Januar 1828.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Connaissance des tems, ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an \textup{1829}. Publiée par le bureau des longitudes.} Paris 1826. Bei Bachelier. 382 Seiten. Großoktav.

\begingroup\baselineskip=13pt\relax
Der Aufbau des astronomischen Kalenders ist noch derselbe wie in den früheren Jahrgängen. Das Verzeichnis der geografischen Längen und Breiten, das etwa 2000 Orte enthält, bedarf wohl einer gründlichen Prüfung oder Überarbeitung. Nach einer Bemerkung, die in den letzten Jahrgängen regelmäßig erscheint, hat das Längenbüro eine besondere Kommission damit beauftragt, und wir können ihre Ergebnisse in Kürze erwarten. --- Die \emph{Zusätze} füllen 163 Seiten und enthalten folgende Artikel. Tafel von \textsc{Puissant} zur Abkürzung der Berechnung der mithilfe des Polarsterns beobachteten Polhöhen und Azimute. Die astronomischen Beobachtungen, die an vielen Punkten des trigonometrischen Netzes für die neue Karte von Frankreich angestellt wurden, gaben Anlass zur Berechnung dieser nicht unpraktischen Hilfstafeln. Sie beziehen sich auf keine bestimmte Deklination und ließen sich daher auch auf Beobachtungen anderer Sterne außerhalb des Meridians anwenden, sofern diese nicht zu weit vom Pol entfernt sind. --- Bericht von \textsc{Legendre} und \textsc{Mathieu} an die Königliche Akademie der Wissenschaften über einen Aufsatz von Herrn \textsc{Puissant} zur Bestimmung der Gestalt der Erde aus geodätischen und astronomischen Messungen. Der Aufsatz bezieht sich zunächst auf die in Frankreich gemessenen Abschnitte zweier Parallelkreise und enthält dem Bericht \SourceLeaf{651} zufolge Berechnungsmethoden für die dabei auftretenden Aufgaben. Da der Aufsatz erst noch im Mémorial du dépôt de la guerre gedruckt werden soll und der Bericht nicht ins Einzelne geht, können wir den Wert der von Herrn \textsc{Puissant} aufgestellten Regeln noch nicht beurteilen. Nur bei der Ausgleichung der Winkel eines Dreieckssystems, das zwei gemessene Grundlinien miteinander verbindet und bei dem der berechnete Wert der zweiten Grundlinie etwas vom gemessenen abweicht, wird das Verfahren von Herrn \textsc{Puissant} angeführt. Es läuft darauf hinaus, die Korrekturen an den Winkeln jedes Dreiecks proportional zum Fehler der Summe der drei Winkel anzusetzen. Die Berichterstatter bemerken, dass dieses Prinzip bequem anzuwenden, seine Gültigkeit aber noch nicht bewiesen sei. Wir fügen hinzu, dass sich die \emph{richtige} Lösung dieser Aufgabe nach den Grundsätzen der Wahrscheinlichkeitsrechnung leicht finden lässt und sich dadurch die Unzulässigkeit jenes Prinzips erweist. --- Über die beiden großen Ungleichheiten in der Bewegung von Jupiter und Saturn, von \textsc{Laplace}. Dieser Aufsatz betrifft diejenigen Teile dieser Ungleichheiten, die vom Quadrat der störenden Kräfte abhängen. Nach einer Bemerkung von Herrn \textsc{Plana} ist es unrichtig, zwischen diesem zweiten Teil der großen Gleichung in der Saturnbewegung und dem zweiten Teil der großen Gleichung in der Bewegung des Saturn dasselbe Verhältnis anzunehmen, das zwischen den Hauptteilen (die von der ersten Potenz der störenden Masse abhängen) besteht. \textsc{Laplace} leitet hier die Beziehung zwischen diesen Teilen genauer her, doch das Ergebnis ist mit den von \textsc{Plana} gefundenen Zahlenwerten unvereinbar. Dieser Gegenstand scheint also noch weiterer Untersuchung zu bedürfen, und es wäre wünschenswert, die gesamte Theorie der gegenseitigen Störungen von Jupiter und Saturn von Grund auf ganz anders als bisher zu behandeln. --- Bemerkungen desselben Verfassers über verschiedene Gegenstände der Mécanique Céleste betreffen (zum Teil als Erwiderungen auf einige Einwände von Herrn \textsc{Plana}) die Bewegung der Bahn des äußersten Saturnsatelliten, eine periodische Gleichung des Merkur und die Wirkung der Fixsterne auf das Sonnensystem. --- Über die Messung eines Bogens des Parallelkreises auf $45^{\circ}$ Breite, von \textsc{Brousseaud} und \textsc{Nicollet}. Dieser sehr interessante Aufsatz berichtet über die Operation, mit der in den Jahren 1822 und 1823 der astronomische Längenunterschied zwischen dem Mont-Cenis und dem Turm von Marennes an der Mündung der Garonne mithilfe von Pulversignalen bestimmt wurde. Der ganze Bogen umfasst 8 Längengrade, und die Pulversignale wurden an fünf Zwischenpunkten gegeben. Im Jahr 1822 wurde auf diese Weise der Längenunterschied zwischen dem Mont-Cenis und dem Puy d'Isson im Departement Puy de Dome durch das Zusammenwirken der erwähnten französischen Beobachter und der italienischen Astronomen \textsc{Carlini} und \textsc{Plana} bestimmt. Im Jahr 1823 bestimmten die französischen Beobachter allein den westlichen Abschnitt, der ganz auf französischem Gebiet liegt. Der Aufsatz enthält sowohl alle von französischer Seite angestellten astronomischen Beobachtungen als auch die daraus folgenden Ergebnisse für die Längenunterschiede. Die Ergebnisse wurden mithilfe der ähnlichen, in den Jahren 1821 und 1824 von den italienischen Astronomen ausgeführten und zum Teil bereits veröffentlichten Operationen bis zur Sternwarte von Padua ausgedehnt. So umfasst dieses große Unternehmen bereits einen Bogen von 13 Längengraden. Später wurde der Bogen noch bis Fiume erweitert, und es besteht Hoffnung auf eine weitere Verlängerung. Die geodätische Bestimmung des Bogens von Marennes bis Fiume beruht auf 106 Dreiecken erster Ordnung, von denen 90 von französischen, die übrigen von österreichischen und sardinischen Ingenieuren gemessen wurden. Es wäre sehr wünschenswert, dass auch diese Dreiecke bald ausführlich veröffentlicht werden. Wir haben dazu begründete Hoffnung, da nach einer Mitteilung am Schluss des Aufsatzes \emph{alles}, was sich auf die Messung dieses Parallelkreisbogens bezieht, im 9. Band des Mémorial du dépôt de la guerre gedruckt werden soll. Zu den im vorliegenden Aufsatz \SourceLeaf{652} enthaltenen Beobachtungen bieten sich noch einige Bemerkungen an. Die Zeitbestimmung stützte sich auf absolute Zenitdistanzen, die mit \textsc{Borda}s Repetitionskreisen an Sternen beobachtet wurden. Deren scheinbare Positionen wurden den Hilfstafeln \textsc{Schumacher}s entnommen. Da bei dieser Arbeit die größtmögliche Genauigkeit der Zeitbestimmung von höchster Bedeutung ist, muss man bedauern, dass an den Beobachtungsplätzen anstelle jenes Verfahrens keine transportablen Mittagsfernrohre aufgestellt wurden. Bei so wichtigen und weitreichenden Operationen hätten die dadurch entstehenden Mehrkosten keine Rolle spielen können. Bei den Zeitbestimmungen anhand von Sternen auf verschiedenen Seiten des Meridians zeigen sich Unterschiede von mehr als drei Zeitsekunden. Dabei bleibt es bedenklich, lediglich den Mittelwert zu nehmen. Auch scheint an einigen Punkten die Zahl der Abende, an denen die Pulversignale beobachtet wurden, zu gering, um völlige Gewissheit über die absolute Zuverlässigkeit der Ergebnisse zu geben. So wurde der Längenunterschied zwischen Solignat und La Jonchere an drei Abenden jeweils durch 10 Pulversignale bestimmt, nämlich

\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
August & 12 & . . . . . . . . . . . . . . . . . & $6^{\mathrm m}\ 47^{\mathrm s}86$ \\
 & 19 & . . . . . . . . . . . . . . . . . & $6\quad49.81$ \\
 & $22^{\prime}$ & . . . . . . . . . . . . . . . . . & $6\quad50.17$ \\
\end{tabular}\end{center}
\noindent Man konnte durchaus keine Ursache ausfindig machen, die die beträchtliche Abweichung des ersten Ergebnisses von den beiden anderen erklärt hätte. Man schloss jenes ganz aus und hielt sich nur an das Mittel dieser beiden. Die Messung des Bogens zwischen La Jonchere und Saint Preuil beruht sogar nur auf den Beobachtungen der Pulversignale einer einzigen Nacht, da der Berg Puy Cogneux, auf dem die Signale gegeben wurden, in St. Preuil, wie es scheint, nur bei stärkerer terrestrischer Refraktion sichtbar war. Man war hier bei der Auswahl der Plätze nicht vorsichtig genug gewesen. Da die große Veränderlichkeit der terrestrischen Refraktion eine bekannte und bei großen geodätischen Operationen täglich ins Auge fallende Erscheinung ist, hätte man, bevor St. Preuil als Beobachtungsplatz gewählt wurde, allerdings die Möglichkeit der Gefahr berücksichtigen sollen, dass das dazwischenliegende hohe Gelände den Signalplatz bei geringerer oder mittlerer Refraktion verdecken könnte. Als Entschuldigung dienen allerdings das für so ausgedehnte Operationen zu kleine Personal und die beschränkte Zeit. Dennoch bleibt es auffallend, dass der in St. Preuil eingesetzte Beobachter anfangs sogar keine \emph{genaue} Kenntnis von der Richtung des Signalplatzes hatte, obwohl die Mittel dazu leicht zu finden sein mussten, da Puy Cogneux ein Hauptdreieckspunkt gewesen war. Die Länge eines Längengrades auf dem Breitenkreis bei $45^{\circ}\,43^{\prime}\,12^{\prime\prime}$ Breite wird schließlich aus dem gesamten Bogen von Marennes bis Padua zu 77865,75 Meter berechnet. Aus dem Vergleich der sechs einzelnen Bestandteile ermittelt der Rezensent für dieses Ergebnis einen zu befürchtenden mittleren Fehler von 25 Metern. Angesichts der vorhin erwähnten Umstände dürfte die verbleibende Unzuverlässigkeit jedoch eher noch größer sein, und daher dürften die Ergebnisse, die für die Abplattung des Erdsphäroids aus dem Vergleich dieses Längengrades mit verschiedenen gemessenen Breitengraden gezogen werden, noch immer kein sehr großes Gewicht haben. — Über die Länge von Port-Praslin in Neu-Irland, von Fregattenkapitän Duperrey. Eine neue Berechnung der von Veron im Jahr 1768 beobachteten Sonnenfinsternis nach den Tafeln von \textsc{Burckhardt} und \textsc{Damoiseau} und eine vom Verfasser an Bord der Coquille vorgenommene chronometrische Bestimmung ergaben sehr gut übereinstimmende Ergebnisse. — Über ein Mittel, die Wirkung der Kapillarität bei Barometern aufzuheben, von \textsc{Laplace}. Da das Quecksilber im Gefäß zum Rand hin konvex ist, kann man den Stift, der die Oberfläche dieses Quecksilbers berührt und dessen unteres Ende dem Nullpunkt der Skala entspricht, so platzieren, dass die Wirkung der Kapillarität aufgehoben wird. Herr \textsc{Brunard} hat dazu eine Hilfstafel angegeben. — Über die Veränderung, welche die Konstante der \SourceLeaf{653} Präzession infolge des Königsberger Katalogs der Fundamentalsterne erfährt, von \textsc{Bessel}. Der Inhalt dieses Aufsatzes ist bereits aus den Astronomischen Nachrichten bekannt. --- Beobachtungen und Elemente des am 19. Mai 1825 entdeckten Kometen, von \textsc{Gambart}. --- Über die Anziehung der Sphäroide von \textsc{Poisson}. Dieser gehaltreiche Aufsatz besteht aus zwei Abteilungen. Die erstere beschäftigt sich mit der Entwicklung der Kugelfunktionen (so möchten wir die Funktionen zweier veränderlicher Größen, die allgemein jeden Punkt einer Kugelfläche bestimmen, nennen) in Reihen, die nach einem bekannten, von den Analysten vielfach behandelten Gesetz fortschreiten, und ist mit der diesem großen Geometer eigenen Eleganz durchgeführt. Der für das Fundamentaltheorem dieser Umwandlung bereits früher gegebene Beweis hat hier einen Zusatz erhalten, um einigen dagegen vorgebrachten Entwürfen zu begegnen. Dieser Zusatz behebt, richtig verstanden, allerdings alle Schwierigkeiten, obwohl eine vollständigere Unterscheidung der dabei vorkommenden unendlich kleinen Größen die Klarheit des Beweises noch vollkommener machen würde. Wenigstens zeigt das, was kürzlich\HistoricalNote{37} von einem berühmten englischen Geometer im Maiheft des Philosophical Magazine gegen die neue Darstellung von \textsc{Poisson} vorgebracht wurde, auch wenn es deren Wesen gar nicht trifft, dass diese Darstellung noch missverstanden werden konnte. Die zweite Abteilung enthält allgemeine Untersuchungen über die Anziehung beliebiger Körper, die mit großer analytischer Kunst ausgeführt sind und tiefer gehen als bisherige Untersuchungen. Doch beruht alles auf der Entwicklung in Reihen, und Ergebnisse erhält man nur insofern, als die Abweichung des Körpers von der Kugelgestalt als klein vorausgesetzt wird. Für den Fall, dass diese Bedingung wegfällt, ist nach den Worten des Verfassers ‘die Gestalt des Gleichgewichts von den Geometern noch nicht bestimmt, und wenn dies Ellipsoid die einzige Figur wäre, bei der das Gleichgewicht möglich ist, so würde die sonderbare Folgerung notwendig sein, dass das Gleichgewicht bei einer Geschwindigkeit der Rotationsbewegung unmöglich wird, die doch noch nicht diejenige ist, bei der die Flüssigkeit anfängt, sich zu zerstreuen.’ Wir würden lieber sagen, dass wir noch keinen mathematisch strengen Beweis dafür besitzen, dass das Ellipsoid die einzig mögliche Figur für das Gleichgewicht ist. Denn in der Tat enthält jene Folgerung durchaus nichts Widersprüchliches.
\par\clearpage\endgroup
%

%
\pdfbookmark[1]{Gauß über Molls Beobachtungen des Merkurdurchgangs}{de-moll1833}
\clearpage
\fancyhead[L]{\small MERCURIUS IN SOLE VISUS.}
\hypertarget{native-653-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 169. Seite 1688. 21. Oktober 1833.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Mercurius in Sole visus, of Overgang van Mercurius over de Zon; den 5 Mei \textup{1832} te Utrecht waargenomen door} G. \textsc{Moll}. Amsterdam 1833. Bei C. G. Sulpke. 43 Seiten. 4.

Wir finden in dieser kleinen Schrift die Beobachtungen des letzten Merkurdurchgangs in Utrecht auf der Sternwarte, und in der Wohnung des Herrn \textsc{Van Beek}, wie auch in Leiden, Amsterdam und Nimwegen; ferner eine Zusammenstellung aller Beobachtungen früherer Durchgänge, die in Holland oder von holländischen Astronomen gemacht worden sind; schließlich die in Utrecht und Leyden angestellten Beobachtungen der Bedeckung des Saturn durch den Mond am 8. Mai 1832. Eine ausführlichere Besprechung wäre hier überflüssig, da der wesentliche Inhalt aus Briefen des Herrn Professors \textsc{Moll} an Herrn Staatsrat \textsc{Schumacher} bereits im 229. Heft der Astronomischen Nachrichten bekannt gemacht worden ist.
%

%
\pdfbookmark[1]{Gauß über Steinheils Prismenphotometer}{de-steinheil1835}
\clearpage
\fancyhead[L]{\small STEINHEIL. PRISMENPHOTOMETER.}
\SourceLeaf{654}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 34. 35. Seiten 329..337. 5. März 1835.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

Göttingen. Zur Beantwortung der für November 1834 von der Mathematischen Klasse der Königlichen Sozietät aufgegebene Hauptpreisfrage, deren Frist aber laut Stück 149 dieser Anzeigen vom Vorjahr bis Ende Dezember verlängert worden war, waren drei Konkurrenzschriften eingegangen. Eine war in lateinischer Sprache mit dem Motto: Opinionum commenta delet dies, naturae iudicia confirmat. Die zweite war in deutscher Sprache mit der Aufschrift: Suum cuique. Die dritte war ebenfalls auf Deutsch mit den Worten: Nur gleichartige Eindrücke sind vergleichbar.

Die Abhandlung Nr.~2 mit der Aufschrift Suum cuique enthält nur die Meinungen ihres Verfassers über die Entstehung und natürliche Beschaffenheit der Himmelskörper und gar nichts, was sich auf die Lösung der von der Sozietät gestellten Aufgabe bezieht. Eine besondere Beurteilung dieser Meinungen ist daher unnötig, da sie mit der Preisfrage in gar keinem Zusammenhang stehen.

Der Verfasser der Schrift Nr.~1, Opinionum commenta usw., hat dagegen die Frage richtig aufgefasst, einen Apparat zum Vergleich der Lichtstärke zweier Sterne angegeben und bauen lassen sowie einige Versuche zur Anwendung auf wirkliche Lichtmessungen mitgeteilt. Das Instrument ist ein Fernrohr mit Vorrichtungen, durch die beide Sterne zugleich im Gesichtsfeld nebeneinander gesehen werden können, der eine direkt, der andere durch Reflexion. Diese wird durch einen vor dem Objektiv angebrachten Spiegel bewirkt. Durch Drehung um eine Achse, die die Gesichtslinie rechtwinklicht schneidet, lässt sich der Spiegel in die dem Winkelabstand beider Sterne entsprechende Neigung zur Gesichtslinie bringen. Der äußere Rand des Spiegels fällt mit dieser Drehachse zusammen, weshalb der Spiegel in jeder Lage die Hälfte des Spiegels für direktes Licht verschattet. Unmittelbar vor dem Objektiv ist außerdem eine halbkreisförmige Blende angebracht, die nur die Hälfte des Objektivs offen lässt und ganz herumgedreht werden kann. Die Größe dieser Drehung wird an einem eingeteilten Ring gemessen (wie die Größe der Spiegeldrehung an einem Gradbogen). Steht der Index des Rings auf dem Nullpunkt, gelangt gar kein direktes Licht ins Fernrohr, nach einer halben Umdrehung dagegen gar kein reflektiertes Licht. In jeder Zwischenstellung teilen sich das reflektierte und das direkte Licht die offene Hälfte des Objektivs im Verhältnis der Abweichungen von jenen beiden Stellungen. Man erkennt also leicht, dass sich, wenn man durch Drehen der Objektivblende erreicht hat, dass beide Sterne gleich hell erscheinen, das Verhältnis der Lichtstärken beider Sterne bis auf einen noch unbekannten Faktor berechnen lässt, der von der Abschwächung des Lichts durch die Reflexion abhängt. Dieser unbekannte Faktor wird durch Heranziehen einer zweiten Beobachtung gefunden oder eliminiert, bei der bloß die Sterne vertauscht werden. Für bestimmte Fälle hat der Verfasser noch einen zweiten Spiegel hinzugefügt, sodass der eine Stern durch doppelte Reflexion gesehen wird, was im Übrigen für die Methode keinen Unterschied macht. Ein parallaktisches Stativ macht den Gebrauch erheblich bequemer.

Es ist zu bedauern, dass der Verfasser dieses Instrument so spät vom Hersteller erhielt, dass er keine gründliche Prüfung durch zahlreiche Messungen vornehmen konnte. Er hat das Lichtverhältnis von sieben Sternpaaren aus insgesamt nur 44 Beobachtungen bestimmt, die jedoch nur zusammenfassend angegeben werden. Die Ergebnisse, bei denen jeweils der zuerst genannte Stern als Einheit betrachtet wird, sind folgende.
\SourceLeaf{655}
\begin{center}
\begin{tabular}{lc}
Sterne & Lichtverhältnis\\[3pt]
Rigel, Procyon & $0.8501$\\
Rigel, $\beta$ kl. Hund & $0.1258$\\
Sirius. Rigel & $0.2875$\\
Sirius, Procyon & $0.2756$\\
Procyon, Regulus & $0.3781$\\
Procyon, Nordstern & $0.4369$\\
Regulus, Nordstern & $0.5720$
\end{tabular}
\end{center}

Die Höhen der Sterne oder die Größen, von denen sie abhängen, fehlen. Die wahrscheinlichen Fehler dieser Bestimmungen würden nach den Angaben des Verfassers, soweit sie durch den Vergleich der einzelnen Beobachtungen untereinander bestimmt werden können, zwischen $\frac{1}{16}$ und $\frac{1}{64}$ des Ganzen schwanken. Vergleicht man aber die erste, dritte und vierte Bestimmung miteinander, zeigt sich, dass viel stärkere Korrekturen nötig sind, und die drei letzten Bestimmungen lassen sich überhaupt nicht miteinander vereinbaren. Der Verfasser räumt selbst ein, dass er diesen Widerspruch nicht zu erklären weiß. Auch wenn man hoffen muss, dass es ihm in Zukunft nach viel umfassenderen Versuchen gelingen wird, die Quelle solcher Fehler zu finden, bleibt die Eignung des Apparats zur Messung der Helligkeit leuchtender Punkte gegenwärtig noch unverbürgt.

Der Verfasser der dritten Abhandlung mit dem Motto \emph{Nur gleichartige Eindrücke sind vergleichbar} hat zwei ganz verschiedene Apparate angegeben und gebaut. Den einen nennt er den Okularapparat, den anderen das Prismenphotometer. Obwohl beide für den vorgegebenen Zweck verwendet werden können, ist der erste eigentlich weniger zum Vergleich der Lichtstärke leuchtender Punkte als zum Vergleich der spezifischen Helligkeit ausgedehnterer Flächen, zum Beispiel des Himmelsgrundes, bestimmt. Es genügt daher, hier nur die wesentlichen Merkmale des zweiten Apparats anzugeben. Der Grundgedanke dieses Instruments ist die bekannte Erfahrung, dass ein Stern, der dem unbewaffneten Auge oder in einem zum deutlichen Sehen eingestellten Fernrohr als unteilbarer leuchtender Punkt erscheint, sich in ein kreisförmigs Bild ausbreitet, wenn man dem Okular eine andere Stellung gibt, als das deutliche Sehen erfordert. Je weiter das Okular von seiner Normalstellung entfernt ist, desto größer, aber gerade deshalb in seinen Teilen desto lichtschwächer ist dieses Bild. Bei unterschiedlich hellen Sternen muss man das Okular daher in unterschiedliche Entfernungen von der Normalstellung bringen, damit die Bilder mit gleicher Flächenhelligkeit erscheinen. So lässt sich die Lichtstärke zweier Sterne schon einigermaßen vergleichen, wenn man unscharfe Bilder von ihnen \emph{nacheinander} beobachtet, ihre Flächenhelligkeit, soweit es der im Gedächtnis gebliebene Eindruck erlaubt, gleich macht und die entsprechenden Okularstellungen misst. Natürlich erwartet man von einem so groben Verfahren wenig Genauigkeit und ist daher überrascht, dass die vom Verfasser angeführten Versuche eine viel größere Übereinstimmung zeigen, als man hätte erwarten können. Das weckt schon ein günstiges Vorurteil für den vom Verfasser kunstreich angeordneten Apparat, mit dem man solche Bilder zweier Sterne \emph{zugleich} sehen und auf gleiche Flächenhelligkeit bringen kann.

Das Objektiv ist in zwei gleiche Hälften zerschnitten. Anders als beim Heliometer lassen sich die Hälften einzeln längs ihrer gemeinsamen Achse statt nebeneinander verschieben. Die Mitte der Verschiebungen, die durch Skalen an der Außenseite des Rohrs genau gemessen werden, entspricht bei ganz eingeschobener Okularröhre ungefähr der Stellung gegenüber dem Rohr, die zum deutlichen Sehen erforderlich ist. Die beiden Objektivhälften erhalten ihr Licht durch Spiegel, deren reflektierende Flächen unter einem Winkel von $45^{\circ}$ zur Achse des Rohrs geneigt sind. Einer der Spiegel (der weiter vom Objektiv entfernte) kann um diese Achse messbar gedreht werden. Beim Beobachten zweier Sterne ist diese Achse also immer auf einen Pol des Großkreises zu richten, der sie verbindet. Die \SourceLeaf{656}Spiegel selbst sind Glasprismen, in die das Licht senkrecht einfällt und aus denen es senkrecht austritt. Zwischen den Objektivhälften und den zugehörigen Prismenspiegeln sind Diaphragmen angebracht, die durch zwei Schieberpaare gebildet werden. Jedes Schieberpaar wird durch eine einzige Schraube mit entgegengesetzt geschnittenen Gewinden so bewegt, dass die Mitte der Hypotenuse des Diaphragmas unverrückt bleibt, wenn dieses ein größeres oder kleineres rechtwinkliges Dreieck bildet.

Mit dieser Anordnung sieht man bei geeigneter Stellung des Rohrs und der Spiegel zwei Sterne zugleich, und zwar jeden als rechtwinklige Dreiecksfläche, wenn die Objektivhälften von ihrer Normallage zum Okular abweichen. Von dieser Abweichung hängen sowohl die scheinbare Größe des Dreiecks als auch seine Flächenhelligkeit ab. Die Größe hängt außerdem von der Diaphragmenöffnung, die Flächenhelligkeit von der eigenen Helligkeit jedes Sterns ab. Man kann daher durch Änderung einer der beiden Abweichungen die Flächenhelligkeiten beider Bilder und, wenn man will, durch Änderung einer Diaphragmenöffnung auch ihre Größe einander angleichen. Dass sich so das Verhältnis der Lichtstärke zweier Sterne bestimmen lässt und dabei etwaige Ungleichheiten in den Objektivhälften und Prismenspiegeln durch Umkehrung der Kombination beseitigt werden können, bedarf keiner weiteren Ausführung.

Der Verfasser hat seinen Apparat einer strengen Prüfung unterzogen, und zwar bewusst an künstlich erzeugten sternähnlichen Leuchtpunkten statt an Sternen. Diese künstlichen Sterne erhielt er durch die Reflexion des Tageslichts an zwei nahezu gleichen, gut polierten Stahlkugeln von etwa $\frac{1}{2}$ Zoll Durchmesser. Das Tageslicht kam für beide Kugeln von derselben Stelle des Himmelshintergrunds und gelangte durch kreisrunde Blenden unterschiedlicher Weite zu den Kugeln. Es wurde dafür gesorgt, dass kein Fremdlicht die Kugeln oder das Auge des Beobachters treffen konnte. Insgesamt wurden vier Blenden verwendet, die engste mit 7, die weiteste mit 20 Linien Durchmesser. Durch die sechs verschiedenen Kombinationen konnte man also künstliche Sterne mit sechs verschiedenen Lichtverhältnissen erhalten. Die größte Ungleichheit, 1 zu 8, entspricht nach den eigenen Untersuchungen des Verfassers annähernd dem mittleren Lichtverhältnis zweier Sterne, die zwei Größenklassen auseinanderliegen. Diese künstlichen Sterne erscheinen wirklich ganz ähnlich, jedoch ohne die Schwankungen und das Wallen, durch die Beobachtungen wirklicher Sterne oft so unsicher werden. Außerdem hatten sie den äußerst wichtigen Vorzug, dass ihr Helligkeitsverhältnis aus den Blendenöffnungen a priori bekannt war. Der Verfasser teilt die zahlreichen Messungen ihrer Lichtstärke mit dem Prismenphotometer ausführlich mit, ohne diejenigen zu verschweigen, bei denen sich anfangs einige Unregelmäßigkeiten zeigten, deren Ursachen jedoch entdeckt und beseitigt wurden. Aus der Gesamtheit der Messungen ergibt sich der wahrscheinliche Fehler eines einzigen Vergleichs als $\frac{1}{32}$ der ganzen Helligkeit, ob diese nun groß oder klein ist. Die Verhältnisse der verschiedenen künstlichen Sterne zeigen eine vollkommen befriedigende Übereinstimmung mit den Blendenöffnungen.

Die Eignung des Apparats zum genauen Vergleich der Helligkeit leuchtender Punkte ist damit hinreichend erwiesen. Auch wenn man das Fehlen von Anwendungen auf wirkliche Sterne bedauert, besteht doch Grund genug, auch bei ihnen befriedigende Ergebnisse zu erwarten, sofern man, wie der Verfasser zu Recht verlangt, die Beobachtungen auf besonders günstige atmosphärische Bedingungen beschränkt. Unter solchen Bedingungen wird man dank der leichten Handhabung des Instruments in wenigen Stunden mehr ausrichten als unter ungünstigen Umständen an vielen Tagen. Im Übrigen enthält die Abhandlung noch manche anderen photometrischen Untersuchungen und Ansichten von erheblichem Interesse, die hier stillschweigend übergangen werden können, da sie für die Hauptsache nicht wesentlich sind. Einige Anwendungen der Wahrscheinlichkeitsrechnung im letzten Abschnitt bedürften einer Berichtigung, was jedoch für den Hauptgegenstand selbst ganz unwesentlich ist.

Schließlich ist noch zu bemerken, dass das Prismenphotometer, obwohl es auf einem ganz anderen
\SourceLeaf{657}Prinzip beruht als dem, das der Abhandlung Nr.~1 zugrunde liegt, zugleich die Möglichkeit bietet, Sterne nach dem anderen Prinzip zu vergleichen, nämlich durch gleichzeitig erscheinende \emph{deutliche} Bilder bei messbar verengter Objektivöffnung. Selbst bei dieser Beobachtungsart, die der Verfasser übrigens aufgrund seiner Erfahrungen für verwerflich hält, hätte die Anordnung des Prismenphotometers Vorzüge gegenüber der bei Abhandlung Nr.~1 beschriebenen.

Da die Abhandlung Nr.~3 die Aufgabe am vollkommensten und auf eine Weise gelöst hat, die einen wertvollen Fortschritt in diesem Teil der praktischen Astronomie begründet, hat die Königliche Sozietät ihr den Preis und der ebenfalls sehr verdienstvollen Abhandlung Nr.~1 das Accessit zuerkannt.

Der Verfasser der preisgekrönten Abhandlung ist laut dem in der öffentlichen Sitzung der Sozietät vom 14. Februar entsiegelten Zettel

\begin{center}
Dr.\ \textsc{Steinheil} in München.
\end{center}

Der Zettel zur Abhandlung Nr.~2 wurde in derselben Sitzung ungeöffnet verbrannt.
%

%
\pdfbookmark[1]{Gauß über Beer und Mädler}{de-beermaedler1841}
\clearpage
\fancyhead[L]{\small BEER UND MÄDLER.}
\hypertarget{native-657-lower}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 137. Seiten 1361..1365. 30. August 1841.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{Beiträge zur physischen Kenntnis der himmlischen Körper im Sonnensystem von} \textsc{Wilhelm Beer}, \emph{königlich-preußischem Geheimen Kommerzienrat, und Dr.} J. H. \textsc{Mädler}, \emph{kaiserlich-russischem Hofrat.} Weimar 1841. Bei B. F. Voigt. 152 Seiten im Quartformat, dazu 7 Kupfertafeln.

\emph{Fragments sur les corps célestes du système solaire par} \textsc{Guillaume Beer} \emph{et} \textsc{Jean Henri Mädler.} Paris 1840. Chez Bachelier. 216 Seiten im Quartformat, mit 7 Tafeln.

Aus denselben Händen, denen wir die vor vier Jahren erschienene klassische Selenografie verdanken, erhalten wir hier in deutscher und französischer Sprache eine Sammlung kurzer Aufsätze, von denen einige schon früher teilweise bekannt gemacht worden waren. Sie beziehen sich vor allem auf die physische Beschaffenheit des Mondes und der Planeten. Sie zeugen von sorgfältiger Beobachtung, strenger Prüfung und gesundem Urteil und erweitern unsere Kenntnisse in mancher Hinsicht auf wertvolle Weise. Die einzelnen Aufsätze behandeln folgende Gegenstände.
I. \emph{Über die erdabgewandte Mondhalbkugel.} Die von uns abgewandte Hälfte der Mondoberfläche zerfällt in zwei Teile, einen, der bei günstiger Libration für uns sichtbar wird, und einen anderen, der von der Erde aus niemals gesehen werden kann. Nach der hier gegebenen Beschreibung wird dieser zweite Teil von einer Ellipse mit doppelter seitlicher Abplattung begrenzt, und seine Fläche wird mit 0.4243 der gesamten Mondoberfläche angegeben. Der Rezensent findet, dass die Form ein \emph{Viereck} ist und dessen Flächeninhalt 0.4118 beträgt. Über die physische Beschaffenheit dieses Teils können wir zwar niemals gesicherte Kenntnis erlangen. Die Verfasser bemerken aber mit Recht, dass es keinerlei Grund gibt, in dieser Hinsicht einen wesentlichen Unterschied zwischen den beiden Hälften des Mondes zu vermuten, zumal der durch die Libration sichtbar werdende Teil der erdabgewandten Hälfte ganz ähnliche Formationen zeigt wie die erdzugewandte Hälfte. Der einzige Unterschied zwischen den beiden Hälften, den wir mit Gewissheii kennen, liegt in ihren unterschiedlichen Beleuchtungsverhältnissen. Die Verfasser legen diese sehr ausführlich dar, bis hin zu den Vorteilen für die beobachtende Astronomie, die die erdabgewandte Mondhalbkugel gegenüber anderen Standorten hätte, wenn sich der Astronom in Gedanken dorthin versetzt.
II. \emph{Über die Rillen in der Mondoberfläche.} Nach \textsc{Schröter}, der vor 50 \SourceLeaf{658}Jahren als Erster die beiden Rillen bei Hyginus und Ariadäus entdeckt hat, wurde noch eine Reihe weiterer von \textsc{Pastorf}, \textsc{Gruithuysen} und besonders von \textsc{Lohrmann} beobachtet. Ihre Gesamtzahl ist aber unbedeutend im Vergleich mit der großen Menge ähnlicher Formationen, die die Verfasser bei der Arbeit an ihrer Mondkarte gefunden haben. Das hier mitgeteilte Verzeichnis enthält 92 davon.
III. \emph{Über Mondfinsternisse.} Formeln zu ihrer Berechnung, besonders in Bezug auf die Vergrößerung, die man am Radius des Schattenkegels vornehmen muss, um die Beobachtungen mit der Rechnung in Übereinstimmung zu bringen. Die Anwendung auf die drei Finsternisse vom 26. Dezember 1833, 10. Juni 1835 und 13. Oktober 1837 ergibt sehr unterschiedliche Resultate, die erste $\frac{1}{65.4}$, die zweite $\frac{1}{28.3}$, die dritte $\frac{1}{54.0}$. Als Ursache dieser Erscheinung betrachtet man gewöhnlich die Erdatmosphäre, die nur einen geringen Teil der Sonnenstrahlen durchlässt und so den Durchmesser des undurchsichtigen Erdkörpers und damit auch den des Schattenkegels vergrößert. Diese Erklärung ist jedoch auf jeden Fall sehr unbefriedigend, wenn man die Erscheinung in quantitativer Hinsicht genauer betrachtet. Eine starke Lichtabsorption lässt sich nur für die unteren, dichteren Luftschichten annehmen, während das durch die höheren Luftschichten hindurchgehende Licht immer weniger abgeschwächt wird und zugleich durch die Refraktion den Durchmesser des Schattenkegels sogar verringert. Um die Erscheinung, wie sie bei der Mondfinsternis vom 10. Juni 1835 beobachtet wurde, aus dieser Ursache zu erklären, müsste man eine undurchsichtige Atmosphäre von 23 Meilen Höhe annehmen. Ohne dieser Ursache also eine Mitwirkung abzusprechen, müssen wir zugeben, dass die Beobachter einer Mondfinsternis einen Punkt der Mondscheibe schon in den vollen Schatten eintreten zu sehen glauben, während er tatsächlich noch von einem kleinen Teil der Sonnenscheibe Licht erhält. Im betreffenden Fall ergibt die Rechnung, dass ohne Berücksichtigung der Abschwächung durch die Erdatmosphäre von den Punkten an der scheinbaren Grenze des Kernschattens aus noch $\frac{1}{43}$ der Sonnenscheibe unbedeckt blieb. Unter derselben Einschränkung ergibt sich $\frac{1}{178}$ für die Finsternis von 1833 und $\frac{1}{126}$ für die von 1837.
Die Aufsätze IV und V enthalten wertvolle Monografien über interessante Mondlandschaften, die Gegend des Kraters \textsc{Schröter} und die Umgebung des Mondnordpols. Der Aufsatz V bezieht sich auf Saturn und enthält einen sehr verdienstvollen Versuch, die Bahnen der beiden inneren Monde aus \textsc{Herschel}s neu ausgewerteten Beobachtungen von 1789 zu bestimmen, eine Darstellung der Erscheinungen des Saturnrings vom Planeten aus gesehen und eine Bemerkung über den grauen Äquatorstreifen auf Saturn. Die Verfasser deuten die Vermutung an, dass es sich dabei vielleicht um eine wasserähnliche Flüssigkeit handelt, die mit der Anziehungskraft des Rings in Verbindung steht. Doch der Behauptung, der Ring müsse in den Gegenden, in denen er im Zenit steht, \emph{notwendig} eine viele tausend Mal größere konstante Flut als auf der Erde hervorrufen, können wir nicht zustimmen. Ob es eine solche konstante Flut gibt, hängt in der Tat wesentlich von der Gestalt des festen Teils des Planeten selbst ab. Hat sich diese Gestalt, wie wir nach Analogie für wahrscheinlich halten müssen, unter dem Einfluss aller zum Saturnsystem gehörenden Kräfte gebildet, also auch derjenigen, die der Anziehung des Rings zuzuschreiben sind, so kann eigentlich von einer konstanten Flut gar keine Rede sein.
VII. Jupiter. Neue Bestimmung seiner Rotationszeit, relative Helligkeit der Monde, Messungen des Äquatorial- und Polardurchmessers.
VIII. Mars, besonders seine weißen Polarflecken.
IX. Venus. Achtzehn Zeichnungen der Gestalt der Lichtgrenze zeigen eigentlich nur, wie schwer es ist, etwas Genaues über die Rotationszeit festzustellen, bei der die Angaben von \textsc{Cassini} und \textsc{Bianchini} so enorm voneinander abweichen. Die Verfasser finden jedoch in diesen Beobachtungen, so wenig sie auch zur Entscheidung geeignet sind, eher einen Hinweis auf die kürzere Rotationszeit. Über eine eigentümliche strahlende Erscheinung, die Herr \textsc{Mädler} am 7. April 1833 an der Venus bemerkte, lässt sich auf der \SourceLeaf{659}Grundlage des Mitgeteilten kein Urteil fällen.
X. Merkur. Messung seines Durchmessers bei seinem Transit vor der Sonne am 4. Mai 1832.
XI. Heliometrische Messungen an einigen Doppelsternen.
%

%
\pdfbookmark[1]{Gauß über Beimas Saturnring}{de-beima1842}
\clearpage
\fancyhead[L]{\small BEIMA. DE ANNULO SATURNI.}
\hypertarget{native-659-middle}{}
\begin{center}\small Göttingische gelehrte Anzeigen. Stück 194. Seiten 1937..1938. 5. Dezember 1842.\\[3pt]\rule{.72\linewidth}{.3pt}\end{center}

\emph{De annulo Saturni commentatus est} \textsc{Elto Martini Beima}, \emph{mus. hist. nat. publ. conservator.} Leyden 1842. Bei S. und J. Luchtmans. 252 Seiten im Quartformat, dazu 4 Kupfertafeln.

In dieser Monografie über einen der interessantesten Gegenstände unseres Sonnensystems ist mit vielem Fleiß alles gesammelt, was die Geschichte der Entdeckung des Saturnrings betrifft, und was die Astronomen über seine Lage, Gestalt, Dimensionen, Masse, physikalische Beschaffenheit, Rotation und Ursprung sowie über die Kräfte, die ihn erhalten, und über die Erscheinungen, die er für seinen Hauptplaneten darbietet, bisher beobachtet, berechnet oder vermutet haben. Höhere Ansprüche, als auf den Rang einer mit Fleiß erarbeiteten und aus den Quellen geschöpften Kompilation kann die Schrift nicht erheben, aber dieses Lob kann man ihr zugestehen, wenn man gegenüber einer sehr fehlerhaften und nachlässigen Sprache nachsichtig ist, die stellenweise kaum ohne Heranziehung der Quellen, aus denen übersetzt wurde, verständlich wird.
%

%
\pdfbookmark[1]{Ernst Scherings Bemerkungen}{de-schering1874}
\clearpage
\fancyhead[L]{\small BEMERKUNGEN VON SCHERING.}
\hypertarget{native-659-lower}{}
\begin{center}\textsc{Bemerkungen.}\end{center}

Dieser VI. Band der Werke von \textsc{Gauss} enthält die von \textsc{Gauss} der Öffentlichkeit übergebenen Abhandlungen, Aufsätze, Beobachtungen und Rezensionen, insofern sie den astronomischen Wissenschaften angehören.
Der Band ist dadurch schon umfangreicher geworden als jeder der übrigen Bände dieses Werkes.
Die im Nachlass befindlichen Handschriften zu diesem Gebiet, insbesondere eine Theorie der planetarischen Störungen und die Pallastafeln konnten also schwerlich noch aufgenommen werden, sondern müssen getrennt von diesem Band gedruckt werden.

Da die Briefe an \textsc{Zach} und \textsc{Lindenau} nicht mehr vorhanden sind, habe ich aus den von den Herausgebern der Monatlichen Correspondenz für Erd- und Himmelskunde veröffentlichten Zusammenstellungen der Nachrichten über die kleinen Planeten diejenigen Stellen hier abdrucken lassen, die \textsc{Gauss} betreffen und großenteils aus seinen Briefen entnommen waren, außerdem nur noch solche Stellen, die zum Verständnis der ersteren notwendig erschienen.
Die Ephemeriden habe ich nur in einzelnen wenigen Beispielen wiedergegeben.
Bei den Vergleichen von Elementen mit Beobachtungen habe ich Letztere beigefügt, wenn sie sich an anderen Stellen in der Monatlichen Correspondenz finden.
Für die dieser Zeitschrift entnommenen Beurteilungen von Schriften anderer Verfasser ist der Name des Berichterstatters durch Briefe von \textsc{Lindenau} an \textsc{Gauss} bestätigt, für die den Göttinger gelehrten Anzeigen entnommenen durch die Rechnungsbücher der Königlichen Gesellschaft der Wissenschaften.

Göttingen 1874 November. \hfill \textsc{Ernst Schering}.

\begingroup
\clearpage
\fancyhead[L]{\small INHALT.}
\pdfbookmark[0]{Inhalt der Ausgabe von 1874}{de-contents1874}\hypertarget{de-contents1874}{}\zlabel{de-contents1874}
\SourceLeaf{660}
\GaussNewcommand{\GaussContentsEntry}[1]{%
  \par\nointerlineskip
  \vbox{%
    \hsize=\linewidth\relax
    \raggedright\parskip=0pt
    \noindent\strut#1\strut\par
  }%
  \smallskip
}
\GaussNewcommand{\GaussContentsLeaders}[1]{%
  \unskip\nobreak\hskip .33em\relax#1%
}
\GaussNewcommand{\GaussContentsReference}[1]{%
  \unskip\nobreak\hskip .7em plus 1fill\relax\mbox{#1}%
}
\begingroup
\raggedright
\begin{center}\textbf{INHALT.}\par\medskip
\textbf{GAUSS WERKE BAND VI. ASTRONOMISCHE ABHANDLUNGEN.}\end{center}
\begin{center}\small Die Seitenzahlen beziehen sich auf die Ausgabe von 1874.\end{center}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Abhandlungen.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum 1803, 1804, 1805, 1807, 1808, 1809\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Nov. 25}\quad\mbox{Seite 1}}}
\GaussContentsEntry{\noindent\hangindent=1em Observationes cometae secundi a. 1813 in observatorio Gottingensi factae, adjectis nonnullis adnotationibus circa calculum orbitarum parabolicarum\GaussContentsReference{\mbox{1813 Sept. 10}\quad\mbox{--- 25}}}
\GaussContentsEntry{\noindent\hangindent=1em Methodus peculiaris elevationem poli determinandi\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808}\quad\mbox{--- 37}}}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Anzeigen eigener Schriften.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Theoria motus corporum coelestium in sectionibus conicis Solem ambientium\GaussContentsReference{\mbox{1809 Juni 17}\quad\mbox{--- 53}}}
\GaussContentsEntry{\noindent\hangindent=1em Disquisitio de elementis ellipticis Palladis ex oppositionibus annorum 1803, 1804, 1805, 1807, 1808, 1809\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Dez. 10}\quad\mbox{--- 61}}}
\GaussContentsEntry{\noindent\hangindent=1em Observationes cometae secundi a. 1813 in observatorio Gottingensi factae, adjectis nonnullis adnotationibus circa calculum orbitarum parabolicarum\GaussContentsReference{\mbox{1814 Jan. 3}\quad\mbox{--- 65}}}
\GaussContentsEntry{\noindent\hangindent=1em Methodus peculiaris elevationem poli determinandi\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Dez. 5}\quad\mbox{--- 68}}}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Verschiedene Aufsätze über Astronomie.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Berechnung des Osterfestes\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1800 Aug.}\quad\mbox{--- 73}}}
\GaussContentsEntry{\noindent\hangindent=1em Berechnung des Pessachfestes\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Mai}\quad\mbox{--- 80}}}
\GaussContentsEntry{\noindent\hangindent=1em Noch etwas über die Bestimmung des Osterfestes\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Sept. 12}\quad\mbox{--- 82}}}
\GaussContentsEntry{\noindent\hangindent=1em Vorschriften, wie man aus der geozentrischen Länge und Breite eines Himmelskörpers, der Position seines Knotens, der Neigung seiner Bahn, der Länge der Sonne und ihrem Abstand von der Erde die heliozentrische Länge des Himmelskörpers in seiner Bahn, seinen wahren Abstand von der Sonne und seinen wahren Abstand von der Erde ableitet\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Juni}\quad\mbox{--- 87}}}
\GaussContentsEntry{\noindent\hangindent=1em Einige Bemerkungen zur Vereinfachung der Berechnung der geozentrischen Positionen der Planeten\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Mai}\quad\mbox{--- 94}}}
\GaussContentsEntry{\noindent\hangindent=1em Über die Grenzen der geozentrischen Positionen der Planeten\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Aug.}\quad\mbox{--- 106}}}
\GaussContentsEntry{\noindent\hangindent=1em Der Zodiakus der Juno\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 März}\quad\mbox{--- 119}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{661}\noindent\hangindent=1em Allgemeine Tafeln für Aberration und Nutation\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 April}\quad\mbox{Seite 123}}}
\GaussContentsEntry{\noindent\hangindent=1em Über eine Aufgabe der sphärischen Astronomie\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Okt.}\quad\mbox{--- 129}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau} [Zusatz zum vorhergehenden Aufsatz]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Nov. 30}\quad\mbox{--- 141}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau} [Bestimmung der Polhöhe]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 30}\quad\mbox{--- 146}}}
\GaussContentsEntry{\noindent\hangindent=1em Kurzer Überblick über die Methoden zur Bestimmung der Bahnen der beiden neuen Hauptplaneten\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Sept.}\quad\mbox{--- 148}}}
\GaussContentsEntry{\noindent\hangindent=1em Tafeln zur Mittagskorrektur\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 März}\quad\mbox{--- 166}}}
\GaussContentsEntry{\noindent\hangindent=1em Tafel für die Sonnenkoordinaten\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Jan.}\quad\mbox{--- 172}}}
\GaussContentsEntry{\noindent\hangindent=1em Neue Aussicht auf eine Erweiterung des Gebiets der Astronomie\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813}\quad\mbox{--- 181}}}
\GaussContentsEntry{\noindent\hangindent=1em Refraktionstafeln\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1822}\quad\mbox{--- 185}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Schumacher} [Berechnung der wahren Anomalie eines Kometen]\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1843 April 1}\quad\mbox{--- 191}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Schumacher} [Grenzen eines Zodiakus]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Nov. 23}\quad\mbox{--- 194}}}
\par\medskip
\Needspace{5\baselineskip}\noindent\textit{Beobachtungen und Rechnungen.}\par\smallskip\nopagebreak[4]
\GaussContentsEntry{\noindent\hangindent=1em Fortgesetzte Nachrichten über den längst vermuteten neuen Hauptplaneten unseres Sonnensystems [Ceres Elemente I. II. III. IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1801 Dez.}\quad\mbox{--- 199}}}
\GaussContentsEntry{\noindent\hangindent=1em Fortgesetzte Nachrichten über den neuen Hauptplaneten [Ceres. Wiederauffindung]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Feb.}\quad\mbox{--- 204}}}
\GaussContentsEntry{\noindent\hangindent=1em Fortgesetzte Nachrichten über den neuen Hauptplaneten. Ceres Ferdinandea [Ceres Elemente V. VI. VII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 März}\quad\mbox{--- 205}}}
\GaussContentsEntry{\noindent\hangindent=1em Fortgesetzte Nachrichten. [Ceres. Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 April}\quad\mbox{--- 209}}}
\GaussContentsEntry{\noindent\hangindent=1em Fortgesetzte Nachrichten. [Ceres. Verglichene Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Mai}\quad\mbox{--- 211}}}
\GaussContentsEntry{\noindent\hangindent=1em Fortgesetzte Nachrichten. [Pallas. Elemente I. II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Juni}\quad\mbox{--- 212}}}
\GaussContentsEntry{\noindent\hangindent=1em Fortgesetzte Nachrichten. [Pallas. Elemente III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Juli}\quad\mbox{--- 217}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana [Vergleich mit den Elementen III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Aug.}\quad\mbox{--- 221}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas. Elemente IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Sept. 10}\quad\mbox{--- 223}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres Ferdinandea. [Beobachtungen und Vergleiche]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Juni}\quad\mbox{--- 224}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres Ferdinandea. [Störungen durch Jupiter. Länge und Radiusvektor. Elemente VIII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Okt.}\quad\mbox{--- 224}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana. [Ephemeride]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Okt.}\quad\mbox{--- 226}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres Ferdinandea. [Störung durch Jupiter. Länge, Radiusvektor und Breite]\GaussContentsReference{\mbox{1802 Nov.}\quad\mbox{--- 227}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana. [Abstände der Planeten von der Sonne]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Nov.}\quad\mbox{--- 230}}}
\GaussContentsEntry{\noindent\hangindent=1em Merkurdurchgang vor der Sonne am 3. November 1802\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Dez.}\quad\mbox{--- 231}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas Olbersiana. [Elemente V. und Vergleiche]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Dez.}\quad\mbox{--- 232}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas. Elemente VI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 März 3}\quad\mbox{--- 234}}}
\GaussContentsEntry{\noindent\hangindent=1em Tafeln für die Störungen der Ceres durch Jupiter\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1802 Dez. 26}\quad\mbox{--- 235}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 April u. Mai}\quad\mbox{--- 244}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 Juni}\quad\mbox{--- 244}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen verglichen mit Elementen VI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 Juli}\quad\mbox{--- 245}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres. [Elemente IX.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1803 Sept. u. Okt.}\quad\mbox{--- 245}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres und Pallas. [Pallas Elemente VII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 März}\quad\mbox{--- 246}}}
\GaussContentsEntry{\noindent\hangindent=1em Neuer Komet [von 1804. Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Mai}\quad\mbox{--- 247}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Juno. Elemente I. III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Sept. 30 u. Nov. 12}\quad\mbox{--- 248}}}
\GaussContentsEntry{\noindent\hangindent=1em Über einen Wandelstern. [Juno. Elemente I.)\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Okt.}\quad\mbox{--- 250}}}
\GaussContentsEntry{\noindent\hangindent=1em Einige Nachrichten über den neuen Planeten. [Juno]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Okt. 6}\quad\mbox{--- 253}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{662}\noindent\hangindent=1em Juno. [Elemente II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Nov.}\quad\mbox{Seite 256}}}
\GaussContentsEntry{\noindent\hangindent=1em Beobachtete Sternbedeckung\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Nov.}\quad\mbox{--- 258}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Elemente III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1804 Dez.}\quad\mbox{--- 258}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Elemente IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 Feb.}\quad\mbox{--- 260}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres. [Elemente X.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 März}\quad\mbox{--- 261}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Elemente VIII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 April}\quad\mbox{--- 262}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Elemente V.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 Mai}\quad\mbox{--- 263}}}
\GaussContentsEntry{\noindent\hangindent=1em Erster Komet des Jahres 1805\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Jan.}\quad\mbox{---\textperiodcentered{} 265}}}
\GaussContentsEntry{\noindent\hangindent=1em Zweiter Komet des Jahres 1805\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Jan.}\quad\mbox{--- 266}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres, Pallas, Juno und zweiter Komet von 1805\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 März 14}\quad\mbox{--- 267}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas, Juno\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 März}\quad\mbox{--- 269}}}
\GaussContentsEntry{\noindent\hangindent=1em Zweiter Komet von 1805. [Elliptische Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Mai 20}\quad\mbox{--- 270}}}
\GaussContentsEntry{\noindent\hangindent=1em Zweiter Komet des Jahres 1805. [Vergleich von Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1806 Juli 8}\quad\mbox{--- 275}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Zach}. [Pallas Elemente IX]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Juli 8}\quad\mbox{--- 277}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas Elemente IX. Juno Elemente VI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Juli 30}\quad\mbox{--- 278}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Zach}. [Juno Elemente VI]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Aug. 25}\quad\mbox{--- 279}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Zach}. [Ceres Elemente XI.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Jan. 3}\quad\mbox{--- 280}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Zach}. [Pallas Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 März 10}\quad\mbox{--- 281}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Name von \textsc{Gauss} gegeben]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Mai}\quad\mbox{--- 282}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Vesta Elemente I.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Mai 8}\quad\mbox{--- 283}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Elemente I. II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Juni}\quad\mbox{--- 285}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Vergleiche mit den Elementen II.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Juli}\quad\mbox{--- 288}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Elemente III.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Sept.}\quad\mbox{--- 290}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet 1807. [Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1807 Dez.}\quad\mbox{--- 292}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. Elemente VII.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 23}\quad\mbox{--- 292}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Komet. Pallas Elemente X. Juno Elemente VII.]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 24}\quad\mbox{--- 293}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}[Beobachtungen der Juno, Vesta, Pallas, Jupiterstrabanten]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Juli 23}\quad\mbox{--- 295}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Komet, Vesta: Beobachtungen. Pallas: Elemente X. Juno: Vergleich mit Elementen VII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 25}\quad\mbox{--- 296}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet [von 1807. Beobachtungen.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Feb. 25}\quad\mbox{--- 298}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres Elemente XII.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 März 10}\quad\mbox{--- 299}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet von 1807. [\textsc{Bessel}: Elliptische Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 April 2}\quad\mbox{--- 300}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Vesta: Elemente IV. Juno. Verschied. Beobachtungen]\GaussContentsReference{\mbox{1808 Juni 27}\quad\mbox{--- 301}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta, Juno. Pallas. Ceres\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Juli 4}\quad\mbox{--- 303}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Pallas, Juno, Vesta: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 6}\quad\mbox{--- 305}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno: Elemente VIII.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 25}\quad\mbox{--- 306}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Juno: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Aug. 30}\quad\mbox{--- 307}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta, Ceres, Komet. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Nov. 10}\quad\mbox{--- 308}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Elemente IV.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 April 8}\quad\mbox{--- 309}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Mai 20}\quad\mbox{--- 311}}}
\GaussContentsEntry{\noindent\hangindent=1em Ceres. [Elemente XII. XIII.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Juni 3}\quad\mbox{--- 312}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Pallas, Ceres: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Aug. 14}\quad\mbox{--- 314}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas, Ceres, Vesta\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Aug. 26}\quad\mbox{--- 315}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Vesta: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Feb. 23}\quad\mbox{--- 316}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{663}\noindent\hangindent=1em Pallas. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Febr. 24}\quad\mbox{Seite 317}}}
\GaussContentsEntry{\noindent\hangindent=1em Auszug aus einem Schreiben des Herrn Prof. \textsc{Gauss}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Aug. 17}\quad\mbox{--- 318}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Sept. 2}\quad\mbox{--- 319}}}
\GaussContentsEntry{\noindent\hangindent=1em Neue Pallaselemente\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Okt.}\quad\mbox{--- 320}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Fortgesetzte Nachrichten]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Dez.}\quad\mbox{--- 320}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Fortgesetzte Nachrichten]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Jan. 14}\quad\mbox{--- 322}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Pallas: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Jan. 14}\quad\mbox{--- 325}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Beobachtungen. Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Juni 10}\quad\mbox{--- 325}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{von Lindenau}. [Komet: Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Aug. 3}\quad\mbox{--- 326}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. Komet\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Aug. 17}\quad\mbox{--- 327}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Aug.}\quad\mbox{--- 330}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Juno. Vesta]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{$\left\{\begin{array}{l@{\quad}l}\text{1811 Febr. 10}&\text{— 331}\\\text{1811 Aug. 29}&\text{— 332}\end{array}\right.$}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen. Parabolische Elemente\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 10}\quad\mbox{--- 333}}}
\GaussContentsEntry{\noindent\hangindent=1em Zusatz zu Art. 90 und 100 der Theoria motus corporum coelestium\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 10}\quad\mbox{--- 334}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen. Elemente. Ephemeride]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept.}\quad\mbox{--- 335}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen. Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 21}\quad\mbox{--- 337}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Vergleich von Beobachtungen. Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Okt.}\quad\mbox{--- 338}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtung. Vergleiche]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Nov. 15}\quad\mbox{--- 341}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Verbesserte parabolische Elemente. Neuer Komet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Dez. 19}\quad\mbox{--- 342}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Auffinden des neuen Kometen. Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Dez.}\quad\mbox{--- 343}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Sternbedeckung]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Jan.}\quad\mbox{--- 345}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen des neuen Kometen. \textsc{Nicolai}s Elemente]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1812 Jan. 25}\quad\mbox{--- 345}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen des Kometen und einer Sternbedeckung]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1812 März 1}\quad\mbox{--- 347}}}
\GaussContentsEntry{\noindent\hangindent=1em Beobachtung [von Sternbedeckungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 März 7}\quad\mbox{--- 348}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtung]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 April 15}\quad\mbox{--- 349}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtung]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 April 25}\quad\mbox{--- 349}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Beobachtungen der Pallas und des zweiten Kometen von 1811. \textsc{Nicolai}s Elemente, Sternbedeckungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Mai 5}\quad\mbox{--- 351}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen. \textsc{Nicolai}s Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Aug. 4}\quad\mbox{--- 354}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen. \textsc{Nicolai}s Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Aug. 8}\quad\mbox{--- 356}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas, Juno: Beobachtungen. Juno: Elemente berechnet von \textsc{Wachter}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Aug. 22}\quad\mbox{--- 357}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Beobachtungen. Elemente berechnet von \textsc{Wachter}, Elemente der Pallas und Ceres berechnet von \textsc{Enke}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Sept. 9}\quad\mbox{--- 360}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Beobachtungen. Elemente von \textsc{Enke}. Zweiter Komet von 1811: Elemente von \textsc{Nicolai}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Dez. 24}\quad\mbox{--- 361}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet [von 1813: Beobachtungen und Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 April}\quad\mbox{--- 364}}}
\GaussContentsEntry{\noindent\hangindent=1em Instrumente. [Repetitionskreise von \textsc{Reichenbach}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Mai 10}\quad\mbox{--- 365}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen von \textsc{Olbers}. Elemente von \textsc{Enke}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Juli 5.12}\quad\mbox{--- 368}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Aug. 31}\quad\mbox{--- 368}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Nov. 4}\quad\mbox{--- 369}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Beobachtungen und Elemente X.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Dez. 9}\quad\mbox{--- 370}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}Pallas-Elemente\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Dez. 16}\quad\mbox{--- 372}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{664}\noindent\hangindent=1em Juno. [Beobachtungen und Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Dez. 23}\quad\mbox{Seite 372}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Jan. ,31}\quad\mbox{--- 373}}}
\GaussContentsEntry{\noindent\hangindent=1em Juno. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Jan. 31}\quad\mbox{--- 375}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen und Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Mai 29}\quad\mbox{--- 376}}}
\GaussContentsEntry{\noindent\hangindent=1em Vesta. [Beobachtungen. Elemente von \textsc{Gerling}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Aug. 13}\quad\mbox{--- 377}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Dez. 12}\quad\mbox{--- 379}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet [entdeckt von \textsc{Olbers}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 März 20}\quad\mbox{--- 382}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen und Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 April 8}\quad\mbox{--- 382}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen. Opposition 1814 Okt.]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Febr. 1}\quad\mbox{--- 383}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}[Komet von \textsc{Olbers}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 April 24}\quad\mbox{--- 384}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Parabolische und elliptische Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Juli 3}\quad\mbox{--- 385}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Komet: Beobachtungen. Parebolische und elliptische Elemente. Juno: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Aug. 9}\quad\mbox{--- 387}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen. Elemente von \textsc{Bessel} und \textsc{Nicolai}. Juno: Elemente]\GaussContentsReference{\mbox{1815 Sept. 18}\quad\mbox{--- 389}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas: Opposition für 1817. Juno: Beobachtungen, Opposition und Elemente. Veränderliche Sterne]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1816 Aug. 10}\quad\mbox{--- 392}}}
\GaussContentsEntry{\noindent\hangindent=1em [Sonnenwende und Polarstern beobachtet mit Repetitionskreisen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 Juli 18}\quad\mbox{--- 393}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Mondfinsternis beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 März 17}\quad\mbox{--- 399}}}
\GaussContentsEntry{\noindent\hangindent=1em \hspace{1em}Nordstern und Sonnenwende beobachtet\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 Aug. 15}\quad\mbox{--- 400}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Sternbedeckungen beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 März 8}\quad\mbox{--- 402}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Elemente. Ephemeride]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 März}\quad\mbox{--- 402}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Parabolische Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 April 13}\quad\mbox{--- 403}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Borda}s Kreis\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 März,April}\quad\mbox{--- 404}}}
\GaussContentsEntry{\noindent\hangindent=1em Instrumente. [\textsc{Repsold}s Meridiankreis. Uranus, Saturn, Pallas beobachtet]\GaussContentsReference{\mbox{1818 Aug. 8}\quad\mbox{--- 410}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Pallas, Ephemeride. Instrumente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 Sept. 7}\quad\mbox{--- 414}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen und Elemente von \textsc{Nicolai}. Beobachtungen von \textsc{Enke}. Beobachtungen und Elemente von \textsc{Bessel}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 Febr. 18}\quad\mbox{--- 417}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen und Elemente von \textsc{Encke}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 Mai 24}\quad\mbox{--- 420}}}
\GaussContentsEntry{\noindent\hangindent=1em Instrumente. [\textsc{Reichenbach}s Mittagsfernrohr. Saturn, Vesta, Sterne beobachtet]\GaussContentsReference{\mbox{1819 Okt. 18}\quad\mbox{--- 422}}}
\GaussContentsEntry{\noindent\hangindent=1em Instrumente. [Komet beobachtet. \textsc{Reichenbach}s Mittagsfernrohr und \textsc{Repsold}s Meridiankreis. Nordstern beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819}\quad\mbox{--- 424}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Saturn, Vesta, Pallas, Mars beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 März 21}\quad\mbox{--- 428}}}
\GaussContentsEntry{\noindent\hangindent=1em Meridiankreis [\textsc{Reichenbach}s]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Juni 5}\quad\mbox{--- 429}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Sonne, Sterne beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Sept. 3}\quad\mbox{--- 433}}}
\GaussContentsEntry{\noindent\hangindent=1em Instrument. [\textsc{Hardy}s Tertienuhr. Umgekehrtes Pendel]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Nov. 20}\quad\mbox{--- 435}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 Febr. 10}\quad\mbox{--- 435}}}
\GaussContentsEntry{\noindent\hangindent=1em [Heller Fleck im Mond]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 März 22}\quad\mbox{--- 436}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen. Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 Mai 17}\quad\mbox{--- 437}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode}. [Komet beobachtet. Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 Dez. 26}\quad\mbox{--- 439}}}
\GaussContentsEntry{\noindent\hangindent=1em Mondsbeobachtungen. [Mondssterne]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1822 Febr.}\quad\mbox{--- 441}}}
\GaussContentsEntry{\noindent\hangindent=1em Mondsbeobachtungen. [Mondsterne]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1822 April}\quad\mbox{--- 441}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [\textsc{Encke}s: beobachtet von \textsc{Rümker}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 Febr. 15}\quad\mbox{--- 442}}}
\GaussContentsEntry{\noindent\hangindent=1em Mondsterne\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 Febr.}\quad\mbox{--- 443}}}
\GaussContentsEntry{\noindent\hangindent=1em Fadenintervalle\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 Nov.}\quad\mbox{--- 445}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{665}\noindent\hangindent=1em Sternbedeckung\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 Febr.}\quad\mbox{Seite 448}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode} [Komet von 1824: Beobachtungen und Elemente]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1824 April 21}\quad\mbox{--- 449}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 Juni}\quad\mbox{--- 450}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode} [Pallas, Ceres: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1825 Aug. 5}\quad\mbox{--- 451}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet [\textsc{Biela}s vom Jahre 1826: Vergleich von Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1826 April 10}\quad\mbox{--- 451}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Hardy}s Pendeluhr\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 Juni 26}\quad\mbox{--- 453}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gauss} an \textsc{Bode} [Pallas, Ceres beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 Juli 10}\quad\mbox{--- 454}}}
\GaussContentsEntry{\noindent\hangindent=1em Chronometrische Längenbestimmungen\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 Nov.}\quad\mbox{--- 455}}}
\GaussContentsEntry{\noindent\hangindent=1em Komet. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827 Sept.}\quad\mbox{--- 459}}}
\GaussContentsEntry{\noindent\hangindent=1em Pallas. [Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827 Okt.}\quad\mbox{--- 460}}}
\GaussContentsEntry{\noindent\hangindent=1em Größte Sonnenhöhe\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827}\quad\mbox{--- 460}}}
\GaussContentsEntry{\noindent\hangindent=1em [Sonnenbeobachtungen. Ceres beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1827 Okt. 11}\quad\mbox{--- 461}}}
\GaussContentsEntry{\noindent\hangindent=1em [Ceres beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1829 Juni}\quad\mbox{--- 462}}}
\GaussContentsEntry{\noindent\hangindent=1em [Ceres, Pallas beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1830 Juli 20}\quad\mbox{--- 462}}}
\GaussContentsEntry{\noindent\hangindent=1em [Merkurdurchgang beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1832 Juli 3}\quad\mbox{--- 463}}}
\GaussContentsEntry{\noindent\hangindent=1em [Pallas beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1834 Juli 9}\quad\mbox{--- 463}}}
\GaussContentsEntry{\noindent\hangindent=1em [Sternbedeckung beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1838 Okt. 18}\quad\mbox{--- 463}}}
\GaussContentsEntry{\noindent\hangindent=1em [Sonnenfinsternis beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1839 Mai 30}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Sternbedeckung beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1841 Aug. 5}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet beobachtet von \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1842 Jan. 5}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet: Elemente von \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Jan. 18}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet: Beobachtung]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Febr. 8}\quad\mbox{--- 464}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet: Beobachtungen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Febr. 17}\quad\mbox{--- 465}}}
\GaussContentsEntry{\noindent\hangindent=1em [Mondfinsternis beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Juni 20}\quad\mbox{--- 466}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 1}\quad\mbox{--- 466}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Goldschmidt}s Elemente für den Kometen]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 17}\quad\mbox{--- 467}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 8}\quad\mbox{--- 467}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Aug. 18}\quad\mbox{--- 467}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Sept. 1}\quad\mbox{--- 468}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet beobachtet. Elemente von \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1844 Okt. 15}\quad\mbox{--- 469}}}
\GaussContentsEntry{\noindent\hangindent=1em [Komet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1845 Jan. 25}\quad\mbox{--- 470}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Colla}s Komet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1845 Aug. 7}\quad\mbox{--- 471}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Le Verrier}s Planet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1846 Okt. 22}\quad\mbox{--- 471}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Le Verrier}s Planet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1846 Okt. 22}\quad\mbox{--- 471}}}
\GaussContentsEntry{\noindent\hangindent=1em [Bestimmung des Nadirpunktes]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1846 Okt. 31}\quad\mbox{--- 472}}}
\GaussContentsEntry{\noindent\hangindent=1em [Neptun beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Aug. 15}\quad\mbox{--- 472}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris beobachtet. Elemente von \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Sept. 13}\quad\mbox{--- 473}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Sept. 16}\quad\mbox{--- 474}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Okt. 14}\quad\mbox{--- 474}}}
\GaussContentsEntry{\noindent\hangindent=1em [Iris beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1847 Nov. 8}\quad\mbox{--- 475}}}
\GaussContentsEntry{\noindent\hangindent=1em [Flora beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Jan. 10}\quad\mbox{--- 476}}}
\GaussContentsEntry{\noindent\hangindent=1em [Flora beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Jan. 17}\quad\mbox{--- 476}}}
\GaussContentsEntry{\noindent\hangindent=1em [Flora beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Jan. 29}\quad\mbox{--- 476}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Graham}s Planet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Juni 10}\quad\mbox{--- 477}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{666}\noindent\hangindent=1em [\textsc{Grahm}s Planet beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Juni 10}\quad\mbox{Seite 477}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Graham}s Planet beobachtet. Elemente von \textsc{Goldschmidt}]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Juni 29}\quad\mbox{--- 477}}}
\GaussContentsEntry{\noindent\hangindent=1em [\textsc{Hind}s Stern beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1848 Nov. 2}\quad\mbox{--- 478}}}
\GaussContentsEntry{\noindent\hangindent=1em [Parthenope beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1850 Juni 20}\quad\mbox{--- 478}}}
\GaussContentsEntry{\noindent\hangindent=1em [Victoria beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1850 Nov. 22}\quad\mbox{--- 478}}}
\GaussContentsEntry{\noindent\hangindent=1em [Sonnenfinsternis beobachtet]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1851 Aug. 28}\quad\mbox{--- 479}}}
\GaussContentsEntry{\noindent\hangindent=1em [Psyche]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1852 Juli 27}\quad\mbox{--- 479}}}
\bigskip\Needspace{5\baselineskip}\noindent\textit{Beurteilungen und Anzeigen von Schriften anderer Verfasser.}\par\medskip
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Rohde}: Über die Massen der Planeten\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1805 Oktober}\quad\mbox{--- 483}}}
\GaussContentsEntry{\noindent\hangindent=1em Über \textsc{La Place}s Ausdruck für Höhenmessungen mit dem Barometer\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1806 Mai 18}\quad\mbox{--- 485}}}
\GaussContentsEntry{\noindent\hangindent=1em Nachlass: von \textsc{Lindenau} an \textsc{Gauss}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1806 Feb. 17}\quad\mbox{--- 486}}}
\GaussContentsEntry{\noindent\hangindent=1em Nachlass: von \textsc{Zach} an \textsc{Gauss}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hspace{.6em}\ .\ .\ .}}\GaussContentsReference{\mbox{1807 April 6}\quad\mbox{--- 486}}}
\GaussContentsEntry{\noindent\hangindent=1em Auszug aus einem Schreiben [Über \textsc{Güssmann}: Kometenbahnen]\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1807 März 10}\quad\mbox{--- 486}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Zach}: Tabulae speciales aberrationis et nutationis in ascensionem rectam et in declinationem ad supputandas stellarum fixarum positiones, sive apparentes, sive veras, una cum insigniorum 494 stellarum zodiacalium catalogo novo in specula astronomica Ernestina ad initium anni 1800 constructo, cum aliis tabulis eo spectantibus\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Jan. 2}\quad\mbox{--- 489}}}
\GaussContentsEntry{\noindent\hangindent=1em Connoissance des tems, ou des mouvements célestes à l'usage des astronomes et des navigateurs pour l'an 1808 publiée par le bureau des longitudes. Paris 1806. Pour l'an 1809. Paris 1807\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 April 7}\quad\mbox{--- 492}}}
\GaussContentsEntry{\noindent\hangindent=1em Antoine Cagnoli: Catalogue de 501 étoiles suivi des tables relatives d'Aberration et de Nutation. Modena 1807\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Mai 14}\quad\mbox{--- 496}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pasquich}: Rechenschaft über meine Vorschläge zur Förderung der Astronomie an der königlichen Universitätssternwarte in Ofen\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Mai 28}\quad\mbox{--- 497}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{von} \textsc{Lindenau}: Über den gegenwärtigen Zustand der Sternwarte Seeberg\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1808 Juli 2}\quad\mbox{--- 498}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Laplace}: Exposition du système du monde. Troisième édition. 1808\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1808 Juli 23}\quad\mbox{--- 500}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1810. Berlin 1807\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Sept. 26}\quad\mbox{--- 504}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Picot}: Sur les vingt-une dernières comètes et les nouvelles planètes. Bibliothèque britannique 1808 Mai. Genf\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Okt. 13}\quad\mbox{--- 507}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bouvard}: Tables astronomiques publiées par le bureau des longitudes de France. Nouvelles tables de Jupiter et de Saturne calculées d'après la théorie de M. \textsc{Laplace}, et suivant la division decimale de l'angle droit. Paris 1808\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1808 Nov. 5}\quad\mbox{--- 508}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Jabbo Oltmans}: Conspectus longitudinum et latitudinum geographicarum, per decursum annorum 1799 ad 1804 in plaga aequinoctiali ab \textsc{Alex. de Humboldt} astronomice observatarum, calculo subjecit. Paris und Tübingen \GaussContentsReference{\mbox{1808 Dez. 3}\quad\mbox{--- 509}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Harding}: Neuer Himmelsatlas. Erste Lieferung. 1809. Hamburg bei Perthes \GaussContentsReference{\mbox{1809 April 17}\quad\mbox{--- 510}}}
\GaussContentsEntry{\noindent\hangindent=1em Voyage \textsc{de Humboldt} et \textsc{Bonpland}. Quatrième Partie, Astronomie et Magnetisme. Premier volume, contenant un recueil d'observations astronomiques, d'opérations trigonométriques, et de mésures barométriques, faites pendant le cours d'un voyage aux régions équinoxiales du Nouveau-Continent, depuis 1799 jusqu'en 1803. I. Lieferung 1808. II. Lieferung 1809. Paris und Tübingen\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Juni 10}\quad\mbox{--- 512}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{667}\noindent\hangindent=1em Connoissance des tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs, pour l'an 1810; publiée par le bureau des longitudes. De l'imprimerie impériale 1808. Paris\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Juni 17}\quad\mbox{Seite 515}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{von Lindenau}: Ergebnisse von Untersuchungen über den Durchmesser der Sonne\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Juli 17}\quad\mbox{--- 517}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Rossel}: Voyage de \textsc{Dentrecasteaux}, envoyé à la recherche de la Pérouse. Publié par ordre de Sa Majesté l'Empereur et Roi. Tome second. Paris 1808\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1809 Okt. 21}\quad\mbox{--- 520}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Regner}: Supplementum ad historiam de Parallaxeos Solaris inventione\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1810 Jan. 29}\quad\mbox{--- 523}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{von Lindenau}: [Greenwicher Sonnenbeobachtungen von 1787---1798]\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1810 Juni 16}\quad\mbox{--- 525}}}
\GaussContentsEntry{\noindent\hangindent=1em Connoissance des tems ou des mouvemens célestes à l'usage des astronomes et des navigateurs, pour l'an 1811, publiée par le bureau des longitudes. Paris 1809\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Sept. 24}\quad\mbox{--- 327}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Knitlmayer}: Versuch einer genauen Darstellung des Progressionsverhältnisses der Planeten- und Trabantenabstände von ihren Zentralkörpern. Brünn 1808\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1810 Nov. 10}\quad\mbox{--- 528}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bessel}: Untersuchungen über die scheinbare und wahre Bahn des im Jahr 1807 erschienenen großen Kometen. Königsberg\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Feb. 16}\quad\mbox{--- 530}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Schulze}: Prediger in Polenz: Darstellung des Weltsystems. Ein Leitfaden für den Astronomieunterricht an Schulen. Leipzig 1811\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1811 Feb. 23}\quad\mbox{--- 533}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Seyffer}: Super longitudine geographica speculae astronomicae regiae, quae Monachii est, ex triginta septem defectionibus Solis observatis et ad calculos revocatis nunc primum definita. München 1810\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Mai 18}\quad\mbox{--- 533}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Nouet}: Description de l'Egypte. Tome premier à Paris de l'imprimerie impériale 1809. Mémoire premier. Observations astronomiques, faites en Egypte pendant les années VI, VII et VIII\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Mai 18}\quad\mbox{--- 534}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pasquich}: Epitome elementorum astronomiae sphaerico-calculatoriae.\par\noindent\hangindent=1em\hspace{1em}Pars prima: Elementa theoretica astronomiae sphaerico-calculatoriae.\par\noindent\hangindent=1em\hspace{1em}Pars secunda: Elementa practica astronomiae sphaerico-calculatoriae. Wien 1811\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Sept. 9}\quad\mbox{--- 535}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Klüber}: Die Sternwarte zu Mannheim. Mannheim, Heidelberg 1811\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1811 Dez. 2}\quad\mbox{--- 536}}}
\GaussContentsEntry{\noindent\hangindent=1em Connoissance des tems, etc.\ .\ .\ . pour l'an 1812. Paris 1810\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1811 Dez. 14}\quad\mbox{--- 537}}}
\GaussContentsEntry{\noindent\hangindent=1em D'Aquila: Decouverte de l'orbite de la terre du point central de l'orbite du soleil, leur situation et leur forme; de la section du zodiaque, par le plan de l'équateur, et du mouvement concordant des deux globes. Paris 1806\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Juni 27}\quad\mbox{--- 541}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Harding}: Himmelsatlas. Lieferung III und IV.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Okt. 3}\quad\mbox{--- 541}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gerling}: Methodi projectionis orthographicae usum ad calculos parallacticos facilitandos explicavit, simulque eclipsin solarem die VII. Sept. 1820 apparituram hoc modo tractatam mappaque geographica illustratam tamquam exemplum proposuit. Göttingen\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Nov. 28}\quad\mbox{--- 542}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Esposizione di un nuovo methodo di costruire le tavole astronomiche applicato alle tavole del sole. Mailand 1810.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Dez. 3}\quad\mbox{--- 543}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Zach}: Nouvelles tables d'aberration et de nutation pour quatorze cent \SourceLeaf{668}quatre étoiles, avec une table générale d'aberration pour les planètes et les comètes, précédées d'une instruction qui renferme l'explication de l'usage de ces tables, suivies de plusieurs nouvelles tables destinées à faciliter les calculs astronomiques. Marseille\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1812 Dez. 7}\quad\mbox{Seite 546}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1814. Berlin 1811\par\noindent\hangindent=1em\hspace{1em}Astronomisches Jahrbuch für das Jahr 1815. Berlin 1812\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Feb. 6}\quad\mbox{--- 548}}}
\GaussContentsEntry{\noindent\hangindent=1em Tables astronomiques publiées par le bureau des longitudes de France.\par\noindent\hangindent=1em \textsc{Burckhardt}: Tables de la lune. Paris 1812.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 März 8}\quad\mbox{--- 553}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1813. Paris 1811.\par\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1814. Paris 1812\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Juni 3}\quad\mbox{--- 554}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini} e \textsc{Brioschi}: Effemeridi astronomische di Milano per l'anno bisestile 1812. Milano 1811.\par\noindent\hangindent=1em\hspace{1em}Effemeridi astronomiche di Milano per l'anno 1813\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Juni 14}\quad\mbox{--- 556}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Lindenau}: Investigatio nova orbitae a Mercurio circa Solem descriptae: accedunt tabulae Planetae ex elementis recens correctis et ex theoria gravitatis ill. de la Place constructae\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1813 Juli 5}\quad\mbox{--- 559}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bessel}: Bestimmung der Präzession [Berliner Preisschrift]\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Jan. 31}\quad\mbox{--- 561}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pond}: Beobachtung der Sommersonnenwenden von 1812 und 1813 und der Wintersonnenwende von 1812 an der königlichen Sternwarte in Greenwich. Philosophical Transactions of the Royal Society of London for the Jear 1813\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Feb. 14}\quad\mbox{--- 561}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1816\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 März 10}\quad\mbox{--- 563}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1814\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 März 24}\quad\mbox{--- 566}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Mollweide}: Commentationes mathematico-philologicae tres, sistentes explicationem duorum locorum difficilium, alterius Virgilii, alterius Platonis itemque examinationem duorum mensurarum praeceptorum Columellae. Leipzig 1813'\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1814 Mai 2}\quad\mbox{--- 567}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{De Zach}: L'attraction des montagnes, et ses effets sur les fils à plomb ou sur les niveaux des instrumens d'astronomie,\ .\ .\ .\ . Avignon 1814\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1814 Dez. 31}\quad\mbox{--- 569}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1815\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Jan. 19}\quad\mbox{--- 574}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1817\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 Feb. 18}\quad\mbox{--- 576}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1816\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 März 11}\quad\mbox{--- 581}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Soldner}: Neue Methode zur Reduktion beobachteter Azimute\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 März 23}\quad\mbox{--- 587}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Stefenelli}: Beiträge zur Berechnung beobachteter Azimute\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1815 März 23}\quad\mbox{--- 587}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Piazzi}: Praecipuarum stellarum inerrantium positiones etc. Palermo 1814\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1815 Juni 10}\quad\mbox{--- 590}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Müller}: Berechnung der Sonnenfinsternisse\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1816 Feb. 3}\quad\mbox{--- 591}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno bisestile 1816\GaussContentsLeaders{\mbox{.\ .\ .}}\GaussContentsReference{\mbox{1816 März 23}\quad\mbox{--- 592}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Harding}: Himmelsatlas. Lieferung V.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 Jan. 9}\quad\mbox{--- 593}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1818\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 April 5}\quad\mbox{--- 595}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Schumacher}: De latitudine speculae Manhemiensis. Copenhagen 1816\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1817 Mai 12}\quad\mbox{--- 597}}}
\GaussContentsEntry{\noindent\hangindent=1em Tavole delle parallassi, di altezza e di latitudine calcolate dagli astronomi dell' osservatorio\ .\ .\ . nel collegio Romano. Rom 1816\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1817 Juli 7}\quad\mbox{--- 599}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Carlini}: Effemeridi astronomiche di Milano per l'anno 1817. Mailand 1816\GaussContentsLeaders{\mbox{.}}\GaussContentsReference{\mbox{1817 Sept. 8}\quad\mbox{---\textperiodcentered{} 601}}}
\endgroup
%
\begingroup
\raggedright
\GaussContentsEntry{\SourceLeaf{669}\noindent\hangindent=1em \textsc{Delambre}: Tables écliptiques des satellites de Jupiter, d'après la théorie de M. le marquis de \textsc{Laplace}, etc. Paris 1817\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 März 19}\quad\mbox{Seite 603}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Prosperin}: Bahnen der Nebenplaneten um die Sonne etc.\ .\ .\ . Nova acta regiae societatis scientiarum Upsaliensis\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 Mai 2}\quad\mbox{--- 604}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1820\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1818 Mai 21}\quad\mbox{--- 605}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1820.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 März 11}\quad\mbox{--- 609}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1821\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 Mai 20}\quad\mbox{--- 611}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1821\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1819 Nov. 29}\quad\mbox{--- 615}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Piazzi}: Lezioni elementari di astronomia\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Jan. 6}\quad\mbox{--- 617}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Hallaschka}: Elementa eclipsium, quae potitur tellus etc.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Jan. 29}\quad\mbox{--- 619}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1822\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Feb. 7}\quad\mbox{--- 619}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Gerling}: Sonnenfinsternis 1820 Sept. 7\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1820 Juni 26}\quad\mbox{--- 622}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1823\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1821 Jan. 8}\quad\mbox{--- 625}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Brambilla}: Effemeridi astronomiche di Milano per l'anno 1823\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1823 April 21}\quad\mbox{--- 629}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Bode}: Astronomisches Jahrbuch für das Jahr 1826\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 Jan. 3}\quad\mbox{--- 630}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Pasquich}s Ehrenrettung\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hspace{.6em}\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 März 3}\quad\mbox{--- 634}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1826\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1824 Mai 17}\quad\mbox{--- 638}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Damoiseau}: Tables de la lune etc.\ .\ .\ . Paris 1824\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1825 Feb. 7}\quad\mbox{--- 640}}}
\GaussContentsEntry{\noindent\hangindent=1em Observations astronomiques faites à l'observatoire royal de Paris. Paris 1825\GaussContentsReference{\mbox{1826 Aug. 14}\quad\mbox{--- 641}}}
\GaussContentsEntry{\noindent\hangindent=1em J. F. W. \textsc{Herschel} and \textsc{James} \textsc{South}: Observations of 380 double and triple stars, made in the years 1821, 1822 and 1823. London\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1826 Dez. 18}\quad\mbox{--- 642}}}
\GaussContentsEntry{\noindent\hangindent=1em Astronomical observations made at Göttingen from 1756 to 1761 by \textsc{Tobias Mayer}. Published by order of the commissioners of latitude. London 1826\GaussContentsReference{\mbox{1827 Okt. 6}\quad\mbox{--- 644}}}
\GaussContentsEntry{\noindent\hangindent=1em Connaissance des tems etc.\ .\ .\ . pour l'an 1829\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1828 Jan. 10}\quad\mbox{--- 645}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Moll}: Mercurius in Sole visus. 1832 Mai 5. Utrecht. Amsterdam 1833\GaussContentsLeaders{\mbox{.\ .}}\GaussContentsReference{\mbox{1833 Okt. 21}\quad\mbox{--- 648}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Steinheil}: Preisschrift über zwei neue Photometer\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1835 März 5}\quad\mbox{--- 649}}}
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Beer} und \textsc{Mädler}: Beiträge zur physischen Kenntnis der himmlischen Körper im Sonnensystem. Weimar 1841.\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}}
\GaussContentsEntry{\noindent\hangindent=1em Fragments sur les corps célestes du système solaire. Paris 1840\GaussContentsLeaders{\mbox{.\ .\ .\ .}}\GaussContentsReference{\mbox{1841 Aug. 30}\quad\mbox{--- 652}}}
\par\nointerlineskip
\vbox\bgroup
\hsize=\linewidth\relax
\GaussContentsEntry{\noindent\hangindent=1em \textsc{Beima}: De annulo Saturni. Leyden 1842\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{1842 Dez. 5}\quad\mbox{--- 654}}}
\GaussContentsEntry{\noindent\hangindent=1em \emph{Bemerkungen von Schering}\GaussContentsLeaders{\mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}}\GaussContentsReference{\mbox{}\quad\mbox{--- 654}}}
\begin{center}
\rule{.23\linewidth}{.4pt}\par\bigskip
GÖTTINGEN,\par\medskip
{\small GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-DRUCKEREI}\par\smallskip
{\footnotesize W. FR. KAESTNER.}
\end{center}
\egroup
\endgroup
\clearpage
\endgroup

%% file: gauss_werke_06_notes_english.tex
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small ELLIPTIC ELEMENTS OF PALLAS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\SourceGathering}[1]{\marginpar{\raggedright\scriptsize\bfseries #1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{palladis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\ensuremath{\mathord{\text{\GaussWasy{19}}}}}
\GaussNewcommand{\MeanMotionGlyph}{\mathord{7}}
\providecommand{\LatitudeSymbols}{}
\GaussNewcommand{\ApproxBeta}{\beta}
\GaussNewcommand{\ObservedBeta}{\varbeta}
\GaussNewcommand{\DescendingNode}{\mathord{\text{\GaussWasy{20}}}}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\GaussNewcommand{\Opposition}{\mathord{\text{\GaussWasy{87}}}}
\GaussNewcommand{\MoonLeft}{\mathord{\text{\GaussWasy{37}}}}
\GaussNewcommand{\Mercury}{\mathord{\text{\GaussWasy{39}}}}
\GaussNewcommand{\Earth}{\mathord{\text{\GaussWasy{38}}}}
\GaussNewcommand{\Jupiter}{\mathord{\text{\GaussWasy{88}}}}
\GaussNewcommand{\Taurus}{\mathord{\text{\GaussWasy{93}}}}
\GaussNewcommand{\Virgo}{\mathord{\text{\GaussWasy{96}}}}
\GaussNewcommand{\Aquarius}{\mathord{\text{\GaussWasy{101}}}}
\GaussNewcommand{\Ceres}{\mathord{\text{\GaussGlyph{26B3}{GaussCeres.pdf}}}}
\GaussNewcommand{\Pallas}{\mathord{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}}
\GaussNewcommand{\Juno}{\mathord{\text{\GaussGlyph{26B5}{GaussJuno.pdf}}}}
\GaussNewcommand{\CeresReversed}{\mathord{\text{\reflectbox{\GaussGlyph{26B3}{GaussCeres.pdf}}}}}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}

\selectlanguage{english}
\fancyhead[L]{\small Editorial notes on the sources}
\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 1813 Comet Observations}{nen-cometa1813-sources}\hypertarget{nen-cometa1813-sources}{}\zlabel{nen-cometa1813-sources}
\begin{center}\textbf{Sources for the 1813 Comet Observations}\end{center}
\noindent This AI translation follows Gauss’s Latin text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~25--36, including the title leaf. The paper was presented to the Royal Society of Sciences on 10 September 1813 and printed in vol.~II of the \textit{Commentationes societatis regiae scientiarum Gottingensis recentiores}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Göttingen digitization}.
\par\smallskip\noindent A separate \href{https://www.digitale-sammlungen.de/de/view/bsb10538617?page=517}{German translation from the Latin} appeared in \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, vol.~28, no.~LVIII (Gotha, December 1813), pp.~501--513. The article gives no translator’s name. The volume title credits F.~von Zach as editor. The digitized copy is held by the Bayerische Staatsbibliothek.
\par\smallskip\noindent Terminology was compared with Wilhelm Olbers’s \href{https://www.e-rara.ch/zut/content/titleinfo/449756}{1797 treatise on comet orbits}, held by the ETH Library, and Andreas Kammerer and Mike Kretlow’s \href{https://fg-kometen.vdsastro.de/Publ/kometen_beobachten_2.0.pdf}{\textit{Kometen beobachten}}, March 2010 edition, pp.~252--256.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for A Particular Method for Determining the Elevation of the Pole}{nen-poli1808-sources}\hypertarget{nen-poli1808-sources}{}\zlabel{nen-poli1808-sources}
\begin{center}\textbf{Sources for A Particular Method for Determining the Elevation of the Pole}\end{center}
\noindent This AI translation follows the Latin text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~37--49. It includes the formal title, all seven articles, Gauss’s note on azimuths, and both lecture announcements. The formal title prints \mbox{\textsc{elevationem}}, and the repeated heading prints \mbox{\textsc{elpvationem}}. The two headings have the same meaning in translation. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Göttingen digitization}.
\par\smallskip\noindent For astronomical terminology, see Siegfried Krauter, \textit{Mathematische Erd- und Himmelskunde}, January 2012 version, pp.~24--26.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 1809 Review of Theoria motus}{nen-anzeige1809-sources}\hypertarget{nen-anzeige1809-sources}{}\zlabel{nen-anzeige1809-sources}
\begin{center}\textbf{Sources for the 1809 Review of \textit{Theoria motus}}\end{center}
\noindent This AI translation follows the German text in Gauss’s \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~51 and 53--60. It includes the section title and the review published in \textit{Göttingische gelehrte Anzeigen}, no.~96, 17 June 1809, pp.~945--955. \href{https://www.digitale-sammlungen.de/de/view/bsb10538675?page=947}{First printing at the Bayerische Staatsbibliothek}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent The book preface is a separate text. It is available in Charles Henry Davis’s English translation of \textit{Theoria motus} (Boston, 1857). For modern German orbit-determination terminology, see Ernst Friedrich Maria Jochim, \textit{Satellitenbewegung}, vol.~III, version of 9 February 2022, pp.~342 and 363--364.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 1810 Pallas Review}{nen-anzeige1810-sources}\hypertarget{nen-anzeige1810-sources}{}\zlabel{nen-anzeige1810-sources}
\begin{center}\textbf{Sources for the 1810 Pallas Review}\end{center}
\noindent This AI translation follows the German text in Gauss’s \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~61--64. The review appeared in \textit{Göttingische gelehrte Anzeigen}, no.~198, 13 December 1810, pp.~1969--1973. \href{https://www.digitale-sammlungen.de/de/view/bsb10538678?page=939}{First printing at the Bayerische Staatsbibliothek}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent The review discusses the Latin paper on Pallas’s elliptic elements, presented on 25 November 1810. It has its own tables of the four sets of elements and six pairs of differences.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 1814 Comet Review}{nen-anzeige1814-sources}\hypertarget{nen-anzeige1814-sources}{}\zlabel{nen-anzeige1814-sources}
\begin{center}\textbf{Sources for the 1814 Comet Review}\end{center}
\noindent This AI translation follows the German text in Gauss’s \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~65--67. The review appeared in \textit{Göttingische gelehrte Anzeigen}, no.~3, 3 January 1814, pp.~25--28. \href{https://www.digitale-sammlungen.de/de/view/bsb10538685?page=31}{First printing at the Bayerische Staatsbibliothek}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent The collected text dates the observatory’s observations from 9 to 25 April. The first printing gives 7 to 25 April. In both editions the example at the end uses observations from 7, 14 and 21 April.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 1808 Review on Pole Elevation}{nen-anzeige1808-sources}\hypertarget{nen-anzeige1808-sources}{}\zlabel{nen-anzeige1808-sources}
\begin{center}\textbf{Sources for the 1808 Review on Pole Elevation}\end{center}
\noindent This AI translation follows the German review in Gauss’s \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~68--69. The review appeared in \textit{Göttingische gelehrte Anzeigen}, no.~195, 5 December 1808, pp.~1945--1947. \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001951/full/1200,/0/default.jpg}{First printing}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent The review concerns Gauss’s \textit{Methodus peculiaris elevationem poli determinandi}, the lecture programme reproduced earlier in this volume. See also Siegfried Krauter, \textit{Astronomie} (January 2012), pp.~24--26, for modern terminology concerning sidereal time and pole elevation.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Calculation of Easter (1800)}{nen-osterfest1800-sources}\hypertarget{nen-osterfest1800-sources}{}\zlabel{nen-osterfest1800-sources}
\begin{center}\textbf{Sources for Calculation of Easter (1800)}\end{center}
\noindent This AI translation follows Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~73--79, including the general rules and the handwritten remark printed at the end. The first printing appeared in Franz Xaver von Zach’s \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, vol.~2, August 1800, article~XV, pp.~121--130, under the name Doctor Gaus in Braunschweig. \href{https://www.digitale-sammlungen.de/de/view/bsb10538594?page=127}{First printing}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent The first printing gives 9 possible values of $a$ on p.~123 and lists 0 through 18 across pp.~123--124. The collected note gives 19. The first printing expressly excludes 1700 when counting leap years (p.~126). The collected text specifies inclusion of the given year if it is a leap year. For the Gregorian calendar through 1699, the first printing gives $M=12$, $N=2$ (p.~128). The collected text gives $M=22$, $N=2$ (p.~78).
\par\smallskip\noindent A short English rendering of the three initial instructions and result appears in Eric S. Roberts’s \textit{Programming Abstractions in C++}, Figure~2-18, \href{https://tfetimes.com/wp-content/uploads/2015/04/Prog-in-Cpp.pdf}{Spring 2012}, p.~119, and \href{https://web.stanford.edu/dept/cs_edu/resources/textbook/Reader-Beta-2012.pdf}{Autumn 2012}, pp.~118--119 (exercise~8 and figure). For calendar terminology and the distinct later rules, see Reinhold Bien, \href{https://doi.org/10.1007/s00407-004-0078-5}{\textit{Gauß and Beyond: The Making of Easter Algorithms}}, \textit{Archive for History of Exact Sciences} 58 (2004), pp.~439--452, especially pp.~439--442.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Calculation of Passover (1802)}{nen-osterfest1802-sources}\hypertarget{nen-osterfest1802-sources}{}\zlabel{nen-osterfest1802-sources}
\begin{center}\textbf{Sources for Calculation of Passover (1802)}\end{center}
\noindent This AI translation follows Gauss’s \textit{Berechnung des jüdischen Osterfestes} in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~80--81. The first printing appeared in Franz Xaver von Zach’s \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, vol.~5, May 1802, article~XLVI, pp.~435--437, under the name Dr.~Gauss in Braunschweig. \href{https://www.digitale-sammlungen.de/de/view/bsb10538597?page=447}{First printing}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent The title and text use \textit{Passover} for Gauss’s \textit{jüdisches Osterfest}. The English rendering retains the calendar terms and numerical forms in the collected edition, including the example’s extended March dates. For modern German usage see Barbara Staudinger, \href{https://www.jmw.at/news/die_pessach-formel}{\textit{Die Pessach-Formel}}, Jüdisches Museum Wien, 27 March 2025.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Further Remarks on Easter (1807)}{nen-osterfest1807-sources}\hypertarget{nen-osterfest1807-sources}{}\zlabel{nen-osterfest1807-sources}
\begin{center}\textbf{Sources for Further Remarks on Easter (1807)}\end{center}
\noindent This AI translation follows Gauss’s \textit{Noch etwas über die Bestimmung des Osterfestes} in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~82--86. The first printing appeared in \textit{Braunschweigisches Magazin}, vol.~20, 12 September 1807, cols.~589--596, under the name Dr.~Gauss. \href{https://www.digitale-sammlungen.de/de/view/bsb10531610?page=303}{First printing}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent In the worked example for 1801, the first printing gives 90 and 7300 in the fourth-rule table (col.~592), where the collected text gives 48 and 7258 (p.~84). Both printings give 6 as the resulting fourth remainder. The collected text supplies the bracketed references to pp.~75, 78 and 80 of this volume. For a study of the successive versions of the Easter rules, see Reinhold Bien, \href{https://doi.org/10.1007/s00407-004-0078-5}{\textit{Gauß and Beyond: The Making of Easter Algorithms}}, \textit{Archive for History of Exact Sciences} 58 (2004), pp.~439--452, especially pp.~441--443.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Heliocentric Rules (1802)}{nen-vorschriften1802-sources}\hypertarget{nen-vorschriften1802-sources}{}\zlabel{nen-vorschriften1802-sources}
\begin{center}\textbf{Sources for the Heliocentric Rules (1802)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~87--93. The first printing appeared in the June 1802 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~5, pp.~540--546, under the name Dr.~Gauss in Braunschweig. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538597?page=556}{First printing}.
\par\smallskip\noindent The journal denotes the Sun’s longitude by \(V\), whereas the collected text uses \(\odot\). In worked calculation \(6^{0}\), the journal prints an \(n\) after the complement of \(\log\cos i\) (p.~544). The collected text gives \(0.0075025\) without that mark (p.~91). The edition here follows the collected reading.
\par\smallskip\noindent A reprint is in Appendix IV, pp.~42--45, of \href{https://gdz.sub.uni-goettingen.de/id/PPN60187157X}{Carl Haase’s German translation of \textit{Theoria motus}} (Hannover, 1865). For Gauss’s related treatment and reference back to the journal article, see Article~74, pp.~89--91, in \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=113}{Charles Henry Davis’s English translation of \textit{Theoria motus}} (Boston, 1857).
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Geocentric Positions of the Planets (1804)}{nen-bemerkungen1804-sources}\hypertarget{nen-bemerkungen1804-sources}{}\zlabel{nen-bemerkungen1804-sources}
\begin{center}\textbf{Sources for Geocentric Positions of the Planets (1804)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~94--105, including the handwritten remarks printed at the end. The paper first appeared as article L in the May 1804 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~9, pp.~385--400. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=421}{First printing}.
\par\smallskip\noindent The collected text gives \(x-X\) as the denominator in the formula for \(\operatorname{tang}\alpha\) (p.~96). The first printing has \(x-Z\) (p.~387), as does the reprint in Appendix VII, pp.~53--58, of \href{https://gdz.sub.uni-goettingen.de/id/PPN60187157X}{Carl Haase’s German translation of \textit{Theoria motus}} (Hannover, 1865). In the collected handwritten remarks, \textit{in plano ipsius} \(Z\) means “in the plane of \(Z\).”
\par\smallskip\noindent Gauss treats the related problem in Articles~53--57, pp.~60--66, of \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=89}{\textit{Theoria motus}, translated by Charles Henry Davis} (Boston, 1857). Article~56, p.~65, refers back to the May 1804 paper as another solution.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for On the Limits of the Geocentric Positions of the Planets (1804)}{nen-grenzen1804-sources}\hypertarget{nen-grenzen1804-sources}{}\zlabel{nen-grenzen1804-sources}
\begin{center}\textbf{Sources for On the Limits of the Geocentric Positions of the Planets (1804)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~106--118, including the three tables for Pallas and Ceres. The paper first appeared as article XIV in the August 1804 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~10, pp.~173--191. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=181}{First printing}.
\par\smallskip\noindent Gauss’s two references to his May 1804 paper point to pp.~98 and 100 of this volume. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=421}{May first printing} is vol.~9, article L, pp.~385--400, with the corresponding references at pp.~385\,ff.\ and 394.
\par\smallskip\noindent For orbital terminology, see Gauss’s \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=28}{\textit{Theory of the Motion of the Heavenly Bodies}, translated by Charles Henry Davis} (Boston, 1857), Book I, Section I, Arts.~1--3 and the opening of Art.~4, and Ernst Friedrich Maria Jochim’s \href{https://elib.dlr.de/94028/1/SAB-III-gesamt-2022-02-09.pdf#page=74}{\textit{Satellitenbewegung}, Band III} (PDF dated 9 February 2022), pp.~60--63.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for The Zodiac of Juno (1805)}{nen-zodiacus1805-sources}\hypertarget{nen-zodiacus1805-sources}{}\zlabel{nen-zodiacus1805-sources}
\begin{center}\textbf{Sources for The Zodiac of Juno (1805)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~119--121, including the complete table. The paper first appeared as article XX in the March 1805 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~11, pp.~225--228. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=237}{First printing}.
\par\smallskip\noindent The supplement refers to Gauss’s paper on the limits of the geocentric positions of the planets, on pp.~106--118 of the collected volume. The paper’s \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=181}{first printing} is vol.~10, article XIV, pp.~173--191, in the August 1804 issue.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for General Tables for Aberration and Nutation (1808)}{nen-aberration1808-sources}\hypertarget{nen-aberration1808-sources}{}\zlabel{nen-aberration1808-sources}
\begin{center}\textbf{Sources for General Tables for Aberration and Nutation (1808)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~123--128, including the three tables, the directions for using them, and the example for $\alpha$ Cygni. The paper first appeared as article XX in the April 1808 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~17, pp.~312--317. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=318}{First printing}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for On a Problem of Spherical Astronomy (1808)}{nen-sphaerisch1808-sources}\hypertarget{nen-sphaerisch1808-sources}{}\zlabel{nen-sphaerisch1808-sources}
\begin{center}\textbf{Sources for On a Problem of Spherical Astronomy (1808)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~129--140. The first printing appeared as article XXXV in the October 1808 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~18, pp.~277--293. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=299}{First printing}.
\par\smallskip\noindent William Chauvenet discusses Gauss’s practical remarks and recasts his worked example in \href{https://archive.org/details/amanualspherica06chaugoog/page/n291/mode/1up}{\textit{A Manual of Spherical and Practical Astronomy}}, vol.~I, \textit{Spherical Astronomy} (Philadelphia and London, 1863), pp.~283 and 285.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to von Lindenau, 30 November 1808}{nen-lindenau1808nov-sources}\hypertarget{nen-lindenau1808nov-sources}{}\zlabel{nen-lindenau1808nov-sources}
\begin{center}\textbf{Sources for Gauss to von Lindenau, 30 November 1808}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German letter in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~141--145, including its handwritten remark. The \href{https://archive.org/details/bub_gb_caMAAAAAMAAJ/page/n91/mode/1up}{first printing}, article V of the January 1809 issue of Franz Xaver von Zach’s \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, vol.~19, pp.~85--92, contains a note signed v.~L. on p.~86 and Gauss’s list of misprints in his October paper on p.~90. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent Joseph-Jérôme de Lalande describes Cagnoli’s method and its numerical example in \href{https://doi.org/10.3931/e-rara-9241}{\textit{Astronomie}}, 3rd ed., vol.~III (Paris, 1792), arts.~3259--3261. The logarithmic tables Gauss mentions are Michael Taylor’s \href{https://doi.org/10.3931/e-rara-9132}{\textit{Tables of Logarithms}} (London, 1792), with preface and instructions by Nevil Maskelyne. Franz Brünnow treats Gauss’s method with his own example in \href{https://archive.org/details/bub_gb_sAA5AAAAMAAJ/page/n306/mode/1up}{\textit{Lehrbuch der sphärischen Astronomie}} (Berlin, 1851), §20, and in his English translation from the second German edition, \href{https://archive.org/details/sphericalastro00brhurich/page/n328/mode/1up}{\textit{Spherical Astronomy}} (London, 1865), §20.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to von Lindenau, 30 August 1808}{nen-lindenau1808aug-sources}\hypertarget{nen-lindenau1808aug-sources}{}\zlabel{nen-lindenau1808aug-sources}
\begin{center}\textbf{Sources for Gauss to von Lindenau, 30 August 1808}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~146--147, including the sextant note. The passage is on pp.~271--273 of article XXXIV, \textit{Auszug aus einem Schreiben des Herrn Professors Gauss}, in the \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=293}{September 1808 issue} of Franz Xaver von Zach’s \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, vol.~18, pp.~269--273. The journal’s note on p.~271 announces the paper on spherical astronomy in the \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=299}{following issue}. The collected text prints \textit{Reispiel} where the journal has \textit{Beyspiel}, meaning “example”. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected German text}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Outline of Orbit Determination (1809)}{nen-summarische1809-sources}\hypertarget{nen-summarische1809-sources}{}\zlabel{nen-summarische1809-sources}
\begin{center}\textbf{Sources for the Outline of Orbit Determination (1809)}\end{center}
\noindent This AI translation of Carl Friedrich Gauss's German paper follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~148--165. It includes all nine articles, Bernhard von Lindenau's signed introductory note and Gauss's four notes. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538610?page=203}{first printing} appeared as article XVII in the September 1809 issue of Franz Xaver von Zach's \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, vol.~20, pp.~197--224.
\par\smallskip\noindent Gauss's reference to Wilhelm Olbers's \textit{Abhandlung über die leichteste und bequemste Methode die Bahn eines Cometen aus einigen Beobachtungen zu berechnen} (Weimar, 1797) is to \href{https://www.e-rara.ch/zut/content/pageview/449839}{p.~45, §38}. For the integration formulas, see the postscript to Roger Cotes's \textit{De methodo differentiali Newtoniana}, in \textit{Harmonia mensurarum}, edited and expanded by Robert Smith (Cambridge, 1722), \href{https://www.e-rara.ch/zut/content/pageview/1256011}{pp.~32--33}. The first printing refers to \href{https://www.e-rara.ch/zut/content/pageview/142894}{p.~87} of Gauss's \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium} (Hamburg, 1809), where Article~83 begins. The collected text cites that article.
\par\smallskip\noindent A separate \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/ALL_Gauss_1809_Summarische.pdf}{English version}, with no translator named, is available from Jiří Tůma's Aplikace21 course at Charles University.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Table for the Correction to Noon (1811)}{nen-mittags1811-sources}\hypertarget{nen-mittags1811-sources}{}\zlabel{nen-mittags1811-sources}
\begin{center}{\textbf{Sources for the Table for the Correction to Noon (1811)}}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss's German text in the \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~166--171. It includes the March 1811 letter, the worked example and the three pages of the table in the collected edition.
\par\smallskip\noindent The \href{https://www.digitale-sammlungen.de/en/view/bsb10538612?page=411}{first printing} appeared as article XXXIV, \textit{Auszug aus einem Schreiben des Herrn Professor Gauß}, in the April 1811 issue of the \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~23, pp.~401--409. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538612?page=414}{table on pp.~404--409} credits Christian Ludwig Gerling with the calculations. The first printing dates the example 2 March. The collected edition gives 20 March.
\par\smallskip\noindent The tables by von Zach mentioned in the letter appear in the \href{https://www.digitale-sammlungen.de/en/view/bsb10538612?page=65}{January issue of the same volume}, after p.~56.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Table for the Sun’s Coordinates (1812)}{nen-sonnen1812-sources}\hypertarget{nen-sonnen1812-sources}{}\zlabel{nen-sonnen1812-sources}
\begin{center}\textbf{Sources for the Table for the Sun’s Coordinates (1812)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in the \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~172--180. It includes the worked example, the epochs, the Sun’s coordinates and their secular changes.
\par\smallskip\noindent The \href{https://www.digitale-sammlungen.de/en/view/bsb10538614?page=29}{first printing} appeared as article~II, \textit{Über die Tafel für die Sonnen-Coordinaten in Beziehung auf den Äquator}, in the January 1812 issue of the \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, edited by Franz Xaver von Zach, vol.~25, pp.~23--36. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538614?page=34}{tables on pp.~28--36} credit \href{https://www.deutsche-biographie.de/gnd134127897.html#ndbcontent}{Friedrich Ludwig Wachter} with the calculations. Gauss’s example uses the time of an observation by von Zach and gives values independently calculated by von Lindenau.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for A New Prospect for Extending the Scope of Astronomy (1813)}{nen-aussicht1813-sources}\hypertarget{nen-aussicht1813-sources}{}\zlabel{nen-aussicht1813-sources}
\begin{center}\textbf{Sources for A New Prospect for Extending the Scope of Astronomy (1813)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German text in the \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~181--184. It includes all three of Gauss’s notes.
\par\smallskip\noindent The first printing \href{https://ds.ub.uni-bielefeld.de/viewer/api/v1/records/2319262_013/files/images/00000197.tif/full/1250,/0/default.jpg}{opens on p.~163} and runs through p.~170 of the \textit{Neues Göttingisches Taschenbuch zum Nutzen und Vergnügen für das Jahr 1813}, published by Heinrich Dieterich in Göttingen. The Universitätsbibliothek Bielefeld provides the digitized copy.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Refraction Tables (1822)}{nen-refraction1822-sources}\hypertarget{nen-refraction1822-sources}{}\zlabel{nen-refraction1822-sources}
\begin{center}\textbf{Sources for Refraction Tables (1822)}\end{center}
\noindent This AI translation follows \textit{Refractionstafeln} in the \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~185--190. It includes Heinrich Christian Schumacher’s introduction and all three tables, printed across five pages.
\par\smallskip\noindent Schumacher presents a recasting by Carl Friedrich Gauss of part of Friedrich Wilhelm Bessel’s refraction table. The collected edition identifies the original publication as the first issue of \textit{Sammlung von Hülfstafeln}, edited by H.~C.~Schumacher (Copenhagen, 1822).
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher (1 April 1843)}{nen-schumacher18430401-sources}\hypertarget{nen-schumacher18430401-sources}{}\zlabel{nen-schumacher18430401-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher (1 April 1843)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German letter to Heinrich Christian Schumacher of 1 April 1843 in the \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~191--193.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049445_00162/full/1600,/0/default.jpg}{first printing} appeared in \textit{Astronomische Nachrichten}, edited by H.~C.~Schumacher, vol.~20, no.~474 (Altona, 1843), cols.~299--300. The same issue contains the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049445_00158/full/1450,/0/default.jpg}{letter from Johann Gottfried Galle}, dated 25 March 1843, with the orbital elements cited by Gauss (cols.~291--292). Both journal scans are from the Bayerische Staatsbibliothek.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher (23 November 1847)}{nen-schumacher18471123-sources}\hypertarget{nen-schumacher18471123-sources}{}\zlabel{nen-schumacher18471123-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher (23 November 1847)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s German letter to Heinrich Christian Schumacher of 23 November 1847 in the \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~194--196.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00009/full/1450,/0/default.jpg}{first printing} appeared in \textit{Astronomische Nachrichten}, edited by H.~C.~Schumacher, vol.~27, no.~625, cols.~1--4. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00016/full/1450,/0/default.jpg}{issue is dated} 29 January 1848 at Altona. After Gauss’s signature the journal prints Carl Wolfgang Benjamin Goldschmidt’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00010/full/1450,/0/default.jpg}{\textit{Zodiakus der Iris}} as a separate table. Goldschmidt’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00128/full/1450,/0/default.jpg}{second set of orbital elements for Iris} appeared in vol.~26, no.~615, cols.~239--240, in the issue dated 30 October 1847. The journal scans are from the Bayerische Staatsbibliothek.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the December 1801 Ceres Report}{nen-ceres180112-sources}\hypertarget{nen-ceres180112-sources}{}\zlabel{nen-ceres180112-sources}
\begin{center}\textbf{Sources for the December 1801 Ceres Report}\end{center}
\noindent This AI translation follows the German text in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~199--204. Franz Xaver von Zach reports Gauss’s calculations and comments.
\par\smallskip\noindent Von Zach’s \href{https://archive.org/download/bub_gb_8mY7AQAAIAAJ/page/n544.jpg}{original article}, no.~LVII, appeared in the December 1801 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~IV, pp.~638--649. The text reproduced in the \textit{Werke} begins with the \href{https://archive.org/download/bub_gb_8mY7AQAAIAAJ/page/n545.jpg}{paragraph on p.~639} and runs through the \href{https://archive.org/download/bub_gb_8mY7AQAAIAAJ/page/n555.jpg}{end on p.~649}. The heading in the \textit{Werke} gives vol.~III. The journal scans are from the University of California copy digitized by Google and held online by the Internet Archive.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the February 1802 Ceres Report}{nen-ceres180202-sources}\hypertarget{nen-ceres180202-sources}{}\zlabel{nen-ceres180202-sources}
\begin{center}\textbf{Sources for the February 1802 Ceres Report}\end{center}
\noindent This AI translation follows the German excerpt in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~204--205. Franz Xaver von Zach quotes Carl Friedrich Gauss and Heinrich Wilhelm Matthias Olbers in his account of the recovery of Ceres.
\par\smallskip\noindent Von Zach’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00178/full/1450,/0/default.jpg}{original article}, no.~XX, appeared in the February 1802 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~V, pp.~170--184. The excerpt begins with \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00187/full/1450,/0/default.jpg}{Gauss’s remarks on p.~179} and ends with \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00189/full/1450,/0/default.jpg}{Olbers’s remarks on p.~181}. The article itself continues to \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00192/full/1450,/0/default.jpg}{p.~184}. The journal scans are from the Bayerische Staatsbibliothek.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the March 1802 Ceres Report}{nen-ceres180203-sources}\hypertarget{nen-ceres180203-sources}{}\zlabel{nen-ceres180203-sources}
\begin{center}\textbf{Sources for the March 1802 Ceres Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~205--209. It includes Gauss’s quoted remarks, orbital calculations, tables and ephemeris, together with von Zach’s text and note.
\par\smallskip\noindent Von Zach’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00273/full/1450,/0/default.jpg}{article XXIX} appeared in the March 1802 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~V, pp.~263--282. The collected excerpt begins with \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00277/full/1450,/0/default.jpg}{Gauss’s letter on p.~267} and ends with his \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00290/full/1450,/0/default.jpg}{remarks on p.~280}. The journal scans are from the Bayerische Staatsbibliothek.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the April 1802 Ceres Report}{nen-ceres180204-sources}\hypertarget{nen-ceres180204-sources}{}\zlabel{nen-ceres180204-sources}
\begin{center}\textbf{Sources for the April 1802 Ceres Report}\end{center}
\noindent This AI translation follows the German excerpt in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~209--210. Franz Xaver von Zach reports on Ceres and presents calculations by Carl Friedrich Gauss and diameter observations by Johann Hieronymus Schröter.
\par\smallskip\noindent Von Zach’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00391/full/1450,/0/default.jpg}{original article}, no.~XL, appeared in the April 1802 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~V, pp.~379--404. The collected text draws on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00401/full/1450,/0/default.jpg}{pp.~389--390} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00414/full/1450,/0/default.jpg}{pp.~402--404}. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00416/full/1450,/0/default.jpg}{last page} also contains the end of the original article. Journal scans from the Bayerische Staatsbibliothek.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the May 1802 Ceres Report}{nen-ceres180205-sources}\hypertarget{nen-ceres180205-sources}{}\zlabel{nen-ceres180205-sources}
\begin{center}\textbf{Sources for the May 1802 Ceres Report}\end{center}
\noindent This AI translation follows the German excerpt in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~211. Franz Xaver von Zach reports on Ceres, comparing the Seeberg and Greenwich observations with calculations by Carl Friedrich Gauss.
\par\smallskip\noindent Von Zach’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00474/full/1450,/0/default.jpg}{original article}, no.~XLIX, appeared in the May 1802 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~V, pp.~462--481. The collected excerpt spans \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00485/full/1450,/0/default.jpg}{pp.~473}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00486/full/1450,/0/default.jpg}{474}. The earlier remark about the time minute of the 19 February observation appears on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00479/full/1450,/0/default.jpg}{p.~467}. The article ends on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00493/full/1450,/0/default.jpg}{p.~481}. Journal scans from the Bayerische Staatsbibliothek.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the June 1802 Pallas Report}{nen-pallas180206-sources}\hypertarget{nen-pallas180206-sources}{}\zlabel{nen-pallas180206-sources}
\begin{center}\textbf{Sources for the June 1802 Pallas Report}\end{center}
\noindent This AI translation follows the German excerpt in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~212--216. Franz Xaver von Zach reports on the discovery of Pallas by Heinrich Wilhelm Matthias Olbers. The excerpt contains calculations by Carl Friedrich Gauss and quotes from one of his letters.
\par\smallskip\noindent Von Zach’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00607/full/1450,/0/default.jpg}{original article}, no.~LX, appeared in the June 1802 issue of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~V, pp.~591--606. The excerpt follows pp.~591--600 and resumes with the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00624/full/1450,/0/default.jpg}{ephemeris on p.~606}. The reference to the unsuccessful circular fit leads to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00498/full/1450,/0/default.jpg}{preceding issue, p.~486}. The first and second sets of elements are compared with observations on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00610/full/1450,/0/default.jpg}{p.~594} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00614/full/1450,/0/default.jpg}{p.~596}.
\par\smallskip\noindent In the first comparison, the collected edition gives the right-ascension difference for Olbers’s 1 May observation as \(+20.0\). The journal gives \(+5.0\). The later orbital arc is \(7^{\circ} 26^{\prime}\) in the collected edition and \(7^{\circ} 23^{\prime}\) \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00611/full/1450,/0/default.jpg}{in the journal}. The translation follows the collected figures. Its English rendering of the clause about the parallax calculation on p.~214 takes \textit{einfachen} in the apparent sense of \textit{einfacher}. The break before the ephemeris follows the collected excerpt after the paragraph on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00618/full/1450,/0/default.jpg}{p.~600}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the July 1802 Pallas Report}{nen-pallas180207-sources}\hypertarget{nen-pallas180207-sources}{}\zlabel{nen-pallas180207-sources}
\begin{center}\textbf{Sources for the July 1802 Pallas Report}\end{center}
\noindent This AI translation follows the German excerpt in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~217--220. Franz Xaver von Zach reports on Pallas, discovered by Heinrich Wilhelm Matthias Olbers. The excerpt contains calculations by Gauss and quotes his letter of 26 June.
\par\smallskip\noindent Von Zach’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00077/full/1450,/0/default.jpg}{original article}, no.~X, appeared in \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~VI, July 1802, pp.~71--96. The collected excerpt begins with the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00086/full/1450,/0/default.jpg}{letter on p.~80}, resumes with the third set of orbital elements on p.~83 and concludes with the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00100/full/1450,/0/default.jpg}{discussion of diameters on pp.~94--95}.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00090/full/1450,/0/default.jpg}{journal, p.~84}, cites Ceres elements VII for the mean motion and gives \(+0{,}7\) and \(0\) as the right-ascension differences for 5 and 7 April. The collected edition cites IV and gives \(+0.\) and \(0.7\). Both translations follow the collected edition.
\par\smallskip\noindent The paper by \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00562/full/1450,/0/default.jpg}{Prof.\ Wurm} cited in the letter is on planetary masses (June 1802, pp.~546--570). The separate paper by \href{https://doi.org/10.1098/rstl.1802.0010}{William Herschel} is \textit{Observations on the Two Lately Discovered Celestial Bodies} (1802, pp.~213--232).
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the August 1802 Pallas Report}{nen-pallas180208-sources}\hypertarget{nen-pallas180208-sources}{}\zlabel{nen-pallas180208-sources}
\begin{center}\textbf{Sources for the August 1802 Pallas Report}\end{center}
\noindent This AI translation follows the German excerpt in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~221--222. Franz Xaver von Zach reports on Pallas and quotes Carl Friedrich Gauss and Heinrich Wilhelm Matthias Olbers.
\par\smallskip\noindent Von Zach’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00195/full/1450,/0/default.jpg}{original article}, no.~XVIII, appeared in \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), vol.~VI, August 1802, pp.~187--196. The collected excerpt starts on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00200/full/1450,/0/default.jpg}{p.~192} with the reports from Vilna, Prague, Kremsmünster and Padua. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00201/full/1450,/0/default.jpg}{Milan comparison} refers back to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00079/full/1450,/0/default.jpg}{observations in the July issue, p.~73}. The continuation of the July \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00091/full/1450,/0/default.jpg}{ephemeris} is printed in the journal on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00204/full/1450,/0/default.jpg}{p.~196}. The collected editor gives a bracketed note in its place.
\par\smallskip\noindent The journal tables omit the mean-time columns. The last Milan declination difference reads \(+1{,}4\) in the journal and \(-1.4\) in the collected edition. In the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00202/full/1450,/0/default.jpg}{Bremen table}, the journal labels the second calculated column northern declination. The collected edition labels both calculated columns right ascension. The translations follow the collected reading in each case.
\par\smallskip\noindent \href{https://doi.org/10.1098/rstl.1802.0010}{William Herschel’s paper}, pp.~216--217, describes his observations on 22 April. A separate English rendering of part of the diameter discussion appears in \href{https://doi.org/10.1007/978-3-319-07614-0_14}{Clifford J.\ Cunningham and Wayne Orchiston, section~6.2}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s September 1802 Letter to Bode}{nen-bode18020910-sources}\hypertarget{nen-bode18020910-sources}{}\zlabel{nen-bode18020910-sources}
\begin{center}\textbf{Sources for Gauss’s September 1802 Letter to Bode}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Johann Elert Bode of 10 September 1802 as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~223.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00237/full/1450,/0/default.jpg}{original printing} is on pp.~227--229 of Bode’s \href{https://wwwadd.zah.uni-heidelberg.de/publikationen/baj/baj1805/baj1805.htm}{\textit{Astronomisches Jahrbuch für das Jahr 1805}} (Berlin, 1802). The letter gives the elements used for the Pallas ephemeris, discusses the planet’s brightness and includes a note comparing the predictions of elements III. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00238/full/1450,/0/default.jpg}{footnote on p.~228} is signed G. in the yearbook.
\par\smallskip\noindent The yearbook prints the ephemeris, with the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00239/full/1450,/0/default.jpg}{opposition times on p.~229}. The collected edition gives a bracketed description of the ephemeris and retains the two opposition lines. Both translations follow this collected scope and retain the unitless fields of the inclination row.
\par\smallskip\noindent Translation and typesetting produced by AI. Yearbook scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the June 1802 Ceres Report}{nen-ceres180206-sources}\hypertarget{nen-ceres180206-sources}{}\zlabel{nen-ceres180206-sources}
\begin{center}\textbf{Sources for the June 1802 Ceres Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report on Ceres as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~224. Von Zach reports on Gauss’s comparison with the observations and his calculation of the opposition.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00592/full/1450,/0/default.jpg}{June 1802 first printing} is article LIX of the \textit{Monatliche Correspondenz}, vol.~V, pp.~576--590. The collected passage runs from the paragraph introducing Gauss’s comparison and the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00598/full/1450,/0/default.jpg}{twelve-row table on p.~582} through the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00599/full/1450,/0/default.jpg}{opposition paragraph on p.~583}.
\par\smallskip\noindent The collected table includes a Seeberg mean-time column and labels the differences R—B. On 1 and 2 April its calculated declinations read \(18\ 3\ 20.6\) and \(18\ 5\ 6.2\), where the journal gives \(18\ 3\ 20{,}0\) and \(18\ 5\ 0{,}2\). On 5 April its calculated right ascension reads \(179\ 40\ 15.6\), where the journal gives \(179\ 40\ 15{,}0\). The translation follows the collected edition.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the October 1802 Ceres Report}{nen-ceres180210-sources}\hypertarget{nen-ceres180210-sources}{}\zlabel{nen-ceres180210-sources}
\begin{center}\textbf{Sources for the October 1802 Ceres Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report on Ceres as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~224--225. Von Zach quotes Johann Friedrich Wurm and presents Carl Friedrich Gauss’s calculation of Jupiter’s perturbations of Ceres. Wurm’s italic Latin \textit{quid pro quo} refers to mistaking one thing for another.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00392/full/1450,/0/default.jpg}{October 1802 first printing} is article XXXVIII of the \textit{Monatliche Correspondenz}, vol.~VI, pp.~382--389. The collected passage corresponds to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00397/full/1450,/0/default.jpg}{prose and annual entries on p.~387} and the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00398/full/1450,/0/default.jpg}{periodic equations on p.~388}.
\par\smallskip\noindent The first printing calls \(0{,}000005909\) the annual increase in eccentricity. The collected edition calls \(0.000005909\) the annual decrease. In the journal, the argument of the longitude term \(+56{,}69\) ends with \(11^{\circ}\ 24^{\prime}\ 1^{\prime}\). The corresponding field in the \textit{Werke} is \(11\ 24\ 1^{\prime\prime}\). The journal gives \(23^{\circ}\ 42^{\prime}\ 43^{\prime\prime}\) in the radius-vector term \(+0{,}0002469\), where the \textit{Werke} give \(23\ 42\ 53^{\prime\prime}\). Both translations follow the collected text.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the October 1802 Pallas Report}{nen-pallas180210-sources}\hypertarget{nen-pallas180210-sources}{}\zlabel{nen-pallas180210-sources}
\begin{center}\textbf{Sources for the October 1802 Pallas Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report on Pallas as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~226--227. Von Zach describes Gauss’s fourth correction of the orbital elements and the resulting ephemeris. The excerpt includes six brightness values and the comparison of two predicted positions.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00400/full/1450,/0/default.jpg}{October 1802 first printing} is article XXXIX of the \textit{Monatliche Correspondenz}, vol.~VI, pp.~390--396. The passage excerpted in the \textit{Werke} begins with \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00403/full/1450,/0/default.jpg}{Gauss’s fourth correction on p.~393} and ends with the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00406/full/1450,/0/default.jpg}{comparison and opposition paragraph on p.~396}.
\par\smallskip\noindent The journal prints the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00404/full/1450,/0/default.jpg}{seven entries for elements IV on p.~394} and the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00405/full/1450,/0/default.jpg}{ephemeris on p.~395}. The collected edition gives a bracketed reference to the September letter to Bode and a bracketed description of the ephemeris. The journal table gives \(769{,}^{\prime\prime}726\) for the daily motion and ends the aphelion entry with 41. The cited letter gives \(769^{\prime\prime}7263\) and ends the aphelion entry with \(42^{\prime\prime}\). The collected comparison adds two columns for elements V from the manuscript and a final statement of the opposition according to V.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the November 1802 Ceres Report}{nen-ceres180211-sources}\hypertarget{nen-ceres180211-sources}{}\zlabel{nen-ceres180211-sources}
\begin{center}\textbf{Sources for the November 1802 Ceres Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s November 1802 report on Ceres as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~227--230. Von Zach reports Gauss’s calculations and quotes his closing remarks. The collected editors insert part of an earlier report on Barnaba Oriani’s calculations in brackets.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00506/full/1450,/0/default.jpg}{November first printing} is article LI of the \textit{Monatliche Correspondenz}, vol.~VI, pp.~492--498. The collected text draws on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00509/full/1450,/0/default.jpg}{pp.~495}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00512/full/1450,/0/default.jpg}{498} of the November article and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00073/full/1450,/0/default.jpg}{pp.~67}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00074/full/1450,/0/default.jpg}{68} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00076/full/1450,/0/default.jpg}{70} of the July article. The November equations for the radius vector and latitude are on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00510/full/1450,/0/default.jpg}{p.~496}.
\par\smallskip\noindent A footnote on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00509/full/1450,/0/default.jpg}{p.~495} corrects a scribal error in the October issue (p.~387), from an increase to a decrease in eccentricity. The November journal prints \(-230^{\prime\prime}00\) as the first longitude coefficient and \(0^{\prime\prime}38\) without a sign for the annual decrease in inclination. The collected edition gives \(-231^{\prime\prime}00\) and \(+0^{\prime\prime}38\). The translation follows the collected readings.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the November 1802 Pallas Report}{nen-pallas180211-sources}\hypertarget{nen-pallas180211-sources}{}\zlabel{nen-pallas180211-sources}
\begin{center}\textbf{Sources for the November 1802 Pallas Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s November 1802 report on Pallas as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~230--231. The excerpt includes von Zach’s response to William Herschel and quotes Gauss’s letter of 16 October on the classification of Ceres and Pallas and the rule for planetary distances.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00513/full/1450,/0/default.jpg}{first printing} is article LII of the \textit{Monatliche Correspondenz}, vol.~VI, pp.~499--505. The collected excerpt runs from the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00516/full/1450,/0/default.jpg}{notice of Herschel’s offprint on p.~502} to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00519/full/1450,/0/default.jpg}{end of Gauss’s letter on p.~505}. The offprint is Herschel’s \href{https://doi.org/10.1098/rstl.1802.0010}{\textit{Observations on the Two Lately Discovered Celestial Bodies}}. Gauss’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538595_00604/full/1450,/0/default.jpg}{June 1801 reference} prints the numerical rule and attributes its general form to Wurm. The collected editors add the reference to \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538319_00180/full/1450,/0/default.jpg}{Wurm’s discussion in the \textit{Astronomisches Jahrbuch} for 1790, p.~168}.
\par\smallskip\noindent An earlier English rendering of part of Gauss’s letter appears in Alexander von Humboldt’s \href{https://www.geology.19thcenturyscience.org/books/1858-Humboldt-Cosmos/Vol-IV/PDFpages/1858-Humboldt-Cosmos-IV-0118.pdf}{\textit{Cosmos}, vol.~IV, p.~118}, translated by E.~C. Otté and B.~H. Paul (\href{https://www.geology.19thcenturyscience.org/books/1858-Humboldt-Cosmos/Vol-IV/PDFpages/1858-Humboldt-Cosmos-IV-0002.pdf}{New York, Harper \& Brothers, 1858}). That excerpt omits \(4+24\). The translation here gives the full sequence and passage as printed in the \textit{Werke}. The digital copy of \textit{Cosmos} was prepared by David C. Bossard in December 2005.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal and yearbook scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 1802 Mercury Transit Report}{nen-mercur18021103-sources}\hypertarget{nen-mercur18021103-sources}{}\zlabel{nen-mercur18021103-sources}
\begin{center}\textbf{Sources for the 1802 Mercury Transit Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s account of Gauss’s observations in Braunschweig as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~231--232. The excerpt includes the times of both contacts at egress, the mean times in a bracketed manuscript passage and five observations of the difference in right ascension between the Sun and Mercury.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00581/full/1450,/0/default.jpg}{first printing} is article LXIII of the \textit{Monatliche Correspondenz}, vol.~VI, pp.~567--575. The collected excerpt begins with \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00584/full/1450,/0/default.jpg}{Gauss’s observations on p.~570} and ends with \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00585/full/1450,/0/default.jpg}{his table on p.~571}. The collected heading gives 3 November 1802. The journal heading gives 8 November, and the manuscript passage in the collected text gives 9 November. The heading and manuscript date are reproduced as they appear in the \textit{Werke}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the December 1802 Pallas Report}{nen-pallas180212-sources}\hypertarget{nen-pallas180212-sources}{}\zlabel{nen-pallas180212-sources}
\begin{center}\textbf{Sources for the December 1802 Pallas Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s December 1802 report on Pallas as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~232--234. It includes Gauss’s comparison with Oriani’s observations, the fifth set of elements, the comparison with Messier’s latest observation and the brightness figures.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00593/full/1450,/0/default.jpg}{first printing} is article LXV of the \textit{Monatliche Correspondenz}, vol.~VI, pp.~579--583. The excerpt starts with the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00594/full/1450,/0/default.jpg}{comparison on p.~580} and continues through the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00595/full/1450,/0/default.jpg}{elements V on p.~581} and the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00596/full/1450,/0/default.jpg}{comparison with Messier on p.~582}. The journal prints the full \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00597/full/1450,/0/default.jpg}{ephemeris and four brightness figures on p.~583}. The collected edition describes the ephemeris in brackets and gives a manuscript reading of the April brightness and four additional brightness figures.
\par\smallskip\noindent The report refers to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00404/full/1450,/0/default.jpg}{elements IV} and the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00405/full/1450,/0/default.jpg}{earlier ephemeris} in the October issue and to \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00516/full/1450,/0/default.jpg}{Messier’s observation} in the November issue.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 3 March 1803 Letter to Bode}{nen-bode18030303-sources}\hypertarget{nen-bode18030303-sources}{}\zlabel{nen-bode18030303-sources}
\begin{center}\textbf{Sources for the 3 March 1803 Letter to Bode}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Johann Elert Bode of 3 March 1803 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~234--235. Gauss compares Olbers’s observations after the rediscovery of Pallas with the elements used for the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00597/full/1450,/0/default.jpg}{December 1802 ephemeris}, then gives preliminary revised elements and a new comparison.
\par\smallskip\noindent The first printing, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00189/full/1450,/0/default.jpg}{\textit{Astronomisches Jahrbuch für 1806}, p.~179} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00190/full/1450,/0/default.jpg}{p.~180} (Berlin, 1803), identifies Pallas in its title. Its first comparison table omits the Bremen mean times. Its footnote refers to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00238/full/1450,/0/default.jpg}{\textit{Astronomisches Jahrbuch für 1805}, p.~228}. The collected letter gives a bracketed reference to p.~233 of the \textit{Werke}.
\par\smallskip\noindent Translation and typesetting produced by AI. Yearbook and journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Ceres Perturbation Tables}{nen-ceresstoerungen180303-sources}\hypertarget{nen-ceresstoerungen180303-sources}{}\zlabel{nen-ceresstoerungen180303-sources}
\begin{center}\textbf{Sources for the Ceres Perturbation Tables}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Franz Xaver von Zach dated 26 December 1802, the four numbered remarks and the five tables in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~235--243. The text explains how to combine the perturbations of longitude, radius vector and latitude due to Jupiter. The tables and the letter retain their respective numbering.
\par\smallskip\noindent The letter appeared in March 1803 as article XXXIII of the \textit{Monatliche Correspondenz}, beginning on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00275/full/1450,/0/default.jpg}{p.~259}. Gauss introduces the method on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00276/full/1450,/0/default.jpg}{p.~260}, gives the formulas on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00277/full/1450,/0/default.jpg}{p.~261} and concludes the letter on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00278/full/1450,/0/default.jpg}{p.~262}. The journal prints the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00279/full/1450,/0/default.jpg}{table title and four remarks on p.~263} and begins \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00280/full/1450,/0/default.jpg}{Table I on p.~264}.
\par\smallskip\noindent Gauss refers to his \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00512/full/1450,/0/default.jpg}{earlier letter, vol.~VI, p.~498}, and to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00509/full/1450,/0/default.jpg}{longitude} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00510/full/1450,/0/default.jpg}{latitude} formulas in the November 1802 issue.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the April, May and June 1803 Pallas Reports}{nen-pallas18030406-sources}\hypertarget{nen-pallas18030406-sources}{}\zlabel{nen-pallas18030406-sources}
\begin{center}\textbf{Sources for the April, May and June 1803 Pallas Reports}\end{center}
\noindent These AI translations follow two excerpts from Franz Xaver von Zach’s reports in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~244. Both reports describe Gauss’s comparison of calculated positions of Pallas with observations by Heinrich Wilhelm Olbers.
\par\smallskip\noindent For April and May, the collected edition gives a bracketed account of the April article (XLIV, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00387/full/1450,/0/default.jpg}{pp.~369--375}) and a passage from the May article (LIV, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00486/full/1450,/0/default.jpg}{pp.~466--469}). The April report gives the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00392/full/1450,/0/default.jpg}{elements VI on p.~374} and is related to the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00189/full/1450,/0/default.jpg}{letter to Bode of 3 March 1803}. The May passage includes the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00488/full/1450,/0/default.jpg}{comparison on p.~468} and the statement of extension of the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00597/full/1450,/0/default.jpg}{December 1802 ephemeris}. The full extension appears in the journal on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00489/full/1450,/0/default.jpg}{p.~469}. The June excerpt corresponds to the comparison at the end of article LXV (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00580/full/1450,/0/default.jpg}{pp.~556--560}), on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00584/full/1450,/0/default.jpg}{p.~560}. Both collected tables give Bremen mean times.
\par\smallskip\noindent A contemporary English version of the April report, \href{https://upload.wikimedia.org/wikipedia/commons/d/d6/The_philosophical_magazine._Volume_16%2C_1803._%28IA_s2id13415870%29.pdf#page=53}{“On the new Planet Pallas,” attributed to Baron Von Zach}, appeared in \textit{The Philosophical Magazine}, vol.~16, no.~61 (1803), pp.~49--52. The article does not identify a translator. The translations here use the German collected text.
\par\smallskip\noindent Translation and typesetting produced by AI. German journal scans from the Bayerische Staatsbibliothek. English journal scan from the Internet Archive, via Wikimedia Commons.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the July 1803 Pallas Report}{nen-pallas180307-sources}\hypertarget{nen-pallas180307-sources}{}\zlabel{nen-pallas180307-sources}
\begin{center}\textbf{Sources for the July 1803 Pallas Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report on Pallas as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~245. The excerpt corresponds to the final paragraph and table of article VII in the July issue of the \textit{Monatliche Correspondenz}, vol.~VIII (1803), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00096/full/1450,/0/default.jpg}{pp.~90--93}, on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00099/full/1450,/0/default.jpg}{p.~93}. The table in the \textit{Werke} gives the Bremen mean times and labels the differences R—B. The observations are by Heinrich Wilhelm Olbers and the comparison with elements VI is by Carl Friedrich Gauss.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the September and October 1803 Ceres Report}{nen-ceres18030910-sources}\hypertarget{nen-ceres18030910-sources}{}\zlabel{nen-ceres18030910-sources}
\begin{center}\textbf{Sources for the September and October 1803 Ceres Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~245--246. The passage on the revised elements and the two tables correspond to \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00298/full/1450,/0/default.jpg}{p.~290} of article XXXII, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00296/full/1450,/0/default.jpg}{pp.~288--291}, in the September issue of the \textit{Monatliche Correspondenz}, vol.~VIII (1803). The three observations by Giuseppe Piazzi are printed in the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00100/full/1450,/0/default.jpg}{July issue, p.~94}. The table in the \textit{Werke} gives Palermo mean times and labels the differences R—B.
\par\smallskip\noindent The bracketed paragraph in the \textit{Werke} describes the ephemeris calculated by Carl Friedrich Gauss and printed in article XLIII, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00379/full/1450,/0/default.jpg}{pp.~369--371} of the October issue. The ephemeris appears on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00380/full/1450,/0/default.jpg}{p.~370} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00381/full/1450,/0/default.jpg}{p.~371}. Clifford Cunningham gives an English account of the October article in \href{https://doi.org/10.1007/978-3-319-28815-4_10}{“The Scientific Papers on Ceres”} (2016), pp.~364--365, with reproductions of the ephemeris as Figs.~10.68 and~10.69.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the March 1804 Ceres and Pallas Report}{nen-cerespallas180403-sources}\hypertarget{nen-cerespallas180403-sources}{}\zlabel{nen-cerespallas180403-sources}
\begin{center}\textbf{Sources for the March 1804 Ceres and Pallas Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~246--247. The report begins on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00260/full/1200,/0/default.jpg}{p.~246} of article XXV in the March 1804 issue of the \textit{Monatliche Correspondenz}, vol.~IX. Gauss’s ephemeris for Pallas occupies \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00261/full/1450,/0/default.jpg}{p.~247}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00262/full/1450,/0/default.jpg}{p.~248} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00263/full/1450,/0/default.jpg}{p.~249}. The collected edition gives a bracketed description of the ephemeris and retains the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00264/full/1450,/0/default.jpg}{elements and concluding paragraph on p.~250}. The journal’s list of stars from Piazzi’s catalogue begins on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00265/full/1250,/0/default.jpg}{p.~251}.
\par\smallskip\noindent The report cites Gauss’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00380/full/1450,/0/default.jpg}{October 1803 ephemeris for Ceres}, the December notice of Karl Ludwig Harding’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00547/full/1450,/0/default.jpg}{chart of the path of Ceres}, and the accompanying \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00548/full/1450,/0/default.jpg}{Ceres comparison stars}. Johann Elert Bode’s ephemeris for Pallas begins on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00101/full/1450,/0/default.jpg}{p.~91 of the \textit{Astronomisches Jahrbuch für 1806}}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal and yearbook scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the May 1804 New Comet Report}{nen-comet180405-sources}\hypertarget{nen-comet180405-sources}{}\zlabel{nen-comet180405-sources}
\begin{center}\textbf{Sources for the May 1804 New Comet Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~247--248. The report appeared as article LIV in the May 1804 issue of the \textit{Monatliche Correspondenz}, vol.~IX, \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=468}{p.~432}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=469}{p.~433}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=470}{p.~434} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=471}{p.~435}. Von Zach reports observations by Heinrich Wilhelm Matthias Olbers, Jean-Louis Pons, Alexis Bouvard and Charles Messier, and gives the parabolic elements and calculation by Carl Friedrich Gauss. The method cited on p.~385 is Gauss’s \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=421}{\textit{Einige Bemerkungen zur Vereinfachung der Rechnung für die geocentrischen Oerter der Planeten}}, also in \textit{Werke}, vol.~VI, p.~94.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s 1804 Letters to Bode on Juno}{nen-bodejuno1804-sources}\hypertarget{nen-bodejuno1804-sources}{}\zlabel{nen-bodejuno1804-sources}
\begin{center}\textbf{Sources for Gauss’s 1804 Letters to Bode on Juno}\end{center}
\noindent This AI translation follows the excerpts from Carl Friedrich Gauss’s letters to Johann Elert Bode of 30 September and 12 November 1804 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~248--250. Bode printed the excerpts under the title \textit{Beobachtung der Juno und Elemente ihrer Bahn, von Hr. Doct. Gauß in Braunschweig} in the \textit{Astronomisches Jahrbuch für das Jahr 1808}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=197}{p.~187}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=198}{p.~188}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=199}{p.~189} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=200}{p.~190}. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=7}{title page} gives Berlin, 1805, for the yearbook for 1808. Its editor was Johann Elert Bode.
\par\smallskip\noindent Translation and typesetting produced by AI. Yearbook scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the October 1804 Report on Harding’s Discovery}{nen-harding1804-sources}\hypertarget{nen-harding1804-sources}{}\zlabel{nen-harding1804-sources}
\begin{center}\textbf{Sources for the October 1804 Report on Harding’s Discovery}\end{center}
\noindent This AI translation follows the complete excerpt of Franz Xaver von Zach’s report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~250--253. Von Zach describes Karl Ludwig Harding’s discovery and quotes Carl Friedrich Gauss and Heinrich Wilhelm Matthias Olbers. The original report appeared as article XXXI in the October 1804 issue of the \textit{Monatliche Correspondenz}, vol.~X, pp.~371--385. The collected excerpt takes its title from \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=385}{p.~371}, with the corresponding text running from \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=393}{p.~379} to \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=399}{p.~385}.
\par\smallskip\noindent Olbers refers to \href{https://archive.org/download/histoireclestef00lalagoog/page/n146.jpg}{p.~119} and \href{https://archive.org/download/histoireclestef00lalagoog/page/n158.jpg}{p.~131} of the \href{https://archive.org/download/histoireclestef00lalagoog/page/n12.jpg}{\textit{Histoire céleste française}}, vol.~I, published by Jérôme de Lalande (Paris, Imprimerie de la République, an IX [1801]). \href{https://catalogue.bnf.fr/ark:/12148/cb30722242z}{Bibliothèque nationale de France catalogue}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek. Catalogue scan digitized by Google and available through the Internet Archive.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s October 1804 Notice on Juno}{nen-nachrichten1804-sources}\hypertarget{nen-nachrichten1804-sources}{}\zlabel{nen-nachrichten1804-sources}
\begin{center}\textbf{Sources for Gauss’s October 1804 Notice on Juno}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s notice as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~253--256. The \href{https://digipress.digitale-sammlungen.de/view/bsb10531607_00329_u001}{\textit{Braunschweigisches Magazin}}, no.~40, 6 October 1804, names Gauss in the byline in \href{https://www.digitale-sammlungen.de/en/view/bsb10531607?page=329}{col.~621}. The first printing ends with an ephemeris in \href{https://www.digitale-sammlungen.de/en/view/bsb10531607?page=332}{col.~628}. The collected edition refers readers to the \hyperlink{native-258}{ephemeris in Franz Xaver von Zach’s report on p.~253}.
\par\smallskip\noindent Karl Ludwig Harding discovered Juno. The star catalogue used by Harding was Jérôme de Lalande’s \href{https://archive.org/download/histoireclestef00lalagoog/page/n12.jpg}{\textit{Histoire céleste française}} (Paris, 1801). Gauss names Michel Lefrançais Lalande for his observations and John Flamsteed for his star catalogue.
\par\smallskip\noindent Translation and typesetting produced by AI. Magazine scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the November 1804 Juno Report}{nen-juno180411-sources}\hypertarget{nen-juno180411-sources}{}\zlabel{nen-juno180411-sources}
\begin{center}\textbf{Sources for the November 1804 Juno Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~256--258. The original report, \textit{Fortgesetzte Nachrichten über den neuen Harding’schen Planeten Juno}, appeared as article XXXVIII of the \textit{Monatliche Correspondenz}, vol.~X, November 1804, \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=477}{pp.~463}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=485}{471}. The collected excerpt begins with the comparison star on \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=480}{p.~466}. It quotes Carl Friedrich Gauss on his second determination of the elements and Heinrich Wilhelm Matthias Olbers on his hypothesis, including the aphelion shifts calculated by Barnaba Oriani. Gauss’s comparison table is on \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=483}{p.~469}. The collected edition describes the ephemeris from \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=484}{p.~470} in square brackets.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Occultation Notice}{nen-occultation1804-sources}\hypertarget{nen-occultation1804-sources}{}\zlabel{nen-occultation1804-sources}
\begin{center}\textbf{Sources for the Occultation Notice}\end{center}
\noindent This AI translation follows the notice in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~258, on Carl Friedrich Gauss’s observation of the occultation of a star in Pisces at Brunswick on 16 October 1804. The \textit{Monatliche Correspondenz}, vol.~X, November 1804, gives this as the second observation in article XLI on \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=495}{p.~481}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scan from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the December 1804 Juno Report}{nen-juno180412-sources}\hypertarget{nen-juno180412-sources}{}\zlabel{nen-juno180412-sources}
\begin{center}\textbf{Sources for the December 1804 Juno Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~258--260. The corresponding passage of \textit{Ueber die Juno}, article LII of the \textit{Monatliche Correspondenz}, vol.~X, December 1804, begins on \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=566}{p.~552} and reaches the Seeberg observations on \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=569}{p.~555}.
\par\smallskip\noindent Von Zach quotes Carl Friedrich Gauss on the third set of elements. The tables include observations by von Zach at Seeberg and Nevil Maskelyne at Greenwich. The journal prints the comparison tables on \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=567}{p.~553} and the ephemeris on \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=568}{p.~554}. The collected edition describes the ephemeris in square brackets.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the February 1805 Juno Report}{nen-juno180502-sources}\hypertarget{nen-juno180502-sources}{}\zlabel{nen-juno180502-sources}
\begin{center}\textbf{Sources for the February 1805 Juno Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~260--261. The corresponding passage of \textit{Ueber die Juno}, article XVII of the \textit{Monatliche Correspondenz}, vol.~XI, February 1805, runs from \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=195}{p.~185} to \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=198}{p.~188}.
\par\smallskip\noindent Carl Friedrich Gauss calculated Juno’s fourth set of elements using observations of his own and observations from Wilhelm Olbers. The star discussed in the report appears on \href{https://archive.org/download/histoireclestef00lalagoog/page/n162.jpg}{p.~135} of Jérôme de Lalande’s \textit{Histoire céleste française} (Paris, an IX [1801]).
\par\smallskip\noindent The collected editor’s note refers to the \hyperlink{native-111}{rules printed on p.~106} and to Gauss’s \hyperlink{native-124}{\textit{The Zodiac of Juno}}, published in the March issue on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=237}{pp.~225--228}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the March 1805 Ceres Report}{nen-ceres180503-sources}\hypertarget{nen-ceres180503-sources}{}\zlabel{nen-ceres180503-sources}
\begin{center}\textbf{Sources for the March 1805 Ceres Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~261--262. The corresponding passages of \textit{Ueber die Ceres}, article XXVI of the \textit{Monatliche Correspondenz}, vol.~XI, March 1805, are on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=295}{p.~283} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=298}{pp.~286}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=299}{287}.
\par\smallskip\noindent Carl Friedrich Gauss calculated the tenth set of elements. Friedrich Wilhelm Bessel supplied the positions of the Sun needed for the ephemeris. Von Zach refers to Bessel’s \textit{Berechnung der Harriot’schen und Torporley’schen Beobachtungen des Cometen von 1607}, in the November 1804 issue, \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=439}{p.~425} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=440}{following}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the April 1805 Pallas Report}{nen-pallas180504-sources}\hypertarget{nen-pallas180504-sources}{}\zlabel{nen-pallas180504-sources}
\begin{center}\textbf{Sources for the April 1805 Pallas Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~262--263. The corresponding passages of article XXXIII, \textit{Fortgesetzte Nachrichten über den neuen Haupt-Planeten Pallas}, appeared in the April 1805 issue of the \textit{Monatliche Correspondenz}, vol.~XI, on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=388}{p.~376}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=389}{p.~377}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=393}{p.~381} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=395}{p.~383}.
\par\smallskip\noindent Von Zach reports on Carl Friedrich Gauss’s eighth set of elements, names the observers and describes Karl Ludwig Harding’s work on a star chart. The journal prints the ephemeris on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=389}{p.~377} through \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=392}{p.~380}. The collected edition describes it in brackets, referring to the \hyperlink{native-267}{Ceres entry on p.~262}.
\par\smallskip\noindent Translation and typesetting produced by AI. Journal scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the May 1805 Juno Report}{nen-juno180505-sources}\hypertarget{nen-juno180505-sources}{}\zlabel{nen-juno180505-sources}
\begin{center}\textbf{Sources for the May 1805 Juno Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~263--265. The report is article XLII, \textit{Fortgesetzte Nachrichten über den neuen Haupt-Planeten Juno}, in the \textit{Monatliche Correspondenz}, vol.~XI, May 1805. The observations by Giuseppe Piazzi at Palermo are on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=489}{p.~475}, followed by the comparison and Carl Friedrich Gauss’s fifth set of elements on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=490}{p.~476}. Gauss’s observation of 20 February and the ephemeris begin on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=491}{p.~477}. The journal also reports on observations from Barnaba Oriani and Wilhelm Olbers and attributes orbital elements to Johann Karl Burckhardt, citing the \textit{Moniteur} of 28 December 1804 on \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=496}{p.~482}.
\par\smallskip\noindent Piazzi describes the circle in Book~II of \href{https://www.e-rara.ch/zut/content/titleinfo/11884975}{\textit{Della specola astronomica de’ regi studi di Palermo}} (Palermo, 1792). The Berlin-time elements cited by the collected edition appear on \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=280}{p.~270} of Johann Elert Bode’s \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=7}{\textit{Astronomisches Jahrbuch für das Jahr 1808}} (Berlin, 1805).
\par\smallskip\noindent Translation and typesetting produced by AI. Journal and yearbook scans from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the First Comet of 1805}{nen-comet1805-1-sources}\hypertarget{nen-comet1805-1-sources}{}\zlabel{nen-comet1805-1-sources}
\begin{center}\textbf{Sources for the First Comet of 1805}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~265--266. The report appeared as article~V in the \textit{Monatliche Correspondenz}, vol.~XIII, January 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=87}{pp.~79--83}. Carl Friedrich Gauss’s letter of 5 December is quoted on \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=90}{pp.~82}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=91}{83}. It discusses the observations of Johann Sigismund Gottfried Huth, Jacques-Joseph Thulis and Wilhelm Olbers and the elements calculated by Friedrich Wilhelm Bessel. The Marseille observations by Thulis appear in the November 1805 issue, vol.~XII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538604?page=518}{p.~502}. Translation and typesetting produced by AI. The journal scans are from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Second Comet of 1805}{nen-comet1805-2-sources}\hypertarget{nen-comet1805-2-sources}{}\zlabel{nen-comet1805-2-sources}
\begin{center}\textbf{Sources for the Second Comet of 1805}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~266. The report appeared as article~VI in the \textit{Monatliche Correspondenz}, vol.~XIII, January 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=91}{pp.~83--91}. The excerpt corresponds to the passage beginning with Carl Friedrich Gauss’s observations of 8 December on \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=96}{p.~88}, followed by his parabolic elements and formulas on \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=97}{p.~89} and his distances and brightness values on \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=98}{p.~90}. The method cited points to Gauss’s May 1804 paper on \hyperlink{native-99}{p.~94} and the related formulas in his paper on the zodiac of Juno on \hyperlink{native-125}{p.~120} of this volume. Translation and typesetting produced by AI. The journal scans are from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s Letter to Bode of 14 March 1806}{nen-bode18060314-sources}\hypertarget{nen-bode18060314-sources}{}\zlabel{nen-bode18060314-sources}
\begin{center}\textbf{Sources for Gauss’s Letter to Bode of 14 March 1806}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Johann Elert Bode in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~267--269. The letter first appeared in Bode’s \textit{Astronomisches Jahrbuch für 1809} (Berlin, 1806), \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=147}{p.~137}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=148}{p.~138}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=149}{p.~139} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=150}{p.~140}. The collected edition also refers to the Ceres observations in \textit{Monatliche Correspondenz}, vol.~XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{p.~189}, and Gauss’s remarks on the comet of 1772 reported by Franz Xaver von Zach in article~XXIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=320}{pp.~310--313}, especially \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=321}{pp.~311}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=322}{312}. Translation and typesetting produced by AI. The historical journal and yearbook scans are from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the March 1806 Pallas and Juno Report}{nen-pallasjuno180603-sources}\hypertarget{nen-pallasjuno180603-sources}{}\zlabel{nen-pallasjuno180603-sources}
\begin{center}\textbf{Sources for the March 1806 Pallas and Juno Report}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report as excerpted in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~269--270. The report appeared as article~XXIV, \textit{Fortgesetzte Nachrichten über die neuen Planeten}, in the \textit{Monatliche Correspondenz}, vol.~XIII, March 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=323}{p.~313}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=324}{p.~314} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=325}{p.~315}. The four observations of Pallas and two observations of Juno on journal p.~314 are given in \hyperlink{native-272}{Gauss’s letter to Bode} on p.~267 of the collected edition. The report quotes Carl Friedrich Gauss on perturbations and on the difficulties of observing Juno. Translation and typesetting produced by AI. The journal scans are from the Bayerische Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Letter on the Second Comet of 1805}{nen-cometletter18060520-sources}\hypertarget{nen-cometletter18060520-sources}{}\zlabel{nen-cometletter18060520-sources}
\begin{center}\textbf{Sources for the Letter on the Second Comet of 1805}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 20 May 1806 to Franz Xaver von Zach as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~270--275. The letter appeared in the \textit{Monatliche Correspondenz}, vol.~XIV, July 1806, article~VIII, part~2, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=85}{pp.~75}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=96}{86}. The journal scans are from the Bayerische Staatsbibliothek. The time column and the bracket identifying local times follow the collected edition, which prints \textit{dasss} on p.~273.
\par\medskip
Gauss cites Jérôme Lalande’s \textit{Histoire céleste française} (Paris, 1801), \href{https://archive.org/details/histoireclestef00lalagoog/page/n47/mode/1up}{p.~20}, \href{https://archive.org/details/histoireclestef00lalagoog/page/n64/mode/1up}{p.~37}, \href{https://archive.org/details/histoireclestef00lalagoog/page/n227/mode/1up}{p.~200} and \href{https://archive.org/details/histoireclestef00lalagoog/page/n516/mode/1up}{p.~477}, and the \textit{Connaissance des tems} for \href{https://cdt.imcce.fr/items/show/152}{year~XI} and \href{https://cdt.imcce.fr/items/show/154}{year~XIII}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Letter on the Second Comet of 1805}{nen-cometletter18060708-sources}\hypertarget{nen-cometletter18060708-sources}{}\zlabel{nen-cometletter18060708-sources}
\begin{center}\textbf{Sources for the Letter on the Second Comet of 1805}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 8 July 1806 to Franz Xaver von Zach as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~275--277. The letter appeared in the \textit{Monatliche Correspondenz}, vol.~XIV, August 1806, article~XV, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=195}{pp.~181}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=200}{186}. The journal scans are from the Bayerische Staatsbibliothek.
\par\medskip
The collected edition gives the time fractions in the table and reads \textit{Aberration} after the distance comparison, where the \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=197}{journal, p.~183}, reads \textit{Nutation}. The collected edition gives 71 days between the outermost Pallas observations. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=200}{journal, p.~186}, gives 73 days.
\par\medskip
Adrien-Marie Legendre’s \href{https://www.e-rara.ch/zut/content/titleinfo/10838079}{\textit{Nouvelles méthodes pour la détermination des orbites des comètes}} (Paris, Firmin Didot, an XIII--1805) includes the appendix \textit{Sur la Méthode des moindres quarrés}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Letter on Pallas and Juno}{nen-pallasjuno18060708-sources}\hypertarget{nen-pallasjuno18060708-sources}{}\zlabel{nen-pallasjuno18060708-sources}
\begin{center}\textbf{Sources for the Letter on Pallas and Juno}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 8 July 1806 to Franz Xaver von Zach as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~277--278. It appeared in the \textit{Monatliche Correspondenz}, vol.~XIV, August 1806, article~XVI, part~1, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=201}{pp.~187}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=206}{192}. The journal scans are from the Bayerische Staatsbibliothek.
\par\medskip
The collected edition gives a bracketed description of the Pallas ephemeris, which is printed in the journal on \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=203}{pp.~189}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=206}{192}. The cited Milan observations are on \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{p.~90 of the July issue}, where the journal credits Carlini with making and computing them. Friedrich Wilhelm Bessel’s letter and Juno observations begin on \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=206}{p.~192 of the August issue}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Letter to Bode}{nen-bode18060730-sources}\hypertarget{nen-bode18060730-sources}{}\zlabel{nen-bode18060730-sources}
\begin{center}\textbf{Sources for the Letter to Bode}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 30 July 1806 to Johann Elert Bode as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~278--279. The letter appeared in Bode’s \textit{Astronomisches Jahrbuch für 1809} (Berlin, 1806), \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=225}{pp.~215}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=229}{219}. The two historical notes also appear on \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=227}{p.~217 of the yearbook}. The second is signed by Bode.
\par\medskip
The yearbook prints the Pallas ephemeris on \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=228}{p.~218} and the Juno ephemeris on \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=229}{p.~219}. The Juno table there begins on 12 January 1807. The bracketed description in the collected edition gives 7 December 1806.
\par\medskip
The Milan observations of Juno and Pallas are in the July 1806 \textit{Monatliche Correspondenz}, vol.~XIV, on \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=98}{p.~88} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{p.~90}, respectively. The journal credits Carlini with making and computing the Pallas observations and the Juno observations at the equatorial sector. The historical scans are from the Bayerische Staatsbibliothek. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 25 August 1806 Letter}{nen-zach18060825-sources}\hypertarget{nen-zach18060825-sources}{}\zlabel{nen-zach18060825-sources}
\begin{center}\textbf{Sources for the 25 August 1806 Letter}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 25 August 1806 to Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~279--280. The letter appeared as article XXXIII in the October 1806 \textit{Monatliche Correspondenz}, vol.~XIV, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=393}{pp.~377}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=398}{382}. The journal gives the ephemeris described in the collected edition on \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=395}{pp.~379}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=397}{381}.
\par\medskip
The brightness column in the table Gauss cites gives 0,03983 for 23 and 26 February 1806, and 0,03972 for 1 March. The letter gives 0.03983 for March. \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=492}{\textit{Monatliche Correspondenz}, vol.~XI, May 1805, p.~478.}
\par\medskip
After the ephemeris the journal prints Gauss’s corrections to his earlier letter on the second comet. On \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=397}{p.~381} he directs the reader to read \emph{Aberration} for \emph{Nutation} on p.~183, third line from the bottom, and 71 for 73 on p.~186, fourth line from the bottom. On \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=398}{p.~382} he says the two-day reduction is of no consequence, since a second example for his work used observations of Ceres 112 days apart with equally successful results. The historical scans are from the Bayerische Staatsbibliothek. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 3 January 1807 Letter}{nen-zach18070103-sources}\hypertarget{nen-zach18070103-sources}{}\zlabel{nen-zach18070103-sources}
\begin{center}\textbf{Sources for the 3 January 1807 Letter}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 3 January 1807 to Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~280--281. It appeared as article VIII in the February 1807 \textit{Monatliche Correspondenz}, vol.~XV, \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n157/mode/1up}{pp.~152}--\href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n162/mode/1up}{157}. Von Zach’s note on the delayed letter appears on \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n157/mode/1up}{p.~152}. The journal ephemeris starts on \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n159/mode/1up}{p.~154}, where a separate note by von Zach says Harding’s charts for Ceres, Pallas and Juno were already with the engraver.
\par\medskip
The two references to Pasquich’s observations lead to \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=200}{vol.~XIII, p.~192} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=102}{vol.~XIV, p.~92}. In the following article, \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n163/mode/1up}{vol.~XV, pp.~158}--\href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n164/mode/1up}{159}, Oriani transmits the Milan observations and credits Carlini with making and calculating them. The collected edition prints \emph{Delimalen} in the bracketed description of the ephemeris. This refers to decimal places.
\par\medskip
The February issue is from the New York Public Library copy digitized by Google and available through the Internet Archive. The 1806 issues are from the Bayerische Staatsbibliothek. Translation and typesetting produced by AI.
\clearpage

\expandafter\def\csname HistoricalNoteText26\endcsname{The observation of this planet’s opposition, made at the Milan observatory and kindly sent to us by Mr. \textsc{Oriani}, which we give next, had still not arrived when Dr. \textsc{Gauss} was calculating the new elements, owing to the irregular mail service caused by the war. The letter containing the observation was in transit for nearly six weeks. [\textsc{von Zach.}]}

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 10 March 1807 Letter}{nen-zach18070310-sources}\hypertarget{nen-zach18070310-sources}{}\zlabel{nen-zach18070310-sources}
\begin{center}\textbf{Sources for the 10 March 1807 Letter}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 10 March 1807 to Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~281--282. It appeared as article XXIV in the April 1807 \textit{Monatliche Correspondenz}, vol.~XV, \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0380.tif}{pp.~377}--\href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0381.tif}{378}. The journal scans are from the Thüringer Universitäts- und Landesbibliothek Jena.
\par\medskip
On \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n164/mode/1up}{p.~159 of the February issue}, in the observations sent by Oriani, the declination Carlini gives for 4 January 1806 is $29^{\circ}\,20^{\prime}\,29^{\prime\prime}3$. Gauss gives $29^{\circ}\,21^{\prime}\,29^{\prime\prime}3$ in his letter and discusses a separate error in latitude. The February issue is from the New York Public Library copy digitized by Google and available through the Internet Archive.
\par\medskip
The abbreviation \emph{Hist. cél.} refers to Jérôme de Lalande’s \href{https://archive.org/download/histoireclestef00lalagoog/page/n12.jpg}{\textit{Histoire céleste française}} (Paris, An~IX [1801]). Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Vesta Notice}{nen-vesta1807-sources}\hypertarget{nen-vesta1807-sources}{}\zlabel{nen-vesta1807-sources}
\begin{center}\textbf{Sources for the Vesta Notice}\end{center}
\noindent This AI translation follows the notice \emph{Vesta} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~282. The passage comes from Franz Xaver von Zach’s account of Wilhelm Olbers’s discovery of Vesta in the May 1807 \textit{Monatliche Correspondenz}, vol.~XV, article XXXV, pp.~502--508. The exchange quoted here appears on \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0514.tif}{p.~507}. Von Zach quotes Olbers’s letter of 22 April, which in turn quotes Gauss’s reply about the name. Olbers also describes the sign Gauss chose.
\par\medskip
Gauss’s letter to Olbers of 14 April 1807 gives the naming passage in a slightly different form and discusses several designs for the sign. It is printed in Carl Schilling’s edition of their correspondence (Berlin, 1900), part~I, \href{https://archive.org/details/p1wilhelmolberss02olbeuoft/page/n351/mode/1up}{pp.~338}--\href{https://archive.org/details/p1wilhelmolberss02olbeuoft/page/n352/mode/1up}{339}. The editable sign here follows the outline printed in the collected edition. The journal scan is from the Thüringer Universitäts- und Landesbibliothek Jena. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Letter of 8 May 1807}{nen-bode18070508-sources}\hypertarget{nen-bode18070508-sources}{}\zlabel{nen-bode18070508-sources}
\begin{center}\textbf{Sources for the Letter of 8 May 1807}\end{center}
\noindent This AI translation follows Gauss’s letter to Johann Elert Bode of 8 May 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~283--284. Bode published it together with a second letter from Gauss dated 23 August in the \textit{Astronomisches Jahrbuch für das Jahr 1810} (Berlin, 1807), pp.~210--214. The May letter occupies \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=220}{pp.~210}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=221}{211} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=222}{212}. The scans are from the Bayerische Staatsbibliothek.
\par\medskip
The note signed by Bode directs the reader to the first orbital elements on \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=208}{p.~198} of the Yearbook. The collected edition adds a reference to its own p.~286, where the first elements appear in the separate report from the \textit{Monatliche Correspondenz}. The comparison table follows the collected edition, including its mean-time column. The two editable altar signs follow their respective outlines in the collected table of apparent positions. The Göttingen digitization and the \href{https://archive.org/details/werkecarlf06gausrich}{University of California Libraries copy} both show a short trace beneath the superscript $s$ in the observation of 6 April. Its significance is uncertain. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538437?page=218}{yearbook printing} uses primes for minutes and seconds. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Letter of 23 August 1807}{nen-bode18070823-sources}\hypertarget{nen-bode18070823-sources}{}\zlabel{nen-bode18070823-sources}
\begin{center}\textbf{Sources for the Letter of 23 August 1807}\end{center}
\noindent This AI translation follows Gauss’s letter to Johann Elert Bode of 23 August 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~284--285. In the \textit{Astronomisches Jahrbuch für das Jahr 1810} (Berlin, 1807), the letter begins on \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=222}{p.~212}, continues with the third elements on \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=223}{p.~213} and ends with the ephemeris on \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=224}{p.~214}. The collected edition describes the ephemeris in square brackets. The Yearbook scans are from the Bayerische Staatsbibliothek.
\par\medskip
Gauss’s abbreviation M.\,C. refers to the \textit{Monatliche Correspondenz}. His second elements and his account of their agreement with observations appear on \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0605.tif}{p.~598} of Franz Xaver von Zach’s June 1807 report on Vesta, article XLIII, vol.~XV, \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0597.tif}{pp.~590}--600. The journal scans are from the Thüringer Universitäts- und Landesbibliothek Jena. The editable altar sign in the letter follows its outline in the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the June 1807 Report on Vesta}{nen-vesta1807june-sources}\hypertarget{nen-vesta1807june-sources}{}\zlabel{nen-vesta1807june-sources}
\begin{center}\textbf{Sources for the June 1807 Report on Vesta}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s June 1807 report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~285--288. Von Zach quotes Heinrich Wilhelm Matthias Olbers and Carl Friedrich Gauss. The first printing is article XLIII, \textit{Fortgesetzte Nachrichten über den neuen von Dr. Olbers in Bremen entdeckten Planeten Vesta}, in the \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XV, \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0597.tif}{pp.~590}--600. The collected excerpt begins in the last paragraph on \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0600.tif}{p.~593} and ends near the top of \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0606.tif}{p.~599}. The journal scans are from the Thüringer Universitäts- und Landesbibliothek Jena.
\par\medskip
The collected edition gives the historical note as Note~27. Its wording \textit{des Herr Verlegers} appears as \textit{des Herrn Verlegers} in the first printing on \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0601.tif}{p.~594}. The first elements and their comparison with observations appear on \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0603.tif}{p.~596}, and the second elements on \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0605.tif}{p.~598}. The first printing’s footnote on p.~598 refers to the entry for 91 Virginis in article XXIV of the same journal, vol.~IX (March 1804), \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=253}{p.~239}, digitized by the Bayerische Staatsbibliothek. That reference belongs to the first printing. The six editable altar signs follow the contours in the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the July 1807 Report on Vesta}{nen-vesta1807july-sources}\hypertarget{nen-vesta1807july-sources}{}\zlabel{nen-vesta1807july-sources}
\begin{center}\textbf{Sources for the July 1807 Report on Vesta}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s July 1807 report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~288--290. The report includes Carl Friedrich Gauss’s letter of 7 June 1807 and his comparison of the observations with the second orbital elements of Vesta. The first printing is article VII, \textit{Fortgesetzte Nachrichten über den neuen von Dr. Olbers in Bremen entdeckten Planeten Vesta}, in the \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XVI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=91}{pp.~83}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=100}{92}. Gauss’s letter begins on \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=92}{p.~84}. Its comparison table runs from \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=93}{p.~85} through \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=94}{p.~86} to \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=95}{p.~87}, where his remarks on three declinations follow.
\par\medskip
The table in the collected edition has a column for local mean time. Its two headings for the differences retain the historical labels R.$-$B. and R$-$B. The collected edition ends the excerpt with a bracketed statement on meridian observations by Groombridge and Maskeline. The first printing gives the corresponding Greenwich observations and spells the latter name Maskelyne on \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=97}{p.~89}. The journal scans are from the Bayerische Staatsbibliothek. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the September 1807 Report on Vesta}{nen-vesta1807september-sources}\hypertarget{nen-vesta1807september-sources}{}\zlabel{nen-vesta1807september-sources}
\begin{center}\textbf{Sources for the September 1807 Report on Vesta}\end{center}
\noindent This AI translation follows Franz Xaver von Zach’s report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~290--292. It includes statements by Heinrich Wilhelm Matthias Olbers and Carl Friedrich Gauss, and the Paris observations that Bouvard sent to Gauss. The first printing is article XXII, \textit{Fortgesetzte Nachrichten über den neuen von Dr. Olbers in Bremen entdeckten Planeten Vesta}, in the \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XVI, September 1807, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=299}{pp.~285}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=305}{291}. Olbers’s letter starts on \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=300}{p.~286}, the third elements are on \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=301}{p.~287}, and the comparison table and Gauss’s remarks on Harding’s atlas are on \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=302}{p.~288}.
\par\medskip
The heading of the comparison table gives mean time in Paris in the collected edition and mean time in Bremen in the first printing. The two editable Vesta signs follow their outlines in the collected edition. In the time entry for 13 April, the Göttingen digitization shows a raised diagonal stroke between 6 and 2. The \href{https://archive.org/details/werkecarlf06gausrich}{University of California Libraries copy} shows an additional, staggered trace. The mark’s identity is uncertain. The \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=302}{first printing} gives the value as 6.2 seconds. The ephemeris on \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=303}{p.~289}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=304}{p.~290}, and \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=305}{p.~291} of the journal is described in brackets in the collected edition. The journal scans are from the Bayerische Staatsbibliothek. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the December 1807 Comet Report}{nen-comet1807december-sources}\hypertarget{nen-comet1807december-sources}{}\zlabel{nen-comet1807december-sources}
\begin{center}\textbf{Sources for the December 1807 Comet Report}\end{center}
\noindent This AI translation follows the December 1807 comet excerpt in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~292. Franz Xaver von Zach introduces Carl Friedrich Gauss’s letter of 16 November 1807. The first printing is part of article XLIV, \textit{Fortgesetzte Nachrichten über den Cometen von 1807}, in the \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XVI, December 1807, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=576}{pp.~562}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=581}{567}. The introduction to the letter begins at the foot of \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=578}{p.~564}, and Gauss’s orbital elements and closing remarks are on \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=579}{p.~565}.
\par\medskip
The collected table includes a bracketed inclination and prints \textit{duchs} in its first row, where the journal prints \textit{durchs}. The journal scans are from the Bayerische Staatsbibliothek. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the January 1808 Juno Notice}{nen-juno1808elementsVII-sources}\hypertarget{nen-juno1808elementsVII-sources}{}\zlabel{nen-juno1808elementsVII-sources}
\begin{center}\textbf{Sources for the January 1808 Juno Notice}\end{center}
\noindent This AI translation follows the collected notice \textit{Juno. Elemente VII.} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~292--293. The original notice was printed under the heading \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, issue 14, 23 January 1808, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000131/full/1600,/0/default.jpg}{p.~129} and \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000132/full/1600,/0/default.jpg}{p.~130}. The Göttingen State and University Library copy has the name Gauß in the margin on p.~129. The notice refers to Gauss in the third person.
\par\medskip
The journal prints the VII. elements in the notice. The collected edition gives a bracketed reference to the separate letter to Bode of 24 January 1808 on p.~294 instead. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Two 1808 Letters to Bode}{nen-bode1808letters-sources}\hypertarget{nen-bode1808letters-sources}{}\zlabel{nen-bode1808letters-sources}
\begin{center}\textbf{Sources for the Two 1808 Letters to Bode}\end{center}
\noindent These AI translations follow Carl Friedrich Gauss’s two letters to Johann Elert Bode, dated 24 January and 23 July 1808, in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~293--296. Bode printed the letters together in the \textit{Astronomisches Jahrbuch für das Jahr 1811} (Berlin, 1808), \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=147}{pp.~135}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=151}{139}. The Bavarian State Library copy shows the January letter on \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=147}{p.~135}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=148}{p.~136} and the upper part of \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=149}{p.~137}, and the July letter at the foot of \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=149}{p.~137}, on \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=150}{p.~138} and on \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=151}{p.~139}.
\par\medskip
The collected edition begins the right ascension in the first row for 4 January with 325. The yearbook gives 525. In the 24 July satellite observation credited to Thiarks the collected edition gives $3\tfrac14$ f. for the Dollond instrument and the yearbook gives $3\tfrac12$ f. Both editions give 24 July within the letter dated 23 July. The collected edition describes the January ephemeris in brackets and leaves out two yearbook notes signed B. The translations follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the 25 January 1808 Letter to von Lindenau}{nen-lindenau1808-sources}\hypertarget{nen-lindenau1808-sources}{}\zlabel{nen-lindenau1808-sources}
\begin{center}\textbf{Source for the 25 January 1808 Letter to von Lindenau}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to von Lindenau of 25 January 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~296--298. It first appeared as \textit{Auszug aus einem Schreiben des Herrn Professors Gauss} in \textit{Monatliche Correspondenz}, vol.~XVII, February 1808, \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=188}{pp.~182}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=194}{188}, in the digitized copy of the Bavarian State Library.
\par\medskip
The collected edition refers its readers to the comet observations in the notice of 25 February and prints the Milan observations of Vesta alongside their differences. The first printing gives them on \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=189}{p.~183} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=190}{p.~184}. In the Pallas table the raised mark after 770 in the collected edition is retained. The first printing places a comma and seconds mark there. The letter in the collected edition ends with a bracketed description of the Juno ephemeris printed on \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=192}{pp.~186}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=194}{188} in the journal. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the Notice on the Comet of 1807}{nen-comet1807-feb1808-sources}\hypertarget{nen-comet1807-feb1808-sources}{}\zlabel{nen-comet1807-feb1808-sources}
\begin{center}\textbf{Source for the Notice on the Comet of 1807}\end{center}
\noindent This AI translation follows the notice dated 25 February 1808 as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~298--299. The notice appeared without a byline under the heading \textit{Göttingen} in \textit{Göttingische gelehrte Anzeigen}, issue~32, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000317/full/1600,/0/default.jpg}{pp.~313}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000318/full/1600,/0/default.jpg}{314} and \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000319/full/1600,/0/default.jpg}{315}. Its reporter speaks of Gauss in the third person.
\par\medskip
The first printing sets out the differences separately on p.~314. The collected edition places them alongside the observations, and its bracketed sentence describes this arrangement. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for Ceres, Elements XII}{nen-ceres1808xii-sources}\hypertarget{nen-ceres1808xii-sources}{}\zlabel{nen-ceres1808xii-sources}
\begin{center}\textbf{Source for Ceres, Elements XII}\end{center}
\noindent This AI translation follows the notice of 10 March 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~299--300. The notice appeared under the heading \textit{Göttingen} in \textit{Göttingische gelehrte Anzeigen}, issue~40, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000397/full/1600,/0/default.jpg}{pp.~393}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000398/full/1600,/0/default.jpg}{394} and \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000399/full/1600,/0/default.jpg}{395}. The text refers to Gauss in the third person.
\par\medskip
The first printing compares five oppositions. The collected edition also prints the comparison for 1808 and the differences for Elements XIII. Schering identifies both additions as being in Gauss’s hand. The collected edition also supplies the bracketed attribution to Harding. The unfilled latitude entry for 1808 and the irregular separator among the leaders for true longitude follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the 2 April 1808 Notice on the Comet of 1807}{nen-comet1807-apr1808-sources}\hypertarget{nen-comet1807-apr1808-sources}{}\zlabel{nen-comet1807-apr1808-sources}
\begin{center}\textbf{Source for the 2 April 1808 Notice on the Comet of 1807}\end{center}
\noindent This AI translation follows the notice dated 2 April 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~300--301. The notice appeared under the heading \textit{Göttingen} in \textit{Göttingische gelehrte Anzeigen}, issue~53, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000525/full/1600,/0/default.jpg}{pp.~521}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000526/full/1600,/0/default.jpg}{522} and \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000527/full/1600,/0/default.jpg}{523}. The notice presents Bessel’s observations from Lilienthal and a separate observation by Olbers from Bremen. Its reporter refers to Gauss in the third person.
\par\medskip
The collected edition uses decimal points in Bessel’s observations and decimal commas in the tables of parabolic and elliptical elements. This distinction is retained here. For related English terminology, see Charles Henry Davis’s 1857 translation of Gauss’s \textit{Theory of the Motion of the Heavenly Bodies Moving About the Sun in Conic Sections}, \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=89}{Book~I, Section~II, Article~57, p.~65}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the 27 June 1808 Letter to von Lindenau}{nen-lindenau1808june-sources}\hypertarget{nen-lindenau1808june-sources}{}\zlabel{nen-lindenau1808june-sources}
\begin{center}\textbf{Source for the 27 June 1808 Letter to von Lindenau}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Bernhard August von Lindenau of 27 June 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~301--303. It first appeared as item~IX, \textit{Auszug aus einem Schreiben des Hrn. Professors Gauß}, in the July 1808 issue of \textit{Monatliche Correspondenz}, vol.~XVIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=95}{pp.~83}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=96}{84}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=97}{85} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=98}{86}, in the digitized copy of the Bavarian State Library.
\par\medskip
The first printing gives Harding’s Dollond instrument as $3\tfrac12$ feet. The collected edition gives $3\tfrac14$ feet. The tables retain the collected readings, including Vesta’s aphelion in the letter and the perihelion in the separate report of 4 July.
\par\medskip
Gauss describes the four-observation problem in \textit{Theory of the Motion of the Heavenly Bodies Moving About the Sun in Conic Sections}, Book~II, Section~II. See \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=258}{Art.~164} and the \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=267}{Vesta example in Art.~171}, pp.~243--248, in Charles Henry Davis’s 1857 English translation. The book gives its own calculation and tabulated elements. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the Report on Vesta, Juno, Pallas and Ceres}{nen-planets1808july-sources}\hypertarget{nen-planets1808july-sources}{}\zlabel{nen-planets1808july-sources}
\begin{center}\textbf{Source for the Report on Vesta, Juno, Pallas and Ceres}\end{center}
\noindent This AI translation follows the report dated 4 July 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~303--304. It appeared under the heading \textit{Göttingen} in the combined issues 107 and 108 of the \textit{Göttingische gelehrte Anzeigen}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001071/full/1600,/0/default.jpg}{pp.~1065}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001072/full/1600,/0/default.jpg}{1066}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001073/full/1600,/0/default.jpg}{1067} and \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001074/full/1600,/0/default.jpg}{1068}. The collected edition cites issue 107. The report refers to Gauss in the third person.
\par\medskip
The first printing gives two observations of Juno on p.~1067. The collected edition directs readers to those rows in the letter of 27 June. The report’s Vesta table retains its perihelion entry, its own precision for the node and inclination, and the irregular separators of the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the 6 August 1808 Letter to von Lindenau}{nen-lindenau1808aug06-sources}\hypertarget{nen-lindenau1808aug06-sources}{}\zlabel{nen-lindenau1808aug06-sources}
\begin{center}\textbf{Source for the 6 August 1808 Letter to von Lindenau}\end{center}
\noindent This AI translation follows the 6 August 1808 letter from Carl Friedrich Gauss to Bernhard August von Lindenau in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~305--306. The first printing appeared as item~XXI, \textit{Auszug aus einem Schreiben des Hrn. Dr. Gauß}, in the August issue of \textit{Monatliche Correspondenz}, vol.~XVIII, pp.~\href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=193}{173}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=194}{174} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=195}{175}.
\par\medskip
The collected edition includes the handwritten Ceres entry and refers readers to the November notice for Vesta’s observations. Ernst Schering cites the related notice in the Göttingische gelehrte Anzeigen, issue 127, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001271/full/1600,/0/default.jpg}{1265}, for the sentence about the instruments still in Paris. Gauss’s Latin phrase \textit{levi calamo} conveys that he made the calculation quickly and without ceremony. For the instrument terminology, see \href{https://www.gutenberg.org/files/53172/old/53172-h/53172-h.htm#fig163}{J. Norman Lockyer, \textit{Stargazing: Past and Present}, p.~368}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for Juno Elements VIII}{nen-juno1808viii-sources}\hypertarget{nen-juno1808viii-sources}{}\zlabel{nen-juno1808viii-sources}
\begin{center}\textbf{Source for Juno Elements VIII}\end{center}
\noindent This AI translation follows the 25 August 1808 notice in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~306--307. The first printing appeared under \textit{Göttingen} in the \textit{Göttingischen gelehrten Anzeigen}, issue 136, pp.~\href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001359/full/1600,/0/default.jpg}{1353}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001360/full/1600,/0/default.jpg}{1354} and \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001361/full/1600,/0/default.jpg}{1355}.
\par\medskip
The collected notice refers to the observation table in the 6 August letter. The notice’s first printing gives the last figure of Juno’s right ascension on July~30 as 0, while the first printing of the 6 August letter and its collected text give 9. The notice and the later letter also give different values for the geocentric latitude at opposition. Both collected readings are preserved. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the 30 August 1808 Letter to von Lindenau}{nen-lindenau1808aug30-sources}\hypertarget{nen-lindenau1808aug30-sources}{}\zlabel{nen-lindenau1808aug30-sources}
\begin{center}\textbf{Source for the 30 August 1808 Letter to von Lindenau}\end{center}
\noindent This AI translation follows the 30 August 1808 letter from Carl Friedrich Gauss to Bernhard August von Lindenau in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~307. The first printing appeared as item~XXXIV, \textit{Auszug aus einem Schreiben des Herrn Professors Gauß}, in the September issue of \textit{Monatliche Correspondenz}, vol.~XVIII, pp.~\href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=291}{269}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=292}{270}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=293}{271}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=294}{272} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=295}{273}.
\par\medskip
The first printing repeats the orbital elements here. The collected edition refers to its separate Juno notice for the elements and places the passage on the altitude of the pole after the corresponding paper, on pp.~146--147. See also the partial English rendering in \href{https://doi.org/10.1007/978-3-319-58118-7_12}{Clifford J. Cunningham, \textit{Scientific Papers} (Springer, 2017), pp.~283--284}. This translation follows the collected edition’s divisions and table readings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for Vesta, Ceres, Comet (10 November 1808)}{nen-vestacerescomet1808nov-sources}\hypertarget{nen-vestacerescomet1808nov-sources}{}\zlabel{nen-vestacerescomet1808nov-sources}
\begin{center}\textbf{Source for Vesta, Ceres, Comet (10 November 1808)}\end{center}
\noindent This AI translation follows the 10 November 1808 report in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~308--309. The first of these leaves is printed as 380. The report first appeared under \textit{Göttingen} in the \textit{Göttingischen gelehrten Anzeigen}, issue 180, pp.~\href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001799/full/1600,/0/default.jpg}{1793}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001800/full/1600,/0/default.jpg}{1794} and \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001801/full/1600,/0/default.jpg}{1795}.
\par\medskip
The report distinguishes Bode’s Berlin observations, the Petersburg observations by Schubert and Wisniewsky communicated by Bode, and the Göttingen observations with Tiarks’s comparison. The July~2 declination is blank in both printings. The June~22 declination in this report and the one in the letter of 27 June are preserved as printed in the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for Vesta (8 April 1809)}{nen-vesta1809apr-sources}\hypertarget{nen-vesta1809apr-sources}{}\zlabel{nen-vesta1809apr-sources}
\begin{center}\textbf{Source for Vesta (8 April 1809)}\end{center}
\noindent This AI translation follows the 8 April 1809 report in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~309--311. The first printing appeared under \textit{Göttingen} in the \textit{Göttingischen gelehrten Anzeigen}, issue 55, pp.~\href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=539}{537}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=540}{538}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=541}{539} and \href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=542}{540}.
\par\medskip
The collected report gives the Paris and Göttingen observations, Vesta’s first observed opposition, its fourth set of elements, and relative brightness estimates. The 1811 epoch row retains the raised final dot in its leader. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the 20 May 1809 Letter to von Lindenau}{nen-lindenau1809may-sources}\hypertarget{nen-lindenau1809may-sources}{}\zlabel{nen-lindenau1809may-sources}
\begin{center}\textbf{Source for the 20 May 1809 Letter to von Lindenau}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~311--312. It first appeared as item XLV, \textit{Auszug aus einem Schreiben des Herrn Prof. Gauß}, in \textit{Monatliche Correspondenz}, vol.~XIX, May 1809, pp.~\href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n515.jpg}{501}, \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n516.jpg}{502} and \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n517.jpg}{503}. The digitized copy is from the New York Public Library.
\par\smallskip\noindent The collected edition adds the two bracketed passages, one on von Lindenau’s publication of the Ceres ephemeris and one on the February notice of Gauss’s pole-elevation programme. The quotation on the semicircle uses $\cos h$ in both printings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Ceres Elements XIII (3 June 1809)}{nen-ceres1809xiii-sources}\hypertarget{nen-ceres1809xiii-sources}{}\zlabel{nen-ceres1809xiii-sources}
\begin{center}\textbf{Sources for Ceres Elements XIII (3 June 1809)}\end{center}
\noindent This AI translation follows the Ceres report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~312--314. It first appeared under \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, issue 87, 3 June 1809, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00859/full/1600,/0/default.jpg}{857}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00860/full/1600,/0/default.jpg}{858}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00861/full/1600,/0/default.jpg}{859}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00862/full/1600,/0/default.jpg}{860}. The digitized copy is from the Bavarian State Library.
\par\smallskip\noindent Compare Bernhard August von Lindenau’s \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n518.jpg}{\textit{Fortgesetzte Nachrichten über die neuen Hauptplaneten}}, \textit{Monatliche Correspondenz}, vol.~XIX, May 1809, pp.~504--515, in the New York Public Library copy digitized by Google. The parallel account of Ceres is on pp.~504--507. The \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n525.jpg}{Ceres table} labels the last column as the logarithm of the distance, and the \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n526.jpg}{Juno table} labels it as the distance from Earth. The collected edition’s bracket is translated as printed.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for the 14 August 1809 Letter to von Lindenau}{nen-lindenau1809aug14-sources}\hypertarget{nen-lindenau1809aug14-sources}{}\zlabel{nen-lindenau1809aug14-sources}
\begin{center}\textbf{Source for the 14 August 1809 Letter to von Lindenau}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~314--315. It first appeared as item X, \textit{Auszug aus einem Schreiben des Hrn. Prof. Gauß}, in \textit{Monatliche Correspondenz}, vol.~XX, July 1809, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538610_00084/full/1600,/0/default.jpg}{78}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538610_00085/full/1600,/0/default.jpg}{79}. The journal issue and the letter retain their respective dates. The digitized copy is from the Bavarian State Library.
\par\smallskip\noindent For the instrument terminology, see the \href{https://www.lombardiabeniculturali.it/scienza-tecnologia/schede/ST060-00001/}{Lombardia Beni Culturali catalogue entry ST060-00001} and the \href{https://artsandculture.google.com/asset/equatorial-sector/OwGZAfaAaOv35g}{museum’s English object entry} for the Milan equatorial sector. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for Pallas, Ceres, Vesta (26 August 1809)}{nen-planets1809aug-sources}\hypertarget{nen-planets1809aug-sources}{}\zlabel{nen-planets1809aug-sources}
\begin{center}\textbf{Source for Pallas, Ceres, Vesta (26 August 1809)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), p.~315. It first appeared in the \textit{Göttingische gelehrte Anzeigen}, issue 136, 26 August 1809, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538676_00340/full/1600,/0/default.jpg}{1348}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538676_00341/full/1600,/0/default.jpg}{1349}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538676_00342/full/1600,/0/default.jpg}{1350}. The digitized copy is from the Bavarian State Library.
\par\smallskip\noindent The first printing repeats the two Pallas observations. The collected edition refers readers to the letter of 14 August for those observations. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the letter of 23 February 1810}{nen-lindenau1810feb23-sources}\hypertarget{nen-lindenau1810feb23-sources}{}\zlabel{nen-lindenau1810feb23-sources}
\begin{center}\textbf{Sources for the letter of 23 February 1810}\end{center}
\noindent This AI translation follows Gauss’s letter to Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~316--317. The letter appeared in \textit{Monatliche Correspondenz}, vol.~XXI, March 1810, item XXVI, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00284/full/1600,/0/default.jpg}{276}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00285/full/1600,/0/default.jpg}{277}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00286/full/1600,/0/default.jpg}{278}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00287/full/1600,/0/default.jpg}{279}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00288/full/1600,/0/default.jpg}{280}. The digitized journal copy is from the Bavarian State Library.
\par\smallskip\noindent The journal also prints a first-person account of the Pallas results on pp.~276--278 and two editorial footnotes on p.~280, the second signed v.~L. The collected edition gives the Pallas report separately and omits those footnotes. The time recorded for the third satellite’s emersion is 9\,43\,39.3 in the collected edition and 9\,43\,38.3 on p.~279 of the journal.
\par\smallskip\noindent Gauss refers to the method of least squares in Book II, Section III of his \href{https://www.e-rara.ch/zut/doi/10.3931/e-rara-522?lang=en}{\textit{Theoria motus}} (Hamburg, 1809, ETH Library copy Rar 4203). See also Barnaba Oriani’s \textit{Druckfehler}, item XXVII in the same journal issue, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00289/full/1600,/0/default.jpg}{281}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00290/full/1600,/0/default.jpg}{282}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00291/full/1600,/0/default.jpg}{283}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (24 February 1810)}{nen-pallas1810feb24-sources}\hypertarget{nen-pallas1810feb24-sources}{}\zlabel{nen-pallas1810feb24-sources}
\begin{center}\textbf{Sources for Pallas (24 February 1810)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauss’s \textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~317--318. It appeared in the \textit{Göttingische gelehrte Anzeigen}, issue 32, 24 February 1810, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00341/full/1600,/0/default.jpg}{305}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00342/full/1600,/0/default.jpg}{306}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00343/full/1600,/0/default.jpg}{307}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00344/full/1600,/0/default.jpg}{308}. The digitized copy is from the Bavarian State Library.
\par\smallskip\noindent The collected edition gives the north latitude at the 1808 opposition as 37\,33\,54. The two journal accounts give 37\,43\,54 (see \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00342/full/1600,/0/default.jpg}{p.~306} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00285/full/1600,/0/default.jpg}{\textit{Monatliche Correspondenz}, p.~277}). The collected report and the \textit{Anzeigen} give 57.3 as the last component of the declination for 29 September. On p.~278 of the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00286/full/1600,/0/default.jpg}{\textit{Correspondenz}}, it reads 57.4.
\par\smallskip\noindent The collected report marks the omission of Wisniewsky’s occultation table with two dashes. The table is on pp.~307--308 of the \textit{Anzeigen}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the letter of 17 August 1810}{nen-gaussexcerpt1810aug-sources}\hypertarget{nen-gaussexcerpt1810aug-sources}{}\zlabel{nen-gaussexcerpt1810aug-sources}
\begin{center}\textbf{Sources for the letter of 17 August 1810}\end{center}
\noindent This AI translation follows Gauss’s letter of 17 August 1810 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~318--319. The first printing is item XXXI in \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n4.jpg}{\textit{Monatliche Correspondenz}, vol.~XXII}, September 1810, pp.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n292.jpg}{289} and \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n293.jpg}{290}, in the University of Michigan copy digitized by Google and hosted by the Internet Archive.
\par\smallskip\noindent The collected heading cites volume XVIII. The journal title page identifies volume XXII and names F. von Zach as editor. The first printing has four opening dots and a period before the sentence beginning with the hope that work will have resumed. It uses prime signs for the two quantities measured in time and spells the observing site Freytagswerder. The translation follows the collected text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the letter to Bode}{nen-bode1810sep-sources}\hypertarget{nen-bode1810sep-sources}{}\zlabel{nen-bode1810sep-sources}
\begin{center}\textbf{Sources for the letter to Bode}\end{center}
\noindent This AI translation follows Gauss’s letter to Johann Elert Bode of 2 September 1810 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~319. Bode printed the excerpt on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538342_00245/full/1600,/0/default.jpg}{237} of the \textit{Astronomisches Jahrbuch für 1813} (Berlin, 1810), following the ephemeris on pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538342_00244/full/1600,/0/default.jpg}{236}--237. Bode’s signed note on the following page, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538342_00246/full/1600,/0/default.jpg}{238}, is separate. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The bracket identifying the ephemeris belongs to the collected edition. The yearbook puts a period after Gauss says that the recipient already knows of the government’s plans. The collected text runs into the amount of 200000 francs without punctuation at that point. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for New Elements of Pallas}{nen-pallaselements1810oct-sources}\hypertarget{nen-pallaselements1810oct-sources}{}\zlabel{nen-pallaselements1810oct-sources}
\begin{center}\textbf{Sources for New Elements of Pallas}\end{center}
\noindent This AI translation follows \textit{Neue Pallaselemente} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~320. Item XLV of \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n4.jpg}{\textit{Monatliche Correspondenz}, vol.~XXII}, October 1810, names Gauss on p.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n403.jpg}{400} and prints his ephemeris on pp.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n404.jpg}{401}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n405.jpg}{402} and \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n406.jpg}{403}. The digitized University of Michigan copy is available from the Internet Archive.
\par\smallskip\noindent The collected version preserves the report and orbital elements, followed by a bracket describing the ephemeris. The first-person plural is the voice of the report, which names Gauss in the third person as the person who calculated the ephemeris. The ascending-node row, the comma-shaped leader in the inclination row and the angular marks follow the collected version. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (December 1810)}{nen-pallas1810dec-sources}\hypertarget{nen-pallas1810dec-sources}{}\zlabel{nen-pallas1810dec-sources}
\begin{center}\textbf{Sources for Pallas (December 1810)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~320--322. The corresponding passages appeared in item LXII of \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n4.jpg}{\textit{Monatliche Correspondenz}, vol.~XXII}, December 1810, pp.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n594.jpg}{591}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n595.jpg}{592}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n596.jpg}{593}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n597.jpg}{594} and \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n598.jpg}{595}. The University of Michigan copy was digitized by Google and is available from the Internet Archive.
\par\smallskip\noindent The journal introduces a letter from Gauss dated 2 December. The collected text begins with the quotation, includes his prediction for 15 December, and ends with his reply to the report of the observation. In the table on p.~594 the journal gives the year 1810 and the declination $21^{\circ}\;58^{\prime\prime}7$. The collected edition gives 1809 and $22^{\circ}\;58^{\prime\prime}7$. The orbital elements on p.~592 also differ in the minutes of the angle in the eccentricity row and the seconds of inclination. The translation follows the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (14 January 1811)}{nen-pallas1811jan-sources}\hypertarget{nen-pallas1811jan-sources}{}\zlabel{nen-pallas1811jan-sources}
\begin{center}\textbf{Sources for Pallas (14 January 1811)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~322--324. The report appeared under the heading Göttingen in the \textit{Göttingische gelehrte Anzeigen}, issues 8 and 9, 14 January 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00109/full/1600,/0/default.jpg}{73}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00110/full/1600,/0/default.jpg}{74}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00111/full/1600,/0/default.jpg}{75}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00112/full/1600,/0/default.jpg}{76} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00113/full/1600,/0/default.jpg}{77}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The correction table in the collected edition has a mark with a vertical stem and a right arm before the declination value 13 on 27 December. The first printing has a full plus sign. The collected mark is reproduced as an editable contour. The estimated southern declination in the Seeberg observation is $20^{\circ}\;58^{\prime}$ in the collected edition and $21^{\circ}\;58^{\prime}$ on p.~76 of the journal. The October ephemeris is in \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n403.jpg}{\textit{Monatliche Correspondenz}, October 1810, pp.~400--403}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the letter of 14 January 1811}{nen-lindenau1811jan-sources}\hypertarget{nen-lindenau1811jan-sources}{}\zlabel{nen-lindenau1811jan-sources}
\begin{center}\textbf{Sources for the letter of 14 January 1811}\end{center}
\noindent This AI translation follows Gauss’s letter to Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~325. The first printing appeared as item VIII of the \textit{Monatliche Correspondenz}, vol.~XXIII, January 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538612_00105/full/1600,/0/default.jpg}{97} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538612_00106/full/1600,/0/default.jpg}{98}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent Gauss refers to the elements in the \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n595.jpg}{December 1810 issue, p.~592}. The daily mean tropical motion is written $768.980$ in the collected letter. The first printing uses the double prime and decimal comma. The first printing also includes the ephemeris for 3 February to 12 April 1811, represented in the collected letter by the bracketed dates. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Juno (10 June 1811)}{nen-juno1811jun-sources}\hypertarget{nen-juno1811jun-sources}{}\zlabel{nen-juno1811jun-sources}
\begin{center}\textbf{Sources for Juno (10 June 1811)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~325--326. The report appeared under the heading Göttingen in the \textit{Göttingische gelehrte Anzeigen}, issues 92 and 93, 10 June 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00949/full/1600,/0/default.jpg}{913} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00950/full/1600,/0/default.jpg}{914}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The collected edition adds the bracketed reference to p.~305 of this volume. The observations, opposition and orbital elements follow the collected edition’s notation. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the letter of 3 August 1811}{nen-lindenau1811aug-sources}\hypertarget{nen-lindenau1811aug-sources}{}\zlabel{nen-lindenau1811aug-sources}
\begin{center}\textbf{Sources for the letter of 3 August 1811}\end{center}
\noindent This AI translation follows Gauss’s letter to Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~326--327. The first printing appeared as an extract in the \textit{Monatliche Correspondenz}, vol.~XXIV, August 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00190/full/1600,/0/default.jpg}{180}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00191/full/1600,/0/default.jpg}{181} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00192/full/1600,/0/default.jpg}{182}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The journal gives Gauss’s title as \textit{Ritter der westphälischen Krone}. An editorial footnote on p.~182 says that the ephemeris will appear in the next issue. The collected edition omits the title and footnote and includes the bracketed handwritten remark, which is absent from the first printing. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas. Comet. (17 August 1811)}{nen-pallascomet1811aug-sources}\hypertarget{nen-pallascomet1811aug-sources}{}\zlabel{nen-pallascomet1811aug-sources}
\begin{center}\textbf{Sources for Pallas. Comet. (17 August 1811)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~327--330. It appeared under the heading Göttingen in the \textit{Göttingische gelehrte Anzeigen}, issue 130, 17 August 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00265/full/1600,/0/default.jpg}{1289}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00266/full/1600,/0/default.jpg}{1290}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00267/full/1600,/0/default.jpg}{1291}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00268/full/1600,/0/default.jpg}{1292} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00269/full/1600,/0/default.jpg}{1293}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent For the 1811 mean-longitude difference, p.~329 of the collected edition gives $-2.2$ and p.~1291 of the first printing gives $-3{,}2$. For the missing declination in the Berlin observation of 18 February the collected edition has three dashes and the first printing has three points. The collected edition spells the word for the comet’s parabolic elements \textit{parobolischen}. The first printing has \textit{parabolischen}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Juno (August 1811)}{nen-juno1811aug-sources}\hypertarget{nen-juno1811aug-sources}{}\zlabel{nen-juno1811aug-sources}
\begin{center}\textbf{Sources for Juno (August 1811)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~330--331. The original appeared as item XXI, \textit{Fortgesetzte Nachrichten über den neuen Haupt-Planeten Juno}, in the \textit{Monatliche Correspondenz}, vol.~XXIV, August 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00196/full/1600,/0/default.jpg}{186}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00197/full/1600,/0/default.jpg}{187} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00198/full/1600,/0/default.jpg}{188}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The original gives vol.~XVIII, p.~270 for the September 1808 report. A footnote on p.~187 refers the opposition result to issue 92 of the \textit{Göttingische gelehrte Anzeigen}. Wachter’s ephemeris for 1812 begins on p.~188. The collected edition gives the dates in brackets. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (10 February and 29 August 1811)}{nen-pallas1811letters-sources}\hypertarget{nen-pallas1811letters-sources}{}\zlabel{nen-pallas1811letters-sources}
\begin{center}\textbf{Sources for Pallas (10 February and 29 August 1811)}\end{center}
\noindent This AI translation follows the two letters in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~331--333. The letters by Carl Friedrich Gauss appeared under the heading \textit{Astronomische Beobachtungen und Bemerkungen, vom Hrn. Prof. Gauss in Göttingen. Aus zweyen Briefen Desselben} in the \textit{Astronomisches Jahrbuch für das Jahr 1814}, edited by Johann Elert Bode (Berlin, 1811), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00254/full/1600,/0/default.jpg}{246}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00255/full/1600,/0/default.jpg}{247}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00256/full/1600,/0/default.jpg}{248} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00257/full/1600,/0/default.jpg}{249}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The first printing gives 25 May for the Vesta opposition and 3 hours for the Paris time of the 1807 Ceres opposition, where the collected edition gives 15 May and 8 hours. The second term for the perturbation of the latitude of Ceres begins with $+14{,}17$ in the first printing and $-14.17$ in the collected edition. Two first-print footnotes concern sending the meridian observations to Gauss and printing the ephemerides later in the volume. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (10 September 1811)}{nen-comet1811sep10-sources}\hypertarget{nen-comet1811sep10-sources}{}\zlabel{nen-comet1811sep10-sources}
\begin{center}\textbf{Sources for Comet (10 September 1811)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter and supplement in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~333--335. They appeared under the heading \textit{Beobachtungen und Elemente der Bahn des Kometen von 1811 und Zusatz zu seiner Theoria motus corp. coelest.} in the \textit{Astronomisches Jahrbuch für das Jahr 1814}, edited by Johann Elert Bode (Berlin, 1811). The item begins on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00262/full/1600,/0/default.jpg}{254}, continues on pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00263/full/1600,/0/default.jpg}{255} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00264/full/1600,/0/default.jpg}{256}, and ends on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00265/full/1600,/0/default.jpg}{257}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The yearbook gives nine observations by von Zach and a forecast of 3 months, where the collected edition gives new observations and 4 months. The yearbook has an editorial note on the timing of the occultation and gives $z$ in place of $x$ on p.~257. The collected text gives $-z$ in place of $x$. A small mark to the upper left of the numerator 2 in the formula for $\xi$ appears in the collected edition and is reproduced as editable contours. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (letters of 8 and 16 September 1811)}{nen-comet1811septletters-sources}\hypertarget{nen-comet1811septletters-sources}{}\zlabel{nen-comet1811septletters-sources}
\begin{center}\textbf{Sources for Comet (letters of 8 and 16 September 1811)}\end{center}
\noindent This AI translation follows the report and extracts from Carl Friedrich Gauss’s letters in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~335--337. The extracts appeared within item XXXI, \textit{Ueber den grossen Cometen von 1811}, in the \textit{Monatliche Correspondenz}, vol.~XXIV, September 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00314/full/1600,/0/default.jpg}{304}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00315/full/1600,/0/default.jpg}{305}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00316/full/1600,/0/default.jpg}{306} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00317/full/1600,/0/default.jpg}{307}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The dates of the letters appear in footnotes on pp.~304 and 306 of the journal and in the text of the collected edition. The first printing and the collected text both give 0 as the hour for 17 September. The point before 27 in the September ephemeris appears in the collected edition. The historical note cites the August issue, p.~180. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (21 September 1811)}{nen-comet1811sept21-sources}\hypertarget{nen-comet1811sept21-sources}{}\zlabel{nen-comet1811sept21-sources}
\begin{center}\textbf{Sources for Comet (21 September 1811)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~337--338. It first appeared under the heading Göttingen in the \textit{Göttingische gelehrte Anzeigen}, issue 151, 21 September 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00473/full/1600,/0/default.jpg}{1497}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00474/full/1600,/0/default.jpg}{1498} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00475/full/1600,/0/default.jpg}{1499}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent For 22 October, p.~338 of the collected edition gives 0 as the hour and p.~1499 of the first printing gives 9. The report gives the comet’s distances from Earth directly. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (October 1811)}{nen-comet1811oct-sources}\hypertarget{nen-comet1811oct-sources}{}\zlabel{nen-comet1811oct-sources}
\begin{center}\textbf{Sources for Comet (October 1811)}\end{center}
\noindent This AI translation follows the editorial report and the excerpt from Carl Friedrich Gauss’s letter of 14 October 1811 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~338--340. The first printing is item XL, \textit{Über den großen Cometen von 1811}, in the \textit{Monatliche Correspondenz}, vol.~XXIV, October 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00418/full/1600,/0/default.jpg}{406}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00419/full/1600,/0/default.jpg}{407}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00420/full/1600,/0/default.jpg}{408}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00421/full/1600,/0/default.jpg}{409}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00422/full/1600,/0/default.jpg}{410} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00423/full/1600,/0/default.jpg}{411}. It identifies itself as a continuation of the September item beginning on p.~289. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The journal dates the letter in a footnote on p.~409. The collected edition incorporates the date into the text and ends with Gauss’s remark that Olbers will write in more detail. The journal then resumes the editorial report and begins the comparisons with von Zach’s observations at Marseille. The journal also marks the 10 September entry of $-27$ in declination with a double prime, uses different time marks for the perihelion passage, marks the units in the inclination and squares the cosine in all three coordinate formulas. The translation preserves the collected edition’s signs, units and denominators. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (November 1811)}{nen-comet1811nov-sources}\hypertarget{nen-comet1811nov-sources}{}\zlabel{nen-comet1811nov-sources}
\begin{center}\textbf{Sources for Comet (November 1811)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~341--342. The collected text gives Göttingen, 15 November, as its dateline. The letter appears in two excerpts in item XLIX, \textit{Über den großen Cometen von 1811}, in the \textit{Monatliche Correspondenz}, vol.~XXIV, November 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00521/full/1600,/0/default.jpg}{507}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00531/full/1600,/0/default.jpg}{517}. The first excerpt begins on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00526/full/1600,/0/default.jpg}{512} and ends on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00527/full/1600,/0/default.jpg}{513}. The second starts on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00529/full/1600,/0/default.jpg}{515} and continues through p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00530/full/1600,/0/default.jpg}{516} to the first paragraph on p.~517. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The journal dates the first excerpt 15 November in a footnote and gives both 10 and 15 November in the footnote to the second. Its note citing Burckhardt on the comet of 1301 is part of the journal’s editorial material. The journal uses a singular “observation” on p.~516 where the collected edition has the plural, and it gives 119 7 32 for the right ascension on 1 April where the collected edition gives 119 7 38. The translation follows the collected reading. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (19 December 1811)}{nen-comet1811dec19-sources}\hypertarget{nen-comet1811dec19-sources}{}\zlabel{nen-comet1811dec19-sources}
\begin{center}\textbf{Sources for Comet (19 December 1811)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~342--343. The first printing appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~201 of 19 December 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00977/full/1600,/0/default.jpg}{2001}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00978/full/1600,/0/default.jpg}{2002}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00979/full/1600,/0/default.jpg}{2003} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00980/full/1600,/0/default.jpg}{2004}. The date at the end of the report is 12 December. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent On p.~2002 the journal gives 35 seconds in the time of perihelion passage, while the collected text gives 55. The journal prints Nicolai’s sixteen-row ephemeris for January 1812 on p.~2003, where the collected text has three dashes. The two points in the right ascensions for 17 and 20 November in the Marseille table follow the collected printing. They have no assigned numerical meaning here. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (December 1811, Monatliche Correspondenz)}{nen-comet1811decmc-sources}\hypertarget{nen-comet1811decmc-sources}{}\zlabel{nen-comet1811decmc-sources}
\begin{center}\textbf{Sources for Comet (December 1811, Monatliche Correspondenz)}\end{center}
\noindent This AI translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~343--344. The first printing was in item LVII, \textit{IIter Comet vom Jahre 1811}, in \textit{Monatliche Correspondenz}, vol.~XXIV, December 1811, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00611/full/1600,/0/default.jpg}{595}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00612/full/1600,/0/default.jpg}{596}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00613/full/1600,/0/default.jpg}{597} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00614/full/1600,/0/default.jpg}{598}. The Göttingen extract begins on p.~596 after earlier material on Seeberg and observations by Olbers and Blanpain. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The collected text puts the date of Gauss’s letter in the running text, where the journal had given it in a footnote. The numbers, punctuation of the tables and both opening quotation marks follow the collected text. For 11 December this report gives seconds of 18.0 in right ascension and 46.4 in declination. The separate December report in the \textit{Göttingische gelehrte Anzeigen} gives 20.5 and 54.7. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (January 1812, Monatliche Correspondenz)}{nen-comet1812janmc-sources}\hypertarget{nen-comet1812janmc-sources}{}\zlabel{nen-comet1812janmc-sources}
\begin{center}\textbf{Sources for Comet (January 1812, Monatliche Correspondenz)}\end{center}
\noindent This AI translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~345. The bracketed passage is from the collected edition. The text that follows comes from the end of Gauss’s letter of 16 January 1812 in item VIII, \textit{Aus zwey Schreiben des Herrn Professor Gauss}, \textit{Monatliche Correspondenz}, vol.~XXV, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00100/full/1600,/0/default.jpg}{94}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00101/full/1600,/0/default.jpg}{95}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00102/full/1600,/0/default.jpg}{96} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00103/full/1600,/0/default.jpg}{97}.
\par\smallskip\noindent The article mentioned in the bracket is the Göttingen report in \textit{Göttingische gelehrte Anzeigen}, no.~15, 25 January 1812, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00191/full/1600,/0/default.jpg}{147}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00192/full/1600,/0/default.jpg}{148} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00193/full/1600,/0/default.jpg}{149}. The two journal copies are held by the Bavarian State Library. The conjunction times follow the collected edition’s notation. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (25 January 1812)}{nen-comet1812jan25-sources}\hypertarget{nen-comet1812jan25-sources}{}\zlabel{nen-comet1812jan25-sources}
\begin{center}\textbf{Sources for Comet (25 January 1812)}\end{center}
\noindent This AI translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~345--347. The report first appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~15 of 25 January 1812, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00191/full/1600,/0/default.jpg}{147}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00192/full/1600,/0/default.jpg}{148}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00193/full/1600,/0/default.jpg}{149} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00194/full/1600,/0/default.jpg}{150}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The collected heading cites pp.~147--149. The 15-row ephemeris referred to at the end of the report is printed on p.~150 of the journal. In the collected edition, the report ends with the paragraph introducing the ephemeris. The formula notation and the tabular values in this translation follow the collected text, including the curled form of the second constant. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (letter of 1 March 1812)}{nen-comet1812march1-sources}\hypertarget{nen-comet1812march1-sources}{}\zlabel{nen-comet1812march1-sources}
\begin{center}\textbf{Sources for Comet (letter of 1 March 1812)}\end{center}
\noindent This AI translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~347--348. Gauss’s letter is dated 1 March and appeared as item XIX, \textit{Aus einem Schreiben des Hrn. Prof. Gauss}, in the February 1812 issue of \textit{Monatliche Correspondenz}, vol.~XXV, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00214/full/1600,/0/default.jpg}{206} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00215/full/1600,/0/default.jpg}{207}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The notation of the observations follows the collected text. For 162 Mayer, this letter gives 27.0 seconds for Harding and 27.5 for Gauss. The separate report of 7 March gives 27.0 for Gauss and 27.5 for Harding. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Observation (7 March 1812)}{nen-observation1812march7-sources}\hypertarget{nen-observation1812march7-sources}{}\zlabel{nen-observation1812march7-sources}
\begin{center}\textbf{Sources for Observation (7 March 1812)}\end{center}
\noindent This AI translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~348. The report appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~38, 7 March 1812, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00413/full/1600,/0/default.jpg}{369} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00414/full/1600,/0/default.jpg}{370}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The first Mayer entry reads 16c in the collected text and 160 on p.~369 of the journal. For 162 Mayer this report gives 27.0 seconds for Gauss and 27.5 for Harding. Gauss’s letter of 1 March assigns these values the other way round. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (letter of 15 April 1812)}{nen-pallas1812apr15-sources}\hypertarget{nen-pallas1812apr15-sources}{}\zlabel{nen-pallas1812apr15-sources}
\begin{center}\textbf{Sources for Pallas (letter of 15 April 1812)}\end{center}
\noindent This AI translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~349. Gauss’s letter of 15 April appeared as item XXXVI, \textit{Aus einem Schreiben des Hrn. Prof. Gauss}, in \textit{Monatliche Correspondenz}, vol.~XXV, April 1812, p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00403/full/1600,/0/default.jpg}{389}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The notation follows the collected edition. The observation uses the Pallas symbol, and the expression in the paragraph on perturbations uses the symbols for Jupiter and Pallas. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (25 April 1812)}{nen-pallas1812apr25-sources}\hypertarget{nen-pallas1812apr25-sources}{}\zlabel{nen-pallas1812apr25-sources}
\begin{center}\textbf{Sources for Pallas (25 April 1812)}\end{center}
\noindent This AI translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~349--351. The report appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~67, 25 April 1812, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00701/full/1600,/0/default.jpg}{657}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00702/full/1600,/0/default.jpg}{658}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00703/full/1600,/0/default.jpg}{659} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00704/full/1600,/0/default.jpg}{660}. The digitized copy is held by the Bavarian State Library. The report includes two communications from a letter of 26 March by Friedrich Wilhelm Bessel to Gauss.
\par\smallskip\noindent On p.~659 the journal gives 37 as the first number of the declination for Sequens and 3 seconds 321 as the annual motion in declination of the primary star. The collected text gives 47 and 2 seconds 321, respectively, with the positive sign on the annual motion. This translation retains the collected values. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (5 May 1812)}{nen-bode1812may5-sources}\hypertarget{nen-bode1812may5-sources}{}\zlabel{nen-bode1812may5-sources}
\begin{center}\textbf{Sources for Gauss to Bode (5 May 1812)}\end{center}
\noindent This AI translation follows Gauss’s letter of 5 May 1812 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~351--354. Its first printing appeared as observations of Pallas, the second comet of 1811 and its orbital elements, stellar occultations, and related matters, in \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00005/full/1600,/0/default.jpg}{\textit{Astronomisches Jahrbuch für das Jahr 1815}}, edited by Johann Elert Bode (Berlin, 1812), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00198/full/1600,/0/default.jpg}{190}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00199/full/1600,/0/default.jpg}{191}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00200/full/1600,/0/default.jpg}{192}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00201/full/1600,/0/default.jpg}{193}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00202/full/1600,/0/default.jpg}{194}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The yearbook includes a note on p.~190 signed B., which is outside the collected text. On p.~192 it prints a single prime after 39 in the perihelion longitude, and on p.~193 it gives $+5^{\prime\prime}4$ for the 9 December declination residual. The collected edition has a double prime after 39 and gives $+3^{\prime\prime}4$. The translation follows the collected readings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (letter of 4 August 1812)}{nen-pallas1812aug4-sources}\hypertarget{nen-pallas1812aug4-sources}{}\zlabel{nen-pallas1812aug4-sources}
\begin{center}\textbf{Sources for Pallas (letter of 4 August 1812)}\end{center}
\noindent This AI translation follows Gauss’s letter of 4 August 1812 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~354--356. The letter first appeared in \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XXVI, August 1812, item XIII, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00207/full/1600,/0/default.jpg}{199}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00208/full/1600,/0/default.jpg}{200}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00209/full/1600,/0/default.jpg}{201}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00210/full/1600,/0/default.jpg}{202}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00211/full/1600,/0/default.jpg}{203}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent In the opposition table the journal has $48\;16\;26.1\;\mathrm{N}.$ for the true geocentric latitude, whereas the collected letter has $48\;18\;26.1\;\mathrm{N}.$ The collected observations also retain four points after the declination for 9 April, two horizontal strokes before the first declination difference, and the distinct spellings Burkhardt in the text and Burckhardt in the table. The translation follows the collected letter. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (report of 8 August 1812)}{nen-pallas1812aug8-sources}\hypertarget{nen-pallas1812aug8-sources}{}\zlabel{nen-pallas1812aug8-sources}
\begin{center}\textbf{Sources for Pallas (report of 8 August 1812)}\end{center}
\noindent This AI translation follows the report of 8 August 1812 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~356--357. It first appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~127, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_00223/full/1600,/0/default.jpg}{1257}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_00224/full/1600,/0/default.jpg}{1258}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_00225/full/1600,/0/default.jpg}{1259}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The true longitude at opposition on p.~1258 of the journal is $259^{\circ}\;27^{\prime}\;51^{\prime\prime}7$. The collected report gives $259^{\circ}\;37^{\prime}\;51^{\prime\prime}7$. The translation retains the collected figure. Gauss’s separate letter of 4 August gives its own opposition figures. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (22 August 1812)}{nen-bode1812aug22-sources}\hypertarget{nen-bode1812aug22-sources}{}\zlabel{nen-bode1812aug22-sources}
\begin{center}\textbf{Sources for Gauss to Bode (22 August 1812)}\end{center}
\noindent This AI translation follows Gauss’s letter of 22 August 1812 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~357--360. Its first printing appeared in \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00005/full/1600,/0/default.jpg}{\textit{Astronomisches Jahrbuch für das Jahr 1815}}, edited by Johann Elert Bode (Berlin, 1812), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00253/full/1600,/0/default.jpg}{245}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00254/full/1600,/0/default.jpg}{246}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00255/full/1600,/0/default.jpg}{247}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00256/full/1600,/0/default.jpg}{248}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00257/full/1600,/0/default.jpg}{249}, in the digitized Bavarian State Library copy.
\par\smallskip\noindent The collected letter gives January in the Juno observations and June in the comparison. The first printing also has those month labels. It supplies 1811 beside the epoch and a decimal comma in the last declination difference on p.~248. The collected letter has no year on the epoch line and has $-45\;0$ in that difference. The yearbook also contains three notes signed B. on p.~249, including a reference to the Juno ephemeris that follows in the yearbook. These belong to the first printing. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Juno (9 September 1812)}{nen-juno1812sept9-sources}\hypertarget{nen-juno1812sept9-sources}{}\zlabel{nen-juno1812sept9-sources}
\begin{center}\textbf{Sources for Juno (9 September 1812)}\end{center}
\noindent This AI translation follows the letter of 9 September 1812 in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~360--361. The letter first appeared as item XXIV of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XXVI (September 1812), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00307/full/1600,/0/default.jpg}{297}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00308/full/1600,/0/default.jpg}{298}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00309/full/1600,/0/default.jpg}{299}, here linked to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The first printing repeats month and declination labels by ditto marks, has $+22{,}4$ for the July 12 right-ascension difference, and specifies north after the geocentric latitude of the opposition. The collected text omits those ditto marks, gives $+22\;4$ and leaves the direction unstated in the opposition result. Both editions say fourth and sixth columns in the discussion of the earlier intersection. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Vesta (24 December 1812)}{nen-vesta1812dec24-sources}\hypertarget{nen-vesta1812dec24-sources}{}\zlabel{nen-vesta1812dec24-sources}
\begin{center}\textbf{Sources for Vesta (24 December 1812)}\end{center}
\noindent This AI translation follows the report of 24 December 1812 in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~361--364. Its first printing is headed Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~205, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01007/full/1600,/0/default.jpg}{2041}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01008/full/1600,/0/default.jpg}{2042}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01009/full/1600,/0/default.jpg}{2043}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01010/full/1600,/0/default.jpg}{2044}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01011/full/1600,/0/default.jpg}{2045}, here linked to the Bavarian State Library’s digitized copy. The report includes the closing account of Nicolai’s work on the second comet of 1811.
\par\smallskip\noindent Both editions leave the day unstated in the line giving the October opposition. In Enke’s elements on p.~2044, the first printing ends the longitude of perihelion with $31{,}1$ and includes degree and minute marks and a seconds mark in the sine expression for the eccentricity. The collected text has $249^{\circ}\;38^{\prime}\;31.4$ for the longitude and gives the sine argument without those marks. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (April 1813)}{nen-comet1813apr-sources}\hypertarget{nen-comet1813apr-sources}{}\zlabel{nen-comet1813apr-sources}
\begin{center}\textbf{Sources for Comet (April 1813)}\end{center}
\noindent This AI translation follows the excerpt in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~364--365, headed Comet. It comes from item XLIV of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XXVII (April 1813), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538616_00402/full/1600,/0/default.jpg}{388}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538616_00403/full/1600,/0/default.jpg}{389}, here linked to the Bavarian State Library’s digitized copy. The collected excerpt begins with Gauss’s five positions and ends with Enke at work revising the elements.
\par\smallskip\noindent Both the collected text and the first printing give 71 seconds in Harding’s observation. For Gauss’s second set of elements the collected text gives May 15.93437 for the perihelion passage, and the first printing gives May 19,93437. The four comet signs follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Instruments (10 May 1813)}{nen-instruments1813may-sources}\hypertarget{nen-instruments1813may-sources}{}\zlabel{nen-instruments1813may-sources}
\begin{center}\textbf{Sources for Instruments (10 May 1813)}\end{center}
\noindent This AI translation follows the report in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~365--367. It first appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~75 (10 May 1813), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00757/full/1600,/0/default.jpg}{745}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00758/full/1600,/0/default.jpg}{746}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00759/full/1600,/0/default.jpg}{747}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00760/full/1600,/0/default.jpg}{748}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00761/full/1600,/0/default.jpg}{749}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00762/full/1600,/0/default.jpg}{750}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00763/full/1600,/0/default.jpg}{751}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00764/full/1600,/0/default.jpg}{752}, here linked to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The first printing includes the price list and subsequent institute notice on pp.~750--752. The collected edition ends with a bracketed editorial note about the list and spells the name Frauenhofer in that note. The two editions give three quarters of a second for the range of the declination determinations. The point in the sentence about measuring angles with the theodolite follows the collected text. Translation and typesetting produced by AI.
\par\smallskip\noindent For terminology on related instruments see \href{https://catalogue.museogalileo.it/object/RepeatingCircle.html}{Museo Galileo, inv.~576}, \href{https://zbirka.fgg.uni-lj.si/en/instrument/11}{University of Ljubljana, no.~11}, \href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/2015/}{Deutsches Museum, Inv.~2015}.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (5 and 12 July 1813)}{nen-comet1813jul-sources}\hypertarget{nen-comet1813jul-sources}{}\zlabel{nen-comet1813jul-sources}
\begin{center}\textbf{Sources for Comet (5 and 12 July 1813)}\end{center}
\noindent This AI translation follows the excerpt headed Comet in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~368. The letters of 5 and 12 July 1813 were first printed together as item IX of \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XXVIII (July 1813), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00103/full/1600,/0/default.jpg}{97}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00104/full/1600,/0/default.jpg}{98}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00105/full/1600,/0/default.jpg}{99}, here linked to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The collected excerpt marks its omissions with dashes. The first printing includes Pond’s star table and the accompanying discussion on pp.~97--98. The comet observations and elements are on p.~99. The two entries for 25 April are distinct in both editions. The comet sign follows the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (31 August 1813)}{nen-pallas1813aug-sources}\hypertarget{nen-pallas1813aug-sources}{}\zlabel{nen-pallas1813aug-sources}
\begin{center}\textbf{Sources for Pallas (31 August 1813)}\end{center}
\noindent This AI translation follows the letter of 31 August 1813 in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~368--369. It first appeared as item XXI, \textit{Aus einem Schreiben des Hrn. Prof. Gauss}, in \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XXVIII (August 1813), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00205/full/1600,/0/default.jpg}{197}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00206/full/1600,/0/default.jpg}{198}, here linked to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The first printing opens with four points. The collected text opens with three dashes. For 16 August the first printing gives five points in both declination cells. The collected text gives five in the observations and four in the differences. It also omits the marks that repeat the month in the first table and uses raised u, m and s for the time units. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (4 November 1813)}{nen-pallas1813nov-sources}\hypertarget{nen-pallas1813nov-sources}{}\zlabel{nen-pallas1813nov-sources}
\begin{center}\textbf{Sources for Pallas (4 November 1813)}\end{center}
\noindent This AI translation follows the report headed Pallas in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~369--370. It first appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~176 (4 November 1813), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_00729/full/1600,/0/default.jpg}{1753}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_00730/full/1600,/0/default.jpg}{1754}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_00731/full/1600,/0/default.jpg}{1755}, here linked to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The period after “opposition” in the opening paragraph follows the collected text, as do the references in square brackets. The first printing abbreviates repeated observer names in the comparison table and uses decimal commas. Both editions leave the first observed declination unsigned, whereas the separate letter of 31 August gives it with a plus sign. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Juno (8, 9 and 16 December 1813)}{nen-juno1813dec-sources}\hypertarget{nen-juno1813dec-sources}{}\zlabel{nen-juno1813dec-sources}
\begin{center}\textbf{Sources for Juno (8, 9 and 16 December 1813)}\end{center}
\noindent This AI translation follows the correspondence dated 8, 9 and 16 December 1813 in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~370--372. It first appeared as item LXIII, \textit{Auszug aus zweyen Schreiben des Hrn. Professor Gauss}, in \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, vol.~XXVIII (December 1813), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00590/full/1600,/0/default.jpg}{574}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00591/full/1600,/0/default.jpg}{575}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00592/full/1600,/0/default.jpg}{576}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00593/full/1600,/0/default.jpg}{577}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00594/full/1600,/0/default.jpg}{578}, here linked to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The first printing begins the letters of 8 and 16 December with points and includes notes signed N. on pp.~575--577. The collected edition uses dashes at those openings and omits the notes. In the Pallas comparison, the first printing ends at opposition IX. The collected edition includes opposition X and Schering’s bracketed remark. Both give 0.4267631 for the logarithm in the Juno elements. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Juno (23 December 1813)}{nen-juno1813dec23-sources}\hypertarget{nen-juno1813dec23-sources}{}\zlabel{nen-juno1813dec23-sources}
\begin{center}\textbf{Sources for Juno (23 December 1813)}\end{center}
\noindent This AI translation follows the report headed Juno in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~372--373. It first appeared under Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~204 (23 December 1813), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_01009/full/1600,/0/default.jpg}{2033}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_01010/full/1600,/0/default.jpg}{2034}, here linked to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The collected report uses a plural in the sentence about the calculation of the opposition. The first printing uses a singular. Both give 5 seconds for the opposition time and retain the double prime in the observation time. The separate December correspondence gives 25 seconds for the opposition. George’s Harp renders \textit{Georgsharfe}, shown as \textit{Harpa Georgii} on \href{https://www.e-rara.ch/i3f/v20/3341782/full/2200,/0/default.jpg}{plate XII} of Johann Elert Bode’s \textit{Uranographia} (Berlin, 1801), ETH-Bibliothek Zürich, Rar 10278. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (31 January 1814)}{nen-comet1814jan-sources}\hypertarget{nen-comet1814jan-sources}{}\zlabel{nen-comet1814jan-sources}
\begin{center}\textbf{Sources for Comet (31 January 1814)}\end{center}
\noindent This AI translation follows the report headed Comet in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~373--375. Its source is the Göttingen report in \textit{Göttingische gelehrte Anzeigen}, no.~19 (31 January 1814), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00191/full/1600,/0/default.jpg}{185}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00192/full/1600,/0/default.jpg}{186}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00193/full/1600,/0/default.jpg}{187}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00194/full/1600,/0/default.jpg}{188}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00195/full/1600,/0/default.jpg}{189}, here linked to the Bavarian State Library’s digitized copy. The comet account ends on p.~188. The same issue continues with a report on precession and the separate Juno addendum.
\par\smallskip\noindent The collected edition gives the observer’s name as Wisniwsky and prints the right ascension for comparison star IV from Bessel’s two observations as 322 44 56.1. The first printing gives Wisniewsky and 322 44 36,1. The two colons in the numerical tables follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Juno (31 January 1814)}{nen-juno1814jan-sources}\hypertarget{nen-juno1814jan-sources}{}\zlabel{nen-juno1814jan-sources}
\begin{center}\textbf{Sources for Juno (31 January 1814)}\end{center}
\noindent This AI translation follows the report headed Juno in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~375. The report appeared under Göttingen in the \textit{Göttingische gelehrte Anzeigen}, no.~19 (31 January 1814), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00195/full/1600,/0/default.jpg}{p.~189}. The link leads to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent Both editions head the observation table 1812. The observations in Bessel’s footnote in the separate December 1813 correspondence carry the year 1813. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (29 May 1814)}{nen-pallas1814may-sources}\hypertarget{nen-pallas1814may-sources}{}\zlabel{nen-pallas1814may-sources}
\begin{center}\textbf{Sources for Pallas (29 May 1814)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter headed Pallas in his \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~376--377. Gauss sent it from Göttingen on 29 May 1814 to Johann Elert Bode, editor of the \textit{Astronomisches Jahrbuch}. It appeared in the yearbook for 1817 (Berlin, 1814), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00220/full/1600,/0/default.jpg}{212}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00221/full/1600,/0/default.jpg}{213}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00222/full/1600,/0/default.jpg}{214}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00223/full/1600,/0/default.jpg}{215}. The links lead to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The first printing’s heading names Juno’s observations and new orbital elements, the next opposition of Pallas and astronomical news. A note on p.~212 signed B. identifies the earlier Juno letter as dated 10 December 1813. The collected edition prints the letter under Pallas and gives neither the longer heading nor that note. Both editions give the instrument maker’s name as Frauenhofer. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Vesta (13 August 1814)}{nen-vesta1814aug-sources}\hypertarget{nen-vesta1814aug-sources}{}\zlabel{nen-vesta1814aug-sources}
\begin{center}\textbf{Sources for Vesta (13 August 1814)}\end{center}
\noindent This AI translation follows the report headed Vesta in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~377--379. The report appeared under Göttingen in the \textit{Göttingische gelehrte Anzeigen}, no.~129 (13 August 1814), pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001287/full/1600,/0/default.jpg}{1281}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001288/full/1600,/0/default.jpg}{1282}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001289/full/1600,/0/default.jpg}{1283}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001290/full/1600,/0/default.jpg}{1284}. The links lead to the digitized copy at the Göttingen State and University Library.
\par\smallskip\noindent The collected edition gives the latitude of the new Königsberg Observatory as $54^{\circ}\,42^{\prime}\,50^{\prime\prime}31$ and dates Nicolai’s penultimate comparison row, with right ascension difference $+5.58$, to 26 February. The first printing gives $54^{\circ}\,17^{\prime}\,50^{\prime\prime}31$ on p.~1282 and the day 29 in that row on p.~1283, with the difference printed as $+5{,}58$. The issue of 12 December 1814 identifies the latitude’s 17 minutes as a printing error in a \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001996/full/1600,/0/default.jpg}{footnote on p.~1988} and gives 42 minutes. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (12 December 1814)}{nen-pallas1814dec-sources}\hypertarget{nen-pallas1814dec-sources}{}\zlabel{nen-pallas1814dec-sources}
\begin{center}\textbf{Sources for Pallas (12 December 1814)}\end{center}
\noindent This AI translation follows the report headed Pallas in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~379--381. It appeared under the second Göttingen heading in the \textit{Göttingische gelehrte Anzeigen}, no.~199 (12 December 1814), pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001993/full/1600,/0/default.jpg}{1985}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001994/full/1600,/0/default.jpg}{1986}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001995/full/1600,/0/default.jpg}{1987}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001996/full/1600,/0/default.jpg}{1988}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001997/full/1600,/0/default.jpg}{1989}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001998/full/1600,/0/default.jpg}{1990}. The links lead to the digitized copy at the Göttingen State and University Library.
\par\smallskip\noindent The collected edition has Seberg in the table heading, a space in the last declination cell for 3 November (10 6), and $-12.9$ for the mean-longitude difference in the second opposition. The first printing gives Seeberg, 10,6 and $-2{,}9$, respectively. The December report gives 50.5 seconds in the prediction of the opposition, and the separate May letter gives 50 seconds.
\par\smallskip\noindent \textit{First-print footnote, p.~1988.} A printing error in no.~129, p.~1282, gave its latitude as $54^{\circ}\,17^{\prime}\,50^{\prime\prime}3$ instead of $54^{\circ}\,42^{\prime}\,50^{\prime\prime}3$. The note refers to the new Königsberg Observatory and belongs to the first printing. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (20 March 1815)}{nen-comet1815mar-sources}\hypertarget{nen-comet1815mar-sources}{}\zlabel{nen-comet1815mar-sources}
\begin{center}\textbf{Sources for Comet (20 March 1815)}\end{center}
\noindent This AI translation follows the report headed Comet in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~382. The report appeared under Göttingen in the \textit{Göttingische gelehrte Anzeigen}, no.~45 (20 March 1815), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538686_00449/full/1600,/0/default.jpg}{p.~441}. The link leads to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The report gives news of the discovery from Heinrich Wilhelm Olbers’s letter of 7 March to Carl Friedrich Gauss, followed by the account of the search at the Göttingen Observatory. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (8 April 1815)}{nen-comet1815apr-sources}\hypertarget{nen-comet1815apr-sources}{}\zlabel{nen-comet1815apr-sources}
\begin{center}\textbf{Sources for Comet (8 April 1815)}\end{center}
\noindent This AI translation follows the report headed Comet in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~382--383. It appeared under Göttingen in the \textit{Göttingische gelehrte Anzeigen}, no.~55 (8 April 1815), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538686_00545/full/1600,/0/default.jpg}{537}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538686_00546/full/1600,/0/default.jpg}{538}. The links lead to the Bavarian State Library’s digitized copy.
\par\smallskip\noindent The collected edition gives the longitude of perihelion as $246^{\circ}\,7^{\prime}\,2^{\prime\prime}$. The first printing gives $146^{\circ}\,7^{\prime}\,2^{\prime\prime}$. Both print Enke and give 59 13 3 as the right ascension on 30 March. The translation uses Auriga for the constellation called Fahrmann in the collected edition and Fuhrmann in the first printing. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Pallas (letters of 1 February and 24 April 1815)}{nen-pallascorr1815-sources}\hypertarget{nen-pallascorr1815-sources}{}\zlabel{nen-pallascorr1815-sources}
\begin{center}\textbf{Sources for Pallas (letters of 1 February and 24 April 1815)}\end{center}
\noindent This AI translation follows the two letters from Carl Friedrich Gauss to Johann Elert Bode under Pallas in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~383--385. Bode printed the excerpts with a collective heading covering Pallas, the winter solstice of 1814, the comet of 1815 and barometric height measurement in the \textit{Astronomisches Jahrbuch für 1818} (Berlin, 1815), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00175/full/1600,/0/default.jpg}{167}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00181/full/1600,/0/default.jpg}{173}. The links lead to the Bavarian State Library copy.
\par\smallskip\noindent The footnote attached to the mention of Enke’s ephemeris on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00176/full/1600,/0/default.jpg}{168} reads, in translation, “It already appears above.” The section on barometric height measurement, with three tables and a worked example, runs from p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00177/full/1600,/0/default.jpg}{169} through the upper part of p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00180/full/1600,/0/default.jpg}{172} in the yearbook. The collected text in Volume~VI omits both.
\par\smallskip\noindent The yearbook gives 9~46~58 for the mean time on 25~March and 59~13~3 for the right ascension on 30~March. The collected letters give 9~46~38 and 59~14~3, respectively. The yearbook gives the longitude of perihelion as $146^{\circ}\,7^{\prime}\,2^{\prime\prime}$, and the collected letters give $146^{\circ}\,7\,2$. The separate collected report of 8~April gives $246^{\circ}\,7^{\prime}\,2^{\prime\prime}$. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (3 July 1815)}{nen-comet1815jul-sources}\hypertarget{nen-comet1815jul-sources}{}\zlabel{nen-comet1815jul-sources}
\begin{center}\textbf{Sources for Comet (3 July 1815)}\end{center}
\noindent This AI translation follows the report headed Comet in Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~385--387. The first printing appeared under Göttingen in the \textit{Göttingische gelehrte Anzeigen}, no.~105 (3 July 1815). The collected heading gives pp.~1041..1043. The complete first printing runs from p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538687_00367/full/1600,/0/default.jpg}{1041} through p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538687_00371/full/1600,/0/default.jpg}{1045} in the Bavarian State Library copy.
\par\smallskip\noindent The first printing gives the ascending node of the parabolic orbit as $82\,43\,6$, while the collected edition marks the units, $82^{\circ}\,43^{\prime}\,6^{\prime\prime}$. For the brightness on 20~June, the first printing gives $\frac{9}{10}$ on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538687_00370/full/1600,/0/default.jpg}{1044} and the collected edition $\frac{3}{10}$. The fraction in the orbital period is $\frac{1}{3}$ in the first printing, with the preceding digits faint, and $\frac{1}{8}$ in the collected edition’s $77\frac{1}{8}$ years. The body retains the collected readings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (9 August 1815)}{nen-bode1815aug-sources}\hypertarget{nen-bode1815aug-sources}{}\zlabel{nen-bode1815aug-sources}
\begin{center}\textbf{Sources for Gauss to Bode (9 August 1815)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Johann Elert Bode in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~387--389. Bode printed it with a heading on the comet observations, orbital elements and observations of Juno in the \textit{Astronomisches Jahrbuch für 1818} (Berlin, 1815), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00237/full/1600,/0/default.jpg}{229}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00240/full/1600,/0/default.jpg}{232}. The links lead to the Bavarian State Library copy.
\par\smallskip\noindent The yearbook gives 59~13~3 for the comet’s right ascension on 30~March (p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00238/full/1600,/0/default.jpg}{230}), while the collected letter gives 59~13~2. On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00239/full/1600,/0/default.jpg}{231} the yearbook has \textit{Elemente}, where the collected edition prints \textit{Elemnnte}, rendered here as “elements.” Both printings give 20~37 followed by a colon in the declination for 27~July.
\par\smallskip\noindent On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00240/full/1600,/0/default.jpg}{232} the yearbook gives the period as $77\tfrac13$ years and Juno’s declination on 29~March as $1\,32\,30{,}1$ N. The collected letter gives $77\tfrac12$ years and $1\,32\,38.1$ N. In the elliptical elements the yearbook says “distance at perihelion” and gives the ascending node without unit marks. The collected edition says “distance from perihelion” and marks the node as $83^{\circ}\,26^{\prime}\,21^{\prime\prime}$. Both printings give half an arcminute for the mount. The spelling \textit{Frauenhofer} follows the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (18 September 1815)}{nen-comet1815sep-sources}\hypertarget{nen-comet1815sep-sources}{}\zlabel{nen-comet1815sep-sources}
\begin{center}\textbf{Sources for Comet (18 September 1815)}\end{center}
\noindent This AI translation follows the report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~389--391, printed in the \textit{Göttingische gelehrte Anzeigen}, no.~149 (18 September 1815), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00113/full/1600,/0/default.jpg}{1473}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00116/full/1600,/0/default.jpg}{1476}. The first-print links lead to the Bavarian State Library copy. For the citation of Möbius’s elements, see \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00593/full/1600,/0/default.jpg}{\textit{Monatliche Correspondenz}, vol.~XXVIII, p.~577}, where a note signed N. gives Möbius’s comparison and revised elements.
\par\smallskip\noindent The first printing has \textit{Fraunhofer} on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00114/full/1600,/0/default.jpg}{1474} and three asterisks before the Juno passage on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00115/full/1600,/0/default.jpg}{1475}. Both printings give 59~13~3 for the comet’s right ascension on 30~March and 30.1 seconds (30,1 in the first printing) for Juno’s declination on 29~March, whereas the collected August letter to Bode gives 59~13~2 and 38.1 respectively. Both report printings give the double-prime sign in the time on 1~March.
\par\smallskip\noindent The first printing gives Juno’s perihelion longitude as 53~14~53,8 without unit marks and marks the inclination as $13^{\circ}\,14^{\prime}\,0^{\prime\prime}1$. The collected report marks the longitude and leaves the inclination components unmarked. The last sentence has \textit{Hrn.\ N.} in the first printing and names Nicolai in the collected edition. The translation follows the collected readings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (10 August 1816)}{nen-bode1816aug-sources}\hypertarget{nen-bode1816aug-sources}{}\zlabel{nen-bode1816aug-sources}
\begin{center}\textbf{Sources for Gauss to Bode (10 August 1816)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Johann Elert Bode in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~392--393. The \textit{Astronomisches Jahrbuch für 1819} (Berlin, 1816), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00225/full/1600,/0/default.jpg}{219}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00227/full/1600,/0/default.jpg}{221}, prints it under a heading on Pallas’s opposition for 1817, the observations and new orbital elements of Juno, and variable stars. The yearbook links lead to the Bavarian State Library copy.
\par\smallskip\noindent The yearbook adds two footnotes. The one attached to the enclosed ephemerides on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00225/full/1600,/0/default.jpg}{219} reads \textit{Folgen nachher.} (“They follow below.”). The one attached to Harding’s ephemeris on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00227/full/1600,/0/default.jpg}{221} reads \textit{Folgt nachher.} (“It follows below.”). The collected letter ends after the last annual decrease in the variable-star table. Its text does not include the enclosed ephemerides.
\par\smallskip\noindent On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00226/full/1600,/0/default.jpg}{220} the yearbook’s brightness table has no 1818 entry, while the collected edition gives 0.02122. The yearbook uses $27^{\prime\prime}{,}5$ in the June~12 observation and $812^{\prime\prime}{,}40187$ for the daily tropical motion. The collected text gives $27^{\mathrm s}5$ and $812^{\prime\prime}40187$. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Polaris and the Sun (18 July 1817)}{nen-polaris1817jul-sources}\hypertarget{nen-polaris1817jul-sources}{}\zlabel{nen-polaris1817jul-sources}
\begin{center}\textbf{Sources for Polaris and the Sun (18 July 1817)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter of 18 July 1817 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~393--399. The first printing is item XII, an extract from a letter to the director of the Seeberg Observatory, in Bernhard von Lindenau and Johann Gottlieb Friedrich Bohnenberger’s \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, vol.~IV, July and August 1817, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00119/full/1600,/0/default.jpg}{119}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00131/full/1600,/0/default.jpg}{131}. The first-print links lead to the Bavarian State Library copy.
\par\smallskip\noindent On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00119/full/1600,/0/default.jpg}{119} the first printing marks the eastward offset as $1^{\prime\prime}{,}90$, whereas the collected edition uses $1^{\mathrm s}90$. In the conjecture about the Sun’s center of gravity, the first printing gives $\frac{1}{400}$ and $\frac{1}{1000}$ on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00124/full/1600,/0/default.jpg}{124}, and the collected edition gives $\frac{1}{100}$ and $\frac{1}{1000}$. On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00126/full/1600,/0/default.jpg}{126} the first printing has no column for Bessel’s refraction and gives 7,2 for the April~8 barometer reading, which appears as 7~2 in the collected table.
\par\smallskip\noindent On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00128/full/1600,/0/default.jpg}{128} both editions give 30,81 as the last entry of the second clock-time row. The first printing gives 61~30,15 for the June~20 reduction on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00129/full/1600,/0/default.jpg}{129}, against the collected 61~30~15. On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00130/full/1600,/0/default.jpg}{130} it gives $51^{\circ}\,31^{\prime}\,45^{\prime\prime}{,}21$ for the solar result reduced to the center of the observatory. The collected edition prints $50^{\circ}\,31^{\prime}\,45^{\prime\prime}21$. The first printing says \textit{Reduction} on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00131/full/1600,/0/default.jpg}{131} where the collected edition says \textit{Refraction}. The translation follows the collected edition, including its three bracketed handwritten annotations. The footnote on Westphal’s coefficients is in both editions. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (17 March and 15 August 1817)}{nen-bodemaraug1817-sources}\hypertarget{nen-bodemaraug1817-sources}{}\zlabel{nen-bodemaraug1817-sources}
\begin{center}\textbf{Sources for Gauss to Bode (17 March and 15 August 1817)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letters to Johann Elert Bode as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~399--402. The first printing appeared under the collective title \textit{Astronomische Beobachtungen und Bemerkungen, vom Hrn. Prof. Ritter Gauß in Göttingen, aus Briefen desselben} in the \textit{Astronomisches Jahrbuch für 1820} (Berlin, 1817), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00205/full/1600,/0/default.jpg}{201}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00209/full/1600,/0/default.jpg}{205}. The links to the first printing lead to the Bavarian State Library copy.
\par\smallskip\noindent The yearbook has two printing notes on the opening page. The first follows the mention of the ephemeris and reads “It follows below.” The second follows Gauss’s question about the winter sky and reads “See my observations on p.~90 and following.” Neither note is in the collected letters. The ephemeris mentioned in the letter is outside the collected text.
\par\smallskip\noindent On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00206/full/1600,/0/default.jpg}{202} the yearbook uses short dash leaders for the lunar ingresses and marks the eastward offset as $1^{\prime\prime}{,}90$ of time. The collected edition uses dotted leaders and $1^{\mathrm s}90$. The entries 16,16 for April~11 and 49,60 for May~7 on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00207/full/1600,/0/default.jpg}{203} and the solar value $51^{\circ}\,31^{\prime}\,45^{\prime\prime}{,}21$ with both $4^{\prime\prime}{,}1$ differences on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00208/full/1600,/0/default.jpg}{204} belong to this pair of letters. The separate July letter has its own readings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the stellar occultations (8 March 1818)}{nen-occult1818mar-sources}\hypertarget{nen-occult1818mar-sources}{}\zlabel{nen-occult1818mar-sources}
\begin{center}\textbf{Sources for the stellar occultations (8 March 1818)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s occultation observations sent to Johann Elert Bode, as printed in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~402. The \textit{Astronomisches Jahrbuch für 1821} (Berlin, 1818), p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00238/full/1600,/0/default.jpg}{232}, credits Gauss in Göttingen. The link leads to the Bavarian State Library copy.
\par\smallskip\noindent The yearbook uses a raised h, a prime and a double prime in the January entry and a comma before its final zero. The collected edition uses the raised u, m and s and places the zero directly after the s. The paired observations by Gauss and Harding and the Virgo and Taurus signs are retained. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the comet report (March and April 1818)}{nen-comet1818zaa-sources}\hypertarget{nen-comet1818zaa-sources}{}\zlabel{nen-comet1818zaa-sources}
\begin{center}\textbf{Sources for the comet report (March and April 1818)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s report in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~402--403. It first appeared as item XXXIV, \textit{Auszug aus einem Briefe des Herrn Hofrath Ritter Gauß}, in Bernhard von Lindenau and Johann Gottlieb Friedrich Bohnenberger’s \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, vol.~V, March and April 1818, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00286/full/1600,/0/default.jpg}{276}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00287/full/1600,/0/default.jpg}{277}. The links lead to the Bavarian State Library copy.
\par\smallskip\noindent The first printing gives the logarithm as 0,07937 and the comparison star’s declination as $45^{\circ}\,9^{\prime}$. The collected edition has 0.07937 and $15^{\circ}\,9^{\prime}$. It also prints the comet’s time offset as $14^{\prime\prime}98$, where the first printing gives $14^{\prime\prime}{,}98$. The collected edition includes the four later observations of the star marked as a manuscript addition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the comet report (13 April 1818)}{nen-comet1818gga-sources}\hypertarget{nen-comet1818gga-sources}{}\zlabel{nen-comet1818gga-sources}
\begin{center}\textbf{Sources for the comet report (13 April 1818)}\end{center}
\noindent This AI translation follows the report printed in Carl Friedrich Gauss’s \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~403--404. The collected edition cites the \textit{Göttingische gelehrte Anzeigen}, no.~60, 13 April 1818, pp.~593--594. The report refers to Gauss in the third person and speaks in the first person plural when presenting the results to readers.
\par\smallskip\noindent The collected edition prints \textit{Dphemeride} in its bracketed sentence, rendered here as \textit{Dphemeris}. The sentence refers to the ephemeris printed in the preceding report. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Borda’s Circle}{nen-bordacircle1818-sources}\hypertarget{nen-bordacircle1818-sources}{}\zlabel{nen-bordacircle1818-sources}
\begin{center}\textbf{Sources for Borda’s Circle}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s \textit{Borda’s Kreis} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~404--409. It first appeared as item XXIV, \textit{Ueber einige Berichtigungen an Bordaischen Wiederholungskreisen}, in Bernhard von Lindenau and Johann Gottlieb Friedrich Bohnenberger’s \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, vol.~V, March and April 1818, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00208/full/1600,/0/default.jpg}{198}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00221/full/1600,/0/default.jpg}{211}. The first-print links lead to the Bavarian State Library copy. The collected heading for the journal citation spells Lindenau as \textit{Liadenau}.
\par\smallskip\noindent On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00210/full/1600,/0/default.jpg}{200} the first printing defines $M$ and $N$ using the second axis as the common axis. The collected text uses the third. On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00214/full/1600,/0/default.jpg}{204} the first printing gives $\cos I=\sin a\sin b$ and one expression for the tangent of $\eta$ involving $\sin a\sin b$. The collected edition instead uses the product of the tangents of $b$ and $c$ with a minus sign in the cosine formula and gives two radical expressions for the tangent. On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00217/full/1600,/0/default.jpg}{207} the first printing names $a$ and $b$ in the discussion of the horizontal position. The collected edition names $c$ and $b$. The translation follows the collected text and retains its unbarred radicals and distinct forms for $\upsilon$ and $V$. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Instruments (8 August 1818)}{nen-instruments1818aug-sources}\hypertarget{nen-instruments1818aug-sources}{}\zlabel{nen-instruments1818aug-sources}
\begin{center}\textbf{Sources for Instruments (8 August 1818)}\end{center}
\noindent This AI translation follows \textit{Instrumente} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~410--414. The report first appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~127, 8 August 1818, pp.~\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1257}{1257}--\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1267}{1267}. The first-print links lead to the digitized copy on Google Books. The report speaks in the first person plural and refers to Gauss in the third person.
\par\smallskip\noindent In the table of Polaris observations and the sentence that follows it, p.~\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1263}{1263} of the first printing has a decimal comma in the correction for 26 June and gives the mean correction with the final digits 83. The collected edition has no decimal point in that cell and gives the mean with the final digits 88. The first printing also has decimal commas in three Uranus entries on pp.~\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1264}{1264}--\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1265}{1265} where the collected text has no visible decimal points. The translation retains the collected readings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (7 September 1818)}{nen-bodesep1818-sources}\hypertarget{nen-bodesep1818-sources}{}\zlabel{nen-bodesep1818-sources}
\begin{center}\textbf{Sources for Gauss to Bode (7 September 1818)}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s letter to Johann Elert Bode in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~414--416. It first appeared under the title \textit{Ueber den Repsoldschen Meridiankreis, Beobachtung des Uranus, Saturns und der Pallas etc.} as item~24 in Bode’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00003/full/1600,/0/default.jpg}{\textit{Astronomisches Jahrbuch für das Jahr 1821}} (Berlin, 1818), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00218/full/1600,/0/default.jpg}{212}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00222/full/1600,/0/default.jpg}{216}. The yearbook links lead to the Bavarian State Library copy.
\par\smallskip\noindent Two notes appear on p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00219/full/1600,/0/default.jpg}{213} of the first printing. The first is attached to the mention of the Pallas ephemeris: “Follows later.” The ephemeris calculated by Dirksen appears separately as item~30, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00230/full/1600,/0/default.jpg}{224}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00231/full/1600,/0/default.jpg}{225}, and covers 7 August 1819 to 6 June 1820 for midnight in Göttingen. The second note is attached to Gauss’s remark that Bode had doubtless seen the circle: “The ingenious instrument maker showed it to me when I was in Hamburg in 1810. B.”
\par\smallskip\noindent In the first printing, p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00220/full/1600,/0/default.jpg}{214} labels the first group of Polaris observations \textit{Jul.}, where the collected text has \textit{Juni}. On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00221/full/1600,/0/default.jpg}{215} the mean correction is marked with a double prime, where the collected text has a raised \textit{s}. The Uranus declination on 3 June ends in $41^{\prime\prime},5$ in the first printing and $41^{\prime\prime}6$ in the collected letter. Both the irregular verb after the singular “column” and the spelling “obsorvations” reflect the collected text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (18 February 1819)}{nen-cometfeb1819-sources}\hypertarget{nen-cometfeb1819-sources}{}\zlabel{nen-cometfeb1819-sources}
\begin{center}\textbf{Sources for Comet (18 February 1819)}\end{center}
\noindent This AI translation follows \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~417--419. The report first appeared under the heading Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~28, 18 February 1819, pp.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA273}{273}--278. The University of Michigan copy digitized by Google was consulted for pp.~273--\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA277}{277}. The report refers to Gauss in the third person.
\par\smallskip\noindent The first printing gives 9,52933 for the logarithm of the least distance in Nicolai’s provisional parabolic elements on p.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA274}{274}, where the collected edition has 0.52933. The date 1818 November and the wording “longitude of the ascending comet” in the comparison with the comet of 1805 also occur on p.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA276}{276} of the first printing. The translation follows the collected readings, including the figure “about 40” without a unit in the right-ascension comparison. The historical footnote about probable Seeberg time also appears on p.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA275}{275} of the first printing. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (24 May 1819)}{nen-cometmay1819-sources}\hypertarget{nen-cometmay1819-sources}{}\zlabel{nen-cometmay1819-sources}
\begin{center}\textbf{Sources for Comet (24 May 1819)}\end{center}
\noindent This AI translation follows \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~420--422. The collected edition cites \textit{Göttingische gelehrte Anzeigen}, no.~83, 24 May 1819, pp.~825--829. The report continues the discussion in the \hyperlink{native-422}{report of 18 February 1819}. It speaks in the first person plural and refers to Gauss in the third person.
\par\smallskip\noindent The translation retains the irregular agreement in the opening sentence, the full stop after “believe,” the colon after 53 in the second table, the repeated time unit in the Seeberg time, and the number 32 without a prime in the first position computed from the newer elements. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Instruments (18 October 1819)}{nen-instrumentsoct1819-sources}\hypertarget{nen-instrumentsoct1819-sources}{}\zlabel{nen-instrumentsoct1819-sources}
\begin{center}\textbf{Sources for Instruments (18 October 1819)}\end{center}
\noindent This AI translation follows \textit{Instrumente} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~422--424. The report first appeared under \textit{Göttingen} in \textit{Göttingische gelehrte Anzeigen}, no.~167, 18 October 1819. The collected edition cites pp.~1665--1669. In the \href{https://books.google.com/books?id=SggWAAAAYAAJ&pg=PA1665}{New York Public Library copy digitized by Google}, the report continues onto \href{https://books.google.com/books?id=SggWAAAAYAAJ&pg=PA1670}{p.~1670}, with the observations of 85 Pegasi and the final paragraph on its proper motion.
\par\smallskip\noindent The collected edition gives the opening cross-reference to the \hyperlink{native-415}{earlier report on Repsold’s meridian circle}. The translation follows the collected edition’s probable-error notation and retains the numeral 1 in the Draco designation and the missing preposition in the phrase about the pulley and the ceiling. The reporter speaks in the first person plural and refers to Gauss in the third person. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Instruments (Yearbook for 1822)}{nen-instruments1822-sources}\hypertarget{nen-instruments1822-sources}{}\zlabel{nen-instruments1822-sources}
\begin{center}\textbf{Sources for Instruments (Yearbook for 1822)}\end{center}
\noindent This AI translation follows \textit{Instrumente} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~424--428. In the \textit{Astronomisches Jahrbuch für das Jahr 1822}, edited by Johann Elert Bode and issued in Berlin in 1819, the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00241/full/1600,/0/default.jpg}{first-print heading} credits Gauss with the observations and instrument description and Dirksen with the comet’s orbital elements. The report occupies pp.~235--241 in the Bavarian State Library copy. Gauss writes in the first person and addresses the recipient directly.
\par\smallskip\noindent In the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00242/full/1600,/0/default.jpg}{first-print elements}, the time of perihelion is given on 27 June with a raised h. The translation follows the collected edition’s 28 June and raised n, retains the incomplete construction about the precision of the zenith distances, and gives both of Gauss’s statements about the value of \(a\). The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00246/full/1600,/0/default.jpg}{historical footnote on the two equations} is present in both editions. The collected edition’s reference for the weights points to the \hyperlink{native-415}{earlier report on Repsold’s meridian circle}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (21 March 1820)}{nen-bodemarch1820-sources}\hypertarget{nen-bodemarch1820-sources}{}\zlabel{nen-bodemarch1820-sources}
\begin{center}\textbf{Sources for Gauss to Bode (21 March 1820)}\end{center}
\noindent This AI translation follows \textit{Gauss an Bode} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~428--429. In the \textit{Astronomisches Jahrbuch für das Jahr 1823}, edited by Johann Elert Bode and issued in Berlin in 1820, the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00166/full/1600,/0/default.jpg}{first-print heading} describes observations of Saturn and Vesta in 1819 and Pallas and Mars in 1820, made with the transit telescope at Göttingen Observatory and sent in by Gauss on 21 March 1820. The report occupies pp.~160--161 in the Bavarian State Library copy.
\par\smallskip\noindent The collected edition gives the last number in the 23 January Mars entry as 8.0, where the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00167/full/1600,/0/default.jpg}{first printing} has 8,1. The October 1819 \hyperlink{native-427-part-lower}{instruments report} gives 36.3 for Saturn on 1 October and 58.0 for Vesta on 24 September. Both witnesses to the March letter give 36.9 and 58.1, respectively. The tables here follow the collected edition, including its arrangement of units and headings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Meridian Circle (5 June 1820)}{nen-meridianjune1820-sources}\hypertarget{nen-meridianjune1820-sources}{}\zlabel{nen-meridianjune1820-sources}
\begin{center}\textbf{Sources for Meridian Circle (5 June 1820)}\end{center}
\noindent This AI translation follows \textit{Meridiankreis} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~429--433. The \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000901/full/1600,/0/default.jpg}{first printing} appeared under \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, no.~91, 5 June 1820, pp.~905--912. The digitized copy is held by the Göttingen State and University Library. The report speaks in the first person plural and names Gauss as the observer in the third person. Its reference to Reichenbach’s transit instrument leads to the \hyperlink{native-427-part-lower}{October 1819 report}.
\par\smallskip\noindent The first printing has 14 seconds on \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000902/full/1600,/0/default.jpg}{p.~906}. The collected edition prints a point before 14. On \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000907/full/1600,/0/default.jpg}{p.~911}, the first printing includes the collimation error in the Pole Star heading. The collected edition names the culmination error there. The collected 11 April Mars entry has a space where the \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000908/full/1600,/0/default.jpg}{first printing} places a comma between 20 and 3 in the time. This translation preserves the collected readings. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (3 September 1820)}{nen-bodeseptember1820-sources}\hypertarget{nen-bodeseptember1820-sources}{}\zlabel{nen-bodeseptember1820-sources}
\begin{center}\textbf{Sources for Gauss to Bode (3 September 1820)}\end{center}
\noindent This AI translation follows \textit{Gauss an Bode} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~433--434. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00234/full/1600,/0/default.jpg}{first printing} appeared under \textit{Astronomische Beobachtungen im Jahr 1820} in the \textit{Astronomisches Jahrbuch für das Jahr 1823}, edited by Johann Elert Bode and issued in Berlin in 1820, pp.~228--230. The links lead to the Bavarian State Library copy. The letter begins below the preceding table. Gauss credits von Staudt with calculating the Pallas ephemeris, which is mentioned in the letter and lies outside the collected text.
\par\smallskip\noindent Gauss refers to the \hyperlink{native-434-part-lower}{report of 5 June 1820} for his description of Reichenbach’s meridian circle. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00236/full/1600,/0/default.jpg}{first printing on p.~230} spells the name Bradley. The collected edition spells it Brandley, as in the translation. The tables follow the collected edition’s arrangement and keep the letters O and U for the upper and lower limbs of the Sun. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Instruments (20 November 1820)}{nen-instrumentsnov1820-sources}\hypertarget{nen-instrumentsnov1820-sources}{}\zlabel{nen-instrumentsnov1820-sources}
\begin{center}\textbf{Sources for Instruments (20 November 1820)}\end{center}
\noindent This AI translation follows \textit{Instrumente} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~435. The first printing appeared under \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, no.~187, 20 November 1820, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001879/full/1600,/0/default.jpg}{p.~1865} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001880/full/1600,/0/default.jpg}{p.~1866}, in the Göttingen State and University Library copy.
\par\smallskip\noindent The source calls Hardy’s clock a \textit{Tertienuhr}. A \href{https://www.duden.de/rechtschreibung/Tertie}{\textit{Tertie}} is one sixtieth of a second. The words about the pendulum’s sensitivity remain legible beneath the stray strokes in the collected edition and are also present in the first printing. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (10 February 1821)}{nen-cometfeb1821-sources}\hypertarget{nen-cometfeb1821-sources}{}\zlabel{nen-cometfeb1821-sources}
\begin{center}\textbf{Sources for Comet (10 February 1821)}\end{center}
\noindent This AI translation follows \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~435. The \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000217/full/1600,/0/default.jpg}{first printing} appeared under \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, no.~23, 10 February 1821, p.~217, in the Göttingen State and University Library copy. It credits Nicolet with the discovery and Gauss with finding and observing the comet at Göttingen.
\par\smallskip\noindent The first printing uses prime marks for the minutes and seconds of the observation time. The collected edition uses raised letters. Both editions omit the unit marks in the declination row. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Bright Spot on the Moon}{nen-moonmarch1821-sources}\hypertarget{nen-moonmarch1821-sources}{}\zlabel{nen-moonmarch1821-sources}
\begin{center}\textbf{Sources for Bright Spot on the Moon}\end{center}
\noindent This AI translation follows the report [\textit{Heller Fleck im Mond.}] in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~436--437. The report quotes Dr. Heinrich Wilhelm Olbers’s letter to Gauss dated 27 February 1821, including the diary entry, and refers to a later letter from Olbers. The first printing appeared under Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~46, 22 March 1821, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000451/full/1600,/0/default.jpg}{449}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000452/full/1600,/0/default.jpg}{450}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000453/full/1600,/0/default.jpg}{451} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000454/full/1600,/0/default.jpg}{452}. The digitized copy is from the Göttingen State and University Library.
\par\smallskip\noindent In the comparison with a fixed star northeast of the Moon, the collected text gives third magnitude and the first printing on p.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000452/full/1600,/0/default.jpg}{450} gives sixth. The later hypothetical brightness of sixth magnitude occurs in both witnesses. The collected \textit{Maeilius} differs from the apparent reading \textit{Manilius} on p.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000454/full/1600,/0/default.jpg}{452} of the first printing. The translation follows the collected text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (17 May 1821)}{nen-cometmay1821-sources}\hypertarget{nen-cometmay1821-sources}{}\zlabel{nen-cometmay1821-sources}
\begin{center}\textbf{Sources for Comet (17 May 1821)}\end{center}
\noindent This AI translation follows the report \textit{Comet.} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~437--439. The first printing appeared under Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~78, 17 May 1821, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000773/full/1600,/0/default.jpg}{769}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000774/full/1600,/0/default.jpg}{770} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000775/full/1600,/0/default.jpg}{771}. The digitized copy is from the Göttingen State and University Library. The report presents the Göttingen observations and credits von Staudt with the parabolic elements and brightness calculation.
\par\smallskip\noindent Both printings put the Göttingen meridian on the row for the logarithm of the least distance. This placement and the 10 February declination follow the collected text. In the first observation, the first printing uses a raised u and prime marks where the collected edition has raised u, m and s. The first printing uses decimal commas. The \hyperlink{native-440-part-lower}{report of 10 February 1821} is an earlier Göttingen account of the same comet. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (26 December 1821)}{nen-bodedecember1821-sources}\hypertarget{nen-bodedecember1821-sources}{}\zlabel{nen-bodedecember1821-sources}
\begin{center}\textbf{Sources for Gauss to Bode (26 December 1821)}\end{center}
\noindent This AI translation follows Gauss’s letter of 26 December 1821 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~439--440. Johann Elert Bode printed it under the heading \textit{Erfindung eines Heliotrops, Beobachtungen des Kometen von 1821 und Elemente seiner Bahn} in \textit{Astronomisches Jahrbuch für das Jahr 1825}, vol.~50, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00109/full/1600,/0/default.jpg}{103}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00110/full/1600,/0/default.jpg}{104}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00111/full/1600,/0/default.jpg}{105} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00112/full/1600,/0/default.jpg}{106}. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00003/full/1600,/0/default.jpg}{title page} of the Bavarian State Library copy gives Berlin 1822. The imprint names Bode as publisher, Ferd. Dümmler for distribution and C. F. E. Späth as printer. The collected source line gives Berlin 1821 and pp.~103--105. The comparison table fills p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00112/full/1600,/0/default.jpg}{106} of the yearbook.
\par\smallskip\noindent The letter gives 42 seconds in the first time entry, as does the yearbook. The earlier \hyperlink{native-442-part-lower}{report of 17 May 1821} gives 32 seconds. Each value is retained where it appears. The yearbook also gives $9\tfrac{1}{3}$ geographical miles. The letter credits von Staudt with calculating the elements and supplying the comparison in his own hand.
\par\smallskip\noindent On p.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00110/full/1600,/0/default.jpg}{104} Bode attached a signed footnote to the reference to the heliotrope account. In translation it reads “See the final section, \textit{Further assorted astronomical observations, remarks, etc.} B.” The collected text instead has an editorial reference to Volume IV at this point. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Moon observations (February 1822)}{nen-moonfebruary1822-sources}\hypertarget{nen-moonfebruary1822-sources}{}\zlabel{nen-moonfebruary1822-sources}
\begin{center}\textbf{Sources for Moon observations (February 1822)}\end{center}
\noindent This AI translation follows the first notice headed \textit{Mondsbeobachtungen} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~441. H. C. Schumacher first published the notice as \textit{Sterne, deren grade Aufsteigung mit der des Mondes zu vergleichen ist} in \textit{Astronomische Nachrichten}, vol.~I, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00061/full/1800,/0/default.jpg}{no.~7}, February 1822, cols.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00065/full/1800,/0/default.jpg}{105--106}. He signed it S. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00005/full/1800,/0/default.jpg}{title page} of the Bavarian State Library copy of the bound volume gives Altona 1823 and names the Hammerich and Heineking printing house.
\par\smallskip\noindent Schumacher names Professor Encke as the source of the stars for the coming lunations and Gauss as the source of the Göttingen observations for the preceding ones. The first print uses primes and double primes where the collected table uses superscript m and s. Both leave the differences for the two Moon rows empty. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Moon observations (April 1822)}{nen-moonapril1822-sources}\hypertarget{nen-moonapril1822-sources}{}\zlabel{nen-moonapril1822-sources}
\begin{center}\textbf{Sources for Moon observations (April 1822)}\end{center}
\noindent This AI translation follows the second notice headed \textit{Mondsbeobachtungen} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~441. H. C. Schumacher first published it under the same heading in \textit{Astronomische Nachrichten}, vol.~I, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00103/full/1800,/0/default.jpg}{no.~12}, April 1822, cols.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00109/full/1800,/0/default.jpg}{189--190}, signed S. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00005/full/1800,/0/default.jpg}{title page} of the Bavarian State Library copy of the bound volume gives Altona 1823 and names the Hammerich and Heineking printing house. Schumacher reports Gauss’s Göttingen measurements and adds observations made by Captain von Caroc in Copenhagen.
\par\smallskip\noindent For 309 Mayer on 3 March, the collected table gives $-13\quad3.60$ and the first print gives $-2\quad46{,}94$. For 371 Mayer on 4 March, the collected table gives $-2\quad24\;57$ without a decimal mark and the first print gives $-2\quad24{,}57$. The collected table leaves the four Moon differences empty where the first print uses dashes, and uses superscript m and s where the first print uses primes and double primes. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet (15 February 1823)}{nen-cometfeb1823-sources}\hypertarget{nen-cometfeb1823-sources}{}\zlabel{nen-cometfeb1823-sources}
\begin{center}\textbf{Sources for Comet (15 February 1823)}\end{center}
\noindent This AI translation follows \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~442--443. The first printing appeared under the heading \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, no.~26, 15 February 1823, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000251/full/1600,/0/default.jpg}{249}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000252/full/1600,/0/default.jpg}{250} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000253/full/1600,/0/default.jpg}{251}. The scans are from the Göttingen State and University Library. The notice reports Rümker’s observations as communicated in a letter from Paramatta to Gauss. It refers to the journal’s \hyperlink{native-425}{report of 24 May 1819} on Encke’s discovery.
\par\smallskip\noindent The first printing spells Encke’s name \textit{Enke} and uses different time marks and decimal punctuation. It has no bracketed reference to p.~420 and no dotted leaders beside the two occultation times. The table and the occultation and longitude entries follow the collected edition, including the sparse units, the spelling \textit{Paramatta} and the sidereal hour 13 on 22 June, which is also printed in the journal. The report leaves open the meaning of \textit{mean} for the coordinates. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Moon Stars (February 1823)}{nen-nicolai1823-sources}\hypertarget{nen-nicolai1823-sources}{}\zlabel{nen-nicolai1823-sources}
\begin{center}\textbf{Sources for Moon Stars (February 1823)}\end{center}
\noindent This AI translation follows Nicolai’s \textit{Mondsterne} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~443--445. The paper first appeared as \textit{Berechnung der Meridiandifferenz zweier Orte, aus correspondirenden Mondsculminationen} in H.~C. Schumacher’s \textit{Astronomische Nachrichten}, vol.~II, no.~26 (February 1823), cols.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00021/full/1800,/0/default.jpg}{17--18}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00022/full/1800,/0/default.jpg}{19--20}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00025/full/1800,/0/default.jpg}{21--22} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00026/full/1800,/0/default.jpg}{23--24}. The links lead to the Bavarian State Library’s copy of the volume, published in Altona in 1824.
\par\smallskip\noindent The collected edition supplies the heading \textit{Mondsterne} and the bracketed address to Schumacher. Its row of 22 dashes marks the omission of Nicolai’s worked examples from cols.~20--24 of the first printing. These include observations on 3, 4 and 5 March and a comparison between Dorpat and Mannheim. This translation follows the collected notation, including the order of factors in the expression relating hourly motion to longitude difference, the unbarred radical, the letter $s$ in the paragraph after the probable-error formula, and the raised roman s in $0^{\mathrm{s}}1$. In col.~24 the first printing instead has $0^{\prime\prime}{,}1$. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Wire Spacings (November 1823)}{nen-wire1823-sources}\hypertarget{nen-wire1823-sources}{}\zlabel{nen-wire1823-sources}
\begin{center}\textbf{Sources for Wire Spacings (November 1823)}\end{center}
\noindent This AI translation follows Gauss’s \textit{Fadenintervalle} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~445--448. The paper first appeared as \textit{Neue Methode, die gegenseitigen Abstände der Fäden in Meridian-Fernröhren zu bestimmen} in H.~C. Schumacher’s \textit{Astronomische Nachrichten}, vol.~II, no.~43 (November 1823), cols.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00218/full/1800,/0/default.jpg}{371--372}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00219/full/1800,/0/default.jpg}{373--374} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00220/full/1800,/0/default.jpg}{375--376}. The links lead to the Bavarian State Library’s copy of the volume, published in Altona in 1824.
\par\smallskip\noindent The first printing credits Gauss as \textit{Hofrath und Ritter} and carries his signature. The collected edition has the heading \textit{Fadenintervalle} and spells the lens maker’s name \textit{Frauenhofer}, where the first printing has \textit{Fraunhofer}. On 23 October, the second true distance for wire I is printed as 10 24,06 in col.~374. The translation retains 10 24.86 as transcribed from the damaged digit in the collected edition. The table also follows the collected edition’s placement of unit marks. The title \textit{Theoria Combinationis Observationum} is Gauss’s own abbreviated reference. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Pleiades Occultation (29 August 1820)}{nen-pleiades1824-sources}\hypertarget{nen-pleiades1824-sources}{}\zlabel{nen-pleiades1824-sources}
\begin{center}\textbf{Sources for the Pleiades Occultation (29 August 1820)}\end{center}
\noindent This AI translation follows the report \textit{Sternbedeckung} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~448. The observations from Göttingen were communicated in a letter from Gauss. The collected edition identifies Bessel as the recipient in brackets. The corresponding passage appears in \textit{Astronomische Nachrichten}, vol.~III, no.~50 (February 1824), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00023/full/1800,/0/default.jpg}{col.~22}, in \textit{Berechnung verschiedener Sternbedeckungen}, a study by Rosenberger, Strehlke and Klupsz communicated by Bessel. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00021/full/1800,/0/default.jpg}{article heading} and the passage are from the Bavarian State Library’s copy of the volume edited by H.~C. Schumacher and published in Altona in 1825.
\par\smallskip\noindent The collected table has four rows, retains two repetition dashes and places the unit marks in the first row. In the first time for $\eta$, the journal gives 3,37 in the seconds position and the collected edition gives 37.37. The translation retains the collected figures and the bracketed explanation of $x$. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (21 April 1824)}{nen-bode1824april-sources}\hypertarget{nen-bode1824april-sources}{}\zlabel{nen-bode1824april-sources}
\begin{center}\textbf{Sources for Gauss to Bode (21 April 1824)}\end{center}
\noindent This AI translation follows Gauss’s letter of 21 April 1824 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~449--450. Bode’s \textit{Astronomisches Jahrbuch für 1827} (Berlin, 1824), pp.~\href{https://books.google.nl/books?id=4C8PAAAAQAAJ&pg=PA128&redir_esc=y}{128}, \href{https://books.google.nl/books?id=4C8PAAAAQAAJ&pg=PA129&redir_esc=y}{129} and \href{https://books.google.nl/books?id=4C8PAAAAQAAJ&pg=PA130&redir_esc=y}{130}, prints it under the heading \textit{Meridianbeobachtungen des Kometen von 1824}. The links lead to the copy digitized by Google Books.
\par\smallskip\noindent The first printing dates the first two observation rows 31 January and 3 February. The collected edition gives 31 February and 3 January. The translation retains the collected labels, the blank seconds position and colon in the row dated the 20th, and the two groups of 16 comparison rows. The value $+963.4$ and Gauss’s suggestion of a one-minute error in the right ascension of the Altona observation remain as printed. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the June 1824 Comet Report}{nen-cometjun1824-sources}\hypertarget{nen-cometjun1824-sources}{}\zlabel{nen-cometjun1824-sources}
\begin{center}\textbf{Sources for the June 1824 Comet Report}\end{center}
\noindent This AI translation follows \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~450. Gauss’s report first appeared under the heading \textit{Beobachtungen des Cometen von 1824 in Göttingen} in \textit{Astronomische Nachrichten}, vol.~III, no.~59 (June 1824), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00102/full/1800,/0/default.jpg}{cols.~179--180} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00103/full/1800,/0/default.jpg}{cols.~181--182}. The links lead to the Bavarian State Library’s copy of the volume edited by H.~C. Schumacher and published in Altona in 1825.
\par\smallskip\noindent The first printing gives 11 55 7,1 for the mean time on 3 February and ends with Gauss’s signature. The collected edition gives 11 35 7.1 and ends with the last observation. The translation follows the collected text and retains the blank and four points on 20 February and the detached point before the right ascension on 27 February. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (5 August 1825)}{nen-bodeaug1825-sources}\hypertarget{nen-bodeaug1825-sources}{}\zlabel{nen-bodeaug1825-sources}
\begin{center}\textbf{Sources for Gauss to Bode (5 August 1825)}\end{center}
\noindent This AI translation follows Gauss’s letter of 5 August 1825 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~451. Johann Elert Bode’s \textit{Astronomisches Jahrbuch für 1828} (Berlin, 1825), \href{https://books.google.nl/books?id=GDAPAAAAQAAJ&pg=PA171&redir_esc=y}{p.~171} and \href{https://books.google.nl/books?id=GDAPAAAAQAAJ&pg=PA172&redir_esc=y}{p.~172}, prints the submission under the heading \textit{Meridian-Beobachtungen der Pallas und Ceres im Jahr 1825 vom Herrn Hofrath Ritter Gauss in Göttingen}. The links lead to the copy digitized by Google Books.
\par\smallskip\noindent The Yearbook gives 5 August as the date of submission. The collected edition places the date on the Göttingen letter line. Both have fourteen Pallas observations and seven Ceres observations. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Comet Report (10 April 1826)}{nen-biela1826-sources}\hypertarget{nen-biela1826-sources}{}\zlabel{nen-biela1826-sources}
\begin{center}\textbf{Sources for the Comet Report (10 April 1826)}\end{center}
\noindent This AI translation follows \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~451--453. The unsigned report appears under \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, no.~57 (10 April 1826), pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00567/full/1550,/0/default.jpg}{561}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00568/full/1550,/0/default.jpg}{562}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00569/full/1550,/0/default.jpg}{563}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00570/full/1550,/0/default.jpg}{564} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00571/full/1550,/0/default.jpg}{565}. The links lead to the Bavarian State Library’s copy. The report refers to the earlier notices in \hyperlink{native-422}{no.~28} and \hyperlink{native-425}{no.~83} of 1819.
\par\smallskip\noindent The bracketed reference to pp.~417 and 420 belongs to the collected edition. The tables follow that edition, including the first longitude without a seconds sign and the abbreviation O without a period in the fourth longitude row. Both the journal and the collected edition give $4\frac{3}{4}$ and $3\frac{3}{8}$ years in their respective passages. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Hardy’s Pendulum Clock (26 June 1826)}{nen-hardy1826-sources}\hypertarget{nen-hardy1826-sources}{}\zlabel{nen-hardy1826-sources}
\begin{center}\textbf{Sources for Hardy’s Pendulum Clock (26 June 1826)}\end{center}
\noindent This AI translation follows \textit{Hardy’s Pendeluhr} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~453--454. The unsigned notice appears under \textit{Göttingen} in the \textit{Göttingische gelehrte Anzeigen}, no.~101 (26 June 1826), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538704_00329/full/1550,/0/default.jpg}{p.~1001} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538704_00330/full/1550,/0/default.jpg}{p.~1002}. The links lead to the Bavarian State Library’s copy.
\par\smallskip\noindent The first printing puts the 21 observations in one table and reads \textit{retardirt}, where the collected edition reads \textit{retradirt}. The translation gives the reported decrease in the daily rate and follows the collected tables, including both raised seconds marks and the blank rate for 17 June. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Bode (10 July 1826)}{nen-bodejul1826-sources}\hypertarget{nen-bodejul1826-sources}{}\zlabel{nen-bodejul1826-sources}
\begin{center}\textbf{Sources for Gauss to Bode (10 July 1826)}\end{center}
\noindent This AI translation follows Gauss’s letter of 10 July 1826 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~454--455. Johann Elert Bode’s \textit{Astronomisches Jahrbuch für 1829} (Berlin, 1826), \href{https://books.google.nl/books?id=LxwPAAAAQAAJ&pg=PA144&redir_esc=y}{p.~144} and \href{https://books.google.nl/books?id=LxwPAAAAQAAJ&pg=PA145&redir_esc=y}{p.~145}, gives the submission date and prints the letter under the heading \textit{Meridian-Beobachtungen der Pallas und Ceres im Jahr 1826}. The links lead to the copy digitized by Google Books.
\par\smallskip\noindent Each table contains eight observations. The two colons and three dashes in the Pallas table and the colon in the first Ceres row are retained from the collected edition. The reference to a star of the 10th magnitude is also present in the first printing. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Determining Longitude by Chronometer}{nen-chronometric1826-sources}\hypertarget{nen-chronometric1826-sources}{}\zlabel{nen-chronometric1826-sources}
\begin{center}\textbf{Sources for Determining Longitude by Chronometer}\end{center}
\noindent This AI translation follows \textit{Chronometrische Längenbestimmungen} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~455--459. The first printing in \textit{Astronomische Nachrichten}, vol.~V, no.~110, calls the paper an extract of a letter from Gauss to the editor. The Bavarian State Library copy gives the text in cols.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00124/full/1500,/0/default.jpg}{227--228}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00125/full/1500,/0/default.jpg}{229--230}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00126/full/1500,/0/default.jpg}{231--232} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00127/full/1500,/0/default.jpg}{233--234}. The collected edition dates the item November 1826. The bound journal volume is dated 1827.
\par\smallskip\noindent The collected edition includes Ernst Schering’s note identifying Dr. Tiarks’s observations for the English Admiralty expedition of 1824. Its text repeats the number 4, has a raised stroke after the $S$ under the first radical, and gives the first Greenwich comparison in June. The journal printing repeats 3, prints an unprimed $S$ under the first radical and gives January in the prose while its table has June. The journal also names the offset of the imaginary chronometer in the Bremen calculation and closes with Gauss’s signature. The translation follows the collected text and table arrangement. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Comet Report (September 1827)}{nen-comet1827-sources}\hypertarget{nen-comet1827-sources}{}\zlabel{nen-comet1827-sources}
\begin{center}\textbf{Sources for Comet Report (September 1827)}\end{center}
\noindent This AI translation follows \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~459--460. Heinrich Christian Schumacher reports Gauss’s meridian observations and the orbit calculated by Peters. The first printing appeared in \textit{Astronomische Nachrichten}, vol.~VI, no.~123, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049431_00038/full/1550,/0/default.jpg}{cols.~43--44}, in September 1827. The Bavarian State Library’s bound volume is dated 1828.
\par\smallskip\noindent The collected edition gives the final time as 47~27.0 and prints an open-right character after the 5 in the inclination, represented here as \textup{c}. The journal prints 47~27,7 and 50 in those places. It also reads \textit{Perihels}, where the collected edition has \textit{Prihels}, and signs the notice \textit{S.} The translation follows the collected figures, ascending-node sign, table layout and expanded signature. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Observations of Pallas (October 1827)}{nen-pallas1827-sources}\hypertarget{nen-pallas1827-sources}{}\zlabel{nen-pallas1827-sources}
\begin{center}\textbf{Sources for Observations of Pallas (October 1827)}\end{center}
\noindent This AI translation follows \textit{Pallas} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), p.~460. Heinrich Christian Schumacher presents the four observations that Gauss sent him. The first printing appeared as \textit{Pallasbeobachtungen} in \textit{Astronomische Nachrichten}, vol.~VI, no.~124, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049431_00050/full/1550,/0/default.jpg}{cols.~67--68}, in October 1827. The Bavarian State Library’s bound volume is dated 1828.
\par\smallskip\noindent The collected edition puts the units in the first row and gives Schumacher’s surname where the journal has \textit{S.} The table and signature follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for The Sun’s Greatest Altitude (1827)}{nen-sunheight1827-sources}\hypertarget{nen-sunheight1827-sources}{}\zlabel{nen-sunheight1827-sources}
\begin{center}\textbf{Sources for The Sun’s Greatest Altitude (1827)}\end{center}
\noindent This AI translation follows \textit{Grösste Sonnenhöhe} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~460--461. The collected edition cites p.~92 of the \textit{Astronomische Hülfstafeln} for 1827, edited by Heinrich Christian Schumacher. Schumacher signs the notice and attributes the observation about reckoning hour angles to Gauss.
\par\smallskip\noindent The scope is the collected notice through Schumacher’s signature. The table mentioned in its final sentence is absent from that text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Observations of Ceres in Göttingen (1829)}{nen-ceres1829-sources}\hypertarget{nen-ceres1829-sources}{}\zlabel{nen-ceres1829-sources}
\begin{center}\textbf{Sources for Observations of Ceres in Göttingen (1829)}\end{center}
\noindent This AI translation follows the notice on p.~462 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss’s observations first appeared as \textit{Beobachtungen der Ceres in Göttingen} in \textit{Astronomische Nachrichten}, vol.~VII, no.~161, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049432_00211/full/1800,/0/default.jpg}{cols.~329--330}, in June 1829.
\par\smallskip\noindent The collected edition attributes the observations to Gauss in the bracketed heading and puts all eight in one table. The declination cell for 16 March is empty there. The journal sets the observations in two blocks, puts a dash in that cell and ends with Gauss’s signature. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher (20 July 1830)}{nen-cerespallas1830-sources}\hypertarget{nen-cerespallas1830-sources}{}\zlabel{nen-cerespallas1830-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher (20 July 1830)}\end{center}
\noindent This AI translation follows Gauss’s letter of 20 July 1830 to Heinrich Christian Schumacher on p.~462 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The extract first appeared in \textit{Astronomische Nachrichten}, vol.~VIII, no.~185, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049433_00169/full/1800,/0/default.jpg}{cols.~321--322}, in August 1830.
\par\smallskip\noindent For Pallas, the collected edition gives 58.5 in the seconds of mean time on 27 April and 81~44.3 for the time on 30 April. The journal gives 58,6 and 31~44,3, respectively. The journal also has a longer Ceres caption and ends with Gauss’s signature. The wording, figures and layout of the tables here follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher (12 May 1832)}{nen-mercury1832-sources}\hypertarget{nen-mercury1832-sources}{}\zlabel{nen-mercury1832-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher (12 May 1832)}\end{center}
\noindent This AI translation follows the letter on p.~463 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 12 May 1832. The letter appeared in \textit{Astronomische Nachrichten}, vol.~X, no.~225, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049435_00080/full/1800,/0/default.jpg}{cols.~143--144}, issued on 3 July 1832.
\par\smallskip\noindent In the declination entries, the collected edition prints a raised \textup{s} after 43, the value 44.4 on the second line and a second $\alpha$ before the abbreviation for declination. The journal prints a double prime, gives 44,3 and omits that second $\alpha$. It also gives the letter a longer heading and ends with Gauss’s signature. The translation follows the collected text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Opposition of Pallas (1834)}{nen-pallas1834-sources}\hypertarget{nen-pallas1834-sources}{}\zlabel{nen-pallas1834-sources}
\begin{center}\textbf{Sources for Opposition of Pallas (1834)}\end{center}
\noindent This AI translation follows the notice on p.~463 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher presents three observations that Carl Friedrich Gauss made at Göttingen. The notice appeared in \textit{Astronomische Nachrichten}, vol.~XI, no.~262, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049436_00218/full/1800,/0/default.jpg}{cols.~403--404}, issued on 9 July 1834. The Bavarian State Library catalogue dates the bound volume to 1833.
\par\smallskip\noindent The collected edition gives the units with the first observation and signs the notice \textit{Schumacher.} The journal uses separate unit headings and the signature \textit{S.} The table and signature here follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Stellar Occultation at the Göttingen Observatory (1838)}{nen-occultation1838-sources}\hypertarget{nen-occultation1838-sources}{}\zlabel{nen-occultation1838-sources}
\begin{center}\textbf{Sources for Stellar Occultation at the Göttingen Observatory (1838)}\end{center}
\noindent This AI translation follows the notice on p.~463 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss and Goldschmidt observed the occultation on 27 June 1838. Heinrich Christian Schumacher published their observations in \textit{Astronomische Nachrichten}, vol.~XVI, no.~361, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049441_00011/full/1800,/0/default.jpg}{cols.~5--6}, dated 18 October 1838 in the collected edition.
\par\smallskip\noindent The journal uses hour, minute and second notation with primes and signs the notice \textit{S.} The collected edition uses raised letter symbols and spells out Schumacher’s surname. The translation follows the collected notation and signature. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Solar Eclipse Observed at Göttingen (15 March 1838)}{nen-eclipse1838-sources}\hypertarget{nen-eclipse1838-sources}{}\zlabel{nen-eclipse1838-sources}
\begin{center}\textbf{Sources for Solar Eclipse Observed at Göttingen (15 March 1838)}\end{center}
\noindent This AI translation follows the text on p.~464 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher reports Gauss’s observation of 15 March 1838. The journal published the report on 30 May 1839 among the \textit{Vermischte Nachrichten}. \textit{Astronomische Nachrichten}, vol.~XVI, no.~378, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049441_00162/full/1800,/0/default.jpg}{col.~303}.
\par\smallskip\noindent The collected edition gives the observation date on the time line and signs the notice Schumacher. The journal names the date in the preceding report from Rostock and adds that no instant of the eclipse could be observed at Altona. The translation follows the collected text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Occultation of 42 Omega Prime Geminorum (1841)}{nen-occultation1841-sources}\hypertarget{nen-occultation1841-sources}{}\zlabel{nen-occultation1841-sources}
\begin{center}\textbf{Sources for Occultation of 42 Omega Prime Geminorum (1841)}\end{center}
\noindent This AI translation follows the text on p.~464 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The notice by Heinrich Christian Schumacher records observations by Carl Friedrich Gauss and Dr. Goldschmidt on 23 May 1841. The journal issue is dated 5 August 1841. \textit{Astronomische Nachrichten}, vol.~XVIII, no.~430, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049443_00194/full/1800,/0/default.jpg}{cols.~367--368}.
\par\smallskip\noindent The collected edition gives the year and Schumacher’s signature. The journal has a separate heading, \textit{Sternbedeckung}, and uses different symbols for the time units. The translation follows the collected text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Notice of Goldschmidt’s Comet Observations}{nen-goldschmidtobs1842-sources}\hypertarget{nen-goldschmidtobs1842-sources}{}\zlabel{nen-goldschmidtobs1842-sources}
\begin{center}\textbf{Sources for Notice of Goldschmidt’s Comet Observations}\end{center}
\noindent This AI translation follows the text on p.~464 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The notice refers to the letter that Carl Friedrich Gauss sent Heinrich Christian Schumacher from Göttingen on 27 November 1842, communicating Goldschmidt’s observations. \textit{Astronomische Nachrichten}, vol.~XX, no.~465, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049445_00088/full/1800,/0/default.jpg}{cols.~159--160}.
\par\smallskip\noindent The collected citation gives 5 January 1842, while the journal issue gives 5 January 1843. The bracketed notice retains the collected date. The numerical table is in the journal letter, beyond the scope of the collected notice. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Notice of Goldschmidt’s Elliptical Elements (1844)}{nen-goldschmidtelements1844-sources}\hypertarget{nen-goldschmidtelements1844-sources}{}\zlabel{nen-goldschmidtelements1844-sources}
\begin{center}\textbf{Sources for Notice of Goldschmidt’s Elliptical Elements (1844)}\end{center}
\noindent This AI translation follows the text on p.~464 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The notice refers to Carl Friedrich Gauss’s letter of 2 January 1844 to Heinrich Christian Schumacher, published on 18 January 1844. It credits Dr. Goldschmidt with calculating the elements. \textit{Astronomische Nachrichten}, vol.~XXI, no.~494, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00119/full/1800,/0/default.jpg}{cols.~221--222}.
\par\smallskip\noindent The collected edition has a bracketed notice about the elements. The journal letter gives the elements, a comparison table and Gauss’s accompanying discussion. The translation follows the scope of the collected notice. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher (17 January 1844)}{nen-cometletterjan1844-sources}\hypertarget{nen-cometletterjan1844-sources}{}\zlabel{nen-cometletterjan1844-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher (17 January 1844)}\end{center}
\noindent This AI translation follows the text on pp.~464--465 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss sent the letter from Göttingen to Heinrich Christian Schumacher on 17 January 1844. The journal issue is dated 8 February 1844. \textit{Astronomische Nachrichten}, vol.~XXI, no.~495, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00126/full/1800,/0/default.jpg}{cols.~235--236}.
\par\smallskip\noindent The collected citation reads \textit{Astronomisehe}. The collected table gives 13 December 1842, while the journal gives 13 December 1843. The collected text has several chronometers where the journal mentions one. The translation preserves the collected forms and the two points in the seconds fields. The journal also prints the ephemeris and the second elements in \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00127/full/1800,/0/default.jpg}{cols.~237--238}, outside the scope of the collected extract. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Schumacher’s Comet Report (17 February 1844)}{nen-cometreportfeb1844-sources}\hypertarget{nen-cometreportfeb1844-sources}{}\zlabel{nen-cometreportfeb1844-sources}
\begin{center}\textbf{Sources for Schumacher’s Comet Report (17 February 1844)}\end{center}
\noindent This AI translation follows the text on p.~465 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher reports observations and comparisons communicated by Gauss, with calculations by Dr. Goldschmidt. The journal issue is dated 17 February 1844. \textit{Astronomische Nachrichten}, vol.~XXI, no.~496, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00132/full/1800,/0/default.jpg}{cols.~247--248}.
\par\smallskip\noindent The collected report gives $3^{\prime}34^{\prime\prime}18$ for the difference by which the comet preceded the star. The journal gives $3^{\prime}44^{\prime\prime}18$ and goes on to print the comparison table mentioned at the end. The translation retains the reading and scope of the collected report. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Observation of the Lunar Eclipse of 31 May 1844 at Göttingen}{nen-lunareclipse1844-sources}\hypertarget{nen-lunareclipse1844-sources}{}\zlabel{nen-lunareclipse1844-sources}
\begin{center}\textbf{Sources for Observation of the Lunar Eclipse of 31 May 1844 at Göttingen}\end{center}
\noindent This AI translation follows the report on p.~466 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss and Goldschmidt made the observations, and Gauss signed the report. It appeared in \textit{Astronomische Nachrichten}, vol.~XXII, no.~506, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00024/full/1800,/0/default.jpg}{cols.~31--32}, issued on 20 June 1844. The Bavarian State Library catalogue dates the bound volume to 1845.
\par\smallskip\noindent In the Aristarch ingress row, the collected edition gives Goldschmidt’s minutes as 32, where the journal gives 52. The journal also describes the limb of the Moon farthest from the centre of the shadow, where the collected text says the limb away from the centre. The translation follows the collected text and places Goldschmidt’s 15~1~21 in the Plinius~I row.
\par\smallskip\noindent The short stroke before Goldschmidt’s Dionysius ingress entry is represented as a minus. The first Gauss egress time retains the point after the hour marker, and the Grimaldi~II egress leader retains its comma. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Observations and Elements of the Comet (1 August 1844)}{nen-cometaug1844observations-sources}\hypertarget{nen-cometaug1844observations-sources}{}\zlabel{nen-cometaug1844observations-sources}
\begin{center}\textbf{Sources for Observations and Elements of the Comet (1 August 1844)}\end{center}
\noindent This AI translation follows the report on pp.~466--467 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The unsigned item in \textit{Astronomische Nachrichten}, vol.~XXII, no.~511, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00064/full/1800,/0/default.jpg}{cols.~111--112}, issued on 1 August 1844, reports observations by Carl Friedrich Gauss. The Bavarian State Library catalogue dates the bound volume to 1845.
\par\smallskip\noindent The journal also gives observations by Rümker and elements calculated by Rümker and Funk. The collected extract ends with Gauss’s comparison counts. The table follows the collected time symbols, decimal point and two comet signs. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Notice of Goldschmidt’s Comet Elements (17 August 1844)}{nen-cometaug1844notice-sources}\hypertarget{nen-cometaug1844notice-sources}{}\zlabel{nen-cometaug1844notice-sources}
\begin{center}\textbf{Sources for Notice of Goldschmidt’s Comet Elements (17 August 1844)}\end{center}
\noindent This AI translation follows the bracketed notice on p.~467 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The notice refers to the letter that Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 28 July 1844, printed in \textit{Astronomische Nachrichten}, vol.~XXII, no.~512, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00066/full/1800,/0/default.jpg}{cols.~115--116}. The collected citation dates the issue to 17 August 1844.
\par\smallskip\noindent The letter credits Dr. Goldschmidt with the calculation of the parabolic elements. The journal prints those elements, the differences from three observations, the ephemeris and the coordinate expressions. The collected text gives the bracketed notice. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s Comet Observations of 8 and 10 August 1844}{nen-cometaug1844gauss-sources}\hypertarget{nen-cometaug1844gauss-sources}{}\zlabel{nen-cometaug1844gauss-sources}
\begin{center}\textbf{Sources for Gauss’s Comet Observations of 8 and 10 August 1844}\end{center}
\noindent This AI translation follows the two passages dated 8 and 10 August 1844 on p.~467 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher. The passages appeared together in \textit{Astronomische Nachrichten}, vol.~XXII, no.~513, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00079/full/1800,/0/default.jpg}{cols.~141--142} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00080/full/1800,/0/default.jpg}{cols.~143--144}, issued on 22 August 1844.
\par\smallskip\noindent The journal includes a heading for Gauss’s correspondence and a signature. The collected extract omits both. The tables retain the collected time-unit signs, the short mark after 48, the repeated time-label dashes, the decimal points and the abbreviation G.~R. The separate journal contributions on observations from Hamburg and by Edward Cooper fall outside the collected extract. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher (18 August 1844)}{nen-cometaug18-sources}\hypertarget{nen-cometaug18-sources}{}\zlabel{nen-cometaug18-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher (18 August 1844)}\end{center}
\noindent This AI translation follows the letter on pp.~467--468 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 18 August 1844. The first printing appeared in the supplement to \textit{Astronomische Nachrichten}, vol.~XXII, no.~514, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00091/full/1800,/0/default.jpg}{cols.~165--166}. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00092/full/1800,/0/default.jpg}{colophon on col.~168} dates the supplement to 5 September 1844. The collected citation gives the letter date.
\par\smallskip\noindent The journal identifies Gauss as director of the Göttingen Observatory and prints his signature. The collected letter gives the address to Schumacher and ends after the single-comparison qualification. Its table uses raised letters for the time units, decimal points and three dashes for each omitted angular entry. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Extracts from Gauss’s September 1844 Comet Letters}{nen-cometsep1844-sources}\hypertarget{nen-cometsep1844-sources}{}\zlabel{nen-cometsep1844-sources}
\begin{center}\textbf{Sources for Extracts from Gauss’s September 1844 Comet Letters}\end{center}
\noindent This AI translation follows the extracts of 1, 3, 6 and 8 September 1844 on pp.~468--469 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher. The journal printed the four extracts together in \textit{Astronomische Nachrichten}, vol.~XXII, no.~516, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00103/full/1800,/0/default.jpg}{cols.~189--190} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00104/full/1800,/0/default.jpg}{cols.~191--192}. The collected citation dates the issue to 3 October 1844.
\par\smallskip\noindent The collected 31 August right ascension has a raised \(u\) after the 8, where the journal uses a double prime. The collected 6 September extract describes an observed result that takes right ascension into account. The first printing describes a calculated result that takes refraction into account. The translation follows the collected readings.
\par\smallskip\noindent Gauss’s remark on the radius vector refers to the coordinate formulas in \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00066/full/1800,/0/default.jpg}{no.~512, col.~116} of the journal, cited in the \hyperlink{native-472-notice}{collected notice of Goldschmidt’s elements}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s Letters on De Vico’s Comet (October and November 1844)}{nen-cometdevico-sources}\hypertarget{nen-cometdevico-sources}{}\zlabel{nen-cometdevico-sources}
\begin{center}\textbf{Sources for Gauss’s Letters on De Vico’s Comet (October and November 1844)}\end{center}
\noindent This AI translation follows the extracts of 15 October and 11 November 1844 on pp.~469--470 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher. In \textit{Astronomische Nachrichten}, vol.~XXII, no.~521, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00147/full/1800,/0/default.jpg}{cols.~277--278}, the journal signs the extracts \textit{Gauss} and identifies the comet as De Vico’s in the ephemeris heading. The issue is dated 28 November 1844 on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00148/full/1800,/0/default.jpg}{col.~280}.
\par\smallskip\noindent Goldschmidt calculated the elliptic elements. The collected text ends with the sentence introducing the ephemeris. The journal prints the ephemeris on cols.~277--280, with a closing explanation of its brightness column. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Schumacher’s Report on d’Arrest’s Comet (January 1845)}{nen-cometdarrest-sources}\hypertarget{nen-cometdarrest-sources}{}\zlabel{nen-cometdarrest-sources}
\begin{center}\textbf{Sources for Schumacher’s Report on d’Arrest’s Comet (January 1845)}\end{center}
\noindent This AI translation follows the extract on pp.~470--471 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher reports observations by Petersen and Carl Friedrich Gauss. The report on the comet discovered by d’Arrest begins on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00184/full/1800,/0/default.jpg}{col.~351} of \textit{Astronomische Nachrichten}, vol.~XXII, no.~526. The collected extract is from \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00185/full/1800,/0/default.jpg}{cols.~353--354}, and the collected citation dates the issue to 25 January 1845.
\par\smallskip\noindent The journal also prints observations and computations by other contributors, including orbital elements by Rümker and Sievers. The collected extract retains Schumacher’s remarks about the elements and ends with the position of the last comparison star on Harding’s chart and Schumacher’s signature. The table follows the collected reading for repeated fields. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Meridian Observation of Colla’s Comet}{nen-cometcolla-sources}\hypertarget{nen-cometcolla-sources}{}\zlabel{nen-cometcolla-sources}
\begin{center}\textbf{Sources for Meridian Observation of Colla’s Comet}\end{center}
\noindent This AI translation follows the report on p.~471 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher reports an observation made by Carl Friedrich Gauss at Göttingen on 12 June 1845. The first printing is in \textit{Astronomische Nachrichten}, vol.~XXIII, no.~543, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049448_00121/full/1800,/0/default.jpg}{cols.~225--226}. The collected citation gives 7 August 1845.
\par\smallskip\noindent The table follows the collected form of the time units and the mean-time heading. The collected edition gives Schumacher’s signature. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for First Observations of Le Verrier’s Planet}{nen-leverrierfirst-sources}\hypertarget{nen-leverrierfirst-sources}{}\zlabel{nen-leverrierfirst-sources}
\begin{center}\textbf{Sources for First Observations of Le Verrier’s Planet}\end{center}
\noindent This AI translation follows the report on p.~471 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher presents three observations by Carl Friedrich Gauss. The first printing appears in the supplement to \textit{Astronomische Nachrichten}, vol.~XXV, no.~581, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00049/full/1800,/0/default.jpg}{col.~82}. The collected citation gives 22 October 1846. The Bavarian State Library catalogue dates the bound volume to 1847.
\par\smallskip\noindent The journal report also contains observations and measurements by other astronomers. The collected table gives Gauss’s three rows, including the repeated minus signs and empty degree positions, and ends with Schumacher’s signature. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher on Le Verrier’s Planet (22 October 1846)}{nen-leverrierletter-sources}\hypertarget{nen-leverrierletter-sources}{}\zlabel{nen-leverrierletter-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher on Le Verrier’s Planet (22 October 1846)}\end{center}
\noindent This AI translation follows the letter on p.~471 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 22 October 1846 about his observation of the previous evening. The letter appears at the foot of \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00056/full/1800,/0/default.jpg}{the spread with cols.~95--96} of \textit{Astronomische Nachrichten}, vol.~XXV, no.~582. The collected citation gives p.~95 and 5 November 1846.
\par\smallskip\noindent The journal heading identifies Gauss as the writer and the editor as the recipient. The collected text begins with the place and date. Its notation and the concluding statement about a circular orbit are retained. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss to Schumacher on the Nadir Point (31 October 1846)}{nen-nadir-sources}\hypertarget{nen-nadir-sources}{}\zlabel{nen-nadir-sources}
\begin{center}\textbf{Sources for Gauss to Schumacher on the Nadir Point (31 October 1846)}\end{center}
\noindent This AI translation follows the letter extract on p.~472 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher from Göttingen on 31 October 1846. The extract first appeared in \textit{Astronomische Nachrichten}, vol.~XXV, no.~579, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00030/full/1800,/0/default.jpg}{cols.~43--44}. The issue is dated 10 December 1846 in the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00032/full/1800,/0/default.jpg}{colophon on col.~48}. The Bavarian State Library catalogue dates the bound volume to 1847.
\par\smallskip\noindent The diagram follows the version in the collected edition, with English labels and editable vector outlines. The journal prints a heading, Gauss’s signature and emphasis in the closing sentence. The text here follows the collected presentation. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s Meridian Observations of Neptune (August 1847)}{nen-neptune1847-sources}\hypertarget{nen-neptune1847-sources}{}\zlabel{nen-neptune1847-sources}
\begin{center}\textbf{Sources for Gauss’s Meridian Observations of Neptune (August 1847)}\end{center}
\noindent This AI translation follows the observations on p.~472 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss made the three observations at Göttingen on 12, 13 and 14 August 1847 and dated the report 15 August. The first printing is in Heinrich Christian Schumacher’s \textit{Astronomische Nachrichten}, vol.~XXVI, no.~610, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00085/full/1800,/0/default.jpg}{cols.~153--154}. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00088/full/1800,/0/default.jpg}{colophon on col.~160} gives 30 August 1847. The Bavarian State Library catalogue dates the bound volume to 1848.
\par\smallskip\noindent The first printing includes Gauss’s signature, abbreviates the headings and gives the time units and decimal separators differently. The table and attribution here follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s Observations of Iris (September 1847)}{nen-iris1847-sources}\hypertarget{nen-iris1847-sources}{}\zlabel{nen-iris1847-sources}
\begin{center}\textbf{Sources for Gauss’s Observations of Iris (September 1847)}\end{center}
\noindent This AI translation follows the report by Carl Friedrich Gauss on p.~473 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), dated 7 September 1847. The first printing appeared in \textit{Nachrichten von der Georg-Augusts-Universität und der Königl. Gesellschaft der Wissenschaften zu Göttingen}, no.~11 of \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000163/full/1800,/0/default.jpg}{13 September 1847}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000168/full/1800,/0/default.jpg}{pp.~166}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000169/full/1800,/0/default.jpg}{167} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000170/full/1800,/0/default.jpg}{168}. The report begins under the heading of the Royal Society of Sciences on p.~166.
\par\smallskip\noindent John Russell Hind discovered Iris. Gauss reports his own observations and distinguishes Goldschmidt’s elements, based on observations by Gauss and Challis, from Gould’s separately calculated orbit. The table notation and punctuation here follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s Meridian Observations of Iris and Neptune}{nen-irisneptune611-sources}\hypertarget{nen-irisneptune611-sources}{}\zlabel{nen-irisneptune611-sources}
\begin{center}\textbf{Sources for Gauss’s Meridian Observations of Iris and Neptune}\end{center}
\noindent This AI translation follows the excerpt on p.~474 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss observed Iris on 21 August 1847 and Neptune on 17 August. Heinrich Christian Schumacher reports the observations in the \textit{Mittheilungen} of \textit{Astronomische Nachrichten}, vol.~XXVI, no.~611, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00095/full/1800,/0/default.jpg}{cols.~173--174}. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00096/full/1800,/0/default.jpg}{colophon on col.~176} gives 16 September 1847. The Bavarian State Library catalogue dates the bound volume to 1848.
\par\smallskip\noindent The collected excerpt has a bracketed heading and gives both observations in its own notation. It also includes the remark on the wires, passing clouds and the missed culmination. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s Meridian Observations of Iris (September 1847)}{nen-iris613-sources}\hypertarget{nen-iris613-sources}{}\zlabel{nen-iris613-sources}
\begin{center}\textbf{Sources for Gauss’s Meridian Observations of Iris (September 1847)}\end{center}
\noindent This AI translation follows the excerpt on p.~474 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The collected text draws on a letter by Carl Friedrich Gauss to Heinrich Christian Schumacher dated 5 September 1847 (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00105/full/1800,/0/default.jpg}{cols.~193--194}), a report of later observations (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00107/full/1800,/0/default.jpg}{cols.~197--198}) and a further observation in the miscellaneous notices (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00112/full/1800,/0/default.jpg}{cols.~207--208}). All three appear in \textit{Astronomische Nachrichten}, vol.~XXVI, no.~613, issued 14 October 1847 as dated on col.~208.
\par\smallskip\noindent The journal prints separate sets of elements by Gould and Goldschmidt in the letter. The collected excerpt marks that passage with four dashes. Its numerical notation, five observing rows and qualifications about visibility are followed here. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Iris observations in October 1847}{nen-irisoctober-sources}\hypertarget{nen-irisoctober-sources}{}\zlabel{nen-irisoctober-sources}
\begin{center}\textbf{Sources for the Iris observations in October 1847}\end{center}
\noindent This AI translation follows the excerpts on p.~475 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 11 and 21 October 1847. Between the two letters, Schumacher reports observations from a later letter by Gauss.
\par\smallskip\noindent The excerpts come from \textit{Astronomische Nachrichten}, vol.~XXVI, no.~616, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00129/full/1800,/0/default.jpg}{cols.~241--242} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00136/full/1800,/0/default.jpg}{cols.~255--256}. The colophon on col.~256 dates the issue to 8 November 1847. The two reports give different values for some of the same observations on 13 and 14 October. The tables follow the collected edition in both places. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Flora observations of December 1847}{nen-flora622-sources}\hypertarget{nen-flora622-sources}{}\zlabel{nen-flora622-sources}
\begin{center}\textbf{Sources for the Flora observations of December 1847}\end{center}
\noindent This AI translation follows the Göttingen report on p.~476 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher reports Carl Friedrich Gauss’s meridian-circle observations of Flora on 10--12 December 1847.
\par\smallskip\noindent The report first appeared in \textit{Astronomische Nachrichten}, vol.~XXVI, no.~622, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00186/full/1800,/0/default.jpg}{col.~352}, issued 10 January 1848. Encke’s Berlin observations appear beside it in the journal. The Göttingen table follows the units and blank positions of the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Flora observation of 3 January 1848}{nen-flora623-sources}\hypertarget{nen-flora623-sources}{}\zlabel{nen-flora623-sources}
\begin{center}\textbf{Sources for the Flora observation of 3 January 1848}\end{center}
\noindent This AI translation follows the letter on p.~476 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 4 January 1848 about his observation of Flora the day before.
\par\smallskip\noindent The letter appeared in \textit{Astronomische Nachrichten}, vol.~XXVI, no.~623, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00194/full/1800,/0/default.jpg}{col.~367}, issued 17 January 1848. Quirling’s orbital elements appear alongside it in the journal. The collected letter gives two differences calculated by Goldschmidt. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Flora observation of 5 January 1848}{nen-flora625-sources}\hypertarget{nen-flora625-sources}{}\zlabel{nen-flora625-sources}
\begin{center}\textbf{Sources for the Flora observation of 5 January 1848}\end{center}
\noindent This AI translation follows the excerpt on p.~476 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 10 January 1848 about the observation of Flora on 5 January.
\par\smallskip\noindent The excerpt appeared in \textit{Astronomische Nachrichten}, vol.~XXVII, no.~625, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00015/full/1800,/0/default.jpg}{cols.~13--14} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00016/full/1800,/0/default.jpg}{cols.~15--16}, issued 29 January 1848. Gauss compares the observing conditions on 3 and 5 January and gives two differences for Goldschmidt’s elements. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Graham’s planet, 22 May 1848}{nen-graham639-sources}\hypertarget{nen-graham639-sources}{}\zlabel{nen-graham639-sources}
\begin{center}\textbf{Sources for Graham’s planet, 22 May 1848}\end{center}
\noindent This AI translation follows the excerpt on p.~477 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 22 May 1848 about his first two observations of Graham’s planet.
\par\smallskip\noindent The first printing is in \textit{Astronomische Nachrichten}, vol.~XXVII, no.~639, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00126/full/1800,/0/default.jpg}{cols.~235--236}. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00128/full/1800,/0/default.jpg}{colophon on col.~240} gives 10 June 1848. The raised mark after the month and the time notation in the table follow the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Graham’s planet, 4 June 1848}{nen-graham641-sources}\hypertarget{nen-graham641-sources}{}\zlabel{nen-graham641-sources}
\begin{center}\textbf{Sources for Graham’s planet, 4 June 1848}\end{center}
\noindent This AI translation follows the letter on p.~477 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 4 June 1848. He adds an observation from 24 May and gives the elements calculated by Goldschmidt.
\par\smallskip\noindent The letter first appeared in \textit{Astronomische Nachrichten}, vol.~XXVII, no.~641, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00141/full/1800,/0/default.jpg}{cols.~265--266}. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00144/full/1800,/0/default.jpg}{colophon on col.~272} gives 29 June 1848. The journal prints a 27-row comparison of the meridian observations and the elements immediately after the letter. The text on p.~477 ends with the sentence about taking down the instrument. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Hind’s star, 19 August 1848}{nen-hind650-sources}\hypertarget{nen-hind650-sources}{}\zlabel{nen-hind650-sources}
\begin{center}\textbf{Sources for Hind’s star, 19 August 1848}\end{center}
\noindent This AI translation follows the excerpt on p.~478 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 19 August 1848 about his 30 July observation of Hind’s star and the mean position determined by Goldschmidt.
\par\smallskip\noindent The letter appeared in \textit{Astronomische Nachrichten}, vol.~XXVIII, no.~650, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049453_00016/full/1800,/0/default.jpg}{cols.~23--24}, issued 2 November 1848 as dated in the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049453_00020/full/1800,/0/default.jpg}{colophon on col.~32}. The journal gives the comparison that the collected edition marks with three dashes. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Observations of Parthenope}{nen-parthenope719-sources}\hypertarget{nen-parthenope719-sources}{}\zlabel{nen-parthenope719-sources}
\begin{center}\textbf{Sources for Observations of Parthenope}\end{center}
\noindent This AI translation follows the excerpt on p.~478 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Heinrich Christian Schumacher reports Carl Friedrich Gauss’s observations of Parthenope at Göttingen on 31 May and 2 June 1850.
\par\smallskip\noindent The observations appear under \textit{Beobachtungen und Elemente der Parthenope} in \textit{Astronomische Nachrichten}, vol.~XXX, no.~719, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049455_00191/full/1800,/0/default.jpg}{col.~374}, issued 20 June 1850 as dated in the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049455_00192/full/1800,/0/default.jpg}{colophon on col.~376}. The title covers a larger journal report. The collected excerpt gives only the Göttingen observations, followed in the journal by elements calculated by Georg Rümker. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Observations of Victoria, 31 October 1850}{nen-victoria740-sources}\hypertarget{nen-victoria740-sources}{}\zlabel{nen-victoria740-sources}
\begin{center}\textbf{Sources for Observations of Victoria, 31 October 1850}\end{center}
\noindent This AI translation follows the excerpt on p.~478 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss wrote to Heinrich Christian Schumacher on 31 October 1850, giving three observations of Victoria and describing what limited their precision.
\par\smallskip\noindent The letter appeared in \textit{Astronomische Nachrichten}, vol.~XXXI, no.~740, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049456_00157/full/1800,/0/default.jpg}{cols.~305--306}, issued 22 November 1850 as dated in the \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049456_00164/full/1800,/0/default.jpg}{colophon on col.~320}. The collected excerpt ends after the three observations. The journal letter continues with the elements calculated by Goldschmidt and a comparison with observations. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the solar eclipse of 28 July 1851}{nen-eclipse771-sources}\hypertarget{nen-eclipse771-sources}{}\zlabel{nen-eclipse771-sources}
\begin{center}\textbf{Sources for the solar eclipse of 28 July 1851}\end{center}
\noindent This AI translation follows the report on p.~479 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). It gives the times recorded by Carl Friedrich Gauss, Westphal and Klinkerfues at the Göttingen Observatory for the beginning and end of the solar eclipse of 28 July 1851.
\par\smallskip\noindent The report appeared in \textit{Astronomische Nachrichten}, vol.~XXXIII, no.~771, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049458_00030/full/1800,/0/default.jpg}{cols.~47--48}. The colophon on the same opening dates the issue 28 August 1851. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the elements of Psyche}{nen-psyche818-sources}\hypertarget{nen-psyche818-sources}{}\zlabel{nen-psyche818-sources}
\begin{center}\textbf{Sources for the elements of Psyche}\end{center}
\noindent This AI translation follows Carl Friedrich Gauss’s report on p.~479 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Gauss discusses the orbit of Psyche and gives the elements determined by Wilhelm Klinkerfues. The abbreviation Th.\ M.\ C.\ C.\ refers to Gauss’s \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium} (Hamburg, 1809).
\par\smallskip\noindent The report appeared in \textit{Astronomische Nachrichten}, vol.~XXXV, no.~818, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049460_00013/full/1800,/0/default.jpg}{col.~17}. The journal includes a comparison table and closes with Gauss’s signature and the date 8 July 1852 on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049460_00014/full/1800,/0/default.jpg}{col.~20}. The collected edition leaves out the table and the signature. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049460_00020/full/1800,/0/default.jpg}{colophon on col.~32} dates the issue 27 July 1852. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for Schering’s notice on the later letters}{nen-schering485-sources}\hypertarget{nen-schering485-sources}{}\zlabel{nen-schering485-sources}
\begin{center}\textbf{Source for Schering’s notice on the later letters}\end{center}
\noindent This AI translation follows Ernst Schering’s bracketed notice on p.~480 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The notice cites five later excerpts from letters by Carl Friedrich Gauss in \textit{Astronomische Nachrichten}.
\par\smallskip\noindent The table gives Schering’s references to the excerpts. His notice closes the collected group of papers from the journal. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the 1805 review of Rohde}{nen-rohde1805-sources}\hypertarget{nen-rohde1805-sources}{}\zlabel{nen-rohde1805-sources}
\begin{center}\textbf{Sources for the 1805 review of Rohde}\end{center}
\noindent This AI translation follows the division title and the review on pp.~483--485 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Carl Friedrich Gauss discusses Captain Rohde’s reply to a review of his paper on the masses of the planets. The following collected excerpt from Lindenau’s letter identifies Gauss as the reviewer.
\par\smallskip\noindent The review appeared as part V of XXXIX, \textit{Critik und Anticritik}, in Franz Xaver von Zach’s \textit{Monatliche Correspondenz}, vol.~XII, October 1805, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538604_00429/full/1500,/0/default.jpg}{413}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538604_00435/full/1500,/0/default.jpg}{419}. The collected text uses dashes where the first printing uses dots.
\par\smallskip\noindent The two French quotations in remark I mean \emph{“to hasten the harvest on all sides, for which one man’s strength is insufficient and mine quite inadequate”} and \emph{“given the large number of new analytical combinations, etc.”} The parenthetical remark between them is Gauss’s. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the barometric-height excerpt of 1806}{nen-lindenau1806laplace-sources}\hypertarget{nen-lindenau1806laplace-sources}{}\zlabel{nen-lindenau1806laplace-sources}
\begin{center}\textbf{Sources for the barometric-height excerpt of 1806}\end{center}
\noindent This AI translation follows the excerpt on pp.~485--486 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The collected heading identifies Bernhard von Lindenau as the writer. He quotes Carl Friedrich Gauss on whether Rohde’s method could determine the element he sought, then gives his own reply.
\par\smallskip\noindent The excerpt is from the letter dated 18 May 1806 in \textit{Monatliche Correspondenz}, vol.~XIV, July 1806, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538606_00066/full/1500,/0/default.jpg}{p.~56} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538606_00067/full/1500,/0/default.jpg}{p.~57}. The collected edition begins after the barometric calculations and leaves out a journal footnote. Inside the quotation it prints a full stop where the journal has a comma. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for von Lindenau’s letter of 17 February 1806}{nen-lindenau1806letter-sources}\hypertarget{nen-lindenau1806letter-sources}{}\zlabel{nen-lindenau1806letter-sources}
\begin{center}\textbf{Source for von Lindenau’s letter of 17 February 1806}\end{center}
\noindent This AI translation follows the excerpt on p.~486 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), where the letter is identified as coming from Gauss’s papers. Bernhard von Lindenau wrote to Carl Friedrich Gauss from Altenburg on 17 February 1806.
\par\smallskip\noindent Lindenau discusses Franz Xaver von Zach’s publication of Gauss’s letter and explains his own reservation about Rohde’s method. The abbreviation Obh.\ is retained as in the collected text. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for von Zach’s letter of 6 April 1807}{nen-zach1807letter-sources}\hypertarget{nen-zach1807letter-sources}{}\zlabel{nen-zach1807letter-sources}
\begin{center}\textbf{Source for von Zach’s letter of 6 April 1807}\end{center}
\noindent This AI translation follows the letter on p.~486 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Franz Xaver von Zach wrote to Carl Friedrich Gauss from Eisenberg on 6 April 1807.
\par\smallskip\noindent Von Zach thanks Gauss for sending Franz Güssmann’s pamphlet and for his review, which von Zach intends to print anonymously in the May issue. Translation and typesetting produced by AI.
\clearpage

\clearpage
\fancyhead[L]{\small SOURCE NOTE}
\section*{Sources for the review of Güssmann}
\noindent This AI translation follows Carl Friedrich Gauss’s letter excerpt of 10 March 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874), pp.~486--489. It includes the historical note accompanying the letter.
\par\smallskip\noindent The letter first appeared as item XXIX in the \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, edited by Franz Xaver von Zach, vol.~XV, May 1807, pp.~\href{https://archive.org/download/monatlichecorre21zachgoog/page/n469.jpg}{452}--\href{https://archive.org/download/monatlichecorre21zachgoog/page/n477.jpg}{460}. The New York Public Library copy was digitized by Google and is available through the Internet Archive. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of von Zach’s tables}{nen-zach1808tables-sources}\hypertarget{nen-zach1808tables-sources}{}\zlabel{nen-zach1808tables-sources}
\begin{center}\textbf{Sources for the review of von Zach’s tables}\end{center}
\noindent This AI translation follows Gauss’s review on pp.~489--492 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The review appeared unsigned under the heading \emph{Gotha} in \textit{Göttingische gelehrte Anzeigen}, no.~2, 2 January 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00024/full/1800,/0/default.jpg}{18}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00030/full/1800,/0/default.jpg}{24}. The copy linked here is from the Bavarian State Library.
\par\smallskip\noindent The Latin title means \emph{Special tables of aberration and nutation in right ascension and declination for calculating the positions of fixed stars, whether apparent or true, together with a new catalogue of 494 of the more prominent zodiacal stars, compiled at the Ernestine Observatory for the beginning of the year 1800, and other tables relating to the subject}, by Franz Xaver Freiherr von Zach. The review describes the tables and catalogues without reproducing them. The Latin phrase \emph{monumentum aere perennius} appears in the first paragraph. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Connoissance des tems}{nen-connoissance1808-sources}\hypertarget{nen-connoissance1808-sources}{}\zlabel{nen-connoissance1808-sources}
\begin{center}\textbf{Sources for the review of the Connoissance des tems}\end{center}
\noindent This AI translation follows Gauss’s review on pp.~492--496 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The review appeared unsigned under the heading \emph{Paris} in \textit{Göttingische gelehrte Anzeigen}, nos.~56 and~57, 7 April 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00559/full/1800,/0/default.jpg}{553}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00568/full/1800,/0/default.jpg}{562}. The linked copy is held by the Bavarian State Library.
\par\smallskip\noindent The French title means \emph{Knowledge of the times, or of celestial motions, for the use of astronomers and navigators}, published by the Bureau of Longitudes. The collected text dates the eclipse mentioned in the passage on Lalande to 1 February 1804. The first printing gives 11 February 1804 on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00561/full/1800,/0/default.jpg}{p.~555}. The translation retains the collected reading. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Cagnoli’s star catalogue}{nen-cagnoli1808-sources}\hypertarget{nen-cagnoli1808-sources}{}\zlabel{nen-cagnoli1808-sources}
\begin{center}\textbf{Sources for the review of Cagnoli’s star catalogue}\end{center}
\noindent This AI translation follows Gauss’s review on pp.~496--497 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The review appeared unsigned under the heading \emph{Modena} in \textit{Göttingische gelehrte Anzeigen}, no.~77, 14 May 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00767/full/1800,/0/default.jpg}{761}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00769/full/1800,/0/default.jpg}{763}. The linked copy is held by the Bavarian State Library.
\par\smallskip\noindent The French title means \emph{Catalogue of 501 stars, followed by the corresponding tables of aberration and nutation}, by Antoine Cagnoli. Gauss describes the catalogue and the tables. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Pasquich’s observatory proposals}{nen-pasquich1808-sources}\hypertarget{nen-pasquich1808-sources}{}\zlabel{nen-pasquich1808-sources}
\begin{center}\textbf{Sources for the review of Pasquich’s observatory proposals}\end{center}
\noindent This AI translation follows Gauss’s review on pp.~497--498 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The review appeared unsigned under the heading \emph{Ofen} in \textit{Göttingische gelehrte Anzeigen}, no.~85, 28 May 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00847/full/1800,/0/default.jpg}{841}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00849/full/1800,/0/default.jpg}{843}. The linked copy is held by the Bavarian State Library.
\par\smallskip\noindent Gauss quotes the title of Johann Pasquich’s pamphlet as \emph{Rechenschaft von meinen Vorschlägen zur Beförderung der Astronomie auf der königl. Universitäts-Sternwarte in Ofen}. Ofen is the German name for Buda. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the report on Seeberg Observatory}{nen-seeberg1808-sources}\hypertarget{nen-seeberg1808-sources}{}\zlabel{nen-seeberg1808-sources}
\begin{center}\textbf{Sources for the report on Seeberg Observatory}\end{center}
\noindent This AI translation follows Gauss’s report on pp.~498--499 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). Gauss draws on a report from Bernhard von Lindenau. The journal text appeared unsigned under the heading \emph{Göttingen} in \textit{Göttingische gelehrte Anzeigen}, no.~106, 2 July 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00017/full/1800,/0/default.jpg}{1049}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00020/full/1800,/0/default.jpg}{1052}. The linked copy is held by the Bavarian State Library.
\par\smallskip\noindent The first printing shows a plus sign in the solar observation for 9 May on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00018/full/1800,/0/default.jpg}{p.~1050}. The principal scan of the collected printing has a horizontal stroke and a detached mark below. A second copy of the collected printing resolves the sign as a plus; the translated table therefore gives $+2.6$. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s review of Laplace}{nen-laplace1808-sources}\hypertarget{nen-laplace1808-sources}{}\zlabel{nen-laplace1808-sources}
\begin{center}\textbf{Sources for Gauss’s review of Laplace}\end{center}
\noindent This AI-translated review follows Gauss’s text on pp.~500--503 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). The review appeared unsigned under the heading \emph{Paris} in \textit{Göttingische gelehrte Anzeigen}, no.~119, 23 July 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00155/full/1800,/0/default.jpg}{1185}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00162/full/1800,/0/default.jpg}{1192}. The linked copy is held by the Bavarian State Library. Some running heads give 25 July.
\par\smallskip\noindent Gauss reviews the third edition of Pierre-Simon Laplace’s \href{https://www.loc.gov/item/17002967/}{\textit{Exposition du système du monde}} (Paris, Courcier, 1808). The title means \emph{An Account of the System of the World}. Two characters in the table of secular changes look like a small c in the collected edition. It also leaves a space within the entry for Jupiter’s semimajor axis. The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00159/full/1800,/0/default.jpg}{first printing} shows zeroes and a decimal comma at those places. The translated tables follow the collected text.
\par\smallskip\noindent The French words quoted from Laplace in the fifth-book paragraph are \emph{Le tableau des progrès de la plus sublime des sciences naturelles, toujours croissans au milieu même des révolutions des empires, pourra consoler des malheurs dont les récits remplissent les annales de tous les peuples.} Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s yearbook for 1810}{nen-bode1810review-sources}\hypertarget{nen-bode1810review-sources}{}\zlabel{nen-bode1810review-sources}
\begin{center}\textbf{Sources for the review of Bode’s yearbook for 1810}\end{center}
\noindent This AI-translated review follows Gauss’s text on pp.~504--507 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). It appeared unsigned under the heading \emph{Berlin} in \textit{Göttingische gelehrte Anzeigen}, no.~155, 26 September 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00515/full/1800,/0/default.jpg}{1545}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00522/full/1800,/0/default.jpg}{1552}. The linked copy is held by the Bavarian State Library.
\par\smallskip\noindent Gauss reviews Johann Elert Bode’s \emph{Astronomisches Jahrbuch für das Jahr} 1810, \emph{nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen und Nachrichten}, printed in Berlin in 1807. The year 1810 is the year covered by the volume.
\par\smallskip\noindent The \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00521/full/1800,/0/default.jpg}{first printing} gives 20 March for the occultation in item 13 and labels the Berlin Observatory entry 24. The collected edition shows a c-shaped character in the date and gives the observatory entry without a number. The translation follows the collected edition. The historical unit in the diameter of Vesta is \emph{Meilen}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the notice of Picot and Sigorgne}{nen-picot1808-sources}\hypertarget{nen-picot1808-sources}{}\zlabel{nen-picot1808-sources}
\begin{center}\textbf{Sources for the notice of Picot and Sigorgne}\end{center}
\noindent This AI-translated notice follows Gauss’s text on p.~507 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). It appeared unsigned under the heading \emph{Genf} in \textit{Göttingische gelehrte Anzeigen}, no.~164, 13 October 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00623/full/1800,/0/default.jpg}{1639}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00624/full/1800,/0/default.jpg}{1640}. The linked copy is held by the Bavarian State Library.
\par\smallskip\noindent The French titles cited in the notice mean \emph{On the Twenty-One Most Recent Comets and the New Planets}, by Professor P. Picot, and \emph{Demonstration of the Immediate Creation of the Earth in a Solid State and of the Impossibility of Physical Causes for the Formation of Its Shape}, by Abbé Sigorgne. Gauss reports on an excerpt from a letter by Olbers in the first item. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Bouvard review}{nen-bouvard1808-sources}\hypertarget{nen-bouvard1808-sources}{}\zlabel{nen-bouvard1808-sources}
\begin{center}\textbf{Sources for the Bouvard review}\end{center}
\noindent This AI-translated review follows Gauss’s text on pp.~508--509 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). It appeared unsigned under the heading \emph{Paris} in \textit{Göttingische gelehrte Anzeigen}, no.~177, 5 November 1808, pp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00745/full/1800,/0/default.jpg}{1761}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00748/full/1800,/0/default.jpg}{1764}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The \href{https://www.e-rara.ch/zut/content/titleinfo/21914082}{1808 volume} was published by the French Bureau des longitudes and printed by Courcier. Gauss discusses Alexis Bouvard’s \emph{New Tables of Jupiter and Saturn Calculated from Laplace’s Theory Using the Decimal Division of the Right Angle}. The volume also contains Jean-Baptiste Delambre’s tables of Jupiter’s satellites. The linked copy is held by the ETH Library (Rar 15631).
\par\smallskip\noindent The first printing gives part~4 in the reference to p.~337 of Laplace’s \textit{Mécanique céleste} on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00746/full/1800,/0/default.jpg}{p.~1762}. The collected edition gives part~8 and has an apostrophe-like mark immediately before \emph{Tafeln}. The translation follows the collected edition. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Humboldt and Oltmans review}{nen-humboldt1808-sources}\hypertarget{nen-humboldt1808-sources}{}\zlabel{nen-humboldt1808-sources}
\begin{center}\textbf{Sources for the Humboldt and Oltmans review}\end{center}
\noindent This AI-translated review follows Gauss’s text on p.~509 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). It appeared unsigned under the heading \emph{Paris und Tübingen} in \textit{Göttingische gelehrte Anzeigen}, no.~193, 3 December 1808, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00922/full/1800,/0/default.jpg}{p.~1928}. The digitized copy is held by the Bavarian State Library.
\par\smallskip\noindent The Latin title identifies a \emph{Survey of Geographical Longitudes and Latitudes Astronomically Observed by Alexander von Humboldt in the Equinoctial Region in the Years 1799 to 1804 and Computed by Jabbo Oltmans}. Gauss cites F. Schöll and J. G. Cotta in Paris and Tübingen and gives the extent as sixteen folio pages. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Harding’s star atlas}{nen-harding1809-sources}\hypertarget{nen-harding1809-sources}{}\zlabel{nen-harding1809-sources}
\begin{center}\textbf{Sources for the review of Harding’s star atlas}\end{center}
\noindent This AI-translated review follows Gauss’s text on pp.~510--512 of \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, vol.~VI} (Göttingen, 1874). It appeared unsigned under the heading \emph{Göttingen} in \textit{Göttingische gelehrte Anzeigen}, no.~61, 17 April 1809, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000603/full/1750,/0/default.jpg}{601}--\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000609/full/1750,/0/default.jpg}{607}. The digitized copy is held by the Göttingen State and University Library.
\par\smallskip\noindent The first printing calls the final chart in the list IX. The collected edition reads IV there, while listing I, II, V and IX at the start. Both printings give the right ascension endpoint 81 without a degree sign. The translation follows the collected edition.
\par\smallskip\noindent Gauss refers to his August 1804 paper \hyperlink{grenzen1804.1}{\emph{On the Limits of the Geocentric Positions of the Planets}}. Delambre’s quotation from Plutarch means \emph{a deed owing to merit favoured by fortune, rather than to chance}. The word order differs from \href{https://penelope.uchicago.edu/Thayer/E/Roman/Texts/Plutarch/Lives/Timoleon*.html#36.4}{\textit{Life of Timoleon}, 36.4}. \href{https://www.davidrumsey.com/luna/servlet/detail/RUMSEY~8~1~372247~90138986:IX-Atlas-novus-coelestis-XXVII-tabu}{Harding’s chart IX} in the David Rumsey Historical Map Collection belongs to the 1822 atlas of 27 sheets. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Humboldt and Bonpland’s Voyage}{nen-voyage1809-sources}\hypertarget{nen-voyage1809-sources}{}\zlabel{nen-voyage1809-sources}
\begin{center}\textbf{Sources for the review of Humboldt and Bonpland’s Voyage}\end{center}
\noindent This AI-translated English text follows the German review in Carl Friedrich Gauss, \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~512–515. The review first appeared unsigned under Paris and Tübingen in the \emph{Göttingische gelehrte Anzeigen}, no.~91, 10 June 1809, pp.~898–904. The Göttingen State and University Library provides the \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000900/full/1750,/0/default.jpg}{opening page}, the \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000903/full/1750,/0/default.jpg}{coordinate table}, and the \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000906/full/1750,/0/default.jpg}{closing page} of that printing. The journal repeats the units on both rows, using primes for minutes and seconds of time. The collected edition gives the units on the first row and leaves them implicit on the second. The journal reads \emph{die} and \emph{selbst} where the collected edition reads \emph{die die} and \emph{selbs}, respectively.
\par\smallskip\noindent The book title identifies the fourth part of the \emph{Voyage of Humboldt and Bonpland}, \emph{Astronomy and Magnetism}, first volume, a collection of astronomical observations, trigonometrical operations and barometric measurements made on a journey to the equinoctial regions of the New Continent from 1799 to 1803. The review concerns the two instalments of 1808 and 1809, available from Schöll and Cotta. Alexander von Humboldt made the observations, Aimé Bonpland accompanied him, and Jabbo Oltmanns worked out the results. The \href{https://www.digitale-sammlungen.de/view/bsb10868686?page=9}{bound first volume at the Bavarian State Library} bears a later Paris imprint, F.~Schoell, 1810. Humboldt's \emph{Essay on Refractions in the Torrid Zone} also appeared in the \href{https://annales.minesparis.psl.eu/articles/1808-2/89-114.pdf}{\emph{Journal des mines}, vol.~24 (1808), pp.~169–218}. Typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Connoissance des tems for 1810}{nen-connoissance1810-sources}\hypertarget{nen-connoissance1810-sources}{}\zlabel{nen-connoissance1810-sources}
\begin{center}\textbf{Sources for the review of the Connoissance des tems for 1810}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, vol.~VI} (Göttingen, 1874), pp.~515–517. It first appeared unsigned under \emph{Paris} in the \emph{Göttingische gelehrte Anzeigen}, no.~95, 17 June 1809, pp.~939–943. The Göttingen State and University Library provides the \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000941/full/1650,/0/default.jpg}{opening}, the \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000943/full/1650,/0/default.jpg}{measurement passage}, and the \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000945/full/1650,/0/default.jpg}{closing}. The journal gives the second flattening as $1/317$ and the second place name as \emph{Trivandeporum}. The collected text gives $1/817$ and \emph{Trivandepcrum}, the readings retained here. The journal also uses a comma in the second latitude where the collected text has a point. In the opening the journal reads \emph{geographischen}, and the collected edition reads \emph{geopraphischen}.
\par\smallskip\noindent The French title means \emph{Knowledge of the Times, or of Celestial Motions, for the Use of Astronomers and Navigators, for the Year 1810}. The \href{https://cdt.imcce.fr/items/show/159}{annual volume for 1810} was published by the Bureau of Longitudes and printed by the Imperial Press in Paris in 1808. Related works in this volume include Gauss’s \hyperlink{native-128}{\emph{General Tables for Aberration and Nutation}} and his \hyperlink{native-517-lower}{review of the astronomical part of Humboldt and Bonpland’s \emph{Voyage}}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the report on Lindenau’s solar-diameter investigations}{nen-lindenausolar1809-sources}\hypertarget{nen-lindenausolar1809-sources}{}\zlabel{nen-lindenausolar1809-sources}
\begin{center}\textbf{Sources for the report on Lindenau’s solar-diameter investigations}\end{center}
\noindent This AI-translated text follows Carl Friedrich Gauss, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, vol.~VI} (Göttingen, 1874), pp.~517–520. The report appeared unsigned under Göttingen in the \emph{Göttingische gelehrte Anzeigen}, no.~113, 17 July 1809. Its \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001125/full/1650,/0/default.jpg}{opening} reports results from Bernhard von Lindenau’s letter of 8 June to Gauss. At the end, the review gives notice of lunar occultations listed by von Wisniewski and passed on by Heinrich Wilhelm Olbers. The collected heading cites pp.~1121–1126. The notice ends on p.~1127 of the journal.
\par\smallskip\noindent On \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001129/full/1650,/0/default.jpg}{p.~1125}, the first printing reads $0{,}9631$ and $117/116$ where the collected edition reads $0{,}09631$ and $17/116$. The translations follow the collected text. Gauss’s follow-up of 16 June 1810 (\emph{Werke}, vol.~VI, p.~525) identifies the first of these journal readings as a misprint. On \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001131/full/1650,/0/default.jpg}{p.~1127}, the journal prints the occultation table before the final sentence. The collected edition uses two dashes in its place. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Rossel’s second volume}{nen-rossel1809-sources}\hypertarget{nen-rossel1809-sources}{}\zlabel{nen-rossel1809-sources}
\begin{center}\textbf{Sources for the review of Rossel’s second volume}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, vol.~VI} (Göttingen, 1874), pp.~520–522. The review first appeared unsigned under Paris in the \emph{Göttingische gelehrte Anzeigen}, no.~167, 21 October 1809, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001661/full/1650,/0/default.jpg}{pp.~1657}–\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001667/full/1650,/0/default.jpg}{1663}. It discusses the second volume of the voyage of d’Entrecasteaux, sent in search of La Pérouse. The French title says it was published by order of the Emperor and King and prepared by M. de Rossel, a former naval captain. The \href{https://catalogue.bnf.fr/ark:/12148/cb43383186m}{Bibliothèque nationale de France catalogue} records Rossel as the scientific editor.
\par\smallskip\noindent The collected edition places a period after \emph{ausmacht} and has an apostrophe-like mark before \emph{den}. The first printing uses a comma there and has no such mark. It uses double-prime marks in the oscillation timings where the collected edition uses a raised \emph{s}. The translations follow the collected readings.
\par\smallskip\noindent In section V Gauss quotes Rossel in French.
\begin{quote}
Tout ce qui peut faciliter une observation aussi délicate, est précieux; nous n'en connoissons pas qui exige plus de dispositions naturelles: aussi nous sommes bien convaincus que, lorsque les savans auront fait, pour la perfection de cette méthode, tout ce que leur génie pourra leur inspirer, le talent de l'observateur aura encore beaucoup à y ajouter.
\end{quote}
\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Regner on solar parallax}{nen-regner1810-sources}\hypertarget{nen-regner1810-sources}{}\zlabel{nen-regner1810-sources}
\begin{center}\textbf{Sources for the review of Regner on solar parallax}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, vol.~VI} (Göttingen, 1874), pp.~523–525. The review first appeared unsigned under Göttingen in the \emph{Göttingische gelehrte Anzeigen}, no.~17, 29 January 1810, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000193/full/1650,/0/default.jpg}{pp.~161}–\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000198/full/1650,/0/default.jpg}{166}. The \href{https://www.astro.uu.se/history/profflist_eng.html}{Uppsala Observatory’s roster} records the astronomer as Lars Regnér. The review spells his name Regner.

\noindent The first Latin title means \emph{Supplement to the history of the discovery of the solar parallax, submitted for judgment to the illustrious Royal Society of Sciences of Göttingen}. The second means \emph{Remarks on Mr. Schubert’s report to the Imperial Academy of Sciences in St Petersburg concerning a paper on solar parallax}. The translations keep the wording of the collected Latin titles, including the raised letters after \emph{D} in the second. The corresponding title appears on \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000196/full/1650,/0/default.jpg}{p.~164 of the first printing}. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Lindenau’s 1810 solar-diameter report}{nen-lindenausolar1810-sources}\hypertarget{nen-lindenausolar1810-sources}{}\zlabel{nen-lindenausolar1810-sources}
\begin{center}\textbf{Sources for Lindenau’s 1810 solar-diameter report}\end{center}
\noindent This AI-translated report follows Carl Friedrich Gauss, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, vol.~VI} (Göttingen, 1874), pp.~525–526. It first appeared unsigned under Göttingen in the \emph{Göttingische gelehrte Anzeigen}, no.~95, 16 June 1810, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000969/full/1650,/0/default.jpg}{pp.~937}–\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000972/full/1650,/0/default.jpg}{940}. Bernhard von Lindenau communicated his new results to Gauss in a letter of 23 May. The report refers back to the \hyperlink{native-524-lower}{report of 17 July 1809} and to the \hyperlink{native-518}{formula cited in the collected text}. The \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000970/full/1650,/0/default.jpg}{first printing of the 1810 report} also identifies 0,9631 as a misprint for 0,09631. Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Connaissance des tems for 1811}{nen-connaissance1811-sources}\hypertarget{nen-connaissance1811-sources}{}\zlabel{nen-connaissance1811-sources}
\begin{center}\textbf{Sources for the review of the Connaissance des tems for 1811}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~527--528. It first appeared unsigned under Paris in \textit{Göttingische gelehrte Anzeigen}, no.~153, 24 September 1810, pp.~1526--1528. The almanac for 1811 was issued by the Bureau des longitudes.
\par\smallskip\noindent Gauss’s \hyperlink{native-44}{programme on determining the elevation of the pole} and the \hyperlink{native-73}{1808 notice} cited in this review appear earlier in this volume. The page reference in the body follows the collected text.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001560/full/1650,/0/default.jpg}{p.~1526}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001561/full/1650,/0/default.jpg}{p.~1527}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001562/full/1650,/0/default.jpg}{p.~1528}. \href{https://cdt.imcce.fr/items/show/160}{Almanac catalogue entry}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Knitlmayer on planetary distances}{nen-knitlmayer1810-sources}\hypertarget{nen-knitlmayer1810-sources}{}\zlabel{nen-knitlmayer1810-sources}
\begin{center}\textbf{Sources for the review of Knitlmayer on planetary distances}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~528--530. It first appeared unsigned under Brünn in \textit{Göttingische gelehrte Anzeigen}, no.~179, 10 November 1810, pp.~1777--1782.
\par\smallskip\noindent Gauss reviews Ferdinand Knitlmayer’s \textit{Versuch einer genauen Darstellung des Progressionsverhältnisses der Planeten- und Trabantenabstände von ihren Centralkörpern.} Constant von Wurzbach’s \textit{Biographisches Lexikon des Kaiserthums Oesterreich}, vol.~12 (1864), p.~153, records the book’s imprint as Gastl, Brünn, 1808.
\par\smallskip\noindent The collected review reads \emph{geocentrische Progression} where the first printing reads \emph{geometrische Progression}. The translation follows the collected text. Both printings show a minus sign before the fraction in the density critique and print the cube root in the satellite formula without a bar over the radicand.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001811/full/1650,/0/default.jpg}{p.~1777}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001814/full/1650,/0/default.jpg}{p.~1780}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001815/full/1650,/0/default.jpg}{p.~1781}. \href{https://repository.uibk.ac.at/filestore/servlet/GetFile?id=CHFZTKXMVZVIMCGAEKCS&convert=image/jpg&scale=3.33}{Wurzbach’s entry}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bessel on the comet of 1807}{nen-bessel1811-sources}\hypertarget{nen-bessel1811-sources}{}\zlabel{nen-bessel1811-sources}
\begin{center}\textbf{Sources for the review of Bessel on the comet of 1807}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~530--532. It first appeared unsigned under Königsberg in \textit{Göttingische gelehrte Anzeigen}, no.~26, 16 February 1811, pp.~250--256.
\par\smallskip\noindent The collected review cites Friedrich Wilhelm Bessel’s \textit{Untersuchungen über die scheinbare und wahre Bahn des im Jahre 1807 erschienenen grossen Cometen}. The book’s own title page spells the word \textit{Kometen} and gives the imprint Königsberg, Friedrich Nicolovius, 1810. The digitized copy is held by ETH-Bibliothek Zürich, Rar 33291.
\par\smallskip\noindent The collected review prints \textit{Monatliche Crrespondenz}, where the first printing reads \textit{Monatliche Correspondenz}. The first printing also sets the field-of-view formulas one below another and adds \textit{störenden} to the reference to each planet’s contribution. The translation follows the collected text.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000282/full/1650,/0/default.jpg}{p.~250}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000283/full/1650,/0/default.jpg}{p.~251}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000284/full/1650,/0/default.jpg}{p.~252}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000286/full/1650,/0/default.jpg}{p.~254}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000288/full/1650,/0/default.jpg}{p.~256}. \href{https://doi.org/10.3931/e-rara-73147}{Bessel’s book}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Schulze on the system of the world}{nen-schulze1811-sources}\hypertarget{nen-schulze1811-sources}{}\zlabel{nen-schulze1811-sources}
\begin{center}\textbf{Sources for the review of Schulze on the system of the world}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), p.~533. It first appeared unsigned under Leipzig in the \textit{Göttingische gelehrte Anzeigen}, 23 February 1811, pp.~305--306. The collected edition gives issue~21, and the first printing identifies itself as issue~31.
\par\smallskip\noindent The review concerns Gottlob Leberecht Schulze’s \textit{Darstellung des Weltsystems. Ein Leitfaden für den Unterricht in der Astronomie auf Schulen} (Leipzig, Baumgärtner, 1811). Catalogue entry~14/138 records the octavo edition with 390 numbered pages, XXIV preliminary pages and four folded plates.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000337/full/1650,/0/default.jpg}{p.~305} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000338/full/1650,/0/default.jpg}{p.~306}. \href{https://d-nb.info/975382632/34}{Catalogue entry for Schulze’s book}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Seyffer on the longitude of Munich}{nen-seyffer1811-sources}\hypertarget{nen-seyffer1811-sources}{}\zlabel{nen-seyffer1811-sources}
\begin{center}\textbf{Sources for the review of Seyffer on the longitude of Munich}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~533--534. It first appeared under Munich in \textit{Göttingische gelehrte Anzeigen}, no.~78, 18 May 1811, pp.~773--775.
\par\smallskip\noindent The collected review gives the Latin title \textit{Super longitudine geographica speculae astronomicae regiae, quae Monachii est, ex triginta septem defectionibus Solis observatis et ad calculos revocatis nunc primum definita}. Seyffer’s 1810 title page also identifies the work as \textit{Commentatio altera}. The digitized copy is held by the Bayerische Staatsbibliothek.
\par\smallskip\noindent The first printing uses primes and double primes for the two longitude figures. The collected text gives superscript m and s, and its punctuation reads \textit{Brünn. Berlin}. The translation follows the collected text.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000805/full/1650,/0/default.jpg}{p.~773}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000806/full/1650,/0/default.jpg}{p.~774} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000807/full/1650,/0/default.jpg}{p.~775}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10723478_00009/full/1550,/0/default.jpg}{Seyffer’s title page}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Nouet on astronomical observations in Egypt}{nen-nouet1811-sources}\hypertarget{nen-nouet1811-sources}{}\zlabel{nen-nouet1811-sources}
\begin{center}\textbf{Sources for the review of Nouet on astronomical observations in Egypt}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), p.~534. The collected text is an extract from a longer review in \textit{Göttingische gelehrte Anzeigen}, no.~79, 18 May 1811, pp.~780--781.
\par\smallskip\noindent The review discusses Nouet's \textit{Observations astronomiques faites en Egypte pendant les années VI, VII et VIII}, in \textit{Description de l'Egypte}, \textit{État moderne}, vol.~I, first instalment (Paris, Imprimerie impériale, 1809), pp.~1--20. The \href{https://archive.org/details/bibliographicala00thom}{London Institution collation}, pp.~26--27, lists the memoir. The \href{https://catalogue.bnf.fr/ark:/12148/cb35129066r}{Bibliothèque nationale de France catalogue} identifies the volume.
\par\smallskip\noindent The first printing gives a clear final zero in 3430. The translation retains the collected edition's spelling Ssalehhiyeh and its full stop before the continuation of the sentence on magnetic declination.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000812/full/1650,/0/default.jpg}{p.~780} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000813/full/1650,/0/default.jpg}{p.~781}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Pasquich's Epitome}{nen-pasquich1811-sources}\hypertarget{nen-pasquich1811-sources}{}\zlabel{nen-pasquich1811-sources}
\begin{center}\textbf{Sources for the review of Pasquich's Epitome}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~535--536. The review first appeared under Vienna in \textit{Göttingische gelehrte Anzeigen}, no.~144, 9 September 1811, pp.~1433--1436.
\par\smallskip\noindent Pasquich's \textit{Epitome elementorum astronomiae sphaerico-calculatoriae} appeared in two parts with an appendix (Vienna, 1811). The first printing of the review and Pasquich's title pages give the publisher's name as Schaumburg. The collected review gives Schaumann for the main work and Schaumburg for the appendix.
\par\smallskip\noindent In the appendix, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049414_00029/full/1250,/0/default.jpg}{table XXVIII} gives a correction for noon and midnight from corresponding solar altitudes. Gauss mentions the correction for noon in his review.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001467/full/1650,/0/default.jpg}{p.~1433}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001468/full/1650,/0/default.jpg}{p.~1434}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001469/full/1650,/0/default.jpg}{p.~1435} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001470/full/1650,/0/default.jpg}{p.~1436}. Title pages from the Bayerische Staatsbibliothek, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049412_00005/full/1250,/0/default.jpg}{Part I}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049413_00005/full/1250,/0/default.jpg}{Part II} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049414_00003/full/1250,/0/default.jpg}{appendix}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Klüber on the Mannheim Observatory}{nen-klueber1811-sources}\hypertarget{nen-klueber1811-sources}{}\zlabel{nen-klueber1811-sources}
\begin{center}\textbf{Sources for the review of Klüber on the Mannheim Observatory}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~536--537. The review first appeared under Mannheim and Heidelberg in \textit{Göttingische gelehrte Anzeigen}, nos.~192 and 193, 2 December 1811, pp.~1913--1916.
\par\smallskip\noindent The collected edition prints \textit{Astonomen} for \textit{Astronomen} and omits the full stop before the sentence about the bombardment. It uses superscript m and s in the longitude from Paris, where the first printing uses primes.
\par\smallskip\noindent Johann Ludwig Klüber's \href{https://doi.org/10.11588/diglit.19120}{\textit{Die Sternwarte zu Mannheim}} (1811) describes a temporary \textit{Mire méridienne}, a target for aligning a transit telescope, in the passage at \href{https://doi.org/10.11588/diglit.19120#0061}{scan~0061} of the Heidelberg University Library copy.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001947/full/1650,/0/default.jpg}{p.~1913}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001948/full/1650,/0/default.jpg}{p.~1914}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001949/full/1650,/0/default.jpg}{p.~1915} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001950/full/1650,/0/default.jpg}{p.~1916}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Connoissance des tems for 1812}{nen-connoissance1812-sources}\hypertarget{nen-connoissance1812-sources}{}\zlabel{nen-connoissance1812-sources}
\begin{center}\textbf{Sources for the review of Connoissance des tems for 1812}\end{center}
\noindent This AI-translated review follows the editable transcription of Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~537--541. It first appeared under Paris in \textit{Göttingische gelehrte Anzeigen}, no.~199, 14 December 1811, pp.~1978--1987. The reviewed \href{https://cdt.imcce.fr/items/show/161}{almanac for 1812} is catalogued by the Institut de mécanique céleste et de calcul des éphémérides.
\par\smallskip\noindent The date after \textit{Juillet} appears as 181c in the collected printing and as 1310 in the digitized first printing. The translation retains 181c. The collected scan reads \textit{von Gauss} in the first Delambre heading and appears to read \textit{carporum} in the title of the \textit{Theoria motus}. The editable transcription reads \textit{vom Gauss} and \textit{corporum}.
\par\smallskip\noindent The review cites the September 1808 issue of the \textit{Monatliche Correspondenz}. The related article in \textit{Werke}, vol.~VI, p.~129, gives October 1808 in its heading. The last term of the latitude-error expression on p.~139 of that article has a minus sign. The review gives a plus sign.
\par\smallskip\noindent The first French quotation says that Burckhardt compared and calculated afresh \emph{all} the observations, old and modern alike. Delambre's first remark says the last formula proves that in practice the method would have only fairly limited accuracy. His second says that on a night when three stars could be observed at the same altitude, one would very probably see a known star cross the meridian and obtain the latitude with less effort and greater precision, and the time shown by the pendulum clock from a single altitude.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002012/full/1650,/0/default.jpg}{p.~1978}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002013/full/1650,/0/default.jpg}{p.~1979}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002014/full/1650,/0/default.jpg}{p.~1980}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002015/full/1650,/0/default.jpg}{p.~1981}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002016/full/1650,/0/default.jpg}{p.~1982}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002017/full/1650,/0/default.jpg}{p.~1983}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002018/full/1650,/0/default.jpg}{p.~1984}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002019/full/1650,/0/default.jpg}{p.~1985}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002020/full/1650,/0/default.jpg}{p.~1986} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002021/full/1650,/0/default.jpg}{p.~1987}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of d’Aguila}{nen-aguila1812-sources}\hypertarget{nen-aguila1812-sources}{}\zlabel{nen-aguila1812-sources}
\begin{center}\textbf{Sources for the review of d’Aguila}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), p.~541. It first appeared under Paris in \textit{Göttingische gelehrte Anzeigen}, no.~102, 27 June 1812, pp.~1009--1010.
\par\smallskip\noindent The first digit of the denominator is crowded in the collected printing. The first printing on p.~1009 supports the reading \(1/59\). The reviewed \href{https://catalogue.bnf.fr/ark:/12148/cb30005371x}{book by C. J. E. H. d’Aguila} is listed in the Bibliothèque nationale de France catalogue as printed in Paris by Delance in 1806. The collected review spells the printer’s name \textit{Délance}.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001049/full/full/0/default.jpg}{p.~1009} and \href{https://images.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001050/full/full/0/default.jpg}{p.~1010}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Harding's star atlas}{nen-harding1812-sources}\hypertarget{nen-harding1812-sources}{}\zlabel{nen-harding1812-sources}
\begin{center}\textbf{Sources for the review of Harding's star atlas}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~541--542. It first appeared under Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~158, 3 October 1812, pp.~1569--1571.
\par\smallskip\noindent The collected text has no comma between Scorpius and Sagittarius. The first printing separates the names. The historical constellation names refer to the charts discussed in the review. Harding's later \href{https://www.davidrumsey.com/luna/servlet/detail/RUMSEY~8~1~372238~90138977:Title--Atlas-novus-coelestis-XXVII-}{1822 atlas} is available digitally through the David Rumsey Historical Map Collection.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001613/full/1650,/0/default.jpg}{p.~1569}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001614/full/1650,/0/default.jpg}{p.~1570} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001615/full/1650,/0/default.jpg}{p.~1571}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Gerling review}{nen-gerling1812-sources}\hypertarget{nen-gerling1812-sources}{}\zlabel{nen-gerling1812-sources}
\begin{center}\textbf{Sources for the Gerling review}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~542--543. It first appeared under Göttingen in \textit{Göttingische gelehrte Anzeigen}, no.~190, 28 November 1812, pp.~1889--1891.
\par\smallskip\noindent In the first printing, the perpendicular line runs from the center of the Earth to the center of the occulted or eclipsed body. The collected text names only the center of the occulted or eclipsed body. The review gives 46 pages and I.~C.~Baier. The \href{https://ci.nii.ac.jp/ncid/BD21343055}{catalogue entry for the Hokkaido University copy} gives 48 pages, one unnumbered folded plate and J.~C.~Baier.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001933/full/1650,/0/default.jpg}{p.~1889}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001934/full/1650,/0/default.jpg}{p.~1890} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001935/full/1650,/0/default.jpg}{p.~1891}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the Carlini review}{nen-carlini1812-sources}\hypertarget{nen-carlini1812-sources}{}\zlabel{nen-carlini1812-sources}
\begin{center}\textbf{Sources for the Carlini review}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~543--546. It first appeared under Milan in \textit{Göttingische gelehrte Anzeigen}, no.~193, 3 December 1812, pp.~1921--1928.
\par\smallskip\noindent The collected text quotes \textit{applicuto}. The first printing and Carlini's title page read \textit{applicato}. The collected text gives the 1804 correction as 1.09 and uses decimal points in its comparison table. The first printing gives \(+1{,}09\) and uses decimal commas in that table.
\par\smallskip\noindent Francesco Carlini, \textit{Esposizione di un nuovo metodo di costruire le tavole astronomiche applicato alle tavole del sole} (Milan, Dalla reale stamperia, 1810), \href{https://doi.org/10.3931/e-rara-49134}{ETH-Bibliothek Zürich, Rar 15808}. Carlini's \href{https://www.e-rara.ch/i3f/v20/13473455/full/1650,/0/default.jpg}{Table II, p.~6} gives the four values reproduced in the right-hand column of Gauss's comparison. See also the headings of \href{https://www.e-rara.ch/i3f/v20/13473459/full/1650,/0/default.jpg}{Table III, p.~10} and \href{https://www.e-rara.ch/i3f/v20/13473483/full/1650,/0/default.jpg}{Table IV, p.~34}.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001965/full/1650,/0/default.jpg}{p.~1921}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001966/full/1650,/0/default.jpg}{p.~1922}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001967/full/1650,/0/default.jpg}{p.~1923}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001968/full/1650,/0/default.jpg}{p.~1924}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001969/full/1650,/0/default.jpg}{p.~1925}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001970/full/1650,/0/default.jpg}{p.~1926}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001971/full/1650,/0/default.jpg}{p.~1927} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001972/full/1650,/0/default.jpg}{p.~1928}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of von Zach's tables}{nen-zach1812-sources}\hypertarget{nen-zach1812-sources}{}\zlabel{nen-zach1812-sources}
\begin{center}\textbf{Sources for the review of von Zach's tables}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~546--548. It first appeared under Marseille in \textit{Göttingische gelehrte Anzeigen}, no.~196, 7 December 1812, pp.~1956--1960.
\par\smallskip\noindent The collected text says \textit{Sinus-Logarithmen} (logarithms of sines). The first printing has \textit{Stern-Logarithmen}. For the first logarithm in the comparison for \(\alpha\) Tauri, the collected text has a space between 0 and 5806. The first printing has \(0{,}5806\).
\par\smallskip\noindent Franz Xaver von Zach, \textit{Nouvelles tables d'aberration et de nutation} (Marseille, Imprimerie de Mme. Mine et Comp., 1812), \href{https://archive.org/details/bub_gb_-oek6b4alfwC}{National Library of Naples copy}. The introduction defines \(A\) on \href{https://archive.org/download/bub_gb_-oek6b4alfwC/bub_gb_-oek6b4alfwC.pdf#page=11}{p.~7}. The entries for \(\alpha\) Tauri are on \href{https://archive.org/download/bub_gb_-oek6b4alfwC/bub_gb_-oek6b4alfwC.pdf#page=105}{p.~45} and \href{https://archive.org/download/bub_gb_-oek6b4alfwC/bub_gb_-oek6b4alfwC.pdf#page=158}{p.~98}, where the second table lists the star as Aldébaran.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002000/full/1650,/0/default.jpg}{p.~1956}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002001/full/1650,/0/default.jpg}{p.~1957}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002002/full/1650,/0/default.jpg}{p.~1958}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002003/full/1650,/0/default.jpg}{p.~1959} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002004/full/1650,/0/default.jpg}{p.~1960}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode's yearbooks}{nen-bode1813-sources}\hypertarget{nen-bode1813-sources}{}\zlabel{nen-bode1813-sources}
\begin{center}\textbf{Sources for the review of Bode's yearbooks}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~548--552. It first appeared under Berlin in \textit{Göttingische gelehrte Anzeigen}, no.~22, 6 February 1813, pp.~209--220.
\par\smallskip\noindent The collected text gives 2811 in the entry for Huth. The first printing and the 1815 yearbook’s contents give 1811. In the first printing, Bessel’s entry after Huth is numbered 3 again and the entry between 19 and 21 is numbered 29. The collected text gives 4 and 20, respectively.
\par\smallskip\noindent Johann Elert Bode calculated and edited both yearbooks. Their title pages give Berlin, 1811 for \textit{Astronomisches Jahrbuch für das Jahr 1814} and Berlin, 1812 for the volume for 1815. Both were available from the author and on commission from J.~E. Hitzig and were printed by C.~F.~E. Späthen. Bayerische Staatsbibliothek copies, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00005/full/1400,/0/default.jpg}{1814 title page} and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00005/full/1400,/0/default.jpg}{1815 title page}.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000211/full/1650,/0/default.jpg}{p.~209}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000212/full/1650,/0/default.jpg}{p.~210}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000213/full/1650,/0/default.jpg}{p.~211}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000214/full/1650,/0/default.jpg}{p.~212}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000215/full/1650,/0/default.jpg}{p.~213}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000216/full/1650,/0/default.jpg}{p.~214}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000217/full/1650,/0/default.jpg}{p.~215}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000218/full/1650,/0/default.jpg}{p.~216}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000219/full/1650,/0/default.jpg}{p.~217}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000220/full/1650,/0/default.jpg}{p.~218}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000221/full/1650,/0/default.jpg}{p.~219} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000222/full/1650,/0/default.jpg}{p.~220}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Burckhardt's lunar tables}{nen-burckhardt1813-sources}\hypertarget{nen-burckhardt1813-sources}{}\zlabel{nen-burckhardt1813-sources}
\begin{center}\textbf{Sources for the review of Burckhardt's lunar tables}\end{center}
\noindent This AI-translated review follows Carl Friedrich Gauss, \textit{Werke}, vol.~VI (Göttingen, 1874), pp.~553--554. It first appeared under Paris in \textit{Göttingische gelehrte Anzeigen}, no.~39, 8 March 1813, pp.~388--392.
\par\smallskip\noindent Johann Carl Burckhardt's \textit{Tables de la Lune} were published by the Bureau des Longitudes de France and printed by Madame Veuve Courcier (Paris, December 1812). \href{https://www.e-rara.ch/zut/content/titleinfo/21914185}{ETH-Bibliothek Zürich, Rar 15631}. See the \href{https://www.e-rara.ch/i3f/v20/21914186/full/1650,/0/default.jpg}{title page}, \href{https://www.e-rara.ch/i3f/v20/21914188/full/1650,/0/default.jpg}{opening of the introduction}, and \href{https://www.e-rara.ch/i3f/v20/21914190/full/1650,/0/default.jpg}{continuation of the comparison with Bürg}. The introduction gives 4182 without a double prime in the second comparison. Gauss's review gives \(4182^{\prime\prime}\). Burckhardt explains the sequence of corrections in the \href{https://www.e-rara.ch/i3f/v20/21914193/full/1650,/0/default.jpg}{instructions} and gives the syzygy formulas on \href{https://www.e-rara.ch/i3f/v20/21914281/full/1650,/0/default.jpg}{p.~87} and \href{https://www.e-rara.ch/i3f/v20/21914282/full/1650,/0/default.jpg}{p.~88}.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected text}. First printing, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000390/full/1650,/0/default.jpg}{p.~388}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000391/full/1650,/0/default.jpg}{p.~389}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000392/full/1650,/0/default.jpg}{p.~390}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000393/full/1650,/0/default.jpg}{p.~391} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000394/full/1650,/0/default.jpg}{p.~392}.
\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source and translation}{nen-connaissance1813-sources}\hypertarget{nen-connaissance1813-sources}{}\zlabel{nen-connaissance1813-sources}
\begin{center}\textbf{Source and translation}\end{center}
\hypertarget{connaissance1813-source-note}{}\label{connaissance1813-source-note}
\noindent AI-translated from the German text of Carl Friedrich Gauss's review of the \emph{Connaissance des tems} for 1813 and 1814, dated 3 June 1813. The translation follows \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, vol.\ VI}, Göttingen, 1874, pp.\ 554--555. The first printing in the \emph{Göttingische gelehrte Anzeigen}, issue 88, pp.\ 873--876, gives the Paris and Courcier imprint before the titles, specifies octavo for 1814 and has a comma after \emph{bemerkten}. The collected edition has issue 8 and a period after \emph{bemerkten}. Its wording, coefficient signs and radical notation are retained.

\noindent The Bureau des Longitudes published both yearbooks. The title pages in the Bayerische Staatsbibliothek copies give Paris, Courcier, July 1811 for \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00005/full/1450,/0/default.jpg}{1813}, and Paris, Madame Veuve Courcier, April 1812 for \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00005/full/1450,/0/default.jpg}{1814}. The 1813 volume includes Laplace's paper on combining a large number of observations (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00217/full/1450,/0/default.jpg}{p.\ 213}) and his paper on the long-period inequality of the Moon (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00227/full/1450,/0/default.jpg}{p.\ 223}). Laplace prints the lunar coefficient as $-13^{\prime\prime}{,}92$ (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00229/full/1450,/0/default.jpg}{p.\ 225}). Gauss's review gives $-13^{\prime\prime}96$. Lagrange's 1814 paper on the origin of comets begins on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00215/full/1450,/0/default.jpg}{p.\ 211}, distinguishes prograde and retrograde orbits on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00217/full/1450,/0/default.jpg}{p.\ 213}, and gives the illustrative distance and speeds on \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00219/full/1450,/0/default.jpg}{p.\ 215}.

\noindent First printing, digitized by the Göttingen State and University Library, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000877/full/1650,/0/default.jpg}{p.\ 873}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000878/full/1650,/0/default.jpg}{p.\ 874}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000879/full/1650,/0/default.jpg}{p.\ 875}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000880/full/1650,/0/default.jpg}{p.\ 876}.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Milan ephemerides}{nen-effemeridi1813-sources}\hypertarget{nen-effemeridi1813-sources}{}\zlabel{nen-effemeridi1813-sources}
\begin{center}\textbf{Sources for the review of the Milan ephemerides}\end{center}
\noindent AI-translated from Carl Friedrich Gauss's German review in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, vol.\ VI}, Göttingen, 1874, pp.\ 556--558. The review first appeared under Milan in the \emph{Göttingische gelehrte Anzeigen}, issue 95, 14 June 1813, pp.\ 945--952. In the collected edition the Piazzi epoch ends in a character that appears as a \emph{c}, and the 30-second comparison is for clear sunny days. The first printing gives 1810 and clear summer days. Both give 42 hours for the complement mentioned in the Pallas passage.

\par\smallskip\noindent The ephemerides for \href{https://books.google.it/books?id=GDlZAAAAcAAJ}{1812} and \href{https://books.google.it/books?id=4HCOwKAJ28kC}{1813} were calculated by Francesco Carlini and Carlo Brioschi. The scans linked here are from the Austrian National Library and the Biblioteca di Matematica G.~Castelnuovo of Sapienza Università di Roma, respectively. Brera's \href{https://www.beniculturali.inaf.it/opac/pst-iccd/circolo-moltiplicatore_13070}{catalogue of the Reichenbach repeating circle} records its supporting column and cites Barnaba Oriani's observations in the 1812 appendix.

\par\smallskip\noindent First printing, digitized by the Göttingen State and University Library, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000949/full/1650,/0/default.jpg}{p.\ 945}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000950/full/1650,/0/default.jpg}{p.\ 946}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000951/full/1650,/0/default.jpg}{p.\ 947}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000952/full/1650,/0/default.jpg}{p.\ 948}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000953/full/1650,/0/default.jpg}{p.\ 949}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000954/full/1650,/0/default.jpg}{p.\ 950}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000955/full/1650,/0/default.jpg}{p.\ 951} and \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000956/full/1650,/0/default.jpg}{p.\ 952}.

\par\smallskip\noindent Translation and typesetting produced by AI.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the report on Lindenau’s Mercury tables}{nen-lindenaumercury1813-sources}\hypertarget{nen-lindenaumercury1813-sources}{}\zlabel{nen-lindenaumercury1813-sources}
\begin{center}\Large\bfseries Sources for the report on Lindenau’s Mercury tables\end{center}

The translation follows Carl Friedrich Gauss’s German report in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~559--560. It first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~107, 5 July 1813, pp.~1065--1069. The Göttingen State and University Library holds the digitized journal.

In the collected text as transcribed here, the denominator of the fraction of the Sun’s mass is 849132. The journal printing on p.~1068 gives 349132. The report quotes the title of a forthcoming work. The printed title and the results in Bernhard von Lindenau’s \emph{Investigatio nova orbitae a Mercurio circa Solem descriptae} (Gotha, Libraria Beckeriana, 1813) differ in some particulars. On p.~30 Lindenau prints the factor $1{,}09643$ and the fraction $\frac{1}{349440}$, and p.~31 gives his own table of elements.

AI-translated from German.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001069/full/1650,/0/default.jpg}{1065}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001070/full/1650,/0/default.jpg}{1066}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001071/full/1650,/0/default.jpg}{1067}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001072/full/1650,/0/default.jpg}{1068}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001073/full/1650,/0/default.jpg}{1069}).

Lindenau’s book (\href{https://doi.org/10.3931/e-rara-72976}{ETH-Bibliothek Zürich, Rar 33093}, \href{https://www.e-rara.ch/i3f/v20/20184929/full/1650,/0/default.jpg}{title page}, \href{https://www.e-rara.ch/i3f/v20/20184958/full/1650,/0/default.jpg}{30}, \href{https://www.e-rara.ch/i3f/v20/20184959/full/1650,/0/default.jpg}{31}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the report on Bessel’s work on precession}{nen-besselprecession1814-sources}\hypertarget{nen-besselprecession1814-sources}{}\zlabel{nen-besselprecession1814-sources}
\begin{center}\Large\bfseries Sources for the report on Bessel’s work on precession\end{center}

The translation follows Carl Friedrich Gauss’s report in \emph{Werke}, vol.~VI (Göttingen, 1874), p.~561. It first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~19, 31 January 1814, pp.~188--189. The Göttingen State and University Library digitized the journal.

The coefficient in the second row of the collected table starts with a character shaped like a c. The first printing starts it with a zero and uses a decimal comma.

In the preface to \emph{Untersuchung der Größe und des Einflusses des Vorrückens der Nachtgleichen} (Berlin, Realschulbuchhandlung, 1815), Friedrich Wilhelm Bessel explains that he revised the prize memoir after a new edition of Piazzi’s catalogue appeared. Page~25 distinguishes the 4585 comparisons with the older catalogue from the 4707 with the newer one. Page~26 gives the revised results.

AI-translated from German.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000190/full/1650,/0/default.jpg}{188}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000191/full/1650,/0/default.jpg}{189}).

Bessel’s prize memoir (\href{https://www.digitale-sammlungen.de/de/view/bsb10049066?page=3}{Bayerische Staatsbibliothek, 4 Astr.p. 43 m}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00003/full/1700,/0/default.jpg}{title page}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00005/full/1700,/0/default.jpg}{preface}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00027/full/1700,/0/default.jpg}{25}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00028/full/1700,/0/default.jpg}{26}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Philosophical Transactions}{nen-philosophical1813-sources}\hypertarget{nen-philosophical1813-sources}{}\zlabel{nen-philosophical1813-sources}
\begin{center}\Large\bfseries Sources for the review of the Philosophical Transactions\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~561--563. The collected review corresponds to the portion of \emph{Göttingische gelehrte Anzeigen}, no.~27, 14 February 1814, pp.~269--272, beginning with Pond’s solstice observations. The title pages of the volume Gauss reviews give \emph{Year} where the collected review has \emph{Jear}.

John Pond’s first printed catalogue lists 44 stars (pp.~75--76). His later printed catalogue lists 84 (pp.~280--303). The first two solstice papers appear on pp.~27--30 and 123--125. The third, on p.~304, gives the 1813 summer result and records a correction to the summer 1812 result.

The denominator in the wire’s load is indistinct in the principal scan of the collected edition. A second copy gives $3$; the translated value is therefore $1\frac{1}{3}$ grains. The Göttingen first printing (p.~271) and William Hyde Wollaston’s paper (p.~117) give $1\frac{1}{3}$ grains. Wollaston’s papers also give $\frac{1}{4000}$ and $\frac{1}{5000}$ of an inch for the wires suited to astronomical instruments (p.~115) and $\frac{1}{25}$ of an inch for the distance of the hole from the centre (p.~119).

Henry Kater’s comparison of Cassegrainian and Gregorian telescopes was communicated by Sir Joseph Banks (pp.~206--212). The University of Toronto copy contains both parts of the 1813 \emph{Philosophical Transactions}, printed in London by W. Bulmer and Co. and sold by G. and W. Nicol.

AI-translated from German.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000271/full/1650,/0/default.jpg}{269}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000272/full/1650,/0/default.jpg}{270}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000273/full/1650,/0/default.jpg}{271}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000274/full/1650,/0/default.jpg}{272}).

\href{https://archive.org/details/philosophicaltra103royauoft}{Volume 103}.
Pond (\href{https://doi.org/10.1098/rstl.1813.0006}{Summer 1812}, \href{https://doi.org/10.1098/rstl.1813.0020}{Winter 1812}, \href{https://upload.wikimedia.org/wikipedia/commons/e/ed/Philosophical_transactions._v._1-177%2C_1665-66-1886_%28IA_philosophicaltra103royauoft%29.pdf#page=364}{Summer 1813}, \href{https://doi.org/10.1098/rstl.1813.0011}{First catalogue}, \href{https://doi.org/10.1098/rstl.1813.0035}{Second catalogue}).
Wollaston (\href{https://doi.org/10.1098/rstl.1813.0018}{Fine wires}, \href{https://doi.org/10.1098/rstl.1813.0019}{Single-lens micrometer}).
Kater (\href{https://doi.org/10.1098/rstl.1813.0028}{Telescope comparison}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s 1816 yearbook}{nen-bode1816-sources}\hypertarget{nen-bode1816-sources}{}\zlabel{nen-bode1816-sources}
\begin{center}\Large\bfseries Sources for the review of Bode’s 1816 yearbook\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~563--566. The first printing appeared in \emph{Göttingische gelehrte Anzeigen}, no.~40, 10 March 1814, pp.~393--400. It gives the Berlin imprint and names J.\,E. Hitzig, details omitted from the collected review.

Johann Elert Bode calculated and edited the \emph{Astronomisches Jahrbuch für das Jahr 1816} with the approval of the Royal Academy of Sciences. It was printed in Berlin in 1813 by C.\,F.\,E. Späth, issued by Bode and sold on commission by J.\,E. Hitzig. The Heidelberg Astronomical Calculation Institute catalogue records 268 pages and one engraved plate. The digitized title and projection paper are from the Bayerische Staatsbibliothek copy.

Bode’s paper on the projection (pp.~222--226) describes the use of the tangents of two fifths of the angles measured from the pole and labels that proportion in the table on p.~224. The translation follows the fraction $\frac{2}{5}$ in the collected text.

AI-translated from German.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000395/full/1650,/0/default.jpg}{393}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000396/full/1650,/0/default.jpg}{394}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000397/full/1650,/0/default.jpg}{395}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000398/full/1650,/0/default.jpg}{396}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000399/full/1650,/0/default.jpg}{397}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000400/full/1650,/0/default.jpg}{398}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000401/full/1650,/0/default.jpg}{399}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000402/full/1650,/0/default.jpg}{400}).

\href{https://wwwadd.zah.uni-heidelberg.de/publikationen/baj/baj1816/baj1816.htm}{Yearbook catalogue}, \href{https://www.digitale-sammlungen.de/view/bsb10538345?page=5}{Title page}, \href{https://www.digitale-sammlungen.de/view/bsb10538345?page=231}{Projection}, \href{https://www.digitale-sammlungen.de/view/bsb10538345?page=232}{Table}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Milan ephemerides for 1814}{nen-carlini1814-sources}\hypertarget{nen-carlini1814-sources}{}\zlabel{nen-carlini1814-sources}
\begin{center}\Large\bfseries Sources for the review of the Milan ephemerides for 1814\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~566--567. The first printing appeared in \emph{Göttingische gelehrte Anzeigen}, no.~48, 24 March 1814, pp.~475--478. The collected review adds the bracketed page reference to the previous year’s review.

The title page of the copy held by the Austrian National Library names Francesco Carlini as the calculator of the 1814 ephemerides and gives Milan, Stamperia Reale, 1813. The contents credit Carlo Brioschi with the mean star positions reduced to the epoch of 1810. The copy was digitized by Google and is available through Mario Carpino’s digital bibliography at the INAF Brera Observatory.

Barnaba Oriani discusses the apparent nucleus in the appendix (p.~6), and Giuseppe Piazzi’s letter of 4 July 1812 is on p.~70. G.\,Angelo Cesaris’s meteorological tables for 1810--1812 begin on pp.~105, 117 and 129. The July 1811 table on p.~123 gives its highest thermometer reading as $+25{,}4$. The translation retains the review’s form $25^{\circ}\,4$.

AI-translated from German.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000477/full/1650,/0/default.jpg}{475}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000478/full/1650,/0/default.jpg}{476}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000479/full/1650,/0/default.jpg}{477}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000480/full/1650,/0/default.jpg}{478}).

\href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=6}{Yearbook title}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=12}{Contents}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=139}{Oriani on the nucleus}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=256}{Cesaris’s July table}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000949/full/1650,/0/default.jpg}{Earlier review}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources and verse translations for the Mollweide review}{nen-mollweide1814-vi-sources}\hypertarget{nen-mollweide1814-vi-sources}{}\zlabel{nen-mollweide1814-vi-sources}
\begin{center}\Large\bfseries Sources and verse translations for the Mollweide review\end{center}

This AI translation follows the review by Carl Friedrich Gauss in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~567--569. The first printing appeared in \emph{Göttingische gelehrte Anzeigen}, no.~71, 2 May 1814, pp.~705--710. The collected review in Volume VI ends after the first essay and refers to Volume IV (1873), pp.~361--362, for the other essays and the letters. The forms Fomahand and Fohamond follow the collected text.

Karl Brandan Mollweide’s \emph{Commentationes mathematico-philologicae tres} was published in Leipzig by Carl Cnobloch in 1813. The copy linked below is held by ETH-Bibliothek Zürich (Rar~21664). Its first essay quotes the passage from \emph{Georgics} IV on p.~4 and discusses alternative readings, including Samuel Horsley’s, on pp.~28--30.

\noindent\textbf{The title cited in the review.} Three mathematical and philological essays explaining two difficult passages, one in Virgil and the other in Plato, and examining two rules of measurement given by Columella. The author of these essays, Karl Brandan Mollweide, professor of astronomy at the University of Leipzig, has added a letter to the distinguished J.~G. Schneider on the geometrical excerpts of Epaphroditus and Vitruvius Rufus.

\noindent\textbf{Virgil, \emph{Georgics} IV.231--235.}
\begin{quote}\small Twice they gather a heavy yield. There are two harvest times,\\
as soon as Taygete the Pleiad shows her lovely face to the earth\\
and with her foot thrusts back the waters of Ocean she spurns,\\
or when, fleeing the star of the watery Fish,\\
she descends, sadder, from the sky into the winter waves.\end{quote}

\noindent\textbf{Virgil, \emph{Georgics} I.215--218.}
\begin{quote}\small Spring is the time to sow beans. Then the loose furrows\\
receive you too, lucerne, and the yearly care for millet begins,\\
when the shining Bull opens the year with his gilded horns\\
and the Dog sets, \emph{yielding} to the opposing star.\end{quote}

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000709/full/1650,/0/default.jpg}{705}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000710/full/1650,/0/default.jpg}{706}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000711/full/1650,/0/default.jpg}{707}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000712/full/1650,/0/default.jpg}{708}).

\href{https://www.e-rara.ch/zut/content/titleinfo/15849974}{Book catalogue}, \href{https://www.e-rara.ch/i3f/v20/15849980/full/1400,/0/default.jpg}{Title page}, \href{https://www.e-rara.ch/i3f/v20/15849989/full/1400,/0/default.jpg}{Virgil in Mollweide, p.~4}. Mollweide’s conclusions and alternative readings, pp.~\href{https://www.e-rara.ch/i3f/v20/15850013/full/1400,/0/default.jpg}{28}, \href{https://www.e-rara.ch/i3f/v20/15850014/full/1400,/0/default.jpg}{29}, \href{https://www.e-rara.ch/i3f/v20/15850015/full/1400,/0/default.jpg}{30}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Zach on mountain attraction}{nen-zachmontagnes-sources}\hypertarget{nen-zachmontagnes-sources}{}\zlabel{nen-zachmontagnes-sources}
\begin{center}\Large\bfseries Sources for the review of Zach on mountain attraction\end{center}

This AI translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~569--574. The first printing appeared in \emph{Göttingische gelehrte Anzeigen}, no.~210, 31 December 1814, pp.~2089--2100. The tables follow the collected edition’s decimal points and spacing. The form Minet in the density comparison likewise follows the collected edition.

The title page of Franz Xaver von Zach’s book gives Avignon, Seguin the elder, printer and bookseller, 1814. The copy linked below bears the stamp of the Royal Academy of Sciences of Turin and is digitized by the Biblioteca Europea di Informazione e Cultura. Zach describes the hermitage at Notre-Dame des Anges on pp.~343--344 and identifies the three additional sites on p.~399. He discusses the size of the deflection on pp.~356 and 424 and the limits of the longitude observations on pp.~424 and 426--427. The units in the review, including the historical Meile and toise, are retained.

\noindent\textbf{The title cited in the review.} The attraction of mountains and its effects on the plumb lines or levels of astronomical instruments, established and determined by astronomical and geodetic observations made in 1810 at the hermitage of Notre-Dame des Anges on Mount Mimet and at the lighthouse on the island of Planier near Marseille, followed by a geometrical description of the city of Marseille and its territory. By Baron de Zach.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002099/full/1650,/0/default.jpg}{2089}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002100/full/1650,/0/default.jpg}{2090}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002101/full/1650,/0/default.jpg}{2091}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002102/full/1650,/0/default.jpg}{2092}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002103/full/1650,/0/default.jpg}{2093}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002104/full/1650,/0/default.jpg}{2094}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002105/full/1650,/0/default.jpg}{2095}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002106/full/1650,/0/default.jpg}{2096}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002107/full/1650,/0/default.jpg}{2097}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002108/full/1650,/0/default.jpg}{2098}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002109/full/1650,/0/default.jpg}{2099}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002110/full/1650,/0/default.jpg}{2100}).

\href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_pid=IE6956522}{1814 book}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6956565}{Title page}. Selected book pages (\href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958558}{343}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958565}{344}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958645}{356}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958890}{399}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6959045}{424}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6959057}{426}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6959064}{427}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Milan ephemerides for 1815}{nen-carlini1815-sources}\hypertarget{nen-carlini1815-sources}{}\zlabel{nen-carlini1815-sources}
\begin{center}\Large\bfseries Sources for the review of the Milan ephemerides for 1815\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~574--576. The first printing appeared in \emph{Göttingische gelehrte Anzeigen}, no.~10, 19 January 1815, pp.~89--93.

The title page of Francesco Carlini’s \emph{Effemeridi astronomiche di Milano per l’anno 1815} gives Milan, R.\,C. Stamperia di Governo, 1814. The copy from the Harvard Science Center Library, Sci 295.10, was digitized by Google and is available through Mario Carpino’s digital bibliography at the INAF Brera Observatory.

Barnaba Oriani’s paper on the latitude of Brera begins on p.~3 of the appendix. On p.~31 Oriani gives $45\quad28\quad0{,}713$ for the latitude of the tower. Gauss’s review has 49 in the corresponding latitude entry in both the first printing and the collected edition. The tables in the translation follow the collected edition, which also has the form 3c where the first printing has 30. Oriani’s paper on the 1813 opposition of Mars begins on p.~44.

AI-translated from German.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000091/full/1650,/0/default.jpg}{89}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000092/full/1650,/0/default.jpg}{90}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000093/full/1650,/0/default.jpg}{91}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000094/full/1650,/0/default.jpg}{92}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000095/full/1650,/0/default.jpg}{93}).

\href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=8}{Yearbook title}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=144}{Appendix title}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=146}{Latitude of Brera}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=174}{Polaris and the latitude}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=187}{Opposition of Mars}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=255}{December 1813 weather table}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s Astronomical Yearbook for 1817}{nen-bode1817-sources}\hypertarget{nen-bode1817-sources}{}\zlabel{nen-bode1817-sources}
\begin{center}\Large\bfseries Sources for the review of Bode’s Astronomical Yearbook for 1817\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~576--581. The first printing appeared in \emph{Göttingische gelehrte Anzeigen}, no.~28, 18 February 1815, pp.~265--277. It includes the assessment of Kramp’s method.

J. E. Bode calculated and edited the \emph{Astronomisches Jahrbuch für das Jahr 1817}, published in Berlin in 1814 by the author and distributed on commission by J. E. Hitzig. The title page gives C. F. E. Späthen as printer. The Bavarian State Library copy is digitized by the Munich Digitization Center. Littrow’s contributions begin on p.~123. Reche’s letter to Natorp is excerpted on p.~254.

Christian Kramp’s third memoir on astronomical problems appeared on 1 July 1814 in \emph{Annales de mathématiques pures et appliquées}, vol.~5, pp.~1--28. The omission of terms is discussed on p.~13 and the numerical comparison appears on p.~27. Kramp lists 14, 19 and 22 November in that comparison. Gauss’s review gives 14, 19 and 25 November.

AI-translated from German.

First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000269/full/1650,/0/default.jpg}{265}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000270/full/1650,/0/default.jpg}{266}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000271/full/1650,/0/default.jpg}{267}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000272/full/1650,/0/default.jpg}{268}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000273/full/1650,/0/default.jpg}{269}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000274/full/1650,/0/default.jpg}{270}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000275/full/1650,/0/default.jpg}{271}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000276/full/1650,/0/default.jpg}{272}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000277/full/1650,/0/default.jpg}{273}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000278/full/1650,/0/default.jpg}{274}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000279/full/1650,/0/default.jpg}{275}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000280/full/1650,/0/default.jpg}{276}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000281/full/1650,/0/default.jpg}{277}).

\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00005/full/1250,/0/default.jpg}{Yearbook title}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00131/full/1380,/0/default.jpg}{Littrow}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00168/full/1380,/0/default.jpg}{Pfaff}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00184/full/1380,/0/default.jpg}{Olbers on the comet}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00226/full/1380,/0/default.jpg}{Bode on telescopes}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00262/full/1380,/0/default.jpg}{Reche’s letter}, \href{https://www.numdam.org/item/AMPA_1814-1815__5__1_0/}{Kramp’s memoir}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Connaissance des tems for 1816}{nen-connaissance1816-sources}\hypertarget{nen-connaissance1816-sources}{}\zlabel{nen-connaissance1816-sources}
\begin{center}\Large\bfseries Sources for the review of Connaissance des tems for 1816\end{center}

The English translation follows Carl Friedrich Gauss's review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~581--586. The review first appeared in the \emph{Göttingische gelehrte Anzeigen}, no.~40, 11 March 1815, pp.~385--396. The volume of \emph{Connaissance des tems} for 1816 was published by the Bureau des longitudes and issued by the widow Courcier in Paris in November 1813, as stated in the review. Gauss cites pp.~216--217 for Laplace's article on comets. He also refers to Lagrange's hypothesis in the volume for 1814.

The denominator of the Venus-mass fraction is indistinct in the principal scan of the collected edition. A second copy resolves it as $9$; the translation therefore gives $\frac{1}{9}$.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000389/full/1650,/0/default.jpg}{385}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000390/full/1650,/0/default.jpg}{386}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000391/full/1650,/0/default.jpg}{387}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000392/full/1650,/0/default.jpg}{388}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000393/full/1650,/0/default.jpg}{389}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000394/full/1650,/0/default.jpg}{390}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000395/full/1650,/0/default.jpg}{391}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000396/full/1650,/0/default.jpg}{392}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000397/full/1650,/0/default.jpg}{393}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000398/full/1650,/0/default.jpg}{394}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000399/full/1650,/0/default.jpg}{395}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000400/full/1650,/0/default.jpg}{396}).

\href{https://cdt.imcce.fr/items/show/165}{Yearbook for 1816, catalogue}, \href{https://cdt.imcce.fr/items/show/163}{yearbook for 1814, catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Soldner and Stefenelli}{nen-soldner1815-sources}\hypertarget{nen-soldner1815-sources}{}\zlabel{nen-soldner1815-sources}
\begin{center}\Large\bfseries Sources for the review of Soldner and Stefenelli\end{center}

The English translation follows Carl Friedrich Gauss's review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~587--590. The first printing appeared in the \emph{Göttingische gelehrte Anzeigen}, no.~46, 23 March 1815, pp.~449--456. The collected edition prints \emph{Stnndenwinkel} and \emph{Reichenbach'schn} where the first printing has the usual forms.

The academy printing of J. Soldner's \emph{Neue Methode beobachtete Azimuthe zu reduciren} appears in the \emph{Denkschriften der Königlichen Akademie der Wissenschaften zu München für das Jahr 1813} (Munich, 1814), pp.~365--378. The cited formulas appear on pp.~373 and 376 of the academy printing. The copy digitized by the Natural History Museum Library, London, is available at the Internet Archive. The separately printed version is the one described by Gauss. The catalogue entry for the other pamphlet, \emph{Beyträge zur Berechnung beobachteter Azimuthe}, gives the author as Anton von Steffenelli. Gauss's text spells the name Stefenelli.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000453/full/1650,/0/default.jpg}{449}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000454/full/1650,/0/default.jpg}{450}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000455/full/1650,/0/default.jpg}{451}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000456/full/1650,/0/default.jpg}{452}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000457/full/1650,/0/default.jpg}{453}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000458/full/1650,/0/default.jpg}{454}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000459/full/1650,/0/default.jpg}{455}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000460/full/1650,/0/default.jpg}{456}).

\href{https://archive.org/details/denkschriftender04munc/page/n8/mode/1up}{Academy volume title},
\href{https://archive.org/download/denkschriftender04munc/page/365.jpg}{Soldner's memoir},
\href{https://archive.org/download/denkschriftender04munc/page/373.jpg}{p.~373},
\href{https://archive.org/download/denkschriftender04munc/page/376.jpg}{p.~376}.
\href{https://books.google.com/books?id=z2Y_AAAAcAAJ}{Catalogue for Steffenelli's pamphlet}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Piazzi’s star catalogue}{nen-piazzi1815-sources}\hypertarget{nen-piazzi1815-sources}{}\zlabel{nen-piazzi1815-sources}
\begin{center}\Large\bfseries Sources for the review of Piazzi’s star catalogue\end{center}

The English translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~590--591. It first appeared in the \emph{Göttingische gelehrte Anzeigen}, no.~91, 10 June 1815, pp.~903--904.

Giuseppe Piazzi’s catalogue appeared in Palermo in 1814 at the Royal Military Press. The ETH Library copy, Rar~16115, is available through e-rara. The preface prints a plus-minus sign in the right-ascension precession formula, where Gauss’s review prints a plus. The appendix gives Joseph Pilati’s reductions of Bradley’s observations for 1756. The translation retains the review’s citation and figures.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000909/full/1650,/0/default.jpg}{First printing, p.~903}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000910/full/1650,/0/default.jpg}{p.~904}. \href{https://doi.org/10.3931/e-rara-49143}{Piazzi’s catalogue}. \href{https://www.e-rara.ch/zut/content/zoom/13476308}{Precession in the preface}. \href{https://www.e-rara.ch/zut/content/zoom/13476311}{Catalogue comparisons}. \href{https://www.e-rara.ch/zut/content/zoom/13476490}{Pilati’s appendix}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000190/full/1650,/0/default.jpg}{Gauss’s notice of Bessel}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Müller’s guide to solar eclipses}{nen-mueller1816-sources}\hypertarget{nen-mueller1816-sources}{}\zlabel{nen-mueller1816-sources}
\begin{center}\Large\bfseries Sources for the review of Müller’s guide to solar eclipses\end{center}

The English translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), p.~591. It first appeared in the \emph{Göttingische gelehrte Anzeigen}, no.~20, 3 February 1816, p.~200. The collected edition reads \emph{merkwürdiegen}. The translation renders its sense as “remarkable.”

Johann Wolfgang Müller’s guide was issued in Sulzbach by J.~E. Seidel in 1816. The Bavarian State Library holds the digitized copy, Astr.p.~94~r. The final comparison on p.~128 gives the eclipse magnitude in the historical units \emph{Zoll} and \emph{Minuten}, rendered here as digits and minutes.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000202/full/1650,/0/default.jpg}{First printing}. \href{https://mdz-nbn-resolving.de/urn:nbn:de:bvb:12-bsb10060601-5}{Müller’s book}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10060601_00130/full/1500,/0/default.jpg}{Comparison on p.~128}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10060601_00131/full/1500,/0/default.jpg}{Copperplate}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Milan ephemerides for 1816}{nen-carlini1816-sources}\hypertarget{nen-carlini1816-sources}{}\zlabel{nen-carlini1816-sources}
\begin{center}\Large\bfseries Sources for the review of the Milan ephemerides for 1816\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~592--593. The collected edition has the page reference \emph{457..46c}, with an open, c-shaped final glyph. The first printing appeared in \emph{Göttingische gelehrte Anzeigen}, no.~47, 23 March 1816, pp.~457--460.

In the passage on the spirit level, the first printing (p.~459) gives $1\frac{2}{3}$ lines. The principal scan of the collected edition has an indistinct denominator. A second copy gives $3$; the translation therefore gives $1\frac{2}{3}$ lines. The decimal point in Vesta’s eccentricity and the unclosed parenthesis in the orbital inclination entry also follow the collected edition. The historical units are retained. Cesaris gives the rainfall in Paris inches and lines (appendix p.~88). The forms \emph{nordliche}, \emph{Erfahrnngen}, \emph{Mitagsfernrohr} and \emph{häufigern} in the collected text are rendered according to their meanings.

The title page of Francesco Carlini’s \emph{Effemeridi astronomiche di Milano per l’anno bisestile 1816} gives Milan, Cesarea Regia Stamperia, 1815. The copy digitized by Google and available through the INAF Brera Observatory bears a stamp of the Royal University of Rome. Its contents list the three supplements to the calendar, followed by the appendix. Oriani’s first paper describes a repeating circle three feet in diameter. His summary of the solstice observations is on p.~85 of the appendix.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000459/full/1650,/0/default.jpg}{457}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000460/full/1650,/0/default.jpg}{458}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000461/full/1650,/0/default.jpg}{459}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000462/full/1650,/0/default.jpg}{460}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=2}{Yearbook title page}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=8}{Contents}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=120}{Oriani on refraction}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=130}{Cesaris on the movement of buildings}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=150}{Carlini’s Vesta table}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=202}{Oriani’s solstice results}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=205}{Cesaris on rainfall}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Harding’s celestial charts}{nen-harding1817-sources}\hypertarget{nen-harding1817-sources}{}\zlabel{nen-harding1817-sources}
\begin{center}\Large\bfseries Sources for the review of Harding’s celestial charts\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~593--595. It first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~5, 9 January 1817, pp.~41--45. The review refers back to the notice in no.~158 of the same journal for 1812.

The collected edition has \emph{Athas} where the first printing reads \emph{Atlas}. It has a comma after \emph{ist} where the first printing has a full stop. Both readings of the collected edition are retained in the translation. The \emph{3oth} degree reproduces the round, o-shaped glyph of the collected edition’s \emph{3osten}. The historical description of the projection follows the review.

Gauss’s review anticipates 28 sheets. The title page of Karl Ludwig Harding’s \emph{Atlas novus coelestis} (Göttingen, 1822) specifies 27 sheets. The review describes the maps in words.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000043/full/1650,/0/default.jpg}{41}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000044/full/1650,/0/default.jpg}{42}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000045/full/1650,/0/default.jpg}{43}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000046/full/1650,/0/default.jpg}{44}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000047/full/1650,/0/default.jpg}{45}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001613/full/1650,/0/default.jpg}{Notice from 1812}. \href{https://www.davidrumsey.com/luna/servlet/detail/RUMSEY~8~1~372238~90138977:Title--Atlas-novus-coelestis-XXVII-}{Title page of the 1822 atlas}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Connaissance des tems for 1818}{nen-connaissance1818-sources}\hypertarget{nen-connaissance1818-sources}{}\zlabel{nen-connaissance1818-sources}
\begin{center}\Large\bfseries Sources for the review of Connaissance des tems for 1818\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~595--597. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~54, 5 April 1817, pp.~531--536. It identifies the astronomical yearbook as the volume for 1818, issued in Paris by the widow Courcier in 1815.

In the probable-error fraction for Bouvard’s determination of the mass of Jupiter, the first printing (p.~535) reads 723 in the denominator. The principal scan of the collected edition gives $72$ followed by an indistinct mark. A second copy resolves the final digit as $3$; the translated denominator is therefore $723$. The other fractions and the decimal points follow the collected edition. The French quotation retains the collected edition’s spelling and emphasis. The spelling \emph{Connoissance} in the discussion of Regiomontanus’s problem also follows the collected edition.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000541/full/1650,/0/default.jpg}{531}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000542/full/1650,/0/default.jpg}{532}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000543/full/1650,/0/default.jpg}{533}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000544/full/1650,/0/default.jpg}{534}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000545/full/1650,/0/default.jpg}{535}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000546/full/1650,/0/default.jpg}{536}. \href{https://cdt.imcce.fr/items/show/167}{Yearbook for 1818, catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Schumacher on the latitude of Mannheim}{nen-schumacher1817-sources}\hypertarget{nen-schumacher1817-sources}{}\zlabel{nen-schumacher1817-sources}
\begin{center}\Large\bfseries Sources for the review of Schumacher on the latitude of Mannheim\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~597--599. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~76, 12 May 1817, pp.~753--756. The Bibliothèque nationale de France records Schumacher’s treatise as a quarto of 56 pages printed in Copenhagen by J.~F. Schulz in 1816.

In the third correction formula, the first printing (p.~754) has $\frac{1}{23}$ and the collected edition has $\frac{1}{28}$. The first printing places the nine table entries in a single group (p.~755). The translation follows the collected edition’s two groups and retains the space in the \emph{8 3} entry for $\chi$ Ursa Major. The first printing ends the sentence before \emph{Uebrigens} with a full stop (p.~756). The collected edition leaves a gap there.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000765/full/1650,/0/default.jpg}{753}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000766/full/1650,/0/default.jpg}{754}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000767/full/1650,/0/default.jpg}{755}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000768/full/1650,/0/default.jpg}{756}. \href{https://catalogue.bnf.fr/ark:/12148/cb31334340p}{Schumacher’s treatise, BnF catalogue}. \href{https://katalog.slub-dresden.de/en/id/0-1132488389}{SLUB catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Roman parallax tables}{nen-tavole1817-sources}\hypertarget{nen-tavole1817-sources}{}\zlabel{nen-tavole1817-sources}
\begin{center}\Large\bfseries Sources for the review of the Roman parallax tables\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~599--601. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~108, 7 July 1817, pp.~1073--1077. The Sapienza catalogue records the Roman astronomers’ tables as published by De Romanis in 1816.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001085/full/1650,/0/default.jpg}{1073}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001086/full/1650,/0/default.jpg}{1074}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001087/full/1650,/0/default.jpg}{1075}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001088/full/1650,/0/default.jpg}{1076}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001089/full/1650,/0/default.jpg}{1077}. \href{https://sapienzadigitallibrary.uniroma1.it/DigitalResource/itrousr-DigitalResource_RMSIC_00024432}{The tables, Sapienza catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the 1817 Milan ephemerides}{nen-carlini1817-sources}\hypertarget{nen-carlini1817-sources}{}\zlabel{nen-carlini1817-sources}
\begin{center}\Large\bfseries Sources for the review of the 1817 Milan ephemerides\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~601--603. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~144, 8 September 1817, pp.~1433--1438. The volume reviewed is the 1817 Milan ephemeris calculated by Francesco Carlini and Enrico Brambilla and printed in Milan in 1816.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001447/full/1650,/0/default.jpg}{1433}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001448/full/1650,/0/default.jpg}{1434}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001449/full/1650,/0/default.jpg}{1435}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001450/full/1650,/0/default.jpg}{1436}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001451/full/1650,/0/default.jpg}{1437}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001452/full/1650,/0/default.jpg}{1438}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/}{Brera’s digital bibliography of the Milan ephemerides}. \href{https://www.beniculturali.inaf.it/opac/pst-iccd/circolo-moltiplicatore_13070}{INAF catalogue of Oriani’s instrument}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Delambre’s tables}{nen-delambre1818-sources}\hypertarget{nen-delambre1818-sources}{}\zlabel{nen-delambre1818-sources}
\begin{center}\Large\bfseries Sources for the review of Delambre’s tables\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~603--604. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~45, 19 March 1818, pp.~441--443. The Bibliothèque nationale de France records Delambre’s tables as a quarto printed in Paris by the widow Courcier in 1817.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000447/full/1650,/0/default.jpg}{441}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000448/full/1650,/0/default.jpg}{442}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000449/full/1650,/0/default.jpg}{443}. \href{https://catalogue.bnf.fr/ark:/12148/cb30313540f}{Delambre’s tables, BnF catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Nova Acta Upsaliensis}{nen-upsala1818-sources}\hypertarget{nen-upsala1818-sources}{}\zlabel{nen-upsala1818-sources}
\begin{center}\Large\bfseries Sources for the review of Nova Acta Upsaliensis\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~604--605. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~70, 2 May 1818, pp.~692--694. The reviewed volume is \emph{Nova Acta regiae societatis scientiarum Upsaliensis}, vol.~VII (Upsala, 1815).

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000700/full/1650,/0/default.jpg}{692}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000701/full/1650,/0/default.jpg}{693}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000702/full/1650,/0/default.jpg}{694}. \href{https://play.google.com/store/books/details/Nova_acta_regiae_societatis_scientiarum_upsaliensi?id=QakWAAAAQAAJ}{The reviewed volume}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s astronomical yearbook for 1820}{nen-bode1820-sources}\hypertarget{nen-bode1820-sources}{}\zlabel{nen-bode1820-sources}
\begin{center}\Large\bfseries Sources for the review of Bode’s astronomical yearbook for 1820\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~605--608. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, nos.~81 and 82, 21 May 1818, pp.~801--810. Johann Elert Bode’s yearbook for 1820 was published in Berlin in 1817 by the author, on commission with Ferdinand Dümmler.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000809/full/1650,/0/default.jpg}{801}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000810/full/1650,/0/default.jpg}{802}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000811/full/1650,/0/default.jpg}{803}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000812/full/1650,/0/default.jpg}{804}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000813/full/1650,/0/default.jpg}{805}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000814/full/1650,/0/default.jpg}{806}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000815/full/1650,/0/default.jpg}{807}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000816/full/1650,/0/default.jpg}{808}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000817/full/1650,/0/default.jpg}{809}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000818/full/1650,/0/default.jpg}{810}. \href{https://www.digitale-sammlungen.de/view/bsb10538349?page=1}{Bode’s yearbook, Bavarian State Library}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Connaissance des tems for 1820}{nen-connaissance1820-sources}\hypertarget{nen-connaissance1820-sources}{}\zlabel{nen-connaissance1820-sources}
\begin{center}\Large\bfseries Sources for the review of Connaissance des tems for 1820\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~609--611. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, nos.~40 and 41, 11 March 1819, pp.~402--408. Gauss identifies the volume reviewed as the yearbook for 1820, issued in Paris by the widow Courcier in 1818.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000404/full/1650,/0/default.jpg}{402}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000405/full/1650,/0/default.jpg}{403}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000406/full/1650,/0/default.jpg}{404}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000407/full/1650,/0/default.jpg}{405}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000408/full/1650,/0/default.jpg}{406}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000409/full/1650,/0/default.jpg}{407}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000410/full/1650,/0/default.jpg}{408}. \href{https://cdt.imcce.fr/items/show/169}{Yearbook for 1820, IMCCE catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s astronomical yearbook for 1821}{nen-bode1821-sources}\hypertarget{nen-bode1821-sources}{}\zlabel{nen-bode1821-sources}
\begin{center}\Large\bfseries Sources for the review of Bode’s astronomical yearbook for 1821\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~611--614. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~80, 20 May 1819, pp.~793--800. Johann Elert Bode’s yearbook for 1821 was published in Berlin in 1818 by the author, on commission with Ferdinand Dümmler.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000797/full/1650,/0/default.jpg}{793}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000798/full/1650,/0/default.jpg}{794}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000799/full/1650,/0/default.jpg}{795}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000800/full/1650,/0/default.jpg}{796}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000801/full/1650,/0/default.jpg}{797}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000802/full/1650,/0/default.jpg}{798}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000803/full/1650,/0/default.jpg}{799}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000804/full/1650,/0/default.jpg}{800}. \href{https://www.digitale-sammlungen.de/view/bsb10538350?page=3}{Bode’s yearbook, Bavarian State Library}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Connaissance des tems for 1821}{nen-connaissance1821-sources}\hypertarget{nen-connaissance1821-sources}{}\zlabel{nen-connaissance1821-sources}
\begin{center}\Large\bfseries Sources for the review of Connaissance des tems for 1821\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~615--617. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~191, 29 November 1819, pp.~1905--1910. The collected edition gives Paris 1818 in the imprint of the yearbook for 1821. The first printing gives Paris 1819.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001919/full/1650,/0/default.jpg}{1905}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001920/full/1650,/0/default.jpg}{1906}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001921/full/1650,/0/default.jpg}{1907}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001922/full/1650,/0/default.jpg}{1908}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001923/full/1650,/0/default.jpg}{1909}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001924/full/1650,/0/default.jpg}{1910}. \href{https://cdt.imcce.fr/items/show/170}{Yearbook for 1821, IMCCE catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Piazzi’s Lezioni elementari di astronomia}{nen-piazzi1820-sources}\hypertarget{nen-piazzi1820-sources}{}\zlabel{nen-piazzi1820-sources}
\begin{center}\Large\bfseries Sources for the review of Piazzi’s Lezioni elementari di astronomia\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~617--618. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~4, 6 January 1820, pp.~33--37. Giuseppe Piazzi’s \emph{Lezioni elementari di astronomia} appeared in two volumes in Palermo in 1817, printed by the Stamperia Reale.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000035/full/1650,/0/default.jpg}{33}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000036/full/1650,/0/default.jpg}{34}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000037/full/1650,/0/default.jpg}{35}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000038/full/1650,/0/default.jpg}{36}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000039/full/1650,/0/default.jpg}{37}. \href{https://doi.org/10.3931/e-rara-49276}{Piazzi’s two volumes, ETH Library}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Hallaschka’s Elementa eclipsium}{nen-hallaschka1820-sources}\hypertarget{nen-hallaschka1820-sources}{}\zlabel{nen-hallaschka1820-sources}
\begin{center}\Large\bfseries Sources for the review of Hallaschka’s Elementa eclipsium\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), p.~619. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~17, 29 January 1820, pp.~167--168. Cassian Hallaschka’s \emph{Elementa eclipsium} was printed by Theophil Haase in Prague in 1816.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000161/full/1650,/0/default.jpg}{167}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000162/full/1650,/0/default.jpg}{168}. \href{https://www.e-rara.ch/zut/content/titleinfo/5216006}{Hallaschka’s book, ETH Library}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s Astronomical Yearbook for 1822}{nen-bode1822-sources}\hypertarget{nen-bode1822-sources}{}\zlabel{nen-bode1822-sources}
\begin{center}\Large\bfseries Sources for the review of Bode’s Astronomical Yearbook for 1822\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~619--622. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~23, 7 February 1820, pp.~225--232. Johann Elert Bode’s yearbook for 1822 appeared in Berlin in 1819, available from the author and on commission through Ferdinand Dümmler.

The German wording in the review’s errata refers to \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00245/full/1650,/0/default.jpg}{p.~239 of the yearbook}. \emph{Merklich} means “noticeable” and \emph{unmerklich} “imperceptible.” \emph{Doch kann ich schon glauben} means “But I can well believe” and \emph{doch kann ich schwer glauben} “But I can hardly believe.”

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000219/full/1650,/0/default.jpg}{225}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000220/full/1650,/0/default.jpg}{226}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000221/full/1650,/0/default.jpg}{227}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000222/full/1650,/0/default.jpg}{228}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000223/full/1650,/0/default.jpg}{229}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000224/full/1650,/0/default.jpg}{230}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000225/full/1650,/0/default.jpg}{231}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000226/full/1650,/0/default.jpg}{232}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00003/full/1650,/0/default.jpg}{Bode’s yearbook, Bavarian State Library}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the notice on Gerling’s eclipse calculations}{nen-gerling1820-sources}\hypertarget{nen-gerling1820-sources}{}\zlabel{nen-gerling1820-sources}
\begin{center}\Large\bfseries Sources for the notice on Gerling’s eclipse calculations\end{center}

The translation follows Carl Friedrich Gauss’s notice in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~622--625. It first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~103, 26 June 1820, pp.~1025--1030. The notice reports Christian Ludwig Gerling’s calculations for the solar eclipse of 7 September 1820, communicated in his letter to Gauss of 23 May 1820.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001021/full/1850,/0/default.jpg}{1025}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001022/full/1850,/0/default.jpg}{1026}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001023/full/1850,/0/default.jpg}{1027}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001024/full/1850,/0/default.jpg}{1028}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001025/full/1850,/0/default.jpg}{1029}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001026/full/1850,/0/default.jpg}{1030}. \href{https://kalliope-verbund.info/de/ead?ead.id=DE-611-HS-3219295}{Gerling’s letter, archive catalogue}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001933/full/1650,/0/default.jpg}{Notice on the dissertation, 1812}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s Astronomical Yearbook for 1823}{nen-bode1823-sources}\hypertarget{nen-bode1823-sources}{}\zlabel{nen-bode1823-sources}
\begin{center}\Large\bfseries Sources for the review of Bode’s Astronomical Yearbook for 1823\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~625--628. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~5, 8 January 1821, pp.~41--48. Johann Elert Bode’s yearbook for 1823 appeared in Berlin in 1820, available from the author and on commission through Ferdinand Dümmler.

See also \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00192/full/1650,/0/default.jpg}{Walbeck’s article, p.~186}, and \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00229/full/1650,/0/default.jpg}{Enke’s article on Vesta, p.~223}, in the yearbook.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000043/full/1650,/0/default.jpg}{41}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000044/full/1650,/0/default.jpg}{42}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000045/full/1650,/0/default.jpg}{43}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000046/full/1650,/0/default.jpg}{44}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000047/full/1650,/0/default.jpg}{45}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000048/full/1650,/0/default.jpg}{46}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000049/full/1650,/0/default.jpg}{47}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000050/full/1650,/0/default.jpg}{48}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00003/full/1650,/0/default.jpg}{Bode’s yearbook, Bavarian State Library}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Brambilla’s Milan ephemerides for 1823}{nen-brambilla1823-sources}\hypertarget{nen-brambilla1823-sources}{}\zlabel{nen-brambilla1823-sources}
\begin{center}\Large\bfseries Sources for the review of Brambilla’s Milan ephemerides for 1823\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~629--630. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~64, 21 April 1823, pp.~633--637. Enrico Brambilla’s \emph{Effemeridi Astronomiche di Milano} for 1823 appeared in Milan in 1822 at the Imperial--Royal Press.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000639/full/1650,/0/default.jpg}{633}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000640/full/1650,/0/default.jpg}{634}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000641/full/1650,/0/default.jpg}{635}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000642/full/1650,/0/default.jpg}{636}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000643/full/1650,/0/default.jpg}{637}. \href{https://books.google.it/books?id=yKIAAAAAMAAJ&pg=PP5}{Brambilla’s ephemerides}. \href{https://books.google.it/books?id=yKIAAAAAMAAJ&pg=RA1-PA3}{Oriani’s article}. \href{https://books.google.it/books?id=yKIAAAAAMAAJ&pg=RA1-PA27}{Carlini’s article}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Bode’s Astronomical Yearbook for 1826}{nen-bode1826-sources}\hypertarget{nen-bode1826-sources}{}\zlabel{nen-bode1826-sources}
\begin{center}\Large\bfseries Sources for the review of Bode’s Astronomical Yearbook for 1826\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~630--634. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~2, 3 January 1824, pp.~17--24. Johann Elert Bode’s yearbook for 1826 was published in Berlin in 1823, available from the author and on commission through Ferdinand Dümmler.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000019/full/1650,/0/default.jpg}{17}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000020/full/1650,/0/default.jpg}{18}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000021/full/1650,/0/default.jpg}{19}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000022/full/1650,/0/default.jpg}{20}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000023/full/1650,/0/default.jpg}{21}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000024/full/1650,/0/default.jpg}{22}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000025/full/1650,/0/default.jpg}{23}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000026/full/1650,/0/default.jpg}{24}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538355?page=3}{Bode’s yearbook}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538355?page=116}{Olbers’s article on the transparency of space, pp.~110--121}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for Gauss’s vindication of Pasquich}{nen-ehrenrettung-sources}\hypertarget{nen-ehrenrettung-sources}{}\zlabel{nen-ehrenrettung-sources}
\begin{center}\Large\bfseries Sources for Gauss’s vindication of Pasquich\end{center}

The translation follows Carl Friedrich Gauss’s \emph{Ehrenrettung} in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~634--638. Gauss’s contribution to the vindication appeared in \emph{Astronomische Nachrichten}, vol.~III, no.~53, cols.~77--84, dated 3 March 1824.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, cols.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00051/full/1600,/0/default.jpg}{77--78}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00052/full/1600,/0/default.jpg}{79--80}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00053/full/1600,/0/default.jpg}{81--82}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00054/full/1600,/0/default.jpg}{83--84}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Connaissance des tems for 1826}{nen-connaissance1826-sources}\hypertarget{nen-connaissance1826-sources}{}\zlabel{nen-connaissance1826-sources}
\begin{center}\Large\bfseries Sources for the review of Connaissance des tems for 1826\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~638--639. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~80, 17 May 1824, pp.~793--796. The Bureau des longitudes issued \emph{Connaissance des tems} for 1826 in Paris in 1823 through Bachelier.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000107/full/1650,/0/default.jpg}{793}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000108/full/1650,/0/default.jpg}{794}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000109/full/1650,/0/default.jpg}{795}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000110/full/1650,/0/default.jpg}{796}. \href{https://cdt.imcce.fr/items/show/175}{IMCCE catalogue for the 1826 issue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Damoiseau’s lunar tables}{nen-damoiseau1824-sources}\hypertarget{nen-damoiseau1824-sources}{}\zlabel{nen-damoiseau1824-sources}
\begin{center}\Large\bfseries Sources for the review of Damoiseau’s lunar tables\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~640--641. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~23, 7 February 1825, pp.~225--227. Baron de Damoiseau’s \emph{Tables de la lune} appeared in Paris in 1824 through Bachelier.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1825_1:00000225/full/1650,/0/default.jpg}{225}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1825_1:00000226/full/1650,/0/default.jpg}{226}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1825_1:00000227/full/1650,/0/default.jpg}{227}. \href{https://books.google.it/books?id=uixOAAAAYAAJ&pg=PR3}{Damoiseau’s lunar tables}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of the Paris Observatory observations}{nen-parisobservations1825-sources}\hypertarget{nen-parisobservations1825-sources}{}\zlabel{nen-parisobservations1825-sources}
\begin{center}\Large\bfseries Sources for the review of the Paris Observatory observations\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~641--642. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~129, 14 August 1826, pp.~1281--1284. The volume under review contains the Paris Observatory observations for 1810--1819, published in Paris by Bachelier for the Bureau des longitudes in 1825.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000603/full/1650,/0/default.jpg}{1281}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000604/full/1650,/0/default.jpg}{1282}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000605/full/1650,/0/default.jpg}{1283}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000606/full/1650,/0/default.jpg}{1284}. \href{https://books.google.nl/books?id=7G5YAAAAcAAJ&pg=PR3}{Title page of the 1825 volume}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Herschel and South on double stars}{nen-herschelsouth1826-sources}\hypertarget{nen-herschelsouth1826-sources}{}\zlabel{nen-herschelsouth1826-sources}
\begin{center}\Large\bfseries Sources for the review of Herschel and South on double stars\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~642--644. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~201, 18 December 1826, pp.~2001--2004. It discusses the London editions of Herschel and South’s observations of 380 double and triple stars (1825) and South’s observations of 458 double and triple stars (1826).

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000619/full/1650,/0/default.jpg}{2001}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000620/full/1650,/0/default.jpg}{2002}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000621/full/1650,/0/default.jpg}{2003}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000622/full/1650,/0/default.jpg}{2004}. \href{https://www.huntington.org/collections/lib-751861}{Herschel and South, London 1825}.

\href{https://www.huntington.org/collections/lib-751860}{South, London 1826}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Tobias Mayer’s observations}{nen-mayer1826-sources}\hypertarget{nen-mayer1826-sources}{}\zlabel{nen-mayer1826-sources}
\begin{center}\Large\bfseries Sources for the review of Tobias Mayer’s observations\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~644--645. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~160, 6 October 1827, pp.~1585--1588. The two-part edition of Mayer’s observations appeared in London in 1826 by order of the Commissioners of Longitude.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001591/full/1650,/0/default.jpg}{1585}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001592/full/1650,/0/default.jpg}{1586}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001593/full/1650,/0/default.jpg}{1587}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001594/full/1650,/0/default.jpg}{1588}. \href{https://www.rmg.co.uk/collections/library/rmgl-119678}{Royal Museums Greenwich catalogue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Connaissance des tems for 1829}{nen-connaissance1829-sources}\hypertarget{nen-connaissance1829-sources}{}\zlabel{nen-connaissance1829-sources}
\begin{center}\Large\bfseries Sources for the review of Connaissance des tems for 1829\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~645--648. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~6, 10 January 1828, pp.~49--56. The Bureau des longitudes issued \emph{Connaissance des tems} for 1829 in Paris in 1826 through Bachelier.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000051/full/1650,/0/default.jpg}{49}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000052/full/1650,/0/default.jpg}{50}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000053/full/1650,/0/default.jpg}{51}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000054/full/1650,/0/default.jpg}{52}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000055/full/1650,/0/default.jpg}{53}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000056/full/1650,/0/default.jpg}{54}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000057/full/1650,/0/default.jpg}{55}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000058/full/1650,/0/default.jpg}{56}. \href{https://cdt.imcce.fr/items/show/178}{IMCCE catalogue for the 1829 issue}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Gerrit Moll on the transit of Mercury}{nen-moll1833-sources}\hypertarget{nen-moll1833-sources}{}\zlabel{nen-moll1833-sources}
\begin{center}\Large\bfseries Sources for the review of Gerrit Moll on the transit of Mercury\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), p.~648. The review first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~169, 21 October 1833, p.~1688. C. G. Sulpke published Moll’s observations in Amsterdam in 1833.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1833_2:00000650/full/1800,/0/default.jpg}{1688}. \href{https://webggc.oclc.org/cbs/DB=2.37/PPNSET?PPN=065382919}{Dutch national catalogue for the 1833 edition}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the report on Steinheil’s prism photometer}{nen-steinheil1835-sources}\hypertarget{nen-steinheil1835-sources}{}\zlabel{nen-steinheil1835-sources}
\begin{center}\Large\bfseries Sources for the report on Steinheil’s prism photometer\end{center}

The translation follows Carl Friedrich Gauss’s report in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~649--652. It first appeared in \emph{Göttingische gelehrte Anzeigen}, nos.~34--35, 5 March 1835, pp.~329--337. Carl August Steinheil’s prize essay was subsequently published as \emph{Elemente der Helligkeits-Messungen am Sternenhimmel}.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000331/full/1650,/0/default.jpg}{329}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000332/full/1650,/0/default.jpg}{330}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000333/full/1650,/0/default.jpg}{331}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000334/full/1650,/0/default.jpg}{332}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000335/full/1650,/0/default.jpg}{333}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000336/full/1650,/0/default.jpg}{334}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000337/full/1650,/0/default.jpg}{335}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000338/full/1650,/0/default.jpg}{336}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000339/full/1650,/0/default.jpg}{337}. \href{https://doi.org/10.3931/e-rara-95717}{Steinheil’s prize essay}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Beer and Mädler}{nen-beermaedler1841-sources}\hypertarget{nen-beermaedler1841-sources}{}\zlabel{nen-beermaedler1841-sources}
\begin{center}\Large\bfseries Sources for the review of Beer and Mädler\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), pp.~652--654. It first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~137, 30 August 1841, pp.~1361--1365. The books discussed are Beer and Mädler’s \emph{Beiträge zur physischen Kenntniss der himmlischen Körper im Sonnensysteme} (Weimar, B. F. Voigt, 1841) and their \emph{Fragments sur les corps célestes du système solaire} (Paris, Bachelier, 1840).

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000355/full/full/0/default.jpg}{1361}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000356/full/full/0/default.jpg}{1362}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000357/full/full/0/default.jpg}{1363}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000358/full/full/0/default.jpg}{1364}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000359/full/full/0/default.jpg}{1365}. \href{https://doi.org/10.3931/e-rara-49144}{Weimar edition, 1841}. \href{https://books.google.nl/books?id=F85CAQAAMAAJ&pg=PP7}{Paris edition, 1840}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Sources for the review of Beima on Saturn’s ring}{nen-beima1842-sources}\hypertarget{nen-beima1842-sources}{}\zlabel{nen-beima1842-sources}
\begin{center}\Large\bfseries Sources for the review of Beima on Saturn’s ring\end{center}

The translation follows Carl Friedrich Gauss’s review in \emph{Werke}, vol.~VI (Göttingen, 1874), p.~654. It first appeared in \emph{Göttingische gelehrte Anzeigen}, no.~194, 5 December 1842, pp.~1937--1938. Elto Martini Beima’s \emph{De annulo Saturni} was published in Leiden by S. and J. Luchtmans in 1842.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}. First printing, pp.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1842_2:00000899/full/2400,/0/default.jpg}{1937}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1842_2:00000900/full/2400,/0/default.jpg}{1938}. \href{https://archive.org/details/deannulosaturni00beimgoog/page/n7/mode/1up}{Title page of the 1842 edition}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Source for Ernst Schering’s remarks}{nen-schering1874-sources}\hypertarget{nen-schering1874-sources}{}\zlabel{nen-schering1874-sources}
\begin{center}\Large\bfseries Source for Ernst Schering’s remarks\end{center}

The translation follows Ernst Schering’s signed remarks in Carl Friedrich Gauss’s \emph{Werke}, vol.~VI (Göttingen, 1874), p.~654. The note is dated Göttingen, November 1874.

AI-translated from German. AI-produced typesetting.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Collected edition}.

\clearpage

%% file: gauss_werke_06_notes_german.tex
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small ELLIPTISCHE ELEMENTE DER PALLAS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\SourceGathering}[1]{\marginpar{\raggedright\scriptsize\bfseries #1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{palladis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\ensuremath{\mathord{\text{\GaussWasy{19}}}}}
\GaussNewcommand{\MeanMotionGlyph}{\mathord{7}}
\providecommand{\LatitudeSymbols}{}
\GaussNewcommand{\ApproxBeta}{\beta}
\GaussNewcommand{\ObservedBeta}{\varbeta}
\GaussNewcommand{\DescendingNode}{\mathord{\text{\GaussWasy{20}}}}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\GaussNewcommand{\Opposition}{\mathord{\text{\GaussWasy{87}}}}
\GaussNewcommand{\MoonLeft}{\mathord{\text{\GaussWasy{37}}}}
\GaussNewcommand{\Mercury}{\mathord{\text{\GaussWasy{39}}}}
\GaussNewcommand{\Earth}{\mathord{\text{\GaussWasy{38}}}}
\GaussNewcommand{\Jupiter}{\mathord{\text{\GaussWasy{88}}}}
\GaussNewcommand{\Taurus}{\mathord{\text{\GaussWasy{93}}}}
\GaussNewcommand{\Virgo}{\mathord{\text{\GaussWasy{96}}}}
\GaussNewcommand{\Aquarius}{\mathord{\text{\GaussWasy{101}}}}
\GaussNewcommand{\Ceres}{\mathord{\text{\GaussGlyph{26B3}{GaussCeres.pdf}}}}
\GaussNewcommand{\Pallas}{\mathord{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}}
\GaussNewcommand{\Juno}{\mathord{\text{\GaussGlyph{26B5}{GaussJuno.pdf}}}}
\GaussNewcommand{\CeresReversed}{\mathord{\text{\reflectbox{\GaussGlyph{26B3}{GaussCeres.pdf}}}}}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}

\selectlanguage{ngerman}
\fancyhead[L]{\small Anmerkungen zu den Quellen}
\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Kometenbeobachtungen von 1813}{nde-cometa1813-sources}\hypertarget{nde-cometa1813-sources}{}\zlabel{nde-cometa1813-sources}
\begin{center}\textbf{Quellen zu den Kometenbeobachtungen von 1813}\end{center}
\noindent Diese KI-Übersetzung folgt dem lateinischen Text in Gauß’ \textit{Werken}, Band~VI (Göttingen, 1874), S.~25--36, einschließlich des Titelblatts. Die Abhandlung wurde der Königlichen Gesellschaft der Wissenschaften am 10.~September 1813 vorgelegt und in Band~II der \textit{Commentationes societatis regiae scientiarum Gottingensis recentiores} gedruckt. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Göttinger Digitalisat}.
\par\smallskip\noindent Eine eigene \href{https://www.digitale-sammlungen.de/de/view/bsb10538617?page=517}{deutsche Übersetzung aus dem Lateinischen} erschien in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~28, Nr.~LVIII (Gotha, Dezember 1813), S.~501--513. Der Beitrag nennt keinen Übersetzer. Auf dem Bandtitel steht F.~von Zach als Herausgeber. Das Digitalisat stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Zum Vergleich der Fachbegriffe dienten Wilhelm Olbers’ \href{https://www.e-rara.ch/zut/content/titleinfo/449756}{Abhandlung über Kometenbahnen von 1797} aus der ETH-Bibliothek und Andreas Kammerers und Mike Kretlows \href{https://fg-kometen.vdsastro.de/Publ/kometen_beobachten_2.0.pdf}{\textit{Kometen beobachten}}, Ausgabe März 2010, S.~252--256.
\par\smallskip\noindent Übersetzung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Abhandlung über die Bestimmung der Polhöhe}{nde-poli1808-sources}\hypertarget{nde-poli1808-sources}{}\zlabel{nde-poli1808-sources}
\begin{center}\textbf{Quellen zur Abhandlung über die Bestimmung der Polhöhe}\end{center}
\noindent Diese KI-Übersetzung folgt dem lateinischen Text in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~37--49. Sie enthält das Titelblatt, alle sieben Artikel, Gauß’ Anmerkung zu den Azimuten und beide Vorlesungsankündigungen. Auf dem Titelblatt steht \mbox{\textsc{elevationem}}, in der wiederholten Überschrift \mbox{\textsc{elpvationem}}. Beide Überschriften sind dem Sinn nach gleich übersetzt. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Göttinger Digitalisat}.
\par\smallskip\noindent Zur astronomischen Terminologie siehe Siegfried Krauter, \textit{Mathematische Erd- und Himmelskunde}, Fassung vom Januar 2012, S.~24--26.
\par\smallskip\noindent Übersetzung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Anzeige der Theoria motus von 1809}{nde-anzeige1809-sources}\hypertarget{nde-anzeige1809-sources}{}\zlabel{nde-anzeige1809-sources}
\begin{center}\textbf{Quellen zur Anzeige der \textit{Theoria motus} von 1809}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt dem Text in Gauß’ \textit{Werken}, Band~VI (Göttingen, 1874), S.~51 und 53--60. Sie umfasst das Abteilungstitelblatt und die Anzeige aus den \textit{Göttingischen gelehrten Anzeigen}, 96.~Stück, 17.~Juni 1809, S.~945--955. \href{https://www.digitale-sammlungen.de/de/view/bsb10538675?page=947}{Erstdruck in der Bayerischen Staatsbibliothek}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Die Vorrede zum Buch ist ein eigener Text. Sie liegt in Charles Henry Davis’ englischer Übersetzung der \textit{Theoria motus} vor (Boston, 1857). Zur heutigen Terminologie der Bahnbestimmung siehe Ernst Friedrich Maria Jochim, \textit{Satellitenbewegung}, Band~III, Fassung vom 9.~Februar 2022, S.~342 und 363--364.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Pallas-Anzeige von 1810}{nde-anzeige1810-sources}\hypertarget{nde-anzeige1810-sources}{}\zlabel{nde-anzeige1810-sources}
\begin{center}\textbf{Quellen zur Pallas-Anzeige von 1810}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt dem Text in Gauß’ \textit{Werken}, Band~VI (Göttingen, 1874), S.~61--64. Die Anzeige erschien in den \textit{Göttingischen gelehrten Anzeigen}, 198.~Stück, 13.~Dezember 1810, S.~1969--1973. \href{https://www.digitale-sammlungen.de/de/view/bsb10538678?page=939}{Erstdruck in der Bayerischen Staatsbibliothek}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Die Anzeige bespricht die lateinische Abhandlung über die elliptischen Elemente der Pallas, die am 25.~November 1810 vorgelegt wurde. Sie enthält eigene Tabellen mit vier Systemen von Elementen und sechs Paaren von Abweichungen.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Kometenanzeige von 1814}{nde-anzeige1814-sources}\hypertarget{nde-anzeige1814-sources}{}\zlabel{nde-anzeige1814-sources}
\begin{center}\textbf{Quellen zur Kometenanzeige von 1814}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt dem Text in Gauß’ \textit{Werken}, Band~VI (Göttingen, 1874), S.~65--67. Die Anzeige erschien in den \textit{Göttingischen gelehrten Anzeigen}, 3.~Stück, 3.~Januar 1814, S.~25--28. \href{https://www.digitale-sammlungen.de/de/view/bsb10538685?page=31}{Erstdruck in der Bayerischen Staatsbibliothek}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent In den \textit{Werken} reichen die Beobachtungen an der Sternwarte vom 9. bis zum 25.~April. Im Erstdruck reichen sie vom 7. bis zum 25.~April. In beiden Fassungen verwendet das abschließende Beispiel Beobachtungen vom 7., 14. und 21.~April.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Anzeige über die Polhöhe von 1808}{nde-anzeige1808-sources}\hypertarget{nde-anzeige1808-sources}{}\zlabel{nde-anzeige1808-sources}
\begin{center}\textbf{Quellen zur Anzeige über die Polhöhe von 1808}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt der Anzeige in Gauß’ \textit{Werken}, Band~VI (Göttingen, 1874), S.~68--69. Die Anzeige erschien in den \textit{Göttingischen gelehrten Anzeigen}, 195.~Stück, 5.~Dezember 1808, S.~1945--1947. \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001951/full/1200,/0/default.jpg}{Erstdruck}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Die Anzeige bespricht Gauß’ \textit{Methodus peculiaris elevationem poli determinandi}, das in diesem Band weiter vorn wiedergegebene Vorlesungsprogramm. Zur heutigen Terminologie von Sternzeit und Polhöhe siehe auch Siegfried Krauter, \textit{Astronomie} (Januar 2012), S.~24--26.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Berechnung des Osterfestes (1800)}{nde-osterfest1800-sources}\hypertarget{nde-osterfest1800-sources}{}\zlabel{nde-osterfest1800-sources}
\begin{center}\textbf{Quellen zur Berechnung des Osterfestes (1800)}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt Gauß’ Text in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~73--79, einschließlich der allgemeinen Regeln und der am Schluss abgedruckten handschriftlichen Bemerkung. Der Erstdruck erschien in Franz Xaver von Zachs \textit{Monatlicher Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~2, August 1800, Aufsatz~XV, S.~121--130, unter dem Namen Doctor Gaus in Braunschweig. \href{https://www.digitale-sammlungen.de/de/view/bsb10538594?page=127}{Erstdruck}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Der Erstdruck gibt auf S.~123 für $a$ 9 mögliche Werte an und führt auf S.~123--124 die Werte 0 bis 18 auf. Die Anmerkung in den \textit{Werken} nennt 19. Bei der Zählung der Schaltjahre schließt der Erstdruck 1700 ausdrücklich aus (S.~126). Die \textit{Werke} beziehen das gegebene Jahr ein, wenn es ein Schaltjahr ist. Für den gregorianischen Kalender bis 1699 gibt der Erstdruck $M=12$, $N=2$ an (S.~128). In den \textit{Werken} steht $M=22$, $N=2$ (S.~78).
\par\smallskip\noindent Eine kurze englische Wiedergabe der drei einleitenden Anweisungen und des Ergebnisses findet sich in Eric S. Roberts’ \textit{Programming Abstractions in C++}, Abbildung~2-18, \href{https://tfetimes.com/wp-content/uploads/2015/04/Prog-in-Cpp.pdf}{Frühjahr 2012}, S.~119, und \href{https://web.stanford.edu/dept/cs_edu/resources/textbook/Reader-Beta-2012.pdf}{Herbst 2012}, S.~118--119 (Aufgabe~8 und Abbildung). Zur Kalenderterminologie und den späteren eigenständigen Regeln siehe Reinhold Bien, \href{https://doi.org/10.1007/s00407-004-0078-5}{\textit{Gauß and Beyond: The Making of Easter Algorithms}}, \textit{Archive for History of Exact Sciences} 58 (2004), S.~439--452, besonders S.~439--442.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Berechnung des Pessachfestes (1802)}{nde-osterfest1802-sources}\hypertarget{nde-osterfest1802-sources}{}\zlabel{nde-osterfest1802-sources}
\begin{center}\textbf{Quellen zur Berechnung des Pessachfestes (1802)}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt Gauß’ \textit{Berechnung des jüdischen Osterfestes} in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~80--81. Der Erstdruck erschien in Franz Xaver von Zachs \textit{Monatlicher Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~5, Mai 1802, Aufsatz~XLVI, S.~435--437, unter dem Namen Dr.~Gauß in Braunschweig. \href{https://www.digitale-sammlungen.de/de/view/bsb10538597?page=447}{Erstdruck}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Titel und Text geben Gauß’ Ausdruck \textit{jüdisches Osterfest} als \textit{Pessachfest} wieder. Die Kalenderbegriffe und Zahlenformen der \textit{Werke} bleiben erhalten, einschließlich der über das Monatsende hinausgezählten Märztage im Beispiel. Zum heutigen Sprachgebrauch siehe Barbara Staudinger, \href{https://www.jmw.at/news/die_pessach-formel}{\textit{Die Pessach-Formel}}, Jüdisches Museum Wien, 27.~März 2025.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Bestimmung des Osterfestes (1807)}{nde-osterfest1807-sources}\hypertarget{nde-osterfest1807-sources}{}\zlabel{nde-osterfest1807-sources}
\begin{center}\textbf{Quellen zur Bestimmung des Osterfestes (1807)}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt Gauß’ \textit{Noch etwas über die Bestimmung des Osterfestes} in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~82--86. Der Erstdruck erschien im \textit{Braunschweigischen Magazin}, Band~20, 12.~September 1807, Sp.~589--596, unter dem Namen Doktor Gauß. \href{https://www.digitale-sammlungen.de/de/view/bsb10531610?page=303}{Erstdruck}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Im Rechenbeispiel für 1801 stehen in der Tabelle zur vierten Regel im Erstdruck 90 und 7300 (Sp.~592), in den \textit{Werken} 48 und 7258 (S.~84). Beide Drucke geben 6 als den daraus folgenden vierten Rest an. Die Verweise in eckigen Klammern auf S.~75, 78 und 80 stammen aus den \textit{Werken}. Zu den verschiedenen Fassungen der Osterregeln siehe Reinhold Bien, \href{https://doi.org/10.1007/s00407-004-0078-5}{\textit{Gauß and Beyond: The Making of Easter Algorithms}}, \textit{Archive for History of Exact Sciences} 58 (2004), S.~439--452, besonders S.~441--443.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den heliozentrischen Vorschriften (1802)}{nde-vorschriften1802-sources}\hypertarget{nde-vorschriften1802-sources}{}\zlabel{nde-vorschriften1802-sources}
\begin{center}\textbf{Quellen zu den heliozentrischen Vorschriften (1802)}\end{center}
\noindent Diese KI-Übertragung des deutschen Originals in heutiges Deutsch folgt Carl Friedrich Gauß’ Text in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~87--93. Der Erstdruck erschien im Juniheft 1802 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~5, S.~540--546, unter dem Namen Dr.~Gauß in Braunschweig. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538597?page=556}{Erstdruck}.
\par\smallskip\noindent Im Erstdruck steht \(V\) für die Länge der Sonne, in den \textit{Werken} \(\odot\). Im Rechenbeispiel \(6^{0}\) steht im Erstdruck hinter dem Komplement von \(\log\cos i\) ein \(n\) (S.~544). Die \textit{Werke} geben \(0.0075025\) ohne dieses Zeichen (S.~91). Die Übertragung folgt der Lesart der \textit{Werke}.
\par\smallskip\noindent Ein Nachdruck steht in Anhang IV, S.~42--45, zu \href{https://gdz.sub.uni-goettingen.de/id/PPN60187157X}{Carl Haases deutscher Übersetzung der \textit{Theoria motus}} (Hannover, 1865). Gauß’ verwandte Darstellung und seinen Rückverweis auf den Zeitschriftenaufsatz findet man in Artikel~74, S.~89--91, in \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=113}{Charles Henry Davis’ englischer Übersetzung der \textit{Theoria motus}} (Boston, 1857).
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den geozentrischen Positionen der Planeten (1804)}{nde-bemerkungen1804-sources}\hypertarget{nde-bemerkungen1804-sources}{}\zlabel{nde-bemerkungen1804-sources}
\begin{center}\textbf{Quellen zu den geozentrischen Positionen der Planeten (1804)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Original in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~94--105, einschließlich der am Ende abgedruckten handschriftlichen Bemerkungen. Der Aufsatz erschien zuerst als Beitrag L im Maiheft 1804 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~9, S.~385--400. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=421}{Erstdruck}.
\par\smallskip\noindent In den \textit{Werken} steht \(x-X\) im Nenner der Formel für \(\operatorname{tang}\alpha\) (S.~96). Im Erstdruck steht dort \(x-Z\) (S.~387), ebenso im Nachdruck in Anhang VII, S.~53--58, zu \href{https://gdz.sub.uni-goettingen.de/id/PPN60187157X}{Carl Haases deutscher Übersetzung der \textit{Theoria motus}} (Hannover, 1865). In den handschriftlichen Bemerkungen der \textit{Werke} bedeutet \textit{in plano ipsius} \(Z\) „in der Ebene von \(Z\)“.
\par\smallskip\noindent Gauß behandelt das verwandte Problem in Artikel~53--57, S.~60--66, der \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=89}{\textit{Theoria motus} in Charles Henry Davis’ englischer Übersetzung} (Boston, 1857). Artikel~56, S.~65, verweist für eine weitere Lösung auf den Aufsatz vom Mai 1804.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Über die Grenzen der geozentrischen Positionen der Planeten (1804)}{nde-grenzen1804-sources}\hypertarget{nde-grenzen1804-sources}{}\zlabel{nde-grenzen1804-sources}
\begin{center}\textbf{Quellen zu Über die Grenzen der geozentrischen Positionen der Planeten (1804)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Original in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~106--118, einschließlich der drei Tabellen für Pallas und Ceres. Der Aufsatz erschien zuerst als Beitrag XIV im Augustheft 1804 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~10, S.~173--191. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=181}{Erstdruck}.
\par\smallskip\noindent Gauß’ zwei Verweise auf seinen Aufsatz vom Mai 1804 beziehen sich auf S.~98 und 100 dieses Bandes. Im \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=421}{Erstdruck vom Mai}, Band~9, Beitrag L, S.~385--400, entsprechen ihnen S.~385\,ff.\ und 394.
\par\smallskip\noindent Zur Terminologie der Bahnen siehe Gauß’ \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=28}{\textit{Theory of the Motion of the Heavenly Bodies} in Charles Henry Davis’ englischer Übersetzung} (Boston, 1857), Buch I, Abschnitt I, Art.~1--3 und den Anfang von Art.~4, und Ernst Friedrich Maria Jochims \href{https://elib.dlr.de/94028/1/SAB-III-gesamt-2022-02-09.pdf#page=74}{\textit{Satellitenbewegung}, Band III} (PDF vom 9.\ Februar 2022), S.~60--63.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Der Zodiakus der Juno (1805)}{nde-zodiacus1805-sources}\hypertarget{nde-zodiacus1805-sources}{}\zlabel{nde-zodiacus1805-sources}
\begin{center}\textbf{Quellen zu Der Zodiakus der Juno (1805)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Original in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~119--121, einschließlich der vollständigen Tabelle. Der Aufsatz erschien zuerst als Beitrag XX im Märzheft 1805 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~11, S.~225--228. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=237}{Erstdruck}.
\par\smallskip\noindent Der Nachtrag bezieht sich auf Gauß’ Aufsatz über die Grenzen der geozentrischen Positionen der Planeten auf S.~106--118 dieses Bandes. Sein \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=181}{Erstdruck} erschien im Augustheft 1804, Band~10, Beitrag XIV, S.~173--191.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Allgemeine Tafeln für Aberration und Nutation (1808)}{nde-aberration1808-sources}\hypertarget{nde-aberration1808-sources}{}\zlabel{nde-aberration1808-sources}
\begin{center}\textbf{Quellen zu Allgemeine Tafeln für Aberration und Nutation (1808)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Original in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~123--128, mit den drei Tafeln, den Hinweisen zu ihrer Verwendung und dem Rechenbeispiel für $\alpha$ Cygni. Der Aufsatz erschien zuerst als Beitrag XX im Aprilheft 1808 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~17, S.~312--317. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=318}{Erstdruck}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Über eine Aufgabe der sphärischen Astronomie (1808)}{nde-sphaerisch1808-sources}\hypertarget{nde-sphaerisch1808-sources}{}\zlabel{nde-sphaerisch1808-sources}
\begin{center}\textbf{Quellen zu Über eine Aufgabe der sphärischen Astronomie (1808)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Original in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~129--140. Der Erstdruck erschien als Beitrag XXXV im Oktoberheft 1808 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~18, S.~277--293. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=299}{Erstdruck}.
\par\smallskip\noindent William Chauvenet behandelt Gauß’ praktische Bemerkungen und stellt sein Rechenbeispiel in anderer Form dar, in \href{https://archive.org/details/amanualspherica06chaugoog/page/n291/mode/1up}{\textit{A Manual of Spherical and Practical Astronomy}}, Band~I, \textit{Spherical Astronomy} (Philadelphia und London, 1863), S.~283 und 285.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an von Lindenau, 30. November 1808}{nde-lindenau1808nov-sources}\hypertarget{nde-lindenau1808nov-sources}{}\zlabel{nde-lindenau1808nov-sources}
\begin{center}\textbf{Quellen zu Gauß an von Lindenau, 30. November 1808}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Brief in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~141--145, einschließlich der handschriftlichen Bemerkung. Der \href{https://archive.org/details/bub_gb_caMAAAAAMAAJ/page/n91/mode/1up}{Erstdruck}, Beitrag V im Januarheft 1809 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~19, S.~85--92, enthält auf S.~86 eine mit v.~L. unterzeichnete Anmerkung und auf S.~90 Gauß’ Liste der Druckfehler in seiner Abhandlung vom Oktober. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Joseph-Jérôme de Lalande beschreibt Cagnolis Verfahren und das Rechenbeispiel in seiner \href{https://doi.org/10.3931/e-rara-9241}{\textit{Astronomie}}, 3.~Aufl., Band~III (Paris, 1792), Art.~3259--3261. Die von Gauß erwähnten Logarithmentafeln sind Michael Taylors \href{https://doi.org/10.3931/e-rara-9132}{\textit{Tables of Logarithms}} (London, 1792), mit Vorwort und Anleitungen von Nevil Maskelyne. Franz Brünnow behandelt Gauß’ Verfahren mit einem eigenen Beispiel im \href{https://archive.org/details/bub_gb_sAA5AAAAMAAJ/page/n306/mode/1up}{\textit{Lehrbuch der sphärischen Astronomie}} (Berlin, 1851), §20, und in seiner englischen Übersetzung der zweiten deutschen Auflage, \href{https://archive.org/details/sphericalastro00brhurich/page/n328/mode/1up}{\textit{Spherical Astronomy}} (London, 1865), §20.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an von Lindenau, 30. August 1808}{nde-lindenau1808aug-sources}\hypertarget{nde-lindenau1808aug-sources}{}\zlabel{nde-lindenau1808aug-sources}
\begin{center}\textbf{Quellen zu Gauß an von Lindenau, 30. August 1808}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Text in den \textit{Werken}, Band~VI (Göttingen, 1874), S.~146--147, einschließlich der Anmerkung zum Sextanten. Der Abschnitt steht auf S.~271--273 des Beitrags XXXIV, \textit{Auszug aus einem Schreiben des Herrn Professors Gauss}, im \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=293}{Septemberheft 1808} der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~18, S.~269--273. Die Anmerkung der Zeitschrift auf S.~271 kündigt die Abhandlung zur sphärischen Astronomie im \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=299}{folgenden Heft} an. Die Werke drucken \textit{Reispiel}, die Zeitschrift \textit{Beyspiel}. \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Historischer deutscher Text in den Werken}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Übersicht über die Bahnbestimmung (1809)}{nde-summarische1809-sources}\hypertarget{nde-summarische1809-sources}{}\zlabel{nde-summarische1809-sources}
\begin{center}\textbf{Quellen zur Übersicht über die Bahnbestimmung (1809)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß' deutschem Text in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~148--165. Sie enthält alle neun Artikel, die unterzeichnete einleitende Anmerkung von Bernhard von Lindenau und die vier Anmerkungen von Gauß. Der \href{https://www.digitale-sammlungen.de/en/view/bsb10538610?page=203}{Erstdruck} erschien als Beitrag XVII im Septemberheft 1809 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~20, S.~197--224.
\par\smallskip\noindent Gauß verweist auf \href{https://www.e-rara.ch/zut/content/pageview/449839}{S.~45, §38} von Wilhelm Olbers' \textit{Abhandlung über die leichteste und bequemste Methode die Bahn eines Cometen aus einigen Beobachtungen zu berechnen} (Weimar, 1797). Zu den Integrationsformeln siehe den Nachtrag zu Roger Cotes' \textit{De methodo differentiali Newtoniana} in der von Robert Smith herausgegebenen und erweiterten \textit{Harmonia mensurarum} (Cambridge, 1722), \href{https://www.e-rara.ch/zut/content/pageview/1256011}{S.~32--33}. Der Erstdruck verweist auf \href{https://www.e-rara.ch/zut/content/pageview/142894}{S.~87} von Gauß' \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium} (Hamburg, 1809). Dort beginnt Artikel~83, auf den die Werke verweisen.
\par\smallskip\noindent Eine eigene \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/ALL_Gauss_1809_Summarische.pdf}{englische Fassung} ohne Angabe der übersetzenden Person ist über Jiří Tůmas Kurs Aplikace21 an der Karls-Universität zugänglich.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Tafel zur Mittagskorrektur (1811)}{nde-mittags1811-sources}\hypertarget{nde-mittags1811-sources}{}\zlabel{nde-mittags1811-sources}
\begin{center}{\textbf{Quellen zur Tafel zur Mittagskorrektur (1811)}}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß' deutschem Text in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~166--171. Sie enthält den Brief vom März 1811, das Rechenbeispiel und die drei Tafelseiten der Werkausgabe.
\par\smallskip\noindent Der \href{https://www.digitale-sammlungen.de/en/view/bsb10538612?page=411}{Erstdruck} erschien als Beitrag XXXIV, \textit{Auszug aus einem Schreiben des Herrn Professor Gauß}, im Aprilheft 1811 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~23, S.~401--409. Die \href{https://www.digitale-sammlungen.de/en/view/bsb10538612?page=414}{Tafel auf S.~404--409} nennt Christian Ludwig Gerling als den Bearbeiter der Berechnungen. Der Erstdruck datiert das Beispiel auf den 2.~März. In der Werkausgabe steht der 20.~März.
\par\smallskip\noindent Die im Brief erwähnten Tafeln von Zachs stehen im \href{https://www.digitale-sammlungen.de/en/view/bsb10538612?page=65}{Januarheft desselben Bandes}, nach S.~56.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Tafel für die Sonnenkoordinaten (1812)}{nde-sonnen1812-sources}\hypertarget{nde-sonnen1812-sources}{}\zlabel{nde-sonnen1812-sources}
\begin{center}\textbf{Quellen zur Tafel für die Sonnenkoordinaten (1812)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Text in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~172--180. Sie enthält das Rechenbeispiel und die Tafeln der Epochen, der Sonnenkoordinaten und ihrer säkularen Änderungen.
\par\smallskip\noindent Der \href{https://www.digitale-sammlungen.de/en/view/bsb10538614?page=29}{Erstdruck} erschien als Beitrag~II, \textit{Über die Tafel für die Sonnen-Coordinaten in Beziehung auf den Äquator}, im Januarheft 1812 der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Band~25, S.~23--36. Die \href{https://www.digitale-sammlungen.de/en/view/bsb10538614?page=34}{Tafeln auf S.~28--36} nennen \href{https://www.deutsche-biographie.de/gnd134127897.html#ndbcontent}{Friedrich Ludwig Wachter} als Bearbeiter der Berechnungen. Gauß verwendet im Beispiel den Zeitpunkt einer Beobachtung von Zachs und gibt die unabhängig von Lindenau berechneten Werte an.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Neuen Aussicht auf eine Erweiterung des Gebiets der Astronomie (1813)}{nde-aussicht1813-sources}\hypertarget{nde-aussicht1813-sources}{}\zlabel{nde-aussicht1813-sources}
\begin{center}\textbf{Quellen zur Neuen Aussicht auf eine Erweiterung des Gebiets der Astronomie (1813)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ deutschem Text in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~181--184. Sie enthält alle drei Anmerkungen von Gauß.
\par\smallskip\noindent Der Erstdruck beginnt auf \href{https://ds.ub.uni-bielefeld.de/viewer/api/v1/records/2319262_013/files/images/00000197.tif/full/1250,/0/default.jpg}{S.~163} und reicht bis S.~170 im \textit{Neuen Göttingischen Taschenbuch zum Nutzen und Vergnügen für das Jahr 1813} bei Heinrich Dieterich in Göttingen. Das Digitalisat stammt von der Universitätsbibliothek Bielefeld.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Refraktionstafeln (1822)}{nde-refraction1822-sources}\hypertarget{nde-refraction1822-sources}{}\zlabel{nde-refraction1822-sources}
\begin{center}\textbf{Quellen zu den Refraktionstafeln (1822)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt den \textit{Refractionstafeln} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~185--190. Sie enthält Heinrich Christian Schumachers Einleitung und alle drei Tafeln auf fünf Seiten.
\par\smallskip\noindent Schumacher stellt eine Umformung eines Teils der Refraktionstafel von Friedrich Wilhelm Bessel durch Carl Friedrich Gauß vor. Als Erstveröffentlichung nennt die Werkausgabe das erste Heft der von H.~C.~Schumacher herausgegebenen \textit{Sammlung von Hülfstafeln} (Kopenhagen, 1822).
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Schumacher (1. April 1843)}{nde-schumacher18430401-sources}\hypertarget{nde-schumacher18430401-sources}{}\zlabel{nde-schumacher18430401-sources}
\begin{center}\textbf{Quellen zu Gauß an Schumacher (1. April 1843)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Brief von Carl Friedrich Gauß an Heinrich Christian Schumacher vom 1.~April 1843 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~191--193.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049445_00162/full/1600,/0/default.jpg}{Erstdruck} erschien in den von H.~C.~Schumacher herausgegebenen \textit{Astronomischen Nachrichten}, Band~20, Nr.~474 (Altona, 1843), Sp.~299--300. Im selben Heft steht der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049445_00158/full/1450,/0/default.jpg}{Brief von Johann Gottfried Galle} vom 25.~März 1843 mit den von Gauß angeführten Bahnelementen (Sp.~291--292). Beide Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Schumacher (23. November 1847)}{nde-schumacher18471123-sources}\hypertarget{nde-schumacher18471123-sources}{}\zlabel{nde-schumacher18471123-sources}
\begin{center}\textbf{Quellen zu Gauß an Schumacher (23. November 1847)}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Brief von Carl Friedrich Gauß an Heinrich Christian Schumacher vom 23.~November 1847 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~194--196.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00009/full/1450,/0/default.jpg}{Erstdruck} erschien in den von H.~C.~Schumacher herausgegebenen \textit{Astronomischen Nachrichten}, Band~27, Nr.~625, Sp.~1--4. Das \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00016/full/1450,/0/default.jpg}{Heft} ist auf den 29.~Januar 1848 in Altona datiert. Auf Gauß’ Unterschrift folgt dort die gesonderte Tafel \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00010/full/1450,/0/default.jpg}{\textit{Zodiakus der Iris}} von Carl Wolfgang Benjamin Goldschmidt. Dessen \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00128/full/1450,/0/default.jpg}{zweiter Satz von Bahnelementen der Iris} erschien in Band~26, Nr.~615, Sp.~239--240, im Heft vom 30.~Oktober 1847. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom Dezember 1801}{nde-ceres180112-sources}\hypertarget{nde-ceres180112-sources}{}\zlabel{nde-ceres180112-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom Dezember 1801}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Text in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~199--204. Franz Xaver von Zach berichtet über Gauß’ Berechnungen und Bemerkungen.
\par\smallskip\noindent Von Zachs \href{https://archive.org/download/bub_gb_8mY7AQAAIAAJ/page/n544.jpg}{ursprünglicher Aufsatz}, Nr.~LVII, erschien im Dezemberheft 1801 der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Band~IV, S.~638--649. Der in den \textit{Werken} wiedergegebene Text setzt beim \href{https://archive.org/download/bub_gb_8mY7AQAAIAAJ/page/n545.jpg}{Absatz auf S.~639} ein und reicht bis zum \href{https://archive.org/download/bub_gb_8mY7AQAAIAAJ/page/n555.jpg}{Schluss auf S.~649}. Die Überschrift in den \textit{Werken} nennt Band~III. Die Digitalisate der Zeitschrift stammen vom Exemplar der University of California, das Google digitalisiert hat und das im Internet Archive zugänglich ist.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom Februar 1802}{nde-ceres180202-sources}\hypertarget{nde-ceres180202-sources}{}\zlabel{nde-ceres180202-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom Februar 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Auszug in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~204--205. Franz Xaver von Zach zitiert Carl Friedrich Gauß und Heinrich Wilhelm Matthias Olbers in seinem Bericht über die Wiederauffindung der Ceres.
\par\smallskip\noindent Von Zachs \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00178/full/1450,/0/default.jpg}{ursprünglicher Aufsatz}, Nr.~XX, erschien im Februarheft 1802 der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Band~V, S.~170--184. Der Auszug beginnt mit \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00187/full/1450,/0/default.jpg}{Gauß’ Bemerkungen auf S.~179} und endet mit \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00189/full/1450,/0/default.jpg}{Olbers’ Bemerkungen auf S.~181}. Der Aufsatz selbst reicht bis \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00192/full/1450,/0/default.jpg}{S.~184}. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom März 1802}{nde-ceres180203-sources}\hypertarget{nde-ceres180203-sources}{}\zlabel{nde-ceres180203-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom März 1802}\end{center}
\noindent Diese KI-Übertragung folgt Franz Xaver von Zachs Bericht in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~205--209. Sie enthält Gauß’ zitierte Bemerkungen, Bahnberechnungen, Tafeln und Ephemeride sowie von Zachs Text und Anmerkung.
\par\smallskip\noindent Von Zachs \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00273/full/1450,/0/default.jpg}{Beitrag XXIX} erschien im Märzheft 1802 der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Bd.~V, S.~263--282. Der Auszug in der Werkausgabe beginnt mit \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00277/full/1450,/0/default.jpg}{Gauß’ Brief auf S.~267} und endet mit seinen \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00290/full/1450,/0/default.jpg}{Bemerkungen auf S.~280}. Die Digitalisate der Zeitschrift stammen aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom April 1802}{nde-ceres180204-sources}\hypertarget{nde-ceres180204-sources}{}\zlabel{nde-ceres180204-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom April 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Auszug in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~209--210. Franz Xaver von Zach berichtet über Ceres und gibt Rechnungen von Carl Friedrich Gauß sowie Durchmesserbeobachtungen von Johann Hieronymus Schröter wieder.
\par\smallskip\noindent Von Zachs \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00391/full/1450,/0/default.jpg}{ursprünglicher Aufsatz}, Nr.~XL, erschien im Aprilheft 1802 der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Band~V, S.~379--404. Der Auszug in den Werken beruht auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00401/full/1450,/0/default.jpg}{S.~389--390} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00414/full/1450,/0/default.jpg}{S.~402--404}. Auf der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00416/full/1450,/0/default.jpg}{letzten Seite} steht auch der Schluss des ursprünglichen Aufsatzes. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom Mai 1802}{nde-ceres180205-sources}\hypertarget{nde-ceres180205-sources}{}\zlabel{nde-ceres180205-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom Mai 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Auszug in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~211. Franz Xaver von Zach berichtet über Ceres und stellt die Beobachtungen vom Seeberg und aus Greenwich den Rechnungen von Carl Friedrich Gauß gegenüber.
\par\smallskip\noindent Von Zachs \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00474/full/1450,/0/default.jpg}{ursprünglicher Aufsatz}, Nr.~XLIX, erschien im Maiheft 1802 der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Band~V, S.~462--481. Der Auszug in den Werken umfasst Teile der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00485/full/1450,/0/default.jpg}{S.~473} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00486/full/1450,/0/default.jpg}{474}. Die frühere Bemerkung zur Zeitminute der Beobachtung vom 19. Februar steht auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00479/full/1450,/0/default.jpg}{S.~467}. Der Aufsatz endet auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00493/full/1450,/0/default.jpg}{S.~481}. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom Juni 1802}{nde-pallas180206-sources}\hypertarget{nde-pallas180206-sources}{}\zlabel{nde-pallas180206-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom Juni 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Auszug in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~212--216. Franz Xaver von Zach berichtet über die Entdeckung der Pallas durch Heinrich Wilhelm Matthias Olbers. Der Auszug enthält Rechnungen von Carl Friedrich Gauß und zitiert aus einem seiner Briefe.
\par\smallskip\noindent Von Zachs \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00607/full/1450,/0/default.jpg}{ursprünglicher Aufsatz}, Nr.~LX, erschien im Juniheft 1802 der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Band~V, S.~591--606. Der Auszug folgt S.~591--600 und setzt mit der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00624/full/1450,/0/default.jpg}{Ephemeride auf S.~606} wieder ein. Der Verweis auf den erfolglosen Ansatz einer Kreisbahn führt ins \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00498/full/1450,/0/default.jpg}{vorige Heft, S.~486}. Die Vergleiche der ersten und zweiten Bahnelemente mit Beobachtungen stehen auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00610/full/1450,/0/default.jpg}{S.~594} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00614/full/1450,/0/default.jpg}{S.~596}.
\par\smallskip\noindent Beim ersten Vergleich steht für Olbers’ Beobachtung vom 1. Mai in den \textit{Werken} der Unterschied der Rektaszension \(+20.0\). Im Zeitschriftendruck steht \(+5.0\). Der später angegebene Bahnbogen beträgt in den \textit{Werken} \(7^{\circ} 26^{\prime}\), im \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00611/full/1450,/0/default.jpg}{Zeitschriftendruck} \(7^{\circ} 23^{\prime}\). Die Übertragung folgt den Zahlen der \textit{Werke} und bewahrt auf S.~214 deren Wortlaut \textit{einfachen} in der Aussage zur Parallaxenrechnung. Die Auslassung vor der Ephemeride folgt dem Auszug nach dem Absatz auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00618/full/1450,/0/default.jpg}{S.~600}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom Juli 1802}{nde-pallas180207-sources}\hypertarget{nde-pallas180207-sources}{}\zlabel{nde-pallas180207-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom Juli 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Auszug in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~217--220. Franz Xaver von Zach berichtet über die von Heinrich Wilhelm Matthias Olbers entdeckte Pallas. Der Auszug enthält Rechnungen von Gauß und zitiert seinen Brief vom 26. Juni.
\par\smallskip\noindent Von Zachs \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00077/full/1450,/0/default.jpg}{ursprünglicher Aufsatz}, Nr.~X, erschien in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Band~VI, Juli 1802, S.~71--96. Der Auszug beginnt mit dem \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00086/full/1450,/0/default.jpg}{Brief auf S.~80}, setzt mit den dritten Bahnelementen auf S.~83 wieder ein und endet mit der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00100/full/1450,/0/default.jpg}{Erörterung der Durchmesser auf S.~94--95}.
\par\smallskip\noindent Im \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00090/full/1450,/0/default.jpg}{Zeitschriftendruck, S.~84}, wird für die mittlere Bewegung der Ceres auf die Elemente VII verwiesen. Die Unterschiede der Rektaszension am 5. und 7. April sind dort \(+0{,}7\) und \(0\). In den \textit{Werken} stehen IV sowie \(+0.\) und \(0.7\). Beide Übertragungen folgen den \textit{Werken}.
\par\smallskip\noindent Der im Brief angeführte Aufsatz von \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00562/full/1450,/0/default.jpg}{Prof.\ Wurm} behandelt die Planetenmassen (Juni 1802, S.~546--570). Der eigenständige Aufsatz von \href{https://doi.org/10.1098/rstl.1802.0010}{William Herschel} heißt \textit{Observations on the Two Lately Discovered Celestial Bodies} (1802, S.~213--232).
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom August 1802}{nde-pallas180208-sources}\hypertarget{nde-pallas180208-sources}{}\zlabel{nde-pallas180208-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom August 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem deutschen Auszug in Carl Friedrich Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~221--222. Franz Xaver von Zach berichtet über Pallas und zitiert Carl Friedrich Gauß und Heinrich Wilhelm Matthias Olbers.
\par\smallskip\noindent Von Zachs \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00195/full/1450,/0/default.jpg}{ursprünglicher Aufsatz}, Nr.~XVIII, erschien in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde} (Gotha, Becker), Band~VI, August 1802, S.~187--196. Der Auszug beginnt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00200/full/1450,/0/default.jpg}{S.~192} mit den Meldungen aus Vilna, Prag, Kremsmünster und Padua. Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00201/full/1450,/0/default.jpg}{Mailänder Vergleich} verweist auf die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00079/full/1450,/0/default.jpg}{Beobachtungen im Juliheft, S.~73}. Die Fortsetzung der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00091/full/1450,/0/default.jpg}{Ephemeride} aus dem Juliheft steht im Zeitschriftendruck auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00204/full/1450,/0/default.jpg}{S.~196}. An ihrer Stelle steht in den \textit{Werken} eine Bemerkung des Herausgebers in eckigen Klammern.
\par\smallskip\noindent Die Zeitschriftentabellen enthalten keine Spalten für die mittlere Zeit. Für den letzten Deklinationsunterschied im Mailänder Vergleich steht in der Zeitschrift \(+1{,}4\), in den \textit{Werken} \(-1.4\). In der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00202/full/1450,/0/default.jpg}{Bremer Tabelle} ist die zweite berechnete Spalte in der Zeitschrift mit nördlicher Deklination überschrieben. In den \textit{Werken} sind beide berechneten Spalten mit Rektaszension überschrieben. Die Übertragungen folgen jeweils den \textit{Werken}.
\par\smallskip\noindent \href{https://doi.org/10.1098/rstl.1802.0010}{William Herschels Aufsatz}, S.~216--217, beschreibt seine Beobachtungen vom 22. April. Eine eigenständige englische Übertragung eines Teils der Erörterung der Durchmesser findet sich bei \href{https://doi.org/10.1007/978-3-319-07614-0_14}{Clifford J.\ Cunningham und Wayne Orchiston, Abschnitt~6.2}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Brief an Bode vom September 1802}{nde-bode18020910-sources}\hypertarget{nde-bode18020910-sources}{}\zlabel{nde-bode18020910-sources}
\begin{center}\textbf{Quellen zu Gauß’ Brief an Bode vom September 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ an Johann Elert Bode vom 10. September 1802 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~223.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00237/full/1450,/0/default.jpg}{Erstdruck} steht auf S.~227--229 in Bodes \href{https://wwwadd.zah.uni-heidelberg.de/publikationen/baj/baj1805/baj1805.htm}{\textit{Astronomischem Jahrbuch für das Jahr 1805}} (Berlin, 1802). Der Brief gibt die Elemente für die Pallas-Ephemeride an, erörtert die Lichtstärke des Planeten und enthält eine Anmerkung zu den Vorhersagen nach den Elementen III. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00238/full/1450,/0/default.jpg}{Fußnote auf S.~228} ist im Jahrbuch mit G. unterzeichnet.
\par\smallskip\noindent Das Jahrbuch druckt die Ephemeride mit den \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00239/full/1450,/0/default.jpg}{Oppositionszeiten auf S.~229}. In den \textit{Werken} steht eine Beschreibung der Ephemeride in eckigen Klammern. Die beiden Zeilen zur Opposition sind dort abgedruckt. Beide Übertragungen folgen dem Umfang der \textit{Werke} und bewahren die Zahlen der Neigungszeile ohne Einheitenzeichen.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate des Jahrbuchs stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom Juni 1802}{nde-ceres180206-sources}\hypertarget{nde-ceres180206-sources}{}\zlabel{nde-ceres180206-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom Juni 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht über Ceres in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~224. Von Zach berichtet über Gauß’ Vergleich mit den Beobachtungen und über seine Berechnung der Opposition.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00592/full/1450,/0/default.jpg}{Erstdruck vom Juni 1802} steht als Beitrag LIX in der \textit{Monatlichen Correspondenz}, Band~V, S.~576--590. Der Auszug in den \textit{Werken} reicht vom Absatz über Gauß’ Vergleich und der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00598/full/1450,/0/default.jpg}{Tabelle mit zwölf Zeilen auf S.~582} bis zum \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538597_00599/full/1450,/0/default.jpg}{Absatz über die Opposition auf S.~583}.
\par\smallskip\noindent Die Tabelle der \textit{Werke} enthält eine Spalte für die mittlere Seeberger Zeit und bezeichnet die Unterschiede mit R—B. Für den 1. und 2. April stehen dort die berechneten Deklinationen \(18\ 3\ 20.6\) und \(18\ 5\ 6.2\), im Zeitschriftendruck dagegen \(18\ 3\ 20{,}0\) und \(18\ 5\ 0{,}2\). Für den 5. April lautet die berechnete Rektaszension \(179\ 40\ 15.6\) in den \textit{Werken} und \(179\ 40\ 15{,}0\) in der Zeitschrift. Die Übertragung folgt den \textit{Werken}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom Oktober 1802}{nde-ceres180210-sources}\hypertarget{nde-ceres180210-sources}{}\zlabel{nde-ceres180210-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom Oktober 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht über Ceres in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~224--225. Von Zach zitiert Johann Friedrich Wurm und stellt Carl Friedrich Gauß’ Berechnung der Störungen der Ceres durch Jupiter vor. Mit dem lateinischen \textit{quid pro quo} meint Wurm eine Verwechslung.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00392/full/1450,/0/default.jpg}{Erstdruck vom Oktober 1802} steht als Beitrag XXXVIII in der \textit{Monatlichen Correspondenz}, Band~VI, S.~382--389. Der Auszug in den \textit{Werken} entspricht dem \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00397/full/1450,/0/default.jpg}{Text und den Jahreswerten auf S.~387} und den \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00398/full/1450,/0/default.jpg}{periodischen Gleichungen auf S.~388}.
\par\smallskip\noindent Der Erstdruck bezeichnet \(0{,}000005909\) als jährliche Zunahme der Exzentrizität. In den \textit{Werken} heißt es jährliche Abnahme mit dem Wert \(0.000005909\). Das Argument des Längenterms \(+56{,}69\) endet in der Zeitschrift mit \(11^{\circ}\ 24^{\prime}\ 1^{\prime}\), die entsprechende Angabe in den \textit{Werken} lautet \(11\ 24\ 1^{\prime\prime}\). Beim Term \(+0{,}0002469\) des Radiusvektors steht in der Zeitschrift \(23^{\circ}\ 42^{\prime}\ 43^{\prime\prime}\), in den \textit{Werken} \(23\ 42\ 53^{\prime\prime}\). Beide Übertragungen folgen den \textit{Werken}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom Oktober 1802}{nde-pallas180210-sources}\hypertarget{nde-pallas180210-sources}{}\zlabel{nde-pallas180210-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom Oktober 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht über Pallas in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~226--227. Von Zach beschreibt Gauß’ vierte Korrektur der Bahnelemente und die daraus berechnete Ephemeride. Der Auszug enthält sechs Werte für die Lichtstärke und den Vergleich zweier vorausberechneter Positionen.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00400/full/1450,/0/default.jpg}{Erstdruck vom Oktober 1802} steht als Beitrag XXXIX in der \textit{Monatlichen Correspondenz}, Band~VI, S.~390--396. Der Auszug in den \textit{Werken} reicht von \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00403/full/1450,/0/default.jpg}{Gauß’ vierter Korrektur auf S.~393} bis zum \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00406/full/1450,/0/default.jpg}{Vergleich und dem Absatz über die Opposition auf S.~396}.
\par\smallskip\noindent Die Zeitschrift druckt die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00404/full/1450,/0/default.jpg}{sieben Angaben zu den Elementen IV auf S.~394} und die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00405/full/1450,/0/default.jpg}{Ephemeride auf S.~395}. In den \textit{Werken} stehen ein Verweis auf den Septemberbrief an Bode und eine Beschreibung der Ephemeride in eckigen Klammern. Die Tabelle der Zeitschrift gibt für die tägliche Bewegung \(769{,}^{\prime\prime}726\) an und beendet die Angabe zum Aphel mit 41. Im angeführten Brief stehen \(769^{\prime\prime}7263\) und am Ende der Angabe zum Aphel \(42^{\prime\prime}\). Im Vergleich der \textit{Werke} kommen aus der Handschrift zwei Spalten für die Elemente V und am Schluss die Angabe der Opposition nach V hinzu.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom November 1802}{nde-ceres180211-sources}\hypertarget{nde-ceres180211-sources}{}\zlabel{nde-ceres180211-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom November 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Ceres-Bericht vom November 1802 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~227--230. Von Zach berichtet über Gauß’ Rechnungen und zitiert seine abschließende Bemerkung. Die Herausgeber der \textit{Werke} fügen einen Auszug aus einem früheren Bericht über Barnaba Orianis Rechnungen in eckigen Klammern ein.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00506/full/1450,/0/default.jpg}{Erstdruck vom November} steht als Beitrag LI in der \textit{Monatlichen Correspondenz}, Band~VI, S.~492--498. Die Fassung der \textit{Werke} beruht auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00509/full/1450,/0/default.jpg}{S.~495}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00512/full/1450,/0/default.jpg}{498} des Novemberbeitrags und auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00073/full/1450,/0/default.jpg}{S.~67}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00074/full/1450,/0/default.jpg}{68} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00076/full/1450,/0/default.jpg}{70} des Julibeitrags. Die Gleichungen für Radiusvektor und Breite stehen im Novemberheft auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00510/full/1450,/0/default.jpg}{S.~496}.
\par\smallskip\noindent Eine Fußnote auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00509/full/1450,/0/default.jpg}{S.~495} berichtigt einen Schreibfehler im Oktoberheft (S.~387). Gemeint ist eine Abnahme der Exzentrizität. Das Novemberheft druckt \(-230^{\prime\prime}00\) als ersten Koeffizienten der Länge und \(0^{\prime\prime}38\) ohne Vorzeichen für die jährliche Abnahme der Neigung. In den \textit{Werken} stehen \(-231^{\prime\prime}00\) und \(+0^{\prime\prime}38\). Die Übertragung folgt der Lesart der \textit{Werke}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom November 1802}{nde-pallas180211-sources}\hypertarget{nde-pallas180211-sources}{}\zlabel{nde-pallas180211-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom November 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Pallas-Bericht vom November 1802 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~230--231. Der Auszug enthält von Zachs Erwiderung auf William Herschel und zitiert Gauß’ Brief vom 16. Oktober über die Einordnung von Ceres und Pallas und die Regel für die Abstände der Planeten.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00513/full/1450,/0/default.jpg}{Erstdruck} steht als Beitrag LII in der \textit{Monatlichen Correspondenz}, Band~VI, S.~499--505. Der Auszug reicht von der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00516/full/1450,/0/default.jpg}{Mitteilung über Herschels Sonderdruck auf S.~502} bis zum \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00519/full/1450,/0/default.jpg}{Ende des Gauß-Zitats auf S.~505}. Der Sonderdruck ist Herschels \href{https://doi.org/10.1098/rstl.1802.0010}{\textit{Observations on the Two Lately Discovered Celestial Bodies}}. Auf der von Gauß angeführten \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538595_00604/full/1450,/0/default.jpg}{Seite vom Juni 1801} steht die numerische Regel, deren allgemeine Form Wurm zugeschrieben wird. Die Herausgeber der \textit{Werke} fügen den Verweis auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538319_00180/full/1450,/0/default.jpg}{Wurms Erörterung im \textit{Astronomischen Jahrbuch} für 1790, S.~168} hinzu.
\par\smallskip\noindent Eine frühere englische Wiedergabe eines Teils von Gauß’ Brief steht in Alexander von Humboldts \href{https://www.geology.19thcenturyscience.org/books/1858-Humboldt-Cosmos/Vol-IV/PDFpages/1858-Humboldt-Cosmos-IV-0118.pdf}{\textit{Cosmos}, Band~IV, S.~118}, übersetzt von E.~C. Otté und B.~H. Paul (\href{https://www.geology.19thcenturyscience.org/books/1858-Humboldt-Cosmos/Vol-IV/PDFpages/1858-Humboldt-Cosmos-IV-0002.pdf}{New York, Harper \& Brothers, 1858}). In diesem Auszug fehlt \(4+24\). Die vorliegende Übertragung gibt die ganze Folge und die ganze Passage nach den \textit{Werken} wieder. David C. Bossard erstellte die digitale Fassung von \textit{Cosmos} im Dezember 2005.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift und des Jahrbuchs stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über den Merkurdurchgang von 1802}{nde-mercur18021103-sources}\hypertarget{nde-mercur18021103-sources}{}\zlabel{nde-mercur18021103-sources}
\begin{center}\textbf{Quellen zum Bericht über den Merkurdurchgang von 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht über Gauß’ Beobachtungen in Braunschweig in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~231--232. Der Auszug enthält die Zeiten beider Berührungen beim Austritt, die mittleren Zeiten in einem Handschriftenauszug in eckigen Klammern und fünf Beobachtungen der Rektaszensionsdifferenz zwischen Sonne und Merkur.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00581/full/1450,/0/default.jpg}{Erstdruck} steht als Beitrag LXIII in der \textit{Monatlichen Correspondenz}, Band~VI, S.~567--575. Der Auszug reicht von \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00584/full/1450,/0/default.jpg}{Gauß’ Beobachtungen auf S.~570} bis zu \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00585/full/1450,/0/default.jpg}{seiner Tabelle auf S.~571}. Die Überschrift in den \textit{Werken} nennt den 3. November 1802. Die Zeitschrift nennt in der Überschrift den 8. November, der Handschriftenauszug in den \textit{Werken} den 9. November. Die Überschrift und das Datum der Handschrift folgen den \textit{Werken}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom Dezember 1802}{nde-pallas180212-sources}\hypertarget{nde-pallas180212-sources}{}\zlabel{nde-pallas180212-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom Dezember 1802}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Pallas-Bericht vom Dezember 1802 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~232--234. Er enthält Gauß’ Vergleich mit Orianis Beobachtungen, die fünfte Fassung der Elemente, den Vergleich mit Messiers letzter Beobachtung und die Angaben zur Lichtstärke.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00593/full/1450,/0/default.jpg}{Erstdruck} steht als Beitrag LXV in der \textit{Monatlichen Correspondenz}, Band~VI, S.~579--583. Der Auszug beginnt mit dem \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00594/full/1450,/0/default.jpg}{Vergleich auf S.~580} und setzt sich mit den \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00595/full/1450,/0/default.jpg}{Elementen V auf S.~581} und dem \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00596/full/1450,/0/default.jpg}{Vergleich mit Messier auf S.~582} fort. Die Zeitschrift druckt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00597/full/1450,/0/default.jpg}{S.~583 die vollständige Ephemeride und vier Lichtstärken}. Die \textit{Werke} beschreiben die Ephemeride in eckigen Klammern und geben eine Handschriftenlesart zur Lichtstärke im April und vier weitere Lichtstärken an.
\par\smallskip\noindent Der Bericht verweist auf die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00404/full/1450,/0/default.jpg}{Elemente IV} und die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00405/full/1450,/0/default.jpg}{frühere Ephemeride} im Oktoberheft und auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00516/full/1450,/0/default.jpg}{Messiers Beobachtung} im Novemberheft.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief an Bode vom 3. März 1803}{nde-bode18030303-sources}\hypertarget{nde-bode18030303-sources}{}\zlabel{nde-bode18030303-sources}
\begin{center}\textbf{Quellen zum Brief an Bode vom 3. März 1803}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ Brief an Johann Elert Bode vom 3. März 1803 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~234--235. Gauß vergleicht Olbers’ Beobachtungen nach der Wiederauffindung der Pallas mit den Elementen für die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00597/full/1450,/0/default.jpg}{Ephemeride vom Dezember 1802}. Anschließend gibt er vorläufig verbesserte Elemente und einen neuen Vergleich an.
\par\smallskip\noindent Der Erstdruck im \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00189/full/1450,/0/default.jpg}{\textit{Astronomischen Jahrbuch für 1806}, S.~179} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00190/full/1450,/0/default.jpg}{S.~180} (Berlin, 1803), nennt Pallas im Titel. In seiner ersten Vergleichstafel fehlen die mittleren Bremer Zeiten. Seine Fußnote verweist auf das \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538334_00238/full/1450,/0/default.jpg}{\textit{Astronomische Jahrbuch für 1805}, S.~228}. Der Brief in den \textit{Werken} enthält einen Verweis in eckigen Klammern auf S.~233 des Bandes.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Jahrbücher und der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Tafeln für die Störungen der Ceres}{nde-ceresstoerungen180303-sources}\hypertarget{nde-ceresstoerungen180303-sources}{}\zlabel{nde-ceresstoerungen180303-sources}
\begin{center}\textbf{Quellen zu den Tafeln für die Störungen der Ceres}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ Brief an Franz Xaver von Zach vom 26. Dezember 1802, den vier nummerierten Anmerkungen und den fünf Tafeln in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~235--243. Der Brief erläutert, wie sich die Störungen der Länge, des Radiusvektors und der Breite durch Jupiter zusammenfassen lassen. Brief und Tafeln behalten ihre jeweilige Nummerierung.
\par\smallskip\noindent Der Brief erschien im März 1803 als Beitrag XXXIII der \textit{Monatlichen Correspondenz}, beginnend auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00275/full/1450,/0/default.jpg}{S.~259}. Gauß führt das Verfahren auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00276/full/1450,/0/default.jpg}{S.~260} ein, gibt die Formeln auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00277/full/1450,/0/default.jpg}{S.~261} an und schließt den Brief auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00278/full/1450,/0/default.jpg}{S.~262}. Die Zeitschrift druckt den \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00279/full/1450,/0/default.jpg}{Tafeltitel und die vier Anmerkungen auf S.~263}. Auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00280/full/1450,/0/default.jpg}{S.~264 beginnt Tafel I}.
\par\smallskip\noindent Gauß verweist auf seinen \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00512/full/1450,/0/default.jpg}{früheren Brief, Band~VI, S.~498}, und auf die Formeln für die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00509/full/1450,/0/default.jpg}{Länge} und die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00510/full/1450,/0/default.jpg}{Breite} im Novemberheft 1802.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Pallas-Berichten vom April, Mai und Juni 1803}{nde-pallas18030406-sources}\hypertarget{nde-pallas18030406-sources}{}\zlabel{nde-pallas18030406-sources}
\begin{center}\textbf{Quellen zu den Pallas-Berichten vom April, Mai und Juni 1803}\end{center}
\noindent Diese KI-Übertragungen in heutiges Deutsch folgen zwei Auszügen aus den Berichten von Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~244. Beide Berichte beschreiben Gauß’ Vergleich berechneter Positionen der Pallas mit Beobachtungen von Heinrich Wilhelm Olbers.
\par\smallskip\noindent Für April und Mai geben die \textit{Werke} einen Hinweis zum Aprilbeitrag (XLIV, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00387/full/1450,/0/default.jpg}{S.~369--375}) in eckigen Klammern und einen Abschnitt aus dem Maibeitrag (LIV, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00486/full/1450,/0/default.jpg}{S.~466--469}). Der Aprilbericht gibt die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00392/full/1450,/0/default.jpg}{Elemente VI auf S.~374} an und steht in Zusammenhang mit dem \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00189/full/1450,/0/default.jpg}{Brief an Bode vom 3. März 1803}. Der Maiauszug enthält den \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00488/full/1450,/0/default.jpg}{Vergleich auf S.~468} und die Angabe zur Fortsetzung der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538598_00597/full/1450,/0/default.jpg}{Ephemeride vom Dezember 1802}. Die Zeitschrift druckt die vollständige Fortsetzung auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00489/full/1450,/0/default.jpg}{S.~469}. Der Juniauszug entspricht dem Vergleich auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00584/full/1450,/0/default.jpg}{S.~560} am Ende des Beitrags LXV (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538599_00580/full/1450,/0/default.jpg}{S.~556--560}). Beide Tafeln der \textit{Werke} geben mittlere Bremer Zeiten an.
\par\smallskip\noindent Eine zeitgenössische englische Fassung des Aprilberichts, \href{https://upload.wikimedia.org/wikipedia/commons/d/d6/The_philosophical_magazine._Volume_16%2C_1803._%28IA_s2id13415870%29.pdf#page=53}{„On the new Planet Pallas“, Baron von Zach zugeschrieben}, erschien in \textit{The Philosophical Magazine}, Band~16, Nr.~61 (1803), S.~49--52. Der Beitrag nennt keinen Übersetzer. Grundlage der vorliegenden Übertragungen ist der deutsche Text der \textit{Werke}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der deutschen Zeitschrift stammen von der Bayerischen Staatsbibliothek. Das Digitalisat der englischen Zeitschrift stammt aus dem Internet Archive, vermittelt über Wikimedia Commons.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom Juli 1803}{nde-pallas180307-sources}\hypertarget{nde-pallas180307-sources}{}\zlabel{nde-pallas180307-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom Juli 1803}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus dem Pallas-Bericht von Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~245. Der Auszug entspricht dem letzten Absatz und der letzten Tabelle des Beitrags VII im Juliheft der \textit{Monatlichen Correspondenz}, Band~VIII (1803), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00096/full/1450,/0/default.jpg}{S.~90--93}, auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00099/full/1450,/0/default.jpg}{S.~93}. Die Tabelle der \textit{Werke} gibt die mittleren Bremer Zeiten an und bezeichnet die Unterschiede mit R—B. Die Beobachtungen stammen von Heinrich Wilhelm Olbers, der Vergleich mit den Elementen VI von Carl Friedrich Gauß.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom September und Oktober 1803}{nde-ceres18030910-sources}\hypertarget{nde-ceres18030910-sources}{}\zlabel{nde-ceres18030910-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom September und Oktober 1803}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus dem Bericht von Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~245--246. Der Abschnitt über die verbesserten Elemente und die beiden Tabellen entsprechen \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00298/full/1450,/0/default.jpg}{S.~290} des Beitrags XXXII, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00296/full/1450,/0/default.jpg}{S.~288--291}, im Septemberheft der \textit{Monatlichen Correspondenz}, Band~VIII (1803). Die drei Beobachtungen von Giuseppe Piazzi stehen im \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00100/full/1450,/0/default.jpg}{Juliheft, S.~94}. Die Tabelle der \textit{Werke} gibt die mittleren Zeiten in Palermo an und bezeichnet die Unterschiede mit R—B.
\par\smallskip\noindent Der Absatz in eckigen Klammern in den \textit{Werken} beschreibt die von Carl Friedrich Gauß berechnete und im Beitrag XLIII, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00379/full/1450,/0/default.jpg}{S.~369--371} des Oktoberhefts, gedruckte Ephemeride. Sie steht auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00380/full/1450,/0/default.jpg}{S.~370} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00381/full/1450,/0/default.jpg}{S.~371}. Clifford Cunningham gibt den Oktoberbeitrag in \href{https://doi.org/10.1007/978-3-319-28815-4_10}{„The Scientific Papers on Ceres“} (2016), S.~364--365, auf Englisch wieder und zeigt die Ephemeride in Abb.~10.68 und~10.69.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres- und Pallas-Bericht vom März 1804}{nde-cerespallas180403-sources}\hypertarget{nde-cerespallas180403-sources}{}\zlabel{nde-cerespallas180403-sources}
\begin{center}\textbf{Quellen zum Ceres- und Pallas-Bericht vom März 1804}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus dem Bericht von Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~246--247. Der Bericht beginnt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00260/full/1200,/0/default.jpg}{S.~246} als Beitrag XXV im Märzheft 1804 der \textit{Monatlichen Correspondenz}, Band~IX. Gauß’ Ephemeride für Pallas steht auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00261/full/1450,/0/default.jpg}{S.~247}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00262/full/1450,/0/default.jpg}{S.~248} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00263/full/1450,/0/default.jpg}{S.~249}. Die \textit{Werke} beschreiben die Ephemeride in eckigen Klammern und geben die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00264/full/1450,/0/default.jpg}{Elemente und den Schlussabsatz auf S.~250} wieder. Die Liste der Sterne aus Piazzis Katalog beginnt in der Zeitschrift auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538601_00265/full/1250,/0/default.jpg}{S.~251}.
\par\smallskip\noindent Der Bericht verweist auf Gauß’ \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00380/full/1450,/0/default.jpg}{Ceres-Ephemeride vom Oktober 1803}, die Ankündigung von Karl Ludwig Hardings \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00547/full/1450,/0/default.jpg}{Karte des Laufs der Ceres} im Dezember und die zugehörigen \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538600_00548/full/1450,/0/default.jpg}{Vergleichssterne für Ceres}. Johann Elert Bodes Ephemeride für Pallas beginnt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538335_00101/full/1450,/0/default.jpg}{S.~91 des \textit{Astronomischen Jahrbuchs für 1806}}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift und des Jahrbuchs stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Kometenbericht vom Mai 1804}{nde-comet180405-sources}\hypertarget{nde-comet180405-sources}{}\zlabel{nde-comet180405-sources}
\begin{center}\textbf{Quellen zum Kometenbericht vom Mai 1804}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus dem Bericht von Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~247--248. Der Bericht erschien als Beitrag LIV im Maiheft 1804 der \textit{Monatlichen Correspondenz}, Band~IX, \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=468}{S.~432}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=469}{S.~433}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=470}{S.~434} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=471}{S.~435}. Von Zach berichtet über Beobachtungen von Heinrich Wilhelm Matthias Olbers, Jean-Louis Pons, Alexis Bouvard und Charles Messier und gibt die von Carl Friedrich Gauß bestimmten parabolischen Elemente und seine Berechnung wieder. Das auf S.~385 angeführte Verfahren stammt aus Gauß’ \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=421}{\textit{Einige Bemerkungen zur Vereinfachung der Rechnung für die geocentrischen Oerter der Planeten}}, auch in den \textit{Werken}, Band~VI, S.~94.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Briefen an Bode über Juno von 1804}{nde-bodejuno1804-sources}\hypertarget{nde-bodejuno1804-sources}{}\zlabel{nde-bodejuno1804-sources}
\begin{center}\textbf{Quellen zu Gauß’ Briefen an Bode über Juno von 1804}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt den Auszügen aus Carl Friedrich Gauß’ Briefen an Johann Elert Bode vom 30. September und 12. November 1804 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~248--250. Bode druckte die Auszüge unter dem Titel \textit{Beobachtung der Juno und Elemente ihrer Bahn, von Hr. Doct. Gauß in Braunschweig} im \textit{Astronomischen Jahrbuch für das Jahr 1808}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=197}{S.~187}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=198}{S.~188}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=199}{S.~189} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=200}{S.~190}. Das \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=7}{Titelblatt} des Jahrbuchs für 1808 nennt Berlin, 1805, als Erscheinungsort und Erscheinungsjahr. Herausgeber war Johann Elert Bode.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate des Jahrbuchs stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Hardings Entdeckung vom Oktober 1804}{nde-harding1804-sources}\hypertarget{nde-harding1804-sources}{}\zlabel{nde-harding1804-sources}
\begin{center}\textbf{Quellen zum Bericht über Hardings Entdeckung vom Oktober 1804}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem vollständigen Auszug aus dem Bericht von Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~250--253. Von Zach berichtet über die Entdeckung von Karl Ludwig Harding und zitiert Carl Friedrich Gauß und Heinrich Wilhelm Matthias Olbers. Der ursprüngliche Bericht erschien als Beitrag XXXI im Oktoberheft 1804 der \textit{Monatlichen Correspondenz}, Band~X, S.~371--385. Die Überschrift des Auszugs stammt von \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=385}{S.~371}. Die entsprechende Textpassage erstreckt sich von \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=393}{S.~379} bis \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=399}{S.~385}.
\par\smallskip\noindent Olbers verweist auf \href{https://archive.org/download/histoireclestef00lalagoog/page/n146.jpg}{S.~119} und \href{https://archive.org/download/histoireclestef00lalagoog/page/n158.jpg}{S.~131} der von Jérôme de Lalande herausgegebenen \href{https://archive.org/download/histoireclestef00lalagoog/page/n12.jpg}{\textit{Histoire céleste française}}, Band~I (Paris, Imprimerie de la République, Jahr IX [1801]). \href{https://catalogue.bnf.fr/ark:/12148/cb30722242z}{Katalog der Bibliothèque nationale de France}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek. Das von Google digitalisierte Exemplar des Sternkatalogs ist im Internet Archive zugänglich.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Bericht über den neuen Planeten vom Oktober 1804}{nde-nachrichten1804-sources}\hypertarget{nde-nachrichten1804-sources}{}\zlabel{nde-nachrichten1804-sources}
\begin{center}\textbf{Quellen zu Gauß’ Bericht über den neuen Planeten vom Oktober 1804}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ Bericht in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~253--256. Das \href{https://digipress.digitale-sammlungen.de/view/bsb10531607_00329_u001}{\textit{Braunschweigische Magazin}}, Stück~40 vom 6. Oktober 1804, nennt Gauß als Verfasser in \href{https://www.digitale-sammlungen.de/en/view/bsb10531607?page=329}{Sp.~621}. Der Erstdruck endet mit einer Ephemeride in \href{https://www.digitale-sammlungen.de/en/view/bsb10531607?page=332}{Sp.~628}. Die Werkausgabe verweist auf die \hyperlink{native-258}{Ephemeride in Franz Xaver von Zachs Bericht auf S.~253}.
\par\smallskip\noindent Karl Ludwig Harding entdeckte Juno. Der von Harding verwendete Sternkatalog war Jérôme de Lalandes \href{https://archive.org/download/histoireclestef00lalagoog/page/n12.jpg}{\textit{Histoire céleste française}} (Paris, 1801). Gauß nennt Michel Lefrançais Lalande für seine Beobachtungen und John Flamsteed für dessen Sternverzeichnis.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Juno-Bericht vom November 1804}{nde-juno180411-sources}\hypertarget{nde-juno180411-sources}{}\zlabel{nde-juno180411-sources}
\begin{center}\textbf{Quellen zum Juno-Bericht vom November 1804}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~256--258. Der ursprüngliche Bericht \textit{Fortgesetzte Nachrichten über den neuen Harding’schen Planeten Juno} erschien als Beitrag XXXVIII der \textit{Monatlichen Correspondenz}, Band~X, November 1804, \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=477}{S.~463}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=485}{471}. Der Auszug beginnt mit dem Vergleichsstern auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=480}{S.~466}. Er zitiert Carl Friedrich Gauß zu seiner zweiten Bestimmung der Elemente und Heinrich Wilhelm Matthias Olbers zu seiner Hypothese, bei der die von Barnaba Oriani berechneten Verschiebungen der Aphelien zur Sprache kommen. Gauß’ Vergleichstabelle steht auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=483}{S.~469}. Die Werkausgabe beschreibt die Ephemeride von \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=484}{S.~470} in eckigen Klammern.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Mitteilung über die Sternbedeckung}{nde-occultation1804-sources}\hypertarget{nde-occultation1804-sources}{}\zlabel{nde-occultation1804-sources}
\begin{center}\textbf{Quellen zur Mitteilung über die Sternbedeckung}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt der Mitteilung in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~258, über die von Carl Friedrich Gauß am 16. Oktober 1804 in Braunschweig beobachtete Bedeckung eines Sterns in den Fischen. In der \textit{Monatlichen Correspondenz}, Band~X, November 1804, ist dies die zweite Beobachtung in Beitrag XLI auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=495}{S.~481}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Das Digitalisat der Zeitschrift stammt von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Juno-Bericht vom Dezember 1804}{nde-juno180412-sources}\hypertarget{nde-juno180412-sources}{}\zlabel{nde-juno180412-sources}
\begin{center}\textbf{Quellen zum Juno-Bericht vom Dezember 1804}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~258--260. Die entsprechende Passage in \textit{Ueber die Juno}, Beitrag LII der \textit{Monatlichen Correspondenz}, Band~X, Dezember 1804, beginnt auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=566}{S.~552} und reicht bis zu den Seeberger Beobachtungen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=569}{S.~555}.
\par\smallskip\noindent Von Zach zitiert Carl Friedrich Gauß zu den dritten Elementen. Die Tabellen enthalten unter anderem Beobachtungen, die von Zach auf dem Seeberg und Nevil Maskelyne in Greenwich anstellten. Die Zeitschrift enthält die Vergleichstabellen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=567}{S.~553} und die Ephemeride auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=568}{S.~554}. Die Werkausgabe beschreibt die Ephemeride in eckigen Klammern.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Juno-Bericht vom Februar 1805}{nde-juno180502-sources}\hypertarget{nde-juno180502-sources}{}\zlabel{nde-juno180502-sources}
\begin{center}\textbf{Quellen zum Juno-Bericht vom Februar 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~260--261. Die entsprechende Passage in \textit{Ueber die Juno}, Beitrag XVII der \textit{Monatlichen Correspondenz}, Band~XI, Februar 1805, reicht von \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=195}{S.~185} bis \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=198}{S.~188}.
\par\smallskip\noindent Carl Friedrich Gauß berechnete die vierten Elemente der Juno aus eigenen Beobachtungen und Beobachtungen von Wilhelm Olbers. Der im Bericht besprochene Stern steht auf \href{https://archive.org/download/histoireclestef00lalagoog/page/n162.jpg}{S.~135} in Jérôme de Lalandes \textit{Histoire céleste française} (Paris, Jahr IX [1801]).
\par\smallskip\noindent Die Anmerkung der Werkausgabe verweist auf die \hyperlink{native-111}{auf S.~106 abgedruckten Vorschriften} und auf Gauß’ \hyperlink{native-124}{\textit{Der Zodiakus der Juno}}, erschienen im Märzheft auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=237}{S.~225--228}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Ceres-Bericht vom März 1805}{nde-ceres180503-sources}\hypertarget{nde-ceres180503-sources}{}\zlabel{nde-ceres180503-sources}
\begin{center}\textbf{Quellen zum Ceres-Bericht vom März 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~261--262. Die entsprechenden Passagen in \textit{Ueber die Ceres}, Beitrag XXVI der \textit{Monatlichen Correspondenz}, Band~XI, März 1805, stehen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=295}{S.~283} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=298}{S.~286}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=299}{287}.
\par\smallskip\noindent Carl Friedrich Gauß berechnete die zehnten Elemente. Friedrich Wilhelm Bessel lieferte die für die Ephemeride benötigten Sonnenpositionen. Von Zach verweist auf Bessels \textit{Berechnung der Harriot’schen und Torporley’schen Beobachtungen des Cometen von 1607} im Novemberheft von 1804, \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=439}{S.~425} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538602?page=440}{folgende}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Pallas-Bericht vom April 1805}{nde-pallas180504-sources}\hypertarget{nde-pallas180504-sources}{}\zlabel{nde-pallas180504-sources}
\begin{center}\textbf{Quellen zum Pallas-Bericht vom April 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~262--263. Die entsprechenden Passagen aus Beitrag XXXIII, \textit{Fortgesetzte Nachrichten über den neuen Haupt-Planeten Pallas}, erschienen im Aprilheft der \textit{Monatlichen Correspondenz}, Band~XI, auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=388}{S.~376}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=389}{S.~377}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=393}{S.~381} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=395}{S.~383}.
\par\smallskip\noindent Von Zach berichtet über die achten Elemente von Carl Friedrich Gauß, nennt die Beobachter und beschreibt Karl Ludwig Hardings Arbeit an einer Sternkarte. Die Ephemeride steht in der Zeitschrift auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=389}{S.~377} bis \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=392}{S.~380}. Die Werkausgabe beschreibt sie in eckigen Klammern und verweist auf den \hyperlink{native-267}{Ceres-Bericht auf S.~262}.
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate der Zeitschrift stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Juno-Bericht vom Mai 1805}{nde-juno180505-sources}\hypertarget{nde-juno180505-sources}{}\zlabel{nde-juno180505-sources}
\begin{center}\textbf{Quellen zum Juno-Bericht vom Mai 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~263--265. Der Bericht erschien als Beitrag XLII, \textit{Fortgesetzte Nachrichten über den neuen Haupt-Planeten Juno}, in der \textit{Monatlichen Correspondenz}, Band~XI, Mai 1805. Die Beobachtungen von Giuseppe Piazzi in Palermo stehen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=489}{S.~475}, der Vergleich und die fünften Elemente von Carl Friedrich Gauß auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=490}{S.~476}. Auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=491}{S.~477} stehen Gauß’ Beobachtung vom 20. Februar und der Anfang der Ephemeride. Die Zeitschrift berichtet auch über Beobachtungen von Barnaba Oriani und Wilhelm Olbers. Sie nennt Johann Karl Burckhardt als Urheber der Bahnelemente, die sie auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=496}{S.~482} nach dem \textit{Moniteur} vom 28. Dezember 1804 anführt.
\par\smallskip\noindent Piazzi beschreibt den Vollkreis in Buch~II seiner \href{https://www.e-rara.ch/zut/content/titleinfo/11884975}{\textit{Della specola astronomica de’ regi studi di Palermo}} (Palermo, 1792). Die in der Werkausgabe angeführten Elemente zur Berliner Zeit stehen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=280}{S.~270} in Johann Elert Bodes \href{https://www.digitale-sammlungen.de/en/view/bsb10538337?page=7}{\textit{Astronomischem Jahrbuch für das Jahr 1808}} (Berlin, 1805).
\par\smallskip\noindent Übertragung und Satz wurden mit KI erstellt. Die Digitalisate von Zeitschrift und Jahrbuch stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum ersten Kometen von 1805}{nde-comet1805-1-sources}\hypertarget{nde-comet1805-1-sources}{}\zlabel{nde-comet1805-1-sources}
\begin{center}\textbf{Quellen zum ersten Kometen von 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~265--266. Der Bericht erschien als Beitrag~V in der \textit{Monatlichen Correspondenz}, Band~XIII, Januar 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=87}{S.~79--83}. Auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=90}{S.~82}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=91}{83} wird Carl Friedrich Gauß’ Brief vom 5. Dezember zitiert. Er behandelt die Beobachtungen von Johann Sigismund Gottfried Huth, Jacques-Joseph Thulis und Wilhelm Olbers sowie die von Friedrich Wilhelm Bessel berechneten Elemente. Die Beobachtungen von Thulis in Marseille stehen im Novemberheft 1805, Band~XII, auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538604?page=518}{S.~502}. Übertragung und Satz wurden mit KI erstellt. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum zweiten Kometen von 1805}{nde-comet1805-2-sources}\hypertarget{nde-comet1805-2-sources}{}\zlabel{nde-comet1805-2-sources}
\begin{center}\textbf{Quellen zum zweiten Kometen von 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~266. Der Bericht erschien als Beitrag~VI in der \textit{Monatlichen Correspondenz}, Band~XIII, Januar 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=91}{S.~83--91}. Der Auszug entspricht der Passage, die auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=96}{S.~88} mit Carl Friedrich Gauß’ Beobachtungen vom 8. Dezember beginnt. Auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=97}{S.~89} folgen seine parabolischen Elemente und Formeln, auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=98}{S.~90} seine Abstände und Lichtstärken. Die genannte Methode verweist auf Gauß’ Aufsatz vom Mai 1804 auf \hyperlink{native-99}{S.~94} und auf die zugehörigen Formeln in seinem Aufsatz zum Tierkreis der Juno auf \hyperlink{native-125}{S.~120} dieses Bandes. Übertragung und Satz wurden mit KI erstellt. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief von Gauß an Bode vom 14. März 1806}{nde-bode18060314-sources}\hypertarget{nde-bode18060314-sources}{}\zlabel{nde-bode18060314-sources}
\begin{center}\textbf{Quellen zum Brief von Gauß an Bode vom 14. März 1806}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Carl Friedrich Gauß’ Brief an Johann Elert Bode in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~267--269. Der Brief erschien erstmals in Bodes \textit{Astronomischem Jahrbuch für 1809} (Berlin, 1806), \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=147}{S.~137}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=148}{S.~138}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=149}{S.~139} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=150}{S.~140}. Die Werkausgabe verweist außerdem auf die Ceres-Beobachtungen in der \textit{Monatlichen Correspondenz}, Band~XIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=197}{S.~189}, und auf Gauß’ Bemerkungen zum Kometen von 1772, die Franz Xaver von Zach in Beitrag~XXIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=320}{S.~310--313}, insbesondere auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=321}{S.~311}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=322}{312}, mitteilt. Übertragung und Satz wurden mit KI erstellt. Die historischen Zeitschriften- und Jahrbuchdigitalisate stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Pallas und Juno vom März 1806}{nde-pallasjuno180603-sources}\hypertarget{nde-pallasjuno180603-sources}{}\zlabel{nde-pallasjuno180603-sources}
\begin{center}\textbf{Quellen zum Bericht über Pallas und Juno vom März 1806}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Auszug aus Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~269--270. Der Bericht erschien als Beitrag~XXIV, \textit{Fortgesetzte Nachrichten über die neuen Planeten}, in der \textit{Monatlichen Correspondenz}, Band~XIII, März 1806, auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=323}{S.~313}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=324}{S.~314} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=325}{S.~315}. Die vier Beobachtungen der Pallas und die zwei der Juno auf S.~314 der Zeitschrift stehen in der Werkausgabe auf S.~267 im \hyperlink{native-272}{Brief von Gauß an Bode}. Der Bericht zitiert Carl Friedrich Gauß zu den Störungen und zu den Schwierigkeiten bei der Beobachtung der Juno. Übertragung und Satz wurden mit KI erstellt. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief über den zweiten Kometen von 1805}{nde-cometletter18060520-sources}\hypertarget{nde-cometletter18060520-sources}{}\zlabel{nde-cometletter18060520-sources}
\begin{center}\textbf{Quellen zum Brief über den zweiten Kometen von 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ vom 20. Mai 1806 an Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~270--275. Der Brief erschien in der \textit{Monatlichen Correspondenz}, Band~XIV, Juli 1806, Beitrag~VIII, Teil~2, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=85}{S.~75}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=96}{86}. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek. Die Zeitspalte und die eckige Klammer zur Ortszeit folgen der Werkausgabe, in der auf S.~273 \textit{dasss} steht.
\par\medskip
Gauß verweist auf Jérôme Lalandes \textit{Histoire céleste française} (Paris, 1801), \href{https://archive.org/details/histoireclestef00lalagoog/page/n47/mode/1up}{S.~20}, \href{https://archive.org/details/histoireclestef00lalagoog/page/n64/mode/1up}{S.~37}, \href{https://archive.org/details/histoireclestef00lalagoog/page/n227/mode/1up}{S.~200} und \href{https://archive.org/details/histoireclestef00lalagoog/page/n516/mode/1up}{S.~477}, sowie auf die \textit{Connaissance des tems} für \href{https://cdt.imcce.fr/items/show/152}{das Jahr~XI} und \href{https://cdt.imcce.fr/items/show/154}{das Jahr~XIII}. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief über den zweiten Kometen von 1805}{nde-cometletter18060708-sources}\hypertarget{nde-cometletter18060708-sources}{}\zlabel{nde-cometletter18060708-sources}
\begin{center}\textbf{Quellen zum Brief über den zweiten Kometen von 1805}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ vom 8. Juli 1806 an Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~275--277. Der Brief erschien in der \textit{Monatlichen Correspondenz}, Band~XIV, August 1806, Beitrag~XV, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=195}{S.~181}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=200}{186}. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek.
\par\medskip
Die Werkausgabe enthält die Tagesbruchteile in der Tabelle und liest nach dem Vergleich der Abstände \textit{Aberration}, wo die \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=197}{Zeitschrift auf S.~183} \textit{Nutation} liest. Für den Abstand zwischen den äußersten Pallasbeobachtungen nennt die Werkausgabe 71 Tage, die \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=200}{Zeitschrift auf S.~186} dagegen 73 Tage.
\par\medskip
Adrien-Marie Legendres \href{https://www.e-rara.ch/zut/content/titleinfo/10838079}{\textit{Nouvelles méthodes pour la détermination des orbites des comètes}} (Paris, Firmin Didot, Jahr XIII--1805) enthalten den Anhang \textit{Sur la Méthode des moindres quarrés}. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief über Pallas und Juno}{nde-pallasjuno18060708-sources}\hypertarget{nde-pallasjuno18060708-sources}{}\zlabel{nde-pallasjuno18060708-sources}
\begin{center}\textbf{Quellen zum Brief über Pallas und Juno}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ vom 8. Juli 1806 an Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~277--278. Er erschien in der \textit{Monatlichen Correspondenz}, Band~XIV, August 1806, Beitrag~XVI, Teil~1, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=201}{S.~187}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=206}{192}. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek.
\par\medskip
Die Werkausgabe gibt in eckigen Klammern eine Beschreibung der Pallas-Ephemeride, die in der Zeitschrift auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=203}{S.~189}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=206}{192} abgedruckt ist. Die zitierten Mailänder Beobachtungen stehen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{S.~90 des Julihefts}. Dort wird Carlini für die Beobachtungen und ihre Berechnung genannt. Friedrich Wilhelm Bessels Brief und seine Beobachtungen der Juno beginnen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=206}{S.~192 des Augusthefts}. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief an Bode}{nde-bode18060730-sources}\hypertarget{nde-bode18060730-sources}{}\zlabel{nde-bode18060730-sources}
\begin{center}\textbf{Quellen zum Brief an Bode}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ vom 30. Juli 1806 an Johann Elert Bode in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~278--279. Er erschien in Bodes \textit{Astronomischem Jahrbuch für 1809} (Berlin, 1806), \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=225}{S.~215}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=229}{219}. Die beiden historischen Anmerkungen stehen auch auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=227}{S.~217 des Jahrbuchs}. Die zweite ist von Bode unterzeichnet.
\par\medskip
Das Jahrbuch druckt die Ephemeride der Pallas auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=228}{S.~218} und die der Juno auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538338?page=229}{S.~219} ab. Die Tabelle für Juno beginnt dort am 12. Januar 1807. Die Beschreibung in eckigen Klammern in der Werkausgabe nennt den 7. Dezember 1806.
\par\medskip
Die Mailänder Beobachtungen der Juno und der Pallas stehen in der \textit{Monatlichen Correspondenz}, Band~XIV, Juli 1806, auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=98}{S.~88} bzw.\ \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=100}{S.~90}. Die Zeitschrift nennt Carlini als Urheber der Beobachtungen und Berechnungen zur Pallas und der Beobachtungen und Berechnungen zur Juno am Äquatorialsektor. Die historischen Digitalisate stammen von der Bayerischen Staatsbibliothek. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 25. August 1806}{nde-zach18060825-sources}\hypertarget{nde-zach18060825-sources}{}\zlabel{nde-zach18060825-sources}
\begin{center}\textbf{Quellen zum Brief vom 25. August 1806}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ vom 25. August 1806 an Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~279--280. Der Brief erschien als Beitrag XXXIII in der \textit{Monatlichen Correspondenz}, Band~XIV, Oktober 1806, \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=393}{S.~377}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=398}{382}. Die Zeitschrift druckt die in der Werkausgabe beschriebene Ephemeride auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=395}{S.~379}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=397}{381} ab.
\par\medskip
Die Spalte für die Lichtstärke in der von Gauß angeführten Tabelle gibt für den 23. und 26. Februar 1806 den Wert 0,03983 und für den 1. März den Wert 0,03972 an. Im Brief steht für März der Wert 0.03983. \href{https://www.digitale-sammlungen.de/en/view/bsb10538603?page=492}{\textit{Monatliche Correspondenz}, Band~XI, Mai 1805, S.~478.}
\par\medskip
Im Anschluss an die Ephemeride druckt die Zeitschrift Gauß’ Berichtigungen zu seinem früheren Brief über den zweiten Kometen. Auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=397}{S.~381} gibt er für S.~183, dritte Zeile von unten, \emph{Aberration} statt \emph{Nutation} an und für S.~186, vierte Zeile von unten, 71 statt 73. Auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=398}{S.~382} erklärt er die Verkürzung um zwei Tage für bedeutungslos, da er in einem zweiten Beispiel für sein Werk mit ebenso gutem Erfolg Beobachtungen der Ceres im Abstand von 112 Tagen verwendet habe. Die historischen Digitalisate stammen von der Bayerischen Staatsbibliothek. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 3. Januar 1807}{nde-zach18070103-sources}\hypertarget{nde-zach18070103-sources}{}\zlabel{nde-zach18070103-sources}
\begin{center}\textbf{Quellen zum Brief vom 3. Januar 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ vom 3. Januar 1807 an Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~280--281. Er erschien als Beitrag VIII in der \textit{Monatlichen Correspondenz}, Band~XV, Februar 1807, \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n157/mode/1up}{S.~152}--\href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n162/mode/1up}{157}. Von Zachs Anmerkung zur verspäteten Post steht auf \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n157/mode/1up}{S.~152}. Die Ephemeride beginnt auf \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n159/mode/1up}{S.~154}. Dort berichtet von Zach in einer eigenen Anmerkung, dass Hardings Karten für Ceres, Pallas und Juno bereits beim Kupferstecher waren.
\par\medskip
Die beiden Verweise auf Pasquichs Beobachtungen führen zu \href{https://www.digitale-sammlungen.de/en/view/bsb10538605?page=200}{Band~XIII, S.~192} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538606?page=102}{Band~XIV, S.~92}. Im folgenden Beitrag, \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n163/mode/1up}{Band~XV, S.~158}--\href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n164/mode/1up}{159}, übersendet Oriani die Mailänder Beobachtungen und nennt Carlini als Urheber der Beobachtungen und Berechnungen. In der Beschreibung der Ephemeride in eckigen Klammern steht in der Werkausgabe \emph{Delimalen}. Gemeint sind Dezimalstellen.
\par\medskip
Das Februarheft stammt aus dem von Google digitalisierten Exemplar der New York Public Library im Internet Archive. Die Hefte von 1806 stammen aus der Bayerischen Staatsbibliothek. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\expandafter\def\csname HistoricalNoteText26\endcsname{Die an der Mailänder Sternwarte gemachte und uns von Herrn \textsc{Oriani} freundlicherweise übersandte Beobachtung der Opposition dieses Planeten, die wir als Nächstes wiedergeben, war wegen des durch die Kriegsumstände gestörten Postverkehrs noch nicht eingetroffen, als Herr Dr. \textsc{Gauss} die neuen Elemente berechnete. Der Brief mit der Beobachtung war beinahe sechs Wochen unterwegs. [\textsc{von Zach.}]}

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 10. März 1807}{nde-zach18070310-sources}\hypertarget{nde-zach18070310-sources}{}\zlabel{nde-zach18070310-sources}
\begin{center}\textbf{Quellen zum Brief vom 10. März 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Brief Carl Friedrich Gauß’ vom 10. März 1807 an Franz Xaver von Zach in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~281--282. Er erschien als Beitrag XXIV in der \textit{Monatlichen Correspondenz}, Band~XV, April 1807, \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0380.tif}{S.~377}--\href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0381.tif}{378}. Die Digitalisate des Aprilhefts stammen von der Thüringer Universitäts- und Landesbibliothek Jena.
\par\medskip
Auf \href{https://archive.org/details/bub_gb_sKAAAAAAMAAJ/page/n164/mode/1up}{S.~159 des Februarhefts} gibt Carlini in den von Oriani übersandten Beobachtungen für den 4. Januar 1806 die Deklination $29^{\circ}\,20^{\prime}\,29^{\prime\prime}3$ an. Gauß nennt in seinem Brief $29^{\circ}\,21^{\prime}\,29^{\prime\prime}3$ und erörtert einen weiteren Fehler bei der Breite. Das Februarheft stammt aus dem von Google digitalisierten Exemplar der New York Public Library im Internet Archive.
\par\medskip
Die Abkürzung \emph{Hist. cél.} verweist auf Jérôme de Lalandes \href{https://archive.org/download/histoireclestef00lalagoog/page/n12.jpg}{\textit{Histoire céleste française}} (Paris, An~IX [1801]). Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Vesta-Notiz}{nde-vesta1807-sources}\hypertarget{nde-vesta1807-sources}{}\zlabel{nde-vesta1807-sources}
\begin{center}\textbf{Quellen zur Vesta-Notiz}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt der Notiz \emph{Vesta} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~282. Der Auszug stammt aus Franz Xaver von Zachs Bericht über Wilhelm Olbers’ Entdeckung der Vesta in der \textit{Monatlichen Correspondenz}, Band~XV, Mai 1807, Beitrag XXXV, S.~502--508. Der hier wiedergegebene Wortwechsel steht auf \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0514.tif}{S.~507}. Von Zach zitiert Olbers’ Brief vom 22. April, in dem dieser wiederum Gauß’ Antwort zur Namenswahl zitiert. Olbers beschreibt auch das von Gauß gewählte Zeichen.
\par\medskip
Gauß’ Brief an Olbers vom 14. April 1807 enthält die Stelle zur Namenswahl in etwas anderer Form und erörtert mehrere Entwürfe für das Zeichen. Er steht in Carl Schillings Ausgabe des Briefwechsels (Berlin, 1900), erste Abteilung, \href{https://archive.org/details/p1wilhelmolberss02olbeuoft/page/n351/mode/1up}{S.~338}--\href{https://archive.org/details/p1wilhelmolberss02olbeuoft/page/n352/mode/1up}{339}. Das editierbare Zeichen folgt der in der Werkausgabe gedruckten Kontur. Das Zeitschriftendigitalisat stammt von der Thüringer Universitäts- und Landesbibliothek Jena. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 8. Mai 1807}{nde-bode18070508-sources}\hypertarget{nde-bode18070508-sources}{}\zlabel{nde-bode18070508-sources}
\begin{center}\textbf{Quellen zum Brief vom 8. Mai 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Gauß’ Brief an Johann Elert Bode vom 8. Mai 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~283--284. Bode veröffentlichte ihn zusammen mit einem zweiten Brief von Gauß vom 23. August im \textit{Astronomischen Jahrbuch für das Jahr 1810} (Berlin, 1807), S.~210--214. Der Maibrief steht auf den \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=220}{S.~210}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=221}{211} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=222}{212}. Die Digitalisate stammen von der Bayerischen Staatsbibliothek.
\par\medskip
Bodes unterzeichneter Hinweis verweist auf die ersten Bahnelemente auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=208}{S.~198} des Jahrbuchs. Die Werkausgabe verweist zusätzlich auf ihre S.~286, wo die ersten Elemente in dem gesonderten Bericht aus der \textit{Monatlichen Correspondenz} stehen. Die Vergleichstabelle folgt der Werkausgabe einschließlich der Spalte mit den mittleren Zeiten. Die beiden editierbaren Altarzeichen folgen ihren jeweiligen Konturen in der Tabelle der scheinbaren Positionen in der Werkausgabe. Im Göttinger Digitalisat und im \href{https://archive.org/details/werkecarlf06gausrich}{Exemplar der University of California Libraries} ist bei der Beobachtung vom 6. April eine kurze Spur unter dem hochgestellten $s$ zu sehen. Ihre Bedeutung ist unklar. Der \href{https://www.digitale-sammlungen.de/en/view/bsb10538437?page=218}{Jahrbuchdruck} verwendet Strichzeichen für Minuten und Sekunden. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 23. August 1807}{nde-bode18070823-sources}\hypertarget{nde-bode18070823-sources}{}\zlabel{nde-bode18070823-sources}
\begin{center}\textbf{Quellen zum Brief vom 23. August 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Gauß’ Brief an Johann Elert Bode vom 23. August 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~284--285. Im \textit{Astronomischen Jahrbuch für das Jahr 1810} (Berlin, 1807) beginnt der Brief auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=222}{S.~212}. Auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=223}{S.~213} folgen die dritten Elemente. Die Ephemeride endet auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538339?page=224}{S.~214}. Die Werkausgabe beschreibt die Ephemeride in eckigen Klammern. Die Digitalisate des Jahrbuchs stammen von der Bayerischen Staatsbibliothek.
\par\medskip
Gauß’ Abkürzung M.\,C. steht für die \textit{Monatliche Correspondenz}. Seine zweiten Elemente und seine Auskunft über ihre Übereinstimmung mit den Beobachtungen stehen auf \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0605.tif}{S.~598} in Franz Xaver von Zachs Bericht über Vesta vom Juni 1807, Beitrag XLIII, Band~XV, \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0597.tif}{S.~590}--600. Die Zeitschriftendigitalisate stammen von der Thüringer Universitäts- und Landesbibliothek Jena. Das editierbare Altarzeichen im Brief folgt seiner Kontur in der Werkausgabe. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Vesta vom Juni 1807}{nde-vesta1807june-sources}\hypertarget{nde-vesta1807june-sources}{}\zlabel{nde-vesta1807june-sources}
\begin{center}\textbf{Quellen zum Bericht über Vesta vom Juni 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Franz Xaver von Zachs Bericht vom Juni 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~285--288. Von Zach zitiert Heinrich Wilhelm Matthias Olbers und Carl Friedrich Gauß. Der Erstdruck erschien als Beitrag XLIII, \textit{Fortgesetzte Nachrichten über den neuen von Dr. Olbers in Bremen entdeckten Planeten Vesta}, in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XV, \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0597.tif}{S.~590}--600. Der Auszug der Werkausgabe beginnt im letzten Absatz auf \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0600.tif}{S.~593} und endet oben auf \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0606.tif}{S.~599}. Die Zeitschriftendigitalisate stammen von der Thüringer Universitäts- und Landesbibliothek Jena.
\par\medskip
Die Werkausgabe führt die historische Fußnote als Anmerkung~27. Ihre Formulierung \textit{des Herr Verlegers} lautet im Erstdruck auf \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0601.tif}{S.~594} \textit{des Herrn Verlegers}. Die ersten Elemente und ihr Vergleich mit den Beobachtungen stehen auf \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0603.tif}{S.~596}, die zweiten Elemente auf \href{https://zs.thulb.uni-jena.de/rsc/viewer/jportal_derivate_00237836/Monatliche_Correspondenz_130168688_15_1807_0605.tif}{S.~598}. Die Fußnote des Erstdrucks auf S.~598 verweist auf den Eintrag zu 91 Virginis in Beitrag XXIV derselben Zeitschrift, Band~IX (März 1804), \href{https://www.digitale-sammlungen.de/en/view/bsb10538601?page=253}{S.~239}, digitalisiert von der Bayerischen Staatsbibliothek. Dieser Verweis gehört zum Erstdruck. Die sechs editierbaren Altarzeichen folgen den Konturen der Werkausgabe. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Vesta vom Juli 1807}{nde-vesta1807july-sources}\hypertarget{nde-vesta1807july-sources}{}\zlabel{nde-vesta1807july-sources}
\begin{center}\textbf{Quellen zum Bericht über Vesta vom Juli 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Franz Xaver von Zachs Bericht vom Juli 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~288--290. Der Bericht enthält Carl Friedrich Gauß’ Brief vom 7. Juni 1807 und seinen Vergleich der Beobachtungen mit den zweiten Bahnelementen der Vesta. Der Erstdruck erschien als Beitrag VII, \textit{Fortgesetzte Nachrichten über den neuen von Dr. Olbers in Bremen entdeckten Planeten Vesta}, in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XVI, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=91}{S.~83}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=100}{92}. Gauß’ Brief beginnt auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=92}{S.~84}. Seine Vergleichstafel reicht von \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=93}{S.~85} über \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=94}{S.~86} bis \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=95}{S.~87}. Dort folgen seine Bemerkungen zu drei Deklinationen.
\par\medskip
Die Tabelle der Werkausgabe enthält eine Spalte für die mittlere Zeit am Beobachtungsort. Die beiden Überschriften für die Unterschiede behalten die historischen Kürzel R.$-$B. und R$-$B. Der Auszug der Werkausgabe endet mit dem eingeklammerten Hinweis auf die Meridianbeobachtungen von Groombridge und Maskeline. Der Erstdruck gibt die entsprechenden Beobachtungen in Greenwich auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=97}{S.~89} und schreibt den zweiten Namen dort Maskelyne. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Vesta vom September 1807}{nde-vesta1807september-sources}\hypertarget{nde-vesta1807september-sources}{}\zlabel{nde-vesta1807september-sources}
\begin{center}\textbf{Quellen zum Bericht über Vesta vom September 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt Franz Xaver von Zachs Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~290--292. Er enthält Äußerungen von Heinrich Wilhelm Matthias Olbers und Carl Friedrich Gauß sowie die Pariser Beobachtungen, die Bouvard Gauß mitteilte. Der Erstdruck erschien als Beitrag XXII, \textit{Fortgesetzte Nachrichten über den neuen von Dr. Olbers in Bremen entdeckten Planeten Vesta}, in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XVI, September 1807, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=299}{S.~285}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=305}{291}. Olbers’ Brief beginnt auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=300}{S.~286}, die dritten Elemente stehen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=301}{S.~287} und die Vergleichstafel und Gauß’ Bemerkungen zu Hardings Atlas auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=302}{S.~288}.
\par\medskip
Die Überschrift der Vergleichstafel nennt in der Werkausgabe die mittlere Zeit in Paris, im Erstdruck die mittlere Zeit in Bremen. Die beiden editierbaren Vesta-Zeichen folgen den Konturen der Werkausgabe. In der Zeitangabe für den 13. April zeigt das Göttinger Digitalisat einen hochgestellten schrägen Strich zwischen 6 und 2. Das \href{https://archive.org/details/werkecarlf06gausrich}{Exemplar der University of California Libraries} zeigt eine weitere, versetzte Spur. Die Lesung des Zeichens bleibt unsicher. Der \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=302}{Erstdruck} gibt den Wert mit 6,2 Sekunden an. Die Werkausgabe beschreibt die Ephemeride von \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=303}{S.~289}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=304}{S.~290} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=305}{S.~291} des Erstdrucks in eckigen Klammern. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Kometenbericht vom Dezember 1807}{nde-comet1807december-sources}\hypertarget{nde-comet1807december-sources}{}\zlabel{nde-comet1807december-sources}
\begin{center}\textbf{Quellen zum Kometenbericht vom Dezember 1807}\end{center}
\noindent Diese KI-Übertragung in heutiges Deutsch folgt dem Kometenauszug vom Dezember 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~292. Franz Xaver von Zach leitet den Brief von Carl Friedrich Gauß vom 16. November 1807 ein. Der Erstdruck erschien in Beitrag XLIV, \textit{Fortgesetzte Nachrichten über den Cometen von 1807}, in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XVI, Dezember 1807, \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=576}{S.~562}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=581}{567}. Die Einleitung zum Brief beginnt unten auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=578}{S.~564}. Gauß’ Bahnelemente und seine abschließenden Bemerkungen stehen auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538607?page=579}{S.~565}.
\par\medskip
Die Tabelle der Werkausgabe enthält die eingeklammerte Bahnneigung und schreibt in der ersten Zeile \textit{duchs}, während im Erstdruck \textit{durchs} steht. Die Zeitschriftendigitalisate stammen von der Bayerischen Staatsbibliothek. Übertragung und Satz wurden mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Juno-Anzeige vom Januar 1808}{nde-juno1808elementsVII-sources}\hypertarget{nde-juno1808elementsVII-sources}{}\zlabel{nde-juno1808elementsVII-sources}
\begin{center}\textbf{Quellen zur Juno-Anzeige vom Januar 1808}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem gesammelten Text \textit{Juno. Elemente VII.} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~292--293. Der Erstdruck erschien unter der Überschrift \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück 14, 23. Januar 1808, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000131/full/1600,/0/default.jpg}{S.~129} und \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000132/full/1600,/0/default.jpg}{S.~130}. Im Exemplar der Niedersächsischen Staats- und Universitätsbibliothek Göttingen steht auf S.~129 der Name Gauß am Rand. Die Anzeige spricht von Gauß in der dritten Person.
\par\medskip
Die Zeitschrift druckt die VII. Elemente in der Anzeige ab. Die Werkausgabe verweist in eckigen Klammern auf den gesonderten Brief an Bode vom 24. Januar 1808 auf S.~294. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den beiden Briefen an Bode von 1808}{nde-bode1808letters-sources}\hypertarget{nde-bode1808letters-sources}{}\zlabel{nde-bode1808letters-sources}
\begin{center}\textbf{Quellen zu den beiden Briefen an Bode von 1808}\end{center}
\noindent Diese KI-Übertragungen ins heutige Deutsch folgen den beiden Briefen von Carl Friedrich Gauß an Johann Elert Bode vom 24. Januar und 23. Juli 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~293--296. Bode druckte beide Briefe zusammen im \textit{Astronomischen Jahrbuch für das Jahr 1811} (Berlin, 1808), \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=147}{S.~135}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=151}{139}. Im Exemplar der Bayerischen Staatsbibliothek steht der Januarbrief auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=147}{S.~135}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=148}{S.~136} und im oberen Teil von \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=149}{S.~137}, der Julibrief am Fuß von \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=149}{S.~137} sowie auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=150}{S.~138} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538340?page=151}{S.~139}.
\par\medskip
In der ersten Zeile zum 4. Januar beginnt die Rektaszension in der Werkausgabe mit 325, im Jahrbuch mit 525. Für das Dollond-Instrument bei Thiarks’ Trabantenbeobachtung am 24. Juli gibt die Werkausgabe $3\tfrac14$ f. an, das Jahrbuch $3\tfrac12$ f. Beide Ausgaben nennen den 24. Juli im Brief vom 23. Juli. Die Werkausgabe beschreibt die Ephemeride des Januarbriefs in eckigen Klammern und lässt zwei mit B. gezeichnete Anmerkungen des Jahrbuchs aus. Die Übertragungen folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zum Brief an von Lindenau vom 25. Januar 1808}{nde-lindenau1808-sources}\hypertarget{nde-lindenau1808-sources}{}\zlabel{nde-lindenau1808-sources}
\begin{center}\textbf{Quelle zum Brief an von Lindenau vom 25. Januar 1808}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an von Lindenau vom 25. Januar 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~296--298. Der Brief erschien zuerst als \textit{Auszug aus einem Schreiben des Herrn Professors Gauss} in der \textit{Monatlichen Correspondenz}, Bd.~XVII, Februar 1808, \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=188}{S.~182}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=194}{188}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\medskip
Die Werkausgabe verweist auf die Kometenbeobachtungen in der Anzeige vom 25. Februar und stellt die Mailänder Vestabeobachtungen und ihre Differenzen nebeneinander. Im Erstdruck stehen sie auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=189}{S.~183} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=190}{S.~184}. In der Pallastafel bleibt das hochgestellte Zeichen nach 770 aus der Werkausgabe erhalten. Im Erstdruck stehen dort ein Komma und ein Sekundenzeichen. Der Brief endet in der Werkausgabe mit einer in eckige Klammern gesetzten Beschreibung der Juno-Ephemeride. Die Ephemeride steht in der Zeitschrift auf \href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=192}{S.~186}--\href{https://www.digitale-sammlungen.de/en/view/bsb10538608?page=194}{188}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zur Anzeige über den Kometen von 1807}{nde-comet1807-feb1808-sources}\hypertarget{nde-comet1807-feb1808-sources}{}\zlabel{nde-comet1807-feb1808-sources}
\begin{center}\textbf{Quelle zur Anzeige über den Kometen von 1807}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Anzeige vom 25. Februar 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~298--299. Die Anzeige erschien ohne Verfasserangabe unter der Überschrift \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~32, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000317/full/1600,/0/default.jpg}{S.~313}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000318/full/1600,/0/default.jpg}{314} und \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000319/full/1600,/0/default.jpg}{315}. Der Berichterstatter spricht von Gauß in der dritten Person.
\par\medskip
Der Erstdruck führt die Differenzen auf S.~314 gesondert auf. In der Werkausgabe stehen sie neben den Beobachtungen. Darauf weist der Satz in eckigen Klammern hin. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu Ceres, Elemente XII}{nde-ceres1808xii-sources}\hypertarget{nde-ceres1808xii-sources}{}\zlabel{nde-ceres1808xii-sources}
\begin{center}\textbf{Quelle zu Ceres, Elemente XII}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Anzeige vom 10. März 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~299--300. Die Anzeige erschien unter der Überschrift \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~40, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000397/full/1600,/0/default.jpg}{S.~393}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000398/full/1600,/0/default.jpg}{394} und \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000399/full/1600,/0/default.jpg}{395}. Der Text spricht von Gauß in der dritten Person.
\par\medskip
Der Erstdruck vergleicht fünf Oppositionen. Die Werkausgabe enthält außerdem den Vergleich für 1808 und die Unterschiede für die Elemente XIII. Schering weist darauf hin, dass Gauß beides handschriftlich hinzugefügt hat. Auch der Hinweis auf Harding in eckigen Klammern steht in der Werkausgabe. Das leere Feld für die Breite von 1808 und das unregelmäßige Zeichen in der Punktreihe zur wahren Länge folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zur Anzeige über den Kometen von 1807 vom 2. April 1808}{nde-comet1807-apr1808-sources}\hypertarget{nde-comet1807-apr1808-sources}{}\zlabel{nde-comet1807-apr1808-sources}
\begin{center}\textbf{Quelle zur Anzeige über den Kometen von 1807 vom 2. April 1808}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Anzeige vom 2. April 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~300--301. Die Anzeige erschien unter der Überschrift \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~53, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000525/full/1600,/0/default.jpg}{S.~521}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000526/full/1600,/0/default.jpg}{522} und \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00000527/full/1600,/0/default.jpg}{523}. Sie enthält Bessels Beobachtungen aus Lilienthal und eine eigene Beobachtung von Olbers aus Bremen. Der Berichterstatter spricht von Gauß in der dritten Person.
\par\medskip
Die Werkausgabe verwendet in Bessels Beobachtungstafel Dezimalpunkte, in den Tafeln der parabolischen und elliptischen Elemente dagegen Dezimalkommas. Diese Unterscheidung bleibt erhalten. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zum Brief an von Lindenau vom 27. Juni 1808}{nde-lindenau1808june-sources}\hypertarget{nde-lindenau1808june-sources}{}\zlabel{nde-lindenau1808june-sources}
\begin{center}\textbf{Quelle zum Brief an von Lindenau vom 27. Juni 1808}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an Bernhard August von Lindenau vom 27. Juni 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~301--303. Der Brief erschien zuerst als Beitrag~IX, \textit{Auszug aus einem Schreiben des Hrn. Professors Gauß}, im Juliheft 1808 der \textit{Monatlichen Correspondenz}, Bd.~XVIII, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=95}{S.~83}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=96}{84}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=97}{85} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=98}{86}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\medskip
Im Erstdruck misst Hardings Dollond-Instrument $3\tfrac12$ Fuß, in der Werkausgabe $3\tfrac14$ Fuß. Die Tafeln folgen der Werkausgabe. Im Brief steht das Aphel der Vesta, im gesonderten Bericht vom 4. Juli das Perihel. Auch die Schreibweise \textit{Zeifel} und das Komma nach \textit{lasse} folgen der Werkausgabe.
\par\medskip
Gauß behandelt die Bahnbestimmung aus vier Beobachtungen in der \textit{Theoria motus}, Buch~II, Abschnitt~II. In Charles Henry Davis’ englischer Übersetzung von 1857 stehen die Aufgabenstellung in \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=258}{Art.~164} und das \href{https://www2.karlin.mff.cuni.cz/~tuma/Aplikace21/theoryofmotionof00gausuoft.pdf#page=267}{Vesta-Beispiel in Art.~171}, S.~243--248. Das Buch enthält seine eigene Rechnung und eigene Tafelangaben. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zum Bericht über Vesta, Juno, Pallas und Ceres}{nde-planets1808july-sources}\hypertarget{nde-planets1808july-sources}{}\zlabel{nde-planets1808july-sources}
\begin{center}\textbf{Quelle zum Bericht über Vesta, Juno, Pallas und Ceres}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht vom 4. Juli 1808 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~303--304. Der Bericht erschien unter der Überschrift \textit{Göttingen} im Doppelheft 107 und 108 der \textit{Göttingischen gelehrten Anzeigen}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001071/full/1600,/0/default.jpg}{S.~1065}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001072/full/1600,/0/default.jpg}{1066}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001073/full/1600,/0/default.jpg}{1067} und \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001074/full/1600,/0/default.jpg}{1068}. Die Werkausgabe nennt Stück 107. Der Bericht spricht von Gauß in der dritten Person.
\par\medskip
Im Erstdruck stehen auf S.~1067 zwei Beobachtungen der Juno. Die Werkausgabe verweist auf die entsprechenden Zeilen im Brief vom 27. Juni. Die Vestatafel des Berichts behält ihren Perihelwert, die eigene Genauigkeit der Angaben zu Knoten und Neigung und die unregelmäßigen Zeichen in den Punktreihen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zum Brief an von Lindenau vom 6. August 1808}{nde-lindenau1808aug06-sources}\hypertarget{nde-lindenau1808aug06-sources}{}\zlabel{nde-lindenau1808aug06-sources}
\begin{center}\textbf{Quelle zum Brief an von Lindenau vom 6. August 1808}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an Bernhard August von Lindenau vom 6. August 1808 in Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874), S.~305--306. Der Erstdruck erschien als Nr.~XXI, \textit{Auszug aus einem Schreiben des Hrn. Dr. Gauß}, im Augustheft der \textit{Monatlichen Correspondenz}, Bd.~XVIII, S.~\href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=193}{173}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=194}{174} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=195}{175}.
\par\medskip
Die Werkausgabe enthält den handschriftlichen Eintrag zu Ceres und verweist für die Vestabeobachtungen auf die Mitteilung vom November. Für den Satz über die noch in Paris befindlichen Instrumente verweist Ernst Schering auf die Göttingischen gelehrten Anzeigen, Stück 127, S.~\href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001271/full/1600,/0/default.jpg}{1265}. Mit \textit{levi calamo} sagt Gauß, dass er die Rechnung rasch und ohne Umstände angestellt hat. Zu den Instrumentenbezeichnungen siehe den \href{https://kalliope.staatsbibliothek-berlin.de/ead?ead.id=DE-611-HS-3300344}{Katalogeintrag der SUB Göttingen zu Cod. Ms. Gauß Astron.~7}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu Juno Elemente VIII}{nde-juno1808viii-sources}\hypertarget{nde-juno1808viii-sources}{}\zlabel{nde-juno1808viii-sources}
\begin{center}\textbf{Quelle zu Juno Elemente VIII}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Mitteilung vom 25. August 1808 in Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874), S.~306--307. Der Erstdruck erschien unter der Überschrift \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück 136, S.~\href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001359/full/1600,/0/default.jpg}{1353}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001360/full/1600,/0/default.jpg}{1354} und \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001361/full/1600,/0/default.jpg}{1355}.
\par\medskip
Die Mitteilung in der Werkausgabe verweist auf die Beobachtungstabelle im Brief vom 6. August. Der Erstdruck der Mitteilung gibt für die Rektaszension der Juno am 30. Juli die letzte Ziffer 0. Der Erstdruck des Briefs vom 6. August und die Werkausgabe geben dort 9. Die Mitteilung und der spätere Brief geben auch verschiedene Werte für die geozentrische Breite bei der Opposition. Die beiden Lesarten der Werkausgabe bleiben erhalten. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zum Brief an von Lindenau vom 30. August 1808}{nde-lindenau1808aug30-sources}\hypertarget{nde-lindenau1808aug30-sources}{}\zlabel{nde-lindenau1808aug30-sources}
\begin{center}\textbf{Quelle zum Brief an von Lindenau vom 30. August 1808}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an Bernhard August von Lindenau vom 30. August 1808 in Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874), S.~307. Der Erstdruck erschien als Nr.~XXXIV, \textit{Auszug aus einem Schreiben des Herrn Professors Gauß}, im Septemberheft der \textit{Monatlichen Correspondenz}, Bd.~XVIII, S.~\href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=291}{269}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=292}{270}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=293}{271}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=294}{272} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538609?page=295}{273}.
\par\medskip
Der Erstdruck wiederholt hier die Bahnelemente. Die Werkausgabe verweist dafür auf die eigene Juno-Mitteilung und stellt die Ausführungen zur Polhöhe hinter den zugehörigen Aufsatz auf S.~146--147. Eine englische Teilübersetzung findet sich bei \href{https://doi.org/10.1007/978-3-319-58118-7_12}{Clifford J. Cunningham, \textit{Scientific Papers} (Springer, 2017), S.~283--284}. Diese Übertragung folgt der Gliederung und den Tabellenwerten der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu Vesta, Ceres, Komet (10. November 1808)}{nde-vestacerescomet1808nov-sources}\hypertarget{nde-vestacerescomet1808nov-sources}{}\zlabel{nde-vestacerescomet1808nov-sources}
\begin{center}\textbf{Quelle zu Vesta, Ceres, Komet (10. November 1808)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Mitteilung vom 10. November 1808 in Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874), S.~308--309. Das erste dieser Blätter trägt die gedruckte Zahl 380. Der Erstdruck erschien unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück 180, S.~\href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001799/full/1600,/0/default.jpg}{1793}, \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001800/full/1600,/0/default.jpg}{1794} und \href{https://manifests.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1808:00001801/full/1600,/0/default.jpg}{1795}.
\par\medskip
Die Mitteilung unterscheidet Bodes Berliner Beobachtungen, die von ihm mitgeteilten Petersburger Beobachtungen von Schubert und Wisniewsky und die Göttinger Beobachtungen mit Tiarks’ Vergleich. Das Feld für die Deklination vom 2. Juli ist in beiden Drucken leer. Die Deklination vom 22. Juni bleibt in der Mitteilung und im Brief vom 27. Juni jeweils nach der Werkausgabe erhalten. Auch die Schreibung „Nordliche“ in der Kometentabelle folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu Vesta (8. April 1809)}{nde-vesta1809apr-sources}\hypertarget{nde-vesta1809apr-sources}{}\zlabel{nde-vesta1809apr-sources}
\begin{center}\textbf{Quelle zu Vesta (8. April 1809)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Mitteilung vom 8. April 1809 in Gauß’ \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874), S.~309--311. Der Erstdruck erschien unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück 55, S.~\href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=539}{537}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=540}{538}, \href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=541}{539} und \href{https://www.digitale-sammlungen.de/en/view/bsb10538675?page=542}{540}.
\par\medskip
Die Mitteilung enthält die Pariser und Göttinger Beobachtungen, die erste beobachtete Opposition der Vesta, ihre vierten Bahnelemente und Angaben zur relativen Helligkeit. Der letzte Punkt der Punktreihe in der Epochenzeile 1811 steht wie in der Werkausgabe erhöht. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zum Brief an von Lindenau vom 20. Mai 1809}{nde-lindenau1809may-sources}\hypertarget{nde-lindenau1809may-sources}{}\zlabel{nde-lindenau1809may-sources}
\begin{center}\textbf{Quelle zum Brief an von Lindenau vom 20. Mai 1809}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~311--312. Der Brief erschien zuerst als Beitrag XLV, \textit{Auszug aus einem Schreiben des Herrn Prof. Gauß}, im Maiheft 1809 der \textit{Monatlichen Correspondenz}, Bd.~XIX, S.~\href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n515.jpg}{501}, \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n516.jpg}{502} und \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n517.jpg}{503}. Das digitalisierte Exemplar stammt von der New York Public Library.
\par\smallskip\noindent Die Werkausgabe fügt die beiden eckigen Klammern samt Inhalt hinzu. Sie betreffen von Lindenaus Veröffentlichung der Ceres-Ephemeride und die Anzeige von Gauß’ Programm zur Polhöhenbestimmung im Februarheft. Im Zitat zur Wahl des Halbkreises steht in beiden Drucken $\cos h$. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den XIII. Elementen der Ceres (3. Juni 1809)}{nde-ceres1809xiii-sources}\hypertarget{nde-ceres1809xiii-sources}{}\zlabel{nde-ceres1809xiii-sources}
\begin{center}\textbf{Quellen zu den XIII. Elementen der Ceres (3. Juni 1809)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Mitteilung zur Ceres in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~312--314. Der Erstabdruck erschien unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück 87, 3. Juni 1809, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00859/full/1600,/0/default.jpg}{857}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00860/full/1600,/0/default.jpg}{858}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00861/full/1600,/0/default.jpg}{859}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538675_00862/full/1600,/0/default.jpg}{860}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Siehe auch Bernhard August von Lindenaus \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n518.jpg}{\textit{Fortgesetzte Nachrichten über die neuen Hauptplaneten}}, \textit{Monatliche Correspondenz}, Bd.~XIX, Mai 1809, S.~504--515, im von Google digitalisierten Exemplar der New York Public Library. Der Parallelbericht über Ceres steht auf S.~504--507. In der \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n525.jpg}{Ceres-Tafel} bezeichnet die letzte Spalte den Logarithmus des Abstands, in der \href{https://archive.org/download/bub_gb_caMAAAAAMAAJ/page/n526.jpg}{Juno-Tafel} den Abstand von der Erde. Die eckige Klammer folgt dem Wortlaut der Werkausgabe.
\par\smallskip\noindent KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zum Brief an von Lindenau vom 14. August 1809}{nde-lindenau1809aug14-sources}\hypertarget{nde-lindenau1809aug14-sources}{}\zlabel{nde-lindenau1809aug14-sources}
\begin{center}\textbf{Quelle zum Brief an von Lindenau vom 14. August 1809}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~314--315. Der Erstabdruck erschien als Beitrag X, \textit{Auszug aus einem Schreiben des Hrn. Prof. Gauß}, im Juliheft 1809 der \textit{Monatlichen Correspondenz}, Bd.~XX, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538610_00084/full/1600,/0/default.jpg}{78}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538610_00085/full/1600,/0/default.jpg}{79}. Die Datierungen von Heft und Brief bleiben erhalten. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Zum Äquatorialsektor in Mailand siehe den \href{https://www.lombardiabeniculturali.it/scienza-tecnologia/schede/ST060-00001/}{Katalogeintrag ST060-00001 von Lombardia Beni Culturali} und den \href{https://artsandculture.google.com/asset/equatorial-sector/OwGZAfaAaOv35g}{englischen Objekteintrag des Museums}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu Pallas, Ceres, Vesta (26. August 1809)}{nde-planets1809aug-sources}\hypertarget{nde-planets1809aug-sources}{}\zlabel{nde-planets1809aug-sources}
\begin{center}\textbf{Quelle zu Pallas, Ceres, Vesta (26. August 1809)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Mitteilung in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~315. Der Erstabdruck erschien in den \textit{Göttingischen gelehrten Anzeigen}, Stück 136, 26. August 1809, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538676_00340/full/1600,/0/default.jpg}{1348}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538676_00341/full/1600,/0/default.jpg}{1349}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538676_00342/full/1600,/0/default.jpg}{1350}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Im Erstabdruck stehen die beiden Beobachtungen der Pallas nochmals. Die Werkausgabe verweist dafür auf den Brief vom 14. August. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 23. Februar 1810}{nde-lindenau1810feb23-sources}\hypertarget{nde-lindenau1810feb23-sources}{}\zlabel{nde-lindenau1810feb23-sources}
\begin{center}\textbf{Quellen zum Brief vom 23. Februar 1810}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Gauß an Bernhard August von Lindenau in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~316--317. Der Brief erschien in der \textit{Monatlichen Correspondenz}, Bd.~XXI, März 1810, Nr.~XXVI, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00284/full/1600,/0/default.jpg}{276}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00285/full/1600,/0/default.jpg}{277}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00286/full/1600,/0/default.jpg}{278}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00287/full/1600,/0/default.jpg}{279}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00288/full/1600,/0/default.jpg}{280}. Das digitalisierte Zeitschriftenexemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Zeitschrift bringt auf S.~276--278 auch einen Bericht über die Pallas-Ergebnisse in der Ich-Form und auf S.~280 zwei redaktionelle Fußnoten. Die zweite ist mit v.~L. gezeichnet. Die Werkausgabe bringt den Pallas-Bericht gesondert und lässt die beiden Fußnoten weg. Für den Austritt des dritten Trabanten steht in der Werkausgabe 9\,43\,39.3, auf S.~279 der Zeitschrift 9\,43\,38.3.
\par\smallskip\noindent Gauß verweist auf die Methode der kleinsten Quadrate im 3. Abschnitt des 2. Buches seiner \href{https://www.e-rara.ch/zut/doi/10.3931/e-rara-522?lang=en}{\textit{Theoria motus}} (Hamburg, 1809, Exemplar Rar 4203 der ETH-Bibliothek). Siehe auch Barnaba Orianis \textit{Druckfehler}, Nr.~XXVII im selben Zeitschriftenheft, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00289/full/1600,/0/default.jpg}{281}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00290/full/1600,/0/default.jpg}{282}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00291/full/1600,/0/default.jpg}{283}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (24. Februar 1810)}{nde-pallas1810feb24-sources}\hypertarget{nde-pallas1810feb24-sources}{}\zlabel{nde-pallas1810feb24-sources}
\begin{center}\textbf{Quellen zu Pallas (24. Februar 1810)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~317--318. Er erschien in den \textit{Göttingischen gelehrten Anzeigen}, Stück 32, 24. Februar 1810, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00341/full/1600,/0/default.jpg}{305}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00342/full/1600,/0/default.jpg}{306}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00343/full/1600,/0/default.jpg}{307}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00344/full/1600,/0/default.jpg}{308}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Werkausgabe gibt die nördliche Breite bei der Opposition von 1808 mit 37\,33\,54 an. In beiden Zeitschriftenberichten steht 37\,43\,54 (siehe \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538677_00342/full/1600,/0/default.jpg}{S.~306} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00285/full/1600,/0/default.jpg}{\textit{Monatliche Correspondenz}, S.~277}). In der Werkausgabe und in den \textit{Anzeigen} endet die Deklination vom 29. September auf 57.3, in der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538611_00286/full/1600,/0/default.jpg}{\textit{Correspondenz}, S.~278}, auf 57.4.
\par\smallskip\noindent Die Werkausgabe zeigt mit zwei Strichen an, dass sie Wisniewskys Bedeckungstafel auslässt. Die Tafel steht auf S.~307--308 der \textit{Anzeigen}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 17. August 1810}{nde-gaussexcerpt1810aug-sources}\hypertarget{nde-gaussexcerpt1810aug-sources}{}\zlabel{nde-gaussexcerpt1810aug-sources}
\begin{center}\textbf{Quellen zum Brief vom 17. August 1810}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief vom 17. August 1810 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~318--319. Der Erstdruck erschien als Beitrag XXXI in der Zeitschrift \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n4.jpg}{\textit{Monatliche Correspondenz}, Bd.~XXII} vom September 1810, S.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n292.jpg}{289} und \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n293.jpg}{290}. Das Exemplar der University of Michigan wurde von Google digitalisiert und ist im Internet Archive zugänglich.
\par\smallskip\noindent Die Werkausgabe nennt in der Quellenzeile Band XVIII. Auf dem Titelblatt der Zeitschrift steht Band XXII. Es nennt F. von Zach als Herausgeber. Der Erstdruck setzt zu Beginn vier Punkte und vor der Hoffnung auf den Weiterbau einen Schlusspunkt. Er bezeichnet die beiden in Zeit gemessenen Größen mit Strichen und schreibt Freytagswerder. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief an Bode}{nde-bode1810sep-sources}\hypertarget{nde-bode1810sep-sources}{}\zlabel{nde-bode1810sep-sources}
\begin{center}\textbf{Quellen zum Brief an Bode}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief an Johann Elert Bode vom 2. September 1810 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~319. Bode druckte den Auszug auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538342_00245/full/1600,/0/default.jpg}{237} des \textit{Astronomischen Jahrbuchs für 1813} (Berlin, 1810) nach der Ephemeride auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538342_00244/full/1600,/0/default.jpg}{236}--237 ab. Auf der folgenden S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538342_00246/full/1600,/0/default.jpg}{238} steht eine gesonderte, von Bode gezeichnete Notiz. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die eckige Klammer zur Identifizierung der Ephemeride stammt aus der Werkausgabe. Im Jahrbuch steht ein Punkt nach der Bemerkung, der Empfänger wisse bereits von den Plänen der Regierung. In der Werkausgabe folgt der Betrag von 200000 Franken an dieser Stelle ohne Satzzeichen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Neuen Pallas-Elementen}{nde-pallaselements1810oct-sources}\hypertarget{nde-pallaselements1810oct-sources}{}\zlabel{nde-pallaselements1810oct-sources}
\begin{center}\textbf{Quellen zu den Neuen Pallas-Elementen}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Beitrag \textit{Neue Pallaselemente} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~320. Beitrag XLV der Zeitschrift \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n4.jpg}{\textit{Monatliche Correspondenz}, Bd.~XXII} vom Oktober 1810 nennt Gauß auf S.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n403.jpg}{400} und druckt seine Ephemeride auf S.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n404.jpg}{401}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n405.jpg}{402} und \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n406.jpg}{403}. Das digitalisierte Exemplar der University of Michigan ist im Internet Archive zugänglich.
\par\smallskip\noindent Die Werkausgabe bringt den Bericht und die Bahnelemente. Es folgt eine eckige Klammer, die die Ephemeride beschreibt. Im Bericht steht das redaktionelle Wir. Gauß wird in der dritten Person als Urheber der Berechnung genannt. Die Zeile des aufsteigenden Knotens, die kommaförmige Markierung in der Zeile der Neigung und die Winkelzeichen folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (Dezember 1810)}{nde-pallas1810dec-sources}\hypertarget{nde-pallas1810dec-sources}{}\zlabel{nde-pallas1810dec-sources}
\begin{center}\textbf{Quellen zu Pallas (Dezember 1810)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~320--322. Die entsprechenden Abschnitte erschienen in Beitrag LXII der Zeitschrift \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n4.jpg}{\textit{Monatliche Correspondenz}, Bd.~XXII} vom Dezember 1810, S.~\href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n594.jpg}{591}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n595.jpg}{592}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n596.jpg}{593}, \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n597.jpg}{594} und \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n598.jpg}{595}. Das Exemplar der University of Michigan wurde von Google digitalisiert und ist im Internet Archive zugänglich.
\par\smallskip\noindent Die Zeitschrift leitet einen Brief von Gauß vom 2. Dezember ein. Die Werkausgabe setzt mit dem Zitat ein, enthält seine Vorhersage für den 15. Dezember und schließt mit seiner Antwort auf den Beobachtungsbericht. In der Tabelle auf S.~594 stehen in der Zeitschrift das Jahr 1810 und die Deklination $21^{\circ}\;58^{\prime\prime}7$. Die Werkausgabe gibt 1809 und $22^{\circ}\;58^{\prime\prime}7$ an. Bei den Bahnelementen auf S.~592 unterscheiden sich auch die Winkelminuten in der Zeile zur Exzentrizität und die Winkelsekunden der Neigung. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (14. Januar 1811)}{nde-pallas1811jan-sources}\hypertarget{nde-pallas1811jan-sources}{}\zlabel{nde-pallas1811jan-sources}
\begin{center}\textbf{Quellen zu Pallas (14. Januar 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~322--324. Der Bericht erschien unter der Überschrift Göttingen in der Zeitschrift \textit{Göttingische gelehrte Anzeigen}, Stück 8 und 9 vom 14. Januar 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00109/full/1600,/0/default.jpg}{73}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00110/full/1600,/0/default.jpg}{74}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00111/full/1600,/0/default.jpg}{75}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00112/full/1600,/0/default.jpg}{76} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00113/full/1600,/0/default.jpg}{77}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent In der Korrekturtabelle der Werkausgabe steht vor dem Deklinationswert 13 für den 27. Dezember ein Zeichen mit einem senkrechten Strich und einem rechten Arm. Im Erstdruck steht ein vollständiges Pluszeichen. Das Zeichen der Werkausgabe ist als bearbeitbare Kontur wiedergegeben. Die geschätzte südliche Deklination bei der Seeberger Beobachtung lautet in der Werkausgabe $20^{\circ}\;58^{\prime}$, auf S.~76 der Zeitschrift $21^{\circ}\;58^{\prime}$. Die Ephemeride vom Oktober steht in der Zeitschrift \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n403.jpg}{\textit{Monatliche Correspondenz} vom Oktober 1810, S.~400--403}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 14. Januar 1811}{nde-lindenau1811jan-sources}\hypertarget{nde-lindenau1811jan-sources}{}\zlabel{nde-lindenau1811jan-sources}
\begin{center}\textbf{Quellen zum Brief vom 14. Januar 1811}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Gauß an Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~325. Der Erstdruck erschien als Beitrag VIII der Zeitschrift \textit{Monatliche Correspondenz}, Bd.~XXIII, Januar 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538612_00105/full/1600,/0/default.jpg}{97} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538612_00106/full/1600,/0/default.jpg}{98}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Gauß verweist auf die Elemente im \href{https://archive.org/download/bub_gb_YCI4AAAAMAAJ/page/n595.jpg}{Dezemberheft von 1810, S.~592}. Die tägliche mittlere tropische Bewegung steht in der Werkausgabe des Briefs als $768.980$. Der Erstdruck verwendet den Doppelstrich und das Dezimalkomma. Er enthält außerdem die Ephemeride vom 3. Februar bis zum 12. April 1811. In der Werkausgabe stehen dafür die Daten in eckigen Klammern. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Juno (10. Juni 1811)}{nde-juno1811jun-sources}\hypertarget{nde-juno1811jun-sources}{}\zlabel{nde-juno1811jun-sources}
\begin{center}\textbf{Quellen zu Juno (10. Juni 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~325--326. Der Bericht erschien unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück 92 und 93 vom 10. Juni 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00949/full/1600,/0/default.jpg}{913} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538679_00950/full/1600,/0/default.jpg}{914}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Werkausgabe ergänzt den Hinweis auf S.~305 dieses Bandes in eckigen Klammern. Die Beobachtungen, die Opposition und die Bahnelemente folgen der Schreibweise der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief vom 3. August 1811}{nde-lindenau1811aug-sources}\hypertarget{nde-lindenau1811aug-sources}{}\zlabel{nde-lindenau1811aug-sources}
\begin{center}\textbf{Quellen zum Brief vom 3. August 1811}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Gauß an Bernhard August von Lindenau in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~326--327. Der Erstdruck erschien als Auszug in der \textit{Monatlichen Correspondenz}, Bd.~XXIV, August 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00190/full/1600,/0/default.jpg}{180}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00191/full/1600,/0/default.jpg}{181} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00192/full/1600,/0/default.jpg}{182}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Zeitschrift bezeichnet Gauß als \textit{Ritter der westphälischen Krone}. In einer redaktionellen Fußnote auf S.~182 steht, dass die Ephemeride im nächsten Heft erscheinen werde. Die Werkausgabe lässt den Titel und die Fußnote weg und enthält die handschriftliche Bemerkung in eckigen Klammern, die im Erstdruck fehlt. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas. Komet. (17. August 1811)}{nde-pallascomet1811aug-sources}\hypertarget{nde-pallascomet1811aug-sources}{}\zlabel{nde-pallascomet1811aug-sources}
\begin{center}\textbf{Quellen zu Pallas. Komet. (17. August 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~327--330. Er erschien unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück 130 vom 17. August 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00265/full/1600,/0/default.jpg}{1289}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00266/full/1600,/0/default.jpg}{1290}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00267/full/1600,/0/default.jpg}{1291}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00268/full/1600,/0/default.jpg}{1292} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00269/full/1600,/0/default.jpg}{1293}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Für den Unterschied der mittleren Länge im Jahr 1811 gibt die Werkausgabe auf S.~329 den Wert $-2.2$ an, der Erstdruck auf S.~1291 den Wert $-3{,}2$. Bei der fehlenden Deklination in der Berliner Beobachtung vom 18. Februar stehen in der Werkausgabe drei Striche, im Erstdruck drei Punkte. Bei den Elementen des Kometen steht in der Werkausgabe \textit{parobolischen}, im Erstdruck \textit{parabolischen}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Juno (August 1811)}{nde-juno1811aug-sources}\hypertarget{nde-juno1811aug-sources}{}\zlabel{nde-juno1811aug-sources}
\begin{center}\textbf{Quellen zu Juno (August 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~330--331. Der Erstdruck erschien als Beitrag XXI, \textit{Fortgesetzte Nachrichten über den neuen Haupt-Planeten Juno}, in der \textit{Monatlichen Correspondenz}, Bd.~XXIV, August 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00196/full/1600,/0/default.jpg}{186}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00197/full/1600,/0/default.jpg}{187} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00198/full/1600,/0/default.jpg}{188}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck nennt für den Bericht vom September 1808 Bd.~XVIII, S.~270. Eine Fußnote auf S.~187 verweist für das Oppositionsergebnis auf Stück 92 der \textit{Göttingischen gelehrten Anzeigen}. Wachters Ephemeride für 1812 beginnt auf S.~188. Die Werkausgabe gibt die Daten in eckigen Klammern an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (10. Februar und 29. August 1811)}{nde-pallas1811letters-sources}\hypertarget{nde-pallas1811letters-sources}{}\zlabel{nde-pallas1811letters-sources}
\begin{center}\textbf{Quellen zu Pallas (10. Februar und 29. August 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den beiden Briefen in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~331--333. Die Briefe von Carl Friedrich Gauß erschienen unter der Überschrift \textit{Astronomische Beobachtungen und Bemerkungen, vom Hrn. Prof. Gauss in Göttingen. Aus zweyen Briefen Desselben} im \textit{Astronomischen Jahrbuch für das Jahr 1814}, herausgegeben von Johann Elert Bode (Berlin, 1811), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00254/full/1600,/0/default.jpg}{246}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00255/full/1600,/0/default.jpg}{247}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00256/full/1600,/0/default.jpg}{248} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00257/full/1600,/0/default.jpg}{249}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck gibt für die Vestaopposition den 25. Mai und für die Pariser Zeit der Ceresopposition von 1807 die Stunde 3 an. In der Werkausgabe stehen der 15. Mai und die Stunde 8. Der zweite Term der Breitenstörung der Ceres beginnt im Erstdruck mit $+14{,}17$, in der Werkausgabe mit $-14.17$. Zwei Fußnoten im Erstdruck betreffen die Übermittlung der Meridianbeobachtungen an Gauß und den späteren Abdruck der Ephemeriden im selben Band. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (10. September 1811)}{nde-comet1811sep10-sources}\hypertarget{nde-comet1811sep10-sources}{}\zlabel{nde-comet1811sep10-sources}
\begin{center}\textbf{Quellen zu Komet (10. September 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief und dem Zusatz von Carl Friedrich Gauß in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~333--335. Sie erschienen unter der Überschrift \textit{Beobachtungen und Elemente der Bahn des Kometen von 1811 und Zusatz zu seiner Theoria motus corp. coelest.} im \textit{Astronomischen Jahrbuch für das Jahr 1814}, herausgegeben von Johann Elert Bode (Berlin, 1811). Der Beitrag beginnt auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00262/full/1600,/0/default.jpg}{254}, setzt sich auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00263/full/1600,/0/default.jpg}{255} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00264/full/1600,/0/default.jpg}{256} fort und endet auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00265/full/1600,/0/default.jpg}{257}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Das Jahrbuch nennt neun Beobachtungen von Zach und eine Vorausberechnung für 3 Monate. Die Werkausgabe nennt neue Beobachtungen und 4 Monate. Das Jahrbuch enthält eine redaktionelle Fußnote zur Zeit der Bedeckung und setzt auf S.~257 $z$ anstelle von $x$. In der Werkausgabe steht $-z$ anstelle von $x$. Das kleine Zeichen links oberhalb der 2 im Zähler der Formel für $\xi$ ist in der Werkausgabe zu sehen und wird als bearbeitbare Konturen wiedergegeben. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (Briefe vom 8. und 16. September 1811)}{nde-comet1811septletters-sources}\hypertarget{nde-comet1811septletters-sources}{}\zlabel{nde-comet1811septletters-sources}
\begin{center}\textbf{Quellen zu Komet (Briefe vom 8. und 16. September 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht und den Auszügen aus den Briefen von Carl Friedrich Gauß in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~335--337. Die Auszüge erschienen in Beitrag XXXI, \textit{Ueber den grossen Cometen von 1811}, in der \textit{Monatlichen Correspondenz}, Bd.~XXIV, September 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00314/full/1600,/0/default.jpg}{304}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00315/full/1600,/0/default.jpg}{305}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00316/full/1600,/0/default.jpg}{306} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00317/full/1600,/0/default.jpg}{307}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Briefdaten stehen in der Zeitschrift in Fußnoten auf S.~304 und 306, in der Werkausgabe im Text. Der Erstdruck und die Werkausgabe geben für den 17. September die Stunde 0 an. Der Punkt vor der 27 in der Septemberephemeride steht in der Werkausgabe. Die historische Fußnote verweist auf das Augustheft, S.~180. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (21. September 1811)}{nde-comet1811sept21-sources}\hypertarget{nde-comet1811sept21-sources}{}\zlabel{nde-comet1811sept21-sources}
\begin{center}\textbf{Quellen zu Komet (21. September 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~337--338. Er erschien unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück 151 vom 21. September 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00473/full/1600,/0/default.jpg}{1497}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00474/full/1600,/0/default.jpg}{1498} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00475/full/1600,/0/default.jpg}{1499}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Für den 22. Oktober gibt die Werkausgabe auf S.~338 die Stunde 0 an, der Erstdruck auf S.~1499 die Stunde 9. Der Bericht gibt die Abstände des Kometen von der Erde direkt an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (Oktober 1811)}{nde-comet1811oct-sources}\hypertarget{nde-comet1811oct-sources}{}\zlabel{nde-comet1811oct-sources}
\begin{center}\textbf{Quellen zu Komet (Oktober 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem redaktionellen Bericht und dem Auszug aus dem Brief von Carl Friedrich Gauß vom 14. Oktober 1811 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), S.~338--340. Der Erstdruck erschien als Beitrag XL, \textit{Über den großen Cometen von 1811}, in der \textit{Monatlichen Correspondenz}, Band XXIV, Oktober 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00418/full/1600,/0/default.jpg}{406}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00419/full/1600,/0/default.jpg}{407}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00420/full/1600,/0/default.jpg}{408}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00421/full/1600,/0/default.jpg}{409}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00422/full/1600,/0/default.jpg}{410} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00423/full/1600,/0/default.jpg}{411}. Er bezeichnet sich als Fortsetzung des Beitrags, der im Septemberheft auf S.~289 beginnt. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent In der Zeitschrift steht das Briefdatum in einer Fußnote auf S.~409. Die Werkausgabe nimmt das Datum in den Text auf und endet mit Gauß’ Bemerkung, Olbers werde ausführlicher schreiben. In der Zeitschrift folgt darauf die Fortsetzung des redaktionellen Berichts mit dem Beginn der Vergleiche mit von Zachs Beobachtungen in Marseille. Die Zeitschrift setzt in der Deklinationsspalte am 10. September einen Doppelstrich zu $-27$, verwendet beim Periheldurchgang andere Zeitzeichen, gibt die Winkeleinheiten der Bahnneigung an und quadriert den Kosinus in allen drei Koordinatenformeln. Zeichen, Einheiten und Nenner folgen in der Übertragung der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (November 1811)}{nde-comet1811nov-sources}\hypertarget{nde-comet1811nov-sources}{}\zlabel{nde-comet1811nov-sources}
\begin{center}\textbf{Quellen zu Komet (November 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), S.~341--342. Die Werkausgabe gibt Göttingen, 15. November, als Briefdatum an. Der Brief steht in zwei Auszügen in Beitrag XLIX, \textit{Über den großen Cometen von 1811}, in der \textit{Monatlichen Correspondenz}, Band XXIV, November 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00521/full/1600,/0/default.jpg}{507}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00531/full/1600,/0/default.jpg}{517}. Der erste Auszug beginnt auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00526/full/1600,/0/default.jpg}{512} und endet auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00527/full/1600,/0/default.jpg}{513}. Der zweite beginnt auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00529/full/1600,/0/default.jpg}{515} und reicht über S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00530/full/1600,/0/default.jpg}{516} bis zum ersten Absatz auf S.~517. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent In der Zeitschrift nennt eine Fußnote zum ersten Auszug den 15. November und eine Fußnote zum zweiten den 10. und 15. November. Der Hinweis auf Burckhardt zum Kometen von 1301 ist eine redaktionelle Fußnote der Zeitschrift. Auf S.~516 steht dort der Singular „Beobachtung“, wo die Werkausgabe den Plural hat. Für die Rektaszension am 1. April gibt die Zeitschrift 119 7 32 an, die Werkausgabe 119 7 38. Die Übertragung folgt der Lesart der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (19. Dezember 1811)}{nde-comet1811dec19-sources}\hypertarget{nde-comet1811dec19-sources}{}\zlabel{nde-comet1811dec19-sources}
\begin{center}\textbf{Quellen zu Komet (19. Dezember 1811)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), S.~342--343. Der Erstdruck erschien unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Heft 201 vom 19. Dezember 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00977/full/1600,/0/default.jpg}{2001}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00978/full/1600,/0/default.jpg}{2002}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00979/full/1600,/0/default.jpg}{2003} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538680_00980/full/1600,/0/default.jpg}{2004}. Am Ende des Berichts steht das Datum 12. Dezember. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Beim Zeitpunkt des Periheldurchgangs stehen in der Zeitschrift auf S.~2002 35 Sekunden und in der Werkausgabe 55. Auf S.~2003 druckt die Zeitschrift Nicolais sechzehnzeilige Ephemeride für Januar 1812 ab. An dieser Stelle stehen in der Werkausgabe drei Striche. Auch die Form Blätten und die beiden Punkte in den Rektaszensionen für den 17. und 20. November in der Marseiller Tabelle folgen der Werkausgabe. Den beiden Punkten wird hier keine numerische Bedeutung zugewiesen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (Dezember 1811, Monatliche Correspondenz)}{nde-comet1811decmc-sources}\hypertarget{nde-comet1811decmc-sources}{}\zlabel{nde-comet1811decmc-sources}
\begin{center}\textbf{Quellen zu Komet (Dezember 1811, Monatliche Correspondenz)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~343--344. Der Erstdruck erschien als Teil von Nr.~LVII, \textit{IIter Comet vom Jahre 1811}, in der \textit{Monatlichen Correspondenz}, Band~XXIV, Dezember 1811, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00611/full/1600,/0/default.jpg}{595}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00612/full/1600,/0/default.jpg}{596}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00613/full/1600,/0/default.jpg}{597} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538613_00614/full/1600,/0/default.jpg}{598}. Der Göttinger Auszug beginnt auf S.~596 nach den Berichten über Seeberg und den Beobachtungen von Olbers und Blanpain. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Werkausgabe setzt das Datum von Gauß’ Brief in den laufenden Text. Die Zeitschrift hatte es in einer Fußnote angegeben. Zahlen, Zeichensetzung in den Tabellen, die Form Beoobachter und beide öffnenden Anführungszeichen folgen der Werkausgabe. Für den 11. Dezember stehen hier bei der Rektaszension 18.0 und bei der Deklination 46.4 Sekunden. Der gesonderte Dezemberbericht in den \textit{Göttingischen gelehrten Anzeigen} gibt 20.5 und 54.7 an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (Januar 1812, Monatliche Correspondenz)}{nde-comet1812janmc-sources}\hypertarget{nde-comet1812janmc-sources}{}\zlabel{nde-comet1812janmc-sources}
\begin{center}\textbf{Quellen zu Komet (Januar 1812, Monatliche Correspondenz)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~345. Der eingeklammerte Text stammt aus der Werkausgabe. Darauf folgt der Schluss von Gauß’ Brief vom 16. Januar 1812 aus Nr.~VIII, \textit{Aus zwey Schreiben des Herrn Professor Gauss}, \textit{Monatliche Correspondenz}, Band~XXV, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00100/full/1600,/0/default.jpg}{94}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00101/full/1600,/0/default.jpg}{95}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00102/full/1600,/0/default.jpg}{96} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00103/full/1600,/0/default.jpg}{97}.
\par\smallskip\noindent Der in der Klammer genannte Artikel ist der Göttinger Bericht in den \textit{Göttingischen gelehrten Anzeigen}, Heft~15 vom 25. Januar 1812, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00191/full/1600,/0/default.jpg}{147}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00192/full/1600,/0/default.jpg}{148} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00193/full/1600,/0/default.jpg}{149}. Beide digitalisierten Zeitschriftenexemplare stammen aus der Bayerischen Staatsbibliothek. Die Schreibweise der Konjunktionszeiten folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (25. Januar 1812)}{nde-comet1812jan25-sources}\hypertarget{nde-comet1812jan25-sources}{}\zlabel{nde-comet1812jan25-sources}
\begin{center}\textbf{Quellen zu Komet (25. Januar 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~345--347. Der Bericht erschien zuerst unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Heft~15 vom 25. Januar 1812, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00191/full/1600,/0/default.jpg}{147}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00192/full/1600,/0/default.jpg}{148}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00193/full/1600,/0/default.jpg}{149} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00194/full/1600,/0/default.jpg}{150}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Überschrift der Werkausgabe nennt S.~147--149. Die am Ende des Berichts erwähnte fünfzehnzeilige Ephemeride steht in der Zeitschrift auf S.~150. In der Werkausgabe endet der Bericht mit dem Absatz, der die Ephemeride ankündigt. Die Schreibweise der Formeln und die Tabellenwerte folgen der Werkausgabe, einschließlich der geschwungenen Form der zweiten Konstanten. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (Brief vom 1. März 1812)}{nde-comet1812march1-sources}\hypertarget{nde-comet1812march1-sources}{}\zlabel{nde-comet1812march1-sources}
\begin{center}\textbf{Quellen zu Komet (Brief vom 1. März 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~347--348. Gauß’ Brief ist auf den 1. März datiert und erschien als Nr.~XIX, \textit{Aus einem Schreiben des Hrn. Prof. Gauss}, im Februarheft 1812 der \textit{Monatlichen Correspondenz}, Band~XXV, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00214/full/1600,/0/default.jpg}{206} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00215/full/1600,/0/default.jpg}{207}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Schreibweise der Beobachtungen folgt der Werkausgabe. Für 162 Mayer stehen in diesem Brief 27.0 Sekunden bei Harding und 27.5 bei Gauß. Der gesonderte Bericht vom 7. März gibt 27.0 für Gauß und 27.5 für Harding an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Beobachtung (7. März 1812)}{nde-observation1812march7-sources}\hypertarget{nde-observation1812march7-sources}{}\zlabel{nde-observation1812march7-sources}
\begin{center}\textbf{Quellen zu Beobachtung (7. März 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~348. Der Bericht erschien unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Heft~38 vom 7. März 1812, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00413/full/1600,/0/default.jpg}{369} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00414/full/1600,/0/default.jpg}{370}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Beim ersten Eintrag zu Mayer steht in der Werkausgabe 16c und in der Zeitschrift auf S.~369 die Zahl 160. Für 162 Mayer gibt dieser Bericht 27.0 Sekunden für Gauß und 27.5 für Harding an. Im Brief vom 1. März ordnet Gauß die Werte umgekehrt zu. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (Brief vom 15. April 1812)}{nde-pallas1812apr15-sources}\hypertarget{nde-pallas1812apr15-sources}{}\zlabel{nde-pallas1812apr15-sources}
\begin{center}\textbf{Quellen zu Pallas (Brief vom 15. April 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~349. Gauß’ Brief vom 15. April erschien als Nr.~XXXVI, \textit{Aus einem Schreiben des Hrn. Prof. Gauss}, in der \textit{Monatlichen Correspondenz}, Band~XXV, April 1812, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538614_00403/full/1600,/0/default.jpg}{389}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Schreibweise folgt der Werkausgabe. In der Beobachtungszeile steht das Zeichen für Pallas. Der Ausdruck im Absatz über die Störungen enthält die Zeichen für Jupiter und Pallas. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (25. April 1812)}{nde-pallas1812apr25-sources}\hypertarget{nde-pallas1812apr25-sources}{}\zlabel{nde-pallas1812apr25-sources}
\begin{center}\textbf{Quellen zu Pallas (25. April 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~349--351. Der Bericht erschien unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Heft~67 vom 25. April 1812, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00701/full/1600,/0/default.jpg}{657}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00702/full/1600,/0/default.jpg}{658}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00703/full/1600,/0/default.jpg}{659} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538681_00704/full/1600,/0/default.jpg}{660}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek. Der Bericht enthält zwei Mitteilungen aus einem Brief Friedrich Wilhelm Bessels an Gauß vom 26. März.
\par\smallskip\noindent In der Zeitschrift steht auf S.~659 bei der Deklination von Sequens zuerst die Zahl 37, und für die jährliche Bewegung des Hauptsterns in Deklination stehen dort 3 Sekunden 321. In der Werkausgabe stehen 47 und 2 Sekunden 321, mit positivem Vorzeichen bei der jährlichen Bewegung. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauss an Bode (5. Mai 1812)}{nde-bode1812may5-sources}\hypertarget{nde-bode1812may5-sources}{}\zlabel{nde-bode1812may5-sources}
\begin{center}\textbf{Quellen zu Gauss an Bode (5. Mai 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Gauß vom 5. Mai 1812 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~351--354. Der Erstdruck erschien unter der Überschrift über Beobachtungen der Pallas, des zweiten Kometen von 1811 und seine Bahnelemente sowie Sternbedeckungen und Weiteres im \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00005/full/1600,/0/default.jpg}{\textit{Astronomisches Jahrbuch für das Jahr 1815}}, herausgegeben von Johann Elert Bode (Berlin, 1812), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00198/full/1600,/0/default.jpg}{190}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00199/full/1600,/0/default.jpg}{191}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00200/full/1600,/0/default.jpg}{192}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00201/full/1600,/0/default.jpg}{193}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00202/full/1600,/0/default.jpg}{194}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Das Jahrbuch enthält auf S.~190 eine mit B. gezeichnete Anmerkung außerhalb des Textes der Werkausgabe. Auf S.~192 steht in der Perihellänge ein einfacher Strich nach 39. Auf S.~193 ist die Abweichung der Deklination vom 9. Dezember mit $+5^{\prime\prime}4$ angegeben. In der Werkausgabe stehen ein Doppelstrich nach 39 und $+3^{\prime\prime}4$. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (Brief vom 4. August 1812)}{nde-pallas1812aug4-sources}\hypertarget{nde-pallas1812aug4-sources}{}\zlabel{nde-pallas1812aug4-sources}
\begin{center}\textbf{Quellen zu Pallas (Brief vom 4. August 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Gauß vom 4. August 1812 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~354--356. Der Brief erschien zuerst in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XXVI, August 1812, Nr.~XIII, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00207/full/1600,/0/default.jpg}{199}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00208/full/1600,/0/default.jpg}{200}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00209/full/1600,/0/default.jpg}{201}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00210/full/1600,/0/default.jpg}{202}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00211/full/1600,/0/default.jpg}{203}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Für die wahre geozentrische Breite bei der Opposition stehen in der Zeitschrift $48\;16\;26.1\;\mathrm{N}.$ und in der Werkausgabe $48\;18\;26.1\;\mathrm{N}.$ Die Werkausgabe enthält außerdem vier Punkte hinter der Deklination vom 9. April, zwei waagerechte Striche vor der ersten Deklinationsdifferenz sowie die unterschiedlichen Schreibungen Burkhardt im Text und Burckhardt in der Tabelle. Die Übertragung folgt dem Brief in der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (Bericht vom 8. August 1812)}{nde-pallas1812aug8-sources}\hypertarget{nde-pallas1812aug8-sources}{}\zlabel{nde-pallas1812aug8-sources}
\begin{center}\textbf{Quellen zu Pallas (Bericht vom 8. August 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht vom 8. August 1812 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~356--357. Er erschien zuerst unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Heft~127, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_00223/full/1600,/0/default.jpg}{1257}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_00224/full/1600,/0/default.jpg}{1258}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_00225/full/1600,/0/default.jpg}{1259}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Für die wahre Länge bei der Opposition stehen auf S.~1258 der Zeitschrift $259^{\circ}\;27^{\prime}\;51^{\prime\prime}7$ und in der Werkausgabe $259^{\circ}\;37^{\prime}\;51^{\prime\prime}7$. Die Übertragung gibt den Wert der Werkausgabe wieder. Im gesonderten Brief vom 4. August stehen eigene Angaben zur Opposition. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauss an Bode (22. August 1812)}{nde-bode1812aug22-sources}\hypertarget{nde-bode1812aug22-sources}{}\zlabel{nde-bode1812aug22-sources}
\begin{center}\textbf{Quellen zu Gauss an Bode (22. August 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Gauß vom 22. August 1812 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~357--360. Der Erstdruck erschien im \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00005/full/1600,/0/default.jpg}{\textit{Astronomisches Jahrbuch für das Jahr 1815}}, herausgegeben von Johann Elert Bode (Berlin, 1812), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00253/full/1600,/0/default.jpg}{245}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00254/full/1600,/0/default.jpg}{246}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00255/full/1600,/0/default.jpg}{247}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00256/full/1600,/0/default.jpg}{248}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00257/full/1600,/0/default.jpg}{249}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Im Brief der Werkausgabe steht bei den Juno-Beobachtungen Januar und beim Vergleich Juni. Diese Monatsangaben finden sich auch im Erstdruck. Dort stehen auf S.~248 bei der Epoche das Jahr 1811 und bei der letzten Deklinationsdifferenz ein Dezimalkomma. In der Werkausgabe fehlt bei der Epoche die Jahresangabe, und die Differenz lautet $-45\;0$. Das Jahrbuch enthält auf S.~249 drei mit B. gezeichnete Anmerkungen, darunter einen Verweis auf die im Jahrbuch folgende Juno-Ephemeride. Diese Anmerkungen gehören zum Erstdruck. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Juno (9. September 1812)}{nde-juno1812sept9-sources}\hypertarget{nde-juno1812sept9-sources}{}\zlabel{nde-juno1812sept9-sources}
\begin{center}\textbf{Quellen zu Juno (9. September 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief vom 9. September 1812 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~360--361. Der Brief erschien zuerst als Nr.~XXIV in der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XXVI (September 1812), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00307/full/1600,/0/default.jpg}{297}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00308/full/1600,/0/default.jpg}{298}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538615_00309/full/1600,/0/default.jpg}{299}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck wiederholt Monatsangaben und Deklinationsrichtung durch Wiederholungsstriche, gibt als Rektaszensionsdifferenz für den 12. Juli $+22{,}4$ an und bezeichnet die geozentrische Breite der Opposition als nördlich. Die Werkausgabe lässt diese Wiederholungsstriche weg, gibt $+22\;4$ an und lässt die Richtung im Oppositionsergebnis offen. Bei der früheren Überschneidung der Bahnen nennen beide Ausgaben die vierte und sechste Spalte. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Vesta (24. Dezember 1812)}{nde-vesta1812dec24-sources}\hypertarget{nde-vesta1812dec24-sources}{}\zlabel{nde-vesta1812dec24-sources}
\begin{center}\textbf{Quellen zu Vesta (24. Dezember 1812)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht vom 24. Dezember 1812 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~361--364. Der Erstdruck steht unter der Überschrift Göttingen in der Zeitschrift \textit{Göttingische gelehrte Anzeigen}, Stück~205, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01007/full/1600,/0/default.jpg}{2041}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01008/full/1600,/0/default.jpg}{2042}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01009/full/1600,/0/default.jpg}{2043}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01010/full/1600,/0/default.jpg}{2044}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538682_01011/full/1600,/0/default.jpg}{2045}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek. Zum Bericht gehört der abschließende Abschnitt über Nicolais Arbeit zum zweiten Kometen von 1811.
\par\smallskip\noindent Beide Ausgaben lassen den Tag in der Zeile zur Oktoberopposition offen. Bei Enkes Elementen auf S.~2044 endet die Länge des Perihels im Erstdruck mit $31{,}1$. Im Sinusausdruck zur Exzentrizität stehen dort Grad-, Minuten- und Sekundenzeichen. Die Werkausgabe gibt die Länge als $249^{\circ}\;38^{\prime}\;31.4$ und das Sinusargument ohne diese Zeichen an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (April 1813)}{nde-comet1813apr-sources}\hypertarget{nde-comet1813apr-sources}{}\zlabel{nde-comet1813apr-sources}
\begin{center}\textbf{Quellen zu Komet (April 1813)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug mit der Überschrift Comet in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~364--365. Er stammt aus Nr.~XLIV der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XXVII (April 1813), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538616_00402/full/1600,/0/default.jpg}{388}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538616_00403/full/1600,/0/default.jpg}{389}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek. Der Auszug beginnt mit den fünf von Gauß bestimmten Positionen und endet damit, dass Enke an der Verbesserung der Elemente arbeitet.
\par\smallskip\noindent Sowohl in der Werkausgabe als auch im Erstdruck stehen in Hardings Beobachtung 71 Sekunden. In Gauß’ zweitem Satz von Elementen gibt die Werkausgabe für den Periheldurchgang den 15.93437 Mai an, der Erstdruck den 19,93437 Mai. Die vier Kometenzeichen folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Instrumente (10. Mai 1813)}{nde-instruments1813may-sources}\hypertarget{nde-instruments1813may-sources}{}\zlabel{nde-instruments1813may-sources}
\begin{center}\textbf{Quellen zu Instrumente (10. Mai 1813)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~365--367. Er erschien zuerst unter der Überschrift Göttingen in der Zeitschrift \textit{Göttingische gelehrte Anzeigen}, Stück~75 (10. Mai 1813), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00757/full/1600,/0/default.jpg}{745}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00758/full/1600,/0/default.jpg}{746}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00759/full/1600,/0/default.jpg}{747}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00760/full/1600,/0/default.jpg}{748}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00761/full/1600,/0/default.jpg}{749}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00762/full/1600,/0/default.jpg}{750}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00763/full/1600,/0/default.jpg}{751}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538683_00764/full/1600,/0/default.jpg}{752}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck enthält auf S.~750--752 die Preisliste und eine anschließende Mitteilung über das Institut. Die Werkausgabe endet mit der eingeklammerten Anmerkung zur Liste und schreibt dort Frauenhofer. Beide Ausgaben geben für den Abstand der äußersten Deklinationsbestimmungen drei Viertel einer Sekunde an. Der Punkt im Satz über die Winkelmessung mit dem Theodolit folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\par\smallskip\noindent Zur Terminologie verwandter Instrumente siehe \href{https://catalogue.museogalileo.it/object/RepeatingCircle.html}{Museo Galileo, inv.~576}, \href{https://zbirka.fgg.uni-lj.si/en/instrument/11}{University of Ljubljana, no.~11}, \href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/2015/}{Deutsches Museum, Inv.~2015}.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (5. und 12. Juli 1813)}{nde-comet1813jul-sources}\hypertarget{nde-comet1813jul-sources}{}\zlabel{nde-comet1813jul-sources}
\begin{center}\textbf{Quellen zu Komet (5. und 12. Juli 1813)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug mit der Überschrift Comet in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~368. Die Briefe vom 5. und 12. Juli 1813 erschienen zusammen zuerst als Nr.~IX der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XXVIII (Juli 1813), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00103/full/1600,/0/default.jpg}{97}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00104/full/1600,/0/default.jpg}{98}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00105/full/1600,/0/default.jpg}{99}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Werkausgabe kennzeichnet Auslassungen durch Striche. Der Erstdruck enthält auf S.~97--98 Ponds Sterntabelle und die zugehörige Erläuterung. Die Beobachtungen und Elemente des Kometen stehen auf S.~99. Die beiden Einträge zum 25. April sind in beiden Ausgaben verschieden. Das Kometenzeichen folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (31. August 1813)}{nde-pallas1813aug-sources}\hypertarget{nde-pallas1813aug-sources}{}\zlabel{nde-pallas1813aug-sources}
\begin{center}\textbf{Quellen zu Pallas (31. August 1813)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief vom 31. August 1813 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~368--369. Er erschien zuerst als Nr.~XXI, \textit{Aus einem Schreiben des Hrn. Prof. Gauss}, in der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XXVIII (August 1813), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00205/full/1600,/0/default.jpg}{197}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00206/full/1600,/0/default.jpg}{198}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck beginnt mit vier Punkten, die Werkausgabe mit drei Strichen. Für den 16. August stehen im Erstdruck in beiden Deklinationsfeldern fünf Punkte. Die Werkausgabe hat fünf in der Beobachtungstabelle und vier in der Vergleichstabelle. Sie lässt zudem die Wiederholungsstriche für den Monat in der ersten Tabelle weg und verwendet für die Zeiteinheiten hochgestellte u, m und s. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (4. November 1813)}{nde-pallas1813nov-sources}\hypertarget{nde-pallas1813nov-sources}{}\zlabel{nde-pallas1813nov-sources}
\begin{center}\textbf{Quellen zu Pallas (4. November 1813)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Pallas in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~369--370. Er erschien zuerst unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~176 (4. November 1813), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_00729/full/1600,/0/default.jpg}{1753}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_00730/full/1600,/0/default.jpg}{1754}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_00731/full/1600,/0/default.jpg}{1755}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Punkt nach „Opposition“ im ersten Absatz und die Verweise in eckigen Klammern folgen der Werkausgabe. Der Erstdruck kürzt in der Vergleichstabelle wiederholte Beobachternamen ab und verwendet Dezimalkommas. In beiden Ausgaben steht vor der ersten beobachteten Deklination kein Vorzeichen. Im gesonderten Brief vom 31. August steht dort ein Pluszeichen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Juno (8., 9. und 16. Dezember 1813)}{nde-juno1813dec-sources}\hypertarget{nde-juno1813dec-sources}{}\zlabel{nde-juno1813dec-sources}
\begin{center}\textbf{Quellen zu Juno (8., 9. und 16. Dezember 1813)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Korrespondenz vom 8., 9. und 16. Dezember 1813 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~370--372. Sie erschien zuerst als Nr.~LXIII, \textit{Auszug aus zweyen Schreiben des Hrn. Professor Gauss}, in der Zeitschrift \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde}, Band~XXVIII (Dezember 1813), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00590/full/1600,/0/default.jpg}{574}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00591/full/1600,/0/default.jpg}{575}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00592/full/1600,/0/default.jpg}{576}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00593/full/1600,/0/default.jpg}{577}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00594/full/1600,/0/default.jpg}{578}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck beginnt die Briefe vom 8. und 16. Dezember mit Punkten und enthält auf S.~575--577 mit N. gezeichnete Anmerkungen. Die Werkausgabe setzt an diesen beiden Stellen Striche und lässt die Anmerkungen weg. Die Vergleichstabelle zur Pallas endet im Erstdruck mit Opposition IX. Die Werkausgabe enthält auch Opposition X und Scherings Bemerkung in eckigen Klammern. Beide Ausgaben geben in den Juno-Elementen für den Logarithmus den Wert 0.4267631 an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Juno (23. Dezember 1813)}{nde-juno1813dec23-sources}\hypertarget{nde-juno1813dec23-sources}{}\zlabel{nde-juno1813dec23-sources}
\begin{center}\textbf{Quellen zu Juno (23. Dezember 1813)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Juno in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~372--373. Er erschien zuerst unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~204 (23. Dezember 1813), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_01009/full/1600,/0/default.jpg}{2033}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538684_01010/full/1600,/0/default.jpg}{2034}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Im Satz zur Berechnung der Opposition steht in der Werkausgabe der Plural, im Erstdruck der Singular. Beide geben für die Oppositionszeit 5 Sekunden an und setzen am Ende der Beobachtungszeit ein Doppelstrichzeichen. In der gesonderten Dezemberkorrespondenz beträgt die Sekundenangabe zur Opposition 25. Die \textit{Georgsharfe} ist auf \href{https://www.e-rara.ch/i3f/v20/3341782/full/2200,/0/default.jpg}{Tafel XII} von Johann Elert Bodes \textit{Uranographia} (Berlin, 1801) als \textit{Harpa Georgii} eingezeichnet, ETH-Bibliothek Zürich, Rar 10278. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (31. Januar 1814)}{nde-comet1814jan-sources}\hypertarget{nde-comet1814jan-sources}{}\zlabel{nde-comet1814jan-sources}
\begin{center}\textbf{Quellen zu Komet (31. Januar 1814)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Comet in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~373--375. Seine Vorlage ist der Bericht unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~19 (31. Januar 1814), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00191/full/1600,/0/default.jpg}{185}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00192/full/1600,/0/default.jpg}{186}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00193/full/1600,/0/default.jpg}{187}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00194/full/1600,/0/default.jpg}{188}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00195/full/1600,/0/default.jpg}{189}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek. Der Kometenbericht endet auf S.~188. Im selben Heft folgen ein Bericht über die Präzession und der gesonderte Nachtrag zur Juno.
\par\smallskip\noindent Die Werkausgabe schreibt den Namen des Beobachters Wisniwsky und gibt die aus Bessels zwei Beobachtungen bestimmte Rektaszension des Vergleichssterns IV als 322 44 56.1 an. Im Erstdruck stehen Wisniewsky und 322 44 36,1. Die beiden Doppelpunkte in den Zahlentabellen folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Juno (31. Januar 1814)}{nde-juno1814jan-sources}\hypertarget{nde-juno1814jan-sources}{}\zlabel{nde-juno1814jan-sources}
\begin{center}\textbf{Quellen zu Juno (31. Januar 1814)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Juno in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~375. Der Bericht erschien unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~19 (31. Januar 1814), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538685_00195/full/1600,/0/default.jpg}{S.~189}. Der Link führt zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent In beiden Ausgaben steht über der Beobachtungstabelle das Jahr 1812. Die Beobachtungen in Bessels Fußnote im gesonderten Briefwechsel vom Dezember 1813 tragen die Jahresangabe 1813. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (29. Mai 1814)}{nde-pallas1814may-sources}\hypertarget{nde-pallas1814may-sources}{}\zlabel{nde-pallas1814may-sources}
\begin{center}\textbf{Quellen zu Pallas (29. Mai 1814)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß mit der Überschrift Pallas in seinen \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~376--377. Gauß sandte ihn am 29. Mai 1814 aus Göttingen an Johann Elert Bode, den Herausgeber des \textit{Astronomischen Jahrbuchs}. Der Brief erschien im Jahrbuch für 1817 (Berlin, 1814), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00220/full/1600,/0/default.jpg}{212}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00221/full/1600,/0/default.jpg}{213}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00222/full/1600,/0/default.jpg}{214}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00223/full/1600,/0/default.jpg}{215}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Überschrift des Erstdrucks nennt die Beobachtungen der Juno und ihre neuen Bahnelemente, die nächste Opposition der Pallas und astronomische Nachrichten. Eine mit B. gezeichnete Anmerkung auf S.~212 datiert das frühere Schreiben zur Juno auf den 10. Dezember 1813. In der Werkausgabe steht der Brief unter Pallas. Die längere Überschrift und die Anmerkung fehlen dort. In beiden Ausgaben lautet der Name des Instrumentenbauers Frauenhofer. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Vesta (13. August 1814)}{nde-vesta1814aug-sources}\hypertarget{nde-vesta1814aug-sources}{}\zlabel{nde-vesta1814aug-sources}
\begin{center}\textbf{Quellen zu Vesta (13. August 1814)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Vesta in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~377--379. Der Bericht erschien unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~129 (13. August 1814), S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001287/full/1600,/0/default.jpg}{1281}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001288/full/1600,/0/default.jpg}{1282}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001289/full/1600,/0/default.jpg}{1283}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001290/full/1600,/0/default.jpg}{1284}. Die Links führen zum digitalisierten Exemplar der Niedersächsischen Staats- und Universitätsbibliothek Göttingen.
\par\smallskip\noindent Die Werkausgabe gibt für die Polhöhe der neuen Königsberger Sternwarte $54^{\circ}\,42^{\prime}\,50^{\prime\prime}31$ an. In der vorletzten Zeile der Vergleichstabelle steht bei Nicolai neben der Rektaszensionsdifferenz $+5.58$ der 26. Februar. Der Erstdruck gibt auf S.~1282 die Polhöhe $54^{\circ}\,17^{\prime}\,50^{\prime\prime}31$ an und druckt auf S.~1283 in dieser Zeile den Tag 29 und die Differenz $+5{,}58$. In einer \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001996/full/1600,/0/default.jpg}{Fußnote auf S.~1988} bezeichnet das Stück vom 12. Dezember 1814 die 17 Minuten der Polhöhe als Druckfehler und gibt 42 Minuten an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (12. Dezember 1814)}{nde-pallas1814dec-sources}\hypertarget{nde-pallas1814dec-sources}{}\zlabel{nde-pallas1814dec-sources}
\begin{center}\textbf{Quellen zu Pallas (12. Dezember 1814)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Pallas in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~379--381. Er erschien unter der zweiten Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~199 (12. Dezember 1814), S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001993/full/1600,/0/default.jpg}{1985}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001994/full/1600,/0/default.jpg}{1986}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001995/full/1600,/0/default.jpg}{1987}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001996/full/1600,/0/default.jpg}{1988}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001997/full/1600,/0/default.jpg}{1989}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00001998/full/1600,/0/default.jpg}{1990}. Die Links führen zum digitalisierten Exemplar der Niedersächsischen Staats- und Universitätsbibliothek Göttingen.
\par\smallskip\noindent In der Werkausgabe steht im Tabellenkopf Seberg. In der letzten Deklinationszelle zum 3. November steht 10 6 mit Zwischenraum, und die Differenz der mittleren Länge zur zweiten Opposition lautet $-12.9$. Im Erstdruck stehen an diesen Stellen Seeberg, 10,6 und $-2{,}9$. Der Dezemberbericht gibt in der Vorausbestimmung der Opposition 50.5 Sekunden an, der gesonderte Maibrief 50 Sekunden.
\par\smallskip\noindent \textit{Fußnote des Erstdrucks, S.~1988.} Durch einen Druckfehler wurde in Stück~129, S.~1282, ihre Polhöhe mit $54^{\circ}\,17^{\prime}\,50^{\prime\prime}3$ statt mit $54^{\circ}\,42^{\prime}\,50^{\prime\prime}3$ angegeben. Die Anmerkung bezieht sich auf die neue Königsberger Sternwarte und stammt aus dem Erstdruck. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (20. März 1815)}{nde-comet1815mar-sources}\hypertarget{nde-comet1815mar-sources}{}\zlabel{nde-comet1815mar-sources}
\begin{center}\textbf{Quellen zu Komet (20. März 1815)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Comet in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~382. Er erschien unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~45 (20. März 1815), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538686_00449/full/1600,/0/default.jpg}{S.~441}. Der Link führt zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Bericht gibt die Nachricht von der Entdeckung aus dem Brief von Heinrich Wilhelm Olbers vom 7. März an Carl Friedrich Gauß wieder. Darauf folgt der Bericht über die Suche an der Göttinger Sternwarte. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (8. April 1815)}{nde-comet1815apr-sources}\hypertarget{nde-comet1815apr-sources}{}\zlabel{nde-comet1815apr-sources}
\begin{center}\textbf{Quellen zu Komet (8. April 1815)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Comet in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~382--383. Er erschien unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~55 (8. April 1815), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538686_00545/full/1600,/0/default.jpg}{537}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538686_00546/full/1600,/0/default.jpg}{538}. Die Links führen zum digitalisierten Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Werkausgabe gibt als Länge des Perihels $246^{\circ}\,7^{\prime}\,2^{\prime\prime}$ an, der Erstdruck $146^{\circ}\,7^{\prime}\,2^{\prime\prime}$. In beiden steht Enke, und beide geben für die Rektaszension am 30. März 59 13 3 an. Das Sternbild Auriga heißt in der Werkausgabe Fahrmann, im Erstdruck Fuhrmann. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallas (Briefe vom 1. Februar und 24. April 1815)}{nde-pallascorr1815-sources}\hypertarget{nde-pallascorr1815-sources}{}\zlabel{nde-pallascorr1815-sources}
\begin{center}\textbf{Quellen zu Pallas (Briefe vom 1. Februar und 24. April 1815)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den beiden Briefen von Carl Friedrich Gauß an Johann Elert Bode unter Pallas in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~383--385. Bode druckte die Auszüge unter einer gemeinsamen Überschrift zu Pallas, zur Wintersonnenwende von 1814, zum Kometen von 1815 und zur barometrischen Höhenmessung im \textit{Astronomischen Jahrbuch für 1818} (Berlin, 1815), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00175/full/1600,/0/default.jpg}{167}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00181/full/1600,/0/default.jpg}{173}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die Fußnote zu Enckes Ephemeride auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00176/full/1600,/0/default.jpg}{168} lautet „Sie steht schon oben.“ Der Abschnitt zur barometrischen Höhenmessung mit drei Tafeln und einem Rechenbeispiel reicht im Jahrbuch von S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00177/full/1600,/0/default.jpg}{169} bis zum oberen Teil von S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00180/full/1600,/0/default.jpg}{172}. In der Werkausgabe fehlen beide in Band~VI.
\par\smallskip\noindent Das Jahrbuch gibt für die mittlere Zeit am 25.~März 9~46~58 und für die Rektaszension am 30.~März 59~13~3 an. In den Briefen der Werkausgabe stehen 9~46~38 und 59~14~3. Für die Länge des Perihels nennt das Jahrbuch $146^{\circ}\,7^{\prime}\,2^{\prime\prime}$, die Briefe der Werkausgabe nennen $146^{\circ}\,7\,2$. Im gesonderten Bericht vom 8.~April steht in der Werkausgabe $246^{\circ}\,7^{\prime}\,2^{\prime\prime}$. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (3. Juli 1815)}{nde-comet1815jul-sources}\hypertarget{nde-comet1815jul-sources}{}\zlabel{nde-comet1815jul-sources}
\begin{center}\textbf{Quellen zu Komet (3. Juli 1815)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht mit der Überschrift Comet in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Gauß (Göttingen, 1874), S.~385--387. Der Erstdruck erschien unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~105 (3. Juli 1815). Die Werkausgabe nennt S.~1041..1043. Im Exemplar der Bayerischen Staatsbibliothek reicht der vollständige Erstdruck von S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538687_00367/full/1600,/0/default.jpg}{1041} bis S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538687_00371/full/1600,/0/default.jpg}{1045}.
\par\smallskip\noindent Der Erstdruck gibt den aufsteigenden Knoten der parabolischen Bahn als $82\,43\,6$ an. Die Werkausgabe setzt Einheitenzeichen, $82^{\circ}\,43^{\prime}\,6^{\prime\prime}$. Für die Lichtstärke am 20.~Juni steht im Erstdruck auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538687_00370/full/1600,/0/default.jpg}{1044} $\frac{9}{10}$, in der Werkausgabe $\frac{3}{10}$. Der Bruchteil der Umlaufzeit beträgt im Erstdruck $\frac{1}{3}$, wobei die vorangehenden Ziffern blass sind. In der Werkausgabe beträgt die Umlaufzeit $77\frac{1}{8}$ Jahre. Der Text folgt den Lesarten der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (9. August 1815)}{nde-bode1815aug-sources}\hypertarget{nde-bode1815aug-sources}{}\zlabel{nde-bode1815aug-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (9. August 1815)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an Johann Elert Bode in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~387--389. Bode druckte ihn unter einer Überschrift zu den Kometenbeobachtungen, den Bahnelementen und den Beobachtungen der Juno im \textit{Astronomischen Jahrbuch für 1818} (Berlin, 1815), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00237/full/1600,/0/default.jpg}{229}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00240/full/1600,/0/default.jpg}{232}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Das Jahrbuch gibt für die Rektaszension des Kometen am 30.~März 59~13~3 an (S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00238/full/1600,/0/default.jpg}{230}), die Werkausgabe im Brief 59~13~2. Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00239/full/1600,/0/default.jpg}{231} steht im Jahrbuch \textit{Elemente}, in der Werkausgabe \textit{Elemnnte}. Die Deklination am 27.~Juli endet in beiden Drucken nach 20~37 mit einem Doppelpunkt.
\par\smallskip\noindent Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538347_00240/full/1600,/0/default.jpg}{232} nennt das Jahrbuch $77\tfrac13$ Jahre Umlaufzeit und für die Deklination der Juno am 29.~März $1\,32\,30{,}1$ N. In der Werkausgabe stehen $77\tfrac12$ Jahre und $1\,32\,38.1$ N. Bei den elliptischen Elementen steht im Jahrbuch „Abstand in der Sonnennähe“, und der aufsteigende Knoten hat keine Einheitenzeichen. Die Werkausgabe nennt den „Abstand von der Sonnennähe“ und gibt für den Knoten $83^{\circ}\,26^{\prime}\,21^{\prime\prime}$ an. Beide Drucke nennen für die Montierung eine halbe Bogenminute. Die Schreibung \textit{Frauenhofer} folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Kometen (18. September 1815)}{nde-comet1815sep-sources}\hypertarget{nde-comet1815sep-sources}{}\zlabel{nde-comet1815sep-sources}
\begin{center}\textbf{Quellen zum Kometen (18. September 1815)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~389--391. Der Erstabdruck erschien in den \textit{Göttingischen gelehrten Anzeigen}, Stück~149 (18. September 1815), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00113/full/1600,/0/default.jpg}{1473}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00116/full/1600,/0/default.jpg}{1476}. Die Links zum Erstabdruck führen zum Exemplar der Bayerischen Staatsbibliothek. Der Verweis auf Möbius’ Elemente führt zu \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538617_00593/full/1600,/0/default.jpg}{\textit{Monatliche Correspondenz}, Band~XXVIII, S.~577}, wo eine mit N. unterzeichnete Anmerkung Möbius’ Vergleich und seine verbesserten Elemente angibt.
\par\smallskip\noindent Im Erstabdruck steht auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00114/full/1600,/0/default.jpg}{1474} \textit{Fraunhofer}, und auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538688_00115/full/1600,/0/default.jpg}{1475} stehen vor dem Abschnitt über Juno drei Sternchen. Beide Drucke geben für die Rektaszension des Kometen am 30.~März 59~13~3 und für die Deklination der Juno am 29.~März 30.1 Sekunden an (im Erstabdruck 30,1). Im gesammelten Augustbrief an Bode stehen dagegen 59~13~2 und 38.1. Beide Drucke des Berichts haben beim Zeiteintrag für den 1.~März ein Doppelstrichzeichen.
\par\smallskip\noindent Im Erstabdruck steht bei der Perihellänge der Juno 53~14~53,8 ohne Einheitenzeichen und bei der Bahnneigung $13^{\circ}\,14^{\prime}\,0^{\prime\prime}1$. In der Werkausgabe ist die Länge mit Einheitenzeichen versehen, die Neigung dagegen ohne solche Zeichen gesetzt. Der letzte Satz nennt im Erstabdruck \textit{Hrn.\ N.}, in der Werkausgabe Nicolai. Die Übertragung folgt den Lesarten der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (10. August 1816)}{nde-bode1816aug-sources}\hypertarget{nde-bode1816aug-sources}{}\zlabel{nde-bode1816aug-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (10. August 1816)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß an Johann Elert Bode in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~392--393. Das \textit{Astronomische Jahrbuch für 1819} (Berlin, 1816), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00225/full/1600,/0/default.jpg}{219}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00227/full/1600,/0/default.jpg}{221}, druckt den Brief unter einer Überschrift zur Opposition der Pallas für 1817, zu den Beobachtungen und neuen Bahnelementen der Juno und zu veränderlichen Sternen. Die Jahrbuchlinks führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Das Jahrbuch enthält zwei Fußnoten. Bei den beiliegenden Ephemeriden auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00225/full/1600,/0/default.jpg}{219} steht \textit{Folgen nachher.} („Sie folgen weiter unten.“). Bei Hardings Ephemeride auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00227/full/1600,/0/default.jpg}{221} steht \textit{Folgt nachher.} („Sie folgt weiter unten.“). Der Brief in der Werkausgabe endet mit der letzten jährlichen Abnahme in der Tabelle zum veränderlichen Stern. Die beigelegten Ephemeriden gehören dort nicht zum Brieftext.
\par\smallskip\noindent Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538348_00226/full/1600,/0/default.jpg}{220} fehlt in der Tabelle zur Lichtstärke der Eintrag für 1818. In der Werkausgabe steht 0.02122. Das Jahrbuch gibt in der Beobachtung vom 12.~Juni $27^{\prime\prime}{,}5$ an und für die tägliche tropische Bewegung $812^{\prime\prime}{,}40187$. In der Werkausgabe stehen $27^{\mathrm s}5$ und $812^{\prime\prime}40187$. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Polarstern und Sonne (18. Juli 1817)}{nde-polaris1817jul-sources}\hypertarget{nde-polaris1817jul-sources}{}\zlabel{nde-polaris1817jul-sources}
\begin{center}\textbf{Quellen zu Polarstern und Sonne (18. Juli 1817)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief von Carl Friedrich Gauß vom 18. Juli 1817 in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~393--399. Der Erstabdruck erschien als Beitrag XII, als Auszug aus einem Brief an den Direktor der Seeberger Sternwarte, in der von Bernhard von Lindenau und Johann Gottlieb Friedrich Bohnenberger herausgegebenen \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, Band~IV, Juli und August 1817, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00119/full/1600,/0/default.jpg}{119}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00131/full/1600,/0/default.jpg}{131}. Die Links zum Erstabdruck führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00119/full/1600,/0/default.jpg}{119} bezeichnet der Erstabdruck den östlichen Versatz als $1^{\prime\prime}{,}90$, die Werkausgabe als $1^{\mathrm s}90$. In der Vermutung zum Schwerpunkt der Sonne stehen auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00124/full/1600,/0/default.jpg}{124} $\frac{1}{400}$ und $\frac{1}{1000}$, in der Werkausgabe $\frac{1}{100}$ und $\frac{1}{1000}$. Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00126/full/1600,/0/default.jpg}{126} fehlt die Spalte für Bessels Refraktion, und der Barometerstand vom 8.~April ist mit 7,2 angegeben. In der Werkausgabe steht dort 7~2.
\par\smallskip\noindent Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00128/full/1600,/0/default.jpg}{128} endet die zweite Uhrzeitzeile mit 30,81 wie in der Werkausgabe. Die Reduktion für den 20.~Juni steht auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00129/full/1600,/0/default.jpg}{129} als 61~30,15, in der Werkausgabe als 61~30~15. Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00130/full/1600,/0/default.jpg}{130} steht für das auf die Mitte der Sternwarte reduzierte Ergebnis der Sonnenbeobachtungen $51^{\circ}\,31^{\prime}\,45^{\prime\prime}{,}21$. Die Werkausgabe druckt $50^{\circ}\,31^{\prime}\,45^{\prime\prime}21$. Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061006_00131/full/1600,/0/default.jpg}{131} steht \textit{Reduction}, in der Werkausgabe \textit{Refraction}. Die Übertragung folgt der Werkausgabe einschließlich ihrer drei eingeklammerten handschriftlichen Aufzeichnungen. Die Fußnote zu Westphals Koeffizienten steht in beiden Ausgaben. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (17. März und 15. August 1817)}{nde-bodemaraug1817-sources}\hypertarget{nde-bodemaraug1817-sources}{}\zlabel{nde-bodemaraug1817-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (17. März und 15. August 1817)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den Briefen von Carl Friedrich Gauß an Johann Elert Bode in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~399--402. Der Erstabdruck erschien unter dem gemeinsamen Titel \textit{Astronomische Beobachtungen und Bemerkungen, vom Hrn. Prof. Ritter Gauß in Göttingen, aus Briefen desselben} im \textit{Astronomischen Jahrbuch für 1820} (Berlin, 1817), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00205/full/1600,/0/default.jpg}{201}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00209/full/1600,/0/default.jpg}{205}. Die Links zum Erstabdruck führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Auf der Anfangsseite des Jahrbuchs stehen zwei Anmerkungen zum Abdruck. Die erste folgt auf die Erwähnung der Ephemeride und lautet „Sie folgt weiter unten.“ Die zweite folgt auf Gauß’ Frage nach dem winterlichen Himmel und lautet „Siehe meine Beobachtungen auf S.~90 und den folgenden Seiten.“ Beide Anmerkungen fehlen in der Werkausgabe. Die im Brief erwähnte Ephemeride gehört nicht zum dort wiedergegebenen Text.
\par\smallskip\noindent Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00206/full/1600,/0/default.jpg}{202} verwendet das Jahrbuch kurze Striche für die Eintritte bei der Mondfinsternis und schreibt den östlichen Versatz als $1^{\prime\prime}{,}90$ in Zeit. Die Werkausgabe hat Punktreihen und $1^{\mathrm s}90$. Die Einträge 16,16 für den 11.~April und 49,60 für den 7.~Mai auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00207/full/1600,/0/default.jpg}{203} und der aus den Sonnenbeobachtungen abgeleitete Wert $51^{\circ}\,31^{\prime}\,45^{\prime\prime}{,}21$ mit den beiden Abweichungen von $4^{\prime\prime}{,}1$ auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538349_00208/full/1600,/0/default.jpg}{204} gehören zu diesem Briefpaar. Der eigenständige Julibrief hat seine eigenen Lesarten. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Sternbedeckungen (8. März 1818)}{nde-occult1818mar-sources}\hypertarget{nde-occult1818mar-sources}{}\zlabel{nde-occult1818mar-sources}
\begin{center}\textbf{Quellen zu den Sternbedeckungen (8. März 1818)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den an Johann Elert Bode gesandten Beobachtungen von Carl Friedrich Gauß in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~402. Das \textit{Astronomische Jahrbuch für 1821} (Berlin, 1818), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00238/full/1600,/0/default.jpg}{232}, nennt Gauß in Göttingen. Der Link führt zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Das Jahrbuch verwendet beim Januareintrag ein hochgestelltes h, einen einfachen und einen doppelten Strich und vor der abschließenden Null ein Komma. Die Werkausgabe verwendet hochgestellte u, m und s und setzt die Null unmittelbar hinter das s. Die gepaarten Beobachtungen von Gauß und Harding sowie die Zeichen für Jungfrau und Stier sind übernommen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Kometenbericht (März und April 1818)}{nde-comet1818zaa-sources}\hypertarget{nde-comet1818zaa-sources}{}\zlabel{nde-comet1818zaa-sources}
\begin{center}\textbf{Quellen zum Kometenbericht (März und April 1818)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht von Carl Friedrich Gauß in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~402--403. Der Erstabdruck erschien als Beitrag XXXIV, \textit{Auszug aus einem Briefe des Herrn Hofrath Ritter Gauß}, in der von Bernhard von Lindenau und Johann Gottlieb Friedrich Bohnenberger herausgegebenen \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, Band~V, März und April 1818, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00286/full/1600,/0/default.jpg}{276}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00287/full/1600,/0/default.jpg}{277}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstabdruck gibt den Logarithmus als 0,07937 und die Deklination des Vergleichssterns als $45^{\circ}\,9^{\prime}$ an. In der Werkausgabe stehen 0.07937 und $15^{\circ}\,9^{\prime}$. Sie druckt für den Zeitabstand des Kometen $14^{\prime\prime}98$, wo der Erstabdruck $14^{\prime\prime}{,}98$ hat. Die Werkausgabe enthält außerdem die vier späteren Beobachtungen des Sterns mit dem Vermerk „Handschrift“. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Kometenbericht (13. April 1818)}{nde-comet1818gga-sources}\hypertarget{nde-comet1818gga-sources}{}\zlabel{nde-comet1818gga-sources}
\begin{center}\textbf{Quellen zum Kometenbericht (13. April 1818)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} von Carl Friedrich Gauß (Göttingen, 1874), S.~403--404. Die Werkausgabe nennt die \textit{Göttingischen gelehrten Anzeigen}, Stück~60, 13. April 1818, S.~593--594. Der Bericht spricht von Gauß in der dritten Person und wendet sich bei der Mitteilung der Ergebnisse in der ersten Person Plural an die Leser.
\par\smallskip\noindent Die Werkausgabe druckt \textit{Dphemeride} im eingeklammerten Satz. Dieser Satz verweist auf die Ephemeride im vorhergehenden Bericht. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Borda’s Kreis}{nde-bordacircle1818-sources}\hypertarget{nde-bordacircle1818-sources}{}\zlabel{nde-bordacircle1818-sources}
\begin{center}\textbf{Quellen zu Borda’s Kreis}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Carl Friedrich Gauß’ \textit{Borda’s Kreis} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~404--409. Der Erstabdruck erschien als Beitrag XXIV, \textit{Ueber einige Berichtigungen an Bordaischen Wiederholungskreisen}, in der von Bernhard von Lindenau und Johann Gottlieb Friedrich Bohnenberger herausgegebenen \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, Band~V, März und April 1818, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00208/full/1600,/0/default.jpg}{198}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00221/full/1600,/0/default.jpg}{211}. Die Links zum Erstabdruck führen zum Exemplar der Bayerischen Staatsbibliothek. In der Quellenzeile der Werkausgabe steht \textit{Liadenau} für Lindenau.
\par\smallskip\noindent Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00210/full/1600,/0/default.jpg}{200} definiert der Erstabdruck $M$ und $N$ mit der zweiten Achse als gemeinsamer Achse. In der Werkausgabe ist es die dritte. Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00214/full/1600,/0/default.jpg}{204} gibt der Erstabdruck $\cos I=\sin a\sin b$ und einen Ausdruck für den Tangens von $\eta$ mit $\sin a\sin b$ an. In der Werkausgabe steht in der Kosinusformel das Produkt der Tangenswerte von $b$ und $c$ mit einem Minuszeichen. Für den Tangens stehen dort zwei Wurzelausdrücke. Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10061007_00217/full/1600,/0/default.jpg}{207} nennt der Erstabdruck bei der horizontalen Einstellung $a$ und $b$. Die Werkausgabe nennt $c$ und $b$. Die Übertragung folgt der Werkausgabe und übernimmt ihre Wurzelzeichen ohne Überstrich und die verschiedenen Formen für $\upsilon$ und $V$. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Instrumente (8. August 1818)}{nde-instruments1818aug-sources}\hypertarget{nde-instruments1818aug-sources}{}\zlabel{nde-instruments1818aug-sources}
\begin{center}\textbf{Quellen zu Instrumente (8. August 1818)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht \textit{Instrumente} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~410--414. Der Bericht erschien zuerst unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~127, 8. August 1818, S.~\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1257}{1257}--\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1267}{1267}. Die Links zum Erstabdruck führen zum Digitalisat in Google Books. Der Bericht verwendet die erste Person Plural und spricht von Gauß in der dritten Person.
\par\smallskip\noindent In der Tafel der Polarsternbeobachtungen und dem anschließenden Satz steht im Erstabdruck auf S.~\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1263}{1263} bei der Korrektur für den 26. Juni ein Dezimalkomma. Der Mittelwert der Korrekturen endet dort auf 83. In der Werkausgabe fehlt in dieser Tabellenzelle der Dezimalpunkt und der Mittelwert endet auf 88. Auch bei drei Uranuswerten auf S.~\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1264}{1264}--\href{https://books.google.com/books?id=Uy1ZAAAAcAAJ&pg=PA1265}{1265} hat der Erstabdruck Dezimalkommas, während in der Werkausgabe keine Dezimalpunkte sichtbar sind. Die Übertragung übernimmt die Lesarten der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (7. September 1818)}{nde-bodesep1818-sources}\hypertarget{nde-bodesep1818-sources}{}\zlabel{nde-bodesep1818-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (7. September 1818)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Carl Friedrich Gauß’ Brief an Johann Elert Bode in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~414--416. Der Erstabdruck erschien unter dem Titel \textit{Ueber den Repsoldschen Meridiankreis, Beobachtung des Uranus, Saturns und der Pallas etc.} als Beitrag~24 in Bodes \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00003/full/1600,/0/default.jpg}{\textit{Astronomisches Jahrbuch für das Jahr 1821}} (Berlin, 1818), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00218/full/1600,/0/default.jpg}{212}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00222/full/1600,/0/default.jpg}{216}. Die Links zum Jahrbuch führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Im Erstabdruck stehen auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00219/full/1600,/0/default.jpg}{213} zwei Anmerkungen. Die erste gehört zur Erwähnung der Pallas-Ephemeride: „Folgt weiter unten.“ Die von Dirksen berechnete Ephemeride erschien gesondert als Beitrag~30, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00230/full/1600,/0/default.jpg}{224}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00231/full/1600,/0/default.jpg}{225}. Sie reicht vom 7. August 1819 bis zum 6. Juni 1820 und gilt für Mitternacht in Göttingen. Die zweite Anmerkung gehört zu Gauß’ Bemerkung, dass Bode den Kreis zweifellos schon gesehen habe: „Der geniale Instrumentenbauer zeigte ihn mir, als ich im Jahr 1810 in Hamburg war. B.“
\par\smallskip\noindent Im Erstabdruck steht auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00220/full/1600,/0/default.jpg}{214} bei der ersten Gruppe der Polarsternbeobachtungen \textit{Jul.}, in der Werkausgabe steht \textit{Juni}. Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538350_00221/full/1600,/0/default.jpg}{215} hat der Mittelwert der Korrektur einen Doppelstrich, in der Werkausgabe ein hochgestelltes \textit{s}. Die Deklination des Uranus am 3. Juni endet im Erstabdruck auf $41^{\prime\prime},5$, im Brief in der Werkausgabe auf $41^{\prime\prime}6$. Die Verbform „drücken“ nach der Einzahl „Spalte“ und die Schreibung „Boobachtungen“ folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (18. Februar 1819)}{nde-cometfeb1819-sources}\hypertarget{nde-cometfeb1819-sources}{}\zlabel{nde-cometfeb1819-sources}
\begin{center}\textbf{Quellen zu Komet (18. Februar 1819)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Comet} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~417--419. Der Bericht erschien zuerst unter der Überschrift Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~28, 18. Februar 1819, S.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA273}{273}--278. Für S.~273--\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA277}{277} wurde das von Google digitalisierte Exemplar der University of Michigan herangezogen. Der Bericht spricht von Gauß in der dritten Person.
\par\smallskip\noindent In Nicolais vorläufigen parabolischen Elementen gibt der Erstabdruck auf S.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA274}{274} als Logarithmus des kleinsten Abstands 9,52933 an, die Werkausgabe dagegen 0.52933. Auch das Datum 1818 November und die Formulierung „Länge des aufsteigenden Kometen“ beim Vergleich mit dem Kometen von 1805 stehen im Erstabdruck auf S.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA276}{276}. Die Übertragung folgt der Werkausgabe und übernimmt auch die Angabe „etwa 40“ ohne Einheit beim Vergleich der Rektaszensionen. Die historische Fußnote zur wahrscheinlichen Seeberger Zeit steht auch im Erstabdruck auf S.~\href{https://books.google.com/books?id=CAQEAAAAMAAJ&pg=PA275}{275}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (24. Mai 1819)}{nde-cometmay1819-sources}\hypertarget{nde-cometmay1819-sources}{}\zlabel{nde-cometmay1819-sources}
\begin{center}\textbf{Quellen zu Komet (24. Mai 1819)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Comet} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~420--422. Die Werkausgabe nennt als Quelle die \textit{Göttingischen gelehrten Anzeigen}, Stück~83, 24. Mai 1819, S.~825--829. Der Text setzt die Darstellung im \hyperlink{native-422}{Bericht vom 18. Februar 1819} fort. Er verwendet die erste Person Plural und spricht von Gauß in der dritten Person.
\par\smallskip\noindent Die Übertragung übernimmt die ungewöhnliche Formulierung „des einen dieses Kometen“ am Anfang, den Punkt vor dem mit „dass“ beginnenden Satzteil, den Doppelpunkt nach 53 in der zweiten Tabelle, die wiederholte Zeiteinheit in der Seeberger Zeit und die Zahl 32 ohne Strich in der ersten aus den neueren Elementen berechneten Position. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Instrumente (18. Oktober 1819)}{nde-instrumentsoct1819-sources}\hypertarget{nde-instrumentsoct1819-sources}{}\zlabel{nde-instrumentsoct1819-sources}
\begin{center}\textbf{Quellen zu Instrumente (18. Oktober 1819)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Instrumente} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~422--424. Der Bericht erschien zuerst unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~167, 18. Oktober 1819. Die Werkausgabe nennt S.~1665--1669. Im \href{https://books.google.com/books?id=SggWAAAAYAAJ&pg=PA1665}{von Google digitalisierten Exemplar der New York Public Library} reicht der Bericht bis auf \href{https://books.google.com/books?id=SggWAAAAYAAJ&pg=PA1670}{S.~1670}. Dort stehen die Beobachtungen von 85 Pegasi und der Schlussabsatz über die Eigenbewegung des Sterns.
\par\smallskip\noindent Der Verweis am Anfang auf den \hyperlink{native-415}{früheren Bericht über den Meridiankreis von Repsold} steht in der Werkausgabe. Die Übertragung folgt der Schreibweise des wahrscheinlichen Fehlers in der Werkausgabe und behält die Ziffer 1 in der Bezeichnung des Sterns im Drachen und die fehlende Präposition in der Wendung über die Rolle und die Zimmerdecke bei. Der Bericht verwendet die erste Person Plural und spricht von Gauß in der dritten Person. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Instrumente (Jahrbuch für 1822)}{nde-instruments1822-sources}\hypertarget{nde-instruments1822-sources}{}\zlabel{nde-instruments1822-sources}
\begin{center}\textbf{Quellen zu Instrumente (Jahrbuch für 1822)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Instrumente} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~424--428. Im von Johann Elert Bode herausgegebenen und 1819 in Berlin erschienenen \textit{Astronomischen Jahrbuch für das Jahr 1822} nennt die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00241/full/1600,/0/default.jpg}{Überschrift des Erstdrucks} Gauß als Verfasser der Beobachtungen und der Instrumentenbeschreibung und Dirksen als Urheber der Bahnelemente des Kometen. Im Exemplar der Bayerischen Staatsbibliothek steht der Bericht auf S.~235--241. Gauß schreibt in der ersten Person und spricht den Empfänger direkt an.
\par\smallskip\noindent In den \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00242/full/1600,/0/default.jpg}{Bahnelementen des Erstdrucks} ist die Zeit der Sonnennähe am 27. Juni mit einem hochgestellten h angegeben. Die Übertragung folgt der Werkausgabe mit dem 28. Juni und hochgestelltem n. Sie behält die unvollständige Wendung über die Genauigkeit der Zenitdistanzen sowie beide Aussagen über den Wert von \(a\) bei. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00246/full/1600,/0/default.jpg}{historische Fußnote zu den beiden Gleichungen} steht in beiden Ausgaben. Der Verweis auf die Gewichte führt in der Werkausgabe zum \hyperlink{native-415}{früheren Bericht über den Meridiankreis von Repsold}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauss an Bode (21. März 1820)}{nde-bodemarch1820-sources}\hypertarget{nde-bodemarch1820-sources}{}\zlabel{nde-bodemarch1820-sources}
\begin{center}\textbf{Quellen zu Gauss an Bode (21. März 1820)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Gauss an Bode} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~428--429. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00166/full/1600,/0/default.jpg}{Überschrift des Erstdrucks} im von Johann Elert Bode herausgegebenen und 1820 in Berlin erschienenen \textit{Astronomischen Jahrbuch für das Jahr 1823} nennt Beobachtungen von Saturn und Vesta im Jahr 1819 sowie von Pallas und Mars im Jahr 1820. Sie wurden am Mittagsfernrohr der Göttinger Sternwarte gemacht und von Gauß am 21. März 1820 eingesandt. Im Exemplar der Bayerischen Staatsbibliothek steht der Bericht auf S.~160--161.
\par\smallskip\noindent Die Werkausgabe gibt als letzten Zahlenwert für den Mars am 23. Januar 8.0 an, der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00167/full/1600,/0/default.jpg}{Erstdruck} 8,1. Im \hyperlink{native-427-part-lower}{Instrumentenbericht} vom Oktober 1819 steht für Saturn am 1. Oktober 36.3 und für Vesta am 24. September 58.0. Beide Ausgaben des Märzbriefs geben dafür 36.9 bzw. 58.1 an. Die Tabellen folgen auch in der Anordnung der Einheiten und Überschriften der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Meridiankreis (5. Juni 1820)}{nde-meridianjune1820-sources}\hypertarget{nde-meridianjune1820-sources}{}\zlabel{nde-meridianjune1820-sources}
\begin{center}\textbf{Quellen zu Meridiankreis (5. Juni 1820)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Meridiankreis} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~429--433. Der \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000901/full/1600,/0/default.jpg}{Erstdruck} erschien unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~91, 5. Juni 1820, S.~905--912. Das digitalisierte Exemplar stammt aus der Niedersächsischen Staats- und Universitätsbibliothek Göttingen. Der Bericht verwendet die erste Person Plural und nennt Gauß in der dritten Person als Beobachter. Der Verweis auf Reichenbachs Passageinstrument führt zum \hyperlink{native-427-part-lower}{Bericht vom Oktober 1819}.
\par\smallskip\noindent Der Erstdruck gibt auf \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000902/full/1600,/0/default.jpg}{S.~906} 14 Sekunden an. Die Werkausgabe druckt vor der 14 einen Punkt. Auf \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000907/full/1600,/0/default.jpg}{S.~911} nennt der Erstdruck in der Überschrift zur Zenitdistanz des Polarsterns den Kollimationsfehler. Die Werkausgabe nennt dort den Kulminationsfehler. In der Zeitangabe zum Mars am 11. April steht in der Werkausgabe zwischen 20 und 3 ein Zwischenraum, im \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000908/full/1600,/0/default.jpg}{Erstdruck} ein Komma. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauss an Bode (3. September 1820)}{nde-bodeseptember1820-sources}\hypertarget{nde-bodeseptember1820-sources}{}\zlabel{nde-bodeseptember1820-sources}
\begin{center}\textbf{Quellen zu Gauss an Bode (3. September 1820)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Gauss an Bode} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~433--434. Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00234/full/1600,/0/default.jpg}{Erstdruck} erschien unter \textit{Astronomische Beobachtungen im Jahr 1820} im von Johann Elert Bode herausgegebenen und 1820 in Berlin erschienenen \textit{Astronomischen Jahrbuch für das Jahr 1823}, S.~228--230. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek. Der Brief beginnt unterhalb der vorhergehenden Tabelle. Gauß nennt von Staudt als Urheber der Berechnung der Pallas-Ephemeride, die im Brief erwähnt wird und außerhalb des in den Werken abgedruckten Textes steht.
\par\smallskip\noindent Für seine Beschreibung des Meridiankreises von Reichenbach verweist Gauß auf den \hyperlink{native-434-part-lower}{Bericht vom 5. Juni 1820}. Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00236/full/1600,/0/default.jpg}{Erstdruck auf S.~230} schreibt den Namen Bradley. Die Werkausgabe schreibt Brandley. Diese Schreibweise ist in der Übertragung beibehalten. Die Tabellen folgen der Anordnung der Werkausgabe und behalten O und U für den oberen und unteren Sonnenrand bei. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Instrumente (20. November 1820)}{nde-instrumentsnov1820-sources}\hypertarget{nde-instrumentsnov1820-sources}{}\zlabel{nde-instrumentsnov1820-sources}
\begin{center}\textbf{Quellen zu Instrumente (20. November 1820)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Instrumente} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~435. Der Erstdruck erschien unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~187, 20. November 1820, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001879/full/1600,/0/default.jpg}{S.~1865} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001880/full/1600,/0/default.jpg}{S.~1866}, im Exemplar der Niedersächsischen Staats- und Universitätsbibliothek Göttingen.
\par\smallskip\noindent Eine \href{https://www.duden.de/rechtschreibung/Tertie}{Tertie} ist eine Sechzigstelsekunde. Die Wörter über die Empfindlichkeit des Pendels bleiben unter den Strichen in der Werkausgabe lesbar und stehen auch im Erstdruck. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (10. Februar 1821)}{nde-cometfeb1821-sources}\hypertarget{nde-cometfeb1821-sources}{}\zlabel{nde-cometfeb1821-sources}
\begin{center}\textbf{Quellen zu Komet (10. Februar 1821)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Comet} in den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werken}, Band~VI} (Göttingen, 1874), S.~435. Der \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000217/full/1600,/0/default.jpg}{Erstdruck} erschien unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~23, 10. Februar 1821, S.~217, im Exemplar der Niedersächsischen Staats- und Universitätsbibliothek Göttingen. Er nennt Nicolet als Entdecker und Gauß für das Auffinden und die Beobachtung des Kometen in Göttingen.
\par\smallskip\noindent Der Erstdruck bezeichnet die Minuten und Sekunden der Beobachtungszeit mit Strichen. Die Werkausgabe verwendet hochgestellte Buchstaben. In der Deklinationszeile fehlen in beiden Ausgaben die Einheitenzeichen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Heller Fleck im Mond}{nde-moonmarch1821-sources}\hypertarget{nde-moonmarch1821-sources}{}\zlabel{nde-moonmarch1821-sources}
\begin{center}\textbf{Quellen zu Heller Fleck im Mond}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht [\textit{Heller Fleck im Mond.}] in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~436--437. Der Bericht zitiert aus dem Brief von Dr. Heinrich Wilhelm Olbers an Gauß vom 27. Februar 1821 einschließlich der Tagebuchaufzeichnung und verweist auf einen späteren Brief von Olbers. Der Erstdruck erschien unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~46, 22. März 1821, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000451/full/1600,/0/default.jpg}{449}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000452/full/1600,/0/default.jpg}{450}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000453/full/1600,/0/default.jpg}{451} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000454/full/1600,/0/default.jpg}{452}. Das digitalisierte Exemplar stammt aus der Niedersächsischen Staats- und Universitätsbibliothek Göttingen.
\par\smallskip\noindent Beim Vergleich mit einem Fixstern nordöstlich vom Mond nennt die Werkausgabe die dritte Größe, der Erstdruck auf S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000452/full/1600,/0/default.jpg}{450} die sechste. Die spätere hypothetische Helligkeit sechster Größe steht in beiden Fassungen. Die Werkausgabe hat \textit{Maeilius}. Auf S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000454/full/1600,/0/default.jpg}{452} des Erstdrucks steht offenbar \textit{Manilius}. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (17. Mai 1821)}{nde-cometmay1821-sources}\hypertarget{nde-cometmay1821-sources}{}\zlabel{nde-cometmay1821-sources}
\begin{center}\textbf{Quellen zu Komet (17. Mai 1821)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht \textit{Comet.} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~437--439. Der Erstdruck erschien unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~78, 17. Mai 1821, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000773/full/1600,/0/default.jpg}{769}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000774/full/1600,/0/default.jpg}{770} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000775/full/1600,/0/default.jpg}{771}. Das digitalisierte Exemplar stammt aus der Niedersächsischen Staats- und Universitätsbibliothek Göttingen. Der Bericht enthält die Göttinger Beobachtungen und nennt von Staudt als Urheber der parabolischen Elemente und der Helligkeitsrechnung.
\par\smallskip\noindent Beide Drucke nennen den Göttinger Meridian in der Zeile für den Logarithmus des kleinsten Abstands. Die Anordnung und die Deklination vom 10. Februar folgen der Werkausgabe. In der ersten Beobachtung verwendet der Erstdruck ein hochgestelltes u und Striche, die Werkausgabe hochgestellte u, m und s. Der Erstdruck verwendet Dezimalkommas. Der \hyperlink{native-440-part-lower}{Bericht vom 10. Februar 1821} ist eine frühere Göttinger Mitteilung über denselben Kometen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (26. Dezember 1821)}{nde-bodedecember1821-sources}\hypertarget{nde-bodedecember1821-sources}{}\zlabel{nde-bodedecember1821-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (26. Dezember 1821)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief vom 26. Dezember 1821 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~439--440. Johann Elert Bode druckte ihn unter der Überschrift \textit{Erfindung eines Heliotrops, Beobachtungen des Kometen von 1821 und Elemente seiner Bahn} im \textit{Astronomischen Jahrbuch für das Jahr 1825}, Bd.~50, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00109/full/1600,/0/default.jpg}{103}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00110/full/1600,/0/default.jpg}{104}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00111/full/1600,/0/default.jpg}{105} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00112/full/1600,/0/default.jpg}{106}. Das \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00003/full/1600,/0/default.jpg}{Titelblatt} des Exemplars der Bayerischen Staatsbibliothek nennt Berlin 1822. Im Impressum stehen Bode als Verleger, Ferd. Dümmler als Kommissionär und C. F. E. Späth als Drucker. Die Quellenzeile der Werkausgabe nennt Berlin 1821 und S.~103--105. Die Vergleichstabelle füllt S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00112/full/1600,/0/default.jpg}{106} des Jahrbuchs.
\par\smallskip\noindent Im Brief stehen beim ersten Zeitwert 42 Sekunden, ebenso im Jahrbuch. Im früheren \hyperlink{native-442-part-lower}{Bericht vom 17. Mai 1821} stehen 32 Sekunden. Beide Werte bleiben an ihrer jeweiligen Stelle erhalten. Das Jahrbuch nennt ebenfalls $9\tfrac{1}{3}$ geografische Meilen. Gauß schreibt die Berechnung der Elemente von Staudt zu und legt dessen eigenhändigen Vergleich bei.
\par\smallskip\noindent Auf S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538354_00110/full/1600,/0/default.jpg}{104} versah Bode den Verweis auf die Mitteilung über den Heliotrop mit einer unterzeichneten Fußnote. In heutiger Schreibung lautet sie „Siehe im letzten Abschnitt \textit{Noch verschiedene astronomische Beobachtungen, Bemerkungen usw.} B.“ Die Werkausgabe verweist an dieser Stelle redaktionell auf Band IV. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Mondbeobachtungen (Februar 1822)}{nde-moonfebruary1822-sources}\hypertarget{nde-moonfebruary1822-sources}{}\zlabel{nde-moonfebruary1822-sources}
\begin{center}\textbf{Quellen zu Mondbeobachtungen (Februar 1822)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der ersten Mitteilung mit der Überschrift \textit{Mondsbeobachtungen} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~441. H. C. Schumacher veröffentlichte die Mitteilung zuerst unter dem Titel \textit{Sterne, deren grade Aufsteigung mit der des Mondes zu vergleichen ist} in den \textit{Astronomischen Nachrichten}, Bd.~I, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00061/full/1800,/0/default.jpg}{Nr.~7}, Februar 1822, Sp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00065/full/1800,/0/default.jpg}{105--106}. Er zeichnete mit S. Das \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00005/full/1800,/0/default.jpg}{Titelblatt} des gebundenen Bandes aus der Bayerischen Staatsbibliothek nennt Altona 1823 und die Hammerich- und Heineking’sche Buchdruckerei.
\par\smallskip\noindent Schumacher nennt Professor Encke als Übermittler der Sterne für die nächsten Lunationen und Gauß als Übermittler der Göttinger Beobachtungen für die vorigen. Im Erstdruck stehen einfache und doppelte Striche, wo die Werkausgabe hochgestellte m und s verwendet. In beiden Drucken bleiben die Differenzen in den beiden Mondzeilen leer. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Mondbeobachtungen (April 1822)}{nde-moonapril1822-sources}\hypertarget{nde-moonapril1822-sources}{}\zlabel{nde-moonapril1822-sources}
\begin{center}\textbf{Quellen zu Mondbeobachtungen (April 1822)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der zweiten Mitteilung mit der Überschrift \textit{Mondsbeobachtungen} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~441. H. C. Schumacher veröffentlichte sie zuerst unter derselben Überschrift in den \textit{Astronomischen Nachrichten}, Bd.~I, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00103/full/1800,/0/default.jpg}{Nr.~12}, April 1822, Sp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00109/full/1800,/0/default.jpg}{189--190}, und zeichnete mit S. Das \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049426_00005/full/1800,/0/default.jpg}{Titelblatt} des gebundenen Bandes aus der Bayerischen Staatsbibliothek nennt Altona 1823 und die Hammerich- und Heineking’sche Buchdruckerei. Schumacher teilt die Göttinger Messungen von Gauß mit und ergänzt Beobachtungen von Kapitän v. Caroc in Kopenhagen.
\par\smallskip\noindent Für 309 Mayer am 3. März steht in der Werkausgabe $-13\quad3.60$, im Erstdruck $-2\quad46{,}94$. Für 371 Mayer am 4. März steht in der Werkausgabe $-2\quad24\;57$ ohne Dezimalzeichen, im Erstdruck $-2\quad24{,}57$. In der Werkausgabe bleiben die Differenzen in den vier Mondzeilen leer, wo im Erstdruck Striche stehen. Sie verwendet hochgestellte m und s, wo der Erstdruck einfache und doppelte Striche verwendet. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Komet (15. Februar 1823)}{nde-cometfeb1823-sources}\hypertarget{nde-cometfeb1823-sources}{}\zlabel{nde-cometfeb1823-sources}
\begin{center}\textbf{Quellen zu Komet (15. Februar 1823)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Bd.~VI} (Göttingen, 1874), S.~442--443. Der Erstdruck erschien unter der Überschrift \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~26, 15. Februar 1823, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000251/full/1600,/0/default.jpg}{249}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000252/full/1600,/0/default.jpg}{250} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000253/full/1600,/0/default.jpg}{251}. Die Digitalisate stammen aus der Niedersächsischen Staats- und Universitätsbibliothek Göttingen. Der Bericht gibt Beobachtungen wieder, die Rümker Gauß in einem Brief aus Paramatta mitteilte. Er verweist auf den \hyperlink{native-425}{Bericht vom 24. Mai 1819} über Enckes Entdeckung.
\par\smallskip\noindent Der Erstdruck schreibt Enckes Namen \textit{Enke} und verwendet andere Zeitzeichen und Dezimalzeichen. Dort fehlen der eingeklammerte Verweis auf S.~420 und die Punktreihen neben den beiden Bedeckungszeiten. Die Tabelle und die Angaben zur Bedeckung und zur Länge folgen der Werkausgabe, einschließlich der nur stellenweise angegebenen Einheiten, der Schreibung \textit{Paramatta} und der Sternzeitstunde 13 am 22. Juni, die auch in der Zeitschrift steht. Der Bericht lässt offen, was \textit{mittlere} bei den Koordinaten bedeutet. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Mondsterne (Februar 1823)}{nde-nicolai1823-sources}\hypertarget{nde-nicolai1823-sources}{}\zlabel{nde-nicolai1823-sources}
\begin{center}\textbf{Quellen zu Mondsterne (Februar 1823)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Nicolais \textit{Mondsterne} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Gauß’ \textit{Werken}, Band~VI} (Göttingen, 1874), S.~443--445. Der Aufsatz erschien zuerst als \textit{Berechnung der Meridiandifferenz zweier Orte, aus correspondirenden Mondsculminationen} in den von H.~C. Schumacher herausgegebenen \textit{Astronomischen Nachrichten}, Band~II, Nr.~26 (Februar 1823), Sp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00021/full/1800,/0/default.jpg}{17--18}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00022/full/1800,/0/default.jpg}{19--20}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00025/full/1800,/0/default.jpg}{21--22} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00026/full/1800,/0/default.jpg}{23--24}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek. Der Band erschien 1824 in Altona.
\par\smallskip\noindent Die Werkausgabe enthält die Überschrift \textit{Mondsterne} und die eingeklammerte Adressierung an Schumacher. Ihre Reihe aus 22 Strichen kennzeichnet die Auslassung von Nicolais Rechenbeispielen aus Sp.~20--24 des Erstdrucks. Dazu gehören Beobachtungen vom 3., 4. und 5. März und ein Vergleich zwischen Dorpat und Mannheim. Die Übertragung folgt der Notation der Werkausgabe, einschließlich der Reihenfolge der Faktoren im Ausdruck, der die stündliche Bewegung mit der Meridiandifferenz verknüpft, des Wurzelzeichens ohne Überstrich, des Buchstabens $s$ im Absatz nach der Formel für den wahrscheinlichen Fehler und des hochgestellten aufrechten s in $0^{\mathrm{s}}1$. Im Erstdruck steht dagegen in Sp.~24 $0^{\prime\prime}{,}1$. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Fadenintervalle (November 1823)}{nde-wire1823-sources}\hypertarget{nde-wire1823-sources}{}\zlabel{nde-wire1823-sources}
\begin{center}\textbf{Quellen zu Fadenintervalle (November 1823)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ \textit{Fadenintervalle} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~445--448. Der Aufsatz erschien zuerst als \textit{Neue Methode, die gegenseitigen Abstände der Fäden in Meridian-Fernröhren zu bestimmen} in den von H.~C. Schumacher herausgegebenen \textit{Astronomischen Nachrichten}, Band~II, Nr.~43 (November 1823), Sp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00218/full/1800,/0/default.jpg}{371--372}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00219/full/1800,/0/default.jpg}{373--374} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049427_00220/full/1800,/0/default.jpg}{375--376}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek. Der Band erschien 1824 in Altona.
\par\smallskip\noindent Der Erstdruck nennt Gauß als \textit{Hofrath und Ritter} und trägt seine Unterschrift. Die Werkausgabe hat die Überschrift \textit{Fadenintervalle} und schreibt den Namen des Optikers \textit{Frauenhofer}, wo im Erstdruck \textit{Fraunhofer} steht. Beim zweiten wahren Abstand für Faden I am 23. Oktober steht in Sp.~374 des Erstdrucks 10 24,06. Die Übertragung behält die Lesung 10 24.86 der beschädigten Ziffer in der Werkausgabe bei. Die Einheitenzeichen stehen an den Stellen, an denen sie auch in der Werkausgabe stehen. \textit{Theoria Combinationis Observationum} ist die von Gauß verwendete Kurzform des Titels. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Bedeckung der Plejaden (29. August 1820)}{nde-pleiades1824-sources}\hypertarget{nde-pleiades1824-sources}{}\zlabel{nde-pleiades1824-sources}
\begin{center}\textbf{Quellen zur Bedeckung der Plejaden (29. August 1820)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht \textit{Sternbedeckung} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~448. Gauß teilte die Göttinger Beobachtungen in einem Brief mit. Die Werkausgabe nennt Bessel in eckigen Klammern als Empfänger. Die entsprechende Stelle steht in den \textit{Astronomischen Nachrichten}, Band~III, Nr.~50 (Februar 1824), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00023/full/1800,/0/default.jpg}{Sp.~22}, in der von Bessel mitgeteilten Untersuchung \textit{Berechnung verschiedener Sternbedeckungen} von Rosenberger, Strehlke und Klupsz. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00021/full/1800,/0/default.jpg}{Überschrift der Untersuchung} und die Textstelle stammen aus dem Exemplar der Bayerischen Staatsbibliothek. H.~C. Schumacher gab den Band 1825 in Altona heraus.
\par\smallskip\noindent Die Tabelle der Werkausgabe hat vier Zeilen, enthält zwei Wiederholungsstriche und setzt die Einheitenzeichen in die erste Zeile. Bei der ersten Zeitangabe für $\eta$ steht in der Zeitschrift an der Sekundenstelle 3,37 und in der Werkausgabe 37.37. Die Übertragung behält die Zahlen der Werkausgabe und die eingeklammerte Erläuterung zu $x$ bei. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (21. April 1824)}{nde-bode1824april-sources}\hypertarget{nde-bode1824april-sources}{}\zlabel{nde-bode1824april-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (21. April 1824)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Brief vom 21. April 1824 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~449--450. Bodes \textit{Astronomisches Jahrbuch für 1827} (Berlin, 1824), S.~\href{https://books.google.nl/books?id=4C8PAAAAQAAJ&pg=PA128&redir_esc=y}{128}, \href{https://books.google.nl/books?id=4C8PAAAAQAAJ&pg=PA129&redir_esc=y}{129} und \href{https://books.google.nl/books?id=4C8PAAAAQAAJ&pg=PA130&redir_esc=y}{130}, druckt ihn unter der Überschrift \textit{Meridianbeobachtungen des Kometen von 1824}. Die Links führen zum Digitalisat in Google Books.
\par\smallskip\noindent Der Erstdruck datiert die ersten beiden Beobachtungszeilen auf den 31. Januar und den 3. Februar. In der Werkausgabe stehen der 31. Februar und der 3. Januar. Die Übertragung behält die Datumsangaben der Werkausgabe, die leere Sekundenstelle und den Doppelpunkt in der Zeile für den 20. sowie die beiden Gruppen von je 16 Vergleichszeilen bei. Der Wert $+963.4$ und Gauß’ Vermutung eines Fehlers von einer Zeitminute in der Rektaszension der Altonaer Beobachtung bleiben wie gedruckt erhalten. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Kometenbericht vom Juni 1824}{nde-cometjun1824-sources}\hypertarget{nde-cometjun1824-sources}{}\zlabel{nde-cometjun1824-sources}
\begin{center}\textbf{Quellen zum Kometenbericht vom Juni 1824}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~450. Gauß’ Bericht erschien zuerst unter der Überschrift \textit{Beobachtungen des Cometen von 1824 in Göttingen} in den \textit{Astronomischen Nachrichten}, Band~III, Nr.~59 (Juni 1824), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00102/full/1800,/0/default.jpg}{Sp.~179--180} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00103/full/1800,/0/default.jpg}{Sp.~181--182}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek. H.~C. Schumacher gab den Band 1825 in Altona heraus.
\par\smallskip\noindent Der Erstdruck gibt als mittlere Zeit für den 3. Februar 11 55 7,1 an und endet mit Gauß’ Unterschrift. Die Werkausgabe gibt 11 35 7.1 an und endet mit der letzten Beobachtung. Die Übertragung folgt der Werkausgabe und behält die Leerstelle und die vier Punkte am 20. Februar sowie den abgesetzten Punkt vor der Rektaszension am 27. Februar bei. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (5. August 1825)}{nde-bodeaug1825-sources}\hypertarget{nde-bodeaug1825-sources}{}\zlabel{nde-bodeaug1825-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (5. August 1825)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Brief vom 5. August 1825 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~451. Johann Elert Bodes \textit{Astronomisches Jahrbuch für 1828} (Berlin, 1825), \href{https://books.google.nl/books?id=GDAPAAAAQAAJ&pg=PA171&redir_esc=y}{S.~171} und \href{https://books.google.nl/books?id=GDAPAAAAQAAJ&pg=PA172&redir_esc=y}{S.~172}, druckt den Beitrag unter der Überschrift \textit{Meridian-Beobachtungen der Pallas und Ceres im Jahr 1825 vom Herrn Hofrath Ritter Gauss in Göttingen}. Die Links führen zum Digitalisat in Google Books.
\par\smallskip\noindent Das Jahrbuch nennt den 5. August als Einsendedatum. In der Werkausgabe steht das Datum in der Orts- und Datumszeile des Briefs aus Göttingen. Beide Drucke enthalten vierzehn Beobachtungen der Pallas und sieben Beobachtungen der Ceres. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Kometenbericht vom 10. April 1826}{nde-biela1826-sources}\hypertarget{nde-biela1826-sources}{}\zlabel{nde-biela1826-sources}
\begin{center}\textbf{Quellen zum Kometenbericht vom 10. April 1826}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~451--453. Der Bericht erschien ohne Unterschrift unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~57 (10. April 1826), S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00567/full/1550,/0/default.jpg}{561}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00568/full/1550,/0/default.jpg}{562}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00569/full/1550,/0/default.jpg}{563}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00570/full/1550,/0/default.jpg}{564} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538703_00571/full/1550,/0/default.jpg}{565}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek. Der Bericht verweist auf die früheren Anzeigen in \hyperlink{native-422}{Nr.~28} und \hyperlink{native-425}{Nr.~83} von 1819.
\par\smallskip\noindent Der eingeklammerte Verweis auf S.~417 und 420 gehört zur Werkausgabe. Die Tabellen folgen dieser Ausgabe. Dazu gehören die erste Längenangabe ohne Sekundenzeichen und das Kürzel O ohne Punkt in der vierten Längenzeile. Sowohl in der Zeitschrift als auch in der Werkausgabe stehen an den betreffenden Stellen $4\frac{3}{4}$ und $3\frac{3}{8}$ Jahre. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Hardys Pendeluhr (26. Juni 1826)}{nde-hardy1826-sources}\hypertarget{nde-hardy1826-sources}{}\zlabel{nde-hardy1826-sources}
\begin{center}\textbf{Quellen zu Hardys Pendeluhr (26. Juni 1826)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht \textit{Hardy’s Pendeluhr} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~453--454. Der Bericht erschien ohne Unterschrift unter \textit{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~101 (26. Juni 1826), \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538704_00329/full/1550,/0/default.jpg}{S.~1001} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538704_00330/full/1550,/0/default.jpg}{S.~1002}. Die Links führen zum Exemplar der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck bringt die 21 Beobachtungen in einer Tabelle und liest \textit{retardirt}, wo in der Werkausgabe \textit{retradirt} steht. Die Übertragung gibt den beschriebenen Rückgang des täglichen Gangs wieder und folgt den Tabellen der Werkausgabe, einschließlich der beiden hochgestellten Sekundenzeichen und der Leerstelle für den täglichen Gang am 17. Juni. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Bode (10. Juli 1826)}{nde-bodejul1826-sources}\hypertarget{nde-bodejul1826-sources}{}\zlabel{nde-bodejul1826-sources}
\begin{center}\textbf{Quellen zu Gauß an Bode (10. Juli 1826)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Brief vom 10. Juli 1826 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{den \textit{Werken}, Band~VI} (Göttingen, 1874), S.~454--455. Johann Elert Bodes \textit{Astronomisches Jahrbuch für 1829} (Berlin, 1826), \href{https://books.google.nl/books?id=LxwPAAAAQAAJ&pg=PA144&redir_esc=y}{S.~144} und \href{https://books.google.nl/books?id=LxwPAAAAQAAJ&pg=PA145&redir_esc=y}{S.~145}, nennt das Einsendedatum und druckt den Brief unter der Überschrift \textit{Meridian-Beobachtungen der Pallas und Ceres im Jahr 1826}. Die Links führen zum Digitalisat in Google Books.
\par\smallskip\noindent Jede Tabelle enthält acht Beobachtungen. Die beiden Doppelpunkte und die drei Striche in der Pallas-Tabelle sowie der Doppelpunkt in der ersten Ceres-Zeile sind aus der Werkausgabe übernommen. Auch im Erstdruck ist von einem Stern 10. Größe die Rede. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Beitrag „Chronometrische Längenbestimmungen“}{nde-chronometric1826-sources}\hypertarget{nde-chronometric1826-sources}{}\zlabel{nde-chronometric1826-sources}
\begin{center}\textbf{Quellen zum Beitrag „Chronometrische Längenbestimmungen“}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Chronometrische Längenbestimmungen} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), S.~455--459. Der Erstdruck in den \textit{Astronomischen Nachrichten}, Band~V, Nr.~110, bezeichnet den Beitrag als Auszug aus einem Schreiben von Gauß an den Herausgeber. Im Exemplar der Bayerischen Staatsbibliothek steht er in den Spalten \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00124/full/1500,/0/default.jpg}{227--228}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00125/full/1500,/0/default.jpg}{229--230}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00126/full/1500,/0/default.jpg}{231--232} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049430_00127/full/1500,/0/default.jpg}{233--234}. Die Werkausgabe datiert den Beitrag auf November 1826. Der gebundene Zeitschriftenband trägt die Jahreszahl 1827.
\par\smallskip\noindent Die Werkausgabe enthält Ernst Scherings Anmerkung zu den Beobachtungen von Dr. Tiarks auf der Expedition der englischen Admiralität von 1824. In ihrem Text steht die Nummer 4 zweimal, über dem $S$ unter dem ersten Wurzelzeichen steht ein Strich, und der erste Vergleich in Greenwich wird auf Juni datiert. Die Zeitschrift druckt die Nummer 3 zweimal und setzt unter das erste Wurzelzeichen ein $S$ ohne Strich. Im Fließtext nennt sie Januar, in der Tabelle Juni. Bei der Bremer Rechnung nennt sie zudem den Stand des gedachten Chronometers und am Schluss Gauß als Unterzeichner. Die Übertragung folgt dem Text und der Tabellenanordnung der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Kometenbericht (September 1827)}{nde-comet1827-sources}\hypertarget{nde-comet1827-sources}{}\zlabel{nde-comet1827-sources}
\begin{center}\textbf{Quellen zu Kometenbericht (September 1827)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Comet} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), S.~459--460. Heinrich Christian Schumacher berichtet über Gauß’ Meridianbeobachtungen und die von Peters berechnete Bahn. Der Erstdruck erschien im September 1827 in den \textit{Astronomischen Nachrichten}, Band~VI, Nr.~123, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049431_00038/full/1550,/0/default.jpg}{Sp.~43--44}. Der gebundene Band der Bayerischen Staatsbibliothek trägt die Jahreszahl 1828.
\par\smallskip\noindent Die Werkausgabe gibt für die letzte Zeitangabe 47~27.0 und druckt nach der 5 in der Bahnneigung ein nach rechts offenes Zeichen, das hier als aufrechtes \textup{c} wiedergegeben wird. Im Erstdruck steht an diesen Stellen 47~27,7 beziehungsweise 50. Er liest außerdem \textit{Perihels} statt \textit{Prihels} und zeichnet mit \textit{S.} Die Übertragung folgt den Zahlen, dem Zeichen des aufsteigenden Knotens, der Tabellenanordnung und der ausgeschriebenen Unterschrift der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Pallasbeobachtungen (Oktober 1827)}{nde-pallas1827-sources}\hypertarget{nde-pallas1827-sources}{}\zlabel{nde-pallas1827-sources}
\begin{center}\textbf{Quellen zu Pallasbeobachtungen (Oktober 1827)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Pallas} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), S.~460. Heinrich Christian Schumacher gibt die vier Beobachtungen wieder, die Gauß ihm mitgeteilt hat. Der Erstdruck erschien als \textit{Pallasbeobachtungen} im Oktober 1827 in den \textit{Astronomischen Nachrichten}, Band~VI, Nr.~124, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049431_00050/full/1550,/0/default.jpg}{Sp.~67--68}. Der gebundene Band der Bayerischen Staatsbibliothek trägt die Jahreszahl 1828.
\par\smallskip\noindent Die Werkausgabe setzt die Einheiten in die erste Zeile und gibt Schumachers Nachnamen wieder, wo der Erstdruck mit \textit{S.} zeichnet. Die Tabelle und die Unterschrift folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Größte Sonnenhöhe (1827)}{nde-sunheight1827-sources}\hypertarget{nde-sunheight1827-sources}{}\zlabel{nde-sunheight1827-sources}
\begin{center}\textbf{Quellen zu Größte Sonnenhöhe (1827)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt \textit{Grösste Sonnenhöhe} in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), S.~460--461. Die Werkausgabe nennt S.~92 der von Heinrich Christian Schumacher herausgegebenen \textit{Astronomischen Hülfstafeln} für 1827. Schumacher hat den Beitrag unterzeichnet und schreibt die Bemerkung zur Berechnung der Stundenwinkel Gauß zu.
\par\smallskip\noindent Die Übertragung umfasst den Beitrag in der Werkausgabe bis zu Schumachers Unterschrift. Die im letzten Satz erwähnte Tafel fehlt in diesem Text. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Beobachtungen der Ceres in Göttingen (1829)}{nde-ceres1829-sources}\hypertarget{nde-ceres1829-sources}{}\zlabel{nde-ceres1829-sources}
\begin{center}\textbf{Quellen zu Beobachtungen der Ceres in Göttingen (1829)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Beitrag auf S.~462 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß’ Beobachtungen erschienen erstmals als \textit{Beobachtungen der Ceres in Göttingen} in den \textit{Astronomischen Nachrichten}, Band~VII, Nr.~161, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049432_00211/full/1800,/0/default.jpg}{Sp.~329--330}, im Juni 1829.
\par\smallskip\noindent Die Werkausgabe nennt Gauß in der eingeklammerten Überschrift und fasst alle acht Beobachtungen in einer Tabelle zusammen. Das Feld für die Deklination am 16. März bleibt dort leer. Der Erstdruck ordnet die Beobachtungen in zwei Blöcken an, setzt einen Strich in das Feld und schließt mit Gauß’ Unterschrift. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauss an Schumacher (20. Juli 1830)}{nde-cerespallas1830-sources}\hypertarget{nde-cerespallas1830-sources}{}\zlabel{nde-cerespallas1830-sources}
\begin{center}\textbf{Quellen zu Gauss an Schumacher (20. Juli 1830)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Brief vom 20. Juli 1830 an Heinrich Christian Schumacher auf S.~462 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Der Auszug erschien erstmals in den \textit{Astronomischen Nachrichten}, Band~VIII, Nr.~185, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049433_00169/full/1800,/0/default.jpg}{Sp.~321--322}, im August 1830.
\par\smallskip\noindent Für Pallas gibt die Werkausgabe am 27. April in der Sekundenstelle der mittleren Zeit 58.5 an und am 30. April die Zeit 81~44.3. Im Erstdruck stehen an diesen Stellen 58,6 und 31~44,3. Dort ist auch die Überschrift zur Cerestabelle länger, und der Brief endet mit Gauß’ Unterschrift. Wortlaut, Zahlen und Tabellenanordnung folgen hier der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauss an Schumacher (12. Mai 1832)}{nde-mercury1832-sources}\hypertarget{nde-mercury1832-sources}{}\zlabel{nde-mercury1832-sources}
\begin{center}\textbf{Quellen zu Gauss an Schumacher (12. Mai 1832)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief auf S.~463 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 12. Mai 1832 an Heinrich Christian Schumacher. Der Brief erschien in den \textit{Astronomischen Nachrichten}, Band~X, Nr.~225, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049435_00080/full/1800,/0/default.jpg}{Sp.~143--144}, ausgegeben am 3. Juli 1832.
\par\smallskip\noindent Bei den Deklinationsangaben stehen in der Werkausgabe ein hochgestelltes \textup{s} nach der 43, der Wert 44.4 in der zweiten Zeile und ein zweites $\alpha$ vor der Abkürzung für Deklination. Der Erstdruck hat dort ein doppeltes Strichzeichen, gibt 44,3 an und lässt das zweite $\alpha$ weg. Er hat außerdem eine längere Überschrift und schließt mit Gauß’ Unterschrift. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Opposition der Pallas (1834)}{nde-pallas1834-sources}\hypertarget{nde-pallas1834-sources}{}\zlabel{nde-pallas1834-sources}
\begin{center}\textbf{Quellen zu Opposition der Pallas (1834)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Beitrag auf S.~463 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher gibt drei Beobachtungen wieder, die Carl Friedrich Gauß in Göttingen gemacht hat. Der Beitrag erschien in den \textit{Astronomischen Nachrichten}, Band~XI, Nr.~262, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049436_00218/full/1800,/0/default.jpg}{Sp.~403--404}, ausgegeben am 9. Juli 1834. Der Katalog der Bayerischen Staatsbibliothek datiert den gebundenen Band auf 1833.
\par\smallskip\noindent Die Werkausgabe setzt die Einheiten zur ersten Beobachtung und gibt die Unterschrift als \textit{Schumacher.} wieder. Der Erstdruck setzt die Einheiten in eine eigene Zeile und zeichnet mit \textit{S.} Tabelle und Unterschrift folgen hier der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Sternbedeckung an der Göttinger Sternwarte (1838)}{nde-occultation1838-sources}\hypertarget{nde-occultation1838-sources}{}\zlabel{nde-occultation1838-sources}
\begin{center}\textbf{Quellen zu Sternbedeckung an der Göttinger Sternwarte (1838)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Beitrag auf S.~463 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß und Goldschmidt beobachteten die Bedeckung am 27. Juni 1838. Heinrich Christian Schumacher veröffentlichte ihre Beobachtungen in den \textit{Astronomischen Nachrichten}, Band~XVI, Nr.~361, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049441_00011/full/1800,/0/default.jpg}{Sp.~5--6}, in der Werkausgabe auf den 18. Oktober 1838 datiert.
\par\smallskip\noindent Der Erstdruck bezeichnet Minuten und Sekunden mit Strichzeichen und zeichnet mit \textit{S.} Die Werkausgabe verwendet hochgestellte Buchstaben für die Zeiteinheiten und schreibt Schumachers Nachnamen aus. Die Übertragung folgt deren Schreibweise und Unterschrift. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Beobachtung der Sonnenfinsternis in Göttingen (15. März 1838)}{nde-eclipse1838-sources}\hypertarget{nde-eclipse1838-sources}{}\zlabel{nde-eclipse1838-sources}
\begin{center}\textbf{Quellen zu Beobachtung der Sonnenfinsternis in Göttingen (15. März 1838)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Text auf S.~464 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher berichtet über Gauß’ Beobachtung vom 15. März 1838. Der Erstdruck erschien am 30. Mai 1839 unter den \textit{Vermischten Nachrichten}. \textit{Astronomische Nachrichten}, Band~XVI, Nr.~378, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049441_00162/full/1800,/0/default.jpg}{Sp.~303}.
\par\smallskip\noindent Die Werkausgabe nennt das Beobachtungsdatum bei der Zeitangabe und gibt Schumachers Unterschrift wieder. Der Erstdruck nennt das Datum im vorangehenden Bericht aus Rostock und fügt hinzu, dass in Altona kein Zeitpunkt der Finsternis beobachtet werden konnte. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Bedeckung von 42 Omega Strich Geminorum (1841)}{nde-occultation1841-sources}\hypertarget{nde-occultation1841-sources}{}\zlabel{nde-occultation1841-sources}
\begin{center}\textbf{Quellen zu Bedeckung von 42 Omega Strich Geminorum (1841)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Text auf S.~464 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Die Mitteilung von Heinrich Christian Schumacher gibt Beobachtungen von Carl Friedrich Gauß und Dr. Goldschmidt vom 23. Mai 1841 wieder. Das Heft des Erstdrucks ist auf den 5. August 1841 datiert. \textit{Astronomische Nachrichten}, Band~XVIII, Nr.~430, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049443_00194/full/1800,/0/default.jpg}{Sp.~367--368}.
\par\smallskip\noindent Die Werkausgabe nennt das Jahr und gibt Schumachers Unterschrift wieder. Der Erstdruck hat eine eigene Überschrift, \textit{Sternbedeckung}, und verwendet andere Zeichen für die Zeiteinheiten. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Mitteilung über Goldschmidts Kometenbeobachtungen}{nde-goldschmidtobs1842-sources}\hypertarget{nde-goldschmidtobs1842-sources}{}\zlabel{nde-goldschmidtobs1842-sources}
\begin{center}\textbf{Quellen zu Mitteilung über Goldschmidts Kometenbeobachtungen}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Text auf S.~464 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Die Notiz verweist auf den Brief vom 27. November 1842, mit dem Carl Friedrich Gauß aus Göttingen Heinrich Christian Schumacher Goldschmidts Beobachtungen mitteilte. \textit{Astronomische Nachrichten}, Band~XX, Nr.~465, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049445_00088/full/1800,/0/default.jpg}{Sp.~159--160}.
\par\smallskip\noindent Die Werkausgabe nennt in der Quellenangabe den 5. Januar 1842, das Heft des Erstdrucks dagegen den 5. Januar 1843. Die eingeklammerte Notiz behält die Datierung der Werkausgabe bei. Die Zahlentabelle steht im Brief des Erstdrucks und gehört nicht zum Umfang der Notiz. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Mitteilung über Goldschmidts elliptische Elemente (1844)}{nde-goldschmidtelements1844-sources}\hypertarget{nde-goldschmidtelements1844-sources}{}\zlabel{nde-goldschmidtelements1844-sources}
\begin{center}\textbf{Quellen zu Mitteilung über Goldschmidts elliptische Elemente (1844)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Text auf S.~464 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Die Notiz verweist auf den am 18. Januar 1844 erschienenen Brief von Carl Friedrich Gauß an Heinrich Christian Schumacher vom 2. Januar 1844. Sie nennt Dr. Goldschmidt als den Berechner der Elemente. \textit{Astronomische Nachrichten}, Band~XXI, Nr.~494, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00119/full/1800,/0/default.jpg}{Sp.~221--222}.
\par\smallskip\noindent Die Werkausgabe enthält eine eingeklammerte Notiz zu den Elementen. Der Brief im Erstdruck enthält die Elemente, eine Vergleichstabelle und Gauß’ Erläuterungen. Die Übertragung folgt dem Umfang der Notiz in der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauss an Schumacher (17. Januar 1844)}{nde-cometletterjan1844-sources}\hypertarget{nde-cometletterjan1844-sources}{}\zlabel{nde-cometletterjan1844-sources}
\begin{center}\textbf{Quellen zu Gauss an Schumacher (17. Januar 1844)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Text auf S.~464--465 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb den Brief am 17. Januar 1844 in Göttingen an Heinrich Christian Schumacher. Das Heft des Erstdrucks ist auf den 8. Februar 1844 datiert. \textit{Astronomische Nachrichten}, Band~XXI, Nr.~495, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00126/full/1800,/0/default.jpg}{Sp.~235--236}.
\par\smallskip\noindent Die Quellenangabe der Werkausgabe lautet \textit{Astronomisehe}. Ihre Tabelle nennt den 13. Dezember 1842, die des Erstdrucks den 13. Dezember 1843. Die Werkausgabe spricht von mehreren Chronometern, der Erstdruck von einem. Die Übertragung behält die Lesarten der Werkausgabe und die beiden Punkte bei den Sekundenangaben bei. Der Erstdruck enthält in \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00127/full/1800,/0/default.jpg}{Sp.~237--238} auch die Ephemeride und die zweiten Elemente. Sie gehören nicht zum Umfang des gesammelten Auszugs. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Schumachers Kometenbericht (17. Februar 1844)}{nde-cometreportfeb1844-sources}\hypertarget{nde-cometreportfeb1844-sources}{}\zlabel{nde-cometreportfeb1844-sources}
\begin{center}\textbf{Quellen zu Schumachers Kometenbericht (17. Februar 1844)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Text auf S.~465 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher berichtet über Beobachtungen und Vergleiche, die Gauß ihm mitgeteilt hat, sowie über Berechnungen von Dr. Goldschmidt. Das Heft des Erstdrucks ist auf den 17. Februar 1844 datiert. \textit{Astronomische Nachrichten}, Band~XXI, Nr.~496, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049446_00132/full/1800,/0/default.jpg}{Sp.~247--248}.
\par\smallskip\noindent Der Bericht in der Werkausgabe gibt $3^{\prime}34^{\prime\prime}18$ für den Abstand an, um den der Komet dem Stern vorausging. Der Erstdruck gibt $3^{\prime}44^{\prime\prime}18$ an und druckt anschließend die am Schluss erwähnte Vergleichstabelle ab. Die Übertragung folgt der Lesart und dem Umfang des Berichts in der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Beobachtung der Mondfinsternis vom 31. Mai 1844 in Göttingen}{nde-lunareclipse1844-sources}\hypertarget{nde-lunareclipse1844-sources}{}\zlabel{nde-lunareclipse1844-sources}
\begin{center}\textbf{Quellen zu Beobachtung der Mondfinsternis vom 31. Mai 1844 in Göttingen}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht auf S.~466 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß und Goldschmidt machten die Beobachtungen. Gauß unterzeichnete den Bericht. Er erschien in den \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~506, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00024/full/1800,/0/default.jpg}{Sp.~31--32}, ausgegeben am 20. Juni 1844. Der Katalog der Bayerischen Staatsbibliothek datiert den gebundenen Band auf 1845.
\par\smallskip\noindent Beim Eintritt von Aristarch gibt die Werkausgabe für Goldschmidts Beobachtung 32 Minuten an, der Erstdruck 52. Im Erstdruck ist zudem vom Rand des Mondes die Rede, der am weitesten vom Mittelpunkt des Schattens entfernt ist. Die Werkausgabe spricht vom entfernten Rand. Die Übertragung folgt der Werkausgabe und belässt Goldschmidts 15~1~21 in der Zeile Plinius~I.
\par\smallskip\noindent Der kurze Strich vor Goldschmidts Eintrag zum Eintritt von Dionysius ist als Minuszeichen gesetzt. Gauß’ erste Austrittszeit behält den Punkt nach dem Stundenzeichen. Die Punktreihe beim Austritt von Grimaldi~II behält ihr Komma. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Beobachtungen und Elemente des Kometen (1. August 1844)}{nde-cometaug1844observations-sources}\hypertarget{nde-cometaug1844observations-sources}{}\zlabel{nde-cometaug1844observations-sources}
\begin{center}\textbf{Quellen zu Beobachtungen und Elemente des Kometen (1. August 1844)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht auf S.~466--467 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Der nicht unterzeichnete Beitrag in den \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~511, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00064/full/1800,/0/default.jpg}{Sp.~111--112}, ausgegeben am 1. August 1844, berichtet über Beobachtungen von Carl Friedrich Gauß. Der Katalog der Bayerischen Staatsbibliothek datiert den gebundenen Band auf 1845.
\par\smallskip\noindent Der Erstdruck enthält außerdem Beobachtungen von Rümker und die von Rümker und Funk berechneten Elemente. Der Auszug in der Werkausgabe endet mit der Anzahl von Gauß’ Vergleichen. Die Tabelle folgt der Werkausgabe bei den Zeitzeichen, dem Dezimalpunkt und den beiden Kometenzeichen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Mitteilung über Goldschmidts Kometenelemente (17. August 1844)}{nde-cometaug1844notice-sources}\hypertarget{nde-cometaug1844notice-sources}{}\zlabel{nde-cometaug1844notice-sources}
\begin{center}\textbf{Quellen zu Mitteilung über Goldschmidts Kometenelemente (17. August 1844)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der eingeklammerten Mitteilung auf S.~467 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Sie verweist auf den Brief, den Carl Friedrich Gauß am 28. Juli 1844 an Heinrich Christian Schumacher schrieb. Der Brief erschien in den \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~512, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00066/full/1800,/0/default.jpg}{Sp.~115--116}. Die Quellenangabe der Werkausgabe datiert das Heft auf den 17. August 1844.
\par\smallskip\noindent Der Brief nennt Dr. Goldschmidt als Urheber der Berechnung der parabolischen Elemente. Im Erstdruck stehen die Elemente, die Abweichungen von drei Beobachtungen, die Ephemeride und die Koordinatenausdrücke. Die Werkausgabe enthält die eingeklammerte Mitteilung. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Kometenbeobachtungen vom 8. und 10. August 1844}{nde-cometaug1844gauss-sources}\hypertarget{nde-cometaug1844gauss-sources}{}\zlabel{nde-cometaug1844gauss-sources}
\begin{center}\textbf{Quellen zu Gauß’ Kometenbeobachtungen vom 8. und 10. August 1844}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den beiden Abschnitten vom 8. und 10. August 1844 auf S.~467 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb an Heinrich Christian Schumacher. Beide Abschnitte erschienen zusammen in den \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~513, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00079/full/1800,/0/default.jpg}{Sp.~141--142} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00080/full/1800,/0/default.jpg}{Sp.~143--144}, ausgegeben am 22. August 1844.
\par\smallskip\noindent Der Erstdruck enthält eine Überschrift zum Schreiben von Gauß und eine Unterschrift. Beides fehlt im Auszug der Werkausgabe. Die Tabellen behalten deren Zeitzeichen, die kurze Markierung nach 48, die Wiederholungsstriche bei der Zeitangabe, die Dezimalpunkte und die Abkürzung G.~R. bei. Die gesonderten Beiträge über die Hamburger Beobachtungen und die Beobachtungen von Edward Cooper gehören nicht zum Auszug. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Schumacher (18. August 1844)}{nde-cometaug18-sources}\hypertarget{nde-cometaug18-sources}{}\zlabel{nde-cometaug18-sources}
\begin{center}\textbf{Quellen zu Gauß an Schumacher (18. August 1844)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief auf S.~467--468 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 18. August 1844 an Heinrich Christian Schumacher. Der Erstdruck erschien in der Beilage zu den \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~514, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00091/full/1800,/0/default.jpg}{Sp.~165--166}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00092/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~168} datiert die Beilage auf den 5. September 1844. Die Quellenangabe der Werkausgabe nennt das Briefdatum.
\par\smallskip\noindent Der Erstdruck bezeichnet Gauß als Direktor der Göttinger Sternwarte und enthält seine Unterschrift. Die Werkausgabe nennt Schumacher als Empfänger und endet mit dem Hinweis auf den einzigen Vergleich. Ihre Tabelle verwendet hochgestellte Buchstaben für die Zeiteinheiten, Dezimalpunkte und je drei Striche für die fehlenden Winkelangaben. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Auszüge aus Gauß’ Kometenbriefen vom September 1844}{nde-cometsep1844-sources}\hypertarget{nde-cometsep1844-sources}{}\zlabel{nde-cometsep1844-sources}
\begin{center}\textbf{Quellen zu Auszüge aus Gauß’ Kometenbriefen vom September 1844}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den Auszügen vom 1., 3., 6. und 8. September 1844 auf S.~468--469 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb an Heinrich Christian Schumacher. Die Zeitschrift druckte die vier Auszüge zusammen in den \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~516, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00103/full/1800,/0/default.jpg}{Sp.~189--190} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00104/full/1800,/0/default.jpg}{Sp.~191--192}. Die Quellenangabe der Werkausgabe datiert das Heft auf den 3. Oktober 1844.
\par\smallskip\noindent Bei der Rektaszension vom 31. August steht in der Werkausgabe ein hochgestelltes \(u\) nach der 8, im Erstdruck ein doppeltes Strichzeichen. Im Auszug vom 6. September steht in der Werkausgabe, dass das Ergebnis unter Berücksichtigung der Rektaszension beobachtet wurde. Im Erstdruck wurde es unter Berücksichtigung der Refraktion berechnet. Die Übertragung folgt den Lesarten der Werkausgabe.
\par\smallskip\noindent Gauß’ Bemerkung zum Radiusvektor bezieht sich auf die Koordinatenformeln in \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00066/full/1800,/0/default.jpg}{Nr.~512, Sp.~116} der Zeitschrift. Dieselbe Nummer nennt die \hyperlink{native-472-notice}{Mitteilung über Goldschmidts Elemente} in der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen für Gauß’ Briefe über De Vicos Kometen (Oktober und November 1844)}{nde-cometdevico-sources}\hypertarget{nde-cometdevico-sources}{}\zlabel{nde-cometdevico-sources}
\begin{center}\textbf{Quellen für Gauß’ Briefe über De Vicos Kometen (Oktober und November 1844)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den Auszügen vom 15. Oktober und 11. November 1844 auf S.~469--470 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb an Heinrich Christian Schumacher. In den \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~521, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00147/full/1800,/0/default.jpg}{Sp.~277--278}, steht unter den Auszügen der Name \textit{Gauss}. Die Überschrift der Ephemeride nennt De Vicos Kometen. Das Heft ist laut der Schlusszeile auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00148/full/1800,/0/default.jpg}{Sp.~280} auf den 28. November 1844 datiert.
\par\smallskip\noindent Die elliptischen Elemente stammen von Goldschmidt. Der Text in der Werkausgabe endet mit dem Satz, der die Ephemeride ankündigt. Die Zeitschrift druckt sie auf Sp.~277--280 mit einer abschließenden Erläuterung ihrer Spalte zur Lichtstärke. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Schumachers Bericht über d’Arrests Kometen (Januar 1845)}{nde-cometdarrest-sources}\hypertarget{nde-cometdarrest-sources}{}\zlabel{nde-cometdarrest-sources}
\begin{center}\textbf{Quellen zu Schumachers Bericht über d’Arrests Kometen (Januar 1845)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~470--471 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher berichtet über Beobachtungen von Petersen und Carl Friedrich Gauß. Der Bericht über den von d’Arrest entdeckten Kometen beginnt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00184/full/1800,/0/default.jpg}{Sp.~351} der \textit{Astronomischen Nachrichten}, Band~XXII, Nr.~526. Der Auszug in der Werkausgabe stammt aus \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049447_00185/full/1800,/0/default.jpg}{Sp.~353--354}. Die Quellenangabe der Werkausgabe datiert das Heft auf den 25. Januar 1845.
\par\smallskip\noindent Die Zeitschrift druckt auch Beobachtungen und Berechnungen weiterer Beteiligter, darunter die Bahnelemente von Rümker und Sievers. Der Auszug enthält Schumachers Bemerkungen zu den Elementen und endet mit der Angabe zum letzten Vergleichsstern auf Hardings Karte und Schumachers Unterschrift. Die Tabelle folgt bei den Wiederholungsangaben der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen für Meridianbeobachtung von Collas Kometen}{nde-cometcolla-sources}\hypertarget{nde-cometcolla-sources}{}\zlabel{nde-cometcolla-sources}
\begin{center}\textbf{Quellen für Meridianbeobachtung von Collas Kometen}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht auf S.~471 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher berichtet über eine Beobachtung, die Carl Friedrich Gauß am 12. Juni 1845 in Göttingen machte. Der Erstdruck steht in den \textit{Astronomischen Nachrichten}, Band~XXIII, Nr.~543, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049448_00121/full/1800,/0/default.jpg}{Sp.~225--226}. Die Quellenangabe der Werkausgabe nennt den 7. August 1845.
\par\smallskip\noindent Die Tabelle folgt der Werkausgabe bei den Zeitzeichen und der Überschrift für die mittlere Zeit. In der Werkausgabe steht Schumachers Unterschrift. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen für Erste Beobachtungen von Le Verriers Planeten}{nde-leverrierfirst-sources}\hypertarget{nde-leverrierfirst-sources}{}\zlabel{nde-leverrierfirst-sources}
\begin{center}\textbf{Quellen für Erste Beobachtungen von Le Verriers Planeten}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht auf S.~471 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher gibt drei Beobachtungen von Carl Friedrich Gauß wieder. Der Erstdruck steht in der Beilage zu den \textit{Astronomischen Nachrichten}, Band~XXV, Nr.~581, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00049/full/1800,/0/default.jpg}{Sp.~82}. Die Quellenangabe der Werkausgabe nennt den 22. Oktober 1846. Der Katalog der Bayerischen Staatsbibliothek datiert den gebundenen Band auf 1847.
\par\smallskip\noindent Der Zeitschriftenbericht enthält auch Beobachtungen und Messungen anderer Astronomen. Die Werkausgabe gibt die drei Zeilen von Gauß mit den wiederholten Minuszeichen und den leeren Gradangaben wieder. Der Auszug endet mit Schumachers Unterschrift. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen für Gauß an Schumacher über Le Verriers Planeten (22. Oktober 1846)}{nde-leverrierletter-sources}\hypertarget{nde-leverrierletter-sources}{}\zlabel{nde-leverrierletter-sources}
\begin{center}\textbf{Quellen für Gauß an Schumacher über Le Verriers Planeten (22. Oktober 1846)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief auf S.~471 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 22. Oktober 1846 an Heinrich Christian Schumacher über seine Beobachtung vom Vorabend. Der Brief steht unten auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00056/full/1800,/0/default.jpg}{der Doppelseite mit Sp.~95--96} der \textit{Astronomischen Nachrichten}, Band~XXV, Nr.~582. Die Quellenangabe der Werkausgabe nennt S.~95 und den 5. November 1846.
\par\smallskip\noindent Die Überschrift im Erstdruck nennt Gauß als Verfasser und den Herausgeber als Empfänger. Die Werkausgabe beginnt mit Ort und Datum. Ihre Schreibweise und der Schlusssatz über die Kreisbahn bleiben erhalten. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß an Schumacher über den Nadirpunkt (31. Oktober 1846)}{nde-nadir-sources}\hypertarget{nde-nadir-sources}{}\zlabel{nde-nadir-sources}
\begin{center}\textbf{Quellen zu Gauß an Schumacher über den Nadirpunkt (31. Oktober 1846)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Briefauszug auf S.~472 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 31. Oktober 1846 aus Göttingen an Heinrich Christian Schumacher. Der Auszug erschien zuerst in den \textit{Astronomischen Nachrichten}, Band~XXV, Nr.~579, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00030/full/1800,/0/default.jpg}{Sp.~43--44}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049450_00032/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~48} datiert das Heft auf den 10. Dezember 1846. Der Katalog der Bayerischen Staatsbibliothek datiert den gebundenen Band auf 1847.
\par\smallskip\noindent Die Abbildung folgt der Fassung in der Werkausgabe und enthält editierbare Vektorkonturen. Im Erstdruck stehen eine Überschrift und Gauß’ Unterschrift. Der Schlusssatz ist dort hervorgehoben. Der Text hier folgt der Fassung der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Meridianbeobachtungen des Neptun (August 1847)}{nde-neptune1847-sources}\hypertarget{nde-neptune1847-sources}{}\zlabel{nde-neptune1847-sources}
\begin{center}\textbf{Quellen zu Gauß’ Meridianbeobachtungen des Neptun (August 1847)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den Beobachtungen auf S.~472 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß machte die drei Beobachtungen am 12., 13. und 14. August 1847 in Göttingen und datierte den Bericht auf den 15. August. Der Erstdruck steht in den von Heinrich Christian Schumacher herausgegebenen \textit{Astronomischen Nachrichten}, Band~XXVI, Nr.~610, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00085/full/1800,/0/default.jpg}{Sp.~153--154}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00088/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~160} nennt den 30. August 1847. Der Katalog der Bayerischen Staatsbibliothek datiert den gebundenen Band auf 1848.
\par\smallskip\noindent Der Erstdruck enthält Gauß’ Unterschrift, kürzt die Überschriften ab und verwendet andere Zeitzeichen und Dezimaltrennzeichen. Tabelle und Verfasserangabe folgen hier der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Beobachtungen der Iris (September 1847)}{nde-iris1847-sources}\hypertarget{nde-iris1847-sources}{}\zlabel{nde-iris1847-sources}
\begin{center}\textbf{Quellen zu Gauß’ Beobachtungen der Iris (September 1847)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht von Carl Friedrich Gauß auf S.~473 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Der Bericht ist auf den 7. September 1847 datiert. Der Erstdruck steht in den \textit{Nachrichten von der Georg-Augusts-Universität und der Königl. Gesellschaft der Wissenschaften zu Göttingen}, Nr.~11 vom \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000163/full/1800,/0/default.jpg}{13. September 1847}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000168/full/1800,/0/default.jpg}{S.~166}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000169/full/1800,/0/default.jpg}{167} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN668664029_0003:00000170/full/1800,/0/default.jpg}{168}. Der Bericht beginnt auf S.~166 unter der Überschrift der Königlichen Gesellschaft der Wissenschaften.
\par\smallskip\noindent John Russell Hind entdeckte Iris. Gauß berichtet über seine eigenen Beobachtungen und unterscheidet Goldschmidts Elemente auf Grundlage der Beobachtungen von Gauß und Challis von der Bahn, die Gould eigens berechnete. Tabellenschreibweise und Zeichensetzung folgen hier der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Meridianbeobachtungen der Iris und des Neptun}{nde-irisneptune611-sources}\hypertarget{nde-irisneptune611-sources}{}\zlabel{nde-irisneptune611-sources}
\begin{center}\textbf{Quellen zu Gauß’ Meridianbeobachtungen der Iris und des Neptun}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~474 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß beobachtete Iris am 21. August 1847 und Neptun am 17. August. Heinrich Christian Schumacher berichtet über die Beobachtungen in den \textit{Mittheilungen} der \textit{Astronomischen Nachrichten}, Band~XXVI, Nr.~611, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00095/full/1800,/0/default.jpg}{Sp.~173--174}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00096/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~176} nennt den 16. September 1847. Der Katalog der Bayerischen Staatsbibliothek datiert den gebundenen Band auf 1848.
\par\smallskip\noindent Der Auszug der Werkausgabe hat eine eingeklammerte Überschrift und gibt beide Beobachtungen in seiner eigenen Schreibweise wieder. Er enthält auch die Bemerkung über die Fäden, die vorbeiziehenden Wolken und die nicht beobachtete Kulmination. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Meridianbeobachtungen der Iris (September 1847)}{nde-iris613-sources}\hypertarget{nde-iris613-sources}{}\zlabel{nde-iris613-sources}
\begin{center}\textbf{Quellen zu Gauß’ Meridianbeobachtungen der Iris (September 1847)}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~474 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Der Text der Werkausgabe beruht auf einem Brief von Carl Friedrich Gauß an Heinrich Christian Schumacher vom 5. September 1847 (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00105/full/1800,/0/default.jpg}{Sp.~193--194}), einem Bericht über spätere Beobachtungen (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00107/full/1800,/0/default.jpg}{Sp.~197--198}) und einer weiteren Beobachtung in den vermischten Nachrichten (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00112/full/1800,/0/default.jpg}{Sp.~207--208}). Alle drei stehen in den \textit{Astronomischen Nachrichten}, Band~XXVI, Nr.~613, laut Schlusszeile auf Sp.~208 ausgegeben am 14. Oktober 1847.
\par\smallskip\noindent Die Zeitschrift druckt im Brief die Elemente von Gould und Goldschmidt getrennt ab. Der Auszug der Werkausgabe setzt an diese Stelle vier Striche. Die Zahlenschreibweise, die fünf Beobachtungszeilen und die Einschränkungen zur Sichtbarkeit folgen hier der Werkausgabe. Die Lesart \textit{Din Luft} ist beibehalten. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Irisbeobachtungen im Oktober 1847}{nde-irisoctober-sources}\hypertarget{nde-irisoctober-sources}{}\zlabel{nde-irisoctober-sources}
\begin{center}\textbf{Quellen zu den Irisbeobachtungen im Oktober 1847}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt den Auszügen auf S.~475 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 11. und 21. Oktober 1847 an Heinrich Christian Schumacher. Zwischen den beiden Briefen berichtet Schumacher über Beobachtungen aus einem späteren Brief von Gauß.
\par\smallskip\noindent Die Auszüge stammen aus den \textit{Astronomischen Nachrichten}, Band~XXVI, Nr.~616, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00129/full/1800,/0/default.jpg}{Sp.~241--242} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00136/full/1800,/0/default.jpg}{Sp.~255--256}. Die Schlusszeile auf Sp.~256 datiert die Ausgabe auf den 8. November 1847. Die beiden Berichte geben für einige derselben Beobachtungen vom 13. und 14. Oktober unterschiedliche Werte an. An beiden Stellen folgen die Tabellen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Florabeobachtungen im Dezember 1847}{nde-flora622-sources}\hypertarget{nde-flora622-sources}{}\zlabel{nde-flora622-sources}
\begin{center}\textbf{Quellen zu den Florabeobachtungen im Dezember 1847}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Göttinger Bericht auf S.~476 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher berichtet über die Beobachtungen der Flora, die Carl Friedrich Gauß vom 10. bis 12. Dezember 1847 am Meridiankreis machte.
\par\smallskip\noindent Der Bericht erschien zuerst in den \textit{Astronomischen Nachrichten}, Band~XXVI, Nr.~622, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00186/full/1800,/0/default.jpg}{Sp.~352}, ausgegeben am 10. Januar 1848. In der Zeitschrift stehen Enckes Berliner Beobachtungen daneben. Die Göttinger Tabelle folgt bei den Einheiten und Leerstellen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Florabeobachtung vom 3. Januar 1848}{nde-flora623-sources}\hypertarget{nde-flora623-sources}{}\zlabel{nde-flora623-sources}
\begin{center}\textbf{Quellen zur Florabeobachtung vom 3. Januar 1848}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief auf S.~476 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 4. Januar 1848 an Heinrich Christian Schumacher über seine Beobachtung der Flora am Vortag.
\par\smallskip\noindent Der Brief erschien in den \textit{Astronomischen Nachrichten}, Band~XXVI, Nr.~623, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049451_00194/full/1800,/0/default.jpg}{Sp.~367}, ausgegeben am 17. Januar 1848. In der Zeitschrift stehen Quirlings Bahnelemente daneben. Der Brief in der Werkausgabe enthält zwei von Goldschmidt berechnete Abweichungen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Florabeobachtung vom 5. Januar 1848}{nde-flora625-sources}\hypertarget{nde-flora625-sources}{}\zlabel{nde-flora625-sources}
\begin{center}\textbf{Quellen zur Florabeobachtung vom 5. Januar 1848}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~476 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 10. Januar 1848 an Heinrich Christian Schumacher über die Beobachtung der Flora vom 5. Januar.
\par\smallskip\noindent Der Auszug erschien in den \textit{Astronomischen Nachrichten}, Band~XXVII, Nr.~625, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00015/full/1800,/0/default.jpg}{Sp.~13--14} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00016/full/1800,/0/default.jpg}{Sp.~15--16}, ausgegeben am 29. Januar 1848. Gauß vergleicht die Beobachtungsbedingungen am 3. und 5. Januar und gibt zwei Abweichungen für Goldschmidts Elemente an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief über Grahams Planeten vom 22. Mai 1848}{nde-graham639-sources}\hypertarget{nde-graham639-sources}{}\zlabel{nde-graham639-sources}
\begin{center}\textbf{Quellen zum Brief über Grahams Planeten vom 22. Mai 1848}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~477 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 22. Mai 1848 an Heinrich Christian Schumacher über seine ersten beiden Beobachtungen von Grahams Planeten.
\par\smallskip\noindent Der Erstabdruck steht in den \textit{Astronomischen Nachrichten}, Band~XXVII, Nr.~639, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00126/full/1800,/0/default.jpg}{Sp.~235--236}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00128/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~240} nennt den 10. Juni 1848. Das hochgestellte Zeichen nach dem Monatsnamen und die Zeitschreibweise in der Tabelle folgen der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief über Grahams Planeten vom 4. Juni 1848}{nde-graham641-sources}\hypertarget{nde-graham641-sources}{}\zlabel{nde-graham641-sources}
\begin{center}\textbf{Quellen zum Brief über Grahams Planeten vom 4. Juni 1848}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief auf S.~477 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 4. Juni 1848 an Heinrich Christian Schumacher. Er fügt eine Beobachtung vom 24. Mai hinzu und gibt die von Goldschmidt berechneten Elemente an.
\par\smallskip\noindent Der Brief erschien zuerst in den \textit{Astronomischen Nachrichten}, Band~XXVII, Nr.~641, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00141/full/1800,/0/default.jpg}{Sp.~265--266}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049452_00144/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~272} nennt den 29. Juni 1848. Die Zeitschrift druckt unmittelbar nach dem Brief einen Vergleich der Meridianbeobachtungen mit den Elementen in 27 Zeilen ab. Der Text auf S.~477 endet mit dem Satz über die Abnahme des Instruments. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Brief über Hinds Stern vom 19. August 1848}{nde-hind650-sources}\hypertarget{nde-hind650-sources}{}\zlabel{nde-hind650-sources}
\begin{center}\textbf{Quellen zum Brief über Hinds Stern vom 19. August 1848}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~478 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 19. August 1848 an Heinrich Christian Schumacher über seine Beobachtung von Hinds Stern am 30. Juli und den von Goldschmidt bestimmten mittleren Ort.
\par\smallskip\noindent Der Brief erschien in den \textit{Astronomischen Nachrichten}, Band~XXVIII, Nr.~650, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049453_00016/full/1800,/0/default.jpg}{Sp.~23--24}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049453_00020/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~32} nennt den 2. November 1848. Die Zeitschrift enthält den Vergleich, den die Werkausgabe durch drei Striche auslässt. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Beobachtungen der Parthenope}{nde-parthenope719-sources}\hypertarget{nde-parthenope719-sources}{}\zlabel{nde-parthenope719-sources}
\begin{center}\textbf{Quellen zu den Beobachtungen der Parthenope}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~478 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Heinrich Christian Schumacher berichtet über die Beobachtungen der Parthenope, die Carl Friedrich Gauß am 31. Mai und 2. Juni 1850 in Göttingen machte.
\par\smallskip\noindent Die Beobachtungen stehen unter \textit{Beobachtungen und Elemente der Parthenope} in den \textit{Astronomischen Nachrichten}, Band~XXX, Nr.~719, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049455_00191/full/1800,/0/default.jpg}{Sp.~374}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049455_00192/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~376} nennt den 20. Juni 1850. Die Überschrift gehört zu einem längeren Zeitschriftenbericht. Die Werkausgabe gibt daraus nur die Göttinger Beobachtungen wieder, auf die in der Zeitschrift die von Georg Rümker berechneten Elemente folgen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Beobachtungen der Victoria vom 31. Oktober 1850}{nde-victoria740-sources}\hypertarget{nde-victoria740-sources}{}\zlabel{nde-victoria740-sources}
\begin{center}\textbf{Quellen zu den Beobachtungen der Victoria vom 31. Oktober 1850}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~478 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß schrieb am 31. Oktober 1850 an Heinrich Christian Schumacher. Er teilte drei Beobachtungen der Victoria mit und beschrieb, was ihre Genauigkeit einschränkte.
\par\smallskip\noindent Der Brief erschien in den \textit{Astronomischen Nachrichten}, Band~XXXI, Nr.~740, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049456_00157/full/1800,/0/default.jpg}{Sp.~305--306}. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049456_00164/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~320} nennt den 22. November 1850. Der Auszug der Werkausgabe endet nach den drei Beobachtungen. In der Zeitschrift folgen im Brief die von Goldschmidt berechneten Elemente und ein Vergleich mit Beobachtungen. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Sonnenfinsternis vom 28. Juli 1851}{nde-eclipse771-sources}\hypertarget{nde-eclipse771-sources}{}\zlabel{nde-eclipse771-sources}
\begin{center}\textbf{Quellen zur Sonnenfinsternis vom 28. Juli 1851}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht auf S.~479 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Er gibt die Zeiten an, die Carl Friedrich Gauß, Westphal und Klinkerfues an der Göttinger Sternwarte für Anfang und Ende der Sonnenfinsternis vom 28. Juli 1851 festhielten.
\par\smallskip\noindent Der Bericht erschien in den \textit{Astronomischen Nachrichten}, Band~XXXIII, Nr.~771, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049458_00030/full/1800,/0/default.jpg}{Sp.~47--48}. Die Schlusszeile auf demselben Blatt datiert die Ausgabe auf den 28. August 1851. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu den Elementen der Psyche}{nde-psyche818-sources}\hypertarget{nde-psyche818-sources}{}\zlabel{nde-psyche818-sources}
\begin{center}\textbf{Quellen zu den Elementen der Psyche}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Carl Friedrich Gauß’ Bericht auf S.~479 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Gauß erörtert die Bahn der Psyche und gibt die von Wilhelm Klinkerfues bestimmten Elemente an. Die Abkürzung Th.\ M.\ C.\ C.\ bezeichnet Gauß’ \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium} (Hamburg, 1809).
\par\smallskip\noindent Der Bericht erschien in den \textit{Astronomischen Nachrichten}, Band~XXXV, Nr.~818, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049460_00013/full/1800,/0/default.jpg}{Sp.~17}. Die Zeitschrift enthält eine Vergleichstabelle. Gauß’ Unterschrift und das Datum 8. Juli 1852 stehen am Ende des Beitrags auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049460_00014/full/1800,/0/default.jpg}{Sp.~20}. Die Werkausgabe lässt die Tabelle und die Unterschrift aus. Die \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049460_00020/full/1800,/0/default.jpg}{Schlusszeile auf Sp.~32} datiert die Ausgabe auf den 27. Juli 1852. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu Scherings Notiz über die späteren Briefe}{nde-schering485-sources}\hypertarget{nde-schering485-sources}{}\zlabel{nde-schering485-sources}
\begin{center}\textbf{Quelle zu Scherings Notiz über die späteren Briefe}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Ernst Scherings eingeklammerter Notiz auf S.~480 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Die Notiz nennt fünf spätere Auszüge aus Briefen von Carl Friedrich Gauß in den \textit{Astronomischen Nachrichten}.
\par\smallskip\noindent Die Tabelle enthält Scherings Verweise auf diese Auszüge. Seine Notiz schließt in der Werkausgabe die Gruppe der Beiträge aus der Zeitschrift ab. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Rohde-Rezension von 1805}{nde-rohde1805-sources}\hypertarget{nde-rohde1805-sources}{}\zlabel{nde-rohde1805-sources}
\begin{center}\textbf{Quellen zur Rohde-Rezension von 1805}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Abteilungstitel und der Rezension auf S.~483--485 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Carl Friedrich Gauß bespricht die Erwiderung des Hauptmanns Rohde auf eine Rezension seiner Abhandlung über die Massen der Planeten. Der folgende Briefauszug von Lindenau nennt Gauß als den Rezensenten.
\par\smallskip\noindent Die Rezension erschien als Teil V von XXXIX, \textit{Critik und Anticritik}, in Franz Xaver von Zachs \textit{Monatlicher Correspondenz}, Band~XII, Oktober 1805, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538604_00429/full/1500,/0/default.jpg}{413}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538604_00435/full/1500,/0/default.jpg}{419}. Die Werkausgabe setzt anstelle der Punkte im Erstdruck Striche.
\par\smallskip\noindent Die beiden französischen Zitate in Bemerkung I bedeuten \emph{„um die Ernte von allen Seiten zu beschleunigen, für die die Kräfte eines einzigen Mannes nicht ausreichen, meine aber überhaupt nicht“} und \emph{„angesichts der großen Zahl neuer analytischer Kombinationen usw.“} Die Bemerkung in Klammern dazwischen stammt von Gauß. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Auszug über die barometrische Höhenmessung von 1806}{nde-lindenau1806laplace-sources}\hypertarget{nde-lindenau1806laplace-sources}{}\zlabel{nde-lindenau1806laplace-sources}
\begin{center}\textbf{Quellen zum Auszug über die barometrische Höhenmessung von 1806}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~485--486 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Die Überschrift der Werkausgabe nennt Bernhard von Lindenau als Verfasser. Er zitiert Carl Friedrich Gauß zu der Frage, ob sich das gesuchte Element mit Rohdes Methode bestimmen lässt, und nimmt dann selbst dazu Stellung.
\par\smallskip\noindent Der Auszug stammt aus dem Brief vom 18. Mai 1806 in der \textit{Monatlichen Correspondenz}, Band~XIV, Juli 1806, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538606_00066/full/1500,/0/default.jpg}{S.~56} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538606_00067/full/1500,/0/default.jpg}{S.~57}. Die Werkausgabe setzt nach den barometrischen Rechnungen ein und lässt eine Fußnote der Zeitschrift aus. Im Zitat steht in der Werkausgabe ein Punkt, wo die Zeitschrift ein Komma setzt. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu von Lindenaus Brief vom 17. Februar 1806}{nde-lindenau1806letter-sources}\hypertarget{nde-lindenau1806letter-sources}{}\zlabel{nde-lindenau1806letter-sources}
\begin{center}\textbf{Quelle zu von Lindenaus Brief vom 17. Februar 1806}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Auszug auf S.~486 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874), die den Brief als Teil von Gauß’ Nachlass ausweist. Bernhard von Lindenau schrieb am 17. Februar 1806 aus Altenburg an Carl Friedrich Gauß.
\par\smallskip\noindent Lindenau spricht darüber, dass Franz Xaver von Zach Gauß’ Brief abgedruckt hat, und erläutert seinen eigenen Vorbehalt gegenüber Rohdes Methode. Die Abkürzung Obh.\ folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu von Zachs Brief vom 6. April 1807}{nde-zach1807letter-sources}\hypertarget{nde-zach1807letter-sources}{}\zlabel{nde-zach1807letter-sources}
\begin{center}\textbf{Quelle zu von Zachs Brief vom 6. April 1807}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Brief auf S.~486 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Band~VI} (Göttingen, 1874). Franz Xaver von Zach schrieb am 6. April 1807 aus Eisenberg an Carl Friedrich Gauß.
\par\smallskip\noindent Von Zach dankt Gauß für die Übersendung von Franz Güssmanns Broschüre und für seine Beurteilung, die von Zach im Maiheft ohne Namensnennung abdrucken will. KI-Übertragung und KI-Satz.
\clearpage

\clearpage
\fancyhead[L]{\small QUELLENHINWEIS}
\section*{Quellen zur Besprechung von Güssmann}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Briefauszug von Carl Friedrich Gauß vom 10. März 1807 in \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874), S.~486--489. Die historische Fußnote zum Brief ist mit aufgenommen.
\par\smallskip\noindent Der Brief erschien zuerst als Beitrag XXIX in der von Franz Xaver von Zach herausgegebenen \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde}, Bd.~XV, Mai 1807, S.~\href{https://archive.org/download/monatlichecorre21zachgoog/page/n469.jpg}{452}--\href{https://archive.org/download/monatlichecorre21zachgoog/page/n477.jpg}{460}. Google hat das Exemplar der New York Public Library digitalisiert. Es ist im Internet Archive zugänglich. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Zachs Tafeln}{nde-zach1808tables-sources}\hypertarget{nde-zach1808tables-sources}{}\zlabel{nde-zach1808tables-sources}
\begin{center}\textbf{Quellen zur Besprechung von Zachs Tafeln}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Besprechung von Gauß auf S.~489--492 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Gotha} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~2, 2. Januar 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00024/full/1800,/0/default.jpg}{18}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00030/full/1800,/0/default.jpg}{24}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der lateinische Titel lautet auf Deutsch \emph{Spezielle Tafeln der Aberration und Nutation in Rektaszension und Deklination zur Berechnung der scheinbaren oder wahren Positionen der Fixsterne, zusammen mit einem neuen Verzeichnis von 494 der bedeutenderen Tierkreissterne, erstellt an der Ernestinischen Sternwarte für den Beginn des Jahres 1800, und weiteren einschlägigen Tafeln}, von Franz Xaver Freiherr von Zach. Die Besprechung beschreibt die Tafeln und Verzeichnisse, ohne sie abzudrucken. Im ersten Absatz steht die lateinische Wendung \emph{monumentum aere perennius}. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connoissance des tems}{nde-connoissance1808-sources}\hypertarget{nde-connoissance1808-sources}{}\zlabel{nde-connoissance1808-sources}
\begin{center}\textbf{Quellen zur Besprechung der Connoissance des tems}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Besprechung von Gauß auf S.~492--496 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Paris} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~56 und~57, 7. April 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00559/full/1800,/0/default.jpg}{553}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00568/full/1800,/0/default.jpg}{562}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der französische Titel bedeutet \emph{Kenntnis der Zeiten oder der Himmelsbewegungen zum Gebrauch für Astronomen und Seefahrer}. Herausgeber war das Bureau des longitudes. Die Werkausgabe datiert die bei Lalande erwähnte Sonnenfinsternis auf den 1. Februar 1804. Im Erstdruck steht auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00561/full/1800,/0/default.jpg}{S.~555} der 11. Februar 1804. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Cagnolis Sternverzeichnis}{nde-cagnoli1808-sources}\hypertarget{nde-cagnoli1808-sources}{}\zlabel{nde-cagnoli1808-sources}
\begin{center}\textbf{Quellen zur Besprechung von Cagnolis Sternverzeichnis}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Besprechung von Gauß auf S.~496--497 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Modena} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~77, 14. Mai 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00767/full/1800,/0/default.jpg}{761}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00769/full/1800,/0/default.jpg}{763}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der französische Titel bedeutet \emph{Verzeichnis von 501 Sternen mit nachfolgenden Tafeln zur Aberration und Nutation}, von Antoine Cagnoli. Gauß beschreibt das Verzeichnis und die Tafeln. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Pasquichs Sternwartenvorschlägen}{nde-pasquich1808-sources}\hypertarget{nde-pasquich1808-sources}{}\zlabel{nde-pasquich1808-sources}
\begin{center}\textbf{Quellen zur Besprechung von Pasquichs Sternwartenvorschlägen}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt der Besprechung von Gauß auf S.~497--498 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Ofen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~85, 28. Mai 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00847/full/1800,/0/default.jpg}{841}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538673_00849/full/1800,/0/default.jpg}{843}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Gauß zitiert den Titel von Johann Pasquichs Schrift in der Form \emph{Rechenschaft von meinen Vorschlägen zur Beförderung der Astronomie auf der königl. Universitäts-Sternwarte in Ofen}. Ofen ist der deutsche Name für Buda. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über die Sternwarte Seeberg}{nde-seeberg1808-sources}\hypertarget{nde-seeberg1808-sources}{}\zlabel{nde-seeberg1808-sources}
\begin{center}\textbf{Quellen zum Bericht über die Sternwarte Seeberg}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt dem Bericht von Gauß auf S.~498--499 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Gauß stützt sich auf einen Bericht von Bernhard von Lindenau. Der Text erschien ohne Namensnennung unter der Überschrift \emph{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~106, 2. Juli 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00017/full/1800,/0/default.jpg}{1049}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00020/full/1800,/0/default.jpg}{1052}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck zeigt bei der Sonnenbeobachtung vom 9. Mai auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00018/full/1800,/0/default.jpg}{S.~1050} ein Pluszeichen. Im Hauptscan der Werkausgabe steht ein waagerechter Strich mit einem abgesetzten Strich darunter. Ein zweites Exemplar der Werkausgabe lässt das Pluszeichen erkennen; die übertragene Tabelle gibt daher $+2.6$ wieder. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Besprechung von Laplace}{nde-laplace1808-sources}\hypertarget{nde-laplace1808-sources}{}\zlabel{nde-laplace1808-sources}
\begin{center}\textbf{Quellen zu Gauß’ Besprechung von Laplace}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Besprechung auf S.~500--503 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Paris} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~119, 23. Juli 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00155/full/1800,/0/default.jpg}{1185}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00162/full/1800,/0/default.jpg}{1192}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek. Einige Kolumnentitel tragen das Datum 25. Juli.
\par\smallskip\noindent Gauß bespricht die dritte Ausgabe von Pierre-Simon Laplaces \href{https://www.loc.gov/item/17002967/}{\textit{Exposition du système du monde}} (Paris, Courcier, 1808). Der Titel bedeutet \emph{Darstellung des Weltsystems}. Zwei Zeichen in der Tabelle der säkularen Änderungen sehen in der Werkausgabe wie ein kleines c aus. Im Eintrag zur großen Halbachse des Jupiter steht zudem ein Zwischenraum. Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00159/full/1800,/0/default.jpg}{Erstdruck} zeigt an diesen Stellen Nullen und ein Dezimalkomma. Die übertragenen Tabellen folgen der Werkausgabe.
\par\smallskip\noindent Die französischen Worte, die Gauß im Absatz zum fünften Buch aus Laplace zitiert, lauten \emph{Le tableau des progrès de la plus sublime des sciences naturelles, toujours croissans au milieu même des révolutions des empires, pourra consoler des malheurs dont les récits remplissent les annales de tous les peuples.} KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Jahrbuch für 1810}{nde-bode1810review-sources}\hypertarget{nde-bode1810review-sources}{}\zlabel{nde-bode1810review-sources}
\begin{center}\textbf{Quellen zur Besprechung von Bodes Jahrbuch für 1810}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Besprechung auf S.~504--507 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Berlin} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~155, 26. September 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00515/full/1800,/0/default.jpg}{1545}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00522/full/1800,/0/default.jpg}{1552}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Gauß bespricht Johann Elert Bodes \emph{Astronomisches Jahrbuch für das Jahr} 1810, \emph{nebst einer Sammlung der neuesten in die astronomischen Wissenschaften einschlagenden Abhandlungen und Nachrichten}, 1807 in Berlin gedruckt. Das Jahr 1810 bezeichnet den Jahrgang.
\par\smallskip\noindent Der \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00521/full/1800,/0/default.jpg}{Erstdruck} nennt bei der Sternbedeckung unter Nummer 13 den 20. März und gibt den Beobachtungen an der Berliner Sternwarte die Nummer 24. In der Werkausgabe steht im Datum ein c-förmiges Zeichen. Der Eintrag zur Sternwarte steht dort ohne Nummer. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Anzeige über Picot und Sigorgne}{nde-picot1808-sources}\hypertarget{nde-picot1808-sources}{}\zlabel{nde-picot1808-sources}
\begin{center}\textbf{Quellen zur Anzeige über Picot und Sigorgne}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Anzeige auf S.~507 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Genf} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~164, 13. Oktober 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00623/full/1800,/0/default.jpg}{1639}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00624/full/1800,/0/default.jpg}{1640}. Das verlinkte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Die französischen Titel in der Anzeige bedeuten \emph{Über die einundzwanzig jüngsten Kometen und die neuen Planeten}, von Professor P. Picot, und \emph{Beweis der unmittelbaren Erschaffung der Erde im festen Zustand und der Unmöglichkeit physikalischer Ursachen für die Ausbildung ihrer Gestalt}, von Abbé Sigorgne. Im ersten Beitrag berichtet Gauß über den Auszug aus einem Brief von Olbers. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bouvard}{nde-bouvard1808-sources}\hypertarget{nde-bouvard1808-sources}{}\zlabel{nde-bouvard1808-sources}
\begin{center}\textbf{Quellen zur Besprechung von Bouvard}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Besprechung auf S.~508--509 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Paris} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~177, 5. November 1808, S.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00745/full/1800,/0/default.jpg}{1761}--\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00748/full/1800,/0/default.jpg}{1764}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der \href{https://www.e-rara.ch/zut/content/titleinfo/21914082}{Band von 1808} wurde vom französischen Bureau des longitudes herausgegeben und bei Courcier gedruckt. Gauß bespricht Alexis Bouvards \emph{Neue Tafeln für Jupiter und Saturn, berechnet nach der Theorie von Laplace und nach der Dezimaleinteilung des rechten Winkels}. Der Band enthält auch die Tafeln der Jupitermonde von Jean-Baptiste Delambre. Das verlinkte Exemplar stammt aus der ETH-Bibliothek (Rar 15631).
\par\smallskip\noindent Der Erstdruck nennt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00746/full/1800,/0/default.jpg}{S.~1762} bei der Angabe zu S.~337 von Laplaces \textit{Mécanique céleste} den 4. Teil. Die Werkausgabe nennt den 8. Teil und hat unmittelbar vor \emph{Tafeln} ein apostrophförmiges Zeichen. Die Übertragung folgt der Werkausgabe. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Humboldt und Oltmans}{nde-humboldt1808-sources}\hypertarget{nde-humboldt1808-sources}{}\zlabel{nde-humboldt1808-sources}
\begin{center}\textbf{Quellen zur Besprechung von Humboldt und Oltmans}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Besprechung auf S.~509 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Paris und Tübingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~193, 3. Dezember 1808, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538674_00922/full/1800,/0/default.jpg}{S.~1928}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der lateinische Titel bezeichnet eine \emph{Übersicht der geografischen Längen und Breiten, die Alexander von Humboldt in den Jahren 1799 bis 1804 in der Äquatorialregion astronomisch beobachtete und Jabbo Oltmans berechnete}. Gauß nennt F. Schöll und J. G. Cotta in Paris und Tübingen und gibt den Umfang mit sechzehn Folioseiten an. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Hardings Himmelsatlas}{nde-harding1809-sources}\hypertarget{nde-harding1809-sources}{}\zlabel{nde-harding1809-sources}
\begin{center}\textbf{Quellen zur Besprechung von Hardings Himmelsatlas}\end{center}
\noindent Diese KI-Übertragung ins heutige Deutsch folgt Gauß’ Besprechung auf S.~510--512 der \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\textit{Werke}, Bd.~VI} (Göttingen, 1874). Sie erschien ohne Namensnennung unter der Überschrift \emph{Göttingen} in den \textit{Göttingischen gelehrten Anzeigen}, Stück~61, 17. April 1809, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000603/full/1750,/0/default.jpg}{601}--\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000609/full/1750,/0/default.jpg}{607}. Das digitalisierte Exemplar stammt aus der Niedersächsischen Staats- und Universitätsbibliothek Göttingen.
\par\smallskip\noindent Der Erstdruck nennt das letzte Blatt der Aufzählung IX. Die Werkausgabe nennt es dort IV und führt zu Beginn die Blätter I, II, V und IX auf. Beide Drucke geben den Endwert 81 der Rektaszension ohne Gradzeichen an. Die Übertragung folgt der Werkausgabe.
\par\smallskip\noindent Gauß verweist auf seinen Aufsatz \hyperlink{grenzen1804.1}{\emph{Über die Grenzen der geozentrischen Positionen der Planeten}} vom August 1804. Delambres Zitat aus Plutarch bedeutet \emph{ein Werk des vom Glück begünstigten Könnens, nicht des Zufalls}. Die Wortfolge weicht von \href{https://penelope.uchicago.edu/Thayer/E/Roman/Texts/Plutarch/Lives/Timoleon*.html#36.4}{Plutarchs \textit{Timoleon}, 36.4} ab. \href{https://www.davidrumsey.com/luna/servlet/detail/RUMSEY~8~1~372247~90138986:IX-Atlas-novus-coelestis-XXVII-tabu}{Hardings Blatt IX} in der David Rumsey Historical Map Collection gehört zum Atlas von 1822 mit 27 Blättern. KI-Übertragung und KI-Satz.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Rezension der Reise von Humboldt und Bonpland}{nde-voyage1809-sources}\hypertarget{nde-voyage1809-sources}{}\zlabel{nde-voyage1809-sources}
\begin{center}\textbf{Quellen zur Rezension der Reise von Humboldt und Bonpland}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt der deutschsprachigen Rezension in Carl Friedrich Gauß, \emph{Werke}, Band~VI (Göttingen, 1874), S.~512–515. Sie erschien zuerst ohne Verfassernamen unter Paris und Tübingen in den \emph{Göttingischen gelehrten Anzeigen}, Stück~91, 10. Juni 1809, S.~898–904. Die Niedersächsische Staats- und Universitätsbibliothek Göttingen stellt die \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000900/full/1750,/0/default.jpg}{Anfangsseite}, die \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000903/full/1750,/0/default.jpg}{Koordinatentabelle} und die \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000906/full/1750,/0/default.jpg}{Schlussseite} dieses Drucks bereit. Der Erstdruck wiederholt die Einheiten in beiden Zeilen und verwendet Striche für Zeitminuten und Zeitsekunden. Die Werkausgabe gibt die Einheiten in der ersten Zeile an und lässt sie in der zweiten unausgeschrieben. Im Erstdruck steht \emph{die} bzw. \emph{selbst}, in der Werkausgabe \emph{die die} bzw. \emph{selbs}.
\par\smallskip\noindent Der Buchtitel bezeichnet den vierten Teil der \emph{Reise von Humboldt und Bonpland}, \emph{Astronomie und Magnetismus}. Der erste Band enthält eine Sammlung astronomischer Beobachtungen, trigonometrischer Operationen und barometrischer Messungen, die auf einer Reise in die Äquatorialregionen des Neuen Kontinents von 1799 bis 1803 vorgenommen wurden. Die Rezension behandelt die beiden Lieferungen von 1808 und 1809, die bei Schöll und Cotta erhältlich waren. Alexander von Humboldt stellte die Beobachtungen an, Aimé Bonpland begleitete ihn und Jabbo Oltmanns arbeitete die Ergebnisse aus. Der \href{https://www.digitale-sammlungen.de/view/bsb10868686?page=9}{gebundene erste Band in der Bayerischen Staatsbibliothek} trägt das spätere Impressum Paris, F.~Schoell, 1810. Humboldts \emph{Abhandlung über die Refraktionen in der heißen Zone} erschien auch im \href{https://annales.minesparis.psl.eu/articles/1808-2/89-114.pdf}{\emph{Journal des mines}, Band~24 (1808), S.~169–218}. Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Rezension der Connoissance des tems für 1810}{nde-connoissance1810-sources}\hypertarget{nde-connoissance1810-sources}{}\zlabel{nde-connoissance1810-sources}
\begin{center}\textbf{Quellen zur Rezension der Connoissance des tems für 1810}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, Band~VI} (Göttingen, 1874), S.~515–517. Die Rezension erschien zuerst ohne Verfassernamen unter \emph{Paris} in den \emph{Göttingischen gelehrten Anzeigen}, Stück~95, 17. Juni 1809, S.~939–943. Die Niedersächsische Staats- und Universitätsbibliothek Göttingen stellt den \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000941/full/1650,/0/default.jpg}{Anfang}, den \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000943/full/1650,/0/default.jpg}{Abschnitt zur Gradmessung} und den \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00000945/full/1650,/0/default.jpg}{Schluss} bereit. Der Erstdruck gibt für die zweite Abplattung $1/317$ und für den zweiten Ortsnamen \emph{Trivandeporum} an. Die Werkausgabe hat $1/817$ und \emph{Trivandepcrum}. Diese Lesarten bleiben hier erhalten. Im zweiten Breitengradwert steht im Erstdruck ein Komma und in der Werkausgabe ein Punkt. Am Anfang steht im Erstdruck \emph{geographischen}, in der Werkausgabe \emph{geopraphischen}.
\par\smallskip\noindent Der französische Titel bedeutet \emph{Kenntnis der Zeiten oder der Himmelsbewegungen zum Gebrauch der Astronomen und Seefahrer für das Jahr 1810}. Das Bureau des longitudes gab den \href{https://cdt.imcce.fr/items/show/159}{Jahrgang für 1810} heraus. Gedruckt wurde er 1808 in der Kaiserlichen Druckerei in Paris. Zu den verwandten Arbeiten in diesem Band gehören Gauß’ \hyperlink{native-128}{\emph{Allgemeine Tafeln für Aberration und Nutation}} und seine \hyperlink{native-517-lower}{Rezension des astronomischen Teils der \emph{Reise von Humboldt und Bonpland}}. Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Lindenaus Untersuchungen zum Sonnendurchmesser}{nde-lindenausolar1809-sources}\hypertarget{nde-lindenausolar1809-sources}{}\zlabel{nde-lindenausolar1809-sources}
\begin{center}\textbf{Quellen zum Bericht über Lindenaus Untersuchungen zum Sonnendurchmesser}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, Band~VI} (Göttingen, 1874), S.~517–520. Der Bericht erschien zuerst ohne Verfassernamen unter Göttingen in den \emph{Göttingischen gelehrten Anzeigen}, Stück~113, 17. Juli 1809. Der \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001125/full/1650,/0/default.jpg}{Anfang} berichtet Ergebnisse aus Bernhard von Lindenaus Brief vom 8. Juni an Gauß. Am Ende folgt ein Hinweis auf Sternbedeckungen durch den Mond aus dem Verzeichnis von Herrn von Wisniewski, das Heinrich Wilhelm Olbers weitergab. Die Kopfzeile der Werkausgabe nennt S.~1121–1126. Der Hinweis endet in der Zeitschrift auf S.~1127.
\par\smallskip\noindent Im Erstdruck steht auf \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001129/full/1650,/0/default.jpg}{S.~1125} $0{,}9631$ und $117/116$, in der Werkausgabe $0{,}09631$ und $17/116$. Die Übertragung folgt der Werkausgabe. In seinem Bericht vom 16. Juni 1810 (\emph{Werke}, Band~VI, S.~525) bezeichnet Gauß den ersten dieser Werte im Erstdruck als Druckfehler. Auf \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001131/full/1650,/0/default.jpg}{S.~1127} steht in der Zeitschrift die Tabelle der Sternbedeckungen vor dem Schlusssatz. In der Werkausgabe stehen an ihrer Stelle zwei Striche. Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Rossels zweitem Band}{nde-rossel1809-sources}\hypertarget{nde-rossel1809-sources}{}\zlabel{nde-rossel1809-sources}
\begin{center}\textbf{Quellen zur Besprechung von Rossels zweitem Band}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, Band~VI} (Göttingen, 1874), S.~520–522. Die Besprechung erschien zuerst ohne Verfassernamen unter Paris in den \emph{Göttingischen gelehrten Anzeigen}, Stück~167, 21.~Oktober 1809, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001661/full/1650,/0/default.jpg}{S.~1657}–\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1809:00001667/full/1650,/0/default.jpg}{1663}. Sie behandelt den zweiten Band über die Reise von d’Entrecasteaux, der auf die Suche nach La Pérouse geschickt wurde. Der französische Titel nennt die Veröffentlichung auf Anordnung des Kaisers und Königs und die Bearbeitung durch M. de Rossel, einen früheren Kapitän zur See. Der \href{https://catalogue.bnf.fr/ark:/12148/cb43383186m}{Katalog der Bibliothèque nationale de France} führt Rossel als wissenschaftlichen Herausgeber.
\par\smallskip\noindent In der Werkausgabe steht ein Punkt nach \emph{ausmacht} und ein apostrophähnliches Zeichen vor \emph{den}. Im Erstdruck steht dort ein Komma, und das Zeichen fehlt. Bei den Schwingungszeiten stehen im Erstdruck Doppelstriche, in der Werkausgabe ein hochgestelltes \emph{s}. Die Übertragung folgt der Werkausgabe.
\par\smallskip\noindent In Abschnitt V zitiert Gauß Rossel auf Französisch.
\begin{quote}
Tout ce qui peut faciliter une observation aussi délicate, est précieux; nous n'en connoissons pas qui exige plus de dispositions naturelles: aussi nous sommes bien convaincus que, lorsque les savans auront fait, pour la perfection de cette méthode, tout ce que leur génie pourra leur inspirer, le talent de l'observateur aura encore beaucoup à y ajouter.
\end{quote}
\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Regners Aufsatz zur Sonnenparallaxe}{nde-regner1810-sources}\hypertarget{nde-regner1810-sources}{}\zlabel{nde-regner1810-sources}
\begin{center}\textbf{Quellen zur Besprechung von Regners Aufsatz zur Sonnenparallaxe}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, Band~VI} (Göttingen, 1874), S.~523–525. Die Besprechung erschien zuerst ohne Verfassernamen unter Göttingen in den \emph{Göttingischen gelehrten Anzeigen}, Stück~17, 29.~Januar 1810, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000193/full/1650,/0/default.jpg}{S.~161}–\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000198/full/1650,/0/default.jpg}{166}. Das \href{https://www.astro.uu.se/history/profflist_eng.html}{Verzeichnis der Sternwarte Uppsala} führt den Astronomen als Lars Regnér. In der Besprechung steht sein Name als Regner.

\noindent Der erste lateinische Titel bedeutet \emph{Ergänzung zur Geschichte der Entdeckung der Sonnenparallaxe, der hochangesehenen Königlichen Gesellschaft der Wissenschaften zu Göttingen zur Beurteilung vorgelegt}. Der zweite bedeutet \emph{Bemerkungen zum Bericht des Herrn Schubert an die Kaiserliche Akademie der Wissenschaften in Petersburg über eine Schrift zur Sonnenparallaxe}. Die lateinischen Titel folgen der Werkausgabe, einschließlich der hochgestellten Buchstaben nach \emph{D} im zweiten Titel. Im Erstdruck steht dieser Titel auf \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000196/full/1650,/0/default.jpg}{S.~164}. Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Lindenaus Bericht über den Sonnendurchmesser von 1810}{nde-lindenausolar1810-sources}\hypertarget{nde-lindenausolar1810-sources}{}\zlabel{nde-lindenausolar1810-sources}
\begin{center}\textbf{Quellen zu Lindenaus Bericht über den Sonnendurchmesser von 1810}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werke}, Band~VI} (Göttingen, 1874), S.~525–526. Der Bericht erschien zuerst ohne Verfassernamen unter Göttingen in den \emph{Göttingischen gelehrten Anzeigen}, Stück~95, 16.~Juni 1810, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000969/full/1650,/0/default.jpg}{S.~937}–\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000972/full/1650,/0/default.jpg}{940}. Bernhard von Lindenau teilte Gauß seine neuen Ergebnisse in einem Schreiben vom 23.~Mai mit. Der Bericht verweist auf den \hyperlink{native-524-lower}{Bericht vom 17.~Juli 1809} und auf die \hyperlink{native-518}{in der Werkausgabe angeführte Formel}. Auch der \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00000970/full/1650,/0/default.jpg}{Erstdruck des Berichts von 1810} nennt 0,9631 als Druckfehler für 0,09631. Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connaissance des tems für 1811}{nde-connaissance1811-sources}\hypertarget{nde-connaissance1811-sources}{}\zlabel{nde-connaissance1811-sources}
\begin{center}\textbf{Quellen zur Besprechung der Connaissance des tems für 1811}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~527--528. Die Besprechung erschien zuerst ohne Verfassernamen unter Paris in den \textit{Göttingischen gelehrten Anzeigen}, Stück 153, 24. September 1810, S.~1526--1528. Das Bureau des longitudes gab das Jahrbuch für 1811 heraus.
\par\smallskip\noindent Gauß’ \hyperlink{native-44}{Programm zur Bestimmung der Polhöhe} und die hier angeführte \hyperlink{native-73}{Anzeige von 1808} stehen weiter vorn in diesem Band. Der Seitenverweis im Text folgt der Werkausgabe.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001560/full/1650,/0/default.jpg}{S.~1526}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001561/full/1650,/0/default.jpg}{S.~1527}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001562/full/1650,/0/default.jpg}{S.~1528}. \href{https://cdt.imcce.fr/items/show/160}{Katalogeintrag zum Jahrbuch}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Knitlmayers Schrift über Planetenabstände}{nde-knitlmayer1810-sources}\hypertarget{nde-knitlmayer1810-sources}{}\zlabel{nde-knitlmayer1810-sources}
\begin{center}\textbf{Quellen zur Besprechung von Knitlmayers Schrift über Planetenabstände}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~528--530. Die Besprechung erschien zuerst ohne Verfassernamen unter Brünn in den \textit{Göttingischen gelehrten Anzeigen}, Stück 179, 10. November 1810, S.~1777--1782.
\par\smallskip\noindent Gauß bespricht Ferdinand Knitlmayers \textit{Versuch einer genauen Darstellung des Progressionsverhältnisses der Planeten- und Trabantenabstände von ihren Centralkörpern.} Constant von Wurzbachs \textit{Biographisches Lexikon des Kaiserthums Oesterreich}, Band~12 (1864), S.~153, nennt Gastl, Brünn, 1808 als Verlagsangabe.
\par\smallskip\noindent In der Werkausgabe steht \emph{geocentrische Progression}, im Erstdruck \emph{geometrische Progression}. Die Übertragung folgt der Werkausgabe. In beiden Drucken steht vor dem Bruch in der Kritik an der Dichteberechnung ein Minuszeichen. In der Formel zu den Trabanten fehlt bei der Kubikwurzel in beiden Drucken der Strich über dem Radikanden.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001811/full/1650,/0/default.jpg}{S.~1777}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001814/full/1650,/0/default.jpg}{S.~1780}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1810:00001815/full/1650,/0/default.jpg}{S.~1781}. \href{https://repository.uibk.ac.at/filestore/servlet/GetFile?id=CHFZTKXMVZVIMCGAEKCS&convert=image/jpg&scale=3.33}{Wurzbachs Eintrag}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bessels Schrift über den Kometen von 1807}{nde-bessel1811-sources}\hypertarget{nde-bessel1811-sources}{}\zlabel{nde-bessel1811-sources}
\begin{center}\textbf{Quellen zur Besprechung von Bessels Schrift über den Kometen von 1807}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~530--532. Die Besprechung erschien zuerst ohne Verfassernamen unter Königsberg in den \textit{Göttingischen gelehrten Anzeigen}, Stück 26, 16. Februar 1811, S.~250--256.
\par\smallskip\noindent In der Werkausgabe lautet der Titel von Friedrich Wilhelm Bessels Schrift \textit{Untersuchungen über die scheinbare und wahre Bahn des im Jahre 1807 erschienenen grossen Cometen}. Auf dem Titelblatt des Buchs steht \textit{Kometen}. Als Verlagsangabe nennt es Königsberg, Friedrich Nicolovius, 1810. Das digitalisierte Exemplar stammt aus der ETH-Bibliothek Zürich, Rar 33291.
\par\smallskip\noindent Die Werkausgabe druckt \textit{Monatliche Crrespondenz}, der Erstdruck \textit{Monatliche Correspondenz}. Im Erstdruck stehen die Formeln zum Gesichtsfeld untereinander, und beim Beitrag jedes einzelnen Planeten steht zusätzlich das Wort \textit{störenden}. Die Übertragung folgt der Werkausgabe.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000282/full/1650,/0/default.jpg}{S.~250}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000283/full/1650,/0/default.jpg}{S.~251}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000284/full/1650,/0/default.jpg}{S.~252}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000286/full/1650,/0/default.jpg}{S.~254}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000288/full/1650,/0/default.jpg}{S.~256}. \href{https://doi.org/10.3931/e-rara-73147}{Bessels Buch}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Schulzes Schrift über das Weltsystem}{nde-schulze1811-sources}\hypertarget{nde-schulze1811-sources}{}\zlabel{nde-schulze1811-sources}
\begin{center}\textbf{Quellen zur Besprechung von Schulzes Schrift über das Weltsystem}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~533. Die Besprechung erschien zuerst ohne Verfassernamen unter Leipzig in den \textit{Göttingischen gelehrten Anzeigen}, 23. Februar 1811, S.~305--306. Die Werkausgabe nennt Stück~21, der Erstdruck Stück~31.
\par\smallskip\noindent Besprochen wird Gottlob Leberecht Schulzes \textit{Darstellung des Weltsystems. Ein Leitfaden für den Unterricht in der Astronomie auf Schulen} (Leipzig, Baumgärtner, 1811). Der Katalogeintrag~14/138 verzeichnet die Oktavausgabe mit XXIV Seiten Vorspann, 390 nummerierten Seiten und vier gefalteten Tafeln.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000337/full/1650,/0/default.jpg}{S.~305} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000338/full/1650,/0/default.jpg}{S.~306}. \href{https://d-nb.info/975382632/34}{Katalogeintrag zu Schulzes Buch}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Seyffers Schrift über die Länge von München}{nde-seyffer1811-sources}\hypertarget{nde-seyffer1811-sources}{}\zlabel{nde-seyffer1811-sources}
\begin{center}\textbf{Quellen zur Besprechung von Seyffers Schrift über die Länge von München}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~533--534. Die Besprechung erschien zuerst unter München in den \textit{Göttingischen gelehrten Anzeigen}, Stück~78, 18. Mai 1811, S.~773--775.
\par\smallskip\noindent Der lateinische Titel lautet in der Werkausgabe \textit{Super longitudine geographica speculae astronomicae regiae, quae Monachii est, ex triginta septem defectionibus Solis observatis et ad calculos revocatis nunc primum definita}. Seyffers Titelblatt von 1810 bezeichnet die Schrift zusätzlich als \textit{Commentatio altera}. Das digitalisierte Exemplar stammt aus der Bayerischen Staatsbibliothek.
\par\smallskip\noindent Der Erstdruck verwendet bei den beiden Längenangaben einfache und doppelte Striche. In der Werkausgabe stehen hochgestellte m und s sowie die Zeichensetzung \textit{Brünn. Berlin}. Die Übertragung folgt der Werkausgabe.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000805/full/1650,/0/default.jpg}{S.~773}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000806/full/1650,/0/default.jpg}{S.~774} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000807/full/1650,/0/default.jpg}{S.~775}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10723478_00009/full/1550,/0/default.jpg}{Seyffers Titelblatt}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Nouets astronomischen Beobachtungen in Ägypten}{nde-nouet1811-sources}\hypertarget{nde-nouet1811-sources}{}\zlabel{nde-nouet1811-sources}
\begin{center}\textbf{Quellen zur Besprechung von Nouets astronomischen Beobachtungen in Ägypten}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~534. Die Werkausgabe enthält einen Auszug aus einer längeren Besprechung in den \textit{Göttingischen gelehrten Anzeigen}, Stück~79, 18. Mai 1811, S.~780--781.
\par\smallskip\noindent Die Besprechung gilt Nouets \textit{Observations astronomiques faites en Egypte pendant les années VI, VII et VIII}, in der \textit{Description de l'Egypte}, \textit{État moderne}, Band~I, erste Lieferung (Paris, Imprimerie impériale, 1809), S.~1--20. Die \href{https://archive.org/details/bibliographicala00thom}{Bibliografie der London Institution}, S.~26--27, verzeichnet die Abhandlung. Der \href{https://catalogue.bnf.fr/ark:/12148/cb35129066r}{Katalog der Bibliothèque nationale de France} weist den Band nach.
\par\smallskip\noindent Im Erstdruck ist die letzte Ziffer von 3430 klar als Null zu erkennen. Die Fassung übernimmt aus der Werkausgabe die Schreibung Ssalehhiyeh und den Punkt vor der Fortsetzung des Satzes über die magnetische Deklination.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000812/full/1650,/0/default.jpg}{S.~780} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00000813/full/1650,/0/default.jpg}{S.~781}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Pasquichs Epitome}{nde-pasquich1811-sources}\hypertarget{nde-pasquich1811-sources}{}\zlabel{nde-pasquich1811-sources}
\begin{center}\textbf{Quellen zur Besprechung von Pasquichs Epitome}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~535--536. Die Besprechung erschien zuerst unter Wien in den \textit{Göttingischen gelehrten Anzeigen}, Stück~144, 9. September 1811, S.~1433--1436.
\par\smallskip\noindent Pasquichs \textit{Epitome elementorum astronomiae sphaerico-calculatoriae} erschien in zwei Teilen mit einem Anhang (Wien, 1811). Der Erstdruck der Besprechung und Pasquichs Titelblätter nennen den Verlag Schaumburg. Die Werkausgabe nennt beim Hauptwerk Schaumann und beim Anhang Schaumburg.
\par\smallskip\noindent Im Anhang gibt \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049414_00029/full/1250,/0/default.jpg}{Tafel XXVIII} eine Korrektur für Mittag und Mitternacht aus korrespondierenden Sonnenhöhen an. Gauß erwähnt in der Besprechung die Mittagskorrektur.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001467/full/1650,/0/default.jpg}{S.~1433}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001468/full/1650,/0/default.jpg}{S.~1434}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001469/full/1650,/0/default.jpg}{S.~1435} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001470/full/1650,/0/default.jpg}{S.~1436}. Titelblätter aus der Bayerischen Staatsbibliothek, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049412_00005/full/1250,/0/default.jpg}{Teil I}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049413_00005/full/1250,/0/default.jpg}{Teil II} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049414_00003/full/1250,/0/default.jpg}{Anhang}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Klübers Mannheimer Sternwarte}{nde-klueber1811-sources}\hypertarget{nde-klueber1811-sources}{}\zlabel{nde-klueber1811-sources}
\begin{center}\textbf{Quellen zur Besprechung von Klübers Mannheimer Sternwarte}\end{center}
\noindent Diese KI-übersetzte Fassung in modernem Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Band~VI (Göttingen, 1874), S.~536--537. Die Besprechung erschien zuerst unter Mannheim und Heidelberg in den \textit{Göttingischen gelehrten Anzeigen}, Stück~192 und 193, 2. Dezember 1811, S.~1913--1916.
\par\smallskip\noindent In der Werkausgabe steht \textit{Astonomen} für \textit{Astronomen}. Vor dem Satz über das Bombardement fehlt der Punkt. Die Länge von Paris ist in der Werkausgabe mit hochgestelltem m und s, im Erstdruck mit einfachem und doppeltem Strich angegeben.
\par\smallskip\noindent Johann Ludwig Klübers \href{https://doi.org/10.11588/diglit.19120}{\textit{Die Sternwarte zu Mannheim}} (1811) beschreibt ein provisorisches Mittagsziel (\textit{Mire méridienne}) zum Ausrichten des Meridianfernrohrs. Die Stelle steht auf \href{https://doi.org/10.11588/diglit.19120#0061}{Scan~0061} des Exemplars der Universitätsbibliothek Heidelberg.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001947/full/1650,/0/default.jpg}{S.~1913}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001948/full/1650,/0/default.jpg}{S.~1914}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001949/full/1650,/0/default.jpg}{S.~1915} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00001950/full/1650,/0/default.jpg}{S.~1916}.
\par\smallskip\noindent Übersetzung und Satz mit KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connoissance des tems für 1812}{nde-connoissance1812-sources}\hypertarget{nde-connoissance1812-sources}{}\zlabel{nde-connoissance1812-sources}
\begin{center}\textbf{Quellen zur Besprechung der Connoissance des tems für 1812}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt der editierbaren Transkription von Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~537--541. Die Besprechung erschien zuerst unter Paris in den \textit{Göttingischen gelehrten Anzeigen}, Stück~199, 14. Dezember 1811, S.~1978--1987. Das Institut de mécanique céleste et de calcul des éphémérides verzeichnet den besprochenen \href{https://cdt.imcce.fr/items/show/161}{Jahrgang für 1812}.
\par\smallskip\noindent Die Jahreszahl nach \textit{Juillet} erscheint im Druck der \textit{Werke} als 181c und im digitalisierten Erstdruck als 1310. Die Übersetzung behält 181c bei. Im Scan der \textit{Werke} steht beim ersten Delambre-Beitrag \textit{von Gauss}. Im Titel der \textit{Theoria motus} scheint dort \textit{carporum} zu stehen. Die editierbare Transkription hat \textit{vom Gauss} und \textit{corporum}.
\par\smallskip\noindent Die Besprechung nennt das Septemberheft 1808 der \textit{Monatlichen Correspondenz}. Der zugehörige Aufsatz in den \textit{Werken}, Bd.~VI, S.~129, nennt im Kopf Oktober 1808. Das letzte Glied des Ausdrucks für den Fehler der Polhöhe auf S.~139 des Aufsatzes hat ein Minuszeichen. In der Besprechung steht ein Pluszeichen.
\par\smallskip\noindent Das erste französische Zitat besagt, Burckhardt habe \emph{alle} Beobachtungen, die alten wie die neueren, verglichen und neu berechnet. Laut Delambres erster Bemerkung beweise die letzte Formel, dass die Methode in der Praxis nur eine recht begrenzte Genauigkeit hätte. Nach seiner zweiten Bemerkung würde man in einer Nacht, in der drei Sterne in gleicher Höhe beobachtet werden könnten, sehr wahrscheinlich einen bekannten Stern durch den Meridian gehen sehen und so mit weniger Mühe und größerer Genauigkeit die Breite und aus einer einzigen Höhe die Zeit der Pendeluhr erhalten.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002012/full/1650,/0/default.jpg}{S.~1978}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002013/full/1650,/0/default.jpg}{S.~1979}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002014/full/1650,/0/default.jpg}{S.~1980}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002015/full/1650,/0/default.jpg}{S.~1981}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002016/full/1650,/0/default.jpg}{S.~1982}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002017/full/1650,/0/default.jpg}{S.~1983}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002018/full/1650,/0/default.jpg}{S.~1984}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002019/full/1650,/0/default.jpg}{S.~1985}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002020/full/1650,/0/default.jpg}{S.~1986} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1811:00002021/full/1650,/0/default.jpg}{S.~1987}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von d’Aguila}{nde-aguila1812-sources}\hypertarget{nde-aguila1812-sources}{}\zlabel{nde-aguila1812-sources}
\begin{center}\textbf{Quellen zur Besprechung von d’Aguila}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~541. Die Besprechung erschien zuerst unter Paris in den \textit{Göttingischen gelehrten Anzeigen}, Stück~102, 27. Juni 1812, S.~1009--1010.
\par\smallskip\noindent Die erste Ziffer des Nenners ist im Druck der Werkausgabe schwer zu erkennen. Der Erstdruck auf S.~1009 stützt die Lesung \(1/59\). Die Bibliothèque nationale de France verzeichnet das besprochene \href{https://catalogue.bnf.fr/ark:/12148/cb30005371x}{Buch von C. J. E. H. d’Aguila} als 1806 in Paris bei Delance gedruckt. In der Werkausgabe steht der Name des Druckers als \textit{Délance}.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001049/full/full/0/default.jpg}{S.~1009} und \href{https://images.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001050/full/full/0/default.jpg}{S.~1010}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Hardings Himmelsatlas}{nde-harding1812-sources}\hypertarget{nde-harding1812-sources}{}\zlabel{nde-harding1812-sources}
\begin{center}\textbf{Quellen zur Besprechung von Hardings Himmelsatlas}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~541--542. Die Besprechung erschien zuerst unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~158, 3. Oktober 1812, S.~1569--1571.
\par\smallskip\noindent Im Text der Werkausgabe fehlt das Komma zwischen Skorpion und Schütze, das im Erstdruck steht. Die Schreibweisen \textit{nordlich} und \textit{Verschliess} sind beibehalten. \textit{Verschliess} bezeichnet hier den Verkauf der Karten. Hardings späterer \href{https://www.davidrumsey.com/luna/servlet/detail/RUMSEY~8~1~372238~90138977:Title--Atlas-novus-coelestis-XXVII-}{Atlas von 1822} ist in der David Rumsey Historical Map Collection digital zugänglich.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001613/full/1650,/0/default.jpg}{S.~1569}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001614/full/1650,/0/default.jpg}{S.~1570} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001615/full/1650,/0/default.jpg}{S.~1571}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Gerling-Besprechung}{nde-gerling1812-sources}\hypertarget{nde-gerling1812-sources}{}\zlabel{nde-gerling1812-sources}
\begin{center}\textbf{Quellen zur Gerling-Besprechung}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~542--543. Die Besprechung erschien zuerst unter Göttingen in den \textit{Göttingischen gelehrten Anzeigen}, Stück~190, 28. November 1812, S.~1889--1891.
\par\smallskip\noindent Im Erstdruck verläuft die Senkrechte vom Mittelpunkt der Erde zum Mittelpunkt des bedeckten oder verfinsterten Gestirns. Die Werkausgabe nennt nur den Mittelpunkt des bedeckten oder verfinsterten Gestirns. Die Besprechung nennt 46 Seiten und I.~C.~Baier. Der \href{https://ci.nii.ac.jp/ncid/BD21343055}{Katalogeintrag zum Exemplar der Universität Hokkaido} nennt 48 Seiten, eine ungezählte gefaltete Tafel und J.~C.~Baier.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001933/full/1650,/0/default.jpg}{S.~1889}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001934/full/1650,/0/default.jpg}{S.~1890} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001935/full/1650,/0/default.jpg}{S.~1891}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Carlini-Besprechung}{nde-carlini1812-sources}\hypertarget{nde-carlini1812-sources}{}\zlabel{nde-carlini1812-sources}
\begin{center}\textbf{Quellen zur Carlini-Besprechung}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~543--546. Die Besprechung erschien zuerst unter Mailand in den \textit{Göttingischen gelehrten Anzeigen}, Stück~193, 3. Dezember 1812, S.~1921--1928.
\par\smallskip\noindent Die Werkausgabe zitiert \textit{applicuto}. Im Erstdruck und auf Carlinis Titelblatt steht \textit{applicato}. Die Werkausgabe gibt die Korrektur für 1804 als 1.09 an und verwendet in der Vergleichstafel Dezimalpunkte. Der Erstdruck gibt \(+1{,}09\) an und verwendet in dieser Tafel Dezimalkommas.
\par\smallskip\noindent Francesco Carlini, \textit{Esposizione di un nuovo metodo di costruire le tavole astronomiche applicato alle tavole del sole} (Mailand, Dalla reale stamperia, 1810), \href{https://doi.org/10.3931/e-rara-49134}{ETH-Bibliothek Zürich, Rar 15808}. Carlinis \href{https://www.e-rara.ch/i3f/v20/13473455/full/1650,/0/default.jpg}{Tafel II, S.~6} enthält die vier Werte in der rechten Spalte von Gauß' Vergleichstafel. Siehe auch die Überschriften von \href{https://www.e-rara.ch/i3f/v20/13473459/full/1650,/0/default.jpg}{Tafel III, S.~10} und \href{https://www.e-rara.ch/i3f/v20/13473483/full/1650,/0/default.jpg}{Tafel IV, S.~34}.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001965/full/1650,/0/default.jpg}{S.~1921}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001966/full/1650,/0/default.jpg}{S.~1922}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001967/full/1650,/0/default.jpg}{S.~1923}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001968/full/1650,/0/default.jpg}{S.~1924}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001969/full/1650,/0/default.jpg}{S.~1925}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001970/full/1650,/0/default.jpg}{S.~1926}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001971/full/1650,/0/default.jpg}{S.~1927} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001972/full/1650,/0/default.jpg}{S.~1928}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Zachs Tafeln}{nde-zach1812-sources}\hypertarget{nde-zach1812-sources}{}\zlabel{nde-zach1812-sources}
\begin{center}\textbf{Quellen zur Besprechung von Zachs Tafeln}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~546--548. Die Besprechung erschien zuerst unter Marseille in den \textit{Göttingischen gelehrten Anzeigen}, Stück~196, 7. Dezember 1812, S.~1956--1960.
\par\smallskip\noindent Die Werkausgabe hat \textit{Sinus-Logarithmen}, der Erstdruck \textit{Stern-Logarithmen}. Beim ersten Logarithmus in der Vergleichstafel für \(\alpha\) Tauri steht in der Werkausgabe ein Abstand zwischen 0 und 5806. Im Erstdruck steht \(0{,}5806\).
\par\smallskip\noindent Franz Xaver von Zach, \textit{Nouvelles tables d'aberration et de nutation} (Marseille, Imprimerie de Mme. Mine et Comp., 1812), \href{https://archive.org/details/bub_gb_-oek6b4alfwC}{Exemplar der Nationalbibliothek Neapel}. Die Einleitung definiert \(A\) auf \href{https://archive.org/download/bub_gb_-oek6b4alfwC/bub_gb_-oek6b4alfwC.pdf#page=11}{S.~7}. Die Einträge für \(\alpha\) Tauri stehen auf \href{https://archive.org/download/bub_gb_-oek6b4alfwC/bub_gb_-oek6b4alfwC.pdf#page=105}{S.~45} und \href{https://archive.org/download/bub_gb_-oek6b4alfwC/bub_gb_-oek6b4alfwC.pdf#page=158}{S.~98}. In der zweiten Tafel ist der Stern als Aldébaran eingetragen.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002000/full/1650,/0/default.jpg}{S.~1956}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002001/full/1650,/0/default.jpg}{S.~1957}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002002/full/1650,/0/default.jpg}{S.~1958}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002003/full/1650,/0/default.jpg}{S.~1959} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00002004/full/1650,/0/default.jpg}{S.~1960}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Jahrbüchern}{nde-bode1813-sources}\hypertarget{nde-bode1813-sources}{}\zlabel{nde-bode1813-sources}
\begin{center}\textbf{Quellen zur Besprechung von Bodes Jahrbüchern}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~548--552. Die Besprechung erschien zuerst unter Berlin in den \textit{Göttingischen gelehrten Anzeigen}, Stück~22, 6. Februar 1813, S.~209--220.
\par\smallskip\noindent Die Werkausgabe nennt bei Huth das Jahr 2811. Im Erstdruck und im Inhaltsverzeichnis des Jahrbuchs für 1815 steht 1811. Im Erstdruck trägt der Eintrag zu Bessel nach Huth nochmals die Nummer 3, und zwischen 19 und 21 steht 29. Die Werkausgabe hat an diesen Stellen 4 und 20.
\par\smallskip\noindent Johann Elert Bode berechnete beide Jahrbücher und gab sie heraus. Die Titelblätter nennen Berlin, 1811 für das \textit{Astronomische Jahrbuch für das Jahr 1814} und Berlin, 1812 für den Band für 1815. Beide waren beim Verfasser und in Kommission bei J.~E. Hitzig erhältlich. Gedruckt wurden sie bei C.~F.~E. Späthen. Exemplare der Bayerischen Staatsbibliothek, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538343_00005/full/1400,/0/default.jpg}{Titelblatt für 1814} und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538344_00005/full/1400,/0/default.jpg}{Titelblatt für 1815}.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000211/full/1650,/0/default.jpg}{S.~209}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000212/full/1650,/0/default.jpg}{S.~210}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000213/full/1650,/0/default.jpg}{S.~211}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000214/full/1650,/0/default.jpg}{S.~212}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000215/full/1650,/0/default.jpg}{S.~213}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000216/full/1650,/0/default.jpg}{S.~214}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000217/full/1650,/0/default.jpg}{S.~215}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000218/full/1650,/0/default.jpg}{S.~216}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000219/full/1650,/0/default.jpg}{S.~217}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000220/full/1650,/0/default.jpg}{S.~218}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000221/full/1650,/0/default.jpg}{S.~219} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000222/full/1650,/0/default.jpg}{S.~220}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Burckhardts Mondtafeln}{nde-burckhardt1813-sources}\hypertarget{nde-burckhardt1813-sources}{}\zlabel{nde-burckhardt1813-sources}
\begin{center}\textbf{Quellen zur Besprechung von Burckhardts Mondtafeln}\end{center}
\noindent Diese KI-Übersetzung ins heutige Deutsch folgt Carl Friedrich Gauß, \textit{Werke}, Bd.~VI (Göttingen, 1874), S.~553--554. Die Besprechung erschien zuerst unter Paris in den \textit{Göttingischen gelehrten Anzeigen}, Stück~39, 8. März 1813, S.~388--392.
\par\smallskip\noindent Das Bureau des Longitudes de France gab Johann Carl Burckhardts \textit{Tables de la Lune} heraus. Gedruckt wurden sie bei Madame Veuve Courcier (Paris, Dezember 1812). \href{https://www.e-rara.ch/zut/content/titleinfo/21914185}{ETH-Bibliothek Zürich, Rar 15631}. Siehe das \href{https://www.e-rara.ch/i3f/v20/21914186/full/1650,/0/default.jpg}{Titelblatt}, den \href{https://www.e-rara.ch/i3f/v20/21914188/full/1650,/0/default.jpg}{Anfang der Einleitung} und die \href{https://www.e-rara.ch/i3f/v20/21914190/full/1650,/0/default.jpg}{Fortsetzung des Vergleichs mit Bürg}. In der Einleitung steht im zweiten Vergleich 4182 ohne Doppelstrich, bei Gauß steht \(4182^{\prime\prime}\). Burckhardt erläutert die Reihenfolge der Korrekturen in der \href{https://www.e-rara.ch/i3f/v20/21914193/full/1650,/0/default.jpg}{Gebrauchsanleitung} und gibt die Syzygienformeln auf \href{https://www.e-rara.ch/i3f/v20/21914281/full/1650,/0/default.jpg}{S.~87} und \href{https://www.e-rara.ch/i3f/v20/21914282/full/1650,/0/default.jpg}{S.~88} an.
\par\smallskip\noindent \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Text der Werkausgabe}. Erstdruck, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000390/full/1650,/0/default.jpg}{S.~388}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000391/full/1650,/0/default.jpg}{S.~389}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000392/full/1650,/0/default.jpg}{S.~390}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000393/full/1650,/0/default.jpg}{S.~391} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000394/full/1650,/0/default.jpg}{S.~392}.
\par\smallskip\noindent Übersetzung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle und Übertragung}{nde-connaissance1813-sources}\hypertarget{nde-connaissance1813-sources}{}\zlabel{nde-connaissance1813-sources}
\begin{center}\textbf{Quelle und Übertragung}\end{center}
\hypertarget{connaissance1813-source-note}{}\label{connaissance1813-source-note}
\noindent KI-Übertragung des deutschen Originals von Carl Friedrich Gauß in modernes Deutsch. Die Besprechung der \emph{Connaissance des tems} für 1813 und 1814 ist auf den 3. Juni 1813 datiert. Die Übertragung folgt den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werken}, Band VI}, Göttingen 1874, S.\ 554--555. Der Erstdruck in den \emph{Göttingischen gelehrten Anzeigen}, Stück 88, S.\ 873--876, nennt Paris und Courcier vor den Titeln, gibt für 1814 das Oktavformat an und setzt nach \emph{bemerkten} ein Komma. Die Werkausgabe hat Stück 8 und einen Punkt nach \emph{bemerkten}. Die Übertragung bewahrt die Vorzeichen der Koeffizienten und die Wurzelnotation der Werkausgabe.

\noindent Das Bureau des Longitudes veröffentlichte beide Jahrgänge. Auf den Titelblättern der Exemplare der Bayerischen Staatsbibliothek stehen für \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00005/full/1450,/0/default.jpg}{1813} Paris, Courcier, Juli 1811 und für \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00005/full/1450,/0/default.jpg}{1814} Paris, Madame Veuve Courcier, April 1812. Der Jahrgang 1813 enthält Laplaces Aufsatz über die Kombination zahlreicher Beobachtungen (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00217/full/1450,/0/default.jpg}{S.\ 213}) und seinen Aufsatz über die langperiodische Ungleichheit des Mondlaufs (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00227/full/1450,/0/default.jpg}{S.\ 223}). Laplace druckt den Mondkoeffizienten als $-13^{\prime\prime}{,}92$ (\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538233_00229/full/1450,/0/default.jpg}{S.\ 225}). In Gauß' Besprechung steht $-13^{\prime\prime}96$. Lagranges Aufsatz über den Ursprung der Kometen im Jahrgang 1814 beginnt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00215/full/1450,/0/default.jpg}{S.\ 211}, unterscheidet auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00217/full/1450,/0/default.jpg}{S.\ 213} rechtläufige und rückläufige Bahnen und nennt auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538234_00219/full/1450,/0/default.jpg}{S.\ 215} die Entfernung und die Geschwindigkeiten des Beispiels.

\noindent Erstdruck, digitalisiert von der Niedersächsischen Staats- und Universitätsbibliothek Göttingen, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000877/full/1650,/0/default.jpg}{S.\ 873}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000878/full/1650,/0/default.jpg}{S.\ 874}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000879/full/1650,/0/default.jpg}{S.\ 875}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000880/full/1650,/0/default.jpg}{S.\ 876}.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Mailänder Ephemeriden}{nde-effemeridi1813-sources}\hypertarget{nde-effemeridi1813-sources}{}\zlabel{nde-effemeridi1813-sources}
\begin{center}\textbf{Quellen zur Besprechung der Mailänder Ephemeriden}\end{center}
\noindent KI-Übertragung des deutschen Originals von Carl Friedrich Gauß in modernes Deutsch nach den \href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{\emph{Werken}, Band VI}, Göttingen 1874, S.\ 556--558. Die Besprechung erschien zuerst unter Mailand in den \emph{Göttingischen gelehrten Anzeigen}, Stück 95, 14. Juni 1813, S.\ 945--952. In der Werkausgabe endet die Piazzi-Epoche mit einem Zeichen, das wie ein \emph{c} aussieht, und der Vergleichswert von 30 Sekunden gilt für heitere Sonnentage. Im Erstdruck stehen 1810 und heitere Sommertage. Beide Drucke geben für das Komplement im Abschnitt über Pallas 42 Stunden an.

\par\smallskip\noindent Francesco Carlini und Carlo Brioschi berechneten die Ephemeriden für \href{https://books.google.it/books?id=GDlZAAAAcAAJ}{1812} und \href{https://books.google.it/books?id=4HCOwKAJ28kC}{1813}. Die verlinkten Digitalisate stammen aus der Österreichischen Nationalbibliothek und der Biblioteca di Matematica G.~Castelnuovo der Sapienza Università di Roma. Der \href{https://www.beniculturali.inaf.it/opac/pst-iccd/circolo-moltiplicatore_13070}{Brera-Katalog zum Reichenbachschen Wiederholungskreis} verzeichnet dessen Tragsäule und verweist auf Barnaba Orianis Beobachtungen im Anhang für 1812.

\par\smallskip\noindent Erstdruck, digitalisiert von der Niedersächsischen Staats- und Universitätsbibliothek Göttingen, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000949/full/1650,/0/default.jpg}{S.\ 945}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000950/full/1650,/0/default.jpg}{S.\ 946}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000951/full/1650,/0/default.jpg}{S.\ 947}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000952/full/1650,/0/default.jpg}{S.\ 948}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000953/full/1650,/0/default.jpg}{S.\ 949}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000954/full/1650,/0/default.jpg}{S.\ 950}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000955/full/1650,/0/default.jpg}{S.\ 951} und \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000956/full/1650,/0/default.jpg}{S.\ 952}.

\par\smallskip\noindent Übertragung und Satz wurden von KI erstellt.
\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Lindenaus Merkurtafeln}{nde-lindenaumercury1813-sources}\hypertarget{nde-lindenaumercury1813-sources}{}\zlabel{nde-lindenaumercury1813-sources}
\begin{center}\Large\bfseries Quellen zum Bericht über Lindenaus Merkurtafeln\end{center}

Die Übertragung folgt dem deutschen Bericht von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~559--560. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~107 vom 5.~Juli 1813, S.~1065--1069. Das Digitalisat der Zeitschrift stammt aus der Niedersächsischen Staats- und Universitätsbibliothek Göttingen.

In der hier zugrunde gelegten Transkription des Sammelbandes lautet der Nenner des Bruchteils der Sonnenmasse 849132. Im Erstdruck auf S.~1068 steht 349132. Der Bericht zitiert den Titel eines angekündigten Werks. Der gedruckte Titel und die Ergebnisse in Bernhard von Lindenaus \emph{Investigatio nova orbitae a Mercurio circa Solem descriptae} (Gotha, Libraria Beckeriana, 1813) weichen in einigen Einzelheiten ab. Auf S.~30 gibt Lindenau den Faktor $1{,}09643$ und den Bruch $\frac{1}{349440}$ an, und auf S.~31 steht seine eigene Tabelle der Elemente.

KI-Übertragung des deutschen Originals in heutiges Deutsch.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001069/full/1650,/0/default.jpg}{1065}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001070/full/1650,/0/default.jpg}{1066}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001071/full/1650,/0/default.jpg}{1067}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001072/full/1650,/0/default.jpg}{1068}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00001073/full/1650,/0/default.jpg}{1069}).

Lindenaus Buch (\href{https://doi.org/10.3931/e-rara-72976}{ETH-Bibliothek Zürich, Rar 33093}, \href{https://www.e-rara.ch/i3f/v20/20184929/full/1650,/0/default.jpg}{Titelblatt}, \href{https://www.e-rara.ch/i3f/v20/20184958/full/1650,/0/default.jpg}{30}, \href{https://www.e-rara.ch/i3f/v20/20184959/full/1650,/0/default.jpg}{31}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Bessels Arbeit zur Präzession}{nde-besselprecession1814-sources}\hypertarget{nde-besselprecession1814-sources}{}\zlabel{nde-besselprecession1814-sources}
\begin{center}\Large\bfseries Quellen zum Bericht über Bessels Arbeit zur Präzession\end{center}

Die Übertragung folgt dem Bericht von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~561. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~19 vom 31.~Januar 1814, S.~188--189. Das Digitalisat der Zeitschrift stammt aus der Niedersächsischen Staats- und Universitätsbibliothek Göttingen.

Der Koeffizient in der zweiten Zeile der Tabelle im Sammelband beginnt mit einem c-förmigen Zeichen. Im Erstdruck beginnt er mit einer Null, auf die ein Dezimalkomma folgt.

Im Vorwort zu seiner \emph{Untersuchung der Größe und des Einflusses des Vorrückens der Nachtgleichen} (Berlin, Realschulbuchhandlung, 1815) erläutert Friedrich Wilhelm Bessel, dass er seine Preisschrift nach Erscheinen einer neuen Ausgabe von Piazzis Katalog überarbeitete. Auf S.~25 unterscheidet er die 4585 Vergleiche mit dem älteren Katalog von den 4707 mit dem neueren. Auf S.~26 stehen die überarbeiteten Ergebnisse.

KI-Übertragung des deutschen Originals in heutiges Deutsch.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000190/full/1650,/0/default.jpg}{188}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000191/full/1650,/0/default.jpg}{189}).

Bessels Preisschrift (\href{https://www.digitale-sammlungen.de/de/view/bsb10049066?page=3}{Bayerische Staatsbibliothek, 4 Astr.p. 43 m}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00003/full/1700,/0/default.jpg}{Titelblatt}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00005/full/1700,/0/default.jpg}{Vorwort}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00027/full/1700,/0/default.jpg}{25}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049066_00028/full/1700,/0/default.jpg}{26}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Philosophical Transactions}{nde-philosophical1813-sources}\hypertarget{nde-philosophical1813-sources}{}\zlabel{nde-philosophical1813-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Philosophical Transactions\end{center}

Die Übertragung folgt der Besprechung von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~561--563. Der Text im Sammelband entspricht dem Teil der \emph{Göttingischen gelehrten Anzeigen}, Stück~27 vom 14.~Februar 1814, S.~269--272, der mit Ponds Beobachtungen der Sonnenwenden beginnt. Auf den Titelblättern des besprochenen Bandes steht \emph{Year}, in der Besprechung des Sammelbandes \emph{Jear}.

John Ponds erstes gedrucktes Verzeichnis führt 44 Sterne auf (S.~75--76), sein späteres gedrucktes Verzeichnis 84 (S.~280--303). Die ersten beiden Aufsätze zu den Sonnenwenden stehen auf S.~27--30 und 123--125. Der dritte gibt auf S.~304 das Ergebnis für den Sommer 1813 und eine Korrektur des Ergebnisses für den Sommer 1812 an.

Der Nenner bei der Traglast des Drahts ist im Hauptscan der Werkausgabe undeutlich. Ein zweites Exemplar zeigt $3$; die Übertragung gibt daher $1\frac{1}{3}$ Gran wieder. Der Göttinger Erstdruck (S.~271) und der Aufsatz von William Hyde Wollaston (S.~117) geben $1\frac{1}{3}$ Gran an. Für Drähte, die sich für astronomische Instrumente eignen, gibt Wollaston außerdem die Dicken $\frac{1}{4000}$ und $\frac{1}{5000}$ Zoll an (S.~115). Im Aufsatz über das Mikrometer gibt er $\frac{1}{25}$ Zoll als Abstand des Lochs vom Mittelpunkt an (S.~119).

Henry Katers Vergleich von Cassegrain- und Gregory-Teleskopen wurde von Sir Joseph Banks vorgelegt (S.~206--212). Das Exemplar der University of Toronto enthält beide Teile der \emph{Philosophical Transactions} von 1813, gedruckt in London von W. Bulmer and Co. und vertrieben von G. and W. Nicol.

KI-Übertragung des deutschen Originals in heutiges Deutsch.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000271/full/1650,/0/default.jpg}{269}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000272/full/1650,/0/default.jpg}{270}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000273/full/1650,/0/default.jpg}{271}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000274/full/1650,/0/default.jpg}{272}).

\href{https://archive.org/details/philosophicaltra103royauoft}{Band 103}.
Pond (\href{https://doi.org/10.1098/rstl.1813.0006}{Sommer 1812}, \href{https://doi.org/10.1098/rstl.1813.0020}{Winter 1812}, \href{https://upload.wikimedia.org/wikipedia/commons/e/ed/Philosophical_transactions._v._1-177%2C_1665-66-1886_%28IA_philosophicaltra103royauoft%29.pdf#page=364}{Sommer 1813}, \href{https://doi.org/10.1098/rstl.1813.0011}{Erstes Verzeichnis}, \href{https://doi.org/10.1098/rstl.1813.0035}{Zweites Verzeichnis}).
Wollaston (\href{https://doi.org/10.1098/rstl.1813.0018}{Feine Drähte}, \href{https://doi.org/10.1098/rstl.1813.0019}{Einlinsenmikrometer}).
Kater (\href{https://doi.org/10.1098/rstl.1813.0028}{Teleskopvergleich}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Jahrbuch für 1816}{nde-bode1816-sources}\hypertarget{nde-bode1816-sources}{}\zlabel{nde-bode1816-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Bodes Jahrbuch für 1816\end{center}

Die Übertragung folgt der Besprechung von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~563--566. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~40 vom 10.~März 1814, S.~393--400. Er nennt Berlin als Erscheinungsort und J.\,E. Hitzig als Buchhändler. Diese Angaben fehlen im Sammelband.

Johann Elert Bode berechnete das \emph{Astronomische Jahrbuch für das Jahr 1816} und gab es mit Genehmigung der Königlichen Akademie der Wissenschaften heraus. C.\,F.\,E. Späth druckte es 1813 in Berlin. Es erschien bei Bode und war bei J.\,E. Hitzig in Kommission erhältlich. Das Astronomische Rechen-Institut verzeichnet 268 Seiten und eine Kupfertafel. Das digitalisierte Titelblatt und der Aufsatz zur Projektion stammen aus dem Exemplar der Bayerischen Staatsbibliothek.

In seinem Aufsatz zur Projektion (S.~222--226) verwendet Bode die Tangenten von zwei Fünfteln der vom Pol aus gemessenen Winkel. Auch der Tabellenkopf auf S.~224 gibt dieses Verhältnis an. Die Übertragung behält den Bruch $\frac{2}{5}$ des Sammelbandes bei.

KI-Übertragung des deutschen Originals in heutiges Deutsch.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000395/full/1650,/0/default.jpg}{393}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000396/full/1650,/0/default.jpg}{394}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000397/full/1650,/0/default.jpg}{395}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000398/full/1650,/0/default.jpg}{396}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000399/full/1650,/0/default.jpg}{397}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000400/full/1650,/0/default.jpg}{398}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000401/full/1650,/0/default.jpg}{399}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000402/full/1650,/0/default.jpg}{400}).

\href{https://wwwadd.zah.uni-heidelberg.de/publikationen/baj/baj1816/baj1816.htm}{Jahrbuch-Katalog}, \href{https://www.digitale-sammlungen.de/view/bsb10538345?page=5}{Titelblatt}, \href{https://www.digitale-sammlungen.de/view/bsb10538345?page=231}{Projektion}, \href{https://www.digitale-sammlungen.de/view/bsb10538345?page=232}{Tabelle}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Mailänder Ephemeriden für 1814}{nde-carlini1814-sources}\hypertarget{nde-carlini1814-sources}{}\zlabel{nde-carlini1814-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Mailänder Ephemeriden für 1814\end{center}

Die Übertragung folgt der Besprechung von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~566--567. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~48 vom 24.~März 1814, S.~475--478. Der Sammelband ergänzt den eingeklammerten Seitenverweis auf die Besprechung des Vorjahrs.

Das Titelblatt des Exemplars der Österreichischen Nationalbibliothek nennt Francesco Carlini als Berechner der Ephemeriden für 1814 und gibt Mailand, Stamperia Reale, 1813 an. Das Inhaltsverzeichnis schreibt die auf die Epoche 1810 reduzierten mittleren Sternpositionen Carlo Brioschi zu. Google hat das Exemplar digitalisiert. Es ist über Mario Carpinos digitale Bibliografie an der Sternwarte Brera des INAF zugänglich.

Barnaba Oriani bespricht den vermeintlichen Kometenkern im Anhang (S.~6). Giuseppe Piazzis Brief vom 4.~Juli 1812 steht auf S.~70. Die meteorologischen Tabellen von G.\,Angelo Cesaris für 1810--1812 beginnen auf S.~105, 117 und 129. Die Tabelle für Juli 1811 auf S.~123 gibt den höchsten Thermometerstand mit $+25{,}4$ an. Die Übertragung behält die Form $25^{\circ}\,4$ der Besprechung bei.

KI-Übertragung des deutschen Originals in heutiges Deutsch.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000477/full/1650,/0/default.jpg}{475}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000478/full/1650,/0/default.jpg}{476}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000479/full/1650,/0/default.jpg}{477}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000480/full/1650,/0/default.jpg}{478}).

\href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=6}{Titelblatt des Jahrbuchs}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=12}{Inhaltsverzeichnis}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=139}{Oriani über den Kometenkern}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1814b.pdf#page=256}{Cesaris’ Julitabelle}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1813:00000949/full/1650,/0/default.jpg}{Frühere Besprechung}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen und Versübersetzungen zur Mollweide-Besprechung}{nde-mollweide1814-vi-sources}\hypertarget{nde-mollweide1814-vi-sources}{}\zlabel{nde-mollweide1814-vi-sources}
\begin{center}\Large\bfseries Quellen und Versübersetzungen zur Mollweide-Besprechung\end{center}

Die KI-Übertragung des deutschen Originals in heutiges Deutsch folgt der Besprechung von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~567--569. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~71 vom 2.~Mai 1814, S.~705--710. Im Sammelband endet die Besprechung in Band~VI nach der ersten Abhandlung. Für die weiteren Abhandlungen und die Briefe verweist sie auf Band~IV (1873), S.~361--362. Die Formen Fomahand und Fohamond folgen dem Sammelband.

Karl Brandan Mollweides \emph{Commentationes mathematico-philologicae tres} erschienen 1813 in Leipzig bei Carl Cnobloch. Das unten verlinkte Exemplar befindet sich in der ETH-Bibliothek Zürich (Rar~21664). Die erste Abhandlung zitiert die Stelle aus den \emph{Georgica} IV auf S.~4 und behandelt auf S.~28--30 andere Deutungen, darunter die von Samuel Horsley.

\noindent\textbf{Der in der Besprechung zitierte Titel.} Drei mathematisch-philologische Abhandlungen zur Erklärung zweier schwieriger Stellen, der einen bei Vergil und der anderen bei Platon, sowie zur Prüfung zweier Messregeln Columellas. Beigefügt ist ein Brief des Verfassers dieser Abhandlungen, Karl Brandan Mollweide, Professor der Astronomie an der Universität Leipzig, an den hochangesehenen J.~G. Schneider über die geometrischen Auszüge des Epaphroditus und des Vitruvius Rufus.

\noindent\textbf{Vergil, \emph{Georgica} IV.231--235.}
\begin{quote}\small Zweimal bringen sie reichen Ertrag ein. Es gibt zwei Erntezeiten,\\
sobald die Plejade Taygete der Erde ihr schönes Antlitz zeigt\\
und die verschmähten Fluten des Ozeans mit dem Fuß zurückstößt\\
oder wenn sie, vor dem Gestirn des wasserreichen Fisches fliehend,\\
trauriger vom Himmel in die winterlichen Wogen hinabsteigt.\end{quote}

\noindent\textbf{Vergil, \emph{Georgica} I.215--218.}
\begin{quote}\small\rightskip=-2em Im Frühling sät man Bohnen. Dann nehmen die lockeren Furchen\\
auch dich auf, Luzerne, und die jährliche Pflege der Hirse beginnt,\\
wenn der leuchtende Stier mit seinen vergoldeten Hörnern das Jahr eröffnet\\
und der Hund untergeht, dem gegenüberstehenden Gestirn \emph{weichend}.\end{quote}

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000709/full/1650,/0/default.jpg}{705}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000710/full/1650,/0/default.jpg}{706}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000711/full/1650,/0/default.jpg}{707}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000712/full/1650,/0/default.jpg}{708}).

\href{https://www.e-rara.ch/zut/content/titleinfo/15849974}{Katalogeintrag}, \href{https://www.e-rara.ch/i3f/v20/15849980/full/1400,/0/default.jpg}{Titelblatt}, \href{https://www.e-rara.ch/i3f/v20/15849989/full/1400,/0/default.jpg}{Vergil bei Mollweide, S.~4}. Mollweides Ergebnisse und andere Deutungen, S.~\href{https://www.e-rara.ch/i3f/v20/15850013/full/1400,/0/default.jpg}{28}, \href{https://www.e-rara.ch/i3f/v20/15850014/full/1400,/0/default.jpg}{29}, \href{https://www.e-rara.ch/i3f/v20/15850015/full/1400,/0/default.jpg}{30}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Zachs Arbeit über die Anziehung der Berge}{nde-zachmontagnes-sources}\hypertarget{nde-zachmontagnes-sources}{}\zlabel{nde-zachmontagnes-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Zachs Arbeit über die Anziehung der Berge\end{center}

Die KI-Übertragung des deutschen Originals in heutiges Deutsch folgt der Besprechung von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~569--574. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~210 vom 31.~Dezember 1814, S.~2089--2100. Die Tabellen folgen den Dezimalpunkten und Abständen des Sammelbands. Auch die Form Minet im Dichtevergleich folgt dem Sammelband.

Das Titelblatt des Buches von Franz Xaver von Zach nennt Avignon, Seguin den Älteren als Drucker und Buchhändler und das Jahr 1814. Das unten verlinkte Exemplar trägt den Stempel der Königlichen Akademie der Wissenschaften in Turin und wurde von der Biblioteca Europea di Informazione e Cultura digitalisiert. Zach beschreibt auf S.~343--344 die Einsiedelei Notre-Dame des Anges und nennt auf S.~399 die drei weiteren Beobachtungsorte. Auf S.~356 und 424 erörtert er die Größe der Ablenkung, auf S.~424 und 426--427 die Grenzen der Längenbeobachtungen. Die Maßeinheiten der Besprechung, darunter die historischen Meilen und Toisen, bleiben erhalten.

\noindent\textbf{Der in der Besprechung zitierte Titel.} Die Anziehung der Berge und ihre Wirkungen auf die Lotfäden oder Libellen astronomischer Instrumente, festgestellt und bestimmt durch astronomische und geodätische Beobachtungen, die 1810 an der Einsiedelei Notre-Dame des Anges auf dem Mimet und am Leuchtturm der Insel Planier bei Marseille angestellt wurden, gefolgt von einer geometrischen Beschreibung der Stadt Marseille und ihres Gebiets. Von Baron de Zach.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002099/full/1650,/0/default.jpg}{2089}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002100/full/1650,/0/default.jpg}{2090}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002101/full/1650,/0/default.jpg}{2091}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002102/full/1650,/0/default.jpg}{2092}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002103/full/1650,/0/default.jpg}{2093}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002104/full/1650,/0/default.jpg}{2094}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002105/full/1650,/0/default.jpg}{2095}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002106/full/1650,/0/default.jpg}{2096}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002107/full/1650,/0/default.jpg}{2097}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002108/full/1650,/0/default.jpg}{2098}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002109/full/1650,/0/default.jpg}{2099}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00002110/full/1650,/0/default.jpg}{2100}).

\href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_pid=IE6956522}{Buch von 1814}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6956565}{Titelblatt}. Ausgewählte Buchseiten (\href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958558}{343}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958565}{344}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958645}{356}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6958890}{399}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6959045}{424}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6959057}{426}, \href{https://preserver.beic.it/delivery/DeliveryManagerServlet?dps_func=download&dps_pid=FL6959064}{427}).

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Mailänder Ephemeriden für 1815}{nde-carlini1815-sources}\hypertarget{nde-carlini1815-sources}{}\zlabel{nde-carlini1815-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Mailänder Ephemeriden für 1815\end{center}

Die Übertragung folgt der Besprechung von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~574--576. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~10 vom 19.~Januar 1815, S.~89--93.

Das Titelblatt von Francesco Carlinis \emph{Effemeridi astronomiche di Milano per l’anno 1815} gibt Mailand, R.\,C. Stamperia di Governo, 1814 an. Google hat das Exemplar der Harvard Science Center Library mit der Signatur Sci 295.10 digitalisiert. Es ist über Mario Carpinos digitale Bibliografie an der Sternwarte Brera des INAF zugänglich.

Barnaba Orianis Aufsatz über die Breite der Sternwarte Brera beginnt auf S.~3 des Anhangs. Auf S.~31 gibt Oriani die Breite des Turms mit $45\quad28\quad0{,}713$ an. In der entsprechenden Breitenangabe der Gaußschen Besprechung steht sowohl im Erstdruck als auch im Sammelband 49. Die Tafeln der Übertragung folgen dem Sammelband, in dem auch die Form 3c steht, wo der Erstdruck 30 hat. Orianis Aufsatz über die Marsopposition von 1813 beginnt auf S.~44.

KI-Übertragung des deutschen Originals in heutiges Deutsch.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000091/full/1650,/0/default.jpg}{89}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000092/full/1650,/0/default.jpg}{90}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000093/full/1650,/0/default.jpg}{91}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000094/full/1650,/0/default.jpg}{92}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000095/full/1650,/0/default.jpg}{93}).

\href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=8}{Titelblatt des Jahrbuchs}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=144}{Titelblatt des Anhangs}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=146}{Breite der Sternwarte Brera}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=174}{Polarstern und Polhöhe}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=187}{Marsopposition}, \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1815b.pdf#page=255}{Wettertabelle für Dezember 1813}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes astronomischem Jahrbuch für 1817}{nde-bode1817-sources}\hypertarget{nde-bode1817-sources}{}\zlabel{nde-bode1817-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Bodes astronomischem Jahrbuch für 1817\end{center}

Die Übertragung folgt der Besprechung von Carl Friedrich Gauß in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~576--581. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~28 vom 18.~Februar 1815, S.~265--277. Er enthält die Beurteilung von Kramps Verfahren.

J. E. Bode berechnete und redigierte das \emph{Astronomische Jahrbuch für das Jahr 1817}. Es erschien 1814 in Berlin beim Verfasser und in Kommission bei J. E. Hitzig. Das Titelblatt nennt C. F. E. Späthen als Drucker. Das Münchener Digitalisierungszentrum hat das Exemplar der Bayerischen Staatsbibliothek digitalisiert. Littrows Beiträge beginnen auf S.~123. Der Auszug aus Reches Brief an Natorp steht auf S.~254.

Christian Kramps dritte Abhandlung über astronomische Probleme erschien am 1.~Juli 1814 in den \emph{Annales de mathématiques pures et appliquées}, Bd.~5, S.~1--28. Die Weglassung von Gliedern wird auf S.~13 erörtert. Der Zahlenvergleich steht auf S.~27. Kramp nennt dort den 14., 19. und 22.~November. Gauß gibt in seiner Besprechung den 14., 19. und 25.~November an.

KI-Übertragung des deutschen Originals in heutiges Deutsch.

Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000269/full/1650,/0/default.jpg}{265}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000270/full/1650,/0/default.jpg}{266}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000271/full/1650,/0/default.jpg}{267}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000272/full/1650,/0/default.jpg}{268}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000273/full/1650,/0/default.jpg}{269}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000274/full/1650,/0/default.jpg}{270}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000275/full/1650,/0/default.jpg}{271}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000276/full/1650,/0/default.jpg}{272}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000277/full/1650,/0/default.jpg}{273}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000278/full/1650,/0/default.jpg}{274}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000279/full/1650,/0/default.jpg}{275}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000280/full/1650,/0/default.jpg}{276}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000281/full/1650,/0/default.jpg}{277}).

\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00005/full/1250,/0/default.jpg}{Titelblatt}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00131/full/1380,/0/default.jpg}{Littrow}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00168/full/1380,/0/default.jpg}{Pfaff}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00184/full/1380,/0/default.jpg}{Olbers über den Kometen}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00226/full/1380,/0/default.jpg}{Bode über Fernrohre}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538346_00262/full/1380,/0/default.jpg}{Reches Brief}, \href{https://www.numdam.org/item/AMPA_1814-1815__5__1_0/}{Kramps Abhandlung}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connaissance des tems für 1816}{nde-connaissance1816-sources}\hypertarget{nde-connaissance1816-sources}{}\zlabel{nde-connaissance1816-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Connaissance des tems für 1816\end{center}

Die Übertragung folgt Carl Friedrich Gauß' Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~581--586. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~40, 11. März 1815, S.~385--396. Der Band der \emph{Connaissance des tems} für 1816 wurde vom Bureau des longitudes herausgegeben und erschien laut der Besprechung im November 1813 bei der Witwe Courcier in Paris. Gauß verweist für Laplaces Aufsatz über die Kometen auf S.~216--217 und erwähnt auch Lagranges Hypothese im Jahrgang für 1814.

Der Nenner des Bruchs zur Venusmasse ist im Hauptscan der Werkausgabe undeutlich. Ein zweites Exemplar lässt ihn als $9$ erkennen; die Übertragung gibt daher $\frac{1}{9}$ wieder.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000389/full/1650,/0/default.jpg}{385}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000390/full/1650,/0/default.jpg}{386}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000391/full/1650,/0/default.jpg}{387}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000392/full/1650,/0/default.jpg}{388}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000393/full/1650,/0/default.jpg}{389}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000394/full/1650,/0/default.jpg}{390}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000395/full/1650,/0/default.jpg}{391}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000396/full/1650,/0/default.jpg}{392}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000397/full/1650,/0/default.jpg}{393}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000398/full/1650,/0/default.jpg}{394}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000399/full/1650,/0/default.jpg}{395}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000400/full/1650,/0/default.jpg}{396}).

\href{https://cdt.imcce.fr/items/show/165}{Jahrgang für 1816, Katalog}, \href{https://cdt.imcce.fr/items/show/163}{Jahrgang für 1814, Katalog}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Soldner und Stefenelli}{nde-soldner1815-sources}\hypertarget{nde-soldner1815-sources}{}\zlabel{nde-soldner1815-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Soldner und Stefenelli\end{center}

Die Übertragung folgt Carl Friedrich Gauß' Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~587--590. Der Erstdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~46, 23. März 1815, S.~449--456. Die Werkausgabe druckt \emph{Stnndenwinkel} und \emph{Reichenbach'schn}, wo der Erstdruck die üblichen Formen hat.

Die Akademiefassung von J. Soldners \emph{Neue Methode beobachtete Azimuthe zu reduciren} steht in den \emph{Denkschriften der Königlichen Akademie der Wissenschaften zu München für das Jahr 1813} (München, 1814), S.~365--378. Die angeführten Formeln finden sich dort auf S.~373 und 376. Das von der Bibliothek des Natural History Museum in London digitalisierte Exemplar ist im Internet Archive zugänglich. Gauß bespricht den Sonderdruck. Der Katalogeintrag zur zweiten Schrift, \emph{Beyträge zur Berechnung beobachteter Azimuthe}, nennt Anton von Steffenelli als Verfasser. Im Text von Gauß steht Stefenelli.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck (\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000453/full/1650,/0/default.jpg}{449}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000454/full/1650,/0/default.jpg}{450}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000455/full/1650,/0/default.jpg}{451}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000456/full/1650,/0/default.jpg}{452}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000457/full/1650,/0/default.jpg}{453}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000458/full/1650,/0/default.jpg}{454}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000459/full/1650,/0/default.jpg}{455}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000460/full/1650,/0/default.jpg}{456}).

\href{https://archive.org/details/denkschriftender04munc/page/n8/mode/1up}{Titel des Akademiebands},
\href{https://archive.org/download/denkschriftender04munc/page/365.jpg}{Soldners Abhandlung},
\href{https://archive.org/download/denkschriftender04munc/page/373.jpg}{S.~373},
\href{https://archive.org/download/denkschriftender04munc/page/376.jpg}{S.~376}.
\href{https://books.google.com/books?id=z2Y_AAAAcAAJ}{Katalog zu Steffenellis Schrift}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Piazzis Sternverzeichnis}{nde-piazzi1815-sources}\hypertarget{nde-piazzi1815-sources}{}\zlabel{nde-piazzi1815-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Piazzis Sternverzeichnis\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~590--591. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~91, 10.~Juni 1815, S.~903--904.

Giuseppe Piazzis Katalog erschien 1814 in Palermo in der königlichen Militärdruckerei. Das Exemplar der ETH-Bibliothek, Rar~16115, ist über e-rara zugänglich. In der Präzessionsformel für die Rektaszension steht in der Vorrede ein Plusminuszeichen. Gauß’ Besprechung hat ein Pluszeichen. Der Anhang enthält Joseph Pilatis Reduktionen von Bradleys Beobachtungen für 1756. Die Übertragung folgt den bibliografischen Angaben und Zahlen der Besprechung.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000909/full/1650,/0/default.jpg}{Erstdruck, S.~903}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1815:00000910/full/1650,/0/default.jpg}{S.~904}. \href{https://doi.org/10.3931/e-rara-49143}{Piazzis Katalog}. \href{https://www.e-rara.ch/zut/content/zoom/13476308}{Präzession in der Vorrede}. \href{https://www.e-rara.ch/zut/content/zoom/13476311}{Katalogvergleiche}. \href{https://www.e-rara.ch/zut/content/zoom/13476490}{Pilatis Anhang}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1814:00000190/full/1650,/0/default.jpg}{Gauß’ Anzeige zu Bessel}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Müllers Anleitung zu Sonnenfinsternissen}{nde-mueller1816-sources}\hypertarget{nde-mueller1816-sources}{}\zlabel{nde-mueller1816-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Müllers Anleitung zu Sonnenfinsternissen\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~591. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~20, 3.~Februar 1816, S.~200. Die Form \emph{merkwürdiegen} steht so in der Werkausgabe.

Johann Wolfgang Müllers Anleitung erschien 1816 in Sulzbach bei J.~E. Seidel. Das digitalisierte Exemplar, Astr.p.~94~r, stammt aus der Bayerischen Staatsbibliothek. In der abschließenden Gegenüberstellung auf S.~128 gibt Müller die Größe der Finsternis in den historischen Einheiten Zoll und Minuten an.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000202/full/1650,/0/default.jpg}{Erstdruck}. \href{https://mdz-nbn-resolving.de/urn:nbn:de:bvb:12-bsb10060601-5}{Müllers Buch}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10060601_00130/full/1500,/0/default.jpg}{Gegenüberstellung auf S.~128}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10060601_00131/full/1500,/0/default.jpg}{Kupfertafel}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Mailänder Ephemeriden für 1816}{nde-carlini1816-sources}\hypertarget{nde-carlini1816-sources}{}\zlabel{nde-carlini1816-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Mailänder Ephemeriden für 1816\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~592--593. In der Werkausgabe lautet die Seitenangabe \emph{457..46c} mit einem offenen, c-förmigen Schlusszeichen. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~47, 23.~März 1816, S.~457--460.

Bei der Angabe zur Libelle stehen im Erstabdruck (S.~459) $1\frac{2}{3}$ Linien. Der Nenner im Hauptscan der Werkausgabe ist undeutlich. Ein zweites Exemplar zeigt $3$; die Übertragung gibt daher $1\frac{2}{3}$ Linien wieder. Der Dezimalpunkt in der Exzentrizität der Vesta und die offene Klammer bei der Bahnneigung folgen ebenfalls der Werkausgabe. Die historischen Maßeinheiten bleiben erhalten. Cesaris gibt die Regenmengen in Pariser Zoll und Linien an (Anhang S.~88). Die Formen \emph{nordliche}, \emph{Erfahrnngen}, \emph{Mitagsfernrohr} und \emph{häufigern} werden in moderner Schreibweise wiedergegeben.

Das Titelblatt von Francesco Carlinis \emph{Effemeridi astronomiche di Milano per l’anno bisestile 1816} nennt Mailand, Cesarea Regia Stamperia, 1815. Das von Google digitalisierte und über das INAF-Observatorium Brera zugängliche Exemplar trägt einen Stempel der Königlichen Universität Rom. Sein Inhaltsverzeichnis nennt die drei Zusätze zum Kalender und die Beiträge des Anhangs. Orianis erster Aufsatz beschreibt einen Repetitionskreis mit drei Fuß Durchmesser. Die Zusammenfassung seiner Sonnenwendbeobachtungen steht auf S.~85 des Anhangs.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000459/full/1650,/0/default.jpg}{457}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000460/full/1650,/0/default.jpg}{458}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000461/full/1650,/0/default.jpg}{459}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1816:00000462/full/1650,/0/default.jpg}{460}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=2}{Titelblatt des Jahrgangs}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=8}{Inhaltsverzeichnis}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=120}{Oriani zur Refraktion}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=130}{Cesaris zur Bewegung der Gebäude}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=150}{Carlinis Vesta-Tafel}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=202}{Orianis Ergebnisse der Sonnenwendbeobachtungen}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/mirror/EM1816b.pdf#page=205}{Cesaris zum Niederschlag}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Hardings Himmelskarten}{nde-harding1817-sources}\hypertarget{nde-harding1817-sources}{}\zlabel{nde-harding1817-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Hardings Himmelskarten\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~593--595. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~5, 9.~Januar 1817, S.~41--45. Die Besprechung verweist auf die Anzeige in Stück~158 derselben Zeitschrift von 1812.

Die Werkausgabe hat \emph{Athas}, der Erstabdruck \emph{Atlas}. In der Werkausgabe steht nach \emph{ist} ein Komma, im Erstabdruck ein Punkt. Die Übertragung übernimmt beide Lesarten der Werkausgabe. Die Schreibweise \emph{3osten} gibt das runde, o-förmige Zeichen der Werkausgabe wieder. Die historische Beschreibung der Projektion folgt dem Wortlaut der Besprechung. Das historische \emph{unentgeldlich} erscheint in moderner Schreibweise als \emph{unentgeltlich}.

Gauß’ Besprechung kündigt insgesamt 28 Blätter an. Das Titelblatt von Karl Ludwig Hardings \emph{Atlas novus coelestis} (Göttingen, 1822) nennt 27 Blätter. Die Karten werden in der Besprechung beschrieben.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000043/full/1650,/0/default.jpg}{41}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000044/full/1650,/0/default.jpg}{42}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000045/full/1650,/0/default.jpg}{43}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000046/full/1650,/0/default.jpg}{44}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000047/full/1650,/0/default.jpg}{45}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001613/full/1650,/0/default.jpg}{Anzeige von 1812}. \href{https://www.davidrumsey.com/luna/servlet/detail/RUMSEY~8~1~372238~90138977:Title--Atlas-novus-coelestis-XXVII-}{Titelblatt des Atlas von 1822}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connaissance des tems für 1818}{nde-connaissance1818-sources}\hypertarget{nde-connaissance1818-sources}{}\zlabel{nde-connaissance1818-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Connaissance des tems für 1818\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~595--597. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~54, 5.~April 1817, S.~531--536. Die Besprechung nennt den Jahrgang für 1818, erschienen 1815 bei der Witwe Courcier in Paris.

Im Bruch für den wahrscheinlichen Fehler von Bouvards Bestimmung der Jupitermasse lautet der Nenner im Erstabdruck (S.~535) 723. Im Hauptscan der Werkausgabe folgt auf $72$ ein undeutliches Zeichen. Ein zweites Exemplar lässt die letzte Ziffer als $3$ erkennen; der Nenner in der Übertragung lautet daher $723$. Die übrigen Brüche und die Dezimalpunkte folgen der Werkausgabe. Das französische Zitat behält die Schreibweise und Hervorhebungen der Werkausgabe. Auch \emph{Connoissance} in der Besprechung von Regiomontans Aufgabe folgt der Werkausgabe.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000541/full/1650,/0/default.jpg}{531}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000542/full/1650,/0/default.jpg}{532}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000543/full/1650,/0/default.jpg}{533}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000544/full/1650,/0/default.jpg}{534}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000545/full/1650,/0/default.jpg}{535}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000546/full/1650,/0/default.jpg}{536}. \href{https://cdt.imcce.fr/items/show/167}{Jahrgang für 1818, Katalog}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Schumachers Bestimmung der Mannheimer Polhöhe}{nde-schumacher1817-sources}\hypertarget{nde-schumacher1817-sources}{}\zlabel{nde-schumacher1817-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Schumachers Bestimmung der Mannheimer Polhöhe\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~597--599. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~76, 12.~Mai 1817, S.~753--756. Die Bibliothèque nationale de France verzeichnet Schumachers Schrift als Quartband mit 56 Seiten, gedruckt 1816 bei J.~F. Schulz in Kopenhagen.

Die dritte Korrekturformel enthält im Erstabdruck (S.~754) $\frac{1}{23}$, in der Werkausgabe $\frac{1}{28}$. Im Erstabdruck stehen die neun Tabelleneinträge untereinander (S.~755). Die Übertragung folgt der Anordnung der Werkausgabe in zwei Gruppen und behält den Zwischenraum im Eintrag \emph{8 3} für $\chi$ im Großen Bären bei. Im Erstabdruck steht vor \emph{Uebrigens} ein Punkt (S.~756). Die Werkausgabe lässt dort einen Zwischenraum.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000765/full/1650,/0/default.jpg}{753}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000766/full/1650,/0/default.jpg}{754}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000767/full/1650,/0/default.jpg}{755}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00000768/full/1650,/0/default.jpg}{756}. \href{https://catalogue.bnf.fr/ark:/12148/cb31334340p}{Schumachers Schrift, BnF-Katalog}. \href{https://katalog.slub-dresden.de/en/id/0-1132488389}{SLUB-Katalog}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der römischen Parallaxentafeln}{nde-tavole1817-sources}\hypertarget{nde-tavole1817-sources}{}\zlabel{nde-tavole1817-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der römischen Parallaxentafeln\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~599--601. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~108, 7.~Juli 1817, S.~1073--1077. Der Katalog der Sapienza verzeichnet die Tafeln der römischen Astronomen als Druck von De Romanis aus dem Jahr 1816.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001085/full/1650,/0/default.jpg}{1073}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001086/full/1650,/0/default.jpg}{1074}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001087/full/1650,/0/default.jpg}{1075}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001088/full/1650,/0/default.jpg}{1076}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001089/full/1650,/0/default.jpg}{1077}. \href{https://sapienzadigitallibrary.uniroma1.it/DigitalResource/itrousr-DigitalResource_RMSIC_00024432}{Die Tafeln, Katalog der Sapienza}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Mailänder Ephemeriden für 1817}{nde-carlini1817-sources}\hypertarget{nde-carlini1817-sources}{}\zlabel{nde-carlini1817-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Mailänder Ephemeriden für 1817\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~601--603. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~144, 8.~September 1817, S.~1433--1438. Besprochen wird der 1816 in Mailand gedruckte, von Francesco Carlini und Enrico Brambilla berechnete Jahrgang der Mailänder Ephemeriden für 1817.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001447/full/1650,/0/default.jpg}{1433}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001448/full/1650,/0/default.jpg}{1434}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001449/full/1650,/0/default.jpg}{1435}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001450/full/1650,/0/default.jpg}{1436}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001451/full/1650,/0/default.jpg}{1437}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1817:00001452/full/1650,/0/default.jpg}{1438}. \href{https://www1.brera.inaf.it/~mario.carpino/Biblioteca_Digitale/Effemeridi_Milano/}{Digitale Bibliografie der Mailänder Ephemeriden der Sternwarte Brera}. \href{https://www.beniculturali.inaf.it/opac/pst-iccd/circolo-moltiplicatore_13070}{INAF-Katalog zu Orianis Instrument}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Delambres Tafeln}{nde-delambre1818-sources}\hypertarget{nde-delambre1818-sources}{}\zlabel{nde-delambre1818-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Delambres Tafeln\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~603--604. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~45, 19.~März 1818, S.~441--443. Die Bibliothèque nationale de France verzeichnet Delambres Tafeln als Quartband, gedruckt 1817 bei der Witwe Courcier in Paris.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000447/full/1650,/0/default.jpg}{441}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000448/full/1650,/0/default.jpg}{442}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000449/full/1650,/0/default.jpg}{443}. \href{https://catalogue.bnf.fr/ark:/12148/cb30313540f}{Delambres Tafeln, BnF-Katalog}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Nova Acta Upsaliensis}{nde-upsala1818-sources}\hypertarget{nde-upsala1818-sources}{}\zlabel{nde-upsala1818-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Nova Acta Upsaliensis\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~604--605. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~70, 2.~Mai 1818, S.~692--694. Besprochen wird Bd.~VII der \emph{Nova Acta regiae societatis scientiarum Upsaliensis} (Upsala, 1815).

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000700/full/1650,/0/default.jpg}{692}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000701/full/1650,/0/default.jpg}{693}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000702/full/1650,/0/default.jpg}{694}. \href{https://play.google.com/store/books/details/Nova_acta_regiae_societatis_scientiarum_upsaliensi?id=QakWAAAAQAAJ}{Der besprochene Band}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1820}{nde-bode1820-sources}\hypertarget{nde-bode1820-sources}{}\zlabel{nde-bode1820-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1820\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~605--608. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~81 und~82, 21.~Mai 1818, S.~801--810. Johann Elert Bodes Jahrbuch für 1820 erschien 1817 in Berlin beim Verfasser und in Kommission bei Ferdinand Dümmler.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000809/full/1650,/0/default.jpg}{801}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000810/full/1650,/0/default.jpg}{802}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000811/full/1650,/0/default.jpg}{803}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000812/full/1650,/0/default.jpg}{804}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000813/full/1650,/0/default.jpg}{805}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000814/full/1650,/0/default.jpg}{806}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000815/full/1650,/0/default.jpg}{807}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000816/full/1650,/0/default.jpg}{808}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000817/full/1650,/0/default.jpg}{809}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1818:00000818/full/1650,/0/default.jpg}{810}. \href{https://www.digitale-sammlungen.de/view/bsb10538349?page=1}{Bodes Jahrbuch, Bayerische Staatsbibliothek}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connaissance des tems für 1820}{nde-connaissance1820-sources}\hypertarget{nde-connaissance1820-sources}{}\zlabel{nde-connaissance1820-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Connaissance des tems für 1820\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~609--611. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~40 und~41, 11.~März 1819, S.~402--408. Gauß verzeichnet den besprochenen Jahrgang für 1820 als Druck von 1818 bei der Witwe Courcier in Paris.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000404/full/1650,/0/default.jpg}{402}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000405/full/1650,/0/default.jpg}{403}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000406/full/1650,/0/default.jpg}{404}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000407/full/1650,/0/default.jpg}{405}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000408/full/1650,/0/default.jpg}{406}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000409/full/1650,/0/default.jpg}{407}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000410/full/1650,/0/default.jpg}{408}. \href{https://cdt.imcce.fr/items/show/169}{Jahrgang für 1820, Katalog des IMCCE}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1821}{nde-bode1821-sources}\hypertarget{nde-bode1821-sources}{}\zlabel{nde-bode1821-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1821\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~611--614. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~80, 20.~Mai 1819, S.~793--800. Johann Elert Bodes Jahrbuch für 1821 erschien 1818 in Berlin beim Verfasser und in Kommission bei Ferdinand Dümmler.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000797/full/1650,/0/default.jpg}{793}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000798/full/1650,/0/default.jpg}{794}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000799/full/1650,/0/default.jpg}{795}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000800/full/1650,/0/default.jpg}{796}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000801/full/1650,/0/default.jpg}{797}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000802/full/1650,/0/default.jpg}{798}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000803/full/1650,/0/default.jpg}{799}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00000804/full/1650,/0/default.jpg}{800}. \href{https://www.digitale-sammlungen.de/view/bsb10538350?page=3}{Bodes Jahrbuch, Bayerische Staatsbibliothek}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connaissance des tems für 1821}{nde-connaissance1821-sources}\hypertarget{nde-connaissance1821-sources}{}\zlabel{nde-connaissance1821-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Connaissance des tems für 1821\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~615--617. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~191, 29.~November 1819, S.~1905--1910. Die Werkausgabe nennt im Impressum des Jahrgangs für 1821 Paris 1818. Der Erstabdruck nennt Paris 1819.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001919/full/1650,/0/default.jpg}{1905}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001920/full/1650,/0/default.jpg}{1906}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001921/full/1650,/0/default.jpg}{1907}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001922/full/1650,/0/default.jpg}{1908}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001923/full/1650,/0/default.jpg}{1909}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1819:00001924/full/1650,/0/default.jpg}{1910}. \href{https://cdt.imcce.fr/items/show/170}{Jahrgang für 1821, Katalog des IMCCE}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Piazzis Lezioni elementari di astronomia}{nde-piazzi1820-sources}\hypertarget{nde-piazzi1820-sources}{}\zlabel{nde-piazzi1820-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Piazzis Lezioni elementari di astronomia\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~617--618. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~4, 6.~Januar 1820, S.~33--37. Giuseppe Piazzis \emph{Lezioni elementari di astronomia} erschienen 1817 in zwei Bänden in Palermo bei der Stamperia Reale.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000035/full/1650,/0/default.jpg}{33}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000036/full/1650,/0/default.jpg}{34}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000037/full/1650,/0/default.jpg}{35}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000038/full/1650,/0/default.jpg}{36}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000039/full/1650,/0/default.jpg}{37}. \href{https://doi.org/10.3931/e-rara-49276}{Piazzis zwei Bände, ETH-Bibliothek}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Hallaschkas Elementa eclipsium}{nde-hallaschka1820-sources}\hypertarget{nde-hallaschka1820-sources}{}\zlabel{nde-hallaschka1820-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Hallaschkas Elementa eclipsium\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~619. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~17, 29.~Januar 1820, S.~167--168. Cassian Hallaschkas \emph{Elementa eclipsium} erschien 1816 bei Theophil Haase in Prag.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000161/full/1650,/0/default.jpg}{167}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000162/full/1650,/0/default.jpg}{168}. \href{https://www.e-rara.ch/zut/content/titleinfo/5216006}{Hallaschkas Buch, ETH-Bibliothek}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1822}{nde-bode1822-sources}\hypertarget{nde-bode1822-sources}{}\zlabel{nde-bode1822-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1822\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~619--622. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~23, 7.~Februar 1820, S.~225--232. Johann Elert Bodes Jahrbuch für 1822 erschien 1819 in Berlin beim Verfasser und in Kommission bei Ferdinand Dümmler.

Die in der Besprechung zitierten Druckfehler stehen auf \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00245/full/1650,/0/default.jpg}{S.~239 des Jahrbuchs}.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000219/full/1650,/0/default.jpg}{225}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000220/full/1650,/0/default.jpg}{226}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000221/full/1650,/0/default.jpg}{227}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000222/full/1650,/0/default.jpg}{228}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000223/full/1650,/0/default.jpg}{229}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000224/full/1650,/0/default.jpg}{230}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000225/full/1650,/0/default.jpg}{231}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00000226/full/1650,/0/default.jpg}{232}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538351_00003/full/1650,/0/default.jpg}{Bodes Jahrbuch, Bayerische Staatsbibliothek}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Anzeige über Gerlings Finsternisrechnungen}{nde-gerling1820-sources}\hypertarget{nde-gerling1820-sources}{}\zlabel{nde-gerling1820-sources}
\begin{center}\Large\bfseries Quellen zur Anzeige über Gerlings Finsternisrechnungen\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Anzeige in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~622--625. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~103, 26.~Juni 1820, S.~1025--1030. Die Anzeige berichtet über Christian Ludwig Gerlings Rechnungen zur Sonnenfinsternis vom 7.~September 1820, die er Gauß in seinem Brief vom 23.~Mai 1820 mitgeteilt hatte.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001021/full/1850,/0/default.jpg}{1025}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001022/full/1850,/0/default.jpg}{1026}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001023/full/1850,/0/default.jpg}{1027}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001024/full/1850,/0/default.jpg}{1028}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001025/full/1850,/0/default.jpg}{1029}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1820:00001026/full/1850,/0/default.jpg}{1030}. \href{https://kalliope-verbund.info/de/ead?ead.id=DE-611-HS-3219295}{Gerlings Brief, Archivkatalog}. \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1812:00001933/full/1650,/0/default.jpg}{Anzeige zur Dissertation, 1812}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1823}{nde-bode1823-sources}\hypertarget{nde-bode1823-sources}{}\zlabel{nde-bode1823-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1823\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~625--628. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~5, 8.~Januar 1821, S.~41--48. Johann Elert Bodes Jahrbuch für 1823 erschien 1820 in Berlin beim Verfasser und in Kommission bei Ferdinand Dümmler.

Siehe auch \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00192/full/1650,/0/default.jpg}{Walbecks Beitrag, S.~186}, und \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00229/full/1650,/0/default.jpg}{Enkes Beitrag zu Vesta, S.~223}, im Jahrbuch.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000043/full/1650,/0/default.jpg}{41}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000044/full/1650,/0/default.jpg}{42}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000045/full/1650,/0/default.jpg}{43}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000046/full/1650,/0/default.jpg}{44}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000047/full/1650,/0/default.jpg}{45}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000048/full/1650,/0/default.jpg}{46}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000049/full/1650,/0/default.jpg}{47}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1821:00000050/full/1650,/0/default.jpg}{48}. \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538352_00003/full/1650,/0/default.jpg}{Bodes Jahrbuch, Bayerische Staatsbibliothek}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Brambillas Mailänder Ephemeriden für 1823}{nde-brambilla1823-sources}\hypertarget{nde-brambilla1823-sources}{}\zlabel{nde-brambilla1823-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Brambillas Mailänder Ephemeriden für 1823\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~629--630. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~64, 21.~April 1823, S.~633--637. Enrico Brambillas \emph{Effemeridi Astronomiche di Milano} für 1823 erschienen 1822 in Mailand in der kaiserlich-königlichen Druckerei.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000639/full/1650,/0/default.jpg}{633}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000640/full/1650,/0/default.jpg}{634}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000641/full/1650,/0/default.jpg}{635}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000642/full/1650,/0/default.jpg}{636}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1823_1:00000643/full/1650,/0/default.jpg}{637}. \href{https://books.google.it/books?id=yKIAAAAAMAAJ&pg=PP5}{Brambillas Ephemeriden}. \href{https://books.google.it/books?id=yKIAAAAAMAAJ&pg=RA1-PA3}{Orianis Beitrag}. \href{https://books.google.it/books?id=yKIAAAAAMAAJ&pg=RA1-PA27}{Carlinis Beitrag}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1826}{nde-bode1826-sources}\hypertarget{nde-bode1826-sources}{}\zlabel{nde-bode1826-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Bodes Astronomischem Jahrbuch für 1826\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~630--634. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~2, 3.~Januar 1824, S.~17--24. Johann Elert Bodes Jahrbuch für 1826 erschien 1823 in Berlin beim Verfasser und in Kommission bei Ferdinand Dümmler.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000019/full/1650,/0/default.jpg}{17}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000020/full/1650,/0/default.jpg}{18}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000021/full/1650,/0/default.jpg}{19}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000022/full/1650,/0/default.jpg}{20}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000023/full/1650,/0/default.jpg}{21}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000024/full/1650,/0/default.jpg}{22}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000025/full/1650,/0/default.jpg}{23}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_1:00000026/full/1650,/0/default.jpg}{24}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538355?page=3}{Bodes Jahrbuch}. \href{https://www.digitale-sammlungen.de/en/view/bsb10538355?page=116}{Olbers’ Beitrag zur Durchsichtigkeit des Weltraums, S.~110--121}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zu Gauß’ Ehrenrettung Pasquichs}{nde-ehrenrettung-sources}\hypertarget{nde-ehrenrettung-sources}{}\zlabel{nde-ehrenrettung-sources}
\begin{center}\Large\bfseries Quellen zu Gauß’ Ehrenrettung Pasquichs\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ \emph{Ehrenrettung} in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~634--638. Gauß’ Beitrag zur Ehrenrettung erschien in den \emph{Astronomischen Nachrichten}, Bd.~III, Nr.~53, Sp.~77--84, datiert auf den 3.~März 1824.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, Sp.~\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00051/full/1600,/0/default.jpg}{77--78}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00052/full/1600,/0/default.jpg}{79--80}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00053/full/1600,/0/default.jpg}{81--82}, \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10049428_00054/full/1600,/0/default.jpg}{83--84}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connaissance des tems für 1826}{nde-connaissance1826-sources}\hypertarget{nde-connaissance1826-sources}{}\zlabel{nde-connaissance1826-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Connaissance des tems für 1826\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~638--639. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~80, 17.~Mai 1824, S.~793--796. Das Bureau des longitudes gab die \emph{Connaissance des tems} für 1826 im Jahr 1823 bei Bachelier in Paris heraus.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000107/full/1650,/0/default.jpg}{793}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000108/full/1650,/0/default.jpg}{794}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000109/full/1650,/0/default.jpg}{795}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1824_2:00000110/full/1650,/0/default.jpg}{796}. \href{https://cdt.imcce.fr/items/show/175}{IMCCE-Katalog zum Jahrgang 1826}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Damoiseaus Mondtafeln}{nde-damoiseau1824-sources}\hypertarget{nde-damoiseau1824-sources}{}\zlabel{nde-damoiseau1824-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Damoiseaus Mondtafeln\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~640--641. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~23, 7.~Februar 1825, S.~225--227. Die \emph{Tables de la lune} des Barons de Damoiseau erschienen 1824 bei Bachelier in Paris.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1825_1:00000225/full/1650,/0/default.jpg}{225}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1825_1:00000226/full/1650,/0/default.jpg}{226}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1825_1:00000227/full/1650,/0/default.jpg}{227}. \href{https://books.google.it/books?id=uixOAAAAYAAJ&pg=PR3}{Damoiseaus Mondtafeln}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Pariser Sternwartenbeobachtungen}{nde-parisobservations1825-sources}\hypertarget{nde-parisobservations1825-sources}{}\zlabel{nde-parisobservations1825-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Pariser Sternwartenbeobachtungen\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~641--642. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~129, 14.~August 1826, S.~1281--1284. Der besprochene Band enthält die Beobachtungen der Pariser Sternwarte für 1810--1819 und erschien 1825 bei Bachelier in Paris im Auftrag des Bureau des longitudes.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000603/full/1650,/0/default.jpg}{1281}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000604/full/1650,/0/default.jpg}{1282}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000605/full/1650,/0/default.jpg}{1283}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_2:00000606/full/1650,/0/default.jpg}{1284}. \href{https://books.google.nl/books?id=7G5YAAAAcAAJ&pg=PR3}{Titelblatt des Bandes von 1825}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Herschels und Souths Doppelsternbeobachtungen}{nde-herschelsouth1826-sources}\hypertarget{nde-herschelsouth1826-sources}{}\zlabel{nde-herschelsouth1826-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Herschels und Souths Doppelsternbeobachtungen\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~642--644. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~201, 18.~Dezember 1826, S.~2001--2004. Die Besprechung behandelt die Londoner Ausgaben von Herschels und Souths Beobachtungen von 380 Doppel- und Dreifachsternen (1825) und Souths Beobachtungen von 458 Doppel- und Dreifachsternen (1826).

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000619/full/1650,/0/default.jpg}{2001}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000620/full/1650,/0/default.jpg}{2002}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000621/full/1650,/0/default.jpg}{2003}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1826_3:00000622/full/1650,/0/default.jpg}{2004}. \href{https://www.huntington.org/collections/lib-751861}{Herschel und South, London 1825}.

\href{https://www.huntington.org/collections/lib-751860}{South, London 1826}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Tobias Mayers Beobachtungen}{nde-mayer1826-sources}\hypertarget{nde-mayer1826-sources}{}\zlabel{nde-mayer1826-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Tobias Mayers Beobachtungen\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~644--645. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~160, 6.~Oktober 1827, S.~1585--1588. Die zweiteilige Ausgabe von Mayers Beobachtungen erschien 1826 in London im Auftrag der Commissioners of Longitude.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001591/full/1650,/0/default.jpg}{1585}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001592/full/1650,/0/default.jpg}{1586}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001593/full/1650,/0/default.jpg}{1587}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN319721507_1827:00001594/full/1650,/0/default.jpg}{1588}. \href{https://www.rmg.co.uk/collections/library/rmgl-119678}{Katalog der Royal Museums Greenwich}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung der Connaissance des tems für 1829}{nde-connaissance1829-sources}\hypertarget{nde-connaissance1829-sources}{}\zlabel{nde-connaissance1829-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung der Connaissance des tems für 1829\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~645--648. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~6, 10.~Januar 1828, S.~49--56. Das Bureau des longitudes gab die \emph{Connaissance des tems} für 1829 im Jahr 1826 bei Bachelier in Paris heraus.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000051/full/1650,/0/default.jpg}{49}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000052/full/1650,/0/default.jpg}{50}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000053/full/1650,/0/default.jpg}{51}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000054/full/1650,/0/default.jpg}{52}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000055/full/1650,/0/default.jpg}{53}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000056/full/1650,/0/default.jpg}{54}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000057/full/1650,/0/default.jpg}{55}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1828_1:00000058/full/1650,/0/default.jpg}{56}. \href{https://cdt.imcce.fr/items/show/178}{IMCCE-Katalog zum Jahrgang 1829}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Gerrit Molls Merkurdurchgang}{nde-moll1833-sources}\hypertarget{nde-moll1833-sources}{}\zlabel{nde-moll1833-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Gerrit Molls Merkurdurchgang\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~648. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~169, 21.~Oktober 1833, S.~1688. C. G. Sulpke veröffentlichte Molls Beobachtungen 1833 in Amsterdam.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1833_2:00000650/full/1800,/0/default.jpg}{1688}. \href{https://webggc.oclc.org/cbs/DB=2.37/PPNSET?PPN=065382919}{Niederländischer Nationalkatalog zur Ausgabe von 1833}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zum Bericht über Steinheils Prismenphotometer}{nde-steinheil1835-sources}\hypertarget{nde-steinheil1835-sources}{}\zlabel{nde-steinheil1835-sources}
\begin{center}\Large\bfseries Quellen zum Bericht über Steinheils Prismenphotometer\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Bericht in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~649--652. Er erschien zuerst in den \emph{Göttingischen gelehrten Anzeigen}, Stück~34--35, 5.~März 1835, S.~329--337. Carl August Steinheils Preisschrift wurde anschließend als \emph{Elemente der Helligkeits-Messungen am Sternenhimmel} veröffentlicht.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000331/full/1650,/0/default.jpg}{329}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000332/full/1650,/0/default.jpg}{330}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000333/full/1650,/0/default.jpg}{331}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000334/full/1650,/0/default.jpg}{332}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000335/full/1650,/0/default.jpg}{333}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000336/full/1650,/0/default.jpg}{334}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000337/full/1650,/0/default.jpg}{335}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000338/full/1650,/0/default.jpg}{336}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1835_1:00000339/full/1650,/0/default.jpg}{337}. \href{https://doi.org/10.3931/e-rara-95717}{Steinheils Preisschrift}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Beer und Mädler}{nde-beermaedler1841-sources}\hypertarget{nde-beermaedler1841-sources}{}\zlabel{nde-beermaedler1841-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Beer und Mädler\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~652--654. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~137, 30.~August 1841, S.~1361--1365. Besprochen werden Beer und Mädlers \emph{Beiträge zur physischen Kenntniss der himmlischen Körper im Sonnensysteme} (Weimar, B. F. Voigt, 1841) und ihre \emph{Fragments sur les corps célestes du système solaire} (Paris, Bachelier, 1840).

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000355/full/full/0/default.jpg}{1361}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000356/full/full/0/default.jpg}{1362}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000357/full/full/0/default.jpg}{1363}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000358/full/full/0/default.jpg}{1364}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1841_2:00000359/full/full/0/default.jpg}{1365}. \href{https://doi.org/10.3931/e-rara-49144}{Weimarer Ausgabe von 1841}. \href{https://books.google.nl/books?id=F85CAQAAMAAJ&pg=PP7}{Pariser Ausgabe von 1840}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quellen zur Besprechung von Beimas Saturnring}{nde-beima1842-sources}\hypertarget{nde-beima1842-sources}{}\zlabel{nde-beima1842-sources}
\begin{center}\Large\bfseries Quellen zur Besprechung von Beimas Saturnring\end{center}

Die Übertragung folgt Carl Friedrich Gauß’ Besprechung in den \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~654. Der Erstabdruck erschien in den \emph{Göttingischen gelehrten Anzeigen}, Stück~194, 5.~Dezember 1842, S.~1937--1938. Elto Martini Beimas \emph{De annulo Saturni} erschien 1842 bei S. und J. Luchtmans in Leiden.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}. Erstdruck, S.~\href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1842_2:00000899/full/2400,/0/default.jpg}{1937}, \href{https://images.p.sub.uni-goettingen.de/iiif/image/gdz:PPN385030444_1842_2:00000900/full/2400,/0/default.jpg}{1938}. \href{https://archive.org/details/deannulosaturni00beimgoog/page/n7/mode/1up}{Titelblatt der Ausgabe von 1842}.

\clearpage

\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Quelle zu Ernst Scherings Bemerkungen}{nde-schering1874-sources}\hypertarget{nde-schering1874-sources}{}\zlabel{nde-schering1874-sources}
\begin{center}\Large\bfseries Quelle zu Ernst Scherings Bemerkungen\end{center}

Die Übertragung folgt Ernst Scherings unterzeichneten Bemerkungen in Carl Friedrich Gauß’ \emph{Werken}, Bd.~VI (Göttingen, 1874), S.~654. Die Bemerkungen sind auf Göttingen, November 1874 datiert.

KI-Übertragung aus dem historischen Deutsch in modernes Deutsch. KI-erstellter Satz.

\href{https://gdz.sub.uni-goettingen.de/id/PPN236007467}{Werkausgabe}.

\clearpage